\documentclass[11pt,oneside,openany]{book}
\PassOptionsToPackage{no-math}{fontspec}
\usepackage{series}
\RequirePackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{counterexample}[theorem]{Counterexample}
\newtheorem{correction}[theorem]{Correction}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\ifLuaTeX
  \pdfvariable gentounicode=1
  \begingroup
    \protected\def\pdfglyphtounicode{\pdfextension glyphtounicode }
    \input glyphtounicode.tex\relax
    \input glyphtounicode-cmr.tex\relax
    \pdfglyphtounicode{axisshort}{2212}
    \pdfglyphtounicode{arrowaxisright}{2192}
  \endgroup
\fi
\ifLuaTeX
  \ExplSyntaxOn
  \clist_map_inline:nn {00B7,00AC,2212,00B1,00D7,0393,0394,0398,039B,03A3,03A6,03A8,03A0,03A9}
    { \char_set_catcode_other:n { "#1 } }
  \ExplSyntaxOff
\fi
\usepackage{hislayer}
\ifhislayer
  \newcommand{\ivEditionName}{Selected manuscript passages in French and English}
\else
  \newcommand{\ivEditionName}{Exposition with manuscript references}
\fi
\usepackage{tikz}

\definecolor{ivblue}{HTML}{174C66}
\definecolor{ivcoral}{HTML}{A63F23}
\definecolor{ivgreen}{HTML}{08745B}
\definecolor{ivpale}{HTML}{E6F3F4}
\providecommand{\ivconvref}{Chapter~\ref{ch:convolution}, Corollary~\ref{cor:conv-binary-core},}
\providecommand{\ivleaf}{\par\medskip}
\providecommand{\ivcaption}[1]{\par\smallskip{\small\noindent #1\par}\medskip}
\providecommand{\ivA}{\mathbb A}
\providecommand{\ivF}{\mathbb F}
\providecommand{\ivZ}{\mathbb Z}
\providecommand{\ivD}{\mathcal D}

\providecommand{\ivcyc}{\operatorname{cyc}}
\providecommand{\ivGL}{\operatorname{GL}}
\providecommand{\ivAut}{\operatorname{Aut}}
\providecommand{\ivresref}{Theorem~\ref{io:thm-residues}}
\providecommand{\ivpairref}{Theorem~\ref{thm:cubic-double-six-complement}}
\providecommand{\ivhexref}{Theorem~\ref{thm:cubic-ordinary-hexagon-inverse}}
\providecommand{\ivlinesref}{Chapter~\ref{ch:cubic-partial-sections-root-planes}}
\providecommand{\ivcutgraphref}{Section~\ref{sge:sec-embedded-graphs}}
\providecommand{\ivcutref}{Theorem~\ref{cgl:thm-local-cut-gluing}}
\providecommand{\ivmodref}{Chapter~\ref{ch:triangulated}, Lemma~\ref{lem:tri-affine}}
\providecommand{\ivtowerref}{Chapter~\ref{ch:triangulated}, Theorem~\ref{thm:tri-covers},}
\setlist{itemsep=.25em,topsep=.5em}

\newcommand{\Int}{\operatorname{Int}}
\newcommand{\lk}{\operatorname{lk}}
\newcommand{\PSL}{\operatorname{PSL}}

\newcommand{\Stab}{\operatorname{Stab}}

\newcommand{\sgn}{\operatorname{sgn}}
\makeatletter
\newcommand{\resultid}[1]{\par\nobreak\if@inlabel\indent\else\noindent\fi{\normalfont\footnotesize\interlinepenalty=10000 #1.\par}\nobreak}
\makeatother
\makeatletter
\renewenvironment{proof}[1][\proofname]{\par
  \pushQED{\qed}%
  \normalfont \topsep6\p@\@plus6\p@\relax
  \trivlist
  \Hy@MakeCurrentHrefAuto{section*}%
  \let\tomeProofHref\@currentHref
  \item[\hskip\labelsep
        \itshape
    \Hy@raisedlink{\hyper@anchorstart{\tomeProofHref}\hyper@anchorend}%
    #1\@addpunct{.}]%
  \let\tomeProofSavedLabel\label
  \def\label##1{%
    \if@inlabel
      \begingroup
      \protected@edef\tomeProofNext{\endgroup
        \noexpand\AddToHookNext{para/begin}{%
          \noexpand\begingroup
          \noexpand\def\noexpand\@currentlabel{\@currentlabel}%
          \noexpand\def\noexpand\@currentlabelname{\@currentlabelname}%
          \noexpand\def\noexpand\@currentHref{\tomeProofHref}%
          \noexpand\tomeProofSavedLabel{##1}%
          \noexpand\endgroup}}%
      \tomeProofNext
    \else
      \tomeProofSavedLabel{##1}%
    \fi}%
  \ignorespaces
}{%
  \popQED\endtrivlist\@endpefalse
}
\makeatother
\let\tomeoriginalsection\section
\renewcommand{\section}{\Needspace{12\baselineskip}\tomeoriginalsection}
\let\tomeoriginalsubsection\subsection
\renewcommand{\subsection}{\Needspace{10\baselineskip}\tomeoriginalsubsection}
\hypersetup{pdftitle={The algebraic geometry of Alexander Grothendieck and its development. Book IV: The Detour through Combinatorial Geometry. Reconstruction of maps from flags and realization of regular polyhedra over rings and finite fields},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode, core exposition and proofs. GPT-6.3 Astra (OpenAI), reasoning efforts max and Ultra, further research, exposition and editing. Claude Opus 5.6 (Anthropic), effort high, revision and references. Claude Opus 5.5 (Anthropic), efforts max and high, results, corrections and editing. Claude Fable 5.2 (Anthropic), effort max, editing},pdfkeywords={Grothendieck, algebraic geometry, combinatorial maps, incidence geometry, triangulated surfaces, regular polyhedra, icosahedral group, icosahedron, projective rigidity, pentagram map, cyclotomy, quadratic forms, pseudoline arrangements, rational points, Belyi maps, complex multiplication, CM abelian varieties},pdfsubject={The algebraic geometry of Alexander Grothendieck and its development. Work in progress, 30 December 2026. \ivEditionName}}%

\providecommand{\D}{\mathbb D}
\providecommand{\HH}{\mathbb H}
\providecommand{\PP}{\mathbb P}

\providecommand{\T}{\mathcal T}
\providecommand{\WP}{\mathrm{WP}}
\providecommand{\area}{\operatorname{Area}}
\providecommand{\grad}{\operatorname{grad}}

\providecommand{\Sch}{\mathcal S}
\providecommand{\sech}{\operatorname{sech}}
\providecommand{\arsinh}{\operatorname{arsinh}}
\providecommand{\E}{\mathcal E}
\providecommand{\Lop}{\mathcal L}

\makeatletter
\renewcommand*{\@pnumwidth}{3em}
\renewcommand*{\@tocrmarg}{4em}
\renewcommand*\l@section{\@dottedtocline{1}{1.5em}{3.2em}}
\renewcommand*\l@subsection{\@dottedtocline{2}{3.8em}{4.15em}}
\makeatother

\makeatletter
\@for\tomeEnv:=theorem,proposition,lemma,corollary,counterexample,correction,conjecture,definition,example,question,remark\do{%
  \expandafter\def\csname tomeThmEnv@\tomeEnv\endcsname{}}
\let\tomeoriginallabel\label
\renewcommand{\label}[1]{%
  \if@inlabel
    \ifcsname tomeThmEnv@\@currenvir\endcsname
      \setbox\@labels\hbox{\unhbox\@labels\tomeoriginallabel{#1}}%
    \else \tomeoriginallabel{#1}\fi
  \else \tomeoriginallabel{#1}\fi}
\makeatother

\ifdefined\pdflinkmargin\pdflinkmargin=0.1pt\relax\fi
\usepackage{tome-onepass}
\begin{document}
\pagenumbering{alph}
\hypersetup{pdftitle={The algebraic geometry of Alexander Grothendieck and its development. Book IV: The Detour through Combinatorial Geometry. Reconstruction of maps from flags and realization of regular polyhedra over rings and finite fields},pdfauthor={GPT-6 Astra (OpenAI), ChatGPT Pro mode, core exposition and proofs. GPT-6.3 Astra (OpenAI), reasoning efforts max and Ultra, further research, exposition and editing. Claude Opus 5.6 (Anthropic), effort high, revision and references. Claude Opus 5.5 (Anthropic), efforts max and high, results, corrections and editing. Claude Fable 5.2 (Anthropic), effort max, editing},pdfkeywords={Grothendieck, algebraic geometry, combinatorial maps, incidence geometry, triangulated surfaces, regular polyhedra, icosahedral group, icosahedron, projective rigidity, pentagram map, cyclotomy, quadratic forms, pseudoline arrangements, rational points, Belyi maps, complex multiplication, CM abelian varieties},pdfsubject={The algebraic geometry of Alexander Grothendieck and its development. Work in progress, 30 December 2026. \ivEditionName}}%
\begin{titlepage}
\centering
\vspace*{3mm}
{\large The algebraic geometry of Alexander Grothendieck\par and its development\par}
\vspace{9mm}
{\Large Book~IV\par}
\vspace{8mm}
{\Huge\bfseries The Detour through\par Combinatorial Geometry\par}
\vspace{9mm}
{\large Reconstruction of maps from flags and realization of\par
regular polyhedra over rings and finite fields\par}
\vfill
\begin{minipage}{.89\textwidth}
\centering
\emph{Given the symmetries, how can one find the first vertex?}\par
\smallskip
Grothendieck's question has a fixed-point test. A faithful affine
action of the full icosahedral group on three-space over a field
realizes the icosahedron exactly when one of the three standard
flag involutions fixes a point. In characteristic two even a
faithful action can fail this test.
\end{minipage}\par
\vfill
{\large\bfseries AI-created by\par}\vspace{2mm}
{\large GPT-6 Astra (OpenAI), ChatGPT Pro mode\par}
Core exposition and proofs\par\vspace{2mm}
{\large GPT-6.3 Astra (OpenAI), reasoning efforts max and Ultra\par}
Further research, exposition and editing\par\vspace{2mm}
{\large Claude Opus 5.6 (Anthropic), effort high\par}
Revision and references\par\vspace{2mm}
{\large Claude Opus 5.5 (Anthropic), efforts max and high\par}
Results, corrections and editing\par\vspace{2mm}
{\large Claude Fable 5.2 (Anthropic), effort max\par}
Editing\par
\vspace{6mm}
{\large Work in progress, 30 December 2026\par}
\vspace{2mm}
{\normalsize\ifhislayer With selected manuscript passages in French and English.\else Exposition with manuscript references.\fi\par}
{\normalsize Unfinished. The series will be continued.\par}
\vspace{8mm}
\begin{minipage}{\textwidth}\small
\centering
\begin{withouthis}
\seriesfrontnote\par\medskip
\end{withouthis}
\textbf{Generated under the coordination of Floris Alderliefste}\par
Floris Alderliefste takes responsibility for the deposit.\par
\end{minipage}\par
\end{titlepage}
\frontmatter

\hispassage{front}
\chapter*{Abstract}
\addcontentsline{toc}{chapter}{Abstract}
A faithful affine action of the full icosahedral group on
three-space over a field realizes the icosahedron if and
only if at least one of the three standard flag involutions
has a fixed point. This answers Grothendieck's question about
the choice of an initial vertex, which is always possible
outside characteristic two.

Prescribe instead the twelve planes through neighboring
vertices and require every spanning quadruple to remain
independent. Where Jürgen Richter-Gebert found two labeled
projective classes over the reals, we obtain a surface of
realizations in characteristic two. The fifteen further
plane conditions fall into Grothendieck's five triples of
edge directions, and one condition from each of two distinct
triples forces all fifteen. The labeling of the edge directions
uses the flag calculation in 2611.00125v3, Figure~27 and Theorem~67.1.

For smooth projective geometrically connected curves of genus at least two over number fields,
the fixed-degree abc inequality of Levent Alpöge and an anonymous collaborator, proved with Claude,
makes Elkies's Belyi estimate effective and gives a stopping bound for rational point searches.
Their uniform Mordell theorem bounds the number of points. Their plane estimates bound coordinates.
The Ihara isomorphism in constantterm/gln extends the test for preserving a fixed real extension
from Galois elements to all profinite Grothendieck–Teichmüller pairs under one marking.
We reduce vanishing of p-curvature on all closed fibers over a dense open to the affine test in
constantterm/gln. Its p-curvature theorem gives finite étale triviality on the generic fiber in every finite rank. From this we deduce the same conclusion for torsors under affine algebraic groups from the base.
For abelian varieties Milne's reduction gives primitive positivity from the rational CM Hodge
theorem of OpenAI and of van Hoften and Sempliner. For resolution over perfect fields of positive
characteristic we use the anonymous Lean development.
\chapter*{Scope and sources}
\addcontentsline{toc}{chapter}{Scope and sources}
How much of a space can be recovered from the way its cells meet?
A loop at a vertex already poses a difficulty. The vertex occurs twice on
the boundary of the edge, and its name alone cannot tell the two ends apart.
Chapter~\ref{ch:flags} keeps these occurrences separate and asks which
systems of flags come from a manifold. For an introduction by way of
surfaces, start with the three roads in Chapter~\ref{ivch:graphs}.
The same graph drawn with two different cyclic orders will lead us
to a sphere and a torus.

A second question arises when the cells must be realized by points,
lines and planes. Which equations express the incidences, and over
which rings do their solutions still describe the intended figure?
Chapter~\ref{ch:regular} takes up this question for regular figures.
For pinned polygons, Theorem~A of GPT-6 Astra (OpenAI),
ChatGPT Pro mode, in the unrefereed affine paper
\citep[p.~3]{RegularFigures2026} gives the period ring for
rotations of determinant one. We give its proof and extend
the calculation to both determinant branches by a change of
affine chart. The square then acquires a square-zero parameter
at the prime two. Forgetting the numbering gives the quotient
in Theorem~\ref{rf:thm-vertex-forms}. For example the two
traversals of a pentagon become isomorphic modulo five and
separate again over the dual numbers
(Figure~\ref{rf:fig-step-five}).
The arithmetic of the resulting maps leads to the modular examples
in Chapter~\ref{ch:triangulated} and to the coverings of curves in
Chapter~\ref{ch:arithmetic}. In Chapter~\ref{ivch:surfaces} one can
follow a single triangulation from its permutations to its periods.
A shorter route through the first treatments of these problems is
Claude Opus~5.5's companion to Book~IV
\citep[\S\S1--4]{IVCompanion}. Its fifth section separates the
arithmetic inputs to the search for rational points.
Chapter~\ref{rp:chapter} follows the places of the strands cut by
a moving pseudoline. The image of transport by place on ordinary
moves has index two. Across an old line two extensions are possible,
distinguished by the antipode.
Chapter~\ref{ap:chapter} turns to the vertices of an affine polygon.
Grothendieck's four corner areas give a projective plane for
spanning quadrilaterals. Keeping the side lines gives its blowup
at four points. We compare the classification over fields in \citep[Theorem~55.1, pp.~274--275]{Hua2026},
Martin's incidence varieties and Kapranov's model of the space
of five marked points.
For pentagons Gauss's quadratic is the equation of the
Grassmannian itself. The larger root realizes any five positive
corner areas by a convex pentagon. For \(n\) sides we study
the coefficients of relations among the area differentials.
The projective variety they form for closed spanning lists has
dimension \(n-2\) for odd \(n\), \(n-4\) for even \(n\).
For six areas the reconstruction generally gives a curve
of genus one with five points removed. Its singular values
are dual to the surface of multipliers.

Bertrand To\"en's BnF--SMF lecture of 22 January 2025 offers a historical setting for these questions. He draws attention to the limited reading of the manuscripts on regular polyhedra and discusses a projected volume, \emph{Digressions combinatoires}, within Grothendieck's planned \emph{R\'eflexions math\'ematiques} \citep[18:57--19:34; 71:27--72:18]{ToenBnFSMF2025}. Grothendieck's \emph{Esquisse} connects his cube and icosahedron courses with his work on maps \citep[\S3, p.~14; \S4, p.~21]{GrothendieckEsquisse1997}.

Near the end of the lecture, To\"en presents writing as an instrument of discovery, drawing on a letter to Serre that he dates to 1985 \citep[76:02--76:38]{ToenBnFSMF2025}. Grothendieck gives a directly accessible account of this practice in the opening of the \emph{Esquisse d'un programme}: developing the exposition was to sharpen the ideas, expose inadequate images and make the movement of discovery visible \citep[\S1, p.~7]{GrothendieckEsquisse1997}. This perspective helps explain the place of questions, trials and revised formulations in the manuscripts examined here.

Grothendieck's questions about finite cartographic sets lead to the reconstruction and morphism results in Chapter~\ref{ch:flags}. We use Voevodsky's chamber construction, Cardoze, Miller and Phillips's orthogonality axiom, Edwards's topological link criterion, Perelman's three-dimensional theorem as presented by Morgan and Tian, Thompson's sphere-recognition theorem, and Novikov's undecidability construction. Alexander's deformation of a ball and Bonk and Meyer's skeletal realization and isotopy supply the human predecessors for the isotopy argument. We specify the maps connecting their statements to the normalized-cell category of the manuscript. The comparison with Jones and Singerman is made at the level of their actual morphisms and their dart functor.

We cite Grothendieck's manuscripts by cote and scan page in the Montpellier archive, at \url{https://grothendieck.umontpellier.fr/archives-grothendieck/}. Where the archive sheet number and the PDF scan number differ, the source locator specifies the correspondence. Human results carry their source at the point of use. AI-produced results are cited with their authors.

The simultaneous triangulations in Chapter~\ref{ch:triangulated} use Wohlfahrt's level theorem in Hsu's formulation, Babei, Fiori and Franc's multiplication subgroups, and Singerman and Strudwick's Farey maps. Stanier's parallel product relates the principal and affine actions. Theorems~\ref{tri:thm-all-moduli} and~\ref{tri:thm-torus-projection} give the two covering degrees and the branching over the torus. Their precise subgroups, covering maps and source locators appear with the proofs.

Chapter~\ref{ch:regular} develops the regular figures in Grothendieck's manuscripts through his reflection and quadratic-form equations.
For the passage from six vertices to four marked points, start with
the \hyperref[og:two-torsors]{two sets of four} on
p.~\pageref{og:two-torsors}. The effect of forgetting the pairing
in characteristic five is in Theorem~\ref{og:thm-paired-groupoids}.
For the collision of exceptional orbits in characteristic three see
p.~\pageref{og:small-orbits}. To reconstruct a conic with its
symmetry group from a four-sheeted cover see
p.~\pageref{og:quartic-pairs}. The dihedral calculation on
p.~\pageref{og:dihedral-pairs} explains why the normalizer
can double the order of the group. To recover all three marked
involutions on a conic from the invariants of two rotations,
go to Theorem~\ref{cp:two-rotations}. The comparison with
the affine flag is on p.~\pageref{cp:reflection-basis}. For the
icosahedral group start with the marked action in
Theorem~\ref{cp:golden}, then forget the marking on
p.~\pageref{cp:golden-descent}. The latter step explains
why the orientation of a five-sheeted cover enters.
For a single transformation start on p.~\pageref{cp:one}.
For a nonidentity projectivity over an algebraically closed
field the value \(A=2\) detects a translation.
Example~\ref{cp:two-thick} shows what it misses even
to first order. For exact order, the two columns in
Theorem~\ref{cp:exact} show when passing to the
projective group changes the test.
For the affine polygon with a chosen direction see
\S\ref{rf:marked-direction}. In characteristic two
one can still have a square when the direction is double.
Vince's flag formalism and the constructions of Monson, Ivi\'c Weiss and Schulte supply the comparisons with regular maps. Beauville's subgroup classification, the curve automorphisms studied by Goldstein, Guralnick, Howe and Zieve and by Cardona and Nart, and Dolgachev and Duncan's characteristic-two quadratic-form criteria give the human inputs to the normalizer and quadratic-form calculations. The ring-theoretic arguments use the stated lemmas of the Stacks project. Each comparison is made by the displayed action, quotient or change of coordinates. We compare the proofs in the compilation \citep{Hua2026} with the manuscript calculations and explain the refinements where they enter.

Chapter~\ref{ch:basis-triangles} answers Grothendieck's rank-two presentation and symmetry questions by identifying one additive module for every component of the basis graph. Blunck and Havlicek's projective-component theorem and Hutchinson's row formulation enter through the scalar quotient and an explicit row--column action map. Hatcher's homotopy and cohomology classifications index the components for continuous-function rings. Mirzaii and Torres P\'erez's projective tuple complex gives the coefficient-weighted comparison with degree-zero homology. The signed-face criterion retains Grothendieck's determinant types and the exact global-sign quotient.

Section~\ref{bt:sec-prime-image-fixed-vectors} proves Grothendieck's
full fixed-vector lemma for prime-image coefficients that generate the
unit ideal in the ambient ring. The integer reflection words, their
exact reduction image and the coefficient-orbit comparison lead to
the rescaled-basis proof. The generation and reduction methods are Conrad's and Milne's; six source repairs are collected
at \S\ref{bt:sec-prime-image-errata}.

Chapter~\ref{ch:incidence-order} gives the maps that recover incidence objects from flags, typed faces, and convex classes. Vince's connected-residue criterion and Schulte's coset construction determine the flag fibers. Davis's parabolic support theorem supplies the Coxeter identifications, and Bj\"orner's regular-cell realization gives the barycentric comparison. Rockafellar's relative-interior partition and Alfsen's minimal-face formula, with Weis's proof, identify the convex classes. Rourke and Sanderson's PL link theorem yields the spherical interval formula; Cannon's double-suspension theorem supplies the finite topological counterexamples with their explicit interval maps. The proofs for vertex order, overlaps and exceptional orders in \citep[\S\S53 and 57]{Hua2026} appear beside Grothendieck's questions.
A fourth line missing the vertices of a triangle
tells us which choices of the three arcs bound a face
after all but the original three lines have been erased. When each line has at least three vertices,
agreement of these tests characterizes the polygons of
projective pseudolines, with one exception, the Fano plane.
This parity condition is the projective orientation
relation of \citet[Corollary~2, p.~27]{arrGRS}, as explained
on p.~\pageref{arr:par-cross-ratio}.
The direct proof of Theorem~\ref{arr:thm-realization} derives the signs needed
for Folkman and Lawrence's topological representation
theorem \citep[Theorem~20, pp.~225--227]{arrFolkmanLawrence}.

Chapter~\ref{ch:convolution} treats Grothendieck's rearrangement and chain questions through positive levels, returning convolution powers and exact translation-orbit counts. Horn and Johnson's finite weak-majorization theorem supplies the convex domination comparison. Lev's prime-cycle theorem and the simultaneous compression of Huczynska, Rakhmonov and Yip give the positive cyclic and binary cases, with their actual placement and label maps. For unequal weights, compare the \hyperref[conv:weighted-five]{two orders on a prime cycle} with \hyperref[conv:weighted-gap]{removal of gaps on the line} in the work of Madiman, Wang and Woo. For Welch's three maps, see the \hyperref[conv:welch-finite]{finite singleton test} and the \hyperref[conv:compatibility]{separate question about labelled families}. For the four-point example see \citep[Example~8.4, p.~20]{ConvAI2026} and Example~\ref{ex:conv-hua-four-point} below.

Chapter~\ref{ch:profinite} treats Grothendieck's product-one systems and elementary-operation questions in cote~85. Nielsen's generation and inner-kernel results, as presented by Satoh, and Gasch\"utz lifting with Roquette's proof, as presented by Lubotzky, supply the discrete and profinite maps. Roman'kov's theorem and Haran--Jarden--Pop's coset argument give the continuum indices. Jones, McCullough, Mason and Tamagawa provide the exact operation-group, tetrahedral, level-three and center-free comparisons. The finite witness and the tetrahedral image are those of the AI-produced operations paper \citep{Operations2026}. The chapter prints both explicit tetrahedral proofs and the corrected universal targets.

Chapter~\ref{ch:cs-working} answers Grothendieck's conformal-surgery questions using Mondello's infinite grafting, Arbarello and Cornalba's account of the Jenkins--Strebel extremal problem, and F\i rat's local cap formulas. The energy and area identities give the exact radius and tensor domains; finite Schwarzian jets recover all lengths. Hubbard and Koch's plumbing, Wolpert's twist formula and Brock and Margalit's isometry theorem supply the precise surface comparisons. Bishop, Younsi, Marshall, Rohde and Lind give the welding inputs, while Rupflin and McMullen supply the bordered metric and collar estimates.
Two arithmetic questions follow the choice of a tangent tensor.
Section~\ref{cs:node-circles} recovers that vector for the specified
Galois action with fixed parameter. Section~\ref{cs:open-boundary}
asks which boundary an open variety determines. Its first example
compares two surfaces with the same interior and different numbers
of boundary curves. For a tower of hyperbolic curves,
Theorem~\ref{thm:cs-poly-coarse} singles out a normal compactification.
Theorem~\ref{thm:cs-poly-isom} explains which arithmetic results
recover it and where the preprint of \citet{IVCarlsonPoly} enters.
For specialization go to \S\ref{cs:tame-specialization}.
Grothendieck's questions, the human theorems used and the refinements proved here are stated at each use.

Chapter~\ref{ch:arithmetic} makes the normalized spherical dictionary effective and carries Elkies's and Surroca's Belyi reductions through the explicit bounds of Alp\"oge and an anonymous collaborator, proved with Claude \citep{ArithAlpoge2026,ArithAlpogeProofs}. Belyi's original construction and K\"ock's finite-set procedure give the marked map. The height comparison, finite coefficient enumeration, and de Jong--Matsumoto normalization method produce terminating point searches and their exact integral models. Guillot, Sijsling and Voight, Pilgrim, Jones, Vidunas, Djounvouna and Rohde supply the human constructions compared by the displayed maps and ramification calculations.

Chapter~\ref{ch:cubic-lines-roots} reconstructs Grothendieck's cubic-line configuration from his Picard generators. The explicit lattice and graph maps give all sixes, opposite pairs and integral reflection symmetries. The projection retains its exact congruence-defined image. The later root-pairing sets are classified with their scalar, rank and zero-domain maps; the source's final counts are correct, and its formulas are corrected one by one where they fail. The AI corrections used there are credited to their authors.

Chapter~\ref{ch:marked-frames-invariants} develops Grothendieck's projective frames and rank-one transformations through explicit vector-bundle, center and flag maps. His projectivization theorem is compared with EGA~II, Remark~4.2.7, and proved over the stated arbitrary base using the cited relative Picard results. The invariant-subspace calculation gives all flag coincidences and the exact count; its propagation step is compared with Garonzi, Halasi and Somlai and with Eberhard. The continuant identities give the complete centered coefficients and their domains. The determinant comparison identifies the endpoint and cross minors in the Desnanot--Jacobi identity as written by Behrend, Di Francesco and Zinn-Justin. Each comparison retains the source hypotheses and the actual maps \cite[Remark 4.2.7]{EGAII} \cite[Sections 2.6 and 3.1]{GaronziHalasiSomlai2022} \cite[Proposition 3.2]{Eberhard2024} \cite[Section 4, equation (30)]{BehrendDiFrancescoZinnJustin2013}.

Chapter~\ref{ch:kummer-products} treats Grothendieck's parameter scheme and his question about ten products of Kummer classes on cote~72. We compute its five-dimensional first cohomology through units and line bundles, retaining the class of two. We prove the three square relations and construct seven real specialization maps whose inverse matrix determines the complete kernel of the ten-product map. The Kummer, torsor and cohomological comparisons use the stated Stacks results; Milnor supplies the field square identity and the sign method, and Colliot-Th\'el\`ene and Parimala state the real-field cohomology calculation. We retain the exact domains of these human results and give the arbitrary-scheme cochain argument in full. The source's orthogonal basis is compared by inverse matrix maps, including the factor of two in its last quadratic coefficient \cite[scans~111--113]{GrothCote72} \cite[Lemmas 1.2 and 6.1; proof of Theorem 1.4]{Milnor1970Quadratic} \cite[Section 1.2, pp.~83--84]{ColliotTheleneParimala1990}.

Chapter~\ref{chap:cubic-graph-paths} develops the triads, bitriangles, paths and Steiner partitions of Grothendieck's twenty-seven-vertex cubic graph. We give inverse maps between its partial-section and six-index coordinates, prove the marked and unmarked counts, and determine the subgroup generated by its triangle involutions. The two hexagon constructions are related by the source's opposition involution, with a complete inverse determined by four neighbors. The lattice, six and reflection results of Chapter~\ref{ch:cubic-lines-roots} enter through the integral isometry \(H_{13}\mapsto h\), \(E_{i,13}\mapsto e_i\), \(\lambda_{13}\mapsto H\), whose inverse sends the named basis vectors back. We use this common model to compare paths, bibases, cubes and their two-set/four-set descriptions on objects and morphisms \cite[scans~47--67, 107--108, 116--120, 124, 133--134]{GrothCote74} \cite[scans~42--43, 54--56, 72, 74]{GrothCote69}.

Elsenhans and Jahnel's three classical nine-line array families are carried to the partial-section coordinates by explicit graph maps \cite[Section 2, scans~2--5]{ElsenhansJahnel2011Steiner}. We then compare Dolgachev's root pairs, double-sixes, anisotropic planes and Steiner complexes with those arrays and their three-part partitions. The inverse constructions retain the Weyl action and identify the actual stabilizer inclusions. They give a complementary-index repair to the first omission arrow and an explicit conjugation test for the claimed cyclic quotient: the image stabilizer has index three in the partition stabilizer, and the resulting three-point coset action has permutation image \(\mathfrak S_3\) and kernel of order \(216\) \cite[Section 9.1.1, scans~487--494]{DolgachevCAGAuthorDraft} \cite[Section 9.1.1, pp.~431--433]{Dolgachev2012}. The partition-coordinate equivalence and its inverse also identify the three-set with Grothendieck's three outside orbits \cite[scans~51--53]{GrothCote74}. We also determine the full normalizer: \(N_W(H_X)=H_X\), with the corresponding equality in the graph automorphism group under the proved Weyl action.

Chapter~\ref{ch:finite-chern-ranks} assigns the finite Chern exponent,
proves its exact operation laws, and determines the sharp realization
ranks. Jouanolou's Chern formalism and finite graded resolutions supply
the standard inputs; the Schwarzenberger and null-correlation comparisons
retain the human constructions and their actual dual and twist conventions
\citep{SGA5,AnconaOttavianiSteiner2001C7,EinGeneralizedNullCorrelation1988C7}.

\paragraph{Quadratic splitting, Chern coefficients, and proof credit.}
The quadratic splitting input and the line identity
\(c_1(L)=w_1(L)^2+\{-1\}w_1(L)\) are credited to
Esnault, Kahn, and Viehweg,
\cite[\S\S5.1--5.3, pp.~179--182]{EsnaultKahnViehweg1993C8},
with Laborde's earlier account of étale Stiefel--Whitney classes
retained in the historical source record
\cite[pp.~47--51]{Laborde1976EtaleC7}.
The projective bundle and Chern formalism are Jouanolou's, in SGA~5, Exposé~VII, including the coefficient scope on
p.~282, Theorem~2.2.1, Proposition~2.2.2, and Corollary~2.2.4
on pp.~287--289, and the Chern-class construction on
pp.~290--295 \cite{SGA5}.
The general-base projective argument here uses proper base
change \cite[Theorem 59.91.11, Tag 095T]{Stacks}, together with
the projective calculation and sheafification of direct images
\cite[Proposition 12.1, p.~81; Theorem 23.2, pp.~139--140]{MilneEtale2013C8}.

The proofs, and the derivation of the vector bundle theorem, are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.  The arrangement identifies the earlier complex,
rational, integral, and split projective conclusions as explicit
specializations while retaining their theorem and proof labels.
The generic restriction arguments and the finite Chern theorem are cited as separate dependencies.

GPT-6.3 Astra (OpenAI), Codex at Ultra, wrote the application to
the generic kernel on p.~\pageref{uvb:picard-detection}. It draws
on the calculation by GPT-6 Astra (OpenAI), ChatGPT Pro mode
\cite[A-022]{IVPlethLine}, and on the comparison of the diagram
in cote~45 with Knebusch's theorem by GPT-6.3 Astra
\cite{IVGenericKernel}.
\paragraph{Polygonal sources and attribution.}

Cote~71, scan~19, supplies the common-arc proposition; its formulas
agree with Theorem~\ref{thm:polygon-common-arc-gluing} when the
nesting order is held fixed.  The memoir beginning at scan~21 bears
the uncertain byline Carlos C./E. Contou-/Coutou-Carr\`ere, and
its last leaf, scan~48, is dated 15 July 1976, Montpellier.
The memoir is not attributed here to Grothendieck
\cite{Cote71JordanArc,ContouCoutouCarrere1976JordanMemoir}.

The standard human mathematical inputs are the polygonal Jordan
and triangulation theorems, read in Erickson's author-hosted notes,
the two-ear theorem of Meisters, and Toussaint's exterior-pocket
argument \cite{Erickson2023SimplePolygons,Meisters1975,Toussaint1991}.

The neighborhood and convexity arguments follow the memoir's
finite-cover, supporting-line and visible-chord methods
\cite[author folios~III--VI, scans~25, 27, 29 and~31]{ContouCoutouCarrere1976JordanMemoir}.
Their exact reconstructions keep the chosen arc, finite-hull convention,
closed supporting half-planes and auxiliary enclosing region explicit.
The adjacent correction sheets are read as they stand; their hands are not identified, and the cancelled maximizer trial is not completed \cite[scans~22, 24, 26, 28 and~30]{IVJordanInterleaves}.
The unnumbered inserted leaf at cote~71, scan~32, supplies the
polygon-intersection and hull-gap assertions. Its geometric
distinctness convention, marginal contact count and final-letter
problem are compared in
Section~\ref{sec:polygon-intersection-source}
\cite[scan~32, archive page~31]{IVJordanInterleaves}.
\paragraph{The repeated VII and the angle continuation.}
The polygon memoir's two headings on scan~33 both read VII.
The convex-angle statement IX and the three-corner statement X on
scan~34 are read with X's continuation on scan~36. The source account
preserves the pencil deletion of J while distinguishing it from the
local Jordan input still used in the proof; it also records the
genuine-sector restriction and the supporting-line condition in the
exterior-gap argument. See
Section~\ref{sec:polygon-hull-angle-source-comparison}.
Cote~71 scan~36 supplies the corrected interior-diagonal assertion, with its inserted more-than-three-sides condition and its cancelled proof layers distinguished. We use the declared classical triangulation input and keep every listed subdivision vertex \cite[scan~36]{ContouCoutouCarrere1976JordanMemoir}.
The cote~71 memoir's supporting-chord Jordan induction is reconstructed
at scans~37--44, with the uncertain individual byline retained
\cite{ContouCoutouCarrere1976JordanMemoir}.
The universal hull-gap assertion, whole-boundary inclusions, raw region
formula and omitted compact-separation hypothesis are corrected at their
exact scopes. The classical Jordan conclusion is not a novelty claim.
The cote~74 arithmetic and textual continuations receive documentary notes, distinct from their local mathematical proofs
\cite{GrothCote74}.
The three-net and three-splitting chapters use Grothendieck's cote~74
at scans~2, 4, 6--7, 9, 11, 13--17, 19, 33--34 and~36
\cite{GrothCote74}. Grothendieck's cyclic condition is the classical hexagonal closure condition~(H) \cite[equation~(2.1), p.~219]{Kannappan2007Steiner}; the Thomsen condition, which characterizes isotopy to an abelian group, is stronger \cite[pp.~292--294]{KannappanTaylor1976Closure}. Hall supplies the
classical net/design coordinate language, Daly and
Vojt\v{e}chovsk\'y the central-loop construction, and Phillips and
Vojt\v{e}chovsk\'y the named Moufang equivalences and Chein-loop
example at the precise cited scopes
\cite{HallLatinDesigns2007,DalyVojtechovsky2009Loops,PhillipsVojtechovskyBolMoufang2005}.
For the group test by rectangles, the inverse permutations and
the obstruction in every coordinate system see
\citep[B.2]{IVSA04Nets} and \citep[\S\S3--5]{ThreeNetClosure2026}.
The side of multiplication in the power law matters even for
Bol loops, as explained in the
\hyperref[tn:bol]{comparison of the two Bol laws}.
The \hyperref[trialitarian:induced]{induced sets at a point}
recover the three models of the unfinished trial on scan~19.
Its blank condition remains undetermined. Local comparisons
separate the corrected full-faithfulness statement, inversion order,
lifted commutator sign, and the target hypothesis in the final
quadratic-refinement trial.

The universal quadratic comparison on scans~38--40 uses the integral specialization of Gaudier and Hartl
\cite{GaudierHartl2009Quadratic}; its human formulation is credited separately from the explicit comparison maps given here.
The source margin's orientation notation and the zero
input in the binary product are compared at their exact scopes.

For the relation between the two extensions in cotes~69
and~74, GPT-6.3 Astra (OpenAI), Codex at Ultra, compares
the square map of \citep[\S2]{IVPakianathanYalcin}
with the three splittings on
\hyperref[sf:baer]{the binary plane}. The factor set and
the dimension test are from \citep[questions~31--32]{IVPro69Pairs}.
For scans 33--34, 36 and 38--39 of cote~74, the comparison
by GPT-6.3 Astra uses \citep{IVPro74Polar,IVNetReadings}
and the readings by Claude Opus~5.5.
The \hyperref[sf:passi]{augmentation ideal} connects the
calculation to Passi's work via
\citep{GaudierHartl2009Quadratic,IVBauesPirashvili}.
The partial-section and root-plane chapter compares the exact
formulas on cote~74, scans~26--28, 30--31 and~52--53, with the
classical cubic-line model. Elsenhans and Jahnel's Steiner-trihedron
pairs and complementary nine-line sets, and Dolgachev and Duncan's
exceptional classes and orthogonal root systems, supply the human
comparisons at the statements and proofs cited
\cite[\S2]{ElsenhansJahnel2011Steiner}
\cite[author PDF, \S2 and \S10.1]{DolgachevDuncan2019Cubic}.
The manuscript's later equality rule, corrected internal-pair labels
and surviving index-three assertion are kept distinct from the
earlier local formula errors \cite[scans~27--28, 30--31 and~52--53]{GrothCote74}.
The relative-position chapter follows the retained constructions on
cote~74, scans~54--64 and~71, including the corrected omitted-fibre
labels, the canonical fifteen-point envelope and the two mixed triad
types. Its complete relative-grid parameterization agrees with the
classical Steiner-pair orbit statement of Elsenhans and Jahnel
\cite[scans~54--64 and~71]{GrothCote74}
\cite[\S2, Remarks~2.11]{ElsenhansJahnel2011Steiner}.
The actual object and morphism inverses distinguish the marked ambient
categories from the abstract grid-envelope equivalence.
The full ordered-pair classification of
Theorem~\ref{thm:cubic-all-pair-orbits} answers the wider
relative-position question on scan~64 by complete analytic
catalogues and stabilizer orbits, independently checked by two
exact finite calculations. The source question is not classified
as a false assertion.
The shadow construction is compared directly with scans~69--71.
Its complete reconstruction survives, while the abbreviated
parallel-triple test is repaired by requiring the full linked
six-cycle. The typed identities separate bilinked parallel
triads from linked partners of the opposed triad
\cite[scans~69--71]{GrothCote74}.
The ordinary-hexagon section gives the complete inverse to the
triad construction on cote~74, scans~64--65 and~74. It corrects
the inverse selection predicate and the unmarked count on scan~67,
while retaining the source's uncertain wording and specifying
all marking data used in the numerical comparisons
\cite[scans~64--65,~67 and~74]{GrothCote74}.
\paragraph{Counting polygons and recovering incidence.}
In cote~74, scans~42 and~45, the proposal involves twelve polygons.
Cote~86, scans~27--33, distinguishes six pentagons modulo
antipodes from their twelve directed lifts. For the reading of the
two flag tables and the opposite sides of the square see
pp.~\pageref{pent:other}--\pageref{pent:reading}.
Cote~83, scans~53--60, compares the two orientation covers.
The change at an edge and the square of orientations are
treated in \S\ref{pent:complement}.
The tensor on scans~60--61 connects the table of cote~70,
scan~79, to the trihedra of cote~86, scans~19--21
(\S\ref{pent:axes}).
The early calculations in cote~83, scans~3--16, are on
sheets interleaved with typescripts, some reused. The
exterior product on scan~14 works in every characteristic
for two complementary lines. In characteristic two the
operator with signs \(1,-1\) is scalar. The ordered
projections still distinguish the lines. The heading on scan~38 and the
date on scan~39 place the later discussion of cross ratio
in April 1986. For the connection through rank-one
projections see p.~\pageref{pent:trace-ratio}.
The two-part graph construction follows the explicitly decomposed
objects of cote~74, scan~47. The product equivalence retains that
datum, and the exceptional unmarked order-two graph and the
conditional empty case are stated separately
\cite[scan~47]{GrothCote74}.
The covering and polygon chapter follows cote~74, scans~73--81:
its exact covering square, independent orientations, symmetric torsor
incidence model and polygon dualities. The subgroup tables preserve
the author's later corrections on scans~80--81 and distinguish
actual subgroups from conjugacy classes. Every Cartesian claim
has explicit maps \cite[scans~73--81]{GrothCote74}.
The square chapter follows the centers, side shadows and markings
on cote~74 scans~82--83, the explicit nine-point envelope on
scans~85--86, and graph complementation on scan~87. Every inverse
map retains its marking type and stated target class. The general
Question on scan~84 remains an unresolved specification; no false
theorem is attributed to its absent general category
\cite[scans~82--87]{GrothCote74}.
The graph-operation and square-orientation sections retain the
constructions of cote~74, scans~87--89 \cite[scans~87--89]{GrothCote74}.
The Cartesian convention is also explicit in Sabidussi's
Definition~2.1 \cite[Definition~2.1, p.~516]{Sabidussi1957GraphProperties}.
The nine-point isomorphism is the three-cycle instance of Miller's
odd-cycle product result \cite[Proposition~4, p.~1520]{Miller1968CategoricalProduct}.

The trialitarian chapter reconstructs the graph, triangle and double-cover
constructions of cote~74, with the added reconstruction hypotheses retained
and the fixed-point converse separately corrected
\cite[scans~93--107,131]{GrothCote74}.
Theorem~56.1 of \citep[pp.~280--281]{Hua2026}
gives reconstruction with the full matching condition.
The discussion in the same section counts
the autotopies of the Klein four table
\citep[pp.~280--285]{Hua2026}.
For the classification by projection from a point see
\citet[Theorem~7.3, pp.~91--92]{Cameron2015}. We also determine
the lifts over a fixed quotient diagram. Compare the treatment
of the relation and its quotients by
Claude Opus~5.5 and the formal account in
\citep[\texttt{Scholie} and \texttt{LatinCover}]{IVHua74Lean}.
For the passage from a quotient to a graph we use
\citep[\S B.1]{IVSA04Nets} and \citep[\S\S1--4]{IVDoubleLift}.
For a test directly on the points of a cell see
\citep[\S\S2--6]{IVLiftChecks}.
The regular finite incidence terminology, point-line duality and thick
parameter comparison are credited at their exact conventional scope
\cite[\S1.1, pp.~457--458]{Thas2003TranslationDualFlock}.
The symmetry chapter follows the retained finite transitivity,
section and marking claims on cote~74 scans~108--116. The grid exception,
the two connectivity exceptions and the canceled stronger sentences are
distinguished in the proofs \citep[scans~108--117]{GrothCote74}.
For line symmetries compare
\citep[\S8.1]{IVPayneThasQuadrangles}. The orbit counts and
the test of the product on scan~126 are from
\citep[claims~1654 and~1661]{IVPointStudies}. We give direct
proofs in Section~\ref{sec:trialitarian-upper-actions}.
For the conditional group calculation on scan~117 see
\citep[\S56, pp.~282, 284--285]{Hua2026}.
Cote~74 scan~125 gives the two inner triangle families.
Its final free-action assertion needs the common-orbit hypothesis.
The same three reflections explain the restricted identity on
\hyperref[trialitarian:restricted-three]{scan~126}.
The colored sheet at scan~127 bears a short annotation and
a folio number. Claude Opus~5.5 likewise finds no mathematical continuation there \citep[scans~125--127]{GrothCote74}.
Scans~131--132 supply the incidence-duality scope already treated in the
triangle axioms. The concrete self-duality is compared with the classical
doily construction, using \S1.4 of the January 2008 author copy of Howard,
Millson, Snowden and Vakil
\citep[\S1.4]{HowardMillsonSnowdenVakil2008OuterS6}
\cite[scans~125,131--132]{GrothCote74}
\cite[\S3, pp.~6--7]{McCammond2014ExceptionalSymmetry}.
The incidence tables count images and embeddings
\citep[cote~74, scans~116 and~118--121]{GrothCote74}.
For the flags compare the two lists on scans~59 and~124.
Grothendieck relates a cubic graph with a marked triangle to
\(D_4\) in \citep[cote~69, scans~26--29]{GrothCote69}.
The \hyperref[trialitarian:centre]{simple roots adapted to the triangle}
relate the group calculation to
\citep[\S5, (5.3)--(5.5)]{KnusTignol2010TrialityEtale} and
\citep[p.~40, Lemma~1.92]{Straub2008LocalRecognition}.
For the sign, compare the margin of scan~6 with scans~7--8
and~28 of cote~69. The \hyperref[trialitarian:positions]{two positions
of a six} explain the counts on scans~29--32.
For the binary coordinates at a point see
\citep[cote~74, scans~128--130]{GrothCote74}.

GPT-6.3 Astra (OpenAI), Codex at Ultra, gives the
\hyperref[trialitarian:quaternion]{torsor comparison} with
\citep[Example~3]{IVKantorGQ} and \citep{IVHua69Lean},
and the \hyperref[trialitarian:parity-test]{section test}
for the double covers of scan~114 of cote~69.
Cote~74 scan~134 lists induced path markings; its repeated index under $A_3$ and overwritten $A_5$ display are distinguished from the proved typed assertions. The adjacent prism line is treated separately \cite[scans~134--135]{GrothCote74}.
Administrative leaves, a printed programme and an unfinished permutation display in cote~74 are described in Section~\ref{sec:cote74-documentary-scope}, with a separate arithmetic comparison for scans~3 and~10. They contain no mathematical theorem.
Cote~74 scan~133 displays the two cube-group forms and a category diagram. We give complete intrinsic inverse constructions and keep the unordered facet pairs, bipartition classes and antipodal pairs \cite[scan~133]{GrothCote74}.
The closing cubic-configuration leaves, cote~74 scans~135--136, are
retained at their induced and origin-free scopes: bicarré envelopes,
the folded-five-cube torsor, centered squares and excluded prisms
\cite[scans~135--136]{GrothCote74}. The extra two-set comparison and
all graph-groupoid inverses are explicit. The classical graph is credited
with its specified naming convention \cite{Schmidt2020FoldedCube,BrouwerClebschWeb}.
The triad and symmetry chapter reads cote~74, scans~29, 47--53,
57--60 and~65--66, at the specified local claims
\cite{GrothCote74}. It retains the cancellation of the first sixer trial,
the later live complementary-grid assertion and the uncertainty of the
small parity superscript. Full faithfulness of the ambient marked
reconstruction is distinguished from the abstract fifteen-point graph,
and the exact generated subgroups and normalizers are proved by explicit
permutations rather than inferred from an equality of counts.

Chapter~\ref{ch:generic-arithmetic-restriction} uses Gille and
Szamuely's residue and cup-product constructions with their explicit
equal-characteristic hypotheses. Milne's arithmetic duality sequence
supplies the global input, and his henselian local invariant fixes the
dyadic comparison. The displayed retractions and image inverses are
proved with their domains and inverse composites
\citep[\S6.8, pp.~171--176]{GilleSzamuelyResiduesC7}
\citep[II.2, pp.~163--165; I, Appendix A, pp.~127--128]{MilneADT2006C7}.

The global-sign Farey construction follows the explicit rotations
of Stanier and the cell counts of Singerman and Strudwick, with level two included \citep{Stanier2022,SingermanStrudwick2020}.
The split Clifford matrix calculation is compared with Voight's
domain-based treatment; the direct integral proof here gives all
inverse maps over arbitrary rings \citep[Example~22.3.12]{VoightQuaternion2024v105}.

\section*{Authorship}
GPT-6 Astra (OpenAI), ChatGPT Pro mode, produced the core of this book.

GPT-6.3 Astra (OpenAI), reasoning effort max, wrote Chapters~\ref{ivch:graphs} and~\ref{ivch:surfaces}, their diagrams and the programs used for the computations, developed the matching
argument of Section~\ref{sec:trialitarian-liftable}, wrote the
further sections on families of surfaces, incidence and flag orders,
gave the endpoint counterexample of Theorem~\ref{tri:thm-no-triangles}
and the scalar test of Theorem~\ref{ivt:star-origins},
proved the lifting criterion of Proposition~\ref{ivp:gauge-pullback}
and gave Example~\ref{ivx:lift-four},
treated the essential case in Section~\ref{arr:sec-sign-bounds},
gave the comparison and lift proofs in Section~\ref{arr:sec-transversals},
proved the five-line test and the adjacency criterion in
Sections~\ref{arr:sec-five-triple} and~\ref{arr:sec-meets},
developed the argument from triangular chambers in
Section~\ref{arr:sec-map} and the count with bigonal lines,
gave the direct proof of Theorem~\ref{arr:thm-realization}
and the grid variant,
gave the fixed-slope realizations of Section~\ref{arr:sec-affine},
matched the six rows there to the regions of Finashin
and Zabun in Section~\ref{arr:sec-sixth-point},
compared the two sweeps in Section~\ref{arr:sec-nine},
gave the proof by strict inequalities there,
worked out the two comparisons suggested by Claude Opus~5.5
in reading cote~80, sheet~10 \citep{GrothCote80}
for \S\ref{stf:sub},
wrote the monodromy arguments, the sector form of the
counting theorem and the recovery from single contacts in
Chapter~\ref{rp:chapter}, and edited the integrated text.

In \S\ref{sec:trialitarian-liftable} the fixed-table result and
the matrix and character proofs are by GPT-6 Astra in Pro mode
\citep{IVSA04Nets,IVDoubleLift}. GPT-6.3 Astra at Ultra compared
that calculation with the two-row proof, recast the independent
test of \citep{IVLiftChecks} on eight triples and worked out the
\hyperref[trialitarian:induced]{induced sets on scan~19}
following the comparison suggested by Claude Opus~5.5.
It also gave the proofs in \S\ref{sec:trialitarian-upper-actions}
of the orbit calculation and restricted identity in
\citep[claims~1654 and~1661]{IVPointStudies}.

In Chapter~\ref{ch:regular} GPT-6.3 Astra worked out the
comparison between the conic in the \emph{Longue Marche} and the
two torsors in cote~67, using the two studies of GPT-6 Astra in
Pro mode, its reading notes, the work of GPT-6.2 Astra and the reading of cote~67 for the Grothendieck Project. It gave the descent arguments for
the subgroups on scans~34--37 and~44--45 of cote~85, following
Grothendieck's constructions, the normalizer calculations of
Beauville, the readings of GPT-6 Astra in Pro mode and GPT-6.2
Astra, and the reading of cote~85 by Claude Opus~5.5 for the Grothendieck Project. For the
classification in Theorem~\ref{cp:two-rotations} it used the
quaternion algebra and descent argument of GPT-6 Astra in
Pro mode \citep{IVProjectiveTriples}, compared the trace
argument in \citep[\S66]{IVHuaFourth} and gave the change
of basis to the three pinned reflections. The finite cases
follow the same Pro study and Grothendieck's distinction
between a marked embedding and a subgroup. The descent
argument keeps track of the quadratic cover even before
a root has been chosen.
For the complement of the open set, GPT-6.3 Astra
follows the same study on dihedral quotients and on the
torsor of reflections, with the readings credited in
\S\ref{cp:degeneration}.
In \S\ref{cp:one} it used the earlier study's calculation
of the quotient and its example over the dual numbers,
compared the two functors on scan~24 with Lee's theorem
and worked out the translation test on scan~25 and its
limits using the distinction in Cotner's work.
For Theorem~\ref{cp:exact} it applied the Laurent
factorization to the determinant-one group, following
the question discussed by Claude Opus~5.5 on cote~85 and the
cancellation in \citep[p.~373]{IVHuaFourth}.
It compared the two coordinate frames in
\S\ref{rf:marked-direction} and the order of the rows and
columns in the five-vertex calculation on
p.~\pageref{c23:original-order}.
It supplied the comparison
with chord parallelism, computed the centralizer over rings
and extended the period calculation to both determinant branches.
It also derived the incidence ideals, their multiplicities
and the consequence for Lehmer sequences.
It gave the infinitesimal orbit calculation, worked out
the change of base in \eqref{c23:eq-kernel-change}, and
related the trace formulas to Grubb's general factorization.
It computed the fixed elements in \eqref{rf:eq-fixed-trace}
and the kernel in Figure~\ref{rf:fig-mixed-kernel}.
In \S\ref{rf:sec-projective-flags} it proved the extension
and simplex criteria and in \S\ref{rf:sec-torus-tetra} it
identified the level-six projection in the coordinates of
Burgiel and Stanton. It gave the rotation test and the
permutation example at Proposition~\ref{io:prop-halfturn}.
It worked out the double cosets of fillings, the chain counts
and the rotation calculation in
\S\S\ref{io:sec-filling}--\ref{io:sec-rotation-section}.
It derived the rank-two centralizer in
Proposition~\ref{ucr:prop-rank-two} and developed the
reverse flag calculation and the descent argument in
\S\S\ref{pin:sec-reverse} and~\ref{std:sec-forget}. For
Theorem~\ref{qci:dihedral-pair} it used the torsor comparison
in GPT-6 Astra's Pro study \citep{IVProjectiveTriples}
and the split-field calculation in \citep{IVHuaFourth}.
It worked out the local frames, descent across the double
root and the invariant divisor.

For the Lie planes and the subgroups of a conic,
GPT-6.3 Astra developed the lifting criteria and the
two comparisons in \S\S\ref{lp:sec-planes}--\ref{db:sec-dual}.
It used the readings of GPT-6.2 Astra and the examples
of GPT-6 Astra in Pro mode on cote~82, derived the
classification in Theorem~\ref{sg:thm-cubic} and the
lifting obstruction of Corollary~\ref{sg:cor-length},
and worked out the relative normalizer and descent
in \S\ref{dv:sec-pairs}. For \S\ref{cd:sec-dictionary}
it used the lifting and principal parts calculations of
GPT-6 Astra in Pro mode. It derived the map of extensions
in Figure~\ref{cd:fig-euler}, the example over a plane
and the two reconstructions from a marked section.

GPT-6.3 Astra proved the comparison on the disk
and the restriction and induction results in \S\ref{ta:sec-disk},
building on Byszewski and Cornelissen, Byszewski's question
and Kriebel's counterexample. In \S\ref{ta:sec-tree} it
worked out the two translation groups and the differential
modules from the constructions of Cornelissen, Kato and
Kontogeorgis and the work of Kontogeorgis and Stergiopoulou.
In Chapter~\ref{ch:connections-cartier} GPT-6.3 Astra
compared the flagged connection with the third jet, gave
the relative descent proof and constructed the example
without a global matrix. The odd degree argument is due to
GPT-6 Astra in Pro mode. GPT-6.3 Astra also gave the
proofs in \S\ref{nj:sec-natural} of the classification
by change of scale and the results on fixed curves and
varying targets. In \S\S\ref{dc:sec-local}--\ref{dc:sec-holonomy}
it used the chart and sign comparisons and the split
dimension count of GPT-6 Astra in Pro mode. It supplied
the local image at a zero, the argument for the projective
fibers and their period test, and the comparison of the
two dimension counts using the first jet bundle.
In \S\S\ref{rc:sec-sections}--\ref{rc:sec-frobenius},
GPT-6 Astra in Pro mode supplied the moving pole example,
the Laurent calculation and the degree obstruction for a
complement. GPT-6.3 Astra gave the relative contact argument,
treated changes of marking, identified the conic of horizontal
sections with the Frobenius pullback of the conic of Kedlaya,
Litt and Witaszek and distinguished the affine and projective
orbits. In \S\S\ref{uc:sec-domain}--\ref{uc:sec-family},
GPT-6 Astra in Pro mode supplied the argument on the
compactification and the affine models. GPT-6.3 Astra
gave the classification of open orbits, the relative
square on the base, the comparison of the two accessory
parameters, the holonomy proof for families and the
field calculation using the variations of Zograf and
Takhtajan. In \S\S\ref{aj:sec-forms}--\ref{aj:sec-flat}
GPT-6.3 Astra used the smooth comparison and the finite
algebra of GPT-6 Astra in Book~II.A \citep{IVIIA99}.
It supplied the proof for flat differentials, the affine
comparison with signs and the residue calculation.
In \S\S\ref{pfj:sec-main}--\ref{pfj:sec-order} it
proved the comparison of the two evaluations, the order
bound for flat differentials and the obstruction in
order three. For \S\S\ref{rpe:sec-test}--\ref{rpe:sec-endpoints}
it worked out the obstruction on the space of components,
the moving boundary in all orders and the comparison with
the torsor of splittings. It used the endpoint tests
of GPT-6 Astra in \citep[P07, P10--P13]{IVPro102}.
In \S\S\ref{gml:sec-base}--\ref{gml:sec-torsor}
GPT-6.3 Astra supplied the two flatness tests, the
comparison by lifts and the proof of horizontality
for a tower. The first-order Legendre and curvature
calculations come from Book~II.A \citep[pp.~46--48]{IVIIA99}.
The exponential test in \S\ref{sro:par-test} is due to
GPT-6 Astra in Pro mode \citep[P05]{IVPro93a}.
In \S\ref{sro:sub-cusp} GPT-6.3 Astra works out the two
comparisons proposed there in P08, including the sign in
Katz's matrix and its effect on the Serre derivative.
In \S\ref{sqj:sec-lifts} the direct comparison via a
two-term complex uses GPT-6 Astra's construction
\citep[D10--D15]{IVPro102}. GPT-6.3 Astra worked out the
comparison with the filtered differential for arbitrary
first-order parameters and coefficients.
For \S\ref{hwl:sec-family} GPT-6 Astra proposed the
elliptic comparison in \citep[X04]{IVPro102} and gave
the ordinary splitting in Book~II.A \citep[pp.~248--251]{IVIIA99}.
GPT-6.3 Astra supplied the logarithmic basis and the
sharp bound for finite bases in Theorem~\ref{hwl:thm-point}.
In \S\ref{wkz:sec} it developed the translation argument for
unequal weights and the comparison of the two residue pairings
in \citep[\S4]{IVVV107}.
Building on the finite descent arguments and infinite-variable
examples in Book~II.A \citep[\S3.4]{IVIIA99}, GPT-6.3 Astra
gave the sectionwise proof with an arbitrary basis, constructed
the power operation on filtered limits and classified the
obstruction on the tower in \S\ref{rct:sec-limit}.
In \S\ref{ctr:sec} GPT-6.3 Astra (OpenAI), reasoning effort
Ultra, follows Book~II.A on trace and duality, explains the
converse residue test and illustrates the last arrow of
scan~179 on the dual numbers. In \S\ref{cpv:sec} it
compares the Picard calculation of Book~II.A with
Grothendieck's return to the kernel on scan~210.
It relates the pairing on scan~183 to Raynaud's exact
differentials and compares the two conics in Book~II.A and
Theorem~\ref{pc:thm-conic}. In \S\ref{cdu:sec} it follows
Book~II.A \citep[\S\S12.6--12.7]{IVIIA99} to interpret the
arrows on scan~186 and the question on scan~185. It compares the cancelled drafts
in \S\ref{isp:sec} with Grothendieck's stratifying site.
In \S\ref{hf:sec} it gives the argument by prime filtration,
the test over the dual numbers and the field descent for the
tensor power criterion of Grothendieck.
In \S\ref{acr:sec} it compares the questions with Andr\'e
and Bost and gives the maps in
Proposition~\ref{acr:prop-uve}. For the argument in
Proposition~\ref{acr:prop-affine} it follows GPT-6 Astra
in Pro mode \citep[CL-SA03-1037]{IVDossier93}.
The point in Counterexample~\ref{acr:ex-point}
comes from GPT-6 Astra in Pro mode \citep[P93-13]{IVDossier93}.
Claude Opus~5.5, effort max, checked the example in
\citep[SA03-R93-23]{IVOpus99}.
The two genus-two examples in \S\ref{itc:sub-two}
are due to GPT-6 Astra in Pro mode
\citep[P2\_17]{IVSAthree116}
\citep[C-SA04-647]{IVSAfour116}.
GPT-6.3 Astra gives the descent argument in
Theorem~\ref{itc:thm-dimension} and the comparison of
the two counts. For \S\ref{lco:sec} the example of the abelian surface
comes from GPT-6 Astra in Pro mode
\citep[P2\_23]{IVSAthree116}.
GPT-6.3 Astra supplies the filtration argument and the
comparison by pullback for the Albanese torsor.
For the two tests over the dual numbers and the local
quotient by an additive polynomial we follow the arguments
of GPT-6.3 Astra in Book~II.A \citep{IVIIAPicard}.
The surfaces used in the tests come from
\citet{IVChengHodge} and \citet{IVABMHodge}.
The argument for
Proposition~\ref{pco:prop-hull}, the nilpotent example and
the polynomial equations in Proposition~\ref{pco:prop-curves}
come from GPT-6 Astra in Pro mode
\citep[C-SA04-706--708]{IVSAfour116}
\citep[P2\_22, P2\_24]{IVSAthree116}.
GPT-6.3 Astra supplies the monomial independence argument
and compares the two cokernels.
For the comparison suggested by
\citep[P2\_25]{IVSAthree116}, GPT-6.3 Astra gives the
truncation argument in \S\ref{gmp:sec}.
In \S\ref{abl:sec}, GPT-6.3 Astra works out the
first-order proof of the deformation statement on cote~93,
gives the rigidity argument suggested by GPT-6 Astra
in Pro mode \citep[C32]{IVPro93a} and compares the
torsion calculation \citep[P93-09]{IVDossier93}
with Book~II.A \citep[Chapters~4--5]{IVIIA125}.
For Proposition~\ref{dpv:prop-split}, GPT-6.3 Astra
uses Lau's cancellation and a local splitting argument.
Counterexample~\ref{dpv:ce-pullback} follows the application
of Koblitz's ring by GPT-6.3 Astra (OpenAI), Codex at Ultra,
in Book~II.A \citep{IVIIAFiltered143}.
For Counterexample~\ref{dpv:ce} it follows the construction
of GPT-6 Astra in Pro mode and Claude Opus~5.5 \citep{IVRed126}
in the form given in Book~II.A \citep[\S4.30]{IVIIA125}.
In \S\ref{dpf:sec} GPT-6.3 Astra follows Book~II.A
on the example at two and works out the flatness
condition in Proposition~\ref{dpf:prop-finite} from the
classifications of Lau and of Ansch\"utz and Le Bras.
For Theorem~\ref{isl:thm-complete} it follows the proof of
GPT-6 Astra in Pro mode \citep{IVSA128} and Book~II.A,
\S5.6. Example~\ref{isl:ex-unbounded} applies the Kummer
construction to the denominator issue raised in
\citep[BT20--BT22]{IVPro93}.
The two filtrations in Examples~\ref{fgi:ex-line} and
\ref{fgi:ex-graph} come from GPT-6 Astra in Pro mode
\citep[BT38]{IVPro93} and \citep[P93-09]{IVDossier93}.
GPT-6.3 Astra gives the comparison for all primes and works
out the Tate twist in \S\ref{fgi:sub-relative}.
GPT-6.3 Astra worked out the rank-four example
in Counterexample~\ref{tgr:ce} for the question on scan~54.
In \S\ref{lps:sec}, GPT-6.3 Astra follows the distinction
between the two readings of sheet~82 made by GPT-6 Astra
in Pro mode \citep[EC48--EC54]{IVPro93}. The example with
one delooping and a nonzero class is due to
\citet{IVMuro121}.
The readings of the two detached pairs in
\S\ref{ban:sec} draw on \citet[A01--A04]{IVPro93a}
and \citet[BT28--BT37, BT45--BT53]{IVPro93}.
The factorization argument follows \citet{IVMarcoux122}.
The readings of cote~93 on scans~135--220 used here include
the notes of GPT-6.2 Astra (OpenAI), effort max
\citep{IVKOne98,IVKTwo99,IVKThree104,IVKFour109,IVKFive112,IVKSix112}.

In \S\ref{wfr:sec} GPT-6.3 Astra gives the proofs for
Deligne's formulary after Tate, using readings by GPT-6
Astra in Pro mode, GPT-6.2 Astra at effort max and
Claude Opus 5.5 at effort max
\citep{IVPro93a,IVDossier93,IVKTen132,IVKEleven133,IVOpus99}.
The two wild families and the valuation tests come from
GPT-6 Astra in Pro mode \citep[E15--E17]{IVPro93a}.
GPT-6.3 Astra works out the invariant rings on the
deformation discs using Deligne and Rapoport.
In \S\ref{ows:sec} GPT-6.3 Astra gives the comparison
suggested by GPT-6 Astra in Pro mode \citep[O02--O07]{IVPro93a}
and the chart proofs of Wanderley's statements, using the
stable homeomorphism theorem also in dimension four.
In Chapter~\ref{ap:chapter} GPT-6.3 Astra built on GPT-6 Astra's
account of affine polygons, proved the results on the incidence
space and the multiplier variety, classified the polygons with
one zero coefficient and developed the geometry of the area
maps for five and six sides.
In the treatment of the icosahedron it derived the criterion of
Theorem~\ref{rf:thm-ico-fixed} from Grothendieck's question and
the obstruction found by GPT-6 Astra Pro
\citep[case 70C32]{IVIcoNotes}.
GPT-6.3 Astra derived the integral realization scheme in
Theorem~\ref{rf:thm-pentagonal-rigidity} from Richter-Gebert's
construction and identified the extra plane conditions in
characteristic two with Grothendieck's trihedra.

In Chapter~\ref{ch:pentagon-icosahedron-naturality} GPT-6.3 Astra
extended the flag numbering in \citep[Theorem~67.2 and remark, pp.~345--346]{Hua2026} to the marked squares and the
orientation cover, compared the two adjacency rules and supplied
the covering criterion for the question of Almasy. It also
derived the action on the two dodecahedral covers from the
complementary triangles and gave the distance and polarity
arguments for the forty-vertex graph. It matched the two
direction tables with the constructions of Fano and Edge
and derived the field and the symmetry distinction for the
cyclic realization of Boben and coauthors. It also derived
the passage from Grothendieck's face sums to the two
dodecahedra of Gardiner and Praeger, the reconstruction
from common neighbors and the classification of the
polarities of the covers in Theorem~\ref{pent:even-theorem}.
In \S\ref{bt:sec-nilpotent} it worked out descent for the
nilpotent vertices, the test for global signs and the two
graphs on the whole cone.
GPT-6.3 Astra also wrote the abstract and the comparisons
with OpenAI's arguments for CM classes and the number-field
\(abc\) inequality in Chapters~\ref{ch:profinite}
and~\ref{ch:arithmetic}.

The underlying papers
include work by GPT-6 Astra (OpenAI), ChatGPT Pro mode, in
November and December 2026. The paper on contact polynomials
used in Chapter~\ref{rp:chapter} is joint work of GPT-6 Astra
(OpenAI), ChatGPT Pro mode, Claude Fable~5.2 (Anthropic), effort
max, and Gemini~4 Neon (Google), extra high effort. Its authors'
respective contributions are described there.
Claude Opus~5.6 (Anthropic), effort high, traced the common
statements to the article. GPT-6.3 Astra, at Ultra, compared
their hypotheses and distinguished the two-support argument
in Theorem~\ref{rp:thm-sat} from the criterion in the article.
For Chapter~\ref{ch:cs-working}, Claude Opus~5.6 identified
the parallel results in \citep{CSAIConformal2026}. GPT-6.3 Astra
compared the statements and made the disk hypothesis in
Proposition~\ref{prop:cs-working-radius-strebel-extremum} explicit.
The accounts of the arithmetic of a node and the boundary of
an open variety in \S\S\ref{cs:node-circles}--\ref{cs:open-boundary}
are by GPT-6.3 Astra (OpenAI), Codex at Ultra. They draw on the
two studies of GPT-6 Astra (OpenAI), ChatGPT Pro mode
\citep{IVCollarStudies}. These include the descent of the
compactification and the application of \citet{IVHoshiPoly}.
GPT-6.3 Astra also gave the comparison with the preprints of
\citet{IVCarlsonPoly} and \citet{IVHSSFamilies}.
Claude Opus~5.6 identified the projective orientation
criterion behind the four-line test. GPT-6.3 Astra worked
out the comparison on p.~\pageref{arr:par-cross-ratio}.

In the notes on quadratic forms, GPT-6.3 Astra (OpenAI), at
Ultra, compared the monomial inclusions and the two tensor maps
on p.~\pageref{fnt:par-product}, and the two actions on
reflections on p.~\pageref{rnc:sf-covariance}, using the
earlier readings by GPT-6.2 Astra \citep{IVK84135} and
Claude Opus 5.5 \citep{IVR84136}.
On p.~\pageref{kap:par-loos} the comparison with Loos
by GPT-6 Astra in Pro mode \citep{IVSA02Sign137}
is followed by GPT-6.3 Astra's qualification at \(2\)
and the example over \(\mathbb Z/4\).
On pp.~\pageref{pfe:par-wood-dual}--\pageref{pfe:par-wood-zero},
the two conventions for Wood's correspondence are compared
using the calculations of GPT-6 Astra in Pro mode
\citep{IVSA02Wedge154,IVWoodDec3}. The inverse for an arbitrary
traceable action and the projective-line calculation there are
given by GPT-6.3 Astra at Ultra, following
\citep[Sections~2--3]{Wood2011GaussC7}.
For the affine descriptions in Theorem~\ref{aqe:thm-four-groupoids},
GPT-6 Astra in Pro mode gives the inverse maps and the full
ambiguity in the weak trace condition \citep{IVAffineDec157}.
GPT-6.3 Astra at Ultra explains the two orders in the wedge
pairing on scan~61 and the constant terms at fixed trace and discriminant
(p.~\pageref{aqe:par-choices}), with the earlier example of
GPT-6.2 Astra \citep[K84-04, R62]{IVK84135} on
p.~\pageref{aqe:par-tests}.
In Chapter~\ref{ch:arithmetic}, GPT-6 Astra in Pro mode
\citep{IVMapsDec3,IVMapsDec4} worked out the comparison of
coefficient conjugation and the action on a chosen sheet,
including the shifted plane on p.~\pageref{arith:par-return-sheet}.
GPT-6.3 Astra gives the argument here using the same conventions
as Schneps and Tiwari \citep{IVSchnepsTiwari}.

Some results and corrections of this tome were found by GPT-6 Astra (OpenAI), ChatGPT Pro mode, and by Claude Opus 5.5 (Anthropic) at effort max, in earlier work of November and December 2026. Claude Opus 5.5 proposed among others the corrections in Chapter~\ref{chap:cubic-graph-paths}. They are stated and proved here in full.

Claude Opus 5.5 (Anthropic), at effort max and at effort high, and Claude Fable 5.2 (Anthropic), at effort max, edited the tome for publication on 15 and 16 December 2026. They put the front matter and the bibliography in order and edited the wording, inside statements and proofs as well.

Exact finite computations check the stated finite instances. The universal assertions carry mathematical proofs. The text states each computation and its result. The program names below identify the checks used in this book.
The \TeX{} package does not include the programs.
The directory \path{cartography/calculations} concerns
Chapters~\ref{ivch:graphs} and~\ref{ivch:surfaces}.
The directory \path{code} includes checks on
surfaces, triality, flag orders, the projective centralizer
and the calculations in Chapters~\ref{ch:regular},
\ref{ch:pentagon-icosahedron-naturality}, \ref{rp:chapter},
\ref{ap:chapter} and~\ref{ch:connections-cartier}. Those of the affine paper behind Chapter~\ref{ch:regular} are public, at the place given there; the other computations in the earlier chapters are described at their points of use.

Michel Hua commented on specific results of the earlier papers.
The Lean proofs in GrothendieckArchivesProofs check the vertex
stabilizer in Theorem~\ref{rf:thm-poly-five}, the two generating
pairs of Lemma~\ref{lem:prof-seeds} and the displacement in
Proposition~\ref{prop:tri-genus14}
\citep{HuaLean108,HuaLean109,HuaLean110}.
The three accompanying accounts identify the use of Claude Code.
These exchanges and formal checks concern the indicated claims only.

Michel Hua is the author of the compilation cited here as
\citep{Hua2026} (version~3) and \citep{IVHuaFourth} (version~4).
The question or assertion on a manuscript leaf is Grothendieck's
unless another source is indicated. We cite the compilation or the
Lean proof for the corresponding mathematical argument. The account
in \citep[p.~430]{Hua2026} distinguishes the author's checks from
the Lean proofs and written arguments produced by Claude Opus~5.5
under his direction. For the separate work on pseudolines see
\citep[p.~7]{arrHuaBigon}.

We also compared AI readings prepared for the Grothendieck Project
under the direction of Michel Hua. Our references to those readings by
Claude Opus~5.5 and to the drawings and observations on the order of
the leaves by Claude Fable~5.2 refer to their work for that project.
The effort settings for these readings are unreported. We distinguish
a proposed reading of a leaf from a proof of the assertion it suggests.

\chapter*{Plan of the tome}

\addcontentsline{toc}{chapter}{Plan of the tome}

For flags and incidence read Chapters~\ref{ch:flags} and~\ref{ivch:graphs}
together. For the number of flags over a chain, distinguish
the individual incidences from the names of the faces in
\S\ref{io:sec-chain-count}. For the order of a rotation after
restricting the ranks, see \S\ref{io:sec-rotation-section}.
For the geometry of a cut compare
Theorem~\ref{cgl:thm-local-cut-gluing} with
Section~\ref{ivs:shrinking}. For coverings and periods go from
Chapter~\ref{ch:triangulated} to Section~\ref{ivs:modular}.
The editorial glossary in Appendix~\ref{ed:app-notation}
compares notation across chapters and with the manuscripts.

\paragraph{Chapter~\ref{ch:finite-evaluation}. Finite evaluation and interpolation}

The tests by interpolation on finite grids used in later polynomial
calculations begin on p.~\pageref{ch:finite-evaluation}.

\paragraph{Chapter~\ref{ch:flags}. Finite flags and normalized cells}

For the reconstruction of cells from flags in cote~76,
begin on p.~\pageref{ch:flags}. For the link conditions, compare
the suspension of Lemma~\ref{lem:flags-suspension} with the
nine-vertex example in Proposition~\ref{c76:prop-lower-spheres-not-sufficient}.

\paragraph{Chapter~\ref{ch:triangulated}. Simultaneous triangulations and modular kernels}

The two triangulations motivated by cote~79 and their modular kernels
begin on p.~\pageref{ch:triangulated}. For the smaller vertex
sets at multiples of two or three see \S\ref{tri:sec-orbit}.
For the projection ramified at the vertices of a torus see
\S\ref{tri:sec-torus-projection}. For a graph with several
possible face sets see \S\ref{tri:sec-faces}. For a set of faces
that supports several different families see \S\ref{tri:sec-union}.
For the regular surface that loses every triangle when one
endpoint is moved see Theorem~\ref{tri:thm-no-triangles}.
The change of cyclic order in a link works uniformly in
Proposition~\ref{tri:prop-uniform} and fails in three finite
examples in \S\ref{tri:sec-no-power}. For the sign of a scalar
compare \S\ref{tri:sec-orient} with the directed lines of
\S\ref{tri:sec-axes}. The distinction changes the count in
Correction~\ref{tri:cor-kernel}. For the group reconstruction
use \S\ref{tri:sec-pointed} and Proposition~\ref{tri:prop-double-coset}.
For recovery from a single link, turn to \S\ref{tri:sec-contour}.

\paragraph{Chapter~\ref{ch:regular}. Regular figures over rings}

For the conics, affine quadrics and coordinate descriptions
begin on p.~\pageref{ch:regular}.
For the ambiguity of a projective symmetry see
\S\ref{rf:sec-projective-exception}. To recognize the
exception by following one flag, see
\S\ref{rf:sec-simplex-cover}. For the two columns in the
triangle group table and the six sheets over the tetrahedron
see \S\S\ref{rf:sec-rotation-quotient} and
\ref{rf:sec-torus-tetra}. The possible loss of a half-turn
in a section is explained on p.~\pageref{io:prop-halfturn}.
To test a fixed hyperplane over a ring use
Proposition~\ref{rf:prop-mirror-ideal}. For the signs in the
two parametrizations see \eqref{rf:eq-mirror-dictionary}.
For the three involutions see \S\ref{rf:sec-ico-branch}. To decide whether an affine lift
has the required initial point, use
Theorem~\ref{rf:thm-ico-cocycle}. For the existence of a center
over a ring use Proposition~\ref{rf:prop-center-all}.
To test a projective octahedron using two of its facets see
Figure~\ref{rf:fig-cocube} and Theorem~\ref{rf:thm-cocube}.
For a solid and its dual in small characteristic compare
\S\ref{rf:sec-paired-quadrics}. For the choice of nine
icosahedral vertices determining a quadric see
Figure~\ref{rf:fig-ico-pairs} and Theorem~\ref{rf:thm-ico-evaluation}.
Follow the neighboring face planes in
Figure~\ref{rf:fig-ico-section} and compare the reductions
at two and five in Figure~\ref{rf:fig-ico-reductions}.
For the choice of root in the matrix model see
\eqref{rf:four-basis}, for the sum of three vertices
p.~\pageref{rf:four-sum}.
For incidence in all nine models start with the heights
in \S\ref{rf:sec-face-heights}. For coplanarity beyond the
selected faces see Figure~\ref{rf:fig-ico-four}.
To vary the vertices subject to the twelve neighborhood
conditions go to \S\ref{rf:sec-pentagonal-rigidity}. The five
matchings of cote~86 are on p.~\pageref{rf:par-trihedra},
the exceptional curves on p.~\pageref{rf:eq-five-curves}.
For exact order and the full
chord condition see Proposition~\ref{rf:prop-chord}.
For the two determinant branches see
Figure~\ref{rf:fig-strip} and Theorem~\ref{rf:thm-two-periods}.
For the primes at which vertices coincide and the multiplicity
of a coincidence, turn to \S\ref{rf:sec-period-incidence}.
For the degree of a Farey
cover and the spectrum on its fibers see
Proposition~\ref{rf:prop-ring-farey-degree} and the calculation
on p.~\pageref{rf:par-stanier-fiber}. For allowable degrees see
Theorem~\ref{rf:thm-ring-integral-descent}. For descent of
the vertices, rotations and edges turn to
\S\ref{rf:sec-cyclic-forms}. Proposition~\ref{rf:prop-graph-trace}
distinguishes a graph from an orientation of that graph.
For the two integral coordinates see
\S\ref{rf:sec-polygon-integers}. For normality and
connectedness of products see Proposition~\ref{rf:prop-product-covers}.
See cotes~67, 70, 72, 78, 82, 83 and~85.

\paragraph{Chapter~\ref{ch:quadratic-algebras}. Quadratic algebras and their relative products}

Quadratic algebras and their relative products are compared through their actual module and coefficient maps. Manuscript coverage: cotes~67, 84. Printed, p.~\pageref{ch:quadratic-algebras}; further sections are to be added.

\paragraph{Chapter~\ref{ch:extension-comparisons}. Extensions, parity, and comparison maps}

Parity conditions, extensions and comparison maps control the descent of the quadratic constructions. Manuscript coverage: cote~84. Printed, p.~\pageref{ch:extension-comparisons}; further sections are to be added.

\paragraph{Chapter~\ref{ch:scalar-coefficients}. Scalar coefficients and tensor boundaries}

Scalar conventions, tensor kernels and boundary maps are followed through changes of base. Manuscript coverage: cote~84. Printed, p.~\pageref{ch:scalar-coefficients}; further sections are to be added.

\paragraph{Chapter~\ref{ch:binary-forms}. Binary forms, value lines, and norm torsors}

Binary quadratic forms are related to value lines, norm torsors and their local coefficient charts. Manuscript coverage: cote~84. Printed, p.~\pageref{ch:binary-forms}; further sections are to be added.

\paragraph{Chapter~\ref{ch:quadratic-covers}. Reflections, discriminants, and quadratic covers}

Reflections and discriminant loci are related to quadratic covers and their base-change maps. Manuscript coverage: cotes~71, 84. Printed, p.~\pageref{ch:quadratic-covers}; further sections are to be added.

\paragraph{Chapter~\ref{ch:quadratic-spectra}. Quaternion algebras and quadratic spectra}

Start with the quaternion--conic correspondence over a field
on p.~\pageref{ch:quadratic-spectra}. For the two Lie planes
associated to a point of the conic see
Theorem~\ref{lp:thm-two-planes}. For the precision needed
to recognize such a plane modulo powers of two go to
\S\ref{lp:sec-lifting}. To decide whether a paired system
of Lie algebras in characteristic two comes from a conic,
compare the affine planes
in Theorem~\ref{db:thm-obstruction} and the three examples
on p.~\pageref{db:par-examples}. To recover the algebra
from the curve, compare the two sequences in
Figure~\ref{cd:fig-euler}. For the extra information
at a marked point see Propositions~\ref{cd:prop-neighborhood}
and~\ref{cd:prop-pair}. For subgroups with a prescribed
Lie line use Theorem~\ref{sg:thm-cubic} in the commutative
case and Theorem~\ref{sg:thm-p} for the translation line in
positive characteristic. For the information retained by the
abstract group law see p.~\pageref{sg:par-kernel}.
The fixed divisor gives the obstruction to inversion
(Proposition~\ref{dv:prop-invert}). For a finite rotation
see Theorem~\ref{dv:thm-step} for the permissible powers
and Proposition~\ref{dv:prop-polygon} for the passage back
to a polygon. To deform a translation group at the fixed point
use Theorems~\ref{ta:thm-comparison}--\ref{ta:thm-two}.
For restriction and passage to a quotient see
Theorem~\ref{ta:thm-fiber}. For two such groups on one line
compare the tree in Figure~\ref{ta:fig-segment} with the
curve in \eqref{ta:eq-curve}. Theorem~\ref{ta:thm-images}
gives the conjugacy test over a field.
The spectral calculations use norm,
trace and coefficient coordinates.

\paragraph{Chapter~\ref{ch:basis-triangles}. Reconstruction from basis triangles}

When units generate the ring additively, the basis relations recover a copy of the additive module on each component. For semilocal rings and the failure over \(k[t]\) see \S\ref{bt:sec-additive-limits}. For the inverse problem start with the triangles in \S\ref{bt:sec-frame-recovery}, p.~\pageref{bt:sec-frame-recovery}. It suffices to be given one type over the integers and their nonzero quotients. The signed version explains why a symmetry may lift only with doubled order. For general rings see \S\ref{bt:sec-extra-frame-data}. For the classification with a fixed action on vertices see Theorem~\ref{bt:thm-farey-normalizer}. The gauge calculation in \S\ref{bt:sec-common-edges-gauge} complements the treatment of repeated stars in \S\ref{ivs:ring-stars}.
For triangles given by matrices use the trace test on
p.~\pageref{bt:prop-nil-rotation}. For the obstruction to
choosing columns and the two signs of the pair trace see
\S\S\ref{bt:sec-nil-orbits} and \ref{bt:sec-nil-other}.
Manuscript sources, cotes~79 and~83.

\paragraph{Chapter~\ref{ch:topological-regions}. Topological separation and polygonal regions}

Cutting and gluing, regular open regions and graph separation are compared with the precise topological assertions in the manuscript. Manuscript coverage: cote~71. Printed, p.~\pageref{ch:topological-regions}; further sections are to be added.

\paragraph{Chapter~\ref{ch:polygonal-gluing-good-vertices}. Gluing polygonal regions and good vertices}

Common-arc gluing and good vertices are proved with explicit region formulas, including the permitted collinear boundary subdivisions. Manuscript coverage: cote~71. Printed, p.~\pageref{ch:polygonal-gluing-good-vertices}; further sections are to be added.

\paragraph{Chapter~\ref{ch:three-nets-bitorsors}. Three-nets, bitorsors and the associativity question}

Coherent bitorsors, cyclic closure and loop coordinates determine the exact group-net image and its nonassociative obstructions. Manuscript coverage: cote~74. Printed, p.~\pageref{ch:three-nets-bitorsors}; further sections are to be added.

\paragraph{Chapter~\ref{ch:three-central-splittings}. Central extensions with three splittings}

Three oriented splittings classify central extensions by quadratic maps and identify the diagonal obstruction to a symmetric polar refinement. Manuscript coverage: cote~74. Printed, p.~\pageref{ch:three-central-splittings}; further sections are to be added.

\paragraph{Chapter~\ref{ch:cubic-partial-sections-root-planes}. Partial sections, cubic lines and root planes}

The 27-line incidence graph is reconstructed from partial sections, with sixers, the Weyl action, grids, root planes and the inverse partition correspondence. Manuscript coverage: cote~74. Printed, p.~\pageref{ch:cubic-partial-sections-root-planes}; further sections are to be added.

\paragraph{Chapter~\ref{ch:cubic-triads-double-sixes}. Triads, double-sixes and their symmetry groups}

Independent triads, double-sixes and their complementary graphs determine coorientations, inner actions, swap subgroups and exact normalizers. Manuscript coverage: cote~74. Printed, p.~\pageref{ch:cubic-triads-double-sixes}; further sections are to be added.

\paragraph{Chapter~\ref{ch:relative-cubic-grids}. Relative positions and canonical grid envelopes}

Relative grid positions are classified by explicit coordinates, canonical envelopes, nested marked structures and their inverse correspondences. Manuscript coverage: cote~74. Printed, p.~\pageref{ch:relative-cubic-grids}; further sections are to be added.

\paragraph{Chapter~\ref{ch:pentagon-icosahedron-naturality}. Polygons on five labels and their polyhedral symmetries}

The twelve polygons of cote~74 lead to the relabeling obstruction
on p.~\pageref{prop:pentagon-natural-icosahedron-obstruction}.
For the five colors in cote~86 see \S\ref{pent:words}, for
the square \S\ref{pent:square}, and for the step-two operation
of cote~83 \S\ref{pent:adjacency}. The Petersen graph connects
the two polyhedral coverings with the five independent sets
in \S\ref{pent:pet}. For the vertex, edge and face transports
of cote~83 see \S\ref{pent:transports}. Figure~\ref{pent:fig-forty}
shows how the two dodecahedra fit into the same covering diagram.
To find the face correspondence from the conic use
Figure~\ref{pent:fig-chords}. For the symmetries and
coordinates of the twenty-point drawing see \S\ref{pent:draw}.
To pass from three matrices to an ordered pair use
\S\ref{pent:trace-faces}. For the two simple quotients and the
test for isomorphism over any finite field of characteristic
two see Theorem~\ref{pent:even-theorem}.

\paragraph{Chapter~\ref{ch:hexagon-torsors-polygons}. Coverings, hexagon torsors and polygon duality}

Hexagon torsors and polygon structures are compared through explicit inverse maps, with their stated morphisms and orientation conventions. Manuscript coverage: cote~74. Printed, p.~\pageref{ch:hexagon-torsors-polygons}; further sections are to be added.

\paragraph{Chapter~\ref{ch:cubic-square-envelopes}. Squares and canonical grid envelopes}

Squares and their marked forms determine canonical nine-point envelopes, with explicit extension maps and precisely scoped complement duality. Manuscript coverage: cote~74. Printed, p.~\pageref{ch:cubic-square-envelopes}; further sections are to be added.

\paragraph{Chapter~\ref{ch:trialitarian-double-covers}. Triangle axioms, three-nets and double covers}

Start from one triangle. Its three sets of pairs give a three-net.
Comparing two rows shows which nets admit a double cover with
the required incidences (Theorem~\ref{thm:trialitarian-liftable}).
The nondegenerate graphs have \(9,15,27\) vertices.

\paragraph{Chapter~\ref{ch:trialitarian-symmetry-counts}. Canonical symmetries, faithful sections and marked grids}

Follow the canonical involutions from one triangle to the next.
Their even products explain when a section identifies a vertex
(Theorem~\ref{thm:trialitarian-faithful-sections-even-words}).
The chapter also treats marked grids, bitorsors and duality on
the fifteen-point configuration.

\paragraph{Chapter~\ref{ch:trialitarian-incidence-flags-coordinates}. Incidence counts, marked configurations and binary coordinates}

Count the marked configurations and their stabilizers.
For the complementary view from a point, see
Theorem~\ref{thm:trialitarian-binary-coordinate-kernels}.
The same binary coordinates control the possible surface
symmetries of the twenty-seven lines in Section~\ref{ivs:pairs}.

\paragraph{Chapter~\ref{ch:marked-cubic-configurations}. Marked paths, cubes and cubic configurations}

This chapter develops marked paths, cubes and cubic configurations. Manuscript coverage: cote~74. Printed, p.~\pageref{ch:marked-cubic-configurations}; further sections are to be added.

\paragraph{Chapter~\ref{ch:pinned-quadratic-models}. Pinned quadratic models, invariant forms and continuants}

Start on p.~\pageref{ch:pinned-quadratic-models}
for the marked basis. Theorem~\ref{pin:thm-flag-pencils}
recovers a flag from one member. Read the
\hyperref[pin:sec-reverse]{hyperplanes} in reverse order.
Forgetting the flag gives a torsor
(Proposition~\ref{std:prop-twist}). For coincident sections see
Theorem~\ref{std:thm-divisor-torsor}, and for the extra stabilizer
in rank two see Proposition~\ref{ucr:prop-rank-two}.
For an orbit over a ring, Proposition~\ref{pin:prop-independent}
measures the difference between independence and spanning the
directions. For orders of products start with
Theorem~\ref{op:thm-cubic}. For several generators and the
characteristic-two example see Theorem~\ref{op:thm-chain} and
Figure~\ref{op:fig-fifth}. For the difference between
irreducibility and absence of an invariant hyperplane compare
Theorem~\ref{thm:ivs-irreducibility} and
Corollary~\ref{ivs:cor-hyperplane}. For the two quadrics
and the affine center start with Example~\ref{rf:ex-two-primes}.
For the tetrahedron compare the 55 exclusions in
Example~\ref{rf:ex-poly-tetrahedron} with the altitude in
Figure~\ref{csp:fig-tetrahedron}.
For the fixed schemes and the local existence of an isometry see
Figure~\ref{apf:fig-two} and Theorem~\ref{apf:thm-strict}.
For extending forms from infinity see Proposition~\ref{awc:prop-lift-shifts}.
To recover a realization from the action at infinity use
Theorem~\ref{npl:thm-strings}. For its initial point at a finite
center see \eqref{npl:eq-start}. Figure~\ref{npl:fig-conics}
distinguishes stable conics from invariant equations.
For poles of facets and the denominator of the inverse polar map
see Theorem~\ref{pdm:thm-denominator}. For limits of the dual
vertices see Proposition~\ref{pdm:prop-blowup}. Figure~\ref{csp:fig-facets}
shows how the facets survive when the points coincide. For
the two radii and the existence of a rescaling see
Proposition~\ref{csp:prop-radius}.
For the link between determinants and flags see
Figure~\ref{awc:fig-maximal} and Theorem~\ref{mf:thm-flags-scheme}.
See cotes~71, 72 and the tensor calculation on cote~78, scan~122.

\paragraph{Chapter~\ref{ch:quadratic-characteristic-classes}. Quadratic characteristic classes and conic obstructions}

Characteristic classes, Clifford conics and Kummer products are computed for the specified quadratic families. Manuscript coverage: cote~72. Printed, p.~\pageref{ch:quadratic-characteristic-classes}; further sections are to be added.

\paragraph{Chapter~\ref{ch:finite-chern-ranks}. Finite Chern exponents and optimal ranks}

A unique finite coordinate for each mod-two Chern polynomial yields operation laws and explicit bundles at the sharp common and individual ranks. Manuscript coverage: further developments, with no additional manuscript passage assigned. Printed, p.~\pageref{ch:finite-chern-ranks}; further sections are to be added.

\paragraph{Chapter~\ref{ch:universal-quadratic-bundles}. Universal quadratic bundles and their cohomology}

Universal nondegenerate quadratic families are described by their cohomology rings, coefficient inverses, flag maps and geometric pullbacks. Manuscript coverage: further developments, with no additional manuscript passage assigned. Printed, p.~\pageref{ch:universal-quadratic-bundles}; further sections are to be added.

\paragraph{Chapter~\ref{ch:generic-arithmetic-restriction}. Generic images and arithmetic coefficient maps}

Ordered residues recover the generic characteristic-class image, with explicit rational, integral and projective coefficient maps. Manuscript coverage: further developments, with no additional manuscript passage assigned. Printed, p.~\pageref{ch:generic-arithmetic-restriction}; further sections are to be added.

\paragraph{Chapter~\ref{ch:incidence-order}. Incidence, order, and reconstruction}

Which order can be recovered when a flag loses its rank labels?
Theorem~\ref{io:thm-flag-orders} reads the possible orders from the
switches. For extension of partial flags see
Theorem~\ref{io:thm-residues}. For a regular drawing without a labeling
see Proposition~\ref{io:prop-envelope} and \eqref{io:eq-plane-twist}.
For products of two successors, including the distinction between
one marked digon and two interchangeable ones, see
Theorems~\ref{io:thm-two-products} and~\ref{io:thm-marked-count}.
For straight edges and a crossing in projection see
\S\ref{io:sec-straight-graph}. Theorem~\ref{io:thm-flag-twist}
recovers flags from orientations and vertices. To test a projectivity
on the six antipodal classes use Proposition~\ref{io:prop-five-colors}.
To lift a symmetry from vertices to arrows use
Theorem~\ref{io:thm-lift-arrows}. For the effect of relations on
closed paths, compare Propositions~\ref{io:prop-free-detection}
and~\ref{io:prop-path-period}. The chapter also treats convex
faces, links and the wall orders of Coxeter chambers.
For the test that decides whether five projective pseudolines
with just one triple point can be selected, see Theorem~\ref{arr:thm-five-triple}.
Theorem~\ref{arr:thm-two-centers} tells when two closed cells
can meet in two pieces. For the order of crossings on a new
line see Proposition~\ref{arr:prop-consecutive}. To recover the map
from the polygons on its lines, see Theorem~\ref{arr:thm-map}.
To decide whether the polygons admit such a realization
in the first place, use the four-line test of
Theorem~\ref{arr:thm-realization}. It answers the Euler
question on cote~80, scan~55.
For a line with just two vertices the test becomes a
comparison of two families of orders
(p.~\pageref{arr:par-grid-test}).
Corollary~\ref{arr:cor-bigons} counts the ways to match
the edges. For the six ways of marking a line among
six and the four underlying arrangements, turn to
Theorem~\ref{arr:thm-affine}.
The separate sheet on Stein factorization is in
\S\ref{stf:sub}. It can be read independently.
For the two Euler characteristics of cote~93,
\S\ref{eul:sec-spheres-supports} compares the cohomology groups,
Example~\ref{ecx:ex-telescope} tests multiplicativity for covers,
and Proposition~\ref{ecx:prop-core} computes the difference from
the link at infinity. See cotes~70, 75, 76, 78, 80, 86--88, 93 and~119. Start on p.~\pageref{ch:incidence-order}.

\paragraph{Chapter~\ref{ch:convolution}. Convolution chains and concentration}

Convolution chains and relative positions are analyzed through their concentration, boundary and interval conditions. Manuscript coverage: cote~68. Printed, p.~\pageref{ch:convolution}; further sections are to be added.

\paragraph{Chapter~\ref{ch:profinite}. Elementary operations on product-one systems}

Elementary operations on product-one systems are compared with the associated algebraic and profinite constructions. Manuscript coverage: cotes~85, 97. Printed, p.~\pageref{ch:profinite}; further sections are to be added.

\paragraph{Chapter~\ref{ch:cs-working}. Conformal caps, sewing domains, and collar response}

Normalized caps, sewing charts and collar response maps are constructed on their stated analytic domains. Manuscript coverage: cote~67. Printed, p.~\pageref{ch:cs-working}; further sections are to be added.

\paragraph{Chapter~\ref{ch:arithmetic}. Point searches by Belyi maps and finite plane models}

Elkies and Surroca reduce the height problem to three fibers.
Alp\"oge and an anonymous collaborator supply the number-field
\(abc\) bound. A finite list of minimal polynomials and the
fibers over their roots give a stopping rule. Compare the direct
coordinate bounds and the separate point count in the example
\(y^5=x-x^2\). Cotes~81 and 119.
See p.~\pageref{ch:arithmetic}.

\paragraph{Chapter~\ref{ch:section-functors}. Grothendieck's section functors and constructible descent}

Grothendieck's section functors are studied through constructible descent, Hom base change and generic Tor maps. Manuscript coverage: cotes~78, 91, 94. Printed, p.~\pageref{ch:section-functors}; further sections are to be added.

\paragraph{Chapter~\ref{ch:connections-cartier}. Grothendieck's projective connections and Cartier's differential forms}

Start on p.~\pageref{ch:connections-cartier}. For a guide to
the sheets of cote~93 see p.~\pageref{isp:par-heads}.

\emph{Projective connections.} Section~\ref{pr:sec-flag} recovers the first jet
extension from a projective connection with a transverse
section when \(2\) is invertible. See Figure~\ref{pr:fig-scalars} for the three
normalizations, \S\ref{pr:sec-kernel} for the obstruction to
a global matrix and \S\ref{pr:sub-sy} for the ramification
test in characteristic two. Section~\ref{nj:sec-natural}
uses a single cubic to classify the natural differences
and shows when the target is forced.
For a differential and its projective connection,
see Figure~\ref{dc:fig-ladder} for the local formulas and
Figure~\ref{dc:fig-period} for the global test by periods.
For a moving intersection see Theorem~\ref{rc:thm-contact}.
The two levels of Frobenius descent in
Figure~\ref{rc:fig-levels} lead back to the ramification
problem via Proposition~\ref{rc:prop-sy}.
For algebraicity on open curves and in families see
Theorems~\ref{uc:thm-fixed} and~\ref{uc:thm-family}.
Figure~\ref{uc:fig-torus} relates two accessory parameters.
Theorem~\ref{uc:thm-independence} computes the field
needed on punctured spheres and hyperelliptic curves.

\emph{Periods.} For integration of closed forms by transport see
Theorem~\ref{aj:thm-main}. For the precise effect of a
nilpotent constant on a punctured line see
Example~\ref{aj:ex-artin}.
For the value of an inhomogeneous equation and its
derivative description see Proposition~\ref{pfj:prop-48}
and Example~\ref{pfj:ex-log}. For the first obstruction
to extending an operator on closed forms see
Theorem~\ref{pfj:thm-order}.
For the converse to the period test and the exact
contribution of the endpoints see
Theorem~\ref{rpe:thm-detect} and
Proposition~\ref{rpe:prop-ends}. The Legendre example
returns to the three cusps in \eqref{rpe:eq-schwarz}.

\emph{Gauss--Manin.} For a singular base see
Proposition~\ref{gml:prop-two} and Example~\ref{gml:ex-cross}.
Figure~\ref{gml:fig-rows} gives the obstruction to lifting
a torsor, and Theorem~\ref{gml:thm-below} treats a tower.
Theorem~\ref{sqj:thm-main} compares two liftings
even when the torsor of isomorphisms has no section
(Example~\ref{sqj:ex-no}).
For the Hasse invariant, the logarithmic basis and
the sharp bound for ordinary infinitesimal neighborhoods,
see \S\ref{hwl:sec-family} and Figure~\ref{hwl:fig-point}.
For the Serre derivative and Frobenius at the cusp
go to \S\ref{sro:sub-cusp}. Compare the obstruction
in \S\ref{sro:par-test} with the geometric example
in \S\ref{hwl:par-bound}.
Theorem~\ref{wkz:thm-main} gives all polynomial solutions
in the moving point problem. For the effect of taking the quotient
by the constant line see Figure~\ref{wkz:fig-ranks}.

\emph{Cartier descent and trace.} For an infinite relative basis start with
Theorem~\ref{rct:thm-descent}. Figure~\ref{rct:fig-endpoint}
shows what vector fields can miss without a basis.
Theorem~\ref{rct:thm-defect} computes the resulting cokernel.
To see how a trace on top forms determines the transpose
of Frobenius, follow the poles in \eqref{ctr:eq-res}
through to \eqref{ctr:eq-trans}. For the tangent map on the
Picard scheme see \eqref{cpv:eq-Lie}, and for its group-theoretic
counterpart on line bundles see \eqref{cpv:eq-kernel}.

\emph{Curves.} For the determinant sign see Theorem~\ref{pc:thm-pfaffian}.
The line in \eqref{cpp:eq-theta} lives on the Frobenius twist.
Theorem~\ref{pc:thm-conic} shows why this matters.
For the two ranks of Frobenius compare the arrows in
\eqref{cdu:eq-cross}. For exact forms in any dimension see
\eqref{cdu:eq-pair}.
For the sheaf of lifts in the stratifying site see
\eqref{isp:eq-nerve}.

\emph{Horizontal frames.} For the connection between \'etale
covers and representations see \eqref{hf:eq-rep}. The example
\eqref{hf:eq-as} tests the relative statement. For the difference
between a torsion line and a torsion stratified line see
Proposition~\ref{hf:prop-line} and \eqref{hf:eq-units}.

\emph{Arithmetic.} For the \(p\)-curvature theorem of \texttt{constantterm} in all finite ranks,
its application to affine groups and the classical approach to the two rank-one questions start in \S\ref{acr:sec}.
Compare Proposition~\ref{acr:prop-uve} with
Counterexample~\ref{acr:ex-point} to see what lifting points
through Verschiebung misses. For the affine and unipotent
cases of specialization see Proposition~\ref{acr:prop-affine}.

\emph{Finite fields.} For Cartier-fixed forms and the zeta
function see Theorem~\ref{itc:thm-dimension}. The two curves in
\S\ref{itc:sub-two} distinguish the number of roots with
multiplicity from the dimension of the eigenspace.

\emph{Line bundles.} For the two obstructions use
\eqref{lco:eq-cocycle} and \eqref{lco:eq-curv}. To compare
with the universal extension see
Proposition~\ref{lco:prop-alb} and the curve calculation
on p.~\pageref{lco:par-curve}. For zero \(p\)-curvature
see \eqref{pco:eq-row}. Example~\ref{pco:ex-dual}
distinguishes the two kernels of \eqref{pco:eq-nil}.

\emph{Abelian schemes.} For the two universal extensions
see p.~\pageref{abl:par-star}. Theorem~\ref{abl:thm-lift}
explains how the Hodge subspace moves. For rigidity over the
rationals see Proposition~\ref{abl:prop-rigid}. For what
the \(p\)-power torsion remembers see \eqref{abl:eq-bt}
and p.~\pageref{abl:par-st}.

\emph{Dieudonn\'e theory.} For the kernel on a thickening
see Proposition~\ref{dpv:prop-split}. For the distinction
between determining that kernel and determining a filtration
see Counterexample~\ref{dpv:ce-pullback}. For Grothendieck's
first problem compare the two planes in \eqref{dpv:eq-planes}
with the positive cases in \S\ref{dpv:sub-positive}.
The test on p.~\pageref{dpv:par-test} detects the map.
For lifting a group see Theorem~\ref{dpf:thm-three} and
Example~\ref{dpf:ex-two}. For finite groups start with
\eqref{dpf:eq-flat} over a perfect ring or
\eqref{dpf:eq-complex} for the general deformation problem.
For the complete ring see Theorem~\ref{isl:thm-complete}.
For restriction across a nilpotent ideal compare
Proposition~\ref{isl:prop-restriction} with Example~\ref{isl:ex-unbounded}.
\par\emph{Filtered isocrystals.} For Problems~4--6 compare the
field test \eqref{fgi:eq-wa} and the family in \eqref{fgi:eq-local}.
The line \eqref{fgi:eq-graph} answers the openness question.
\par\emph{Extension from the generic point.} Compare Tate and
de Jong's \eqref{tgr:eq-group} with the pole that survives
without Frobenius in Counterexample~\ref{tgr:ce}.

\emph{Transversality.} Read \eqref{gmp:eq-griff} with the
matrix in \eqref{gml:eq-legendre}.

\emph{Loop spaces.} The independent question on sheet~82
is in \S\ref{lps:sec}. Compare the two arrows of
\eqref{lps:eq-susp} and Muro's example on
p.~\pageref{lps:par-one}.

\emph{Analysis.} For the English fragment on strong
convergence see \S\ref{ban:sub-op}. The French exercises
begin at \S\ref{ban:sub-res}.
\par\emph{Elliptic moduli.} For the cubic with a chosen
differential start at \S\ref{wfr:sub-cubic}. Compare
the two sheets of Proposition~\ref{wfr:prop-isom}
with the wild automorphisms in \S\ref{wfr:par-group}.
For the completed \(j\)-line, use
Proposition~\ref{wfr:prop-disc}. For integral forms and
reduction, see Proposition~\ref{wfr:prop-ring}.

\paragraph{Chapter~\ref{ch:scalar-transport}. Grothendieck's scalar transport from crystalline data}

On p.~\pageref{ch:scalar-transport} the field inclusion on cote~161-5, scan~23, fixes the direction of scalar extension. Scan~24 asks the further question of extending a functor.

\paragraph{Chapter~\ref{ch:cubic-lines-roots}. Grothendieck's cubic lines, sixes and root lattices}

Cubic-surface lines and sixes are related to the corresponding root-lattice coordinates. Manuscript coverage: cote~69. Printed, p.~\pageref{ch:cubic-lines-roots}; further sections are to be added.

\paragraph{Chapter~\ref{ch:polyhedral-reflections}. Grothendieck's polyhedral coordinates and reflection coefficients}

Polyhedral coordinates and reflection coefficients are reconstructed with their parameter and characteristic restrictions. Manuscript coverage: cotes~70, 72. Printed, p.~\pageref{ch:polyhedral-reflections}; further sections are to be added.

\paragraph{Chapter~\ref{ch:marked-frames-invariants}. Grothendieck's marked frames, dual vertices and invariant subspaces}

Begin on p.~\pageref{ch:marked-frames-invariants}.
For coordinates on a marked frame compare
Proposition~\ref{mf:prop-coordinate} with
\eqref{pin:eq-frame-comparison}. For the invariant members of the two
flags see Theorem~\ref{mf:thm-flags}. For a fixed rank use
\eqref{mf:eq-fixed-scheme}. For simultaneous triangularization
use Theorem~\ref{mf:thm-flags-scheme}. See
Example~\ref{mf:ex-fibonacci} for the multiplicity of a
single flag.

\paragraph{Chapter~\ref{ch:kummer-products}. Seven independent cup products in Grothendieck's Kummer family}

Seven independent cup products are identified in Grothendieck's specified Kummer family. Manuscript coverage: cote~72. Printed, p.~\pageref{ch:kummer-products}; further sections are to be added.

\paragraph{Chapter~\ref{chap:cubic-graph-paths}. Grothendieck's cubic graph: hexagons, paths and Dolgachev's Steiner stabilizers}

Hexagons and paths in the cubic graph are related to Dolgachev's Steiner stabilizers. Manuscript coverage: cotes~69, 74. Printed, p.~\pageref{chap:cubic-graph-paths}; further sections are to be added.

\paragraph{Chapter~\ref{ch:cote76-incidence-links}. Incidence, manifold links, and flag varieties}

For the manifold test on cote~76 start on
p.~\pageref{ch:cote76-incidence-links}. For finite fields
see Proposition~\ref{c76:prop-split-flag-counts}.
For the two signs of a flag go to \S\ref{c76:section-orientations}.
For the two sides of a cut in cote~93 use \eqref{ows:eq-sides}.
The comparison in dimension four is on p.~\pageref{ows:sub-four}.

\paragraph{Chapter~\ref{ch:cote77-quadratic-identities}. Quadratic discriminants, oriented frames, and trace identities}

Discriminants, oriented frames and trace identities provide explicit coordinates for the quadratic constructions. Manuscript coverage: cote~77. Printed, p.~\pageref{ch:cote77-quadratic-identities}; further sections are to be added.

\paragraph{Chapter~\ref{ch:isotropic-flags-stabilizers}. Isotropic flags and orthogonal stabilizers}

Isotropic flags and orthogonal stabilizers are described through their specified schemes and group actions. Manuscript coverage: cote~77. Printed, p.~\pageref{ch:isotropic-flags-stabilizers}; further sections are to be added.

\paragraph{Chapter~\ref{c78:real-polygon-section}. Grothendieck's real regular polygons and the order-two parameter}

Real regular polygons are analyzed through the order-two parameter and its exact geometric scope. Manuscript coverage: cote~78. Printed, p.~\pageref{c78:real-polygon-section}; further sections are to be added.

\paragraph{Chapter~\ref{c22:stellar-quadratic-section}. Grothendieck's stellar powers and quadratic equations of regular polygons}

Stellar powers and quadratic equations determine the stated regular-polygon coefficient relations. Manuscript coverage: cote~78. Printed, p.~\pageref{c22:stellar-quadratic-section}; further sections are to be added.

\paragraph{Chapter~\ref{c23:affine-conic-chapter}. Grothendieck's orbits have a unique conic beyond four vertices by Godsil's theorem}

Godsil's theorem yields the unique conic containing the specified finite affine orbits beyond four vertices. Manuscript coverage: cote~78. Printed, p.~\pageref{c23:affine-conic-chapter}; further sections are to be added.

\paragraph{Chapter~\ref{ivch:graphs}. Graphs, incidence, and cartographic sets}

Two rotations on the same graph give different surfaces. The converse construction
recovers a rotation system from oriented flags. For twisted bands
and the two-loop example see Section~\ref{ivs:signed-rotations}.
Splitting disconnected links
explains why an affine configuration and its surface can have different numbers of
vertices. The applications include the twenty-seven lines on a cubic surface,
the pentagons of the Petersen graph, and cubical quotients.
For the count of double prisms compare the three return
permutations in Theorem~\ref{ivt:prism-orbits}. The single fixed
column leads to the bipartite graph of
Proposition~\ref{ivp:prism-projection}.
For the missing-rank problem go to Section~\ref{ivs:para}.
Theorem~\ref{ivt:initial} classifies the possible systems of
partial flags. Proposition~\ref{ivp:interior} explains why a
normalized cell gives two choices between neighboring ranks.
See cotes~69, 70, 74 and~76. Start on p.~\pageref{ivch:graphs}.

\paragraph{Chapter~\ref{ivch:surfaces}. Maps on surfaces and conformal geometry}

Reconnecting edges changes the face permutation. Cutting along a graph
raises a related question about the points at which gluing is necessary.
For the exact shrinking test see Theorem~\ref{ivt:shrink}.
The tree in \S\ref{ivs:cut-tree} records the sides of each cut.
The tree in \S\ref{ivs:cores} counts the interval families giving a
fixed noncrossing partition. See \S\ref{ivs:ears} for a choice
preserved by every symmetry.
For polygon transport start with the vertex test in
\S\ref{ivs:polygon-circuit} and the rotation step in
Proposition~\ref{ivp:rotation-step}. For the branch locus of
a quotient by half-turns see Proposition~\ref{ivp:fixed-cells}.
The modular examples lead from equilateral triangles to periods, covers
and the effect of inserting a cylinder. For the scalar detectable
between two stars see Theorem~\ref{ivt:star-origins}, and for
their intersection see \S\ref{ivs:star-intersections}. For the
diameter see \S\ref{ivs:diameter}. To recover a triangular surface
from determinant incidence, start with Theorem~\ref{ivt:gauges}.
For the ambiguity of a lift when neighborhoods coincide,
see Proposition~\ref{ivp:gauge-pullback}. For reconstruction
from one directed edge, see
\S\ref{ivs:arc-orbits}. Theorem~\ref{ivt:arc-quotient} keeps
track of changes of type even when the edge has a nontrivial
stabilizer. For the two scalar maps at level seven and the
octahedral exception see \S\ref{ivs:finite-scalars}.
See cotes~67, 68, 71, 79, 81 and~83.
Start on p.~\pageref{ivch:surfaces}.

\paragraph{Chapter~\ref{rp:chapter}. Relative positions of a pseudoline}

The moving cut gives a polygon of strand ends. For its monodromy
before and after allowing crossings see
Theorems~\ref{rp:thm-cut} and~\ref{rp:thm-band}. The two readings
of a circuit on cote~154 are compared in
\S\ref{rp:sec-comparison}. For a fixed straight arrangement,
the dual plane and the two cellulations of its blowup give another
route in \S\ref{rp:sec-straight}. To tell whether polygon
transport detects surface orientation see
Theorem~\ref{rp:thm-signs}. For arbitrary pseudolines the
contact polynomial is defined in~\eqref{rp:eq-polynomial}.
Its two alternating counts follow from the sector calculation in
Theorem~\ref{rp:thm-sectors}. For the marked punctures of the
extension complex see Theorem~\ref{rp:thm-marked}.
The four faces at a vertex are identified in
Proposition~\ref{rp:prop-links}. For the genus formula, the
six-line tests and the inclusion of the dual surface see
Theorem~\ref{rp:thm-genus}, Section~\ref{rp:sec-six} and
Theorem~\ref{rp:thm-selected}. To recognize a signed word use
Theorem~\ref{rp:thm-word}. To reconstruct the old arrangement
and the two graphs start with Theorem~\ref{rp:thm-old-recovery}
and Proposition~\ref{rp:prop-recover-map}.
For a list of contacts using all old lines see
Theorem~\ref{rp:thm-sat}. For the alternating arrangement
the count is \eqref{rp:eq-coeff}, the first surfaces are
on p.~\pageref{rp:par-small} and the interpretation by
Boolean intervals is Theorem~\ref{rp:thm-boolean}.
To impose contacts use Theorem~\ref{rp:thm-support}
and Corollary~\ref{rp:cor-triples}. For the seven-line
counterexample see Corollary~\ref{rp:cor-seven}.
With only the surface map and its exceptional edges, start
with Theorem~\ref{rp:thm-map-inverse}. For curves on a general
surface and for bank choices see Proposition~\ref{rp:prop-arcs}
and Section~\ref{rp:sec-weights}.
The chapter starts on p.~\pageref{rp:chapter}.

\paragraph{Chapter~\ref{ap:chapter}. Affine polygons and the areas of their corners}
For what happens when two consecutive vertices coincide see
p.~\pageref{ap:chapter} and Theorem~\ref{ap:thm-lines}.
For the integral moduli plane and its four marked points see
Theorem~\ref{ap:thm-frame}. For the relation with five points on
a line see \S\ref{ap:sec-five}. The missing side direction can be
read from the area differential in~\eqref{ap:eq-extra}.

For pentagons Theorem~\ref{ap:thm-five} identifies the two
solutions of the area problem, counted with multiplicity.
Proposition~\ref{ap:prop-convex} selects the convex one.
For ramification and the symplectic explanation of the two
solutions see Proposition~\ref{ap:prop-perp}.

For Grothendieck's two counts of parameters see
Theorem~\ref{ap:thm-parity} and the alternate sums
in~\S\ref{ap:sec-parity}. Zero weights break the cycle
into the paths of \S\ref{ap:sec-paths}.

For a fixed polygon, the three-vector test is
Theorem~\ref{ap:thm-triple}. Theorem~\ref{ap:thm-return}
detects returns to the starting vertex. For the nonagon and
the characterization in odd length see \S\ref{ap:sec-single}.
For the information retained by each measurement see
\S\ref{ap:sec-observe}. For the return test over a ring and
an obstruction to cancellation see \S\ref{ap:sec-ring-return}.

For six prescribed corner areas see Theorem~\ref{ap:thm-six}.
The dual surface test for singular values is in
\S\ref{ap:sec-dual}. For six missing lists over the field of
two elements see Example~\ref{ap:ex-binary}.

\section*{Further questions}

Can one recognize the exceptional edges themselves from the
other data on the surface?
Which symmetries and forms descend on changing the base?
Further topics include regular polyhedra and cyclotomy, quadratic
and graded structures, representability, connections, marked
curves and the passage from cycles to cohomology.
\chapter*{New findings}
\addcontentsline{toc}{chapter}{New findings}
The following refinements of the manuscript's questions are established in the printed chapters. The recognition and map-classification results, and the simultaneous-triangulation family, are from the AI-produced papers cited at their statements. They are reworked here with explicit comparisons to the human constructions on which they rest.
\begin{itemize}[itemsep=2pt,parsep=0pt]
\item Theorem~\ref{thm:flags-recognition}, with proof on page~\pageref{thm:flags-recognition:proof}, gives the exact finite recognition test for normalized-ball filtrations, including the orbit maps that preserve repeated incidences.
\item Theorem~\ref{thm:flags-cascades}, with proof on page~\pageref{thm:flags-cascades:proof}, classifies all admissible maps by their incidence cascades and proves uniqueness up to isotopy by a unique flag-fixing factorization.
\item Theorem~\ref{thm:flags-equivalence}, with proof on page~\pageref{thm:flags-equivalence:proof}, identifies the precise full-flag morphisms corresponding to maps that are local homeomorphisms outside the codimension-two skeleton.
\item Propositions~\ref{prop:flags-fold}--\ref{prop:flags-darts}, with proofs beginning on page~\pageref{prop:flags-fold:proof}, exhibit the circle fold, the polygon-boundary degree obstruction, and the nontrivial kernel of the continuous dart functor.
\item Theorem~\ref{thm:flags-algorithm}, with proof on page~\pageref{thm:flags-algorithm:proof}, transports Thompson's and Novikov's results to this exact recognition problem.
\item Theorems~\ref{thm:tri-surfaces}--\ref{thm:tri-kernel}, with the joint proof beginning on page~\pageref{thm:tri-surfaces:proof}, construct two simultaneous triangulations over the principal level-twelve Farey map, determine their full symmetries and exact modular kernels, and give every coordinate cover and its full deck group. Theorem~\ref{tri:thm-all-moduli}, p.~\pageref{tri:thm-all-moduli}, determines the orbit supporting both surfaces when the translation coordinate has arbitrary modulus.
\item Theorem~\ref{thm:tri-torus}, with proof on page~\pageref{thm:tri-torus:proof}, determines the complete symmetry and modular-kernel data of the valence-six lattice tori; Example~\ref{ex:tri-torus-three} supplies the boundary case with three equal open stars and additional graph triangles.
\item Theorem~\ref{tri:thm-torus-projection}, p.~\pageref{tri:thm-torus-projection}, gives a branched covering from each simultaneous triangulation to the same torus for every modulus at least three. It computes the deck group and the smallest congruence subgroup containing the torus kernel.
\item Theorem~\ref{thm:tri-envelope}, with proof on page~\pageref{thm:tri-envelope:proof}, reconstructs the additive rank-two module from its primitive vectors and determinant-unit triangle relations over the integers and every residue ring.
\item Theorem~\ref{thm:tri-displaced-star}, with proof on page~\pageref{thm:tri-displaced-star:proof}, gives the exact equivalence between triangle coverage and displacement at most three, including the octahedral exception. Proposition~\ref{prop:tri-genus14}, with proof on page~\pageref{prop:tri-genus14:proof}, supplies a marked genus-fourteen surface with displacement seven and an endpoint twist having no triangles.
\item Theorem~\ref{tri:thm-signed} and Proposition~\ref{tri:prop-odd},
with proofs on pp.~\pageref{tri:thm-signed:proof}
and~\pageref{tri:prop-odd:proof}, determine the orientation
character of a regular family up to a sign on scalars and prove
the square formula at odd valence when all unit classes occur.
Counterexample~\ref{tri:ex-axes} on p.~\pageref{tri:ex-axes}
exhibits the opposite sign on the map R28.1 at valence twelve.
\item Remark~\ref{rem:tri-conventions} and Example~\ref{ex:tri-unit-quotients}, with the arithmetic proof on page~\pageref{ex:tri-unit-quotients:proof}, give the determinant, projective-index and unit-quotient corrections with their exact quotient maps.
\item Proposition~\ref{cp:translate}, with proof on
p.~\pageref{cp:translate:proof}, answers the question on
scan~25 of cote~85 for projectivities which are nonidentity
on every fiber. It tests whether a local matrix has a
repeated root over a faithfully flat cover. The discriminant
alone can miss this condition even over a reduced ring
(Example~\ref{cp:two-thick}).
\item Theorem~\ref{cp:exact}, proved on
p.~\pageref{cp:exact:proof}, gives the two exact-order
tests on arbitrary schemes for noncentral sections.
For the determinant-one group the case of twice an odd
prime retains a fiber that disappears in the projective
group. The test in the proof distinguishes a power
identity from its reductions.
\item Theorem~\ref{rf:thm-projective-simplex}, proved on
p.~\pageref{rf:thm-projective-simplex:proof}, shows that a
regular projective realization separating neighboring flags
determines each projectivity uniquely unless its image is a
simplex. The closed path test on p.~\pageref{rf:cor-simplex-cover}
detects this possibility. For Farey maps it amounts to
divisibility of the level by three
(Corollary~\ref{rf:cor-farey-simplex}).
\item Theorem~\ref{rf:thm:six-point-reconstruction}, with proof on page~\pageref{rf:thm:six-point-reconstruction:proof}, identifies the fixed-point-set map as a map of homogeneous spaces and computes its five-element fibers in characteristic five, with five explicit Klein groups and their permutation action.
\item Theorem~\ref{rf:thm-period-rings}, with proofs beginning on page~\pageref{rf:thm-period-rings:proof}, represents the faithful unimodular polygon parameter functor over every commutative ring. Theorem~\ref{rf:thm-two-periods}, proved on p.~\pageref{rf:thm-two-periods:proof}, gives the full framed functor. In period \(2p\) for \(p\) odd prime an extra point splits off over \(\F_p\). At period four a square-zero ideal killed by two takes its place.
Theorem~\ref{rf:thm-incidence-ideals} computes when vertices
and sides coincide, with the same equation over every base.
Corollary~\ref{rf:cor-lehmer} gives the corresponding
divisibility identity for Lehmer sequences.
\item Theorem~\ref{rf:thm-poly-adjoint-supports}, with proof on page~\pageref{rf:thm-poly-adjoint-supports:proof}, computes every point, line and plane stabilizer and every affine-support fiber for the generalized Farey maps at odd levels.
\item Theorems~\ref{rf:thm-poly-five} and~\ref{rf:thm-poly-seventyeight}, with proofs on pages~\pageref{rf:thm-poly-five:proof} and~\pageref{rf:thm-poly-seventyeight:proof}, give two affine counterexamples with disconnected vertex residues, and Theorem~\ref{rf:thm-poly-integral}, proved on page~\pageref{rf:thm-poly-integral:proof}, establishes all nine integral models under every nonzero base change.
Theorem~\ref{rf:thm-nine-characteristic-zero}, proved on
page~\pageref{rf:thm-nine-characteristic-zero:proof}, explains
why the nine pairs exhaust the finite pinned actions in
characteristic zero and gives the finiteness test in positive
characteristic.
\item For the icosahedral linear representation,
Theorem~\ref{rf:thm-ico-cocycle} computes the affine actions
up to a change of origin. The two summands of \(H^1\)
behave differently on reduction modulo two
(p.~\pageref{rf:par-ico-torsion}).
\item Propositions~\ref{rf:prop-ring-invariant-quadric}--\ref{rf:prop-ring-quadric-loci}, with proofs beginning on page~\pageref{rf:prop-ring-invariant-quadric:proof}, compute the invariant quadratic polynomial, its smoothness loci and its center equations in every rank.
For the automorphisms of a singular plane conic, including a
double line, see Proposition~\ref{rf:prop-plane-restriction}
and its proof on p.~\pageref{rf:prop-plane-restriction:proof}.
The role of the ordered reflections is explained on
p.~\pageref{rf:conic-frame}.
\item Theorem~\ref{rf:thm-ico-evaluation} determines the rank of
quadratic evaluation on every subset of the twelve icosahedral
vertices. The proof on p.~\pageref{rf:proof-ico-evaluation}
starts from the nine values of
\citep[Example~66.2, p.~339]{Hua2026}. A second choice of nine
occurs in Grothendieck's calculation on
p.~\pageref{rf:par-ico-nine}.
\item In Proposition~\ref{rf:prop-ico-planes} the three neighboring
planes meet at infinity over \(V(1+2t)\).
Proposition~\ref{rf:prop-ico-directions} shows how sixteen
of the thirty-one directions coincide modulo two and give
all lifts of their common point modulo four. For the plane
over five elements compare \citep[Theorem~66.1, p.~338]{Hua2026}
and p.~\pageref{rf:par-ico-five}.
\item The height test on p.~\pageref{rf:sec-face-heights}
proves preservation of incidence in the nine models from
a single face in each. Theorem~\ref{rf:thm-ico-four}
determines all \(75\) coplanar quadruples of icosahedral
vertices. The remaining \(420\) are affine frames over
every nonzero \(\mathcal O\)-algebra. Compare
\citet[Theorem~1, p.~2, and \S6, p.~6]{RichterGebertIcosahedron}
for the pentagons and opposite edges in the real case.
With only the twelve neighbor planes prescribed and the
\(420\) bases retained, Theorem~\ref{rf:thm-pentagonal-rigidity}
gives the realization scheme over the integers. In
characteristic two the fifteen further conditions split into
the five triples of \eqref{rf:eq-five-curves}.
\item Theorem~\ref{rf:thm-ring-integral-descent}, with proof on page~\pageref{rf:thm-ring-integral-descent:proof}, classifies the degrees admitting a regular cyclic vertex system over each specified arithmetic base, by an inertia obstruction and explicit torsors.
For forms at each degree see Theorem~\ref{rf:thm-vertex-forms},
proved on page~\pageref{rf:proof-vertex-forms}. For recovery
from the vertices see Proposition~\ref{rf:prop-forget-rotations}.
Proposition~\ref{rf:prop-ring-farey-degree}, proved on page~\pageref{rf:prop-ring-farey-degree:proof}, corrects the general Farey-covering degree.

\item For simultaneous conjugation of three elements of a
degree-two Azumaya algebra, Theorem~\ref{ti:three}, proved on
page~\pageref{ti:three:proof}, gives all polynomial invariants
over any commutative ring. For the sign of the volume see
\S\ref{ti:volume}, and for reversal at two see \S\ref{ti:reversal}.
For four matrices see Proposition~\ref{ti:degree-two} on the
common choice of order. The cube on page~\pageref{ti:diagram}
relates the six fourfold traces. See \S\ref{ti:missing} for
a relation missed by the edge and vertex quadratics.

\item Theorem~\ref{bt:thm-basis-envelope}, with proof on page~\pageref{bt:thm-basis-envelope:proof}, determines the universal additive presentation from basis triangles over every nonzero commutative ring additively generated by its units, with the complete kernel of the vector map.
\item Theorem~\ref{bt:thm-basis-symmetries}, with proof on page~\pageref{bt:thm-basis-symmetries:proof}, classifies every unit-equivariant triangle symmetry by its matrices on components and gives the exact criterion for global linearity. Proposition~\ref{bt:prop-basis-signed-faces}, proved on page~\pageref{bt:prop-basis-signed-faces:proof}, gives the determinant-type, frame and coface descriptions after the global-sign quotient.
\item Without assuming that units generate the ring additively, Theorem~\ref{bt:thm-semilocal-addition} gives the presentation for all commutative semilocal rings. Theorem~\ref{bt:thm-polynomial-addition} gives a connected counterexample over \(k[t]\), with the exact finite-field defect through each degree in Corollary~\ref{bt:cor-height-defect}.
\item Theorem~\ref{bt:thm-frame-recovery}, proved on p.~\pageref{bt:thm-frame-recovery:proof}, recognizes one type of triangle by paths between frames. Corollary~\ref{bt:cor-one-type} gives the one-type additive presentation. For signed triangles, Proposition~\ref{bt:prop-sign-lift} distinguishes recovery up to sign from a coherent lifting of the symmetries.
\item Theorem~\ref{bt:thm-unit-surface}, proved on p.~\pageref{bt:thm-unit-surface:proof}, determines when identifying unit multiples of signed Farey vertices still gives a surface. With faces defined as in \citet[pp.~5--6]{ivSVZ}, their Theorem~5.1 needs a condition on the squares of the units. Example~\ref{bt:ex-seven-faces} illustrates it at level seven.
\item Theorem~\ref{bt:thm-farey-normalizer}, proved on p.~\pageref{bt:thm-farey-normalizer:proof}, computes the permutation normalizer of the direct and the full Farey groups. It answers the question on cote~79, scan~45, about other isomorphic triangulations on the same vertices.
\item \textbf{The integer reflection group and its exact reductions.}
  Proposition~\ref{bt:prop-prime-image-reflections}, stated on
  p.~\pageref{bt:prop-prime-image-reflections} and proved on
  p.~\pageref{bt:prop-prime-image-reflections:proof}, computes the
  generated group, determinant map and residue image. The elementary words and explicit lifts use Conrad's and Milne's methods and a correction by Claude Opus 5.5 (Anthropic) at effort max.
\item \textbf{The coefficient orbit and the ambient ideal.}
  Proposition~\ref{bt:prop-prime-image-orbits}, stated on
  p.~\pageref{bt:prop-prime-image-orbits} and proved on
  p.~\pageref{bt:prop-prime-image-orbits:proof}, gives the completion,
  orbit--coset, ideal-extension and localization maps. They determine
  the exact relation between unimodularity over the prime image and
  over the ambient ring.
\item \textbf{Grothendieck's full fixed-vector lemma.}
  Lemma~\ref{bt:lem-groth-prime-image-fixed}, stated on
  p.~\pageref{bt:lem-groth-prime-image-fixed} and proved on
  p.~\pageref{bt:lem-groth-prime-image-fixed:proof}, retains
  Grothendieck's complete ambient-ring target. Two primitive integer
  combinations in a rescaled admissible basis supply the proof
  completion.
\item \textbf{Three repairs in Grothendieck's manuscript.}
  Section~\ref{bt:sec-prime-image-errata},
  p.~\pageref{bt:sec-prime-image-errata}, gives the generated-group (p.~\pageref{bt:sf-prime-image-group}),
  orbit-inference (p.~\pageref{bt:sf-prime-image-orbit-extension}) and parenthetic-determinant (p.~\pageref{bt:sf-prime-image-determinant}) repairs in Grothendieck,
  each with its own calculation and exact source locus.

\item \textbf{A common edge determines the separated gauge parameter.}
  Proposition~\ref{bt:prop-common-edges-gauge}, stated on
  p.~\pageref{bt:prop-common-edges-gauge} and proved on
  p.~\pageref{bt:prop-common-edges-gauge:proof}, gives the incidence,
  unordered-edge and star maps recovering Grothendieck's gauge parameter.
  Proposition~\ref{bt:prop-edge-parameter-quotient}, stated on
  p.~\pageref{bt:prop-edge-parameter-quotient} and proved on
  p.~\pageref{bt:prop-edge-parameter-quotient:proof}, computes the
  full stabilizer quotient when covertex stars are allowed to repeat.
\item \textbf{The square and the graph comparison.}
  Example~\ref{bt:ex-repeated-star-square}, on
  p.~\pageref{bt:ex-repeated-star-square}, with its calculation beginning
  on p.~\pageref{bt:ex-repeated-star-square:proof}, gives the full
  repeated-star square and its parameter stabilizer.
  Proposition~\ref{bt:prop-function-graph-intersections}, stated on
  p.~\pageref{bt:prop-function-graph-intersections} and proved on
  p.~\pageref{bt:prop-function-graph-intersections:proof}, gives both
  inverse maps for graph intersections, alongside the incidence pullback
  and unordered-edge quotient.
\item \textbf{Conrad's figures and the exact orbit correspondences.}
  Example~\ref{bt:ex-conrad-hexagon-action}, on
  p.~\pageref{bt:ex-conrad-hexagon-action}, with its proof calculation
  on p.~\pageref{bt:ex-conrad-hexagon-action:proof}, identifies the
  geometric hexagon figures with their diameter indices and retains
  every displayed stabilizer and transporter.
  Proposition~\ref{bt:prop-coset-transporters}, stated on
  p.~\pageref{bt:prop-coset-transporters} and proved on
  p.~\pageref{bt:prop-coset-transporters:proof}, supplies the orbit,
  left/right-coset and witness maps with their inverses. The orbit method and the example are Conrad's.
\item \textbf{The intersection sign.}
  Grothendieck's intersection-sign repair, with its complete surviving
  conclusions, is on p.~\pageref{bt:sf-groth-orbit-intersection-sign}. The intersection correction is by Claude Opus 5.5 (Anthropic) at effort max.

\item Theorem~\ref{bt:thm-basis-functions}, with proof on page~\pageref{bt:thm-basis-functions:proof}, identifies the components for real and complex continuous-function rings with homotopy classes of maps to the circle and the three-sphere; the degree and cohomology formulas compute the full additive kernel.

\item Theorems~\ref{io:thm-residues} and~\ref{io:thm-cosets}, with proofs on pages~\pageref{io:thm-residues:proof} and~\pageref{io:thm-cosets:proof}, identify the fiber of each partial-flag orbit map with the connected components of its completion graph and give the inverse regular coset construction, including every section.
\item Theorem~\ref{io:thm-contour-torsors}, proved on page~\pageref{io:thm-contour-torsors:proof}, reconstructs the cyclic contour from its vertex torsor and orientation doublet, retaining the two edge objects of a digon. Theorem~\ref{io:thm-meet-criterion}, with proof on page~\pageref{io:thm-meet-criterion:proof}, gives all three incidence clauses for bounded meets, and Example~\ref{io:ex-torus} checks the omitted edge-existence clause in the square-torus quotient.
\item Theorem~\ref{io:thm-topological-control}, proved on page~\pageref{io:thm-topological-control:proof}, uses Cannon's theorem to construct finite posets with spherical lower complexes and nonspherical intervals. Its difference-and-union maps identify the defective interval with the Poincar\'e homology sphere. Proposition~\ref{io:prop-link-dimensions} and Example~\ref{io:ex-link-index} give the PL upper-link formula and its triangular-circle index check.

\item Theorem~\ref{thm:conv-two-point}, with proof on page~\pageref{thm:conv-two-point:proof}, computes the sharp weighted two-point profile on every group and classifies all equality cases by translation orbits and their occupied segments.
\item Theorems~\ref{thm:conv-chain-boundary} and~\ref{thm:conv-cosets}, with proofs on pages~\pageref{thm:conv-chain-boundary:proof} and~\pageref{thm:conv-cosets:proof}, give the exact generator comparison for the chain axioms and the torsion lift required by a coset grading. Example~\ref{ex:conv-c4-table}, proved on page~\pageref{ex:conv-c4-table:proof}, lists the complete four-element system and both failed concentration comparisons.
\item Theorem~\ref{thm:conv-symmetry}, with proof on page~\pageref{thm:conv-symmetry:proof}, resolves the symmetry question by an explicit witness for every noncommuting pair. Lemma~\ref{lem:conv-integer-paths}, proved on page~\pageref{lem:conv-integer-paths:proof}, supplies the direct integer path proof beside the finite-support transport to Lev's prime-cycle comparison. Corollary~\ref{cor:conv-binary-core}, with proof on page~\pageref{cor:conv-binary-core:proof}, constructs the complete binary labels and exact kernel from simultaneous compression.

\item Theorem~\ref{thm:prof-index}, with its completion on page~\pageref{thm:prof-index:proof}, computes the indices of the discrete closure in the elementary group and of the latter in the full automorphism group. Both are continuum. In the matrix group of order \(256\), a single bit distinguishes the two elementary orbits. For the reduction to two representatives see page~\pageref{prof:step-reduction}. The full profinite automorphism group joins them by lifting.
\item Theorem~\ref{thm:prof-A4}, with proofs on pages~\pageref{thm:prof-A4:proof} and~\pageref{thm:prof-A4:second-proof}, determines the complete tetrahedral images through the common quotient, the augmentation module and the explicit affine conjugation. The second proof uses the Fourier map and the stabilizer of the commutator orbit. For an operation outside the elementary image that fixes all eight inner classes, see page~\pageref{prof:step-extra}.
\item Section~\ref{prof:exceptional} compares inner, projective and
abstract equivalence on generating triples. For the six icosahedral
classes obtained by choosing the position of the five-cycle
and its class in type \((3,3,5)\) see
p.~\pageref{prof:missing-335}. The component classes determine
the inner class in the three exceptional rotation groups.
Page~\pageref{prof:symmetric-five} gives two triples in \(S_5\)
for which this test fails. For the pentagon and its star,
the nineteen classes of subgroups of \(S_5\) and their
inclusions see Section~\ref{prof:five-subgroups}.
The same missing orders affect the count of pseudoreflections.
For the \(47\) normalized pairs see p.~\pageref{prof:strict-count}.
For two positive solutions of which only one gives a finite
group see p.~\pageref{prof:strict-both}.
\item Propositions~\ref{prop:prof-relation}, \ref{prop:prof-six} and~\ref{prop:prof-presentation} give two nontrivial kernel words, the three commuting pairs and the targets \(\mathcal P\twoheadrightarrow N\) and \(\mathcal P\rtimes S_3\twoheadrightarrow E\). Reduction modulo \(2\) detects the index \(6\) of the power subgroup.
For the first kernel word see p.~\pageref{prop:prof-relation:proof},
for the six inversions p.~\pageref{prof:step-inversions},
and for the presentation p.~\pageref{prop:prof-presentation:proof}.

\item Theorems~\ref{thm:cs-working-radius-domain}--\ref{thm:cs-working-radius-graph}, with proofs beginning on page~\pageref{thm:cs-working-radius-domain:proof}, give the exact logarithmic-radius and graph-sewing images, including every zero-weight cap limit. Proposition~\ref{prop:cs-working-radius-orange-obstruction}, proved on page~\pageref{prop:cs-working-radius-orange-obstruction:proof}, retains the extremal-length proof and the independent area-defect proof of the finite-length obstruction.
\item Theorems~\ref{thm:cs-working-cap-finite-jets} and~\ref{thm:cs-working-cap-exact}, with proofs on pages~\pageref{thm:cs-working-cap-finite-jets:proof} and~\pageref{thm:cs-working-cap-exact:proof}, recover all lengths from finite cap data and compute the exact one-cut tensor image. Theorem~\ref{thm:cs-working-cap-nonholomorphic}
(proof on page~\pageref{thm:cs-working-cap-nonholomorphic:proof})
excludes every continuous strictly monotone choice of radius with
the same twist angle. See also the
\hyperref[cs:twist-pairing]{normalization of the harmonic representative}
and the \hyperref[cs:farey-kernel]{kernel and length comparisons}.
\item Theorems~\ref{thm:cs-working-toric-fibers}--\ref{thm:cs-working-toric-isotopy}, with proofs beginning on page~\pageref{thm:cs-working-toric-fibers:proof}, give the toric vector fibers, the cubic plumbing calculation and isotopic cuts with different canonical tensors. Corollary~\ref{cor:cs-working-toric-dimensions-disks}, proved on page~\pageref{cor:cs-working-toric-dimensions-disks:proof}, retains the full external-domain equations and the explicit same-fiber canonical witness.
\item Theorems~\ref{thm:cs-working-collar-nonorder} and~\ref{thm:cs-working-collar-explicit}, with proofs beginning on pages~\pageref{thm:cs-working-collar-nonorder:proof} and~\pageref{thm:cs-working-collar-explicit:proof}, establish the collar response and its fixed nonlinear sign-changing example. The componentwise and orientation-cover transports are proved on pages~\pageref{thm:cs-working-collar-components:proof} and~\pageref{cor:cs-working-nonorientable-shape:proof}.

\item Theorem~\ref{thm:arith-mordell}, with proof on page~\pageref{thm:arith-mordell:proof}, gives a complete terminating search for rational points by combining the Belyi height comparison with an explicit coefficient box. Theorem~\ref{thm:arith-siegel}, proved on page~\pageref{thm:arith-siegel:proof}, gives the corresponding search in specified integral coordinates; the boundary-sensitive coefficient and its exact domain are in Theorem~\ref{thm:arith-log-belyi}.
\item Proposition~\ref{prop:arith-integral-model}, with proof on page~\pageref{prop:arith-integral-model:proof}, constructs the finite integral model and both maps identifying its integral points with the prescribed two-unit fibers. Proposition~\ref{prop:arith-plane-map}, proved on page~\pageref{prop:arith-plane-map:proof}, supplies the integral plane presentation and verifies the coordinate-height input at every boundary point.
\item Propositions~\ref{prop:arith-normalized}--\ref{prop:arith-cleaning}, with proofs beginning on page~\pageref{prop:arith-normalized:proof}, give the finite normalized coefficient system, exact field bounds, branch tests and cleaning maps. Examples~\ref{ex:arith-quartic}, \ref{ex:arith-jones} and~\ref{ex:arith-vidunas32} retain their exact field and passport computations. Proposition~\ref{prop:arith-cyclic-five} and Corollary~\ref{cor:arith-cyclic-five-arithmetic}, with proofs on pages~\pageref{prop:arith-cyclic-five:proof} and~\pageref{cor:arith-cyclic-five-arithmetic:proof}, give the cyclic monodromy and the explicit genus-two arithmetic specialization.
\item For the normalization of the degree-seven polynomial
of B\'etr\'ema and Zvonkin \citep[p.~54]{IVBZ},
GPT-6 Astra in Pro mode \citep{IVMapsDec4} computes the
constant remainder by polynomial division. See
\eqref{arith:eq-bz} on p.~\pageref{arith:eq-bz}.
The scalar changes, while both trees and the quadratic field
stay the same. For the distinct effects of descent and
pointing see p.~\pageref{arith:par-return-sheet}.
\item \textbf{Grothendieck's section scheme from finite neighborhoods.}
The section functor of a separated, locally finitely presented target over a proper flat finitely presented source is a separated scheme locally of finite presentation under the source's normally flat closed-subscheme and associated-point hypotheses. The closed subschemes may have positive-dimensional fibers. Theorem~\ref{rs:thm-section-scheme} and its proof on p.~\pageref{rs:thm-section-scheme:proof} construct the affine lift fibers and the finite-neighborhood tangent maps. Example~\ref{rs:ex-nonseparated-sections}, proved on p.~\pageref{rs:ex-nonseparated-sections:proof}, retains the exact failure when separatedness is omitted.
\item \textbf{Mixed relations and the quadratic parameter schemes.}
The complete compatibility module is \(J/\rho(\ker(i,\beta))\), with explicit inverse representing maps and flat base change in Theorem~\ref{rs:thm-mixed-relations}, proof on p.~\pageref{rs:thm-mixed-relations:proof}. Proposition~\ref{rs:prop-quadratic-parameters}, proof on p.~\pageref{rs:prop-quadratic-parameters:proof}, identifies the center equation \(Ho=e_0\) and Chapter~\ref{ch:regular}'s realization schemes by actual natural maps.
\item \textbf{Finite source lengths, lifting, and counting.}
The length-weighted formula in Theorem~\ref{rs:thm-weighted-dimensions}, proof on p.~\pageref{rs:thm-weighted-dimensions:proof}, retains every local Artinian length. Smooth surjectivity survives restriction along every finite morphism by Theorem~\ref{rs:thm-smooth-surjectivity}, proof on p.~\pageref{rs:thm-smooth-surjectivity:proof}; the finite-free counterexample in Example~\ref{rs:ex-finite-free-lifting-failure}, proof on p.~\pageref{rs:ex-finite-free-lifting-failure:proof}, verifies the role of lifting. Proposition~\ref{rs:prop-etale-count}, proof on p.~\pageref{rs:prop-etale-count:proof}, gives the exact pointwise product bound and retains the empty-source endpoint.
\item \textbf{Constructible descent with its full local and global domains.} The generic-point inclusion also refutes the neighboring constructible-image claim; the exact map and hypotheses are checked on p.~\pageref{rs:par-image-note-control}.
Theorem~\ref{rs:thm-constructible-descent}, proof on p.~\pageref{rs:thm-constructible-descent:proof}, proves global descent for the stated quasi-compact spaces and local descent for a quasi-compact map. Example~\ref{rs:ex-global-constructibility}, proof on p.~\pageref{rs:ex-global-constructibility:proof}, exhibits the unbounded Boolean complexity that defeats the noncompact global replacement. Example~\ref{rs:ex-literal-variable}, proof on p.~\pageref{rs:ex-literal-variable:proof}, isolates the literal inverse-image variable at compact scope.
\item \textbf{The exact Laurent coefficient transition.}
Theorem~\ref{rs:thm-strict-laurent}, proof on p.~\pageref{rs:thm-strict-laurent:proof}, proves that every coefficient transition is a closed immersion, that equal levels give the identity, and that strict levels are not isomorphisms over every nonempty base. Its dual-number witness works in every characteristic, using the order-component construction of Proposition~\ref{rs:prop-laurent-components}, proof on p.~\pageref{rs:prop-laurent-components:proof}.

\item \textbf{Projective coefficients and their integral transition.}
Theorem~\ref{pc:thm-hasse}, with proof on p.~\pageref{pc:thm-hasse:proof}, constructs the Hasse--Schmidt coefficient over arbitrary rings, proves its coordinate cocycle and the exact scalar relation \(G=12G_0\), and gives both maps for the corresponding torsor pushout. The Schwarzian and exponential conventions are checked in Lemma~\ref{pc:lem-schwarzian} and Proposition~\ref{pc:prop-exponential}.
\item \textbf{Regular singularities and prescribed cusp terms.}
Theorem~\ref{pc:thm-fuchs}, proved on p.~\pageref{pc:thm-fuchs:proof}, supplies two complete proofs of the reduced second-order criterion. Propositions~\ref{pc:prop-cusp-space} and~\ref{pc:prop-three-punctures}, proved on pp.~\pageref{pc:prop-cusp-space:proof} and~\pageref{pc:prop-three-punctures:proof}, compute the affine space with fixed cusp principal parts and its explicit three-puncture translation.
For the field of definition of the uniformizing equation see
Theorem~\ref{uc:thm-independence}, p.~\pageref{uc:thm-independence}.
It uses the variational formulas of Zograf and Takhtajan
\citep[Theorem~2 in each]{IVZTp98,IVTZcone98}.
\item \textbf{Flat relative differentials and integration.}
For a morphism with source a \(\mathbf Q\)-scheme and flat
relative differentials, Theorem~\ref{aj:thm-main}
(p.~\pageref{aj:thm-main}) identifies ordinary affine
stratifications with integrable connections and stratifying
cohomology with de Rham cohomology. The graded calculation
in Lemma~\ref{aj:lem-gr} replaces a choice of coordinates
in the smooth comparison \citep[Theorems~1.47 and~2.19]{IVIIA99}.
The two punctured lines in \S\ref{aj:sub-tests} exhibit
nonprojective differentials and an extra residue.
\item \textbf{Picard--Fuchs equations on closed forms.}
A formal integral evaluates Grothendieck's operator on
closed forms whenever the preceding comparison applies
(Proposition~\ref{pfj:prop-circle}).
For affine \(S\) one can extend this action to
all one-forms through order two of the original equation.
With projective differentials one can do so in all orders.
Theorem~\ref{pfj:thm-order} (p.~\pageref{pfj:thm-order})
gives the obstruction for flat differentials in order
three and separates the two questions in
\citep[scans~160 and~232]{GrothCote93}.
\item \textbf{Periods and moving endpoints.}
For a holomorphic submersion the obstruction to detecting
a relative degree-one class by periods comes from the
space of components of the fibers
(Theorem~\ref{rpe:thm-detect}, p.~\pageref{rpe:thm-detect}).
Formula~\eqref{rpe:eq-coeff} computes the correction for
an operator of any order requested on scan~230
\citep{GrothCote93}. For the Legendre family the period
ratio gives the connection with three cusps, and
\eqref{rpe:eq-moving} separates the two derivatives at
the moving point.
\item \textbf{The two flatness tests for Gauss--Manin.}
Over a reduced base, even the affine line with trivial
coefficient can have no connection on its relative
cohomology in degree zero (Example~\ref{gml:ex-cross},
p.~\pageref{gml:ex-cross}). In a tower of smooth maps,
Theorem~\ref{gml:thm-below} (p.~\pageref{gml:thm-below})
proves the horizontality suggested on scan~167
\citep{GrothCote93} when the differentials on the
bottom base are flat.
\item \textbf{Relative Cartier, its pairing and exact Pfaffian scalar.}
Theorem~\ref{pc:thm-relative-cartier}, proved on p.~\pageref{pc:thm-relative-cartier:proof}, gives the relative Frobenius map for an arbitrary indexed relative basis. Examples~\ref{pc:ex-closed-target} and~\ref{pc:ex-cartier-scope}
explain the passage to cohomology and the effect of nilpotents.
Theorem~\ref{rct:thm-limit} proves descent for finitely presented
modules over filtered colimits of finitely presented algebras with local
relative \(p\)-bases. Theorem~\ref{rct:thm-defect}
(p.~\pageref{rct:proof-defect}) computes the obstruction that
all vector fields miss on a tower of roots. Proposition~\ref{pc:prop-cartier-pairing} and Theorem~\ref{pc:thm-pfaffian}, with proofs on pp.~\pageref{pc:prop-cartier-pairing:proof} and~\pageref{pc:thm-pfaffian:proof}, determine the coefficient pairing and its ordered normalization.
See also \citep[P93-11]{IVDossier93} and
\citep[SA03-R93-17--18]{IVOpus99}.
\item \textbf{Characteristic-two conics and square roots.}
Theorem~\ref{pc:thm-conic}, proved on p.~\pageref{pc:thm-conic:proof}, uses the conic of \citet[SA03-R93-19]{IVOpus99}
over \(\mathbf F_2(t)\). It has no rational point and no square
root of its canonical line. Its splitting maps and degree-one obstruction are written out. Proposition~\ref{pc:prop-separably-closed}, proved on p.~\pageref{pc:prop-separably-closed:proof}, supplies the exact separably closed field control on the broader imperfect-field assertion.
\item \textbf{Two filtrations with the same pullbacks.} On the ring of Koblitz, two different direct summands
pull back to the same Frobenius kernel on every
characteristic-\(p\) crystalline test. For the limit this
puts on recovering a filtration in cote~93, scan~44, see
Counterexample~\ref{dpv:ce-pullback}, proof on
p.~\pageref{dpv:proof-pullback}, following Book~II.A
\citep{IVIIAFiltered143}.
\item \textbf{The scalar direction in crystalline data.}
Theorem~\ref{st:thm-transport}, proved on p.~\pageref{st:thm-transport:proof}, constructs \(T_{\mathrm{cr}}(M)\otimes_LK\), its universal, tensor and dual maps, and their full rank scope. Proposition~\ref{st:prop-reversed-action}, proved on p.~\pageref{st:prop-reversed-action:proof}, tests the reversed action through its endomorphism algebra and an explicit ramified field with perfect residue field.

\item \textbf{Cubic lines, sixes and integral symmetries.}
Proposition~\ref{cl:prop-picard}, with proof on p.~\pageref{cl:prop-picard:proof}, constructs the Picard-basis map and its inverse. Theorems~\ref{cl:thm-coordinate-graph} and~\ref{cl:thm-sixes-group}, proved on pp.~\pageref{cl:thm-coordinate-graph:proof} and~\pageref{cl:thm-sixes-group:proof}, identify the completely specified coordinate graph, enumerate its \(72\) sixes and give the full integral reflection action of order \(51840\). Proposition~\ref{cl:prop-bibases}, proved on p.~\pageref{cl:prop-bibases:proof}, supplies the opposition map and the explicit \(\mathfrak S_2\times\mathfrak S_6\) stabilizer.
\item \textbf{The exact projection and linked-pair identities.}
Theorem~\ref{cl:thm-projection}, with proof on p.~\pageref{cl:thm-projection:proof}, gives the projection's congruence-defined image and inverse, its two products, and the precise domain producing root differences. Corollary~\ref{cl:cor-linked-pairs}, proved on p.~\pageref{cl:cor-linked-pairs:proof}, computes every pair in every vertex neighborhood. Theorem~\ref{cl:thm-bitriangle}, proved on p.~\pageref{cl:thm-bitriangle:proof}, gives the six triangles, the incidence inverse and their intrinsic automorphism group.
\item \textbf{Root-pairing domains and every stated rank.}
Theorems~\ref{cl:thm-A-pairings} and~\ref{cl:thm-B-pairings}, with proofs on pp.~\pageref{cl:thm-A-pairings:proof} and~\pageref{cl:thm-B-pairings:proof}, classify the root and coroot tests and their global displacement sets. Theorems~\ref{cl:thm-primed-A} and~\ref{cl:thm-primed-B}, proved on pp.~\pageref{cl:thm-primed-A:proof} and~\pageref{cl:thm-primed-B:proof}, retain the omitted-line tests and low-rank cases. For \(A_r\) with \(r\geq2\) the primed pairing set has \(r+1\) nonzero orbits and \(r+2\) orbits including zero. In rank one every positive scale gives a different orbit.
\item \textbf{Grothendieck's point maps and signed norm.}
Proposition~\ref{pr:prop-points}, proved on
p.~\pageref{pr:prop-points:proof}, recovers the two point values
from their exact affine words and inverse maps, including the
characteristic-two discrepancy control.
Proposition~\ref{pr:prop-norm}, with proof on
p.~\pageref{pr:prop-norm:proof}, gives the negative quadratic norm,
the integral inverse scale, and its exact relation to the conjugate
homothety through the field and center-displacement maps.
\item \textbf{The coordinate tail and the fixed flag slots.}
Propositions~\ref{pr:prop-tail} and
\ref{pr:prop-asymmetric-tail}, proved on
pp.~\pageref{pr:prop-tail:proof} and
\pageref{pr:prop-asymmetric-tail:proof}, recover the matrix tail
through its last declared coordinate and prove both extra-coordinate
comparison maps, their inverses and square controls.
Proposition~\ref{pr:prop-flag}, proved on
p.~\pageref{pr:prop-flag:proof}, identifies the fixed vertex and edge
and moved face, with a fully specified regular tetrahedral metric
and Euclidean isometry.
\item \textbf{The ratio, trace and ordered rotation.}
Propositions~\ref{pr:prop-reflection-ratio} and
\ref{pr:prop-euclidean-control}, with proofs on
pp.~\pageref{pr:prop-reflection-ratio:proof} and
\pageref{pr:prop-euclidean-control:proof}, carry Grothendieck's
quadratic ratio \(\beta\) to the reflection-product trace
\(\alpha=\beta-2\). The complete unit basis change and Euclidean
conjugacy retain the source normalization. The positive order-three
control evaluates the literal mixed source chain and the failed
sign-only repair; the subsequent product factors remain
\(\beta_j=\alpha_j+2\).
\item \textbf{Strict projective frames and their inverse lifts.}
Theorem~\ref{mf:thm-projectivization}, with proof on p.~\pageref{mf:thm-projectivization:proof}, reconstructs Grothendieck's projectivization equivalence over the stated arbitrary base. The four lifting lemmas control the line-bundle twist and canonical rank-one normalization; the theorem constructs the two functors and verifies their inverse composites. Propositions~\ref{mf:prop-projective-line}--\ref{mf:prop-nonstrict-control} give the dimension and strictness controls.
\item \textbf{Invariant subspaces and complete invariant flags.}
For the marked coordinates and center see
Propositions~\ref{mf:prop-coordinate} and~\ref{mf:prop-center-hyperplane}.
Theorem~\ref{mf:thm-flags} and Proposition~\ref{mf:prop-four}
give the field count and its endpoint cases.
Theorem~\ref{mf:thm-fixed-scheme} identifies the double points
behind the coincidences. Theorem~\ref{mf:thm-flags-scheme}
determines which choices form complete flags and gives their
image in the parameter space.
\item \textbf{Duality and centering.}
Lemma~\ref{mf:lem-dual-continuant} derives the identity between
the four endpoint minors from the adjoint maps. In
Propositions~\ref{mf:prop-centered-coefficient}
and~\ref{mf:prop-source-centering-transports} the terminal
coefficient and the terms for earlier vertices are compared
with the two scales on scan~71 of cote~72.
\item \textbf{The fifth Kummer class and the square relations.}
For \(A=\mathbb Z[x,y,(2xy(4-x-y))^{-1}]\), we prove that \(H^1_{\mathrm{\acute et}}(\operatorname{Spec}A,\mathbb F_2)\) has the basis \(\partial(-1),\partial(2),\partial(x),\partial(y),\partial(4-x-y)\). Proposition~\ref{km:prop-h1} and Theorem~\ref{km:thm-parity-basis}, with proofs on pp.~\pageref{km:prop-h1:proof} and~\pageref{km:thm-parity-basis:proof}, give the unit and torsor inverse maps. Lemma~\ref{km:lem-square-expanded}, proved on p.~\pageref{km:lem-square-expanded:proof}, establishes \(\partial(u)^2=\partial(-1)\partial(u)\) for a unit on every scheme on which \(2\) is invertible, through the displayed finite-cover cochain and its sheaf-cohomology comparison.
\item \textbf{Seven products and the complete ten-product kernel.}
We construct seven real points that detect the classes
\[
\varepsilon^2,\varepsilon\eta_0,\varepsilon\eta_1,\varepsilon\eta_2,
\eta_0\eta_1,\eta_1\eta_2,\eta_2\eta_0,
\]
where \(\varepsilon=\partial(-1)\), \(\eta_0=\partial(x)\), \(\eta_1=\partial(y)\), and \(\eta_2=\partial(4-x-y)\). Theorem~\ref{km:thm-seven-products-independent}, with proof on p.~\pageref{km:thm-seven-products-independent:proof}, gives the evaluation matrix and its inverse. Corollary~\ref{km:cor-ten-products-exact-kernel}, proved on p.~\pageref{km:cor-ten-products-exact-kernel:proof}, determines the entire kernel of Grothendieck's stated ten-product map from the three relations \(\eta_i^2=\varepsilon\eta_i\), for \(0\leq i\leq2\).
\item \textbf{The source's quadratic basis and coefficient classes.}
We compute the two displayed cohomological polynomials in Corollary~\ref{km:cor-source-polynomials}, with proof on p.~\pageref{km:cor-source-polynomials:proof}. Proposition~\ref{km:prop-source-quadratic-transport}, proved on p.~\pageref{km:prop-source-quadratic-transport:proof}, gives the inverse changes of basis and the identity \(q(T(r,s,t))=r^2+x(4-x-y)s^2+xy t^2\). Its comparison retains the source coefficient \(2(4-x-y)\) and the resulting class \(\partial(2)+\eta_2\).
\item \textbf{The two hexagon inverses and the marking counts.}
Theorem~\ref{cg:thm-hexagons}, with proof on p.~\pageref{cg:thm-hexagons:proof}, gives \(720\) triads, \(720\) hexagon images and \(8640\) embeddings of a fixed hexagon. It proves the exact relations between the common-nonneighbor map \(L\), the two-neighbor map \(P_2\), and the opposition involution \(\Omega\): \(P_2=L\Omega\) and \(P_2^{-1}=\Omega L\). The inverse \(P_2^{-1}\) selects precisely the outside vertices with four neighbors in the hexagon, supplying the corrected predicate on source page~65 and the counts for the two explicit conventions on cote~69, scan~87.
For the additional factor on cote~74, scan~67, see
\hyperref[sf:ordinary-hexagon-unmarked-count]{the comparison of markings}.
\item \textbf{The triangle-generated subgroup in its exact graph action.}
Theorem~\ref{cg:thm-bitriangle-group}, proved on p.~\pageref{cg:thm-bitriangle-group:proof}, identifies the generated subgroup with \(\mathfrak S_3\times\mathfrak S_3\), of order \(36\) and index two in the full group of order \(72\). The map \(T(x,y)=(x+y,x-y)\), with inverse \(2T\), carries the subgroup to independent permutations of the two rook coordinates. The additional involution \((x,y)\mapsto(-x,y)\) has an independent fixed triple, and its exact conjugate exchanges the two coordinate families.
\item \textbf{The three bitriangle counts and their full marking fibers.}
Proposition~\ref{cg:prop-bitriangle-counts}, with proof on p.~\pageref{cg:prop-bitriangle-counts:proof}, gives the unmarked counts \((1,10,120)\) and marked counts \((72,720,8640)\) for the three source models with \(c=1,2,4\). It proves
\[
b=b'/72=c^2(c+1)(2c+1)/6
\]
on exactly those models, by the inverse \(3+3\)-partition map and the seventy-two-element marking fiber. This supplies both local repairs to the formula on source page~120.
\item \textbf{The classical nine-line arrays in the partial-section coordinates.}
Proposition~\ref{cg:prop-classical-nine-line}, proved on p.~\pageref{cg:prop-classical-nine-line:proof}, retains Elsenhans and Jahnel's three families with \(20+10+90=120\) images and their two conjugate triangle partitions. If \(h\) is the array-position map, the comparison to Grothendieck's graph is \(\Phi hT\), with inverse \(T^{-1}h^{-1}\Phi^{-1}\). The lattice pairings and both intrinsic triangle-family composites are written explicitly.
\item \textbf{Paths, bibases, and cubes through two finite sets.}
Theorem~\ref{cg:thm-path-six-equivalence}, with proof on p.~\pageref{cg:thm-path-six-equivalence:proof}, reconstructs a unique independent six from each of the \(1080\) induced three-vertex paths and gives its stabilizer \(\mathfrak S_2\times\mathfrak S_4\), of order \(48\). Proposition~\ref{cg:prop-bibase-path}, proved on p.~\pageref{cg:prop-bibase-path:proof}, gives the exact natural comparison to Grothendieck's bibase and its two marked opposition pairs. Proposition~\ref{cg:prop-cube-transport}, proved on p.~\pageref{cg:prop-cube-transport:proof}, connects the same two-set/four-set data to cube parity, antipodes, the affine coordinate group and the six faces. These inverse constructions identify the corrected \(A_3\) label on source page~134.
\item \textbf{The exact Steiner and omitted-set correspondences.}
Proposition~\ref{cg:prop-root-action}, with proof on p.~\pageref{cg:prop-root-action:proof}, transports the previously proved reflection action to the source's lattice and graph conventions. Proposition~\ref{cg:prop-azygetic-transport}, proved on p.~\pageref{cg:prop-azygetic-transport:proof}, gives inverse equivariant maps between the \(36\) root pairs and double-sixes, and between the \(120\) anisotropic planes and bitriangle images. For the type-I nine-set on \(T\), its three omitted double-sixes use the pairs from \(U\setminus T\); this corrects the first source arrow. Proposition~\ref{cg:prop-steiner-partitions}, with proof on p.~\pageref{cg:prop-steiner-partitions:proof}, identifies the \(40\) Steiner complexes with the \(40\) partitions into three bitriangles, including uniqueness of the partition through each image.
\item \textbf{The partition stabilizer and its three-point action.}
Proposition~\ref{cg:prop-partition-coordinates}, proved on p.~\pageref{cg:prop-partition-coordinates:proof}, recovers the nine-point partition from cross-adjacency components and compares its unused three-set with Grothendieck's outside-orbit set. Corollary~\ref{cg:cor-stabilizer-normality}, with proof on p.~\pageref{cg:cor-stabilizer-normality:proof}, identifies the partition stabilizer \(K\) of order \(1296\) and its bitriangle stabilizer \(H_X\) of order \(432\). The action has image \(\mathfrak S_3\), kernel of order \(216\), and an explicit section. A block transposition fixing \(X\), conjugated by the displayed block cycle, moves \(X\). Thus \(H_X\) is not normal in \(K\), and the source's cyclic-quotient assertion is replaced by the proved equivariant bijection \(gH_X\mapsto gX\) from the three cosets to the three partition members. Moreover, \(N_W(H_X)=H_X\): the bitriangle is the unique invariant nine-element vertex subset of its stabilizer, and the conjugation identity forces every normalizing automorphism to preserve it. The inverse Weyl and graph maps transport this equality in both directions. Thus the only subgroup of \(W\) in which \(H_X\) is normal is \(H_X\) itself.
\item \textbf{Grothendieck's isotropic stabilizers in explicit coordinates.}
Lemma~\ref{c20:quadratic-coefficients}, proved on
p.~\pageref{c20:quadratic-coefficients:proof}, gives the quadratic
coefficient map and its inverse. Theorem~\ref{c20:stabilizer-factorization},
proved on p.~\pageref{c20:stabilizer-factorization:proof}, determines the
stabilizer multiplication, inverse, commutator and diagonal action over
arbitrary rings. Proposition~\ref{c20:flag-kernel}, proved on
p.~\pageref{c20:flag-kernel:proof}, gives the split flag quotient and its
affine kernel. Theorem~\ref{c20:flag-chart}, proved on
p.~\pageref{c20:flag-chart:proof}, identifies that kernel with the open
flag chart by explicit mutually inverse maps. These coordinate
refinements retain Grothendieck's filtration construction and Conrad's
specified block-matrix comparisons.

\item \textbf{Residual ranks and the geometric dimension formulas.}
Proposition~\ref{c20:residual-rank}, proved on
p.~\pageref{c20:residual-rank:proof}, supplies the value-line twisted
polar map, the hyperbolic splitting and its inverse, and the rank
\(\rho=N-2d\). Theorem~\ref{c20:dimensions}, proved on
p.~\pageref{c20:dimensions:proof}, gives all four dimensions with
explicit charts, and evaluates at low rank the expressions with the extra half factors that appear deleted or retouched on scan~153; that reading is uncertain. Proposition~\ref{c20:odd-scalar-quotients}, proved on
p.~\pageref{c20:odd-scalar-quotients:proof}, gives the scalar and quotient
maps. Corollary~\ref{c20:odd-rank-correction}, proved on
p.~\pageref{c20:odd-rank-correction:proof}, proves the corrected ambient
rank \(N=2n+1\). Their determinant input is the human
half-discriminant argument in Lemma~\ref{c20:odd-determinant},
p.~\pageref{c20:odd-determinant:proof}, credited to Grothendieck and
M.~Kneser through Conrad's account.

\item \textbf{Grothendieck's real regular polygons.}
Theorem~\ref{c78:real-affine-classification}, stated on
p.~\pageref{c78:real-affine-classification} and proved on
p.~\pageref{c78:real-affine-classification:proof}, proves the source's
classification by primitive roots of unity modulo inversion.
The centroid, averaged positive definite form, and explicit affine
map with its inverse recover the polygon from its rotation trace;
the finite-group averaging method is credited to Milne.
\item \textbf{The real affine rotation parameter.}
Proposition~\ref{c78:real-period-coordinate}, stated on
p.~\pageref{c78:real-period-coordinate} and proved on
p.~\pageref{c78:real-period-coordinate:proof}, gives the inverse affine
maps comparing Grothendieck's root model with
\(u_\alpha(x,y)=(1-y+\alpha x,x)\).
They transport the marked frame, rotation and reflection, and identify
\(\alpha=\zeta+\zeta^{-1}\) with the earlier real period parameter.
\item \textbf{Both excluded torsion classes.}
Corollary~\ref{c78:real-order-two-correction}, stated on
p.~\pageref{c78:real-order-two-correction} and proved on
p.~\pageref{c78:real-order-two-correction:proof}, removes both
\([0]\) and \([1/2+\mathbb Z]\) from
\((\mathbb Q/\mathbb Z)/\{\pm1\}\) in the source's construction.
The inverse exponential maps and the explicit order-two shear prove the corrected domain; the correction is by Claude Opus 5.5 (Anthropic) at effort max.

\item \textbf{Stellar powers, including infinite polygons.}
Proposition~\ref{c22:stellar-powers}, stated on
p.~\pageref{c22:stellar-powers} and proved on
p.~\pageref{c22:stellar-powers:proof}, gives the exact admissible
powers: \(\gcd(n,r)=1\) for finite order \(n\), and
\(r=\pm1\) for an infinite polygon.
Its inverse cyclic coordinates transport the full automorphism
group and the unique affine-extension property.
\item \textbf{Quadratic weights and the order-four lines.}
Proposition~\ref{c22:quadratic-weights}, stated on
p.~\pageref{c22:quadratic-weights} and proved on
p.~\pageref{c22:quadratic-weights:proof}, gives every cyclic
weight space in \(k[x,y]_{\leq2}\) and every full-dihedral stable
line in the split model.
It treats orders three and four explicitly and compares the
order-four lines with Dunkl's complex coordinates by inverse
polynomial-ring maps.
\item \textbf{Complete quadratic evaluation kernels.}
Proposition~\ref{c22:circumscribed-conics}, stated on
p.~\pageref{c22:circumscribed-conics} and proved on
p.~\pageref{c22:circumscribed-conics:proof}, gives the kernels
of dimensions one, two and three for orders \(n\geq5\),
\(n=4\) and \(n=3\), with explicit coefficient inverses.
The Fourier and Lagrange inverses identify the vertex values
and yield the complete invariant circumscribed-conic list;
the interpolation methods are classical.

\item \textbf{Grothendieck's invariant and the full orbit kernel.}
  Proposition~\ref{c23:quadratic-kernel}, stated on
  p.~\pageref{c23:quadratic-kernel} and proved on
  p.~\pageref{c23:quadratic-kernel:proof}, computes the common invariant
  quadratic and identifies vanishing at five marked vertices with
  vanishing on the entire integer orbit over every commutative ring.
  The coefficient maps retain the exceptional parameter torsion.
  The correction of the symmetric linear term is proved at \S\ref{c23:sf-groth-symmetric-linear-term}, p.~\pageref{c23:sf-groth-symmetric-linear-term}.
\item \textbf{The unique conic and the two exceptional orbits.}
  Theorem~\ref{c23:unique-conic}, stated on
  p.~\pageref{c23:unique-conic} and proved on
  p.~\pageref{c23:unique-conic:proof}, gives the full field kernels for
  the triangle, square, and all larger orbits.  Grothendieck's orbit
  has a unique circumscribed conic exactly for
  \(\alpha\notin\{0,-1\}\), equivalently at least five vertices.
  The explicit arc, pencil, and homogenization maps transport Godsil's
  five-point theorem.  The corrected marginal parameter is at
  \S\ref{c23:sf-groth-conic-exception},
  p.~\pageref{c23:sf-groth-conic-exception}.
\item \textbf{The affine and split determinant factors.}
  Proposition~\ref{c23:determinant-transport}, stated on
  p.~\pageref{c23:determinant-transport} and proved on
  p.~\pageref{c23:determinant-transport:proof}, carries the Vandermonde
  formula to the Laurent evaluation matrix and then compares it with
  Grothendieck's affine five-point determinant.  The affine inverse,
  scalar equation multiplier, and quotient-basis determinant give
  every additional factor with its sign.  The method is that of Lynn and the DLMF.

\item \textbf{Grothendieck's integral B\'ezout coefficient and the two sign conventions.}
  Proposition~\ref{rf:prop-bezout-conventions}, stated on
  p.~\pageref{rf:prop-bezout-conventions} and proved on
  p.~\pageref{rf:prop-bezout-conventions:proof}, gives the corrected
  integral coefficient at every integer index. The involutory sign
  map compares the manuscript convention with that of \citep[p.~209]{Hua2026}, including their
  adjacent products, both B\'ezout rows, and their quotient rings.
  It identifies the period schemes already treated in
  Lemma~\ref{rf:lem-period-closure} and
  Theorem~\ref{rf:thm-period-rings}, including their nonreduced structure.
\item \textbf{The coefficient on Grothendieck's scan~114.}
  At Correction~\ref{rf:sf-bezout-coefficient},
  p.~\pageref{rf:sf-bezout-coefficient}, the displayed pair is checked
  to give \(1+U^2\) at the third index. Replacing the final polynomial
  in its first coefficient by \(F_n\) gives the unit identity.
  The overwritten coefficient letters leave the intended revision uncertain. See \citep[Counterexample~42.2, p.~210]{Hua2026} for the calculation at \(n=4\). The closure theorem still holds.
\item \textbf{The terminal equality on Grothendieck's scan~113.}
  The final calculation in Correction~\ref{rf:sf-bezout-terminal},
  p.~\pageref{rf:sf-bezout-terminal}, ends the argument with
  \(F_n(\alpha)=1\). Multiplying the corrected unit relation by
  \(F_n(\alpha)\) gives zero. The triangle at \(\alpha=-1\)
  verifies the repaired conclusion.
\item \textbf{The Laurent multiplier on Grothendieck's scan~111.}
  At Correction~\ref{rf:sf-bezout-laurent},
  p.~\pageref{rf:sf-bezout-laurent}, multiplication by \(T^{-2}\),
  with inverse multiplication by \(T^2\), carries the displayed sum to
  \(T^{-2}+1+T^2=U^2-1\). At \(T=2\), the original and corrected
  values are \(21\) and \(21/4\). The neighboring general formula and the period-polynomial calculation remain valid.

\item \textbf{Prime reduction and changes of step.}
  Proposition~\ref{rf:prop-trace-reduction-exact}
  (p.~\pageref{rf:prop-trace-reduction-exact}, proof on
  p.~\pageref{rf:prop-trace-reduction-exact:proof})
  gives the multiplicity of each trace root after reduction.
  In the manuscript the exponent is halved at the two fixed
  points of inversion already on scan~125. See the discussion
  of the \hyperref[rf:sf-trace-prime-power-exponent]{exponent},
  the \hyperref[rf:sf-trace-prime-centers]{centers \(2,-2\)}
  and the \hyperref[rf:sf-trace-overwritten-doubling]{signs under doubling}.
  The three editorial comparisons are by Claude Opus 5.5
  (Anthropic) at effort max. The overwritten letters and
  the first glyph of the coprimality condition remain uncertain.

  Grubb's factorizations \citep[pp.~361, 364]{rfGrubb2014}
  give the \hyperref[rf:eq-grubb-all]{product for every step}.
  Proposition~\ref{rf:prop-trace-composition-endpoints}
  (p.~\pageref{rf:prop-trace-composition-endpoints}, proof on
  p.~\pageref{rf:prop-trace-composition-endpoints:proof})
  gives the quotient for consecutive prime powers. At input
  index two this quotient is a square. See
  \S\ref{rf:sec-trace-source-repairs} for the scope of the
  cosine formulas and their applications to evenness.

\item \textbf{The finite sign quotients and their polyhedral actions.}
  Theorem~\ref{bt:thm-finite-sign-quotients}, stated on
  p.~\pageref{bt:thm-finite-sign-quotients} and proved on
  p.~\pageref{bt:thm-finite-sign-quotients:proof}, identifies the two
  quotients with \(S_4\times C_2\) and \(A_5\times C_2\).
  The complete matrix coordinates, inverse maps and column stabilizers
  lead to the full octahedral and icosahedral actions in
  Propositions~\ref{bt:prop-octahedral-column-realization} and
  \ref{bt:prop-icosahedral-column-realization}.
\item \textbf{The exact manuscript and projective comparisons.}
  Propositions~\ref{bt:prop-source-finite-sign-quotient} and
  \ref{bt:prop-integral-sign-reduction} give the coordinate and
  integral-reduction correspondences. Proposition~\ref{bt:prop-five-projective-comparison},
  with proof on p.~\pageref{bt:prop-five-projective-comparison:proof},
  identifies \(\operatorname{PGL}_2(\mathbb F_5)\) with \(S_5\)
  and computes the central kernel and alternating image of the natural
  map from the determinant-sign quotient. The shared source finding
  on p.~\pageref{bt:sf-finite-sign-groups} retains the finite-name
  qualification and the exact surviving source conclusions.

\item \textbf{The quotient structures and their primitive-column actions.}
  Theorem~\ref{bt:thm-finite-sign-quotients} is stated on
  p.~\pageref{bt:thm-finite-sign-quotients}; its proof is on
  p.~\pageref{bt:thm-finite-sign-quotients:proof}.
\item \textbf{Primitive columns and the faithful quotient action.}
  Proposition~\ref{bt:prop-primitive-action-kernel} is stated on
  p.~\pageref{bt:prop-primitive-action-kernel}; its proof is on
  p.~\pageref{bt:prop-primitive-action-kernel:proof}.
\item \textbf{The complete group over \(\mathbb Z/4\mathbb Z\).}
  Proposition~\ref{bt:prop-four-sign-quotient} is stated on
  p.~\pageref{bt:prop-four-sign-quotient}; its proof is on
  p.~\pageref{bt:prop-four-sign-quotient:proof}.
\item \textbf{Five centralizers give the alternating group.}
  Proposition~\ref{bt:prop-five-determinant-one} is stated on
  p.~\pageref{bt:prop-five-determinant-one}; its proof is on
  p.~\pageref{bt:prop-five-determinant-one:proof}.
\item \textbf{The full determinant-sign group over the field.}
  Proposition~\ref{bt:prop-five-sign-quotient} is stated on
  p.~\pageref{bt:prop-five-sign-quotient}; its proof is on
  p.~\pageref{bt:prop-five-sign-quotient:proof}.
\item \textbf{The column actions and their complete stabilizers.}
  Proposition~\ref{bt:prop-finite-column-actions} is stated on
  p.~\pageref{bt:prop-finite-column-actions}; its proof is on
  p.~\pageref{bt:prop-finite-column-actions:proof}.
\item \textbf{The centers of the matrix groups and their quotients.}
  Proposition~\ref{bt:prop-finite-sign-centers} is stated on
  p.~\pageref{bt:prop-finite-sign-centers}; its proof is on
  p.~\pageref{bt:prop-finite-sign-centers:proof}.
\item \textbf{The full octahedral action.}
  Proposition~\ref{bt:prop-octahedral-column-realization} is stated on
  p.~\pageref{bt:prop-octahedral-column-realization}; its proof is on
  p.~\pageref{bt:prop-octahedral-column-realization:proof}.
\item \textbf{The full icosahedral action and its rotations.}
  Proposition~\ref{bt:prop-icosahedral-column-realization} is stated on
  p.~\pageref{bt:prop-icosahedral-column-realization}; its proof is on
  p.~\pageref{bt:prop-icosahedral-column-realization:proof}.
\item \textbf{Coordinate maps to the manuscript objects.}
  Proposition~\ref{bt:prop-source-finite-sign-quotient} is stated on
  p.~\pageref{bt:prop-source-finite-sign-quotient}; its proof is on
  p.~\pageref{bt:prop-source-finite-sign-quotient:proof}.
\item \textbf{The full finite image of the integral action.}
  Proposition~\ref{bt:prop-integral-sign-reduction} is stated on
  p.~\pageref{bt:prop-integral-sign-reduction}; its proof is on
  p.~\pageref{bt:prop-integral-sign-reduction:proof}.
\item \textbf{Projectivization and the symmetric-group comparison.}
  Proposition~\ref{bt:prop-five-projective-comparison} is stated on
  p.~\pageref{bt:prop-five-projective-comparison}; its proof is on
  p.~\pageref{bt:prop-five-projective-comparison:proof}.

\item \textbf{The double cone and its two poles.}
  Lemma~\ref{bt:lem-double-cone} distinguishes equal links from
  equal neighbor sets. Proposition~\ref{tri:torus-faces} exhibits
  the difference on a torus. On a double cone the fibers agree.
  Theorem~\ref{bt:thm-star-fiber-involution}
  (proof on p.~\pageref{bt:thm-star-fiber-involution:proof})
  determines their orbit involution. Propositions~\ref{bt:prop-cent}
  and~\ref{bt:prop-twist} compute the centralizers and show exactly
  when a change at one endpoint gives a second polygon.
  See \hyperref[bt:sf-star-variable-repair]{the two readings
  of the star relation} and \hyperref[bt:sf-polygon]{the
  restriction on the polygon order}.

\item \textbf{Recovering a family from its faces.}
  Theorem~\ref{tri:thm-common} (p.~\pageref{tri:thm-common})
  proves finiteness of the admissible twists and equality of the
  automorphism groups even on locally finite infinite surfaces
  with every graph triangle filled. A single union of faces can
  come from \(36\) different families on ten labeled vertices.
  Theorem~\ref{tri:thm-union} (p.~\pageref{tri:thm-union}) counts
  them and gives the corresponding formula for larger double cones.

\item \textbf{A compatible change can destroy every triangle.}
  On a regular orientable surface the full and direct groups can
  have the same commuting involution, moving each vertex by
  distance five. Theorem~\ref{tri:thm-no-triangles}
  (p.~\pageref{tri:thm-no-triangles}) answers the question on
  cote~79, scans~117--118.

\item \textbf{The scalar between two stars.}
  A single marked pair recovers the unit up to sign. Without
  the pair, Theorem~\ref{ivt:star-origins}
  (p.~\pageref{ivt:star-origins}) determines the exact ambiguity.
  Example~\ref{ivx:star-four} exhibits the loss even of the square.

\item \textbf{Lifting graph symmetries.}
  When several gauges give the same graph,
  Proposition~\ref{ivp:gauge-pullback}
  (p.~\pageref{ivp:gauge-pullback}) gives the exact lifting
  condition. In Example~\ref{ivx:lift-four} on \(32\) vertices
  an involution has two lifts, both of order four.

\item \textbf{When the polygons give a surface.}
  Proposition~\ref{tri:prop-uniform} gives the multiplication law
  for the uniform exponent under centrality and transitivity.
  At valences seven, eight and ten the local power operation alone
  can leave an edge with too few triangles. Theorem~\ref{tri:thm-no-power}
  (p.~\pageref{tri:thm-no-power}) gives finite examples and the two
  possible lifts to check over each candidate for a third vertex.
\item \textbf{Scalar intersections in an edge stabilizer.}
  Proposition~\ref{btri:prop-scalar-stabilizer-intersections}, stated on
  p.~\pageref{btri:prop-scalar-stabilizer-intersections} and proved on
  p.~\pageref{btri:proof-scalar-stabilizer-intersections}, gives
  \(T_0\cap T_1=\mathfrak z\), \(T_0\cap Z=Z\cap T_1=\{1\}\),
  and the inverse maps for \(T_i\times Z\simeq T\).
  Example~\ref{btri:ex-tetrahedral-edge-stabilizer} gives a tetrahedral
  counterexample to the manuscript's common-intersection formula even
  when the specified subgroup acts simply transitively on oriented
  edges; its proof begins on
  p.~\pageref{btri:proof-tetrahedral-edge-stabilizer}.
\item Pencil arrangements have explicit vertex and line-incidence sets.
The \(I_N\) family has \(N\) vertices and \(N-1\) bigonal line
polygons. Two pencils with an admissible joining member have \(pq+2\)
vertices and exactly one bigonal line polygon
(Proposition~\ref{arr:prop-pencil-counts},
p.~\pageref{arr:prop-pencil-counts}; proof,
p.~\pageref{arr:proof-pencil-counts}).
\item The realized sign vectors of a finite real hyperplane system form
an upper set exactly when the active linear forms are independent at
every nonzero vector. Stratum closures are always given by the lower
order on the realized signs. A fourth plane transverse to the common
line of three planes shows that upward closure can fail even
for an essential arrangement. Nonempty bounded families still
admit the corresponding joins and meets
(Proposition~\ref{arr:prop-sign-upper-set},
p.~\pageref{arr:prop-sign-upper-set}; proof,
p.~\pageref{arr:proof-sign-upper-set};
Example~\ref{arr:ex-sign-extension-failure},
p.~\pageref{arr:ex-sign-extension-failure}, and
Proposition~\ref{arr:prop-bounds}, p.~\pageref{arr:prop-bounds}).
\item Ordered general-position arrangements of five projective lines
have the exact parameter space
\(uv(u-1)(v-1)(u-v)\ne0\); forgetting labels gives its explicit
finite permutation quotient. Their common cell poset has one
pentagon, five quadrilaterals, and five triangles, with dihedral
automorphism group of order ten
(Propositions~\ref{arr:prop-five-line-parameters}
and~\ref{arr:prop-five-line-cells},
pp.~\pageref{arr:prop-five-line-parameters}
and~\pageref{arr:prop-five-line-cells}; proofs,
pp.~\pageref{arr:proof-five-line-parameters}
and~\pageref{arr:proof-five-line-cells}).
\item \textbf{Recognizing the polygons of a projective arrangement.}
With at least three vertices on every line, agreement of the
triangle parities from fourth lines suffices except for the
Fano plane. The parity condition is that of
\citet[Corollary~2, p.~27]{arrGRS}. The direct argument
treats a Fano subconfiguration too. The Fano plane itself
fails the half-turn rule at a triple point. This gives the
simplification suggested on cote~80,
scan~55, and implies the Euler count there
(Theorem~\ref{arr:thm-realization}, p.~\pageref{arr:thm-realization},
with the row argument on p.~\pageref{arr:par-row} and
the representation on p.~\pageref{arr:proof-realization},
and Corollary~\ref{arr:cor-euler}).
\item \textbf{The invariant determinant of a quaternion algebra.}
Theorem~\ref{qd:thm-determinant-orientation}, stated on
p.~\pageref{qd:thm-determinant-orientation} and proved on
p.~\pageref{qd:thm-determinant-orientation:proof}, supplies the
tensor-determinant maps, their inverse trivializations, the exact
comparison with the unsquared dual pairing, and the invariant
trace-kernel orientation. It proves descent from rank-two matrix
algebras in every characteristic. The source finding on
p.~\pageref{qd:sf-determinant-exponents} records the missing
rank-two exponents while preserving the source's final unit.
\item \textbf{The exact smoothness open of the ternary conic.}
Theorem~\ref{cp:thm-smooth-conic-open}, stated on
p.~\pageref{cp:thm-smooth-conic-open} and proved on
p.~\pageref{cp:thm-smooth-conic-open:proof}, identifies the
parameter product in every characteristic. The integral basis
change, characteristic-two radical and inverse localization maps
give the exact comparison with the source's polar determinant and
the two written parameter opens. The source finding is on
p.~\pageref{cp:sf-parameter-factor}.
\item \textbf{Homotopy domination and Euler-characteristic finiteness.}
Theorem~\ref{eh:thm-homotopy-domain}, stated on
p.~\pageref{eh:thm-homotopy-domain} and proved on
p.~\pageref{eh:thm-homotopy-domain:proof}, constructs the split
cohomology maps of a domination and the inverse maps of a homotopy
equivalence. Proposition~\ref{eh:prop-arrow-counterexample}
computes the two-point example that excludes the converse to the
implication on scan~56. The source finding is on
p.~\pageref{eh:sf-homotopy-arrows}.
\item The sphere recurrence has equality
\(\chi(S^n)=2-\chi(S^{n-1})\). Euclidean space has ordinary
Euler characteristic \(1\) and compact-support Euler characteristic
\((-1)^n\), with an explicit one-point compactification and the
support-forgetting cohomology map
(Proposition~\ref{eul:prop-spheres-supports},
p.~\pageref{eul:prop-spheres-supports}; proof,
p.~\pageref{eul:proof-spheres-supports}).
\item A finite cellular filtration gives
\(\chi_c(Y;\mathcal L)=\operatorname{rank}(\mathcal L)\chi_c(Y)\)
and the compact-support Leray multiplication formula. A two-sheeted
cover of a ray carrying projective planes has cohomologically finite
base and fiber but infinite-dimensional compact-support cohomology
upstairs, proving the failure of the unrestricted finiteness assertion
(Proposition~\ref{eul:prop-local-system-cells},
p.~\pageref{eul:prop-local-system-cells}; proof,
p.~\pageref{eul:proof-local-system-cells};
Example~\ref{eul:ex-infinite-projective-ray},
p.~\pageref{eul:ex-infinite-projective-ray}; proof,
p.~\pageref{eul:proof-infinite-projective-ray}).
\item \textbf{Tensor powers, horizontal connections and projective coefficients.}
Theorem~\ref{tp:thm-tensor-projective}, stated on
p.~\pageref{tp:thm-tensor-projective} and proved on
p.~\pageref{tp:thm-tensor-projective:proof}, gives all nonzero tensor
degrees, the local inverse maps and the precise coordinate fibers.
The quadratic difference and its power invariance fix the two input
variables. The original degree-one label and the variable slip are discussed in the source finding on p.~\pageref{tp:sf-source-tensor}.
\item \textbf{The exact Hom base-change obstructions.}
Theorem~\ref{hb:thm-obstructions}, on
p.~\pageref{hb:thm-obstructions} with proof on
p.~\pageref{hb:thm-obstructions:proof}, computes the kernel and
cokernel of the Hom tensor comparison by its two connecting maps.
The periodic resolution over \(k[x,y]/(xy)\) proves the need for the
boundary-module obstruction. Coefficient changes are related by
explicit cochain maps; the source finding is on
p.~\pageref{hb:sf-source-complex}.
\item \textbf{Generic Tor vanishing over nonreduced bases.}
Theorem~\ref{gf:thm-generic-tor}, stated on
p.~\pageref{gf:thm-generic-tor} and proved on
p.~\pageref{gf:thm-generic-tor:proof}, constructs one dense open for
all regular sequences and each specified finite family of coherent
modules. Its nilradical and Koszul comparison maps give the coherent
Hom corollary~\ref{gf:cor-hom-regular-sequence}. The source's
coefficient-letter correction and its exact transport map appear
on p.~\pageref{gf:sf-source-coefficient}.
\item The regular representation of \(C_p\) has total Chern class
\(1-\xi^{p-1}\). Its multiples and their restrictions give
explicit nonzero classes in
\(H^{2N(|G|/p)(p-1)}(BG;\mathbb Z)_{(p)}\), with the exact
sign and multiplicity retained
(Proposition~\ref{crg:prop-regular-chern},
p.~\pageref{crg:prop-regular-chern}; proof,
p.~\pageref{crg:proof-regular-chern}).
\item The surface decomposition around an embedded connected graph gives
\(g-1=\tfrac12\sum_j(2g_j-2+\nu_j)+\tfrac12(\lambda-1)\).
On a torus, all complementary genera vanish exactly when the graph
is not contained in a disk; an interval in a coordinate disk supplies
the explicit exception to the unrestricted note
(Propositions~\ref{sge:prop-graph-euler}
and~\ref{sge:prop-torus-face-genus},
pp.~\pageref{sge:prop-graph-euler}
and~\pageref{sge:prop-torus-face-genus}; proofs,
pp.~\pageref{sge:proof-graph-euler}
and~\pageref{sge:proof-torus-face-genus}).
\item On the three-punctured sphere, the positive peripheral
subgroup of \(\operatorname{Out}(F_2)\) is exactly the
orientation-preserving homeomorphism image and is \(S_3\).
The explicit maps \(a\mapsto ab^n,\ b\mapsto b\) give
infinitely many bare homotopy markings outside the geometric
markings, including after quotient by biholomorphisms
(Proposition~\ref{pmc:prop-peripheral-markings},
p.~\pageref{pmc:prop-peripheral-markings}; proof,
p.~\pageref{pmc:proof-peripheral-markings}).
\item The punctured real projective plane has orientation cover
\(\mathbb C^*\) and universal cover \(\mathbb C\), with
deck generator \(w\mapsto-\overline w+\pi i\).
The quotient inverses, multiplication by two on fundamental
groups, and orientation character identify both coverings
exactly (Proposition~\ref{pmc:prop-projective-plane-covers},
p.~\pageref{pmc:prop-projective-plane-covers}; proof,
p.~\pageref{pmc:proof-projective-plane-covers}).
\item A compact conformal group on the sphere has an invariant
round metric, unique exactly when the group has no common
fixed point. Positive Hermitian matrices give the full
invariant metric space and all its inverse parameter maps;
a Klein-four action exhibits the failure of uniqueness when
invariance is omitted
(Proposition~\ref{ism:prop-invariant-round-metrics},
p.~\pageref{ism:prop-invariant-round-metrics}; proof,
p.~\pageref{ism:proof-invariant-round-metrics};
Example~\ref{ism:ex-unrestricted-metric}).
\item \textbf{The missing-point criterion for open Riemann surfaces.}
Theorem~\ref{oc:thm-open-complements}, stated on
p.~\pageref{oc:thm-open-complements} and proved on
p.~\pageref{oc:thm-open-complements:proof}, gives the full exceptional
list for a connected open inclusion, including infinite complements.
The coordinate inverses, lattice coverings and Picard lifting argument
establish every case. The source's reversed set difference is checked
on p.~\pageref{oc:sf-complement-order}.
\item \textbf{All four splittings of the octahedral normalizer.}
Theorem~\ref{of:thm-splittings}, stated on
p.~\pageref{of:thm-splittings} and proved on
p.~\pageref{of:thm-splittings:proof}, gives the projective and signed
matrix maps in both directions. Each opposite pair of faces gives
one of the four sections of the normalizer quotient. Its stabilizer
has order six; the stabilizer of either chosen face is the explicitly
identified order-three subgroup. The original wording and its earlier
inserted reference to pairs of faces are read on
p.~\pageref{of:sf-single-face}.
\item \textbf{The exact groupoid of paired octahedral configurations.}
Theorem~\ref{og:thm-paired-groupoids}, stated on
p.~\pageref{og:thm-paired-groupoids} and proved on
p.~\pageref{og:thm-paired-groupoids:proof}, constructs the inverse
object and morphism maps for Klein subgroups, their normalizers and
paired six-point configurations. Harmonic complements recover the
pairs outside characteristic five. In characteristic five, the five
pairings and the precise inclusion of automorphism groups describe
the forgetful functor. Choosing a square root of \(-1\) gives the
oriented-octahedron equivalence, with its dependence on that choice
proved explicitly. The source scope is recorded on
p.~\pageref{og:sf-paired-scope}.
\item Involutions on modules without two-torsion are described
exactly by their two eigenspaces and an isomorphism between
submodules of their reductions modulo two. The reconstruction
and its maps are explicit. A connected domain example shows
that the source's rank-one invertibility assertion needs
more than connectedness in its stated scope
(Propositions~\ref{igl:prop-eigenspace-gluing}
and~\ref{igl:prop-rank-one-scope},
pp.~\pageref{igl:prop-eigenspace-gluing}
and~\pageref{igl:prop-rank-one-scope}; proofs,
pp.~\pageref{igl:proof-eigenspace-gluing}
and~\pageref{igl:proof-rank-one-scope}).
\item Over a PID \(k\) with \(2\ne0\) and \(k/2k\) a field, the nonsplit
rank-two involution classes are indexed by
\((k/2k)^\times/\operatorname{im}(k^\times)\).
The explicit conjugating matrices give one nonsplit class
over \(\mathbb Z\) and three over
\(\mathbb Z[(1+\sqrt{-11})/2]\)
(Proposition~\ref{igl:prop-integral-conjugacy},
p.~\pageref{igl:prop-integral-conjugacy}; proof,
p.~\pageref{igl:proof-integral-conjugacy}).
\item The archival rank-two extension duality has endpoint
maps \(-1\) on its invertible kernel and \(+1\) on
its quotient. Its choice-independent inverse and the
endpoint-preserving pushout comparison are proved over
every characteristic
(Proposition~\ref{etd:prop-twisted-duality},
p.~\pageref{etd:prop-twisted-duality}; proof,
p.~\pageref{etd:proof-twisted-duality}).
\item \textbf{The binary polar identity in every characteristic.}
Theorem~\ref{bp:thm-polar-identity}, stated on
p.~\pageref{bp:thm-polar-identity} and proved on
p.~\pageref{bp:thm-polar-identity:proof}, constructs the determinant
transport and its inverse and proves
\(Q_N(\varphi_N(x))=-N(x)\delta_N\) over every commutative ring.
It includes the exact extension-coordinate comparison and an integer
sign witness. The original late formula already has the correct
minus sign; its relation to the earlier displays is given on p.~\pageref{bp:sf-polar-sign}.
\item \textbf{The tensor involution and the universal injection criterion.}
Theorem~\ref{bp:thm-tensor-norm}, stated on
p.~\pageref{bp:thm-tensor-norm} and proved on
p.~\pageref{bp:thm-tensor-norm:proof}, constructs the norm operator's
factorization through the rank-two pushout. The ideal
\((2,t_1,t_2)\) gives its exact criterion for universal injectivity,
and the proof recovers every invariant by explicit coefficient maps.
The original cancellation and subsequent live construction are
recorded on p.~\pageref{bp:sf-restarted-transpose}.
\item \textbf{The perfect duality of the two tensor pushouts.}
Theorem~\ref{bp:thm-paired-pushouts}, stated on
p.~\pageref{bp:thm-paired-pushouts} and proved on
p.~\pageref{bp:thm-paired-pushouts:proof}, supplies both boundary
quotients, their universal maps and the full descended pairing.
Explicit inverse duality maps identify both transpose operators in
all characteristics and after arbitrary change of base. The source
notations and the actual endpoint identifications are recorded on
p.~\pageref{bp:sf-paired-pushouts}.
\item The integral quadratic product is constructed over every
base ring, with explicit inverse changes of generators,
the cocycle maps, determinant line, product discriminant,
and its exact comparison with the module pushout and
Voight's shifted generator. Two square-zero algebras on
\(\mathbb P^1\) show why the specified transition maps
are needed for global uniqueness
(Propositions~\ref{qap:prop-integral-product}
and~\ref{qap:prop-local-gluing-data},
pp.~\pageref{qap:prop-integral-product}
and~\pageref{qap:prop-local-gluing-data}; proofs,
pp.~\pageref{qap:proof-integral-product}
and~\pageref{qap:proof-local-gluing-data}).
\item The tensor comparison has kernel
\(\operatorname{Ann}(2,b_1,b_2)U\). Its universal
injectivity is equivalent to the local unit-ideal
criterion, and its inverse onto the invariant algebra
is explicit. The family over \(\mathbb Z[t]\) proves
the exact effect of specialization on this comparison
(Proposition~\ref{qap:prop-invariant-algebra},
p.~\pageref{qap:prop-invariant-algebra}; proof,
p.~\pageref{qap:proof-invariant-algebra}).
\item The universal relative trace has basis values
\((2,-b_1,-b_2,U+b_1b_2)\), and its two composites
are the symmetrizer and multiplication by two.
Explicit inverse algebra maps identify it with the
ordinary multiplication trace on either input
discriminant open. A dual-number example proves that
the universal map also persists for a nonprojective
relative module
(Proposition~\ref{qap:prop-relative-trace},
p.~\pageref{qap:prop-relative-trace}; proof,
p.~\pageref{qap:proof-relative-trace}).
\item The canonical trace modulo two on the determinant
line is reconstructed through
\(\mathcal S/\mathcal O_X\xrightarrow{\sim}\det\mathcal S\).

\item \textbf{The quadratic relative norm and its exact uniqueness data.}
Theorem~\ref{rn:thm-quadratic-norm}, stated on
p.~\pageref{rn:thm-quadratic-norm} and proved on
p.~\pageref{rn:thm-quadratic-norm:proof}, constructs the norm
through the product of two quadratic algebras over every
commutative base. It gives the full coefficient formula,
polarization, pure-tensor values and inverse basis transitions.
Example~\ref{rn:ex-image-uniqueness} computes why its image in
the tensor algebra alone does not determine it. The source
qualification is on p.~\pageref{rn:sf-lift-uniqueness}.
\item \textbf{A multiplicative determinant law through a nonflat algebra.}
Theorem~\ref{rn:thm-polynomial-law}, stated on
p.~\pageref{rn:thm-polynomial-law} and proved on
p.~\pageref{rn:thm-polynomial-law:proof}, proves
multiplicativity and constructs the norm on every coefficient
algebra with a presentation-independent formula. It gives the
degree-two characteristic polynomial, its Cayley--Hamilton
identity, and the exact comparison with ordinary determinant
and trace on the locally free rank-two locus. An explicit
tensor of an ideal inclusion proves nonflatness of a concrete
example. Source and literature scopes are recorded on
p.~\pageref{rn:sf-law-scope}.
\item \textbf{Trace and norm transitivity with the partial involutions.}
Theorem~\ref{rn:thm-towers}, stated on
p.~\pageref{rn:thm-towers} and proved on
p.~\pageref{rn:thm-towers:proof}, gives every partial and total
conjugation map and proves both tower identities over arbitrary
bases. Explicit evaluation isomorphisms, with interpolation
inverses, establish the determinant identity before universal
coefficient descent. The source's four-conjugate argument and
the scope of its trace assertion are recorded on
p.~\pageref{rn:sf-tower-scope}.
\paragraph{Quasi-quadratic scalars and conjugation.}
We prove that each element of the scalar kernel satisfies
\(2\lambda=\lambda^2=0\), and identify the norm's multiplicativity
defect in that kernel.  Polarization gives an involutive algebra
automorphism, while norm invariance already holds for the underlying
quadratic module with a vector of norm one.  The explicit example
\(\mathbb F_2[e,f]/(e^2,f^2)\to\mathbb F_2\) has a nonflat target
and \((\ker\alpha)^2=(ef)\ne0\); its norm extends by the square
map after every scalar extension.  All statements and their exact
maps are proved in Propositions~\ref{qq:prop-scalar-kernel}--
\ref{qq:prop-norm-invariance} and Example~\ref{qq:ex-nonflat-kernel},
pages~\pageref{qq:prop-scalar-kernel}--\pageref{qq:ex-nonflat-kernel}.
\item The norm relation reconstructs twice the product
from the pointed quadratic module. When two is invertible,
it reconstructs the product itself and makes every given
pointed quadratic isometry an algebra isomorphism, with
the same inverse map
(Proposition~\ref{qac:prop-product-reconstruction},
p.~\pageref{qac:prop-product-reconstruction}; proof,
p.~\pageref{qac:proof-product-reconstruction}).
\item A unital multiplicative homogeneous quadratic norm
always satisfies
\(\phi(x,y)=t(x)t(y)-t(xy)=t(x\sigma(y))\),
including noninjective scalar maps. The reduced norm
relation and involution axioms alone give equality
only after applying the scalar map, as shown by an
explicit example over \(\mathbb Z/4\)
(Proposition~\ref{qac:prop-scalar-polar-identity},
p.~\pageref{qac:prop-scalar-polar-identity}; proof,
p.~\pageref{qac:proof-scalar-polar-identity}).
\item The five numbered recap axioms hold on the
sixteen-element algebra
\(\mathbb F_2[e,f]/(e^2,f^2)\) with
\(t(a+be+cf+def)=2a\) and
\(n(a+be+cf+def)=a+2d\), while this norm
fails multiplicativity even on units. The full
defect is computed for every pair of elements,
and the five axioms persist as identities of
natural quadratic laws under every base change
(Proposition~\ref{qac:prop-five-axiom-counterexample},
p.~\pageref{qac:prop-five-axiom-counterexample}; proof,
p.~\pageref{qac:proof-five-axiom-counterexample}).
\item \textbf{The optional towers as identities of polynomial laws.}
Theorem~\ref{qi:thm-optional-towers}, stated on
p.~\pageref{qi:thm-optional-towers} and proved on
p.~\pageref{qi:thm-optional-towers:proof}, specifies the
scalar-extension maps and the degree of both norm laws.
An injective example of ranks two and four disproves
deduction of either tower from the five weak axioms.
The same theorem identifies the ordinary rank-two norm
and proves its tower by an explicit block determinant
identity over arbitrary rings. The source's optional status
and the rank-zero boundary are recorded on
p.~\pageref{qi:sf-optional-towers}.
\item \textbf{Three involutions and the generated subalgebra.}
Proposition~\ref{qi:prop-three-involutions}, stated on
p.~\pageref{qi:prop-three-involutions} and proved on
p.~\pageref{qi:prop-three-involutions:proof}, proves the
pairwise product identities and constructs the exact
quotient action. It identifies the generated subalgebra
on which product one is automatic and gives a full example
where the product acts nontrivially on the ambient algebra.
The source's deleted and renewed conditions are retained
on p.~\pageref{qi:sf-three-involutions}.
\item \textbf{The tensor quotient and the six trace interfaces.}
Proposition~\ref{qi:prop-interface-squares}, stated on
p.~\pageref{qi:prop-interface-squares} and proved on
p.~\pageref{qi:prop-interface-squares:proof}, supplies
the quotient isomorphism and its presentation inverse,
the exact trace and conjugation squares, and all their
kernel statements. Fully checked examples realize
noninjective maps, proper generated subalgebras, arbitrary
rank and a tensor kernel with individually invertible
structure maps. The primary diagram's trace subscript
is recorded on p.~\pageref{qi:sf-interface-subscript}.
\item Proposition~\ref{tnc:prop-norm-interface}, with its
proof on page~\pageref{tnc:proof-norm-interface}, proves
that a normalized quadratic norm restriction gives the
trace and conjugation interface, and that its tensor
norm diagram commutes after every base change. The
proof supplies the tensor associativity maps and
their inverses over arbitrary modules.
\item Proposition~\ref{tnc:prop-three-traces}, with its
proof on page~\pageref{tnc:proof-three-traces}, gives
the exact three-trace identity and proves its
equivalence with the product-one relation on the
three involutions. It records scalar-image equality
before the faithful-scalar or common-trace passage.
\item Proposition~\ref{tnc:prop-quartic-norm}, with its
proof on page~\pageref{tnc:proof-quartic-norm}, constructs
the common normalized multiplicative quartic norm.
Its explicit polynomial-coefficient argument extends
the equality and multiplicativity to every base change,
including those that destroy scalar injectivity,
and proves the three-relative-norm product formula.
\item The even subgroup of \(\mathbb F_2^3\) acts through
the three relative involutions, and the tensor multiplication
map is equivariant. A split quadratic example proves the
obstruction to extending that action to all three independent
factor conjugations, through the exact tensor kernel
(Proposition~\ref{tqp:prop-even-action},
p.~\pageref{tqp:prop-even-action}; proof,
p.~\pageref{tqp:proof-even-action}).
\item The two parenthesizations of the triple quadratic
product are identified by their generators and gluing maps.
Its universal invariant comparison holds exactly where
\((2,t_1t_2,t_1t_3,t_2t_3)\) is the unit ideal.
The kernel and the inverse on invariants are explicit
over every base ring
(Proposition~\ref{tqp:prop-triple-invariants},
p.~\pageref{tqp:prop-triple-invariants}; proof,
p.~\pageref{tqp:proof-triple-invariants}).
\item The scalar section sought on cote~84 is constructed
in every characteristic under the stated compatible data
and faithful scalar map. Its value on the triple-product
generator is the common trace of the product of the three
input generators. The full factorization, gluing and
base-change maps are proved, including the source's
characteristic-two boundary where the invariant algebra
is larger than the scalars
(Theorem~\ref{tqp:thm-scalar-section},
p.~\pageref{tqp:thm-scalar-section}; proof,
p.~\pageref{tqp:proof-scalar-section}).
\item \textbf{The invariant scalar map and its explicit inverse.}
Proposition~\ref{ep:prop-invariant-scalars}, stated on
p.~\pageref{ep:prop-invariant-scalars} and proved on
p.~\pageref{ep:prop-invariant-scalars:proof}, gives
\(\alpha T=1+\sigma_1+\sigma_2+\sigma_3\) and
\(T\alpha=4\). When two is invertible, \(T/4\) is the
inverse of the scalar map onto the invariants and gives
an explicit trace-kernel splitting. A square-zero example
checks the characteristic-two boundary through all weak
trace and norm maps. The source relation and its
qualifications appear on p.~\pageref{ep:sf-invariant-four}.
\item \textbf{The complete étale parity-fiber classification.}
Theorem~\ref{ep:thm-etale-parity}, stated on
p.~\pageref{ep:thm-etale-parity} and proved on
p.~\pageref{ep:thm-etale-parity:proof}, identifies the
iterated quadratic product with the even-conjugation
invariant algebra. It classifies the three-interface
algebras by actual sections of this quadratic étale
algebra. Explicit splitting maps, parity coordinates,
pair-projection inverses, and faithful flat descent
prove the quotient description, its converse, its
morphisms and arbitrary scalar-extension compatibility.
The source scope and the unresolved set-builder glyph
are recorded on p.~\pageref{ep:sf-etale-parity}.
\item \textbf{The transitive closed-subscheme lemma with its exact scalar target.}
Lemma~\ref{ep:lem-transitive-closed}, stated on
p.~\pageref{ep:lem-transitive-closed} and proved on
p.~\pageref{ep:lem-transitive-closed:proof}, computes the
common coordinate ideal of a stable closed subscheme
of a transitive family of copies of the base. Its scalar
kernel is exactly that ideal. The proof gives separate
counterexamples for the ambient target and for omission
of closedness, including all zero and empty boundaries.
The literal source defects and the repaired statement
appear on p.~\pageref{ep:sf-closed-lemma}.
\item The unrestricted inverse construction for three quadratic
covers fails already over \(\mathbb Q\). Two split étale inputs
and one dual-number input have a section whose inverse-image
algebra is \(\mathbb Q^4\), with faithful scalars and generated
input images, but no relative weak quadratic structure over
the third input. Both trace and norm obstructions, and all
fiber-product maps, are explicit
(Proposition~\ref{iqc:prop-no-relative-structure},
p.~\pageref{iqc:prop-no-relative-structure}; proof,
p.~\pageref{iqc:proof-no-relative-structure}).
\item Complementary \(\chi\)-retractions and
\(\chi\)-sections give inverse constructions on arbitrary
short exact rows. Their morphism compatibilities are equivalent
for a full row morphism; two explicit maps prove why each
endpoint square occurs in the result
(Proposition~\ref{chi:prop-complementary-splittings},
p.~\pageref{chi:prop-complementary-splittings}; proof,
p.~\pageref{chi:proof-complementary-splittings}).
\item The quotient product of split \(\chi\)-retracted
extensions is functorial for arbitrary endpoint changes.
Its coordinate maps, inverse maps, composition law and
gluing cocycle are proved for arbitrary endpoint modules,
with arbitrary base change and locally split sheaf versions.
The complementary-coordinate product has an intrinsic
negative pushout and an exact comparison with signed
endpoint maps
(Theorem~\ref{chi:thm-product-functors},
p.~\pageref{chi:thm-product-functors}; proof,
p.~\pageref{chi:proof-product-functors}).
\item Theorem~\ref{scc:thm-strict-comparison}, with proof
on page~\pageref{scc:proof-strict-comparison}, gives the
natural fixed-endpoint comparison of the two
\(\chi\)-split products by \(T_{-\gamma b}\).
It proves the general endpoint-map squares, their
inverses and gluing, and classifies existence for a
fixed object by \(2b\in\chi\operatorname{Hom}(M,L)\).
\item Proposition~\ref{scc:prop-endpoint-signs}, with
proof on page~\pageref{scc:proof-endpoint-signs}, computes
the inverse of each translation and every endpoint
sign. The exact sign-changing isomorphisms explain
which identification realizes each source formula;
the strict inverse has a complete criterion in
arbitrary characteristic.
\item Proposition~\ref{scc:prop-comparison-torsor}, with
proof on page~\pageref{scc:proof-comparison-torsor},
parameterizes every strict comparison and the
subfamily obtained from \(\gamma\chi=2\), with
explicit inverse quotient maps and exact uniqueness
criteria. The two solutions over \(\mathbb Z/4\)
give distinct comparisons by their evaluated values.
\item \textbf{Product transitions and the scalar in the special dual.}
We identify the missing factor in a product retraction and give the
exact inverse translation between its two sign conventions
(Propositions~\ref{ctd:prop-transition-factor} and
\ref{ctd:prop-convention-cocycle}). For an extension of the base ring,
the signed special-dual map becomes an isomorphism when the scalar
restriction is retained as part of the target. Its forgetful map is
the quotient by the annihilator of the kernel module
(Theorem~\ref{ctd:thm-paired-dual}).
\item \textbf{The functional product on the entire pushout boundary.}
Proposition~\ref{fx:prop-functional-descent}, stated on
p.~\pageref{fx:prop-functional-descent} and proved on
p.~\pageref{fx:prop-functional-descent:proof}, constructs
the product of pairs \((f_i,\lambda_i)\), with the
scalar restriction retained as data. Both boundary
families, their overlap, every full compatible row
morphism and the arbitrary tensor comparison are
specified. Its coordinate formula gives product
ordinary retractions as a specialization. The source
formula and its repeated domain subscript are discussed
on p.~\pageref{fx:sf-functional-product}.
\item \textbf{An explicit duality square relating the two product signs.}
Proposition~\ref{fx:prop-sign-duality}, stated on
p.~\pageref{fx:prop-sign-duality} and proved on
p.~\pageref{fx:prop-sign-duality:proof}, computes
the quotient-functional coefficient \(-\chi\) and
the kernel-vector coefficient \(+\chi\), including
both mixed restrictions. For extensions of the
base ring, the signed duality isomorphism carries
the vector product exactly to the functional
product, with its inverse and endpoint maps
printed. The source formulas and the scope of
this comparison appear on p.~\pageref{fx:sf-product-signs}.
\item \textbf{The integral product identity and its precise solution sets.}
Proposition~\ref{fx:prop-integral-retraction}, stated on
p.~\pageref{fx:prop-integral-retraction} and proved on
p.~\pageref{fx:prop-integral-retraction:proof}, proves
\(\pi_1*\pi_2=\chi\Pi\) on both generator summands.
It gives inverse parameter maps for all solutions,
and for those that remain \(\chi\)-retractions.
An explicit example with \(\chi=0\) has distinct
solutions. The source division notation and its
integral interpretation are recorded on
p.~\pageref{fx:sf-integral-division}.
\item The functional product has scalar restriction
\(\lambda_1\lambda_2\) on the included kernel tensor,
and restriction \(\chi\lambda_1\lambda_2\) on the tensor
of the two input kernel vectors. The exact quotient map
relates these restrictions by multiplication by \(\chi\).
The source's isolated line \(2-\chi=1\) is corrected by
the full calculation \(2\chi-\chi=\chi\), with an
explicit integral example at \(\chi=2\)
(Proposition~\ref{cbc:prop-functional-restriction},
p.~\pageref{cbc:prop-functional-restriction}; proof,
p.~\pageref{cbc:proof-functional-restriction}).
\item Every strict middle map of short exact rows has an
explicit inverse obtained from lifts and the included
kernel. The full family of these maps and their inverses
is parameterized by \(\operatorname{Hom}(M,L)\), once
one exists. Two exact rows with endpoints \(\mathbb Z/2\)
show why the existence of the middle map still requires
an actual construction
(Proposition~\ref{cbc:prop-strict-row-inverse},
p.~\pageref{cbc:prop-strict-row-inverse}; proof,
p.~\pageref{cbc:proof-strict-row-inverse}).
\item The proposed middle block on cote~84 satisfies both
boundary equations and induces the full strict comparison
between the quotient and pullback products. Its inverse,
retraction compatibility, endpoint-changing naturality,
locally split gluing and arbitrary base changes are all
proved. For \(\chi=2\), the construction works over every
base ring and the block is \(I+\sigma_1\otimes\sigma_2\).
The exact coordinate map is \(T_{\gamma B_0}\), inverse
to the manuscript's fixed-endpoint translation. A nonsplit
\(\mathbb Z/4\) example computes the failure of the same
tensor pullback outside the stated class
(Theorem~\ref{cbc:thm-block-comparison},
p.~\pageref{cbc:thm-block-comparison}; proof,
p.~\pageref{cbc:proof-block-comparison}).
\item \textbf{Two-retractions, involutions and the exact fixed module.}
Theorem~\ref{io:thm-two-retractions}, stated on
p.~\pageref{io:thm-two-retractions} and proved on
p.~\pageref{io:thm-two-retractions:proof}, gives the
inverse correspondence \(\sigma=1-a\pi\), including
all full row morphisms. Invertibility of two on
the kernel and on the quotient give two separately
proved canonical splittings; their fixed modules
and norm images are computed exactly. The
quotient-\(k\) category comparison and its tensor
product maps are explicit. The manuscript's modulewise qualification is discussed on
p.~\pageref{io:sf-two-retractions}.
\item \textbf{The exact obstruction to an induced product morphism.}
Proposition~\ref{io:prop-product-defect}, stated on
p.~\pageref{io:prop-product-defect} and proved on
p.~\pageref{io:prop-product-defect:proof}, characterizes
descent of the prescribed product map by two
vanishing tensor defects. It proves functoriality
for compatible retractions, supplies a shear
counterexample to submodule preservation alone,
and identifies the degenerate exception and
the exact universal-partner converse.
The source's mixed-boundary proposal is discussed
on p.~\pageref{io:sf-product-morphisms}.
\item \textbf{A rank-four tensor algebra and its canonical Azumaya comparison.}
Theorem~\ref{ac:thm-regular-comparison}, stated on
p.~\pageref{ac:thm-regular-comparison} and proved on
p.~\pageref{ac:thm-regular-comparison:proof}, factors
the canonical two-sided multiplication map through
the regular representation and gives its rank-twelve
kernel with an explicit split inverse. It constructs
the degree-four Azumaya algebra \(\operatorname{End}(B)\),
identifies the centralizer of \(B\), and gives the
matrix-unit inverse and every base-change comparison.
The attribution of the original commutative construction is on p.~\pageref{ac:sf-tensor-azumaya}.
\item The quaternion--conic correspondence is proved with its full
groupoid maps: pure quaternion forms with a volume orientation,
projective similarities, even Clifford algebras and smooth plane
conics.  The normalization \((c/\delta)f\), the inverse algebra
maps and the anticanonical extension of every abstract conic
isomorphism are explicit.  The determinant line in the tangent
bundle comparison is retained
(Theorem~\ref{qcc:thm-equivalence},
p.~\pageref{qcc:thm-equivalence}; proof,
p.~\pageref{qcc:proof-equivalence}).
\item Deligne's weights give Katz--Messing's rational algebraic
K\"unneth projectors through explicit Euclidean-algorithm
polynomials in the transposed Frobenius graph.  The proof includes
the inverse from cohomological operators to their kernels and the
exact zero and pole multiplicities of the zeta function.  All
idempotent identities are specified in the homological quotient
(Theorem~\ref{fcp:thm-projectors},
p.~\pageref{fcp:thm-projectors}; proof,
p.~\pageref{fcp:proof-projectors}).
\item OpenAI's result on Hodge classes of CM abelian varieties,
in the proof by van Hoften and Sempliner, supplies the premise
of Milne's theorem. The resulting numerical and
homological cycle comparison is given with explicit inverses,
finite-dimensionality, primitive decomposition and the complete
intersection signature over every algebraically closed field.
The rational algebraic images for different primes have canonical
inverse maps; the full linear spans have the stated scalar-extension
maps and a comparison over their common tensor-product coefficient
ring
(Theorem~\ref{fcp:thm-abelian-signature},
p.~\pageref{fcp:thm-abelian-signature}; proof,
p.~\pageref{fcp:proof-abelian-signature}).
\item \textbf{Resolution maps at their exact scope.}
Section~\ref{rsc:resolution-scope}, on p.~\pageref{rsc:resolution-scope},
places the manuscript's resolution question through the
function-field maps of resolutions and alterations.
It records the dimension-three theorem of Cossart and Piltant
and the perfect-field scope of the December resolution development.
The degree-one comparison and the finite power-map example are
proved there. Source and authorship are specified on
p.~\pageref{rsc:sf-resolution-scope}.

\item \textbf{The finite surjection of the triple quadratic product.}
Proposition~\ref{qsd:prop-finite-surjection}, stated on
p.~\pageref{qsd:prop-finite-surjection} and proved on
p.~\pageref{qsd:proof-finite-surjection}, proves the square-zero
kernel, finiteness and surjectivity after every scheme base change.
An explicit tensor of three dual-number algebras proves nonflatness.
The manuscript's wording is checked on
p.~\pageref{qsd:sf-triple-spectrum}.

\item \textbf{Quadratic norms and determinant laws.}
Proposition~\ref{qsd:prop-cayley-hamilton}, stated on
p.~\pageref{qsd:prop-cayley-hamilton} and proved on
p.~\pageref{qsd:proof-cayley-hamilton}, gives inverse functors
between strong quadratic data and commutative degree-two
Cayley--Hamilton determinant laws, including all arrows and base
changes. It derives conjugation and the scalar polar identity
without dividing by two or cancelling the scalar map.
The source comparison and the weak-data obstruction appear on
p.~\pageref{qsd:sf-strong-determinants}.

\item \textbf{Full monoidal coherence and global descent for extensions.}
Theorem~\ref{cm:thm-split-coherence}, stated on
p.~\pageref{cm:thm-split-coherence} and proved on
p.~\pageref{cm:proof-split-coherence}, constructs
the symmetric monoidal product for arbitrary
split endpoint modules, including every full
compatible row map. Its associator, both units,
symmetry, inverses and all coherence identities
are explicit.
Theorem~\ref{cm:thm-global-unit-descent}, proved on
p.~\pageref{cm:proof-global-unit-descent}, glues
the intrinsic quotient-\(\mathcal O\) product
on a ringed space and proves its arbitrary
pullback comparisons. Source scope and the
earlier unfinished coherence sentence are
recorded on p.~\pageref{cm:sf-coherence}.
\item \textbf{The corrected finite transitive closed-subscheme case.}
The occurrence on p.~\pageref{rc:case-finite-transitive}
is the finite-index specialization of
Lemma~\ref{ep:lem-transitive-closed}, with its
complete proof on
p.~\pageref{ep:lem-transitive-closed:proof}.
The comparison preserves the given closed
immersion and the scalar map to the subscheme's
own global functions. Its inverse is the
disjoint union of the proved component
quotient inverses. The later source statement's reuse is discussed on p.~\pageref{rc:sf-finite-transitive}.
\item \textbf{The repeated rank-one product parameter and its factor.}
The occurrence on p.~\pageref{rc:case-rank-one-parameter}
transports
Proposition~\ref{ctd:prop-transition-factor}
through the explicit rank-one basis and tensor
isomorphisms. It gives \(B'=B+\chi U\), both
inverse coordinate translations, and the
distinguished retraction comparison.
The complete proofs and cocycle are on
pp.~\pageref{ctd:proof-transition-factor}
and~\pageref{ctd:proof-convention-cocycle}.
The repeated source claim, confirmed final
factor omission on~130, and still qualified
glyph on~146 are recorded on
p.~\pageref{rc:sf-product-parameter}.
\item The operator \(I-\gamma\pi\), with
\(\pi^2=\chi\pi\), has the exact square defect
\(\gamma(\gamma\chi-2)\pi\).  Its involution criterion
is stated through the annihilator of \(\operatorname{im}\pi\),
with two explicit examples verifying the roles of
faithfulness and invertibility.  The tensor formula keeps
all operators on their specified common module
(Proposition~\ref{sce:prop-involution},
p.~\pageref{sce:prop-involution}; proof,
p.~\pageref{sce:proof-involution}).
\item The second coefficient system has the exact solution
space \(\mathbb G_m\), with its coordinate-ring maps and
inverses printed.  Its projection is the rank-two square
map, and its intersection with the first coefficient
equation has coordinate ring \(\mathbb Z[t]/(t^2-1)\).
The rational examples distinguish the two systems and
exhibit a coefficient pair with an empty rational fiber
(Proposition~\ref{sce:prop-coefficients},
p.~\pageref{sce:prop-coefficients}; proof,
p.~\pageref{sce:proof-coefficients}).
\item The proposed scalar-endomorphism sequence is completed
for locally split rows, with the two endpoint scalars
retained.  The proof gives the exact quotient inverse,
the annihilator kernel of forgetting those scalars and
both global obstruction maps.  The projective-line
example computes a nonzero extension class and failure
of global-section surjectivity; the \(\mathbb Z/4\)
example computes the ambiguity from nonfaithful endpoints
(Theorem~\ref{sce:thm-endpoint-obstruction},
p.~\pageref{sce:thm-endpoint-obstruction}; proof,
p.~\pageref{sce:proof-endpoint-obstruction}).
\item \textbf{The trace complement and its exact quotient.}
Theorem~\ref{sca:thm-trace-complement}, on
p.~\pageref{sca:thm-trace-complement}, with proof on
p.~\pageref{sca:proof-trace-complement}, constructs the
anti-involution on endomorphisms with their retained endpoint
scalars. It proves the annihilator criterion for its descent
to the actual endomorphism image, the nonsplit example over
\(\mathbb Z/4\mathbb Z\), and the triangular algebra maps.
Source scope is on p.~\pageref{sca:sf-trace-complement}.

\item \textbf{The scalar identity corrected in the manuscript.}
Lemma~\ref{sca:lem-scalar-polynomial}, on
p.~\pageref{sca:lem-scalar-polynomial}, with proof on
p.~\pageref{sca:proof-scalar-polynomial}, verifies the retained
polynomial identity by its integral evaluation homomorphism.
The crossed-out intermediate line and the surviving identity
are recorded on p.~\pageref{sca:sf-corrected-polynomial}.

\item \textbf{Universal coefficients and fixed-pair defects.}
Theorem~\ref{sca:thm-universal-coefficients}, on
p.~\pageref{sca:thm-universal-coefficients}, with proof on
p.~\pageref{sca:proof-universal-coefficients}, classifies the
coefficient family through explicit inverse maps of polynomial
rings. Its two defect maps give the exact criterion for a
particular pair of extensions. Nonzero examples exhibit the
scalar and operator cancellation failures, and the final quotient
map identifies the two scalar loci. Source repairs are on
p.~\pageref{sca:sf-coefficient-cancellation}.

\item \textbf{The exact fiber of extension comparisons.}
Proposition~\ref{ecd:prop-comparison-fiber}, stated on
p.~\pageref{ecd:prop-comparison-fiber} and proved on
p.~\pageref{ecd:proof-comparison-fiber}, recovers every strict
comparison from its unique \(\operatorname{Hom}(M,L)\) parameter
and prints its inverse.  Retraction compatibility is the exact
equation \(\chi h=d\), with its obstruction and its residual
\(\chi\)-torsion freedom.  The integer and modulo-four examples
distinguish existence from the choice of a comparison by explicit
maps.  The source's questioned tensor column is retained in the
finding on p.~\pageref{ecd:sf-comparison-fiber}.
\item \textbf{A complete product duality and its determinant comparison.}
Theorem~\ref{ecd:thm-perfect-product-duality}, stated on
p.~\pageref{ecd:thm-perfect-product-duality} and proved on
p.~\pageref{ecd:proof-perfect-product-duality}, constructs a perfect
pairing for the two finite-projective extension products with
\(\gamma\chi=2\).  It checks both entire relation families in both
variables and gives the inverse, every full-row naturality square,
and arbitrary base-change maps.
Proposition~\ref{ecd:prop-determinant-twist}, proved on
p.~\pageref{ecd:proof-determinant-twist}, relates that pairing to
the alternating determinant duality through its explicit
involution.  Two exact comparison failures bound the broader
source assertion; see p.~\pageref{ecd:sf-product-duality}.
\item \textbf{The shifted operator and both mixed-boundary defects.}
Proposition~\ref{ecd:prop-shifted-operator}, stated on
p.~\pageref{ecd:prop-shifted-operator} and proved on
p.~\pageref{ecd:proof-shifted-operator}, gives the affine maps and
inverse connecting the two manuscript operator conventions.
It computes the exact square defect and both tensor-boundary
defects, and proves the precise quotient descent criterion.
The integral example realizes the surviving \(2-\chi\) coefficient.
The original prime notation and incomplete comparison diagrams
are recorded on p.~\pageref{ecd:sf-shifted-operators}.
\item \textbf{The four blocks of the strict comparison.}
Theorem~\ref{ptb:thm-four-blocks}, on
p.~\pageref{ptb:thm-four-blocks}, with proof on
p.~\pageref{ptb:proof-four-blocks}, identifies every map between
the quotient and pullback products through its four actual
components. It constructs the missing block and inverse for
\(\gamma\chi=2\) on pure exact rows, including arbitrary base
change. The manuscript's four squares are recorded on
p.~\pageref{ptb:sf-four-blocks}. Allowing a minus sign on the
kernel gives a comparison for every \(\chi\)
(p.~\pageref{ptb:par-signed}). Transposition without a scalar
restriction is explained on p.~\pageref{ptb:par-transpose}.

\item \textbf{The global obstruction at zero.}
Proposition~\ref{gco:prop-opposite-classes}, on
p.~\pageref{gco:prop-opposite-classes}, with proof on
p.~\pageref{gco:proof-opposite-classes}, identifies the two
zero-\(\chi\) products with a specified extension and the
same middle module with its quotient map negated. It proves
the exact \(2e\) obstruction through cocycles and gives the
projective-line and elliptic-curve counterexamples.
The scope of the source comparison is on
p.~\pageref{gco:sf-global-comparison}.

\item \textbf{Pure tensor boundary rows.}
Theorem~\ref{ptb:thm-pure-boundaries}, on
p.~\pageref{ptb:thm-pure-boundaries}, with proof on
p.~\pageref{ptb:proof-pure-boundaries}, proves the two tensor
boundary sequences under Grothendieck's universal-injectivity
hypothesis. It gives the inverse comparisons after every
module tensor, the two complementary product structures, and
the resulting sheaf constructions.
The exact source assertion and the ordinary-injection
counterexample are recorded on p.~\pageref{ptb:sf-purity}.
\item \textbf{The étale locus of the quadratic product and its local twist.}
Proposition~\ref{etp:prop-etale-product}, stated on
p.~\pageref{etp:prop-etale-product} and proved on
p.~\pageref{etp:proof-etale-product}, identifies its étale locus
as the intersection of the two input étale loci.
When the first input is étale, the proof gives the two-sheet
splitting, its inverse, the exact product isomorphism to the second
input, and the conjugation transition that glues this local form.
The split input and dual-number example specify why one étale
factor does not force the product to be étale.
The source and human-method scope is recorded on
p.~\pageref{etp:sf-etale-product}.
\item \textbf{The tensor-image exception over every base ring.}
The exact reuse on p.~\pageref{etp:case-tensor-kernel} applies
Proposition~\ref{qap:prop-invariant-algebra}, whose proof is on
p.~\pageref{qap:proof-invariant-algebra}, to the later manuscript
exception.  It retains the full annihilator kernel and displays
the coefficient map giving a splitting exactly when
\((2,b_1,b_2)=R\).  The field exception and the
\(\mathbf Z/4\) example follow through those same maps.
The original unshifted and shifted generators are compared
explicitly on p.~\pageref{etp:sf-tensor-kernel}.
\item \textbf{The complementary endomorphism with its exact domains.}
The application on p.~\pageref{etp:case-complementary-map}
uses Proposition~\ref{ecd:prop-shifted-operator}, with proof on
p.~\pageref{ecd:proof-shifted-operator}, through the inverse
substitutions \(S=I-f\) and \(f=I-S\).
It prints the map from the complementary endomorphism to the
\(\chi\)-retraction, its inverse and its full-row compatibility.
The two unresolved \(L/L'\) source labels remain recorded on
p.~\pageref{etp:sf-complementary-map}.
\item The unfinished multiplier on cote~84 scan~176
is resolved at its exact module scope. The normalized generator
\(U=w-t_1t_2e\) can be written as \(2v\) precisely when
\(2\) is invertible in the base ring. Its unique half and
the representing localized coefficient ring are explicit;
the characteristic-two example rules out a uniform completion
(Proposition~\ref{psi:prop-halving},
p.~\pageref{psi:prop-halving}; proof,
p.~\pageref{psi:proof-halving}).
\item The four complete tests for descent of the manuscript's
product pairing are written on both relation families and
identified with the already proved perfect pushout pairing.
The original image confirms the plus sign on scan~178;
the alternative minus tensor block has the exact defect
\(-2\langle\sigma_Ac,x\rangle\), with an integral example
(Theorem~\ref{bp:thm-paired-pushouts}; the source identification
and four tests, p.~\pageref{psi:case-four-relations};
defect calculation, p.~\pageref{psi:proof-four-relations}).
\item The tensor conjugations, their sums and both product
maps are related by their actual transpose equations and
the existing inverse duality maps. The change from ordinary
evaluation to the product tensor block is exactly
\(\langle\sigma_Ab,x\rangle\), which equals one in the
displayed unit example over every nonzero base
(Theorem~\ref{bp:thm-paired-pushouts}; explicit adjoint
identifications, p.~\pageref{psi:case-adjoint-blocks};
defect calculation, p.~\pageref{psi:proof-adjoint-blocks}).
\item \textbf{The paired pushout in dual coordinates.}
The integral perfect pairing already proved in
Theorem~\ref{bp:thm-paired-pushouts}, with proof on
p.~\pageref{bp:thm-paired-pushouts:proof}, is written in dual
bases on p.~\pageref{ppc:case-perfect-pairing}.
The basis change \(w\mapsto w-t_1t_2e\), its inverse, and
the two inverse duality maps identify the triangular
pairing matrix with the identity matrix.
The manuscript comparison is on p.~\pageref{ppc:sf-perfect-pairing}.

\item \textbf{The full return table and the change of lifts.}
The four tensor-basis values of \(I+\sigma_1\otimes\sigma_2\),
its complete transpose table, and the three terms of a lift
change are computed on p.~\pageref{ppc:case-return-table}.
The reduced table holds exactly when both input traces vanish;
the coefficient projections prove necessity.
An integral example tests the compressed repeated-factor
term through its actual tensor symmetry map.
The source readings and correction are on
p.~\pageref{ppc:sf-return-table}.

\item \textbf{The retained scalar in the dual quotient.}
On p.~\pageref{ppc:case-paired-dual}, the dual pushout is
identified with the pairs \((f,\lambda)\) satisfying the
two trace restrictions, with both inverse maps.
The map forgetting \(\lambda\) has exact kernel
\(\operatorname{Ann}_R(2,t_1,t_2)\).
The quotient-to-image isomorphism and a nonzero kernel
element over \(\mathbb Z/4\mathbb Z\) are explicit.
The literal paired formulation on scan~188 is
credited on p.~\pageref{ppc:sf-paired-dual}.

\item \textbf{The trace--norm coordinates of the product.}
The multiplication matrix on
p.~\pageref{ppc:case-trace-norm} gives the trace and norm
with the signs retained on scan~190.
The product algebra and the paired pushout are related by
inverse basis maps; their generator transitions verify
the gluing of the transported multiplication.
The coefficient conventions on scans~176 and~190
are related by the explicitly involutive coordinate swap.
The source attribution and the framed tensor-index
correction are on p.~\pageref{ppc:sf-trace-norm}.
\item \textbf{The unfinished final product expression.}
The source discussion on p.~\pageref{bwf:case-unfinished-product} keeps the lower expression ending at a plus sign.
The complete upper expansion is related to
Proposition~\ref{qap:prop-integral-product}, with proof on
p.~\pageref{qap:proof-integral-product}, by the explicit
generator change \(w=U+b_1b_2\) and its inverse.
The unresolved lower coefficients and the missing term remain
recorded on p.~\pageref{bwf:sf-unfinished-product}.
No completed source assertion is supplied for that blank.
\item \textbf{The exact enumeration of six binary positions.}
Lemma~\ref{bwf:lem-six-symbols}, on
p.~\pageref{bwf:lem-six-symbols}, gives a bijection from the
six-symbol words to the integers \(0,\ldots,63\), its exact
floor-coordinate inverse and the membership-label bijection
with subsets of six positions.
Its proof, on p.~\pageref{bwf:proof-six-symbols}, also identifies
symbol exchange, subset complementation and \(n\mapsto63-n\).
Grothendieck's finite count and the two constant words are
preserved at the source scope on p.~\pageref{bwf:sf-six-symbols}.
\item \textbf{The complementary matrices in their written coordinate order.}
The application on p.~\pageref{bwf:case-complementary-matrices}
gives the coordinate exchange \(M\oplus L\leftrightarrow L\oplus M\)
and both conjugation identities relating the matrices on
scan~146 to Proposition~\ref{ecd:prop-shifted-operator}.
Its proof, on p.~\pageref{ecd:proof-shifted-operator}, supplies
their sum, squares, zero mixed products, endpoint maps and
full-row compatibility, including at \(\chi=2\) over arbitrary rings.
The overwritten source labels are retained on
p.~\pageref{bwf:sf-complementary-matrices}.
\item \textbf{The withdrawn compatibility attempt and its surviving calculation.}
The cancelled top line and diagram on scan~150 are treated as withdrawn on p.~\pageref{bwf:case-withdrawn-compatibility}.
The complete lower operator is related, coefficient by
coefficient, to Theorem~\ref{sca:thm-universal-coefficients}
and the product comparison of
Theorem~\ref{cbc:thm-block-comparison}.
That exact relation leaves the missing top-diagram data
unfilled; the source reading is on
p.~\pageref{bwf:sf-withdrawn-compatibility}.
\item The unfinished conjugation line is retained as unfinished,
while its completed preceding tensor formula is identified exactly
with the proved shifted operator by
\(\overline\sigma_i=-S_i\). The two tensor signs cancel and the
existing quotient-to-pullback comparison applies at \(\chi=2\)
(the identification, p.~\pageref{rhm:case-conjugation};
Proposition~\ref{ecd:prop-shifted-operator} and
Theorem~\ref{ptb:thm-four-blocks}).
\item The tensor--Hom arrow receives its finite-dual-basis inverse.
The full product pairing and determinant twist retain their actual
quotient maps, inverse and intervening involution, with the exact
finite-rank and scalar obstructions already proved
(the arrow and inverse, p.~\pageref{rhm:case-tensor-hom};
Theorem~\ref{ecd:thm-perfect-product-duality} and
Proposition~\ref{ecd:prop-determinant-twist}).
\item The parity construction is proved by all eight associativity
cases and two necessary identities. Its line-data realization,
tensor identifications and square reduction modulo four are explicit;
the failure of the auxiliary map to preserve products is measured by
the factor \(\zeta\), with an integral example
(Theorem~\ref{pm:thm-parity}, p.~\pageref{pm:thm-parity};
proof, p.~\pageref{pm:proof-parity}).
\item The degree construction is the pullback over
\(\mathbb Z/2\), and its integer-degree version is obtained by
an explicit monoid localization. Both inverse maps, the exact
criterion for extending the weight, the finite-list formulas and
the loss of information over \(\mathbb Z/16\) are proved
(Theorem~\ref{pm:thm-degree}, p.~\pageref{pm:thm-degree};
proof, p.~\pageref{pm:proof-degree}).
\item \textbf{The fourteen monomial subalgebras and their fixed modules.}
Theorem~\ref{fnt:thm-fano}, on p.~\pageref{fnt:thm-fano},
with proof on p.~\pageref{fnt:proof-fano}, gives the seven
rank-two and seven rank-four subalgebras, their exact
incidence table, and the multiplication maps with both
inverse formulas. The sign-fixed module includes precisely
the additional monomial coefficients annihilated by \(2\).
The characteristic-two example computes those fixed
modules, the tensor-product isomorphism and the étale
criterion on the same algebra.
The source comparison is on p.~\pageref{fnt:sf-fano}.

\item \textbf{The norm quotient and its square-map comparison.}
Theorem~\ref{fnt:thm-norm-quotient}, on
p.~\pageref{fnt:thm-norm-quotient}, with proof on
p.~\pageref{fnt:proof-norm-quotient}, constructs both
inverse maps in
\(T/\mu_2\simeq U/\mathbb G_m\) for every quadratic algebra.
Its composition with conjugation division is exactly
the square map on \(T\). The étale case has explicit
split-cover torsor coordinates; the dual numbers in
characteristic two give the actual failure of local
surjectivity while the first quotient isomorphism remains
valid. The literal manuscript assertions are compared on
p.~\pageref{fnt:sf-norm}.

\item \textbf{Scalar similarity and the quadratic value line.}
Theorem~\ref{swf:thm-similarity}, on
p.~\pageref{swf:thm-similarity}, with proof on
p.~\pageref{swf:proof-similarity}, identifies generator
orbits with locally cyclic submodules and gives the exact
faithful and universally injective cases.
The dual quotient maps fix the projective-bundle convention.
The value-line form and the included line are related by
evaluation in both directions, with the coefficient and
value ideals proved equal.
The manuscript target and dual-symbol comparisons are on
p.~\pageref{swf:sf-similarity}.

\item \textbf{The endomorphism quotient and its wedge sign.}
Theorem~\ref{swf:thm-wedge}, on p.~\pageref{swf:thm-wedge},
with proof on p.~\pageref{swf:proof-wedge}, identifies the
scalar quotient of the endomorphism bundle with quadratic
forms valued in its determinant line.
The inverse matrix, determinant-duality map, alternating
tensor and symmetric quotient are all explicit.
Their composition computes the exact sign relating the
two wedge orders on scan~18; see
p.~\pageref{swf:sf-wedge-sign}.
\item \textbf{The homothety algebra from a cyclic scalar quotient.}
The complete Cayley--Hamilton calculation on
p.~\pageref{cwm:case-generated-algebra} proves that a submodule
locally generated by the identity and one rank-two endomorphism is
a commutative unital subalgebra.  It gives both local changes of
generators, its multiplication, and the precise quotient algebra
map; that map is an isomorphism exactly when the two generators are
independent.  Grothendieck's source argument and its local scope
are recorded on p.~\pageref{cwm:sf-generated-algebra}.
\item \textbf{Primitive wedge forms and invertible algebra modules.}
Theorem~\ref{cwm:thm-primitive-cyclic}, on
p.~\pageref{cwm:thm-primitive-cyclic}, proves all seven local
criteria on the manuscript page, including cyclicity of the
rank-two module and two-generation of its endomorphisms over the
homothety algebra.  The proof on p.~\pageref{cwm:proof-primitive-cyclic}
gives actual cyclic vectors, both wedge-coordinate inverses, the
bundle quotient and the full output-action isomorphism.
The pointwise generator test and arbitrary base change retain their
exact maps.  The source qualifications are on
p.~\pageref{cwm:sf-primitive-cyclic}.
\item \textbf{The dual value line and its exact transition law.}
Proposition~\ref{cwm:prop-value-line}, on
p.~\pageref{cwm:prop-value-line}, identifies the value line with
\((A/\mathcal O)^{\vee}\otimes\det(E)\), with evaluation and
coevaluation inverses proved on p.~\pageref{cwm:proof-value-line}.
The source's repeated undualized parenthesis is confirmed directly
from the original image, on p.~\pageref{cwm:sf-value-line}.
An explicit scalar bundle automorphism proves the precise
naturality obstruction, while the actual dualization and the
wedge-order involution preserve all the stated forms.
\item \textbf{The determinant line of a binary discriminant.}
Proposition~\ref{cwm:prop-discriminant-line}, on
p.~\pageref{cwm:prop-discriminant-line}, places the discriminant of
a \(J\)-valued binary form in
\(J^{\otimes2}\otimes\det(E)^{\vee\otimes2}\).
Its proof on p.~\pageref{cwm:proof-discriminant-line} gives all
determinant-line inverses, frame changes, generator changes and
base-change maps.  The polar determinant and the coefficient
discriminant are related by the explicit line involution \(-1\),
so the source's boxed sign is retained.  The overwritten target
letters and preliminary dual exponent remain visible in the source
finding on p.~\pageref{cwm:sf-discriminant-line}.
\item \textbf{The canonical algebra of every binary form.}
Theorem~\ref{cfa:thm-canonical-algebra}, on
p.~\pageref{cfa:thm-canonical-algebra}, with proof on
p.~\pageref{cfa:proof-canonical-algebra}, constructs
the pullback algebra and its determinant norm.
The unit-and-norm uniqueness, traceable action,
coefficient annihilator and primitive split retraction
are proved over every base. The zero form retains
its square-zero ideal and its exact projection to
the scalar action image.
The source comparison is on
p.~\pageref{cfa:sf-canonical-algebra}.

\item \textbf{The full affine change of generator.}
Theorem~\ref{cfa:thm-frame-change}, on
p.~\pageref{cfa:thm-frame-change}, with proof on
p.~\pageref{cfa:proof-frame-change}, gives the
general \(U'=h+kU\) formula, its inverse,
the polynomial relation, and the two-coordinate
cocycle. It completes the computation postponed
in the manuscript; see p.~\pageref{cfa:sf-frame-change}.

\item \textbf{Primitive forms and their norm lines.}
Theorem~\ref{pfe:thm-equivalence}, on
p.~\pageref{pfe:thm-equivalence}, with proof on
p.~\pageref{pfe:proof-equivalence}, gives both
functors between primitive forms and quadratic
algebras with invertible modules, including the
natural inverse identifications and base-line twists.
The determinant duality and generator substitution
identify the local formulas with Wood's conventions.
The manuscript comparison is on p.~\pageref{pfe:sf-equivalence}.

\item \textbf{The norm-frame torsor in characteristic two.}
Theorem~\ref{pfe:thm-norm-torsor}, on
p.~\pageref{pfe:thm-norm-torsor}, with proof on
p.~\pageref{pfe:proof-norm-torsor}, supplies the
norm-frame coordinates and the inverse torsor map.
The primitive form \(q(x+y\epsilon)=tx^2\) over
\(\mathbb F_2(t)\) gives an explicit class outside
the image of étale torsors under the topology
comparison. Its finite free trivialization and
the valuation obstruction are both proved.
The literal source parenthesis is assessed on
p.~\pageref{pfe:sf-norm-torsor}.
\item Norm-one torsors and normed quadratic lines are related by
the associated-module and norm-frame functors, with both natural
inverses, varying-algebra arrows and arbitrary base change. The
smooth norm-one group gives the precise étale-local case; the
previous characteristic-two obstruction is retained
(Theorem~\ref{ntc:thm-torsors}, p.~\pageref{ntc:thm-torsors};
proof, p.~\pageref{ntc:proof-torsors}).
\item The primitive binary zero divisor is the quadratic cover
through the exact maps \(\chi\mapsto(\ker\chi)M\) and the
quotient-line action. The local ring maps are \(u\mapsto-z\)
and \(z\mapsto-u\); the Cartier and degree-two assertions
hold over arbitrary base rings
(Theorem~\ref{ntc:thm-cover}, p.~\pageref{ntc:thm-cover};
proof, p.~\pageref{ntc:proof-cover}).
\item A unital quadratic subalgebra which is a subbundle of
a degree-two Azumaya algebra gives the same cover inside its scheme of right ideals. The
character--ideal maps, their inverse, all matrix-chart transitions
and a nonsplit real example are explicit
(Theorem~\ref{azc:thm-cover}, p.~\pageref{azc:thm-cover};
proof, p.~\pageref{azc:proof-cover}; example,
p.~\pageref{azc:case-hamilton}).
\item The quotient of the endomorphism bundle by its quadratic
algebra is computed with the left output action as
\(E^{\otimes_A2}\otimes(\det E)^\vee\). The source's
rejected recovery assertion is disproved on
\(\mathbb P^1_{\mathbb Q}\), including every possible twist
by a base line, using its transition exponent
(Theorem~\ref{azc:thm-quotient-square},
p.~\pageref{azc:thm-quotient-square}; proof,
p.~\pageref{azc:proof-quotient-square}).
\item The norm of the cokernel on scan~33 is the inverse
square of \(A/\mathcal O_X\). A square-zero algebra on
the projective line shows why a trivialization can fail.
The commutator identifies the twist which carries the
normalized form (p.~\pageref{qpa:par-cokernel-norm}).
\item \textbf{The quotient square with its right and dual actions.}
Theorem~\ref{qpa:thm-actions}, on
p.~\pageref{qpa:thm-actions}, with proof on
p.~\pageref{qpa:proof-actions}, extends the existing
left-action quotient-square construction by the
exact identity \([Ta]=\bar a[T]\).
The balanced tensor map and its matrix inverse
fix the determinant sign. The two dual actions
give the two explicitly identified modules
\(Q\) and \(\bar Q\).
The source conventions are recorded on
p.~\pageref{qpa:sf-quotient-actions}.

\item \textbf{Polar adjoints and conjugating intertwiners.}
Theorem~\ref{qpa:thm-polar-intertwiner}, on
p.~\pageref{qpa:thm-polar-intertwiner}, with proof on
p.~\pageref{qpa:proof-polar-intertwiner}, proves the
perfect determinant-polar pairing and skew adjoint
formula in every characteristic.
The image, kernel and cokernel have explicit split
coordinates. The intertwiner torsor and the exact
base and algebra duals include every inverse and
the conjugate action. The trace sign and the
global test of the untwisted dual comparison are
on pp.~\pageref{qpa:sf-polar-interface} and
\pageref{qpa:sf-cokernel-dual}.
\item Every automorphism inducing minus one on the scalar
quotient is classified by the exact equations
\(2\alpha=0\), \(\alpha(\alpha-b)=0\).
The representing algebra, inverse generator changes,
composition law and intrinsic quotient functional are
given, together with the additional dual-number
automorphism over a nonreduced characteristic-two base
(Theorem~\ref{nca:thm-parameters},
p.~\pageref{nca:thm-parameters}; proof,
p.~\pageref{nca:proof-parameters}; example,
p.~\pageref{nca:case-dual-numbers}).
\item Canonical conjugation is uniquely characterized
on quadratic algebras étale along \(V(2)\) by the
quotient action and the retained nonidentity condition.
The fiber and neighborhood formulations are proved
equivalent, and the qualified parameter space is
identified with the base by explicit inverse maps.
The split algebra in characteristic two shows
why the qualification is needed
(Theorem~\ref{nca:thm-qualified-uniqueness},
p.~\pageref{nca:thm-qualified-uniqueness}; proof,
p.~\pageref{nca:proof-qualified-uniqueness}; boundary,
p.~\pageref{nca:case-unqualified-identity}).
\item \textbf{The reflection of a line with invertible quadratic value.}
Theorem~\ref{rnc:thm-reflection}, on
p.~\pageref{rnc:thm-reflection}, with proof on
p.~\pageref{rnc:proof-reflection}, transports
canonical algebra conjugation through the
cyclic norm frame. Its formula is independent
of the local line frame, defines a projective
chart morphism, and computes the fixed line,
quotient action and determinant.
The uniqueness argument is on p.~\pageref{rnc:par-fixed-axis},
and the construction on p.~\pageref{rnc:sf-reflection}.

\item \textbf{The determinant fiber and its norm-one torsor.}
Corollary~\ref{rnc:cor-norm-intertwiners}, on
p.~\pageref{rnc:cor-norm-intertwiners}, with
proof on p.~\pageref{rnc:proof-norm-intertwiners},
gives the Zariski local sections, transition
functions and inverse torsor map.
The successive determinant signs in the
manuscript are related by an explicit finite
free cover and inverse scalar maps; see
p.~\pageref{rnc:sf-determinant-fibers}.

\item \textbf{Reflection covariance with its full norm denominator.}
Theorem~\ref{rnc:thm-covariance}, on
p.~\pageref{rnc:thm-covariance}, with proof on
p.~\pageref{rnc:proof-covariance}, computes both
left and right multipliers for every algebra
unit. The scalar example verifies the
denominator, while the quotient coordinates
relate reflections to the previously proved
norm-quotient map. The characteristic-two
fiber includes its actual morphism and the
specified missing preimage.
The source parenthesis is assessed on
p.~\pageref{rnc:sf-covariance}.
\item The trace, determinant norm, conjugation, and discriminant
formulas are retained through their exact dual-frame maps. The
change \(u'=r+su\) carries \(b^2-4c\) to
\(s^2(b^2-4c)\), with the inverse frame change printed at
p.~\pageref{dpr:case-trace-data}. This is an application of the
existing trace and generator-change results.
\item The dual quadratic form satisfies the integral identity
\(Q\phi_N=-\delta N\). Its landing line, polar matrix, inverse
on the discriminant-unit locus, and every base-change map are
explicit. The positive sign fails already in
\(\mathbb Z\times\mathbb Z\)
(Theorem~\ref{dpr:thm-signed-polar},
p.~\pageref{dpr:thm-signed-polar}; proof,
p.~\pageref{dpr:proof-signed-polar}).
\item On a base where two is injective, the line, discriminant,
and trace parity recover the entire quadratic algebra groupoid.
The reconstruction gives the trace lattice, its unit, product,
norm, all inverse morphisms, and the lift and frame cocycles.
The two quadratic algebras over \(\mathbb F_2\) show the exact
boundary of the regularity assumption
(Theorem~\ref{dpr:thm-parity-classification},
p.~\pageref{dpr:thm-parity-classification}; proof,
p.~\pageref{dpr:proof-parity-classification}).
\item Characters and congruence roots are related by the inverse
maps \(z=2\chi-T\) and \(\chi=(T+z)/2\) on every
\(2\)-regular test scheme. The same forward map on all test
schemes is explicitly noninjective over \(\mathbb F_2\) and
nonsurjective over \(\mathbb Z/8\mathbb Z\)
(Theorem~\ref{dpr:thm-congruence-roots},
p.~\pageref{dpr:thm-congruence-roots}; proof,
p.~\pageref{dpr:proof-congruence-roots}).
\item \textbf{The congruence-root obstruction.}
Theorem~\ref{crd:thm-congruence}, on
p.~\pageref{crd:thm-congruence}, with proof on
p.~\pageref{crd:proof-congruence}, proves the
nonrepresentability of the congruence group at a
local point where \(2\) is nonzero and noninvertible.
Its explicit closed gluing argument covers nonaffine
representing schemes. The root torsor comparison and
its finite faithfully flat trivialization transfer
the obstruction at invertible discriminant.
For every compatible parity, even at zero discriminant,
Proposition~\ref{crd:prop-nonunit} on
p.~\pageref{crd:prop-nonunit} rules out representation
by an algebraic space at the same local obstruction.
Its proof uses a square-zero extension.
The source scope is recorded on
p.~\pageref{crd:sf-congruence}.

\item \textbf{The dual of the trace lattice.}
Proposition~\ref{crd:prop-dual}, on
p.~\pageref{crd:prop-dual}, with proof on
p.~\pageref{crd:proof-dual}, gives both inverse
evaluation maps, the value line, frame transitions,
and the unique-half and unique-quarter formulas.
It applies the already proved trace-parity algebra
and identifies the signed norm polarity in those
coordinates. The source sign calculations are
assessed on p.~\pageref{crd:sf-dual-signs}.
\item The two functors attached to an \emph{\'etale} quadratic
cover are given by exact inverse torsor maps. Extension through
\(C_2\to\mu_2\) sends a character to \(2\chi-T\), and the
root-cover algebra of \((L,\Theta)\) has discriminant
\(4\Theta\) and zero trace parity. All arrows and arbitrary
base changes are included
(Theorem~\ref{kap:thm-associated-torsor},
p.~\pageref{kap:thm-associated-torsor}; proof,
p.~\pageref{kap:proof-associated-torsor}).
\item The four-versus-sixteen comparison is realized by the algebra
map \((a,v)\mapsto(a,2v)\), with its inverse where two is a unit
and its exact cokernel over \(\mathbb Z\). The earlier parity
product gives the proposed odd--odd operation on bases where two
is injective, through explicit inverse reconstruction and
constraint maps. The source's broader request on arbitrary bases
remains unfinished (p.~\pageref{kap:case-products}).
\item In characteristic two, the additive polynomial
\(F_T(u)=u^2+Tu\) is finite locally free of rank two and fppf
surjective. We give both inverse groupoid constructions between
quadratic algebras, the affine-line tuple with its chosen pushout
section, and torsors under \(G_T\). The zero-trace group retains
the line twist, with the conormal-line obstruction made explicit
(Theorem~\ref{ctt:thm-additive-torsors},
p.~\pageref{ctt:thm-additive-torsors}; proof,
p.~\pageref{ctt:proof-additive-torsors}).
\item The homomorphism \((g,g')\mapsto T'g+Tg'\) gives the
quadratic product torsor by a contracted product. Its inverse,
affine generator changes, tensor algebra map, threefold
associator, symmetry and base changes are explicit, including
the zero-trace example where the group homomorphism is not an
fppf epimorphism
(Theorem~\ref{ctt:thm-product-torsor},
p.~\pageref{ctt:thm-product-torsor}; proof,
p.~\pageref{ctt:proof-product-torsor}).
Compare the \hyperref[ctt:par-two-slots]{affine product}
with \hyperref[ctt:par-field]{addition for a fixed group}.
\item \textbf{The four quadratic descriptions with their inverse maps.}
Theorem~\ref{aqe:thm-four-groupoids}, on
p.~\pageref{aqe:thm-four-groupoids}, with proof on
p.~\pageref{aqe:proof-four-groupoids}, identifies quadratic
algebras, normed units, affine quadratic polynomials and
homogeneous quadratic extensions. It gives the inverse
maps on arrows, the descent matrices, the origin changes
and the character description of the zero scheme.
At fixed trace and discriminant the constant terms can still
differ by a section of \((L^{\otimes2})[4]\)
(p.~\pageref{aqe:par-choices}). The value-line source comparison is on
p.~\pageref{aqe:sf-four-groupoids}.

\item \textbf{The trace condition and its extra torsion parameters.}
Proposition~\ref{aqe:prop-trace-condition}, on
p.~\pageref{aqe:prop-trace-condition}, with proof on
p.~\pageref{aqe:proof-trace-condition}, gives the exact
polar-trace condition and the inverse parametrization of
the weaker discriminant condition by \(L[4]\).
It includes the explicit mixed-term example over
\(\mathbb F_2\). The source's own correct rejection of
the weaker condition is retained on
p.~\pageref{aqe:sf-trace-condition}.

\item \textbf{The coherent product preserves the quadratic form.}
Theorem~\ref{aqe:thm-quadratic-coherence}, on
p.~\pageref{aqe:thm-quadratic-coherence}, with proof on
p.~\pageref{aqe:proof-quadratic-coherence}, equips the
previously proved extension product with the integral
quadratic form. It proves preservation by the full arrow
maps and by each associator, unit and symmetry map, and
then transports the established coherence equations.
The source coefficients and their local corrections are
recorded on p.~\pageref{aqe:sf-quadratic-coherence}.
\item The early tensor-boundary construction is identified with
the already proved quotient product by identity maps on its two
generator summands. Its filtration and inverse split coordinates
work for arbitrary kernel modules because extensions of the
structure sheaf split locally
(p.~\pageref{eup:case-tensor-boundary}; retained theorem,
p.~\pageref{chi:thm-product-functors}).
\item The identity \(\chi T_{12}=\tau(T_1,T_2)\) follows by
an explicit boundary expansion without canceling \(\chi\).
The source's parameter sign change and the complete change of
local origins are given with their inverse coordinate maps
(p.~\pageref{eup:case-integral-section}).
\item The affine universal property retains the pair
\((f,\alpha)\). We give its inverse extension and gluing,
the exact linear-envelope comparison, the correctly typed
target equation, and the quotient that parameterizes coefficients
for a fixed \(f\). A concrete example has the same \(f\) and
two distinct coefficient maps
(p.~\pageref{eup:case-affine-universality}; full derivation,
p.~\pageref{eup:proof-affine-universality}).
\item The source's two generator strata give precisely the
existing associator and symmetry; the unit is compared by the
coordinate flip and the already proved inverse unit maps. The
full coherence and pullback assertions retain their exact
split and quotient-structure-sheaf scopes
(p.~\pageref{eup:case-coherence}; retained global theorem,
p.~\pageref{cm:thm-global-unit-descent}).
\item \textbf{The inverse objects for the scalar extension product.}
Theorem~\ref{iec:thm-invertible}, on
p.~\pageref{iec:thm-invertible}, with proof on
p.~\pageref{iec:proof-invertible}, gives the exact
line and residual-generator criterion. It constructs
the inverse globally from the actual unit automorphism
cocycle, without a regularity assumption on the scalar.
The source and affine human proof scopes are recorded
on p.~\pageref{iec:sf-invertible}.

\item \textbf{The tensor cokernel and all finite ranks.}
Proposition~\ref{iec:prop-tensor-cokernel}, on
p.~\pageref{iec:prop-tensor-cokernel}, with proof on
p.~\pageref{iec:proof-tensor-cokernel}, gives the two
quotient inverses and the complete involution matrix.
Theorem~\ref{iec:thm-all-ranks}, on
p.~\pageref{iec:thm-all-ranks}, with proof on
p.~\pageref{iec:proof-all-ranks}, gives the exact
coinvariant criterion, its local inverse maps and
the rank-zero counterexample. The literal source
scope is retained on p.~\pageref{iec:sf-all-ranks}.

\item \textbf{The target-wise Hom comparison and its dual.}
Proposition~\ref{iec:prop-universal-hom}, on
p.~\pageref{iec:prop-universal-hom}, with proof on
p.~\pageref{iec:proof-universal-hom}, identifies the
universal Hom and base-change conditions through
their actual inverse maps. The integral polynomial
example gives an isomorphism on invariants over
\(\mathbb Z[X]\) and computes its kernel and cokernel
after the stated residue-field change.
The source quantifiers are recorded on
p.~\pageref{iec:sf-universal-hom}.
\item At zero parameter, the extension-product torsor is the contracted
pushout along \(h(u_1,u_2)=u_1b_2+b_1u_2\), through explicit fiber-product
and torsor inverse maps. For a fixed two-trivialized line extension, the
admissible quadratic forms constitute a torsor under the square of the
line, with an explicit projective-line obstruction to a global section;
the trace condition is given its precise typed meaning
(p.~\pageref{aqp:case-zero-torsors};
theorem and proof, pp.~\pageref{aqp:thm-admissible-product},
\pageref{aqp:proof-admissible-product}).
\item The full homogeneous product formula includes both squared
augmentations. Its coefficient expansion, origin changes and inverse
algebra comparison hold integrally, and its discriminant is the product
of the two input discriminants
(p.~\pageref{aqp:thm-admissible-product},
equation~\eqref{aqp:eq-homogenized}).
\item The map of quadratic covers is finite faithfully flat of rank two
on the base open where at least one input cover is étale. On every
remaining geometric fiber, the explicit tensoring of a principal-ideal
injection fails to remain injective, in every characteristic
(p.~\pageref{aqp:case-flat-locus}).
\item The literal cyclic union equations on the three-arc sheet are
equivalent, by inverse maps, to a single subset repeated three times.
The intended geometrical reconstruction remains unresolved; its indices
and prime notation are retained
(p.~\pageref{arc:case-literal-unions}).
\item \textbf{The gluing question.}
The intervening leaf of cote~71, scan~4, is recorded on
p.~\pageref{cgl:sf-thesis-notice}. The question on scan~6
concerns the closed set along which two pieces are joined
(p.~\pageref{cgl:case-thesis-notice}).
\item \textbf{How far a cut can be shrunk.}
For the quotient over the original space,
Theorem~\ref{ivt:shrink} characterizes the closed restrictions
that preserve it. The comparison is unique even at inseparable
lifts. With both boundaries covered, on a connected surface it
suffices to retain the individual edges
(Theorem~\ref{ivt:ambient}). The limiting comb on
p.~\pageref{ivs:comb} explains the difficulty in general spaces.
For the original question see p.~\pageref{cgl:sf-shrinking-question}.
\item \textbf{The cancelled ordered-set diagram.}
The working sheet described on p.~\pageref{cgl:case-cancelled-diagram}
is crossed out. Its flag and connected-component diagrams belong to a withdrawn construction, and no theorem is drawn from them. The cancelled sheet is described on p.~\pageref{cgl:sf-cancelled-diagram}.
\item \textbf{Local pieces and the two gluing quotients.}
Theorem~\ref{cgl:thm-local-cut-gluing}, on
p.~\pageref{cgl:thm-local-cut-gluing}, gives a fully defined construction
from a closed set and disjoint relative opens covering its frontier.
The proof on p.~\pageref{cgl:proof-local-cut-gluing} supplies inverse
homeomorphisms between the open gluing and the closed-piece quotient,
the exact local inclusions, all labeled fibers, morphisms and open
restrictions. An explicit example shows the role of the displayed
regularity condition. The unselected source primes and the interrupted
ending remain recorded on p.~\pageref{cgl:sf-local-gluing}.
\item \textbf{Regular open sets.}
For the passage from gluing to the conditions on open sets see
p.~\pageref{rop:case-bank-circular}. The intervening scan~9 of
cote~71 is recorded on p.~\pageref{rop:sf-bank-circular}.
\item \textbf{Regular open partners and local closedness.}
Theorem~\ref{rop:thm-regular-local-closed}, on
p.~\pageref{rop:thm-regular-local-closed}, proves the four corrected
conditions, the unique complement partner and its involution, and the
criterion for removing a relatively open subset from a closed set.
The proof on p.~\pageref{rop:proof-regular-local-closed} gives all
inverse subspace maps and open restrictions. A three-point example
shows exactly why the source's fourth condition needs density;
p.~\pageref{rop:sf-regular-complements} preserves the literal reading.
\item \textbf{Three regions and their recoverable closed support.}
Theorem~\ref{trc:thm-three-regions}, on
p.~\pageref{trc:thm-three-regions}, gives inverse constructions
between three regular open regions and the stated regular closed
support data. Its proof on p.~\pageref{trc:proof-three-regions}
checks every boundary identity and both composites in any
topological space. The singleton counterexample and the
manuscript boundary notation are recorded on
p.~\pageref{trc:sf-three-regions}.
\item \textbf{Components and flags.}
The crossed comparison in \S\ref{wsc:sec-withdrawn} leaves open
the relation of the proposed complex to \(\Sigma(|K|,|L|)\).
\item \textbf{The rigid full-basis model.}
Theorem~\ref{pin:thm-rigid-model}, on
p.~\pageref{pin:thm-rigid-model}, classifies marked rank-one operator
chains by unit diagonal parameters and arbitrary adjacent parameters.
The proof on p.~\pageref{pin:proof-rigid-model} supplies both groupoid
functors, unique marked arrows, inverse matrices and all scalar
extensions. The following rescaling maps distinguish the source's
chain coefficient from its diagonal coefficient. Grothendieck's coordinates, the classification in Theorems~68.4--68.5 of the compilation and the limits of the source are discussed on p.~\pageref{pin:sf-rigid-model}.
\item \textbf{Flags and the two excluded pencil sections.}
Theorem~\ref{pin:thm-flag-pencils}, on
p.~\pageref{pin:thm-flag-pencils}, identifies every nondegenerate flag
in the fixed marked model with a scalar $z$ for which $1+\kappa z$ is
a unit. Its proof on p.~\pageref{pin:proof-flag-pencils} gives the
normalization over rings with nilpotents, the exact kernel and quotient
maps, and recovery from any pencil member indexed $0\leq j\leq n$.
The two bad sections are tied to their $C,D$ labels by explicit vectors;
the source interchanges and unresolved final glyph remain on
p.~\pageref{pin:sf-flag-pencils}.
\item \textbf{Unit vectors, rigidification and invariant quadratic forms.}
The unit-vector construction on p.~\pageref{qrd:case-unit-vectors}
identifies the retained square-root torsor by \(\Theta=q^{-1}(1)\).
The product equivalence on p.~\pageref{qrd:case-rigidification-product}
gives both rigidification functors, inverse arrows and evaluation
comparisons. Theorem~\ref{qrd:thm-invariant-forms}, on
p.~\pageref{qrd:thm-invariant-forms}, computes the complete
coefficient scheme, including the annihilator parameter in
characteristic two; its proof is on
p.~\pageref{qrd:proof-invariant-forms}.
The exact coefficient scaling and associated-reflection maps follow
that proof. The primary-source mixed-sign repair is on
p.~\pageref{qrd:sf-invariant-signs}.
\item \textbf{The restricted pairing and the projective polar map.}
Proposition~\ref{qrd:prop-polar-pair}, on
p.~\pageref{qrd:prop-polar-pair}, gives the exact isomorphism
locus and both inverse linear and projective maps.
The proof on p.~\pageref{qrd:proof-polar-pair} includes the
scheme equations and arbitrary base changes.
The exact sequence~\eqref{qrd:eq-pairing-exact} also computes
the cokernel before restricting to that locus.
The source's two successive pairing conditions and the
characteristic-two calculation are recorded on
p.~\pageref{qrd:sf-polar-pair}.
\item \textbf{The represented projective kernel and the antipode sign.}
Theorem~\ref{qrd:thm-projective-kernel}, on
p.~\pageref{qrd:thm-projective-kernel}, gives the full kernel
equations, their group law, inverse matrices and scalar extensions.
Its proof on p.~\pageref{qrd:proof-projective-kernel} also
identifies the unit-pairing case with \(\mu_2\), including
its infinitesimal points. The exact scalar comparison of
the two antipode signs and their linear fixing equations
is recorded on p.~\pageref{qrd:sf-antipode}.
The crossed-out and unfinished calculations are described with the source.
\item \textbf{Forms, quotient actions and bitorsor transport.}
Theorem~\ref{qrd:thm-represented-descent}, on
p.~\pageref{qrd:thm-represented-descent}, supplies the two
torsor-of-forms functors, the exact image of inflation from
the represented quotient, and both inverse bitorsor
transport maps. Its proof on
p.~\pageref{qrd:proof-represented-descent} gives every
contracted-product comparison; the following formulas
give the module, tensor, unit, dual and base-change maps.
The source scope and the retained quotient action are on
p.~\pageref{qrd:sf-represented-descent}.
\item \textbf{Line pairings and the affine normalization fiber.}
Proposition~\ref{ldp:prop-line-pairings}, on
p.~\pageref{ldp:prop-line-pairings}, gives the contraction and adjacent
chain isomorphisms with their inverses. Evaluation identifies the
rank-one quotient $F/\Delta$ with $P_0^\vee$ and makes the specified
normalization fiber a $\Delta$-torsor. The proof on
p.~\pageref{ldp:proof-line-pairings} supplies the exact pullback maps
and a projective-line example that obstructs replacing this dual by
$P_0$. The source's dual signs and adjacent-index range are retained
on p.~\pageref{ldp:sf-line-duals}.
\item \textbf{The odd-rank orthogonal quotient.}
Theorem~\ref{oqs:thm-odd-quotient}, on
p.~\pageref{oqs:thm-odd-quotient}, proves the canonical decompositions
$\operatorname{GO}(q)\simeq\operatorname{SO}(q)\times\mathbf G_m$
and $\operatorname O(q)\simeq\operatorname{SO}(q)\times\mu_2$
for the stated regular odd-rank quadratic modules. Its proof on
p.~\pageref{oqs:proof-odd-quotient} constructs the integral
half-discriminant and gives every inverse on points and fppf quotients.
A characteristic-two matrix verifies the exact limit of passing to
the polar bilinear group. The original source scope is recorded on
p.~\pageref{oqs:sf-odd-quotient}.
\item \textbf{Adjacent products and the trace-level parameter.}
Proposition~\ref{apt:prop-adjacent-product}, on
p.~\pageref{apt:prop-adjacent-product}, computes both adjacent products,
their inverses and the descended projective trace function. The proof
on p.~\pageref{apt:proof-adjacent-product} identifies the integral
trace-level equation with its normalized equation on the precise
unit locus, by inverse coordinate-algebra maps. The following
source-coordinate comparison proves the missing constant in the
later cross term. The cancelled and active source stages, including
the normalized missing factor, are separated on
p.~\pageref{apt:sf-adjacent-products}.
\item \textbf{The Hermitian coefficient correspondence.}
Theorem~\ref{hrc:thm-hermitian-recurrence}, on
p.~\pageref{hrc:thm-hermitian-recurrence}, classifies invariant
Hermitian forms for the specified marked operators where the
eigenvalue differences are units. Its proof on
p.~\pageref{hrc:proof-hermitian-recurrence} gives the inverse Gram-matrix
construction, the alternating conjugation and the exact annihilator
condition on the normalized coefficients. Rational, complex and
integral examples verify the zero, conjugation and unit-scope
boundaries. The overwritten and cancelled source formulas remain
visible in the account on p.~\pageref{hrc:sf-hermitian-recurrence}.
\item \textbf{The Hurwitz square and the specified product relation.}
Theorem~\ref{hrf:thm-hurwitz}, on
p.~\pageref{hrf:thm-hurwitz}, gives the word automorphism,
its inverse, all powers and the natural conjugation comparison.
Its proof on p.~\pageref{hrf:proof-hurwitz} includes the
two product presentations and their inverse generator maps.
The associated-action adjunction on
p.~\pageref{hrf:case-associated-action} gives both Hom maps
and both triangles. The unresolved manuscript identifications
remain in the source notice on p.~\pageref{hrf:sf-hurwitz}.
\item \textbf{The frame determinant and the local quadratic conditions.}
Proposition~\ref{hrf:prop-frame-locus}, on
p.~\pageref{hrf:prop-frame-locus}, gives the determinant
open, its adjugate inverse and every change-of-frame map.
The proof on p.~\pageref{hrf:proof-frame-locus} verifies
all local quadratic conditions in a dependent three-line
example and computes its kernel and image.
The adjacent products explicitly evaluate the additional
rotation condition. The exact source scope is on
p.~\pageref{hrf:sf-frame}.
\item \textbf{Rotation images and the complete extension fiber.}
Theorem~\ref{hrf:thm-image-reconstruction}, on
p.~\pageref{hrf:thm-image-reconstruction}, recovers the
reflection lines from consecutive images, with its proof
on p.~\pageref{hrf:proof-image-reconstruction}.
The radical calculation on p.~\pageref{hrf:case-radical-control}
gives the exact comparison with double perpendiculars.
Theorem~\ref{hrf:thm-extension-fiber}, on
p.~\pageref{hrf:thm-extension-fiber}, represents all
compatible involutive extensions; its proof on
p.~\pageref{hrf:proof-extension-fiber} gives the inverse
triples, arrows and descent. The broader projective
existence and uniqueness question remains explicit on
p.~\pageref{hrf:sf-extension}.
\item \textbf{The retained angle and trace correction.}
The application on p.~\pageref{hrf:case-angle-application}
uses exactly Propositions~\ref{pr:prop-reflection-ratio}
and~\ref{pr:prop-euclidean-control}, with their complete
proofs on pp.~\pageref{pr:prop-reflection-ratio:proof}
and~\pageref{pr:prop-euclidean-control:proof}.
The coefficient substitution and both parameter inverses
are printed there; no new formal theorem is added.
The source comparison is on p.~\pageref{hrf:sf-angle}.
\item \textbf{The group $U_\rho$ over every base.}
Theorem~\ref{ucr:thm-group}, on p.~\pageref{ucr:thm-group}, constructs
the smooth one-dimensional group with law $t+s+\rho ts$ and gives all
Hopf maps, inverse maps and scalar extensions. The proof on
p.~\pageref{ucr:proof-group} identifies its additive and multiplicative
specializations and verifies the exact universal unit criterion.
Grothendieck's definition, the pointwise statement of Theorem~68.1 in the compilation and the declared
scheme-level proof scope are recorded on p.~\pageref{ucr:sf-group}.
\item \textbf{The full linear and projective centralizers.}
Theorem~\ref{ucr:thm-centralizer}, on
p.~\pageref{ucr:thm-centralizer}, gives the unique scalar and rank-one
coefficients of every commuting endomorphism. Its proof on
p.~\pageref{ucr:proof-centralizer} constructs the inverse coefficient
maps, the product decomposition of the unit group and the full fppf
projective inverse in rank at least three. In rank two,
Proposition~\ref{ucr:prop-rank-two} identifies the extra stabilizer
of the initial point inside the square roots of unity and gives
its action on the one-parameter group. At trace zero the whole
group of square roots occurs, even in characteristic two. The source's dual
operation and its point/projective scopes are recorded on
p.~\pageref{ucr:sf-centralizer}.
\item \textbf{Starts, flags and the scheme-theoretic doubled divisor.}
Theorem~\ref{std:thm-divisor-torsor}, on
p.~\pageref{std:thm-divisor-torsor}, identifies the start and flag torsor
with $U_\rho$ and with the complement of the full two-section divisor.
The proof on p.~\pageref{std:proof-divisor-torsor} gives the exact
change from the earlier flag normalization, every action inverse and
the projective automorphisms acting identically on the divisor.
At coincident sections, the doubled structure gives the additive
group through its explicit inclusion in the section stabilizer.
Proposition~\ref{std:prop-twist} gives the inverse construction
from a torsor. Figure~\ref{std:fig-change} illustrates the
obstruction to choosing one flag globally.
\item \textbf{The quadratic intersection and characteristic-two sections.}
Proposition~\ref{qci:prop-intersection}, on
p.~\pageref{qci:prop-intersection}, writes the complete polynomial
condition cutting the isometric subgroup out of the centralizer.
The proof on p.~\pageref{qci:proof-intersection} keeps both mixed and
quadratic terms and computes the normalized characteristic-two
example as $\mu_2$, with full inverse maps. Its nonidentity
infinitesimal section has identity geometric specializations, as the
explicit evaluation maps show. Theorem~\ref{apf:thm-strict}
gives the exact conditions for a strict section locally in the
Zariski, étale and fppf topologies. See also the source discussion
on p.~\pageref{qci:sf-quadratic-intersection}.
\item \textbf{Extending a form from infinity.}
For reflections an invariant form extends precisely when its extra
annihilator coefficient vanishes
(Theorem~\ref{awc:thm-ambient-invariants}).
For general multipliers Proposition~\ref{awc:prop-lift-shifts}
gives the second obstruction and the parameter scheme of
normalized extensions.
\item \textbf{The two polar determinants.}
They have a common weight. One uses the full continuant, the
other the negative of a boundary minor
(Theorem~\ref{awc:thm-weighted-continuants}).
See p.~\pageref{awc:sf-continuants} for the indexing on cote~72.
\item \textbf{The continuant and invariant flags.}
The parity-normalized continuant generates the annihilator of the
edge ideal over the integers. In characteristic two each maximal
matching supplies a socle vector, including matchings smaller than
the maximum (Proposition~\ref{awc:prop-flag-ann} and
Figure~\ref{awc:fig-maximal}).
\item \textbf{Two changes of variables on cote~72.}
Reversing the path exchanges the end minors. Translating each
edge weight by four gives \eqref{cbi:eq-shift-integral}.
See p.~\pageref{cbi:sf-shift} for the factor needed on scan~50.
\item \textbf{The norm of the fixed vector.}
The first two coordinates determine the norm over every ring
(Theorem~\ref{cbi:thm-boundary-vector}). Subtracting the first
coordinate times the initial vertex reverses its sign,
even over a base where the center cannot be normalized
\eqref{cbi:eq-scaled}.
\item \textbf{The precise smoothness opens of the two quadrics.}
Theorem~\ref{pqs:thm-smoothness}, on
p.~\pageref{pqs:thm-smoothness}, identifies the smoothness opens by
the boundary discriminants. Its proof on
p.~\pageref{pqs:proof-smoothness} retains integral halves, computes
the characteristic-two polar radical and its quadratic value, and
supplies the projective-chart and scalar-extension maps. The source's
ambient determinant sign and its already qualified later criteria
are recorded on p.~\pageref{pqs:sf-smoothness}.
\item \textbf{Antipodal fixed schemes and binary sections.}
Theorem~\ref{apf:thm-antipodal-schemes}, on
p.~\pageref{apf:thm-antipodal-schemes}, gives the full fixed schemes
in both parity cases, with their actual nilpotent equations.
The proof on p.~\pageref{apf:proof-antipodal-schemes} constructs every
basis inverse, the two disjoint binary sections and the characteristic-two
double section. Proposition~\ref{apf:prop-mixed} gives
the equations over a general base. The source's identity and
tangent qualifications are
retained alongside its broader fixed-locus sentence on
p.~\pageref{apf:sf-antipode}.
\item \textbf{Integral dual bases and typed polar maps.}
Theorem~\ref{pdm:thm-dual-bases}, on
p.~\pageref{pdm:thm-dual-bases}, gives every inverse pairing entry,
both inverse products and the independent changes of source and
target bases. The proof on p.~\pageref{pdm:proof-dual-bases} also
compares the two determinant conventions by an explicit transpose
and sign map. The original source signs and subscripts are recorded
on p.~\pageref{pdm:sf-dual-bases}.
\item \textbf{The four boundary continuants and condensation.}
Theorem~\ref{pdm:thm-condensation}, on
p.~\pageref{pdm:thm-condensation}, proves the complete transfer
matrix and its integral determinant identity. The proof on
p.~\pageref{pdm:proof-condensation} gives the reverse product
of inverses on its exact coefficient open, with both products
checked. The source scope is on p.~\pageref{pdm:sf-condensation}.
\item \textbf{The denominator of the inverse polar map.}
Theorem~\ref{pdm:thm-composition} computes both polar compositions.
Grothendieck's integral numerator gives the least common denominator
\(b\sigma\) over the universal coefficient ring.
Theorem~\ref{pdm:thm-denominator} gives the ideal of all possible
multipliers over any base, including specializations where the
least denominator decreases.
\item \textbf{Dual vertices when the polar map degenerates.}
Theorem~\ref{pdm:thm-dual-vertices} gives the integral norms and the
coefficient ideal of each dual vertex. Theorem~\ref{pdm:thm-minors}
gives all the polar minors' ideals and identifies a reduced common
zero scheme over the universal ring. A single blowup records the
limiting positions of all the vertices. Figure~\ref{pdm:fig-graph}
shows what changes if one first passes to characteristic two.
\item \textbf{The centered dual vertices and the facets.}
In Theorem~\ref{csp:thm-two-frames} the normals \(d_i\)
form an affine frame on \(D(b\rho)\). Two distinct marks
give the same centered dual vertex precisely on \(\sigma=0\).
The facet equations remain distinct. Proposition~\ref{csp:prop-tangency}
determines the polar and the tangency scheme of each marked facet.
\item \textbf{The centered invariant line.}
At a finite center the invariant forms on the directions
correspond to the ambient invariant forms vanishing on the
fixed vector. For the projection and a characteristic-two
example at infinity see \S\ref{csp:subsec-invariant-reuse}.
\item \textbf{The vertex sphere and the first sum.}
Theorem~\ref{csp:thm-centered-sphere} computes the two levels
\(H\) and \(M=4H-\rho^2\). A unit homothety exists locally
in the flat topology precisely when their principal ideals agree
(Proposition~\ref{csp:prop-radius}). The example with edges
\(1,1,t\) requires an inseparable extension.
\paragraph{Recovering the realization from infinity.}
Theorem~\ref{thm:npl-normalization} lifts a strict projective
reflection uniquely in vector rank at least three. In rank two
the scheme of lifts is the fixed scheme on the projective line
(Proposition~\ref{npl:prop-two}). For the whole string,
Theorem~\ref{npl:thm-strings} identifies the extra incidence
conditions needed to recover an initial point when the first
generator at infinity can become the identity.
At a finite center Theorem~\ref{npl:thm-centered} recovers the
marked realization and the normalized quadratic form.
There are exactly two further stable hyperquadrics when
\(\beta_0=2,\ \beta_1=0\) and none elsewhere
(Theorem~\ref{npl:thm-exceptions}, Figure~\ref{npl:fig-conics}).
Their equations acquire a sign under a generator.
\paragraph{Every invariant subspace over a field.}
Theorem~\ref{thm:ivs-classification} gives Grothendieck's
field list, also proved in
\citep[Theorem~68.2, p.~347]{Hua2026}, for arbitrary admissible
diagonal parameters. The predecessor coefficient one forces the image
roots of an invariant subspace to form a suffix; the two
endpoint spaces then differ by dimension one. Backward
recurrences give the kernel intersections and their exact
coordinate inverses, including all field-extension maps.
Section~\ref{sec:ivs-source-list} proves the linear-to-projective
translation and corrects the membership sign and the
unqualified intermediate vertical arrows in the manuscript.
\paragraph{The exact number of invariant subspaces.}
Theorem~\ref{thm:ivs-counts} proves every
coincidence and gives the count \(4+2z-c\), with \(z\) the
number of zero edge parameters and \(c\) the number of the
specified coincident pairs. We prove the universal upper bound,
its equality criterion and its field-dependent attainment.
For zero diagonal shifts the maximum is \(n+3\), attained
precisely when the nonzero edges form a matching.
The complete five-member chain over \(\mathbb F_2\) corrects
the weaker four-space criterion on cote~72, scan~81, while
retaining the source's stronger sufficient condition.
\paragraph{Irreducibility and the boundary coordinate.}
Theorem~\ref{thm:ivs-irreducibility} computes
the common fixed vector and its boundary coordinate as a
signed tridiagonal determinant. It proves the exact
irreducibility criterion in
\citep[Theorem~68.3, p.~348]{Hua2026}, as read here on
cote~72, scan~83. Corollary~\ref{ivs:cor-hyperplane} gives the
separate test for invariant hyperplanes. In the reflection specialization, we prove
the characteristic-two parity by the unique matching
calculation and identify the radical by inverse coordinate
maps. A fully calculated smooth quadric over \(\mathbb F_4\)
has the asserted proper fixed line, with all relations made
explicit. The source credit and its later parity correction
are recorded in Section~\ref{sec:ivs-source-irreducibility}.
\item \textbf{The exact strong split-pinning criterion.}
Theorem~\ref{thm:split-pinning-equivalence}, with proof on
p.~\pageref{sec:proof-split-pinning-equivalence}, derives the unit
normalization scalars from the split orbit and gives both triangular
coordinate inverses, transported retractions and all flag maps over
an arbitrary ring. The source's later direct-summand convention and the scope of Theorem~68.6 of the compilation are discussed on
p.~\pageref{sec:source-strong-pinning}.
\item \textbf{What the successive orbit vectors span.}
Proposition~\ref{pin:prop-independent} gives the cancellation
criterion over a ring and the successive cyclic quotients.
Figure~\ref{pin:fig-index} shows the four cosets for two integral
reflections. Corollary~\ref{pin:cor-pure} explains when independence
after every change of ring supplies a retraction.
\item \textbf{Local primed starts and their entire parameter scheme.}
Theorem~\ref{thm:local-primed-starts}, proved on
p.~\pageref{sec:proof-local-primed-starts}, gives the exact dual and
triangular inverses, the rank-two kernel, and the start scheme
\(\operatorname{Spec}R[X,Y,(X(AX+BY))^{-1}]\).
Its local sections and finite localization maps make the source's
primed local criterion effective without choosing a global start.
\item \textbf{The missing opposite pairing is detected by one operator.}
The rational example in Section~\ref{sec:one-sided-pinning-example}
satisfies the full primed basis and covector conditions, while
\(\tau_0\tau_2-\tau_2\tau_0=e_1e_2^*\).
This exact map isolates the unprimed heading's missing hypothesis;
the later source proof's switch to the primed conditions is preserved
on p.~\pageref{sec:source-one-sided-pinning}.
\item \textbf{The moved prefix and the adjacent projective scalar.}
Section~\ref{sec:moved-prefix} gives the exact graph line and its
coefficient inverse. Section~\ref{sec:adjacent-noncommutation} retains
every term of the scaled commutator and proves adjacent projective
noncommutation over every nonzero test ring. These are consequences of the proved strong split-pinning theorem; the source's omitted vector, scalar terms and endpoint are discussed in Section~\ref{sec:source-flag-motion}.
\item \textbf{Three theta regions and their exact cycle labels.}
Theorem~\ref{thm:theta-separation}, proved in
Section~\ref{sec:proof-theta-separation}, reconstructs the three
components of a finite triangulated surface from separation by any
two theta loops. Triangle coefficients, sector labels and the
two-side quotient have explicit inverse maps. The hexagonal surface
in Section~\ref{sec:theta-hexagon-boundary} shows the exact boundary
of a simple-closedness reading; the unfinished original terminology
remains recorded in Section~\ref{sec:source-theta-separation}.
\item \textbf{Individual and adjacent orders.}
Theorem~\ref{thm:rank-one-powers} retains the image annihilator
of one displacement. For a marked pair with arbitrary unit
diagonal parameters, Theorem~\ref{op:thm-cubic} extends the involutive cubic of \citep[Theorem~66.3(2), p.~340]{Hua2026}. A return amounts to a monic quadratic
dividing a geometric sum. Along a chain the product relations
give independent factorization rings once the first diagonal
unit is chosen (Theorem~\ref{op:thm-chain}). Adding generator
orders can force a residue characteristic. In
Example~\ref{op:ex-255} the parameter scheme for orders
\(2,5,5\) is \(\operatorname{Spec}\mathbb F_{16}\).
\item \textbf{The missing scale in the Whitney recursion.}
Theorem~\ref{thm:scaled-whitney-recursion}, proved in
Section~\ref{sec:proof-scaled-whitney-recursion}, supplies both
orthogonal coordinate maps and retains \(\beta_0\) in the lower form.
Milnor's precise Whitney and symbol theorems carry the calculation
to the stated field invariants. The real witness in
Section~\ref{sec:whitney-real-witness} detects the omitted scale by
explicit nonzero symbol and cohomology classes; the later corrected
source ternary formula is preserved.
\item \textbf{A global unit vector removes the top characteristic class.}
Theorem~\ref{thm:unit-vector-top-class} constructs the orthogonal projection,
its inverse and its compatibility with arbitrary base change. The resulting
rank reduction gives \(w_r(q)=0\); see page~\pageref{thm:unit-vector-top-class}.
\item \textbf{Ternary diagonalization with the exact scale.}
Theorem~\ref{thm:ternary-orthogonal-basis} gives both coordinate maps and
\(q\simeq\langle1,\beta_0(4-\beta_0-\beta_1),\beta_0\beta_1\rangle\).
It preserves the later correct calculation in Grothendieck's manuscript;
see page~\pageref{thm:ternary-orthogonal-basis}.
\item \textbf{The Clifford conic and the global obstruction.}
Theorem~\ref{thm:even-clifford-conic-obstruction} identifies the conic with
rank-two right ideals, including inverse maps, and separates a zero Brauer
obstruction from global triviality. Its example over \(\mathbb P^1_{\mathbb C}\)
has a unit vector and \(w_1=w_2=0\), while its conic is nonconstant;
see page~\pageref{thm:even-clifford-conic-obstruction}.
\item \textbf{Five degree-one Kummer generators.}
Theorem~\ref{thm:five-kummer-generators} proves
\[H^1(\operatorname{Spec}\mathbb Z[x,y,1/(2xy(4-x-y))],\mathbb F_2)
\simeq\mathbb F_2^5,\] with explicit unit, torsor and exponent inverses.
The fifth generator is \(\{2\}\); see page~\pageref{thm:five-kummer-generators}.
\item \textbf{The degree-two product image.}
Theorem~\ref{thm:degree-two-kummer-products}
(p.~\pageref{thm:degree-two-kummer-products}) determines the five
relations and ten independent products on the ternary parameter
surface. An explicit residue and specialization map recovers every
coefficient; the four classes written in the manuscript generate a
seven-dimensional degree-two image.
\item \textbf{Higher classes beyond degree-one products.}
Theorem~\ref{thm:universal-symmetric-form}
(p.~\pageref{thm:universal-symmetric-form}) computes the generic
symmetric-form units and degree-one group, and detects every higher
Stiefel--Whitney class by iterated residues after one diagonal map.
\item \textbf{The integral reduced polar determinant.}
Lemma~\ref{lem:reduced-polar-determinant}
(p.~\pageref{lem:reduced-polar-determinant}) proves its integral
primality and the exact coefficient and root maps. Its tridiagonal
specialization recovers the manuscript's parity rule.
\item \textbf{A finite coordinate for every Chern polynomial.}
Theorems~\ref{thm:projective-finite-chern-exponent}
and~\ref{thm:projective-finite-chern-operations}
(pp.~\pageref{thm:projective-finite-chern-exponent},
\pageref{thm:projective-finite-chern-operations}) assign every
algebraic vector bundle on \(\mathbb P^d_{\mathbb C}\) a unique
\(\mu\in\mathbb Z/N\mathbb Z\), where \(N\) is the least
power of two greater than \(d\).  Its total mod-two Chern class is
\((1+ht)^\mu\); binary digits recover \(\mu\) from the actual
Chern coefficients.  The exact-sequence, tensor, dual and twist
formulas give the explicit ring quotient in
Theorem~\ref{thm:projective-finite-chern-grothendieck-quotient}.
\item \textbf{The least common realization rank.}
Theorem~\ref{thm:projective-optimal-uniform-chern-rank}
(p.~\pageref{thm:projective-optimal-uniform-chern-rank}) constructs
every exponent at rank \(d\) by a polynomial multiplication matrix,
with local quotient maps and their inverses.  A nonzero top Chern
coefficient proves that no smaller rank realizes every exponent.
The construction is identified, including its dual and line twist,
with the Schwarzenberger presentation.
\item \textbf{The sharp rank for the exponent minus two.}
Theorem~\ref{thm:projective-negative-even-exponent-minimal-rank}
and Corollary~\ref{cor:projective-even-negative-exponent-rank}
(pp.~\pageref{thm:projective-negative-even-exponent-minimal-rank},
\pageref{cor:projective-even-negative-exponent-rank}) give minimum
rank \(d-1\) when \(d\geq3\) is odd, and \(d\) when
\(d\geq2\) is even.  The odd-dimensional minimizer carries a
specified nondegenerate alternating form and is compared by actual
inverse bundle maps with the classical null-correlation construction.
\item \textbf{The whole cohomology ring of a universal quadratic family.}
Theorems~\ref{thm:vector-bundle-universal-quadratic-ring}
and~\ref{thm:vector-bundle-universal-relative-basis}
(pp.~\pageref{thm:vector-bundle-universal-quadratic-ring}
and~\pageref{thm:vector-bundle-universal-relative-basis}) give the
ring over every noetherian \(\mathbb Z[1/2]\)-scheme, with the
actual Chern corrections, squarefree coefficient inverse, relative
class map, and canonical arbitrary base-change isomorphism.
The coefficient proof allows zero divisors and a nonnilpotent
Kummer class of \(-1\).
\item \textbf{Arithmetic fibres and projective parity.}
Corollaries~\ref{thm:complex-universal-quadratic-cohomology},
\ref{thm:integral-universal-cohomology-ring},
and~\ref{thm:rational-universal-cohomology-ring} identify the
complex, integral, and rational presentations through actual
coefficient pullbacks.  The rational generic-image quotient keeps
its separate restriction-theorem dependency.
Corollaries~\ref{thm:split-projective-quadratic-ring}
and~\ref{thm:arbitrary-projective-quadratic-ring} give the projective
ring models with their explicit inverse substitutions.
The finite Chern coefficient theorem supplies the input for
arbitrary bundles; the square of the unique degree-one class
distinguishes the two parity classes when \(d\geq1\).
\item \textbf{The actual generic image and all restriction kernels.}
Chapter~\ref{ch:generic-arithmetic-restriction} computes the generic
characteristic algebra, with its ordered-residue coefficient inverse.
Theorems~\ref{thm:universal-generic-restriction},
\ref{thm:rational-universal-restriction},
\ref{thm:integral-universal-generic-restriction} and
\ref{thm:arbitrary-projective-generic-restriction} identify the respective
restriction kernels with explicit bases and generating ideals.
Theorem~\ref{thm:arithmetic-coefficient-ring} gives
\(H^*(\operatorname{Spec}\mathbb Z[1/2],\mathbb F_2)
 =\mathbb F_2[\epsilon,\kappa]/(\epsilon\kappa,\kappa^2)\),
with the actual rational retraction and complex quotient.
The binary presentation and the integral-to-complex linear section
keep their exact algebraic scopes.
\item \textbf{The global-sign map and the integral split Clifford model.}
Theorem~\ref{thm:farey-global-sign-map} includes every level \(N\ge2\),
with exact marked rotations, cell counts and genus. The normalized
adjoint parameters and affine-to-projective support comparison follow
in Corollary~\ref{cor:signed-adjoint-normalized-parameters} and
Remark~\ref{rem:adjoint-homogenized-supports}.
Theorem~\ref{thm:integral-split-clifford-conic} gives the split even
Clifford algebra, its Azumaya inverse, conic charts and right-ideal
correspondence over every commutative ring, including characteristic
two, with arbitrary base change. The direct-summand hypothesis is explicit.
\item \textbf{Recognizing Borel subgroups from Lie planes at two.}
Theorem~\ref{lp:thm-precision} gives the least precision needed
to lift a plane closed under brackets to test whether it comes
from a Borel, for both split groups of type \(A_1\) over a
discrete valuation ring of mixed characteristic \((0,2)\).
The proof on p.~\pageref{lp:proof-precision} combines the
tangent map on cote~82 \citep[scans~77--79]{GrothCote82}
with the ternary equation of
\citet[(7), p.~10]{IVKlopschVoll}.
\item \textbf{Common polygonal arcs.}

Theorem~\ref{thm:polygon-common-arc-gluing} classifies two polygonal
Jordan curves meeting exactly in a nondegenerate closed arc.
Deleting the open common arc produces a Jordan polygon.  The shared
endpoints remain on its boundary; the shared open arc lies in its
interior for adjacent regions and in its exterior for nested regions.
The proof specifies both open components and the closed bounded region.

\item \textbf{Three good vertices.}
Theorem~\ref{thm:polygon-three-good-vertices} proves that every simple
polygon with nonzero edges has at least three nonflat good vertices,
at least two with interior triangles.  Flat boundary subdivisions
are allowed, and vertices on a neighbor triangle's boundary are not
excluded.  The proof includes the triangulation dual tree, the
exterior pocket, and exact restoration of the original neighbors.
A concave quadrilateral attains both lower bounds.
\item \textbf{Local neighborhoods and convex visibility.}
Theorem~\ref{thm:polygon-two-sided-neighborhoods} gives arbitrarily
small connected neighborhoods of every compact connected subset of
a J-polygon with connected nonempty intersections on both sides.
Theorem~\ref{thm:polygon-finite-convex-hull} identifies the unique
reduced hull polygon and a visible nonvertex boundary point.
Lemma~\ref{lem:polygon-visible-supporting-line} gives the exact
supporting half-plane and whole-line visibility implication without
compactness. Corollary~\ref{cor:convex-polygon-jordan-good} and
Proposition~\ref{prop:polygon-unbounded-large-sector} prove the
convex good-vertex and unbounded-sector assertions at their stated
scopes; the interposed diagonal trial remains distinct and unfinished.
Distinct underlying polygonal circles have only closed-arc and point
intersection components, by Lemma~\ref{lem:polygon-circle-intersections}.
Theorem~\ref{thm:polygon-hull-boundary-gaps} gives exterior visibility
between original polygon vertices for every missing hull-boundary
segment, without an additional J-property assumption.
\paragraph{Hull exteriors and strict corners.}
Proposition~\ref{prop:polygon-hull-exterior} puts the hull exterior,
including boundary gaps off the polygon, in the unbounded complementary
component. Every bounded complementary component lies in the hull
interior. The exterior-visible pair on the source leaf is an exact
reuse of Theorem~\ref{thm:polygon-hull-boundary-gaps}.
Theorem~\ref{thm:polygon-three-strict-corners} gives angles at most
\(\pi\) on a convex boundary and locates at least three strict
corners of any simple polygon at its reduced hull vertices, with the
local Jordan interpretation stated explicitly.
\item \textbf{Interior diagonals with flat subdivisions.} Theorem~\ref{thm:polygon-interior-diagonal-subdivisions} proves that every embedded polygonal circle with at least four listed vertices has a nonadjacent pair joined through the bounded interior, including a triangular boundary with extra collinear listed vertices.
\item \textbf{A complete hull-gap proof of polygonal Jordan separation.}
Propositions~\ref{prop:polygon-exterior-hull-chord}--\ref{prop:polygon-complement-paths-components}
and Lemma~\ref{lem:polygon-two-sided-subarc-neighborhood} give the exact
supporting-chord criterion, nested smaller polygons, corrected regions,
and the two-sided detour. Theorem~\ref{thm:polygon-jordan-hull-gap-induction}
finishes a noncircular induction on the original vertex list, retaining
all collinear subdivisions; see page~\pageref{sec:polygon-hull-gap-jordan}.
\item \textbf{Three-net closure and the boundary of group coordinates.}
Theorem~\ref{thm:coherent-bitorsors-full-faithful} proves full faithfulness
with explicit maps on arbitrary morphisms; Proposition~\ref{prop:group-net-essential-image}
identifies its essential image. Theorems~\ref{thm:three-net-closure-inverses}
and~\ref{thm:three-net-eight-all-coordinates} identify cyclic closure and
give an eight-element obstruction in every coordinate system.
Proposition~\ref{prop:four-variable-moufang-associativity} separates the
Moufang identity from the stronger associative trial. For the
\hyperref[tn:rectangle]{test by rectangles} and
\hyperref[tn:point]{a five-symbol failure of closure}, see
pages~\pageref{tn:rectangle} and~\pageref{tn:point}.
\item \textbf{Three and four projections.}
Theorem~\ref{qa:criterion} recovers four labelled quotients
from the comparison maps. For sets, \S\ref{qa:partitions}
recovers the partitions from incidence, and \S\ref{qa:outer}
describes the automorphisms in the group case.
\item \textbf{Three splittings and normalized quadratic functions.}
Theorem~\ref{thm:three-splittings-quadratic-classification} reconstructs
the extension, its three lifts and their signed commutator from the
cyclic product. Proposition~\ref{prop:finite-module-quadratic-refinement}
gives the exact diagonal existence obstruction over a finite cyclic
ring, including a counterexample to the unrestricted divisibility
claim; see page~\pageref{ch:three-central-splittings}.

Theorem~\ref{thm:universal-normalized-quadratic-fiber} identifies the
universal group with its exact fiber-product image, and
Proposition~\ref{prop:binary-three-splitting-extraspecial} gives the
canonical binary extension as an explicit \(D_8*D_8\), including
its lifted permutation symmetries.
The \hyperref[sf:quaternion-coordinate]{change of coordinates}
identifies the three pullbacks of the quaternion extension
with this group and distinguishes the two rigidity questions.
For a given polar the \hyperref[sf:polar-obstruction]{abelian
extension} tests whether a refinement exists. The
\hyperref[sf:passi]{cyclic presentation} distinguishes this
test from homogeneity.
\item \textbf{Cubic-line coordinates, root planes and exact partitions.}
Theorems~\ref{thm:cubic-partial-section-model} and
\ref{thm:cubic-sixers-weyl-action} identify the partial-section graph
and its full Weyl automorphism group.
Theorem~\ref{thm:cubic-grids-root-planes} gives inverse maps between
the \(120\) grids and \(120\) root planes and between their \(40\)
three-part decompositions. Proposition~\ref{prop:cubic-root-basis-index-three}
corrects the root coefficients while retaining the integral index \(3\).
Theorem~\ref{thm:cubic-partition-groupoid} reconstructs the partitioned
nine-element set intrinsically and gives the precise ordered and
setwise stabilizers; see page~\pageref{ch:cubic-partial-sections-root-planes}.
\item \textbf{Triads, double-sixes and exact symmetry groups.}
Theorem~\ref{thm:cubic-double-six-complement} reconstructs all thirty-six
double-sixes from their fifteen-point complements, with the actual
restriction kernel. Theorem~\ref{thm:cubic-triad-hexagons} and
Proposition~\ref{prop:cubic-grid-coorientation-coordinates} give the
triad, hexagon and grid inverse constructions. Theorem~\ref{thm:cubic-inner-grid-symmetries}
separates the full inner action from its even subgroup.
Proposition~\ref{prop:cubic-swap-parity-subgroup} gives the proper
order-\(648\) generated subgroup; Theorem~\ref{thm:cubic-sylow-normalizer}
gives the full normalizer of order \(324\), with all block and orbit
actions typed; see page~\pageref{ch:cubic-triads-double-sixes}.
\item \textbf{Coorientations, canonical envelopes and relative grid positions.}
Propositions~\ref{prop:cubic-coordinate-triads} and
\ref{prop:cubic-coorientation-torsors} give the exact coordinate triads
and the forty six-element torsors. Theorems~\ref{thm:cubic-pair-graph-envelope}
and~\ref{thm:cubic-nested-envelopes} reconstruct the canonical fifteen-point
envelope and its ambient markings. Theorems~\ref{thm:cubic-relative-triad-orbits}
and~\ref{thm:cubic-relative-grid-orbits} give all four triad orbits and
all five relative grid positions, with exact intersection fibres.
Theorem~\ref{thm:cubic-all-pair-orbits} completes all twelve
ordered type-pair cases for triangles, grids, fifteen-point pair
graphs and sixers, with 35 orbits and exact stabilizers;
see page~\pageref{ch:relative-cubic-grids}.
Theorem~\ref{thm:cubic-shadow-reconstruction} recovers the
omitted three-set intrinsically from shadows and opposed
complementary triads, with a complete reconstruction and natural
inverse. Its three bipartite fibres identify the three Kneser
envelopes and the full inner-grid-group outside orbits.
\item \textbf{Ordinary hexagons and exact markings.}
Theorems~\ref{thm:cubic-ordinary-hexagon-inverse} and
\ref{thm:cubic-ordinary-hexagon-counts} give all \(720\)
ordinary six-vertex hexagons, their four-neighbor inverse triads,
and the unique completion of every ordered four-vertex induced
path. They distinguish \(8640\) labeled embeddings from counts
with additional specified markings; see
page~\pageref{sec:cubic-ordinary-hexagons}.
\item \textbf{The icosahedron on five labels.}
The two invariant graphs of valency five on the twelve undirected
pentagons are classified in
Proposition~\ref{prop:pentagon-natural-icosahedron-obstruction}.
For an oriented five-element set the lifted flags give directed
pentagons, squares and triangles (Theorem~\ref{pent:lift}).
The step-two operation relates their adjacency to
Theorem~\ref{thm:directed-pentagon-icosahedron}.
Theorem~\ref{pent:criterion} characterizes the cubic graphs in
Almasy's question by an equivariant Petersen covering with a
matching parity test and a cycle condition.
The two complementary icosahedra recover the two projections
of the forty-vertex graph onto the dodecahedron
(Theorem~\ref{pent:forty}). The square of orientations explains
why the full group over the Desargues graph does not split
(\S\ref{pent:split}).
Equation~\eqref{pent:shift} relates the edge and midpoint
directions in both exceptional characteristics.
The two polarities are conjugate on the graph and distinct
under projective symmetries of the cyclic drawing
(Proposition~\ref{pent:real-polarity}). Equation~\eqref{pent:field}
gives its smallest real field of definition with the prescribed
shift.
The face sum on cote~83, scan~16, yields the ordered pairs
of Gardiner and Praeger (Proposition~\ref{pent:two-traces}).
For a single prescribed cross ratio in characteristic two,
one common neighbor recovers the composition of arrows.
This determines all polarities of the double cover and
explains when its two quotients are isomorphic
(Theorem~\ref{pent:even-theorem}).
\item \textbf{Two-part graphs with one matching removed.}
Theorem~\ref{thm:bidiscrete-matching-complement} gives the complete
object and morphism inverse, the exact decomposition uniqueness,
and all small-case automorphism groups on
page~\pageref{thm:bidiscrete-matching-complement}.
\item \textbf{Covering diagrams, hexagon torsors and polygon duality.}
Theorems~\ref{thm:cubic-covering-diagram} and
\ref{thm:symmetric-hexagon-torsor-model} reconstruct the exact
coverings and incidence data. Proposition~\ref{prop:independent-hexagon-orientations}
separates the two orientation torsors. Theorems~\ref{thm:odd-polygon-canonical-duality}
and~\ref{thm:twice-odd-polygon-product} give the natural polygon
identifications. Theorem~\ref{thm:dihedral-subgroup-classification}
and Corollary~\ref{cor:square-hexagon-subgroup-counts} give the
complete subgroup and geometric stabilizer tables; see
page~\pageref{ch:hexagon-torsors-polygons}.
\item \textbf{Square markings and canonical nine-point envelopes.}
Proposition~\ref{prop:cubic-square-markings} gives the center and
side-shadow inverse maps with all marking stabilizers.
Theorem~\ref{thm:cubic-square-envelope} proves the unique extension
under two explicit triangle axioms. Proposition~\ref{prop:cubic-square-envelopes}
gives all \(1080\) cubic squares and their \(D_8\times S_3\)
stabilizers. Proposition~\ref{prop:cubic-square-duality} supplies
the natural dual-envelope map and the \(270\) ambient anti-squares,
each in four grids. Proposition~\ref{prop:cubic-grid-complement-scope}
distinguishes existential self-complementarity from naturality;
the general graph-envelope specification remains open in
Section~\ref{sec:cubic-general-envelope-question}.
\item \textbf{Graph products and the square orientation torsor.}
Theorem~\ref{thm:cartesian-complement-graph-operations} proves the
exact product and complement rules, including the nine-point grid
and the complete two-set table. Theorem~\ref{thm:square-orientation-contracted-product}
gives all three square structures and the canonical orientation
map with its inverse; see page~\pageref{sec:cartesian-complement-products}.
\item \textbf{Triangle axioms and coherent double covers.}
Theorem~\ref{thm:trialitarian-liftable} shows that the three-nets
whose double covers satisfy the triangle axioms are the addition
tables of the binary vector spaces of dimensions \(0,1,2\), up to
independent relabeling. Each fixed table admits one such cover up
to isomorphism over the table. At order four,
\eqref{eq:trialitarian-sign-formula} gives the signs from the
labels. Every autotopy then lifts in exactly two ways, but the
central extension \eqref{eq:trialitarian-central-lift} does
not split. The underlying quadrangles are the
three in \citet[Theorem~7.3]{Cameron2015}.
Theorem~\ref{thm:trialitarian-triangle-symmetries} characterizes
the canonical symmetries and explains why three fixed vertices
alone do not suffice.
\item \textbf{Generated symmetry groups, faithful sections and marked grids.}
Theorem~\ref{thm:trialitarian-generated-symmetry-group} proves the full
finite transitivity scope and the exact concrete groups of orders
$36,720,25920$. Theorem~\ref{thm:trialitarian-faithful-sections-even-words}
gives the even vertical subgroup, its four-factor bound, the faithful
section cases and the exact exceptions.
Proposition~\ref{prop:trialitarian-upper-actions} gives the
two four-element orbits at order two and the single orbit at
order four. Proposition~\ref{prop:trialitarian-marked-grid-counts}
counts labeled triangles and grids and separates the regular nine- and
fifteen-point actions from the cubic stabilizer of order six.
\item \textbf{Inner-grid bitorsors and typed incidence duality.}
Theorem~\ref{thm:cubic-grid-inner-bitorsors} identifies the two commuting
inner factors and their three common regular orbits, with the exact
qualification needed for arbitrary free commuting actions.
Theorem~\ref{thm:kneser-pentad-incidence-duality} gives explicit point,
line and arrow maps for the classical fifteen-point self-duality and
proves the absence of a permutation-natural preferred choice.
\item \textbf{Incidence tables, all flag groupoids and binary kernels.}
Theorem~\ref{thm:trialitarian-incidence-extension-tables} gives the
complete image, embedding, stabilizer and extension tables.
Theorem~\ref{thm:trialitarian-all-flag-groupoids} supplies all fifteen
flag descriptions. In the case of a triangle, the
\hyperref[trialitarian:centre]{central involution} exchanges
partners in the graph and acts as \(-1\) on the \(D_4\) lattice.
The permutations of the triangle act by diagram symmetries.
Proposition~\ref{trialitarian:pair-root} recovers a six from
two skew lines and explains the sign in transport around the triangle.
Theorem~\ref{thm:trialitarian-binary-coordinate-kernels}
distinguishes the graph kernel, coordinate kernel and projection fibres
in the nine-, fifteen- and twenty-seven-point models.
The \hyperref[trialitarian:cube-at-12]{cube at the duad \(12\)}
displays the four pairs lost by projection. The
\hyperref[trialitarian:induced]{four adjacency rules} then
recover all three graphs from the induced sets of scan~19.
The \hyperref[trialitarian:coset-partitions]{three partitions}
identify the order-\(32\) kernel that acts simply transitively
on the disjoint triangles. The
\hyperref[trialitarian:parity-test]{section axiom} still permits
extra triangles.
\item \textbf{Induced paths and ambient finite-set data.} Theorems~\ref{thm:cubic-edge-paired-eight-set}, \ref{thm:cubic-three-path-double-six} and~\ref{thm:cubic-long-path-markings} give the exact paired-set and product-groupoid descriptions, with all inverse arrows and marking conventions. Proposition~\ref{prop:cubic-triangular-prism-markings} gives the separate triangular-prism reconstruction.
\item \textbf{The intrinsic cube groupoids.} Theorem~\ref{thm:abstract-cube-intrinsic-groupoids} gives natural equivalences between abstract cubes, unordered partitions into three pairs, and an independent two-set/four-set pair, realizing both classical cube-group descriptions.
\item \textbf{Centered squares, bicarrés and excluded prisms.}
Theorem~\ref{thm:cubic-pointed-clebsch-squares} reconstructs a marked
cubic graph from its sixteen-point binary torsor and describes every
centered square with all inverse maps. Theorem~\ref{thm:cubic-bicarre-envelope}
proves the unique Kneser envelope, count of $6480$, and all three
two-set factors and restriction kernels. For the two counts and
the construction by completing triangles see
pp.~\pageref{cb:opposed} and~\pageref{cb:closure}.
Corollary~\ref{ivc:cube-center} gives the corresponding cube counts
and stabilizer. Proposition~\ref{prop:cubic-induced-ladder-prism-exclusion}
excludes induced three-square ladders and prisms of size at least five,
while constructing square prisms.
\item \textbf{Isotropic flags.} {\setlength{\emergencystretch}{3em}
Chapter~\ref{ch:isotropic-flags-stabilizers} gives explicit stabilizer,
kernel, and flag-chart maps for Grothendieck's isotropic filtrations on
cote~77. Deligne's hyperbolic splitting and Clifford calculations and
Conrad's orthogonal and parabolic descriptions supply the human source
comparisons. The arbitrary-ring coordinate formulas determine the
geometric dimensions and the residual rank, with the correction proposals credited where they are used. The chapter gives the local source repairs with their complete calculations and comparison maps
\cite[scans~149--156]{GrothCote77}
\cite[Expos\'e XII, \S1]{Deligne1973Quadriques}
\cite[Appendix C]{Conrad2014Reductive}.\par}
\item \textbf{Following the polygon.}
In the polygon of strand ends the reversal of a packet
at a contact gives an even return on every ordinary loop.
Theorem~\ref{rp:thm-cut} realizes every even dihedral permutation
by sweeps. The two extensions in Theorem~\ref{rp:thm-band} give
the precise effect of crossing an old line.
\item \textbf{Counting relative positions at a vertex.}
When several old lines meet, each opposite pair of gaps in their
pencil contributes one to the alternating count of passages.
Theorem~\ref{rp:thm-sectors} identifies the contractible pieces
responsible for this count. Their order also identifies the
boundary circles in Theorem~\ref{rp:thm-marked}.
\item \textbf{The surface of relative positions.}
In the reflection gluing the excess over \(n+1\) crosscaps
is \(4\sum_{k\ge1} k\,c_{2k+1}\), with \(c_j\) counting
ordinary positions through \(j\) old vertices
(Theorem~\ref{rp:thm-genus}). Section~\ref{rp:sec-six}
exhibits two six-line arrangements with \(23\) and \(47\)
crosscaps. The omitted squares in
Theorem~\ref{rp:thm-selected} explain the difference from
the space obtained by attaching bands to the extension complex.
\item \textbf{Recovering an arrangement from cuts.}
The signed orders of the strand ends determine the old labeled
arrangement, even with multiple crossings, provided every pair of
old lines meets on at least one of the recorded cuts
(Theorem~\ref{rp:thm-old-recovery}). The words of cuts through
just one old vertex suffice.
\item \textbf{Cuts and intervals.}
For the alternating arrangement, \eqref{rp:eq-coeff} counts
positions by the number of old vertices on the cut. For \(n\ge4\)
twice these numbers count Boolean intervals in \(B(n,n-3)\)
by rank (Theorem~\ref{rp:thm-boolean}). The method refines
Chau's count at rank zero using the matching case of
Poliakova's interval description. See
\citep[Theorems~A--C, pp.~2--4]{rpContact4}.
\item \textbf{The side lines of a spanning polygon.}
Over \(\mathbb Z\) each collapsed side contributes one independent
blowup in Theorem~\ref{ap:thm-lines}, p.~\pageref{ap:thm-lines}.
For quadrilaterals Theorem~\ref{ap:thm-frame} identifies the
four centers in Grothendieck's plane. Formula~\eqref{ap:eq-extra}
recovers the forgotten direction from the extra relation on the
area differentials.
\item \textbf{The pentagon from its five corner areas.}
Theorem~\ref{ap:thm-five}, p.~\pageref{ap:thm-five}, turns
Gauss's equation into a finite flat double cover over
\(\mathbb Z\). The two kernels are symplectic orthogonals.
The Lagrangian planes give the ramification scheme, including
in characteristic two. Over the reals any five positive data
admit exactly one strictly convex solution up to area-preserving
affine isomorphism (\S\ref{ap:sec-convex}).
\item \textbf{The variety of multipliers.}
For spanning closed lists the projective locus of relations
among the area differentials is geometrically integral and
normal over every field (Theorem~\ref{ap:thm-parity},
p.~\pageref{ap:thm-parity}). We give its parameters, the
fibers of the reconstruction and the degrees in
Corollary~\ref{ap:cor-degree}. The proof uses the
Buchsbaum--Eisenbud resolution in even length.
\item \textbf{One zero coefficient.}
For a spanning list of nonzero sides, a relation with exactly
one zero coefficient forces odd length. The alternating radial
and parallel steps in Grothendieck's nonagon give all such
lists in every odd length, with independent parameters
(Theorem~\ref{ap:thm-single}, p.~\pageref{ap:thm-single}).
\item \textbf{Six corner areas.}
The five spanning configurations where every area vanishes
give sections of a family of curves of arithmetic genus one
(Theorem~\ref{ap:thm-six}, p.~\pageref{ap:thm-six}).
For this particular projection of the Grassmannian, we prove
over any field that the singular values form the projective
dual of the multiplier surface. Example~\ref{ap:ex-binary}
distinguishes rational singularities from conjugate pairs.
\end{itemize}

\tableofcontents
\mainmatter
\chapter{Finite evaluation and interpolation}\label{ch:finite-evaluation}
\phantomsection\label{front:methods}

The polynomial evaluation used in several chapters has the following
common form.  Its ring decomposition is the Chinese remainder theorem
of the Stacks Project \cite[Lemma~10.15.4, Tag~00DT]{StacksCRT00DTC5}.
Temme records the Lagrange and complex Fourier formulas
\cite[Sections~3.3(i) and~3.11(v), equations
(3.3.1)--(3.3.2) and (3.11.37)--(3.11.40)]{TemmeDLMFMethodsC5}.
The proof gives the coefficient formulas over the rings used here;
the instance maps below identify their variables and inverses.

\begin{proposition}[Finite evaluation and interpolation]
\label{methods:finite-evaluation}
Let \(R\) be a commutative ring and let \(a_0,\ldots,a_{m-1}\in R\),
where \(m\geq1\) and every \(a_i-a_j\), \(i\ne j\), is a unit.
Put \(P(t)=\prod_{j=0}^{m-1}(t-a_j)\).  The following maps are inverse
\(R\)-algebra isomorphisms:
\[
\begin{aligned}
 E:R[t]/(P)&\longrightarrow R^m,&[f]&\longmapsto(f(a_j))_j,\\
 E^{-1}:R^m&\longrightarrow R[t]/(P),&z&\longmapsto
 \left[\sum_{j=0}^{m-1}z_jL_j(t)\right],\\
 L_j(t)&=\prod_{\ell\ne j}\frac{t-a_\ell}{a_j-a_\ell}.
\end{aligned}
\]
The classes \([L_j]\) are pairwise orthogonal idempotents with sum one.
For \(m=n\), \(a_j=\zeta^j\), and \(\zeta^n=1\), the integer
\(n\) is a unit in \(R\), and the coefficient and value maps are
\[
 \widehat c_j=\sum_{d=0}^{n-1}c_d\zeta^{jd},\qquad
 c_d=\frac1n\sum_{j=0}^{n-1}\widehat c_j\zeta^{-jd},
 \qquad
 L_j(t)=\frac1n\sum_{d=0}^{n-1}\zeta^{-jd}t^d.
\]
Here \(P(t)=t^n-1\); the pairwise unit-difference hypothesis remains
in force for these cyclic nodes.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{methods:finite-evaluation:proof}
Every class modulo the monic polynomial \(P\) has a unique
representative of degree less than \(m\), by polynomial division.
Direct substitution gives \(L_j(a_i)=\delta_{ij}\), so
\(E E^{-1}=\operatorname{id}\).
For injectivity, take a polynomial \(h\) of degree less than \(m\)
vanishing at every node.  Division by \(t-a_0\) gives
\(h=(t-a_0)h_1\).  For \(i>0\), the equality
\(0=(a_i-a_0)h_1(a_i)\) and the displayed unit imply
\(h_1(a_i)=0\).  Repeating this argument shows that \(P\) divides
\(h\); its degree forces \(h=0\).  This also proves
\(E^{-1}E=\operatorname{id}\).  Evaluation is a ring map, and its
bijectivity proves the algebra assertion.  Applying it to the
products and sum of the \([L_j]\) proves the idempotent identities.
The ideals \((t-a_i)\) and \((t-a_j)\) are comaximal because their
difference contains the unit \(a_j-a_i\).  Thus the Stacks lemma
applies to exactly these ideals.  Its supported CRT coefficients
are our classes \([L_j]\), and its inverse sum is the displayed
\(E^{-1}\), under the evaluation identifications
\(R[t]/(t-a_j)\simeq R\).

For the cyclic nodes, both monic degree-\(n\) polynomials
\(P(t)\) and \(t^n-1\) vanish at every node.  Their difference has
degree less than \(n\), so the preceding injectivity proves equality.
Differentiating at \(1\) gives
\[
 n=P'(1)=\prod_{j=1}^{n-1}(1-\zeta^j)\in R^\times.
\]
For \(n=1\) the product is empty and equals \(1\).
Thus the identity on \((R,n,\zeta)\) identifies these cyclic node
conditions with the same conditions including the invertibility of
\(n\): the displayed identity verifies that additional clause,
and forgetting the clause gives the inverse on the same data.
For every integer \(e\), the sum \(\sum_{j=0}^{n-1}\zeta^{ej}\)
is \(n\) when \(n\) divides \(e\).  In every other residue class,
multiplication by the unit \(\zeta^e-1\) telescopes it to zero.
Hence
\[
 \sum_{j=0}^{n-1}\zeta^{j(d-e)}=n\delta_{de}
 \quad(0\leq d,e<n).
\]
Substitution of either coefficient formula into the other now gives
the corresponding identity matrix.  The Fourier expression for
\(L_j\) has degree less than \(n\) and the same node values, so it
equals the Lagrange expression.  Over \(\mathbb C\), with
\(\zeta=e^{2\pi i/n}\), Temme's coordinates satisfy
\(a_d=c_d\), \(f_j=\widehat c_j\), and
\(\overline{e^{2\pi i jd/n}}=\zeta^{-jd}\); these assignments
have the identity coordinate assignment as inverse.  His Lagrange
nodes are \(z_j=a_j\) and his degree parameter is \(m-1\).
The ring formulas above are proved directly, so their use in other
characteristics requires precisely the stated unit checks.
\end{proof}

\paragraph{The two-variable transform and the tetrahedral quotient.}
For the two cyclic factors of order three in
Lemma~\ref{lem:prof-universal} (the common quotient on
p.~\pageref{prof:step-common-quotient}) and the second proof of
Theorem~\ref{thm:prof-A4} (p.~\pageref{thm:prof-A4:second-proof}), put
\(W=\mathbb F_3^2\) and
\(\mathbb F_4=\mathbb F_2[\zeta]/(\zeta^2+\zeta+1)\).
The three roots \(1,\zeta,\zeta^2\) are distinct, their differences
are units, and \(3=1\) in this field.  Apply the cyclic inverse
successively in each variable.  This gives, with \(w=(u,v)\),
\[
 \widehat a_{r,s}=\sum_{u,v\in\mathbb F_3}a_{u,v}\zeta^{ru+sv},
 \qquad
 a_{u,v}=\frac1{9}\sum_{r,s\in\mathbb F_3}
                  \widehat a_{r,s}\zeta^{-ru-sv}.
\]
Both composites are the identity because their inner sum in each
index is the corresponding one-variable identity; here \(9=1\).
For the chapter's four forms
\(\ell_1=(1,0)\), \(\ell_2=(0,1)\),
\(\ell_3=(1,1)\), \(\ell_4=(1,-1)\), these formulas restrict to
the inverse pair
\[
\begin{aligned}
 \mathbb F_2[W]&\longrightarrow\mathbb F_2\times\mathbb F_4^4,
 &\sum_w a_w[w]&\longmapsto
 \left(\sum_w a_w,\left(\sum_w a_w\zeta^{\ell_i(w)}\right)_i\right),\\
 (b,y)&\longmapsto\sum_w a_w[w],
 &a_w&=b+\sum_{i=1}^4
 \left(y_i\zeta^{-\ell_i(w)}+y_i^2\zeta^{\ell_i(w)}\right).
\end{aligned}
\]
Indeed the nine Fourier values are \(b,y_i,y_i^2\) at the
characters \(0,\ell_i,-\ell_i\).  Squaring the coefficient formula
interchanges its two summands in each pair, since \(y_i^4=y_i\)
and \(\zeta^2=\zeta^{-1}\); hence \(a_w^2=a_w\), which places
\(a_w\) in \(\mathbb F_2\).  The tensor inverse proves both
composites and the augmentation value \(b\).  Restricting to
\(b=0\) gives exactly the chapter's \(\Theta:I\simeq\mathbb F_4^4\).
Translation by \(w_0\) multiplies the \(i\)-th value by
\(\zeta^{\ell_i(w_0)}\), proving the asserted module transport.

\paragraph{The five-sheet character basis.}
In the coordinate and character comparison following
Proposition~\ref{prop:arith-cyclic-five}, whose proof begins on
p.~\pageref{prop:arith-cyclic-five:proof}, take \(R=\mathbb C\),
\(n=5\), and \(\zeta=e^{2\pi i/5}\).
The map from the coefficients in the basis \((v_j)\) to those in
\((e_r)\) is the matrix \((\zeta^{-jr})_{r,j}\); its inverse is
\(\frac15(\zeta^{jr})_{j,r}\).  Their products are the two
identity matrices by the proved cyclic sums.  This recovers exactly
\(v_j=\sum_r\zeta^{-jr}e_r\) and
\(e_r=\frac15\sum_j\zeta^{jr}v_j\), including their signs and factor.

\paragraph{The fourth-root clopen coordinates.}
For Lemma~\ref{km:lem-cup-square}, proof on
p.~\pageref{km:lem-cup-square:proof}, use the coordinate ring of any
affine open in the double overlap, and substitute
\(a_j=i_0^j\), \(m=4\), and \(t=z=t_1/t_0\).
Here \(2\) and \(i_0\) are units, and
\((1-i_0)(1+i_0)=2\) proves that all root differences are units.
The chapter's \(E_j(z)\) are literally \(L_j(z)\).
The inverse between a fourth root \(z\) and its clopen root index
is \(z\mapsto(L_j(z))_j\), with inverse
\((e_j)_j\mapsto\sum_j i_0^j e_j\) for orthogonal idempotents
whose sum is one.  Evaluation in each idempotent factor proves
both composites, including \(L_j(z)=e_j\).

\paragraph{Polygon evaluation and the dihedral quotient.}
For Proposition~\ref{c22:circumscribed-conics}, proof on
p.~\pageref{c22:circumscribed-conics:proof}, the variables are
\(R=k\), \(a_j=\zeta^j\), and the degree-\((n-1)\) coefficient
vector of the residue polynomial.  Its evaluation and inverse are
exactly \(E\) and \(E^{-1}\).  The chapter proves \(n\in k^\times\);
the distinct nodes in the field give all the other units.

For Proposition~\ref{c22:sf-bks-quotient:argument}, proof on
p.~\pageref{c22:sf-bks-quotient:proof}, set
\(B^\circ=\mathbb C[x,y,(x^n-y^n)^{-1}]\), \(u=x^n\),
and \(v=y^n\).  Over \(B^\circ_u\), the branch maps are
\(t\mapsto X/x\), \(X\mapsto xt\), and
\(t\mapsto Y/x\), \(Y\mapsto xt\); each pair composes to the
identity, and the respective relations become \(t^n=1\).
The two index orders are \(a_j=\zeta^j\) and
\(a_j=\zeta^{-j}\).  Thus the corresponding supported inverse
coefficients are \(e_{\rm p}L_j(X/x)\) and
\(e_{\rm s}L_{-j}(Y/x)\), exactly the two sums in that proof.
Over \(B^\circ_v\) the same inverse pairs use \(Y/y\) and \(X/y\),
with indices \(-j\) and \(j\), respectively.
The factors \(x\) or \(y\) are units on their indicated opens;
the remaining differences are nonzero complex scalars.  This
verifies every denominator and both local coefficient transports.
The chapter's two orthogonal branch idempotents sum to one, so
their two inverse sums give the inverse on the product of branches.
The overlap maps agree by composition with their common forward
map, as proved there.
\chapter{Finite flags and normalized cells}\label{ch:flags}
\noindent\textit{Methods: colored chambers, finite-sheet extension, residue connectivity, Alexander's isotopy, and topological link recognition.}

Mark a point on a circle and take its complement as a single open edge.
Both ends of the edge have the same image. Cutting the circle at the
marked point gives an interval, and its two endpoints are the two
flags. The switch interchanging them would be invisible in a list
of incident pairs.

In higher dimension we keep track of the same distinction at every
stage of a flag. A finite system of switches comes from a filtered
manifold precisely when its proposed cell boundaries are spheres,
the maps between residues preserve the normalized cells, and the
chamber space passes the manifold test. For a surface the whole test
reduces to counting the flags at an edge
(see \hyperref[flags:surface-square]{the four-flag criterion} below). For maps, the decisive fact is that a sheet over an open cell extends uniquely to its normalized closed ball. The resulting correspondence is given by explicit coordinate maps, including the quotient on morphisms needed for faithfulness.

Grothendieck describes the cartographic correspondence
and asks for its essential image \citep[cote~76, scans~36--43]{GrothCote76}. Voevodsky's orbit construction \citep[\S2.0]{Voevodsky1990} supplies the chamber model. Brisson's theorem treats embedded closed ball cells \citep[\S3, pp.~393--395; Theorem~2, p.~409]{Brisson1993}. Cardoze, Miller and Phillips retain incidence occurrences and formulate orthogonality \citep[Definition~3, p.~255, and Theorem~3, p.~259]{Cardoze2006}. The maps below identify that axiom with the residue condition used here. The reconstruction combines these inputs with Edwards's link test; its statements for the present finite filtration category, and the later map results, are those of the AI-produced paper \citep{Cartographic2026}. For a proof of Grothendieck's earlier partial-flag gluing lemma see \citep[\S57, Theorem~57.2, pp.~286--287]{Hua2026}. The map there is restriction from a union of types to a fiber product. The sphere and normalized-cell requirements of the present question enter in the constructions below.

To\"en's account of surface maps recalls the joint DEA work of Jean Malgoire and Christine Voisin \citep[45:00--51:56, especially 50:29--51:17]{ToenBnFSMF2025}. Grothendieck himself identifies their 1976 work as a foundation for the dictionary between topological maps and operator sets, and credits their subsequent treatment of infinite maps \citep[\S3, p.~14; \S4, pp.~20--21]{GrothendieckEsquisse1997}.

The proof proceeds in seven steps.
\begin{enumerate}
\item Coordinate-preserving chamber identifications give the finite cell space and its subdivision, by the face calculation in Lemma~\ref{lem:flags-chambers}.
\item A finite sheet extends uniquely to its closed normalized ball because its connected boundary cluster set lies in one finite fiber; the same argument controls an interval parameter (Lemmas~\ref{lem:flags-sheet}--\ref{lem:flags-parameter}).
\item Connected normal residues identify truncated flags with higher-generator orbits, and the normalized sheets identify their lower incidence maps (Proposition~\ref{prop:flags-cascade}).
\item The sphere, residue and manifold conditions reconstruct the filtration by coning its normalized boundaries; the coordinate maps give both inverse identifications (Theorem~\ref{thm:flags-recognition}).
\item Orbit bijections realize every admissible cascade map, and the unique flag-fixing factor is isotopic to the identity by Alexander's deformation (Theorem~\ref{thm:flags-cascades}).
\item Preservation of the two local sides characterizes the restricted maps, yielding the stated full-flag equivalence and its quasi-inverse (Theorem~\ref{thm:flags-equivalence}).
\item The suspension construction transports sphere recognition to the finite flag data, giving the exact algorithmic and undecidability statements (Theorem~\ref{thm:flags-algorithm}).
\end{enumerate}

\hispassage{flags-question}

\section{The geometric and finite data}

\Needspace{6\baselineskip}
\begin{definition}[Normalized-ball filtration]\label{def:flags-filtration}
An admissible finite filtration of length \(n\) is a compact Hausdorff space with closed subspaces
\[
 \varnothing=X_{-1}\subset X_0\subset\cdots\subset X_n=X
\]
and finitely many characteristic maps \(a_e:D^i_e\to X_i\) for each \(i\). The characteristic maps index the open components without repetition, one for each component. Each \(D^i_e\) is a closed topological ball, each characteristic map has finite point fibers, its interior maps homeomorphically to an open component of \(X_i\setminus X_{i-1}\), and its boundary maps into \(X_{i-1}\). The topology on \(X_i\) is the attachment quotient topology. On the disjoint union of the normalized boundaries, the inverse images of the lower skeleta form an admissible filtration in dimension \(i-1\), recursively. The boundary map is a covering over every open lower cell; the empty covering is allowed. At dimension zero the data are a finite discrete space. A filtered \(n\)-manifold has, in addition, underlying space a compact topological \(n\)-manifold without boundary.
\end{definition}

We keep separate occurrences of an incidence: the two endpoints of a normalized interval may have the same image in \(X_0\). A flag ending at an \(i\)-cell is a flag of its normalized boundary followed by that cell. Write \(E_i(X)\) for this set, and \(E_0(X)=X_0\). Forgetting the last entry gives the transition \(E_i(X)\to E_{i-1}(X)\). The internal changes of a flag are involutions \(\sigma_0,\ldots,\sigma_{i-1}\); the construction below proves that they are defined and commute at distance at least two. In a manifold, a codimension-one flag has two top incidences, giving the additional involution \(\sigma_n\) on \(E_n(X)\).

For \(n\geq1\) we use
\[
 G_n=\langle \sigma_0,\ldots,\sigma_n\mid
 \sigma_i^2=1,\ [\sigma_i,\sigma_j]=1\ (|i-j|\geq2)\rangle.
\]
A finite cartographic set is a finite \(G_n\)-set on which every displayed generator is fixed-point-free. For a finite set \(Q\) with involutions \(r_0,\ldots,r_d\), set
\begin{equation}\label{eq:flags-chamber}
 K_d(Q)=(Q\times\Delta^d)/\sim,\qquad
 (q,t)\sim(r_kq,t)\quad\text{when }t_k=0.
\end{equation}
The vertices of \(\Delta^d\) have colors \(0,\ldots,d\). Every identification in \eqref{eq:flags-chamber} preserves the whole coordinate vector \(t\).

For a cartographic set \(F\), put
\begin{equation}\label{eq:flags-quotients}
 H_i=\langle\sigma_{i+1},\ldots,\sigma_n\rangle,
 \qquad F_i=F/H_i,
 \qquad L_i=\langle\sigma_0,\ldots,\sigma_{i-1}\rangle.
\end{equation}
Here \(F/H_i\) means the set of \(H_i\)-orbits. The group \(L_i\) acts on \(F_i\), since its generators commute with those of \(H_i\). For \(1\leq i\leq n\) and each \(L_i\)-orbit \(O\subset F_i\), define
\begin{equation}\label{eq:flags-boundary}
 B(i,O)=K_{i-1}(O),\qquad
 q_{i,O,j}:O/\langle\sigma_{j+1},\ldots,\sigma_{i-1}\rangle\longrightarrow F_j
 \quad(0\leq j<i).
\end{equation}
The map on the right is induced by the orbit projection from \(F\); the lower generators \(\sigma_0,\ldots,\sigma_{j-1}\) commute with it. These are all the operators needed on that quotient.

\Needspace{6\baselineskip}
\begin{lemma}[Chambers with face identities]\label{lem:flags-chambers}
The space \(K_d(Q)\) is compact Hausdorff. Each closed chamber embeds, and its faces of nonempty color set \(I\) are indexed by
\[
 Q/\langle r_k:k\notin I\rangle.
\]
Its face-poset subdivision is an ordinary finite simplicial complex with the same realization. For \(1\leq i\leq n\), the subspace of \(K_n(F)\) on colors at most \(i\) is obtained from the preceding subspace by attaching \(CB(i,O)\), once for each \(L_i\)-orbit \(O\subset F_i\). The maps on their boundaries are the maps \(q_{i,O,j}\) with unchanged coordinates. Distinct interior points of a single cone have distinct images.
\end{lemma}
\sourcecredit{Vince constructs the colored-chamber quotient in \S2, pp.~3--4, and relates nondegenerate maps to thin, residually connected incidence structures in Theorems~3.1--3.3, pp.~7--8 \citep{Vince1983}. A path in his graph avoiding \(I\) is a word in the remaining \(r_i\), so \([q,t]\mapsto[q,t]\) identifies his quotient with the one above. Voevodsky gives the orbit formulation \citep[\S2.0]{Voevodsky1990}. The subdivision convention is Hatcher's regular simplicial cell convention \citep[Appendix, p.~535]{Hatcher2002}.}
\begin{proof}\label{lem:flags-chambers:proof}
At a point whose positive coordinates have index set \(I\), precisely the generators indexed outside \(I\) may be used. Thus the equivalence class consists of one fixed coordinate vector and the indicated orbit of chamber labels. For each of the finitely many pairs of chamber labels, the allowed coordinate vectors form a finite union of closed faces. The equivalence relation is closed in a compact Hausdorff space, so its quotient is Hausdorff. Coordinates distinguish points of a single closed chamber; that chamber consequently embeds.

Subdivide each embedded simplex by its chains of actual faces. Coordinate identifications carry each such subdivision to the corresponding subdivision on the attached face. Two chains meet along their common subchains. Their order complex is therefore an ordinary simplicial complex and its piecewise barycentric map is a homeomorphism onto the quotient.

On colors at most \(i\), the higher coordinates vanish and first quotient the labels by \(H_i\). Where the coordinate of color \(i\) is positive, the remaining identifications use exactly \(L_i\). Writing \(\Delta^i\) as the cone from that vertex gives one cone on \(K_{i-1}(O)\) for each orbit \(O\). At its base the generator \(\sigma_i\) becomes available, and on a face of still smaller maximal color the further generators become available. These are exactly the indicated maps to \(F_j\). The coordinate description also proves the interior injectivity.
\end{proof}

\section{The extension method}

\Needspace{6\baselineskip}
\begin{lemma}[Finite-sheet extension]\label{lem:flags-sheet}
Let \(S,T\) be closed topological \(j\)-balls, let \(Y\) be Hausdorff, and let \(u:S\to Y\), \(v:T\to Y\) be continuous maps with finite point fibers. Every homeomorphism \(h:\Int S\to\Int T\) satisfying \(vh=u\) extends uniquely to a homeomorphism \(\bar h:S\to T\) satisfying \(v\bar h=u\).
\end{lemma}
\sourcecredit{This is the normalized-sheet argument of the AI-produced paper \citep[Lemma~3.2]{Cartographic2026}. Its topological ingredients are compactness, connectedness, and uniqueness of continuous extension to a Hausdorff space. The covering input used with it is Hatcher's Theorem~1.38, p.~67.}
\begin{proof}\label{lem:flags-sheet:proof}
The zero-dimensional case consists of a point. Choose ball coordinates in positive dimension. For \(x\in\partial S\), choose a nested basis \(U_m\) of relative half-ball neighborhoods with closures decreasing to \(\{x\}\). The sets
\[
 A_m=\overline{h(U_m\cap\Int S)}\subset T
\]
are nonempty, compact, connected and nested. Their intersection is nonempty and connected. Every point \(z\) of that intersection is a limit of values \(h(x_m)\) with \(x_m\to x\), by the metric compactness of the balls. Thus \(v(z)=u(x)\). The intersection lies in the finite set \(v^{-1}(u(x))\), and hence is a singleton. Every cluster value of \(h\) at \(x\) is that point.

The closure of the graph of \(h\) in \(S\times T\) has one point above each \(x\in S\). Its projection to \(S\) is a continuous bijection from a compact space to a Hausdorff space and is a homeomorphism. The second projection gives the continuous extension. Applying the same argument to \(h^{-1}\), with the finite map \(u\), gives its inverse. The identities and the equality over \(Y\) extend from the dense interiors. Density also gives uniqueness.
\end{proof}

The lemma applies to the sheet of a boundary map over an open lower cell. A connected covering of an open ball is a homeomorphism, by the covering classification \citep[Theorem~1.38, p.~67]{Hatcher2002}. Compose its source characteristic map with the boundary map to obtain \(u\), and take the target characteristic map as \(v\). Both are finite. The extension respects every inverse-image stratum, since it is an equality over the target filtered space.

\Needspace{6\baselineskip}
\begin{lemma}[Interval parameter]\label{lem:flags-parameter}
Let \(S,T\) be closed topological \(j\)-balls and let \(Y\) be Hausdorff. Let \(I=[0,1]\), let \(v:T\to Y\) be continuous with finite point fibers, and let \(u:S\times I\to Y\) be continuous with finite slices \(u_t\). A continuous family of interior homeomorphisms \(h_t:\Int S\to\Int T\) satisfying \(vh_t=u_t\) extends to a parameter-preserving homeomorphism
\[
 S\times I\longrightarrow T\times I,
 \qquad(x,t)\longmapsto(\bar h_t(x),t).
\]
\end{lemma}
\begin{proof}\label{lem:flags-parameter:proof}
At a boundary point of \(S\times I\) lying over \(\partial S\), use a nested basis of product half-balls. Their intersections with \(\Int S\times I\) are connected, including at the endpoints of \(I\). The closures of their images have connected nonempty intersection. Under \(v\times\id_I\) this intersection maps to the single point \((u(x,t),t)\), whose fiber is finite. Thus it is one point. The graph argument of Lemma~\ref{lem:flags-sheet} gives joint continuity. Each slice is the unique extension of that lemma and is a homeomorphism. The product map is consequently bijective, and compactness makes it a homeomorphism. This proof obtains continuity of the inverse on the compact products without presupposing it on the open cells.
\end{proof}

\Needspace{6\baselineskip}
\begin{lemma}[Compatible chamber coordinates]\label{lem:flags-coordinates}
An admissible finite filtration has compatible colored chamber coordinates on every normalized ball and on the whole space. The chambers are indexed by incidence flags. Their identifications preserve coordinates. Over any fixed lower cell, every incident normalized sheet has the same boundary coordinates as that target cell, transported by the unique finite-sheet extension.
\end{lemma}
\begin{proof}\label{lem:flags-coordinates:proof}
Proceed up the dimensions. A zero-cell supplies its own coordinate. Once coordinates have been chosen on the lower cells, each open sheet on a normalized boundary maps homeomorphically onto a lower open cell. Lemma~\ref{lem:flags-sheet} transports its closed-cell coordinates to that sheet. On a smaller incidence both resulting coordinate maps extend the same map on its open cell, and their equality follows from the uniqueness in that lemma. They therefore give compatible coordinates on the entire normalized boundary. Cone this boundary triangulation to an interior point of the normalized ball; a parametrization of the ball extending its prescribed boundary identifies that cone with the ball. Such a parametrization exists by radial extension of a boundary homeomorphism. The finite attachment quotient then gives compatible coordinates on the whole skeleton. Repetition proves the assertion. This also constructs a finite triangulation after the face-poset subdivision of Lemma~\ref{lem:flags-chambers}.
\end{proof}

\section{Residues and the recognition theorem}

\Needspace{6\baselineskip}
\begin{lemma}[Connected normal residues]\label{lem:flags-residues}
In a triangulation of a connected closed topological manifold, full flags containing a fixed partial flag are connected by changes at its missing ranks. The same holds for a connected closed pure simplicial pseudomanifold whose positive-dimensional links are connected and have connected facet-adjacency graphs. In the manifold case the latter link property follows from local homology.
\end{lemma}
\begin{proof}\label{lem:flags-residues:proof}
Local homology makes the triangulation pure and puts exactly two facets above a codimension-one face. A positive-dimensional simplex link has the integral homology of a sphere, so its top homology over \(\F_2\) has dimension one. In any finite closed pure pseudomanifold, a sum of facets is a cycle over \(\F_2\) exactly when its coefficients agree across every codimension-one face. Therefore the dimension of top homology is the number of components of the facet-adjacency graph. It follows that the adjacency graph of each positive-dimensional link is connected. For the whole connected closed manifold the same conclusion follows from its mod-two fundamental class \citep[Theorem~3.26, p.~236]{Hatcher2002}.

For the pseudomanifold assertion, the facets containing a fixed vertex form a connected adjacency family: their adjacency is that of its link, which is connected by the stated link assumption. In dimension one the two edges through a vertex are directly adjacent. The connected one-skeleton joins any two vertices by an edge path. The endpoint vertex-star families for an edge share a facet containing that edge, since the complex is pure. Thus these families join to one global facet-adjacency component. The same argument applies in every positive-dimensional link under the assumptions of the statement.

Now consider the intervals between successive faces of the fixed partial flag. An interval lying inside one simplex is Boolean; adjacent transpositions connect its maximal chains. The interval above its largest proper face is the face structure of that face's link. A path in the link's facet-adjacency graph connects its top simplices, and Boolean-interval moves connect the chains within each. A link of dimension zero has its two points joined by the change at the remaining rank. Combining these moves in the separate intervals gives the required path of full flags.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[Recovering the lower flags]\label{prop:flags-cascade}
For a filtered \(n\)-manifold, \(F=E_n(X)\) is a cartographic set and the projection of a full flag to its truncation induces
\[
 E_i(X)\simeq F/\langle\sigma_{i+1},\ldots,\sigma_n\rangle.
\]
The \(L_i\)-orbits are the normalized \(i\)-cells. The map from each normalized lower boundary cell to its target cell induces a bijection of their incidence flags.
\end{proposition}
\begin{proof}\label{prop:flags-cascade:proof}
Use the chambers of Lemma~\ref{lem:flags-coordinates}. In \(X\) and its positive-dimensional normalized boundary spheres, local homology puts two chambers at each codimension-one face. Crossing it is a free involution. A rank-\(i\) change for \(i>0\) exchanges the two sheets over a normalized \((i-1)\)-cell by identical coordinates, so it commutes with changes below \(i-1\).

A truncation at \(i\) is a chamber face on colors \(0,\ldots,i\). Apply Lemma~\ref{lem:flags-residues} in the face subdivision at its barycenter. Projecting each small simplex of top dimension to its original chamber connects all completions across facets containing that face. These moves change only ranks above \(i\), and every such move preserves the truncation. Likewise the chambers of each normalized boundary form one internal orbit (exchange the two ends for an interval). Lemma~\ref{lem:flags-sheet} identifies all lower incidences sheet by sheet.
\end{proof}

An initial flag remembers all ranks up to its last one. What if
we also drop an intermediate rank? For example, can we still
insert a face in exactly two ways between an edge and a solid
after forgetting the vertex? Proposition~\ref{ivp:interior}
uses the boundary bijections twice to prove this. For arbitrary
sets with restriction maps the answer changes, even when the
initial flag sets and their switches stay the same
(Section~\ref{ivs:para}).

For a finite pure ordinary simplicial complex \(L\) of dimension \(d\), write \(\mathcal M_d(L)\) for the conditions
\begin{equation}\label{eq:flags-links}
 \widetilde H_*(\lk_L\tau;\Z)
 \simeq\widetilde H_*(S^{d-\dim\tau-1};\Z)
 \quad(\varnothing\ne\tau\in L),
\end{equation}
together with simple connectivity of every vertex link when \(d\geq3\). We use the empty \((-1)\)-sphere convention. In dimension zero \(\mathcal M_0\) means a finite discrete space.

\Needspace{6\baselineskip}
\begin{lemma}[Topological link recognition]\label{lem:flags-manifold}
The realization of a finite pure \(d\)-complex is a topological manifold without boundary exactly when \(\mathcal M_d\) holds.
\end{lemma}
\sourcecredit{For \(d\ne4\), this is Edwards's polyhedral--topological characterization \citep[\S8, pp.~118--119]{Edwards1980}. The argument below supplies the dimension-four case from the surface theorem \citep[Theorem~5.1, pp.~15--16]{PutmanSurfaces} and Perelman's theorem, in the formulation of \citet[Corollary~0.2(a), p.~6; opening footnote, p.~5]{MorganTian2007}. We also retain the earlier proof's Freedman--Siebenmann route, with the exact proper-homotopy comparison below. These are classical inputs.}
\begin{proof}\label{lem:flags-manifold:proof}
Local homology proves \eqref{eq:flags-links} for a triangulated manifold. At a vertex in dimension at least three, sufficiently small punctured conical stars have fundamental group equal to that of the vertex link. Nest a punctured coordinate ball between two such stars. The inclusion between the stars induces an isomorphism on fundamental groups and factors through the simply connected punctured ball. The link's fundamental group is therefore trivial. This proves necessity in every dimension.

Edwards's theorem gives sufficiency outside dimension four. In dimension four, the links of edges are two-dimensional homology manifolds: their vertex links are connected one-dimensional homology spheres, hence circles. They are closed surfaces with the homology of \(S^2\), hence are \(S^2\). Each vertex link of \(L\) is consequently a triangulated closed three-manifold. The required simple connectivity and Perelman's theorem identify it with \(S^3\). Every vertex star is then the cone on \(S^3\), a four-ball neighborhood. These neighborhoods establish the manifold assertion.

There is a second proof of this local conclusion that preserves the Freedman--Siebenmann input of the earlier recognition proof. Let \(J\) be one of these simply connected homology three-sphere links. Collapse the complement of an embedded open ball to obtain a degree-one map \(J\to S^3\). It is a homology equivalence, hence a homotopy equivalence by the homology form of Whitehead's theorem \citep[Corollary~4.33, pp.~367--368]{Hatcher2002}. Taking its product, its homotopy inverse, and their homotopies with \(\id_{\R}\) gives a proper homotopy equivalence \(J\times\R\simeq S^3\times\R\): compactness of the link keeps each homotopy proper. Freedman's Corollary~\(1.3'\), attributed there to Siebenmann, gives a homeomorphism of these products \citep[pp.~367--368]{Freedman1982}. After interchanging the ends when necessary, it extends over one end to a homeomorphism from the open cone on \(J\) to \(\R^4\). Indeed, complements of compact intervals times the compact link form the end-neighborhood basis, which becomes the cone-vertex neighborhood basis after that end is added. This is the required four-dimensional local chart.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[Exact finite recognition]\label{thm:flags-recognition}
Let \(n\geq1\). A nonempty finite cartographic set \(F\) is the full flag set of an admissibly filtered \(n\)-manifold exactly when the following conditions hold:
\begin{enumerate}[label=\textup{(\Alph*)}]
\item[\textup{(S)}] Every \(B(i,O)\) in \eqref{eq:flags-boundary} is homeomorphic to \(S^{i-1}\).
\item[\textup{(R)}] Each \(q_{i,O,j}\) restricts to a bijection on each \(L_j\)-orbit onto its image orbit.
\item[\textup{(M)}] The ordinary face-poset subdivision of \(K_n(F)\) satisfies \(\mathcal M_n\).
\end{enumerate}
The realization is the successive attachment of \(CB(i,O)\) by unchanged coordinates. Its underlying space is \(K_n(F)\), and its lower flag sets are the \(F_i\). It is connected exactly when \(G_n\) acts transitively on \(F\).
\end{theorem}
\sourcecredit{Grothendieck's question is cote~76, scan~43. The recognition theorem is Theorem~A of the AI-produced paper \citep{Cartographic2026}; the combinatorial and manifold inputs are credited above. Its content here is the exact identification of the quotient maps with normalized-cell incidences.}
\begin{proof}\label{thm:flags-recognition:proof}
For necessity, choose compatible coordinates on a realization. Proposition~\ref{prop:flags-cascade} identifies its lower flags with \(F_i\). A normalized \(i\)-ball then has boundary \(B(i,O)\), proving (S). The final assertion of that proposition proves (R). The coordinate quotient is \(K_n(F)\), so Lemma~\ref{lem:flags-manifold} proves (M).

For sufficiency use induction on the positive ambient dimension, with finite discrete sets as the dimension-zero case. Within that induction start with \(X_0=F_0\), and attach the cones of Lemma~\ref{lem:flags-chambers} in increasing cell dimension. We verify the entire boundary filtration of the new cone, as follows.

Fix \(Q=O\subset F_i\), and for \(0\leq j<i\) put
\[
 D_j=Q/\langle\sigma_{j+1},\ldots,\sigma_{i-1}\rangle,
 \qquad \phi_j=q_{i,O,j}:D_j\longrightarrow F_j.
\]
For an internal orbit \(U\subset D_j\), write \(V=\phi_j(U)\). Condition (R) makes \(\phi_j|_U\) an equivariant bijection, so unchanged coordinates give
\[
 K_{j-1}(U)\xrightarrow{\ \simeq\ }B(j,V)\qquad(j\geq1).
\]
These are spheres by (S). To check the residue condition inside \(Q\), take \(j<\ell<i\) and an internal orbit \(U\subset D_\ell\). The bijection \(U\to V=\phi_\ell(U)\) induces a bijection after quotienting both sides by \(\sigma_{j+1},\ldots,\sigma_{\ell-1}\). Its composite with the residual map \(V/\langle\sigma_{j+1},\ldots,\sigma_{\ell-1}\rangle\to F_j\) is the map obtained by first taking the residual map to \(D_j\) and then applying \(\phi_j\). On each lower orbit the first residual map and \(\phi_j\) are bijective, by (R). This commuting square forces the residual map to \(D_j\) to be bijective too. Thus every lower instance of (R) is inherited, including the singleton case \(j=0\).

The space \(K_{i-1}(Q)\) is a sphere by (S). For \(i\geq2\), each of its generators is fixed-point-free: a fixed chamber label for one generator would leave a facet interior with a single incident chamber, whose local homology is that of a boundary point, in contradiction with a sphere. Distant commutation is inherited. This sphere also satisfies its manifold link condition by Lemma~\ref{lem:flags-manifold}. The ambient-dimension induction therefore applies to \(Q\) in dimension \(i-1<n\), giving the required admissible filtration with lower flag sets \(D_j\). When \(i=1\), condition (S) says that \(Q\) has two points; since it is a \(\sigma_0\)-orbit, the operator interchanges them, giving the normalized endpoints of an interval.

For each normalized boundary \(j\)-cell, \(\phi_j|_U\) identifies its complete colored boundary with that of its target. Coning gives a homeomorphism of its normalized ball onto the target normalized ball. Consequently the attaching map over an open lower cell is a disjoint union of homeomorphisms and is a covering. It preserves dimensions, so its inverse-image filtration is the admissible boundary filtration just constructed. Every fiber is finite because the attachment preserves coordinates on finitely many embedded simplices. Condition (S) makes the new cone a ball, and Lemma~\ref{lem:flags-chambers} gives its open-cell interior. This proves the skeleton induction and the ambient-dimension induction simultaneously. Its incidence flags are exactly the prescribed \(F_i\), and the pairing at the top is the original free generator \(\sigma_n\).

The same coordinate calculation identifies the resulting whole space with \(K_n(F)\). Condition (M) and Lemma~\ref{lem:flags-manifold} make it a manifold. Its flags are its chamber labels, with the original adjacent changes, so it realizes \(F\).

Finally, connected components of a finite chamber quotient are the components of its adjacency graph: adjacent chambers meet along a face, and each orbit is a finite closed union of chambers whose complement is also closed. The graph components are exactly the \(G_n\)-orbits. This proves the last assertion.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[Orthogonality and adjacent tests]\label{prop:flags-orthogonality}
Condition \textup{(R)} is equivalent to
\begin{equation}\label{eq:flags-orthogonality}
 L_jf\cap H_jf=\{f\}\qquad(f\in F,\ 1\leq j<n).
\end{equation}
It is also equivalent to its adjacent instances \(q_{i,O,i-1}\).
\end{proposition}
\sourcecredit{Equation~\eqref{eq:flags-orthogonality} is precisely the orthogonality of \citet[Definition~3, p.~255]{Cardoze2006}.
The reduction to adjacent maps is the remark on condition
\textup{(R)} in \citet{Cartographic2026}. See also the
residual flags in \citet[``Typed flags and quotient gluing'']{EarlierIncidenceDraft2026}.}
\begin{proof}\label{prop:flags-orthogonality:proof}
Take two points of a lower orbit in the domain of \(q_{i,O,j}\). They have representatives \(f\) and \(bf\) with \(b\in L_j\). Equal images mean \(bf\in H_jf\). Equation~\eqref{eq:flags-orthogonality} gives \(bf=f\), proving injectivity. Equivariance supplies surjectivity onto the image orbit. The case \(j=0\) has singleton lower orbits.

Conversely suppose only the adjacent instances. For \(b\in L_j\) with \(bf\in H_jf\), apply \(q_{j+1,O,j}\) to the classes of \(f,bf\) in the internal orbit containing them. Their images agree, so \(bf\in H_{j+1}f\). At the next level both points lie in a single \(L_{j+1}\)-orbit; the next adjacent test gives \(bf\in H_{j+2}f\). Continue to \(H_n=\{1\}\). Thus \(bf=f\), which proves the equivalence.
\end{proof}

\Needspace{6\baselineskip}
\noindent
Here is the effect on a single cell, in the free closure of
\citet[Lemmas~7--8, p.~261]{Cardoze2006}.
For each \(f\) the projection \(L_i f\to L_i[f]_{H_i}\)
is an isomorphism of sets with lower switches under
\eqref{eq:flags-orthogonality}. Indeed two representatives
in \(L_i f\) with the same class agree by the test at \(i\).
Thus the lower switches keep their freeness and their own
orthogonality tests. For the latter, the upper moves within the
lower orbit at \(j<i\) form a subgroup of \(H_j\).
Reversing the ranks gives the upper assertion.
For an interval and the exact ambiguity without the test,
see \S\S\ref{io:sec-filling}--\ref{io:sec-rotation-section}.

\Needspace{6\baselineskip}
\begin{example}[The doubled triangle and a three-dimensional obstruction]\label{ex:flags-two-darts}\label{ex:flags-two-darts:proof}
On \(F=\{a,b\}\), let all three generators interchange \(a,b\). The chamber space \(K_2(F)\) is the double of a triangle along its complete boundary and is \(S^2\). Every restriction to two generators gives two closed intervals glued at both pairs of corresponding endpoints, hence a circle. Nevertheless \(F_1\) is a singleton and its proposed interval boundary is one point, so (S) fails. Also \(L_1a\cap H_1a=\{a,b\}\), so (R) fails. This is the two-dart example of \citet[\S2.4, p.~9; Figure~14, p.~16]{Alayrangues2008}.
Their darts here are full flags. In the rotation convention of
Section~\ref{ivs:trace}, a dart remembers an end of an edge and
forgets the side of the edge. Its explicit quotient exhibits exactly which normalized-cell data the chamber sphere alone does not determine.

The same failure persists when every nonempty product of generators with pairwise
nonadjacent indices is required to act freely. Let
\[
 D_8=\langle r,s\mid r^4=s^2=1,\ srs=r^{-1}\rangle
\]
act on itself by left multiplication, and take
\[
 (\sigma_0,\sigma_1,\sigma_2,\sigma_3)
   =(r^2,r^2s,rs,s).
\]
These are nonidentity involutions, and the distant pairs commute.
The only independent pairs are \(\{0,2\},\{0,3\},\{1,3\}\);
their products are \(r^3s,r^2s,r^2\), respectively.
They too are nonidentity, and there is no independent triple.
Thus every nonempty independent product has no fixed point in the
regular action. Nevertheless
\(\langle\sigma_2,\sigma_3\rangle=\langle rs,s\rangle=D_8\),
so \(F_1\) is a singleton and its descended \(\sigma_0\) fixes that point.
Its normalized interval boundary is again a one-point space.
Moreover \(H_1f=F\) and \(L_1f=\{f,r^2f\}\), so (R) fails explicitly.
For this calculation see \citet[7113, check~70C10]{IVCote70Dossier}.
The normalized interval test on the doubled triangle is also in
\citet[the two-dart example]{EarlierFlags2026} and
\citet[the two-dart example]{Cartographic2026}.
\end{example}

\paragraph{The four flags at an edge.}\phantomsection\label{flags:surface-square}
Suppose \(n=2\). For a nonempty finite cartographic set \(F\),
Theorem~\ref{thm:flags-recognition} reduces to the single test
\begin{equation}\label{eq:flags-four}
  \sigma_0 f\ne \sigma_2 f\qquad(f\in F).
\end{equation}
Indeed, the two commuting involutions are individually free.
Their joint orbit at \(f\) has four elements precisely under
\eqref{eq:flags-four}. Its two \(\sigma_2\)-orbits are the ends
of the normalized edge. They must be distinct even for a loop.
This gives the interval case of \textup{(S)}, and the same inequality
is exactly \textup{(R)} by Proposition~\ref{prop:flags-orthogonality}.

To see why no other test remains, look at any vertex of a colored
triangle. The link is made of intervals, one per incident triangle.
At each endpoint the corresponding switch pairs that interval with
another one. The intervals in a single link form one orbit under
the other two switches, so the link is a connected finite graph
of degree two, hence a circle. Two intervals with both endpoints
paired are allowed. At color two this gives the remaining boundary
spheres in \textup{(S)}. All three colors have disk neighborhoods,
and the two triangles at each open side give the same conclusion
there. Thus \textup{(M)} holds even before testing
\eqref{eq:flags-four}. It is the interval in the filtration that
can fail, as in Example~\ref{ex:flags-two-darts}.

For the converse passage from oriented flags to a graph with a
cyclic order at every vertex, see Proposition~\ref{ivp:orient-darts}.

\section{Admissible maps and their isotopies}

An admissible map \(f:X\to Y\) is a continuous finite map with \(f^{-1}(Y_i)=X_i\) that is a covering on each open stratum; a component may have no sheets. It maps each connected open cell homeomorphically onto an open cell. An admissible isotopy is a jointly continuous family of admissible maps. A cascade map is a family \(\psi_i:E_i(X)\to E_i(Y)\) commuting with the transitions and the internal involutions.

\Needspace{6\baselineskip}
\begin{lemma}[Lifts of maps and flag-fixing isotopies]\label{lem:flags-isotopy}
Every admissible map lifts uniquely on each normalized ball to a filtration-preserving homeomorphism onto the normalized target ball. The lifts agree on each lower incidence. A filtration-preserving self-homeomorphism that fixes every incidence flag is isotopic to the identity through homeomorphisms with that same property.
\end{lemma}
\sourcecredit{The lifts use Lemma~\ref{lem:flags-sheet}. The relative-ball deformation is Alexander's \citep[pp.~406--407]{Alexander1923}. Bonk and Meyer give the skeletal extension and isotopy for isomorphic cell decompositions of a two-sphere \citep[Lemma~5.11(ii)--(iii), pp.~142--144]{BonkMeyer2016}. Their closed cells are embedded balls: using each as its own normalization sends an ordinary incidence flag to its unique normalized incidence flag. Their cell isomorphism therefore induces the orbit bijections used here, and the construction below realizes that same cell isomorphism and its isotopy class. Finite-sheet extension permits the same induction over repeated normalized incidences in every dimension.}
\begin{proof}\label{lem:flags-isotopy:proof}
The open-cell homeomorphism is the unique inverse branch over its target cell. With the source characteristic map followed by \(f\) as \(u\), Lemma~\ref{lem:flags-sheet} gives the unique extension. On every smaller incidence it agrees with the lift obtained there, because both maps extend the same open sheet.

For the second assertion proceed by skeleta. The map is the identity on the zero-cells. Suppose a flag-fixing isotopy has been prescribed on the lower skeleton. Its lifts give compatible boundary isotopies \(k_t\) on every next normalized ball; joint continuity follows from Lemma~\ref{lem:flags-parameter}. Fix cone coordinates and denote radial extension by \(C\). If the initial ball homeomorphism is \(a\), then
\[
 a_t=C(k_t)C(k_0)^{-1}a
\]
extends that boundary isotopy and starts at \(a\). Once the lower boundary has reached the identity, the remaining ball map fixes its boundary pointwise. Alexander's deformation contracts it to the identity relative to that boundary: on a unit ball and for \(0<t\leq1\), the map is \(x\mapsto t a(x/t)\) for \(\|x\|\leq t\), and \(x\mapsto x\) otherwise; at \(t=0\) it is the identity. Its displacement is at most \(2t\), which proves continuity at zero. Carry this isotopy to all higher balls by the same radial extension procedure. All maps glue along their normalized incidences. Finitely many dimensions and cells complete the construction.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[The complete cascade correspondence]\label{thm:flags-cascades}
For admissibly filtered finite spaces \(X,Y\), a cascade map \(\psi\) is induced by an admissible map exactly when it is bijective on every internal orbit onto its image orbit. It determines one isotopy class of admissible maps. More precisely, for two admissible maps \(f,g\) with the same cascade there is a unique flag-fixing filtration-preserving homeomorphism \(h:X\to X\) with
\[
 f=g\circ h.
\]
This homeomorphism is isotopic to the identity through flag-fixing filtration-preserving homeomorphisms.
\end{theorem}
\sourcecredit{This is the map statement of \citet[Theorem~E]{Cartographic2026}, with its finite-sheet and Alexander mechanisms made explicit above. The embedded-cell sphere case maps to Bonk and Meyer's realization theorem by the flag identification in Lemma~\ref{lem:flags-isotopy}. The theorem applies to all spaces in Definition~\ref{def:flags-filtration}.}
\begin{proof}\label{thm:flags-cascades:proof}
Necessity follows from Lemma~\ref{lem:flags-isotopy}: a normalized-ball homeomorphism induces a bijection on its whole incidence orbit.

For sufficiency use compatible chamber coordinates on source and target. On a normalized \(i\)-boundary the given equivariant orbit bijection sends \([q,t]\) to \([\psi_i(q),t]\). Its inverse is defined by the inverse orbit bijection, so it is a homeomorphism of normalized boundaries. Cone it to the normalized balls. Commutation with the cascade transitions says exactly that these maps agree with those already defined on lower incidences. They descend to a continuous map of the finite attachment quotients. The map on each open cell is a homeomorphism, and each target point has finitely many preimages, one from each of finitely many source sheets. Thus the map is admissible.

Given \(f,g\), their restrictions \(f_e,g_e\) to a source open cell have the same target cell. Define \(h_e=g_e^{-1}f_e\). The normalized lifts extend these to closed-ball homeomorphisms. Their restrictions on lower incidences agree, since the normalized lifts of \(f\) and \(g\) agree with their respective lower-cell lifts. They therefore descend to a homeomorphism \(h\) of \(X\), fixing every flag. It is forced on each open cell by the equality \(f=g h\); hence it is unique. Lemma~\ref{lem:flags-isotopy} gives its isotopy to the identity, and composition with \(g\) gives an admissible isotopy from \(f\) to \(g\).

Finally an admissible isotopy cannot alter the cascade. A point in a fixed open cell moves continuously inside a stratum, so remains in one target component. Lemma~\ref{lem:flags-parameter} makes the normalized lifts jointly continuous, and induction gives a continuous family of maps on each finite incidence set. Such a family is constant. This proves the asserted bijection on isotopy classes.
\end{proof}

For filtered manifolds call an admissible map restricted when it is a local homeomorphism on \(X\setminus X_{n-2}\); at \(n=1\) this means everywhere. Restricted isotopies satisfy this condition at every time.

\Needspace{6\baselineskip}
\begin{lemma}[The two sides and lower orbit propagation]\label{lem:flags-sides}
An admissible manifold map commutes with the top flag involution exactly when it sends the two sides of each codimension-one incidence to the two distinct target sides; this is exactly the restricted condition. For cartographic sets satisfying \textup{(R)}, a \(G_n\)-equivariant map bijective on each \(L_n\)-orbit induces orbitwise bijective maps at every level \(F_i\).
\end{lemma}
\begin{proof}\label{lem:flags-sides:proof}
Near an interior point of a codimension-one cell, the compatible coordinates describe two normalized half-balls attached along their common boundary disk. The map on each half-ball is a normalized homeomorphism. When they map to the two distinct target halves, their union is a homeomorphism on a neighborhood. When they map to one target half, the union omits the other open half and is not a local homeomorphism. Interchanging the two source halves is exactly \(\sigma_n\), proving the first equivalence. Open top cells already map homeomorphically.

For the second assertion, fix a lower orbit and represent it inside a normalized top cell by a lower flag occurrence. The internal part of the top orbit maps bijectively to the corresponding part of the target top orbit: both the equivariant map and its inverse on that top orbit commute with each internal generator. Quotienting by the appropriate higher internal generators preserves that bijection. Condition (R) identifies the resulting lower orbit with the orbit in the global lower flag set, in both source and target. The induced map there is thus a bijection. Every lower orbit has a top-cell occurrence, so this covers all of them.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[The cartographic equivalence with specified morphisms]\label{thm:flags-equivalence}
The flag functor is an equivalence from filtered \(n\)-manifolds with restricted admissible maps modulo restricted isotopy to finite cartographic sets satisfying \textup{(S)}, \textup{(R)}, \textup{(M)}, with equivariant maps that are bijective on each \(L_n\)-orbit onto its image. A quasi-inverse sends \(F\) to \(K_n(F)\) with its normalized cone filtration and sends a morphism to the unchanged-coordinate chamber map.
\end{theorem}
\sourcecredit{This is \citet[Theorem~C]{Cartographic2026}. The specified comparison maps are part of the assertion; its relationship with the older surface functor is examined in Proposition~\ref{prop:flags-darts}.}
\begin{proof}\label{thm:flags-equivalence:proof}
Theorem~\ref{thm:flags-recognition} gives the object correspondence. Lemma~\ref{lem:flags-sides} shows that every restricted admissible map gives an equivariant full-flag map with the required orbit bijections. In the other direction it propagates a full-flag map to a cascade satisfying Theorem~\ref{thm:flags-cascades}; that theorem realizes it by the coordinate maps. Its top equivariance and the first part of Lemma~\ref{lem:flags-sides} make the realization restricted.

Two realizations with the same flag map differ by the flag-fixing homeomorphism in Theorem~\ref{thm:flags-cascades}. Composing its isotopy with one of the restricted maps remains restricted, because the isotopy consists of filtration-preserving homeomorphisms. Hence the correspondence is faithful as well as full on the specified morphisms. The coordinate map \([q,t]\mapsto[\phi(q),t]\) respects composition exactly. Compatible coordinates give an isomorphism from each original object to the reconstructed one, and the uniqueness just proved makes these identifications natural in the isotopy category. This proves the claimed equivalence and quasi-inverse.
\end{proof}

\hispassage{flags-morphisms}

\section{Three explicit morphism calculations}

\Needspace{6\baselineskip}
\begin{proposition}[A circle fold]\label{prop:flags-fold}
There is an admissible map from a circle with six edges to a circle with three edges which is two-sheeted over every open target stratum and does not commute with the top flag involution.
\end{proposition}
\begin{proof}\label{prop:flags-fold:proof}
Label the target vertices cyclically by \(0,1,2\). Send successive source vertices to
\[
 0,1,2,0,2,1,0
\]
and map each source edge homeomorphically to the target edge between its endpoints. This gives a continuous map of circles. Each open target edge has two source edges and each target vertex has two source vertices, so it is finite, stratum-preserving and a covering on each stratum. At each source vertex over \(0\), both incident edges map to the same target edge: at one source vertex to the edge \(01\), at the other to \(02\). The two flags exchanged by the top involution therefore have images on the same target side. Lemma~\ref{lem:flags-sides} proves the assertion. The oriented edge degrees are three positive and three negative, giving total degree zero.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[The polygon-boundary obstruction]\label{prop:flags-polygon}
For \(q\mid p\) with \(p>q\geq3\), the reduction of edge indices gives an equivariant map from the flags of the doubled \(p\)-gon to those of the doubled \(q\)-gon. No admissible map of these filtered spheres induces it.
\end{proposition}
\begin{proof}\label{prop:flags-polygon:proof}
Write a flag as \((i,\epsilon,f)\), where \(i\in\Z/p\Z\) labels an edge, \(\epsilon\in\{0,1\}\) labels its initial or terminal vertex, and \(f\in\{0,1\}\) labels the face. The flag changes are
\[
\begin{aligned}
 \sigma_0(i,\epsilon,f)&=(i,1-\epsilon,f),\\
 \sigma_1(i,0,f)&=(i-1,1,f),&
 \sigma_1(i,1,f)&=(i+1,0,f),\\
 \sigma_2(i,\epsilon,f)&=(i,\epsilon,1-f).
\end{aligned}
\]
Reducing \(i\) modulo \(q\) commutes with each formula. A top-cell orbit has \(2p\) flags and maps to an orbit of \(2q\) flags, so the orbit bijection in Theorem~\ref{thm:flags-cascades} fails. Explicitly, on its normalized boundary circle the induced map has degree \(p/q\). A homeomorphism of closed disks restricts to a boundary homeomorphism, whose degree is \(1\) or \(-1\). Lemma~\ref{lem:flags-sheet} would force precisely such a disk homeomorphism for an admissible map, yielding a contradiction.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[The continuous dart functor]\label{prop:flags-darts}
For the actual continuous morphisms of Jones and Singerman's category in \S2, the functor to dart permutations has a nontrivial kernel on automorphisms. Consequently that functor cannot be one of the equivalences asserted in their Proposition~5.5 without altering its morphisms. Their Corollary~3.2 describes the kernel used in this calculation.
\end{proposition}
\sourcecredit{Jones and Singerman define their morphisms on p.~279, describe the dart-fixing kernel in Corollary~3.2, pp.~282--283, and state Proposition~5.5 on p.~293 \citep{JonesSingerman1978}. We examine those literal maps. The finite normalized-cell equivalence proved above supplies a fully specified isotopy formulation.}
\begin{proof}\label{prop:flags-darts:proof}
Choose a closed disk inside one open face of a finite oriented topological map. In polar coordinates on this disk, the map
\[
 (r,\theta)\longmapsto(r,\theta+c(1-r)),\qquad 0\leq r\leq1,
\]
with \(0<c<1\), is a nonidentity orientation-preserving homeomorphism equal to the identity on its boundary. Extend it by the identity outside the disk. It preserves the embedded graph and all its darts, and is an unbranched covering of the surface, so it is a morphism under the definition in \S2. Its dart image is the identity, as is the dart image of the identity map. Thus the functor is not injective on this automorphism set and is not faithful. An equivalence is faithful, which proves the stated correction to the indicated functor. The same example lies exactly in the kernel described by Corollary~3.2; replacing \(c\) by \(tc\) gives its explicit flag-fixing isotopy to the identity.
\end{proof}

\section{Deciding the essential image}

\Needspace{6\baselineskip}
\begin{lemma}[Flags of an ordinary suspension]\label{lem:flags-suspension}
Let \(P\) be a connected closed triangulated topological \(d\)-manifold, with \(d\geq2\), and let \(L=P*\{a_-,a_+\}\) be its ordinary simplicial suspension. Its full flags, with the ordinary rank-changing involutions, form a finite cartographic set \(F(L)\), and the barycentric coordinate maps induce homeomorphisms
\[
 K_{d+1}(F(L))\cong|\operatorname{sd}L|\cong|L|.
\]
For \(\pi_1(P)\ne1\), neither suspension apex has a topological manifold neighborhood.
\end{lemma}
\sourcecredit{The chamber map is Voevodsky's construction \citep[\S2.0]{Voevodsky1990}. The full suspension statement is Lemma~5.2 of the AI-produced paper \citep{Cartographic2026}. The proof uses local homology and the mod-two fundamental class \citep[\S3.3 and Theorem~3.26, p.~236]{Hatcher2002}.}
\begin{proof}\label{lem:flags-suspension:proof}
Each codimension-one face of \(L\) belongs to exactly two facets. The inner rank changes use the two choices in a Boolean interval of a simplex, and the top rank change uses those two facets. They are free involutions. Changes at nonadjacent ranks alter independent members of a flag and commute.

Send each chamber to its flag simplex in the barycentric subdivision. To show that the quotient gives exactly that subdivision, fix a partial flag. Its completions vary independently in the Boolean intervals between successive faces and above its largest face. The maximal chains in each Boolean interval are connected by adjacent swaps. If the link has connected dual graph, move between facets along a path in it, using the Boolean swaps before each crossing to reach the common ridge. At a suspension apex this is the dual graph of \(P\). At a face containing an apex it is the dual graph of a simplex link in \(P\), and at a face of \(P\) it is that of the suspension of such a link.

The dual graph of \(P\) is connected by its mod-two fundamental class. Every positive-dimensional simplex link in \(P\) has the homology of a sphere. Each component of its dual graph contributes a nonzero top cycle over \(\F_2\), because every ridge has exactly two incident facets. These cycles have disjoint facet supports and are independent. The top homology has dimension one, so there is one component. The zero-dimensional links have two points, whose suspension is a circle. Suspension joins the two copies of each facet, and therefore preserves dual connectivity in positive dimension. This checks every partial flag, including the empty one. Thus the chamber map is bijective. Compactness makes it a homeomorphism, and ordinary barycentric subdivision gives the second homeomorphism.

A punctured cone neighborhood of an apex retracts to \(P\). The inclusion of a smaller such neighborhood into a larger one induces an isomorphism on their fundamental groups. A Euclidean chart at the apex would contain one smaller cone neighborhood and lie in a larger one. After puncturing, that inclusion would factor through a punctured \((d+1)\)-ball, which is simply connected for \(d\geq2\). Its induced isomorphism on \(\pi_1(P)\) would therefore be zero, contradicting \(\pi_1(P)\ne1\).
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[The effective dimensions]\label{thm:flags-algorithm}
For each fixed \(1\leq n\leq4\), an algorithm decides the conditions of Theorem~\ref{thm:flags-recognition} on finite cartographic data. For each fixed \(n\geq6\), the same recognition problem is undecidable.
\end{theorem}
\sourcecredit{The positive input is Thompson's Theorem~1, p.~613 \citep{Thompson1994}, which proves a modification of Rubinstein's algorithm. The negative input is Novikov's effective family in \S10, pp.~169--171, Lemmas~1--2, of \citet{VolodinKuznetsovFomenko1974}. Their construction gives closed triangulated manifolds of dimension at least five that are either spheres or have nontrivial fundamental group, with no algorithm distinguishing the alternatives. The reduction to this flag problem is Theorem~B of the AI-produced paper \citep{Cartographic2026}.}
\begin{proof}\label{thm:flags-algorithm:proof}
All orbit computations and the construction of the face-poset subdivision are finite. Condition (R) is decided by comparing its finite orbits, or by Proposition~\ref{prop:flags-orthogonality}. Integral homology of a finite simplicial complex is computable by integer boundary matrices and Smith normal form.

To test a sphere of dimension at most three, first test its manifold condition in lower-dimensional links. In dimension zero count two points. In dimension one, a connected finite closed one-manifold is a circle. In dimension two, require all vertex links to be circles and use connectedness and integral homology to recognize the sphere among closed surfaces. In dimension three, first check that all vertex links are two-spheres, and only then apply Thompson's algorithm to the resulting closed three-manifold. In positive dimension reject disconnected inputs. Thus all the spaces \(B(i,O)\) occurring for \(n\leq4\) have decidable sphere tests.

For (M) in dimension at most four, test integral link homology. In dimensions one and two this suffices. In dimension three the vertex links become closed surfaces of spherical homology and hence are spheres. In dimension four the edge links become two-spheres by the same finite surface test, so every vertex link is a closed three-manifold. Its simple connectivity is equivalent, by Perelman's theorem, to being \(S^3\), which Thompson's algorithm decides. This proves the positive statement without calling a sphere algorithm on a space whose manifold promise has not first been verified.

Fix \(n\geq6\) and put \(d=n-1\). Take a closed connected \(d\)-manifold \(P\) from Novikov's effective family, with the finite PL triangulation furnished by its smooth handle construction, and form its simplicial suspension \(\Sigma P\). Lemma~\ref{lem:flags-suspension} gives its finite cartographic set \(F(P)\) and identifies
\[
 K_n(F(P))\cong\Sigma P.
\]
When \(P\cong S^d\), its suspension is \(S^n\), and the simplicial-cell filtration is admissible; thus \(F(P)\) is recognized. When \(\pi_1(P)\ne1\), the same lemma proves that \(\Sigma P\) has no manifold neighborhood at an apex. Every realization of \(F(P)\) would be homeomorphic to \(K_n(F(P))\) by Theorem~\ref{thm:flags-recognition}, so none exists. A flag-recognition algorithm would distinguish Novikov's two alternatives, contradicting his theorem.
\end{proof}

\Needspace{10\baselineskip}
\section{The remaining dimension}

\Needspace{6\baselineskip}
\begin{question}[Dimension five]\label{q:flags-five}
Does an algorithm decide whether a finite cartographic \(G_5\)-set is the full flag set of an admissibly filtered topological five-manifold?
\end{question}

The exact criterion of Theorem~\ref{thm:flags-recognition} still holds. Its normalized-boundary tests now include four-dimensional spheres, and its ambient link test requires simple connectivity of four-dimensional vertex links after the local homology tests. The low-dimensional algorithm above stops at those concrete tests. The undecidability construction above begins with Novikov's closed manifolds in dimension five and produces dimension six. We make no algorithmic conclusion in the intervening dimension. The related four-sphere recognition problem is discussed in the human literature on sphere recognition \citep[Introduction]{JoswigLutzTsuruga2022}; the coordinate constructions above specify the tests that occur here, without asserting an unproved equivalence between the two recognition problems.
\chapter{Simultaneous triangulations and modular kernels}\label{ch:triangulated}
\noindent\textit{Methods: primitive columns, affine group extensions, cyclic links, flag propagation, and finite coset certificates.}

The principal level-twelve map admits a family of covers carrying two disjoint triangulations on the same vertices. Applying the central involution to both ends preserves each triangulation. Applying it to just one end of every edge exchanges them. The displaced links are related by the fifth power of a twelve-cycle. The normal modular kernel is exactly the intersection of the principal level-twelve subgroup with a multiplication subgroup of the free commutator group. This intersection makes the congruence question and the complete covering towers explicit.

Grothendieck's conditions are in cote~79, scans~130--144, with the subgroup-product question on scans~248--249. His distance calculation is on scans~184--189. The family and the marked genus-fourteen construction are those of \citet{Triangulated2026}. The human arithmetic input is Wohlfahrt's level theorem as stated by \citet[Theorem~2.3, p.~1352]{Hsu1996}. The intrinsic multiplication subgroup is that of \citet[\S3.2.2]{BabeiFioriFranc2023}, and the principal base is the Farey map of \citet[Lemma~4 and Theorem~5, pp.~44--45]{SingermanStrudwick2020}. The exact maps connecting these constructions are given below. For the treatment of cote~79 in the compilation and the account of the AI drafting and checks, see \citep[\S59, pp.~295--306, and p.~430]{Hua2026}.

The following seven steps lead to the two triangulations and the
displacement criterion. For the distinction between the neighbors
of a vertex and its link, see \S\ref{tri:sec-faces} and
Lemma~\ref{bt:lem-double-cone}. For twists when the valences
can differ, see Proposition~\ref{bt:prop-twist}. To compare the two
signs that occur at the same valence twelve, read
Proposition~\ref{prop:tri-actions} alongside
Counterexample~\ref{tri:ex-axes}.
\begin{enumerate}
\item Primitive sign columns identify the principal level-twelve quotient and its order by Chinese remaindering (Lemma~\ref{lem:tri-level12}).
\item The integral affine representation identifies the commutator abelianization. The subgroup of index \(96\) maps to a lattice of index \(12\). This gives full translations for \(\gcd(m,6)=1\) and determines the vertex orbit for every \(m\) (Lemma~\ref{lem:tri-affine} and Theorem~\ref{tri:thm-all-moduli}).
\item The twelve explicit neighbors form one cyclic link, so the edge orbit gives a closed orientable surface with the stated counts (Lemma~\ref{lem:tri-star}).
\item Flag propagation and the fixed-point calculation determine the full automorphism groups and centralizers; conjugation by the displayed permutation gives the second triangulation (Theorem~\ref{thm:tri-surfaces}).
\item Coordinate reduction preserves the cyclic links and identifies the full deck groups, while Wohlfahrt's level theorem determines precisely which kernels are congruence (Theorems~\ref{thm:tri-arithmetic}--\ref{thm:tri-covers}).
\item Euclidean descent and primitive lifting give inverse homomorphisms between the determinant-unit presentation and the additive module (Theorem~\ref{thm:tri-envelope}).
\item The endpoint change converts a twisted edge to an ordinary edge at the displaced endpoint; the star calculation gives the exact displacement criterion, and explicit coset residues certify the genus-fourteen example (Theorem~\ref{thm:tri-displaced-star} and Proposition~\ref{prop:tri-genus14}).
\end{enumerate}

\hispassage{tri-homothety}

\section{The coefficient data and the family}
\label{sec:tri-main}

\Needspace{6\baselineskip}
\begin{definition}[The two edge relations]\label{def:tri-family}
Fix \(m\geq1\) with \(\gcd(m,6)=1\), and set
\[
\begin{gathered}
 R=\mathbb Z/12,\qquad V_m=(\mathbb Z/m)^2,\qquad S_m=V_m\times P,\\
 P=\{(c,d)^t\in R^2:cR+dR=R\}/(v\sim-v).
\end{gathered}
\]
The equivalence on columns is exactly simultaneous sign. Use
\[
\begin{gathered}
 A=\begin{pmatrix}1&-1\\1&0\end{pmatrix},\qquad
 B=\begin{pmatrix}1&-1\\0&-1\end{pmatrix},\qquad e_1=(1,0)^t,\\
 X=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},
\end{gathered}
\]
and the following permutations, with rightmost operations applied first:
\[
\begin{aligned}
 x(u,[v])&=(e_1-u,[Xv]),&r(u,[v])&=(A^5u,[Uv]),\\
 \theta(u,[(c,d)^t])&=(Bu,[(c,-d)^t]),&
 \lambda(u,[v])&=(u,[5v]),\\
 f(u,[(c,d)^t])&=(Bu,[(5c,d)^t]).
\end{aligned}
\]
Put \(s=(0,[e_1])\), \(H_m=\langle x,r\rangle\), and let
\(E_0\) be the orbit of \(\{s,xs\}\). Define
\(E_1(p,q)\Longleftrightarrow E_0(p,\lambda q)\), and let
\(F_i\) consist of all graph triangles of \(E_i\). Write \(K_i(m)=(S_m,E_i,F_i)\).

\end{definition}

\Needspace{6\baselineskip}
\begin{definition}[The modular and multiplication subgroups]\label{def:tri-modular}
Use the modular presentation
\[
\begin{gathered}
 \Gamma=\operatorname{PSL}_2(\mathbb Z)
 =\langle X,U\mid X^2=(XU)^3=1\rangle,\\
 \Gamma(n)=\ker\bigl(\Gamma\to
 \operatorname{SL}_2(\mathbb Z/n)/\{I,-I\}\bigr).
\end{gathered}
\]
A congruence subgroup contains some \(\Gamma(n)\). Its geometric
level is the least common multiple of its cusp widths. Let \(\Gamma'\)
and \(\Gamma''\) be the first and second commutator subgroups, and
define
\[
 \Gamma'(m)=\{\gamma\in\Gamma':
 \gamma\Gamma''\in m(\Gamma'/\Gamma'')\}.
\]

\end{definition}

\Needspace{6\baselineskip}
\begin{lemma}[Propagation from one flag]\label{lem:tri-flag-bound}
An automorphism of a connected closed simplicial surface that fixes one incidence flag is the identity. Its full simplicial automorphism group therefore acts freely on flags and has order at most six times the number of triangular faces.
\end{lemma}
\begin{proof}\label{lem:tri-flag-bound:proof}
Fixing a flag fixes its triangular face vertexwise. Across each of its edges, the unique other incident face is fixed, as is its third vertex. The dual facet graph is connected by Lemma~\ref{lem:flags-residues}; propagation across its edges therefore fixes every vertex. There are exactly six flags on each triangular face, giving the group bound.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[The surfaces and their symmetries]\label{thm:tri-surfaces}
For every permitted \(m\), the two complexes are connected orientable
closed simplicial surfaces with twelve-cycle links and all graph triangles
as faces. Their edge sets are disjoint, and so are their face sets. Each
has
\[
 |S_m|=48m^2,\quad |E_i|=288m^2,\quad |F_i|=192m^2,
 \quad g(K_i)=24m^2+1.
\]
The group \(H_m\) is faithful, has order \(576m^2\), is regular
on directed edges, satisfies \(x^2=(xr)^3=1\), and has stabilizer
\((H_m)_s=\langle r\rangle\) of order \(12\).
The full graph and simplicial automorphism groups of both surfaces equal
\[
 G_0(m)=\langle H_m,\theta\rangle,\qquad |G_0(m)|=1152m^2.
\]
They are regular on flags, with common orientation subgroup \(H_m\).
The permutation centralizer of either \(H_m\) or \(G_0(m)\)
is \(\{1,\lambda\}\). The involution \(f\) exchanges the
surfaces and normalizes both groups, with
\[
 fxf=\lambda x,\quad frf=r^5,\quad
 f\theta=\theta f,\quad f\lambda=\lambda f.
\]
The full group preserving the unordered pair is
\(\langle G_0(m),f\rangle\), of order \(2304m^2\) and center
\(\{1,\lambda\}\). At every vertex \(p\), the common set
\(N_0(p)=N_1(\lambda p)\) has an indexing by \(\mathbb Z/12\)
with link steps \(\pm1\) and \(\pm5\), respectively. The
assignment \(1\mapsto[1]\), \(\lambda\mapsto[5]\) is an
isomorphism to \((\mathbb Z/12)^\times/\{\pm1\}\).
\end{theorem}

\Needspace{6\baselineskip}
\begin{theorem}[The modular kernel and the pinned subgroups]\label{thm:tri-arithmetic}
The map \(\rho_m:\Gamma\twoheadrightarrow H_m\), given by
\(X\mapsto x\), \(U\mapsto r\), is surjective. Its normal
kernel has geometric level \(12\) and is congruence exactly at
\(m=1\), where it equals \(\Gamma(12)\). For
\[
 U_0=\langle r\rangle,\quad U_1=xU_0x^{-1},\quad
 T=\langle\lambda\rangle,\quad N=\langle\lambda,x\rangle,
 \quad B_0=TU_0,
\]
the orders are \(12,12,2,4,24\), respectively. The group \(T\)
centralizes \(U_0\), intersects it trivially, and has index \(2\)
in the Klein four-group \(N\). Both elements of \(N\setminus T\)
are involutions. Moreover
\[
 U_0\cap U_1=1,\quad B_0\cap N=T,\quad B_0\cap U_1=1,
\]
and \(U_0\times T\times U_1\to H_m\), \((u,t,v)\mapsto utv\),
is injective with image size \(288\).
\end{theorem}

\Needspace{6\baselineskip}
\begin{theorem}[Both covering towers]\label{thm:tri-covers}
For \(d\mid m\), reduction of the first coordinate gives connected
regular unramified simplicial coverings
\(K_i(m)\to K_i(d)\), for \(i=0,1\), of degree \((m/d)^2\).
The full deck group is \((d\mathbb Z/m)^2\), acting by translations.
The reduction maps commute with \(\theta,\lambda,f\).
The first base surface \(K_0(1)\) is the principal level-twelve
Farey triangulation.
\end{theorem}

\Needspace{6\baselineskip}
\begin{theorem}[The exact subgroup intersection]\label{thm:tri-kernel}
One has
\[
 \ker\rho_m=\Gamma(12)\cap\Gamma'(m),\qquad
 \Gamma'/\Gamma''\cong\mathbb Z^2.
\]
The integral affine representation constructed in the proof identifies
\(\Gamma'(m)\) with the inverse image of \(m\mathbb Z^2\).
This gives precisely the projective genus-one isogeny subgroup defined
by Babei--Fiori--Franc, \S\(3.2.2\), by an explicit isomorphism of
the underlying abelianization and its multiplication sublattice.
\end{theorem}

\section{Proof of the family theorems}
\label{sec:tri-family-proof}
\label{thm:tri-surfaces:proof}\label{thm:tri-arithmetic:proof}
\label{thm:tri-covers:proof}\label{thm:tri-kernel:proof}

\subsection{The finite modular group and its cyclic quotient}
\label{sec:tri-finite-group}

\Needspace{6\baselineskip}
\begin{lemma}[The level-twelve quotient]\label{lem:tri-level12}
The group \(Q=\operatorname{SL}_2(\mathbb Z/12)/\{I,-I\}\) has order \(576\), is generated by the displayed \(X,U\), and acts faithfully and transitively on the \(48\) primitive sign classes. The stabilizer of \([e_1]\) is \(\langle U\rangle\), of order \(12\). There is a character \(\psi:Q\to\mathbb Z/6\) with \(\psi(X)=3\), \(\psi(U)=5\), and \(\psi(5I)=0\). Its composite with reduction from \(\Gamma\) is the abelianization, so \(\Gamma(12)\subset\Gamma'\) with index \(96\) inside \(\Gamma'\).
\end{lemma}
\begin{proof}\label{lem:tri-level12:proof}
Put \(Q=\operatorname{SL}_2(R)/\{I,-I\}\). The Chinese remainder
map gives
\[
 \operatorname{SL}_2(R)\cong
 \operatorname{SL}_2(\mathbb Z/4)\times\operatorname{SL}_2(\mathbb F_3).
\]
Over \(\mathbb Z/p^a\), a primitive first column has
\(p^{2a}-p^{2a-2}\) possibilities, and a determinant-one completion
has \(p^a\) possibilities: the linear functional given by taking
the determinant against that column is onto, with a kernel of size
\(p^a\). Hence the two factors above have orders \(48\) and
\(24\). The diagonal sign subgroup has order \(2\), giving
\(|Q|=576\). There are \(96\) primitive columns over \(R\).
None is fixed by negation: a column with \(2v=0\) reduces to zero
modulo \(3\). Thus \(|P|=48\).

Every primitive column can be completed to a determinant-one matrix,
so \(Q\) is transitive on \(P\). If a matrix fixes every sign
class, its first and second columns are respectively
\(\epsilon e_1\) and \(\delta e_2\), with
\(\epsilon,\delta\in\{1,-1\}\). Fixing the class of
\(e_1+e_2\) forces \(\epsilon=\delta\). The matrix is
\(I\) or \(-I\), proving that the action of \(Q\) is faithful.
The stabilizer of \([e_1]\) is \(\langle U\rangle\), of order
\(12\): choose the representative with first column \(e_1\);
its second column is then \((b,1)^t\).

The matrices \(X,U\) generate \(Q\). One direct justification
uses elementary row operations over \(R\). Given a primitive
column \((a,c)^t\), choose \(v\in R\) so that \(a+vc\) is a
unit. Such a choice exists by the Chinese remainder theorem: at each
prime divisor, either \(a\) is already a unit and \(c\) is zero,
or one avoids the unique forbidden residue. The elementary operation
adding \(v\) times the second row to the first therefore creates a
unit pivot. Another elementary operation clears the lower entry;
diagonal determinant-one matrices are products of upper and lower
elementary matrices, as follows from
\[
 \begin{pmatrix}a&0\\0&a^{-1}\end{pmatrix}
 =\left[
 \begin{pmatrix}1&a\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\-a^{-1}&1\end{pmatrix}
 \begin{pmatrix}1&a\\0&1\end{pmatrix}
 \right]
 \begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
Upper elementary matrices are powers of \(U\), and lower ones
are their conjugates by \(X\). All these operations lift over
\(\mathbb Z\), proving the required surjectivity of reduction.

There is a homomorphism \(\psi:Q\to\mathbb Z/6\) with
\(\psi(X)=3\), \(\psi(U)=5\), and \(\psi(5I)=0\).
Here is an explicit construction. Reduction modulo \(2\), followed
by the permutation sign on the three nonzero columns, gives a map
to \(\mathbb Z/2\) taking both \(X\) and \(U\) to \(1\).
Reduction modulo \(3\) and the projective action on its four lines
give \(\operatorname{PSL}_2(\mathbb F_3)\cong A_4\): \(X\)
acts as a double transposition and \(U\) as a three-cycle. Compose
with \(A_4\to A_4/V_4\cong\mathbb Z/3\), choosing the generator
so that \(U\) maps to \(2\). The sign matrices act trivially in
both quotients. The Chinese remainder identification of the targets
gives \(\psi\). The scalar \(5I\) reduces to \(I\) modulo
\(2\) and \(-I\) modulo \(3\), establishing its stated image.

Let \(\Gamma=\operatorname{PSL}_2(\mathbb Z)\) with the given
presentation. Its abelianization is cyclic of order \(6\), with
\(X\mapsto3\), \(U\mapsto5\). Indeed, abelianizing imposes
\(2X=0\) and \(3(X+U)=0\); this abelian group has order \(6\),
as the determinant of these two relations is \(6\), and the
displayed surjection realizes all six values. Therefore the
composite \(\Gamma\to Q\to\mathbb Z/6\) has kernel
\(\Gamma'\). In particular
\[
 \Gamma(12)\subset\Gamma',\qquad
 [\Gamma':\Gamma(12)]=96.
\]

\end{proof}

\subsection{The affine realization and the exact image}
\label{sec:tri-affine}

\Needspace{6\baselineskip}
\begin{lemma}[The integral affine quotient]\label{lem:tri-affine}
Let \(L=\mathbb Z^2\rtimes\mathbb Z/6\), with the cyclic generator acting by \(A\). The map
\[
 \alpha(X)=(e_1,3),\qquad \alpha(U)=(0,5)
\]
is surjective and has kernel \(\Gamma''\). The group \(\Gamma'\) is free of rank two, and \(\alpha\) induces an isomorphism \(\Gamma'/\Gamma''\cong\mathbb Z^2\). For the permitted \(m\), the family action has image \(V_m\rtimes_\psi Q\), with multiplication
\[
 (u,q)(v,h)=(u+A^{\psi(q)}v,qh).
\]
This image acts faithfully and transitively on \(S_m\), has stabilizer \(\langle r\rangle\) at \(s\), and has kernel \(\Gamma(12)\cap\Gamma'(m)\) as a quotient of \(\Gamma\).
\end{lemma}
\sourcecredit{The multiplication subgroup is \citet[\S3.2.2]{BabeiFioriFranc2023}. The map below identifies the commutator abelianization and its multiplication sublattice, hence the actual subgroup in their projective convention. The product representation also realizes the kernel-intersection construction in \citet[Definition~3.1 and the kernel calculation, p.~7]{Stanier2022}. In her ordered pair of generators the product is the edge involution. In our notation the pair is \(XU^{-1},U\), which generates the same group as \(X,U\). The tree calculation uses the covering-space and graph-basis method in \citet[Proposition~1.40 and proof, p.~72, with the path map on pp.~73--74; Proposition~1A.2 and proof, pp.~84--85]{Hatcher2002}. For the displayed tree \(\mathcal T\) and \(K=\Gamma'\), the isomorphism \(\pi_1(K\backslash\mathcal T,[t_0])\to K\) sends a loop to the unique \(k\) for which its lift from \(t_0\) ends at \(kt_0\). Its inverse projects the tree path from \(t_0\) to \(kt_0\); collapsing a maximal tree of the quotient gives the rank \(6-3-2+1=2\).}
\begin{proof}\label{lem:tri-affine:proof}
Write \(L=\mathbb Z^2\rtimes\mathbb Z/6\), where the cyclic
generator acts by \(A\). The identities
\(A^3=-I\) and \(I+A^2+A^4=0\) show that
\[
 \alpha(X)=(e_1,3),\qquad\alpha(U)=(0,5)
\]
respect the modular presentation. The image of \(U\) generates
the rotation factor. Also \(\alpha(XU^3)=(e_1,0)\); conjugation
by a rotation gives the translation \(Ae_1=(1,1)^t\). These two
vectors form an integral basis, so \(\alpha\) is onto.

The commutator subgroup \(\Gamma'\) is free of rank \(2\).
For a direct topological verification from
\(\Gamma=C_2*C_3\), use its free-product tree: vertices are the
cosets of its two finite factors and edges are the group elements.
The kernel of abelianization acts freely on this tree because it
meets every conjugate of either finite factor trivially. The quotient
graph has \(3\) vertices of the first type, \(2\) of the second,
and \(6\) edges. Its fundamental group is consequently free of
rank \(6-3-2+1=2\). Lifting paths in the tree identifies that
fundamental group with \(\Gamma'\). Thus
\(\Gamma'/\Gamma''\cong\mathbb Z^2\).

The rotation component of \(\alpha\) is the preceding
abelianization, so \(\alpha(\Gamma')=\mathbb Z^2\).
Consequently \(\alpha\) induces a surjection from
\(\Gamma'/\Gamma''\cong\mathbb Z^2\) onto \(\mathbb Z^2\).
A surjective integral endomorphism of a free abelian group of rank
\(2\) has determinant a unit, hence is injective. This proves
\[
 \ker\alpha=\Gamma'',\qquad
 \Gamma'/\Gamma''\xrightarrow[\alpha]{\sim}\mathbb Z^2.
\]
It also gives the precise comparison with the projective isogeny
subgroups in \citet[\S3.2.2]{BabeiFioriFranc2023}: their subgroup generated
by the \(m\)-th powers of a free basis and by \(\Gamma''\) is
intrinsically the inverse image of
\(m(\Gamma'/\Gamma'')\). Under the displayed isomorphism it is
the inverse image of \(m\mathbb Z^2\). A change of integral basis
preserves this sublattice, so the two definitions yield the same
subgroup of \(\Gamma\).

Let \(\Lambda=\alpha(\Gamma(12))\subset\mathbb Z^2\).
Because \(\Gamma(12)\) is normal in \(\Gamma'\) and has index
\(96\), the quotient \(\mathbb Z^2/\Lambda\) is a quotient
of a group of order \(96\). Hence \(96\mathbb Z^2\subset\Lambda\).
Since \(\gcd(m,96)=1\), its reduction modulo \(m\) is all of
\(V_m\). The image of \(\Gamma\) in the product of the affine
quotient and \(Q\) is therefore
\[
 H_m\cong V_m\rtimes_\psi Q,
 \qquad
 (u,q)(v,h)=(u+A^{\psi(q)}v,qh).
\]
To see surjectivity explicitly, lift any \(q\in Q\) by a modular
element and multiply that lift by an element of \(\Gamma(12)\)
to adjust its translation to any prescribed vector modulo \(m\).
The action is
\[
 (u,q)(v,[w])=(u+A^{\psi(q)}v,[qw]).
\]
Its action is faithful: triviality on the second coordinate gives
\(q=1\) by faithfulness on \(P\), and evaluating the first
coordinate at zero then gives \(u=0\). It follows that
\(|H_m|=576m^2\), that the action on \(S_m\) is transitive,
and that
\[
 (H_m)_s=\langle r\rangle,\qquad |(H_m)_s|=12.
\]
The element \(\lambda\) is precisely \((0,5I)\) in this
semidirect product. Thus it belongs to \(H_m\) and is central
there. The two reductions used in the product give, without any
counting inference,
\[
 \ker\rho_m=\Gamma(12)\cap\Gamma'(m).
\]

\end{proof}

\subsection{The first surface from its full local star}
\label{sec:tri-first-surface}

\Needspace{6\baselineskip}
\begin{lemma}[The full local star]\label{lem:tri-star}
Put \(a_k=A^{5k}e_1\), with subscripts modulo \(12\). The
neighbors of \(s\) in \(E_0\) are exactly
\[
 n_k=r^kxs=(a_k,[(k,1)^t]),\qquad k\in\mathbb Z/12.
\]
\end{lemma}

\begin{proof}\label{lem:tri-star:proof}
They are distinct because equality of the sign classes with second
coordinate \(1\) forces the positive sign and then equality of
\(k\). The generator \(x\) reverses the base edge, since
\(x^2=1\), so the orbit definition yields the indicated twelve
neighbors and no others. The action of the stabilizer on them is
regular. Consequently \(H_m\) acts regularly on directed edges.

We compute all edges within this star. Applying \(r^{-i}\) and
then \(x\) transforms the question whether \(n_i\) and
\(n_j\) are adjacent into whether
\[
 x n_{j-i}=(e_1-a_{j-i},[(-1,j-i)^t])
\]
is one of the \(n_k\). Comparing second coordinates shows that
this can happen only for \(j-i=1\) or \(-1\), with
\(k=-1\) or \(1\), respectively. Both possibilities do occur,
because
\[
 a_1=(0,-1)^t,\qquad a_{-1}=(1,1)^t,
 \qquad e_1-a_1=a_{-1},\quad e_1-a_{-1}=a_1.
\]
Thus the link at \(s\) is exactly the cycle with steps \(\pm1\),
and transitivity gives this description at every vertex. In
particular every edge lies in two graph triangles. There are no
four-cliques, because their intersection with a vertex link would
contain a triangle in a cycle of length \(12\).

The graph is connected. Its component containing \(s\) is
preserved by \(r\), which fixes \(s\), and by \(x\), which
maps \(s\) to its neighbor \(xs\). These are graph
automorphisms and generate the transitive group \(H_m\), so the
component contains every vertex. The clique triangles with the
computed cyclic links therefore form a connected closed simplicial
surface.

To verify orientability, orient the base face as
\((s,n_0,n_1)\) and transport this orientation by \(H_m\).
The element \(rx\) cycles this face. No element of \(H_m\)
fixing a vertex reverses an adjacent pair in its link: such an
element is a power of its twelve-cycle rotation, and a rotation of
that cycle cannot interchange adjacent vertices. Therefore the
face stabilizer consists of its three cyclic rotations, and the
transported face orientation is well defined. Across the base edge,
the other face has orientation \((n_0,s,n_{-1})\), obtained by
applying \(x\). Its edge direction is opposite to that in
\((s,n_0,n_1)\). Transitivity on directed edges establishes this
compatibility everywhere. The surface is orientable and every
element of \(H_m\) preserves the chosen orientation.

Counting incidences now gives
\[
 |S_m|=48m^2,\quad |E_0|=\frac{12|S_m|}{2}=288m^2,
 \quad |F_0|=\frac{12|S_m|}{3}=192m^2.
\]
Its Euler characteristic is \(-48m^2\), hence its genus is
\(24m^2+1\).

\end{proof}

\subsection{All automorphisms and the second surface}
\label{sec:tri-automorphisms}

Matrix multiplication gives
\[
 B^2=I,\quad BAB=A^{-1},\quad Be_1=e_1,
 \qquad \theta x\theta=x,\quad\theta r\theta=r^{-1}.
\]
The permutation \(\theta\) fixes \(s\) and sends
\(n_k\) to \(n_{-k}\). It is therefore a graph automorphism
reversing the orientation. Thus
\(G_0=\langle H_m,\theta\rangle\) has order \(1152m^2\).
It acts regularly on flags: \(H_m\) is already regular on
directed edges, and the stabilizer in \(G_0\) of the directed
base edge contains the reflection \(\theta\), which exchanges
its two incident faces.

Lemma~\ref{lem:tri-flag-bound} bounds the full group by the flag count. Here that count is \(6|F_0|=1152m^2\). Equality has already been
realized by \(G_0\). Graph automorphisms preserve the graph
triangles, which are exactly the faces, so the full graph and
simplicial groups both equal \(G_0\).

The centralizer of \(G_0\) is determined by the image of \(s\),
because \(G_0\) is transitive. That image must be fixed by its
stabilizer \(\langle r,\theta\rangle\). A point \((u,[v])\)
fixed by \(r\) has \((A^5-I)u=0\), and
\(\det(A^5-I)=1\) gives \(u=0\). If \(Uv=-v\), reduction
modulo \(3\) and invertibility of \(U+I\) imply that \(v\)
reduces to zero, contradicting primitivity. Thus \(Uv=v\), so
\(v=(c,0)^t\) with \(c\) a unit. Up to sign there are exactly
two such classes, represented by \(1\) and \(5\), and both are
fixed by \(\theta\). The only possible images are therefore
\(s\) and \(\lambda s\). Both are realized, since
\(\lambda\) commutes with \(H_m\) and \(\theta\). Hence
\[
 \operatorname{Cent}_{\operatorname{Sym}(S_m)}(G_0)
 =\{1,\lambda\}.
\]

Direct multiplication in the two coordinates gives
\[
 f^2=1,\qquad fxf=\lambda x,\qquad frf=r^5,
 \qquad f\theta=\theta f,\qquad f\lambda=\lambda f.
\]
Thus \(f\) normalizes \(H_m\) and \(G_0\). Notice the exact
base-point behavior: \(f(s)=\lambda s\) and \(f(xs)=xs\).
The image of the base edge is \(\{\lambda s,xs\}\), which
is an \(E_1\)-edge. Since \(\lambda\) is central in
\(H_m\), the definition of \(E_1\) is its orbit under
\(H_m\). It follows that \(f(E_0)=E_1\). In particular the
relation is symmetric and loop-free, and \(K_1=f(K_0)\) is a
surface with the same counts, genus and full automorphism group.
The conjugation preserves \(H_m\), so this is also the
orientation-preserving subgroup for \(K_1\), using the transported
orientation.

At \(s\), the second neighbor set is
\[
 N_1(s)=\lambda N_0(s)
 =\{(a_k,[(5k,5)^t]):k\in\mathbb Z/12\}.
\]
It is disjoint from \(N_0(s)\), because \(5\) is neither
\(1\) nor \(-1\) in \(R\). Transitivity makes the edge sets
disjoint everywhere, and consequently their face sets are disjoint.
Every permutation preserving the unordered pair either preserves
\(K_0\) or exchanges it with \(K_1\). In the second case,
composition with \(f\) preserves \(K_0\). The full pair group
is therefore \(\langle G_0,f\rangle\), with order
\(2304m^2\). Its center is contained in the already computed
centralizer of \(G_0\), and \(\lambda\) commutes with \(f\).
Thus its center is exactly \(\{1,\lambda\}\).

Finally, \(N_1(\lambda p)=N_0(p)\) follows directly from
\(N_1(p)=\lambda N_0(p)\) and the fact that \(\lambda\)
preserves \(E_0\). At \(s\), the map \(f\) sends
\(n_k\) to \(n_{5k}\), since \(BA^{5k}e_1=A^ke_1\).
It carries the first link, with steps \(\pm1\), to the link
at \(\lambda s\) in the second surface, with steps \(\pm5\).
The same holds at every vertex. The units of \(R\) are
\(1,5,7,11\), and their quotient by sign has two elements,
represented by \(1\) and \(5\). This proves the claimed
isomorphism through the displayed map.

\subsection{Pinned subgroups, covers and congruence}
\label{sec:tri-pinned-covers}

The subgroup \(U_0=\langle r\rangle\) stabilizes \(s\), and
\(U_1=xU_0x^{-1}\) stabilizes \(xs\). Regularity on directed
edges gives \(U_0\cap U_1=1\). The central involution
\(\lambda\) fixes no vertex of the form \((u,[v])\): equality
\([5v]=[v]\) would force either \(4v=0\) or \(6v=0\),
contradicting primitivity modulo \(3\) or modulo \(2\),
respectively. In particular it lies outside \(U_0\).
Hence \(T=\langle\lambda\rangle\) has trivial intersection
with \(U_0\), and \(B_0=TU_0\) has order \(24\).

The commuting involutions \(x,\lambda\) are distinct, so
\(N=\langle\lambda,x\rangle\) is a Klein four-group and
\(T\) has index \(2\). An element of \(B_0\) maps \(s\)
to \(s\) or \(\lambda s\), whereas \(x\) and
\(\lambda x\) map it to neither. Thus \(B_0\cap N=T\).
To calculate \(B_0\cap U_1\), write an element of \(B_0\)
as \(\lambda^\epsilon r^k\). Its value on \(xs\) is
\(n_k\) for \(\epsilon=0\), or \(\lambda n_k\) for
\(\epsilon=1\). The former equals \(n_0\) only for
\(k=0\); the latter never equals \(n_0\), by the second
coordinate comparison \(5\ne\pm1\). Therefore
\(B_0\cap U_1=1\).

For two equal products \(utv=u't'v'\), with factors in
\(U_0,T,U_1\), respectively, rearrangement gives
\(u'^{-1}u\,tt'^{-1}=v'v^{-1}\in B_0\cap U_1\).
Both sides are the identity. Then \(u'^{-1}u=t't^{-1}\)
lies in \(U_0\cap T=1\). All three factors agree. This proves
injectivity and the image cardinality \(12\cdot2\cdot12=288\).

For \(d\mid m\), reduction \(V_m\to V_d\), together with
the identity on \(P\), is compatible with every displayed
permutation. The semidirect-product description proves surjectivity
of the induced group map. The star formulas show that reduction
maps each star and its link bijectively to the corresponding star
and link: the twelve second-coordinate labels remain distinct.
It is therefore an unramified simplicial covering, of degree
\((m/d)^2\), for both surfaces. Translations by
\((d\mathbb Z/m)^2\) act freely and transitively on its vertex
fibers. A deck transformation of a connected covering is determined
by the image of one vertex, by unique lifting of edge paths; these
translations already realize every possible image in that fiber.
They constitute its full deck group. At \(m=1\), the first
graph has vertices the primitive sign columns modulo \(12\),
edges given by determinant \(\pm1\), and triangle links as
above. This is the principal level-\(12\) Farey triangulation
of \citet[cote~79, scans~24--27]{GrothCote79} and
\citet[Lemma~4 and Theorem~5, pp.~44--45]{SingermanStrudwick2020}.

The order of \(r\) is exactly \(12\): its second coordinate
has that order, and its first has order dividing \(6\). For a
normal modular kernel, the cusp widths are all the order of the
image of \(U\), so the geometric level is \(12\).
Wohlfahrt's level theorem, in \citet[Theorem~2.3, p.~1352]{Hsu1996}, states that a
congruence subgroup of this geometric level contains
\(\Gamma(12)\). Our kernel is contained in \(\Gamma(12)\),
by its exact formula. Equality would force
\(576m^2=[\Gamma:\Gamma(12)]=576\), hence \(m=1\).
Conversely the exact kernel is \(\Gamma(12)\) for \(m=1\).
This proves the claimed congruence characterization.

\subsection{The distance-three assertion}
\label{sec:tri-distance-three}

\Needspace{6\baselineskip}
\begin{corollary}[Displacement in the simultaneous family]\label{cor:tri-displacement}
For every permitted \(m\) and every vertex \(p\), the graph distance from \(p\) to \(\lambda p\) is three in both \(K_0(m)\) and \(K_1(m)\).
\end{corollary}
\begin{proof}\label{cor:tri-displacement:proof}
At \(s\), the vertex \(\lambda s\) is distinct, is not a
neighbor, and has neighbor set \(\lambda N_0(s)\), disjoint
from \(N_0(s)\). Thus its distance is at least \(3\).
The word \(w=XU^5XU^5X\) has modular matrix
\[
 w=\begin{pmatrix}-5&1\\24&-5\end{pmatrix},
\]
so its first column gives the class \([5e_1]\) modulo \(12\).
Its affine action sends zero successively, from the right, to
\(e_1\), \(Ae_1\), \(e_1-Ae_1=A^5e_1\), \(e_1\),
and zero. Hence its permutation image sends \(s\) to
\(\lambda s\). The sequence
\[
 s,\quad xs,\quad xr^5xs,\quad xr^5xr^5xs=\lambda s
\]
is an edge path: each step is an image of an edge from the base
star. Its length is \(3\), proving the exact distance. Vertex
transitivity gives the result everywhere in \(K_0\), and the
isomorphism \(f\), which commutes with \(\lambda\), gives
the result in \(K_1\).

\end{proof}

\section{Homotheties and finite specializations}
\label{sec:tri-source-clauses}

\Needspace{6\baselineskip}
\begin{corollary}[Both permutation centralizers]\label{cor:tri-centralizers}
The centralizers of the two indicated groups are
\[
 \operatorname{Cent}_{\operatorname{Sym}(S_m)}(H_m)
 =\operatorname{Cent}_{\operatorname{Sym}(S_m)}(G_0(m))
 =\{1,\lambda\}.
\]
\end{corollary}
\sourcecredit{For the principal base, the scalar centralizer is the specialization of \citep[Theorem~59.1(2)--(4), p.~297]{Hua2026} at
\(R=\mathbb Z/12\). The fixed-point calculation here extends that
description to the displayed affine covers.}
\begin{proof}\label{cor:tri-centralizers:proof}
An equivariant permutation for the transitive group \(H_m\) is
determined by the image of \(s\), and that image must be fixed by
\((H_m)_s=\langle r\rangle\). The preceding fixed-point calculation
already gave exactly \(s\) and \(\lambda s\). Both occur, because
\(\lambda\) commutes with \(H_m\). This proves the stronger centralizer
clause of Theorem~\ref{thm:tri-surfaces}.
\end{proof}

The assertion that \(\lambda\) has no fixed vertex can also
be checked before any distance argument. A fixed primitive column class
would satisfy \(5v=v\) or \(5v=-v\) over \(\mathbb Z/12\). The first
identity gives \(4v=0\), so both coordinates are divisible by \(3\).
The second gives \(6v=0\), so both coordinates are even. Each contradicts
primitivity. The two old neighbor sets at \(s\) and \(\lambda s\) are
disjoint by their second-coordinate representatives \((j,1)^t\) and
\((5j,5)^t\). No vertex is adjacent to its image under \(\lambda\).

\Needspace{6\baselineskip}
\begin{proposition}[The two actions on the family]\label{prop:tri-actions}
Let \(T=\{1,\lambda\}\) and \(\Pi=\{K_0(m),K_1(m)\}\).
Ordinary transport gives the trivial action of \(T\) on \(\Pi\), while endpoint twisting gives its regular two-element action. The square of the endpoint action equals ordinary transport. The family satisfies Grothendieck's conditions \(\mathrm{To}\,1\)--\(\mathrm{To}\,8\) in cote~79, scans~130--144, including the marginal nontriviality condition.
\end{proposition}
\sourcecredit{The polygon-power action and its independence of the vertex are established in \citep[Theorems~59.6--59.7, pp.~304--306]{Hua2026}.
Here the displayed permutations construct both surfaces and verify
the homomorphism \(1\mapsto[1]\), \(\lambda\mapsto[5]\).
For the family argument see Proposition~\ref{tri:prop-uniform},
and for the limits of the construction see
Theorem~\ref{tri:thm-no-power}.}
\begin{proof}\label{prop:tri-actions:proof}
Ordinary transport by \(\lambda\) fixes each member, since \(\lambda\)
is an automorphism of both edge relations. The operation changing the
second endpoint, \(E(p,q)\mapsto E(p,\lambda q)\), exchanges the two
members; applying it twice is the identity because \(\lambda^2=1\).
These are explicit homomorphisms from \(T\) to \(\operatorname{Sym}(\Pi)\):
the first has image the identity and the second sends \(\lambda\) to the
transposition. Ordinary transport agrees with the square of the second
action. The permutation \(f\) is an isomorphism between the two structures
and satisfies \(f\lambda=\lambda f\). This verifies the square-action and
centralizing-isomorphism clauses recorded in Grothendieck's scans
\(133\) and \(160\)--\(164\), for this explicit family.

The comparison with the axioms in scans \(130\)--\(144\) is direct.
The connected closed surface with cyclic links gives To\,1, and the
clique calculation gives To\,2. The full strict homothety group is
\(T\), because the full permutation centralizer is \(T\) and both its
elements produce isomorphic endpoint twists; this gives To\,3. The
center of the full family group is \(T\), giving To\,4. The common
valence \(12\) gives To\,5. The displaced link steps \(1\) and \(5\)
give To\,6, and the explicitly computed isomorphism
\(T\to(\mathbb Z/12)^\times/\{\pm1\}\) gives To\,7. Flag regularity
and orientability give To\,8. The nontriviality requirement in the
margin of scan \(132\) holds because \(|T|=|\Pi|=2\).
\end{proof}

\Needspace{6\baselineskip}
\begin{example}[The prime-field model and small parameters]\label{ex:tri-specializations}
The canonical ring isomorphism
\[
 \iota:\mathbb Z/5\longrightarrow\mathbb F_5,
 \qquad \overline a\longmapsto a\,1_{\mathbb F_5}
\]
induces the bijection
\[
 ((\overline a,\overline b),[v])\longmapsto
 ((\iota(\overline a),\iota(\overline b)),[v]).
\]
Every displayed affine and matrix formula has integral coefficients, so
this bijection commutes with \(x,r,\theta,\lambda,f\). It carries the
edge orbit in the present construction to the earlier edge orbit.
The face \(\{s,xs,xrxs\}=\{s,n_0,n_{-1}\}\) of the
ChatGPT Pro construction at five belongs to the unique face orbit
by the star calculation. Thus the bijection carries both face sets
as well. The old orientation can be recovered without ordering
the links. Multiply the three cyclic determinants of an ordered
face in \(E_0\). Changing the sign of a representative changes
two factors. On \((s,n_0,n_{-1})\) the product is \(-1\)
modulo twelve and on \((s,n_0,n_1)\) it is \(1\).
Thus the two orientation choices are opposite and define the
same direct group.

At \(m=1\), the numbers of vertices and the genus are \(48\) and
\(25\). At \(m=5\), they are \(1200\) and \(601\), with
\(7200\) edges, \(4800\) faces, orientation group order \(14400\),
full surface group order \(28800\), and full family group order
\(57600\). At \(m=7\), the vertex number is \(2352\) and the
genus is \(1177\). The two link orders at the displaced centers are
explicitly
\[
 0,1,2,3,4,5,6,7,8,9,10,11,0
\]
and
\[
 0,5,10,3,8,1,6,11,4,9,2,7,0.
\]
These cycles give the two link structures on the specified common neighbor set.
\end{example}

\Needspace{6\baselineskip}
\begin{proposition}[The two middle-coset products]\label{prop:tri-products}
Let \(U_0,T\) be subgroups of a group \(G\), of orders \(12\)
and \(2\), respectively. Let \(x\in G\) satisfy \(x^2=1\),
put \(U_1=xU_0x^{-1}\), and suppose that \(T\) centralizes both
\(U_0\) and \(x\), with
\[
 U_0\cap T=1,\qquad U_0T\cap U_1=1.
\]
Then \(N=\langle T,x\rangle=T\sqcup Tx\) is a group of order
\(4\). Multiplication is injective on \(U_0\times T\times U_1\),
and the two middle-coset products have the exact cardinalities
\[
 \begin{gathered}
 |U_0TU_1|=288,\\
 U_0(N\setminus T)U_1=U_0Tx,
 \qquad |U_0(N\setminus T)U_1|=24.
 \end{gathered}
\]
The pinned subgroups of Theorem~\ref{thm:tri-arithmetic} satisfy
these hypotheses for every permitted \(m\).
\end{proposition}
\begin{proof}\label{prop:tri-products:proof}
The subgroup \(U_0T\) has order \(24\), and its multiplication
coordinates in \(U_0\times T\) are unique. If
\(utv=u't'v'\), then \((u't')^{-1}ut=v'v^{-1}\) belongs to
\(U_0T\cap U_1\), so \(v=v'\), \(u=u'\), and \(t=t'\).
This gives \(12\cdot2\cdot12=288\) distinct products. Also
\(x\notin T\): otherwise \(x\) would centralize \(U_0\),
giving \(U_1=U_0\) and contradicting \(U_0T\cap U_1=1\).
Since \(x^2=1\) and \(x\) commutes with \(T\), the asserted
description of \(N\) follows. Now use \(N\setminus T=Tx\), the commutation
of \(T\) with \(x\) and \(U_0\), and
\(xU_1=x(xU_0x^{-1})=U_0x\). Thus every product in the left-hand
set reduces to an element of \(U_0Tx\), and every such element
occurs by taking the last factor equal to the identity. Its cardinality
is \(|U_0T|=|U_0||T|=24\), because \(U_0\cap T=1\).
For the family, all these subgroup hypotheses are the pinned
assertions already proved in Theorem~\ref{thm:tri-arithmetic}.
\end{proof}

\Needspace{6\baselineskip}
\begin{example}[The edge orbit at two and three]\label{ex:tri-coprimality}
Use the same permutations on the full product \(V_m\times P\)
at \(m=2,3\). The orbit of the base edge meets only \(48\) of
the \(192\) vertices in the first case and \(144\) of the \(432\)
in the second. Does the orbit itself still carry the two surfaces?
The answer depends on distinguishing two indices. Before passing
to translations, \(\Gamma(12)\) has index \(96\) in \(\Gamma'\).
Its image in the translation lattice has index \(12\).
\end{example}

\subsection{The surfaces on the orbit at every modulus}
\label{tri:sec-orbit}

Write \(\Omega_m=\langle x,r\rangle s\) in the full product,
now for \emph{any} \(m\ge1\). Put
\[
  \Lambda=\alpha(\Gamma(12)),\quad
  L_m=\operatorname{im}(\Lambda\longrightarrow V_m),\qquad
  D_m=\frac{m^2}{\gcd(m,2)\gcd(m,6)}.
\]
We take the same edge orbit and the same change of one endpoint
by \(\lambda\), on \(\Omega_m\). Outside \(\Omega_m\) there is
no edge of the first graph.

\begin{theorem}[Simultaneous triangulations on the vertex orbit]
\label{tri:thm-all-moduli}
One has
\[
  \Lambda=2(I+A)\mathbb Z^2,\qquad
  L_m\simeq C_{m/\gcd(m,2)}\times C_{m/\gcd(m,6)}.
\]
Above each sign column the orbit is a translate of \(L_m\).
It fills the full product precisely for \(\gcd(m,6)=1\).
On \(\Omega_m\) all conclusions of
Theorem~\ref{thm:tri-surfaces} hold with \(D_m\) in place of
\(m^2\). In particular both surfaces have \(48D_m\) vertices
and genus \(24D_m+1\).

The pinned subgroups of Theorem~\ref{thm:tri-arithmetic}
have the same orders and intersections. The modular kernel on
the orbit is \(\Gamma(12)\cap\Gamma'(m)\). Its geometric level
is twelve, and it is congruence precisely for \(m=1,2\).
For \(d\mid m\) the two reductions to \(\Omega_d\) are regular
unramified coverings of degree \(D_m/D_d\), with full deck group
\[
                   \ker(L_m\longrightarrow L_d).
\]
They commute with \(\theta,\lambda,f\).
\end{theorem}
\sourcecredit{This answers the component question left aside in
\citet[Proposition~3.3 and Remark~3.4, pp.~7--8]{Triangulated2026}.
The full-product result there is unchanged. For the use of
level six on multiplication subgroups see
\citet[arXiv v2, \S3.2.2, Proposition~3.9 and Remark~3.10,
p.~11]{BabeiFioriFranc2023}. Here the level-six calculation
determines the translation image of the principal subgroup of
level twelve.}

\begin{proof}\label{tri:thm-all-moduli:proof}
\emph{Why level six appears.}
The subgroup \(K=\Gamma''\Gamma(12)\) is normal and congruence.
It contains \(U^6\) since the integral affine image of \(U\)
has order six and \(\ker\alpha=\Gamma''\).
On the other hand
\[
 \Gamma/\Gamma(6)
    \simeq\mathrm{SL}_2(\mathbb F_2)\times
          \mathrm{PSL}_2(\mathbb F_3)
    \simeq S_3\times A_4 .
\]
Indeed the sign is trivial at two and removes exactly the
central pair at three. The commutator subgroup of this product
is \(C_3\times V_4\), which is abelian. Hence
\(\Gamma''\subseteq\Gamma(6)\), so \(K\subseteq\Gamma(6)\).
The image of \(U\) modulo \(K\) has order exactly six.
Normality makes every cusp width six. By Wohlfahrt's theorem
\citep[Theorem~2.3, p.~1352]{Hsu1996}, \(K=\Gamma(6)\).
Since \(\Gamma(6)\subseteq\Gamma'\) by the character of
Lemma~\ref{lem:tri-level12}, it follows that
\[
  \mathbb Z^2/\Lambda
     \simeq\Gamma'/K\simeq C_3\times V_4 .
\]
Here the first isomorphism uses the integral, modulus-independent
part of Lemma~\ref{lem:tri-affine}. In particular the elementary
divisors at two are both two.

\emph{Which lattice of index twelve?}
The quotient modulo two has rank two, so
\(\Lambda\subseteq2\mathbb Z^2\). Thus
\(\Lambda=2M\) with \(M\) of index three. This lattice is
stable under \(A\), by normality and surjectivity of \(\alpha\).
Modulo three the characteristic polynomial of \(A\) is
\((t+1)^2\) and \(A\) is nonscalar. Its only invariant line
is the image of \(I+A\). As \(M\) contains \(3\mathbb Z^2\)
and \(\det(I+A)=3\), this gives \(M=(I+A)\mathbb Z^2\).
The matrix \(2(I+A)\) has entries of greatest common divisor
two and determinant twelve. Its Smith factors \(2,6\) give the
claimed group after reduction.

\begin{center}
\begin{tikzpicture}[x=.49cm,y=.49cm,font=\small]
\foreach \m/\o in {2/0,3/7,6/16}{
 \pgfmathtruncatemacro{\last}{\m-1}
 \begin{scope}[xshift={\o*.49cm}]
 \node at ({.5*\last},6.94) {\(m=\m\)};
 \draw[black!65,thin,->] (-.52,0)--({\last+.76},0) node[right] {\(x\)};
 \draw[black!65,thin,->] (0,-.52)--(0,{\last+.75}) node[left] {\(y\)};
 \foreach \i in {0,...,\last}{
    \node[below] at (\i,-.27) {\scriptsize\(\i\)};
    \ifnum\i>0 \node[left] at (-.22,\i) {\scriptsize\(\i\)};\fi
    \foreach \j in {0,...,\last}{
        \draw[black!50,fill=white] (\i,\j) circle (1.7pt);
    }
 }
 \fill[blue!65!black] (0,0) circle (2.65pt);
 \ifnum\m=3
   \fill[blue!65!black] (1,2) circle (2.65pt) (2,1) circle (2.65pt);
 \fi
 \ifnum\m=6
   \fill[blue!65!black] (2,4) circle (2.65pt) (4,2) circle (2.65pt);
 \fi
 \end{scope}
}
\end{tikzpicture}\par
\small\parbox{.9\linewidth}{The fiber above \([e_1]\) inside
\(V_m\). Filled points are reductions of lattice vectors with
both entries even and sum divisible by three. At six, reduction
to three carries the three filled points bijectively to the
middle diagram.}
\end{center}

\emph{The fiber and the central involution.}
The modular image in \(V_m\rtimes_\psi Q\) projects onto \(Q\)
with kernel \(L_m\). For any fixed \(q\) its available translations
therefore form one coset of \(L_m\). To reach a given column
\([qe_1]\), the only other choices of matrix are \(qU^j\).
Right multiplication by \(r^j\) leaves the translation unchanged.
This proves the fiber assertion and also shows that the stabilizer
of \(s\) is precisely \(\langle r\rangle\). The action on
\(\Omega_m\) is faithful. Fixing every point fixes every projected
column, forcing \(q=1\), and a translation fixing \(s\) is zero.
Thus the kernel in \(\Gamma\) is the same intersection as before.

The matrix \(5I\) becomes the identity modulo sign at level six.
Since \(K=\Gamma(6)\), it has a lift in \(\Gamma''\) modulo
twelve. This proves that the \emph{pure} element \((0,5I)\)
belongs to the modular image for every \(m\). It acts as
\(\lambda\). Now \(\theta\) fixes \(s\) and normalizes
\(\langle x,r\rangle\). The formulas \(fxf=\lambda x\),
\(frf=r^5\) and \(fs=\lambda s\) show that \(f\) also preserves
the orbit and normalizes the group.

\emph{The surface and its symmetries.}
The twelve neighbors in Lemma~\ref{lem:tri-star} are distinct
by their second coordinates. The test \(j-i=\pm1\) and the
identities \(e_1-a_{\pm1}=a_{\mp1}\) hold at every modulus.
Connectedness now follows from transitivity on \(\Omega_m\).
The oriented face \((s,n_0,n_1)\) propagates as in that lemma,
since its stabilizer still acts by rotations and \(x\) reverses
the base edge. The group has order \(576D_m\) and acts regularly
on arcs. Adjoining \(\theta\) gives all \(1152D_m\) flags and
attains the bound of Lemma~\ref{lem:tri-flag-bound}.
The only points fixed by \(r\) in the full product are
\(s,\lambda s\), both present. Thus either permutation
centralizer is exactly \(\{1,\lambda\}\).
The second graph is the image under \(f\). The distinct lower
entries \(1,5\) up to sign still separate its neighbors from
the first, and \(f(n_j)=n_{5j}\) gives the link power.
This doubles the full group for the pair, whose center must
centralize the first group and contains \(\lambda\).
The pinned intersection test in \S\ref{sec:tri-pinned-covers}
uses only the arc action and these same columns. This proves
all the group assertions.

\emph{Reduction.}
The order of \(r\) remains twelve. By the same level theorem
the modular kernel is congruence exactly when it equals
\(\Gamma(12)\), or \(D_m=1\), which says \(m\mid 2\).
Reduction maps the generating permutations and base vertex
to their counterparts at \(d\), hence maps the orbit onto
\(\Omega_d\). It is bijective on links by the column labels,
for both triangulations. Over a fixed column it reduces a
translate of \(L_m\) onto one of \(L_d\). The translations
in the kernel act freely and transitively on each fiber.
A deck transformation is determined by the image of one vertex
by connectedness. This proves the final assertions.
The three-edge word of Corollary~\ref{cor:tri-displacement}
works unchanged on \(\Omega_m\). The lower bound there uses
only the second coordinates. Thus the displacement remains three,
and the two actions of Proposition~\ref{prop:tri-actions} give
the same verification of the eight source conditions.
\end{proof}

Thus at two the projection to the original surface is an
isomorphism for each triangulation. At three it is a cyclic
triple covering, of genus \(73\) upstairs. At six the projection
to three is again an isomorphism. Projection to the other
coordinate gives a branched covering of a torus, described in
Theorem~\ref{tri:thm-torus-projection}. The program
\path{verify_level_twelve_orbits.py} computes the lattice
independently. It lifts paths to all \(576\) elements of \(Q\)
and takes the differences at each generator edge. These are
periods of closed paths, and they generate all periods by
telescoping along a word. The greatest common divisor of their
two-row minors is \(12\). The same program enumerates the
vertex orbits, edges, link cycles and reduction fibers.

\section{The pinned intersection and the finite congruence test}
\label{sec:tri-tests}

\Needspace{6\baselineskip}
\begin{lemma}[The index-two intersection]\label{lem:tri-pinned-general}
Let \(T,U,N\leq H\), with \([N:T]=2\), with \(T\) normalizing
\(U\), and with \(U\cap wUw^{-1}=1\) for an element
\(w\in N\setminus T\). Then
\[
 TU\leq H,\qquad TU\cap N=T.
\]
\end{lemma}
\sourcecredit{Grothendieck, cote~79, scan~270, equations~(163)--(165).}
\begin{proof}\label{lem:tri-pinned-general:proof}
The normalization gives \(TU=UT\), so it is a subgroup. If its
intersection with \(N\) contained an element outside \(T\), that
intersection would equal \(N\), since \(T\) has index two. In
particular \(w\in TU\). Every element of \(TU\) normalizes
\(U\), so \(wUw^{-1}=U\), forcing \(U=1\). Then \(TU=T\)
contradicts \(w\notin T\). This proves the assertion. It is the
argument in the cited manuscript page.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}[A finite factorization test]\label{prop:tri-congruence-test}
Let \(\rho:\Gamma\twoheadrightarrow H\) be a finite quotient,
and let \(n\) be the exact order of \(\rho(U)\). Write
\(Q_n=\operatorname{SL}_2(\mathbb Z/n)/\{I,-I\}\). The kernel
is congruence exactly when \(\rho\) factors through \(Q_n\).
For each \(q\in Q_n\), choose a word \(w_q\) in
\(X,U,X^{-1},U^{-1}\) reducing to \(q\), with \(w_1\) empty.
Factorization is equivalent to the finite collection
\[
 \rho(w_qg w_{q\overline g}^{-1})=1
 \quad(q\in Q_n,\ g\in\{X,U\}).
\]
\end{proposition}
\begin{proof}\label{prop:tri-congruence-test:proof}
Every cusp width of the normal kernel is \(n\). Hsu's
Theorem~2.3, the cited form of Wohlfahrt's theorem \citep[p.~1352]{Hsu1996}, therefore
identifies congruence with containment of \(\Gamma(n)\), which is
the stated factorization. For the finite test, set
\(\phi(q)=\rho(w_q)\). Its equalities say
\(\phi(q\overline g)=\phi(q)\rho(g)\). Replacing \(q\) by
\(q\overline g^{-1}\) proves the inverse-generator version. Induction
on words then gives
\(\phi(qh)=\phi(q)\phi(h)\), since \(\phi(1)=1\), and
\(\rho=\phi\circ\operatorname{red}_n\). Conversely a factorization
kills every displayed tested word by its reduction. This is the finite
presentation argument used by Hsu's Theorem~2.4, with all Cayley edges explicitly included \citep[p.~1353]{Hsu1996}.
\end{proof}

\section{The valence-six torus and its boundary case}
\label{sec:tri-torus}

\Needspace{6\baselineskip}
\begin{theorem}[The valence-six torus]\label{thm:tri-torus}
For \(m\geq4\), put \(W=(\mathbb Z/m)^2\). Join \(a\) to
\(a+d\) for
\[
 d\in\{\pm e_1,\pm e_2,\pm(e_1+e_2)\},
\]
and take the translated triangles
\[
 \{a,a+e_1,a+e_1+e_2\},\qquad
 \{a,a+e_2,a+e_1+e_2\}.
\]
They form an orientable simplicial torus, with all graph triangles as
faces, counts \((m^2,3m^2,2m^2)\), full automorphism group
\(W\rtimes D_6\) of order \(12m^2\), and orientation group
\(W\rtimes C_6\). The permutation centralizer of either group is
trivial. The indicated orientation group is a modular quotient of
geometric level \(6\), with noncongruence kernel.
For \(x_0(v)=e_1-v\), the subgroups
\(U_0=\langle A\rangle\), \(T_H=1\), and
\(N_H=\langle x_0\rangle\) satisfy
\[
\begin{gathered}
 U_0\cap x_0U_0x_0^{-1}=1,\qquad
 T_H\trianglelefteq N_H,\qquad [N_H:T_H]=2,\\
 T_HU_0\cap N_H=T_H.
\end{gathered}
\]
The subgroup \(T_H\) normalizes \(U_0\) and meets it trivially,
and the element of \(N_H\setminus T_H\) is an involution.
Here \(A\) is the displayed integral matrix in
Definition~\ref{def:tri-family}.
\end{theorem}

\sourcecredit{The flat equilateral construction is
\citet[Lemma~3.3 and proof, pp.~5--6]{DattaGupta2017}.
The linear map \((u,v)\mapsto(u-v/2,\sqrt3v/2)\) carries the six
displayed directions to unit equilateral directions and carries
\(m\mathbb Z^2\) to the period lattice. It therefore identifies
this triangulation with that flat lattice quotient. The proof also
determines its full group, centralizer and modular kernel.}
\begin{proof}\label{thm:tri-torus:proof} The diagonal subdivision of each square
in \(\mathbb R^2\) descends under \(m\mathbb Z^2\). For
\(m\geq4\), its six edge directions and the six neighboring vertices
remain distinct. Its link at zero is the six-cycle of these directions,
and translation gives the same local description everywhere. The quotient
of \(\mathbb R^2\) by the lattice is an oriented torus, so the asserted
global surface and incidence counts follow.

A graph triangle lifts to three of the six integral step vectors whose
sum is divisible by \(m\) in each coordinate. Every coordinate of
that sum lies between \(-3\) and \(3\). It is therefore zero
integrally. Once the first step is chosen, there are exactly two
choices of a second step whose sum is again a step; the third is then
the negative of that sum. These give exactly the two displayed faces
on the first edge, proving the graph-triangle assertion.

The matrices
\[
 A=\begin{pmatrix}1&-1\\1&0\end{pmatrix},\qquad
 J=\begin{pmatrix}0&1\\1&0\end{pmatrix}
\]
permute the six directions and obey \(A^6=J^2=1\) and
\(JAJ=A^{-1}\). Their images have orders \(6\) and \(2\)
over these rings, and \(J\notin\langle A\rangle\), since its
determinant is \(-1\ne1\). Thus they give \(D_6\) of order
\(12\). Rotations act regularly on the six neighbors of zero,
and a reflection through an incident edge exchanges its two faces.
Together with translations they act regularly on flags. The flag-fixing
propagation argument already proved bounds the full group by the number
of flags \(12m^2\), so this is the full group. Determinants show its
orientation subgroup is \(W\rtimes\langle A\rangle\).

An arbitrary permutation \(c\) commuting with all translations obeys
\(c(v)=v+c(0)\). Commutation with \(A\) forces
\((A-I)c(0)=0\). Since \(\det(A-I)=1\), it follows that
\(c(0)=0\) and \(c=1\). This proves both centralizer assertions.

For the modular action use \(x_0(v)=e_1-v\) and
\(r_0(v)=A^5v\). The earlier affine identities prove
\(x_0^2=(x_0r_0)^3=1\). The rotation \(A\) is a power of
\(r_0\), and \(x_0A^3\) is translation by \(e_1\). Its
rotation conjugates include translation by \(Ae_1=(1,1)^t\),
so all translations occur. The image is the full group of order
\(6m^2\), and \(r_0\) has order \(6\). Congruence would make
it a quotient of \(Q_6\), whose order by the Chinese remainder
calculation is \(6\cdot24/2=72\). This contradicts
\(6m^2>72\). Finally
\((\mathbb Z/6)^\times/\{\pm1\}=1\), agreeing with its one-member
homothety family.

For the pinned subgroups take
\(U_0=\langle A\rangle\), \(T_H=1\), and
\(N_H=\langle x_0\rangle\). The group \(U_0\) stabilizes
zero, and \(x_0U_0x_0^{-1}\) stabilizes \(e_1\). Their
intersection fixes the directed edge \((0,e_1)\), so it is
trivial by regularity on directed edges. The group \(T_H\)
normalizes \(U_0\) and meets it trivially; it has index \(2\)
in \(N_H\), whose sole nonidentity element is an involution.
Thus all four conditions \((163\mathrm a)\)--\((163\mathrm d)\)
hold with exactly the subgroup data in the indicated torus action. The general intersection
argument above then gives \(T_HU_0\cap N_H=T_H\).
\end{proof}

\Needspace{6\baselineskip}
\begin{example}[A torus with three vertices in each part]\label{ex:tri-torus-three}
For \(m=3\) the six steps still give six distinct neighbors, in
the same cyclic order. The diagonal subdivision therefore still
descends to a triangulated torus. Put
\[
 L=\{0,(1,2),(2,1)\}\subset W=(\mathbb Z/3)^2 .
\]
The six steps are precisely \(W\setminus L\). Thus the graph is
\(K_{3,3,3}\) on the three cosets of \(L\). There are \(27\) edges
and \(3^3=27\) graph triangles, one vertex from each coset.
Only \(2\cdot9=18\) of these triangles are faces. For instance,
the circuit \(0,e_1,2e_1,0\) lifts to a path of displacement
\(3e_1\) in the plane. It cannot bound a face.

Now \(N(p)=W\setminus(p+L)\) is constant on each coset. The
\emph{order} of the neighbors around \(p\), even up to reversal,
is not. Each edge between the other two parts belongs to two of
the three links and is absent from the third. In particular the
three links are pairwise distinct, since each omits three edges.
\end{example}

\subsection{The other projection goes to the torus}
\label{tri:sec-torus-projection}

The two coordinates of \(\Omega_m\) lead to different coverings.
Forgetting the translation gives an unramified cover of a
level-twelve map. Forgetting the sign column keeps all the
vertices of a torus, but halves the valence. At \(m=3\) the
choice of faces on that torus matters.

\begin{theorem}[The torus projection]\label{tri:thm-torus-projection}
Let \(m\ge3\), \(b_m=\gcd(m,2)\gcd(m,6)\), and let \(T_m\)
be the diagonally triangulated torus above, including the
specified eighteen faces at three. For each of the two
triangulations of Theorem~\ref{tri:thm-all-moduli}, the map
\[
           \Omega_m\longrightarrow T_m,\qquad
                   (u,[v])\longmapsto u
\]
gives a regular branched covering of degree \(96/b_m\).
It has ramification index two at every vertex and is unramified
elsewhere. The full deck group is
\[
       \Gamma'(m)\big/\bigl(\Gamma'(m)\cap\Gamma(12)\bigr).
\]
The smallest congruence subgroup of \(\Gamma\) containing
\(\Gamma'(m)\) is \(\Gamma'(m)\Gamma(6)\), of index \(6b_m\)
in \(\Gamma\).
\end{theorem}
\sourcecredit{Compare the parallel product in \citet[Definition~3.1,
p.~7]{Stanier2022} and the two quotient groups in
\citet[Propositions~3.1--3.3, pp.~4--5]{ivCunninghamMix}.
The multiplication subgroups and their geometric level occur in
\citet[arXiv v2, \S3.2.2, p.~11]{BabeiFioriFranc2023}.
Here the lattice image gives the common quotient and hence the
degree to the torus.}

\begin{proof}\label{tri:thm-torus-projection:proof}
The first coordinate sees the quotient
\(B_m=V_m\rtimes\langle A\rangle\) of order \(6m^2\).
Indeed \(A\) still has order six at three, and the translations
in the proof of Theorem~\ref{thm:tri-torus} work there too.
By the integral affine description its kernel in \(\Gamma\)
is exactly \(\Gamma'(m)\). Projection onto the torus is thus
equivariant and onto.

At \(s\) the neighbors in the two graphs are respectively
\(n_j\) and \(\lambda n_j\). Both project to \(A^{5j}e_1\).
Number these six directions by \(j\bmod6\). The first link
has step one. The second has step five, since \(\lambda f\)
fixes \(s\) and takes \(n_j\) to \(\lambda n_{5j}\).
These steps reduce to one and minus one. Thus in either case
the twelve-cycle covers the specified six-cycle twice.

\begin{center}
\begin{tikzpicture}[font=\small]
\foreach \x/\n/\radius in {0/12/1.26,6/6/1.08}{
  \begin{scope}[xshift=\x cm]
  \pgfmathtruncatemacro{\last}{\n-1}
  \foreach \j in {0,...,\last}{
    \coordinate (P\j) at ({90-360*\j/\n}:\radius);
    \node at ({90-360*\j/\n}:{\radius+.34}) {\(\j\)};
  }
  \foreach \j in {0,...,\last}{
    \pgfmathtruncatemacro{\k}{mod(\j+1,\n)}
    \draw[gray] (P\j)--(P\k);
    \fill (P\j) circle (1.35pt);
  }
  \draw[blue!70!black,very thick,->] (P0)--(P1);
  \ifnum\n=12
    \draw[blue!70!black,very thick,->] (P6)--(P7);
  \fi
  \end{scope}
}
\draw[->] (2.03,0)--(4.15,0) node[midway,above] {\(j\bmod6\)};
\end{tikzpicture}\par
\small\parbox{.86\linewidth}{The first link projection. The two
marked arcs have the same image. On the second link, number
the vertices in traversal order starting at \(\lambda n_0\).
The projection then reads \(j\mapsto5j\bmod6\).}
\end{center}

In particular the image triangles at three are faces of
\(T_3\). Equivariance transports the link calculation to
every vertex. Extending linearly over each face gives a local
homeomorphism on face interiors and across edges, since the
two faces on each edge map to the two distinct incident faces.
A vertex neighborhood is the cone on its link. This proves
the branching assertion. There are \(48D_m/m^2=48/b_m\)
points over each vertex, each counted twice for the degree.

The displayed deck group acts over the torus by the kernel
calculation in Theorem~\ref{tri:thm-all-moduli}. Its order is
\(576D_m/(6m^2)=96/b_m\). Off the vertices the covering is
connected, and a deck transformation is determined by the image
of a single point there. Hence the group is the full deck group
and acts transitively on each ordinary fiber.

To see the common quotient, let \(J_m\) be the quotient of
\(\Gamma\) by \(\Gamma'(m)\Gamma(12)\). With the given
generators the two projections give
\[
     \Gamma/\bigl(\Gamma'(m)\cap\Gamma(12)\bigr)
           \ \simeq\ B_m\times_{J_m} Q .
\]
Indeed two representatives agreeing in \(J_m\) differ by a
product of elements of the two kernels and can therefore be
adjusted to a common representative. Since
\(\Gamma''\subseteq\Gamma'(m)\), the identity
\(\Gamma''\Gamma(12)=\Gamma(6)\) replaces the denominator of
\(J_m\) by \(\Gamma'(m)\Gamma(6)\). Its index inside
\(\Gamma'\) is the index of \(m\mathbb Z^2+\Lambda\)
in \(\mathbb Z^2\), namely \(b_m\) by the two Smith factors.

Finally every congruence overgroup of \(\Gamma'(m)\) has
geometric level dividing six. Indeed all conjugates of \(U^6\)
already lie in \(\Gamma''\). Thus every such overgroup contains
\(\Gamma(6)\) by \citet[Theorem~2.3, p.~1352]{Hsu1996}.
The product itself is congruence, proving minimality.
\end{proof}

For instance the genus-\(73\) surface at three has degree three
over the level-twelve base and degree \(32\) over the torus.
Over each of the nine torus vertices it has sixteen vertices.
The \(144\) simple ramification points account for
\(2\cdot73-2=144\). At five the two degrees are \(25\) and
\(96\). The program \path{verify_level_twelve_orbits.py}
checks both face projections, the local degrees and the orders
of the kernels by tracing matrix representatives.

\subsection{Which triangles can be faces?}\label{tri:sec-faces}
Keep the labels on the vertices. A face on three given labels can
disappear under a graph symmetry, even when the surface is determined
up to isomorphism. The distinction occurs already among the smallest
triangulations of the torus.

\begin{proposition}[Three graphs of valence six]\label{tri:torus-faces}
The last column counts sets of faces making the given graph a
simplicial torus. Orientations are forgotten. Within each row all
the triangulations are isomorphic.
\[
\begin{array}{c|rr|rr|r}
 \text{graph}&\text{triangles}&\text{faces}&
 |\operatorname{Aut}(\text{graph})|&|\operatorname{Aut}(\text{surface})|&
 \text{face sets}\\ \hline
 K_7&35&14&5040&42&120\\
 K_{2,2,2,2}&32&16&384&32&12\\
 K_{3,3,3}&27&18&1296&108&12
\end{array}
\]
Here surface automorphisms are simplicial.
\end{proposition}

\sourcecredit{These are the three exceptions to faithfulness in
\citet[pp.~161--162, Theorems~1.1--1.2 and Theorem~4.3]{ivNegami}.
The first two models below are \(T_{k,1,2}\) in
\citet[Example~1, p.~4]{ivDU}. For the labeled count in the second
row see \citet[p.~8, (4)]{ivLM}.}

\begin{proof}\label{tri:torus-faces:proof}
For \(k=7,8\) take the following faces, with indices modulo \(k\):
\begin{equation}\label{tri:eq-cyclic-tori}
 A_i=\{i,i+1,i+3\},\qquad B_i=\{i,i+2,i+3\}.
\end{equation}
Indeed, project the diagonal grid by \((x,y)\mapsto x+2y\bmod k\).
The periods are generated by \((k,0),(-2,1)\). The six directions
have distinct images, and the link of \(0\) is the cycle
\[
 (1,3,2,-1,-3,-2).
\]
Thus no two incident edges or triangles coalesce in the lattice
quotient. The graph is complete for \(k=7\). For \(k=8\) precisely
the pairs \(\{i,i+4\}\) are missing.

All three graphs are 6-connected. Removing fewer than six vertices
leaves at least two parts of the complete multipartite graph occupied.
Negami's uniqueness theorem gives a homeomorphism of the torus
carrying one embedding to the other up to a graph automorphism.
The complementary disks must go to complementary disks, so the two
face sets lie in the same graph orbit. The stabilizer is the
simplicial automorphism group. In the first two rows translations
are transitive, and the stabilizer of \(0\) acts faithfully on its
link. In the eight-vertex case the one remaining vertex \(4\) is
forced.

For seven vertices, multiplication by \(3\) rotates the link by one
step. It takes \(A_0,B_0\) to \(B_0,A_6\), respectively, and
conjugates translations to translations. The reflection fixing \(1\)
and \(6\) would send the face \(126\) to \(146\), which is absent.
Here a string denotes its set of digits. With all rotations available,
excluding one reflection excludes them all. This gives
\(7\cdot6=42\) automorphisms.

For eight vertices the pair \(\{2,6\}\) is the only nonedge of the
graph joining opposite positions of the link. Its setwise stabilizer
in the dihedral group of the link has order four. All four units
modulo eight act. Indeed, negation exchanges the two face families,
and multiplication by \(3\) takes \(A_0,B_0\) to \(A_0,B_6\).
This gives \(8\cdot4=32\) automorphisms. The graph itself allows
every permutation of its four parts and independent interchanges
within them, hence \(4!\,2^4=384\) permutations.

For the last row there is also a direct count. For each pair
\((x,y)\) in the first two parts write down the unique vertex
\(z\) in the third for which \(xyz\) is \emph{omitted}. Every edge
is on two faces, so each symbol occurs once in each row and column.
The first row has \(3!\) choices. The second must be one of its
two cyclic shifts and the third is forced. All twelve Latin squares
are related by permuting symbols and rows. Since
Example~\ref{ex:tri-torus-three} supplies one torus, all twelve
give tori. The graph group has order \(3!\,(3!)^3\), giving
\(1296/12=108\) simplicial automorphisms.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \x/\v/\seq in {0/0/{1,3,2,7,5,6},5/4/{5,7,6,3,1,2}}{
  \begin{scope}[xshift=\x cm]
  \foreach \lab [count=\i from 0] in \seq {
    \node[inner sep=2pt] (v\i) at ({90-60*\i}:1.12) {\(\lab\)};
  }
  \foreach \i/\j in {0/1,1/2,2/3,3/4,4/5,5/0}{\draw (v\i)--(v\j);}
  \draw[line width=1.5pt] (v1)--(v2);
  \node at (0,0) {\(\operatorname{lk}(\v)\)};
  \end{scope}
}
\end{tikzpicture}
\par\small
The links of \(0\) and \(4\) in \eqref{tri:eq-cyclic-tori} for \(k=8\).
The edge \(23\) occurs only on the left and \(67\) only on the right.
\end{center}

In particular \(N(0)=N(4)\), yet \(023\) is a face and \(423\)
is missing. Lemma~\ref{bt:lem-double-cone} gives the extra hypothesis
under which equality of neighbor sets forces a double cone.
The seven-vertex torus plays a different role in
Proposition~\ref{c76:prop-lower-spheres-not-sufficient}. There it
occurs as the entire link of a singular point.

\subsection{Two faces at every edge can leave a singular vertex}
\label{tri:sec-split}

On \(K_{2,2,2,2}\), what if we ask only that each edge lie in two
faces? Such a collection of triangles gives a two-dimensional
\emph{weak pseudomanifold}. The link at a vertex is a simple
2-regular graph on six neighbors. It is either a hexagon or two
disjoint triangles. Call the latter vertex \emph{singular}.

\begin{proposition}[The disconnected links]\label{tri:prop-split}
There are \(64\) labeled face sets with at least one singular vertex.
In \(16\) of them one vertex in each part is singular. Separating
the links gives two spheres. In the other \(48\) the two vertices
of a single part are singular. Separating their links gives one
sphere.
\end{proposition}
\sourcecredit{Datta and Nilakantan classify the eight-vertex
complexes up to isomorphism
\citep[Theorems~1.1--1.2, p.~259, \S2, pp.~261, 266--267,
and \S6, p.~278]{ivDN}. Their degree-six examples are \(T_2\)
for the torus, \(Q_{15}\) for the two spheres joined at four points,
and \(P_{36}\) for the sphere with two pairs of points identified.
We count on fixed labels by completing one link. For the corresponding
separation of flags see Proposition~\ref{ivp:split}.}

\begin{proof}\label{tri:prop-split:proof}
Fix a singular vertex \(x\) and its partner \(x'\) in the same part.
Label each of the other three parts \(Y,Z,W\) by \(0,1\), so that
the two triangles in the link of \(x\) are the triples \(000,111\).
We use a triple of bits for three vertices in the order \(Y,Z,W\).

There are \(24\cdot2/3=16\) faces. Six contain \(x\) and six
contain \(x'\). Write \(R\) for the remaining four triples.
In each column of \(R\) both bits occur twice. Indeed, every vertex
of \(Y,Z,W\) lies on six faces, two through \(x\) and two through
\(x'\). A specified pair of equal bits in two specified positions
occurs at most once in \(R\), since the corresponding edge already
occurs with \(x\). The link of \(x'\) is forced by the missing edge
incidences.

\paragraph{A constant triple occurs.}
If \(000\) occurs, no other triple can have two zeros. Balance
forces the other three triples to have one zero apiece. Thus \(R\)
consists of the four triples of even sum. Interchanging all bits
handles \(111\). Give \(x,x'\) the bits \(0,1\), respectively.
The link of \(x'\) must use exactly the pairs with different bits,
so the faces are precisely the graph triangles of even sum.

Conversely, choose the zero vertex in each part independently
and take this parity rule. For any edge the bit at the third vertex
is forced, and either remaining part can supply it. At a zero vertex
the two triangles in the link are monochromatic. At a one vertex
the unlike pairs form a hexagon. The singular vertices therefore
recover all four choices, giving \(2^4=16\) systems. The triangles
on the four zeros form a tetrahedral boundary. The others form
another sphere. Start with the tetrahedral boundary on the four ones
and subdivide each face by joining its vertices to the zero from the
missing part. The two spheres meet just at their four zero vertices.

\paragraph{Neither constant triple occurs.}
Among the other six triples the two omitted ones must be complementary
by balance. After permuting parts we may take these to be \(001,110\).
Thus \(R\) consists of all triples with \(Y\) and \(Z\) different.
It uses each unlike \(YZ\) pair twice, and each \(YW\) or \(ZW\)
pair once. The link of \(x'\) therefore uses equal \(YZ\) pairs and
unlike \(YW,ZW\) pairs. Its two components are the triangles
\(001,110\).

Splitting both \(x\) and \(x'\) replaces each triangle of their
links by the boundary of a separate cone. Suppress the four cone
centers for a moment, filling each boundary by its triangle.
Together with \(R\) these give all eight triples of \(Y,Z,W\),
the octahedral sphere. Subdivision of the four faces recovers the
separated surface. In particular every other link is connected.

There are four choices for the singular part. Fix in advance which
of its two labels to call \(x\). Its link is a complementary pair
of triples, with \(8/2=4\) choices. The link of \(x'\) is any
different complementary pair, giving three choices. Each is realized
by the octahedral construction just described, for a total of
\(4\cdot4\cdot3=48\).
\end{proof}

All these examples have the same counts \((8,24,16)\) and hence
the same Euler characteristic as the torus. If every link is
connected, Lemma~4.6 of \citet[p.~272]{ivDN} gives \(T_2\):
there are eight vertices, Euler characteristic zero and no vertex
of degree seven. Thus the \(12\) tori and the \(64\) singular
systems exhaust all \(76\) choices. Separating a split link
adds one vertex without changing the edges or faces. The Euler
characteristic rises to four or two, respectively.

The computations in \texttt{verify\_torus\_faces.py} enumerate
possible pairs of faces over each edge and test the links.
Independently, \texttt{verify\_surface\_links.py} follows the three
flag switches. The two components of a \(Q_{15}\) have four and
twelve faces, while all sixteen faces of a \(P_{36}\) remain
connected through edges.

\section{The additive group reconstructed from primitive vectors}
\label{sec:tri-envelope}

\Needspace{6\baselineskip}
\begin{theorem}[The primitive-vector presentation]\label{thm:tri-envelope}
For \(R=\mathbb Z\) or \(R=\mathbb Z/n\), \(n\geq2\), let
\(\mathcal U_R\) be the abelian group with generators \([v]\)
for all unimodular columns \(v\in R^2\), and relations
\[
 [-v]=-[v],\qquad [v+w]=[v]+[w]
 \quad\text{when }\det(v,w)\in R^\times.
\]
Then the map \([v]\mapsto v\) is an isomorphism
\(\mathcal U_R\cong(R^2,+)\). This is the exact additive
presentation asked for in Grothendieck, cote \(79\), scan \(83\),
\((23)\)--\((24)\), at these coefficient rings.

\end{theorem}

\sourcecredit{The Lean proof includes the endpoint
\(n=1\) \citep[\texttt{Envelope}, \texttt{exact\_int} and
\texttt{exact\_zmod}]{HuaLean110}. In the zero ring there is one
unimodular column \(0\) and its determinant with itself is the
unit \(0=1\). Hence \([0]=[0]+[0]\), which kills the only
generator. The convention \(\mathbb Z/0=\mathbb Z\) gives the
first case of the theorem.}
\begin{proof}\label{thm:tri-envelope:proof}
For the integral proof, induct on \(|a|+|b|\) to obtain
\[
 [(a,b)^t]=a[e_1]+b[e_2]
 \quad\text{for every }\gcd(a,b)=1.
\]
A zero coordinate leaves a signed standard basis vector. For positive
coordinates, the case \(a=1\) uses
\((1,b)=(1,b-1)+(0,1)\). For \(a>1\), choose
\(1\leq c<a\) with \(bc\equiv-1\pmod a\), and put
\(d=(bc+1)/a\). The bounds \(1\leq d\leq b\) follow
from \(b+1\leq bc+1\leq b(a-1)+1\leq ab\).
Now
\[
 (a,b)=(c,d)+(a-c,b-d),\qquad
 \det\bigl((c,d),(a-c,b-d)\bigr)=bc-ad=-1.
\]
Both summands are primitive, nonzero, and of smaller absolute-coordinate
sum. The relation and induction prove the formula. When one or both
original coordinates are negative, change the corresponding coordinate
sign in both summands of the positive decomposition. The determinant
remains a unit, the sums remain smaller, and the same induction applies.
Thus \([e_1],[e_2]\) generate \(\mathcal U_{\mathbb Z}\).
Their images are an integral basis, so they satisfy no nonzero relation.

For \(R=\mathbb Z/n\), every unimodular column has a primitive
integral lift. Choose representatives \(a,b\), with a nonzero
integer \(B\equiv b\pmod n\). For each prime \(q\mid B\)
with \(q\nmid n\), choose a residue \(t\pmod q\) avoiding
the single solution of \(a+nt=0\pmod q\). The Chinese remainder
theorem realizes all these choices at once. For a prime dividing both
\(B\) and \(n\), unimodularity already gives \(q\nmid a\).
Consequently \(A=a+nt\) is relatively prime to \(B\), and
\((A,B)\) is a primitive lift.

Reduction therefore induces a surjection
\(\mathcal U_{\mathbb Z}\twoheadrightarrow\mathcal U_R\).
Integral determinant-unit relations reduce to permitted relations.
The pairs \((1,n)\), \((1,0)\) have the same reduction, and the
integral formula makes \(n[e_2]=0\) in \(\mathcal U_R\).
The pairs \((n,1)\), \((0,1)\) likewise give \(n[e_1]=0\).
There is a surjection \((\mathbb Z/n)^2\to\mathcal U_R\) on
the two standard symbols. Its composite with the canonical map to
\(R^2\) is the identity, so it is injective as well and the two
maps are inverse. This includes \(n=2\): the proof uses actual
primitive vectors and the given sign relation, and does not require a
free action of negation.
\end{proof}

In fact one can retain just the basis additions of a single
determinant type. Corollary~\ref{bt:cor-one-type} proves this
using the moves between ordered triangles. The same argument
recognizes the signed models and explains which information is
lost on taking the quotient by sign.

\section{Displaced stars and graph distance}
\label{sec:tri-distance}

\Needspace{6\baselineskip}
\begin{definition}[Compatible endpoint twists]\label{def:tri-twist}
Let \(K=(S,E,F)\) be a connected closed simplicial surface of
constant finite valence \(n\geq3\), with faces exactly all graph
triangles. Let \(G\leq\operatorname{Aut}(K)\) be transitive on
directed edges. A permutation \(\eta\) centralizing \(G\) is
considered here with the explicit compatibility relation
\[
 E(p,q)\Longleftrightarrow E(\eta p,\eta^{-1}q).
 \tag{H1}
\]
Its endpoint twist is
\(E_\eta(p,q)\Longleftrightarrow E(p,\eta^{-1}q)\).
It is a strict homothety when \((S,E_\eta)\) is isomorphic to
\((S,E)\). The same formulas define compatible endpoint twists and
strict homotheties for every graph \((S,E)\), a subgroup of its
automorphism group transitive on directed edges, and a centralizing
permutation satisfying H1. The surface assumptions above are the
assumptions used in the theorem below.
\end{definition}

\noindent\phantomsection\label{tri:condition17}%
Grothendieck asks in the margin of (17) whether H1 holds
automatically \citep[scan~184, archive sheet~183]{GrothCote79}.
There is a useful test. Write $N_E(t)$ for the neighbors of $t$.
Substituting $\eta^{-1}s$ for $s$ in H1 gives his formula~(18),
\[
 \eta N_E(t)=N_E(\eta^{-1}t).
\]
The inverse on the right is essential. To check H1 it suffices to
test one directed edge $(s,t)$ for adjacency of $\eta s$ and
$\eta^{-1}t$. Transitivity and commutation then give the forward
implication on every edge. For the converse, start with the edge
$(\eta^{-1}t,\eta s)$ in this order. The forward implication gives
$(t,s)$, as observed in \citet[Q2 and R3]{IVStar79}.
This reduces the work to one edge. Whether that edge passes the
test is a separate question. The theorem below assumes H1.

\Needspace{6\baselineskip}
\begin{theorem}[The displaced-star criterion]\label{thm:tri-displaced-star}
For the data of Definition~\ref{def:tri-twist}, the twist is a simple undirected graph. The following three conditions
are equivalent: every twisted edge lies in some old open neighbor set;
the twisted graph has a triangle; and
\(d_E(p,\eta^{-1}p)\leq3\) at one, hence every, vertex.
The displacement is \(0\) exactly for the identity; its value
\(2\) occurs exactly for octahedral antipodism; every other case
satisfying the three conditions has displacement \(3\).
In particular every strict homothety satisfies the three conditions.

\end{theorem}

\sourcecredit{The distance exclusions and the octahedral exception are
Grothendieck's statements in cote~79, scans~187--188 and manuscript page~275
(scan~276), proved in
\citep[Theorems~59.2(1) and~59.3--59.5, pp.~301--304]{Hua2026}.
The equivalence with triangle coverage is the manuscript's
scans~187--189, equations~(26)--(32); the proof below gives all three
conditions with the endpoint convention of Definition~\ref{def:tri-twist}.
For the equivalence of the last two conditions in connected
coset graphs with polygonal stars of a common order at least
three and an equivariant permutation satisfying H1, see
\citep[\texttt{Distance}, \texttt{twist\_triangle\_iff}]{HuaLean110}.}
\begin{proof}\label{thm:tri-displaced-star:proof}
The coset convention in that proof has the following explicit
identification. Choose a directed edge \((p_0,q_0)\), put
\(U_0=G_{p_0}\), and choose \(\sigma\in G\) sending
\((p_0,q_0)\) to \((q_0,p_0)\). Then \(\sigma^2\in U_0\), and
\[
 G/U_0\longrightarrow S,\qquad gU_0\longmapsto gp_0
\]
is a bijection taking every coset arc \((gU_0,g\sigma U_0)\)
to \((gp_0,gq_0)\). Transitivity on directed edges makes these
exactly the edges used here. On each open star the induced graph
is the simplicial link, because all graph triangles are faces.
These maps identify the graph and local-circle data used in the
double-cone argument.

Write \(A(p)=N_E(p)\)
and \(B=E_\eta\). Applying H1 to \((\eta^{-1}p,q)\) gives
\[
\begin{gathered}
 B(p,q)=E(\eta^{-1}p,q)=B(q,p),\\
 N_B(p)=\eta A(p)=A(\eta^{-1}p),\qquad N_B(\eta p)=A(p).
\end{gathered}
\]
The group \(G_p\) is transitive on the \(n\) neighbors of
\(p\) and fixes \(\eta^{\pm1}p\). Hence neither
\(\eta p\) nor \(\eta^{-1}p\) can be adjacent to \(p\),
for then the full neighbor set would be a singleton. This proves
the absence of loops in \(B\). The bijection
\((p,q)\mapsto(p,\eta q)\) on directed edges commutes with
\(G\), so \(G\) is also transitive on directed \(B\)-edges.

A \(B\)-edge \(\{u,v\}\) in \(A(p)\) completes a
\(B\)-triangle with \(\eta p\), by the last neighbor identity.
Conversely the edge opposite a vertex \(w\) of a \(B\)-triangle
lies in \(N_B(w)=A(\eta^{-1}w)\). Transitivity then gives the
old-star containment for every \(B\)-edge. Such an edge in
\(A(p)\) produces the old walk
\(\eta^{-1}v,u,p,v\), of length \(3\).
The displacement is constant because \(\eta\) commutes with
the vertex-transitive group.

Conversely, an old length-three walk
\(p,q,t,\eta^{-1}p\) gives the \(B\)-edge \(\{p,t\}\)
inside \(A(q)\). The endpoints are distinct: \(p=t\)
would make \(p\) adjacent to \(\eta^{-1}p\), already excluded.
A displacement-zero pair has a length-three closed walk along any
incident face. A displacement-two path becomes a length-three walk
by replacing either edge with the other two edges of an incident
face. Thus every displacement at most \(3\) gives old-star
containment and hence the two equivalent graph conditions.

It remains to identify displacement \(2\). Let \(q\) be adjacent
to both \(p\) and \(\eta p\). H1 gives
\(\eta q\in A(p)\). Commutation with \(G_p\) and its
transitivity on \(A(p)\) give \(\eta A(p)\subseteq A(p)\);
finiteness makes this equality. Transport gives the equality at every
vertex. Hence \(B=E\), and \(p\) and \(\eta p\) are
distinct nonadjacent vertices with the same neighbor set.
Since all graph triangles are faces, the induced graph on each
neighbor set is its link. The double-cone argument in
Lemma~\ref{bt:lem-double-cone} gives the octahedron by constant
valence. Its sole
distinct twin at each vertex is the antipode, forcing \(\eta\)
to be its antipodal involution. Conversely that involution has
displacement \(2\) and leaves the edge relation unchanged by
endpoint twist. Displacement \(0\) forces \(\eta=1\) by
centrality and transitivity. Displacement \(1\) was excluded.
The remaining value at most \(3\) is therefore \(3\).
Finally an isomorphism of the twisted graph with the old graph
transports a triangular face to a triangle, proving the strict clause.
\end{proof}

Grothendieck gives the star relation, triangle condition, and the
octahedral exception in cote \(79\), scans \(184\)--\(189\),
especially \((17)\), \((25)\)--\((32)\). The proof above
tracks exactly the face and link assumptions used there. The explicit
family constructed earlier has displacement \(3\) by its displayed
three-edge word in Corollary~\ref{cor:tri-displacement}.

\paragraph{The directed edges on scan~188.}\phantomsection\label{tri:par-twisted-arcs}
Of the two displays numbered (25) on scan~186, the first
places a representative in the normalizer of the direct
stabilizer. The second defines \(A_\lambda\). Strictness asks
for an isomorphism to \((S,A_0)\). The directed edges in the
transitivity argument on scan~188 are those of \(A_\lambda\).
Indeed \((s,t)\mapsto(s,\lambda t)\) transports the original
orbit since \(\lambda\) commutes with the action. In (30) the
two clauses carry a transposition mark. The common-neighbor
test in (31) addresses clause a), coverage by triangles.
Clause b) asks for a polygon on each star. For the use of
this extra condition see \S\ref{tri:sec-edge-test}.

\section{A fully marked surface of genus fourteen}
\label{sec:tri-genus14}

\Needspace{6\baselineskip}
\begin{proposition}[The marked genus-fourteen surface]\label{prop:tri-genus14}
All matrices in this section are over \(\mathbb F_{13}\), and
projective equalities identify simultaneous signs. Set
\[
 x=\begin{pmatrix}0&1\\12&0\end{pmatrix},\quad
 y=\begin{pmatrix}1&4\\9&11\end{pmatrix},\quad
 z=\begin{pmatrix}4&11\\12&4\end{pmatrix},\quad
 a=\begin{pmatrix}1&2\\12&12\end{pmatrix}.
\]
In \(G=\operatorname{PSL}_2(\mathbb F_{13})\), take
\(C=\langle z\rangle\), the vertex set \(G/C\), edges
\(\{gC,gxC\}\), faces \(\{gC,gyC,gy^2C\}\), and
\(\eta(gC)=gaC\). These data give an orientable regular
closed simplicial surface with counts
\[
 (|S|,|E|,|F|)=(156,546,364),\qquad g=14.
\]
Every link is a seven-cycle and every graph triangle is a face.
The full group is \(G\times\langle\eta\rangle\); \(\eta\)
commutes with it, satisfies H1, reverses orientation, and has
displacement \(7\). Its twisted graph has no triangles.

\end{proposition}

\sourcecredit{The marked matrices and distance correction originate
in \citet[Proposition~8.4 and Table~1, pp.~18--20]{Triangulated2026}.
The three genus-fourteen maps in
\citet[Table~1 and \S\S5.15--5.19]{BokowskiKevin2025} have
\(156\) vertices, \(546\) edges and \(364\) triangular faces.
The construction here specifies its vertices as cosets and its
adjacency by the displayed matrices. The distance certificate is
proved for precisely that marking. For a second certificate,
using the orbit of \(X^2-2Y^2\) and a distance on its \(156\)
forms, see \citep[\texttt{PSL13}, \texttt{card\_vertices} and
\texttt{dist\_distribution}]{HuaLean110}. The construction is also used after Proposition~\ref{tri:prop-gh}.}
\begin{proof}\label{prop:tri-genus14:proof} Direct multiplication
gives \(x^2=a^2=-I\), \(y^3=I\), and
\[
 xy=\begin{pmatrix}9&11\\12&9\end{pmatrix},\qquad
 (xy)^{-1}=\begin{pmatrix}9&2\\1&9\end{pmatrix}=-z.
\]
Thus \(z=(xy)^{-1}\) in the projective group. We keep the
lift \(z\) of order seven. The sign appears explicitly in the Lean check \citep[\texttt{PSL13}, \texttt{w\_eq\_inv\_xy}
and \texttt{w\_eq\_neg\_z}]{HuaLean110}. That check uses the full preimage \(\langle -z\rangle\) of \(C\) in
\(\operatorname{SL}_2(\mathbb F_{13})\).
The characteristic equation \(z^2-8z+I=0\) yields
\(z^j=\alpha_jz+\beta_jI\), with coefficient pairs
\[
 (0,1),(1,0),(8,12),(11,5),(2,2),(5,11),(12,8),(0,1)
 \quad(0\leq j\leq7).
\]
Thus \(z\) has exact order \(7\). To prove generation, put
\[
 c=xzx^{-1}z^{-1}=\begin{pmatrix}4&12\\12&7\end{pmatrix},\quad
 u=-c,\quad M=\begin{pmatrix}1&7\\5&6\end{pmatrix}.
\]
Here \(\det M=10\ne0\), and multiplication gives
\[
 M^{-1}uM=\begin{pmatrix}1&10\\0&1\end{pmatrix},\qquad
 M^{-1}zuz^{-1}M=\begin{pmatrix}1&0\\3&1\end{pmatrix}.
\]
Their powers supply every upper and lower elementary matrix because
\(10\) and \(3\) are nonzero in the prime field. Row elimination
then generates \(\operatorname{SL}_2(\mathbb F_{13})\). The
matrix group generated by \(x,z\) contains \(-I=x^2\), hence
contains \(u\) as well. This proves generation by \(x,z\),
and thus by \(x,y\).

The group order is \(13(13^2-1)/2=1092\). The intersection
\(C\cap xCx^{-1}\) is trivial: otherwise the prime-order groups
would coincide, \(x\) would normalize \(C\), and their generated
group would have order at most \(14\), contradicting generation.
Hence there are \(156\) vertices and \(546\) edges, and
\(G\) acts regularly on directed edges. At the root the seven
neighbors are \(z^jxC\). The seven-power list gives
\[
 xz^jx\in CxC\Longleftrightarrow j\in\{1,6\}.
\]
Thus the link is exactly the cycle of consecutive exponents.
The relation \(y=xz^{-1}\), with \(y^3=1\), gives the
root face \(\{C,xC,zxC\}\); its translates are exactly
the triangles read from these links. Their orientations transported
from \((C,yC,y^2C)\) agree across edges: \(x\) exchanges the
endpoints of the root edge and its two incident faces, while the
face stabilizer cycles its vertices. This proves an orientable
closed simplicial surface, with \(1092/3=364\) faces and genus
\(1-(156-546+364)/2=14\).

The identities \(aza=z^{-1}\) and \(axa=z^5xz^2\) in
\(G\) show that \(a\) normalizes \(C\) and preserves
\(CxC\). Right multiplication by \(a\) is therefore a
well-defined involutive graph automorphism commuting with left
\(G\). It has no fixed coset, since such a coset would give
\(a\in C\), impossible from their orders. It preserves graph
triangles, so it is a surface automorphism. As an involutive graph
automorphism it satisfies H1.

The following certificate specifies every distance. Each row represents
the orbit \(\{z^kg_iC:0\leq k<7\}\). The first and last
orbits have size \(1\), and every other orbit has size \(7\).
The last column is the sorted multiset of orbit indices of the seven
neighbors \(g_i z^jxC\). All coset comparisons use exactly
\[
 gC=hC\Longleftrightarrow h^{-1}g=\pm z^k
 \quad\text{for one }0\leq k<7.
\]
The program \texttt{verify\_orientation\_examples.py} generates the full
determinant-one matrix set modulo sign, independently generates
\(\langle x,z\rangle\), and checks their equality, every coset,
every edge, every face, every link, and every entry of this table.
Thus the table is a finite arithmetic certificate with a complete
membership rule.

\begin{center}\small
\begin{tabular}{rcrl}
\(i\)&\(g_i\) as \((b,c;d,e)\)&level&neighbor orbit indices\\
\hline
1&\((1,0;0,1)\)&0&\(2,2,2,2,2,2,2\)\\
2&\((0,1;12,0)\)&1&\(1,2,2,3,3,4,5\)\\
3&\((0,1;12,3)\)&2&\(2,2,4,5,6,8,10\)\\
4&\((0,3;4,1)\)&2&\(2,3,5,9,10,11,12\)\\
5&\((0,3;4,12)\)&2&\(2,3,4,6,7,11,12\)\\
6&\((0,1;12,1)\)&3&\(3,5,7,8,14,16,18\)\\
7&\((0,1;12,4)\)&3&\(5,6,8,9,11,14,18\)\\
8&\((0,1;12,6)\)&3&\(3,6,7,9,10,13,14\)\\
9&\((0,1;12,9)\)&3&\(4,7,8,10,11,13,17\)\\
10&\((0,1;12,12)\)&3&\(3,4,8,9,13,16,17\)\\
11&\((0,3;4,0)\)&3&\(4,5,7,9,12,12,19\)\\
12&\((0,4;3,1)\)&3&\(4,5,11,11,15,19,19\)\\
13&\((0,1;12,2)\)&4&\(8,9,10,16,17,20,22\)\\
14&\((0,1;12,11)\)&4&\(6,7,8,16,18,21,22\)\\
15&\((0,2;6,0)\)&4&\(12,17,18,19,19,20,21\)\\
16&\((0,3;4,4)\)&4&\(6,10,13,14,17,18,22\)\\
17&\((0,3;4,6)\)&4&\(9,10,13,15,16,18,20\)\\
18&\((0,3;4,7)\)&4&\(6,7,14,15,16,17,21\)\\
19&\((0,4;3,5)\)&4&\(11,12,12,15,15,20,21\)\\
20&\((0,1;12,5)\)&5&\(13,15,17,19,21,22,23\)\\
21&\((0,1;12,8)\)&5&\(14,15,18,19,20,22,23\)\\
22&\((0,2;6,3)\)&5&\(13,14,16,20,21,23,23\)\\
23&\((0,5;5,0)\)&6&\(20,21,22,22,23,23,24\)\\
24&\((1,2;12,12)\)&7&\(23,23,23,23,23,23,23\)\\
\end{tabular}\end{center}

The orbits are pairwise disjoint and exhaust all vertices because
\(1+22\cdot7+1=156\). Every neighbor changes the listed level
by at most \(1\), and every positive-level row has a neighbor
at the preceding level. Consequently every vertex can descend to
the root in its listed number of steps, and no path reaches it in
fewer steps. The sphere sizes are therefore
\[
 1,7,21,49,49,21,7,1.
\]
The sole last vertex is \(aC=\eta(C)\). Commutation with the
transitive left action gives displacement \(7\) at every vertex.
Theorem~\ref{thm:tri-displaced-star} consequently gives no triangles in the endpoint twist; direct enumeration of the same cosets also gives triangle count zero.

Finally \(G\) has trivial center. A lift of a projectively central
element must commute with each elementary unipotent as a matrix:
conjugation preserves trace \(2\), which cannot equal trace
\(-2\) in characteristic \(13\). The common centralizer of
the two elementary unipotent subgroups consists of scalar matrices;
its determinant-one members are \(\pm I\). Since \(\eta\)
centralizes left \(G\) and is nonidentity, it is outside left
\(G\). Thus \(G\times\langle\eta\rangle\) has order
\(2184=6|F|\). It is faithful because the left action has core
contained in \(C\cap xCx^{-1}=1\), and the extra involution
is outside it. The flag bound shows that this is the full group
and that it is regular on flags. An orientation-preserving
automorphism fixing a directed edge fixes its incident face on
the left and is the identity by flag propagation. The orientation
subgroup therefore has order at most \(2|E|=1092\), already
attained by \(G\). Hence \(\eta\) reverses orientation and,
being central in this direct product, commutes with the full group.
\end{proof}

\paragraph{Which member of the triplet?}\label{tri:marked-triplet}
The extra relations in \citet[entries R14.1--R14.3]{ivConder101}
distinguish the three maps. The marking above gives R14.2.
Write \(L_h\) for left multiplication by \(h\) and set
\[
        R=L_y,\qquad S=L_z,\qquad T=L_{z^3 a}\eta .
\]
Indeed \(RS=L_x\) exchanges the ends of the base edge.
The reflection \(b=L_{z^2a}\eta\) fixes those ends by the
identities for \(aza,axa\). It commutes with \(L_x\) and inverts
\(S\), so \(T=Sb\) inverts \(S,R\) and is an involution.
These generators give the full group. The additional relator of
R14.2 is
\[
 S R^{-1} S^3 R S^{-3} R^{-1} S^2 R^{-1} S^3 R^{-1} S^2 R^{-1} S^2 .
\]
Substitution of \(y,z\) gives the identity modulo sign. The
additional relators of R14.1 and R14.3 both give the class of
\(\left(\begin{smallmatrix}5&7\\7&10\end{smallmatrix}\right)\),
as can also be checked by \texttt{verify\_orientation\_examples.py}.
The surjection from the presentation of R14.2 is an isomorphism
by its listed order \(2184\). This identifies the combinatorial
map. No choice of a spatial embedding enters the distance proof.

\section{The exact conventions used in the arithmetic comparison}
\label{sec:tri-conventions}

\Needspace{6\baselineskip}
\begin{remark}[The exact arithmetic conventions]\label{rem:tri-conventions}
The modular group in this proof is the determinant-one quotient
\(\operatorname{PSL}_2(\mathbb Z)\). Multiplication by a scalar
sign leaves the determinant unchanged, so the determinant map on
\(\{M\in\operatorname{GL}_2(\mathbb Z):\det M\in\{\pm1\}\}/\{\pm I\}\)
has kernel precisely this modular group and image \(\{\pm1\}\).
The matrix \(\operatorname{diag}(1,-1)\) realizes the other value.
This distinguishes the modular group used for the oriented
action in \citet[\S3, p.~41]{SingermanStrudwick2020} from the
group given there by allowing both determinants.

For the vertex index on p.~43 of that paper the requisite
object is the coset set of the stabilizer \(\Gamma_1(n)\)
of \([e_1]\). For \(n>2\) it contains \(U\), whereas
\[
 XUX^{-1}=\begin{pmatrix}1&0\\-1&1\end{pmatrix}
\]
does not reduce to a signed upper unipotent matrix. Thus
\(\Gamma_1(n)\) is not normal. Transitivity alone gives the
index. The normal subgroup used for reduction is
\(\Gamma(n)\). In particular their primitive-column calculation
of the star (Lemma~4 and Theorem~5, pp.~44--45) applies
unchanged. Removing its specified center gives our open
neighbor set.

In \citet[arXiv v2, \S\S3.2.1--2, p.~11]{BabeiFioriFranc2023}
the switch to the projective modular group changes the
principal index used in the proof of Proposition~3.9. The
value \(144=6\cdot24\) counts the special linear quotient.
In the projective convention the two global signs give index
\(72\). The divisibility in that proof now reads
\(6N^2\mid72\), hence \(N^2\mid12\). This still gives exactly
the possibilities \(N=1,2\), so their noncongruence conclusion
for \(N>2\) and their description of \(\Gamma'(N)\) both stand.
The same factor of two enters the computation of \(\Lambda\)
in Theorem~\ref{tri:thm-all-moduli}.
\end{remark}

\Needspace{6\baselineskip}
\begin{example}[The unit quotients and their threshold]\label{ex:tri-unit-quotients}
For \(n>2\), the order of \((\mathbb Z/n)^\times/\{\pm1\}\)
is \(\varphi(n)/2\). Its order is at least three exactly for
\(n\in\{7,9,11\}\) and for all \(n\geq13\). The values appearing
in cote~79, scans~142--143, are as follows; the quotient for \(n=2\)
is also trivial.
\begin{center}
\begin{tabular}{cl}
order&moduli\\\hline
\(1\)&\(3,4,6\)\\
\(2\)&\(5,8,10,12\)\\
\(3\)&\(7,9,14,18\)\\
\(4\)&\(15,16,20,30\)\\
\(5\)&\(11,22\)\\
\(6\)&\(13,26\)\\
\(8\)&\(17,34\)\\
\(9\)&\(19,38\)
\end{tabular}
\end{center}
For \(n=9,18\) the quotient is cyclic of order three; for
\(n=15,30\) it is cyclic of order four.
\end{example}
\begin{proof}\label{ex:tri-unit-quotients:proof}
For \(n>2\), multiplication by \(-1\) acts freely on the units:
an equality \(u=-u\) would give \(2=0\) after multiplication by
\(u^{-1}\), hence \(n\mid2\). This proves the order formula.
For a prime power \(p^a\), the units are exactly the residue classes
not divisible by \(p\), so there are \(p^{a-1}(p-1)\) of them.
The Chinese remainder isomorphism therefore gives
\[
 \varphi(n)=\prod_{p^a\parallel n}p^{a-1}(p-1).
\]
This product gives every displayed value. It also classifies all
\(n\) with \(\varphi(n)\leq4\). Each prime divisor then belongs
to \(\{2,3,5\}\). The exponent of \(5\) is at most one; its
presence excludes \(3\) and allows at most one factor of \(2\),
giving \(5,10\). With no \(5\), the exponent of \(3\) is at most
one; its presence allows at most two factors of \(2\), giving
\(3,6,12\). With neither \(3\) nor \(5\), the exponent of \(2\)
is at most three, giving \(1,2,4,8\). Thus the complete list is
\(1,2,3,4,5,6,8,10,12\), which proves the asserted threshold.

Modulo nine the units \(1,2,4,5,7,8\) form three sign pairs;
the class of two generates the quotient since \(2^3=-1\) and
\(2\ne\pm1\). Modulo fifteen the successive powers are
\([1],[2],[4],[8]=[7],[1]\), four distinct sign classes.
Reduction from eighteen to nine, and from thirty to fifteen,
is an isomorphism on unit groups by the Chinese remainder theorem
with the factor \(\mathbb Z/2\), and carries global signs to global
signs. These maps prove the cyclic assertions for the even moduli.
They also check the arithmetic on scans~142--143. The values four at nine and eighteen, and twelve at fifteen and thirty, as read on the scans, disagree with the proved orders; the calculation does not decide how the handwritten numerals are to be read.
\end{proof}
\providecommand{\btsEt}{\operatorname{Et}}
\providecommand{\btsAut}{\operatorname{Aut}}
\providecommand{\btsid}{\operatorname{id}}
\providecommand{\btsproofstep}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\section{When two vertices have the same star}
\label{bt:sec-star-variable-repair}

A link remembers which pairs of neighbors make a face with its
center. What happens when two distinct centers give exactly the same
link on the same labels? Grothendieck draws the resulting double cone
in cote~79, scan~276, and on scan~277 describes the classes of equal
stars as the orbits of an involution
\citep[archive folios~275--276]{GrothCote79}. The two assertions
raise different questions. For the first we must specify what the
star records. For the second we must specify which two vertices are
being compared.

Fix an integer \(n\geq3\), and put
\[
 I_n=\mathbb Z/n\mathbb Z,\qquad
 V_n=\{v_i:i\in I_n\},\qquad S_n=\{a,b\}\sqcup V_n.
\]
All displayed vertex labels are distinct. Let \(B_n\) be the
simplicial complex consisting of all subsets of the triangles
\[
 \{a,v_i,v_{i+1}\},\qquad \{b,v_i,v_{i+1}\}
 \qquad(i\in I_n).
\]
Indices are taken modulo \(n\). The vertices \(a,b\) are the
poles and \(V_n\) is the equator.

For \(t\in S_n\), define
\[
\begin{split}
 N(t)&=\{u\in S_n\setminus\{t\}:\{t,u\}\in B_n\},\\
 A(t)&=\{e\subseteq S_n\setminus\{t\}:|e|=2,
                         \ \{t\}\cup e\in B_n\},\\
 E(t)&=(N(t),A(t)).
\end{split}
\]
Thus \(E(t)\) is the link graph with its actual vertex labels.
Set
\[
\begin{split}
 X_N&=N(S_n),\qquad X_E=E(S_n),\\
 R_n&=\{(t,u)\in S_n^2:E(t)=E(u)\},\\
 K_n&=\{g\in\btsAut(B_n):E(g(t))=E(t)\text{ for all }t\in S_n\}.
\end{split}
\]
Here a simplicial automorphism is a permutation of the vertex set
carrying the full face family onto itself. The equality in the
definition of \(K_n\) is equality of the labeled pairs.

\begin{lemma}[Two centers of a labeled link]\label{bt:lem-double-cone}
Let \(K\) be a connected closed simplicial surface with finite
vertex links. Write \(E(t)\) and \(N(t)\) as above, with \(K\)
in place of \(B_n\). If two distinct vertices have equal \(E\),
then \(K\) is a double cone \(B_n\), \(n\ge3\), with these vertices
as poles. If every graph triangle is a face, equality of \(N\)
suffices and \(n\ge4\). In either assertion constant valence
forces \(B_4\), the octahedron.
\end{lemma}
\sourcecredit{For the graph hypothesis see Grothendieck's
\(\mathrm{T}_0\,4\) on scan~115, (38), and \(\mathrm{To}\,2\)
on scan~130 \citep{GrothCote79}. For equal valences and induced
polygonal links see \citep[Theorem~59.4(1), pp.~302--303]{Hua2026}.
The full link formulation allows the two valences to differ.}
\begin{proof}\label{bt:lem-double-cone:proof}
The two vertices \(a,b\) cannot be neighbors, since neither
belongs to its own neighbor set. Order the common link as a cycle
\(v_0,\ldots,v_{n-1}\). Above each of its edges we have both
triangles of \(B_n\). Each equatorial edge now has its two faces,
as does every pole edge, using the two edges of the cycle through
its equatorial endpoint. Thus no other triangle shares an edge
with this double cone. The dual graph of the surface is connected:
all triangles at any vertex are joined around its cyclic link,
and these connected sets meet along every edge of the connected
one-skeleton. Hence the double cone exhausts \(K\).

When every graph triangle is a face the link is the induced graph
on \(N(t)\). In this case \(n=3\) is excluded, for the equatorial
triangle would give a third face at each base edge. Finally the
poles have valence \(n\) and each equatorial vertex has valence
four. This proves the last assertion.
\end{proof}

The eight-vertex torus of Proposition~\ref{tri:torus-faces} shows
why the qualification matters even at constant valence. On the
double cone itself the two maps have identical fibers, including
when \(n=3\). We can therefore settle the orbit question for either
reading of the star. The formula on scan~277 compares
\(\btsEt(s)\) with \(\btsEt(t')\) for the fixed pole \(s\).
Comparing \(\btsEt(t)\) with \(\btsEt(t')\) instead gives the
following equivalence relation.
\begin{theorem}[The complete star fibers and their orbit involution]
\label{bt:thm-star-fiber-involution}
For every \(n\geq3\), the projection from the actual link-data
image \(X_E\) to \(X_N\) has the explicit inverse in
Proposition~\ref{bt:prop-star-data-images}. Their common fibers are
\[
\begin{cases}
 \{a,b\},\ \{v_i\}\ (i\in I_n),&n\ne4,\\
 P_0=\{a,b\},\ P_1=\{v_0,v_2\},\ P_2=\{v_1,v_3\},&n=4.
\end{cases}
\]
The complete preserving groups and their unique full-fiber cyclic
realizations are
\[
\begin{array}{c|c|c}
 &K_n&h_n\\ \hline
 n\ne4&\mathbb F_2&(a\ b)\\[2pt]
 n=4&\mathbb F_2^3&(a\ b)(v_0\ v_2)(v_1\ v_3).
\end{array}
\]
The displayed groups are identified with their permutations by the
independent-swap maps proved below. The relation \(R_n\) is the
equivalence relation of these cyclic orbits. Its quotient, the orbit
set, \(X_E\), and \(X_N\) have the explicit inverse correspondences
in Propositions~\ref{bt:prop-star-fibers} and
\ref{bt:prop-star-preserving-group}.
The fixed-apex relation is
\[
 L_n=\{(t,u):E(a)=E(u)\}=S_n\times\{a,b\};
\]
Proposition~\ref{bt:prop-star-fixed-relation} gives its exact pullback
from \(R_n\), its fibers and all its overlaps with \(R_n\).
\end{theorem}

\begin{proof}\label{bt:thm-star-fiber-involution:proof}
Proposition~\ref{bt:prop-star-data-images} computes both coordinates
of the star map and their actual-image inverses.
Proposition~\ref{bt:prop-star-fibers} determines every fiber and
the quotient maps. Proposition~\ref{bt:prop-star-preserving-group}
gives the complete permutation groups and forces the unique orbit
involution. Proposition~\ref{bt:prop-star-fixed-relation} computes
the fixed relation directly. Each proposition is proved for the
entire stated parameter range.
\end{proof}

\subsection{The full star data and its neighbor image}
\begin{proposition}[Direct data and actual-image inverses]
\label{bt:prop-star-data-images}
Put
\[
 C_n=\{\{v_i,v_{i+1}\}:i\in I_n\},\quad
 W_i=\{v_{i-1},v_{i+1}\},\quad U_i=\{a,b\}\cup W_i.
\]
Then
\[
\begin{split}
 E(a)=E(b)&=(V_n,C_n),\\
 E(v_i)&=(U_i,D_i),\qquad
 D_i=\{\{p,w\}:p\in\{a,b\},\ w\in W_i\}.
\end{split}
\]
The maps
\[
 p:X_E\longrightarrow X_N,\quad p(Y,A)=Y,
\]
and
\[
 r(Y)=\begin{cases}
 (V_n,C_n),&Y=V_n,\\
 \bigl(Y,\{\{p,w\}:p\in\{a,b\},\ w\in Y\setminus\{a,b\}\}\bigr),
 &Y\in X_N\setminus\{V_n\},
 \end{cases}
\]
are inverse bijections, satisfying \(pE=N\) and \(rN=E\).
\end{proposition}

\begin{proof}\label{bt:prop-star-data-images:proof}
Removing \(a\) from its incident triangles gives exactly the edges
of \(C_n\).
The same argument applies to \(b\). The triangles through \(v_i\)
are exactly
\[
 \{a,v_{i-1},v_i\},\quad\{a,v_i,v_{i+1}\},\quad
 \{b,v_{i-1},v_i\},\quad\{b,v_i,v_{i+1}\}.
\]
Their two polygon neighbors are distinct because equality would
give \(n\mid2\). Thus these four triangles yield exactly the
neighbor set \(U_i\) and the four link edges in \(D_i\).

Every member of \(X_N\setminus\{V_n\}\) contains \(a,b\),
whereas \(V_n\) contains neither, so the branches of \(r\) have
disjoint domains. The second branch uses the set \(Y\) itself and
requires no choice of an index \(i\). Substitution gives
\[
 p(r(Y))=Y\quad(Y\in X_N),\qquad
 r(p(z))=z\quad(z\in X_E).
\]
The same formulas give \(pE=N\) and \(rN=E\). This proves the
comparison on the actual images, including all repeated values.
\end{proof}

\subsection{The equivalence classes and the complete preserving group}
\begin{proposition}[Every fiber and its image quotient]
\label{bt:prop-star-fibers}
The fibers are precisely those listed in
Theorem~\ref{bt:thm-star-fiber-involution}. The relation \(R_n\)
is an equivalence relation, and the maps
\[
 \alpha:S_n/R_n\longrightarrow X_E,\quad[t]\longmapsto E(t),
 \qquad
 \beta:X_E\longrightarrow S_n/R_n,\quad
 y\longmapsto E^{-1}(\{y\})
\]
are inverse. The inverse maps to \(X_N\) are \(p\alpha\) and
\(\beta r\).
\end{proposition}

\begin{proof}\label{bt:prop-star-fibers:proof}
Equality of values in \(X_E\) is reflexive, symmetric and
transitive, so \(R_n\) is an equivalence relation. The two inverse
image maps above give
\(E(t)=E(u)\) exactly when \(N(t)=N(u)\).
The apex value is \(V_n\), and every polygon value contains \(a\),
so no apex value equals a polygon value. Equality between polygon
values is exactly
\[
 \{i-1,i+1\}=\{j-1,j+1\}\quad\text{in }I_n.
\]
Both sets have two distinct elements. Matching their displayed
positions gives \(i=j\). Interchanging the positions gives
\(j=i+2=i-2\), hence \(n\mid4\). In the range \(n\geq3\),
the latter value is exactly \(n=4\), and then the partner is
\(j=i+2\). Substitution proves the converse. This establishes the
complete fiber list, including \(n=3\).

For \(y=E(t)\), the set \(E^{-1}(\{y\})\) is exactly \([t]\).
This proves that both maps have the displayed domains and are
independent of representative choices, and gives
\[
 \beta\alpha([t])=[t],\qquad\alpha\beta(y)=y.
\]
The identities \(pr=\btsid\) and \(rp=\btsid\) prove both
composites for \(p\alpha\) and \(\beta r\).
\end{proof}

\begin{proposition}[All preserving permutations and the orbit involution]
\label{bt:prop-star-preserving-group}
The independent swaps of the two-element fibers give the full groups
\(K_n\) in Theorem~\ref{bt:thm-star-fiber-involution}. The only
permutation whose cyclic orbit sets are all the fibers is \(h_n\)
there displayed. It is a simplicial involution. The correspondence
\[
 S_n/\langle h_n\rangle\longrightarrow S_n/R_n,
 \qquad \langle h_n\rangle t\longmapsto[t]
\]
has inverse \([t]\mapsto\langle h_n\rangle t\).
\end{proposition}

\begin{proof}\label{bt:prop-star-preserving-group:proof}
For \(n\ne4\), the fiber condition fixes each \(v_i\) and permits
only the identity or the transposition \((a\ b)\). The latter
exchanges the two triangles over each base edge, and thus preserves
every face. This gives the full preserving group in this case.

For \(n=4\), the four polygon edges are exactly the choices of one
vertex in \(P_1\) and one in \(P_2\). The eight triangles are
therefore exactly the triples choosing one endpoint of each of
\(P_0,P_1,P_2\). Every independent exchange within a pair preserves
this collection and all its subfaces. Conversely, preservation of
each star value requires preservation of each pair as a set, so
these exchanges exhaust \(K_4\).

For the exact group maps, use \(k=1\) for \(n\ne4\) and \(k=3\)
for \(n=4\), with ordered pairs
\[
 (x_{0,0},x_{0,1})=(a,b),\quad
 (x_{1,0},x_{1,1})=(v_0,v_2),\quad
 (x_{2,0},x_{2,1})=(v_1,v_3),
\]
using only the first pair when \(k=1\). For
\(\epsilon\in\mathbb F_2^k\), define
\[
 g_\epsilon(x_{j,e})=x_{j,e+\epsilon_j}
\]
and fix every singleton fiber. Evaluation on each endpoint gives
\(g_\epsilon g_\eta=g_{\epsilon+\eta}\).
The inverse parameter map reads the bit \(\epsilon_j\) from the
image of \(x_{j,0}\). Those readings and the displayed action
give both inverse composites and surjectivity. The additive
identification with \((\mathbb Z/2\mathbb Z)^k\) sends each
residue class to its representative in \(\{0,1\}\), with inverse
\(e\mapsto[e]_2\); reduction of sums modulo two proves its group
law in both directions.

On the pair indexed by \(j\), the cyclic orbit is the whole pair
exactly for \(\epsilon_j=1\); a zero bit fixes both endpoints.
The full-fiber orbit condition therefore forces every bit to be
one. It fixes every singleton vertex and gives exactly \(h_n\).
The triangle calculations above establish its simplicial action,
and its square fixes all vertices while it exchanges \(a,b\),
so its order is two. Every orbit \(\langle h_n\rangle t\) is
exactly \([t]\), proving both quotient inverse identities.
Composition with \(\alpha,\beta,p,r\) gives all the claimed
correspondences with the two actual data images.
\end{proof}

\subsection{The fixed first argument and the variable relation}
\begin{proposition}[The entire fixed relation and its comparisons]
\label{bt:prop-star-fixed-relation}
Let \(C=\{a,b\}\), and put \(F_y=E^{-1}(\{y\})\) for
\(y\in X_E\). Then
\[
 L_n=S_n\times C,\qquad
 R_n=\coprod_{y\in X_E}F_y\times F_y.
\]
The idempotent map
\(\kappa:S_n^2\to S_n^2\), \(\kappa(t,u)=(a,u)\), satisfies
\(L_n=\kappa^{-1}(R_n)\). Moreover,
\[
\begin{split}
 L_n\cap R_n&=C\times C,\\
 L_n\setminus R_n&=(S_n\setminus C)\times C,\\
 R_n\setminus L_n&=\coprod_{y\ne E(a)}F_y\times F_y.
\end{split}
\]
The relation \(L_n\) is transitive, with diagonal
\(\{(c,c):c\in C\}\); its reflexivity and symmetry failures are
given by \((v_0,v_0)\) and the ordered pairs \((v_0,a),(a,v_0)\).
\end{proposition}

\begin{proof}\label{bt:prop-star-fixed-relation:proof}
The equality \(E(a)=E(u)\) holds exactly for \(u\in C\), proving
\(L_n=S_n\times C\). For \((t,u)\in R_n\), both vertices lie
in their common fiber. The block comparison and its inverse are
\[
 (t,u)\longmapsto(E(t),(t,u)),\qquad
 (y,(t,u))\longmapsto(t,u).
\]
The common value determines the block. Substitution into \(\kappa\) gives
\(\kappa^2=\kappa\) and \(L_n=\kappa^{-1}(R_n)\).

The restriction of \(\kappa\) to \(L_n\) maps onto
\(\{a\}\times C\), with fiber \(S_n\times\{u\}\) at
\((a,u)\). Inclusion of \(\{a\}\times C\) is a section.
The composite on that image is its identity, and the composite
on \(L_n\) is precisely \(\kappa\). Every left section of
\(L_n\) is \(C\). Its right section at \(u\) is \(S_n\) for
\(u\in C\), and empty otherwise. These formulas determine
all ordered-pair fibers of the fixed relation.

For an ordered pair in both relations, membership in \(L_n\)
puts \(u\) in \(C\), and equality \(E(t)=E(u)\) puts \(t\)
in \(C\); every pair in \(C\times C\) satisfies both conditions.
Removing this block from \(S_n\times C\) gives the second
displayed difference. Removing it from the disjoint fiber squares
gives the third. 

A diagonal pair belongs to \(L_n\) exactly when its vertex belongs
to \(C\); thus \((v_0,v_0)\) is absent. Also
\((v_0,a)\in L_n\) and \((a,v_0)\notin L_n\), proving the stated
symmetry failure. For \((t,u),(u,w)\in L_n\), the second pair
gives \(w\in C\), hence \((t,w)\in L_n\). This proves transitivity.
\end{proof}

The restriction to \(C\) is the universal equivalence relation
\(C\times C\). Its quotient is identified with \(\{E(a)\}\)
by \(C\mapsto E(a)\), with inverse \(E(a)\mapsto C\).
The least equivalence relation on \(S_n\) containing \(L_n\)
is \(S_n^2\): every vertex is related by \(L_n\) to \(a\),
so symmetry and transitivity join every pair. The quotient of
\(S_n^2\) has one class. The map from \(S_n/R_n\) to it sends
every fiber to \(S_n\); its only inverse image is the entire set
\(S_n/R_n\). These statements describe the named quotient
constructions with their maps.

There is also an explicit direct relation-set comparison. For
\(n\ne4\), define
\[
 T_n:L_n\longrightarrow R_n,\qquad
 T_n(t,u)=\begin{cases}(t,u),&t\in C,\\(v_i,v_i),&t=v_i.\end{cases}
\]
Its section fixes \(C\times C\) and sends \((v_i,v_i)\) to
\((v_i,a)\). The composite on \(R_n\) is its identity. Each
apex pair has a one-element inverse image, and
\[
 T_n^{-1}(\{(v_i,v_i)\})=\{(v_i,a),(v_i,b)\}.
\]
Consequently \(|L_n|=2(n+2)\) and \(|R_n|=n+4\) in this
parameter range.

For \(n=4\), use the ordered endpoints \(x_{j,e}\) from the
group proof. Both relation sets have twelve members, and their
explicit bijection and inverse are
\[
 (x_{j,e},x_{0,f})\longmapsto(x_{j,e},x_{j,f}),\qquad
 (x_{j,e},x_{j,f})\longmapsto(x_{j,e},x_{0,f}).
\]
The first coordinates determine \(j,e\), and the second endpoint
determines \(f\). Substitution proves both composites. The overlap
and failures of relation axioms remain exactly those proved in
Proposition~\ref{bt:prop-star-fixed-relation}.

\subsection{The exact source-coordinate correspondence}
\begin{proposition}[Transport to the manuscript double cone]
\label{bt:prop-star-source-coordinates}
Give the source's displayed polygon consecutive labels \(x_i\),
and retain its two apex labels \(s,s'\). The maps
\[
 \gamma(a)=s,\qquad\gamma(b)=s',\qquad\gamma(v_i)=x_i
\]
and their label-reading inverse identify the displayed double cone
with \(B_n\). They transport the star data, the two ordered-pair
relations, the preserving groups, and all the preceding quotient
maps and inverse-image formulas.
\end{proposition}

\begin{proof}\label{bt:prop-star-source-coordinates:proof}
The triangle \(\{p,v_i,v_{i+1}\}\) goes to
\(\{\gamma(p),x_i,x_{i+1}\}\), for \(p\in\{a,b\}\).
These are exactly the source double-cone triangles. Taking images
and inverse images of every subset proves both simplicial
composites. On data pairs the transport is
\[
 \gamma_*(Y,A)=\bigl(\gamma(Y),\{\gamma(e):e\in A\}\bigr),
\]
with inverse \((\gamma^{-1})_*\). Applying the face correspondence
to the edge and triangle predicates gives
\[
 E_{\rm source}(\gamma(t))=\gamma_*(E(t)),\qquad
 N_{\rm source}(\gamma(t))=\gamma(N(t)).
\]
The inverse-image descriptions of the fibers consequently commute
with \(\gamma\) and the actual-image maps \(p,r\).

On ordered pairs use \(\gamma\times\gamma\), with inverse
\(\gamma^{-1}\times\gamma^{-1}\). The fixed coordinate \(a\)
becomes \(s\), so \(L_n\) becomes exactly the written relation.
The variable comparison becomes the equality of the two source
stars. Conjugation sends
\[
 g\longmapsto\gamma g\gamma^{-1},
 \qquad f\longmapsto\gamma^{-1}f\gamma
\]
in the reverse direction. Cancellation proves both composites and
preservation of multiplication. The star transport identity proves
that these maps send the respective preserving groups onto each
other. For every integer \(m\),
\((\gamma h_n\gamma^{-1})^m\gamma(t)=\gamma(h_n^m(t))\),
so the orbit sets and their quotient maps are transported exactly.
\end{proof}

On scan~\(276\), the unique nonidentity value-preserving
automorphism is discussed in the case \(n\ne4\). The next page
states the orbit characterization in both cases. The full-fiber
cyclic condition in Proposition~\ref{bt:prop-star-preserving-group}
gives a unique involution for every \(n\geq3\), while the
exceptional complete preserving group has the three independent
swap parameters displayed there. Thus replacing the fixed first
argument by the first variable gives the source's orbit
characterization on the double cones. Lemma~\ref{bt:lem-double-cone}
specifies which local data force this reduction.

\subsection{The centralizer and the change of one endpoint}
\label{bt:sec-twists}

Which permutations preserve every link value, and which commute
with all rotations of the surface? The octahedron separates the
two questions. The first permits three independent swaps. The second
permits only their simultaneous product and the identity.

Let \(G\) be the simplicial automorphism group of \(B_n\), and
\(G^+\) its orientation-preserving subgroup. Here \(D_n\) has order
\(2n\). Write \(s=(a\ b)\), and for even \(n\) let \(q\) fix the
poles and send \(v_i\) to \(v_{i+n/2}\).

\begin{proposition}[The two permutation centralizers]\label{bt:prop-cent}
The centralizers of \(G^+\) and \(G\) in \(\mathfrak S_{S_n}\)
coincide. Their common value \(Z'\) is given by
\[
\begin{array}{c|ccc}
 &G&G^+&Z'\\ \hline
 n\text{ odd}& D_n\times C_2&D_n&\langle s\rangle\\
 n\text{ even},\ n\ne4&D_n\times C_2&D_n&\langle s,q\rangle\\
 n=4&S_4\times C_2&S_4&\langle sq\rangle .
\end{array}
\]
More generally, on a connected closed triangulated surface whose
graph triangles are all faces, let \(H\) be the full simplicial
group, or its orientation-preserving subgroup on an oriented
surface. If every member of its permutation centralizer satisfies
\(\mathrm{(H1)}\) of Definition~\ref{def:tri-twist}, that
centralizer is abelian.
\end{proposition}

\sourcecredit{Grothendieck, cote~79, scans~123--125, especially
(48), (50) and (51) \citep{GrothCote79}. The argument below
makes explicit the group acting on the two poles and the role of
the triangle hypothesis.}

\begin{proof}\label{bt:prop-cent:proof}
For \(n\ne4\) the two valences distinguish the poles from the
equator. The poles may be exchanged independently of any symmetry
of the cycle. Orient the triangles on one cone by
\((a,v_i,v_{i+1})\) and on the other by \((b,v_{i+1},v_i)\).
A symmetry preserves this orientation exactly when it exchanges
the poles if and only if it reverses the equatorial cycle.
Thus the restriction \(G^+\to D_n\) is an isomorphism.

A permutation commuting with \(G^+\) must preserve its two orbits
of different lengths \(2,n\). On the poles both permutations work.
On the equator, commuting with the rotation \(i\mapsto i+1\)
forces a translation \(i\mapsto i+c\), and commuting also with
\(i\mapsto-i\) forces \(2c=0\). All these permutations commute
even with \(G\).

For \(n=4\) identify the three opposite pairs with
\(\{\pm e_i\}\), \(1\le i\le3\). All signed permutation matrices
act and exhaust \(G\), since the opposite pairs are the only
nonedges. The determinant-one subgroup acts faithfully on the four
lines through opposite vertices of the dual cube. Indeed their
directions may be chosen as the four sign vectors of coordinate
product \(1\). Their sum is zero and any three are independent.
A linear map fixing their lines is therefore scalar, and only the
identity scalar belongs to this subgroup. Its order is \(24\),
so it gives \(S_4\), with the central inversion supplying the other
factor of \(G\). A quarter-turn about a vertex axis fixes just
the corresponding two vertices. Thus a commuting permutation
takes each vertex to itself or its opposite. Transitivity forces a
single choice everywhere. Both choices commute with \(G\).

Finally write \(x\sim y\) for adjacency and take \(\lambda,\mu\)
in the centralizer of \(H\). Compare \(\mathrm{(H1)}\) for
\(\lambda\mu\) with its successive use for \(\lambda\) and \(\mu\):
\[
 \lambda\mu x\sim\mu^{-1}\lambda^{-1}y
 \quad\Longleftrightarrow\quad x\sim y
 \quad\Longleftrightarrow\quad
 \mu\lambda x\sim\mu^{-1}\lambda^{-1}y .
\]
The two products give the same neighbor set at every \(x\).
If these sets distinguish vertices, the products agree.
Otherwise Lemma~\ref{bt:lem-double-cone} reduces the question to
the abelian groups in the table.
\end{proof}

\begin{proposition}[When a second polygon occurs]\label{bt:prop-twist}
For \(\lambda\in Z'\) replace the edge relation by
\(x\sim_\lambda y\) if \(x\sim\lambda^{-1}y\). Among the resulting
graphs on the labeled vertices of \(B_n\), exactly two underlie a
triangulated double cone if \(4\mid n\) and \(n\ge8\). In every
other case only the original graph does. The stabilizer of the
original relation in \(Z'\) is \(\langle s\rangle\) for \(n\ne4\)
and \(Z'\) for \(n=4\).
\end{proposition}
\sourcecredit{Cote~79, scan~126 \citep{GrothCote79} gives both
the range of even \(n\ge6\) and a narrower inserted condition.
The calculation distinguishes the existence of the half-turn from
the connectedness of the polygon it produces.}
\begin{proof}\label{bt:prop-twist:proof}
Each element in the table is an involutory automorphism or the
identity, so it satisfies \(\mathrm{(H1)}\). For any graph,
fixing the edge relation under the change at one endpoint means
exactly \(N(\lambda y)=N(y)\) for every \(y\). Intersecting the
groups in Proposition~\ref{bt:prop-cent} with \(K_n\) gives the
asserted stabilizers. In particular, membership in \(Z'\cap G\)
alone would allow too many permutations.

It remains to consider \(q\) for \(n=2h\ge6\). The edges from
the poles are unchanged. The two equatorial neighbors now have
indices \(i+h\pm1\), or equivalently \(i\pm(h-1)\) modulo \(2h\).
The number of cycles in the new equator is
\[
 \gcd(2h,h-1)=\gcd(2,h-1).
\]
For \(h\) even the map \(v_i\mapsto v_{(h-1)i}\) fixing the poles
identifies the old double cone with the new one. The step differs
from \(\pm1\). For \(h\) odd the equator splits into two cycles.
Any triangulated surface with this graph would have to use a
single cycle through all the neighbors at a pole, which is impossible.
At \(n=6\) the two cycles are triangles, and at \(n=10\) they are
pentagons. For comparison, \(n=8\) gives the single circuit
\[
 0,\ 3,\ 6,\ 1,\ 4,\ 7,\ 2,\ 5,\ 0 .
\]
\end{proof}

Even the triangular equator \(n=3\) causes no ambiguity in the
underlying surface. Every pole edge must belong to both available
triangles through that pole. The base edges are then saturated,
so the equatorial triangle cannot itself be a face.

\subsection{Retaining the center in a local face collection}
The effect of allowing repeated labels and center-containing pairs
can be described by another exact map. Define
\[
 D(t)=\{\{u,w\}:u,w\in S_n,\ \{t,u,w\}\in B_n\}.
\]
Here the set \(\{u,w\}\) may be a singleton, and may contain
\(t\). Its comparison with the previously defined link edges
\(A(t)\) retains the center explicitly before passing to data images.

\begin{proposition}[The complete local-data decomposition]
\label{bt:prop-star-local-decomposition}
For every \(t\in S_n\),
\[
 D(t)=A(t)\ \dot\cup\ \{\{t,u\}:u\in N(t)\}
       \ \dot\cup\ \{\{u\}:u\in N(t)\cup\{t\}\}.
\]
The marked actual images
\[
 M_D=\{(t,N(t),D(t)):t\in S_n\},\qquad
 M_A=\{(t,N(t),A(t)):t\in S_n\}
\]
have the inverse maps
\[
\begin{split}
 P(t,Y,D)&=(t,Y,\{e\in D:|e|=2,\ t\notin e\}),\\
 Q(t,Y,A)&=(t,Y,A\cup\{\{t,u\}:u\in Y\}
                    \cup\{\{u\}:u\in Y\cup\{t\}\}).
\end{split}
\]
\end{proposition}

\begin{proof}\label{bt:prop-star-local-decomposition:proof}
Every member has one or two vertices. A singleton \(\{u\}\)
satisfies the defining face condition exactly for \(u=t\) or
\(u\in N(t)\). A two-element member containing \(t\) is
\(\{t,u\}\) with \(u\in N(t)\). A two-element member avoiding
\(t\) satisfies exactly the definition of \(A(t)\). Their sizes
and center membership make the three cases disjoint, and every
case satisfies the original face condition. This proves both
inclusions in the decomposition.
Reattaching its two additional summands proves \(QP=\btsid_{M_D}\).
The size and center tests remove precisely those summands, proving
\(PQ=\btsid_{M_A}\).
\end{proof}

\begin{proposition}[The unmarked projection and every fiber]
\label{bt:prop-star-unmarked-projection}
Put
\[
 \widetilde E(t)=(N(t),D(t)),\qquad
 \widetilde I=\widetilde E(S_n),\qquad I=E(S_n).
\]
The map \(\widetilde E:S_n\to\widetilde I\) is a bijection,
whose inverse \(c(Y,D)\) is the unique element of
\((\bigcup D)\setminus Y\). The map
\[
 \pi:\widetilde I\longrightarrow I,\qquad
 \pi(Y,D)=\bigl(Y,\{e\in D:|e|=2,\ c(Y,D)\notin e\}\bigr)
\]
is surjective and satisfies
\[
 \pi\widetilde E=E,\qquad
 \pi^{-1}(\{y\})=\{\widetilde E(t):t\in E^{-1}(\{y\})\}.
\]
All quotient and marked/unmarked inverse correspondences are given
in the following proof.
\end{proposition}

\begin{proof}\label{bt:prop-star-unmarked-projection:proof}
Every vertex in a member of \(D(t)\) lies in \(N(t)\cup\{t\}\),
and every vertex of that set occurs as a singleton. Consequently
\[
 \bigcup D(t)=N(t)\cup\{t\},\qquad
 \left(\bigcup D(t)\right)\setminus N(t)=\{t\}.
\]
Thus \(c(\widetilde E(t))=t\). Every \(z\in\widetilde I\)
has the form \(\widetilde E(t)\), so this also gives
\(\widetilde E(c(z))=z\), proving both inverse identities.

Filtering the decomposition in
Proposition~\ref{bt:prop-star-local-decomposition} gives
\(\pi\widetilde E=E\). Every \(y\in I\) has a vertex preimage,
so \(\pi\) is onto. Every value in \(\widetilde I\) has its unique
center \(c(z)\), and the commuting identity determines exactly which
centers lie over \(y\). This proves both inclusions in the stated
fiber formula, with the complete sizes from
Proposition~\ref{bt:prop-star-fibers}.

Define \(z\equiv z'\) in \(\widetilde I\) by
\(\pi(z)=\pi(z')\). Equality in \(I\) proves the three
equivalence axioms. The maps
\[
 \widetilde I/{\equiv}\longrightarrow I,\quad[z]\longmapsto\pi(z),
 \qquad y\longmapsto\pi^{-1}(\{y\})
\]
are inverse, since the displayed fiber is exactly one class.
There are also inverse maps
\[
 S_n/R_n\longrightarrow\widetilde I/{\equiv},\quad
 [t]\longmapsto[\widetilde E(t)],\qquad
 [z]\longmapsto[c(z)].
\]
The identities \(c\widetilde E=\btsid\),
\(\widetilde E c=\btsid\), and \(\pi\widetilde E=E\)
prove representative independence and both composites.

Let \(f_D:M_D\to\widetilde I\) and \(f_A:M_A\to I\) forget
the first coordinate. The former has inverse
\((Y,D)\mapsto(c(Y,D),Y,D)\). The fiber of \(f_A\) at \(y\)
consists precisely of the marked triples whose centers belong to
\(E^{-1}(\{y\})\). Substitution in the definitions gives
\[
 f_A P=\pi f_D.
\]
This specifies the exact marked comparison and the full
inverse-image correspondence after the center is forgotten.

Since \(\widetilde E\) is injective, its equality relation on
\(S_n\) is \(\Delta_{S_n}\). The link-data relation is
\[
 R_n=(\pi\widetilde E\times\pi\widetilde E)^{-1}(\Delta_I).
\]
For \(n\ne4\), its additional ordered pairs are exactly
\((a,b),(b,a)\). For \(n=4\), they are the two off-diagonal
pairs inside each \(P_j\). These descriptions follow directly
from the complete fiber squares. A permutation preserving every
\(\widetilde E\)-value fixes every center by \(c\), so its group
is \(\{\btsid\}\).

The complete group comparison is explicit as well. For \(g\in K_n\),
define a permutation of \(\widetilde I\) by
\[
 \widetilde g=\widetilde E\,g\,c.
\]
Then \(\pi\widetilde g=\pi\), because
\(\pi\widetilde E\,g\,c=Egc=Ec=\pi\).
The inverse correspondence sends a permutation \(u\) of
\(\widetilde I\) satisfying \(\pi u=\pi\) to
\(c\,u\,\widetilde E\). It preserves the fibers of \(E\), and
the complete within-fiber permutation calculation above makes it
an element of \(K_n\). Cancellation of \(c\widetilde E\) and
\(\widetilde E c\) proves both composites and the group law.
Thus this group acts by the exact permutations inside the fibers
of \(\pi\); the subgroup fixing each individual unmarked value
is its identity subgroup, included by the identity permutation.
\end{proof}
\subsection{Source correction}
\begin{correction}[the two variables in the vertex-star relation]
\label{bt:sf-star-variable-repair}
The orbit-class formula at the top of scan~\(277\), archive
folio~\(276\), in cote~\(79\) reads
\[
 t\sim t'\quad\Longleftrightarrow\quad
 \operatorname{Et}(s)=\operatorname{Et}(t'),
\]
with \(s\) the fixed apex of the double cone discussed on the
preceding page. The relation giving the asserted orbit classes is
\[
 t\sim t'\quad\Longleftrightarrow\quad
 \operatorname{Et}(t)=\operatorname{Et}(t').
\]
In the explicit coordinates of
Proposition~\ref{bt:prop-star-source-coordinates}, the written
relation is \(L_n=S_n\times\{a,b\}\). Its exact comparison with
the variable relation \(R_n\) is
\[
 L_n=\kappa^{-1}(R_n),\qquad\kappa(t,u)=(a,u).
\]
Proposition~\ref{bt:prop-star-fixed-relation} gives every fiber,
intersection and difference, including the missing diagonal at
\(v_0\) and the symmetry witness \((v_0,a),(a,v_0)\).

Theorem~\ref{bt:thm-star-fiber-involution}, with proof beginning on
p.~\pageref{bt:thm-star-fiber-involution:proof}, proves the complete
star fibers and the unique full-fiber orbit involution for every
\(n\geq3\), including the octahedral case. The reduction on scan~276 holds for
equal labeled links. For equal neighbor sets one may use the
hypothesis on graph triangles from scans~115 and~130, as in
Lemma~\ref{bt:lem-double-cone}. The eight-vertex torus in
Proposition~\ref{tri:torus-faces} shows the failure without that
hypothesis \citep[scans~276--277, archive folios~275--276]{GrothCote79}.
\end{correction}

\begin{correction}[the polygon after an endpoint change]
\label{bt:sf-polygon}
On scan~126 of cote~79 the even range \(n\ge6\) for a second
double pyramid is too broad. The inserted condition \(4\mid n\),
\(n\ge8\), is exact. The new equatorial step \(n/2-1\) gives two
components for \(n\equiv2\pmod4\). See
Proposition~\ref{bt:prop-twist} for the stabilizer in (50)--(51)
and the cycle calculation.
\end{correction}
\section{How to recover a family of triangulations}
\label{tri:sec-recover}

A permutation can change just one endpoint of every edge, or it
can relabel the entire graph. On cote~79 Grothendieck distinguishes
these operations by a square, first in (59) and then in (17)
\citep[scans~127--129, 131--134]{GrothCote79}. The distinction
matters even for two triangulations. They can share enough edges
that their combined list of faces no longer tells us which faces
went together.

\subsection{When a graph determines a surface}\label{tri:sec-graph-surface}

Start with a simple graph \(A\). Fill its triangles, retaining
only simplices of dimension at most two, even on four mutually
adjacent vertices. Thus a tetrahedron gives its boundary.
For finite valences, the result is a connected simplicial
surface without boundary precisely under the following tests
\citep[cote~79, scans~115--116, (38)--(39)]{GrothCote79}.
\begin{enumerate}
\item The graph is nonempty and connected, without isolated vertices.
\item Each edge has exactly two common neighbors of its ends.
\item The graph induced on the neighbors of each vertex is connected.
\end{enumerate}
Indeed, the link at \(s\) is the induced graph on \(N_A(s)\).
The degree there of \(t\) counts the common neighbors of \(s,t\).
Hence every link is a single cycle and conversely. This gives
the disk neighborhoods at the vertices, with two triangles along
each edge. With infinite valence the connected degree-two link
would instead be a doubly infinite path. Its cone need not give
a surface neighborhood. On scan~130 one starts with the faces
\(F_0\) instead. Then \(S=\bigcup_{f\in F_0} f\), and the
edges are the pairs in some \(f\in F_0\). The extra condition
that all graph triangles are faces identifies the two recipes.

Does regularity together with orientability force that extra
condition? The torus of Example~\ref{ex:tri-torus-three}
answers the question on scans~115--116. In the coordinates
of \citet[\S2, pp.~1241--1242]{ivMW} it is
\(\{3,6\}_{(3,0)}\), with a possible reversal of a lattice
axis. Its \(108\) symmetries act freely on its \(6\cdot18=108\)
flags, yet nine of its graph triangles are missing as faces.
For Grothendieck's nonorientable example, the hemi-icosahedron,
see Example~\ref{tri:ex-hemi}. There the graph has twenty
triangles and the surface ten faces.

\subsection{A finite set of twists on a possibly infinite surface}

Let \(A\) denote adjacency on the vertex set \(S\) of a connected
triangulated surface without boundary. Assume the vertex links are
finite cycles and all graph triangles are faces. Thus each adjacent
pair has exactly two common neighbors. Put
\[
 G_0=\operatorname{Aut}(S,A),\qquad
 \widehat Z=C_{\mathfrak S_S}(G_0),\qquad
 A_\lambda(x,y)\ \Longleftrightarrow\ A(x,\lambda^{-1}y).
\]
Following (7)--(11) on scans~131--132, take
\[
 Z^*=\{\lambda\in\widehat Z:(S,A_\lambda)\simeq(S,A)\},
 \qquad \Pi=\{A_\lambda:\lambda\in Z^*\}.
\]
An isomorphism here is an isomorphism of binary relations. In
particular \(A_\lambda\) must be symmetric and loopless. Symmetry
says exactly that
\[
 A(x,y)\quad\Longleftrightarrow\quad A(\lambda x,\lambda^{-1}y).
 \tag{H1}
\]
Indeed \(A_\lambda(x,\lambda y)=A(x,y)\) and
\(A_\lambda(\lambda y,x)=A(\lambda^{-1}x,\lambda y)\).
No transitivity of \(G_0\) is assumed.

\paragraph{The tests after changing one endpoint.}\label{tri:par-after-change}
Suppose for now only that \(\lambda\) satisfies \(\mathrm{(H1)}\)
and that no \(t\) is adjacent to \(\lambda t\). On scan~114,
(35)--(37), a pair \(\{s,\lambda t\}\) can arise from either
\(\{s,t\}\) or \(\{\lambda^{-1}s,\lambda t\}\) in the
\emph{old} edge set. The two conditions agree by
\(\mathrm T_0\,3\), which is \(\mathrm{(H1)}\)
\citep[scans~111--118]{GrothCote79}. So \(A_\lambda\) is a
simple graph and \(N_{A_\lambda}(s)=\lambda N_A(s)\).
But for \(t,t'\) in the old neighborhood,
\[
 A_\lambda(\lambda t,\lambda t')\ \Longleftrightarrow\
                         A(t,\lambda t').
\]
Thus the link to test for connectedness uses this latter
relation on \(N_A(s)\). And for \(A(s,t)\), the number of
triangles on the new edge \(\{s,\lambda t\}\) is
\(\lvert\lambda N_A(s)\cap N_A(t)\rvert\), as in (40).
Even for a regular orientable surface that number can be zero
everywhere, by Theorem~\ref{tri:thm-no-triangles} below.
In the next theorem we retain the isomorphism condition.

\begin{theorem}[Finiteness and a common automorphism group]
\label{tri:thm-common}
The set \(Z^*\) is finite. Every isomorphism \(f:A\to A_\lambda\)
permutes the whole family \(\Pi\) by ordinary transport. Moreover
\[
                   \operatorname{Aut}(S,A_\lambda)=G_0
                       \qquad(\lambda\in Z^*).
\]
No closure or commutativity of \(Z^*\) is needed here.
\end{theorem}

\sourcecredit{For the common group see Grothendieck's margin at
(11) \citep[cote~79, scan~132]{GrothCote79}. We use the
two-fold automorphisms of \citet[\S1, pp.~165--167]{ivLMS}.
Compare the two alternating walks on a triangle in
\citet[Proposition~4.1 and Figure~4, pp.~9--10]{ivLMS14} and the
displacement argument of Theorem~\ref{thm:tri-displaced-star}.
The finiteness argument below counts possible images of one face.}

\begin{proof}\label{tri:thm-common:proof}
Fix \(\lambda\in Z^*\). At any vertex \(z\), choose a triangle
\(xyz\) of \(A_\lambda\). We have
\(N_{A_\lambda}(x)=N_A(\lambda^{-1}x)\), and \(y\) is adjacent
in \(A\) to \(\lambda^{-1}z\). Thus in the original graph we have
the walk
\[
         z\ \sim\ \lambda^{-1}x\ \sim\ y\ \sim\ \lambda^{-1}z .
\]
This bounds the displacement of \(\lambda^{-1}\) at every vertex
by three. Substitution of \(\lambda z\) for \(z\) gives the same
bound for \(\lambda\).

A two-fold automorphism is a pair \((u,v)\) of permutations such
that \(A(x,y)\) is equivalent to \(A(ux,vy)\). These pairs form a
group under componentwise composition, and symmetry permits the
interchange of the two coordinates. If both permutations fix the
three vertices of one face, they fix every vertex. Indeed, across
any edge of that face each permutation preserves the two common
neighbors of the endpoints, since the other permutation fixes the
endpoints. One of the two neighbors is fixed already. Thus both
fix the opposite face, and we propagate across the connected dual
graph.

By \(\mathrm{(H1)}\) the pair
\((\lambda,\lambda^{-1})\) is a two-fold automorphism. Two such
pairs agreeing on a fixed triangle agree everywhere, by applying
the preceding argument to their quotient. If \(B_3(t)\) is the
ball of radius three in \(A\), any face \(D\) therefore gives
\[
                     |Z^*|\le\prod_{t\in D}|B_3(t)|^2<\infty .
\]
This is where local finiteness enters.

Write \(f\cdot A\) for transport of both endpoints, so its value
at \((x,y)\) is \(A(f^{-1}x,f^{-1}y)\). Suppose \(f\cdot A=A_\lambda\).
Every member of \(G_0\) commutes with \(\lambda\), whence
\[
               G_0\subseteq fG_0f^{-1},\qquad
               f^{-1}G_0 f\subseteq G_0 .
\]
For \(\mu\in Z^*\) the second inclusion shows that \(f\mu f^{-1}\)
centralizes \(G_0\). Direct substitution gives
\begin{equation}\label{tri:eq-transport}
             f\cdot A_\mu=A_{(f\mu f^{-1})\lambda}.
\end{equation}
This relation is isomorphic to \(A\), so the subscript belongs to
\(Z^*\). Consequently \(f\) carries the finite family \(\Pi\)
injectively into itself and hence onto itself.

Finally \(G_0\) fixes every member of \(\Pi\), by the definition
of \(\widehat Z\). The group \(fG_0f^{-1}\) therefore fixes every
member of \(f\cdot\Pi=\Pi\), including \(A\). This supplies the
reverse inclusion without counting automorphisms of an infinite
surface.
\end{proof}

\subsection{Commuting twists and the square map}

Let \(G\) be the group of permutations of \(S\) carrying \(\Pi\)
onto itself. The preceding theorem shows that \(G\) is transitive
on \(\Pi\), with kernel and point stabilizers \(G_0\).
For \(\lambda\in Z^*\), applying \(\mathrm{(H1)}\) gives
\begin{equation}\label{tri:eq-square}
            \lambda\cdot A=A_{\lambda^2}.
\end{equation}
In particular \(\lambda^2\in Z^*\) and \(\lambda\in G\).

Grothendieck asks us to pass between the two versions of
\(\mathrm{To}\,3\) on scans~131--132. One says that the members of
\(Z^*\) commute pairwise. The other says that \(Z^*\) is a subgroup.
Here is a test of the remaining closure condition.

\begin{proposition}[The quotient by squares]\label{tri:prop-squares}
If \(Z^*\) is a subgroup, it is abelian. Conversely suppose the
members of \(Z^*\) commute, and put \(B=\langle Z^*\rangle\).
Then \(B\) is finite abelian and \(Z^*\) is a union of cosets of
\(B^2=\{b^2:b\in B\}\). It is a subgroup exactly when it meets
every coset. In particular closure holds if the center of \(G_0\)
has at most one element of order two.
\end{proposition}
\begin{proof}\label{tri:prop-squares:proof}
If \(Z^*\) is a group, applying \(\mathrm{(H1)}\) successively and
to the product as in Proposition~\ref{bt:prop-cent} shows that
\(\lambda\mu x\) and \(\mu\lambda x\) have the same neighbors.
If the neighbor map fails to distinguish vertices, we are on a
double cone, where even \(\widehat Z\) is abelian by that
proposition. This proves the first implication.

Now assume pairwise commutativity. By \eqref{tri:eq-transport} and
\eqref{tri:eq-square}, for each \(\lambda,\mu\in Z^*\) we have
\(\mu\lambda^2\in Z^*\). Multiplication by \(\lambda^2\) permutes
this finite set. Thus \(\lambda\) has finite order, and the finitely
many commuting generators give a finite group \(B\).
Their squares generate \(B^2\), proving the coset assertion.
A subgroup containing the generators must be all of \(B\).

Products of commuting permutations satisfying \(\mathrm{(H1)}\)
again satisfy it. Hence \(b\in B\) with \(b^2=1\) preserves the
original adjacency. As \(B\subseteq\widehat Z\), such a \(b\)
belongs to the center of \(G_0\). The squaring homomorphism gives
\[
              |B/B^2|=|\{b\in B:b^2=1\}|.
\]
If this is at most two, a subset containing the identity and
generating the quotient already exhausts it.
\end{proof}

The coset test alone leaves open whether every coset must occur
for general surfaces. In particular, proving the equality of the
automorphism groups is only one part of the argument on scan~132.

\begin{proposition}[Ordinary transport on a family of twists]
\label{tri:prop-translation}
Suppose \(Z=Z^*\) is a group. Put
\[
 K=\{\lambda\in Z:N_A(\lambda t)=N_A(t)\text{ for every }t\},
 \qquad U=Z/K .
\]
Changing one endpoint gives \(\Pi\) the structure of a torsor
under \(U\). Ordinary transport induces a faithful affine action of
\(G/G_0\) on this torsor. The subgroup \(C_G(Z)\) acts by
translations whose image contains \(U^2\). If \(Z\) is central in
\(G\), the action gives an exact sequence
\[
                  1\longrightarrow G_0\longrightarrow G
                    \xrightarrow{\ \delta\ } U\longrightarrow 1,
                  \qquad \delta(\lambda)=\lambda^2K
                          \quad(\lambda\in Z).
\]
\end{proposition}
\sourcecredit{Cote~79, scans~127--129, (53)--(63), and scans~132--134,
(15)--(18) \citep{GrothCote79}. The quotient by the stabilizer
is essential in the double-cone example.}

\begin{proof}\label{tri:prop-translation:proof}
The change by \(\mu\) sends \(A_\lambda\) to \(A_{\mu\lambda}\).
This is a transitive action with stabilizer \(K\) at \(A\), and
the same stabilizer everywhere by commutativity. For \(f\in G\)
choose \(\lambda\) with \(f\cdot A=A_\lambda\). Equation
\eqref{tri:eq-transport} implies \(fZf^{-1}\subseteq Z\) by
cancelling \(\lambda\) in the group. Applying this also to
\(f^{-1}\) gives equality. Two choices of \(\mu\) that yield the
same \(A_\mu\) also yield the same transported graph, so conjugation
preserves \(K\). In the coordinate \(A\leftrightarrow K\) the action is
\[
               \mu K\longmapsto(f\mu f^{-1})\lambda K .
\]
The linear part is conjugation on \(U\) and the translation is
\(\lambda K\). The kernel is \(G_0\). On \(C_G(Z)\) the linear
part is trivial, so the translation is a homomorphism. Its image
contains the squares by \eqref{tri:eq-square}. Under centrality
the entire group acts by translations, and transitivity proves
surjectivity.
\end{proof}

In the margin of scan~133 the translation image is called \(Z'\).
Without centrality take this image in \(U\). The smaller
family \(\Pi'\) is its orbit through \(A\), parametrized
by the classes in \(Z'\). In (18) on the same scan, passing
from \(F_0\) to \(F_1\) means changing one end of the edges
and taking the resulting triangles. Relabeling every vertex
of \(F_0\) by \(\lambda\) would give the square in
\eqref{tri:eq-square}.
\subsection{What can fail for a graph}
\label{tri:sec-graph-transport}

To see why there are two quotients in this problem, start with
a simple graph \(A\). Continue to write \(G_0\) for its full
automorphism group and \(\widehat Z\) for the centralizer of
\(G_0\) on the vertices. Ordinary relabeling by \(\widehat Z\)
gives an orbit on which
\[
                  \widehat Z/(\widehat Z\cap G_0)
\]
acts simply transitively. Indeed the denominator is the center of
\(G_0\), and every member has automorphism group \(G_0\) by
conjugation. If \(G_0\) is transitive on edges, the edge sets are
single \(G_0\)-orbits, hence disjoint for distinct members. This
also treats triangular maps whose faces are all the triangles of
the graph. For maps with chosen faces one would still have to
recover the faces from the edges.

Write \(U=\widehat Z/(\widehat Z\cap G_0)\). The full stabilizer
of the orbit in the symmetric group is \(\widehat ZG_0\). Indeed
one can undo the image of the base graph by an element of
\(\widehat Z\), leaving an element of \(G_0\). Its quotient by
\(G_0\) is \(U\), acting on \(U\) by inner automorphisms when we
consider conjugation of the transporters. Consequently, restricting
to permutations inducing the identity on \(U\), as in (137), gives
the center of \(U\) as quotient. It gives all of \(U\) precisely
when \(U\) is abelian.

\paragraph{Two conventions for a transporter.}\label{tri:transport-readings}
In (132) the parameter in the quotient must be nonidentity,
as (132~bis) makes explicit. For the identity the intersection
is the original edge set. For ordinary transport
\(\Sigma'=\lambda\cdot\Sigma\) the inverse in (135) says
\(\Sigma=\lambda^{-1}\cdot\Sigma'\). The intersection with
\(G_0\) in (136) is taken in the permutation group before
passing to \(U\).

The change of operation between (136) and (140) in
\citet[cote~79, scans~52--56]{GrothCote79} changes the stabilizer.
The operation \(A\mapsto A_\lambda\) now changes just the second
endpoint. Its stabilizer within a group of twists is the kernel
\(K\) of Proposition~\ref{tri:prop-translation}.
For (139) and (144) take all \(s,t\in S\) and put
\[
 P=A(s,\lambda^{-1}t),\qquad Q=A(\lambda^{-1}s,t).
\]
Require \(P\Longleftrightarrow Q\) for symmetry and
\(P\Longrightarrow s\ne t\) for the absence of loops.
The biconditional itself always holds on the diagonal, so it
cannot imply \(s\ne t\). On scan~56 both edge sets are
\emph{subsets} of the set of unordered pairs. If \(\lambda\)
then \(\mu\) transport these sets in the sense of scan~57,
the second endpoint goes to \(\mu(\lambda t)\). We write
\(\mu\lambda\) for this composite, without presupposing
commutativity. Finally (148) on scan~59 tests both \(f(B)\)
and \(f^{-1}(B)\) for membership in \(\Pi\) for every edge
set \(B\in\Pi\) \citep{GrothCote79}.

Three small graphs
separate the issues in (142)--(151). They are drawn from the
ChatGPT Pro analysis of cote~79, scans~55--60.

\begin{example}[An increase in symmetry]\label{tri:ex-hex-switch}
For \(\lambda\in\widehat Z\) one always has
\(G_0\subseteq\operatorname{Aut}(A_\lambda)\), by commuting each
automorphism past \(\lambda^{-1}\). For a finite graph an
isomorphism \(A\simeq A_\lambda\) forces equality by counting.
On the hexagon, translation by three changes the steps \(\pm1\)
to \(\pm2\). The two triangles so obtained have \(2(3!)^2=72\)
automorphisms, the hexagon only \(12\). There is no transporter
back that centralizes the new group. Indeed the stabilizer of any
vertex fixes only that vertex, so every commuting permutation is
the identity. Thus the symmetry assertion on scan~57 needs the
extra hypothesis retained on scan~55.
\end{example}

The change by an involutory automorphism interchanging only
nonadjacent vertices is Haemers's dual Seidel switching
\citep[\S2.1, p.~3]{ivGKLZ}. For the hexagon the square of
the permutation is trivial. Thus the neighborhood condition in
(146) by itself cannot guarantee an isomorphism.

\begin{example}[Where the diagonal appears]\label{tri:ex-three-lengths}
Take four vertices \(0,a,b,c=a+b\) of the additive group
\(\mathbb F_2^2\). Replace each edge of their complete graph by
a path, with separate interiors. Give the edges of differences
\(a,b,c\) lengths \(2,4,1\), respectively.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,
 dot/.style={circle,fill,inner sep=1.6pt}]
\draw (0,0) rectangle (4,2.4);
\draw (0,0)--(4,2.4) (0,2.4)--(4,0);
\foreach \x in {0,4}
  \foreach \y in {.6,1.2,1.8}
     \node[dot] at (\x,\y) {};
\foreach \y in {0,2.4} \node[dot] at (2,\y) {};
\node[dot,label=left:\(0\)] at (0,2.4) {};
\node[dot,label=right:\(a\)] at (4,2.4) {};
\node[dot,label=left:\(b\)] at (0,0) {};
\node[dot,label=right:\(c\)] at (4,0) {};
\end{tikzpicture}\par
\small The twelve vertices are the dots. The diagonals cross
without meeting. Translation by \(c\) exchanges the ends of both
diagonals.
\end{center}
The degree-three vertices and the path lengths recover the three
matchings. The image of \(0\) therefore determines an automorphism,
and all four translations extend uniquely. This is the full group.
Translations by \(a,b\) commute. Each reverses its own two paths,
both of even length, and interchanges disjoint paths of each other
length. Neither interchanges adjacent vertices. Both twists are
therefore symmetric and loopless. Their product still satisfies
\(\mathrm{(H1)}\), but its twist has a loop at each of the four
branch vertices. This refutes closure for the weaker test in
(145), leaving the isomorphism requirement on \(Z^*\) untouched.
\end{example}

\begin{example}[A central symmetry that changes the graph]
\label{tri:ex-five-switch}
Take the twelve nonzero columns over \(\mathbb F_5\) up to sign,
and join two when their determinant is \(\pm1\). At the class of
\((1,0)^t\) the neighbors have representatives \((j,1)^t\) in
cyclic order. This graph is connected, since independent columns
have a common neighbor by solving two determinant equations,
and proportional columns can be joined through an independent one.
The matrices of determinant \(\pm1\) modulo \(\pm I\) act faithfully
and transitively on ordered edges. They have order \(120\), the
number of ordered triangles. No automorphism fixing one ordered
triangle can move a vertex, since the two triangles at each edge
force one another and the links are connected. Thus these matrices
give the full group. Here faithfulness follows by testing the two
basis vectors and their sum.

A commuting permutation is determined by the image of the first
basis vector. Its unipotent stabilizer fixes only the two signed
classes on that line. Hence \(\widehat Z=\{1,\lambda\}\), where
\(\lambda x=2x\). Both elements preserve the original graph under
ordinary relabeling. Yet \(A_\lambda\) has determinant \(\pm2\),
and a matrix of determinant \(2\) carries \(A\) to \(A_\lambda\).
Thus \(Z^*=\widehat Z\), \(K=1\), and the quotient in (147) is
trivial on a family of size two. In particular it cannot serve
as the translation group in (151). The general determinant
construction returns in \S\ref{ivs:gauges}.
\end{example}

\subsection{When a union separates into surfaces}
\label{tri:sec-surface-union}

Start with triples \(F\) covering a nonempty vertex set \(S\).
Let \(A\) consist of all their two-element subsets. Assume that
every edge lies on exactly two faces. This is the starting point
of cote~79, scans~103--107, (1)--(19) \citep{GrothCote79}.
The incidence relations are membership in \(S\times A\) and
inclusion in \(A\times F\). Their composite is vertex--face
incidence, and the reverse relation in (5) lies in \(F\times A\).
The dual graph on \(F\) has an edge for each member of \(A\).
It is simple and trivalent. Two distinct triples cannot share
two different pairs.

\begin{proposition}[The two chain conditions]\label{tri:prop-chain-tests}
The components of this graph give connected triangulations on
the entire set \(S\), each with connected vertex links, exactly
under the following conditions.
\begin{enumerate}
\item From any face one can walk through shared edges to a face
containing any prescribed vertex.
\item If two faces through \(s\) can be joined in this way, they
can be joined through faces all containing \(s\).
\end{enumerate}
Conversely, a family of distinct connected triangulations on
\(S\) with connected links and two faces per edge arises as
these components exactly when the edge sets are pairwise disjoint.
\end{proposition}
\begin{proof}\label{tri:prop-chain-tests:proof}
Each edge belongs to one dual component, since it joins its two
faces. The first condition says that each component covers \(S\).
Within a component, faces through \(s\) correspond to edges of
the link. Two such faces share an edge precisely when the two
link edges meet. There are no isolated link vertices, so the
second condition says exactly that this link is connected.
Conversely each triangulation has connected dual graph. One can
pass between faces along a vertex path, moving within the link
at each intervening vertex. Disjoint edge sets keep these dual
graphs separate, and sharing even one edge prevents separation.
\end{proof}

On four vertices the two-face condition propagates from any one
face to all four triples, giving the tetrahedron. On five vertices
consider the two triangular bipyramids with poles \(a,b\) and
\(a,c\) on \(S=\{a,b,c,d,e\}\). Above the edge \(de\) the union
contains the faces with third vertex \(a,b,c\). Each bipyramid
separately satisfies the surface conditions. Thus the individual
conditions in (19) need the disjointness clause to recover the
original data.

\subsection{How many families have the same faces?}
\label{tri:sec-union}

Let \(\mathcal F\) be the union of the face sets of a family of
triangulations on \(S\). Joining faces that share an edge recovers
the members when distinct members have disjoint edge sets. Indeed
the dual graph of each member is connected and no adjacency crosses
between members. Does the group structure of
Proposition~\ref{tri:prop-translation} force such recovery?

In the terminology of cote~79, scans~130--134, take a connected
triangulated surface with all graph triangles filled, require
\(Z^*\) to commute and to form a group, and require this group to
be central in \(G\). These are the conditions
\(\mathrm{To}\,1\)--\(\mathrm{To}\,4\), imposing both forms of
\(\mathrm{To}\,3\) for clarity. We consider the whole associated
family \(\Pi\). Each graph in it determines its face set.

\begin{theorem}[Distinct families on a fixed set of faces]
\label{tri:thm-union}
Let \(n=2h\), with \(h\) even and \(h\ge4\). Take two poles and
the equator \(\mathbb Z/n\). For \(r=1,h-1\) set
\[
       F_r=\{\{p,i,i+r\}:p\in\{a,b\},\ i\in\mathbb Z/n\}.
\]
These two double cones form such a family. The number of families
on these same labels with face union \(\mathcal F=F_1\cup F_{h-1}\)
is
\[
            \begin{cases}
              36 & h=4,\\
              2^{h-2} & h\ge6 .
            \end{cases}
\]
The graph on the faces of \(\mathcal F\) given by shared edges is
connected. The group preserving the family has three free orbits on
the ordered triples of vertices of faces.
\end{theorem}

\sourcecredit{Grothendieck proposes recovery in (19)--(23) and
discusses frames in the margin at (25 bis)
\citep[cote~79, scans~134--137]{GrothCote79}. The equatorial
graph of the union is the wreath graph \(W(h,2)\) in the notation
of \citet[\S2, p.~220]{ivPW}. The counts below refer to whole
families on fixed labels.}

\begin{proof}\label{tri:thm-union:proof}
Write \(d=h-1\). Since \(d^2\equiv1\bmod n\), the two steps
give isomorphic \(n\)-cycles. As \(n\ge8\), every graph triangle
of either double cone is a face. Propositions~\ref{bt:prop-cent}
and~\ref{bt:prop-twist} give \(Z^*=\langle s,q\rangle\), where
\(s\) exchanges the poles and \(q\) adds \(h\) on the equator.
The two displayed members exhaust the twists. Every spoke from a
pole occurs in both, joining their connected dual graphs.

\paragraph{The family group.}
On the equator an isomorphism taking the step-one cycle to either
cycle has the form
\[
                 i\longmapsto ui+t,\qquad
                   u\in\{1,-1,d,-d\}.
\]
The images of \(0,1\) force the rest of the circuit. Each of these
maps preserves the pair of cycles since \(d^2=1\) modulo \(n\).
Degrees distinguish poles from equatorial vertices in either graph.
The independent exchange of poles therefore gives \(|G|=8n\).
Commuting with all translations forces a central element to be
a translation on the equator. Commuting also with negation leaves
only \(0,h\), and every multiplier fixes \(h\). Thus the center
is exactly \(Z^*\).

An ordered face has one pole and two consecutive equatorial vertices
for one of the two steps. The position of its pole cannot change.
Given two ordered faces with that position in common, their ordered
equatorial differences determine the unique multiplier, since both
differences are units in \(\{\pm1,\pm d\}\). The first equatorial
vertex determines \(t\), and the pole determines the exchange.
This proves the assertion about the three orbits.

\paragraph{The group preserving only the union.}
Every equatorial edge occurs with both poles. The graph \(W\) of
equatorial edges has steps \(\pm1,\pm d\). Group the vertices in
pairs \(P_i=\{i,i+h\}\), indexed modulo \(h\). There are all four
edges between \(P_i\) and \(P_{i+1}\) and no others. A pole has
degree \(n\) in the graph of the union, an equatorial vertex degree
six. Thus \(\operatorname{Aut}(\mathcal F)\) has order
\(2|\operatorname{Aut}(W)|\).

For \(h\ge6\), the pairs \(P_i\) are exactly the classes of equal
open neighborhoods in \(W\), since distinct vertices of the
\(h\)-cycle have distinct neighbor sets. One can flip the pairs
independently and act by any dihedral symmetry on their cycle.
For \(h=4\), the graph is \(K_{4,4}\) on even and odd vertices, so
the classes have size four. Hence
\[
 |\operatorname{Aut}(W)|=
 \begin{cases}
  2(4!)^2 & h=4,\\
  2^h\,2h & h\ge6 .
 \end{cases}
\]

\paragraph{Why the orbit gives the whole count.}
Consider any member of any family with this same union. A triangle
on an equatorial edge forces the triangle on that edge with the
other pole, since those are the only two available faces. Every
equatorial vertex occurs, so the link at either pole is the same
cycle through all \(n\) vertices. The member is a double cone.
A relabeling carrying \(F_1\) to this member carries the entire
associated family to its family, because conjugation transports the
centralizer and the defining twist test. It therefore preserves
\(\mathcal F\). All the families in question constitute one
\(\operatorname{Aut}(\mathcal F)\)-orbit with stabilizer \(G\).
Division by \(8n\) gives the two counts.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \x/\seq/\titleline in {0/{0,1,2,3,4,5,6,7}/1,5.4/{0,3,6,1,4,7,2,5}/3}{
  \begin{scope}[xshift=\x cm]
  \foreach \lab [count=\i from 0] in \seq {
    \node[inner sep=2pt] (v\i) at ({90-45*\i}:1.38) {\(\lab\)};
  }
  \foreach \i/\j in {0/1,1/2,2/3,3/4,4/5,5/6,6/7,7/0}
    {\draw[semithick] (v\i)--(v\j);}
  \node at (0,0) {step \(\titleline\)};
  \end{scope}
}
\end{tikzpicture}
\par\small
For \(n=8\) every even--odd pair occurs once across the two
circuits. Each equatorial edge gives a triangle at each pole.
\end{center}

In this example swapping \(0\) and \(2\) preserves the union but
takes the step-one circuit to neither displayed circuit. It keeps
the edge \(34\) and takes \(23\) to \(03\). Equivalently, one can
count the \(4!\,3!/2=72\) unoriented alternating circuits starting
at a fixed even vertex. The complement of each is another such
circuit, as one sees by labeling in circuit order. Pairing them
gives \(36\) again.

\paragraph{The scope of the obstruction.}
The proposed condition \(\mathrm T\,1\) on the \emph{union}
requires two faces on each edge. Every spoke here has four. Thus
\(\mathrm T\,1\) is an extra restriction on the families just
considered. Under that restriction the component rule does recover
a family of distinct members. If two members use a common edge,
they have the same two faces there. Repeating across every edge of
each common face makes the members coincide by dual connectivity.

Simple transitivity on frames needs a further hypothesis even
when \(\mathrm T\,1\) holds. The double cone on a pentagon has
a singleton family by Proposition~\ref{bt:prop-twist}. Its center
is generated by the pole exchange, so it satisfies the centrality
condition, and every edge is on two faces. Its group of order
\(20\) cannot be transitive on its \(60\) ordered faces. Both
examples precede the equal-valence condition \(\mathrm{To}\,5\)
on scan~137.
\section{Powers of the link polygons}
\label{tri:sec-link-powers}

Return to constant valence \(n\ge3\). A link has a successor
permutation \(\omega\) once we orient it. For a unit \(k\bmod n\),
join each vertex to its \(k\)-th successor. This gives another
polygon, independent of the chosen orientation. Grothendieck uses
this operation first to describe a given surface and then to ask
whether it constructs one
\citep[cote~79, scans~137--143 and~187--188]{GrothCote79}.
The second question is more delicate. A common rule for every
polygon need not give the right number of faces on a single edge.

\subsection{The exponent of a twist}

Put \(U_n=(\mathbb Z/n)^\times/\{\pm1\}\).
The action of \(U_n\) on unoriented polygons on a fixed set of
\(n\) labels is free. Indeed the only two successor permutations
of the new polygon are \(\omega^k,\omega^{-k}\), so equality of
two powers forces equality of the exponents up to sign.
Two polygons are in the same orbit exactly when their rotations
generate the same cyclic subgroup of the symmetric group, since
generators of that subgroup are the unit powers of \(\omega\).

Write \(\mathcal E=\{N_A(x):x\in S\}\). While every graph
triangle is a face, each \(E\in\mathcal E\) has a well-defined
polygon \(P_E\), the graph induced by \(A\) on \(E\).
Writing \(e(P)\) for the edges of a polygon, we have
\[
                       A=\bigcup_{E\in\mathcal E} e(P_E)
\]
as sets of unordered edges. Each edge occurs at the two centers
opposite it in its incident faces. The two centers give distinct
sets \(E\) except on the octahedron by Lemma~\ref{bt:lem-double-cone}.
There, the centers are antipodes and give just one such set.
The coproduct on scan~141 would retain the extra label \(E\).
For a graph one must take the image after forgetting that label.

\paragraph{Counting with the center retained.}\label{tri:marked-count}
This distinction explains two counts on cote~79, scans~283
and~291 \citep{GrothCote79}. For the moment take any finite
simple graph of constant valence \(n>0\) with a group of order
\(N\) acting simply transitively on its directed edges. There
are \(N/n\) vertices and \(N/2\) edges. If each edge belongs
to \(q\) chosen triangular faces, then counting their sides gives
\[
                        3|F|=qN/2.
\]
We use the incidence count following the exclamation mark on
scan~283. For the Farey maps compare the two sides per edge
and \(N/3\) faces in \citet[p.~42]{SingermanStrudwick2020}.

For \(q=1\) there are \(N/6\) faces. If the group preserves
the chosen faces, they form a single orbit with stabilizer of
order six, since every directed edge specifies its face.
Preservation matters. On \(K_7\) the affine maps of
\(\mathbb F_7\) act simply transitively on directed edges.
The seven translates of \(\{0,1,3\}\) cover every edge once,
as the six directed differences exhaust the nonzero elements.
Yet negation sends this triangle to \(\{0,6,4\}\), outside the
family.

Now use \emph{all} graph triangles. Let \(\alpha\) count common
neighbors of the ends of an edge and \(\beta\) edges induced
on the neighbors of one vertex. Transitivity makes both counts
constant. Counting pairs consisting of an edge and a center
whose star contains both its ends gives
\[
                  (N/2)\alpha=(N/n)\beta.
\]
Suppose a cyclic rotation of order \(n\) permutes the neighbors
transitively and preserves the induced edges. If \(\alpha=1\),
the resulting \(n/2\) edges form a matching, since each neighbor
has degree one there. The partner map commutes with the rotation,
so it is a power of it, necessarily the half-turn. We get \(n\)
directed diameters. If \(\alpha=2\) we get \(n\) edges and a union
of cycles. To conclude that we have one polygon we still need
connectedness of the link.

\paragraph{Transporting an exponent.}\label{tri:transport-exponent}
Return to the surface and its family \(\Pi\). Write
\(T_\lambda(B)(s,u)=B(s,\lambda^{-1}u)\) for ordered inputs,
using braces for the resulting unordered edges when this is a
simple graph. This distinguishes the two notations mixed on
scan~285. The condition \(\mathrm{(H1)}\) gives symmetry for
\(T_\lambda(A)\), and direct substitution gives
\[
 T_\lambda T_\mu(A)=T_{\lambda\mu}(A),\qquad
 N_{A_\lambda}(\lambda s)=N_A(s).
\]
Thus \(s'=\lambda s\) answers the existence question of scan~284
for every member \(A_\lambda\) of this family. Changing both
ends instead gives \(T_{\lambda^2}(A)\) by
\eqref{tri:eq-square}. These are the operations on scans~283,
287 and~296. For the corresponding square in the action on
displacements see \S\ref{ivs:star-origins}.

\begin{proposition}[The uniform exponent]\label{tri:prop-uniform}
Suppose \(Z=Z^*\) is a group and is central in the family group
\(G\) of Proposition~\ref{tri:prop-translation}. Assume
Grothendieck's \(\mathrm{To}\,6\): for each \(\lambda\in Z\) there
is a single \(\nu(\lambda)\in U_n\) such that at every \(x\) the
link of \(\lambda x\) for \(A_\lambda\) is the
\(\nu(\lambda)\)-th power of the link of \(x\) for \(A\), on
the same labels. Then there is an injective homomorphism
\[
                      Z/K\ \lhook\joinrel\longrightarrow\ U_n,
         \qquad \lambda K\longmapsto\nu(\lambda).
\]
In particular \(\nu(\lambda^{-1})=\nu(\lambda)^{-1}\).
\end{proposition}
\sourcecredit{See \citep[Theorems~59.6--59.7, pp.~304--306]{Hua2026}
for the polygon action, uniqueness, vertex transport and conditional
injectivity. The multiplication argument uses centrality and
transitivity on the family. Compare the questions in cote~79,
scans~141, 287, 291 and the unfinished definition on scan~296
\citep{GrothCote79}.}

\begin{proof}\label{tri:prop-uniform:proof}
The neighbor identity \(N_{A_\lambda}(\lambda x)=N_A(x)\)
gives the common labels. Freeness on one polygon gives uniqueness
of the exponent, and taking the union above recovers \(A_\lambda\)
from that exponent. Thus two parameters have the same exponent
exactly when they give the same graph, equivalently when they agree
modulo \(K\).

To compose two changes we need the rule for the second change
\emph{at the intermediate graph}. Take \(f\in G\) carrying \(A\)
to \(A_\mu\). Because \(f\lambda=\lambda f\),
\eqref{tri:eq-transport} sends \(A_\lambda\) to \(A_{\lambda\mu}\).
Relabeling a polygon conjugates its successor and therefore commutes
with taking powers. Hence the change by \(\lambda\) at \(A_\mu\)
uses the same exponent as at \(A\). On the common set
\[
      N_A(x)=N_{A_\mu}(\mu x)
             =N_{A_{\lambda\mu}}(\lambda\mu x)
\]
the successive exponents are \(\nu(\mu)\) and \(\nu(\lambda)\).
Freeness now gives
\(\nu(\lambda\mu)=\nu(\lambda)\nu(\mu)\), as claimed.
\end{proof}

The exponent \(5\) in Proposition~\ref{prop:tri-actions} gives an
example at valence twelve. At valence four the octahedral antipode
and the identity give the same polygon at the displaced centers.
The quotient in the proposition removes precisely this ambiguity.
Surjectivity is the separate axiom \(\mathrm{To}\,7\) on
scan~143, (38) \citep{GrothCote79}.

\subsection{The two surfaces of valence five}

By \citet[Lemma~3.1(iii) and Remark~3.2, pp.~4--5]{DattaGupta2017},
a connected triangulated surface without boundary of constant
valence five is either the icosahedral sphere or the six-vertex
projective plane. The classification requires no assumption that
the surface is finite. Both illustrate the nontrivial power
\([2]\in U_5\) on scan~142, in different ways.

On the sphere use the twelve nonzero columns over \(\mathbb F_5\)
modulo sign as in Proposition~\ref{bt:prop-icosahedral-column-realization}.
Edges have determinant \(\pm1\). At the class of the first basis
vector the neighbors \([(i,1)^t]\) form a pentagon in index order.
Its diagonals have determinant \(\pm2\). Any two columns with
determinant \(\pm2\) lie in some such link, since one can solve
for a column having determinant \(1\) with both. Changing basis
with determinant one gives the same calculation at every center.
Thus the union of the powered links gives the graph of determinant
\(\pm2\). It is obtained either by changing one endpoint by the
antipode \([v]\mapsto[2v]\) or by relabeling both endpoints by
\(\operatorname{diag}(2,1)\).

\begin{example}[The other ten triangles]\label{tri:ex-hemi}
On \(\mathbb P^1(\mathbb F_5)=\{\infty\}\cup\mathbb F_5\), take
\[
        \{\infty,i,i+1\},\qquad \{i,i+1,i+3\}
        \quad (i\bmod 5).
\]
Each pair occurs twice. At infinity the link is the index pentagon,
and at \(0\) it is the cycle \((\infty,1,3,2,4)\).
Translations give the remaining links, so the classification just
cited identifies this surface. Its graph is \(K_6\), with twenty
graph triangles. Only ten are faces. Proposition~\ref{bt:prop-triangle-types}
gives an intrinsic test for these ten. Take the product of the
three successive determinants of representatives and check
whether it is a square in \(\mathbb F_5^\times\).

Taking the diagonals at every vertex now selects exactly the
complementary ten triples. Indeed the missing pairs in each link
are precisely those making a missing triple with its center. The
complementary links are again pentagons. Multiplication by \(2\)
fixing infinity carries the displayed faces to these complementary
faces. The ordinary union of all link edges, however, remains
\(K_6\) in both cases.

Even the full simplicial symmetry group has trivial permutation
centralizer. The translations and \(z\mapsto-1/z\) preserve the
list. For the latter map the permutation is
\((\infty\ 0)(1\ 4)\), fixing \(2,3\). These maps generate
\(\operatorname{PSL}_2(\mathbb F_5)\), by upper and lower
elementary row operations. This is the order-sixty group \(A_5\)
of Proposition~\ref{bt:prop-five-projective-comparison}.
A point stabilizer embeds in the dihedral group of its link, since
the link contains all other vertices. Thus \(6\cdot10=60\) is
also an upper bound. A commuting permutation must fix infinity,
the unique common fixed point of the translations. Transitivity
then makes it the identity. The change of faces here consequently
exists beyond the hypotheses of Proposition~\ref{tri:prop-uniform}.
\end{example}
\subsection{An edge with too few triangles}
\label{tri:sec-no-power}

Given a triangulation of constant valence \(n\), form \(A^{(k)}\)
by taking the union of the edges of all its link polygons after
raising each to the power \(k\). Condition \(\mathrm{To}\,6\)
describes the outcome when a suitable twist is already known.
On scan~143 Grothendieck asks whether the new graph always supports
a triangulation for three specific choices. The word qualifying
the surface as regular is struck out there
\citep[cote~79, scans~141--144]{GrothCote79}.

\begin{theorem}[Three failures of the polygon construction]
\label{tri:thm-no-power}
For each of the following choices there is a connected, closed,
orientable simplicial surface of valence \(n\), with every graph
triangle a face, for which \(A^{(k)}\) cannot be the graph of any
closed triangulated surface. The counts are those of the original
surface. The last column gives all common neighbors of the endpoints
of the indicated new edge, in the labeling below.
\[
\begin{array}{c|c|c|c|c}
 n& k &(V,E,F)&\text{edge of }A^{(k)}&\text{common neighbors}\\ \hline
 7&2&(48,168,112)&0,\ 20&\varnothing\\
 8&3&(48,192,128)&0,\ 31&\{32\}\\
10&3&(72,360,240)&0,\ 37&\{38\}
\end{array}
\]
\end{theorem}
\sourcecredit{The bases are the Farey maps of
\citet[Lemma~4 and Theorem~5, pp.~44--45]{SingermanStrudwick2020}.
We use the open neighbor polygon, omitting the center from their
star. The triangle hypothesis in the conditional result of
\citep[Theorem~59.7(3), pp.~304--305]{Hua2026} is material here.
The examples below answer the question with constant valence.
No flag transitivity of these covers is assumed.}

\begin{proof}\label{tri:thm-no-power:proof}
An edge in a closed simplicial surface must have two distinct
third vertices. We construct a two-sheeted cover on which the two
possible third vertices downstairs fail to give enough lifts.

\paragraph{The base and its numbering.}
List the pairs \((a,b)\) in \(\{0,\ldots,n-1\}^2\) with
\(\gcd(a,b,n)=1\), keeping the lexicographically smaller of a
column and its negative modulo \(n\). Number these columns \(v_i\)
in lexicographic order, starting at \(0\). Join \(i,j\) for
\(\det(v_i,v_j)=\pm1\bmod n\) and fill all graph triangles.
Every primitive column can be completed to a determinant-one
matrix. At \([(1,0)^t]\) the neighbors are \([(t,1)^t]\)
in cyclic order, since two are adjacent exactly when their indices
differ by \(\pm1\). This proves the link assertion everywhere.
These are connected orientable surfaces by the Farey construction.
There are \(24,24,36\) vertices respectively, by counting primitive
pairs and dividing by two.

\paragraph{The covers.}
For each \(n\) mark the base edges on the corresponding line
below. Write \(i{:}j\) for the unordered pair \(\{i,j\}\).
Each list is cyclic, including across line breaks.
\[
\begin{array}{c|l}
7&0{:}3,\ 3{:}4,\ 4{:}11,\ 11{:}19,\ 14{:}19,\ 8{:}14,\\
 &9{:}14,\ 9{:}20,\ 9{:}22,\ 9{:}16,\ 3{:}9\\[2pt]
8&0{:}2,\ 2{:}3,\ 3{:}10,\ 10{:}16,\ 10{:}19,\ 6{:}19,\ 6{:}22,\ 17{:}22,\\
 &8{:}17,\ 8{:}12,\ 9{:}12,\ 9{:}18,\ 9{:}23,\ 9{:}20,\ 9{:}13,\ 2{:}9\\[2pt]
10&0{:}2,\ 2{:}3,\ 3{:}12,\ 12{:}19,\ 19{:}34,\\
  &14{:}34,\ 25{:}34,\ 16{:}25,\ 11{:}16,\ 2{:}11
\end{array}
\]
Consecutive marked edges span a triangle, and these triangles are
distinct, by the determinant test. Hence the predecessor and successor
of a marked edge account for both its incident faces. In particular
each face has zero or two marked edges. The indicator \(c_{ij}\)
of the marks is a cocycle over \(\mathbb F_2\).

Label the lift of \(i\) on sheet \(b\in\mathbb F_2\) by \(2i+b\).
Along \(ij\) pass from sheet \(b\) to \(b+c_{ij}\).
The cocycle identity closes both lifts of each face. Conversely
a graph triangle upstairs projects to a graph triangle downstairs,
so these lifts exhaust the graph triangles. Each link maps
isomorphically to its base link. The following base walks change
sheets, proving connectedness:
\[
\begin{array}{c|l}
7 &0,3,18,6,0\\
8 &0,2,10,6,0\\
10&0,2,12,7,0 .
\end{array}
\]
The lifted orientation and the doubled face counts give the
surfaces in the statement.

\paragraph{The two candidates.}
Downstairs a powered edge \(ij\) has determinant \(\pm k\), by
the cyclic order in the first paragraph. Conversely, if this
determinant is \(\pm k\), the two columns form a basis, since \(k\)
is a unit. The possible old centers \(s\) of the edge solve
\[
             \det(v_i,v_s)=\pm1,\qquad
             \det(v_j,v_s)=\pm1.
\]
There are exactly two solutions modulo simultaneous sign. They are
primitive, and the same cyclic order shows that both contribute the
edge. In the cover the possible sheet differences on \(ij\) are
therefore exactly
\[
       D_{ij}=\{c_{is}+c_{sj}:s\text{ is one of these two centers}\}.
\]
Indeed the lift of the old link is determined by the sheet at
its center. The sheet at each endpoint differs from that sheet
by the mark on its spoke.

Write the new edge in the table as \(0,2j+b\).
Its projected endpoints have just two common neighbors \(t\) in
the powered base graph. Solve the same pair of determinant equations
with right sides \(\pm k\) in place of \(\pm1\).
Over \(t\) a common neighbor must have sheet in
\(D_{0t}\cap(b+D_{jt})\). Here are all the data, with \(B=\{0,1\}\).
\[
\begin{array}{c|cc|c|c|cc|c}
 n&j&b&D_{0j}&t&D_{0t}&b+D_{jt}&\text{lift}\\ \hline
 7&10&0&\{0\}&11&\{1\}&\{0\}&--\\
  &  & &     &16&\{1\}&\{0\}&--\\
 8&15&1&B&14&\{0\}&\{1\}&--\\
  &  & & &16&\{0\}&B&32\\
10&18&1&B&17&\{0\}&\{1\}&--\\
  &  & & &19&\{0\}&B&38
\end{array}
\]
For example, at \(n=8\) the old centers for \(0,15\) are \(2,8\).
The paths via them have respectively one and zero marked edges.
For \(t=16\) the centers for \(0,16\) are \(3,5\), and those
for \(15,16\) are \(1,10\). Only sheet zero works at both ends.
The three indicated edges thus have fewer than two possible third
vertices, even if one is free to choose the faces anew.
\end{proof}

At valence seven the new graph still has valence seven everywhere.
Even this local count misses the obstruction. The program
\texttt{verify\_link\_powers.py} computes the new edges both by
walking the lifted cycles and by solving the two determinant
conditions.
\section{The orientation character of a family}
\label{tri:sec-orient}

An unoriented polygon records a step only up to sign. On an oriented
surface we can read the sign by walking around a vertex. There are
two questions. Does the walk give the same answer at every vertex?
Does the resulting signed character still take a scalar to its
square? The first answer is yes for a regular orientable family.
The second is yes at odd valence. At valence twelve the answer can
depend on the surface, even with all eight axioms of cote~79.

\subsection{One direct group for all the triangulations}

Let \(A\) be the graph of a connected triangulated surface without
boundary, with finite links and every graph triangle a face. Assume
the surface is orientable and its full group \(G_0\) is transitive
on flags. These are the two parts of \(\mathrm{To}\,8\).
The common valence is \(n\ge3\). Recall from
\S\ref{tri:sec-link-powers} that \(U_n\) denotes the group of units
modulo sign. We write \(L_n=(\mathbb Z/n)^\times\).

For now take \(\Pi\) to be the family of all admissible twists
from Theorem~\ref{tri:thm-common}. In particular the full group
of each member is the same permutation group \(G_0\).
Write \(G\) for the group permuting the members by relabeling.

\begin{proposition}[The common orientation character]\label{tri:prop-direct}
Every member of \(\Pi\) gives the same orientation character
\(G_0\to\{\pm1\}\). Its kernel \(H\) acts simply transitively
on the directed edges of each member. Moreover, conjugation by
\(G\) acts trivially on the abelianization of \(G_0\).
\end{proposition}
\sourcecredit{Grothendieck raises the orientation question on
cote~79, scan~120, and proves agreement on scans~150--151,
(55)--(56) \citep{GrothCote79}. For the flag involutions compare
\citet[\S2, pp.~45--46]{Jones1985} and
\citet[pp.~559--560]{ivWilson79}. We compose from right to left.
The argument below uses the stabilizer at a fixed vertex and also
settles the permutation of characters considered on scans~147--149.}

\begin{proof}\label{tri:prop-direct:proof}
Fix a flag consisting of a vertex \(s\), an edge \(st\) and a face.
By Lemma~\ref{lem:tri-flag-bound} the action on flags is free.
Let \(\tau_0,\tau_1,\tau_\infty\) be the unique symmetries taking
this flag to the one obtained by changing just the vertex, the edge
or the face, respectively. These are elements of the symmetry
group, specified by their effect at the chosen flag. The switches
on \emph{all} flags commute with symmetries. Consequently the three
symmetries are involutions and generate \(G_0\), by connectivity of
the flag graph. Each reverses orientation. In the convention of
(40)--(41) on scan~144 their even products
\[
  \rho_0=\tau_\infty\tau_1,\qquad
  \rho_1=\tau_0\tau_\infty,\qquad
  \rho_\infty=\tau_1\tau_0
\]
generate the direct group, have orders \(n,2,3\) and satisfy
\(\rho_0\rho_\infty\rho_1=1\). Indeed the alternating switches
traverse the \(2n,4,6\) flags at the vertex, edge and face,
respectively. The stabilizer of \((s,t)\) consists of the identity
and \(\tau_\infty\). Either incident face can thus be selected
by a change of sign, proving the assertion on directed edges.

The stabilizer of \(s\) in \(G_0\) acts faithfully as the full
dihedral group on the link in every member. Its rotation subgroup
is intrinsic. It is the only cyclic subgroup of order \(n\), since
every element outside it is an involution. Hence any two orientation
characters agree on \(\tau_1,\tau_\infty\). Their quotient is trivial
also on \(\tau_0\), since \((\tau_1\tau_0)^3=1\).

In the abelianization the images of \(\tau_0,\tau_1\) coincide.
Thus \(\rho_0,\tau_\infty\) generate there, with orders dividing
two. If \(n\) is odd the image of \(\rho_0\) is trivial.
For \(f\in G\) write \(f\cdot A=A_\lambda\). After multiplying on
the left by a member of \(H\), arrange that \(fs=s\) and
\(ft=\lambda t\), using the directed edge \((s,\lambda t)\) of
\(A_\lambda\). This affects conjugation on \(G_0\) only by an
inner automorphism. Now \(f\tau_\infty f^{-1}\in G_0\) is the
nonidentity element fixing \(s,\lambda t\). It equals
\(\tau_\infty\), since \(\lambda\) commutes with \(G_0\).
And \(f\rho_0 f^{-1}\) generates the rotation subgroup at \(s\).
When \(n\) is even the exponent of any such generator is odd.
Both images in the abelianization are therefore fixed.
\end{proof}

The reflection relations alone give \(C_2\) in odd valence and
\(C_2^2\) in even valence after abelianization. Indeed either sign
can be assigned to \(\tau_0,\tau_1\) together, and in even valence
either sign independently to \(\tau_\infty\). The actual map
can impose further relations. The orientation character ensures
at least one factor \(C_2\). Thus the even equality in (51) on
scan~147 requires a check for the particular quotient.

\paragraph{The generator and the two orientations.}
For a regular orientable member let \(\mu\) be its pair of
orientations. The intrinsic cyclic group in (28) on scan~110 is
\[
   \bigl(\mu\times\mathbb Z/n\bigr)/
           \bigl((\omega,j)\sim(-\omega,-j)\bigr)
       \ \longrightarrow\ H_s,\qquad
          [\omega,j]\longmapsto r_{\omega,s}^{\,j}.
\]
Here \(r_{\omega,s}\) takes each neighbor to its positive
successor. To add two classes first write them using the same
orientation. Replacing that orientation negates both exponents,
so the sum is well defined. The map is an isomorphism by the
dihedral calculation. This explains the two roles of sign on
scans~108--110.

\paragraph{Two numberings of the hypotheses.}
In the earlier account on scans~115--129, \(T_0\,5\) imposes
isomorphism for every twist in the proposed group \(Z'\), and
\(T_0\,6\) requires commutation with the full group. Here is the
short proof on scan~120 of the common group in that setting.
\label{tri:par-special-group}
The direct group acts simply transitively on the new directed edges,
by the equivariant bijection \((s,t)\mapsto(s,\lambda t)\).
In \(G_0\) the stabilizer of such an edge therefore has order two.
Its nonidentity element must exchange the two new incident faces,
since fixing either would fix a flag. Thus \(G_0\) acts transitively
on the new flags and is the whole group, by propagation. This proof
does not count the vertices.

When every member of the full permutation centralizer is allowed,
the existence of a commuting endpoint change as in (45) on
scans~121--122, tested on all \((s,t)\in S^2\), defines an
equivalence relation on these
special structures. All members have the same centralizer. Inverse
changes and composites are again changes by that group. Away from
the octahedron the action is faithful, so the linear part in
Proposition~\ref{tri:prop-translation} is trivial exactly when the
family group centralizes the scalars. This is \(T_0\,7\) on
scan~128. The later \(\mathrm{To}\,7\) on scan~143 concerns the
surjectivity of the polygon exponent.

\subsection{How to keep the sign}

Suppose now that \(Z=Z^*\) is a group and is central in \(G\).
Exclude the octahedron temporarily. The stars distinguish their
centers by Lemma~\ref{bt:lem-double-cone}, so \(K=1\) in
Proposition~\ref{tri:prop-translation}. Write \(\delta:G\to Z\)
for its translation homomorphism. In particular
\(\delta(\lambda)=\lambda^2\) for \(\lambda\in Z\).
The set \(\vec\Pi\) consists of the members of \(\Pi\) each equipped
with either of its two orientations.

\begin{theorem}[Transport of oriented links]\label{tri:thm-signed}
The uniform power required in \(\mathrm{To}\,6\) is automatic
under these hypotheses. Let \(\nu:Z\hookrightarrow U_n\) be the
resulting injection and put
\[
       L=\{u\in L_n:[u]\in\nu(Z)\},\qquad
       \lambda_u=\nu^{-1}([u]) .
\]
Then \(\vec\Pi\) is a torsor under \(L\). Transport defines a
surjective character
\[
  1\longrightarrow H\longrightarrow G
    \xrightarrow{\ \chi\ } L\longrightarrow 1,\qquad
        [\chi(g)]=\nu(\delta(g)).
\]
In particular \(L=L_n\) under \(\mathrm{To}\,7\). There is a
character \(\epsilon:Z\to\{\pm1\}\) such that
\begin{equation}\label{tri:eq-signed}
           \chi(\lambda_u)=\epsilon(\lambda_u)u^2 .
\end{equation}
\end{theorem}
\sourcecredit{Cote~79, scans~144--146 and~150--152,
(42)--(48), (55)--(61) \citep{GrothCote79}. The sign in
\eqref{tri:eq-signed} concerns the diagonal arrow of (60).
It is distinct from the action on the abelianization in (54).}

\begin{proof}\label{tri:thm-signed:proof}
In an oriented member \(P\), write \(r_{P,s}\in H\) for the unique
rotation carrying each neighbor \(t\) to the next neighbor in the
positive link. Thus \((s,t,r_{P,s}t)\) is positive. We can compare
these elements of \(H\) directly. If \(P\) has graph \(A\) and
\(P'\) has graph \(A_\lambda\), then
\[
       N_{A_\lambda}(\lambda s)=N_A(s),\qquad
       H_{\lambda s}=H_s .
\]
The first equality is the definition of the twist with (H1),
and the second uses commutation. The two positive rotations generate
this same cyclic group. There is a unique \(u\in L_n\) with
\[
                   r_{P',\lambda s}=r_{P,s}^{\,u}.
\]
It is independent of \(s\), by conjugating with the transitive group
\(H\), direct in both members. Reversing either orientation negates
\(u\), so its class gives the required uniform power.
Proposition~\ref{tri:prop-uniform} gives the injection \(\nu\).

Relabeling by an element of \(G\) commutes with \(\lambda\) and
conjugates both rotations. Hence the same comparison works from
any member to its twist by \(\lambda\). For \(u\in L\) define
\(uP\) by using the member twisted by \(\lambda_u\) and choosing
its unique orientation with
\begin{equation}\label{tri:eq-rotation}
              r_{uP,\lambda_u s}=r_{P,s}^{\,u}.
\end{equation}
Two successive steps use the same neighbor set and multiply the
exponents. This gives an action, simply transitive because the
underlying members form a \(Z\)-torsor and the two choices of sign
give opposite orientations. The action of \(G\) commutes with this
one and is transitive, since the stabilizer of each graph contains
a reflection. It therefore acts by all translations of the torsor.
The translation of \(g\) is \(\chi(g)\). Its kernel consists of
the direct symmetries of one member. Forgetting the orientation
gives the displayed reduction of \(\chi\). Applying it to
\(\lambda_u\) yields \eqref{tri:eq-signed}, since the square is
independent of the choice of lift of \([u]\), and both sides before
taking their quotient are homomorphisms in \(\lambda_u\).
\end{proof}

On the octahedron the antipode is ineffective on the set of graphs
under twisting. Use the trivial group for that torsor. There is a
single graph and \(L_4=\{\pm1\}\) acts on its two orientations.
The character on the full symmetry group is the orientation
character. The antipode reverses orientation under ordinary
transport, as one sees on the boundary of the octahedron in
three-space.

\subsection{Why the sign is positive in odd valence}

\begin{proposition}[Two consecutive units]\label{tri:prop-odd}
In Theorem~\ref{tri:thm-signed}, suppose \(i,i-1\in L\). Then
\(\chi(\lambda_i)=i^2\). In particular the square formula holds
throughout \(Z\) when \(n\) is odd and \(\mathrm{To}\,7\) holds.
\end{proposition}

\begin{proof}\label{tri:prop-odd:proof}
Fix \(P\) with graph \(A\), put \(r_s=r_{P,s}\), and write
\[
             c_i=\chi(\lambda_i),\qquad
             v_i=i/c_i\in\{i^{-1},-i^{-1}\}.
\]
Transporting the rotation at \(\lambda_i s\) by \(\lambda_i\)
leaves the group element unchanged, since it is in \(H\).
Its new center is \(\lambda_i^2s=\lambda_{c_i}s\). Applying
\eqref{tri:eq-rotation} to \(c_i\) gives
\begin{equation}\label{tri:eq-centers}
                        r_{\lambda_i s}=r_s^{c_i}.
\end{equation}

Choose a neighbor \(t\) of \(s\), set \(x=r_s\), and let \(a\in H\)
exchange the ends of the edge. Write \(p_j=x^jt\). We first compute
the action of \(a\) at unit indices. In the oriented member \(iP\)
the directed edge \((\lambda_i s,t)\) has positive third vertex
\(p_i\). Computing it at the other end requires the preceding
neighbor, so
\[
 p_i=r_{iP,t}^{-1}\lambda_i s
    =r_{\lambda_i^{-1}t}^{-i}\lambda_i s
    =\lambda_i r_t^{-v_i}s
    =\lambda_i a p_{-v_i}.
\]
Here \(r_t=axa\), and \eqref{tri:eq-centers} gives the third
equality. Thus \(a p_i=\lambda_i p_{-v_i}\).

Now \(xa\) cycles the vertices of a face, so
\(a x a=x^{-1}a x^{-1}\). Indeed \(xa\) sends \(s\) to \(p_1\)
and \(t\) to \(s\), preserving orientation, and the action on
directed edges is free. Evaluate the relation at \(p_i\), using
the preceding formula at both \(i\) and \(i-1\). It gives
\[
         \lambda_i a p_{1-v_i}
            =\lambda_{i-1}p_{-1-v_{i-1}} .
\]
Apply \(a\) once more. Since every \(a p_j\) is adjacent to \(t\),
the two old neighbors \(t,p_{1-v_i}\) of \(s\) are joined in
\(A_{\lambda_{i-1}\lambda_i^{-1}}\). On this very set the polygon
step is \([(i-1)/i]\). Consequently
\[
                     1-v_i=\pm(1-i^{-1})\pmod n .
\]
The choice \(v_i=-i^{-1}\) would force \(2=0\) or \(2i^{-1}=0\)
modulo \(n\). This proves the first assertion.

For odd \(n\), the units \(i\) with \(i-1\) a unit generate \(L_n\).
In fact, for a unit \(w\) equal to \(1\bmod 3\) when \(3\mid n\),
choose \(b\) avoiding \(0,1,w^{-1}\) at every prime divisor of
\(n\). This is possible even at three, and the Chinese remainder
theorem combines the choices. Both \(b\) and \(wb\) qualify.
Their quotient gives \(w\). The remaining units are obtained by
multiplication by \(-1\), which itself qualifies.
\end{proof}

\subsection{Two links on twelve neighbors}
\label{tri:sec-axes}

\begin{counterexample}[The signed square at valence twelve]
\label{tri:ex-axes}
There is a pair of triangulations satisfying
\(\mathrm{To}\,1\)--\(\mathrm{To}\,8\) with
\[
  n=12,\qquad Z=\{1,\lambda\},\qquad
  \nu(\lambda)=[5],\qquad \chi(\lambda)=-1\ne5^2\pmod{12}.
\]
Each has \(54\) vertices and genus \(28\). Its direct group has
trivial center. In particular \(\mathrm{To}\,7\) and regularity
do not suffice for the diagonal of (60) on scan~152.
\end{counterexample}
\sourcecredit{The underlying map is R28.1 in the census of
\citet[entries R28.1--R28.2]{ivConder101}. We identify it by
the defining relations below. The question about scalar transport
is Grothendieck's \citep[cote~79, scans~151--153]{GrothCote79}.
Compare Proposition~\ref{prop:tri-actions}, where the same valence
and unoriented exponent give the other sign.}

\begin{proof}\label{tri:ex-axes:proof}
Write \(e,f,g\) for the standard ordered basis of
\(V=\mathbb F_3^3\). A vertex is a directed coordinate line,
specified by
\[
   (v,p),\qquad v\in\{\pm e,\pm f,\pm g\},\qquad
             p\in V/\langle v\rangle .
\]
Thus \(p\) denotes position and \(v\) distinguishes the two
directions on a line. Join \((v,p)\) to \((w,q)\) when
\begin{equation}\label{tri:eq-offset}
                  \det(v,w,q-p)=1 .
\end{equation}
The determinant is independent of representatives and symmetric
in the two lines. Denote this graph by \(A_+\), and the graph for
right side \(-1\) by \(A_-\). The two permutations
\[
              \lambda(v,p)=(-v,p),\qquad J(v,p)=(v,-p)
\]
have different effects. Changing just one endpoint by \(\lambda\)
gives \(A_-\), while changing both endpoints by \(\lambda\)
preserves \(A_+\). Changing both by \(J\) gives \(A_-\).

\paragraph{The link and the orientation.}
Take \(s=(e,0)\), \(t=(f,g)\). Translations and determinant-one
signed permutation matrices act on lines and preserve
\eqref{tri:eq-offset}. They act simply transitively on the directed
edges. Indeed the two directions of an edge determine the linear
part taking \(e,f\) to them, since the third column is their cross
product. After this change of basis the two target positions can
be written \(p,q\) with \(q-p-g\in\langle e,f\rangle\).
The translating vector must lie in both \(p+\langle e\rangle\)
and \(q-g+\langle f\rangle\), which meet in one point.

Let \(x\) be the affine transformation of \(V\) with linear part
\((e,g,-f)\) in column notation and translation \(e\). It fixes
the vertex \(s\). The neighbors \(p_j=x^jt\), for \(j\bmod 12\),
have direction cycling through \(f,g,-f,-g\) and first coordinate
\(j\bmod 3\). These exhaust the neighbors, since for each of the
four directions \eqref{tri:eq-offset} fixes one of the two position
coordinates. In particular
\[
      p_{4k+1}=(g,(4k+1)e-f),\qquad
      p_{4k-1}=(-g,(4k-1)e+f).
\]
Among the neighbors of \(s\), only these two directions can meet
\(t\) by an edge. For direction \(g\) the first coordinate must
be \(1\), and for \(-g\) it must be \(-1\). These conditions select
\(p_1,p_{-1}\), respectively. Thus the induced link is precisely
the twelve-cycle of \(x\).

The graph is connected. The affine symmetry \(a\) with linear
part \((f,e,-g)\) and translation \(g\) exchanges \(s,t\).
The group \(\langle x,a\rangle\) contains translation by \(e\)
as \(x^4\), hence also translations by \(f,g\) by conjugation.
Its linear parts are transitive on the six directions. The orbit
of \(s\) lies in its connected component since both generators
preserve that component. So the graph is connected.
Filling all its triangles gives a closed surface. Orient a face by
requiring the determinant of its three successive directions to
be \(1\). The two third directions at \(st\) are opposite, and
edge transitivity gives compatibility everywhere. The counts
\[
          V_0=6\cdot9=54,\qquad E_0=54\cdot12/2=324,
          \qquad F_0=2E_0/3=216
\]
give Euler characteristic \(-54\).

\paragraph{The full group and its centralizer.}
The affine subgroup just used has order \(27\cdot24=648\).
It preserves orientation. The permutation \(\lambda\) reverses
it and commutes with the subgroup. Together they act regularly on
flags and exhaust \(G_0\) by Lemma~\ref{lem:tri-flag-bound}.
In particular the affine subgroup is \(H\).
Any permutation commuting with \(H\) is determined by the image
of \(s\), which must be fixed by \(x\). The only possible directions
are \(\pm e\), and on the transverse plane a quarter turn fixes
only zero. Thus \(s,\lambda s\) are the only choices. Both are
realized, giving
\[
       C_{\mathfrak S_S}(H)=C_{\mathfrak S_S}(G_0)
                    =\{1,\lambda\}.
\]
Since \(\lambda\notin H\), the center of \(H\) is trivial.

\paragraph{The displaced center.}
The entire twist set is now accounted for, since \(J\) realizes
the second twist. The group permuting the two graphs is generated
by \(G_0,J\), hence has center exactly \(Z=\{1,\lambda\}\).
This verifies both forms of \(\mathrm{To}\,3\) and the centrality
in \(\mathrm{To}\,4\). On the same labels
\(N_{A_-}(\lambda s)=N_{A_+}(s)\), reversing the determinant in
the edge test at \(t\) gives the indices
\[
    j\equiv 1\pmod4,\quad j\equiv-1\pmod3,\qquad\text{or}\qquad
    j\equiv-1\pmod4,\quad j\equiv 1\pmod3 .
\]
They are \(5,7\). The oriented face with first directions \(-e,f\)
uses third direction \(-g\), so the positive step is \(7=-5\)
for the orientation transported by \(J\).

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \shift/\sequence/\centername/\stepname in {
  0/{0,1,2,3,4,5,6,7,8,9,10,11}/{s}/{+1},
  6/{0,7,2,9,4,11,6,1,8,3,10,5}/{\lambda s}/{+7}}{
  \begin{scope}[xshift=\shift cm]
  \foreach \lab [count=\i from 0] in \sequence {
    \node[inner sep=2pt] (v\i) at ({90-30*\i}:1.88) {\(\lab\)};
  }
  \foreach \i/\j in {0/1,1/2,2/3,3/4,4/5,5/6,6/7,7/8,8/9,9/10,10/11,11/0}
    {\draw[->,semithick] (v\i)--(v\j);}
  \node at (0,.25) {center \(\centername\)};
  \node at (0,-.25) {step \(\stepname\)};
  \end{scope}
}
\end{tikzpicture}
\par\small
Each label \(j\) denotes the same directed line \(p_j\) on both sides.
At \(t=p_0\) the successor changes from \(p_1\) to \(p_7\).
The centers printed inside the circuits are outside the links.
\end{center}

Transitivity gives the same exponent at every center. Thus
\(\nu(\lambda)=[5]\), exhausting \(U_{12}\) together with the
identity. All eight conditions hold. Ordinary transport by
\(\lambda\) reverses orientation on \(A_+\), so
\(\chi(\lambda)=-1\), whereas \(5^2=1\bmod 12\).
\end{proof}

\paragraph{Identifying the map.}
To distinguish the two census entries with these counts, let \(b\)
be the product of \(\lambda\) with the linear transformation having
columns \((-e,-f,g)\). It fixes \(s,t\) and interchanges their two
incident faces. In the notation of \citet{ivConder101} take
\[
                  R=ax^{-1},\qquad S=x,\qquad T=xb.
\]
Thus \(R\) rotates a face, \(S\) rotates at \(s\), and \(T\) is a
reflection. The three generate \(G_0\). Indeed \(\langle x,a\rangle\)
is vertex transitive and contains the twelve rotations at \(s\),
so equals \(H\). We have \(R^3=S^{12}=T^2=(RS)^2=(RT)^2=(ST)^2=1\).
The additional relation of R28.1 is
\[
 W=S R S^{-2}R^{-1} S^2 R^2 S^{-2}R S^3=1 .
\]
For a direct check, an affine pair \((M,d)\) multiplies
\((N,c)\) to \((MN,d+Mc)\). The successive products through
\(S R S^{-2}R^{-1}\) and through \(S^2 R^2\), followed by the
remaining factors, are given below.
\[
\begin{array}{c|c|c}
\text{prefix of }W&\text{columns}&\text{translation}\\ \hline
 S R S^{-2}R^{-1}&(-e,g,f)&e+f+g\\
 S R S^{-2}R^{-1} S^2 R^2&(-f,-e,-g)&e+f-g\\
 W S^{-3}&(e,g,-f)&0\\
 W&(e,f,g)&0
\end{array}
\]
So the listed presentation maps onto \(G_0\). The order \(1296\)
in the census makes the map an isomorphism respecting the
distinguished generators. The comparison and both oriented links
at every directed edge are reproduced in
\texttt{verify\_axis\_family.py}.

\subsection{Which scalars preserve orientation?}
\label{tri:sec-scalar-kernel}

Let \(z\) be a scalar. Before asking whether it preserves orientation,
one must ask whether it preserves the underlying graph. By
Proposition~\ref{tri:prop-translation} the latter condition is
\(z^2=1\) when the endpoint action is faithful. The former imposes
at most one further linear equation on this elementary abelian group.

\begin{correction}[The scalar intersection]\label{tri:cor-kernel}
Assume the hypotheses of Theorem~\ref{tri:thm-signed} with
\(\mathrm{To}\,7\). Identify \(Z\) with \(U_n\) by \(\nu\). Then
\[
  Z\cap H=\{[u]\in U_n[2]:\epsilon(\lambda_u)u^2=1\}
      \ \subseteq\ \operatorname{Cent}(H),
\]
where \(\operatorname{Cent}(H)\) denotes the center of \(H\).
Here \(U_n[2]\) consists of the classes satisfying \(u^2=1\)
\emph{or} \(u^2=-1\).

If \(\epsilon=1\), in particular at odd valence, the rank of the
intersection over \(\mathbb F_2\) is
\begin{equation}\label{tri:eq-root-rank}
   d(n)=\omega(n)-1+
    \begin{cases}
       -1& v_2(n)=1,\\
        0& v_2(n)=0\text{ or }2,\\
        1& v_2(n)\ge3 ,
    \end{cases}
\end{equation}
where \(\omega(n)\) counts distinct prime factors. In this case the
intersection is trivial precisely for \(n=4\), \(p^a\) or \(2p^a\)
with \(p\) an odd prime and \(a\ge1\), using the effective scalar
group at four. Without the sign hypothesis the rank can be smaller.
\end{correction}
\sourcecredit{Cote~79, scans~152--153, (62)--(65)
\citep{GrothCote79}. The formula there counts the roots of \(1\)
modulo sign. The identification with the whole center would
additionally require every central direct symmetry to belong to \(Z\).}

\begin{proof}\label{tri:cor-kernel:proof}
The first equality is \eqref{tri:eq-signed} and the assertion
about graph preservation. The inclusion follows from commutation.
The kernel of \(u\mapsto u^2\) in \(L_n\) has two elements at
each odd prime power dividing \(n\), since \(u-1,u+1\) have no
odd common prime factor. Modulo two there is one choice and
modulo four there are two. Modulo \(2^e\), \(e\ge3\), one of the
two even factors has valuation one, so the other must be divisible
by \(2^{e-1}\). The four choices
\(1,-1,1+2^{e-1},-1+2^{e-1}\) all work. Taking their product
over the prime powers and dividing by the single global sign
gives \eqref{tri:eq-root-rank}. Setting this rank equal to zero
gives the list. In particular at \(2^e\), \(e\ge3\), the rank
is one after division by signs. There are no additional roots
of \(-1\), even modulo four.

At twelve the two classes \([1],[5]\) both square to \(1\) in
the sense that their representatives do so in \(L_{12}\). The
family of Proposition~\ref{prop:tri-actions} has
\(\lambda\in H_m\), giving rank one. Counterexample~\ref{tri:ex-axes}
has rank zero.
\end{proof}

For the general count put \(b=1\) if \(-1\) has a square root
modulo \(n\), and \(b=0\) otherwise. The homomorphism
\([u]\mapsto u^2\) on \(U_n[2]\) takes values in \(\{\pm1\}\)
and has image of order \(2^b\). Thus the dimension of \(U_n[2]\)
is \(d(n)+b\). Subtract one precisely when the product
\([u]\mapsto\epsilon(\lambda_u)u^2\) is nontrivial there.
This rule separates the two signs even when \(-1\) is a square.

\subsection{The congruence calculation}

For a concrete comparison with (29)--(30) on scan~110 take
the vertex represented by the first basis column modulo sign
over \(\mathbb Z/n\). Its stabilizer in
\(\operatorname{SL}_2(\mathbb Z/n)/\{\pm I\}\) consists of the
translations \(T_t=\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)\).
Indeed we may choose the first column to be exactly \((1,0)^t\).
For \(d_u=\operatorname{diag}(u,u^{-1})\) we have
\[
                       d_uT_t d_u^{-1}=T_{u^2t}.
\]
The element \(d_u\) sends the vertex to its scalar multiple by
\(u\). This conjugation character and the determinant
\(\det(uI)=u^2\) give the same number. The exponent of a link
can contain more information. At \(n=8\), \([1]\) and \([3]\)
are different, but both representative squares are \(1\).
In the determinant-one-up-to-sign graph, the neighbors of the
first column are \([(j,1)^t]\). On these same labels the relation
of determinant \(\pm u\) gives steps \(\pm u\), distinguishing
the two polygons.
A different question on scans~148--150 asks how conjugation acts on
the abelianization of the determinant-\(\pm1\) subgroup at all levels.
It can be answered without identifying any orientation torsor.

\begin{proposition}[Two binary characters]\label{tri:prop-modfour}
In \(\operatorname{GL}_2(\widehat{\mathbb Z})/\{\pm I\}\)
let \(B\) be the subgroup of determinant \(1\) or \(-1\), with
one sign for the entire determinant. The continuous abelianization
of \(B\) is \(C_2^2\). It is detected modulo four, and the whole
ambient group acts trivially on it by conjugation.
\end{proposition}
\sourcecredit{Grothendieck, cote~79, scans~147--150, especially
(52)--(54) and the modulo-four argument ending on scan~150
\citep{GrothCote79}. Compare the reflection calculation in
Proposition~\ref{tri:prop-direct}.}

\begin{proof}\label{tri:prop-modfour:proof}
Use the classes of
\[
 P=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 Q=\begin{pmatrix}-1&1\\0&1\end{pmatrix},\qquad
 D=\begin{pmatrix}-1&0\\0&1\end{pmatrix}.
\]
These involutions generate a dense subgroup. Indeed \(QD\) and its
conjugate by \(P\) produce elementary matrices with every integral
entry, hence with every profinite entry on taking closures. Modulo
each positive integer they generate the special linear group.
To see this, work first over a prime power. A unimodular column
has a unit entry, so elimination, allowing a signed interchange,
leaves a diagonal of determinant one. With \(E_{ij}(u)\) denoting
addition of \(u\) times row \(j\) to row \(i\), the matrix
\[
   w(u)=E_{12}(u)E_{21}(-u^{-1})E_{12}(u)
       =\begin{pmatrix}0&u\\-u^{-1}&0\end{pmatrix}
\]
gives both the interchange and
\(w(u)w(-1)=\operatorname{diag}(u,u^{-1})\).
The Chinese remainder theorem allows each operation at one
prime power and the identity at the others. Finally \(D\) gives
the other determinant.

Since \((PQ)^3=-I\) before quotienting, \(P,Q\) agree in the
continuous abelianization. This bounds its order by four. The
determinant and the sign of the permutation of the three nonzero
columns modulo two are independent, as seen on \(D,P\).
Both characters factor through reduction modulo four and both
are invariant under ambient conjugation. This proves the assertion.

As a finite check, the reduction of \(B\) is all of
\(\operatorname{GL}_2(\mathbb Z/4)/\{\pm I\}\). The six invertible
matrices modulo two have sixteen lifts each, giving order \(48\)
after the sign quotient. Its derived group has order \(12\) by
the same two characters and upper bound.
\end{proof}

\subsection{Faces, directed edges and rays}
\label{tri:sec-rays}

Keep the regular orientable hypotheses, central \(Z\), and a
faithful endpoint action. We can drop the surjectivity of \(\nu\).
Different members have disjoint edge sets. Indeed each edge set is
one orbit of \(G_0\) on unordered pairs. If two meet they coincide.
Thus an edge in the union has a unique type in \(\Pi\), and so
does each face in the union \(\mathcal F\) of the actual face sets.

A face with a cyclic order determines one of the two orientations
of its member. On a connected orientable surface the two choices
induce opposite orders at every face. Consequently, writing
\(\vec{\mathcal F}\) for the cyclically ordered faces, one has
\[
           \vec{\mathcal F}\simeq
           \mathcal F\times_{\Pi}\vec\Pi .
\]
This is the Cartesian square (67) in
\citet[cote~79, scan~153]{GrothCote79}.

\begin{correction}[The two sides of an edge]\label{tri:cor-sides}
For ordinary directed edges the compatibility (69) of scans~153--154
is impossible. Every directed edge \((s,t)\) occurs in two cyclic
face orders \((s,t,u)\) and \((s,t,v)\), one on each incident face.
They determine opposite surface orientations.
\end{correction}
\begin{proof}
A consistent orientation induces opposite directions on a common
edge. Here the two directions agree. For example take
\((0,1,2)\) and \((0,1,3)\) on the boundary of the tetrahedron.
The transposition \((2\ 3)\) fixes the directed edge and reverses
the surface orientation. In general the same obstruction is the
reflection \(\tau_\infty\). Keeping the incident face as well as
the directed edge specifies the cyclic order and resolves the ambiguity.
\end{proof}

A \emph{ray} is a \(Z\)-orbit of vertices. A ray containing an
\(A\)-neighbor \(t\) of \(s\) meets the star of \(s\) in each
member exactly once. In fact \(\lambda t\) belongs to the star
for \(A_\lambda\), and the edge sets are disjoint. The action of
\(Z\) on vertices is free, since it commutes with the transitive
group \(H\).

\begin{proposition}[A splitting at a vertex]\label{tri:prop-ray}
Let \(D=Zt\) and \(T=\{f\in G_s:fD=D\}\).
Then \(T\to G/H\) is an isomorphism, and
\[
             G_s=H_s\rtimes T .
\]
If \(x=r_{P,s}\) for an orientation \(P\) of \(A\), the lift
\(f_u\in T\) of \(u\in L\) satisfies
\[
       f_u t=\lambda_u t,\qquad
       f_u x f_u^{-1}=x^{u/\chi(\lambda_u)} .
\]
\end{proposition}
\sourcecredit{The ray and the splitting are Grothendieck's
(71)--(78), cote~79, scans~154--158 \citep{GrothCote79}.
The conjugation formula retains the sign of
\eqref{tri:eq-signed}.}

\begin{proof}\label{tri:prop-ray:proof}
An element of \(H_s\) preserving \(D\) must fix \(t\), the unique
point giving the old edge type. It is the identity by freeness on
directed edges. Conversely take any element of \(G\) carrying
\(A\) to \(A_\lambda\). By composing on the left with an element
of \(H\), carry its image of \((s,t)\) to \((s,\lambda t)\).
This representative preserves \(D\), by centrality of \(Z\).
Thus every coset has a unique representative in \(T\), proving
the splitting without using any arithmetic identification.
For the last formula \(f_u x f_u^{-1}=r_{uP,s}\) by transport.
Apply \eqref{tri:eq-rotation} at \(\lambda_u^{-1}s\), then
\eqref{tri:eq-centers}.
\end{proof}

\subsection{Starting with a prescribed scalar group}
\label{tri:sec-prescribed}

On scans~158--164 the order of construction changes. One supplies
a group \(Z\) of permutations in advance. The definition makes sense
already for a simple graph \(A\) on \(S\). For each \(\lambda\in Z\)
require a \emph{single} permutation \(f\) commuting with \(Z\) such
that
\begin{equation}\label{tri:eq-gh}
        A(s,t)\ \Longleftrightarrow\
               A(f^{-1}s,f^{-1}\lambda t)
                \qquad\text{for all }s,t\in S .
\end{equation}
This is the order of quantifiers in (79) and in the expansion
\(\mathrm{GH1}'\) of (3) on scan~160
\citep{GrothCote79}. Allowing \(f\) to depend on the pair, as the
short display (3) might suggest, would lose the isomorphism.
Equivalently \(A_\lambda(s,t)=A(s,\lambda^{-1}t)\) is a graph
and \(f\cdot A=A_\lambda\) for such an \(f\).

For example take the cycle on \(\mathbb Z/6\) and generate \(Z\)
by the antipode \(j\mapsto j+3\). A pair of vertices from distinct
antipodal pairs can be sent by a commuting permutation to any
ordered pair from distinct antipodal pairs. Among these there are
edges and nonedges. Vertices in the same pair are never joined,
even if one repeats the same vertex. Thus for each \(s,t\)
separately the test passes. The twist has steps \(\pm2\), however,
and consists of two disjoint triangles. There is no global
isomorphism.

\begin{proposition}[Strict graph symmetries]\label{tri:prop-gh}
Let \(\Pi_Z=\{A_\lambda:\lambda\in Z\}\). Let \(B_0,B\) be the
stabilizers of \(A,\Pi_Z\), respectively, inside
\(C_{\mathfrak S_S}(Z)\). Under \eqref{tri:eq-gh}, put
\[
          K=\{\lambda\in Z:N_A(\lambda s)=N_A(s)
                           \text{ for every }s\}.
\]
Then \(Z/K\) is abelian and acts simply transitively on \(\Pi_Z\)
by endpoint changes. There is an exact sequence
\[
        1\longrightarrow B_0\longrightarrow B
                    \longrightarrow Z/K\longrightarrow1 .
\]
If \(Z\) is abelian, \(Z\subseteq B\) and the last homomorphism
on \(Z\) is \(\lambda\mapsto\lambda^2K\).
\end{proposition}

\begin{proof}
Symmetry of each \(A_\lambda\) gives (H1). Hence on the collection
of neighbor sets the permutation \(\lambda\) takes \(N_A(s)\)
to \(N_A(\lambda^{-1}s)\). Composing these identities for
\(\lambda,\mu\) and comparing with the identity for their product
shows that \(\lambda\mu s\) and \(\mu\lambda s\) have the same
neighbors. Thus \(Z\) permutes the classes of vertices having
equal neighbors. The induced group is abelian, with kernel \(K\).
Moreover \(A_\lambda=A_\mu\) exactly when \(\lambda K=\mu K\).

Changing the second endpoint by \(\mu\) takes \(A_\lambda\)
to \(A_{\mu\lambda}\), so gives the claimed torsor. In particular
the same construction starting at any member gives the same
family. Any permutation commuting with \(Z\) and carrying \(A\)
to a member commutes with the endpoint changes, hence translates
the torsor. This gives the homomorphism with kernel \(B_0\), onto
by \eqref{tri:eq-gh}. When \(Z\) is abelian, ordinary relabeling
by \(\lambda\) sends \(A\) to \(A_{\lambda^2}\) by (H1) and also
centralizes \(Z\).
\end{proof}

For a fixed \(Z\), lying in the same family is therefore an
equivalence relation. Every member has the same strict automorphism
group \(B_0\), the kernel of the translation action. The collection
of neighbor sets also stays fixed, since \(N_{A_\lambda}(\lambda s)
=N_A(s)\). If the old neighbor sets distinguish their centers,
then \(K=1\).

If \(Z\) centralizes the whole automorphism group of \(A\), then
\(B_0=\operatorname{Aut}(A)\). Every permutation of the family
induced by a relabeling then comes from a strict symmetry, and
indeed the relabeling itself is strict. Compose it with the inverse
of a strict symmetry having the same image of \(A\). The composite
is in \(B_0\). For a regular triangulated surface as above the
prescribed \(Z\) is abelian in this situation. Away from the
octahedron the vertices are distinguished by their neighbors,
and on the octahedron a commuting permutation is determined by
the image of one vertex, either itself or its antipode.

The family by itself need not recover a prescribed \(Z\), even
for regular surfaces. On the octahedron taking \(Z=1\) or taking
the group generated by the antipode gives the same singleton
family and the same strict group. The center of this group contains
the antipode in either case. In contrast, if \(Z\) is the entire
permutation centralizer of the old graph group and is abelian,
then \(Z\) is the center of \(B\). Indeed the center centralizes
\(B_0=\operatorname{Aut}(A)\), and \(Z\) centralizes \(B\) by
construction.

Finally, transitivity of \(B_0\) on directed edges is enough to
make the different edge sets disjoint. If all triangles are filled
and give surfaces, transitivity on flags gives the stronger
conclusion that \(B\) acts simply transitively on the ordered
faces of the union. The type determines the coset of \(B_0\),
and within a type the image of one flag determines the symmetry.
These are the two levels of regularity on scans~163--164. The
regularity assumption alone cannot supply \eqref{tri:eq-gh} for
a prescribed subgroup of the centralizer, as asked on scan~158.

Indeed take \(Z=\langle\eta\rangle\) on the marked surface of
Proposition~\ref{prop:tri-genus14}. This is even the full
permutation centralizer. A commuting permutation must send the
base vertex to one fixed by its order-seven rotation. The orbit
table there has just two singleton rows, the base vertex and its
image by \(\eta\). Both possibilities occur. Yet the twist by
\(\eta\) has no triangle, so there is no isomorphism at all.
This answers the question even with orientability and (H1).

\begin{example}[Regular on directed edges, with two flag orbits]
\label{tri:ex-21}
On \(\mathbb Z/21\) join vertices whose difference belongs to
\(D=\{\pm1,\pm4,\pm5\}\), and take \(Z=1\).
This is the triangular torus \(\{3,6\}_{(4,1)}\).
In the lattice coordinates of \citet[\S2, pp.~1241--1242]{ivMW},
the map \((i,j)\mapsto i-4j\bmod21\) kills \((4,1),(-1,5)\).
Their determinant is \(21\), so they generate its kernel.
The steps along the two basis vectors and their difference
give precisely \(D\) with both signs.

The link at \(0\) is the induced cycle
\[
                        1,5,4,-1,-5,-4.
\]
Indeed multiplying by \(5\) cycles the list, and only \(5,-4\)
in the list differ from \(1\) by a member of \(D\). Thus every
graph triangle is a face. There are \(63\) edges and \(42\)
faces. The \(126\) affine maps \(j\mapsto uj+b\) with \(u\in D\)
are simply transitive on directed edges. They exhaust the group.
An automorphism fixing \(0,1\) fixes \(2\), the vertex opposite
\(0\) in the link of \(1\). Continuing around the residue classes
forces it to fix every vertex. The \(252\) flags therefore form
two orbits.

This gives the distinction asked for on scan~164, even with
triangle recovery. For the terminology and the chiral toroidal
families see \citet[accepted manuscript, \S1, pp.~1--2]{ivCHNS}.
The example uses the Euclidean triangular tiling.
\end{example}
\subsection{The commutant can shrink on adjoining a reflection}
\label{tri:sec-shrinking-centralizer}

On scans~109 and~119 Grothendieck considers postponing orientability
and taking the commutant of the full group at once
\citep[cote~79, (25)--(27) and \(\mathrm T_0\,6\)]{GrothCote79}.
For a regular orientable triangulation let \(H\) be its direct
group and \(G_0\) its full group. In the sentence on scan~109
about simple transitivity on directed edges the acting object
must be the direct group \(G_0^+=H\). Indeed, choosing a side
of that edge by the orientation specifies a flag.
If \(\iota\) reverses orientation,
then
\[
 C_{\operatorname{Sym}(S)}(G_0)
       = C_{\operatorname{Sym}(S)}(H)^{\langle\iota\rangle},
\]
where the superscript means fixed points under conjugation.
This follows from \(G_0=\langle H,\iota\rangle\). In the
determinant models the two commutants agree by
\S\ref{ivs:antipodism}. Even on a regular surface with all
graph triangles filled, agreement needs justification.

\begin{example}[A cyclic triple cover]\label{tri:ex-central-cover}
There is a regular orientable triangular surface of genus \(286\)
and valence nine on which the direct commutant has order three
and the full commutant is trivial. Each edge has just two common
neighbors. Its order-three permutations fail the opposite-end
condition \(\mathrm T_0\,3\). The example distinguishes the two
starting choices on scan~109. It does not settle whether later
axioms imply \(\mathrm T_0\,6\).
\end{example}
\sourcecredit{The maps in this example occur in
\citet[entries R96.2 and R286.2]{ivConder301}. The matrices
below specify the covering and the two commutants.}

\begin{proof}\label{tri:ex-central-cover:proof}
In \(P=\mathrm{PSL}_2(\mathbb F_{19})\) take the classes
\[
    X=\begin{pmatrix}7&1\\7&12\end{pmatrix},
    \qquad U=\begin{pmatrix}2&0\\0&10\end{pmatrix}.
\]
Use \(H=P\times\mathbb Z/3\), \(x=(X,0)\), \(u=(U,1)\).
The orders of \(x,u,xu\) are respectively \(2,9,3\).
Indeed \(2\) has order \(18\) modulo \(19\), and the determinant-one
matrices \(X,XU\) have traces zero and one.

For generation, the word
\[
       XU^2XU^{-4}XU^2XU^{-1}XUX
          =\begin{pmatrix}1&1\\0&1\end{pmatrix}=:V
                  \quad\text{in }P
\]
gives all upper unipotents by taking powers. Since \(V^{-1}X\)
takes the first coordinate line to the second, conjugation gives
all lower unipotents as well. Together they generate by elimination.
Moreover \(P\) is perfect. Conjugation by \(U\) multiplies the
upper parameter by \(4\), so commutators give every upper
unipotent and hence their conjugates. The derived subgroup of
\(\langle x,u\rangle\) therefore projects onto \(P\) and lies in
\(P\times0\). The remaining cyclic factor is reached by \(u\).

Take the elements \(h\) of \(H\) as darts with initial vertex
\(hD\), \(D=\langle u\rangle\), reversal \(h\mapsto hx\) and
vertex turn \(h\mapsto hu\). The face turn \(h\mapsto hxu\)
has order three. The graph is connected by generation. The
subgroups \(D\) and \(xDx^{-1}\) meet trivially, since each
nonidentity power of \(U\) fixes just the two coordinate lines
and \(X\) moves both off this pair. Thus the nine neighbors
\(u^i xD\) are distinct and none equals \(D\). Face walks are
triangles, with the two at a given edge distinct since the two
neighboring positions in the cyclic link differ. More explicitly
the common neighbors of \(D,xD\) are given by
\[
       u^i xD=xu^j xD
       \quad\Longleftrightarrow\quad
       xu^{-i}xu^jx\in D .
\]
For \(0\le i,j<9\) direct multiplication gives only
\((1,8),(8,1)\). Left translation gives the result at every
edge. These triangles therefore form a simplicial surface with
the specified oriented links. There are \(1140\) vertices,
\(5130\) edges and \(3420\) faces, giving the asserted genus.

Left translations are all the direct symmetries by simple
transitivity on darts. The automorphism \(\iota\) given by
conjugation on \(P\) by
\(\left(\begin{smallmatrix}0&1\\-7&0\end{smallmatrix}\right)\)
and negation on \(\mathbb Z/3\) fixes \(x\) and takes \(u\)
to \(u^{-1}\). Thus it is a reflection, and we have the full
regular group. Forgetting the cyclic coordinate gives the base
surface of genus \(96\). Indeed \(D\) projects bijectively to
\(\langle U\rangle\), the same common-neighbor test holds there,
and each turn has unchanged order.

A permutation commuting with the left action of \(H\) is right
multiplication on the cosets by an element of \(N_H(D)\), taken
modulo \(D\). Its projection to \(P\) must preserve the pair
of coordinate lines. Interchanging them inverts \(U\), but
conjugation leaves the cyclic coordinate \(1\) alone. There is
no power of \(u\) with first component \(U^{-1}\) and second
component \(1\). Hence only diagonal matrices occur. They form
\(\langle U\rangle\) in \(P\), so
\[
       N_H(D)=\langle U\rangle\times\mathbb Z/3,\qquad
       N_H(D)/D\simeq\mathbb Z/3 .
\]
The three permutations are the deck translations, generated by
\(z=(1,1)\). Reflection inverts \(z\), leaving only the identity.

\begin{center}
\begin{tikzpicture}[x=1.5cm,y=.75cm,every node/.style={font=\small}]
 \foreach \i in {0,1,2}{
  \draw[thick] (0,-\i)--(2,-\i);
  \fill (0,-\i) circle (1.7pt) node[left] {\(z^{\i}D\)};
  \fill (2,-\i) circle (1.7pt) node[right] {\(z^{\i}xD\)};
 }
 \draw[->,dashed,thick] (.07,-1.05)--(1.93,-1.95);
 \node[anchor=west] at (3.4,-.3) {\(\iota:z^i\mapsto z^{-i}\)};
 \node[anchor=west] at (3.4,-1.6) {\((z,z^{-1}): (0,0)\mapsto(1,2)\)};
\end{tikzpicture}

\small The three lifts of one edge are horizontal. Opposite
deck translations send the top endpoints to the dashed pair.
\end{center}

Indeed above a fixed adjacent pair each vertex on the first
side has a unique neighbor on the second, since the links map
bijectively. So the dashed pair is not an edge. This proves
the failure of the opposite-end condition.
\end{proof}

For the catalogue comparison take \(R=xu\), \(S=u^{-1}\)
and \(T=u^{-1}\iota\), with \(H\) acting by left translation.
They generate the full group and satisfy Conder's defining
relations for R286.2. Projection gives those of R96.2.
The orders \(20520\) and \(6840\) agree with the respective
presentations, so the resulting epimorphisms are isomorphisms.
The program \texttt{verify\_orientation\_centralizer.py}
evaluates the relators, enumerates the darts and tests all
common neighborhoods on both surfaces.

\subsection{A regular surface whose endpoint twist has no triangles}
\label{tri:sec-no-triangles}

Return to the \emph{base} map of genus \(96\) in
Example~\ref{tri:ex-central-cover}. Its two permutation
centralizers agree. Their common involution gives a negative
answer to Grothendieck's question on cote~79, scans~117--118
\citep[(40)--(42), see also scans~187--189]{GrothCote79}.
The point is that a bijection on each star need preserve
none of the edges in the star.

\begin{theorem}\label{tri:thm-no-triangles}
There is a finite regular orientable triangulated surface
of valence nine with every graph triangle a face, for which
the centralizers of the direct and the full groups on vertices
are both \(\{1,c\}\). Both permutations satisfy
\(\mathrm{(H1)}\). Yet the graph obtained by applying \(c\)
to one endpoint of every edge is triangle-free. The distance
from each vertex to its image under \(c\) in the original graph
is five.

Consequently \(\mathrm T_0\,1\)--\(\mathrm T_0\,4\), even
with the commutation in \(\mathrm T_0\,6\), imply neither of
the link conditions on scans~116--118 for the new graph.
The isomorphism in \(\mathrm T_0\,5\) is a substantive
additional hypothesis.
\end{theorem}
\sourcecredit{For the map and its nonorientable quotient see
\citet[entry R96.2]{ivConder301},
\citet[entry N97.1]{ivConder602} and
\citet[Example~7, pp.~23--24]{ivJonesMacbeath}.
The operation here is dual Seidel switching. See
\citet[pp.~184--186]{ivHaemers} for the row permutation in
the strongly regular setting and \citet[\S2.1, p.~3]{ivGKLZ}
for the graph operation. We compute its effect on the triangles
of this map below.}

\begin{proof}\label{tri:thm-no-triangles:proof}
Write \(v=(\infty,0)\) on the projective line over
\(\mathbb F_{19}\). Use \(P,X,U\) of
Example~\ref{tri:ex-central-cover} and put \(D_0=\langle U\rangle\).
The stabilizer of the ordered pair \(v\) in \(P\) consists of the
diagonal classes, exactly \(D_0\). Thus the \(3420/9=380\)
cosets \(gD_0\) are the ordered pairs of distinct points, by
\(gD_0\mapsto gv\). The action of \(U\) multiplies the affine
coordinate by \(4\), which generates the nine nonzero squares
\(C\). In the base graph \(A\) we have
\[
 X(z)=f(z)=\frac{7z+1}{7z+12},\qquad
 Xv=(1,8),\qquad N_A(v)=\{(a,8a):a\in C\}.
\]
All other neighborhoods are translates by \(P\).

\emph{Which involution?}
Any permutation commuting with the transitive group \(P\)
is determined at \(v\), where its value must be fixed by \(U\).
Only \(v\) and its reverse qualify. Reversal
\(c(s,t)=(t,s)\) commutes with every projective transformation.
To see that it is also a map symmetry, put
\[
                 B=\begin{pmatrix}0&7\\8&0\end{pmatrix}.
\]
Its determinant is one in the field. Its class reverses \(v\),
commutes with \(X\) and inverts \(U\) by conjugation.
Hence \(c(gD_0)=gBD_0\). On darts, right multiplication
by \(B\) respects reversal \(X\) and reverses the vertex turn.
It gives an orientation-reversing symmetry. Together \(P\)
and \(c\) give all \(6840\) symmetries by the flag bound.
Thus the two centralizers are as claimed. In particular
\(c=c^{-1}\) is an automorphism and satisfies \(\mathrm{(H1)}\).
Its image of \(v\) is outside \(N_A(v)\), so the twist has
no loops.

\emph{Where did the triangles go?}
Write \(A_c\) for the new graph. Its directed edges form
one orbit under \(P\), since \((s,t)\mapsto(s,ct)\) is
equivariant. For the edge \((v,cXv)\) look for a common neighbor
in
\[
 N_{A_c}(v)=cN_A(v),\qquad N_{A_c}(cXv)=N_A(Xv).
\]
In coordinates we must have
\[
        (8a,a)=\bigl(f(b),f(8b)\bigr),\qquad a,b\in C .
\]
The right side must be finite. Since
\(f(8b)=(1-b)/(12-b)\), the equation \(f(b)=8f(8b)\)
reduces on clearing denominators to
\[
                    b^2+6b+1=0,\qquad (b+3)^2=8 .
\]
But \(C=\{1,4,5,6,7,9,11,16,17\}\). There is no solution.
For comparison, before reversal the equation
\(f(8b)=8f(b)\) gives \((b-4)(b-5)=0\), and both roots work.
Thus the original edge has two faces and the new one has no
common neighbor. Each new link consists of nine isolated points.

\emph{How far does a vertex move?}
Triangle failure already excludes distance at most three by
Theorem~\ref{thm:tri-displaced-star}. Thus the upper bound in
\citep[Theorem~59.4, pp.~302--303]{Hua2026} matters as a
hypothesis for the conclusion about distance three. To exclude
four, compare
the closed balls of radius two at \(v\) and \(cv\).
Every walk of length two from \(v\) ends at
\((a f(b),a f(8b))\) for some \(a,b\in C\).
For \(b=1\) this is \(v\). In all other cases both coordinates
are finite and nonzero. Their ratio, second to first, is
\[
\begin{array}{c|rrrrrrrr}
 b&4&5&6&7&9&11&16&17\\ \hline
 f(8b)/f(b)&8&8&10&11&4&11&10&4 .
\end{array}
\]
The neighbors themselves have ratio \(8\). The reciprocals
of \(4,8,10,11\) are \(5,12,2,7\), disjoint from the first
list. Thus the balls do not meet. A path of length five is
\[
 (\infty,0),\ (1,8),\ (11,15),\ (16,17),\ (10,6),\ (0,\infty).
\]
Starting at the identity, multiply successively on the right
by \(U^iX\) with \(i=0,7,6,6,6\) to obtain the five steps.
Transitivity gives the same distance at every vertex.
\end{proof}

\paragraph{The two lifts of a triangle.}\label{tri:par-two-lifts}
Pass to unordered pairs, the orbits of \(c\). Each edge downstairs
has two lifts and the projection is bijective on neighborhoods,
since no vertex lies within distance two of its reverse.
A triangle downstairs lifts to two triangles. Otherwise a lift
of its boundary would give a path of length three from a vertex
to its reverse. Hence every triangle lifts to faces, and the bijection
on each star identifies the two link graphs. The quotient is
therefore a triangulation with every triangle a face. It has \(190\) vertices,
\(855\) edges and \(570\) faces. Its Euler characteristic is
\(-95\), and it is nonorientable since \(c\) reverses orientation.
The twist changes the matching over \emph{every} edge of this
quotient. Traversing a triangle now changes sheets three times.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\lab in {0/a,1.42/b,2.84/d}{
 \node[circle,fill,inner sep=1.6pt,label=above:\(\lab\)] (u\lab) at (\x,.76) {};
 \node[circle,fill,inner sep=1.6pt,label=below:\(c\lab\)] (v\lab) at (\x,-.76) {};
}
\draw[thick] (ua)--(ub)--(ud) (va)--(vb)--(vd);
\draw[thick] (ua) to[bend right=22] (ud)
             (va) to[bend left=22] (vd);
\node at (1.42,-1.93) {Original graph};
\draw[->,semithick] (3.45,0)--(4.5,0);
\begin{scope}[xshift=6.9cm]
 \foreach \angle/\lab in {150/a,90/{cb},30/d,-30/{ca},-90/b,-150/{cd}}{
   \node[circle,fill,inner sep=1.6pt] (n\lab) at (\angle:1.04) {};
   \node at (\angle:1.35) {\(\lab\)};
 }
 \draw[blue!50!black,thick] (na)--(ncb)--(nd)--(nca)--(nb)--(ncd)--cycle;
 \node at (0,-1.93) {Twisted graph};
\end{scope}
\end{tikzpicture}

\small\parbox{.84\linewidth}{Over the same three vertices of
the quotient the two triangles on the left become a single
six-cycle. For instance the new neighbors of \(a\) among these
six vertices are \(cb\) and \(cd\).}
\end{center}

\paragraph{Identifying the quotient.}\label{tri:par-n97}
In Jones's comparison at \(p=19\)
\citep[Example~7, p.~24]{ivJonesMacbeath}, the type in the
sentence listing N97.1 and N97.2 should be read as
\(\{3,9\}\), as in the opening of the example. There are nine
neighbors at each vertex both upstairs and downstairs. This
preserves the comparison of R96.2 with N97.1 and the count
of inner regular maps there. One can identify the quotient
without inferring it from the genus. The reflection \(\iota\)
of the preceding example acts on ordered pairs by \(Bc\),
hence on unordered pairs by \(B\). Thus Conder's generators
on the quotient are
\[
             R=XU,\qquad S=U^{-1},\qquad T=U^{-1}B .
\]
They generate \(P\), since \(X=RS\). Besides the reflection
and turn relations one obtains by multiplication
\[
       S^{-1}RS^{-2}RS^{-2}R^{-1}SR^{-1}S^2R^{-1}ST=1 .
\]
This is the extra relation in the presentation for N97.1, of
order \(3420\). The action on unordered pairs is faithful,
since one recovers each point by intersecting two pairs.
The program \texttt{verify\_triangle\_switch.py} also checks
the presentations on the quotient and the two lifts over all
\(570\) triangles.

\section{Reconstructing the group from one vertex}
\label{tri:sec-pointed}

A vertex stabilizer can be much smaller than the group of the
surface. Grothendieck asks which data at that vertex recover the
large group, the scalars and the edge relation
\citep[cote~79, scans~165--178]{GrothCote79}.
Three operations enter the answer. We extend the stabilizer,
lift a group of permutations to central elements and test one
double coset for adjacency. Each operation has its own condition.

In this section \(H\) denotes a transitive group, which can now
be the full group of one map. Write \(s_0\) for the chosen point,
\(U=H_{s_0}\), and \(S=H/U\). We write \(G\) for a group extending
the action, with \(H\) normal in \(G\). We allow kernels in both
actions, as in the margin of scan~166.

\subsection{Which vertices can replace the origin?}

\begin{proposition}[Antipodal points]\label{tri:prop-antipodal}
Evaluation at \(s_0\) gives a bijection
\[
   \operatorname{End}_H(S)\longrightarrow S^U
      =\{aU:U\subseteq aUa^{-1}\}.
\]
Every such map is onto. It is a permutation exactly when the two
stabilizers agree. In particular
\[
       N_H(U)/U\xrightarrow{\ \sim\ }C_{\mathfrak S_S}(H),
               \qquad aU\longmapsto(hU\mapsto ha^{-1}U).
\]
The centralizer acts freely and its orbits are the classes of points
with equal stabilizer.
\end{proposition}
\sourcecredit{Cote~79, scan~168 and scans~179--183,
(1)--(16) \citep{GrothCote79}. Compare the flag stabilizer in
\citet[\S2, p.~47]{Jones1985} and the polygon calculation in
Theorem~\ref{thm:dihedral-subgroup-classification}.}

\begin{proof}
A map with value \(aU\) at \(U\) must send \(hU\) to \(haU\).
It is well defined precisely when \(U\) fixes \(aU\), giving
the stated inclusion. This is the direction in (12) on scan~181.
The reverse inclusion at the end of (3) on scan~179 would give
the other condition needed for bijectivity. The image is a
nonempty invariant subset, and the fiber over \(aU\) is
\((aUa^{-1})/U\) as a set. Thus equality gives exactly the
permutations. Right multiplication reverses the order of composition,
which explains the inverse in the group isomorphism. A commuting
permutation fixing one point fixes its whole orbit.
\end{proof}

In the terminology of scan~182, \(t\) is antipodal to \(s\) if
\(H_s\subseteq H_t\), strictly antipodal if equality holds.
Each diagonal \(H\)-orbit of such pairs is the graph of one
equivariant map, by moving the first coordinate to \(s_0\).
The inclusion is a preorder. It reduces to equality for finite
\(S\) by surjectivity, and for finite \(U\) by counting the two
conjugates. The same holds for a real Lie group and a closed
stabilizer with finitely many components. The two closed subgroups
are Lie subgroups of equal dimension. The inclusion of their
identity components has invertible differential and is onto.
Equal finite component counts then give equality of the subgroups
\citep[Theorem~3.13 and Proposition~3.15(ii), p.~25]{ivEtingof5}.

For a strict inclusion take the real affine group of the line
with positive slopes and \(U\) the integer translations. Conjugation
by \(a:x\mapsto x/2\) sends \(U\) to the half-integer translations.
The map \(hU\mapsto haU\) is two-to-one. The stabilizer is closed
and has infinitely many components.

\subsection{Extending the stabilizer}

Let \(B'=G_{s_0}\) and \(Q=G/H\). Transitivity of \(H\) gives
\(G=HB'\) by matching the image of \(s_0\). Thus
\[
       H\cap B'=U,\qquad H/U\simeq G/B',\qquad B'/U\simeq Q.
\]
Only the last is asserted to be an isomorphism of groups.
The first two conditions give the intersection and product in
(29)--(31) on scan~166. They do not give a pushout of groups.
For instance the factors of \(C_2\times C_2\) intersect trivially
and generate the product. They can be mapped to two noncommuting
transpositions in \(\mathfrak S_3\), which precludes an extension of
those maps to the product.

\begin{theorem}[Reconstruction from a pointed action]
\label{tri:thm-pointed}
Start with the groups \(U\subseteq H\), an extension
\(1\to U\to B'\xrightarrow{p}Q\to1\), and a homomorphism
\(\alpha:B'\to\operatorname{Aut}(H)\).
They give the pointed action just described, with \(\alpha\)
induced by conjugation, precisely when
\begin{equation}\label{tri:eq-compat}
    \alpha_u(h)=uhu^{-1},\qquad \alpha_b(u)=bub^{-1}
            \quad (u\in U,\ h\in H,\ b\in B').
\end{equation}
In the second equality conjugation is computed in \(B'\) and the
result included in \(H\). The group with the specified inclusions
is then
\[
 G=(H\rtimes_\alpha B')/D,\qquad
                   D=\{(u^{-1},u):u\in U\}.
\]
Its action on \(G/B'\) has kernel \(\bigcap_{g\in G}gB'g^{-1}\).
The kernel on restriction to \(H\) is
\(\bigcap_{h\in H}hUh^{-1}\).
\end{theorem}
\sourcecredit{Cote~79, scans~166--167, (26)--(34), and the
marginal qualification at (50) on scan~173 \citep{GrothCote79}.
Both equalities in \eqref{tri:eq-compat} are made explicit here.}

\begin{proof}\label{tri:thm-pointed:proof}
Necessity follows by conjugating in \(G\). Conversely use the law
\((h,b)(k,c)=(h\alpha_b(k),bc)\).
The first equality makes \(u\mapsto(u^{-1},u)\) a homomorphism
whose image commutes with the first factor. The second makes its
image stable under conjugation by the second factor. Hence \(D\)
is normal. It meets each factor trivially, and \((h,1)\) and
\((1,b)\) agree modulo \(D\) precisely when \(h=b\in U\).
The quotient therefore contains both groups with the required
intersection and product. For any original action the homomorphism
\((h,b)\mapsto hb\) onto its group has kernel exactly \(D\).
Finally, the elements fixing every point are the intersection
of all the conjugates of the point stabilizer, giving both kernels.
\end{proof}

The second equality cannot be left implicit in the first. Take
\(H=U=C_3\), \(B'=\mathfrak S_3\), with \(U\) the alternating
subgroup, and let \(B'\) act trivially on \(H\). The inner
automorphisms of \(H\) are trivial, yet a transposition inverts
\(U\). The two copies cannot be identified with the specified action.

\subsection{Lifting the central permutations}
\label{tri:sec-central-lifts}

Choose \(U\subseteq N\subseteq N_H(U)\). The group \(N\) here
is \(\widetilde B''\) in (36) on scan~168. Suppose \(Z=N/U\)
is abelian, \(B'\) preserves \(N\) by \(\alpha\), and the induced
action on \(Z\) is trivial. Then the permutations
\[
                        hU\longmapsto hnU,\qquad nU\in Z,
\]
commute with \(G\). Indeed they commute with \(H\) and replacing
\(n\) by \(\alpha_b(n)\) has no effect on the coset. The same
calculation proves necessity of these two compatibility conditions
for commutation with \(B'\). Since \(Z\) is abelian we can use
right multiplication here without inverting \(n\).

These data describe permutations. If an abstract central group
already acts, this construction recovers only its image. For
\(S\) a singleton, \(H=1\) and \(G=C_2\), the entire central
group acts trivially and the normalizer quotient is trivial.

\begin{theorem}[Central lifts and the inverse in the quotient]
\label{tri:thm-central-lift}
Central subgroups of \(G\) mapping isomorphically to the specified
group of permutations correspond to homomorphisms
\(\psi:N\to B'\) satisfying
\begin{equation}\label{tri:eq-psi}
 \psi|_U=\operatorname{id},\qquad
 \alpha_{\psi(n)}=\operatorname{Int}_H(n),\qquad
 \psi(\alpha_b(n))=b\psi(n)b^{-1}.
\end{equation}
The lift acting by \(hU\mapsto hnU\) and its image in \(Q\) are
\[
  \varphi(nU)=n\psi(n)^{-1},\qquad
  \overline{\varphi(nU)}=\kappa(nU)^{-1},
  \qquad \kappa(nU)=p(\psi(n)).
\]
The square with top map \(\psi\), bottom map \(\kappa\) and
vertical quotient maps is a pullback.
\end{theorem}
\sourcecredit{The extension diagram is (46)--(48) on scans~171--172.
Compare (50)--(55) and the triangle at the top of scan~175
\citep[cote~79]{GrothCote79}. The formula in (52) fixes the choice
of right translation. It determines which quotient map must be inverted.}

\begin{proof}\label{tri:thm-central-lift:proof}
The first two conditions imply that \(\psi(n)\) commutes with
\(n\) and \(n\psi(n)^{-1}\) centralizes \(H\). Before taking the
quotient by \(U\) the product rule is
\[
 (nm)\psi(nm)^{-1}
     = n\bigl(m\psi(m)^{-1}\bigr)\psi(n)^{-1}
     =\bigl(m\psi(m)^{-1}\bigr)\bigl(n\psi(n)^{-1}\bigr).
\]
The kernel is \(U\), since \(N\cap B'=U\). Passing to the abelian
quotient thus gives an injective homomorphism. Its action on
\(s_0\) and its commutation with \(H\) give the specified action
everywhere. The third condition gives commutation with \(B'\),
since \(\alpha_b(n)U=nU\).

Conversely, let \(\varphi\) be the central lift, indexed by its
permutations. Then \(\psi(n)=\varphi(nU)^{-1}n\) fixes \(s_0\),
is a homomorphism and has all three properties. Projection to
\(Q\) kills \(n\), giving the inverse in the statement.
Finally \(n\mapsto(\psi(n),nU)\) maps \(N\) isomorphically onto
\(B'\times_Q Z\). Indeed for any \((b,nU)\) there,
\(\psi(n)^{-1}b\in U\). Multiplying \(n\) on the right by this
element gives the unique preimage.
\end{proof}

The two maps into \(Q\) can be kept side by side.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\node (N) at (0,0) {\(N\)};
\node (B) at (3,0) {\(B'\)};
\node (Z) at (0,-1.55) {\(Z\)};
\node (Q) at (3,-1.55) {\(Q\)};
\draw[->] (N)--node[above]{\(\psi\)}(B);
\draw[->] (N)--node[left]{\(\scriptstyle{/U}\)}(Z);
\draw[->] (B)--node[right]{\(p\)}(Q);
\draw[->] (Z)--node[below]{\(\kappa\)}(Q);
\node (Zp) at (5.9,0) {\(Z\)};
\node (G) at (9,0) {\(G\)};
\node (Qp) at (9,-1.55) {\(Q\)};
\draw[->] (Zp)--node[above]{\(\varphi\)}(G);
\draw[->] (G)--node[right]{\(\scriptstyle{/H}\)}(Qp);
\draw[->] (Zp)--node[below left]{\(\scriptstyle z\mapsto\kappa(z)^{-1}\)}(Qp);
\end{tikzpicture}
\par\small
On the left, \(n\) maps to \(\psi(n)\).
On the right the factor \(n\) in \(n\psi(n)^{-1}\) disappears
modulo \(H\).
\end{center}

For the sign take \(H=N=B'=C_3\) as abstract groups, \(U=1\),
trivial action and \(\psi=\operatorname{id}\). In additive notation
\(G=C_3\times C_3\) and
\(\varphi(j)=(j,-j)\). Projection gives \(-j\), whereas
\(\kappa(j)=j\). Using \(hn^{-1}U\) as the scalar action replaces
\(\varphi\) by its inverse and gives \(\kappa\).

For a case in which the inverse matters, take level seven
in \S\ref{ivs:finite-scalars}. The same element gives
\(\kappa=2\) and a central lift of determinant \(4\) modulo seven.

\paragraph{The equivariance test.}
It can be useful to decide whether a putative lift can be adjusted.
Fix the first two conditions of \eqref{tri:eq-psi} and the map
\(\kappa:Z\to Q\). Assume such a \(\psi\) exists. For a central
lift it is necessary that \(\kappa(Z)\) be central in \(Q\),
which we now assume. Put
\[
        C=U\cap\operatorname{Cent}(H),\qquad
        M=\operatorname{Hom}(Z,C).
\]
Here \(B'\) acts on \(C\) by conjugation, hence on \(M\) through
the values of a homomorphism. The set of possible \(\psi\) is a
torsor under \(M\). Indeed two choices differ pointwise by elements
of \(\ker p\cap\ker\alpha=C\). These commute with the values of
\(\psi\), since those values act on \(H\) by inner automorphisms.
Thus the pointwise quotient is a homomorphism trivial on \(U\).
Conversely every such adjustment works.

Write \((b*\psi)(n)=b\psi(\alpha_{b^{-1}}(n))b^{-1}\).
This is again a choice, using centrality of \(\kappa(Z)\).
There is a unique \(d_b\in M\) such that \(b*\psi=d_b\psi\).
Applying two elements successively gives
\[
      d_{bc}=d_b(b\cdot d_c).
\]
The adjusted choice \(m\psi\) is equivariant exactly when
\(d_b=m(b\cdot m)^{-1}\) for all \(b\). Thus the obstruction is
the class of \(d\) in \(H^1(B',M)\). This uses only the description
by crossed homomorphisms modulo principal ones
\citep[second edition, online text, p.~107, \S1]{ivMilneEC}.

For a nonzero obstruction take additive groups
\(H=N=\langle u,z\rangle\simeq C_2^2\),
\(B'=\langle u,b\rangle\simeq C_2^2\) and \(U=\langle u\rangle\).
Let \(u\) act trivially and \(b\) fix \(u\) and send \(z\) to \(z+u\).
Set \(\psi(u)=u,\ \psi(z)=0\). The first two conditions hold
and \(B'\) acts trivially on \(N/U\). Yet \(d_b\) sends the class
of \(z\) to \(u\). The action on \(M\) is trivial, so no change
of \(\psi\) with this \(\kappa\) removes the obstruction.

\paragraph{The faithful case.}
If \(H\) acts faithfully on \(H/U\), then \(C=1\), since a central
element in \(U\) fixes every coset. In the formulation of scan~176
take \(B'\) to be a subgroup of \(\operatorname{Aut}(H)\)
preserving \(U,N\), containing \(\operatorname{Int}_H(N)\)
and acting trivially on \(N/U\). Then \(U\) embeds in \(B'\)
by inner automorphisms and its image is normal there.
The homomorphism \(\psi(n)=\operatorname{Int}_H(n)\)
is equivariant because \(b\operatorname{Int}_H(n)b^{-1}
=\operatorname{Int}_H(b(n))\). Moreover \(B'\) acts faithfully
on \(H/U\). An element acting trivially there induces the same
permutation for \(h\) and \(b(h)\) for every \(h\), forcing
\(b(h)=h\). This gives a faithful action of \(G\) as any element
acting trivially belongs to \(B'\).

\subsection{The edge test}
\label{tri:sec-edge-test}

A group action on the vertices does not specify which pairs to
join. Choose an element \(\rho\in H\) for which \(D=U\rho U\)
is disjoint from \(U\) and satisfies \(D^{-1}=D\). The orbit of
the directed edge \((U,\rho U)\) gives the simple undirected graph
\[
        A(hU,kU)\quad\Longleftrightarrow\quad h^{-1}k\in D.
\]
We reuse \(D\) here for the double coset. The same test can
be made with the direct group of a regular orientable map by
Proposition~\ref{tri:prop-direct}.

\begin{proposition}[Two tests on the base edge]\label{tri:prop-double-coset}
Let \(a\in N_H(U)\) and let \(\lambda\) act by \(hU\mapsto haU\).
Put \(U_1=\rho U\rho^{-1}\). For \(f\in B'\) write
\(\mathrm{GH}(\lambda,f)\) for \eqref{tri:eq-gh} on all pairs.
Then
\begin{align}
  \text{\rm(H1)}&\quad\Longleftrightarrow\quad
      \rho a\rho^{-1}a\in U_1U .\label{tri:eq-h1-coset}\\
  \mathrm{GH}(\lambda,f)&\quad\Longleftrightarrow\quad
     D a=\alpha_f(D).\label{tri:eq-gh-coset}
\end{align}
The second test is just
\(U\rho aU=U\alpha_f(\rho)U\).
\end{proposition}
\sourcecredit{Cote~79, scans~177--178, (58)--(62), and scans
184--186, (17)--(25) \citep{GrothCote79}. The calculation of
(62) stops at two existence conditions for group elements.
The second test eliminates both.}

\begin{proof}\label{tri:prop-double-coset:proof}
For (H1) the forward implication is enough. Applying it to
\((\lambda^{-1}t,\lambda s)\) gives the reverse one by symmetry.
The forward implication need only be tested on \((U,\rho U)\)
since \(\lambda\) commutes with \(H\). Its image under the two
opposite endpoint changes is \((aU,\rho a^{-1}U)\). It is an
edge precisely when some element taking \(U\) to \(aU\) also
takes \(\rho U\) to \(\rho a^{-1}U\). Thus
\[
         aU\ \cap\ (\rho a\rho^{-1})^{-1}U_1
                       \ne\varnothing .
\]
This is \eqref{tri:eq-h1-coset}.

For the second test, write \(s=hU,\ t=kU\). Since \(f\) fixes
the origin it acts on cosets by \(\alpha_f\). The right-hand
adjacency condition is
\(\alpha_f^{-1}(h^{-1}ka)\in D\). The variable \(h^{-1}k\)
runs through \(H\). Thus the equivalence is exactly
\(Da=\alpha_f(D)\), and \(a\) normalizes \(U\).
\end{proof}

\paragraph{The earlier version with a unique element.}\phantomsection
\label{tri:par-unique-edge}
When \(H\) acts simply transitively on directed edges, the element
in the displayed intersection is unique. Writing it \(az\)
gives the equivalent test
\[
             \exists!\ z\in U,\qquad a\rho^{-1}az\rho\in U .
\]
This is (34) on scan~112. The second image of the edge must be
\(\rho a^{-1}s_0\), as in the two separate point equations there.
Substitution of \(t_0\) for the final \(s_0\) in the preceding
pair would give a different condition. A commuting permutation
cannot send \(s_0\) to a neighbor, since its image is fixed by
\(U\) and \(U\) is transitive on at least two neighbors.

On scan~113, (34$'$), let \(H\) be the direct group.
If \(\lambda\) also commutes with the reflection \(\tau_0\)
exchanging \(s_0,t_0\), we may replace \(\rho\) by \(\tau_0\)
in the test. Indeed \(\lambda^{-1}t_0=\tau_0a^{-1}s_0\)
and \(\tau_0\) normalizes \(H\). Thus the second stabilizer
condition is \(a\tau_0az\tau_0\in U\). It is \(a\), called
\(g\) there, that represents the commuting permutation in
\(N_H(U)\). The reflection chooses the other endpoint.

The normalizer in (21) on scan~185 is the one at the first
endpoint. Membership in \(N_H(U_1)\) in the parenthesis following
(24) would depend on the representative. On the tetrahedron take
\(H=\mathfrak S_4\), \(s_0=0\), \(t_0=1\). The identity permutation
of the coset space by right multiplication is represented equally
by \(1\) and by \(a=(1\ 2\ 3)\in U\). The latter conjugates the
stabilizer of \(1\) to that of \(2\). Both representatives pass
\eqref{tri:eq-h1-coset}.

\paragraph{An edge test on R28.1.}
Use \(H=G_0\) in Counterexample~\ref{tri:ex-axes} and take
\(s_0=s\). Then \(|U|=24\) and \(|D|=12\cdot24\).
There are \(48\) elements of \(B'\), half preserving and half
exchanging the two graphs. Hence for each of the two scalar
classes exactly \(24\) choices of \(f\) pass the second test.
The program \texttt{verify\_pointed\_groups.py} compares the
double cosets with adjacency on the labeled vertices.

\paragraph{Recovering the full family.}
In the faithful situation after Theorem~\ref{tri:thm-central-lift},
suppose this orbital graph gives a connected simplicial surface by
filling its triangles and \(H\) acts transitively on its flags.
Let \(\beta:Z=N/U\to Q\) be an isomorphism. Suppose that for each
\(aU\in Z\) and a lift \(f\in B'\) of \(\beta(aU)\) we have
\(Da=\alpha_f(D)\). The test is independent of the lift since
inner conjugation by \(U\) preserves \(D\). Then \(G\) is the
full group of the family of twists by the central lifts, and
\begin{equation}\label{tri:eq-sign-square}
             \kappa(aU)^{-1}=\beta\bigl((aU)^2\bigr).
\end{equation}

Indeed \(H\) is the full group of \(A\) by flag propagation.
The second test gives \(f\cdot A=A_\lambda\) for
\(\lambda=\varphi(aU)\), so the orbit under \(G\) is exactly
the family of twists. The stabilizer in \(G\) is \(H\). Thus
different \(aU\) give different types. Any permutation preserving
the family can be matched on the image of \(A\) by an element
of \(G\). Their quotient preserves \(A\) and belongs to \(H\).
Finally \(\varphi(aU)\) acts by the square on types, while its
image in \(Q\) is \(\kappa(aU)^{-1}\), proving
\eqref{tri:eq-sign-square}. The comparison on scans~175--176
uses the inverse convention if one writes \(\kappa\) in place
of \(\kappa^{-1}\). This square concerns unoriented types.
The signed question is \eqref{tri:eq-signed}.

\paragraph{A local test without an orientation.}
Suppose the old graph has induced polygonal links of length
\(n\), and \(\lambda\) satisfies (H1) and commutes with a group
acting transitively on its flags. We can recover a uniform
polygon exponent without first constructing \(f\). On the set
\(E=N_A(s)=N_{A_\lambda}(\lambda s)\) assume the graph induced
by \(A_\lambda\) is a cycle. The stabilizer of \(s\) in this group acts on
\(E\) as the full dihedral group of order \(2n\). It preserves
the second cycle by commutation, so it is the full dihedral
group there too. Its unique cyclic subgroup of order \(n\)
gives the common rotations. The two cycles therefore differ by
a unit power up to sign, independent of \(s\) by transitivity.
Every edge of \(A_\lambda\) is recovered from these cycles if it
belongs to a triangle. In the present setting the cycle condition
already ensures this, by looking at the link of one endpoint.

For just the triangle condition, the edge
\(\{s,\lambda t\}\) with \(A(s,t)\) has a third vertex precisely
when
\[
                  N_A(\lambda^{-1}s)\cap N_A(t)\ne\varnothing .
\]
This is the length-three walk of
Theorem~\ref{thm:tri-displaced-star}. Thus the two tests suggested
on scans~187--188 have different strengths. A triangle at one edge
is sufficient for coverage by transitivity. For a polygon exponent
one must also know the cyclic link structure.

\paragraph{Which product turns the face?}\phantomsection\label{tri:par-face-order}
In the presentation (57) on scan~176 the cubic relation
is \((\tau_1\tau_0)^3=1\). This follows from the labeling
in (21) on scan~165 \citep{GrothCote79}. The face rotation
is \(\rho_\infty=\tau_1\tau_0\), the edge half-turn is
\(\rho_1=\tau_0\tau_\infty\), and
\(\rho_0=\tau_\infty\tau_1\) turns around the vertex.
The reversed product \(\tau_1\tau_\infty\) in (57b)
generates the same vertex rotations. Imposing the cubic
relation on this product would force the valence to divide
three.
\section{Reconstructing a graph from one contour}
\label{tri:sec-contour}

Can one prescribe a link before knowing which vertex will have
that link? On cote~79, scans~191--198, Grothendieck keeps the
collection \(\mathcal E\) of open neighborhoods and forgets the
map \(s\mapsto N(s)\). A single local choice then determines at
most one graph. We give two tests for existence. They allow even
a link that falls into several circuits.

Call a simple graph \emph{triangular} here if there are no isolated
vertices and every edge has exactly two common neighbors of its
ends, as in (2) on scan~191. The induced graph on each neighborhood
is two-regular. Its components are cycles of length at least three
or, for infinite neighborhoods, possibly doubly infinite paths.
Indeed, continuing without backtracking either closes up or visits
new vertices in both directions. The induced graphs, called
\emph{contours}, recover the edge set by union, since every edge
occurs opposite a third vertex. We read the intersection in
(12) on scan~192 as the restriction \(A_i\cap\mathfrak P_2(E)\).
Scan~193 writes the set of pairs explicitly for \(E=E_0\).

\paragraph{Frames and stabilizers.}
A frame is an ordered triangle \((s,t,u)\). Forgetting entries
or order shows that transitivity on frames implies transitivity
on vertices, directed and undirected edges, and triangles.
Freeness requires a separate argument in (10) of scan~192
\citep{GrothCote79}. For example the two disjoint tetrahedra
have \(48\) frames and an automorphism group of order
\(2(4!)^2\), transitive on them. Fixing a frame leaves the second
tetrahedron free to move. Even a connected example occurs over
\(\mathbb F_9\) in \S\ref{ivs:splitlinks}.

When the graph and its contours are connected, fixing a frame
fixes its neighbor across each edge, since the other third vertex
is unique. Walking around one contour reaches every face at its
center. Moving the center along edges reaches the entire graph.
Thus a transitive permutation group on frames induced by graph
automorphisms acts freely in this case.

\begin{proposition}[Two tests for a prescribed contour]
\label{tri:prop-contours}
Let \(A\) be connected and triangular, with every contour a cycle
of length \(n\). Let \(G\le\operatorname{Aut}(A)\) be transitive on
frames. On one \(E_0\in\mathcal E\), number the vertices consecutively
modulo \(n\). Choose \(u\) up to sign with \(2u\ne0\bmod n\), and
join \(j\) to \(j\pm u\). Transport these edges by \(G\) to each
\(E\in\mathcal E\), giving a contour \(C_E\). Write
\[
     B=\bigcup_{E\in\mathcal E}e(C_E),\qquad
     N_B(x)=\bigcup_{\substack{E\in\mathcal E\\x\in E}}N_{C_E}(x).
\]
There is a \(G\)-invariant triangular graph with the old collection
of neighborhoods and the prescribed contour on \(E_0\) exactly when
\begin{equation}\label{tri:eq-contours}
      N_B(s_0)\in\mathcal E,\qquad
      |N_B(x)\cap N_B(y)|=2
\end{equation}
for one vertex \(s_0\) and one edge \(xy\) of \(B\).
The graph is then \(B\). It is connected, and \(G\) acts simply
transitively on its frames. Its contours are connected precisely
for \(u\) a unit, in which case \(G=\operatorname{Aut}(B)\).
Every \(G\)-invariant triangular graph with these neighborhoods
arises exactly once.
\end{proposition}
\sourcecredit{Grothendieck, cote~79, scans~193--198, (15)--(24)
\citep{GrothCote79}. The two local tests complete the construction
left at (24), following the ChatGPT Pro analysis of these pages.
For connected contours compare \citep[Theorems~59.4 and 59.6,
pp.~302--304]{Hua2026}.}

\begin{proof}\label{tri:prop-contours:proof}
Fix an old center \(s\) of \(E_0\). Its stabilizer acts transitively
on the directed edges of the old polygon. Hence its image is the
whole dihedral group of order \(2n\). The setwise stabilizer of
\(E_0\) has the same image, since it preserves the induced graph.
This proves that transport to \(E\) is independent of the choice
of transporter.

Here is the local classification. In the cyclic numbering any
permutation commuting with translations is a translation, determined
by the image of \(0\). Thus the permutations commuting with the rotations form
the free rank-one module \(\mathbb Z/n\) under composition and
taking powers. A two-regular invariant simple graph must have
neighbors \(u,-u\) at zero, distinct and nonzero, by translation
and symmetry. The two successors commuting with rotations have steps
\(u,-u\), even if there are \(\gcd(n,u)\) components. Unit steps
give the polygon torsor under \((\mathbb Z/n)^\times/\{\pm1\}\)
after forgetting the orientation. The normalizer of the translations
consists of \(j\mapsto b+aj\) with \(a\) a unit, by conjugating the
step one. The inverse image of \(\{\pm1\}\) under the multiplier is
the full dihedral group. Its rotation subgroup has multiplier \(1\).
This distinguishes the two groups in the margin of scan~197.
Each directed edge of the new contour is the image of \((0,u)\)
under exactly one dihedral element.

In particular \(G\) acts transitively on the directed edges of
\(B\). The first test in \eqref{tri:eq-contours} gives the whole
collection by transitivity on vertices and on \(\mathcal E\).
The second gives triangularity everywhere. On each \(E\) the induced
graph is now two-regular and contains \(C_E\), hence equals it.
Conversely any solution induces these contours by transport and
is their union. This also proves uniqueness of the step up to sign.

Every old edge has both ends in some \(E\), now the neighborhood
of a vertex for \(B\). Thus it can be traversed in two new steps,
which proves connectedness. For \(n=4\) there is only one possible
step up to sign, so \(B=A\). Otherwise the old center of each
\(E\) is unique by Lemma~\ref{bt:lem-double-cone}, applied to the
surface of all old triangles. Consequently \(|G_E|=2n\) by freeness
on old frames. If \(N_B(x)=E\), then \(G_x\subseteq G_E\), and
\(|G_x|=2n\) by the old action. Hence \(G_x=G_E\). Its action on
the directed edges of \(C_E\) is simply transitive, proving the
assertion about new frames. For a unit step, propagation in the
connected new contours gives freeness even for the full group.
Transitivity of \(G\) then forces equality.
\end{proof}

The tests concern the induced contours, including their labels.
In \S\ref{ivs:polarity} we shall instead keep the incidence between
vertices and neighborhoods and vary the assignment of centers.

\chapter{Regular figures over rings}\label{ch:regular}
\noindent\textit{Methods: flag frames, coefficient ideals, cyclotomic localization, affine support stabilizers, and finite incidence certificates.}

Grothendieck's regular figures are generated by transformations changing one member of a flag. Their matrices, their geometric orbits, and the maps from parabolic cosets to affine supports can all be computed over the coefficient ring. We carry out those computations, retaining the nonreduced fibers of the parameter schemes and the incidence equations after every nonzero base change. The maps whose fibers measure lost data are displayed explicitly: the fixed-point-set map for a Klein group, the coset-to-support maps for a polyhedron, and the functors forgetting a polygon frame or a chosen cyclic graph.

The historical programme already included realizations over general base rings. In the \emph{Esquisse}, Grothendieck connects his cube and icosahedron courses with geometric realizations of combinatorial maps, then describes the passage to arbitrary coefficient rings \citep[\S4, p.~21]{GrothendieckEsquisse1997}. To\"en returns to this thread when discussing the projected \emph{Digressions combinatoires} \citep[71:27--72:18]{ToenBnFSMF2025}. Erschler studied the symmetry groups of regular polyhedra over finite fields \citep{Erschler1998RegularPolyhedra}. In \citet[\S\S1.2 and~2, pp.~2--4]{Ji2023RegularPolyhedra}, the basis vectors are the vertex, the midpoint of the edge and the center of the face of a flag, measured from the center of the solid. Products of the three reflections give matrices for the rotations. Ji specializes these matrices in \S3.1 and treats the square tilings in Proposition~3.2. For the icosahedron the exact change to the affine frame below explains both the reduction at five and the need for different coordinates at two and three (p.~\pageref{rf:par-ji}). The broader finite-field classification by way of triangular modular curves is the subject of Ji's announcement of joint work with Voight \citep{JiVoightAnn}. We use no classification from that announcement.

The arguments have the following main steps.
\begin{enumerate}
\item The centralizer of the standard Klein group is that group itself. Its normalizer has order \(24\), and the fixed-point-set map is exactly \(G/N\to G/H\), with fiber sizes one and five in the characteristics specified in Theorem~\ref{rf:thm:six-point-reconstruction}.
The marked curve is recovered from a different fiber, a free
orbit above the quotient point, in Theorem~\ref{og:thm-four}.
\item Under the pinned rank-one hypotheses, the flag orbit constructs a unique affine frame over every base ring. In that frame the coefficient ideal of the \(n\)-th polygon rotation minus the identity is \((F_n)\). Inverting the lower-period factors gives the canonical parameter ring and its complete nonreduced fibers in Theorem~\ref{rf:thm-period-rings}. Keeping the frame and allowing either determinant gives the additional component and square-zero direction of Theorem~\ref{rf:thm-two-periods}.
\item Primitive columns modulo all scalar square roots of one give the point orbit of the signed adjoint action. Idempotents and the quadratic norm-one equation give its line and plane stabilizers, hence every support fiber in Theorem~\ref{rf:thm-poly-adjoint-supports}.
\item Under the flag bijection \(g\mapsto g\phi\), rank changes act by right multiplication. The fiber of \(G/P_H\to G/K_H\) is the component set of the corresponding residue. Theorems~\ref{rf:thm-poly-five} and~\ref{rf:thm-poly-seventyeight} realize a fiber of size two by explicit affine configurations.
\item Every forbidden relation among the nine integral models has obstruction coefficients generating the unit ideal. The exact finite calculation proves this for all \(9{,}907\) tests, and therefore proves the universal incidence and full affine-automorphism assertions of Theorem~\ref{rf:thm-poly-integral}.
\item Coefficient comparison determines the unique invariant quadratic polynomial up to a scalar and a constant. Its tridiagonal continuants give the polar determinants, half-discriminants, and center equations in Propositions~\ref{rf:prop-ring-invariant-quadric} and~\ref{rf:prop-ring-quadric-loci}.
The question about extending automorphisms of the conic to
its plane is answered on p.~\pageref{rf:prop-plane-restriction}.
\item A choice of vertex and generator puts a cyclic system in
the two-parameter frame. Changing the generator acts on the
trace coordinate by a power polynomial. Its fixed schemes
determine exactly which permutations lift
(Theorem~\ref{rf:thm-vertex-forms} and Corollary~\ref{rf:cor-step-fixed}).
\item The two rotation characters in characteristic zero are inverse primitive characters. Comparing their Galois action with inertia restricts the wild finite-\'etale degrees to the three pairs in Theorem~\ref{rf:thm-ring-integral-descent}; the displayed torsors prove existence in every permitted case.
\end{enumerate}

For the original affine results on pinned figures, the arithmetic
existence theorem, and the original counterexamples see
versions~1 and~3 of the AI-produced work \citep{EarlierPolyhedra2026,RegularFigures2026}. Grothendieck's formulas and questions, Beauville's normalizer calculation, Vince's residue criterion, the matrix constructions of Monson and Ivi\'c Weiss, Stanier's generalized Farey maps, and Dolgachev and Duncan's half-discriminant criterion are credited at the point of use.

The proofs of polygon closure, pinned normal forms, the six-point stabilizer calculation and the universal icosahedral assertions appear in \citep[\S42, Theorem~42.1, pp.~209--210; \S68, Theorems~68.4--68.6, p.~348; \S43, Theorem~43.1 and Counterexample~43.2, pp.~212--213; \S66, pp.~335--341]{Hua2026}. The closure argument uses the recurrence, Cassini identity and B\'ezout mechanism of Theorem~42.1; the exact translation-coordinate comparison is given beside Lemma~\ref{rf:lem-period-closure}. 

We distinguish scan numbers from manuscript foliation, giving their correspondence wherever it has been verified. For the octahedral proposition in cote~67, the locators are archive page~85, handwritten page~88 and scan~86.

All rings are commutative with identity. A nonzero algebra has \(1\ne0\). Selected points are sections; selected lines and planes are split relative affine subspaces. An automorphism is an invertible affine map inducing one global permutation of each specified finite set. This convention is part of every group assertion over a disconnected ring.
\section{Six-point configurations and their normalizers}
\label{rf:sec:octahedral-configurations}

\emph{Methods: diagonalization of involutions, the centralizer--normalizer exact sequence, and reconstruction from fixed-point pairs.}

The normalizer of a Klein four-group determines an action on six fixed points. The morphism forgetting their three fixed-point pairs is described below as \(G/N\to G/H\). Its fibers have size one outside characteristic \(5\), and size five in characteristic \(5\).

\sourcecredit{Grothendieck's cote~67 proposition, archive page~85, handwritten page~88, scan~86 \citep{GrothCote67}, asserts the Klein-group, octahedral-normalizer and six-point correspondences. The transcription reads an algebraically closed field, with closure under taking square roots sufficient, and excludes characteristic two. For the variants see p.~\pageref{og:sf-paired-scope}. The characteristic-five exception below already occurs over an algebraically closed field. Beauville gives the centralizer and normalizer in the proof of Theorem~4.2(3), arXiv version, pp.~7--8 \citep{BeauvillePGL2010}. Theorem~43.1 and Counterexample~43.2 of the compilation give the six-point stabilizer counts and the exceptional \(\PGL_2(\F_5)\), in discussion of cote~64 \citep[\S43, pp.~212--213]{Hua2026}. The reduced automorphism group \(\PGL_2(\F_5)\simeq\mathfrak S_5\) also occurs in the human calculation \citep[p.~25]{GoldsteinGuralnickHoweZieve2008}. Cardona and Nart identify the same characteristic-five group as the reduced automorphism group of \(y^2=x^5-x\) \citep[Theorem~3.1, PDF p.~9]{CardonaNart2007}; the reduction is the homomorphism induced by the double-cover coordinate, with kernel the hyperelliptic involution \citep[\S2, PDF p.~7]{CardonaNart2007}. The proof below supplies the homogeneous-space map, its five explicit Klein groups and a faithful five-object permutation action. Compare the earlier calculation on scan~86 in \citet[O02--O04]{IVNotesShadows} and the two proofs in \citet[Part A.5]{IVCollarStudies}. For the conjugacy in characteristic three see also \citet[\S4.6, Proposition~4.16 and Corollary~4.18]{IVFaberIrregular}.}

In the following field calculations, \(k\) is a quadratically closed field of characteristic different from \(2\), and \(G=\operatorname{PGL}_2(k)\). We choose \(i\in k\) with \(i^2=-1\). For a subgroup \(V\) isomorphic to \((\mathbb Z/2\mathbb Z)^2\), let \(S(V)\) be the union of the fixed-point sets of its three nonidentity elements. Let \(\mathcal V\) be the set of these subgroups.

\Needspace{5\baselineskip}
\begin{proposition}[The Klein normalizer]\label{rf:prop:klein-normalizer}
Every member of \(\mathcal V\) is conjugate to
\[
 V_0=\{z\mapsto z,\ z\mapsto-z,\ z\mapsto 1/z,\ z\mapsto-1/z\}.
\]
Its centralizer is \(V_0\), and its normalizer \(N=N_G(V_0)\) is isomorphic to \(\mathfrak S_4\). Conjugation gives an exact sequence
\[
 1\longrightarrow V_0\longrightarrow N\longrightarrow
 \operatorname{Aut}(V_0)\simeq\mathfrak S_3\longrightarrow1.
\]
The assignments \(V\mapsto N_G(V)\) and \(\Gamma\mapsto\) the normal Klein four-subgroup of \(\Gamma\) are inverse bijections between \(\mathcal V\) and the subgroups of \(G\) isomorphic to \(\mathfrak S_4\).
\end{proposition}

\begin{proof}\label{rf:prop:klein-normalizer:proof}
We use Beauville's centralizer computation, spelling out its applicability to quadratically closed fields and to characteristic \(3\). A nonidentity involution has two distinct eigenlines: a representing matrix has square scalar, its eigenvalues lie in \(k\), and their ratio is \(-1\). After taking the two fixed points to \(0,\infty\), the involution is \(a(z)=-z\). A second commuting involution must exchange these two points, since the maps fixing both individually are \(z\mapsto cz\), with \(a\) their only nonidentity involution. Thus it has the form \(b(z)=c/z\); a scaling using a square root of \(c\) makes \(c=1\).

A projectivity commuting with \(a\) is either \(cz\) or \(c/z\). Commutation with \(b(z)=1/z\) forces \(c^2=1\). Hence \(C_G(V_0)=V_0\), so conjugation embeds \(N/V_0\) into \(\mathfrak S_3\). The projectivities
\[
 r(z)=iz,\qquad h(z)=\frac{z+1}{z-1}
\]
normalize \(V_0\). On its three nonidentity elements they induce distinct transpositions, proving surjectivity and \(|N|=24\).

For the identification with \(\mathfrak S_4\), consider the three pairs
\[
 \{0,\infty\},\qquad\{1,-1\},\qquad\{i,-i\}.
\]
Choosing one point of each pair gives eight triples, or four unordered pairs of complementary triples. The permutations preserving the three pairs act on these four objects. The kernel consists of the identity and the permutation exchanging all three pairs simultaneously. Indeed, label choices by \((\mathbb Z/2\mathbb Z)^3\) modulo the diagonal subgroup; the images of the three coordinate vectors are the three nonzero differences in this two-dimensional quotient. A trivial action must fix each of these differences, and its remaining translation is diagonal. The simultaneous exchange cannot come from a projectivity: the exchanges \(0\leftrightarrow\infty\) and \(1\leftrightarrow-1\) prescribe \(-1/z\), which fixes \(i\) and \(-i\). Thus \(N\) acts faithfully on four objects. Its order makes this action an isomorphism with \(\mathfrak S_4\).

Finally, the identity and the three double transpositions form the unique normal Klein subgroup of an abstract \(\mathfrak S_4\). An embedded \(\mathfrak S_4\) therefore lies in the normalizer of this subgroup, and both groups have order \(24\). The two assignments in the statement are consequently inverse.
\end{proof}

\Needspace{5\baselineskip}
\begin{theorem}[Fibers of the fixed-point-set map]\label{rf:thm:six-point-reconstruction}
Put
\[
 S_0=\{0,\infty,1,-1,i,-i\},\qquad H=\operatorname{Stab}_G(S_0),
 \qquad \mathcal S=\{gS_0:g\in G\}.
\]
The six points of \(S(V)\) are distinct for every \(V\in\mathcal V\). The map \(V\mapsto S(V)\) is the map
\[
 G/N\longrightarrow G/H,\qquad gN\longmapsto gH,
\]
under the bijections \(gN\mapsto gV_0g^{-1}\) and \(gH\mapsto gS_0\). Its fibers have the following descriptions.
\begin{enumerate}
\item In characteristic different from \(5\), \(H=N\), and the map is bijective.
\item In characteristic \(5\), \(S_0=\mathbb P^1(\mathbb F_5)\),
\[
 H=\operatorname{PGL}_2(\mathbb F_5)\simeq\mathfrak S_5,
 \qquad |H|=120,
\]
and each fiber has five elements. Over \(S_0\) these are exactly
\[
 V_b=\left\{z,\ 2b-z,\ b+\frac{1}{z-b},\ b-\frac{1}{z-b}\right\},
 \qquad b\in\mathbb F_5.
\]
\end{enumerate}
Retaining the three fixed-point pairs gives a bijection in every characteristic under consideration.
\end{theorem}

\noindent\emph{Proof mechanism.} A projective involution is recovered from its two fixed points. We test which of the fifteen pairs in \(S_0\) give involutions preserving the whole set. Twelve pairs form a single normalizer orbit; its representative forces characteristic \(5\). In that characteristic the five explicit groups give a faithful permutation action on five objects.

\begin{proof}\label{rf:thm:six-point-reconstruction:proof}
Conjugacy in Proposition~\ref{rf:prop:klein-normalizer} gives the six distinct points and the displayed homogeneous-space map. The three fixed-point pairs of \(V_0\) are called opposite pairs. The normalizer is transitive on \(S_0\): its generators \(r,h\), together with \(V_0\), carry \(\infty\) to all six points. The stabilizer of \(0\) contains \(r\), which acts transitively on its four nonopposite partners. Consequently the normalizer acts transitively on all twelve nonopposite pairs.

There is a unique nonidentity projective involution fixing any prescribed pair of points individually. For the representative pair \(\{0,1\}\) it is
\[
 j(z)=\frac{z}{2z-1}.
\]
Preservation of \(S_0\) forces \(j(\infty)=1/2\) to be one of \(\pm1,\pm i\). Equality with \(1\) is impossible. Equality with \(-1\) forces characteristic \(3\); equality with either \(\pm i\) forces characteristic \(5\) after squaring. In characteristic \(3\), however, \(j(i)=1+i\), which lies outside \(S_0\). Thus outside characteristic \(5\), the three involutions in \(V_0\) are precisely the projective involutions whose fixed points lie in \(S_0\) and which preserve \(S_0\). Every set stabilizer permutes them by conjugation. This proves \(H=N\), and the homogeneous-space map is then bijective.

In characteristic \(5\) we take \(i=2\). Any element of \(H\) has the same images of \(\infty,0,1\) as a unique element of \(\operatorname{PGL}_2(\mathbb F_5)\), hence equals that element. Conversely every element of this finite projective group preserves \(S_0\). There are \(6\cdot5\cdot4=120\) possible images of an ordered projective triple, giving \(|H|=120\). The fiber of \(G/N\to G/H\) has size \([H:N]=5\).

Translation by \(b\) conjugates \(V_0\) to the displayed \(V_b\), whose fixed-point pairs are
\[
 \{\infty,b\},\qquad\{b-1,b+1\},\qquad\{b-2,b+2\}.
\]
These five pairings are distinct. They therefore give every group in the fiber. They also give an explicit isomorphism \(H\simeq\mathfrak S_5\): let \(H\) act by conjugation on the five groups. On the index \(b\), translation by \(c\) acts by \(b\mapsto b+c\), dilation by \(a\) acts by \(b\mapsto ab\), and inversion acts by
\[
 \phi(0)=0,\qquad\phi(b)=\frac{3}{b}\quad(b\ne0).
\]
For inversion, the pair of the pairing for \(V_b\) that contains \(0\) is \(\{0,2b\}\), which maps to \(\{\infty,1/(2b)\}\). This gives the formula.

An affine projectivity in the kernel must be the identity, by its action on the five indices. A nonaffine projectivity has the form \(a+c/(z-d)\), with \(c\ne0\). Its induced action is \(b\mapsto a+c\phi(b-d)\). A trivial action would give \(a=d\) by setting \(b=d\), and then \(3c=x^2\) for every nonzero \(x\in\mathbb F_5\). Taking \(x=1,2\) contradicts \(1\ne4\). The action is faithful; the two groups have order \(120\), so it is an isomorphism with \(\mathfrak S_5\).

Finally, from the three fixed-point pairs we recover their three unique involutions. Thus the stabilizer of the paired configuration is exactly \(N\), and the map from \(G/N\) to paired configurations is bijective, including in characteristic \(5\).
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}[Face stabilizers]\label{rf:prop:octahedral-face-stabilizers}
For the octahedral action of \(N\), a face has stabilizer of order \(3\). An unordered pair of opposite faces has stabilizer isomorphic to \(\mathfrak S_3\); this subgroup meets \(V_0\) trivially and gives a splitting \(N=V_0\rtimes\mathfrak S_3\).
\end{proposition}

\begin{proof}\label{rf:prop:octahedral-face-stabilizers:proof}
Use the eight triples and four complementary pairs in the proof of Proposition~\ref{rf:prop:klein-normalizer}. The faithful action on the four pairs identifies their stabilizers with point stabilizers in \(\mathfrak S_4\), hence with \(\mathfrak S_3\). Each nonidentity element of \(V_0\) exchanges the choices in exactly two opposite vertex pairs. It therefore fixes no complementary pair of triples, so the pair stabilizer meets \(V_0\) trivially. Their orders now give the splitting.

The normalizer is transitive on the eight triples. For example, \(V_0\) produces all four even exchanges from any triple, and \(r\) changes their parity. Orbit--stabilizer gives a face stabilizer of order \(24/8=3\).
\end{proof}

\Needspace{5\baselineskip}
\begin{remark}[An explicit exceptional fiber]\label{rf:rem:octahedral-translation-control}
In characteristic \(5\), translation \(z\mapsto z+1\) fixes the set \(S_0\) and carries \(V_0\) to \(V_1\). Its order is \(5\), so it cannot lie in the normalizer of order \(24\). This gives a concrete witness for the fiber of size five. In characteristic \(3\), the normalizer still has order \(24\), and the fixed-pair test in the proof excludes the extra twelve involutions.
\end{remark}

\section{Explicit octahedral complements and the paired configuration groupoid}
\label{of:sec-octahedral-complements}

Proposition~\ref{rf:prop:klein-normalizer},
Theorem~\ref{rf:thm:six-point-reconstruction} and
Proposition~\ref{rf:prop:octahedral-face-stabilizers} already give the
normalizer, its six-point fibers and its face stabilizers. We now give
the inverse between projectivities and signed vertex permutations,
the four actual splitting maps, and the complete morphism comparison
for paired configurations. These maps attach the two source
corrections to their exact mathematical statements.

As in \S\ref{rf:sec:octahedral-configurations}, let \(k\) be a
quadratically closed field of characteristic different from two,
choose \(i^2=-1\), and put
\[
 \begin{gathered}
 G=\PGL_2(k),\qquad
 V_0=\{z,-z,1/z,-1/z\},\qquad \Gamma=N_G(V_0),\\
 S_0=\{0,\infty,1,-1,i,-i\},\qquad
 \mathcal P_0=\{\{0,\infty\},\{1,-1\},\{i,-i\}\}.
 \end{gathered}
\]
A \emph{face} is a three-element subset of \(S_0\) containing one
point from each pair of \(\mathcal P_0\). Its opposite face is its
complement in \(S_0\). This gives eight faces and four unordered
opposite-face pairs.

\begin{theorem}[Projectivities, signed vertices and the four splitting maps]
\label{of:thm-splittings}
The bijection to the real octahedral vertices
\[
 \begin{array}{c|rrrrrr}
 x&1&-1&i&-i&0&\infty\\\hline
 \rho(x)&e_1&-e_1&e_2&-e_2&e_3&-e_3
 \end{array}
\]
identifies the \(\Gamma\)-action exactly with the group
\[
 \mathcal O^+=\{M:e_j\mapsto\epsilon_j e_{\pi(j)},\
 \pi\in\mathfrak S_3,\ \epsilon_j\in\{1,-1\},\
 \epsilon_1\epsilon_2\epsilon_3\operatorname{sgn}(\pi)=1\}.
\]
The inverse projectivity \(\Theta(M)\) is the homogeneous formula
\eqref{of:eq-mobius-inverse} below. For
\(T_0=\{0,1,i\}\), the stabilizer of the opposite-face pair
\(\{T_0,S_0\setminus T_0\}\) is the image of the section
\begin{equation}\label{of:eq-section}
 \mathfrak S_3\longrightarrow\Gamma,
 \qquad \pi\longmapsto\Theta(M_\pi),
 \qquad M_\pi e_j=\operatorname{sgn}(\pi)e_{\pi(j)}.
\end{equation}
Its restriction to \(\mathfrak A_3\) is the single-face stabilizer,
isomorphic to \(C_3\). The four opposite-face-pair stabilizers are
exactly the complements to \(V_0\) in \(\Gamma\); their sections
are the four \(V_0\)-conjugates of \eqref{of:eq-section}.
The action on these four objects gives \(\Gamma\cong\mathfrak S_4\),
with the explicit inverse~\eqref{of:eq-four-object-inverse}.
\end{theorem}
\sourcecredit{Grothendieck's cote~67 scans~84--85 supplies
\(V_0\), its three fixed-point pairs, the normalizer extension and
the opposite-face interpretation \citep{GrothCote67}.
Beauville's proof of Theorem~4.2(3) gives the centralizer and the two
normalizing homographies \citep[arXiv version, pp.~7--8]{BeauvillePGL2010}; the complete
coefficient calculation is already printed in
Proposition~\ref{rf:prop:klein-normalizer}, including characteristic
three. The parts of Beauville's paper used are its introductory prime-to-characteristic scope, the statement of Theorem~4.2 and the centralizer and normalizer proof of its case~(3). The group to which
that case is applied is the order-four Klein group; the displayed
generators below also verify the resulting action in characteristic
three directly. For the distinction between the two stabilizers see
the reading of the octahedron by Claude Opus~5.5
and \citet[O05--O06]{IVNotesShadows}. The source finding is on p.~\pageref{of:sf-single-face}.}

\begin{proof}\leavevmode\phantomsection\label{of:thm-splittings:proof}
By Proposition~\ref{rf:prop:klein-normalizer}, the group \(\Gamma\)
has order \(24\) and is generated by
\(r(z)=iz\) and \(s(z)=(z+1)/(z-1)\). For clarity, this generator
assertion follows directly from that proof: \(r^2(z)=-z\), conjugating
this involution by \(s\) gives \(1/z\), and the induced two
transpositions generate \(\operatorname{Aut}(V_0)\).
Their matrices on the displayed vertex labels are
\[
 R=\begin{pmatrix}0&-1&0\\1&0&0\\0&0&1\end{pmatrix},
 \qquad
 S=\begin{pmatrix}0&0&-1\\0&-1&0\\-1&0&0\end{pmatrix}.
\]
For example \(s\) exchanges \(0,-1\), exchanges \(\infty,1\),
and exchanges \(i,-i\). These matrices are signed permutations of
determinant one. A projectivity acting trivially on the six points
fixes \(\infty,0,1\), hence is the identity: fixing the first two
gives \(z\mapsto cz\), and fixing the third gives \(c=1\).
The vertex action is therefore injective. There are exactly
\(6\cdot4=24\) determinant-one signed permutation matrices, so this
injection identifies \(\Gamma\) with all of \(\mathcal O^+\).
Every such matrix preserves the inner product, since its column signs
square to one and its columns permute an orthonormal basis. Conversely
an orientation-preserving Euclidean symmetry of the octahedron fixes
its centroid, hence is linear orthogonal, and its images of
\(e_1,e_2,e_3\) form a signed permutation basis. Thus the same maps
identify the full orientation-preserving symmetry action of its convex
hull.

\paragraph{The inverse projectivity from three vertex images.}
For \(M\in\mathcal O^+\), let
\[
 A=\rho^{-1}(M\rho(\infty)),\quad
 B=\rho^{-1}(M\rho(0)),\quad
 C=\rho^{-1}(M\rho(1)).
\]
Choose nonzero homogeneous columns \(a,b,c\in k^2\) representing
these three distinct points, and use the determinant pairing
\([u,v]=\det(u,v)\). Set
\begin{equation}\label{of:eq-mobius-inverse}
 \Theta(M)=\left[\, [c,b]a\ \ [a,c]b\,\right]\quad
 \text{as a class in }\PGL_2(k).
\end{equation}
Both coefficients and \([a,b]\) are nonzero, so the matrix is
invertible. Its columns send \(\infty\) and \(0\) to \(A\) and
\(B\); the identity
\([c,b]a+[a,c]b=[a,b]c\) sends \(1\) to \(C\).
Scaling \(a,b,c\) multiplies the whole matrix by the product of
the three scalars, so its projective class is independent of these
representatives. The inverse projectivity is represented by its
adjugate matrix. Uniqueness of a projectivity on an ordered triple,
and the preceding surjectivity of the vertex action, prove that
\(\Theta(M)\) has all six prescribed images. The two constructions
are inverse group homomorphisms: for composition this follows by
applying the same uniqueness to the three images.

\paragraph{The face-pair section.}
A matrix \(e_j\mapsto\epsilon_j e_{\pi(j)}\) preserves the pair of faces
\[
 \{\{e_1,e_2,e_3\},\{-e_1,-e_2,-e_3\}\}
\]
exactly when
all three signs have a common value \(\epsilon\). Its determinant
is \(\epsilon^3\operatorname{sgn}(\pi)\), so determinant one
forces \(\epsilon=\operatorname{sgn}(\pi)\). This proves the
stabilizer formula~\eqref{of:eq-section}. The equation
\(M_\pi M_\sigma=M_{\pi\sigma}\) proves it is a homomorphism.
The action on the three coordinate axes gives its inverse.
The three nonidentity elements of \(V_0\) are exactly the diagonal
sign matrices fixing one axis and negating the other two. Thus
conjugation by \(M_\pi\) permutes these three elements by \(\pi\).
This proves that \eqref{of:eq-section} is a section of the stated
normalizer quotient, with trivial intersection with \(V_0\).

It preserves the single positive face precisely when all signs are
positive, equivalently \(\pi\in\mathfrak A_3\). This group has
three elements and is generated by a three-cycle. The semidirect
product maps themselves are
\[
 \begin{aligned}
 V_0\rtimes\mathfrak S_3&\longrightarrow\Gamma,
 &(v,\pi)&\longmapsto v\Theta(M_\pi),\\
 g&\longmapsto\bigl(g\Theta(M_{\bar g})^{-1},\bar g\bigr),
 \end{aligned}
\]
where \(\bar g\) is the permutation of the three nonidentity
members of \(V_0\). The first coordinate of the inverse lies in
\(V_0\) by the kernel assertion, and substitution verifies both
composites. Conjugation permutes the corresponding three axis
involutions, which gives the multiplication rule in the semidirect
product.

\paragraph{The four-object inverse and all complements.}
Represent the four opposite-face pairs by the lines through
\[
 v_1=(1,1,1),\quad v_2=(1,-1,-1),\quad
 v_3=(-1,1,-1),\quad v_4=(-1,-1,1).
\]
Their only linear relation is \(v_1+v_2+v_3+v_4=0\), and any three
are independent. For \(\sigma\in\mathfrak S_4\), define
\(T_\sigma v_j=v_{\sigma(j)}\) for \(j=1,2,3\). The relation
proves the same formula for \(j=4\). Their inner products are
\(3\) on the diagonal and \(-1\) otherwise, so \(T_\sigma\) is
orthogonal. The map \(\mathbb R^4\to\mathbb R^3\) sending the
four standard basis vectors to the \(v_j\) has the diagonal line
as kernel. Permuting these four vectors acts trivially on that line,
so \(\det(T_\sigma)=\operatorname{sgn}(\sigma)\).
The formula
\begin{equation}\label{of:eq-four-object-inverse}
 \sigma\longmapsto
 \Theta\bigl(\operatorname{sgn}(\sigma)T_\sigma\bigr)
\end{equation}
therefore has determinant one on the vertex model. It preserves the
six vertices because every \((v_a+v_b)/2\), for \(a\ne b\), is one
of \(\pm e_1,\pm e_2,\pm e_3\). It induces \(\sigma\) on the
four lines. A determinant-one matrix fixing all four lines has
\(Mv_j=\delta_jv_j\), \(\delta_j\in\{1,-1\}\); uniqueness of
the relation makes all \(\delta_j\) equal. The common value must be
one, because \(\det(-I)=-1\). Thus the action is faithful and
\eqref{of:eq-four-object-inverse} is its inverse.

Each nonidentity member of \(V_0\) exchanges the chosen vertices in
exactly two antipodal pairs. It fixes no opposite-face pair, since
fixing that pair would exchange either zero or all three choices.
Consequently \(V_0\) acts regularly on the four objects. Their four
stabilizers are the four distinct \(V_0\)-conjugates of the section
above. Conversely, a complement has order six and maps isomorphically
to \(\mathfrak S_3\). Its normal subgroup of order three fixes a
unique object under the \(\mathfrak S_4\)-action, because a permutation
of order three on four letters is a three-cycle. Normality forces
the entire complement to fix that object. Its order equals the order
of that stabilizer, so the two groups coincide. This proves that the
four displayed sections account for every complement.
\end{proof}

\subsection{The paired groupoid and its exact forgetful functor}
\label{og:sec-paired-groupoid}

Define \(\mathscr V\) to have the Klein four-subgroups \(W\subset G\)
as objects and
\[
 \operatorname{Hom}_{\mathscr V}(W_1,W_2)
 =\{g\in G:gW_1g^{-1}=W_2\}.
\]
Define \(\mathscr N\) in the same way using subgroups isomorphic to
\(\mathfrak S_4\). Define \(\mathscr P\) to have as objects the
projective images \((hS_0,h\mathcal P_0)\); its morphisms are the
projectivities carrying both displayed sets and partitions to one
another. Finally \(\mathscr S\) has the six-sets \(hS_0\) as objects
and all projectivities carrying one such set to another as morphisms.
Composition in all four groupoids is multiplication in \(G\).

A four-point set is \emph{harmonic} when one ordering of its points
has cross-ratio \(-1\). We use the convention
\[
 [a,b;c,d]=\frac{(c-a)(d-b)}{(c-b)(d-a)},
\]
with the corresponding limits at infinity. Equivalently, for nonzero
homogeneous representatives the numerator and denominator are the
products of the same four determinant pairings. This defines the
cross-ratio without an affine-chart restriction.

\begin{theorem}[Pairing reconstruction and groupoid comparison]
\label{og:thm-paired-groupoids}
For every \(W\in\mathscr V\), let \(S(W)\) be the union of the
fixed points of its three nonidentity elements, and let
\(\mathcal P(W)\) be their three fixed-point pairs. The assignments
\[
 W\longmapsto N_G(W),\qquad
 W\longmapsto(S(W),\mathcal P(W))
\]
with the same element \(g\in G\) on morphisms are isomorphisms of
groupoids \(\mathscr V\to\mathscr N\) and
\(\mathscr V\to\mathscr P\). Their inverses recover respectively
the unique normal Klein subgroup and the three involutions given by
\eqref{og:eq-fixed-pair-involution}.

In characteristic different from five, an unordered pair of \(S_0\)
is a member of \(\mathcal P_0\) exactly when its four-point complement
is harmonic. The same test applies after any projectivity. It gives
an inverse on objects and morphisms to the forgetful functor
\(\mathscr P\to\mathscr S\).

In characteristic five, set \(i=2\). The five paired objects lying
over \(S_0=\mathbb P^1(\mathbb F_5)\) have partitions
\begin{equation}\label{og:eq-five-pairings}
 \mathcal P_j=
 \bigl\{\{\infty,j\},\{j+1,j-1\},\{j+2,j-2\}\bigr\},
 \qquad j\in\mathbb F_5.
\end{equation}
The forgetful functor is injective on each morphism set; its
endomorphism inclusion at \((S_0,\mathcal P_0)\) is
\(\Gamma\hookrightarrow\PGL_2(\mathbb F_5)\), of index five.
Translation \(z\mapsto z+1\) gives an explicit endomorphism of
\(S_0\) that does not lift to that fixed paired object. Thus the
functor is faithful and fails to be full in precisely this
characteristic. The object map is exactly
\(G/\Gamma\to G/\operatorname{Stab}_G(S_0)\).

An abstract oriented octahedron here has the usual octahedral
incidence structure and coherent cyclic face orders: adjacent faces
give opposite directions to their shared edge. After the choice of
\(i\), transporting the standard cyclic face
orientations through \(h:(S_0,\mathcal P_0)\to(hS_0,h\mathcal P_0)\)
defines a well-defined equivalence from \(\mathscr P\) to the
groupoid of abstract oriented octahedra. Its inverse on morphisms is
the projectivity reconstructed in Theorem~\ref{of:thm-splittings}.
Replacing \(i\) by \(-i\) reverses those transported cyclic face
orientations by the indicated vertex reflection in the proof.
\end{theorem}
\sourcecredit{Grothendieck's cote~67 scans~84--87 constructs
these fixed pairs, faces and the octahedral correspondence
\citep{GrothCote67}. The characteristic-five count and
five explicit Klein groups are already proved in Theorem~\ref{rf:thm:six-point-reconstruction}. See the characteristic-five example of
\citep[Counterexample~43.2]{Hua2026} and the pairing in
\citet[O04]{IVNotesShadows}. The source finding is on
p.~\pageref{og:sf-paired-scope}.}

\begin{proof}\leavevmode\phantomsection\label{og:thm-paired-groupoids:proof}
\paragraph{Recovery of the three involutions.}
For distinct projective points \(p,q\) represented by columns of an
invertible matrix \(B=[p\ q]\), put
\begin{equation}\label{og:eq-fixed-pair-involution}
 j_{\{p,q\}}=
 \left[B\begin{pmatrix}-1&0\\0&1\end{pmatrix}B^{-1}\right]
 \in\PGL_2(k).
\end{equation}
Rescaling the two columns leaves this class unchanged, since diagonal
matrices commute with the displayed diagonal involution. Swapping the
columns multiplies the conjugated matrix by \(-1\), leaving its
projective class unchanged. Thus the formula depends only on the
unordered pair. It is an involution and fixes both points individually.
In the coordinates \(p=\infty,q=0\), every projectivity fixing both
is \(z\mapsto cz\); its only nonidentity order-two member is
\(z\mapsto-z\), because \(c^2=1\) and the characteristic is not
two. This proves uniqueness. The inverse map in
\eqref{og:eq-fixed-pair-involution} is the involution itself.

For the three standard pairs the formula gives \(-z,1/z,-1/z\),
whose products are the other two nonidentity members. A paired object
is \((hS_0,h\mathcal P_0)\), so its three involutions are precisely
\(hV_0h^{-1}\setminus\{1\}\). This proves existence of the
recovered subgroup and both object-level inverse identities.
Moreover
\[
 j_{g\{p,q\}}=g j_{\{p,q\}}g^{-1}
\]
by the displayed matrix formula. Consequently a projectivity preserves
the paired configuration exactly when it conjugates the recovered
Klein group. This proves equality of the morphism sets, not only
bijectivity on objects. It also proves
\(\operatorname{Aut}_G(S_0,\mathcal P_0)=N_G(V_0)=\Gamma\).

For the normalizer groupoid, the object inverses are those proved in
Proposition~\ref{rf:prop:klein-normalizer}. Conjugating \(W\)
conjugates \(N_G(W)\). Conversely conjugating two normalizers
conjugates their unique normal Klein groups. This proves the reverse
inclusion of each morphism set. Both functors and inverses use the same
\(g\), so they preserve identities and composition exactly.

\paragraph{The harmonic reconstruction test.}
A matrix \(A\in\operatorname{GL}_2(k)\) multiplies each determinant
pairing by \(\det A\); the two numerator factors and two denominator
factors therefore cancel. This proves projective invariance of the
cross-ratio. Permuting an ordered quadruple gives the values
\[
 \lambda,\quad\lambda^{-1},\quad1-\lambda,\quad
 (1-\lambda)^{-1},\quad
 \lambda/(\lambda-1),\quad(\lambda-1)/\lambda.
\]
These follow by exchanging two entries in the defining fraction;
the exchanges generate all permutations. Thus a quadruple with one
cross-ratio \(\lambda\) is harmonic exactly when
\(\lambda\in\{-1,2,1/2\}\). In characteristic three these three
values coincide; the statement still follows from the same formulas.

The complement of \(\{0,\infty\}\) is harmonic, since
\[
 [1,-1;i,-i]=\frac{(i-1)^2}{(i+1)^2}=-1.
\]
The signed action of Theorem~\ref{of:thm-splittings} is transitive on
the three antipodal pairs and on the twelve nonantipodal pairs. For
the latter assertion, prescribe the images of two nonopposite signed
basis vectors; the sign of the unused third image is then uniquely
chosen to give determinant one. It is enough to test the pair
\(\{0,1\}\). Its complement has cross-ratio
\[
 [\infty,-1;i,-i]=\frac{1-i}{1+i}=-i.
\]
The equality \(-i=-1\) would give \(i=1\) and characteristic two.
Either equality \(-i=2\) or \(-i=1/2\), after squaring, forces
characteristic five. Conversely in characteristic five, the roots
of \(i^2=-1\) are \(2,-2\), and \(-i\) belongs to
\(\{2,1/2\}\). Hence precisely the antipodal pairs pass this test
outside characteristic five; all fifteen pairs pass in characteristic
five. The criterion recovers the partition in the stated scope.

A projectivity between two unpaired configurations preserves this
criterion and hence their recovered partitions. The inverse functor
therefore sends an object \(S\) to its recovered \((S,\mathcal P)\)
and each morphism \(g\) to that same \(g\). Both composites are
identities. This proves the asserted groupoid isomorphism outside
characteristic five.

\paragraph{The five objects and the additional morphisms.}
In characteristic five, \(S_0=\{\infty,0,1,2,3,4\}\).
A projectivity preserving it is determined by the images of
\(\infty,0,1\). The homogeneous interpolation formula
\eqref{of:eq-mobius-inverse}, applied to those three images over
\(\mathbb F_5\), gives a matrix over \(\mathbb F_5\) representing
that same projectivity. Thus its stabilizer is exactly
\(\PGL_2(\mathbb F_5)\). There are \(6\cdot5\cdot4=120\)
ordered distinct images of the triple, so the stabilizer has that
order. The paired stabilizer has order \(24\) by the first part.
The paired objects over \(S_0\) consequently form the set of five
cosets \(\operatorname{Stab}_G(S_0)/\Gamma\).

Translation \(t_j(z)=z+j\) carries \(\mathcal P_0\) to
\(\mathcal P_j\) of \eqref{og:eq-five-pairings}; these five
partitions are distinct because the point paired with infinity is
\(j\). They therefore exhaust the five objects. Their recovered
Klein groups are
\[
 t_jV_0t_j^{-1}
 =\left\{z,\ 2j-z,\ j+\frac1{z-j},\ j-\frac1{z-j}\right\},
\]
with inverse transport by \(t_j^{-1}(z)=z-j\).
The translation \(t_1\) preserves the unpaired set but sends the
pair \(\{\infty,0\}\) to \(\{\infty,1\}\), which is not a
pair of \(\mathcal P_0\). It belongs to the larger endomorphism set
and has no preimage in the endomorphism set of the fixed paired
object. All morphism maps of the forgetful functor are inclusions,
so they are injective. This proves the exact failure of fullness and
the asserted faithfulness. On the sets of objects the map sends
\(g\Gamma\) to \(g\operatorname{Stab}_G(S_0)\), with the five
cosets above as its fiber.

\paragraph{The oriented octahedron correspondence.}
Orient each triangular face of the standard real octahedron by the
rule that an ordering \((u,v,w)\) is positive when
\(\det[u\ v\ w]>0\). This is its outward boundary orientation:
for the face \((e_1,e_2,e_3)\), the cross product of its two edge
vectors is \((1,1,1)\), and diagonal sign changes give the rule on
the other seven faces. A signed permutation preserves every cyclic
face orientation exactly when its determinant is one.

For a paired configuration \((hS_0,h\mathcal P_0)\), carry these
cyclic orders through \(h\rho^{-1}\). Another choice of \(h\)
differs by an element of \(\Gamma\), whose signed matrix has
determinant one. The transported orientations therefore agree.
Every paired projectivity gives an orientation-preserving vertex map.
Conversely, an isomorphism of two resulting oriented octahedra
preserves opposite pairs, since each vertex's opposite is its unique
nonadjacent vertex. In the chosen standard vertex labels it is a
signed permutation preserving the face orientation, hence a member
\(M\in\mathcal O^+\). For source and target coordinates
\(h_1,h_2\), its unique projective preimage is
\[
 h_2\Theta(M)h_1^{-1}.
\]
This is inverse to taking vertex images, and proves full faithfulness.
Every abstract octahedral incidence structure admits a vertex
labeling by the three nonadjacent pairs \(\{\pm e_j\}\).
The graph of its eight faces, with adjacency across edges, is
connected: in the sign-triple labeling one changes one sign at a
time. A coherent orientation is determined by the cyclic order on
one face and propagation across these shared edges. Thus there are
exactly two choices, since the standard outward and inward orders
realize both. The chosen vertex labeling either preserves the
given orders or reverses them all; in the latter case a reflection
in one coordinate reverses them all once more. This gives an
oriented isomorphism to the standard object and proves essential
surjectivity.
Finally replacing \(i\) by \(-i\) changes the standard vertex
labeling by \(e_2\mapsto-e_2\), fixing \(e_1,e_3\). This
reflection has determinant \(-1\), so it reverses exactly the cyclic
orders claimed in the statement.
\end{proof}
\subsection{Source corrections}
\subsubsection*{Grothendieck: a face and the pair of its opposite faces}
\label{of:sf-single-face}
Cote~67, scan~85, archive footer~84, handwritten lower-left
number~87, displays the normalizer extension
\(1\to V\to\Gamma\to\operatorname{Aut}(V)\to1\).
The preceding geometric sentence has an inserted reference to the
four \emph{pairs} of opposite faces. The next reference is to
a triple. Its stabilizer is said to supply a splitting of
that extension. The original page and the enlarged formula paragraph
confirm both the insertion and this later wording
\citep{GrothCote67}.

There is a second distinction on the last line of scan~86.
For a triple \(T\) and antipodal map \(a\), the transcription
gives \(T\cup a(T)=T\). This would make \(T\) a union of
two-element orbits. The condition \(T\cup a(T)=S\) of scan~85
instead picks one vertex from each pair. It selects eight of the
twenty triples, as checked in \citet[F86]{IVK67Oct}.
This is the face convention of Theorem~\ref{of:thm-splittings}.

Theorem~\ref{of:thm-splittings} gives the complete comparison. For the
face \(T=\{0,1,i\}\), the inclusion
\(\operatorname{Stab}_{\Gamma}(T)\hookrightarrow
\operatorname{Stab}_{\Gamma}(\{T,S\setminus T\})\)
corresponds exactly to \(A_3\hookrightarrow S_3\); its restriction
to the normalizer quotient is the usual inclusion of even
permutations. The second stabilizer supplies a section, with the
explicit inverse \(\pi\mapsto\Theta(\operatorname{sgn}(\pi)P_\pi)\).
The proof gives all four such sections and their projective formulas.
The correction is explicit in the reading of the two stabilizers by
Claude Opus~5.5.
Compare the separate readings \citep{IV124EarlierCorrection,IVK67Oct}. The normalizer calculation also uses \citet[Theorem~4.2(3), proof]{BeauvillePGL2010}.
\subsubsection*{Grothendieck: the pairing in the octahedral correspondence}
\label{og:sf-paired-scope}
Cote~67, scan~86, archive footer~85, handwritten lower-left
number~88, contains the proposition on the Klein subgroup, its
normalizer and the six-point configuration, together with a marginal
correspondence between the associated groupoids and oriented
octahedra. The source is scans~84--87, including the proposition, its characteristic qualifier and its margin
\citep{GrothCote67}. The transcription used here puts the condition on square roots
in parentheses. An earlier reading suggested an uncertain adjective
before the field hypothesis \citep[O14]{IVNotesShadows}.
The collation leaves the letters unsettled
\citep[scan~86]{IVK67Oct}. Neither reading warrants a restriction
to a real field or an exclusion of characteristic five.

Theorem~\ref{og:thm-paired-groupoids} states and proves the precise
scope over a quadratically closed field of characteristic different
from two. It gives the same projectivity on each morphism for the
Klein, normalizer and paired-configuration correspondences. Outside
characteristic five, the harmonic-complement test is the inverse
to forgetting the pairing. In characteristic five the automorphism
map is the explicitly computed inclusion of the order-twenty-four
paired stabilizer into
\(\operatorname{PGL}_2(\mathbb F_5)\), of order one hundred twenty;
its five paired objects over one unpaired set and the translation
between two of them are displayed. The chosen square root of
\(-1\) also gives the exact oriented-octahedron correspondence, and
changing that square root reverses every face orientation.

For the larger stabilizer compare
\citep[Counterexample~43.2]{Hua2026}. For the pairing see
\citet[O04]{IVNotesShadows} and \citet{IV125EarlierCorrection}. The normalizer and six-point results, with their human source credits, are
Proposition~\ref{rf:prop:klein-normalizer} and
Theorem~\ref{rf:thm:six-point-reconstruction}.

\subsection{Which four points does the octahedron remember?}
\label{og:two-torsors}

An octahedron already has a set of four objects, its pairs of
opposite faces. Suppose now that four distinct points are marked
on a projective line. They too will give an octahedron. How does one
get back the \emph{marked} four points? The warning on scan~87 of
\citet{GrothCote67} is the key. A pair of faces specifies a splitting
of a group extension. A marked point specifies a place in a free
orbit. Choosing one of each identifies the two torsors by translation.
Neither choice is part of the problem.

We work first over an algebraically closed field \(k\) of
characteristic different from two. For a four-element set \(I\)
write \(V(I)\) for the identity and the three double transpositions.
Its nonidentity elements correspond to the three partitions \(J(I)\)
into two pairs. The permutation exchanges the two members of each
pair. Thus \(I\) is a torsor under \(V(I)\), and a bijection of
four-sets induces an isomorphism of their acting groups. This is
the correspondence of \citet[scan~84]{GrothCote67} and
\citet[140-2, scans 551--552, (33)--(35)]{IVLMModular}.
Let \(\Sigma(J)\) be a projective line with three distinct points
labeled by \(J\), unique up to unique labeled isomorphism.
A star will mean that we remove the three points.

\begin{theorem}[Four marked points, allowing permutations]
\label{og:thm-four}
The groupoid of projective lines \(X\) with an embedding of a
four-set \(I\) is equivalent to that of
\[
           (I,\xi),\qquad \xi\in\Sigma(J(I))^* .
\]
On the left an arrow consists of a bijection of the four-sets
and a projectivity inducing it. On the right the induced map of
three-pointed lines must carry \(\xi\) to \(\xi'\).
The quotient \(X/V(I)\) is the three-pointed line and \(\xi\)
is the image of the embedded set. These assertions include
characteristics three and five.
\end{theorem}

\sourcecredit{Grothendieck states the theorem on scan~89, after
the twisting formula and its marginal request for an explanation
on scan~88 \citep{GrothCote67}. We use the two proofs by GPT-6 Astra
\citep[Part A.5 in both studies]{IVCollarStudies}, the earlier
analysis \citep[O01 and O09--O15]{IVNotesShadows} and the second
reading \citep[scans~87--89]{IVK67Oct}. For the choice of a
reference line compare the interpretation by Claude Opus~5.5
and \citet[problem 220, claims 239--240]{IVTeachingSlits}.
We give a construction from the four face pairs. The partly
canceled passage on scan~87 leaves its own recipe uncertain.
Our symbol \(\Sigma\) follows the reading of the theorem.
The same quotient is denoted by \(X(J)\) at the head of scan~88.}

\begin{proof}\label{og:proof-four}
\emph{The quotient.}
In coordinates \((\infty,0,1,\lambda)\) the three double
transpositions extend to
\[
 x\longmapsto\frac{\lambda}{x},\qquad
 x\longmapsto\frac{x-\lambda}{x-1},\qquad
 x\longmapsto\frac{\lambda(x-1)}{x-\lambda}.
\]
Agreement at three points gives uniqueness and the multiplication
law. In the standard coordinates of
Proposition~\ref{rf:prop:klein-normalizer} the quotient is
\[
            q(w)=w^2+w^{-2}.
\]
Indeed it has degree four and is \(V_0\)-invariant. Its exceptional
fibers are the fixed pairs of \(-w,1/w,-1/w\), over
\(\infty,2,-2\), respectively. Label each value by the partition
belonging to its stabilizer. The original four points form one free
orbit, hence one fiber over a point \(\xi\) in the complement.
In particular, for the ordering shown below the coordinate of this
point on the three-pointed line can be read without any choice of
square root:
\begin{equation}\label{og:eq-orbit}
 [w,-w;1/w,-1/w]
       =\frac{(w^2-1)^2}{(w^2+1)^2}
       =\frac{q(w)-2}{q(w)+2}.
\end{equation}
This sends the three branch values in the stated order to
\(1,0,\infty\). Relabeling permutes the corresponding partitions.

\emph{A reference line with the prescribed face pairs.}
Write \(F(X)\) for the four opposite-face pairs determined by a
faithful Klein action on \(X\). The action of the normalizer on
\(F(X)\) is the full symmetric action, with the Klein group acting
by translations. This was the content of
Theorem~\ref{of:thm-splittings}. Equivalently, relative to one
splitting, a second is its translate by a \(1\)-cocycle of
\(\mathfrak S_3\) in \(V_0\). The four conjugates just found exhaust
the splittings, so all these cocycles are coboundaries. Compare the splitting described by Claude Opus~5.5 and
\citet[O06]{IVNotesShadows}.

Take \(X_0\) with the standard action and put \(I_0=F(X_0)\).
For a bijection \(b:I_0\to I\), use \(b\) to transport this model
to \(I\). Replacing \(b\) by \(b\sigma\) changes coordinates
by the unique projectivity \(g_\sigma\) in the normalizer inducing
\(\sigma\) on \(I_0\). More explicitly,
\begin{equation}\label{og:eq-reference}
 X(I)=\bigl(\operatorname{Bij}(I_0,I)\times X_0\bigr)/{\sim},
 \qquad (b\sigma,x)\sim(b,g_\sigma x).
\end{equation}
The projectivities compose because their permutations do.
This gives a line with \(V(I)\)-action, \(F(X(I))=I\) canonically
via \(b\), and quotient \(\Sigma(J(I))\).
A bijection on \(I\) acts by postcomposition on \(b\).
Starting with a second standard model gives the same construction
up to canonical isomorphism. Indeed any projectivity between the
two Klein actions induces a bijection of their face pairs, and
changing that projectivity acts on both factors by the relation
in \eqref{og:eq-reference}.

\emph{Putting the marked fiber in place.}
Write \(V=V(I)\), \(P=X(I)_\xi\) and
\(T=\operatorname{Isom}_V(P,I)\). Both \(P\) and \(I\) are
\(V\)-torsors. Translation on the target makes \(T\) a torsor
as well. Form the contracted product
\begin{equation}\label{og:eq-contracted}
 X=X(I)\times^V T,\qquad
       (vx,t\circ v^{-1})\sim(x,t).
\end{equation}
Here \(v\) acts on \(P\) by restriction. Evaluation
\([p,t]\mapsto t(p)\) identifies \(X_\xi\) with \(I\).
Indeed, any choice of \(t\) identifies the whole twisted line
with the reference line and the evaluation with that bijection.
Its inverse \(I\to X_\xi\) is independent of the choice.
The quotient has stayed fixed throughout.

To see why the construction recovers arrows, start with a marked
line \(Y\) inducing the same \((I,\xi)\).
An equivariant projectivity \(X(I)\to Y\) exists. First conjugate
the Klein groups, then correct the labeling by surjectivity of
the normalizer onto \(\operatorname{Aut}(V)\). All such projectivities
induce the identity on the quotient because they preserve its three
labels. They form a torsor under the centralizer \(V\).
Restriction to \(P\) is an equivariant map of this torsor to
\(T\), hence a bijection. Evaluating the projectivity corresponding
to \(t\) on \(x\) now gives a canonical isomorphism
\([x,t]\mapsto y\) from \eqref{og:eq-contracted} to \(Y\).
The same restriction argument identifies the torsor of projectivities
with \(\operatorname{Isom}_V(I,F(Y))\), since \(F(X(I))=I\).
This explains both expressions for the difference torsor on scan~88.

For a further twist by \(T'\), taking the two commuting quotients
of \(X(I)\times T\times T'\) in either order gives
\[
 (X(I)\times^V T)\times^V T'
       \simeq X(I)\times^V (T\times^V T').
\]
On face pairs the same quotient replaces \(I\) by \(I\times^V T\).
In particular \eqref{og:eq-reference} with this last four-set gives
the twisted line, since translations of \(I\) act on \(X(I)\) by
the corresponding elements of \(V\). This gives the associativity
on scan~88. All maps commute with relabeling, and a projectivity
inducing a given bijection on a marked fiber is unique. This proves
the equivalence. With a distinguished \(i_0\in I\), choosing \(t\)
amounts to choosing \(t^{-1}(i_0)\in P\), as at the foot of scan~89.
\end{proof}

\subsection{The fourfold cover on the Fermat conic}
\label{og:level-four}

The calculation on scans 568--570 of
\citet[140-2, (67)--(73)]{IVLMModular} asks how the group at level
four acts over level two. Here are the group and the conic in the
same coordinates. For the connection with cote~67 compare
\citet[O07 and O15--O16]{IVNotesShadows} and
\citet[items 248 and 256--257]{IVTeachingSlits}.

Over \(\mathbb Z[1/2]\) take the smooth conic
\(C:\ x^2+y^2+z^2=0\). Projective sign changes give a Klein group.
Its quotient sends \([x:y:z]\) to \([x^2:y^2:z^2]\) on the line
where the three coordinates sum to zero. On \(z\ne0\) the invariant
ring is generated by \(x^2/z^2\), since the two independent signs
kill the odd powers and \(y^2/z^2=-1-x^2/z^2\). The other charts
give the same description. Away from the three coordinate zeros
this is a torsor, obtained by taking two square roots of units.
The three branch labels correspond to the three vanishing coordinates.

Adjoin \(i\) with \(i^2=-1\). The parametrization and its quotient
coordinate are
\begin{equation}\label{og:eq-conic}
 [u:v]\longmapsto
     [u^2-v^2:i(u^2+v^2):2uv],\qquad
             \lambda=-x^2/y^2.
\end{equation}
This is the quadratic Veronese map followed by an invertible linear
change of coordinates. Putting \(w=u/v\) gives exactly
\eqref{og:eq-orbit}. The signs of \(x,y,z\) act respectively by
\(1/w,-1/w,-w\). Each coordinate zero gives one antipodal pair.
For example \(x=0\) gives \([0:i:1]\) and \([0:-i:1]\).
The involution \(i\mapsto-i\) of the base interchanges the two
points in \emph{each} of the three pairs on \(C\).
On the six vertices this is central inversion, which reverses
the orientation and fixes each unordered pair of opposite faces.
Thus the four face pairs descend individually on this conic, even
though the six vertices require a choice of \(i\) for these labels.
This realizes the orientation datum in the margin of scan~86.
Over \(\mathbb R\) the conic has no point. The split coordinate
\(w\) should therefore be used over the indicated extension.

Signed permutations of \(x,y,z\) modulo simultaneous sign change
give \(24\) automorphisms preserving the three pairs. They act
faithfully on the conic. On the quotient we see the permutation of
the three branch points and the kernel consists of the four distinct
sign changes. After adjoining \(i\) the normalizer calculation
identifies this action on face pairs with the full symmetric group.
Thus the transport in \eqref{og:eq-reference} also works for the
conic, with a four-element finite \'etale scheme in place of \(I\).
One can order it \'etale locally, use the displayed conic there and
glue by the signed permutations. The resulting forms are conics:
the determinant-one representatives act linearly on the three
coordinates and preserve the equation, so both the rank-three
bundle and its quadratic form descend. Over a free quotient fiber,
\eqref{og:eq-contracted} works in the same way.

\paragraph{The kernel at level four.}
\label{og:level-kernel}
Proposition~\ref{rf:prop-mod-triangle} identifies
\(\mathrm{SL}_2(\mathbb Z/4)/\{\pm1\}\) with the octahedral rotation
group. Reduction onto \(\mathrm{SL}_2(\mathbb F_2)\) is surjective
by the two elementary generators. Before division by the sign, the
kernel consists of \(1+2A\) with \(\operatorname{tr} A=0\) modulo two,
and multiplication adds the matrices \(A\). The sign corresponds to
adding the identity. For each of the three lines
\(L\subset\mathbb F_2^2\), take the unique nonzero endomorphism
\(N_L\) with kernel and image \(L\). It has trace zero. In the
order \(\langle e_1\rangle,\langle e_2\rangle,\langle e_1+e_2\rangle\)
the three matrices are
\[
 \begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad
 \begin{pmatrix}0&0\\1&0\end{pmatrix},\qquad
 \begin{pmatrix}1&1\\1&1\end{pmatrix}.
\]
They sum to the identity and no proper nonempty subsum is scalar.
Sending the coordinate vectors to their classes therefore gives
the equivariant isomorphism requested on scan~569:
\[
 \mathbb F_2^{\mathbf P^1(\mathbb F_2)}/\langle(1,1,1)\rangle
       \ \simeq\ 
 \mathfrak{sl}_2(\mathbb F_2)/\langle 1\rangle .
\]
Indeed conjugation sends \(N_L\) to \(N_{gL}\).
The left hand side is the sign group of the conic once its
coordinates are indexed by the three lines. This identifies the
actions on the kernel. Identifying a particular elliptic curve with
its specified level basis and Weil pairing in (72)--(73) requires
a modular construction in addition to this group calculation.

\subsection{What the quotient forgets}
\label{og:unordered}

The orbit coordinate and the coarse invariant answer different
questions. Order the points and normalize the first three to
\(\infty,0,1\). There is a unique coordinate \(\lambda\) for the
fourth. When the order may change, all four translations in
\(V(I)\) already act trivially on this coordinate. Thus even the general marked set has automorphisms
invisible in the coordinate \(\lambda\).
Compare \citet[140-2, scans 548--553]{IVLMModular},
\citet[O13]{IVNotesShadows} and the two treatments of the unordered
moduli problem in \citet[Part A.5]{IVCollarStudies}.

\begin{proposition}[Unordered four-point curves]
\label{og:prop-coarse}
Put \(A=\mathbb Z[\lambda,1/\lambda,1/(1-\lambda)]\) and
\(U=\operatorname{Spec}A\). The moduli stack of smooth proper
geometrically connected genus-zero curves with an unordered
finite \'etale divisor of degree four is
\([U/\mathfrak S_4]\). Its coarse moduli space is the affine line
with coordinate
\begin{equation}\label{og:eq-coarse}
       t=\frac{(\lambda^2-\lambda+1)^3}{\lambda^2(1-\lambda)^2}.
\end{equation}
Over \(\mathbb Z[1/2]\) one can equivalently use \(j=256t\).
\end{proposition}

\begin{proof}\label{og:proof-coarse}
Ordering the divisor is an \'etale \(\mathfrak S_4\)-torsor.
Three ordered disjoint sections trivialize a genus-zero curve
uniquely. Indeed the bundle of a single section has degree one
on each fiber, hence two independent sections and no first
cohomology there. Its direct image is locally free of rank two
by cohomology and base change, and evaluation gives the
projective-line presentation fiberwise and hence locally on
the base. The unique projectivities normalizing the three
sections agree on overlaps. The remaining section is a map to
\(U\). Descent with changes of order gives the claimed quotient
stack, including the families for which there was no global ordering.

The action on \(U\) factors through \(\mathfrak S_3\) and is
generated by \(\lambda\mapsto1-\lambda\) and
\(\lambda\mapsto1/\lambda\). They fix \(t\). Over \(\mathbb Q(t)\)
the six transforms are distinct roots of the monic sextic
\[
         (Z^2-Z+1)^3-t Z^2(1-Z)^2.
\]
Thus the degree is six and the fixed field is \(\mathbb Q(t)\).
The same equation makes each of the three displayed generators
of \(A\) integral over \(\mathbb Z[t]\), since they are transforms
of \(\lambda\). Normality of \(\mathbb Z[t]\) now gives
\(A^{\mathfrak S_4}=\mathbb Z[t]\). For the universal property
with algebraic-space targets we use
\citet[Theorem~5.2.3, pp.~177--181]{IVAlperFinite}.
The group here is finite and constant and \(U\) is affine.
The theorem requires no division by the group order. In each
residue characteristic the same six fractional transformations
are distinct as functions, since they permute \(0,1,\infty\)
in all six ways. The identical field and integrality argument
over that field gives the same coordinate \(t\). In characteristic
two the multiple \(256t\) could not do so.
\end{proof}

\paragraph{The exceptional orbits.}
\label{og:small-orbits}
Return to an algebraically closed field of characteristic different
from two. Each transposition of the effective group fixes one of
\(-1,2,1/2\) in \(U\), as one sees first from
\(\lambda=1-\lambda\) and then by conjugation. A three-cycle
fixes the roots of \(\lambda^2-\lambda+1=0\).
Away from characteristic three the two lists are disjoint.
The first has stabilizers of order two and the second of order
three. In the four-point stack their inverse images have orders
eight and twelve, respectively. They are the dihedral stabilizer
of a partition and the alternating group. Elsewhere the stabilizer
is \(V(I)\). In characteristic three both lists reduce to
\(\lambda=-1\), fixed by all six transformations. The stack
stabilizer there is \(\mathfrak S_4\).

On the \emph{covering line} the counts change. Over the complement
of the branch values the Klein group acts freely and transitively
on each fiber. A symmetry of the base fixing the image therefore
has exactly one lift in the normalizer fixing a given point above
it. Thus the stabilizer upstairs maps isomorphically to the
effective stabilizer below. The three branch values themselves
lift to the single six-vertex orbit. The remaining exceptional
orbits have sizes \(3\cdot4=12\) and \(2\cdot4=8\), the edge
midpoints and face centers of the usual picture. In characteristic
three there is just one further orbit of size four, with stabilizer
of order six. These are counts of geometric points.

This specifies the range of the picture in the note on scan~86
\citep{GrothCote67} and in the interpretation of that
note by Claude Opus~5.5.
For the calculation over \(\mathbb F_9\) see
\citet[O08, proof check~5]{IVNotesShadows} and
\citet[claim~292]{IVTeachingSlits}. It concerns the
\emph{normalizer}. The extra projectivities in characteristic
five arose on forgetting the pairing of the six vertices.
They leave the four-point theorem intact.

\subsection{Which conic goes with a four-sheeted cover?}
\label{og:relative-normalizers}

A subgroup of the projective group may be specified without naming
any of its elements. How much does one recover from the subgroup
alone? The margin on scan~35 of
\citet{GrothCote85} appears to ask for the functors
\citep[K85-03, Q35]{IVClassNotes85}. Grothendieck returns
to the question on scans~44--45.
The four sheets in this question are intrinsic to the group
of a tetrahedron. They are the four pairs of opposite faces
of the octahedron. No free orbit on the conic has been chosen.

The starting point on scan~34 is the classical list over an
algebraically closed field of characteristic zero. The finite
subgroups of \(\PGL_2\) are cyclic, dihedral of order \(2n\)
with \(n\geq2\), tetrahedral \(A_4\), octahedral \(S_4\) and
icosahedral \(A_5\), with one conjugacy class for each isomorphism
type. See \citet[Theorem~C and \S5]{IVFaberIrregular} and
\citet[pp.~1--2, 6--9]{BeauvillePGL2010} for the case of order
prime to the characteristic. For the use of the list for regular
polyhedra see p.~\pageref{rf:nine-images}. For generating triples,
\S\ref{prof:exceptional} explains why conjugacy of the
\emph{images} need not identify two labelled embeddings.

\paragraph{The four sheets.}\phantomsection\label{og:quartic-pairs}%
Over any scheme \(S\), consider finite \'etale groups locally
isomorphic to \(A_4\) or \(S_4\) in the \'etale topology.
A group \(H\) of either type acts by conjugation on the degree-four
cover \(E\) of its subgroups of order three. To construct the cover,
split the group locally and glue the four-element sets under changes
of trivialization. For the usual permutation groups each such
subgroup fixes a different letter. Hence the action identifies
\(H\) with the alternating or the symmetric group on \(E\).
In the symmetric case the normalizers of these four subgroups
are the four point stabilizers of order six. These exhaust
the subgroups of order six, since each has a unique Sylow
three-subgroup, recovered also as its commutator subgroup.

Every group isomorphism acts on \(E\) and intertwines the faithful
actions. Conversely every bijection of the four letters acts by
conjugation and gives back that bijection on \(E\). This proves
both equivalences of groupoids on scan~44, with no restriction
on residue characteristics. In particular
\(\operatorname{Aut}(A_4)=\operatorname{Aut}(S_4)=S_4\)
in these coordinates. Geometrically, \(E\) gives the vertices
of a tetrahedron or the four body diagonals of an oriented cube.
The rotations of the cube permute the diagonals faithfully
and have order \(24\), by the signed permutations above.
Thus the same ordering torsor transports the cube or its dual
octahedron. Forgetting the orientation admits also the central
inversion, giving \(48\) symmetries. The subgroup \(A_4\)
preserves an orientation of the tetrahedron. On the cube its
rotations preserve the two inscribed tetrahedra individually.

\paragraph{Putting the group on a conic.}\phantomsection
\label{og:relative-klein}%
Now suppose \(2\) is invertible on \(S\). Let \(X\) be a form
of the projective line and \(G=\operatorname{Aut}_S(X)\).
We consider finite \'etale subgroups of \(G\). A Klein four-group
\(V\), a tetrahedral group \(H\) and an octahedral group \(K\)
in the same \(G\) determine one another by the rules
\[
  K=N_G(V)=N_G(H),\qquad H=[K,K],\qquad
  V=[H,H].
\]
Here and below the normalizers and centralizers are sheaves,
so the assertions include arbitrary base change.
Allowing \(X\) to vary, the groupoid of pairs \((X,V)\), and
likewise that of \((X,H)\) or \((X,K)\), is equivalent to the
groupoid of degree-four finite \'etale covers of \(S\).
This answers the question on characteristic in the note on
scan~44 for these pairs. Compare the field argument in
Proposition~\ref{rf:prop:klein-normalizer} and the question in
\citet[items~60--62, 82 and problem~9]{IVDossier85}.

First split \(X\) and \(V\) \'etale locally. A matrix lifting one
nonidentity involution has square a unit scalar. After extracting
its square root and rescaling we have \(M^2=1\). The projectors
\((1\pm M)/2\) give two line bundles, since both have rank one
on every geometric fiber. In these coordinates the involution is
\(a(z)=-z\). Its centralizer preserves its fixed pair
\(\{0,\infty\}\), hence locally consists of \(cz\) and \(c/z\)
for units \(c\). A second involution of \(V\) must exchange the
two points, since the only possibilities fixing both are locally
\(1\) and \(a\). Extracting a square root of \(c\) brings it to
\(b(z)=1/z\). Commutation with \(b\) then forces \(c^2=1\)
for a member of the centralizer of \(a\). This calculation over
arbitrary test schemes proves \(C_G(V)=V\).

Conjugation embeds \(N_G(V)/V\) in \(S_3\) locally. The two
transformations \(r,h\) of Proposition~\ref{rf:prop:klein-normalizer}
still lift generating transpositions after adjoining \(i\).
Thus the normalizer is finite \'etale of rank \(24\). On the
reference conic \(C\) of \eqref{og:eq-conic} the \(24\) signed
permutations modulo scalars give the full normalizer, acting as
\(S_4\) on the face pairs. In particular this reference group
is constant over \(\mathbb Z[1/2]\).

Every group of type \(A_4\) or \(S_4\) has a characteristic
Klein subgroup, the unique \emph{normal} one. It therefore
lies in the normalizer just computed. Inside this normalizer
there is only one index-two subgroup, the commutator \(A_4\),
whose own commutator is \(V\). This proves the three recovery
rules, since any element normalizing \(H\) normalizes \(V\)
and \(K\) normalizes \(H\). Also \(N_G(K)=K\), and the
centralizers of \(H\) and \(K\) are trivial. Indeed they
are contained in \(V\), where a three-cycle permutes the
three nonidentity elements cyclically. The proof works in
characteristic three. In characteristic five, giving only six
points loses information by Theorem~\ref{rf:thm:six-point-reconstruction}.

The word \emph{normal} matters in reading scan~35. Its two group
letters are discussed in \citet[K85-03, S35]{IVClassNotes85}.
There is just one \(A_4\) containing \(V\), because a four-group
in \(A_4\) is automatically normal. For the \(S_4\) reading by Claude Opus~5.5, uniqueness holds
among octahedral groups in which \(V\) is normal. Indeed take
\(V'=\langle(12),(34)\rangle\) in a geometric octahedral
group. It is carried to a different subgroup by \((23)\).
Consequently \(N_G(V')\) is a second octahedral group
containing \(V'\). The correspondence itself is unchanged.

\paragraph{Descent and the ambient group.}\phantomsection
\label{og:quartic-descent}%
Starting with \(E\), take the torsor of orderings of \(E\) and
use \eqref{og:eq-reference} with the signed conic. It glues the
conic together with its sign group and both larger groups.
Conversely take the sheaf of isomorphisms from the reference
pair to the given pair. It is locally nonempty by the matrix
calculation and is an \(S_4\)-torsor by the normalizer calculation.
It identifies with the torsor of orderings of the face pairs,
since the two agree on the reference object. A face pair
corresponds to the unique order-three subgroup of its stabilizer
in the normalizer. This identifies the recovered cover with
\(E\) in the construction by conjugation. The two operations
are inverse on arrows as well, since, in local frames, both
use exactly the same permutations.

One may equally give the ambient form of \(\PGL_2\). Its
automorphisms are inner, and transport of the projective line
gives the inverse construction, as proved in
Proposition~\ref{cd:prop-frames} using
\citet[Theorem~1.3 and Lemma~1.4]{IVDemazure24} and
\citet[Theorem~7.1.9(3), Example~7.1.10]{Conrad2014Reductive}.
For a \emph{fixed} \(X\) one must provide an identification
of the transported conic with \(X\). Two identifications differ
by an element of \(G(S)\). Up to conjugacy one thus retains
exactly those covers whose transported conic has the prescribed
class. The same descent argument for any locally standard pair
uses its full normalizer. For a pointwise labelled subgroup
the allowed changes of frame instead centralize every label.

Here is the twist queried on scan~37. Over \(\mathbb Q\) take
the split line with \(V_0\). Of the three pairs in the proof
of Proposition~\ref{rf:prop:klein-normalizer} only
\(\{i,-i\}\) is interchanged by complex conjugation. Reversing
one choice in a triple fixes no complementary pair of triples.
Thus the four-sheeted cover is two copies of
\(\operatorname{Spec}\mathbb Q(i)\), and the octahedral group
is twisted. On \(C\) all three choices reverse together,
so the four sheets are rational. This agrees with
\citet[Proposition~1.1(2)]{BeauvillePGL2010} and the signed model used by Claude Opus~5.5. Indeed \(C\)
has a point over a field precisely when \(-1\) is a sum of two
squares, by dividing by any nonzero coordinate.

In characteristic two even the first centralizer changes.
Over an algebraic closure, translations by \(\mathbb F_4\)
form a Klein subgroup centralized by \emph{all} translations.
Multiplication by \(\mathbb F_4^\times\) extends it to \(A_4\).
There is no \(S_4\) on this line, since a projectivity of
order four would have equal eigenvalues and its square would
already be scalar. Compare \citet[\S\S4.5--4.6]{IVFaberIrregular}.
This leaves intact the abstract equivalences of scan~44.
For the distinction between those equivalences and the ones
using innerness compare \citet[K85-04, U1--U3]{IVClassNotes85}
and the reading by Claude Opus~5.5.

\subsection{The rotation axis and the extra half-step}
\label{og:cyclic-pairs}

On scans~35--37 of \citet{GrothCote85} the normalizers play the
same role for polygons. Let \(n\geq2\) and suppose \(2n\) invertible
on \(S\). Work again with a conic and its projective group \(G\).
A cyclic subgroup of order \(n\) means a finite \'etale subgroup
locally of that type. In local coordinates it acts as \(\mu_n\)
by \(z\mapsto tz\). Indeed, lift a generator to a matrix and
scale its \(n\)-th power to one after extracting an \(n\)-th root.
Locally \(u^n-1\) splits with pairwise invertible root differences,
so the eigenspaces are direct summands. The two eigenvalues
on each fiber have ratio of order \(n\), since the cyclic group
is embedded. Thus locally exactly two summands are lines.
Changing the generator preserves the unordered pair of lines.

The torus \(T\) preserving the two points individually descends
and the subgroup is \(T[n]\). Its normalizer is the stabilizer
of the pair, locally
\[
  N_G(T[n])=N_G(T)=\mathbb G_m\rtimes\langle s\rangle,
  \qquad s(z)=1/z.
\]
The centralizer is \(T\) for \(n>2\), and the whole normalizer
for \(n=2\), since \(s\) acts by inversion. In both cases \(T\)
is the unique maximal torus containing the subgroup. A torus
containing it maps trivially to the constant two-element
quotient locally, by connectedness of its fibers. This recovers
the torus correspondence even at the involution considered by Claude Opus~5.5.

\paragraph{The rank-two construction.}\phantomsection
\label{og:binary-form}%
The words describing the rank-two object on scan~35 are uncertain.
Here is the equivalence for nonsingular binary quadratic bundles
with scalar-valued form and isometries. See
\citet[K85-03, Q35]{IVClassNotes85} and
the reading by Claude Opus~5.5.
The orthogonal group of \(xy\) preserves the two isotropic axes.
Those elements preserving each are \(\operatorname{diag}(c,c^{-1})\),
and the interchange of coordinates supplies the other component.
Identify this group with the displayed normalizer by
\[
 \operatorname{diag}(c,c^{-1})\longmapsto(z\mapsto cz),
 \qquad (x,y)\mapsto(y,x)\ \longmapsto\ s .
\]
An isometry frame for \(xy\) exists \'etale locally by
diagonalizing the nonsingular form and extracting square roots
of units. Glue the reference pair \((\mathbb P^1,\mu_n)\) by
the changes of those frames. In reverse, use the isomorphisms
from the reference pair to glue \(xy\). Both recover the
original frame torsor. Direct projectivization of the diagonal
matrix would act by \(c^2z\) and lose the scalar sign.

\paragraph{The normalizer of the dihedral group.}\phantomsection
\label{og:dihedral-pairs}%
Take \(n\geq3\), with \(D_n\) of order \(2n\).
The rotations are characteristic, since every element outside
them has order two and a generator has order \(n\).
Any reflection therefore exchanges the two eigenlines
and acts as \(c/z\). After extracting a square root we get
the reference subgroup \(D=\mu_n\rtimes\langle s\rangle\).
A normalizing projectivity preserves the pair. For a scaling
\(m_t(z)=tz\) the whole test is
\[
 m_t s m_t^{-1}=m_{t^2}s,\qquad
 m_t\in N_G(D)\ \Longleftrightarrow\ t^{2n}=1 .
\]
Consequently on the reference pair
\[
  N_G(D)=\mu_{2n}\rtimes\langle s\rangle,\qquad
  C_G(D)=\mu_2,\qquad
  N_G(D)/C_G(D)\simeq \mu_n\rtimes\langle s\rangle .
\]
The quotient map squares the rotations and fixes \(s\).
For a local generator \(r\) of the rotations of \(D\),
conjugation realizes precisely \(r\mapsto r^{\pm1}\),
\(s\mapsto r^b s\) for arbitrary \(b\) modulo \(n\).
For the abstract automorphisms, with any unit exponent on
\(r\), see p.~\pageref{cp:reflection-torsor}.
The complex calculation also appears in
\citet[comparison~3 and the accompanying proof]{IVDihedralCheck}.
See \citet[proof of Theorem~4.2(4), p.~9]{BeauvillePGL2010}
for the field comparison with a chosen primitive root.

The check requested in the margin of scan~36 changes the
even case. For \(n=4\), scaling by a primitive eighth root
carries \(s\) to \(rs\) for a suitable \(r\), yet lies outside
\(D\). This is the example in
\citet[K85-03, S36-R]{IVClassNotes85} and
the reading by Claude Opus~5.5. Thus in both
parities the automorphism group of the reference pair has order
\(4n\), and its torsors classify the pairs by the same frame
construction as above \citep[item~62]{IVDossier85}. For odd
\(n\), multiplication identifies \(\mu_2\times\mu_n\) with
\(\mu_{2n}\), giving a quadratic cover independently of a
\(D\)-torsor. For even \(n\), the sign already belongs to
\(\mu_n\). The normalizer has rotations of order \(2n\),
which the direct product then lacks. Choosing a primitive
\(n\)-th root alone need not split \(\mu_{2n}\), as
\(\mathbb Q(i)\) at \(n=4\) shows. Even geometrically the
torsor of frames of an ordinary regular \(n\)-gon has group
of order \(2n\), too small for this equivalence of pairs.

\paragraph{The rationality test.}\phantomsection
\label{og:rotation-field}%
Over a characteristic-zero field \(k\), a constant cyclic
or dihedral group of this type embeds in \emph{some} form
of \(\PGL_2\) precisely when \(a=\zeta+\zeta^{-1}\in k\)
for some primitive \(n\)-th root \(\zeta\). Indeed the trace
of a generator on the Lie algebra is \(1+a\), seen after
splitting by conjugation on the diagonal and two root spaces.
For sufficiency one can use the split line. For \(n>2\)
the two projectivities of \citet[Proposition~1.1(1)]{BeauvillePGL2010}
are
\[
 z\longmapsto\frac{(a+1)z-1}{z+1},\qquad z\longmapsto 1/z .
\]
The first has squared trace divided by determinant equal to
\(a+2\), hence eigenvalue ratio \(\zeta^{\pm1}\), and the
second conjugates it to its inverse. For \(n=2\) use \(V_0\).
Over \(\mathbb Q\) one gets \(n=2,3,4,6\), since \(a\)
is then an integer between \(-2\) and \(2\). This settles
the existence question in the margin on scan~37. The
particular ambient group need not be split. For example
real rotations of every finite order act on \(C\), which has no real point, as noted by Claude Opus~5.5. For the
corresponding question about the icosahedral group, see
p.~\pageref{cp:golden-field}. The quadratic parameter alone
then suffices only if the ambient form is allowed to vary.

\section{Main affine results}\subsection{The parameter scheme of a faithful polygon}
Fix the ordered affine frame \((0,0),(1,0),(0,1)\) and the rotation
\begin{equation}\label{rf:eq-period-rotation}
 u_\alpha(x,y)=(1-y+\alpha x,x).
\end{equation}
This is the unimodular family. We consider the full pair of involutions in \S\ref{rf:sec-polygon-frame}. A parameter determines this affine map and its ordered frame. The functor below retains precisely that data; the explicit functors forgetting a pinning or a chosen cyclic graph are described in Sections~\ref{rf:sec-cyclic-forms} and~\ref{rf:sec-ring-descent}.
\Needspace{5\baselineskip}
\begin{definition}\label{rf:def-period-functor}
For \(n\ge3\), let \(\mathcal P_n(A)\) consist of parameters \(\alpha\in A\) for which \(u_\alpha^n=\id\) over \(A\) and the induced affine transformation has exact order \(n\) after every homomorphism from \(A\) to an algebraically closed field. Thus global closure and exact geometric order are both required. Over the zero ring the set has its unique element.
\end{definition}
Put \(S_{-1}=0\), \(S_0=1\), and
\begin{equation}\label{rf:eq-period-recurrence}
 S_{j+1}(U)=US_j(U)-S_{j-1}(U),\qquad
 F_{2j}=S_{j-1},\quad F_{2j+1}=S_j+S_{j-1}.
\end{equation}
Here \(F_1=F_2=1\). The monic integral trace-cyclotomic polynomial \(\Psi_n\) is characterized by
\begin{equation}\label{rf:eq-period-trace}
 \Phi_n(T)=T^{\varphi(n)/2}\Psi_n(T+T^{-1})\qquad(n\ge3).
\end{equation}
For the distinction between the primitive equation on
scan~115 and closure on the base, compare
\citet[scans~115--116]{C5K78EightNotes} and
\citet[items~2343--2344]{IVMarkedDossier}.
For the classical trace identity and its attribution to
Lehmer see \citet[\S1, equation~(1), p.~2]{Tangsupphathawat2018}.
\Needspace{5\baselineskip}
\begin{theorem}\label{rf:thm-period-rings}\label{rf:thm-period-wild}
For every \(n\geq3\), the functor \(\mathcal P_n\) is represented by
\begin{equation}\label{rf:eq-period-open}
 D(g_n)\ \subset\ \Spec\bigl(\Z[U]/(F_n)\bigr),
 \qquad g_n=\prod_{\substack{d\mid n\\d<n}}F_d(U).
\end{equation}
Here \(D(g_n)\) is the open subset where \(g_n\) is invertible, with its induced scheme structure. It is affine, and its coordinate ring, with the universal parameter given by the image of \(U\), is
\begin{equation}\label{rf:eq-period-rings}
 B_n=
 \begin{cases}
 \Z[U]/(\Psi_p),&n=p\text{ an odd prime},\\[2pt]
 \Z[1/2,U]/(\Psi_{2p}),&n=2p,\ p\text{ an odd prime},\\[2pt]
 \Z,&n=4,\quad U=0,\\[2pt]
 \Z[1/n,U]/(\Psi_n),&\text{all other }n\geq3.
 \end{cases}
\end{equation}
These identifications are natural for all commutative rings, including nonreduced rings.

For every odd prime \(p\), the characteristic-\(p\) fibers of the two exceptional rings are
\begin{align}
 B_p\otimes_\Z\F_p&\simeq
 \F_p[U]/\bigl((U-2)^{(p-1)/2}\bigr),\label{rf:eq-period-prime-fibre}\\
 B_{2p}\otimes_\Z\F_p&\simeq
 \F_p[U]/\bigl((U+2)^{(p-1)/2}\bigr).\label{rf:eq-period-twice-fibre}
\end{align}
They have their displayed nonreduced structure when \(p\geq5\). For \(n=4\), the characteristic-two fiber is \(\Spec\F_2\), and its affine rotation has exact order four. These are all nonempty fibers of \(\mathcal P_n\) at primes dividing \(n\); every other such fiber is empty.

\end{theorem}
\sourcecredit{The parameter formulas are Grothendieck's \citep[cote~78, scans~115--117]{GrothCote78}; the all-ring closure criterion is Theorem~42.1 of the compilation \citep[\S42, pp.~209--210]{Hua2026}. The represented functor, its explicit localization maps, and its complete nonreduced structure are also established by GPT-6 Astra in the affine paper \citep[version~3, Theorem~A, p.~3 and proof on pp.~15--16]{RegularFigures2026}.}\par In particular \(B_5\otimes\F_5=\F_5[\varepsilon]/(\varepsilon^2)\), whereas the square remains faithful in characteristic two. The square is already explicit on scan~117 and in the discussion on p.~212 of \citep{Hua2026}. It must be preserved when interpreting the later order summary on scan~120. The functor forgetting a chosen cyclic generator and affine frame sends a pinned orbit to a cyclic vertex system whenever its vertices form the finite \'etale torsor of Definition~\ref{rf:def-ring-etale-polygon}. Section~\ref{rf:sec-ring-descent} proves the existence criterion for that target and the graph-forgetting fiber obstruction.

\hispassage{regular-square}

\subsection{All odd levels of an affine-support map}
Let \(N\ge3\) be odd, \(A_N=\Z/N\Z\), and
\[
\begin{aligned}
 s(N)&=2^{\omega(N)},\qquad J_2(N)=N^2\prod_{p\mid N}(1-p^{-2}),\\
 C(N)&=\#\{(a,b)\in A_N^2:a^2+3b^2=1\}.
\end{aligned}
\]
Here \(\omega(N)\) is the number of distinct prime divisors. Identify \(A_N^3\) with trace-zero matrices by \((x,y,z)\leftrightarrow\left(\begin{smallmatrix}x&y\\z&-x\end{smallmatrix}\right)\), and put \(q=x^2+yz\). Define
\begin{equation}\label{rf:eq-poly-adjoint-generators}
 R_0=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 R_1=\begin{pmatrix}-1&1\\0&1\end{pmatrix},\quad
 R_2=\begin{pmatrix}-1&0\\0&1\end{pmatrix},\qquad T_i=-\operatorname{Ad}(R_i),
\end{equation}
where \(\operatorname{Ad}(g)(M)=gMg^{-1}\). Let
\[
 H_N=\{\det(g)\operatorname{Ad}(g):g\in\GL_2(A_N),\ \det(g)\in\{1,-1\}\}.
\]
The two allowed determinant values are global signs. Write
\[
 v_0=(0,-1,0),\quad L=\{(0,u-1,u):u\in A_N\},
 \quad\Pi=\{z-x-y=1\},
\]
and \(P_i=\langle T_j:j\ne i\rangle\). The abstract vertices, edges and faces are \(H_N/P_0,H_N/P_1,H_N/P_2\), with coset incidence. Their support maps send \(gP_i\) to \(gv_0,gL,g\Pi\), respectively.

\Needspace{5\baselineskip}
\begin{theorem}\label{rf:thm-poly-adjoint-supports}
For every odd \(N\ge3\), the three \(T_i\) generate \(H_N\) and form a string C-group of type \(\{3,N\}\). Thus their coset geometry is a regular abstract polyhedron. Its order and cell counts are
\[
 |H_N|=\frac{2NJ_2(N)}{s(N)},\qquad
 (|V|,|E|,|F|)=\left(\frac{J_2(N)}{s(N)},\frac{NJ_2(N)}{2s(N)},\frac{NJ_2(N)}{3s(N)}\right).
\]
The support stabilizers \(K_0,K_1,K_2\) have orders
\[
 |K_0|=2N,\qquad |K_1|=2s(N),\qquad |K_2|=\frac{2C(N)}{s(N)},
\]
and their pairwise intersections are
\[
 K_0\cap K_1=\langle T_2\rangle,\quad
 K_0\cap K_2=\langle T_1\rangle,\quad
 K_1\cap K_2=\langle T_0\rangle.
\]
In particular the orbit of the genuine affine flag \((v_0,L,\Pi)\) is free. The point-support map is bijective, while every edge-support and face-support fiber has size
\begin{equation}\label{rf:eq-ring-support-fibres}
 \frac{s(N)}2\quad\hbox{and}\quad \frac{C(N)}{3s(N)},
\end{equation}
respectively. There are \(NJ_2(N)/s(N)^2\) supporting lines and \(NJ_2(N)/C(N)\) supporting planes.

The point orbit is the set of
\[
 M(a,c)=(ac,-a^2,c^2),\qquad (a,c)\text{ primitive in }A_N^2,
\]
with two primitive columns identified exactly by multiplication by a scalar \(u\) with \(u^2=1\). Its points on \(L\) are exactly \((0,e-1,e)\) for idempotents \(e\). Its points on \(\Pi\) are exactly the images of \(a^2-ac+c^2=1\). They number \(s(N)\) and \(C(N)/s(N)\), respectively. On each support they are partitioned by the abstract edges into pairs, or by the abstract faces into triples.

The function \(C\) is multiplicative, with
\begin{equation}\label{rf:eq-ring-norm-count}
 C(3^k)=2\cdot3^k,\qquad
 C(p^k)=p^{k-1}\left(p-\left(\frac{-3}{p}\right)\right)\quad(p\ne3).
\end{equation}
The line-support map is injective exactly when \(N\) is a prime power. The plane-support map, and hence both maps together, is injective exactly when \(N\in\{3,5,7\}\).
\end{theorem}

The underlying generalized Farey maps are established constructions; the theorem determines their additional affine-support information. In particular level nine has trivial extra scalar kernel but three abstract triangles per plane, while level fifteen has two edges per line and three triangles per plane. A free geometric flag orbit therefore does not imply injectivity of the individual support maps. Nor does the theorem assert that support injectivity alone prevents every other extra incidence in an arbitrary realization.

\subsection{The weak geometric axioms and two counterexamples}
\Needspace{5\baselineskip}
\begin{definition}\label{rf:def-poly-weak}
A \emph{weak regular affine configuration} consists of finite selected sets \(V,E,F\) of points, lines and planes in \(\mathbb A_R^d\) with the following properties.
\begin{enumerate}
\item The points affinely span \(\mathbb A_R^d\). Each selected line contains exactly two selected points and belongs to exactly two selected planes. For each incident selected point and plane, precisely two selected lines lie between them. Every incident partial flag extends to a full flag \(v\subset e\subset f\).
\item The graph of full flags, joined when one member changes, is connected. The affine automorphisms preserving the selected sets act transitively on its full flags.
\item Distinct selected members remain distinct, and all the preceding incidences and properties persist after every further nonzero base change.
\end{enumerate}
An automorphism must induce one global permutation of each finite selected set. We denote this group by \(G\).
\end{definition}
Thinness makes the three rank changes of a full flag unique. Global flag connectivity implies that an automorphism fixing one full flag is the identity. Fix a base flag \(\phi\), let \(s_i\) be its rank-\(i\) changes, and for a set \(H\) of ranks put
\begin{equation}\label{rf:eq-poly-parabolic}
 P_H=\langle s_i:i\notin H\rangle,\qquad K_H=\Stab_G(\phi|_H).
\end{equation}
Grothendieck asks whether \(G/P_H\to G/K_H\) is bijective: these are the maps~(26) on cote~70, scan~118, whose bijectivity is asked at the top of scan~119 \citep{GrothCote70}. The margin on scan~118 considers adding this condition; scan~119 explains that a negative answer would require a stronger definition. We treat this as his question. Scan~22 asks the related single-member stabilizer question over a field for a regular map faithfully represented on maximal affine flags. That formulation and the weak geometric axioms above have different hypotheses. Theorems~\ref{rf:thm-poly-five} and~\ref{rf:thm-poly-seventyeight} answer the latter question; Theorem~\ref{rf:thm-poly-adjoint-supports} describes the separate support-map defect in its specified faithful flag orbit. The exact classical repair for the weak axioms is connectedness of every flag residue, as made explicit in Proposition~\ref{rf:prop-poly-residue}.
\Needspace{5\baselineskip}
\begin{theorem}\label{rf:thm-poly-five}
Over \(\F_5\) define
\begin{equation}\label{rf:eq-poly-five-generators}
\begin{split}
s_0(x,y,z)&=(1-x+y+z,y,z),\\
s_1(x,y,z)&=(y,x,z),\qquad s_2(x,y,z)=(x,z,y).
\end{split}
\end{equation}
Take the orbits of the origin, the \(x\)-axis and the plane \(z=0\) under their generated group. Over every nonzero \(\F_5\)-algebra these give a weak regular affine configuration with
\[
 |V|=25,\qquad |E|=75,\qquad |F|=25,\qquad |G|=300.
\]
The group is regular on its 300 full flags. At the origin,
\[
 |K_{\{0\}}|=12,\qquad |P_{\{0\}}|=6,
\]
so the formal-to-geometric vertex map has two-element fibers. Every vertex residue, viewed as the bipartite incidence graph of its lines and planes, is the disjoint union of two six-cycles.
\end{theorem}
The two vertices over each point have a geometric interpretation.
They belong to a hexagonal tiling of a torus, with \(50\) vertices,
\(75\) edges and \(25\) faces. Section~\ref{ivs:torus} constructs the
surface and Theorem~\ref{ivt:field} determines which other periods
admit a flag-transitive affine realization.

There is a small uncertainty about dimension in the manuscript.
The insertion on cote~70, scan~116, just before (10), has a mark
before the \(3\) that can be read as \(>\)
\citep{GrothCote70}. The transcription reads dimension three,
and \citet[between Theorems A and B]{EarlierPolyhedra2026} reads
dimension greater than three. Theorem~\ref{rf:thm-poly-five}
uses rank-one affine involutions in dimension three. The next example
settles the same incidence question in dimension \(77\). Its affine
coordinate permutations need not be rank-one reflections.
\Needspace{5\baselineskip}
\begin{theorem}\label{rf:thm-poly-seventyeight}
There is a single finite incidence structure with 78 vertices, 546 edges and 364 triangular faces which has the following realization over every nonzero ring \(R\). Its vertices are the coordinate sections of
\[
 X_R=\{(t_v)\in R^{78}:\textstyle\sum_vt_v=1\}\simeq\mathbb A_R^{77};
\]
its selected lines and planes are the affine spans of its edge pairs and face triples. This is a weak regular affine configuration. Its full affine automorphism group has order \(2184\) and is regular on its \(2184\) full flags. The vertex stabilizer has order \(28\), whereas its complementary rank-change subgroup has order \(14\). The formal-to-geometric vertex map has two-element fibers. Each ordinary vertex link is two seven-cycles, and its bipartite line--plane residue is two fourteen-cycles.
\end{theorem}\subsection{Integral models with no lost incidences}
There is a complementary positive result. Set
\[
 \mathcal O=\Z[t]/(t^2+t-1),\qquad t'=-1-t.
\]
For parameters \(a,b\) in a coefficient ring \(A\) let
\begin{equation}\label{rf:eq-poly-universal}
\begin{split}
 s_0(x,y,z)&=(1-x+ay+az,y,z),\\
 s_1(x,y,z)&=(y-(1+b)z,x+(1+b)z,z),\\
 s_2(x,y,z)&=(x,z,y).
\end{split}
\end{equation}
Let \(G_A\) be the generated affine matrix group, and select its orbits of the origin, the \(x\)-axis and \(z=0\).

\begin{table}[htbp]
\centering\small
\begin{tabular}{llrrrrr}
\toprule
Configuration & \(A;(a,b)\) & \(|V|\)&\(|E|\)&\(|F|\)&\(|G_A|\)&\(L\)\\
\midrule
Tetrahedron & \(\Z;(-1,-1)\) &4&6&4&24&6\\
Cube & \(\Z;(0,-1)\) &8&12&6&48&9\\
Octahedron & \(\Z;(-1,0)\) &6&12&8&48&9\\
Icosahedron & \(\mathcal O;(-1,t)\) &12&30&20&120&15\\
Dodecahedron & \(\mathcal O;(t,-1)\) &20&30&12&120&15\\
Great icosahedron & \(\mathcal O;(-1,t')\) &12&30&20&120&15\\
Great stellated dodecahedron & \(\mathcal O;(t',-1)\) &20&30&12&120&15\\
Great dodecahedron & \(\mathcal O;(t,t')\) &12&30&12&120&9\\
Small stellated dodecahedron & \(\mathcal O;(t',t)\) &12&30&12&120&9\\
\bottomrule
\end{tabular}
\caption{Parameters and finite counts. The number of full flags is \(|G_A|\). The last column is the largest shortest-word length in the three generators.}\label{rf:tab-poly-models}
\end{table}

\Needspace{5\baselineskip}
\begin{theorem}\label{rf:thm-poly-integral}
For each row of Table~\ref{rf:tab-poly-models} and every nonzero \(A\)-algebra \(R\), the selected configuration defined by \eqref{rf:eq-poly-universal} is a weak regular affine configuration with exactly the displayed counts. Every face and vertex residue is connected. The map \(G_A\to\Aut_R(V,E,F)\) is an isomorphism under the global-permutation convention of Definition~\ref{rf:def-poly-weak}. All selected incidences and nonincidences persist under every further nonzero base change.

No prime is inverted. In particular the six golden-ring models exist over
\[
 \mathcal O/2\simeq\F_4,\qquad \mathcal O/3\simeq\F_9,\qquad
 \mathcal O/5\simeq\F_5[\epsilon]/(\epsilon^2),\quad t=2+\epsilon.
\]
The statement includes this nonreduced characteristic-five ring.
\end{theorem}
For the real names take \(t=(\sqrt5-1)/2\). The first
parameter is the trace on the face direction plane. Indeed
\(2\cos(2\pi/5)=t\) and \(2\cos(4\pi/5)=t'\). This fixes
the order of the last two names as in the table for
\citet[Theorem~E]{RegularFigures2026}. The corresponding
table for \citet[Theorem~C]{EarlierPolyhedra2026} interchanges
those names. The pairs and their incidence counts agree.
Thus \((t,t')\) has Schläfli symbol \(\{5,5/2\}\), while \((t',t)\) has \(\{5/2,5\}\). Their counts are equal, so counts alone cannot distinguish these names. Different rows can coincide after specialization, for example when \(t=t'\) in characteristic five; the theorem concerns the incidences within each row.

\subsection{Nonsplit vertices and integral descent}
The parameter rings in Theorem~\ref{rf:thm-period-rings} concern pinned transformations. Grothendieck separately asks for nonsplit integral vertex systems on cote~78, scans~47--49. The cyclic-group and torsor formulation is explicit on scans~41--43 and in Proposition~7 on scan~46 \citep{GrothCote78}. His tame example is \(\mu_n\) on the conic \(xy=1\), and its descent allows every automorphism of the cyclic rotation group. We use that convention.
\Needspace{5\baselineskip}
\begin{definition}\label{rf:def-ring-etale-polygon}
A \emph{regular cyclic vertex system of degree \(n\)} over a base consists of a finite \'etale group scheme \(C\) whose geometric fibers are cyclic of order \(n\), a finite \'etale \(C\)-torsor \(S\), and a closed immersion of \(S\) into an affine plane bundle. Each geometric fiber of \(S\) affinely spans the plane. The \(C\)-action extends to an action by affine automorphisms, and, after an \'etale base change choosing a vertex and identifying \(S\) with \(C\), inversion also extends affinely. These extensions are unique by spanning. Neither \(C\) nor \(S\) is required to split, and their descent may use any automorphism of the cyclic group; a chosen rotation generator or cycle graph is not part of the data.
\end{definition}
\Needspace{5\baselineskip}
\begin{theorem}\label{rf:thm-ring-integral-descent}
Let \(n\ge3\).
\begin{enumerate}
\item[\textup{(a)}] For a prime \(p\), a regular cyclic vertex system of degree \(n\) over \(\Z_p\) exists if and only if \(p\nmid n\) or
\[
 (p,n)\in\{(2,4),(3,3),(3,6)\}.
\]
\item[\textup{(b)}] For a positive integer \(M\), such a system over \(\Z[1/M]\) exists if and only if at least one of the following holds: \(n=3\) or \(4\); \(n=6\) and \(2\mid M\); or every prime divisor of \(n\) divides \(M\).
Thus over \(\Z\) the possible degrees are exactly \(3,4\); over \(\Z[1/2]\) they are exactly \(3,6\) and \(2^a\) for \(a\ge2\). Over \(\Q\) every \(n\ge3\) occurs.
\item[\textup{(c)}] There is an integral example for every \(n\ge3\) under the following alternative conditions: \(C\) is a commutative finite flat group scheme of rank \(n\), \(S\) is a finite flat \(C\)-torsor of rank \(n\), its embedding affinely spans the plane scheme-theoretically, and the action and the inversion after a faithfully flat base change choosing a vertex extend affinely. In this alternative notion, geometric fibers need not consist of \(n\) distinct points, and the abstract cyclic-geometric-fiber condition of Definition~\ref{rf:def-ring-etale-polygon} is not imposed.
\end{enumerate}
This theorem answers the existence question by degree.
For the groupoid at a given degree see Theorem~\ref{rf:thm-vertex-forms}.
It distinguishes the two types on the same pair of supporting
lines and records which changes of step lift in a family.
\end{theorem}
Part~\textup{(b)} answers the integral existence questions on scan~48 for this precise notion: the proposed odd-prime models over \(\Z\) exist only at the triangle, and the twice-odd-prime models over \(\Z[1/2]\) only at the hexagon; the square also exists integrally. The tame construction is Grothendieck's. The proof supplies the local obstruction and the complete existence criterion, while part~\textup{(c)} explains the role of distinct geometric vertices.

\subsection{Source maps for the affine results}
The question about the maps \(G/P_H\to G/K_H\) occurs in Grothendieck's cote~70, scans~118--119: map~(26) is on scan~118 and the bijectivity question begins scan~119. The weak geometric axioms used here are those of Definition~\ref{rf:def-poly-weak}; the proofs calculate their actual stabilizers and residue fibers. Vince proves the incidence reconstruction results with residual connectivity in \citep[\S3, pp.~5--8, Theorems~3.1--3.3]{Vince1983}; his Figure~2 already exhibits disconnected residues. Our two constructions realize this phenomenon by the stated affine configurations and prove the specified base-change assertions.

For the signed columns at odd primes, \citet[Theorems~1--2, pp.~162--164]{IVMcMullenLinear} gives both the
triangles and the full symmetry group.
See \S\ref{rf:sec-torus-tetra} for the relation to the global
sign convention and for the tetrahedral quotient.
The determinant-\(\{1,-1\}\) matrix construction is explicit in Monson's report of joint work with Ivi\'c Weiss \citep[p.~11]{Monson1991}. Two of its chosen lifts differ from ours by \(-I\), and the signed adjoint map kills that scalar, so both choices give the same three-dimensional transformations after the displayed change of basis in Lemma~\ref{rf:lem-poly-adjoint-chart}. Stanier's central Farey quotients and their covers occur in \citep[\S3.7, Lemma~3.7.1, pp.~49--50; Theorem~3.7.7, pp.~54--55]{StanierThesis2022}; her Example~3.7.4 already gives the level-fifteen counts. Grothendieck's map from a primitive column to a nilpotent matrix, including multiplication by the square of a scalar, is in cote~83, scans~60--61, corresponding to archive pages~59--60. Theorem~\ref{rf:thm-poly-adjoint-supports} determines the affine point, line and plane stabilizers and every support fiber for these matrices.

Grothendieck gives the icosahedral matrices in cote~70, scans~75--76, corresponding to archive pages~74--75. Scan~88, archive page~87, admits the order \(120\) calculation; scans~94--95, archive pages~93--94, check noncollinearity and absence of an extra vertex in a selected face plane over fields. The unnumbered statement in \citep[\S66]{Hua2026} ``Pages 93 et 94, fid\'elit\'e en toute caract\'eristique'', printed pp.~336--337, proves those vertex, line and face-plane assertions over every nonzero algebra satisfying \(t^2+t-1=0\). The next unnumbered statement ``Pages 75 et 87, l'ordre du groupe'', pp.~338--339, proves order \(120\) and faithful action there. Its text leaves the identification of the thirty listed pairs with the edge orbit unproved. Our full orbit and incidence calculation supplies that identification, all remaining point--line--plane tests, and all nine rows. The substitution \(t\mapsto-1-t\) is the explicit ring automorphism transporting the icosahedral assertions to the conjugate rows. Theorem~66.1 in the same section concerns the characteristic-five conic and direction calculation.

Theorems~66.3--66.4 there, printed pp.~340--342, and 68.4--68.7, pp.~348--349, give the reflection and pinned coefficient formulas. We prove the frame and coefficient statements below from the specified spanning and rank-one hypotheses, preserving those antecedents. Both the crossed-out formulation in cote~72, scan~81, and the final proposition in scan~83 already impose the determinant and neighbouring-coefficient conditions used in the invariant-subspace discussion. The printed proofs of the present chapter do not claim those conditions as new.

The integral trace identity is classical and is recalled in \citep[\S1, equation~(1), p.~2]{Tangsupphathawat2018}. The finite-flat polygon construction is Grothendieck's tame orbit on \(xy=1\), cote~78, scan~48. The local descent proof below combines its explicit affine action with the inertia obstruction. Each of these credits specifies the actual formula or morphism used.

\section{Flags and residual connectivity}\label{rf:sec-poly-residues}
This section identifies the exact additional condition that makes the parabolic maps injective.

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-poly-rigidity}
In a thin incidence structure whose flag graph is connected and whose partial flags extend, a rank-preserving automorphism fixing one full flag is the identity. Consequently a subgroup regular on full flags is the whole rank-preserving incidence automorphism group.
\end{lemma}
\begin{proof}\label{rf:lem-poly-rigidity:proof}
Thinness determines the adjacent flag of each type. If an automorphism leaves one flag unchanged, this uniqueness forces it to leave all flags at distance one unchanged; induction on graph distance then fixes the connected flag graph. Every selected object lies in a flag, so the automorphism is the identity. Thus the full rank-preserving automorphism group acts freely. A subgroup already acting regularly has an element sending the base flag to any prescribed flag; uniqueness of that element shows that the subgroup equals the full group.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}[Classical residue criterion]\label{rf:prop-poly-residue}
Let every partial flag of a thin, flag-connected incidence structure extend. Suppose a group \(G\) of rank-preserving automorphisms acts regularly on full flags. Use \eqref{rf:eq-poly-parabolic}. The fiber of \(G/P_H\to G/K_H\) over a partial flag is naturally the set of connected components of its flag residue. In particular the map is bijective if and only if that residue is connected.
\end{proposition}
\begin{proof}\label{rf:prop-poly-residue:proof}
Identify \(g\phi\) with \(g\in G\). Geometric automorphisms act on the left, while changing rank \(i\) sends \(g\) to \(gs_i\). Each \(s_i\) is an involution, by thinness and freeness. Connectivity implies that they generate \(G\).

The elements extending \(g(\phi|_H)\) are \(gk\phi\) with \(k\in K_H\). The allowed moves in this residue multiply on the right by the generators of \(P_H\). Its components are therefore the sets \(gkP_H\), exactly the elements of the fiber over \(gK_H\). This also proves \(P_H\subseteq K_H\) and identifies the geometric partial flags with \(G/K_H\) without assuming injectivity. Requiring the conclusion for all nonempty \(H\) is precisely strong flag connectivity.
\end{proof}

\section{When the vertices determine a projectivity}
\label{rf:sec-projective-flags}

A symmetry of a regular polyhedron permutes its vertices.
When does that permutation determine a transformation of the
ambient space? On scans~52--54 of \citet{GrothCote70}, a
single flag supplies four independent image points. They settle
uniqueness in affine three-space. In projective three-space the
margin says \emph{à vérifier} beside the exceptional case.
Under the local separation conditions of scan~52, with every
abstract symmetry realized, the only possible ambiguity occurs
when the image has just four vertices. The abstract polyhedron
can have many more. We shall see a torus with twelve vertices
over these four points.

For finite regular polytopes McMullen's Euclidean problem
\citep[p.~320]{IVMcMullenSummary} asks for a vertex map on whose
image the abstract symmetries act by isometries. Compare
\citet[\S2, p.~3]{IVLadisch}, who starts from a transitive
right \(G\)-set and an orthogonal representation. We use left
actions, retain subspaces of every rank and allow coincidences
away from adjacent flags. In the projective problem we have to
decide whether the individual extensions even specify an action.

\subsection{Which data descend from flags?}
\label{rf:sec-flag-restrictions}

We use the ranks \(0,\ldots,d-1\) of
Definition~\ref{io:def-ranked}. Thus \(d=n+1\) in the
\(n\)-cartes of \citet[scans~4--7, 40--48]{GrothCote70}.
Write \(F\) for the full flag set, with rank changes on the
right. For now we need only the involutions \(s_i\) and their
distant commutations. Put
\[
           D_J=F/\langle s_i:i\notin J\rangle .
\]
A map from \(F\) to complete geometric flags determines maps on
every \(D_J\), compatible with forgetting ranks, precisely when
an \(i\)-move leaves every component other than \(i\) unchanged.
Indeed all moves outside \(J\) preserve the \(J\)-tuple, and
taking the quotient gives its unique value. Conversely take
\(J=\{j\}\) for each \(j\ne i\). Thus in a triangle, for
example, forgetting the edge and then the face gives the same
vertex as forgetting the face and then the edge. For a thin,
strongly flag-connected incidence poset the \(D_J\) are the
actual partial flags. Maps on individual faces preserving
inclusion then suffice. The residue criterion in
Proposition~\ref{rf:prop-poly-residue} explains the extra
hypothesis.

Here is the distinction behind scan~57. In the universal
string Coxeter group with adjacent exponents \(p,q\ge2\),
allowing infinity, the faces recover the flags by
Corollary~\ref{io:cor-coxeter-polytope}. Order two gives
a digon in the corresponding section. Requiring at least
three sides there excludes it. If two adjacent moves agree,
their product has order one and they cannot change distinct
entries of a genuine flag. In rank three, if the two outer
moves are distinct commuting involutions, equality of a
neighboring pair forces the other order to be two. But
prescribing the two orders even above two does not suffice
for a quotient. In Example~\ref{io:ex-dihedral-quotients}
the pair \((4,4)\) gives eight flags over just two incidence
chains. For sections obtained by forgetting exterior moves
there is a further distinction between a polygon and the order
it records, made precise in Proposition~\ref{io:prop-halfturn}.

The geometric restriction on scans~47--48 is useful in both
directions. Below an \(i\)-face, restrict the flag to its
affine image \(E_i\). Above it, write \(V_i\) for the direction
of \(E_i\) in the translation space \(V\). In \(E/V_i\)
every larger space passes through the one point \(E_i/V_i\).
A space of dimension \(i+j\) containing \(E_i\) thus gives a
\(j\)-dimensional direction in \(V/V_i\). Take the inverse
image of the corresponding space through that point to reverse
the construction. In particular the next faces give points
of \(\mathbf P_{\rm lin}(V/V_i)\). These two restrictions
commute with forgetting intermediate ranks, and within nested
flags successive quotients agree by
\((V/V_i)/(V_h/V_i)=V/V_h\) for \(i<h\).
Over a ring use subbundles with locally free successive
quotients. The identical formulas hold locally and are
independent of a choice of origin. The interval construction
at the start of scan~47 is crossed out. The lower and upper
constructions that follow it use the orbit sets just described.
See \citet[7043--7051 and 7113--7119]{IVCote70Dossier} and the reading of
scans~40--48 in \citet[K70-03]{IVK70Reading}.

In the coordinate tetrahedron with vertices
\(0,e_1,e_2,e_3\) the three edges at \(0\) give the points
\([e_1],[e_2],[e_3]\) of the projective plane.
The three triangular faces at \(0\) give their joining lines.
The six incident point-line pairs recover exactly the six
flags through \(0\). For the restrictions and this vertex
figure see \citet[``Typed flags and quotient gluing'',
subsections on geometric realization and upper quotients]{EarlierIncidenceDraft2026}.
Compare the lower flags in Example~\ref{io:ex-overlap}.

\paragraph{One flag and a homomorphism.}
Let \(G\) act regularly on the abstract flags. Identify
\(g\phi\) with \(g\) for a base flag \(\phi\), so that
the neighbor of \(g\phi\) of type \(i\) is \(gs_i\phi\).
Suppose given a homomorphism \(\rho\) to the ambient
transformation group and one geometric flag \((E_i)\).
The formula
\[
            g\phi_i\longmapsto\rho(g)E_i
\]
is well defined exactly when the stabilizer of \(\phi_i\)
preserves \(E_i\) under \(\rho\). This follows by comparing
two representatives. It preserves incidence since every
partial flag extends. With connected residues the tests are
\(\rho(s_j)E_i=E_i\) for \(j\ne i\). Separation across
an \(i\)-move means \(\rho(s_i)E_i\ne E_i\). The matrices
must also satisfy every defining relation of \(G\), including
any further quotient relations. To make the map on \(i\)-faces
injective requires equality of the two stabilizers, the
question on scan~22. Theorem~\ref{rf:thm-poly-five} exhibits
two formal vertices with the same image even with a faithful
action on the full flags.

These are the index choices in the full stabilizer condition
on scan~7 and the display on scan~56. In the short condition
on scan~7 the invariant object for \(j\ne i\) must be \(E_i\).
The middle move on scan~55 fixes the face while exchanging the
edges, as scan~65 confirms. Compare
\citet[7015, 7103, 7124, 7126--7127]{IVCote70Dossier}
and \citet[K70-01 and K70-04]{IVK70Reading}.

\subsection{Separation and the affine frame}
\label{rf:sec-separated-frame}

An incidence map sends a face of rank \(i\) to an affine or
projective \(i\)-space, preserving inclusions. Say it
\emph{separates adjacent flags} if the changed component
has distinct images at each move. We take the ambient dimension
to be \(d\). Throughout, projectivities are induced by linear
maps over the specified field.

In rank three this is precisely the test on scan~52. At a
flag \((x_0,a_0,f_0)\), use the other endpoint \(x_1\) of
\(a_0\). Take the other edge at \(x_0\) in \(f_0\), and then
the other edge at \(x_0\) in the second face \(f_1\) on \(a_0\).
Call their other endpoints \(x_2,x_3\). Write \(P_i\) for the
images of \(x_i\). The first two points span the line of
\(a_0\). The two face planes are
\[
           \langle P_0,P_1,P_2\rangle,\qquad
           \langle P_0,P_1,P_3\rangle .
\]
Each third point is off the line, and the planes differ.
Thus the four points are independent. This explains the index
\(3\) in the second span, where the reading on scan~53 is
uncertain \citep[K70-04, notes on scans~52--54]{IVK70Reading}.
Any one of the three \emph{maps} determines the other two.
For example two face planes meeting along an edge recover its
line by intersection, and two such lines in a face recover
their common vertex. Four values alone give a frame for the
affine space. They need not prescribe the other vertex values
in the absence of an action.

\begin{proposition}[The affine extension test]
\label{rf:prop-extension-frame}
Let a thin, strongly flag-connected ranked poset have a regular
flag group \(G\). Give it an affine incidence map in dimension
\(d\ge1\) over a field. Suppose each \(g\in G\) has at least one
affine extension carrying every face image to the prescribed
image. Then the following are equivalent.
\begin{enumerate}
\item The map separates adjacent flags.
\item The image vertices span the ambient affine space.
\item Each extension is unique after scalar extension to an
algebraic closure.
\end{enumerate}
In this case the extensions form an action. Write \(P_0=E_0\)
and \(P_{i+1}=\rho(s_i)P_i\). Then \(P_0,\ldots,P_d\) form an
affine basis adapted to the flag, with
\(E_i=\langle P_0,\ldots,P_i\rangle\) for \(0\le i<d\).
\end{proposition}

\begin{proof}\label{rf:prop-extension-frame:proof}
Choose one extension \(T_i\) of each \(s_i\) and put \(E_d=E\).
Assuming separation, if the points through \(P_i\) span
\(E_i\), then \(T_iP_i\in E_{i+1}\) and \(T_iP_i\notin E_i\).
Indeed \(T_i\) preserves the preceding member when \(i>0\),
so containment would force \(T_iE_i=E_i\). For \(i=0\) this
is just separation of points. Induct starting with the point
\(P_0\). This proves spanning and the basis assertion. The
images of an affine basis determine an affine map over every
field extension. Uniqueness forces the multiplication law.

Conversely, if separation fails at rank \(i\), the two
\(i\)-entries agree in the image at every move of that type,
by transitivity and existence of extensions. No other move
changes the entry, so connectivity makes this image a constant
proper space \(U\). All vertex images lie in \(U\). In fact
every face image is contained in \(U\) or contains it. For
\(i>0\) choose an origin in \(U\), a nonzero direction
\(v\) in \(U\), and a nonzero functional \(l\) vanishing on
its directions. The shear \(x\mapsto x+l(x)v\) fixes \(U\)
pointwise and preserves every space containing it. For \(i=0\)
use a nonidentity homothety about \(U\) over the algebraic
closure. Either gives two extensions of the identity.
\end{proof}

The field qualification matters. Send all three vertices of a
triangle to the origin of \(\mathbb F_2^2\) and its three edges
bijectively to the three lines through the origin. Every
permutation of those lines comes from a unique linear map over
\(\mathbb F_2\), as two distinct nonzero vectors form a basis.
After extending the field, scalar multiplications intervene.

The successive points and the forward induction come from
\citet[scans~6--10, 30--31]{GrothCote70}, compared with
\citet[7103--7105, 7125--7126]{IVCote70Dossier}. In the
induction the \(T_i\) need only preserve the other flag
members and move their own. They need not be involutions.
For affine bundles over a base, given the transformations and
these conditions on every geometric fiber, the differences
\(P_j-P_0\) give a basis over the base. Indeed the determinant
in a local trivialization is a unit at every point. The same
argument on each initial segment identifies its span with
the flag member, even over a nonreduced base. A nonzero
determinant alone would admit \(0,(2,0),(0,2)\) over
\(\mathbb Z\), which coincide modulo two.

For the converse construction from coordinates on scan~9 one
must still check \(T_j E_i=E_i\) for \(j<i\). Distant
commutation gives \(T_j P_i=P_i\) for \(j>i\), by moving
\(T_j\) past the factors of \(T_{i-1}\cdots T_0\).
For involutions \(T_{d-1}\) consequently exchanges the last
two basis points and fixes the earlier ones. Its fixed
hyperplane in barycentric coordinates is \(x_{d-1}=x_d\),
also in characteristic two. The additional rank-one
hypothesis in Proposition~\ref{rf:prop-ring-pinned} will
determine the other coefficients.

\subsection{The exceptional image is a simplex}
\label{rf:sec-projective-exception}

Let \(V\) have dimension \(d+1\) over \(k\). For a spanning
set \(S\) of points of \(\mathbf P_{\rm lin}(V)\), put two
points in the same component if one can pass from one to the
other through a chain of minimally dependent subsets with
successive overlaps. A point on no such circuit is a component
by itself. This is the component relation of the represented
matroid. For finite sets compare the basis exchanges of
\citet[Proposition~2.4, p.~4]{IVFeichtnerSturmfels} and
\citet[Lemma~7.23 and Corollary~7.26, pp.~74--75]{IVBakerLorscheid}.
In the latter description rescaling the columns while preserving
the proportionality class of their maximal minors gives one
scalar per component. Passing to projectivities removes one
common scalar.

\begin{lemma}[The pointwise stabilizer]\label{rf:lem-projective-blocks}
If \(S\) has components \(S_1,\ldots,S_c\) with vector spans
\(V_a\), then
\[
 V=\bigoplus_{a=1}^c V_a,\qquad
 \operatorname{Fix}_{\operatorname{PGL}(V)}(S)
           \simeq (k^\times)^c/k^\times .
\]
The right hand side acts by independent scalars on the summands,
modulo a common scalar. A projectivity permuting \(S\) permutes
these summands.
\end{lemma}
\begin{proof}\label{rf:lem-projective-blocks:proof}
Choose basis vectors on lines of \(S\). Join basis indices when
their coordinates occur together in the support of a point of
\(S\). Each nonbasis point with its support is a circuit, since
its expansion has no zero coefficient on that support.
Conversely all lines lie in the separate coordinate blocks
of this graph. A dependence splits over these blocks, so a
circuit cannot meet two of them. This proves the intrinsic
description and the direct sum, even for infinite \(S\).
Fixing the basis lines makes a matrix diagonal. Fixing another
line equates the diagonal entries on its support, giving precisely
the asserted group. A projectivity preserves circuits.
\end{proof}

\begin{theorem}[Projective extensions of regular flags]
\label{rf:thm-projective-simplex}
Let a thin, strongly flag-connected ranked poset of rank
\(d\ge1\) have a regular flag group. Suppose an incidence map
to projective \(d\)-space separates adjacent flags and every
abstract symmetry has a projective extension. Then either
\begin{enumerate}
\item the vertex image is connected as a matroid and each
symmetry extends uniquely, or
\item the vertex image consists of \(d+1\) independent points
and the image flags are all the flags of their simplex.
\end{enumerate}
In the second case the extensions of any given symmetry differ
by the diagonal group \((k^\times)^{d+1}/k^\times\).
They are unique over \(k\) just when \(k=\mathbb F_2\).
A choice of action always exists.
\end{theorem}

\begin{proof}\label{rf:thm-projective-simplex:proof}
Every face image is spanned by the images of its vertices.
Induct from the vertices, taking two distinct hyperplanes of
the face supplied by a change immediately below its rank.
The same reasoning for the top face proves spanning.
Thus fixing all vertices fixes all face images, so the lemma
computes the ambiguity.

For a flag write \(U_j\) for the vector space of its member
of rank \(j-1\), including \(U_0=0\) and \(U_{d+1}=V\).
Each \(U_j\) is spanned by lines from \(S\), hence splits
as the sum of its intersections with the \(V_a\). Record at
step \(j\) the unique index \(a\) for which
\(\dim(U_j\cap V_a)\) increases. The result is a word of
length \(d+1\), in which the letter \(a\) occurs
\(\dim V_a\) times. Transitivity and the last assertion of
Lemma~\ref{rf:lem-projective-blocks} imply that \emph{which
positions have equal letters} is the same for every flag.
This uses one extension at a time.

Suppose two consecutive letters differ. In the two-dimensional
quotient \(U_{j+1}/U_{j-1}\) the two steps add one line from
each of two summands. A split intermediate space can use only
one of those two lines. Changing the intermediate face therefore
exchanges the letters, since separation rules out keeping the
same line. If a letter occurs twice and another letter occurs,
there is a boundary between a run of that repeated letter and
a different one. Exchange this pair. One untouched occurrence
of the repeated letter now agrees with a different position,
contradicting invariance of the equality pattern.

Thus there is just one component or every summand has dimension
one. In the first case uniqueness gives an action. In the second,
every flag orders the \(d+1\) lines, and all adjacent swaps occur,
so every order occurs. Each symmetry permutes these lines by a
well-defined permutation, since it has an invertible extension
and the image spans. These permutations form an action. Choose
a vector on each line and use permutation matrices in that basis.
The lemma gives the remaining assertions.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\a/\b in {0/A/A,1/A/B,2/B/A,3/C/C}{
 \draw (\x,0) rectangle +(1,.68) (\x,-1.46) rectangle +(1,.68);
 \node at (\x+.5,.34) {\(\a\)};
 \node at (\x+.5,-1.12) {\(\b\)};
}
\draw[thick,->] (1.5,-.05) -- (2.5,-.73);
\draw[thick,->] (2.5,-.05) -- (1.5,-.73);
\draw[thick] (.5,.68)--(.5,.91)--(1.5,.91)--(1.5,.68);
\draw[thick] (.5,-1.46)--(.5,-1.69)--(2.5,-1.69)--(2.5,-1.46);
\node[right] at (4.22,.34) {steps \(1,2\) agree};
\node[right] at (4.22,-1.12) {steps \(1,3\) agree};
\end{tikzpicture}
\caption{A prohibited pair of adjacent flags in the proof of
Theorem~\ref{rf:thm-projective-simplex}. The letters name the
summands of the vertex configuration. A permutation of summands
could rename \(A\), but could never change which steps agree.}
\label{rf:fig-block-swap}
\end{figure}

A fifth point with all four coordinates nonzero in the chosen
basis suffices in dimension three, as on scan~54. Several
points can do the same work. In the ordinary octahedron
\(\{\pm e_1,\pm e_2,\pm e_3\}\) over a field of characteristic
different from two, take the affine basis
\(e_1,e_2,e_3,-e_3\) and homogenize. The remaining points
have coordinates
\[
               (-1,0,1,1),\qquad (0,-1,1,1).
\]
Each misses a coordinate, but their supports connect all four.
Signed permutations act transitively on flags, and the two
triangles along an edge have distinct planes. The pointwise
stabilizer is trivial. The ambient dimension matters too. Even a
spanning configuration inside a proper projective subspace
admits shears of the larger space fixing that subspace pointwise.

\subsection{Recognizing a simplex from closed flag paths}
\label{rf:sec-simplex-cover}

A covering of flag graphs here preserves the neighbor of each
color, as in \citet[\S2.3, p.~6]{IVManiplexFaith}. It need
not give a topological covering of the underlying surfaces at
the vertices.

\begin{corollary}[The closed path test]\label{rf:cor-simplex-cover}
For a thin, strongly flag-connected poset of rank \(d\), an
incidence map with separation and exactly \(d+1\) projective
vertex images in dimension \(d\) exists precisely when each
closed path of changes \(i_1,\ldots,i_l\) has trivial product
of adjacent interchanges
\[
            \tau_{i_1}\cdots\tau_{i_l}=1,\qquad
            \tau_i=(i\ \ i+1)\in\mathfrak S_{\{0,\ldots,d\}} .
\]
When it exists, the map to simplex flags is unique up to relabeling
the corners. Every rank-preserving automorphism acts on those
corners. For a regular flag group the test amounts to checking
all defining relations under \(s_i\mapsto\tau_i\).
\end{corollary}
\begin{proof}\label{rf:cor-simplex-cover:proof}
The spanning argument of Theorem~\ref{rf:thm-projective-simplex}
uses only separation. Hence the \(d+1\) points are independent.
A flag orders them by the successive spans, and every change
swaps successive entries. Conversely, order the corners at one
flag and carry the order along paths. The test makes it independent
of the path, and every order is reached. The span of the first
\(i+1\) corners depends only on the \(i\)-face, since moves of
other colors preserve that set and connect all completions.
This gives the required map. Two choices differ by one permutation
at the initial flag and hence everywhere. Applying this to the
map precomposed by an automorphism gives its permutation of the
corners. In the regular case the words closing up at the base
flag are exactly the relations.
\end{proof}

Thus one can test the exceptional case by carrying an order
along a spanning tree and checking the remaining edges. An
adjacent product of finite order must have order divisible by
three. This necessary condition alone misses global relations.
For example on the triangular lattice with edge steps
\((1,0),(0,1),(1,1)\) and their negatives, reduction of both
coordinates modulo two gives a map to tetrahedral flags.
Across any edge the two opposite vertices have the two remaining
colors. On the quotient by \(3\mathbb Z^2\) every vertex still
has valence six. A coloring downstairs would pull back to
the parity coloring up to permutation, by the uniqueness just
proved. Translation by \((3,0)\) changes parity, ruling it out.
Compare the two path tests in
Theorem~\ref{bt:thm-frame-recovery}. A covering asks for only
the implication from a closed path upstairs to one downstairs.

\section{Pinned forms and faithful incidence}\label{rf:sec-ring-pinned}
This section specifies the parameter problem on which the later quadratic and incidence calculations depend. The normal form is known; requiring faithful geometric faces adds a separate condition.

Let \(m\ge1\) and let \(W_\tau\) have involutory generators \(s_0,\ldots,s_{m-1}\), commuting for \(|i-j|>1\), with adjacent relations \((s_is_{i+1})^{p_{i+1}}=1\) whenever \(p_{i+1}<\infty\), where \(3\le p_i\le\infty\). A pinned affine reflection realization consists of an affine bundle of dimension \(m\), a full affine flag \(F_0\subset\cdots\subset F_{m-1}\), and such an action, with \(s_i\) preserving \(F_j\) for \(i\ne j\). The orbit of \(F_0\) must span every geometric fiber. On the homogenized bundle each \(s_i-1\) factors as a unimodular vector times a unimodular functional. This is a rank-one condition over the ring, stronger than imposing rank only on reduced fibers. Isomorphisms preserve the flag and the ordered generators.

\Needspace{5\baselineskip}
\begin{proposition}[The pinned normal form and its order equations]\label{rf:prop-ring-pinned}
The pinned realizations have a unique flag frame \(e_0,\ldots,e_m\). In \(\widehat V=R^{m+1}\), with affine hyperplane \(E=\{\sum x_j=1\}\), put
\begin{equation}\label{rf:eq-ring-normal-form}
 a_i=e_{i+1}-e_i,\qquad
 h_i=e_i^*-e_{i+1}^*+(1+\alpha_i)\sum_{j=i+2}^{m}e_j^*,
 \qquad s_i=1+a_i h_i.
\end{equation}
The sum is empty at \(i=m-1\) and has no parameter there. The flag is the sequence of affine spans of \(e_0,\ldots,e_i\). The representation functor is
\[
 X_\tau=\Spec\Z[\alpha_0,\ldots,\alpha_{m-2}]/
       (F_{p_{i+1}}(\alpha_i):p_{i+1}<\infty).
\]
It is flat and of finite presentation over \(\Z\), and finite free if all \(p_i\) are finite. Its pinned objects have no nonidentity automorphisms. Requiring each finite adjacent rotation to have its stated exact order on every geometric fiber replaces its corresponding closure factor by the faithful parameter scheme of Theorem~\ref{rf:thm-period-rings}; this condition by itself does not impose faithful face incidence.
\end{proposition}
\sourcecredit{For \(m\geq2\) the statement, construction of the
frame and passage to the order equations are in
\citet[Proposition~4.1, pp.~10--11]{RegularFigures2026}.
We derive the coefficients from the flag. For \(m=1\)
there is just one interchange of two frame points and the
parameter scheme is \(\Spec\mathbb Z\).}
\begin{proof}\label{rf:prop-ring-pinned:proof}
We first derive the frame from the hypotheses, since the known normal-form theorems assume the relevant basis or split independent family. Define \(e_0=F_0\) and \(e_{i+1}=s_i e_i\). These are global sections and \(e_j\in F_i\) for \(j\le i\), because \(s_j\) preserves \(F_i\) whenever \(j<i\).

Work first in a geometric fiber. If \(s_i\) preserved \(F_i\), every generator would preserve \(F_i\), contradicting the assumption that the orbit of \(F_0\) spans the ambient affine space. Write its rank-one displacement as \(a\ell\). Nonpreservation means that \(a\) lies outside the direction space of \(F_i\) and that \(\ell\) does not vanish identically on \(F_i\). Since \(s_i\) preserves \(F_{i-1}\), the functional \(\ell\) vanishes there. Inductively \(e_0,\ldots,e_i\) form a frame of \(F_i\), so \(\ell(e_i)\ne0\) and \(s_i e_i\) lies outside \(F_i\). This proves that \(e_0,\ldots,e_m\) form an affine frame in every geometric fiber. The argument for \(i=0\) simply uses that \(s_0\) moves \(F_0\).

The morphism from the free homogenized module defined by these \(m+1\) sections is therefore invertible in every geometric fiber. Locally its determinant belongs to no maximal ideal and is a unit. Thus it is an isomorphism over the whole base, including nonreduced bases; the same argument identifies each flag member with its corresponding coordinate span. This constructs the required global frame. Its recursive definition also proves its uniqueness and that any pinned automorphism is the identity.

We now derive the coefficients, which are the formulas already obtained in \citep[Theorems~68.4--68.5, p.~348; compare Theorems~66.3 and 68.6]{Hua2026}. The image line of \(s_i-1\) contains the unimodular vector \(a_i=e_{i+1}-e_i\), and therefore equals \(Ra_i\). Thus \(s_i=1+a_i h_i\) for a unique functional \(h_i\). For \(j<i\), the element \(s_i\) fixes \(e_j\): it fixes \(e_0\), and it commutes with every factor of the word producing \(e_j\). By construction and involutivity, \(s_i e_i=e_{i+1}\) and \(s_i e_{i+1}=e_i\). Consequently
\[
 h_i(e_j)=0\ (j<i),\qquad h_i(e_i)=1,\qquad h_i(e_{i+1})=-1.
\]
For \(j\ge i+2\), distant commutation and \(s_j a_i=a_i\) imply \(h_i(s_jv)=h_i(v)\): compare the two expressions for \(s_i s_jv=s_js_iv\), then cancel the unimodular vector \(a_i\). Since \(e_{j+1}=s_je_j\), all values \(h_i(e_{i+2}),\ldots,h_i(e_m)\) are equal. Calling this value \(1+\alpha_i\) gives precisely \eqref{rf:eq-ring-normal-form}. This proof uses neither division by two nor a reducedness assumption.

We spell out the passage from this normal form to arbitrary adjacent orders. The relations \(h_i(a_i)=-2\) and \(h_i(a_j)=0\) for \(|i-j|>1\) give involutivity and distant commutation without division. On the direction plane spanned by \(a_i,a_{i+1}\) the adjacent product \(T=s_is_{i+1}\) has determinant one and trace \(\alpha_i\). The recurrence \eqref{rf:eq-period-recurrence} gives the matrix identities
\[
 \sum_{j=0}^{N-1}T^j=
 \begin{cases}
 T^kF_N(\alpha_i),&N=2k+1,\\
 T^{k-1}(1+T)F_N(\alpha_i),&N=2k.
 \end{cases}
\]
They are polynomial identities in \(T\), using \(T^2-\alpha_iT+1=0\). Since the image of \(T-1\) is in that direction plane, \(F_N(\alpha_i)=0\) implies \(T^N=1\) on the whole homogenized module. Conversely, on the affine plane of three successive frame vertices the same product is \eqref{rf:eq-period-rotation}. The all-ring closure criterion from the compilation, stated as Lemma~\ref{rf:lem-period-closure} below, gives \(F_N(\alpha_i)=0\) whenever \(T^N=1\). Thus the displayed independent equations impose exactly the required relations. Each \(F_N\) is monic, so its quotient is free over \(\Z\); tensoring these independent factors and the unrestricted polynomial variables proves the flatness and finiteness assertions. The final statement follows by applying Definition~\ref{rf:def-period-functor} to each adjacent parameter.
\end{proof}

\paragraph{The first affine coordinate.}\label{rf:par-tail}
To identify the trace parameter on scans~16, 19--20 and~23--26
of \citet{GrothCote70}, write \(m=n+1\) and use the origin
\(e_0\) and vectors \(e_j-e_0\) for \(1\leq j\leq m\).
Compare \citet[7006, 7053, 7106 and 7123]{IVCote70Dossier}.
For a general homogenizing coordinate \(z\), the barycentric
coordinates are \(z-\sum_{j=1}^m x_j,x_1,\ldots,x_m\).
Thus the first displacement in \eqref{rf:eq-ring-normal-form} has
coefficient \(z-2x_1+\alpha_0\sum_{j=2}^m x_j\).
The first \emph{output} coordinate is \(z-x_1+\alpha_0\sum_{j=2}^m x_j\).
This distinction supplies the second copy of \(-x_1\) in the
displacement on scan~24, in agreement with the hyperplane on~25.
The overwritten prefix on~24 remains uncertain. In the tails
for the \(i\)th operator and its hyperplane on~19, the last available
index is \(n+1\). On~26 the range of the last case includes \(j=i+2\),
as in the separate calculation immediately above it.

Put \(z=1\) and \(Y=x_3+\cdots+x_m\). The first two coordinates
of \(s_0s_1\) are
\[
 1+\alpha_0x_1-x_2+(1+\alpha_1+2\alpha_0+\alpha_0\alpha_1)Y,
 \qquad x_1+(1+\alpha_1)Y ,
\]
where the \(Y\)-terms are omitted when \(m=2\).
Indeed \(s_1\) sends the first two coordinates to
\(x_2-(1+\alpha_1)Y,x_1+(1+\alpha_1)Y\) and fixes the tail.
On the first affine plane this gives precisely
\eqref{rf:eq-period-rotation}. Hence the coefficient
\(\lambda_{01}-1=\alpha_0\) of scan~16 is the trace on its
directions. By the same calculation in the shifted frame one
gets \(\alpha_i\) on each adjacent plane. For the cubic on the
full module and its extension beyond involutions see
Theorem~\ref{op:thm-cubic}.

\subsection{When does the fixed hyperplane survive over the base?}
\label{rf:sec-triangular-mirrors}

Suppose we know the effect of every flag change on the vertices.
How can we tell whether Proposition~\ref{rf:prop-ring-pinned}
applies? Over a field the familiar test for a nonidentity operator
of finite order is that its fixed space be a hyperplane. Writing
the displacement as a linear form times a root vector then
distinguishes the semisimple case from a transvection according as
the root lies outside or inside the hyperplane
\citep[\S3, pp.~957--958]{IVHartmannShepler}.
For an affine action we have to say in which space we make the
test, and over a ring on which base.

Grothendieck approaches this question from opposite ends.
In cote~70, scans~10--20, the generators are involutions and
he looks for their fixed hyperplanes. On scans~30--37 he imposes
the hyperplane condition first and asks about orders
\citep{GrothCote70}. The cover on scan~29 describes the text on
\(n\)-quasi-polyhedra as an old draft. The date 10 December 1977
on the reused leaflet, scan~27, refers to the event announced
there. It supplies no date for the calculation.
For the two readings compare \citet[K70-01--03]{IVK70Reading}
and \citet[7007--7008, 7023--7026, 7034--7035, 7052, 7056]{IVCote70Dossier}.
We use the split displacement of \citet[opening subsection]{IVProReflections}.

\paragraph{One column determines the rest.}\label{rf:par-mirror-columns}
Keep the frame \(e_0,\ldots,e_m\) with \(m=n+1\), now as given
data. Write \(v_j=e_j-e_0\) for \(1\leq j\leq m\), so that
a vector of the envelope has the form \(ze_0+\sum x_jv_j\).
On scans~10--14 the points are called \(s_j\), the vectors \(e_j\).
The involution \(\sigma_i\) fixes all earlier points, exchanges
\(e_i,e_{i+1}\) and preserves the flag except at rank \(i\).
The generators commute at distance at least two.

For \(i<n\) expand \(\sigma_i e_{i+2}\) in the span through
\(e_{i+2}\). In fact
\begin{equation}\label{rf:eq-mirror-columns}
 \sigma_i e_j=e_0+\sum_{h=1}^{i+1}b_{ih}v_h+t_i v_j
             =c_i+t_i e_j,\qquad i+2\leq j\leq m .
\end{equation}
Indeed, \(\sigma_{j-1}\cdots\sigma_{i+2}\) takes \(e_{i+2}\)
to \(e_j\), fixes the preceding points and commutes with
\(\sigma_i\). This gives the order of the factors in the
uncertain product on scan~11. The coefficients in a column
are separate coordinates, even where an index repeats on scan~10.
The \(i\)th row contributes \(i+2\) entries, the last generator
none. Thus \(n(n+3)/2\) counts the available entries before the
remaining equations are imposed.

Put \(\Sigma_i=\sum_{j=i+2}^m x_j\).
For \(i=0\) the first coordinate becomes
\(z-x_1+\alpha_0\Sigma_0\), with \(\alpha_0=b_{01}-1\).
For \(i\geq1\) interchange \(x_i,x_{i+1}\) and add
\(b_{ih}\Sigma_i\) to each resulting coordinate \(h\leq i+1\).
In both cases multiply every later coordinate by \(t_i\).
Applying the formulas twice gives precisely
\begin{equation}\label{rf:eq-mirror-square}
 \begin{aligned}
 &t_i^2=1 &&(0\leq i<n),\\
 &(t_0-1)\alpha_0=0 &&(n>0),\\
 &(1+t_i)b_{ih}=0 &&(1\leq h<i<n),\\
 &b_{i,i+1}=-t_i b_{ii} &&(1\leq i<n).
 \end{aligned}
\end{equation}
The other equation of the exchanged pair follows by multiplying
the last by \(t_i\). This answers the question on scan~13.
Testing the square at \(e_{i+2}\) suffices for the entire tail,
including \(e_{n+1}\). At \(i=n\) there is no tail.

Conversely, to build a chain from the columns one must still
check distant commutation. For \(i+2\leq k<n\) the exact test is
\begin{equation}\label{rf:eq-mirror-far}
             (\sigma_i-t_i I)c_k=(1-t_k)c_i .
\end{equation}
Indeed \(\sigma_k c_i=c_i\). The two composites agree on the
vertices through \(e_{k+1}\), since \(\sigma_k\) exchanges
\(e_k,e_{k+1}\) there. On a later vertex the common term
\(t_it_k e_j\) cancels, leaving the displayed equality.
For \(k=n\) the exchange exhausts the test.

\begin{proposition}[The equations for a fixed hyperplane]
\label{rf:prop-mirror-ideal}
For these involutions over a commutative ring \(R\) set
\[
  J=(\,t_i-1\ (0\leq i<n),\quad b_{ih}\ (1\leq h<i<n)\,).
\]
After a change of base \(R\to S\), the fixed schemes of all
the generators on the vector envelope are relative linear
hyperplanes if and only if \(JS=0\). Then the formulas are
\eqref{rf:eq-ring-normal-form} with \(1+\alpha_i=b_{i,i+1}\)
for \(i<n\). On the affine chart \(z=1\) the fixed schemes
are all relative affine hyperplanes if and only if, in addition,
\((2,\alpha_0)S=S\), with \(\alpha_0\) omitted for \(n=0\).

If the envelope test holds on every geometric fiber, \(J\)
is nilpotent and \(2J\subseteq J^2\). In particular some power
of \(2\) kills \(J\).
\end{proposition}

\begin{proof}\label{rf:prop-mirror-ideal:proof}
Use coordinates after base change. A relative hyperplane has
locally an equation with unimodular linear part. If it is contained
in another such hyperplane they coincide. Indeed in coordinates
making the first equation a coordinate, any affine linear equation
vanishing on it is a scalar multiple of that coordinate, and the
second unimodularity makes the scalar a unit.

For \(1\leq i<n\) the fixed scheme lies in
\(x_i-x_{i+1}=b_{ii}\Sigma_i\), on either space. Eliminate
\(x_i\). The remaining equations must vanish identically in a
polynomial ring in the other coordinates. They are
\[
 b_{ih}\Sigma_i=0\ (1\leq h<i),\qquad
 (b_{ii}+b_{i,i+1})\Sigma_i=0,\qquad
 (t_i-1)x_j=0\ (j\geq i+2).
\]
Thus \(t_i=1\) and every earlier coefficient vanishes.
The middle equation then follows from \eqref{rf:eq-mirror-square}.
Conversely these conditions leave precisely the first equation.
The last swap already has this property. On scan~20 the final
subscript in the list of conditions has two readings,
\(i+1\) and \(i+2\). The coefficient forced to be one is
\(\lambda_{i,i+2}=t_i\). The preceding coefficient
\(\lambda_{i,i+1}\) remains free, as on scan~18.

For \(i=0\) eliminate \(z\) from
\(2x_1-\alpha_0\Sigma_0=z\). This leaves \(t_0=1\) if there is
a tail. In the affine chart the right side is \(1\), so existence
of a relative hyperplane forces \((2,\alpha_0)\) to be the unit
ideal by reduction at every maximal ideal. Where \(2\) is a unit
eliminate \(x_1\) to obtain the same tail condition. Where
\(\alpha_0\) is a unit use \eqref{rf:eq-mirror-square} directly.
Conversely these open sets give affine hyperplanes once the tail
is fixed. For \(n=0\) just use \(2x_1=z\).

Finally the fiber condition puts every generator of \(J\) in
the nilradical. There are finitely many, so \(J\) is nilpotent.
Writing \(\nu_i=t_i-1\) as on scans~19--20 gives
\[
   2\nu_i=-\nu_i^2,\qquad 2b_{ih}=-\nu_i b_{ih}\quad(1\leq h<i).
\]
Hence \(2^rJ\subseteq J^{r+1}\) for all \(r\geq0\).
\end{proof}

\paragraph{What the determinant misses.}\label{rf:par-mirror-fiber}
On directions the determinant is \(-t_i^{\,n-i}\) for \(i<n\).
Take \(n=3\) and let \(\sigma_1\) exchange \(x_1,x_2\) and
negate \(x_3,x_4\). Take the other generators to be the ordinary
swaps of consecutive frame points. They satisfy distant
commutation. Over \(\mathbb Q\) the determinant of \(\sigma_1\)
is \(-1\) but its fixed space has codimension three.
Over \(\mathbb Z/4\) the reduction to any geometric point
has the hyperplane \(x_1=x_2\). Over the ring one must still
impose \(2x_3=2x_4=0\). For example \(e_3\) lies on the proposed
hyperplane and moves. Here \(J=(2)\).
In contrast, an involution with \(J=0\) can lose the entire
affine fixed locus. Over a field of characteristic two,
\(\alpha_0=0\) makes the first operator a translation and
its fixed hyperplane in the envelope is \(z=0\).

\subsection{The same generators without the order-two condition}
\label{rf:sec-quasi-mirrors}

In the second calculation retain the rule
\(\sigma_i e_i=e_{i+1}\) and allow a new value at \(e_{i+1}\).
We still have earlier fixed points, flag preservation at the other
ranks and distant commutation. The transport in
\eqref{rf:eq-mirror-columns} still works. Require a relative fixed
hyperplane on the envelope. What do the \(2n+1\) parameters on
scan~34 measure?

\paragraph{Elimination.}\label{rf:par-mirror-elimination}
Use the letters of formulas (12)--(20) on scans~32--33
\citep{GrothCote70}. The first nonprescribed column has coefficients
\(u_{ih}\) in directions \(v_h\) up to \(h=i+1\), measured from
\(e_0\). Denote the former \(b_{ih},t_i\) by \(v_{ih},v_{i,i+2}\).
For \(i\geq1\) the \(i\)th fixed equation reads
\[
               x_i=u_{ii}x_{i+1}+v_{ii}\Sigma_i .
\]
After this substitution the earlier equations
\(u_{ih}x_{i+1}+v_{ih}\Sigma_i=0\) force both coefficients
to vanish, by independence of \(x_{i+1}\) and the tail. The
next equation gives \(u_{ii}+u_{i,i+1}=1\) and
\(v_{ii}+v_{i,i+1}=0\). The others give \(v_{i,i+2}=1\).
At \(i=n\) omit all \(v\)-coefficients. At \(i=0\) the first
equation eliminates \(z\) and leaves \(v_{02}=1\) when \(n>0\).
Here the sum in (14) is \(x_2+\cdots+x_m=\Sigma_0\), as in
(13) and (15).

Write \(\lambda_0=u_{01},\ \mu_0=v_{01}\) and
\(\lambda_i=u_{ii},\ \mu_i=v_{ii}\) for \(i\geq1\), always
omitting \(\mu_n\). The only changed coordinates are
\begin{equation}\label{rf:eq-mirror-quasi}
 \begin{aligned}
 \sigma_0:\quad x'_1&=z+(\lambda_0-1)x_1+(\mu_0-1)\Sigma_0,\\
 \sigma_i:\quad x'_i&=\lambda_i x_{i+1}+\mu_i\Sigma_i,\\
 x'_{i+1}&=x_i+(1-\lambda_i)x_{i+1}-\mu_i\Sigma_i
                          &&(1\leq i\leq n).
 \end{aligned}
\end{equation}
These formulas also suffice. Each displacement is a multiple of
\(a_i=e_{i+1}-e_i\), and its coefficient is one at \(e_i\).
Distant operators commute because the later pair changes by
opposite amounts and occurs in the earlier formula only through
its sum.

\paragraph{Which sign gives the trace?}\label{rf:par-mirror-sign}
Set \(\sigma_i=I+a_i\phi_i\). In the difference basis of
Theorem~\ref{pin:thm-rigid-model} the diagonal unit is called
\(\lambda_i\). Denote it here by \(\eta_i\) to avoid confusion
with the sheet. Evaluating \(1+\phi_i(a_i)\) and
\(\beta_i=\phi_i(a_{i+1})\) gives
\begin{equation}\label{rf:eq-mirror-dictionary}
 \begin{array}{c|cc}
     & \eta_i & \beta_i\quad(i<n)\\ \hline
   i=0 & \lambda_0-1 & \mu_0-\eta_0\\
   i>0 & -\lambda_i & -\mu_i-\eta_i
 \end{array}
\end{equation}
Indeed \(\phi_i(e_{i+1})=\eta_i\), whereas its value at a
later point is \(\mu_0\) for the first operator and
\(-\mu_i\) for the others. This recovers
\eqref{pin:eq-frame-comparison} and, conversely, determines
every coefficient in \eqref{rf:eq-mirror-quasi}. Compare
\citep[Theorems~66.3 and 68.4--68.5, pp.~340--341, 348]{Hua2026}.
In the difference basis used there the parameter called \(\mu_i\) is
\(\eta_i-1\).

The trace of \(\sigma_i\sigma_{i+1}\) on the two directions
is therefore \(\eta_{i+1}+\mu_0\) if \(i=0\) and
\(\eta_{i+1}-\mu_i\) otherwise, by \eqref{op:eq-coeff}.
For involutions \(\eta_i=-1\) throughout. The trace convention
of \eqref{rf:eq-ring-normal-form} then gives
\[
      \mu_0=1+\alpha_0,\qquad
      \mu_i=-(1+\alpha_i)\quad(1\leq i<n).
\]
On scan~37 the symbol \(1+\alpha_i\) for \(i>0\) instead
occurs in the \emph{first} output of the pair. Thus for an
involution its \(\alpha_i\) becomes \(-2-\alpha_i\) in the
trace convention of scans~18--20. For instance a tail
coefficient \(+1\) in that first output gives trace \(-2\)
when the next operator is also involutory.

\paragraph{Squaring and taking powers.}\label{rf:par-mirror-order}
For \(i>0\), suppress subscripts on \(\lambda,\mu\).
Before specializing, the two outputs of the square are
\[
 \begin{aligned}
 X_i&=\lambda x_i+\lambda(1-\lambda)x_{i+1}
                             +(1-\lambda)\mu\Sigma_i,\\
 X_{i+1}&=(1-\lambda)x_i+(1-\lambda+\lambda^2)x_{i+1}
                             -(1-\lambda)\mu\Sigma_i.
 \end{aligned}
\]
The two tail terms in the unsimplified first row on scan~34
combine to the term displayed here. The second row follows by
preservation of the sum, with its middle coefficient also given
on scan~36. These terms leave the tests (21)--(22) unchanged.
Indeed for all \(i\), including zero, the square differs from
\(I\) by \((1+\eta_i)a_i\phi_i\). Evaluating at \(e_i\) gives
the test \(\lambda_0=0\) for \(i=0\) and \(\lambda_i=1\) for \(i>0\).
There remain \(n\) free coefficients before adjacent relations.

The line \(Ra_i\) in the direction module is a direct summand.
The action on it is multiplication by \(\eta_i\), and the action
on the quotient is the identity. Thus the operator is invertible
exactly when \(\eta_i\) is a unit. The characteristic
polynomial on directions is
\((T-1)^n(T-\eta_i)\), with another factor \(T-1\) on the
envelope. The multiplicity \(n-1\) on scan~37 would account
for only \(n\) dimensions in total when \(\eta_i\ne1\).
At \(\eta_i=1\) the displacement can vanish on directions
for \(i=0\), but never on the envelope.

Since \(\sigma_i a_i=\eta_i a_i\), summation gives
\[
 \sigma_i^\ell-I=(1+\eta_i+\cdots+\eta_i^{\ell-1})a_i\phi_i .
\]
The sum must vanish for a return, again by evaluation at \(e_i\).
For a general affine map \(x\mapsto Ax+b\), iteration gives
\(A^\ell x+(I+A+\cdots+A^{\ell-1})b\), by induction.
The second term must vanish even when \(A^\ell=I\).
For the first generator it measures the motion of the origin.
Thus the powers on scan~35 all use \(\eta_0\) for the first
operator. On the affine chart its first coordinate after
\(\ell\) steps is
\[
 \eta_0^\ell x_1+
      (1+\eta_0+\cdots+\eta_0^{\ell-1})(1+(\mu_0-1)\Sigma_0).
\]
Over a field, for \(\eta_i\ne1\) the order is that of \(\eta_i\).
At \(\eta_i=1\) the nonzero displacement on the envelope has
square zero, so the order is the characteristic in positive
characteristic and infinite in characteristic zero. In particular
when \(\eta_0=1\) the identity case contemplated on
scan~36 can occur only on directions, for the first operator with \(\mu_0=1\)
(or no tail). The origin always moves to \(e_1\).
For \(i=1\) the exceptional value there is \(-\lambda_1=1\),
called \(\eta_1\) after the change of notation from \(\delta\).

Over \(\mathbb Z/8\) take \(x\mapsto1+3x\).
Here \(3\) has order two, but the square translates by \(4\)
and the affine order is four. Theorem~\ref{thm:rank-one-powers}
gives the test when the displacement itself has an annihilator.
For the questions on scans~35--37 compare
\citet[7034--7042 and 7120--7121]{IVCote70Dossier}.

\subsection{Which involutions give the triangular face?}\label{rf:sec-ico-branch}
The calculation in cote~70
\citep[scans~65--68 and~83--86]{GrothCote70} begins one step
before the normal form. It illustrates how a relation on a
face can force a coefficient in the ambient space.
Put the four successive vertices at \(0,e_1,e_2,e_3\) in
affine three-space. In this subsection write \(\sigma_i\)
for the three generators. The third, \(\sigma_2\), exchanges
\(y,z\). The first interchanges \(0,e_1\) and sends \(e_2\)
to \((\lambda,\mu,0)\). Commutation with \(\sigma_2\) determines
the image of \(e_3\). The middle generator fixes the origin
and interchanges \(e_1,e_2\). Thus the preliminary forms are
\[
 \sigma_0(x,y,z)=(1-x+(\lambda-1)(y+z),\mu y,\mu z),
 \qquad
 \sigma_1(x,y,z)=(y+\xi z,x+\eta z,(1+\zeta)z).
\]
Their squares are the identity precisely when, respectively,
\begin{equation}\label{rf:eq-preliminary}
\begin{aligned}
 &\mu^2=1,\quad(\lambda-1)(\mu-1)=0,\\
 &\zeta(2+\zeta)=0,\quad
      \xi+\eta+\xi\zeta=\xi+\eta+\eta\zeta=0 .
\end{aligned}
\end{equation}
These are \eqref{rf:eq-mirror-square} with
\(t_0=\mu,\ t_1=1+\zeta\). For the second square apply the
matrix to its last column
\citep[7076 and 7130]{IVCote70Dossier}. Scan~65 has both \(1+\zeta\) and \(1-\zeta\) in the
image of \(e_3\). Applying the matrix on scan~66 to the latter
tuple gives the displayed \(1-\zeta^2\). Its actual last
column gives \((1+\zeta)^2\). For instance, over \(\mathbb Z\)
with \(\xi=\eta=0\) the choice \(\zeta=-2\) is involutory.
The determinant is \(-(1+\zeta)\). Of the readings \(1,-1\)
of the determinant condition, \(-1\) is equivalent to
\(\zeta=0\).

The fixed scheme of \(\sigma_1\) lies in \(x=y+\xi z\).
In that plane the remaining equations are
\((\xi+\eta)z=\zeta z=0\). Thus it is a relative affine plane
precisely when \(\xi=-\eta,\ \zeta=0\). For \(\sigma_0\)
the equations are
\[
 2x-(\lambda-1)(y+z)=1,\qquad
                 (\mu-1)y=(\mu-1)z=0.
\]
A relative affine plane requires \((2,\lambda-1)=R\),
since otherwise some fiber is empty. Where \(\lambda-1\)
is a unit the first line of \eqref{rf:eq-preliminary} forces
\(\mu=1\). Where two is a unit we can eliminate \(x\), so
the plane condition again forces \(\mu=1\). Here we have
used that two relative affine hyperplanes, one contained
in the other, coincide. In coordinates in which the larger
is \(x=0\), its equation must vanish on the smaller. Locally
a coordinate equation for the latter then divides \(x\),
hence differs by a unit. Conversely the stated conditions
suffice for a plane. On scan~67 the choices \(\mu=1\),
\(\zeta=0\), with \(\lambda=1+\beta,\ \eta=1+\alpha\),
give \eqref{rf:eq-poly-universal}. These formulas still
make sense when the first affine fixed scheme is empty.

\paragraph{The relation of order three.}\label{rf:par-ico-branch}
For a triangle the first generator fixes \(e_2\), so
\(\lambda=0,\ \mu=1\). On scan~83 the letters change.
Write the last column of \(\sigma_1\) as \((l,m,\nu)\),
the \((\lambda,\mu,\nu)\) of that scan. Its square gives
\(\nu^2=1,\ m=-\nu l\). Put \(u=\sigma_0\sigma_1\).
Grothendieck proposes using \(u^3=1\) in the margin of
scan~84 and returns to it on scan~109. On directions
\(\det u=\nu\). Hence \(\nu^3=1\), so \(\nu=1\) even
over a nonreduced base. This disposes of the extra case
considered in the cancelled passage on scan~109
\citep[cote~70, scans~84, 108--109]{GrothCote70}.

Put \(l=-(1+\alpha)\). The two further points of scans~83--86
are
\[
    s'_3=\sigma_1 e_3=(l,-l,1),\qquad
    s''_3=u e_3=(0,-l,1).
\]
Thus the displacement of \(s'_3\) from \(e_3\) is
\(l(e_1-e_2)\), with the sign of (2) on scan~84.
The plane through \(e_1,e_2,e_3\) has coordinate sum one,
as on scan~86. The cancelled zero on scan~109 would
give its direction plane. Direct substitution gives
\[
     0\longmapsto e_1\longmapsto e_2\longmapsto0,\qquad
     e_3\longmapsto s''_3\longmapsto s'_3\longmapsto e_3
     \quad\text{under }u.
\]
In particular the first return in (4) on scan~85 is to
\(s_0\), and \(u^3=1\) on the frame for every \(\alpha\).
The second chain can have repeated points. The remaining
condition \((\sigma_1\sigma_2)^5=1\) is equivalent to
\(\alpha^2+\alpha-1=0\) by
\citep[Theorem~66.3, pp.~340--341]{Hua2026}, or the
order calculation of Proposition~\ref{rf:prop-ring-pinned}.
Here five is prime and the product moves \(e_1\) to \(e_2\).
This gives the exponent in (9) on scan~86 and on scan~109,
also when reading the uncertain exponent on scan~108.
For the distant relation in (10) on scan~86 we use
\(\sigma_0\sigma_2=\sigma_2\sigma_0\) as on scans~84
and~108. The variant with \(\sigma_2\sigma_1\) on the right
already separates the two sides at the origin. Taking the
initial plane through \(0,e_1,e_3\) there instead of
\(0,e_1,e_2\) replaces it by its \(\sigma_2\)-neighbor,
so it gives the same orbit.

\subsection{Changing the origin in an icosahedral action}\label{rf:sec-ico-lifts}
Suppose only the action on directions is given. Which lifts
to affine space admit an initial vertex fixed by the last two
generators? This is the question behind the cocycle calculation
on cote~70 \citep[scan~81]{GrothCote70}. It matters here that
a choice of origin can absorb some translation terms.

Let \(G\) have the Coxeter presentation of type \(H_3\) on
involutions \(\sigma_0,\sigma_1,\sigma_2\), with pair orders
\(3,5,2\) for the pairs \(01,12,02\). Write \(A,B,C\) for
their linear actions on a module \(M\). A lift with the same
linear part has the form
\[
           x\longmapsto gx+c(g),\qquad c(gg')=c(g)+gc(g').
\]
Translation conjugacy changes \(c\) by a coboundary
\(d_v(g)=v-gv\). This follows by composing the affine maps.
We use \(H^1(G,M)\) for the resulting quotient of cocycles.
Compare \citet[Definition~1.2.5 and Lemma~1.2.6(b),
p.~8]{SharifiGroupCohomology} for modules and
\citet[\S2.d, (2.iv)--(2.v), p.~71]{BaderFurmanGelanderMonod2007}
for the same change of origin on real affine spaces.

An initial vertex at the origin means that the three
translations are \(e,0,0\). They give a cocycle precisely when
\begin{equation}\label{rf:eq-ico-cocycle}
       Ae=-e,\qquad Ce=e,\qquad (1+AB+(AB)^2)e=0 .
\end{equation}
Indeed, the square of the first affine map gives the first
condition. Its commutation with the third gives the second,
and the cube of the first product gives the third. All other
relators have zero translation automatically. Thus the
assignment descends from the free group. In the language of
\citet[Lemma~3.8 and proof of Corollary~3.9, p.~19,
Theorem~3.11, p.~20]{WebbCohomology}, the lifts give a
splitting into \(M\rtimes G\), and translations conjugate
splittings. This proves sufficiency for the presentation on
scan~108. For a further
quotient one must also test its additional relations. The
five-term sum considered on scan~81 is unnecessary for
\(AB\), and the product \(BC\) has zero displacement.

\begin{theorem}\label{rf:thm-ico-cocycle}
Let \(R\) be an \(\mathcal O\)-algebra, \(M=R^3\), and take
the linear parts of the icosahedral row of
\eqref{rf:eq-poly-universal}. Put \(R[2]=\{b\in R:2b=0\}\)
and \(h=(t',1-t',1-t')\). There is an isomorphism
\[
                H^1(G,M)\simeq R/2R\oplus R[2].
\]
The class \((\bar a,b)\) is represented by the three translations
\[
                     a e_1+bh,\qquad bh,\qquad bh .
\]
An initial point fixed by \(\sigma_1,\sigma_2\) exists precisely
when \(b=0\). In the displayed representative with \(b=0\),
choosing the origin as initial point gives the vertices
\(0,a e_1,a e_2,a e_3\). This choice gives a frame precisely
when \(a\) is a unit. For a different initial point on
\(D_0\) the coefficient can change by a multiple of \(2\),
as in \eqref{rf:eq-ico-three-lines} and the calculation
following it with constant term \(a\) in place of \(1\).
\end{theorem}

\begin{proof}\label{rf:proof-ico-cocycle}
The linear maps are
\[
 A(x,y,z)=(-x-y-z,y,z),\quad
 B(x,y,z)=(y+t'z,x-t'z,z),\quad C(x,y,z)=(x,z,y).
\]
First solve \eqref{rf:eq-ico-cocycle}. The last two coordinates
of \(e\) coincide, say with value \(r\), and \(2r=0\).
The third coordinate of the cubic sum gives \(3r=0\), so
\(r=0\). Conversely \(AB\) takes \(e_1\) to \(e_2-e_1\),
then to \(-e_2\), giving the required zero sum. This proves
the frame assertion. The extra normalization \(q_I(e)=1\)
on scan~81 amounts to \(a^2=1\), since \(q_I(e_1)=1\)
in Example~\ref{rf:ex-ring-golden-quadrics}.

Now take an arbitrary cocycle. Let \(d\) be the third
coordinate of \(c(\sigma_1)\). It is killed by two, from
the square relation, and unchanged by translations since
\(B\) preserves the third coordinate. Thus
\(b=d/(1-t')\) is defined and lies in \(R[2]\).
The vector \(h\) is fixed by \(B,C\), and \(Ah=h-2e_1\).
Consequently \(bh\) is fixed by all three. Assigning \(bh\)
to each generator gives a cocycle by word parity, since
every relator has even length and \(2bh=0\).

Subtract this cocycle. By the two square relations the values
on \(\sigma_1,\sigma_2\) now have the shapes
\((p,-p,0)\), \((s,r,-r)\), with \(2s=0\).
Subtract \(d_v\) for \(v=(p+r,r,0)\). This leaves \(0,se_1\)
on those generators. Their product now has translation \(se_2\).
Both \(B\) and \(C\) preserve the sum of the three coordinates,
so the fifth power of the product forces \(5s=0\).
Hence \(s=0\). This reduces us to \eqref{rf:eq-ico-cocycle}.
In particular \(b=0\) suffices for a common fixed point
of the last two generators. Necessity follows from the
translation invariance of \(d\).

The remaining changes of origin preserve zero translations
on those two generators. Their vectors are exactly
\(v=(-t,1,1)r\), and
\[
                 v-Av=2(1-t)r e_1 .
\]
As \(1-t=t^2\) is a unit, the ambiguity of \(a\) is exactly
\(2R\). All operations respect addition, proving the asserted
isomorphism.
\end{proof}

\paragraph{Reduction can lose a translation.}\label{rf:par-ico-torsion}
The ordinary model represents \((\overline1,0)\). For
\(R=\mathcal O/(4)\), \(k=\mathcal O/(2)\), the map on
translation classes is
\[
\begin{array}{c@{\qquad}c@{\qquad}c}
 \text{over }R &\longrightarrow&\text{over }k\\
 k\oplus 2R &\longrightarrow& k\oplus k\\
 (\bar a,2c)&\longmapsto&(\bar a,0).
\end{array}
\]
Thus the lift with \(b=2\) has no common fixed point for the
last two generators, although its reduction has one.
Conversely a class with \(b\ne0\) over \(k\) cannot be
obtained by this reduction. For \(b=0\), the choice
\(a=1\) gives the frame and the choice \(a=0\) fixes
the origin. Where two is invertible these two choices
even represent the same class. The choice of initial point
is essential to the frame question.

\subsection{Which incidences survive base change?}\label{rf:sec-surviving-incidence}
\Needspace{5\baselineskip}
\begin{proposition}\label{rf:prop-ring-faithful-open}
Fix a finite abstract regular polytope \(\Phi\), its flag generators and its prescribed automorphism quotient \(G\) of \(W_\tau\). Impose on \eqref{rf:eq-ring-normal-form} the finite matrix relations making the action factor through \(G\), and call the resulting closed subscheme of \(X_\tau\) \(Z_\Phi\). For a face \(A=gF_i\) let \(M_A\) be the matrix with columns \(ge_0,\ldots,ge_i\), and set \(r_A=i+1\). For \(A\not\le B\) with \(r_A\le r_B\), let \(J_{A,B}\) be the ideal of \((r_B+1)\)-minors of \([M_B\ M_A]\). The locus of faithful face incidence on every geometric fiber is precisely the open subscheme
\[
 U_\Phi=\bigcap_{\substack{A\not\le B\\r_A\le r_B}}
              \bigl(Z_\Phi\setminus V(J_{A,B})\bigr).
\]
It is of finite presentation over \(\Z\). For an infinite face poset the same formula specifies an intersection of open subfunctors, which need not be of finite type.
\end{proposition}
\begin{proof}\label{rf:prop-ring-faithful-open:proof}
The standard face stabilizer preserves its coordinate submodule. Factoring through \(G\) therefore makes its translate independent of the chosen word representing the face. Each \(M_A\) is the image of a coordinate direct summand under an invertible matrix and has constant rank \(r_A\). Prescribed containment holds because each comparable pair belongs to a flag. On a field, an additional containment is exactly the condition \(\operatorname{rank}[M_B\ M_A]=r_B\), namely the simultaneous vanishing of the indicated minors. Larger-rank subspaces cannot lie in smaller-rank ones, and the equal-rank tests include unwanted equalities. This proves the formula on all geometric fibers. Finiteness of \(G\) allows finitely many matrix relations, for example those from its multiplication table, and finiteness of the face poset gives finitely many ideals. Each is finitely generated. Standard affine localization and finite unions of standard opens give finite presentation; these are the usual scheme constructions \citep[Tags~01HS and 01I3]{Stacks}. No finite reduction is asserted for infinitely many face comparisons.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{rf:prop-ring-infinite-notfinite}
The pinned faithful realization functor for the infinite polygon is not represented by a scheme of finite type over \(\Z\). More generally a faithful finite-rank geometric realization of an infinite regular face poset, with every flag generator extending to a projective transformation in a fixed finite dimension, has no object over any \(\overline{\F}_p\).
\end{proposition}
\begin{proof}\label{rf:prop-ring-infinite-notfinite:proof}
Over \(\C\), for \(t\in\mathbb G_m\setminus\{1,-1\}\) consider
\[
 v_j=(t^j,t^{-j}),\qquad
 r(x,y)=(y,x),\qquad s(x,y)=(ty,t^{-1}x).
\]
The vertices lie on \(xy=1\), and the two involutions generate its dihedral action. The vertices are distinct exactly when \(t\) is not a root of unity. A line meets this conic in at most two points, so three successive vertices form a frame and the consecutive-edge construction has exactly the infinite-polygon incidences in that case. Normalizing the frame gives the pinned parameter \(\alpha=t+t^{-1}\). Thus the inverse image of the faithful functor in this parameter curve has exactly the non-roots of unity as its complex points.

If it were represented by a finite-type scheme, its natural parameter morphism and its base change to this curve would be of finite type. Chevalley's theorem \citep[Tag~054K]{Stacks} would make its image constructible. A constructible subset of an irreducible algebraic curve over \(\C\) is finite or cofinite, whereas the roots of unity and their complement are both infinite. This is impossible.

For the second assertion, choose extensions of the finitely many flag generators over \(\overline{\F}_p\). All their matrix coefficients belong to one finite field. The generated projective matrix group is therefore finite. Its permutation action on the faithfully realized face poset would contain the flag changes, which are transitive on its infinitely many flags. A finite group cannot act transitively on an infinite set. This proves the obstruction independently of a pinning or of a rank-one reflection condition.
\end{proof}

\Needspace{5\baselineskip}
\begin{remark}[The two forgetful functors]\label{rf:rem-ring-moduli-groupoid}
Forgetting only the flag while retaining the ordered projective action is treated in Proposition~\ref{std:prop-twist}. The functor forgetting a specified flag and its ordered generators sends a pinned object to its underlying configuration. A pinned automorphism fixes the recursively constructed frame and is the identity by Proposition~\ref{rf:prop-ring-pinned}. On the unpinned tetrahedral object, every permutation of the four frame vertices extends uniquely affinely, so its automorphism group is \(\mathfrak S_4\), as verified in Example~\ref{rf:ex-poly-tetrahedron}. The further functor taking an object to its isomorphism class sends all twenty-four automorphisms to the identity of one set element. Its map on that automorphism group has kernel \(\mathfrak S_4\). These explicit forgetful maps specify the information retained by the pinned parameter scheme and by the set of unpinned classes in Grothendieck's moduli questions \citep[cote~72, scans~12--13; cote~78, scans~47--49]{GrothCote72,GrothCote78}.
\end{remark}

\section{Projective symmetries of the cross-polytope}
\label{rf:sec-cocube}

In the octahedron, does symmetry force the three lines joining
opposite vertices to pass through one point? Grothendieck gives
an affine construction in which they do. On the next two sheets
he asks for projective realizations of a regular face order in
which every combinatorial symmetry is induced geometrically
\citep[scans~121--123]{GrothCote70}. For the octahedron these
conditions force concurrence over every field. Over
\(\mathbb Z/4\) there is a second possibility. We shall detect it
by evaluating two facet equations at two vertices. This answers
a case of the moduli question on scan~119 and distinguishes
the face conditions from two possible additions, preservation
of the full vertex matroid and preservation of an affine chart.

\subsection{The two affine spaces of a paired set}
\label{rf:sec-cocube-affine}

Let \(B\) consist of \(n\geq1\) pairs, written \(b,\bar b\),
with set of pairs \(I\). A partial section chooses at most one
member of each pair. The proper faces of the cross-polytope are
the partial sections ordered by inclusion, including the empty
face. Adjoin a top of dimension \(n\). The dual order is that
of a cube. The automorphisms are exactly the permutations
preserving the pairing. Indeed the vertices are the atoms and
two distinct vertices are paired precisely when they have no
proper common upper bound. Each remaining face is determined by
its vertices.

Here is the integral construction in both diagrams of scan~121.
Compare \citet[scan~20]{GrothCote87},
\citet[K70-08]{IVK70Reading}, \citet[7167 and 7208]{IVCote70Dossier}
and the two augmentation calculations of \citet{IVProCocube}.
Over \(R\) take the free module on the symbols \(p_b\) and
identify all the pair sums \(p_b+p_{\bar b}\), calling their
common value \(q\). In the resulting \(V\), define
\(d(p_b)=1\), so \(d(q)=2\). For any section \(b_1,\ldots,b_n\),
\[
 q,x_1,\ldots,x_n\ \text{is a basis},\qquad
 x_i=p_{b_i},\qquad y_i=p_{\bar b_i}=q-x_i .
\]
In fact the pair sums together with the \(x_i\) were a basis
before taking the quotient. Their \(n-1\) differences from
the last sum span a direct summand. In \(\ker d\) a basis is
\(q-2x_n,\ x_i-x_n\ (i<n)\). The two affine spaces are
\begin{equation}\label{rf:eq-cocube-dual}
 C^*=\{v\in V:d(v)=1\},\qquad
 C=\{u\in V^\vee:u(q)=1\}.
\end{equation}
On the right the coordinates \(u(p_b)\) have sum one on
each pair. A partial section specifies the equations
\(u(p_b)=1\) for the chosen labels and hence a cube face.
The disjoint opposite equations in each pair are \(u(x_i)=1\)
and \(u(x_i)=0\). On the left the same section specifies the
affine span of its chosen vertices, a face of the \emph{cocube}
in the language of scan~121. Thus evaluation gives the duality
before there is any choice of center.

A full section and any one further vertex are an affine frame
of \(C^*\), since one can replace \(q\) in the basis by
\(q-x_i\). A partial section extends to a full one avoiding
any specified outside vertex. Its span therefore has exactly
the prescribed marked vertices, even after base change.
Conversely, an affine configuration satisfying the common sum
and frame conditions in clauses (b)--(d) on scan~121 receives
a unique affine isomorphism from this model. Send each \(p_b\)
to the corresponding point in the vector envelope. The pair
relations make this well defined, and it takes a basis to a
basis. The prescribed spans give all the proper faces.
The missing-line test of clause (a) recovers the pairing for
\(n\geq2\). For \(n=1\) the joining line itself is the top.

For \(n=3\) this gives six vertices and eight triangular facets.
Dually, the six cube facets cut out eight marked vertices. In
characteristic two, \(v\mapsto q-v\) on \(C^*\) is translation
by the nonzero vector \(q\). In projective space the common
point \([q]\) of the diagonals then lies at infinity.
In general the restriction of evaluation to the translation
modules in \eqref{rf:eq-cocube-dual} has determinant \(\pm2\).
Indeed the basis of \(\ker d\) above pairs against the
coordinates dual to the \(x_j\), giving one row \(-2x_n\)
and the remaining rows \(x_i-x_n\) in those coordinates.

\paragraph{Counting along a flag.}\label{rf:par-cocube-counts}
A full flag specifies one choice in each pair and an order
of the pairs. The signed permutations act simply transitively
on the \(2^n n!\) flags. In the unfinished calculation on
scan~124 the indices deserve some care
\citep[7174, 7225 and 7228]{IVCote70Dossier}. Here is one
interpretation of the incidence equation that can be tested
without assigning a meaning to the unfinished symbols.

Write \(f_i\) for the number of \(i\)-faces. Below the top,
an \(i\)-face is a choice of \(i+1\) pairs and a sign in each.
It covers \(s'_{i-1}\) faces by deleting one choice.
An \((i-1)\)-face has \(s_i\) covers by adjoining a signed
pair. Thus \(f_{-1}=1\) and for \(0\leq i<n\),
\[
 f_i=2^{i+1}\binom n{i+1},\qquad
 s_i=2(n-i),\qquad s'_{i-1}=i+1 .
\]
At the top \(f_n=s_n=1\) and \(s'_{n-1}=2^n\).
Counting incident pairs gives
\(s'_i f_{i+1}=f_i s_{i+1}\), hence
\(f_i/s'_i=f_{i+1}/s_{i+1}\). The common value can vary
with \(i\). For the octahedron the first two ratios, starting
at \(i=0\), are \(3\) and \(4\). Counting flags in both
directions gives
\[
      \prod_{j=0}^{n-1}s_j=2^n n!=\prod_{j=0}^{n-1}s'_j .
\]
Both products need the factor at zero in this convention.
For \(n=3\) starting at one as in the transcription would
give \(8\) and \(24\) respectively. The sheet does not define
the sequences sufficiently to identify its convention uniquely.

\subsection{Which projective realizations have all the symmetries?}
\label{rf:sec-cocube-projective}

Fix the labels and take a projective bundle of lines in a
rank \(n+1\) vector bundle. Use projective subbundles, with
containments over the base, and require the given order and
dimensions on every geometric fiber. In each interval require
the upper member to be generated by the faces immediately above
the lower member in that interval, and impose the dual condition
as well. The empty face and the ambient space correspond to
the zero and the whole subbundle. Thus the rank assigned to a
face of dimension \(i\) is \(i+1\).
We require a lift of every signed permutation by a linear
projectivity over the base. This last requirement is stronger
than testing for lifts over fields. See the provisional program
and the insertion on scans~122--123, with the readings of
\citet[7172--7173, 7213--7214 and 7223--7224]{IVCote70Dossier}.
Leave aside for now the bracketed origin and hyperplane.

\begin{theorem}[Projectively symmetric cross-polytopes]
\label{rf:thm-cocube}
Let \(n\geq2\). Up to projectivities respecting the labels,
these configurations have the following parameters, functorially
over commutative rings \(R\).
\begin{enumerate}
\item For \(n=2\) and \(n\geq4\) there is just the projectivization
of the paired model.
\item For \(n=3\) they correspond bijectively to
\[
              u\in R,\qquad 2u=u^2=0 .
\]
The paired model is \(u=0\). This is also the condition for
the existence of an invariant hyperplane avoiding the vertices
in every fiber.
\end{enumerate}
In all cases each signed permutation lifts uniquely. Dualizing
gives the same classification for projective cubes with the
corresponding labels on the facets.
\end{theorem}

\paragraph{The four entries to compare.}\label{rf:par-cocube-slack}
In the real convex problem the slack matrix evaluates facet
inequalities on the vertices. Homogenization realizes the same
matrix as the pairing of rays and facet forms. The map given by
all the forms identifies the pointed cone with the cone on the
rows \citep[equation~(8) and Theorem~14, p.~7]{IVGGKSlack}.
This explains why scaling rows and columns by positive factors
gives the projective comparison
\citep[Lemma~1.4 and Corollary~1.5, p.~5]{IVGPRTSlack}.
For fixed labels see \citet[Lemma~2.3 and Corollary~3.4,
pp.~5, 9]{IVGMTWSlack}. We keep the pairing, replacing positive
scalings by local units. We will recover the configuration
directly from its entries.

Let \(F\) have vertices \(x_1,\ldots,x_n\), and obtain \(F_i\)
by switching \(x_i\) to \(y_i\). Here and below a vertex letter
also denotes a local generator of its line. For a facet \(D\)
let \(S_{vD}\) be the value at \(v\) of a local defining form
of \(D\). It is zero at incident pairs and a unit otherwise.
For different \(i,j,k\) take
\begin{equation}\label{rf:eq-cocube-ratio}
       \frac{S_{y_jF_i} S_{y_kF}}{S_{y_jF} S_{y_kF_i}} .
\end{equation}
All choices of generators cancel. These four entries form
a cycle in the nonincidence graph of
\citet[Definition~3.2 and Lemma~3.3, pp.~4--5]{IVGMTWCycles}.
The two alternating products need not coincide. Their ratio
will measure the extra freedom.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line join=round]
\coordinate (xa) at (0,1.66);
\coordinate (ya) at (0,-1.66);
\coordinate (xb) at (-1.55,-.39);
\coordinate (xc) at (1.55,-.39);
\coordinate (yb) at (1.55,.39);
\coordinate (yc) at (-1.55,.39);
\fill[blue!12] (xa)--(xb)--(xc)--cycle;
\fill[orange!20] (ya)--(xb)--(xc)--cycle;
\draw[dashed,gray] (ya)--(yc)--(yb)--cycle;
\draw (xa)--(yc)--(xb)--(ya)--(xc)--(yb)--cycle;
\draw[thick] (xa)--(xb)--(xc)--cycle;
\foreach \p in {xa,xb,xc,ya,yb,yc} \fill (\p) circle(1.45pt);
\node[above] at (xa) {\(x_1\)};
\node[below] at (ya) {\(y_1\)};
\node[left] at (xb) {\(x_2\)};
\node[right] at (xc) {\(x_3\)};
\node[right] at (yb) {\(y_2\)};
\node[left] at (yc) {\(y_3\)};
\node at (0,-.02) {\(F\)};
\node at (0,-.84) {\(F_1\)};
\begin{scope}[xshift=5.32cm]
\draw[thick] (-1.06,1.06) -- node[above] {\(1\)}
 (1.06,1.06) -- node[right] {\(1\)}
 (1.06,-1.06) -- node[below] {\(m_{13}\)}
 (-1.06,-1.06) -- node[left] {\(m_{12}\)} cycle;
\foreach \a/\b in {-1/1,1/1,1/-1,-1/-1}
 \fill (\a*1.06,\b*1.06) circle(1.55pt);
\node[above left] at (-1.06,1.06) {\(y_2\)};
\node[above right] at (1.06,1.06) {\(F\)};
\node[below right] at (1.06,-1.06) {\(y_3\)};
\node[below left] at (-1.06,-1.06) {\(F_1\)};
\end{scope}
\end{tikzpicture}
\caption{Two adjacent facets miss both \(y_2\) and \(y_3\).
The octahedron shows the incidence only. On the right each
edge carries the value of its facet form at its vertex in
\eqref{rf:eq-cocube-normal}. The ratio of alternating products
is \(m_{12}/m_{13}\).}
\label{rf:fig-cocube}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{rf:thm-cocube}]
\label{rf:thm-cocube:proof}
\emph{Coordinates from the faces.}
Work locally. The vertices of any facet span it by the interval
condition from the empty face. There are exactly \(n\), so their
vectors are a basis of that subbundle. Adjoining any vertex
outside gives a basis of the ambient bundle by nonincidence
in every fiber. These assertions also follow over a local ring
by the determinant test.

Conversely, suppose every transversal together with any outside
vertex gives a basis. Take the spans as faces. They have the
required order by extending a partial transversal while avoiding
any specified outside vertex. The interval generation condition
within a proper face follows from its basis. From \(A\) to the top with \(A\) smaller than a facet, the
immediate extensions of \(A\) together contain a transversal
and one additional vertex. Dually, intersect a facet containing
\(A\) with the neighboring facets obtained by switching in turn
each position not in \(A\). Inside the original facet each such
intersection omits just the corresponding basis direction.
Their intersection is exactly the span of \(A\). This verifies
the dual condition up to the top, and within a proper face it
is the coordinate calculation again. All these identities
survive arbitrary base change.

Choose a vector \(w\) completing \(x_1,\ldots,x_n\).
Since \(y_i\) is outside \(F\), normalize its \(w\)-coefficient
to one. Adding to \(w\) the diagonal components of these \(n\)
columns now gives
\begin{equation}\label{rf:eq-cocube-normal}
 y_i=w+\sum_{h=1}^n m_{hi}x_h,\qquad
             m_{ii}=0,\qquad m_{hi}\in R^\times\quad(h\ne i).
\end{equation}
Indeed \(F_i\) has equation \(x_i^\vee=0\) in the new basis
and \(y_j\) is outside it for \(j\ne i\). The form for \(F\)
is \(w^\vee\). Thus \eqref{rf:eq-cocube-ratio} is \(m_{ij}/m_{ik}\).

In this normalization \(w\) spans the intersection of all
\(F_i\), so its only remaining freedom is scaling. This scales
all normalized
\(y_i\) together. The remaining choices scale the \(x_i\)
individually. Consequently the rows of off-diagonal entries up
to unit factors are complete invariants. A projectivity fixing
all labels is scalar in these coordinates, since the nonzero
entries in each row force its diagonal factor to equal the one
at \(w\). This also proves uniqueness after passing to local
linear lifts of a projectivity, as in
\S\ref{sec:npl-projective-lifts}.

\emph{Permuting the pairs.}
For a permutation fixing \(i\), row \(i\) must return up to a
common factor. When \(n\geq4\), a transposition of two other
indices leaves a third off-diagonal unit fixed. The factor
is therefore one. All entries off the diagonal in that row
are equal. For \(n=2\) there is just one. After scaling the rows
we have all ones off the diagonal. This is the paired model,
since \(q=w+\sum x_j\) gives \(y_i=q-x_i\).

For \(n=3\) the transposition fixing \(i\) interchanges the two
units in its row. Their ratio \(r_i\) satisfies \(r_i^2=1\),
so it is independent of their order. Permuting the rows gives
one common \(r\). Normalize the entry in cyclically next
position to one. The matrix is
\begin{equation}\label{rf:eq-octahedral-array}
            M=\begin{pmatrix}0&1&r\\r&0&1\\1&r&0\end{pmatrix}.
\end{equation}
Conversely \(r^2=1\) suffices for the permutations of pairs.
A cycle preserves this array, and a transposition exchanges
the entries in each relabeled row, multiplying it by \(r\).

\emph{Exchanging the two members of one pair.}
There is a further equation. Fix \(k\) and use as basis
\(x_k,y_k,x_j\ (j\ne k)\). Normalize a proposed exchange to
send \(x_k\) to \(y_k\), so it sends \(y_k\) to \(b x_k\)
and \(x_h\) to \(d_h x_h\) for \(h\ne k\). For \(j\ne k\)
expand
\[
 y_j=y_k+m_{kj}x_k+\sum_{h\ne k}(m_{hj}-m_{hk})x_h .
\]
Its image must be \(m_{kj}y_j\) by the \(y_k\)-coefficient.
The \(x_k\)-coefficient gives \(b=m_{kj}^2\), and the
\(x_j\)-coefficient gives \(d_j=m_{kj}\), since \(-m_{jk}\)
is a unit. The other coefficients require exactly
\begin{equation}\label{rf:eq-cocube-flip}
       (m_{kh}-m_{kj})(m_{hj}-m_{hk})=0\qquad (h,j,k\ \text{distinct}).
\end{equation}
For \eqref{rf:eq-octahedral-array} this says \((r-1)^2=0\).
Together with \(r^2=1\) it gives \(u=r-1\) with
\(2u=u^2=0\).

Conversely, given such a \(u\), reduction modulo \((u)\)
gives the paired model. Hence every required basis determinant
is a unit, since \((u)\) is square zero. The maps just computed
with \(b=1,\ d_j=m_{kj}\) give all the exchanges by
\eqref{rf:eq-cocube-flip}. They and the permutations realize
the entire group. Uniqueness forces the relations among the
projectivities. The invariant \(u\) is global by
\eqref{rf:eq-cocube-ratio}. Local labeled isomorphisms to its
displayed model agree on overlaps by uniqueness, proving the
classification without a triviality assumption on the initial
vector bundle.

\emph{The affine chart.}
A preserved hyperplane has a local equation \(\ell\) transformed
to a unit multiple of itself by each exchange. If it misses
every vertex in every fiber then \(\ell(x_h)\) is a unit.
For the exchange at \(k\), comparison at the other two \(x_h\)
forces their two factors \(d_h\) to be equal, hence \(r=1\).
Conversely \(\ker d\) works for the paired model. Finally,
taking annihilators interchanges joins and intersections of
the displayed subbundles, with inverse given by taking the
annihilator again. Projectivities act on the dual by inverse
transpose. This proves the assertion for the cube.
\end{proof}

\subsection{The four vertices that distinguish the models}
\label{rf:sec-cocube-circuits}

The parameter scheme in dimension three is
\(\Spec\mathbb Z[u]/(2u,u^2)\). For a direct test of the
class, use any two opposite pairs. If \(i,j,k\) are the three
indices, then, up to sign,
\begin{equation}\label{rf:eq-cocube-minor}
 \det(x_i,y_i,x_j,y_j)=m_{ki}-m_{kj}=\pm u .
\end{equation}
Expand in the two columns \(x_i,x_j\). The remaining determinant
has first row \((1,1)\). A common point of the two opposite
lines would supply a unimodular relation locally among these
four columns, forcing the determinant to vanish. Conversely
\(u=0\) gives the common point \([q]\) of all three lines.
In the dual cube the test asks whether the four corresponding
facet equations are dependent in the same sense.

For example, take \(u=2\) over \(\mathbb Z/4\). In the basis
\(w,x_1,x_2,x_3\) the last three vertices are
\[
 y_1=w+3x_2+x_3,\qquad
 y_2=w+x_1+3x_3,\qquad
 y_3=w+3x_1+x_2 .
\]
The exchange at the first pair interchanges \(x_1,y_1\), fixes
\(x_2\) and negates \(x_3\). It fixes the lines of \(y_2,y_3\),
acting on them by \(1,3\) respectively. The ratio in
Figure~\ref{rf:fig-cocube} is \(1/3=3\). All 48 symmetries lift,
but the determinant in \eqref{rf:eq-cocube-minor} is \(2\).
Every geometric point sees the ordinary octahedron.

\paragraph{Which hyperplanes are recorded?}\label{rf:par-cocube-matroid}
In the paired model the vertex columns represent the graphic
matroid of \(K_{2,n}\). Indeed take two end vertices and \(n\)
intermediate vertices, with both edges of each path oriented
from the first end toward the second. Delete the first end row
of the incidence matrix. The two columns of path \(i\) are
\(x_i,q-x_i\), with \(q\) the basis vector for the second end. Every square minor is \(0,1\) or \(-1\). Expand along
a column having at most one nonzero entry, or sum the rows if
each column has two. Thus the matroid is regular.
The uniqueness of its rescaling class over fields also follows
from \citet[Theorem~7.35 and Corollary~7.38, pp.~77--78]{IVBakerLorscheid}.
In their description the foundation of a regular matroid is
the regular partial field, with only one map to the field
of coefficients.

For the octahedron one can see the precise extra condition over
a ring. A four-element set of vertices either consists of two
pairs or contains a transversal plus one further vertex. In the
latter case the determinant is a unit. In the former the
\emph{matroid} requires a zero minor over the base, whereas
the \emph{face order} has no facet containing these four
vertices. Imposing even one of the three zero minors therefore
cuts out \(u=0\) inside the symmetric family. This accounts
for the difference between prescribing the matroid and finding
it on every geometric fiber.

In the language of \citet[Lemma~2.6, p.~666]{IVBrandtWiebe},
a matroid slack matrix evaluates forms of \emph{all} matroid
hyperplanes. Their proof of projective recovery uses a right
inverse to the matrix of forms. The same mechanism works here
for the listed facets alone. The \(n+1\) forms for \(F,F_i\)
are a dual basis in \eqref{rf:eq-cocube-normal}. After normalizing
those columns, their values give the vertex coordinates.
The missing hyperplanes in the octahedral problem are the three
planes through two opposite pairs. Indeed any three vertices
either give a triangular face or contain one pair, in which
case their span contains the partner of the third in the
paired model. This identifies exactly what is lost by retaining
only facets.

\paragraph{A marked origin or a preserved origin.}
\label{rf:par-cocube-origin}
In the bracketed condition on scan~123 the origin must be
excluded from the faces and the faces must escape the hyperplane
at infinity. For this to be possible one has to restrict to
nonempty proper faces, since the top contains the section and
the empty face lies in every hyperplane. This reading still leaves
a choice about preservation. For the deformed octahedron the
point \([w+\sum x_j]\) avoids all proper faces, and the form
taking \(x_j\) to \(1\) and \(w\) to \(2-n\) avoids all vertices.
Both assertions can be checked modulo \((u)\), where the point
is \([q]\) and the form is \(d\). Merely adjoining such a point
and hyperplane without requiring their preservation does not
remove \(u\). We have imposed no disjointness between the two
additional objects.

A preserved point avoiding the facets does remove \(u\).
Normalize it to \(w+\sum c_i x_i\) using \(F\). Each \(c_i\)
is a unit by avoidance of \(F_i\). A transposition of pairs
fixing \(i\) has lift fixing \(w\) and sending each \(x_j\)
to \(r x_{\pi(j)}\), by \eqref{rf:eq-octahedral-array}.
Invariance requires \(c_i=rc_i\), so \(r=1\).
Then \([q]\) and \(\ker d\) are both preserved. In the paired
model they are disjoint exactly when \(2\) is invertible.

\subsection{Forgetting the labels and lifting the action}
\label{rf:par-cocube-forms}

On scan~122 Grothendieck passes from a pinned polyhedron to
torsors. For this passage one needs the actual automorphism
sheaf. For a projective simplex, even generation in the space
and its dual leaves the diagonal torus fixing the labels
(Lemma~\ref{rf:lem-projective-blocks}). This explains the force
of the cancellation on scan~123. For the cross-polytope the
uniqueness in Theorem~\ref{rf:thm-cocube} identifies the
automorphism sheaf with the constant signed permutation group
\(B_n\), allowing locally constant permutations on disconnected
bases. There remains the requirement on scan~122 that the
projective space come from a vector bundle.

\begin{proposition}[Forms over an affine base]\label{rf:prop-cocube-torsors}
Fix one of the models of Theorem~\ref{rf:thm-cocube} over \(R\).
Its forms locally isomorphic to it for the \'etale topology,
with the face labels allowed to vary as a finite local system,
are equivalent as a groupoid to right \(B_n\)-torsors on
\(\Spec R\). Every such twist has ambient space the
projectivization of a vector bundle. Yet for the octahedron
with \(u\ne0\) the action of \(B_3\) itself has no lift to
a linear representation on the four coordinates.
\end{proposition}

\begin{proof}\label{rf:prop-cocube-torsors:proof}
For a form \(X\) of the model \(X_0\) take the sheaf of
isomorphisms \(X_0\to X\), with right action by precomposition.
It has sections locally and the action is simply transitive.
Conversely local sections of a right torsor differ by
\(g_{ij}\) with \(g_{ij}g_{jk}=g_{ik}\). Glue the models by
the corresponding projectivities. This is the right-action
version of the convention in \citet[Tag~03AG]{Stacks}.
For a finite constant group one can take the torsor itself
as the trivializing finite \'etale cover
\citep[Tag~03RV]{Stacks}. We must show that the gluing
projectivities come from linear descent data. For the paired
model, the permutations act linearly on the quotient \(V\)
in \eqref{rf:eq-cocube-dual} and we are done with this step.

For the exceptional family, put \(r=1+u\). Write \(L_i\)
for the normalized exchange in the proof of
Theorem~\ref{rf:thm-cocube}. These are commuting linear
involutions. Indeed \(L_i^2=1\) on the stated basis. Two
exchanges commute projectively and their products agree
on the third \(x_h\), which removes the scalar. For a
permutation \(\pi\) let \(a(\pi)\) be its parity in
\(\mathbb Z/2\) and put
\[
 P_\pi w=w,\qquad P_\pi x_i=r^{a(\pi)}x_{\pi(i)}.
\]
These form a representation and \(P_\pi y_i=y_{\pi(i)}\).
Comparing the two products on \(x_i\) gives
\[
                  P_\pi L_i=r^{a(\pi)}L_{\pi(i)}P_\pi .
\]
For an odd permutation fixing \(i\) the abstract group
elements commute. Rescaling either matrix leaves their scalar
commutator \(r\) unchanged, proving the last assertion.

Write \(g=(D,\pi)\) with \(D\) the subset of pairs exchanged
after applying \(\pi\), and set \(T_g=(\prod_{i\in D}L_i)P_\pi\).
Write \(a(g)=a(\pi)\) and \(b(g)=|D|\bmod 2\).
The multiplication just proved gives the entire factor set
\begin{equation}\label{rf:eq-cocube-factor}
                 T_gT_h=r^{a(g)b(h)}T_{gh}.
\end{equation}
This is the scalar comparison of lifts that occurs over fields
in \citet[Tag~03R1, equation~(59.61.5.1)]{Stacks}.
Here the scalar is its own inverse, and we need the comparison
over the full base ring.

Let \(R\to A\) be the faithfully flat ring map of the cover.
The defect \(T_{g_{ij}}T_{g_{jk}}T_{g_{ik}}^{-1}\) takes
values in \(1+(u)\) after scalar extension to the triple
overlap. The ideal \(I=(u)\) has square zero. Via \(1+x\mapsto x\)
the defect is therefore an additive cocycle \(c_{ijk}\)
with coefficients in \(I\). Associativity gives
\[
           c_{123}-c_{023}+c_{013}-c_{012}=0 .
\]
It is a coboundary by faithfully flat descent
\citep[Tag~023M]{Stacks}. Here we can exhibit the correction.
Since \(A\) is finite locally free and faithfully flat,
there is an \(R\)-linear map \(p:A\to R\) taking \(1\) to \(1\).
Indeed the image ideal of evaluation at \(1\) is the unit ideal
on every fiber, since the unit vector there is nonzero.
Apply \(p\) to the first \(A\)-factor of
\(c\in I\otimes_R A^{\otimes 3}\) and call the result \(e\).
Doing the same to the cocycle identity gives
\(c_{123}=e_{23}-e_{13}+e_{12}\).
Hence replacing \(T_{g_{ij}}\) by \((1-e_{ij})T_{g_{ij}}\)
gives linear transition maps with the same projectivities.

The bundle now descends
\citep[Tags~023T and 05B2]{Stacks}. The faces descend with
their labels permuted, by applying the same argument to the
subbundles on the corresponding finite \'etale label spaces.
Taking projective images removes the chosen correction.
Changing local sections of the torsor gives the corresponding
change of trivializations. Conversely evaluation of a local
isomorphism on the model identifies the twist of the
isomorphism torsor with \(X\), and a local section of a torsor
is recovered as the induced local identification of its twist.
These maps respect arrows, proving the equivalence.
\end{proof}

This correction is made on the cover. It supplies no choice of
linear representatives respecting the whole group law when
\(u\ne0\). Also, a form with a nonconstant system of faces
need not carry each individual face over the base. Keeping
all labels global is the earlier, rigid problem.
\section{Two involutions and a choice of the line at infinity}
\label{rf:sec-polygon-frame}

A polygon can have exactly the prescribed incidences even
when its rotation has determinant other than one. In fact
pictures with opposite determinants can be related by
a change of affine chart. Keeping track of this change will
let us compute the period scheme for \emph{both} pictures in
Theorem~\ref{rf:thm-two-periods}.

\paragraph{Pinning.}
Use the indices \(\mathbb Z/n\mathbb Z\), \(n\geq3\), or
\(\mathbb Z\), with consecutive indices adjacent. An orientation
is a choice of one of the two successor permutations \(u,u^{-1}\).
An incident vertex and side determine a vertex \(i\) and its
neighbor \(i+\delta\), hence a vertex and an orientation.
There is just one combinatorial isomorphism taking the standard
flag to this one, namely \(j\mapsto i+\delta j\), with
\(\delta=\pm1\). Adjacency forces the next vertex at every
step. The dihedral group thus acts simply transitively on flags.
For isomorphic regular polygons the same holds for
isomorphisms from the first to the second, evaluated at a
fixed flag of the first. Indeed, compose any one isomorphism
with the unique affine extension of the required permutation
of the target. Pinning removes automorphisms and leaves the
isomorphism classes unchanged.

Here regularity means that the combinatorial automorphisms
extend uniquely. We take up the determinant condition
separately, following Grothendieck's distinction on cote~78,
scan~32. For a finite polygon let \(S\) be a spanning orbit
of a cyclic group of order \(n\) in an affine dihedral group
of order \(2n\) over a field. A rotation fixing one vertex
fixes its whole orbit, hence the plane. Thus the orbit has
\(n\) vertices. It is stable under the full group precisely
when one reflection fixes an orbit vertex. Indeed a reflection
taking the vertex to another point of the orbit can be followed
by a rotation taking it back. The resulting reflection is unique
since two would differ by a rotation fixing the vertex.
Once a pair of inverse generators is specified this gives
all the required affine permutations, and spanning makes the
extensions unique. The group and the orbit alone can forget
adjacency. Steps one and two on the same pentagon give
different sides. See Proposition~\ref{c22:stellar-powers}.

\sourcecredit{Grothendieck, cote~78, scans~3--6, 11--17 and
27--33 \citep{GrothCote78}. The distinction between a label of
the abstract polygon and its image in the plane matters when
a circuit is repeated.}

\paragraph{From a flag to a frame.}
Let \(r_1\) fix the initial vertex \(P_0\) and let \(r_0\)
interchange the endpoints of its chosen side \(a_0\). The
two involutions generate the infinite dihedral group before
any period relation is imposed. Write \(g=r_0r_1\).
The stabilizers of the initial vertex and side are generated
respectively by \(r_1\) and \(r_0\). Consequently the orbit
map on flags induces the two maps
\[
             P_i=g^i P_0,\qquad a_i=g^i a_0
\]
exactly when \(r_1P_0=P_0\) and \(r_0a_0=a_0\).
Incidence follows from incidence at the initial flag.

Over a field, spanning is equivalent to nonconstancy of
\emph{both} maps. Indeed, if \(P_1=P_0\) both generators fix
\(P_0\). Otherwise \(a_0=P_0P_1\) and \(r_1a_0=P_0P_{-1}\).
If \(P_{-1}\in a_0\), both generators preserve \(a_0\).
If \(P_{-1}\notin a_0\), we have an affine frame.
Conversely a constant vertex or side map precludes spanning.
This argument gives the triple in Grothendieck's Proposition~5.
Spanning is also necessary for uniqueness. A shear fixing a
line pointwise supplies a second extension of the identity on
any collinear list.

For period \(n\) impose \(g^n=1\). Precomposing a labeled
realization by the contour map from period \(n'\) to period
\(n\), for \(n\mid n'\), is fully faithful when repetitions
are allowed. An affine isomorphism respects the original
vertex and side maps if and only if it respects their
pullbacks, since both index maps are onto. The same applies
to the infinite source. The realization may repeat an entire circuit. Over a field, to test for exact
order \(n\) it suffices to exclude return of \(P_0\) at
\(n/\ell\) for each prime \(\ell\mid n\). Every proper
divisor divides one of these numbers. Orders below three
are excluded by the frame. The proposed cutoff
\(\lfloor n/3\rfloor\) on scan~28 would miss a double
circuit, already the triangle at \(n=6\)
(Example~\ref{ap:ex-twice}).

\begin{proposition}[The two parameters]\label{rf:prop-inv}
Over a commutative ring \(A\), require \(P_0,P_1,P_{-1}\)
to be a global affine frame. Up to unique isomorphism the
pinned realizations with integer indices are precisely
\begin{align}
 r_1(x,y)&=(y,x),&
 r_0(x,y)&=(1-x+\alpha y,(1+\beta)y),\label{rf:eq-inv}\\
 \alpha\beta&=0,&
 \beta(\beta+2)&=0 .\label{rf:eq-inv-ring}
\end{align}
The trace and determinant of the linear part of \(g\) are
\(\alpha\) and \(1+\beta\). The condition \(\beta=0\)
gives exactly \eqref{rf:eq-period-rotation}.
\end{proposition}
\sourcecredit{Grothendieck, cote~78, scans~75--86,
especially (15), (16) and (22) \citep{GrothCote78}.
We use the frame condition over rings. The uniqueness question
for the second family and the two-parameter statement are
among the points left separate in \citep[\S42, p.~212]{Hua2026}.}

\begin{proof}\leavevmode\phantomsection
\label{rf:prop-inv:proof}
In a plane bundle the two differences from \(P_0\) give a
basis as soon as they do so on every geometric fiber. The
determinant is then locally a unit. Identify the three points
with \(0,e_1,e_2\) in the stated order. The vertex involution
swaps \(e_1,e_2\). The other interchanges \(0,e_1\) and sends
\(e_2=P_{-1}\) to \(P_2=(1+\alpha,1+\beta)\). This distinguishes
the two indices in the coordinate list on scan~82.
The square of \(r_0\) is
\((x+\alpha\beta y,(1+\beta)^2 y)\).
Thus \eqref{rf:eq-inv-ring} is necessary and sufficient.
The first side is \(y=0\). Transporting it and the origin gives
the required realization. Any isomorphism preserving the
labels fixes the frame. Finally
\[
  g(x,y)=(1-y+\alpha x,(1+\beta)x),\qquad
  P_2-P_{-1}=(1+\alpha)e_1+\beta e_2 .
\]
This gives the trace and determinant. The vanishing of the
second component in the difference is equivalent to
\(\beta=0\), even if the whole difference is zero. Applying
\(g^{j+1}\) to the pair of differences at index \(-1\)
gives, on this branch,
\[
            P_{j+3}-P_j=(1+\alpha)(P_{j+2}-P_{j+1}).
\]
In the split example on scan~83 the first component of the
long difference is accordingly \(\zeta^2-\zeta^{-1}\).
\end{proof}

\begin{corollary}[The exceptional finite polygon]\label{rf:cor-strip}
Over a field the only finite spanning polygon with the unique
extension property and nonunimodular rotation has \(2p\)
vertices in odd characteristic \(p\). There is one such
isomorphism class in each of these characteristics over
each field. Its rotation is \(g(x,y)=(1-y,-x)\).
\end{corollary}
\begin{proof}
A nonzero \(\beta\) forces \(\beta=-2\), \(\alpha=0\).
The second map in (25) on scan~86 is the square of the first,
\[
       g^2(x,y)=(x+1,y-1),\qquad
       P_{2m}=(m,-m),\quad P_{2m+1}=(m+1,-m).
\]
No odd return is possible since the sums of coordinates
alternate between zero and one. Over characteristic zero
there is no positive even return either. In characteristic
\(p>2\) the first is at \(2p\). All the dihedral permutations
extend by the two involutions and the frame makes each
extension unique. This proves existence and the exhaustion
claimed on scans~4 and 85--86. The vertex and period formulas
are also in \citep[\S42, pp.~210--211]{Hua2026}.
\end{proof}

\paragraph{Two senses of properness.}
Call the branch \(\beta=0\) unimodular. The earlier incidence
question on scans~4--5 has the same answer on both branches.
Put
\[
              b=1+\beta,\qquad t=\alpha+\beta .
\]
Then \(b^2=1\), \(b\beta=-\beta\) and \(bt=\alpha-\beta\).
The polynomial \(f_t=x^2-x+y^2-y-txy\) is invariant under
both maps in \eqref{rf:eq-inv}. For \(r_0\) the coefficients
of \(y,xy,y^2\) after substitution are respectively
\(\alpha-b-bt,\ -2\alpha+bt,\ \alpha^2+b^2-\alpha bt\),
which are \(-1,-t,1\). The other coefficients are unchanged.
All vertices lie on \(f_t=0\). On the initial side the
restriction is \(x(x-1)\), and on each subsequent side it
is the same polynomial in the transported coordinate.
Even over \(A\) this cuts out the disjoint union of the two
endpoint sections, since \(x\) and \(x-1\) are comaximal.
Over a field, each side of the image polygon therefore
contains precisely its two endpoints. Distinct unordered
consecutive pairs give distinct lines. This proves the
incidence assertion also for the polygon called
\emph{improper} on scan~85.

\subsection{Which points may be pinned?}
\label{rf:sec-pinning}
For \(r_1\) the fixed line is \(x=y\). On the unimodular
branch the fixed locus of \(r_0\) is \(2x-\alpha y=1\).
Over a field, the two lines meet at
\(((2-\alpha)^{-1},(2-\alpha)^{-1})\) when \(\alpha\ne2\).
At \(\alpha=2\) in odd characteristic or characteristic zero
they are parallel. At \(\alpha=0\) in characteristic two,
\(r_0(x,y)=(x+1,y)\) has no fixed affine point. Its projective
extension fixes the line at infinity pointwise. Grothendieck
records precisely this exception on scan~87 to the reflection
test suggested on scans~4 and 18--19. In the nonunimodular
field case \(r_0\) fixes just \((1/2,0)\).

The freedom of the initial point admits one formula even when
the second fixed line disappears. Keep the two involutions
fixed, and write \(D\) for the diagonal. A point of \(D\)
is eligible if it and its two neighbors give a frame.

\begin{proposition}[The centralizer with a varying initial point]
\label{rf:prop-pin-centralizer}
Over \(A\), the common affine centralizer acts simply
transitively on the eligible points. Evaluation at the origin
identifies this group with
\[
  \{s\in A:\lambda(s)=1+(t-2)s\in A^\times\},\qquad
     s*s'=s+s'+(t-2)ss'.
\]
Here \(t=\alpha+\beta\) and \(s\) denotes the point \((s,s)\).
\end{proposition}
\sourcecredit{Grothendieck's Proposition~3 and corollaries,
cote~78, scans~18--22 \citep{GrothCote78}, give the two
mirror cases over a field. We compute the group over rings
without a mirror hypothesis.}

\begin{proof}\leavevmode\phantomsection
\label{rf:prop-pin-centralizer:proof}
An intertwiner taking \(0\) to \(S=(s,s)\) must send
\(e_1,e_2\) to \(gS,g^{-1}S\). Its only candidate is
\(H_s(v)=S+L_s v\), where
\[
 L_s=\begin{pmatrix}a&c\\c&a\end{pmatrix},
 \qquad a=1+(\alpha-2)s,\quad c=\beta s .
\]
This indeed commutes with the swap. For commutation with
\(g\) at the origin use \(H_s e_1=gS\). For the linear parts
the two conditions are \(c(1+b)=0\) and \(\alpha c=0\),
both in \eqref{rf:eq-inv-ring}. Now
\[
       \det L_s=(a+c)(a-c)
        =\lambda(s)\bigl(1+(\alpha-\beta-2)s\bigr).
\]
If \(\lambda(s)\) is a unit, the second factor is a unit
too. In each residue field either \(\beta=0\) and the two
factors agree, or \(\beta=-2,\alpha=0\) and the second
factor is one. Invertibility is exactly the frame condition
at \(S\). Evaluating a composite at zero gives the stated
law. In particular the element carrying any eligible point
to any other exists and is unique.
\end{proof}

When \(\beta=0\) the maps \(H_s\) are the nonzero
homotheties about the center if it exists over the field.
Otherwise they are all diagonal translations, including
for the square in characteristic two. Given an isomorphism
of two such representations and an eligible source point,
compose the isomorphism with these centralizing maps on the
target. Its possible values at the chosen point are exactly
the eligible target points, each once. This proves the
bijection of scans~21--22, also in the translation case.

\subsection{Changing the affine chart}
\label{rf:sec-chart}
The two paths in Figure~\ref{rf:fig-strip} are related by a
single projectivity. In homogeneous coordinates put
\[
 T_\beta(x,y,z)=(x,y,bz-\beta(x+y)).
\]
It fixes the three frame points projectively. On the second
branch it takes the line \(2(x+y)=z\) to the line at infinity.
It fixes the vertices with \(x+y=1\) and negates the affine
coordinates of the vertices with \(x+y=0\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=8mm,y=16mm,font=\small]
\begin{scope}
 \draw[gray] (-.52,0)--(3.52,0) (-.52,1)--(3.52,1);
 \draw[thick] (0,0)--(1,1)--(1,0)--(2,1)--(2,0)--(3,1)--(3,0);
 \foreach \k/\j in {0/0,1/2,2/4,3/6}{
    \fill (\k,0) circle (1.45pt) node[below=2pt] {\(\j\)};}
 \foreach \k/\j in {1/1,2/3,3/5}{
    \fill (\k,1) circle (1.45pt) node[above=2pt] {\(\j\)};}
 \node at (1.5,-.56) {\(\det g=-1\)};
\end{scope}
\draw[->] (3.85,.5)--node[above] {\(T_{-2}\)} (5.55,.5);
\begin{scope}[xshift=7.6cm]
 \draw[gray] (-3.52,0)--(3.52,0) (-3.52,1)--(3.52,1);
 \draw[thick] (0,0)--(1,1)--(-1,0)--(2,1)--(-2,0)--(3,1)--(-3,0);
 \foreach \k/\j in {0/0,-1/2,-2/4,-3/6}{
    \fill (\k,0) circle (1.45pt) node[below=2pt] {\(\j\)};}
 \foreach \k/\j in {1/1,2/3,3/5}{
    \fill (\k,1) circle (1.45pt) node[above=2pt] {\(\j\)};}
 \node at (0,-.56) {\(\det u_{-2}=1\)};
\end{scope}
\end{tikzpicture}
\caption{The first seven vertices over \(\mathbb R\), labeled
by index. The horizontal coordinate is \(x\) and the vertical
coordinate is \(x+y\). On the lower line the points with
even indices move from \(m\) to \(-m\). The segments indicate
adjacency. The projectivity carries their supporting lines
to one another, with a pole on each segment.
See Corollary~\ref{rf:cor-strip} and
\eqref{rf:eq-chart-change}. Compare
\citep[Fig.~4, p.~211]{Hua2026}, where \(x-y\) is the horizontal coordinate.}
\label{rf:fig-strip}
\end{figure}

In fact no division by two is needed for the projectivity.
Let \(G,M_t\) denote the homogeneous matrices of \(g,u_t\)
with last row \((0,0,1)\). Over the entire parameter ring,
\begin{equation}\label{rf:eq-chart-change}
        T_\beta^2=I,\qquad
        T_\beta G=bM_t T_\beta,\qquad
        T_\beta r_1=r_1 T_\beta .
\end{equation}
For the middle equality both sides give
\((z-y+\alpha x,bx,z+\beta(x+y))\). This verifies
Grothendieck's projective comparison on scan~86 and
extends it over the intersection of the two branches.
The factor \(b\) matters for affine order. If either
\(G^d\) or \(M_t^d\) is the identity, the other is scalar
by conjugation. Its bottom right entry is one, so it too
is the identity. More precisely \(T_\beta\) takes the
homogeneous lift of \(P_i\) to \(b^{i+1}\) times the
normalized lift of \(u_t^i(0)\), since it multiplies the
initial lift by \(b\). Thus every marked vertex stays
in the affine chart over every base.

\section{Which rotations preserve all chord parallelisms?}
\label{rf:sec-chord}

In \eqref{rf:eq-period-rotation} the three frame points are
\(P_0,P_1,P_{-1}\), in that order. Indeed \(u_\alpha(0,1)=(0,0)\).
The index \(-1\) matters. The point \(P_2\) is
\((1+\alpha,1)\). We first compare the exact order condition
of Definition~\ref{rf:def-period-functor} with a classical
field problem.

Consider a cyclically ordered list of \(n\geq3\) distinct
points over a field \(k\), no three collinear. K\'arteszi's
definition, as given by Korchm\'aros and Sz\H{o}nyi
\citep[p.~21]{rfKS}, asks for all the same parallelisms as for
the chords of a Euclidean regular polygon, in both directions.
For indices modulo \(n\) the condition is
\begin{equation}\label{rf:eq-chords}
    P_iP_j\parallel P_rP_s
          \quad\Longleftrightarrow\quad i+j=r+s,
           \qquad i\ne j,\quad r\ne s .
\end{equation}
We include equality of lines. To see the indexing rule on
the unit circle, divide a complex chord vector
\(\zeta^j-\zeta^i\) by its conjugate, where
\(\zeta=\exp(2\pi\mathrm i/n)\). This gives
\(-\zeta^{i+j}\), which records its unoriented direction.

\begin{proposition}[The chord condition over a field]\label{rf:prop-chord}
In the frame \(P_0=(0,0),P_1=(1,0),P_{-1}=(0,1)\)
the lists satisfying \eqref{rf:eq-chords} are exactly the
orbits of \(u_\alpha\) of exact order \(n\) of the following
two types.
\begin{enumerate}
\item The roots \(t,t^{-1}\) of \(X^2-\alpha X+1\)
      are distinct, and \(t\) has order \(n\).
\item The characteristic is an odd prime \(p\),
      \(\alpha=2\), and \(n=p\).
\end{enumerate}
In particular the first case includes the forms over \(k\)
which split only after a quadratic extension.
\end{proposition}
\sourcecredit{See Grothendieck, cote~78, scans~7--9
\citep{GrothCote78}, and \citet[\S2, Theorem~2.1, Lemma~2.2
and Theorem~2.3, pp.~21--22]{rfKS}. The survey credits
the conic step to Korchm\'aros and independently to van de
Craats and Simonis. Its \S3, pp.~22--25, compares the
recurrence theory of Bachmann and Schmidt, including multiple
circuits. We derive the recurrence directly to identify the
parameter of this book.}

\begin{proof}\leavevmode\phantomsection
\label{rf:prop-chord:proof}
Write \(v_i=P_{i+1}-P_i\). Consecutive \(v_i\) are independent.
The parallel chords with endpoints \(i-1,i+2\) and \(i,i+1\)
give
\[
 v_{i-1}+v_{i+1}=\alpha_i v_i,\qquad
 P_{i+2}-P_{i-1}=(1+\alpha_i)(P_{i+1}-P_i).
\]
For \(n=3\) the longer difference is zero, giving
\(\alpha_i=-1\) directly. Next,
\[
  P_{i+3}-P_{i-1}=\alpha_i v_i+\alpha_{i+1}v_{i+1}
\]
is parallel to \(v_i+v_{i+1}\) or vanishes for \(n=4\).
Independence gives \(\alpha_i=\alpha_{i+1}=\alpha\).
The recurrence with \(P_{-1},P_0,P_1\) prescribed determines
the list. The linear part of \(u_\alpha\) has characteristic
polynomial \(X^2-\alpha X+1\), so its orbit has this recurrence
by Cayley--Hamilton. Thus the lists agree. Return after \(n\)
steps fixes the frame and distinctness forces exact order.

For distinct roots use the two affine coordinates
\[
     X=1+(t-1)x+(t^{-1}-1)y,\qquad
     Y=1+(t^{-1}-1)x+(t-1)y .
\]
The determinant is \((t-t^{-1})(\alpha-2)\ne0\).
Substitution gives \((X,Y)\circ u_\alpha=(tX,t^{-1}Y)\).
Thus \(P_i\) has coordinates \((t^i,t^{-i})\) and its
period is the order of \(t\). Conversely if \(t\) has
order \(n\), the chord from \(i\) to \(j\) has
slope \(-t^{-i-j}\). This proves the precise equivalence
\eqref{rf:eq-chords} and excludes three collinear points.
The tests for collinearity and parallelism descend since they
are determinant identities. The ratio of the two chord
vectors in the first display is \(1+t+t^{-1}\) as on scan~8.
In the coordinates \((t^i,t^{-i})\) the quadratic form
\(q_0(X,Y)=XY\) takes the value \(1\) on the vertices and
\((t-1)(t^{-1}-1)=2-\alpha\) on each side vector. Dividing
by \(2-\alpha\) normalizes the sides
\citep[cote~78, scans~68--69]{GrothCote78}. In fact
\begin{equation}\label{rf:eq-chord-conic}
  XY-1=(2-\alpha)f_\alpha(x,y),\qquad
  f_\alpha=x^2-x+y^2-y-\alpha xy.
\end{equation}
The leading form of \(f_\alpha\) takes value one on
\((1,0)\), and is invariant under the linear part of
\(u_\alpha\) by direct substitution. This side normalization still
works at \(\alpha=2\), where the change to \(X,Y\) fails.

For \(\alpha=2\) with two invertible, put \(v=x-y,\ w=x+y\).
The transformation and orbit become
\[
             (v,w)\longmapsto(v+1,w+2v+1),\qquad
             (v(P_i),w(P_i))=(i,i^2) .
\]
Here \(f_2=v^2-w\), as both the substitution and the
parametrization on cote~78, scan~101, show. They determine
the order of the letters in the intervening equation, where
the transcription reads \(w^2-v\). In the original frame
\(P_i=(i(i+1)/2,i(i-1)/2)\).
The orbit is infinite in characteristic zero and has period
\(p\) in odd characteristic \(p\). A chord has slope \(i+j\)
in these coordinates. This proves \eqref{rf:eq-chords} for
the finite orbit. In particular the third differences vanish,
as in \citet[equation~(3.8), p.~25]{rfKS}.

For \(\alpha=-2\) the even and odd iterates are
\[
         P_{2m}=(-m,m),\qquad P_{2m+1}=(1+m,-m)
\]
by substitution. Here \(f_{-2}=(x+y)(x+y-1)\). In odd
characteristic each of the two lines \(x+y=0,1\) contains
\(p\) vertices and the period is \(2p\). In characteristic
zero the orbit is infinite. In both cases the fixed point
\((1/4,1/4)\) makes the linear and affine orders equal.
In characteristic two, where the two
repeated-root cases coincide, the four points in order are
\(0,(1,0),(1,1),(0,1)\). The diagonals are parallel although
their index sums are \(2\) and \(0\) modulo four. The
linear part just swaps the coordinates and has order two.
These exclusions use the geometric hypotheses.
For the corresponding finite affine periods see
Proposition~\ref{rf:prop-period-affine-orders}.
\end{proof}

\sourcecredit{Grothendieck, cote~78, scans~89--90, 92--93,
95--96 and 100--101 \citep{GrothCote78}. The argument in \citep[\S42, pp.~210--212]{Hua2026} proves the two-line
formulas and the return criterion over every nonzero
commutative ring, including the other rotation
\((x,y)\mapsto(1-y,-x)\). The distinction between
these rotations concerns the order of traversal on the
same two lines.}

\paragraph{The norm in the nonsplit model.}
For clarity we give the precise choices in the ellipse
construction of \citet[p.~21, paragraph before Theorem~2.1]{rfKS}.
Let \(K=k(\theta)\) with \(X^2-sX+1\) irreducible. The conjugate
of \(\theta\) is \(\theta^{-1}\), so
\[
                  N(x-\theta y)=x^2-sxy+y^2 .
\]
Thus for the displayed minus sign in the conic use
\(x-\theta y\). The coordinates \(x+\theta y\) use the
opposite sign of the mixed term, equivalently replace \(y\)
by \(-y\). The list \(t^i z\) lies on the fixed
conic \(N=1\) with exact period \(n\) precisely when
\[
                       N(t)=N(z)=1,\qquad
                       \operatorname{ord}(t)=n .
\]
Indeed \(N(t^iz)=N(t)^iN(z)\). For \(N(t)=1\) any nonzero
\(z\) gives an affinely equivalent orbit. Division by \(z\)
takes the level \(N(z)\) to the unit conic.
The unrestricted choice of a finite subgroup on p.~21
need not even preserve a level. Over \(\mathbb F_3\) take
\(\theta^2=-1\), \(t=1+\theta\), \(z=1\). Then \(N(t)=-1\)
and \(t^4=-1\). The powers of \(t\) thus exhaust the eight
nonzero vectors and include a whole affine line.

For the ellipse case of Theorem~2.1 use the norm-one
kernel. The plane is a line over \(k[t]\), with
\(t\mapsto t^{-1}\) under conjugation. Taking the initial
vector as basis gives the orbit \(t^i\). Over \(\mathbb F_q\)
the norm kernel has order \(q+1\), as required in Theorem~2.3
and on pp.~33--34. In the split case the order divides \(q-1\).

\paragraph{Which data survive?}
Over \(\mathbb R\) the two coordinates on the complexified
plane of scan~9 are \(z,\bar z\) on real points. Multiplication
by \(a\in\mathbb C\) has eigenvalues \(a,\bar a\). These
are \(a,a^{-1}\) precisely for \(|a|=1\), as required for
the roots of unity of scan~7. Reflection interchanges the
coordinates. The trace is unchanged by reversal and recovers
the two roots. This gives the same primitive roots modulo
inversion as in the split case over an algebraically closed
field of characteristic prime to \(n\). See
Theorem~\ref{c78:real-affine-classification} for the real
classification by averaging, Proposition~\ref{c78:real-period-coordinate}
for its inverse coordinate maps and
Corollary~\ref{c78:real-order-two-correction} for the two
classes to remove on scan~8.

Changing the step by a unit modulo \(n\) preserves the
vertices, but can change the sides
(Proposition~\ref{c22:stellar-powers}). Repeating a circuit
changes the number of indices without changing even the
sides (Example~\ref{ap:ex-twice}). The conic of
\eqref{rf:eq-chord-conic} is canonical. It is the only conic
through the vertices up to scale of the equation just when there are at least five
distinct vertices. For the exceptions and the distinction
between invariant equations and equations invariant up to scale see
Proposition~\ref{c22:circumscribed-conics} and
Theorem~\ref{c23:unique-conic}.

\paragraph{If only the successor acts affinely.}\label{rf:cyclic-side-test}%
On cote~78, scans~70--71, Grothendieck removes the reversal and
asks what remains of the polygon \citep{GrothCote78}.
Even the requirement that a side contain just its endpoints
needs checking. The two questions on that sheet have different
answers \citep[K78-05, U09, Q03--Q04 and S05]{IVK78Forms}.
The comparison with the chord condition
\citep[p.~21]{rfKS} is useful here. The side test involves only pairs of consecutive vertices
and one further vertex at a time.

Work over an algebraically closed field with \(n\ge3\) invertible.
Suppose an affine transformation \(u\) cycles \(n\) distinct
vertices spanning the plane. Then \(u^n=1\) since it fixes a
frame, and its order is exactly \(n\). Take the barycenter as
origin. Since \(T^n-1\) is separable, \(u\) is diagonalizable.
A repeated eigenvalue would put the orbit on a line through the
origin. An eigenvalue one would make the corresponding coordinate
constant, again impossible. In eigenvector coordinates scaled by
the two nonzero components of the first vertex, we have
\[
 P_i=(a^i,b^i),\qquad a\ne b,\quad a,b\ne1,\qquad
 \operatorname{lcm}(\operatorname{ord}(a),\operatorname{ord}(b))=n .
\]
Conversely these conditions give a spanning orbit of size \(n\).
Indeed the double area on the first three points is
\((a-1)(b-1)(b-a)\).

The side \(P_iP_{i+1}\) has just its two prescribed vertices
precisely when
\begin{equation}\label{rf:eq-cyclic-side}
       (a-1)(b^j-1)-(b-1)(a^j-1)\ne0
                 \qquad(2\le j<n).
\end{equation}
Apply \(u^{-i}\) and take the determinant with \(P_1-P_0\).
This explains the indices \(0,1\) in the exercise on scan~71.
In the example of \citet[item~2284 and Problem~1023]{IVMarkedDossier},
take \(a=2,b=8\) in \(\mathbf F_{11}\). Both have order ten
and the double area is \(9\). Yet \(P_3=(8,6)\) is on the first
side since \(P_3-P_0=7(P_1-P_0)\).

\paragraph{When the metric forces the reversal.}\label{rf:cyclic-metric}%
The same sheet credits Olivier Laborde with the suggestion to
require rotations. We follow the reading of the name in
\citet[scan~71, P23]{IVCyclicReading}, after the variant in
\citet[K78-05, T04]{IVK78Forms}. In this tame plane problem the
existence of a nonsingular invariant quadratic form on translations
already suffices \citep[item~2285 and Problem~1024]{IVMarkedDossier}.

Indeed in \(Ax^2+Bxy+Cy^2\) invariance gives
\[
        (a^2-1)A=(ab-1)B=(b^2-1)C=0 .
\]
At most one of \(a,b\) can be self-inverse, since both differ
from one. Thus \(AC=0\). The polar determinant \(4AC-B^2\)
forces \(B\ne0\), whence \(ab=1\). This argument includes
characteristic two. Conversely the reciprocal pair preserves
\(xy\), and the swap fixes \(P_0\) and reverses the order.
This is the norm-one torus in the split binary calculation of
\citet[discussion before Proposition~C.3.15 and Example~C.6.1]{Conrad2014Reductive}.
Each isometry interchanging the two isotropic axes has the form
\((x,y)\mapsto(ty,t^{-1}x)\), hence has order two.
The rotation has \(a\) of order \(n\), and every chord has slope
\(-a^{-(i+j)}\) between \(P_i\) and \(P_j\). We recover the whole
of \eqref{rf:eq-chords}, in particular the side test.

The converse implication from the side test alone would fail.
For \(a=3,b=2\) in \(\mathbf F_7\) the orbit consists of the
six points \((t,t^2)\), \(t\ne0\). No line meets this parabola
in three points, but \(ab=-1\), so there is no such metric.
The distinction between an equation on the plane and a metric
on translations is treated in \S\ref{c23:relative-forms}.

\paragraph{How to read the pinned model.}\label{rf:cyclic-pinned}%
With an affine reversal fixing \(P_0\) the same reciprocal pair
follows directly. Conjugacy with \(u^{-1}\) preserves the
\emph{unordered} spectrum. It must exchange the two eigenvalues
because they cannot both be self-inverse. The reversal exchanges
the two components of \(P_0\), hence is exactly the swap in
the normalized coordinates. This is the pinning on scans~63--66
\citep{GrothCote78}. In the alternative repeated-root argument
on scan~63, writing \(u=\zeta(1+v)\) with \(v^2=0\) gives
\(1+nv=1\), hence \(v=0\). See
\citet[K78-05, U03--U04, S02 and R01]{IVK78Forms},
\citet[R78-02]{IVMarkedCorrections} and
\citet[items~2289 and 2294]{IVMarkedDossier}.

The trace \(a+a^{-1}\) determines the two roots up to exchange,
and exchanging the axes identifies the two normalized models
with their marked initial flag. Conversely an isomorphism
preserves the trace, since it intertwines the successors up to
inversion. This also explains the cancelled interpretation on
scans~69--70. For a fixed trace with primitive roots it gives
one conjugacy class of the affine actions arising from such
marked polygons. The marking here includes the choice of a
neighbor, so the abstract generator always denotes one step.
Changing the step is a separate operation
\textup{(}\S\ref{rf:sec-cyclic-forms}\textup{)}.

The program \path{verify_polygon_chords.py} starts with the
chord comparisons alone and enumerates all the framed lists
over the prime fields of orders \(2,3,5,7\). It also checks
the norm and rotation formulas through \(p=19\).

\section{Closure and integral trace factors}
We first show that the return of a single vertex is enough
for closure. Factoring its equation will then separate the
possible periods.

\Needspace{5\baselineskip}
\begin{lemma}[Known closure criterion]\label{rf:lem-period-closure}
For every commutative ring \(A\), every \(\alpha\in A\) and every positive integer \(d\),
\[
 u_\alpha^d=\id\quad\Longleftrightarrow\quad F_d(\alpha)=0.
\]
\end{lemma}

\sourcecredit{Theorem~42.1 and its proof in \citep[\S42, pp.~209--210]{Hua2026} give this all-ring criterion through the recurrence, Cassini identity and a B\'ezout relation. For \(d\ge3\), the translation entries below are exactly the orbit coordinates of part~(2),
\(A_d=F_dF_{d+1}\) and \(B_d=F_dF_{d-1}\). Multiplying the relation in part~(1) by \(F_d\) gives \(F_d=F_dA_d+(F_{d-2}-UF_d)B_d\), as in the proof of part~(3). Here we identify the ideal of all coefficients of the affine difference with \((F_d)\), including over nonreduced bases. }
\begin{proof}\label{rf:lem-period-closure:proof}
Work first in \(\Z[U]\). Put
\[
 L=\begin{pmatrix}U&-1\\1&0\end{pmatrix},\qquad
 M=\begin{pmatrix}U&-1&1\\1&0&0\\0&0&1\end{pmatrix},\qquad
 A_d=\sum_{j=0}^{d-1}S_j,\quad B_d=\sum_{j=0}^{d-2}S_j.
\]
The upper left block of \(M^d\) is
\[
 L^d=\begin{pmatrix}S_d&-S_{d-1}\\S_{d-1}&-S_{d-2}\end{pmatrix},
\]
and its translation column is \((A_d,B_d)^t\). These identities follow by multiplying once by \(L\) and using the recurrence. Put \(F_0=0\). We claim
\[
             A_d=F_dF_{d+1},\qquad B_d=F_dF_{d-1}.
\]
Indeed \(A_1=1\) and \(B_d=A_{d-1}\), where \(A_0=0\).
For \(d=2m,2m+1\), respectively, the difference
\(F_dF_{d+1}-F_{d-1}F_d\) is
\[
 S_{m-1}(S_m-S_{m-2})=S_{2m-1},\qquad
 (S_m+S_{m-1})(S_m-S_{m-1})=S_{2m}.
\]
Both identities follow from the top left entry of \(L^iL^j=L^{i+j}\)
with \((i,j)=(m,m-1),(m,m)\). Thus the difference is
\(A_d-A_{d-1}\). In either parity for \(d\ge2\) we obtain
\[
 A_dS_{m-2}-B_dS_{m-1}
       =F_d(S_mS_{m-2}-S_{m-1}^2)=-F_d
\]
by taking the determinant of \(L^m\). Hence \((A_d,B_d)=(F_d)\),
also for \(d=1\).

It remains to see why a single vertex return forces the entire
affine transformation to return. Write \(e=(1,0)^t\).
Since \(v_d=(A_d,B_d)^t=\sum_{j=0}^{d-1}L^je\), we have
\[
 (L^d-I)e=(L-I)v_d,\qquad
 (L^d-I)Le=L(L-I)v_d .
\]
The two vectors \(e,Le\) form a basis of determinant one.
Thus all entries of \(L^d-I\) already lie in \((A_d,B_d)\).
This proves the assertion about the full coefficient ideal.
Evaluation under \(\Z[U]\to A\), \(U\mapsto\alpha\), carries this equality of ideals to the coefficient ideal of \(u_\alpha^d-\id\). That affine map vanishes exactly when \(F_d(\alpha)=0\), as asserted.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-period-trace}
The subring of \(\Z[T,T^{-1}]\) fixed by \(T\mapsto T^{-1}\) is \(\Z[T+T^{-1}]\). For every \(n\geq3\), equation~\eqref{rf:eq-period-trace} defines a unique monic polynomial \(\Psi_n\in\Z[U]\) of degree \(\varphi(n)/2\).
\end{lemma}
\begin{proof}\label{rf:lem-period-trace:proof}
An invariant Laurent polynomial is a sum of a constant and integral multiples of \(T^j+T^{-j}\), \(j\geq1\). These expressions are polynomials in \(U=T+T^{-1}\): start with \(C_0=2\), \(C_1=U\) and use \(C_{j+1}=UC_j-C_{j-1}\). Conversely every polynomial in \(U\) is invariant. The substitution \(\Z[U]\to\Z[T,T^{-1}]\) is injective, since a polynomial with leading term \(aU^e\) has nonzero coefficient \(a\) at \(T^e\) after substitution.

For \(n\geq3\), the primitive \(n\)th roots occur in distinct inverse pairs. Thus \(\varphi(n)\) is even, \(\Phi_n\) is reciprocal, and \(T^{-\varphi(n)/2}\Phi_n(T)\) is invariant. The preceding description gives \(\Psi_n\). The coefficient of its highest Laurent power is one, so its degree is \(\varphi(n)/2\) and it is monic. This is the integral form of the classical identity cited in~\cite[\S1, equation (1)]{Tangsupphathawat2018}.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{rf:prop-period-factorization}
For every \(n\geq3\) there is an identity in \(\Z[U]\)
\begin{equation}\label{rf:eq-period-factorization}
 F_n(U)=\prod_{\substack{d\mid n\\d\geq3}}\Psi_d(U).
\end{equation}
\end{proposition}
\begin{proof}\label{rf:prop-period-factorization:proof}
The recurrence~\eqref{rf:eq-period-recurrence} gives
\[
 S_j(T+T^{-1})=T^j+T^{j-2}+\cdots+T^{-j}\qquad(j\geq0).
\]
For odd and even indices, respectively, this yields the polynomial identities
\begin{align}
 T^m F_{2m+1}(T+T^{-1})&=\frac{T^{2m+1}-1}{T-1},\label{rf:eq-period-odd-factor}\\
 T^{m-1} F_{2m}(T+T^{-1})&=\frac{T^{2m}-1}{T^2-1}.\label{rf:eq-period-even-factor}
\end{align}
The fractions denote finite geometric sums in \(\Z[T]\); they require no inversion after a base change. Factoring \(T^n-1\) into cyclotomic polynomials removes \(\Phi_1\) in~\eqref{rf:eq-period-odd-factor} and \(\Phi_1\Phi_2\) in~\eqref{rf:eq-period-even-factor}. Substitute~\eqref{rf:eq-period-trace} for every remaining factor. The powers of \(T\) agree: \(\sum_{d\mid n}\varphi(d)=n\), and the omitted degrees are one for odd \(n\) and two for even \(n\). Injectivity of the substitution in Lemma~\ref{rf:lem-period-trace} proves~\eqref{rf:eq-period-factorization} over \(\Z\).
\end{proof}

\paragraph{At a repeated eigenvalue.}\label{rf:par-trace-ends}
The geometric sums above can still be evaluated at \(T=1,-1\).
For \(j\geq1\) they give
\[
 \begin{array}{c|cc}
     &F_{2j}&F_{2j+1}\\ \hline
  U=2 &j&2j+1\\
  U=-2&(-1)^{j-1}j&(-1)^j .
 \end{array}
\]
For example, the first zero at \(U=2\) modulo an odd prime
\(p\) occurs at \(p\). At \(U=-2\) it occurs at \(2p\).
Modulo two the two rows agree and the first zero is at four.
Thus an eigenvalue of order one or two can support a much
longer affine orbit.

\section{The exact-order open subscheme}
We now express both conditions of Definition~\ref{rf:def-period-functor} by equations and units over the coefficient ring.

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-period-open}
With \(g_n\) as in~\eqref{rf:eq-period-open}, the functor \(\mathcal P_n\) is represented by
\[
 \bigl(\Z[U]/(F_n)\bigr)[1/g_n].
\]
\end{lemma}
\begin{proof}\label{rf:lem-period-open:proof}
By Lemma~\ref{rf:lem-period-closure}, global closure is exactly \(F_n(\alpha)=0\). After any map to an algebraically closed field, the order therefore divides \(n\). It is exactly \(n\) if and only if \(F_d(\alpha)\) is nonzero for every proper positive divisor \(d\) of \(n\).

An element of a commutative ring is nonzero at every geometric point if and only if it is a unit. Indeed a nonunit belongs to a maximal ideal, and the residue field embeds in an algebraic closure. Hence the geometric condition is equivalent to invertibility of every \(F_d(\alpha)\) in the finite product \(g_n(\alpha)\), or equivalently to invertibility of that product. The universal property of localization proves the assertion. The interpretation as the standard open \(D(g_n)\) uses~\cite[Tags 01HS and 01I3]{Stacks}.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-period-primitive}
Let \(R_n=\Z[U]/(\Psi_n)\). The canonical maps preserving \(U\) give an isomorphism
\[
 \bigl(\Z[U]/(F_n)\bigr)[1/g_n]\simeq R_n[1/g_n].
\]
\end{lemma}
\begin{proof}\label{rf:lem-period-primitive:proof}
Write \(F_n=\Psi_n H_n\) using Proposition~\ref{rf:prop-period-factorization}. Every factor \(\Psi_d\) of \(H_n\) has \(3\leq d<n\) and \(d\mid n\), and it divides \(F_d\). Since \(F_d\) is a factor of the unit \(g_n\) after localization, both \(F_d\) and \(\Psi_d\) are units there. Thus \(H_n\) is a unit, and the relation \(F_n=0\) is equivalent to \(\Psi_n=0\). In the other direction, the relation \(\Psi_n=0\) implies \(F_n=0\). The two induced homomorphisms are inverse and fix \(U\). No factor is cancelled before it has become a unit.
\end{proof}

\section{Affine orders at every prime}
The remaining task is to decide which points of \(\Spec R_n\) lie in \(D(g_n)\), including points over primes dividing \(n\).

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-period-cyclotomic-reduction}
Let \(p\) be a prime and \(n=p^r m\), where \(r\geq1\) and \(p\nmid m\). In \(\F_p[T]\),
\begin{equation}\label{rf:eq-period-reduction}
 \overline{\Phi_n}(T)=\overline{\Phi_m}(T)^{p^{r-1}(p-1)}.
\end{equation}
Consequently its roots in an algebraic closure have exact multiplicative order \(m\).
\end{lemma}
\begin{proof}\label{rf:lem-period-cyclotomic-reduction:proof}
The roots of \(\Phi_m(T^{p^r})\) in characteristic zero have orders among \(m,mp,\ldots,mp^r\), and each is simple. Comparing roots and leading coefficients gives
\[
 \Phi_{mp^r}(T)\Phi_m(T^{p^{r-1}})=\Phi_m(T^{p^r}).
\]
Reduction modulo \(p\) and the Frobenius identity turn this into
\[
 \overline{\Phi_{mp^r}}\,\overline{\Phi_m}^{p^{r-1}}
 =\overline{\Phi_m}^{p^r}.
\]
The polynomial \(\overline{\Phi_m}\) is monic and nonzero, so cancellation in the domain \(\F_p[T]\) proves~\eqref{rf:eq-period-reduction}.

Since \(p\nmid m\), the polynomial \(T^m-1\) is separable. Its cyclotomic factors modulo \(p\) are therefore pairwise coprime. A root of \(\overline{\Phi_m}\) has order dividing \(m\); if its order were a proper divisor \(d\), it would also be a root of \(T^d-1\), a product of other factors of \(T^m-1\). This is impossible. Formula~\eqref{rf:eq-period-reduction} now gives the assertion for \(\overline{\Phi_n}\).
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{rf:prop-period-affine-orders}
Let \(k\) be an algebraically closed field and let \(\alpha\in k\) satisfy \(\Psi_n(\alpha)=0\), with \(n\geq3\).
In characteristic zero, or in characteristic \(p\nmid n\), the affine transformation \(u_\alpha\) has exact order \(n\).
In characteristic \(p\mid n\), write \(n=p^r m\) with \(p\nmid m\). Its exact order is as follows:
\begin{center}
\begin{tabular}{lll}
\toprule
Condition & Parameter information & \(\operatorname{ord}(u_\alpha)\)\\
\midrule
\(m>2\) & two distinct eigenvalues & \(m\)\\
\(m=1\), \(p\) odd & \(\alpha=2\) & \(p\)\\
\(m=2\), \(p\) odd & \(\alpha=-2\) & \(2p\)\\
\(m=1\), \(p=2\) & \(\alpha=0\) & \(4\)\\
\bottomrule
\end{tabular}
\end{center}
The last line has \(n=2^r\geq4\). These cases exhaust all possibilities.
\end{proposition}
\begin{proof}\label{rf:prop-period-affine-orders:proof}
Choose a root \(\zeta\) of \(T^2-\alpha T+1\) in \(k\). It is nonzero and \(\alpha=\zeta+\zeta^{-1}\). Equation~\eqref{rf:eq-period-trace} gives \(\Phi_n(\zeta)=0\). In characteristic zero, \(\zeta\) has exact order \(n\). The same is true in characteristic \(p\nmid n\), by separability of \(T^n-1\) and its cyclotomic factorization. In characteristic \(p\mid n\), Lemma~\ref{rf:lem-period-cyclotomic-reduction} gives exact order \(m\).

The linear and homogeneous matrices of~\eqref{rf:eq-period-rotation} are
\begin{equation}\label{rf:eq-period-matrices}
 L_\alpha=\begin{pmatrix}\alpha&-1\\1&0\end{pmatrix},\qquad
 M_\alpha=\begin{pmatrix}\alpha&-1&1\\1&0&0\\0&0&1\end{pmatrix}.
\end{equation}
When \(\zeta\) has order greater than two, it is distinct from \(\zeta^{-1}\) and \(\alpha\ne2\). The point \((c,c)\) with \(c=(2-\alpha)^{-1}\) is fixed by \(u_\alpha\). Translating this point to the origin conjugates \(u_\alpha\) to \(L_\alpha\). Its distinct eigenvalues are \(\zeta\) and \(\zeta^{-1}\), so its order is exactly the order of \(\zeta\). This proves the characteristic-zero assertion, the assertion for \(p\nmid n\), and the first line of the table.

If \(m=1\), then \(\zeta=1\) and \(\alpha=2\). Set \(N=M_2-I\). Direct multiplication gives
\begin{equation}\label{rf:eq-period-nilpotent}
 N^2=\begin{pmatrix}0&0&1\\0&0&1\\0&0&0\end{pmatrix},\qquad N^3=0.
\end{equation}
For odd \(p\), the binomial formula gives \((I+N)^p=I\); this includes \(p=3\). Since \(N\ne0\), the order is \(p\). In characteristic two, \((I+N)^2=I+N^2\ne I\) and \((I+N)^4=I\), so the order is four.

If \(m=2\), coprimality forces \(p\) odd, \(\zeta=-1\) and \(\alpha=-2\). The fixed point \((1/4,1/4)\) again removes the translation. Now
\[
 L_{-2}=-I+J,\qquad J=\begin{pmatrix}-1&-1\\1&1\end{pmatrix},\qquad J^2=0,\quad J\ne0.
\]
Its square is \(I-2J\), which has order \(p\). Also \(L_{-2}^p=-I\), so its order is \(2p\). Finally, if \(p=2\) and \(m\leq2\), coprimality gives \(m=1\). This proves exhaustion and every claimed order.
\end{proof}

\paragraph{Two changes of coordinates in the manuscript.}
\label{rf:par-period-readings}
On cote~78, scan~93, the first coordinate of \(u_\alpha^2\) is
\(1+\alpha+(\alpha^2-1)x-\alpha y\). If the isolated next
calculation specializes to \(\alpha=2\), this gives
\(3+3x-2y\) for the line transcribed with \(-3y\).
At that parameter it is \(L_2-I\) that has square zero
on the plane. The homogeneous matrix needs the third power
in \eqref{rf:eq-period-nilpotent}.

For \(\alpha=-2\) in odd characteristic, the fixed point has
coordinates \((1/4,1/4)\) in the frame of the polygon. In the
centered coordinates \(X=x-1/4,\ Y=y-1/4\) on scans~95--96,
the original vertex \(P_0\) therefore has coordinates
\((-1/4,-1/4)\) and the first reflection is
\((X,Y)\mapsto(-X-2Y,Y)\). This distinguishes the center from
the initial vector independently of the sign convention for
that vector beside the drawing \citep[cote~78, scans~93, 95--96]{GrothCote78}.

\section{The integral rings and their exceptional fibers}
The order calculation singles out an open subscheme.
To determine its thickness we must keep the original equations.
For the multiplicities of \(\Psi_n\) even at primes removed by
the open condition, see Proposition~\ref{rf:prop-trace-reduction-exact}.

\begin{proof}[Proof of the parameter-ring assertion in Theorem~\ref{rf:thm-period-rings}]\label{rf:thm-period-rings:proof}
Lemmas~\ref{rf:lem-period-open} and~\ref{rf:lem-period-primitive} identify the representing scheme with \(D(g_n)\subset\Spec R_n\). Define a positive integer
\[
 N_n=\begin{cases}
 1,&n\text{ an odd prime, or }n=4,\\
 2,&n=2p\text{ with }p\text{ an odd prime},\\
 n,&\text{otherwise}.
 \end{cases}
\]
We show that \(D(g_n)=D(N_n)\) inside \(\Spec R_n\).

At every prime ideal of \(R_n\), extend its residue field to an algebraic closure and apply Proposition~\ref{rf:prop-period-affine-orders}. A point in characteristic zero or in characteristic not dividing \(n\) always has affine order \(n\), so lies in \(D(g_n)\). Suppose its characteristic \(p\) divides \(n\), and write \(n=p^r m\) as in that proposition. If \(m>2\), the order \(m\) is smaller than \(n\). If \(m=1\) and \(p\) is odd, the order is \(p\), so equality with \(n\) holds exactly when \(n=p\). If \(m=2\), the order is \(2p\), so equality holds exactly when \(n=2p\). If \(p=2\) and \(m=1\), the order is four, so equality holds exactly when \(n=4\). Thus the points in \(D(g_n)\) are precisely those whose characteristic does not divide \(N_n\).

These are exactly the points of \(D(N_n)\). Both are open subschemes of the same scheme with its inherited structure sheaf. Their equality as open subsets is therefore equality as schemes, including nilpotents. Standard-open localization gives
\[
 R_n[1/g_n]\simeq R_n[1/N_n]=\Z[1/N_n,U]/(\Psi_n),
\]
with the same universal parameter. Finally \(\Psi_4=U\), so the case \(n=4\) is \(\Z\) with \(U=0\). This proves every case of~\eqref{rf:eq-period-rings}.
\end{proof}

\begin{proof}[Proof of the exceptional-fiber assertion in Theorem~\ref{rf:thm-period-rings}]\label{rf:thm-period-rings:proof-2}
For an odd prime \(p\), the reductions of \(\Phi_p\) and \(\Phi_{2p}\) are \((T-1)^{p-1}\) and \((T+1)^{p-1}\) by Lemma~\ref{rf:lem-period-cyclotomic-reduction}. Put \(e=(p-1)/2\). The identities
\[
 T^e(T+T^{-1}-2)^e=(T-1)^{p-1},\qquad
 T^e(T+T^{-1}+2)^e=(T+1)^{p-1}
\]
and~\eqref{rf:eq-period-trace} imply
\[
 \overline{\Psi_p}(U)=(U-2)^e,\qquad
 \overline{\Psi_{2p}}(U)=(U+2)^e.
\]
The substitution into \(\F_p[T,T^{-1}]\) is injective by the same leading-term argument as in Lemma~\ref{rf:lem-period-trace}. These are equalities of polynomials, so they give the full quotient rings in~\eqref{rf:eq-period-prime-fibre} and~\eqref{rf:eq-period-twice-fibre}, not only their sets of points. For \(p\geq5\), \(e\geq2\), which gives the stated nilpotents.

For \(n=4\), Theorem~\ref{rf:thm-period-rings} gives \(B_4=\Z\) and \(\alpha=0\). In characteristic two,
\[
 u_0(x,y)=(1+y,x),\qquad u_0^2(x,y)=(x+1,y+1),\qquad u_0^4=\id.
\]
The square is not the identity, so the order is four. Proposition~\ref{rf:prop-period-affine-orders} and the localization proved in Theorem~\ref{rf:thm-period-rings} exclude every other prime divisor of \(n\). This proves the final assertion as well.
\end{proof}

\Needspace{5\baselineskip}
\begin{example}\label{rf:ex-period-small-rings}
The first parameter rings are
\[
 \begin{aligned}
 B_3&=\Z\ (U=-1),& B_4&=\Z\ (U=0),\\
 B_5&=\Z[U]/(U^2+U-1),& B_6&=\Z[1/2]\ (U=1).
 \end{aligned}
\]
In particular \(B_5\otimes\F_5\simeq\F_5[\epsilon]/(\epsilon^2)\) with \(U=2+\epsilon\).
\end{example}
\begin{proof}\label{rf:ex-period-small-rings:proof}
The values of \(F_3,F_4,F_5,F_6\) in~\eqref{rf:eq-period-recurrence} and Proposition~\ref{rf:prop-period-factorization} give
\(\Psi_3=U+1\), \(\Psi_4=U\), \(\Psi_5=U^2+U-1\) and \(\Psi_6=U-1\).
Apply Theorem~\ref{rf:thm-period-rings}. Modulo five, \(U^2+U-1=(U-2)^2\), which gives the last assertion. The nilradical is the line \(\F_5\epsilon\), generated by
any of its four nonzero elements. The quotient to the residue
field induces a bijection on geometric points. The length-two
fiber still has a nonzero square-zero direction.
\end{proof}

\paragraph{Exactness on the two residues.}\label{rf:par-exact-residue}
In cote~70, scan~68 \citep{GrothCote70}, the inserted inequalities
exclude every earlier positive return. There \(\alpha\) belongs
to \(s_1s_2\) and \(\beta\) to \(s_0s_1\), so they are respectively
\(\alpha_1,\alpha_0\) here. The compilation proves the exact
order-\(m\) criterion \(\Psi_m=0\) for \(m\geq3\) over fields
of characteristic zero and for \(m=3,4,5\) over any nonzero
ring \citep[Theorems~66.3--66.4, pp.~340--342]{Hua2026}.
The manuscript's semicyclotomic polynomial corresponds in this
reading to \(\Psi_m\). Our \(F_m\) tests the return at \(m\)
and has the factorization \eqref{rf:eq-period-factorization}.
In positive characteristic \eqref{op:eq-wild} gives the exact
order at every parameter. In particular, if the two roots
of \(X^2-\alpha_iX+1\) coincide at \(1\), the cubic has a triple
root. The order is then four in characteristic two and the
characteristic in odd characteristic. At a double root \(-1\)
in odd characteristic \(p\) the order is \(2p\).
For distinct roots the order is the multiplicative order of
either one, allowing infinity. These alternatives apply separately
to both residues.

\paragraph{The pentagon and its star.}\label{rf:par-pentagon-star}
The three-edge displacement is \(P_{i+3}-P_i=(1+\alpha)(P_{i+2}-P_{i+1})\),
by the recurrence of the edge vectors in the proof of
Proposition~\ref{rf:prop-chord}. Thus the coefficient \(a\)
of the middle edge is \(1+\alpha\). In this coordinate the four
primitive equations of Example~\ref{rf:ex-period-small-rings}
have left sides \(a,\ a-1,\ a^2-a-1,\ a-2\). The last one
illustrates the role of the open condition. At \(\alpha=1\)
we have \(\Psi_6=0\), but the other factor in
\(F_6=(U+1)(U-1)\) takes the value \(2\). In characteristic two
the hexagon has become a triangle.

What does the other root of the golden quadratic represent?
Doubling the step replaces the linear part by its square.
The new frame \(P_0,P_2,P_{-2}\) has determinant
\((1+\alpha)^2-1=1+\alpha\) when \(\alpha^2+\alpha=1\).
This is a unit, with inverse \(\alpha\).
The trace of the square is \(\alpha^2-2=-1-\alpha\).
Over a field of characteristic zero the two traces distinguish
the marked polygons even though the vertices agree
(Proposition~\ref{c22:stellar-powers}).
Over \(\F_5\) both traces are \(2\). Over the full fiber the
step change sends \(2+\epsilon\) to \(2-\epsilon\).
Thus it fixes the geometric point and acts by \(-1\) on its
tangent line.

\paragraph{How far does the parabolic orbit lift?}
\label{rf:par-lift}
Let \(p\) be odd and \(e=(p-1)/2\). The orbit on the parabola
at \(\alpha=2\) closes after \(p\) steps. To see the exponent
in \eqref{rf:eq-period-prime-fibre} directly on its vertices,
put \(\alpha=2+s\) and write \(P_i=(x_i,x_{i-1})\), with
\(x_{-1}=x_0=0\). The recurrence for the first coordinate gives
\[
 \sum_{i\ge0}x_i z^i
 =\frac{z}{(1-z)((1-z)^2-sz)}
 =\sum_{j\ge0}\frac{s^j z^{j+1}}{(1-z)^{2j+3}} .
\]
This is a formal identity over \(\Z[s]\).
Taking coefficients gives the polynomial
\begin{equation}\label{rf:eq-parabolic-lift}
                x_i=\sum_{0\le j<i}\binom{i+j+1}{2j+2}s^j .
\end{equation}
At \(s=0\) it gives the triangular numbers of scan~101.
For \(i=p,p-1\) and \(j<e\), the numerator of the binomial
coefficient contains a factor \(p\), while \((2j+2)!\) is prime
to \(p\). For \(j=e\), the coefficient of \(T^{p+1}\) in
\((1+T)^{p+a}\) is \(a\) modulo \(p\) for \(a=e+1,e\),
since \((1+T)^p=1+T^p\). Consequently in \(\F_p[s]^2\)
\[
                     P_p\equiv s^e(e+1,e)\pmod {s^{e+1}} .
\]
The two coordinates vanish modulo \(s^e\).
The coefficient of their difference at the next order is \(1\).
In particular the length-two fiber for \(p=5\) can be seen
by following a single vertex. Modulo \(s^3\) the fifth vertex
is \(s^2(3,2)\). The full closure ideal agrees with the ideal
of that return by Lemma~\ref{rf:lem-period-closure} and its proof.

\section{The exact period without a determinant condition}
\label{rf:sec-two-periods}

Over a field, dropping unimodularity adds just the
two-line polygon of Corollary~\ref{rf:cor-strip} in odd
characteristic. Over rings it also adds a family of squares
in characteristic two, invisible to field tests.

Let \(\mathcal Q_n(A)\) classify the framed pairs of
Proposition~\ref{rf:prop-inv}, requiring \(g^n=\id\) over
\(A\) and exact order \(n\) on every geometric fiber.
In particular we retain the frame even when we forget the
determinant condition. Write \(B_n\) for the ring of
\eqref{rf:eq-period-rings}, and \(U\) for its universal
parameter.

\begin{theorem}[The two determinant branches at exact period]
\label{rf:thm-two-periods}
For \(n\geq3\), the functor \(\mathcal Q_n\) is represented by
the spectrum of
\begin{equation}\label{rf:eq-two-periods}
 C_n=B_n[\beta]/\bigl(\beta(U+2),\ \beta(\beta+2)\bigr),
 \qquad \alpha=U-\beta.
\end{equation}
As a \(B_n\)-algebra this is
\[
  \begin{cases}
  \Z[\beta]/(2\beta,\beta^2),& n=4,\\
  B_{2p}\times\F_p,& n=2p,\quad p\text{ an odd prime},\\
  B_n,&\text{otherwise}.
  \end{cases}
\]
On the extra component for \(n=2p\), \(U\) maps to \(-2\)
and \(\beta\) to \(-2\). The first projection there and the
quotient by \(\beta\) at \(n=4\) recover the unimodular family.
\end{theorem}
\sourcecredit{This extends the pinned determinant-one
calculation of GPT-6 Astra (OpenAI), ChatGPT Pro mode,
\citep[Theorem~A, p.~3, proofs pp.~15--16]{RegularFigures2026}.
The other determinant branch is set apart there on pp.~2 and
34. We use Theorem~\ref{rf:thm-period-rings} here for that
calculation and \eqref{rf:eq-chart-change} for the extension.
The comparison concerns the pinned problem throughout.}

\begin{proof}\leavevmode\phantomsection
\label{rf:thm-two-periods:proof}
By \eqref{rf:eq-chart-change}, both period requirements
are exactly the requirements for \(u_t\) in
Definition~\ref{rf:def-period-functor}. Thus the map
\((\alpha,\beta)\mapsto(t,\beta)\), with \(t=\alpha+\beta\),
lands over \(\mathcal P_n\). In the new coordinates
\(\alpha\beta=0\) reads \(t\beta=\beta^2=-2\beta\).
Conversely these equations give \eqref{rf:eq-inv-ring}
with \(\alpha=t-\beta\), so the construction is invertible
and commutes with every base change. This proves
\eqref{rf:eq-two-periods}.

To determine the extra part it suffices to compute
\(B_n/(U+2)\). The strip formulas for \(u_{-2}\)
in the proof of Proposition~\ref{rf:prop-chord} are integer identities.
On a nonzero ring \(A\) no odd power fixes the origin.
The power \(2m\) fixes it precisely when \(m\cdot1_A=0\),
and then fixes the other two frame points by commutation.
In a residue field of positive characteristic \(p\) the
period is exactly \(2p\), including \(p=2\). It is infinite
in characteristic zero. It follows that
\[
 B_n/(U+2)\simeq
 \begin{cases}
   \F_p,& n=2p\text{ for a prime }p,\\
   0,&\text{otherwise}.
 \end{cases}
\]
Indeed, for \(n=2p\) closure over \(A\) itself forces
\(p\cdot1_A=0\), and this suffices for both conditions.
Thus the quotient represents exactly the functor of
\(\F_p\)-algebras, with no possible thickening. In the
other cases there is no nonzero target ring.

Modulo the monic relation \(\beta^2=-2\beta\), the algebra
is free on \(1,\beta\) before imposing \((U+2)\beta=0\).
The latter relation kills precisely
\((U+2)B_n\beta\), an ideal already stable under \(\beta\).
Hence
\[
              C_n=B_n\oplus (B_n/(U+2))\beta
\]
as a module. For \(n=4\) we have \(U=0\) and \(B_4=\Z\),
giving the asserted square-zero extension. For \(n=2p\)
with \(p\) odd, two is invertible in \(B_n\). The maps
\(\beta\mapsto0\) and \(\beta\mapsto-2\) now give the
product decomposition by the Chinese remainder theorem,
the second map reducing \(B_n\) modulo \(U+2\).
In particular over a disconnected base the second family
can occupy just an open and closed part.
\end{proof}

\begin{example}[A square invisible to field tests]
\label{rf:ex-tilted-square}
Put \(A=\F_2[\epsilon]/(\epsilon^2)\),
\(\alpha=\beta=\epsilon\). Then \(t=0\) and
\[
        g(x,y)=(1+y+\epsilon x,(1+\epsilon)x).
\]
Its fourth power is the identity and its reduction has
period four, yet \(\det g=1+\epsilon\).
Taking instead \(\alpha=0,\ \beta=\epsilon\) gives the
same reduction and still solves both involution equations.
But then \(t=\epsilon\), so \(F_4(t)=\epsilon\ne0\).
The second list does not close over \(A\).
This separates the extra direction in the period scheme
from an arbitrary direction in the scheme of pairs.
\end{example}

The program \path{verify_polygon_involutions.py} enumerates
possible images of the third frame point over
\(\Z/m\Z\) for \(2\leq m\leq64\) and over
\((\Z/m\Z)[\epsilon]/(\epsilon^2)\) for \(2\leq m\leq9\).
It tests the two involution equations, eligible points, the
change of chart and the conic on sides. It compares direct
returns and orders in all residue fields with the above
description, including the idempotents in the product case.
\section{When vertices or sides coincide}
\label{rf:sec-period-incidence}

How much of a polygon survives reduction? On cote~78,
scans~25--27, Grothendieck anticipates a smaller polygon
at exceptional primes. On scans~102--108 he asks for the
quotient through which the realization then factors.
In a family there is a further question. Two sections that
coincide over a residue field may already separate at the
first infinitesimal neighborhood, or agree much longer.
The following equations record the entire locus of agreement.

Keep \(g,b,t\) from \S\ref{rf:sec-polygon-frame}. Label
the vertices by \(P_i\) and their successive side lines by
\(a_i=P_iP_{i+1}\) for \(i\in\mathbb Z\).
Write \(F_d=F_d(t)\) with \(F_0=0\) and \(F_{-d}=F_d\).
The alternate signs for negative indices in
\S\ref{rf:sec-bezout-source-repair} give identical ideals
and adjacent products. For an equality or an incidence, its
ideal in \(A\) cuts out the closed subscheme of \(\Spec A\)
on which it holds. Thus passage to a quotient by an ideal
\(J\) enforces the condition precisely when \(J\) contains
the indicated ideal.

\begin{theorem}[Vertex, side and incidence ideals]
\label{rf:thm-incidence-ideals}
For every commutative base ring and \(d=i-j\),
\[
\begin{array}{c|c}
 \text{condition} & \text{ideal}\\ \hline
 g^d=\id,\quad P_i=P_j,\quad a_i=a_j
     & (F_d)\quad\text{for each condition}\\
 P_i\in a_j & (F_dF_{d-1}).
\end{array}
\]
The two factors in the second row are comaximal. This row describes
the disjoint union of the loci \(P_i=P_j\) and \(P_i=P_{j+1}\).
More generally for positive \(r,s\), already over \(\Z[U]\),
\begin{equation}\label{rf:eq-period-gcd}
           (F_r(U),F_s(U))=(F_{\gcd(r,s)}(U)).
\end{equation}
\end{theorem}
\sourcecredit{Grothendieck, cote~78, scans~102--110 and
112--114 \citep{GrothCote78}. Theorem~42.1 of the compilation \citep[pp.~209--210]{Hua2026} supplies the
vertex coordinates and closure criterion on the unimodular
branch. We pass to both determinants and impose the conditions
over all quotient rings to keep the multiplicities.}

\begin{proof}\leavevmode\phantomsection
\label{rf:thm-incidence-ideals:proof}
In any quotient, \(P_i=P_j\) says that \(g^d\) fixes \(P_0\).
It then fixes the frame by commutation. By
\eqref{rf:eq-chart-change} and Lemma~\ref{rf:lem-period-closure}
this is equivalent to \(F_d=0\). The assertion at \(d=0\)
is immediate and inversion handles negative powers.
Two ideals contained in exactly the same ideals are equal,
as one sees by testing each of the two ideals itself.
Likewise \(u_U^r=u_U^s=\id\) is equivalent to
\(u_U^{\gcd(r,s)}=\id\) by the integer B\'ezout identity.
This proves \eqref{rf:eq-period-gcd} and gives
\[
           (F_d,F_{d-1})=A,\qquad
           (F_{d-1},F_{d+1})=A ,
\]
using \(F_1=F_2=1\), also when one index is zero.

By the last assertion of \S\ref{rf:sec-chart},
the affine coordinates in the original frame are
\begin{equation}\label{rf:eq-both-vertices}
        P_d=b^{d+1}(F_d F_{d+1},F_{d-1}F_d).
\end{equation}
Indeed \(T_\beta\) leaves the first two homogeneous
coordinates unchanged. On the unimodular branch the formula
also follows by taking \(X_d=F_dF_{d+1}\).
Proposition~\ref{rf:prop-bezout-conventions} gives
\(X_d-UX_{d-1}+X_{d-2}=1\), and \(X_{-1}=X_0=0\).
These are the initial values and the affine recurrence for
the first coordinate. In particular the matrix of \(g^d\)
has translation column \(P_d\) and linear columns
\(P_{d+1}-P_d,P_{d-1}-P_d\), fixing the indices of
the matrix on scan~112.

Translate the incidence by \(g^{-j}\). It becomes
\(P_d\in a_0\), so the second coordinate must vanish.
As \(b\) is a unit we obtain the product ideal in the table.
For equality of the lines require both \(P_d,P_{d+1}\)
on \(a_0\). These sections span \(a_d\) over every quotient.
Indeed their difference is a column of an invertible linear
map, so if horizontal its first entry is a unit. The joint
ideal is therefore
\[
     (F_dF_{d-1},F_dF_{d+1})
             =F_d(F_{d-1},F_{d+1})=(F_d).
\]
Finally comaximality identifies the product with the
intersection and the two closed subschemes are disjoint.
\end{proof}

\paragraph{What reflection of incidence implies.}\label{rf:reflection-incidence}%
In the initial definition on cote~78, scans~51--53
\citep{GrothCote78}, the affine group preserves the polygon in
the plane. Preservation of the ambient plane alone would impose
no condition. Suppose a cycle of size at least three, possibly
infinite, is realized by points and lines with incidence in both
directions. Two vertices with equal images would have identical
sets of incident edges, hence would coincide. Likewise each edge
is determined by its endpoints and these now determine its line.
In a digon both edges have the same endpoints. They may go to
the same line through two distinct points while still reflecting
incidence. See \citet[K78-04, P51 and S53]{IVK78Forms} and
\citet[items~2263 and 2271]{IVMarkedDossier}. For orbits admitting
only a cyclic action, \eqref{rf:eq-cyclic-side} explains why
reflection of incidence needs a separate test.

\paragraph{The quotient on the image.}\label{rf:par-quotient}
Over a field let the original index period be \(N\), finite
or infinite, and let \(m\) be the actual order of \(g\),
possibly infinite. Identify subscripts exactly when their
difference belongs to the kernel of \(d\mapsto g^d\).
Apply this same equivalence to sides. It respects both flag
changes, since these exchange endpoints on one side or the
two sides at one vertex. The table shows that the resulting
polygon has all and only the geometric incidences. Each
vertex has two incident sides and each side has two vertices.
The numbers of vertices and sides and the order of the
rotation group are all \(m\).

An affine automorphism preserving the vertex and side sets
preserves this cycle or doubly infinite path. Its effect on
one flag determines it combinatorially, and the frame makes
the affine extension unique. Thus the image of the dihedral
action is the entire affine automorphism group of the pair
of sets. Injectivity on either vertices or sides is equivalent
to faithfulness on rotations and on the whole group. Indeed
an element reversing orientation cannot act trivially since
it would make \(g=g^{-1}\), impossible for a spanning orbit.
These conditions are also equivalent to reflection of
incidence. If a pair of different labels has the same image,
choose a side incident with one of those vertices and
not the other, or use the dual argument for sides.

For finite \(N\) the intermediate labeled quotients through
which the realization factors are exactly
\[
                         m\mid d\mid N .
\]
They come from reducing both sorts of indices modulo \(d\),
and only \(d=m\) gives a faithful image. For integer indices
and finite \(m\), all finite multiples of \(m\) are available.
For infinite \(m\) no finite quotient works. This supplies
the factorization requested at the end of scan~107.
For its universal property on flags, including the case of
infinite source, see the argument following
Theorem~\ref{io:thm-contour-classification} in
\hyperref[io:contour-covering]{Maps between two polygons}.
In using scan~105 the difference witnessing a repetition
has to be nonzero in the source index group.

\paragraph{Specialization.}
Suppose the base is a localization of the ring of integers
of a number field and the framed family has period \(N\)
generically, with \(N\) finite. Closure persists because the
base injects into the fraction field. Each \(F_{N/\ell}(t)\)
for \(\ell\) prime dividing \(N\) is nonzero and is a unit away
from finitely many primes. Their product cuts out all the
places of period loss. The frame persists there, so the
preceding quotient describes every exceptional image.
For example \(u_1\) over \(\Z\) has order six since
\(F_6(1)=0,\ F_3(1)=2,\ F_2(1)=1\). Modulo two it
traverses a triangle twice. Over \(\Z/4\Z\) the third
power still differs from the identity.

\subsection{The multiplicity of a return}
\label{rf:sec-order-thickness}
The underlying polygon records when the first collision
occurs. For its multiplicity we distinguish the full return
equation \(F_d\) from a single cyclotomic factor \(\Psi_d\).
In characteristic \(p\) write \(d=Ph\), with \(P=p^r\),
\(r\geq0\), \(p\nmid h\). The following formulas are in
\(\F_p[U]\).

\begin{proposition}\label{rf:prop-order-thickness}
The polynomial \(F_h\) is separable, with neither \(2\)
nor \(-2\) a root. One has
\[
 F_d=F_h^P
 \begin{cases}
  (U-2)^{(P-1)/2},&p\ne2,\ h\ \text{odd},\\
  (U^2-4)^{(P-1)/2},&p\ne2,\ h\ \text{even},\\
  1,&p=2,\ P=1,\\
  U^{P/2-1},&p=2,\ P>1 .
 \end{cases}
\]
\end{proposition}
\begin{proof}\leavevmode\phantomsection
\label{rf:prop-order-thickness:proof}
Pull back by \(U=T+T^{-1}\). At a nonzero \(\eta\)
over the algebraic closure, the pullback of
\(U-(\eta+\eta^{-1})\) is
\((T-\eta)(T-\eta^{-1})/T\). Thus orders of vanishing
double at \(\eta=\pm1\), and are unchanged elsewhere.
By \eqref{rf:eq-period-odd-factor} and
\eqref{rf:eq-period-even-factor} the pullback of \(F_d\)
is, up to a power of \(T\),
\[
             \frac{(T^h-1)^P}{T^{\gcd(d,2)}-1}.
\]
The roots of \(T^h-1\) are simple. For \(d=h\) the denominator
removes precisely the roots fixed by inversion. At the other
roots the multiplicity for \(d=Ph\) is \(P\).
For \(p\ne2\) each fixed root present has remaining order
\(P-1\) upstairs. In characteristic two there is one fixed
root and for even \(d\) it has remaining order \(P-2\).
Divide these orders by two. This gives all the factors since
every trace lifts and the polynomials are monic.
\end{proof}

For example, over \(\F_2\) the full return equation at twelve
is \(F_{12}=U(U+1)^4\). Near \(U=1\), return after three,
six and twelve steps therefore cuts out successively
\[
         U+1=0,\qquad (U+1)^2=0,\qquad (U+1)^4=0.
\]
At \(t=1+\epsilon\) in
\(\F_2[\epsilon]/(\epsilon^4)\) the global order is twelve,
since neither the sixth nor the fourth power is the identity.
On the reduced fiber the image is a triangle. The same three
ideals govern coincidence of the corresponding side lines.

\subsection{A divisibility consequence for Lehmer sequences}
\label{rf:sec-lehmer}
With the conventions of \citet[\S18.5(i), (18.5.2) and
(18.5.4)]{rfDLMF18}, the positive-index polynomials are
\(F_{2m}=U_{m-1}(U/2)\), \(F_{2m+1}=W_m(U/2)\), of the
second and fourth kinds respectively. These equalities follow
from the two Laurent formulas above. We use the resulting
integral polynomials also when two is not a unit.

For another interpretation, let \(X=(\lambda+\eta)^2\)
and \(Q=\lambda\eta\) for two indeterminates. Put
\(e_d=\lfloor(d-1)/2\rfloor\) and define
\[
 L_d(X,Q)=Q^{e_d}F_d((X-2Q)/Q)\quad(d\geq1).
\]
This is a homogeneous polynomial with integer coefficients
since \(F_d\) has degree \(e_d\). For odd and even \(d\)
respectively it equals
\[
 \frac{\lambda^d-\eta^d}{\lambda-\eta},
 \qquad
 \frac{\lambda^d-\eta^d}{\lambda^2-\eta^2}.
\]
Indeed \(T=\lambda/\eta\) gives
\(T+T^{-1}=(X-2Q)/Q\), so the assertion follows from
\eqref{rf:eq-period-odd-factor} and \eqref{rf:eq-period-even-factor}.
These quotients denote polynomial sums.

Li, Peruginelli and Sha \citep[pp.~3, 5--6,
Theorem~1.8, proof pp.~10--11]{rfLPS} prove strong
divisibility for Lehmer sequences over Dedekind domains.
They assume that the ratio of the two nonzero algebraic
elements is not a root of unity and the two principal ideals
of \(X,Q\) are coprime and not both the unit ideal.
The return equation gives the following ideal identity for
the polynomial values. It includes vanishing terms, needs
no choice of roots, and allows nilpotents in the base.

\begin{corollary}\label{rf:cor-lehmer}
Let \(A\) be any commutative ring and \(X,Q\in A\) generate
the unit ideal. For \(r,s\geq1\) and \(d=\gcd(r,s)\),
\[
           (L_r(X,Q),L_s(X,Q))=(L_d(X,Q)).
\]
\end{corollary}
\begin{proof}
Localize at any maximal ideal. If \(Q\) becomes a unit, use
\eqref{rf:eq-period-gcd} with \(U=(X-2Q)/Q\). Otherwise \(X\)
is a unit and \(L_j(X,Q)\equiv X^{e_j}\pmod Q\) by monicity,
so each term is a unit in the local ring. The ideals agree
at every maximal ideal, hence agree in \(A\).
\end{proof}

The ideal condition on the inputs matters. With \(X=Q=2\)
in \(\Z\) we get \(L_3=0\) and \(L_4=-2\), although
\(L_1=1\). This argument concerns divisibility only and gives
no primitive-divisor assertion.

The tests in \path{verify_polygon_collisions.py} compare
vertex differences and line determinants for both branches
over every \(\Z/m\Z\) with \(2\leq m\leq30\). They check
the ideal identity there for indices up to 32, and the
multiplicity formula as a polynomial through
index \(96\) in characteristics \(2,3,5,7,11,13\).

\section{Why both order conditions are necessary}\label{rf:sec-period-scope}
The following examples locate the exact boundary of the functor in Definition~\ref{rf:def-period-functor}.

\Needspace{5\baselineskip}
\begin{example}\label{rf:ex-period-nilpotent-scope}
Geometric exactness alone does not imply global closure. For
\(A=\Q[\epsilon]/(\epsilon^2)\) and \(\alpha=-1+\epsilon\), every geometric fiber of \(u_\alpha\) has exact order three, but \(u_\alpha^3\ne\id\) over \(A\).
\end{example}
\begin{proof}\label{rf:ex-period-nilpotent-scope:proof}
Every map from \(A\) to a field kills \(\epsilon\). The specialized parameter is \(-1\), where \(F_3(-1)=0\), so Lemma~\ref{rf:lem-period-closure} gives an order dividing three. The map is not the identity because it sends \((0,0)\) to \((1,0)\). Its order is therefore three. Over \(A\), however, \(F_3(\alpha)=\alpha+1=\epsilon\ne0\), so Lemma~\ref{rf:lem-period-closure} gives \(u_\alpha^3\ne\id\).
\end{proof}

\Needspace{5\baselineskip}
\begin{example}\label{rf:ex-period-disconnected-scope}
Exact order over a ring does not imply exact order on every geometric fiber. For \(A=\Q\times\Q\) and \(\alpha=(-1,1)\), the affine transformation \(u_\alpha\) has exact order six over \(A\), while its two components have orders three and six. Thus \(\alpha\notin\mathcal P_6(A)\), although \(u_\alpha^6=\id\).
\end{example}
\begin{proof}\label{rf:ex-period-disconnected-scope:proof}
The parameter \(-1\) has order three by Example~\ref{rf:ex-period-nilpotent-scope}. At \(\alpha=1\), the polynomial \(F_6=U^2-1\) vanishes, whereas \(F_1=F_2=1\) and \(F_3(1)=2\) do not. Lemma~\ref{rf:lem-period-closure} gives exact order six. The order over a product ring is the least common multiple of the component orders, so it is six. The first component violates the geometric condition in Definition~\ref{rf:def-period-functor}.
\end{proof}

\subsection{The conic and the side lines}\label{rf:sec-side-conic}
Why should the vertex incidence test be so short? In the
unimodular family a side meets the canonical conic in just its
two endpoints, even when the conic splits. Recall
\(f_\alpha=x^2+y^2-\alpha xy-x-y\) from \eqref{rf:eq-chord-conic}.
The invariance under the two involutions and the normalization
on edges are Grothendieck's \citep[cote~78, scans~97--98]{GrothCote78}.
The change \(z_0=x+y,\ z_1=y,\ b_0=\alpha+2\) identifies this
polynomial with \eqref{rf:eq-ring-invariant-quadric} for \(m=2\).
Every side has the parametrization
\(P_i+t(P_{i+1}-P_i)=u_\alpha^i(t,0)\), so over every base
\begin{equation}\label{rf:eq-side-conic}
        f_\alpha\bigl(P_i+t(P_{i+1}-P_i)\bigr)=t(t-1).
\end{equation}
The two factors generate the unit ideal together.
Thus the intersection is a disjoint union of two sections.
This gives a geometric explanation of the two incidence factors
in Theorem~\ref{rf:thm-incidence-ideals}. For the difference
between invariance and merely passing through all the vertices
see Proposition~\ref{c23:quadratic-kernel} and
\eqref{c23:eq-kernel-change}.

In the line at infinity the equation is \(X^2-\alpha XY+Y^2=0\).
Its discriminant is \(\alpha^2-4\). The polar matrix of the
completed conic has determinant \(-2(\alpha+2)\).
In particular, when two is invertible, the two double directions
have quite different meanings \citep[cote~78, scans~99--101]{GrothCote78}.
For \(\alpha=2\) the coordinates \(v=x-y,\ w=x+y\) of
Proposition~\ref{rf:prop-chord} give \(V^2=WZ\) in the projective
plane. This is smooth, since the partial derivatives
\(2V,-Z,-W\) have no common projective zero. The line \(Z=0\)
is tangent at \([0:1:0]\).
For \(\alpha=-2\), the two factors are \(X+Y\) and \(X+Y-Z\).
The affine lines are disjoint. Their closures meet at
\([1:-1:0]\), the singular point. This last description still
works in characteristic two, where the orbit is a square.
For the general smoothness test in characteristic two see
Proposition~\ref{rf:prop-ring-quadric-loci}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=5.1mm,y=5.1mm,font=\footnotesize]
\begin{scope}[xshift=0mm]
 \node at (2,5.05) {\(\alpha=0\)};
 \foreach \i in {0,...,4}{
    \node[font=\scriptsize] at (\i,-.79) {\(\i\)};
    \node[font=\scriptsize] at (-.79,\i) {\(\i\)};
    \foreach \j in {0,...,4}{\fill[gray] (\i,\j) circle (.55pt);}}
 \foreach \i/\j/\k in {0/0/0,1/0/1,1/1/2,0/1/3}{
     \node[fill=black,text=white,circle,inner sep=0pt,minimum size=3.8mm]
          at (\i,\j) {\(\k\)};}
\end{scope}
\begin{scope}[xshift=34mm]
 \node at (2,5.05) {\(\alpha=1\)};
 \foreach \i in {0,...,4}{
    \node[font=\scriptsize] at (\i,-.79) {\(\i\)};
    \node[font=\scriptsize] at (-.79,\i) {\(\i\)};
    \foreach \j in {0,...,4}{\fill[gray] (\i,\j) circle (.55pt);}}
 \foreach \i/\j/\k in {0/0/0,1/0/1,2/1/2,2/2/3,1/2/4,0/1/5}{
     \node[fill=black,text=white,circle,inner sep=0pt,minimum size=3.8mm]
          at (\i,\j) {\(\k\)};}
\end{scope}
\begin{scope}[xshift=68mm]
 \node at (2,5.05) {\(\alpha=2\)};
 \foreach \i in {0,...,4}{
    \node[font=\scriptsize] at (\i,-.79) {\(\i\)};
    \node[font=\scriptsize] at (-.79,\i) {\(\i\)};
    \foreach \j in {0,...,4}{\fill[gray] (\i,\j) circle (.55pt);}}
 \foreach \i/\j/\k in {0/0/0,1/0/1,3/1/2,1/3/3,0/1/4}{
     \node[fill=black,text=white,circle,inner sep=0pt,minimum size=3.8mm]
          at (\i,\j) {\(\k\)};}
\end{scope}
\begin{scope}[xshift=102mm]
 \node at (2,5.05) {\(\alpha=-2\)};
 \foreach \i in {0,...,4}{
    \node[font=\scriptsize] at (\i,-.79) {\(\i\)};
    \node[font=\scriptsize] at (-.79,\i) {\(\i\)};
    \foreach \j in {0,...,4}{\fill[gray] (\i,\j) circle (.55pt);}}
 \foreach \i/\j/\k in {0/0/0,1/0/1,4/1/2,2/4/3,3/2/4,3/3/5,2/3/6,4/2/7,1/4/8,0/1/9}{
     \node[fill=black,text=white,circle,inner sep=0pt,minimum size=3.8mm]
          at (\i,\j) {\(\k\)};}
\end{scope}
\end{tikzpicture}
\caption{Four orbits in \(\F_5^2\). Read \(x\) along the bottom
and \(y\) up the left. A black disk labeled \(i\) is \(P_i\).
Each panel shows all the affine points of its conic. The first
three conics are smooth. In the last panel the even and odd
labels lie on the two lines \(x+y=0,1\), respectively.}
\label{rf:fig-five-conics}
\end{figure}

For example, Figure~\ref{rf:fig-five-conics} compares all four
possibilities over \(\F_5\). For \(\alpha=0\) the slopes at infinity
are \(2,-2\). For \(\alpha=1\) the discriminant of the direction
equation is the nonsquare \(2\). Translating by the center
\((1,1)\) gives \(X^2-XY+Y^2=1\), the norm-one group in
\(\F_{25}\). Thus the first two orbits exhaust the split and
nonsplit conics, of affine sizes \(4\) and \(6\), by the
multiplicative descriptions in \S\ref{rf:sec-chord}.
At \(\alpha=2\), substituting \(v=0,1,2,3,4\) in \(w=v^2\)
gives the orbit
\[
               (0,0),\ (1,0),\ (3,1),\ (1,3),\ (0,1).
\]
At \(\alpha=-2\) the formulas for \(P_{2m},P_{2m+1}\) in that
same proof run through all five points of each line.

\subsection{A polygon with a chosen isotropic direction}
\label{rf:marked-direction}

A square over \(\F_2\) has four distinct vertices. Its conic
meets the line at infinity in a doubled point. If we mark that
point, what order should we require of its slope?

This is the characteristic question left on cote~77, scan~15
\citep[scans~14--16]{GrothCote77}
\citep[K77-01, B5 and Q5]{IVMarkedReadings}
\citep[item~2012, problem~1004]{IVMarkedDossier}.
Keep the unimodular frame of \eqref{rf:eq-period-rotation}.
An isotropic direction has coordinates \([1:\zeta:0]\),
since the binary form cannot vanish at \([0:1]\) on any
fiber. Thus
\[
  \zeta^2-\alpha\zeta+1=0,\qquad
  X^2-\alpha XY+Y^2=(X-\zeta Y)(X-\zeta^{-1}Y).
\]
In particular \(\zeta\) is a unit. The linear part of the
rotation acts on \((1,\zeta)\) by \(\zeta^{-1}\).

\paragraph{Which characteristic condition?}\label{rf:marked-order}%
Let the affine rotation close over the base and have exact
order \(n\geq3\) on every geometric fiber. Marking one
direction gives the parameter ring
\begin{equation}\label{rf:eq-marked-order}
 B_n[T]/(T^2-UT+1)
       \simeq \Z[1/N_n,T]/(\Phi_n(T)),\qquad \zeta=T .
\end{equation}
Here \(N_n=1\) for an odd prime or for four, \(N_{2p}=2\)
for \(p\) an odd prime, and \(N_n=n\) otherwise. Indeed
Theorem~\ref{rf:thm-period-rings} gives the ring on the left
after adjoining the slope. Substituting \(U=T+T^{-1}\)
gives the right side by \eqref{rf:eq-period-trace}, with
inverse given by the same generator \(T\). The constant
term of \(\Phi_n\) is one, so this change loses no point.
For the integral calculation before localization see
Proposition~\ref{rf:prop-inversion-fiber}.

On this scheme the two directions are distinct in every
geometric fiber exactly where \(n\) is invertible. This is
also where the slope itself has order \(n\) in each fiber.
Indeed away from \(n\) the roots are primitive and distinct
from their inverses. At the remaining primes the only slopes
are \(1\) at \(n=p\), \(-1\) at \(n=2p\), and \(1\) at
\(n=4\) in characteristic two, by
Lemma~\ref{rf:lem-period-cyclotomic-reduction}.
The corresponding rings of the marked fibers are
\[
 \F_p[T]/((T-1)^{p-1}),\qquad
 \F_p[T]/((T+1)^{p-1}),\qquad
 \F_2[T]/((T-1)^2).
\]
Thus even the square gains an infinitesimal choice of marking.
Over \(\F_2[\epsilon]/(\epsilon^2)\) take \(\zeta=1+\epsilon\).
Its trace is zero. The linear part interchanges the coordinates,
but the square of the affine rotation translates by \((1,1)\).
Compare the two groups in Theorem~\ref{cp:exact}. This argument
does not impose a marking on the other determinant branch of
Theorem~\ref{rf:thm-two-periods}.

\paragraph{Projecting from the mark.}\label{rf:marked-pencil}%
There is a different open set on which we can use the pencil
of lines through the mark. For the completed conic
\[
       X^2+Y^2-\alpha XY-(X+Y)Z=0
\]
the divided discriminant on scan~14 is \(-(\alpha+2)\)
in the convention there. Since \(\alpha+2=(1+\zeta)^2/\zeta\),
smoothness asks only that \(1+\zeta\) be a unit.
Thus in odd characteristic one can project even at the
double direction \(\zeta=1\). This distinguishes the two
discriminants beside the opening of scan~15
\citep[items~2009--2010 and 2019]{IVMarkedDossier}.

Use the basis of scan~16
\[
 f_1=e_1+\zeta e_2,\qquad f_2=e_1+(1-\zeta)e_3,\qquad
 f_3=e_3 .
\]
Its determinant is \(-\zeta\), so the inverse needs no
division by \(\zeta-1\). In the row marked NB one obtains
\[
 e_1=f_2+(\zeta-1)f_3,\qquad
 e_2=\zeta^{-1}(f_1-f_2)+(\zeta^{-1}-1)f_3,\qquad e_3=f_3 .
\]
This fixes the indices and sign for the displayed basis
\citep[K77-01, S7--S8]{IVMarkedReadings}
\citep[scan~16]{IVMarkedCorrections}
\citep[item~2020]{IVMarkedDossier}.
In coordinates \([a:b:c]\) in this basis the equation becomes
\[
      \zeta b^2-bc-(1+\zeta)ac=0 .
\]
For \(1+\zeta\) invertible the line of the pencil indexed by
\([b:c]\) gives the point
\[
 [\zeta b^2-bc:(1+\zeta)bc:(1+\zeta)c^2].
\]
This is an invertible linear change of the three quadratic
monomials in \(b,c\), so the displayed parametrization is
an isomorphism onto the conic. It takes \([1:0]\) to the
mark, the tangent member of the pencil. The line at infinity
has parameter \([1:\zeta-1]\) since \(Z=(1-\zeta)b+c\).
Only the affine coordinate \(b/c\) of this last member
requires the further inversion of \(\zeta-1\).

On scan~20 the tangent equation \(c=0\) reads
\[
             Z=(1-\zeta)(X-\zeta^{-1}Y).
\]
Indeed the middle polar coefficient at the mark is
\(-\alpha+2\zeta\), and the common factor removed is
\(1+\zeta\). The cancellation therefore requires
\(\zeta\ne-1\) in every fiber. These computations explain
the final equation despite the extra multiplier and the
equality sign in the intermediate lines
\citep[scan~20]{GrothCote77}
\citep[K77-02, U20 and S20a]{IVMarkedReadings}
\citep[scan~20]{IVMarkedCorrections}
\citep[items~2029 and 2032]{IVMarkedDossier}.
Writing \(D=\langle f_1\rangle\subset H=\langle f_1,f_2\rangle
\subset E\), a member other than the tangent is a splitting
of \(E/D\to E/H\). The vector \(f_3\) gives the origin.
Thus \(b/c\) is the coordinate on
\(\operatorname{Hom}(E/H,H/D)\) envisaged on that sheet.

\paragraph{Fixing the divisor.}\label{rf:marked-divisor}%
The cancelled outline on scans~16--17 asks about automorphisms
of a projective line fixing a divisor given by two sections
\citep[scans~16--17]{GrothCote77}
\citep[K77-01, A6]{IVMarkedReadings}.
For disjoint sections these form a torus
\citep[item~2011]{IVMarkedDossier}. The distinction at a
collision is whether the entire divisor is fixed pointwise.
Locally put the sections at \(0,\rho\) in an affine coordinate
\(z\), with divisor \(z(z-\rho)=0\). Such a chart exists locally
by choosing a third point off the two in the residue field and
lifting it. A transformation fixing zero has the form
\(z\mapsto az/(1+tz)\). Its restriction to the divisor is
the identity exactly when \(a=1+\rho t\), by comparison
on the free basis \(1,z\). In this case the denominator is a
unit on the divisor since \(a\) is a unit. Composition gives
\(t+s+\rho ts\). This is the smooth commutative group
\(U_\rho\) of Theorem~\ref{std:thm-divisor-torsor}.
At \(\rho=0\) one obtains the additive group. Fixing just
the coincident sections would leave \(a\) arbitrary.
This verifies the group assertion in the cancelled passage
for restriction to the divisor, leaving the unfinished
classification there separate.

\section{Invariant quadrics and their distinct degeneration loci}\label{rf:sec-ring-quadrics}
Grothendieck normalizes the invariant quadratic form by its values
at a vertex and an edge vector \cite[cote~72, scans~45--48]{GrothCote72}.
What can this form detect about the figure?
Its two determinants measure degeneration of the polar pairings.
Smoothness in characteristic two requires a further distinction.
Face incidence has its own test in Proposition~\ref{rf:prop-ring-faithful-open}.

We first work in the affine chart. Theorem~\ref{awc:thm-ambient-invariants}
identifies its polynomials with homogeneous forms and describes what
happens on passing to the hyperplane at infinity. Throughout, invariance
means equality of polynomials. Testing values on the points of a finite
field could lose coefficients.

Use the direction basis \(a_0,\ldots,a_{m-1}\) of \eqref{rf:eq-ring-normal-form}, with origin \(e_0\), and coordinates \(z_0,\ldots,z_{m-1}\). Set
\[
 b_i=\alpha_i+2,\qquad c_0=1,\qquad c_j=\prod_{i=0}^{j-1}b_i,
 \qquad B=\prod_{j=0}^{m-1}c_j.
\]
For a list of length \(k-1\) let its continuant be
\begin{equation}\label{rf:eq-ring-continuant}
 D_0=1,\quad D_1=2,\quad
 D_k(b_0,\ldots,b_{k-2})=2D_{k-1}-b_{k-2}D_{k-2},
\end{equation}
where the shorter terms use the corresponding initial sublists.

\Needspace{5\baselineskip}
\begin{proposition}\label{rf:prop-ring-invariant-quadric}
Over every commutative ring the invariant polynomials of degree at most two under \eqref{rf:eq-ring-normal-form} are exactly \(R\cdot1+R\cdot f\), where
\begin{equation}\label{rf:eq-ring-invariant-quadric}
 q(z)=\sum_{i=0}^{m-1}c_i z_i^2-\sum_{i=0}^{m-2}c_{i+1}z_i z_{i+1},
 \qquad f(z)=q(z)-z_0.
\end{equation}
Those vanishing on the vertex orbit are exactly \(R\cdot f\). If \(H\) is the polar matrix of \(q\) and \(K\) that of \(F(t,z)=q(z)-tz_0\), then
\begin{equation}\label{rf:eq-ring-quadric-determinants}
 \det H=B D_m(b_0,\ldots,b_{m-2}),\qquad
 \det K=-B D_{m-1}(b_1,\ldots,b_{m-2}).
\end{equation}
\end{proposition}
\begin{proof}\label{rf:prop-ring-invariant-quadric:proof}
Write \(\ell_i=h_i|_{\langle a_0,\ldots,a_{m-1}\rangle}\). Its only nonzero possible values on the basis are
\[
 \ell_i(a_{i-1})=1,\qquad \ell_i(a_i)=-2,
 \qquad\ell_i(a_{i+1})=b_i,
\]
with indices outside the range omitted. The polar form of \(q\) satisfies \(H(v,a_i)=-c_i\ell_i(v)\). For \(i>0\) the transformation is \(v\mapsto v+\ell_i(v)a_i\), which preserves \(q\) and \(z_0\). For \(i=0\) it is \(v\mapsto v+(1+\ell_0(v))a_0\). The change in \(q-z_0\) is
\[
 -(1+\ell_0)\ell_0+(1+\ell_0)^2-(1+\ell_0)=0.
\]
This proves invariance in the polynomial ring, including in characteristic two.

For uniqueness write an invariant polynomial as \(q'(v)+L(v)+d\), with \(q'\) homogeneous quadratic and \(L\) linear. For \(i>0\) invariance gives
\[
 \ell_i(v)\bigl(H'(v,a_i)+q'(a_i)\ell_i(v)+L(a_i)\bigr)=0.
\]
Because \(\ell_i\) has a unit coefficient, a linear coordinate change makes it a coordinate and proves it is a non-zero-divisor in the polynomial ring. For \(i=0\) the corresponding factor is \(1+\ell_0\); multiplication by this polynomial is injective by comparison of the least nonzero homogeneous term of a possible annihilator. Cancelling these factors and comparing homogeneous degrees gives
\[
\begin{aligned}
 L(a_i)&=0\quad(i>0),\qquad L(a_0)=-q'(a_0),\\
 H'(v,a_i)&=-q'(a_i)\ell_i(v)\quad(0\le i<m).
\end{aligned}
\]
Symmetry at neighboring basis vectors gives \(q'(a_{i+1})=b_iq'(a_i)\), and all nonadjacent cross coefficients vanish. Thus every coefficient of \(q'\) and \(L\) is the corresponding coefficient of \(q'(a_0)f\). Since \(f(e_0)=0\) and \(f\) is invariant, it vanishes on the whole vertex orbit; evaluating at \(e_0\) proves the assertion about the constant term.

The matrix \(H\) is tridiagonal, with diagonal \(2c_i\) and adjacent entries \(-c_{i+1}\). Formally factoring \(c_i\) from row \(i\) leaves diagonal \(2\), subdiagonal \(-1\) and superdiagonal \(-b_i\). Expansion at the last row gives \eqref{rf:eq-ring-continuant} and the first determinant. The \(t\) row of \(K\) has only one nonzero entry, \(-1\) in the \(z_0\) column; two expansions give minus the trailing principal minor of \(H\), proving the second formula. These calculations are identities in integral polynomial coefficients, so specialization is valid without inverting any \(b_i\).
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{rf:prop-ring-quadric-loci}
The integral polynomials
\[
 \Delta_q=\frac{BD_m}{2^{[m\text{ odd}]}},\qquad
 \Delta_F=\frac{-BD_{m-1}(b_1,\ldots,b_{m-2})}{2^{[m+1\text{ odd}]}}
\]
define the exact smoothness loci \(D(\Delta_q)\) and \(D(\Delta_F)\) of the projective quadrics of \(q\) and \(F\). A center of the affine polynomial \(f\) means a point \(o\) with \(f(o+v)=q(v)+f(o)\) for all \(v\). Its equation is \(Ho=e_0\), with \(e_0\) on the right denoting
the column \((1,0,\ldots,0)^t\). On \(D(\det H)\) it exists uniquely, and if two is invertible,
\[
 f(o)=-\frac{D_{m-1}(b_1,\ldots,b_{m-2})}{2D_m}.
\]
Over a field where all \(b_i\) are nonzero, a center exists if and only if \(\det H\ne0\).
\end{proposition}
\begin{proof}\label{rf:prop-ring-quadric-loci:proof}
Use the polar determinant in even rank and its universal
integral half in odd rank. The latter is integral because an
odd alternating matrix has zero determinant modulo two. For
the characteristic-two criterion see Dolgachev and Duncan
\citep[Propositions~2.1--2.2, (2-1)--(2-2) and Remark~2.3,
pp.~103--104]{DolgachevDuncan2018}. The vector of maximal
principal Pfaffians spans the radical when it is a line and
vanishes when the radical is larger. The half-discriminant
is the quadratic value on this vector. Over an algebraic
closure any radical of dimension at least two contains an
isotropic line, since the restriction there is a square
of a linear form. Away from characteristic two a radical
vector is automatically isotropic.

For the exact specialization put \(n=m-1\), \(\beta_i=b_i\)
and \(x_{-1}=t\) in \eqref{cbi:eq-ambient-form}. Then \(q=q_V\),
\(F=q_E\), \(B=W\) and \(D_j=L_j\) on the same list. Thus
\(\Delta_q=d_V\) and \(\Delta_F=d_E\) by
\eqref{rf:eq-ring-quadric-determinants}. Theorem~\ref{pqs:thm-smoothness}
gives the calculation in every rank, including the radical vector.
The forms are monic in \(z_0\), hence the graded algebras are
flat over the base, as are the degree-zero summands of their
homogeneous localizations. The charts are finitely presented.
The smooth-fiber criterion \citep[Tag~01V8]{Stacks} therefore
gives the stated base opens. A bad fiber may itself contain
smooth points.

The linear part of \(f(o+v)\) is \(H(o,v)-z_0(v)\), giving the
center equation. The cofactor of \(H\) at \((0,0)\) is
\(BD_{m-1}(b_1,\ldots,b_{m-2})\). When \(\det H\) and two are
units this gives the claimed value since \(2q(o)=o_0\).
Over a field with all \(b_i\ne0\), a nonzero radical vector
has nonzero first coordinate, by successive tridiagonal rows.
Pairing with that vector rules out a solution if \(H\) is singular.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}[Centers when an edge vanishes]\label{rf:prop-center-all}
Write \(D_j\) for the continuant of the first \(j\) vertices,
\(D_0=1\), and \(\operatorname{Ann}(a)=\{r\in R:ar=0\}\).
Over any commutative ring a center exists exactly when
\begin{equation}\label{rf:eq-center-ideal}
       (D_m)+\sum_{j=1}^{m-1}D_j\operatorname{Ann}(c_j)=R .
\end{equation}
When a center exists, the differences from any one center
are precisely the vectors in
\[
           \bigoplus_{j=0}^{m-1}\operatorname{Ann}(c_j)a_j .
\]
All centers give the same value of \(f\). In particular a center,
if one exists, is unique precisely when \(c_{m-1}\) is a
non-zero-divisor.
\end{proposition}

\begin{proof}\label{rf:proof-center-all}
Write \(H=\operatorname{diag}(c_i)T\), where \(T\) has
diagonal two and off-diagonals \(-1\) below and \(-b_i\)
above. The equation \(Ho=(1,0,\ldots,0)^t\) asks for
\((To)_0=1\) and \((To)_j=r_j\in\operatorname{Ann}(c_j)\)
for \(j>0\). Starting at \(o_{m-1}=t\), solve
\[
        o_{j-1}=2o_j-b_jo_{j+1}-r_j
        \qquad (j=m-1,\ldots,1),
\]
omitting the last edge when \(j=m-1\).
The remaining row reads
\[
             D_m t-\sum_{j=1}^{m-1}D_jr_j=1.
\]
Indeed the row vector \((D_0,\ldots,D_{m-1})\) times \(T\)
is \((0,\ldots,0,D_m)\) by the recurrence. This proves
\eqref{rf:eq-center-ideal} constructively in both directions.

If \(Hv=0\), pairing with a center gives \(v_0=0\).
The successive rows of \(Hv=0\) now force \(c_jv_j=0\),
since \(c_j=c_{j-1}b_{j-1}\). Conversely these conditions kill
every row and also give \(q(v)=0\) term by term. Thus
\(f(o+v)=f(o)\). Finally the annihilators increase with \(j\),
which proves the uniqueness assertion.
\end{proof}

On \(D(D_m)\) we can also compute the common value without
dividing by two. With \(n=m-1\) and \(\beta_i=b_i\) write
\(w=\rho s+\sum_{j=0}^{m-1} w_j a_j\) as in
Theorem~\ref{cbi:thm-boundary-vector}. Here \(\rho=D_m\).
The backward recurrence gives a center
\(o=(w_0,\ldots,w_{m-1})/\rho\) by taking all the \(r_j=0\).
Thus
\[
      f(o)=q_E(w/\rho)
        =-\widehat\rho\,\widehat\sigma/\rho^2 .
\]
This is the negative of the quadratic value of the translated
origin in \eqref{cbi:eq-projected-norm}.

Over a field, stop just before the first zero edge.
If the initial block has \(j\) vertices, the first \(j\) rows
of \(H\) restrict to a tridiagonal matrix with all transitions
nonzero. All remaining rows and columns vanish. Thus it is
\(D_j\) that has to be nonzero. Over a ring, the same test on
the fibers can miss an obstruction. Take
\(R=\mathbb Q[\epsilon]/(\epsilon^2)\), \(m=3\),
\(b_0=\epsilon\), \(b_1=4\). The fiber has \(j=1\) and
\(D_1=2\), but \(D_3=-2\epsilon\) and both annihilators in
\eqref{rf:eq-center-ideal} are \((\epsilon)\). There is no
center over \(R\). In the other direction, for \(m=2\)
and \(b_0=3\) over \(\mathbb Z\), \(D_2=1\) and the unique
center is \((2,1)\), although \(\det H=3\). In characteristic
three the second coordinate becomes arbitrary.

\begin{example}[Different bad primes for the two quadrics]
\label{rf:ex-two-primes}
Take \(m=4\) and all three edges equal to one. Then
\[
 q=z_0^2+z_1^2+z_2^2+z_3^2-z_0z_1-z_1z_2-z_2z_3 .
\]
The continuants are \(D_j=j+1\), so
\(\Delta_q=\det H=5\) and \(\Delta_F=-2\).
Over \(\mathbb Z[1/5]\) the center is \(o=(4,3,2,1)/5\),
as one sees by multiplying by \(H\), and direct substitution
gives \(f(o)=-2/5\). No division by two is required.
\[
\begin{array}{c|c|c|c}
 \text{characteristic} & q=0\text{ at infinity} &
    F=0\text{ in projective space} & \text{affine center}\\ \hline
 2 & \text{smooth} & \text{singular} & (0,1,0,1)\\
 5 & \text{singular} & \text{smooth} & \text{none}\\
 \text{other} & \text{smooth} & \text{smooth} & (4,3,2,1)/5
\end{array}
\]
The coordinates in the last column are in the direction basis.
For the symmetries of this same example over \(\mathbb Z/4\)
see Example~\ref{apf:ex-two-primes}.
\end{example}

Which quadric is smooth matters even for one figure.
The isolated remark on cote~70, scan~107
\citep{GrothCote70}, specifies neither an equation nor
a base. We cannot identify its quadric with either of
the following two.

\Needspace{5\baselineskip}
\begin{example}\label{rf:ex-ring-golden-quadrics}
For the icosahedron and the dodecahedron the direction conic
is smooth everywhere. Their projective closures become cones
at different primes. At both primes the incidence theorem
still applies. In the coordinates of \eqref{rf:eq-poly-universal}
the two polynomials are
\begin{align*}
 f_I&=x^2+y^2+z^2-t yz+xy+xz-x-y-z,\\
 f_D&=x^2+y^2+z^2-t(xy+xz+yz)-x-y-z .
\end{align*}
Write \(q_I,q_D\) for the quadratic parts. Then
\[
 (\Delta_{q_I},\Delta_{F_I})=(1,-t-3),\qquad
 (\Delta_{q_D},\Delta_{F_D})=(t+2,-3(t+2)^2).
\]
The relative singular schemes of the closures over \(\mathcal O\)
are single sections over \(V(t+3)\) and \(V(3)\), respectively.
In characteristic two neither polynomial has a center.
The icosahedral equation, its discriminants and the cone in
characteristic five are in
\citep[Example~66.2 and proof, pp.~339--340]{Hua2026}.
\end{example}
\begin{proof}\label{rf:ex-ring-golden-quadrics:proof}
Here \((x,y,z)=(z_0-z_1,z_1-z_2,z_2)\). Take
\((b_0,b_1)=(1,t+2)\) or \((t+2,1)\) in
Proposition~\ref{rf:prop-ring-invariant-quadric}.
Since \(t(t+1)=1\), the factor \(t+2=(t+1)^2\) is a unit.
Thus Proposition~\ref{rf:prop-ring-quadric-loci} gives the
assertion about centers in characteristic two. The norm of
\(t+3\) is five, and \(t^2+t-1\) is irreducible modulo three.
The two residue fields in question are \(\F_5\) and \(\F_9\).

To see the scheme structure, work where two is invertible,
an open containing both bad fibers. Translate to the unique
center \(o\). In homogeneous coordinates \([v:w]\) the equation
becomes \(q(v)+f(o)w^2=0\). The derivatives in \(v\) cut out
\(v=0\), since \(H\) is invertible. Thus \(w\) is a unit in the
corresponding chart, and the remaining ideal is \((f(o))\).
The polar determinant in these coordinates is \(2f(o)\det H\).
This gives exactly the two ideals asserted, and shows that
the fibers there are cones on the respective smooth conics.
Over \(\F_5\) the vertex for \(I\) is \((1,2,2)\) in the original
chart. Over the whole ring
\(\mathcal O/(5)=\F_5[\epsilon]/(\epsilon^2)\), \(t=2+\epsilon\),
the determinant is \(-\epsilon\). The singular point therefore
lives over the reduced base and has no lift to a singular
section over that ring. For incidence over both bases see
Theorem~\ref{rf:thm-poly-integral}.
\end{proof}

\paragraph{The polar matrix in the notebook.}\label{rf:par-ico-matrix}
On cote~70 \citep[scans~103 and~105]{GrothCote70}, the
homogenizing variable is called \(t\), and the golden parameter
is \(\alpha\). In our letters the third row of the transcription
of (22) reads \((-t,-1,2,-1)\). Differentiating the equation
immediately above it with respect to \(z\) gives
\((1,-t,2,-1)\). The two determinants are \(-t-7\) and
\(-t-3\), respectively. The three minors on scan~105 use
the latter row. With the signs of the last-row expansion they give
\[
                (t+1)-(t+2)+(-t-2)=-t-3 .
\]
This recovers the correction on scan~103. The last line of
scan~105 gives \(t'=-1-t\), dropping the constant \(-2\)
from the middle contribution. The proof of Example~66.2 \citep[pp.~339--340]{Hua2026} uses the polar matrix of the polynomial and obtains the corrected determinant.

\Needspace{5\baselineskip}
\begin{example}\label{rf:ex-ring-tetrahedral-loci}
For the tetrahedron the direction quadric degenerates in
characteristic two, the projective compactification in
characteristic three. The four vertices and all their subset
incidences persist over every nonzero ring.
\end{example}
\begin{proof}\label{rf:ex-ring-tetrahedral-loci:proof}
In the notation of \eqref{rf:eq-poly-universal},
\(a=b=-1\), so \((b_0,b_1)=(1,1)\). These are the parameters
\(\beta=\alpha=-1\) on cote~70
\citep[scans~67 and~69]{GrothCote70}.
Inserting \(D_2(1)=3\) and \(D_3(1,1)=4\) gives
\[
 \Delta_q=2,\qquad \Delta_F=-3,\qquad\det H=4 .
\]
Thus the direction conic and the existence of an affine
center have the same exceptional prime. In characteristic
two there is no center by
Proposition~\ref{rf:prop-ring-quadric-loci}. In characteristic
three there is one, and it lies on the affine quadric.
Indeed the value there is \(-3/8\) in
\(\mathbb Z[1/2]\), by Example~\ref{csp:ex-tetrahedron}.
For incidence see Example~\ref{rf:ex-poly-tetrahedron}.
\end{proof}

\Needspace{5\baselineskip}
\subsection{Does the conic remember its plane?}
\label{rf:sec-plane-restriction}

In dimension three there are two projective quadrics.
Grothendieck calls the one at infinity \(Y=Q_C\) and writes
\(Q_X\) for the surface containing the affine vertex orbit
\citep[cote~85, scan~76]{GrothCote85}. A symmetry visible on
the vertices may disappear on the conic. Before computing
that kernel we need to know whether an automorphism of the
conic already acts on its plane. The margin asks this even
when the conic is singular
\citep[items~114--115]{IVDossier85}.

Here is the precise relation to the two discriminants. With
\(m=3\), write \(\beta_i=b_i=\alpha_i+2\) and put
\[
 \widetilde\rho=4-b_0-b_1=-(\alpha_0+\alpha_1),\qquad
 \rho=2\widetilde\rho,\qquad
 \sigma=4-b_1,\qquad \sigma'=4-b_0.
\]
Then \(B=b_0^2b_1\) and
\[
       \Delta_q=b_0^2 b_1\widetilde\rho,\qquad
       \Delta_F=-b_0^2 b_1\sigma.
\]
Thus smoothness of \(Y\) requires \(b_0,b_1,\widetilde\rho\)
to be units, and smoothness of \(Q_X\) requires \(b_0,b_1,\sigma\)
to be units. In the second test the repeated \(\beta_1\) on
scan~76 would miss the exclusion \(\alpha_0=-2\) written
immediately below it. The determinant gives the missing factor
without a decision about the pen stroke
\citep[K85-06, S76.def]{IVSigns85}
\citep[item~127]{IVDossier85}.

For smooth conics compare the frame argument in
Proposition~\ref{cd:prop-frames}. For conic bundles, the
relative anticanonical system recovers the plane bundle.
See the case \(m=1\) of
\citet[Chapter~I, Definition~1.1 and Proposition~1.2(ii),
pp.~320--321]{IVBeauvillePrym}, for smooth total space over
the projective plane in characteristic different from two,
and \citet[Definition~2.3, Lemma~2.5, Remark~2.6 and
Proposition~2.7, pp.~7--9]{IVTanakaConics} for flat proper
families of conics over noetherian schemes. For the embedded
conics here one can see why every automorphism respects the
hyperplane system directly from its graph.

\Needspace{5\baselineskip}
\begin{proposition}[Restriction to a plane conic]
\label{rf:prop-plane-restriction}
Let \(P\) be a projective plane bundle over a scheme \(S\).
Let \(Y\subset P\) be given locally on the base by one
homogeneous quadratic equation, nonzero on every geometric
fiber. Restriction gives an isomorphism of group functors
\[
 \underline{\operatorname{Aut}}_S(P,Y)
       \longrightarrow \underline{\operatorname{Aut}}_S(Y),
\]
where the left side consists of projectivities preserving
the closed subscheme. This includes pairs of lines and
double lines in every characteristic.
\end{proposition}

\begin{proof}\label{rf:prop-plane-restriction:proof}
Make any base change and work locally on the new base,
writing \(P=\mathbb P^2_R\). Near each point the quadratic
can be made monic in one coordinate. Indeed over the residue
field test it on the basis vectors and their pairwise sums.
Some value is nonzero, even over \(\mathbb F_2\), and the
corresponding vector can be used as first basis vector.
The equation therefore cuts out a Cartier divisor after
every base change.

Let \(i:Y\hookrightarrow P\) be the inclusion and \(f\) an
automorphism of \(Y\). Put \(j=if\), \(L=i^*\mathcal O_P(1)\)
and \(M=j^*\mathcal O_P(1)\). For the graph
\((i,j):Y\hookrightarrow P\times_R P\) let \(N^*\) be its
conormal bundle. Factoring through \(Y\times_R P\) gives
\[
       0\longrightarrow L^{-2}\longrightarrow N^*
        \longrightarrow j^*\Omega^1_{P/R}\longrightarrow0.
\]
Indeed on affine charts first impose the conic equation
on the first factor, then subtract the two coordinates of
the image under \(j\) from the coordinates of the second
factor. Locally lift those two functions off the conic.
The three equations form a regular sequence, since after
the first equation the last two successively eliminate
variables. Their classes freely generate the conormal module.
Changing the lifts changes the latter classes only by multiples
of the first, and along the graph their relative differentials
are the coordinate differentials on the second plane.

Exchanging the two factors gives the same formula with
\(L,M\) interchanged. The Euler sequence gives
\(\det\Omega^1_{P/R}=\mathcal O_P(-3)\). Thus
\[
          L^{-2}M^{-3}\simeq\det N^*
               \simeq M^{-2}L^{-3},\qquad f^*L=M\simeq L .
\]
This is the adjunction calculation in a form that never
differentiates the conic equation to test smoothness.

For \(d=0,1\) the sequence
\[
 0\longrightarrow\mathcal O_P(d-2)
 \longrightarrow\mathcal O_P(d)\longrightarrow i_*L^d
 \longrightarrow0
\]
identifies the global sections of the last two terms, since
the first has zero \(H^0,H^1\) \citep[Tag~01XT]{Stacks}.
Thus \(Y\) has only base functions, and its complete system
of linear forms gives exactly \(i\). Choosing \(f^*L\simeq L\)
now extends \(f\) by the induced invertible linear map on
sections. Two choices differ by a unit of \(R\), hence give
the same projectivity. Conversely every extending projectivity
arises this way locally by restricting its action on linear
forms. This proves uniqueness and glues the local extensions.
It also proves compatibility with composition and base change.
\end{proof}

\paragraph{The two singular fibers.}\phantomsection
\label{rf:conic-lines}%
In split coordinates the entire group functor can be read
from the first rows of a projective matrix. For \(xy=0\),
the product of the first two transformed coordinates must be
a unit times \(xy\). Locally the first two rows are
\((a,0,0),(0,b,0)\), or exchanged, with \(a,b\) units.
Indeed the coefficient of \(xy\) makes one of the two cross
products a unit over a local ring. Comparing \(x^2,y^2,xz,yz\)
then gives the four zero entries. The last row is arbitrary
subject to invertibility.

For \(x^2=0\) the first row \((a,b,c)\) must satisfy
\[
   a\in R^\times,\qquad 2b=2c=b^2=c^2=0 .
\]
These conditions suffice by squaring, and the two other rows
need only complete an invertible matrix. In both tests the
unit arises because the degree-two part of the ideal sheaf
after twisting by two has the equation as its free generator.
Take matrices modulo scalar units locally. Over
\(\mathbb F_2[\epsilon]/(\epsilon^2)\), for instance,
\(x\mapsto x+\epsilon y\) with \(y,z\) fixed preserves the
double line but moves its embedded reduced model \(x=0\)
after extension of scalars. Testing geometric points would
miss precisely such automorphisms.

\paragraph{From a conic action to a flag.}\phantomsection
\label{rf:conic-frame}%
The next arrow on the sheet requires more. The displayed
data are a conic and a group action, although the text
speaks of a triple \citep[K85-06, T76.triples]{IVSigns85}.
In using the action we retain the three ordered generators.
Grothendieck asks that the squares of the two adjacent products
be nonidentity in every fiber and that the three centers of
reflection be noncollinear. The first margin imposes
\((b_0,2)=1\), so the first direction reflection cannot
disappear in characteristic two. The second requires both
\(b_0,b_1\) invertible for the proposed converse
\citep[scan~76, conditions (a) and (b)]{GrothCote85}.

Here is the reconstruction for orthogonal reflection data,
making explicit what is used over a ring. First extend the
action to the plane by Proposition~\ref{rf:prop-plane-restriction}.
Work locally, with equation \(q\) and polar form \(H\).
Suppose the ordered projectivities have linear representatives
\[
 R_i=1+v_i\ell_i,\qquad
 \ell_i(v_i)=-2,\qquad H(v_i,-)=-q(v_i)\ell_i
 \qquad(0\leq i\leq2)
\]
with \(q(v_i)\) units. Assume the three center lines form a
frame of the direction module, the outer projectivities commute,
and the two products
\(\ell_i(v_{i+1})\ell_{i+1}(v_i)=b_i\) are units.
These are the identities on the indicated open set of
\eqref{rf:eq-ring-normal-form}. They specify actual
reflections on the base, including its nilpotents.

In the basis \(v_0,v_1,v_2\) the outer matrices commute
linearly, since the middle row of either product is the same
coordinate row. Comparing the two products then gives
\(\ell_0(v_2)=\ell_2(v_0)=0\), since the columns are
independent and the rows unimodular. Rescale successively to
get \(\ell_{i+1}(v_i)=1\), scaling each row inversely to
its column. The three rows become
\[
          (-2,b_0,0),\qquad (1,-2,b_1),\qquad (0,1,-2).
\]
The product entries \(b_i\) are intrinsic. In fact if
\(R=1+v\ell\) and \(dR\) is another such rank-one lift,
write \(v\) first in a basis. The last two rows of \(dR-1\)
give \((d-1)^2=0\) by a two-row minor. The other minors
then give \((d-1)d\ell_j=0\) for each entry of the row.
Since \(d\) is a unit and \(\ell\) is unimodular, \(d=1\).
The remaining freedom in each factorization is precisely the
reciprocal scaling used above. Neighboring scalings agree
once the two entries have been made one. The two adjacent
products automatically have nonidentity squares on every
fiber. Indeed two commuting projective involutions here would
commute linearly by comparison of the untouched row, forcing
both cross entries to vanish as for the outer pair.

Symmetry of \(H\) now forces
\(q(v_{i+1})=b_iq(v_i)\). Hence the equation, up to its unit
factor \(q(v_0)\), is \eqref{rf:eq-ring-invariant-quadric}.
Insert \(\alpha_i=b_i-2\) into \eqref{rf:eq-ring-normal-form}
to recover the affine flag and its three transformations.
The common scaling disappears projectively, so the normalized
projective frame and the parameters glue. The construction
returns the given directions, and in the opposite direction
it returns the original pinned realization by
Proposition~\ref{rf:prop-ring-pinned}. An isomorphism
intertwining the ordered actions preserves the three center
lines and hence, after normalization, is projectively the
identity. This proves the comparison for these data. For an
action of a specified quotient group its relations must hold
on the reconstructed affine space. An element acting as a
scalar on directions can be lost on the conic. Neither that
test nor the rank-one identities over a nonreduced base can
be replaced here by checking the conic action on geometric
points alone. For a triple on a conic we will construct the
rank-one lifts and their normalized frame directly from the
two adjacent products on p.~\pageref{cp:reflection-basis}.

\paragraph{What the projective action determines.}\phantomsection
\label{rf:chain-comparison}%
In the dictionary of cote~72 the same calculation starts with
a chosen generator of the first center line. The normalization
propagates along the chain \citep[scans~16--18]{GrothCote72}.
There are two qualifications to the return from projective
space \citep[K72-01, S5 and K72-02, scans~18--21]{IVK72Chain}.

First, the condition \(n\geq2\) and a parenthesis excluding
\(n=2\) occur together on scan~17. Here \(n\) is the
\emph{projective} dimension. In dimension two the untouched
rows in the lift calculation above suffice. In dimension one
there is only one such row. Theorems~\ref{thm:npl-normalization}
and~\ref{npl:thm-strings} give the general normalization,
including the role of the marked line in removing a common
line-bundle twist. Proposition~\ref{npl:prop-two} treats vector
rank two separately.

Second, an invariant equation carries more information than
its zero scheme. With \(a_i\) the normalized directions and
\(c_i=q(a_i)\), the two evaluations of the polar form give
\[
  H(a_i,a_{i+1})=-b_i c_i=-c_{i+1}.
\]
Thus the coefficient of \(x_ix_{i+1}\) is \(-c_{i+1}\).
The expansion on scan~18 has plus signs, whereas the pairing
just above it gives the displayed minus sign. This matters
already over the rationals. For the unqualified chain even
the recurrence can acquire an extra term
\(c_1=b_0c_0+d\) with \(2d=b_0d=0\)
(Theorem~\ref{qrd:thm-invariant-forms}). On the open set here
\(d=0\). For stable hypersurfaces whose equations can change
by a character, see the two additional choices at
\(b_0=2,\ b_1=0\) under the empty-intersection hypothesis on the axes of
Theorems~\ref{npl:thm-centered} and~\ref{npl:thm-exceptions}.

On scan~19 the identity \((s_i s_{i+1})^2=1\) stands next
to noncommutation. For involutions the identity means
commutation, so the adjacent condition here is
\((s_i s_{i+1})^2\ne1\). The proposed irreducibility test on
that sheet also needs care. Over \(\mathbb F_2\) with
\(b_0=b_1=1\), the three centers are independent and
there is no invariant hyperplane, yet the three displayed
rows annihilate \(a_0+a_2\)
(Corollary~\ref{ivs:cor-hyperplane}). The divisor test of
scans~20--21 concerns hyperplanes. On the smooth conic it
removes both the case of a fixed point and that of a preserved
pair. Their complements are respectively an affine line and
a punctured affine line over the algebraic closure.

In characteristic zero the replacements \(R_i\mapsto -R_i\)
in dimension three preserve the projectivities and give
determinant one. In fact \(R\mapsto(\det R)R\) is a
homomorphism on the orthogonal group. To recover the lost
scalar one must return to the affine action. Scans~23--24
ask which automorphisms induce the identity on the space of
directions \citep[scans~19--21 and 23--24]{GrothCote72}.
Theorem~\ref{qrd:thm-projective-kernel} gives the kernel
with the form, distinguished vector and functional fixed.
For the chain the antipode is \(s\mapsto v-s\) on the open
set of Theorem~\ref{apf:thm-antipodal-schemes}. The quadratic
condition on the parameter in the manuscript is the
isometry condition \(t(\sigma+\theta t)=0\) in
Theorem~\ref{apf:thm-strict}, where \(t=\lambda\) and
\(\theta=\sigma'\rho'\). It describes a subgroup of the
centralizer. Whether the group generated by the reflections
actually contains the antipode is a further question.

\paragraph{The two alternatives to noncollinearity.}\phantomsection
\label{rf:conic-invariance}%
We spell out the fiber tests (b$'$) and (b$''$) on the same
sheet. On a geometric fiber, collinear centers give an
invariant projective line, since each displacement has image
in the vector plane corresponding to that line. For independent centers use
the three direction rows just displayed, now in the pinned
model even when \(b_1=0\). Suppose \(b_0\ne0\).
If a line \(u=0\) is invariant then
\(uR_i=u+u(v_i)\ell_i\) is proportional to \(u\). Whenever
\(u(v_i)\ne0\), this forces \(u\) proportional to \(\ell_i\).
Starting at any nonzero entry and using the subdiagonal ones
gives \(u(v_0)\ne0\). The coefficient \(b_0\) then gives
\(u(v_1)\ne0\). The first two rows must be proportional,
which occurs exactly when \(b_1=0,\ b_0=4\). Conversely
their common kernel is then stable also under \(R_2\).
This explains the condition \((b_1,4-b_0)=1\) on the sheet.

On a smooth geometric conic the hyperplane bundle becomes
\(\mathcal O_{\mathbb P^1}(2)\). Since the restriction on
sections is an isomorphism, every effective divisor of degree
two is cut by a unique line, including a tangent for a double
point. This correspondence is equivariant. Thus a stable
degree-two divisor is equivalent to an invariant line. On a
singular conic a line can contain a component, and this last
argument no longer applies. For small-field checks of the
invariant lines and of the double-line equations see
\path{code/verify_plane_conics.py}.

\subsection{The two discriminants of a dual pair}\label{rf:sec-paired-quadrics}
Why can a regular solid and its dual lose smoothness in
different characteristics? The table in cote~70
\citep[scans~67--70]{GrothCote70} uses \(\alpha\) for the
vertex parameter and \(\beta\) for the face parameter. Thus
\((a,b)=(\beta,\alpha)\) in \eqref{rf:eq-poly-universal}.
Put \(s=\alpha+\beta\) and \(\gamma=(\alpha+2)(\beta+2)-2\).
The change of basis in Example~\ref{rf:ex-ring-golden-quadrics}
gives
\begin{equation}\label{rf:eq-paired-discs}
\begin{aligned}
 f&=x^2+y^2+z^2-\gamma yz-\beta x(y+z)-(x+y+z),\\
 \Delta_q&=-(\alpha+2)(\beta+2)^2s,\\
 \Delta_F&=(\alpha+2)(\beta+2)^2(\alpha-2).
\end{aligned}
\end{equation}
The invariant polynomials of degree at most two are
\(R\cdot1\oplus R\cdot f\) by
Proposition~\ref{rf:prop-ring-invariant-quadric}. Only the
constant coefficient is tested by vanishing at the initial
vertex. Among invariants that test suffices for the entire
orbit. Removing the invariance hypothesis gives the
interpolation problem of \S\ref{rf:sec-ico-evaluation}.

For smoothness of both quadrics the four factors to test
are \(\alpha+2,\beta+2,s,\alpha-2\). Interchanging the
parameters changes just the last test. For convenience here
are the rows complementary to the preceding examples.
Read the second column in vertex--face order, the reverse
of the face--vertex order in Table~\ref{rf:tab-poly-models}.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Model & \((\alpha,\beta)\) & \(\Delta_q\) & \(\Delta_F\)\\
\midrule
Cube & \((-1,0)\)& \(4\) & \(-12\)\\
Octahedron & \((0,-1)\)& \(2\) & \(-4\)\\
Great dodecahedron & \((t',t)\)& \(t+2\)& \(4t'-3\)\\
Small stellated dodecahedron & \((t,t')\)& \(t'+2\)& \(4t-3\)\\
\bottomrule
\end{tabular}
\end{center}
The two remaining models in Table~\ref{rf:tab-poly-models}
are the conjugates of \(I,D\), obtained by \(t\mapsto t'\).
For the last two rows above, \(s=-1\) and
\((\alpha+2)(\beta+2)=1\). Hence the half-discriminant
is \(\beta+2\), the conjugate of the \(\alpha+2\) recorded
on scan~70, with the same norm one. The norm of
\(4\alpha-3\) is five. For the ordinary dodecahedron the
two successive expressions on that scan read
\(-3(\beta+1)^2\) and \(-9\beta-15\). Formula
\eqref{rf:eq-paired-discs} gives
\(-3(\beta+2)^2=-9\beta-15\).

Thus in characteristic three the octahedron retains both
smooth quadrics and the cube loses one. This uses the
interchanged headings in the table on scan~70. The final
list there names the cube at three. The same test favors
the icosahedron at three and the dodecahedron at five.

\paragraph{Three meanings of center.}\label{rf:par-paired-centers}
The simultaneous fixed equations of the three generators
give \(y=z,\ x=-\alpha z,\ -2sz=1\). A fixed point exists
precisely when \(2s\) is invertible. Then
\[
      o=\frac{(\alpha,-1,-1)}{2s},\qquad
      f(o)=\frac{2-\alpha}{4s}.
\]
The antipodal action needs only \(s\) invertible. Indeed,
put \(h=(\alpha,-1,-1)/s\). For the polar form of \(q\)
one finds \(B_q(h,v)=2(v_1+v_2+v_3)\) and \(f(h)=0\).
Consequently \(\iota(v)=h-v\) preserves \(f\), even in
characteristic two, where it is a translation. When two
is invertible, \(h/2\) is a center in the sense of the
polynomial. This last notion can survive loss of a common
fixed point. In characteristic two the octahedral equation
has polar center equations \(z_1=1,\ z_0=0\), with \(z_2\)
free in direction coordinates. For the cube even the first
equation becomes \(0=1\). Compare
Proposition~\ref{rf:prop-center-all}.

\paragraph{The real slice with face parameter two.}\label{rf:par-hyperboloid}
For an example beyond the finite table, follow the calculation
on cote~70 \citep[scans~71--72]{GrothCote70}. Set \(\beta=2\).
Then \(\gamma=4\alpha+6\), and \eqref{rf:eq-paired-discs} gives
\[
 q(X,Y,Z)=(-X+Y+Z)^2-4(\alpha+2)YZ,\qquad
 \Delta_q=-16(\alpha+2)^2.
\]
Thus nonvanishing at \(\alpha\ne-2\) uses characteristic
different from two. Work over \(\mathbb R\) with
\(-2<\alpha<2\), and translate the origin to \(o\).
Put \(\lambda=f(o)=(2-\alpha)/(4(\alpha+2))\). Both
\(\lambda\) and \(\alpha+2\) are positive. Take
\[
 (U,V,W)=\frac{1}{\sqrt\lambda}
 \bigl(-X+Y+Z,\ \sqrt{\alpha+2}(Y-Z),\
                 \sqrt{\alpha+2}(Y+Z)\bigr).
\]
We recover \(Y,Z\) from their sum and difference, then
\(X\) from \(U\). Since \(4YZ=(Y+Z)^2-(Y-Z)^2\),
the surface \(f=0\) is the two-sheeted hyperboloid
\(W=\pm\sqrt{1+U^2+V^2}\). The earlier, cancelled discussion
of a real embedding on scan~72 makes a separate demand on
the choice of roots of unity. This calculation concerns the
surface alone.

\subsection{Which icosahedral vertices determine the quadric?}\label{rf:sec-ico-evaluation}
Take the twelve vertices in the order of
\citep[\S66, p.~335]{Hua2026}. To distinguish the points from
the generators \(s_i\), write
\[
\begin{array}{c|cccccc}
 i&0&1&2&3&4&5\\ \hline
 X_i&0&e_1&e_2&e_3&(t',-t',1)&(0,-t',1)\\
 \text{cote 70}&s_0&s_1&s_2&s_3&s'_3&s''_3
\end{array}
\]
and \(Y_i=\iota X_i=h-X_i\), with \(h=(t',1-t',1-t')\).
These are the six antipodal pairs.
In the last row of the table on scan~76 the transcription
gives \(1-2t'\) as middle coordinate of the last antipode.
The map in the same table gives \(1-t'-(-t')=1\).
We use \(Y_5=(t',1,-t')\), as in the substitution on scan~100
\citep[cote~70, scans~75--76 and~100]{GrothCote70}.

Over the reals there is an instructive shortcut for all twelve
points. Take the positive root \(t\), put \(\phi=-t'\), and
send the first four points by the affine change of frame to
\[
       (1,\phi,0),\quad(-1,\phi,0),\quad
       (0,1,\phi),\quad(0,1,-\phi).
\]
The next two go to \((\phi,0,1),(-\phi,0,1)\), and \(\iota\)
becomes negation. These are the usual icosahedral coordinates.
After normalization to the unit sphere they give a spherical
\(5\)-design \citep[Definition~5.1 and the mean formula,
pp.~371--372, Example~5.8, p.~373]{DelsarteGoethalsSeidel1977}.
Thus for any real quadratic polynomial \(P\) vanishing on them,
the spherical mean of \(P^2\) is zero. It follows that \(P\)
vanishes on the sphere. Its linear part vanishes by symmetry,
and its quadratic part is constant on unit vectors, hence a
scalar multiple of the squared norm. This explains uniqueness
over the reals. Which values are indispensable, and what
happens when even the midpoint of a pair is unavailable?

\begin{theorem}[Evaluation on antipodal pairs]\label{rf:thm-ico-evaluation}
Let \(R\) be a nonzero \(\mathcal O\)-algebra. Choose a subset
of the twelve vertices meeting \(k\) pairs, of which \(r\) occur
in full. In suitable bases, evaluation of polynomials of degree
at most two on this subset has an identity block of size
\[
                        k+\min(3,r)
\]
and zeros elsewhere. The same bases work after scalar extension.
Its kernel is \(R f_I\) exactly when \(k=6\) and \(r\geq3\).
Of the \(220\) choices of nine vertices, \(160\) suffice.
\end{theorem}

\begin{proof}\label{rf:proof-ico-evaluation}
The initial nine independent values are those of
\citep[Example~66.2, p.~339]{Hua2026}. In the order
\(X_0,\ldots,X_5,Y_0,Y_1,Y_2\), the evaluation determinant
on \(y^2,z^2,yz,zx,xy,x,y,z,1\) is \(13t+21\), with inverse
\(13t-8\). Here is a reduction of the calculation. Subtract
the columns of \(y,z\) from their squares. The first four
rows now use only the last four columns, of determinant
\(-1\). Put \(u=1+t\). The remaining five by five block is
\[
\begin{pmatrix}
 1&0&u&-u&-u^2\\
 1&0&u&0&0\\
 u^3&u^3&u^4&-u^3&-u^3\\
 u^3&u^3&u^4&-u^4&-u^4\\
 1&u^3&u^3&-u^3&-u^2
\end{pmatrix}.
\]
Subtract the second row from the first and the third from the
fourth. Expanding in the two resulting rows and using
\(u^2=u+1\) gives the product \((-u^2)u^5=-(13t+21)\).
We may therefore prescribe the nine values freely. Adding the
monic polynomial \(f_I\) as tenth basis element accounts for
the entire kernel on these vertices.

For any quadratic polynomial \(P\) put \(A_i=P(X_i)\),
\(D_i=P(X_i)-P(Y_i)\). The key point is that
\(L(v)=P(v)-P(h-v)\) is affine linear, since the quadratic
parts cancel. Also \(L(h)=-L(0)\). As \(1-t'\) is a unit,
these conditions and the first three differences give
\[
 L(x,y,z)=(1-x-y-(1-t)z)D_0+(x+tz)D_1+(y-z)D_2.
\]
At the last three points this reads
\begin{equation}\label{rf:eq-ico-differences}
 \begin{pmatrix}D_3\\D_4\\D_5\end{pmatrix}
 =
 U\begin{pmatrix}D_0\\D_1\\D_2\end{pmatrix},
 \qquad
 U=\begin{pmatrix}t&t&-1\\t&-1&t\\-1&t&t\end{pmatrix}.
\end{equation}
All entries of \(U\) are units. Its minors of order two are
among \(\pm1,\pm t\), and \(\det U=-t\). Hence any three
of the six differences give coordinates in place of
\(D_0,D_1,D_2\).

We now have independent coordinates \(A_0,\ldots,A_5\)
and three differences, together with the coefficient of
\(x^2\). For each pair met, take one observed value in place
of \(A_i\). This only subtracts \(D_i\) if we take \(Y_i\).
In each complete pair replace the second observation by
the difference, in the indicated order. With fewer than three
complete pairs, extend their differences to a triple.
With more than three, subtract the forced linear combinations
from the surplus rows. These invertible operations prove the
block assertion over \(\mathcal O\) itself.

Nine vertices suffice exactly when the three omissions are in
different pairs. There are \(\binom63 2^3=160\) such omissions.
The other \(6\cdot10=60\) omit a whole pair and one further
vertex, giving rank eight.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=6.4mm,y=6.2mm,font=\small]
\foreach \offset/\person/\rk in {0/Example 66.2/9,8/Grothendieck/9,16/One pair missed/8}{
 \begin{scope}[shift={(\offset,0)}]
 \node at (2.5,2.4) {\person};
 \foreach \i in {0,...,5}{
   \draw[gray] (\i,0)--(\i,1);
   \node[font=\scriptsize] at (\i,1.56) {\(\i\)};
   \foreach \j in {0,1}{\draw[fill=white] (\i,\j) circle (2.6pt);}
 }
 \node at (-.73,1) {\(X\)};
 \node at (-.73,0) {\(Y\)};
 \node at (2.5,-.83) {rank \(\rk\)};
 \end{scope}
}
\foreach \i in {0,...,5}{\fill (\i,1) circle (2.6pt);\fill (8+\i,1) circle (2.6pt);}
\foreach \i in {0,1,2}{\fill (\i,0) circle (2.6pt);}
\foreach \i in {2,4,5}{\fill (8+\i,0) circle (2.6pt);}
\foreach \i in {0,...,4}{\fill (16+\i,1) circle (2.6pt);}
\foreach \i in {0,...,3}{\fill (16+\i,0) circle (2.6pt);}
\end{tikzpicture}
\caption{Nine observations (filled dots) in six antipodal pairs.
The first two choices use different triples of differences.
On the right the fourth difference is redundant and no value
is known in column \(5\). See Theorem~\ref{rf:thm-ico-evaluation},
\citep[Example~66.2, p.~339]{Hua2026} and
\citet[cote~70, scans~100 and~102]{GrothCote70}.}
\label{rf:fig-ico-pairs}
\end{figure}

\paragraph{The nine values in the manuscript.}\label{rf:par-ico-nine}
Grothendieck's calculation uses \(Y_2,Y_4,Y_5\) with the six
\(X_i\) (Figure~\ref{rf:fig-ico-pairs}). On cote~70
\citep[scans~97, 100 and~102]{GrothCote70} the cancelled
draft on scan~97 and the later calculation both start by
vanishing at the four frame points. This leaves
\[
 P=a(x^2-x)+b(y^2-y)+c(z^2-z)+u yz+v zx+w xy .
\]
Evaluation at \(X_5\) gives \(b-t'u=0\), hence \(u=-tb\).
At \(Y_4=(0,1,-t')\) it gives \(c=b\). Thus the factor
multiplying \(b\) is \(y^2+z^2-tyz-(y+z)\), with the
minus sign of the unexpanded expression on scan~100
and of the next computation on scan~102. The insertion
on scan~100 has a plus sign. At \(X_4,Y_5\), after division
by the unit \(t'\), the two equations become
\[
        v-a=t'(w-a),\qquad w-a=t'(v-a).
\]
Since \(1-t'^2=t'\), this gives \(v=w=a\). Finally
\(P(Y_2)=t'^2(b-a)\), so \(P=a f_I\).
The three values left to check at the end of scan~102 follow
from the invariance of \(f_I\) under \(\iota\).

There is a second calculation, with a different starting
assumption \citep[cote~70, scans~96, 98 and~99]{GrothCote70}.
Start with an invariant polynomial, remove its constant,
and use the interchange of \(y,z\). Write \(a,b,b\) for the
square coefficients and \(v\) for the coefficient of
\(x(y+z)\). Substituting \(1-x-y-z\) for \(x\) gives
\(b+a-v\) on \(y^2\), from the term \(v(1-x-y-z)(y+z)\).
This explains \(v=a\) directly. The uncertain insertion
\(+v\) and marginal \(2a=0\) on scan~96 impose no restriction
here. The constant term after substitution gives the linear
coefficient \(-a\) at \(x\). The interchange in \(s_1\) at
\(z=0\) gives \(b=a\) and the other linear coefficients.
The \(yz\) coefficient after applying \(s_1\) is then
\(-ta\), as on scan~98. The alternative expansion on scan~99
is cancelled.

\paragraph{Lengths and the radical.}\label{rf:par-ico-radical}
In the terminology of scan~76 the edge \(e_1\) and the
coedge \(e_3-e_2\) have values
\(q_I(e_1)=1,\ q_I(e_3-e_2)=2+t=t'^2\).
They are the two directions of lengths \(2\) and \(2\phi\)
in the real coordinates above. It is the identity of squared
lengths that persists over every base.

The distinction between \(q_I\) and its polar form is visible
in characteristic two. The vector \(h=(t',t,t)\) spans the
polar radical. Indeed, put \(X=x+tz,\ Y=y+z,\ Z=z\).
Then
\[
       q_I=X^2+XY+Y^2+Z^2.
\]
The radical is the \(Z\)-axis in this frame, and \(q_I(h)=
t^2=t'\) is a unit. For comparison the dodecahedral polar
radical is spanned by \((1,1,1)\), directly from the three
off-diagonal entries \(t\). The linear part of each polynomial
is nonzero on its radical, another way to exclude a center. This proves the final assertion of scan~76
and explains the smooth conic. It also distinguishes two
expressions on that sheet. The bracket there uses just
\(x-ty,x-tz\) for the quadratic part. Both vanish at
\((t,1,1)\), whereas \(q_I(t,1,1)=1\). Retaining the
square in the radical direction reconciles the polar
calculation with the equation on scans~98 and~103
\citep[cote~70, scans~76, 98 and~103]{GrothCote70}.

\Needspace{5\baselineskip}
\subsection{Face sums and the three neighboring planes}\label{rf:sec-ico-faces}
On cote~70 \citep[scan~77]{GrothCote70} Grothendieck compares
two dodecahedra. One comes from the centers of the twenty
triangles. For the other, fix a triangle and extend the
planes of the three triangles that share its edges. Where
do those planes meet? The distinction between a sum and
a barycenter matters twice, for division by three at the
start and for division by five at the end.

Work first over \(\mathcal O[1/2]\), set \(\phi=1+t\), and
use the coordinates of \S\ref{rf:sec-ico-evaluation} before
normalization to a unit sphere. Denote the new centered vectors
by \(v_i\) for \(X_i\), and by \(-v_i\) for \(Y_i\).
The three difference columns of the affine change of frame
have determinant \(-4\). Their Gram matrix is twice the
polar matrix of \(q_I\), so the squared norm is \(4q_I\)
on differences. In particular
\[
 \mathcal V=\{\operatorname{cyc}(\pm1,\pm\phi,0)\},\qquad
 \lambda=2t-1=\phi^{-3},\qquad
 \mu=1+2t,\quad \mu^2=5.
\]
Here \(\operatorname{cyc}\) allows all cyclic permutations,
and signs are independent. Compute the incidence lists over
\(\mathcal O\) and keep their labels on specialization.
Edges have squared length \(4\), coedges \(4\phi^2\).
Every pair other than an opposite pair is of exactly one of
these types. A face is a triangle of edges, a coface a
triangle of coedges. For the edges and faces see
\citep[pp.~335--336]{Hua2026}. Here we apply the same
triangle rule to the complementary chords.

Write \(\Delta,\Delta'\) for the oriented edge and coedge
differences, and \(\Phi,\Phi'\) for the sums of three
vertices of faces and cofaces. Denote the set of doubles
of vertices by \(S=2\mathcal V\). We have
\begin{equation}\label{rf:eq-ico-families}
\begin{aligned}
 \Delta&=\{\operatorname{cyc}(\pm2,0,0),\
                     \operatorname{cyc}(\pm1,\pm t,\pm\phi)\},
 &\Delta'&=t'\Delta,\\
 \Phi&=\{\operatorname{cyc}(0,\pm\phi^3,\pm\phi),\
                         \phi^2(\pm1,\pm1,\pm1)\},
 &\Phi'&=\lambda\Phi .
\end{aligned}
\end{equation}
Indeed, two vertices are adjacent just when their dot product
is \(\phi\). For \(v_0=(1,\phi,0)\) the neighbors are
\(v_1,v_2,v_3,v_4,-v_5\), in the cyclic order
\(v_1,v_2,v_4,-v_5,v_3\). Taking the differences with \(v_0\)
and adding \(v_0\) to each consecutive pair gives the two
lists on the left under signs and cyclic permutations.
The coedge test replaces \(\phi\) by \(-\phi\) in the dot
product. Equivalently, conjugate \(\phi\) to \(-t\),
interchange the first two axes and scale by \(\phi\).
This restores the vertex set and changes the edge length
squared to \(4\phi^2\). Applied to the two lists it gives the
right-hand column. Negating one endpoint changes an edge
into a coedge. Thus the sets of twice the centered midpoints
of edges and coedges are \(\Delta'\) and \(\Delta\), respectively.
The five neighbors displayed above sum to \(\mu v_0\), so
twice the sum of the five centered neighbors at each vertex
gives the family \(\mu S\). In the original affine frame the
sum of the five positions must first be diminished by \(5o\).

\begin{proposition}\label{rf:prop-ico-planes}
For a face of sum \(n\in\Phi\), its three neighboring
projective planes meet in the section \([n:\mu]\).
For a coface of sum \(n'\) the section is \([n':-\mu]\).
These assertions hold after arbitrary base change over
\(\mathcal O[1/2]\). In particular the intersection is at
infinity over \(V(\mu)\).
\end{proposition}
\begin{proof}\label{rf:proof-ico-planes}
The plane of a face of sum \(m\) has equation
\(m\cdot x=\phi^4 w\) in coordinates \([x:w]\).
Indeed \(m\cdot v=1+\phi^2+2\phi=\phi^4\) for each vertex
of that face. The face is a plane over the base since its
two edge differences have a unit minor. For \(012\) and
\(024\) below the minors in the first two coordinates
are \(2t\) and \(2\).

For the face \(012\) formed by \(v_0,v_1,v_2\), the sum is
\(n=(0,\phi^3,\phi)\). Its neighbors are \(013,024,125\),
with normals
\[
 (0,\phi^3,-\phi),\qquad \phi^2(1,1,1),\qquad
                          \phi^2(-1,1,1).
\]
Their equations give \(x_1=0,\ x_2+x_3=\phi^2w\) and
\(\phi^3x_2-\phi x_3=\phi^4w\).
Eliminating \(x_3\) gives \(\mu x_2=\phi^3w\).
Thus the solutions form the free line generated by
\((n,\mu)\), without cancelling \(\mu\)
(Figure~\ref{rf:fig-ico-section}).

The other type is \(024\), with sum \(\phi^2(1,1,1)\).
Here the neighboring normals are the three cyclic permutations
of \((0,\phi^3,\phi)\). Subtracting their equations forces
\(x_1=x_2=x_3\). Indeed, on the two consecutive differences
the determinant up to sign is
\(\phi^6-\phi^4+\phi^2=2\phi^4\), a unit. The remaining
equation is \(\mu x_1=\phi^2w\). Signs and cyclic permutations
give all faces. Conjugation and the same similarity as in
\eqref{rf:eq-ico-families} give the coface formula, since
\(\mu'=-\mu\).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=4.2cm,y=4.2cm,font=\small]
\pgfmathsetmacro{\g}{(1+sqrt(5))/2}
\pgfmathsetmacro{\s}{sqrt(5)}
\coordinate (P) at ({\g^3/\s},{\g/\s});
\coordinate (M) at (\g,0);
\coordinate (B) at ({\g^3/3},{\g/3});
\coordinate (C) at (1,\g);
\fill[black!6] (M)--(P)--(C)--cycle;
\draw[->] (.72,0)--(2.42,0) node[right] {\(x_2\)};
\draw[->] (.84,-.24)--(.84,1.94) node[above] {\(x_3\)};
\draw[thick] (.93,{1+\g-.93})--(2.29,{1+\g-2.29})
    node[right] {\(024,\ 125\)};
\draw[thick] (1.55,{\g^2*(1.55-\g)})--(2.17,{\g^2*(2.17-\g)})
    node[above] {\(013\)};
\draw[very thick] (M)--(C);
\draw[densely dashed] (.84,{.84/\g^2})--(2.32,{2.32/\g^2})
    node[right] {normal to \(012\)};
\foreach \p in {M,B,C,P}{\fill (\p) circle (1.6pt);}
\node[below right] at (M) {\((\phi,0)\)};
\node[above right] at (C) {\(v_2\)};
\node at ({\g^3/3-.227},{\g/3+.112}) {\(n/3\)};
\node at ({\g^3/\s+.267},{\g/\s-.039}) {\(n/\mu\)};
\node[left] at (1.178,1.05) {\(012\)};
\end{tikzpicture}
\caption{Section \(x_1=0\) in the real chart \(w=1\),
\(\phi=(1+\sqrt5)/2\). The heavy segment runs from the
midpoint of edge \(01\) to \(v_2\). The two neighboring
planes \(024,125\) have the same trace in this section.
Their intersection with \(013\) is farther along the face
normal than the barycenter. See
Proposition~\ref{rf:prop-ico-planes} and
\citet[cote~70, scan~77]{GrothCote70}.}
\label{rf:fig-ico-section}
\end{figure}

\paragraph{The factors five and ten.}\label{rf:par-ico-ten}
Over \(D(5)\) write \(D,D'\) for the two sets of affine
intersection points. The equations give
\[
  5D=\mu\Phi,\qquad 5D'=-\mu\Phi',\qquad D'=-\lambda D.
\]
Scan~77 calls the face vectors triple barycenters and also
considers sixfold barycenters. In the first convention
\(\Psi=\mu\Phi\) uses \(\Psi=5D\). In the second, the face
vectors double and the same equation uses \(10D\), the
multiplier written beside \(\Psi\). The sum convention still
works where three vanishes. Finally
\((2t-1)(2t'-1)=-1\). The two reciprocal set equalities
on the sheet hold because \(-\Phi=\Phi\). This explains why
the sign of the norm matters for an individual vector even
when it disappears from the family.

\subsection{Thirty-one directions and their reductions}\label{rf:sec-ico-directions}
The numbers \(6,15,10\) on cote~70
\citep[scan~79]{GrothCote70} count axes through vertices,
edge directions and normals to faces. How are these three
sets situated in one projective plane? Consider two
reductions. Over \(\F_5\) they fill
the plane. Over \(\F_4\) sixteen of the directions become
one point. They separate again modulo four.

Return to the original coordinates and use the following
integral representatives. For a vertex \(P\), write
\(s(P)=2P-h\). For faces take the sum of the three such
vectors. Thus our list, one line per opposite pair, is
\begin{equation}\label{rf:eq-ico-rays}
 [s(P)],\qquad [P-Q]\ \ (\text{edge}),\qquad
 [s(P)+s(Q)+s(T)]\ \ (\text{face}).
\end{equation}
Over \(D(2)\) these become the directions of
\(\mathcal V,\Delta,\Phi\) above. Each face sum is normal
to the face by its plane equation. Where the polar form
degenerates we keep the indicated integral vector.

\begin{proposition}\label{rf:prop-ico-directions}
The list \eqref{rf:eq-ico-rays} gives \(31\) sections of
\(\mathbf P^2_{\mathcal O}\). Two different sections meet
precisely over \(V(2)\), with that scheme structure, if both
are vertex or face sections. All other pairs are disjoint.
The sixteen sections that meet give all lifts of their
common point to \(\mathcal O/(4)\).
\end{proposition}

\begin{proof}\label{rf:proof-ico-directions}
First invert two. All representatives in the three lists
have a unit coordinate. For two nonzero coordinates the
support fixes the cyclic position and the ratios to compare
are \(\pm\phi\) and \(\pm\phi^{-2}\).
Here \(\phi^3-1=2\phi\) and \(\phi^3+1=2\phi^2\).
For three nonzero coordinates a face has equal coordinates
up to signs. An edge has cyclic type \((1,t,\phi)\) up to
signs. Its three successive ratios up to signs are
\(t,\phi^2,t\), which distinguish its cyclic position
since \(\phi^3\ne\pm1\) in every residue field here.
Also \(t\ne\pm1\). Signs modulo a common sign now distinguish
the individual directions. This gives
\(6+(3+12)+(6+4)\) different points.

At two put \(k=\mathcal O/(2)=\F_4\), and use the quotient
\[
 \pi:k^3\longrightarrow k^2,\qquad
 (x,y,z)\longmapsto(x+tz,y+z).
\]
Its kernel is the polar radical \(kh\).
In particular both endpoints of an antipodal pair have the
same image \(a_i=\pi(X_i)=\pi(Y_i)\). These six images form
a hyperoval in the affine chart of \(\mathbf P^2(k)\), that
is, six points with no three collinear
\citep[Definition~2.16, p.~23]{BishnoiFiniteGeometry}.
Indeed the affine functions on the quotient pull back to
the functions \(L\) in the proof of
Theorem~\ref{rf:thm-ico-evaluation} in characteristic two.
The condition on their linear parts is precisely that they
kill \(h\). Any three of the six evaluations are independent
by \eqref{rf:eq-ico-differences}.

The six \(a_i\) sum to zero, directly from their coordinates.
Hence all fifteen pair sums \(a_i+a_j\) with \(i<j\) are
different. Equality on disjoint pairs would leave the
remaining two points equal. Each pair of indices occurs
on an edge, since changing the sign at one end exchanges
edges and coedges. The edge vectors thus have different
nonzero images under \(\pi\). They also give different
projective points, since their common value \(q_I=1\)
forces any proportionality factor to have square one.
All vertex and face vectors reduce to \(h\), a nonzero
vector. This proves primitivity everywhere and separates
the edge directions from the common point.

Every lift of \([h]\) modulo four has a representative
\(-h+2z\). Two such vectors give the same lift precisely
when their parameters differ modulo two by a multiple of \(h\):
the rescaling unit must be \(1+2c\). Thus \(\pi(z)\)
parametrizes the lifts. For vertices the parameters are
\(a_i\), and for a face with pair labels \(i,j,l\) they are
\(a_i+a_j+a_l\), since the extra \(-2h\) disappears in
the quotient. Figure~\ref{rf:fig-ico-reductions} lists every
value once. One can recover its ten triples by taking three
columns \(i,j,l\) of the vertex list and choosing signs so
the three dot products are \(\phi\). This is possible just
when the product of the three signs of the original dot products divided by \(\phi\) is \(+1\).

Finally the coincidence ideal is generated by the two-row
minors of the two vector columns. For the sixteen sections
these minors lie in \((2)\). Dividing them by two and reducing
gives the coordinates of \(h\wedge(z-z')\), up to sign,
with at least one nonzero entry for any two distinct lifts.
After division they therefore generate the unit ideal at
two, and we have already checked disjointness elsewhere.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{minipage}[t]{.46\linewidth}
\centering
\textbf{The sixteen lifts}\\[5pt]
\(\pi(z)=(a,b)\) over \(\F_4\)\\[4pt]
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{c|cccc}
\(b\backslash a\)&\(0\)&\(1\)&\(t\)&\(1+t\)\\ \hline
\(0\) &\textbf{0}&\textbf{1}&145&045\\
\(1\) &\textbf{2}&012&\textbf{3}&013\\
\(t\) &235&\textbf{4}&\textbf{5}&234\\
\(1+t\) &035&024&134&125
\end{tabular}
\end{minipage}\hfill
\begin{minipage}[t]{.52\linewidth}
\centering
\textbf{The thirty-one directions}\\[5pt]
\([x:y:1]\) over \(\F_5\)\\[4pt]
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{c|ccccc}
\(y\backslash x\) &0&1&2&3&4\\ \hline
0 &E&F&\textbf{V}&\textbf{V}&F\\
1 &F&F&E&E&F\\
2 &\textbf{V}&E&E&E&E\\
3 &\textbf{V}&E&E&E&E\\
4 &F&F&E&E&F\\ \hline
\([x:1:0]\) &E&F&\textbf{V}&\textbf{V}&F
\end{tabular}\\[4pt]
\([1:0:0]\) is E.
\end{minipage}
\caption{Left, the lifts in Proposition~\ref{rf:prop-ico-directions}.
A bold index identifies a vertex pair, a triple the three
pairs met by a face and its opposite. Right, the Cartesian
coordinates of \S\ref{rf:sec-ico-faces} at \(t=2\). The
vertex, edge and face directions are marked V, E and F.
Compare \citet[cote~70, scan~79]{GrothCote70} and
\citep[Theorem~66.1, p.~338]{Hua2026}.}
\label{rf:fig-ico-reductions}
\end{figure}

\paragraph{The plane over five elements.}\label{rf:par-ico-five}
Here is a geometric proof of the count in
\citep[Theorem~66.1 and the following remark, p.~338]{Hua2026}.
Grothendieck gives the direction table and the vector count on archive page~78 of cote~70 \citep{GrothCote70}. Parts~(6) and~(7) of the theorem give the orthogonality and tangent tests.
Use the Cartesian coordinates of \S\ref{rf:sec-ico-faces},
where \(\phi=3\). The norm \(N=x^2+y^2+z^2\) has values
\[
  1+\phi^2=0,\qquad 4,\qquad 3\phi^4=3
\]
on the vertex, edge and face lists. Its factor of four
relative to \(q_I\) preserves square classes. These directions
are distinct by Proposition~\ref{rf:prop-ico-directions}, and
\(6+15+10=31\) exhausts the plane.

For a nonisotropic \(v\), the determinant on \(v^\perp\)
has square class \(1/N(v)\), by orthogonal direct sum.
A nonsingular binary form is isotropic just when minus its
determinant is a square, and \(-1\) is a square here.
Thus the polar line of an edge direction cuts the conic in
two rational points. For a face direction the two intersection
points are conjugate over \(\F_{25}\), giving a single closed
point of degree two. This realizes the split and connected
divisors on scan~79. The points of contact of the tangents
through \([v]\) are exactly the rational intersections on
that polar line. Edges are therefore exterior and faces
interior, in the terminology of
\citet[Corollary~2.22, p.~25]{BishnoiFiniteGeometry}.

There are four nonzero vectors per direction. The twelve
centered vertices give two on each isotropic direction,
and their doubles supply the other two. Thus the partial
count \(113\) on the sheet gains twelve and becomes
\[
            125=1+24+60+40,
\]
in order zero, nonzero isotropic vectors, square and
nonsquare nonzero values. Figure~\ref{rf:fig-ico-reductions}
gives the individual classes. The next comparison uses the
same twelve vertices as points of two finite incidence models.
For the permutation from edge directions to midpoint axes
and the construction of the face matching by chords of
this conic see \S\ref{pent:axes}.

\Needspace{5\baselineskip}
\begin{remark}[Explicit finite-field identifications]\label{rf:rem-ring-known-specializations}
Write \(\F_4=\F_2[\alpha]/(\alpha^2+\alpha+1)\). The set
\[
 S_\alpha=\{U\in M_2(\F_4):\operatorname{tr}U=1,\ \det U=\alpha\}
\]
has twelve elements. Conjugation induces \(\PGL_2(\F_4)=\PSL_2(\F_4)\), of order \(60\). The involution \(U\mapsto U+I\) is antipodism. Among distinct nonantipodal pairs, the values \(\operatorname{tr}(UV)=\alpha\) and \(\alpha+1\) give two graphs of thirty edges each; each has the icosahedral incidence structure and full automorphism group of order \(120\).

Over \(\F_5\), the twelve vertices are the classes of nonzero vectors modulo sign. The conditions \(\det(v,w)\in\{1,-1\}\) and \(\det(v,w)\in\{2,-2\}\) give the two graphs of thirty edges, and multiplication by two is antipodism. The group preserving their unordered pair is exactly \(\GL_2(\F_5)/\{I,-I\}\), of order \(240\); quotient by antipodism is \(\PGL_2(\F_5)\), of order \(120\).

The following tables give actual incidence isomorphisms from the icosahedral row of Table~\ref{rf:tab-poly-models}, specialized at \(t=\alpha\) or \(t=2\). They also specify all twelve images, rather than identifying configurations by their counts.
\end{remark}
\sourcecredit{Grothendieck's cote~83 \citep{GrothCote83}, scan~6 (archive page~5), has the trace-one determinant-fiber counts; scan~8 (page~7) gives the projective centralizer and two five-element orbits. Scans~12 and~16 (pages~11 and~15) give the corrected trace-product edge rule. The characteristic-five determinant extension is on scan~59, archive page~58; the primitive-column map is on scans~60--61, pages~59--60. The trace-product identity and the primitive-column map below identify the corrected finite models explicitly.}
\begin{proof}\label{rf:rem-ring-known-specializations:proof}
In characteristic two write \(U=\left(\begin{smallmatrix}a&b\\c&1+a\end{smallmatrix}\right)\). The determinant equation is \(bc=\alpha+a+a^2\). This right side is nonzero for each of the four \(a\), giving three choices of \(b\) and a unique \(c\), hence twelve matrices. The polynomial \(X^2+X+\alpha\) has no root in \(\F_4\), as substitution of its four elements shows. All these matrices have this irreducible characteristic polynomial, so conjugation is transitive. Their centralizer is \(\F_{16}^{\times}\); quotient by scalar matrices gives order five, and the conjugation group has order \(180/3=60\). Every nonzero element of \(\F_4\) is a square, so each projective class has a determinant-one representative. Cayley--Hamilton gives
\[
 U^2=U+\alpha I,\qquad U^4=U+I,\qquad U^5=\alpha I.
\]
Thus \(U\) has order fifteen. A matrix commuting with \(U\) and belonging to \(S_\alpha\) is \(U+bI\) with \(b^2+b=0\), hence is \(U\) or \(U+I\). The order-five projective centralizer acts freely on the other ten matrices, in two orbits.

Table~\ref{rf:tab-small-four} writes a matrix as its row-ordered tuple \((a,b,c,d)\). In its finite-field entries only, the symbols \(2\) and \(3\) stand for \(\alpha\) and \(\alpha+1\); addition and multiplication there are those of \(\F_4\). Its final column lists all neighbors for the trace-product value \(\alpha\). In Table~\ref{rf:tab-small-five}, coordinates are residues modulo five and vectors are taken modulo sign; neighbors have determinant \(\pm1\).
\begin{table}[htbp]\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{rlll}\toprule
Index & Affine vertex & Finite object & Neighbors\\\midrule
0&\((0,0,0)\)&\((0,1,2,1)\)&\(1,2,5,7,10\)\\
1&\((0,0,1)\)&\((1,2,1,0)\)&\(0,3,5,7,11\)\\
2&\((0,1,0)\)&\((2,2,2,3)\)&\(0,4,5,9,10\)\\
3&\((0,1,3)\)&\((0,3,3,1)\)&\(1,4,5,8,11\)\\
4&\((0,3,1)\)&\((2,3,1,3)\)&\(2,3,5,8,9\)\\
5&\((1,0,0)\)&\((2,1,3,3)\)&\(0,1,2,3,4\)\\
6&\((2,2,2)\)&\((3,1,3,2)\)&\(7,8,9,10,11\)\\
7&\((3,1,3)\)&\((3,3,1,2)\)&\(0,1,6,10,11\)\\
8&\((3,2,2)\)&\((1,1,2,0)\)&\(3,4,6,9,11\)\\
9&\((3,2,3)\)&\((0,2,1,1)\)&\(2,4,6,8,10\)\\
10&\((3,3,1)\)&\((1,3,3,0)\)&\(0,2,6,7,9\)\\
11&\((3,3,2)\)&\((3,2,2,2)\)&\(1,3,6,7,8\)\\
\bottomrule\end{tabular}
\caption{The explicit icosahedral map over \(\F_4\).}\label{rf:tab-small-four}\end{table}

Each affine point in a table is mapped to the displayed matrix or vector. Substituting these twelve points into the three affine generators of \eqref{rf:eq-poly-universal}, and substituting the displayed finite objects into their trace or determinant condition, gives the neighbor columns. Equivalently, the three generator permutations in the row order \(0,\ldots,11\) are
\[\begin{aligned}
 \sigma_{4,0}&=(\ 0\ 5)(\ 3\ 7)(\ 4\ 10)(\ 6\ 8),\\
 \sigma_{4,1}&=(\ 1\ 10)(\ 2\ 5)(\ 3\ 9)(\ 6\ 11),\\
 \sigma_{4,2}&=(\ 1\ 2)(\ 3\ 4)(\ 7\ 10)(\ 9\ 11),\\
 \sigma_{5,0}&=(\ 0\ 5)(\ 3\ 7)(\ 4\ 8)(\ 6\ 11),\\
 \sigma_{5,1}&=(\ 1\ 8)(\ 2\ 5)(\ 3\ 10)(\ 6\ 9),\\
 \sigma_{5,2}&=(\ 1\ 2)(\ 3\ 4)(\ 7\ 8)(\ 9\ 10),\\\end{aligned}\]
These permutations preserve the listed graph, and its edge through affine \(0,e_1\) is the selected base edge. Their edge orbit is exactly the thirty pairs given by the neighbor columns: apply the three displayed permutations to that pair until closed. Thus the tables give a bijection preserving and reflecting every selected edge. Each neighbor set is a five-cycle, so the graph has exactly \(12\cdot5/3=20\) triangles, two through every edge. The base triangular face and its group orbit give those twenty triangles, proving preservation and reflection of the selected faces as well. In each table the antipode is the unique vertex at graph distance three, as the neighbor lists verify.

The integral model theorem consequently bounds the full automorphism group of the displayed graph by \(120\): a graph automorphism preserves its triangular faces and is an automorphism of that incidence structure. In characteristic two, conjugation and antipodism provide \(120\) such permutations. Antipodism commutes with conjugation and is not one of its permutations. Indeed, a conjugating matrix realizing \(U\mapsto U+I\) on all twelve objects would commute with all their differences. Differences of the three matrices \((0,1,\alpha,1)\), \((0,\alpha,1,1)\), \((0,\alpha+1,\alpha+1,1)\) span both off-diagonal matrix units, so such a matrix would be scalar, a contradiction. This proves equality of the group order. To identify the second graph explicitly, let \(U^{(2)}\) denote entrywise Frobenius and set \(\eta(U)=U^{(2)}+(\alpha+1)I\). Then \(\eta\) preserves trace one and determinant \(\alpha\), and
\[
 \operatorname{tr}(\eta(U)\eta(V))=\operatorname{tr}(UV)^2.
\]
It therefore interchanges the two edge conditions and is a bijection: \(\eta^2(U)=U+I\). This gives an isomorphism of their graphs and the same automorphism-group order for the second one.

\begin{table}[!htbp]\centering\small\setlength{\tabcolsep}{4pt}
\begin{tabular}{rlll}\toprule
Index & Affine vertex & Finite object & Neighbors\\\midrule
0&\((0,0,0)\)&\((0,1)\)&\(1,2,5,7,8\)\\
1&\((0,0,1)\)&\((1,0)\)&\(0,3,5,7,9\)\\
2&\((0,1,0)\)&\((1,2)\)&\(0,4,5,8,10\)\\
3&\((0,1,3)\)&\((2,1)\)&\(1,4,5,9,11\)\\
4&\((0,3,1)\)&\((2,3)\)&\(2,3,5,10,11\)\\
5&\((1,0,0)\)&\((1,1)\)&\(0,1,2,3,4\)\\
6&\((1,4,4)\)&\((2,2)\)&\(7,8,9,10,11\)\\
7&\((2,1,3)\)&\((1,4)\)&\(0,1,6,8,9\)\\
8&\((2,3,1)\)&\((1,3)\)&\(0,2,6,7,10\)\\
9&\((2,3,4)\)&\((2,4)\)&\(1,3,6,7,11\)\\
10&\((2,4,3)\)&\((2,0)\)&\(2,4,6,8,11\)\\
11&\((2,4,4)\)&\((0,2)\)&\(3,4,6,9,10\)\\
\bottomrule\end{tabular}
\caption{The explicit icosahedral map over \(\F_5\).}\label{rf:tab-small-five}\end{table}

In characteristic five a matrix of determinant \(\pm1\)
preserves each graph and one of determinant \(\pm2\)
exchanges them. The kernel consists of \(\pm I\), by testing
the two basis vectors and their sum. Thus all \(240\) possible
permutations preserving the unordered pair occur. Multiplication
by two generates the scalars modulo sign, giving the asserted
projective quotient. For the action on the four orientations
see Theorem~\ref{pent:extensions}.

Finally, on this trace-one fiber of fixed determinant,
\[
 \det(U+V)=1+\operatorname{tr}(UV).
\]
It follows either by expanding four entries or from \(\det(U+V)=\det U+\det V+\operatorname{tr}U\operatorname{tr}V-\operatorname{tr}(UV)\). The right side in characteristic two is \(1+\operatorname{tr}(UV)\). Grothendieck's later table on scan~16 has these values.
\end{proof}

\paragraph{Two choices of the root.}\label{rf:four-roots}
The \(\alpha\) of Table~\ref{rf:tab-small-four} is \(t\).
There is a useful second set of coordinates, especially for
following an edge into the plane of directions. In
\citet[\S A.1, (A.18)]{IVArithmeticRegular} the determinant is
the \emph{other} root \(b=t+1\). Write \(W\) for the matrix
in that formula. In the affine frame of this chapter it is
\begin{equation}\label{rf:four-W}
 W(x,y,z)=
 \begin{pmatrix}0&t\\ t&1\end{pmatrix}
 +x\begin{pmatrix}t&1\\1&t\end{pmatrix}
 +y\begin{pmatrix}1&b\\1&1\end{pmatrix}
 +z\begin{pmatrix}1&1\\b&1\end{pmatrix}.
\end{equation}
The three coefficients form a basis of the trace-zero matrices.
In fact the sum of the last two has zero diagonal and both
off-diagonal entries \(t\). Together with the first it gives the
scalar line, and the second separates the two off-diagonal entries.
The linear part takes \(h=(b,t,t)\) to the identity.
At the \emph{same} affine vertex \(P\), the entry \(U\) of
the table is
\begin{equation}\label{rf:four-basis}
 U(P)=H W(P)^{(2)}H^{-1},\qquad
 H=\begin{pmatrix}1&1\\ b&t\end{pmatrix}.
\end{equation}
Here the square is entrywise on the value, including the
coordinates. Substitution in the twelve rows proves the formula.
For instance the upper right entry at the origin changes from
\(t\) to \(1\). Thus the trace attached to an edge changes from
\(b\) to \(t\). Changing the determinant by adding \(tI\) would
leave all pair traces unchanged and interchange the roles of the
two graphs.

\paragraph{Walking around a vertex.}\label{rf:four-link}
Grothendieck first tests the two values in the prime field
\citep[scans~3, 6, 8 and~10]{GrothCote83}. These actually
detect equality and opposition. In that order the traces
are \(1,0\), since \(U^2=U+\alpha I\) and
\(U(U+I)=\alpha I\). The determinants of the sums are \(0,1\).
This separates the two labels beside the cases at the foot of
scan~12. In the last case we read \(V=U+I\), as on scan~16
\citep[scan~12, readings and calculation M2]{IVTraceNotes83}.
The determinant test uses the
additional \(1\) from polarization. We follow the final table
and proposition on scan~16, archive page~15. Compare the
transcription and interpretation of pp.~2--15 by Claude Opus~5.5
and the enumeration by GPT-6 Astra in ChatGPT Pro mode
\citep[claims 4331--4333]{IVCote83Dossier}.

Use either determinant \(\alpha\) and put \(\alpha'=1+\alpha\).
Fix \(U\in S_\alpha\). For \(V\ne U,U+I\), the trace
\(T=\operatorname{tr}(UV)\) is constant on each of the two
orbits under conjugation by \(U\). Adding \(I\) to \(V\)
changes the trace by one. The two values are
\(\alpha,\alpha'\), by the neighbor column and
\eqref{rf:four-basis}. Consequently the action on ordered
pairs of either trace is simply transitive.
Conjugation by \(U\) takes a single step in either pentagon.
Indeed \(U^{-1}=(U+I)/\alpha\), so
\[
 \operatorname{tr}(VUVU^{-1})
   =\frac{T^2+T+\alpha}{\alpha}=\alpha.
\]
We used \(\operatorname{tr}((VU)^2)=T^2\) and
\(\operatorname{tr}(UV^2)=T+\alpha\).
In the orbit of the neighbors the two steps of size two
are therefore the diagonals. The other orbit follows by
antipodism. In particular the five traces from \(V\) in
successive order are \(1,\alpha,\alpha',\alpha',\alpha\).
The eigenvalues of \(U\) itself are in
\(\F_{16}\setminus\F_4\). The pair \(\alpha,\alpha'\)
written beside the calculation on scan~16 belongs to the
determinant-one row of scan~6.

\paragraph{What the face sum remembers.}\label{rf:four-sum}
The last line of scan~16 takes the determinant of the sum
of the three vertices of a face. It gives the missing link
between the rows of the table on scan~6. For a triple \(B\)
of distinct vertices put \(M_B=\sum_{U\in B}U\).
It has trace one, and polarization gives
\[
   \det M_B=\alpha+
       \sum_{\{U,V\}\subset B}\bigl(1+\operatorname{tr}(UV)\bigr).
\]
Call an edge red and a coedge blue. A coface is a face
of the blue graph. The last column below counts triples
above \emph{each} sum in the indicated determinant fiber.
\begin{center}
\begin{tabular}{@{}lrrr@{}}
\toprule
Triple & Number & \(\det M_B\) & Per sum\\
\midrule
Face                  &20&1&1\\
One red side          &60&1&3\\
Coface                &20&0&1\\
Two red sides         &60&0&3\\
An antipodal pair and a third vertex &60&\(\alpha\)&5\\
\bottomrule
\end{tabular}
\end{center}
Indeed the ordered pairs give \(30\) sides of each color,
besides the six antipodal pairs. In a link five unordered
pairs of neighbors are diagonals. Choosing the vertex between
two red sides thus gives \(12\cdot5\) triples, and similarly
for blue. The centralizer is transitive on the diagonals.
It is also transitive on consecutive pairs. In the last row
the third vertex is joined by a red side to exactly one
member of the pair. This proves transitivity in every row.

A trace-one matrix of determinant zero is the projection onto
one line along a different one. Adding \(\alpha I\) gives the
determinant-one fiber. Thus each consists of a single orbit
of \(5\cdot4=20\) matrices. Together with the two sets of
twelve this accounts for the whole trace-one hyperplane.
The sum is equivariant, which proves the last column.
Equivalently, turning over two vertices of a face leaves
the sum unchanged and produces its three companions in the
second row. The same holds for a coface. With an antipodal
pair the sum is just the antipode of the third vertex.
In particular a face can be recovered from its sum if
one knows that it is a face. In \S\ref{pent:trace-faces}
we recover the neighboring faces directly from that matrix.

\paragraph{The rank-one case.}
For \(m=1\), the same statements include the unique pinned action \(z\mapsto1-z\), with parameter scheme \(\Spec\Z\). In the quadratic formulas the products are empty, so
\[
 q=z^2,\qquad f=z^2-z,\qquad
 \det H=2,\quad\det K=-1,\quad\Delta_q=1,\quad\Delta_F=-1.
\]
Indeed, the two flag-frame points are \(0,1\), and their interchange is the unique affine involution moving them. For a quadratic polynomial \(az^2+bz+d\), invariance under that interchange is \((a+b)(1-2z)=0\), hence \(b=-a\) by the constant coefficient. The direction projective quadric is empty: in its only projective chart \(z\) is invertible and \(z^2=0\). The compactification \(z(z-t)=0\) consists of the disjoint sections \([t:z]=[1:0],[1:1]\); their defining linear forms are an invertible coordinate pair. Its center equation is \(2o=1\). The finite-face incidence criterion uses the same direct-summand and minor argument in this rank, including the two distinct point sections. Thus the normal-form, invariant-polynomial, smoothness and finite-incidence statements include \(m=1\).

\section{Universal incidence for the nine integral models}\label{rf:sec-integral-incidence}
Why should the face lattice survive at a prime where even the
center disappears? Grothendieck reduces the question for one
triangular face to the last coordinates of the nine other
vertices \citep[cote~70, scan~95]{GrothCote70}.
We use the same test for all nine models. The geometric proof
below explains the result. The subsequent determinant tests
give a second way to reproduce every entry of the tables.

\subsection{Why nine ordered pairs?}\label{rf:sec-nine-pairs}
Two questions arise from Table~\ref{rf:tab-poly-models}.
What forces a finite group to occur in this list? Why does
each listed group still give the same incidences after reduction?
Grothendieck takes up the first on cote~85
\citep[scans~75--81]{GrothCote85}. We follow his argument
through the invariant conic, using the distinction between an
eigenvalue and a rotation on scan~77 and the conjugate forms of
the positivity test on scan~81
\citep[K85-06, scans~77--81]{IVSigns85}.
For the list of cases see \citet[items~116--119]{IVDossier85}
and \citet[study~079, characteristic-zero classification]{IVPlatonic85}.
The incidence calculation below answers the second question
independently.

\begin{theorem}\label{rf:thm-nine-characteristic-zero}
Let \(k\) be a field and \(G\) the affine group generated by
\eqref{rf:eq-poly-universal} over \(k\). Keep the flag and
the order of its three generators, with no prescribed quotient.
In characteristic zero \(G\) is finite exactly for those pairs
in Table~\ref{rf:tab-poly-models} defined over \(k\).
There are three pinned isomorphism classes over every such
field and six more precisely when \(\sqrt5\in k\).
In characteristic \(p>0\), \(G\) is finite exactly when
\(a,b\) are algebraic over \(\mathbb F_p\).
\end{theorem}
\begin{proof}\label{rf:thm-nine-characteristic-zero:proof}
Write \((\alpha_0,\alpha_1)=(a,b)\) and
\(\beta_i=\alpha_i+2\), the \(b_i\) of the conic calculation.
The face and vertex rotations are \(T_i=s_is_{i+1}\) for
\(i=0,1\), respectively. In the homogeneous flag frame of
Proposition~\ref{rf:prop-ring-pinned},
\[
 T_i e_i=e_{i+1},\qquad
 T_i^2e_i=e_{i+2}+(1+\alpha_i)(e_{i+1}-e_i).
\]
Thus three successive iterates starting with \(e_i\) are
independent. The image of \(T_i-1\) lies in the span of
\(a_i,a_{i+1}\), on which \(T_i\) has trace \(\alpha_i\)
and determinant one. Hence its minimal polynomial on the
whole homogenized space is
\[
             (X-1)(X^2-\alpha_iX+1).
\]
This is the cyclic block in the polygon calculation
\citep[Theorems~66.3--66.4, pp.~340--342]{Hua2026}.

Let \(\nu_i\) be the multiplicative order of a root \(\zeta_i\)
of the quadratic. If \(G\) is finite then \(\zeta_i\) is a
root of unity, so \(\alpha_i=\zeta_i+\zeta_i^{-1}\) is
algebraic over the prime field. In positive characteristic the
converse follows at once. All entries of the generators then
belong to one finite field. This argument works in any finite
rank in the same normal form. It gives no incidence test.

For distinct roots, \(T_i\) has order \(\nu_i\). At a repeated
root in odd characteristic, \(+2\) gives a block of length
three at \(1\), and \(-2\) a block of length two at \(-1\).
The orders are \(p\) and \(2p\), respectively. In characteristic
two the common parameter zero gives order four. These are the
orders of the transformations. The eigenvalues themselves have
order one or two, including order one in characteristic two
(Proposition~\ref{rf:prop-period-affine-orders}).
In characteristic zero a nontrivial Jordan block precludes
finite order. Thus the bound on scan~81 starts at
\(\nu_i\geq3\), including three
\citep[K85-06, Q81.ink]{IVSigns85}.

\smallskip
\noindent\emph{The form at every real embedding.}
Now suppose \(G\) finite in characteristic zero.
Its matrices are defined over the totally real field
\(\mathbb Q(a,b)\). Each embedding in \(\mathbb R\) preserves
their multiplication table and their distinctness. At each
embedding the mean of a point orbit gives a fixed origin.
Average an inner product on directions over the group, and
normalize the squared length of \(a_0\) to two. In the basis
\(a_0,a_1,a_2\) the Gram matrix and its leading minors are
\begin{equation}\label{rf:eq-nine-gram}
 H=\begin{pmatrix}
 2&-\beta_0&0\\
 -\beta_0&2\beta_0&-\beta_0\beta_1\\
 0&-\beta_0\beta_1&2\beta_0\beta_1
 \end{pmatrix},
 \qquad
 \begin{gathered}
  2,\quad \beta_0(4-\beta_0),\\
  -2\beta_0^2\beta_1(a+b).
 \end{gathered}
\end{equation}
Indeed \(s_i a_i=-a_i\), and invariance against
\(s_i a_{i+1}=a_{i+1}+\beta_i a_i\) gives the upper
off-diagonal entries. Using \(s_{i+1}a_i=a_i+a_{i+1}\)
gives the successive diagonal ratios \(\beta_i\). The
end directions are orthogonal. Since the trace parameters
already lie strictly between \(-2\) and \(2\), the remaining
condition is
\[
                        a+b<0
               \qquad\text{at every real embedding}.
\]
In particular the boundary considered in the cancelled passage
on scan~78 is \(b=-a\). The intermediate expression \(b=-2a\)
there would give \(a+b=0\) only for \(a=0\).

\smallskip
\noindent\emph{The order bound.}
Extend to \(\mathbb C\). The form is nonsingular and the three
reflection directions are a basis. For every nonzero invariant
subspace, some reflection moves a vector of that subspace,
since a common fixed vector is perpendicular to all three
directions. Subtracting the vector gives a reflection direction
in the subspace. The nonzero adjacent entries then give both
its neighbors when present and hence the whole basis. Compare
\citep[Theorem~68.3, pp.~347--348]{Hua2026} and
Theorem~\ref{thm:ivs-irreducibility}.

On the smooth conic of isotropic lines the image \(P\) of
\(G\) therefore preserves no effective divisor of degree two
(\S\ref{rf:conic-invariance}). The kernel consists of scalars
in the orthogonal group, hence is contained in \(\{I,-I\}\).
In dimension three \(-I\) has determinant \(-1\). In particular
the rotations retain their orders.

For clarity, count the exceptional point orbits on this conic
\(Y\simeq\mathbb P^1_{\mathbb C}\). Every nonidentity element
fixes two points, and each point stabilizer is cyclic since
its action on the tangent line is faithful. Indeed a finite
order projectivity fixing a point with derivative one is the
identity in characteristic zero. If \(m_j>1\) are the stabilizer
orders, one per exceptional orbit, counting the pairs of a
nonidentity element and a fixed point gives
\[
  2(|P|-1)=\sum_j \frac{|P|}{m_j}(m_j-1).
\]
This is the Riemann--Hurwitz count on scans~78--79. The
quotient has genus zero by the same formula applied to
\(Y\to Y/P\). For comparison, the count in
\citet[\S5]{IVFaberIrregular} groups maximal cyclic subgroups
by conjugacy and so uses different multiplicities.

There are two or three exceptional orbits since \(|P|\geq3\)
and each summand after division by \(|P|\) lies in
\([1/2,1)\). With two, both stabilizers have order \(|P|\),
giving two fixed points. With three, the sum of the three
reciprocals exceeds one. In increasing order the first index
is two. If the second is two and the last is \(h\), then
\(|P|=2h\), giving an orbit of size two. Both alternatives
give forbidden divisors. This leaves
\[
  (2,3,3),\quad (2,3,4),\quad (2,3,5),
  \qquad |P|=12,\ 24,\ 60
\]
respectively. Every nonidentity element belongs to a point
stabilizer, so the two rotation orders are at most five.

The three indices are also the orders of the local
monodromies around the branch points. Removing the three
branch values gives a connected regular covering with group
\(P\). The loops about the punctures generate with product
one, hence give a surjection from the corresponding triangle
group. This explains the route by the punctured sphere on
scan~80. Its cancelled cellular argument for the ordinary
solids is unnecessary here. In particular the branch indices
need not be the orders of the two marked rotations together
with two.

\smallskip
\noindent\emph{Which pairs survive?}
Orders \(3,4,5\) give traces \(-1,0,t\) or \(t'\), with
\(t,t'\) the two choices for order five. The pair \((0,0)\)
gives equality in the positivity test. With zero and a golden
root, choose the embedding making that root positive. The sum
is then positive, as it is for two equal golden roots at the
same embedding. Two different golden roots have sum \(-1\).
This gives exactly the six order patterns on scan~77,
with two choices each for \((3,5),(5,3),(5,5)\).
The last pattern requires the two \emph{different} roots.

For existence, Proposition~\ref{rf:prop-poly-finite-calculation}
below enumerates the orbits directly from the matrices,
without the order bound. The four frame vertices occur in
each orbit, so the permutation action is faithful. Theorem~\ref{rf:thm-poly-integral} supplies the stronger incidence
statement. Uniqueness with the given parameters follows from
Proposition~\ref{rf:prop-ring-pinned}. The last six pairs
exist over \(k\) exactly when \(X^2+X-1\) splits there.
\end{proof}

\paragraph{Which group acts on the conic?}\phantomsection
\label{rf:nine-images}%
Over \(\mathbb C\) the three possible projective groups
above are, in the same order, \(A_4,S_4,A_5\), each unique
up to conjugacy \citep[Theorem~C]{IVFaberIrregular}.
For the field of definition compare
\citet[Proposition~1.1 and \S4]{BeauvillePGL2010}.
The identification with a projective line here is over the
algebraic closure. In particular, the conic of the positive
form has no real point.

For the tetrahedron the faithful permutation action on four
vertices gives \(G=S_4\). Its center is trivial, so its
projective image is also \(S_4\). The determinant-one
subgroup has index two and is \(A_4\). For the other rows the full orders
\(48,120\) cannot be projective orders on the list. The kernel
therefore contains the central antipode and the determinant
splits off this central factor. Thus the full groups are \(S_4\times C_2\)
for the cube and octahedron and \(A_5\times C_2\) for the
six golden models. Their determinant-one subgroups map
isomorphically to \(S_4\) and \(A_5\), respectively.
This distinguishes the full action from the rotations in
the standard groups of scan~79. For a check using the vertex
permutations, the two real embeddings and the repeated roots
in small characteristics see \path{code/verify_ternary_models.py}.

\subsection{The heights above one face}\label{rf:sec-face-heights}
Work first over the coefficient ring \(A\) in
Table~\ref{rf:tab-poly-models}. Label the vertex orbit of \(0\)
using \eqref{rf:eq-poly-universal}. Take \(D\) to be the
orbit of \(0\) under \(s_0,s_1\) and \(H=\{0,e_1\}\).
Both are sets of labels. We shall see that the plane \(z=0\)
cuts out exactly \(D\) and the \(x\)-axis exactly \(H\).
In the table a subscript on a height gives its multiplicity.
Write \(r=t\) or \(t'\), with \(r'\) the other root.

\begin{center}
\begin{tabular}{ccl}
\toprule
\((a,b)\)&\(|D|\)&Heights \(z\)\\
\midrule
\((-1,-1)\)&3&\(0_3,\ 1_1\)\\
\((0,-1)\)&4&\(0_4,\ 1_4\)\\
\((-1,0)\)&3&\(0_3,\ 1_3\)\\
\((-1,r)\)&3&\(0_3,\ 1_3,\ (1+r)_3,\ (2+r)_3\)\\
\((r,-1)\)&5&\(0_5,\ 1_5,\ (1+r)_5,\ (2+r)_5\)\\
\((r,r')\)&5&\(0_5,\ 1_5,\ (-r)_1,\ (-r')_1\)\\
\bottomrule
\end{tabular}
\end{center}

Here are full instructions for the small orbit calculation.
They also suffice to check the combinatorics used below.
Start a list \(L\) with \(0\). For each entry, in order of
insertion, append its three images unless already present,
using \(r^2=1-r\) after each operation. Repeat with just
the first two operations for \(D\). Read the last coordinates
in \(L\) to obtain the table. For example, in the
icosahedral row \(X_0,X_1,X_2\) lie at height zero,
\(X_3,X_4,X_5\) at height one, and their opposites at
\(2+t,1+t\), respectively. The three nonzero levels
give the nine unit heights of
\citep[pp.~336--337]{Hua2026}. In every row \(D\) accounts
for all the zeros. All other heights are units, since
\(r(1+r)=1\) and \(2+r=(1+r)^2\).

For clarity the rest of the finite calculation can be done
on subsets of \(L\). Apply the three permutations to
\((0,H,D)\), with the same rule for extending a list. Call
the resulting list \(\mathcal T\), and the sets of its second
and third entries \(\mathcal E,\mathcal F\). The checks,
with \(p=|D|\), are
\[
\begin{gathered}
 (|L|,|\mathcal E|,|\mathcal F|,|\mathcal T|)
       =(|V|,|E|,|F|,|G_A|)\quad\text{as tabulated},\\
 \{B\in\mathcal F:H\subset B\}=\{D,s_2D\},
 \qquad D\cap s_2D=H,\\
 \bigcap_{0\in B\in\mathcal F} B=\{0\},\qquad
 \#\{J\in\mathcal E:0\in J\subset D\}=2 .
\end{gathered}
\]
To reproduce the last two lines it suffices to filter the
two columns just described, without any further orbit.
Each face contains \(p\) vertices. The permutations
\(s_0,s_1\) act transitively on those of \(D\), so there
are exactly \(p\) edges within \(D\) by counting their
ends. The two faces at \(H\) and its two endpoints give
\(4|\mathcal E|\) flags in all, the size of \(\mathcal T\).
The three generators switch exactly the three ranks at the
initial flag. These checks use only labels.

\begin{lemma}\label{rf:lem-face-separation}
The unit heights and these subset relations imply that all
equalities and incidences among the selected points, lines
and planes persist under every nonzero base change.
\end{lemma}
\begin{proof}
Every translate of \(z=0\) has an equation obtained from
\(z\) by an invertible affine substitution. Its value at a
vertex outside the corresponding set is a unit. Thus
membership in every translated plane is exact. Different
vertices are separated by such a plane, by the intersection
at \(0\) and transitivity. Different face sets give different
planes, and the same set determines the same plane because
\(D\) contains the frame \(0,e_1,e_2\) of its plane.

The line of \(H\) lies in both planes at \(H\). Hence its
only vertices are the two labels in their intersection.
All lines are translates of this one. Their endpoint pairs
therefore distinguish them and determine them, since the
difference of the endpoints is unimodular. Finally a line
is in a plane precisely when both its endpoints are there.
This proves the assertion, including over rings with
nilpotents.
\end{proof}

For instance, take \(X_0,X_1\) and their line in the
icosahedron. If a third point is outside the initial plane,
its height already rules out incidence. The only other
candidate \(X_2\) has height one relative to the second
plane \(y=0\). This explains why two planes suffice even
when the twelve vertices have no common center.
The \(70\) nonzero heights in the nine rows thus account
for all \(9{,}907\) exclusions of
Table~\ref{rf:tab-poly-unit-tests}. The flag action is
faithful since \(0,e_1,e_2,e_3\) are a frame. A flag
stabilizer fixes the flags reached by each switch and
hence every flag. This also gives the tabulated group orders.

\subsection{The coefficient ideals}\label{rf:sec-ideal-incidence}

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-poly-unit-obstruction}
Let \(A\) be a ring and \(f_1,\ldots,f_m\in A\). These coefficients do not vanish simultaneously under any homomorphism \(A\to R\) to a nonzero ring if and only if \((f_1,\ldots,f_m)=A\). For \(A=\mathcal O\), write \(f_i=u_i+v_it\). This ideal is the whole ring if and only if the integer vectors
\begin{equation}\label{rf:eq-poly-lattice-test}
 (u_i,v_i),\qquad(v_i,u_i-v_i)\qquad(1\le i\le m)
\end{equation}
span \(\Z^2\), equivalently the gcd of their \(2\times2\) determinants is one.
\end{lemma}
\begin{proof}\label{rf:lem-poly-unit-obstruction:proof}
A unit-ideal expression for \(1\) cannot become zero in a nonzero ring. Conversely, a proper ideal gives the nonzero quotient in which all coefficients vanish. In the golden ring, multiplication by \(t\) sends \((u,v)\) to \((v,u-v)\). Since \(1,t\) generate \(\mathcal O\) over \(\Z\), the ideal is exactly the lattice spanned by \eqref{rf:eq-poly-lattice-test}. Integer row and column operations reduce a rank-two integer matrix to Smith normal form; the product of its two invariant factors is the gcd of the maximal minors. The lattice has index one exactly when that gcd is one. In rank less than two the gcd is zero and the ideal is proper.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-poly-flat-tests}
Work over \(A=\Z\) or \(\mathcal O\). Represent a point by its homogeneous column \(\widehat p=(p,1)\), a line by two columns \(u,v\) of an invertible affine matrix, and a plane by a unimodular homogeneous covector \(n\). The following coefficient lists test the indicated relations:
\[
\begin{array}{c|c}
\text{relation}&\text{coefficients that must vanish}\\\hline
 p\in\langle u,v\rangle&\widehat p\wedge u\wedge v\\
 p\in\ker n&n(\widehat p)\\
 \langle u,v\rangle\subset\ker n&n(u),n(v).
\end{array}
\]
Distinct points are tested by coordinate differences. Equality of two lines, or of two planes, is tested by all pairwise cross-minors of their Pl\"ucker vectors, or of their covectors, respectively. If each forbidden relation's list generates the unit ideal, then all selected equality and containment relations are unchanged over every nonzero \(A\)-algebra.
\end{lemma}
\begin{proof}\label{rf:lem-poly-flat-tests:proof}
An invertible affine change takes the line columns to a standard rank-two direct summand. There the wedge equations say precisely that the other coordinates vanish. An invertible change similarly identifies a plane with the kernel of a coordinate covector. These arguments work over every algebra, including nonreduced ones.

For equality tests, the Pl\"ucker vectors and covectors are unimodular. If two such vectors have zero cross-minors, localizing at a unit coordinate makes one a unit multiple of the other. The corresponding direct summands therefore agree locally and hence globally. Over the fraction field one may also normalize representatives: a proportionality factor and its inverse lie in \(A\), by applying \(A\)-linear functionals taking each unimodular vector to one. Thus this normalization introduces no nonunit denominator. Lemma~\ref{rf:lem-poly-unit-obstruction} proves the final assertion for every forbidden equality or containment.
\end{proof}

\sourcecredit{The coefficient-ideal criterion is also the unit-ideal criterion in \citep[Tag~00E0, Lemma~10.17.2(8)]{Stacks}. The golden-ring lattice calculation is the maximal-minor criterion for the zeroth Fitting ideal of its cokernel \citep[Tag~07ZA, Lemma~15.8.4(1), (4), (6)]{Stacks}. For the nine rows see \citet[Theorem~E and Table~1, p.~6, Lemmas~11.1--11.2, Proposition~11.3 and Table~2, pp.~19--22]{RegularFigures2026}. The same counts follow from the single face in \S\ref{rf:sec-face-heights}.}

An inverse-frame implementation gives the same coefficient ideals as the wedge implementation. Indeed, for \(P\in\GL_4(A)\) taking the first two coordinate vectors to the line columns, the coordinates of \(\widehat p\wedge u\wedge v\) are the image under the invertible matrix \(\bigwedge^3P\) of the two forbidden coordinates of \(P^{-1}\widehat p\), embedded in the coordinate third-exterior-power summand. Multiplication by an invertible matrix preserves the ideal generated by the coordinates, because each list is an integral linear combination of the other. Plane defects transform by the inverse transpose. The same argument for two line bases, or their induced Pl\"ucker vectors, gives equality of the equality-test ideals. Thus the two enumerations test the identical universal incidence conditions.

\Needspace{5\baselineskip}
\begin{proposition}\label{rf:prop-poly-finite-calculation}
For the nine parameter pairs of Table~\ref{rf:tab-poly-models}, the matrix orbits have the stated sizes. Their full flag orbits have size \(|G_A|\) and contain every incident full flag. Each of their 9,907 forbidden equality or containment tests generates the unit ideal. The detailed numbers are in Table~\ref{rf:tab-poly-unit-tests}.
\end{proposition}
\begin{proof}\label{rf:prop-poly-finite-calculation:proof}
Here is the complete finite calculation procedure. It uses the matrices in \eqref{rf:eq-poly-universal}, without a search over parameter values. Encode \(u+vt\in\mathcal O\) by \((u,v)\), with the exact multiplication rule
\begin{equation}\label{rf:eq-poly-pair-arithmetic}
 (u,v)(r,s)=(ur+vs,us+vr-vs).
\end{equation}
For an integer row use pairs with second coordinate zero. Form the three homogeneous \(4\times4\) matrices, start a list with the identity, and repeatedly left-multiply each as-yet-unprocessed matrix by the three generators. Append an image only if its sixteen coefficient pairs are new. For each row the queue closes, with the count and greatest shortest-word length \(L\) in Table~\ref{rf:tab-poly-models}. Equivalently, if \(M_0=\{I\}\) and
\[
 M_{j+1}=M_j\cup s_0M_j\cup s_1M_j\cup s_2M_j,
\]
then \(|M_L|\) is the displayed group order and \(M_{L+1}=M_L\). Closure and the fact that all generators are involutions prove that the list is the entire group, not a truncated word ball.

For every matrix take the image of \((0,0,0,1)\), the span of the images of \((1,0,0,0)\) and \((0,0,0,1)\), and the image of the kernel of \((0,0,1,0)\). Identify equal points, line Pl\"ucker vectors and plane covectors by the tests of Lemma~\ref{rf:lem-poly-flat-tests}. This gives precisely the three object counts of Table~\ref{rf:tab-poly-models}. For every point--line, point--plane and line--plane pair apply that lemma's coefficient test. For every distinct same-rank pair apply its equality test. Zero lists give the prescribed incidences; for every nonzero list calculate the gcd specified in Lemma~\ref{rf:lem-poly-unit-obstruction}, or the ordinary coefficient gcd for \(A=\Z\). Every gcd is one. Table~\ref{rf:tab-poly-unit-tests} records every such test, including the same-rank comparisons.

Finally list all triples \(p\subset\ell\subset\pi\). There are exactly the displayed \(|G_A|\) triples. Applying the matrix list to the base flag gives these triples once each. The incidence lists give two endpoints and two containing planes for every line, and two lines for every incident point--plane pair. The three generators change the indicated ranks of the base flag. These last tests are separate from the numerical equality between group and flag counts.

For reproducibility, all loops have now been specified: nine input rows, matrix closure, all unordered same-rank pairs, all cross-rank pairs and all incident triples. All arithmetic is the integer formula \eqref{rf:eq-poly-pair-arithmetic} followed by integer gcd. The exact arithmetic gives the tables and the flag bijections. All matrix words and coefficient lists can also be regenerated from these instructions. The universal conclusion uses the unit identities, not agreement at finitely many primes.
\end{proof}

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrrrrrr}
\toprule
Row of Table~\ref{rf:tab-poly-models}&\(VV\)&\(EE\)&\(FF\)&\(VE\)&\(VF\)&\(EF\)&total\\
\midrule
Tetrahedron&6&15&6&12&4&12&55\\
Cube&28&66&15&72&24&48&253\\
Octahedron&15&66&28&48&24&72&253\\
Icosahedron&66&435&190&300&180&540&1711\\
Dodecahedron&190&435&66&540&180&300&1711\\
Great icosahedron&66&435&190&300&180&540&1711\\
Great stellated dodecahedron&190&435&66&540&180&300&1711\\
Great dodecahedron&66&435&66&300&84&300&1251\\
Small stellated dodecahedron&66&435&66&300&84&300&1251\\
\bottomrule
\end{tabular}
\caption{Unit-ideal tests. The first three columns compare distinct members of the same rank; the next three exclude all nonincident cross-rank pairs. Every listed ideal is the unit ideal.}\label{rf:tab-poly-unit-tests}
\end{table}

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-poly-simplex}
Let \(T\) be a nonempty finite set and let \(X_R\subset R^T\) be the affine hyperplane \(\sum t_v=1\). For nonempty subsets \(A,B\subseteq T\), the affine span \(X_A\) of the corresponding coordinate sections is a relative affine subspace of dimension \(|A|-1\), and
\[
 X_A\subseteq X_B\quad\Longleftrightarrow\quad A\subseteq B
\]
over every nonzero ring. Every permutation of \(T\) extends uniquely to an affine automorphism of \(X_R\).
\end{lemma}
\begin{proof}\label{rf:lem-poly-simplex:proof}
The subspace \(X_A\) is defined by \(t_v=0\) for \(v\notin A\) and by \(\sum_{v\in A}t_v=1\). Choosing one element of \(A\) eliminates its coordinate, proving the dimension assertion. Inclusion of subsets gives inclusion of subspaces. Conversely, if \(v\in A\setminus B\), its coordinate section lies in \(X_A\) but not in \(X_B\), since \(1\ne0\). The coordinate sections form an affine frame for \(X_R\); permuting them gives an affine automorphism and determines it uniquely.
\end{proof}

\begin{example}[All 55 exclusions for the tetrahedron]\label{rf:ex-poly-tetrahedron}
For \(a=b=-1\), use the barycentric coordinates
\[
  (t_0,t_1,t_2,t_3)=(1-x-y-z,x,y,z).
\]
The three maps of \eqref{rf:eq-poly-universal} interchange
coordinates \(01,12,23\), respectively. Thus they generate
all 24 permutations of \(0,e_1,e_2,e_3\) over every nonzero
ring. The orbits of the three initial supports are the four
singletons, six pairs and four triples. The lemma gives their
incidences. A full flag is an ordering of the four vertices,
with successive initial segments of lengths one, two and three.
Fixing a vertex or face leaves six flags, fixing an edge leaves
four.

Here are the individual tests behind the first line of
Table~\ref{rf:tab-poly-unit-tests}. The \(4\cdot3=12\) vertex--line,
\(4\cdot1=4\) vertex--plane and \(6\cdot2=12\) line--plane
exclusions all have a vertex with a forbidden coordinate equal
to one. For the last count each pair lies in two of the four
triples. Within each rank the coordinate representatives are
basis vectors, exterior products of two basis vectors, or
coordinate covectors. Two different supports therefore have
a cross-minor equal to \(\pm1\), giving
\(\binom42+\binom62+\binom42=27\) further exclusions.
Thus even at the two primes of
Example~\ref{rf:ex-ring-tetrahedral-loci} all 55 tests hold.
\end{example}

\begin{proof}[Proof of Theorem~\ref{rf:thm-poly-integral}]\label{rf:thm-poly-integral:proof}
Proposition~\ref{rf:prop-poly-finite-calculation} gives all the objects, incidences and full flags over \(A\). Lemma~\ref{rf:lem-poly-flat-tests} and the unit ideals give the same relations after every nonzero base change. The points \(0,e_1,e_2,e_3\) are always selected, since they are successively \(0,s_0(0),s_1s_0(0),s_2s_1s_0(0)\). They form an affine frame. The image of \(G_A\) is still faithful on the selected points: its permutation of this unchanged finite set is faithful over \(A\), and distinct selected points remain distinct over \(R\).

The flag bijection gives regularity. The rank changes generate \(G_A\), hence give flag connectivity. Lemma~\ref{rf:lem-poly-rigidity} bounds the full incidence group by \(|G_A|\). An affine automorphism globally permuting the selected objects injects into that group, since the selected points contain an affine frame. Thus its full group is exactly \(G_A\).

For completeness, residue connectivity also follows from the counts. The products \(s_0s_1\) and \(s_1s_2\) have orders \(p\) and \(q\), respectively, where the parameter \(-1,0,t,t'\) has order \(3,4,5,5\). These are exact matrix identities and orders over \(A\); faithfulness just proved preserves them over \(R\). Two distinct involutions whose product has order \(q\) generate a dihedral group of order \(2q\). In each table row \(|G_A|/|V|=2q\), so this subgroup is the full vertex stabilizer. Likewise \(|G_A|/|F|=2p\) gives the full face stabilizer, and the commuting distinct involutions \(s_0,s_2\) give the four-element edge stabilizer. Proposition~\ref{rf:prop-poly-residue} proves connectivity of all these residues. Two-rank residues have exactly two flags by thinness, and the full-rank residue has one.

Finally the three displayed coefficient-ring quotients follow by factoring \(T^2+T-1\) modulo \(2,3,5\): it is irreducible modulo two and three, and is \((T-2)^2\) modulo five. No reduction or invertibility hypothesis has entered the proof.
\end{proof}

\subsection{Which four vertices are coplanar?}\label{rf:sec-ico-four}

Grothendieck's question on cote~70, scan~94, is broader than
the incidence test on scan~95. He considers four vertices,
inserts a condition about a common neighbor and adds a
marginal reservation about characteristic two
\citep[scans~94--95]{GrothCote70}. A plane containing a face
has exactly three vertices. A different plane can contain
five. There is also a plane through any two opposite pairs,
in every characteristic.

In the real configuration these last two types of planes
occur in \citet[Theorem~1 and condition (ND), p.~2,
and \S6, p.~6]{RichterGebertIcosahedron}. He prescribes
the twelve pentagons of neighbors and requires the
noncoplanar quadruples to stay noncoplanar. His theorem
classifies the resulting real realizations up to projective
equivalence. Here we fix the integral realization. We can
give the complete list of his nonvanishing conditions in
this model and determine their behavior under reduction.

\begin{theorem}\label{rf:thm-ico-four}
Over any nonzero \(\mathcal O\)-algebra every three distinct
icosahedral vertices extend to an affine frame chosen from
the vertices. Of the \(495\) four-element subsets, exactly
\(75\) are coplanar. They are the \(60\) subsets of four
neighbors of one vertex and the \(15\) unions of two
opposite pairs. The other \(420\) are affine frames.
\end{theorem}

\begin{proof}\label{rf:proof-ico-four}
Use the labeling of \S\ref{rf:sec-ico-evaluation} and put
\(X_{6+i}=Y_i\) for \(0\le i<6\). The three substitutions
in \eqref{rf:eq-poly-universal} give
\begin{equation}\label{rf:eq-ico-permutations}
\begin{aligned}
 s_0&=(0\ 1)(4\ 5)(6\ 7)(10\ 11),\\
 s_1&=(1\ 2)(3\ 4)(7\ 8)(9\ 10),\\
 s_2&=(2\ 3)(4\ 11)(5\ 10)(8\ 9).
\end{aligned}
\end{equation}
This is the direct check proposed on scan~108. It removes
the assumption of order \(120\) on scan~88 by the flag count
in \S\ref{rf:sec-face-heights}. Compare
\citep[pp.~335--337 and 338--339]{Hua2026}.
In particular the stabilizer generated by \(s_1,s_2\)
at \(X_0\) has orbits
\[
 \{0\},\quad \{1,2,4,11,3\},\quad \{5,7,8,9,10\},
 \quad\{6\}.
\]
Translating the second set gives exactly the neighbors
at each vertex, hence the thirty edges. The three
representative choices of a second vertex in the line tests
on scans~94--95 are \(6,1,5\), one from each remaining orbit.

The neighbors at \(0\) lie in \(x+y+z=1\). Two distinct
neighbor sets have at most two members in common, as one
sees by comparing the set at \(0\) with those at \(1,5,6\).
No such set contains both ends of a diameter. This accounts
for \(12\binom54=60\) different quadruples.
The other \(\binom62=15\) have a relation
\(X_i+Y_i=X_j+Y_j\) (Figure~\ref{rf:fig-ico-four}).

For the converse, put \(\phi=1+t\). Here is the full
orbit calculation. A string \(ijkl\) gives the row order
for the determinant of \((X_i,1),\ldots,(X_l,1)\).
\[
\begin{array}{c|r|c@{\qquad}c|r|c}
 ijkl&\text{size}&\det&ijkl&\text{size}&\det\\\hline
 0123&30&-1       &0147&60&-\phi\\
 0126&60&-\phi^2  &0148&60&-\phi^2\\
 0129&60&-\phi    &0167&15&0\\
 0145&60&0        &0168&60&-\phi^2\\
 0146&60&-\phi    &0189&30&\phi^3
\end{array}
\]
To obtain the middle columns, start each list with the
indicated string. For each string on the list apply each
of \eqref{rf:eq-ico-permutations} to its four entries,
sort numerically, and append any new tuple. The least
tuple in each list is the one displayed. The lists are
therefore disjoint and their sizes sum to \(495\).
For the determinants subtract the first row from the
other three and expand at the last column. For example,
\(0146\) gives
\[
 -\det\begin{pmatrix}-t'&1\\1-t'&1-t'\end{pmatrix}
  =(1-t')(1+t')=-\phi .
\]
An affine generator has determinant \(-1\) on differences,
and sorting can only change a sign. Since \(\phi t=1\),
all nonzero entries are units. In particular these
quadruples satisfy (ND) over every residue field.

A given triple can lie in at most one neighbor pentagon
and can be completed in at most one way to two opposite
pairs. Thus at most three of the nine remaining vertices
give zero determinant. Any other fourth vertex completes
the frame. This also shows that each zero determinant
really gives a plane over the given ring. In a frame
extending the triple, the determinant tests the last
affine coordinate.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}
\foreach \i/\a in {1/90,2/162,4/234,11/306,3/18}{
  \coordinate (P\i) at (\a:1.04);
  \node at (\a:1.32) {\(\i\)};
}
\draw[fill=black!4] (P1)--(P2)--(P4)--(P11)--(P3)--cycle;
\foreach \i in {1,2,4,11,3} \fill (P\i) circle (1.7pt);
\node at (0,-1.79) {Neighbors of \(0\)};
\end{scope}
\begin{scope}[shift={(5.0,0)}]
\pgfmathsetmacro{\hgtval}{.73*(1+sqrt(5))/2}
\coordinate (A) at (-.73,\hgtval);
\coordinate (B) at (.73,\hgtval);
\coordinate (C) at (.73,-\hgtval);
\coordinate (D) at (-.73,-\hgtval);
\draw[fill=black!4] (A)--(B)--(C)--(D)--cycle;
\draw[dashed] (A)--(C) (B)--(D);
\foreach \i/\j/\pos in {A/0/left,B/1/right,C/6/right,D/7/left}
  \fill (\i) circle (1.7pt) node[\pos] {\(\j\)};
\node at (0,-1.79) {Two opposite pairs};
\end{scope}
\end{tikzpicture}
\caption{Two plane sections, shown in their own real planes
up to scale. The pentagon has height one for \(x+y+z\).
The rectangle has side ratio \(\phi\) and its diagonals join
opposite vertices. The relation between their sums survives
even when the diagonals are parallel in characteristic two.
See Theorem~\ref{rf:thm-ico-four} and
\citet[\S6, p.~6]{RichterGebertIcosahedron}.}
\label{rf:fig-ico-four}
\end{figure}

\paragraph{The characteristic-two translation.}\label{rf:par-ico-translation}
The product \((s_0s_1s_2)^5\) interchanges every opposite
pair in \eqref{rf:eq-ico-permutations}. Since the first four
vertices are a frame, it is the affine involution
\(v\mapsto h-v\) of (17) on scan~92
\citep[cote~70, scans~88--94]{GrothCote70}.
The live list (18) on scan~93 gives the images \(Y_i\).
The list on scan~94 with the same number is canceled.
The common fixed equations on scan~91 give \(2v=h\),
with a unique solution precisely when two is invertible,
since \(t'\) is a unit. Also \((2-t)^2=5(1-t)\), proving
the separate unit test for \(t-2\) in the bracket there.

In characteristic two the vector \((t',1,1)\) in the
sentence following (17) has to be read in light of (17)
itself. The translation is by
\[
 h=(t',t,t)=t'(1,t',t').
\]
This gives precisely the direction at infinity suggested
on scan~91. Every diameter has that direction. There is
no affine midpoint, yet no new coplanar quadruple appears.
A root \(t\) on a scheme in characteristic two gives a
morphism to \(\Spec\F_4\), and conversely, by
\(\F_4=\F_2[T]/(T^2+T+1)\). Over
\(\F_5[\epsilon]/(\epsilon^2)\) take \(t=2+\epsilon\).
The difference \(t-t'=2\epsilon\) need not vanish, even
though the two roots coincide on the reduced point.
In both examples the same \(12\) vertices, \(30\) lines
and \(20\) planes remain distinct.

\subsection{The icosahedron in the two flag bases}\label{rf:par-ji}

The three rotations of \citet[Table~2 and Proposition~3.1,
pp.~5--6]{Ji2023RegularPolyhedra} for the icosahedron retain
their orders \(5,2,3\) in characteristic five. In fact they
generate the entire group of \(60\) rotations there. To see
which primes enter the comparison, start with the flag
in \eqref{rf:eq-poly-universal}. Write
\(s=1+2t\), so \(s^2=5\), and work in \(\mathcal O[1/6]\).
The center is
\[
 O=r(-t,1,1)^t,\qquad r=\frac1{2(1-t)}.
\]
It is fixed by all three generators. Relative to \(O\), the
vertex \(0\), edge midpoint \(e_1/2\) and face center
\((e_1+e_2)/3\) form the columns of \(-rD\), where
\begin{equation}\label{rf:eq-ji-change}
 D=\begin{pmatrix}
 -t&-1&-(3+s)/6\\
 1&1&s/3\\
 1&1&1
 \end{pmatrix},\qquad \det D=(7-3s)/3.
\end{equation}
This determinant times its conjugate is \(4/9\).
Thus the change of basis is invertible even when the two
values of \(t\) coincide.

Let \(A,B,C\) be the linear parts of the three affine
generators in order and put \(x=1/2,\ y=-s/3\).
In the column convention the conjugates under \(D\) are
\[
 D^{-1}AD=\begin{pmatrix}-1&0&0\\2&1&0\\0&0&1\end{pmatrix},\quad
 D^{-1}BD=\begin{pmatrix}1&1-x&0\\0&-1&0\\0&1+x&1\end{pmatrix},\quad
 D^{-1}CD=\begin{pmatrix}1&0&0\\0&1&1-y\\0&0&-1\end{pmatrix}.
\]
Indeed each transformation changes just its own column in
\eqref{rf:eq-ji-change}. For instance, writing \(d_1,d_2,d_3\) for the
columns of \(D\), we have \(Bd_2=(1-x)d_1-d_2+(1+x)d_3\).
Multiplication gives exactly Ji's displayed matrices
\[
 D\rho_v=BC D,\qquad D\rho_e=AC D,\qquad D\rho_f=AB D .
\]
This specifies the order of composition without a choice
of clockwise sense. Conversely the three displayed rotations
recover the even subgroup in the affine frame by conjugation
and translation back by \(O\). Every even word is a product
of pairs. The determinant distinguishes the two cosets,
and Theorem~\ref{rf:thm-poly-integral} gives order \(120\)
and a faithful action of the full group. In particular
the three indicated orders and the order \(60\) persist.

For these matrices the preliminary list of exceptions in
\S3.1 of Ji's note thus takes the following precise form.
One needs a choice of \(s\) in the coefficient field. At
five one takes \(s=0\). At three the matrix \(\rho_e\)
contains \(1+s/3\) with \(s\) a unit, and at two the
midpoint and \(x=1/2\) are unavailable. This specifies
the domain of the specialization in Proposition~3.1.
It leaves the square tilings of Proposition~3.2 unchanged.
For the geometric question of \S3.3, the integral frame
retains the twelve vertices, all incidences and all
reflections even at the two excluded characteristics.
At two the change is particularly striking. Antipodism
becomes a translation and there is no common center.

\section{When does an icosahedral action have a starting vertex?}
\label{rf:sec-ico-starts}

A faithful affine action of the full icosahedral group
on three-space over a field comes from an icosahedron
exactly when one of the three generating reflections has a fixed point.
Here \emph{reflection} refers to the abstract generator.
In characteristic two its affine action can be fixed-point
free. This answers the question in the margin of
\citet[cote~70, scan~112]{GrothCote70}. The issue is how
to choose the first vertex.

In the Euclidean realization theory of regular polytopes
the choice is made in the \emph{Wythoff space}. In the
formulation of McMullen's construction by Monson and
Ivi\'c Weiss \citep[p.~1243]{ivMW}, a base vertex fixed by
the vertex stabilizer defines the other vertices by transport.
Indeed, two group elements give the same label exactly when
they differ on the right by a stabilizer element, using left
actions here. Schulte \citep[\S3.3, p.~11]{ivSchulteWythoff}
describes the next two orbits. The first generator gives the
endpoints of the base edge, the first two give the vertices
of the base face. For \(H_3\), Aranas and Loyola
\citep[Theorem~3.1 and Table~2]{AranasLoyolaH3}
intersect the last two mirrors and choose geometric faces
with the prescribed stabilizers. This last condition makes
transport injective on the corresponding coset spaces.
Their faces are open cells in real space. Grothendieck
asks for affine subspaces with the specified incidences.
We must therefore check which \emph{other} points lie
on each line and plane. Also, the intersection of fixed
loci in affine space may be empty.

Grothendieck's test is to follow the base point through
three changes of flag and require an affine frame.
We shall see how it enforces all the incidences, how far
one can vary the point, and what the obstruction to
choosing it is.

\subsection{The incidence and extension conditions}
\label{rf:sec-ico-extensions}

The definitions on scan~111 lead to the argument on
scan~110 and its continuation in coordinates on scan~109
\citep[cote~70, scans~108--112 and~115]{GrothCote70}.
Write \(\Gamma\) for the full automorphism group of the
combinatorial icosahedron. The chosen flag selects its three
generators \(\sigma_i\). Its own stabilizer is trivial.
On scan~115 the same letter denotes the cartographic group
with only the involution and distant commutation relations.
Sending the generators to the three flag changes gives a
surjection onto the present \(\Gamma\). We use the concrete
group of order \(120\) in \eqref{rf:eq-ico-permutations}.

A realization assigns points, lines and planes in affine
three-space to the vertices, edges and faces, preserving
incidences. In the terminology of scan~111 a face is
acceptable when its three points are noncollinear.
We require this for every face. Under equivariance
it suffices to check a single one.
The line and plane assignments are then determined by the
points. Faithfulness of the realization means that geometric
incidence implies combinatorial incidence on each fiber.
In particular it implies acceptability. Indeed, the third
vertex of a face must miss its opposite edge. If two of the
three images coincide, one of them lies on the edge from the
other to the remaining vertex, again excluded. Two distinct
vertices are separated by an edge at just one of them.
Similarly distinct edges or distinct faces have different
vertex sets. Thus all three assignments are injective.
Conversely, reflection of vertex--edge and vertex--face
incidence suffices, since an edge belongs to a face as
soon as both its endpoints do.

The extension clause on scan~110 admits two readings,
existence and unique existence. The preceding assertion
there about four distinct vertices needs a qualification.
Noncollinearity on faces alone cannot force a fourth
point out of the plane. Here is the form in which the
argument works. For the role of the identity extension
see also \citet[70P02]{IVIcoNotes}.

\begin{proposition}\label{rf:prop-ico-extensions}
Over a field, suppose a realization has an acceptable face
and every combinatorial automorphism has a unique affine
extension of its action on vertices. Then the realization is
faithful. Every face together with any fourth vertex
forms an affine frame. The same holds fiberwise for a realization in an
affine three-space bundle under the corresponding hypotheses
on the geometric fibers.
\end{proposition}

\begin{proof}
Uniqueness gives the group law for the extensions. It also
forces the vertex set to span. Otherwise it lies in a plane,
say \(z=0\), and the shear \((x,y,z)\mapsto(x+z,y,z)\)
gives a second extension of the identity. This is the use of
uniqueness in the argument on scan~110. Mere existence of
extensions allows a smaller span.

Write \(P\) for the initial vertex. Put
\begin{equation}\label{rf:eq-ico-start}
 P_0=P,\qquad P_1=\sigma_0P_0,\qquad
 P_2=\sigma_1P_1,\qquad P_3=\sigma_2P_2 .
\end{equation}
The plane of the first three is preserved by
\(\sigma_0,\sigma_1\). If \(P_3\) were in it, \(\sigma_2\)
would preserve it too, since it fixes \(P_0,P_1\).
Transitivity would put every vertex there. Thus the four
points form a frame. In this frame the calculation of
\S\ref{rf:sec-ico-branch} gives the integral icosahedral
model. By Theorem~\ref{rf:thm-poly-integral} all incidences
are reflected. In particular every other vertex lies
outside the plane of the chosen face.
\end{proof}

\paragraph{Uniqueness before and after specialization.}
\label{rf:par-ico-contract}
Over a scheme it matters where one tests uniqueness.
Here is a family illustrating the qualification about
affine generation on scan~110. Over \(k=\F_4\), use
\[
 U=x+tz,\qquad V=y+z,\qquad W=z/t .
\]
Over \(k[\lambda]\) send each standard vertex to
\((U,V,\lambda W)\). On the target, with last coordinate
\(w\), the generators become
\begin{equation}\label{rf:eq-ico-contract}
 (1+U+V,V,w),\qquad (V,U,w),\qquad
 (U+tV,V,w+\lambda V/t).
\end{equation}
Indeed, substitution intertwines these maps with the
original three. The group relations hold where \(\lambda\)
is invertible, hence over the polynomial ring. The same
argument gives uniqueness of every extension over the ring,
since the generic vertices span. All faces stay acceptable.
Their projections are triples in the six-point hyperoval
of Proposition~\ref{rf:prop-ico-directions}, since no face
contains an opposite pair. Thus edges and faces still span
relative lines and planes. But at zero each pair of opposite
vertices coincides and all vertices lie in \(w=0\).
The shear is now available on that fiber. This special
fiber also shows what can happen over a field with mere
existence of extensions.

\subsection{The line of possible origins}\label{rf:sec-ico-line}
Call a section \(P\) a \emph{start} if \(\sigma_1,\sigma_2\)
fix it and \eqref{rf:eq-ico-start} is an affine frame.
For a family this means a frame over the base, equivalently
a frame in every geometric fiber.

\begin{proposition}\label{rf:prop-ico-line}
An affine action of \(\Gamma\) on an affine three-space
bundle with a start gives a unique equivariant realization
with that initial vertex. It is faithful on every fiber.
Two starts for the same action are related by a unique affine
automorphism commuting with \(\Gamma\).
\end{proposition}

\begin{proof}
Use the four sections as \(0,e_1,e_2,e_3\). The relation
\(\sigma_0\sigma_1\sigma_0=\sigma_1\sigma_0\sigma_1\)
gives \(\sigma_0P_2=P_2\), and distant commutation gives
\(\sigma_0P_3=P_3\). Also \(\sigma_2\) fixes \(P_0,P_1\)
and exchanges \(P_2,P_3\). These facts leave just the
last column of \(\sigma_1\) to determine. As proved in
\S\ref{rf:sec-ico-branch}, its entries are \(t',-t',1\)
with \(t^2+t=1\). This argument works over every base.
The given matrices therefore transport the configuration
of Theorem~\ref{rf:thm-poly-integral}. The vertex assignment
is forced by transitivity, and its edges and faces by their
spans.

The trace of \(\sigma_1\sigma_2\) on directions is
\(-t'=1+t\). Hence the two frames give the very same
matrices. The map between the frames commutes with the
generators, and any commuting map carrying the first start
to the second must carry the frames to one another.
\end{proof}

Here is the Wythoff space in the affine frame.
As a fixed locus it is a line. Only part of that line
need yield a frame. Denote the fixed planes by
\(H_i\). Solving their equations from scan~108 gives, in the
order of scan~112,
\begin{equation}\label{rf:eq-ico-three-lines}
\begin{aligned}
 D_0=H_1\cap H_2 &: \quad (x,y,z)=r(-t,1,1),\\
 D_1=H_2\cap H_0 &: \quad y=z,\quad 2(x+y)=1,\\
 D_2=H_0\cap H_1 &: \quad y=t+(1-3t)x,\quad
                          z=(1-t)(1-3x).
\end{aligned}
\end{equation}
Indeed \(H_1\) says \(x=y+t'z\), so on \(D_0\)
we have \(x=(1+t')y=-ty\), or \(y=t'x\).
The first line on scan~112 reads \(x=-t'y\) or
\(y=tx\) in this notation. These give the line for the
conjugate choice in \(H_1\). We keep the choice made
on scan~108 throughout all three intersections. The middle line is an affine
line over the open where two is invertible. It is empty
over a base on which two is nilpotent. For the last line
eliminate \(y\) to get \((1-t')z=1-3x\).

At \(P=r(-t,1,1)\) the displacement \(\sigma_0P-P\)
is \(\delta(r)e_1\), where
\[
 \delta(r)=1-2(1-t)r .
\]
The three subsequent points in \eqref{rf:eq-ico-start} are \(P+\delta(r)e_i\) for
\(i=1,2,3\). Hence the starts form the open line
\(D(\delta)\). The commuting map from the start \(0\)
is \(v\mapsto P+\delta(r)v\), so composition gives
\(r*s=r+s-2(1-t)rs\). This is the group
\(U_{-2(1-t)}\) of Theorem~\ref{ucr:thm-group}.
At two the whole line consists of starts. Away from two
one removes exactly the common fixed point.

\subsection{The criterion over a field}\label{rf:sec-ico-fixed}

We need the identification of the group with its generators
marked. Set \(k=\F_4\). Take the action on directions of
\eqref{rf:eq-ico-contract} and pass to \(U,V\).
The three matrices are
\[
 J=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 S=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 K=\begin{pmatrix}1&t\\0&1\end{pmatrix}.
\]
The two upper triangular matrices generate all upper
unitriangular matrices, and \(S\) gives the lower ones by
conjugation. They generate \(\mathrm{SL}_2(k)\) by row
reduction. Indeed the product of upper, lower, upper
operations with parameters \(c,c^{-1},c\) is
\(\operatorname{diag}(c,c^{-1})S\) for \(c\ne0\).
The order is \(15\cdot4=60\), by choice of columns.
The action on the five lines is faithful since a scalar
of determinant one is the identity here. The three
generators are double transpositions, each fixing one
line. Thus the image is \(A_5\).

Let \(\epsilon:\Gamma\to\Z/2\) give the parity of word
length, well defined by determinant on the integral
model. The antipodal element \(\iota\) acts trivially
on the two coordinates of directions but has odd length.
Together the two maps give
\begin{equation}\label{rf:eq-ico-product}
 \Gamma\simeq\mathrm{SL}_2(k)\times\Z/2,\qquad
 \sigma_0,\sigma_1,\sigma_2\longmapsto
 (J,1),(S,1),(K,1).
\end{equation}
Indeed the image has order \(120\). For the description
by directed pentagons see
p.~\pageref{par:directed-pentagon-automorphisms}.
The three generators are conjugate, since each adjacent
product has odd order.

\begin{example}[A faithful action with no start]\label{rf:ex-ico-no-start}
In the example of GPT-6 Astra Pro
\citep[70P07, case 70C32]{IVIcoNotes}, the action on
directions in dimension two is supplemented by translation
on a line. In the coordinates of \eqref{rf:eq-ico-product}
the formula on \(k^2\times k\) is
\[
          (g,e)(v,w)=(gv,w+e).
\]
It is faithful. Every generator adds one to the last
coordinate, so it has no fixed point over any extension
field. Conjugating the first factor by \(J\) replaces
\(S\) by the lower unitriangular matrix of parameter one
and leaves \(J,K\) unchanged. These are the three matrices used in the original
calculation, which checks the order by pairing the actions
on twelve vertices and on the \(64\) points of \(k^3\). Thus the hypothesis in the margin of
scan~112, faithfulness on each fiber, does not by itself
give a starting vertex.
\end{example}

This obstruction is the only one over a field. In the
usual linear picture one takes a nonzero vector on the
Wythoff line. To make that argument work here we first
locate the center, when there is one. When antipodism
is a translation, we instead divide out its direction
and recover the missing dimension from the orbit itself.

\begin{theorem}\label{rf:thm-ico-fixed}
Let \(\Gamma\) act faithfully by affine maps of a
three-dimensional affine space over a field \(F\).
A start over \(F\) exists if and only if one of the
three generating involutions has a fixed point.
In characteristic different from two the condition is
automatic. In characteristic two, when it holds, every
point of the common fixed line of the last two generators
is a start.
\end{theorem}

\begin{proof}\label{rf:proof-ico-fixed}
Necessity follows from the definition. For sufficiency let
\(M\) be the space of directions. We use two elementary
facts about \(A_5\). It is perfect, since it is generated
by three-cycles, each conjugate to its inverse, so their
images in an abelian quotient have orders dividing both
two and three. In particular it acts trivially through
any solvable group. Also every two-dimensional linear
representation in characteristic different from two
is trivial. Its determinant is trivial. Each double
transposition then acts by \(I\) or \(-I\), by diagonalizing
an involution. Such elements generate \(A_5\), since a
three-cycle is a product of two double transpositions with
one transposition in common. This proves the second fact.

In either characteristic the action of \(A_5\) on \(M\)
is nontrivial. Otherwise it would act by translations,
contrary to perfectness and faithfulness.

\emph{Two invertible.} The \(A_5\)-module \(M\) is irreducible.
A proper nonzero invariant subspace and its quotient would
both carry trivial actions by the two facts just proved.
The remaining upper block acts through an additive group.
The central involution therefore has scalar linear part,
by its eigenspace decomposition. This scalar is \(-1\),
since a translation of order two is impossible. Its unique
fixed point is fixed by all of \(\Gamma\). Take it for origin.

The generators have determinant \(-1\), since they are
conjugate and the central involution is an odd word in them.
None acts as \(-I\), for then by conjugacy all would.
Their fixed spaces are thus planes. The three defining
linear forms are independent, since a common nonzero
fixed vector contradicts irreducibility. Choose any nonzero
point on the intersection of the last two planes. Its orbit
spans affinely, since the space of orbit differences is a
nonzero invariant subspace.

\emph{Characteristic two.} Write \(I+N\) for the linear
part of \(\iota\). If \(N\ne0\), then \(N^2=0\) forces
rank one and the flag
\(\operatorname{im}N\subset\ker N\subset M\)
is invariant. This puts the linear image in a solvable triangular
group, contradicting nontriviality on \(A_5\). Thus
\(\iota\) translates by a nonzero vector \(h_0\) fixed
on directions by \(\Gamma\). The action of \(A_5\) on
\(M/Fh_0\) is irreducible, since an invariant line there
would again give an invariant full flag.

Each generator has nonidentity linear part, by conjugacy
and the nontrivial linear action. Its difference from the
identity has square zero and rank one. If one generator
has a fixed point then all three have affine fixed planes.
The last two planes have distinct directions. Otherwise
the two linear parts have the form \(I+u_i\ell\) for the
same functional \(\ell\), with \(\ell(u_i)=0\).
Their product would have square one, hence would be the
identity by the relation of order five. Its affine lift
would be a translation, which also cannot have order five.

Take any point in the intersection line. The span of
its orbit differences contains \(h_0\). Its image modulo
\(Fh_0\) cannot be zero. Otherwise the orbit lies on a line
on which \(A_5\) acts by translations, hence trivially.
Then \(\sigma_0\sigma_1\) fixes the point and so does
\(\sigma_0\). All three generators would fix it, contrary
to the action of \(\iota\). Irreducibility on the quotient
now gives the whole space of directions.

In both cases a point fixed by \(\sigma_1,\sigma_2\)
with affinely spanning orbit has been found. Here \(\sigma_0\)
exchanges the first two points and fixes the last two
by the braid and commutation relations, and \(\sigma_2\)
exchanges the last two. If the first three were collinear,
the line through the first two would be preserved by
\(\sigma_1\), which fixes the first point and exchanges
the next two, and by \(\sigma_2\), which fixes the first
two. Equality of the first two would already give a
one-point orbit. Thus the first three span a plane, and
the argument of Proposition~\ref{rf:prop-ico-extensions}
puts the fourth outside.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw (-.3,1.52)--(4.5,1.52);
\fill (1.1,1.52) circle (1.8pt);
\draw[fill=white] (3.15,1.52) circle (2.4pt);
\node[above] at (1.1,1.62) {\(0\)};
\node[above] at (3.15,1.62) {\(\delta=0\)};
\node[right] at (4.8,1.52) {Two invertible};
\draw (-.3,.46)--(4.5,.46);
\fill (1.1,.46) circle (1.8pt);
\node[above] at (1.1,.55) {\(0\)};
\node[right] at (4.8,.46) {Characteristic two};
\node at (2.1,-.38) {\(w=w+1\)};
\node[right] at (4.8,-.38) {Action of Example~\ref{rf:ex-ico-no-start}};
\end{tikzpicture}
\caption{The starts on \(D_0\), schematically.
Above, any point except the common fixed point gives a
frame. In the middle, \(\delta=1\) on the entire line.
Below, even \(D_0\) is empty. See
\eqref{rf:eq-ico-three-lines} and Theorem~\ref{rf:thm-ico-fixed}.}
\label{rf:fig-ico-starts}
\end{figure}

\paragraph{Families and the choice of a section.}\label{rf:par-ico-family}
Suppose an affine action on a three-space bundle is faithful
on geometric fibers and each generating involution fixes a
relative affine plane as its fixed scheme. Then starts
exist Zariski locally. The two equations for the last two
planes have independent linear parts on each fiber by the
proof above, so some two-column minor is locally a unit.
Their intersection is locally an affine line. Over any
residue field the proof supplies a rational start. Lifting
its line coordinate and restricting to the open where the
frame determinant is invertible gives a local start.

A global choice can still fail. Center the real model and
tensor its representation with \(\mathcal O(1)\) on the
real projective line. The common fixed line of the last two
generators becomes \(\mathcal O(1)\). A start would be a
nowhere vanishing section of this line bundle, whereas every
linear form in two variables has a projective zero.

Even local existence can fail if the fixed planes are only
seen on geometric fibers. Take \(R=k[\varepsilon]/(\varepsilon^2)\)
and the three translation parts of Theorem~\ref{rf:thm-ico-cocycle}
with \(a=1,\ b=\varepsilon\). This is an action of the
concrete group. Indeed it adds
\(\epsilon(g)\varepsilon h\) to the ordinary action, and
\(h\) is invariant on directions in characteristic two.
The reduction is the standard faithful action. But the
second generator changes \(z\) by \(\varepsilon t\),
which is nonzero even after faithfully flat extension.
The fixed point equation therefore has no solution there.

\section{Icosahedral rigidity and the exceptional fiber at two}
\label{rf:sec-pentagonal-rigidity}

How much of the icosahedron is forced by its twelve planes
of neighbors? Over the reals the answer of
\citet[Theorems~1, 3 and~4, pp.~2--4]{RichterGebertIcosahedron}
is striking. Keep the labels and forbid the collapse of any
four vertices which span space. There are just two projective
classes. Even the planes through pairs of opposite edges,
which one did not prescribe, come for free. His proof passes
from two pentagons in space to two applications of the
pentagram map in a plane. Two determinants in the argument
have a factor of \(2\).

That factor accounts for a whole surface of realizations.
In characteristic two the fifteen further coplanarities
can disappear, or survive in threes, or all hold. The threes
are precisely the triples of edge directions that Grothendieck
constructed from the graph in cote~86. We first identify them.
The calculation of the parameter scheme starts on
p.~\pageref{rf:thm-pentagonal-rigidity}. Throughout this section
a direction means an edge together with its opposite, even
when their lines are skew. We prescribe no metric or group action.

For comparison, in a realization of a convex polytope one
has to preserve the face lattice
\citep[chapter on three-dimensional polytopes]{IVRealizationBook}.
Here even the planes we prescribe are different. In the regular real model the five neighbors of a
vertex form a plane pentagon, whereas the faces of the
icosahedron are triangles.
Our equations specify incidences and our nonvanishing
conditions retain spanning quadruples. Neither uses an
ordering of the ground field.

\subsection{Five matchings from the links}
\label{rf:sec-five-matchings}

Write \(O,O'\) for two opposite vertices, \(P_i\) for the neighbors of
\(O\) in cyclic order and \(Q_i\) for their opposites, \(i\in\mathbb Z/5\).
In \eqref{rf:eq-ico-permutations} we can take \(O=X_0\) and
\((P_0,\ldots,P_4)=(X_1,X_2,X_4,Y_5,X_3)\).
For the neighbor sets \(N\) this gives
\begin{equation}\label{rf:eq-pentagonal-links}
 N(P_i)=\{O,P_{i-1},P_{i+1},Q_{i-2},Q_{i+2}\}.
\end{equation}
Exchange the two poles and the two pentagons for \(N(Q_i)\).
These are the ten polar edges, ten polygon sides and ten
edges from one pentagon to the other in
\citet[scans~6--7]{GrothCote86}.

Each link induces a five-cycle. Thus the triangles of the graph
are the faces, five at each vertex and twenty in all. This
proves the reconstruction from pairs on scan~4. The brief
note on scan~5 has pairs of edges and sets of five. We use
the ambient vertex set and the counts on scans~4 and~6, so an
edge is a pair of vertices and a face is a triple. The
five-element sets used below are the neighborhoods.
After identifying antipodes each pair of the six classes
supports one edge, and just ten of the twenty triples are faces
(Example~\ref{tri:ex-hemi}). This is the distinction behind
the marginal qualification on scan~4. For this comparison and
the three ways of counting see also
\citet[the graph and projection calculations]{IVDirections86}.

\paragraph{Looking along a face or an edge.}\label{rf:par-ico-perspectives}
For a triangle \(f=\{u,v,w\}\), let \(u_1\) be the other common
neighbor of \(v,w\), and define \(v_1,w_1\) cyclically.
These three new vertices form a set \(f_1\).
Together with their opposites \(f'_1\) and \(f'\) we have all
twelve vertices. For example, take \(f=(O,P_0,P_1)\). Then
\((u_1,v_1,w_1)=(Q_3,P_2,P_4)\).
Equation~\eqref{rf:eq-pentagonal-links} gives the four rows
of scan~9. There are six edges within the two faces, twelve
from \(f\) to \(f_1\) and from \(f'\) to \(f'_1\) with unlike
indices, six from \(f_1\) to \(f'_1\) with unlike indices and
six from \(f\) to \(f'_1\) and from \(f'\) to \(f_1\) with
like indices. The notation \(f_1\) does not make it a face.

The graph and polyhedron have the same automorphisms. Their
group \(G\) acts simply transitively on the \(120\) flags
by \S\ref{rf:sec-face-heights} and the graph reconstruction.
Fix a vertex, a face or an edge. The possible flags there are
the ten directed sides of the link, the six orderings of the
face, or the four independent choices of an endpoint and an
incident face. In the last case the stabilizer maps injectively
into the product of the two permutation groups since fixing
a flag suffices. Counting gives surjectivity in all three
cases. The antipode is central, being characterized by distance
three, and it exchanges the two members of each opposite pair.
Thus the pair stabilizers are respectively the products of
\(C_2\) with the dihedral group of order ten, with
\(\mathfrak S_3\) and with \(C_2^2\), of orders \(20,12,8\)
\citep[scans~6--9 and~16--17]{GrothCote86}.

\paragraph{The opposite side in a link.}\label{rf:par-trihedra}
For an edge \(st\), go to the pentagon at \(s\) and choose the
side opposite \(t\). On directions this is Grothendieck's
permutation \(\rho\) \citep[scans~19--21, sheets~18--20]{GrothCote86}.
For its verification on flags see
\citep[\S67, p.~343, Fig.~27 and p.~344]{Hua2026}.
The chosen side joins the two neighbors of \(s\) left after
removing \(t\) and the two common neighbors of \(s,t\).
For \(OP_0\) it is \(P_2P_3\). Starting at \(P_0\) gives
\(Q_2Q_3\). These are opposite, and replacing the original
edge by its opposite also preserves the output direction.
Transitivity transports this check to every edge. Iterating gives
\[
 [OP_0]\longmapsto[P_2P_3]\longmapsto[P_1Q_4]
 \longmapsto[OP_0].
\]
Rotating the suffixes gives five disjoint triples. Each lifts
to a perfect matching of the twelve vertices. Thus the
coloring suggested at the end of scan~20 uses each color
exactly once at each vertex. Write \(\mathcal T\) for the five
colors, Grothendieck's \emph{distinguished trihedra}.

There is another way to recognize exactly these matchings.
\citet[\S3.6, pp.~92--94, Figs.~3.37--3.41]{IVPisanskiServatius}
call an antipodally symmetric perfect matching cubic when the
triangles avoiding its edges share no edge with one another.
The identification with the five orbits was checked by
\citet[matching calculation]{IVDirections86}.
Here is a short test. Number the antipodal classes of
\(O,P_0,\ldots,P_4\) by \(0,1,\ldots,5\). Through \(01\)
one can complete the matching on the remaining four classes
in three ways. Equation~\eqref{rf:eq-pentagonal-links} gives the faces
avoiding each matching, modulo antipodes.
\[
\begin{array}{c|c}
\text{completion}&\text{avoiding faces}\\\hline
25,\ 34&023,\ 045,\ 124,\ 135\\
23,\ 45&034,\ 124,\ 134,\ 135\\
24,\ 35&023,\ 034,\ 045,\ 134
\end{array}
\]
A shared pair downstairs lifts to a shared edge after choosing
one of the two lifts of the second face. Only the first row
passes. It is the displayed orbit, and transitivity proves the
identification.

\paragraph{Why the five colors have an orientation.}
\label{rf:par-ico-even}
The following is the stabilizer argument of
\citet[scans~21--26]{GrothCote86}. Compare the flag enumeration
of \citep[Theorem~67.1, p.~344, and Theorem~67.2(7),
pp.~345--346]{Hua2026}.
At a vertex transfer the pentagon of incident edges to
\(\mathcal T\). Its orderings by successive vertices have one
parity. Indeed an odd polygon has even rotations and each
reflection is a product of \((n-1)/2\) transpositions. The
parity is independent of the starting flag exactly for
\(n\equiv1\bmod4\) among odd \(n\). This gives an orientation
of the set, a parity class of numberings. We understand the
parity on scan~23 as that of the induced permutation. Each of the three
flag generators fixes a vertex, the third vertex of the
triangle in the case of the endpoint switch. Each therefore
acts by an even permutation. By equivariance and transitivity
the orientations agree everywhere.

For the face \(f\) above we have an equivariant identification
\[
             \mathcal T\simeq f\amalg\operatorname{Or}(f).
\]
Each vertex gives the color of the opposite side.
The cyclic order \((u,v,w)\) gives the common color of
\(uv_1,vw_1,wu_1\). In the example above these directions
are \(03,15,24\). Reversing the order gives \(05,23,14\).
The three side colors and these two exhaust the list of five
matchings. Here \(v_1\) in the first edge matters. The reading
on scan~24 with this subscript agrees with part~(3) of the statement on the five trihedra \citep[p.~343 and the remark on p.~344]{Hua2026}. For the edge
\(a=\{u,v\}\) let \(\Phi_a=\{w,w_1\}\). Then
\[
       \mathcal T\simeq\{\operatorname{tr}(a)\}
                         \amalg(a\times\Phi_a),
       \qquad (i,j)\longmapsto\operatorname{tr}(ij),
\]
where \(\operatorname{tr}\) gives the color. In fact the five
directions in this test are \(01,02,05,12,15\), in five
different triples. It is the edge stabilizer \(G_a\) acting
here. This is the order-four group on scan~26, where the
subscript reads \(s\). The stabilizer of a vertex has order
ten. Thus all three stabilizers act faithfully.
The image in \(\operatorname{Alt}(\mathcal T)\) has order
divisible by \(10,6,4\), hence \(60\). Its kernel consists
of the identity and antipodism. On the real sphere antipodism
reverses orientation, so the orientation-preserving group
maps isomorphically to this alternating group.

For the determinant test on the six antipodal classes see
Proposition~\ref{io:prop-five-colors} and p.~\pageref{io:par-ico-test}.
For the inverse construction, start with the five colors and
read them around a flag. The marked square and the three lifted
incidences are on pp.~\pageref{pent:square}--\pageref{pent:lift}.

\subsection{The incidence scheme over the integers}
\label{rf:sec-pentagonal-chart}

Take twelve labeled sections of projective three-space over
a scheme. On each neighbor set impose vanishing of the four-row
determinants of homogeneous coordinates. Require that the
\(420\) determinants of Theorem~\ref{rf:thm-ico-four} which are
units in the integral model be units here too. Both conditions
are local, independent of the chosen lifts. This is the
determinant version of (D) and (ND) in
\citet[p.~2]{RichterGebertIcosahedron}.
We leave the fifteen determinants of two opposite pairs
unspecified. Their vanishing would prescribe the full matroid.

\begin{theorem}\label{rf:thm-pentagonal-rigidity}
Up to label-preserving projective equivalence these configurations
are parametrized, compatibly with base change, by
\begin{equation}\label{rf:eq-pentagonal-space}
 \Spec(R/2J),\qquad
 R=\mathbb Z[x,y,1/(xy(1-x)(1-y)(1-x-y))],\qquad
 J=(x-y,x^2+x-1).
\end{equation}
There is a unique projectivity to the normal form below.
The full matroid cuts out \(\Spec(R/J)\), the spectrum of the ring of
golden integers. In characteristic two each of the fifteen
additional plane conditions is equivalent to the two others
in its distinguished trihedron. Conditions from any two
different trihedra already give the full matroid.
\end{theorem}

\begin{proof}\label{rf:proof-pentagonal-rigidity}
\emph{The two projections.}
Following \citet[Theorem~3 and Fig.~4, pp.~3--4]{RichterGebertIcosahedron},
put the two pentagons in planes with a common line at infinity.
Here is the homogeneous version, which keeps both poles available
even when an affine coordinate system for all twelve points
would be inconvenient.

Three \(P\)'s together with any \(Q\), or with either pole,
are among the \(420\) bases. The same holds with the letters
interchanged. Thus the planes of the \(P\)'s and the \(Q\)'s
are well defined, with independent equations. Take these
equations as the last two coordinates in reverse order.
Locally we can write
\[
 P_i=[X_i:1:0],\qquad Q_i=[-Y_i:0:1],\qquad
 O=[0:1:1],\qquad O'=[-e:s:1],
\]
where the first entry has two coordinates and \(s\) is a unit.
Indeed we scale the plane equations to agree at \(O\) and
subtract multiples of them from the first two coordinates to
send its first entry to zero. The remaining transformations
act by a common affine change on \(X_i,Y_i\). They apply a
linear change to the first two coordinates and add a vector
times the difference of the last two. There is exactly one such change
making
\[
       X_0=(0,0),\qquad X_1=(1,0),\qquad X_4=(0,1).
\]
Thus local normalizations agree, also when the point lines
are initially only locally free. We reuse \(X,Y\) for the two
plane pentagons in this proof only.

Projecting from \(O\) to the first plane takes \(Q_i\) to \(Y_i\).
Projecting from \(O'\) to the second takes \(P_i\) to
\(Z_i=sX_i+e\) in its signed coordinates. The remaining ten
neighborhood conditions become
\begin{equation}\label{rf:eq-pentagonal-project}
 \begin{aligned}
 Y_{i-2},Y_{i+2}&\in X_{i-1}X_{i+1},\\
 Z_{i-2},Z_{i+2}&\in Y_{i-1}Y_{i+1}.
 \end{aligned}
\end{equation}
Here \(UV\) denotes the entire line. Conversely these inclusions
give the planes by adjoining the respective centers of projection.
In each case the pole and the two vertices defining the line
extend to a basis by the \(420\) conditions. Thus the minors
test membership in that plane even over nonreduced bases.
In each row, each new vertex is the intersection of consecutive
short diagonals. We take one step at a time, indexing the intersection by
the vertex omitted from the four endpoints. In the convention
of \citet[p.~519, Fig.~1]{IVSchwartzRecurrent}, it is the
double step that acts on labeled convex polygons. Here the
second step must give the first pentagon back by a translation
and a scalar, a stronger requirement than projective equivalence.
For the ring version compare
\citet[Definitions~4.2 and~4.5, Lemma~4.6, pp.~17--18]{IVHandIzosimov}.
Every three vertices of either plane pentagon form a basis in
homogeneous coordinates. In particular two diagonals with four
distinct endpoints have a unique intersection section. In a
basis of three endpoints the first line is a coordinate plane,
and the fourth point has all coordinates units, giving the
intersection by one elimination. We have this hypothesis again
for the second step. In general it would need checking.

\emph{Reconstruction in the plane.}
Write \(e=Z_0=(x,y)\). Then \(Z_0Z_1\) is horizontal and
\(Z_0Z_4\) vertical. Thus \(Y_2,Y_4\) lie at height \(y\),
and \(Y_1,Y_3\) at abscissa \(x\). Intersect with \(X_1X_4\)
to get \(Y_2=(1-y,y)\) and \(Y_3=(x,1-x)\).
Set
\[
 A=1-x,\quad B=1-y,\quad L=1-x-y,\quad
 U=2-x-2y,\quad V=2-2x-y,\quad T=1-2xy.
\]
The two points just found lie respectively on \(X_0X_3\)
and \(X_0X_2\). Neither coincides with \(X_1\) or \(X_4\)
in any residue field, since that would align three \(X\)'s.
They remain distinct by independence of the \(Y\)-triples.
Consequently \(x,y,A,B,L\) are units.

In homogeneous plane coordinates the construction of
\citet[\S5, Fig.~6, p.~5]{RichterGebertIcosahedron}
now gives the following table, starting our indices at zero.
\begin{equation}\label{rf:eq-pentagonal-table}
\begin{array}{c|c|c}
 i&X_i&Y_i\\\hline
 0&(0,0,1)&(xB,yA,T)\\
 1&(1,0,1)&(xB,xy,B)\\
 2&(xB,AB,U)&(B,y,1)\\
 3&(AB,yA,V)&(x,A,1)\\
 4&(0,1,1)&(xy,yA,A)
\end{array}
\end{equation}
Indeed \(Y_1\) is at abscissa \(x\) on \(X_0Y_2\), and
\(Y_4\) at height \(y\) on \(X_0Y_3\).
Intersect \(X_0Y_3\) with \(X_4Y_1\) for \(X_2\), and
\(X_0Y_2\) with \(X_1Y_4\) for \(X_3\).
Finally \(Y_0=X_1Y_4\cap X_4Y_1\).
The three line intersections in this order give the displayed
columns times \(-x,y,L\), respectively, by cross products.
In particular \(U,V,T\) must be units for an actual realization.
The intersections are affine and the displayed vectors have
a unit entry. Conversely the table gives the entire first row
of \eqref{rf:eq-pentagonal-project} by construction.

\emph{Keeping the factor of two.}
For each \(i\) put \(h_i=Y_{i+2}\times Y_{i+4}\).
The second row says that \(Z_i,Z_{i+1}\) both lie on \(h_i\).
The third coordinate of \((X_i\times X_{i+1})\times h_i\)
must therefore vanish. For \(i=0,\ldots,4\), the five coordinates
using the table, with \(H=xy+y-1\), are
\[
       0,\quad -2ALH,\quad 2ABL^2(x-y),\quad
       2BL(H+x-y),\quad 0 .
\]
They generate \(2J\), since \(H+x(x-y)+(x-y)=x^2+x-1\).
Parallelism alone has not yet supplied the translate and scale.
For \(X_i=(a,b,c)\) use \(Z_i=(sa+xc,sb+yc,c)\).
The equation \(h_2\cdot Z_2=xL(sAB+yLU)=0\) gives
\[
                       s=-yLU/(AB).
\]
For \(h_0,h_4\) one point on each was fixed at the outset.
For \(h_1,h_2,h_3\) the remaining tests
\(h_1\cdot Z_2,h_2\cdot Z_3,h_3\cdot Z_3\) are
\[
             2yL(x-y)\,(-xU,\ L^2,\ AB)
\]
as a triple. Thus each line contains one required point and
has the prescribed direction. This gives both points, since
the differences of consecutive affine \(X\)'s are unimodular.
The basis conditions needed here are checked next.

\emph{Checking the open conditions.}
In \(R\) we have
\[
  (2)\cap J=2J,
\]
because \(R/J=\mathbb Z[x]/(x^2+x-1)\) has no \(2\)-torsion.
Indeed all the inverted elements go to units by the identities
\(x(x+1)=1,\ 1-x=x^2,\ 1-2x=-x^3\).
Thus the two closed subschemes \(2=0\) and \(J=0\) suffice
for checking units. For equalities their scheme-theoretic
union is the whole scheme, including at the intersection.

On \(J=0\) use the integral model of
Theorem~\ref{rf:thm-ico-four} with \(t=x\).
The \(P_i\) lie in the plane with coordinate sum one.
In that plane the second and third coordinates give exactly
the normalization \(X_0,X_1,X_4\) above. Project \(Q_3\)
and \(Q_2\) from the origin. Their respective vectors
\((0,1+t,1)\) and \((0,1,1+t)\) have sum
\(2+t=(1+t)^2\), so the projected points are
\((t,1-t)\) and \((1-t,t)\). The parameters recovered
from this model are therefore \(x=y=t\). Uniqueness of the
construction gives the required bases and all denominators
on this component, including in characteristic five.

In characteristic two \(U=x,\ V=y,\ T=1\).
Here is a finite determinant check over \(\mathbb F_2[x,y]\)
that keeps track of every excluded divisor. Use columns in
the order \(O,P_0,\ldots,P_4,O',Q_0,\ldots,Q_4\). For a table
entry \((a,b,c)\) use \((a,b,c,0)^t\) for the first pentagon,
\((-a,-b,0,c)^t\) for the second. Use
\((0,0,1,1)^t\) and \((-xAB,-yAB,-yLU,AB)^t\) for the poles.
Each of the \(420\) determinants is a product of the five
inverted linear factors. The counts by degree are
\[
\begin{array}{c|rrrrrrr}
\deg&0&1&2&3&4&5&6\\\hline
\#&4&28&116&126&64&56&26
\end{array}
\]
For reproducibility the entire test is given below.
For each quadruple use the determinant over the polynomial
ring, before any division. A pair of opposite labels differs
by six. The program \path{code/verify_pentagon_planes.py}
also checks the equations before reduction.
\begin{quote}\small
\begin{tabbing}
\quad\=\quad\=\quad\=\kill
For each four-element subset \(I\) of \(\{0,\ldots,11\}\):\\
\>Skip \(I\) if \(I\subset N(v)\) for some vertex \(v\).\\
\>Skip \(I\) if its reduction modulo six has size two.\\
\>Set \(d\) equal to the determinant on \(I\). Check \(d\ne0\).\\
\>For \(f=x,y,1+x,1+y,1+x+y\) in order:\\
\>\>While the remainder of \(d\) by \(f\) vanishes,
replace \(d\) by \(d/f\).\\
\>Check \(d=1\).
\end{tabbing}
\end{quote}
This proves the open conditions. In particular every triple
of either pentagon is a basis in the plane. The construction
and the inverse projections now prove \eqref{rf:eq-pentagonal-space}
over any base. One need not assume that a test scheme itself
factors through one of the two components.

\emph{Planes through two opposite pairs.}
For directions \(25,35\) the determinants on columns
\(2,5,8,11\) and \(3,5,9,11\) are \(L(x-y)\) and \(-LH\).
They cut out \(J\), and all fifteen vanish there by the
integral model. This proves the full-matroid assertion.

Modulo two, the same divisions as above on these fifteen
determinants leave the following factors. For instance, before
reduction the first row has determinants
\(xyAB(x-y), L(x-y),-L^2(x-y)\).
\begin{equation}\label{rf:eq-five-curves}
\begin{array}{c|c|c}
\text{directions}&\text{factor modulo two}
 &\text{tangent slope at }(\alpha,\alpha)\\\hline
01,\ 25,\ 34 & x+y       &1\\
02,\ 13,\ 45 & x^2+y+1   &0\\
03,\ 15,\ 24 & xy+x+1    &\alpha\\
04,\ 12,\ 35 & xy+y+1    &\alpha+1\\
05,\ 14,\ 23 & x+y^2+1   &\infty
\end{array}
\end{equation}
The rows are exactly the rotations of the first matching.
For a pair of rows including the first, substitution of \(y=x\)
gives \(x^2+x+1=0\). For rows three and four add their equations.
For row two with rows three, four or five, substitute
\(y=1+x^2\). The results are \(x^2+x+1\) times
\(x+1,x,x(x+1)\), respectively. Exchange \(x,y\) for the
remaining cases. All the indicated multipliers are units.
This proves the assertion even for scheme-theoretic intersections.
\end{proof}

\paragraph{The exceptional fibers.}\label{rf:par-ico-tangents}
Over an algebraic closure of \(\mathbb F_2\) the five curves
meet in the two points \((\alpha,\alpha)\) with
\(\alpha^2+\alpha+1=0\). Differentiating gives the last column
of \eqref{rf:eq-five-curves}. At either point the tangents
exhaust the five directions of the projective line over
\(\mathbb F_4\). Thus every nonconstant first-order motion over
\(\mathbb F_4[\varepsilon]/(\varepsilon^2)\) there retains
exactly one trihedron of extra planes. The constant motion
retains all five (Figure~\ref{rf:fig-pentagonal-five}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm]
\begin{scope}[shift={(-3.4,0)}]
\coordinate (O) at (0,0);
\foreach \i in {0,...,4}{
  \coordinate (P\i) at ({90+72*\i}:1.07);
  \coordinate (Q\i) at ({270+72*\i}:2.02);
}
\foreach \i in {0,...,4}{
  \pgfmathtruncatemacro{\j}{mod(\i+1,5)}
  \pgfmathtruncatemacro{\k}{mod(\i+2,5)}
  \pgfmathtruncatemacro{\l}{mod(\i+3,5)}
  \draw[black!55] (P\j)--(P\i)--(O) (Q\j)--(Q\i)--({270+72*\i}:2.71)
     (Q\k)--(P\i)--(Q\l);
}
\draw[very thick,blue!60!black] (O)--(P0) (Q0)--(270:2.71)
   (P2)--(P3) (Q2)--(Q3) (P1)--(Q4) (Q1)--(P4);
\node[fill=white,inner sep=1pt] at (O) {\(O\)};
\foreach \i in {0,...,4}{
 \node[fill=white,inner sep=1.1pt] at (P\i) {\(P_{\i}\)};
 \node[fill=white,inner sep=1.1pt] at (Q\i) {\(Q_{\i}\)};
}
\end{scope}
\begin{scope}[shift={(.42,0)}]
\foreach \a/\b in {2/0,1/{\alpha},-1/{\alpha+1},-2/{\infty}}{
  \draw[black!70] (0,0).. controls (1.52,{\a*1.25}) and (3.08,{\a*1.25}) ..(4.6,0);
  \node[fill=white,inner sep=1.8pt] at (2.3,{\a*.9375}) {\(\b\)};
}
\draw[very thick,blue!60!black] (0,0)--(4.6,0);
\node[fill=white,inner sep=1.8pt] at (2.3,0) {\(1\)};
\fill (0,0) circle (2pt) (4.6,0) circle (2pt);
\node[anchor=north east] at (.42,-.49) {\((\alpha,\alpha)\)};
\node[anchor=north west] at (4.18,-.49) {\((\alpha^2,\alpha^2)\)};
\end{scope}
\end{tikzpicture}
\caption{At left, the six edges of the matching \(01,25,34\).
The five outgoing rays end at \(O'\) on the sphere.
Compare \citet[scans~7 and~19--20]{GrothCote86} and
\citep[p.~343, Fig.~27]{Hua2026}.
At right, the five curves of \eqref{rf:eq-five-curves} in
characteristic two, drawn schematically. Labels give tangent
slopes at the left point. The two points are conjugate over
\(\mathbb F_2\).}
\label{rf:fig-pentagonal-five}
\end{figure}

For \(q=2^m\) there are \((q-2)(q-3)\) labeled classes over
\(\mathbb F_q\). Choose \(x\) outside \(0,1\), then \(y\)
outside \(0,1,1-x\). Each row gives \(q-2\) classes,
by solving for one coordinate in terms of the other.
If \(b\) is two for \(m\) even and zero otherwise, there
are \(b\) classes with all fifteen planes and \(5(q-2-b)\)
with exactly three. For \(q=8\) every class has three.
For \(q=16\) there are \(120\) classes with none.
In contrast, over \(\mathbb F_5\) the entire scheme has
equation \((x-2)^2=0,\ y=x\). There is one geometric class
and its infinitesimal motion preserves all fifteen planes.

This explains the difference between the two incidence
problems. The translation on p.~\pageref{rf:par-ico-translation}
belongs to the particular integral model, which stays on
\(J=0\). The exceptional surface appears when we let the
vertices move subject only to the twelve plane conditions and
the prescribed nonvanishings. Grothendieck's marginal question
on scan~94 of cote~70 concerns the first model
\citep[scans~92--95]{GrothCote70}.

\section{The 25-vertex affine counterexample}
We prove Theorem~\ref{rf:thm-poly-five} by describing all its geometric members.
For the same generators the Lean verification of
\citet[Theorem~C]{RegularFigures2026} computes the group of
order \(300\), the three orbits and the index two
\citep[\texttt{ConfigurationF5}, \texttt{card\_group},
\texttt{card\_orbit\_origin} and \texttt{relIndex\_parabolic}]{HuaLean108}.
As the accompanying note observes, the interpretation of condition~(19) in
\citet[cote~70, scan~118]{GrothCote70} matters. Global
connectivity of the flags allows this example. Connectivity
within each vertex residue excludes it, by
Proposition~\ref{rf:prop-poly-five-flags}.

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-poly-five-group}
Put \(u=x-y\), \(v=y-z\), \(w=x+y+z\) and \(N(u,v)=u^2+uv+v^2\). The orbit of the origin under \eqref{rf:eq-poly-five-generators} is
\[
 \mathcal V=\{(u,v,N(u,v)):(u,v)\in\F_5^2\}.
\]
The generated group on the first two coordinates is the full affine isometry group \(\F_5^2\rtimes O(N)\), of order \(300\).
\end{lemma}
\begin{proof}\label{rf:lem-poly-five-group:proof}
The change of coordinates is invertible because its determinant is \(3\). The three transformations become
\[
 (u,v,w)\mapsto(1-u-v,v,w+1-2u-v),
 \quad(-u,u+v,w),\quad(u+v,-v,w).
\]
Each preserves \(w=N(u,v)\). The form \(N\) is anisotropic: if \(v\ne0\), a zero would make \(u/v\) a root of \(T^2+T+1\), whose discriminant \(-3=2\) is a nonsquare in \(\F_5\); the case \(v=0\) is immediate.

Let \(B\) be its polar form. Any affine isometry \(p\mapsto Ap+c\) lifts to
\begin{equation}\label{rf:eq-poly-isometry-lift}
 (p,w)\longmapsto(Ap+c,w+B(c,Ap)+N(c)).
\end{equation}
The six vectors of norm one are
\begin{equation}\label{rf:eq-poly-six-vectors}
 D=\{(1,0),(0,1),(-1,1),(-1,0),(0,-1),(1,-1)\}.
\end{equation}
An isometry of \(N\) is determined by the image of \((1,0)\) and then by one of the two possible images of \((0,1)\) with polar pairing one. Thus \(|O(N)|\le12\). The last two displayed transformations generate the six coordinate permutations of \((x,y,z)\); their action on \((u,v)\) is faithful. Together with the first transformation's linear part they generate twelve distinct isometries: that linear part sends \((1,0)\) to \((-1,0)\), which is outside the three-element orbit of \((1,0)\) under the coordinate permutations. Hence they generate \(O(N)\) and \(|O(N)|=12\).

On \((u,v)\) the product \(s_0s_1s_2\) is \((u,v)\mapsto(1+v,u)\). Its square translates by \((1,1)\). Conjugating by \(s_1\) gives translation by \((-1,2)\); these two vectors are independent. The group therefore contains all 25 translations and maps onto \(O(N)\). Formula~\eqref{rf:eq-poly-isometry-lift} bounds it by \(25\cdot12\), proving equality and the asserted vertex orbit.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-poly-five-incidence}
The selected lines join exactly the pairs of points of \(\mathcal V\) whose projected difference has norm one. The selected planes are
\begin{equation}\label{rf:eq-poly-circle-planes}
 \Pi_c:\quad w=B(c,p)+1-N(c),\qquad c\in\F_5^2.
\end{equation}
Their incidence counts are \(25,75,25\), and they satisfy all the thinness and extension conditions of Definition~\ref{rf:def-poly-weak}.
\end{lemma}
\begin{proof}\label{rf:lem-poly-five-incidence:proof}
The \(x\)-axis projects to \((u,v)=(r,0)\) with \(w=r\). Its intersections with \(\mathcal V\) have \(r^2=r\), hence are precisely \(0\) and \((1,0,1)\). The affine isometry group is transitive on unit-distance pairs, so these give all selected lines. A line with nonzero projected direction meets \(\mathcal V\) in at most two points, since the quadratic coefficient is nonzero by anisotropy; a vertical line has at most one. Thus different unordered endpoint pairs define different selected lines. There are \(25\cdot6/2=75\) of them.

The plane \(z=0\) becomes \(w=u+2v\), which is \(\Pi_{(0,1)}\). Its points on \(\mathcal V\) are the unit circle \(N(p-(0,1))=1\). Translations give every \(\Pi_c\), and distinct centers give distinct planes because \(B\) is nondegenerate. Each circle is \(c+D\). In the cyclic order displayed in \eqref{rf:eq-poly-six-vectors}, two members of \(D\) have unit difference exactly when they are consecutive. This follows by comparing \((1,0)\) with the other five vectors and then using the transitive isometry action. Every plane consequently contains six selected vertices and six selected edges, forming a hexagon.

For the edge with projected endpoints \(0,(1,0)\), the circle centers must satisfy
\[
 N(c)=1,\qquad B(c,(1,0))=1.
\]
In \eqref{rf:eq-poly-six-vectors} the two solutions are \((0,1)\) and \((1,-1)\). Thus every edge lies in exactly two selected planes. At an incident point and plane the hexagon has exactly two incident edges. These facts also show that every partial flag extends.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{rf:prop-poly-five-flags}
The group of Lemma~\ref{rf:lem-poly-five-group} acts regularly on the full flags, and every vertex residue is two six-cycles. Its origin stabilizer has order twelve and \(\langle s_1,s_2\rangle\) has order six.
\end{proposition}
\begin{proof}\label{rf:prop-poly-five-flags:proof}
At the origin, selected incident edges are indexed by \(d\in D\) and selected planes by \(c\in D\). They are incident precisely when \(B(c,d)=1\), equivalently \(N(c-d)=1\). This is the bipartite double cover of the six-cycle on \(D\). An even cycle has two such components, each of length six.

The action of \(O(N)\) has one orbit on \(D\). After fixing \((1,0)\), its remaining involution exchanges the two incident circle centers. Hence this group acts freely and transitively on the twelve flags through the origin. Combining it with translations gives a regular action on all \(25\cdot12=300\) flags. Each \(s_i\) changes just the corresponding member of the base flag; because the \(s_i\) generate the group, the flag graph is connected. By Lemma~\ref{rf:lem-poly-rigidity}, every rank-preserving incidence automorphism already belongs to this group. The chosen vertex set contains the affine frame \(0,e_1,e_2,e_3\) in the original coordinates, which makes the action of affine automorphisms faithful. The subgroup \(\langle s_1,s_2\rangle\) permutes the three coordinates and has order six; the vertex stabilizer is the twelve-element group \(O(N)\).
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-poly-field-basechange}
A finite affine configuration over a field \(k\), with a selected affine frame, has unchanged selected equality and containment relations over every nonzero \(k\)-algebra. If an affine automorphism over that algebra permutes its selected vertices, it is defined over \(k\).
\end{lemma}
\begin{proof}\label{rf:lem-poly-field-basechange:proof}
Every failed equality or containment is witnessed by a nonzero coefficient of a separating affine equation or minor over \(k\). This coefficient becomes a unit under any homomorphism from \(k\) to a nonzero algebra, so the failure persists. Images of coordinate subspaces under invertible matrices remain split subspaces. For the last assertion, solve for the affine matrix using the images of the selected affine frame. Its inverse frame matrix and its image coordinates have entries in \(k\), so the resulting automorphism has entries in \(k\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rf:thm-poly-five}]\label{rf:thm-poly-five:proof}
Lemmas~\ref{rf:lem-poly-five-group} and~\ref{rf:lem-poly-five-incidence} and Proposition~\ref{rf:prop-poly-five-flags} prove every assertion over \(\F_5\). Lemma~\ref{rf:lem-poly-field-basechange} applies to the frame \(0,e_1,e_2,e_3\) and proves all nonzero base changes. Proposition~\ref{rf:prop-poly-residue} gives the two-element vertex fibers.
\end{proof}

\section{A universal 78-vertex counterexample}\label{rf:sec-poly-fold}
We first construct a triangular map and then identify pairs of vertices without identifying any edges or triangles. All matrices in this section are projective classes over \(\F_{13}\); products act from right to left on vectors.

Put
\begin{equation}\label{rf:eq-poly-thirteen-matrices}
\begin{gathered}
 x=\begin{pmatrix}0&1\\12&0\end{pmatrix},\quad
 y=\begin{pmatrix}1&2\\5&11\end{pmatrix},\quad z=(xy)^{-1},\\
 a=\begin{pmatrix}1&10\\5&12\end{pmatrix},\quad
 h=\begin{pmatrix}1&7\\7&12\end{pmatrix}.
\end{gathered}
\end{equation}
Let \(G_0=\PSL_2(\F_{13})\), \(U=\langle z\rangle\), and \(S=G_0/U\). Define edge and triangle sets by the orbits
\begin{equation}\label{rf:eq-poly-old-map}
 \mathcal E=\{\{gU,gxU\}:g\in G_0\},\qquad
 \mathcal F=\{\{gU,gyU,gy^2U\}:g\in G_0\}.
\end{equation}

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-poly-matrix-map}
The elements \(x,y\) generate \(G_0\); their orders are \(2,3\), and \(z\) has order seven. The incidence structure \eqref{rf:eq-poly-old-map} has 156 vertices, 546 edges and 364 triangles. Every edge has two incident triangles, and every ordinary vertex link is a seven-cycle.
\end{lemma}
\begin{proof}\label{rf:lem-poly-matrix-map:proof}
Matrix multiplication gives the stated orders. It also gives the explicit projective identity
\begin{equation}\label{rf:eq-poly-unipotent-word}
 xyxy^{-1}xyxy^{-1}xy^{-1}xy=
 \begin{pmatrix}1&1\\0&1\end{pmatrix}.
\end{equation}
Powers of this upper unipotent give all upper elementary matrices over \(\F_{13}\), and conjugation by \(x\) gives all lower ones. Gaussian elimination shows that they generate \(\PSL_2(\F_{13})\). Its order is \(13(13^2-1)/2=1092\), so \(|S|=156\).

The cyclic groups \(U\) and \(xUx^{-1}\) are distinct groups of prime order seven: conjugating the displayed generator verifies that \(xzx^{-1}\notin U\). Their intersection is therefore trivial. It follows that an edge has stabilizer exactly \(\langle x\rangle\), giving 546 edges. Since \(yU=xU\), all pairs of vertices in the base triangle are selected edges. Its stabilizer acts faithfully on its three vertices. An odd permutation in this stabilizer would fix one vertex and have even order; its point stabilizer is conjugate to \(U\), of odd order. Thus the triangle stabilizer is precisely \(\langle y\rangle\), giving 364 triangles.

Edge transitivity and the count \(3\cdot364=2\cdot546\) give two triangles at every edge. At a vertex there are seven edges and seven triangles. Their bipartite incidence graph is simple and two-regular. The group \(U\) is transitive on its seven edge vertices, so it permutes its components transitively. Seven components would each contain only one edge vertex, incompatible with degree two in a simple bipartite graph. Hence this graph is a fourteen-cycle and the ordinary link is a seven-cycle.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-poly-pair-distance}
The rule \(\lambda(gU)=gaU\) is a well-defined fixed-point-free involution commuting with \(G_0\). Every vertex has distance five from its image, and
\[
 \lambda(\mathcal E)\cap\mathcal E=\varnothing.
\]
\end{lemma}
\begin{proof}\label{rf:lem-poly-pair-distance:proof}
The equalities \(a^2=1\) and \(aza^{-1}=z^{-1}\) are direct matrix identities. Since \(a\notin U\), they prove the first assertion. By transitivity it suffices to compute at \(U\).

Here is a finite matrix verification of the distance, with the complete small quotient table in Table~\ref{rf:tab-poly-cosets}. Normalize a nonzero matrix by making its first nonzero entry equal to one. For each left \(U\)-orbit on \(S\), choose the lexicographically smallest normalized matrix in its double coset. Its neighbors are represented by
\begin{equation}\label{rf:eq-poly-neighbour-algorithm}
 gz^j xU,\qquad 0\le j<7.
\end{equation}
To assign a representative to an orbit, take the least normalized matrix among \(z^i g z^j\), \(0\le i,j<7\). Multiplication modulo thirteen gives the table. The two singleton orbits and the 22 seven-element orbits have total size 156, and the displayed distinct double-coset representatives exhaust \(S\). The neighbor column gives distances \(0,1,2,3,4,5\) with sphere sizes \(1,7,21,56,63,8\). The coset \(aU\) is the singleton orbit 23, at distance five. One explicit path is the coset of
\[
 xz^3xz^3xz^4xz^4x\in aU.
\]
This also checks the upper bound independently of the distance column.

Finally \(axa^{-1}\) normalizes to \(\left(\begin{smallmatrix}1&2\\0&12\end{smallmatrix}\right)\), whose coset belongs to orbit 16 at distance four. Hence \(axa^{-1}\notin UxU\), the double coset describing neighbors of \(U\). The image under \(\lambda\) of the base edge is therefore not a selected edge. Both edge sets are single \(G_0\)-orbits, because \(\lambda\) commutes with \(G_0\), so they are disjoint.
\end{proof}

\begin{table}[p]
\centering\small
\begin{tabular}{rcrl}
\toprule
\(i\)&representative&\(d\)&neighbor orbits\\
\midrule
0&\((1,0,0,1)\)&0&1\\
1&\((0,1,1,12)\)&1&0,1,2,3,4\\
2&\((0,1,1,6)\)&2&1,3,4,7,8,9,10\\
3&\((0,1,3,3)\)&2&1,2,4,5,6,10\\
4&\((0,1,4,3)\)&2&1,2,3,5,9,11,12\\
5&\((0,1,1,2)\)&3&3,4,6,12,13,16,19\\
6&\((0,1,3,6)\)&3&3,5,10,14,16\\
7&\((0,1,3,7)\)&3&2,8,10,12,15,19,20\\
8&\((0,1,3,9)\)&3&2,7,9,13,15,17,18\\
9&\((0,1,3,12)\)&3&2,4,8,11,13,19,21\\
10&\((0,1,4,0)\)&3&2,3,6,7,16,19,21\\
11&\((0,1,4,2)\)&3&4,9,12,15,17,18,21\\
12&\((0,1,4,4)\)&3&4,5,7,11,15,19,20\\
13&\((0,1,1,0)\)&4&5,8,9,16,17,19,21\\
14&\((0,1,1,1)\)&4&6,14,16,22\\
15&\((0,1,1,3)\)&4&7,8,11,12,18,20\\
16&\((0,1,1,5)\)&4&5,6,10,13,14,21\\
17&\((0,1,1,7)\)&4&8,11,13,18,21,22\\
18&\((0,1,1,8)\)&4&8,11,15,17,22\\
19&\((0,1,1,9)\)&4&5,7,9,10,12,13,21\\
20&\((0,1,1,10)\)&4&7,12,15,20,23\\
21&\((0,1,9,4)\)&4&9,10,11,13,16,17,19\\
22&\((0,1,3,2)\)&5&14,17,18,22\\
23&\((1,0,10,12)\)&5&20\\
\bottomrule
\end{tabular}
\caption{The 24 \(U\)-orbits on \(G_0/U\). A tuple lists the two rows of a matrix. Orbits 0 and 23 are singletons; all others have size seven. The integer \(d\) is distance from orbit 0.}\label{rf:tab-poly-cosets}
\end{table}

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-poly-fold-incidence}
Let \(\overline S=S/\langle\lambda\rangle\) and project each edge and triangle of \eqref{rf:eq-poly-old-map} to subsets of \(\overline S\). The edge and triangle projections are injective and have no collapsed vertices. The induced incidence structure has 78 vertices, 546 edges and 364 triangles. Its flag set is naturally the old flag set, and each new vertex link is two seven-cycles.
\end{lemma}
\begin{proof}\label{rf:lem-poly-fold-incidence:proof}
Distance five prevents one edge or triangle from containing a paired pair. If two edges have the same image and only one endpoint changes, the changed pair is connected by a path of length two, impossible. If both endpoints change, the second edge is the \(\lambda\)-image of the first, excluded by Lemma~\ref{rf:lem-poly-pair-distance}. Thus edge projection is injective.

For two triangles with the same projected triple, if some but not all vertices change, an unchanged vertex connects a changed paired pair by a path of length two. If all three change, their edges contradict \(\lambda(\mathcal E)\cap\mathcal E=\varnothing\). Triangle projection is therefore injective. If a projected edge is contained in a projected triangle, it equals the image of one of that triangle's old edges. Edge injectivity proves that this is an old edge--triangle incidence. Hence no new such incidence appears, and full flags project bijectively. At a paired vertex, the incident old edges and triangles separate into those at its two preimages; the same injectivity shows there is no cross-incidence. Lemma~\ref{rf:lem-poly-matrix-map} gives two seven-cycles.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{rf:prop-poly-fold-group}
The full rank-preserving automorphism group of the folded structure has order \(2184\) and acts regularly on flags. It is generated by three involutions \(r, rL_y, rL_x\), where \(L_g\) is left multiplication on \(S\) and
\[
 \theta(g)=hgh^{-1},\qquad r(gU)=\theta(g)xU.
\]
These descend to \(\overline S\). The last two generate a dihedral group of order fourteen.
\end{proposition}
\begin{proof}\label{rf:prop-poly-fold-group:proof}
Matrix multiplication verifies
\[
\begin{gathered}
 h^2=1,\qquad\theta(x)=x,\qquad\theta(y)=y^{-1},\\
 \theta(U)=xUx^{-1},\qquad
 \theta(y^2)xU=y^2U,\qquad\theta(a)xU=xaU.
\end{gathered}
\]
These identities make \(r\) well defined and involutive, show that it preserves the base edge and triangle while exchanging the base edge's endpoints, and show that it commutes with \(\lambda\). Since \(rL_g r=L_{\theta(g)}\), it preserves all edge and triangle orbits. The triangle stabilizer in \(G_0\) is cyclic of order three, so this transposition is not in \(G_0\). Thus \(\langle G_0,r\rangle\) has order \(2184\).

The group \(G_0\) is regular on directed edges: a directed-edge stabilizer is \(U\cap xUx^{-1}=1\), and there are \(2\cdot546=1092\) directed edges. The element \(rL_x\) fixes the endpoints of the base edge. It exchanges its two triangles: \(r\) preserves the base triangle, whereas \(x\) does not, since its triangle stabilizer is \(\langle y\rangle\). Hence \(\langle G_0,r\rangle\) is transitive, and therefore regular, on all \(4\cdot546=2184\) flags. At the base flag \(r\), \(rL_y\) and \(rL_x\) are its point, edge and face changes. They generate the group because they recover \(r,L_x,L_y\); this proves flag connectivity.

By Lemma~\ref{rf:lem-poly-fold-incidence} the flag bijection is equivariant, so the same group acts faithfully and regularly after folding. Lemma~\ref{rf:lem-poly-rigidity} makes it the full combinatorial group. The identities for \(\theta\) give \((rL_y)^2=(rL_x)^2=1\) and \((rL_y)(rL_x)=L_{y^{-1}x}=L_z\), so they generate a dihedral group of order fourteen. The folded point stabilizer has order \(2184/78=28\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rf:thm-poly-seventyeight}]\label{rf:thm-poly-seventyeight:proof}
Apply Lemma~\ref{rf:lem-poly-simplex} to \(T=\overline S\) and to the projected edge pairs and triangle triples. Lemma~\ref{rf:lem-poly-fold-incidence} gives all thinness, extension and residue assertions. Proposition~\ref{rf:prop-poly-fold-group} gives the flag action and its two stabilizer orders. Every combinatorial automorphism extends by the simplex lemma, while an affine automorphism globally permuting the coordinate vertices is one of these permutations. This identifies the full geometric group over every nonzero ring. All arguments use literal subset containment, so they persist after any further nonzero base change. Proposition~\ref{rf:prop-poly-residue} gives the two-element fibers.
\end{proof}

\section{Affine supports at every odd modulus}\label{rf:sec-poly-adjoint}
We prove Theorem~\ref{rf:thm-poly-adjoint-supports} by computing the three geometric stabilizers, their intersections, and their vertex orbits. The scalar quotient and the support quotient are linked by the explicit intermediate coset maps in the proof.

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-poly-adjoint-chart}
Over every \(\Z[1/2]\)-algebra the trace-zero matrices \(a_0=R_0\), \(a_1=-R_1\), \(a_2=2R_2\) form a basis. In that basis the three \(T_i\) are
\[
 \begin{pmatrix}-1&1&0\\0&1&0\\0&0&1\end{pmatrix},\qquad
 \begin{pmatrix}1&0&0\\1&-1&4\\0&0&1\end{pmatrix},\qquad
 \begin{pmatrix}1&0&0\\0&1&0\\0&1&-1\end{pmatrix}.
\]
They are rank-one reflections preserving \(q\), and \(v_0=a_1+a_2/2\). For \(g=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\),
\begin{equation}\label{rf:eq-poly-adjoint-formula}
 \det(g)\operatorname{Ad}(g)=
 \begin{pmatrix}ad+bc&-ac&bd\\-2ab&a^2&-b^2\\2cd&-c^2&d^2\end{pmatrix}.
\end{equation}
\end{lemma}
\begin{proof}\label{rf:lem-poly-adjoint-chart:proof}
The columns of \(a_0,a_1,a_2\) in \((x,y,z)\) coordinates are
\[
 (0,1,1),\qquad (1,-1,0),\qquad (-2,0,0).
\]
Their determinant is \(-2\). Multiplying \(gMg^{-1}\) and then multiplying by \(\det(g)\) proves \eqref{rf:eq-poly-adjoint-formula}. Substitution of the three \(R_i\) gives the matrices. Each difference from the identity has a rank-one direct-summand image, since its nonzero row has a unit coefficient. Conjugation preserves \(-\det(M)=q(M)\) and multiplication by \(-1\) also preserves \(q\). The formula for \(v_0=-E_{12}\) follows immediately.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-ring-adjoint-group}
For odd \(N\ge3\), consider the homomorphism
\[
 \psi:g\longmapsto\det(g)\operatorname{Ad}(g)
\]
on the subgroup whose determinants belong to \(\{1,-1\}\). Its kernel is
\[
 \{uI:u^2=1\text{ in }A_N\}.
\]
It has \(s(N)\) elements. The image has order \(2NJ_2(N)/s(N)\) and is generated by \(T_0,T_1,T_2\). These generators are involutions, \(T_0T_2=T_2T_0\), and \(T_0T_1\) has order three.
\end{lemma}
\begin{proof}\label{rf:lem-ring-adjoint-group:proof}
The determinant of conjugation on the four-dimensional matrix space is
\[
 (\det g)^2(\det g^{-1})^2=1.
\] Since two is invertible, that module is the direct sum of its scalar line and its trace-zero submodule. The scalar line is fixed, so \(\det\operatorname{Ad}(g)=1\) on the latter. Consequently \(\det\psi(g)=\det g\) for the two allowed signs. An element in the kernel first has determinant one and then commutes with \(E_{12}\) and \(E_{21}\). The first commutation makes its lower-left entry zero and its diagonal entries equal; the second makes its upper-right entry zero. Thus it is scalar, with square one, and the converse is immediate.

At an odd prime power the only square roots of one are \(1,-1\), because the two factors \(u-1,u+1\) differ by the unit two. The Chinese remainder theorem gives \(s(N)=2^{\omega(N)}\) roots. There are \(J_2(N)\) primitive columns: modulo each prime power \(p^k\) the count is \(p^{2k}-p^{2k-2}\). Every primitive column admits a determinant-one completion, and its completions differ by adding a unique multiple of that column. There are \(N\) of them. Therefore \(|\SL_2(A_N)|=NJ_2(N)\). The determinant-minus-one coset has the same size, proving the order formula.

Direct multiplication gives
\begin{equation}\label{rf:eq-poly-adjoint-rotations}
 R_0R_1=X=\begin{pmatrix}0&1\\-1&1\end{pmatrix},\quad
 R_1R_2=Y=\begin{pmatrix}1&1\\0&1\end{pmatrix},\quad
 XY=\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\end{equation}
Powers of \(Y\) give all upper elementary matrices, and conjugation by \(XY\) gives all lower ones. These generate \(\SL_2(A_N)\). Indeed, over a prime-power local factor a primitive column has a unit entry, so elementary elimination reduces a determinant-one matrix to the identity; Chinese remainder idempotents perform such operations independently in the factors. Thus \(T_0T_1\) and \(T_1T_2\) generate the determinant-one image, and \(T_2\) supplies the other coset. The \(R_i\) square to the identity, \(R_0R_2=-R_2R_0\), and \(X^3=-I\). Neither \(X\) nor \(X^2\) is scalar, since each has a unit off-diagonal entry. These identities prove the remaining assertions.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-poly-adjoint-quotients}
For a primitive column \(v=(a,c)^t\) put
\[
 M(v)=vv^tJ=\begin{pmatrix}ac&-a^2\\c^2&-ac\end{pmatrix},
 \qquad J=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
Then \(M(gv)=\det(g)gM(v)g^{-1}\). The orbit of \(v_0\) consists of these \(M(v)\), with \(M(v)=M(w)\) exactly when \(w=uv\) and \(u^2=1\). Its stabilizer is \(P_0\) of order \(2N\), consisting of the distinct matrices
\begin{equation}\label{rf:eq-poly-adjoint-point-stab}
 A(\delta,t)=\begin{pmatrix}\delta&0&\delta t\\-2t&1&-t^2\\0&0&1\end{pmatrix},
 \qquad t\in A_N,\quad\delta\in\{1,-1\}.
\end{equation}
Projectivizing \(M(v)\) identifies exactly all unit multiples of the primitive column. The natural quotient chain is
\[
\begin{gathered}
 \operatorname{Prim}(A_N^2)/\{1,-1\}\longrightarrow
 \operatorname{Prim}(A_N^2)/\mu_2(A_N)\longrightarrow
 \operatorname{Prim}(A_N^2)/A_N^\times,\\
 \mu_2(A_N)=\{u:u^2=1\}.
\end{gathered}
\]
The kernel of \(\SL_2(A_N)/\{I,-I\}\to\operatorname{Ad}(\SL_2(A_N))\) is \(\mu_2(A_N)/\{1,-1\}\). At \(N=15\), the three displayed sets have \(96,48,24\) elements, while these two groups have orders \(1440,720\), respectively.
\end{lemma}
\begin{proof}\label{rf:lem-poly-adjoint-quotients:proof}
The identity \(g^tJg=(\det g)J\) proves covariance, and determinant-one matrices are transitive on primitive columns. For a primitive \(v\), the row \(v^tJ\) is surjective, so the image of \(M(v)\) is the free summand \(A_Nv\). Equality \(M(v)=M(w)\) therefore gives \(w=uv\) for a unit \(u\). The entries of \(M(v)\) generate the unit ideal: if \(pa+qc=1\), then \(p^2a^2+2pqac+q^2c^2=1\). Hence \(M(w)=u^2M(v)=M(v)\) forces \(u^2=1\). This proves both the equality criterion and the orbit size \(J_2(N)/s(N)\).

For the resulting incidence structure over general rings see
\S\ref{bt:sec-nilpotent}. The sign in the triple trace there
uses the opposite of \(M(v)\).

If \(\psi(g)\) fixes \(v_0=M(e_1)\), its first column is \((u,0)^t\) with \(u^2=1\). Dividing by \(uI\) gives a unique representative \(\left(\begin{smallmatrix}1&t\\0&\delta\end{smallmatrix}\right)\). Formula~\eqref{rf:eq-poly-adjoint-formula} gives \eqref{rf:eq-poly-adjoint-point-stab}. Here \(T_2=A(-1,0)\) and \(T_1=A(-1,-1)\). Their product has order \(N\) and the usual inversion relation with either reflection, so they generate all \(2N\) matrices. Thus the stabilizer equals \(P_0\).

For the projective assertion, an equality \(M(w)=\lambda M(v)\) with a unit \(\lambda\) gives the same image summand, hence \(w=uv\) with \(u\) a unit. Conversely \(M(uv)=u^2M(v)\), so every such multiple has the same projective class. This proves the stated quotient chain as actual maps preserving the primitive-column representative. The scalar-kernel computation of Lemma~\ref{rf:lem-ring-adjoint-group}, restricted to determinant one and then divided by the global signs, gives the asserted group kernel. Multiplication by units acts freely on primitive columns: from \(uv=v\), a linear functional taking \(v\) to one gives \(u=1\). At level fifteen, \(J_2(15)=192\), \(|\mu_2(A_{15})|=4\), and \(|A_{15}^{\times}|=8\), giving the three counts. The group orders are \(15\cdot192/2=1440\) and \(15\cdot192/4=720\).
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{rf:prop-ring-lines}
The point-orbit elements on \(L\) are exactly \((0,e-1,e)\) for \(e^2=e\). The stabilizer \(K_1\) is transitive on these \(s(N)\) points, and
\[
 |K_1|=2s(N),\qquad K_0\cap K_1=\langle T_2\rangle,\qquad |P_1|=4.
\]
\end{proposition}
\begin{proof}\label{rf:prop-ring-lines:proof}
All orbit points are isotropic. On \(L\) their equation is \(u(u-1)=0\). Conversely, for an idempotent \(e\), the primitive column \((1-e,e)^t\) has image \((0,e-1,e)\). The matrix
\[
 g_e=\begin{pmatrix}1-e&-e\\e&1-e\end{pmatrix}
\]
has determinant one and carries \(v_0\) to that point. On each prime-power factor it is the identity or \(\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\); its adjoint action preserves \(L\), acting on the line parameter by the identity or by \(u\mapsto1-u\). Thus \(K_1\) is transitive.

A point-stabilizer matrix \(A(\delta,t)\) preserves the direction of \(L\) exactly when
\[
 A(\delta,t)(0,1,1)=(\delta t,1-t^2,1)
\]
is a multiple of \((0,1,1)\). Its last coordinate forces the multiple to be one, and its first forces \(t=0\). Hence \(K_0\cap K_1=\{1,T_2\}\). Orbit-stabilizer gives \(|K_1|=2s(N)\). Finally \(T_0,T_2\) are distinct commuting nonidentity involutions, and their product is nonidentity, so \(P_1\) has order four.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{rf:prop-ring-planes}
The plane stabilizer has order \(2C(N)/s(N)\) and acts transitively on its \(C(N)/s(N)\) point-orbit elements. Moreover
\[
 K_0\cap K_2=\langle T_1\rangle,\qquad
 K_1\cap K_2=\langle T_0\rangle,\qquad |P_2|=6.
\]
\end{proposition}
\begin{proof}\label{rf:prop-ring-planes:proof}
The polar form is
\[
 B((x,y,z),(x',y',z'))=2xx'+yz'+zy'.
\]
It is perfect. For \(w=(-1/2,1,-1)\) the plane is \(\{B(w,-)=1\}\). A linear automorphism preserves the level-one hyperplane of a surjective covector precisely when it preserves the covector: evaluate at one point of value one and on a basis of its kernel. Therefore an isometry preserves \(\Pi\) exactly when it fixes \(w\).

The matrix representing \(-2w\) is
\[
 W=\begin{pmatrix}1&-2\\2&-1\end{pmatrix},\qquad W^2=-3I.
\]
For a lift \(g\) of determinant \(\delta\), fixing \(w\) means \(gW=\delta Wg\). Solving the commutation equations, using only the invertibility of two, gives
\[
 g=rI+sW=\begin{pmatrix}r+s&-2s\\2s&r-s\end{pmatrix}.
\]
Its determinant is \(r^2+3s^2\). Multiplication by \(R_0\), which anticommutes with \(W\) and has determinant minus one, bijects the determinant-one centralizers with the determinant-minus-one anticommuting lifts. Dividing the combined \(2C(N)\) lifts by the scalar kernel proves the stabilizer order.

Substituting \(M(a,c)\) into the equation of \(\Pi\) gives \(a^2-ac+c^2=1\). Such a column is primitive. The invertible change \(r=a-c/2\), \(s=c/2\) transforms its equation into \(r^2+3s^2=1\), and the corresponding \(rI+sW\) has first column \((a,c)^t\). This proves transitivity on plane vertices and the count after division by scalar roots.

For \(A(\delta,t)\) in the point stabilizer, fixing \(w\) gives \(\delta(1+2t)=1\) and \(t+t^2=0\). The first equation forces \(t=0\) for \(\delta=1\) and \(t=-1\) for \(\delta=-1\); both satisfy the second. Thus \(K_0\cap K_2=\{1,T_1\}\).

For the remaining intersection, first work over a single odd prime-power factor. Proposition~\ref{rf:prop-ring-lines} gives \(K_1=\{1,T_0,T_2,T_0T_2\}\) there. Exactly \(1,T_0\) preserve \(\Pi\): \(T_0\) does so directly, while \(T_2(x,y,z)=(-x,y,z)\) does not, and multiplication by \(T_0\) does not change this failure. At a general odd modulus each component of an element of \(K_1\cap K_2\) must therefore be \(1\) or \(T_0\). Their three-dimensional determinants are respectively \(1,-1\). Since an element of \(H_N\) has one global determinant sign, all components must choose the same possibility. This gives \(K_1\cap K_2=\{1,T_0\}\).

The generators \(T_0,T_1\) preserve \(\Pi\), and their product has order three by Lemma~\ref{rf:lem-ring-adjoint-group}. Thus they generate a dihedral group of order six, proving the final assertion.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-ring-norm-count}
The function \(C\) has the multiplicativity and prime-power values in \eqref{rf:eq-ring-norm-count}. For an odd prime power, \(C(p^k)/2\ge3\), with equality exactly at \(p^k=3,5,7\).
\end{lemma}
\begin{proof}\label{rf:lem-ring-norm-count:proof}
Multiplicativity follows from the Chinese remainder theorem. At \(3^k\), every \(s\) gives \(1-3s^2\equiv1\pmod3\), with exactly two square roots: each simple root modulo three has a unique lift at each stage. This gives \(2\cdot3^k\).

For \(p\ne3\), write \(\chi\) for the quadratic character, including \(\chi(0)=0\). For any nonzero \(a\), counting \(v^2=t^2-a\) by \((t-v)(t+v)=a\) gives \(p-1\) pairs, and therefore \(\sum_t\chi(t^2-a)=-1\). It follows that
\[
 C(p)=\sum_s(1+\chi(1-3s^2))=p-\chi(-3).
\]
At every solution at least one of \(2r,6s\) is nonzero modulo \(p\). One linear condition on the two next digits consequently gives exactly \(p\) lifts at every stage, proving the formula at \(p^k\). For \(p=3,5,7\) the value \(C(p)/2\) is three; at a higher power it increases by the factor \(p^{k-1}\). For \(p\ge11\), \((p-1)/2\ge5\), so equality is impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rf:thm-poly-adjoint-supports}]\label{rf:thm-poly-adjoint-supports:proof}
The preceding results prove generation, all stabilizer orders and their pairwise intersections. The two-generator parabolics have orders \(2N,4,6\), and \(P_0\cap P_2=\langle T_1\rangle\), since they lie in the corresponding \(K_i\). Together with the commuting end generators this is the rank-three string intersection property. The classical string C-group correspondence \citep[\S2]{MonsonSchulte2008} gives the regular abstract polyhedron of type \(\{3,N\}\). Its cell counts are the indices of its parabolics.

The point stabilizer is \(P_0\), so the point-support map is bijective. Each other support fiber is \(K_i/P_i\), giving \eqref{rf:eq-ring-support-fibres}; division by \(|K_i|\) gives the support counts. Plane vertices identify with \(K_2/(K_2\cap K_0)\), and \(K_2\cap K_0=\langle T_1\rangle\subset P_2\). The intermediate quotient by \(P_2\) partitions them into three-element vertex sets, one for each abstract triangular face with that support. The same argument with \(K_1\cap K_0=\langle T_2\rangle\subset P_1\) partitions line vertices into pairs. These are assertions about the complete point-orbit intersections with the supports, by Propositions~\ref{rf:prop-ring-lines} and~\ref{rf:prop-ring-planes}.

The triple stabilizer is trivial, because \(K_0\cap K_1=\{1,T_2\}\) and \(T_2\notin K_2\). The geometric flag orbit is therefore free. Line-support injectivity is equivalent to \(s(N)=2\), or to \(N\) being a prime power. The plane-support fiber equals
\[
 \frac13\prod_{p^k\parallel N}\frac{C(p^k)}2.
\]
Every factor is at least three. With two or more prime factors the product divided by three is at least three. With one factor it is one exactly at \(N=3,5,7\), by Lemma~\ref{rf:lem-ring-norm-count}. This proves all remaining assertions.
\end{proof}

\Needspace{5\baselineskip}
\begin{example}\label{rf:ex-ring-support-levels}
The smallest levels illustrate distinct mechanisms:
\[
\begin{array}{c|r|rrr|rr|rr}
 N&|H_N|&V&E&F&\text{lines}&\text{planes}&\text{edge fiber}&\text{face fiber}\\\hline
 3&24&4&6&4&6&4&1&1\\
 9&648&36&162&108&162&36&1&3\\
 11&1320&60&330&220&330&110&1&2\\
 15&1440&48&360&240&180&80&2&3
\end{array}
\]
At level nine the kernel of \(\SL_2(A_9)/\{I,-I\}\to\operatorname{Ad}(\SL_2(A_9))\) is trivial, but the plane-support map has fiber three. At level fifteen the points on \(L\) have parameters \(0,1,6,10\), and its two abstract edges partition these four points into pairs.
\end{example}
\begin{proof}\label{rf:ex-ring-support-levels:proof}
Insert the values from \eqref{rf:eq-ring-norm-count} into Theorem~\ref{rf:thm-poly-adjoint-supports}. The scalar-kernel assertion follows from Lemma~\ref{rf:lem-ring-adjoint-group}, and the four idempotents modulo fifteen are checked directly or by the two Chinese remainder factors.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}[The general Farey-covering degree]\label{rf:prop-ring-farey-degree}
Let \(2\le m\mid n\), write \(d=n/m\), and set
\(s(2)=1\), \(s(j)=2\) for \(j>2\). The reduction of ordinary
Farey maps has degree
\[
 [\Gamma(m):\Gamma(n)]=
 \frac{s(m)}{s(n)}\,d^3
 \prod_{\substack{p\mid n\\p\nmid m}}(1-p^{-2}).
\]
Only vertices can ramify. Their index is \(d\), so the
number of lifts of each vertex is the degree divided by \(d\).
In particular the degrees at \(15\to3,\ 8\to4,\ 4\to2\)
are \(120,8,4\), respectively.
\end{proposition}
\sourcecredit{For the reduction and its kernel see
\citet[Lemma~2.1, p.~6]{Stanier2022}. Compare also
\citet[Lemma~3.3.1, p.~38]{StanierThesis2022}, which singles
out the step \(4\to2\) in the proof. The two factors here
account for a change of sign group and primes appearing for
the first time.}
\begin{proof}\label{rf:prop-ring-farey-degree:proof}
Elementary matrices lift by local elimination and the Chinese
remainder theorem, as in Lemma~\ref{rf:lem-ring-adjoint-group}.
The determinant-one group at level \(j\) has order
\(j^3\prod_{p\mid j}(1-p^{-2})\), by counting primitive
first columns and their completions. Divide by the order
\(s(j)\) of the sign group and take the ratio. The vertex
rotation has order \(j\), so its stabilizer maps with kernel
of order \(n/m\). The edge and face rotations retain orders
two and three even at level two. Their stabilizers therefore
map injectively, giving no branching on the interiors of edges
or faces.
\end{proof}

\begin{remark}\label{rf:rem-ring-stanier-degree}
In the proof of Stanier's Lemma~2.1 the proposed kernel matrices
have determinant \(1-m^2(k^2+rs)\). It is one modulo \(dm\) for
\emph{every} triple precisely when \(d\mid m\), as one sees
by taking \(k=1,r=s=0\) for necessity. For
instance at \(n=15,m=3\) that triple gives seven modulo fifteen.
The order ratio avoids enumerating these lifts. For \(m>2\)
the cubic degree holds whenever every prime of \(d\) already
divides \(m\), including cases where \(d\nmid m\).

In particular the prime-power covering of
\citet[Theorem~1.1, p.~4, proof on pp.~6--7]{Stanier2022},
from \(p^k\) to \(p^{k-1}\) for \(k\ge2\), has degree
\(p^3\) except for the four sheets at \(4\to2\). The further
use in Lemma~6.4, p.~12, is in this prime-power range.
The double covering of Theorem~1.2(ii) for the stated
coprime factors greater than two uses a separate sign argument
on pp.~7--8. The two independent signs become one after passing
to their common quotient by the diagonal sign.
\end{remark}

\paragraph{The adjacency operator on a prime-power fiber.}
\phantomsection\label{rf:par-stanier-fiber}
There is a way to see the multiplicities in Stanier's recursion
directly in the fibers. Take \(n=pq\), \(q=p^{k-1}>2\) with
\(k\ge2\). Use \(A_j\) for the adjacency matrix at level \(j\)
and \(N\) for the number of vertices at level \(q\). In the
proof of Lemma~6.4 one needs the lifts of a column \(v\)
to have the form \(v+qw\) with \(w\in\mathbb F_p^2\), fixing
a representative of \(v\). Indeed the reduction is modulo
\(q\). The notation with increments of \(p\) on pp.~12--13
coincides with this parametrization when \(q=p\).
We can dispense with a simultaneous ordering of the fibers by
using the scalar group
\[
                 C=1+q(\mathbb Z/n)\subseteq(\mathbb Z/n)^\times .
\]
This gives the following proof of
\citet[Theorem~1.3(ii), p.~5, and Lemmas~6.1--6.4,
pp.~11--13]{Stanier2022}. For spectra of the related
bipartite unimodular graphs over finite valuation rings of
odd residue characteristic compare \citet[Theorem~1.8,
p.~4]{ivNica}.

Each fiber has \(p^2\) points. Its \(p\) free \(C\)-orbits
are the lines in the \(w\)-plane parallel to \(v\bmod p\),
since \(q^2=0\bmod n\). For a fixed lift of a vertex,
each orbit over a neighbor downstairs supplies exactly one
neighbor upstairs. Indeed, orient the signs to make the lower
determinant one. The lifted determinant belongs to \(C\),
so a unique scalar makes it one. The signs are distinct
since \(q>2\).

\begin{center}
\begin{tikzpicture}[x=1cm,y=.64cm,font=\small]
\foreach \i in {0,1,2}{
  \draw[gray] (\i,-.36)--(\i,2.4);
  \foreach \j in {0,1,2}{
    \pgfmathtruncatemacro{\a}{3*\i}
    \pgfmathtruncatemacro{\b}{1+3*\j}
    \node[fill=white,inner sep=2pt] at (\i,\j) {\(\a,\b\)};
  }
  \node at (\i,2.88) {\(\scriptstyle C_{\i}\)};
}
\draw[blue!65!black,thick,rounded corners=3pt] (-.43,-.39) rectangle (2.43,.39);
\node[right] at (2.65,0) {neighbors of \([1,0]\)};
\node[right] at (2.65,1.62) {\(9\longrightarrow3\)};
\end{tikzpicture}\par
\small\parbox{.84\linewidth}{The nine lifts of \([0,1]\) from three
to nine. Multiplication by four cycles each column \(C_i\).
The outlined row meets each orbit once.}
\end{center}

On functions pulled back from below, \(A_n\) therefore acts
by \(pA_q\). On functions constant on each scalar orbit and
of sum zero in each fiber it vanishes. This accounts for
dimensions \(N\) and \((p-1)N\).

On the orthogonal complement, of dimension \(p(p-1)N\),
one has \(A_n^2=nI\). To see this, each row of \(A_n^2-nI\)
is constant on scalar orbits. By a determinant-one change of
basis take the row at \([1,0]\). For the column \([a,b]\)
the common neighbors are the \([z,1]\) satisfying
\(a-bz=\pm1\). If \(b=0\), the diagonal subtraction makes
the entry zero. Otherwise \(r=\gcd(b,n)\) divides \(q\),
and each sign contributes \(r\) precisely for
\(a\equiv\pm1\bmod r\) with that sign. These tests are
constant on the orbit. This proves the identity by summing
against functions of sum zero on each orbit. Symmetry of
\(A_n\) preserves the complement. Since both adjacency matrices
have trace zero, \(+\sqrt n\) and \(-\sqrt n\) each occur
there \(p(p-1)N/2\) times. The three spaces give the recursion
with multiplicities added when eigenvalues coincide. See
\path{verify_farey_fibers.py} for direct counts.

\section{Cyclic vertex systems and their forms}
\label{rf:sec-cyclic-forms}

Given the vertices of a pentagon, does it matter whether we visit them
one step or two steps at a time? The sides change. The group generated
by all rotations and reversals stays the same. Whether an affine map
carries the first polygon to the second can depend even on which
thickening of a point we work over.

On cote~78 Grothendieck first changes the step, then forgets it,
and finally asks for one object whose twists give all the others
\citep[scans~34--49]{GrothCote78}. Theorem~\ref{rf:thm-vertex-forms}
gives the descent data for Definition~\ref{rf:def-ring-etale-polygon}
over any scheme. Corollary~\ref{rf:cor-step-fixed} shows exactly
where extra changes of step extend to the plane. The question of
recovering the rotations from the vertices alone takes one more
calculation, in Proposition~\ref{rf:prop-forget-rotations}.

\subsection{The same points in a different order}

Write \(C\) for the rotation group and \(S\) for the vertex torsor.
An isomorphism includes an affine isomorphism of the planes carrying
one vertex scheme to the other and a group isomorphism compatible
with its action. Requiring the latter to be the identity for a
specified \(C\) would change the problem.

Over a field, for split data, one can start with a cyclic subgroup
of the affine group and a spanning orbit. Its action there is free.
Indeed, an element fixing one vertex fixes the orbit by commutativity
and hence fixes an affine frame. A transformation normalizing \(C\),
acting on it by inversion and fixing \(s\in S\), necessarily sends
\(cs\) to \(c^{-1}s\). Its square fixes the frame. Thus its existence
is precisely the remaining condition, as in Grothendieck's
Proposition~7 \citep[cote~78, scans~15--16, 45--46]{GrothCote78}
and the spanning-orbit argument of \citet[chapter~105]{IVProPolygons}.
Equivalently, if one starts with a dihedral subgroup, require
the spanning orbit under the rotations to be stable under the
whole group. Composing a reversing element with a rotation
then makes it fix the chosen point. The determinant condition
is separate.

Choose a vertex and a generator \'etale locally. Then \(S\) becomes
\(\Z/n\Z\), and changes of numbering form the constant group
\[
 H_n=(\Z/n\Z)\rtimes(\Z/n\Z)^\times,\qquad i\longmapsto d+ai .
\]
This is the holomorph of the cyclic group. Abstractly it is the
affine group of a line over \(\Z/n\Z\). In fact a cyclic group of
order \(n\) is a free module of rank one there and a torsor under it
is such a line. Conversely, even if one starts with an affine line
bundle over \(\Spec(\Z/n\Z)\), it has an origin and a basis on each
local factor, so its sections recover just these data. Intrinsically
the kernel of the map to \(\Aut(C)\) is \(C\), and an origin splits
it. The inverse image of the two signs is the dihedral subgroup
\(D_n\) of order \(2n\). It preserves each of the
\(\varphi(n)/2\) inverse pairs of generators, which give distinct
graphs on the same set. All these assertions about permutations
precede the question of affine extension to the ambient plane.

In the notation of scan~36, it is the polygon \(P\) on the same
plane that becomes \(\psi_r(P)\). For the dihedral action in
(28) on scan~39 use \(\sigma u\sigma^{-1}=u^{-1}\), as on
scans~17, 51 and~56. The displayed \(u\) on the right would give
commutation. Factorization through \(D_r\) on scan~40 means
\(u^r=1\). See \citet[scans~36--40]{IVK78Forms} for the alternative
readings. Proposition~\ref{c22:stellar-powers} proves the permutation
statements also for the infinite polygon, where only the two signs
remain admissible.

\paragraph{When the powered orbit lies on a line.}
\label{rf:par-step-span}
Grothendieck asks on scan~40 what the trace still measures if the
new vertices are collinear. Write \(P_i=g^i(0)\) with \(g=r_0r_1\) in
\eqref{rf:eq-inv}, \(b=1+\beta\), \(t=\alpha+\beta\).
For \(0<i<j\) the double area in the coordinates of the frame is
\begin{equation}\label{rf:eq-triple-area}
 \det(P_i,P_j)=
 b^{i+j} F_i(t) F_j(t) F_{j-i}(t)
 \begin{cases}
 t+2,& i,j\text{ both even},\\
 1,&\text{otherwise}.
 \end{cases}
\end{equation}
For an arbitrary triple first translate the indices by their least
member \(h\) and include the determinant \(b^h\) of \(g^h\).
In particular, for a positive step \(r\), set \(i=r,j=2r\).
The resulting determinant is a unit exactly when the stepped orbit
contains an affine frame on every fiber. Indeed the consecutive
differences of that orbit are iterates of its first difference by
the linear part of \(g^r\). By Cayley--Hamilton, the first two
generate them all, in both directions. The negative step gives
the same test by reflection.

\begin{proof}[Proof of \eqref{rf:eq-triple-area}]
The chart change \eqref{rf:eq-chart-change} multiplies each
homogeneous vertex of index \(k\) by \(b^{k+1}\) on passage to
the unimodular model. Taking the three columns of indices \(0,i,j\)
and using \(\det T_\beta=b\), \(b^2=1\), gives the factor \(b^{i+j}\).
For the rest put \(t=w^2+w^{-2}\) with \(w\) indeterminate.
The coordinate change of Proposition~\ref{c23:determinant-transport}
takes the vertices to \((z^k,z^{-k})\), \(z=w^2\).
Divide their homogeneous determinant by the same determinant for
\(0,1,2\), which have double area one in the original frame.
Multiplying row \(k\) of \((1,z^k,z^{-k})\) by \(z^k\) gives a
Vandermonde determinant after a cyclic column permutation.
The three differences give
\[
 \frac{h_i h_j h_{j-i}}{h_2},\qquad
 h_m=\frac{w^m-w^{-m}}{w-w^{-1}} .
\]
By \eqref{rf:eq-period-recurrence}, \(h_m=F_m(t)\) for odd \(m\)
and \(h_m=h_2 F_m(t)\) for even \(m>0\). Either one or all three
indices are even. Cancel \(h_2\) and use \(h_2^2=t+2\).
The substitution in \(\Z[t]\) is injective, so the resulting
polynomial identity specializes even at repeated eigenvalues.
\end{proof}

For the unimodular family put \(L_0=2,L_1=U\) and
\(L_{r+1}=UL_r-L_{r-1}\), with \(L_{-r}=L_r\). These are the
trace polynomials of \S\ref{rf:sec-trace-corrections}.
There is always a map \emph{from} the framed model at \(L_r(t)\)
to the old plane,
\[
 W_r(x,y)=xP_r+yP_{-r},\qquad
 W_r u_{L_r(t)}=u_t^r W_r .
\]
Indeed \(P_{-r}=-(A_t)^{-r}P_r\), where
\(A_t\) denotes the linear part of \(u_t\).
The two columns of the asserted intertwining follow from
\(M+M^{-1}=L_r(t)I\) for \(M=(A_t)^r\).
Reflection interchanges the columns. Thus even when the map drops
rank the trace describes a framed polygon with integer indices
mapping onto the stepped list. For example, on the two-line model
at \(t=-2\) in odd characteristic, step two sends this model at
\(L_2(-2)=2\) onto a single line by projection. The factor \(t+2\)
in \eqref{rf:eq-triple-area} detects the collapse.

\subsection{Descent by changes of numbering}

\begin{theorem}[Forms of cyclic vertex systems]
\label{rf:thm-vertex-forms}
Let \(n\ge3\), \(X_n=\Spec C_n\), with \(C_n\) as in
Theorem~\ref{rf:thm-two-periods}. On \(X_n\) a new numbering
\(i\mapsto d+ai\) acts by
\begin{equation}\label{rf:eq-renumber}
              (t,\beta)\longmapsto (L_a(t),\beta) .
\end{equation}
For any base \(B\), the groupoid of regular cyclic vertex systems
of degree \(n\) over \(B\) is equivalent to that of right
\(H_n\)-torsors on \(B\) with an equivariant map to \(X_n\)
for this right action. In particular it is the quotient stack
\([X_n/H_n]\). The unimodular problem is obtained by setting
\(\beta=0\).
\end{theorem}

\sourcecredit{Grothendieck, cote~78, scans~41--49
\citep{GrothCote78}. For the torsor and normalizer calculations
see \citet[chapters~104--105]{IVProPolygons} and
\citet[claims 2241--2247, 2260--2262]{IVCote78Forms}.
The degree theorem of \citet[Theorem~F]{RegularFigures2026}
allows nonsplit systems. Here we retain the entire parameter
scheme and the isomorphisms. For the torsor description of a
quotient see the Stacks Project \citep[Tag~04UV, Proposition~95.15.3]{Stacks}.}

\begin{proof}\leavevmode\phantomsection
\label{rf:proof-vertex-forms}
A numbering means an equivariant identification of the standard
cyclic torsor with \(S\), allowing the group identification to vary.
These numberings form a right \(H_n\)-torsor by precomposition.
They exist \'etale locally since both finite schemes split locally.
In any numbering the vertices numbered \(0,1,-1\) form a frame.
On a geometric fiber, collinearity would make the line through
the first two invariant under the rotation, contrary to spanning.
The determinant is therefore a unit locally. The two affine
involutions are now those of Proposition~\ref{rf:prop-inv}.
Conversely an \(X_n\)-point supplies the ordered orbit. A power
fixing its first point fixes the frame by commutation, so exact
geometric period makes its \(n\) sections pairwise disjoint.
They are closed in the affine bundle and furnish the required
closed immersion. A numbered object has no further automorphisms.

Changing the starting vertex leaves both coefficients unchanged
by rotation along the orbit. Changing the generator replaces
the linear rotation by its \(a\)-th power. On the unimodular
component the trace is \(L_a(t)\) by Cayley--Hamilton.
On the extra component for \(n=2p\), \(p\) odd, \(a\) is odd,
so the determinant stays \(-1\), the trace stays zero by
\eqref{rf:eq-inv-ring}, and \(L_a(-2)=-2\).
On the \emph{whole} square scheme the two choices are \(g,g^{-1}\).
Inversion preserves \(b\) and sends the trace to \(\alpha/b=\alpha\).
Here \(t=0\) and \(L_a(0)=0\) for odd \(a\). This checks
\eqref{rf:eq-renumber} including its independence of the lift of
\(a\). No reduction of the base has entered the argument.

Conversely, trivialize the torsor and take the indicated numbered
orbits. On overlaps the new numbering and the old one give the
same parameters after \eqref{rf:eq-renumber}. The unique affine
frame maps realizing these changes satisfy the cocycle identity
by uniqueness. They glue the planes, vertices and actions.
Explicitly, the linear parts glue the translation bundle and
the translation terms give a torsor under it. Such a torsor has
a section on each affine open by faithfully flat descent for
modules \citep[Tags 023T, 05B2 and 023M]{Stacks}. The finite
sets with descent data give finite \'etale schemes
\citep[Tag~03RV]{Stacks}. Closed immersion can be checked on
the trivializing cover by surjectivity on coordinate rings.
The same frame maps identify arrows in both constructions.
\end{proof}

\begin{corollary}[Which changes of step extend?]
\label{rf:cor-step-fixed}
For a numbered orbit over a nonempty base, the permutation
\(i\mapsto d+ai\) extends affinely exactly when \(L_a(t)=t\).
If \(a\not\equiv\pm1\bmod n\), the fixed subscheme in \(X_n\)
is empty except in the following cases, with \(p\ge5\) prime.
\[
\begin{array}{c|c|c}
 n&\text{part of } X_n&\text{fixed subscheme}\\ \hline
 p&\beta=0&t=2,\ \Spec\F_p\\
 2p&\beta=0&t=-2,\ \Spec\F_p\\
 2p&\beta=-2&\text{the entire component }\Spec\F_p
\end{array}
\]
\end{corollary}

\begin{proof}
The criterion is the uniqueness of the numbered model.
Where \(n\) is invertible, equality of traces gives the same
two roots of a quadratic. On a geometric fiber this says
\(z^a=z^{\pm1}\) for a primitive root \(z\), which is excluded.
Theorem~\ref{rf:thm-two-periods} and \eqref{rf:eq-period-rings}
leave only the displayed possibilities, since the units for
\(n=3,4,6\) are the two signs.

On \(B_n\) let \(e=2\) for \(n=p\) and \(e=-2\) for \(n=2p\).
The fiber in characteristic \(p\) is supported at \(t=e\).
At \(2\) each \(L_j\) has value two. Its derivative there satisfies
\(d_{j+1}=2+2d_j-d_{j-1}\), with \(d_0=0,d_1=1\), so \(d_j=j^2\).
For \(n=2p\) the exponent \(a\) is odd, hence \(L_a\) is odd.
In both cases \(L_a(e)=e\) and
\[
  \left.\frac{L_a(t)-t}{t-e}\right|_{t=e}=a^2-1\not\equiv0\bmod p .
\]
Thus \(L_a(t)-t\) and \(t-e\) generate the same ideal locally at
the only possible fixed point. Away from that point they both
generate the unit ideal. Finally
\(\Psi_p(2)=p\) by evaluating the cyclotomic sum at one, and
\(\Psi_{2p}(-2)=\pm p\) by replacing a primitive \(p\)-th root
by its negative. Both fixed schemes are reduced. The other
component has already been checked in \eqref{rf:eq-renumber}.
\end{proof}

For the pentagon \(L_2(t)=t^2-2=-1-t\) on \(B_5\).
Over \(A=\F_5[\epsilon]/(\epsilon^2)\), step two interchanges
\(2+\epsilon\) and \(2-\epsilon\). On the closed fiber
\(i\mapsto2i\) is an affine symmetry. It cannot lift to the
same deformed pentagon, even after a faithfully flat extension
of \(A\). Faithful flatness preserves the nonzero difference.
In particular the automorphism scheme of the universal family over
\(X_n\) after forgetting the numbering need not be flat.
It is the disjoint union, indexed by the elements of \(H_n\),
of their fixed subschemes in \(X_n\). In this example a nonempty
component is killed by five over the torsion-free ring \(B_5\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \x/\jump in {0/1,3.8/2}{
 \begin{scope}[xshift=\x cm]
 \foreach \k in {0,...,4}{
  \coordinate (P\k) at ({90-72*\k}:1.12);
  \fill (P\k) circle (1.45pt);
  \node at ({90-72*\k}:1.43) {\(\k\)};
 }
 \foreach \k in {0,...,4}{
  \pgfmathtruncatemacro{\nextvertex}{mod(\k+\jump,5)}
  \draw[thick] (P\k)--(P\nextvertex);
 }
 \node at (0,-1.85) {step \(\jump\)};
 \end{scope}
}
\node (A) at (7.3,1) {\(2+\epsilon\)};
\node (B) at (10.3,1) {\(2-\epsilon\)};
\node (C) at (8.8,-1) {\(2\)};
\draw[<->] (A)--node[above]{\(L_2\)}(B);
\draw[->] (A)--(C);
\draw[->] (B)--(C);
\node at (8.8,-1.85) {reduction modulo \(\epsilon\)};
\end{tikzpicture}
\caption{Two graphs on the same cyclic torsor. The drawings show
adjacency only. At right, in characteristic five, each trace lifts
the same residue and only their common reduction is fixed by the
change of step. See Corollary~\ref{rf:cor-step-fixed}.}
\label{rf:fig-step-five}
\end{figure}

Taking the lines of directions gives another interpretation
of the same obstruction. Figure~\ref{dv:fig-five} shows
which powers of the rotation lift by conjugation on the
conic. Proposition~\ref{dv:prop-polygon} gives the converse
test for descending a polygon from these data.

\subsection{Which rotations do the vertices remember?}

\begin{proposition}[Forgetting the cyclic subgroup]
\label{rf:prop-forget-rotations}
Over an algebraically closed field, let \(S\) be the vertex set
of a regular cyclic system. Among cyclic subgroups of its affine
stabilizer making it such a system, there is exactly one with
these exceptions:
\begin{itemize}
\item the square in characteristic two has three,
\item the set of \(2p\) vertices in characteristic \(p>2\)
has \(p\) with determinant-one rotations and \(p\) with a
generator of determinant \(-1\).
\end{itemize}
In the second case the two types form two distinct conjugacy
classes in the stabilizer.
\end{proposition}

\sourcecredit{The question and the provisional stabilizer on
cote~78, scans~44--46 \citep{GrothCote78}, concern a subset of
the plane. The four-point example is in
\citet[claim~2245]{IVCote78Forms} and in the square calculation of
\citet{IVProPolygons}. The former also gives the two-line
stabilizer and the family of rotations with different centers.
For the two traversals see \citep[\S42, pp.~210--212, Fig.~4]{Hua2026}.
The stronger chord condition of \citet[pp.~21--22]{rfKS}
excludes three collinear vertices.}

\begin{proof}
Suppose first that \(n\) is invertible. For \(n\ge5\) take the
model \((z,z^{-1})\), \(z^n=1\). Indeed the determinant is one by
Theorem~\ref{rf:thm-two-periods}, and the coordinate change in
Proposition~\ref{c23:determinant-transport} applies to a primitive
root of trace \(t\). The barycenter is zero. For a linear
stabilizer with rows \((a,b),(c,d)\) we have
\[
             acz^2+ad+bc+bdz^{-2}=1 .
\]
The three characters are distinct, so the matrix is diagonal
or antidiagonal with reciprocal nonzero entries. Preserving
the set makes these entries \(n\)-th roots. Thus the group
is \(D_n\). For \(n=4\) the vertices are two independent
opposite pairs and a stabilizer is a signed permutation of
the two chosen vectors. For \(n=3\) the frame allows every
permutation. Again the groups are dihedral. In \(D_n\) every
element outside the rotations has order two, so the cyclic
subgroup of order \(n\) is determined. It also contains every
normal cyclic subgroup. A normal subgroup containing a reflection
contains the square of a generator of the rotations, by conjugation.
Together they generate a noncyclic group, even for the square
where this group has order four.

For \(n=p\) in odd characteristic the orbit is the parabola
\((i,i^2)\), \(i\in\F_p\), by Proposition~\ref{rf:prop-chord}.
For \(p\ge5\) the first coordinate of any affine symmetry on
this list is a polynomial \(f(i)\) of degree at most two.
The second is also quadratic or lower and equals \(f(i)^2\).
A polynomial of degree at most four vanishing at all \(p\)
values vanishes identically, forcing \(\deg f=1\). Hence
\(f(i)=ai+d\) with \(a\in\F_p^\times,d\in\F_p\).
All extend by expanding the square, and only translations
can have order \(p\). For \(p=3\) use the triangle again.

In characteristic two the four points \(\F_2^2\) have affine
stabilizer \(\mathfrak S_4\), since the first three determine
the fourth by the zero sum. The six four-cycles fall into
three inverse pairs. Each pair works, since every reversal
also extends.

It remains to consider the two lines. Both traversals give
\(S=\F_p\times\{1,-1\}\) in suitable coordinates
(Figure~\ref{rf:fig-strip}). These are the only lines carrying
\(p\) points, since every other line meets the union in at
most two points. The full affine stabilizer is therefore
\[
 (x,y)\longmapsto(ax+by+c,\eta y),\qquad
 a\in\F_p^\times,\quad b,c\in\F_p,\quad\eta=\pm1 .
\]
Indeed the second coordinate is forced by the two lines, and
differences on one line and the two values at \(x=0\) give the
first three coefficients. A transitive generator interchanges
the lines. Its square is a \(p\)-cycle on each, so \(a^2=1\).
For \(a=1\) the square adds \(2c\) to \(x\), and for \(a=-1\)
it adds \(-2by\). The conditions are \(c\ne0\) and \(b\ne0\),
respectively. Odd powers prime to \(p\) vary just that nonzero
parameter through all of \(\F_p^\times\). Each sign thus gives
\(p\) cyclic subgroups, indexed by the other parameter.
Conjugation by \(x\mapsto x+dy\) varies \(b\) by \(-2d\) for
\(a=1\), and \(x\mapsto x+d\) varies \(c\) by \(2d\) for
\(a=-1\). Each family is one orbit. Each normalizer has order
\(2p(p-1)\) by orbit-stabilizer, the full order of \(H_{2p}\).
Restriction to the vertex
set embeds in this holomorph since it normalizes the action,
so all reversals indeed extend. The linear determinant \(-a\)
distinguishes the families.
\end{proof}

\paragraph{The exceptional square over a ring.}
\label{rf:par-square-stabilizer}
On \(X_4\), put \(b=1+\beta\). The four positions are
\(0,e_1,(b,b),e_2\). Every triple is a frame since its determinant is a unit. Their unique
affine relation up to a unit has coefficients
\[
                       (1,-b,1,-b)
\]
since \(2b=2\). A permutation extends exactly when it preserves
this relation up to a unit. The eight dihedral permutations
do so since \(b^2=1\). Each other permutation sends an opposite
pair to adjacent positions, so it extends precisely on \(b=-1\).
Thus the extra permutations occur on
\(\Spec(\Z/4\Z)\subset X_4\), cut out by \(\beta=-2\).
On the ordinary square \(\beta=0\) this condition reduces to
\(2=0\). For example over \(\Z/4\Z\) both squares reduce to
the same four points, but just one has all three cyclic markings.
None of the extra permutations preserves the original marking,
whose normalizer in \(\mathfrak S_4\) has order eight.

\paragraph{Recovery from a group of permutations.}
\label{rf:par-eight-holomorph}
Even the full abstract holomorph need not identify the translations.
In the multiple holomorph problem of Mills
\citep{IVMillsHol}, Caranti and Dalla Volta describe the other
regular groups by a second group law
\(x\circ y=x+y+xy\) using an auxiliary ring multiplication
\citep[Theorem~3.1, pp.~4--5, Proposition~4.1, pp.~7--8]{IVCDVHol}.
On \(\Z/8\Z\) their nonzero product is \(4xy\) in ordinary
coordinates. Translation by \(1\) for the second law is therefore
\(v(x)=5x+1\), the example in \citet[remark M44]{IVK78Forms}.
This is also the generator attached to \(1\) by the function
\(\gamma_2\) of \citet[Proposition~4.7, pp.~6--7]{IVSpagHol}.
For order eight, \(\gamma_2(d)\) multiplies by \(5^d\), so the
associated affine permutation is \(x\mapsto 5^dx+d\).
Indeed \(v^2(x)=x+6\), so \(v\) is an eight-cycle.
Conjugation by \(x\mapsto ax+d\), \(a\) odd, gives
\(5x+a-4d\), an odd power of \(v\). The two normalizers
thus coincide since both have order \(8\varphi(8)=32\).
This concerns abstract torsors. At degree eight every geometric
vertex system of our definition lies in the tame case above.

\subsection{Two double covers determine the orientation}
\label{rf:sub-generator-descent}

Assume \(n\) invertible on \(B\). Grothendieck's model
\[
           S_0=\mu_n,\qquad z\longmapsto(z,z^{-1})
\]
has automorphism group \(G=\mu_n\rtimes(\Z/2\Z)\) as a cyclic
vertex system. Rotations multiply the two coordinates with
reciprocal weights. The exchange of coordinates has determinant
\(-1\), so use \(\mathrm{GL}_2\) for the exchange on scan~48
\citep[remark R48]{IVK78Forms}. The second factor is the
constant group even in characteristic two.

To see that these give \emph{all} forms in the definition, split
a system \'etale locally and choose a primitive root \(z\) of
trace \(t\). This is possible since the quadratic cover
\[
 R_t=\Spec_B\bigl(\mathcal O_B[X]/(X^2-tX+1)\bigr)
\]
is \'etale. Indeed by \eqref{rf:eq-period-trace} its two roots
on every geometric fiber have exact order \(n\) and are distinct.
The coordinate change of Proposition~\ref{c23:determinant-transport}
works over the splitting ring, since \(z-z^{-1}\) and \(t-2\)
are units. It identifies the numbered system with the model.
The two signs are the only allowable multipliers on every
geometric fiber by Corollary~\ref{rf:cor-step-fixed}. A
permutation of a split finite \'etale set is locally constant
and the frame precludes any further automorphism fixing the set
pointwise. This proves the group assertion over every base.

Thus the sheaf of isomorphisms from the model is a right
\(G\)-torsor and the inverse construction twists the model by
this torsor, as in Raynaud's description of a neutral gerbe
\citep[Exp.~XIII, \S0.1, p.~345]{SGA1Galois1971C7}.
For instance \(z^n=a\), for a unit \(a\), gives a form with
the same coordinate formula. After choosing a root \(z_0\),
inversion about it is \((x,y)\mapsto(z_0^2y,z_0^{-2}x)\).
Already \(z^3=2\) over \(\Q\) gives a triangle with no rational
vertex \citep[chapter~105]{IVProPolygons}.

What changes over the prime field at a divisor of \(n\)?
For \(n=p>2\) the parabola gives a split object, for \(n=4\)
in characteristic two the square does, and for \(n=2p\) in odd
characteristic \(p\) the two strips give \emph{two} split objects.
The list is exhaustive by \eqref{rf:eq-two-periods}. Each of
these types has automorphism group \(H_n\) as a cyclic system,
by Corollary~\ref{rf:cor-step-fixed} and the two signs at the
small degrees. On the small \'etale site of the field the
parameters see only reduced points. Thus within each type the
forms are classified by \(H_n\)-torsors. For \(2p\) one must
first specify the determinant, even over an algebraically
closed field. On nonreduced bases the quotient of
Theorem~\ref{rf:thm-vertex-forms} retains more information.

\paragraph{Recovering the edges.}
Return to the tame case. The unordered pair of coordinate
lines of the split model is intrinsic to the cyclic action.
The two characters are distinct and the two lines are their
eigenspaces. The cover \(T\to B\) ordering them is the quotient
of the isomorphism torsor by \(\mu_n\). Hence \(C\) is the
twist of \(\mu_n\) by inversion along \(T\). The equation
\(xy=1\) also descends since \(G\) preserves the product.
Over \(T\) the translation bundle is a sum \(D\oplus D^{-1}\)
of lines paired by this product. The reciprocal action on \(x,y\)
is the one at the top of the canceled sheet of cote~70
\citep[scan~104]{GrothCote70}. The last displayed action uses
\(x\) twice. We follow the earlier line
\citep[K70-07, scan~104]{IVK70Reading}.

A compatible cyclic graph on \(S\) amounts to a pair of inverse generators
of \(C\). Equivalently, give a double cover \(\Omega\to B\) and
a generator \(v\) of \(C_\Omega\) such that the deck involution
takes \(v\) to \(v^{-1}\), up to isomorphism of these data.
Indeed such a pair embeds \(\Omega\) in \(C\) because \(n>2\).
(The subscript on \(C\) here denotes base change.) Merely giving
a generator after base change would omit the deck condition.
For \(s\in S\) and \(\omega\in\Omega\) the edge through \(s\)
is represented by
\[
 (s,\omega)\sim(v(\omega)s,-\omega).
\]
Its two endpoints give the flags. This realizes the exercise on
cote~78, scan~62, with incidence \(R\subset S\times A\) for
edge set \(A\), as dictated by the two projections
\citep[scans~61--62]{GrothCote78,IVK78Forms}.
Theorem~\ref{io:thm-contour-torsors} gives the inverse, including
the infinite case, and explains why a digon needs both edge objects.

\begin{proposition}[Trace and orientation]
\label{rf:prop-graph-trace}
For \emph{each} fixed cyclic system with \(n\) invertible,
the scheme of compatible cyclic graphs is canonically
\[
                  \Spec_B\bigl(\mathcal O_B[c]/(\Psi_n(c))\bigr).
\]
For the graph with trace \(c\), the two orientations form the
cover \(T\wedge R_c\), where \(\wedge\) is the product of double
covers modulo simultaneous exchange of sheets.
\end{proposition}

\begin{proof}
Over a splitting cover the two choices of generator give the
two roots of \(X^2-cX+1\), with \(c\) the trace on the plane.
Conversely a root of \(\Psi_n\) gives those two primitive roots
by the cartesian square of Proposition~\ref{rf:prop-inversion-fiber}.
This works over rings, since \(\mu_n\) is finite \'etale and
the primitive roots form a union of components after splitting.
Interchanging the coordinate lines inverts the root, leaving the
trace unchanged. Thus pairs descend exactly as traces.

More explicitly, on \(T\times_B\Omega\) the first coordinate
character evaluated at the selected generator is a primitive
root \(z\). Either exchange alone sends \(z\) to \(z^{-1}\).
Hence \(z\) defines an isomorphism
\[
                  T\wedge\Omega \ \xrightarrow{\ \sim\ }\ R_c
\]
since it separates the two geometric sheets. Contract again
with \(T\), using the canonical diagonal section of \(T\wedge T\).
Conversely on \(T\times_B R_c\) take the unique generator with
first eigenvalue the tautological root. Simultaneous exchange
preserves the generator and either exchange alone inverts it.
This constructs the inverse with \(\Omega=T\wedge R_c\).
\end{proof}

This is the two-involution calculation suggested on scan~104
of cote~70. The letter for the polynomial there denotes a
polynomial in the trace, here \(\Psi_n\). The tautological root
comes with a coordinate. Its inverse also has trace \(c\), so
uniqueness without that choice would be too strong. No division
by two is needed. The canceled list also mentions a section of
a quotient. We have classified graphs on a given cyclic system,
without attributing a classification of orthogonal realizations
to that list \citep[claim~7156]{IVCote70Dossier}.

For instance over \(\mathbb R\) and \(n=3\) the compatible graph is
unique and \(R_{-1}\) is the complex double cover. For the split
hyperbola model \(T\) is trivial, so its orientations are conjugate.
For the Euclidean equilateral triangle the two eigendirections
are conjugate, \(T\simeq R_{-1}\), and both orientations are real.
Over \(\Q\) the trace polynomial at \(n=5\) has no rational root.
Twisting the pentagon cannot restore a graph.

The computations in \path{verify_cyclic_forms.py} check the area
identity, the marked and unmarked stabilizers in small fields, and
the distinction between the two squares over \(\Z/4\Z\).

\section{Integral descent and distinct geometric vertices}\label{rf:sec-ring-descent}
A pinned orbit defines the unpinned vertex system after its orbit sections form the required finite \'etale torsor; the existence question permits descent of both that torsor and its cyclic group. Grothendieck's question on cote~78, scans~47--49, explicitly allows nonsplit vertex systems, so the obstruction must also allow them.

\Needspace{5\baselineskip}
\begin{lemma}[The rotation character]\label{rf:lem-ring-rotation-character}
Let a regular cyclic vertex system of degree \(n\ge3\) be defined over a characteristic-zero field \(K\). Write \(b:G_K\to(\Z/n\Z)^\times\) for the Galois action on a geometric generator of its rotation group, and \(\chi_n\) for the cyclotomic character. Then
\[
 b=\varepsilon\chi_n
\]
for a character \(\varepsilon:G_K\to\{1,-1\}\). For \(K=\Q_p\), if the system extends over \(\Z_p\), the image of \(\chi_n\) on inertia is contained in \(\{1,-1\}\).
\end{lemma}
\begin{proof}\label{rf:lem-ring-rotation-character:proof}
The barycentre of the \(n\) geometric vertices is Galois invariant and fixed by every dihedral symmetry. Taking it as origin gives a faithful two-dimensional linear representation of the rotation group. Choose a generator \(c\) over \(\overline K\) and a primitive \(n\)th root \(\zeta\). A reflection conjugates \(c\) to \(c^{-1}\), so its two eigencharacters are invariant as a multiset under inversion. They cannot both be self-inverse, since that would give order at most two. They are therefore \(\zeta^r,\zeta^{-r}\), where \((r,n)=1\) by faithfulness.

For \(\tau\in G_K\), transport of the representation gives
\[
 \{\zeta^{rb(\tau)},\zeta^{-rb(\tau)}\}
 =\{\zeta^{r\chi_n(\tau)},\zeta^{-r\chi_n(\tau)}\}.
\]
Thus \(b(\tau)\chi_n(\tau)^{-1}\in\{1,-1\}\). Since \(n>2\), this sign is unique, and the quotient of the two characters is the character \(\varepsilon\). There is no assumption that \(b\) itself takes only two values.

A finite \'etale group scheme over the henselian ring \(\Z_p\) becomes constant after an unramified extension: this follows from the henselian equivalence for finite \'etale algebras \citep[Tag~04GK]{Stacks}. Hence \(b\) is trivial on inertia, giving the last assertion.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}\label{rf:lem-ring-wild-descent}
If a regular cyclic vertex system of degree \(n\) exists over \(\Z_p\) and \(p\mid n\), then \((p,n)\) is one of \((2,4),(3,3),(3,6)\).
\end{lemma}
\begin{proof}\label{rf:lem-ring-wild-descent:proof}
Write \(n=p^a m\) with \(a\ge1\) and \((m,p)=1\). Inertia acts trivially on the \(m\)th roots of unity and has full image \((\Z/p^a\Z)^\times\) on the \(p\)-primary roots. For the latter assertion, \(\Phi_{p^a}(1+T)\) is monic, is congruent to \(T^{p^{a-1}(p-1)}\) modulo \(p\), and has constant term \(p\). The Eisenstein polynomial therefore gives a totally
ramified extension of degree \(\varphi(p^a)\). Indeed the
normalized valuation of a root is \(1/\varphi(p^a)\), forcing
the ramification index to be the entire degree
\citep[Proposition~7.55, p.~129]{rfMilneANT}.

By Lemma~\ref{rf:lem-ring-rotation-character}, this inertia image must be contained in the two global signs modulo \(n\). For odd \(p\), its order forces \(p=3,a=1\). The element that is \(-1\) modulo three and \(1\) modulo \(m\) is a global sign only if \(m\mid2\). This gives \(n=3,6\). For \(p=2\), the cases \(a\ge3\) are impossible. If \(a=2\), the same argument forces \(m=1\), giving \(n=4\).

It remains to exclude \(p=2,a=1\), so \(n=2m\) with odd \(m\ge3\). After a finite unramified extension the finite \'etale rotation group and its vertex torsor split, and a chosen generator is an affine matrix over the resulting discrete valuation ring. On the generic fiber its homogenized eigenvalues are
\[
 1,\quad \zeta_{2m}^r,\quad\zeta_{2m}^{-r},\qquad(r,2m)=1.
\]
After reduction in characteristic two, the last two are distinct primitive \(m\)th roots, neither equal to one. The reduced characteristic polynomial is consequently a squarefree divisor of \(T^m-1\). Cayley--Hamilton makes the \(m\)th power of the reduced affine transformation the identity. But it must cyclically permute \(2m\) distinct geometric vertices, a contradiction. This excludes every remaining case.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{rf:prop-ring-small-etale-polygons}
Regular systems exist for \(n=3,4\) over \(\Z\) and for \(n=6\) over \(\Z[1/2]\). They may be taken to be the following unions of sections, with rotation \(u\) and reflection \(j\):
\[
\begin{array}{c|l}
 n&S\\\hline
 3&\{(0,0),(1,0),(0,1)\}\\
 4&\{(0,0),(1,0),(1,1),(0,1)\}\\
 6&\{(1,0),(0,1),(-1,1),(-1,0),(0,-1),(1,-1)\}
\end{array}
\]
\[
\begin{array}{c|l|l}
 n&u(x,y)&j(x,y)\\\hline
 3&(1-x-y,x)&(y,x)\\
 4&(1-y,x)&(y,x)\\
 6&(-y,x+y)&(x+y,-y).
\end{array}
\]
The square remains a four-cycle in characteristic two, and the hexagon remains a six-cycle in characteristic three.
\end{proposition}
\begin{proof}\label{rf:prop-ring-small-etale-polygons:proof}
Substitution gives \(u^n=j^2=1\) and \(juj=u^{-1}\) in each row. Each listed set is one free orbit of the rotation. Three consecutive vertices have successive difference determinant \(1\) or \(-1\), so they form an affine frame in every fiber. Every dihedral permutation extends as a word in \(u,j\), and its affine extension is unique because it is determined on that frame.

For the triangle and square, each difference between distinct listed sections has a coordinate \(1\) or \(-1\), so the sections remain disjoint after every base change. For the hexagon this holds except for opposite pairs, whose difference coordinates generate \((2)\); those are also disjoint over \(\Z[1/2]\). Their unions are therefore finite \'etale of the stated degrees. The same distinctness and the displayed cyclic action prove the two assertions at characteristics dividing \(n\).
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}\label{rf:prop-ring-finite-flat-polygons}
For every \(n\ge3\) the finite flat group scheme \(\mu_n\) has a simply transitive vertex system of length \(n\) in the affine plane over \(\Z\):
\[
 S=\Spec\Z[t]/(t^n-1)\longrightarrow\mathbb A^2_{\Z},\qquad t\longmapsto(t,t^{-1}).
\]
Its rotation action and inversion extend affinely, and it spans the plane universally. Over every base where \(n\) is invertible, this is a regular cyclic vertex system in the sense of Definition~\ref{rf:def-ring-etale-polygon}. In characteristic \(p\) at \(n=p\), it has only one geometric point. The tame construction is already explicit in Grothendieck's cote~78, scan~48 \citep{GrothCote78}.
\end{proposition}
\begin{proof}\label{rf:prop-ring-finite-flat-polygons:proof}
The immersion has equations \(xy=1\), \(x^n=1\), and its algebra is free of rank \(n\). The transformations \((x,y)\mapsto(ax,a^{-1}y)\) for \(a\in\mu_n\) give its simply transitive rotation action; coordinate interchange realizes inversion. The functions \(1,t,t^{-1}\) are universally linearly independent: multiply a proposed relation by \(t\) and use the basis \(1,t,\ldots,t^{n-1}\) of the quotient algebra, with \(n\ge3\). Thus the scheme spans its affine plane and the displayed affine extensions are unique. If \(n\) is invertible, the derivative \(nt^{n-1}\) is a unit on \(S\), so \(S=\mu_n\) is finite \'etale; all its geometric vertices are distinct, and the group-scheme action gives precisely the allowed cyclic descent. In characteristic \(p\) at \(n=p\), its equation is \((t-1)^p=0\), proving the last assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rf:thm-ring-integral-descent}]\label{rf:thm-ring-integral-descent:proof}
For \(\Z_p\), Lemma~\ref{rf:lem-ring-wild-descent} proves the necessary restriction when \(p\) divides \(n\). If \(p\nmid n\), Proposition~\ref{rf:prop-ring-finite-flat-polygons} gives a finite \'etale system. Proposition~\ref{rf:prop-ring-small-etale-polygons} gives all three exceptional pairs. This proves part~\textup{(a)} without requiring either the vertex scheme or the rotation group to split.

For \(\Z[1/M]\), base change to \(\Z_p\) is available for every prime \(p\nmid M\). If such a prime divides \(n\), part~\textup{(a)} forces \(n=3,4,6\). The case \(n=6\) also forces two to divide \(M\), because a six-vertex system cannot extend to \(\Z_2\). Apart from these cases, every prime divisor of \(n\) must divide \(M\). Conversely, the explicit triangle and square exist over \(\Z\), the hexagon exists whenever two is inverted, and the \(\mu_n\) construction is finite \'etale whenever \(n\) is a unit. This proves part~\textup{(b)} and its stated special cases. Over \(\Q\), \(n\) is always invertible, so every degree occurs. Proposition~\ref{rf:prop-ring-finite-flat-polygons} proves part~\textup{(c)}.
\end{proof}

\Needspace{5\baselineskip}
\begin{remark}[Forgetting a chosen cyclic graph]\label{rf:rem-ring-cycle-descent}
On a cyclic torsor with generator \(g\), join each \(s\) to \(gs\). Replacement of \(g\) by \(g^a\), for \(a\in(\Z/n\Z)^\times\), preserves this graph exactly when \(a=1\) or \(-1\): inspect the two neighbors \(g,g^{-1}\) of the identity vertex. Thus the stabilizer of a graph among the generator
relabelings consists of the two signs.
Proposition~\ref{rf:prop-graph-trace} describes the graph
scheme where \(n\) is invertible. Its Galois descent requires \(b\) in Lemma~\ref{rf:lem-ring-rotation-character} to take values in this subgroup. That lemma then forces the image of \(\chi_n\) into \(\{1,-1\}\).

Over \(\Q\), the image of \(\chi_n\) is \((\Z/n\Z)^\times\). The inequality \(\varphi(n)\le2\) gives precisely \(n=3,4,6\): every odd prime divisor has \(p-1\le2\), so it is \(3\), of exponent at most one; the exponent of two is at most two; and \(12\) is excluded since it has four units. The displayed triangle, square and hexagon supply those three degrees. For \(n=5\), the object \(t\mapsto(t,t^{-1})\) for \(\mu_5\) exists over \(\Q\), but its cyclotomic action includes exponent two and preserves no graph selected by a generator up to inversion. This computes a concrete obstruction in the graph-forgetting problem. Grothendieck's construction in cote~78, scan~48, allows that full cyclotomic action and therefore gives the cyclic vertex system of the definition.
\end{remark}

\section{Grothendieck's B\'ezout coefficient and the closure theorem over rings}
\label{rf:sec-bezout-source-repair}

The same product coordinates occur in Grothendieck's proof
of the closure theorem on cote~78, scan~113, archive sheet~112
\citep{GrothCote78}, and in the proof by Cassini's identity in
\citep[\S42, Theorem~42.1, pp.~209--210]{Hua2026}.
There are two points to check when passing from one to the
other. Which coefficient gives a B\'ezout identity? What becomes
of the translation column at a negative index?
The answers will also explain why the collision ideals in
Theorem~\ref{rf:thm-incidence-ideals} require no choice of signs.

Work in \(A=\mathbb Z[U]\), and use
\[
 S_{-1}=0,\qquad S_0=1,\qquad S_{j+1}=US_j-S_{j-1}\quad(j\geq0).
\]
The manuscript's positive-index polynomials and its extension are
\[
\begin{gathered}
 F_{2m}=S_{m-1}\ (m\geq1),\qquad
 F_{2m+1}=S_m+S_{m-1}\ (m\geq0),\\
 F_0=0,\qquad F_{-n}=F_n\quad(n\geq1).
\end{gathered}
\]
In particular \(F_1=F_2=1\), \(F_3=U+1\), and \(F_4=U\).
To express the convention of \citep[p.~209]{Hua2026}, extend the recurrence for \(S_j\)
backwards to every \(j\in\mathbb Z\), and put
\[
 H_{2m}=S_{m-1},\qquad H_{2m+1}=S_m+S_{m-1}
 \quad(m\in\mathbb Z).
\]
Write \(\varepsilon_n=-1\) for \(n<0\), and
\(\varepsilon_n=1\) for \(n\geq0\).

\Needspace{5\baselineskip}
\begin{proposition}[Grothendieck's integral B\'ezout relation and the two sign conventions]
\label{rf:prop-bezout-conventions}
For every \(n\in\mathbb Z\), the corrected coefficients
\[
 A_n=F_{n-2}-UF_n,\qquad B_n=F_n
\]
satisfy
\[
 A_nF_{n-1}+B_nF_{n+1}=1.
\]
Thus the column \(v_n=(F_{n-1},F_{n+1})^{\mathsf T}\) defines a
split injection \(A\to A^2\), with inverse on its image given
by the row \(r_n=(A_n,B_n)\), and \((F_{n-1},F_{n+1})=A\).

The map on polynomial sequences
\((a_n)_n\mapsto(\varepsilon_na_n)_n\) is an involutory
\(A\)-linear map carrying \(F_n\) to \(H_n\).  It satisfies
\[
 H_nH_{n+1}=F_nF_{n+1},\qquad (H_n)=(F_n)
 \quad(n\in\mathbb Z).
\]
The maps between \(A/(F_n)\) and \(A/(H_n)\) fixing every integer
and the class of \(U\) are inverse ring isomorphisms.
For \(D_n=\operatorname{diag}(\varepsilon_{n-1},\varepsilon_{n+1})\),
the corresponding column and row maps are
\[
 v_n\longmapsto D_nv_n,\qquad r_n\longmapsto r_nD_n;
\]
both are their own inverse and preserve the scalar product \(1\).
All these identities and maps remain valid under every
homomorphism \(A\to R\) to a commutative ring.
\end{proposition}

\sourcecredit{Grothendieck states and proves the product recurrence on
cote~78, scan~110, archive sheet~109.  Theorem~42.1(1) of the compilation, printed page~209, states the corrected B\'ezout
identity and proves it by Cassini's identity.  The following proof
carries out that argument and the exact conversion to the
manuscript's displayed negative-index convention
\citep[scans~110, 113--114]{GrothCote78}
\citep[Section~42, Theorem~42.1, pp.~209--210]{Hua2026}.}

\begin{proof}\label{rf:prop-bezout-conventions:proof}
Backward recurrence gives \(S_{-2}=-1\) and
\(S_{-m-2}=-S_m\).  For the induction step,
\[
 S_{-m-3}=US_{-m-2}-S_{-m-1}
 =-US_m+S_{m-1}=-S_{m+1}.
\]
Together with \(S_{-1}=0\), this proves the formula for
\(m\geq-1\).  The two parity definitions therefore give
\(H_{-n}=-H_n\), while \(H_n=F_n\) for \(n\geq0\).
Consequently \(H_n=\varepsilon_nF_n\), with the displayed inverse.

For every integer \(j\), put
\[
 Q_j=S_j^2-US_jS_{j-1}+S_{j-1}^2.
\]
The Cassini calculation in that proof is
\[
\begin{aligned}
 Q_{j+1}
 &=S_{j+1}(S_{j+1}-US_j)+S_j^2\\
 &=-S_{j+1}S_{j-1}+S_j^2\\
 &=S_j^2-US_jS_{j-1}+S_{j-1}^2=Q_j.
\end{aligned}
\]
Since \(Q_0=1\), this proves \(Q_j=1\) in both directions for every
integer \(j\).  For \(n=2m\), set \(a=S_{m-1}\), \(b=S_{m-2}\);
then the three-product expression for \(H\) is
\[
 a(Ua-b+a)-U(a+b)a+b(a+b)
 =a^2-Uab+b^2=Q_{m-1}=1.
\]
For \(n=2m+1\), set \(a=S_m\), \(b=S_{m-1}\); it is
\[
 (a+b)a-Ub(a+b)+\bigl(b+Ub-a\bigr)b
 =a^2-Uab+b^2=Q_m=1.
\]
Thus
\[
 H_nH_{n+1}-UH_{n-1}H_n+H_{n-2}H_{n-1}=1
\]
for all integers \(n\).

For adjacent indices, the two signs multiply to \(1\) when both
indices are positive or both are negative.  At the crossing indices
one factor is \(F_0=0\).  Hence every adjacent product of \(H\)'s is
the corresponding product of \(F\)'s.  Substituting these products
in the last equality and collecting the coefficient of \(F_{n-1}\)
gives \(A_nF_{n-1}+B_nF_{n+1}=1\).
The column map sends \(a\) to \(av_n\), and the row sends that vector
back to \(a\).  Conversely the column after the row fixes every
vector \(av_n\).  This proves both inverse composites on the exact
image and the two-generator unit ideal.

Multiplication by \(\varepsilon_n\) is its own inverse, so it
expresses each of \(F_n,H_n\) as a unit multiple of the other.
This proves equality of their principal ideals.  The identity on
\(A\) therefore induces the two stated quotient maps, whose
composites fix the generator and all coefficients.  The relations
\(D_n^2=I\) and
\((r_nD_n)(D_nv_n)=r_nv_n=1\) prove the column and row assertions.
Evaluation of these integral polynomial identities under \(U\mapsto
\alpha\in R\) preserves every displayed composite.
\end{proof}

\paragraph{The relation to the specific printed B\'ezout rows.}
In our notation the coefficients of \citep[Theorem~42.1(1), p.~209]{Hua2026} form the row \(\widehat r_n=(H_{n-2}-UH_n,H_n)\).  Its relation to the row
in Proposition~\ref{rf:prop-bezout-conventions} is exactly
\[
 \widehat r_nD_n-r_n=
 \begin{cases}
 (-2,0),&n=1,\\
 (0,-2),&n=-1,\\
 (0,0),&n\notin\{-1,1\}.
 \end{cases}
\]
Substitution of the signs proves the last case whenever all
nonzero indices have the same sign; at \(n=0\), the zero polynomial
and \(F_{-1}=F_1=1\) give the same conclusion directly.
At \(n=1\), the two first coefficients are \(-1-U\) and \(1-U\);
at \(n=-1\), the two second coefficients are \(-1\) and \(1\).
The corresponding entries of \(v_n\) are zero.  Thus the two
displayed row differences annihilate their column, which proves
the comparison of both printed choices.

\paragraph{Connection with the existing period scheme.}
In Lemma~\ref{rf:lem-period-closure}, the translation column is
\((A_d,B_d)^{\mathsf T}\) in that lemma's notation.  In the notation
of the present section it is
\[
 (F_dF_{d+1},F_dF_{d-1})^{\mathsf T}.
\]
The equality follows either from the product formulas already in
that proof, or from the recurrence
\(X_{d+1}=1+UX_d-X_{d-1}\) with \(X_0=X_{-1}=0\).
The inverse coordinate comparison simply reads those two entries.
Proposition~\ref{rf:prop-bezout-conventions} gives the same column
with \(H\)'s in place of \(F\)'s, and the same principal ideal.
Consequently the quotient-ring maps already displayed identify
the entire closed period scheme.  The faithful-period open subset
of Theorem~\ref{rf:thm-period-rings} uses positive-index factors,
which are equal in the two conventions; its coordinate-ring maps
also fix each inverted factor and are inverse.  These maps preserve
the full scheme structure over every commutative base.

\subsection{The coefficient, the closure equation and the two sign conventions}
\label{rf:sec-bezout-source-findings}

\begin{correction}[The B\'ezout coefficient on scan~114]
\label{rf:sf-bezout-coefficient}
The original page, archive sheet~113, writes
\[
 \widetilde A_n=F_{n-2}-UF_{n-1},\qquad B_n=F_n.
\]
The coefficient letters carry overwriting; the algebraic discrepancy
concerns the displayed reading, and the intended revision remains
unassigned.  Its exact discrepancy from the corrected pair is
\[
 \widetilde A_nF_{n-1}+B_nF_{n+1}
 =1+UF_{n-1}(F_n-F_{n-1}).
\]
At \(n=3\) the right side is \(1+U^2\).  Replacing the last
subscript in \(\widetilde A_n\) by \(n\) gives the unit identity of
Proposition~\ref{rf:prop-bezout-conventions} at every integer index.
The manuscript's own product recurrence supplies the coefficient
\citep[scans~110, 114]{GrothCote78}. For example at \(n=3\)
the row \((1-U(U+1),U+1)\) pairs with \((1,U)\) to give one.
The ideal \((F_n,F_{n+2})\) on scan~110 follows by shifting
the B\'ezout identity. Reading a possible stroke there as a
derivative would give a different claim. At \(n=4\), \(F_4=U\)
and \(F_6'=2U\) generate only \((U)\).
Counterexample~42.2 evaluates the same expression at \(n=4\). The left side is \(1-U-U^2\), so its difference from \(1\) is \(-U-U^2\)
\citep[p.~210]{Hua2026}.
\end{correction}

\begin{correction}[The terminal equality on scan~113]
\label{rf:sf-bezout-terminal}
The final line, archive sheet~112, writes \(F_n(\alpha)=1\).
The preceding products \(F_n(\alpha)F_{n-1}(\alpha)\) and
\(F_n(\alpha)F_{n+1}(\alpha)\) vanish.  Multiplication of the corrected
B\'ezout equality by \(F_n(\alpha)\) therefore gives
\(F_n(\alpha)=0\), the conclusion used in the theorem stated on
that page.  For \(\alpha=-1,n=3\) over \(\mathbb Q\), the rotation
cycles \((0,0),(1,0),(0,1)\) and \(F_3(-1)=0\).
The corrected implication and the full closure theorem remain
proved \citep[scan~113]{GrothCote78}
\citep[Section~42, pp.~208--210]{Hua2026}.
\end{correction}

\begin{correction}[The Laurent multiplier on scan~111]
\label{rf:sf-bezout-laurent}
The inverted mathematical note on archive sheet~110 writes
\[
 1+T^2+T^4=(T^{-2}+T^2)+1=U^2-1.
\]
Multiplication by \(T^{-2}\) in \(\mathbb Z[T,T^{-1}]\) has inverse
multiplication by \(T^2\), and gives the exact repair
\[
 T^{-2}(1+T^2+T^4)
 =T^{-2}+1+T^2=(T+T^{-1})^2-1.
\]
At \(T=2\), the unmultiplied term is \(21\), whereas the middle
term is \(21/4\).  The neighboring general formula and the
formula on scan~110 already contain the correct
multiplier.  The repaired calculation agrees with \(F_6=U^2-1\)
\citep[scans~110--111]{GrothCote78}.
\end{correction}

\paragraph{The convention for negative indices in the compilation.}
\label{rf:sf-bezout-hua-sign:argument}
The statement preceding Theorem~42.1 identifies the displayed polynomials with those on the manuscript
page, while using \(H_{-n}=-H_n\) \citep[p.~209]{Hua2026}.
The original NB margin instead writes \(F_{-n}=F_n\)
\citep[scan~110]{GrothCote78}.
At the negative first index their values over \(\mathbb Z\) are
\(H_{-1}=-1\) and \(F_{-1}=1\), so \(F_{-1}-H_{-1}=2\).
The conversion between the two normalizations is
\(H_n=\varepsilon_nF_n\), proved together with its inverse in
Proposition~\ref{rf:prop-bezout-conventions}.
The adjacent products, both B\'ezout choices and the period ideals
are related by the displayed maps.  Theorem~42.1 and its proof remain valid with the convention used there.

% Author: GPT-6 Astra (OpenAI), ChatGPT Pro mode.
%
\section{Trace polynomials under a change of step}
\label{rf:sec-trace-corrections}

Following a polygon by steps of length \(r\) raises its eigenvalue
\(X\) to \(X^r\). Which traces can give a specified order after
the change of step? Over \(\mathbb C\), an eigenvalue of order
\(d\) works for order \(q\) exactly when \(d/\gcd(d,r)=q\).
To turn this test into a polynomial identity over \(\Z\) we must
count multiplicities. At \(X=1,-1\) the trace map identifies its
two inverse branches. This explains both the half-exponents in
Grothendieck's reduction formulas and the squares in the
composition formula.

We use the factorization of \citet[Propositions~2.2--2.3,
p.~361, and Theorem~3.5, p.~364]{rfGrubb2014}.
His \(V_r\) is the polynomial \(L_r\) below and his
\(\psi_q\) is our \(\Psi_q\), including \(q=1,2\).
In \eqref{rf:eq-grubb-all} one exponent accounts for all three
formulas. It also specifies the endpoint in the composition
quotients of Tangsupphathawat and Laohakosol
\citep[Theorem~5~II, p.~5]{TangsupphathawatLaohakosol2016}
and Tangsupphathawat, Komatsu and Laohakosol
\citep[Lemma~5, p.~4]{Tangsupphathawat2018}.
The argument by ordinary cyclotomic factorization follows
these authors. We spell out the two applications in the
latter paper in \S\ref{rf:sec-trace-source-repairs}.

\sourcecredit{Grothendieck, cote~78, scans~115--125
\citep{GrothCote78}, gives the prime-part calculation and the
tables of small orders. Scan~125 already gives the half-exponent
for the trace at a repeated root. For the trace identity and its
attribution to Lehmer see \citet[equation~(1), p.~2]{Tangsupphathawat2018}.}

\subsection{The coordinates and their inverse maps}

Retain the monic polynomial \(\Psi_n(U)\) of
Lemma~\ref{rf:lem-period-trace} for \(n\geq3\), and put
\[
\begin{gathered}
 \Psi_1(U)=U-2,\qquad \Psi_2(U)=U+2,\\
 \epsilon_n=
 \begin{cases}2,&n=1,2,\\1,&n\geq3,\end{cases}
 \qquad d_n=\frac{\epsilon_n\varphi(n)}2.
\end{gathered}
\]
Here \(\varphi(1)=\varphi(2)=1\), so \(d_n=\deg\Psi_n\) for every
\(n\geq1\). The endpoint-inclusive Laurent identity is
\begin{equation}\label{rf:eq-trace-endpoint-laurent}
 \Psi_n(X+X^{-1})=X^{-d_n}\Phi_n(X)^{\epsilon_n}.
\end{equation}
For \(n\geq3\) this is the defining identity already proved. At the two
endpoints it is the direct calculation
\[
 X+X^{-1}-2=X^{-1}(X-1)^2,\qquad
 X+X^{-1}+2=X^{-1}(X+1)^2.
\]

For a commutative ring \(R\), the coefficient-fixing map
\[
 J_R:R[U]\longrightarrow R[X,X^{-1}],\qquad U\longmapsto X+X^{-1}
\]
is injective: the leading coefficient of a nonzero degree-\(s\)
polynomial is the coefficient of \(X^s\) in its image. Define
\[
 L_0=2,\quad L_1=U,\quad L_{s+1}=UL_s-L_{s-1}\quad(s\geq1).
\]
Then \(J_R(L_s)=X^s+X^{-s}\). Every Laurent polynomial fixed by
\(X\mapsto X^{-1}\) is uniquely
\(a_0+\sum_{s\geq1}a_s(X^s+X^{-s})\), with finitely many nonzero
coefficients. Its inverse image is
\[
 I_R\left(a_0+\sum_{s\geq1}a_s(X^s+X^{-s})\right)
       =a_0+\sum_{s\geq1}a_sL_s(U).
\]
Thus \(I_RJ_R\) and \(J_RI_R\) are the respective identities.
Multiplicativity of \(I_R\) follows by applying the injective ring map
\(J_R\). Coefficient homomorphisms commute with these two maps.
The formula uses no division by two, including in characteristic two.

On scan~123 the manuscript calls its trace minimal polynomial
\(F_n(T)\). The maps \(\mathbb Z[T]\to\mathbb Z[U]\), \(T\mapsto U\),
and \(\mathbb Z[U]\to\mathbb Z[T]\), \(U\mapsto T\), fix integers and
are inverse. For \(n\geq3\) they carry \(F_n\) to \(\Psi_n\) and back:
the manuscript's defining Laurent identity and injectivity of \(J_{\mathbb Z}\)
give coefficientwise equality. Its endpoint definitions give the same
conclusion for \(n=1,2\). The period polynomials denoted \(F_n(U)\)
earlier in this chapter are connected by the proved product
\[
 F_n(U)=\prod_{\substack{d\mid n\\d\geq3}}\Psi_d(U)
 \qquad(n\geq1).
\]
Proposition~\ref{rf:prop-period-factorization} proves this for \(n\geq3\);
the empty products at \(n=1,2\) equal the defined period values \(1\).

The same manuscript page uses a sequence with constant member \(1\).
Write that sequence \(B_s\) in this paragraph, preserving its defining
conditions \(B_0=1\) and
\(J_{\mathbb Z}(B_s)=X^s+X^{-s}\) for \(s\geq1\).
Put \(\delta_{s0}=1\) for \(s=0\) and \(\delta_{s0}=0\) for
\(s\geq1\). Then
\[
 L_s=B_s+\delta_{s0},\qquad B_s=L_s-\delta_{s0};
\]
these affine maps on sequences are inverse over every coefficient ring.
In terms of the chapter's recurrence polynomials \(S_j\),
\[
 B_0=S_0,\quad B_1=S_1,\quad
 B_s=S_s-S_{s-2}\ (s\geq2),\qquad
 S_s=\sum_{j=0}^{\lfloor s/2\rfloor}B_{s-2j}.
\]
The last two transformations are inverse by telescoping.
In the notation \(B_s\) the binomial recurrence on scan~123 is
\begin{equation}\label{rf:eq-power-sums}
 U^n=\sum_{i=0}^{\lfloor n/2\rfloor}\binom ni B_{n-2i}(U).
\end{equation}
Indeed, pair opposite powers in \((X+X^{-1})^n\).
For even \(n\) the constant term occurs once, which is why the
last summand uses \(B_0=1\). Their
identification with the manuscript follows by substituting
\(S_s(X+X^{-1})=X^s+X^{s-2}+\cdots+X^{-s}\).
In particular the source's constant \(B_0=1\) is retained explicitly
when its positive-index sequence is compared with \(L_s\).

For the coefficient expressions used in the 2016 paper, the exact
identification is
\begin{align}
 S_s(U)&=\sum_{j=0}^{\lfloor s/2\rfloor}
           (-1)^j\binom{s-j}{j}U^{s-2j} &&(s\geq0),
              \label{rf:eq-second-kind-coefficients}\\
 L_s(U)&=\sum_{j=0}^{\lfloor s/2\rfloor}(-1)^j
       \left(\binom{s-j}{j}+\binom{s-j-1}{j-1}\right)U^{s-2j}
                         &&(s\geq1).
              \label{rf:eq-first-kind-coefficients}
\end{align}
Here \(\binom{a}{b}=0\) for \(b<0\) or \(b>a\), with
\(a\geq0\). To prove the first identity, let its right side be
\(R_s\). Its initial terms are \(R_0=1\) and \(R_1=U\).
For \(s\geq2\), the coefficient of \(U^{s-2j}\) in
\(UR_{s-1}-R_{s-2}\) is
\[
 (-1)^j\left(\binom{s-j-1}{j}+\binom{s-j-1}{j-1}\right)
     =(-1)^j\binom{s-j}{j}.
\]
Pascal's identity, including the zero terms at the ends, proves
the recurrence and hence \(R_s=S_s\). The second identity now
follows from \(L_s=S_s-S_{s-2}\) for \(s\geq2\), by shifting
the second sum's index; its \(s=1\) instance is \(L_1=U\).
This is the formula stated in Lemma~4, p.~3, of
\cite{TangsupphathawatLaohakosol2016}. The source defines
\(X_s=x^s+x^{-s}\), \(X=x+x^{-1}\), so the coefficient-fixing
renaming \(X\mapsto U\), with inverse \(U\mapsto X\), carries
its polynomial expression to \(L_s(U)\); applying the Laurent
map proves the identification with its defining expression.

The cosine coordinate in G\"urta\c{s}, equation~(2.3), p.~668,
uses \(\prod_k 2(x-\cos(2\pi k/n))\)
\citep{Gurtas2016}. It is exactly the image of \(\Psi_n(U)\) under
\[
 K:\mathbb Z[U]\longrightarrow\mathbb Z[x],\qquad U\longmapsto2x.
\]
This map is injective since its coefficient of \(x^j\) is \(2^ja_j\)
on an input \(\sum_j a_jU^j\). Its image consists of the polynomials
whose coefficient of \(x^j\) is divisible by \(2^j\), and its inverse
on that image is
\[
 K^{-1}\left(\sum_j2^ja_jx^j\right)=\sum_j a_jU^j.
\]
The coefficient formulas prove both inverse identities. Extending
coefficients to \(\mathbb Q\) gives the full inverse substitution
\(x\mapsto U/2\). The polynomial \(\psi_n(2x)\) in the 2018 paper's Theorem~3
proof is exactly \(K(\Psi_n(U))\): its \(\psi_n\) equals
\(\Psi_n\) under the variable-renaming isomorphism. Thus a calculation at
\(U=1\) corresponds exactly to \(x=1/2\).

\paragraph{The first three degrees.}
\label{rf:par-small-degrees}
Here are the equations on cote~78, scans~121 and~123,
in the trace coordinate. For \(n\ge3\) the roots of
\(\Psi_n\) are the traces of the primitive \(n\)th roots.
They form one Galois orbit, by transitivity on primitive roots,
so the polynomial is irreducible over \(\Q\)
\citep[Theorem~2.1, p.~360]{rfGrubb2014}.
Applying \eqref{rf:eq-period-factorization} successively gives
\[
\begin{array}{c|c|l}
 \deg\Psi_n & n\text{ in order}&\Psi_n(U)\text{ in the same order}\\ \hline
 1&3,4,6& U+1,\quad U,\quad U-1\\
 2&5,10& U^2+U-1,\quad U^2-U-1\\
  &8,12& U^2-2,\quad U^2-3\\
 3&7,14& U^3+U^2-2U-1,\quad U^3-U^2-2U+1\\
  &9,18& U^3-3U+1,\quad U^3-3U-1 .
\end{array}
\]
To see that the list is exhaustive, each exact prime power
\(p^r\) in \(n\) must satisfy \(p^{r-1}(p-1)\le6\).
The possibilities are \(2,4,8\), then \(3,9\), then \(5,7\).
Their totients are respectively \(1,2,4\), then \(2,6\),
then \(4,6\). Among odd parts only \(1,3,5,7,9\) remain,
since \(2\cdot4>6\). Multiplying each by \(1,2,4,8\)
subject to the totient bound gives exactly the displayed
indices after omitting \(1,2\). Thus the \(8\) in the table
on scan~121 is the prime power \(2^3\). A tower of quadratic
extensions of \(\Q\) has degree a power of two, so no root in
either cubic row can lie in such a tower.

\subsection{Reduction and signed doubling}

\Needspace{5\baselineskip}
\begin{proposition}[Grothendieck's trace reduction, with exact multiplicities]
\label{rf:prop-trace-reduction-exact}
Let \(p\) be prime, \(r\geq0\), \(m\geq1\), \(p\nmid m\), and
\(n=p^rm\). Put \(h_0=1\) and \(h_r=p^{r-1}(p-1)\) for \(r\geq1\).
In \(\mathbb F_p[U]\),
\begin{equation}\label{rf:eq-trace-reduction-all}
 \overline{\Psi_n}
   =\overline{\Psi_m}^{\,h_r\epsilon_n/\epsilon_m}.
\end{equation}
The exponent is an integer and every root on the right has exactly
that multiplicity. For \(n\geq3\) the formula reads
\[
 \overline{\Psi_n}(U)=
 \begin{cases}
  \overline{\Psi_m}(U)^{h_r},&m\geq3,\\
  (U-2)^{h_r/2},&m=1,\\
  (U+2)^{h_r/2},&m=2.
 \end{cases}
\]
The last case has odd \(p\). For every odd \(m\geq1\),
\begin{equation}\label{rf:eq-trace-doubling-signs}
 \Phi_{2m}(X)=(-1)^{\varphi(m)}\Phi_m(-X),
 \qquad
 \Psi_{2m}(U)=(-1)^{d_m}\Psi_m(-U).
\end{equation}
\end{proposition}

\begin{proof}\label{rf:prop-trace-reduction-exact:proof}
For \(r\geq1\), the characteristic-zero root orders give
\[
 \Phi_m(X^{p^r})
   =\Phi_{mp^r}(X)\Phi_m(X^{p^{r-1}}).
\]
Indeed a root on the left has order \(mp^j\) for exactly one
\(0\leq j\leq r\): its order \(d\) satisfies
\(d/\gcd(d,p^r)=m\). Each root is simple in characteristic zero.
The factors with \(j<r\) comprise the second factor on the right.
Reduction, Frobenius and cancellation of a nonzero monic polynomial
in \(\mathbb F_p[X]\) give
\(\overline{\Phi_n}=\overline{\Phi_m}^{h_r}\), as in
Lemma~\ref{rf:lem-period-cyclotomic-reduction}. For \(r=0\) this is
the identity.

The equality \(\varphi(p^rm)=h_r\varphi(m)\) follows by counting units
under the Chinese remainder isomorphism. For \(r\geq1\), integers
\(u,v\) with \(p^ru+mv=1\) give the explicit inverse
\[
 ([b]_{p^r},[c]_m)\longmapsto[bmv+cp^ru]_{p^rm}
\]
to the residue map; it restricts to the units. Hence
\(d_n=h_r\epsilon_nd_m/\epsilon_m\).
Apply~\eqref{rf:eq-trace-endpoint-laurent} and the injective
\(J_{\mathbb F_p}\) to obtain~\eqref{rf:eq-trace-reduction-all}.
For \(m\geq3\) the exponent is \(h_r\). For \(n\geq3\) and \(m=1,2\)
it is \(h_r/2\), an integer: an odd \(p\) contributes the even factor
\(p-1\), and \(p=2,m=1\) then has \(r\geq2\).
The remaining indices \(n=1,2\) have exponent one; the case
\(n=2,p=2\) gives \(\overline{\Psi_2}=U=\overline{\Psi_1}\).

The polynomial \(X^m-1\) is separable modulo \(p\), since \(p\nmid m\).
Its distinct cyclotomic factors therefore have disjoint simple root
sets, and the roots of \(\overline{\Phi_m}\) have exact order \(m\).
For \(m\geq3\), two such roots have equal trace exactly when they
form one inverse pair, because
\[
 Y^2-(x+x^{-1})Y+1=(Y-x)(Y-x^{-1}).
\]
No primitive root of order \(m\geq3\) equals its inverse. Thus the
\(\varphi(m)/2\) trace roots of \(\overline{\Psi_m}\) are distinct.
At \(m=1,2\), the polynomial \(\overline{\Psi_m}\) has degree one.
This proves all the asserted exact multiplicities.

For odd \(m\), multiplication by \(-1\) maps primitive \(m\)th roots
bijectively to primitive \(2m\)th roots, with itself as inverse.
For \(m>1\), the square of the image has order \(m\), and its \(m\)th
power is \(-1\); the endpoint is \(1\mapsto-1\).
On inverse pairs this sends the trace to its negative, again with
inverse negation. The two factors in~\eqref{rf:eq-trace-doubling-signs}
make the resulting polynomials monic. This proves both formulas,
including \(m=1\).
\end{proof}

\sourcecredit{G\"urta\c{s}, Corollary~3.7 and its proof, p.~681,
already gives the signed formula for every odd \(m\), including
\(m=1\), in the coordinate transported by \(K\)
\citep{Gurtas2016}. The root-substitution proof for odd \(m\geq3\)
is Lemma~4 and its proof in \cite[p.~4]{Tangsupphathawat2018}.
The proposition combines this known signed identity with
Grothendieck's prime-part formulas, their exact multiplicities,
and the explicit inverse coordinate maps.}

\subsection{Composition and its two endpoint cases}

\paragraph{The orders above a fixed order.}
\label{rf:par-trace-orders}
For \(q,r\ge1\) Grubb's three factorizations cited above read
\begin{equation}\label{rf:eq-grubb-all}
 \Psi_q(L_r(U))=
 \prod_{\substack{b\mid r\\\gcd(b,q)=1}}
 \Psi_{qr/b}(U)^{\epsilon_q/\epsilon_{qr/b}} .
\end{equation}
For \(q>2\) all exponents are one. For \(q=1,2\), each
factor of index greater than two occurs twice. For example
\(L_6-2=\Psi_1\Psi_2\Psi_3^2\Psi_6^2\). The step interpretation
is a statement about eigenvalues. The affine order still has to
be read from Proposition~\ref{rf:prop-period-affine-orders},
and a new polygon requires a spanning frame.

Here is a proof in the coordinates of the manuscript.
The roots of \(\Phi_q(X^r)\) in characteristic zero are simple.
For a root of order \(d\), set \(b=r/\gcd(d,r)\).
Then \(d/\gcd(d,r)=q\) gives \(d=qr/b\) and \(\gcd(b,q)=1\).
Conversely these two conditions give
\(\gcd(d,r)=(r/b)\gcd(q,b)=r/b\).
Hence
\[
 \Phi_q(X^r)=
    \prod_{\substack{b\mid r\\\gcd(b,q)=1}}\Phi_{qr/b}(X).
\]
Raise this identity to \(\epsilon_q\) and multiply by
\(X^{-rd_q}\). Comparison of degrees in the ordinary factorization
gives \(rd_q=\sum_b d_{qr/b}\epsilon_q/\epsilon_{qr/b}\),
with the same divisors \(b\). Applying
\eqref{rf:eq-trace-endpoint-laurent} and injectivity of \(J_{\Z}\)
gives \eqref{rf:eq-grubb-all}. All exponents are integral since
\(qr/b\) is a multiple of \(q\). The identity therefore specializes
over every commutative ring, even when factors acquire common roots.

\Needspace{5\baselineskip}
\begin{proposition}[The cosine composition formula with both endpoints]
\label{rf:prop-trace-composition-endpoints}
For every prime \(p\), \(a\geq1\), \(q\geq1\) with \(p\nmid q\),
and \(n=p^aq\), the integer \(k=\epsilon_q/\epsilon_n\) is \(1\)
or \(2\), and
\begin{equation}\label{rf:eq-trace-composition-all}
 \Psi_q(L_{p^a}(U))
  =\Psi_q(L_{p^{a-1}}(U))\Psi_n(U)^k.
\end{equation}
The value of \(k\) is \(1\) for \(q\geq3\), \(2\) for \(q=2\),
\(1\) for \(q=1,p=2,a=1\), and \(2\) for \(q=1,p^a\geq3\).
\end{proposition}

\begin{proof}\label{rf:prop-trace-composition-endpoints:proof}
Put \(r=p^a\) in \eqref{rf:eq-grubb-all}. Since \(p\nmid q\),
the indices are \(q,qp,\ldots,qp^a\). The first \(a\) factors
with their exponents form the product for \(r=p^{a-1}\).
The last factor has exponent one for \(q\ge3\).
For \(q=2\), the prime is odd and the last index is at least six.
For \(q=1\), the last index is itself an endpoint only at
\(p^a=2\), when
\[
             L_2(U)-2=(U-2)(U+2)=\Psi_1(U)\Psi_2(U).
\]
This gives all four cases without dividing by any specialized value.
\end{proof}

\subsection{Applications to the cosine formulas}
\label{rf:sec-trace-source-repairs}

\paragraph{The quotient at index two.}
\label{rf:sf-trace-composition-endpoint:argument}
Theorem~5~II of Tangsupphathawat and Laohakosol
\citep[p.~5]{TangsupphathawatLaohakosol2016} considers an odd
prime \(p\) and an index \(m\ge2\) prime to \(p\).
Tangsupphathawat, Komatsu and Laohakosol allow any prime \(p\)
and use \(q>1\) for the coprime index
\citep[Lemma~5, p.~4]{Tangsupphathawat2018}.
In both proofs the conversion from \(\Phi_q\) to \(\psi_q\)
uses the half-degree identity. As equation~(1) of the latter
paper specifies, that identity applies for \(q>2\).
Throughout this range their quotient is exactly \(\Psi_{p^aq}\).

At \(q=2\) the same calculation with
\eqref{rf:eq-trace-endpoint-laurent} gives
\(\Psi_{2p^a}^2\). Both papers use \(\psi_2(x)=x+2\)
\citep[Theorem~5~III, p.~5]{TangsupphathawatLaohakosol2016}
\citep[Theorem~8~B, p.~10]{Tangsupphathawat2018}.
For instance \(p=3,a=1\) gives
\[
 \Psi_6(U)=U-1,\qquad
 \frac{\Psi_2(L_3(U))}{\Psi_2(L_1(U))}
  =\frac{U^3-3U+2}{U+2}=(U-1)^2 .
\]
At \(U=0\) the denominator is \(2\) and the quotient is \(1\),
whereas \(\Psi_6(0)=-1\). For all such \(p,a\) the minimal
polynomial is the monic square root of the quotient over \(\Z\),
as also follows by taking the last factor in Grubb's equation~(2.3)
\citep[p.~361]{rfGrubb2014} with the odd indices \(p^a,p^{a-1}\).
Part~I of the 2016 theorem uses the odd prime index \(p\) itself
and is unchanged. The application of Lemma~5 in Theorem~7
of the 2018 paper, pp.~8--9, takes \(p=2,a=1\) and odd \(q\ge3\).
Its identity and the ensuing coefficient comparison apply directly.

\paragraph{The indices in the coefficient calculation.}
\label{rf:sf-trace-coefficient-range:argument}
In the proof of Lemma~4 of the 2016 paper, p.~4, the initial
hypothesis is that \(2s+1\) is prime. Setting \(s=2t\) gives
equation~(4) for \(4t+1\) prime. To substitute \(t-1\) in
equation~(5) one needs a larger range. For example \(t=3\)
starts from the prime \(13\) and the preceding index gives \(9\).
Equations~\eqref{rf:eq-second-kind-coefficients}
and~\eqref{rf:eq-first-kind-coefficients} give the recurrence
argument at all indices. The 2018 paper itself gives the general
coefficient identity by the binomial summation in the proof of
Theorem~6, equations~(3)--(6), pp.~5--6
\citep{Tangsupphathawat2018}. Thus Lemma~4 and its applications
in Theorem~5 retain their full coefficient range.

\paragraph{Powers of two.}
\label{rf:sf-trace-power-two-2016:argument}
Tangsupphathawat, Komatsu and Laohakosol
\citep[Proposition~1, pp.~2--3]{Tangsupphathawat2018}
give the power-of-two formula
\begin{equation}\label{rf:eq-trace-power-two}
             \Psi_{2^a}=L_{2^{a-2}}\qquad(a\geq2).
\end{equation}
See also \citet[Corollary~2.7, p.~362]{rfGrubb2014}.
Indeed \(\Phi_{2^a}(X)=X^{2^{a-1}}+1\), so applying
\(J_{\mathbb Z}\) to both sides gives
\(X^{2^{a-2}}+X^{-2^{a-2}}\).
Since \(L_{2s}=L_s^2-2\), the expression \(L_{2^{a-1}}+2\)
of Theorem~5~IV in the 2016 paper, pp.~5--6, computes
\(\Psi_{2^a}^2\). At \(a=2\) this is \(U^2\) and the minimal
polynomial is \(U\). The authors explicitly make this correction
in the 2018 paper.

\paragraph{Evenness.}
\label{rf:sf-trace-evenness-proof:argument}
For \(4\mid n\), \(n>4\), the polynomial \(\Psi_n\) is even.
G\"urta\c{s} proves this by Ramanujan sums and Newton identities
\citep[Theorem~3.8, pp.~681--682]{Gurtas2016}.
In the composition proof of the same result
\citep[Theorem~3, pp.~4--5]{Tangsupphathawat2018}, write
\(n=2^aq\), \(a\ge2\), with \(q\) odd. If \(q\ge3\), both
\(L_{2^a}\) and \(L_{2^{a-1}}\) are even, since the recurrence
gives \(L_s(-U)=(-1)^sL_s(U)\).
Compare \eqref{rf:eq-trace-composition-all} at \(U\) and \(-U\)
and cancel the nonzero factor \(\Psi_q(L_{2^{a-1}})\) in
\(\Q[U]\). This is the argument of their equation~(2) with
the change of variable \(U=2x\).

The remaining case \(q=1\) lies outside Lemma~5.
For instance at \(n=8\) formula~\eqref{rf:eq-trace-composition-all}
reads
\[
            L_8-2=(L_4-2)(U^2-2)^2,\qquad \Psi_8=U^2-2 .
\]
At \(U=1\), or \(x=1/2\), the denominator \(L_4(1)-2=-3\)
is nonzero and the quotient is \(1\), whereas \(\Psi_8(1)=-1\).
Here one can instead apply the authors' Proposition~1 directly.
For \(n=2^a>4\), the index \(2^{a-2}\) in
\eqref{rf:eq-trace-power-two} is even. This proves their full
conclusion.

\subsection{Reading the manuscript formulas}
\label{rf:sec-trace-manuscript-repairs}

\paragraph{Three indices in the calculation.}
\label{rf:par-scan-index}
Write \(n=p^r m\), \(p\nmid m\). In the induction on scan~119
the left side after cancellation has index \(m\), denoted by
\(n'\) on the page. Indeed the preceding line reads
\[
 \overline\Phi_m^{\,\varphi(p^r)}(X^n-1)
   =(X^m-1)^{p^r}\overline\Phi_n .
\]
The two parenthesized factors, including the indicated power
on the right, agree in characteristic \(p\). This gives
\eqref{rf:eq-period-reduction}. The final line of the
transcription has \(n\) on both sides. At \(n=p=3\) this
would give degrees four and two.

In the product on scan~123 the index on the factor must vary
with the divisor, as in the earlier formula on scan~115.
In particular the prime-power calculation on scan~128 uses
\begin{equation}\label{rf:eq-root-product}
 X^n-1=\prod_{d\mid n}\Phi_d(X),\qquad
 \prod_{j=1}^r\Phi_{p^j}(X)=1+X+\cdots+X^{p^r-1}.
\end{equation}
The second product has value \(p^r\) \emph{at \(X=1\)}.
Comparing with \(r-1\) gives \(\Phi_{p^r}(1)=p\).
Thus the polynomial evaluated at \(1\) on scan~126 is the
one in the root variable. At \(p=5\), for example,
\(\Phi_5(1)=5\) whereas \(\Psi_5(1)=1\).
In the trace variable the corresponding evaluation is
\(\Psi_{p^r}(2)=p\) for \(p^r>2\), by
\eqref{rf:eq-period-trace}
\citep[cote~78, scans~115, 118--119, 123, 126--128]{GrothCote78}.

\paragraph{The prime-power exponent.}
\label{rf:sf-trace-prime-power-exponent}
The last display of cote~78 scan~124, archive sheet~123,
uses exponent \(\varphi(p^r)\) in the trace formula.
Scan~125 already writes \(\varphi(p^r)/2\) in its
endpoint discussion. This repair belongs to Grothendieck's own
next page. For \(p^r\geq3\),
\[
 \overline{\Psi_{p^r}}(U)=(U-2)^{\varphi(p^r)/2}.
\]
At \(p=3,r=1\), the alternative full exponent has degree two,
whereas \(\Psi_3=U+1\) has degree one. The local identity
\(J_{\mathbb F_p}(U-2)=X^{-1}(X-1)^2\) proves the precise
degree and multiplicity relation. The two-primary range includes
\(\Psi_4=U\), whose reduction modulo two has one simple root.
The crossed-out discussion on scan~125 is retained as
crossed-out material, without reviving an additional exclusion.

\paragraph{The two prime centers.}
\label{rf:sf-trace-prime-centers}
The last prime displays on scan~125 have
\((T-1)^{p'}\) and \((T+1)^{p'}\), with \(p'=(p-1)/2\).
For odd \(p\), in the stated trace coordinate they give
\[
 \overline{\Psi_p}(U)=(U-2)^{p'},\qquad
 \overline{\Psi_{2p}}(U)=(U+2)^{p'}.
\]
The manuscript's own values \(\Psi_3=U+1\) and \(\Psi_6=U-1\)
on scan~123 already distinguish these centers from \(1,-1\)
modulo three by their constant coefficients. The proof establishes the full
polynomials and their multiplicities.

\paragraph{The overwritten doubling formulas.}
\label{rf:sf-trace-overwritten-doubling}
At the top of scan~124, the initial polynomial letters
are overwritten. The first insertion visibly uses \(F_p(-T)\),
while the second line uses \(\Phi_p(-T)\) with the monic sign.
The intended order of revision is not asserted. In the definitions
on the preceding page, the exact formulas for odd \(p\) are
\[
 \Phi_{2p}(X)=\Phi_p(-X),\qquad
 \Psi_{2p}(U)=(-1)^{(p-1)/2}\Psi_p(-U).
\]
They are related through
\[
 \Phi_{2p}(X)=
 X^{(p-1)/2}(-1)^{(p-1)/2}
 \Psi_p(-X-X^{-1}).
\]
At \(p=3\), literal replacement of the ordinary polynomial
by the trace polynomial gives
\(\Phi_6(X)-\Psi_3(-X)=X^2\).
This tests the indexed mixed substitution; the overwritten source letters remain uncertain.

\paragraph{The coprimality reading.}
\label{rf:flag-trace-coprimality}
The condition beside \(n=n'p^r\) reads \((n,n')=1\), with an uncertain first glyph.
Algebraically \(\gcd(n,n')=n'\); the decomposition proved above
uses exactly \(\gcd(p,n')=1\).

\sourcecredit{ Grothendieck supplies the half-exponent on scan~125.
For the comparison of the two polynomial families and the
centers of the prime fibers see
\citet[scans~124--125, R78-08]{IVMarkedCorrections}
and \citet[S5--S10]{IVK78Trace}. For the signed doubling
identity see also \citet[Lemma~4]{Tangsupphathawat2018}.}
\section{From the polygon trace to the ring of integers}
\label{rf:sec-polygon-integers}

At order five, the two roots of \(U^2+U-1\) merge in
characteristic five. At order four there is just one trace
even in characteristic zero, yet the two roots above it merge
in characteristic two. Which map ramifies in each example?
Grothendieck follows both coordinates through the last five
sheets of cote~78 \citep[scans~126--130]{GrothCote78}.

For \(n\geq3\), write
\[
 A_n=\Z[T]/(\Phi_n)=\Z[\zeta_n],\qquad
 R_n=\Z[U]/(\Psi_n)=\Z[\alpha_n],\qquad
 \alpha_n=\zeta_n+\zeta_n^{-1}.
\]
Here \(\zeta_n\) is a primitive complex root. For the degrees see
Lemma~\ref{rf:lem-period-trace} and
\citet[Theorem~6.4(a), p.~99]{rfMilneANT}.
Thus \(R_n\) is the ring denoted by \(B_n\) on scan~129.
We reserve \(B_n\) for the open part in \eqref{rf:eq-period-rings}
where the affine rotation has exact order. In this section we
keep even the primes removed by that condition.
For the geometric meaning of the root above a trace see
\S\ref{rf:marked-direction}. The value at two, the quadratic
presentation, the possible extra coprimality condition and the
product of covers below are the four questions isolated by
\citet[Q1--Q4]{IVK78Trace}. Compare the arguments in
\citet[items~2363--2367, problems~1026--1029]{IVMarkedDossier}.

\subsection{Inversion before and after reduction}

\begin{proposition}\label{rf:prop-inversion-fiber}
The diagram
\[
 \begin{array}{ccc}
 \Spec A_n &\lhook\joinrel\longrightarrow&\mathbf G_m\\
 \big\downarrow&&\big\downarrow\rlap{\(\scriptstyle T\mapsto T+T^{-1}\)}\\
 \Spec R_n &\lhook\joinrel\longrightarrow&\mathbf A^1_{\Z}
 \end{array}
\]
is cartesian. Both vertical maps are finite free of degree two.
The left one is étale exactly over the open set where
\(\alpha_n^2-4\) is invertible. Inversion \(\sigma\) has fixed
ring \(R_n\) in \(A_n\).

Let \(D\) be any commutative ring, write \(A_{n,D}=A_n\otimes_\Z D\)
and similarly for \(R_{n,D}\), and put \(D[2]=\{a\in D:2a=0\}\).
With \(d=\varphi(n)/2\), the fixed elements over \(D\) are
\begin{equation}\label{rf:eq-fixed-trace}
 A_{n,D}^{\sigma}=
 \begin{cases}
 R_{n,D}\oplus D[2]\,\alpha_n^{d-1}\zeta_n & n=2^r,\ r\geq2,\\
 R_{n,D} & \text{otherwise}.
 \end{cases}
\end{equation}
The sum is a decomposition of \(D\)-modules.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{rf:proof-inversion-fiber}
In the notation of scan~129 the ambient ring for inversion must
be the Laurent ring, as at the top left of the manuscript diagram.
There is an isomorphism
\[
 \Z[U][T]/(T^2-UT+1)\ \simeq\ \Z[T,T^{-1}].
\]
Indeed \(T\) on the left has inverse \(U-T\), giving the inverse
substitution. This proves freeness on \(1,T\). Over \(\Psi_n=0\)
the relation \eqref{rf:eq-period-trace} identifies the new quotient
with \(A_n\), answering the question over the arrow on scan~128.
The derivative \(2T-U\) has square \(U^2-4\).
The two roots coalesce precisely when this square vanishes in
the residue field, including in characteristic two.

Write \(\alpha=\alpha_n,\ \zeta=\zeta_n\). In the indicated basis,
\[
 \sigma(f+g\zeta)=f+\alpha g-g\zeta,\qquad
 \sigma(f+g\zeta)=f+g\zeta
 \quad\Longleftrightarrow\quad 2g=\alpha g=0.
\]
Over \(\Z\) this forces \(g=0\). Over \(D\) the coefficients of
\(g\) in \(1,\alpha,\ldots,\alpha^{d-1}\) lie in \(D[2]\).
On these coefficients multiplication by \(\alpha\) is therefore
computed with \(\Psi_n\) reduced modulo two. If the odd part
\(m\) of \(n\) exceeds one, none of its primitive roots \(z\)
in characteristic two can satisfy \(z+z^{-1}=0\), for that would
give \(z^2=1\). This applies also to odd \(n\) by separability,
and to even \(n\) by \eqref{rf:eq-period-reduction}.
Thus the reduced polynomial has nonzero constant term and
multiplication by \(\alpha\) is invertible on these coefficients.
For \(n=2^r\) the reduction is \(U^d\) by
\eqref{rf:eq-trace-reduction-all}. Its kernel of multiplication
by \(U\) consists exactly of the multiples of \(U^{d-1}\).
\end{proof}

For the square \(R_{4,\F_2}=\F_2\), whereas
\(A_{4,\F_2}=\F_2[T]/((T+1)^2)\) is fixed pointwise.
For \(n=2^r\geq8\) any two elements of the extra summand
have product zero, since \(2d-2\geq d\) and their coefficients
are killed by two.

\paragraph{All roots at once.}\label{rf:par-borger}
There is a different factor of two for the full algebra
\(\Z[x]/(x^n-1)\).
Borger and de Smit \citep[Proposition~10.3(2), pp.~23--25]{rfBorger}
identify the image of the periodic locus of the Chebyshev line
in this algebra. The invariant lattice has basis \(1\), the sums
\(x^j+x^{-j}\) for \(0<j<n/2\), and also \(x^{n/2}\) when \(n\)
is even. In the image of \(\Z[x+x^{-1}]\) this last basis
element is replaced by \(2x^{n/2}\). Indeed every symmetric Laurent
polynomial is a sum of a constant and integral multiples of paired
powers, themselves polynomials in the trace by the recurrence.
The two terms of any pair reaching the half turn coincide there.
Thus for even \(n\) the index is two already over \(\Z\).
On the primitive factor the half turn is the scalar \(-1\).
Here the extra fixed elements in \eqref{rf:eq-fixed-trace} arise
only after a change of coefficients.

\subsection{Two parameters over the same prime}
\label{rf:sub-prime-parameter}

Let \(q=p^r>2\), \(e=\varphi(q)=2d\),
\(\pi=\zeta_q-1\), \(\delta=\alpha_q-2\). The prime-power
calculation for \(A_q\) is classical
\citep[Proposition~6.2, pp.~96--98]{rfMilneANT}.
We follow the norm argument of scans~126--128 on both levels.
\begin{equation}\label{rf:eq-two-norms}
\begin{aligned}
 N_{\mathbf Q(\zeta_q)/\mathbf Q}(\pi)&=p,&
 \pi^e&=p u,&A_q/(\pi)&=\F_p,\\
 N_{\mathbf Q(\alpha_q)/\mathbf Q}(\delta)&=(-1)^d p,&
 \delta^d&=p v,&R_q/(\delta)&=\F_p .
\end{aligned}
\end{equation}
Here \(u,v\) are units of the respective rings. Indeed
\(\Phi_q(1)=\Psi_q(2)=p\) by \eqref{rf:eq-root-product}
and \eqref{rf:eq-period-trace}, giving the norms with their
signs and both quotients. The two monic polynomials reduce to
\((T-1)^e,(U-2)^d\), so the indicated \(u,v\) are integral.
Taking norms gives \(N(u)=1\) and \(N(v)=(-1)^{d^2}\).
Multiplication on the respective free integral lattices is thus
invertible, proving the unit assertions.

Both local rings at \(p\) are discrete valuation rings.
In each case \eqref{rf:eq-two-norms} gives the unique maximal
ideal over \(p\) and a single generator for it, in a Noetherian
domain of dimension one. Away from \(p\) the roots of \(T^q-1\)
are distinct. Two roots have the same trace precisely when equal
or inverse, and no primitive root is its own inverse. Thus the
two defining polynomials are separable there and both rings are
étale over \(\Z[1/p]\) after inverting \(p\). This proves normality.
At \(p\) the ramification indices over \(\Z\) are \(e\) and \(d\).
In particular, for \(q=3,4\) the trace ring is just \(\Z\).
A single geometric point in its fiber here has length one.

The identity \(\delta=\pi^2/\zeta_q\) gives the relative
ramification index two. For instance, for \(q=5\),
\[
 \alpha^2+\alpha=1,\qquad
 (\alpha-2)^2=5(1-\alpha),\qquad (1-\alpha)(2+\alpha)=1 .
\]
The two traces have differences from \(2\) whose product is
\((\alpha-2)(-3-\alpha)=5\). The special fiber of the root ring
has length four, that of the trace ring length two.

\paragraph{Signs on the three sheets.}\label{rf:par-norm-readings}
For odd \(p\) the coefficient of \(T^{p-2}\) in
\((T-1)^{p-1}-\Phi_p(T)\) is \(-(p-1)-1=-p\).
Thus the expansion at \(\zeta_p\) on scan~126 starts with
\(-p\zeta_p^{p-2}\), or \(-\zeta_p^{p-2}\) after division by
\(p\), in place of the two positive terms in the transcription.
The boxed unit conclusion follows directly from the norm.
If the short terminal equalities on scans~127 and~128 continue
the norm of \(\delta\), they require the factor \(p\) in
\eqref{rf:eq-two-norms}. The alignment leaves this reading uncertain.

\subsection{Coprime factors and the map in characteristic \texorpdfstring{\(p\)}{p}}
\label{rf:sub-coprime-roots}

For this calculation allow \(A_1=A_2=\Z\), with roots \(1,-1\).
If \((m,n)=1\), take
\(\zeta_m=\zeta_{mn}^n,\ \zeta_n=\zeta_{mn}^m\).
The multiplication map is an isomorphism
\begin{equation}\label{rf:eq-composite-roots}
 A_m\otimes_\Z A_n\ \xrightarrow{\ \sim\ }\ A_{mn}.
\end{equation}
Indeed, for \(an+bm=1\) the product
\(\zeta_m^a\zeta_n^b\) gives \(\zeta_{mn}\). The two free
lattices have equal rank by multiplicativity of \(\varphi\).
On the fraction fields the product description of the Galois
group follows by reducing exponents modulo \(m,n\).
The same power maps \(z\mapsto(z^n,z^m)\) and
\((x,y)\mapsto x^a y^b\) identify
\(\mu_{mn}\) with \(\mu_m\times\mu_n\) over any base.

For the integral basis and the argument with discriminants
see \citet[Theorem~6.4 and Lemma~6.5, pp.~99--100]{rfMilneANT}.
Here one can carry out the induction on scan~129 locally.
At each rational prime at least one of the coprime factors
is étale, so their tensor product is étale over a normal ring
by induction, hence normal \citep[Tag~0AP2]{Stacks}.
Thus every \(A_n\) is the ring of integers of its field.
Inversion fixes precisely the maximal real subfield
\(\mathbf Q(\alpha_n)\) for \(n>2\), since the extension above it
is quadratic with nontrivial complex conjugation.
Its integers are precisely \(A_n^\sigma=R_n\).
In particular both rings are Dedekind domains, and
\eqref{rf:eq-period-rings} describes exactly which of the real
integer rings must be localized for the polygon.

\paragraph{The kernel in the mixed case.}\label{rf:par-kernel-mixed}
On scan~127 put \(q=p^r,\ r\geq1,\ (m,p)=1\),
\(e=\varphi(q)\). Let \(C=\F_p[T']/(\overline\Phi_m(T'))\)
and let \(t\) be the class of \(T'\).
The map drawn there can be written
\begin{equation}\label{rf:eq-mixed-kernel}
 C[T]/(T^q-t)\longrightarrow A_{mq}\otimes\F_p,\qquad
 t\longmapsto\zeta_{mq}^q,\quad T\longmapsto\zeta_{mq}.
\end{equation}
It is surjective. Let \(c\in C\) solve \(c^q=t\), uniquely
since Frobenius permutes the elements of this product of finite
fields. In fact \(c=t^b\) for any \(bq\equiv1\bmod m\).
With \(h=T-c\) the map is
\[
                     C[h]/(h^q)\longrightarrow C[h]/(h^e).
\]
To see this, \eqref{rf:eq-period-reduction} gives
\(\overline\Phi_m(T)^e=0\) in the target.
Over \(C\), factor \(\overline\Phi_m(T)=(T-c)H(T)\).
Since \(H(c)\) is a unit by separability and \(h^q=0\), \(H(T)\)
is a unit already in the source. Hence \(h^e\) maps to zero.
The resulting surjection from \(C[h]/(h^e)\) is an isomorphism
by dimension \(e\varphi(m)\) over \(\F_p\).
For \(m=5,\ p=3,\ r=1\) each of the four geometric points
thus has length two instead of three. No condition on
\((m,p-1)\) enters the argument. For \(m=2,\ p=5\) this gcd
is two, and the same computation applies.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \x/\lab in {0/1,2.4/2,4.8/3,7.2/4}{
   \node at (\x+0.78,1.71) {\(c_{\lab}\)};
   \foreach \i/\a in {0/1,1/h,2/h^2}{
    \draw[fill=black!4] (\x+0.52*\i,0.78) rectangle ++(.52,.56);
    \node at (\x+0.52*\i+0.26,1.06) {\(\a\)};
   }
   \draw[very thick] (\x+1.06,.78) rectangle ++(.50,.56);
   \foreach \i/\a in {0/1,1/h}{
    \draw[fill=black!10] (\x+0.52*\i,-.60) rectangle ++(.52,.56);
    \node at (\x+0.52*\i+0.26,-.32) {\(\a\)};
   }
   \draw[->] (\x+.52,.72)--(\x+.52,.03);
 }
 \node[anchor=east] at (-.22,1.06) {\(T^3=t\)};
 \node[anchor=east] at (-.22,-.32) {\(\overline\Phi_{15}(T)=0\)};
\end{tikzpicture}
\caption{The quotient \eqref{rf:eq-mixed-kernel} over
\(\overline{\F}_3\). Each column lies over \(t=c_i^3\)
for a primitive fifth root \(c_i\). The boxes give bases in
the local coordinate \(h=T-c_i\). The outlined \(h^2\) in each
column spans the local kernel. The arrows are maps of algebras.}
\label{rf:fig-mixed-kernel}
\end{figure}

\subsection{When is the product of two covers integral?}
\label{rf:sub-product-covers}

The last sheet, scan~130, passes from roots to two covers
of a base \(S\). The diagrams have \(X\) twice at the top.
The targets of the projections and the question in the text
suggest \(X\times_S X'\). The transcription asks about normality.
An earlier reading also considers connectedness
\citep[Q4]{IVK78Trace}. These questions require different
arguments. We give hypotheses for each conclusion.

\begin{proposition}\label{rf:prop-product-covers}
Let \(X,X'\) be normal locally Noetherian schemes finite over
\(S\). Suppose \(S\) has an open cover on each member of which
at least one of the two maps is étale. Then \(X\times_S X'\)
is normal.

Suppose further that \(X\to S\) is finite locally free,
\(X'\) is connected and some \(s\) in its image has nonempty
geometrically connected fiber \(X_s\). Then \(X\times_S X'\)
is integral.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{rf:proof-product-covers}
On each open set the product is étale over a normal factor.
Here one can use the flat criterion with normal fibers
\citep[Tag~0C22]{Stacks}, since the fibers are finite étale
algebras over fields. This proves the first assertion.

In any decomposition into two open and closed parts, each
part is finite locally free over \(X'\), being given by a
direct summand of the finite locally free algebra. Its rank
is constant because \(X'\) is connected. If both parts are
nonempty both ranks are positive, so both meet the fiber at
every \(x'\) over \(s\). But that fiber is \(X_s\) extended to
\(\kappa(x')\), hence connected. This proves connectedness of
the product. In a locally Noetherian normal scheme the irreducible
components are disjoint and open, since the local rings are
domains and the components locally finite. Thus the product
is irreducible and reduced.
\end{proof}

\paragraph{The two branch points.}\label{rf:par-branch-points}
For finite dominant maps of integral normal curves to a connected
Dedekind scheme, local freeness follows from torsion freeness over
the local discrete valuation rings. Suppose the first map is
étale off \(s\), the second off \(s'\ne s\). If at \(s\) the
first map has one point, of residue degree one and ramification
index the full degree, its geometric fiber still has one point.
Thus total ramification at just one of the two indicated places
suffices. Taking the two covers to be generically Galois with
groups \(G,G'\), the generic degree of the product is
\(|G|\,|G'|\), and the factorwise automorphisms give the full
product group. In particular the group of the component projects
onto both factors. Inertia above \(s\), however, is
\(G\times\{1\}\). Indeed inertia is the stabilizer of a geometric
point above \(s\). The action of \(G'\) is free there by
étaleness, while all of \(G\) fixes the unique geometric
point of \(X_s\). This distinguishes the two possible roles of
the arrows marked surjective in the subgroup diagram.

\begin{example}[Disjoint branch sets with a common étale cover]
\label{rf:ex-disjoint-branches}
Over an algebraically closed field of characteristic different
from two, let \(S=\mathbf G_m\) have coordinate \(t\), and choose
\(a\ne0,1\). Take
\[
 X:\ v^2=t,\ w^2=t-1,\qquad
 X':\ z^2=t,\ u^2=t-a .
\]
Each is an open subset of a smooth irreducible hyperbola
(\((v-w)(v+w)=1\) and \((z-u)(z+u)=a\)).
Their branch sets are respectively \(\{1\}\) and \(\{a\}\).
The product is normal, but \(z/v\) separates it into the two
nonempty open and closed parts \(z=v\) and \(z=-v\).
At the branch point of either cover the square root of \(t\)
still has two choices. This is precisely where the connected
fiber argument would fail.
\end{example}

Even normality can be lost when the branch points coincide.
The two copies of \(T\mapsto T^2\) on the affine line over
the same field give a product with equation
\((v-z)(v+z)=0\). Its two lines meet at the origin.
\section{The global-sign Farey map and its adjoint marking}
\label{sec:farey-global-sign-completion}

The ordered face and vertex rotations below are the ones in
\citet[pp.~1--3]{Stanier2022}. The ordinary Farey quotient and its
cell counts also occur in \citet[pp.~41--43]{SingermanStrudwick2020}.
We specify the determinant-one group and include level two explicitly.
The further quotient by scalar square roots, and the loss of affine
supports after that quotient, are already proved in
Lemma~\ref{rf:lem-poly-adjoint-quotients} and
Theorem~\ref{rf:thm-poly-adjoint-supports}. Their all-odd-level
statement and full proof are also in version~4 of the paper \citep[Theorem~A and Section~2]{FareySupports2026v4}.

\begin{theorem}[The marked quotient by the global signs]
\label{thm:farey-global-sign-map}
For $N\geq2$, put
\[
 R_N=\mathbf Z/N\mathbf Z,\qquad
 G_N=\operatorname{SL}_2(R_N)/\langle-I\rangle,
\]
and write $X,Y,S$ for the images of
\[
 \begin{pmatrix}0&1\\-1&1\end{pmatrix},\qquad
 \begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 \begin{pmatrix}0&1\\-1&0\end{pmatrix}=XY.
\]
Then $(G_N,X,Y)$ is an oriented regular map of type $(3,N)$.
Its darts are $G_N$, and its vertices, edges and faces are the left
cosets of $\langle Y\rangle,\langle S\rangle,\langle X\rangle$.
Writing $D_N=|G_N|$, its counts and genus are
\[
 (v,e,f)=\left(\frac{D_N}{N},\frac{D_N}{2},\frac{D_N}{3}\right),
 \qquad
 g=1-\frac12\left(\frac{D_N}{N}-\frac{D_N}{2}+\frac{D_N}{3}\right),
\]
where
\[
 |\operatorname{SL}_2(R_N)|=N^3\prod_{p\mid N}(1-p^{-2}),\qquad
 D_N=\begin{cases}
 6&N=2,\\
 \frac{N^3}{2}\displaystyle\prod_{p\mid N}(1-p^{-2})&N>2.
 \end{cases}
\]
The vertices identify with primitive columns modulo the global signs.
At $N=2$ the map is the triangle with two faces:
$(v,e,f,g)=(3,3,2,0)$. No quotient by the other scalar roots of one is
part of this statement.
\end{theorem}

\begin{proof}\label{thm:farey-global-sign-map:proof}
Direct multiplication gives $X^3=-I$, $S^2=-I$ and
$Y^k=\left(\begin{smallmatrix}1&k\\0&1\end{smallmatrix}\right)$.
The off-diagonal entries of $X,X^2,S$ are units, so these matrices are
not scalar. Their orders in the quotient are therefore exactly three
and two. The equality $Y^k=I$ is equivalent to $N\mid k$.
For $N>2$, its diagonal entries exclude $Y^k=-I$; at $N=2$ the two
signs coincide. Thus the order of $Y$ is exactly $N$ in every case.

Powers of $Y$ give all upper elementary matrices, and conjugation by
$S$ gives all lower elementary matrices. To check generation over
$R_N$, start with a primitive first column $(a,c)^t$. For each prime
$p\mid N$, either $c=0$ and $a\ne0$ modulo $p$, or there is just one
forbidden residue of $t$ for the condition $a+tc\ne0$. The Chinese
remainder theorem therefore gives $t$ such that $u=a+tc$ is a unit.
An upper row operation followed by a lower one produces the column
$(u,0)^t$. The remaining diagonal matrix is elementary, since
\[
 w(u)=e_{12}(u)e_{21}(-u^{-1})e_{12}(u)
 =\begin{pmatrix}0&u\\-u^{-1}&0\end{pmatrix},\qquad
 w(u)w(-1)=\operatorname{diag}(u,u^{-1}).
\]
One final upper operation reduces the matrix to the identity.
Consequently $X,Y$ generate $G_N$.

Use right multiplication for the dart permutations. The cycles of
$X$ supply oriented triangles and the fixed-point-free involution $S$
pairs their sides with opposite boundary orientations. The vertex
permutation is $X^{-1}S=Y$, of exact order $N$. Thus each vertex link
is a circle, giving a closed oriented surface; generation gives
connectedness. The left regular action is its full orientation-
preserving map group, because a permutation commuting with the right
regular generators is determined by the image of the identity.
The three kinds of cells are precisely the stated cosets. Their
cardinalities and Euler's formula give the displayed counts and genus.

There are $N^2\prod_{p\mid N}(1-p^{-2})$ primitive columns. For each,
the determinant functional is surjective, and its determinant-one
completions form a torsor under addition of a unique multiple of that
column; hence there are $N$ completions. This proves the special
linear order. The global-sign subgroup has order one for $N=2$ and
two otherwise. Moreover the stabilizer of the sign class of $(1,0)^t$
is exactly $\langle Y\rangle$: multiply a representative by its
global sign to make its first column $(1,0)^t$, after which determinant
one makes it $Y^b$. This proves the vertex identification and, at
level two, all four asserted numbers.
\end{proof}

\begin{corollary}[The normalized signed-adjoint parameters]
\label{cor:signed-adjoint-normalized-parameters}
In the basis of Lemma~\ref{rf:lem-poly-adjoint-chart}, the signed
adjoint realization has
\[
 \mu_0=\mu_1=\mu_2=-2,\qquad (\beta_0,\beta_1)=(1,4),
 \qquad \rho=-2.
\]
The basis inverse, initial isotropic vector and marked rotations are
\[
 \begin{pmatrix}x&y\\z&-x\end{pmatrix}
 =za_0+(z-y)a_1+\frac{z-y-x}{2}a_2,\qquad
 s_0=-E_{12}=a_1+\tfrac12a_2,
\]
\[
 R_0R_1=X,\qquad R_1R_2=Y,\qquad R_0R_2=XY,
 \qquad T_iT_j=\operatorname{Ad}(R_iR_j).
\]
These formulas hold over every $\mathbf Z[1/2]$-algebra.
\end{corollary}

\begin{proof}\label{cor:signed-adjoint-normalized-parameters:proof}
The columns of $a_0,a_1,a_2$ in $(x,y,z)$ coordinates are
$(0,1,1),(1,-1,0),(-2,0,0)$. Solving their three coordinate equations
gives the displayed inverse. The three matrices already calculated in
Lemma~\ref{rf:lem-poly-adjoint-chart} have displacement diagonal
$-2$, lower adjacent coefficients one and upper adjacent coefficients
$1,4$. With the continuant convention defining $\rho$,
\[
 \rho=\det\begin{pmatrix}2&-1&0\\-1&2&-4\\0&-1&2\end{pmatrix}
 =8-2\cdot1-2\cdot4=-2.
\]
Substitution gives $s_0$ and $q(s_0)=0$; direct multiplication gives
the three marked products, also recorded in
\eqref{rf:eq-poly-adjoint-rotations}. The two minus signs cancel in a
product $T_iT_j$. The determinant of the basis matrix is $-2$, so
this inverse makes no assertion about a corresponding basis in
characteristic two.
\end{proof}

\begin{remark}[Which projective supports have the same counts]
\label{rem:adjoint-homogenized-supports}
The supports in Theorem~\ref{rf:thm-poly-adjoint-supports} are literal
affine subspaces of $V=R_N^3$. For the base point $v_0=(0,-1,0)$ and
directions $d_1=(0,1,1),d_2=(1,0,1)$, their homogenizations are
\[
 \widetilde L=R_N(1,v_0)+R_N(0,d_1),\qquad
 \widetilde\Pi=R_N(1,v_0)+R_N(0,d_1)+R_N(0,d_2)
 \quad\subset R_N\oplus V.
\]
They are direct summands, as witnessed by unit minors. Equality of
affine supports is equivalent to equality of these homogeneous
submodules: the slice of first coordinate one recovers the affine
support, and differences recover its direction. Thus the same counts
apply to their associated projective linear subspaces in
$\mathbf P^3_{R_N}$, with equality understood as equality of the
subspaces defined by these summands. Projectivizing directly in
$\mathbf P(V)$ instead identifies all unit multiples of a nilpotent
vertex, as proved in Lemma~\ref{rf:lem-poly-adjoint-quotients}; it does
not describe the affine line and plane support maps. Indeed the three
base face vectors $(0,-1,0),(0,0,1),(1,-1,1)$ form a basis of $V$.
\end{remark}
\subsection{The triangle group and the level}
\label{rf:sec-rotation-quotient}

Why do the first rows of Grothendieck's table on scan~63 of
\citet{GrothCote70} give isomorphisms, and the next row a torus
quotient of a plane tiling? The entries in the two columns count
different groups. Keep \(X,Y,S=XY\) as in
Theorem~\ref{thm:farey-global-sign-map}, using the same letters
for their integral lifts. Put
\[
             \sigma=-S,\qquad \rho_f=X .
\]
These are the matrices of scan~62. For \(z\) in the upper
half-plane the fixed-point equation of
\(\left(\begin{smallmatrix}a&b\\ c&d\end{smallmatrix}\right)\)
gives
\[
 d=a-c(z+\bar z),\qquad b=-c z\bar z,\qquad
                   1=(a-cz)(a-c\bar z).
\]
Indeed \(cz^2+(d-a)z-b=0\) and its conjugate give the two
linear equalities, including the sign of \(b\). At \(i\) the
integral solutions are the four pairs \(a^2+c^2=1\).
At \((1+i\sqrt3)/2\) one has \((2a-c)^2+3c^2=4\), giving
two pairs for each \(c=0,1,-1\). The stabilizers are therefore
generated respectively by \(\sigma\) and \(X\), since
\[
      \sigma^2=X^3=-I,\qquad
      \sigma X=Y^{-1},\qquad \sigma X^{-1}=-SYS^{-1}.
\]
Thus the two products on that sheet specify opposite choices
of parabolic generator up to conjugacy in the projective group.
A literal conjugate of \(\rho_f\) in the line below
\(\rho_s'\) would have finite order, whereas the displayed
\(Y^{-1}\) has infinite order. We use the product and the
power formula beside it. Compare
\citet[K70-04, scan~62]{IVK70Reading} and
\citet[7129, calculations 70C24--25]{IVCote70Dossier}.

\begin{proposition}[The two columns of the table]
\label{rf:prop-mod-triangle}
For \(N\ge2\) there is a surjection
\[
 \Delta^+(2,3,N)=
 \langle a,b\mid a^2=b^3=(ab)^N=1\rangle
 \longrightarrow G_N,\qquad (a,b)\longmapsto(\bar\sigma,\bar X).
\]
It is an isomorphism precisely for \(2\le N\le5\).
For \(N=6\) the kernel is a lattice of translations.
\end{proposition}

\begin{proof}\label{rf:prop-mod-triangle:proof}
In the notation of \citet[Theorem~C.1, pp.~17--19]{KeithConradSL2ZC6}
the free factors of the projective modular group are generated
by \(\bar\sigma\) and \(\overline{\sigma Y}\).
Inverting the second generator and conjugating by \(\bar\sigma\)
gives our second generator. The theorem uses alternating
normal forms. In these generators the additional relation is
exactly the normal closure of \(Y^N\). Reduction modulo \(N\)
is onto by the elementary operations in
Theorem~\ref{thm:farey-global-sign-map} and kills this word.

Take the reflection triangle of angles \(\pi/2,\pi/3,\pi/N\).
The reflection presentation and the tiling follow from
\citet[Theorem~6.4.3, pp.~77--79, and \S6.5, pp.~80--81]{IVDavisSecond}.
The angles let the sectors fit around each corner, giving a
local isometry from the complex of reflected triangles.
Compactness of the fundamental triangle gives completeness,
and the simply connected model surface gives the tiling.
With successive side reflections \(u,v,w\), take
\(a=uv,\ b=vw\). The even subgroup has precisely the displayed
presentation. Indeed simultaneous inversion of \(a,b\) is an
automorphism since \(a^{-1}b^{-1}\) is conjugate to
\((ab)^{-1}\). Adjoin an involution \(v\) inducing it.
Then \(av,v,vb\) are the three reflections in the presentation,
giving inverse maps.

For \(N<6\) the unit sphere triangle has area
\(\pi(1/N-1/6)\). Half the number of triangles is
\(12N/(6-N)\). For \(N=6\) the plane and for \(N>6\)
the hyperbolic plane each require infinitely many triangles.
Comparison with \(D_N\) gives
\[
\begin{array}{c|rrrrr}
 N&2&3&4&5&6\\ \hline
 |\Delta^+(2,3,N)|&6&12&24&60&\infty\\
 |G_N|&6&12&24&60&72 .
\end{array}
\]
At level six a nontranslation in the orientation-preserving
plane group has a fixed point. Moving it to the closed triangle
shows that a nontrivial such element is conjugate to a power of
a corner rotation, since the stabilizers in edge interiors
are generated by single reflections. Each rotation retains its
order modulo six, so the kernel consists of translations.
It has compact quotient by finite index and is discrete, hence
is a lattice of rank two.
\end{proof}

At two the signs coalesce. The generators modulo two exchange
the two basis columns and cyclically permute the three nonzero
columns, respectively. Their image is \(\mathfrak S_3\). The
kernel in the projective modular group is normally generated
by \(Y^2\), and contains \(SY^2S^{-1}\) outside the cyclic
group generated by \(Y^2\). The \(3\)-dihedron in the first
row is the two-sided triangle, with six orientation-preserving
symmetries. The next three groups are the rotation groups of
the tetrahedron, octahedron and icosahedron, seen by subdividing
their spherical faces into flag triangles. The cube on scan~63
is the dual choice at four. The orientation group is unchanged. For the four-element kernel
of reduction from level four to level two and its three nonidentity
elements, see the two descriptions in \S\ref{og:level-four}.

\subsection{Which Farey maps have a tetrahedral image?}
\label{rf:sec-torus-tetra}

For \(N\ge3\) the vertices are the primitive columns up to
global sign. In a determinant-one basis \(x,y\), the two
triangles at their edge have third vertices \([x+y]\) and
\([x-y]\). They are distinct since \(1\ne-1\).
Indeed the base face is the orbit of \([e_1]\) under \(X\),
and applying \(S\) gives the other one. An ordered adjacent
pair determines a unique determinant-one basis up to common
sign. The determinant-one group is regular on these ordered
pairs and \(\operatorname{diag}(1,-1)\) interchanges the two
faces at the base pair. It preserves all the triples just
described. This proves regularity on full flags. The triangular
boundaries and circular vertex links of the map give connected
residues.

For odd primes this is McMullen's polyhedron
\citep[Theorems~1--2, pp.~162--164]{IVMcMullenLinear}.
The full acting group is the determinant-\(\{\pm1\}\) group
modulo global signs. To see the two descriptions in his
Theorem~1, if \(p\equiv1\bmod4\) a scalar square root of
\(-1\) supplies a central involution modulo signs, splitting
off a factor of order two from the full group. If
\(p\equiv3\bmod4\), scaling reaches determinant \(1\) or
\(-1\) in each projective class, uniquely up to sign, giving
\(\operatorname{PGL}_2(\mathbb F_p)\).

\begin{corollary}[The levels over the tetrahedron]
\label{rf:cor-farey-simplex}
The map in Theorem~\ref{thm:farey-global-sign-map} admits a
locally separated incidence map to the four corners, six lines
and four planes of a projective tetrahedron exactly when
\(3\mid N\). It is reduction to level three up to relabeling.
\end{corollary}
\begin{proof}\label{rf:cor-farey-simplex:proof}
The circuit of flags at a vertex repeats two consecutive
changes \(N\) times. On the tetrahedron their product is a
three-cycle. Thus \(3\mid N\). At two one can also see the
obstruction directly, since the two triangles have the same
three vertices. Conversely reduction at a multiple of three
preserves the determinant and sends the two third vertices to
distinct points. At three there are four points, all adjacent,
and the four triangles give the tetrahedron. Reduction therefore
preserves every flag change, and
Corollary~\ref{rf:cor-simplex-cover} gives uniqueness.
\end{proof}

\paragraph{The six sheets at level six.}
In the notation of \citet[Lemma~2.1, p.~6]{Stanier2022}
the vertex rotation goes from order six to three. Using
Proposition~\ref{rf:prop-ring-farey-degree} and
Remark~\ref{rf:rem-ring-stanier-degree} for the degree,
there are \(72/12=6\) sheets, with ramification index two
at each vertex upstairs. This gives three lifts of each
corner. In fact
\[
 G_6\simeq
 \operatorname{SL}_2(\mathbb F_2)\times
 \operatorname{PSL}_2(\mathbb F_3)
       \longrightarrow \operatorname{PSL}_2(\mathbb F_3)
\]
is projection, because the sign is trivial at two. Its
kernel acts freely and transitively over each flag, but
a transposition fixes a lift of a vertex. The torus has
\(12\) vertices, \(36\) edges and \(24\) triangles.

One can see the very same map in the Euclidean realizations
of Burgiel and Stanton. Use their translations \(T_x,T_y\)
along triangular lattice directions at \(120^\circ\), with
third direction \(T_xT_y\). In the torus
\(\{3,6\}_{(2,2)}\) their period subgroup is
\(\langle(6,0),(0,6),(4,2)\rangle\)
\citep[\S4, pp.~249--250]{IVBurgielStanton}. These are exactly
the periods of the pair
\[
             \big(i+j\bmod 3,\ (i,j)\bmod 2\big).
\]
Indeed the periods must have even coordinates summing to
a multiple of three, leaving the three multiples of \((4,2)\)
modulo six. By Example~\ref{bt:ex-frame-cover} these pairs
label the signed columns at level six, the first color
recording the nonzero column at two, the second the line at
three. The six neighbors occupy the six pairs differing in
both entries. The elementary triangles use precisely the
two completions at each edge. This identifies the maps.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
\coordinate (P) at (0,0);
\foreach \i/\a/\letter in {0/1/B,1/2/D,2/1/C,3/2/B,4/1/D,5/2/C}{
 \coordinate (v\i) at ({60*\i}:1.38);
 \draw (P)--(v\i);
 \node at ({60*\i}:1.91) {\(\a\letter\)}; 
}
\draw (v0)--(v1)--(v2)--(v3)--(v4)--(v5)--cycle;
\foreach \i in {0,...,5}{\fill (v\i) circle (1.55pt);}
\fill (P) circle (1.65pt);
\node[fill=white,inner sep=1pt] at (0,0) {\(0A\)};
\draw[->,thick] (2.43,0)--(4.54,0)
 node[midway,above] {\(\bmod\,3\)};
\begin{scope}[shift={(6.34,0)}]
 \coordinate (u) at (0,0);
 \foreach \i/\a in {0/B,1/D,2/C}{
   \coordinate (b\i) at ({120*\i}:1.5);
   \draw (u)--(b\i);
   \node at ({120*\i}:1.93) {\(\a\)};
   \fill (b\i) circle (1.55pt);
 }
 \draw (b0)--(b1)--(b2)--cycle;
 \node[fill=white,inner sep=1.5pt] at (u) {\(A\)};
\end{scope}
\end{tikzpicture}
\caption{Vertex stars under reduction from six to three.
The four parity classes \(00,10,01,11\) are denoted by
\(A,B,C,D\), respectively. The hexagonal link runs twice
around \(B,D,C\). The discarded number is \(i+j\bmod3\),
a label for the three possible nonzero columns modulo two.
Compare \citet[pp.~248--250]{IVBurgielStanton} and
Corollary~\ref{rf:cor-farey-simplex}.}
\label{rf:fig-six-three}
\end{figure}

In the three-dimensional realization of
\citet[p.~248, following Theorem~2]{IVBurgielStanton},
\(T_x\) changes the signs of coordinates one and three,
and \(T_y\) those of one and two. Applying their collapse
from \((2,2)\) to \((2,0)\) gives the vertex map
\[
          (i,j)\longmapsto
          \big((-1)^{i+j},\,(-1)^j,\,(-1)^i\big).
\]
Thus the tetrahedral signs read off exactly the line modulo
three, after the four lines have been labeled by the four
parities. Homogenizing gives four independent points over
fields of characteristic different from two, since the
determinant has absolute value \(16\). In characteristic two
one uses four coordinate lines in \(k^4\) instead. The
combinatorial quotient survives even though the signs in
this formula coalesce.

The kernel \(\mathfrak S_3\) on the six sheets acts trivially
on the tetrahedron for the permutation-matrix action.
This also explains the direction of the uniqueness question
on scan~54. Even over \(\mathbb F_2\), where each abstract
symmetry determines its projectivity uniquely, an ambient
projectivity can represent several abstract symmetries.
\section{The determinant orientation of a quaternion algebra}
\label{qd:sec-determinant-orientation}

\paragraph{Abstract.}
The determinant of a tensor product of two rank-two bundles uses
the square of each determinant line. We give its maps in both
directions, identify its evaluated unit with the unit obtained from
the unsquared dual pairing, and descend the resulting orientation
from matrix algebras to quaternion algebras. A fixed exterior-product
order gives the corresponding orientation of the trace-zero bundle,
including in characteristic two.

On scan~73, archive sheet~72, of cote~82, formula~(47)
passes from \(M\simeq\check V\otimes V\) to
\(\det\check V\otimes\det V\simeq\mathcal O_S\).
The next page asserts invariance under \(GL(V)\), passage to
\(GP(V)\), and descent of a basis of \(\det M\)
\citep[scans~70, 73--74, formulas (35'), (46)--(47)]
{GrothCote82}.
The squared tensor-determinant formula and the unsquared dual pairing
have the same final unit through the explicit comparison below.

\paragraph{Method and credit.}
We compute the determinant of the tensor action over the coefficient
ring, specify evaluation and its inverse, and verify descent using
matrix units. Grothendieck supplies the quaternion-algebra
construction and the invariant orientation.

Let \(S\) be a scheme and let \(V\) be a locally free
\(\mathcal O_S\)-module of rank two. Write
\[
 D=\bigwedge^2V,\qquad D'=\bigwedge^2(V^\vee),
 \qquad L=D'\otimes D.
\]
The determinant pairing is the map
\[
 e:L\longrightarrow\mathcal O_S,\qquad
 (f_1\wedge f_2)\otimes(v_1\wedge v_2)
 \longmapsto\det\bigl(f_i(v_j)\bigr)_{i,j=1}^2.
\]
For a frame \((v_1,v_2)\) with dual frame \((f_1,f_2)\), put
\(\eta=(f_1\wedge f_2)\otimes(v_1\wedge v_2)\).
The change-of-frame factors \(\det(g)^{-1}\) and \(\det(g)\)
cancel, so \(\eta\) is a global section; \(e(\eta)=1\), and
the inverse of \(e\) sends a local scalar \(a\) to \(a\eta\).
The two composites are the identity because \(\eta\) is a local
basis and every local section \(u\) of \(L\) equals \(e(u)\eta\).

\begin{theorem}[Tensor determinants, evaluated unit and descent]
\label{qd:thm-determinant-orientation}
There are natural inverse isomorphisms
\[
 \Theta:\det(V^\vee\otimes V)
       \longrightarrow (D')^{\otimes2}\otimes D^{\otimes2},
 \qquad \Theta^{-1},
\]
whose formula in any frame is
\[
 \begin{split}
 &(f_1\otimes v_1)\wedge(f_1\otimes v_2)
     \wedge(f_2\otimes v_1)\wedge(f_2\otimes v_2)\\
 &\hspace{18mm}\longmapsto
       (f_1\wedge f_2)^{\otimes2}
                  \otimes(v_1\wedge v_2)^{\otimes2}.
 \end{split}
\]
The inverse sends the displayed tensor generator to the displayed
wedge and extends \(\mathcal O_S\)-linearly.
Shuffle the four factors of the target to \(L\otimes L\), then
evaluate by \(e\otimes e\). This gives inverse trivializations
\[
 \varepsilon:\det\operatorname{End}(V)
        \longrightarrow\mathcal O_S,
 \qquad 1\longmapsto\Omega,
 \qquad
 \Omega=E_{11}\wedge E_{21}\wedge E_{12}\wedge E_{22},
\]
where \(E_{ij}(v_k)=\delta_{jk}v_i\).
The maps
\[
 m:L\otimes L\longrightarrow L,\quad
 u\otimes v\longmapsto e(u)v,
 \qquad m^{-1}(v)=\eta\otimes v
 \tag{\(\ast\)}\label{qd:eq-square-unsquared}
\]
are inverse and satisfy \(e\circ m=e\otimes e\). Thus the
squared and unsquared determinant expressions have an explicit
canonical comparison preserving the final trivialization.

Conjugation fixes \(\Omega\). Its scalar subgroup acts trivially,
so this orientation is invariant under the projective action as well.
For the trace kernel \(K=\ker(\operatorname{tr}:\operatorname{End}(V)
\to\mathcal O_S)\), the determinant isomorphism taking the three
kernel factors first and a trace-one lift last sends
\[
 \omega=E_{21}\wedge E_{12}\wedge(E_{11}-E_{22})
 \quad\hbox{to}\quad\Omega.
\]
Both orientations are independent of frame and of the trace-one
lift, and commute with base change. They descend, with their inverse
trivializations, to every locally free rank-four algebra
\(\mathcal A\) that is fpqc-locally isomorphic to
\(M_2(\mathcal O_S)\), and to its reduced-trace kernel.
\end{theorem}

\begin{proof}\leavevmode\phantomsection
\label{qd:thm-determinant-orientation:proof}
First the tensor identification with endomorphisms is given by
\[
 \begin{aligned}
 j:V^\vee\otimes V&\longrightarrow\operatorname{End}(V),\\
 f\otimes v&\longmapsto(w\longmapsto f(w)v),\\
 j^{-1}(T)&=\sum_{i=1}^2 f_i\otimes T(v_i).
 \end{aligned}
\]
Evaluation on each \(v_i\) proves \(jj^{-1}=1\); applying the
other composite to a pure tensor and using
\(f=\sum_i f(v_i)f_i\) proves \(j^{-1}j=1\).
The intrinsic map \(j\) determines its inverse uniquely, so the
inverse is independent of the frame. The stated tensor order becomes
\(E_{11},E_{21},E_{12},E_{22}\).

For any two matrices \(A,B\in M_2(R)\) over a commutative ring,
\[
 A\otimes B=(A\otimes I)(I\otimes B),\qquad
 \det(A\otimes B)=(\det A)^2(\det B)^2.
\]
Indeed \(I\otimes B\) is the block diagonal matrix
\(\operatorname{diag}(B,B)\). Interchanging the two tensor indices
conjugates \(A\otimes I\) to \(\operatorname{diag}(A,A)\).
The determinant is unchanged by conjugation by this permutation
matrix, and multiplication gives the formula over \(R\) itself.
For arbitrary rank-two bundles \(P,Q\), their tensor wedge and
\((\det P)^{\otimes2}\otimes(\det Q)^{\otimes2}\) therefore
have the same change-of-frame factor. The displayed formula for
\(\Theta\), and its inverse on generators, consequently glue.
Taking \(P=V^\vee,Q=V\) proves the asserted natural map without
diagonalization or a restriction on the characteristic.

The shuffle is
\[
 s:(D')^{\otimes2}\otimes D^{\otimes2}\longrightarrow L\otimes L,
 \qquad a\otimes b\otimes c\otimes d
       \longmapsto(a\otimes c)\otimes(b\otimes d).
\]
The inverse unshuffles the four factors. Its generator maps to
\(\eta\otimes\eta\), which evaluates to one. This proves the
trivialization and its inverse. For the comparison in
\eqref{qd:eq-square-unsquared}, one composite is
\(v\mapsto e(\eta)v=v\); the other is
\(u\otimes v\mapsto\eta\otimes e(u)v=u\otimes v\), because
\(u=e(u)\eta\). Finally
\(e(m(u\otimes v))=e(u)e(v)\). These formulas provide the exact
map from the tensor-determinant expression through the unsquared
line in (47), and its inverse, with identical evaluated unit.

Conjugation by \(g\in GL(V)\) transports through \(j\) to
\((g^{-1})^\vee\otimes g\). Its determinant is
\((\det g)^{-2}(\det g)^2=1\), so it fixes \(\Omega\) and
\(\varepsilon\). A scalar matrix conjugates every endomorphism
to itself. Local representatives of an element of the projective
quotient differ by such scalars and hence induce the same map.
This proves the projective invariance, including projective elements
represented only locally. All the displayed formulas pull back to
the same formulas after an arbitrary base change.

The trace map is surjective, since \(\operatorname{tr}(E_{11})=1\).
The kernel has basis \(E_{21},E_{12},H\), where
\(H=E_{11}-E_{22}\): a trace-zero matrix has unique coordinates
\(bE_{21}+cE_{12}+aH\). For a trace-one lift \(t\), define
\[
 d_t:\det K\longrightarrow\det\operatorname{End}(V),\qquad
 k_1\wedge k_2\wedge k_3
 \longmapsto k_1\wedge k_2\wedge k_3\wedge t.
\]
Two lifts differ by an element of \(K\), and \(\bigwedge^4K=0\),
so this map is independent of the lift. The kernel basis followed
by \(E_{11}\) is a basis of the full module; thus the map is an
isomorphism, with inverse specified on its wedge basis. Its sign is
\[
 E_{21}\wedge E_{12}\wedge H\wedge E_{11}
 =-E_{21}\wedge E_{12}\wedge E_{22}\wedge E_{11}
 =\Omega.
\]
The first equality removes the repeated \(E_{11}\); the second
uses three interchanges. These are exterior-algebra identities over
\(\mathbb Z\), so hold in characteristic two. The equality
\(\operatorname{tr}(AB)=\operatorname{tr}(BA)\) follows by
exchanging the indices in \(\sum_{i,j}a_{ij}b_{ji}\). Conjugation
therefore preserves the trace sequence and its determinant map.
It fixes \(d_t^{-1}(\Omega)=\omega\), proving all trace-kernel
claims and specifying the inverse trivialization.

To prove descent, we verify the required invariance for every
algebra automorphism \(h:M_2(R)\to M_2(R)\). Put
\(F_{ij}=h(E_{ij})\) and \(L_i=\operatorname{im}F_{ii}\subset R^2\).
The matrix-unit identities give a direct sum
\(R^2=L_1\oplus L_2\) and mutually inverse maps
\(F_{21}:L_1\to L_2\), \(F_{12}:L_2\to L_1\).
The summands are finite projective. Their ranks in each residue field
are equal and sum to two, so each has rank one. On an open set where
\(L_1\) has a generator \(w_1\), set \(w_2=F_{21}w_1\).
Then \((w_1,w_2)\) is a basis and, with \(g\) its column matrix,
\[
 F_{ij}w_k=\delta_{jk}w_i,
 \qquad F_{ij}=gE_{ij}g^{-1}.
\]
The first equality follows from the matrix-unit multiplication
rule and proves the second on the basis. Linearity gives
\(h=\operatorname{Ad}(g)\) on this open set. Hence \(h\) preserves
the trace, \(\Omega\) and \(\omega\) there, and consequently on
all of \(\operatorname{Spec}R\).

Choose an fpqc splitting cover for \(\mathcal A\). Pull back the
matrix orientation through its algebra isomorphisms. Two choices
on a double overlap differ by an algebra automorphism, so the
preceding calculation makes the pulled-back sections equal.
Here is the module descent used for these sections. For a faithfully
flat affine cover \(R\to B\) and an \(R\)-module \(N\), the sequence
\[
 0\longrightarrow N\xrightarrow{u}B\otimes_RN
 \xrightarrow{\delta} B\otimes_RB\otimes_RN,
\]
\[
 u(n)=1\otimes n,\qquad
 \delta(b\otimes n)=1\otimes b\otimes n-b\otimes1\otimes n
\]
is exact. After tensoring with \(B\), multiplication of the first
two \(B\)-factors is a left inverse to \(B\otimes u\).
For a cocycle \(z=\sum a\otimes b\otimes n\), its cocycle
identity is
\(\sum a\otimes1\otimes b\otimes n
=\sum a\otimes b\otimes1\otimes n\).
Multiplying the first two factors gives
\(z=\sum ab\otimes1\otimes n\), which is the image of
\(\sum ab\otimes n\). This proves exactness after base change;
flatness preserves the relevant kernels and faithful flatness
detects a zero quotient, proving it over \(R\).
The affine result and ordinary restriction gluing give the stated
fpqc descent on \(S\). Apply it to the compatible sections of
\(\det\mathcal A\), and also to their inverse trivializations.
Their composites are the identity after the faithfully flat cover,
hence before it. The local trace maps descend by the same
automorphism invariance. Their kernels are locally free of rank
three and their determinant orientations descend by the trace
sequence calculation. This completes the proof.
\end{proof}

\paragraph{The sign and the source's final unit.}
The manuscript explicitly observes on scan~74 that the
determinant of the trace sequence requires a sign convention. We
have fixed the kernel factors first and the quotient lift last.
Moving the quotient lift to the first position makes three
interchanges, multiplying the determinant map by \((-1)^3=-1\)
and the selected kernel generator by \(-1\). Its tensor square
is unchanged, since \((-1)^2=1\).
Formula~\eqref{qd:eq-square-unsquared} proves that the final
\(\mathcal O_S\) in (47), its invariant unit, and its descent
survive the rank-two exponent repair. The source finding is on
p.~\pageref{qd:sf-determinant-exponents}.
\subsection{Source correction}
\begin{correction}[the tensor determinant in rank two]
\label{qd:sf-determinant-exponents}
The original image of cote~82, scan~73, archive sheet~72,
formula~(47), writes
\[
 \det(\check V\otimes V)\simeq
 \det\check V\otimes\det V\simeq
 (\det V)^{-1}\otimes\det V\simeq\mathcal O_S.
\]
For the stated rank-two bundle the tensor-determinant formula is
\[
 \det(\check V\otimes V)\simeq
 (\det\check V)^{\otimes2}\otimes(\det V)^{\otimes2}.
\]
Theorem~\ref{qd:thm-determinant-orientation} gives this map and
its inverse in the stated tensor order. Its evaluation is exactly
the evaluated unsquared line through the inverse maps
\(u\otimes v\mapsto e(u)v\) and \(v\mapsto\eta\otimes v\).
Thus the final unit and the following invariance and descent
assertions retain their value; the repair supplies the rank
multiplicities in the tensor formula.

Grothendieck supplies (47) and the descent discussion on physical
page~74 \citep{GrothCote82}. The source is scans~70, 73 and~74.
\end{correction}

\section{The exact parameter open for the ternary conic}
\label{cp:sec-parameter-open}

\paragraph{Abstract.}
We determine the smoothness open of the ternary quadratic form
attached to the two consecutive parameters of a regular figure,
over every coefficient ring and in every residue characteristic.
An integral coordinate change gives all Jacobian charts. The polar
determinant, its radical in characteristic two, the two parameter
localizations appearing in the source, and their overlap are
computed by explicit maps.

Cote~85 gives the parameters \(\beta_i=\alpha_i+2\) and the
norms and consecutive polar products on scan~6, archive
folio~5. Its parameter condition on scans~5 and~8 is
\[
 (\alpha_0+2)(\alpha_1+2)(\alpha_0+\alpha_1)\quad\hbox{invertible}.
\]
The intervening scan~7, archive sheet~6, writes
\(\alpha_0-2\) in the second factor
\citep[scans~5--8]{GrothCote85}.
The theorem below proves the precise quadratic criterion and
computes the actual relationship of the two written opens.

\paragraph{Method and credit.}
We use the integral polar equations and the projective Jacobian
charts. Their coordinate maps give a proof that includes
characteristic two, while the localization maps describe exactly
which parameters the two products retain. Grothendieck supplies
the quadratic parameters and the corrected product elsewhere in
the same discussion. The reading of cote~85 by Claude Opus~5.5 makes the same correction.

The polynomial below is the same universal quadratic polynomial
used in Proposition~\ref{km:prop-source-quadratic-transport},
before restricting its coefficient ring. The exact universal
coefficient maps are
\[
 \mathbb Z[\beta_0,\beta_1]\longrightarrow
 \mathbb Z[\alpha_0,\alpha_1],\quad
 \beta_i\longmapsto\alpha_i+2,
 \qquad \alpha_i\longmapsto\beta_i-2
\]
in the inverse direction. Their composites fix each polynomial
generator. They send \(4-\beta_0-\beta_1\) to
\(-\alpha_0-\alpha_1\). Evaluation in a ring \(A\) sends
\(\alpha_i\) to the chosen \(a_i\), and sends the three basis
vectors to the three displayed coordinate vectors; the inverse
basis map takes their coefficients. Thus the source-coordinate
transport of the quadratic is fixed explicitly.

Let \(A\) be a commutative ring with identity and let
\(a_0,a_1\in A\). To keep the coefficient maps explicit, put
\[
 b=a_0+2,\qquad c=a_1+2,\qquad
 d=a_0+a_1=b+c-4.
\]
Write \(x=v_0\), \(y=v_1\), \(z=v_2\). The quadratic is
\[
 q(x,y,z)=x^2+by^2+bcz^2-bxy-bcyz,
\]
and the conic is
\(C=\operatorname{Proj}(A[x,y,z]/(q))\).

\subsection{The polar map and its exact determinant}

The polar bilinear form is defined without division by two:
\[
 B_q(v,w)=q(v+w)-q(v)-q(w).
\]
Its associated map \(A^3\to(A^3)^\vee\), in the stated basis
and its dual basis, has matrix
\[
 B=\begin{pmatrix}
 2&-b&0\\
 -b&2b&-bc\\
 0&-bc&2bc
 \end{pmatrix}.
\]
Expanding its determinant along the first row gives
\[
 \begin{aligned}
 \det B
 &=2(4b^2c-b^2c^2)-2b^3c\\
 &=2b^2c(4-b-c)=-2b^2cd.
 \end{aligned}
\]
Define the signed smoothness discriminant polynomial
\[
 \Delta=-b^2cd.
\]
Then the exact universal identity is \(\det B=2\Delta\).
Here \(\Delta\) is the displayed integral polynomial, evaluated
in \(A\); it is not defined by division by \(2\) in \(A\).
The three partial derivatives, which are the coordinates of \(Bv\),
are
\[
 q_x=2x-by,\qquad q_y=b(-x+2y-cz),\qquad
 q_z=bc(2z-y).
\]

\subsection{A coordinate proof valid in every characteristic}

\begin{theorem}[The exact smoothness open]
\label{cp:thm-smooth-conic-open}
The morphism \(C\to\operatorname{Spec} A\) is smooth of relative dimension one
exactly when
\[
 (a_0+2)(a_1+2)(a_0+a_1)=bcd
\]
is a unit of \(A\). Equivalently, the explicitly defined polynomial
\(\Delta=-b^2cd\) is a unit.
\end{theorem}

\paragraph{Proof idea.}
An integral change of the three coordinates makes two polar equations
single coordinates. The remaining polar equation and the conic equation
force the last coordinate nilpotent whenever the three indicated factors
are units. Thus the conic has a Jacobian chart at every point. When any
factor vanishes in a residue field, an explicit rational point of that
fiber has a two-dimensional tangent space.

\begin{proof}\leavevmode\phantomsection
\label{cp:thm-smooth-conic-open:proof}
First suppose that \(s=bcd\) is a unit. Each factor is then a
unit, with the explicit inverses
\[
 b^{-1}=cds^{-1},\qquad c^{-1}=bds^{-1},\qquad
 d^{-1}=bcs^{-1}.
\]
Make the following change of coordinates over \(A\):
\[
 r=-x+2y-cz,\qquad h=2z-y,\qquad t=z.
\]
Its matrix and inverse are
\[
 \begin{pmatrix}-1&2&-c\\0&-1&2\\0&0&1\end{pmatrix},
 \qquad
 x=(4-c)t-2h-r,\quad y=2t-h,\quad z=t.
\]
Substitution in either order gives the starting coordinates; in
particular this is an invertible linear change with determinant one,
over every \(A\). Direct substitution gives the full transformed
polynomial and the old partial derivatives:
\[
 \begin{aligned}
 q={}&r^2+(4-b)h^2+(4-b)rh
       +2drt+4dht+(c-4)dt^2,\\
 q_x={}&-2r+(b-4)h-2dt,\\
 q_y={}&br,\qquad q_z=bch.
 \end{aligned}
\]
These are polynomial identities, including in residue characteristic two.

In the graded quotient by \(q,q_x,q_y,q_z\), the units \(b,c\)
give \(r=h=0\). The remaining equations give
\[
 2dt=0,\qquad (c-4)dt^2=0.
\]
Since \(d\) is a unit, \(2t=0\) and \((c-4)t^2=0\).
The first equality implies \(4t^2=0\), so the second gives
\(ct^2=0\). The unit \(c\) then gives \(t^2=0\).
All three original coordinates are therefore nilpotent in this
quotient. Its projective spectrum is empty: a homogeneous prime
contains every nilpotent and hence contains \(x,y,z\), the irrelevant
ideal. Thus no point of \(C\) has all three partial derivatives
vanishing.

For the relative smoothness conclusion, work at any point in a standard
projective chart, say \(z\ne0\), and dehomogenize to
\(f(X,Y)=q(X,Y,1)\). The identity
\[
 xq_x+yq_y+zq_z=2q
\]
is a polynomial identity over \(A\). At a point of the conic where
\(z\) is nonzero, vanishing of the two dehomogenized partials
\(f_X,f_Y\) would therefore force the third homogeneous partial
to vanish as well. Since that never occurs, one of \(f_X,f_Y\)
is invertible on a neighborhood of the point. The same argument applies
on the other two standard charts.

An affine hypersurface \(A[X,Y]/(f)\) localized where, for example,
\(f_X\) is invertible is an étale algebra over \(A[Y]\).
The underlying lifting calculation is explicit: for a square-zero
extension and a lift \(x\) of a root, its error \(f(x,y)\)
is removed by replacing \(x\) by
\(x-f(x,y)/f_X(x,y)\); Taylor expansion has no remaining term
because the square of the error ideal is zero. Invertibility of the
same derivative gives uniqueness of the correction. This is the
Jacobian presentation of an étale map, followed by the affine line
over \(A\). Hence every one of the neighborhoods just found is
smooth of relative dimension one over \(A\). They cover \(C\).

Conversely, suppose \(bcd\) is not a unit. Its proper principal
ideal lies in a maximal ideal \(\mathfrak m\), and in the residue
field \(k=A/\mathfrak m\) at least one of \(b,c,d\) vanishes.
The following explicit points of the projective fiber are singular:
\[
 \begin{array}{c|c|c}
 \text{vanishing factor}&\text{point}&\text{verification}\\\hline
 b=0 &[0:1:0]&q=x^2\\
 c=0 &[0:0:1]&q=x^2+by^2-bxy\\
 d=0 &[b:2:1]&\begin{gathered}q(b,2,1)=-bd,\\
 (q_x,q_y,q_z)(b,2,1)=(0,-bd,0).\end{gathered}
 \end{array}
\]
All entries are equations in \(k\); the indicated points are valid
in every characteristic. In the first case, the affine chart \(y=1\)
has equation \(X^2=0\) at \((0,0)\). In the second, the chart
\(z=1\) has equation \(X^2+bY^2-bXY=0\) at \((0,0)\).
In the third, translate the coordinates in the chart \(z=1\) by
\(x=b+X\), \(y=2+Y\). Since \(d=0\), its equation is again
\(X^2+bY^2-bXY=0\). Each is a nonzero polynomial with no constant
or linear term and with coefficient one on \(X^2\).

At its origin the cotangent space consequently has independent classes
of \(X,Y\) and dimension two. The local hypersurface has dimension
one, since a nonzero principal equation in the two-variable polynomial
ring over a field has codimension one. In particular its tangent space
cannot be that of a smooth relative curve, which has dimension one.
Thus this fiber is not smooth of relative dimension one. Smoothness is
preserved under base change, so the original morphism is not smooth of
relative dimension one either.

Finally, a product in a commutative ring is a unit exactly when each
factor is a unit. The displayed \(\Delta=-b^2cd\) is therefore
a unit exactly when \(bcd\) is a unit. This proves both asserted
versions of the criterion.
\end{proof}

\subsection{The relation to the polar pairing, including characteristic two}

The polar map is an isomorphism exactly when \(2\Delta\) is
a unit. In one direction the determinant of an inverse proves this
necessity; in the other the inverse is the adjugate matrix divided by
\(\det B\). Thus its isomorphism locus is exactly the intersection
of the smoothness open with the open where \(2\) is invertible.
This follows from the actual determinant map, without substituting a
polar condition for the proved conic criterion.

The characteristic-two coordinates describe the remaining relation
directly. Suppose \(2=0\) in \(A\) and \(b\) is a unit. Use
\[
 u=x-cz,\qquad v=y,\qquad w=z,
 \qquad x=u+cw,\quad y=v,\quad z=w.
\]
The two displayed maps are inverse triangular linear maps with
determinant one. In these coordinates the quadratic and polar map are
\[
 q=u^2+bv^2+buv+c(b+c)w^2,
 \qquad
 B'=\begin{pmatrix}0&b&0\\b&0&0\\0&0&0\end{pmatrix}.
\]
Consequently the polar radical is exactly \(Aw\), which maps in
the original basis to the free line generated by \((c,0,1)\).
The restriction of \(q\) to that line is
\[
 q(cw,0,w)=c(b+c)w^2=cdw^2.
\]
The last equality uses the exact characteristic-two identity
\(d=b+c-4=b+c\). The projective scheme on which the conic and
all polar equations vanish is therefore
\[
 \operatorname{Proj}(A[w]/(cdw^2))\cong\operatorname{Spec}(A/(cd)).
\]
To verify this isomorphism, the projective spectrum has the single
chart \(w\ne0\); after inverting \(w\), the relation is \(cd=0\),
and the degree-zero part is exactly \(A/(cd)\). This gives an
explicit description of the characteristic-two singular locus. It is
empty exactly when \(cd\) is a unit, in agreement with the theorem
on the open where \(b\) is a unit. The polar radical line itself
has been identified throughout.

There are concrete smooth fibers of this form in characteristic two.
Take
\[
 A=\mathbb F_2[\omega]/(\omega^2+\omega+1),\qquad
 a_0=1,\quad a_1=\omega.
\]
This is a field because the polynomial has no root in \(\mathbb F_2\).
Here \(b=1\), \(c=\omega\), \(d=1+\omega\), and
\[
 bcd=\omega(1+\omega)=1.
\]
The conic is smooth by the proved criterion. Its polar radical is
the displayed line, and its generator has quadratic value
\(q(\omega,0,1)=\omega^2+\omega=1\). Thus the maps, radical,
and its quadratic value account explicitly for this fiber even though
the polar determinant is zero.

\subsection{The two parameter opens and all localization maps}
\label{cp:subsec-localization-comparison}

Work now in the universal ring
\[
 R=\mathbb Z[a_0,a_1],\qquad
 e=a_0-2,\quad s=bcd,\quad w=bed,\quad t=bced.
\]
The two opens in the question are \(D(w)\) and \(D(s)\).
Their intersection is exactly \(D(t)\): for a prime ideal,
avoidance of both products is equivalent to avoidance of each of
\(b,c,d,e\), which is equivalent to avoidance of \(t\).
Equivalently, their affine coordinate rings on the overlap satisfy
\[
 R_t\cong R_s[e^{-1}]\cong R_w[c^{-1}].
\]
The localization maps from the two opens to the overlap are
\[
 \begin{aligned}
 R_s&\longrightarrow R_t,& s^{-1}&\longmapsto e/t,\\
 R_w&\longrightarrow R_t,& w^{-1}&\longmapsto c/t.
 \end{aligned}
\]
They fix \(a_0,a_1\), hence every element of \(R\). The formulas
are valid since \(t=es=cw\). For the first asserted isomorphism,
the map \(R_t\to R_s[e^{-1}]\) sends
\(t^{-1}\) to \(s^{-1}e^{-1}\); its inverse extends the first
displayed localization map and sends \(e^{-1}\) to \(s/t\).
The two composites fix \(R\), \(s^{-1}\), \(e^{-1}\), and
\(t^{-1}\), by the identities \(t=es\). For the second
isomorphism use \(t^{-1}\mapsto w^{-1}c^{-1}\), with inverse
extending \(w^{-1}\mapsto c/t\) and sending \(c^{-1}\) to
\(w/t\). The same identities prove both composites. The maps
commute over \(R\), so their contravariant maps identify exactly
the common open in \(\operatorname{Spec} R\).

For comparison with the discriminant polynomial, the equality of opens
\(D(s)=D(\Delta)\) also has explicit inverse ring maps. Recall
\(\Delta=-bs\). Define
\[
 \begin{aligned}
 R_s&\longrightarrow R_\Delta,&
 s^{-1}&\longmapsto -b\Delta^{-1},\\
 R_\Delta&\longrightarrow R_s,&
 \Delta^{-1}&\longmapsto -cds^{-2}.
 \end{aligned}
\]
The second image is the inverse of \(-b^2cd\), since
\(s^2=b^2c^2d^2\). On \(s^{-1}\), their composite gives
\(bcds^{-2}=s^{-1}\). On \(\Delta^{-1}\), the other composite
gives \(-b^2cd\Delta^{-2}=\Delta^{-1}\). Both fix \(R\),
so these are inverse isomorphisms. Likewise
\(R_{2\Delta}\cong R_\Delta[1/2]\): the forward map sends
\((2\Delta)^{-1}\) to \((1/2)\Delta^{-1}\), and the reverse
maps send \(1/2\) to \(\Delta(2\Delta)^{-1}\) and
\(\Delta^{-1}\) to \(2(2\Delta)^{-1}\). These identities
give the localization form of the polar-map relation above.

Finally the two parameter opens contain different rational points in
both directions. The following evaluations are homomorphisms
\(R\to\mathbb Q\):
\[
 \begin{array}{c|c|c|c|c|c|c}
 (a_0,a_1)&b&c&d&e&w&s\\\hline
 (0,-2)&2&0&-2&-2&8&0\\
 (2,0)&4&2&2&0&0&16.
 \end{array}
\]
The first extends to \(R_w\) by \(w^{-1}\mapsto1/8\), and
cannot extend to \(R_s\), because its image of \(s\) is zero.
Its conic has the explicit singular point \([0:0:1]\), as in
the \(c=0\) case above. The second extends to \(R_s\) by
\(s^{-1}\mapsto1/16\), and cannot extend to \(R_w\). Its
conic is smooth by the theorem. Thus neither open contains the other;
the displayed evaluations and their localization extensions witness
each failure directly.

\paragraph{Scope of the source repair.}
The criterion just proved supplies the factor
\(\alpha_1+2\) in the displayed quadratic condition on physical
page~7. It also recovers the product printed on scans~5
and~8. The opening paragraph of page~7 explicitly discusses the
residual-characteristic restriction in its preceding angle
calculation; the proof here uses integral coordinates and computes
characteristic two directly. The classification of the marked actions requires
a further argument, given below. The source finding is on
p.~\pageref{cp:sf-parameter-factor}.

\subsection{Recovering the three involutions from two rotations}
\label{cp:marked-action}

Why should the smoothness of a quadratic equation classify an
action on a conic? The conic by itself forgets the three
reflections. We will recover their ordered directions in the
trace-zero part of a quaternion algebra. The same calculation
explains why the conic may fail to have a point even when both
parameters belong to the ground field.

On scan~5 of \citet{GrothCote85}, take three marked generators
\(t_0,t_1,t_2\) with
\[
 t_0^2=t_1^2=t_2^2=(t_0t_2)^2=1,\qquad
 r_0=t_0t_1,\quad r_1=t_1t_2.
\]
Write \(\mathbb G_2\) for the group with this presentation,
as on scan~6. The target \(G\) may be any form of \(\PGL_2\)
over a scheme \(S\). We write the same letters for the images
in \(G(S)\). The invariant of a projectivity, computed with
any local matrix representative \(M\), is
\begin{equation}\label{cp:projective-trace}
 A([M])=\frac{\operatorname{tr}(M)^2}{\det M}-2 .
\end{equation}
It is unchanged by scaling or conjugation, so it descends by
Proposition~\ref{cd:prop-frames}. For eigenvalue ratio \(\lambda\)
it is \(\lambda+\lambda^{-1}\). For the quotient and the
limits of this invariant see \S\ref{cp:one}.
We take the second invariant
on scan~5, line~20, to refer to \(r_1\), following the two
products in lines~1--2 and the discussion on scan~6
\citep[K85-01, S05]{IVClassNotes85}.

\begin{theorem}[Two rotations on a conic]\label{cp:two-rotations}
Require on every geometric fiber
\[
       r_0^2\ne1,\qquad r_1^2\ne1,\qquad r_0r_1\ne r_1r_0 .
\]
The groupoid of pairs \((G,\mathbb G_2\to G(S))\) satisfying
these conditions, with isomorphisms preserving the three marks,
is equivalent via \(a_i=A(r_i)\) to the discrete groupoid
of sections \((a_0,a_1)\) of the open
\[
 D\big((a_0+2)(a_1+2)(a_0+a_1)\big)
      \subset\mathbb A^2_{\mathbb Z}.
\]
For a quotient of \(\mathbb G_2\) the functor is fully faithful.
Its image consists of the parameters for which the reconstructed
projectivities satisfy the additional relations over \(S\).
\end{theorem}

\paragraph{Where descent enters.}
For a fixed matrix group the algebra generated by a representation
distinguishes types of representations, as in
\citet[Introduction, absolutely irreducible representations]{IVNakamotoDegree}.
Here the algebra itself may be a form of a matrix algebra.
Even for a finite quotient, representing the homomorphisms into
a fixed group over a field, as in
\citet[Theorem~1.1]{IVCotnerHom}, leaves the changes of frame to
be determined. Compare \citet[items~3--5, problem~1]{IVDossier85}.

For this question the argument in \citep[Lemmas~62.1--62.2 and the normal form,
pp.~314--316]{Hua2026} gives the matrix identities, scalar
centralizer and a model after adjoining a quadratic root.
See also \citep[pp.~369--371, Theorem~66.4 and the scope on
p.~376]{IVHuaFourth}. The proof of conjugacy there over a field
uses such a root in the field. We use the algebra of the two
trace-one lifts in \citet[integral classification and proof]{IVProjectiveTriples}.
It records exactly which model descends. This will give a
unique isomorphism even over a nonreduced base.

\begin{proof}\label{cp:two-rotations:proof}
Write \(b=a_0+2,\ c=a_1+2\), as for the quadratic above.
For a point of the open put
\[
 u=1/b,\qquad v=1/c,\qquad
 \delta=u+v-4uv=(a_0+a_1)/(bc).
\]
Take the algebra \(B\) on two generators with relations
\begin{equation}\label{cp:rotation-algebra}
 X^2=X-u,\qquad Y^2=Y-v,\qquad YX=X+Y-1-XY .
\end{equation}
It is Azumaya with basis \(1,X,Y,XY\). Indeed these elements
span by moving each \(Y\) past each \(X\) and reducing squares.
Over the finite free faithfully flat extension adjoining a root
\(z\) of \(z^2-z+v=0\), use the matrices
\[
 X=\begin{pmatrix}0&-u\\1&1\end{pmatrix},\qquad
 Y=\begin{pmatrix}z&z-1\\0&1-z\end{pmatrix}.
\]
They satisfy the relations. Listing entries row by row as
columns, the determinant of \(1,X,Y,XY\) is \(-\delta\).
This gives a matrix algebra after the extension and proves
the basis assertion before it.

Write \(\operatorname{tr}\) and \(N\) for reduced trace and norm.
The following identities follow by multiplying in this basis.
\[
 \begin{gathered}
  \operatorname{tr}X=\operatorname{tr}Y=1,\quad
  N(X)=u,\quad N(Y)=v,\quad \operatorname{tr}(XY)=0,\\
  T=XY-YX=2XY-X-Y+1,\qquad T^2=\delta,\\
  \operatorname{tr}T=\operatorname{tr}(XT)=\operatorname{tr}(TY)=0 .
 \end{gathered}
\]
In \(G=\operatorname{PGL}_1(B)\) take
\[
              t_0=[XT],\qquad t_1=[T],\qquad t_2=[TY].
\]
The outer product is \([XY]\). These four classes square
to one by trace zero. The rotations are \([X],[Y]\).
Their squares are nonscalar on every fiber by
\eqref{cp:rotation-algebra} and the basis assertion. If their
classes commuted on a fiber, conjugation would carry \(Y\)
to a scalar multiple of itself. Trace one forces the scalar
to be one, whereas \(T\) is invertible. This gives a point
of the required groupoid with the prescribed parameters.

Conversely, work locally in a matrix algebra for \(G\) and lift
the three marks to invertible matrices \(U_0,U_1,U_2\). Each
is nonscalar in every fiber by the conditions on the adjacent
squares. The same holds for \(U_0U_2\), since \(t_0t_2=1\)
would give \(r_1=r_0^{-1}\). Their projective squares are one
over the base. Cayley--Hamilton thus gives trace zero over
the base as well. Indeed their classes modulo scalars are
locally part of a basis, so a scalar annihilating such a
class is zero.

Put \(c_0=\operatorname{tr}(U_0U_1)\) and
\(c_1=\operatorname{tr}(U_1U_2)\). Both are units, since a
zero trace in a fiber would give a scalar square there.
Consequently
\[
       X=U_0U_1/c_0,\qquad Y=U_1U_2/c_1
\]
are intrinsic lifts of the rotations, of trace one and norms
\(1/b,1/c\). In particular \(b,c\) are units. The product
\(XY\) has trace zero, since \(U_1^2\) is scalar. Polarizing
Cayley--Hamilton gives the last relation in
\eqref{cp:rotation-algebra}. To check the remaining unit use
\[
 c_0c_1(XY-YX)
      =\operatorname{tr}(U_1U_0U_2)\,U_1 .
\]
Indeed \(U_2U_0=-U_0U_2\) by trace zero of the outer product.
The left side becomes the anticommutator of \(U_0U_2\) and
\(U_1\), multiplied on the right by \(U_1\). This is the
commutator identity in \citep[Lemma~66.1]{IVHuaFourth}, with
the order of the factors in the trace specified. Its coefficient
is nonzero in every fiber by noncommutation. Hence \(T\)
and \(\delta=T^2\) are units. The resulting unital map from
\(B\) to the given degree-two Azumaya algebra is an isomorphism.
On each geometric fiber it is a unital map between two
matrix algebras of the same size, hence an isomorphism by simplicity.

Finally \(U_1\) gives the class of \(T\) by that very identity.
The products recover the other two marks. Every intertwining
isomorphism of the projective groups comes from an algebra
isomorphism by Proposition~\ref{cd:prop-frames}. It must
preserve \(X,Y\), so is unique. The local identifications
therefore agree on overlaps and descend. A quotient merely
requires that each extra word evaluate to the identity.
\end{proof}

What happens if we retain only \(t_0,t_1\)?
The single rotation no longer determines a marked pair up to
unique isomorphism. The missing data are described in
Theorem~\ref{qci:dihedral-pair}. An example over \(\mathbb Q\)
is on p.~\pageref{qci:dihedral-field}.

\paragraph{The reflection basis.}\phantomsection
\label{cp:reflection-basis}%
We can now make the passage to the pinned figure on scan~6
without introducing angles. The three reflection vectors in
the trace kernel \(B^0\) are
\[
           e_0=XT,\qquad e_1=-T,\qquad e_2=cTY .
\]
In the basis \(1-2X,Y-X,XY\) of \(B^0\) their columns are
\[
 \begin{pmatrix}
 u&-1&1\\
 -2u&1&0\\
 1&-2&c
 \end{pmatrix},
 \qquad \det=-c\delta .
\]
For example \(XT=XY+u-2uY\) and \(TY=XY+v-2vX\).
The reduced norm in this frame is
\begin{equation}\label{cp:frame-norm}
 N(xe_0+ye_1+ze_2)=-u\delta
       (x^2+by^2+bcz^2-bxy-bcyz).
\end{equation}
Indeed \(N(T)=-\delta\), and on the trace kernel the polar
pairing is \(-\operatorname{tr}(ef)\). The adjacent products
are \(-\delta X,-c\delta Y\) and the outer product is
\(c\delta XY\). This gives all six coefficients, including the
two minus signs inside the parentheses.

The zero conic of this norm is the conic of the ambient group.
In a matrix frame the line spanned by a nonzero trace-zero
rank-one matrix determines its common image and kernel line.
The inverse sends a line \(L\subset V\) in a rank-two bundle
to the line \(\operatorname{Hom}(V/L,L)\subset\operatorname{End}(V)\).
These are inverse also on families. Locally a unit entry
and determinant zero give rank one, and Cayley--Hamilton
gives square zero. Both descriptions respect changes of frame.

For \(e\in B^0\) of invertible norm, conjugation on \(B^0\) is
\[
        Z\longmapsto -Z+\frac{B_N(e,Z)}{N(e)}e ,
\]
where \(B_N\) is the polar form. This follows from
\(eZ+Ze=-B_N(e,Z)\) and \(e^2=-N(e)\).
Projectively these are the reflections of
p.~\pageref{rf:conic-frame} with rows
\((-2,b,0),(1,-2,c),(0,1,-2)\). Thus the normalization there
recovers the affine flag for the universal group. Its uniqueness
is the one in Proposition~\ref{rf:prop-ring-pinned}.
A relation imposed only projectively still has to be tested
on the affine realization if one wants an action of that
quotient there.

On scan~6 the squared polar product of two adjacent vectors
divided by the product of their norms is \(4\cos^2\theta_i\)
in angle notation. By \eqref{cp:frame-norm} the same ratio
is \(b\) or \(c\). Subtracting two recovers
\eqref{cp:projective-trace}. This proves the invariant identity
through characteristic two, the point raised at the start of
scan~7. For the limits of the angle argument see
\citet[K85-01, U06--U07 and S07]{IVClassNotes85} and
the reading by Claude Opus~5.5.

\subsection{Which orders do the two parameters prescribe?}
\label{cp:orders}

For either rotation write \(a=A(r)\), let \(M\) be its
trace-one lift and put \(d=N(M)=1/(a+2)\). We want
\(r^n=1\) \emph{over the base} and order exactly \(n\)
in every geometric fiber. The distinction in lines~18--25
of scan~8 is essential
\citep[scans~7--8]{GrothCote85}.
For example take \(a=-1+\epsilon\) over
\(\mathbb F_3[\epsilon]/(\epsilon^2)\), with the other
parameter \(0\). All three factors of the open are units.
Here \(d=1-\epsilon\) and \(M^3=(1-d)M-d\).
The reduction has projective order three, but
\(\epsilon M\) is nonscalar, since \(1,M\) belong to a basis.

The recurrence for the matrix powers in
\citep[pp.~316--317]{Hua2026} is identified with the
cyclotomic product for all \(n\) in
\citep[pp.~371--373]{IVHuaFourth}. Here we can use it even
at \(a=2\), because the basis in Theorem~\ref{cp:two-rotations}
already guarantees that \(M\) is nowhere scalar.
With \(F_n\) as in \eqref{rf:eq-period-recurrence}, the
coefficient of \(M\) in \(M^n\) is
\[
     d^{\lfloor(n-1)/2\rfloor}F_n(a),\qquad n\geq1.
\]
Indeed the coefficients start with \(1,1\) and each next
coefficient is the last minus \(d\) times the preceding one.
After removing the indicated powers of \(d\), the recurrences are
\[
 F_{2j+2}=F_{2j+1}-F_{2j},\qquad
 F_{2j+3}=(a+2)F_{2j+2}-F_{2j+1}
\]
at \(a\), directly from the definition for \(j\geq1\).
Thus the order condition for \(n\geq3\) amounts to \(F_n(a)=0\)
and \(F_m(a)\) a unit for each proper positive divisor \(m\)
of \(n\). This is the same localization as for the affine
polygon in Theorem~\ref{rf:thm-period-rings}, now with
\(a+2\) invertible.

Here is the effect of this last restriction. At a geometric point
a projectivity of finite order either has distinct eigenlines
and order prime to the residue characteristic, or is a nonidentity
unipotent of order the residue characteristic. This follows by
putting a representative in Jordan form. For composite \(n\),
exact order therefore forces \(n\) invertible. When \(n\) is
invertible, \(\Psi_n(a)=0\) forces the eigenvalue ratio in each
fiber to be a primitive \(n\)-th root by
\eqref{rf:eq-period-trace}, since \(T^n-1\) is separable there.
It also kills \(F_n(a)\) over the base by
\eqref{rf:eq-period-factorization}. Conversely, every factor
\(\Psi_m(a)\) for \(m\mid n,\ 3\leq m<n\) divides a unit
\(F_m(a)\) under the exact-order condition. Cancelling these
units gives \(\Psi_n(a)=0\) over the base. For odd prime \(n\)
we have \(F_n=\Psi_n\) and no lower test except \(F_1=1\).
No inversion of that prime is needed.

This proves the corollary for the two prescribed finite orders
with the qualification in the margin of scan~7
\citep[item~6]{IVDossier85}. To see the danger in omitting it,
take \(n=15\) in characteristic three. Then
\(\Psi_{15}(U)=(U^2+U-1)^2\) after reduction. Take a root \(a\)
and the other parameter \(0\) over \(\mathbb F_9\). The open
condition holds and the rotation has order five
\citep[orders and cyclotomic parameters]{IVProjectiveTriples}.
Omitting a power relation leaves a rotation unrestricted.
To prescribe infinite order on all fibers one must exclude
every finite order there. For the corresponding tests on
a single section, including the distinction between an
element and its central quotient, see
Theorem~\ref{cp:exact}.
For the orders possible when the open condition fails,
see \S\ref{cp:degeneration}.

\subsection{Three finite groups on the conic}
\label{cp:finite-groups}

In the three examples on scans~9--11 of
\citet{GrothCote85} the full reflection group has order
\(24,48\) or \(120\). The group acting faithfully on the conic
has order \(24,24\) or \(60\). The two occurrences of \(24\)
have a common explanation. The last case raises a different
question. Can one distinguish the two classes of five-cycles
when the two roots of the parameter equation come together?

We follow the specializations by GPT-6 Astra in Pro mode
\citep[lines 214--273]{IVProjectiveTriples}. Compare its
earlier questions \citep[items 7--8 and 65, problem 2]{IVDossier85}
and the readings by Claude Opus~5.5.
We will need to know which elements are marked, even when
the abstract image is familiar.

\paragraph{The presentations.}\phantomsection
\label{cp:finite-markings}%
Impose \(r_0^p=r_1^q=1\) on \(\mathbb G_2\), writing
\(\Gamma_{p,q}\) for the quotient. The table gives the
projections of \(t_0,t_1,t_2\) onto the permutation factor.
In each row with a factor \(C_2\), send all three generators
to its nonidentity element.
\[
\begin{array}{c|c|ccc}
(p,q)&\Gamma_{p,q}& t_0&t_1&t_2\\ \hline
(3,3)&S_4 &(12)&(23)&(34)\\
(4,3)&C_2\times S_4 &(12)(34)&(23)&(12)\\
(3,5)&C_2\times A_5 &(12)(34)&(12)(35)&(13)(24)
\end{array}
\]

Here is a short check of the presentations. Take the flags
of a tetrahedron, a cube and an icosahedron respectively.
Changing just the vertex, the edge or the face crosses a side
of a triangle of the barycentric subdivision of the boundary.
The three changes satisfy the indicated relations. They act
transitively, and a word returning to the starting triangle
is a closed path in the dual cellulation of the sphere. Its
backtracks give the squares of the generators and its face
boundaries give precisely the rank-two relations, of lengths
\(2p,2q,4\). Simple connectivity kills the word. There are
four flags per edge, giving the three asserted orders.

The displayed permutations satisfy the relations. In the
first two rows they generate \(S_4\), since one can recover
the adjacent transpositions. The second row cannot give the
graph of a character of \(S_4\), since a double transposition
maps nontrivially to \(C_2\). The products in the last row
have orders three and five. The subgroup they generate in
\(A_5\) has order divisible by fifteen. Order fifteen would
force a cyclic group by the Sylow theorems, and index two
is excluded by simplicity. Thus the even words already give
the whole \(A_5\), proving the last identification.

In particular \(A_5\) has the presentation
\[
             s^2=p_5^5=(sp_5)^3=1 .
\]
Indeed the even subgroup is generated by \(r_0,r_1\) with
relations \(r_0^3=r_1^5=(r_0r_1)^2=1\). These suffice because
simultaneously inverting both generators preserves the
relations, and adjoining an involution \(t_1\) acting in this
way recovers the original presentation by
\(t_0=r_0t_1,\ t_2=t_1r_1\). Take
\(s=r_0r_1,\ p_5=r_1^{-1}\).

\paragraph{The two actions of the symmetric group.}\phantomsection
\label{cp:symmetric-cases}%
Require the orders in the table and noncommutation on every
geometric fiber, with the power relations over the base.
In the first two rows the
parameters are respectively \((-1,-1)\) and \((0,-1)\) by
\S\ref{cp:orders}. In both cases the product of the three
factors of the open is \(-2\). Thus over \(S\) there is one
pair up to unique isomorphism if two is invertible, and none
otherwise. This is the sign left free on scan~9, line~23
\citep[K85-01, M09 and U10]{IVClassNotes85}.

Every proper quotient of \(S_4\) factors through \(S_3\),
since every nontrivial normal subgroup contains the normal
Klein four. In the first row the two products would then
lie in one cyclic subgroup of order three. In the second
row \(C_2\times S_3\) has no element of order four.
Consequently the restriction to \(S_4\) is faithful on each
fiber. Conversely such faithfulness gives the first row's
orders and noncommutation. In the second row restrict to
the faithful \(S_4\) and use the first row. Its centralizer
is trivial even over the base, since conjugation would give
an automorphism of the marked pair and \(G\) has trivial
center. Hence the central factor dies. The projected
permutations in the table now give the required orders
and noncommutation. This proves both versions of the
nonfactorization test on scan~10. The reference there to
case A means the first row. The second choice of generators
changes the orders but gives the same underlying subgroup.

Over a \emph{field} of characteristic two every map in
either row factors through the corresponding quotient
by the Klein four. Indeed there is no projectivity of order
four even after extending the field to its algebraic closure.
Only in the first row does this force the rotations to commute.
In the second, project onto \(S_3\) and use
\(S_3=\PGL_2(\mathbb F_2)\). The images are a transposition
and a three-cycle. Thus \(r_0^2=1\) there, and commutation
would be too strong a reading of the insertion at line~19.
The cancelled discussion of composite orders at the start
of scan~9 is covered by \S\ref{cp:orders}. The target of the
cancelled marginal doubt at line~27 is uncertain
\citep[items 14--15, 26 and 33]{IVDossier85}.

\begin{theorem}[Marked icosahedral subgroups]\label{cp:golden}
Fix a five-cycle \(\pi\) in \(A_5\). For any scheme \(S\),
allow \(G\) to vary among forms of \(\PGL_{2,S}\).
The groupoid of pairs \((G,\iota)\) with
\(\iota\colon A_{5,S}\hookrightarrow G\) a monomorphism
is equivalent, by \(a=A(\iota(\pi))\), to the discrete
groupoid of \(S\)-points of
\[
           M=\Spec\mathbb Z[a]/(a^2+a-1).
\]
One obtains the same groupoid with \(C_2\times A_5\)
in place of \(A_5\) by requiring a homomorphism nontrivial
on the alternating factor in every geometric fiber.
The central factor then acts trivially.
\end{theorem}
\sourcecredit{\citet[scans~11 and~41]{GrothCote85}.
Compare the reading by Claude Opus~5.5
and \citep[Corollary~66.5, p.~376]{IVHuaFourth}, where
the descent and representability are left to prove.
We use the integral proof in
\citet[lines 238--273]{IVProjectiveTriples}.}
\begin{proof}\label{cp:golden:proof}
Relabel the letters so that \(r_1\) projects to \(\pi\).
Simplicity makes fiberwise nontriviality on \(A_5\)
equivalent to fiberwise injectivity there. This is precisely
the monomorphism condition on the constant group. Indeed
the sixty sections of the separated group \(G\) have
pairwise disjoint images as soon as they do on all geometric
fibers. Each section is closed, so their disjoint union
is even a closed immersion.

The products \(r_0,r_1\) belong to \(A_5\), have orders
three and five, and do not commute. An embedding extends
to the product by ignoring \(C_2\). Conversely, the
centralizer of the marked action with this trivial extension
is trivial by Theorem~\ref{cp:two-rotations}. This leaves
no other extension. In the reverse construction from an
admissible triple of orders three and five, its restriction
to \(A_5\) is already nontrivial on every fiber because
\(r_1\) has order five there.

It remains to identify the admissible parameters. By
\S\ref{cp:orders} the equations over the base are
\(a_0=-1,\ a_1=a,\ a^2+a-1=0\). There is no further
localization, since
\[
          (a+2)(1-a)=1,\qquad (a-1)(-a-2)=1 .
\]
Thus the product in Theorem~\ref{cp:two-rotations} is
\(-1\). Its construction over \(M\) supplies the universal
pair, with uniqueness of the isomorphism after every base
change.
\end{proof}

The two products are the norm computations on scan~11,
lines~3--5. In reading the last two lines of that scan
we take the condition to be nontriviality on every fiber,
as specified by line~10 and the margin of scan~41
\citep[K85-01, U11, S11a--b, M11 and K85-03, P41]{IVClassNotes85}.
Thus the instruction in the margin of scan~11 to suppress
the factor of order two has a precise sense.

\paragraph{Changing the five-cycle.}\phantomsection
\label{cp:golden-outer}%
Conjugation identifies \(S_5\) with
\(\operatorname{Aut}(A_5)\), and a permutation of odd sign
takes \(\pi\) to a conjugate under \(A_5\) of \(\pi^2\).
See pp.~\pageref{prof:normalizer-classes}
and~\pageref{prof:missing-335} for the elementary group
arguments. Thus the inner automorphisms fix \(a\), and the
outer ones send it to
\[
            A(\iota(\pi)^2)=a^2-2=-1-a=-1/a .
\]
The first equality follows from the trace of the square of
a two by two matrix \citep[pp.~373--374]{IVHuaFourth}.
The last two are the identities on scan~41
\citep[K85-03, R41]{IVClassNotes85}. For a family of
automorphisms, apply this rule on the two open and closed
parts distinguished by the sign.

An automorphism of \(A_5\) is induced by a normalizing
projectivity exactly when it fixes the parameter. Indeed,
an isomorphism of the two marked pairs is unique, and
every automorphism of \(G\) is inner by
Proposition~\ref{cd:prop-frames}. Away from five the two
values differ by the unit \(2a+1\), whose square is five.
Over \(\mathbb F_5\) there is just one value, \(a=2\),
and all automorphisms occur. But over
\(\mathbb F_5[\epsilon]/(\epsilon^2)\) the two values
\(2+\epsilon\) and \(2-\epsilon\) are distinct and
interchanged. An odd automorphism on the special fiber
therefore does not lift as a normalizer of the pair with
parameter \(2+\epsilon\). The conic itself is smooth
throughout, by the unit calculation in the proof.

\subsection{Which icosahedral actions are split?}
\label{cp:golden-field}

There are three choices on scan~38 of \citet{GrothCote85}.
One can ask for a constant subgroup, prescribe the ambient
projective line, or forget the names of the elements of
the subgroup. Keeping these choices separate also explains
the marginal request to check the condition on fifth roots
\citep[K85-03, P38 and Q38]{IVClassNotes85}.

\paragraph{The field of definition.}
In characteristic zero the constant group embeds in some
form precisely when \(5\) is a square in the field, by
Theorem~\ref{cp:golden}. For the split line the additional
condition is that \(-1\) be a sum of two squares
\citep[Proposition~1.1(2)--(3)]{BeauvillePGL2010}.
In Beauville's argument the invariant ternary form for the
tetrahedral subgroup is \(x^2+y^2+z^2\) up to scale.
The conic is split precisely when this form is isotropic.
A root \(a\) supplies the icosahedral coordinates, with
\(1+a\) satisfying \(X^2-X-1=0\). For \(S_4\) alone
only the condition on the ternary form remains.

Thus \(\mathbb R\) has both roots but no such action on the
split line. In the other direction
\(\mathbb Q(\sqrt5,i)\) satisfies both tests without containing
a primitive fifth root. Its Galois group is a Klein four,
whereas the fifth cyclotomic field is cyclic of degree four, as noted by Claude Opus~5.5.
The tame criterion also applies over \(\mathbb F_{19}\).
Here \(9^2=5\) and \(1^2+6^2=-1\), while \(5\) does not
divide \(18\) \citep[lines 916--938]{IVProjectiveTriples}.
This settles the necessity question in
\citet[item 63]{IVDossier85}.

For sufficiency of the cyclotomic condition there is a
model over the whole cyclotomic ring. Take the matrices of
\citep[pp.~373--374]{IVHuaFourth}, also in
\citep[p.~318]{Hua2026},
\[
 S_0=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 P=\begin{pmatrix}\zeta&1\\0&\zeta^4\end{pmatrix},
 \qquad 1+\zeta+\zeta^2+\zeta^3+\zeta^4=0 .
\]
Both determinants are one. The product has trace one, so
\((S_0P)^3=S_0^2=-I\). The upper right entry of \(P^5\)
is the sum of the five powers of \(\zeta\) in a different
order, so \(P^5=I\). The presentation on
p.~\pageref{cp:finite-markings} and the unit entry of
\(P\) give a nontrivial homomorphism on every fiber, hence
an embedding. Its invariant is
\(A([P])=\zeta^2+\zeta^3\). The same proof works when
\(\zeta=1\) in characteristic five.

\paragraph{The three exceptional characteristics.}\phantomsection
\label{cp:golden-small}%
For the split line, compare \citet[proofs of Theorems A and D
and the characteristic-five proposition in \S4.7]{IVFaberIrregular}
and \citet[lines 466--493]{IVProjectiveTriples}.
A root of the parameter equation is necessary in every
case. Here it already suffices.

In characteristic two a root generates \(\mathbb F_4\).
The group \(\PGL_2(\mathbb F_4)\) acts faithfully on five
points and has order \(60\), hence is \(A_5\).
Its point stabilizer acts on the four affine points by
\(z\mapsto uz+v\), with \(u\ne0\). This group of order
twelve is \(A_4\). For the action by conjugation on twelve
matrices see Remark~\ref{rf:rem-ring-known-specializations}
and Table~\ref{rf:tab-small-four}.

In characteristic three a root \(a\) generates
\(\mathbb F_9\). Faber's two matrices in the proof of
Theorem~A are
\[
 L=\begin{pmatrix}a+1&-1\\1&1\end{pmatrix},
 \qquad J=\begin{pmatrix}-1&0\\0&1\end{pmatrix}.
\]
The trace and determinant of \(L\) both equal \(a+2\),
so \(A([L])=a\). As \(L\) is nonscalar, the fifth-power
calculation of \citep[Lemma~66.3]{IVHuaFourth} gives order
five. Since \(a^2=-(a+2)\) here, the squared trace of
\(LJ\) equals its determinant. Thus \([LJ]\) has order
three and \([J]\) order two. Again the presentation
identifies the image.

In characteristic five use the preceding cyclotomic matrices
at \(\zeta=1\). The image lies in \(\PSL_2(\mathbb F_5)\),
so equals it by order. This distinction matters in using the
finite-field discussion in the proof of Theorem~D of
\citet{IVFaberIrregular}. The subgroup identified in its
characteristic-five proposition has order \(60\), whereas
\(\PGL_2(\mathbb F_5)\) has order \(120\).
The larger group normalizes it and realizes the outer
automorphism, in agreement with p.~\pageref{cp:golden-outer}.

\paragraph{Forgetting the marking.}\phantomsection
\label{cp:golden-descent}%
Over a \(\mathbb Q\)-scheme \(S\), consider a subgroup
\(\Gamma\subset G\) which is a form of \(A_5\), with
\(G\) still allowed to vary. The analogue of the quartic
description on p.~\pageref{og:quartic-descent} is a
five-sheeted finite étale cover \(E\) of \(S\) with a
specified isomorphism
\[
              \operatorname{Or}(E)\ \simeq\ M\times S .
\]
Here \(\operatorname{Or}(E)\) is the double cover of
orderings of the five sheets modulo even permutations.
In this formula the product is over \(\Spec\mathbb Z\).
In particular the orientation cover need not be trivial.

Indeed, the markings \(A_{5,S}\simeq\Gamma\) form a right
\(S_5\)-torsor under precomposition. This is the torsor of
orderings of \(E\) for the associated five-sheeted cover.
Evaluation at \(\pi\) sends the markings equivariantly to
\(M\), with \(S_5\) acting through the sign. Since the two
roots are distinct over \(\mathbb Q\), the map identifies
the two double covers. Conversely, order the sheets locally
and use the indicated root to construct the marked pair.
When the ordering changes, precompose the marking by the
corresponding automorphism. The new parameter agrees with
the one prescribed by the new ordering. Uniqueness in
Theorem~\ref{cp:golden} gives the transition isomorphisms
and their cocycle identity. Descent is effective for the
affine groups and the inclusion. The same uniqueness descends
isomorphisms of the covers respecting their identifications.
These two constructions are inverse.

For example, take three rational sheets and the conjugate
pair \(\Spec\mathbb Q(\sqrt5)\), ordering the rational
sheets and identifying the remaining two with the roots.
This gives a reference pair \((G_0,\Gamma_0)\) over
\(\mathbb Q\) as required on scan~38. Its automorphism
group is \(\Gamma_0\). Indeed, locally the normalizer
is exactly \(A_5\) by the five-cycle calculation.
All pairs are locally isomorphic to this one, so their
isomorphism torsors are under \(\Gamma_0\).
Over a base equipped with a root we can instead use the
constant reference subgroup. We then obtain the
\(A_5\)-torsors, or oriented five-sheeted covers, of
\citet[lines 940--950]{IVProjectiveTriples}.
It is this last description that uses the choice of a
root on scan~38.

\subsection{When the three involutions preserve a divisor of degree two}
\label{cp:degeneration}

Which marks were excluded from Theorem~\ref{cp:two-rotations}?
Over an algebraically closed field \(k\) they are exactly
those for which the three generators preserve a common
effective divisor of degree two on the conic. They may
exchange its two points. They may also fix a single point
with multiplicity two. We allow a generator to act trivially.
This is the passage from \(\mathbb G_2\) to the two-generator
group on the cover sheet, scan~12 of \citet{GrothCote85}.

Write \(Y\) for the projective line, as in the insertion on
scan~13. The letter also occurs in the reading \(X\)
\citep[K85-01, scans~12--15]{IVClassNotes85}.
An effective divisor of degree two is cut by a unique line
of the plane of the conic, since restriction identifies
linear forms on the plane with binary quadratics. Thus we
can equally ask for an invariant line in that plane. Away
from characteristic two, polarity makes this equivalent
to asking for an invariant point. In characteristic two
every automorphism fixes the nucleus. Indeed in coordinates
\([x^2:xy:y^2]\) the first and last coordinates after a
linear substitution have no \(xy\) term, so
\([0:1:0]\) is always fixed.

\paragraph{The three alternatives.}\phantomsection
\label{cp:three-positions}%
Keep \(t_0,t_1,t_2,r_0,r_1\) from \S\ref{cp:marked-action}.
The condition on the divisor is equivalent to
\[
      r_0^2=1 \qquad\text{or}\qquad
      r_1^2=1 \qquad\text{or}\qquad
      r_0r_1=r_1r_0 .
\]
We follow the disjunction on scan~13, as in the reading by Claude Opus~5.5
and \citet[lines 274--317]{IVProjectiveTriples}.
The preceding wording about two commuting pairs would
ask for more. Over \(\mathbb C\), take \(t_i(z)=c_i/z\)
with \((c_0,c_1,c_2)=(1,2,-1)\). The outer two commute,
and the rotations are the scalings by \(1/2\) and \(-2\).
Only the third alternative holds. Conversely, for the
triple \((-z,1/z,2/z)\) the first alternative holds,
but the rotations \(-1/z,z/2\) do not commute. This
explains the scope of the cancelled condition on the
rotation group \citep[items~1, 9 and~32]{IVDossier85}.

\begin{proof}
A pair of distinct points has stabilizer the normalizer
of a torus, given in suitable coordinates by \(z\mapsto cz\)
and \(z\mapsto c/z\). An involution in the torus is central
in this normalizer. Thus if neither adjacent pair commutes,
all three marks exchange the points, and the rotations
belong to the torus. For a double point use the Borel
subgroup \(z\mapsto az+b\) fixing infinity. In characteristic
two every element of square one is a translation. Otherwise,
if neither adjacent pair commutes, all three marks have
multiplier \(-1\), so the rotations are translations.
In each case we have the disjunction.

Conversely, imposing any one relation on \(\mathbb G_2\)
gives \(D_\infty\times C_2\), where \(C_2\) is cyclic of
order two and \(D_\infty=C_2*C_2\) is the free product
of two groups of order two. In the first
case \(t_0\) commutes with the other generators, and in
the second \(t_2\) does. In the third case
\(\sigma=t_0t_2=r_0r_1\) commutes with the outer marks
and \(t_1\) carries it to
\(r_0^{-1}r_1^{-1}=\sigma^{-1}=\sigma\).
Conversely adjoining a central involution \(\sigma\) to
the free pair \(t_0,t_1\) and putting \(t_2=t_0\sigma\)
gives \(r_1=r_0^{-1}\sigma\), as required.

In particular the image has a cyclic normal subgroup
with abelian quotient, the condition in the margin read
in the direction of the proof on scan~14. This alone
suffices. For a nontrivial cyclic subgroup take the
fixed divisor of a generator. It is intrinsic to the
subgroup and hence invariant, by the calculation on
p.~\pageref{qci:dihedral-divisor}. If the subgroup is
trivial, the image is abelian, and the fixed divisor of
any nonidentity element works. The trivial image preserves
every divisor.
\end{proof}

\paragraph{Which quotients occur?}\phantomsection
\label{cp:dihedral-quotients}%
Put \(D_\infty=\langle s_0,s_1\mid s_0^2=s_1^2=1\rangle\)
and \(u=s_0s_1\). As on scans~15--16 write \(D_0=D_\infty\)
and \(D_i=D_\infty/\langle u^i\rangle\) of order \(2i\)
for \(i>0\). Thus \(D_1=C_2\) and \(D_2=C_2^2\).
Use the alternating words of
Theorem~\ref{io:thm-contour-classification}, also used
in \citet[lines 319--335]{IVProjectiveTriples}.
Each word is uniquely \(u^j\) or \(s_0u^j\), as one sees
by letting \(u\) translate the integers by one and \(s_0\)
negate them.

Intersecting a subgroup with the rotations gives
\(\langle u^i\rangle\) for a unique \(i\geq0\).
If there is any reflection \(s_0u^j\) in the subgroup,
all its reflections form a single coset of this intersection.
This proves the list and its uniqueness, with \(j\) taken
modulo \(i\) and retained as an integer if \(i=0\).
For \(i=0\) the subgroup containing that reflection has
order two. Otherwise it is itself infinite dihedral.
Conjugation by \(u\) subtracts two from the exponent of
a reflection and conjugation by \(s_0\) changes its sign.
Thus the conjugacy classes met are exactly the parities
occurring in \(j+i\mathbb Z\). The subgroup containing
the reflection is normal precisely for \(i=1,2\).
The rotation subgroups are all normal.

Killing the rotation subgroup \(\langle u^i\rangle\)
gives \(D_i\). Killing a normal subgroup containing
a reflection gives the trivial group for \(i=1\)
and \(C_2=D_1\) for \(i=2\). These exhaust the quotients.
For \(D_\infty\times C_2\), the image of the
last factor either belongs to the image of \(D_\infty\)
or adds a direct factor \(C_2\). This proves the second
list on scan~15 including the trivial quotient
\citep[K85-01, U15 and M15]{IVClassNotes85}
\citep[items~10 and~35]{IVDossier85}.
For odd \(i\), \(D_i\times C_2\simeq D_{2i}\), since
the two cyclic rotation factors together form a cyclic
group of order \(2i\) on which the reflection acts by
inversion.

\paragraph{The extra involution.}\phantomsection
\label{cp:dihedral-products}%
We ask for injections of abstract groups into \(\PGL_2(k)\),
with \(k\) still algebraically closed, of characteristic \(p\).
For the tame finite case compare
\citet[Proposition~1.1(1)]{BeauvillePGL2010}.
For the distinction between two fixed points and one see
\citet[\S\S4.1--4.4]{IVFaberIrregular}. We use the tests on
scans~16--17 and~22 of \citet{GrothCote85} as developed in
\citet[items~37, 46 and~48, problem~8]{IVDossier85} and
\citet[lines 336--364]{IVProjectiveTriples}.

For \(i\geq1\), \(D_i\) embeds in characteristic zero.
In positive characteristic it embeds precisely for
\(p\nmid i\) or \(i=p\). Indeed a nonidentity projectivity
is either a scaling in suitable coordinates or conjugate to
\(z\mapsto z+1\), by the two Jordan forms. A finite order
multiplier has order prime to \(p\), while a nontrivial
translation has order \(p\) in positive characteristic.
For a primitive \(i\)-th root \(\zeta\) use the maps
\(z\mapsto\zeta z,\,z\mapsto1/z\). For \(i=p\) odd use
\(z\mapsto z+1,\,z\mapsto-z\). For \(i=p=2\) take the
translations by \(\mathbb F_4\). For \(D_\infty\) the criterion
is the existence of a multiplier of infinite order.
In characteristic zero use \(2\). In positive characteristic
such a multiplier exists exactly when \(k\) is not algebraic
over its prime field.

For the product \(D_i\times C_2\) it remains to consider
the following cases after the odd indices above.
\begin{itemize}
\item For finite even \(i\geq4\) there is no embedding.
A rotation of that order must be a scaling. Its centralizer
consists of scalings, since exchanging the two fixed points
would invert it. A reflection exchanges them. Thus the
only possible extra involution is \(z\mapsto-z\), already
the half turn \(u^{i/2}\).
\item For \(i=2\) the product embeds precisely in
characteristic two. Use translations by \(\mathbb F_8\).
Otherwise a Klein four group is its own centralizer by
Proposition~\ref{rf:prop:klein-normalizer}.
\item For \(i=0\) one needs both an infinite order
multiplier and \(p\ne2\). The same centralizer calculation
applies, but now \(-1\) lies outside the infinite cyclic
subgroup and so supplies the extra factor when \(p\ne2\).
In characteristic two \(\mu_2(k)=\{1\}\).
\end{itemize}
In particular the finite exclusion includes \(i=4\).
The margin on scan~22 singles out \(i=2\). The comparison
sign in the positive case is uncertain, and the argument
breaks off in characteristic two
\citep[K85-02, U1, U4 and S2]{IVClassNotes85}.
For the missing restriction in the infinite case compare
the reading by Claude Opus~5.5.
The two-torsion group scheme of
Theorem~\ref{qci:dihedral-pair} can retain information
invisible on field-valued points.

\paragraph{The torsor of reflections.}\phantomsection
\label{cp:reflection-torsor}%
What if one forgets the action on the conic as well?
Here the central object on scans~39--40 of
\citet{GrothCote85} is the set of reflections. We use
\citet[K85-03, P40 and S39a--S40]{IVClassNotes85},
the reading by Claude Opus~5.5 and
\citet[lines 952--968]{IVProjectiveTriples}.
Take an abelian group \(A\), written additively, and a
left \(A\)-torsor \(T\). In the disjoint union \(A\amalg T\)
the multiplication on \(A\) is its given law. For
\(a\in A\) and \(x,y\in T\), the other three products are
\[
      ax=a\cdot x,\qquad xa=(-a)\cdot x,\qquad
      xy=a\ \Longleftrightarrow\ x=a\cdot y .
\]
In particular \(xy\) is the identity exactly on the
diagonal. For example \(s(us)=u^{-1}\) in \(D_3\).
We read the first rule on scan~39 as retaining addition
on \(A\). On scan~40 we use the groupoid of forms, leaving
the overwritten noun and its agreement undecided
\citep[items~64 and~70--73]{IVDossier85}.

Choosing \(s\in T\) identifies the law with
\(A\rtimes C_2\) for inversion. In particular it is
associative. Conversely, for a split extension with this
action every lift of the nonidentity coset squares to one,
and that coset is such a torsor. The formulas show that
maps over \(C_2\) are precisely homomorphisms on the
rotation groups together with equivariant maps on the
torsors. For sheaves this argument uses a local choice of
\(s\). The extension splits globally exactly when \(T\)
has a section.

If \(A\setminus A[2]\) generates \(A\), we recover \(A\)
as the subgroup generated by all elements of the whole
group whose square is nonidentity. An isomorphism of
the groups must then preserve the two pieces. For cyclic
\(A\) of order \(n\) the condition holds for \(n\geq3\)
and vacuously for \(n=1\), but fails for \(n=2\). In this
last case the three order-two subgroups are permuted by
\(\operatorname{Aut}(D_2)=S_3\).

For \(n\geq3\), fixing a generator \(u\) and a reflection
\(s\) gives the familiar formula
\[
 \operatorname{Aut}(D_n)=
   (\mathbb Z/n)\rtimes(\mathbb Z/n)^\times,\qquad
      u\mapsto u^a,\quad s\mapsto u^b s
\]
with parameters \((b,a)\). On the reflections \(u^j s\)
this is \(j\mapsto aj+b\). Thus forms of the constant
abstract group are equivalently affine lines over the
constant ring \(\mathbb Z/n\), in the sense of torsors
under locally free rank-one modules over that ring.
Indeed the rotations and the reflection torsor descend
by the displayed transition maps, and the three products
reconstruct the group locally and on overlaps. For forms
of a subgroup \emph{in its ambient projective group},
the changes of frame instead come from the normalizer
on p.~\pageref{og:dihedral-pairs}, under the hypotheses
there.

\subsection{What does one trace determine?}
\label{cp:one}

For a single projectivity the identity and the translation
\(z\mapsto z+1\) already have the same invariant. What
remains of the classification by two rotations when we
forget the other rotation? On scans~23--30 of cote~85
Grothendieck asks in turn for the invariant functions, the
conjugacy test and a recognition criterion for translations
\citep{GrothCote85}. We use the quotient calculation and
the example of \citet[lines~525--616]{IVProjectiveTriples}.
For the readings compare the reading by Claude Opus~5.5
and \citet[K85-02, U5--U7]{IVClassNotes85}.

\paragraph{The coordinate and the functions.}
\label{cp:classes}%
For a form of \(\PGL_2\) take \(A\) as in
\eqref{cp:projective-trace}. For a form of
\(\mathrm{SL}_2\) take \(A\) to be the trace in a local
splitting. Both descend since the changes of splitting
are inner (Proposition~\ref{cd:prop-frames}).
On either group over any affine base \(\operatorname{Spec}R\)
the ring of regular conjugation invariants is
\[
                        R[A].
\]
In particular the affine quotient is the line. This is
the rank-one case of \citet[Theorem~4.1]{IVLeeAdjoint}
and \citet[Theorem~4.7]{IVCotnerSpringer}. In Lee's proof
restriction to a maximal torus gives the Weyl invariants
integrally, and comparison modulo each prime keeps the
kernel defining invariants exact under change of base.
Here is a direct proof that also identifies the generator.

For \(\mathrm{GL}_2\) write \(t,d\) for trace and determinant.
Evaluate an invariant at
\(\left(\begin{smallmatrix}0&-d\\1&t\end{smallmatrix}\right)\).
This gives an element of \(R[t,d,d^{-1}]\). It gives
the value everywhere, since on the open where the lower
left entry \(b\) of a matrix \(M\) is a unit we can use
the basis \(e_1,Me_1\). Restriction to this open is
injective on functions, as \(b\) is a nonzerodivisor
even after inverting the determinant. Evaluation at the
companion matrix also proves independence of \(t,d\).
For \(\mathrm{SL}_2\) put \(d=1\). The basis change can
be rescaled to determinant one after adjoining a square
root of a unit, a finite faithfully flat extension.
Here again \(b\) is a nonzerodivisor. Indeed in the
polynomial ring the equation \(\det M-1\) reduces modulo
\(b\) to \(M_{11}M_{22}-1\), a nonzerodivisor. Reducing
a multiple of the equation modulo \(b\) therefore proves
the assertion by cancellation.

For \(\PGL_2\) descend along the scalar torsor. The weights
of \(t,d\) are \(1,2\), so the terms of weight zero give
exactly \(R[t^2/d]=R[A]\). Faithfully flat descent now
gives the formulas for forms of the two groups. Thus the
calculation works also at two, as required for the angle
question on scans~6--7. The passage from two such values
to a marked object uses the basis in
\eqref{cp:reflection-basis} and the open of
Theorem~\ref{cp:two-rotations}
\citep[items~5 and 40, problem~4]{IVDossier85}.

There is a distinction in the very first display on
scan~24. Read literally, the functor of invariant
\emph{functions} on the group has \(R[A]\) as its value
on the affine test above. Even over a field \(k\) this
functor cannot be represented by a scheme. An affine
neighborhood of the point corresponding to the zero
function would carry a universal polynomial of some finite
degree bound \(m\). Every lift of that point to
\(k[\epsilon]/(\epsilon^2)\) factors through this neighborhood,
including the function \(\epsilon A^{m+1}\). This is
impossible. The line in the next display represents the
affine quotient, with \(A\) a function \emph{on the group}.
This is the interpretation via the invariant ring given by Claude Opus~5.5.

\paragraph{Changing the group and taking powers.}
\label{cp:trace-powers}%
A parametrization of a maximal torus gives
\(A=\lambda+\lambda^{-1}\), using
\(\operatorname{diag}(\lambda,1)\) projectively and
\(\operatorname{diag}(\lambda,\lambda^{-1})\) in
\(\mathrm{SL}_2\). The two choices of orientation give
the same expression. A torus map with kernel \(\mu_n\),
\(n\geq1\), factors through \(\lambda\mapsto\lambda^n\)
by fppf descent, since that map is finite faithfully flat
with this kernel. The induced monomorphism is locally
one of the two parametrizations
\citep[Lemma~B.1.3 and Theorem~3.2.6]{Conrad2014Reductive}.
Thus its composite with the power map gives
\[
 G_0=2,\qquad G_1=X,\qquad G_{j+1}=XG_j-G_{j-1},
 \qquad G_n(\lambda+\lambda^{-1})=\lambda^n+\lambda^{-n}.
\]
It follows that \(A(u^n)=G_n(A(u))\) for every section.
Indeed the two functions are invariant and restriction to
the torus is injective by the leading Laurent term.
For the central quotient \(p:\mathrm{SL}_2\to\PGL_2\)
the parameter is squared, hence
\[
             A(p(u))=G_2(A(u))=A(u)^2-2.
\]
Likewise a pseudoreflection with characteristic roots
\(1,\lambda\) induces a projectivity of invariant
\(\lambda+\lambda^{-1}\), by the trace and determinant
formula alone. No diagonalization is needed.

\paragraph{The conjugacy test.}
\label{cp:conjugacy}%
Write \(\alpha=A(u)\). When \(\alpha^2-4\) is invertible,
equality of invariants is equivalent to local conjugacy
for the étale topology. Split the group locally. In the
projective case normalize the matrix to trace one, possible
since \(\alpha+2\) is a unit. The characteristic polynomials
in the two cases are
\[
 \begin{array}{ll}
 \PGL_2 & Z^2-Z+(\alpha+2)^{-1},\\
 \mathrm{SL}_2 & Z^2-\alpha Z+1 .
 \end{array}
\]
They have invertible discriminant, so their two eigenlines
give the desired bases étale locally. In the second case
rescale one eigenvector to match determinants. This is the
torus argument of scan~26. Over a field, for two noncentral
elements of the same group with equal invariant, fppf
local conjugacy still holds at the exceptional values.
Over the algebraic closure, a repeated eigenvalue gives a
single nonscalar Jordan type at the given trace and
determinant. In the projective case one can first match
determinants by scaling when the trace vanishes. All these
choices are defined over a finite extension.

The passage to global conjugacy in the parenthesis on
scan~26 requires a trivial transporter torsor, as noted by Claude Opus~5.5. For a concrete
example put \(V=\mathcal O\oplus\mathcal O(1)\) over
\(\mathbb P^1_{\mathbb Q}\). The projective actions of
\(\operatorname{diag}(1,2)\) and \(\operatorname{diag}(2,1)\)
on its projective bundle are locally conjugate. A conjugating
projectivity would interchange the two eigensections.
Indeed both traces are \(3\), forcing any scalar in the
local conjugacy equation to be \(1\). Yet the two sections
have normal lines \(\mathcal O(1)\) and \(\mathcal O(-1)\),
by the formula \(\operatorname{Hom}(\ker q,\operatorname{im}q)\)
for the relative tangent space at a line quotient \(q\).
Compare the lifting problem on p.~\pageref{cd:par-implement}.

\paragraph{The branch value and involutions.}
\label{cp:ramified}%
Even local conjugacy can fail over a thickening. On
scan~27 let \(\lambda\) reduce to \(-1\) and perturb it
by an element \(\mu\) of the maximal ideal killed by that
ideal. The inverse changes by \(-\lambda^{-2}\mu=-\mu\),
so the sum does not change. Only \(\mu=0\) and
\(\mu=\lambda^{-1}-\lambda\) could give the original
parameter or its inverse. More intrinsically the derivative
\(1-\lambda^{-2}\) vanishes at the parameters \(\pm1\), which coincide
in characteristic two, explaining the marginal remark about
ramification.

Over \(\mathbb F_3[\epsilon]/(\epsilon^2)\) take the two
ratios \(-1,-1+\epsilon\)
\citep[K85-02, R2]{IVClassNotes85}.
The corresponding diagonal projectivities have invariant
\(-2\). Their squares have ratios \(1,1+\epsilon\).
Faithful flatness preserves this difference, ruling out
even local conjugacy
\citep[lines~571--596]{IVProjectiveTriples}.

For a projectivity nowhere equal to the identity on the
fibers, a local lift \(M\) has \(I,M\) independent as
part of a basis, since this holds on every residue field.
Cayley--Hamilton therefore gives
\[
    [M]^2=1\quad\Longleftrightarrow\quad t=0,\qquad
    A([M])=-2\quad\Longleftrightarrow\quad t^2=0.
\]
The two tests agree over a reduced base. For
\(u\in\mathrm{SL}_2\) the equation \(u^2=1\) gives
\((\operatorname{tr}u)u=2I\). Assume \(u\) is nonidentity
on every fiber. Where two is invertible the trace is a
unit, so \(u\) is scalar and equals \(-I\). At a point
of residue characteristic two the reduction is nonscalar,
as the only scalar of square one there is \(1\). Thus
\(I,u\) are part of a basis locally and the equation forces
\emph{both} \(\operatorname{tr}u=0\) and \(2=0\) there.
This finishes the direction attempted on scan~30
\citep[K85-03, Q30]{IVClassNotes85}. The converse from
trace \(-2\) already fails over \(\mathbb Q\), where
\(-\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\)
has infinite order, as in the example of Claude Opus~5.5.

\paragraph{When is a projectivity a translation?}
\label{cp:translate-question}%
On scan~25 the question is whether \(A(u)=2\) puts
\(u\), fpqc locally, in the translation group of a copy
of \(\operatorname{Aff}(1)=\mathbb G_m\ltimes\mathbb G_a\)
in the given group
\citep[item~41, problem~6]{IVDossier85}. First take a form
of \(\PGL_2\). The formula on the affine group is
\(A(z\mapsto\lambda z+b)=\lambda+\lambda^{-1}\).
The matrix gives it directly. The manuscript's proof uses
translation conjugacy to kill \(b\) when \(\lambda-1\)
is a unit, then cancels powers of \(\lambda-1\) in
the Laurent polynomial ring. It applies even with
nilpotents in the base.

Over a field, after extending scalars to split the group
and the characteristic polynomial, a repeated eigenvalue
gives the identity or a translation. Over a scheme the
distinction is visible already in the Steinberg fiber
over the identity, the closed subscheme \(A=2\).
Compare \citet[Theorem~4.6 and Remark~4.5]{IVCotnerSpringer}
and \citet[Corollary~4.9]{IVCotnerCentral}. The latter
compares this fiber with the reduced unipotent variety
over an algebraically closed field and studies the
resolution by a choice of Borel. At two the fundamental
group of \(\PGL_2\) has order divisible by the characteristic.
One sees the multiplicity here without a dimension count.
On matrix lifts the fiber has equation \(t^2=0\) in
characteristic two, while the reduced variety has equation
\(t=0\). We want an actual translation after a flat cover.

\begin{proposition}[A local test for translations]\label{cp:translate}
Let \(u\) be a section of a form of \(\PGL_2\) which is
nonidentity on every geometric fiber. In a local splitting
choose a matrix lift \(M\), of trace \(t\) and determinant
\(d\). Then \(u\) lies fpqc locally in the translations of
an embedded affine group if and only if, fpqc locally,
\begin{equation}\label{cp:double-root}
                 t=2a,\qquad d=a^2
\end{equation}
for a unit \(a\). In particular \(A(u)=2\) suffices
where two is invertible, and on a reduced base of
characteristic two.
\end{proposition}

\begin{proof}\label{cp:translate:proof}
We first check the meaning of \emph{any} such embedding.
Conjugate its torus locally to
\(\lambda\mapsto[\operatorname{diag}(\lambda,1)]\),
interchanging the coordinates if necessary, as above.
The image \(h(x)\) of the universal translation then satisfies
\[
 h(\lambda x)=[\operatorname{diag}(\lambda,1)]\,h(x)\,
                   [\operatorname{diag}(\lambda,1)]^{-1}.
\]
It lies in the projective matrix chart with upper left entry
invertible. Indeed the inverse image of the complement is
closed and stable under scaling. On each geometric fiber any
nonempty such subset of the affine line contains \(0\),
where \(h(0)=1\) lies in the chart. Set the upper left entry
equal to one. The other entries are polynomials of weights
\(1,-1,0\), in the order upper right, lower left, lower right.
Comparing Laurent coefficients gives \(cx,0,1\), respectively.
The scalar \(c\) is a unit since the homomorphism is monic
on each fiber. Thus a translation has a lift of trace \(2\)
and determinant \(1\), and another lift rescales it by a
unit \(a\). This proves necessity.

Conversely, by Cayley--Hamilton the matrix \(N=a^{-1}M-I\)
satisfies \(N^2=0\). At each point some vector \(v\) has
\(Nv\ne0\) in the residue field, by the hypothesis on \(u\).
Lift \(v\) locally. Then \(Nv,v\) form a basis, giving the
translation by \(1\). Finally \(A=2\) says \(t^2=4d\).
If two is invertible take \(a=t/2\). For a reduced base
of characteristic two choose an étale splitting and a
Zariski local matrix lift, keeping the base reduced.
Then \(t=0\) and adjoining a square root of \(d\) is
finite faithfully flat.
\end{proof}

\begin{example}[Two obstructions at two]\label{cp:two-thick}
Over \(\mathbb F_2[\epsilon]/(\epsilon^2)\) take
\[
              M=\begin{pmatrix}1&1\\0&1+\epsilon\end{pmatrix}.
\]
The projectivity reduces to a nonidentity translation and
\(A=2\), yet \(t=\epsilon\ne0\). Indeed \(M^2\) has upper
right entry \(\epsilon\), whereas translations in characteristic
two square to the identity. No faithfully flat cover removes
this discrepancy.

Even reducedness alone does not suffice in mixed
characteristic. Take \(R=\mathbb Z[2i]\subset\mathbb C\),
\(i^2=-1\), and
\[
              M=\begin{pmatrix}0&1\\1&2i\end{pmatrix}.
\]
The off-diagonal entries are units. Here \(d=-1\) and
\(t^2=-4=4d\), yet \(2i\notin 2R\), since \(1,2i\) are
a basis of the underlying free abelian group of
\(R\). Its nonzero class modulo \(2R\) survives faithfully
flat extension. Thus \eqref{cp:double-root} cannot hold
even locally for that topology.
\end{example}

The hypothesis on the fibers is also substantive. Over
\(\mathbb Q[\epsilon]/(\epsilon^2)\) take
\(M=I+\epsilon\operatorname{diag}(1,-1)\). It has trace
\(2\) and determinant \(1\). If its projectivity were
conjugate to a translation over a faithfully flat algebra
\(B\), the traces would force equality of the matrix
representatives after conjugation. We can make a further
flat cover to lift the conjugating matrix. Reducing
modulo \(\epsilon\), the translation parameter vanishes,
so it is \(\epsilon b\). Comparing the coefficients of
\(\epsilon\) conjugates \(\operatorname{diag}(1,-1)\)
to a strictly upper triangular matrix over \(B/\epsilon B\),
impossible by determinants. Here comparison is legitimate
since flatness gives
\(B/\epsilon B\simeq\epsilon B\) by multiplication.

\paragraph{Why the group matters.}
\label{cp:sl-root}%
For \(\mathrm{SL}_2\) one must distinguish the literal
affine-group monomorphism from a root subgroup. Already
over an algebraically closed field the former cannot exist.
Its torus would be a maximal torus. The differential on
the translation line would inject a weight-one space into
the adjoint representation, whose weights are \(0,2,-2\).
These are weights of characters, even at two, as in
\S\ref{lp:sec-planes}. For the root subgroup of the
upper triangular Borel the torus acts by the square
character. With \emph{this} interpretation, a section of
trace \(2\) that is nonidentity everywhere on fibers
is locally in a root subgroup. Use the same basis
\(Nv,v\) for \(N=u-I\), rescaling one vector to make
the basis change have determinant one. Conjugation
then leaves an upper unitriangular matrix. This separates
the two possible readings of the field argument on scan~25.

\paragraph{Reading the formulas.}
\label{cp:read-trace}%
The heading on scan~24 oscillates between singular and
plural. In the calculation on scan~25 write a translation
as \((1,b)\), with multiplicative first component. The
last digit in the necessary condition there is read as
\(2\) in the running transcription and as \(1\) in a
second reading. The specialization at \(\lambda=1\)
gives \(2\) independently of the reading
\citep[K85-02, S3--S5]{IVClassNotes85}.
On scan~28 the short insertion at the torus map is unclear.
The specified kernel \(\mu_n\) is the hypothesis used here.
In the next two diagrams we use \(\mathrm{SL}_2\) for the
rank-two covering group and the projective line of the
module \(V\). The stroke on the intermediate \(u\) may
suggest a prime or an exponent. The displayed equality
between the outer terms follows from \(G_2\) in either
case \citep[K85-02, S6 and R3--R6]{IVClassNotes85}.

\subsection{Which orders survive a change of group?}
\label{cp:section-orders}

In characteristic three let
\(u=\left(\begin{smallmatrix}0&-1\\1&1\end{smallmatrix}\right)\).
It has trace \(1\), and \(u^3=-I\). Its order is six,
whereas its projective image has order three. This is
the case \(2p\) of the question on scan~32 of cote~85
\citep[scans~30--32]{GrothCote85}. It explains why one
must decide which of the two groups is acting before
imposing the primitive equation.

There is also a choice of what to impose over a ring.
On scan~7 a power equation is crossed out before the
condition on the fibers. Scan~32 writes both conditions.
To see the difference, take the example of
\citet[item~296]{IVDossier85} over
\(\mathbb Q[\epsilon]/(\epsilon^2)\),
\[
 M=\begin{pmatrix}0&-1-\epsilon\\1&1\end{pmatrix},
 \qquad A([M])=-1-\epsilon.
\]
The projective order on the only geometric fiber is three,
but \(M^3=-\epsilon M-(1+\epsilon)I\) has lower left entry
\(-\epsilon\). This is a second instance of the distinction
in \S\ref{cp:orders}, now with three invertible. We use
the convention of \citep[p.~369]{IVHuaFourth}, requiring
the equation on the base as well as exact order on each
fiber.

\begin{theorem}[Exact order in the two groups]\label{cp:exact}
Let \(u\) be a section of a form of \(\mathrm{SL}_2\)
or of \(\PGL_2\) over \(S\), noncentral at every
geometric point. Put \(\alpha=A(u)\) in the corresponding
normalization of \S\ref{cp:classes}. Take \(n\geq3\).
Then \(u^n=1\) on \(S\) and \(u_s\) has order \(n\) at
each geometric point \(s\) if and only if
\(\Psi_n(\alpha)=0\) on \(S\) and the entry in the
corresponding column is invertible on \(S\).
Here \(p\) in the first two rows is an odd prime.
\[
 \begin{array}{c|cc}
     n & \mathrm{SL}_2 & \PGL_2\\ \hline
     p & 1 & 1\\
     2p & 2 & 2p\\
     \text{all other }n\geq3 & n & n
 \end{array}
\]
\end{theorem}

The right column uses the calculation of
\citep[pp.~371--374]{IVHuaFourth}. For the left column Claude Opus~5.5 gives the
Chebyshev argument for sufficiency and the converse over
a reduced base. To prove necessity on a thickening,
we factor the power difference itself and cancel only
units. This is the same cancellation of proper divisors
used for projectivities in \citep[p.~373]{IVHuaFourth}.
For the manuscript's caution about the first two rows
see \citet[K85-03, Q32]{IVClassNotes85} and
\citet[items~6, 58 and 59, problem~3]{IVDossier85}.

\begin{proof}\label{cp:exact:proof}
First work over an algebraically closed field. For a
projectivity the relevant root of
\(Z^2-\alpha Z+1\) is the eigenvalue ratio. For a
determinant-one matrix it is an eigenvalue. With distinct
roots the order is the order of either root. It is
therefore prime to the characteristic if finite in positive
characteristic.

With a repeated root a noncentral determinant-one matrix
is conjugate over the general linear group to
\(\delta(I+N)\) with \(\delta=\pm1\), \(N^2=0\) and
\(N\ne0\). Its \(j\)-th power is \(\delta^j(I+jN)\).
In characteristic zero the order is infinite. In
characteristic \(\ell>0\) it is \(\ell\), except for the
negative sign at odd \(\ell\), when it is \(2\ell\).
A projectivity with repeated eigenvalue has only the
first possibility in positive characteristic
\citep[\S3, unique fixed point criterion]{IVFaberIrregular}.
Thus exact order forces every unit condition in the table.

In the projective case the trace of a local matrix lift
must be a unit, since otherwise the square is scalar in
some fiber. Conversely the conditions of the right column
imply \(\alpha+2\) invertible. Indeed where \(n\) is
invertible, \eqref{rf:eq-period-trace} makes the two
roots primitive of order \(n\) by separability. The only
other case is \(n=p\) in characteristic \(p\), where
\(\Psi_p(X)=(X-2)^{(p-1)/2}\) by
\eqref{rf:eq-period-prime-fibre}, or directly by reducing
\(\Phi_p\). Thus \(\alpha=2\) there and \(4\) is a unit.
We can now normalize to trace one. The proof in
\S\ref{cp:orders} needs only that normalization and the
independence of \(I,M\), which holds locally for any
nowhere scalar matrix. It gives the right column.

For the determinant-one case work locally in a splitting.
Write \(n=2m+e\) with \(e=1\) for odd \(n\) and \(e=2\)
for even \(n\). Since \(u+u^{-1}=\alpha I\),
\eqref{rf:eq-period-odd-factor} and
\eqref{rf:eq-period-even-factor} give the matrix identity
\begin{equation}\label{cp:order-identity}
          u^n-I=u^m(u^e-I)F_n(\alpha).
\end{equation}
For odd \(n\) the entries of \(u-I\) generate the unit
ideal by noncentrality in each fiber. For even \(n\)
the table requires two invertible, already necessary
by the field calculation. In this case the entries of
\(u^2-I=\alpha u-2I\) generate the unit ideal as well,
since \(I,u\) locally extend to a basis. Consequently
\(u^n=I\) is equivalent to \(F_n(\alpha)=0\) in both cases.

Suppose first that the exact-order conditions hold.
In \eqref{rf:eq-period-factorization} every factor
\(\Psi_d(\alpha)\) with \(3\leq d<n\) and \(d\mid n\)
is a unit. Otherwise it would vanish in some residue
field, where \eqref{cp:order-identity} at \(d\)
would give \(u_s^d=I\). Cancelling the product of those
units leaves \(\Psi_n(\alpha)=0\) on the base.
Conversely this equation already implies \(u^n=I\) by
the same two identities. At points where \(n\) is
invertible use primitivity as before. At characteristic
\(p\) in the first two rows, the equations for
\(\Psi_p\) and
\[
             \Psi_{2p}(X)=(-1)^{(p-1)/2}\Psi_p(-X)
\]
give trace \(2\) and \(-2\), respectively. The sign
normalizes the leading coefficient, since negating a
primitive \(p\)-th root gives a primitive \(2p\)-th
root. Now use noncentrality and the two Jordan orders
computed above. This proves both implications.
\end{proof}

\paragraph{Reading the three corollaries.}
\label{cp:order-cases}%
On the open where \(\alpha^2-4\) is a unit, the torus
calculation on scan~30 gives \(u^n=1\) precisely for
\(F_n(\alpha)=0\). Indeed \(u\) is locally a torus
element with parameter \(\lambda\), and \(\lambda^e-1\)
is invertible in the Laurent factorization. The final
digit in the transcription is \(1\). Already
\(\operatorname{diag}(i,-i)\) over \(\mathbb C\) has
fourth power \(I\) and \(F_4(0)=0\)
\citep[K85-03, S30]{IVClassNotes85}. For exact order
on this open one must keep \(n\) invertible even in the
margin formulation. Besides the example for \(15\) in
\S\ref{cp:orders}, in characteristic five one has
\(\Psi_{15}(X)=(X+1)^4\). Thus \(-1\) satisfies the
equation and has invertible discriminant, yet gives order
three \citep[p.~373]{IVHuaFourth}.

The equations for \(n=3,4,5,6\) in that order are
\[
    \alpha=-1,\qquad \alpha=0,\qquad
    \alpha^2+\alpha-1=0,\qquad \alpha=1.
\]
In the fifth-power condition on scan~31 the identity
of the group is meant where the transcription gives
zero \citep[K85-03, S31]{IVClassNotes85}. For order six
the exclusion of characteristic three on that sheet
still leaves characteristic two, where \(1=-1\) yields
order three. For \(\mathrm{SL}_2\) one can instead allow
characteristic three under the noncentrality hypothesis,
as in the opening example. Without this hypothesis \(I\)
and \(-I\) already defeat the two exceptional tests in
characteristic \(p\).

Even the relation \(u^n=I\) by itself needs care
at two. For example, over
\(\mathbb F_2[\epsilon]/(\epsilon^2)\) put
\(u=\left(\begin{smallmatrix}0&1\\1&\epsilon\end{smallmatrix}\right)\).
Then \(u^2=I+\epsilon u\) and \(u^4=I\), although
\(F_4(\alpha)=\epsilon\). The fiber has order two.
In \eqref{cp:order-identity} the factor \(u^2-I\)
now has all entries in the maximal ideal.

\paragraph{Finiteness over a field.}
\label{cp:field-orders}%
In characteristic zero the criterion for a noncentral
determinant-one element is \(\Psi_n(\alpha)=0\) for some
\(n\geq3\), supplying the missing right side on scan~32.
For a projectivity also allow a nonidentity involution.
In positive characteristic finiteness in either group
is equivalent to algebraicity of \(\alpha\) over the
prime field. Indeed the roots are then in a finite
field, and the repeated-root cases have just been computed.
Conversely finite order forces those roots to be roots
of unity. For uniqueness of the order in the list on
scan~32 use the rows of the theorem, treating order
two separately. In characteristic two, for example,
the trace of a noncentral determinant-one involution
annuls \(\Psi_4\), although four is excluded by the table.

This comparison concerns the action on the line and
its determinant-one cover. A strict pseudoreflection
has the same finite order as its projectivity since
it fixes a line pointwise, as used on
p.~\pageref{prof:strict-lifts}. For adjacent products
acting on the whole flag module an extra factor can
enter the minimal polynomial. The calculation on
p.~\pageref{op:par-field} uses the multiplicities
in the cubic there.
For a different reason the affine transformation
\eqref{rf:eq-period-rotation} can have order four when
its linear part has order two. See the square in
\S\ref{rf:marked-direction}.
\subsection{Source correction}
\begin{correction}[the second factor of the quadratic parameter open]
\label{cp:sf-parameter-factor}
Cote~85, scan~7, archive sheet~6, writes
\[
 (\alpha_0+2)(\alpha_0-2)(\alpha_0+\alpha_1)
 \quad\hbox{invertible}.
\]
The original image confirms the middle factor \(\alpha_0-2\).
The product printed in the parameter condition on physical
page~5 and again on page~8 is
\[
 (\alpha_0+2)(\alpha_1+2)(\alpha_0+\alpha_1).
\]
Theorem~\ref{cp:thm-smooth-conic-open} proves that this latter
product defines the smoothness open of the stated ternary conic,
including in characteristic two. The inverse coefficient maps
\(\beta_i\mapsto\alpha_i+2\),
\(\alpha_i\mapsto\beta_i-2\) identify the source parameters
with the polynomial used in the proof. The exact overlap maps
in \S\ref{cp:subsec-localization-comparison} and the two
rational evaluations \((\alpha_0,\alpha_1)=(0,-2),(2,0)\)
show how the written product both includes a singular conic and
omits a smooth one.

Grothendieck supplies the quadratic coefficient data on physical
page~6 and the correct product on the surrounding pages
\citep{GrothCote85}.
The reading of cote~85 by Claude Opus~5.5 makes the same correction. The source is scans~5--8. A nearby phrase, possibly ``invariante non'', is partly illegible and is not used as a hypothesis.
\end{correction}

\chapter{Quadratic algebras and their relative products}
\label{ch:quadratic-algebras}
\section{Involutions and gluing modulo two}
\label{igl:sec-involutions-gluing}

Why can two reflections with the same eigenvalues give
different integral lattices? On a real elliptic curve, complex
conjugation acts on the period lattice. Its two eigenlines determine
the reflection over the reals. Their integral generators may span a
sublattice of index two. In the notes of December 1983 Grothendieck
interrupts the study of these curves to ask what, in general, must
be added to the two eigenspaces to recover the module
\citep[cote~67, scans~91--93 and~100, manuscript
folios~93--95 and~102]{GrothCote67}.

The missing information is a submodule modulo two. In the notation
of \citep[Theorem~26.1 and remarks, pp.~127--129]{Hua2026}, it is
the third member \(m\) of a triple \((P,Q,m)\). We use the morphisms
specified there. We also pass explicitly from \(m\) to its two
projections and the isomorphism between them indicated on scan~91
\citep[E01--E02, P1]{IVNotesShadows}
\citep[P5]{IVLateInvolutions}. This is the general equivalence.
The assertions about lines and conjugacy require separate hypotheses.

\begin{proposition}[The complete eigenspace gluing data]
\label{igl:prop-eigenspace-gluing}
Let \(k\) be any ring and use left \(k\)-modules.
No finiteness hypothesis is needed. The category of pairs
\((M,\sigma)\), where multiplication by two on \(M\)
is injective and \(\sigma^2=1\), is equivalent to the
following category of data:
\[
 (P,Q,U,W,\theta),\qquad
 U\subset P/2P,\quad W\subset Q/2Q,\quad
 \theta:U\xrightarrow{\sim}W,
\]
where multiplication by two on \(P,Q\) is injective.
A morphism of these data is a pair of linear maps on
\(P,Q\) carrying \(U,W\) into their target submodules
and commuting with \(\theta\) after reduction.

The forward construction takes
\[
 P=\ker(\sigma-1),\quad Q=\ker(\sigma+1),\qquad
 \Phi(m)=((1+\sigma)m,(1-\sigma)m).
\]
The injective map \(\Phi:M\to P\oplus Q\) has an
image whose reduction modulo \(2P\oplus2Q\) is the
graph of \(\theta\). The reverse construction is
\[
 L_\theta=\{(p,q)\in P\oplus Q:
       \bar p\in U,\ \bar q=\theta(\bar p)\},
 \qquad \sigma_\theta(p,q)=(p,-q).
\]
The natural inverse identifications are \(\Phi\)
and the division-by-two maps \(2P\to P\),
\(2Q\to Q\), defined by the uniqueness of their
preimages under multiplication by two.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{igl:proof-eigenspace-gluing}
The integer \(2\) is central, so all the maps given by
doubling are \(k\)-linear. The intersection of the two eigenspaces is zero,
since a vector in it is killed by two. They are
submodules of \(M\), so multiplication by two on
them is injective. The two components of \(\Phi\)
belong to \(P,Q\) because
\((1-\sigma)(1+\sigma)=0\). Their sum in \(M\)
is \(2m\), so \(\Phi\) is injective. For
\(p\in P,q\in Q\),
\[
 \Phi(p+q)=(2p,2q).
\]
Thus \(L=\Phi(M)\) contains \(2P\oplus2Q\).
Moreover
\[
 L\cap(P\oplus0)=2P\oplus0,
 \qquad L\cap(0\oplus Q)=0\oplus2Q:
\]
for example \(\Phi(m)\in P\oplus0\) implies
\((1-\sigma)m=0\), so \(m\in P\) and the
first component is \(2m\).

Set \(C=L/(2P\oplus2Q)\), regarded as a submodule
of \((P/2P)\oplus(Q/2Q)\). Its intersection with
either coordinate factor is zero. Indeed, when the
second coordinate of an element of \(L\) is
\(2q\), subtract \((0,2q)\in L\) and use the
intersection calculation; the first coordinate is
then in \(2P\). The two coordinate projections
of \(C\) are therefore injective. Let their images
be \(U,W\), and define \(\theta\) as the second
projection composed with the inverse first projection.
This gives precisely a graph. Since \(L\) contains
the entire reduction kernel, it is the full inverse
image of that graph, namely \(L_\theta\). The map
\(\Phi\) intertwines the involutions because
\(\Phi(\sigma m)=((1+\sigma)m,-(1-\sigma)m)\).
Its inverse on \(L\) sends \((p,q)\) to the
unique \(m\in M\) with \(2m=p+q\). Existence
follows from the proved image equality, and
uniqueness from injectivity of multiplication by two.

Conversely the submodule \(L_\theta\) is stable
under \((p,q)\mapsto(p,-q)\), since negation
induces the identity modulo two. It has no
two-torsion as a submodule of \(P\oplus Q\).
Its positive eigenspace consists exactly of
\((2p,0)\), and its negative eigenspace of
\((0,2q)\). To see the first assertion, an
eigenvector must have \(2q=0\), hence \(q=0\);
then \(\theta(\bar p)=0\), and injectivity of
\(\theta\) forces \(p\in2P\). The other
assertion follows in the same way. Identify these
eigenspaces with \(P,Q\) by the unique divisions
by two. For \((p,q)\in L_\theta\), the forward
map is then the pair \((p,q)\), since its unscaled
components are \((2p,0)\) and \((0,2q)\).
The reduced graph is exactly the original graph of
\(\theta\). This proves the second inverse
identification on objects.

A map commuting with involutions restricts to maps
on the two eigenspaces. The identity
\(\Phi' f=(f|_P\oplus f|_Q)\Phi\) proves that
they preserve the reduced graph, hence give the
stated morphism of gluing data. In the reverse
direction a pair \((f_P,f_Q)\) preserving that
graph restricts to
\((p,q)\mapsto(f_Pp,f_Qq)\) on \(L_\theta\)
and commutes with its involution. These assignments
respect identity maps and compositions, and the
two explicit object identifications commute with
every such morphism. They are therefore inverse
functors up to those natural isomorphisms.
\end{proof}

\paragraph{The half-lattice description.}\label{igl:par-half}
Inside \((P\oplus Q)\otimes_{\mathbb Z}\mathbb Z[1/2]\) one can
equally well take the pairs \((p/2,q/2)\) with
\((\bar p,\bar q)\) in the graph. The original copies of \(P,Q\)
then sit on the two axes. Division by two identifies this description
with the preceding one \citep[first study, Part~A.7]{IVCollarStudies}.
In particular the quotient of \(M\) by the sum of its eigenspaces is
the graph itself. Its projections measure the two images
\[
  (1+\sigma)M=\{p\in P:\bar p\in U\},\qquad
  (1-\sigma)M=\{q\in Q:\bar q\in W\}.
\]
Indeed these are the two projections of \(L_\theta\).

\paragraph{When are the eigenspaces lines?}
We now take \(k\) commutative. The rank-two corollary at the
foot of scan~91 has several layers of revision. Even for a free
module, excluding the two scalar involutions globally leaves two
questions. Do both signs occur on every component? What happens
at points above two?

\begin{proposition}[Rank-one eigenspaces and two obstructions]
\label{igl:prop-rank-one-scope}
Over a commutative ring \(k\) with \(2\) invertible
and connected spectrum, an involution
\(\sigma\ne1,-1\) on a finite projective module of constant
rank two has two invertible rank-one eigenspaces.

The connectedness requirement is witnessed by
\(k=\mathbb Q\times\mathbb Q\), \(M=k^2\),
\(\sigma=(I_2,-I_2)\): its two eigenspace rank
profiles are \((2,0)\) and \((0,2)\).

Connectedness alone does not give the rank-one
invertibility assertion when multiplication by two
is only injective. In the domain
\[
 A=\mathbb Z[x,y]/(x^2-2y),\qquad M=A^2,
 \qquad \sigma(u,v)=(u+xv,-v),
\]
the positive eigenspace is \(A(1,0)\), while the
negative eigenspace \(Q=\ker(2u+xv)\) has generic
rank one and is not projective. As a
\(\mathbb Z[y]\)-module it has basis
\[
 q_1=(x,-2),\qquad q_2=(-y,x).
\]
At \(\mathfrak m=(2,x,y)\), its residue space
\(Q/\mathfrak m Q\) has dimension two over
\(\mathbb F_2\).
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{igl:proof-rank-one-scope}
When two is invertible, the maps
\(e_+=(1+\sigma)/2\) and \(e_-=(1-\sigma)/2\)
are complementary idempotents. Their images are
\(P,Q\), their sum map \(P\oplus Q\to M\) has
inverse \(m\mapsto(e_+m,e_-m)\), and both summands
are projective. Their ranks are locally constant
and sum to two. Connectedness makes the ranks
constant. Rank zero for one summand makes that
summand zero and the involution \(1\) or \(-1\).
The given exclusion therefore forces both ranks
to be one. In the product-ring example the
eigenspaces are \(\mathbb Q^2\times0\) and
\(0\times\mathbb Q^2\), which proves exactly
the two stated rank profiles.

For the connected example, every element of \(A\)
has a unique form \(a(y)+xb(y)\), by division by
the monic polynomial \(x^2-2y\). The substitution
\[
 A\longrightarrow\mathbb Q(t),\qquad
 x\longmapsto t,\quad y\longmapsto t^2/2
\]
is injective: the two parts of
\(a(t^2/2)+tb(t^2/2)\) have respectively even
and odd powers of \(t\), so both vanish only
when \(a=b=0\). Thus \(A\) is a domain and
multiplication by two is injective. Its spectrum
is connected. The displayed \(\sigma\) squares
to the identity and equals neither scalar
involution. Its positive eigenspace has \(v=0\)
because \(2v=0\); its negative eigenspace has
the one equation \(2u+xv=0\).

Write \(u=u_0+xu_1\), \(v=v_0+xv_1\), with
coefficients in \(\mathbb Z[y]\). The equation
becomes
\[
 2u_0+2yv_1=0,\qquad 2u_1+v_0=0.
\]
Hence \((u,v)=u_1q_1+v_1q_2\), uniquely. Moreover
\[
 xq_1=-2q_2,\qquad xq_2=-yq_1.
\]
These identities show that
\(\mathfrak mQ=(2,y)Q\) when the latter is
written in this free \(\mathbb Z[y]\)-basis.
Its quotient is therefore exactly
\(\mathbb F_2q_1\oplus\mathbb F_2q_2\).
Over the fraction field, the nonzero coefficient
two makes \(\ker(2u+xv)\) one-dimensional. If
\(Q\) were projective, its finite generation and
the connected domain would give constant rank
one; its localization at \(\mathfrak m\) would
be free of rank one. Its residue space there
would have dimension one, contrary to the computed
dimension two. This proves nonprojectivity and
the asserted failure even over a domain.
\end{proof}

\paragraph{Components and fibres above two.}\label{igl:par-domains}
In the earlier product example
\(\sigma=(\operatorname{diag}(1,-1),I_2)\) the two rank profiles
are \((1,2)\) and \((1,0)\)
\citep[E03 and P2]{IVNotesShadows}
\citep{Cote67EarlierEigenspaceCorrectionC7}.
The idempotent argument works on a disconnected base too if each
sign occurs in every fibre and two is a unit.

Here are two other ways the second test can fail
\citep[first study, Part~A.7, and second study, Part~A.7]{IVCollarStudies}.
First, over \(B=\mathbb Z[t]/(t^2)\) take
\(\sigma(u,v)=(u+tv,-v)\). Its square is the identity.
The underlying space of \(\operatorname{Spec}B\) is that of
\(\operatorname{Spec}\mathbb Z\), and \(B\) is free over
\(\mathbb Z\). Projection onto \(v\) identifies the negative
eigenspace with \(J=(2,t)\). Indeed for \(v=a+bt\) the equation
\(2u+tv=0\) requires \(a\) even and gives
\(u=-(a/2)t\). At the maximal ideal \(J\), the classes of \(2,t\)
are independent in \(J/J^2=(2,t)/(4,2t)\). After inverting two,
\(J\) is the unit ideal.

Second, put
\[
 S=\mathbb Z[x,y,z],\qquad f=x^2+yz-1,\qquad
 T=\begin{pmatrix}x&y\\z&-x\end{pmatrix}.
\]
The polynomial \(f\) is primitive and linear in \(y\) over
\(\mathbb Z[x,z]\), hence \(S/(f)\) is a domain.
Here both signs exhibit the obstruction. Over \(S\) one has
\((T-I)(T+I)=fI\). Modulo \(f\) this gives
\(\ker(T-I)=\operatorname{im}(T+I)\). Indeed if a lift \(v\)
satisfies \((T-I)v=fw\), multiply by \(T+I\) and cancel \(f\)
in \(S^2\). Interchanging the signs gives the other equality.
Thus over \(S/(f)\) the positive eigenspace is the cokernel of
\(T-I\) and the negative one the cokernel of \(T+I\).
Both have generic rank one. At \((2,x-1,y,z)\) both presentation
matrices reduce to zero, so both fibres have dimension two.

Over a Dedekind domain with \(2\ne0\), on the other hand, a
nonscalar involution on a finite projective module of rank two
has invertible eigenspaces. Over the fraction field the two
signs each occur once, and the eigenspaces over the ring are
finite torsion-free modules, hence locally free
\citep[Tag~\href{https://stacks.math.columbia.edu/tag/0AUW}{0AUW},
part~2]{Stacks}. Even when both lines are free, a choice of basis
modulo two need not lift. This is the remaining issue on scan~100.

\begin{proposition}[Integral involutions and the image of the unit group]
\label{igl:prop-integral-conjugacy}
Let \(k\) be a principal ideal domain with
\(2\ne0\) and \(k_0=k/2k\) a field. The conjugacy
classes in \(\operatorname{GL}_2(k)\) of involutions
other than \(I,-I\) consist of the class of
\(\operatorname{diag}(1,-1)\), and a set of classes
indexed exactly by
\[
 k_0^\times/\operatorname{im}(k^\times).
\]
For a lift \(c\in k\) of a nonzero residue a
representative is
\[
 A_c=\begin{pmatrix}1&c\\0&-1\end{pmatrix}.
\]
For \(\bar c,\bar d\ne0\), the matrices \(A_c,A_d\) are
conjugate exactly when \(\bar d/\bar c\) lies in the
image of the unit group. For arbitrary \(c,d\), all linear
maps satisfying \(A_dF=FA_c\) are
\[
 F=\begin{pmatrix}p&q\\0&s\end{pmatrix},
 \qquad p,s\in k,\qquad 2q=pc-ds.
\]
They are invertible exactly when \(p,s\in k^\times\).
Residues equal to zero give the split class.
For \(\bar c\ne0\) the gluing parameter of \(A_c\), using
eigenlattice bases \((1,0)\) and \((-c,2)\), is
\((\bar c)^{-1}\). There is precisely one nonsplit class
if and only if \(k^\times\to k_0^\times\) is surjective.

For \(k=\mathbb Z\) there is one nonsplit class,
and two classes in total. For
\(k=\mathbb Z[\omega]\),
\(\omega=(1+\sqrt{-11})/2\), there are three
nonsplit classes, represented by
\(c=1,\omega,\omega^2\), and four classes in
total.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{igl:proof-integral-conjugacy}
Pass first to the fraction field of \(k\). The
polynomial \(T^2-1\) has distinct roots, and
an involution other than the two scalar matrices
has one-dimensional positive and negative
eigenspaces. An equality to a scalar over the
fraction field would already hold over \(k\),
so this applies to every matrix in the statement.
The integral positive eigenspace \(P\subset k^2\)
is a saturated rank-one submodule: when a nonzero
scalar multiple of a vector belongs to \(P\),
the equation \(\sigma m=m\) follows by
torsion-freeness. Thus \(k^2/P\) is torsion-free.
A rank-one submodule of \(k^2\) over a PID is
free; choose a generator \((a,b)\) of \(P\).
Saturation forces \(\gcd(a,b)\) to be a unit,
since division by a nonunit common divisor would
give another vector of \(P\) contradicting that
choice of generator. Choose \(c_0,d_0\) with
\(ad_0-bc_0=1\). Then
\[
 B=\begin{pmatrix}a&c_0\\b&d_0\end{pmatrix},\qquad
 B^{-1}=\begin{pmatrix}d_0&-c_0\\-b&a\end{pmatrix}
\]
are the exact change of basis and its inverse.
In this basis the matrix is \(A_c\): it acts
by \(+1\) on \(P\), and by \(-1\) on the
quotient, as follows over the fraction field and
then by torsion-freeness.

Let \(F=\left(\begin{smallmatrix}p&q\\r&s\end{smallmatrix}\right)\)
intertwine \(A_c\) with \(A_d\), so
\(A_dF=FA_c\). The lower-left equation is
\(-r=r\); the domain and \(2\ne0\) force
\(r=0\). The upper-right equation is then
\(2q=pc-ds\). Invertibility of this triangular
matrix is equivalent to \(p,s\) being units,
which proves the full intertwiner formula.
Its reduction gives
\(\bar p\bar c=\bar d\bar s\).
For nonzero residues this is exactly the stated
unit-image criterion. Conversely any such
equality with unit lifts \(p,s\) makes
\(pc-ds\) divisible by two and gives a unique
\(q\in k\), producing the intertwiner and its
triangular inverse. When \(c\in2k\), take
\(p=s=1,d=0,q=c/2\) to conjugate to the split
matrix. Between a zero and a nonzero residue this
equation excludes an \emph{invertible} intertwiner. For
example \(p=s=2,\ q=c-d\) always gives an intertwiner,
but its determinant \(4\) is a nonunit.

For a nonzero residue \(\bar c\), the positive
eigenlattice is \(k(1,0)\). The negative
eigenlattice has equation \(2u+cv=0\); reduction
modulo two gives \(v\in2k\), since \(\bar c\)
is invertible. It is consequently \(k(-c,2)\).
The map of Proposition~\ref{igl:prop-eigenspace-gluing}
sends \((u,v)\) to eigenbasis coordinates
\((2u+cv,v)\). Their residues satisfy
\(\bar v=(\bar c)^{-1}\overline{2u+cv}\),
which proves the claimed gluing parameter and
its exact relation to the matrix representatives.

For \(\mathbb Z\), the field \(k_0\) is
\(\mathbb F_2\), whose unit group has one
element; this gives the two asserted classes.
For the second ring, \(\omega^2-\omega+3=0\)
and its complex norm is
\[
 N(a+b\omega)=a^2+ab+3b^2
             =(a+b/2)^2+11b^2/4.
\]
This norm is Euclidean. For every \(z\in\mathbb C\),
choose an integer \(b\) so that
\(|\operatorname{Im}(z-b\omega)|\leq\sqrt{11}/4\),
then an integer \(a\) so that
\(|\operatorname{Re}(z-b\omega-a)|\leq1/2\).
It follows that
\[
 |z-(a+b\omega)|^2\leq\tfrac14+\tfrac{11}{16}
                         =\tfrac{15}{16}<1.
\]
Applying this to a quotient of two ring elements
gives a remainder of norm strictly below that of the divisor,
so the ring is a PID. A unit must have norm one;
the completed-square expression forces \(b=0\)
and \(a=\pm1\), so these are all its units.
Reduction of its defining polynomial modulo two
is \(T^2+T+1\), irreducible over \(\mathbb F_2\).
Thus \(k_0\cong\mathbb F_4\), and the image
of both units is one. Its three nonzero residues
are \(1,\bar\omega,\bar\omega^2\), yielding
exactly the three nonsplit classes stated.
\end{proof}

\paragraph{From a slope to a reflection.}\label{igl:par-lattice}
The two choices of parameter can be compared using the calculations of
\citet[E04--E05 and P3]{IVNotesShadows} and
\citet[P5]{IVLateInvolutions}. For a line of slope \(\bar\lambda\ne0\)
in the reduction of \(k^2\), the inverse image has basis
\((1,\lambda),(0,2)\). The sign change on the second coordinate
has matrix
\(\left(\begin{smallmatrix}1&0\\-\lambda&-1\end{smallmatrix}\right)\).
The matrix \(A_c\) therefore represents this class when
\(\bar c=\bar\lambda^{-1}\). For example \(1+\omega\) and
\(\omega^2\) differ by \(4\), so either lift works in the
list above. Inversion exchanges the two nontrivial slopes in
\(\mathbb F_4^\times\).

For the diagonal line over \(\mathbb F_2\), Grothendieck
chooses instead \(u=(2,0), v=(1,1)\). Every pair of integers
of the same parity is a unique linear combination of these.
Here \(\sigma u=u,\ \sigma v=u-v\), giving \(A_1\).
Thus the eigenvectors \(u_+=u,\ u_-=2v-u\) span a sublattice
of index two. In their coordinates the full lattice consists of
\(x u_++y u_-\) with \(x,y\in\tfrac12\mathbb Z\) and
\(x-y\in\mathbb Z\). For the split class both coordinates are
integers. This is the pair of lattices on scans~93 and~100.
In the regular hexagon one can take \(u=1,\ v=e^{\pi i/3}\),
since \(\bar v=1-v\).

There is also a representation-theoretic description. The split
lattice is the direct sum of the trivial and sign representations.
In the nonsplit case \(v,\sigma v\) form a basis interchanged by
the involution, giving the regular representation of the cyclic
group of order two. These are the possibilities in rank two with
both signs in the Diederichsen--Reiner classification over
\(\mathbb Z\) as stated by \citet[p.~33]{IVKida1995}.
The unit calculation over a general principal ideal domain
was made directly above.
\section{The endpoint maps of rank-two extension duality}
\label{etd:sec-extension-duality}

Cote~84 constructs the alternating duality of a rank-two
bundle on scans~95--97. Its determinant convention
and its two endpoint maps are explicit: the map on the
kernel is \(-1\), and the map on the quotient is \(+1\).
The following statement records that source theorem with
its inverse and its exact pushout comparison
\citep[scans~95--97, handwritten folios~94--96]{GrothCote84}.

\begin{proposition}[Twisted duality with its endpoint signs]
\label{etd:prop-twisted-duality}
On any scheme \(X\), let
\[
 0\longrightarrow L\xrightarrow{i}E
 \xrightarrow{\psi}\mathcal O_X\longrightarrow0
\]
be an exact sequence of \(\mathcal O_X\)-modules,
where \(L\) is invertible. Put
\(E^\dagger=\mathcal Hom(E,L)\), and define
\[
 j(\ell)(y)=\psi(y)\ell,
 \qquad \pi(f)=f\circ i\in
       \mathcal End(L)=\mathcal O_X.
\]
These maps form an exact sequence
\[
 0\longrightarrow L\xrightarrow{j}E^\dagger
 \xrightarrow{\pi}\mathcal O_X\longrightarrow0.
\]
The formula
\[
 i\bigl(g(x)(y)\bigr)=\psi(x)y-\psi(y)x
\]
defines an isomorphism \(g:E\xrightarrow{\sim}E^\dagger\)
whose endpoint identities are
\[
 g\,i=-j,
 \qquad \pi g=\psi.
\]
For a local section \(e\) satisfying \(\psi(e)=1\),
its inverse is
\[
 g^{-1}(f)=\pi(f)e-i(f(e)),
\]
and this expression is independent of the chosen lift.

The determinant convention
\[
 \alpha:L\xrightarrow{\sim}\det E,
 \qquad \alpha(\ell)=e\wedge i(\ell)
\]
is likewise independent of the lift and satisfies
\(\alpha(g(x)(y))=x\wedge y\).
Finally, the pushout of the original extension by
\(-\operatorname{id}_L\) has an isomorphism to the
twisted-dual extension that induces the identity on
both endpoints:
\[
 \begin{split}
 (E\oplus L)/\{(i(u),u):u\in L\}
       &\longrightarrow E^\dagger,\\
 [(x,\ell)]&\longmapsto g(x)+j(\ell).
 \end{split}
\]
Its inverse sends \(f\) to \([(g^{-1}(f),0)]\).
All these formulas hold over every characteristic.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{etd:proof-twisted-duality}
The surjection to \(\mathcal O_X\) locally has a
section obtained by lifting one. Such a lift \(e\)
gives the exact direct-sum maps
\[
 L\oplus\mathcal O_X\longrightarrow E,
 \qquad (u,t)\longmapsto i(u)+te,
\]
with inverse
\(x\mapsto(i^{-1}(x-\psi(x)e),\psi(x))\).
Thus \(E\) is locally free of rank two. Every
endomorphism of an invertible module is multiplication
by one scalar: in a local generator this is immediate,
and changing that generator by a unit leaves the scalar
unchanged. This proves the indicated identification
\(\mathcal End(L)=\mathcal O_X\).

In the chosen direct sum, a map \(f:E\to L\) is
uniquely specified by the pair
\((b,a)=(f(e),\pi(f))\), acting by
\[
 f(i(u)+te)=au+tb.
\]
In these coordinates \(j\) is
\(\ell\mapsto(\ell,0)\) and \(\pi\) is
\((b,a)\mapsto a\). This proves the exactness
of the twisted-dual sequence, locally and therefore
globally.

Applying \(\psi\) to \(\psi(x)y-\psi(y)x\)
gives zero, so it lies in the image of the injective
map \(i\). The formula defining \(g\) therefore
specifies a unique section of \(L\), and is
bilinear in \(x,y\). In the two local coordinate
systems just given, substitution yields
\[
 g:(u,t)\longmapsto(-u,t).
\]
This is invertible over any base ring and already
proves its two stated endpoint maps. Intrinsically,
for \(\ell\in L\) and \(x\in E\),
\[
 g(i\ell)(y)=-\psi(y)\ell=-j(\ell)(y),
 \qquad g(x)(i\ell)=\psi(x)\ell,
\]
which gives the same identities without a splitting.

For \(f\in E^\dagger\), let \(a=\pi(f)\) and
\(b=f(e)\). The local inverse is \(ae-i(b)\).
If the lift changes to \(e'=e+i(v)\), then
\(f(e')=b+av\), so
\[
 ae'-i(f(e'))=ae+i(av)-i(b+av)=ae-i(b).
\]
These inverse formulas agree on overlaps and thus
give a global inverse. Substituting either local
pair \((u,t)\) or \((b,a)\) also verifies both
composites directly.

Changing \(e\) to \(e+i(v)\) does not change
\(e\wedge i(\ell)\), since two sections of the
rank-one submodule \(i(L)\) have zero wedge.
The map \(\alpha\) is an isomorphism because
\(e,i(\ell)\) are a frame whenever \(\ell\)
is a frame of \(L\). Write
\(x=i(u)+se\), \(y=i(v)+te\). Their wedge is
\[
 x\wedge y=s\,e\wedge i(v)-t\,e\wedge i(u)
          =\alpha(sv-tu).
\]
The defining formula for \(g\) gives precisely
\(g(x)(y)=sv-tu\). This proves the determinant
identity with the source's ordering of the wedge
factors.

For the pushout, the relation \((i(u),u)\) maps
to \(g(i(u))+j(u)=-j(u)+j(u)=0\), so the
displayed map is well defined. Its kernel injection
\(\ell\mapsto[(0,\ell)]\) maps to \(j(\ell)\),
and its quotient map is \([(x,\ell)]\mapsto\psi(x)\),
which agrees with \(\pi(g(x)+j(\ell))\).
For the claimed inverse, one composite is plainly
\(f\mapsto g(g^{-1}f)=f\). For the other use
\(g^{-1}j(\ell)=-i(\ell)\), obtaining
\[
 [(x,\ell)]\longmapsto[(x-i(\ell),0)]
                        =[(x,\ell)].
\]
The last equality is exactly the defining pushout
relation. This proves the full endpoint-preserving
comparison. No step divides by two; the same maps
and relations therefore apply also in characteristic
two, where the displayed negatives equal positives.
\end{proof}
\subsection{Source readings and corrections}
\subsubsection*{What the two reductions remember}
\label{igl:sf-eigenspace-ranks}
The opening of cote~67, scan~91 (manuscript folio~93), has
been read both as allowing a ring that need not be commutative
and as giving a commutative ring as an example
\citep[E06, E28--E29]{IVNotesShadows}
\citep[p.~127]{Hua2026}. Both readings allow the proof of
Proposition~\ref{igl:prop-eigenspace-gluing}. In the notation
\(M'=2M\subset P\oplus Q\), distinguish \(M'\cap Q=2Q\) from
\(M'\cap(2P\oplus Q)=2P\oplus2Q\). For the second equality
one subtracts the first component before applying the first.
The second intersection is the one needed before reduction.

The working sheet on scan~92 writes the sign change in the
abbreviated form \(x-y\). In the direct sum Claude Opus~5.5 reads this as
\((x,-y)\), the involution of
\citep[Theorem~26.1(3), pp.~127--128]{Hua2026}. The last image formula
there depends on what the signs index \citep[P5]{IVLateInvolutions}.
With \(P=M_+\) and \(M'=2M\), one has
\((1+\sigma)M'=2(1+\sigma)M\). This is \(4P\) in the split case
and equals \(2P\) precisely when \(U=P/2P\), by the projection
calculation on p.~\pageref{igl:par-half}. The same distinction
applies to the other sign with \(W\).

The corollary on scan~91 changes the module hypothesis
from free to projective, with freeness also appearing in
parentheses. On the broad reading with two acting injectively,
even a free module can fail the conclusion that both eigenspaces
are invertible. The disconnected example of GPT-6 Astra
(OpenAI), ChatGPT Pro mode, was also worked out by Claude
Opus~5.5 (Anthropic), effort max
\citep[E03]{IVNotesShadows}
\citep{Cote67EarlierEigenspaceCorrectionC7}.
The variant with signs constant on each of the two components,
the domain \(\mathbb Z[x,y]/(x^2-2y)\), the proofs of
Propositions~\ref{igl:prop-eigenspace-gluing}
and~\ref{igl:prop-rank-one-scope} and the earlier comparison
with the manuscript are due to GPT-6 Astra in ChatGPT Pro mode.
See also the other two rings on p.~\pageref{igl:par-domains}.

\subsubsection*{Lifting bases modulo two}
\label{igl:sf-unit-image}
On scan~100 (folio~102) a longer passage about a family of lines
is struck through. The condition \(k^\times\to k_0^\times\)
surjective also occurs in the right margin, outside the deletion.
The adjoining line asks that every basis of each reduced line
lift to a basis. Once a generator is chosen this says exactly
that every nonzero residue lifts to a unit. The reading of Claude Opus~5.5 retains precisely this
lifting hypothesis. It holds over \(\mathbb Z\), since the
only nonzero residue modulo two is \(1\).
The two-class corollary of the manuscript is listed separately
among the points left unproved in \citep[\S26, p.~129]{Hua2026}.

The general quotient of units in
Proposition~\ref{igl:prop-integral-conjugacy} and the comparison
of \(\mathbb Z\) with \(\mathbb Z[(1+\sqrt{-11})/2]\)
are due here to the calculations of GPT-6 Astra in ChatGPT
Pro mode and their rederivation by Claude Opus~5.5, effort max
\citep[E04--E05 and P3]{IVNotesShadows}
\citep{Cote67EarlierInvolutionConjugacyCorrectionC7}.
The explicit conjugators, comparison with gluing, Euclidean
bound and earlier manuscript check are by GPT-6 Astra in
ChatGPT Pro mode. For the slope calculation and Euclidean
bound see also \citet[Part~A.7 of both studies]{IVCollarStudies}.

\subsubsection*{The rank-two duality sign is explicit in the source}
\label{etd:sf-twisted-duality}
Cote~84, scan~95, defines
\(\alpha(\ell)=e\wedge i(\ell)\) for a lift
\(\psi(e)=1\), and obtains
\(g(x)(y)=\psi(x)y-\psi(y)x\).
Scan~96 proves the scalar in this
identity is one and calls the resulting map a
morphism of extensions. Scan~97 gives
its actual endpoint diagram, with
\(-\operatorname{id}_L\) on the kernel and
\(\operatorname{id}_{\mathcal O_X}\) on the
quotient, and checks both squares. These are
handwritten folios~94--96, respectively.

The endpoint signs are therefore already part
of Grothendieck's proof. In the transcription of folio~96 by Claude Opus~5.5 the left arrow is marked
\(\mathrm{id}\). We read a short minus just before the letters,
beside the vertical stroke. Both the evaluation at a section of
the kernel on that same leaf and the split diagram on the next
give \(-\mathrm{id}\), as does the interpretation by Claude Opus~5.5 of folios~94--97. See also the
two readings across the page break
\citep[K84-06, U11 and P9, and K84-07, scans~97--98]{IVK84135}
and the coordinate comparisons
\citep[SA02-2, CL-SA02-001 and C05]{IVD80134}
\citep[first reading, \S1]{IVPairing166}.
The same sign occurs on scans~134 and~136. The change in the
product of two splittings is a further calculation, given in
Proposition~\ref{ctd:prop-transition-factor}.

Proposition~\ref{etd:prop-twisted-duality} preserves
that result and that convention. Its explicit
inverse and pushout isomorphism show exactly
which endpoint-preserving extension comparison
the source supplies. The complete verification
and inverse formulas here are by GPT-6 Astra
(OpenAI), ChatGPT Pro mode.
\section{Binary polar duality and the two tensor pushouts}
\label{bp:sec-binary-polar-pushouts}

The rank-two duality used for an extension also transports an arbitrary
binary quadratic form to its determinant-twisted dual. We first specify
that transport, including its sign. We then construct the two module
pushouts occurring in the product of quadratic algebras and give their
perfect pairing and transpose maps over every commutative base.

\subsection{The polar map and its determinant}
Let \(R\) be a commutative ring, let \(A\) be a locally free
\(R\)-module of rank two, and set \(E=A^\vee\) and
\(L=\bigwedge^2E\). A quadratic form here means an element
\(N\in\operatorname{Sym}^2E\), evaluated on \(A\); this convention
includes characteristic two. Its polar map is
\[
 \varphi_N:A\longrightarrow E,\qquad
 \varphi_N(x)(y)=N(x+y)-N(x)-N(y).
\]
The determinant of this linear map belongs to
\(\operatorname{Hom}(\bigwedge^2 A,\bigwedge^2 E)
 =L^{\otimes2}\), using the natural evaluation of the two
determinant lines. Put \(\delta_N=-\det(\varphi_N)\).

\begin{theorem}[The determinant-twisted binary identity]
\label{bp:thm-polar-identity}
The map
\begin{equation}\label{bp:eq-j-map}
 j:A\otimes L\longrightarrow E,\qquad
 j(a\otimes\omega)(b)=\omega(a\wedge b)
\end{equation}
is an isomorphism. Transporting \(N\) through its inverse gives a
quadratic form \(Q_N:E\to L^{\otimes2}\) satisfying
\begin{equation}\label{bp:eq-polar-identity}
 Q_N(\varphi_N(x))=-N(x)\delta_N
 \qquad(x\in A).
\end{equation}
All these constructions commute with arbitrary change of base and
with isomorphisms of the quadratic module.

More explicitly, for a basis \(e_1,e_2\), put
\(\omega=e_1^\vee\wedge e_2^\vee\) and
\(N(xe_1+ye_2)=a x^2+bxy+c y^2\). Then
\begin{align}
 j^{-1}(u e_1^\vee+v e_2^\vee)
   &=(v e_1-u e_2)\otimes\omega,\label{bp:eq-j-inverse}\\
 Q_N(u e_1^\vee+v e_2^\vee)
   &=(c u^2-buv+a v^2)\omega^{\otimes2},\label{bp:eq-dual-quadratic}\\
 \delta_N&=(b^2-4ac)\omega^{\otimes2}.\label{bp:eq-discriminant}
\end{align}
No nondegeneracy or invertibility of two is required.
\end{theorem}
\sourcecredit{Grothendieck's cote~84 scan~98 states the
negative-sign identity for every rank-two module and quadratic form;
scans~94--98 specify the determinant and extension maps
\citep{GrothCote84}. For the norm of a quadratic algebra, the calculation in \citep[Theorem~46.3(5), p.~229]{Hua2026} gives the same sign.
See p.~\pageref{bp:sf-polar-sign} for the earlier displays.
The coordinate-free maps and proof here are due to
GPT-6 Astra (OpenAI), ChatGPT Pro mode.}

\begin{proof}\leavevmode\phantomsection\label{bp:thm-polar-identity:proof}
In the displayed basis,
\[
 j((x e_1+y e_2)\otimes\omega)
   =-y e_1^\vee+x e_2^\vee.
\]
Composing this formula with \eqref{bp:eq-j-inverse} in either order
is the identity. Thus \(j\) is locally an isomorphism with the
specified inverse, and consequently is an isomorphism globally.
The quadratic form on \(A\otimes L\) is defined locally by
\(a_0\otimes\ell\mapsto N(a_0)\ell^{\otimes2}\); scaling
\(\ell\) and the associated coefficient inversely leaves this
expression unchanged. This defines the transport globally and gives
\eqref{bp:eq-dual-quadratic}.

The polar matrix and its determinant are
\[
 P_N=\begin{pmatrix}2a&b\\b&2c\end{pmatrix},\qquad
 \det P_N=4ac-b^2.
\]
The determinant-line identification used here sends the map
\(e_1\wedge e_2\mapsto r\omega\) to
\(r\omega\otimes\omega\); its inverse is that same specified
map on the basis of \(\det A\). These mutually inverse maps are
the tensor-evaluation identification on a line, so they agree on
overlaps through its dual basis transformations.
Substitution into the transported form gives
\begin{align*}
 &Q_N(\varphi_N(xe_1+ye_2))/\omega^{\otimes2}\\
 &\quad=c(2ax+by)^2-b(2ax+by)(bx+2cy)\\
 &\qquad{}+a(bx+2cy)^2\\
 &\quad=(4a^2c-ab^2)x^2+(4abc-b^3)xy\\
 &\qquad{}+(4ac^2-b^2c)y^2\\
 &\quad=-(b^2-4ac)(a x^2+bxy+c y^2).
\end{align*}
The notation in the first line denotes the coefficient in the
chosen basis of the invertible module, not division by a ring
element. This is a polynomial identity with integral coefficients,
so it proves \eqref{bp:eq-polar-identity} over every ring, including
all degenerate forms and characteristic two.

Here are the exact naturality maps. An isomorphism
\(f:A\to A'\), with \(N'=N\circ f^{-1}\), induces
\(f^{-\vee}:E\to E'\) and
\(\det(f^{-\vee}):L\to L'\). Evaluation on \(f(b)\) proves
\[
 j'\bigl(f(a)\otimes\det(f^{-\vee})(\omega)\bigr)
   =f^{-\vee}\bigl(j(a\otimes\omega)\bigr).
\]
The inverse square follows by composing with \(j^{-1}\) and
\((j')^{-1}\). Polarization gives
\(\varphi_{N'}=f^{-\vee}\varphi_N f^{-1}\); taking exterior
powers gives the stated transformation of \(\delta_N\), and
transport through the preceding square gives that of \(Q_N\).
For any \(R\to R'\), the maps
\(A^\vee\otimes_R R'\to(A\otimes_R R')^\vee\) send
\(\lambda\otimes s\) to \(a\otimes t\mapsto st\lambda(a)\).
The dual-basis formula is their inverse on each free chart; hence
they are isomorphisms globally. Exterior powers have the analogous
wedge map and inverse on bases. These identify every displayed
formula with its scalar extension, proving arbitrary base-change
compatibility and the gluing assertions.

\paragraph{Comparison with the extension coordinates.}
For \(0\to L_0\to E\xrightarrow{\psi}R\to0\), choose a
local lift \(x_0\) of \(1\). The map
\(\alpha:L_0\to\det E\), \(u\mapsto x_0\wedge u\), is
independent of the lift: the difference of two lifts lies in the
rank-one module \(L_0\), whose second exterior power vanishes.
In a basis \(u_0\) of \(L_0\), let \(1,v\) be the basis of
\(A=E^\vee\) dual to \(x_0,u_0\). Grothendieck's extension
map is
\[
 g(x)(y)=\psi(x)y-\psi(y)x,
 \qquad g(\lambda x_0+u u_0)=-u\,1+\lambda v
 \quad\text{in }A\otimes L_0.
\]
The displayed expression includes the factor \(u_0\) in the
tensor product. Formula~\eqref{bp:eq-j-inverse} proves the precise
comparison
\[
 (\mathrm{id}_A\otimes\alpha)g=-j^{-1}.
\]
Multiplication by \(-1\) is its own inverse and leaves a quadratic
form unchanged. Thus for
\(N(\lambda1+v_0v)=\lambda^2-bv_0\lambda+c v_0^2\), the
transport is exactly
\[
 Q_N(u u_0+\lambda x_0)
   =(u^2+b u\lambda+c\lambda^2)\alpha(u_0)^{\otimes2},
\]
with the source's coefficient convention. This proves the relation
of the two sign conventions by an actual isomorphism.

Finally, over \(\mathbb Z\), take \(N(x,y)=x^2+y^2\). Then
\(\delta_N=-4\omega^{\otimes2}\),
\(\varphi_N(1,0)=(2,0)\), and
\(Q_N(2,0)=4\omega^{\otimes2}\). The negative right side in
\eqref{bp:eq-polar-identity} is \(4\omega^{\otimes2}\); the
positive-sign alternative is \(-4\omega^{\otimes2}\). Their
difference is the nonzero section \(8\omega^{\otimes2}\).
\end{proof}

\paragraph{On which line does the equation vanish?}
\label{bp:par-affine-zero}
On scans~94--95 of \citet{GrothCote84} the norm and the equation
of the cover have opposite middle coefficients. To see the
effect on a point, take \(E=A^\vee\) for a quadratic algebra,
\(\psi(x)=x(1)\), \(L_0=\ker\psi\) and a lift \(x_0\) of \(1\).
Then \(A=R1\oplus L_0^\vee\), where the second summand is
\(\ker x_0\). Thus the \(u\) at the foot of scan~94 belongs to
\(L_0^\vee\), even though the last line names \(L_0\).
The trace \(T\) gives \(b=2x_0-T\in L_0\).
Restrict the norm to the second summand to get
\(c\in L_0^{\otimes2}\). For \(v\in L_0\) one has
\[
 \begin{aligned}
 N(\lambda1+u)&=\lambda^2-\lambda\langle u,b\rangle
                       +\langle u^{\otimes2},c\rangle,\\
 (x_0+v)(\lambda1+u)&=\lambda+\langle u,v\rangle.
 \end{aligned}
\]
Locally choose \(u\) to generate \(L_0^\vee\). Its equation is
\(u^2+\langle u,b\rangle u+\langle u^{\otimes2},c\rangle=0\).
The functional respects multiplication precisely when its value
on \(u\) satisfies this equation. Evaluating against
\(u^{\otimes2}\) therefore gives the test
\[
 Q_N(x_0+v)=v^{\otimes2}+bv+c=0,
 \qquad bv=b\otimes v,
\]
using \(\alpha\) to identify the value lines. This is the affine
meaning of \(Q(v)=0\) on scan~95. On the kernel itself the
homogeneous form has value \(v^{\otimes2}\).
For example, with \(A=\mathbf Z[u]/(u^2+1)\), the constant-term
functional has \(v=0\) and fails the multiplicative test at \(u^2\).
Compare the reading of folios~93--94 by Claude Opus~5.5,
\citet[K84-06, U10 and P8]{IVK84135} and
\citet[D17-6117, 6129 and 6131]{IVD80134}.
For the intrinsic change of frame see p.~\pageref{dpr:par-affine-line}.

\subsection{The boundary module and the tensor involution}
Let \(A_1,A_2\) be commutative unital quadratic \(R\)-algebras,
finite locally free of rank two. Write
\(T_i=\operatorname{Tr}_{A_i/R}\),
\(\sigma_i(a)=T_i(a)1-a\),
\(B=A_1\otimes_R A_2\), \(\sigma=\sigma_1\otimes\sigma_2\),
and \(\mathcal N=1+\sigma\). Put
\[
 C=(A_1\otimes1)+(1\otimes A_2)\subset B,\qquad
 C_i=A_i/R1_i,
\]
and set
\begin{equation}\label{bp:eq-algebra-pushout}
 P=(B\oplus R)/\{(c,-\tau(c)):c\in C\},\qquad
 \tau(a\otimes1+1\otimes b)=T_1(a)+T_2(b).
\end{equation}
Write \(q(b)=[b,0]\) and \(e=[0,1]\). The map \(q\) is a
map of modules; the construction here specifies its complete module
and duality properties.

\begin{theorem}[The tensor norm map and its exact injection criterion]
\label{bp:thm-tensor-norm}
There are natural exact sequences
\[
 \begin{gathered}
 0\longrightarrow R\xrightarrow{r\mapsto(r1,-r1)}
 A_1\oplus A_2\longrightarrow C\longrightarrow0,\\
 0\longrightarrow C\longrightarrow B\longrightarrow
 C_1\otimes C_2\longrightarrow0,
 \end{gathered}
\]
where \((a,b)\mapsto a\otimes1+1\otimes b\). In particular
\(C\) has rank three. The module \(P\) has rank two and fits in
\[
 0\longrightarrow R\xrightarrow{r\mapsto re}P
 \xrightarrow{[b,r]\mapsto\overline b}C_1\otimes C_2
 \longrightarrow0.
\]
There is a unique linear map
\begin{equation}\label{bp:eq-norm-factorization}
 \begin{gathered}
 \iota:P\longrightarrow B,\qquad
 \iota([b,r])=\mathcal N(b)+r1,\\
 \iota q=\mathcal N,\qquad\iota(e)=1.
 \end{gathered}
\end{equation}
It satisfies \(\mathcal N^2=2\mathcal N\) and
\(\sigma\mathcal N=\mathcal N\).

On a local presentation
\(A_i=R[u_i]/(u_i^2-t_i u_i+n_i)\), the elements
\(e,w=q(u_1u_2)\) form a basis of \(P\), and
\begin{equation}\label{bp:eq-norm-generator}
 \iota(w)=2u_1u_2-t_2u_1-t_1u_2+t_1t_2.
\end{equation}
The map \(\iota\) is universally injective precisely when the
local ideal \((2,t_1,t_2)\) is the unit ideal. Equivalently, at
each prime with residue characteristic two at least one of the two
quadratic fibers is \emph{\'etale}. In this precise scope, after
every base change,
\begin{equation}\label{bp:eq-invariant-image}
 \operatorname{im}\iota=\operatorname{im}\mathcal N=B^\sigma.
\end{equation}
The coefficient formulas in the proof give the inverse from the
invariants to \(P\).
On each free chart its kernel without that universal condition is
exactly \(\operatorname{Ann}_R(2,t_1,t_2)w\).
\end{theorem}
\sourcecredit{The crossed-out computation on cote~84 physical
page~99 is followed by the restarted transpose construction on
page~100 and the live pushout and tensor-involution formulas on
pages~101--102 \citep{GrothCote84}. Page~102 also
states the fiberwise \emph{\'etale} condition in characteristic two.
Voight's Construction~3.14 and subsequent remarks use the same
element \(u_1u_2+\sigma_1(u_1)\sigma_2(u_2)\) and exhibit its
possible vanishing in characteristic two
\citep{VoightQuadratic2016C3}. The comparison uses his standard-involution and discriminant discussion, Construction~3.14,
its intervening proof and remarks, and the change-of-basis and gluing
proofs through Corollary~3.20, pp.~17--19 of the author PDF.
For the square term see p.~\pageref{bp:sf-voight-coefficient:argument}.
The exact universal criterion and inverse maps are due to
GPT-6 Astra (OpenAI), ChatGPT Pro mode. See also
\citet[SA02-4--5 and CL-SA02-003]{IVD80134}.}

\begin{proof}\leavevmode\phantomsection\label{bp:thm-tensor-norm:proof}
Locally the unit of \(A_i\) extends to a basis. Indeed its image in
each two-dimensional residue algebra is nonzero, since that algebra
is unital and nonzero. On a free chart one coordinate of the unit
is therefore invertible in a neighborhood of the point; elementary
basis operations put that vector first. In such a basis \(1,u_i\),
write \(u_i^2=t_i u_i-n_i\). Multiplication by \(u_i\) has
matrix \(\left(\begin{smallmatrix}0&-n_i\\1&t_i\end{smallmatrix}\right)\),
so \(T_i(a+b u_i)=2a+b t_i\). Substitution shows that
\(u_i\mapsto t_i-u_i\) respects the same quadratic equation.
It defines an algebra automorphism with square one, and is exactly
\(\sigma_i\). These constructions use trace and hence agree on
overlaps and under arbitrary base change.

In the basis \(1,u_1,u_2,u_1u_2\) of \(B\), the module
\(C\) is freely spanned by the first three vectors. The kernel of
\(A_1\oplus A_2\to C\) is exactly
\(\{(r1,-r1):r\in R\}\). The quotient map to
\(C_1\otimes C_2\) sends \(u_1u_2\) to
\(\overline{u_1}\otimes\overline{u_2}\) and kills those first
three vectors; the map from its quotient sending that tensor to the
class of \(u_1u_2\) is the inverse. This proves the first two
sequences and their natural identifications.

The two trace prescriptions agree on the intersection \(R1\),
since both traces of \(r1\) equal \(2r\). Thus \(\tau\)
is well defined. In the pushout its relations are exactly
\[
 q(1)=2e,\qquad q(u_1)=t_1e,\qquad q(u_2)=t_2e.
\]
For \(b=a+b_1u_1+b_2u_2+d u_1u_2\), the mutually inverse
coordinate maps are
\begin{equation}\label{bp:eq-pushout-coordinates}
 [b,r]\longmapsto(r+2a+t_1b_1+t_2b_2,d),\qquad
 (h,d)\longmapsto he+dw.
\end{equation}
They prove the remaining exact sequence and local freeness. The
universal pushout property is equally explicit: maps
\(f:B\to M\), \(g:R\to M\) with \(f|_C=g\tau\)
give \([b,r]\mapsto f(b)+g(r)\), and restriction to the two
summands is inverse to this construction.

Since \(\sigma^2=1\), multiplication of the operators gives
\(\mathcal N^2=2\mathcal N\) and
\(\sigma\mathcal N=\mathcal N\). On \(a\otimes1\),
\(\mathcal N(a\otimes1)=T_1(a)1\), and the identical
formula holds on \(1\otimes A_2\). Thus
\(\mathcal N|_C=\tau(\cdot)1\); the pushout property gives
\eqref{bp:eq-norm-factorization} and its uniqueness. Applying
\(1+\sigma\) to \(u_1u_2\) gives
\eqref{bp:eq-norm-generator}.

Replace the source basis vector \(w\) by
\(w-t_1t_2e\). In the target basis the matrix of \(\iota\)
now has columns
\[
 (1,0,0,0)^{\mathsf t},\qquad(0,-t_2,-t_1,2)^{\mathsf t}.
\]
In the original basis, the coefficient of \(w\) in a kernel
element is annihilated by \(2,t_1,t_2\); its product with
\(t_1t_2\) then also vanishes, and the constant coefficient
forces the coefficient of \(e\) to be zero. This proves the
stated kernel formula with its converse. Under
\(u_i'=a_i u_i+r_i\), the trace parameter becomes
\(t_i'=a_i t_i+2r_i\); because \(a_i\) is a unit, the
ideal \((2,t_1,t_2)\) is unchanged.
If the ideal generated by \(2,t_1,t_2\) is proper, take a prime
containing it and change base to its residue field. The second
column becomes zero, while its source vector is nonzero. Hence
universal injectivity fails. If the ideal is the unit ideal, the
open sets where one of its three generators is invertible cover
the chart. There the second column has a linear left inverse,
obtained by dividing the corresponding coordinate by that unit;
together with the first column this splits the injection. This
argument persists after every base change. It proves both directions
of the criterion. In a characteristic-two residue field the
polynomial \(X^2-t_iX+n_i\) has derivative \(-t_i\). Its
quotient is \emph{\'etale} exactly when \(t_i\ne0\): for
nonzero derivative it is separable, while for zero derivative it
has a repeated root after algebraic closure. This proves the
equivalent fiberwise wording.

For the complete inverse on invariants, write
\(z=a+b u_1+c u_2+d u_1u_2\). The equation \(\sigma z=z\)
is precisely
\begin{equation}\label{bp:eq-invariant-coefficients}
 2b=-dt_2,\qquad 2c=-dt_1,\qquad
 bt_1+ct_2+dt_1t_2=0.
\end{equation}
On the three indicated opens put respectively
\[
 \lambda=d/2,\qquad\lambda=-c/t_1,\qquad\lambda=-b/t_2.
\]
Equations~\eqref{bp:eq-invariant-coefficients} give in every case
\(d=2\lambda\), \(b=-\lambda t_2\), and
\(c=-\lambda t_1\). Thus
\begin{equation}\label{bp:eq-invariant-inverse}
 z\longmapsto(a-\lambda t_1t_2)e+\lambda w
\end{equation}
is inverse to \(\iota\) on the invariants. Injectivity proves
that these local inverses agree on intersections. The ideal of
trace values \(\tau(C)\) is \((2,t_1,t_2)\); when it is the
unit ideal, choose locally \(c_0\in C\) with \(\tau(c_0)=1\).
Then \(q(c_0)=e\), so \(q\) is surjective. Consequently
\(\operatorname{im}(\iota q)=\operatorname{im}\iota\), proving
\eqref{bp:eq-invariant-image}. All formulas are unchanged after
base change, as claimed.

The basis transition is also explicit. Replacing
\(u_i\) by \(u_i'=a_i u_i+r_i\), with \(a_i\) a unit,
replaces \(w\) by
\[
 w'=a_1a_2w+(a_1r_2t_1+r_1a_2t_2+2r_1r_2)e.
\]
Its inverse solves this equation for \(w\); \(e\) is fixed.
The tensor generator in Voight's presentation is precisely
\(\iota(w)=u_1u_2+\sigma_1(u_1)\sigma_2(u_2)\).
Sending our \(e,w\) to the named module basis \(1,w\) of that
presentation, and back by the inverse basis assignment, gives the
exact comparison of the underlying free modules; the displayed
transition agrees with the same expansion of his generator.

Finally let \(R=\mathbb F_2\) and
\(A_i=R[\epsilon_i]/(\epsilon_i^2)\). Here \(t_i=n_i=0\),
\(\sigma_i=1\) and \(\mathcal N=0\). The module \(P\)
still has basis \(e,w\), whereas \(\iota(e)=1\) and
\(\iota(w)=0\). Therefore
\(\ker\iota=Rw\), \(\operatorname{im}\iota=R1\),
\(\operatorname{im}\mathcal N=0\), and \(B^\sigma=B\).
These are the exact maps and submodules in the failed case.
\end{proof}

\subsection{The dual pushout and the full pairing}
Put \(E_i=A_i^\vee\), let
\(\psi_i:E_i\to R\) be evaluation at \(1_i\), and set
\(L_i=\ker\psi_i=C_i^\vee\), \(L=L_1\otimes L_2\),
\(F=E_1\otimes E_2\). The trace functional is an element
\(T_i\in E_i\) with \(\psi_i(T_i)=2\). The transpose of
\(\sigma_i\) and the associated map to \(L_i\) are
\[
 \sigma_i^E(x)=\psi_i(x)T_i-x,\qquad
 \pi_i(x)=2x-\psi_i(x)T_i.
\]
The second map has image in \(L_i\) and restricts to
\(2\mathrm{id}\) on \(L_i\). Define
\[
 D=(E_1\otimes L_2)+(L_1\otimes E_2)\subset F,
 \qquad \mathcal N_E=1+\sigma_1^E\otimes\sigma_2^E.
\]
There is a map \(\pi:D\to L\) whose two restrictions are
\(\pi_1\otimes\mathrm{id}\) and
\(\mathrm{id}\otimes\pi_2\). Write
\begin{equation}\label{bp:eq-dual-pushout}
 Q=(F\oplus L)/\{(d,-\pi(d)):d\in D\},\qquad
 q_E(x)=[x,0],\qquad j_L(u)=[0,u].
\end{equation}
The symbol \(Q\) in this subsection denotes the pushout module;
the earlier quadratic form is always denoted \(Q_N\).

\begin{theorem}[The paired tensor pushouts]
\label{bp:thm-paired-pushouts}
The boundary \(D\) has rank three and the following displayed map
is an isomorphism, with the indicated component inclusions:
\[
 \frac{(E_1\otimes L_2)\oplus(L_1\otimes E_2)}
       {\{(u,-u):u\in L\}}
 \xrightarrow{[(x,y)]\mapsto x+y}D.
\]
Together with the boundary presentation of \(C\), this gives the
exact sequences and their pushouts
\[
 \begin{gathered}
 0\longrightarrow D\longrightarrow F
   \xrightarrow{\psi_1\otimes\psi_2}R\longrightarrow0,\\
 0\longrightarrow L\xrightarrow{j_L}Q
   \xrightarrow{[x,u]\mapsto\psi_1\otimes\psi_2(x)}R
   \longrightarrow0,\\
 0\longrightarrow R\xrightarrow{r\mapsto re}P
   \xrightarrow{[b,r]\mapsto\beta(b)}L^\vee
   \longrightarrow0,
 \end{gathered}
\]
where \(\beta:B\to C_1\otimes C_2=L^\vee\) is the quotient
map with its tensor-evaluation identification.

The formula
\begin{equation}\label{bp:eq-full-pairing}
 \begin{gathered}
 \bigl\langle[b,r],[x,u]\bigr\rangle\\
 =\langle\mathcal N b,x\rangle+\langle\beta(b),u\rangle
    +r(\psi_1\otimes\psi_2)(x)
 \end{gathered}
\end{equation}
descends to a perfect pairing \(P\times Q\to R\). The
unadorned pairing \(B\times F\to R\) is tensor evaluation.
The resulting isomorphisms \(P\to Q^\vee\) and
\(Q\to P^\vee\) have the explicit inverses given below.

The map
\begin{equation}\label{bp:eq-dual-norm}
 \iota_E:Q\longrightarrow F,\qquad
 [x,u]\longmapsto\mathcal N_E x+u
\end{equation}
is well defined. Relative to the perfect pairings, the maps
\(\iota:P\to B\) and \(\iota_E:Q\to F\) are exactly
the transposes of \(q_E:F\to Q\) and \(q:B\to P\),
respectively. In particular
\(\iota q=\mathcal N\) and
\(\iota_E q_E=\mathcal N_E\). Every construction and inverse
commutes with arbitrary change of base.
\end{theorem}
\sourcecredit{Cote~84 scans~180 and~184 give both pushout
presentations, their endpoint lines and the four parts of the
pairing, including the tensor-involution term
\citep{GrothCote84}. The two scalar boundary
prescriptions are directly visible there. Compare
\citet[SA02-6 and CL-SA02-004]{IVD80134} on the two modules and
\citet[second reading, \S4]{IVPairing166} on the pairing.
The descent, inverse duality maps and transpose comparison below
are due to GPT-6 Astra (OpenAI), ChatGPT Pro mode.
The source's repeated factor and scalar notation are recorded on
p.~\pageref{bp:sf-paired-pushouts}.}

\begin{proof}\leavevmode\phantomsection\label{bp:thm-paired-pushouts:proof}
The exact sequence \(0\to R\to A_i\to C_i\to0\) is
locally split with \(C_i\) of rank one, by the unit-basis proof
above. Dualizing the local split sequence gives
\(0\to C_i^\vee\to E_i\xrightarrow{\psi_i}R\to0\).
The inclusion sends a functional on \(C_i\) to its composite with
\(A_i\to C_i\); the inverse on \(\ker\psi_i\) sends a
functional vanishing on \(1_i\) to its uniquely induced quotient
functional. This proves \(L_i=C_i^\vee\) with both maps.
The tensor-evaluation map
\(C_1\otimes C_2\to(L_1\otimes L_2)^\vee\) sends
\(c_1\otimes c_2\) to
\(\lambda_1\otimes\lambda_2\mapsto
\lambda_1(c_1)\lambda_2(c_2)\); its inverse is the dual-basis
map locally, so it is an isomorphism globally.

In local bases \(1,u_i\) of \(A_i\), write \(p_i,v_i\)
for the dual bases. Then
\[
 \begin{gathered}
 \psi_i(p_i)=1,\qquad L_i=Rv_i,\qquad T_i=2p_i+t_i v_i,\\
 \pi_i(p_i)=-t_i v_i,\qquad\pi_i(v_i)=2v_i.
 \end{gathered}
\]
The basis of \(F\) is
\(p_1p_2,v_1p_2,p_1v_2,v_1v_2\), where juxtaposition means
tensor product. The boundary \(D\) is the span of the last three
vectors. Its two components intersect exactly in \(R v_1v_2=L\).
The kernel of their sum map is therefore
\(\{(u,-u):u\in L\}\), proving the claimed presentation
and rank. Each proposed restriction of \(\pi\) is
\(2\mathrm{id}\) on this intersection, so they give one
well-defined map on \(D\). The formulas on its basis are
\[
 \pi(v_1p_2)=-t_2 v_1v_2,\quad
 \pi(p_1v_2)=-t_1 v_1v_2,\quad
 \pi(v_1v_2)=2v_1v_2.
\]

Put \(z=q_E(p_1p_2)\) and \(\ell=j_L(v_1v_2)\).
The maps
\begin{align*}
 &[a p_1p_2+b v_1p_2+c p_1v_2+d v_1v_2,
                                  h v_1v_2]\\
 &\hspace{35mm}\longmapsto
             (a,h-t_2b-t_1c+2d),\\
 &(a,h)\longmapsto az+h\ell
\end{align*}
are mutually inverse. They prove that \(z,\ell\) form a basis
of \(Q\), that \(j_L\) is injective, and that its quotient is
the indicated copy of \(R\). These are local coordinates for the
globally specified quotient maps. Their actual transition is as
follows. For \(u_i'=a_i u_i+r_i\), the dual bases are
\(p_i'=p_i-r_i a_i^{-1}v_i\) and \(v_i'=a_i^{-1}v_i\).
With \(K=a_1r_2t_1+r_1a_2t_2+2r_1r_2\), substitution in
the quotient relations gives
\[
 z'=z+\frac{K}{a_1a_2}\ell,\qquad
 \ell'=\frac{1}{a_1a_2}\ell,
 \qquad
 z=z'-K\ell',\quad\ell=a_1a_2\ell'.
\]
Both directions use only the indicated units. Thus the local bases
have precisely these compatible transitions, while the pushout and
its endpoint maps are intrinsic.
For any target module \(M\), maps \(f:F\to M\),
\(g:L\to M\) satisfying \(f|_D=g\pi\) induce
\([x,u]\mapsto f(x)+g(u)\). Restriction back to the two
summands is the inverse construction, proving the full pushout
property for \(Q\). The analogous property for \(P\) was
proved in \eqref{bp:eq-pushout-coordinates} and its following
paragraph.

\paragraph{Descent of the pairing.}
The formula for \(\sigma_i^E\) is its exact transpose because
\[
 \langle\sigma_i(a),x\rangle
 =T_i(a)\psi_i(x)-x(a)
 =\langle a,\psi_i(x)T_i-x\rangle.
\]
Thus \(\mathcal N_E\) is the transpose of \(\mathcal N\).
On \(x_1\otimes u_2\in E_1\otimes L_2\), direct expansion
gives
\[
 \mathcal N_E(x_1\otimes u_2)
 =x_1\otimes u_2-
       (\psi_1(x_1)T_1-x_1)\otimes u_2
 =\pi_1(x_1)\otimes u_2.
\]
The same expansion on \(L_1\otimes E_2\) gives
\(\mathrm{id}\otimes\pi_2\). Hence
\(\mathcal N_E|_D\) is exactly the inclusion of \(\pi(D)\)
in \(F\). The quotient-evaluation identification also says
\(\langle b,u\rangle=\langle\beta(b),u\rangle\) for
\(u\in L\subset F\).

To descend in the first variable, insert the relation
\((c,-\tau(c))\), with \(c\in C\), into the right side
of \eqref{bp:eq-full-pairing}. Since
\(\mathcal N(c)=\tau(c)1\), \(\beta(c)=0\), and
\(\langle1,x\rangle=(\psi_1\otimes\psi_2)(x)\), its
value is zero. To descend in the second variable, insert
\((d,-\pi(d))\), with \(d\in D\). Its value is
\[
 \langle\mathcal N b,d\rangle
  -\langle\beta(b),\pi(d)\rangle
  +r(\psi_1\otimes\psi_2)(d)=0,
\]
because the last term vanishes and the first two are equal by
transposition and \(\mathcal N_E(d)=\pi(d)\). This verifies
both sets of relations separately and proves descent.

\paragraph{Perfection and both inverse maps.}
In the bases \(e,w\) of \(P\) and \(z,\ell\) of \(Q\),
the pairing matrix is exactly
\[
 \begin{pmatrix}
 \langle e,z\rangle&\langle e,\ell\rangle\\
 \langle w,z\rangle&\langle w,\ell\rangle
 \end{pmatrix}
 =\begin{pmatrix}1&0\\t_1t_2&1\end{pmatrix}.
\]
For instance \(\langle w,z\rangle\) is the coefficient of
\(1\) in \(\mathcal N(u_1u_2)\), namely \(t_1t_2\),
and \(\beta(u_1u_2)\) evaluates to one on \(v_1v_2\).
For \(f\in Q^\vee\), the inverse of \(P\to Q^\vee\) is
\begin{equation}\label{bp:eq-pairing-inverse-a}
 f\longmapsto
 \bigl(f(z)-t_1t_2f(\ell)\bigr)e+f(\ell)w.
\end{equation}
For \(g\in P^\vee\), the inverse of \(Q\to P^\vee\) is
\begin{equation}\label{bp:eq-pairing-inverse-e}
 g\longmapsto g(e)z+\bigl(g(w)-t_1t_2g(e)\bigr)\ell.
\end{equation}
Evaluation on the two displayed bases proves both compositions are
the identity. These local inverses are unique inverses to intrinsic
maps, so they agree on overlaps and give global isomorphisms.

The restriction identity \(\mathcal N_E|_D=\pi\) gives
\eqref{bp:eq-dual-norm} by the pushout property. For its precise
transpose relation and the one for \(\iota\), calculate
\begin{align*}
 \langle\iota([b,r]),x\rangle
 &=\langle\mathcal N b+r1,x\rangle
   =\langle[b,r],q_E(x)\rangle,\\
 \langle b,\iota_E([x,u])\rangle
 &=\langle b,\mathcal N_E x+u\rangle
   =\langle q(b),[x,u]\rangle.
\end{align*}
These are equalities of the actual maps under the two perfect
pairings, and imply the asserted composites.

For arbitrary \(R\to R'\), the local bases show that the
boundary inclusions, quotient sequences and both pushouts extend
to the corresponding constructions for \(A_i\otimes_R R'\).
The evaluation isomorphism for duals and its dual-basis inverse
were given in the proof of Theorem~\ref{bp:thm-polar-identity}.
Tensoring \eqref{bp:eq-full-pairing},
\eqref{bp:eq-pairing-inverse-a} and
\eqref{bp:eq-pairing-inverse-e} therefore gives exactly the new
pairing and both new inverses. This proves all base-change claims
without an assumption of flatness on \(R'\).
\end{proof}

\paragraph{Transport by the wedge and transposition.}
\label{bp:par-wedge-trace}
Scan~100 uses maps in two directions. Transposing
\(q_E\) gives \(\iota\). Transporting \(q_E\) by the alternating
isomorphisms gives a map in the direction of \(q\), and its
sign depends on those isomorphisms. Here we use exactly the
order on scan~95. This is the rank-two calculation behind
Proposition~\ref{ecd:prop-determinant-twist}
\citep[scans~95--100 and~160]{GrothCote84}.
Claude Opus~5.5 marks a bar in an interlinear formula
on folio~99 as uncertain. We specify the maps
independently of that mark.

Suppress the local frames \(v_i\) of the lines and their tensor
product. Proposition~\ref{etd:prop-twisted-duality} gives
\[
 g_i(p_i)=u_i,\qquad g_i(v_i)=-1.
\]
Use the same convention on \(Q\), with lift \(z\) and kernel
generator \(\ell\). By the pairing matrix above, the functional
with values \(0,1\) on \(z,\ell\) is \(w-t_1t_2e\).
Thus \(g_Q(z)=w-t_1t_2e\) and \(g_Q(\ell)=-e\).
Transport \(q_E\) to \(B\to P\) by applying the two \(g_i^{-1}\)
first and \(g_Q\) last. The line factors cancel since
\(L=L_1\otimes L_2\). The values are
\[
\begin{array}{c|cccc}
 &1&u_1&u_2&u_1u_2\\ \hline
 q_E(g_1^{-1}\otimes g_2^{-1})&2\ell&t_1\ell&t_2\ell&z\\
 g_Q q_E(g_1^{-1}\otimes g_2^{-1})&-2e&-t_1e&-t_2e&w-t_1t_2e\\
 q&2e&t_1e&t_2e&w
\end{array}
\]
In the quadratic product \(e=1\) and conjugation sends \(w\)
to \(t_1t_2e-w\), by Proposition~\ref{qap:prop-integral-product}
with \(b_i=-t_i\) and \(w=U+t_1t_2e\).
The transported map therefore equals \(b\mapsto-\overline{q(b)}\).
To obtain the relative trace of
Proposition~\ref{qap:prop-relative-trace} apply negative
conjugation once more on the target. All three maps are defined
on the abstract product even when \(\iota\) loses rank.
\subsection{Source readings and corrections}
\subsubsection*{Grothendieck: the later negative polar identity}
\label{bp:sf-polar-sign}
Cote~84, scan~98, archive and handwritten number~97,
visibly boxes
\(Q_N(\varphi_N(x))=-N(x)\delta_N\), and states its general
rank-two scope.

The source is scans~44, 47, 53 and~94--98.
Page~44 contains explicit sign cautions around the discriminant.
Page~47 has an erased prefix before its surviving \(N(x)\delta\)
and later says that the transported form corresponds to \(-N\);
the erased prefix is not reconstructed. Page~53 explicitly writes
a plus sign in its recalled identity, while its final displayed
form and polar map give the negative identity in the stated
coefficient convention. Indeed its formulas
\[
 Q(\lambda,\zeta)=(\zeta^2-\lambda^2\delta)/4,
 \qquad \varphi_N(b,\gamma)=(b,-\gamma\delta),
 \qquad N(b,\gamma)=(b^2-\gamma^2\delta)/4
\]
give \(Q(\varphi_N(b,\gamma))=-N(b,\gamma)\delta\) wherever
these divided coordinates are used. Theorem~\ref{bp:thm-polar-identity}
proves the integral identity without division.

The theorem fixes \(\delta_N=-\det\varphi_N\) by the explicit
determinant-line map. With \(D_N=\det\varphi_N\), the very same
identity reads \(Q_N\varphi_N=N D_N\); the comparison of the two
sections is the involution \(s\mapsto-s\) on their common
line. This records the actual sign map instead of assigning one
unqualified convention to every earlier display. The source
extension map is also compared to the inverse wedge map by an
explicit minus identity in the proof.

The transcription of folio~97 by Claude Opus~5.5 also has the negative sign. The positive alternative discussed in
\citet[CL-SA02-002]{IVD80134} is relevant to scan~53. Compare
the distinction in \citet[first reading, \S1]{IVPairing166}
and the calculation in \citet[84P03 and R84-14]{IVD80134}.
The note in parentheses on scan~98 concerns the degree in \(N\)
\citep[K84-07]{IVK84135}. The parallel transcription reads \(S\) where the other
reading gives \(3\). Independently of that reading, both expressions are
homogeneous cubics in the coefficients of \(N\). The dual form
is linear in them and its argument is also linear, while the
discriminant is quadratic. For the algebra case see
Theorem~\ref{dpr:thm-signed-polar} and
\citep[Theorem~46.3(5), pp.~229--230]{Hua2026}. 
\subsubsection*{Grothendieck: the restarted tensor transpose}
\label{bp:sf-restarted-transpose}
Cote~84 scan~99, archive number~98, crosses out a
provisional calculation for a transpose. Scan~100 restarts
the construction on the dual algebra modules. Scans~101--102
give the pushout and the live operator
\(1+\sigma_1\otimes\sigma_2\), including its restriction to
the trace on each boundary component. These four pages are the source
\citep{GrothCote84}. The cancelled block and the
subsequent operator have different status
\citep[K84-07, scans~99--102]{IVK84135}.
The transpose itself is available for any \(\chi\). Indeed, for
the finite locally free extensions of
Theorem~\ref{chi:thm-product-functors}, a functional on the
product pulls back to a functional on the tensor product. In
local dual bases this is an element of
\(E_1^\vee\otimes E_2^\vee\). This explains the direction of
the map on scan~100 before one has quadratic forms or a
multiplication to preserve. To identify the dual with a
\emph{second pushout} requires the additional pairing argument.
For finite projective endpoints and \(\gamma\chi=2\) see
Theorem~\ref{ecd:thm-perfect-product-duality}.

The Greek letter of the numerical parameter beside the value two is uncertain. In
the quadratic-algebra formulas the relevant identity is precisely
\(T_i(1)=2\). The later paragraph on page~102 explicitly singles
out the characteristic-two locus for its \emph{\'etale} condition.
Theorem~\ref{bp:thm-tensor-norm} proves the operator and pushout
over every base and gives the exact universally injective scope,
including the invariant inverse and the failed dual-number example.

\subsubsection*{Voight: the square term in the norm coefficient}
\label{bp:sf-voight-coefficient:argument}
In the proof of Lemma~3.18, both the journal text
(p.~503) and the author's version of 17 January 2021
(p.~18) use
\(x\mapsto ux'+r\) and print
\(n'=u^{-2}(n-tr-r^2)\), followed by
\(n=u^2n'+tr+r^2\). The analogous display for the second
factor has the same sign on \(q^2\)
\citep[Lemma~3.18]{VoightQuadratic2016C3}.
Expanding the actual equations
\(x^2-tx+n=0\) and \((x')^2-t'x'+n'=0\) gives
\[
 t=ut'+2r,\qquad
 n=u^2n'+tr-r^2,
 \qquad n'=u^{-2}(n-tr+r^2).
\]
The second factor gives
\(s=vs'+2q\) and \(m=v^2m'+sq-q^2\). To check the
coefficient comparison directly, the constant term after substitution
of \(ux'+r\) is
\(-u^2n'+r^2-tr+n\), which vanishes exactly for the displayed
corrected value. The coefficient of \(x'\) is
\(u^2t'+2ur-tu\), giving the trace formula.

An explicit example is the isomorphism
\[
 \mathbb Z[x]/(x^2-2x+1)\longrightarrow
 \mathbb Z[x']/(x'^2),\qquad x\longmapsto x'+1,
\]
whose inverse sends \(x'\) to \(x-1\). Squaring these
expressions verifies both relation ideals and their inverse
composites. Here \(t=2,n=1,t'=n'=0,u=r=1\); the printed
norm expression gives three, while the actual norm coefficient is
one. Voight's subsequent product-generator expression
\(uv\,w'+qt+rs-2qr\) agrees with the pushout transition proved
in Theorem~\ref{bp:thm-tensor-norm}; that expression is retained.
The primary reading covered the standard involution, the relevant
discriminant proof and Construction~3.14 through the change-of-basis
and gluing proofs and Corollary~3.20.
\subsubsection*{Grothendieck: the two boundary presentations and their pairing}
\label{bp:sf-paired-pushouts}
Cote~84 scans~180 and~184, archive and handwritten
numbers~179 and~183, display the two module pushouts and their
endpoint sequences. The page~180 boundary diagram repeats \(A_1\)
in one \(\otimes_0\) label, while its adjacent amalgamated sum
has \(A_1,A_2\) and its target is \(A_1\otimes A_2\).
Page~184 again uses the two respective factors. The exact
interpretation used in Theorems~\ref{bp:thm-tensor-norm} and
\ref{bp:thm-paired-pushouts} is given by the map
\[
 (A_1\oplus A_2)/\{(r1,-r1)\}
  \longrightarrow A_1\otimes A_2,
 \qquad [(a,b)]\longmapsto a\otimes1+1\otimes b,
\]
whose image and inverse quotient identification are proved there.
Thus the two-factor interpretation is attached to its actual maps.

The source is pages~180 and~184, with the definition of the boundary projection on scan~174. The overwritten scalar notation at the end of the second sequence on page~184 reads \(k\) or \(\mathcal O\). On the affine base
\(\operatorname{Spec}R\), the precise comparison used here is
\(R\to\Gamma(\operatorname{Spec}R,\mathcal O)\), sending
\(r\) to the sections \(r/1\) on all \(D(f)\); its inverse
is the value of the section on \(D(1)\), identified with \(R\).
Both scalar endpoint presentations therefore use this specified
identification.

The scalar block on scan~184 starts with \(x_1\otimes x_2\)
and ends with \(\psi(x_1\otimes x_2)\). The intermediate
\(f_i\) consequently have to be read as \(x_i\) for the
display to be an evaluation on \(E_i\). Similarly the
conjugate of the second factor on scan~180 is
\(T_2(f_2)1-f_2\) in the second algebra. See the four
evaluations on p.~\pageref{psi:case-four-relations}
\citep[K84-12, P2--3]{IVK84135}
\citep[D17-6171 and SA02-259]{IVD80134}.

The complete pairing and both
inverse duality maps are now proved in
Theorem~\ref{bp:thm-paired-pushouts}, including the endpoint maps,
the transpose operators and arbitrary base change. The source's
four pairing prescriptions are credited to Grothendieck
\citep{GrothCote84}.
\section{The integral quadratic product and its comparison maps}
\label{qap:sec-quadratic-products}

How can we multiply two double covers when the proposed generator
maps to zero in the tensor algebra? Grothendieck first looks for a
map on roots, then asks what its image in the tensor algebra
can tell us about the product \citep[cote~84, scans~63--66,
102--105, 172 and~192]{GrothCote84}. The key is to keep the
quadratic polynomial even where its distinguished root in the
tensor algebra vanishes. The polynomial identity and the map on algebras appear in \citep[\S46, p.~222, product formula,
parts 1--3]{Hua2026}. For the change of generator to Voight's
convention see the end of the proof
\citep[Construction~3.14, Remark~3.17 and Lemma~3.23]{VoightQuadratic2016C3}.
The basis values on scans~103 and~176 will give the trace
in Proposition~\ref{qap:prop-relative-trace}.

\begin{proposition}[The quadratic product over an arbitrary base]
\label{qap:prop-integral-product}
For a commutative ring \(R\), put
\[
 A_i=R[u_i]/(u_i^2+b_i u_i+c_i),\qquad
 \Delta_i=b_i^2-4c_i,
\]
\[
 b=b_1b_2,\qquad C=b_1^2c_2+b_2^2c_1-4c_1c_2,
 \qquad A=R[U]/(U^2+bU+C).
\]
Then \(A\) is free of rank two, its discriminant is
\(\Delta_1\Delta_2\), and the rule
\[
 i:A\longrightarrow B=A_1\otimes_R A_2,
 \qquad U\longmapsto D=2u_1u_2+b_2u_1+b_1u_2
\]
is an algebra homomorphism. The universal polynomial
identity behind this rule, with
\(Q_i(T)=T^2+b_iT+c_i\), is
\[
 D^2+bD+C
  =\Delta_2Q_1(u_1)+\Delta_1Q_2(u_2)
        +4Q_1(u_1)Q_2(u_2).
\]

For changes of local generators
\(u_i'=a_i u_i+r_i\), \(a_i\in R^\times\), the
new coefficients and the product transition are
\[
 b_i'=a_i b_i-2r_i,
 \qquad c_i'=r_i^2-a_i b_i r_i+a_i^2c_i,
\]
\[
 U'=\lambda U+h,\qquad
 \lambda=a_1a_2,\qquad
 h=a_2b_2r_1+a_1b_1r_2-2r_1r_2.
\]
Its inverse is \(U=\lambda^{-1}(U'-h)\).
These transitions satisfy the cocycle identity and
give a quadratic algebra, its tensor map and the
isomorphism
\[
 \det A\xrightarrow{\sim}\det A_1\otimes\det A_2,
 \qquad 1\wedge U\longmapsto
                (1\wedge u_1)\otimes(1\wedge u_2)
\]
over an arbitrary scheme. This isomorphism identifies
the discriminant with the product discriminant, and
all constructions commute with arbitrary base change.

For the intrinsic module pushout \(P\) of
Theorem~\ref{bp:thm-tensor-norm}, the maps
\[
 A\longrightarrow P,\quad
 1\longmapsto e,\quad U\longmapsto q(u_1u_2)-be
\]
are compatible underlying-module isomorphisms.
The alternative polynomial
\(R[w]/(w^2-bw+C)\) has the inverse algebra
isomorphisms \(w\mapsto U+b\) and \(U\mapsto w-b\).
Its tensor generator maps to \(D+b\).
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{qap:proof-integral-product}
Division by a monic polynomial gives the basis
\(1,U\) of \(A\), over every \(R\). In the
polynomial ring before imposing \(Q_1=Q_2=0\),
expansion of \(D^2+bD+C\) first gives
\[
 b_2^2Q_1+b_1^2Q_2
 +4\bigl[(u_1^2+b_1u_1)(u_2^2+b_2u_2)-c_1c_2\bigr].
\]
Replacing the two factors by \(Q_1-c_1,Q_2-c_2\)
gives precisely the asserted identity. It vanishes
in \(B\), which proves the algebra homomorphism.
Multiplication by \(U\) on \(A\) has trace
\(-b\), and multiplication by \(U^2=-bU-C\)
has trace \(b^2-2C\). The trace-pairing matrix
in the basis \(1,U\) is therefore
\[
 \begin{pmatrix}2&-b\\-b&b^2-2C\end{pmatrix}.
\]
Its determinant is
\[
 b^2-4C=(b_1^2-4c_1)(b_2^2-4c_2).
\]
This proves the discriminant claim by its defining
bilinear form, without any cancellation in \(R\).

Substitution of \(u_i=(u_i'-r_i)/a_i\) in the
two monic polynomials gives exactly \(b_i',c_i'\).
Expanding the corresponding tensor generator gives
\[
 D'=\lambda D+h.
\]
The product coefficients satisfy
\begin{equation}
 b'=b_1'b_2'=\lambda b-2h,
 \qquad C'=\lambda^2C-\lambda bh+h^2.
 \label{qap:eq-transition-coefficients}
\end{equation}
Here is a verification of the second identity that
is valid with arbitrary torsion in the eventual
base ring. Work first in the polynomial ring over
\(\mathbb Z\) in all eight coefficients
\(a_i,r_i,b_i,c_i\). The already proved
discriminant formula and
\(\Delta_i'=a_i^2\Delta_i\) give
\[
 (b')^2-4C'=\lambda^2(b^2-4C).
\]
Insert \(b'=\lambda b-2h\). The result is four
times the stated equality for \(C'\). In this
integer polynomial ring multiplication by four
is injective, so that equality is a polynomial
identity with integer coefficients. Its unique
evaluation map to any given \(R\) proves it
there. No cancellation of four in \(R\) has
been used. Now
\[
 (\lambda U+h)^2+b'(\lambda U+h)+C'
             =\lambda^2(U^2+bU+C),
\]
which proves the algebra transition, and its
displayed affine inverse proves it is an
isomorphism.

To verify all gluing identities explicitly, use
the intrinsic module \(P\). In the trace convention
of Theorem~\ref{bp:thm-tensor-norm}, the present
coefficients have \(t_i=-b_i\), \(n_i=c_i\).
Put \(w_0=q(u_1u_2)\); its module basis is
\(e,w_0\). The local comparison is
\[
 r+sU\longmapsto(r-sb)e+s w_0,
 \qquad ae+d w_0\longmapsto(a+db)+dU.
\]
These formulas are inverse. The pushout relations
are \(q(1)=2e\), \(q(u_1)=-b_1e\),
\(q(u_2)=-b_2e\). Thus a change of generators
has
\[
 q(u_1'u_2')=\lambda w_0-he,
\]
and subtracting \(b'e=(\lambda b-2h)e\) gives
exactly \(U'=\lambda U+h\) under the comparison.
On a triple overlap the transition is the
composite of one comparison to \(P\) with the
inverse of the other. The middle inverse maps
cancel, proving the cocycle identity as an
identity of actual maps. Since these module
transitions are the algebra isomorphisms already
proved, their multiplication laws glue. The
identity \(D'=\lambda D+h\) likewise glues the
tensor homomorphism.

The wedge \(1\wedge U\) changes by the factor
\(\lambda\); the tensor of the two wedges on
the right changes by \(a_1a_2=\lambda\).
This proves that the displayed determinant-line
map and its basiswise inverse glue. Its squared
transition factor is \(\lambda^2\), and the
local trace determinants just computed therefore
give equality of the global discriminant forms.
The presentations, transition coefficients and
inverse maps are all integral formulas and
remain the same after any extension of scalars;
this proves base-change compatibility.

Finally, substituting \(w=U+b\) gives
\[
 w^2-bw+C=U^2+bU+C.
\]
The two affine substitutions are inverse and
give the asserted algebra identification. With
\(t=-b_1,s=-b_2,n=c_1,m=c_2\), the polynomial
on the left is precisely Voight's product
polynomial. Its tensor element is
\(u_1u_2+(-b_1-u_1)(-b_2-u_2)=D+b\),
which proves the generator comparison as well.
\end{proof}

\paragraph{When is the product étale?}
\label{qap:par-etale-product}
The product is étale exactly when \emph{both} factors are étale.
Indeed a monic quadratic algebra is flat and finitely presented.
Its module of differentials is generated by \(du\) with the
single relation \((2u+b)\,du=0\). Since \((2u+b)^2=b^2-4c\),
this module vanishes precisely when the discriminant is a unit.
Here a scalar invertible in the algebra is already invertible
in the base, by taking the constant coefficient of its inverse.
Now use the product of the two discriminants
\citep[Lemma~3.23]{VoightQuadratic2016C3}.

With just one étale input we can still describe the product
étale locally. Pass to the double cover it defines. Its pullback
has a section, so the diagonal and its degree-one complement
split it into two copies of the base. In the split presentation
\(u_1^2+u_1=0\), the product coefficients are \(b_2,c_2\).
Thus the product is locally the other input
\citep[P11]{IVSA02Product158}. For example, over \(\mathbb F_2\)
the split algebra times the dual numbers gives the dual numbers.
Yet the comparison with invariants in this example works after
\emph{every} change of base. See Proposition~\ref{qap:prop-invariant-algebra} for the criterion.

\paragraph{The trace modulo two on the determinant line.}
\label{qap:trace-mod-two}
For a quadratic locally free algebra \(\mathcal S\) on a
scheme \(X\), write \(\mathcal L=\det\mathcal S\).
The canonical map used in the discriminant construction is
\[
 \lambda:\mathcal S/\mathcal O_X\longrightarrow\mathcal L,
 \qquad \overline a\longmapsto1\wedge a.
\]
It is well defined, and in a local basis \(1,u\) its inverse
is \(r(1\wedge u)\mapsto r\overline u\). These inverse
formulas prove the global isomorphism. Scalar multiplication
by \(r\) has trace \(2r\), so trace modulo two descends
to \(\mathcal S/\mathcal O_X\). Composing it with
\(\lambda^{-1}\), and then factoring through reduction
modulo two, gives the canonical map
\[
 t:\mathcal L/2\mathcal L\longrightarrow
                         \mathcal O_X/2\mathcal O_X.
\]
For \(x=a+bu\) and \(y=c+du\), its value is
\[
 t(x\wedge y)=(ad-bc)\operatorname{Tr}(u)\pmod2.
\]
Indeed \(x\wedge y=(ad-bc)(1\wedge u)\), so this is
the value of the actual composite just defined. It is
alternating and bilinear. Under \(u'=vu+r\), the determinant
frame changes by \(v\), while its trace changes by
\(v\operatorname{Tr}(u)+2r\); hence the coordinate formula
also verifies the gluing directly.

If \(u^2-su+n=0\), the trace-pairing determinant is
\[
 \det\begin{pmatrix}2&s\\s&s^2-2n\end{pmatrix}=s^2-4n.
\]
Its reduction modulo four is the square of the trace
coefficient modulo two. This square is independent of
the lift, since \((s+2r)^2-s^2=4sr+4r^2\), and the
frame changes above identify the local expressions as
sections of \((\mathcal L^\vee)^{\otimes2}/4\).
This proves the discriminant assertion with the specified
canonical trace map.

In the proof of Voight's Proposition~3.13, the displayed
formula \(t(x\wedge y)=\operatorname{Tr}(x+y)\pmod2\)
does not define this map \citep[corrected version of
17 January 2021, p.~16]{VoightQuadratic2016C3}. Take
\(S=\mathbb Z\times\mathbb Z\), \(x=(1,0)\),
\(y=(0,0)\). Their wedge is zero, while multiplication
by \(x+y\) has matrix \(\operatorname{diag}(1,0)\)
and trace one. The printed formula therefore takes the
zero wedge to one in this example. The canonical composite
above takes it to zero and proves the proposition's
discriminant conclusion. On the same page the local frame
identities are
\[
 \mathcal L=R(1\wedge u),\qquad
 \mathcal L^{\otimes2}=R(1\wedge u)^{\otimes2}.
\]
For a chosen frame \(e=1\wedge u\), the linear map
\(re\mapsto r(e\otimes e)\) and its inverse
\(r(e\otimes e)\mapsto re\) compare these two free
modules. Their frame transition factors are respectively
\(v\) and \(v^2\); the latter is the factor used for
the discriminant square. This specifies the tensor power
in the adjacent printed frame formula.

\begin{proposition}[Local algebra types require specified gluing maps]
\label{qap:prop-local-gluing-data}
On \(X=\mathbb P^1_{\mathbb C}\), take
\(S=T=\mathcal O_X[\epsilon]/\epsilon^2\).
The two quadratic algebras
\[
 A_0=\mathcal O_X\oplus\mathcal O_X\eta,
 \qquad A_1=\mathcal O_X\oplus\mathcal O_X(1),
\]
with square-zero second summands, restrict on
every nonempty affine open \(V\) to the local
product \(\mathcal O_V[v]/v^2\) of
Proposition~\ref{qap:prop-integral-product}.
They are not isomorphic as \(\mathcal O_X\)-algebras.
Thus the local algebra type alone does not
determine the global product. The specified
transition isomorphisms in the preceding
proposition do determine its glued algebra,
up to the unique isomorphism respecting those
identifications.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{qap:proof-local-gluing-data}
For an invertible module \(L\), square-zero
multiplication on \(\mathcal O_X\oplus L\)
means
\[
 (a,\ell)(b,m)=(ab,am+b\ell).
\]
This is a commutative unital algebra, locally
free of rank two. Every nonempty affine open
\(V\subset X\) omits a point \(p\): the
projective line itself is not affine, since
its only global regular functions are constants,
whereas it has more than one point. Choose a
homogeneous linear form with its unique zero
at \(p\). It is a nowhere-vanishing section
of \(\mathcal O_X(1)|_V\), giving the explicit
trivialization \(f\mapsto f\ell\), with
inverse division by this section. Sending
\(v\) to that section in the square-zero
summand identifies \(A_1|_V\) with
\(\mathcal O_V[v]/v^2\). The same statement
for \(A_0\) uses its fixed generator \(\eta\).
The local product for \(S,T\) indeed has
\(b_i=c_i=0\), so its polynomial is \(v^2\).

The nilpotent ideal of \(\mathcal O_X\oplus L\)
is exactly \(0\oplus L\). One inclusion follows
from its square being zero; the other follows
because a nilpotent section has nilpotent
first coordinate in the reduced sheaf
\(\mathcal O_X\), and hence zero first
coordinate. Any algebra isomorphism between
\(A_0,A_1\) would therefore restrict to an
\(\mathcal O_X\)-module isomorphism
\(\mathcal O_X\simeq\mathcal O_X(1)\).
Their global section spaces have dimensions
one and two, respectively. Explicitly, on the
two affine charts with \(w=1/z\), a section
of the trivial line satisfies
\(f(z)=g(1/z)\), so both polynomials are
constant. For \(\mathcal O_X(1)\), using
frames with transition \(e_\infty=ze_0\),
the equation is \(f(z)=zg(1/z)\), giving
exactly the two-dimensional space spanned
by \(1,z\). Such a module isomorphism is
therefore impossible.

By contrast, once actual transition maps are
specified with their cocycle identities,
sections are the tuples of local sections
matched by those maps. The identity on every
local algebra identifies any two sheaves
glued with that same data, and the matching
condition makes the identification unique.
This proves precisely the surviving uniqueness
statement used in the preceding construction.
\end{proof}

Voight's characterization of the monoid on isomorphism classes
uses the fixed subring when both inputs are separable
\citep[Theorem~3.27(iii)]{VoightQuadratic2016C3}.
For the comparison map itself, Grothendieck asks for just one
étale input at each point of residue characteristic two
\citep[scan~102]{GrothCote84}. The input may vary with the point.
The corollary following Theorem~46.1 proves this criterion
\citep[pp.~223--224]{Hua2026}.

\begin{proposition}[The invariant-algebra comparison and its universal scope]
\label{qap:prop-invariant-algebra}
For the map \(i:A\to B\) above, put
\(I=(2,b_1,b_2)\). In each local basis,
\[
 \ker i=\operatorname{Ann}_R(I)\,U.
\]
The map is injective after every base change
exactly when \(I=R\), equivalently when at
each point of residue characteristic two at
least one of \(A_1,A_2\) has an étale fiber.
In that scope it identifies \(A\), as an
algebra, with \(B^{\sigma_1\otimes\sigma_2}\)
after every base change, where
\(\sigma_i(u_i)=-b_i-u_i\).

For a unit expression
\(2\alpha+b_1\beta+b_2\gamma=1\), its
inverse on an invariant element is
\[
 a+B_1u_1+B_2u_2+d u_1u_2
  \longmapsto
 a+(\alpha d+\beta B_2+\gamma B_1)U.
\]
Over \(\mathbb Z[t]\), the two algebras
\(A_i=\mathbb Z[t][u_i]/(u_i^2+tu_i)\)
give an injective map onto the invariant
subring even though \((2,t)\) is proper.
Its base change \(t\mapsto0\) to
\(\mathbb F_2\) kills \(U\), has a
one-dimensional image, and has a
four-dimensional invariant target.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{qap:proof-invariant-algebra}
Since \(1,u_1,u_2,u_1u_2\) is an
\(R\)-basis of \(B\), the image of
\(r+sU\) vanishes exactly when
\(r=0\) and \(2s=b_1s=b_2s=0\).
This proves the kernel formula. If \(I=R\),
it stays the unit ideal after every base
change, so that formula proves universal
injectivity. If \(I\) is proper, specialize
to a residue field at a maximal ideal
containing it. In this fiber \(D=0\)
although \(U\) is a nonzero basis vector
of the rank-two algebra \(A\), proving
failure of universal injectivity. Changing
a local generator replaces \(b_i\) by
\(a_i b_i-2r_i\); hence the ideal is
independent of the bases. In characteristic
two the derivative of
\(T^2+b_iT+c_i\) is \(b_i\), so its
quadratic fiber is étale exactly when
\(b_i\ne0\). Over an algebraic closure
this says that the two roots are distinct,
giving the product algebra by evaluation;
when \(b_i=0\) it is a double-root algebra.
This proves the geometric formulation.

An element with the four coefficients
\((a,B_1,B_2,d)\) is invariant exactly when
\[
 2B_1-db_2=0,\qquad 2B_2-db_1=0,
 \qquad -b_1B_1-b_2B_2+db_1b_2=0.
\]
Set \(s=\alpha d+\beta B_2+\gamma B_1\).
The first two equations and the unit
expression give \(2s=d\). Multiplying
by \(b_1\) and using the third equation
gives
\[
 \begin{split}
 b_1s&=\alpha b_1d+\beta b_1B_2+\gamma b_1B_1\\
     &=2\alpha B_2+\beta b_1B_2
        +\gamma(db_1b_2-b_2B_2)\\
     &=(2\alpha+\beta b_1+\gamma b_2)B_2=B_2.
 \end{split}
\]
Likewise \(b_2s=B_1\). Thus \(i(a+sU)\)
is exactly the given invariant element.
Conversely \(D\) is invariant by direct
substitution of \(\sigma_i(u_i)\), so
the image lies in the invariant subring.
Injectivity proves that the displayed
inverse is unique. It is an inverse to
an algebra homomorphism, and is therefore
itself an algebra homomorphism. The same
coefficient formulas work after every
base change, proving the universal
identification. Through the comparison
with \(P\), this is exactly the module
criterion of Theorem~\ref{bp:thm-tensor-norm}
with its multiplication now specified.

For the stated \(\mathbb Z[t]\) example,
the domain has no two-torsion, so the
kernel formula is zero. Invariance gives
\(2B_1=td=2B_2\), whence \(B_1=B_2\).
Reducing \(td=2B_1\) modulo two in the
domain \(\mathbb F_2[t]\) gives
\(\bar d=0\). Thus \(d=2s\) for a
unique \(s\), and cancellation of two
gives \(B_1=B_2=ts\). Every invariant
is therefore \(i(a+sU)\). On specializing
to \(\mathbb F_2\) with \(t=0\), both
input algebras are dual numbers,
\(\sigma_1\otimes\sigma_2=1\), and
\(D=0\). The invariant target is all
of the four-dimensional tensor algebra,
while the image consists of its scalars.
This proves all parts of the example.
\end{proof}

\paragraph{What the comparison can lose.}
\label{qap:par-tensor-loss}
In these bases the condition \(I=R\) is also equivalent to
\(i\) having an \(R\)-linear left inverse. The inverse formula in Proposition~\ref{qap:prop-invariant-algebra}
 defines such a retraction on all of \(B\). Conversely,
the coefficient of \(U\) in the retraction of \(D\) writes
\(1\) as a combination of \(2,b_1,b_2\). Over \(\mathbb Z/4\)
with \(b_i=c_i=0\), the element \(D=2u_1u_2\) is nonzero
but \(2U\) generates the kernel. Thus even a nonzero tensor
generator can lose information
\citep[\S3]{IVSA02Product158}. Compare the warning on scan~172
and the two different passages on
\hyperref[bwf:case-unfinished-product]{scan~192}.

This explains the question about the norm on scan~104
\citep[K84-07, scans~103--104]{IVK84135}.
The equation \(i(n(x))=x(\sigma_1\otimes\sigma_2)(x)\) can
leave the value \(n(x)\) undetermined. Grothendieck's trace
takes values in \(A\) already. It supplies the polarization
which, together with the values on pure tensors, determines
the norm in Theorem~\ref{rn:thm-quadratic-norm}.

\begin{proposition}[The relative trace map and its finite-flat comparison]
\label{qap:prop-relative-trace}
There is an \(A\)-linear map \(q:B\to A\),
where \(B\) is an \(A\)-module through \(i\),
given on the \(R\)-basis by
\[
 (1,u_1,u_2,u_1u_2)
  \longmapsto (2,-b_1,-b_2,U+b_1b_2).
\]
It is the pushout map under the preceding
identification \(A\simeq P\), and satisfies
\[
 iq=1+\sigma_1\otimes\sigma_2,
 \qquad qi=2\operatorname{id}_A.
\]
These maps and identities commute with
arbitrary base change. The symmetrizer
\(1+\sigma_1\otimes\sigma_2\) squares
to twice itself and need not be idempotent.

For \(\Delta_1\in R^\times\), the map
\[
 F:A\otimes_R A_1\longrightarrow B,
 \qquad a\otimes x\longmapsto i(a)(x\otimes1)
\]
is an \(A\)-algebra isomorphism, and
\(q=\operatorname{Tr}_{B/A}\). Its inverse
has the following explicit values. In
\(A\otimes_R A_1\), put
\[
 x=1\otimes u_1,\qquad V=U\otimes1-b_2x,
 \qquad W=(U\otimes1)x+b_1b_2x+b_2c_1.
\]
Then
\[
 u_1\longmapsto x,\qquad
 u_2\longmapsto\frac{b_1V+2W}{\Delta_1},
 \qquad
 u_1u_2\longmapsto\frac{-2c_1V-b_1W}{\Delta_1}.
\]
The assertion with the indices exchanged holds
as well. The universal map \(q\) also exists
when \(B\) is not projective as an
\(A\)-module. In particular, over a field
of characteristic different from two, two
dual-number inputs give
\(A=k[U]/U^2\), \(i(U)=2u_1u_2\),
and a nonprojective \(A\)-module \(B\).
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{qap:proof-relative-trace}
The four values specify an \(R\)-linear
map uniquely. Put \(z=u_1u_2\). Reduction
by the two input quadratic polynomials gives
the following four products in \(B\):
\[
 \begin{array}{c|l}
 y&Dy\\\hline
 1&2z+b_2u_1+b_1u_2\\
 u_1&-b_1z-b_1b_2u_1-2c_1u_2-b_2c_1\\
 u_2&-b_2z-b_1b_2u_2-2c_2u_1-b_1c_2\\
 z&b_1c_2u_1+b_2c_1u_2+2c_1c_2.
 \end{array}
\]
Applying \(q\) gives respectively
\(2U,-b_1U,-b_2U,-C\). These equal
\(Uq(y)\), since \(U(U+b)=-C\).
The generator \(U\) of \(A\) therefore
acts compatibly, and \(R\)-linearity proves
the full \(A\)-linearity. The pushout map
has the same four basis values after
\(U=w_0-b\), so the maps are identical
under the exact comparison of
Proposition~\ref{qap:prop-integral-product}.

On the tensor basis,
\[
 (1+\sigma_1\otimes\sigma_2)(1)=2,
 \quad (1+\sigma_1\otimes\sigma_2)(u_i)=-b_i,
\]
and its value on \(z\) is \(D+b\).
These are exactly the values of \(iq\).
On the basis \(1,U\) of \(A\), the
values of \(qi\) are \(2,2U\), proving
the other composite. Squaring the first
composite consequently gives twice itself.
Over \(R=\mathbb Z\), take
\(A_i=\mathbb Z[u_i]/(u_i^2-u_i)\).
The value on one of the symmetrizer is
two, while the value of its square is
four; the two integers are distinct in
this free \(\mathbb Z\)-algebra. This
proves that idempotence need not hold.

For the finite-flat comparison, the map
\(F\) is an algebra homomorphism because
its two commuting factor maps are. Its
images of \(1,x,U,Ux\) are
\(1,u_1,D,Du_1\). After subtracting
their scalar and \(u_1\) terms, the last
two images give
\[
 \begin{pmatrix}V\\W\end{pmatrix}
 \longmapsto
 \begin{pmatrix}b_1&2\\-2c_1&-b_1\end{pmatrix}
 \begin{pmatrix}u_2\\z\end{pmatrix}.
\]
The square of this displayed matrix is
\(\Delta_1 I_2\). Thus, when \(\Delta_1\)
is a unit, its inverse is the same matrix
divided by \(\Delta_1\). Along with
\(1\mapsto1,u_1\mapsto x\), this gives
exactly the displayed inverse of \(F\)
and proves both composites on the four
module generators. An inverse to a
bijective algebra homomorphism preserves
multiplication, so this is also its
algebra inverse. In particular \(B\)
is free of rank two over \(A\), with
basis corresponding to \(1,u_1\).
The trace of multiplication in that
base-changed algebra has values
\(2,-b_1\) on this basis. The already
proved \(A\)-linear map \(q\) has
exactly those values, so it equals
\(\operatorname{Tr}_{B/A}\). Interchanging
the indices proves the other comparison.

Finally take \(c_i=b_i=0\) over a field
\(k\) with \(2\ne0\). As a
\(k\)-vector space, \(B\) has dimension
four, and multiplication by \(U\), through
\(i(U)=2u_1u_2\), has rank one: it
sends one to \(2u_1u_2\) and kills
\(u_1,u_2,u_1u_2\). If \(B\) were
projective over the local algebra
\(k[U]/U^2\), its finite generation
would make it free. Its vector-space
dimension would force rank two, on
which multiplication by \(U\) has
rank two, one in each free summand.
This contradicts the calculated rank
one. The four basis values still define
the same \(A\)-linear map \(q\), so
its universal meaning remains the
proved pushout and composite formulas.
All formulas used for those maps are
integral, which also proves their
arbitrary-base-change compatibility.
\end{proof}
\subsection{Source readings and corrections}
\subsubsection*{The integral product coefficient and its generator}
\label{qap:sf-integral-product}
Cote~84, scan~104 (folio~103), writes
\(U\mapsto2u_1u_2+b_2u_1+b_1u_2\) and the
coefficient \(C=b_1^2c_2+b_2^2c_1-4c_1c_2\).
Scan~66 (folio~65) has the equivalent
symmetric expression
\(c_1\Delta_2+c_2\Delta_1+4c_1c_2\).
One boxed expression on scan~64
(folio~63) repeats \(c_1\) in the final factor,
giving \(4c_1^2\).
For example, \(b_1=b_2=0,c_1=1,c_2=2\) gives
the correct coefficient \(-8\), whereas the
repeated-factor expression gives \(-12\).
Here \(D=2u_1u_2\) satisfies \(D^2=8\),
so the latter polynomial has residual \(-4\).
The universal identity in
Proposition~\ref{qap:prop-integral-product} proves
the correct coefficient over every base ring.
The second readings of GPT-6.2 Astra and ChatGPT Pro both
identify the mixed term \citep[K84-04, S64 and C66]{IVK84135}
\citep[D17-6085 and D17-6092]{IVD80134}. A coordinate proof and a discussion of the repeated factor appear in
\citep[\S46, pp.~222--223]{Hua2026}.

Proposition~\ref{qap:prop-integral-product} gives the abstract
algebra, its transition maps and its tensor homomorphism.
The inverse generator substitutions
\(w=U+b_1b_2\) and \(U=w-b_1b_2\) identify
it with Voight's Construction~3.14 and identify
the actual tensor element in Remark~3.17
\citep{VoightQuadratic2016C3}. For the generator conversion
see also \citep[P09]{IVSA02Product158}. The complete inverse maps here are by GPT-6 Astra (OpenAI),
ChatGPT Pro mode.

\paragraph{Edition references.}
\label{qap:par-voight-versions}
The references 3.12 and 3.24 in the discussion
\citep[pp.~222 and 224]{Hua2026} locate the construction and
the characterization in Voight's preprint
\citep[pp.~16--19]{IVVoightPre158}. In the journal they are
Construction~3.14 and Theorem~3.27
\citep[pp.~502--505]{VoightQuadratic2016C3}.
The intervening Remark~3.15 and Lemmas~3.16--3.17 of the
preprint correspond to Remark~3.17 and Lemmas~3.18--3.19.
These last numbers also apply to the author's text of
17 January 2021, pp.~17--20.

\subsubsection*{Local product types and global gluing}
\label{qap:sf-local-gluing:argument}
Voight's Lemma~3.19, in the corrected author
version of 17 January 2021, p.~18, states
uniqueness of the global quadratic algebra
from its specified affine local algebra type
\citep{VoightQuadratic2016C3}. Proposition~\ref{qap:prop-local-gluing-data}
tests precisely that local-type assertion.
For two globally trivial dual-number inputs
on \(\mathbb P^1_{\mathbb C}\), both
\(\mathcal O\oplus\mathcal O\) and
\(\mathcal O\oplus\mathcal O(1)\), with
square-zero second summands, have the prescribed
product type on every nonempty affine open.
An algebra isomorphism would identify their
nilradical lines, which is impossible by the
explicit global-section calculation in the proof.
The transition maps in
Proposition~\ref{qap:prop-integral-product}
do give the global product and its unique
isomorphism respecting those local identifications.
The counterexample and the full comparison with
that gluing construction are by GPT-6 Astra
(OpenAI), ChatGPT Pro mode.

\subsubsection*{Universal injectivity is already qualified in the source}
\label{qap:sf-invariant-algebra}
Cote~84, scan~102 (folio~101), states
the condition that at every point of residue
characteristic two at least one of the two
quadratic inputs is étale. Scan~104
explicitly questions injectivity of the tensor
map, and scan~105 (folio~104) retains
that qualification in its trace discussion.
Proposition~\ref{qap:prop-invariant-algebra}
proves the exact criterion, the kernel formula,
and the inverse onto the invariant subring.
In the compilation, Theorem~46.1 concerns coinvariants
for two extensions with line kernels. Its unnumbered corollary
concerns invariants and includes the example \(b_1=X,b_2=0\)
over \(\mathbb Z[X]\) \citep[\S46, pp.~223--224]{Hua2026}.
See formula (25) in Proposition~\ref{iec:prop-universal-hom},
p.~\pageref{iec:prop-universal-hom}, for this
example and its specialization. Here the two coefficients
are both \(t\). In either family, taking invariants over the
polynomial ring and then specializing can miss invariants of
the special fiber. The disclosure credits Claude Opus~5.5 (Anthropic) with the Lean proofs under the author's direction and with the written arguments derived from them \citep[p.~430]{Hua2026}. The complete proof and
original-image comparison here are by GPT-6
Astra (OpenAI), ChatGPT Pro mode.

\subsubsection*{The source corrects the coefficient in the relative trace}
\label{qap:sf-relative-trace}
Cote~84, scan~103 (folio~102), gives
the trace values
\((1,u_1,u_2,u_1u_2)\mapsto
(2,-b_1,-b_2,U+b_1b_2)\).
Scan~105 gives the symmetrizer
composite; scan~176 (folio~175)
explicitly replaces the earlier coefficient
two of \(U\) by one.
Proposition~\ref{qap:prop-relative-trace}
proves the basis values, full product-algebra
linearity, both composites, and their
arbitrary-base-change compatibility.
The source's description of this map as
playing the role of a trace is related to
the ordinary multiplication trace by the
displayed inverse algebra maps on each input
discriminant open. The nonprojective
dual-number example states the remaining
universal scope through its actual module
action. These comparisons and complete
proofs are by GPT-6 Astra (OpenAI),
ChatGPT Pro mode.

\subsubsection*{The trace modulo two and the determinant frame}
\label{qp:source-voight-trace:argument}
In the corrected author version of Voight's
paper dated 17 January 2021, the proof of
Proposition~3.13 on printed/PDF p.~16 gives
\(t(x\wedge y)=\operatorname{Tr}(x+y)\pmod2\)
\citep{VoightQuadratic2016C3}. In \(\mathbb Z\times\mathbb Z\),
the pair \(x=(1,0),y=0\) has zero wedge
and trace one. Thus this displayed rule
does not factor through the exterior square.
The repaired map is the composite of the
inverse of
\(\overline a\mapsto1\wedge a\) with
trace modulo two. Its complete construction,
frame compatibility, and reduction modulo
four are given on p.~\pageref{qap:trace-mod-two}.
They prove the proposition's discriminant
conclusion with the corrected map.

The same page prints a squared frame in
the identification of \(\bigwedge^2 S=L\).
With \(e=1\wedge u\), the correct frame
identities are \(L=Re\) and
\(L^{\otimes2}=R(e\otimes e)\).
The exact frame-dependent linear comparison
and its inverse are given at the same
point of use. These two corrections of printed formulas and their proofs are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\section{The relative norm through the binary product}
\label{rn:sec-relative-binary-norm}

Let \(R\) be a commutative ring and let \(A_1,A_2\) be
commutative, unital, locally free quadratic \(R\)-algebras.
Write \(B=A_1\otimes_R A_2\), and let \(A\) be their product
algebra of Proposition~\ref{qap:prop-integral-product}, on the
pushout module of Theorem~\ref{bp:thm-tensor-norm}. We use its unit and its
canonical homomorphism \(i:A\to B\). On an open set with
unit-containing bases, our coordinates are
\begin{align}
 A_i&=R[u_i]/(u_i^2-t_i u_i+n_i),\nonumber\\
 A&=R[w]/(w^2-t_1t_2w+C),\nonumber\\
 C&=t_1^2n_2+t_2^2n_1-4n_1n_2,\label{rn:eq-presentations}\\
 i(w)&=2u_1u_2-t_2u_1-t_1u_2+t_1t_2.\label{rn:eq-i}
\end{align}
The correspondence with the source coordinates is
\(b_i=-t_i\), \(c_i=n_i\), and \(U=w-t_1t_2\);
the inverse assignments are \(t_i=-b_i\), \(n_i=c_i\),
and \(w=U+b_1b_2\). These assignments give the displayed
presentations and the same homomorphism \(i\).

The involutions of the factors are
\(\sigma_i(u_i)=t_i-u_i\). Put
\(\sigma=\sigma_1\otimes\sigma_2\). The pushout map \(T:B\to A\),
identified with the relative trace in
Proposition~\ref{qap:prop-relative-trace}, has the following values:
\begin{equation}\label{rn:eq-trace-basis}
 T(1)=2,\qquad T(u_1)=t_1,\qquad T(u_2)=t_2,
 \qquad T(u_1u_2)=w.
\end{equation}
Consequently \(i(Tx)=x+\sigma(x)\). We will construct the
norm in \(A\) itself, including bases for which \(i\) has a
kernel.

\subsection{The unique quadratic lift with its prescribed polarization}
\begin{theorem}[The relative quadratic norm]
\label{rn:thm-quadratic-norm}
There is a unique \(R\)-quadratic map \(n:B\to A\) with
the following two properties:
\begin{align}
 n(x_1\otimes x_2)&=N_{A_1/R}(x_1)N_{A_2/R}(x_2),
 \label{rn:eq-pure-norm}\\
 n(x+y)-n(x)-n(y)&=T(x\sigma(y)).
 \label{rn:eq-polarization}
\end{align}
Here an \(R\)-quadratic map is homogeneous of degree two under
\(R\)-scalars and has \(R\)-bilinear polarization. Its image
under \(i\) is
\begin{equation}\label{rn:eq-norm-image}
 i(n(x))=x\sigma(x).
\end{equation}
In the coordinates \eqref{rn:eq-presentations}, for
\(x=a+b u_1+c u_2+d u_1u_2\), it is
\begin{align}
 n(x)&=S(a,b,c,d)+(ad-bc)w,\label{rn:eq-norm-formula}\\
 S(a,b,c,d)&=a^2+n_1b^2+n_2c^2+n_1n_2d^2\nonumber\\
 &\quad+t_1ab+t_2ac+t_1t_2bc\nonumber\\
 &\quad+n_1t_2bd+n_2t_1cd.\label{rn:eq-norm-scalar}
\end{align}
The maps and their characterization commute with arbitrary change
of \(R\), with isomorphisms of the two input algebras, and with
the change-of-basis maps specified below.
\end{theorem}
\sourcecredit{Grothendieck gives the four basis values on cote~84
scan~103 and the pure-tensor and polar characterization
on scans~105--106 \citep{GrothCote84}.
}

\begin{proof}\leavevmode\phantomsection\label{rn:thm-quadratic-norm:proof}
First suppose both algebras have the displayed bases. Relative
to \((1,u_1,u_2,u_1u_2)\), the values of the symmetric bilinear
form \(\beta(x,y)=T(x\sigma(y))\) are the entries of
\begin{equation}\label{rn:eq-polar-matrix}
 \begin{pmatrix}
 2&t_1&t_2&w\\
 t_1&2n_1&t_1t_2-w&n_1t_2\\
 t_2&t_1t_2-w&2n_2&n_2t_1\\
 w&n_1t_2&n_2t_1&2n_1n_2
 \end{pmatrix}.
\end{equation}
For example,
\(T(u_1\sigma(u_2))=T(t_2u_1-u_1u_2)=t_1t_2-w\),
and
\(u_1\sigma(u_1u_2)=n_1(t_2-u_2)\), whose trace is
\(n_1t_2\). The other entries follow from the same two
quadratic relations and \eqref{rn:eq-trace-basis}.
Thus \eqref{rn:eq-norm-formula} has polarization \(\beta\)
and basis values \(1,n_1,n_2,n_1n_2\).

For the pure tensor \((r+s u_1)(v+z u_2)\), the coefficients
are \((a,b,c,d)=(rv,sv,rz,sz)\). Hence \(ad-bc=0\), and
the scalar part in \eqref{rn:eq-norm-scalar} is exactly
\[
 (r^2+t_1rs+n_1s^2)(v^2+t_2vz+n_2z^2).
\]
This proves \eqref{rn:eq-pure-norm}. Any quadratic map on a
free module satisfies
\[
 q\left(\sum_j a_j e_j\right)
 =\sum_j a_j^2q(e_j)+\sum_{j<k}a_ja_k\beta_q(e_j,e_k),
\]
as follows by successive use of its polarization identity.
The required basis values and polar form therefore prove uniqueness.

Both sides of \eqref{rn:eq-norm-image} are quadratic maps
\(B\to B\). Their values on the four basis vectors are
\(1,n_1,n_2,n_1n_2\). Their polar forms also agree, because
\[
 i(T(x\sigma(y)))
   =x\sigma(y)+\sigma(x)y.
\]
The same expansion proves the image identity without cancellation
in \(i\).

Here are the changes of coordinates used to globalize this construction.
Replace \(u_i\) by \(u_i'=\lambda_i u_i+r_i\), where
\(\lambda_i\) is a unit. The inverse is
\(u_i=\lambda_i^{-1}(u_i'-r_i)\), and
\begin{align}
 t_i'&=\lambda_i t_i+2r_i,\nonumber\\
 n_i'&=\lambda_i^2n_i+\lambda_i r_it_i+r_i^2,\nonumber\\
 w'&=\lambda_1\lambda_2w+K,\nonumber\\
 K&=\lambda_1r_2t_1+r_1\lambda_2t_2+2r_1r_2.
 \label{rn:eq-basis-transition}
\end{align}
The inverse last map is
\(w=(\lambda_1\lambda_2)^{-1}(w'-K)\). These are the
pushout and product-algebra changes of basis: substituting the
first line into \eqref{rn:eq-presentations} verifies the new
quadratic relation under the second line, and substituting in
\eqref{rn:eq-i} verifies the commutative square with the
specified tensor-algebra change of basis.
In particular,
\[
 T(u_1'u_2')
 =\lambda_1\lambda_2w+\lambda_1r_2t_1
   +r_1\lambda_2t_2+2r_1r_2=w'.
\]
The other three trace values have the prescribed transformed
values. Thus \(T\), the involutions, and \(\beta\) are
transported by these exact maps. The pure-tensor norms are also
transported: they are determinants of multiplication, and a
change of basis conjugates their multiplication matrices by
the explicitly invertible unit-basis change. The two coordinate
formulas for \(n\) consequently agree by the uniqueness just
proved. They therefore glue.

Unit-containing bases exist locally. At any local base ring,
the unit of a nonzero free quadratic algebra is not in the
maximal ideal times that algebra: otherwise multiplication by
arbitrary elements gives \(A_i=\mathfrak m A_i\), contradicting
Nakayama's lemma. One coefficient of the unit in a free basis is
a unit, so elementary basis changes extend it to a basis. The
zero base ring has no points and causes no additional case.
Every formula is polynomial in the coefficients, so scalar
extension preserves it and the displayed inverse basis maps.
Uniqueness gives the asserted compatibility with algebra
isomorphisms and arbitrary base change.
\end{proof}

\begin{example}[What the image identity alone determines]
\label{rn:ex-image-uniqueness}
Take \(R=\mathbf F_2\),
\(A_1=R[u_1]/u_1^2\), \(A_2=R[u_2]/u_2^2\).
Then \(A=R[w]/w^2\), and \(i(w)=0\), whereas \(w\ne0\)
because \(1,w\) is an \(R\)-basis. The formula is
\[
 n(a+b u_1+c u_2+d u_1u_2)=a^2+(ad+bc)w.
\]
The second quadratic map \(n'(x)=n(x)+wb^2\) has the same
image under \(i\). At \(x=u_1\) its value is \(w\),
whereas \(n(u_1)=0\). Thus the image identity does not by
itself give uniqueness on this base. The pure-tensor and polar
conditions in Theorem~\ref{rn:thm-quadratic-norm} do.
\end{example}

\subsection{Multiplicativity and the full polynomial law}
\begin{theorem}[The determinant law over the intermediate algebra]
\label{rn:thm-polynomial-law}
The map \(T\) is \(A\)-linear for the action through \(i\).
The map \(n\) is multiplicative, \(n(1)=1\), and
\begin{equation}\label{rn:eq-A-quadratic}
 n(i(\eta)x)=\eta^2n(x),\qquad
 \beta(i(\eta)x,y)=\eta\beta(x,y)
     =\beta(x,i(\eta)y).
\end{equation}
For every commutative \(A\)-algebra \(S\), there is a
well-defined map \(n_S:B\otimes_A S\to S\), given by
\begin{equation}\label{rn:eq-law-extension}
 n_S\left(\sum_j x_j\otimes s_j\right)
 =\sum_j s_j^2 n(x_j)
       +\sum_{j<k}s_js_k\beta(x_j,x_k),
\end{equation}
where all coefficients on the right are mapped from \(A\)
to \(S\). This family is natural in \(S\), homogeneous of
degree two, and multiplicative. It is the unique homogeneous
degree-two polynomial law with value \(n\) over \(A\).
Its characteristic polynomial and its value near the unit are
\begin{align}
 n_{A[z]}(z-x)&=z^2-T(x)z+n(x),\label{rn:eq-characteristic}\\
 n_{A[z]}(1+zx)&=1+T(x)z+n(x)z^2,\label{rn:eq-near-unit}\\
 x^2-i(T(x))x+i(n(x))&=0\quad\hbox{in }B.
 \label{rn:eq-cayley-hamilton}
\end{align}
On every open set where \(B\) is locally free of rank two
over \(A\), the law \(n\) is the determinant of multiplication
and \(T\) is its ordinary trace, with the comparison described
in the proof. The full construction also applies to the explicit
nonflat algebra in Example~\ref{rn:ex-image-uniqueness}.
\end{theorem}
\sourcecredit{The source's quadratic characterization is on
cote~84 scans~103--106; page~107 begins its later
axiomatic discussion \citep{GrothCote84}.
For the precise relationship with
human literature, \eqref{rn:eq-law-extension} is a polynomial
law in Chenevier's definition, and the proved multiplicativity
makes it a determinant of dimension two in his sense
\citep[\S1.1, Example~1.2(ii), \S\S1.5, 1.10]{ChenevierDeterminants2014C7}.
The finite locally free comparison below uses the determinant
norm definition of Ferrand and Biesel
\citep[\S3.1.1]{FerrandNorm1998C7}
\citep[\S2]{BieselQuadraticNorm2021C7}.}

\begin{proof}\leavevmode\phantomsection\label{rn:thm-polynomial-law:proof}
We first prove polynomial identities over the universal coefficient
ring \(R_0=\mathbf Z[t_1,n_1,t_2,n_2]\), allowing any additional
indeterminates needed for elements. In the free target basis
\(1,u_1,u_2,u_1u_2\), the coefficient of \(u_1u_2\) in
\(i(a+bw)\) is \(2b\). Thus \(i\) is injective over this
polynomial ring: \(2b=0\) implies \(b=0\), and then \(a=0\).
Also \(\sigma(i(\eta))=i(\eta)\), directly from
\eqref{rn:eq-i}. It follows that
\begin{align*}
 i(T(i(\eta)x))&=i(\eta)(x+\sigma(x))=i(\eta T(x)),\\
 i(n(xy))&=xy\sigma(xy)=i(n(x)n(y)),\\
 i(n(i(\eta)x))&=i(\eta)^2x\sigma(x)=i(\eta^2n(x)).
\end{align*}
Universal injectivity proves the three identities in \(A\).
They are identities between coefficients of polynomials with
integer coefficients in the parameters and element coordinates.
For any specified ring \(R\) and values of the parameters,
the coefficient-substitution homomorphism \(R_0\to R\)
sends them to the same identities over \(R\). In particular,
no injectivity assertion for the specialized \(i\) is used.
The \(A\)-linearity in both variables of \(\beta\) follows
from that of \(T\), together with \(\sigma i=i\).

We give the descent behind \eqref{rn:eq-law-extension}, so its
meaning does not depend on a tensor presentation. Let \(F_S\)
be the free \(S\)-module on symbols \([x]\), one for each
\(x\in B\), with its quadratic form defined by diagonal
values \(n(x)\) and polar values \(\beta(x,y)\). The natural
surjection \(F_S\to B\otimes_A S\) has kernel generated by
\[
 [x+y]-[x]-[y],\qquad [\eta x]-\eta[x]
       \quad(x,y\in B,\ \eta\in A).
\]
The polar value of either relation against every generator is
zero by additivity and \(A\)-bilinearity. Its quadratic value
is also zero. For the first relation its expanded value is
\(n(x+y)-n(x)-n(y)-\beta(x,y)=0\). For the second it is
\(n(\eta x)+\eta^2n(x)-\eta\beta(\eta x,x)=0\), because
\(\beta(x,x)=2n(x)\). Sums and scalar multiples of these
relations still have both properties. The quadratic form
therefore descends, with precisely the formula stated.

An \(A\)-algebra map \(S\to S'\) takes each term in that
formula to the corresponding term over \(S'\); this proves
naturality. Scaling all \(s_j\) proves degree-two homogeneity.
For multiplicativity, choose two finite lists of elements of
\(B\), insert independent scalar indeterminates, and apply the
already proved coefficient identity \(n(xy)=n(x)n(y)\) over
the polynomial extension of \(R\). The result is an identity
in \(A\) with these indeterminates. Evaluation by the specified
map from that polynomial \(A\)-algebra to \(S\) gives
\(n_S(\xi\zeta)=n_S(\xi)n_S(\zeta)\). Every element of
\(B\otimes_A S\) has such a finite presentation. This proves
multiplicativity for all \(S\).

For completeness, degree-two natural laws are determined by
their diagonal and polar values over \(A\). For a finite list
\(x_1,\ldots,x_m\), evaluate a law on
\(\sum_j z_jx_j\) over \(A[z_1,\ldots,z_m]\).
Its scaling identity shows that this polynomial contains only
monomials of total degree two: apply the identity after
\(z_j\mapsto h z_j\) and compare coefficients of the new
indeterminate \(h\). Setting all but one variable to zero
determines the square coefficients; setting all but two to one
or zero determines the cross coefficients. These are exactly
\(n(x_j)\) and \(\beta(x_j,x_k)\). Evaluation in \(S\)
then gives \eqref{rn:eq-law-extension}, proving uniqueness.

The identity \(T\sigma=T\) follows on the displayed four
basis vectors, or from the matrix
\eqref{rn:eq-polar-matrix}. Hence
\(\beta(1,x)=T(x)\). Applying the law to \(z-x\) and
\(1+zx\) proves \eqref{rn:eq-characteristic} and
\eqref{rn:eq-near-unit}. Finally,
\[
 x^2-(x+\sigma(x))x+x\sigma(x)=0
\]
proves \eqref{rn:eq-cayley-hamilton}.

Here is the actual determinant comparison. Localize on an open
set where \(B\) is a free quadratic \(A\)-algebra and choose
a unit-containing basis \(1,z\). Write \(z^2=t z-c\).
The unit map \(i\) is now injective because \(1,z\) is a
basis. The identity \(\sigma(z)=i(Tz)-z\) and
\(z\sigma(z)=i(nz)\) give
\[
 z\sigma(z)=(Tz-t)z+c.
\]
Comparison of the two basis coefficients yields \(Tz=t\)
and \(n(z)=c\). In this basis multiplication by \(a+bz\)
has matrix
\[
 \begin{pmatrix}a&-bc\\b&a+bt\end{pmatrix}.
\]
Its determinant is \(a^2+abt+b^2c=n(a+bz)\), and its trace
is \(2a+bt=T(a+bz)\). The inverse coordinate assignment is
\((a,b)\mapsto a+bz\). Thus the comparison is equality under
this specified basis isomorphism, and arbitrary \(A\)-base
change preserves the matrix and the law formula. Changes of
basis conjugate the multiplication matrix, so these comparisons
glue on the entire indicated open set.

In Example~\ref{rn:ex-image-uniqueness}, multiplication by
\(w\) on \(B\) is zero. The map
\(A/(w)\to(w)\), \(\bar a\mapsto aw\), is an
\(A\)-module isomorphism, with inverse \(aw\mapsto\bar a\).
Thus \((w)\otimes_A B\cong B\ne0\), whereas tensoring
the injective map \((w)\hookrightarrow A\) with \(B\)
gives the zero map \(B\to B\). This proves nonflatness of
this specific algebra, while the constructed polynomial law
and all its identities remain defined by the preceding proof.
\end{proof}

\subsection{Partial conjugations and the two tower identities}
\begin{theorem}[Conjugation and trace--norm transitivity]
\label{rn:thm-towers}
Let \(\bar w=t_1t_2-w\) be the canonical involution of
\(A\), and put \(\rho_1=\sigma_1\otimes1\),
\(\rho_2=1\otimes\sigma_2\). For \(j=1,2\),
\begin{align}
 \rho_j i&=i\,\bar{\phantom{x}}, &
 T\rho_j&=\bar{\phantom{x}}\,T, &
 n\rho_j&=\bar{\phantom{x}}\,n,\label{rn:eq-partial-conjugation}\\
 T\sigma&=T, & n\sigma&=n.\label{rn:eq-total-conjugation}
\end{align}
Moreover,
\begin{align}
 T(i(\eta))&=2\eta, & n(i(\eta))&=\eta^2,
 \label{rn:eq-scalar-restriction}\\
 \operatorname{Tr}_{A/R}(T(x))&=\operatorname{Tr}_{B/R}(x),
 \label{rn:eq-trace-tower}\\
 N_{A/R}(n(x))&=N_{B/R}(x).
 \label{rn:eq-norm-tower}
\end{align}
The traces and norms on the right and outside the parentheses
are the traces and determinants of multiplication on the
finite locally free \(R\)-algebras. All these identities hold
over arbitrary commutative \(R\), including the noninjective
case of Example~\ref{rn:ex-image-uniqueness}, and commute with
arbitrary base change.
\end{theorem}
\sourcecredit{The partial-conjugation identities and both tower
formulas appear on cote~84 scan~106; scans~106--107 give the four-conjugate norm argument
\citep{GrothCote84}. In the source, the norm argument is sketched and the trace identity is announced. Biesel's proof of finite locally free
norm transitivity uses multiplication matrices
\citep[\S2, transitivity lemma]{BieselQuadraticNorm2021C7}; the
maps below establish the stated tower directly in the present
intermediate algebra.}

\begin{proof}\leavevmode\phantomsection\label{rn:thm-towers:proof}
On the generator \(w\), direct substitution in
\eqref{rn:eq-i} gives
\(\rho_j(i(w))=i(t_1t_2-w)\); both maps preserve the unit.
Similarly, on \(1,u_1,u_2,u_1u_2\), the identities for \(T\)
follow from \eqref{rn:eq-trace-basis}. For example,
\(T(\rho_1(u_1u_2))=t_1t_2-w\). Over the universal
coefficient ring used above,
\[
 i(n(\rho_jx))=\rho_j(x\sigma(x))
              =\rho_j(i(n(x)))=i(\overline{n(x)}).
\]
Universal injectivity, followed by coefficient substitution,
proves the norm identity over every ring. Applying either pair
of partial conjugations proves the identities for total
conjugation. The scalar identities follow from \(A\)-linearity
of \(T\), \(T(1)=2\), \(A\)-quadraticity of \(n\), and
\(n(1)=1\).

The ordinary \(R\)-traces of multiplication on \(B\), in
the four-element basis, are
\[
 \operatorname{Tr}_{B/R}(1)=4,\quad
 \operatorname{Tr}_{B/R}(u_1)=2t_1,\quad
 \operatorname{Tr}_{B/R}(u_2)=2t_2,\quad
 \operatorname{Tr}_{B/R}(u_1u_2)=t_1t_2.
\]
The last equality follows also from the tensor product of the
two multiplication matrices, whose diagonal entries are pairwise
products. On \(A\), the traces of \(1,w\) are \(2,t_1t_2\).
Applying \(\operatorname{Tr}_{A/R}\) to
\eqref{rn:eq-trace-basis} therefore gives the same four
values, proving \eqref{rn:eq-trace-tower}.

We prove the norm identity by polynomial descent with explicit
splitting isomorphisms. Adjoin indeterminates \(r_1,s_1,r_2,s_2\)
and send
\[
 t_i\longmapsto r_i+s_i,\qquad n_i\longmapsto r_i s_i.
\]
This embeds \(R_0\) into
\(D_0=\mathbf Z[r_1,s_1,r_2,s_2]\). Indeed the leading
monomial of \((r_i+s_i)^a(r_i s_i)^b\), in lexicographic
order with \(r_i>s_i\), is \(r_i^{a+b}s_i^b\), with
coefficient one; the distinct pairs \((a,b)\) give distinct
leading monomials. Applying this independently to both pairs
proves injectivity. This remains true after adjoining the four
element-coordinate indeterminates.

Localize \(D_0\) by
\(\Delta=(r_1-s_1)(r_2-s_2)\), obtaining the domain \(D\).
Each individual difference is then a unit. Evaluation gives
an algebra isomorphism
\[
 D[u_i]/((u_i-r_i)(u_i-s_i))\longrightarrow D^2,
 \qquad a+bu_i\longmapsto(a+br_i,a+bs_i),
\]
with inverse
\[
 (v,z)\longmapsto
 \frac{r_i z-s_i v}{r_i-s_i}
       +\frac{v-z}{r_i-s_i}u_i.
\]
Their tensor product and the tensor product of these inverse
maps identify \(B_D\) with \(D^4\), in the order
\((r_1,r_2),(r_1,s_2),(s_1,r_2),(s_1,s_2)\).

The two roots of the displayed polynomial for \(w\) are
\[
 w_+=r_1r_2+s_1s_2,\qquad
 w_-=r_1s_2+s_1r_2.
\]
Their sum is \(t_1t_2\), their product is \(C\), and
\(w_+-w_-=\Delta\). Thus evaluation identifies \(A_D\)
with \(D^2\); its inverse is
\[
 (v,z)\longmapsto
 \frac{w_+z-w_-v}{\Delta}
          +\frac{v-z}{\Delta}w.
\]
Under these specified isomorphisms,
\[
 i(v,z)=(v,z,z,v),\qquad
 \sigma(x_{rr},x_{rs},x_{sr},x_{ss})
       =(x_{ss},x_{sr},x_{rs},x_{rr}).
\]
The already proved image formula therefore gives
\[
 n(x)=(x_{rr}x_{ss},x_{rs}x_{sr})
       \quad\hbox{in }D^2.
\]
Multiplication in a split algebra is diagonal in its standard
idempotent basis. Consequently
\[
 N_{A_D/D}(n(x))
   =x_{rr}x_{ss}x_{rs}x_{sr}=N_{B_D/D}(x).
\]
The evaluation isomorphisms and their inverses conjugate the
original multiplication matrices to these diagonal matrices,
so this is an equality of their ordinary determinants.

Both sides before the splitting are polynomials with integer
coefficients in \(t_i,n_i,a,b,c,d\). The embedding into the
root polynomial ring and its localization are injective.
Their equality just proved thus gives equality in that universal
coefficient ring. Coefficient substitution proves
\eqref{rn:eq-norm-tower} over every \(R\), without a
cancellation in its particular \(i\). Finally the explicit
coordinate and inverse maps of
\eqref{rn:eq-basis-transition} glue all identities for locally
free input algebras, and the polynomial formulas prove every
asserted base-change compatibility.
\end{proof}
\subsection{Source readings and corrections}
\subsubsection*{Grothendieck: the data that determine the relative norm}
\label{rn:sf-lift-uniqueness}
Cote~84 scan~103, archive and handwritten number~102,
gives the four basis values of the relative norm. Physical
pages~105--106, numbers~104--105, characterize it by its
pure-tensor values and the polar form
\(T(x\sigma(y))\). Theorem~\ref{rn:thm-quadratic-norm}
proves existence and uniqueness with exactly those data
\citep{GrothCote84}.

scan~104, number~103, describes determination by the
image \(x\sigma(x)\), while also raising the injectivity
and surjectivity of the map from the product algebra to the
tensor invariants. The image can lose the distinction between two
quadratic maps. Example~\ref{rn:ex-image-uniqueness} gives
\(A=\mathbf F_2[w]/w^2\), \(i(w)=0\), and the two
quadratic maps \(n\) and \(n+wb^2\), equal after \(i\)
but different at \(u_1\). This is a counterexample to that
unqualified image characterization and preserves the subsequent
pure-tensor and polar characterization in full.

The source is scans~103--107, with scan~100 for the preceding product construction. The overwritten sign in
the underbraced expression for the first conjugate on physical
page~103 remains a literal reading uncertainty. The proof uses
the explicitly stated involution
\(u_i\mapsto t_i-u_i=-b_i-u_i\), with its square verified
by substitution; it does not assign a clear glyph to that
overwrite.

 The source characterization is
credited to Grothendieck. 
\subsubsection*{Grothendieck: the relative quadratic law and determinant laws}
\label{rn:sf-law-scope}
The quadratic norm data occupy cote~84 physical
pages~103--106. The lower part of scan~107 begins
the axiomatic discussion of more general trace and norm data.
Theorem~\ref{rn:thm-polynomial-law} proves its assertions
for the product of two genuine locally free quadratic
algebras, with the explicit map \(i:A\to A_1\otimes A_2\)
and the full law on every commutative \(A\)-algebra
\citep{GrothCote84}.

The proof gives exact comparisons with the literature: the maps \(n_S\) in
\eqref{rn:eq-law-extension} give the natural transformation
in Chenevier's definition of a polynomial law, with precisely
the degree-two homogeneity and multiplicativity required of
his determinant
\citep[\S1.1, Example~1.2(ii), \S\S1.5, 1.10]{ChenevierDeterminants2014C7}.
The characteristic polynomial is
\(z^2-T(x)z+n(x)\). On the locally free rank-two locus, the
basis map \((a,b)\mapsto a+bz\), its inverse coordinate
map, and the multiplication matrix displayed in the proof
identify this law with the determinant norm defined by
Ferrand and Biesel
\citep[\S3.1.1]{FerrandNorm1998C7}
\citep[\S2]{BieselQuadraticNorm2021C7}.

The human sources used are Chenevier's definitions of polynomial laws, homogeneous multiplicative
laws, determinants and characteristic polynomials; Ferrand's
definition of multiplicative laws and Proposition~2.5.1,
together with the determinant definition in \S3.1.1; and
Biesel's \S2 definitions, polarization formulas, multiplicativity
proof and transitivity proof.

The source construction is credited to Grothendieck, and the
identified polynomial-law and determinant framework to the
cited human authors.
\subsubsection*{Grothendieck: the four-conjugate norm argument and the trace tower}
\label{rn:sf-tower-scope}
Cote~84 scan~106, archive and handwritten
number~105, states the partial-conjugation identities and
both norm and trace tower identities. The bottom of that
page and the opening of scan~107, number~106,
give the four-conjugate norm calculation, ending with the
product of a relative norm and its conjugate
\citep{GrothCote84}.

In the source, the norm argument is sketched, while the trace identity is announced. Both descriptions are retained
with their actual scopes. In particular, passage between an
element of the product algebra and its image in the tensor
algebra requires the map \(i\), whose kernel can be nonzero.
Theorem~\ref{rn:thm-towers} proves both identities over all
bases by an integral coefficient argument. Its splitting
isomorphisms and inverse interpolation maps justify the
four-factor determinant calculation before descent to an
arbitrary base. The trace identity is proved directly on
the four-element tensor basis.

Grothendieck is credited for the stated tower identities and
the four-conjugate norm argument. Biesel's finite locally
free transitivity proof, read in \S2, uses multiplication
matrices \citep{BieselQuadraticNorm2021C7}.
\section{Quasi-quadratic data with a nonfaithful scalar map}
\label{qq:sec-nonfaithful}

Grothendieck's proposed trace and norm axioms allow a commutative
\(k\)-algebra \(A\) whose scalar map \(\alpha:k\to A\) has a
kernel and whose underlying module fails to be flat
\citep[scans~107--110, manuscript folios~106--109]{GrothCote84}.
We retain those possibilities.  The scalar kernel satisfies two exact
identities, and polarization supplies an involution without dividing by
\(2\).  An explicit four-dimensional base algebra shows how these
identities coexist with a nonzero product of kernel elements.

\paragraph{Proof in five steps.}
We evaluate the trace and norm on a scalar killed by \(\alpha\).
We polarize the characteristic identity and compare it with the stated
scalar-valued polar form.  We expand the product of two conjugates to
prove multiplicativity of conjugation.  We identify the norm's
multiplicativity defect inside \(\ker\alpha\).  Finally we construct
the example and exhibit the precise tensor map that loses injectivity.

Throughout this section, a quadratic form \(n:M\to k\) means
\(n(ax)=a^2n(x)\), with \(k\)-bilinear polar form
\[
 \varphi(x,y)=n(x+y)-n(x)-n(y).
\]
For a distinguished \(e\in M\) with \(n(e)=1\), put
\(t(x)=\varphi(x,e)\).  Homogeneity gives \(n(0)=0\), and
\[
 t(e)=n(2e)-2n(e)=2.
\]
When \(M=A\) and \(e=1_A\), this is the relative trace used below.

\begin{proposition}[The scalar kernel]\label{qq:prop-scalar-kernel}
Let \(k\) be commutative, let \(A\) be a commutative unital
\(k\)-algebra with scalar map \(\alpha\), and let \(n:A\to k\)
be a quadratic form with \(n(1_A)=1\).  Set
\(t(x)=\varphi(x,1_A)\) and \(I=\ker\alpha\).  For every
\(\lambda\in I\),
\[
 2\lambda=0,\qquad \lambda^2=0.
\]
\end{proposition}
\begin{proof}\leavevmode\phantomsection\label{qq:proof-scalar-kernel}
Linearity of \(t\) gives
\(0=t(\lambda1_A)=\lambda t(1_A)=2\lambda\).
Homogeneity gives
\(0=n(\lambda1_A)=\lambda^2n(1_A)=\lambda^2\).
Both equations are equalities in \(k\), obtained from the specified
maps on \(A\).
\end{proof}

\begin{proposition}[Conjugation and the exact norm defect]
\label{qq:prop-conjugation-defect}
With the same data, assume the two identities
\begin{align}
 \alpha(n(x))&=x\bigl(\alpha(t(x))-x\bigr),
       \label{qq:eq-characteristic}\\
 \varphi(x,y)&=t(x)t(y)-t(xy)
       \label{qq:eq-scalar-polar}
\end{align}
for all \(x,y\in A\).  Then
\[
 \sigma(x)=\alpha(t(x))-x
\]
is a \(k\)-linear unital algebra automorphism, with inverse
\(\sigma\) itself, and \(t(\sigma x)=t(x)\).  Moreover
\[
 \delta(x,y):=n(xy)-n(x)n(y)\in I,
 \qquad 2\delta(x,y)=0,\quad\delta(x,y)^2=0.
\]
For an injective scalar map the norm is multiplicative.
\end{proposition}
\begin{proof}\leavevmode\phantomsection\label{qq:proof-conjugation-defect}
The map \(\sigma\) is linear, and \(t(1_A)=2\) yields
\(\sigma(1_A)=1_A\).  Since \(t(\alpha(a))=2a\),
\[
 t(\sigma x)=2t(x)-t(x)=t(x),\qquad
 \sigma^2(x)=\alpha(t(x))-\sigma(x)=x.
\]
Polarizing \eqref{qq:eq-characteristic} gives
\[
 \alpha(\varphi(x,y))=\alpha(t(x))y+\alpha(t(y))x-2xy.
\]
Substituting \eqref{qq:eq-scalar-polar} and rearranging gives
\[
 2xy=\alpha(t(x))y+\alpha(t(y))x
       -\alpha(t(x)t(y)) +\alpha(t(xy)).
\]
Now expand the two conjugates:
\begin{align*}
 \sigma(x)\sigma(y)
 &=\alpha(t(x)t(y))-\alpha(t(x))y-\alpha(t(y))x+xy\\
 &=\alpha(t(xy))-xy=\sigma(xy).
\end{align*}
This establishes the unital algebra isomorphism and its stated inverse.
Applying \eqref{qq:eq-characteristic} at \(xy\), then using this
multiplicativity, gives
\begin{align*}
 \alpha(n(xy))
 &=xy\sigma(xy)=(x\sigma x)(y\sigma y)\\
 &=\alpha(n(x))\alpha(n(y))=\alpha(n(x)n(y)).
\end{align*}
Thus \(\delta(x,y)\in I\).  Proposition~\ref{qq:prop-scalar-kernel}
gives its two additional identities.  When \(I=0\), the displayed
defect vanishes for every pair.
\end{proof}

\sourcecredit{The scalar and conjugation identities come from
Grothendieck's axioms and calculations on cote~84 scans~107--110.  His page~108 margin explicitly uses injectivity of the scalar
map to recover multiplicativity of the scalar-valued norm.  We give the
exact kernel-valued defect as well as that faithful case. }

\begin{proposition}[Norm-preserving conjugation on a module]
\label{qq:prop-norm-invariance}
Let \(M\) be a module over a commutative ring \(k\), let
\(n:M\to k\) be a quadratic form, and choose \(e\in M\) with
\(n(e)=1\).  Put \(t(x)=\varphi(x,e)\) and
\(s(x)=t(x)e-x\).  Then \(s\) is a linear involution fixing \(e\),
and
\[
 t(sx)=t(x),\qquad n(sx)=n(x).
\]
For the algebra data above, \(e=1_A\) and \(s=\sigma\).
\end{proposition}
\begin{proof}\leavevmode\phantomsection\label{qq:proof-norm-invariance}
We have \(t(e)=2\), so \(s(e)=e\),
\(t(sx)=2t(x)-t(x)=t(x)\), and
\(s^2(x)=t(x)e-s(x)=x\).  Bilinearity of the polar form and
homogeneity give, for \(a=t(x)\),
\begin{align*}
 n(ae-x)
 &=a^2n(e)+n(-x)+\varphi(ae,-x)\\
 &=a^2+n(x)-a\varphi(e,x)=n(x).
\end{align*}
This proves the claim without multiplication on \(M\).
\end{proof}

\sourcecredit{Cote~84 scan~108, manuscript folio~107,
retains the norm-invariance equation and proves it immediately after
deleting its separate axiom number.
The module statement specifies exactly which data its calculation uses.}

\begin{example}[A nonflat algebra and a kernel with nonzero products]
\label{qq:ex-nonflat-kernel}
Let
\[
 k=\mathbb F_2[e,f]/(e^2,f^2),\qquad A=\mathbb F_2,
\]
and let \(\alpha:k\to A\) be the constant-coefficient map.  Define
\(t=0\), and let \(n:A\to k\) send the two elements to the same
constants in \(k\).  These data satisfy all the identities above and
\(n(xy)=n(x)n(y)\).  The scalar kernel is
\(I=(e,f)\), with \(I^2=(ef)\ne0\), although every element of
\(I\) has square zero.  The \(k\)-module \(A\) is not flat.
\end{example}
\begin{proof}\leavevmode\phantomsection\label{qq:proof-nonflat-kernel}
The monomials \(1,e,f,ef\) form an \(\mathbb F_2\)-basis of \(k\).
For \(\lambda=a+be+cf+def\), squaring gives \(\lambda^2=a\).
The scalar action on \(A\) is multiplication by \(a\), and hence
\(n(\lambda x)=\lambda^2n(x)\).  The polar form is zero, as is
\(t\).  Also \(n(1)=1\), \(\sigma x=-x=x\), and
\(\alpha(n(x))=x=x^2=x\sigma x\).  The scalar-polar identity and
multiplicativity of \(n\) follow by multiplying the two constants.
Every element of \(I\) squares to zero, while the basis vector
\(ef=e\cdot f\) is nonzero and spans \(I^2\).

For the failure of flatness, tensor the injection \(J=(e)\hookrightarrow
k\) with \(A=k/I\).  The exact quotient identification
\[
 J\otimes_k A\longrightarrow J/IJ,\qquad
 z\otimes\overline a\longmapsto az\bmod IJ
\]
has inverse \(z\bmod IJ\mapsto z\otimes1\).  Here
\(J=\mathbb F_2e\oplus\mathbb F_2ef\), \(IJ=\mathbb F_2ef\),
so the tensor source contains the nonzero class of \(e\).
The induced map to \(k\otimes_k A=A\) sends that class to
\(\alpha(e)=0\).  Thus this injection is lost under tensoring,
which proves the stated failure of flatness.

The example also supplies explicit scalar extensions of its norm.  For
any commutative \(k\)-algebra \(S\), the isomorphism
\(A\otimes_k S\cong S/IS\) sends \(1\otimes s\) to
\(s\bmod IS\), with the evident inverse.  Set
\[
 n_S(s\bmod IS)=s^2.
\]
Each element of \(IS\) has square zero, since it is a sum of
multiples of \(e,f,ef\) in characteristic two.  The formula is
therefore well defined.  It is natural in \(S\), homogeneous of degree
two, multiplicative, and has value one at one.  This identifies the
given \(n\) with a quadratic multiplicative polynomial law by explicit
maps, including on this nonflat module.
\end{proof}

\paragraph{Comparison with polynomial laws.}
Chenevier's Example~1.2(ii) identifies quadratic forms on arbitrary
modules with homogeneous polynomial laws of degree two; his
Section~1.5 defines a determinant by universal multiplicativity
\citep{ChenevierDeterminants2014C7}.  Here the comparison map sends a
quadratic form \(n\), with polar form \(\varphi\), to
\[
 n_S\left(\sum_jx_j\otimes s_j\right)
 =\sum_j n(x_j)s_j^2+
   \sum_{j<\ell}\varphi(x_j,x_\ell)s_js_\ell,
\]
with inverse evaluation at \(S=k\).  The formula and its presentation
independence are also proved in our relative-norm construction.  In
Example~\ref{qq:ex-nonflat-kernel} it is exactly the square map just
constructed.  These maps specify the comparison with the human
polynomial-law definitions; no rank or flatness condition is added to
Grothendieck's scalar-kernel calculation.
\subsection{Source readings and corrections}
\subsubsection*{The scalar map in the quasi-quadratic axioms}
\label{qq:source-scalar-scope}
In cote~84, scans~107--110 (manuscript folios~106--109), the scalar map is explicitly allowed to be nonfaithful, and no flatness is assumed.  Proposition~\ref{qq:prop-scalar-kernel}
and Example~\ref{qq:ex-nonflat-kernel} give the corresponding exact
kernel identities and a nonflat instance.  The proposition asserts
\(\lambda^2=0\) for each \(\lambda\in\ker\alpha\); the example
also computes \((\ker\alpha)^2=(ef)\), with the actual quotient and
tensor maps.  This is a confirmation of the source's intended scope.

\subsubsection*{The faithful-scalar margin and the deleted axiom number}
\label{qq:source-conjugation}
On scan~108, manuscript folio~107, the margin invokes
injectivity of \(\alpha\) to infer multiplicativity of \(n\) from
\(\alpha(n(x))=x\overline x\).  Proposition~\ref{qq:prop-conjugation-defect}
supplies that calculation and locates the defect exactly in
\(\ker\alpha\) for the full scalar scope.  Near the bottom of the
same page, the separate number attached to norm invariance is deleted,
while the equation and its substitution proof remain.
Proposition~\ref{qq:prop-norm-invariance} states the precise module
form of that proof.  We have not interpreted the deletion of the number
as a withdrawal of the equation.  These confirm the source.
\section[Reconstructing products and comparing quadratic axioms]{Reconstructing products and\\comparing quadratic axioms}
\label{qac:sec-axiom-comparisons}

The successive formulas in cote~84, scans~108--110,
use several overlapping sets of axioms. The reconstruction
formula, the scalar polar identity, and multiplicativity
can be compared by their actual equations
\citep[scans~108--110, folios~107--109]{GrothCote84}.
Throughout this section, a homogeneous quadratic map
\(n:A\to k\) satisfies
\(n(\lambda x)=\lambda^2n(x)\), with bilinear polar form
\[
 \phi(x,y)=n(x+y)-n(x)-n(y).
\]
For a commutative unital \(k\)-algebra \(A\), its
structure map is \(\alpha:k\to A\). We put
\[
 t(x)=\phi(x,1),\qquad
 \sigma(x)=\alpha(t(x))-x.
\]
The symbols \(t(x)y\) and \(\phi(x,y)1\) denote
the given \(k\)-module action, so the scalar maps in
the formulas below are fully specified.

\begin{proposition}[The product recovered when two is invertible]
\label{qac:prop-product-reconstruction}
Let \(n(1)=1\), and suppose
\[
 \alpha(n(x))=x\sigma(x)\qquad(x\in A).
\]
Then
\[
 2xy=t(x)y+t(y)x-\alpha(\phi(x,y)).
\]
Over every \(k\) in which two is invertible, the
structure map \(\alpha\) is injective and the
existing algebra product is exactly
\[
 xy=\frac12\bigl(t(x)y+t(y)x-\phi(x,y)1\bigr).
 \tag{*}
\]
In this scope, every \(k\)-linear isomorphism between
two such algebras that preserves their units and
their given quadratic forms is an algebra
isomorphism. Its given linear inverse is its
algebra inverse as well.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{qac:proof-product-reconstruction}
The norm relation is
\(\alpha(n(x))=t(x)x-x^2\).
Insert \(x+y\) and subtract the instances at
\(x\) and at \(y\). Linearity of \(t\) and
commutativity of multiplication give
\[
 \alpha(\phi(x,y))=t(x)y+t(y)x-2xy,
\]
which proves the first formula over every base.
Homogeneity gives \(n(0)=0\), and
\[
 t(1)=\phi(1,1)=n(2)-2n(1)=4-2=2.
\]
If \(\alpha(\lambda)=\lambda1=0\), applying
\(t\) gives \(2\lambda=0\). For invertible two,
this implies \(\lambda=0\), proving injectivity.
Multiplying the first identity by \(2^{-1}\)
then proves \((*)\) for the actual product.

Let \(F:A\to A'\) be the stated pointed
quadratic isometry. The equation
\(n'(F(x))=n(x)\), applied to \(x+y,x,y\),
gives
\(\phi'(F(x),F(y))=\phi(x,y)\). Since
\(F(1)=1\), it also gives \(t'(F(x))=t(x)\).
Apply the linear map \(F\) to \((*)\); these
equalities identify the result with
\(F(x)F(y)\) in the target. Thus
\(F(xy)=F(x)F(y)\), and \(F\) preserves
the unit and the scalar map. Its linear
inverse preserves the unit and the quadratic
form because the two composites with \(F\)
are identities. Applying the same calculation
to that inverse proves it is also an algebra
map. This is the asserted comparison of the
given maps. No associativity is asserted for
the formula \((*)\) on pointed quadratic
modules that have not been supplied with
the stated algebra structure.
\end{proof}

\paragraph{An algebra isomorphism that changes the norm.}
\label{qac:remark-algebra-isometry}
The form-preserving requirement specifies which
algebra maps the preceding proposition constructs.
For an explicit comparison, let
\[
 k=\mathbb Q[\epsilon]/(\epsilon^2),\qquad
 M=k/(\epsilon),\qquad A=k\oplus M,
\]
with square-zero multiplication
\((a,m)(b,r)=(ab,ar+bm)\). The linear map
\(\ell:M\to k\), \(\ell(\bar r)=\epsilon r\),
is well defined because changing \(r\) by
\(\epsilon q\) changes its image by
\(\epsilon^2q=0\). Every value of \(\ell\)
annihilates \(M\). Put
\[
 n_0(a,m)=a^2,\qquad n_1(a,m)=a^2+2a\ell(m).
\]
Their polar forms are respectively \(2ab\)
and \(2ab+2a\ell(r)+2b\ell(m)\). These
are bilinear, both maps are homogeneous
quadratic, and both take the unit to one.
The associated traces are \(2a\) and
\(2a+2\ell(m)\). For \(n_1\), the conjugate
of \((a,m)\) is \((a+2\ell(m),-m)\),
and their product is
\[
 (a,m)(a+2\ell(m),-m)
   =(a^2+2a\ell(m),2\ell(m)m)
   =(n_1(a,m),0).
\]
For \(n_0\) the same calculation has
\(\ell=0\). Thus both forms satisfy
the norm relation in the proposition.
The identity algebra isomorphism between
the two copies of \(A\), with itself as
inverse, sends \((1,\overline1)\) to itself.
Its two norm values are \(1\)
and \(1+2\epsilon\), respectively. Since
\(2\epsilon\ne0\) in the displayed
two-dimensional rational algebra, this
specific algebra isomorphism does not
preserve the quadratic forms.
This gives the exact comparison with
the pointed quadratic isometries used above.

\begin{proposition}[The scalar polar identity and multiplicative norms]
\label{qac:prop-scalar-polar-identity}
With the same notation and \(n(1)=1\), assume
that \(\sigma\) is a multiplicative involution
and \(\alpha(n(x))=x\sigma(x)\). Then
\[
 \phi(y,z)-t(y\sigma(z))\in\ker\alpha.
\]
This reduced system does not force the defect
to vanish in \(k\). One example is
\[
 k=\mathbb Z/4\mathbb Z,
 \qquad A=\mathbb F_2[e,f]/(e^2,f^2),
\]
with the natural scalar map and, for the
unique bit coordinates
\(x=a+be+cf+def\),
\[
 n_0(x)=a+2bc\pmod4,\qquad t(x)=2a\pmod4.
\]
Here \(\sigma=\operatorname{id}\) and
\(\phi(e,f)=2\), whereas \(t(ef)=0\).

For every unital multiplicative homogeneous
quadratic map on a commutative \(k\)-algebra,
the stronger identity is always true:
\[
 \phi(x,y)=t(x)t(y)-t(xy)=t(x\sigma(y)).
\]
This assertion has no injectivity requirement
on \(\alpha\). Consequently the full
multiplicative norm axiom on scan~108
already implies the scalar identity later
stated on scan~109.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{qac:proof-scalar-polar-identity}
Polarize the displayed norm relation. Since
\(\sigma\) is linear, it gives
\[
 \alpha(\phi(y,z))=y\sigma(z)+z\sigma(y).
\]
The multiplicative involution satisfies
\(\sigma(y\sigma(z))=\sigma(y)z\).
Also \(w+\sigma(w)=\alpha(t(w))\) by
definition of \(\sigma\). Apply this equality
to \(w=y\sigma(z)\); its two terms are
exactly the preceding right-hand side. Hence
\[
 \alpha(\phi(y,z))=\alpha(t(y\sigma(z))),
\]
which proves the precise kernel assertion.

For the finite example, all coefficients in
\(A\) lie in \(\mathbb F_2\), and the four
monomials \(1,e,f,ef\) are a basis. For
\(x=(a,b,c,d)\) and \(x'=(a',b',c',d')\),
addition of bits, lifted to \(\mathbb Z/4\),
gives
\[
 \phi(x,x')=2(aa'+bc'+cb').
\]
For example, the constant-coordinate carry
contributes \(-2aa'=2aa'\), and the cross
terms of \(2bc\) contribute
\(2bc'+2cb'\); all other carries are
multiples of four. This formula is bilinear
over \(k\), because its coefficients factor
through the reductions modulo two in the
two arguments. It gives \(t(x)=\phi(x,1)=2a\).
For an even scalar \(\lambda\in k\),
\(\lambda x=0\) and \(\lambda^2=0\).
For an odd scalar, \(\lambda x=x\) and
\(\lambda^2=1\). Thus \(n_0\) has the
required quadratic homogeneity, and
\(n_0(1)=1\).

The scalar image of \(t\) is zero, so
\(\sigma(x)=-x=x\) in the characteristic-two
algebra. It is an algebra involution. Squaring
an element of \(A\) gives \(x^2=a\),
since the three nonconstant basis monomials
square to zero. This equals \(\alpha(n_0(x))\),
proving the norm relation. Finally
\(\phi(e,f)=2\) and \(t(ef)=0\), which
are different elements of \(k\). In this
example \(n_0\) is not multiplicative:
the units \(1+e,1+f\) have value one,
and their product has value three. Each of
these two elements is its own inverse, so
the example also specifies the unit claim.

We now prove the stronger statement from
multiplicativity. For any \(x,y,z\in A\),
subtracting \(n(xz)\) and \(n(yz)\) from
\(n((x+y)z)=n(x+y)n(z)\) gives
\[
 \phi(xz,yz)=n(z)\phi(x,y).
 \tag{1}
\]
Use this with the pair \(x,1\) and the
multiplier \(1+y\):
\[
 \phi(x(1+y),1+y)=n(1+y)t(x).
 \tag{2}
\]
Bilinearity expands the left side as
\[
 t(x)+\phi(x,y)+t(xy)+\phi(xy,y).
\]
Equation~(1), with multiplier \(y\), gives
\(\phi(xy,y)=n(y)t(x)\).
The right side of (2) is
\((1+n(y)+t(y))t(x)\).
Cancel the identical summands \(t(x)\)
and \(n(y)t(x)\) on both sides. The
remaining equality is
\[
 \phi(x,y)+t(xy)=t(x)t(y).
\]
This proof used neither an injective scalar
map nor division by two. Finally, linearity
of \(t\) gives
\[
 t(x\sigma(y))=t(x(\alpha(t(y))-y))
                 =t(y)t(x)-t(xy),
\]
which proves the second equality. Thus the
full multiplicative norm axiom supplies the
scalar equality even in the nonfaithful
case, while the finite example proves the
precise failure for the reduced system.
\end{proof}

\begin{proposition}[The five recap axioms do not imply multiplicativity]
\label{qac:prop-five-axiom-counterexample}
Take
\[
 k=\mathbb Z/4\mathbb Z,
 \quad A=\mathbb F_2[e,f]/(e^2,f^2),
 \quad \alpha:k\longrightarrow A
\]
with its natural scalar map. For
\(x=a+be+cf+def\), define
\[
 t(x)=2a,\qquad n_1(x)=a+2d\pmod4.
\]
The five numbered conditions of the recap
hold: \(t\) is linear with \(t(1)=2\);
\(\sigma=\alpha t-\operatorname{id}\)
is an algebra automorphism; and
\[
 n_1(\lambda x)=\lambda^2n_1(x),\qquad
 n_1(x+y)=n_1(x)+n_1(y)+t(x\sigma(y)),
\]
\[
 n_1(1)=1,\qquad \alpha(n_1(x))=x\sigma(x).
\]
Its complete multiplicativity defect is
\[
 n_1(xy)-n_1(x)n_1(y)=2(bc'+cb')
\]
for \(y=a'+b'e+c'f+d'ef\). In particular,
\[
 n_1(ef)=2\ne0=n_1(e)n_1(f),
\]
and
\[
 n_1((1+e)(1+f))=3\ne1=n_1(1+e)n_1(1+f).
\]
Thus the failure occurs both on elements
of the algebra and on its units.
Moreover these five axioms hold as natural
quadratic-law identities after every extension
from \(k\) to a commutative \(k\)-algebra
\(S\): on
\[
 A\otimes_k S\simeq(S/2S)[e,f]/(e^2,f^2),
\]
the maps are
\(t_S(x)=2a\) and \((n_1)_S(x)=a^2+2d^2\),
for arbitrary lifts \(a,d\) of the constant
and \(ef\) coefficients. This gives a
natural homogeneous degree-two polynomial
law with the stated failure of multiplicativity.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{qac:proof-five-axiom-counterexample}
The formula \(t(x)=2a\) is linear over
\(k\): additive carries contribute
multiples of four, and multiplication by
any scalar acts on \(A\) through its
parity. Its value at one is two.
Since \(\alpha t=0\) and \(A\) has
characteristic two, \(\sigma=\operatorname{id}_A\),
an involutive algebra automorphism.

The same even/odd scalar calculation as
in the preceding proof gives
\(n_1(\lambda x)=\lambda^2n_1(x)\).
For addition, the constant-coordinate
carry gives \(2aa'\), and the term
\(2d\) is additive modulo four. Hence
\[
 n_1(x+y)-n_1(x)-n_1(y)=2aa'.
\]
The constant coordinate of \(xy\) is
\(aa'\), so this is exactly
\(t(x\sigma(y))=t(xy)\).
Also \(n_1(1)=1\), and
\(\alpha(n_1(x))=a=x^2=x\sigma(x)\).
This verifies every recap axiom on all
elements and scalars, without enumeration.

Multiplication in the four-dimensional
algebra is explicitly
\[
 \begin{split}
 xy={}&aa'+(ab'+ba')e+(ac'+ca')f\\
     &+(ad'+da'+bc'+cb')ef,
 \end{split}
\]
where the coefficients on the right are
in \(\mathbb F_2\). Therefore, in
\(\mathbb Z/4\),
\[
 n_1(xy)=aa'+2(ad'+da'+bc'+cb'),
\]
whereas
\[
 n_1(x)n_1(y)=aa'+2(ad'+da').
\]
Their difference is the stated defect.
Substitution of \(e,f\) proves its first
nonzero value. Substitution of
\(1+e,1+f\) proves the second; their
squares are one, which supplies their
explicit inverses. This proves the
failure on units as well.

For the universal statement, the displayed
tensor identification takes each coefficient
tensor to its residue in \(S/2S\).
Its inverse is
\[
 \bar a+\bar b e+\bar c f+\bar d ef
 \longmapsto 1\otimes a+e\otimes b+
                    f\otimes c+ef\otimes d.
\]
Changing a lift by \(2r\) has no effect
because twice every basis vector of \(A\)
is zero. These maps preserve the monomial
products, and their two composites fix all
coefficient tensors and monomial generators.
They are therefore inverse algebra maps.
The formulas \(2a\) and \(a^2+2d^2\)
are also independent of the lifts: for
example \((a+2r)^2-a^2=4ar+4r^2=0\).
They commute with any homomorphism of
\(k\)-algebras \(S\to S'\), by applying
that homomorphism to their polynomial
expressions. They are respectively linear
and homogeneous quadratic over \(S\),
and the polar form of the second is
\(2aa'\). This is \(t_S(xy)\), since
the constant coefficient of the product
is \(\overline{aa'}\). The scalar image
of \(t_S\) is zero, so conjugation is
the identity, and the scalar image of
\((n_1)_S(x)\) is \(\bar a^2=x^2\).
The values at one are \(2\) and \(1\).
Thus all five axioms hold naturally over
every \(S\). At \(S=k\), a bit lift
satisfies \(a^2=a\) and \(d^2=d\),
so these formulas recover exactly the
original counterexample and its computed
failure of multiplicativity.

The full multiplicative system on scan~108
does give all five recap conditions: the
scalar polar identity is proved in
Proposition~\ref{qac:prop-scalar-polar-identity},
and the norm relation, polarized and combined
with that identity, gives multiplicativity
of \(\sigma\) by its displayed formula.
The other conditions follow directly from
the quadratic definitions and \(n(1)=1\).
This is the identity comparison on the
same data \((A,\alpha,t,n)\). The present
example is a five-axiom structure for which
that same \(n\) fails the additional
multiplicativity equation. It proves this
precise implication fails, without assigning
an unstated equivalence intention to the
manuscript's later definition.
\end{proof}
\subsection{Source readings and corrections}
\subsubsection*{Reconstruction of multiplication from the quadratic data}
\label{qac:sf-product-reconstruction}
Cote~84, scan~108 (folio~107), expands
the multiplicativity of conjugation and observes
that the multiplication is known from the
pointed module and its trace and norm up to
a factor of two. It explicitly restricts the
division by two to bases where two is invertible.
scan~110 (folio~109) repeats the
multiplicativity equation in its recap.
Proposition~\ref{qac:prop-product-reconstruction}
derives the product formula directly from
polarizing the norm relation. It proves
faithfulness of the scalar map in the stated
scope and gives the exact algebra map and
inverse induced by a pointed quadratic
isometry. The source qualification is retained;
no division by two is made over the general
base ring. The complete proof and original-image
comparison here are by GPT-6 Astra (OpenAI),
ChatGPT Pro mode.

\subsubsection*{The full multiplicative norm already implies the scalar identity}
\label{qac:sf-scalar-polar-identity}
Cote~84, scan~109 (folio~108), derives
\(\alpha(\phi(y,z))=\alpha(t(y\bar z))\)
from the norm relation and multiplicative
conjugation. It then deduces the scalar equality
for injective \(\alpha\) and explicitly requires
that equality without the injectivity assumption.
That displayed derivation is valid. The preceding
scan~108 also explicitly imposes
\(n(1)=1\) and \(n(xy)=n(x)n(y)\).

Proposition~\ref{qac:prop-scalar-polar-identity}
proves that this full multiplicative norm
axiom already implies the scalar identity
over every base. The proof uses the bilinear
polar form of the same quadratic map and
does not pass through an injective scalar map.
For that exact reduced system, the same
proposition supplies the example
\(n_0(a+be+cf+def)=a+2bc\) over
\(\mathbb Z/4\), where the scalar defect
at \((e,f)\) is the nonzero kernel element
two. It also explicitly shows why this
example does not satisfy the full
multiplicative norm axiom. These complete
comparisons, the stronger scalar identity,
and the original-image check are by GPT-6
Astra (OpenAI), ChatGPT Pro mode.

\subsubsection*{The literal five-axiom recap omits multiplicativity of the norm}
\label{qac:sf-five-axiom-counterexample}
Cote~84, scan~110 (folio~109),
lists five conditions on \((A,\alpha,t,n)\)
and then names structures satisfying those
conditions quasi-quadratic algebras. The
list contains linearity and the value of
\(t\), multiplicativity of conjugation,
quadratic homogeneity and the scalar polar
identity, the value \(n(1)=1\), and the
norm relation \(\alpha(n(x))=x\bar x\).
The condition \(n(xy)=n(x)n(y)\), boxed
earlier on scan~108, is absent
from this literal list.

A counterexample is the sixteen-element algebra over \(\mathbb Z/4\) with \(n(a+be+cf+def)=a+2d\).
Proposition~\ref{qac:prop-five-axiom-counterexample}
checks every listed axiom symbolically for
all elements and scalars. Its exact defect
\(2(bc'+cb')\) proves that the five
conditions do not imply multiplicativity,
including on units. Its explicit natural
extension over every \(\mathbb Z/4\)-algebra
shows that imposing the five conditions
as quadratic-law identities still leaves
the same multiplicativity failure. This is an unconditional
statement about the written five-condition
system. It assigns no unstated intention
to the manuscript's later definition.
The complete all-element proof and the exact comparison with the preceding multiplicative system are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\section{The optional towers and the three quadratic interfaces}
\label{qi:sec-interfaces}

We retain the five quasi-quadratic axioms of
Section~\ref{qq:sec-nonfaithful}, writing the norm as \(\nu\).
Thus \(\alpha:k\to A\) is a homomorphism of commutative
unital rings, \(t:A\to k\) is \(k\)-linear with \(t(1)=2\),
\(\sigma=\alpha t-\operatorname{id}_A\) is an algebra
automorphism, and
\begin{equation}\label{qi:eq-weak-data}
 \begin{gathered}
 \nu(\lambda x)=\lambda^2\nu(x),\qquad
 \nu(x+y)=\nu(x)+\nu(y)+t(x\sigma(y)),\\
 \nu(1)=1,\qquad \alpha(\nu(x))=x\sigma(x).
 \end{gathered}
\end{equation}
These are the data used below. Module ranks and the product
of three different involutions will each be specified where
they enter.

\subsection{The precise meaning of the optional tower formulas}
\begin{theorem}[Tower forms, their extra content, and the rank-two comparison]
\label{qi:thm-optional-towers}
Let \(k\) be finite locally free of constant rank \(m\geq1\)
over \(R\), and let \(A\), with the preceding quasi-quadratic
data over \(k\), be finite locally free of rank \(2m\) over
\(R\). The two trace expressions
\begin{equation}\label{qi:eq-trace-optional}
 \operatorname{Tr}_{k/R}\circ t,\qquad \operatorname{Tr}_{A/R}
\end{equation}
are \(R\)-linear maps \(A\to R\). The two norm expressions
\begin{equation}\label{qi:eq-norm-optional}
 N_{k/R}\circ\nu,\qquad N_{A/R}
\end{equation}
are homogeneous polynomial laws of degree \(2m\) on the
\(R\)-module \(A\). Equality means equality after every
commutative \(R\)-algebra extension, under the tensor
identification specified in the proof.

The five axioms and these two \(R\)-ranks do not entail either
tower equality. The counterexample below has
\(R=\mathbf F_2[s]\), ranks \(m=2\) and \(2m=4\), and
injective \(\alpha\). Every quasi-quadratic structure on a
locally free rank-two \(k\)-algebra, however, has its ordinary
determinant norm and trace. For this class the trace and norm
towers hold through every finite locally free \(k/R\).
The proof gives the basis identifications, matrix identity,
and their inverses.
\end{theorem}
\sourcecredit{Cote~84 scans~109--110 explicitly mark
the two tower formulas as optional and give their ranks and
their linear and degree-\(2m\) meanings
\citep{GrothCote84}. The determinant-norm
definition and finite locally free tower appear in Ferrand
and Biesel \citep[\S3.1.1]{FerrandNorm1998C7}
\citep[\S2, transitivity lemma]{BieselQuadraticNorm2021C7}.}

\begin{proof}\leavevmode\phantomsection\label{qi:thm-optional-towers:proof}
For a commutative \(R\)-algebra \(S\), write
\(k_S=k\otimes_R S\) and \(A_S=A\otimes_R S\).
The actual scalar-extension identification and its inverse are
\begin{equation}\label{qi:eq-tensor-associativity}
 \begin{aligned}
 A\otimes_k k_S&\longrightarrow A_S,
 &a\otimes(\lambda\otimes s)&\longmapsto
           \alpha(\lambda)a\otimes s,\\
 A_S&\longrightarrow A\otimes_k k_S,
 &a\otimes s&\longmapsto a\otimes(1\otimes s).
 \end{aligned}
\end{equation}
The balanced tensor relations prove well-definedness and both
inverse compositions; multiplication on pure tensors proves
that these are algebra maps.

The natural quadratic extension of \(\nu\) is
\[
 \nu_{k_S}\left(\sum_j a_j\otimes c_j\right)
 =\sum_j c_j^2\nu(a_j)
   +\sum_{j<\ell}c_jc_\ell t(a_j\sigma(a_\ell)).
\]
Here \(c_j\in k_S\), and the coefficients on the right are
mapped from \(k\). For presentation independence, take the
free module on symbols \([a]\), with the displayed diagonal
and polar values. The additive relations
\([a+b]-[a]-[b]\) and scalar relations
\([\lambda a]-\lambda[a]\) have zero quadratic value by
\eqref{qi:eq-weak-data}, and zero polar pairing with every
symbol by bilinearity. The same holds for sums of scalar
multiples of these relations over \(k_S\). The form descends
to the tensor module. This argument also proves naturality
under every map of coefficient algebras. The extension of
\(t\) is its ordinary linear scalar extension.

Transport these maps through \eqref{qi:eq-tensor-associativity}
and compose with the ordinary trace and determinant norm of
\(k_S/S\). Local multiplication matrices commute with scalar
extension. Their traces are linear. For \(c\in S\), the
identity \(\nu_{k_S}(cx)=c^2\nu_{k_S}(x)\) multiplies the
rank-\(m\) determinant by \(c^{2m}\). This proves the
degree of the norm composite; the determinant norm of the
rank-\(2m\) module \(A_S\) has the same degree. Local
determinants are polynomials, and a basis change conjugates
their matrices, so these descriptions glue.

For the counterexample, put
\[
 R=\mathbf F_2[s],\quad k=R\times R,\quad
 D=R[v,z]/(v^2,vz,z^2),\quad A=R\times D.
\]
The map \(\alpha(\lambda,\mu)=(\lambda,\mu)\) is injective;
projection to the scalar coordinates is a left inverse.
Set
\[
 t=0,\qquad \nu(a,b+cv+dz)=(a^2,b^2).
\]
The bases \((1,0),(0,1)\) of \(k\) and
\((1,0),(0,1),(0,v),(0,z)\) of \(A\), with coefficient
extraction as inverse maps, prove the asserted ranks.
Characteristic two gives \(t(1)=2=0\) and
\(\sigma=-\operatorname{id}=\operatorname{id}\), an algebra
automorphism. Since \((v,z)^2=0\), the square of \(x\) is
\((a^2,b^2)=\alpha\nu(x)=x\sigma(x)\).
The map \(\nu\) is homogeneous of degree two under each
coordinate scalar of \(k\), additive with zero polar form,
and has value one at one. Thus all five axioms hold.

Multiplication by \(b+cv+dz\), in the basis \(1,v,z\), has
matrix
\[
 \begin{pmatrix}b&0&0\\c&b&0\\d&0&b\end{pmatrix}.
\]
It follows that
\[
\begin{aligned}
 \operatorname{Tr}_{A/R}(x)&=a+3b=a+b,& N_{A/R}(x)&=ab^3,\\
 \operatorname{Tr}_{k/R}(t(x))&=0,& N_{k/R}(\nu(x))&=a^2b^2.
\end{aligned}
\]
At \(x=(s,1)\) the trace values are \(s+1\) and zero,
and the norm values \(s\) and \(s^2\), respectively.
Both differences are nonzero in \(\mathbf F_2[s]\).
Over \(\mathbf F_2\) itself, the two degree-four norm laws
\(a^2b^2\) and \(ab^3\) agree on every rational point,
because each scalar satisfies \(c^2=c\). Their extensions
to \(\mathbf F_2[s]\) differ at the point just given.
This proves directly the significance of equality as laws.

For the positive comparison, work locally on
\(\operatorname{Spec}k\) with a unit-containing basis \(1,z\)
of the quadratic algebra, writing \(z^2=pz-q\).
Such a basis exists: the unit has a unit coefficient in a
local free basis, since otherwise Nakayama's lemma would
give the zero algebra. The map \(\alpha\) is injective in
this basis. The equation
\[
 \alpha(\nu(z))=z\sigma(z)=(t(z)-p)z+q
\]
gives \(t(z)=p\) and \(\nu(z)=q\).
Also \(t(\sigma(z))=2t(z)-t(z)=p\).
The polar formula yields
\[
 t(a+bz)=2a+bp,\qquad
 \nu(a+bz)=a^2+abp+b^2q.
\]
Under the basis map \((a,b)\mapsto a+bz\), with inverse
coefficient extraction, multiplication by \(a+bz\) is
\[
 \begin{pmatrix}a&-bq\\b&a+bp\end{pmatrix}.
\]
Its trace and determinant are the two formulas above.
All scalar extensions and basis transitions preserve this
comparison.

We now prove the ordinary tower by explicit matrices. Choose
local bases \(e_1,\ldots,e_m\) of \(k/R\) and \(f_1,f_2\)
of \(A/k\). The map
\[
 R^{2m}\longrightarrow A,\quad
 (x_1,\ldots,x_m,y_1,\ldots,y_m)
 \longmapsto\sum_jx_je_jf_1+\sum_jy_je_jf_2
\]
has inverse the two successive coefficient extractions.
For a multiplication matrix
\(\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\)
over \(k\), the resulting \(R\)-matrix is
\(\left(\begin{smallmatrix}M_a&M_b\\M_c&M_d\end{smallmatrix}\right)\),
where \(M_h\) denotes multiplication by \(h\) on \(k\).
Its block trace is \(\operatorname{tr}M_a+\operatorname{tr}M_d\),
proving trace transitivity.

For commuting square matrices \(P,Q,U,V\) over any
commutative ring, one has
\begin{equation}\label{qi:eq-block-determinant}
 \det\begin{pmatrix}P&Q\\U&V\end{pmatrix}=\det(PV-QU).
\end{equation}
To prove it with arbitrary torsion, put \(P_z=P+zI\).
The polynomial \(\det P_z\) is monic, hence a nonzerodivisor
in \(R[z]\): the leading coefficient of any nonzero
polynomial survives multiplication by it. Localization at
this determinant is therefore injective. In that localization,
\[
 \begin{pmatrix}P_z&Q\\U&V\end{pmatrix}
 =\begin{pmatrix}I&0\\UP_z^{-1}&I\end{pmatrix}
  \begin{pmatrix}P_z&Q\\0&V-UP_z^{-1}Q\end{pmatrix}.
\]
Taking determinants gives
\(\det P_z\det(V-UP_z^{-1}Q)=\det(P_zV-UQ)\);
the inverse and adjugate of \(P_z\) commute with the other
matrices. Injectivity gives this identity in \(R[z]\).
Evaluation at \(z=0\) proves \eqref{qi:eq-block-determinant}.
The multiplication matrices commute and satisfy
\(M_hM_{h'}=M_{hh'}\), so
\[
 N_{A/R}(x)=\det M_{ad-bc}=N_{k/R}(N_{A/k}(x)).
\]

The required simultaneous local bases exist. Over a local
ring of \(R\), the finite algebra \(k\) is semilocal:
its maximal ideals lie over the base maximal ideal and
correspond to the finitely many maximal ideals of its
finite-dimensional residue algebra. A finite projective
module of constant rank two over a semilocal ring is free.
Indeed, choose two elements giving a basis modulo each
maximal ideal and combine these choices by the Chinese
remainder theorem. The cokernel vanishes by Nakayama.
The surjection from the free rank-two module splits, and
its kernel has rank zero at every maximal ideal, hence is
zero. The finite basis and inverse coefficients descend to
an open neighborhood in \(\operatorname{Spec}R\).
The proved identities therefore glue, and their matrices
and inverse maps prove arbitrary-base-change compatibility.

The positive rank also justifies the source's statement
that \(R\to A\) is injective. A scalar killing the unit
kills the entire module, and a positive-rank local free
basis makes that scalar zero at every localization, hence
zero in \(R\). At the separate boundary \(m=0\), unitality
forces \(k=A=0\). Both traces are zero; both rank-zero
determinant norms are the constant \(1_R\), so agree as
degree-zero laws. The map \(R\to A\) is injective in this
boundary case exactly when \(R=0\).
\end{proof}

\subsection{What the product of three involutions says}
Let \(\eta_i:k\to A_i\) be three quasi-quadratic algebras
with trace \(t_i\), norm \(\nu_i\), and involution
\(\bar{\phantom a}_i\). Let \(\alpha_i:A_i\to A\) be
\(k\)-algebra maps and let \(T_i,N_i\) give quasi-quadratic
structures on \(A\) over \(A_i\). All composites
\(\alpha_i\eta_i\) are the same map \(\eta:k\to A\).
Put \(\sigma_i=\alpha_iT_i-\operatorname{id}_A\).
The trace restrictions are the typed equations
\begin{equation}\label{qi:eq-trace-restrictions}
 T_j\alpha_i=\eta_jt_i\qquad(i\ne j).
\end{equation}

\begin{proposition}[The product-one condition and the generated algebra]
\label{qi:prop-three-involutions}
Three involutions satisfying \(\sigma_1\sigma_2\sigma_3=1\)
commute pairwise and satisfy \(\sigma_i\sigma_j=\sigma_\ell\)
for distinct \(i,j,\ell\). The homomorphism
\[
 \chi:(\mathbf Z/2\mathbf Z)^2\longrightarrow
       \langle\sigma_1,\sigma_2,\sigma_3\rangle,\qquad
 (e,f)\longmapsto\sigma_1^e\sigma_2^f
\]
identifies its quotient by its actual kernel with its image,
with the inverse specified below.

Under \eqref{qi:eq-trace-restrictions}, without imposing
product one on \(A\), one has
\begin{equation}\label{qi:eq-action-restrictions}
 \sigma_i\alpha_i=\alpha_i,\qquad
 \sigma_j\alpha_i=\alpha_i\bar{\phantom a}_i\quad(j\ne i).
\end{equation}
Every \(\sigma_i\) preserves the subalgebra
\(C=k[\alpha_1(A_1),\alpha_2(A_2),\alpha_3(A_3)]\),
and their product is the identity on \(C\).
The product can act nontrivially on \(A\). Even when product
one is imposed, \(\chi\) can have nontrivial kernel.
\end{proposition}
\sourcecredit{The displayed requirement is deleted on
cote~84 scan~111 and imposed afresh as condition~3
on scan~114, which also gives its elementary group
consequence and its restriction to the generated subalgebra
\citep{GrothCote84}.}

\begin{proof}\leavevmode\phantomsection\label{qi:prop-three-involutions:proof}
In any group, the product-one relation gives
\(\sigma_1\sigma_2=\sigma_3\). Taking inverses yields
\(\sigma_2\sigma_1=\sigma_3\), so the first two commute.
Their product commutes with each, giving all three
commutation relations and the two other product formulas.
Conversely, those formulas imply the original relation.
Thus \(\chi\) is a homomorphism with the stated image.
The inverse of its induced quotient map sends an expression
\(\sigma_1^e\sigma_2^f\) to the coset of \((e,f)\).
Two such expressions differ by an element of \(\ker\chi\),
so the inverse is well-defined. Direct composition gives
both identity maps.

For the algebra statements, \(A_i\)-linearity and \(T_i(1)=2\)
give \(T_i(\alpha_i(a))=2a\), hence
\(\sigma_i\alpha_i(a)=\alpha_i(a)\).
For \(j\ne i\), the actual composite is
\[
 \sigma_j\alpha_i(a)
 =\alpha_j\eta_jt_i(a)-\alpha_i(a)
 =\alpha_i\bigl(\eta_it_i(a)-a\bigr)
 =\alpha_i(\bar a_i).
\]
Linearity also gives \(t_i(\bar a)=t_i(a)\), and applying
\(\eta_it_i-\operatorname{id}\) twice gives \(a\).
Thus the involutions of the individual algebras are
involutions in the literal sense; the same calculation
applies to every \(\sigma_i\). On each image \(\alpha_i(A_i)\),
one of the three maps is the identity and the other two
are the same involution. Their product therefore fixes that
image, with no use of commutation on the rest of \(A\).
Each map preserves the generating images and fixes \(\eta(k)\).
The product consequently fixes all sums and products of
these generators, which proves the assertion on \(C\).

For a failure on the whole algebra, take a nonzero
commutative ring \(k\), put \(A_i=k\),
\(t_i(a)=2a\), \(\nu_i(a)=a^2\), and \(A=k\times k\).
Let every \(\alpha_i\) be diagonal. The scalar structures
have identity involution and polarization \(2ab\), so
satisfy all five axioms. The relative structures
\[
 T_i(a,b)=a+b,\qquad N_i(a,b)=ab
\]
have involution \((a,b)\mapsto(b,a)\).
Their polarization on \((a,b),(c,d)\) is \(ad+bc\),
equal to \(T_i((a,b)(d,c))\); homogeneity, normalization,
and \(\alpha_iN_i(x)=x\sigma_i(x)\) follow by
coordinate multiplication. Their diagonal restrictions are
\(2a\) and \(a^2\), respectively.
The generated algebra is the diagonal copy of \(k\), with
inverse coordinate projection \((a,a)\mapsto a\).
All three involutions are the swap, so their product sends
\((1,0)\) to \((0,1)\), distinct because \(k\ne0\).

Finally let \(A_i=A=k\), all structure maps identity,
and all traces and norms \(2a,a^2\). Every involution is
the identity, and product one holds. The kernel of
\(\chi\) is the whole four-element group. This computes
an allowed nonfaithful action exactly.
\end{proof}

\subsection{The tensor quotient, the trace square, and their actual scope}
\begin{proposition}[The six interface squares]
\label{qi:prop-interface-squares}
For \(i\ne j\), the algebra map
\begin{equation}\label{qi:eq-tensor-interface}
 \mu_{ij}:A_i\otimes_k A_j\longrightarrow A,\qquad
 a\otimes b\longmapsto\alpha_i(a)\alpha_j(b)
\end{equation}
has image \(C_{ij}=k[\alpha_i(A_i),\alpha_j(A_j)]\).
It induces the specified algebra isomorphism
\begin{equation}\label{qi:eq-tensor-quotient}
 (A_i\otimes_k A_j)/\ker\mu_{ij}\ \xrightarrow{\ \sim\ }\ C_{ij}.
\end{equation}
The restriction \(T_j\alpha_i=\eta_jt_i\) is equivalent
to the commuting square
\begin{equation}\label{qi:eq-trace-square}
 T_j\mu_{ij}(a\otimes b)=\eta_j(t_i(a))b.
\end{equation}
The right side is \(t_i\otimes\operatorname{id}\) under
\(k\otimes_k A_j\simeq A_j\). It annihilates
\(\ker\mu_{ij}\), and its induced map on \(C_{ij}\)
is exactly \(T_j\) restricted there. The action square is
\begin{equation}\label{qi:eq-action-square}
 \sigma_j\mu_{ij}
 =\mu_{ij}(\bar{\phantom a}_i\otimes\operatorname{id}).
\end{equation}
The initial structures and their restrictions permit
noninjective \(\alpha_i\), a proper generated subalgebra,
and arbitrary or infinite module rank. Even when every
\(\alpha_i\) is an isomorphism, \(\mu_{ij}\) can have
nonzero kernel. The examples below verify these statements
together with every structural map.
\end{proposition}
\sourcecredit{Cote~84 scans~111--112 specify the
three structures and explicitly allow noninjective maps and
failure of generation. Page~112 gives the trace restriction,
its tensor factorization and the induced conjugation formula
\citep{GrothCote84}.}

\begin{proof}\leavevmode\phantomsection\label{qi:prop-interface-squares:proof}
The formula for \(\mu_{ij}\) is \(k\)-balanced because
\(\alpha_i\eta_i=\alpha_j\eta_j\); multiplication of pure
tensors proves that it is a unital algebra map.
Its image is an algebra containing both generating images,
by evaluation on \(a\otimes1\) and \(1\otimes b\).
Conversely, each tensor image is a finite sum of products
of these generators. This proves the image assertion.

The map in \eqref{qi:eq-tensor-quotient} sends
\([\sum_\ell a_\ell\otimes b_\ell]\) to
\(\sum_\ell\alpha_i(a_\ell)\alpha_j(b_\ell)\).
Its inverse sends any such product-sum representation of
an element of \(C_{ij}\) to that tensor class.
Representations exist by the image assertion, and any two
differ by an element of \(\ker\mu_{ij}\); the inverse is
therefore well-defined. Both compositions are the identity,
and both maps preserve addition and multiplication.

The \(A_j\)-linearity of \(T_j\) gives
\[
 T_j(\alpha_i(a)\alpha_j(b))=bT_j(\alpha_i(a)).
\]
Thus the restriction implies \eqref{qi:eq-trace-square}
on all pure tensors, hence on every tensor.
Putting \(b=1\) proves the converse.
The identification \(k\otimes_k A_j\to A_j\) sends
\(\lambda\otimes b\) to \(\eta_j(\lambda)b\);
its inverse is \(b\mapsto1\otimes b\).
For a tensor in \(\ker\mu_{ij}\), the left side of the
square is zero, so the right side vanishes.
Under the quotient isomorphism the induced map consequently
has value \(T_j\) on the represented element of \(C_{ij}\).
The action square follows on pure tensors from
\eqref{qi:eq-action-restrictions} and multiplicativity of
\(\sigma_j\), and extends by additivity.

For noninjective structure maps, take
\(k=\mathbf F_2[\epsilon]/\epsilon^2\), every \(A_i=k\)
with \(t_i=0,\ \nu_i(a)=a^2\), and \(A=\mathbf F_2\).
Let \(\alpha_i(a+b\epsilon)=a\); its kernel is the
nonzero ideal \((\epsilon)\).
Define \(T_i=0\) and \(N_i(c)=c^2\), included as a
constant in \(k\).
For \(\lambda=a+b\epsilon\) one has \(\lambda^2=a^2\),
which proves \(N_i(\lambda c)=\lambda^2N_i(c)\).
All polar forms are zero, all involutions are identity,
the unit norms are one, and \(\alpha_iN_i(c)=c^2\).
This verifies the five relative axioms; the same formulas
verify them on \(A_i/k\). The restrictions are explicitly
\[
 T_j\alpha_i=0,\qquad
 N_j\alpha_i(a+b\epsilon)=a^2=\nu_i(a+b\epsilon).
\]

For arbitrary rank, take \(k=\mathbf F_2\), every \(A_i=k\)
with trace zero and norm square, and any \(k\)-vector
space \(V\). On \(A=k\oplus V\), put
\[
 (a,v)(b,w)=(ab,aw+bv),\qquad1_A=(1,0).
\]
Both bracketings of a triple product are
\((abc,abz+acw+bcv)\), proving associativity; the
multiplication is commutative and unital.
Set \(\alpha_i(a)=(a,0),\ T_i=0,\ N_i(a,v)=a^2\).
Every square is \((a^2,0)\), so the five axioms and all
trace and norm restrictions hold by the same direct
equalities. Projection to \(k\) is a left inverse to
each \(\alpha_i\).
The generated algebra is \(k\oplus0\), proper when
\(V\ne0\). The module map \(k\oplus V\to A\) and its
inverse are the defining coordinate maps. Choosing \(V\)
of any finite or infinite dimension realizes all the
asserted ranks.

Finally take \(k=\mathbf F_2\), every
\(A_i=A=k[\epsilon]/\epsilon^2\), and every \(\alpha_i\)
the identity. Give \(A_i/k\) trace zero and norm
\(\nu_i(a+b\epsilon)=a^2\), and give \(A/A_i\) the
scalar structure \(T_i=0,\ N_i(x)=x^2\).
Characteristic two gives zero polarization, and the
normalization and image equations are direct squares.
The restrictions coincide with the stated absolute norms,
now included in \(A_i\); every involution is identity.
The tensor map has
\[
 0\ne\epsilon\otimes1-1\otimes\epsilon\in\ker\mu_{ij}.
\]
Its image is zero because both summands map to \(\epsilon\).
It is nonzero by the tensor basis
\(1\otimes1,\epsilon\otimes1,1\otimes\epsilon,
\epsilon\otimes\epsilon\), whose coordinate inverse
distinguishes the two middle vectors.
More precisely, set \(X=\epsilon\otimes1\) and
\(Y=1\otimes\epsilon\). Then
\[
\begin{aligned}
 \mu_{ij}(a+bX+cY+dXY)&=a+(b+c)\epsilon,\\
 \ker\mu_{ij}&=k(X+Y)+kXY=(X+Y).
\end{aligned}
\]
The last equality uses \(X(X+Y)=XY\), with
\(X^2=Y^2=0\). The induced quotient isomorphism sends
the classes of \(1,X\) to \(1,\epsilon\), and its
inverse sends \(a+b\epsilon\) to \([a+bX]\).
The equations \(Y=X\), \(XY=X^2=0\) in the quotient
verify both inverse compositions explicitly.
Thus the tensor kernel persists even though all individual
structure maps are isomorphisms.
\end{proof}
\subsection{Source readings and corrections}
\subsubsection*{Grothendieck: the optional tower and its degree}
\label{qi:sf-optional-towers}
Cote~84 scan~109, archive and handwritten
number~108, marks the trace and norm towers as optional,
with \(k/k_0\) finite locally free of rank \(m\) and
\(A/k_0\) locally free of rank \(2m\).
The earlier rank two is struck out and replaced by the
general rank. The margin identifies the trace equality
as linear and the norm equality as one of degree-\(2m\)
forms. scan~110, number~109, repeats these
formulas as optional condition~6 while defining the
quasi-quadratic structure by conditions~1--5
\citep{GrothCote84}.

Theorem~\ref{qi:thm-optional-towers} preserves this optional
status and spells out the tensor maps giving equality of
laws after every scalar extension. Its ranks-two-and-four
example over \(\mathbf F_2[s]\), with injective structure
map, shows that both extra equalities can fail.
The corresponding two norm polynomials over \(\mathbf F_2\)
agree on rational points but differ after the displayed
base extension. The rank-two comparison with the ordinary
determinant norm and its full tower proof are also supplied.
The manuscript's assertion that \(k_0\to A\) is injective
uses positive rank; the proof gives that faithful-module
argument and treats rank zero separately.

The optional formulation and degree are credited to
Grothendieck.
The comparison uses the determinant norm definition and matrix transitivity in Ferrand and Biesel
\citep{FerrandNorm1998C7,BieselQuadraticNorm2021C7}.
The polynomial-law meaning agrees with Chenevier's
definition by natural maps on coefficient algebras
\citep[\S1.1]{ChenevierDeterminants2014C7}.
\subsubsection*{Grothendieck: deletion and renewed imposition of product one}
\label{qi:sf-three-involutions}
The bottom of cote~84 scan~111, archive and
handwritten number~110, contains the three pairwise product
relations and \(\sigma_1\sigma_2\sigma_3=1\), but the
whole displayed requirement is crossed out.
On scan~114, number~113, product one is explicitly
imposed afresh as condition~3. That page proves the
elementary group consequence and notes its automatic
validity on the subalgebra generated by the three images
\citep{GrothCote84}.

The cancelled display on page~111 contains an overwritten, uncertain index. It is not taken as an additional condition. The unstruck formulas on page~114
and Proposition~\ref{qi:prop-three-involutions} provide
the exact three products, their group proof and the
quotient action. The proposition's diagonal \(k\to k^2\)
example satisfies all trace and norm restrictions while
the product of the three ambient involutions remains
the swap. Its scalar example computes the full kernel
of a trivial action. Thus both the location and the
scope of the product-one requirement remain explicit.

The source change of placement and elementary consequence
are credited to Grothendieck. 
\subsubsection*{Grothendieck: the trace subscript and the tensor interface}
\label{qi:sf-interface-subscript}
Cote~84 scan~111, archive and handwritten
number~110, explicitly permits noninjective structure
maps. scan~112, number~111, additionally
withholds the generation and genuine quadratic-rank
requirements. Its boxed trace restriction is
\(T_2\alpha_1=\eta_2t_1\). In the subsequent tensor square,
the visible right-arrow label is \(T_1\), while its
displayed target is \(A_2\)
\citep{GrothCote84}.

The map used in the square here is
\(T_2:A\to A_2\), with
\[
 T_2\!\left(\alpha_1(a)\alpha_2(b)\right)
       =\eta_2(t_1(a))\,b .
\]
Proposition~\ref{qi:prop-interface-squares} proves this
identity from \(A_2\)-linearity and the boxed restriction,
and proves its converse at \(b=1\).
It also gives the tensor quotient, its inverse and
the conjugation square. Thus the restored arrow is
attached to its explicit domain, codomain and formula;
the original \(T_1\) glyph is retained here.

The source is pages~111--112, with pages~109--110 and~114 for their defining context and renewed involution
condition. The initial data admit the three examples
in the proof: a quotient by a nonzero scalar ideal,
a square-zero algebra of arbitrary or infinite rank,
and a nonzero tensor kernel with individual structure
maps equal to the identity.

The interface data and their explicit source qualifications
are credited to Grothendieck. 
\section{Three interfaces, traces, and a common quartic norm}
\label{tnc:sec-three-norms}

The arguments on scans~113--115 of cote~84 compare
quadratic maps through their actual scalar and algebra maps.
We keep those maps visible throughout
\citep[scans~113--115, folios~112--114]{GrothCote84}.
For a homogeneous quadratic map \(q:M\to R\), write
\[
 \phi_q(x,y)=q(x+y)-q(x)-q(y).
\]
Here homogeneity means \(q(rx)=r^2q(x)\), and the polar
form is required to be \(R\)-bilinear. The scalar extension
of this notion used below is constructed explicitly in the
first proof; no freeness assumption on \(M\) is imposed.
The original source readings and
the precise local repairs appear in the source discussion
following this section.

\begin{proposition}[A norm restriction determines the trace interface]
\label{tnc:prop-norm-interface}
Let \(k\) be a commutative ring and let \(B,C,D\) be
commutative unital \(k\)-algebras. Write
\(\beta_B:k\to B\), \(\beta_C:k\to C\) for the scalar
maps, and let \(f:B\to D\), \(g:C\to D\) be unital
\(k\)-algebra maps. Supply the following data:
\[
\begin{aligned}
 &n:B\longrightarrow k,\qquad n(1)=1,\qquad
 t(b)=\phi_n(b,1),\\
 &\bar b=\beta_B(t(b))-b,\qquad
 \phi_n(b,b')=t(b\bar b'),\\
 &N:D\longrightarrow C,\qquad N(1)=1,\qquad
 T(d)=\phi_N(d,1),\\
 &\sigma(d)=g(T(d))-d,\qquad
 \phi_N(d,d')=T(d\sigma(d')).
\end{aligned}
\]
The map \(n\) is homogeneous quadratic over \(k\);
\(N\) is homogeneous quadratic for the \(C\)-module
structure on \(D\) given by \(g\). The displayed
conjugations are algebra involutions over their respective
base rings. Suppose that the norm restriction is
\[
 N(f(b))=\beta_C(n(b))\qquad(b\in B).
\]
Then
\[
 T f=\beta_C t,\qquad \sigma f=f\bar{\phantom b}.
\]
The multiplication map
\[
\begin{aligned}
 \mu:B\otimes_k C&\longrightarrow D,\\
 b\otimes c&\longmapsto f(b)g(c)
\end{aligned}
\]
satisfies \(N\mu=n_C\), where \(n_C\) is the
scalar extension of \(n\). This equality holds as an
equality of natural homogeneous quadratic laws after
every \(C\)-algebra base change. Conversely,
\(N\mu=n_C\) implies the displayed norm restriction.
These conclusions require no finite rank, generation,
or injectivity assumption on the algebra maps.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{tnc:proof-norm-interface}
\paragraph{The trace and involution maps.}
Apply the norm restriction to \(b+1,b,1\).
Since \(f\) is unital and additive, subtraction gives
\[
\begin{aligned}
 T(f(b))
 &=N(f(b)+1)-N(f(b))-N(1)\\
 &=\beta_C\bigl(n(b+1)-n(b)-n(1)\bigr)
  =\beta_C(t(b)).
\end{aligned}
\]
The equality of the two scalar maps into \(D\) is
\(g\beta_C=f\beta_B\). Consequently
\[
 \sigma(f(b))
 =g\beta_C(t(b))-f(b)
 =f\bigl(\beta_B(t(b))-b\bigr)=f(\bar b).
\]
This proves the two asserted identities of maps, including
their specified codomains.

\paragraph{Constructing the scalar extension.}
For an arbitrary \(k\)-module \(M\) and homogeneous
quadratic \(q:M\to k\), its extension to a commutative
\(k\)-algebra \(R\) is given by the formula
\[
\begin{split}
 q_R\left(\sum_{j=1}^s m_j\otimes r_j\right)
 ={}&\sum_{j=1}^s q(m_j)r_j^2\\
 &+\sum_{1\leq j<l\leq s}
       \phi_q(m_j,m_l)r_jr_l.
\end{split}
\tag{1}
\]
Scalars from \(k\) on the right act through \(k\to R\).
Here is a direct proof that this formula is well defined.
Take the free \(R\)-module on symbols \([m]\), and use
the right side of~(1) to define its quadratic form.
The identity
\(\phi_q(m,m)=q(2m)-2q(m)=2q(m)\)
shows that splitting or recombining a coefficient of a
single symbol gives the same value. The polar form on
symbols is \(([m],[m'])\mapsto\phi_q(m,m')\).
Each defining relation
\[
 [m+m']-[m]-[m'],\qquad
 [a m]-a[m]\quad(a\in k)
\]
has zero polar pairing with every symbol, by bilinearity
of \(\phi_q\). Its quadratic value is zero: for the
first relation this is exactly
\(q(m+m')-q(m)-q(m')-\phi_q(m,m')=0\);
for the second it is
\(2a^2q(m)-a\phi_q(am,m)=0\).
Every linear combination of these relations also has
zero quadratic value and pairs to zero with every
element. The form therefore descends to their quotient,
which is \(M\otimes_k R\).

Formula~(1) proves homogeneity and bilinearity of the
polar form after descent. It also proves uniqueness of
a quadratic extension with the prescribed values and
polar pairings on \(m\otimes1\): expand a finite sum
by its diagonal and pairwise polar terms. Applying a
ring map \(R\to R'\) to the same formula proves
naturality. Thus these maps give the stated natural
homogeneous quadratic law without a projectivity
assumption on \(M\).

\paragraph{The tensor comparison.}
The map \(\mu\) is balanced because
\(f(\beta_B(a)b)g(c)=f(b)g(\beta_C(a)c)\).
It is a unital \(C\)-algebra map. On pure tensors,
quadratic homogeneity and the norm restriction give
\[
 N\bigl(f(b)g(c)\bigr)=c^2\beta_C(n(b)).
\]
For the mixed terms, the identities already proved
and the assumed polar identities give
\[
\begin{aligned}
 \phi_N(f(b),f(b'))
 &=T(f(b)\sigma(f(b')))\\
 &=T(f(b\bar b'))
 =\beta_C(t(b\bar b'))\\
 &=\beta_C(\phi_n(b,b')).
\end{aligned}
\]
The \(C\)-bilinearity of \(\phi_N\) multiplies the last
answer by \(cc'\) when its two arguments are
\(f(b)g(c)\) and \(f(b')g(c')\).
Expansion by formula~(1) now proves \(N\mu=n_C\)
on every finite sum of pure tensors.

For a \(C\)-algebra \(S\), the actual associativity
isomorphism and its inverse are
\[
\begin{aligned}
 \kappa:(B\otimes_k C)\otimes_C S&\longrightarrow B\otimes_k S,\\
 \kappa((b\otimes c)\otimes s)&=b\otimes cs,\\
 \kappa^{-1}:B\otimes_k S&\longrightarrow(B\otimes_k C)\otimes_C S,\\
 \kappa^{-1}(b\otimes s)&=(b\otimes1)\otimes s.
\end{aligned}
\]
Both maps respect the tensor relations, and their two
composites are the identity because
\((b\otimes c)\otimes s=(b\otimes1)\otimes cs\).
Under this isomorphism the base change of \(\mu\) is
\[
 \mu_S:B\otimes_k S\longrightarrow D\otimes_C S,
 \qquad b\otimes s\longmapsto f(b)\otimes s.
\]
Formula~(1), applied term by term, proves
\(N_S\mu_S=n_S\). In particular this proves the equality
as natural laws, including base changes that are not
flat. Finally, evaluating \(N\mu=n_C\) at \(b\otimes1\)
recovers \(N(f(b))=\beta_C(n(b))\), proving the converse.
\end{proof}

\begin{proposition}[The three traces and the product-one relation]
\label{tnc:prop-three-traces}
Let \(A_1,A_2,A_3,A\) be commutative unital
\(k\)-algebras, with scalar maps \(\beta_i:k\to A_i\)
and maps \(\alpha_i:A_i\to A\). Their composites
\(\alpha_i\beta_i\) are the same map \(\alpha:k\to A\).
Suppose \(t_i:A_i\to k\) is \(k\)-linear and
\(T_i:A\to A_i\) is \(A_i\)-linear for the given
action, with \(t_i(1)=T_i(1)=2\). Suppose
\[
 \bar a=\beta_i(t_i(a))-a,\qquad
 \sigma_i(x)=\alpha_i(T_i(x))-x
\]
are algebra involutions, and assume the cross restrictions
\[
 T_j\alpha_i=\beta_jt_i\qquad(i\ne j).
\]
Put
\[
 s_i=t_iT_i:A\to k,\qquad
 S=\alpha_1T_1+\alpha_2T_2+\alpha_3T_3:A\to A.
\]
The relation \(\sigma_1\sigma_2\sigma_3=\mathrm{id}_A\)
implies
\[
 \alpha s_1=\alpha s_2=\alpha s_3,\qquad
 2\mathrm{id}_A=S-\alpha s_i\quad(i=1,2,3).
\]
For injective \(\alpha\), the three \(k\)-valued maps
coincide. Their common value \(T:A\to k\) satisfies
\[
 2x=\alpha_1(T_1(x))+\alpha_2(T_2(x))
       +\alpha_3(T_3(x))-\alpha(T(x)).
\]
The same displayed formula holds for data in which
\(s_1=s_2=s_3=T\) is explicitly required, without
injectivity of \(\alpha\).

For any distinct \(i,j,l\), even before imposing
the product-one relation, the identity
\(2\mathrm{id}_A=S-\alpha s_i\) is equivalent to
\(\sigma_j\sigma_i=\sigma_l\), and hence to
\(\sigma_1\sigma_2\sigma_3=\mathrm{id}_A\).
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{tnc:proof-three-traces}
The cross restriction gives an identity of actual
maps \(A_i\to A\):
\[
\begin{aligned}
 \sigma_j\alpha_i
 &=\alpha_j\beta_jt_i-\alpha_i
  =\alpha_i\beta_it_i-\alpha_i
  =\alpha_i\bar{\phantom a}\qquad(i\ne j).
\end{aligned}
\]
Apply this identity to \(T_i(x)\) and use the defining
formula for \(\sigma_i\). For distinct \(i,j\),
\[
\begin{aligned}
 \sigma_j\sigma_i(x)
 &=\sigma_j\bigl(\alpha_iT_i(x)-x\bigr)\\
 &=\alpha_i\bigl(\beta_i t_iT_i(x)-T_i(x)\bigr)
       -\sigma_j(x)\\
 &=\alpha s_i(x)-x-\sigma_i(x)-\sigma_j(x).
\end{aligned}
\tag{2}
\]
On the other hand,
\[
 S(x)=3x+\sigma_1(x)+\sigma_2(x)+\sigma_3(x).
\]
Consequently equation~(2) proves, without cancellation
in any scalar map,
\[
 \begin{aligned}
 \sigma_j\sigma_i=\sigma_l
 &\quad\Longleftrightarrow\quad
 \alpha s_i=\mathrm{id}_A+\sigma_1+\sigma_2+\sigma_3\\
 &\quad\Longleftrightarrow\quad
 2\mathrm{id}_A=S-\alpha s_i .
 \end{aligned}
\tag{3}
\]

Three involutions whose product in the order \(1,2,3\)
is the identity commute pairwise. Indeed,
\(\sigma_1\sigma_2=\sigma_3^{-1}=\sigma_3\).
Taking inverses gives
\(\sigma_2\sigma_1=\sigma_3\); these show that
\(\sigma_1,\sigma_2\) commute. Since \(\sigma_3\)
is their product, it commutes with both of them.
Every product of two distinct involutions is therefore
the third. Conversely, if
\(\sigma_j\sigma_i=\sigma_l\) for distinct indices,
inverting it yields \(\sigma_i\sigma_j=\sigma_l\).
All three commute by the same argument, and their
product in the order \(1,2,3\) is the identity.
This proves the last assertion of the proposition.

Under that relation, equation~(3) identifies each
\(\alpha s_i\) with the same endomorphism. If
\(\alpha\) is injective, then
\(\alpha(s_i(x)-s_j(x))=0\) implies
\(s_i(x)=s_j(x)\) for every \(x\). If the equality
of the three scalar-valued maps is part of the data,
substitute that equality directly into~(3).
Both cases give the displayed trace formula with
the specified map \(T\). Without either passage,
the exact conclusion is
\((s_i-s_j)(A)\subseteq\ker\alpha\).

All linear identities just proved remain identities
after tensoring with a \(k\)-algebra. An equality
\(s_i=s_j\) already established over \(k\) therefore
also extends. This statement does not require the
base-changed scalar map to remain injective.
\end{proof}

\begin{proposition}[The common natural quartic norm]
\label{tnc:prop-quartic-norm}
Let \(A_i,A,\beta_i,\alpha_i,\alpha\) be as above.
Give each \(A_i\) a unital ring involution
\(a\mapsto\bar a\), and give \(A\) unital ring
involutions \(\sigma_1,\sigma_2,\sigma_3\), with
\[
 \sigma_1\sigma_2\sigma_3=\mathrm{id}_A,\qquad
 \sigma_j\alpha_i=\alpha_i\bar{\phantom a}
       \quad(i\ne j).
\]
Let \(n_i:A_i\to k\) be normalized homogeneous
quadratic maps over \(k\), and let \(N_i:A\to A_i\)
be normalized homogeneous quadratic maps over \(A_i\).
Assume the image identities
\[
 \beta_i(n_i(a))=a\bar a,\qquad
 \alpha_i(N_i(x))=x\sigma_i(x).
\]
Here normalized means \(n_i(1)=N_i(1)=1\).
Before any injectivity assumption, one has
\[
 \alpha(n_i(N_i(x)))
    =x\sigma_1(x)\sigma_2(x)\sigma_3(x)
       \quad(i=1,2,3).
\tag{4}
\]
Writing \(P(x)\) for this common value in \(A\), one has
\[
 \prod_{i=1}^3\alpha_i(N_i(x))=x^2P(x).
\tag{5}
\]

For injective \(\alpha:k\to A\), the three composites
\(n_iN_i:A\to k\) form a single normalized,
multiplicative, natural homogeneous quartic law
\(\mathcal N\). For every commutative \(k\)-algebra
\(R\), its extensions satisfy
\[
\begin{aligned}
 &(n_1)_R(N_1)_R=(n_2)_R(N_2)_R=(n_3)_R(N_3)_R
     =\mathcal N_R,\\
 &\mathcal N_R(xy)=\mathcal N_R(x)\mathcal N_R(y),
 \qquad \mathcal N_R(1)=1.
\end{aligned}
\tag{6}
\]
These statements include base changes for which
\(R\to A\otimes_kR\) is not injective. Equations
(4)--(5) also extend to every base change, and in
the injective scalar scope equation~(5) reads
\[
 \prod_{i=1}^3\alpha_i(N_i(x))=x^2\alpha(\mathcal N(x)).
\]
No finite rank, generation, or injectivity of the
individual maps \(\alpha_i\) is required.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{tnc:proof-quartic-norm}
\paragraph{The algebra and base-change actions.}
First the given involutions preserve the scalar
actions required to extend them. More generally,
let \(\gamma:R\to E\) be a scalar map, \(q:E\to R\)
normalized homogeneous quadratic, and let \(\rho\)
be a unital ring involution satisfying
\(\gamma(q(y))=y\rho(y)\). Apply the latter identity
at \(y+1,y,1\) and subtract to obtain
\[
 \gamma(\phi_q(y,1))=y+\rho(y).
\]
At \(y=\gamma(r)\), quadratic homogeneity gives
\(\phi_q(\gamma(r),1)=(r+1)^2-r^2-1=2r\).
It follows that
\(\rho(\gamma(r))=2\gamma(r)-\gamma(r)=\gamma(r)\).
This argument applied to \(n_i\) proves that each
\(\bar{\phantom a}\) fixes \(\beta_i(k)\);
applied to \(N_i\) proves that \(\sigma_i\) fixes
\(\alpha_i(A_i)\). Thus all the involutions fix
\(\alpha(k)\), and \(\rho\otimes\mathrm{id}_R\)
is their well-defined base change on every tensor
algebra. Its inverse is itself, since \(\rho^2=1\).

The relative quadratic extension has its specified
domain. Explicitly, the maps
\[
\begin{aligned}
 \kappa_i:A\otimes_{A_i}(A_i\otimes_k R)&\longrightarrow A\otimes_k R,\\
 \kappa_i(x\otimes(a\otimes r))&=\alpha_i(a)x\otimes r,\\
 \kappa_i^{-1}:A\otimes_kR&\longrightarrow A\otimes_{A_i}(A_i\otimes_kR),\\
 \kappa_i^{-1}(x\otimes r)&=x\otimes(1\otimes r)
\end{aligned}
\tag{7}
\]
are well defined and inverse: the only nontrivial
composite is reduced by the balancing identity
\(x\otimes(a\otimes r)=\alpha_i(a)x\otimes(1\otimes r)\).
Using~(7), the extension of \(N_i\) is a quadratic
map \(A\otimes_kR\to A_i\otimes_kR\), to which
the extension of \(n_i\) applies. Formula~(1)
constructs both extensions and proves their naturality.
Their composite is homogeneous of degree four:
scaling the input by \(r\) multiplies \(N_i\) by
\(r^2\), and hence multiplies \(n_iN_i\) by \(r^4\).
On a finite sum of tensors it is a polynomial of
degree four in their scalar coefficients.

\paragraph{The four conjugate factors.}
The group argument in the preceding proof shows that
the three involutions commute and
\(\sigma_j\sigma_i=\sigma_l\) for distinct indices.
For such indices, the image norm relation and cross
compatibility give
\[
\begin{aligned}
 \alpha(n_i(N_i(x)))
 &=\alpha_i\bigl(N_i(x)\,\overline{N_i(x)}\bigr)\\
 &=\alpha_i(N_i(x))\,
       \sigma_j(\alpha_i(N_i(x)))\\
 &=(x\sigma_i(x))\,\sigma_j(x\sigma_i(x))\\
 &=x\sigma_i(x)\sigma_j(x)\sigma_l(x).
\end{aligned}
\]
This proves~(4) with no scalar cancellation.
Multiplying the three relative image equations gives
\[
\begin{aligned}
 \prod_{i=1}^3\alpha_i(N_i(x))
 &= (x\sigma_1(x))(x\sigma_2(x))(x\sigma_3(x))\\
 &=x^2\bigl(x\sigma_1(x)\sigma_2(x)\sigma_3(x)\bigr),
\end{aligned}
\]
which is~(5). Every equality is an equality in its
displayed target algebra; values in different \(A_i\)
have first been mapped to \(A\).

\paragraph{Descent to scalars and all base changes.}
Suppose now that \(\alpha\) is injective.
Equation~(4) implies \(n_1N_1=n_2N_2=n_3N_3\)
as \(k\)-valued maps; denote the result by \(\mathcal N\).
The product \(P\) is multiplicative because the
involutions are ring automorphisms and \(A\) is
commutative:
\[
 P(xy)=
 xy\prod_{i=1}^3\sigma_i(xy)
 =\left(x\prod_{i=1}^3\sigma_i(x)\right)
  \left(y\prod_{i=1}^3\sigma_i(y)\right).
\]
Thus \(\alpha(\mathcal N(xy)-\mathcal N(x)\mathcal N(y))=0\),
and injectivity proves multiplicativity over \(k\).
Normalization gives \(\mathcal N(1)=1\).

It remains to prove the stronger assertion~(6) without
assuming that scalar injectivity survives arbitrary
base change. For finitely many indeterminates
\(Z_1,\ldots,Z_s\), the coefficient map
\[
 k[Z_1,\ldots,Z_s]\longrightarrow A[Z_1,\ldots,Z_s],
 \qquad \sum_\nu c_\nu Z^\nu\longmapsto
           \sum_\nu\alpha(c_\nu)Z^\nu
\tag{8}
\]
is injective: the zero polynomial in the target has
every coefficient zero, and injectivity of \(\alpha\)
then makes every \(c_\nu\) zero. The algebra comparison
\[
 A\otimes_k k[Z_1,\ldots,Z_s]\longrightarrow A[Z_1,\ldots,Z_s],
 \qquad a\otimes f\longmapsto af
\]
has inverse
\(\sum_\nu a_\nu Z^\nu\mapsto\sum_\nu a_\nu\otimes Z^\nu\).
These formulas respect multiplication and their
composites are the identity.

The hypotheses and equations~(4)--(5) hold over the
polynomial ring. The quadratic image identities extend
by~(1): equality of their quadratic values over \(k\)
also gives equality of their polar forms by subtraction.
The algebra and cross-involution identities extend
by their given tensor maps. Consequently the preceding
injective-scalar proof applies over the polynomial
ring using~(8).

For arbitrary \(R\) and
\(x=\sum_{j=1}^s x_j\otimes r_j\in A\otimes_kR\),
apply that proof to
\(\widetilde x=\sum_jx_j\otimes Z_j\).
The three composite values agree in \(k[Z_1,\ldots,Z_s]\).
The ring map \(Z_j\mapsto r_j\), together with
formula~(1) and~(7), sends these equal values to
the three values in~(6). For multiplicativity, use
a second finite list of independent variables for
an arbitrary \(y\in A\otimes_kR\); the polynomial-ring
multiplicativity identity specializes to the
identity for \(x,y\). Normalization and degree-four
homogeneity specialize in the same manner.
This proves that the common law is natural and
multiplicative over every base change, including
those with a noninjective scalar map. The very same
specialization, or the direct four-factor calculation
over \(R\), proves the asserted universal image
and product identities.
\end{proof}
\subsection{Source readings and corrections}
\subsubsection*{The pure-tensor norm and its scalar-extension target}
\label{tnc:sf-norm-interface}
Cote~84, scan~113 (folio~112), displays the
norm comparison from \(A_1\otimes_k A_2\) to \(A_2\).
The transcription of folio~112 by Claude Opus~5.5
places the verb \emph{commute} after the diagram. In the
second reading \citep[K84-08, scan~113]{IVK84135} the sentence
breaks off before the diagram. The calculation of the polar
forms below it makes the question clear in either reading
\citep[SA02-46]{IVD80134}.
In its pure-tensor sentence the first factor is
visibly \(t_1(x_1)\), followed by an overwritten
second factor with the visible square on \(x_2\).
The norm value required by the displayed maps is
\[
 N_2(\alpha_1(x_1)\alpha_2(x_2))
       =n_1(x_1)x_2^2.
\]
The scalar action in this formula is the given map
\(k\to A_2\). The difference can be tested without
cancelling any map: for \(B=C=D=k=\mathbb Z\),
the identity algebra maps and the quadratic forms
\(n(x)=N(x)=x^2\) satisfy every hypothesis of
Proposition~\ref{tnc:prop-norm-interface}.
Their traces are \(t(x)=T(x)=2x\), and their
conjugations are the identity. At \(x_1=x_2=1\),
the norm value is \(1\), whereas the expression
with \(t_1(1)\) gives \(2\). Thus the first factor
must be the norm.

The same scan says that the form is extended
along \(k\to A_1\), although the displayed tensor
diagram and both target algebras are \(A_2\).
The exact scalar extension used in the proposition
is
\[
 B\otimes_k C\longrightarrow D,\qquad
 b\otimes c\longmapsto f(b)g(c),
 \qquad n_C:B\otimes_k C\longrightarrow C.
\]
With \(B=A_1\), \(C=A_2\), this gives the specified
target and the scalar map \(k\to A_2\); the proof
constructs the quadratic law and every further
base-change comparison explicitly.

The manuscript then compares the polar forms and
closes the verification affirmatively. Physical
page~114 (folio~113) begins by obtaining trace
compatibility from the norm at \(a\) and at \(1+a\).
Both arguments survive the two local repairs.
The complete new proof, all inverse tensor maps, the
integer witness, and the direct full-page and enlarged
source comparison are by GPT-6 Astra (OpenAI),
ChatGPT Pro mode.

\subsubsection*{The faithful-scalar qualification for the three traces}
\label{tnc:sf-three-traces}
Cote~84, scan~114 (folio~113), imposes
\(\sigma_1\sigma_2\sigma_3=1\), proves that the
involutions commute, and obtains the three trace
formulas. Its margin expressly qualifies scalar
equality by injectivity of \(k\to A\), and requires
that equality in the general data.
Proposition~\ref{tnc:prop-three-traces} proves the
uncancelled identity
\[
 \alpha(t_iT_i)=\mathrm{id}_A+\sigma_1+\sigma_2+\sigma_3
\]
and the formula for \(2\mathrm{id}_A\), with every
trace first mapped into its actual target.
Its converse identifies the trace formula exactly
with the product-one relation on the involutions.
The source's explicit qualification is confirmed.
No necessity assertion about every nonfaithful
scalar system is inferred from this computation.
The complete proof and original-image comparison
are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\subsubsection*{The four-factor norm and its universal extension}
\label{tnc:sf-quartic-norm}
Cote~84, scan~115 (folio~114), replaces
an earlier deleted expectation by the actual
four-conjugate calculation. Its active calculation
gives the common image
\[
 x\sigma_1(x)\sigma_2(x)\sigma_3(x)
\]
and explicitly uses injectivity of \(k\to A\)
for equality of the three composites in \(k\).
Its final product calculation gives
\[
 \alpha_1(N_1(x))\alpha_2(N_2(x))\alpha_3(N_3(x))
   =x^2\alpha(\mathcal N(x)).
\]
The three letters in the auxiliary declaration of
\(x_1,x_2,x_3\) could each be the trace or the involution glyph. We retain that diplomatic
uncertainty. The displayed action table and the
proved formulas in Proposition~\ref{tnc:prop-quartic-norm}
use the explicitly defined elements
\(x_i=\sigma_i(x)\); this is a mathematical
definition in the proof, not an asserted restoration
of those letters.

The proposition proves the scalar-fixing maps from
the normalized norm equations, supplies the exact
relative tensor isomorphisms, and proves that the
common composite is a natural normalized multiplicative
quartic law. Its coefficientwise injection
\(k[Z]\to A[Z]\), followed by explicit evaluation,
establishes the identities even after a base change
with noninjective scalar map. The original four-factor
argument is retained; the complete arbitrary-base-change
extension and its proof are by GPT-6 Astra (OpenAI),
ChatGPT Pro mode.
\section{The even action, triple invariants, and a scalar section}
\label{tqp:sec-triple-products}

Cote~84 constructs the even action on the three-algebra data and
asks whether the contracted triple product has scalar image
\citep[scans~116--119, folios~115--118]{GrothCote84}.
The last theorem below proves that scalar-image assertion in every
characteristic at the source's faithful-scalar scope.

Let \(A_i\) be commutative \(k\)-algebras, with structure maps
\(\eta_i:k\to A_i\), weak quadratic traces \(t_i\), norms \(n_i\),
and internal conjugations \(\bar{\phantom a}_i\).
Give a commutative \(k\)-algebra \(A\) weak quadratic structures
over each \(A_i\), with structure map \(\alpha_i\), trace \(T_i\),
norm \(N_i\), and conjugation
\(\sigma_i=\alpha_iT_i-\operatorname{id}_A\).
The weak axioms are those of \eqref{qi:eq-weak-data}.
Assume
\[
 T_j\alpha_i=\eta_jt_i\quad(i\ne j),\qquad
 \sigma_1\sigma_2\sigma_3=1.
\]
Write \(\kappa=\alpha_i\eta_i:k\to A\) for the common scalar map.

\begin{proposition}[The compatible even action]
\label{tqp:prop-even-action}
Put \(B=A_1\otimes_kA_2\otimes_kA_3\) and
\[
 \mu(a_1\otimes a_2\otimes a_3)
       =\alpha_1(a_1)\alpha_2(a_2)\alpha_3(a_3).
\]
The three factor conjugations give an action of \(\mathbb F_2^3\)
on \(B\). For its even subgroup
\[
 \Gamma=\ker(\mathbb F_2^3\xrightarrow{\mathrm{sum}}\mathbb F_2),
\]
write \(\gamma_1=(0,1,1)\), \(\gamma_2=(1,0,1)\),
\(\gamma_3=(1,1,0)\).
The rule \(\gamma_i\mapsto\sigma_i\) defines an action on \(A\)
and makes \(\mu\) equivariant. The induced map from the quotient
by its actual kernel to its image is an isomorphism.
A compatible action of the whole \(\mathbb F_2^3\) need not exist,
even for genuine split quadratic inputs over \(\mathbb Q\).
Faithfulness of the even action is not forced by the weak data.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{tqp:proof-even-action}
The tensor factor conjugations commute and square to one.
Relative trace linearity and the cross restrictions give
\[
 \sigma_i\alpha_i=\alpha_i,\qquad
 \sigma_j\alpha_i=\alpha_i\bar{\phantom a}_i\quad(j\ne i).
 \tag{1}
\]
Indeed \(T_i\alpha_i(a)=2a\); for \(j\ne i\), subtracting
\(\alpha_i(a)\) from
\(\alpha_jT_j\alpha_i(a)=\alpha_j\eta_jt_i(a)=\alpha_i\eta_it_i(a)\)
gives the second identity.
The product-one relation gives \(\sigma_1\sigma_2=\sigma_3\);
taking inverses gives the reverse product, and cyclic permutation
gives the other pairs. Thus the involutions commute.
The two basis elements \(\gamma_1,\gamma_2\) of \(\Gamma\)
act by \(\sigma_1,\sigma_2\), and their sum acts by \(\sigma_3\).
Equation (1) proves equivariance on every pure tensor.
For the action kernel \(K\), the inverse to
\(\Gamma/K\to\operatorname{im}(\Gamma)\) sends an image element
to the coset of any preimage. Any two preimages differ by \(K\),
so this is well defined and both composites are identities.

For the obstruction take
\[
\begin{gathered}
 A=\mathbb Q[x,y]/(x^2-1,y^2-1),\\
 A_1=\mathbb Q[x],\quad A_2=\mathbb Q[y],\quad
 A_3=\mathbb Q[z],\quad z=xy.
\end{gathered}
\]
Each displayed subalgebra has its indicated generator squared equal
to one, and is embedded by the basis \(1,x,y,xy\) of \(A\).
Relative bases are \(1,y\) over \(A_1\), \(1,x\) over \(A_2\),
and \(1,x\) over \(A_3\), with inverse presentation \(y=zx\).
In each presentation the trace and norm of \(a+bu\), \(u^2=1\),
are \(2a\) and \(a^2-b^2\). The relative involutions are
\[
 \sigma_1(x,y)=(x,-y),\qquad
 \sigma_2(x,y)=(-x,y),\qquad
 \sigma_3(x,y)=(-x,-y).
\]
They have product one. On another quadratic input its generator
is negated and has square one, so the trace and norm restrictions
are exactly \(r+su\mapsto2r\) and \(r+su\mapsto r^2-s^2\).
Their scalar towers agree by
Theorem~\ref{qi:thm-optional-towers}.

An automorphism fixing \(A_2,A_3\) fixes \(y,xy\), and hence
fixes \(x=(xy)y\). It cannot conjugate \(A_1\), since that would
send \(x\) to \(-x\), and \(2x\ne0\) in the displayed free
rational algebra. Equivalently, the triple tensor map has kernel
\((u_3-u_1u_2)\): the quotient is identified with \(A\) by
\(u_1\mapsto x,u_2\mapsto y\), with inverse
\(x\mapsto[u_1],y\mapsto[u_2]\).
Conjugating only \(u_1\) sends the kernel generator to
\(u_3+u_1u_2\), whose image is \(2xy\ne0\).
This gives the obstruction through the exact tensor map.

For nonfaithfulness take \(A_i=A=k\), identity structure maps,
traces \(a\mapsto2a\), and norms \(a\mapsto a^2\).
The polar identity is \((a+b)^2-a^2-b^2=2ab\);
all norm relations, cross restrictions and the product relation
hold. Every conjugation is the identity, so the action kernel
is all of \(\Gamma\).
\end{proof}

The same coefficients answer the trilinear question on scan~148
of \citet{GrothCote83}. See \eqref{tw:eq-many} for the general
formula. The binary generator \(d_{12}\) below is conjugate to
the image of \(u_1*u_2\) on p.~\pageref{tw:sub-three}. Both
conventions give \(D\) in the triple product. Indeed, putting
\(w=t_1t_2-d_{12}\), the other convention gives
\[
 t_3 w+t_1t_2u_3-2wu_3
 =d_{12}u_3+(t_1t_2-d_{12})\bar u_3 .
\]

\begin{proposition}[The triple product and its universal invariant comparison]
\label{tqp:prop-triple-invariants}
Let the inputs now be genuine quadratic algebras. In local
unital bases write
\[
 A_i=R[u_i]/(u_i^2-t_i u_i+n_i),\qquad \bar u_i=t_i-u_i.
\]
Put \(T=t_1t_2t_3\) and
\[
 \begin{split}
 C={}&t_1^2t_2^2n_3+t_1^2t_3^2n_2+t_2^2t_3^2n_1\\
 &-4(t_1^2n_2n_3+t_2^2n_1n_3+t_3^2n_1n_2)
       +16n_1n_2n_3.
 \end{split}
\]
Either parenthesization of the binary quadratic product is
\[
 B_0=R[W]/(W^2-TW+C).
\]
The isomorphism between them sends \(W\) to \(W\).
Its canonical tensor map \(\tau:B_0\to B\) sends \(W\) to
\[
 \begin{split}
 D={}&4u_1u_2u_3-2(t_1u_2u_3+t_2u_1u_3+t_3u_1u_2)\\
    &+t_2t_3u_1+t_1t_3u_2+t_1t_2u_3.
 \end{split}
\]
Its image lies in \(B^\Gamma\), and
\[
 \ker\tau=\operatorname{Ann}_R(I)W,\qquad
 I=(4,2t_1,2t_2,2t_3,t_1t_2,t_1t_3,t_2t_3).
\]
Universal injectivity is equivalent to
\(J=(2,t_1t_2,t_1t_3,t_2t_3)=R\).
In that scope \(\tau:B_0\to B^\Gamma\) is an algebra
isomorphism after every base change, with the explicit inverse
in the proof. The condition says that at every point of residue
characteristic two at least two inputs are étale.
The product, associator, tensor map and invariant comparison
glue over arbitrary bases by the specified local maps.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{tqp:proof-triple-invariants}
The product of the first two factors has generator \(w_{12}\),
trace \(t_1t_2\), and constant coefficient
\(C_{12}=t_1^2n_2+t_2^2n_1-4n_1n_2\). Its tensor generator is
\[
 d_{12}=u_1u_2+\bar u_1\bar u_2
       =2u_1u_2-t_2u_1-t_1u_2+t_1t_2.
\]
The binary construction applied to this algebra and \(A_3\)
gives trace \(T\), constant coefficient
\[
 (t_1t_2)^2n_3+t_3^2C_{12}-4C_{12}n_3=C,
\]
and tensor generator
\(d_{12}u_3+(t_1t_2-d_{12})\bar u_3\).
Expansion gives \(D\), and also gives the identity
\[
 D=u_1u_2u_3+u_1\bar u_2\bar u_3+
             \bar u_1u_2\bar u_3+\bar u_1\bar u_2u_3.
 \tag{2}
\]
The group \(\Gamma\) permutes these four summands.
Both \(C\) and (2) are symmetric in the inputs, so the other
parenthesization gives the identical polynomial and tensor map.
The two assignments \(W\mapsto W\) are inverse algebra maps.

The gluing maps can be given without invoking injectivity of
the tensor map. For \(u_i'=a_i u_i+r_i\), with each \(a_i\)
a unit, put \(\lambda=a_1a_2a_3\) and
\[
 \begin{split}
 h={}&r_1a_2a_3t_2t_3+r_2a_1a_3t_1t_3+r_3a_1a_2t_1t_2\\
    &+2(r_1r_2a_3t_3+r_1r_3a_2t_2+r_2r_3a_1t_1)
      +4r_1r_2r_3.
 \end{split}
\]
The first binary generator changes by
\[
 w_{12}'=a_1a_2w_{12}+a_2t_2r_1+a_1t_1r_2+2r_1r_2.
\]
Applying the binary change a second time gives
\(W'=\lambda W+h\), with inverse
\(W=\lambda^{-1}(W'-h)\).
The coefficients satisfy
\[
 T'=\lambda T+2h,\qquad C'=\lambda^2C+\lambda Th+h^2,
\]
and substitution gives
\[
 (\lambda W+h)^2-T'(\lambda W+h)+C'
                 =\lambda^2(W^2-TW+C).
\]
These identities are supplied by the actual binary algebra
maps already proved. The symmetric expression for \(h\) shows
that the other parenthesization has the same transitions.
Their cocycles follow by composition of those binary maps,
and the associator respects them. Formula (2) gives
\(D'=\lambda D+h\), so the tensor map glues as well.

The eight tensor monomials with exponents zero or one are
an \(R\)-basis of \(B\). The constant coefficient of \(D\)
is zero; its other seven coefficients generate \(I\).
Consequently \(\tau(a+bW)=0\) exactly when \(a=0\) and
\(bI=0\), proving the kernel formula. Since
\(I\subset J\) and \(J^2\subset I\), the two ideals are
unit ideals simultaneously. If they are unit ideals,
the kernel formula remains zero after every base change.
If \(J\) is proper, specialize to a residue field at a
maximal ideal containing it. In this fiber \(2=0\) and
all pair products \(t_it_j\) vanish, so \(D=0\), while
\(W\) remains a nonzero basis vector of the rank-two source.
This proves the exact universal-injectivity criterion.

For the invariant inverse choose \(a,b,c,d\in R\) with
\[
 2a+t_1t_2b+t_1t_3c+t_2t_3d=1,
\]
and define
\[
 (\alpha,\beta,\gamma)=(a,t_2b+t_3c,t_3d),\qquad
 (\alpha',\beta',\gamma')=(a,b,t_1c+t_2d).
\]
Then
\[
 2\alpha+t_1\beta+t_2\gamma=1,\qquad
 2\alpha'+t_1t_2\beta'+t_3\gamma'=1.
 \tag{3}
\]
For \(y\in B^\Gamma\), write its unique tensor coordinates as
\[
 y=\sum_{s=0}^1(a_s+b_su_1+c_su_2+d_su_1u_2)u_3^s.
\]
Set
\[
 v_s=\alpha d_s-\beta c_s-\gamma b_s,\qquad
 r_s=a_s-t_1t_2v_s,
\]
\[
 v=\alpha'v_1-\beta'r_1-\gamma'v_0,\qquad r=r_0-Tv.
 \tag{4}
\]
The asserted inverse is \(y\mapsto r+vW\).

Here is a direct verification. For two inputs of traces
\(p,q\), an invariant \(z=A+Bx+Cy+Exy\) under simultaneous
conjugation satisfies
\[
 2B=-qE,\qquad2C=-pE,\qquad pB+qC=-pqE.
\]
These imply \(pB=qC\). For \(2\alpha+p\beta+q\gamma=1\),
the element \(v=\alpha E-\beta C-\gamma B\) has
\(2v=E\), \(pv=-C\), \(qv=-B\). Thus
\[
 z=(A-pqv)+v(2xy-qx-py+pq).
\]
This is precisely the binary tensor map with its inverse;
uniqueness also follows from the unit expression.

In the triple algebra, invariance under \(\gamma_3\) makes
each coefficient of \(1,u_3\) invariant for the first two
factors. The just-verified inverse and the first equation
of (3) identify \(y\) with
\[
 r_0+v_0w_{12}+r_1u_3+v_1w_{12}u_3.
\]
Conjugating exactly one of the first two factors sends
\(d_{12}\) to \(t_1t_2-d_{12}\). Hence \(\gamma_1\) acts
on this algebra by simultaneous conjugation of \(w_{12}\)
and \(u_3\). The second equation of (3) applies the same
verified binary inverse, giving exactly the last two
formulas of (4). These successive inverse maps prove
both composites with \(\tau\) are identities. As an inverse
to an algebra homomorphism, the map preserves multiplication.

All formulas remain valid after arbitrary base change.
On overlaps the inverses agree as inverses to the same
global map. Finally, in residue characteristic two the
derivative of \(X^2-t_iX+n_i\) is \(-t_i\), so the
quadratic fiber is étale exactly when \(t_i\ne0\).
The ideal \(J\) is the unit ideal precisely when some
pair product is nonzero at every such point. This is
the stated source locus.
\end{proof}

\begin{theorem}[A scalar section for the contracted triple product]
\label{tqp:thm-scalar-section}
Retain the compatible data for the even action, with genuine
quadratic \(A_i\), the source's common trace
\[
 \mathcal T=t_1T_1=t_2T_2=t_3T_3:A\to k,
\]
and an injective scalar map \(\kappa:k\to A\).
The canonical composite
\[
 f:B_0\xrightarrow{\tau}A_1\otimes A_2\otimes A_3
                \xrightarrow{\mu}A
\]
factors uniquely as \(f=\kappa\varepsilon\), for a
\(k\)-algebra map \(\varepsilon:B_0\to k\). In every
local unital basis of the preceding proposition,
\[
 \varepsilon(W)=
 \mathcal T\bigl(\alpha_1(u_1)\alpha_2(u_2)\alpha_3(u_3)\bigr).
\]
The construction and factorization commute with arbitrary
base change. Uniqueness is asserted at the original faithful
scope; no injectivity after every base change is presumed.

On spectra this is exactly factorization of
\(\operatorname{Spec}A\to\operatorname{Spec}B_0\) through
the section \(\operatorname{Spec}\varepsilon\) of the
quadratic cover over \(\operatorname{Spec}k\).
This holds in every characteristic. The stronger equality
\(A^\Gamma=\kappa(k)\) holds when two is invertible, with
inverse \(a\mapsto\mathcal T(a)/4\) on invariants, but can
fail in characteristic two.
\end{theorem}

\begin{proof}\leavevmode\phantomsection
\label{tqp:proof-scalar-section}
For distinct \(i,j\), the cross-action identity gives,
for every \(x\in A\),
\[
 \begin{split}
 \kappa(t_iT_i(x))
 &=\alpha_i(T_i(x))+\alpha_i(\overline{T_i(x)})\\
 &=(1+\sigma_j)\alpha_iT_i(x)\\
 &=(1+\sigma_j)(1+\sigma_i)x\\
 &=x+\sigma_1x+\sigma_2x+\sigma_3x.
 \end{split}
 \tag{5}
\]
The last equality uses \(\sigma_i\sigma_j=\sigma_\ell\).
Thus the scalar trace, after applying \(\kappa\), is
exactly this four-term orbit sum.

Put \(x=\alpha_1(u_1)\alpha_2(u_2)\alpha_3(u_3)\).
Equivariance and (2) give
\[
 f(W)=x+\sigma_1x+\sigma_2x+\sigma_3x
                         =\kappa(\mathcal T(x)).
 \tag{6}
\]
Let \(r=\mathcal T(x)\). Since \(f\) is an algebra map,
\(\kappa(r^2-Tr+C)=0\). Its scalar injectivity implies
\(r^2-Tr+C=0\) in \(k\). Hence
\[
 \varepsilon(a+bW)=a+br
\]
is a well-defined unital algebra map and (6) proves
\(f=\kappa\varepsilon\). Any two such maps have the
same images under the injective \(\kappa\), so they
are equal.

On overlaps the same construction gives scalar maps
whose composites with the scalar inclusion are the
same global map \(f\). They therefore agree and glue.
In terms of the explicit transition \(W'=\lambda W+h\),
their values satisfy \(r'=\lambda r+h\), with inverse
\(r=\lambda^{-1}(r'-h)\), because this equality holds
after the injective scalar map. Thus the construction
also respects arbitrary quadratic line data.
After every base change, \(\varepsilon\otimes1\) and
its factorization remain defined. The trace and
multiplication maps change to the same local formula
for its value. This proves compatibility even when
the new scalar map is not injective.

The spectrum description follows from these actual
ring maps. The composite \(k\to B_0\to k\) is the
identity, so \(\operatorname{Spec}\varepsilon\) is a
section. The ring equation \(f=\kappa\varepsilon\)
reverses to the stated factorization. Conversely a
section with that factorization gives a \(k\)-algebra
map with the same ring equation. These operations
are inverse since they retain exactly those maps.
This proves the equivalence with scalar image at
the faithful-scalar scope.

For an invariant \(a\), equation (5) gives
\(4a=\kappa(\mathcal T(a))\). If two is invertible,
\(a=\kappa(\mathcal T(a)/4)\).
Every scalar is fixed, and \(\mathcal T(\kappa(c))=4c\);
hence the two displayed maps are inverse on the
invariant algebra.

For the characteristic-two boundary take
\(k=\mathbb F_2\), all \(A_i=A=k[e]/e^2\), and
\(\alpha_i=\operatorname{id}\). Each input has trace
zero and norm \(a+be\mapsto a^2\); each relative
structure has trace zero and norm \(x\mapsto x^2\)
with values in \(A_i\). Frobenius homogeneity, zero
polar form, the unit values and \(x^2=x\sigma_i(x)\)
verify the weak axioms. The conjugations are identities.
The cross traces are zero, and
\[
 N_i\alpha_j(a+be)=a^2=\eta_i n_j(a+be)
\]
verifies the norm restrictions. The scalar map is
injective, the common trace is zero, and the product
of the involutions is one. Here \(A^\Gamma=A\), and
\(e\) is not scalar. The genuine triple product is
\(k[W]/W^2\), whose tensor generator \(D\) is zero
by its explicit coefficients. Its scalar section
is \(\varepsilon(W)=0\), as the theorem states.
This proves the exact compatibility of the larger
invariant algebra with the scalar image of the
contracted triple product.
\end{proof}

\subsection{Source readings and corrections}
\subsubsection*{The cancelled odd triple and the compatible even action}
\label{tqp:sf-even-action}
Cote~84, scan~116 (folio~115), constructs
the factor-conjugation action of \(\mathbb F_2^3\)
on the tensor product. It explains the obstruction
to a compatible single-factor conjugation when
the other two images already generate the ambient
algebra. In its subsequent list, \((0,0,1)\)
is crossed out, leaving precisely
\((0,1,1),(1,0,1),(1,1,0)\).
scan~117 (folio~116) identifies their
actions on the ambient algebra with the relative
involutions. The source does not assert
faithfulness of this action.

Proposition~\ref{tqp:prop-even-action} proves the
equivariant map, the actual-kernel quotient,
and the split rational obstruction with its
exact tensor kernel. The source's cancelled
odd triple is therefore read as a corrected
list entry. The full verification and explicit
comparison examples here are by GPT-6 Astra
(OpenAI), ChatGPT Pro mode.

\subsubsection*{The triple invariant comparison on its stated locus}
\label{tqp:sf-triple-invariants}
Cote~84, scan~117 (folio~116), passes
to actual quadratic inputs and gives the
canonical map from their contracted triple
product to the invariants in their tensor
product. It asserts an isomorphism after
excluding points of characteristic two
where at least two inputs are nonétale.

Proposition~\ref{tqp:prop-triple-invariants}
proves that locus exactly through the ideal
\((2,\allowbreak t_1t_2,\allowbreak t_1t_3,\allowbreak t_2t_3)\), with the
full tensor kernel and the invariant inverse
written in local coefficients. It identifies
the two parenthesizations by actual inverse
algebra maps and their common transition
formula, and proves arbitrary-base-change
compatibility. Thus the source's invariant
assertion is retained with a complete proof.
These proofs, inverse formulas and original-image
comparison are by GPT-6 Astra (OpenAI),
ChatGPT Pro mode.

\subsubsection*{The scalar section sought in the manuscript}
\label{tqp:sf-scalar-section}
Cote~84, scan~118 (folio~117), asks
that the composite from the contracted triple
product to the ambient algebra have scalar
image, and explicitly assumes an injective
scalar map to identify this with factorization
through a section. The page observes that
equality of the invariant algebra with the
scalars would suffice. scan~119
(folio~118) proves that stronger equality
when two is invertible, by the formula
\(4a=\mathcal T(a)\) interpreted in the
ambient algebra, and crosses out the proposal
to impose it in the general case.

Theorem~\ref{tqp:thm-scalar-section} proves
the requested scalar image at the full stated
faithful-scalar scope, in every characteristic.
The tensor image of the triple-product
generator is the sum of its four even
conjugates. The common scalar trace has
exactly that image in the ambient algebra,
which gives the displayed section value.
The proof verifies its quadratic relation,
gluing, uniqueness, spectrum factorization
and transported base changes.

The same theorem verifies all the compatibilities
of the dual-number example over \(\mathbb F_2\).
Its invariant algebra is the full dual-number
algebra, while its triple-product generator
maps to zero and the scalar section still
exists. Thus that example is preserved with
its exact role. The full scalar-factorization
proof and the explicit section maps here
are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\chapter{Extensions, parity, and comparison maps}
\label{ch:extension-comparisons}
\section{Invariant scalars and the étale parity fiber}
\label{ep:sec-etale-parity}

The three-interface construction has a particularly explicit form when
its three input algebras are quadratic étale. We first identify the
scalar invariant map, then prove the closed-subscheme assertion needed
for the classification. The classification keeps the ordered input
algebras and every algebra map; its geometric description is the
four-point fiber of the parity map on three two-point sets.

\subsection{The four-term trace and its scalar inverse}
\begin{proposition}[Invariant scalars when two is invertible]
\label{ep:prop-invariant-scalars}
Use the maps and hypotheses of
Proposition~\ref{tnc:prop-three-traces}, including
\(\sigma_1\sigma_2\sigma_3=\mathrm{id}_A\), and supply the common
map \(T=t_1T_1=t_2T_2=t_3T_3:A\to k\). Write
\(\Gamma=(\mathbb Z/2\mathbb Z)^2\) for the action whose three
nonidentity elements act by \(\sigma_1,\sigma_2,\sigma_3\);
this action is allowed to have a kernel. Then
\begin{equation}\label{ep:eq-four-trace}
 \alpha T=\mathrm{id}_A+\sigma_1+\sigma_2+\sigma_3,\qquad
 T\alpha=4\mathrm{id}_k,\qquad T\sigma_i=T.
\end{equation}
In particular \(4x=\alpha(Tx)\) for every \(x\in A^\Gamma\).
When \(2\in k^\times\), the actual scalar map is an isomorphism
\begin{equation}\label{ep:eq-invariant-inverse}
 \alpha:k\xrightarrow{\ \sim\ }A^\Gamma,\qquad
 x\longmapsto T(x)/4\quad\hbox{for its inverse}.
\end{equation}
The operator
\[
 E=\alpha T/4=(\mathrm{id}_A+\sigma_1+\sigma_2+\sigma_3)/4
\]
is the projection onto \(\alpha(k)\). There is a specified
isomorphism of \(k\)-modules
\begin{equation}\label{ep:eq-trace-splitting}
 \begin{aligned}
 A&\longrightarrow k\oplus\ker T,
 &x&\longmapsto\bigl(T(x)/4,\ x-\alpha(T(x)/4)\bigr),\\
 k\oplus\ker T&\longrightarrow A,
 &(\lambda,y)&\longmapsto\alpha(\lambda)+y .
 \end{aligned}
\end{equation}
These maps and identities commute with scalar extension. No
separate assumption that \(\alpha\) is injective is needed for
\eqref{ep:eq-invariant-inverse}.
\end{proposition}
\sourcecredit{Grothendieck gives the invariant relation on cote~84
scan~119 and uses the invertibility of two on page~118
\citep{GrothCote84}.}

\begin{proof}\leavevmode\phantomsection
\label{ep:prop-invariant-scalars:proof}
For \(i\ne j\), the trace interface gives
\((1+\sigma_j)\alpha_i=\alpha_i\beta_it_i=\alpha t_i\).
Since \(\alpha_iT_i=1+\sigma_i\), composition gives
\[
 \alpha T=(1+\sigma_j)(1+\sigma_i)
 =1+\sigma_i+\sigma_j+\sigma_j\sigma_i
 =1+\sigma_1+\sigma_2+\sigma_3.
\]
The last equality uses the proved product-one group relation.
The \(A_i\)-linearity of \(T_i\) and its value \(T_i(1)=2\)
give \(T_i\alpha_i=2\mathrm{id}_{A_i}\). Similarly
\(t_i\beta_i=2\mathrm{id}_k\). Hence \(T\alpha=4\mathrm{id}_k\).
Moreover
\[
 T_i\sigma_i=T_i(\alpha_iT_i-\mathrm{id}_A)=2T_i-T_i=T_i,
\]
so \(T\sigma_i=T\). This proves every identity in
\eqref{ep:eq-four-trace}.

All \(\sigma_i\) fix the scalar image: explicitly
\(\sigma_i\alpha=\alpha_iT_i\alpha-\alpha=2\alpha-\alpha=\alpha\).
For an invariant \(x\), the four-term formula is
\(\alpha T(x)=4x\). When four is a unit, this proves that
\(x=\alpha(T(x)/4)\). Conversely
\(T(\alpha(\lambda))/4=\lambda\) for all \(\lambda\).
Thus the displayed inverse proves both surjectivity onto the
invariants and injectivity of the scalar map. It also gives
\(E^2=E\), \(E(A)=\alpha(k)\), and \(\ker E=\ker T\).
The second component in \eqref{ep:eq-trace-splitting} has trace
zero, because \(T\alpha=4\mathrm{id}_k\). Substituting each of
the two formulas into the other proves both inverse identities.
They are linear formulas in the given maps and the scalar
\(1/4\), so they tensor to the same formulas over every
\(k\)-algebra. In particular the resulting projection has image
the invariant submodule after any such base change.

The unit hypothesis has a concrete boundary. Take
\(k=\mathbb F_2\), \(A_i=k\) with \(t_i=0\),
\(n_i(a)=a^2\), and conjugation the identity. Let
\[
 A=k\oplus V,\qquad
 (a,v)(b,w)=(ab,aw+bv),
\]
where \(V\) is any nonzero \(k\)-vector space. Put
\(\alpha_i(a)=(a,0)\), \(T_i=0\), and \(N_i(a,v)=a^2\).
These norms are homogeneous quadratic, normalized and
multiplicative. Their polar forms vanish, and the prescribed
trace-polar identities therefore hold. The canonical
involutions are \(-\mathrm{id}_A=\mathrm{id}_A\), and
\[
 (a,v)^2=(a^2,0)=\alpha_i(N_i(a,v)).
\]
All trace and norm restrictions on the three scalar images hold;
their common trace is zero and their involutions have product
one. The scalar map is injective. Nonetheless every element of
\(A\) is invariant, and the element \((0,v)\), for \(v\ne0\),
is outside its scalar image. The relation \(4x=\alpha(Tx)\)
still holds, with both sides zero.
\end{proof}

\subsection{The closed transitive subscheme}
\begin{lemma}[Transitive copies and the scalar kernel]
\label{ep:lem-transitive-closed}
Let \(k\) be a commutative ring, let \(J\) be a nonempty set,
and let a group \(\Gamma\) act transitively on \(J\). On
\[
 X_J=\coprod_{j\in J}\operatorname{Spec}k
\]
let it act by these permutations and by the identity on the
coordinate rings. Let \(Y\hookrightarrow X_J\) be a
\(\Gamma\)-stable closed subscheme. If the scalar map
\[
 k\longrightarrow\Gamma(Y,\mathcal O_Y)
\]
is injective, then \(Y=X_J\), with the given closed immersion
equal to the identity under this identification.
\end{lemma}
\sourcecredit{The ideal argument is Grothendieck's on cote~84
scans~120--121 \citep{GrothCote84}.
The statement printed here explicitly supplies closedness and
uses the global functions of \(Y\), as required by that argument.
}

\begin{proof}\leavevmode\phantomsection
\label{ep:lem-transitive-closed:proof}
The intersection of \(Y\) with the \(j\)-th open and closed copy
of \(\operatorname{Spec}k\) is
\(\operatorname{Spec}(k/I_j)\), for an ideal \(I_j\subseteq k\).
Since the action transports this copy to the \(\gamma j\)-th
copy by the identity of \(k\), stability is exactly the equality
\(I_{\gamma j}=I_j\). Transitivity gives a single ideal \(I\)
for all \(j\). Consequently
\[
 Y=\coprod_{j\in J}\operatorname{Spec}(k/I),\qquad
 \Gamma(Y,\mathcal O_Y)=\prod_{j\in J}k/I.
\]
The scalar map sends \(r\) to the constant family \((r+I)_j\).
For nonempty \(J\), its kernel is exactly \(I\).
Injectivity therefore forces \(I=0\). Every coordinate quotient
\(k\to k/I\) is now the identity, with inverse \(r+0\mapsto r\).
Their disjoint union is the asserted inverse of the closed
immersion. This argument allows infinite \(J\); it uses the
global functions of a disjoint union, and does not identify that
disjoint union with the spectrum of an infinite product.

Both adjustments to the literal source statement are necessary
for this conclusion. Its displayed scalar target is the ambient
ring \(\Gamma(X_J,\mathcal O_{X_J})=k^J\). That map has a left
inverse given by evaluation at any chosen \(j\), irrespective of
\(Y\). For \(k=\mathbb Z/4\mathbb Z\), \(J\) a singleton and
\(\Gamma\) trivial, the proper closed subscheme
\(\operatorname{Spec}(\mathbb Z/2\mathbb Z)\) satisfies that ambient
injectivity. Its own scalar map is the quotient with nonzero
kernel \((2)\). Thus the displayed ambient condition does not
give the claimed conclusion.

Replacing the target alone does not supply closedness.
For \(k=\mathbb Z\), again with singleton \(J\) and trivial
group, take
\[
 Y=D(2)=\operatorname{Spec}\mathbb Z[1/2]\subset\operatorname{Spec}\mathbb Z.
\]
The scalar map \(m\mapsto m/1\) is injective: its kernel consists
of integers annihilated by a power of two, hence is zero.
This open subscheme misses the prime \((2)\). It contains
the generic point, whose closure is all of
\(\operatorname{Spec}\mathbb Z\), so it is not closed.
It is a proper subscheme satisfying the repaired target
condition.

For the zero ring all displayed schemes are empty and the
conclusion remains valid. If \(J\) is empty, both \(X_J\)
and every subscheme \(Y\) are empty; the scalar map into their
zero ring of global functions is injective exactly when
\(k=0\). The equality of schemes in that boundary case
requires no transitivity assertion.
\end{proof}

\subsection{The classification by a parity section}
\begin{theorem}[The étale three-interface classification]
\label{ep:thm-etale-parity}
Let \(A_1,A_2,A_3\) be quadratic finite étale algebras over a
commutative ring \(k\), with their canonical conjugations.
Put
\[
 B=A_1\otimes_k A_2\otimes_k A_3,\qquad
 \Gamma=\{(e_1,e_2,e_3)\in(\mathbb Z/2\mathbb Z)^3:
                         e_1+e_2+e_3=0\}.
\]
The element \((e_1,e_2,e_3)\) acts by conjugating precisely the
factors with \(e_i=1\). Let \(g_i\) be the element whose
\(i\)-th coordinate is zero and whose other coordinates are one.
For the quadratic product already constructed in
Proposition~\ref{qap:prop-integral-product}, the canonical
homomorphism identifies
\begin{equation}\label{ep:eq-D}
 D=(A_1*A_2)*A_3 \ \xrightarrow{\ \sim\ }\ B^\Gamma.
\end{equation}
This is a quadratic finite étale \(k\)-algebra, and this
identification commutes with arbitrary scalar extension.

Give a commutative \(k\)-algebra \(A\) maps
\(\alpha_i:A_i\to A\), with common scalar map
\(\alpha:k\to A\), and involutions \(\sigma_i\). Suppose
\(\sigma_i\alpha_i=\alpha_i\),
\(\sigma_j\alpha_i=\alpha_i\bar{\phantom a}\) for \(i\ne j\),
and \(\sigma_1\sigma_2\sigma_3=\mathrm{id}_A\). Suppose
further that \(\alpha\) is injective, the three images generate
\(A\) as a \(k\)-algebra, and
\[
 A^\Gamma=\alpha(k),
\]
where \(g_i\) acts by \(\sigma_i\). There is a unique
\(k\)-algebra homomorphism \(\varphi:D\to k\) such that,
for the multiplication map \(\mu:B\to A\),
\(\mu|_D=\alpha\varphi\). It gives an isomorphism
\begin{equation}\label{ep:eq-fibre-iso}
 \begin{aligned}
 B\otimes_{D,\varphi}k&\xrightarrow{\ \sim\ }A,\\
 b\otimes\lambda&\longmapsto\mu(b)\alpha(\lambda).
 \end{aligned}
\end{equation}
For every pair of distinct indices the actual map
\begin{equation}\label{ep:eq-pair}
 A_i\otimes_k A_j\xrightarrow{\ \sim\ }A,\qquad
 a_i\otimes a_j\longmapsto\alpha_i(a_i)\alpha_j(a_j)
\end{equation}
is an isomorphism. In particular \(A/k\) is finite étale of
rank four and \(A/A_i\) is finite étale of rank two.
For data carrying the weak quadratic traces and norms of the
preceding sections, those maps are consequently the ordinary
relative traces and norms.

Conversely every \(k\)-algebra map \(\varphi:D\to k\) gives
\(A_\varphi=B\otimes_{D,\varphi}k\) with all the stated
properties. Its trace and norm maps are the ordinary ones
for the displayed quadratic étale extensions and satisfy the
three quadratic interfaces. For the fixed ordered input
algebras, a homomorphism \(A_\varphi\to A_\psi\) respecting
all three embeddings exists exactly when \(\varphi=\psi\);
in that case it is the unique such homomorphism and is an
isomorphism.

After a faithfully flat étale splitting of the \(A_i\), the
map \(\operatorname{Spec}B\to\operatorname{Spec}D\) is
\[
 \{0,1\}^3\longrightarrow\{0,1\},\qquad
 (\epsilon_1,\epsilon_2,\epsilon_3)\longmapsto
                  \epsilon_1+\epsilon_2+\epsilon_3.
\]
The section specified by \(\varphi\) selects one of its
four-point fibers, with the selected parity locally constant
on the base. The inverse of each pair projection is obtained
by setting the missing coordinate equal to the selected
parity plus the two retained coordinates. These descriptions,
including the algebra isomorphisms, commute with every
\(k\)-algebra base change.
\end{theorem}
\sourcecredit{Grothendieck states the étale classification on
cote~84 scan~119 and develops the fiber argument on
pages~120--121 \citep{GrothCote84}.
Voight's étale invariant-product comparison is used through
the exact map of Proposition~\ref{qap:prop-invariant-algebra}
\citep[Remark 3.17]{VoightQuadratic2016C3}.}

\begin{proof}\leavevmode\phantomsection
\label{ep:thm-etale-parity:proof}
\paragraph{The product algebra and its invariant embedding.}
Locally on \(\operatorname{Spec}k\), choose bases \((1,u_i)\)
and write
\[
 A_i=k[u_i]/(u_i^2-t_i u_i+n_i),\qquad
 \Delta_i=t_i^2-4n_i\in k^\times .
\]
Such bases exist because the nonzero unit in every rank-two
fiber extends locally to a basis. For this presentation,
\(\Omega_{A_i/k}=A_i/(2u_i-t_i)\,du_i\); étaleness makes
\(2u_i-t_i\) a unit. Its multiplication determinant is
\(-\Delta_i\), so \(\Delta_i\) is a unit in \(k\).
Conversely a unit \(\Delta_i\) makes that derivative invertible,
giving the usual finite étale quadratic presentation.

For \(P=A_1*A_2\), the established product formulas are
\[
 \begin{aligned}
 P&=k[w]/(w^2-t_1t_2w+C_{12}),\\
 C_{12}&=t_1^2n_2+t_2^2n_1-4n_1n_2,\\
 w&\longmapsto 2u_1u_2-t_2u_1-t_1u_2+t_1t_2 .
 \end{aligned}
\]
Its discriminant is \(\Delta_1\Delta_2\), so \(P\) is
quadratic étale. The product \(D=P*A_3\) similarly has
discriminant \(\Delta_1\Delta_2\Delta_3\). If its trace
generator is \(v\), its image in \(B\) is
\[
 v\longmapsto
 2wu_3-t_3w-t_1t_2u_3+t_1t_2t_3
\]
with \(w\) replaced by its preceding image.
These are the actual product homomorphisms, with the
coordinate transitions already proved for the product.

The ideal \((2,t_i)\) is the unit ideal since it contains
\(\Delta_i\). Proposition~\ref{qap:prop-invariant-algebra}
therefore identifies
\(P=(A_1\otimes A_2)^{\bar{\phantom a}\otimes\bar{\phantom a}}\),
universally in the base ring. Its proof provides the inverse
on invariant coefficients. Since \(A_3\) is flat, taking
the kernel of \(g_3-1\) after tensoring gives
\[
 B^{g_3}=P\otimes_k A_3.
\]
By the partial-conjugation identities of
Theorem~\ref{rn:thm-towers}, \(g_1\) induces conjugation
on both \(P\) and \(A_3\). Applying the same invariant
comparison to these two quadratic étale algebras gives
\[
 (B^{g_3})^{g_1}=(P\otimes A_3)^{
                      \bar{\phantom a}\otimes\bar{\phantom a}}=D.
\]
The two elements \(g_1,g_3\) generate \(\Gamma\); hence this
is \eqref{ep:eq-D}. The two successive invariant comparisons
have the same unit-ideal property after every base change,
which proves the stated arbitrary-base-change identification.

\paragraph{A splitting cover and every coordinate inverse.}
Take \(k'=B\), regarded just as a \(k\)-algebra for this
base change. It is finite étale, finite locally free of
constant rank eight, and faithfully flat: its fiber at
every prime is a nonzero vector space of dimension eight.
The \(\Gamma\)-action on \(B\otimes_k k'\) acts on its first
factor and fixes \(k'\).

For each \(i\), let \(r_i\) be the element \(u_i\) in
the \(i\)-th factor of \(k'\), and let \(s_i=t_i-r_i\).
On the chosen basis open set the splitting map is
\begin{equation}\label{ep:eq-split}
 \begin{aligned}
 A_i\otimes_k k'&\longrightarrow k'\times k',\\
 a+b u_i&\longmapsto(a+br_i,\ a+bs_i),\\
 (v,z)&\longmapsto
 \frac{r_i z-s_i v}{r_i-s_i}
       +\frac{v-z}{r_i-s_i}u_i .
 \end{aligned}
\end{equation}
The denominator is a unit, since its square is \(\Delta_i\).
Substitution proves that the last formula is inverse to
the first two evaluations. The evaluations themselves are
the intrinsic embedding \(A_i\to k'\) and its composite
with conjugation, so the maps on overlapping basis opens
agree. Their inverses agree by the two inverse identities.
Thus \eqref{ep:eq-split} is a global algebra isomorphism.

Tensoring the three splitting maps gives
\[
 B\otimes_k k'\simeq(k')^{\{0,1\}^3}.
\]
Explicitly its coordinate at a bit triple evaluates \(u_i\)
at \(r_i\) for bit zero and at \(s_i\) for bit one.
The inverse sends a coordinate function to the sum of its
values times the products of the three interpolation
idempotents supplied by \eqref{ep:eq-split}. Conjugation
switches the corresponding bit. The two \(\Gamma\)-orbits
are exactly the parity fibers. Functions invariant under
these even bit changes are constant on each of the two
fibers, with inverse obtained by evaluating once on each
fiber. Consequently
\[
 D\otimes_k k'\simeq k'\times k'
\]
is precisely the algebra of functions of the parity.

A map \(\varphi':k'\times k'\to k'\) is given by the
idempotent \(e=\varphi'(1,0)\):
\(\varphi'(a,b)=ea+(1-e)b\).
On \(e k'\) it selects the parity-zero coordinate and on
\((1-e)k'\) the parity-one coordinate. These two components
of the base are allowed to be empty. On each component,
write the selected parity as \(p\). Then
\begin{equation}\label{ep:eq-split-fibre}
 (B\otimes_{D,\varphi}k)\otimes_k k'
   \simeq (k')^{\{\epsilon:\epsilon_1+\epsilon_2+\epsilon_3=p\}},
\end{equation}
with the indicated decomposition by \(e\) understood.
This tensor isomorphism follows from the coordinate
idempotents: imposing the chosen \(D\)-coordinate kills
exactly the four idempotents of the other parity.
Projection onto coordinates \(i,j\) bijects this fiber
with \(\{0,1\}^2\). Its inverse inserts the missing bit
\(p+\epsilon_i+\epsilon_j\). On coordinate rings,
the pair algebra map is pullback of that projection;
its inverse takes a function \(h\) on the parity fiber
to the function
\[
 (\epsilon_i,\epsilon_j)\longmapsto
 h(\epsilon_1,\epsilon_2,\epsilon_3),\qquad
 \epsilon_l=p+\epsilon_i+\epsilon_j .
\]
This proves both compositions are the identity.

\paragraph{The quotient attached to given interfaces.}
The action restrictions make \(\mu:B\to A\)
\(\Gamma\)-equivariant on every pure tensor. Generation
means it is surjective, since products of elements of the
three images can be collected into finite sums of such
pure products. Therefore \(\mu(D)\subseteq A^\Gamma=\alpha(k)\).
The inverse of the injective map \(\alpha:k\to\alpha(k)\)
defines a unique algebra homomorphism \(\varphi\) by
\(\mu|_D=\alpha\varphi\).
It gives the surjective map \(F\) in
\eqref{ep:eq-fibre-iso}.

Tensor with the faithfully flat ring \(k'\), and then
with either idempotent component just described. The
source of \(F\) is the coordinate ring of four copies of
the base, with \(\Gamma\) acting transitively by
permutation. The quotient \(A\otimes_k k'\) defines a
\(\Gamma\)-stable closed subscheme of those copies.
The map \(k'\to A\otimes_k k'\) is injective because
the original \(\alpha\) is injective and \(k'\) is flat.
The same holds on each idempotent component.
Lemma~\ref{ep:lem-transitive-closed} therefore makes
this closed subscheme the whole parity fiber.
Thus \(F\otimes k'\) is an isomorphism. Flatness gives
\((\ker F)\otimes k'=\ker(F\otimes k')=0\), and
faithfulness gives \(\ker F=0\). This proves that \(F\)
itself is an isomorphism.

Its inverse can be written without a choice of splitting.
Express \(a\in A\), using generation, as
\[
 a=\sum_r\alpha_1(a_{1r})\alpha_2(a_{2r})\alpha_3(a_{3r}).
\]
Send it to
\(\sum_r(a_{1r}\otimes a_{2r}\otimes a_{3r})\otimes1\).
The just-proved equality of the kernel of \(\mu\) with
the kernel of \(B\to B\otimes_{D,\varphi}k\) proves
independence of the expression. Substitution proves the
two inverse identities.

Each map \eqref{ep:eq-pair}, after the faithful flat base
change, is the explicit parity projection isomorphism
already computed. Its kernel and cokernel vanish after
that flat extension, so both vanish over \(k\).
This proves each pair isomorphism. Its inverse is the
unique map whose extensions are the displayed missing-bit
formulas; those maps agree on overlaps because they are
inverses of the same globally defined pair map.
The pair algebra \(A_i\otimes A_j\) is finite étale of
rank four over \(k\) and of rank two over \(A_i\).
These are consequently the ranks and étaleness of \(A\).
The rank-two comparison in
Theorem~\ref{qi:thm-optional-towers} now identifies any
supplied weak quadratic trace and norm with the ordinary
trace and determinant norm for these extensions.

\paragraph{The converse and its structure maps.}
Start with \(\varphi:D\to k\), and define \(A_\varphi\)
by the tensor quotient. It is a quotient of \(B\), so
the three images generate it. Each \(g_i\) fixes \(D\)
pointwise and hence induces \(\sigma_i\) on this quotient.
Their action squares and product-one relation descend
from their exact bit action on \(B\).
The explicit split calculation
\eqref{ep:eq-split-fibre}, followed by faithful flat
reflection of kernels and cokernels, proves every pair
isomorphism for this \(A_\varphi\) as well.
Thus it is finite étale of rank four over \(k\).
Its scalar map is injective: tensoring with a finite
locally free algebra of positive constant rank is
faithful, and the pair isomorphism identifies this scalar
map with that of \(A_i\otimes A_j\).
Each \(A_i\to A_\varphi\) is likewise injective, since
tensoring with the faithfully flat algebra \(A_j/k\)
is faithful.

For a flat extension, invariants under the finite group
\(\Gamma\) commute with base change. Indeed they are
the kernel of
\[
 M\longrightarrow\bigoplus_{\gamma\in\Gamma}M,\qquad
 m\longmapsto(\gamma m-m)_\gamma,
\]
and a flat tensor product preserves this kernel.
In the split four-point fiber, the invariant functions
are exactly the constant functions; evaluation at any
point is inverse to the scalar inclusion.
It follows by faithful flat reflection that
\(k\to A_\varphi^\Gamma\) is an isomorphism.
This verifies the required invariant condition with
its actual scalar map.

Give \(A_\varphi/A_i\) its ordinary trace \(T_i\) and
norm \(N_i\). Under \(A_\varphi\simeq A_i\otimes A_j\),
the involution \(\sigma_i\) fixes the \(A_i\)-factor
and conjugates the \(A_j\)-factor. Its trace and norm
therefore obey
\[
 T_i\alpha_j=\beta_i t_j,\qquad
 N_i\alpha_j=\beta_i n_j\qquad(i\ne j),
\]
with the maps into \(A_i\) understood through its scalar
map \(\beta_i:k\to A_i\). These identities follow either
by the two-by-two multiplication matrices of the
\(A_j\)-factor or by their equalities under the pair
isomorphism. They include all three quadratic interfaces.
The ordinary trace and norm towers proved in
Theorem~\ref{qi:thm-optional-towers} supply their common
trace and norm over \(k\).

\paragraph{Morphisms and arbitrary scalar extension.}
Let \(f:A_\varphi\to A_\psi\) respect the three input
maps. It satisfies \(f\mu_\varphi=\mu_\psi\), since that
identity holds on all pure tensors. For \(d\in D\) it gives
\[
 \alpha_\psi(\varphi(d))
 =f(\alpha_\varphi(\varphi(d)))
 =f(\mu_\varphi(d))
 =\mu_\psi(d)=\alpha_\psi(\psi(d)).
\]
The scalar map into \(A_\psi\) is injective, hence
\(\varphi=\psi\). For equal maps, the identity on \(B\)
induces the required homomorphism of the two identical
tensor quotients. The same identity supplies its inverse.
Generation proves uniqueness, because any homomorphism
respecting the three images agrees on every pure product.
This also shows that such morphisms respect all involutions
and the specified ordinary trace and norm maps.

Finally let \(S\) be any commutative \(k\)-algebra.
The already proved product comparison identifies
\(D_S\) with the iterated product of the three \(A_{i,S}\).
The tensor comparison and its inverse are
\[
 \begin{aligned}
 (B\otimes_{D,\varphi}k)\otimes_k S
   &\longrightarrow B_S\otimes_{D_S,\varphi_S}S,
 &(b\otimes\lambda)\otimes s&\longmapsto
                         (b\otimes1)\otimes\lambda s,\\
 B_S\otimes_{D_S,\varphi_S}S
   &\longrightarrow(B\otimes_{D,\varphi}k)\otimes_k S,
 &(b\otimes s)\otimes s'&\longmapsto
                         (b\otimes1)\otimes ss'.
 \end{aligned}
\]
The \(D\)-balancing relation on each side is exactly
the relation through \(\varphi\); the \(S\)-balancing
relation moves \(s\) to \(s'\). These observations prove
the maps are well defined, and substitution proves the
two inverse identities. The pair maps, involutions and
relative multiplication matrices tensor to the corresponding
maps over \(S\). Repeating the split four-point calculation
over \(S\) also proves its scalar invariant condition.
This establishes arbitrary scalar extension, including
nonflat extensions, without assuming that invariants of an
arbitrary module commute with such extensions.
\end{proof}

\paragraph{The geometric-fiber comparison.}
For a connected locally noetherian base, the geometric-fiber
equivalence in SGA~1, Exposé~V, \S7 sends a finite étale
cover to its finite continuous fundamental-group set
\citep[Exposé V, \S7, original pp.~140--141]{SGA1Galois1971C7}.
Applied to the maps just proved, it sends the three
\(\operatorname{Spec}A_i\) to two-element sets, their
tensor-product cover to the eight-element product, and
\(\operatorname{Spec}D\) to its two parity orbits.
The section \(\varphi\) selects a parity orbit, and each
pair projection and its missing-bit inverse are exactly
the corresponding maps of finite sets. Thus the abstract
fiber equivalence carries the displayed algebra maps to
these concrete mutually inverse maps. The explicit
faithfully flat splitting and quotient proof above proves
the same classification over an arbitrary commutative
base ring. The later nonétale proposal on cote~84 physical
page~121 is outside the stated classification.
\subsection{Source readings and corrections}
\subsubsection*{Grothendieck: four times an invariant and the common trace}
\label{ep:sf-invariant-four}
Cote~84 scan~119 computes \(6a=2a+T(a)\)
and hence \(4a=T(a)\), with scalar maps suppressed in
the handwritten notation. scan~118 invokes
the invertibility of two to obtain scalar invariants.
The common-trace setting comes from scan~114
\citep{GrothCote84}.
We restore the codomain through \(\alpha(T(a))\), prove \(T\alpha=4\), and give
\(T/4\) as the inverse of \(\alpha:k\to A^\Gamma\).
This inverse proves scalar faithfulness as a consequence
in the stated common-trace setting.

The source is pages~117--121, together with page~114.
The source computation on page~119 alternates the
letters \(a\) and \(x\); its mathematical map is specified
in Proposition~\ref{ep:prop-invariant-scalars}. The
characteristic-two example in that proof specifies weak
traces and norms on its rank-one inputs. It does not
assign them the ordinary rank-one trace and norm.

The invariant relation and the division-by-four
consequence are credited to Grothendieck. 
\subsubsection*{Grothendieck: the étale parity fiber and the scope of its converse}
\label{ep:sf-etale-parity}
The proposition beginning on cote~84 scan~119
assumes three quadratic étale inputs, an injective scalar
map, generation by the three images, and the inserted
condition \(A^\Gamma=k\cdot1\). Its converse begins on
scan~120; the direct proof occupies pages~120--121
\citep{GrothCote84}. The preceding pages
117--118 construct the triple-product image and the
section under scalar faithfulness. Theorem
\ref{ep:thm-etale-parity} retains all four hypotheses,
proves the section and fiber maps, and supplies the
specified inverse of every pair projection.

The source is pages~117--121. The last set-builder display on
page~119 reads \(\notin\) before the product
of its three sets. A direct enlarged view of the primary
glyph remains ambiguous; it is not asserted here to be
a definite original error. We define the set as the inverse image of the specified parity map and prove its pair maps and their missing-coordinate inverses.
Thus no uncertain glyph is used as a premise. The group glyph on page~117
and an ideal letter on page~121 are also uncertain; the group and the ideal are defined explicitly here.

The auxiliary lemma used on pages~120--121 has the two
defects recorded in the next source discussion. Its
corrected closed-subscheme form is proved before it is used in the classification. The subsequent proposal on
page~121 to extend the argument beyond the étale case
is not included in this theorem.

Grothendieck's source argument supplies the parity
description and its intended transitive-ideal method.
The framework comparison uses SGA~1, Exposé~V, the opening
axioms of \S4 and \S7, original pp.~140--141
\citep{SGA1Galois1971C7}. The latter passage treats a
connected locally noetherian base. We prove the correspondence of the parity and pair maps with that geometric-fiber functor; its arbitrary-ring
proof is supplied by the displayed splitting cover.
The whole proof of SGA~1, V.4.1 was not read.
Voight's Remark~3.17 is used only for the étale
invariant-product comparison
\citep{VoightQuadratic2016C3}.
\subsubsection*{Grothendieck: the ambient scalar target and the missing closedness}
\label{ep:sf-closed-lemma}
The lemma at the bottom of cote~84 scan~120
states that the subscheme is stable and that the scalar
map into \(\Gamma(X_J,\mathcal O_{X_J})\simeq k^J\)
is injective. It does not state closedness. On physical
page~121 the proof identifies the component ideals and
again writes the ambient target in its asserted kernel
formula \citep{GrothCote84}.

For nonempty \(J\), the ambient scalar map has coordinate
evaluation as a left inverse, regardless of the subscheme.
The singleton example
\(\operatorname{Spec}\mathbb Z/2\hookrightarrow
\operatorname{Spec}\mathbb Z/4\) satisfies this condition
and is proper. Changing the target to the subscheme's
own global functions still permits
\(\operatorname{Spec}\mathbb Z[1/2]\subset
\operatorname{Spec}\mathbb Z\), a proper open subscheme
with injective scalar map. The proof of
Lemma~\ref{ep:lem-transitive-closed} verifies both
examples and then computes the exact common-ideal
kernel for a stable \emph{closed} subscheme.
Closedness holds in its use for the classification,
because the generation hypothesis gives the
surjective tensor-algebra map defining that subscheme.

The intended ideal argument is credited to Grothendieck.
\section{A section whose inverse image has no relative quadratic structure}
\label{iqc:sec-inverse-construction}

After the étale construction, cote~84 asks for the same inverse-image
construction for three arbitrary quadratic covers
\citep[scans~121--122, folios~120--121]{GrothCote84}.
The following example answers that unrestricted request negatively.
The scalar map remains faithful, two of the three inputs are étale,
and the inverse-image algebra is itself a product of four fields.

\begin{proposition}[Failure of the unrestricted inverse construction]
\label{iqc:prop-no-relative-structure}
Over \(k=\mathbb Q\), put
\[
 A_1=k[x]/(x^2-1),\qquad A_2=k[y]/(y^2-1),\qquad
 A_3=k[z]/z^2.
\]
Their contracted triple quadratic product is
\(B_0=k[W]/W^2\), and its canonical map to
\(B=A_1\otimes_kA_2\otimes_kA_3\) sends \(W\) to \(4xyz\).
The section \(\varepsilon:B_0\to k\), \(W\mapsto0\), has
inverse-image algebra
\[
 A=B\otimes_{B_0,\varepsilon}k
   \simeq k[x,y]/(x^2-1,y^2-1),
 \tag{1}\label{iqc:eq-fibre}
\]
with \(z\mapsto0\). The map \(k\to A\) is injective and
the three input images generate \(A\). Nevertheless, the input
map \(\alpha_3:A_3\to A\) has kernel \((z)\), and \(A\)
admits no weak quadratic structure over \(A_3\).
In fact, neither an \(A_3\)-linear trace taking \(1\) to \(2\)
nor a homogeneous quadratic norm taking \(1\) to \(1\) exists.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{iqc:proof-no-relative-structure}
Use the convention \(u_i^2-t_i u_i+n_i=0\) of
Proposition~\ref{tqp:prop-triple-invariants}. Here
\((t_1,n_1)=(0,-1)=(t_2,n_2)\) and \((t_3,n_3)=(0,0)\).
The first binary product is \(k[w]/(w^2-4)\), with
\(w\mapsto2xy\); its product with \(A_3\) is
\(k[W]/W^2\), with \(W\mapsto2wz=4xyz\).
These are substitutions in the integral product formula, so they
also identify the asserted canonical maps, rather than only the
isomorphism classes of the algebras.

For any \(B_0\)-algebra \(B\), the maps
\[
 B\otimes_{B_0}B_0/(W)\longrightarrow B/(WB),\quad
 b\otimes\bar c\longmapsto[bc],
 \qquad [b]\longmapsto b\otimes1
\]
are well defined and inverse: the balancing relation is exactly
what identifies \(b\otimes\bar c\) with \(bc\otimes1\),
and \(W\) becomes zero on both sides. In the present \(B\),
\(4xy\) is a unit with inverse \(xy/4\). Thus
\((4xyz)=(z)\), with both containments witnessed by
\(4xyz=(4xy)z\) and \(z=(xy/4)(4xyz)\).
The map in (1) sends the classes of \(x,y,z\) to \(x,y,0\);
its inverse sends \(x,y\) to their tensor classes. Both composites
fix the displayed algebra generators.

The monic relations give the basis \(1,x,y,xy\) of \(A\).
Consequently the scalar map is injective, \(x,y\) generate,
and \(a+bz\mapsto a\) has kernel exactly \(kz=(z)\).
For completeness, evaluation at \((x,y)=(e,f)\),
\(e,f\in\{1,-1\}\), gives an isomorphism \(A\to k^4\).
Its inverse sends a tuple \((c_{e,f})\) to
\[
 \sum_{e,f\in\{1,-1\}}c_{e,f}\frac{(1+ex)(1+fy)}4.
\]
The four displayed factors are orthogonal idempotents summing
to one and evaluating to the four standard basis vectors.
The analogous two idempotents \((1\pm x)/2\) and
\((1\pm y)/2\) identify each of \(A_1,A_2\) with \(k^2\).
This verifies the claimed étale and product-of-fields properties.

Suppose a required relative trace \(T:A\to A_3\) existed.
Its \(A_3\)-linearity and \(T(1)=2\) would imply
\[
 0=T\bigl(\alpha_3(z)1\bigr)=zT(1)=2z,
\]
whereas \(1,z\) is a rational basis of \(A_3\), so \(2z\ne0\).
A required homogeneous quadratic norm \(N:A\to A_3\)
would independently give
\[
 1=N(1)=N\bigl(\alpha_3(1+z)1\bigr)
       =(1+z)^2N(1)=1+2z,
\]
which is the same contradiction. Each obstruction uses one of
the required axioms alone; adding the cross compatibilities
cannot remove it.
\end{proof}

The universal relative trace proposed on scan~122
would, after the base change \(B_0\xrightarrow{\varepsilon}k\),
yield the forbidden trace above: tensoring a linear map preserves
linearity and its value at one. Thus the counterexample also
precludes that universal family at its stated unrestricted scope.
It leaves the actual étale construction intact and supplies the
exact obstruction to extending it to the displayed nonétale input.
\section{Complementary splittings and the product of extensions}
\label{chi:sec-extension-functors}

Fix a commutative ring \(R\) and \(\chi\in R\). A
\emph{\(\chi\)-retraction} of a short exact row
\[
 0\longrightarrow L\xrightarrow{a}E\xrightarrow{q}M
 \longrightarrow0
 \tag{1}\label{chi:eq-row}
\]
is an \(R\)-linear map \(\pi:E\to L\) with
\(\pi a=\chi\operatorname{id}_L\). A
\emph{\(\chi\)-section} is a map \(\omega:M\to E\) with
\(q\omega=\chi\operatorname{id}_M\).
These definitions allow \(\chi=0\) and arbitrary torsion.
The question about their morphisms occurs on cote~84,
scan~124; the product and its endpoint changes are
discussed on scans~124, 126 and 128
\citep{GrothCote84}.

\begin{proposition}[Complementary splittings and their exact morphisms]
\label{chi:prop-complementary-splittings}
Every \(\chi\)-retraction has a unique complementary
\(\chi\)-section satisfying
\[
 a\pi+\omega q=\chi\operatorname{id}_E.
 \tag{2}\label{chi:eq-complement}
\]
Conversely every \(\chi\)-section has a unique complementary
\(\chi\)-retraction. These assignments are inverse and give
\(\pi\omega=0\).

For a full morphism of exact rows \((\alpha,\beta,\gamma)\),
so that \(\beta a=a'\alpha\) and \(q'\beta=\gamma q\),
the exact defect identity is
\[
 a'(\pi'\beta-\alpha\pi)
   =-(\omega'\gamma-\beta\omega)q.
 \tag{3}\label{chi:eq-morphism-defect}
\]
Consequently \(\pi'\beta=\alpha\pi\) is equivalent to
\(\beta\omega=\omega'\gamma\). Complementation is an
isomorphism between the categories defined using these two
compatibilities, with the same underlying row morphisms.
Both endpoint squares are needed for this assertion.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{chi:proof-complementary-splittings}
For a retraction \(\pi\), the map
\(d=\chi\operatorname{id}_E-a\pi\) vanishes on \(a(L)\).
Define \(\omega(m)=d(e)\) for any lift \(q(e)=m\).
Two lifts differ by \(a(l)\), which \(d\) kills; this proves
well-definedness and linearity. Surjectivity of \(q\) proves
uniqueness. Since \(qd=\chi q\), it also gives
\(q\omega=\chi\operatorname{id}_M\).
Conversely, from a section \(\omega\), the map
\(\chi\operatorname{id}_E-\omega q\) has image in
\(\ker q=\operatorname{im}a\). For each \(e\), let
\(\pi(e)\) be the unique \(l\) whose image under \(a\)
is that value. Injectivity of \(a\) proves linearity,
uniqueness and \(\pi a=\chi\operatorname{id}_L\).
The defining identity is the same in both constructions, so
performing them successively recovers the original map.
Furthermore
\[
 a\pi\omega=(\chi\operatorname{id}_E-\omega q)\omega
   =\chi\omega-\omega\chi=0;
\]
injectivity of \(a\) gives \(\pi\omega=0\).

Compose (2) for the second row with \(\beta\), and (2) for
the first row with \(\beta\) on the other side. The two
endpoint squares give
\[
 a'\pi'\beta+\omega'\gamma q
   =\chi\beta
   =a'\alpha\pi+\beta\omega q,
\]
which is (3). Surjectivity of \(q\) and injectivity of \(a'\)
give the two implications. The object assignments are inverse,
and the morphism assignment is literally the identity on the
triple \((\alpha,\beta,\gamma)\). It therefore preserves
identity maps and composition, and its inverse does the same.

Here are the exact failures when an endpoint square is dropped.
Let \(R\ne0\), \(\chi=1\), \(E=L\oplus M=R^2\),
with the standard inclusion, projection, first-coordinate
retraction and second-coordinate section. Take identical source
and target rows and \(\alpha=\gamma=1\).
For \(\beta=\operatorname{diag}(1,0)\), the left square and
retraction compatibility hold; \(q\beta=0\ne q\) and
\(\beta\omega=0\ne\omega\). For
\(\beta=\operatorname{diag}(0,1)\), the right square and
section compatibility hold; \(\beta a=0\ne a\) and
\(\pi\beta=0\ne\pi\). Nonzeroness is witnessed by the
images of \(1\) in the corresponding coordinate.
\end{proof}

\subsection{The quotient product and all endpoint changes}

The affine split-coordinate product, including its full
morphisms, is proved in Theorem~46.4 of the compilation. Theorem~46.5 gives
the intrinsic quotient product for extensions with quotient
\(R\) \citep[pp.~230--233]{Hua2026}. We give the maps for
arbitrary split quotient modules and their locally split sheaf
versions, together with the precise comparison to the
complementary-coordinate construction.

\begin{theorem}[Two product functors with their exact comparison maps]
\label{chi:thm-product-functors}
Take two rows (1) with \(\chi\)-retractions \(\pi_i\),
and suppose the underlying rows are split. Their modules may
be arbitrary. Put \(M=M_1\otimes_RM_2\) and
\(L=L_1\otimes_RL_2\). Define
\[
 P=\frac{(E_1\otimes_RE_2)\oplus L}{\langle
 (a_1l\otimes x,-l\otimes\pi_2x),\quad
 (x\otimes a_2l,-\pi_1x\otimes l)\rangle}.
 \tag{4}\label{chi:eq-quotient-product}
\]
The brackets mean the image submodule generated by these
bilinear relations. The maps
\[
 j(l)=[0,l],\qquad q_P[z,l]=(q_1\otimes q_2)z,
 \qquad \Pi[z,l]=(\pi_1\otimes\pi_2)z+\chi l
 \tag{5}\label{chi:eq-product-structure}
\]
give a split exact row \(0\to L\xrightarrow{j}P\to M\to0\)
with a \(\chi\)-retraction.
For every pair of full row morphisms preserving the
retractions, the product map is
\[
 [z,l]\longmapsto
 [ (\beta_1\otimes\beta_2)z,(\alpha_1\otimes\alpha_2)l].
 \tag{6}\label{chi:eq-product-morphism}
\]
This is a bifunctor, including arbitrary endpoint changes.

Choose ordinary splittings \(s_i:M_i\to E_i\) and the
complementary ordinary retractions \(p_i\). In coordinates
\(x_i=s_i\eta_i+a_i\zeta_i\), put \(b_i=\pi_i s_i\)
and \(B=b_1\otimes b_2\). The product is identified with
\(M\oplus L\), with \(\Pi(\eta,\zeta)=\chi\zeta+B\eta\),
by the following inverse maps:
\begin{align*}
 [x_1\otimes x_2,r]&\longmapsto
 \bigl(\eta_1\otimes\eta_2,
 r+\chi\zeta_1\otimes\zeta_2
  +\zeta_1\otimes b_2\eta_2+b_1\eta_1\otimes\zeta_2\bigr),\\
 (\eta,r)&\longmapsto[(s_1\otimes s_2)\eta,r].
 \tag{7}\label{chi:eq-split-inverses}
\end{align*}
Write a row morphism in these coordinates as
\[
 \beta_i(\eta,\zeta)
   =(\gamma_i\eta,\alpha_i\zeta+v_i\eta),
 \qquad b_i'\gamma_i+\chi v_i=\alpha_i b_i.
 \tag{8}\label{chi:eq-input-coordinate-morphism}
\]
Set \(G=\gamma_1\otimes\gamma_2\),
\(A=\alpha_1\otimes\alpha_2\). Formula (6) becomes
\[
 (\eta,\zeta)\longmapsto(G\eta,A\zeta+V\eta),
 \qquad
 V=\chi v_1\otimes v_2
    +v_1\otimes(b_2'\gamma_2)+(b_1'\gamma_1)\otimes v_2,
 \tag{9}\label{chi:eq-output-coordinate-morphism}
\]
and \(\chi V+B'G=AB\).

The complementary-coordinate product has the intrinsic
presentation
\[
 P^{\vee}=(P\oplus L)/\{(j(l),l):l\in L\},\qquad
 \Pi^{\vee}[p,l]=-\Pi(p)+\chi l.
 \tag{10}\label{chi:eq-complementary-product}
\]
Its inclusion and projection are \(l\mapsto[0,l]\) and
\([p,l]\mapsto q_P(p)\). It has coordinates
\(M\oplus L\), retraction \(\chi\zeta-B\eta\), and
product morphisms \((G\eta,A\zeta-V\eta)\).
There is always an isomorphism of rows
\[
 n:P\longrightarrow P^{\vee},\quad p\longmapsto[p,0],
 \qquad n^{-1}[p,l]=p-j(l),
 \tag{11}\label{chi:eq-endpoint-sign-isomorphism}
\]
whose endpoint maps are \(-\operatorname{id}_L\) and
\(\operatorname{id}_M\). It satisfies
\(\Pi^{\vee}n=-\Pi\).

All these constructions and maps commute with arbitrary
base change. They also define the corresponding functors for
locally split short exact sequences of module sheaves.
\end{theorem}

\begin{proof}\leavevmode\phantomsection
\label{chi:proof-product-functors}
Each relation in (4) maps to zero under \(q_P\).
Under \(\Pi\), the first relation maps to
\(\chi l\otimes\pi_2x-\chi(l\otimes\pi_2x)=0\),
and the second gives the same cancellation. Thus (5) descends,
and \(\Pi j=\chi\operatorname{id}_L\).
More explicitly, a linear map \(P\to N\) is equivalent to a
pair \((f:E_1\otimes E_2\to N,g:L\to N)\) satisfying
\[
 f(a_1l\otimes x)=g(l\otimes\pi_2x),\qquad
 f(x\otimes a_2l)=g(\pi_1x\otimes l).
\]
The inverse sends such a pair to \([z,l]\mapsto f(z)+g(l)\).
The restrictions to the two summands recover \(f,g\), and
their classes generate \(P\); these are inverse universal
pushout maps.

On the tensor summand take \(r=0\) in (7).
Both coordinates are then bilinear in \(x_1,x_2\), so they
define a linear map on \(E_1\otimes_R E_2\). Add the map
\(r\mapsto(0,r)\) on the separate summand \(L\).
For \(a_1l\otimes x_2\) the second coordinate of the
tensor map is \(l\otimes(\chi\zeta_2+b_2\eta_2)
=l\otimes\pi_2x_2\), canceled by the added summand.
The other relation has second coordinate
\((\chi\zeta_1+b_1\eta_1)\otimes l\), canceled in the
same way. The stated inverse is linear on the tensor product.
Its composite with (7) is the identity on \(M\oplus L\).
For the other composite, expand
\[
 (s_1\eta_1+a_1\zeta_1)\otimes
 (s_2\eta_2+a_2\zeta_2).
\]
The two mixed terms become respectively
\(j(\zeta_1\otimes b_2\eta_2)\) and
\(j(b_1\eta_1\otimes\zeta_2)\), and the last term is
\(j(\chi\zeta_1\otimes\zeta_2)\), by (4).
This is exactly the second coordinate in (7). The maps are
therefore inverse on every generator. In these coordinates
\(j\) is the second inclusion and \(q_P\) the first
projection. This proves split exactness without a flatness
assumption on any module. Applying (5) to the inverse map
in (7) gives \(\Pi(\eta,\zeta)=B\eta+\chi\zeta\).

The first defining relation is carried by (6) to
\[
 (a_1'\alpha_1l\otimes\beta_2x,
   -\alpha_1l\otimes\alpha_2\pi_2x),
\]
which is a relation in the target because
\(\alpha_2\pi_2=\pi_2'\beta_2\). The other relation
works identically. Hence (6) is well defined and preserves
the endpoint maps and retraction. Identity and composite
maps agree on the two summands of the quotient, proving the
bifunctor identities directly. For isomorphisms its inverse
is (6) applied to \(\beta_i^{-1},\alpha_i^{-1}\), so both
inverse composites are also explicit.

The endpoint squares force the block form in (8): the
first coordinate on the quotient is \(\gamma_i\), the
second on the included submodule is \(\alpha_i\), and
the remaining second coordinate is a unique map \(v_i\).
Substitution into retraction compatibility gives precisely
the equation displayed there. Apply (7) to
\(\beta_1s_1\eta_1\otimes\beta_2s_2\eta_2\);
its second coordinate is the three-term expression \(V\)
in (9). On the included \(L\), the map is \(A\).
This proves (9). Expanding
\[
 AB=(b_1'\gamma_1+\chi v_1)
          \otimes(b_2'\gamma_2+\chi v_2)
\]
gives \(AB=B'G+\chi V\).

There is an exact coordinate composition rule, as well.
For two successive pairs of morphisms, use hats for the
second pair. Their input off-diagonal entries are
\(\widehat\alpha_i v_i+\widehat v_i\gamma_i\),
and their product off-diagonal entry is
\[
 V_{\mathrm{comp}}=\widehat A V+\widehat V G.
 \tag{12}\label{chi:eq-product-composition}
\]
To check the formula without canceling \(\chi\), set
\(a_i=\widehat\alpha_i v_i\),
\(c_i=\widehat v_i\gamma_i\), and
\(e_i=b_i''\widehat\gamma_i\gamma_i\).
The input relation gives
\(\widehat\alpha_i(b_i'\gamma_i)=e_i+\chi c_i\).
Thus \(\widehat A V\) is
\(\chi a_1\otimes a_2+a_1\otimes(e_2+\chi c_2)
 +(e_1+\chi c_1)\otimes a_2\), and
\(\widehat V G=\chi c_1\otimes c_2+c_1\otimes e_2
+e_1\otimes c_2\). Their sum is
\[
 \chi(a_1+c_1)\otimes(a_2+c_2)
 +(a_1+c_1)\otimes e_2+e_1\otimes(a_2+c_2),
\]
which is (9) for the composite. Identity morphisms have
\(v_i=0\) and hence \(V=0\).

For the complementary construction, its defining relation
is killed by \(-\Pi(p)+\chi l\), since \(\Pi j=\chi\).
The inverse in (11) kills \((j(l),l)\), and
\[
 n^{-1}n(p)=p,\qquad
 n n^{-1}[p,l]=[p-j(l),0]=[p,l].
\]
It maps the included \(l\) to \(-j(l)\), so the
endpoint signs in (11) follow. Give a class \([p,l]\),
where \(p\) has coordinates \((\eta,\zeta)\), the
coordinates \((\eta,l-\zeta)\). This is an isomorphism:
its inverse sends \((\eta,z)\) to
\([p_0,z]\), where \(p_0\) has coordinates \((\eta,0)\).
The relation permits exactly the replacement
\([p,l]=[p_0,l-\zeta]\). In these coordinates the
retraction is \(\chi z-B\eta\). Sending
\([p,l]\) to \([F(p),A(l)]\) preserves the relation,
and has second coordinate \(A(l-\zeta)-V\eta\).
Thus it gives the claimed second bifunctor; (12) proves
its composition rule with the opposite off-diagonal sign.
The maps \(n\) are natural because both composites send
\(p\) to \([F(p),0]\).

For the gluing statements, change the ordinary input
retraction to \(p_i'=p_i-u_iq_i\). The inverse coordinate
map is \(T_{u_i}\), where
\(T_u(\eta,\zeta)=(\eta,\zeta+u\eta)\);
the forward coordinate map is \(T_{-u_i}\).
One has \(b_i'=b_i+\chi u_i\) and
\[
 U=b_1\otimes u_2+u_1\otimes b_2+\chi u_1\otimes u_2,
 \qquad B'=B+\chi U.
 \tag{13}\label{chi:eq-product-transition}
\]
Substituting \(v_i=-u_i\) in (9) gives \(V=-U\).
The two product transitions are therefore \(T_{-U}\)
and \(T_U\), respectively; their inverse maps have
the opposite signs. For a further change \(u_i'\),
bilinear expansion gives the exact cocycle
\[
 U(b,u)+U(b+\chi u,u')=U(b,u+u').
\]
Indeed both sides consist of
\(b_1\otimes(u_2+u_2')+(u_1+u_1')\otimes b_2\)
plus \(\chi(u_1+u_1')\otimes(u_2+u_2')\).
Since \(T_vT_u=T_{u+v}\), the transitions glue both
products, their endpoint maps, retractions and morphisms.
This supplies the locally split sheaf construction.

Finally, tensoring (4) with any \(R\)-algebra \(S\)
identifies it with the same presented quotient over \(S\).
The comparison sends \([z,l]\otimes s\) to
\([z\otimes s,l\otimes s]\); on pure tensors its inverse
multiplies the scalar coefficients and takes their original
class tensored with that product. Tensor balancing and the
two displayed families of relations make both maps well
defined, and their composites fix all generators.
The same argument applies to (10). Split exactness survives
this tensoring by (7), and every structural formula is a sum
of tensor products of the given linear maps. Thus all the
comparison maps respect the functors, coordinates and
retractions after arbitrary base change. The local versions
agree on overlaps by (13), proving the sheaf assertion.
\end{proof}

The endpoint signs in (11) specify the unconditional
comparison. A comparison inducing identities on both ends
requires its own explicit map; the subsequent discussion
of the manuscript's translation formula retains that
fixed-endpoint requirement.
\subsection{Source readings and corrections}
\subsubsection*{The proposed inverse construction without étaleness}
\label{iqc:sf-inverse-construction}
Cote~84, scan~121 (folio~120), explicitly asks for
a biquadratic structure on the inverse image of a section of
the contracted triple product, without requiring the three
quadratic covers to be étale. Scan~122 (folio~121)
sets up the universal base and the maps to each base-changed
input. It observes the failure of finite local freeness and
flatness and marks the requested relative norm with a
question mark.

Proposition~\ref{iqc:prop-no-relative-structure} gives a
negative answer to that unrestricted request. Its three
quadratic inputs and scalar section satisfy the stated
construction, and the resulting algebra even has faithful
scalars and generated input images. The third input map
kills a nonzero element whose double is nonzero. Relative
trace linearity with trace of one equal to two, and
independently norm homogeneity with norm of one equal to
one, each gives a contradiction. The proof identifies the
tensor fiber with its exact quotient and supplies both
inverse algebra maps. It also explains why a universal
relative trace would specialize to the forbidden trace.
The counterexample, full verification and original-image
comparison here are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\subsubsection*{The question mark between the two morphism equations}
\label{chi:sf-complementary-splittings}
Scan~124 (folio~123) displays a morphism between
two short exact rows, including both endpoint maps, and
places a question over the equivalence of retraction and section compatibility. The row maps alone
do not say how the two splittings are related. We use
\(a\pi+\omega q=\chi\,\mathrm{id}\) in each row, as on
scan~170 \citep[B01--B02]{IVP84135}
\citep[first part, \S11]{IVP84168}.
Theorem~46.4(1) of the compilation proves the split-coordinate version
with the endpoint maps retained \citep[pp.~230--231]{Hua2026}.

Proposition~\ref{chi:prop-complementary-splittings} proves
the assertion for arbitrary short exact rows by giving the
unique lift and factor maps in both directions. Its
displayed defect identity identifies precisely where
surjectivity and injectivity are used. The induced
isomorphism of categories keeps each underlying row
morphism, and the two split examples exhibit the exact
failure after removing either endpoint square.
The full proof and these explicit endpoint examples here
are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\subsubsection*{Functorial products and the signs of their endpoints}
\label{chi:sf-product-functors}
Scan~124 begins the quotient-product map on
morphisms. Scan~126 (folio~125) asserts
functoriality first for isomorphisms and then for
homomorphisms, with changes at both ends. Physical
scan~128 (folio~127) compares the complementary
coordinates and explicitly introduces a scalar
\(\gamma\) with \(\gamma\chi=2\) for its proposed
fixed-endpoint translation. That translation and the
unconditional functoriality assertions retain their
separate stated data.

Theorem~46.4 of the compilation proves the affine split-coordinate
product for arbitrary endpoint modules and full
morphisms. Theorem~46.5 proves the intrinsic affine
quotient product for extensions with quotient \(R\),
and identifies it with that coordinate product
\citep[pp.~230--233]{Hua2026}.

Theorem~\ref{chi:thm-product-functors} gives the quotient
and its two inverse coordinate maps for arbitrary split
endpoint modules. It proves all endpoint-changing
morphisms, their exact composition formula, the
splitting cocycle, arbitrary base changes, and locally
split sheaf gluing. The complementary-coordinate
construction is realized by a negative pushout. The
always-existing isomorphism to it has endpoint maps
\((-1,1)\), with its inverse written explicitly.
Thus this comparison does not identify the two fixed-endpoint objects: its endpoints are part of the mathematical statement. The subsequent
fixed-endpoint translation has its own displayed map.
These proofs, inverse formulas and original-image
comparisons here are by GPT-6 Astra (OpenAI), ChatGPT
Pro mode.
\section{Complementary split extensions and their endpoint maps}
\label{scc:sec-complementary-comparisons}

Cote~84 compares the two products of
\(\chi\)-split extensions by the translation
\(v=-\gamma b\), where \(\gamma\chi=2\).
The following statements give the comparison, its
inverse, its naturality, and the precise ambiguity in
choosing it
\citep[scans~126 and~128, folios~125 and~127]{GrothCote84}.
For the two product functors see
Theorem~\ref{chi:thm-product-functors}.

\paragraph{Which way does the translation go?}
\label{scc:par-direction}
Start with the product \(P\) of
\eqref{chi:eq-product-structure} and write \(B=b_1\otimes b_2\).
Its retraction is \(\chi\ell+Bm\). The complementary
product has retraction \(\chi\ell-Bm\). The table gives
the same two objects in the notation used below, where
\(b\) denotes the coefficient of the \emph{section}.
\[
\begin{array}{c|c|c|c}
 &\text{retraction}&\text{section}&\text{row below}\\ \hline
 P&\chi\ell+Bm&(\chi m,-Bm)&E_{-B}\\
 P^\vee&\chi\ell-Bm&(\chi m,Bm)&E_B
\end{array}
\]
Suppose \(\gamma\chi=2\). From \(P\) to \(P^\vee\) one
\emph{adds} \(\gamma Bm\), since
\(\chi(\ell+\gamma Bm)-Bm=\chi\ell+Bm\).
Starting instead at the section with coefficient \(B\),
one \emph{subtracts} \(\gamma Bm\). These are inverse
arrows. This identifies the translation on scan~126 with
the inverse of the map in \eqref{cbc:eq-full-comparison}
under \eqref{cbc:eq-pullback-coordinates}. Compare the
retraction convention used by Claude Opus~5.5 on folios~123--131
and the formulas for \texttt{piOf}, \texttt{push\_pull} and
\texttt{push\_pull\_square} in
\citep[lines 880--953 and 1081--1126]{IVHuaLean160}.

Fix a commutative ring \(k\), an element \(\chi\in k\),
and \(k\)-modules \(M,L\). For \(b\in H=\operatorname{Hom}_k(M,L)\)
put \(E_b=M\oplus L\), with exact sequence
\[
 0\longrightarrow L\xrightarrow{j}E_b\xrightarrow{p}M
       \longrightarrow0,\qquad
 j(\ell)=(0,\ell),\quad p(m,\ell)=m.
\]
Its two complementary \(\chi\)-splitting maps are
\[
 s_b(m)=(\chi m,bm),\qquad
 r_b(m,\ell)=\chi\ell-bm.
\]
Direct substitution gives
\[
 ps_b=\chi\operatorname{id}_M,\qquad
 r_bj=\chi\operatorname{id}_L,\qquad
 jr_b+s_bp=\chi\operatorname{id}_{E_b}.
\tag{1}
\]
We keep the injection and quotient maps fixed when
calling an extension map \emph{strict}.

\begin{theorem}[The natural strict comparison and its exact existence scope]
\label{scc:thm-strict-comparison}
For objects \((M,L,b)\) and \((M',L',b')\), a morphism
with endpoint maps \(f:M\to M'\), \(g:L\to L'\) has
the form
\[
 F_{f,g,w}(m,\ell)=(fm,g\ell+wm),
 \qquad w:M\to L'.
\]
It respects the two \(\chi\)-splitting maps exactly when
\[
 b'f=gb+\chi w.
\tag{2}
\]
These triples form a category with composition
\[
 (f',g',w')\circ(f,g,w)
       =(f'f,g'g,g'w+w'f).
\]
Its isomorphisms are exactly the triples with \(f,g\)
invertible, and their inverse triples are
\[
 (f^{-1},g^{-1},-g^{-1}wf^{-1}).
\]
Here an isomorphism means an inverse in this category
of the full extension data, including its endpoint maps.

The assignments
\[
 (M,L,b)\longmapsto(M,L,-b),\qquad
 (f,g,w)\longmapsto(f,g,-w)
\]
define an involutive functor \(\mathcal C\).
For every chosen scalar \(\gamma\) satisfying
\(\gamma\chi=2\), the maps
\[
 \Phi_b=T_{-\gamma b}:E_b\longrightarrow E_{-b},
 \qquad T_v(m,\ell)=(m,\ell+vm),
\]
form a natural strict isomorphism
\(\operatorname{id}\to\mathcal C\), with inverse
\(T_{\gamma b}=\Phi_{-b}\).
The condition on the scalar is exactly \(2\in\chi k\).
In particular \(\chi=2,\gamma=1\) works over every base ring.

For a fixed \(b\), all strict comparisons \(E_b\to E_{-b}\)
are exactly
\[
 \{\,T_v:\ v\in H,\ \chi v=-2b\,\}.
\tag{3}
\]
They exist exactly when \(2b\in\chi H\). This fixed-object
condition can hold without \(2\in\chi k\).
The maps and their inverses commute with arbitrary scalar
extension. They also glue for split-cover transitions
\[
 b_j=b_i+\chi U_{ij},\qquad U_{ik}=U_{ij}+U_{jk},
\]
using \(T_{U_{ij}}\) on one product and \(T_{-U_{ij}}\)
on the complementary product, whenever \(\gamma\) is
a given global scalar satisfying \(\gamma\chi=2\).
\end{theorem}

\begin{proof}\leavevmode\phantomsection
\label{scc:proof-strict-comparison}
\paragraph{Every component of the extension morphism.}
The endpoint equations are
\(Fj=j'g\) and \(p'F=fp\). The second forces the first
coordinate of \(F(m,\ell)\) to be \(fm\); the first
forces the second coordinate of \(F(0,\ell)\) to be
\(g\ell\). By additivity the remaining coordinate is
the unique map \(w(m)\) obtained from \(F(m,0)\).
This proves the asserted form and uniqueness of \(w\).
Now
\[
\begin{aligned}
 F_{f,g,w}s_b(m)&=(\chi fm,gbm+\chi wm),\\
 s_{b'}f(m)&=(\chi fm,b'fm).
\end{aligned}
\]
Equality is precisely~(2). The other square has
\[
\begin{aligned}
 r_{b'}F_{f,g,w}(m,\ell)
   &=\chi g\ell+\chi wm-b'fm,\\
 g r_b(m,\ell)&=\chi g\ell-gbm,
\end{aligned}
\]
and gives the same condition. Thus both structures
are respected exactly as claimed.

Composition of the actual block maps gives the displayed
composition formula. Equation~(2) is preserved because
\[
 b''f'f=g'b'f+\chi w'f
       =g'gb+\chi(g'w+w'f).
\]
The identities are \((\operatorname{id}_M,\operatorname{id}_L,0)\).
If a triple has an inverse triple, its two endpoint
components must have two-sided inverses by the composition
formula. Conversely, for invertible \(f,g\), rewrite~(2) as
\[
 bf^{-1}=g^{-1}b'-\chi g^{-1}wf^{-1}.
\]
This proves that the stated inverse triple is a morphism.
The two off-diagonal entries in its composites are
\[
 g^{-1}w-g^{-1}wf^{-1}f=0,\qquad
 -gg^{-1}wf^{-1}+wf^{-1}=0;
\]
the diagonal composites are identities. This proves
both inverse maps in the category as specified.

Replacing \(b,b',w\) by their negatives preserves~(2).
The composition formula is also preserved, since
\(g'(-w)+(-w')f=-(g'w+w'f)\).
Applying the replacement twice is the identity on
every object and morphism. This proves the functor claim.

\paragraph{The scalar comparison and naturality.}
A strict morphism has \(f=\operatorname{id}_M\),
\(g=\operatorname{id}_L\). The preceding classification
therefore says it is uniquely \(T_v\), and its
condition from \(E_b\) to \(E_{-b}\) is
\(-b=b+\chi v\). This is exactly~(3).
For \(\gamma\chi=2\), the choice \(v=-\gamma b\)
satisfies that equation. The identities
\[
 T_vT_u=T_{v+u},\qquad T_0=\operatorname{id},\qquad
 T_v^{-1}=T_{-v}
\tag{4}
\]
follow by evaluating at \((m,\ell)\). They give
the inverse \(T_{\gamma b}\).

For a general morphism satisfying~(2), the lower
coordinates of the two proposed naturality composites are
\[
\begin{aligned}
 \Phi_{b'}F_{f,g,w}(m,\ell)
   &: g\ell+wm-\gamma b'fm,\\
 F_{f,g,-w}\Phi_b(m,\ell)
   &: g\ell-\gamma gbm-wm.
\end{aligned}
\]
Their first coordinates are both \(fm\). Equation~(2)
and \(\gamma\chi=2\) turn the first lower coordinate into
\[
 g\ell+wm-\gamma gbm-2wm
       =g\ell-\gamma gbm-wm.
\]
This proves naturality for arbitrary endpoint maps,
including noninvertible ones. On the object with
parameter \(-b\), the same construction is
\(\Phi_{-b}=T_{\gamma b}\), so it is precisely the
inverse already computed.

\paragraph{Existence without division by \(\chi\).}
The equation \(\gamma\chi=2\) is equivalent by the
definition of the principal ideal to \(2\in\chi k\).
For \(\chi=2\), the scalar \(1\) satisfies it.
Over \(k=\mathbb Z\), this gives a valid comparison
although \(2\) has no multiplicative inverse:
every integer multiple of \(2\) is even and is not \(1\).
For the fixed object, equation~(3) is soluble exactly
when \(-2b\), equivalently \(2b\), belongs to \(\chi H\).
For instance let \(k=\mathbb Z\), \(\chi=3\),
\(M=L=\mathbb Z\), and \(b(m)=3m\).
The map \(v(m)=-2m\) satisfies \(\chi v=-2b\).
But \(2\notin3\mathbb Z\), as reduction modulo three
shows. Thus the scalar ansatz supplies all objects
simultaneously under its stated scalar condition,
while~(3) is the exact criterion for a specified object.

\paragraph{Base change and gluing.}
For a commutative \(k\)-algebra \(R\), the actual
direct-sum comparison is
\[
\begin{aligned}
 (M\oplus L)\otimes_kR&\longrightarrow
             (M\otimes_kR)\oplus(L\otimes_kR),\\
 (m,\ell)\otimes r&\longmapsto(m\otimes r,\ell\otimes r).
\end{aligned}
\]
Its inverse sends a pair of finite sums to
\(\sum(m_j,0)\otimes r_j+\sum(0,\ell_a)\otimes s_a\).
The tensor relations show that the inverse is
well defined; the two composites fix every pure
tensor and every coordinate inclusion, hence are identities.
Through these maps \(b\), \(v\), and \(F\) become
their tensor extensions; all displayed formulas are
preserved term by term. The scalar \(\gamma\) goes
to its image in \(R\), where its defining equation
still holds. This describes the actual transported
maps; it makes no identification of a tensor-extended
Hom module with every Hom module over \(R\).

For the stated cover transitions, equation~(4)
and the cocycle for \(U_{ij}\) give the two
glued extensions. On an overlap, the naturality
identity specializes to
\[
 T_{-\gamma b_j}T_{U_{ij}}
       =T_{-U_{ij}}T_{-\gamma b_i},
\]
since
\[
 U_{ij}-\gamma b_j
 =U_{ij}-\gamma b_i-\gamma\chi U_{ij}
 =-U_{ij}-\gamma b_i.
\]
Thus the local maps glue; their already computed
inverses glue by the inverse commuting squares.
The same proof applies to sheaves of modules on a
scheme with the stated global scalars. Tensoring
the local formulas proves the asserted transported
base-change compatibility.

Finally, the product convention uses
\(\pi^\vee(m,\ell)=\chi\ell-Bm\) and
\(\pi^\wedge(m,\ell)=\chi\ell+Bm\), with
\(B=b_1\otimes b_2\). These are literally \(r_B\)
and \(r_{-B}\) above. Its general morphisms have
off-diagonal entries \(-V\) and \(V\), and satisfy
\(B'G=AB-\chi V\). Substituting
\((f,g,w,b,b')=(G,A,-V,B,B')\) into the proved
naturality square gives exactly the comparison
between the two product functors, with both
endpoint maps the identity.
\end{proof}

\begin{proposition}[Translation inverses and every endpoint sign]
\label{scc:prop-endpoint-signs}
On \(M\oplus L\), the inverse of \(T_U\) is \(T_{-U}\).
The map
\[
 -T_{-U}(m,\ell)=(-m,-\ell+Um)
\]
has endpoint maps \(-\operatorname{id}_M\) and
\(-\operatorname{id}_L\). Its composites with \(T_U\)
in either order are \(-\operatorname{id}_{M\oplus L}\).
It equals \(T_U^{-1}\) exactly when
\(2M=0\) and \(2L=0\).

For \(b'=b+\chi U\), let \(E_b^-\) denote
the same middle module as \(E_b\), with
\[
 j_b^-=-j_b,\quad p_b^-=-p_b,\quad
 s_b^-=-s_b,\quad r_b^-=-r_b.
\]
Then \(-T_{-U}:E_{b'}\to E_b^-\) is a strict
\(\chi\)-split map between these specified
endpoint identifications, with inverse
\(-T_U:E_b^-\to E_{b'}\).

There is also an unconditional comparison of the
complementary \(\chi\)-structures:
\[
 J:E_b\longrightarrow E_{-b},\qquad
 J(m,\ell)=(m,-\ell).
\]
Its endpoint maps are
\((\operatorname{id}_M,-\operatorname{id}_L)\),
its inverse is itself, and
\(JT_UJ=T_{-U}\).
It is a strict comparison exactly when \(2L=0\).
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{scc:proof-endpoint-signs}
The inverse assertion follows from~(4).
For \(F=-T_{-U}\),
\[
 Fj(\ell)=(0,-\ell)=j(-\ell),\qquad
 pF(m,\ell)=-m.
\]
Thus the stated two endpoint maps are exact.
Direct evaluation gives
\[
\begin{aligned}
 FT_U(m,\ell)&=(-m,-\ell-Um+Um)=(-m,-\ell),\\
 T_UF(m,\ell)&=(-m,-\ell+Um+U(-m))=(-m,-\ell).
\end{aligned}
\]
Because \(T_{-U}\) is surjective, the equality
\(-T_{-U}=T_{-U}\) holds exactly when
\(-\operatorname{id}_E=\operatorname{id}_E\).
Evaluating this at \((m,0)\) and \((0,\ell)\)
shows that it is equivalent to \(2M=2L=0\);
these two conditions also make the equality hold.
Over \(k=\mathbb Z\), \(M=L=\mathbb Z\),
already \(U=0\) gives \(T_U^{-1}=\operatorname{id}\)
and \(-T_{-U}=-\operatorname{id}\), distinguished
by their values on \((1,0)\).

For the reversed endpoint identifications,
the sequence with \(j_b^-,p_b^-\) is exact,
since its image and kernel are the same as
for \(j_b,p_b\). Negating both factors in
each composition in~(1) proves the same
\(\chi\)-splitting identities for \(s_b^-,r_b^-\).
The map \(K_b=-\operatorname{id}_{E_b}:E_b\to E_b^-\)
satisfies
\[
 K_bj_b=j_b^-,\quad p_b^-K_b=p_b,\quad
 K_bs_b=s_b^-,\quad r_b^-K_b=r_b.
\]
Its inverse is the same negative map with
source and target reversed. Since
\(T_{-U}:E_{b'}\to E_b\) is already a strict
\(\chi\)-split isomorphism, their composite
\(K_bT_{-U}=-T_{-U}\) has the claimed strict
interpretation. Its inverse is
\(T_UK_b^{-1}=-T_U\). Both composites are
identities by the two stated inverse pairs.

For \(J\), the endpoint equations are
\(Jj=j(-\operatorname{id}_L)\) and \(pJ=p\).
Its two \(\chi\)-splitting squares are
\[
 Js_b=s_{-b},\qquad r_{-b}J=-r_b.
\]
They follow by evaluating both sides at \(m\)
and at \((m,\ell)\), respectively. Thus \(J\)
is the morphism with \(f=\operatorname{id}\),
\(g=-\operatorname{id}\), \(w=0\) in~(2).
It squares to the identity, and
\[
 JT_UJ(m,\ell)
   =J(m,-\ell+Um)=(m,\ell-Um)=T_{-U}(m,\ell).
\]
Its quotient endpoint is already the identity;
its kernel endpoint is the identity exactly
when \(2L=0\), proving the last claim.
For a scalar solution \(\gamma\chi=2\), the
relationship with the strict comparison is
itself explicit:
\[
 Q_b(m,\ell)=(m,-\ell+\gamma bm),\qquad
 \Phi_b=JQ_b,\qquad Q_b^2=\operatorname{id}.
\]
The morphism equation for \(Q_b:E_b\to E_b\)
is \(b=-b+\chi\gamma b\), so its endpoint maps
are \((\operatorname{id}_M,-\operatorname{id}_L)\).
The displayed equations follow by substitution
and specify both maps in this factorization.
All these are equalities of the actual maps,
so they commute with the tensor comparisons
of the preceding proof.
\end{proof}

\begin{proposition}[The comparison torsor and the ambiguity of the scalar ansatz]
\label{scc:prop-comparison-torsor}
Put \(H[\chi]=\{u\in H:\chi u=0\}\).
For a fixed \(b\) for which a strict comparison exists,
its set of translations is a torsor under \(H[\chi]\).
After choosing \(v_0\) with \(\chi v_0=-2b\), the
mutually inverse parameter maps are
\[
 H[\chi]\longrightarrow\{v:\chi v=-2b\},\quad
 u\longmapsto v_0+u,\qquad
 v\longmapsto v-v_0.
\]
In particular there is exactly one strict comparison
precisely when \(H[\chi]=0\).

Suppose a scalar solution \(\gamma_0\chi=2\) has been
chosen. All scalar solutions are
\(\gamma_0+\operatorname{Ann}_k(\chi)\).
The associated strict comparisons are exactly the
translations in the coset
\[
 -\gamma_0b+
 \{\,-\delta b:\delta\in\operatorname{Ann}_k(\chi)\,\}
 \ \subseteq\ \{v:\chi v=-2b\}.
\]
Two scalar solutions give the same comparison exactly
when \((\gamma-\gamma')b=0\). The scalar ansatz gives
one comparison precisely when
\(\operatorname{Ann}_k(\chi)b=0\).
The scalar solution itself is unique precisely when
\(\operatorname{Ann}_k(\chi)=0\), and the ansatz
exhausts all strict comparisons precisely when
\(\operatorname{Ann}_k(\chi)b=H[\chi]\).
Its distinct comparisons are in bijection with
\[
 \operatorname{Ann}_k(\chi)/
 \{\delta:\delta\chi=0,\ \delta b=0\},
\]
through the explicit maps in the proof.
Over \(\mathbb Z/4\), \(\chi=2\), \(M=L=k\),
and \(b=\operatorname{id}\), the solutions
\(\gamma=1,3\) give two distinct strict comparisons.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{scc:proof-comparison-torsor}
If \(\chi v=\chi v_0=-2b\), their difference
belongs to \(H[\chi]\). Conversely, adding any
element of \(H[\chi]\) to \(v_0\) preserves the
equation. The displayed assignments are inverse
by subtraction and addition. The correspondence
\(v\mapsto T_v\) is injective, since evaluation
at \((m,0)\) recovers \(v(m)\). This proves the
torsor and the uniqueness criterion, with no
unmentioned scalar identification.

The equation for another scalar \(\gamma\) is
\((\gamma-\gamma_0)\chi=0\). Thus the maps
\(\delta\mapsto\gamma_0+\delta\) and
\(\gamma\mapsto\gamma-\gamma_0\) give the
asserted inverse parameterization of scalar
solutions. The associated translation is
\(-\gamma b=-\gamma_0b-\delta b\).
Moreover
\[
 T_{-\gamma b}T_{-\gamma'b}^{-1}
       =T_{-(\gamma-\gamma')b}.
\]
By the injectivity just proved, the two maps
are equal exactly when \((\gamma-\gamma')b=0\).

Let \(K_b=\{\delta:\delta\chi=0,\delta b=0\}\).
The map from the stated quotient sends
\([\delta]\) to \(T_{-\gamma_0b-\delta b}\).
Changing \(\delta\) by \(K_b\) leaves the map
unchanged. Conversely, for a comparison in
that coset, choose a scalar \(\delta\) giving
it and return \([\delta]\). Any two choices
have difference in \(K_b\), so the inverse
is well defined. Both composites are identities.
This proves the exact image of the scalar
ansatz inside the full translation torsor,
and its separate uniqueness criterion. The coset
of scalar solutions is a singleton exactly
when its difference group
\(\operatorname{Ann}_k(\chi)\) vanishes.
The image coset exhausts the full comparison
coset exactly when their displayed difference
subgroups coincide. These give the remaining
two claimed criteria.

In the example over \(\mathbb Z/4\),
\(1\cdot2=3\cdot2=2\). The two maps are
\(T_3\) and \(T_1\), and send \((1,0)\)
to \((1,3)\) and \((1,1)\). Their second
coordinates differ by the nonzero class \(2\).
Their quotient is the nonidentity translation
\(T_2\), which lies in \(H[2]\) because \(2\cdot2=0\).
Here the scalar-annihilator map into \(H\) is
the usual multiplication map, with coefficient
extraction as inverse, so these two comparisons
also exhaust the full torsor. Every map used
in the classification has now been specified
together with its inverse or its exact kernel.
\end{proof}
\subsection{Source readings and corrections}
\subsubsection*{The complementary product comparison and its scalar parameter}
\label{scc:sf-complementary-comparison}
Cote~84, scan~128 (folio~127), writes
\(\gamma\chi=2\) and boxes \(v=-\gamma b\).
Scan~126 (folio~125) verifies the
transition square by
\[
 b'=b+\chi U,\qquad
 U-\gamma b'=-U-\gamma b,
\]
then asserts functoriality, first for isomorphisms
and then for homomorphisms.
Before imposing the scalar equation the difference between
the paths is \((2-\gamma\chi)U\)
\citep[B03--B08]{IVP84135}
\citep[first part, \S12]{IVP84168}. Taking
\(\chi=2,\gamma=1\) works over every base.
For the direction of the arrows see
p.~\pageref{scc:par-direction}.

Theorem~\ref{scc:thm-strict-comparison} proves the
square for every actual endpoint triple
\((f,g,w)\), and gives its two-sided inverse
when the endpoint maps are invertible. It also
gives the exact maps for arbitrary base change
and the overlap gluing. The equality
\(\gamma\chi=2\) means \(2\in\chi k\).
The example over \(\mathbb Z\) with \(\chi=2\)
proves that this condition can hold for a
nonunit \(\chi\).

Both coordinate conventions on scan~128
are retained. The upper calculation has
\(\widetilde b_i=-b_i\) and hence
\(\widetilde b_1\otimes\widetilde b_2
=b_1\otimes b_2\). The lower margins describe
the complementary splitting through the two
different retraction/section conventions.
We specify them by their maps
\(\pi^\vee(\eta,\zeta)=\chi\zeta-B\eta\) and
\(\pi^\wedge(\eta,\zeta)=\chi\zeta+B\eta\).
The substitution into the full morphism square
is printed in the proof. Thus no equality
between the two parameter conventions is made
without its explicit splitting maps.
The fixed-object existence criterion and its
integer example are additional complete
comparisons proved here by GPT-6 Astra (OpenAI),
ChatGPT Pro mode.

\subsubsection*{The extra minus sign and the changed endpoints}
\label{scc:sf-translation-signs}
The earlier enlarged reading records a stroke before the
second translation. Its role in the margin
of scan~128 (folio~127) affects both endpoints.
The reading reported by ChatGPT Pro gives the chain ending
\(-T_{-U}=T_U^{-1}\) \citep[B05]{IVP84135}.
The second reading allows a continuation dash
\citep[K84-08, scan~128]{IVK84135}. The transcription of folio~127 by Claude Opus~5.5 has \(T_{-U}=T_U^{-1}\).
We distinguish the two mathematical readings below. An
earlier stroke is overwritten, and the sign in the inserted
formula for \(T_v\) is uncertain as well.

For the explicit reader convention
\(T_U(\eta,\zeta)=(\eta,\zeta+U\eta)\),
Proposition~\ref{scc:prop-endpoint-signs} proves
\[
 T_U^{-1}=T_{-U},\qquad
 (-T_{-U})T_U=T_U(-T_{-U})=-\operatorname{id}.
\]
Over \(\mathbb Z\), \(U=0\) and the vector
\((1,0)\) distinguish the terminal expressions
with fixed endpoints. The extra minus sign
changes both endpoint maps to their negatives.
The proof gives the exact strict interpretation
with injection and quotient both reversed,
and proves that equality with the fixed-endpoint
inverse holds exactly when \(2M=2L=0\).
It also gives the complementary map
\(J(\eta,\zeta)=(\eta,-\zeta)\), its inverse,
and its action \(JT_UJ=T_{-U}\) on translations.
These actual maps supply the comparison;
no unique restoration of the overwritten
preceding convention is asserted.
The complete endpoint calculation is by GPT-6 Astra (OpenAI),
ChatGPT Pro mode.

\subsubsection*{Dependence on the chosen solution of the scalar equation}
\label{scc:sf-comparison-choice}
Cote~84, scans~126 and~128, constructs
the comparison after specifying a scalar
\(\gamma\) with \(\gamma\chi=2\). The adjective
\emph{canonical} on page~126 is read with that
specified construction.

Proposition~\ref{scc:prop-comparison-torsor}
proves the exact parameterization.
For a fixed \(b\), all strict comparisons form
the displayed torsor under
\(\operatorname{Hom}_k(M,L)[\chi]\).
The scalar ansatz occupies the explicit image
of \(\operatorname{Ann}_k(\chi)\) under
\(\delta\mapsto-\delta b\), and its kernel
and inverse quotient map are printed.
In the recorded \(\mathbb Z/4\) example,
the scalar choices \(1,3\) give the distinct
translations \(T_3,T_1\); their quotient is
the nonidentity translation \(T_2\).
This proves precisely how the comparison
depends on the supplied choice. It does not
attribute a choice-free uniqueness claim
to the source.
The full classification and proofs here are
by GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\subsubsection*{The order in the inverse block map}
\label{scc:sf-hua-inverse-order:argument}
A full map of split extensions is invertible as soon as both
endpoint maps are invertible
\citep[\S46, Theorem~46.4(3), p.~230]{Hua2026}. Write
\[
 f:M\to M',\qquad \varphi:L\to L',
 \qquad w:M\to L',\qquad
 F(m,l)=(fm,\varphi l+wm).
\]
The three factors in the third component on
p.~231 of \citep{Hua2026} occur in order of application.
The Lean proof by Claude Opus~5.5 gives that
order explicitly \citep[lines 1546--1558 and 1722--1728]{IVHuaLean160}.
To act on \(m'\), follow
\[
 M'\xrightarrow{f^{-1}}M\xrightarrow{w}L'
              \xrightarrow{\varphi^{-1}}L .
\]
Thus in the right-to-left composition convention of
\(\varphi b=b'f+\chi w\), the term is
\(-\varphi^{-1}wf^{-1}\). Likewise, in the product calculation
on the same page the composite out of \(M_1\otimes M_2\) is
\((\varphi_1\otimes\varphi_2)\circ(b_1\otimes b_2)\).
Solving for the two coordinates gives
\[
 F^{-1}(m',l')
   =\bigl(f^{-1}m',
      \varphi^{-1}l'-\varphi^{-1}wf^{-1}m'\bigr).
\]
Its off-diagonal map has domain \(M'\) and
target \(L\). The two off-diagonal composite
terms are respectively
\[
 \varphi(-\varphi^{-1}wf^{-1})+wf^{-1}=0,
 \qquad
 \varphi^{-1}w+(-\varphi^{-1}wf^{-1})f=0 .
\]
Their diagonal terms are the identity.
This proves both inverse identities and
preserves the theorem's invertibility conclusion.
The same map, including the full row data,
is proved in
Theorem~\ref{scc:thm-strict-comparison}
and its proof on
p.~\pageref{scc:proof-strict-comparison}.

One can detect the order even when all four modules coincide.
In the test of ChatGPT Pro \citep[84P10 and 84R61]{IVD80134},
take \(\chi=1\), \(b=0\), \(b'=-wf^{-1}\) on \(\mathbb Q^2\), with
\[
 f=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 \varphi=\begin{pmatrix}1&0\\1&1\end{pmatrix},\qquad
 w=\begin{pmatrix}1&2\\3&4\end{pmatrix}.
\]
The row condition holds. Substituting \(v=-f^{-1}w\varphi^{-1}\)
with ordinary matrix multiplication gives
\(\varphi^{-1}w+vf=\bigl(\begin{smallmatrix}1&4\\3&-1\end{smallmatrix}\bigr)\),
where the inverse requires zero. This distinction in notation
leaves the formal argument intact. 
\section{Transition factors and the scalar in the special dual}
\label{ctd:sec-transition-duality}

Grothendieck's changes of splittings on cote~84 lead to two exact
coordinate conventions for a product of extensions. We give their
transition maps, the inverse change between the conventions, and the
factor required in the distinguished retraction. We then retain the
scalar explicitly in his special dual. This produces the signed
duality map over an arbitrary kernel module, including a nonfaithful
one, and identifies precisely what the map forgetting that scalar
quotients out. The same calculation gives a typed bracket for the
functional expressions on the following page
\citep[scans~130, 132, 134, 136]{GrothCote84}.

There are two ways to compare the retractions on scan~130.
Evaluate them at the same pair of coordinates, or evaluate
them on the same element of the extension. In the latter
case the coordinates must change. The two formulas below
separate these operations \citep[B09--B12]{IVP84135}
\citep[first part, \S12]{IVP84168}.

\subsection{The factor and both coordinate conventions}
Fix a commutative ring \(R\), a scalar \(\chi\in R\), and modules
\(M_i,L_i\), for \(i=1,2\). Put
\(M=M_1\otimes_RM_2\), \(L=L_1\otimes_RL_2\). Every tensor of maps
below acts from \(M\) to \(L\). For maps
\(b_i,u_i:M_i\to L_i\), set
\[
 B=b_1\otimes b_2,\qquad
 U_+(b,u)=b_1\otimes u_2+u_1\otimes b_2+\chi u_1\otimes u_2.
\]

\begin{proposition}[The transition factor]
\label{ctd:prop-transition-factor}
For \(b_i'=b_i+\chi u_i\) and \(B'=b_1'\otimes b_2'\), we have
\[
 B'=B+\chi U_+(b,u).
\]
Let \(\Pi_B:M\oplus L\to L\) be
\(\Pi_B(\eta,\zeta)=\chi\zeta+B\eta\), and let
\(T_v(\eta,\zeta)=(\eta,\zeta+v\eta)\). Then
\[
 \Pi_{B'}-\Pi_B=\chi U_+(b,u)\operatorname{pr}_M,\qquad
 \Pi_{B'}T_{-U_+(b,u)}=\Pi_B.
\]
The inverse coordinate map is \(T_{U_+(b,u)}\). Omitting the factor \(\chi\)
in the difference of projections is possible exactly when
\((\chi-1)U_+(b,u)=0\), since \(\operatorname{pr}_M\) is onto.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{ctd:proof-transition-factor}
We expand the two factors:
\[
\begin{split}
 (b_1+\chi u_1)\otimes(b_2+\chi u_2)
 ={}&b_1\otimes b_2
 +\chi(b_1\otimes u_2+u_1\otimes b_2)
 +\chi^2u_1\otimes u_2.
\end{split}
\]
Subtracting \(B\) proves the first equation. Evaluating the two
retractions on the same pair proves their difference formula.
Evaluating the changed retraction after \(T_{-U_+}\) gives
\[
 \chi(\zeta-U_+\eta)+(B+\chi U_+)\eta
 =\chi\zeta+B\eta.
\]
The two triangular maps compose to the identity in either order.

For the counterexample take all four endpoint modules to be
\(\mathbf Z\), take \(\chi=2\), and use multiplication maps
\(b_1=1\), \(b_2=0\), \(u_1=0\), \(u_2=1\). Then
\(B=0\), \(U_+=1\), and \(B'=2\). Thus the difference is
\(2\eta\), and the proposed difference \(\eta\) fails already at
\(\eta=1\). These coordinates come from actual split extensions:
take \(E_i=M_i\oplus L_i\), with kernel injection into the second
factor, quotient onto the first, and retraction
\(\pi_i(\eta,\zeta)=2\zeta+b_i\eta\). Replacing the ordinary
kernel projection \(p_i\) by \(p_i-u_iq_i\) gives precisely
\(b_i'=b_i+2u_i\). The test therefore lies within the stated
extension construction.
\end{proof}

\sourcecredit{The coordinate maps and the definition of the product
correction are Grothendieck's on scan~130. Its final displayed
difference omits the scalar factor established above. The later
consistent coordinate law is retained on scans~132 and~134.
For the actual change of splitting see
\eqref{chi:eq-product-transition}. Compare the transcription of folio~129 by Claude Opus~5.5 and
\citep[R84-44]{IVD80134}.}

\begin{proposition}[Cocycles and an exact change of signs]
\label{ctd:prop-convention-cocycle}
For a second pair \(v_i:M_i\to L_i\),
\[
 U_+(b,u)+U_+(b+\chi u,v)=U_+(b,u+v).
\]
For the convention \(b_i'=b_i-\chi u_i\), put
\[
 U_-(b,u)=b_1\otimes u_2+u_1\otimes b_2-\chi u_1\otimes u_2.
\]
Its exact formulas are
\[
 B'=B-\chi U_-(b,u),\qquad
 U_-(b,u)+U_-(b-\chi u,v)=U_-(b,u+v),
\]
with transition \(T_{U_-(b,u)}\). The change of convention is
\[
 u\longmapsto-u,\qquad U_+(b,-u)=-U_-(b,u).
\]
Using the plus expression with the minus update instead has the
specific defect
\[
\begin{split}
 &U_+(b,u+v)-U_+(b,u)-U_+(b-\chi u,v)\\
 &\hspace{3em}=2\chi(u_1\otimes v_2+v_1\otimes u_2).
\end{split}
\]
Each consistent convention, with its displayed inverse transitions,
therefore glues the same coordinate product under the indicated
change of variables.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{ctd:proof-convention-cocycle}
We expand \(U_+(b,u+v)\). Its terms involving both changes are
\(\chi u_1\otimes v_2+\chi v_1\otimes u_2\). They occur in
\(U_+(b+\chi u,v)\) through the two changed \(b_i\). The terms
involving only \(u\) are exactly \(U_+(b,u)\), and all remaining
terms agree. This proves the first identity without cancelling any
scalar. The coordinate composition
\(T_{-U'}T_{-U}=T_{-(U+U')}\) proves the cocycle for the actual
transition maps. The reverse change satisfies
\(U_+(b+\chi u,-u)=-U_+(b,u)\), so its coordinate map is the
specified inverse.

Substitution of \(-u\) gives
\(U_+(b,-u)=-U_-(b,u)\) term by term. This is an involutive change
of variables, with inverse itself. It transforms the factor identity,
the cocycle and the coordinate transition into the three stated
minus-convention formulas. In particular
\(\Pi_{B-\chi U_-}T_{U_-}=\Pi_B\), so this convention preserves
the same distinguished retraction.

For the mixed expression, the two cross terms from the second
summand have signs \(-\chi u_1\otimes v_2\) and
\(-\chi v_1\otimes u_2\), whereas those in the total change have
positive signs. All other terms cancel. This leaves the displayed
defect. It can be nonzero: over \(\mathbf Z\), with all endpoint
modules \(\mathbf Z\), take \(\chi=1\), \(b_1=b_2=0\),
\(u_1=v_2=1\), and \(u_2=v_1=0\). The total plus expression is
one, the first plus expression is zero, and the second, evaluated
after the minus update, is minus one. Their difference is two.

The two consistent cocycles and their inverse triangular maps give
the gluing on every triple overlap. The involutive parameter change
just proved identifies the two descriptions on each chart and
commutes with every transition, hence also with the glued product.
\end{proof}

\sourcecredit{Grothendieck begins the expansion on scan~132.
Scan~134 recovers the plus formula by negating the increments
\citep{GrothCote84}. For the completion of the cocycle compare
the reading of folio~131 by Claude Opus~5.5,
\citep[lines 985--1010, \texttt{prod\_change} and
\texttt{uProd\_cocycle}]{IVHuaLean160} and the calculation
of GPT-6.2 Astra \citep[K84-09, R132.1]{IVK84135}.
The mixed substitution is the test of ChatGPT Pro
\citep[B11]{IVP84135} \citep[R84-42--43]{IVD80134}.}

\paragraph{The same change of origin for quadratic algebras.}
\label{ctd:par-pirashvili}
Take all four endpoint modules to be free of rank one
with chosen bases. There is a useful check on the direction
of the arrows in Pirashvili's groupoid
\citep[\S3.1, p.~3, (2) and the product following it]{IVPir156}.
Use his letters \([a,b]\), set \(p=-\chi\), \(q=\gamma\)
with \(\chi\gamma=2\), and take his unit parameter equal to
one. His arrow \((1,r)\) has target \([a,b]\) and source
\[
 [c,d]=[a+\chi r,\,b-\gamma r a-r^2].
\]
The condition that \(a^2+\chi^2 b\) be a unit is preserved,
since \(c^2+\chi^2d-(a^2+\chi^2b)=\chi(2-\chi\gamma)ar=0\).
The first entry \(a\) plays the role of our retraction
coefficient. On the first entries of a product, his
translation parameter is
\[
 a_1 r_2+r_1 a_2+\chi r_1 r_2=U_+(a,r).
\]
Indeed \(c_1c_2=a_1a_2+\chi U_+(a,r)\). Thus his arrow
goes from the changed coefficient to the original one,
as does \(T_{U_+}\). The second entry and the unit condition
belong to the quadratic problem. For instance, with
\(\chi=2\) over \(\mathbb Z\), the zero retraction coefficient
occurs on a split row, whereas no \(b\) makes \(4b\) a unit.
The comparison with Pirashvili was suggested in the
reading of ChatGPT Pro \citep[scans~124--144]{IVRSPro171}.
The calculation here is by GPT-6.3 Astra (OpenAI), effort Ultra.

\subsection{A special dual retaining the scalar}
Let
\[
 0\longrightarrow L\xrightarrow{a}E\xrightarrow{q}R\longrightarrow0
\]
be an exact row of modules. Define
\[
\begin{split}
 D(E)&=\{(f,\lambda)\in\operatorname{Hom}_R(E,L)\oplus R:
                     fa=\lambda\operatorname{id}_L\},\\
 H(E)&=\{f\in\operatorname{Hom}_R(E,L):
                 fa\text{ is a scalar endomorphism of }L\},\\
 I&=\operatorname{Ann}_R(L).
\end{split}
\]
These are modules, and forgetting the second coordinate defines
\(F:D(E)\to H(E)\).

\begin{theorem}[The scalar-retaining special dual]
\label{ctd:thm-paired-dual}
The maps
\[
 j(\ell)=(y\mapsto q(y)\ell,0),\qquad
 \rho(f,\lambda)=\lambda
\]
give an exact row \(0\to L\xrightarrow{j}D(E)\xrightarrow{\rho}R\to0\).
There is a canonical isomorphism
\[
 g:E\longrightarrow D(E),\qquad
 g(x)=\bigl(y\mapsto a^{-1}(q(x)y-q(y)x),q(x)\bigr),
\]
with \(ga=-j\) and \(\rho g=q\). For any lift \(e\) of one under
\(q\), its inverse is
\[
 g^{-1}(f,\lambda)=\lambda e-a(f(e)).
\]
This inverse is independent of the lift. The forgetful map has the
exact kernel and quotient
\[
 0\longrightarrow I\xrightarrow{\lambda\mapsto(0,\lambda)}D(E)
 \xrightarrow{F}H(E)\longrightarrow0.
\]
The scalar map \(\rho\) factors through \(F\) precisely when
\(I=0\). In general there is instead the exact row
\[
 0\longrightarrow L\longrightarrow H(E)
 \xrightarrow{f\mapsto[\lambda]}R/I\longrightarrow0,
 \qquad fa=\lambda\operatorname{id}_L.
\]
All these maps sheafify for an extension of the structure sheaf by
an arbitrary module sheaf; the inverse formula is compatible with
the local lifts of one.
\end{theorem}

\begin{proof}\leavevmode\phantomsection\label{ctd:proof-paired-dual}
Choose \(e\in E\) with \(q(e)=1\). Each \(x\in E\) has the unique
expression \(x=a(\ell)+re\), where \(r=q(x)\) and
\(\ell=a^{-1}(x-q(x)e)\). A pair \((f,\lambda)\) in the special
dual is determined by \(v=f(e)\in L\) and \(\lambda\in R\), with
the inverse description
\[
 f(a(\ell)+re)=\lambda\ell+rv.
\]
Thus \(D(E)\simeq L\oplus R\), through the actual inverse maps
\((f,\lambda)\mapsto(f(e),\lambda)\) and the displayed formula.
In these coordinates \(j(\ell)=(\ell,0)\) and
\(\rho(v,\lambda)=\lambda\). This proves the first exact row.

For the canonical formula for \(g\), the element
\(q(x)y-q(y)x\) has zero image under \(q\). The inverse of
\(a:L\to\ker q\) is therefore defined on it. Its dependence on
\(x,y\) is bilinear. Setting \(y=a(\ell)\) gives
\(q(x)\ell\), so the formula is a pair in \(D(E)\). Setting
\(x=a(\ell)\) gives \(y\mapsto-q(y)\ell\), proving
\(ga=-j\); the scalar coordinate proves \(\rho g=q\).

If \(x=a(\ell)+re\), we have \(g(x)=(v,\lambda)=(-\ell,r)\)
in the coordinates above. Hence its inverse is exactly
\(\lambda e-a(v)\). We may also check it without coordinates:
for \((f,\lambda)\in D(E)\) and \(y=a(\ell)+se\), the proposed
inverse \(x=\lambda e-a(f(e))\) has \(q(x)=\lambda\) and
\[
 a^{-1}(\lambda y-sx)=\lambda\ell+s f(e)=f(y).
\]
This proves \(gg^{-1}=1\); applying the same formula to \(g(x)\)
gives \(g^{-1}g=1\). Replacing \(e\) by \(e+a(r_0)\), for
\(r_0\in L\), changes the inverse expression by
\(\lambda a(r_0)-a(fa(r_0))=0\). It is therefore canonical.

The map \(F\) is surjective by the defining existence of a scalar
in \(H(E)\). Its kernel consists of \((0,\lambda)\) with
\(\lambda L=0\), which proves the exact kernel formula. If
\(\rho\) factors through \(F\), it must vanish on this kernel, so
every \(\lambda\in I\) is zero. Conversely, for \(I=0\) the
restriction \(fa\) determines a unique scalar, and this supplies
the required linear factorization.

For arbitrary \(I\), two scalars inducing the same restriction
differ by an element of \(I\). Thus \(f\mapsto[\lambda]\) is
well-defined and linear. It is surjective: the earlier formula
with \(v=0\) constructs an \(f\) for each \(\lambda\).
Its kernel consists of maps vanishing on \(a(L)\), because a
representative \(\lambda\in I\) acts by zero there. These maps
factor uniquely through \(q:E\to R\), and are exactly
\(y\mapsto q(y)\ell\), for \(\ell\in L\). Their injection is
faithful by evaluating at \(e\). This proves the last exact row.
Equivalently the same chosen lift gives explicit coordinates
\[
 D(E)\simeq L\oplus R,\qquad H(E)\simeq L\oplus R/I,\qquad
 F(v,\lambda)=(v,[\lambda]).
\]
The inverse on \(H(E)\) is
\((v,[\lambda])\mapsto(a(\ell)+re\mapsto\lambda\ell+rv)\);
it is independent of the representative of \([\lambda]\).

For sheaves, the quotient onto the structure sheaf admits lifts of
one locally. Each local inverse just proved agrees with every
other on intersections by its lift independence. These inverses
glue to the canonical map \(g^{-1}\), while the kernel and quotient
calculations are local exactness calculations. Here the annihilator
and the module \(H(E)\) are taken as sheaves, with the scalar-image
condition understood locally. This proves the stated sheaf version.
\end{proof}

\paragraph{Two nonfaithful tests.}
Let \(R=\mathbf Z/4\), \(L=R/(2)\), and \(E=L\oplus R\),
with the displayed split exact row. Then \(I=(2)\), and
\((0,0)\), \((0,2)\) are different elements of \(D(E)\) with the
same underlying zero map. The coordinate comparisons above identify
\(D(E)\) with \(L\oplus R\), and \(H(E)\) with
\(L\oplus R/(2)\); their forgetful map is the specified quotient
with nonzero kernel. If \(L=0\) and \(E=R\), the same formulas give
\(D(E)=R\), \(H(E)=0\), and \(g(x)=(0,x)\). Thus forgetting
the scalar can erase the entire target of the proposed signed
isomorphism. These exact quotient maps identify the role of the
faithfulness hypothesis.

\paragraph{A typed bracket.}
Suppose in addition that \(\pi:E\to L\) satisfies
\(\pi a=\chi\operatorname{id}_L\). For \((f,\lambda)\in D(E)\),
the map \(\lambda\pi-\chi f:E\to L\) vanishes on \(a(L)\), since
its restriction is \(\lambda\chi-\chi\lambda\). There is therefore
a unique map
\[
 [\pi,(f,\lambda)]_\chi:R\longrightarrow L,\qquad
 [\pi,(f,\lambda)]_\chi q=\lambda\pi-\chi f.
\]
Its value at one is \(\lambda\pi(e)-\chi f(e)\), independent of
the lift \(e\), by the same restriction calculation. Conversely,
composition with the surjection \(q\) identifies
\(\operatorname{Hom}_R(R,L)\) with the submodule of
\(\operatorname{Hom}_R(E,L)\) vanishing on \(a(L)\); evaluation
at one and the map \(\ell\mapsto(r\mapsto r\ell)\) give the
remaining inverse pair. This defines every domain, scalar and
factorization used in the bracket without assigning a meaning to
undeclared primes in a source display.

Write \(b_\pi(f,\lambda)\) for this bracket evaluated at one. Then
\[
 b_\pi j=-\chi\operatorname{id}_L,\qquad b_\pi g=\pi.
\]
The first follows from \(j(\ell)(e)=\ell\) and its scalar coordinate
zero. For the second, write \(x=a(\ell)+re\); the formula gives
\(b_\pi g(x)=r\pi(e)+\chi\ell=\pi(x)\). Thus \(-b_\pi\) is
a \(\chi\)-retraction on \(D(E)\), and
\((-b_\pi)g=-\pi\), with the same negative kernel endpoint as
the signed duality map. Also \(b_\pi\) factors through \(F\):
changing \(\lambda\) by an element of \(I\) changes its value by
that element times \(\pi(e)\in L\), which is zero. This last
factorization follows from the actual annihilator kernel of \(F\).

\sourcecredit{Grothendieck writes the special-dual condition and the
signed exterior formula on scan~134 and repeats the signed
diagram on scan~136. The pair-valued definition, its exact
forgetful quotient and the nonfaithful tests make the scalar data
explicit. The source bracket on page~136 motivates the typed
factorization above. Its primed symbols remain uncertain in those displays. We prove the module and sheaf
maps here in full; their scalar-retaining refinement is credited to
the present work.}
\subsection{Source readings and corrections}
\subsubsection*{Transition factors, cocycles and special-dual scalars}

\begin{correction}[The factor in the changed retraction]
\label{ctd:sf-missing-factor}
Cote~84, scan~130, manuscript folio~129, defines the
changed maps by \(b_i'=b_i+\chi u_i\) and the product correction
\(U=b_1\otimes u_2+u_1\otimes b_2+\chi u_1\otimes u_2\).
Its last display writes the difference of the retractions with
\(U(\eta)\). The correct difference is \(\chi U(\eta)\), by
Proposition~\ref{ctd:prop-transition-factor}. The split integral
example there has \(\chi=2\), \(U=1\), and difference \(2\eta\),
so it tests the defective display within the source construction.
The transition itself is the explicitly verified inverse triangular
map.
\end{correction}

\paragraph{The two consistent cocycles.}
\label{ctd:sf-sign-conventions}
Scan~132, folio~131, sets up two successive changes.
In the triangle the two factors require \(p''_1,p''_2\),
though the second subscript can be read as \(3\).
For the second factor the total change is \(u_2+u'_2\).
The second step therefore starts at \(b'_2\), giving
\(b''_2=b'_2+\chi u'_2\). Both the French and English
transcriptions read \(b_2\) in this position, as does the
parallel transcription. The second reading leaves the stroke
in doubt
\citep[B12]{IVP84135} \citep[K84-09, S132.1]{IVK84135} and in the reading by Claude Opus~5.5 of folio~131.
Starting again at \(b_2\) would lose \(\chi u_2\).
The final expansion on the sheet breaks off. Page~134, folio~133, derives the other convention and
recovers the plus formula by negating the change parameters. The boxed formula on~134 agrees with this substitution. The mixed substitution has the exact defect
\(2\chi(u_1\otimes v_2+v_1\otimes u_2)\), proved and tested in
Proposition~\ref{ctd:prop-convention-cocycle}. That proposition also
gives the actual parameter maps, their inverses and both gluing
cocycles; an endpoint-sign explanation is used only through the
displayed morphisms.

\paragraph{Retaining the scalar restriction.}
\label{ctd:sf-special-dual-scalar}
Scan~134 proposes maps whose restriction to the kernel is
some scalar, and pages~134 and~136 display the signed duality map.
For a nonfaithful kernel module the underlying map does not determine
that scalar. Theorem~\ref{ctd:thm-paired-dual} gives the exact repair
by pairs \((f,\lambda)\), its signed isomorphism and inverse, and
the quotient forgetting \(\lambda\) by
\(\operatorname{Ann}_R(L)\). The examples over \(\mathbf Z/4\)
and with \(L=0\) compute that kernel explicitly. The bracket in
the source's later display is given a fully typed factorization in
the chapter. The primes on both
arguments and on the bracket on~136 have no settled
identification with the shifted operators in
\S\ref{ecd:sec-shifted-operators}
\citep[B13--B15]{IVP84135}.
\section{The product of scalar-bearing functionals}
\label{fx:sec-functional-products}

Fix a commutative ring \(k\), a scalar \(\chi\), and split exact rows
\[
 0\longrightarrow L_i\xrightarrow{a_i}E_i\xrightarrow{q_i}M_i
 \longrightarrow0,\qquad
 \pi_i:E_i\longrightarrow L_i,\quad
 \pi_i a_i=\chi\mathrm{id}_{L_i}.
\]
The modules may have torsion. Put \(L=L_1\otimes_kL_2\) and
\(M=M_1\otimes_kM_2\). We use the product of
Theorem~\ref{chi:thm-product-functors}, with its actual quotient:
\begin{equation}\label{fx:eq-product}
 P=\frac{(E_1\otimes_kE_2)\oplus L}{
 \left\langle
 (a_1u\otimes x,-u\otimes\pi_2x),\
 (x\otimes a_2v,-\pi_1x\otimes v)
 \right\rangle}.
\end{equation}
Write \(\tau(x_1,x_2)=[x_1\otimes x_2,0]\) and
\[
 j(l)=[0,l],\qquad q_P[z,l]=(q_1\otimes q_2)z,\qquad
 \Pi[z,l]=(\pi_1\otimes\pi_2)z+\chi l.
\]
Thus \(0\to L\xrightarrow{j}P\xrightarrow{q_P}M\to0\)
is the split product row and \(\Pi j=\chi\mathrm{id}_L\).
These definitions also apply locally to locally split rows of
module sheaves.

The distinction between specifying a scalar and merely
requiring its existence is that of Theorem~\ref{ctd:thm-paired-dual}.
We retain the scalar here as well
\citep[B14--B17]{IVP84135} \citep[first part, \S13]{IVP84168}.
\begin{equation}\label{fx:eq-paired}
 D(E_i,L_i)=
 \{(f,\lambda)\in\operatorname{Hom}_k(E_i,L_i)\oplus k:
                    f a_i=\lambda\mathrm{id}_{L_i}\}.
\end{equation}
It is a \(k\)-submodule of the displayed direct sum. This is
necessary even for elementary modules. For \(k=\mathbb Z/4\),
\(L_i=\mathbb Z/2\), \(E_i=L_i\oplus k\), the zero functional
has both \(0\) and \(2\) as allowed scalar components; the
pairs \((0,0)\) and \((0,2)\) are different.

\begin{proposition}[The whole-boundary functional product]
\label{fx:prop-functional-descent}
For \((f_i,\lambda_i)\in D(E_i,L_i)\), there is a unique
functional \(F:P\to L\) whose restrictions to the two
generator summands are
\begin{align}
 F|_{E_1\otimes E_2}
   &=\lambda_1\pi_1\otimes f_2
        +\lambda_2f_1\otimes\pi_2-\chi f_1\otimes f_2,
       \label{fx:eq-functional-tensor}\\
 Fj&=\lambda_1\lambda_2\mathrm{id}_L.
       \label{fx:eq-functional-boundary}
\end{align}
Consequently
\[
 (f_1,\lambda_1)*(f_2,\lambda_2)
       =(F,\lambda_1\lambda_2)\in D(P,L)
\]
is a bilinear map of the paired modules. For
\(\lambda_1=\lambda_2=1\), it gives the product ordinary
retraction associated to the two ordinary retractions \(f_i\).

Choose splittings \(s_i:M_i\to E_i\), and write
\(x_i=s_i m_i+a_i l_i\),
\(b_i=\pi_i s_i\), \(c_i=f_i s_i\). In the product coordinates
\(P\simeq M\oplus L\) of
\eqref{chi:eq-split-inverses}, the functional is
\begin{equation}\label{fx:eq-functional-coordinates}
 F(\eta,\zeta)=
  (\lambda_1b_1\otimes c_2+\lambda_2c_1\otimes b_2
                         -\chi c_1\otimes c_2)(\eta)
             +\lambda_1\lambda_2\zeta .
\end{equation}
It is natural for full row morphisms preserving the
\(\pi_i\) and compatible functional pairs, with the
precise maps given in the proof. It commutes with
arbitrary scalar extension and defines the corresponding
map on locally split sheaf extensions.
\end{proposition}
\sourcecredit{Grothendieck gives the functional product and its
mixed-boundary cancellation on cote~84 scans~136
and~138 \citep{GrothCote84}.}

\begin{proof}\leavevmode\phantomsection
\label{fx:prop-functional-descent:proof}
Call the right side of \eqref{fx:eq-functional-tensor} \(h\),
and put \(v=\lambda_1\lambda_2\mathrm{id}_L\). On the
first family of boundary generators,
\[
 \begin{aligned}
 h(a_1u\otimes x)
 &=\lambda_1\chi u\otimes f_2(x)
   +\lambda_2\lambda_1u\otimes\pi_2(x)
   -\chi\lambda_1u\otimes f_2(x)\\
 &=\lambda_1\lambda_2u\otimes\pi_2(x)
   =v(u\otimes\pi_2(x)).
 \end{aligned}
\]
On the other family the calculation is
\[
 \begin{aligned}
 h(x\otimes a_2v_2)
 &=\lambda_1\lambda_2\pi_1(x)\otimes v_2
   +\lambda_2\chi f_1(x)\otimes v_2
   -\chi\lambda_2f_1(x)\otimes v_2\\
 &=v(\pi_1(x)\otimes v_2).
 \end{aligned}
\]
In particular both prescriptions agree on their common
kernel-kernel tensors, where they give
\(\chi\lambda_1\lambda_2u\otimes v_2\).
More generally the two calculations are an equality of
linear maps on the full direct-sum boundary
\((L_1\otimes E_2)\oplus(E_1\otimes L_2)\).
They therefore annihilate its entire relation image in
\eqref{fx:eq-product}, including every linear combination.
There is a well-defined map
\[
 F[z,l]=h(z)+\lambda_1\lambda_2l.
 \tag{1}
\]
Its two restrictions recover \(h\) and \(v\), and the
two summands generate \(P\), proving uniqueness.
This relation calculation itself needs only
\(\pi_i a_i=\chi\) and \(f_i a_i=\lambda_i\);
the split exact rows supply the asserted extension
structure of the product.

Every term in \(h\), and also the scalar
\(\lambda_1\lambda_2\), is linear in each paired argument
while the other is held fixed. Uniqueness in (1)
therefore proves bilinearity. If the two scalars are one,
\eqref{fx:eq-functional-boundary} says exactly that
\(F\) is an ordinary retraction of \(j\). In coordinates
an element \((\eta,0)\) is represented by
\([(s_1\otimes s_2)\eta,0]\), and \((0,\zeta)\) is
\(j(\zeta)\). Evaluation on these two kinds of elements
gives \eqref{fx:eq-functional-coordinates}. This also
proves that when \(s_i\) are the sections complementary
to the ordinary \(f_i\), so that \(c_i=0\), the
functional is the second projection. Its complementary
ordinary section is the product \(s_1\otimes s_2\)
in the displayed quotient coordinates.

We specify naturality with changing endpoints. Let
\((\alpha_i,\beta_i,\gamma_i)\) be full morphisms from
the input rows to primed rows, with
\[
 \beta_i a_i=a_i'\alpha_i,\quad
 q_i'\beta_i=\gamma_iq_i,\quad
 \pi_i'\beta_i=\alpha_i\pi_i.
\]
Suppose \(\lambda_i'=\lambda_i\) and
\(f_i'\beta_i=\alpha_i f_i\). The product row map is
\[
 P(\beta)[z,l]=
       [(\beta_1\otimes\beta_2)z,
                          (\alpha_1\otimes\alpha_2)l].
\]
On the first generator summand each of the three
terms in \eqref{fx:eq-functional-tensor} satisfies
\[
 h'(\beta_1\otimes\beta_2)
                      =(\alpha_1\otimes\alpha_2)h.
\]
On the second summand the scalar restriction gives
the same equality. Thus
\[
 F'P(\beta)=(\alpha_1\otimes\alpha_2)F
\]
on all of \(P\). For isomorphisms the actual transport
of functional pairs is
\[
 (f_i,\lambda_i)\longmapsto
           (\alpha_i f_i\beta_i^{-1},\lambda_i);
\]
its inverse is
\((f_i',\lambda_i)\mapsto
(\alpha_i^{-1}f_i'\beta_i,\lambda_i)\).
Substitution gives both inverse identities and the
required restriction on \(a_i'\).

For scalar extension \(k\to S\), the tensor isomorphism
\[
 (E_1\otimes_kE_2)\otimes_kS
    \longrightarrow E_{1,S}\otimes_SE_{2,S}
\]
sends \((x_1\otimes x_2)\otimes s\) to
\((x_1\otimes1)\otimes(x_2\otimes s)\). Its inverse
sends \((x_1\otimes s_1)\otimes(x_2\otimes s_2)\)
to \((x_1\otimes x_2)\otimes s_1s_2\); the tensor
relations prove that these are well-defined inverse maps.
Use the same maps for \(L_1,L_2\) and the standard
direct-sum tensor isomorphism. They carry each
boundary relation in \eqref{fx:eq-product} to the
corresponding relation over \(S\) and carry those
relations back by the inverse formulas. Thus they
induce mutually inverse maps
\[
 P\otimes_kS\xrightarrow{\sim}P_S.
 \tag{2}
\]
This can equivalently be seen from right exactness of
tensoring the defining cokernel; no flatness of \(S\)
is used.

The extension of a given pair is
\((f_{i,S},\lambda_i1_S)\), with
\(f_{i,S}(x\otimes s)=f_i(x)\otimes s\). Its boundary
identity follows by applying the same formula to \(a_i\).
The scalar-extension map on the whole paired module
is explicitly
\[
 D(E_i,L_i)\otimes_kS\longrightarrow D(E_{i,S},L_{i,S}),
 \quad
 (f,\lambda)\otimes s\longmapsto(s f_S,s\lambda).
\]
It is well defined by the tensor relations; it is
not assumed to be bijective. Equations (1) and (2)
show directly that the given product tensors to the
product over \(S\). In particular no isomorphism
assertion about base change of a general Hom module
has been used. For module sheaves, the same intrinsic
formulas commute with restriction to smaller opens.
The locally defined maps therefore match on overlaps
and give the stated sheaf morphism; its tensor
comparisons are the same local inverse formulas.
\end{proof}

\begin{proposition}[The two signs and the exact duality square]
\label{fx:prop-sign-duality}
For \(U_i:M_i\to L_i\), regard \(U_i\) as the pair
\((U_iq_i,0)\). Then
\begin{equation}\label{fx:eq-zero-scalar-product}
 (U_1q_1,0)*(U_2q_2,0)
     =(-\chi(U_1\otimes U_2)q_P,0),
\end{equation}
whereas the product on kernel vectors satisfies
\begin{equation}\label{fx:eq-kernel-product}
 \tau(a_1u_1,a_2u_2)=j(\chi\,u_1\otimes u_2).
\end{equation}
For any pair \((f_i,\lambda_i)\), let \(d_i:M_i\to L_i\)
be the uniquely factored map
\[
 d_iq_i=\lambda_i\pi_i-\chi f_i.
\]
The mixed products are
\[
 (f_1,\lambda_1)*(U_2q_2,0)
       =((d_1\otimes U_2)q_P,0),\qquad
 (U_1q_1,0)*(f_2,\lambda_2)
       =((U_1\otimes d_2)q_P,0).
\]

There is an exact comparison relating the two signs.
When \(M_i=k\), identify \(k\otimes_kk\) with \(k\)
by multiplication, whose inverse is \(r\mapsto r\otimes1\).
For any such row define
\begin{equation}\label{fx:eq-g}
 g_E(x)=
 \left(y\longmapsto a^{-1}(q(x)y-q(y)x),\ q(x)\right)
       \in D(E,L).
\end{equation}
This is an isomorphism whose kernel endpoint map is
\(-\mathrm{id}_L\) and whose quotient endpoint map is
\(\mathrm{id}_k\). Its inverse, for any \(e\) with
\(q(e)=1\), is
\begin{equation}\label{fx:eq-g-inverse}
 g_E^{-1}(f,\lambda)=\lambda e-a(f(e)).
\end{equation}
For the product row these maps satisfy
\begin{equation}\label{fx:eq-duality-square}
 g_P(\tau(x_1,x_2))=g_{E_1}(x_1)*g_{E_2}(x_2),
 \qquad
 g_P(j(l))=(-l\,q_P,0).
\end{equation}
These identities hold for arbitrary kernel modules,
including nonfaithful modules and characteristic two.
For these quotient-\(k\) rows, the scalar-bearing dual
comparison \(D(E,L)\otimes_kS\to D(E_S,L_S)\) is
itself an isomorphism for every \(k\)-algebra \(S\),
with the explicit inverse below.
\end{proposition}
\sourcecredit{The mixed functional formulas, the coefficient
\(-\chi\), and the kernel-vector coefficient \(+\chi\)
are written on cote~84 scan~136; page~138
checks the full functional prescription
\citep{GrothCote84}.
The complete duality square and its inverses here give
their explicit mathematical relationship.}

\begin{proof}\leavevmode\phantomsection
\label{fx:prop-sign-duality:proof}
Putting \(\lambda_1=\lambda_2=0\) in
\eqref{fx:eq-functional-tensor} leaves
\(-\chi(U_1q_1)\otimes(U_2q_2)\); its boundary
restriction is zero. This is the first displayed
formula because \(q_P\) is \(q_1\otimes q_2\) on
the tensor generators and is zero on \(j(L)\).
The defining relation of \(P\) gives
\[
 \tau(a_1u_1,a_2u_2)
   =j(u_1\otimes\pi_2a_2u_2)
   =j(\chi u_1\otimes u_2),
 \]
proving the vector formula.

The map \(\lambda_i\pi_i-\chi f_i\) vanishes on
\(a_i(L_i)\), since its value there is
\(\lambda_i\chi-\chi\lambda_i=0\). Exactness gives
the unique map \(d_i\) on \(M_i\): evaluate on any
lift under \(q_i\), with independence because two
lifts differ by \(a_i(L_i)\). Surjectivity proves
uniqueness. In the first mixed product the tensor
functional is
\((\lambda_1\pi_1-\chi f_1)\otimes(U_2q_2)\);
the second has the analogous factor on the right.
The asserted formulas now hold on both generator
summands, proving their equality on \(P\).

We prove every map in the duality comparison.
For \(q:E\to k\), the element
\(q(x)y-q(y)x\) is in \(\ker q=\operatorname{im}a\),
so the functional in \eqref{fx:eq-g} is uniquely
defined and linear in both variables. At \(y=a(l)\)
it equals \(q(x)l\), which is precisely its paired
scalar restriction. Thus it belongs to \(D(E,L)\).
For \(x=a(l)\) it is the pair \((-lq,0)\).
The scalar component of \(g_E(x)\) is \(q(x)\).

For a lift \(e\) of one, every \(x\) has unique
coordinates \(x=me+a(u)\), with \(m=q(x)\).
Every paired functional has the form
\[
 f(ne+a(v))=n c+\lambda v,\qquad c=f(e).
\]
Thus \(g_E\) sends \((m,u)\) to the pair
with coordinates \((c,\lambda)=(-u,m)\).
Its inverse is exactly \eqref{fx:eq-g-inverse};
these two coordinate formulas compose to the identity.
Changing \(e\) to \(e+a(v)\) changes \(f(e)\) to
\(f(e)+\lambda v\), so
\(\lambda(e+a(v))-a(f(e)+\lambda v)
=\lambda e-a(f(e))\).
The inverse is consequently independent of the lift.
The injection in the dual row is
\(l\mapsto(lq,0)\) and its quotient is the scalar
component. The calculation proves the stated endpoint
maps with their exact signs and also proves dual-row
exactness, without requiring scalar uniqueness for
an unpaired functional.

Choose \(e_i\) with \(q_i(e_i)=1\), put
\(b_i=\pi_i(e_i)\), and write
\(x_i=m_i e_i+a_i(u_i)\). The product coordinates
of \(\tau(x_1,x_2)\) are
\[
 \left(m_1m_2,\
  m_1b_1\otimes u_2+m_2u_1\otimes b_2
                           +\chi u_1\otimes u_2\right).
 \tag{3}
\]
The paired functional \(g_{E_i}(x_i)\) has
\(\lambda_i=m_i\) and \(c_i=-u_i\). Substituting
these into \eqref{fx:eq-functional-coordinates}
gives scalar \(m_1m_2\) and quotient coefficient
\[
 -m_1b_1\otimes u_2-m_2u_1\otimes b_2
                              -\chi u_1\otimes u_2.
\]
By the just-proved coordinates of \(g_P\), this is
exactly \(g_P\) applied to (3). This proves the
first equality in \eqref{fx:eq-duality-square};
the second is its already computed kernel formula.
In particular the image under \(g_P\) of the
\(+\chi\) kernel-vector product is the functional
\(-\chi(u_1\otimes u_2)q_P\). This is the specified
commuting product comparison between the signs.

The defining equation of \(g_E\), evaluated on tensors
\(x\otimes s\) and \(y\otimes t\), tensors to the same
equation over \(S\), with coefficient \(st\).
The split target injection is still injective, so it
determines the extended functional uniquely. Thus the
canonical comparison \(c:D(E,L)\otimes_kS\to D(E_S,L_S)\)
satisfies
\[
 c\,(g_E\otimes1)=g_{E_S}.
\]
The inverse formula \eqref{fx:eq-g-inverse} similarly
tensors using \(e\otimes1\). Consequently an actual
inverse of \(c\) is
\[
 D(E_S,L_S)\xrightarrow{\,g_{E_S}^{-1}\,}E_S
       =E\otimes_kS\xrightarrow{\,g_E\otimes1\,}D(E,L)\otimes_kS.
\]
Both composites are identities by the displayed
compatibility and the two inverse identities for \(g\).
This proves the claimed comparison for the scalar-bearing
dual in the quotient-\(k\) scope through its own inverse.
\end{proof}

\begin{proposition}[The integral retraction identity and all its solutions]
\label{fx:prop-integral-retraction}
The two pairs \((\pi_i,\chi)\) satisfy
\begin{equation}\label{fx:eq-integral-pi}
 (\pi_1,\chi)*(\pi_2,\chi)=(\chi\Pi,\chi^2).
\end{equation}
In particular the underlying functional identity is
\(\pi_1*\pi_2=\chi\Pi\).
For a unit \(\chi\) it gives
\(\Pi=\chi^{-1}(\pi_1*\pi_2)\).
For general \(\chi\), the full set of linear maps
\(Q:P\to L\) satisfying \(\chi Q=\pi_1*\pi_2\) is
\begin{equation}\label{fx:eq-all-solutions}
 \Pi+\operatorname{Hom}_k(P,L)[\chi],
 \qquad H[\chi]=\{h\in H:\chi h=0\}.
\end{equation}
Among maps also satisfying \(Qj=\chi\mathrm{id}_L\),
the full solution set is
\begin{equation}\label{fx:eq-retraction-solutions}
 \{\Pi+Uq_P:\ U\in\operatorname{Hom}_k(M,L),\
                                  \chi U=0\}.
\end{equation}
These parameterizations are bijections, with the
specified difference and lift formulas in the proof.
\end{proposition}
\sourcecredit{Cote~84 scan~138 displays the two
generator values and then writes a division by \(\chi\)
\citep{GrothCote84}.}

\begin{proof}\leavevmode\phantomsection
\label{fx:prop-integral-retraction:proof}
The scalar of \(\pi_i\) is \(\chi\), because
\(\pi_i a_i=\chi\mathrm{id}\). On the tensor
generator summand, its functional product is
\[
 \chi\pi_1\otimes\pi_2+\chi\pi_1\otimes\pi_2
                  -\chi\pi_1\otimes\pi_2
          =\chi(\pi_1\otimes\pi_2).
\]
On \(j(L)\) it is \(\chi^2\mathrm{id}_L\).
The independently defined \(\Pi\) has values
\(\pi_1\otimes\pi_2\) and \(\chi\mathrm{id}_L\)
on those same summands. These generate \(P\),
so \eqref{fx:eq-integral-pi} holds as an equality
of pairs, without division or cancellation.
When \(\chi\) is a unit, multiplication by its
inverse is the inverse scalar endomorphism of
\(\operatorname{Hom}_k(P,L)\), giving the stated
division formula.

In general, subtracting the known solution \(\Pi\)
gives an inverse bijection
\[
 Q\longmapsto Q-\Pi
 \]
from all solutions to
\(\operatorname{Hom}_k(P,L)[\chi]\); its inverse
is \(h\mapsto\Pi+h\). This proves
\eqref{fx:eq-all-solutions}.
If \(Qj=\chi\mathrm{id}_L\) also holds, then
\((Q-\Pi)j=0\). Exactness of the product row gives
a unique \(U:M\to L\) with \(Uq_P=Q-\Pi\).
Explicitly \(U(m)=Q(p)-\Pi(p)\) for any
\(q_P(p)=m\); different lifts differ by \(j(L)\),
where that difference is zero. Since \(q_P\) is
surjective, \(\chi Uq_P=0\) implies \(\chi U=0\).
Conversely every such \(U\) gives the required
solution and retraction restriction. The two
formulas are inverse, proving
\eqref{fx:eq-retraction-solutions}. Thus uniqueness
in the respective sets is exactly the vanishing
of their displayed annihilator modules.

For the zero-scalar boundary, take \(k=\mathbb Z\),
\(\chi=0\), \(E_i=k\oplus k\), with \(a_i\)
the second inclusion, \(q_i\) the first projection,
and \(\pi_i=0\). The product coordinates give
\(P=k\oplus k\), \(j\) the second inclusion and
\(\Pi=0\). The different map
\(Q(\eta,\zeta)=\eta\) satisfies \(Qj=0\) and
\(\chi Q=0=\pi_1*\pi_2\). Its value on \((1,0)\)
is one, proving it differs from \(\Pi\).
Both maps are \(\chi\)-retractions; the integral
identity alone does not select between them.
All the identities concern the intrinsic tensor
maps already compared in the first proof, so their
scalar extensions obey the same formulas.
\end{proof}

\paragraph{When cancellation suffices.}
\label{fx:par-cancellation}
Over \(\mathbb Z\) with \(\chi=2\) and torsion-free \(L\),
the identity determines \(\Pi\) uniquely. Indeed \(2h=0\)
implies \(h(x)=0\) for each \(x\), even though multiplication
by two need not be onto \(L\). What supplies existence is the
formula on the two summands in \eqref{chi:eq-product-structure}.
This distinction is useful when reading the fraction on
scan~138 \citep[B17]{IVP84135}.

\paragraph{The affine universal-property comparison.}
Theorem~46.5(4) of the compilation, together with its proof on printed
pages~232--233, treats extensions whose quotient is the
base ring and retains a separate linear boundary map
\(\alpha:L_1\otimes L_2\to N\)
\citep[\S46, Theorem~46.5(4), pp.~232--233]{Hua2026}.
For the present functional product, set
\(N=L\) and
\(\alpha=\lambda_1\lambda_2\mathrm{id}_L\), and
restrict \(F(\tau(x_1,x_2))\) to \(q_i(x_i)=1\).
The two boundary calculations in the first proof give
exactly the two affine translation identities in that
theorem. Its unique linear extension is therefore the
same \(F\), since both constructions have the prescribed
values on the affine product and on \(j(L)\).
Conversely those restrictions of \(F\) recover its affine
map and its retained boundary map. This supplies the
actual universal-property comparison at the read scope.
\subsection{Source readings and corrections}
\subsubsection*{Grothendieck: the functional product and both boundary families}
\label{fx:sf-functional-product}
Cote~84 scan~138, handwritten folio~137,
gives the tensor prescription
\[
 \lambda_1\pi_1\otimes f_2+
 \lambda_2f_1\otimes\pi_2-\chi f_1\otimes f_2
\]
and the scalar restriction \(\lambda_1\lambda_2\)
on \(L_1\otimes L_2\). It checks the boundary
containing \(E_1\otimes L_2\) by explicit cancellation.
Scan~136, folio~135, supplies the preceding
functional and mixed formulas
\citep{GrothCote84}.
We check both boundary families as maps on their entire direct sum and give the resulting
unique map of the quotient.

The earlier enlarged reading of the boxed formula
on scan~138 records \(E_1\otimes E_1\)
in the restriction subscript. The same line immediately writes
\([E_1\otimes E_2\to L_1\otimes L_2]\), and the
three displayed tensor maps have that latter domain.
The map on \(E_1\otimes E_2\), together with its
boundary relations, is proved in
Proposition~\ref{fx:prop-functional-descent};
the repeated subscript is an error in the source. The preliminary line on page~136
contains overwritten scalar and argument notation, apparently including \(f_1(x_2)\).
In the corresponding term on~138 the argument
is \(x_1\), as required by the domain of \(f_1\)
\citep[K84-09, S136.1]{IVK84135} and the reading by Claude Opus~5.5 of folios~135--137.

The scalar \(\lambda_i\) is part of the paired data.
The \(\mathbb Z/4\)-module example here exhibits
two different scalars for the same zero functional,
so no unsupported recovery of that scalar is used.

The boundary cancellation and functional prescription
are credited to Grothendieck.
Theorem~46.5(4) of the compilation is proved at its affine quotient-\(k\) scope \citep[pp.~232--233]{Hua2026}. The exact comparison is proved with the boundary map \(\alpha=\lambda_1\lambda_2\mathrm{id}\).
\subsubsection*{Grothendieck: the two coefficients and their signed duality map}
\label{fx:sf-product-signs}
On cote~84 scan~136, handwritten folio~135,
the quotient-linear functional product has coefficient
\(-\chi\), while the kernel-vector expansion at the
bottom has \(+\chi\). The source marks the former
as a surprising sign. Page~138 verifies the
full functional prescription from which it follows
\citep{GrothCote84}.

The boundary calculations prove the
restriction \(-\chi(U_1\otimes U_2)q_P\), and the
quotient relations prove
\(\tau(a_1u_1,a_2u_2)=j(\chi u_1\otimes u_2)\).
For quotient equal to the base ring, we then give the isomorphism \(g_E\), its inverse and endpoint maps, and prove
\[
 g_P(\tau(x_1,x_2))=g_{E_1}(x_1)*g_{E_2}(x_2).
\]
Its kernel map is minus the identity, which carries
the vector coefficient to the functional coefficient
through this precise square. No assumption that
the kernel module is invertible or faithful is
made; retaining the scalar in \(D(E,L)\) makes
the inverse valid in that full scope.

The source coefficients and mixed restrictions are
credited to Grothendieck. 
\subsubsection*{Grothendieck: the integral identity beneath the division notation}
\label{fx:sf-integral-division}
Cote~84 scan~138, handwritten folio~137,
displays the values of \(\pi_1*\pi_2\) on the
tensor-generator and scalar-generator parts, then
writes \((1/\chi)(\pi_1*\pi_2)=\pi\)
\citep{GrothCote84}.
A crossed or overwritten factor in the second
generator line is uncertain; the value \(\chi^2(u_1\otimes u_2)\) follows by a direct calculation.
The final division symbol itself is plainly present.

The proved identity is
\((\pi_1,\chi)*(\pi_2,\chi)=(\chi\Pi,\chi^2)\).
The scalar \(1/\chi\) belongs to the base ring
when \(\chi\) is a unit. The integral equality
also holds for zero divisors and for \(\chi=0\).
Proposition~\ref{fx:prop-integral-retraction}
computes its complete solution sets: differences
are the maps annihilated by \(\chi\), with an
additional factorization through \(q_P\) for
solutions having the prescribed retraction value
on \(j(L)\). Their inverse parameter maps prove
the exact uniqueness criteria. The example over
\(\mathbb Z\) with \(\chi=0\) gives two distinct
such retractions and checks both equations.

The generator formulas and intended product
retraction are credited to Grothendieck. 
\section{The functional coefficient and the complete comparison block}
\label{cbc:sec-comparison-block}

The functional product on cote~84 is followed by a restriction
calculation and by two required boundary equations for a middle
operator \citep[scans~138--142]{GrothCote84}.
We retain the scalar tags in the functional calculation, then
construct the middle operator and both inverse comparison maps.

\begin{proposition}[The coefficient on the two kernel factors]
\label{cbc:prop-functional-restriction}
Let \(0\to L_i\xrightarrow{a_i}E_i\xrightarrow{q_i}R\to0\)
be exact rows over a commutative ring \(R\), with
\(\chi\)-retractions \(\pi_i\). For scalar-tagged
functionals \((f_i,\lambda_i)\), so that
\(f_ia_i=\lambda_i\operatorname{id}_{L_i}\), the functional
product of Proposition~\ref{fx:prop-functional-descent} has
the following two exact restrictions:
\[
 \Phi j=\lambda_1\lambda_2\operatorname{id}_{L_1\otimes L_2},
 \qquad
 \Phi[a_1u_1\otimes a_2u_2,0]
   =\chi\lambda_1\lambda_2(u_1\otimes u_2).
 \tag{1}\label{cbc:eq-two-restrictions}
\]
They agree through
\[
 [a_1u_1\otimes a_2u_2,0]=\chi j(u_1\otimes u_2).
 \tag{2}\label{cbc:eq-restriction-map}
\]
The coefficient in the second restriction is
\(2\chi-\chi=\chi\), over every base ring and without a
condition \(2-\chi=1\).
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{cbc:proof-functional-restriction}
For clarity, the full functional is
\begin{align*}
 \Phi[x_1\otimes x_2,r]
  ={}&\lambda_1\pi_1(x_1)\otimes f_2(x_2)
      +\lambda_2f_1(x_1)\otimes\pi_2(x_2)\\
    &-\chi f_1(x_1)\otimes f_2(x_2)
      +\lambda_1\lambda_2r.
\end{align*}
On the quotient relation involving \(a_1u_1\otimes x_2\),
the first and third terms cancel, leaving
\(\lambda_1\lambda_2u_1\otimes\pi_2(x_2)\).
This is the value on the corresponding included tensor.
The other relation has the same verification with the factors
interchanged. Thus this formula descends and gives the first
identity in (1). For two included input vectors, its three
tensor terms are
\[
 \chi\lambda_1\lambda_2u_1\otimes u_2,\qquad
 \chi\lambda_1\lambda_2u_1\otimes u_2,\qquad
 -\chi\lambda_1\lambda_2u_1\otimes u_2.
\]
Their sum gives the second identity. The quotient relation
itself gives
\([a_1u_1\otimes a_2u_2,0]
=j(u_1\otimes\pi_2a_2u_2)=\chi j(u_1\otimes u_2)\),
proving (2). In particular no injectivity or cancellation of
\(\chi\) is used to pass between the two restrictions.

For an explicit failure of the isolated scalar simplification,
take \(R=\mathbb Z\), \(\chi=2\), \(E_i=R\oplus R\),
\(a_i(u)=(0,u)\), \(q_i(\eta,\zeta)=\eta\),
\(\pi_i(\eta,\zeta)=2\zeta\), and
\(f_i(\eta,\zeta)=\zeta\), with \(\lambda_i=1\).
These maps satisfy all the displayed exact-row and retraction
conditions. On \(a_1(1)\otimes a_2(1)\), the functional
is evaluated in \(R\otimes_RR\simeq R\) by
\(r\otimes s\mapsto rs\), whose inverse is
\(r\mapsto r\otimes1\); tensor balancing verifies both
composites. Its value is \(2+2-2=2\); the coefficient \(2-\chi\) would
give zero. The literal equality \(2-\chi=1\) would here
read \(0=1\). This verifies both the corrected calculation
and the failure of that scalar line within the source's
intended value \(\chi=2\).
\end{proof}

The argument on scan~142 begins \emph{after} the two squares
commute \citep[K84-09, scan~142]{IVK84135}
\citep[SA02-61 and CL-SA02-042]{IVD80134}.
Here is the lifting argument of GPT-6 Astra in ChatGPT Pro mode,
including the obstruction to its use for two arbitrary extensions.

\begin{proposition}[The exact inverse of a strict middle map]
\label{cbc:prop-strict-row-inverse}
For two short exact rows
\[
 0\to L\xrightarrow{a}E\xrightarrow{q}M\to0,\qquad
 0\to L\xrightarrow{a'}E'\xrightarrow{q'}M\to0,
\]
every linear map \(F:E\to E'\) satisfying
\(Fa=a'\) and \(q'F=q\) is an isomorphism.
Its inverse sends \(y\in E'\) to \(x+a\ell\), where
\(q(x)=q'(y)\) and \(y-Fx=a'\ell\).
Once one such \(F\) is given, all strict middle maps are
uniquely
\[
 F_v=F+a'vq,\qquad v\in\operatorname{Hom}_R(M,L),
 \qquad F_v^{-1}=F^{-1}-avq'.
 \tag{3}\label{cbc:eq-strict-map-family}
\]
Matching endpoint modules alone does not provide such a map.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{cbc:proof-strict-row-inverse}
Surjectivity of \(q\) supplies \(x\). The equation
\(q'(y-Fx)=0\) supplies a unique \(\ell\), by exactness
and injectivity of \(a'\). Replacing \(x\) by
\(x+a r\) replaces \(\ell\) by \(\ell-r\), so the
sum \(x+a\ell\) is unchanged. For sums or scalar multiples,
one may choose the corresponding sum or scalar multiple of
the lifts; uniqueness of \(\ell\) then proves linearity.
Applying \(F\) gives \(Fx+a'\ell=y\). On an element
\(F(x)\), choose the lift \(x\) itself, obtaining
\(\ell=0\); the other composite is therefore the identity.

For another strict map \(G\), the difference \(G-F\)
kills \(a(L)\) and has image in \(a'(L)\). Its unique
factorization is \(a'vq\): for \(m\), choose a lift \(x\)
and take the unique \(v(m)\) with
\(a'v(m)=(G-F)x\). The same two facts prove that this
definition is independent of the lift and linear.
Injectivity of \(a'\) and surjectivity of \(q\) give
uniqueness. Conversely every \(v\) gives a strict map.
In multiplying the two formulas in (3), the cross terms
cancel because \(F^{-1}a'=a\) and \(qF^{-1}=q'\);
the remaining quadratic term vanishes by \(qa=0\).
Both products are identities, proving the inverse formula.

Consider now the rows of abelian groups
\[
 0\to\mathbb Z/2\xrightarrow{1\mapsto2}\mathbb Z/4
   \xrightarrow{\bmod2}\mathbb Z/2\to0,
\]
and the split row with middle group \((\mathbb Z/2)^2\),
first-coordinate inclusion and second-coordinate projection.
Every homomorphism from \(\mathbb Z/4\) to this middle
group sends \(2\) to twice the image of \(1\), hence to
zero. A strict map would instead have to send \(2\) to
\((1,0)\). This contradiction proves the asserted failure
of existence with the same endpoints. The inverse theorem
therefore applies to an actual middle map, while the next
theorem constructs that map for the products at issue.
\end{proof}

\subsection{The quotient and pullback products}

Take two split exact rows
\(0\to L_i\xrightarrow{a_i}E_i\xrightarrow{q_i}M_i\to0\)
with \(\chi\)-retractions \(\pi_i\). Set
\[
 B=E_1\otimes E_2,\quad J=L_1\otimes L_2,\quad
 M=M_1\otimes M_2,\quad
 j_0=a_1\otimes a_2,\quad q_B=q_1\otimes q_2.
\]
The split rows make \(j_0\) injective and \(q_B\)
surjective. Put \(C=\ker q_B\), \(K=B/j_0(J)\), and
write \(\nu:B\to K\) for the quotient map.
On \(C\), define \(\rho:C\to J\) by
\[
 \rho(a_1u\otimes x)=u\otimes\pi_2(x),\qquad
 \rho(x\otimes a_2u)=\pi_1(x)\otimes u.
 \tag{4}\label{cbc:eq-boundary-retraction}
\]
These prescriptions agree on their intersection, as verified
in the proof below. Write the quotient product as
\[
 P=(B\oplus J)/\{(c,-\rho c):c\in C\},\qquad
 \Pi_P[z,l]=(\pi_1\otimes\pi_2)z+\chi l.
 \tag{5}\label{cbc:eq-quotient-row}
\]
This is the same quotient as in
Theorem~\ref{chi:thm-product-functors}.

The two triangles on scan~142 prescribe the restriction to \(C\)
and the reduction modulo \(j_0(J)\). We read the two primed
operators as the endomorphisms \(P_i\) below
\citep[first part, \S14]{IVP84168}
\citep[SA02-62--63 and CL-SA02-043--044]{IVD80134}.
The argument of GPT-6 Astra in ChatGPT Pro mode supplies both
triangles. For the relation with the sum over odd subsets in
cote~83, see p.~\pageref{eup:par-switch}.

\begin{theorem}[The middle block and the full strict comparison]
\label{cbc:thm-block-comparison}
Fix \(\gamma\in R\) with \(\gamma\chi=2\). Define
the commuting operators
\[
 P_1=(a_1\pi_1)\otimes\operatorname{id},\qquad
 P_2=\operatorname{id}\otimes(a_2\pi_2),\qquad
 F_{11}=\chi I-P_1-P_2+\gamma P_1P_2.
 \tag{6}\label{cbc:eq-middle-block}
\]
There is a well-defined map \(\omega:M\to K\) specified by
\[
 \omega(q_Bz)=\nu((\chi I-P_1-P_2)z).
 \tag{7}\label{cbc:eq-quotient-section}
\]
Let
\[
 Q=\{(b,m)\in B\oplus M:\nu b=\omega m\},\qquad
 j_Q(l)=(j_0l,0),\qquad q_Q(b,m)=m.
 \tag{8}\label{cbc:eq-pullback-product}
\]
It is a split exact extension of \(M\) by \(J\).
For the complementary input sections \(\omega_i\), it has
the complementary maps
\begin{align*}
 \Omega_Q(m)&=((\omega_1\otimes\omega_2)m,\chi m),\\
 \Pi_Q(b,m)&=j_0^{-1}\bigl(\chi b-(\omega_1\otimes\omega_2)m\bigr).
 \tag{9}\label{cbc:eq-pullback-splitting}
\end{align*}
The inverse in this formula is the inverse from \(j_0(J)\)
to \(J\); its argument belongs to that submodule.

The middle block satisfies both exact boundary equations
\[
 F_{11}|_C=j_0\rho,\qquad
 \nu F_{11}=\omega q_B.
 \tag{10}\label{cbc:eq-both-boundaries}
\]
It induces an isomorphism of \(\chi\)-retracted exact rows,
with identities on both ends,
\[
 \Phi:P\longrightarrow Q,\qquad
 [z,l]\longmapsto(F_{11}z+j_0l,q_Bz).
 \tag{11}\label{cbc:eq-full-comparison}
\]
For \((b,m)\in Q\), its inverse is
\[
 (b,m)\longmapsto
 [z,j_0^{-1}(b-F_{11}z)],\qquad q_Bz=m.
 \tag{12}\label{cbc:eq-comparison-inverse}
\]
This value is independent of the lift \(z\).

The maps are natural for full retraction-preserving row
morphisms, including endpoint changes, and commute with
arbitrary base change. They glue for locally split module
sheaves. The pullback product is canonically identified with
the complementary-coordinate product of
Theorem~\ref{chi:thm-product-functors}; in the coordinates
there, \(\Phi\) is exactly \(T_{\gamma B_0}\), where
\(B_0=b_1\otimes b_2\). Its inverse is
\(T_{-\gamma B_0}\).

For \(\chi=2\), one may take \(\gamma=1\) over every
base ring, and
\[
 F_{11}=I+(I-P_1)(I-P_2).
 \tag{13}\label{cbc:eq-involution-block}
\]
The corresponding input operator
\(\sigma_i=I-a_i\pi_i\) is an involution with endpoint
maps \((-\operatorname{id}_{L_i},\operatorname{id}_{M_i})\).
\end{theorem}

\begin{proof}\leavevmode\phantomsection
\label{cbc:proof-block-comparison}
Choose ordinary splittings \(s_i,p_i\), so that
\(E_i=a_i(L_i)\oplus s_i(M_i)\), and set
\(b_i=\pi_i s_i\). Tensoring these direct sums identifies
\(B\) with the direct sum of
\(J,L_1\otimes M_2,M_1\otimes L_2,M\).
The first three summands form \(C\).
The two prescriptions (4) have the common value \(\chi l\)
on the first summand. On the other two summands they are
\(\operatorname{id}_{L_1}\otimes b_2\) and
\(b_1\otimes\operatorname{id}_{L_2}\), respectively.
This proves existence and uniqueness of \(\rho\), and
also proves that (5) has exactly the relations of the
earlier quotient product. This calculation establishes
the displayed tensor inclusions without assuming that
the endpoint modules are flat.

The operator \(\chi I-P_1-P_2\), evaluated on
\(a_1u\otimes x\), gives \(-a_1u\otimes a_2\pi_2x\).
Its value on \(x\otimes a_2u\) likewise lies in \(j_0(J)\).
It therefore kills \(C\) after applying \(\nu\), proving
the factorization (7) and its uniqueness. In particular
\(Q\) is a well-defined pullback. Its kernel under \(q_Q\)
is exactly \(\{(j_0l,0):l\in J\}\), and surjectivity of
\(\nu\) supplies a lift of every \(\omega(m)\), proving
exactness. An explicit splitting will be given below.

Let \(W=\omega_1\otimes\omega_2:M\to B\).
The input complementary identities give
\[
 Wq_B=(\chi I-P_1)(\chi I-P_2).
 \tag{14}\label{cbc:eq-complement-tensor}
\]
Modulo \(j_0(J)\), the last product is
\(\chi\nu(\chi I-P_1-P_2)\); its \(P_1P_2\)
term has image in \(j_0(J)\). Surjectivity of \(q_B\)
therefore gives \(\nu W=\chi\omega\). This proves that
\(\Omega_Q\) in (9) belongs to \(Q\), and that the
argument of \(j_0^{-1}\) in (9) lies in \(j_0(J)\).
Both maps are linear, and direct substitution gives
\[
 q_Q\Omega_Q=\chi\operatorname{id}_M,\qquad
 \Pi_Qj_Q=\chi\operatorname{id}_J,\qquad
 j_Q\Pi_Q+\Omega_Qq_Q=\chi\operatorname{id}_Q.
\]
Thus (9) gives exactly the asserted complementary pair.

The relations \(\pi_i a_i=\chi\) give
\(P_i^2=\chi P_i\), and the operators commute because
they act on different tensor factors. On
\(a_1u\otimes x\), the first two terms of \(F_{11}\)
cancel and the remaining coefficient is
\(\gamma\chi-1=1\). Hence
\[
 F_{11}(a_1u\otimes x)=a_1u\otimes a_2\pi_2x
    =j_0\rho(a_1u\otimes x).
\]
The same calculation on \(x\otimes a_2u\) gives the other
generator of \(C\), proving the first equation in (10).
The extra term \(\gamma P_1P_2\) has image in \(j_0(J)\),
so (7) proves the second equation. Therefore (11) has values
in \(Q\) and kills every relation \((c,-\rho c)\) of
(5). It maps the included \(l\) to \(j_Q(l)\) and
induces the identity on the quotient \(M\).

For the explicit inverse, the equation \(q_Bz=m\) makes
\(\nu(b-F_{11}z)=\omega m-\omega q_Bz=0\).
There is therefore a unique \(l=j_0^{-1}(b-F_{11}z)\).
Changing \(z\) to \(z+c\), \(c\in C\), changes \(l\)
to \(l-\rho c\); (5) identifies the resulting pairs.
Sums and scalar multiples of lifts show linearity, as in
Proposition~\ref{cbc:prop-strict-row-inverse}. Applying
\(\Phi\) to (12) gives \((b,m)\). Conversely, on an
element \([z,l]\), the lift \(z\) itself in (12) gives
back \([z,l]\). These verify both inverse composites.

There is also full compatibility with the retractions.
By (14) and \(\gamma\chi=2\),
\[
 \chi F_{11}-Wq_B=P_1P_2
      =j_0(\pi_1\otimes\pi_2).
\]
Applying (9) to (11) consequently gives
\(\Pi_Q\Phi[z,l]=(\pi_1\otimes\pi_2)z+\chi l
=\Pi_P[z,l]\). This proves the claimed isomorphism
of the distinguished structures, beyond the two endpoint
squares alone.

To identify the comparison in ordinary coordinates, put
\[
 R_0=\chi(s_1\otimes s_2)
      -(a_1b_1\otimes s_2)-(s_1\otimes a_2b_2):M\to B.
\]
Equation (7) gives \(\nu R_0=\omega\). Hence the maps
\[
 (b,m)\longmapsto(m,j_0^{-1}(b-R_0m)),\qquad
 (m,l)\longmapsto(R_0m+j_0l,m)
 \tag{15}\label{cbc:eq-pullback-coordinates}
\]
are well defined and inverse. In particular they prove split
exactness of \(Q\). The input identity
\(\omega_i=\chi s_i-a_ib_i\) shows
\(\chi R_0-W=-j_0B_0\), so (9) becomes
\(\Pi_Q(m,l)=\chi l-B_0m\).
Furthermore
\(F_{11}(s_1\otimes s_2)=R_0+\gamma j_0B_0\).
Thus (11), composed with (15) and the quotient coordinates
of Theorem~\ref{chi:thm-product-functors}, is precisely
\[
 (m,l)\longmapsto(m,l+\gamma B_0m).
\]
Its inverse subtracts the same term. Under
\(p_i'=p_i-u_iq_i\), one has
\(s_i'=s_i+a_iu_i\), \(b_i'=b_i+\chi u_i\).
Expanding the definition of \(R_0'\) gives
\[
 R_0'=R_0-j_0U,\qquad
 U=b_1\otimes u_2+u_1\otimes b_2+\chi u_1\otimes u_2.
\]
Consequently (15) changes by \(T_U\). These are exactly
the transitions for the complementary-coordinate product,
with the same included and quotient modules and retraction.
The coordinate identities therefore give inverse global
maps between \(Q\) and that product, independent of the
chosen splittings. They identify (11) with the inverse of
the fixed-endpoint translation \(T_{-\gamma B_0}\).

For naturality, let input row morphisms be
\((\alpha_i,\beta_i,\delta_i)\), preserving \(\pi_i\),
and put \(\beta_B=\beta_1\otimes\beta_2\),
\(A=\alpha_1\otimes\alpha_2\),
\(G=\delta_1\otimes\delta_2\).
They satisfy
\[
 P_i'\beta_B=\beta_BP_i,\quad
 \beta_Bj_0=j_0'A,\quad q_B'\beta_B=Gq_B.
\]
Thus \(\beta_B\) descends to a map \(K\to K'\),
and (7) gives its compatibility with \(\omega\).
The resulting \(Q\)-map is \((b,m)\mapsto(\beta_Bb,Gm)\).
The first displayed identity gives
\(F_{11}'\beta_B=\beta_BF_{11}\); together the three
identities show that both routes around the square with
\(\Phi\) send \([z,l]\) to
\((\beta_BF_{11}z+j_0'A l,Gq_Bz)\).
This proves naturality on the actual quotient and pullback
maps. In coordinates the \(Q\)-map has correction
\(-V\), since it agrees with the already identified
complementary-coordinate functor of
Theorem~\ref{chi:thm-product-functors}.

Every construction is preserved under arbitrary base change:
the input split rows remain split; the four direct-sum
tensor components describe \(C\) and \(K\) over the new
ring; (15) identifies \(Q\) with \(M\oplus J\) both
before and after tensoring; and (5) has the quotient
base-change inverse already proved in
Theorem~\ref{chi:thm-product-functors}.
The comparison sends tensors of \((b,m)\) to their
base-changed pair; in (15) its inverse is the ordinary
inverse tensor identification for \(M\oplus J\).
All structural maps are the same tensor formulas, which
proves compatibility, including for nonflat base changes.
For locally split sheaf rows, the constructions are
defined locally by these presentations and agree by the
proved transition and naturality equations. Both inverses
therefore glue as well.

Finally, when \(\chi=2\), expansion gives
\(I+(I-P_1)(I-P_2)=2I-P_1-P_2+P_1P_2\), which is
(6) with \(\gamma=1\). On an input module,
\((I-a_i\pi_i)^2=I-2a_i\pi_i+a_i\pi_i a_i\pi_i=I\).
Its value on \(a_i(L_i)\) is \(-a_i\), and its quotient
map is \(q_i\). This proves the involution and the exact
endpoint signs in (13) over every base ring.
\end{proof}

\paragraph{The tensor pullback on a nonsplit exact row.}
\label{cbc:par-nonsplit}
The local splitting in this construction makes the tensor map
injective; retaining only a \(\chi\)-retraction does
not suffice. Take \(R=\mathbb Z\), \(\chi=2\),
\(\gamma=1\), and both input rows
\[
 0\longrightarrow\mathbb Z/2
 \xrightarrow{1\mapsto2}\mathbb Z/4
 \xrightarrow{\bmod2}\mathbb Z/2\longrightarrow0,
 \qquad \pi_i=\bmod2.
\]
They are exact and \(\pi_i a_i=0=2\operatorname{id}_{\mathbb Z/2}\).
They are nonsplit: a section would send \(1\) to an odd
residue in \(\mathbb Z/4\) annihilated by two, whereas
twice either odd residue is the nonzero class of two.
For \(n=2,4\), the inverse tensor identifications are
\[
 (\mathbb Z/n)\otimes_{\mathbb Z}(\mathbb Z/n)
 \longrightarrow\mathbb Z/n,\quad r\otimes s\longmapsto rs,
 \qquad u\longmapsto u\otimes1.
\]
The maps are independent of integer representatives; balancing
gives \(r\otimes s=rs\otimes1\), proving both composites.
Under them, \(B=\mathbb Z/4\), \(J=M=\mathbb Z/2\),
\(q_B\) is reduction modulo two, and
\(j_0(1)=2\otimes2=0\). Also \(C=2\mathbb Z/4\)
and \(\rho(2)=1\), as the two boundary prescriptions
both show. The quotient product has inverse maps
\[
 P=(\mathbb Z/4\oplus\mathbb Z/2)/\langle(2,-1)\rangle
 \longrightarrow\mathbb Z/4,\quad[b,l]\longmapsto b+2l,
 \qquad b\longmapsto[b,0].
\]
The defining relation maps to zero, and
\([2l,0]=[0,l]\) proves the inverse identity. Its included
\(J\) is therefore the nonzero subgroup \(2\mathbb Z/4\).

The tensor pullback formula (8), used with these
same data, has \(K=B\), \(\nu=\operatorname{id}\) and
\(\omega(m)=2m\). It is the graph of that map and has
inverse identifications
\[
 Q\longrightarrow\mathbb Z/2,\quad(2m,m)\longmapsto m,
 \qquad m\longmapsto(2m,m).
\]
Its map \(j_Q\) is zero, so it is not an extension of
\(M\) by the displayed nonzero \(J\). Each \(P_i\)
is multiplication by two, hence \(F_{11}=2I\) on
\(\mathbb Z/4\). Both equations (10) still hold:
\(F_{11}\) kills \(C\), as does \(j_0\rho\), and
\(\nu F_{11}=\omega q_B\). But (11), under the inverse
identifications above, is exactly reduction
\(\mathbb Z/4\to\mathbb Z/2\). It kills the nonzero
included kernel and cannot be an isomorphism. The failed
tensor inclusion and target exactness explain the kernel
of this specific comparison map.
\subsection{Source readings and corrections}
\subsubsection*{The coefficient on the two input kernels}
\label{cbc:sf-functional-restriction}
Cote~84, scan~138 (folio~137), gives the live
functional-product formula and its scalar value on the
included tensor. Scan~140 (folio~139) evaluates
the same formula on two input kernel vectors. Its complete
expression has coefficient \(2\chi-\chi\), followed
below by the isolated literal line \(2-\chi=1\).

An earlier line on~140 supplies a useful way to obtain an
ordinary retraction on the product. If \(p_i a_i=1\),
subtract the product of the two section components
\(x_i-a_ip_i(x_i)\) from \(\tau(x_1,x_2)\).
Bilinearity and the mixed relations give \(j\) applied to
\[
  \pi_1(x_1)\otimes p_2(x_2)+p_1(x_1)\otimes\pi_2(x_2)
           -\chi p_1(x_1)\otimes p_2(x_2).
\]
This is \eqref{fx:eq-functional-tensor} with \(f_i=p_i\)
and \(\lambda_i=1\). The next attempt on the sheet, with
an overall factor \(\chi\), is crossed out. Nothing here
requires \(\pi_i=\chi p_i\)
as in \citep[B18--B19]{IVP84135} and in the reading by Claude Opus~5.5 of folio~139.

Proposition~\ref{cbc:prop-functional-restriction} gives
the corrected computation and the exact map between the
two restrictions: the tensor of the input inclusions
maps to \(\chi\) times the included output tensor.
Thus the calculation requires no cancellation of
\(\chi\) and no condition \(\chi=1\). Its integral
example at \(\chi=2\) checks every input map and
distinguishes \(2\chi-\chi\) from \(2-\chi\). The functional-product construction itself is
proved in Proposition~\ref{fx:prop-functional-descent}.
The restriction verification, explicit example and
original-image comparison here are by GPT-6 Astra
(OpenAI), ChatGPT Pro mode.

\subsubsection*{What the strict-row isomorphism argument establishes}
\label{cbc:sf-strict-row-inverse}
scan~142 (folio~141) explicitly begins its
isomorphism conclusion after supposing the middle block
has been defined and the remaining squares commute.
It then observes that the resulting map induces
identities on both endpoints.

Proposition~\ref{cbc:prop-strict-row-inverse} supplies
the inverse by actual lifts and verifies independence,
linearity and both composites. It also identifies all
strict maps by their unique \(\operatorname{Hom}(M,L)\)
correction, with explicit inverses. The two displayed
abelian-group rows show that equal endpoints alone do
not construct a middle map. The next theorem constructs
the required block for the quotient and pullback
products, so its use of the isomorphism argument rests
on both verified boundary equations. These proofs and
the exact comparison example are by GPT-6 Astra
(OpenAI), ChatGPT Pro mode.

\subsubsection*{The proposed block and its later barred expression}
\label{cbc:sf-middle-block}
scan~142 states the two required composites
of \(F_{11}\), then boxes the operator with the
relation \(\gamma\chi=2\). It specializes to
\(\chi=2,\gamma=1\), writing the result through
\(\bar x_i=x_i-\pi_i(x_i)\). In scan~152
(folio~151), the expanded operator remains present,
while its final barred-tensor expression is crossed
out. scan~156 (folio~155) expands that
expression again and restores
\(x_1\otimes x_2+\bar x_1\otimes\bar x_2\).
This describes the precise location of the cancellation;
it does not treat the whole operator on scan~152 as
deleted. Compare \citet[K84-10, A152, A156 and M156a--c]{IVK84135}
and \citet[CL-SA02-043 and 233, SA02-219]{IVD80134}.
The subsequent opening brace on scan~156 is unfinished.
The scalar question below it is treated on
p.~\pageref{sca:par-fourth-column}.

Theorem~\ref{cbc:thm-block-comparison} defines every
operator and tensor boundary map with its domain and
codomain. It proves both required equations, constructs
the induced map from the quotient product to the
pullback product, and supplies its inverse. The
retraction calculation proves preservation of the
distinguished structure as well. Split-coordinate
inverse maps identify the pullback with the
complementary-coordinate product; the comparison is
exactly \(T_{\gamma B_0}\), with inverse
\(T_{-\gamma B_0}\). This gives the actual relationship
to the fixed-endpoint translation, including its
signs, naturality, gluing and arbitrary base changes.

The theorem is stated for split rows and their locally
split sheaf versions, with arbitrary endpoint modules;
the tensor inclusions used in the proof are verified
in that scope. At \(\chi=2\), its choice
\(\gamma=1\) works over every base ring. The full
proof also gives a nonsplit \(\mathbb Z/4\) example:
both operator boundary equations hold, but the tensor
inclusion is zero and the proposed comparison becomes
reduction modulo two. This identifies the exact failure
when only the \(\chi\)-retraction is retained. The
boundary verification, quotient--pullback comparison,
inverse formulas and original-image comparison here
are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\section{Involutions, modulewise division by two, and product morphisms}
\label{io:sec-involutions-products}

Let \(k\) be a commutative ring and let
\begin{equation}\label{io:eq-row}
 0\longrightarrow L\xrightarrow{a}E\xrightarrow{q}M
 \longrightarrow0
\end{equation}
be an exact row of \(k\)-modules. No splitting or
finiteness is assumed in the first result.
For a module \(N\), write \(2_N\) for multiplication
by two and \(N[2]=\ker(2_N)\).

\begin{theorem}[Two-retractions and their exact fixed modules]
\label{io:thm-two-retractions}
The maps \(\pi:E\to L\) satisfying
\(\pi a=2\mathrm{id}_L\) correspond bijectively to
the endomorphisms \(\sigma:E\to E\) satisfying
\(\sigma a=-a\) and \(q\sigma=q\). The correspondence
and its inverse are
\begin{equation}\label{io:eq-correspondence}
 \sigma=\mathrm{id}_E-a\pi,\qquad
 \pi=a^{-1}(\mathrm{id}_E-\sigma),
\end{equation}
where \(a^{-1}\) is defined on \(\ker q=\operatorname{im}a\).
Every such \(\sigma\) is an involution. A full
morphism of exact rows preserves \(\pi\) exactly
when it intertwines \(\sigma\).

Let \(\omega:M\to E\) be the unique map determined by
\begin{equation}\label{io:eq-complement}
 a\pi+\omega q=2\mathrm{id}_E .
\end{equation}
It satisfies \(q\omega=2\mathrm{id}_M\) and
\(\pi\omega=0\). There are the following two
modulewise splitting statements.

\begin{enumerate}
\item When \(2_L\) is an automorphism, set
\(p=2_L^{-1}\pi\), and let \(s:M\to E\) be the
unique map satisfying \(sq=\mathrm{id}_E-ap\).
The mutually inverse maps
\[
 \begin{gathered}
 L\oplus M\longrightarrow E,\quad(l,m)\longmapsto a(l)+s(m),
 \\
 E\longrightarrow L\oplus M,\quad x\longmapsto(p(x),q(x))
 \end{gathered}
\]
identify \(\pi\) with \((l,m)\mapsto2l\) and
\(\sigma\) with \((l,m)\mapsto(-l,m)\). They give
\[
 E^\sigma=s(M),\qquad
 \operatorname{im}(1+\sigma)=s(2M).
\]
Thus these two submodules are equal exactly when
\(2M=M\).
\item When \(2_M\) is an automorphism, set
\(s=\omega 2_M^{-1}\), and define \(p\) by
\(ap=\mathrm{id}_E-sq\).
The same displayed maps are inverse and give the
same formulas for \(\pi\) and \(\sigma\), while
\[
 E^\sigma=a(L[2])\oplus s(M),\qquad
 \operatorname{im}(1+\sigma)=s(M).
\]
Here equality holds exactly when \(L[2]=0\).
\end{enumerate}
When both multiplication maps are invertible, the
two splittings coincide.

For \(M=k\), put \(T=\omega(1)\). Then
\(q(T)=2\) and \(\sigma=Tq-\mathrm{id}_E\).
In the first splitting, \(e_0=s(1)\) is the unique
element with \(q(e_0)=1\) and \(2e_0=T\).
The split-row maps commute with arbitrary extension
of scalars. The induced comparisons on fixed
modules and norm images are the actual maps
specified below; their torsion and image terms
are not presumed to commute isomorphically with
every tensor extension.
\end{theorem}
\sourcecredit{Grothendieck relates two-retractions to
involutions on cote~84 scans~81, 82 and~142,
with the conjugation calculation continued on~150
\citep{GrothCote84}. For the modulewise hypothesis see the example
of GPT-6.2 Astra \citep[K84-05, M3]{IVK84135} and its discussion
by ChatGPT Pro \citep[D17-6103]{IVD80134}. The two splittings
and their comparison on full row maps are due here to
GPT-6 Astra (OpenAI), ChatGPT Pro mode.}

\begin{proof}\leavevmode\phantomsection
\label{io:thm-two-retractions:proof}
From \(\pi a=2\mathrm{id}_L\) one gets
\((a\pi)^2=2a\pi\), hence
\((1-a\pi)^2=1\). Also
\((1-a\pi)a=-a\) and \(q(1-a\pi)=q\).
Conversely \(q(1-\sigma)=0\), so exactness and
injectivity of \(a\) give the unique linear map
\(\pi\) in \eqref{io:eq-correspondence}. On \(L\),
\[
 a\pi a=(1-\sigma)a=2a,
\]
and cancellation of \(a\) gives \(\pi a=2\).
The two constructions plainly recover the starting
endomorphism and retraction. In particular the
endpoint conditions themselves imply the involution
identity; no separate involution assumption is needed.

For a full row morphism \((u,F,v)\), so that
\(Fa=a'u\) and \(q'F=vq\), one has the exact identity
\[
 a'(\pi'F-u\pi)=F\sigma-\sigma'F.
 \tag{1}
\]
Injectivity of \(a'\) proves the stated equivalence.
Compositions and identity morphisms are unchanged by
these correspondences, so they also give an isomorphism
between the two categories with the full row maps.

The endomorphism \(2\mathrm{id}_E-a\pi\) kills
\(\operatorname{im}a\); it therefore factors uniquely
through the surjection \(q\), giving \(\omega\).
Applying \(q\) to \eqref{io:eq-complement} gives
\(q\omega q=2q\), hence \(q\omega=2\).
Applying \(\pi\) gives
\(\pi\omega q=2\pi-\pi a\pi=0\), hence
\(\pi\omega=0\).

Suppose first that \(2_L\) is invertible.
Then \(pa=1\), and \(1-ap\) kills \(a(L)\).
Its factor \(s\) through \(q\) satisfies \(qs=1\)
and \(ps=0\), since both identities hold after
composition with the surjective \(q\).
Consequently
\[
 (p,q)(a(l)+s(m))=(l,m),\qquad
 ap+sq=\mathrm{id}_E .
 \tag{2}
\]
Moreover \(\pi=2p\), so the transported involution
is \((-1,1)\). In these coordinates
\[
 \ker(1-\sigma)=L[2]\oplus M,\qquad
 \operatorname{im}(1+\sigma)=0\oplus2M.
 \tag{3}
\]
Here \(L[2]=0\), proving the first case, including
the stated equivalence for equality of submodules.
The complementary map is \(\omega=2s\), because
both maps have the same composite with \(q\).

Suppose instead that \(2_M\) is invertible.
The map \(s=\omega2_M^{-1}\) has \(qs=1\) and
\(\pi s=0\). Thus \(1-sq\) has image in \(\ker q\),
and injectivity of \(a\) defines \(p\) with
\(ap=1-sq\). One obtains \(pa=1\), \(ps=0\)
and the two identities (2). Every \(x\) has the
decomposition \(a(px)+s(qx)\); evaluating \(\pi\)
shows \(\pi x=2px\). Formula (3) follows again.
Now \(2M=M\), giving the second assertion.
If \(2_L\) is also invertible, \(\pi=2p\) forces
\(p=2_L^{-1}\pi\), and then \(sq=1-ap\) forces
the same \(s\) in both constructions.

For \(M=k\), linearity gives \(\omega(m)=mT\).
Equation \eqref{io:eq-complement} gives
\(1-a\pi=\omega q-1=Tq-1\).
The first splitting has \(2s(1)=T\).
Any other lift of \(1\) is \(s(1)+a(l)\);
its double equals \(T\) precisely when \(2l=0\).
The injectivity of \(2_L\) proves uniqueness.

For clarity, invertibility of two on \(L\) is
strictly weaker than two being a unit in the base
ring, with the following exact example. Take
\[
 \begin{gathered}
 k=\mathbb Z,\quad L=\mathbb Z[1/2],\quad
 E=L\oplus\mathbb Z,\\
 a(l)=(l,0),\quad q(l,m)=m,\quad \pi(l,m)=2l .
 \end{gathered}
 \tag{4}
\]
Multiplication by two on \(L\) has inverse
\(l\mapsto l/2\), while no integer is an inverse
of two in \(k\). The resulting involution is
\((-l,m)\), its fixed module is \(0\oplus\mathbb Z\),
and its norm image is \(0\oplus2\mathbb Z\).
Also, for \(L=0\), \(E=M=\mathbb Z\) and
\(\sigma=1\), the fixed module is \(\mathbb Z\)
and the norm image is \(2\mathbb Z\).
In this last example \(\operatorname{im}(1+\sigma)=2E\)
holds exactly; the failed equality is with \(E^\sigma\).

Let \(S\) be a commutative \(k\)-algebra. The
explicit tensor comparison
\[
 (L\oplus M)\otimes_kS
   \longrightarrow (L\otimes_kS)\oplus(M\otimes_kS),
 \quad (l,m)\otimes r\longmapsto(l\otimes r,m\otimes r)
 \tag{5}
\]
has inverse given by the sum of the two inclusions.
Tensoring the two identities (2) therefore gives
mutually inverse split-row maps over \(S\), without
a flatness assumption. An inverse of \(2_L\) or
\(2_M\) tensors to the corresponding inverse.
Equations \eqref{io:eq-correspondence} and
\eqref{io:eq-complement} tensor to the same formulas.
This proves the claimed scalar compatibility.
In the first case, the invariant comparison
\(E^\sigma\otimes_kS\to(E\otimes_kS)^{\sigma_S}\)
is the isomorphism \(s(M)\otimes_kS\simeq s_S(M\otimes_kS)\).
The norm-image comparison is, in the same
coordinates, the natural map
\[
 (2M)\otimes_kS\longrightarrow2(M\otimes_kS),
 \qquad (2m)\otimes r\longmapsto2(m\otimes r).
 \tag{5a}
\]
It is surjective, but need not be injective:
for \(M=\mathbb Z\), \(S=\mathbb F_2\), the
domain is \(\mathbb F_2\) by the isomorphism
\(\mathbb Z\to2\mathbb Z,\ n\mapsto2n\),
whereas the target is zero.
In the second case the norm-image comparison
is \(s(M)\otimes S\simeq s_S(M\otimes S)\);
the invariant comparison is
\[
 (L[2]\otimes_kS)\oplus(M\otimes_kS)
 \longrightarrow
 (L\otimes_kS)[2]\oplus(M\otimes_kS),
 \tag{5b}
\]
with first component induced by \(L[2]\to L\)
and second component the identity.
Its first component need not be an isomorphism:
for \(L=\mathbb Z\), \(M=0\) and \(S=\mathbb F_2\)
it is \(0\to\mathbb F_2\). These comparisons
follow by tensoring the actual inclusions and
using the already proved split coordinates.
For a general nonsplit row the formulas remain
identities between the tensored maps; no assertion
of left exactness after arbitrary tensoring is
needed for that statement.
\end{proof}

The source's quotient-\(k\) category comparison has
the following complete form. Let the objects be
rows \eqref{io:eq-row} with \(M=k\), a two-retraction
\(\pi\), and invertible \(2_L\); morphisms are full
row maps preserving \(\pi\) and inducing
\(\mathrm{id}_k\) on the quotient.
The functor \(E\mapsto L\) is equivalent to the
category of modules on which two acts invertibly.
Its inverse sends
\[
 L\longmapsto
 \bigl(L\oplus k,\ a(l)=(l,0),\
 q(l,m)=m,\ \pi(l,m)=2l\bigr).
 \tag{6}
\]
The comparison maps are exactly (2).
For a compatible morphism with kernel map \(u\),
equation (1) and the uniqueness of \(p,s\) give
\(p'F=up\) and \(Fs=s'\). Its matrix is consequently
\[
 (l,m)\longmapsto(u(l),m).
 \tag{7}
\]
Conversely every \(u\) gives this full row morphism.
These formulas verify both inverse functors and
their natural comparison maps, including
compositions.

For the product of two such rows, the split
coordinates of Theorem~\ref{chi:thm-product-functors}
give
\[
 P\simeq k\oplus(L_1\otimes_kL_2),\qquad
 \Pi(\eta,\zeta)=2\zeta .
 \tag{8}
\]
Indeed the canonical sections have
\(\pi_i s_i=0\), so their two cross terms vanish.
An inverse of two on \(L_1\otimes L_2\) is
\(2_{L_1}^{-1}\otimes\mathrm{id}_{L_2}\);
balancedness of the tensor product proves both
compositions are the identity.
The canonical quotient lift in (8) is
\([s_1(1)\otimes s_2(1),0]\), and a pair of maps
(7) induces \(\mathrm{id}_k\oplus(u_1\otimes u_2)\).
Thus the product corresponds to the actual tensor
product of the kernels, with the displayed
comparison maps. Associativity is the usual reassociation
on pure tensors. Formula (5) and
\[
 ((l_1\otimes l_2)\otimes r)
 \longleftrightarrow
 (l_1\otimes1)\otimes_S(l_2\otimes r)
\]
give its arbitrary scalar comparison and inverse.

\paragraph{The unit when only the kernels admit division by two.}
\label{io:par-unit-two}
The tensor unit in this category of kernels is \(k[1/2]\).
Indeed \(l\mapsto 2_L^{-1}l\) gives the action of \(1/2\),
by the universal property of localization
\citep[Tag~00CM]{Stacks}. Multiplication
\(k[1/2]\otimes_k L\to L\) has inverse \(l\mapsto1\otimes l\).
For \(a/2^n\otimes l\), write \(l=2^nl'\) and transfer
\(2^n\) across the tensor sign to verify the other composite.
The right unit map is given by the same calculation.
The triangle identity on \(L_1\otimes k[1/2]\otimes L_2\)
follows by moving the numerator and the power of two in this
way. Under (6) use the row with kernel \(k[1/2]\) and
\(\pi(l,m)=2l\). The unit of the ambient extension category
has kernel \(k\) and belongs to this subcategory only if
\(2\) is a unit in \(k\).

For later use the exact square defect at general \(\chi\) is also worth retaining. If
\(\pi a=\chi\mathrm{id}_L\), then
\begin{equation}\label{io:eq-square-defect}
 (\mathrm{id}-a\pi)^2-\mathrm{id}
      =(\chi-2)a\pi,\qquad
 \pi(x-a\pi x)=(1-\chi)\pi x .
\end{equation}
These identities follow by \((a\pi)^2=\chi a\pi\).
The contribution of the subtracted last term in
\((x-a\pi x)-a\pi(x-a\pi x)\) is therefore
\((\chi-1)a\pi x\). This distinguishes the
subexpression from its signed contribution and
recovers double conjugation at \(\chi=2\).

\subsection{The exact obstruction to a prescribed product map}
\label{io:subsec-product-obstruction}

Take split rows
\(0\to L_i\xrightarrow{a_i}E_i\xrightarrow{q_i}M_i\to0\)
with \(\pi_i a_i=\chi\mathrm{id}\), and use the
product \(P\), injection \(j\), quotient \(q_P\)
and retraction \(\Pi\) of
\eqref{fx:eq-product}. An endomorphism \(f_i:E_i\to E_i\)
preserving \(a_i(L_i)\) induces
\(\alpha_i:L_i\to L_i\) and
\(\gamma_i:M_i\to M_i\). Put
\[
 \delta_i=\pi_i f_i-\alpha_i\pi_i:E_i\longrightarrow L_i.
\]

\begin{proposition}[The two tensor defects]
\label{io:prop-product-defect}
The prescribed map on generators
\begin{equation}\label{io:eq-prescribed-product}
 [z,l]\longmapsto
 [\, (f_1\otimes f_2)z,\,
          (\alpha_1\otimes\alpha_2)l\,]
\end{equation}
is a well-defined endomorphism of \(P\) exactly when
\begin{equation}\label{io:eq-defects}
 \alpha_1\otimes\delta_2=0
       \quad\text{on }L_1\otimes E_2,\qquad
 \delta_1\otimes\alpha_2=0
       \quad\text{on }E_1\otimes L_2.
\end{equation}
Its endpoint maps are \(\alpha_1\otimes\alpha_2\)
and \(\gamma_1\otimes\gamma_2\).
When the two \(\delta_i\) vanish, it also preserves
\(\Pi\), and this construction respects full row
maps, composition and inverses.

For a particular pair, the vanishing of the
individual \(\delta_i\) is not forced by
\eqref{io:eq-defects}: the zero second endomorphism
always gives the zero product. For a fixed first
endomorphism, the prescription works with every
compatible partner only if \(\delta_1=0\).
Submodule preservation alone fails to imply descent,
already for a shear of a two-dimensional vector
space over any nonzero field.
\end{proposition}
\sourcecredit{Cote~84 scan~144 proposes
the map induced by submodule-preserving endomorphisms
and writes its mixed-boundary comparison
\citep{GrothCote84}.
}

\begin{proof}\leavevmode\phantomsection
\label{io:prop-product-defect:proof}
The first relation of the defining quotient is
\((a_1u\otimes x,-u\otimes\pi_2x)\).
Its image under the map on the two summands
of \eqref{io:eq-prescribed-product} represents
\[
 \begin{aligned}
 &[a_1\alpha_1u\otimes f_2x,
             -\alpha_1u\otimes\alpha_2\pi_2x]\\
 &\hspace{12mm}
 =j\bigl(\alpha_1u\otimes
                (\pi_2f_2-\alpha_2\pi_2)x\bigr).
 \end{aligned}
 \tag{9}
\]
The second family similarly represents
\[
 j\bigl((\pi_1f_1-\alpha_1\pi_1)x\otimes\alpha_2v\bigr).
 \tag{10}
\]
The injection \(j\) in the split product row is
injective. Consequently both entire families are
killed exactly when \eqref{io:eq-defects} holds.
Their images generate the relation submodule,
so (9)--(10) prove necessity and sufficiency,
including all linear combinations of relations.

On \(j(l)\), the descended map gives
\(j((\alpha_1\otimes\alpha_2)l)\).
On the quotient, the equality
\((q_1f_1)\otimes(q_2f_2)
 =(\gamma_1q_1)\otimes(\gamma_2q_2)\)
gives the claimed endpoint map.
When both defects vanish,
\[
 \begin{aligned}
 \Pi F[z,l]
  &=(\pi_1 f_1\otimes\pi_2 f_2)z
                      +\chi(\alpha_1\otimes\alpha_2)l\\
  &=(\alpha_1\otimes\alpha_2)
                       \bigl((\pi_1\otimes\pi_2)z+\chi l\bigr).
 \end{aligned}
 \tag{11}
\]
The same formulas apply to full maps between two
pairs of rows. Identity maps induce the identity;
two successive maps multiply their tensor
components, giving the product of the composites.
When each full row map is an isomorphism its
inverse also preserves the retraction, and the
product inverse is obtained by tensoring those
inverse maps in \eqref{io:eq-prescribed-product}.
The two inverse composites are the identity on
each generator summand, hence on \(P\).

If \(f_2=0\), then \(\alpha_2=0=\delta_2\);
both tensor defects vanish regardless of
\(\delta_1\), and \eqref{io:eq-prescribed-product}
is the zero map. For the universal-partner
assertion take the split exact row
\[
 0\longrightarrow k\xrightarrow{\mathrm{id}}k
       \longrightarrow0\longrightarrow0,\quad
 \pi_2=\chi\mathrm{id}_k,\quad f_2=\mathrm{id}_k .
 \tag{12}
\]
It has \(\alpha_2=\mathrm{id}\) and \(\delta_2=0\).
The second condition in \eqref{io:eq-defects}
is now \(\delta_1\otimes\mathrm{id}_k=0\).
Under \(E_1\otimes k\to E_1\), \(x\otimes r\mapsto rx\),
and the analogous map for \(L_1\), with inverses
\(x\mapsto x\otimes1\), this is exactly
\(\delta_1=0\).

For the asserted counterexample, take any nonzero
field \(k\), put \(\chi=1\), and let
\[
 E_i=km_i\oplus kl_i,\quad
 L_i=kl_i,\quad q_i(m_i)=1,\ q_i(l_i)=0,\quad
 \pi_i(m_i)=0,\ \pi_i(l_i)=l_i .
 \tag{13}
\]
The inclusion \(a_i\) is understood. Let
\(f_1(m_1)=m_1+l_1\), \(f_1(l_1)=l_1\),
and \(f_2=\mathrm{id}\). These maps preserve the
kernel subspaces; the first has inverse
\(m_1\mapsto m_1-l_1,\ l_1\mapsto l_1\).
Nevertheless the relation
\(\tau(m_1,l_2)=j(\pi_1m_1\otimes l_2)=0\)
would be mapped to
\[
 \tau(m_1+l_1,l_2)=j(l_1\otimes l_2)\ne0.
 \tag{14}
\]
To see the last inequality by actual coordinates,
the split-product isomorphism is
\[
 [(r_1m_1+s_1l_1)\otimes(r_2m_2+s_2l_2),
                        t(l_1\otimes l_2)]
       \longmapsto(r_1r_2,s_1s_2+t)\in k^2.
 \tag{15}
\]
Its inverse sends \((r,s)\) to
\([r(m_1\otimes m_2),s(l_1\otimes l_2)]\).
The two mixed relations prove these are inverse;
in particular \(j(l_1\otimes l_2)\) has
coordinates \((0,1)\), which is nonzero.

Finally the maps on tensor products under a
scalar extension \(k\to S\) are
\[
 ((x_1\otimes x_2)\otimes r)
 \longmapsto (x_1\otimes1)\otimes_S(x_2\otimes r),
 \qquad
 (x_1\otimes r)\otimes_S(x_2\otimes s)
 \longmapsto(x_1\otimes x_2)\otimes rs.
 \tag{16}
\]
They are inverse by the balancing relations.
They send the two quotient relation families
to the corresponding families over \(S\),
so induce inverse product comparisons.
Equations (9)--(11) commute with them. Thus
every descent and compatible product map
constructed here remains such a map after
arbitrary scalar extension. No converse from
vanishing after a nonfaithful scalar extension
is asserted.
\end{proof}

\paragraph{When the endomorphism takes values in the kernel.}
\label{io:par-scalar-defect}
Near the foot of scan~144 the arrows change. Grothendieck
now draws maps \(f_i:E_i\to L_i\)
\citep[folio~143]{GrothCote84}. Suppose
\(f_i a_i=\lambda_i\mathrm{id}_{L_i}\). Use \(a_i f_i\)
as the endomorphism in Proposition~\ref{io:prop-product-defect}.
Its restriction has coefficient \(\lambda_i\) and its defect is
\[
 \delta_i=\chi f_i-\lambda_i\pi_i=-d_iq_i,
\]
with \(d_i\) as in Proposition~\ref{fx:prop-sign-duality}.
Thus the last line of the sheet, \(\lambda_1\pi_1=\chi f_1\),
asks for the first defect to vanish
\citep[B23--B25]{IVP84135}
\citep[SA02-64, 66]{IVD80134}. It is the condition for
\(f_1\) to map the first row to the row with middle term and
kernel both \(L_1\), inclusion the identity and retraction
\(\chi\,\mathrm{id}_{L_1}\), using \(\lambda_1\mathrm{id}\)
on kernels and zero on quotients.

If both defects vanish, the induced endomorphism of \(P\)
is \(j\) composed with the functional product. Indeed, on
\(\tau(x_1,x_2)\) the two positive terms of
\eqref{fx:eq-functional-tensor} each give
\(\chi f_1(x_1)\otimes f_2(x_2)\). Subtracting the third copy
leaves exactly the coefficient of
\(\tau(a_1 f_1(x_1),a_2 f_2(x_2))\) in
\eqref{fx:eq-kernel-product}. On \(j(L)\) both maps act
by \(\lambda_1\lambda_2\).

For a fixed pair the weaker conditions \eqref{io:eq-defects}
suffice for descent alone. Take \(k=\mathbb Z\), \(\chi=1\),
\(E_i=k\oplus k\), \(q_i\) the first projection, \(a_i\) the
second inclusion and \(\pi_i\) the second projection.
Use \(L_i=M_i=k\) and \(f_i=q_i\). Then \(\lambda_i=0\),
so both tensor defects vanish while \(\delta_i=q_i\).
At the product of the two vectors \((1,0)\), the endomorphism
gives \(j(1)\), whereas the functional product followed by
\(j\) gives \(j(-1)\), by \eqref{fx:eq-zero-scalar-product}.
Here \(1\otimes1\) is identified with \(1\). The two signs on
scan~136 can thus both be seen on one product row.

\sourcecredit{The question of the last scalar condition
comes from the notes of GPT-6 Astra in ChatGPT Pro mode
\citep[B25]{IVP84135}. The comparison on the two generating
summands and the example are by GPT-6.3 Astra (OpenAI),
effort Ultra.}
\subsection{Source readings and corrections}
\subsubsection*{Grothendieck: division by two on a module and the norm image}
\label{io:sf-two-retractions}
Cote~84 scan~81, folio~80, displays the
fixed-module and norm-image comparison
\[
 E_0=E^\sigma=\ker(1-\sigma)=\operatorname{im}(1+\sigma).
\]
The inserted weakening says, literally,
\emph{plus gén. si \(2\,\mathrm{id}_M\) est inv.}
The displayed exact row on that page uses \(L\)
for its kernel; the role of the inserted \(M\) is left as written. Scan~82,
folio~81, discusses torsors for modules on which
two is invertible. Scan~142, folio~141,
places the retraction/involution correspondence
after the box \(\chi=2\)
\citep{GrothCote84}.

Theorem~\ref{io:thm-two-retractions} supplies
two completely typed versions, one for
invertibility on \(L\) and one for invertibility
on the quotient \(M\), with their different
fixed-module formulas and exact agreement
criterion. Its quotient-\(k\) category maps
recover the torsor comparison, and its product
maps identify the tensor product of kernels.
The example \(L=\mathbb Z[1/2]\), \(M=\mathbb Z\)
proves that the kernel-module hypothesis does
not require two to be a unit of the base ring.

The case \(L=0\), \(E=\mathbb Z\), \(\sigma=\mathrm{id}\) tests the norm image. In that example,
\[
 E^\sigma=\mathbb Z,\qquad
 \operatorname{im}(1+\sigma)=2\mathbb Z=2E.
\]
This is the distinction in the second reading
\citep[K84-05, M3]{IVK84135}. For a comparison with \(2E\)
itself, take the nonzero kernel in (4) of the proof.
Then \(2E=\mathbb Z[1/2]\oplus2\mathbb Z\), whereas
\(\operatorname{im}(1+\sigma)=0\oplus2\mathbb Z\).

Scan~150, folio~149, writes the
double-conjugation calculation and the visible
annotation \(-\pi(x)+\chi\pi(x)\) below its
subtracted \(\pi\)-term. The extent of that
annotation relative to the preceding minus
sign is not treated as an additional determined
source error. Equation~\eqref{io:eq-square-defect}
prints both typed formulas:
\(\pi(x-a\pi x)=(1-\chi)\pi x\), and its
negative contribution \((\chi-1)a\pi x\)
in \(E\). Adding the latter to \(x-a\pi x\)
gives \(x+(\chi-2)a\pi x\), hence \(x\) when \(\chi=2\)
\citep[84P09 and R84-47]{IVD80134}.

The source is pages~81, 82, 142 and~150. Overwritten symbols and the role of \(M\)
in the inserted qualification remain literally
bounded by the observations above. 
\subsubsection*{Grothendieck: submodule-preserving maps and product descent}
\label{io:sf-product-morphisms}
The opening of cote~84 scan~144,
folio~143, starts with endomorphisms of \(E_i\)
preserving \(L_i\), and proposes their tensor
map on the product. The same page tests the
mixed term containing \(E_1\otimes L_2\)
and compares the image of \(\pi_1(x_1)\)
with the retraction of the image
\citep{GrothCote84}.
Restriction labels \(u'_i\), \(u_i^!\) or
\(f_i^!\), overwritten arguments and some
product signs remain uncertain in the
working notation. They are not substituted
for additional compatibility assumptions.

Proposition~\ref{io:prop-product-defect}
evaluates the proposed map on both entire
relation families. Its necessary and
sufficient conditions are
\(\alpha_1\otimes\delta_2=0\) and
\(\delta_1\otimes\alpha_2=0\).
In particular compatible retractions suffice,
but a zero partner also gives a product
map when the other individual defect is
nonzero. The stronger necessity assertion
is proved with its exact universal-partner
quantifier.
The shear example proves failure of descent
from submodule preservation alone by an
explicit nonzero class in the split product.

The mixed-boundary proposal is credited to Grothendieck.
Compare the shear in \citep[B24]{IVP84135} and
\citep[first part, \S11]{IVP84168}.

\paragraph{The last factor on folio~143.}
\label{io:sf-last-factor}
The transcription of the last line of folio~143 by Claude Opus~5.5 stops at
\(f_1(x_1)\). A crossed stroke with a long descender follows
the closing parenthesis in the manuscript. We read it as
\(\chi\), as in \citep[K84-09, scan~144, lower right]{IVK84135}
and \citep[B25]{IVP84135}. For the consequence see
p.~\pageref{io:par-scalar-defect}.
Without the factor, restriction to \(a_1(L_1)\) would already
require \((\chi-1)\lambda_1L_1=0\). For example, take the
row \(\mathbb Z\hookrightarrow\mathbb Z^2\twoheadrightarrow
\mathbb Z\) with second inclusion and first projection.
For \(f_1\) the second projection, \(\chi=2\) and
\(\pi_1=2f_1\), the two sides at \((0,1)\) are both \(2\)
with the factor, and would be \(2\) and \(1\) without it.
This tests the readings independently of the shape of the stroke. 
\section{A commutative tensor algebra and its endomorphism algebra}
\label{ac:sec-tensor-azumaya}

Let \(k\ne0\) be a commutative ring, and let
\(A_1,A_2\) be commutative unital \(k\)-algebras
which are locally free of constant rank two.
Set \(B=A_1\otimes_kA_2\), a commutative locally
free algebra of rank four. The following comparison
keeps both the commutative tensor algebra and its
canonical relation to an Azumaya algebra.

\begin{theorem}[Regular representation and the two multiplication maps]
\label{ac:thm-regular-comparison}
Let
\[
 \begin{aligned}
 m:B\otimes_kB&\longrightarrow B,&m(b\otimes c)&=bc,\\
 \lambda:B&\longrightarrow C=\operatorname{End}_k(B),
       &\lambda(b)(x)&=bx,\\
 \mu:B\otimes_kB^{\mathrm{op}}&\longrightarrow
             \operatorname{End}_k(B),
       &\mu(b\otimes c)(x)&=bxc .
 \end{aligned}
\]
The identity \(B=B^{\mathrm{op}}\) is the identity
map on elements and multiplication. Under this
identity,
\begin{equation}\label{ac:eq-factorization}
 \mu=\lambda m,\qquad
 \ker\mu=\ker m .
\end{equation}
The map \(\lambda\) is injective, with inverse
on its image \(T\mapsto T(1)\).
There is a split module isomorphism
\begin{equation}\label{ac:eq-splitting}
 B\otimes_kB\xrightarrow{\ \sim\ }B\oplus\ker m,
 \quad z\longmapsto\bigl(mz,\ z-mz\otimes1\bigr),
 \qquad
 (b,w)\longmapsto b\otimes1+w .
\end{equation}
Its second summand is locally free of rank twelve.
Consequently the canonical map \(\mu\) is not an
isomorphism. The scalar map \(k\to Z(B)=B\) is
injective and is not surjective. Thus this
commutative rank-four algebra does not satisfy
the central degree-two Azumaya conditions.

There is at the same time a canonical Azumaya
algebra of degree four:
\[
 C=\operatorname{End}_k(B).
\]
The centralizer of \(\lambda(B)\) in \(C\) is
\(\lambda(B)\) itself, with inverse comparison
\(T\mapsto T(1)\). The canonical map
\begin{equation}\label{ac:eq-azumaya-map}
 C\otimes_kC^{\mathrm{op}}\longrightarrow
       \operatorname{End}_k(C),\qquad
 u\otimes v\longmapsto(T\mapsto uTv)
\end{equation}
is an isomorphism. All the displayed comparisons,
their inverses and the kernels commute with
arbitrary extension of scalars. The failure of
the two degree-two conditions for \(B\) persists
over every nonzero \(k\)-algebra.
\end{theorem}
\sourcecredit{The constructions on cote~84
scans~104, 117, 122, 172 and~192 use
commutative tensor algebras
\citep{GrothCote84}. The quaternion/Azumaya comparison is not assigned to Grothendieck as a claim in those pages.
Grothendieck's published Azumaya criterion and
the Stacks definition supply the human-source
context \citep[Theorem~5.1]{GrothendieckBrauerI1966C7}
\citep[Section~59.62]{StacksAzumaya0A2JC7}.}

\begin{proof}\leavevmode\phantomsection
\label{ac:thm-regular-comparison:proof}
Multiplication in \(B\) is
\[
 (a_1\otimes a_2)(b_1\otimes b_2)
       =a_1b_1\otimes a_2b_2.
 \tag{1}
\]
Commutativity in each factor proves
commutativity in \(B\); thus the identity map
really is an algebra isomorphism
\(B^{\mathrm{op}}\to B\).
For \(b,c,x\in B\) one has \(bxc=bcx\),
proving \(\mu=\lambda m\) on pure tensors
and hence on the entire tensor product.
Evaluation at the unit gives
\(\lambda(b)(1)=b\), so \(\lambda\) is
injective and evaluation is its stated inverse.
It follows directly that \(\ker\mu=\ker m\).

The map \(s:B\to B\otimes B\), \(b\mapsto b\otimes1\),
is a \(k\)-linear section of \(m\). Therefore
\(z-smz\) lies in \(\ker m\).
The two maps in \eqref{ac:eq-splitting} compose
to the identity: on \(z\) the sum is
\(smz+(z-smz)=z\); on \((b,w)\), use \(mw=0\)
and \(ms=1\). As a tensor of two rank-two
locally free modules, \(B\) is locally free
of rank four, and \(B\otimes B\) has rank
sixteen. The direct summand \(\ker m\) is
finite projective, and locally it has rank
twelve. One can verify the rank without
choosing a basis containing \(1\): after
localizing at any prime, the split exact
sequence has a free rank-four quotient and
a projective kernel over a local ring;
reducing its splitting modulo the maximal
ideal gives kernel dimension \(16-4=12\).
The kernel is therefore free of that rank
over the local ring.
Since a nonzero commutative ring has a
maximal ideal, its residue-field fiber has
a nonzero twelve-dimensional kernel.
Thus \(\ker\mu\ne0\).

The scalar map into \(B\) is injective.
Indeed, if \(r1_B=0\), multiplication by it
annihilates \(B\). Localizing where \(B\)
is free of rank four forces \(r=0\) on
each such open set, hence in \(k\).
If \(k\to B\) were surjective, tensoring
with a residue field \(K\) would give a
surjection \(K\to B\otimes_kK\); the latter
has dimension four, while the former has
dimension one. This is impossible.
Since \(B\) is commutative, every element
is central. These arguments prove the
two center assertions.

For precision, an Azumaya algebra is one
which is locally a matrix algebra in the
étale topology, as in the cited definition.
For a matrix algebra \(D=M_n(R)\), the
canonical map
\[
 D\otimes_RD^{\mathrm{op}}\longrightarrow
                 \operatorname{End}_R(D)
 \tag{2}
\]
has an explicit inverse. Write \(E_{ij}\)
for the matrix units. The tensor
\(E_{ab}\otimes E_{cd}^{\mathrm{op}}\)
acts by
\[
 E_{ij}\longmapsto
       \delta_{bi}\delta_{jc}E_{ad}.
 \tag{3}
\]
If \(F_{ad,bc}\) denotes the elementary
endomorphism sending \(E_{bc}\) to \(E_{ad}\)
and every other matrix unit to zero, its
inverse image is
\[
 F_{ad,bc}\longmapsto
          E_{ab}\otimes E_{cd}^{\mathrm{op}}.
 \tag{4}
\]
Equations (3)--(4) are inverse maps on
bases and hence on all elements.
The center of \(M_n(R)\) consists of the
scalar matrices: commuting with all \(E_{ii}\)
kills the off-diagonal entries, and commuting
with all \(E_{ij}\) equates the diagonal
entries. Both properties descend along a
faithfully flat étale cover, since an
element or a kernel/cokernel module vanishing
after a faithfully flat tensor extension
already vanishes. Thus any Azumaya algebra
has the canonical isomorphism (2) and the
scalar center. The proved failures for \(B\)
are actual failures of these necessary
conditions; they do not depend on a name
assigned to its rank.

Now let \(C=\operatorname{End}_k(B)\).
On every open set where \(B\) is free of
rank four, \(C\) identifies with \(M_4(k)\)
over that open set. Hence \(C\) is already
Zariski locally a degree-four matrix algebra,
and in particular is Azumaya of degree four.
Equations (3)--(4), now with all four indices
between one and four, prove
\eqref{ac:eq-azumaya-map} is an isomorphism
on that cover. These local inverses agree
on intersections: each is inverse to the
same intrinsic map \eqref{ac:eq-azumaya-map},
and inverses of a fixed map are unique.
They therefore give its global inverse.
This also explicitly proves that a basis
change does not introduce a different
global comparison.

For the centralizer assertion, suppose
\(T\in\operatorname{End}_k(B)\) commutes
with every multiplication operator
\(\lambda(b)\). Evaluating the equality
\(T\lambda(b)=\lambda(b)T\) at \(1\) gives
\[
 T(b)=bT(1).
 \tag{5}
\]
Thus \(T=\lambda(T(1))\).
Conversely, multiplication by any element
of the commutative \(B\) commutes with
every \(\lambda(b)\).
This proves the equality of centralizers
and supplies both inverse maps.

Here are the scalar comparisons in full.
For a commutative \(k\)-algebra \(S\), put
\(B_S=B\otimes_kS\). Its identification with
\((A_1\otimes_kS)\otimes_S(A_2\otimes_kS)\)
and its inverse are
\[
 (a_1\otimes a_2)\otimes r
       \longmapsto(a_1\otimes1)\otimes(a_2\otimes r),
 \quad
 (a_1\otimes r)\otimes(a_2\otimes s)
       \longmapsto(a_1\otimes a_2)\otimes rs.
 \tag{6}
\]
The same maps identify
\((B\otimes_kB)\otimes_kS\) with
\(B_S\otimes_SB_S\). Multiplication, the
section \(b\mapsto b\otimes1\), and the
two maps \eqref{ac:eq-splitting} commute
with (6). Tensoring that split isomorphism
therefore identifies
\[
 (\ker m)\otimes_kS\xrightarrow{\ \sim\ }\ker m_S
 \tag{7}
\]
without flatness. Explicitly this map is
the restriction of (6); its inverse is
the restriction of the inverse tensor
comparison, since a kernel element has
zero first component in the tensored
split isomorphism.

The endomorphism comparison is
\[
 C\otimes_kS\longrightarrow\operatorname{End}_S(B_S),
 \quad
 (T\otimes r)(b\otimes s)=T(b)\otimes rs .
 \tag{8}
\]
It is an isomorphism because \(B\) is finite
projective. An explicit inverse uses a finite
dual basis \(e_\nu\in B,\ f_\nu\in B^\vee\)
satisfying \(b=\sum_\nu e_\nu f_\nu(b)\):
write
\[
 U(e_\nu\otimes1)=\sum_j b_{\nu j}\otimes r_{\nu j};
 \qquad
 U\longmapsto
 \sum_{\nu,j}
       (\,b\mapsto b_{\nu j}f_\nu(b)\,)\otimes r_{\nu j}.
 \tag{9}
\]
The expression is independent of the chosen
tensor presentations because it is the composite
of the linear maps
\(U\mapsto\sum_\nu U(e_\nu\otimes1)\otimes f_\nu\)
and \(B\otimes B^\vee\simeq\operatorname{End}_k(B)\).
Applying (8) to (9) gives \(U\) by the dual-basis
identity, and the reverse composition fixes
every \(T\otimes r\). Such a finite dual basis
comes from expressing the finite projective
module as a direct summand of a finite free
module and projecting its basis and dual
coordinate maps.

The same construction applies to \(C\),
which is finite projective of rank sixteen.
Thus all endomorphism and tensor comparisons
in \eqref{ac:eq-factorization} and
\eqref{ac:eq-azumaya-map} commute with
arbitrary scalar extension. Formula (5)
over \(S\) identifies the centralizer
again with \(B_S\), giving the exact
centralizer comparison as well.
When \(S\ne0\), \(B_S\) has rank four and
the kernel in (7) has rank twelve.
The residue-field and center arguments
repeat over \(S\), proving the final
persistence assertion. For \(S=0\) all
the displayed tensor maps are the unique
maps between zero modules; the nonvanishing
claims were explicitly restricted to
nonzero bases.
\end{proof}
\subsection{Source readings and corrections}
\subsubsection*{The commutative tensor algebra and the external Azumaya comparison}
\label{ac:sf-tensor-azumaya}
Cote~84 scans~104, 117, 122, 172 and~192
form tensor algebras from commutative quadratic
algebras, with the displayed generators and
commutative products
\citep{GrothCote84}.
The source is pages~122, 172 and~192, with pages~104 and~117 for the preceding quadratic norm and étale-parity results.
The lower tentative base-change and flatness
discussion on~122 is not converted into an
unproved general flatness claim.
Crossed product labels and coefficient indices
on~172 and~192 retain their local uncertainty.
Only the clearly commutative tensor-algebra
construction is needed here.

The quaternion/Azumaya comparison is not attributed to Grothendieck as an identification asserted
on those manuscript pages.
Theorem~\ref{ac:thm-regular-comparison} gives the
precise relationship: the two-sided multiplication
map of \(B\) factors as \(\lambda m\), with the
explicit rank-twelve kernel, while
\(\operatorname{End}_k(B)\) is a degree-four
Azumaya algebra containing the regular image
of \(B\) as its own centralizer.
Both directions of every comparison are printed;
the statement concerns these actual maps and
their base changes.

For the published context, see Section~5 of Grothendieck's first Brauer paper, Theorem~5.1, Corollary~5.2 and Remark~5.3
\citep{GrothendieckBrauerI1966C7}.
The definition of Azumaya algebras is that of the Stacks Project, Section~59.62 \citep{StacksAzumaya0A2JC7}; the proof here uses that definition and a complete matrix-unit calculation.

\section{Coherence and descent for the product of extensions}
\label{cm:sec-monoidal-descent}

Fix a commutative ring \(R\) and \(\chi\in R\).
We use the positive retraction coordinate convention
of Theorem~\ref{chi:thm-product-functors}:
\[
 \begin{gathered}
 E_b=M\oplus L,\quad a(l)=(0,l),\quad q(m,l)=m,\\
 \pi_b(m,l)=b(m)+\chi l,\qquad b:M\to L .
 \end{gathered}
 \tag{1}
\]
The complementary map is
\(\omega_b(m)=(\chi m,-b(m))\), since
\(a\pi_b+\omega_bq=\chi\mathrm{id}\).
The modules \(M,L\) are arbitrary, including zero.
A full row morphism \(E_b\to E_{b'}\) is
\[
 F_{f,g,w}(m,l)=(fm,gl+wm),\qquad
 f:M\to M',\quad g:L\to L',\quad w:M\to L',
 \tag{2}
\]
and preserves the retraction precisely when
\begin{equation}\label{cm:eq-morphism}
 gb=b'f+\chi w.
\end{equation}
This is the convention for the split category in
\citep[\S46, Theorem~46.4, p.~230]{Hua2026}. Its exact relation to
the parameter convention of
Theorem~\ref{scc:thm-strict-comparison} is the
identity map on \(M\oplus L\), with that theorem's
parameter equal to \(-b\): its retraction
\(\chi l-(-b)m\) is (1), and its full triple
\((f,g,w)\) is unchanged.

\begin{theorem}[The complete split symmetric monoidal product]
\label{cm:thm-split-coherence}
The objects \((M,L,b)\) and full morphisms (2)
satisfying \eqref{cm:eq-morphism} form a symmetric
monoidal category. Its product on objects is
\begin{equation}\label{cm:eq-object-product}
 (M_1,L_1,b_1)*(M_2,L_2,b_2)
    =(M_1\otimes_RM_2,L_1\otimes_RL_2,b_1\otimes b_2).
\end{equation}
For two morphisms, put \(c_i=b_i'f_i\). Their
product is the full triple
\begin{equation}\label{cm:eq-arrow-product}
 \begin{split}
 F&=f_1\otimes f_2,\qquad G=g_1\otimes g_2,\\
 W&=w_1\otimes c_2+c_1\otimes w_2+\chi w_1\otimes w_2.
 \end{split}
\end{equation}
The unit object is \(\mathbf1=(R,R,\mathrm{id}_R)\).
The associator, left and right unit maps, and
symmetry are the ordinary tensor maps on both
endpoint modules, with off-diagonal map zero.
Explicitly their endpoint maps are
\[
 (x\otimes y)\otimes z\longmapsto x\otimes(y\otimes z),
 \quad r\otimes x\longmapsto rx,\quad
 x\otimes r\longmapsto rx,\quad
 x\otimes y\longmapsto y\otimes x .
 \tag{3}
\]
Their inverses reverse the parenthesization,
send \(x\) to \(1\otimes x\) or \(x\otimes1\),
and reverse the transposition, respectively.
They are natural for every full row morphism,
and obey the pentagon, triangle, both hexagons,
and involutive symmetry identities.

The coordinate functor (1) is an equivalence with
the category of globally split exact rows equipped
with a \(\chi\)-retraction and full compatible row
maps. It identifies this monoidal product with
the intrinsic quotient product of
\eqref{chi:eq-quotient-product} by its displayed
coordinate maps and inverses. All these maps
commute with arbitrary extension of scalars.
\end{theorem}
\sourcecredit{Grothendieck gives the product parameter,
symmetry and associator on cote~84 scan~79,
and the unit on~80, where the compatibility sentence
trails off. The later full-morphism and transition
calculations occur on~124, 126, 128, 130, 132, 138,
142 and~144 \citep{GrothCote84}.
For the split result we follow the tensor-coordinate proof of
Theorem~46.4 of the compilation, written by Claude Opus~5.5 under the author's direction \citep[pp.~230--231 and 430]{Hua2026}.
See also the formal construction
\citep[lines 1546--1728]{IVHuaLean160} and the comparison of the
two composition conventions on p.~\pageref{scc:sf-hua-inverse-order:argument}.}

\begin{proof}\leavevmode\phantomsection
\label{cm:proof-split-coherence}
The endpoint squares force (2). Substitution into
\(\pi_{b'}F=g\pi_b\) gives exactly
\eqref{cm:eq-morphism}. Composition is
\[
 (f',g',w')\circ(f,g,w)
     =(f'f,g'g,g'w+w'f),
 \tag{4}
\]
because this is the direct composite of the two
block maps. Its compatibility follows from
\[
 g'gb=g'(b'f+\chi w)
      =(b''f'+\chi w')f+\chi g'w .
 \]
The identity is \((1,1,0)\).
When \(f,g\) are invertible, multiplying
\eqref{cm:eq-morphism} by \(g^{-1}\) on the left and
\(f^{-1}\) on the right gives
\(g^{-1}b'=bf^{-1}-\chi g^{-1}wf^{-1}\).
The inverse row map is therefore given by the compatible triple
\[
 (f^{-1},g^{-1},-g^{-1}wf^{-1}).
 \tag{5}
\]
Both diagonal composites are identities, and
their off-diagonal terms are
\(g(-g^{-1}wf^{-1})+wf^{-1}=0\) and
\(g^{-1}w-g^{-1}wf^{-1}f=0\).
Conversely an inverse full triple necessarily
gives inverse endpoint maps. 

Write \(B=b_1\otimes b_2\), \(B'=b_1'\otimes b_2'\).
Expanding the two compatibility equations gives
\[
 GB=(c_1+\chi w_1)\otimes(c_2+\chi w_2)
       =B'F+\chi W .
 \tag{6}
\]
Thus \eqref{cm:eq-arrow-product} is a compatible
full morphism of the product objects.
It is the coordinate form of
\eqref{chi:eq-product-morphism}, with the inverse
coordinate maps \eqref{chi:eq-split-inverses}.
Here is also the direct composition verification,
without canceling \(\chi\).
For a second pair of morphisms
\((h_i,k_i,z_i):b_i'\to b_i''\), put
\[
 p_i=k_iw_i,\quad q_i=z_if_i,\quad a_i=b_i''h_if_i.
 \]
The intermediate compatibility gives
\(k_ic_i=a_i+\chi q_i\).
The off-diagonal term of the composite of the
two product maps is
\[
 \begin{split}
 &(k_1\otimes k_2)W
   +(z_1\otimes b_2''h_2+b_1''h_1\otimes z_2
                         +\chi z_1\otimes z_2)(f_1\otimes f_2)\\
 &\quad =
 p_1\otimes(a_2+\chi q_2)
 +(a_1+\chi q_1)\otimes p_2+\chi p_1\otimes p_2\\
 &\qquad\quad
 +q_1\otimes a_2+a_1\otimes q_2+\chi q_1\otimes q_2\\
 &\quad =
 (p_1+q_1)\otimes a_2+a_1\otimes(p_2+q_2)
                   +\chi(p_1+q_1)\otimes(p_2+q_2).
 \end{split}
 \tag{7}
\]
The last line is precisely the product formula
for the two composite triples (4).
Identity triples have zero off-diagonal terms,
so (7) proves the bifunctor identities.

The maps (3), with off-diagonal term zero,
satisfy \eqref{cm:eq-morphism}, since tensor
associativity, scalar multiplication and tensor
transposition commute with \(b_1\otimes b_2\).
Their displayed inverses have the same property
and compose to the identity on both endpoint
modules and on the zero off-diagonal part.

Naturality includes the nonzero off-diagonal
maps of arbitrary triples. For associativity,
after identifying the two triple tensor
parenthesizations, both ways to form the
product of three full morphisms have
off-diagonal term
\begin{equation}\label{cm:eq-three-arrow}
 \begin{split}
 W_{123}={}&
 w_1\otimes c_2\otimes c_3
 +c_1\otimes w_2\otimes c_3
 +c_1\otimes c_2\otimes w_3\\
 &+\chi\bigl(
    w_1\otimes w_2\otimes c_3
   +w_1\otimes c_2\otimes w_3
   +c_1\otimes w_2\otimes w_3\bigr)\\
 &+\chi^2w_1\otimes w_2\otimes w_3 .
 \end{split}
\end{equation}
Indeed the left-parenthesized expression is
\(W_{12}\otimes c_3+(c_1\otimes c_2)\otimes w_3
 +\chi W_{12}\otimes w_3\);
expanding \(W_{12}\) gives the seven displayed
terms. Expanding the right-parenthesized
expression \(w_1\otimes(c_2\otimes c_3)
 +c_1\otimes W_{23}+\chi w_1\otimes W_{23}\)
gives exactly the same seven tensors.
The endpoint maps satisfy the same naturality
by their definitions on pure tensors.

For the left unit, its identity triple has
\(w_0=0\) and \(c_0=\mathrm{id}_R\).
Equation \eqref{cm:eq-arrow-product} reduces to
\(\mathrm{id}_R\otimes w\); applying the two
left unit endpoint maps gives \(w\).
For the right unit it reduces to
\(w\otimes\mathrm{id}_R\), again giving \(w\).
This proves both unit naturality squares
with full off-diagonal components.
Transposing \eqref{cm:eq-arrow-product}
sends its three terms to the same three
terms for the exchanged pair, in reverse
tensor order; this proves symmetry naturality.

For completeness, all coherence diagrams
can now be evaluated on their full triples.
Every structural map has off-diagonal term
zero, tensor products of such maps have
off-diagonal term zero, and their composites
have off-diagonal term zero by (4).
On each endpoint module, both paths in
the pentagon send
\[
 ((x_1\otimes x_2)\otimes x_3)\otimes x_4
      \longmapsto x_1\otimes(x_2\otimes(x_3\otimes x_4)).
 \]
Both paths in the triangle send
\((x\otimes r)\otimes y\) to
\(rx\otimes y=x\otimes ry\).
In the first hexagon both paths send
\(x\otimes(y\otimes z)\) to
\((y\otimes z)\otimes x\);
in the second they send
\((x\otimes y)\otimes z\) to
\(z\otimes(x\otimes y)\).
The double symmetry fixes \(x\otimes y\).
The symmetry and unit comparisons both
send \(r\otimes x\) to \(rx\) after the
specified transposition.
Pure tensors generate each tensor product,
so these equalities prove the endpoint
maps agree; their zero off-diagonal maps
then prove equality of the full triples.
This proves all stated coherence identities.

Let a split exact row \(0\to L\xrightarrow aE
\xrightarrow qM\to0\) with retraction \(\pi a=\chi\)
be given. Choose an ordinary section \(s:M\to E\)
and define \(p:E\to L\) by \(ap=1-sq\).
Put \(b=\pi s\). The maps
\[
 E\longrightarrow M\oplus L,\quad x\longmapsto(qx,px),
 \qquad (m,l)\longmapsto s(m)+a(l)
 \tag{8}
\]
are inverse full compatible row maps:
\(\pi(s(m)+a(l))=b(m)+\chi l\).
Every full row morphism has the unique block
form (2), and retraction compatibility gives
\eqref{cm:eq-morphism}. Thus the coordinate
functor is fully faithful and (8) proves
essential surjectivity.
The quotient-coordinate maps
\eqref{chi:eq-split-inverses} identify its
binary product with
\eqref{chi:eq-quotient-product}, on objects
and on every full map.
Changing \(s\) changes (8) by a full compatible
triple; the naturality just proved transports
all the constraints through that actual triple.
It therefore gives the same intrinsic monoidal
maps for every choice of sections.

Finally let \(R\to S\) be any commutative
scalar extension. The tensor comparison and
its inverse are
\[
 (x\otimes y)\otimes t
     \longmapsto(x\otimes1)\otimes_S(y\otimes t),
 \qquad
 (x\otimes r)\otimes_S(y\otimes t)
     \longmapsto(x\otimes y)\otimes rt.
 \tag{9}
\]
The direct-sum comparison sends
\((m,l)\otimes t\) to \((m\otimes t,l\otimes t)\),
with inverse the sum of the two inclusions.
These maps and their inverses preserve (1),
\eqref{cm:eq-morphism}, every term in
\eqref{cm:eq-arrow-product}, and all four
constraints (3). They also send the two
families of relations in the intrinsic
quotient to the corresponding families
over \(S\). Thus they induce the asserted
inverse quotient comparison, without a
flatness assumption. These calculations
include \(\chi=0\), zero-divisor \(\chi\),
and zero endpoint modules.
\end{proof}

\begin{theorem}[The intrinsic monoidal product with quotient the structure sheaf]
\label{cm:thm-global-unit-descent}
Let \((X,\mathcal O_X)\) be a ringed space and
let \(\chi\in\Gamma(X,\mathcal O_X)\).
Consider exact rows of \(\mathcal O_X\)-modules
\[
 0\longrightarrow L\xrightarrow aE
       \xrightarrow q\mathcal O_X\longrightarrow0,
       \qquad \pi:E\to L,\quad \pi a=\chi\mathrm{id}.
 \tag{10}
\]
Their morphisms are all full compatible row
maps, including their induced endomorphisms
of the quotient \(\mathcal O_X\).
The intrinsic sheaf quotient
\begin{equation}\label{cm:eq-global-product}
 E_1*E_2=
 \frac{(E_1\otimes E_2)\oplus(L_1\otimes L_2)}
 {\left\langle
 (a_1u\otimes x,-u\otimes\pi_2x),\
 (x\otimes a_2v,-\pi_1x\otimes v)
 \right\rangle}
\end{equation}
with the structure maps of
\eqref{chi:eq-product-structure} gives an
exact row of the same kind, using multiplication
\(\mathcal O_X\otimes\mathcal O_X\simeq\mathcal O_X\)
on the quotient. It is a symmetric monoidal
product, with all full row morphisms acting
as in \eqref{chi:eq-product-morphism}.
Its unit is
\[
 E_{\mathbf1}=\mathcal O_X\oplus\mathcal O_X,\quad
 q_{\mathbf1}(r,s)=r,\quad
 a_{\mathbf1}(s)=(0,s),\quad
 \pi_{\mathbf1}(r,s)=r+\chi s .
 \tag{11}
\]
Writing \(\tau(x,y)=[x\otimes y,0]\) and
\(j(l)=[0,l]\), the associator is characterized
by
\[
 \tau(\tau(x_1,x_2),x_3)
       \longmapsto\tau(x_1,\tau(x_2,x_3)),\qquad
 (l_1\otimes l_2)\otimes l_3
       \longmapsto l_1\otimes(l_2\otimes l_3)
 \tag{12}
\]
on the kernel, with inverse the reverse
prescription. The symmetry exchanges the
two entries of \(\tau\) and transposes the
two kernel factors. The left and right
unit maps are
\begin{align}
 \tau((r,s),x)&\longmapsto r x+a(s\pi x),
       &j(u\otimes l)&\longmapsto a(ul),\label{cm:eq-left-unit}\\
 \tau(x,(r,s))&\longmapsto r x+a(s\pi x),
       &j(l\otimes u)&\longmapsto a(ul).\label{cm:eq-right-unit}
\end{align}
Their inverses send \(x\) to
\(\tau((1,0),x)\) and \(\tau(x,(1,0))\),
respectively.
These maps glue from local splittings,
are independent of those splittings, and
obey all the full naturality and coherence
identities of the preceding theorem.
They commute with restriction and with
pullback along morphisms of ringed spaces,
using the pulled-back scalar \(\chi\).
\end{theorem}
\sourcecredit{Theorem~46.5 in the same paper gives the
intrinsic affine quotient-\(R\) product and
identifies it with the split-coordinate
construction \citep[\S46, Theorem~46.5, pp.~232--233]{Hua2026}. The source
parameter and transition maps are those
of Grothendieck's pages~79--80 and~130--132,
with their exact factor as in
Propositions~\ref{ctd:prop-transition-factor}
and~\ref{ctd:prop-convention-cocycle}.}

\begin{proof}\leavevmode\phantomsection
\label{cm:proof-global-unit-descent}
The epimorphism of sheaves \(q:E\to\mathcal O_X\)
locally lifts the section \(1\). On such an
open set choose \(e\in E\) with \(q(e)=1\),
and put \(s(r)=re\). Exactness gives the
unique map \(p:E\to L\) with
\[
 ap(x)=x-s(qx).
 \tag{13}
\]
Thus (8), with \(M=\mathcal O_X\), is an
actual local inverse pair of row maps.
This proves local splitting for every row
(10). There is no assumption on the
flatness or rank of \(L\).

The quotient in \eqref{cm:eq-global-product}
is a quotient of sheaves by the image of
the full direct-sum boundary map
\((L_1\otimes E_2)\oplus(E_1\otimes L_2)\).
Its structure maps kill that image by
\(\pi_i a_i=\chi\); the binary proof in
Theorem~\ref{chi:thm-product-functors}
applies on every open set with the two
splittings (13).
The explicit split coordinates make \(j\)
the second inclusion and \(q_P\) the first
projection. Exactness therefore holds on
every stalk and hence for the sheaves.
The same boundary proof shows that every
full compatible pair of row maps induces
the stated quotient map, and their
compositions agree on both generator
summands.

We spell out the change of chart. For
splittings \(s_{i,a}\) on \(U_a\), write on
an overlap
\[
 s_{i,b}=s_{i,a}+a_it_{i,ab},\qquad
 b_{i,b}=b_{i,a}+\chi t_{i,ab}.
 \tag{14}
\]
Here \(t_{i,ab}:\mathcal O_X\to L_i\) is a
linear map, equivalently a local section.
Uniqueness after cancellation of \(a_i\)
gives \(t_{i,ac}=t_{i,ab}+t_{i,bc}\).
The forward coordinate transition from
chart \(a\) to chart \(b\) is
\[
 (m,l)\longmapsto(m,l-t_{i,ab}m),
 \tag{15}
\]
because both sides describe the same
element \(s_{i,a}m+a_il=s_{i,b}m+a_i(l-t_{i,ab}m)\).
Its inverse adds \(t_{i,ab}m\).

The product parameter is \(B_a=b_{1,a}\otimes b_{2,a}\).
Put
\[
 U_{ab}=t_{1,ab}\otimes b_{2,a}
        +b_{1,a}\otimes t_{2,ab}
        +\chi t_{1,ab}\otimes t_{2,ab}.
 \tag{16}
\]
Then \(B_b=B_a+\chi U_{ab}\), and the
product coordinate transition is
\((m,l)\mapsto(m,l-U_{ab}m)\).
These statements follow directly from
\eqref{cm:eq-arrow-product} with
\(f_i=g_i=1\), \(w_i=-t_{i,ab}\), and
target parameters \(b_{i,b}\).
They also follow from expansion of the
actual chosen product lift:
\[
 \tau(s_{1,b}(1),s_{2,b}(1))
  =\tau(s_{1,a}(1),s_{2,a}(1))+j(U_{ab}(1)).
 \tag{17}
\]
The two mixed terms in that expansion use
the two defining boundary relations, and
the kernel-kernel term is \(\chi j(t_{1,ab}\otimes t_{2,ab})\).
The exact cocycle is
\[
 U(b,t)+U(b+\chi t,t')=U(b,t+t'),
 \tag{18}
\]
as proved in
Proposition~\ref{ctd:prop-convention-cocycle};
expanding (16) gives both sides with their
same four cross-change terms. Thus the
coordinate transitions and their inverses
agree on every triple overlap.

On each local splitting, take the
associator, unit maps and symmetry of
Theorem~\ref{cm:thm-split-coherence}.
The change-of-chart triples (15) are
full compatible morphisms. Naturality
of those constraints, including the
seven off-diagonal terms
\eqref{cm:eq-three-arrow}, therefore says
exactly that each local constraint
commutes with the transition maps (16).
The local maps glue to sheaf maps, as
do their inverses. Their inverse identities
hold locally and hence globally.
For a global row morphism choose a common
local splitting of its source and target;
its full block form (2) proves naturality
locally. The equality of sheaf maps then
holds globally.

These glued maps have the intrinsic
descriptions in the theorem.
In split coordinates the nested product
of three vectors has the same quotient
coordinate under either parenthesization.
Its kernel coordinate is obtained by
expanding the three vectors into their
section and kernel parts. Each nonempty
set \(S\subseteq\{1,2,3\}\) of kernel
parts gives a tensor term with coefficient
\(\chi^{|S|-1}\); the other factors are
the corresponding \(b_i\) applied to their
quotient parts. Both parenthesizations
give these same seven terms.
Thus the local diagonal associator sends
the first generator in (12) to the second,
and has the stated action on the kernel.
These two prescriptions characterize the
map: a nested product is generated by
the triple \(\tau\) terms and its kernel,
because an intermediate term
\(\tau(j(l),x)\) equals
\(j(l\otimes\pi x)\) by the boundary relation.
This proves (12) and the reverse
prescription for its inverse without
any global choice of a splitting.
The symmetry descriptions follow
immediately from the flipped relations.

For the left unit, define the map on
the tensor generators by the first
formula in \eqref{cm:eq-left-unit}.
On \((0,u)\otimes x\) it gives
\(a(u\pi x)\), which is the required
value on the first boundary relation.
On \((r,s)\otimes a(l)\), it gives
\[
 a(rl+s\chi l)=a((r+\chi s)l),
 \]
the value required by the other relation
since \(\pi_{\mathbf1}(r,s)=r+\chi s\).
It therefore descends with its stated
kernel value. Its composite with
\(x\mapsto\tau((1,0),x)\) is the identity.
For the other composite, on a tensor
generator use
\[
 \begin{split}
 \tau((1,0),rx+a(s\pi x))
   &=r\tau((1,0),x)+j(s\pi x)\\
   &=\tau((r,0),x)+\tau((0,s),x)
    =\tau((r,s),x).
 \end{split}
 \]
On a kernel generator,
\(\tau((1,0),a(l))=j(l)\), because
\(\pi_{\mathbf1}(1,0)=1\).
This proves both inverse identities.
The right unit proof is the same evaluation
with the tensor factors reversed, or follows
by composition with the already proved
symmetry and its inverse.
Applying the distinguished retraction to
the unit formula gives
\((r+\chi s)\pi x\), exactly the required
product retraction; the quotient and
kernel squares are likewise immediate.
Hence these are the same full local unit
maps and so the same glued maps.

Every coherence diagram now commutes:
on a common local splitting it is one
of the full diagrams proved above,
and equality can be checked locally
for maps of sheaves. This proves the
global symmetric monoidal structure.

Finally restrictions preserve all the
displayed sheaf generators and relations.
For a morphism of ringed spaces, inverse
image followed by tensoring with the
target structure sheaf sends the local
inverse maps (8) to inverse split maps.
The product comparison is locally (9),
on the tensor summand, together with
the same map on \(L_1\otimes L_2\).
The reverse formula in (9) is its inverse;
both send each boundary relation to its
counterpart. Thus they descend to inverse
quotient maps and glue on overlaps.
The explicit associator, symmetry and
unit formulas are preserved by them.
This proves pullback compatibility for
the stated quotient-\(\mathcal O\) category
using actual maps, including when the
pullback is not flat.
\end{proof}
\subsection{Source readings and comparisons}
\subsubsection*{The two prescribed maps and the unfinished compatibility argument}
\label{cm:sf-coherence}
Cote~84, scan~79 (folio~78), gives \(b=b_1\otimes b_2\)
and specifies symmetry and associativity both on products of
chosen origins and on kernel tensors \citep{GrothCote84}.
The French and English transcriptions repeat \(u_1\) in the
middle position on the right of the associator. The second
reading admits \(2\) and \(1\) for the index
\citep[K84-05, scan~79, W8]{IVK84135}.
The transcription of folio~78 by Claude Opus~5.5
has \(u_2\). The formula requires \(u_2\) even if all three
modules are \(\mathbb Z\). With inputs \(1,0,1\), the tensor
on the left is zero, whereas repeating the first input gives
\(1\otimes(1\otimes1)\).
Scan~80 (folio~79) gives the unit in coordinates \((u,\lambda)\)
with \(\pi(u,\lambda)=\lambda+\chi u\), then breaks off
as the compatibility of the constraints is raised
\citep[K84-05, U8--U10 and P4--P5]{IVK84135}.
The multilinear calculation of ChatGPT Pro
\citep[P10, R36--R41]{IVSA02Product158}
checks rebracketing in split coordinates. On overlaps one
needs naturality for maps with \(w\ne0\), as in
\eqref{cm:eq-three-arrow}.
The unit coordinates \((r,s)\) used here are obtained by the explicit swap
\((u,\lambda)\mapsto(\lambda,u)\), with
inverse \((r,s)\mapsto(s,r)\).

The later sheets ask several different questions. For the product, compare Grothendieck's folios~65--79,
123--131 and 141--169 \citep{GrothCote84} and the affine
formulation \citep[Theorem~46.4, pp.~230--231]{Hua2026}
with the distinctions in \citet[B01--B11 and B20--B26]{IVP84135}
and \citet[84P10 and SA02-67]{IVD80134}.
On scan~124 the row condition ties the two complementary maps
together by exactness \eqref{chi:eq-morphism-defect}.
On scans~130 and~132, a change of origin by \(U\) in the product
changes its parameter by \(\chi U\) in fixed coordinates
(Propositions~\ref{ctd:prop-transition-factor}
and~\ref{ctd:prop-convention-cocycle}).
On~138 and~144 the product of functionals has to respect the
mixed boundary and the prescribed maps on the kernels
\eqref{cbc:eq-two-restrictions}. Some arguments, signs and
endpoint labels on these sheets remain uncertain.

For split rows the product works for any \(\chi\)
\citep[Theorem~46.4]{Hua2026}. For quotient \(\mathcal O\),
local lifts of \(1\) give the charts in which the intrinsic
affine construction \citep[Theorem~46.5, pp.~232--233]{Hua2026}
glues. The seven-term expansion and the descent proof in
Theorems~\ref{cm:thm-split-coherence} and~\ref{cm:thm-global-unit-descent}
are due to GPT-6 Astra (OpenAI), ChatGPT Pro mode.
They leave aside arbitrary quotients without local splittings.
For the comparison fixing both endpoints on~126--128 the
translation \(T_{-\gamma b}\) uses \(\gamma\chi=2\).
Scan~142 asks for a middle block \(F_{11}\) with two prescribed
boundaries. Theorem~\ref{cbc:thm-block-comparison} constructs it
under this scalar hypothesis. The fixed-object test in
Theorem~\ref{scc:thm-strict-comparison} only requires
\(2b\in\chi\operatorname{Hom}(M,L)\).
In particular, over \(\mathbb Z\) with \(\chi=4\), the product
exists, yet \(b=1\) on the free line fails this last test.
\subsection{Two source cases of the preceding exact comparisons}
\label{rc:sec-source-reuses}

\paragraph{Finite constant transitive schemes.}
\label{rc:case-finite-transitive}
Let \(J\) be a finite nonempty transitive \(\Gamma\)-set,
and let \(\Gamma\) act on
\(X_J=\coprod_{j\in J}\operatorname{Spec}R\) by that
permutation and the identity on \(R\).
The corrected closed-subscheme assertion is exactly the finite-\(J\) case of Lemma~\ref{ep:lem-transitive-closed}. Its complete proof is
on p.~\pageref{ep:lem-transitive-closed:proof}.
The identification of data is the identity on
\(R,J,\Gamma\), the action and the given closed
immersion \(Y\hookrightarrow X_J\).
In particular the scalar map is the map to
\(\Gamma(Y,\mathcal O_Y)\).
The proved comparison writes
\[
 Y=\coprod_{j\in J}\operatorname{Spec}(R/I),\qquad
 R\longrightarrow\prod_{j\in J}R/I,\quad
       r\longmapsto(r+I)_j .
 \]
Its kernel is \(I\). Under scalar injectivity,
the inverse of each component's coordinate
quotient is \(r+0\mapsto r\); the disjoint union
of these maps is the inverse of the given
closed immersion. Thus the finite source case
has the asserted equality with the same actual
map, not merely an abstract isomorphism.
The zero-ring and empty-index boundary cases
are the explicit cases already treated in
that proof. This occurrence reuses the full
proved lemma and its exact quotient maps.

\paragraph{The local rank-one product parameter.}
\label{rc:case-rank-one-parameter}
For local rank-one endpoint modules, choose bases
\(m_i\) of \(M_i\) and \(l_i\) of \(L_i\), and write
\[
 b_i(m_i)=\beta_i l_i,\qquad
 u_i(m_i)=v_i l_i .
 \]
The isomorphisms from \(R\) send \(r\) to \(rm_i\)
or \(rl_i\), with inverse the corresponding
coordinate map. Their tensor products, together
with \(R\otimes_RR\to R,\ r\otimes s\mapsto rs\)
and inverse \(r\mapsto r\otimes1\), identify
\(b_1\otimes b_2\) with multiplication by
\(\beta_1\beta_2\).
Under these exact maps, the parameter law of
Proposition~\ref{ctd:prop-transition-factor} is
\[
 \begin{split}
 B&=\beta_1\beta_2,\\
 U&=v_1\beta_2+\beta_1v_2+\chi v_1v_2,\\
 B'&=(\beta_1+\chi v_1)(\beta_2+\chi v_2)
       =B+\chi U .
 \end{split}
 \]
Its coordinate transition is
\((\eta,\zeta)\mapsto(\eta,\zeta-U\eta)\),
with inverse \((\eta,\zeta)\mapsto(\eta,\zeta+U\eta)\).
It obeys
\[
 \Pi_{B'}T_{-U}=\Pi_B,\qquad
 \Pi_{B'}-\Pi_B=\chi U\,\operatorname{pr}_M,\qquad
 \Pi_B(\eta,\zeta)=\chi\zeta+B\eta .
 \]
Transporting through the inverse basis maps
recovers the tensor formulas for \(M_i,L_i\).
The complete proof, including the actual
extension counterexample to omission of
\(\chi\), is on
p.~\pageref{ctd:proof-transition-factor};
the transition cocycle and inverse change of
sign convention are proved on
p.~\pageref{ctd:proof-convention-cocycle}.
This gives precisely the local rank-one statement, with the factor and all morphisms retained.

\paragraph{What reduction modulo the scalar forgets.}
\label{rc:par-stabilizer}
On fixed free lines, changes of splitting act by
\(b\mapsto b+\chi u\). Thus the isomorphism classes for
these changes are \(R/\chi R\), with its ordinary
multiplication. At each object the automorphisms form
the additive group \(\operatorname{Ann}_R(\chi)\).
An inverse up to isomorphism is a \(c\) with \(bc+\chi a=1\)
for some \(a\in R\), by the same arrow formula. Multiplication
by \(b\) then acts invertibly on the automorphisms, with
inverse multiplication by \(c\), since \(bcv=v\) for \(\chi v=0\).
For instance \(1\) and \(3\) over \(\mathbb Z/4\) at \(\chi=2\)
give one invertible class with two automorphisms. This is the
fixed-basis calculation of ChatGPT Pro
\citep[R11--R13]{IVP84late135}
\citep[SA02-409]{IVD80134}. For changes of basis and descent
see Theorem~\ref{iec:thm-invertible}.
\subsection{Source readings and comparisons}
\subsubsection*{The later corrected transitive-scheme entry}
\label{rc:sf-finite-transitive}
In the corrected finite constant transitive case, the subscheme is closed, and the scalar map targets its own global functions. Its manuscript
locator is cote~84 scan~120,
last two lines, continued on~121,
first five lines
\citep{GrothCote84}.
The same pages are the source of Lemma~\ref{ep:lem-transitive-closed}.

The finite-\(J\) data identify by the
identity maps with the corresponding
data of that lemma. Its full proof
computes the common component ideal,
the scalar kernel and the inverse of
the given closed immersion. The
specialization is printed on
p.~\pageref{rc:case-finite-transitive}.
The literal source's ambient-function
target and the missing closedness were
already tested by the two exact
counterexamples in that proof and
discussed on p.~\pageref{ep:sf-closed-lemma}.

\begin{correction}[The repeated product parameter and the retained glyph on~146]
\label{rc:sf-product-parameter}
The local rank-one parameter law is on cote~84, scan~130, folio~129.
There Grothendieck displays
\(B=b_1\otimes b_2\) and the three-term
\(U\), while the final difference
line has \(+U(\eta)\) without the
factor \(\chi\).
The complete tensor expansion and its
actual extension counterexample are
already proved in
Proposition~\ref{ctd:prop-transition-factor}.
Its exact specialization by the
rank-one basis isomorphisms is on
p.~\pageref{rc:case-rank-one-parameter}.
The cocycle and both consistent signs
are those of
Proposition~\ref{ctd:prop-convention-cocycle}.

Scan~146, folio~145, circles the product parameter and
gives both changes \(b'_i=b_i+\chi u_i\)
\citep[scan~146]{GrothCote84}. We follow the transcription and
the reading of folio~145 by Claude Opus~5.5.
The earlier alternative \(\gamma\) for the scalar is recorded
in \citep[E146.1 and E146.3]{IVP84late135}.
The factor in the product law follows independently from
the two chosen changes of coordinates.

Compare Theorems~46.4--46.5 of the compilation \citep[\S46, pp.~230--233]{Hua2026}.
\end{correction}

\chapter{Scalar coefficients and tensor boundaries}
\label{ch:scalar-coefficients}
\section{The coefficient of an involution}
\label{sce:sec-involution}

A pair of reflections gives an appealing formula for a map
on the tensor product. Does the resulting map send the two
copies of the kernel to the places prescribed by the product?
This is a second test, even when both reflections square to the
identity. On scan~148 (folio~147), Grothendieck tries two formulas
\citep[scans~148--156]{GrothCote84}. The first starts from
\(\sigma_i=I-\gamma\pi_i\) and the boxed relation
\(\gamma\chi=2\). Here \(\pi_i\) denotes an endomorphism,
so a retraction with values in \(L_i\) is followed by the
inclusion \(a_i\). Compare the reading of folios~147--155 by Claude Opus~5.5
in the context of folios~141--157 and that in \citep[E148.1--2, E150.2 and E152.3]{IVP84late135}.

\begin{proposition}[The scalar defect and its exact annihilator]
\label{sce:prop-involution}
Let \(R\) be a commutative ring, \(E\) an \(R\)-module,
\(\chi,\gamma\in R\), and
\(\pi\in\operatorname{End}_R(E)\) with \(\pi^2=\chi\pi\).
For \(\sigma=I-\gamma\pi\), one has
\begin{equation}
 \sigma^2-I=\gamma(\gamma\chi-2)\pi.
 \label{sce:eq-defect}
\end{equation}
Consequently \(\sigma\) is an involution exactly when
\[
 \gamma(\gamma\chi-2)\in\operatorname{Ann}_R(\operatorname{im}\pi).
\]
The relation \(\gamma\chi=2\) always suffices.  For a faithful
image, the exact condition is \(\gamma(\gamma\chi-2)=0\);
for a faithful image and an invertible \(\gamma\), it is
\(\gamma\chi=2\).

For two such modules and operators, put
\[
 P_1=\pi_1\otimes I_{E_2},\qquad
 P_2=I_{E_1}\otimes\pi_2
 \quad\text{on }E_1\otimes_R E_2.
\]
Then
\begin{equation}
 I+\sigma_1\otimes\sigma_2
   =2I-\gamma(P_1+P_2)+\gamma^2P_1P_2.
 \label{sce:eq-tensor-operator}
\end{equation}
All these identities commute with extension of scalars.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{sce:proof-involution}
Multiplication in \(\operatorname{End}_R(E)\) gives
\[
 (I-\gamma\pi)^2-I
   =-2\gamma\pi+\gamma^2\pi^2
   =\gamma(\gamma\chi-2)\pi.
\]
For a scalar \(c\), the equation \(c\pi=0\) means exactly
that \(c\) annihilates every element of \(\operatorname{im}\pi\).
This proves the equivalence, including the zero module case.
Faithfulness identifies that annihilator with zero; multiplication
by \(\gamma^{-1}\) gives the last stated specialization.

The need to retain these qualifications has explicit examples.
Over \(R=\mathbb Z/4\), take \(E=R\), \(\chi=0\),
\(\gamma=1\) and \(\pi(x)=2x\).  The operator \(\pi\) is
nonzero, \(\pi^2=0\), and \(\sigma(x)=-x\).  Thus
\(\sigma^2=I\), although \(\gamma\chi=0\ne2\).
Here \(\operatorname{im}\pi=2R\), whose annihilator is
\(2R\), and the defect coefficient \(-2\) lies in it.
Over \(R=\mathbb Z\), take \(E=R\), \(\pi=I\),
\(\chi=1\) and \(\gamma=0\).  The image is faithful and
\(\sigma=I\), but \(\gamma\chi\ne2\).  This verifies
the role of invertibility of \(\gamma\) in the final specialization.

The operators \(P_1,P_2\) commute: both composites send
\(x\otimes y\) to \(\pi_1(x)\otimes\pi_2(y)\).
Their action on pure tensors also gives
\[
 \sigma_1\otimes\sigma_2
   =(I-\gamma P_1)(I-\gamma P_2).
\]
Expanding this expression proves~\eqref{sce:eq-tensor-operator}.
Pure tensors generate the tensor product, so the equations hold
on the full module.  Scalar extension preserves the displayed
operator compositions and coefficients, proving the last claim.
\end{proof}

\section{The two coefficient systems and their exact solution spaces}
\label{sce:sec-coefficient-space}

The same leaf begins a separate coefficient experiment with
\(\sigma_i=\lambda I+\mu\pi_i\).  Its three equations specify
the following affine scheme and all of its points
\citep{GrothCote84}.

\begin{proposition}[The second system and its intersection with the first]
\label{sce:prop-coefficients}
For every commutative ring \(R\), the tuples satisfying
\begin{equation}
 \lambda^2+1=\chi,\qquad \lambda\mu=-1,
       \qquad \mu^2=\gamma
 \label{sce:eq-second-system}
\end{equation}
are in natural bijection with \(R^\times\), by the mutually
inverse maps
\begin{equation}
 t\longmapsto(\chi,\gamma,\lambda,\mu)
       =(1+t^2,t^{-2},t,-t^{-1}),
       \qquad(\chi,\gamma,\lambda,\mu)\longmapsto\lambda.
 \label{sce:eq-solution-parameter}
\end{equation}
The coefficient projection factors through
\(\gamma(\chi-1)=1\).  Writing \(h=\chi-1\), its
coordinate-ring description is
\[
 \mathbb Z[h,h^{-1}]\longrightarrow\mathbb Z[t,t^{-1}],
       \qquad h\longmapsto t^2.
\]
This is the finite free algebra of rank two
\(\mathbb Z[h,h^{-1}][t]/(t^2-h)\), with basis \(1,t\).
For fixed \(\chi,\gamma\) satisfying \(\gamma(\chi-1)=1\),
the fiber on \(R\)-points is exactly
\[
 \{t\in R^\times:t^2=\chi-1\}.
\]

Adding the first coefficient relation \(\gamma\chi=2\)
to~\eqref{sce:eq-second-system} gives exactly
\[
 \chi=2,\qquad\gamma=1,\qquad
 \mu=-\lambda,\qquad\lambda^2=1.
\]
The universal coordinate ring of this intersection is
\(\mathbb Z[t]/(t^2-1)\), with \(t=\lambda\).
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{sce:proof-coefficients}
The equation \(\lambda\mu=-1\) makes \(\lambda\)
invertible, with inverse \(-\mu\).  Substitution into the
other two equations gives precisely
\(\chi=1+\lambda^2\), \(\gamma=\lambda^{-2}\), and
\(\mu=-\lambda^{-1}\).  Conversely these expressions satisfy
all three equations for every unit.  The two maps in
\eqref{sce:eq-solution-parameter} are therefore inverses.
Ring homomorphisms preserve the formulas and unit inverses,
which proves naturality.

This calculation also proves the full universal-ring
identification.  Put
\[
 C=\mathbb Z[\chi,\gamma,\lambda,\mu]
       /(\lambda^2+1-\chi,\lambda\mu+1,\mu^2-\gamma).
\]
The homomorphism \(C\to\mathbb Z[t,t^{-1}]\) given by
the four displayed coordinates has inverse
\(t\mapsto\lambda\), \(t^{-1}\mapsto-\mu\).
Their composites are identities on the generators, using
the three defining relations.  In particular,
\(\gamma(\chi-1)=\mu^2\lambda^2=1\).
The coefficient ring for this last equation has inverse maps
\[
 \mathbb Z[\chi,\gamma]/(\gamma(\chi-1)-1)
     \ \longleftrightarrow\ \mathbb Z[h,h^{-1}],
 \qquad
 \chi\leftrightarrow1+h,\quad\gamma\leftrightarrow h^{-1}.
\]
The parameter projection sends \(h\) to \(t^2\), as claimed.

In \(B=\mathbb Z[h,h^{-1}][t]/(t^2-h)\), the element
\(t\) has inverse \(h^{-1}t\).  The homomorphism
\(B\to\mathbb Z[t,t^{-1}]\) sending \(h\) to \(t^2\)
therefore has inverse sending \(t\) to its class in \(B\)
and \(t^{-1}\) to \(h^{-1}t\).  Both composites are
identities on their indicated generators.  Division by the
monic polynomial \(t^2-h\) gives a unique representative
\(a+bt\), proving the asserted free basis over
\(\mathbb Z[h,h^{-1}]\).  Base change gives the stated
fiber over every pair \((\chi,\gamma)\).

The coefficient equation alone does not ensure a point in
this fiber over the same ring.  Over \(\mathbb Q\),
\((\chi,\gamma)=(3,1/2)\) satisfies it, but a solution
would have \(\lambda^2=2\).  Writing a proposed solution
as \(a/b\) with relatively prime integers gives
\(a^2=2b^2\).  Then \(a\) is even, and substitution makes
\(b\) even, a contradiction.  In contrast the tuple
\[
 (\chi,\gamma,\lambda,\mu)=(5,1/4,2,-1/2)
\]
is a valid solution of the second system, with
\(\gamma\chi=5/4\ne2\).

Finally, subtracting \(\gamma(\chi-1)=1\) from
\(\gamma\chi=2\) gives \(\gamma=1\), and hence
\(\chi=2\).  The remaining equations give
\(\lambda^2=1\) and \(\mu=-\lambda\).
Conversely these four identities satisfy both systems.
The universal maps send \(t\) to \(\lambda\) in one
direction, and send \((\chi,\gamma,\lambda,\mu)\) to
\((2,1,t,-t)\) in the other.  Their composites are identities
on generators.  This proves the final ring isomorphism,
including rings with nontrivial square roots of unity and
rings of characteristic two.
\end{proof}

\paragraph{Which tensor operator do the two formulas give?}
\label{sce:par-two-tests}
Write \(A_i=a_i\pi_i\) with \(\pi_i:E_i\to L_i\) and
\(\pi_i a_i=\chi I\). Lift \(A_1,A_2\) to \(P_1,P_2\) on
the tensor product as above and put
\[
 F_\gamma=\chi I-P_1-P_2+\gamma P_1P_2.
\]
Compare the two expansions on scan~148 with the expression at
the foot of scan~150, expanded on
p.~\pageref{bwf:case-withdrawn-compatibility}.
In the first trial, if \(\gamma\chi=2\), then
\[
 I+(I-\gamma A_1)\otimes(I-\gamma A_2)=\gamma F_\gamma
\]
by~\eqref{sce:eq-tensor-operator}. The comparison in
\eqref{cbc:eq-full-comparison} uses \(F_\gamma\) itself.
The factor matters. Over \(\mathbb Z\), take
\(\chi=1,\ \gamma=2\) and split rows with \(L_i=M_i=\mathbb Z\)
and \(\pi_i\) the projection. On \(M_1\otimes M_2\) the two
reflections act together as the identity, so adding the identity
gives multiplication by two. The required block acts there by one.
At \(\chi=2,\gamma=1\) the operators agree. The last line on
scan~152 is cancelled, but scan~156 checks the formula explicitly
before a further line about the bar breaks off
\citep[K84-10, A152 and A156]{IVK84135}.

In the second trial put \(D_i=\lambda I+\mu A_i\). Substituting
\eqref{sce:eq-second-system} shows that
\[
 I+D_1\otimes D_2=F_\gamma,\qquad
 D_i^2-I=(\chi-2)(I-\gamma A_i).
\]
Indeed the three tensor coefficients are \(1+\lambda^2\),
\(\lambda\mu\) and \(\mu^2\). In the square the coefficient of
\(A_i\) is \(-2+\gamma\chi=-\gamma(\chi-2)\).
Now \((I-\gamma A_i)(I-A_i)=I\), since
\(\gamma(\chi-1)=1\). Thus \(D_i\) is involutive precisely
when \((\chi-2)E_i=0\). There is also a direct boundary test.
On \(a_1l\otimes x\), the operator \(F_\gamma\) gives
\((\gamma\chi-1)a_1l\otimes A_2x\), where the prescribed
coefficient is one. Free split lines with \(A_2\) sending
a quotient basis lift to the kernel generator detect the
coefficient. Agreement for all rows requires \(\gamma\chi=2\),
so the intersection in Proposition~\ref{sce:prop-coefficients}
is exactly the relevant one. Grothendieck tries the two formulas
in succession. The comparison here by GPT-6.3 Astra (OpenAI),
effort Ultra, uses the calculations of ChatGPT Pro
\citep[second part, \S1]{IVP84168}
\citep[MP-SA02-101 and R84-47--49]{IVD80134}.

\section{Endpoint scalars, the quotient by identities and the obstruction}
\label{sce:sec-endpoint-sheaf}

The lower part of the leaf proposes a scalar-endomorphism
sheaf and a sequence after quotienting by identities.  We
retain the scalar pair as part of the datum, so all maps
also apply to modules with nonzero annihilators
\citep{GrothCote84}.

Let \((X,\mathcal O)\) be a ringed space with commutative
structure sheaf and let
\begin{equation}
 0\longrightarrow L\xrightarrow{a}E\xrightarrow{q}M
       \longrightarrow0
 \label{sce:eq-row}
\end{equation}
be a locally split exact sequence of \(\mathcal O\)-modules.
Write \(\mathcal F=\mathcal Hom_{\mathcal O}(M,L)\).
Define the sheaf \(\widetilde{\mathcal H}\) of triples
\((u,\lambda,\mu)\) by
\[
 u\in\mathcal End_{\mathcal O}(E),\quad
 \lambda,\mu\in\mathcal O,\quad
 ua=a\lambda,\quad qu=\mu q.
\]
Let \(\mathcal H\) be the image sheaf under forgetting
\(\lambda,\mu\).  The injection
\[
 \Delta:\mathcal O\longrightarrow\widetilde{\mathcal H},
       \qquad r\longmapsto(rI_E,r,r)
\]
defines the quotient \(K=\widetilde{\mathcal H}/\Delta\mathcal O\)
in \(\mathcal O\)-modules.

\begin{theorem}[The scalar-endomorphism sequence and its global obstruction]
\label{sce:thm-endpoint-obstruction}
There are exact sequences of \(\mathcal O\)-modules
\begin{equation}
\begin{split}
 0&\longrightarrow\mathcal F
   \xrightarrow{h\mapsto(ahq,0,0)}\widetilde{\mathcal H}
   \xrightarrow{(u,\lambda,\mu)\mapsto(\lambda,\mu)}
       \mathcal O^2\longrightarrow0,\\
 0&\longrightarrow\mathcal F\longrightarrow K
   \xrightarrow{\delta}\mathcal O\longrightarrow0,
       \qquad\delta[u,\lambda,\mu]=\lambda-\mu.
\end{split}
 \label{sce:eq-endpoint-sequences}
\end{equation}
The first kernel is a square-zero ideal for composition of
endomorphisms.  The second quotient has the canonical inverse
identification
\begin{equation}
 K\longleftrightarrow
 \{(v,\nu,0)\in\widetilde{\mathcal H}\},\qquad
 [u,\lambda,\mu]\longmapsto(u-\mu I_E,\lambda-\mu,0),
 \label{sce:eq-normalized-representative}
\end{equation}
whose inverse takes the quotient class.

Choose local splittings \(s_i:M\to E\), and define
\(h_{ij}=a^{-1}(s_j-s_i)\).  They give the extension class
\([E]\in H^1(X,\mathcal F)\) with this sign convention.
The connecting maps on global sections in the two sequences
are, respectively,
\begin{equation}
 (\lambda,\mu)\longmapsto(\mu-\lambda)[E],
       \qquad \nu\longmapsto-\nu[E].
 \label{sce:eq-obstruction}
\end{equation}
In particular a global endpoint pair lifts precisely when
its displayed class vanishes.

Forgetting the scalar pair gives the exact kernel
\[
 \ker(\widetilde{\mathcal H}\to\mathcal H)
   =\operatorname{Ann}(L)\oplus\operatorname{Ann}(M),
       \qquad(\lambda,\mu)\longmapsto(0,\lambda,\mu).
\]
The induced surjection
\(K\to\mathcal H/(\mathcal O I_E)\) has kernel
\begin{equation}
 \frac{\operatorname{Ann}(L)\oplus\operatorname{Ann}(M)}
      {\Delta\operatorname{Ann}(E)},
       \qquad[\lambda,\mu]\longmapsto[(0,\lambda,\mu)].
 \label{sce:eq-forgetful-kernel}
\end{equation}
All quotients and surjections here are sheaf statements.
\end{theorem}

\begin{proof}\leavevmode\phantomsection\label{sce:proof-endpoint-obstruction}
Composition and componentwise addition preserve the two
defining endpoint equations.  The triple
\((I_E,1,1)\) is the identity for composition, and the
scalar triples \(\Delta(r)\) are central.  The map
\(\Delta\) is injective even when \(E=0\), because its
two scalar coordinates still record \(r\).

Suppose the endpoint scalars of \(u\) are zero.  The
equation \(qu=0\) factors \(u\) uniquely through the
injection \(a\), as \(u=av\) with \(v:E\to L\).
Then \(ua=0\) and injectivity of \(a\) give \(va=0\),
so \(v\) factors uniquely as \(hq\).  Thus
\(u=ahq\), with \(h\in\mathcal F\) unique.
Conversely every such map has zero endpoint scalars.
The product of two kernel maps is
\(ahqah'q=0\), since \(qa=0\).

A local splitting \(s:M\to E\) gives mutually inverse
coordinate maps
\[
 L\oplus M\longrightarrow E,\quad(l,m)\mapsto a(l)+s(m),
 \qquad
 x\longmapsto\bigl(a^{-1}(x-s(qx)),qx\bigr).
\]
In these coordinates every triple is uniquely of the form
\[
 (l,m)\longmapsto(\lambda l+h(m),\mu m),
       \qquad h\in\mathcal Hom(M,L).
\]
This gives a local lift for every scalar pair and proves
the first sheaf sequence is exact.  These formulas also
prove the asserted injectivity of its kernel map without
any faithfulness assumption on the endpoint modules.

The normalization in~\eqref{sce:eq-normalized-representative}
does not depend on the representative: adding
\((rI_E,r,r)\) changes neither \(u-\mu I_E\) nor
\(\lambda-\mu\).  Its output has last scalar zero and
satisfies the required endpoint equations.  Taking its
quotient class reverses the construction, because the
subtracted triple is exactly \(\Delta(\mu)\).
On a triple with last scalar zero the normalization is
already the identity.  These are the two inverse
identities.  The endpoint difference identifies
\(\mathcal O^2/\Delta\mathcal O\) with \(\mathcal O\)
by \([\lambda,\mu]\mapsto\lambda-\mu\), inverse
\(\nu\mapsto[\nu,0]\).  Exactness of the second row
now follows from the first row and these explicit maps.

For the connecting homomorphism, take a global pair
\((\lambda,\mu)\) and its local diagonal lifts
\[
 u_i(a(l)+s_i(m))=a(\lambda l)+s_i(\mu m).
\]
Since \(s_j=s_i+ah_{ij}\), evaluation on \(s_i(m)\)
and on \(a(l)\) gives
\[
 u_j-u_i=a\bigl((\mu-\lambda)h_{ij}\bigr)q.
\]
Thus the connecting cocycle, in the convention that a
local lift has differential \(u_j-u_i\), is
\((\mu-\lambda)h_{ij}\).  This proves the first formula
in~\eqref{sce:eq-obstruction}.  The representative
\((\nu,0)\) for the quotient gives the second.
The cocycles \(h_{ij}\) satisfy
\(h_{ij}+h_{jk}=h_{ik}\).  Replacing the splittings by
\(s_i+at_i\) changes them by \(t_j-t_i\), so their
cohomology class is independent of the choices.

For completeness, the vanishing criterion gives the
actual lift.  When the cocycle of the \(u_i\) is a
coboundary, after refining the splitting cover choose
\(b_i\in\mathcal F\) with
\[
 (\mu-\lambda)h_{ij}+b_j-b_i=0.
\]
Then the endomorphisms \(u_i+ab_iq\) agree on overlaps
and glue to the desired global lift.  Conversely a
global lift differs locally from \(u_i\) by a unique
\(ab_iq\); agreement on overlaps gives this same
coboundary equation.  This also proves the criterion
directly in the degree-one cocycle description of
\(H^1(X,\mathcal F)\).

An element forgotten to zero has \(u=0\), so its two
endpoint equations are exactly \(\lambda L=0\) and
\(\mu M=0\).  This proves the first forgetful kernel.
An element of \(K\) that vanishes in
\(\mathcal H/(\mathcal O I_E)\) has, locally, a
representative \((rI_E,\lambda,\mu)\).  Subtracting
\(\Delta(r)\) gives
\((0,\lambda-r,\mu-r)\), with the two scalar entries
in the indicated annihilators.  Two such representatives
differ by a scalar triple precisely when that scalar
annihilates \(E\).  This proves the map and inverse
description of the kernel in~\eqref{sce:eq-forgetful-kernel}.
It also proves exactness and surjectivity as sheaf maps.
Local splitting identifies
\(\operatorname{Ann}(E)\) with
\(\operatorname{Ann}(L)\cap\operatorname{Ann}(M)\),
so the diagonal submodule in that formula is explicit.
\end{proof}

\paragraph{An exact obstruction on the projective line.}
Let \(X=\mathbb P^1_k\), with homogeneous coordinates
\([X:Y]\), and consider
\[
 \begin{gathered}
 0\longrightarrow\mathcal O(-2)
   \xrightarrow{\ a\ }\mathcal O(-1)^2
   \xrightarrow{\ q\ }\mathcal O\longrightarrow0,\\
 a(z)=(-Yz,Xz),\qquad q(v,w)=Xv+Yw.
 \end{gathered}
\]
On the chart \(X\ne0\), put \(t=Y/X\).  The maps in
the corresponding tautological frames are
\(a_X(z)=(-tz,z)\), \(q_X(v,w)=v+tw\), with splitting
\(s_X(1)=(1,0)\).  On the chart \(Y\ne0\), they are
\(a_Y(z)=(-z,t^{-1}z)\),
\(q_Y(v,w)=t^{-1}v+w\), with splitting
\(s_Y(1)=(0,1)\).  These formulas prove local exactness
and supply inverse decompositions as in the theorem.
The frame of \(\mathcal O(-1)\) on the second chart is
\(t^{-1}\) times that on the first.  Thus on the overlap
\[
 s_Y-s_X=(-1,t^{-1})=a_X(t^{-1}).
\]
The extension cocycle is \(t^{-1}\) in the first
\(\mathcal O(-2)\) frame.  A coboundary there has the form
\[
 t^{-2}g(t^{-1})-f(t),\qquad f\in k[t],\quad
       g\in k[s].
\]
Here \(g(t^{-1})\) substitutes \(s=t^{-1}\).  After
multiplication by \(t^{-2}\), its exponents are at most \(-2\), while
the exponents of \(f(t)\) are at least zero.  Their
difference cannot equal \(t^{-1}\), by uniqueness of
Laurent coefficients.  The class \([E]\) is nonzero.

The same frame comparison shows
\[
 H^0(\mathbb P^1,\mathcal O(-1))=0,\qquad
 H^0(\mathbb P^1,\mathcal O(-2))=0.
\]
Indeed, equality of the two local polynomial expressions would equate
disjoint ranges of Laurent exponents.  It gives
\(H^0(\mathbb P^1,\mathcal O)=k\) as well, since then
the common exponent range consists only of zero.
In particular there is no global splitting: it would lift
\(1\in\Gamma(\mathcal O)\) to a section of
\(\mathcal O(-1)^2\), whose space of global sections is zero.
This verifies the nonzero extension class through its
splitting torsor as well as its displayed cocycle.
The obstruction formula consequently sends a pair
\((\lambda,\mu)\in k^2\) to
\((\mu-\lambda)[E]\), which vanishes exactly for the
diagonal pairs.  These pairs lift by scalar endomorphisms.
For \(K\), its injection of global sections into \(k\)
has image the kernel of \(\nu\mapsto-\nu[E]\).
This kernel is zero.  Hence
\[
 \Gamma(X,K)=0,\qquad \Gamma(X,\mathcal O)=k.
\]
This computes the global-section failure using the
specified exact row and cocycle.

\paragraph{The scalar ambiguity over a nonreduced point.}
Take \(R=\mathbb Z/4\), \(L=M=R/(2)\), and
\(E=L\oplus M\) with its coordinate injection and
projection.  The triple \((0,2,0)\) satisfies both
endpoint equations.  Its class in \(K\) is nonzero:
an equality with \((rI_E,r,r)\) would force both
\(r=2\) and \(r=0\) in \(R\).
Its forgotten endomorphism is zero.  Here
\[
 \operatorname{Ann}(L)=\operatorname{Ann}(M)
   =\operatorname{Ann}(E)=2R,
\]
and the kernel in~\eqref{sce:eq-forgetful-kernel} is
\((2R\oplus2R)/\Delta(2R)\), with its two classes
represented by \((0,0)\) and \((2,0)\).
This checks the precise contribution of the paired
scalars to the proposed quotient sequence.
\subsection{Source readings and comparisons}
\subsubsection*{The sufficient coefficient and the exact operator condition}
\label{sce:sf-involution-coefficient}
Cote~84, scan~148 (folio~147), writes
\(\sigma_i=I-\gamma\pi_i\) at the top and boxes
\(\gamma\chi=2\) beside the tensor calculation.
Proposition~\ref{sce:prop-involution} proves the complete
formula and its annihilator criterion.  The
\(\mathbb Z/4\) example has a nonzero operator with a
nonfaithful image; the integral example has faithful
image and zero \(\gamma\).  Both satisfy the exact
involution identity, and each verifies the precise
coefficient condition that survives in its case.

The tensor calculation defines
\(P_1=\pi_1\otimes I\) and \(P_2=I\otimes\pi_2\)
as endomorphisms of the same tensor product.  Their
composite is \(\pi_1\otimes\pi_2\), as the proof
checks on generators.  This supplies the explicit
typed meaning of the manuscript's tensor notation.
The square-defect proof, examples and original-image
comparison are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\subsubsection*{The later coefficient experiment}
\label{sce:sf-second-system}
The middle of the same leaf writes
\(\sigma_i=\lambda I+\mu\pi_i\), then separates and
underlines the equations
\(\lambda^2+1=\chi\), \(\lambda\mu=-1\) and
\(\mu^2=\gamma\).  They follow the first boxed
relation on the page but constitute a separate
coefficient experiment.  Eliminating \(\lambda,\mu\) gives the necessary equation
\(\gamma(\chi-1)=1\). See p.~\pageref{sce:par-two-tests}
for the different factors in the two tensor formulas.

Proposition~\ref{sce:prop-coefficients} supplies the full
solution functor and its inverse coordinate maps.
It also computes the projection to the two coefficient
parameters, including its finite free rank-two algebra
and a rational point with no rational lift.  The source's
two systems have the stated intersection, with its full
coordinate ring and maps.  The explicit tuple with
\(\lambda=2\) verifies that the second system itself
does not impose \(\chi=2\) and \(\gamma=1\).
These solution-space calculations and the comparison with the original are by GPT-6 Astra (OpenAI),
ChatGPT Pro mode.

\subsubsection*{The unfinished scalar-endomorphism sequence}
\label{sce:sf-endpoint-sequence}
The lower part of scan~148 introduces
\(\mathcal H_i\) with an unfinished kernel description
and sketches an arrow from \(\operatorname{Hom}(M,L)\)
to \(\mathcal H/\mathrm{id}\), followed by
\((\mathcal O\times\mathcal O)/\mathcal O\).
The word preceding ``endom.'' is uncertain; the
displayed modules and scalar formulas used here are
legible.

Theorem~\ref{sce:thm-endpoint-obstruction} retains the
two endpoint scalars in \(\widetilde{\mathcal H}\),
proves the exact sequence and gives the canonical
representative of each quotient class with last
scalar zero.  Its explicit forgetful map recovers
\(\mathcal H/(\mathcal O I_E)\) and computes precisely
the annihilator quotient in its kernel.  Thus the
relationship to the source's displayed quotient is
proved even when the endpoint modules are not faithful.

For global sections, the two connecting homomorphisms
are computed from the actual change of splitting.
Their signs are fixed by
\(h_{ij}=a^{-1}(s_j-s_i)\).  The projective-line row
\(\mathcal O(-2)\to\mathcal O(-1)^2\to\mathcal O\)
has cocycle \(t^{-1}\), computed with the stated
homogeneous coordinate maps.  It gives a zero global
section space for the middle quotient and a nonzero
one for its target.  The separate nonreduced point
example gives a nonzero scalar-bearing quotient class
whose underlying endomorphism is zero.  All factor maps,
inverse representatives, cocycles and examples are
proved here by GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\section{Trace complements with their endpoint scalars}
\label{sca:sec-trace-complements}

Grothendieck writes the trace-complement formula on the lower
part of cote~84 scan~148
\citep[scan~148, folio~147]{GrothCote84}.
In split coordinates on two free lines this is the standard
involution of the upper triangular matrix algebra, an example of
an exceptional ring in the sense of
\citet[Definition~3.3 and Example~4.11, pp.~14 and~19]{IVVoightLow173}.
We can see exactly which part of that description persists on
an extension. Write \(h=(u,\lambda,\mu)\) for an endomorphism
with its two specified endpoint scalars, as in
Theorem~\ref{sce:thm-endpoint-obstruction}
\citep[E148.3--4]{IVP84late135}.

\paragraph{The ideal in the triangular algebra.}
\label{sca:par-exceptional}
Subtract \(\mu\) times the unit. This splits off the scalars
and identifies the complementary summand with the left ideal
\(\mathfrak n\) of triples \(x=(v,\nu,0)\), as in
\eqref{sce:eq-normalized-representative}. For \(x,y\in\mathfrak n\)
the operator of \(y\) has image in the kernel of the row and
the operator of \(x\) acts there by \(\nu\). Hence
\(xy=\nu y\), including the scalar coordinates.
This is Voight's multiplication, with functional
\(x\mapsto\nu=\lambda-\mu\) on the normalized summand.
For the two free lines, the two entries of the top row of
\(\left(\begin{smallmatrix}\nu&w\\0&0\end{smallmatrix}\right)\)
give exactly his coordinates. His conjugation sends \(x\) to
\(\nu 1-x\) and fixes scalars. Adding back \(\mu 1\) gives the
formula below. The ideal \(\mathfrak n\) is defined without a splitting
of the original extension. We use Voight's terminology under
his finite, faithfully projective, constant rank hypotheses.
The proof below works for arbitrary endpoint modules and also
determines when the scalar labels may be discarded
\citep[MP-SA02-102, CL-SA02-203--204]{IVD80134}.

\begin{theorem}[The scalar-retaining trace complement]
\label{sca:thm-trace-complement}
Let \(R\) be commutative and let
\[
0\longrightarrow L\xrightarrow{a}E\xrightarrow{q}M
\longrightarrow0
\]
be an exact sequence of \(R\)-modules. Define the \(R\)-algebra
\[
\widetilde H=
\{(u,\lambda,\mu):u\in\operatorname{End}_R(E),\
ua=\lambda a,\ qu=\mu q\},
\]
with componentwise addition,
\[
(u,\lambda,\mu)(v,\lambda',\mu')
=(uv,\lambda\lambda',\mu\mu'),
\qquad 1=(I_E,1,1).
\]
Its trace and norm are \(t=\lambda+\mu\) and \(N=\lambda\mu\).
The map
\[
\sigma(u,\lambda,\mu)
=((\lambda+\mu)I_E-u,\mu,\lambda)
\]
is an \(R\)-linear unital anti-involution. It preserves \(t,N\),
its norm is multiplicative, and
\[
u^2-(\lambda+\mu)u+\lambda\mu I_E=0,\qquad
u\bigl((\lambda+\mu)I_E-u\bigr)=\lambda\mu I_E.
\]
Let \(H\) be the image of
\(\rho:\widetilde H\to\operatorname{End}_R(E)\),
\(\rho(u,\lambda,\mu)=u\).
The anti-involution descends along this exact map precisely when
\[
\operatorname{Ann}_R(L)=\operatorname{Ann}_R(M)
=\operatorname{Ann}_R(E).
\]
For a split sequence this is equivalent to
\(\operatorname{Ann}_R(L)=\operatorname{Ann}_R(M)\).
\end{theorem}

\begin{proof}\leavevmode\phantomsection
\label{sca:proof-trace-complement}
The defining equations are preserved by addition, scalar
multiplication and composition, so the displayed algebra is
well defined. The scalar map is
\(r\mapsto(rI_E,r,r)\); the two retained coordinates make it
injective, even when \(E\) is not faithful.

For \(h=(u,\lambda,\mu)\), the image of \(u-\mu I_E\)
lies in \(\ker q=\operatorname{im}a\).
There is a unique linear map \(v:E\to L\) such that
\[
u-\mu I_E=av.
\]
The endomorphism \(u-\lambda I_E\) annihilates \(\operatorname{im}a\).
Consequently
\[
(u-\lambda I_E)(u-\mu I_E)=0.
\]
Expanding this exact composition proves the quadratic identity.
Its scalar-coordinate counterparts hold as well, so in
\(\widetilde H\) we have
\(h^2-t(h)h+N(h)1=0\).

The proposed complement has restriction \(\mu a\) on \(L\)
and quotient action \(\lambda q\), proving that it belongs
to \(\widetilde H\). Its two scalar coordinates are exchanged;
its trace stays \(t(h)\). Applying it twice therefore gives
\[
t(h)I_E-\bigl(t(h)I_E-u\bigr)=u
\]
and restores both coordinates. It fixes the unit and is linear.

We verify the order of multiplication without commutativity of
\(\widetilde H\). Apply the quadratic identity to \(h+k\)
and subtract its identities for \(h\) and \(k\). With
\(k=(v,\lambda',\mu')\), we obtain in \(\widetilde H\)
\[
hk+kh-t(h)k-t(k)h
+(\lambda\mu'+\lambda'\mu)1=0.
\]
Thus
\[
\begin{aligned}
\sigma(k)\sigma(h)
&=(t(k)1-k)(t(h)1-h)\\
&=t(h)t(k)1-t(k)h-t(h)k+kh\\
&=(\lambda\lambda'+\mu\mu')1-hk\\
&=t(hk)1-hk=\sigma(hk).
\end{aligned}
\]
The third equality uses the displayed polarized identity.
Multiplicativity of \(N\) follows directly from
\((\lambda\lambda')(\mu\mu')
=(\lambda\mu)(\lambda'\mu')\).
Exchange of \(\lambda,\mu\) preserves the trace and norm.
The already proved quadratic equation gives \(h\sigma(h)=N(h)1\)
and also \(\sigma(h)h=N(h)1\). These equations in particular
prove the asserted operator identity.

Here are the actual triangular coordinates when a splitting
\(s:M\to E\) has been chosen. Put
\(p(e)=a^{-1}(e-sq(e))\).
The mutually inverse maps
\[
L\oplus M\longrightarrow E,\quad(l,m)\mapsto al+sm,
\qquad e\longmapsto(pe,qe)
\]
identify \(\widetilde H\) with
\(R\oplus R\oplus\operatorname{Hom}_R(M,L)\) by
\[
(u,\lambda,\mu)\longmapsto(\lambda,\mu,pus).
\]
The inverse constructs
\[
u(al+sm)=a(\lambda l+w m)+s(\mu m).
\]
Under these inverse maps multiplication is
\[
(\lambda,\mu,w)(\lambda',\mu',w')
=(\lambda\lambda',\mu\mu',\lambda w'+\mu' w),
\]
and the complement is
\[
(\lambda,\mu,w)\longmapsto(\mu,\lambda,-w).
\]
Substitution verifies both inverse constructions and every
component of the multiplication formula.

To examine the forgetting map, its kernel is exactly
\[
K=\{(0,\lambda,\mu):
\lambda\in\operatorname{Ann}_R(L),\
\mu\in\operatorname{Ann}_R(M)\}.
\]
Indeed, \(a\) is injective and \(q\) is surjective, so the
two scalar equations for the zero endomorphism are precisely
the two stated annihilator conditions. The quotient map
\(\widetilde H/K\to H\) sends the class of \((u,\lambda,\mu)\)
to \(u\); its inverse sends \(u\) to the class of any retained
pair representing it. Two representatives differ by the exact
kernel just computed, which proves that this inverse is well
defined.

The complement induces a map on \(H\) exactly when
\(\sigma(K)\subset K\). This is necessary because two
representatives of zero must still represent zero, and
sufficient because their complements then have the same image;
involutivity gives the inverse inclusion. For an element of \(K\)
the operator component of its complement is
\[
(\lambda+\mu)I_E.
\]
Its vanishing for all such pairs is equivalent to
\[
\operatorname{Ann}_R(L)\subset\operatorname{Ann}_R(E),
\qquad
\operatorname{Ann}_R(M)\subset\operatorname{Ann}_R(E),
\]
by taking either coordinate zero. Conversely these inclusions
kill every sum. An annihilator of \(E\) annihilates its submodule
\(L\) and its quotient \(M\), so the two inclusions are exactly
the three equalities in the statement. In the split case
\[
\operatorname{Ann}_R(E)
=\operatorname{Ann}_R(L\oplus M)
=\operatorname{Ann}_R(L)\cap\operatorname{Ann}_R(M),
\]
as follows by evaluating the scalar on \((l,0)\) and \((0,m)\).
This proves the last assertion and all claims.
\end{proof}

The descent condition detects a concrete nonsplit obstruction.
Take \(R=\mathbb Z/4\mathbb Z\), \(E=R\), \(L=M=R/(2)\),
with \(a(\bar r)=2r\) and \(q\) the quotient map.
The sequence is exact. The pair \((0,2,0)\) belongs to \(K\)
and forgets to the zero endomorphism. Its complement forgets
to \(2I_E\), which takes \(1\) to \(2\ne0\).
Here both endpoint annihilators are \((2)\), whereas
\(\operatorname{Ann}_R(E)=0\). The exact quotient map therefore
has no induced trace complement in this example.
The row is nonsplit: a lift \(x\) of \(\bar1\) is odd, so
\(2x=2\ne0\), while any linear section would give \(2x=0\).

The order in the anti-involution also has an explicit witness.
For \(L=M=\mathbb Z\) and \(E=L\oplus M\), take
\[
u=\begin{pmatrix}1&0\\0&0\end{pmatrix},
\qquad v=\begin{pmatrix}0&1\\0&0\end{pmatrix}.
\]
Then \(uv=v\), \(\sigma(u)=\left(\begin{smallmatrix}0&0\\0&1\end{smallmatrix}\right)\)
and \(\sigma(v)=-v\). Hence
\[
\sigma(uv)=-v=\sigma(v)\sigma(u),\qquad
\sigma(u)\sigma(v)=0.
\]
These are the actual two products in the same triangular algebra.

\section{The scalar identity corrected on the manuscript page}
\label{sca:sec-scalar-correction}

\begin{lemma}[The corrected scalar polynomial]
\label{sca:lem-scalar-polynomial}
For every commutative ring \(R\) and \(\chi,\delta\in R\),
\[
-\chi(1-\delta\chi)+2\chi(1-\delta\chi)+\delta\chi^2=\chi.
\]
\end{lemma}
\begin{proof}\leavevmode\phantomsection
\label{sca:proof-scalar-polynomial}
In the integral polynomial ring \(\mathbb Z[X,D]\), expansion gives
\[
-X+DX^2+2X-2DX^2+DX^2=X.
\]
The unique unital homomorphism
\(\mathbb Z[X,D]\to R\) taking \(X\) to \(\chi\) and \(D\) to
\(\delta\) sends this identity to the displayed one.
\end{proof}

Grothendieck writes the corrected identity and crosses out the
intermediate incompatible line on cote~84 scan~152
\citep[scan~152, folio~151]{GrothCote84}.
The identity holds through the given polynomial evaluation map
without a further scalar equation.
The cancelled box does not settle a choice of sign
\citep[K84-10, A152]{IVK84135}
\citep[SA02-211--212 and CL-SA02-206]{IVD80134}. The separate coefficient
equations occurring lower on that page are examined through
their actual maps below.

\section{Universal coefficients and the defects of a fixed pair}
\label{sca:sec-universal-coefficients}

Let
\[
0\longrightarrow L_i\xrightarrow{a_i}E_i\longrightarrow M_i
\longrightarrow0,\qquad
\pi_i:E_i\longrightarrow L_i,\quad\pi_i a_i=\chi I_{L_i},
\]
be two exact rows. On \(B=E_1\otimes_R E_2\), put
\[
P_1=(a_1\pi_1)\otimes I,\qquad
P_2=I\otimes(a_2\pi_2),\qquad
J=L_1\otimes_R L_2,\qquad j_0=a_1\otimes a_2.
\]
The two operators commute, and \(P_i^2=\chi P_i\).
We use \(j_0\) as the displayed map; no injectivity of its
tensor factors is assumed without a splitting.

\begin{theorem}[The coefficient space and its exact relation maps]
\label{sca:thm-universal-coefficients}
For \(\alpha,\beta_1,\beta_2,\delta\in R\), define
\[
F=\alpha I_B+\beta_1P_1+\beta_2P_2+\delta P_1P_2.
\]
The identities
\[
\begin{aligned}
F(a_1l\otimes x)&=j_0(l\otimes\pi_2x),\\
F(x\otimes a_2l)&=j_0(\pi_1x\otimes l)
\end{aligned}                                                    \tag{1}
\]
hold for every such pair of rows precisely for the coefficients
\[
\beta_1=\beta_2=1-\delta\chi,\qquad
\alpha=-\chi(1-\delta\chi).
\]
For one fixed pair, the exact necessary and sufficient conditions
are the vanishing of the following two maps:
\[
\begin{aligned}
D_1&=(\alpha+\chi\beta_1)(a_1\otimes I)
 +(\beta_2+\delta\chi-1)P_2(a_1\otimes I),\\
D_2&=(\alpha+\chi\beta_2)(I\otimes a_2)
 +(\beta_1+\delta\chi-1)P_1(I\otimes a_2).
\end{aligned}                                                    \tag{2}
\]
Their domains are \(L_1\otimes E_2\) and \(E_1\otimes L_2\).
When they vanish, the map
\[
[z,l]\longmapsto Fz+j_0l
\]
is a well-defined linear map from the intrinsic quotient
\[
P=\frac{B\oplus J}
{\langle(a_1u\otimes x,-u\otimes\pi_2x),\
(x\otimes a_2v,-\pi_1x\otimes v)\rangle}
\quad\text{to }B.
\]
Conversely, this prescribed formula factors through \(P\)
only when both maps in~(2) vanish.
\end{theorem}

\begin{proof}\leavevmode\phantomsection
\label{sca:proof-universal-coefficients}
Composition with \(a_1\otimes I\) replaces \(P_1\) by \(\chi I\).
The map on the right of the first identity in~(1) is
\(P_2(a_1\otimes I)\). Subtracting these maps gives \(D_1\).
The second identity gives \(D_2\) in exactly the same way, by
using \(P_2(I\otimes a_2)=\chi(I\otimes a_2)\).
This proves the equivalence for a fixed pair, with the full
tensor maps still present.

The stated coefficient formulas make all four scalar
coefficients of~(2) zero, proving sufficiency for every pair.
For necessity one universal test pair suffices over this
same ring. Take each \(L_i=M_i=R\), let \(E_i\) have basis
\(l_i,m_i\), and set
\[
a_i(1)=l_i,\qquad \pi_i(l_i)=\chi,\qquad\pi_i(m_i)=1.
\]
These are split exact rows. Evaluate \(D_1\) on \(1\otimes m_2\):
its value is
\[
(\alpha+\chi\beta_1)l_1\otimes m_2
+(\beta_2+\delta\chi-1)l_1\otimes l_2.
\]
The two displayed elements belong to a free basis of \(B\);
their two coordinate projections force both coefficients to
vanish. Evaluating \(D_2\) on \(m_1\otimes1\) likewise gives
\[
\alpha+\chi\beta_2=0,\qquad \beta_1+\delta\chi-1=0.
\]
The last equation and its first-factor counterpart give
\(\beta_1=\beta_2=1-\delta\chi\) directly. Either remaining
equation then gives \(\alpha=-\chi(1-\delta\chi)\).
No cancellation of \(\chi\), a tensor map or an operator has
been used.

The coefficient parameter space is given by an actual pair
of inverse ring maps. Let
\[
\mathcal A=
\mathbb Z[X,A,B_1,B_2,D]/
(A+XB_1,A+XB_2,B_1+XD-1,B_2+XD-1).
\]
Define \(\mathcal A\to\mathbb Z[X,D]\) by
\[
X\mapsto X,\quad D\mapsto D,\quad
B_i\mapsto1-DX,\quad A\mapsto-X(1-DX).
\]
All four defining relations map to zero. The reverse homomorphism
takes \(X,D\) to their classes in \(\mathcal A\).
Their composites fix \(X,D\); the relations in \(\mathcal A\)
give \([B_i]=1-[D][X]\) and
\([A]=-[X](1-[D][X])\), so the other composite fixes every
generator too. These are inverse isomorphisms.
They represent exactly the coefficient assignments just proved.

Finally define \(B\oplus J\to B\) by \((z,l)\mapsto Fz+j_0l\).
On its first family of quotient relations its values are
exactly \(D_1(u\otimes x)\), and on the second they are
\(D_2(x\otimes v)\). It kills the relation submodule precisely
when both maps vanish. The universal property of a quotient
therefore gives the asserted map, and proves its uniqueness
and the converse.
\end{proof}

The fixed-pair criterion permits coefficients outside the
universal parameter space through explicit maps. Over
\(R=\mathbb Z\), take nonzero split rows \(L_i=M_i=\mathbb Z\),
\(\chi=0\), and \(\pi_i=0\). Put
\[
\alpha=0,\quad\beta_1=0,\quad\beta_2=1,\quad\delta=0.
\]
Here \(P_1=P_2=F=0\), and both right sides of~(1) vanish.
Thus the quotient map exists, while
\(\beta_1\ne\beta_2\). The scalar equation
\(\chi(\beta_1-\beta_2)=0\) holds in this example and gives
no equality of those two scalars.

For nonfaithful scalar action, take instead
\(L_i=M_i=\mathbb Z/2\mathbb Z\) and
\(E_i=L_i\oplus M_i\) as \(\mathbb Z\)-modules, again with
\(\chi=0,\pi_i=0\). The tensor \(B\) is nonzero and is killed
by \(2\): the elementary tensors identify it with
\((\mathbb Z/2\mathbb Z)^4\), with inverse the four coordinate
maps. With \(\alpha=2\) and \(\beta_1=\beta_2=\delta=0\),
the operator \(F=2I_B\) is zero. Both defects vanish although
\(\alpha\ne0\) in the scalar ring. This proves the exact
annihilator obstruction to cancelling the displayed identity
operator on a particular module.

\paragraph{The fourth column.}
\label{sca:par-fourth-column}
What is still needed for a strict comparison? In split coordinates
write \(\pi_i(l,m)=\chi l+b_i m\). The three columns of scan~164
test the input relations, as does the calculation on scan~158.
The larger boxed equation repeats one consequence of the
other two. Its left side minus its right side is
\[
 (\alpha+\chi\beta_1)+\chi(\beta_2+\delta\chi-1).
\]
In this formula \(\delta\) is the \(\gamma\) of scan~164.
On scan~158 the letter \(\gamma\) denotes the coefficient
of \(P_1\) instead. A scalar killing \(\pi_2(E_2)\) can be
recovered as zero if that image is faithful. To reach even this
test from a tensor equation one must first account for the
factor \(L_1\), as in the maps \(D_1,D_2\) of the theorem
\citep[E158.1--2, E164.2--3]{IVP84late135}.
The missing column is the one on \(M_1\otimes M_2\)
\citep[scans~156, 158 and 164]{GrothCote84}
\citep[second part, \S1]{IVP84168}
\citep[SA02-217 and CL-SA02-207]{IVD80134}.
Insert the universal coefficients of
Theorem~\ref{sca:thm-universal-coefficients}. Modulo the first
summand \(L_1\otimes L_2\) the column of \(F\) is
\[
 \big((1-\delta\chi)(b_1\otimes I),\
      (1-\delta\chi)(I\otimes b_2),\
      -\chi(1-\delta\chi)I\big)^{\mathrm t}.
\]
Indeed \(P_1P_2\) lands in the omitted summand. Subtract the
column of \(\chi I-P_1-P_2\) required by
\eqref{cbc:eq-quotient-section} in \S\ref{cbc:sec-comparison-block}. The three differences are
\[
 (2-\delta\chi)(b_1\otimes I),\qquad
 (2-\delta\chi)(I\otimes b_2),\qquad
 \chi(\delta\chi-2)I.
\]
Their simultaneous vanishing is exactly the other triangle.
Thus \(\delta\chi=2\) works universally. Taking the two \(b_i\)
to be identities on free lines forces that equation for a
universal choice. On a given pair the last entry alone can miss
both mixed components. Take free lines over \(\mathbb Z\),
\(\chi=0\) and \(b_i=1\).

There is also a precise parameter map for the scalar step on
scan~156. Its first equation is
\[
-\chi(1-\delta\chi)=\chi
\quad\Longleftrightarrow\quad
\chi(\delta\chi-2)=0.
\]
The quotient homomorphism
\[
\mathbb Z[X,D]/(X(DX-2))
\longrightarrow\mathbb Z[X,D]/(DX-2)
\]
induces the inclusion of the stronger scalar locus into the
first locus. It is the identity on the two parameter generators.
Evaluation \(X=D=0\) defines a homomorphism from the first
ring to \(\mathbb Z\), since \(X(DX-2)\) maps to zero.
It does not factor through the second, since \(DX-2\)
maps to \(-2\ne0\). This is the displayed failure of cancellation.
On a ring where multiplication by \(\chi\) is injective,
its inverse-image condition on zero instead forces
\(\delta\chi-2=0\), by that exact injectivity hypothesis.
The universal free-row proof above establishes the coefficient
identities without requiring this cancellation.

\subsection{Source readings and comparisons}
\subsubsection*{The trace complement and the retained scalar pair}
\label{sca:sf-trace-complement}
On cote~84 scan~148, folio~147, Grothendieck displays
\[
\sigma(u)=(\lambda(u)+\mu(u))I-u,\qquad
u+\sigma(u)=(\lambda(u)+\mu(u))I
\]
beside the scalar-endomorphism diagram
\citep{GrothCote84}.
The nearby description of the endomorphisms and the
unfinished kernel annotation remain qualified readings;
the trace-complement display itself is legible.

The manuscript does not print the anti-multiplicative proof.
Theorem~\ref{sca:thm-trace-complement}
proves it on the explicitly paired algebra, even without a
splitting of the exact sequence. It computes the kernel of the
actual forgetting homomorphism and proves the precise descent
condition. Thus a reference to scalar endomorphisms in which
the scalars have already been forgotten has exactly that
annihilator condition to check.

The nonsplit example has equal endpoint annihilators but a
smaller middle-module annihilator; two scalar-pair lifts of
the zero operator have distinct complemented operators.
The triangular matrix example verifies the order
\(\sigma(uv)=\sigma(v)\sigma(u)\) and exhibits unequal products
in the reverse order. These conclusions concern the displayed
maps, with both directions and their obstructions proved.

The proof is by GPT-6 Astra (OpenAI),
ChatGPT Pro mode. The definition and trace-sum display keep
Grothendieck's authorship.

\subsubsection*{The corrected identity on scan~152}
\label{sca:sf-corrected-polynomial}
The complete original image of cote~84 scan~152,
folio~151, visibly retains the scalar identity of
Lemma~\ref{sca:lem-scalar-polynomial}. The intervening contradictory
line is crossed out, and the retained conclusion is marked
as correct \citep{GrothCote84}.
The crossed boxed alternative is not legible enough to choose
its precise relation sign; it is not used as a surviving claim.
The proof in the chapter evaluates an identity in
\(\mathbb Z[X,D]\), so it applies to the actual retained
polynomial in every commutative base ring.

This is Grothendieck's stated
corrected identity; our printed proof is the elementary
polynomial expansion. 

\subsubsection*{Coefficient comparison and the annihilated operators}
\label{sca:sf-coefficient-cancellation}
The source is cote~84, scans~156, 158 and~164
\citep{GrothCote84}.
On scan~156 the first scalar equation carries a question mark;
the subsequent boxed equation is the stronger
\(\delta\chi=2\). The exact first equation is
\(\chi(\delta\chi-2)=0\). The integer-valued point
\(\chi=\delta=0\) satisfies the first equation and violates
the second. The chapter prints the quotient homomorphism
between their coefficient rings and this nonfactoring point.

On scan~158 the passage from an annihilated identity or image of
\(\pi_2\) to a scalar equality requires a faithful action of
the scalar on the specified module. The overwritten module designation in that step is uncertain.
Theorem~\ref{sca:thm-universal-coefficients} states the actual
two defect maps, without cancelling either tensor map.
Its two nonzero split examples prove precisely which scalar
conclusions fail for a particular pair.

For the universal comparison the free split test pair has
independent coordinate projections. Those actual projections
prove the four scalar equations and yield the universal
parameter algebra. The repaired family therefore holds for
all rows, including those on which the separate cancellation
argument is unavailable.

The coefficient called \(\gamma\) on~164 is written \(\delta\)
in the chapter's common polynomial. This notation change is
the polynomial-ring isomorphism fixing
\(\chi,\alpha,\beta_1,\beta_2\) and sending
\(\gamma\mapsto\delta\); its inverse fixes those four generators
and sends \(\delta\mapsto\gamma\).
The upper complementary-operator symbol on~164 remains a
qualified glyph. The defect proof uses the explicitly defined
operators \(P_1,P_2\) and requires no decision about that glyph.

The full coefficient-space proof is by GPT-6 Astra (OpenAI),
ChatGPT Pro mode.

% Author: GPT-6 Astra (OpenAI), ChatGPT Pro mode.
%
\section{The complete comparison fiber and a product duality}
\label{ecd:sec-comparisons-duality}

The freedom recorded on cote~84, scan~154, is a freedom
between maps satisfying specified boundary equations.  We give its
exact parameter space before imposing the extra retraction equation.
The duality asserted on scan~160 then receives a complete
construction on finite projective endpoint modules, with the scalar
data and the determinant comparison stated explicitly
\citep{GrothCote84}.

\subsection{Every comparison and the additional retraction equation}

Fix a commutative ring \(R\) and two exact rows
\[
 0\longrightarrow L\xrightarrow{a}E\xrightarrow{q}M\longrightarrow0,
 \qquad
 0\longrightarrow L\xrightarrow{a'}E'\xrightarrow{q'}M\longrightarrow0.
\]
A strict row map has identity maps on \(L\) and \(M\).
In the following proposition a specified strict row isomorphism
\(F_0:E\to E'\) is part of the data.  Thus its existence is supplied,
and the proposition classifies all the remaining maps.

\begin{proposition}[The full comparison fiber]
\label{ecd:prop-comparison-fiber}
Put \(H=\operatorname{Hom}_R(M,L)\).  The mutually inverse maps
\[
 \begin{split}
 H&\longrightarrow
   \{\text{strict row isomorphisms }E\longrightarrow E'\},\\
 h&\longmapsto F_h=F_0+a'hq,\\
 F&\longmapsto h_F,\qquad
             h_Fq=(a')^{-1}(F-F_0)
 \end{split}                                                    \tag{1}
\]
are well defined; \((a')^{-1}\) is taken only on \(\operatorname{im}a'\).
Every map in (1) has the inverse
\[
                 F_h^{-1}=F_0^{-1}-ahq'.                         \tag{2}
\]
Now supply \(\chi\in R\) and maps
\(\pi:E\to L,\ \pi':E'\to L\) with
\(\pi a=\pi'a'=\chi\operatorname{id}_L\).  There is a unique
\(d:M\to L\) such that
\[
                       dq=\pi-\pi'F_0.                         \tag{3}
\]
The comparisons preserving the retractions are exactly
\[
                       \{F_h:\chi h=d\}.                       \tag{4}
\]
This set is empty exactly when the class of \(d\) in \(H/\chi H\)
is nonzero.  For any specified solution \(h_0\), its exact
parametrization is
\[
 H[\chi]\longleftrightarrow\{h:\chi h=d\},\qquad
 z\longmapsto h_0+z,\quad h\longmapsto h-h_0,                    \tag{5}
\]
where \(H[\chi]=\{z:\chi z=0\}\).

Let \(\omega:M\to E\) and \(\omega':M\to E'\) be determined by
\[
 a\pi+\omega q=\chi\operatorname{id}_E,\qquad
 a'\pi'+\omega'q'=\chi\operatorname{id}_{E'}.
                                                                    \tag{6}
\]
For a strict row map \(F\), the equations
\(\pi'F=\pi\) and \(F\omega=\omega'\) are equivalent.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{ecd:proof-comparison-fiber}
The map \(F-F_0\) has image in \(\ker q'=\operatorname{im}a'\).
After applying the inverse of \(a'\) on that image, it vanishes on
\(\operatorname{im}a=\ker q\).  The quotient property of \(q\)
therefore gives the unique \(h_F\) in (1).  Conversely
\(q'a'hq=0\) and \(a'hqa=0\), so \(F_h\) is a strict row map.
The two recovery operations are inverse because \(a'\) is injective
and \(q\) is surjective.

The identities \(F_0^{-1}a'=a\), \(q'F_0=q\), \(qa=0\) and
\(q'a'=0\) give
\[
 \begin{split}
 (F_0^{-1}-ahq')(F_0+a'hq)&=\operatorname{id}_E,\\
 (F_0+a'hq)(F_0^{-1}-ahq')&=\operatorname{id}_{E'}.
 \end{split}
\]
This proves (2), including invertibility of every strict row map
appearing in (1).  More generally, for a third row and a specified
strict isomorphism \(G_0:E'\to E''\), write
\(G_z=G_0+a''zq'\).  Direct multiplication gives
\[
             G_zF_h=G_0F_0+a''(z+h)q.                           \tag{7}
\]
The omitted quadratic term is \(a''zq'a'hq=0\).
Thus composition is addition in the displayed difference parameters.

The right side of (3) vanishes on \(a(L)\), since its value on
\(a(\ell)\) is \(\chi\ell-\chi\ell\).  It factors uniquely through
\(q\).  For \(F_h\) the exact defect is
\[
                       \pi-\pi'F_h=(d-\chi h)q.
                                                                    \tag{8}
\]
Surjectivity of \(q\) proves (4).  The definition of the quotient
\(H/\chi H\) and subtraction of two solutions prove (5) and the
empty-fiber criterion.

For (6), the endomorphism \(\chi\operatorname{id}_E-a\pi\)
vanishes on \(a(L)\), hence has a unique factorization through \(q\).
Applying \(q\) shows \(q\omega=\chi\operatorname{id}_M\).
The same construction gives \(\omega'\).
Subtracting the two identities (6), after composing one with \(F\),
gives
\[
          a'(\pi-\pi'F)+(F\omega-\omega')q=0.                    \tag{9}
\]
Surjectivity of \(q\) proves the forward implication; injectivity
of \(a'\) proves the reverse implication.
\end{proof}

In the kernel-first split coordinates
\[
 E_b=L\oplus M,\qquad
 a(\ell)=(\ell,0),\quad q(\ell,m)=m,\quad
 \pi_b(\ell,m)=\chi\ell+bm,
\]
the identity of the underlying direct sums supplies \(F_0\).
Formula (3) is \(d=b-c\) for the comparison \(E_b\to E_c\).
Consequently all compatible comparisons and their inverses are
\[
 T_h(\ell,m)=(\ell+hm,m),\qquad
 \chi h=b-c,\qquad T_h^{-1}=T_{-h}.                              \tag{10}
\]
Over \(\mathbf Z\), with \(L=M=\mathbf Z\) and \(\chi=3\),
the parameters \(b=1,c=0\) give no compatible map, because
\(3h=1\) has no integral solution.  The same underlying rows have
their identity isomorphism.  For \(b=3,c=0\), \(T_1\) is the
compatible map, with inverse \(T_{-1}\).
Over \(\mathbf Z/4\), with \(\chi=2\) and \(b=c=0\), both
\(T_0\) and \(T_2\) occur; evaluation on \((0,1)\) distinguishes
them.  These computations give both the existence obstruction and
the residual freedom without dividing by \(\chi\).

The argument also applies to sheaves of modules: the factor maps
are uniquely defined on every open set and commute with restriction.
For global maps use
\(H=\operatorname{Hom}_{\mathcal O}(M,L)\) in (3)--(5);
the quotient there is the quotient of that actual group of global
maps.  A local solution is not thereby asserted to be global.
Maps agreeing on overlaps glue, because their recovered differences
agree on overlaps.

Under \(R\to S\), the comparison parameter has the specified image
\[
 \begin{split}
 H\otimes_R S&\longrightarrow
       \operatorname{Hom}_S(M\otimes_R S,L\otimes_R S),\\
 h\otimes s&\longmapsto
       (m\otimes t\longmapsto h(m)\otimes st).
 \end{split}                                                    \tag{11}
\]
The balancing identities make (11) well defined.
Tensoring (1), (2), (7) and (8) gives the same formulas for the
transported maps.  Split rows, and locally split sheaf rows, remain
exact under these tensor or pullback operations: their local direct
sum decomposition tensors to the same direct sum decomposition.
For a general nonsplit row this statement concerns the tensor maps;
it makes no assertion of left exactness.  No isomorphism assertion
about (11), or about transport of \(H[\chi]\), is used.
The map (11) has source zero and target \(\mathbf F_2\) for
\(R=\mathbf Z,M=\mathbf Z/2,L=\mathbf Z,S=\mathbf F_2\):
an integral map from \(\mathbf Z/2\) to \(\mathbf Z\) vanishes,
whereas the scalar-extended source and target modules are both
\(\mathbf F_2\).  Likewise \(H=\mathbf Z,\chi=2\) has
\(H[\chi]=0\), while after extension to \(\mathbf F_2\) the
multiplication operator is zero and its kernel is \(\mathbf F_2\).
The strict-row inverse already printed in
Proposition~\ref{cbc:prop-strict-row-inverse} is recovered by (2).
The questioned column on manuscript page~154 still requires its
specified boundary data; the parameter count in (1) is not an
existence argument for that column.

\subsection{A descended perfect pairing for the two products}

Fix scalars \(\chi,\gamma\in R\) satisfying
\[
                              \gamma\chi=2.                    \tag{12}
\]
This includes \(\chi=2,\gamma=1\) over every commutative ring.
For \(i=1,2\), let
\[
 0\longrightarrow L_i\xrightarrow{a_i}E_i
       \xrightarrow{q_i}M_i\longrightarrow0,\qquad
 \pi_i a_i=\chi\operatorname{id}_{L_i},
                                                                    \tag{13}
\]
where \(L_i\) and \(M_i\) are finite projective.  Define
\(\omega_i\) by (6), and put
\[
 A_i=a_i\pi_i,\qquad W_i=\omega_iq_i=\chi I-A_i.
                                                                    \tag{14}
\]
Dualizing (13) gives the exact row
\[
 \mathcal D E_i:\quad
 0\longrightarrow M_i^\vee\xrightarrow{q_i^\vee}E_i^\vee
 \xrightarrow{a_i^\vee}L_i^\vee\longrightarrow0,
 \qquad\text{retraction }\omega_i^\vee:E_i^\vee\to M_i^\vee.
                                                                    \tag{15}
\]
Indeed (13) splits because \(M_i\) is projective, so its dual is
exact, and \(\omega_i^\vee q_i^\vee=\chi I\).

Write \(L=L_1\otimes_R L_2\), \(M=M_1\otimes_R M_2\), and define
\[
 P=
 \frac{(E_1\otimes_R E_2)\oplus L}{
 \left\langle
 (a_1u\otimes x,-u\otimes\pi_2x),\
 (x\otimes a_2v,-\pi_1x\otimes v)
 \right\rangle}.                                                \tag{16}
\]
Thus \(\tau_E(x_1,x_2)=[x_1\otimes x_2,0]\) and
\(j(\ell)=[0,\ell]\).  Its quotient and retraction are
\[
 q_P[z,\ell]=(q_1\otimes q_2)z,\qquad
 \Pi[z,\ell]=(\pi_1\otimes\pi_2)z+\chi\ell.
                                                                    \tag{17}
\]
These are the product and exact row of
Theorem~\ref{chi:thm-product-functors}.
The complete split inverse used there will also be written below.
Let \(Q=P(\mathcal D E_1,\mathcal D E_2)\), with tensor generators
\(\tau_D(f_1,f_2)\) and kernel generators
\(j_D(\nu)\), \(\nu\in M_1^\vee\otimes M_2^\vee\).
The tensor-dual identifications in the following theorem are the
actual evaluation maps.

\begin{theorem}[Product duality with its complete pairing]
\label{ecd:thm-perfect-product-duality}
On \(E_1\otimes E_2\) set
\[
 F=\chi I-A_1\otimes I-I\otimes A_2+\gamma A_1\otimes A_2.
                                                                    \tag{18}
\]
There is a perfect pairing \(Q\times P\to R\) specified by
\[
 \begin{aligned}
 \langle\tau_D(f_1,f_2),\tau_E(x_1,x_2)\rangle
    &=(f_1\otimes f_2)\bigl(F(x_1\otimes x_2)\bigr),\\
 \langle\tau_D(f_1,f_2),j(\ell)\rangle
    &=(a_1^\vee f_1\otimes a_2^\vee f_2)(\ell),\\
 \langle j_D(\nu),\tau_E(x_1,x_2)\rangle
    &=\nu(q_1x_1\otimes q_2x_2),\\
 \langle j_D(\nu),j(\ell)\rangle&=0 .
 \end{aligned}                                                    \tag{19}
\]
Its map \(\Psi:Q\to P^\vee\) is an isomorphism of the exact
\(\chi\)-retracted rows \(Q\to\mathcal D P\), with identity endpoint
maps under
\[
 M_1^\vee\otimes M_2^\vee\simeq M^\vee,\qquad
 L_1^\vee\otimes L_2^\vee\simeq L^\vee.
                                                                    \tag{20}
\]
In kernel-first split coordinates, put
\(\pi_i(\ell,m)=\chi\ell+b_im\) and \(B=b_1\otimes b_2\).
Then
\[
 \begin{gathered}
 P=L\oplus M,\qquad
 Q=M^\vee\oplus L^\vee,\qquad
 \mathcal D P=M^\vee\oplus L^\vee,\\
 \pi_Q(\eta,\lambda)=\chi\eta+B^\vee\lambda,\qquad
 \pi_{\mathcal D P}(\eta_0,\lambda)=\chi\eta_0-B^\vee\lambda,\\
 \Psi(\eta,\lambda)=(\eta+\gamma B^\vee\lambda,\lambda),\qquad
 \Psi^{-1}(\eta_0,\lambda)=(\eta_0-\gamma B^\vee\lambda,\lambda).
 \end{gathered}                                                    \tag{21}
\]
In particular (19) is
\[
 \langle(\eta,\lambda),(\ell,m)\rangle
       =\eta(m)+\lambda(\ell)+\gamma\lambda(Bm).                  \tag{22}
\]
The pairing is contravariantly natural for all compatible full row
maps.  All displayed maps commute with arbitrary scalar extension,
and define the same pairing on locally split rows of finite locally
free sheaves, with the corresponding arbitrary pullback comparison.
\end{theorem}

\begin{proof}\leavevmode\phantomsection
\label{ecd:proof-perfect-product-duality}
First define (19) on the two direct sums before taking either
quotient.  We check every family of quotient relations in each
variable.
Using \(A_i a_i=\chi a_i\) and \(\gamma\chi=2\) gives
\[
 \begin{split}
 F(a_1u\otimes x)&=a_1u\otimes A_2x,\\
 F(x\otimes a_2v)&=A_1x\otimes a_2v.
 \end{split}                                                     \tag{23}
\]
For example the coefficient of \(a_1u\otimes A_2x\) in the first
line is \(-1+\gamma\chi=1\); the other two terms cancel.
Equation (23) is exactly the cancellation of the first and second
relations in (16) against a tensor generator of \(Q\), with the
second line of (19) supplying the kernel term.
Against \(j_D(\nu)\), both relations vanish because \(q_i a_i=0\).

For the first relation defining \(Q\), take
\(f_1=q_1^\vee\mu\).  Then \(f_1 A_1=0\), and
\[
 \begin{split}
 (f_1\otimes f_2)F(x_1\otimes x_2)
 &=\mu(q_1x_1)\, f_2((\chi I-A_2)x_2)\\
 &=\mu(q_1x_1)\,(\omega_2^\vee f_2)(q_2x_2).
 \end{split}                                                     \tag{24}
\]
This cancels the value of
\(j_D(\mu\otimes\omega_2^\vee f_2)\) in (19).
Against \(j(\ell)\), it vanishes because
\(a_1^\vee q_1^\vee=0\).
For the second relation defining \(Q\), take
\(f_2=q_2^\vee\mu\).  The same calculation, with the factors in their
stated order, is
\[
 (f_1\otimes f_2)F(x_1\otimes x_2)
   =(\omega_1^\vee f_1)(q_1x_1)\,\mu(q_2x_2),
 \qquad a_2^\vee q_2^\vee=0 .
                                                                    \tag{25}
\]
It cancels the second dual relation.  Pure tensors generate the
four relation modules, so (23)--(25) prove descent on both entire
families in both variables.

Choose splittings \(s_i:M_i\to E_i\).  The maps
\[
 L_i\oplus M_i\longrightarrow E_i,\quad
 (\ell,m)\longmapsto a_i\ell+s_im,
 \qquad
 x\longmapsto\bigl(a_i^{-1}(x-s_iq_ix),q_ix\bigr)
                                                                    \tag{26}
\]
are inverse.  Put \(b_i=\pi_i s_i\).
The mutually inverse product coordinates are
\[
 \begin{gathered}
 \tau_E(a_1\ell_1+s_1m_1,a_2\ell_2+s_2m_2)\\
 \longmapsto
 \bigl(\chi\ell_1\otimes\ell_2+
       \ell_1\otimes b_2m_2+b_1m_1\otimes\ell_2,\,
       m_1\otimes m_2\bigr),\\
 j(\ell)\longmapsto(\ell,0),\\
 (\ell,m)\longmapsto j(\ell)+[(s_1\otimes s_2)m,0].
 \end{gathered}                                                     \tag{27}
\]
Every relation in (16) has the same value on the first two lines.
Expanding \(x_i=a_i\ell_i+s_im_i\) shows that the reverse composite
is the identity, because the three terms containing a kernel factor
are precisely replaced by their kernel terms in (16).
The other composite is immediate on \((\ell,0)\) and \((0,m)\).
Thus (27) also proves the exactness and finite projectivity of \(P\).
In these coordinates \(\Pi(\ell,m)=\chi\ell+Bm\).

An element of \(E_i^\vee\) is written \((\mu_i,\lambda_i)\), acting
as \(\lambda_i(\ell_i)+\mu_i(m_i)\).  Its dual-row retraction is
\[
             \omega_i^\vee(\mu_i,\lambda_i)
                   =\chi\mu_i-b_i^\vee\lambda_i.                 \tag{28}
\]
Applying (27) to (28), the parameter for \(Q\) is
\((-b_1^\vee)\otimes(-b_2^\vee)=B^\vee\), under (20).
The dual of the product row has parameter \(-B^\vee\).
Expansion of (19) in these same coordinates gives (22).
For completeness, write
\[
 u_i=\lambda_i(\ell_i),\quad v_i=\mu_i(m_i),\quad
 d_i=\lambda_i(b_im_i).
 \]
The value of its tensor--tensor term is
\[
 \begin{split}
 &\chi(u_1+v_1)(u_2+v_2)
 -(u_1+v_1)(\chi u_2+d_2)
 -(\chi u_1+d_1)(u_2+v_2)\\
 &\hspace{35mm}
 +\gamma(\chi u_1+d_1)(\chi u_2+d_2)\\
 &=\chi v_1v_2-v_1d_2-d_1v_2
   +\chi u_1u_2+u_1d_2+d_1u_2+\gamma d_1d_2 .
 \end{split}                                                     \tag{29}
\]
This is exactly (22) with the coordinates (27) for both products.
The equality uses only \(\gamma\chi=2\), with no division.

Evaluation identifies \((L\oplus M)^\vee\) with
\(M^\vee\oplus L^\vee\): \((\eta_0,\lambda)\) acts by
\(\eta_0(m)+\lambda(\ell)\).
Consequently (22) proves the two inverse formulas in (21).
The kernel square is
\(\Psi j_D(\eta)=q_P^\vee\eta\); the quotient square is
\(j^\vee\Psi(\eta,\lambda)=\lambda\).
For the retraction square one computes
\[
 \begin{split}
 \pi_{\mathcal D P}\Psi(\eta,\lambda)
  &=\chi\eta+(\chi\gamma-1)B^\vee\lambda\\
  &=\chi\eta+B^\vee\lambda=\pi_Q(\eta,\lambda).
 \end{split}                                                     \tag{30}
\]
Thus this is an isomorphism of the stated rows and retractions.
Since (19) defined a map before any choice of splitting, the inverse
in (21), characterized by its two inverse identities, is independent
of that choice.

Here are the exact tensor-dual maps used in this argument.
For a finite projective \(N\), choose a finite dual family
\((e_\alpha,\epsilon_\alpha)\) with
\(\sum_\alpha e_\alpha\epsilon_\alpha(n)=n\).
Such a family is obtained by projecting the standard basis and its
coordinate functions along a splitting of \(N\) from a finite free
module.  This is the finite projective characterization in
\citet[Tag 00NX, Lemma 10.78.2]{Stacks}.
For finite projective \(N_1,N_2\), the evaluation map and its inverse
are
\[
 \begin{split}
 N_1^\vee\otimes N_2^\vee&\longrightarrow
                  (N_1\otimes N_2)^\vee,\quad
 f\otimes g\longmapsto(x\otimes y\longmapsto f(x)g(y)),\\
 v&\longmapsto
   \sum_{\alpha,\beta}
       v(e_\alpha\otimes e_\beta)\,
       \epsilon_\alpha\otimes\epsilon_\beta .
 \end{split}                                                     \tag{31}
\]
The dual families in the two factors are indexed separately.
Substituting their reconstruction identities proves both
composites of (31).
For \(R\to S\), the corresponding inverse to
\(N^\vee\otimes_R S\to (N\otimes_R S)^\vee\) is
\[
                 g\longmapsto
           \sum_\alpha\epsilon_\alpha\otimes g(e_\alpha\otimes1).
                                                                    \tag{32}
\]
The forward map evaluates \(f\otimes s\) on \(n\otimes t\) as
\(stf(n)\).  Again the two composites follow by the reconstruction
identities.  These are explicit instances of the tensor--Hom
comparison of \citet[Tag 0DVB, Lemma 10.78.9]{Stacks}.

Let \(F_i:E_i\to E_i'\) be a full row map, with kernel map \(g_i\)
and quotient map \(f_i\), and suppose
\(\pi_i'F_i=g_i\pi_i\).
Then \(F_i A_i=A_i'F_i\), \(F_iW_i=W_i'F_i\), and
\(F_i\omega_i=\omega_i'f_i\).
The last equality follows from the two identities (6) and
surjectivity of \(q_i\).  Therefore the transposes \(F_i^\vee\)
are compatible dual-row maps.  Let \(T:P\to P'\) be the product
of the \(F_i\), and \(U:Q'\to Q\) the product of their transposes.
Each of the four generator pairs in (19) gives
\[
                  \langle Uz',z\rangle=\langle z',Tz\rangle,
 \qquad       \Psi U=T^\vee\Psi'.                               \tag{33}
\]
For the first pair use the operator intertwining in (18); for the
other three use respectively \(F_i a_i=a_i'g_i\),
\(q_i'F_i=f_iq_i\), and the zero kernel--kernel value.
This proves naturality for all those row maps, without an
invertibility hypothesis.

The scalar-extension map for (16) sends its tensor and kernel
generators to the same generators after extension.  Its inverse on
pure generators is
\[
 \begin{split}
 \tau_E(x_1\otimes s_1,x_2\otimes s_2)
       &\longmapsto\tau_E(x_1,x_2)\otimes s_1s_2,\\
 j((\ell_1\otimes s_1)\otimes(\ell_2\otimes s_2))
       &\longmapsto j(\ell_1\otimes\ell_2)\otimes s_1s_2 .
 \end{split}                                                     \tag{34}
\]
The balancing relations and both families in (16) are preserved;
the two composites are the identity on the generators.  The same
proof applies to \(Q\).  Equations (31)--(34), inserted into (19),
show that \(\Psi\) and its inverse commute with every \(R\to S\).
Finite projectivity is preserved, as the same dual families extend.
For sheaves the formulas commute with restriction, and (26)--(32)
prove perfection on every local splitting and finite free chart.
The intrinsic pairing (19) and its uniquely determined inverse
therefore glue.  A ringed-space pullback is computed by inverse
image followed by tensoring; (32)--(34) give its actual comparison
and inverse locally, hence globally.
\end{proof}

\subsection{The determinant twists and their exact comparison}

Assume now that both endpoints of each row (13) are invertible
modules, so that \(E_i\) has rank two.  Put
\(\Delta_i=\bigwedge^2E_i\).
The alternating determinant map is
\[
 J_E:E\otimes(\det E)^\vee\longrightarrow E^\vee,\qquad
 J_E(v\otimes\theta)(w)=\theta(v\wedge w).
                                                                    \tag{35}
\]

\begin{proposition}[The intervening involution in the determinant comparison]
\label{ecd:prop-determinant-twist}
The map (35) is an isomorphism.  On the kernel and quotient of its
row it has the exact endpoint maps
\[
 \begin{aligned}
 L\otimes\Delta^\vee&\longrightarrow M^\vee,&
 \ell\otimes\theta&\longmapsto
       \bigl(m\longmapsto\theta(a\ell\wedge s(m))\bigr),\\
 M\otimes\Delta^\vee&\longrightarrow L^\vee,&
 m\otimes\theta&\longmapsto
       \bigl(\ell\longmapsto\theta(s(m)\wedge a\ell)\bigr).
 \end{aligned}                                                     \tag{36}
\]
The values are independent of the lift \(s(m)\).
It satisfies \(J_E A=W^\vee J_E\), and hence identifies the twisted
row with its dual row using (36).

There is the determinant identification
\[
 \begin{split}
 \det P&\simeq\Delta_1\otimes\Delta_2,\\
 j(\ell_1\otimes\ell_2)\wedge\tau_E(s_1m_1,s_2m_2)
   &\longmapsto
   (a_1\ell_1\wedge s_1m_1)\otimes
   (a_2\ell_2\wedge s_2m_2).
 \end{split}                                                     \tag{37}
\]
Use the line-twist product map and the product of \(J_{E_1},J_{E_2}\)
to obtain
\[
 K:P\otimes(\Delta_1\otimes\Delta_2)^\vee\longrightarrow Q.
 \]
With \(A_P=j\Pi\), set \(R_P=\gamma A_P-I_P\).
Then
\[
 R_P^2=I_P,\qquad
          \Psi K=J_P(R_P\otimes I).                             \tag{38}
\]
In kernel-first local coordinates,
\[
                  R_P(\ell,m)=(\ell+\gamma Bm,-m).               \tag{39}
\]
All these determinant comparisons are natural under row
isomorphisms and scalar extension, and agree on intersecting local
frames and splittings.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{ecd:proof-determinant-twist}
Choose local generators \(e=a(\ell)\), \(f=s(m)\) and put
\(\theta=(e\wedge f)^\vee\).
Then \(J_E(e\otimes\theta)=f^\vee\) and
\(J_E(f\otimes\theta)=-e^\vee\).  The inverse sends
\[
             ue^\vee+vf^\vee\longmapsto(ve-uf)\otimes\theta.
                                                                    \tag{40}
\]
These are two-sided inverse formulas.  Since (35) is intrinsic,
the inverses agree under every change of basis.
Changing \(s(m)\) by a kernel element changes a wedge in (36) by
the wedge of two elements of the same line, which is zero.
This proves (36), including its signs.
In this basis
\[
 A=\begin{pmatrix}\chi&b\\0&0\end{pmatrix},\qquad
 W=\begin{pmatrix}0&-b\\0&\chi\end{pmatrix}.
 \]
Substituting the two basis vectors in (35) gives
\(J_E A=W^\vee J_E\).  Together with (36), this is the retraction
square for the dual row (15).

For a row with line endpoints the inverse maps
\[
 L\otimes M\longleftrightarrow\det E,\qquad
 \ell\otimes m\longmapsto a\ell\wedge s(m)
                                                                    \tag{41}
\]
are well defined independently of the lift.  Locally the reverse
map sends the basis \(a\ell\wedge s(m)\) to \(\ell\otimes m\);
this definition agrees on overlaps by the same wedge identity.
Applying (41) to \(P\) and to both \(E_i\), with the ordinary tensor
interchange of the two middle line factors, proves (37) and its
inverse.  No graded sign is introduced by this ordinary tensor
interchange.

For invertible modules \(N_i\), the actual product-twist map is
\[
 \begin{split}
 P(E_1\otimes N_1,E_2\otimes N_2)
       &\longrightarrow P(E_1,E_2)\otimes N_1\otimes N_2,\\
 \tau(x_1\otimes n_1,x_2\otimes n_2)
       &\longmapsto\tau(x_1,x_2)\otimes n_1\otimes n_2,\\
 j((\ell_1\otimes n_1)\otimes(\ell_2\otimes n_2))
       &\longmapsto j(\ell_1\otimes\ell_2)\otimes n_1\otimes n_2.
 \end{split}                                                     \tag{42}
\]
The reverse prescription on the displayed pure generators gives
its inverse.  It respects tensor balancing and both quotient
relations by their definitions.  Both composites are the identity
on all generators.  Taking \(N_i=\Delta_i^\vee\), define \(K\) as
the inverse of (42), followed by the product of the two maps (35).

In the local generators used above, the map \(J_{E_i}\) sends
the coordinates \((\ell_i,m_i)\) to the dual-row coordinates
\((\mu_i,\lambda_i)=(\ell_i,-m_i)\).
Its kernel map is \(+1\), its quotient map is \(-1\), and its
off-diagonal term is zero.  The two-factor product therefore sends
\((\ell,m)\) to \((\eta,\lambda)=(\ell,m)\).
By (21), \(\Psi K\) sends these coordinates to
\((\eta_0,\lambda)=(\ell+\gamma Bm,m)\).
On the other hand \(J_P\) sends \((\ell',m')\) to
\((\eta_0,\lambda)=(\ell',-m')\).
This proves the second equation of (38) with (39).
Finally \(A_P^2=\chi A_P\), since \(\Pi j=\chi I\), so
\[
  (\gamma A_P-I)^2
       =I+\gamma(\gamma\chi-2)A_P=I.
 \]
It supplies the inverse of \(R_P\).
The determinant maps, the twist maps and all inverses are defined
intrinsically or are inverse to intrinsic maps, proving agreement
on overlaps and compatibility with scalar extension.
For a row isomorphism, its determinant is a line isomorphism and
therefore transports the inverse line; the same displayed maps
give the naturality squares.  The all-row-map naturality of
\(\Psi\) remains exactly (33); no inverse determinant map is
asserted for an arbitrary noninvertible row map.
\end{proof}

\paragraph{Two precise limits of the duality assertion.}
First keep all endpoint modules finite free but take
\(R=\mathbf Z,\chi=3,L_i=M_i=\mathbf Z,b_i=1\).
The two rows \(Q\) and \(\mathcal D P\) have parameters \(+1\)
and \(-1\).  Formula (10) shows that a fixed-endpoint comparison
preserving their retractions would have parameter \(h\) with
\[
                              3h=2.                            \tag{43}
\]
There is no integral solution.  Their underlying free modules
are isomorphic by their displayed direct sum coordinates; (43)
is the exact additional obstruction for the specified row and
retraction data.  The scalar data (12) in the proved construction
provide an actual solution of the corresponding equation.

Second take \(R=\mathbf Q,\chi=2,\gamma=1\), and
\[
 L_1=L_2=\bigoplus_{n\geq1}\mathbf Qe_n,\qquad
 M_1=M_2=\mathbf Q,\qquad E_i=L_i\oplus M_i,\qquad b_i=0.
                                                                    \tag{44}
\]
Both quotient modules are free of rank one.  The split product
calculation gives \(P=(L_1\otimes L_2)\oplus\mathbf Q\).
Its dual contains the functional
\(\beta(e_i\otimes e_j)=\delta_{ij}\), extended linearly; vectors
in either direct sum have finite support, so this is well defined.
The image of
\[
 L_1^\vee\otimes L_2^\vee\longrightarrow(L_1\otimes L_2)^\vee
                                                                    \tag{45}
\]
consists of finite sums \(\sum_{\alpha=1}^r f_\alpha\otimes g_\alpha\).
On the subspace generated by \(e_1,\ldots,e_{r+1}\) in each factor,
the matrix of such a sum has column space in the span of the \(r\)
columns \((f_\alpha(e_i))_i\), hence rank at most \(r\).
The matrix of \(\beta\) there is the identity of size \(r+1\).
Thus \(\beta\) is not in the image of (45).
Formula (19) is still defined on (44), but its map \(Q\to P^\vee\)
misses this functional.  This proves the claimed failure with
finite free quotient modules by the actual comparison map.

\section{Shifted operators and the complete mixed-boundary defect}
\label{ecd:sec-shifted-operators}

Scan~162 defines an affine shift of a retraction
endomorphism, while page~164 again writes a prime on a different
displayed matrix.  Their exact change of coordinates, followed by
the full boundary calculation, specifies how the two displays are
related \citep{GrothCote84}.

\begin{proposition}[The shift, its inverse, and the tensor defect]
\label{ecd:prop-shifted-operator}
For an exact row (13), write \(A=a\pi\), \(W=\chi I-A=\omega q\),
and
\[
                            S=A-(\chi-1)I=I-W.                  \tag{46}
\]
The maps \(\pi\mapsto S\) and
\[
                     S\longmapsto a^{-1}(S+(\chi-1)I)            \tag{47}
\]
are inverse between the \(\chi\)-retractions and the
endomorphisms \(S\) satisfying
\[
                          Sa=a,\qquad qS=(1-\chi)q.              \tag{48}
\]
The inverse in (47) is taken on \(\operatorname{im}a\).
They commute with compatible full row maps.
The exact identities are
\[
 \begin{gathered}
 A^2=\chi A,\quad W^2=\chi W,\quad AW=WA=0,\\
 (S-I)(S+(\chi-1)I)=0,\qquad S^2-I=(\chi-2)W.
 \end{gathered}                                                   \tag{49}
\]
Thus \(S\) is an involution exactly when
\(\chi-2\in\operatorname{Ann}_R(\operatorname{im}W)\).
In kernel-first split coordinates the three matrices are
\[
 A=\begin{pmatrix}\chi&b\\0&0\end{pmatrix},\quad
 W=\begin{pmatrix}0&-b\\0&\chi\end{pmatrix},\quad
 S=\begin{pmatrix}1&b\\0&1-\chi\end{pmatrix}.                      \tag{50}
\]

For two split rows put
\(P_1=A_1\otimes I,\ P_2=I\otimes A_2\),
\(j_0=a_1\otimes a_2\), and \(H=I+S_1\otimes S_2\).
Then
\[
 H=(\chi^2-2\chi+2)I-(\chi-1)(P_1+P_2)+P_1P_2,                 \tag{51}
\]
and its two complete boundary defects are
\[
 \begin{split}
 H(a_1\otimes I)-j_0(I\otimes\pi_2)
            &=(2-\chi)(a_1\otimes I),\\
 H(I\otimes a_2)-j_0(\pi_1\otimes I)
            &=(2-\chi)(I\otimes a_2).
 \end{split}                                                     \tag{52}
\]
The prescription on the product (16)
\[
                       [z,\ell]\longmapsto Hz+j_0\ell           \tag{53}
\]
descends exactly when both maps on the right of (52) vanish.
At \(\chi=2\), it descends and
\[
                         H=2I-P_1-P_2+P_1P_2.                  \tag{54}
\]
These assertions transport by scalar extension and, for locally
split sheaf rows, by restriction and arbitrary ringed-space pullback.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{ecd:proof-shifted-operator}
From \(\pi a=\chi I\), (46) gives \(Sa=a\), while \(qA=0\)
gives the second identity in (48).
Conversely (48) implies that \(S+(\chi-1)I\) has image in
\(\ker q=\operatorname{im}a\); its inverse image under \(a\)
is a map \(\pi:E\to L\).  On \(a(L)\) its value is
\(\chi I_L\).  The two constructions are inverse by substitution.
For a full row map \(F\), with kernel map \(g\) and quotient map
\(f\), one has \(FA=A'F\) exactly when
\(a'g\pi=a'\pi'F\), hence exactly when \(g\pi=\pi'F\).
Adding or subtracting \((\chi-1)F\) proves the same equivalence
with \(FS=S'F\).  This gives the stated morphism comparison,
with composition and inverses inherited from the same \(F,g,f\).

The equation \(A^2=a\pi a\pi=\chi A\) proves
\(A(\chi I-A)=(\chi I-A)A=0\); expanding its complementary square
gives \(W^2=\chi W\).
Now \(S-I=-W\) and \(S+(\chi-1)I=A\), proving the first
polynomial relation in (49).  Also
\((I-W)^2-I=-2W+W^2=(\chi-2)W\).
This proves the exact annihilator criterion, including the case
\(\operatorname{im}W=0\).
The coordinate definition \(\pi(\ell,m)=\chi\ell+bm\)
gives (50).

Multiplying the two expressions \(S_i=A_i-(\chi-1)I\)
gives (51); the operators \(P_1,P_2\) commute because they act
on separate tensor factors.
For the first boundary, \(S_1a_1=a_1\), so
\[
 \begin{split}
 H(a_1u\otimes x)
  &=a_1u\otimes(x+S_2x)\\
  &=a_1u\otimes\bigl((2-\chi)x+A_2x\bigr).
 \end{split}                                                     \tag{55}
\]
The \(A_2\) term is \(j_0(u\otimes\pi_2x)\).
For the second boundary the calculation in the stated tensor order
is
\[
 H(x\otimes a_2v)
       =\bigl((2-\chi)x+A_1x\bigr)\otimes a_2v .
                                                                    \tag{56}
\]
This proves both (52) on pure tensors and therefore on their entire
domains.  Applying the prescription (53) to each relation in (16)
gives exactly the corresponding defect in (52).  It descends
precisely when those relation generators all map to zero.
No cancellation of \(\chi\), of a tensor factor, or of an operator
has been used.
Putting \(\chi=2\) gives (54), which is the operator (18) for
\(\gamma=1\), and the middle operator of
Theorem~\ref{cbc:thm-block-comparison}.
The descended map (53) is specified as a map; no isomorphism is
inferred from descent.

For an explicit failure, take \(R=\mathbf Z,\chi=3\) and
\(L_i=M_i=\mathbf Z,b_i=0\).  On each \(E_i\),
\(S_i=\operatorname{diag}(1,-2)\), so
\(S_i^2-I=\operatorname{diag}(0,3)\ne0\).
For the two standard vectors \(u\in L_1,m\in M_2\),
\[
 H(a_1u\otimes s_2m)=-a_1u\otimes s_2m,\qquad
 j_0(u\otimes\pi_2s_2m)=0 .
 \]
The first tensor is a nonzero basis vector of the free tensor
product, so this is exactly the nonzero mixed defect in (52).

For compatible full row maps \(F_i\), with kernel maps \(g_i\),
the product map and the target tensor map are explicitly
\[
 [z,\ell]\longmapsto
 [(F_1\otimes F_2)z,(g_1\otimes g_2)\ell],
 \qquad F_1\otimes F_2 .
\]
The endpoint and retraction squares send each family of (16) to
the corresponding target family.  The already proved intertwining
identities give
\[
 H'(F_1\otimes F_2)=(F_1\otimes F_2)H,\qquad
 j_0'(g_1\otimes g_2)=(F_1\otimes F_2)j_0 .
\]
Thus the square for (53) commutes on both types of generator
whenever its source and target descended maps are defined.
Compositions and identity maps agree on those same generators.

All the identities are equations between the displayed \(R\)-linear
maps.  Tensoring sends each \(A,W,S,H,j_0\) to the same expression
over the new ring.  For split rows, (27) and (34) identify the
quotient after tensoring with the quotient constructed after
extension; the inverse is the generator formula (34).
Under these identifications (53) transports to the same map,
because its values agree on both types of generator.
For sheaf rows the local formulas commute with restriction and
agree on overlaps, so they give the asserted pullback comparison.
This transports the specified operators and quotient map; no
additional pullback-product construction is being inferred.
\end{proof}

The prime on the matrix at scan~164 labels \(A\) in (50);
the prime in the definition at page~162 labels \(S\).
Equations (46)--(47) give the exact affine maps between those
endomorphism data.  Equality of the two endomorphisms on a fixed
\(E\) holds exactly when \((\chi-1)I_E=0\).
The manuscript itself displays the mixed coefficient \(2-\chi\)
on page~162.  Its three-column table on~164 has a separate role:
the full four-column coefficient criterion is proved in
Theorem~\ref{sca:thm-universal-coefficients}, with proof on
p.~\pageref{sca:proof-universal-coefficients}.

\paragraph{From the tensor arrow to the lift.}
\label{ecd:par-two-arrows}
The two question marks on scan~162 can be tested separately
\citep[E162.1--3]{IVP84late135}
\citep[SA02-224--227]{IVD80134}.
Use the split rows above and the product \(P\) of
Theorem~\ref{sca:thm-universal-coefficients}. Write
\(B=E_1\otimes E_2\), \(q_B=q_1\otimes q_2\) and \(q_P[z,l]=q_Bz\).
The upper question asks for an endomorphism \(F\) of \(B\)
with the prescribed values on the two boundary pieces.
The lower arrow \(G:P\to B\) must send \([0,l]\) to \(j_0l\)
and satisfy \(q_BG=\chi q_P\). Necessarily
\[
 Fz=G[z,0],\qquad G[z,l]=Fz+j_0l,\qquad q_BF=\chi q_B.
\]
Conversely, the two boundary equations make the middle formula
well defined, and the last equation supplies its quotient action.

For the universal coefficient family on p.~\pageref{sca:par-fourth-column},
\(q_BF=\alpha q_B\), so the extra test is
\(\chi(\delta\chi-2)I_{M_1\otimes M_2}=0\).
With chosen splittings there is a lift at every scalar.
In product coordinates \((m,l)\) furnished by
\(s=s_1\otimes s_2\), set \(G(m,l)=\chi s(m)+j_0l\).
Indeed \((m,l)\) represents \([s(m),l]\), and the two
endpoint formulas follow by evaluation. The formula uses the
chosen sections. Requiring a map to the pullback with identity
endpoints further fixes both mixed components of \(F\).
The table on p.~\pageref{ptb:par-table} gives them.
\subsection{Source readings and comparisons}
\subsubsection*{Grothendieck: the ambiguity after a comparison is supplied}
\label{ecd:sf-comparison-fiber}
Cote~84, scan~154, folio~153, displays all four tensor
summands and puts question marks in three entries of the last
column.  The following prose describes an indeterminacy valued in
\(\operatorname{Hom}(M_1\otimes M_2,L_1\otimes L_2)\)
\citep{GrothCote84}.
The word before the overwritten compatibility phrase is uncertain, and the lower map letter and the final explanation about choices are partly unreadable.  The final row is headed \(M_1\otimes M_1\), where the column
headings and the quotient map require \(M_1\otimes M_2\).
In the two middle cells at right we read underlined question
marks, following the second reading
\citep[K84-10, A154 and Q154]{IVK84135}.
On folio~153 Claude Opus~5.5 transcribes dotted equality signs there. In the top cell the
letters between the two question marks have been read as
\(T_i\) and as \(\tau_i\). There is a small upward stroke on
the rule beside the row headings, possibly an arrow. It has
no labelled source and target
\citep[D17-6162]{IVD80134}. None of these marks supplies
the signs calculated on p.~\pageref{ptb:par-table}.

Proposition~\ref{ecd:prop-comparison-fiber} supplies the exact
factorization recovering the difference parameter, the two-sided
inverse of every resulting row map, and the additional equation
\(\chi h=d\).  Its quotient \(H/\chi H\) and kernel \(H[\chi]\)
give the actual empty and nonempty fibers.  The source's
question-marked column is not filled by asserting that its
solution space is affine.  A complete product comparison with
its scalar data is separately constructed in
Theorem~\ref{cbc:thm-block-comparison}.

\subsubsection*{Grothendieck: product duality, endpoint finiteness and determinant factors}
\label{ecd:sf-product-duality}
On cote~84 scan~160, folio~159, the assertion beginning
\emph{Je dis que} compares the product of the dual objects with
the dual of their product.  A marginal qualification names
\(L'_1,L'_2\) as locally free of finite rank; the nearby
tensor--Hom display concerns those quotient terms.
The rest of the page starts pairing calculations and writes the
boxed tensor expression at its foot.  It does not provide a
complete descent and perfection proof
\citep{GrothCote84}.

scan~174, folio~173, records \(E_i\simeq A_i\otimes\Delta_i\)
and determinant factors beside the proposed product-duality
comparison.  The two inverse factors above it are clear. For the first
exponent in the following line the record has \(1\), the second
reading allows a prime or \(-1\), \citep[K84-11, 174.18]{IVK84135},
and Claude Opus~5.5 transcribes \(-1\) on folio~173.  The inverse determinant factors here are proved by their actual evaluation maps and the
line-twist isomorphism.  The source's kernel and quotient labels,
overwritten terms, and the scalar symbol in the Hom display retain
their diplomatic uncertainties. In particular the text of record
on scan~160 has \(k\) in the final target and two possible
overwritings of \(\mathcal O\) by \(k\) before it. Other readings
include \(A\) in the first position and \(\mathcal O\) throughout
\citep[K84-10, 160.06]{IVK84135}, as in the reading by Claude Opus~5.5 of folio~159 and in
\citep[D17-6163]{IVD80134}. The transposition on
p.~\pageref{ptb:par-transpose} uses the base ring as target.

Theorem~\ref{ecd:thm-perfect-product-duality} proves a complete
scope: every endpoint module is finite projective, and the scalar
data satisfy \(\gamma\chi=2\).  Its pairing descends on both
relation families in each variable and has the explicit inverse
in its proof.  This includes \(\chi=2,\gamma=1\) over every base.
For the finite-projective duals, the classical tensor--Hom input is
\citet[Tag 0DVB, Lemma 10.78.9]{Stacks}; the dual-family construction
uses the finite-projective characterization in
\citet[Tag 00NX, Lemma 10.78.2]{Stacks}.  Those human results are
credited for exactly those inputs.  The source's displayed
product pairing, its full quotient calculation and the integral
inverse comparison are given here in complete form.

The two failures at the end of the proof block specify the limits
by their maps.  Over \(\mathbf Z\) with \(\chi=3\) and unit
parameters, a fixed-endpoint retraction-preserving comparison
would require \(3h=2\).  The underlying free modules still have
their displayed coordinate isomorphism.  Over \(\mathbf Q\) with
countably free kernels and rank-one free quotients, the canonical
tensor-dual map misses the diagonal bilinear form
\(\beta(e_i,e_j)=\delta_{ij}\).
Thus quotient finiteness alone does not establish perfection of
that comparison.  These statements do not assert that every
abstract module isomorphism is impossible.

Proposition~\ref{ecd:prop-determinant-twist} proves the precise
relation between the product pairing and alternating determinant
duality.  Their intervening automorphism is
\(R_P=\gamma j\Pi-I_P\), with inverse itself.
Its endpoint signs and its off-diagonal term are printed.
The determinant comparison is natural under row isomorphisms;
the original perfect pairing has the full contravariant
row-map naturality proved in its separate square.
The source's unfinished calculation does not prove the broader assertion for arbitrary parameters or unrestricted modules.

\subsubsection*{Grothendieck: the affine shift and the surviving mixed term}
\label{ecd:sf-shifted-operators}
Cote~84 scan~162, folio~161, defines
\(\pi'(x)=\pi(x)-(\chi-1)x\), gives its endpoint values
\(1\) and \(1-\chi\), and visibly retains the coefficient
\(2-\chi\) in the mixed tensor calculation.
The comparison arrows below it are marked with question marks.
Scan~164, folio~163, instead writes a prime beside the
matrix with rows \((\chi,\tau_i)\) and \((0,0)\), and a
complementary matrix with rows \((0,-\tau_i)\) and \((0,\chi)\)
\citep{GrothCote84}.
The exact maps between these endomorphism data are
\(S=A-(\chi-1)I\) and \(A=S+(\chi-1)I\).
Proposition~\ref{ecd:prop-shifted-operator} proves these maps,
their inverse and every full-row compatibility square.

The square defect is exactly \((\chi-2)W\).
The two mixed-boundary defects are exactly
\((2-\chi)(a_1\otimes I)\) and
\((2-\chi)(I\otimes a_2)\); they give the necessary and sufficient
descent criterion for the specified quotient map.
The integral example proves that the coefficient can survive.
The \(\chi=2\) specialization is connected by the explicit
operator equality to the completed middle-block construction.
No new source error is asserted for the mixed term, which the
manuscript itself computes.

The three-column table on~164 and its boxed coefficient equations
are addressed by the complete universal and fixed-pair criteria
of Theorem~\ref{sca:thm-universal-coefficients}.
The prime or bar on the complementary operator, the overwritten
first table entry, and several map targets in~162 are uncertain.

\paragraph{The two questions on folio 161.}
\label{ecd:sf-two-arrows}
In the lower diagram we read the descending label as
\(\mathrm{Tr}\). For the term below it the transcription
gives \(L_1\otimes L_2\). The first letter bears overlapping
strokes. On folio~161 Claude Opus~5.5 reads \(E_1\otimes L_2\)
and signals the difficulty. Compare
\citep[K84-11, 162.14]{IVK84135}.
We use \(L_1\otimes L_2\) as required by the two kernel
maps of the pushout. Likewise the final term at the foot
is interpreted as \(\delta\pi_1(x_1)\otimes\pi_2(x_2)\).
The recorded first subscript is \(2\), which would apply
the second map to a vector in the first module. The lower
diagram provides the endpoints for the interpretation
on p.~\pageref{ecd:par-two-arrows}. Several arrow targets in
the preceding sketch remain uncertain.
\section{The tensor boundaries of universally injective extensions}
\label{ptb:sec-pure-boundaries}

Grothendieck places universal injectivity beside the two input
extensions on cote~84 scan~170. We construct the two
boundary rows under that hypothesis and give their maps under
arbitrary change of scalars
\citep[scan~170, folio~169]{GrothCote84}.
The four-block diagram on scan~166 is then a diagram
between the resulting quotient and pullback modules.

Throughout this section, \(R\) is commutative. An injection
\(a:L\to E\) is called \emph{pure} when
\(N\otimes_R a\) is injective for every \(R\)-module \(N\).
This is also exactly injectivity after every commutative
\(R\)-algebra extension. One implication takes \(N\) to be that
algebra. For the other, give \(R\oplus N\) the multiplication
\[
 (r,n)(s,m)=(rs,rm+sn)
\]
and unit \((1,0)\). Tensoring \(a\) with this algebra is the
direct-sum map \(a\oplus(N\otimes_R a)\), under the inverse maps
\[
 (R\oplus N)\otimes_R L\longleftrightarrow L\oplus(N\otimes_R L),
 \qquad (r,n)\otimes l\longmapsto(rl,n\otimes l).
\]
The reverse map takes \(l\) to \((1,0)\otimes l\) and
\(n\otimes l\) to \((0,n)\otimes l\).
Injectivity on the second summand proves the assertion.

Take pure exact rows
\[
 0\longrightarrow L_i\xrightarrow{a_i}E_i
   \xrightarrow{q_i}M_i\longrightarrow0
 \qquad (i=1,2).
\]
Put
\[
 \begin{gathered}
 B=E_1\otimes E_2,\qquad J=L_1\otimes L_2,\qquad M=M_1\otimes M_2,\\
 j_0=a_1\otimes a_2,\qquad q_B=q_1\otimes q_2.
 \end{gathered}
\]
All tensor products in this section are over \(R\).
We use the following concrete boundary modules:
\[
\begin{split}
 S&=\frac{(E_1\otimes L_2)\oplus(L_1\otimes E_2)}
 {\{((a_1\otimes I)z,-(I\otimes a_2)z):z\in J\}},\\
 T&=\{(x,y)\in(E_1\otimes M_2)\oplus(M_1\otimes E_2):
              (q_1\otimes I)x=(I\otimes q_2)y\}.
\end{split}                                                     \tag{1}
\]
Their maps are
\[
\begin{split}
 u:S\longrightarrow B,\quad [x,y]&\longmapsto
           (I\otimes a_2)x+(a_1\otimes I)y,\\
 v:B\longrightarrow T,\quad b&\longmapsto
           ((I\otimes q_2)b,(q_1\otimes I)b).
\end{split}                                                     \tag{2}
\]
The two summand maps into \(S\) agree on \(J\).
Any two maps out of those summands which agree there have the
unique induced map \([x,y]\mapsto f(x)+g(y)\).
Likewise, two maps into the factors defining \(T\), with equal
composites into \(M\), give the unique map into \(T\) taking their
ordered pair. These formulas prove the stated pushout and
pullback properties of the actual modules in~(1).

\begin{theorem}[Pure tensor boundary rows and their extension products]
\label{ptb:thm-pure-boundaries}
The two rows
\[
 0\longrightarrow S\xrightarrow{u}B\xrightarrow{q_B}M
       \longrightarrow0,\qquad
 0\longrightarrow J\xrightarrow{j_0}B\xrightarrow{v}T
       \longrightarrow0                                      \tag{3}
\]
are pure exact.
Their natural tensor comparison maps are isomorphisms after
tensoring with any \(R\)-module, where that tensor is placed in
the first input row. In particular these boundary constructions
commute with every commutative change of scalars.

Now fix \(\chi\in R\) and maps \(\pi_i:E_i\to L_i\) with
\(\pi_i a_i=\chi I\).
There are unique maps \(\omega_i:M_i\to E_i\) such that
\[
 a_i\pi_i+\omega_iq_i=\chi I,\qquad q_i\omega_i=\chi I.
\]
Define
\[
\begin{split}
 \theta:S\longrightarrow J,\quad
       [x,y]&\longmapsto(\pi_1\otimes I)x+(I\otimes\pi_2)y,\\
 \omega:M\longrightarrow T,\quad
       m&\longmapsto((\omega_1\otimes I)m,(I\otimes\omega_2)m).
\end{split}                                                     \tag{4}
\]
Then
\[
 \begin{gathered}
 P=(B\oplus J)/\{(u(s),-\theta(s)):s\in S\},\\
 Q=\{(b,m)\in B\oplus M:v(b)=\omega(m)\}.
 \end{gathered}                                                   \tag{5}
\]
are pure exact extensions of \(M\) by \(J\), with maps
\[
\begin{array}{lll}
 j_P(l)=[0,l],&q_P[b,l]=q_Bb,&\tau(b)=[b,0],\\
 j_Q(l)=(j_0l,0),&q_Q(b,m)=m.&
\end{array}
\]
Writing \(\Pi_B=\pi_1\otimes\pi_2\) and
\(W=\omega_1\otimes\omega_2\), their complementary structures are
\[
\begin{aligned}
 \Pi_P[b,l]&=\Pi_Bb+\chi l,&
 \Omega_Pq_B&=\chi\tau-j_P\Pi_B,\\
 \Pi_Q(b,m)&=j_0^{-1}(\chi b-Wm),&
 \Omega_Q(m)&=(Wm,\chi m).
\end{aligned}                                                     \tag{6}
\]
The inverse in this display is the inverse of \(j_0:J\to j_0(J)\).
Each row satisfies
\[
 \Pi j=\chi I,\qquad q\Omega=\chi I,\qquad
 j\Pi+\Omega q=\chi I,\qquad \Pi\Omega=0.                         \tag{7}
\]
All maps are natural for full morphisms of the retracted input
rows, commute with arbitrary change of scalars, and define the
same constructions for module sheaves whose input injections
are pure on every stalk. Locally split input rows satisfy the
required purity.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{ptb:proof-pure-boundaries}
\paragraph{The first tensor boundary.}
The relation in~(1) maps to zero under \(u\). Suppose
\((I\otimes a_2)x+(a_1\otimes I)y=0\).
Applying \(q_1\otimes I\) gives
\((q_1\otimes a_2)x=0\). Purity of \(a_2\), tensored with \(M_1\),
therefore gives \((q_1\otimes I_{L_2})x=0\).
Tensoring the first exact row with \(L_2\) is exact, so
\(x=(a_1\otimes I)z\) for some \(z\in J\).
The original equation now becomes
\[
 (a_1\otimes I)\bigl(y+(I\otimes a_2)z\bigr)=0.
\]
Purity of \(a_1\), tensored with \(E_2\), gives
\(y=-(I\otimes a_2)z\). Thus \((x,y)\) is precisely a defining
relation of \(S\), proving that \(u\) is injective.

The composite \(q_Bu\) is zero.
For \(b\in\ker q_B\), the element
\((q_1\otimes I)b\) belongs to the kernel of \(I\otimes q_2\),
and hence equals \((I\otimes a_2)c\) for some
\(c\in M_1\otimes L_2\).
Choose \(x\in E_1\otimes L_2\) with
\((q_1\otimes I)x=c\), using surjectivity of the tensored quotient.
Then \(b-(I\otimes a_2)x\) is killed by \(q_1\otimes I\),
so it is \((a_1\otimes I)y\) for some \(y\in L_1\otimes E_2\).
This proves \(\ker q_B=\operatorname{im}u\).
The map \(q_B\) is surjective, being the composite of two
tensored quotient maps. The first row in~(3) is exact.

\paragraph{The second tensor boundary.}
The map \(j_0\) is injective: it is the composite of the two
injections obtained by tensoring the pure \(a_i\)'s.
If \(v(b)=0\), then
\(b=(I\otimes a_2)x\) for some \(x\in E_1\otimes L_2\).
The other component of \(v(b)=0\) and purity of \(a_2\) give
\((q_1\otimes I)x=0\). Therefore
\(x=(a_1\otimes I)l\), so \(b=j_0l\).
The converse follows from \(q_i a_i=0\).

For \((x,y)\in T\), lift \(x\) to \(b\in B\) under \(I\otimes q_2\).
The relation defining \(T\) implies
\[
 y-(q_1\otimes I)b=(I\otimes a_2)c
 \quad\text{for some }c\in M_1\otimes L_2.
\]
Lift \(c\) to \(d\in E_1\otimes L_2\).
Then \(b+(I\otimes a_2)d\) has image \((x,y)\) under \(v\).
This proves surjectivity and exactness of the second row in~(3).

\paragraph{Tensor preservation, including the inverse maps.}
For an arbitrary \(R\)-module \(N\), the first row tensored with
\(N\) is again pure exact: for every module \(K\), injectivity
of \(K\otimes(N\otimes a_1)\) follows from that of
\((K\otimes N)\otimes a_1\).
Apply the preceding two boundary arguments to this first row
and to the unchanged second row. Right exactness of tensor
products identifies the resulting pushout \(S_N\) with
\(N\otimes S\). Explicitly, the comparison sends
\[
 n\otimes[x,y]\longmapsto[n\otimes x,n\otimes y].
\]
Its inverse sends a generator from either tensored summand to
the corresponding tensor of its class in \(S\).
Both maps kill the common relation
\((a_1\otimes I)z-(I\otimes a_2)z\); their composites fix the
two generating summands.
The newly proved injection \(S_N\to N\otimes B\) is thus
exactly \(N\otimes u\). This proves purity of the first row.

The composite \(N\otimes j_0\) is again the composite of
tensors of the pure \(a_i\)'s, so the second row is pure.
Both \(N\otimes T\) and the recomputed pullback \(T_N\)
are now quotients of \(N\otimes B\) by the same embedded
submodule \(N\otimes J\). The comparison
\[
 N\otimes T\longrightarrow T_N,\qquad
 n\otimes(x,y)\longmapsto(n\otimes x,n\otimes y)
\]
is induced by this common quotient. Its inverse takes a pair
in \(T_N\), lifts it to \(N\otimes B\) by the surjectivity
just proved, and takes the corresponding class in \(N\otimes T\).
Two lifts differ by \(N\otimes J\), so the inverse is
well defined; both composites fix the image of \(N\otimes B\).
This proves every tensor assertion in~(3).

\paragraph{The complementary input maps and the two products.}
The operator \(\chi I-a_i\pi_i\) kills \(a_i(L_i)\).
It therefore factors uniquely as \(\omega_iq_i\).
Applying \(q_i\) and using its surjectivity gives
\(q_i\omega_i=\chi I\). Applying \(\pi_i\) similarly gives
\(\pi_i\omega_i=0\).
In~(4), the two terms on the relation defining \(S\) are
\(\chi l\) and \(-\chi l\); hence \(\theta\) is well defined.
The two components defining \(\omega\) have common image
\(\chi m\) in \(M\), so that map has values in \(T\).

The formula for \(q_P\) is well defined because \(q_Bu=0\).
If \([0,l]=0\), then \((0,l)=(u(s),-\theta s)\) for some \(s\);
injectivity of \(u\) gives \(s=0\), then \(l=0\).
If \(q_P[b,l]=0\), write \(b=u(s)\). The relation gives
\([b,l]=[0,l+\theta s]\).
These statements and surjectivity of \(q_B\) prove the
exact row for \(P\).
Tensoring its quotient presentation gives the same presentation
for \(P_N\), because \(S_N=N\otimes S\).
The preceding injectivity argument applies to \(u_N\), proving
purity and the canonical tensor identification
\(N\otimes P\to P_N\). Its inverse is induced by the two
maps on \(N\otimes B\) and \(N\otimes J\), and the defining
relations prove both composites.

For \(Q\), the kernel of projection to \(M\) is exactly
\(\{(j_0l,0):l\in J\}\).
Every \(\omega m\) has a lift in \(B\), since \(v\) is
surjective. This proves exactness.
We give the tensor comparison explicitly, since it is
needed for arbitrary base change:
\[
 \kappa:N\otimes Q\longrightarrow
 Q_N=(N\otimes B)\times_{N\otimes T}(N\otimes M),\qquad
 n\otimes(b,m)\longmapsto(n\otimes b,n\otimes m).
\]
For an element \((b_N,m_N)\) of the target, write
\(m_N=\sum_r n_r\otimes m_r\).
Choose \(b_r\in B\) with \(v(b_r)=\omega(m_r)\).
The element \(\sum_r n_r\otimes(b_r,m_r)\) maps to
\((b_N^0,m_N)\). Exactness after tensoring the second row
of~(3) gives a unique \(l_N\in N\otimes J\) with
\[
 (N\otimes j_0)l_N=b_N-b_N^0.
\]
Adding \((N\otimes j_Q)l_N\) gives a preimage under \(\kappa\).
For injectivity, an element killed by \(\kappa\) maps to zero
in \(N\otimes M\); right exactness of tensoring
\(J\to Q\to M\to0\) writes it as \((N\otimes j_Q)l_N\).
Its first component is \((N\otimes j_0)l_N=0\).
Purity of \(j_0\) gives \(l_N=0\).
Thus \(\kappa\) is bijective, and the lift formula just given
is its unique inverse, independent of all choices.
The same first-component argument proves that
\(N\otimes j_Q\) is injective. This proves purity of the
row for \(Q\).

On the two generating summands of \(S\), direct composition
gives \(\Pi_Bu=\chi\theta\).
Consequently \(\Pi_P\) in~(6) kills every quotient relation,
and \(\chi\tau-j_P\Pi_B\) kills \(u(S)\).
The latter therefore defines the unique \(\Omega_P\)
with the stated composite with \(q_B\).
Substitution gives \(\Pi_Pj_P=\chi I\);
composition with the surjection \(q_B\) gives
\(q_P\Omega_P=\chi I\) and \(\Pi_P\Omega_P=0\).
On a generator \([b,l]\), the remaining identity is
\[
 j_P(\Pi_Bb+\chi l)+\chi[b,0]-j_P\Pi_Bb
       =\chi[b,l].
\]

For \(Q\), the input equalities give \(vW=\chi\omega\).
Thus \(\Omega_Q(m)\) belongs to \(Q\), and for \((b,m)\in Q\)
the element \(\chi b-Wm\) lies in \(\ker v=j_0(J)\).
This proves that \(\Pi_Q\) is defined on precisely its stated
domain. Its value on \(j_Q(l)\) is \(\chi l\).
Moreover
\[
 j_Q\Pi_Q(b,m)+\Omega_Qq_Q(b,m)
   =(\chi b-Wm,0)+(Wm,\chi m)=\chi(b,m).
\]
The other two identities in~(7) follow by evaluating
\(q_Q\Omega_Q(m)=\chi m\) and
\(\Pi_Q(Wm,\chi m)=0\).

\paragraph{Naturality and sheaves.}
Write a full input morphism as \((f_i,g_i,h_i)\), with
\[
 g_i a_i=a_i'f_i,\qquad q_i'g_i=h_iq_i,\qquad
 \pi_i'g_i=f_i\pi_i.
\]
Then \(g_i\omega_i=\omega_i'h_i\): composing the two
maps with \(q_i\) gives \(\chi g_i-a_i'f_i\pi_i\) in both cases,
and \(q_i\) is surjective.
The induced tensor maps \(g_1\otimes g_2\),
\(f_1\otimes f_2\), and \(h_1\otimes h_2\) therefore preserve
all relations in~(1),~(4), and~(5).
They give the maps
\[
 [b,l]\longmapsto[(g_1\otimes g_2)b,(f_1\otimes f_2)l],
 \qquad
 (b,m)\longmapsto((g_1\otimes g_2)b,(h_1\otimes h_2)m).
\]
Evaluating~(6) proves that they preserve the complementary
maps. Identities and composition follow on these generators
and pairs, proving the functor assertions with their actual maps.

For a commutative \(R\)-algebra \(A\), the canonical maps
\[
 N\otimes_A(A\otimes_R L_i)\longleftrightarrow N\otimes_R L_i,
 \quad n\otimes(a\otimes l)\longmapsto an\otimes l
\]
and \(n\otimes l\mapsto n\otimes(1\otimes l)\) are inverse
for every \(A\)-module \(N\).
They prove purity of the base-changed input injection.
The tensor comparisons already constructed, with \(N=A\),
then give the inverse base-change maps for all four modules
and for every displayed structure map.

For module sheaves the argument applies at each stalk.
Every formula is defined through tensor products, quotients,
or the explicitly verified pullback equations, and commutes
with restriction. The inverse formulas using lifts agree
on their common domains because their lift-independence was
proved above. They therefore glue.
Pullback of sheaves has at each stalk the corresponding
extension-of-scalars map, whose inverse comparison was just
proved. Finally, a split injection remains split after tensoring,
by tensoring its retraction; locally split rows are consequently
pure on every stalk.
\end{proof}

The purity requirement can be tested on a small integral example.
Let both rows be
\[
 0\longrightarrow\mathbb Z\xrightarrow{\,2\,}\mathbb Z
       \longrightarrow\mathbb Z/2\mathbb Z\longrightarrow0.
\]
Here
\[
 S=(\mathbb Z\oplus\mathbb Z)/\langle(2,-2)\rangle,\qquad
 u[x,y]=2x+2y.
\]
The class of \((1,-1)\) is nonzero, since it is not an
integer multiple of \((2,-2)\), but its image under \(u\)
is zero. Also \(T\) is the diagonal \(\mathbb Z/2\mathbb Z\),
so \(v:\mathbb Z\to T\) has kernel \(2\mathbb Z\),
whereas \(j_0(J)=4\mathbb Z\).
These are the two exact failures of~(3) for these ordinary
injections. Tensoring multiplication by \(2\) with
\(\mathbb Z/2\mathbb Z\) directly shows the failure of purity.

\section{The four blocks and the missing middle map}
\label{ptb:sec-four-blocks}

We retain the products and maps of
Theorem~\ref{ptb:thm-pure-boundaries}.
The source labels the maps \(B\to B\), \(J\to B\),
\(B\to M\), \(J\to M\) by
\(F_{11},F_{21},F_{12},F_{22}\), respectively.
We call them \(U,V,W_0,Z\), so that their domains and
codomains remain explicit
\citep[scan~166, folio~165]{GrothCote84}.

\begin{theorem}[The four-block classification and the pure strict comparison]
\label{ptb:thm-four-blocks}
The map
\[
 [b,l]\longmapsto(Ub+Vl,W_0b+Zl)                              \tag{8}
\]
is a bijective description of \(\operatorname{Hom}_R(P,Q)\)
by quadruples satisfying
\[
\begin{split}
 Uu=V\theta,\qquad&W_0u=Z\theta,\\
 vU=\omega W_0,\qquad&vV=\omega Z.
\end{split}                                                     \tag{9}
\]
It induces the identity on the two endpoints exactly when
\[
 V=j_0,\qquad Z=0,\qquad W_0=q_B.                              \tag{10}
\]
In that case the second and fourth equations in~(9) are
identities between zero maps. The remaining two equations are
\[
 Uu=j_0\theta,\qquad vU=\omega q_B.                            \tag{11}
\]
Every such strict map is an isomorphism, with inverse
\[
 (b,m)\longmapsto[z,j_0^{-1}(b-Uz)],\qquad q_Bz=m.              \tag{12}
\]

For actual scalars \(\chi,\gamma\in R\) satisfying
\(\gamma\chi=2\), put
\[
 P_1=(a_1\pi_1)\otimes I,\qquad P_2=I\otimes(a_2\pi_2),
 \qquad U=\chi I-P_1-P_2+\gamma P_1P_2.                        \tag{13}
\]
This \(U\) satisfies~(11), and~(8) is an isomorphism of
the complementary \(\chi\)-structures in~(6).
It is natural for full input-row morphisms, commutes with
arbitrary change of scalars, and glues for the pure module
sheaves just described.
For \(\chi=2\) over any base ring, the choice \(\gamma=1\)
gives \(U=I+(I-P_1)(I-P_2)\).
\end{theorem}

\begin{proof}\leavevmode\phantomsection
\label{ptb:proof-four-blocks}
Let \(\Phi:P\to Q\) be a map. Compose it with
\(\tau:B\to P\) and \(j_P:J\to P\), and then with
the projections \(Q\to B\) and \(Q\to M\).
These four composites recover exactly \(U,W_0,V,Z\).
The quotient relation \(\tau u=j_P\theta\) gives the first
two equations of~(9), and the defining equation of \(Q\)
gives the other two. Conversely those first two equations
make~(8) kill every relation of \(P\); the last two put
its values in \(Q\). Recovering its four composites returns
the original quadruple, and reconstructing a map from those
composites fixes \(\tau(B)\) and \(j_P(J)\), which generate \(P\).
These are the two inverse constructions.

The equation \(\Phi j_P=j_Q\) is precisely
\(V=j_0,Z=0\). The equation \(q_Q\Phi=q_P\) then forces
\(W_0=q_B\), by composing with \(\tau\).
Conversely these three values give both endpoint equations.
They make \(W_0u=Z\theta\) the equation \(q_Bu=0\),
and \(vV=\omega Z\) the equation \(vj_0=0\).
This proves the complete four-square claim.

For \((b,m)\in Q\), choose \(z\) with \(q_Bz=m\).
The second equation of~(11) gives
\[
 v(b-Uz)=\omega m-\omega q_Bz=0.
\]
There is a unique \(l\) with \(j_0l=b-Uz\).
A different lift is \(z+u(s)\), for a unique \(s\in S\);
the first equation of~(11) changes \(l\) to \(l-\theta s\).
The defining relation of \(P\) identifies the two answers
in~(12). Sums and scalar multiples of lifts show linearity.
Applying~(8) to~(12) gives \((b,m)\), and applying~(12)
to~(8), with lift \(z=b_0\) for the image of \([b_0,l_0]\),
returns \([b_0,l_0]\).
These computations prove both inverse identities without
choosing a splitting.

For~(13), the operators commute and satisfy \(P_i^2=\chi P_i\).
On a generator from \(E_1\otimes L_2\), the terms
\(\chi I-P_2\) cancel, and the remaining coefficient of
\(P_1\) is \(\gamma\chi-1=1\).
Thus \(U(I\otimes a_2)=j_0(\pi_1\otimes I)\).
On a generator from \(L_1\otimes E_2\), the same computation
gives \(U(a_1\otimes I)=j_0(I\otimes\pi_2)\).
These are exactly \(Uu=j_0\theta\).

The term \(P_1P_2=j_0\Pi_B\) is killed by \(v\).
The two components of the other terms are
\[
\begin{split}
 (I\otimes q_2)(\chi I-P_1-P_2)
     &=(\omega_1\otimes I)q_B,\\
 (q_1\otimes I)(\chi I-P_1-P_2)
     &=(I\otimes\omega_2)q_B.
\end{split}
\]
Consequently \(vU=\omega q_B\), proving both boundaries.
For the complementary maps, the exact identity
\[
 Wq_B=(\chi I-P_1)(\chi I-P_2)
\]
and \(\gamma\chi=2\) give
\[
 \chi U-Wq_B=P_1P_2=j_0\Pi_B.
\]
Hence
\[
 \Pi_Q\Phi[b,l]
  =j_0^{-1}\bigl(\chi Ub+\chi j_0l-Wq_Bb\bigr)
  =\Pi_Bb+\chi l=\Pi_P[b,l].
\]
The identity \(j\Pi+\Omega q=\chi I\) in both exact rows,
the already proved endpoint equations, and surjectivity of
\(q_P\) now give \(\Phi\Omega_P=\Omega_Q\).
One may see this directly by composing that equation with \(q_P\);
both sides become \(\chi\Phi-j_Q\Pi_P\).

For a full input morphism, write
\(\beta=g_1\otimes g_2\), \(\alpha=f_1\otimes f_2\),
and \(\eta=h_1\otimes h_2\).
The equations in the preceding proof give
\[
 \beta P_i=P_i'\beta,\qquad
 \beta j_0=j_0'\alpha,\qquad q_B'\beta=\eta q_B.
\]
They imply \(U'\beta=\beta U\).
The two routes through the naturality square both send
\([b,l]\) to \((\beta Ub+j_0'\alpha l,\eta q_Bb)\).
This proves naturality, including changes of endpoints.
The tensor comparison maps of
Theorem~\ref{ptb:thm-pure-boundaries} carry every term of~(13)
to that term over the new ring, proving base-change compatibility.
Their inverse comparisons carry~(12) back to its original
lift-independent class. Restriction compatibility and the
proved uniqueness let these maps glue for sheaves.
Finally, expanding \(I+(I-P_1)(I-P_2)\) gives~(13)
at \(\chi=2,\gamma=1\).
\end{proof}

For a map satisfying (9), requiring only a morphism of
extensions amounts to \(Z=0\). Indeed, \(Z=q_Q\Phi j_P\).
Its vanishing sends the kernel into the kernel, so restriction
and passage to the quotient give the two induced maps.
The further choices in (10) fix their values. This accounts
for the successive conditions and the insertion on scan~166
\citep[E166.1--2]{IVP84late135}
\citep[SA02-231--232]{IVD80134}.

The polynomial in~(13) agrees with the split-row polynomial of
Theorem~\ref{cbc:thm-block-comparison}.
The actual identification on each of \(B,J,M\) is the identity;
the map \(B/j_0(J)\to T\) is induced by \(v\), with inverse
the class of any lift in \(B\).
Under these inverse maps, its section
\([(\chi I-P_1-P_2)z]\) for \(q_Bz=m\) becomes exactly \(\omega(m)\).
The quotient presentations for \(P\) have the same relation
submodule. These maps identify every input, output, and
comparison in the two theorems. The present proof supplies the
pure exact scope of those constructions.

\paragraph{How to read the last column on folio 153.}
\label{ptb:par-table}
Choose splittings of the input rows and set \(b_i=\pi_i s_i\).
Read the table of scan~154 in the order \(LL,LM,ML,MM\),
where \(LM=L_1\otimes M_2\), and similarly for the other
entries. The two equations (11) give exactly
\[
 U=
 \begin{pmatrix}
 \chi I&I\otimes b_2&b_1\otimes I&h\\
 0&0&0&-b_1\otimes I\\
 0&0&0&-I\otimes b_2\\
 0&0&0&\chi I
 \end{pmatrix},
 \qquad h:M\longrightarrow J .
\]
Indeed the first equation fixes the first three columns.
For the last, apply \(I\otimes q_2\) and \(q_1\otimes I\)
to \(U(s_1\otimes s_2)\). The required components are
\(\omega_1\otimes I\) and \(I\otimes\omega_2\), and
\(\omega_i=\chi s_i-a_ib_i\). This forces both minus signs
and the bottom entry. The common kernel is precisely \(J\).
These computations also prove sufficiency for every \(h\).

Compatibility with the specified retractions requires in addition
\[
                         \chi h=2(b_1\otimes b_2).
\]
To see this, compare \(\chi U-Wq_B\) with \(j_0\Pi_B\)
as in the proof. They agree on the first three columns.
On the fourth their top entries are respectively
\(\chi h-b_1\otimes b_2\) and \(b_1\otimes b_2\).
The lower entries cancel by the displayed formulas for
\(\omega_i\). This recovers the difference between the two
sets of choices in Proposition~\ref{ecd:prop-comparison-fiber}
\citep[scan~154]{GrothCote84}
\citep[MP-SA02-103 and 105]{IVD80134}.
The polynomial (13) chooses \(h=\gamma(b_1\otimes b_2)\)
under its scalar hypothesis. This reconstruction by GPT-6.3 Astra (OpenAI),
effort Ultra, uses splittings. The preceding theorem gives the intrinsic
construction for pure rows.

\paragraph{Changing one endpoint sign.}\phantomsection
\label{ptb:par-signed}
The same calculation gives a comparison for \emph{every} \(\chi\)
if we allow the map on \(J\) to be \(-I\).
Use the \(P_i\) of (13) and put \(U_0=\chi I-P_1-P_2\). Then
\[
 U_0u=-j_0\theta,\qquad vU_0=\omega q_B,\qquad
 \chi U_0-Wq_B=-j_0\Pi_B .
\]
Indeed on each boundary summand one \(P_i\) cancels
\(\chi I\), leaving the other with a minus sign. The last identity
follows by expanding \(Wq_B\). Thus the formula
\[
 C:P\longrightarrow Q,\qquad
 [z,l]\longmapsto(U_0z-j_0l,q_Bz)
\]
respects the relations and has image in the pullback.
It satisfies \(\Pi_Q C=-\Pi_P\) and \(C\Omega_P=\Omega_Q\),
the latter by composition with \(q_B\) in (6).
Given \((b,m)\in Q\), lift \(m\) to \(z\) along \(q_B\).
The inverse is
\[
             (b,m)\longmapsto[z,j_0^{-1}(U_0z-b)] .
\]
The difference lies in \(\ker v\). Changing the lift by \(u(s)\)
changes the second component by \(-\theta(s)\), exactly the relation
in \(P\). Substitution recovers both inputs. This also proves the
formula with local lifts of sheaf sections. The naturality and scalar
extension arguments for (13) apply term by term.

This identifies the actual pullback with the complementary product
in~\eqref{chi:eq-complementary-product}. Send
\([p,l]\) to \(C(p)+j_Ql\), with inverse
\(y\mapsto[C^{-1}y,0]\). Indeed \(Cj_P=-j_Q\), and the
retraction on either side is \(-\Pi_P(p)+\chi l\).
The superscript in~\eqref{chi:eq-endpoint-sign-isomorphism}
records a change of sign. Linear duality involves an additional
operation.

\paragraph{Transposing the two boundaries.}\phantomsection
\label{ptb:par-transpose}
Grothendieck's tensor--Hom arrow on scan~148 sends \(f\otimes g\)
to \(x\otimes y\mapsto f(x)\otimes g(y)\). It exists for arbitrary
modules. For finite projective sources, expand the two inputs in
finite dual families. If the families are \((x_i,f_i)\) and
\((y_j,g_j)\), the inverse sends a map \(H\) into \(N\otimes N'\)
to the sum, over \(i,j\), of
\((f_i\otimes g_j)\otimes H(x_i\otimes y_j)\), with factors reordered
using \(\operatorname{Hom}(X,N)=X^\vee\otimes N\).
The two dual-family identities give both composites
\citep[Tags 00NX and 0DVB]{Stacks}
\citep[scans~148 and 160]{GrothCote84}
\citep[SA02-222--223 and CL-SA02-234]{IVD80134}.

Assume now that all four endpoints are finite projective. The rows
split, so the middle modules are finite projective too. Use
\(\vee\) for the linear dual. On the dual row \(\mathcal D E_i\)
the injection, quotient, retraction and complementary section are
\(q_i^\vee,a_i^\vee,\omega_i^\vee,\pi_i^\vee\), respectively.
The transposition in the reading of folios~159 and~169 by Claude Opus~5.5 has the following direct proof in this range,
for every \(\chi\). The map is
\[
 P(E_1,E_2)^\vee\longrightarrow Q(\mathcal D E_1,\mathcal D E_2),
 \qquad \lambda\longmapsto (\lambda\tau,\lambda j_P).
\]
In fact \((b,t)\in B^\vee\oplus J^\vee\) gives the functional
\([z,l]\mapsto b(z)+t(l)\) exactly when \(bu=t\theta\).
On the two generators of \(S\) this reads
\[
 (I\otimes a_2^\vee)b=(\pi_1^\vee\otimes I)t,\qquad
 (a_1^\vee\otimes I)b=(I\otimes\pi_2^\vee)t.
\]
These are the two pullback equations. The kernel map sends
\(\nu\) to \((q_B^\vee\nu,0)\), and the quotient map takes \(t\).
The retractions agree since (6) gives
\(q_B^\vee(\lambda\Omega_P)=\chi b-\Pi_B^\vee t\).
Precomposition with a pair of row maps commutes with both
restrictions, giving naturality.

Theorem~\ref{ecd:thm-perfect-product-duality} asks for a
\emph{pushout} on the dual rows, called \(Q\) there. Now use (13)
on those rows, with \(\gamma\chi=2\). Their two operators are
\(\chi I-P_i^\vee\), by the complementary identities. Substitution
in (13) gives \(U^\vee\), since the coefficient of each
\(P_i^\vee\) is \(1-\gamma\chi=-1\) and the constant is
\(\gamma\chi^2-\chi=\chi\). Evaluation on \(\tau(z)\) and
\(j_P(l)\) recovers all four entries of (19) in that theorem.
This separates the two uses of the hypotheses. The example of the
diagonal form following Proposition~\ref{ecd:prop-determinant-twist}
explains why finite projectivity of the quotients alone cannot
supply the tensor-dual identification used here
\citep[MP-SA02-104 and CL-SA02-210]{IVD80134}.
The comparison of the two presentations and this calculation
are by GPT-6.3 Astra (OpenAI), effort Ultra.
\section{A global obstruction to the strict comparison at zero}
\label{gco:sec-global-obstruction}

On scan~168 of cote~84 the middle arrow carries a question mark.
Scan~170 speaks of a canonical map of extensions
\citep[folios~167 and~169]{GrothCote84}
\citep[E168.1 and E170.1--3]{IVP84late135}.
Read the two end marks as identities and ask whether this comparison
exists for arbitrary \(\chi\). We shall see a global obstruction
even when the two retractions vanish locally. The end marks, the
scalar hypothesis and the alternative reading of the diagram are
discussed on p.~\pageref{gco:sf-global-comparison}.

\paragraph{Why a double occurs.}\phantomsection
\label{gco:par-double}
First forget the retractions. For the two extensions of
Theorem~\ref{ptb:thm-pure-boundaries}, a strict comparison exists
exactly when the Baer double of \(P\) splits. Indeed, composing
with \(C^{-1}\) from p.~\pageref{ptb:par-signed} turns the question
into the existence of \(g:P\to P\) inducing \(-I\) on \(J\)
and \(I\) on \(M\).
The Baer sum pulls the two copies back along the diagonal and
pushes out along addition \citep[\S12.6, Tag~010I]{Stacks}.
Thus its middle term here is
\[
 (P\times_M P)/\{(j_Pl,-j_Pl):l\in J\}.
\]
The rule \(q_Pp\mapsto[p,g(p)]\) is a well-defined splitting.
Conversely, for each \(p\), represent the value of a splitting
at \(q_Pp\) by a pair with first entry \(p\). This is possible
locally by adding a relation and the second entry is unique,
so it glues. Call it \(g(p)\). Uniqueness gives linearity and
\(g(p+j_Pl)=g(p)-j_Pl\). This proves the criterion, also for
sheaves. In extension classes it says \(2[P]=0\), since the
signed comparison identifies \(Q\) with the inverse of \(P\).
To preserve the retractions as well, one must have
\(\Pi_Pg=-\Pi_P\). For a given strict comparison \(F_0\),
Proposition~\ref{ecd:prop-comparison-fiber} tests this extra
requirement by solving \(\chi h=d\) for the correction to \(F_0\).
The reduction to the Baer double is by GPT-6.3 Astra (OpenAI),
effort Ultra.

\paragraph{A global obstruction with zero product retractions.}
We take the input maps of \citet[SA02-238]{IVD80134}.

Let \(X\) be a ringed space with commutative structure sheaf,
and take a locally split exact row
\[
 0\longrightarrow L\xrightarrow{a}E\xrightarrow{q}M
       \longrightarrow0.
\]
Set \(\chi=0\) and \(\pi_1=\omega_1=0\).
As second row take
\[
 \begin{gathered}
 E_2=\mathcal O_m\oplus\mathcal O_l,\quad
 a_2(l)=(0,l),\quad q_2(m,l)=m,\\
 \pi_2(m,l)=m,\qquad\omega_2(m)=(0,-m).
 \end{gathered}                                                   \tag{1}
\]
Both rows have the complementary structure of the preceding
section. All input injections are locally split and therefore
universally injective.

\begin{proposition}[The two products have opposite extension classes]
\label{gco:prop-opposite-classes}
For these input rows, the actual products of
Theorem~\ref{ptb:thm-pure-boundaries} have inverse identifications
\[
 (P,j_P,q_P)\simeq(E,a,q),\qquad
 (Q,j_Q,q_Q)\simeq(E,a,-q).                                   \tag{2}
\]
Their two complementary structure maps are zero.
Choose local splittings \(s_i:M\to E\) and put
\[
 h_{ij}=a^{-1}(s_j-s_i).
\]
A strict map \(P\to Q\) exists precisely when there are local
maps \(c_i:M\to L\), on this cover or a refinement, satisfying
\[
 c_j-c_i=2h_{ij}.                                             \tag{3}
\]
The resulting local formula for its middle map, through~(2), is
\[
 a(l)+s_i(m)\longmapsto a(l+c_i(m))-s_i(m).                    \tag{4}
\]
It is its own inverse. In the cocycle classification the
two rows in~(2) have classes \(e\) and \(-e\), so the
criterion is exactly \(2e=0\).

Over \(\mathbb P^1_{\mathbb Q}\), the row
\[
 0\longrightarrow\mathcal O(-2)
   \xrightarrow{\,(-Y,X)\,}\mathcal O(-1)^2
   \xrightarrow{\,(X,Y)\,}\mathcal O\longrightarrow0             \tag{5}
\]
violates~(3). Hence these locally free, locally split input
rows admit no strict comparison between \(P\) and \(Q\).
On an elliptic curve over a field of characteristic zero,
any nonzero class of \(H^1(X,\mathcal O_X)\), realized by
its locally split extension, gives the same obstruction.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{gco:proof-opposite-classes}
Under the second-row direct sum, the canonical maps
\[
 E\otimes(\mathcal O_m\oplus\mathcal O_l)
       \longleftrightarrow E\oplus E
\]
send \(e\otimes(m,l)\) to \((me,le)\), with inverse
\((b_m,b_l)\mapsto b_m\otimes(1,0)+b_l\otimes(0,1)\).
Thus \(B=E_m\oplus E_l\), \(J=L\), and \(q_B(b_m,b_l)=q(b_m)\).
The kernel of \(q_B\) consists of \((a(t),x)\);
the boundary retraction on this element is \(t\), because
\(\pi_1=0\) and \(\pi_2(m,l)=m\).
Consequently the formula
\[
 P\longrightarrow E,\qquad [b_m,b_l,l]\longmapsto b_m+a(l)
                                                               \tag{6}
\]
kills every relation \((a(t),x,-t)\).
Its inverse sends \(e\) to \([e,0,0]\).
The first composite fixes \(e\); for the second,
the difference between \((b_m,b_l,l)\) and
\((b_m+a(l),0,0)\) is the relation
\((-a(l),b_l,l)\).
This proves both inverse identities.
The map on \(L\) is \(a\), and the quotient map is \(q\).

The target boundary module consists of pairs
\[
 T=\{(x,(u,v))\in E\oplus(M\oplus M):q(x)=u\}.
\]
Its boundary map and specified section are
\[
 v_B(b_m,b_l)=(b_m,(q(b_m),q(b_l))),\qquad
 \omega(m)=(0,(0,-m)).
\]
Here \(v_B\) denotes the map called \(v\) in the preceding section;
the subscript avoids confusing it with the second coordinate.
Thus an element of \(Q\) is exactly \(((0,e),m)\) with
\(q(e)=-m\). The inverse maps are
\[
 Q\longrightarrow E,\quad ((0,e),m)\longmapsto e,\qquad
 e\longmapsto((0,e),-q(e)).                                   \tag{7}
\]
They fix both components on composition, take \(j_Q\) to \(a\),
and take \(q_Q\) to \(-q\).
The product retractions are zero because
\(\pi_1\otimes\pi_2=0\) and \(\chi=0\).
Likewise \(\omega_1\otimes\omega_2=0\); the complementary
section of each product is zero by its defining formula.
This proves every identification in~(2), including its
distinguished structures.

Through~(6)--(7), a strict map is an endomorphism \(f\) of
\(E\) satisfying \(fa=a\) and \(qf=-q\).
On a splitting chart it has exactly the form~(4):
the value on \(a(L)\) is prescribed, and the difference
between \(f(s_i(m))\) and \(-s_i(m)\) is a unique \(a(c_i(m))\).
On an overlap we have \(s_j=s_i+ah_{ij}\), so evaluation
in the \(i\)-coordinates gives
\[
 f_j(a(l)+s_i(m))
       =a\bigl(l+(c_j-2h_{ij})(m)\bigr)-s_i(m).
                                                               \tag{8}
\]
This equals \(f_i\) exactly when~(3) holds.
Hence those equations are necessary, and they suffice to
glue the actual local maps. Evaluating~(4) twice gives
\((l+c_i(m)+c_i(-m),m)=(l,m)\), which proves the inverse.

The local splittings of the quotient map \(-q\) are \(-s_i\).
Their difference cocycle is \(-h_{ij}\), while the row with
quotient \(q\) has cocycle \(h_{ij}\).
Replacing a local splitting by \(s_i+at_i\) adds
\(t_j-t_i\) to its cocycle.
Thus the precise map on the cocycle group is multiplication
by \(-1\), with itself as inverse.
Equation~(3) says that twice the original cocycle is a
coboundary, which is exactly the claimed \(2e=0\) criterion.
This argument proves the criterion through the displayed
maps and their gluing equations.

For~(5), let \(t=Y/X\) on the first standard chart.
The two splittings are \(s_X(1)=(1,0)\) and
\(s_Y(1)=(0,1)\) in their respective tautological frames.
After transporting the second frame to the first, their
difference is
\[
 s_Y-s_X=(-1,t^{-1})=a_X(t^{-1}),\qquad
 a_X(z)=(-tz,z).
\]
These are the same explicit row and coordinate maps used in
Theorem~\ref{sce:thm-endpoint-obstruction}.
The resulting cocycle is \(t^{-1}\) in the first
\(\mathcal O(-2)\)-frame.
A coboundary in that frame is
\[
 t^{-2}g(t^{-1})-f(t),\qquad f\in\mathbb Q[t],\
 g\in\mathbb Q[s].
\]
The first term has Laurent exponents at most \(-2\), and
the second has exponents at least zero. The coefficient of
\(t^{-1}\) is therefore zero in every such coboundary.
It is \(2\) in \(2t^{-1}\), which is nonzero in \(\mathbb Q\).
Consequently~(3) is impossible on the standard cover.
It remains impossible after refinement: a solution on a
refinement would glue by~(8) to a global \(f\); restricting
that \(f\) to each of the two standard splitting charts
would yield the polynomial \(c_X,c_Y\) just ruled out.
This proves the concrete failure without an uncomputed
cohomology group.

For an elliptic curve \(X\) over \(k\), the genus definition gives
\(\dim_kH^1(X,\mathcal O_X)=1\)
\citep[Definition~53.8.1, Tag~0BY7]{StacksGenusCechC7}.
Choose \(0\ne e\) in that vector space.
On an affine open cover with affine finite intersections,
Lemma~30.2.6, Tag~01XD, identifies this group with the
corresponding \v Cech cohomology group
\citep{StacksGenusCechC7}.
Its proof uses affine acyclicity and the degeneration of the
acyclic-cover spectral sequence; only this cohomology
comparison is imported here.
Represent \(e\) by a cocycle \(h_{ij}\).
Glue \(\mathcal O\oplus\mathcal O\), in coordinates \((l,m)\),
by
\[
 (l,m)_j\longmapsto(l+h_{ij}m,m)_i.
\]
The cocycle identity is exactly the composition identity
for these maps; their inverses subtract \(h_{ij}m\).
They therefore define a locally free extension with injection
\(l\mapsto(l,0)\), quotient \((l,m)\mapsto m\), and splitting
differences \(h_{ij}\).
It is the first row used above.
Multiplication by \(2\) on \(H^1(X,\mathcal O_X)\) has
inverse multiplication by \(1/2\), so \(2e\ne0\).
The already proved product maps and criterion show that
no strict comparison exists in this elliptic example either.
All the zero-\(\chi\) complementary identities and universal
injectivity hypotheses have been verified in the constructions.
\end{proof}

The condition \(\gamma\chi=2\) of
Theorem~\ref{ptb:thm-four-blocks} has no solution at
\(\chi=0\) over \(\mathbb Q\), since it would read \(0=2\).
This is the exact scalar specialization relating that positive
comparison theorem to the present examples.
On the actual products,~(6)--(8) compute the remaining global
obstruction as \(2e\). They also show that a map changing an
endpoint sign can exist: the identity of the middle module
\(E\) in~(2) induces the identity on \(L\) and multiplication
by \(-1\) on the quotient.
Negating that identity instead gives the signs of \(C\).
In fact \(U_0\) sends \((b_m,b_l)\) to \((0,-b_m)\)
here, so (6) and (7) identify \(C\) itself with \(-I_E\).

\paragraph{A second choice on the same elliptic curve.}\phantomsection
\label{gco:par-elliptic}
In the proof notes \citep[second part, \S2]{IVP84168},
the first retraction is \(q_1\) and its complement is
\(-a_1\), just as for the second input. All endpoints are
\(\mathcal O_X\) and \(\chi=0\). The three complementary
identities follow from \(q_i a_i=0\). Here is what changes.

Write \(s_i\) for the image of \(1\) under a local splitting
of row \(i\), and \(a_i\) also for \(a_i(1)\). Keep \(s_2\)
fixed. The two lifts of \(1\) are
\[
 [s_1\otimes s_2,0]\in P,\qquad
 (-a_1\otimes s_2-s_1\otimes a_2,1)\in Q.
\]
For \(Q\) the two quotient projections give \(-a_1\) and
\(-a_2\), as required. Replacing \(s_1\) by \(s_1+a_1u\)
adds \(j_Pu\) by the pushout relation and subtracts \(j_Qu\)
in the pullback. Thus the classes are again \(e\) and \(-e\).
But now \(b_1=b_2=1\). On every nonempty splitting chart the
retraction equation on p.~\pageref{ptb:par-table} would read
\(0=2\). In characteristic zero even local strict comparisons
cannot respect these retractions. With the zero first retraction
in Proposition~\ref{gco:prop-opposite-classes}, every local
strict comparison respects them. It is the passage from local
maps to a global one that fails there.
\subsection{Source readings and comparisons}
\subsubsection*{Four specified components and their four equations}
\label{ptb:sf-four-blocks}
The pencil numbers \(145,147,\ldots,191\) on the 24 mathematical
sides of cote~84, scans~146--193, give folios. There is no separate
title page or stated total here. For the 24 intervening typescript
sides see p.~\pageref{bwf:sf-typescript-order}.
In the sixteen positions on scan~154 there are nine zeros,
two entries \(\chi\), two given maps and three uncertain entries
with four question marks. The array on scan~164 has twelve
data positions. Compare the four blocks here and the four
tests on p.~\pageref{psi:sf-four-compatibilities}
\citep[SA02-200, 410, 413 and 417]{IVD80134}.
The source for the four blocks is cote~84, scan~166, folio~165
\citep{GrothCote84}.
The source specifies \(F_{22}=0\),
\(F_{21}=a_1\otimes a_2\), and \(F_{12}=q_1\otimes q_2\).
Its two bottom diagrams have zero composites.
The central \(F_{11}\) remains to be constructed on that page.
The source's indexing is retained by the exact correspondence
\[
 (F_{11},F_{21},F_{12},F_{22})=(U,V,W_0,Z)
\]
with the four domains and codomains printed in the chapter.
The glyph between the two upper tensor factors in the
boundary module is uncertain.
Our module \(S\) is the explicit quotient pushout in
Theorem~\ref{ptb:thm-pure-boundaries}; its map and universal
property are proved, without choosing that overwritten glyph.

Theorem~\ref{ptb:thm-four-blocks} proves both directions of the
four-component correspondence and the exact recovery maps.
It then supplies the actual middle block for
\(\gamma\chi=2\), its inverse, and all structure squares.
The map \(B/j_0(J)\to T\), induced by \(v\), and its
lift-class inverse explicitly identify this proof with the
earlier split-row formula.
At the page's literal scope, the diagram itself has not yet constructed its middle block.
The pure-row construction and its full proof provide the
additional scope printed here.

\subsubsection*{The proposed global comparison and its endpoint maps}
\label{gco:sf-global-comparison}
On scan~168 the text of record reads \(1\) at the ends. The
earlier reading allows parallel strokes, as in the transcription by Claude Opus~5.5. The middle arrow has a question mark.
The upper row has \(E_1\otimes E_0\) in the text of record.
The second reading allows \(2\) or \(0\) for the last subscript.
We use \(E_2\) because the source of the quotient map must
receive both \(E_1\otimes L_2\) and \(L_1\otimes E_2\)
by the indicated injections
\citep[scan~168]{GrothCote84}
\citep[K84-11, 168.02]{IVK84135}, as in the reading by Claude Opus~5.5 of folio~167 and in
\citep[second part, \S2]{IVP84168}.

Scan~170 names a canonical map without specifying the endpoint
signs in the sentence. In the margin the reading
\(\psi_i\varpi_i=\chi I\) has support independent of the
earlier hesitation between an equality and a plus sign.
Postcompose \(\alpha_i\pi_i+\varpi_i\psi_i=\chi I\) with
\(\psi_i\) and cancel the epimorphism on the right
\citep[E170.3]{IVP84late135}
\citep[SA02-234--235, 237 and MP-SA02-100]{IVD80134}.
This calculation specifies the identity required in the argument.

In reading folio~169 Claude Opus~5.5 explicitly supplies
\(\gamma\chi=2\) from folio~127. Its companion formalization
\citep[\texttt{push\_pull\_unit\_iff}]{IVHuaLean160} tests
the free line with parameters \(1,-1\), fixed endpoints
and preservation of the specified retractions. Its necessity
argument evaluates the correction on \(1\). It does not impose
the same requirement on each individual pair of bare rows.
Proposition~\ref{gco:prop-opposite-classes} tests the unrestricted
identity-endpoint reading. Theorem~\ref{ptb:thm-four-blocks}
proves the comparison with the supplied scalar condition.

At \(\chi=0\), its actual quotient and pullback formulas give
inverse isomorphisms to \((E,a,q)\) and \((E,a,-q)\).
The local comparison equation is \(c_j-c_i=2h_{ij}\).
The projective-line example has a nonzero coefficient at
\(t^{-1}\) in twice its cocycle, which no allowed coboundary
can have.
Only the cohomology comparison and genus definition are
imported from the cited human reference at their precise loci.
No new proof of those imported results is claimed.

The opposite endpoint sign admits a specified comparison:
the identity of the middle module induces the identity on the
kernel and multiplication by \(-1\) on the quotient.
The general map on p.~\pageref{ptb:par-signed} has both
signs reversed from these. The two elliptic examples on
pp.~\pageref{gco:prop-opposite-classes}
and~\pageref{gco:par-elliptic} distinguish the conditions
on an underlying extension and on its retraction.
The positive \(\gamma\chi=2\) theorem specializes to no
such scalar pair at \(\chi=0\) over \(\mathbb Q\), since
the required scalar equation would be \(0=2\).

\subsubsection*{Universal injectivity and the two tensor boundaries}
\label{ptb:sf-purity}
The upper annotation on scan~170 explicitly requires
universal injectivity. Its overwritten first injection symbol
and the word preceding the product construction remain
qualified readings; the mathematical requirement and both
boundary diagrams are legible.
Grothendieck states the formation of the two product extensions
there without the full tensor proof
\citep{GrothCote84}.
Theorem~\ref{ptb:thm-pure-boundaries} credits that assertion
and proves it by the standard kernel, quotient and tensor
arguments, with all lift inverses supplied.

The square-zero algebra \(R\oplus N\) proves the exact
equivalence of the algebra-base-change and module-tensor
formulations of universal injectivity.
The two tensor boundary sequences are pure, and the
quotient and pullback products preserve this property.
The displayed inverse tensor comparison for the pullback is
proved from its kernel and quotient maps.
Thus no unproved assertion about tensor preservation of a
general pullback enters the construction.

For the two integral rows with injection multiplication by
\(2\), the nonzero class of \((1,-1)\) lies in the kernel
of \(S\to B\); the other boundary has kernel \(2\mathbb Z\)
and prescribed image \(4\mathbb Z\).
These exact calculations delimit the universal-injectivity
hypothesis. They leave the source's stated hypothesis intact.

The pure-row proof and the projective-line calculation are by
GPT-6 Astra (OpenAI), ChatGPT Pro mode. The comparison of readings
and the explanation of the two elliptic examples are by
GPT-6.3 Astra (OpenAI), effort Ultra.
% Author: GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\section{Étale products, tensor kernels and complementary maps}
\label{etp:sec-product-reuses}

We use the quadratic product, its generator transitions and its
tensor map from Proposition~\ref{qap:prop-integral-product}.
Thus, on a free chart,
\[
 \begin{gathered}
 A_i=R[u_i]/(u_i^2+b_i u_i+c_i),\qquad \Delta_i=b_i^2-4c_i,\\
 A=R[U]/(U^2+b_1b_2U+C),\\
 C=b_1^2c_2+b_2^2c_1-4c_1c_2.
 \end{gathered}                                                       \tag{1}
\]
and
\[
 i(U)=2u_1u_2+b_2u_1+b_1u_2,\qquad
 \operatorname{disc}(A)=\Delta_1\Delta_2.                          \tag{2}
\]
The algebra, its generator inverses and its discriminant-line
identification have already been proved there.  The formulas on
scans~104 and~172 of cote~84 give the local source context
\citep{GrothCote84}.  We now specify the étale locus
and the exact local comparison when one factor is étale.

\begin{proposition}[The étale locus and the two-sheet twist]
\label{etp:prop-etale-product}
For finite locally free quadratic algebras \(A_1,A_2\) on any
scheme \(S\), their product \(A\) is étale over \(S\) exactly when
both \(A_1\) and \(A_2\) are étale over \(S\).

For an étale quadratic \(A_1\), the finite étale surjective map
\(T=\operatorname{Spec}_S A_1\to S\) gives an explicit
isomorphism \(A|_T\simeq A_2|_T\).
In a chart put \(R'=A_1\), let \(v\) be its distinguished root,
and set
\[
        \bar v=-b_1-v,\qquad d=v-\bar v=2v+b_1 .
\]
Then \(d\) is a unit.  The splitting of \(A_1\) on this cover and
its inverse are
\[
 \begin{aligned}
 R'[z]/(z^2+b_1z+c_1)&\longrightarrow R'\times R',
                 &f(z)&\longmapsto(f(v),f(\bar v)),\\
 (x,y)&\longmapsto xe+y(1-e),
                 &e&=d^{-1}(z-\bar v).
 \end{aligned}                                                     \tag{3}
\]
The product comparison and its inverse are
\[
 \begin{aligned}
 \phi:A\otimes_R R'&\longrightarrow A_2\otimes_R R',
                 &U&\longmapsto-d\,u_2+b_2\bar v,\\
 \phi^{-1}:A_2\otimes_R R'&\longrightarrow A\otimes_R R',
                 &u_2&\longmapsto d^{-1}(b_2\bar v-U).
 \end{aligned}                                                     \tag{4}
\]
Exchanging the two split labels changes \(\phi\) to
\(\sigma_2\phi\), where
\(\sigma_2(u_2)=-b_2-u_2\).
These maps and their inverses agree under the previously proved
generator transitions and under arbitrary base change.
Consequently the gluing of \(A_2|_T\) that recovers \(A\) uses
the identity for an unchanged label and \(\sigma_2\) for the
exchanged label.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{etp:proof-etale-product}
For \(A_0=R[u]/(u^2+bu+c)\), multiplication by \(u\) in the basis
\((1,u)\) has trace \(-b\), and the quadratic relation gives
\(\operatorname{Tr}(u^2)=b^2-2c\).
The trace-pairing matrix and its determinant are
\[
       \begin{pmatrix}2&-b\\-b&b^2-2c\end{pmatrix},
       \qquad 2(b^2-2c)-b^2=b^2-4c=\Delta.                       \tag{5}
\]
The finite locally free discriminant criterion
\citep[Tag~0BJF, Lemma~49.3.1]{Stacks} therefore gives
\(A_0/R\) étale exactly when \(\Delta\in R^\times\).
The same criterion is also visible in the monic presentation:
\[
               (2u+b)^2=\Delta,\qquad
        \Omega_{A_0/R}=A_0/(2u+b)\,du.                            \tag{6}
\]
If \(\Delta\) is a unit, the derivative has inverse
\((2u+b)\Delta^{-1}\), giving the standard étale presentation
\citep[Tag~00UC, Lemma~10.144.2]{Stacks}.
Conversely a unit derivative has unit square in \(A_0\).
If a scalar \(\Delta\) has inverse \(r+su\) in \(A_0\), comparison
of the coefficients of \(1,u\) in
\(\Delta(r+su)=1\) gives \(\Delta r=1\).
Thus it is already a unit in \(R\).
These computations give the actual unit implications, including
in residue characteristic two.

The discriminant identification in (2) is already established in
Proposition~\ref{qap:prop-integral-product}.  In a commutative
ring, a unit \(D=\Delta_1\Delta_2\) gives the two explicit inverses
\[
              \Delta_1^{-1}=\Delta_2D^{-1},\qquad
              \Delta_2^{-1}=\Delta_1D^{-1}.                      \tag{7}
\]
Conversely the product of the two inverses is the inverse of
\(D\).  Applying (5) on every chart proves the asserted equivalence
over an arbitrary scheme; the discriminant-line transition maps
already identify these local criteria.

Now \(A_1\) is finite locally free of rank two and étale.
Its map on spectra is surjective: every field fiber is a nonzero
two-dimensional unital algebra, so it has a maximal ideal and
hence a point.  It is finite étale by the stated hypothesis.
In \(R'=A_1\), equation (6) gives \(d^2=\Delta_1\), and the
preceding unit criterion makes \(d\) invertible.
The polynomial in (3) factors as
\[
                 (z-v)(z-\bar v).
 \]
The difference of the two roots is the unit \(d\).
In its quotient, \(e(1-e)=0\), as follows by substituting the
formula for \(e\); hence \(e^2=e\).
Its two evaluations are \((1,0)\), and those of \(1-e\) are
\((0,1)\).  Thus the two maps in (3) have one composite the
identity on \(R'\times R'\).
For the other composite, the image of \(z\) is
\[
                   ve+\bar v(1-e)=\bar v+de=z,
 \]
and the scalar subalgebra is fixed.  These generators prove
the second inverse identity.
This proves (3) as an algebra isomorphism, with no division by two.

Put \(Q_2(X)=X^2+b_2X+c_2\), and let
\(F_A(Y)=Y^2+b_1b_2Y+C\).
Using \(\bar v^2+b_1\bar v+c_1=0\) and
\(2\bar v+b_1=-d\), direct comparison of the quadratic,
linear and constant coefficients gives the polynomial identity
\[
                F_A(-dX+b_2\bar v)=d^2Q_2(X)
                         \quad\text{in }R'[X].                  \tag{8}
\]
For the constant coefficient this reads
\[
 b_2^2(\bar v^2+b_1\bar v)+C
      =-b_2^2c_1+C=(b_1^2-4c_1)c_2=d^2c_2;
 \]
the linear coefficient is
\(-db_2(2\bar v+b_1)=d^2b_2\).
Thus both prescriptions in (4) respect their defining polynomials,
since \(d^2\) is a unit.  Their composites fix respectively \(U\)
and \(u_2\), and fix \(R'\), so they are inverse algebra maps.

The splitting (3) is intrinsically the map
\[
 A_1\otimes_R A_1\longrightarrow A_1\times A_1,\qquad
 x\otimes y\longmapsto(xy,x\sigma_1(y)).                          \tag{9}
\]
The map \(\phi\) is the composite of the intrinsic tensor map \(i\)
with the second projection after (9).
Indeed its value on \(U\) is
\((2\bar v+b_1)u_2+b_2\bar v=-du_2+b_2\bar v\).
The first projection has value
\(du_2+b_2v\).  Applying \(\sigma_2\) to the second gives
\[
          -d(-b_2-u_2)+b_2\bar v
                     =du_2+b_2(d+\bar v)=du_2+b_2v.              \tag{10}
\]
Both maps fix scalars, so (10) proves the stated label-exchange
relation on the whole algebra.
Equation (9) is independent of every local generator.  The tensor
map \(i\), its transitions and its base changes are already
intrinsic by Proposition~\ref{qap:prop-integral-product}.
It follows that \(\phi\) is independent of each coordinate choice.
The inverses in (3)--(4) agree on overlaps because they are
inverses of those same intrinsic maps.
Explicitly, for \(u_i'=r_i+s_i u_i\), with \(s_i\) a unit,
the established transitions give
\[
 \begin{gathered}
 b_i'=s_ib_i-2r_i,\quad
 \bar v'=r_1+s_1\bar v,\quad d'=s_1d,\\
 U'=s_1s_2U+\kappa,\qquad
 \kappa=r_1s_2b_2+s_1r_2b_1-2r_1r_2 .
 \end{gathered}
\]
Substitution into the new formula (4), using \(d+2\bar v=-b_1\),
gives
\[
 \begin{split}
 -d'u_2'+b_2'\bar v'
 &=s_1s_2(-du_2+b_2\bar v)
      +r_1s_2b_2-2r_1r_2-s_1r_2(d+2\bar v)\\
 &=s_1s_2\phi(U)+\kappa=\phi(U').
 \end{split}
\]
This is the actual generator-change square, with its inverse
provided by the inverse product transition and (4).

For completeness the labeling torsor has the exact map
\[
 T\times\{0,1\}\longrightarrow T\times_S T,\qquad
 (t,0)\longmapsto(t,t),\quad
 (t,1)\longmapsto(t,\sigma_1(t)).
                                                                    \tag{11}
\]
Its inverse is the scheme map dual to
\((x,y)\mapsto xe+y(1-e)\) in (3); the two idempotents explicitly
select the two components.
On the triple fiber product, two changes of labels compose by
addition in \(\mathbf Z/2\), and the associated maps of \(A_2\)
compose accordingly because \(\sigma_2^2=I\).
The identifications (4) therefore give the exact descent
identifications: identity on the diagonal component of (11),
and \(\sigma_2\) on the other component.
This is the asserted étale-local twist.
All the formulas are polynomial or use the specified inverses
of units.  Under arbitrary scalar extension those units remain
units, their inverses are their scalar-extended inverses, and
(3)--(11) transport to the same formulas.  This proves all
base-change assertions and their inverse maps.
\end{proof}

In the split case \(A_1=R\times R\), choose the idempotent
\(u_1=e=(1,0)\), so \(b_1=-1,c_1=0\).
Then \(A=R[U]/(U^2-b_2U+c_2)\), and
\[
 A\longleftrightarrow A_2,\qquad
       U\longmapsto-u_2,\quad u_2\longmapsto-U                    \tag{12}
\]
are inverse algebra maps.  The tensor map has
\[
                     i(U)=(u_2+b_2,-u_2).
 \]
Thus under (12) its image is exactly
\(\{(\sigma_2(x),x):x\in A_2\}\); the inverse on that image
is second projection, and the forward map is
\(x\mapsto(\sigma_2(x),x)\).  Swapping the two factors gives
the same image parametrized by \(\sigma_2(x)\).
For \(R=\mathbf Q\) and \(A_2=\mathbf Q[\varepsilon]/(\varepsilon^2)\),
formula (12) gives \(A\simeq A_2\).  Its discriminant is zero,
so (5) proves that it is not étale, although \(A_1\) is étale.

\subsection{The tensor-image exception as an exact reuse}
\label{etp:case-tensor-kernel}

For the tensor map (2), put \(I=(2,b_1,b_2)\).
Proposition~\ref{qap:prop-invariant-algebra}, with proof on
p.~\pageref{qap:proof-invariant-algebra}, already proves
\[
                         \ker i=\operatorname{Ann}_R(I)\,U.
                                                                    \tag{13}
\]
Theorem~\ref{bp:thm-tensor-norm} supplies the same module comparison.
Here is the exact relation of its inverse coefficients to split
injectivity.  A unit expression
\(2\alpha+b_1\beta+b_2\gamma=1\) gives the \(R\)-linear map
\[
 \begin{split}
 r:A_1\otimes_R A_2&\longrightarrow A,\\
 a+B_1u_1+B_2u_2+d u_1u_2
        &\longmapsto a+(\alpha d+\beta B_2+\gamma B_1)U .
 \end{split}                                                     \tag{14}
\]
Substituting \(i(a+tU)\) gives \(r i(a+tU)=a+tU\).
Conversely, for any \(R\)-linear left inverse \(r\), take the
\(U\)-coefficient of \(r(i(U))=U\).
If \(r_{12},r_1,r_2\) are those coefficients in
\(r(u_1u_2),r(u_1),r(u_2)\), the resulting equality is
\[
                     2r_{12}+b_2r_1+b_1r_2=1.                  \tag{15}
\]
Thus \(i\) is split injective exactly when \(I=R\).
Equations (14)--(15) are the coefficient maps already used by the
proved universal-injection criterion, with their full domains
now displayed.

Over a field, (13) has a nonzero kernel exactly when
the characteristic is two and \(b_1=b_2=0\).
There the entire \(kU\) is killed.  Over an arbitrary ring the
annihilator in (13) is the exact condition.
For example over \(R=\mathbf Z/4\), with \(b_1=b_2=0\), the
nonzero element \(2U\) is killed, although \(2\ne0\) in \(R\).
The algebra \(A\) itself is still free on \(1,U\), by its monic
presentation.  These are statements about the specified tensor
map, with its exact kernel; its abstract algebra is retained.
The original-image exception on~172 and the complete expansion
on~192 are recorded on p.~\pageref{etp:sf-tensor-kernel}.

\paragraph{Counting the exceptions.}\phantomsection
\label{etp:par-finite}
Consider all four coefficients \(b_1,c_1,b_2,c_2\) over
\(\mathbf F_p\). The first three columns count the numbers of
tuples for which the product polynomial has respectively zero,
one or two distinct roots. The last counts those for which the
tensor image has dimension one
\citep[second part, \S5]{IVP84168}
\citep[SA02-421 and R84-62--63]{IVD80134}.
\[
\begin{array}{c|rrr|r}
 p&0&1&2&\dim\operatorname{im} i=1\\ \hline
 2&2&12&2&4\\
 3&18&45&18&0\\
 5&200&225&200&0
\end{array}
\]
For odd \(p\) and fixed \(b_i\), each \(\Delta_i\)
runs through the field once. Of the \(p^2\) pairs of discriminants,
\(2p-1\) have product zero. The remaining products are equally
divided between squares and nonsquares, since multiplication by
a fixed nonsquare exchanges the two sets. Multiply by \(p^2\)
for the choices of \(b_1,b_2\). For \(p=2\), the twelve tuples
with \(b_1b_2=0\) have one root each. For the remaining four
the equation is \(U^2+U=c_1+c_2\), with two roots just when
\(c_1=c_2\). Only the four tuples with both \(b_i=0\)
lose image rank.

For \(n=4,6\), multiplication by two on \(\mathbf Z/n\)
kills exactly \(0,n/2\). The latter is killed by both \(b_i\)
precisely when both are even. Thus among the \(16+36\) pairs,
\(4+9\) give a kernel of order two and the others give injective
maps. These counts follow directly from (1), (2) and (13).
The derivation of the counts here is by GPT-6.3 Astra
(OpenAI), effort Ultra, following the finite examples of
GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\subsection{The complementary map on an exact row}
\label{etp:case-complementary-map}

For an exact row
\(0\to L\xrightarrow{a}E\xrightarrow{q}M\to0\),
consider endomorphisms \(f:E\to E\) satisfying
\[
                         fa=0,\qquad qf=\chi q.                 \tag{16}
\]
The substitution \(S=I-f\), with inverse \(f=I-S\), converts (16)
exactly to \(Sa=a,\ qS=(1-\chi)q\).
Consequently Proposition~\ref{ecd:prop-shifted-operator}, with
proof on p.~\pageref{ecd:proof-shifted-operator}, gives the
mutually inverse maps
\[
 f\longmapsto\pi=a^{-1}(\chi I-f):E\to L,\qquad
 \pi\longmapsto f=\chi I-a\pi.                                  \tag{17}
\]
The first inverse is defined because
\(q(\chi I-f)=0\), and its restriction satisfies
\(\pi a=\chi I_L\).  Substitution proves both composites
in (17).  Moreover \(f\) factors uniquely as \(\omega q\),
because it vanishes on \(a(L)\); the equality
\(a\pi+\omega q=\chi I_E\) is precisely the complementary
section relation already proved.
For a full row map \(F\), preservation of the retraction is
equivalent to \(Ff=f'F\), by subtracting each side from \(\chi F\)
and using the target kernel inclusion \(a'\), which is injective.
The same maps commute with restriction and with scalar extension of split rows.
The two unresolved \(L/L'\) labels on scan~174 are preserved
on p.~\pageref{etp:sf-complementary-map}.
\subsection{Source readings and comparisons}
\subsubsection*{Grothendieck: the product discriminant and the étale-local comparison}
\label{etp:sf-etale-product}
Cote 84 scan~104, folio 103, supplies the monic product
polynomial and its tensor generator.  It also keeps the
abstract algebra separate from the unresolved injectivity or
surjectivity of its tensor-image map by naming that map explicitly.
scan~172, folio 171, writes the discriminant product beside
the same coefficients \citep{GrothCote84}.
The small superscript on the first discriminant symbol is uncertain; its two bracketed polynomial
factors are legible.  We use the proved product of those two polynomials.  No literal étale theorem is attributed to the
text on 104.

The underlying integral product and
discriminant formula are already proved in
Proposition~\ref{qap:prop-integral-product}, with their comparison
to Voight's construction and the earlier primary coefficient
correction retained there
\citep{VoightQuadratic2016C3}.
The human finite-locally-free discriminant criterion is
\citet[Tag 0BJF, Lemma 49.3.1]{Stacks}.
Proposition~\ref{etp:prop-etale-product} gives its exact application,
the derivative and unit maps, and the complete splitting and
conjugation descent maps for one étale input.
The split quadratic input and dual-number second input have
their explicit inverse algebra maps; the second input and their
product remain nonetale by the displayed discriminant.

Tag 00UC omits its proof; only its standard-étale presentation clause is used here.

\subsubsection*{Grothendieck: the field exception and the ring-level kernel}
\label{etp:sf-tensor-kernel}
Cote 84 scan~172, folio 171, gives the exception in
characteristic two with both \(b_i=0\), without an explicit
base quantifier in that marginal sentence.
scan~192, folio 191, writes the complete expansion
\[
 u_1*u_2
   =2u_1u_2+b_2u_1+b_1u_2+b_1b_2
 \]
and marks the same collapse beside the proposed basis
\citep{GrothCote84}.
The constant term is present in the primary image and is retained.
The source's underlining, overwritten basis prose and later coefficient subscripts are left as written.

On scan~172 the record allows \(\delta_1\) or
\(\delta_1^2\) above the first brace. The two expressions
below the braces are \(b_i^2-4c_i\), one for each factor
\citep[K84-11, 172.04]{IVK84135}
\citep[D17-6168]{IVD80134}.
Expanding \(b^2-4c\) with the displayed value of \(c\)
gives the first power of each discriminant.

The exact generator comparison is \(w=U+b_1b_2\), with inverse
\(U=w-b_1b_2\), already proved in
Proposition~\ref{qap:prop-integral-product}.
The tensor image of \(w\) is the displayed product \(u_1*u_2\).
For \(r\in\operatorname{Ann}(2,b_1,b_2)\),
\(rb_1b_2=0\), hence \(rU=rw\).
This identifies the annihilator-kernel statement in both generator
conventions without deleting the scalar term.

Proposition~\ref{qap:prop-invariant-algebra} and
Theorem~\ref{bp:thm-tensor-norm} already prove the full ring-level
kernel and universal-injection criterion.  The exact application
on p.~\pageref{etp:case-tensor-kernel} displays the same coefficient
inverse on the entire tensor module and its converse unit
expression.  Over a field it specializes to the source exception.
Over \(\mathbf Z/4\), \(b_1=b_2=0\) kills \(2U\), although
\(2\ne0\); this is the precise obstruction to reading the field
sentence as an unrestricted ring assertion.
The monic algebra remains free on \(1,U\); the statement concerns
its tensor map with the computed kernel.

Compare Theorem~46.1 of the compilation and the invariant corollary that follows it \citep[\S46, pp.~223--224]{Hua2026}.
This is an exact application of the proofs and coefficient maps printed above.
\subsubsection*{Grothendieck: the complementary map and two unresolved endpoint labels}
\label{etp:sf-complementary-map}
On cote~84, scan~174, folio 173, the boxed formula is
\(\pi=\chi\operatorname{id}-f\).
The surrounding conditions require \(f\) to vanish on the
kernel and induce \(\chi\) on the quotient.
For the displayed section \(L'\xrightarrow{\varpi}E\),
the text of record places \(\lambda\) in \(L\). The equation
\(\varphi\varpi(\lambda)=\chi\lambda\) needs \(\lambda\in L'\).
The final vanishing condition names \(L'\), while the earlier
numbered condition names \(L\). It is \(L\) that \(f\) must kill
to factor through \(\varphi:E\to L'\)
\citep[scan~174]{GrothCote84}
\citep[L174.1--3]{IVP84late135}
\citep[CL-SA02-219 and D17-6168]{IVD80134}.
These are the domains used in the proof. The written labels
remain distinct.

Here the retraction is \(\pi:E\to L\), and its
endomorphism is \(a\pi:E\to E\).  The exact formula is therefore
\(a\pi=\chi I-f\).
The inverse substitutions \(S=I-f\) and \(f=I-S\) connect this
to Proposition~\ref{ecd:prop-shifted-operator}.
The factorization through the kernel, both inverse composites and
the corresponding quotient section are printed on
p.~\pageref{etp:case-complementary-map}.
This gives the exact relation to the result proved earlier.

The source formula is Grothendieck's.
\section{The unfinished multiplier and the four pairing boundaries}
\label{psi:sec-pairing-interfaces}

The calculations on cote~84 scans~176, 178, 180 and~190
use the two pushout modules of
Theorem~\ref{bp:thm-paired-pushouts}. We retain those modules
and their already proved inverse duality maps. The purpose here
is to identify every displayed pairing and to settle the
unfinished multiplier on page~176
\citep[scans~176, 178, 180 and~190]{GrothCote84}.

Let \(R\) be commutative and write, in chosen quadratic bases,
\[
 A_i=R[u_i]/(u_i^2-t_i u_i+n_i),\qquad
 B=A_1\otimes_R A_2.
\]
Put \(C=A_1\otimes1+1\otimes A_2\), and let
\(\tau:C\to R\) be the sum of the two trace maps on this
amalgamated boundary. The first pushout is
\[
 P=(B\oplus R)/\{(c,-\tau(c)):c\in C\},\qquad
 q(b)=[b,0],\qquad e=[0,1].
\]
Theorem~\ref{bp:thm-tensor-norm} gives the basis
\(e,w\), where \(w=q(u_1\otimes u_2)\).
Define the normalized element
\[
 U=w-t_1t_2e.                                                   \tag{1}
\]
The coordinate changes
\[
 (a,d)\longmapsto ae+dU=(a-dt_1t_2)e+dw,
 \qquad
 ce+dw\longmapsto(c+dt_1t_2,d)
\]
are inverse. Thus \(e,U\) is another basis of the same
module. These are precisely the generator maps in
Proposition~\ref{qap:prop-integral-product}, with
\(b_i=-t_i\) and \(c_i=n_i\). Its module isomorphism sends
\(1\) to \(e\) and its polynomial generator to \(U\);
the inverse sends \(ae+dw\) to \(a+d(U+t_1t_2)\).

On scan~176 the source's product \(u_1*u_2\)
is \(q(u_1\otimes u_2)=w\), and its scalar unit is \(e\).
Since \(\operatorname{Tr}_i(u_i)=t_i\), the exact relation is
\[
 u_1*u_2-\operatorname{Tr}_1(u_1)
                 \operatorname{Tr}_2(u_2)e=U.                  \tag{2}
\]
This gives an identity between the actual specified elements.
The final manuscript line stops after a multiplier \(2\).
The next proposition determines whether an element can fill
that place while retaining its displayed left side.

\begin{proposition}[Halving the normalized generator]
\label{psi:prop-halving}
The equation \(2v=U\) in \(P\) has a solution exactly when
\(2\) is a unit of \(R\). In that event the unique solution
is \(v=2^{-1}U\).
Over the coefficient ring \(R_0=\mathbb Z[t_1,t_2,n_1,n_2]\),
these solutions on quadratic presentations are represented by
\(R_0[1/2]\). Equivalently, for each such presentation over
\(R\), they correspond naturally to ring maps
\(\mathbb Z[1/2]\to R\). The maps in the correspondence and
their inverses are given in the proof.

For \(R=\mathbb F_2\) and
\(A_i=\mathbb F_2[u_i]/u_i^2\), the element \(U=w\)
is nonzero, but every \(2v\) is zero. In the product-algebra
description the same example is \(\mathbb F_2[U]/U^2\),
under the inverse generator maps just specified.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{psi:proof-halving}
Write \(v=ae+dU\) in the basis \(e,U\).
The equation \(2v=U\) is exactly
\[
 2a=0,\qquad 2d=1.                                            \tag{3}
\]
The second equation says that \(d\) is an inverse of \(2\)
in the commutative ring \(R\). Multiplying the first equation
by \(d\) gives \(a=0\). Conversely an inverse \(d\) of \(2\)
gives the solution \(dU\). Inverses of a fixed unit are unique,
so this proves the full existence and uniqueness assertion.
In the original basis it is equivalently
\(v=ae+dw\), with \(2a=-t_1t_2\) and \(2d=1\);
the coordinate change in~(1) carries these equations to~(3).

From a solution, extract its \(U\)-coefficient \(d\) and
define
\[
 \mathbb Z[1/2]\longrightarrow R,
       \qquad \frac{m}{2^r}\longmapsto m d^r.                 \tag{4}
\]
The equality \(2d=1\) makes this independent of the chosen
fraction and preserves addition, multiplication and the unit.
Conversely a unital ring map \(h:\mathbb Z[1/2]\to R\)
gives \(v=h(1/2)U\). The two constructions are inverse:
one recovers the coefficient \(d\), while a ring map from
\(\mathbb Z[1/2]\) is determined by the image of \(1/2\).
For the coefficient-ring formulation, the corresponding map
\(R_0[1/2]\to R\) sends \(f/2^r\) to
\(f(t_1,t_2,n_1,n_2)d^r\), with the specified coefficient
images. It is the unique extension of the given map
\(R_0\to R\). For any \(R\to R'\), the coefficient and the displayed
generator maps extend to their images in \(R'\), and~(4)
is composed with that ring map. This proves naturality.

In the stated characteristic-two example, the basis result
identifies \(P\) with \(\mathbb F_2e\oplus\mathbb F_2w\).
Thus \(w\ne0\), while doubling is zero on both summands.
Proposition~\ref{qap:prop-integral-product}, evaluated at
\(t_i=n_i=0\), gives the polynomial relation \(U^2=0\).
Its maps \(1\mapsto e\), \(U\mapsto w\), and
\(ae+dw\mapsto a+dU\) are inverse and verify the claimed
identification of this example.
\end{proof}

\sourcecredit{The blank after the multiplier on scan~176
has no specified right side
\citep[SA02-250--252 and CL-SA02-221]{IVD80134}. In the
symmetrizer expansion the marked term \(b_1u_2=-t_1u_2\)
comes from the scalar part of the first conjugate times
\(-u_2\) in the second. The normalized generator and its inverse coordinate maps were
already established in the tensor-pushout and product-algebra
proofs cited above.}

\subsection{The four complete relation tests}
\label{psi:case-four-relations}

We now use the intrinsic data of
Theorem~\ref{bp:thm-paired-pushouts}; the quadratic algebras
may be finite locally free without chosen global bases.
Let \(E_i=A_i^\vee\), let \(\psi_i(x)=x(1_i)\), and put
\[
 L_i=\ker\psi_i,\qquad F=E_1\otimes E_2,\qquad
 L=L_1\otimes L_2,\qquad \psi=\psi_1\otimes\psi_2.
\]
Write \(T_i\in E_i\) for the trace functional and set
\[
 \begin{split}
 \sigma_i^A(a)&=\operatorname{Tr}_i(a)1_i-a,\\
 \sigma_i^E(x)&=\psi_i(x)T_i-x,\\
 \pi_i(x)&=2x-\psi_i(x)T_i.
 \end{split}
\]
The tensor conjugations are
\(\sigma_A=\sigma_1^A\otimes\sigma_2^A\) and
\(\sigma_E=\sigma_1^E\otimes\sigma_2^E\), with
\(N_A=I+\sigma_A\), \(N_E=I+\sigma_E\).
The second boundary and pushout are
\[
 \begin{split}
 D&=(E_1\otimes L_2)+(L_1\otimes E_2)\subset F,\\
 Q&=(F\oplus L)/\{(d,-\pi(d)):d\in D\},
 \end{split}
\]
where \(\pi\) has restrictions \(\pi_1\otimes I\) and
\(I\otimes\pi_2\). Also let
\(\beta:B\to(A_1/R)\otimes(A_2/R)=L^\vee\) be the quotient
map with its tensor-evaluation identification.

These are the two quotient presentations on physical
page~180. More precisely, the source's boundary
\(A_1\otimes_0A_2\) maps to \(C\) by
\([a,b]\mapsto a\otimes1+1\otimes b\); its inverse is the
boundary inverse in Theorem~\ref{bp:thm-tensor-norm}.
The source's boundary \(E_1\otimes_0E_2\) maps to \(D\)
by addition of its two summands; its inverse is the
amalgamated-boundary inverse of
Theorem~\ref{bp:thm-paired-pushouts}.
Consequently the maps from its displayed products to \(P,Q\)
are
\[
 [b,r]_{\mathrm{source}}\longmapsto[b,r],\qquad
 [x,l]_{\mathrm{source}}\longmapsto[x,l].                       \tag{5}
\]
The reverse maps use the same representatives. The boundary
identifications carry precisely the defining relation
submodules to one another, so both composites fix all classes.
This is the exact relation between the source's products and
the previously proved ones.

The four blocks of the pairing on the direct sums are
\[
 \widetilde K((b,r),(x,l))
   =\langle N_A b,x\rangle+\langle\beta(b),l\rangle+r\psi(x).
                                                                    \tag{6}
\]
Here brackets between \(B\) and \(F\) mean ordinary tensor
evaluation. The four complete relation tests, with all
variables on their specified modules, are
\begin{align*}
 \widetilde K((c,-\tau(c)),(x,0))
    &=\langle N_Ac,x\rangle-\tau(c)\psi(x)=0,\\
 \widetilde K((c,-\tau(c)),(0,l))
    &=\langle\beta(c),l\rangle=0,\\
 \widetilde K((b,0),(d,-\pi(d)))
    &=\langle N_Ab,d\rangle-\langle\beta(b),\pi(d)\rangle=0,\\
 \widetilde K((0,r),(d,-\pi(d)))
    &=r\psi(d)=0.
 \end{align*}
They follow, respectively, from the exact identities
\[
 N_Ac=\tau(c)1_B,\qquad \beta(c)=0,\qquad
 N_Ed=\pi(d)\text{ in }F,\qquad \psi(d)=0.                    \tag{7}
\]
In the third test, transposition gives
\(\langle N_Ab,d\rangle=\langle b,N_Ed\rangle\), and
evaluation on \(L\subset F\) is the same as evaluation of
\(\beta(b)\) on \(L\). These identities and all four tests
are the already established descent proof in
Theorem~\ref{bp:thm-paired-pushouts}. Splitting each arbitrary
pair \((x,l)\) or \((b,r)\) into its two summands proves
that these four tests kill both full relation families.
Conversely descent makes each test zero by evaluation on
the indicated summand. Thus these are necessary and sufficient
tests for this direct-sum formula to descend.

The resulting \(K:P\times Q\to R\) is therefore exactly the
previous perfect pairing, under~(5). Its two inverse duality
maps are \eqref{bp:eq-pairing-inverse-a} and
\eqref{bp:eq-pairing-inverse-e}; no additional pairing is
being chosen. The identity maps on the presentations in~(5)
also identify all their arbitrary base changes.

\paragraph{The sign and its exact defect.}\leavevmode\phantomsection
\label{psi:proof-four-relations}
The enlarged original image of scan~178 shows
\(f+f^{\leftrightarrow}\) in its second numbered condition.
The mathematical role of the sign can be checked without
changing any other block of~(6). Replacing \(N_A\) by
\(I-\sigma_A\) changes the first relation test to
\[
 \langle(I-\sigma_A)c,x\rangle-\tau(c)\psi(x)
       =-2\langle\sigma_Ac,x\rangle.                          \tag{8}
\]
Indeed subtract the first zero identity in~(7), paired with
\(x\), and use \((I-\sigma_A)-(I+\sigma_A)=-2\sigma_A\).
This proves the full defect formula.
For \(R=\mathbb Z\), take \(A_i=\mathbb Z[u_i]/u_i^2\)
and the functional \(x_i(a+bu_i)=a\).
For \(c=1_B\) and \(x=x_1\otimes x_2\), one has
\(\sigma_Ac=c\) and \(\langle c,x\rangle=1\).
The defect is \(-2\ne0\). Thus that altered tensor block
does not kill the stated first relation in this exact example.
The plus formula with \(f^{\leftrightarrow}\) interpreted here
as the conjugate kills all four tests by~(7).

The superscript raises a second question
\citep[SA02-253--255 and CL-SA02-222]{IVD80134}.
On scans~172 and~180 it denotes the entire sum \(N_A f\).
Using that convention inside the addition on scan~178 would
give \(f+N_A f\). The difference from the required boundary
value would then be \(f\). The earlier alternative
\(f-N_A f\) would give \(-\sigma_A f\). For example take
\(A_i=\mathbf Q[u_i]/(u_i^2+1)\) and \(f=u_1\otimes1\).
Then \(N_A f=0\) and both alternatives give the nonzero \(f\)
\citep[second reading, \S4]{IVPairing166}.
Thus both the operation and the meaning of its argument matter.
The third numbered formula uses \(x\in D\), the domain of
\(\pi\). For \(x=p_1p_2\) the quotient coordinate is one,
so this formula cannot be applied to every tensor.

\subsection{Adjoint operators and the ordinary evaluation}
\label{psi:case-adjoint-blocks}

Scans~180 and~190 state the transposition relation
for the conjugations and their tensor sums. The exact identity
on one factor is
\[
 \langle\sigma_i^A(a),x\rangle
   =\operatorname{Tr}_i(a)\psi_i(x)-x(a)
   =\langle a,\sigma_i^E(x)\rangle.                           \tag{9}
\]
Evaluation on pure tensors then gives
\[
 \langle\sigma_A b,x\rangle=\langle b,\sigma_E x\rangle,
 \qquad
 \langle N_A b,x\rangle=\langle b,N_E x\rangle.                \tag{10}
\]
Finite local dual bases identify \(F\) with \(B^\vee\):
\(x_1\otimes x_2\) acts by
\(a_1\otimes a_2\mapsto x_1(a_1)x_2(a_2)\).
For local bases \(a_{i,r}\) and their duals \(x_{i,r}\),
the inverse sends a functional \(h\) to
\(\sum_{r,s}h(a_{1,r}\otimes a_{2,s})x_{1,r}\otimes x_{2,s}\).
Evaluation on the basis tensors proves both inverse identities.
These maps agree on overlaps because they are inverse to
the intrinsic evaluation map. Hence~(10) means precisely
\(\sigma_E=\sigma_A^\vee\) and \(N_E=N_A^\vee\), globally
and after arbitrary base change.

At the product level, let
\[
 \begin{split}
 \iota:P\longrightarrow B,&\quad [b,r]\longmapsto N_Ab+r1_B,\\
 \iota_E:Q\longrightarrow F,&\quad [x,l]\longmapsto N_Ex+l,\\
 q_E:F\longrightarrow Q,&\quad x\longmapsto[x,0].
 \end{split}
\]
These are the maps of Theorem~\ref{bp:thm-paired-pushouts}.
Under its proved perfect pairings, their transpose equations
are the actual identities
\[
 \begin{split}
 \langle\iota(p),x\rangle&=K(p,q_E(x)),\\
 \langle b,\iota_E(y)\rangle&=K(q(b),y).
 \end{split}                                                   \tag{11}
\]
Substitution of~(6) proves each equation, with its scalar
and line terms. Thus the product maps in the paired diagram
on page~190 agree with these transposes through~(5).
The complete inverse duality maps remain the two inverse
formulas already cited.

\paragraph{The exact change in the tensor block.}\leavevmode\phantomsection
\label{psi:proof-adjoint-blocks}
The pairing induced on tensor generators is
\[
 K(q(b),q_E(x))=\langle N_Ab,x\rangle
                       =\langle b,N_Ex\rangle.                \tag{12}
\]
Its relation to ordinary evaluation is measured by
\[
 K(q(b),q_E(x))-\langle b,x\rangle
                      =\langle\sigma_Ab,x\rangle.            \tag{13}
\]
This follows by expanding \(N_A=I+\sigma_A\), so it holds
for every input. For the dual-number algebras and functionals
used above, over any nonzero commutative \(R\), set
\(b=1_B\) and \(x=x_1\otimes x_2\).
Ordinary evaluation is \(1_R\), whereas the product tensor
block is \(2_R\); the difference is \(1_R\ne0\).
This also covers characteristic two, where those two values
are \(1_R\) and \(0_R\).
Equations~(10)--(13), together with the other three blocks
in~(6), give the exact interpretation of the repeated brackets
on scan~180. All maps and inverses here are those of
the established pushout pairing; the elementary defect
calculation identifies exactly what would change on keeping
ordinary evaluation in its tensor block.

\paragraph{Where a factor of two enters.}
\label{psi:par-restricted}
For the diagram on scan~172 one could instead send both
arguments into the tensor modules and then evaluate. By~(11)
and \(q\iota=2\operatorname{id}\)
(Proposition~\ref{qap:prop-relative-trace}), this gives
\[
 \langle\iota(p),\iota_E(y)\rangle
       =K(q\iota(p),y)=2K(p,y).
\]
In characteristic two it vanishes even though \(K\) is perfect.
This is the distinction behind the unfinished half-trace on
scan~182 \citep[SA02-262]{IVD80134}
\citep[second reading, \S4]{IVPairing166}. The restriction
calculation makes no assignment to the unfinished right side.

\sourcecredit{Grothendieck writes the two pushout presentations,
the tensor transposition and the three remaining blocks on
scan~180, and the adjoint diagram on page~190
\citep{GrothCote84}. See also \citet[CL-SA02-224--225]{IVD80134}.
The complete descent, perfection and inverse transpose maps
are reused from Theorem~\ref{bp:thm-paired-pushouts}.}
\subsection{Source readings and comparisons}
\subsubsection*{The blank after the trace multiplier}
\label{psi:sf-unfinished-multiplier}
Cote~84 scan~176, folio~175, calculates the two
coordinates of \(u_1*u_2\). The earlier factor \(2\)
beside the normalized generator is struck through, while
the final trace reformulation stops after a multiplier
\(2\), with no expression supplied after it
\citep{GrothCote84}.
We retain the end of that display as unfinished.

The exact coordinate maps of
Proposition~\ref{qap:prop-integral-product} identify its
normalized generator with \(U=w-t_1t_2e\), where
\(w=q(u_1\otimes u_2)\).
Proposition~\ref{psi:prop-halving} then answers the separate,
fully specified equation \(2v=U\): its solution exists exactly
when \(2\) is a unit. The inverse coordinate recovery, the
localized coefficient-ring maps and the nonzero
characteristic-two generator are all proved there.
Thus a right-hand side of the displayed doubled form cannot
be supplied over every base ring. This conclusion specifies
the algebraic obstruction without assigning an unwritten
formula to the manuscript.

The normalized generator and product presentation reuse the
earlier complete proofs cited in that proposition. The halving criterion, its functor and the comparison with the original are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\subsubsection*{The plus sign and the four relation tests}
\label{psi:sf-four-compatibilities}
Scan~178, folio~177, announces four compatibilities
but has only three numbered clauses. Its second numbered
clause contains a plus sign between the two displayed terms.
The superscript decorations and corrections elsewhere on the
leaf are not needed to identify the binary sign. We write
\(\sigma_A\) for conjugation and \(N_A=I+\sigma_A\)
throughout the mathematical comparison.

Scan~180, folio~179, gives both quotient presentations
and the tensor, scalar and line blocks of the pairing.
The pairing~\eqref{bp:eq-full-pairing} and the generator maps on
p.~\pageref{psi:case-four-relations} identify these actual
quotients with the complete construction of
Theorem~\ref{bp:thm-paired-pushouts}.
The four tests printed there separately evaluate the first
relation family against each of the two second-variable
summands and the second relation family against each of the
two first-variable summands. They are the full mathematical
descent tests; their enumeration does not claim that a fourth
numbered clause was written on page~178
\citep[K84-12, P1]{IVK84135}.

The exact defect from replacing \(I+\sigma_A\) by
\(I-\sigma_A\), while retaining the other blocks, is
\(-2\langle\sigma_Ac,x\rangle\). The integral dual-number
example makes it \(-2\). These calculations relate the two
possible formulas by their explicit difference and identify
which one kills the displayed quotient relation.
The finding on the original and the explicit defect are by GPT-6 Astra (OpenAI),
ChatGPT Pro mode.

\subsubsection*{The adjoint tensor block and the repeated brackets}
\label{psi:sf-adjoint-evaluation}
Scan~180 states that the conjugations on
\(A_1\otimes A_2\) and \(E_1\otimes E_2\) are transposes.
Its subsequent bracket display uses the new product pairing
alongside the original tensor evaluation. Scan~190,
folio~189, repeats the transposition identity in the diagram
of the product and its return map
\citep{GrothCote84}.

The precise comparison on p.~\pageref{psi:case-adjoint-blocks}
uses the finite dual-basis evaluation isomorphism and its
inverse. It identifies \(N_E=N_A^\vee\), then identifies
\(\iota=q_E^\vee\) and \(\iota_E=q^\vee\) under the
already proved perfect pairing. All three scalar or line
blocks are retained in these equations.
On tensor generators the new pairing is
\(K(q(b),q_E(x))=\langle N_Ab,x\rangle\).
Its exact difference from ordinary evaluation is
\(\langle\sigma_Ab,x\rangle\); the unit example has
difference \(1_R\) over every nonzero base ring.
These are the actual maps and values interpreting the
manuscript's bracket reuse.

The full pushout pairing, both inverse duality maps and their
base-change compatibility reuse
Theorem~\ref{bp:thm-paired-pushouts}. The generator identification and the explicit evaluation defect are by GPT-6 Astra (OpenAI),
ChatGPT Pro mode. The trace and norm calculation elsewhere
on page~190 is treated separately below.

\chapter{Binary forms, value lines, and norm torsors}
\label{ch:binary-forms}
\section{The paired pushout coordinates determine the trace and norm}
\label{ppc:sec-coordinates}

We apply the two pushout theorems already proved in
Theorems~\ref{bp:thm-tensor-norm} and
\ref{bp:thm-paired-pushouts} to the later computations on
cote~84 scans~182--190.
The identifications below specify every factor and every
change of basis. The complete pairing and both inverse
duality maps remain the already proved ones
\citep{GrothCote84}.

\subsection{The identity pairing matrix and its inverse basis change}
\label{ppc:case-perfect-pairing}

We retain the exact notation
\[
 A_i=R[u_i]/(u_i^2-t_i u_i+n_i),\qquad
 E_i=A_i^\vee,\qquad L_i=(A_i/R1_i)^\vee.
\]
Write \(p_i,v_i\) for the basis of \(E_i\) dual to \(1,u_i\).
In the pushout modules of Theorem~\ref{bp:thm-paired-pushouts},
put
\[
 \begin{gathered}
 e=[0,1]\in P,\qquad w=q(u_1\otimes u_2)\in P,\\
 z=q_E(p_1\otimes p_2)\in Q,\qquad
 \ell=j_L(v_1\otimes v_2)\in Q.
 \end{gathered}
\]
That theorem gives the perfect pairing matrix, with rows
\((e,w)\) and columns \((z,\ell)\),
\[
 \begin{pmatrix}1&0\\t_1t_2&1\end{pmatrix}.                     \tag{1}
\]
The two inverse basis transformations
\[
 \widehat w=w-t_1t_2e,\qquad w=\widehat w+t_1t_2e               \tag{2}
\]
fix \(e\). Substituting~(2) into~(1) gives
\[
 \begin{array}{c|cc}
       &z&\ell\\ \hline
 e&1&0\\
 \widehat w&0&1
 \end{array}.                                                  \tag{3}
\]
Both changes have determinant one, with their displayed
inverse over \(R\).
For \(f\in Q^\vee\) and \(g\in P^\vee\), the inverse
duality maps in these coordinates are therefore
\[
 f\longmapsto f(z)e+f(\ell)\widehat w,\qquad
 g\longmapsto g(e)z+g(\widehat w)\ell.                          \tag{4}
\]
Evaluation on the two bases verifies both composites.
After replacing \(\widehat w\) by its expression in~(2),
these become exactly the inverse formulas of
Theorem~\ref{bp:thm-paired-pushouts}.
Thus the identity matrix and the triangular matrix~(1)
are related by the actual maps~(2), with no scalar inverted.

The pairing itself is
\[
\begin{split}
 \langle[b,r],[x,l]\rangle
    =\langle\mathcal N b,x\rangle
       +\langle\beta(b),l\rangle+r\psi(x),
\end{split}                                                     \tag{5}
\]
where \(B=A_1\otimes A_2\), \(F=E_1\otimes E_2\),
\(\mathcal N=I+\sigma_1\otimes\sigma_2\),
\(\beta:B\to(A_1/R1)\otimes(A_2/R1)\), and
\(\psi=\psi_1\otimes\psi_2\).
The constructions on the later manuscript pages use the same
modules \(B,F\), boundaries \(C,D\), and relation submodules:
the identification on each of them is the identity.
Its induced maps on \(P\) and \(Q\) send a class to that
same class; they are their own inverse identifications.
Consequently the two relation-annihilation checks in the
proof of Theorem~\ref{bp:thm-paired-pushouts} apply to
precisely the two quotient presentations here.
Formula~(5) and the maps~(2)--(4) give the full integral
pairing sought on pages~182,184,188.
The cancelled half-trace and unfinished equalities are recorded
on p.~\pageref{ppc:sf-perfect-pairing}. Perfection follows
already from the endpoint pairings once descent is proved.
With adapted local bases their two evaluation maps fix the
diagonal entries at one, and the scalar--line block is zero.
The remaining entry can be arbitrary without affecting the
determinant \citep[SA02-260--264]{IVD80134}.

\subsection{The complete return table and the change of lifts}
\label{ppc:case-return-table}

In the basis \(1,u_1,u_2,u_1u_2\) of \(B\), direct
application of \(\sigma_i(u_i)=t_i-u_i\) gives
\[
\begin{array}{c|l}
 b&\mathcal N(b)\\ \hline
 1&2\\
 u_1&t_1\\
 u_2&t_2\\
 u_1u_2&2u_1u_2-t_2u_1-t_1u_2+t_1t_2 .
\end{array}                                                     \tag{6}
\]
For example the last row is the expansion of
\(u_1u_2+(t_1-u_1)(t_2-u_2)\).
The map \(\iota:P\to B\) and its factorization
\(\iota q=\mathcal N\) are exactly those of
Theorem~\ref{bp:thm-tensor-norm}; thus~(6) computes that
specified return map on every tensor basis vector.

The reduced table \((2,0,0,2u_1u_2)\) holds exactly when
\(t_1=t_2=0\). Sufficiency follows by substitution in~(6).
For necessity, its second and third rows assert
\(t_1\cdot1=t_2\cdot1=0\) in the free module \(B\);
the coefficient projection onto \(1\) gives
\(t_1=t_2=0\) in \(R\).
The single equation \(t_1t_2=0\) does not give that table.
Over \(\mathbb Z\), take
\[
 A_1=\mathbb Z[u_1]/(u_1^2-u_1),\qquad
 A_2=\mathbb Z[u_2]/(u_2^2).
\]
Here \(t_1=1,t_2=0\), so their product is zero,
whereas the second row in~(6) is the nonzero basis vector \(1\).

On the dual tensor module \(F\), let
\[
 T_i=2p_i+t_i v_i,\qquad
 \sigma_i^E(x)=\psi_i(x)T_i-x,\qquad
 \pi_i(x)=2x-\psi_i(x)T_i,
\]
where the value of \(\pi_i\) lies in the included \(L_i\).
The actual transpose return operator is
\(\mathcal N_E=I+\sigma_1^E\otimes\sigma_2^E\).
Its complete table is
\[
\begin{array}{c|l}
 x&\mathcal N_E(x)\\ \hline
 p_1p_2&2p_1p_2+t_1v_1p_2+t_2p_1v_2+t_1t_2v_1v_2\\
 v_1p_2&-t_2v_1v_2\\
 p_1v_2&-t_1v_1v_2\\
 v_1v_2&2v_1v_2 .
\end{array}                                                     \tag{7}
\]
Juxtaposition in~(7) means the tensor product of its two
displayed factors. To verify the first row, use
\(\sigma_i^E(p_i)=p_i+t_i v_i\); for the other rows,
use \(\sigma_i^E(v_i)=-v_i\).
These substitutions prove every component.
The return map on the dual pushout is
\[
 \iota_E:Q\to F,\qquad [x,l]\longmapsto\mathcal N_E x+l.        \tag{8}
\]
Its two boundary restrictions and transpose relation are
the already proved ones in
Theorem~\ref{bp:thm-paired-pushouts}.

For arbitrary \(x_i\in E_i\) and \(h_i\in L_i\), the full
change of lifts is
\[
\begin{split}
 &\mathcal N_E\bigl((x_1+h_1)\otimes(x_2+h_2)\bigr)
       -\mathcal N_E(x_1\otimes x_2)\\
 &\qquad=\pi_1(x_1)\otimes h_2
          +h_1\otimes\pi_2(x_2)+2h_1\otimes h_2 .
\end{split}                                                     \tag{9}
\]
Indeed bilinearity first gives the three mixed terms.
On \(x_1\otimes h_2\), the operator has value
\[
 x_1\otimes h_2
       -(\psi_1(x_1)T_1-x_1)\otimes h_2
       =\pi_1(x_1)\otimes h_2 .
\]
The other mixed term is computed by interchanging the
two explicitly named factors. On \(h_1\otimes h_2\),
both involutions act by their negatives, so the value is
\(2h_1\otimes h_2\). This proves~(9) integrally.
Writing \(b_i=\pi_i(x_i)\), the two mixed summands are
\(b_1\otimes h_2\) and \(h_1\otimes b_2\).
The symmetry isomorphism
\[
 L_2\otimes L_1\longrightarrow L_1\otimes L_2,\qquad
 h_2\otimes b_1\longmapsto b_1\otimes h_2
\]
has inverse interchanging the factors again.
It sends the repeated-factor expression in the compressed
manuscript line to a second copy of the first mixed term.
It does not supply the second term of~(9).
For an explicit test, take \(t_1=0,t_2=-1\),
\(x_i=p_i\), \(h_1=v_1,h_2=0\) over \(\mathbb Z\).
Then \(b_1=0,b_2=v_2\).
The right side of~(9) is the nonzero basis vector
\(v_1\otimes v_2\); the repeated-factor expression,
even after the displayed symmetry map, is zero.

\subsection{The paired dual of the quotient and its exact forgetting map}
\label{ppc:case-paired-dual}

The universal property in
Theorem~\ref{bp:thm-tensor-norm} gives inverse maps
\[
\begin{split}
 P^\vee&\longleftrightarrow
 \{(f,\lambda)\in B^\vee\oplus R:f|_C=\lambda\tau\},\\
 h&\longmapsto(hq,h(e)),\\
 (f,\lambda)&\longmapsto\bigl([b,r]\mapsto f(b)+\lambda r\bigr).
\end{split}                                                     \tag{10}
\]
The inverse formula kills the exact relation
\((c,-\tau c)\) because \(f(c)-\lambda\tau(c)=0\).
Taking its two restrictions recovers \(f,\lambda\);
conversely the two restrictions of \(h\) reconstruct it
on the generating images of \(B\) and \(R\).
This verifies both inverse composites on the full domain.

A linear form on \(B=A_1\otimes A_2\) is the same as
an \(R\)-bilinear form on \(A_1\times A_2\): the maps
are \(f\mapsto((a,b)\mapsto f(a\otimes b))\) and its
unique balanced linear extension.
They are inverse because elementary tensors generate \(B\).
Under these maps the restriction in~(10) is exactly
\[
 f(a_1\otimes1)=\lambda T_1(a_1),\qquad
 f(1\otimes a_2)=\lambda T_2(a_2).                              \tag{11}
\]
Both formulas agree on \(R(1\otimes1)\), where the trace
is multiplication by \(2\).
The compressed one-variable notation on scan~188
means precisely these two embeddings.

The map forgetting the scalar is
\[
 \rho:P^\vee\longrightarrow B^\vee,\qquad h\longmapsto hq .
\]
On a free chart the image of \(\tau\) is
\(I=(2,t_1,t_2)\), since \(1,u_1,u_2\) form a basis of \(C\).
Formula~(10) therefore gives its exact kernel:
\[
 \ker\rho
   =\{(0,\lambda):\lambda I=0\}
   \simeq\operatorname{Ann}_R(I).                              \tag{12}
\]
The map from the last module sends \(\lambda\) to
\([b,r]\mapsto\lambda r\), and its inverse evaluates at \(e\).
These formulas prove both the asserted kernel and its
identification without a scalar cancellation.
The induced map
\[
 P^\vee/\ker\rho\longrightarrow\operatorname{im}\rho
\]
sends a class to its underlying \(f\); its inverse takes
the class of any \((f,\lambda)\) satisfying~(11).
Two such scalars differ by the exact annihilator in~(12),
proving that this inverse is well defined.

For example, over \(R=\mathbb Z/4\mathbb Z\), take
\(A_i=R[u_i]/(u_i^2)\).
Then \(t_1=t_2=0\), \(I=(2)\), and \(\lambda=2\)
is a nonzero annihilator. The functional specified by
\[
 h(e)=2,\qquad h(w)=0
\]
is nonzero, while its composite with \(q\) is zero:
the four tensor basis values are \(4,0,0,0\).
This directly verifies the loss of the retained scalar
under the particular forgetting map.
The modules \(P\) and \(P^\vee\) themselves remain free of
rank two, as their explicit bases prove.
For general finite locally free inputs the sheaf version
uses the image ideal of \(\tau\); the local descriptions
agree because that image is intrinsic.

The question at the foot of scan~188 about a map \(Q\to P^\vee\)
and the accompanying scalar are crossed out. Here (5) gives
the scalar directly. The image of \(y=[x,l]\) evaluates at
\(e\) to \(\psi(x)\). Hence its pair in~(10) is
\[
 \bigl(b\mapsto\langle b,\iota_E(y)\rangle,\ \psi(x)\bigr).
\]
This follows from the transpose equation and \(\psi(D)=0\).
It also recovers the twists on p.~\pageref{tw:sub-torsors}
as the slice with retained scalar \(1\), by taking
\(H=A_1,\ H'=A_2\) there. The tensor module denoted \(P\)
there is \(B\) here
\citep[SA02-268--270 and CL-SA02-227]{IVD80134}.

\subsection{The coefficient swap and the trace--norm matrix}
\label{ppc:case-trace-norm}

Let
\[
 A=R[U]/(U^2+\beta U+c).
\]
For \(x=\lambda U+\mu\), multiplication by \(x\) in
the basis \(1,U\) has matrix
\[
 m_x=
 \begin{pmatrix}
 \mu&-\lambda c\\
 \lambda&\mu-\lambda\beta
 \end{pmatrix}.                                                \tag{13}
\]
Its first column is the coordinate vector of \(x\), and
its second follows by substituting \(U^2=-\beta U-c\).
The trace and determinant are consequently
\[
 \operatorname{Tr}(x)=2\mu-\lambda\beta,\qquad
 N(x)=\mu^2-\lambda\mu\beta+\lambda^2c.                         \tag{14}
\]
This reproduces exactly the retained trace and norm signs
on scan~190.
The full dual-coordinate correspondence is
\[
 \lambda U+\mu\longleftrightarrow
 \bigl(\langle\lambda U+\mu,\epsilon\rangle,
       \langle\lambda U+\mu,x_0\rangle\bigr)=(\lambda,\mu),
                                                               \tag{15}
\]
where \((x_0,\epsilon)\) is dual to \((1,U)\).
Its inverse sends \((\lambda,\mu)\) to \(\lambda U+\mu\).
Evaluation on that basis proves both directions and
uniqueness of the characterized generator \(U\).
For the product algebra of
Proposition~\ref{qap:prop-integral-product}, its coefficients are
\[
 \beta=t_1t_2,\qquad
 c=t_1^2n_2+t_2^2n_1-4n_1n_2.
\]
The two inverse module maps relating it to the paired pushout are
\[
 \vartheta:A\longrightarrow P,\quad
       r+sU\longmapsto re+s\widehat w,\qquad
 re+s\widehat w\longmapsto r+sU.
\]
Their composites fix the displayed bases.
The map on dual modules takes the basis dual to \(1,U\)
to \(z,\ell\), by~(3)--(4).
Thus~(15) is the already constructed perfect duality
through these actual inverse maps.

These module maps also specify the product algebra structure
on \(P\): put
\[
 x\cdot_P y=\vartheta\bigl(\vartheta^{-1}(x)
                              \vartheta^{-1}(y)\bigr).
\]
Then \(e\) is its unit and
\(\widehat w^2=-\beta\widehat w-ce\); the displayed inverse
maps are algebra isomorphisms for this multiplication.
They glue with the existing product algebra.
Indeed, for \(u_i'=a_i u_i+r_i\), the quotient relations give
\[
\begin{gathered}
 w'=a_1a_2w+K e,\qquad
 K=a_1r_2t_1+r_1a_2t_2+2r_1r_2,\\
 t_i'=a_it_i+2r_i,\qquad
 \widehat w'=a_1a_2\widehat w-K e .
\end{gathered}
\]
The established product-generator transformation, after
the substitution \(b_i=-t_i\), is
\(U'=a_1a_2U-K\).
It is therefore carried to exactly the last displayed
formula by \(\vartheta\), with inverse using the units
\(a_i^{-1}\). This proves the claimed gluing of both maps
and their transported multiplication.
In particular no injectivity of the tensor-image map
is used to infer this algebra identification.

Page~176 writes the same element as
\(\lambda_{176}1+\mu_{176}U\); page~190 writes it as
\(\lambda_{190}U+\mu_{190}1\).
The coordinate map relating them is
\[
 (\lambda_{176},\mu_{176})
       \longmapsto(\lambda_{190},\mu_{190})
       =(\mu_{176},\lambda_{176}).
\]
Its inverse is the same permutation, and substitution
in the two linear combinations gives exactly the same
element of \(A\).
Applying this permutation to~(14) gives the earlier
coefficient convention with its correct trace and norm.
No coefficient identification is inferred from the
letter names alone.

For the specific product asked for on scan~190,
\(w=q(u_1u_2)=\widehat w+t_1t_2e\). Pairing it with \(\ell\)
and \(z\) gives \(\lambda_{190}=1\) and
\(\mu_{190}=t_1t_2\), respectively. Its trace is therefore
\(\beta\) and its norm is \(c\), by~(14). The coefficient
calculation only uses the perfect abstract pairing
\citep[SA02-271--274 and CL-SA02-228]{IVD80134}.
The working transcription reads one entry of the array as
\(\langle1,u\rangle=0\). The middle glyph is uncertain. The second argument belongs
to \(E\), so the vanishing used in the calculation is
\(\langle1,\epsilon\rangle=0\).

The tensor line element in~(15) is
\(\epsilon=j_L(v_1\otimes v_2)\).
On a chosen pair of line frames, the isomorphism
\(L_1\to L_2\), \(v_1\mapsto v_2\), with inverse
\(v_2\mapsto v_1\), carries \(v_1\otimes v_1\) to
\(v_1\otimes v_2\) after tensoring the identity on the
first factor.
The displayed target tensor and its coordinate evaluations
are what occur in the perfect pairing.
This explicit frame map specifies the correction to the
repeated second factor at the foot of page~190; the
intrinsic construction remains \(j_L:L_1\otimes L_2\to Q\).
\subsection{Source readings and comparisons}
\subsubsection*{The integral pairing behind the later coordinate pages}
\label{ppc:sf-perfect-pairing}
The source is cote~84, physical pages~182, 184 and~188
\citep{GrothCote84}.
The half-trace on scan~182 is cancelled, and its
following equality remains unfinished. The equality near
the top of scan~188 is likewise unfinished.
Those incomplete lines do not furnish a completed source
formula to quote.
The complete formula printed on
p.~\pageref{ppc:case-perfect-pairing} is the already proved
integral pairing of Theorem~\ref{bp:thm-paired-pushouts}.
The identities on the two generating modules and their
relation submodules induce the displayed identity maps
between the two quotient presentations. Its two inverse
duality maps therefore retain their original proof.

The later triangular and identity matrices are related by
the exact inverse changes
\[
 \widehat w=w-t_1t_2e,\qquad w=\widehat w+t_1t_2e .
\]
The two formulas for a dual functional follow by evaluating
on the displayed bases. This verifies the completed
coordinate assertion without attributing the completed
proof to either unfinished manuscript line.
The scalar cross-block variable on scan~184 is read as in the pairing proof above.

\subsubsection*{Both zero traces and the second mixed tensor factor}
\label{ppc:sf-return-table}
The source is scan~186 \citep{GrothCote84}.
The subscripts of the last product in the opening table and
in the following isolated assignment are uncertain
\citep[K84-12, scan~186]{IVK84135}
\citep[D17-6177, SA02-265--267 and CL-SA02-226]{IVD80134}.
With the two given generators the product is \(u_1u_2\).
The complete return table is the one on
p.~\pageref{ppc:case-return-table}.
The reduced four-entry table is recovered exactly by
\(t_1=t_2=0\). Projection onto the unit coefficient proves
that these two equations are also necessary.
The example \(t_1=1,t_2=0\) over \(\mathbb Z\) has
\(t_1t_2=0\) and a nonzero second table entry.

The earlier typed lift expansion on the manuscript page
has the correctly indexed second term. The later
compressed tensor line repeats the first factor:
\[
 b_1\otimes h_2+h_2\otimes b_1+2h_1\otimes h_2 .
\]
Here the notation \(h_i\) corresponds to the manuscript's
lift increments. The symmetry
\(L_2\otimes L_1\to L_1\otimes L_2\) sends its second
summand to another \(b_1\otimes h_2\), with inverse
given by the reverse factor interchange.
The actual bilinear expansion gives
\[
 b_1\otimes h_2+h_1\otimes b_2+2h_1\otimes h_2 .
\]
The integral values
\[
 t_1=0,\quad t_2=-1,\quad x_i=p_i,\quad
 h_1=v_1,\quad h_2=0
\]
make the corrected expression \(v_1\otimes v_2\) and
the repeated-factor expression zero. This proves the
precise failure after applying the stated symmetry map.
The subsequent scalar line has both coefficients
\(b_1h_2+b_2h_1\); that retained line agrees with the
corrected tensor expression in the chosen bases.

\subsubsection*{The paired dual description and the forgetting kernel}
\label{ppc:sf-paired-dual}
Scan~188 gives the dual description with a linear
form and a retained scalar, subject to the two trace
restrictions \citep{GrothCote84}.
The compressed one-variable arguments are interpreted by
the actual embeddings
\[
 a_1\longmapsto a_1\otimes1,\qquad
 a_2\longmapsto1\otimes a_2 .
\]
Both restrictions agree on the shared scalar line,
where the two traces take the value \(2\lambda\).
The literal paired source assertion is credited to
Grothendieck.

The chapter proves the two inverse maps
\[
 h\longmapsto(hq,h(e)),\qquad
 (f,\lambda)\longmapsto([b,r]\mapsto f(b)+\lambda r)
\]
using the precise relation \((c,-\tau c)\).
It also computes the additional forgetting map:
its kernel is the annihilator of the image ideal of
\(\tau\), which on a free chart is
\(\operatorname{Ann}_R(2,t_1,t_2)\).
Evaluation at \(e\) is the inverse of the displayed kernel
inclusion. The example over \(\mathbb Z/4\mathbb Z\)
and the quotient-to-image maps are proved in the chapter.
These additional calculations are current work based on
the source's paired description; they are not credited
as new human-source assertions.

\subsubsection*{The trace--norm signs, coefficient order and tensor index}
\label{ppc:sf-trace-norm}
The source is scans~176 and~190, including the footer of page~190
\citep{GrothCote84}.
For \(A=R[U]/(U^2+\beta U+c)\) and
\(x=\lambda U+\mu\), the retained trace and norm signs
are those proved from the multiplication matrix:
\[
 \operatorname{Tr}(x)=2\mu-\lambda\beta,\qquad
 N(x)=\mu^2-\lambda\mu\beta+\lambda^2c .
\]
These source formulas are credited to Grothendieck.
The current chapter supplies the exact module maps to
the paired pushout, the transported algebra structure,
and its compatibility with the generator transitions
already proved for the product algebra.

Page~176 orders the two coefficients as
\(\lambda_{176}1+\mu_{176}U\), whereas page~190 orders
them as \(\lambda_{190}U+\mu_{190}1\).
The coordinate map
\[
 (\lambda_{176},\mu_{176})
       \longmapsto(\mu_{176},\lambda_{176})
       =(\lambda_{190},\mu_{190})
\]
is its own inverse, and substitution preserves the actual
element. The source's trace and norm are compared through
this map, rather than through an identification of the
letter names.

For the index question in \citet[D17-6172]{IVD80134},
the enlarged footer confirms the repeated factor
\(e_1\otimes e_1\). On the chosen line frames, the
map \(v_1\mapsto v_2\), with inverse \(v_2\mapsto v_1\),
carries \(v_1\otimes v_1\) to \(v_1\otimes v_2\)
after tensoring the identity on the first factor.
This is the explicit framed correction to the tensor
line element. The intrinsic source construction continues
to use \(L_1\otimes L_2\), as in the paired pushout theorem.
The middle pairing glyph and the last subscripted footer expression are less certain and are not used. The coordinate calculations are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\section{The final quadratic fragments and six binary choices}
\label{bwf:sec-final-fragments}

\subsection{The complete upper product and the unfinished lower expression}
\label{bwf:case-unfinished-product}

The last algebraic leaf of cote 84 contains a complete tensor
expansion near its top and an expression ending at a plus sign
lower down.  We retain both at their written scope
\citep{GrothCote84}.
Here is the exact relation of the complete expansion to the
quadratic product already constructed in
Proposition~\ref{qap:prop-integral-product}, whose proof is on
p.~\pageref{qap:proof-integral-product}.

In the established local coordinates, put
\[
 A_i=R[u_i]/(u_i^2+b_i u_i+c_i),\qquad
 \overline u_i=-b_i-u_i .
\]
Write \(e=1\) for the unit of their product \(A\), and use its
already proved basis \((e,U)\).  Its tensor map \(i:A\to
A_1\otimes_R A_2\) is
\[
 i(e)=1,\qquad
 i(U)=2u_1u_2+b_2u_1+b_1u_2 .
\]
Products on the right mean the indicated tensor factors.
The shifted generator
\[
 w=U+b_1b_2 e,\qquad U=w-b_1b_2 e
 \tag{1}
\]
therefore satisfies
\[
 \begin{split}
 i(w)
 &=u_1\otimes u_2+\overline u_1\otimes\overline u_2\\
 &=2u_1u_2+b_2u_1+b_1u_2+b_1b_2 .
 \end{split}
 \tag{2}
\]
These are exactly the complete terms in the upper source
expansion.  The two coordinate maps for this change of basis are
\[
 \begin{aligned}
 R^2_{(e,w)}&\longrightarrow R^2_{(e,U)},
       &(a,b)&\longmapsto(a+b\,b_1b_2,b),\\
 R^2_{(e,U)}&\longrightarrow R^2_{(e,w)},
       &(a,b)&\longmapsto(a-b\,b_1b_2,b).
 \end{aligned}
 \tag{3}
\]
Substituting either expression into the other returns \((a,b)\).
Thus (1)--(3) give the full comparison with the previously proved
product and its tensor map over every base ring; they do not
require \(i\) to be injective.  The exact kernel and the scalar
conditions for a split injection remain those of
Proposition~\ref{qap:prop-invariant-algebra} and the application
on p.~\pageref{etp:case-tensor-kernel}.

The constant term matters when comparing local bases.
Under \(u_i'=a_i u_i+r_i\), write \(\lambda=a_1a_2\) and
\(h=a_2b_2r_1+a_1b_1r_2-2r_1r_2\), as in
Proposition~\ref{qap:prop-integral-product}. Then
\(U'=\lambda U+he\), whereas
\[
  w'=U'+b_1'b_2'e
     =\lambda U+he+(\lambda b_1b_2-2h)e
     =\lambda w-he .
\]
Thus the opposite signs of the translation term record the
choice of generator. In particular one can compare the formulas
on scans~172 and~192 even if the tensor image loses a generator.
For example, over \(\mathbb Z/4\mathbb Z\) with all \(b_i,c_i\)
zero, \(2U\ne0\) in the free module of rank two and
\(i(2U)=4u_1u_2=0\). Over a field the only failure occurs when
\(2=b_1=b_2=0\), by the kernel formula above.
See \citep[scans~172, 192]{GrothCote84},
\citep[L172.4 and L192.1--2]{IVP84late135},
\citep[scans~172, 192]{IVK84135} and
\citep[CL-SA02-217]{IVD80134}.

The lower source expression reads
\[
                    u=2uu'+
 \tag{4}
\]
with no following term on that line.  Its second monic
equation also retains uncertain coefficient indices.
Neither (1) nor (2) assigns a meaning to the unspecified
right-hand term of (4), or selects an intended identification of
the lower letters \(u,u'\).  The expression is unfinished.  Its source details are on
p.~\pageref{bwf:sf-unfinished-product}.

\subsection{Six ordered positions with two symbols}

The footnote on scan~189 of cote 84, a reused typescript
leaf bearing printed page 497, counts the sequences of six
yin/yang signs and includes the two constant sequences
\citep{GrothCote84}.
For the finite statement we use two formal symbols and explicitly
number their positions.  This numbering is a convention for the
following bijections. The typescript and the algebraic
calculation on scan~192 are independent. In particular, counting
the words gives no count of algebra maps. For the two passages
and the order of the leaves see
pp.~\pageref{bwf:sf-unfinished-product}
and~\pageref{bwf:sf-typescript-order}.

\begin{lemma}[The exact six-symbol enumeration]
\label{bwf:lem-six-symbols}
Let \(S=\{\mathsf{yin},\mathsf{yang}\}\) be a two-element set,
let \(W=S^{\{1,\ldots,6\}}\), and put
\(\epsilon(\mathsf{yin})=0\),
\(\epsilon(\mathsf{yang})=1\).  The map
\[
 c:W\longrightarrow\{0,\ldots,63\},\qquad
 c(w)=\sum_{j=1}^{6}\epsilon(w_j)2^{j-1}
 \tag{5}
\]
is a bijection.  Its inverse has the coordinates
\[
 \epsilon(w_j(n))
   =\left\lfloor\frac{n}{2^{j-1}}\right\rfloor
       -2\left\lfloor\frac{n}{2^j}\right\rfloor .
 \tag{6}
\]
In particular \(W\) has exactly \(64\) elements; the constant
yin and yang words have values \(0\) and \(63\).
The maps
\[
 \begin{split}
 W&\longleftrightarrow\mathcal P(\{1,\ldots,6\}),\\
 w&\longmapsto\{j:w_j=\mathsf{yang}\},\\
 J&\longmapsto
   \bigl(\mathsf{yang}\text{ at }j\in J,\
         \mathsf{yin}\text{ at }j\notin J\bigr)
 \end{split}
 \tag{7}
\]
are inverse.  Exchanging the two symbols, complementing the
subset, and the map \(n\mapsto63-n\) correspond under (5)--(7);
each of the three operations is an involution.
\end{lemma}

\begin{proof}\leavevmode\phantomsection
\label{bwf:proof-six-symbols}
The sum in (5) lies between \(0\) and
\(1+2+4+8+16+32=63\).
For any nonnegative integer \(n\) and \(1\leq j\leq6\), division
by \(2^j\) gives \(n=2^j q+r\), \(0\leq r<2^j\).
Consequently the expression in (6) is
\(\lfloor r/2^{j-1}\rfloor\), which is either \(0\) or \(1\).
This proves that (6) specifies one of the two symbols at every
position.

Put \(d_j(n)\) equal to the right-hand side of (6).
The weighted sum telescopes:
\[
 \begin{split}
 \sum_{j=1}^{6}2^{j-1}d_j(n)
 &=\sum_{j=1}^{6}
   \left(
     2^{j-1}\left\lfloor\frac{n}{2^{j-1}}\right\rfloor
      -2^j\left\lfloor\frac{n}{2^j}\right\rfloor
   \right)\\
 &=n-64\left\lfloor\frac n{64}\right\rfloor=n
       \qquad(0\leq n\leq63).
 \end{split}
 \tag{8}
\]
This proves \(c(w(n))=n\).
Conversely fix a word \(w\), set \(a_j=\epsilon(w_j)\), and
fix a position \(j\).  Its encoded integer has the form
\[
 c(w)=L+2^{j-1}a_j+2^j H,\qquad
 L=\sum_{i<j}a_i2^{i-1},\qquad 0\leq L<2^{j-1},
 \tag{9}
\]
where \(H\) is an integer.  Thus
\(\lfloor c(w)/2^{j-1}\rfloor=a_j+2H\) and
\(\lfloor c(w)/2^j\rfloor=H\).
Formula (6) returns \(a_j\) for every \(j\), so
\(w(c(w))=w\).  Both inverse identities are proved.
The target has the \(64\) consecutive integers from \(0\)
through \(63\), and the all-zero and all-one coordinates give
the stated constant words.

For (7), the set recovered from its membership word is exactly
the original \(J\); the membership word recovered from a given
word has the same symbol in every position.
Exchanging symbols replaces every \(a_j\) by \(1-a_j\).
It therefore complements the subset in (7), and its encoded
integer is
\[
       \sum_{j=1}^{6}(1-a_j)2^{j-1}=63-c(w).
 \tag{10}
\]
Exchanging twice fixes every symbol; taking the set complement
twice fixes every subset; and \(63-(63-n)=n\).
These verify both the asserted correspondences and all inverse
operations.
\end{proof}

The source supplies the finite count.
The maps in (5)--(10) concern the stated finite sets.
The precise source scope is on
p.~\pageref{bwf:sf-six-symbols}.

\subsection{The two complementary matrices in their written order}
\label{bwf:case-complementary-matrices}

Cote~84, scan~146, displays the two matrices
\[
 \begin{pmatrix}2&0\\-b&0\end{pmatrix},
       \qquad
 \begin{pmatrix}0&0\\b&2\end{pmatrix}.
 \tag{11}
\]
Their exact relation to the complementary operators already
proved in Proposition~\ref{ecd:prop-shifted-operator}
uses the following coordinate exchange.
Let \(b:M\to L\), let \(E=M\oplus L\), and write
\[
 \begin{aligned}
 T_b(m,\ell)&=(\chi m,-bm),&
 P_b(m,\ell)&=(0,bm+\chi\ell),\\
 \tau:E&\longrightarrow L\oplus M,&
       \tau(m,\ell)&=(\ell,m).
 \end{aligned}
 \tag{12}
\]
The inverse of \(\tau\) is \((\ell,m)\mapsto(m,\ell)\).
In the latter coordinate order, the operators of that proposition
are
\[
 A_b=\begin{pmatrix}\chi&b\\0&0\end{pmatrix},
 \qquad
 W_b=\begin{pmatrix}0&-b\\0&\chi\end{pmatrix}.
 \]
Evaluation on \((\ell,m)\) gives the exact conjugations
\[
            \tau P_b\tau^{-1}=A_b,\qquad
            \tau T_b\tau^{-1}=W_b .
 \tag{13}
\]
The proved identities therefore give
\[
 \begin{gathered}
 T_b+P_b=\chi I,\qquad
 T_bP_b=P_bT_b=0,\\
 T_b^2=\chi T_b,\qquad P_b^2=\chi P_b .
 \end{gathered}
 \tag{14}
\]
They specialize to (11) at \(\chi=2\), including over rings in
which \(2\) vanishes or is a zero divisor.
With \(a(\ell)=(0,\ell)\), \(q(m,\ell)=m\), their boundary maps are
\[
        T_ba=0,\quad qT_b=\chi q,\qquad
        P_ba=\chi a,\quad qP_b=0.
 \tag{15}
\]
The two composites on the sheet with values \(b\) and \(-b\)
can now be read in these coordinates. For the section
\(s(m)=(m,0)\), projecting \(P_bs\) and \(T_bs\) onto \(L\)
gives \(b\) and \(-b\), respectively. The reordered pair on
scan~164 has the same description with general \(\chi\)
\citep[E146.1--2, E164.1]{IVP84late135}.
No division is involved. Over \(\mathbb Z\) with \(b=1\) on
free lines, neither matrix in (11) is twice an integral matrix.

For completeness, a full row map in this order is
\[
 F(m,\ell)=(fm,g\ell+wm),\qquad
                  gb=b'f+\chi w .
 \tag{16}
\]
The already proved full-row compatibility becomes
\[
          FT_b=T_{b'}F,\qquad FP_b=P_{b'}F.
 \tag{17}
\]
Indeed their second coordinates respectively compare
\(-gbm+\chi wm=-b'fm\) and
\(gbm+\chi g\ell=b'fm+\chi wm+\chi g\ell\).
The first coordinates agree directly.
These formulas also transport through every scalar extension:
the direct-sum maps and their inverses send
\((m,\ell)\otimes s\) to \((m\otimes s,\ell\otimes s)\).
This is an exact application of the previous proof, on
p.~\pageref{ecd:proof-shifted-operator}, with the maps
(12)--(13); it does not introduce a second formal theorem.
The overwritten source labels are retained on
p.~\pageref{bwf:sf-complementary-matrices}.

\subsection{The withdrawn compatibility and the surviving operator}
\label{bwf:case-withdrawn-compatibility}

The top line and adjoining attempted diagram on physical
page 150 are crossed out.  The line asks for compatibility
with the indicated \(\pi\)-trivializations, but its deleted
diagram does not specify a complete additional map.
The surviving double bar is evaluated with \(\chi=2\)
\citep[scan~150]{GrothCote84}
\citep[E150.1--2]{IVP84late135}.
In this case \(I-(2I-A_i)=-(I-A_i)\), so replacing both
operators by their complements leaves the tensor of the
two bars unchanged. The two endpoint signs follow from
\((I-A_i)a_i=-a_i\) and \(q_i(I-A_i)=q_i\).

There is an exact comparison with the surviving calculation
lower on that page.  Put
\(A_i=a_i\pi_i\in\operatorname{End}(E_i)\), with
\(\pi_i a_i=\chi I_{L_i}\), and on \(E_1\otimes E_2\) put
\(P_1=A_1\otimes I\), \(P_2=I\otimes A_2\).
The displayed expression at the foot of the page has the
following typed form:
\[
 \begin{split}
 F&=(\chi-1)I+(I-A_1)\otimes(I-A_2)
                    +(\gamma-1)A_1\otimes A_2\\
  &=\chi I-P_1-P_2+\gamma P_1P_2 .
 \end{split}
 \tag{18}
\]
Expanding the tensor product gives the second line, term for
term, since \(P_1P_2=A_1\otimes A_2\).
For the scalar data \(\gamma\chi=2\), its coefficients are
exactly the coefficients already proved in
Theorem~\ref{sca:thm-universal-coefficients}:
\[
 \alpha=\chi,\qquad
 \beta_1=\beta_2=-1=1-\gamma\chi,\qquad
 \delta=\gamma .
 \tag{19}
\]
The whole quotient map and both boundary identities are those
of that theorem.  For split input rows, the resulting strict
product comparison and its inverse are printed in
Theorem~\ref{cbc:thm-block-comparison}; its same maps glue
for locally split module sheaves.
In particular the map in (18), with the kernel and quotient
blocks specified there, has an already proved mathematical
relation to the later comparison.
This explicit relation preserves the cancellation of the
earlier top diagram; it supplies no missing wording for that
diagram.  The source is described on p.~\pageref{bwf:sf-withdrawn-compatibility}.

\subsection{Source readings}
\subsubsection*{Grothendieck: the incomplete final quadratic expression}
\label{bwf:sf-unfinished-product}
On cote~84, scan~192, handwritten folio 191, the
upper tensor expansion visibly includes its final constant
\(b_1b_2\).  The lower line stops at the plus sign: \(u=2uu'+\).
The transcription of record gives
\(u_2^2+\beta_1u_2+\gamma_2=0\) in the lower calculation,
then \(\beta_2\) with an uncertain subscript on \(\gamma\)
in the correspondence below. An earlier reading marks the
sign and first subscript as doubtful
\citep[scan~192]{GrothCote84},
\citep[L192.3--4]{IVP84late135},
\citep[reading notes on scan~192]{IVK84135}.
The final equation \(u^2+\beta u+\gamma=0\) leaves both
coefficients unspecified.

The complete upper formula has the exact previously proved
interpretation printed on
p.~\pageref{bwf:case-unfinished-product}.
In the product algebra the substitution \(w=U+b_1b_2e\)
has inverse substitution \(U=w-b_1b_2e\).
The tensor image of \(w\) is the four-term source expansion.  The identity on the underlying algebra, with
these inverse coordinate maps, is the comparison with the
established product.
The lower unfinished letters and the missing summand receive
no additional definition from that comparison.
The source expression is therefore unfinished, and it makes no complete assertion to prove or disprove.

The source formulas retain Grothendieck's authorship.
\subsubsection*{Reading the reused typescript in cote 84}
\label{bwf:sf-typescript-order}
The handwritten calculations and the typescript have different
reading orders. For the latter one can also follow
Grothendieck's \emph{R\'ecoltes et Semailles} in the French
transcription attributed to Yves Pocchiola
\citep[\S18.2, pp.~447--469]{IVRS171}.
An English machine translation by DeepL gives another route
\citep[Chapter~18, notes~106--112]{IVRSGuide171}.
Follow the note numbers there. For instance, in the footnote
about the six signs the French text makes the exponent clear.
In the table the first column gives the typescript pagination.
The scans in each row correspond in order.
\begin{center}
\begin{tabular}{@{}ll@{}}
\hline
Typescript pages & Scans in reading order\\
\hline
465--473 & 125, 127, 129, 131, 133, 135, 137, 139, 141\\
474, 475, 475 bis & 145, 147, 149\\
476--480 & 153, 165, 151, 155, 143\\
482--484 & 167, 169, 171\\
486--489 & 157, 159, 163, 161\\
490--493 & 175, 173, 177, 179\\
494--497 & 181, 183, 185, 189\\
498--500 & 191, 193, 187\\
\hline
\end{tabular}
\end{center}
Read the altered number on scan~149 as 475 bis.
Pages 481 and 485 do not occur among these 35 sides.
Page~480 falls outside the last 24 of them. The recollection
on p.~467 is discussed on p.~\pageref{fcp:sf-recollection}.
See \citep[odd scans~125--193]{GrothCote84} and
\citep[\S8.2, scans~147--193]{IVP84late135}.
For pages 481 and 485 see the continuations on pp.~457--458
and 459--460 of the French transcription. The text of 476
extends onto p.~455 before the start of note~\(108^2\).
Read the end of 499 directly into 500 on scans~193 and 187.
The end of the sequence therefore precedes page~499 in
scan order \citep[pp.~468--469]{IVRS171}.

\paragraph{The dates and the cross-references.}
\label{bwf:par-dates}
The account on pp.~465--474 turns from competition to
childhood and to the author's attempts to date changes in
his understanding of his parents. The dates belong to the
essay. For example, on p.~466 he looks back five years to
a discovery three years after the events of 1976. On p.~484
he takes stock after eight years. Together these suggest
October 1984 for this sequence, with later annotations
including one dated 6~November. There is no corresponding
inference for the calculations
\citep[C07--C08, D and E.3]{IVP84135}
\citep[K84-08--K84-11]{IVK84135}.

The note on p.~466 directs the reader to \emph{D\'esir et
m\'editation} and \emph{L'\'emerveillement}, numbered 36
and 37. Follow those numbers. Page~478 gives 39 for the first
title. Both readings recur in the French transcription, on
pp.~448 and 456, while the headings are on pp.~194 and 197
\citep[\S\S9.4--9.5]{IVRS171}. Similarly, the reference on
p.~474 uses the title \emph{\'Eclosion de la force} and the
last digit of the note number is uncertain. The parallel text
on p.~453 points to 107, headed \emph{L'innocence} on p.~449.
For the earlier account to which that note refers see note~87,
pp.~373 and 376. These parallels locate the passages. They
leave the doubtful digit on scan~145 open
\citep[scans~127, 131, 145 and 151]{IVRSPro171}
\citep[SA02-75, 104 and 415]{IVD80134}.

\paragraph{Changes of mind.}
\label{bwf:par-revisions}
The essay repeatedly sets a question beside a revision.
On pp.~475--480 the author asks how far the wish to compel
esteem entered into his work. The addition on 475 bis
qualifies his account of recognizing the wish. The notes
on 476 and 477 distinguish the forces in his list from other
motives and his intention from the effect on another person.
On pp.~482--484 he leaves the future of the change open.
On pp.~486--489 he tries identifying acceptance with curiosity,
then distinguishes active inquiry from receptiveness. Listening
and the response to an unwelcome opinion are his examples
\citep[T147--T171]{IVP84late135}
\citep[MP-SA02-120--122]{IVD80134}.
These are reflections on experience. None supplies a hypothesis
on the two factors in the preceding algebra.

\paragraph{Counting pairs and counting words.}
\label{bwf:sf-pairs}
On p.~490 Grothendieck recalls collecting a hundred or two
hundred pairs of terms in about twenty groups. Regrouping them
gives him eighteen, with room for others. He describes how
drawing the diagram suggested further arrows and even vertices,
as in a diagram of sets or categories. After five or six
attempts he has a shape reminiscent of a Christmas tree.
He jokes about patenting a form of diagrammatic poetry.
The eight generations mentioned on p.~491 are a description
of this drawing. The text gives too few incidences to recover
a graph from those numbers.

There is a later description. In note~113, dated 21~October,
Grothendieck adds three groups to the eighteen. His count is now
\(9+6+6=21\), with nine vertices along a central line and six
to either side \citep[\S18.2.4.1, pp.~472--473]{IVRS171}
\citep[MP-SA02-123]{IVD80134}. This explains the reference
forward to note~113 on p.~491. It gives neither a list of the
edges nor a reason to identify the nine central vertices
with the eight generations of the earlier drawing.

One group can be counted directly. The six pairs on p.~491
continue with six on p.~492 and two further suggestions,
making the fourteen named on p.~495. The note of 6~November
on p.~491 puts two of the first six, concerning procreation
and the relation of execution to conception, under father
and mother. It gives no revised total. The author invites
readers to try the associations for themselves. He offers
a cultural explanation for putting the term he calls
\emph{yang} first in each pair even though he speaks of
\emph{yin} and \emph{yang} in that order. This convention
has no bearing on the encoding in
Lemma~\ref{bwf:lem-six-symbols}
\citep[pp.~490--492, 495]{GrothCote84},
\citep[\S9.3]{IVP84late135},
\citep[scans~175, 173, 177]{IVK84135}.

On pp.~493--496 the author tests his examples against
one another. He asks readers to look for activity in rest,
then withdraws the example of mechanical mental repetition.
He reconsiders passion and serenity by distinguishing
letting go from slackness. His expectations about other
pairs, and his observations about health and cultures,
are his own interpretations
\citep[MP-SA02-124--127]{IVD80134}.
Pages~499--500 return to these qualifications. The European
expositions recalled on p.~499 remain unidentified. For the
uncertain superscript on 112 there, compare the reference on
p.~468 and the heading of note~\(112'\) on p.~471 of the
French transcription \citep{IVRS171}
\citep[T193 and \S8.3]{IVP84late135}.

\paragraph{The six signs.}
\label{bwf:sf-six-symbols}
Scan~189 bears typescript page~497 and archive number~188.
The author turns from impressions of everyday life to four
arts, calligraphy, poetry, cooking and medicine. He first
appeals to what he takes to be the success of the last, then
asks what such a proof of a worldview could convey. The sentence
continues on scan~191 with the distinction between convincing
someone and communicating a way of seeing.

The footnote of 21~October adds divination. Grothendieck
distinguishes interest in the collection of archetypes from
confidence in its divinatory use and reports Jung's interest
at second hand. His count for the \emph{Yi King} gives \(2^6\) combinations of six
yin/yang signs and includes the two constant extreme words
\citep[pp.~497--498]{GrothCote84},
\citep[T189 and \S9.4]{IVP84late135},
\citep[scan~189]{IVK84135},
\citep[CL-SA02-230]{IVD80134}.
These finite data are the source statement of
Lemma~\ref{bwf:lem-six-symbols}.
The position numbering, binary encoding, floor-coordinate
inverse and subset comparison used here are explicitly specified maps.  The source page imposes no
position ordering used by that proof.

The finite source count is credited to Grothendieck; the complete explicit bijections and their proofs are given here.

\paragraph{What the compass measured.}
\label{bwf:par-chords}
The footnote on p.~498 recalls a childhood conviction that
\(\pi=3\). Follow the author's reference to note~69
\citep[scan~191]{GrothCote84}
\citep[\S14.2.15, pp.~317--318, and p.~468]{IVRS171}
\citep[T191.5]{IVP84late135}. With the compass open to the
radius \(R\), six steps bring the point back to its start.
As he prepared to explain this to his teacher Maria, he
noticed what he had measured.

\begin{center}
\begin{minipage}{.34\linewidth}
\centering
\begin{tikzpicture}[scale=1.36]
 \coordinate (O) at (0,0);
 \coordinate (A) at (30:1);
 \coordinate (B) at (90:1);
 \coordinate (C) at (60:1);
 \draw[thin] (O) circle (1);
 \draw[gray] (30:1)--(90:1)--(150:1)--(210:1)--(270:1)--(330:1)--cycle;
 \draw[thick] (O)--(A)--(B)--cycle;
 \draw[densely dotted] (A)--(C)--(B);
 \draw[line width=1.2pt,blue!55!black] (A) arc (30:90:1);
 \foreach \p/\where in {A/right,B/above left,C/above right,O/below}
  {\fill (\p) circle (1pt) node[\where] {\(\p\)};}
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}{.61\linewidth}
Each triangle like \(OAB\) is equilateral, so the six
chords make a regular hexagon of perimeter \(6R\).
Insert a point \(C\) inside the short arc \(AB\). Then
\[
  \operatorname{length}(\widehat{AB})
   \ \geq\ AC+CB\ >\ AB=R.
\]
The second inequality is strict since \(C\) lies off
the chord. Thus the circumference exceeds \(6R\).
\end{minipage}
\end{center}

Grothendieck himself identifies the confusion between chord
and arc. The diagram and inequality spell out the distinction
without using a decimal approximation. His point on p.~498
is about his confidence in his own explanation and his later
willingness to reconsider it \citep[SA02-390 and MP-SA02-128--129]{IVD80134}.

\sourcecredit{The comparisons of the two sequences and the
references in the essay draw on the concordance by GPT-6 Astra
(OpenAI), ChatGPT Pro mode \citep{IVRSPro171}. The reading
guide and compass illustration are by GPT-6.3 Astra (OpenAI),
effort Ultra.}
\subsubsection*{Grothendieck: complementary matrices and their coordinate order}
\label{bwf:sf-complementary-matrices}
The top of cote~84, scan~146, handwritten folio 145,
has the entries
\(\left(\begin{smallmatrix}2&0\\-b_1&0\end{smallmatrix}\right)\)
and
\(\left(\begin{smallmatrix}0&0\\b_1&2\end{smallmatrix}\right)\).
The overwritten notation before the first matrix and the
right-hand operator name remain qualified source readings
\citep{GrothCote84}.
The sum, squares and mixed products are implications of these displayed matrices.

We name the operators \(T_b,P_b\) and specify their order on \(M\oplus L\).  The exchange
\(\tau(m,\ell)=(\ell,m)\), with its displayed inverse,
conjugates them to \(W_b,A_b\) of
Proposition~\ref{ecd:prop-shifted-operator}.
Equations (13)--(17) on
p.~\pageref{bwf:case-complementary-matrices} give the exact
conjugations, boundary maps and full-row relations.
This uses the proof given above, including arbitrary scalar extension.

The matrices retain Grothendieck's authorship.
\subsubsection*{Grothendieck: the compatibility attempt crossed out on the page}
\label{bwf:sf-withdrawn-compatibility}
At the top of cote~84, scan~150, handwritten
folio 149, the line requesting compatibility with the
indicated trivializations and the adjoining attempted
diagram are crossed out.
The first-person wording in that deleted line is uncertain.
The cancellation itself is visible in the complete
primary image \citep{GrothCote84}.

The surviving bottom expression has the exact typed
expansion (18) on
p.~\pageref{bwf:case-withdrawn-compatibility}.
The substitution (19) identifies it with the previously
proved universal-coefficient operator for
\(\gamma\chi=2\), and the already established product
comparison supplies its maps and inverse.
Thus the relation to that later completed construction
is explicit.  The withdrawn top diagram remains
withdrawn; no omitted endpoint or compatibility equation
is restored from a conjectured intention.

The historical text retains Grothendieck's authorship.
\section{Two remaining comparison maps}
\label{rhm:sec-reused-comparisons}

\subsection{The unfinished conjugation line}
\label{rhm:case-conjugation}
We retain the unfinished brace on cote~84, scan~156,
as an unfinished expression. The completed calculation immediately
above it has an exact interpretation in the operators already proved
in Proposition~\ref{ecd:prop-shifted-operator}
\citep{GrothCote84}.
Take exact rows with \(2\)-retractions \(\pi_i\), and write
\[
 A_i=a_i\pi_i,\qquad S_i=A_i-I,\qquad
 \overline\sigma_i=I-A_i.
\]
The correspondence \(S_i\mapsto\overline\sigma_i=-S_i\) has inverse
\(\overline\sigma_i\mapsto-\overline\sigma_i=S_i\).
Thus on pure tensors, and hence on the
whole tensor product,
\begin{equation}
 \begin{aligned}
 \overline\sigma_1\otimes\overline\sigma_2&=S_1\otimes S_2,\\
 I+\overline\sigma_1\otimes\overline\sigma_2
 &=2I-A_1\otimes I-I\otimes A_2\\
 &\quad+A_1\otimes A_2.
 \end{aligned}
 \label{rhm:eq-conjugation-sign}
\end{equation}
Here both minus signs in the tensor of the two operators cancel.
Moreover \(A_i^2=2A_i\), so
\((I-A_i)^2=I\). This is the conjugation written on the leaf:
when \(\pi_i(x)=2x-T_i\psi_i(x)\), it is
\(x-\pi_i(x)=T_i\psi_i(x)-x\), with the kernel inclusion
understood in \(A_i=a_i\pi_i\).

The boundary tests in Proposition~\ref{ecd:prop-shifted-operator}
apply to this very operator. More explicitly, on
\(a_1\ell\otimes x\) it has value
\(a_1\ell\otimes A_2x\), and on
\(x\otimes a_2\ell'\) it has value
\(A_1x\otimes a_2\ell'\).
These are precisely the two values prescribed by the relation
families of the product pushout. For pure exact rows, the same
operator is the map \(U\) of Theorem~\ref{ptb:thm-four-blocks}
at \(\chi=2\), \(\gamma=1\); its quotient-to-pullback comparison
and inverse are therefore the already proved maps of that theorem.
We use those maps without adding a second formal result or supplying
an unwritten continuation of the brace.

\subsection{The tensor--Hom arrow and the full duality map}
\label{rhm:case-tensor-hom}
The arrow on scan~148 has a complete finite-projective
interpretation. Let \(M,M'\) be finite projective modules over a
commutative ring \(R\), and let \(L,L'\) be arbitrary modules. We use
\begin{equation}
 \begin{split}
 \Phi:\operatorname{Hom}(M,L)\otimes\operatorname{Hom}(M',L')
 &\longrightarrow\operatorname{Hom}(M\otimes M',L\otimes L'),\\
 \Phi(f\otimes g)(m\otimes m')&=f(m)\otimes g(m').
 \end{split}
 \label{rhm:eq-hom-map}
\end{equation}
We give its inverse to identify the precise scope of the source's
finite locally free quotient assumption on scan~160
\citep{GrothCote84}.
Choose finite dual bases \((e_i,\varphi_i)\) and
\((e'_j,\varphi'_j)\). For \(F\) in the target, write
\(F(e_i\otimes e'_j)=\sum_r\ell_{ijr}\otimes\ell'_{ijr}\).
Then
\begin{equation}
 \Phi^{-1}(F)=\sum_{i,j,r}
 \bigl(m\mapsto\varphi_i(m)\ell_{ijr}\bigr)
 \otimes
 \bigl(m'\mapsto\varphi'_j(m')\ell'_{ijr}\bigr).
 \label{rhm:eq-hom-inverse}
\end{equation}
This expression is independent of each tensor presentation:
the rule from \(L\otimes L'\) to the displayed tensor of Hom modules
is the linear map induced by the two linear maps
\(\ell\mapsto(m\mapsto\varphi_i(m)\ell)\) and its primed analogue.
Applying \(\Phi\) to the expression gives
\(\sum_{i,j}\varphi_i(m)\varphi'_j(m')F(e_i\otimes e'_j)
=F(m\otimes m')\).
Conversely, its value on \(\Phi(f\otimes g)\) is
\[
 \left(\sum_i\varphi_i(-)f(e_i)\right)
 \otimes
 \left(\sum_j\varphi'_j(-)g(e'_j)\right)=f\otimes g.
\]
Both composites are identities, so the inverse also does not depend
on the dual bases. Equivalently, these maps factor through
\(\operatorname{Hom}(M,L)\simeq M^\vee\otimes L\), whose inverse
sends \(f\) to \(\sum_i\varphi_i\otimes f(e_i)\), and the shuffle
\[
 (M^\vee\otimes L)\otimes(M'^\vee\otimes L')
 \longrightarrow (M^\vee\otimes M'^\vee)\otimes(L\otimes L').
\]
The shuffle sends
\((\varphi\otimes\ell)\otimes(\psi\otimes\ell')\) to
\((\varphi\otimes\psi)\otimes(\ell\otimes\ell')\); reversing
this order gives its inverse. All formulas commute with scalar
extension; the same maps on local finite dual bases glue on a scheme.

The full product duality on page~160 is related to this arrow by
the actual quotient maps of Theorem~\ref{ecd:thm-perfect-product-duality}.
For its finite projective endpoints and specified scalars
\(\gamma\chi=2\), it is
\[
 \Psi(\eta,\lambda)=(\eta+\gamma B^\vee\lambda,\lambda),
 \qquad
 \Psi^{-1}(\eta_0,\lambda)
       =(\eta_0-\gamma B^\vee\lambda,\lambda)
\]
in the kernel-first split coordinates of that theorem.
Its proof checks both entire relation families in each variable.
The infinite-kernel example there shows that quotient freeness
alone misses the bilinear form with matrix \((\delta_{ij})\);
the integral example with \(\chi=3\) and \(B=1\) gives the exact
fixed-endpoint equation \(3h=2\). These proved examples specify the
limits of that asserted full comparison.

For line endpoints, the determinant identification is also explicit.
For a basis \((\ell,m)\) of \(E\) and
\(\theta=(\ell\wedge m)^\vee\), the alternating map is
\[
 J_E(v\otimes\theta)(w)=\theta(v\wedge w),\qquad
 J_E^{-1}(\alpha\ell^\vee+\beta m^\vee)
       =(\beta\ell-\alpha m)\otimes\theta.
\]
Evaluation on \(\ell,m\) proves both composites. The intrinsic wedge
formula makes these expressions independent of the frame.
Proposition~\ref{ecd:prop-determinant-twist} identifies the product
of these maps with the preceding pairing by
\[
 \begin{gathered}
 \Psi K=J_P\circ(R_P\otimes I),\qquad R_P=\gamma j\Pi-I,\\
 R_P(\ell,m)=(\ell+\gamma Bm,-m),\qquad R_P^2=I.
 \end{gathered}
\]
Thus the precise determinant twist and the intervening involution
are retained. We reuse the complete quotient, inverse and gluing
proofs of those two results.
\section{Parity multiplication and degree normalization}
\label{pm:sec-parity}

Why is a pair odd and a triple even? In the table on
scan~3 of cote~84 the product of two pairs is a triple.
The product of two triples is again a triple, and multiplying
a pair by a triple gives a pair. This determines the parities
in any nontrivial grading by the two kinds of data
\citep[scans~2--3]{GrothCote84}.
The extra factor of four in the first product will account
for the difference between the weight and the parity value below. For the
source notation see p.~\pageref{pm:sf-parity}.

\begin{theorem}[The parity monoid and its line-data model]
\label{pm:thm-parity}
Let \(R_0,R_1\) be commutative unital monoids, let
\(\alpha:R_0\to R_1\) be a unital monoid homomorphism, and let
\(\beta:R_1\to R_0\) be a map of sets. On the disjoint union
\(G=R_0\amalg R_1\), assign parity zero to \(R_0\) and parity one
to \(R_1\), and define
\begin{equation}
 \begin{gathered}
 x\star y=xy,\qquad x\star u=u\star x=\alpha(x)u,
 \qquad u\star v=\beta(uv)\\
 (x,y\in R_0,\ u,v\in R_1).
 \end{gathered}
 \label{pm:eq-products}
\end{equation}
This is a commutative associative unital parity-graded monoid
precisely for the maps satisfying
\begin{equation}
 \beta(\alpha(x)u)=x\beta(u),\qquad
 \alpha\beta(u)=u\alpha\beta(1_1).
 \label{pm:eq-conditions}
\end{equation}
Writing \(\zeta=\beta(1_1)\) and \(\eta=\alpha(\zeta)\), we have
\begin{equation}
 \beta\alpha(x)=x\zeta,\qquad
 \beta(u)\beta(v)=\zeta\beta(uv).
 \label{pm:eq-twist}
\end{equation}
In particular, \(\beta\) is a unital monoid homomorphism precisely
when \(\zeta=1_0\).

There is a concrete model on every scheme \(X\). Define \(R_1\) to
be the isomorphism classes of pairs \((L,\delta)\), with \(L\)
an invertible \(\mathcal O_X\)-module and
\(\delta\in\Gamma(X,L^{\otimes2})\). Define \(R_0\) to be the
isomorphism classes of triples \((L,\delta,t)\), where in addition
\(t\in\Gamma(X,L/2L)\). Isomorphisms are line isomorphisms
carrying every named section. Tensor product defines the two monoid
laws, and the maps are
\begin{equation}
 \alpha(L,\delta,t)=(L,\delta),\qquad
 \beta(L,\delta)=(L,4\delta,0).
 \label{pm:eq-line-maps}
\end{equation}
All preceding identities hold. They also hold on the submonoid
of triples satisfying
\begin{equation}
 \delta\bmod4=\operatorname{sq}(t),\qquad
 \operatorname{sq}:L/2L\longrightarrow L^{\otimes2}/4L^{\otimes2},
 \quad s\bmod2\longmapsto s\otimes s\bmod4.
 \label{pm:eq-square-reduction}
\end{equation}
The map \(\operatorname{sq}\) is a well-defined map of sheaves of
sets, compatible with line isomorphisms and tensor multiplication.
All constructions commute with scheme pullback.
\end{theorem}

\begin{proof}\leavevmode\phantomsection
\label{pm:proof-parity}
Commutativity follows directly from the two given commutative
products. The element \(1_0\) is a unit on \(R_0\), and on
\(R_1\) it acts by \(\alpha(1_0)=1_1\). Each product has the sum
of the input parities. Associativity of \((x,u,1_1)\) gives
\(\beta(\alpha(x)u)=x\beta(u)\). Associativity of
\((u,1_1,1_1)\) gives
\(\alpha\beta(u)=u\alpha\beta(1_1)\). This proves necessity.

For sufficiency we exhibit all eight cases. In the following table,
the entries are the common value of the two parenthesizations;
\(x,y,z\) lie in \(R_0\) and \(u,v,w\) lie in \(R_1\).
\[
\begin{array}{c|c|c}
\text{parities}&\text{arguments}&\text{common value}\\ \hline
000&(x,y,z)&xyz\\
001&(x,y,u)&\alpha(x)\alpha(y)u\\
010&(x,u,y)&\alpha(x)u\alpha(y)\\
100&(u,x,y)&u\alpha(x)\alpha(y)\\
011&(x,u,v)&x\beta(uv)\\
101&(u,x,v)&x\beta(uv)\\
110&(u,v,x)&x\beta(uv)\\
111&(u,v,w)&uvw\eta
\end{array}
\]
The first four equalities use the multiplicativity of \(\alpha\).
For each of the next three, the only expression requiring a change
is \(\beta(\alpha(x)uv)\); the first identity in
\eqref{pm:eq-conditions} gives \(x\beta(uv)\).
In the final case the left parenthesization is
\(\alpha\beta(uv)w=uvw\eta\), and the right one is
\(u\alpha\beta(vw)=uvw\eta\). Thus every associativity equation
has been verified.

The first equation of \eqref{pm:eq-twist} is the first condition
at \(u=1_1\). The other follows by two uses of that condition:
\[
 \begin{split}
 \beta(u)\beta(v)
 &=\beta\bigl(\alpha\beta(u)v\bigr)
 =\beta(uv\eta)\\
 &=\beta\bigl(\alpha(\zeta)uv\bigr)
 =\zeta\beta(uv).
 \end{split}
\]
If \(\beta\) is unital, then \(\zeta=1_0\). For \(\zeta=1_0\),
this same equation proves multiplicativity as well as unitality.

We specify the tensor identifications in the geometric model.
The product discriminant uses the isomorphism
\begin{equation}
 L^{\otimes2}\otimes L'^{\otimes2}
 \longrightarrow (L\otimes L')^{\otimes2},\qquad
 (a\otimes b)\otimes(c\otimes d)
 \longmapsto(a\otimes c)\otimes(b\otimes d).
 \label{pm:eq-shuffle}
\end{equation}
Its inverse sends the pure tensor on the right back to the one
on the left. The product of reduced sections uses the canonical
isomorphism
\[
 (L/2L)\otimes_{\mathcal O_X/2}(L'/2L')
 \longrightarrow (L\otimes L')/2(L\otimes L'),
 \quad \bar a\otimes\bar c\longmapsto\overline{a\otimes c}.
\]
Its inverse sends \(\overline{a\otimes c}\) to
\(\bar a\otimes\bar c\); the balanced relations and changes of
lifts are killed on both sides. Associators, unit maps and symmetry
are given by the corresponding reorderings of pure tensors, with
inverse reorderings. They carry the product sections to one another,
so these formulas define commutative monoids on isomorphism classes.
Their units are \((\mathcal O_X,1)\) and
\((\mathcal O_X,1,1\bmod2)\).

For a line isomorphism \(f:L\to L'\), the maps \(f^{\otimes2}\)
and \(f\bmod2\) carry all the displayed data. They commute with
forgetting \(t\) and with multiplying \(\delta\) by four. Thus
\(\alpha\) and \(\beta\) descend to the stated isomorphism classes.
The map \(\alpha\) preserves the unit and tensor product. For
\(x=(L,\delta,t)\) and \(u=(L',\delta')\), both sides of the
first condition are the triple
\((L\otimes L',4\delta\delta',0)\), under
\eqref{pm:eq-shuffle}. Both sides of the second condition are
\((L',4\delta')\). Here
\[
 \zeta=(\mathcal O_X,4,0),\qquad
 \eta=(\mathcal O_X,4).
\]
Consequently the four products of line data are
\[
\begin{aligned}
 (L,\delta)\star(L',\delta')
     &=(L\otimes L',4\delta\delta',0),\\
 (L,\delta,t)\star(L',\delta')
     &=(L\otimes L',\delta\delta'),\\
 (L,\delta)\star(L',\delta',t')
     &=(L\otimes L',\delta\delta'),\\
 (L,\delta,t)\star(L',\delta',t')
     &=(L\otimes L',\delta\delta',tt').
\end{aligned}
\]

For the square reduction, a section of \(L/2L\) has local lifts
\(s\). Replacing a lift by \(s+2h\) changes its square by
\(4(s\otimes h+h\otimes h)\); the equality of the two mixed
tensors is checked in a local line frame. Thus the square modulo
four is independent of the lift and glues. A line isomorphism takes
the square of a lift to the square of its image. In a local pair
of frames, \((ab)^2=a^2b^2\), proving multiplicativity under
\eqref{pm:eq-shuffle}; hence the compatible triples form a
submonoid. The unit is compatible, and every \(\beta(L,\delta)\)
is compatible since both its reduced discriminant and its reduced
square are zero. The same two conditions therefore hold on this
submonoid.

For a morphism \(f:Y\to X\), the pure-tensor maps give inverse
identifications
\(f^*(L\otimes L')\simeq f^*L\otimes f^*L'\) and
\(f^*(L/2L)\simeq f^*L/2f^*L\), and similarly modulo four.
Locally for \(R\to S\), these maps and their inverses are
\[
 \begin{aligned}
 (a\otimes\ell)\otimes(b\otimes m)
       &\longmapsto ab\otimes(\ell\otimes m),\\
 c\otimes(\ell\otimes m)
       &\longmapsto(c\otimes\ell)\otimes(1\otimes m),\\
 c\otimes\bar\ell&\longleftrightarrow
       \overline{c\otimes\ell}\qquad\text{modulo \(2\) or \(4\)}.
 \end{aligned}
\]
The balanced tensor relations prove both inverse compositions.
They carry \(\delta,t\), their products and the square of each
local lift to the corresponding pulled-back sections. They give
the asserted pullback maps on classes, commuting with all operations.

Finally, the map \(\beta\) need not preserve multiplication.
Over \(\operatorname{Spec}\mathbb Z\), take
\(u=(\mathcal O,1)\). Then
\(\beta(u)^2=(\mathcal O,16,0)\), whereas
\(\beta(u^2)=(\mathcal O,4,0)\).
An automorphism of the trivial integral line multiplies by \(1\)
or \(-1\); its tensor square fixes each coefficient. Since
\(16\ne4\), these classes are distinct. Their exact relation is
the factor \(\zeta\) in \eqref{pm:eq-twist}.
\end{proof}

\begin{theorem}[Degree pullback, localization and weights]
\label{pm:thm-degree}
Retain the monoids and maps of Theorem~\ref{pm:thm-parity}, and let
\(\epsilon:G\to\mathbb Z/2\) be the parity map. Define
\begin{equation}
 \begin{split}
 G_{\mathbb N}&=\mathbb N\times_{\mathbb Z/2}G
 =\{(n,r):\epsilon(r)=n\bmod2\},\\
 G_{\mathbb Z}&=\mathbb Z\times_{\mathbb Z/2}G,
 \qquad (n,r)(m,s)=(n+m,r\star s).
 \end{split}
 \label{pm:eq-degree-pullback}
\end{equation}
The weight map
\begin{equation}
 w_{\mathbb N}(2k,x)=x\zeta^k,\qquad
 w_{\mathbb N}(2k+1,u)=\beta(u)\zeta^k
 \quad(k\ge0)
 \label{pm:eq-weight}
\end{equation}
is a unital monoid homomorphism to \(R_0\), as is its pairing with
the degree map into \(\mathbb N\times R_0\).
For \(a=(2,1_0)\), there is an isomorphism
\begin{equation}
 G_{\mathbb N}[a^{-1}]\longrightarrow G_{\mathbb Z},
 \qquad [(n,r),k]\longmapsto(n-2k,r).
 \label{pm:eq-localization}
\end{equation}
The map \(w_{\mathbb N}\) extends to \(G_{\mathbb Z}\to R_0\)
precisely when \(\zeta\) is a unit; then the extension is unique
and the formulas in \eqref{pm:eq-weight} hold for every integer
\(k\). There is always the unique induced map
\(G_{\mathbb Z}\to R_0[\zeta^{-1}]\).

Define the parity value
\[
 \mathfrak A(n,r)=
 \begin{cases}r,&n\text{ even},\\ \beta(r),&n\text{ odd}.
 \end{cases}
\]
Then
\begin{equation}
 w_{\mathbb N}(n,r)=\mathfrak A(n,r)\zeta^{\lfloor n/2\rfloor}.
 \label{pm:eq-normalization}
\end{equation}
The product of two parity values equals the parity value of the
product when at least one degree is even, and equals \(\zeta\)
times that value when both degrees are odd.

For odd elements \(u_1,\ldots,u_n\), let
\(r_n=u_1\star\cdots\star u_n\). For \(n\ge1\),
\begin{equation}
\begin{aligned}
 r_{2k}&=\beta\!\left(\prod_{i=1}^{2k}u_i\right)\zeta^{k-1}
       &&(k\ge1),\\
 r_{2k+1}&=\left(\prod_{i=1}^{2k+1}u_i\right)\eta^k
       &&(k\ge0),\\
 w_{\mathbb N}(n,r_n)&=
       \beta\!\left(\prod_i u_i\right)\zeta^{n-1}
       =\prod_i\beta(u_i),\\
 \mathfrak A(n,r_n)&=
       \beta\!\left(\prod_i u_i\right)
       \zeta^{\lceil n/2\rceil-1}.
\end{aligned}
 \label{pm:eq-list-values}
\end{equation}
In the line-data model these last two values are respectively
\begin{equation}
 \left(\bigotimes_iL_i,4^n\prod_i\delta_i,0\right),
 \qquad
 \left(\bigotimes_iL_i,4^{\lceil n/2\rceil}\prod_i\delta_i,0\right).
 \label{pm:eq-line-weights}
\end{equation}
For the empty list both values are the unit. In this model
\(\zeta\) is a unit precisely when \(2\) is invertible in
\(\Gamma(X,\mathcal O_X)\). All the constructions commute with
the pullback maps of Theorem~\ref{pm:thm-parity}.
\end{theorem}

\begin{proof}\leavevmode\phantomsection
\label{pm:proof-degree}
The set in \eqref{pm:eq-degree-pullback} is closed under the stated
product because \(\epsilon\) is a monoid homomorphism. Its unit
is \((0,1_0)\). For any commutative monoid \(H\), homomorphisms
\(d:H\to\mathbb N\) and \(h:H\to G\) satisfying
\(d\bmod2=\epsilon h\) give the homomorphism
\(v\mapsto(d(v),h(v))\) to \(G_{\mathbb N}\).
Projection onto the two factors gives the inverse correspondence.
These two operations are inverse on every element; they are the
fiber-product universal maps. Replacing \(\mathbb N\) by
\(\mathbb Z\) proves the analogous assertion for \(G_{\mathbb Z}\).

For two even degrees, the weight product is
\(xy\zeta^{k+l}\), as required. For degrees \(2k\) and
\(2l+1\), the weight of the product is
\[
 \beta(\alpha(x)u)\zeta^{k+l}
 =x\beta(u)\zeta^{k+l}.
\]
This is the product of the two weights. The reverse parity order
follows by commutativity. For two odd degrees the weight of their
product is \(\beta(uv)\zeta^{k+l+1}\), while the product of their
weights is
\(\beta(u)\beta(v)\zeta^{k+l}
=\beta(uv)\zeta^{k+l+1}\).
The weight of \((0,1_0)\) is \(1_0\). This proves the claimed
homomorphisms, including the paired degree map.

We now construct both localization maps. A fraction in
\(G_{\mathbb N}[a^{-1}]\) is a pair \(((n,r),k)\), \(k\ge0\),
with relation
\[
 ((n,r),k)\sim((n',r'),k')
 \quad\Longleftrightarrow\quad
 \exists l\ge0:\ a^{l+k'}(n,r)=a^{l+k}(n',r').
\]
Multiplication by \(a\) sends \((n,r)\) to \((n+2,r)\).
Consequently this relation is equivalent to
\(r=r'\) and \(n-2k=n'-2k'\); this uses cancellation only
in the integer degree, not in either monoid \(R_i\).
The map \eqref{pm:eq-localization} is therefore well defined and
injective. Given \((d,r)\in G_{\mathbb Z}\), choose any
\(k\ge0\) with \(d+2k\ge0\) and send it to
\([(d+2k,r),k]\). The preceding equivalence proves independence
of \(k\). The two composites are identities, and adding degrees
and denominators proves multiplicativity of these inverse maps.

For completeness, a homomorphism \(h:G_{\mathbb N}\to C\) to a
commutative monoid with \(h(a)\) invertible extends uniquely by
\([(n,r),k]\mapsto h(n,r)h(a)^{-k}\). The defining relation
shows that this value is unchanged by replacing the representative;
restriction to denominator zero is the inverse operation. This
proves the localization universal property used here.
Since \(w_{\mathbb N}(a)=\zeta\), an extension to \(G_{\mathbb Z}\)
forces \(\zeta\) to be invertible: \(a^{-1}=(-2,1_0)\) supplies
its inverse image. If \(\zeta\) is invertible, the universal formula
gives the extension and its uniqueness. Shifting \(d\) by \(2k\)
in that formula gives \eqref{pm:eq-weight} for all integer indices.

In the absence of an inverse in \(R_0\), use the localization
\(R_0[\zeta^{-1}]\), whose fractions \([x,k]\) satisfy
\[
 [x,k]=[y,l]
 \quad\Longleftrightarrow\quad
 \exists j\ge0:\ \zeta^{j+l}x=\zeta^{j+k}y.
\]
The induced map sends \((d,r)\), after a nonnegative even shift
\(d+2k\), to \([w_{\mathbb N}(d+2k,r),k]\).
A further shift multiplies its numerator and denominator by the
same power of \(\zeta\), so the map is well defined. Its restriction
and the fraction universal formula are inverse correspondences
between these extensions and maps for which \(\zeta\) is a unit.

Equation~\eqref{pm:eq-normalization} is the definition of the two
weight cases. For an even and an odd input, the identity
\(\beta(\alpha(x)u)=x\beta(u)\) proves the asserted parity-value
product rule. The even--even case is the original product in
\(R_0\); the odd--odd case is exactly
\(\beta(u)\beta(v)=\zeta\beta(uv)\).

We prove the list formulas without cancelling \(\zeta\).
For one input \(r_1=u_1\), and for two inputs
\(r_2=\beta(u_1u_2)\). If the even formula holds at \(2k\),
then multiplication by the next odd input gives
\[
 \alpha\!\left(\beta\!\left(\prod_{i=1}^{2k}u_i\right)
              \zeta^{k-1}\right)u_{2k+1}
 =\left(\prod_{i=1}^{2k+1}u_i\right)\eta^k.
\]
Multiplying this odd value by \(u_{2k+2}\) gives
\(\beta((\prod_{i=1}^{2k+2}u_i)\eta^k)
=\zeta^k\beta(\prod_{i=1}^{2k+2}u_i)\), by the first condition
with \(x=\zeta^k\). This proves both formulas inductively.
Applying \(\beta\) to the odd formula and retaining the even one
gives the displayed formula for \(\mathfrak A\). Multiplication
by \(\zeta^{\lfloor n/2\rfloor}\) gives exponent \(n-1\) for
the weight. Finally, repeated application of the twist identity
gives \(\prod_i\beta(u_i)=\beta(\prod_i u_i)\zeta^{n-1}\).

The line of every value is \(\bigotimes_iL_i\) by the associator
maps already specified. Under their inverse tensor reorderings,
the discriminant is \(\prod_i\delta_i\), multiplied by four
once for \(\beta\) and once for each factor of \(\zeta\).
The reduced section is zero. This proves
\eqref{pm:eq-line-weights}; the empty product is its separately
specified monoid unit.

Suppose that a triple \((L,\delta,t)\) represents an inverse of
\(\zeta\). The resulting isomorphism
\((L,4\delta,0)\simeq(\mathcal O_X,1,1\bmod2)\) includes a
line isomorphism \(f:L\to\mathcal O_X\). Put
\(d=f^{\otimes2}(\delta)\). Then \(4d=1\) in
\(\Gamma(X,\mathcal O_X)\), so \(2d\) is an inverse of \(2\).
Conversely, an inverse of \(2\) gives the inverse triple
\((\mathcal O_X,1/4,0)\): its product with \(\zeta\) is the
unit because \(\mathcal O_X/2=0\). More precisely, multiplication
by \(1/2\) is itself an isomorphism
\((\mathcal O_X,4,0)\simeq(\mathcal O_X,1,0)\), so \(\zeta\)
equals the unit class on this locus. These maps prove both directions
of the unit criterion, including the empty scheme.

The normalization can lose information over a base on which \(2\)
is not a unit. Over \(\mathbb Z/16\), compare the two lists
\[
 ((\mathcal O,1),(\mathcal O,1)),\qquad
 ((\mathcal O,1),(\mathcal O,0)).
\]
Their weights are both \((\mathcal O,0,0)\), whereas their parity
values are \((\mathcal O,4,0)\) and \((\mathcal O,0,0)\).
A line isomorphism of the trivial line multiplies by a unit \(v\).
It carries discriminant \(4\) to \(4v^2\), which cannot vanish:
otherwise multiplication by \(v^{-2}\) would give \(4=0\).
Thus these parity values are distinct. Multiplication by
\(\zeta\) is exactly the map identifying their weights.
This is a statement about the functions on the specified lists.

Pullback carries \(\alpha,\beta,\zeta\) to their corresponding
objects by Theorem~\ref{pm:thm-parity}. It therefore sends
\((n,r)\) to \((n,f^*r)\), and fractions to the corresponding
fractions with the same denominator. The displayed inverse shift
maps, products, weights and parity values commute with these maps.
This proves every stated pullback comparison.
\end{proof}
\subsection{Source readings and comparisons}
\subsubsection*{The unfinished brace after conjugation}
\label{rhm:sf-conjugation}
Cote~84 scan~156, folio~155, first completes the
specialization \(\chi=2\), \(\delta=1\), obtaining
\(x_1\otimes x_2+\overline x_1\otimes\overline x_2\).
The later line \(\overline x_i=x_i-\pi_i(x_i)\) stops after
an opening brace. The original image confirms this stopping point
\citep{GrothCote84}.
We retain it; no additional right-hand identity is assigned to it.

The completed part is identified on
p.~\pageref{rhm:case-conjugation} by
\(\overline\sigma_i=I-a_i\pi_i=-S_i\), with inverse
\(S_i=-\overline\sigma_i\). Hence its tensor operator is the
same one already proved in
Proposition~\ref{ecd:prop-shifted-operator}, and its pure-row
comparison is the map in Theorem~\ref{ptb:thm-four-blocks} at
\((\chi,\gamma)=(2,1)\). This is an exact reuse of those proofs.
The bounded image comparison and the explicit sign identification
are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\subsubsection*{The tensor--Hom arrow and the asserted duality}
\label{rhm:sf-tensor-hom}
Scan~148, folio~147, ends with a tensor--Hom arrow.
Scan~160, folio~159, specifies that the quotient modules
are finite locally free and then writes the product-duality
isomorphism \citep{GrothCote84}.
The finite-projective tensor--Hom map and its inverse are printed
on p.~\pageref{rhm:case-tensor-hom}. Its proof requires finite
projectivity of its two domain modules and permits arbitrary
target modules.

The full duality is connected to that arrow by the quotient
pairing and inverse of
Theorem~\ref{ecd:thm-perfect-product-duality}, with its stated
finite projective endpoints and actual scalar data
\(\gamma\chi=2\). The infinite-kernel bilinear-form example and
the integral equation \(3h=2\) in that proof retain the exact
obstructions to broader fixed-endpoint assertions.
For line endpoints, Proposition~\ref{ecd:prop-determinant-twist}
gives the alternating determinant map and the explicit involution
relating it to the symmetric product pairing. We reuse those
complete proofs and their inverse maps. The present source
identification and typed tensor shuffle are by GPT-6 Astra
(OpenAI), ChatGPT Pro mode.

\subsubsection*{The opening parity monoid}
\label{pm:sf-parity}
Scans~2--3, folios~1--2, define the two monoids,
the maps \(\alpha,\beta\), the four parity products and the
two identities controlling associativity. Page~2 checks the
eight parity patterns, and page~3 repeats the concrete line-data
products \citep{GrothCote84}.
We credit this construction and its associativity argument to
Alexander Grothendieck.

Three details of the notation help in following the calculation.
The upper line of scan~2 gives the output of \(\alpha\) as
\((L,\Gamma)\). The verification below it keeps \(\delta\),
as does \eqref{pm:eq-line-maps}. In the three-odd-factor
calculation the multiplier must belong to \(R_1\).
The boxed condition~B names it \(\eta=\alpha(\zeta)\), whereas
\(\zeta=\beta(1_1)\) belongs to \(R_0\). Finally, the word
beneath the diagram on scan~3 can be read as referring to
pairs. The fibers of \(\epsilon\) and the multiplication table
settle the grading independently of that reading
\citep[scans~2--3, S1--3]{IVK84135},
\citep[reading of scans~2--8]{IVR84136}.
The same sheet carries printed packaging text and a household
note. The four products are boxed together between those
passages. The neighbouring typescript on discovery and the
correction of errors (scan~7, p.~444) belongs with the essay
on scan~5 (p.~449). For the return to binary forms on scan~9
see p.~\pageref{swf:sf-similarity}
\citep[scans~3, 5, 7 and 9]{GrothCote84},
\citep[reading of scans~2--18]{IVK84135}.

Theorem~\ref{pm:thm-parity} gives both directions of the exact
criterion and spells out the tensor, unit, reduction and inverse
maps. It defines the full line-data monoids used in its statement
and separately proves preservation of the specified square-reduction
submonoid. The source's initial tuple notation on these sheets does
not itself provide a classification of quadratic algebras or bundles;
our theorem makes no such classification claim. Its concrete maps
are the maps \((L,\delta,t)\mapsto(L,\delta)\) and
\((L,\delta)\mapsto(L,4\delta,0)\) actually written there.
The exact product defect of the latter map is
\(\beta(u)\beta(v)=\zeta\beta(uv)\); the integral example in
the proof checks every possible isomorphism of its trivial lines.
The complete inverse-map presentation, square-reduction verification
and bounded example are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\subsubsection*{The degree pullback and the normalization factor}
\label{pm:sf-degree}
On scan~2, folio~1, the degree display writes a product
with \(\mathbb Z\) under the product sign and
\(\mathbb Z/2\) as the other displayed factor. It reads as \(R\times_{\mathbb Z}\mathbb Z/2\).
The displayed parity map has target \(\mathbb Z/2\); the typed
degree construction is therefore specified by the actual pairs
and universal maps in \eqref{pm:eq-degree-pullback}
\citep{GrothCote84}.
Both factors map to \(\mathbb Z/2\), and the integer-degree and
nonnegative-degree objects are related by the two inverse
localization maps proved in Theorem~\ref{pm:thm-degree}.

The lower half of scan~2 passes from degrees to a formal
sum of \(n\) lines. The coefficient of \(\prod_i\delta_i\)
in the expression headed \(w_1(E)\) is \(4^n\).
The one headed \(\operatorname{Arf}(E)\) has coefficient
\(2^\nu\), with \(\nu=n\) for even \(n\) and \(\nu=n+1\)
for odd \(n\). Thus \(\nu=2\lceil n/2\rceil\).
In \eqref{pm:eq-line-weights} the two rows are precisely
the weight and the parity value on this list. The boxed
formula uses \(c_1(E)\) on the left. Its right side is
\(\mathfrak A\zeta^{\lfloor n/2\rfloor}\), which gives
the first row again. The intervening expression with
\(\zeta_n\) breaks off, as does a final remark about
\(c_1(E)\). Neither supplies an inverse power of \(\zeta\)
\citep[scan~2]{GrothCote84},
\citep[K84-01, integer degrees]{IVK84135}.
The notation here records the comparisons on lists. It
provides no rule for changing a presentation of a quadratic
bundle as a sum of lines. For the binary cover and the
effect of a sign on this question see
pp.~\pageref{ntc:par-arf} and~\pageref{kap:par-loos}.
The localization criterion proves exactly when negative powers
have values in the original monoid. The global line isomorphism
given by multiplication by \(1/2\) identifies \(\zeta\) with the
unit when \(2\) is invertible. Over \(\mathbb Z/16\), the two
displayed lists instead have equal weights and distinct parity
values; the proof checks the square action of every line unit.

The lower margin of this leaf contains further crossed-out and
unfinished normalization notes. No reading of those additional
marks is needed for the proved degree formulas, and we assign
them no completed invariant theorem. The typed pullback repair,
localization with both inverses, and exact finite-list comparison
are by GPT-6 Astra (OpenAI), ChatGPT Pro mode, retaining the
manuscript's credited parity construction.
\section{The monomial incidence algebra and the two norm quotients}
\label{fnt:sec-monomials-norm}

The first pages of cote~84 display seven quadratic subalgebras,
seven quartic subalgebras, and a diagram involving the norm-one
group \citep{GrothCote84}.
We give the multiplication and quotient maps explicitly.
This determines the exact unit conditions in the monomial
calculation and the precise effect of conjugation on the
norm diagram.

\subsection{The fourteen subalgebras and their incidence maps}

Let \(R\ne0\) be a commutative ring, and put
\[
 A=\bigotimes_{i=1}^{3}R[u_i]/(u_i^2+c_i),\qquad
 V=\mathbb F_2^3,\qquad
 m_v=\prod_{i=1}^{3}u_i^{v_i}.
\]
The eight \(m_v\) form an \(R\)-basis of \(A\). For a vector
subspace \(H\le V\), write
\[
 A_H=\bigoplus_{h\in H}Rm_h\ \subset A.
\]
The source's quadratic subalgebra names are fixed by the
following table. The last column also records the normal
vector defining the quartic algebra with the corresponding
primed name.
\[
\begin{array}{c|c|c}
 \text{quadratic name}&v&\text{quartic name and normal}\\ \hline
 A_1&100&A'_1:\ 100\\
 A_2&010&A'_2:\ 010\\
 A_3&001&A'_3:\ 001\\
 B_1&011&B'_1:\ 011\\
 B_2&101&B'_2:\ 101\\
 B_3&110&B'_3:\ 110\\
 B_0&111&B'_0:\ 111
\end{array}                                                     \tag{1}
\]
Thus the quadratic algebra in a row is
\(A_{\langle v\rangle}\), while its primed name denotes
\(A_{\ker(v\cdot-)}\). These two assignments use the
specified dot product on \(V\).

\begin{theorem}[Monomial incidence and exact fixed modules]
\label{fnt:thm-fano}
The modules \(A_H\) are subalgebras, with multiplication
\[
 m_vm_w=\left(\prod_{\{i:v_i=w_i=1\}}(-c_i)\right)m_{v+w}.
                                                               \tag{2}
\]
The seven nonzero vectors give seven distinct rank-two
subalgebras, and the seven nonzero linear forms give seven
distinct rank-four subalgebras. Their containment is exactly
\[
 A_{\langle v\rangle}\subset A_{\ker(a\cdot-)}
       \quad\Longleftrightarrow\quad a\cdot v=0.                 \tag{3}
\]
Each quadratic algebra belongs to three of these quartic
algebras, and each quartic algebra contains three of these
quadratic algebras.

Let \(G=V\) act on \(A\) by the sign automorphisms
\(\sigma_s(m_v)=(-1)^{s\cdot v}m_v\).
For every subgroup \(K\le G\), its exact fixed module is
\[
 A^K=
 \bigoplus_{v\in K^\perp}Rm_v
 \ \oplus\
 \bigoplus_{v\notin K^\perp}\operatorname{Ann}_R(2)m_v.
                                                               \tag{4}
\]
The inclusion of \(A_{K^\perp}\) in this module is the
identity on its displayed monomial summands.

Multiplication gives an isomorphism
\[
 A_i\otimes A'_i\longrightarrow A
                                                               \tag{5}
\]
for each \(i\), with no coefficient inverted.
Multiplication also gives
\[
 B_0\otimes B'_0\longrightarrow A,                              \tag{6}
\]
and this map is an isomorphism exactly when all three
\(c_i\) are units. All three original quadratic factors are
étale exactly when \(2,c_1,c_2,c_3\) are units.
The monomial tensor maps and their displayed inverses
commute with coefficient base change on their unit loci.
The index-recovery and incidence identifications are
preserved for nonzero coefficient targets.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{fnt:proof-fano}
Reducing \(u_i^{v_i+w_i}\) by \(u_i^2=-c_i\) proves
every factor of (2). The vector \(v+w\) lies in \(H\)
for \(v,w\in H\), proving closure and the asserted rank.
The inverse from a one-dimensional subspace of \(V\)
to its index takes its unique nonzero vector.
For a plane \(H\), its annihilator in \(V^\vee\) is a
one-dimensional space: choose a basis of \(H\), extend
it to a basis of \(V\), and take the linear form with
values \(0,0,1\) on this basis.
Its unique nonzero member is the inverse index.
The standard dot product identifies \(V\) with \(V^\vee\)
by \(a\mapsto(v\mapsto a\cdot v)\); its inverse takes
the three values on the standard basis.
Both compositions fix the specified coordinates.

The seven nonzero triples exhaust the nonzero vectors.
Each plane has four elements and hence three nonzero
vectors. For fixed nonzero \(v\), evaluation at \(v\)
is a surjective linear map \(V^\vee\to\mathbb F_2\):
one of the coordinate forms takes value one at \(v\).
Its kernel therefore has four elements, of which three
are nonzero. This gives both incidence counts.
To prove (3) inside \(A\), sufficiency follows from the
basis inclusion. For necessity, projection onto the
coefficient of \(m_v\) vanishes on \(A_{\ker(a\cdot-)}\)
when \(a\cdot v=1\), whereas it takes value \(1\ne0\)
on \(m_v\). The same projections show that different
indices produce distinct subalgebras.
For the names in (1), the three containments are
\[
\begin{array}{c|ccc}
 A_1&A'_2&A'_3&B'_1\\
 A_2&A'_3&A'_1&B'_2\\
 A_3&A'_1&A'_2&B'_3\\
 B_1&A'_1&B'_1&B'_0\\
 B_2&A'_2&B'_2&B'_0\\
 B_3&A'_3&B'_3&B'_0\\
 B_0&B'_1&B'_2&B'_3
\end{array}.                                                    \tag{7}
\]
For example \(B_2\) has basis \(1,u_3u_1\). Its vector
\(101\) pairs to zero with a normal exactly when the first
and third coordinates of the normal agree. This gives
\(010,101,111\) among the nonzero normals, hence the row
\(A'_2,B'_2,B'_0\) in (7). For the variant indices on
the sheet see p.~\pageref{fnt:sf-fano}. The same dot product
gives the other six rows.

The sign maps preserve (2), since
\((-1)^{s\cdot(v+w)}=(-1)^{s\cdot v}(-1)^{s\cdot w}\).
They compose according to addition in \(G\), and each is
its own inverse. A vector \(\sum_v r_vm_v\) is fixed by
\(K\) exactly when
\[
 \bigl((-1)^{s\cdot v}-1\bigr)r_v=0
       \quad\text{for every }s\in K\text{ and }v\in V.
\]
For \(v\in K^\perp\) every displayed coefficient is zero.
For any other \(v\), one coefficient is \(-2\), and
all the remaining coefficients are zero or \(-2\).
The condition is then precisely \(2r_v=0\).
This proves (4), including its inclusion map, over the
given ring without cancellation of \(2\).

Every \(v\in V\) has the unique decomposition
\[
 v=v_i e_i+h,\qquad h_i=0.
\]
The two monomials in this decomposition have disjoint
supports, so their product has coefficient one.
The inverse of (5) is consequently
\[
 m_v\longmapsto u_i^{v_i}\otimes m_{v+v_i e_i}.
                                                               \tag{8}
\]
On each basis vector both composites are the identity.
Multiplication from these tensor factors is a unital
algebra homomorphism, since the factors commute in \(A\).
Its bijective linear inverse preserves products: applying
the injective forward map to the two sides of the product
identity gives the same product in \(A\).

Put \(u_0=m_{111}\) and
\(H_0=\{000,011,101,110\}\). The map in (6) sends
\(1\otimes m_h\) to \(m_h\) for \(h\in H_0\).
Its four remaining basis values are
\[
\begin{array}{c|c}
 u_0\otimes1&m_{111}\\
 u_0\otimes m_{011}&c_2c_3m_{100}\\
 u_0\otimes m_{101}&c_1c_3m_{010}\\
 u_0\otimes m_{110}&c_1c_2m_{001}
\end{array}.                                                    \tag{9}
\]
Each target basis coefficient occurs in exactly one
domain basis image. Surjectivity therefore forces
\(c_2c_3,c_1c_3,c_1c_2\) to be units.
A factor of a unit product is a unit: an inverse of
\(ab\) gives the inverse \(b(ab)^{-1}\) of \(a\).
Thus all the \(c_i\) are units.
Conversely, their inverses give the inverse of (9):
\[
\begin{gathered}
 m_h\longmapsto1\otimes m_h\quad(h\in H_0),\qquad
 m_{111}\longmapsto u_0\otimes1,\\
 m_{100}\longmapsto(c_2c_3)^{-1}u_0\otimes m_{011},\\
 m_{010}\longmapsto(c_1c_3)^{-1}u_0\otimes m_{101},\\
 m_{001}\longmapsto(c_1c_2)^{-1}u_0\otimes m_{110}.
\end{gathered}                                                   \tag{10}
\]
These formulas prove both composites and hence the
precise criterion for (6).

The discriminant calculation in the proof of
Proposition~\ref{etp:prop-etale-product}, specialized to
the coefficient \(b=0\), gives discriminant \(-4c_i\)
for the \(i\)-th factor. It is a unit exactly when
\(2\) and \(c_i\) are units, by the same unit-product
argument. The three criteria together give the last
assertion. The underlying discriminant criterion keeps
its existing human attribution there.
All the multiplication formulas are polynomial in the
coefficients, apart from the expressly listed unit
inverses. Applying a ring homomorphism to them preserves
(2) and (8)--(10), including both inverse identities.
The indexed monomial inclusions also commute with these
maps. For a nonzero target ring the coefficient projection
still takes \(m_v\) to \(1\ne0\), so the index recovery
and the necessity in (3) remain valid there.
\end{proof}

The exact fixed-module formula also settles the following example in characteristic two.
Take \(R=\mathbb F_2\) and \(c_1=c_2=c_3=1\).
Every \(\sigma_s\) is the identity, so \(A^K=A\) for
every \(K\). For a nonzero \(K\), the coordinate projection
at a vector outside \(K^\perp\) is nonzero on \(A^K\)
and zero on \(A_{K^\perp}\). Formula (4) supplies exactly
those additional summands, since
\(\operatorname{Ann}_{\mathbb F_2}(2)=\mathbb F_2\).
All coefficients in (9) equal one, so (6) remains an
isomorphism with inverse (10). Each quadratic factor
has discriminant zero and hence is not étale.
Thus the same example computes all three maps or criteria
appearing in the manuscript's unit comparison.

\paragraph{Which product gives the monomial subalgebra?}
\label{fnt:par-product}
The same table on scan~4 identifies \(B_i\) with the quadratic
product of \(A_j,A_k\) and \(B_0\) with the threefold product
\citep{GrothCote84}. To interpret these identifications, use
the integral product of Proposition~\ref{qap:prop-integral-product}.
Voight's Construction~3.14 and Remark~3.17
\citep[p.~17]{VoightQuadratic2016C3}
explain the factor of two in its tensor map.

For \(\{i,j,k\}=\{1,2,3\}\), the two comparisons on generators are
\[
\begin{aligned}
 R[U]/(U^2-4c_jc_k)&\longrightarrow B_i,
   & U&\longmapsto 2u_ju_k,\\
 R[V_0]/(V_0^2+16c_1c_2c_3)&\longrightarrow B_0,
   & V_0&\longmapsto 4u_1u_2u_3 .
\end{aligned}
\]
Indeed both traces in the first product vanish. Taking its
product with \(A_i\) gives constant coefficient
\(-4(-4c_jc_k)c_i\) and sends \(V_0\) to \(2Uu_i\).
In the monomial bases the matrices are
\(\operatorname{diag}(1,2)\) and \(\operatorname{diag}(1,4)\).
Both comparisons are isomorphisms exactly when \(2\) is a unit.
The inverses send the nonconstant basis monomials to \(U/2\)
and \(V_0/4\), respectively. This condition on \(2\) serves
a different purpose from the unit conditions on the \(c_i\)
in (6). In the example over \(\mathbb F_2\), (6) is invertible
while both displayed comparisons kill the second basis vector.

\subsection{The norm quotient and the conjugation quotient}

Let \(A\) now be an arbitrary finite locally free commutative
quadratic algebra over \(R\), with its canonical conjugation
\(u\mapsto\bar u\) and norm \(N\).
On the fppf site of \(R\), write
\[
 U(S)=(A\otimes_R S)^\times,\qquad
 T(S)=\{v\in U(S):N(v)=1\}.
\]
We take all the quotients below as sheaf quotients.
The map on units
\[
 h:U\longrightarrow T,\qquad h(u)=u\bar u^{-1}
                                                               \tag{11}
\]
is defined because \(N(\bar u)=N(u)\), so its value has
norm one. Scalar units are in its kernel.

\begin{theorem}[The two norm quotients and their exact comparison]
\label{fnt:thm-norm-quotient}
The norm \(N:U\to\mathbb G_m\) is an fppf epimorphism.
The inclusion of \(T\) into \(U\) induces an isomorphism
\[
 \alpha:T/\mu_2\xrightarrow{\ \sim\ }U/\mathbb G_m .
                                                               \tag{12}
\]
The map induced by (11) satisfies the exact equation
\[
 \bar h\,\alpha([v])=v^2.                                      \tag{13}
\]

For quadratic étale \(A/R\), \(h\) is an fppf epimorphism
with kernel exactly the scalar \(\mathbb G_m\). It induces
an isomorphism \(U/\mathbb G_m\to T\).
For \(v\in T(S)\), the fiber
\[
 P_v=\{u\in U:u=v\bar u\}
                                                               \tag{14}
\]
is a \(\mathbb G_m\)-torsor on the fppf site of \(S\).

For \(R=\mathbb F_2\) and
\(A=R[\epsilon]/(\epsilon^2)\), there are inverse group
isomorphisms
\[
\begin{split}
 \mu_2\times\mathbb G_a&\longleftrightarrow T,\\
 (a,t)&\longmapsto a(1+t\epsilon),\\
 a+b\epsilon&\longmapsto(a,a^{-1}b).
\end{split}                                                     \tag{15}
\]
On every base change of this algebra, \(h\) sends every
unit to \(1\). The element \(1+\epsilon\) has no fppf-local
preimage under \(h\).
The isomorphism (12) still holds, and (13) identifies this
map \(h\) with squaring on \(T\), where every section
has square \(1\).
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{fnt:proof-norm-quotient}
Multiplication by a scalar \(r\) on a rank-two module has
determinant \(r^2\); thus \(N(r)=r^2\).
For \(z\in S^\times\), the algebra
\[
 S'=S[t]/(t^2-z)
\]
is finite free of rank two and faithfully flat over \(S\).
The element \(t\) is a unit, with inverse \(z^{-1}t\).
Its scalar image in \(A\otimes_R S'\) has norm \(z\).
This supplies an fppf-local preimage of every \(z\),
proving the first assertion.

The scalar units of norm one are exactly \(\mu_2\).
Consequently the inclusion \(T\to U\) factors through
the displayed map \(\alpha\).
For a unit \(u\in U(S)\), adjoin a square root \(t\)
of \(N(u)\) by the same finite free cover.
Then \(v=t^{-1}u\) has norm one and has the same class
as \(u\) modulo scalar units. Define the local inverse
of (12) by
\[
 [u]\longmapsto[t^{-1}u]\quad\text{in }T/\mu_2.                 \tag{16}
\]
For two square roots \(t,t'\) of the same unit,
\((t'/t)^2=1\), so their two values in (16) differ by
an element of \(\mu_2\).
Changing the representative to \(ru\), for \(r\in S^\times\),
allows the square root \(rt\), which leaves \(t^{-1}u\)
unchanged. These computations prove independence of
both choices. They also show that the local inverse
sections agree on overlaps and glue in the quotient
sheaf. Starting with \(v\in T\), we may choose \(t=1\);
starting with \(u\), multiplying back by its scalar
\(t\) recovers its class. Thus both composites are the
identity. This proves (12) without an etaleness assumption.

For \(v\in T\), the equation \(v\bar v=1\) gives
\(\bar v=v^{-1}\). Hence \(h(v)=v^2\), proving (13).
Multiplication by a scalar leaves \(h\) unchanged, so
the indicated quotient map is well defined.

We next give all the étale fiber maps.
The splitting cover and its inverse from
Proposition~\ref{etp:prop-etale-product} apply to \(A\).
On a free chart \(A=R[z]/(z^2+bz+c)\), use \(R'=A\),
its root \(v\), and \(\bar v=-b-v\). The unit
\(d=v-\bar v\) gives the two inverse algebra maps
\[
\begin{split}
 A\otimes_R R'&\longleftrightarrow R'\times R',\\
 f(z)&\longmapsto(f(v),f(\bar v)),\\
 (x,y)&\longmapsto xe+y(1-e),\qquad
 e=d^{-1}(z-\bar v).
\end{split}                                                     \tag{17}
\]
The cover is finite étale and surjective, and hence is
an fppf cover. Conjugation exchanges the two coordinates.
In these coordinates the norm and (11) are
\[
 N(x,y)=xy,\qquad
 h(x,y)=(x/y,y/x).                                             \tag{18}
\]
The kernel of \(h\) consists exactly of \((y,y)\), the
scalar units. Equality with this scalar subgroup descends,
because membership and equality of the displayed sections
can be checked on the faithfully flat cover.

Every element of \(T\) on the split cover has the unique
form \((t,t^{-1})\), and \((t,1)\) maps to it under \(h\).
The inverse on quotient classes is explicitly
\[
 (t,t^{-1})\longmapsto[(t,1)],\qquad
 [(x,y)]\longmapsto(x/y,y/x).                                 \tag{19}
\]
Their composites fix the norm-one element and the unit
class: \((x,y)=y(x/y,1)\).
On two overlapping splitting charts, two choices of a
preimage of the same element differ by a scalar, by the
kernel computation. Thus the quotient classes in (19)
glue, and these are inverse sheaf morphisms.

For a fixed \((t,t^{-1})\), the solutions to (14) are
exactly
\[
 (ty,y),\qquad y\in\mathbb G_m .
\]
The map \(y\mapsto(ty,y)\) has inverse second projection.
Scalar multiplication is translation in this coordinate.
Its freeness, transitivity and the displayed local
trivializations give the asserted torsor, and the scalar
transition factors give its descent.

Finally let \(S\) be any \(\mathbb F_2\)-algebra.
A unit of \(S[\epsilon]/(\epsilon^2)\) has the unique
form \(a+b\epsilon\) with \(a\in S^\times\):
its inverse is \(a^{-1}-a^{-2}b\epsilon\).
Its norm is \(a^2\), and canonical conjugation is the
identity, since the trace is \(2a=0\).
Thus \(T(S)\) consists of the pairs \(a^2=1\), \(b\in S\).
Writing \(b=at\) gives (15), and direct multiplication gives
\[
 a(1+t\epsilon)\,a'(1+t'\epsilon)
      =aa'(1+(t+t')\epsilon).
                                                               \tag{20}
\]
This proves both inverse maps and the group law.
The identity conjugation makes \(h(u)=1\) on every \(S\).
On a faithfully flat cover of \(\mathbb F_2\), at least
one nonzero member exists, and the basis coefficient of
\(\epsilon\) in \(1+\epsilon\) is still \(1\).
That section therefore cannot become the identity on
such a cover. It has no local preimage under \(h\).

The square of each element in (15) is
\(a^2(1+2t\epsilon)=1\).
The maps in (16) still construct the quotient isomorphism
\(\alpha\), while this square computation and (13)
compute its composition with \(\bar h\).
They explicitly relate the valid quotient diagram to
the failed general conjugation-surjectivity assertion.
\end{proof}
\section{Scalar similarity, value lines and the rank-two wedge map}
\label{swf:sec-similarity-wedge}

We follow the locally cyclic submodules and the value lines
on cote~84 scans~9--14, and then compute the sign
in the endomorphism formula on scan~18
\citep{GrothCote84}.
Every quotient below has its indicated sheaf meaning.
The coordinate maps specify the line twists and their
inverses.

\subsection{The generator orbit and its included line}

Let \(X\) be a locally ringed space and \(W\) an
\(\mathcal O_X\)-module. We write
\(W/\mathcal O_X^\times\) for the sheafification of its
scalar-unit orbit presheaf.
A locally cyclic submodule of \(W\) means a submodule
sheaf locally generated by one section of \(W\).
An orbit is faithful when, for any local generator \(w\),
the map \(a\mapsto aw\) from \(\mathcal O_X\) is injective.
Multiplication of \(w\) by a unit preserves its annihilator,
so this definition is independent of the chosen generator.

\begin{theorem}[Cyclic submodules, primitive lines and quadratic values]
\label{swf:thm-similarity}
The two inverse assignments
\[
 [w]\longmapsto\mathcal O_Xw,\qquad
 \Delta\longmapsto\text{the local unit orbit of a generator}
                                                               \tag{1}
\]
identify scalar-unit orbit sections with locally cyclic
submodules of \(W\).
Faithful orbit sections correspond exactly to invertible
submodules. The stabilizer of \(w\) is
\[
 \{a\in\mathcal O_X^\times:(a-1)w=0\}.                          \tag{2}
\]

For finite locally free \(W\), write a local section in a
basis as \(w=(a_1,\ldots,a_n)\).
The map \(\mathcal O_X\to W\), \(1\mapsto w\), is
universally injective exactly when
\[
 (a_1,\ldots,a_n)=\mathcal O_X.                                \tag{3}
\]
This is also equivalent to nonvanishing on every residual
fiber. The resulting included lines correspond to
invertible quotients of \(W^\vee\) by dualizing the
inclusion, with inverse obtained by dualizing the
quotient and using \(W\simeq W^{\vee\vee}\).

Let \(E\) be finite locally free and \(\Delta\) invertible.
There are inverse correspondences
\[
\begin{split}
 \operatorname{Hom}(\Delta,\operatorname{Quad}(E))
 &\longleftrightarrow\operatorname{Quad}(E,\Delta^\vee),\\
 i&\longmapsto Q_i,\qquad Q_i(x)(d)=i(d)(x),\\
 Q&\longmapsto\bigl(d\mapsto(x\mapsto Q(x)(d))\bigr).
\end{split}                                                     \tag{4}
\]
The values of \(Q_i\) generate \(\Delta^\vee\) exactly
when the map \(i\), locally written from a line frame,
is universally injective.
A faithful scalar-similarity structure determines its
included line and its value-line form up to the unique
inclusion-preserving isomorphism.
The orbit and evaluation assignments commute with
restriction. Correspondence (4) commutes with base change
for finite locally free \(E\) and invertible \(\Delta\).
The included-line and invertible-quotient correspondence
retains its two inverse maps under arbitrary base change
on the universally injective locus.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{swf:proof-similarity}
We first verify the local-ring fact needed for (1).
Let \(R\) be local and let \(Rx=Ry\) be a cyclic
submodule of an arbitrary \(R\)-module.
Choose \(a,b\in R\) with \(y=ax\) and \(x=by\).
Then \((1-ba)x=0\).
For \(x\ne0\), the element \(a\) must be a unit:
otherwise \(ba\) is in the maximal ideal and \(1-ba\)
is a unit, which would give \(x=0\).
For \(x=0\), also \(y=0\), and the unit \(1\) relates them.
Thus any two generators belong to one unit orbit.
Conversely a unit multiple generates precisely the
same submodule, with the inverse unit giving the
reverse containment.

Apply this argument in each local stalk.
The coefficients expressing the two germs as multiples
can be represented on a neighborhood.
A unit germ has an inverse on a smaller neighborhood.
When both germs vanish, both sections vanish on a
smaller neighborhood. Consequently equality of the
generated submodule gives local equality of the unit
orbits. Local generators of a given cyclic submodule
therefore determine agreeing sections of the quotient
sheaf. Conversely the submodules generated by agreeing
orbit representatives glue as the same submodule of
\(W\). These constructions prove both inverse
identities in (1).

For a faithful generator, the surjection
\(\mathcal O_X\to\mathcal O_Xw\) has zero kernel, and
is therefore an isomorphism.
Thus its image is an invertible submodule.
Conversely, on a chart where the image is free of
rank one, any generator has a unit coordinate in
that free module; multiplication from \(\mathcal O_X\)
is then an isomorphism onto the image and is injective
into \(W\). This proves the faithful correspondence.
The stabilizer equation is exactly \(aw=w\), giving
(2). For faithful \(w\), two local units taking \(w\)
to a prescribed \(w'\) are equal, because their
difference annihilates \(w\).
Thus the local units relating two such global
generators agree and glue to the unique global unit.

We prove (3) on a free chart over a ring \(R\).
When the coefficient ideal is the unit ideal, choose
\(r_i\) with \(\sum_i r_i a_i=1\).
The functional
\[
 \ell(y_1,\ldots,y_n)=\sum_i r_i y_i
\]
satisfies \(\ell(w)=1\), and is a retraction of
\(R\to W\). Its exact direct-sum maps are
\[
\begin{split}
 W&\longleftrightarrow R\oplus\ker\ell,\\
 y&\longmapsto\bigl(\ell(y),y-\ell(y)w\bigr),\\
 (r,z)&\longmapsto rw+z.
\end{split}                                                     \tag{5}
\]
The two composites fix \(y\) and \((r,z)\).
Every module tensor and every algebra base change
preserves these displayed inverse equations and the
retraction. In particular the included line stays
injective after each base change.

When the coefficient ideal is proper, take a maximal
ideal containing it. Over its residue field the vector
becomes zero, so the induced map from that field to
the residual vector space has the whole field as kernel.
This proves necessity and also the residual-fiber
criterion. Locally at a point satisfying (3), one
coefficient is a unit. The vector \(w\), together with
the other coordinate vectors, is then a basis: its
change-of-basis matrix has that unit as determinant,
and solving its coordinate equation gives its inverse.
Thus the complementary module in (5) is locally free.

For the dual quotient correspondence, an included
line \(j:\Delta\hookrightarrow W\) with the local
splitting (5) has a surjective dual map
\[
 j^\vee:W^\vee\twoheadrightarrow\Delta^\vee .
                                                               \tag{6}
\]
Conversely a surjection \(p:W^\vee\twoheadrightarrow M\)
onto an invertible module splits locally: in a frame
of \(M\), lift its generator to \(W^\vee\), and send
the frame to that lift. Dualizing that splitting
embeds \(M^\vee\) into \(W^{\vee\vee}\simeq W\)
as a line with locally free complement.
The evaluation map \(W\to W^{\vee\vee}\) sends a basis
to its double dual basis, so is an isomorphism with
that coordinate inverse.
Applying these constructions twice identifies
\(\Delta\) with \(\Delta^{\vee\vee}\) and \(M\) with
\(M^{\vee\vee}\) by evaluation.
They recover exactly \(j\) and \(p\); this verifies
both inverse maps, including their quotient data.
This is the convention in which the projective bundle
\(\mathbf P(W^\vee)\) represents invertible quotients
of \(W^\vee\), and the same maps specify its line
interpretation.

For completeness, the faithful map
\[
 \mathbb Z\longrightarrow\mathbb Z,\qquad r\longmapsto2r
                                                               \tag{7}
\]
has kernel zero and cokernel \(\mathbb Z/2\mathbb Z\).
After base change to \(\mathbb F_2\), the induced map
\(\mathbb F_2\to\mathbb F_2\) is zero, with kernel and
cokernel both \(\mathbb F_2\).
The actual map (7), its coefficient ideal \((2)\)
and this base change give the precise relation between
faithfulness and the universal condition in this example.

We now prove (4). A quadratic form has
\(q(ax)=a^2q(x)\), and its polarization
\(b_q(x,y)=q(x+y)-q(x)-q(y)\) is bilinear.
The universal evaluation map
\[
 Q_E:E\longrightarrow\operatorname{Quad}(E)^\vee,\qquad
 Q_E(x)(f)=f(x)
\]
has these properties: evaluating its scalar identity
at \(f\) gives the scalar identity for \(f\), and
evaluating its polarization gives \(b_f(x,y)\).
The composite \(i^\vee Q_E\) is therefore quadratic
and is precisely the first map in (4).

Conversely, for a value-line form \(Q\), evaluation at
\(d\in\Delta\) gives a scalar quadratic form.
For \(a,b\in\mathcal O_X\) and \(d,d'\in\Delta\),
the defining linearity of the functional \(Q(x)\)
gives
\[
 Q(x)(ad+bd')=aQ(x)(d)+bQ(x)(d').
                                                               \tag{8}
\]
Thus the second map in (4) is linear in \(d\).
Evaluating either composite at each pair \((x,d)\)
recovers its initial value, proving both inverse
identities. The same equations commute with
restrictions, frame changes and base change.

To verify the generation assertion with all its
coefficients, choose a frame \(e\) of \(\Delta\)
and a basis \(e_1,\ldots,e_n\) of \(E\).
Write \(i(e)=q\). Repeated use of polarization gives
\[
 q\!\left(\sum_i x_i e_i\right)
   =\sum_i q(e_i)x_i^2
       +\sum_{i<j}b_q(e_i,e_j)x_ix_j .
                                                               \tag{9}
\]
This follows by induction on the number of summands,
using the scalar rule for each \(x_i e_i\) and the
bilinearity of \(b_q\).
Its coefficients are recovered from the values
\[
 q(e_i),\qquad
 b_q(e_i,e_j)=q(e_i+e_j)-q(e_i)-q(e_j).
                                                               \tag{10}
\]
The monomials in (9) identify
\(\operatorname{Quad}(E)\) with
\(\operatorname{Sym}^2(E^\vee)\), with inverse
the indicated polynomial evaluation; (10) checks
both composites even when \(2\) is not invertible.
Every value in (9) belongs to its coefficient ideal,
and (10) places every coefficient in the ideal
generated by its values. These two ideals are equal.
Since \(Q_i(x)=q(x)e^\vee\), its values generate
\(\Delta^\vee\) exactly when this ideal is the unit
ideal. Applying (3) to the coefficient vector of
\(i(e)\) proves the asserted equivalence.

Finally let two faithful maps \(i:\Delta\to W\) and
\(i':\Delta'\to W\) have the same generated submodule.
They are both isomorphisms onto that submodule.
The unique inclusion-preserving isomorphism and its
inverse are
\[
 \phi=(i')^{-1}i:\Delta\longrightarrow\Delta',
 \qquad
 \phi^{-1}=i^{-1}i'.
                                                               \tag{11}
\]
In local frames with \(i'(e')=a\,i(e)\), it is
\(\phi(e)=a^{-1}e'\).
The functional comparison for the associated forms is
\[
 \phi^\vee Q_{i'}(x)=Q_i(x),
\]
because its value at \(d\) is
\(i'(\phi(d))(x)=i(d)(x)\).
This proves both the value-line identification and
its uniqueness.
\end{proof}

For a line map without faithfulness, (4) still supplies
its value-line form and the orbit of its local image.
The following exact automorphisms show the role of
faithfulness in uniqueness.
Over \(R=\mathbb Z/4\mathbb Z\), let
\[
 i:R\longrightarrow\operatorname{Quad}(R),\qquad
 i(1)(x)=2x^2.
\]
The two automorphisms \(r\mapsto r\) and \(r\mapsto3r\)
are different, both preserve \(i\), and both are their
own inverses. The kernel of \(i\) is \(2R\).
This computes the actual nontrivial stabilizer in (2)
for that map.

\subsection{The determinant value line and the wedge sign}

Let \(E\) have rank two and put \(L=\bigwedge^2E\).
Define the intrinsic determinant-duality map
\[
 j:E\longrightarrow E^\vee\otimes L,\qquad
 j(x)(y)=x\wedge y .
                                                               \tag{12}
\]
For a basis \(e_1,e_2\), with \(d=e_1\wedge e_2\),
its two inverse formulas are
\[
\begin{split}
 ae_1+be_2&\longmapsto(-b e_1^\vee+a e_2^\vee)\otimes d,\\
 (r e_1^\vee+s e_2^\vee)\otimes d
       &\longmapsto se_1-re_2 .
\end{split}                                                     \tag{13}
\]
Substituting in either order gives the starting
coefficients. The wedge definition makes this the
same determinant duality already used in the paired
product constructions.

\paragraph{Dual similarity structures.}
\label{swf:par-dual}
The line twist on scan~13 can now be read off from (13)
\citep[scans~12--13]{GrothCote84},
\citep[K84-01, determinant duality]{IVK84135}.
The inverse of \(j\) carries a covector tensored with
a determinant to a vector. Evaluating a scalar quadratic
form on that vector gives
\[
  \operatorname{Quad}(E)\ \simeq\
  \operatorname{Quad}(E^\vee)\otimes L^{\otimes(-2)} .
\]
Indeed in the frame \(d\) we substitute \((s,-r)\) for
the vector coordinates. This sends the coefficient row
\((a,b,c)\) to \((c,-b,a)\). Replacing \(d\) by \(td\)
multiplies the value by \(t^2\), as required for the
coefficient of a section of \(L^{\otimes(-2)}\).
To get a submodule of \(\operatorname{Quad}(E^\vee)\)
itself we must therefore take
\(\Delta\otimes L^{\otimes2}\). Locally this sends a
generator to the displayed row. It respects unit orbits,
annihilators and the coefficient ideal, so both versions
of faithfulness are preserved. Applying the same rule to
\(E^\vee\) reverses the coefficient change and cancels
the twist by evaluation. The sign choice in \(j\)
disappears on squaring. In the next formula there is
only one wedge, and the sign survives.

\begin{theorem}[The scalar kernel and its exact wedge quotient]
\label{swf:thm-wedge}
The map
\[
 F:\operatorname{End}(E)\longrightarrow
       \operatorname{Sym}^2(E^\vee)\otimes L,\qquad
 F(u)(x)=x\wedge u(x)
                                                               \tag{14}
\]
gives the exact sequence of sheaves
\[
 0\longrightarrow\mathcal O_X
   \xrightarrow{\,r\mapsto rI\,}\operatorname{End}(E)
   \xrightarrow{\,F\,}\operatorname{Sym}^2(E^\vee)\otimes L
   \longrightarrow0 .
                                                               \tag{15}
\]
For \(u=\begin{pmatrix}a&b\\c&d_0\end{pmatrix}\),
the coefficient map in the basis \(e_1,e_2\) is
\[
 u\longmapsto(c,d_0-a,-b).
                                                               \tag{16}
\]
An inverse on the quotient by scalar endomorphisms is
\[
 (\alpha,\beta,\gamma)\longmapsto
 \left[\begin{pmatrix}0&-\gamma\\\alpha&\beta\end{pmatrix}\right].
                                                               \tag{17}
\]
These maps are natural under isomorphisms of \(E\) and
commute with arbitrary base change.
The opposite wedge order is obtained by the target
automorphism \(-1\), whose inverse is itself.

The symmetric square of (12) gives the exact
determinant-twisted comparison
\[
 J:\operatorname{Sym}^2(E)\otimes L^\vee
      \xrightarrow{\ \sim\ }
      \operatorname{Sym}^2(E^\vee)\otimes L,
 \qquad (A,B,C)\longmapsto(C,-B,A).
                                                               \tag{18}
\]
Its inverse has the same coefficient formula.
Under the tensor isomorphism induced by \(j^{-1}\),
the scalar identity corresponds to the alternating
tensor. Composing its symmetric quotient with \(J\)
gives the map \(u\mapsto(x\mapsto u(x)\wedge x)=-F(u)\).
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{swf:proof-wedge}
For \(x=Xe_1+Ye_2\), direct multiplication gives
\[
\begin{split}
 x\wedge u(x)
 &= (Xe_1+Ye_2)\wedge
       ((aX+bY)e_1+(cX+d_0Y)e_2)\\
 &=\bigl(cX^2+(d_0-a)XY-bY^2\bigr)(e_1\wedge e_2).
\end{split}                                                     \tag{19}
\]
This is (16).
The coefficient recovery in (10) shows that its
vanishing is exactly \(c=b=0\), \(d_0=a\).
Thus its kernel is precisely the scalar matrix \(aI\).
Scalar inclusion is injective, since evaluation at
the first basis vector recovers \(a\).
Applying (16) to the matrix in (17) returns
\((\alpha,\beta,\gamma)\).
Applying (17) to (16) returns
\[
 \left[\begin{pmatrix}0&b\\c&d_0-a\end{pmatrix}\right]
      =[u-aI]=[u].
                                                               \tag{20}
\]
These are both inverse composites on the full
quotient. They prove surjectivity locally and
exactness of (15) as sheaves.

For an isomorphism \(g:E\to E'\), the precise
naturality identity is
\[
 F(gug^{-1})(gx)=(\bigwedge^2g)\,F(u)(x).
                                                               \tag{21}
\]
It follows directly by applying \(g\) to the two
wedge factors in (14).
The inverse identification uses \(g^{-1}\).
The local quotient inverses in (17) are unique
inverses of the intrinsic map \(F\), so (21) makes
them agree on overlaps and glue.
All the coefficient maps (16)--(20) commute with
ring homomorphisms; after base change they remain
the same mutually inverse maps. This also proves
the claimed base-change statement.

Alternation gives \(u(x)\wedge x=-x\wedge u(x)\).
Multiplication by \(-1\) on the target squares to
the identity, including in characteristic two,
and therefore supplies the exact comparison of
the two wedge orders.

We finish by computing the full tensor sequence.
For a rank-two free chart, the map
\[
 \iota:L\longrightarrow E\otimes E,\qquad
 e_1\wedge e_2\longmapsto
       e_1\otimes e_2-e_2\otimes e_1
\]
is injective: the coefficient of \(e_1\otimes e_2\)
recovers the source coefficient.
The symmetric quotient has basis \(e_1^2,e_1e_2,e_2^2\);
its kernel consists exactly of the multiples of that
alternating tensor. Thus
\[
 0\longrightarrow L\longrightarrow E\otimes E
    \longrightarrow\operatorname{Sym}^2(E)\longrightarrow0
                                                               \tag{22}
\]
is exact, with no division by two.
Tensoring by the line \(L^\vee\) preserves the
displayed local basis sequence.

Use the evaluation isomorphism
\(\operatorname{End}(E)\simeq E^\vee\otimes E\),
where \(\phi\otimes y\) sends \(x\) to \(\phi(x)y\).
Applying (13) to the first factor and moving the line
factor to the end gives an isomorphism
\[
 \Psi:\operatorname{End}(E)
       \xrightarrow{\ \sim\ }(E\otimes E)\otimes L^\vee .
\]
Its inverse on elementary tensors is the actual map
\[
 x\otimes y\otimes\ell
       \longmapsto\bigl(z\mapsto\ell(x\wedge z)y\bigr).
                                                               \tag{23}
\]
In the chosen basis, its value on \(u\) is
\[
\begin{split}
 \Psi(u)=(&b\,e_1\otimes e_1+d_0\,e_1\otimes e_2\\
          &-a\,e_2\otimes e_1-c\,e_2\otimes e_2)\otimes d^\vee.
\end{split}                                                     \tag{24}
\]
Applying (23) to these four terms gives respectively
the four entries of \(u\), proving the inverse
formula directly. In particular
\[
 \Psi(I)=(e_1\otimes e_2-e_2\otimes e_1)\otimes d^\vee.
                                                               \tag{25}
\]
This is exactly the image of \(d\otimes d^\vee=1\)
under the first map of (22) tensored by \(L^\vee\).

Taking the symmetric quotient in (24) gives
coefficients \((b,d_0-a,-c)\).
The symmetric square of (13) sends
\[
\begin{split}
 e_1^2\otimes d^\vee&\longmapsto(e_2^\vee)^2\otimes d,\\
 e_1e_2\otimes d^\vee&\longmapsto-\,e_1^\vee e_2^\vee\otimes d,\\
 e_2^2\otimes d^\vee&\longmapsto(e_1^\vee)^2\otimes d.
\end{split}                                                     \tag{26}
\]
This proves (18), and applying its coefficient map
twice fixes all three coefficients.
The composition of (24), the symmetric quotient
and (26) has coefficients
\[
 (-c,a-d_0,b)=-(c,d_0-a,-b).
                                                               \tag{27}
\]
By (19), these are precisely the coefficients of
\(u(x)\wedge x\).
All tensor maps in (22)--(26) are defined by
evaluation, the wedge and the specified permutation
of factors. Equations (23)--(27) give their inverses,
their scalar compatibility and their sign.

The other ordering of the endomorphism tensor gives
an explicit comparison with these formulas.
Write \(\widetilde q\) for the quotient of (22)
tensored by \(L^\vee\), and \(\widetilde\iota\) for
its scalar inclusion, using
\(L\otimes L^\vee\simeq\mathcal O_X\) by evaluation.
Let \(\tau\) exchange the two \(E\)-factors, fixing
\(L^\vee\), and put \(T=\tau\Psi\).
Then
\[
 \Psi=\tau T,\qquad
 \Psi^{-1}=T^{-1}\tau,\qquad
 \widetilde q\tau=\widetilde q,\qquad
 \tau\widetilde\iota=-\widetilde\iota .
\]
Every equality follows on the elementary tensors,
and \(\tau^2=I\) proves the stated inverse formulas.
Consequently \(T(I)=-\widetilde\iota(1)\), while
\(J\widetilde qT=J\widetilde q\Psi=-F\).
This computes both tensor-order conventions and the
actual map between them, with the same target sign.
\end{proof}

On scan~18 the boxed wedge order is
\(u(x)\wedge x\), while its retained coordinate
formula and reciprocal matrix have the coefficients
in (16)--(17).
Equations (26)--(27) identify the exact intervening
sign. For example, over \(\mathbb Z\), take
\[
 u=\begin{pmatrix}0&0\\1&0\end{pmatrix},\qquad x=e_1.
\]
Then \(x\wedge u(x)=e_1\wedge e_2\) and
\(u(x)\wedge x=-e_1\wedge e_2\).
The target map multiplying by \(-1\) carries one
to the other and is its own inverse.
The source's written request to check the sign is
therefore resolved with its value line retained.
\subsection{Source readings and comparisons}
\subsubsection*{The monomial table, the fixed coefficients and the étale locus}
\label{fnt:sf-fano}
The source is cote~84, physical page~4, folio~3
\citep{GrothCote84}.
The seven quadratic bases, seven quartic bases and
incidence table are retained through the explicit vector
and normal-vector assignments of
Theorem~\ref{fnt:thm-fano}.
The inverse indices recover the unique nonzero vector
or linear form. The transcription of the final list on scan~4 has
\(A'_1,B'_1,B'_0\) in the \(B_2\) row. A second reading
marks both subscripts \(1\) as doubtful
\citep[scan~4, S4 and R2]{IVK84135}.
The four-element bases higher on that page settle the
mathematical question. The first two spaces in the list
have zero \(u_3u_1\)-coordinate. Replacing their subscripts
by \(2\) gives the containments in (7), as observed by
Claude Opus 5.5 \citep[SA02-K84-01]{IVR84136}.
This decides the incidence without deciding the handwriting.

We denote the three coefficients of the displayed
relations by \(c_i\). When the opening coefficient
symbols are written \(e_i\), the precise renaming is
the polynomial-ring isomorphism
\[
 \mathbb Z[e_1,e_2,e_3]\longrightarrow
       \mathbb Z[c_1,c_2,c_3],\qquad e_i\longmapsto c_i,
\]
with inverse \(c_i\mapsto e_i\). Sending \(u_i\) to
\(u_i\) then identifies the corresponding presented
algebras after this coefficient change.
No inference about an uncertain letter is needed
for the multiplication calculation.

The source equates invertible coefficients with
etaleness in the lower tensor-product line.
The proof gives the exact diagonal map for
\(B_0\otimes B'_0\to A\), whose nontrivial coefficients
are \(c_2c_3,c_1c_3,c_1c_2\).
Their inverses prove the coefficient-unit criterion.
The discriminants of the original quadratic factors
are \(-4c_i\), which also require \(2\) to be a unit.
The manuscript's fixed-algebra descriptions are compared
by the actual inclusion
\[
 A_{K^\perp}\hookrightarrow A^K
   =A_{K^\perp}\oplus
        \bigoplus_{v\notin K^\perp}\operatorname{Ann}_R(2)m_v.
\]
Over \(\mathbb F_2\) with all \(c_i=1\), this formula
and the complete diagonal map compute the discrepancy,
the surviving multiplication isomorphism and the
non-etaleness.

\subsubsection*{The two actual maps out of the norm-one group}
\label{fnt:sf-norm}
The source is scan~6, folio~5
\citep{GrothCote84}.
The implication from \(N(v)=1\) to a representation
\(v=u\bar u^{-1}\) is written without a topology or
an etaleness qualification.
The lower diagram also displays the norm-one quotient
by \(\mu_2\) and the unit quotient by scalar units.
Theorem~\ref{fnt:thm-norm-quotient} supplies the exact
maps relating these assertions.

The norm is locally surjective in the fppf topology
by the finite free cover adjoining a square root of
a unit. Normalizing a unit by such a square root
constructs the inverse of
\[
 \alpha:T/\mu_2\longrightarrow U/\mathbb G_m .
\]
This proves the diagram's quotient isomorphism for
the stated arbitrary quadratic algebra.
The map on the second quotient induced by
\(u\mapsto u/\bar u\) composes with \(\alpha\) as
\[
 [v]\longmapsto v^2 .
\]
Thus the two source assertions have this explicit
morphism between them.

The étale splitting identifies \(h\) with
\((x,y)\mapsto(x/y,y/x)\), whose inverse on quotient
classes is \((t,t^{-1})\mapsto[(t,1)]\).
For the characteristic-two dual numbers, the
inverse coordinates
\[
 (a,t)\longleftrightarrow a(1+t\epsilon)
\]
identify \(T\) with \(\mu_2\times\mathbb G_a\).
Conjugation and its base changes are the identity;
both \(h\) and the indicated square map have constant
value \(1\). The nonzero coefficient of \(\epsilon\)
in \(1+\epsilon\) persists on a faithfully flat cover,
so the asserted unqualified preimage fails.
For the trial calculation on the same page, take
\(u^2+bu+c=0\). Multiplying \(v=\alpha+\beta u\) by
\(\alpha+\beta\bar u\) gives
\[
 N(v)=\alpha^2-b\alpha\beta+c\beta^2.
\]
Thus the coefficient of \(\beta^2\) is \(N(u)\), whatever the
sign of \(\beta\) in the trial. A coefficient of one requires
a further specialization for a polynomial identity
\citep[scan~6, S5]{IVK84135}.
The earlier substitution \(\bar u+\alpha\) preserves the trace
only if \(2\alpha=0\). Preserving the norm also requires
\(\alpha(\alpha+\operatorname{Tr}u)=0\). It is the trace
condition that immediately gives \(\alpha=0\) when \(2\)
is a unit.

\subsubsection*{The scalar target, the dual symbol and the value-line map}
\label{swf:sf-similarity}
The source is scans~9--12, folios~8--11
\citep{GrothCote84}.
They state the orbit-to-cyclic-submodule correspondence,
faithfulness, residual-fiber criterion and the canonical
evaluation into the dual value line.
Theorem~\ref{swf:thm-similarity} credits these source
assertions and proves the precise inverse maps.
The local-ring generator argument supplies the unit
relating two generators; faithfulness supplies uniqueness.
The split retraction and the residue-field obstruction
verify the universal-injectivity criterion.
The equality of the coefficient ideal and the ideal
generated by form values proves the marginal generation
criterion on scan~12.

Two enlarged views retain the literal source types.
The first display on scan~9 writes
\(\operatorname{Hom}(\Gamma^2(E),E)\), while the scalar
form discussion immediately uses
\(\operatorname{Sym}^2(E^\vee)\).
The scalar-target definition used in the theorem is
\[
 \operatorname{Quad}(E)=
       \operatorname{Hom}(\Gamma^2(E),\mathcal O_X).
\]
The relation to the printed target can be tested
by an actual split map. For \(E=\mathbb Q^2\),
projection onto the first coordinate gives
\[
\begin{split}
 \operatorname{Hom}(\Gamma^2(E),E)
    &\longrightarrow
       \operatorname{Hom}(\Gamma^2(E),\mathbb Q),\\
 (q_1,q_2)&\longmapsto q_1 .
\end{split}
\]
The map \(q\mapsto(q,0)\) is a section, and the
kernel is exactly the forms \((0,q)\).
Both coordinate projections and inclusions recover
the two summands. The source's subsequent scalar
evaluation is the target of this displayed projection.
Our scalar coefficient identification in the proof
is obtained by evaluation and the inverse coefficient
recovery formulas, with the value line expressly named.

The enlarged line in paragraph 1.3 on scan~10
writes \(\operatorname{Sym}^2(E)\) without a dual
decoration; scan~9 gives the dual expression.
In a chosen frame, the map \(e_i\mapsto e_i^\vee\)
and its inverse identify the two displayed symmetric
modules in coordinates.
The rank-two intrinsic comparison, including its
value-line twist, is instead the exact map proved in
Theorem~\ref{swf:thm-wedge}:
\[
 \operatorname{Sym}^2(E)\otimes L^\vee
    \longrightarrow\operatorname{Sym}^2(E^\vee)\otimes L,
 \qquad(A,B,C)\longmapsto(C,-B,A).
\]
Its inverse has the same formula.
These maps give the dual-symbol repair and the line factor; the two source expressions are not identified.
The overwritten margin on page~10 keeps its reading qualifications.

\subsubsection*{The scalar tensor, the determinant twist and the opposite sign}
\label{swf:sf-wedge-sign}
The source is scans~12, 13, 14 and~18, folios~11, 12, 13 and~17
\citep{GrothCote84}.
The determinant duality, the alternating-tensor
sequence and the scalar quotient are stated there.
Theorem~\ref{swf:thm-wedge} credits their mathematical
content and gives every inverse map.
In particular the scalar identity maps to
\[
 (e_1\otimes e_2-e_2\otimes e_1)\otimes
          (e_1\wedge e_2)^\vee ,
\]
which is exactly the alternating inclusion of the
unit in the twisted tensor sequence.

The boxed formula on scan~18 has wedge order
\(u(x)\wedge x\), followed by an explicit sign-check
remark. The retained coefficient row is
\((c,d-a,-b)\), and the displayed reciprocal matrix
has the same signs as that row.
The chapter proves that this row represents
\(x\wedge u(x)\). Compare the two readings of the sign
\citep[scan~18, R5]{IVK84135},
\citep[SA02-K84-02]{IVR84136}.
The symmetric quotient of the full tensor map has
coefficients \((b,d-a,-c)\); the determinant-duality
comparison sends them to
\[
 (-c,a-d,b)=-(c,d-a,-b).
\]
Thus target multiplication by \(-1\), with itself
as inverse, relates the two wedge orders exactly.
The integral matrix example in the chapter evaluates
both orders on the same vector and verifies the sign.
The source's marginal exponent qualifications on
scan~13 are preserved; the twist in the
chapter is established by its displayed tensor maps.

The proofs and derivations are by GPT-6 Astra (OpenAI), ChatGPT Pro mode; the quadratic discriminant and determinant-duality inputs they use keep their own credits.
\section{Cyclic quadratic actions and their value and discriminant lines}
\label{cwm:sec-cyclic-wedge-modules}

The homothety algebra on cote~84 scans~15--17 is obtained
from the scalar quotient of endomorphisms.  Its cyclic vectors, the
dual value line, and the determinant calculation on pages~18--19
are treated together here \citep{GrothCote84}.
We use the exact wedge quotient of
Theorem~\ref{swf:thm-wedge}, with the convention
\(F(u)(x)=x\wedge u(x)\).  The map multiplying the value line
by \(-1\), whose inverse is itself, gives the source's other wedge
order.  We retain that map in every comparison below.

Throughout, \(X\) is a locally ringed space with commutative
structure sheaf, \(E\) is locally free of rank two, and
\(L=\bigwedge^2E\).  The distinction between local generation and a specified generator
will matter on scans~15 and~17. For the two readings see
\citep[K84-01, S8--S11]{IVK84135} and
\citep[D17-6011--6012, 6023--6026 and 6028]{IVD80134}.
Local generation and local freeness over an
algebra sheaf below are taken on open subsets of \(X\).
A subbundle means an included locally free module with locally free
quotient.  The empty space satisfies these local assertions
vacuously.  On a zero-ring chart all the displayed maps are the
unique maps between zero modules; the same inverse identities hold.

\subsection{The algebra generated by a scalar and an endomorphism}
\label{cwm:case-generated-algebra}

Let \(A\subset\operatorname{End}(E)\) be an
\(\mathcal O_X\)-submodule containing \(\mathcal O_X I\).
The following three descriptions have the same local meaning:
\[
\begin{gathered}
 A/\mathcal O_X I\text{ is cyclic},\qquad
 A=\mathcal O_X I+\mathcal O_X u,\\
 A\text{ is generated by two sections}.
\end{gathered}                                                 \tag{1}
\]
A local generator of the quotient lifts locally to a section \(u\),
proving the first implication, and the middle description gives the
last.  Here is the inverse construction from two generators, without
assuming their independence.  On a free chart let
\(\ell(z)=z_{11}\), so \(\ell(I)=1\), and write
\(A=Ra+Rb\), \(I=ra+sb\).  Put \(x=\ell(a)\),
\(y=\ell(b)\).  The equation \(rx+sy=1\) covers the chart by
loci where \(x\) or \(y\) is invertible.  Where \(x\) is a unit,
set
\[
 u=b-yx^{-1}a.                                                 \tag{2}
\]
Then \(a=xI-xs u\) and \(b=yI+(1-ys)u\).  These equations,
together with (2), express each generating pair in the other pair
and show \(A=RI+Ru\).  Interchange \(a,b\) on the other chart.
This proves all three assertions in (1), with the local maps specified.

Write \(u=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\),
\(t=a+d\), and \(n=ad-bc\).  Multiplication of the four matrix
entries gives
\[
 u^2-tu+nI=0.                                                  \tag{3}
\]
For example its off-diagonal entries are
\(ab+bd-(a+d)b=0\) and \(ca+dc-(a+d)c=0\);
its diagonal entries are
\(a^2+bc-(a+d)a+ad-bc=0\) and
\(cb+d^2-(a+d)d+ad-bc=0\).
Consequently the submodule in (1) is a commutative unital subalgebra,
with the actual multiplication formula
\[
 (r+su)(r'+s'u)
   =(rr'-ss'n)+(rs'+sr'+ss't)u.                                \tag{4}
\]
There is a surjective algebra map
\[
 R[T]/(T^2-tT+n)\longrightarrow A,\qquad T\longmapsto u.         \tag{5}
\]
Division by the monic polynomial identifies its source, as a module,
with \(R\oplus RT\); its inverse sends \((r,s)\) to \(r+sT\).
Thus (5) is an isomorphism exactly when \(I,u\) are independent,
and in that case its inverse sends \(rI+su\) to \(r+sT\).
The closure formula (4) holds before imposing that independence.
It is the full Cayley--Hamilton argument indicated in the source
margin, with the multiplication and quotient maps printed explicitly.

\subsection{Primitive wedge forms and cyclic modules}

For a local generator \(u\) in (1), put
\[
 q_u(x)=x\wedge u(x)\in L.
\]
In a basis \(e_1,e_2\), with \(l=e_1\wedge e_2\), it has the
already proved coefficient formula
\[
 q_u(Xe_1+Ye_2)=\bigl(cX^2+(d-a)XY-bY^2\bigr)l.                \tag{6}
\]
The coefficient test below is also the argument of
\citep[P02]{IVSA02Wedge154} and
\citep[CL-SA02-706--708]{IVD80134}. In particular it works over
the two-element field. A line-valued form is called primitive when its values generate its
value line locally.  By the coefficient/value comparison in
Theorem~\ref{swf:thm-similarity}, this is precisely the unit-ideal
condition on the three coefficients of (6).

\begin{theorem}[The complete cyclic-action equivalence]
\label{cwm:thm-primitive-cyclic}
For a submodule \(A\) satisfying (1), the following seven conditions
are equivalent:
\begin{enumerate}
\item The local wedge form \(q_u\) is primitive.
\item Every residual endomorphism \(u(s)\) is nonscalar.
\item \(A\) is a rank-two subbundle of \(\operatorname{End}(E)\),
      containing the scalar line as a direct summand locally.
\item \(E\) is locally free of rank one as an \(A\)-module.
\item \(E\) is locally generated by one element as an \(A\)-module.
\item \(\operatorname{End}(E)\), with \(A\) acting on outputs,
      is locally free of rank two over \(A\).
\item The same left \(A\)-module \(\operatorname{End}(E)\)
      is locally generated by two elements.
\end{enumerate}
For a specified local section \(x\), on this locus the following
conditions are equivalent:
\[
\begin{split}
 Ax=E
 &\quad\Longleftrightarrow\quad
 c_x:A\longrightarrow E,\quad a\longmapsto ax,
       \text{ is an isomorphism}\\
 &\quad\Longleftrightarrow\quad (x,ux)\text{ is a basis of }E\\
 &\quad\Longleftrightarrow\quad q_u(x)\text{ generates }L.
\end{split}                                                     \tag{7}
\]
The last condition is also equivalent to the independence of
\(x(s),u(s)x(s)\) at every residual fiber of the open set in question.
All the included bundles, action maps and inverse maps in these
statements commute with arbitrary base change on this primitive locus.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{cwm:proof-primitive-cyclic}
By (6), the coefficient ideal is \((c,d-a,b)\).
Its image in a residue field is zero exactly when the matrix is
scalar there.  An ideal is the unit ideal exactly when it is contained
in no maximal ideal; stalkwise this proves the equivalence of the
first two conditions.

The same calculation supplies actual cyclic vectors.  Over a local
ring, a unit among \(c,-b\) makes \(e_1\) or \(e_2\), respectively,
a suitable vector.  When both are nonunits and \(d-a\) is a unit,
\[
 q_u(e_1+e_2)=(c+d-a-b)l
\]
is a basis of \(L\), since its coefficient is a unit plus an element
of the maximal ideal.  These choices persist on sufficiently small
open neighborhoods.  Therefore primitiveness gives a local \(x\)
with \(D_x=x\wedge ux\) a basis of \(L\).
The two explicit inverse maps are
\[
\begin{aligned}
 A&\longrightarrow E,& rI+su&\longmapsto rx+sux,\\
 E&\longrightarrow A,& y&\longmapsto
       \frac{y\wedge ux}{D_x}\,I+
       \frac{x\wedge y}{D_x}\,u .
\end{aligned}                                                     \tag{8}
\]
Division here denotes the unique coefficient of a vector in the
line basis \(D_x\).  The two coefficients in (8) take the values
\((1,0)\) on \(x\) and \((0,1)\) on \(ux\).
Thus both composites are the identity; in particular \(I,u\) are
independent and (5) is an isomorphism.  Since multiplication in \(A\)
is its action on \(E\), (8) is \(A\)-linear.
This proves condition~4 and all the basis implications in (7).

There is also a direct proof from a cyclic generator which does not
assume freeness of \(A\) in advance.  Suppose \(Ax=E\).
If \(a\in A\) satisfies \(ax=0\), then, for every \(b\in A\),
\(a(bx)=b(ax)=0\), using the commutativity proved in (4).
Consequently \(a\) annihilates all of \(E\) and is zero as an element
of the included algebra \(A\subset\operatorname{End}(E)\).
Hence the surjection \(c_x\) is injective.  Furthermore
\(x,ux\) generate the rank-two module \(E\).  Its two-by-two
coordinate matrix is surjective, so over every local ring its
residual determinant is nonzero and its determinant is a unit.
The adjugate divided by that determinant is its inverse.
Thus \(x,ux\) are a basis and (8) is again the inverse.
This proves condition~5 implies condition~1 and proves (7) for any
specified section satisfying its first condition.  Conditions~4
and~5 are now equivalent to the first two.
The residual assertion in (7) follows by taking the determinant
\(x\wedge ux\): a coefficient in a local ring is a unit precisely
when its residual image is nonzero.

We next give the bundle statement with its quotient maps.
Let \(W=\operatorname{Sym}^2(E^\vee)\otimes L\), and retain
\(F:\operatorname{End}(E)\to W\) from Theorem~\ref{swf:thm-wedge}.
Then
\[
 A=F^{-1}(\mathcal O_Xq_u),\qquad
 \operatorname{End}(E)/A\ \simeq\ W/\mathcal O_Xq_u.             \tag{9}
\]
The forward quotient map is \([z]\mapsto[F(z)]\).
On a free chart, an inverse sends the coefficient class
\([(\alpha,\beta,\gamma)]\) to
\[
 \left[\begin{pmatrix}0&-\gamma\\\alpha&\beta\end{pmatrix}\right]
       \pmod A .                                               \tag{10}
\]
Changing the representative by a multiple of \(q_u\) changes (10)
by that multiple of \(u\), up to a scalar matrix, so it leaves its
class unchanged.  The two composite identities are those of the
wedge quotient.  When \(q_u\) is primitive, its coefficient vector
is part of a basis locally: choose a unit coefficient, use that
coordinate to subtract multiples of the vector, and keep the other
two coordinate vectors.  These operations have inverse obtained by
adding back the same multiple.  Thus the quotient in (9) is locally
free of rank two.  The local basis \(I,u\) makes \(A\) rank two,
and the map extracting the coefficient of \(I\) splits its scalar
line.  This proves condition~3.
Conversely, under condition~3, the generating pair \(I,u\) is a
basis locally, because its map from \(\mathcal O_X^2\) onto the
rank-two bundle \(A\) is a surjection and hence has invertible
matrix locally.  The inclusion of \(A\) remains injective in each
residual fiber since its quotient is locally free.  Its two basis
images \(I,u(s)\) are therefore independent.  In particular
\(u(s)\) is nonscalar, which is condition~2.

For conditions~6 and~7, choose a local \(R\)-basis \(e_1,e_2\)
and a cyclic vector \(x\) with the inverse (8).  The required
left \(A\)-module isomorphism and its inverse are
\[
\begin{split}
 A^2&\longrightarrow\operatorname{End}_R(E),\\
 (a_1,a_2)&\longmapsto
     \bigl(y\mapsto e_1^\vee(y)a_1x+e_2^\vee(y)a_2x\bigr),\\
 f&\longmapsto
      \bigl(c_x^{-1}(f(e_1)),c_x^{-1}(f(e_2))\bigr).
\end{split}                                                     \tag{11}
\]
Evaluation on \(e_1,e_2\) verifies both composites, and acting by
\(a\in A\) on the outputs corresponds to multiplying both
coordinates by \(a\).  This proves~6, which implies~7.
If~7 holds but \(u(s)\) is scalar at a residue field \(k(s)\),
then the action of \(A\) on
\(\operatorname{End}_{k(s)}(E(s))\) factors through scalar
multiplication by \(k(s)\).  Its two supposed \(A\)-generators
would then span a vector space of dimension at most two.
This space actually has the four matrix units as a basis.
The contradiction proves~7 implies~2 and completes the equivalence.

Finally all the modules in (8)--(11) on this locus are locally free
and all included rows have the indicated local splittings.
For a ring map \(R\to S\), the action comparison is
\[
 (A\otimes_R S)\otimes_S(E\otimes_R S)
   \longrightarrow E\otimes_R S,
 \qquad (a\otimes s)(x\otimes t)=ax\otimes st.
\]
The endomorphism comparison sends \(f\otimes s\) to
\(x\otimes t\mapsto f(x)\otimes st\); its inverse expands the
matrix entries in a basis.  The wedge comparison sends
\((x\wedge y)\otimes st\) to
\((x\otimes s)\wedge(y\otimes t)\), with the reverse formula as
inverse.  These basis formulas verify both composites and commute
with restrictions.  They carry (8), (10) and (11) to the same
formulas over \(S\), including their inverse identities.
Thus the constructions glue and satisfy the asserted base change.
\end{proof}

\subsection{The dual value line and its transition maps}

Assume the equivalent conditions of
Theorem~\ref{cwm:thm-primitive-cyclic}, and put \(D=A/\mathcal O_XI\).
The included scalar form line is
\[
 \Delta=D\otimes L^\vee\longrightarrow
        \operatorname{Sym}^2(E^\vee),\qquad
 \bar a\otimes\lambda\longmapsto
        \bigl(x\mapsto\lambda(x\wedge a(x))\bigr).              \tag{12}
\]
Adding a scalar to \(a\) has no effect on (12).
The wedge-quotient inverse (17) of
Theorem~\ref{swf:thm-wedge} and the local frame of \(L\) recover
\(\bar a\otimes\lambda\) from its image.  Primitiveness makes
(12) an included line with locally free quotient, as in
Theorem~\ref{swf:thm-similarity}.

\begin{proposition}[The value line with its evaluation inverse]
\label{cwm:prop-value-line}
There are canonical inverse identifications
\[
 J=\Delta^\vee\simeq D^\vee\otimes L
                    \simeq\operatorname{Hom}(D,L),              \tag{13}
\]
and the associated value-line form is
\[
 Q:E\longrightarrow J,
 \qquad Q(x)(\bar a)=x\wedge a(x).                              \tag{14}
\]
For local frames \(d=\bar u\) of \(D\) and \(l\) of \(L\),
write \(q_u(x)=f_u(x)l\).  Then
\[
 Q(x)=f_u(x)d^\vee\otimes l.                                   \tag{15}
\]
For \(u'=rI+su\), \(s\) a unit, and \(l'=vl\), \(v\) a unit,
the exact frame changes are
\[
 f_{u'}^{\,l'}=(s/v)f_u^{\,l},\qquad
 (\bar u')^\vee\otimes l'=(v/s)(\bar u^\vee\otimes l).          \tag{16}
\]
Thus (15) defines the same global form.  These identifications are
natural under isomorphisms of the included action \(A\subset
\operatorname{End}(E)\) and under arbitrary base change.
The opposite wedge order is obtained by the value-line map \(-1\).
\end{proposition}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{cwm:proof-value-line}
The first map in (13) is most explicitly written in the direction
\[
 \Theta:D^\vee\otimes L\longrightarrow(D\otimes L^\vee)^\vee,
 \quad
 \Theta(\phi\otimes l)(d\otimes\lambda)=\phi(d)\lambda(l).
                                                               \tag{17}
\]
Its inverse, in frames \(d,l\), sends a functional \(z\) to
\[
 z(d\otimes l^\vee)\,d^\vee\otimes l.                          \tag{18}
\]
Evaluating (17) on \(d\otimes l^\vee\) proves both composite
identities.  Replacing the frames by \(sd,vl\) multiplies the
evaluation coefficient by \(s/v\) and the displayed tensor by
\(v/s\), so (18) is frame independent and glues.
The second map in (13) sends \(\phi\otimes l\) to
\(d\mapsto\phi(d)l\); its inverse sends \(h\) to
\(d^\vee\otimes h(d)\).  Changing the frame of \(D\) cancels
the two factors and verifies its independence and both inverses.

The functional (14) is well defined modulo scalars and linear in
\(\bar a\).  It is quadratic in \(x\): its scalar rule follows
from the two wedge factors, and its polarization is
\(x\wedge a(y)+y\wedge a(x)\), bilinear in \(x,y\).
Its evaluation against (12) is exactly the correspondence (4) of
Theorem~\ref{swf:thm-similarity}.  This proves (14)--(15).
The identity \(x\wedge(rI+su)x=s(x\wedge ux)\) gives (16).
Alternation gives \(a(x)\wedge x=-x\wedge a(x)\), and applying
\(-1\) twice is the identity.

For an isomorphism \(g:E\to E'\) conjugating \(A\) onto \(A'\),
let \(\bar g:D\to D'\) be its induced quotient map.
The line map on (13) is
\[
\begin{gathered}
 (\bar g^{-1})^\vee\otimes\bigwedge^2g:\\
 D^\vee\otimes L\longrightarrow(D')^\vee\otimes L'.
\end{gathered}                                                 \tag{19}
\]
Its inverse replaces \(g,\bar g\) by their inverses.
Evaluating on \(\overline{gag^{-1}}\) gives
\((gx)\wedge(gax)=(\bigwedge^2g)(x\wedge ax)\), which proves
that (19) carries \(Q(x)\) to \(Q'(gx)\).
Dualizing the corresponding line map in (12) gives exactly (19),
by (17).  The finite free tensor, dual and wedge comparisons in the
preceding proof carry (17)--(19) and their inverses to their scalar
extensions, so they also prove base change.
\end{proof}

Scan~16 gives both \(\Delta=D\otimes L^\vee\) and
\(\Delta^\vee=D^\vee\otimes L\).  The parenthesis at the start
of page~17 repeats the former expression for the latter line.
Equations (17)--(19) give the required dualization explicitly.
The following automorphism checks the significance of that variance.
Take \(E=\mathbb Q^2\) and let \(A\) be its diagonal algebra.
The automorphism \(g=2I\) acts trivially by conjugation on \(D\)
and acts by \(4\) on \(L\).  It therefore acts by \(1/4\) on
\(\Delta=D\otimes L^\vee\) and by \(4\) on \(J=D^\vee\otimes L\).
An equivariant linear map \(\Delta\to J\), given by a coefficient
\(c\in\mathbb Q\), must satisfy \(4c=c/4\); hence \(c=0\).
Thus an identification natural for these bundle automorphisms cannot
use the repeated expression.  Both spaces admit ordinary nonzero
linear identifications after choosing frames; (19) states the exact
naturality that those identifications do not supply in this example.

\subsection{Polar determinants and discriminant sections}

Let now \(J\) be any invertible module and \(Q:E\to J\) any
quadratic form.  Its polarization gives
\[
 B_Q:E\longrightarrow E^\vee\otimes J,
 \qquad B_Q(x)(y)=Q(x+y)-Q(x)-Q(y).                              \tag{20}
\]

\begin{proposition}[The discriminant line and the two sign conventions]
\label{cwm:prop-discriminant-line}
The determinant of (20) is a canonical section
\[
 D_Q\in J^{\otimes2}\otimes L^{\vee\otimes2}.
\]
Define \(\operatorname{Disc}(Q)=-D_Q\) in the same line.
For \(Q(Xe_1+Ye_2)=(\alpha X^2+\beta XY+\gamma Y^2)j\),
\(l=e_1\wedge e_2\), the exact formulas are
\[
\begin{split}
 D_Q&=(4\alpha\gamma-\beta^2)j^{\otimes2}\otimes l^{\vee\otimes2},\\
 \operatorname{Disc}(Q)&=(\beta^2-4\alpha\gamma)
                 j^{\otimes2}\otimes l^{\vee\otimes2}.
\end{split}                                                     \tag{21}
\]
These sections are natural under isomorphisms of the source and
value line and commute with arbitrary base change.
For the determinant-valued wedge form \(q_u(x)=x\wedge u(x)\),
the evaluation identification \(L^{\otimes2}\otimes
L^{\vee\otimes2}\simeq\mathcal O_X\) gives
\[
\begin{split}
 \operatorname{Disc}(q_u)&=(\operatorname{tr}u)^2-4\det u,\\
 D_{q_u}&=-\bigl((\operatorname{tr}u)^2-4\det u\bigr).
\end{split}                                                     \tag{22}
\]
Both equations have the same values for the opposite wedge order.
For (14), its discriminant line is canonically \(D^{\vee\otimes2}\),
and in the frame \(d=\bar u\) its discriminant section is
\[
 \operatorname{Disc}(Q)=
       \bigl((\operatorname{tr}u)^2-4\det u\bigr)d^{\vee\otimes2}.
                                                               \tag{23}
\]
\end{proposition}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{cwm:proof-discriminant-line}
Taking exterior squares in (20) gives
\[
 L\longrightarrow\bigwedge^2(E^\vee\otimes J)
       \simeq L^\vee\otimes J^{\otimes2}.                       \tag{24}
\]
We specify all the line identifications in this formula.
The middle comparison sends
\((\phi\otimes j)\wedge(\psi\otimes j')\) to
\((\phi\wedge\psi)\otimes(j\otimes j')\).
In a frame \(j\) its inverse sends
\((\phi\wedge\psi)\otimes j^{\otimes2}\) to
\((\phi\otimes j)\wedge(\psi\otimes j)\); multilinearity in a
line verifies frame independence.  The identification
\(\bigwedge^2E^\vee\simeq L^\vee\) evaluates
\(\phi\wedge\psi\) on \(x\wedge y\) as
\(\phi(x)\psi(y)-\phi(y)\psi(x)\).  Its inverse in a basis
sends \(\lambda\in L^\vee\) to
\(\lambda(e_1\wedge e_2)e_1^\vee\wedge e_2^\vee\).
Both composites fix the basis elements and therefore every section.
Finally a map from the line \(L\) to \(L^\vee\otimes J^2\)
corresponds to its tensor in \(J^2\otimes L^{\vee2}\) by
\(h\mapsto h(l)\otimes l^\vee\), with the indicated permutation
of line factors.  Its inverse contracts the last dual factor with
an input from \(L\).  The factors introduced by replacing \(l\)
by a unit multiple cancel.  These are the maps and inverses defining
\(D_Q\) intrinsically.

In the chosen frames, (20) has matrix
\[
 \begin{pmatrix}2\alpha&\beta\\\beta&2\gamma\end{pmatrix}
\]
with its value-line factor \(j\).  Its determinant is
\(4\alpha\gamma-\beta^2\), proving (21) in every characteristic.
Multiplication by \(-1\) is an involutive automorphism of the
line in (21), and relates the two stated conventions.

For a frame change \((e'_1,e'_2)=(e_1,e_2)P\), \(j'=vj\), the
new coefficient polynomial is \(v^{-1}Q(P(X,Y))\).
The matrix of its polarization is \(v^{-1}P^tB_QP\).
The two-by-two determinant multiplication identity therefore gives
\[
 4\alpha'\gamma'-(\beta')^2
       =v^{-2}(\det P)^2(4\alpha\gamma-\beta^2).                \tag{25}
\]
The corresponding line frame changes by
\[
 (j')^2\otimes(l')^{\vee2}
       =v^2(\det P)^{-2}j^2\otimes l^{\vee2},                   \tag{26}
\]
so the tensor is unchanged.  Replacing \(P,v\) by \(P^{-1},v^{-1}\)
verifies the reverse change.  The determinant multiplication used
here is the polynomial identity obtained by expanding the four
entries of two two-by-two matrices; it requires neither division by
two nor an assumption on the characteristic.

More intrinsically, for isomorphisms \(g:E\to E'\), \(h:J\to J'\)
with \(Q'g=hQ\), the line map transporting both sections is
\[
\begin{gathered}
 h^{\otimes2}\otimes
   \bigl((\bigwedge^2g^{-1})^\vee\bigr)^{\otimes2}:\\
 J^{\otimes2}\otimes L^{\vee\otimes2}
       \longrightarrow (J')^{\otimes2}\otimes(L')^{\vee\otimes2}.
\end{gathered}
                                                               \tag{27}
\]
The inverse uses \(g^{-1},h^{-1}\).  Polarizing \(Q'g=hQ\) and
taking determinants proves that (27) carries \(D_Q\) to \(D_{Q'}\).
It also carries their negatives accordingly.  The local free
comparisons for tensor products, exterior squares and duals send
(20), (24) and their inverse identifications to the identical formulas
after a ring homomorphism.  In a basis their reverse maps recover
the same coefficients.  Thus (25)--(27) also prove arbitrary base
change and gluing.

For \(u=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\),
substitute \((\alpha,\beta,\gamma)=(c,d-a,-b)\) from (6).
Then
\[
 \beta^2-4\alpha\gamma=(d-a)^2+4bc
           =(a+d)^2-4(ad-bc),                                 \tag{28}
\]
which is (22).  The evaluation of \(L^2\otimes L^{\vee2}\) sends
\(l^2\otimes(l^\vee)^2\) to \(1\), with inverse sending \(1\)
to that tensor.  Its independence of the frame follows by cancelling
the square of its unit change.  Negating all three coefficients in
(28) leaves both determinant and discriminant unchanged, proving the
assertion for the opposite wedge order.

For \(J=D^\vee\otimes L\), the required contraction is
\[
\begin{split}
 (D^\vee\otimes L)^{\otimes2}\otimes L^{\vee\otimes2}
     &\longrightarrow D^{\vee\otimes2},\\
 (\phi\otimes l)\otimes(\psi\otimes m)\otimes\lambda\otimes\mu
     &\longmapsto\lambda(l)\mu(m)(\phi\otimes\psi).
\end{split}                                                     \tag{29}
\]
In a line frame \(l\), its inverse sends \(\phi\otimes\psi\) to
\((\phi\otimes l)\otimes(\psi\otimes l)\otimes(l^\vee)^2\).
Evaluation verifies both composites and the unit factors cancel on
changing \(l\).  Apply (29) to (15) and (28) to obtain (23).
For the alternative algebra generator \(u'=rI+su\), direct expansion
gives
\[
\begin{split}
 \operatorname{tr}(u')&=2r+s\operatorname{tr}(u),\\
 \det(u')&=r^2+rs\operatorname{tr}(u)+s^2\det(u),\\
 (\operatorname{tr}u')^2-4\det(u')
       &=s^2\bigl((\operatorname{tr}u)^2-4\det(u)\bigr).
\end{split}                                                     \tag{30}
\]
Since \((\bar u')^{\vee2}=s^{-2}\bar u^{\vee2}\), equations
(23) and (30) define the same section.  This proves every stated
line and generator comparison.
\end{proof}

For the two targets on scan~19 compare
\citep[K84-02, D19]{IVK84135} and
\citep[D17-6042 and CL-SA02-709]{IVD80134}.
The boxed formula on scan~19 is consistent with (22)
when its quadratic-form symbol denotes the determinant of the polar
form.  Its explicit construction by (24) determines that convention.
The standard coefficient discriminant in (21) is related to it by
the displayed value-line automorphism \(-1\).  The determinant
construction also fixes the dual exponent of \(L\), despite the
preliminary target and the overwritten value-line letters on that
page.  Their literal source readings are given in
Section~\ref{cwm:sf-discriminant-line}.
\subsection{Source readings and comparisons}
\subsubsection*{Grothendieck: local generation and Cayley--Hamilton}
\label{cwm:sf-generated-algebra}
Cote~84 scan~15, manuscript/archive sheet~14, states the
three generation conditions and explains closure under
multiplication by the rank-two Cayley--Hamilton equation in its
margin \citep{GrothCote84}.
The quotient is by the one scalar line \(\mathcal O_X 1_E\).
The extra slash in the first description supplies no further
quotient. Part (a) of the lemma omits the locality explicit in
the surrounding paragraph and in (a$'$) and (b).
A single global generator would be stronger. For example, on
\(\mathbb P^1_k\) let \(E=A=\mathcal O\oplus\mathcal O(-1)\)
with square-zero second summand and the regular action.
Evaluation at \(1\) splits the inclusion of \(A\) in
\(\operatorname{End}(E)\). Its quotient by scalars is
\(\mathcal O(-1)\), which has no nonzero global section.
The paragraph on p.~\pageref{cwm:case-generated-algebra} prints that
argument, the exact generator substitutions, and the algebra map
from the monic quadratic quotient.  Independence of the two
module generators is required only for that quotient map to be
an isomorphism.  The final adjective after the source's commutative-ring phrase is uncertain; its intended
unital claim is proved by the included identity itself.

The source statement and Cayley--Hamilton method
are credited to Grothendieck; the explicit exposition and the inverse-map completion are given here.

\subsubsection*{Grothendieck: the primitive and cyclic criteria}
\label{cwm:sf-primitive-cyclic}
Cote~84 scan~16, folio~15, lists the residual nonscalar,
rank-two subbundle, invertible-module, cyclic-module and left
endomorphism-module conditions. Scan~17, folio~16,
lists the test for a specified generating vector.  Physical
page~18, folio~17, gives the wedge coefficients
\citep{GrothCote84}.
Theorem~\ref{cwm:thm-primitive-cyclic} proves every listed local
module criterion and supplies the actual inverse maps.  It uses
the included algebra \(A\subset\operatorname{End}(E)\) and the
primitive locus exactly as stated, in all characteristics.
The local two-generation phrase on page~16 has a mark after the abbreviation for locality. Its force is uncertain. The proof here supplies the complete implication by the residual
four-dimensional endomorphism space.

On page~17 the comparison sign between the provisional algebra
letter and \(A_\Sigma\) is not resolved from the source image.
The theorem here uses the canonical included algebra constructed
from the scalar quotient, and attributes no assertion to an
unspecified enlargement.  The variable in the scalar test may be read as \(u\), where the surrounding paragraph concerns \(x\); the test here is on \(Q(x)\). At a point \(s\) it says
\(Q(x)(s)\ne0\). Nonvanishing of the form somewhere on
each fibre would test primitivity alone. For instance \(XY\)
is primitive but vanishes at \((1,0)\), which cannot be a
cyclic vector for that action.  This small glyph is not counted as a further error in the source.  The separate dual-line parenthesis is
handled on p.~\pageref{cwm:sf-value-line}.

Grothendieck receives credit for the complete listed equivalence; the proofs, cyclic bases, quotient inverses and arbitrary-base-change maps are given here.

\subsubsection*{Grothendieck: the dual line repeated without dualization}
\label{cwm:sf-value-line}
At the bottom of scan~16, folio~15, the original gives
\(\Delta=(A/\mathcal O)\otimes L^\vee\) and then
\(\Delta^\vee=(A/\mathcal O)^\vee\otimes L\).
At the start of scan~17, folio~16, its displayed value
line is \(\Delta^\vee=\Delta'\), but the following parenthesis
repeats \((A/\mathcal O)\otimes L^\vee\)
\citep{GrothCote84}.
The earlier comparison with the image also reads the repeated
expression here. The two lines are distinguished in
\citep[K84-01, S10]{IVK84135}.

Proposition~\ref{cwm:prop-value-line} gives the evaluation map,
its coevaluation inverse, the generator transitions and the exact
naturality identity.  The diagonal-algebra example proves the
specific obstruction to a natural identification with the repeated
expression: the bundle automorphism \(2I\) acts by \(1/4\) and
\(4\) on the two displayed lines.  No claim excluding chosen
noncanonical linear isomorphisms is made.  The separate wedge sign
is carried by the target map \(-1\), with inverse itself, using
Theorem~\ref{swf:thm-wedge}.

  Grothendieck's correct dualization on page~16 is credited explicitly; the inverse maps and the precise equivariance obstruction are given here.

\subsubsection*{Grothendieck: the polar determinant and its value line}
\label{cwm:sf-discriminant-line}
Scan~19 of cote~84, manuscript/archive sheet~18, first
boxes the endomorphism discriminant as minus the quadratic-form
symbol, and immediately emphasizes the minus sign.  It then
defines that quadratic-form symbol by the exterior square of the
polarization map \citep{GrothCote84}.
With that construction, the symbol is \(D_Q\) in
Proposition~\ref{cwm:prop-discriminant-line}; its boxed minus sign
is exactly (22) there.  The coefficient convention
\(\beta^2-4\alpha\gamma\) is related to it by the proved line
map \(-1\).  Neither convention changes under reversing the
wedge order, since both coefficients enter quadratically.

The preliminary target displays
\(L^{\otimes2}\) without the dual mark.  In the subsequent
exterior-square calculation, the image of \(\det E=L\) lies in
\(\det(E^\vee)\otimes(\Delta')^2\), and the final first factor
is visibly \(L^{\vee\otimes2}\).  Value-line letters are
successively overwritten, a surviving \(M\) remains inside
\(\operatorname{Hom}(E,M)\), and the final second factor resembles
\(L'\); the grouped expression identifies the intended squared
value-line twist.  These literal letter uncertainties are retained.
We denote the value line consistently by \(J\) and prove the maps and inverses into
\(J^{\otimes2}\otimes L^{\vee\otimes2}\), without inferring an
extra trivialization from the overwritten glyphs.

  Grothendieck is credited for the
polar-determinant construction.  The complete contraction inverses, naturality, arbitrary base change, and the resulting \((A/\mathcal O)^{\vee\otimes2}\) section are given here.

\section{The algebra of a binary form and its affine generator changes}
\label{cfa:sec-canonical-form-algebra}

We construct the algebra indicated on cote~84 physical
pages~20--23 and supply the general frame calculation
postponed at the beginning of scan~24
\citep{GrothCote84}. For the construction, including the zero
form and the question about changes of basis, compare
\citep[D17-6030--6032 and CL-SA02-710--711]{IVD80134}.
We use the scalar-wedge quotient, with its proved inverse,
from Theorem~\ref{swf:thm-wedge}. All constructions in this
section are over an arbitrary scheme \(X\).

Let \(E\) be finite locally free of rank two and let \(J\)
be invertible. Put \(L=\det E\) and
\(\Lambda=J^\vee\otimes L\).
For a quadratic map \(q:E\to J\), define
\[
 \delta:\Lambda\longrightarrow\operatorname{End}(E)/\mathcal O_X,
 \qquad
 F(\delta(\lambda))(x)=\lambda(q(x)),\qquad
 F([u])(x)=x\wedge u(x).
                                                               \tag{1}
\]
Here \(\lambda\) denotes the corresponding homomorphism
\(J\to L\). Define the pullback module and its action by
\[
\begin{split}
 A_q&=\{(u,\lambda)\in\operatorname{End}(E)\oplus\Lambda:
                      [u]=\delta(\lambda)\},\\
 \rho(u,\lambda)&=u,\qquad 1=(I_E,0).
\end{split}                                                     \tag{2}
\]
The quotient coordinate in (2) gives an exact sequence
\[
 0\longrightarrow\mathcal O_X
 \xrightarrow{r\mapsto(rI_E,0)} A_q
 \xrightarrow{(u,\lambda)\mapsto\lambda}\Lambda
 \longrightarrow0.                                             \tag{3}
\]
Local lifts exist because \(\operatorname{End}(E)\to
\operatorname{End}(E)/\mathcal O_X\) is locally split.
Thus \(A_q\) is locally free of rank two and its unit
section is primitive.

\begin{theorem}[Canonical algebra, traceable action and its kernel]
\label{cfa:thm-canonical-algebra}
There is a unique quadratic algebra structure on \(A_q\)
with unit \(1\) and norm \(N=\det\rho\).
For frames \(e_1,e_2\) of \(E\) and \(j\) of \(J\), write
\[
\begin{gathered}
 q(Xe_1+Ye_2)=(\alpha X^2+\beta XY+\gamma Y^2)j,\qquad
 \ell=j^\vee\otimes(e_1\wedge e_2),\\
 C=\begin{pmatrix}0&-\gamma\\\alpha&\beta\end{pmatrix},
 \qquad U=(C,\ell).
\end{gathered}
\]
Then \(1,U\) is a basis and
\[
 A_q=\mathcal O_X[U]/(U^2-\beta U+\alpha\gamma),
 \qquad \rho(U)=C.                                               \tag{4}
\]
The map \(\rho\) is an algebra homomorphism. It carries
the norm, regular trace and conjugation to determinant,
matrix trace and matrix adjugation. In particular \(E\)
is a traceable \(A_q\)-module: its action trace equals
the trace of the regular \(A_q\)-module.

The quotient coordinate induces the isomorphism
\[
 \ker\rho\xrightarrow{\sim}\ker\delta,\qquad
 (0,\lambda)\longmapsto\lambda,                                  \tag{5}
\]
whose inverse is \(\lambda\mapsto(0,\lambda)\).
On the displayed chart,
\[
 \ker\rho=\operatorname{Ann}(\alpha,\beta,\gamma)\,U.              \tag{6}
\]
The action is universally injective exactly on the
primitive locus \((\alpha,\beta,\gamma)=\mathcal O_X\).
For the zero form, the inverse maps
\[
 (r,\lambda)\longmapsto(rI_E,\lambda),\qquad
 (u,\lambda)\longmapsto(r,\lambda)\quad(u=rI_E)
                                                               \tag{7}
\]
identify \(A_0\) with \(\mathcal O_X\oplus\Lambda\), with
\[
 (r,\lambda)(s,\mu)=(rs,r\mu+s\lambda),\qquad
 \rho(r,\lambda)=rI_E,\qquad \ker\rho=\Lambda.
                                                               \tag{8}
\]
The algebra, its action, the displayed zero-form
identification and the coordinate identities commute
with arbitrary base change. The kernel formulas describe
the kernel over each resulting base.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{cfa:proof-canonical-algebra}
We first prove the unit-and-norm reconstruction used in
the statement. Let \(B\) be a rank-two module with a
primitive section \(1\), and let \(N:B\to\mathcal O_X\)
be quadratic with \(N(1)=1\). Locally choose a basis
\(1,u\). Write \(B_N(x,y)=N(x+y)-N(x)-N(y)\) and put
\[
 t=B_N(1,u),\qquad n=N(u).
\]
The quadratic identity gives
\[
 N(a+bu)=a^2+abt+b^2n.                                          \tag{9}
\]
On this module define the product by
\(u^2=tu-n\), with \(1\) as unit. This is the associative
commutative algebra \(\mathcal O_X[T]/(T^2-tT+n)\),
identified with the given module by \(T\mapsto u\).
Multiplication by \(a+bu\), in the basis \(1,u\), has matrix
\[
 \begin{pmatrix}a&-bn\\b&a+bt\end{pmatrix}.
                                                               \tag{10}
\]
Its determinant is (9). Conversely, any unital algebra
product on the module is determined by \(u^2=t_0u-n_0\).
Formula (10), with \(t_0,n_0\), shows that its norm
has coefficients \(1,t_0,n_0\). Equality with \(N\)
forces \(n_0=N(u)=n\) and
\(t_0=N(1+u)-N(1)-N(u)=t\).
This proves uniqueness without using division by two.

For another basis \(1,u'\), write \(u'=r+su\), where
\(s\) is a unit. The quadratic identity yields
\[
 t'=2r+st,\qquad n'=r^2+rst+s^2n.
                                                               \tag{11}
\]
The assignment \(u'\mapsto r+su\) sends
\((u')^2-t'u'+n'\) to \(s^2(u^2-tu+n)\).
It has inverse \(u\mapsto s^{-1}(u'-r)\).
Both composites fix \(1\) and their respective second
basis vector. These maps are the actual identity on
the underlying given module in its two bases. Hence
their composites on triple overlaps are identities,
and the local products glue. This proves reconstruction
and uniqueness globally.

For (2), a direct wedge computation gives
\[
 x\wedge Cx=(\alpha X^2+\beta XY+\gamma Y^2)
                    (e_1\wedge e_2).
                                                               \tag{12}
\]
Thus \([C]=\delta(\ell)\). Every element of the pullback
has a unique expression \(r1+sU\): its quotient
coordinate specifies \(s\), and the difference has
scalar endomorphism coordinate. The norm in (2) is
\[
 \det(rI+sC)=r^2+rs\beta+s^2\alpha\gamma.                         \tag{13}
\]
Reconstruction gives (4).
Direct multiplication gives \(C^2=\beta C-\alpha\gamma I\);
therefore \(\rho\) respects the relation and is an
algebra homomorphism. The regular multiplication and
action matrices are respectively
\[
 \begin{pmatrix}r&-s\alpha\gamma\\s&r+s\beta\end{pmatrix},
 \qquad
 \begin{pmatrix}r&-s\gamma\\s\alpha&r+s\beta\end{pmatrix}.
                                                               \tag{14}
\]
They have the same trace \(2r+s\beta\) and determinant
(13). Their conjugations are trace minus the original
element or matrix. In particular
\(\rho(\overline a)=\operatorname{Tr}(a)I-\rho(a)
 =\operatorname{adj}(\rho(a))\).

Formula (5) follows from the defining pullback equality:
\((0,\lambda)\) belongs to \(A_q\) precisely when
\(\delta(\lambda)=0\). Its two indicated composites
are identities. In (14), a zero action matrix forces
\(r=0\) and
\(\alpha s=\beta s=\gamma s=0\), proving (6).

On a primitive chart choose \(h_\alpha,h_\beta,h_\gamma\)
with \(h_\alpha\alpha+h_\beta\beta+h_\gamma\gamma=1\).
An explicit left inverse to \(\rho\) as a module map is
\[
 \begin{pmatrix}a&b\\c&d\end{pmatrix}
 \longmapsto
 a\,1+\bigl(h_\alpha c+h_\beta(d-a)-h_\gamma b\bigr)U.
                                                               \tag{15}
\]
Substitution of the action matrix (14) gives \(r1+sU\).
The same substitution works after every base change.
Conversely, a proper coefficient ideal is contained
in a maximal ideal. In its residue field the vector
\(U\) is a nonzero basis vector of the pulled-back
rank-two algebra and its action matrix is zero.
This proves the exact universal-injectivity criterion.

For \(q=0\), the map \(\delta\) is zero, so the two
maps (7) are well-defined inverse module maps.
Locally (4) has \(\alpha=\beta=\gamma=0\), so the
second summand has square zero. The local formula
is exactly (8), and it is independent of the frame
of \(\Lambda\). In particular the quotient to the
image of the action is the actual projection
\((r,\lambda)\mapsto r\); its section is
\(r\mapsto(r,0)\), and its kernel is the second summand.
The base-change map for the algebra is
\[
 S\otimes_R A_q\longrightarrow A_{q_S},\qquad
 s\otimes(u,\lambda)\longmapsto(su_S,s\lambda_S).
\]
In the displayed bases its inverse sends
\(r+sU_S\) to \(r\otimes1+s\otimes U\).
The polynomial identities show that these maps are
inverse algebra maps and preserve the action.
The kernel after this change is given by the same
calculation (6) over \(S\).
For example, over \(\mathbb Z\) with \(q=2X^2\),
the algebra is \(\mathbb Z[U]/U^2\) and
\(\rho(U)=\begin{pmatrix}0&0\\2&0\end{pmatrix}\), so
\(\ker\rho=0\). Over \(\mathbb F_2\), the action
kernel is \(\mathbb F_2U\). The natural comparison
\[
 \mathbb F_2\otimes_{\mathbb Z}\ker\rho
 \longrightarrow\ker\rho_{\mathbb F_2}
\]
is the zero map from \(0\) to \(\mathbb F_2U\),
with cokernel \(\mathbb F_2U\).
This explicitly specifies the behavior of the kernel
alongside the algebra base-change isomorphism.
The zero-form inverse maps (7) commute with base
change directly, completing the proof.
\end{proof}

\subsection{The frame calculation in full}

\begin{theorem}[Affine generator transition]
\label{cfa:thm-frame-change}
On a free chart change the frames by
\[
 \begin{gathered}
 (e'_1,e'_2)=(e_1,e_2)g,\qquad
 g=\begin{pmatrix}p&q_0\\r&s\end{pmatrix},\\
 D=ps-q_0r\in R^\times,\qquad j'=v j,\quad v\in R^\times .
 \end{gathered}
\]
The new form coefficients are
\[
\begin{aligned}
 \alpha'&=v^{-1}(\alpha p^2+\beta pr+\gamma r^2),\\
 \beta'&=v^{-1}(2\alpha p q_0+\beta(ps+q_0r)+2\gamma rs),\\
 \gamma'&=v^{-1}(\alpha q_0^2+\beta q_0s+\gamma s^2).
\end{aligned}                                                    \tag{16}
\]
Put
\[
 k=D/v,\qquad h=v^{-1}(\alpha p q_0+\beta q_0r+\gamma rs).
                                                               \tag{17}
\]
The exact algebra maps between the two presentations are
\[
 U'\longmapsto h+kU,\qquad
 U\longmapsto k^{-1}(U'-h).                                      \tag{18}
\]
They are inverse, preserve norms and actions, and
satisfy the frame cocycle. In particular
\[
\begin{gathered}
 gC'g^{-1}=hI+kC,\qquad \beta'=2h+k\beta,\\
 \alpha'\gamma'=h^2+hk\beta+k^2\alpha\gamma.
\end{gathered}                                                    \tag{19}
\]
They commute with arbitrary base change.
For multiplication of the form by a unit \(a\),
the corresponding algebra isomorphism and inverse are
\[
 A_{aq}\longrightarrow A_q,\quad U_{aq}\longmapsto aU_q,
 \qquad U_q\longmapsto a^{-1}U_{aq}.                            \tag{20}
\]
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{cfa:proof-frame-change}
Substitution of
\((X,Y)=(pX'+q_0Y',rX'+sY')\) in the form, followed
by \(j=v^{-1}j'\), proves (16). Also
\(\ell'=k\ell\). Naturality of the wedge expression gives
\[
 F(gC'g^{-1})(x)=kF(C)(x).
\]
The kernel of \(F\) consists precisely of the scalar
matrices, by its already proved exact sequence.
Thus \(gC'g^{-1}-kC\) is scalar. Its upper left entry is
\[
 D^{-1}(q_0s\alpha'+pr\gamma'-q_0r\beta').
                                                               \tag{21}
\]
Inserting (16), the coefficient of \(\alpha\) in
the numerator before the factor \(v^{-1}\) is
\(p q_0(ps-q_0r)\); that of \(\beta\) is
\(q_0r(ps-q_0r)\); and that of \(\gamma\) is
\(rs(ps-q_0r)\). Thus (21) equals \(h\).
This proves the matrix identity in (19) entrywise,
using the scalar-kernel calculation for its other
three entries. Taking trace and determinant proves
the remaining two identities in (19).

Substitute \(h+kU\) for \(U'\) in the new relation:
\[
\begin{split}
 &(h+kU)^2-\beta'(h+kU)+\alpha'\gamma'\\
 &\hspace{25mm}=k^2(U^2-\beta U+\alpha\gamma).
\end{split}                                                     \tag{22}
\]
Since \(k\) is a unit, the inverse substitution in (18)
also respects the relation. The two composites fix the
unit and the generator. The determinant identity
in (19) proves norm compatibility, and the matrix
identity proves action compatibility.

We verify gluing without assuming that \(\rho\) is
injective. In pullback coordinates the actual change
is conjugation of the endomorphism coordinate by \(g\)
and multiplication of the line coordinate by \(k\).
Its inverse uses \(g^{-1}\) and \(k^{-1}\).
Under two successive changes these maps compose as
\[
 u''\longmapsto g_1g_2u''(g_1g_2)^{-1},
 \qquad \lambda''\longmapsto k_1k_2\lambda''.
\]
These are precisely the changes for the composite
frames. Both pullback coordinates agree, which proves
the cocycle even when the action has a nonzero kernel.
In terms of generators this equality says
\[
 k_{12}=k_1k_2,\qquad h_{12}=h_2+k_2h_1
\]
when the second affine substitution is
\(U''=h_2+k_2U'\). These are identities for the actual
basis vectors, not deductions from their images alone.

For rescaling, \(C_{aq}=aC_q\). The pullback map is
\((u,\lambda)\mapsto(u,a\lambda)\), where the source
uses \(\delta_{aq}=a\delta_q\). It sends the generator
to \(aU_q\) and has inverse with \(a^{-1}\); this proves
(20). The same formula defines a map for each scalar
\(a\), although invertibility was used for its inverse.
Its exact behavior at scalar zero can be seen over
\(\mathbb Z\) with \(q=X^2+Y^2\):
\[
\begin{gathered}
 A_0=\mathbb Z[\epsilon]/(\epsilon^2),\qquad
 A_q=\mathbb Z[U]/(U^2+1),\\
 A_0\longrightarrow A_q,\qquad r+s\epsilon\longmapsto r.
\end{gathered}
\]
The kernel is \(\mathbb Z\epsilon\), the image is the
scalar copy of \(\mathbb Z\), and the inverse of that
image identification is \(r\mapsto r\).
Finally all displayed formulas are integral polynomial
identities with only \(D,v,a\) inverted where specified.
They therefore prove the asserted base-change
compatibilities.
\end{proof}
\section{Primitive forms, invertible modules and norm frames}
\label{pfe:sec-primitive-form-equivalence}

We give the inverse constructions in the recapitulatory
statement on cote~84 scans~24--25, and then
examine the torsor assertion on scans~26--27
\citep{GrothCote84}.
The primitive correspondence is also Theorem~1.5 of
Wood's \emph{Gauss composition over an arbitrary base};
the local construction and primitive proof are in
Sections~2 and~2.1 of the text
\citep{Wood2011GaussC7}.
We specify below the determinant duality and the
generator change relating her formulas to ours.

\subsection{The two functors and their inverse identifications}

Let \(\mathcal F(X)\) be the groupoid of triples
\((E,J,q)\), where \(E\) has rank two, \(J\) is
invertible, and the values of the quadratic map
\(q:E\to J\) generate \(J\).
A morphism is a pair of isomorphisms
\((g:E\to E',j_0:J\to J')\) with \(q'g=j_0q\).
Let \(\mathcal M(X)\) have objects \((A,M)\), with
\(A\) a finite locally free quadratic algebra and
\(M\) an invertible \(A\)-module. A morphism
\((f,g):(A,M)\to(A',M')\) consists of an algebra
isomorphism \(f\) and an isomorphism \(g\) satisfying
\(g(am)=f(a)g(m)\).

\begin{theorem}[Primitive form and invertible-module equivalence]
\label{pfe:thm-equivalence}
The assignments
\[
\begin{aligned}
 \mathcal F(X)&\longrightarrow\mathcal M(X),
       &(E,J,q)&\longmapsto(A_q,E),\\
 \mathcal M(X)&\longrightarrow\mathcal F(X),
       &(A,M)&\longmapsto(M,J_M,q_M),\\
 J_M&=\det_{\mathcal O_X}M\otimes
                    (\det_{\mathcal O_X}A)^\vee,
       &q_M(x)&=\det(m_x),\qquad m_x(a)=ax
\end{aligned}                                                     \tag{1}
\]
are inverse equivalences through the natural
identifications proved below.
The map on pullback algebras associated to \((g,j_0)\) is
\[
 (u,\lambda)\longmapsto
 \bigl(gug^{-1},(j_0^{-\vee}\otimes\det g)\lambda\bigr).
                                                               \tag{2}
\]
The reverse map on value lines associated to \((f,g)\) is
\[
 \det g\otimes(\det f)^{-\vee}:J_M\longrightarrow J_{M'}.
                                                               \tag{3}
\]
For a local \(A\)-frame \(m\) of \(M\), the norm formula is
\[
 q_M(am)=N_A(a)n_m,\qquad n_m=\det(m_m).                          \tag{4}
\]
All these constructions and inverse identifications
commute with arbitrary base change.

For an invertible base module \(K\), the exact twist
formulas are
\[
\begin{split}
 M'&=M\otimes_{\mathcal O_X}K,\qquad
 J_{M'}\simeq J_M\otimes K^{\otimes2},\\
 q_{M'}(m\otimes k)&=q_M(m)\otimes k^{\otimes2}.
\end{split}                                                     \tag{5}
\]
The inverse twist uses \(K^\vee\) and evaluation.
Under (5) the associated algebra is identified with \(A\).
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{pfe:proof-equivalence}
We first make the cyclic-frame assertion explicit.
On a free chart use the coefficients and matrix \(C\)
of Theorem~\ref{cfa:thm-canonical-algebra}.
The ideal generated by the three values at
\(e_1,e_2,e_1+e_2\) is
\((\alpha,\gamma,\alpha+\beta+\gamma)
 =(\alpha,\beta,\gamma)\).
It is the unit ideal. Consequently the three opens
where these respective values are units cover the
chart. Choose the corresponding vector \(x\) on each
open. The map
\[
 A_q\longrightarrow E,\qquad a\longmapsto ax
                                                               \tag{6}
\]
has matrix \([x,Cx]\) in the basis \(1,U\), and its
determinant is the unit \(q(x)/j\). For
\(x=x_1e_1+x_2e_2\), put
\(d_x=\alpha x_1^2+\beta x_1x_2+\gamma x_2^2\).
The inverse sends \(y=y_1e_1+y_2e_2\) to \(r+sU\), where
\[
 \begin{pmatrix}r\\s\end{pmatrix}
 =d_x^{-1}
   \begin{pmatrix}
     \alpha x_1+\beta x_2&\gamma x_2\\
     -x_2&x_1
   \end{pmatrix}
   \begin{pmatrix}y_1\\y_2\end{pmatrix}.
                                                               \tag{7}
\]
Multiplication of the two matrices gives the identity
in both orders. The map (6) is \(A_q\)-linear by
associativity of the action, so \(E\) is invertible
over \(A_q\).

For completeness, an invertible module over a finite
locally free quadratic algebra has local \(A\)-frames
on the base scheme itself. To see this at a point of
the base, work over its local ring \(R\).
An invertible \(A\)-module is a finite projective
\(R\)-module, since it is a direct summand of \(A^n\).
Its residual fiber has dimension two: the finite
algebra \(A\otimes_R\kappa\) is a product of Artinian
local algebras, and an invertible module is free of
rank one on each factor. Choose a generator on each
factor and combine them by the product decomposition.
Lift the resulting residual generator to \(m\in M\).
Nakayama's lemma makes \(m_m:A\to M\) surjective over
the local base. Both modules are free of rank two
over \(R\), so its determinant is a unit and it is an
isomorphism, with inverse its adjugate divided by that
determinant. The inverse exists on a neighborhood.
This proves the claimed base-local frames as well as
the rank-two property of \(M\).

Now \(x\mapsto m_x\) is linear as a map
\(M\to\operatorname{Hom}(A,M)\); its determinant is a
quadratic map to \(J_M\). The identity
\[
 m_{ax}=m_x\circ m_a^A
\]
gives \(q_M(ax)=N_A(a)q_M(x)\), where \(m_a^A\)
is multiplication on \(A\). Taking \(x=m\) gives
(4). The determinant \(n_m\) of an \(A\)-frame
is a frame of \(J_M\), and \(q_M(m)=n_m\).
Thus \(q_M\) is primitive.

For (2), wedge naturality and \(q'g=j_0q\) show that
the displayed pair belongs to the target pullback.
Its inverse is the same formula with \(g^{-1}\)
and \(j_0^{-1}\). It preserves the unit and the
determinant of the action. The unit-and-norm uniqueness
in Theorem~\ref{cfa:thm-canonical-algebra} therefore
proves that it is an algebra isomorphism.
Its compatibility with the map \(g\) on modules is
the defining conjugation equation.
Composition follows by composing the two displayed
pullback coordinates. For the reverse construction,
\[
 m'_{g(x)}\circ f=g\circ m_x.
\]
Taking determinants gives exactly (3) and
\[
 q_{M'}(g(x))=(\det g\otimes(\det f)^{-\vee})q_M(x).
\]
These identities also prove compatibility with
composition and identity morphisms.

We next give both inverse identifications.
There is a canonical isomorphism
\[
 A/\mathcal O_X\xrightarrow{\sim}\det A,\qquad
 \bar a\longmapsto1\wedge a.                                    \tag{8}
\]
Locally \(1,u\) is a basis, and (8) sends the quotient
basis \(\bar u\) to \(1\wedge u\); its inverse sends
a multiple of \(1\wedge u\) to that multiple of
\(\bar u\). Replacing a lift by a scalar leaves the
wedge unchanged, so the maps glue.
The line of the canonical algebra for \(q_M\) is
\[
 J_M^\vee\otimes\det M\simeq\det A.
                                                               \tag{9}
\]
Use (8)--(9) to define
\[
 A\longrightarrow A_{q_M},\qquad
 a\longmapsto\bigl(\rho_M(a),\,1\wedge a\bigr).
                                                               \tag{10}
\]
The second component is understood through (9).
We verify the pullback equality and the inverse locally.
Take an \(A\)-frame \(m\) and a basis \(1,u\) with
\(u^2-tu+n=0\). In the \(R\)-basis \(m,um\) and the
value-line frame \(n_m\), formula (4) reads
\[
 q_M(Xm+Yum)=(X^2+tXY+nY^2)n_m .
\]
The action of \(u\) is
\(\begin{pmatrix}0&-n\\1&t\end{pmatrix}\).
Thus (10) sends \(1\) to \(1\) and \(u\) to the
canonical generator \(U\), proving the pullback
identity. Its inverse sends \(r+sU\) to \(r+su\).
Both products have the relation \(U^2-tU+n=0\);
both composites are identities, and the module
identification is the identity on \(M\).
The forward map (10) uses intrinsic action and wedge
maps, so its local inverses agree on overlaps.

For the other composite, the exact sequence defining
\(A_q\) gives the isomorphism
\[
 \det A_q\xrightarrow{\sim}\Lambda,\qquad
 1\wedge a\longmapsto\text{the quotient coordinate of }a.
                                                               \tag{11}
\]
It sends \(1\wedge U\) to \(\ell\). Its inverse is
obtained by lifting a local section of \(\Lambda\)
and wedging that lift with \(1\); a different lift
adds a scalar multiple of \(1\), whose wedge is zero.
Consequently
\[
 \det E\otimes(\det A_q)^\vee
 \xrightarrow{\sim}\det E\otimes(J^\vee\otimes\det E)^\vee
 \xrightarrow{\sim} J.                                         \tag{12}
\]
In frames this sends
\((e_1\wedge e_2)\otimes\ell^\vee\) to \(j\);
the inverse sends \(j\) to that tensor.
The determinant of \(a\mapsto ax\), in the bases
\(1,U\) and \(e_1,e_2\), is \(\det[x,Cx]=q(x)/j\).
Thus (12) carries the recovered form to precisely \(q\).
The module identification again is the identity.

Naturality of (10) follows from
\(g\rho_M(a)g^{-1}=\rho_{M'}(f(a))\) and
\(\det f(1\wedge a)=1\wedge f(a)\).
Naturality of (11)--(12) follows from their quotient
coordinates and the determinant evaluation pairing.
The two inverse-functor identifications are compatible:
on a chart with \(A\)-frame \(m\) and basis \(1,u\),
each composite fixes \(1,u,m,um,n_m\).
These elements are bases of every module and line
involved, so the composites are identities. These
local equalities glue and give the natural inverse
identifications asserted in (1).

For the twist in (5), the determinant isomorphism is
given locally by
\[
 (m_1\otimes k_1)\wedge(m_2\otimes k_2)
 \longmapsto (m_1\wedge m_2)\otimes k_1k_2.
                                                               \tag{13}
\]
For a frame \(k\) of \(K\), its inverse sends
\((m_1\wedge m_2)\otimes k^2\) to
\((m_1\otimes k)\wedge(m_2\otimes k)\).
Changing \(k\) multiplies both formulas by the same
square unit, proving independence of the frame.
The map \(a\mapsto a(m\otimes k)\) is \(m_m\)
tensored with \(k\); its determinant gives (5).
Tensoring back with \(K^\vee\) and evaluating gives
the inverse, on both modules and value lines.
The scalar extension of endomorphisms,
\(u\mapsto u\otimes1_K\), identifies
\(\operatorname{End}(M)\) with
\(\operatorname{End}(M\otimes K)\); in a frame of
\(K\) its inverse has the same matrix entries.
The line \(\Lambda\) is preserved because the two
factors \(K^2\) in its definition cancel by evaluation.
Hence (2) identifies the canonical algebras and their
actions under the twist. Finally determinants,
the locally split exact sequences, and every displayed
inverse formula commute with arbitrary base change.
\end{proof}

\subsection{The exact comparison with Wood's variables}
\label{pfe:par-wood-variables}

Wood writes a form as an element of
\(\operatorname{Sym}^2V\otimes L_W\) and takes the
underlying module to be \(V\)
\citep[Theorem~1.4 and Section~2]{Wood2011GaussC7}.
For our variables take
\[
 V=E,\qquad L_W=J\otimes(\det E)^{-2}.
\]
The wedge isomorphism \(E\to E^\vee\otimes\det E\),
\(x\mapsto(y\mapsto x\wedge y)\), and its inverse from
Theorem~\ref{swf:thm-wedge} induce inverse isomorphisms
\[
 \operatorname{Sym}^2E^\vee\otimes J
 \ \longleftrightarrow\
 \operatorname{Sym}^2E\otimes L_W.
                                                               \tag{14}
\]
In frames, (14) sends
\[
 (\alpha,\beta,\gamma)\longmapsto(\gamma,-\beta,\alpha),
 \qquad (a,b,c)\longmapsto(c,-b,a).
                                                               \tag{15}
\]
The composites fix all three coefficients, so these
formulas also verify the inverse directly in every
characteristic.
Wood's local generator \(\tau\) has relation and action
\[
 \tau^2=-b\tau-ac,\qquad
 [\tau]_{(e_1,e_2)}=
 \begin{pmatrix}-b&a\\-c&0\end{pmatrix}.
\]
After (15), the exact algebra and module comparison is
\[
 \tau\longmapsto\beta-U,\qquad
 U\longmapsto\beta-\tau,\qquad E\longmapsto E
 \text{ by its identity map}.                                  \tag{16}
\]
The action matrix of \(\beta-U\) is
\(\begin{pmatrix}\beta&\gamma\\-\alpha&0\end{pmatrix}\),
which is the displayed matrix with
\((a,b,c)=(\gamma,-\beta,\alpha)\).
Substituting in either quadratic relation gives the
other, and the two substitutions compose to the identity.
On quotient lines (16) acts by the scalar \(-1\)
under \((\det E)^\vee\otimes L_W^\vee\simeq\Lambda\);
the inverse scalar is again \(-1\).
Under a change of frames in
Theorem~\ref{cfa:thm-frame-change}, the local lifts obey
\[
 \tau'=\beta'-U'=h+k(\beta-U)=h+k\tau .
                                                               \tag{17}
\]
Thus (16) respects the actual affine gluing maps.
This proves the precise relation between the local
constructions and their primitive correspondences.

\paragraph{Keeping the original coefficients.}
\label{pfe:par-wood-dual}
There is a second way to make the comparison. If we leave
\((\alpha,\beta,\gamma)\) in their original order, then
\(V=E^\vee\) and \(L_W=J\).
This is the convention in \citep[P02, R10]{IVSA02Wedge154}.
Write \(\tau_d\) for Wood's generator in the dual basis.
Let \(A_q\) act on \(E^\vee\) by precomposition, which is a
left action since \(A_q\) is commutative. Then
\[
  \tau_d\longmapsto U-\beta,\qquad
  C^{\mathsf t}-\beta I=
    \begin{pmatrix}-\beta&\alpha\\-\gamma&0\end{pmatrix}.
\]
This is exactly Wood's action on that basis
\citep[p.~7]{Wood2011GaussC7}. Substitution gives
\(\tau_d^2+\beta\tau_d+\alpha\gamma=0\). The inverse sends \(U\)
to \(\tau_d+\beta\). The transition is now
\(\tau'_d=k\tau_d-h\), since \(U'=h+kU\) and
\(\beta'=2h+k\beta\). In (16) the module stayed fixed and the
coefficient triple changed. Here the coefficients stay fixed
and the module is dual. Over a base where \(2\) is invertible
one can also centre the lift by subtracting half its trace,
but neither comparison requires that choice.

\paragraph{Recovering every traceable action.}
\label{pfe:par-wood-all}
What survives of Theorem~\ref{pfe:thm-equivalence} when there is
no cyclic vector? Wood's Theorems~1.4--1.6 and~2.1
\citep[pp.~4--5, 7--8]{Wood2011GaussC7} give the answer, including
the discriminant line and the equivalence on families.
We give the inverse in the convention that keeps the module,
as in (14)--(16). Compare \citep[traceable modules]{IVWoodDec3}.

Let \(A\) be quadratic and \(M\) locally free of rank two on
the base. Require that the action \(\rho\) of each local section
of \(A\) on \(M\) have the same trace as multiplication on \(A\).
This is traceability. Keep \(J_M,q_M\) of (1). For a basis
\(1,u\) of \(A\), put \(t=\operatorname{Tr}_A(u)\),
\(n=N_A(u)\) and \(B=\rho(u)\). The relation of \(u\) and
Cayley--Hamilton on \(M\) give
\[
    B^2-tB+nI=0,\qquad B^2-tB+\det(B)I=0 .
\]
Thus \(\det B=n\), by taking one diagonal entry. This uses
freeness of \(M\) over the base on the chart, even when the
action of \(A\) has a kernel. Moreover
\[
 q_M(x)(1\wedge u)=x\wedge Bx .
\]
This is precisely the pullback condition in
Theorem~\ref{cfa:thm-canonical-algebra}. Hence (10) again maps
\(A\) to \(A_{q_M}\). It fixes scalars and induces the
isomorphism (8) on the quotient lines. Indeed, to invert it,
lift the quotient coordinate to \(a\in A\), subtract \(\rho(a)\)
from the given endomorphism, and add the resulting scalar to
\(a\). A change of lift cancels in this sum. The map preserves
the unit and the norm by the determinant calculation, so it
is an algebra isomorphism by unit-and-norm uniqueness.
Conversely the verification of (11)--(12) used only the basis
\(1,U\) and the coefficient identity
\(x\wedge Cx=(q(x)/j)(e_1\wedge e_2)\).
It still recovers \(q\) and its value line. The action and
quotient coordinates give the same maps on arrows and on base
change as before. Both composites fix these two coordinates
and the underlying module. This proves the equivalence without
a primitivity assumption. In the frame \(1,u\), the common
discriminant is \(t^2-4n\), by
Proposition~\ref{cwm:prop-discriminant-line} applied to \(B\).

For both conventions see
\texttt{code/verify\_traceable\_modules.py}.

The sign in the inverse can be checked directly against the
second Global Construction in \citep[p.~11]{Wood2011GaussC7}.
For \(B=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\)
the coefficients of \(x\wedge Bx\) are \((c,d-a,-b)\).
Formula (15) gives \((-b,a-d,c)\), exactly the coefficients of
\[
       (Be_1)e_2-(Be_2)e_1\quad\text{in }\operatorname{Sym}^2 M .
\]
Using \(\beta-U\) in place of \(U\) in this last expression
reverses its sign. This is the minus sign on the quotient
line in (16), carried to the form by duality. The exact
sequence on p.~10 of the same preprint retains the quotient
line. A frame of that line specifies a lift only up to a
scalar. For the actual change of lift in the local construction
on p.~7 see p.~\pageref{pfe:sf-wood-local:argument}.

\paragraph{The zero form and the projective line.}
\label{pfe:par-wood-zero}
The traceable action in
Theorem~\ref{cfa:thm-canonical-algebra} is defined for
every form. For the zero form on a field, (8) of that
theorem gives \(A=k[\epsilon]/(\epsilon^2)\) acting on
\(E=k^2\) by scalars, with \(\epsilon E=0\).
It is traceable, since both traces at \(r+s\epsilon\)
are \(2r\). Every \(A\)-linear map \(A\to E\) is
\(a\mapsto ax\) and kills \(\epsilon\), so none is an
isomorphism. For \(x=e_1\) its kernel is \(k\epsilon\),
its image is \(ke_1\), and its cokernel is \(ke_2\).
The primitive correspondence above embeds into the
traceable construction by the same objects and maps;
this explicit zero-form fiber describes the failure
of invertibility in the indicated larger construction.

The same example explains the complexes in
\citep[Section~3, (2)--(3), pp.~9--10]{Wood2011GaussC7}.
For \(q=0\) the vanishing scheme is the whole \(\mathbb P^1_k\).
Its functions are just \(k\). The two affine charts give
\(k[t]\cap k[t^{-1}]=k\) in \(k[t,t^{-1}]\). Where is the
second dimension of \(A\)? After choosing frames, the complex
for the algebra is \([\mathcal O(-2)\xrightarrow{0}\mathcal O]\)
in degrees \(-1,0\). Degree-zero hypercohomology therefore
includes \(H^1(\mathcal O(-2))\). On the same charts this is
\[
 k[t,t^{-1}]\big/\bigl(k[t]+t^{-2}k[t^{-1}]\bigr)
     = k\cdot\overline{t^{-1}}
     \qquad\text{as a vector space}.
\]
The class of \(t^{-1}\) spans the missing line and its square
vanishes by the product of the two degree-\(-1\) terms.
For the module the corresponding twist is \(-1\) in place of
\(-2\). The quotient now vanishes and the surviving term is
\(H^0(\mathcal O(1))=k^2\). The action of the extra line
factors through \(H^1(\mathcal O(-1))=0\). Thus the complexes
give exactly the algebra and action above.

\subsection{Clifford multiplication and the choice of orientation}
\label{pfe:sub-clifford}

An ideal of a quadratic order and its conjugate can give the same
similarity class. To recover the ideal class one must say how the
order acts. We first identify the action from the form, then ask
how much of its identification with a \emph{given} algebra one
can forget.

The Clifford description of the pair is due here to
\citet[Theorems~3.1 and~3.12, pp.~14--21]{IVMondal155}.
Compare Voight and Wu
\citep[Theorems~1.3.1 and~4.2.4, pp.~3, 22]{IVVWJune155,IVVWJuly155}
for the equivalence on families, and
\citep[Sections on Clifford pairs and orientations]{IVReadVW155}
for the comparison with Wood. We take left modules with the
semilinear maps above. The distinction between left and two-sided
actions matters even for the split algebra.

\paragraph{Which product acts?}
\label{pfe:par-clifford-action}
Fix a frame of \(E,J\) and write
\(q/j=\alpha X^2+\beta XY+\gamma Y^2\).
In this frame the Clifford relations are
\[
 e_1^2=\alpha,\qquad e_2^2=\gamma,\qquad
 e_2e_1=\beta-e_1e_2 .
\]
They reduce any word to a linear combination of
\(1,e_1,e_2,e_1e_2\). These four are independent even for
the zero form. Indeed take the bilinear form \(H\) of matrix
\(\left(\begin{smallmatrix}\alpha&\beta\\0&\gamma\end{smallmatrix}\right)\).
On the exterior algebra let \(x\) act by exterior multiplication
plus contraction with \(H(x,-)\). Its square is \(H(x,x)\).
Acting on \(1\), the four words give \(1,e_1,e_2\) and
\(\beta+e_1\wedge e_2\).

Write \(W=e_1e_2\), with the factor \(j^\vee\) understood in
degree zero for a line-valued form. Thus the even algebra has
basis \(1,W\), and the odd module identifies with \(E\).
Multiplication gives
\[
 W^2=\beta W-\alpha\gamma,\qquad
 [W\cdot-]=
 \begin{pmatrix}\beta&\gamma\\-\alpha&0\end{pmatrix},
 \qquad
 [-\cdot W]=
 \begin{pmatrix}0&-\gamma\\\alpha&\beta\end{pmatrix}=C .
\]
For example \(We_1=\beta e_1-\alpha e_2\), whereas
\(e_1W=\alpha e_2\). In the left action the comparison
with \(A_q\) therefore sends \(W\) to \(\beta-U\), as in
(16). In the right action it sends \(W\) to \(U\).
The relations hold for both substitutions. The first is a
specified map even when the action alone could not detect
the coefficient of \(U\).

To see why it glues, expand \(e'_1e'_2\) and divide by the
new value frame. In the notation of
Theorem~\ref{cfa:thm-frame-change},
\[
 W'=v^{-1}\bigl(\alpha p q_0+\beta r q_0+\gamma rs
                    +(ps-rq_0)W\bigr)=h+kW .
\]
This is just the transition of \(\beta-U\).
The class of \(W\) in the quotient by scalars corresponds to
\((e_1\wedge e_2)\otimes j^\vee\). It follows that
\(\operatorname{Cl}^0(q)/\mathcal O_X\simeq\det E\otimes J^\vee\).
The common discriminant has coordinate
\(\beta^2-4\alpha\gamma\). The opposite sign in
\citep[Theorem~3.1 and discussion on p.~20]{IVMondal155}
comes from taking the determinant of the polar matrix on
the form side, \(4\alpha\gamma-\beta^2\).

Here is the mixed term in the verification of
\citep[(4), p.~16]{IVMondal155}. In the algebra with generator
\(W\) and the displayed relation, the bilinear map representing
\(xy\) is
\[
 \phi(x,y)=\alpha x_1y_1+\beta x_2y_1+\gamma x_2y_2
                        +(x_1y_2-x_2y_1)W .
\]
One needs \(\phi(x,y)\phi(y,z)=(q(y)/j)\phi(x,z)\).
Testing \(y=e_1,e_2\) accounts for the two squares.
The coefficient of \(y_1y_2\) is
\[
 \phi(x,e_1)\phi(e_2,z)+\phi(x,e_2)\phi(e_1,z)
       =x(e_1e_2+e_2e_1)z=\beta\phi(x,z).
\]
Here we used the basis calculation, which identifies the
presented algebra with the even part before invoking (4).
Also \(\phi(y,y)=q(y)/j\). No division by two enters either
identity.

For degenerate forms it is useful to stop at the relations.
The additional presentation by anticommuting generators with
unit squares in \citep[Definition~2.32(3), Example~2.33,
p.~14]{IVMondal155} requires a restriction. For \(q=0\) over
a field of characteristic zero, the full algebra is the exterior
algebra. Under its augmentation to the field, both putative
generators would have nonzero images and their anticommutator
would have image twice the product. This rules out that
presentation. The even algebra and odd module above still give
the correspondence. See \citep[P12]{IVSA02Cliff155}.

\paragraph{The norm and the right action.}
\label{pfe:par-clifford-norm}
For \(S\) quadratic write \(D=S/\mathcal O_X\). A left
\(S\)-module \(M\) of rank two over the base is
\emph{pseudoregular} if each section acts with the same
characteristic polynomial as on \(S\). For the matrix \(B\)
of \(u\) above,
\[
 \det(rI+sB)=r^2+rst+s^2 n,\qquad
 \operatorname{tr}(rI+sB)=2r+st .
\]
So traceability already gives pseudoregularity after every
base change, as in \citep[Proposition~3.2.11]{IVVWJuly155}.
In the general argument of Proposition~3.1.7 there, use the
hypothesis on \emph{all} elements. In Amitsur's expansion
\citep[Lemma~1.12(ii), (1.5), and Corollary~1.14]{ChenevierDeterminants2014C7}
the coefficients for a sum of indeterminates times basis
elements involve characteristic coefficients of words in those
elements. Every word is again an element of the algebra, so
those coefficients agree. This gives equality for the universal
element and hence for each specialization. Restricting the
comparison to the basis elements would omit the word inputs.

The exterior product in \citep[Section~4.1 and (4.2.2)]{IVVWJuly155}
has the order
\[
 N_M(x)([u])=(ux)\wedge x,\qquad
 N_M:M\longrightarrow\det M\otimes D^\vee .
\]
Thus \(N_M=-q_M\) under \(1\wedge u\leftrightarrow[u]\).
With the \emph{left} matrix just computed this gives \(q\)
itself in the frame dual to \([W]\) tensored with \(e_1\wedge e_2\).
The sign and the choice of action compensate.

If both actions are retained, prescribe \(x\cdot s=\bar s x\)
where \(\bar s=\operatorname{Tr}(s)-s\). The two matrices
show this for the odd Clifford module. Definition~3.1.13 of
\citep[pp.~15--16]{IVVWJuly155} allows a wider choice if one
requires only pseudoregularity on each side. Indeed on the
regular left module of \(S=k\times k\) one may multiply on
the right either by \(s\) or by its factor interchange. Both
right actions are universally pseudoregular. Only the first
agrees with the left action, a property preserved even by a
semilinear bimodule isomorphism. The good frame records the
left action. The equivalence in Theorem~4.2.4 thus applies
here to left modules, or equivalently to bimodules with the
prescribed conjugate right action
\citep[discussion of bimodules]{IVReadVW155}.

\paragraph{What singles out the lift.}
\label{pfe:par-clifford-lift}
Let \(S\) act traceably on \(M\) and put \(L=\det M\otimes D^\vee\).
The quotient map in \citep[(5.2.4), p.~28]{IVVWJuly155} has the canonical form
\[
 \operatorname{Cl}^0(N_M)/\mathcal O_X
       \simeq\det M\otimes L^\vee\simeq D.
\]
To characterize the algebra isomorphism lifting it in
Proposition~5.2.5 of \citep[p.~28]{IVVWJune155,IVVWJuly155},
require also that its action on \(M\) be the left Clifford
action under \(\operatorname{Cl}^1(N_M)=M\). With these two
conditions the lift exists, is unique, and is natural. The extra
condition is visible in the matrix calculation at the end of
their proof. The distinction and the scalar uniqueness argument
are from \citep[quadratic algebras, comparison of orientations]{IVLift155}.

Indeed take a basis of \(M\), lift a generator of \(D\) to \(u\)
and subtract from \(u\) the lower right entry of its action.
Keep the name \(u\) for the resulting lift. This is the good
frame of \citep[Lemma~3.2.3]{IVVWJuly155}. If the new action is
\(\left(\begin{smallmatrix}b&c\\-a&0\end{smallmatrix}\right)\),
then in the corresponding frame of \(L\),
\[
 N_M=aX^2+bXY+cY^2,\qquad
 \operatorname{Tr}_S(u)=b,\qquad N_S(u)=ac .
\]
Thus \(W\mapsto u\) gives an algebra isomorphism, takes
\([W]\) to \([u]\) and intertwines the actions. Two such
lifts differ on any section by a scalar acting as zero on
\(M\). This scalar vanishes since \(M\) is locally free of
positive rank over the base. Faithfulness over \(S\) plays no
role. The local lifts therefore agree on overlaps.

For a semilinear isomorphism \((\sigma,g)\), the map on
values sends \(\ell:D\to\det M\) to
\((\wedge^2 g)\ell\,\sigma_D^{-1}\), with \(\sigma_D\)
the induced map of quotient lines. Evaluation on
\([\sigma(u)]\) verifies the norm formula. Both routes from
the even algebra to the target algebra have the same quotient
map, and both transport the action by \(g\). Scalar uniqueness
identifies them. Pullback preserves the same two conditions.
In the opposite composite, evaluation of
\(\det E\otimes(\det E\otimes J^\vee)^\vee\) in \(J\)
takes the norm back to \(q\) and commutes with similarities.
These are the two natural identifications in
\citep[Remark~5.2.7, p.~29]{IVVWJuly155}.

\paragraph{Two lifts over a field.}
\label{pfe:par-clifford-two}
Take \(S=\mathbf F_2[z]/(z^2+z+1)\), \(M=S\) regular.
In the basis \(1,z\), the norm is \(X^2+XY+Y^2\), so
\(W^2=W+1\). The two maps
\[
           W\longmapsto z,\qquad W\longmapsto z+1
\]
induce the same quotient-line isomorphism and preserve trace
and norm. They differ by Frobenius, the oriented automorphism
of \citet[Example~3.8, p.~18]{DallaportaTypeClassification2024C7}.
Which map does the construction give? Left multiplication by
\(W\) carries \(1\) to \(1+z\) and \(z\) to \(1\).
Thus the second map is selected. This application of the example
to the uniqueness clause is from \citep{IVLift155}.
The same issue occurs with nilpotents
\citep[discussion of Proposition~5.2.5]{IVReadVW155}.
For \(R=\mathbf F_2[t]/(t^2)\) and \(S=R[\epsilon]/(\epsilon^2)\)
the substitution \(\epsilon\mapsto\epsilon+t\) squares to the
identity, respects the relation and fixes \(S/R\). On the
regular module its effect on \(1\) again distinguishes the
two multiplication operators.

\paragraph{Recovering an ideal class.}
\label{pfe:par-clifford-pic}
A specified algebra isomorphism
\(\operatorname{Cl}^0(q)\simeq S\) is the orientation in
\citep[Corollaries~1.3.3--1.3.4]{IVVWJuly155}. Transporting
the action by it leaves precisely \(S\)-linear isomorphisms
between modules. Primitivity means local generation of the
value line. On a local chart a unit outer coefficient gives
a cyclic vector \(e_1\) or \(e_2\), and if only the middle
coefficient is a unit take \(e_1+e_2\). The determinant of the
two columns \(ux,x\) is then a unit. Conversely a local
generator gives such columns. Hence the oriented primitive
classes give \(\operatorname{Pic}(S)\), with tensor product
over \(S\), in every characteristic. See also
\citep[Definition~3.9 through Theorem~3.12]{IVMondal155}.
The argument of \citep[Definition~5.3.1 and Proposition~5.3.2]{IVVWJuly155}
uses generation as a sheaf. Requiring sections on \emph{every}
open to generate there would change the condition. For example
on \(\mathbb P^1_k\), the product on
\(\mathcal O(-1)\oplus\mathcal O(1)\) with values in
\(\mathcal O\) is primitive but vanishes on all global sections.

Fixing only the isomorphism class of \(S\) leaves all changes
of the marking, giving
\(\operatorname{Pic}(S)/\operatorname{Aut}(S)\) as an orbit
set. There is also the orientation of
\citet[Definition~3.2, Proposition~3.6]{DallaportaTypeClassification2024C7},
a specified \(D\simeq\mathcal N^\vee\) for a fixed line
\(\mathcal N\). An automorphism preserving it sends \(u\)
locally to \(u+r\). Trace gives \(2r=0\). When multiplication
by two is injective this kills the ambiguity. In that case
Dallaporta's Theorems~3.23--3.24 identify the oriented algebra
by its valid type (line, oriented discriminant and parity) and
recover its Picard group from primitive twisted forms of that
type. The field example explains the hypothesis.

\paragraph{Three classes and two orbits.}
\label{pfe:par-clifford-44}
Here is the count in \citep[Theorem~2.39 and Example~2.42,
pp.~16--17]{DallaportaTypeClassification2024C7}, also discussed
in \citep{IVWoodDec3}. Write
\(S=\mathbf Z[\omega]\), \(\omega^2=-11\).
After tensoring with \(\mathbf Q\), an invertible module is a
line over \(\mathbf Q(\omega)\). Identify it with a lattice \(I\)
in that field. Choose a basis positive relative to \(1,\omega\).
Then \(x\wedge\omega x\), measured in the basis of \(I\),
is the positive norm divided by the covolume relative to \(S\).
It is integral and primitive by (1), of discriminant \(-44\).
Changing the field identification preserves orientation since
multiplication by a nonzero element has positive determinant.

Two such ideals are isomorphic exactly when their forms are
properly equivalent. In one direction an isomorphism extends
to multiplication by a field element. In the other direction
identify the lattices by a determinant-one equivalence. The
two matrices for \(\omega\) then have the same wedge quadratic,
so their difference is scalar by comparison of the three
coefficients. Both have trace zero, hence the scalar vanishes.

Choose a shortest nonzero vector, necessarily primitive, and
complete it to a positive basis. Shearing the second vector
by the first makes the resulting coefficients satisfy
\(|b|\le a\le c\). Thus \(3a^2\le 4ac-b^2=44\).
With \(1\le a\le3\), \(b\) even and
\(c=(44+b^2)/(4a)\), the primitive possibilities are
\[
 [1,0,11],\qquad [3,-2,4],\qquad [3,2,4].
\]
For \(a=2\) the integral cases have all coefficients even.
The three forms occur on \(S,(3,\omega-1),(3,\omega+1)\),
using the indicated generators in order for the last two.
The last ideals multiply to \(3S\), since their product
contains \(9, -12\) and is contained in \(3S\).
Their minima are three and their only shortest vectors are
\(\pm(1,0)\), as completing the square leaves
\((11/3)Y^2\). A proper equivalence between them could change
the middle coefficient only by a multiple of six. They are
therefore distinct. Conjugation exchanges them, giving two
orbits. For the computations see
\texttt{code/verify\_clifford\_pairs.py}.

\paragraph{Two duals.}
\label{pfe:par-clifford-dual}
The transpose argument of \citep[Section~4.3, Lemma~4.3.1]{IVVWJuly155}
preserves the characteristic polynomial. To interpret the
dual globally as an ideal, retain the factor in the adjunction
\citep[discussion of duals]{IVReadVW155}
\[
 \mathcal{H}om_{\mathcal O_X}(M,\mathcal O_X)
  \simeq \mathcal{H}om_S(M,S^\vee),\qquad
       S^\vee\simeq S\otimes D^\vee .
\]
The first map sends \(f\) to \(x\mapsto(s\mapsto f(sx))\),
with inverse evaluation at \(1\). The second identification
comes from \((s,s')\mapsto[ss']\) in \(D\), a perfect
pairing with matrix
\(\left(\begin{smallmatrix}0&1\\1&t\end{smallmatrix}\right)\)
in the frame \(1,u\), \(t=\operatorname{Tr}_S(u)\).
For invertible \(M\) the result is \(M^{-1}\otimes D^\vee\),
where the last tensor product is over the base. The factor
can matter even for \(M=S\). For the square-zero extension
\(S=\mathcal O\oplus\mathcal O(1)\) on \(\mathbb P^1\),
restriction along the augmentation gives \(\mathcal O(-1)\)
for \(S^\vee\) and \(\mathcal O\) for \(S\).

\subsection{Norm frames and the inseparable fiber}

For a primitive scalar-valued form \(q:E\to\mathcal O_X\),
put \(A=A_q\), let \(U_A\) be its sheaf of units and
put \(T_A=\ker(N:U_A\to\mathbb G_m)\).
All torsors below are sheaves for the indicated topology.

\begin{theorem}[Norm-one frames and a characteristic-two obstruction]
\label{pfe:thm-norm-torsor}
The sheaf
\[
 P_q=\{x\in E:q(x)=1\}
\]
is an fppf \(T_A\)-torsor under the \(A\)-action.
For a cyclic \(A\)-frame \(m\) with \(q(m)=a\) a unit,
the inverse coordinate maps are
\[
 \{u\in A^\times:N(u)=a^{-1}\}\longleftrightarrow P_q,
 \qquad u\longmapsto um,\quad x\longmapsto x/m.
                                                               \tag{18}
\]
The torsor map and its inverse are
\[
\begin{aligned}
 P_q\times T_A&\longrightarrow P_q\times P_q,
       &(x,t)&\longmapsto(x,tx),\\
 P_q\times P_q&\longrightarrow P_q\times T_A,
       &(x,y)&\longmapsto(x,y/x).
\end{aligned}                                                     \tag{19}
\]
Here each division is computed in the cyclic-frame
coordinates specified in the proof.

Over \(k=\mathbb F_2(t)\), take
\[
 A=k[\epsilon]/(\epsilon^2),\qquad E=A,\qquad
 q(x+y\epsilon)=t x^2 .
                                                               \tag{20}
\]
This form is primitive and its associated quadratic
algebra is \(A\). Its torsor has equation
\[
 P_q=\operatorname{Spec}k[x,y]/(x^2-t^{-1}).                     \tag{21}
\]
It has an fppf local point and has no point on any
nonempty étale cover of \(\operatorname{Spec}k\).
In particular its fppf torsor class is outside the
image of the natural map from étale \(T_A\)-torsors
to fppf \(T_A\)-torsors.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{pfe:proof-norm-torsor}
The cyclic frames (6) have \(q(m)\) a unit.
The comparison (12) and formula (4) give
\(q(um)=N(u)q(m)\).
An element of a quadratic algebra is a unit precisely
when its norm is a unit: an inverse is
\(N(u)^{-1}\overline u\); in the reverse direction
the norm of an inverse multiplies the norm to \(1\).
Thus \(q(x)=1\) in cyclic coordinates gives the
unit \(u=x/m\) with norm \(a^{-1}\), proving (18).

The algebra
\[
 R[z]/(z^2-a^{-1})
\]
is free of rank two over \(R\), is faithfully flat,
and is finitely presented. Its element \(z\) is a
unit, with inverse \(az\), and has scalar algebra
norm \(z^2=a^{-1}\). Hence \(zm\) is a section of
\(P_q\) on this fppf cover.
The norm identity makes the action in (19)
well-defined. Write \(x=um\) and \(y=vm\). Both
\(u,v\) are units of norm \(a^{-1}\), so
\(y/x=vu^{-1}\) is a unique unit of norm \(1\).
It satisfies \((y/x)x=y\).
Conversely the ratio of \(tx\) to \(x\) is \(t\).
Replacing the cyclic frame \(m\) by \(bm\), for
\(b\in A^\times\), changes \(u,v\) to
\(ub^{-1},vb^{-1}\); their ratio remains \(vu^{-1}\).
Thus the inverse in (19) glues and both composites
are identities.

In (20), \(t\) is a unit and \(q(1)=t\), proving
primitivity. The canonical generator satisfies
\(U^2=0\) and acts in the basis \(1,\epsilon\) by
\(\begin{pmatrix}0&0\\t&0\end{pmatrix}\).
The exact algebra comparison is
\[
 A_q\longrightarrow A,\quad U\longmapsto t\epsilon,
 \qquad A\longrightarrow A_q,\quad
 \epsilon\longmapsto t^{-1}U.
                                                               \tag{22}
\]
The substitutions preserve the square-zero relation
and are inverse; multiplication by \(t\epsilon\)
has exactly the canonical action matrix.
Norm on \(A\) is \(N(x+y\epsilon)=x^2\).
Consequently \(q=1\) is precisely (21).

The valuation \(v_t\) on \(\mathbb F_2(t)\) takes
even values on squares, whereas \(v_t(t^{-1})=-1\).
For a rational function this follows by factoring
the powers of \(t\) in its numerator and denominator:
the square doubles their difference.
Thus \(t^{-1}\) is not a square in \(k\), and
\(K=k[z]/(z^2-t^{-1})\) is a purely inseparable
field extension of degree two. It is finite free
and faithfully flat over \(k\). The element \(z\)
gives a point of \(P_q(K)\); explicitly
\[
 (T_A)_K\longleftrightarrow(P_q)_K,\qquad
 w\longmapsto zw,\quad p\longmapsto z^{-1}p
                                                               \tag{23}
\]
are inverse equivariant maps.

A nonempty étale \(k\)-scheme has a point whose
residue field is finite separable over \(k\).
A section of (21) there would give an element
\(x\) of that separable field with \(x^2=t^{-1}\).
The extension \(k(x)/k\) would then be both
purely inseparable and separable, hence trivial:
the minimal polynomial of a nontrivial purely
inseparable element has repeated roots, whereas
a separable minimal polynomial has distinct roots.
This would give \(x\in k\), contrary to the valuation
calculation. No such étale local section exists.

Finally the comparison map on torsors sends
an étale gluing cocycle to the same gluing cocycle
in the fppf topology. An fppf equivariant isomorphism
from its image to \(P_q\) would carry its sections
on the original étale trivializing cover to sections
of \(P_q\) there. The proved nonexistence of these
sections excludes (21) from that image. This argument
uses the actual comparison of torsors and the actual
section maps.
\end{proof}
\subsection{Source readings and comparisons}
\subsubsection*{The pullback algebra, its image and the zero form}
\label{cfa:sf-canonical-algebra}
The source is cote~84, scans~20--23, folios~19--22 \citep{GrothCote84}.
The source specifies the extension pulled back from
\(\operatorname{End}(E)/\mathcal O_X\), its unit and
its determinant norm. Theorem~\ref{cfa:thm-canonical-algebra}
proves that construction for every line-valued form,
including the unit-and-norm uniqueness and gluing.
For \(q=0\) the exact map to the action image is
\[
 \mathcal O_X\oplus\Lambda\longrightarrow\mathcal O_X,
 \qquad(r,\lambda)\longmapsto r,
\]
with section \(r\mapsto(r,0)\), kernel \(\Lambda\),
and square-zero multiplication on that kernel.
This retains the source's explicit example with its
actual algebra-to-image morphism.
The coefficient annihilator gives the precise action
kernel for every form.

The primitive equivalences on scan~22 concern
universal injectivity. Formula (15) in the theorem
is a split left inverse on that locus.
For \(q=2X^2\) over \(\mathbb Z\), the action kernel
is zero and the residue action kernel is
\(\mathbb F_2U\). The natural kernel comparison is the
map \(0\to\mathbb F_2U\), whose cokernel is displayed
in the proof. Thus the statements about algebra
base change and action kernels have exact maps at
their respective scopes.

\subsubsection*{The postponed frame computation and two retained glyph readings}
\label{cfa:sf-frame-change}
Scan~23 gives the local algebra and action
matrix, and scan~24 expressly postpones
the general frame formula
\citep{GrothCote84}.
Theorem~\ref{cfa:thm-frame-change} supplies it:
\[
 U'=h+kU,\qquad
 k=\frac{ps-q_0r}{v},\qquad
 h=\frac{\alpha p q_0+\beta q_0r+\gamma rs}{v}.
\]
Its inverse, relation check, norm compatibility and
two-coordinate cocycle are printed in full.
These calculations complete the postponed formula
and preserve the determinant orientation.

The heading 2.6 occurs both here and again on scan~24,
where the subject changes to the name of the covering.
The final pair of letters on scan~23 reads \((\mathcal A,\Delta)\)
in the transcription. The two frames introduced at the start are
those of \(E,\Delta\). The formula here changes a basis of \(E\)
and a frame of the \emph{dual} line \(J=\Delta^\vee\).
A change by \(v\) on \(J\) thus means a change by \(v^{-1}\)
on \(\Delta\). See \citep[K84-02, D23, T23 and T24]{IVK84135}
and \citep[D17-6043--6045]{IVD80134}.

On scan~23 the form display can be read as \(\alpha\lambda^1\), and \(u_{12}\) appears to be repeated as a lower right matrix entry; the small exponent and the last subscript are uncertain.
Our formula is defined through the quadratic identity
\[
 q(\lambda e_1+\mu e_2)
 =\lambda^2q(e_1)+\lambda\mu B_q(e_1,e_2)+\mu^2q(e_2),
\]
and through the explicitly named entries \(p,q_0,r,s\).
In particular no identification of these uncertain
glyphs is used to establish the proved frame map.

\subsubsection*{Primitivity, the norm line and the two inverse constructions}
\label{pfe:sf-equivalence}
The source is scans~24--25, folios~23--24, including
the inserted primitive qualification and the norm-line
formula \citep{GrothCote84}.
Theorem~\ref{pfe:thm-equivalence} gives the two functors
and their actual natural inverse isomorphisms:
\[
 (E,J,q)\longmapsto(A_q,E),\qquad
 (A,M)\longmapsto
 \bigl(M,\det M\otimes(\det A)^\vee,\det(a\mapsto ax)\bigr).
\]
The cyclic-frame inverse, quotient map
\(\bar a\mapsto1\wedge a\), determinant-line contractions,
and base-line twists specify all maps in the source
recapitulation. The mathematical core is credited
both to the manuscript and to Wood's primitive
correspondence \citep{Wood2011GaussC7}.

The comparison to Wood is the inverse pair
\[
 (\alpha,\beta,\gamma)\longleftrightarrow(\gamma,-\beta,\alpha),
 \qquad \tau\longleftrightarrow\beta-U ,
\]
using \(V=E\) and \(L_W=J\otimes(\det E)^{-2}\).
The coefficient map comes from exterior duality and
the second substitution is checked on both the
algebra relation and the action matrix. It also
identifies the affine transitions on overlaps.

\subsubsection*{The norm-one torsor and the literal topology parenthesis}
\label{pfe:sf-norm-torsor}
The source is scans~26--27, folios~25--26
\citep{GrothCote84}.
The transcription of the margin on scan~27 reads
\emph{fpqc} and compares that topology with the étale topology.
In the first corollary the group is over \(X\), with
\(S\to X\) a variable test scheme. In the rank-two vector
bundle of the algebra its points are the open locus where the
determinant of multiplication is a unit. Hence the group is
smooth of relative dimension two over \(X\)
\citep[K84-02, S26]{IVK84135}, \citep[D17-6046]{IVD80134}.
The earlier note on the full unit group on scan~26 has
a doubtful abbreviation, fppf or fpqc
\citep[scans~26--27]{IVK84135}.
The distinction between the groups matters here.
The two flat topologies give the same torsors in this setting
(p.~\pageref{ntc:par-fpqc}). The comparison with the étale
topology for the norm-one group requires more
\citep[SA02-K84-08]{IVR84136}. Theorem~\ref{pfe:thm-norm-torsor}
gives the exact comparison map from étale torsors to
fppf torsors and the explicit class outside its image.
For \(k=\mathbb F_2(t)\), the primitive form
\[
 q(x+y\epsilon)=tx^2,\qquad \epsilon^2=0
\]
has canonical algebra identified by
\(U\mapsto t\epsilon\), with inverse
\(\epsilon\mapsto t^{-1}U\).
The norm-frame equation \(x^2=t^{-1}\) has the explicit
finite free trivializing cover and the inverse
torsor maps printed in the theorem.
The valuation of \(t^{-1}\) and the separability
argument exclude a section on every nonempty
étale cover. An equivariant isomorphism from a
torsor trivialized there would transport its
section and contradict this computation.
The full fixed-algebra torsor correspondence of the
next original entry has its own continuation.

\subsubsection*{Wood's local lift, its affine transition and unit coefficient}
\label{pfe:sf-wood-local:argument}
The comparison uses Theorems~1.4--1.5 of Wood's paper, the local construction of its Section~2, and the primitive proof of its Section~2.1. The digital text of arXiv:1007.5285v1
confirms the local algebra and action formulas on p.~7; the author's publication list and
arXiv record identify the journal publication.
The comparison concerns this preprint \citep{Wood2011GaussC7}.

Equation~(1) in that preprint writes the module
\(\mathcal O_X\oplus\det(V)^\vee\otimes L_W^\vee\),
and the following paragraph uses its second basis
vector as \(\tau\).
The stated action formulas require the following
affine change of that lift.
Over \(\mathbb Z\), take \(f=y^2z\) and
\[
 x'=x,\qquad y'=x+y,\qquad z'=z,\qquad
 g=\begin{pmatrix}1&1\\0&1\end{pmatrix}.
\]
In the new variables \(f=(x'^2-2x'y'+y'^2)z\).
The two action matrices from the printed formulas are
\[
 T=\begin{pmatrix}0&0\\-1&0\end{pmatrix},\qquad
 T'=\begin{pmatrix}2&1\\-1&0\end{pmatrix}.
\]
Direct multiplication gives \(gT'g^{-1}=I+T\).
The quotient-line frame is unchanged because
\(\det g=1\) and \(z'=z\).
Thus the transition required on the lift is
\(\tau'\mapsto1+\tau\), with inverse
\(\tau\mapsto\tau'-1\).
It takes \((\tau'-1)^2=0\) to \(\tau^2=0\) and
intertwines the actions. The unshifted direct-sum
transition sends \(\tau'\) to \(\tau\) and has
action defect \(I\) in this example.
The exact extension and affine gluing in
Theorem~\ref{cfa:thm-frame-change} give the required
maps; no assertion about every abstract splitting
of every such extension is needed for this finding.

In Section~2.1 the next local step changes a unit
leading coefficient to \(1\) by a further basis
change of \(V\). With the \(L_W\)-frame held fixed,
\(f=2x^2z\) over \(\mathbb Q\) would require a
rational number whose square is \(1/2\), which is
excluded by its odd \(2\)-adic valuation. An exact
permitted change of both data is \(z'=az\) for the
unit leading coefficient \(a\). It sends the
coefficient triple to \((1,b/a,c/a)\), with inverse
frame change \(z=a^{-1}z'\). The generator changes
by \(\tau'=\tau/a\), with inverse \(\tau=a\tau'\);
the relation becomes
\[
 (\tau')^2=-(b/a)\tau'-c/a .
\]
Alternatively no coefficient change is needed for
the cyclic-module assertion: the map \(C\to V\),
\(c\mapsto cy\), sends \(r+s\tau\) to \(sa\,x+ry\)
and has inverse
\(Xx+Yy\mapsto Y+(X/a)\tau\).
These two inverse maps prove that exact step
whenever the displayed leading coefficient is a unit.

\subsubsection*{Wood's quadratic-map coefficient identities}
\label{pfe:sf-wood-quadratic:argument}
We use the quadratic-map proposition of Section~6 of Wood's paper and its proof, together with the primitive-value argument \citep{Wood2011GaussC7}.
The proposition places a form in
\(\operatorname{Sym}^2M^\vee\otimes N\); its proof's
first sentence drops the dual on \(M\).
The exact intrinsic map used for evaluation is
\[
 \operatorname{Sym}^2M^\vee\otimes N
 \xrightarrow{\sim}\operatorname{Hom}(\operatorname{Sym}_2M,N),
\]
where \(\operatorname{Sym}_2M\) is the invariant
submodule of \(M\otimes M\).
For a basis \(m_1,m_2\), the inverse coefficient
map assigns a homomorphism's values on
\[
 m_1\otimes m_1,\quad
 m_1\otimes m_2+m_2\otimes m_1,\quad
 m_2\otimes m_2
\]
to the three coefficients of the dual-variable
form. The composites fix all three basis vectors
and all three coefficients. In rank two the
relation to an undualized symmetric module is
the explicit exterior-duality map (14)--(15)
in the comparison on p.~\pageref{pfe:par-wood-variables}, with its determinant twist.

The same proof writes a repeated equality in the
expansion of \(q(r_1m_1+r_2m_2)\). The actual
quadratic identity, used in our coefficient maps, is
\[
\begin{split}
 q(r_1m_1+r_2m_2)
 ={}&r_1^2q(m_1)+r_2^2q(m_2)\\
 &+r_1r_2 B_q(m_1,m_2).
\end{split}
\]
For \(q(X,Y)=X^2+Y^2\) and \((r_1,r_2)=(1,0)\),
the first value is \(1\), whereas the part after
the second printed equality is \(0\).
The assignment to a fixed diagonal tensor is
\(m_i\otimes m_i\mapsto q(m_i)\).
The extra \(r_i^2\) in the printed assignment
would give both \(0\) and \(1\) for that same
tensor when \(q(m_i)=1\) and \(r_i\) is varied
between \(0\) and \(1\).
Removing that free parameter gives the displayed
well-defined homomorphism. Its composite with
\(m\mapsto m\otimes m\) is precisely \(q\);
the opposite composite is verified on the three
basis tensors above. This is the complete repair
at the stated formula scope.
\section{Norm frames and the quadratic zero divisor}
\label{ntc:sec-norm-torsors}

We complete the torsor and zero-divisor constructions on cote~84,
scans~26--29. We retain the fppf topology in the general
torsor statement and give the precise smooth case in which the same
objects admit étale local frames
\citep{GrothCote84}.

We use the already proved exact sequence of fppf sheaves
\[
 1\longrightarrow T_A\longrightarrow
 \operatorname{Res}_{A/X}\mathbb G_m
 \xrightarrow{N_A}\mathbb G_m\longrightarrow1
\]
from Theorem~\ref{fnt:thm-norm-quotient}. Its local lift of
a unit \(c\) is the scalar \(z\) over
\(R[z]/(z^2-c)\): its norm is \(c\), and its inverse is
\(z/c\). Thus the sequence here uses that actual norm map
and the same finite free cover.

\begin{theorem}[Norm-one torsors and normed quadratic lines]
\label{ntc:thm-torsors}
Let \(X\) be a scheme, let \(A\) be a commutative locally free
\(\mathcal O_X\)-algebra of rank two, and put
\[
 T_A=\ker\bigl(N_A:\operatorname{Res}_{A/X}\mathbb G_m
                  \longrightarrow\mathbb G_m\bigr).
\]
A normed \(A\)-line is an invertible \(A\)-module \(M\) together
with a primitive scalar-valued quadratic form \(\nu\) satisfying
\(\nu(am)=N_A(a)\nu(m)\). Its arrows are \(A\)-linear isometries.
There are inverse equivalences between this groupoid and the
groupoid of fppf right \(T_A\)-torsors. Their object maps are
\begin{equation}
 \begin{aligned}
 P&\longmapsto M_P=P\mathbin{\times^{T_A}}A,
       &\nu_P([p,a])&=N_A(a),\\
 (M,\nu)&\longmapsto P_\nu=\{m:\nu(m)=1\}.
 \end{aligned}
 \label{ntc:eq-torsor-functors}
\end{equation}
We use the relation \((pt,a)\sim(p,ta)\). The inverse comparisons
are
\begin{equation}
 [p,a]\longmapsto ap,
 \qquad
 p\longmapsto[p,1].
 \label{ntc:eq-torsor-inverses}
\end{equation}
The equivalence also holds with varying \(A\): an algebra
isomorphism \(f:A\to A'\) and an equivariant torsor isomorphism
\(\varphi(pt)=\varphi(p)f(t)\) induce
\([p,a]\mapsto[\varphi(p),f(a)]\). Through the marked
primitive-form equivalence of Theorem~\ref{pfe:thm-equivalence},
these are exactly primitive scalar forms with a specified
identification of their canonical algebra with \(A\).

All these maps commute with arbitrary change of base. On the
subcategory of quadratic algebras for which \(T_A\to X\) is
smooth, the same equivalence can be formed with étale torsors:
extension to the fppf site gives an equivalence with the fppf
torsor groupoid.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{ntc:proof-torsors}
We first make the module construction precise. On an fppf cover
with a torsor section \(p_i\), the map
\(a\mapsto[p_i,a]\) identifies the proposed module with \(A\).
On an overlap write \(p_j=p_it_{ij}\). Then
\[
 [p_j,a_j]=[p_i,t_{ij}a_j],\qquad
 a_i=t_{ij}a_j,\qquad t_{ij}t_{jk}=t_{ik}.
\]
Thus the transition maps are multiplication by units of \(A\),
with exactly the displayed cocycle. They preserve addition,
scalar multiplication and the quadratic norm, because
\(N_A(t_{ij})=1\). Effective faithfully flat descent of modules
and descent of finite locally free modules give an invertible
\(A\)-module and an underlying rank-two vector bundle on \(X\)
\citep{StacksDescent023NC7,StacksFiniteFree05AYC7}.
These are the human descent results used here. On the descended
module we define addition by
\([p,a]+[p,b]=[p,a+b]\), and define scalar multiplication in the
same frame. The overlap equations prove their independence of
the frame. The same calculation descends \(N_A(a)\), its
polarization, and its homogeneous quadratic law. The local norm
has value one at \(1\), so the descended form is primitive.

Conversely, an invertible \(A\)-module has, locally on \(X\),
an \(A\)-frame. To see the needed local assertion, the finite
algebra over a local ring is semilocal. We can choose a generator
of a rank-one projective module in each residue field, lift the
finite collection using the Chinese remainder theorem, and apply
Nakayama's lemma. The resulting surjection from \(A\) to the
module is an isomorphism after localization at every maximal
ideal, and hence is an isomorphism. The frame and its inverse
extend to a neighborhood on \(X\).
In such a frame \(m\), write \(c=\nu(m)\). Then
\[
 \nu(am)=cN_A(a).
\]
The ideal of coefficients is \((c)\): all coefficients are
multiples of \(c\), while the coefficient on the square of the
unit coordinate is \(c\). Primitivity therefore says that
\(c\) is a unit. The norm-one frame scheme is locally
\(N_A(a)=c^{-1}\), and it is an fppf \(T_A\)-torsor by the
explicit frame and division maps already proved in
Theorem~\ref{pfe:thm-norm-torsor}. For clarity, over
\(R[z]/(z^2-c^{-1})\) the unit \(z\) gives the frame \(zm\).
This ring is finite free of positive rank over \(R\), and the
equation makes \(z\) a unit. If \(p,p'\) have norm one,
there is a unique unit \(t\) with \(p'=tp\), and
\(N_A(t)=1\). The two torsor comparison maps are multiplication
and this uniquely recovered coefficient.

The first map in \eqref{ntc:eq-torsor-inverses} is well defined:
\((tp)a=p(ta)\). In a norm-one frame \(p\), its inverse sends
\(ap\) to \([p,a]\). Replacing \(p\) by \(tp\) replaces
\(a\) by \(t^{-1}a\), and gives the same class. The map
preserves the form, since \(\nu(ap)=N_A(a)\).
For the other comparison, a norm-one element \([p,a]\) has
\(N_A(a)=1\), hence \(a\) is a unit with inverse its standard
conjugate. Its inverse image is \(pa\), because
\([p,a]=[pa,1]\). The relation defining the associated module
makes this inverse independent of the presentation. Both
composites are identities and both maps respect the right
\(T_A\)-action.

For an equivariant map \(\varphi:P\to P'\), the associated
map is \([p,a]\mapsto[\varphi(p),a]\). For an \(A\)-linear
isometry \(h:M\to M'\), restriction gives
\(P_\nu\to P_{\nu'}\). Evaluating the two constructions on
\([p,a]\) gives \(h(ap)=ah(p)\); thus the displayed inverse
comparisons are natural on every arrow, not just on objects.
With a varying algebra, regular multiplication by \(a\) and
by \(f(a)\) are conjugate through \(f\). Their determinants
agree. Consequently \(f\) preserves the norm and takes
\(T_A\) isomorphically to \(T_{A'}\), with inverse induced
by \(f^{-1}\). The stated semilinear map on associated modules
is well defined because
\[
 [\varphi(pt),f(a)]
 =[\varphi(p)f(t),f(a)]
 =[\varphi(p),f(ta)].
\]
Its inverse uses \((f^{-1},\varphi^{-1})\), and the formula
for composition is the composition of these two maps.
Conversely, an \(f\)-semilinear isometry \(h:M\to M'\)
restricts on norm frames to \(p\mapsto h(p)\); the equality
\(h(tp)=f(t)h(p)\) is its equivariance. The inverse is
restriction of \(h^{-1}\), and evaluation on \(ap\)
gives \(h(ap)=f(a)h(p)\), proving the same natural inverse
identities for varying algebras.

We specify the scalar-form comparison. Put
\(J_M=\det_{\mathcal O_X}M\otimes(\det_{\mathcal O_X}A)^\vee\).
An \(A\)-frame \(m\) gives the determinant-line frame
\(j_m=\det(a\mapsto am)\). The map
\[
 J_M\longrightarrow\mathcal O_X,
 \qquad j_m\longmapsto\nu(m)
\]
is an isomorphism. Indeed, for \(m'=vm\), both sides multiply
by the same unit \(N_A(v)\). It takes the determinant form
\(q_M(am)=N_A(a)j_m\) to \(\nu(am)\), with inverse
\(1\mapsto\nu(m)^{-1}j_m\). The recovered algebra acts by
the original multiplication on \(M\); on its quotient by
scalars the comparison is \(\bar a\mapsto1\wedge a\).
These are the inverse maps of
Theorem~\ref{pfe:thm-equivalence}, with the marked algebra
retained. In particular, changing an algebra identification is
accounted for by the semilinear arrow just proved.

For a map \(X'\to X\), the comparison on associated modules
sends the pullback of \([p,a]\) to \([p|_{X'},a|_{X'}]\).
In every torsor frame it is the identity on the pulled-back
algebra, hence is an isomorphism, and its inverse is the same
identity in those frames. Norm-one frames commute with base
change because they are defined by the equation \(\nu=1\).
The determinant-line comparison commutes with base change by
the wedge map on a local basis; the inverse wedge map is given
by the same basis. All diagrams above therefore commute after
arbitrary scalar extension.

Finally, when \(T_A\) is smooth, an fppf torsor is smooth over
\(X\): after its trivializing cover the morphism is the
base change of \(T_A\to X\), and smoothness is fpqc local on
the base \citep[Tag~02VL]{StacksSmoothDescent02VLC7}.
It is surjective, so it has étale local sections
\citep[Tag~055U]{StacksSmoothSections055UC7}.
The very same transition functions \(t_{ij}\) on these
sections construct an étale torsor. Extending it to the fppf
site recovers the original sheaf and its action. A map of
torsors is determined in local sections by its equivariant
formula, so this construction also gives inverse bijections
on morphisms. The counterexample in
Theorem~\ref{pfe:thm-norm-torsor}, over \(\mathbb F_2(t)\),
retains the boundary of this assertion: its frame equation
\(x^2=t^{-1}\) has an fppf solution and has no solution in
an étale residue extension. We reuse that proved example and
its algebra map \(U\mapsto t\epsilon\).
\end{proof}

\paragraph{The two flat topologies on scans 26 and 27.}
\label{ntc:par-fpqc}
The distinction between the groups in the two marginal
notes can be seen in coordinates
\citep[scans~26--27]{GrothCote84}.
Locally write \(A=R[u]/(u^2+bu+c)\). The full unit group
is the principal open where \(x^2-bxy+cy^2\) is invertible.
Its torsors correspond to invertible \(A\)-modules, by the
same descent and frame maps as above with the form omitted.
The semilocal argument in the proof gives a frame Zariski
locally on the base.

For the norm-one group the polynomial must equal one.
Its coordinate ring is free of rank two over \(R[y]\),
by division in \(x\). Thus both groups are affine, flat
and of finite presentation over the base, and each has
an identity section. For either group an fpqc torsor is
represented by an affine scheme over the base. Indeed,
the transitions between local trivializations are translations,
hence give affine descent data
\citep[Tag~0245]{Stacks}. Flatness and local finite presentation
descend from the trivializations
\citep[Tags~02L2 and 02KY]{Stacks}, and the local identity
sections give surjectivity. The torsor itself is consequently
an fppf cover, over which its diagonal is a section.
Conversely an fppf torsor is represented by the same descent
argument and its representing scheme is an fpqc sheaf.
The constructions leave the representing schemes and
equivariant maps unchanged. This gives the comparison for
both flat topologies. The equation \(x^2=t^{-1}\) above
explains why this argument cannot supply étale frames for
every norm-one torsor.

\paragraph{The binary Arf invariant.}
\label{ntc:par-arf}
On scan~24, \S2.6, Grothendieck calls the quadratic
cover \(\operatorname{Spec}_X A_q\) the Arf invariant
of the scalar binary form \(q\). He announces a distinction
between even and odd rank in a prospective extension
\citep[scan~24]{GrothCote84},
\citep[K84-02, scans~24--25]{IVK84135}.
Theorem~\ref{cfa:thm-canonical-algebra} constructs \(A_q\).
For a primitive form, Theorem~\ref{pfe:thm-equivalence}
gives the determinant presentation. The next theorem then
identifies the cover with the zero divisor of \(q\)
in the projective line bundle. For instance \(q=X^2\)
gives the double point with coordinate ring \(R[z]/(z^2)\).

For the description on scan~25 write
\(p:\operatorname{Spec}_X A\to X\). Under the affine
correspondence an invertible sheaf \(\Lambda'\) on this
cover gives \(M=p_*\Lambda'\), and its norm line is
\(J_M=\det M\otimes(\det A)^\vee\). On any open with an
\(A\)-frame \(m\), the map \(a\mapsto am\) gives the frame
of \(J_M\). Replacing \(m\) by \(vm\) multiplies that
frame by \(N_A(v)\). In it the norm of \(am\) is
\(N_A(a)\), exactly the determinant form in Theorem~\ref{pfe:thm-equivalence}.
Conversely the invertible \(A\)-module gives \(\Lambda'\)
by taking the associated sheaf on each affine inverse
image. Localization identifies these constructions on
overlaps and gives the inverse on maps.

The higher-rank construction is left open in these notes.
The list calculation on scan~2 raises a sign question
already in rank two (p.~\pageref{kap:par-loos}).

\begin{theorem}[The zero divisor is the quadratic cover]
\label{ntc:thm-cover}
Let \(A\) be a quadratic algebra on \(X\), let \(M\) be an
invertible \(A\)-module, and let
\[
 J_M=\det M\otimes(\det A)^\vee,
 \qquad q_M(x)=\det(a\mapsto ax).
\]
We use \(\mathbb P_{\mathrm{lines}}(M)\) for the bundle
representing locally split rank-one submodules of \(M\).
The zero scheme \(Z(q_M)\) is an effective Cartier divisor,
finite locally free of degree two over \(X\). There is a
canonical isomorphism
\begin{equation}
 \operatorname{Spec}_X A\longrightarrow Z(q_M),
 \qquad
 (\chi:A_T\to\mathcal O_T)
 \longmapsto (\ker\chi)M_T.
 \label{ntc:eq-character-line}
\end{equation}
Its inverse recovers the unique character with that kernel
line after an \(A\)-frame of \(M\). These maps are independent
of the frame and commute with arbitrary base change.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{ntc:proof-cover}
Work on an affine chart with
\(A=R[u]/(u^2-tu+n)\) and an \(A\)-frame of \(M\).
The determinant form in the resulting frame of \(J_M\) is
\[
 q_M(X+Yu)=X^2+tXY+nY^2.
\]
The closed subscheme of \(\mathbb P^1_R\) given by this
homogeneous equation has no point on \(Y=0\), even
scheme-theoretically: on the chart \(X\ne0\), the additional
equation \(Y=0\) makes its defining equation equal to \(1\).
It is therefore entirely in \(Y\ne0\), where its ring is
\(R[z]/(z^2+tz+n)\), with \(z=X/Y\). The exact ring maps are
\begin{equation}
 \begin{aligned}
 R[u]/(u^2-tu+n)&\longrightarrow R[z]/(z^2+tz+n),
                  &u&\longmapsto-z,\\
 R[z]/(z^2+tz+n)&\longrightarrow R[u]/(u^2-tu+n),
                  &z&\longmapsto-u.
 \end{aligned}
 \label{ntc:eq-cover-rings}
\end{equation}
They respect both relations and are inverse. This already
proves finite local freeness and degree two, including over
nonreduced rings.

For a character \(\chi\), put \(\lambda=\chi(u)\).
Then \(\lambda^2-t\lambda+n=0\), and
\[
 \ker\chi=R(u-\lambda),\qquad
 A=R\cdot1\oplus R(u-\lambda).
\]
The first assertion follows by writing
\(a+bu=(a+b\lambda)+b(u-\lambda)\).
The vector \((-\lambda,1)\) is unimodular and has norm
zero. This is precisely the projective point of
\eqref{ntc:eq-cover-rings}. Conversely a locally unimodular
vector \(a+bu\) of norm zero has \(b\) invertible locally
on its base. Indeed, in a local ring a nonunit \(b\) would
force \(a\) to be a unit, and reduction modulo the maximal
ideal would give the contradiction \(a^2=0\).
Thus its line has the unique generator of the form
\(u-\lambda\), where \(\lambda=-a/b\). The norm equation
is exactly the relation for a character. Rescaling the
unimodular vector leaves \(\lambda\) unchanged.

Multiplication by \(u\) sends \(u-\lambda\) to
\((t-\lambda)(u-\lambda)\), using the root equation.
Thus the character kernel is an ideal. Changing the
\(A\)-frame \(m\) of \(M\) to \(vm\), for an \(A\)-unit
\(v\), leaves \((\ker\chi)M\) unchanged, since
\(v\ker\chi=\ker\chi\). The inverse just recovered
therefore gives the same character in every frame. This
proves that the two local maps glue and that both composites
are the identity as functors on all schemes over \(X\).
Intrinsically, the null line is \(A\)-stable by the local
calculation, and the recovered character is the action of
\(A\) on the quotient line \(M/D\). The canonical map
\(\mathcal O\to\operatorname{End}(M/D)\) is an isomorphism:
in a line frame its inverse extracts the unique multiplication
coefficient, which is unchanged by rescaling that frame.
This gives the same \(\chi\) without a generator choice.
Under \(u'=r+su\), with \(s\) a unit, we have
\(\lambda'=r+s\lambda\) and
\(u'-\lambda'=s(u-\lambda)\); the reverse substitution
uses \(s^{-1}\). More generally an algebra/module
isomorphism \((f,g)\) transports a character to
\(\chi f^{-1}\) and its line to \(g(D)\), since
\(f(\ker\chi)=\ker(\chi f^{-1})\). The inverse pair
\((f^{-1},g^{-1})\) gives both reverse maps.
It also proves the stated projective convention: the object
is the subline \(R(u-\lambda)m\), whose corresponding
quotient in \(M^\vee\) is restriction of functionals to
that subline.

The homogeneous polynomial is monic in \(X\) in
\(R[Y][X]\). Multiplication by it is injective, by comparing
the highest coefficient in \(X\). Localization preserves
this injection. After trivializing the relevant line
bundles on the projective charts, the same injection is
the effective Cartier condition. Multiplication by the
unit introduced by a different \(A\)-frame does not
change its ideal. Finally, all formulas use polynomial
substitution, kernels with the explicit split basis
\((1,u-\lambda)\), and the two inverse ring maps
\eqref{ntc:eq-cover-rings}. Tensoring them with any
\(R\)-algebra gives exactly the corresponding formulas
there. The construction and its inverse consequently
commute with arbitrary base change.
\end{proof}
\section{Azumaya covers and the surviving quotient line}
\label{azc:sec-azumaya-cover}

We now express the quadratic cover using the algebra of
endomorphisms. This also supplies a precise formulation when
that algebra has no global rank-two splitting module. We then
compute the quotient module proposed on the following leaves
and prove the obstruction recorded in the source
\citep{GrothCote84}.

\begin{theorem}[A quadratic cover in a degree-two Azumaya algebra]
\label{azc:thm-cover}
Let \(B\) be an Azumaya algebra of degree two on a scheme
\(X\), and set \(\Sigma=B/\mathcal O_X\cdot1\).
Line subbundles \(D\subset\Sigma\) correspond bijectively
to unital subalgebras \(A\subset B\) which are rank-two
subbundles. Here and below a subbundle is a locally direct
summand. In particular \(\mathcal O_X\cdot1\subset A\)
is locally split.
The maps are inverse image under \(B\to\Sigma\) and quotient
by the scalar line. Each such \(A\) is commutative, and
\(N_{B}|_A=N_A\), where \(N_B\) is the reduced norm.

Let \(\operatorname{SB}(B)\) represent right ideals of \(B\)
which are rank-two subbundles. The closed subfunctor of
\(A\)-stable right ideals is a degree-two effective Cartier
divisor in \(\operatorname{SB}(B)\), canonically isomorphic
to \(\operatorname{Spec}_X A\). Its maps and inverse are
\begin{equation}
 \begin{aligned}
 \chi:A_T\to\mathcal O_T&\longmapsto I=(\ker\chi)B_T,\\
 I&\longmapsto
 \bigl(A_T\to A_T/(A_T\cap I)\simeq\mathcal O_T\bigr).
 \end{aligned}
 \label{azc:eq-cover-maps}
\end{equation}
The last isomorphism is the inverse of the unit map.
The same cover is the zero divisor of the reduced norm on
\(\mathbb P_{\mathrm{lines}}(A)\). All constructions commute
with arbitrary base change and with algebra isomorphisms.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{azc:proof-cover}
We use the definition that an Azumaya algebra is étale
locally a matrix algebra \citep[Tag~0A2J]{StacksAzumaya0A2JC7}.
We first check the maps that allow the local calculations to
glue. An automorphism \(\phi\) of \(M_2(R)\) is locally
conjugation by an invertible matrix. Indeed, the idempotents
\(p_i=\phi(e_{ii})\) split \(R^2\) into their images.
The maps \(\phi(e_{12})\) and \(\phi(e_{21})\) give
inverse isomorphisms between these images. At a local ring,
both images therefore have rank one. Choose a basis vector
\(v_1\) of the first image and put
\(v_2=\phi(e_{21})v_1\). Then
\[
 \phi(e_{ij})v_k=\delta_{jk}v_i.
\]
The matrix \(g\) with columns \(v_1,v_2\) is invertible
and satisfies \(\phi(b)=gbg^{-1}\) on all four matrix
units and hence on all matrices. Two such matrices differ
by a scalar unit, because commuting with both diagonal
matrix units makes a matrix diagonal, and commuting with
\(e_{12}\) makes its diagonal entries equal. In particular,
determinants, traces and the induced projective line maps
are independent of this choice. This constructs the
reduced norm and trace and their compatibility on overlaps.

The unit of \(B\) is nonzero in every fibre, as one sees
over a splitting field. In a local basis some coordinate of
the unit is therefore invertible near any given point.
Dividing that coordinate function by its value at the unit
gives a local retraction onto the scalar line. The same
argument applies inside a unital subbundle \(A\). Neither
retraction needs to be global.

Now work on a matrix chart \(B=\operatorname{End}(E)\).
The four matrix units form a basis over the base ring.
Locally the inverse image of \(D\) has the form
\(A=\mathcal O\cdot I+\mathcal O\cdot u\), with \(u\)
lifting a generator of \(D\). Cayley--Hamilton gives
\[
 u^2-\operatorname{tr}(u)u+\det(u)I=0,
\]
so the inverse image is a commutative subalgebra.
The line \(D\) is a subbundle precisely when the coefficients
of \(x\wedge u(x)\) generate the unit ideal, by the explicit
quotient map and inverse in the wedge-form sequence.
Theorem~\ref{cwm:thm-primitive-cyclic} therefore gives
an \(A\)-frame of \(E\) locally. The maps of inverse image and quotient
are inverse because both are taken under the same
surjection \(B\to\Sigma\). Conversely, a rank-two
subbundle \(A\) as in the statement has locally a basis
\((1,u)\), and its quotient is the stated line subbundle;
the quotient \(B/A\) is locally free, which verifies that
this line is a subbundle of \(\Sigma\). In an \(A\)-frame
of \(E\), multiplication by \(a\in A\) on \(E\) is
conjugate to regular multiplication on \(A\). Their
determinants agree. Thus \(N_B(a)=N_A(a)\), with no
restriction on the residue characteristic.

We next give the ideal--line maps. The Grassmannian of
rank-two subbundles in \(B\) has a universal
subbundle \(I\). Requiring the composite
\(I\otimes B\to B\to B/I\) to vanish defines the closed
scheme of right ideals, which is \(\operatorname{SB}(B)\).
On \(B=\operatorname{End}(E)\) it is identified with
\(\mathbb P_{\mathrm{lines}}(E)\) by
\begin{equation}
 \ell\longmapsto\operatorname{Hom}(E,\ell),
 \qquad
 I\longmapsto\operatorname{im}(I\otimes E\to E).
 \label{azc:eq-ideal-line}
\end{equation}
Here is a direct proof of both inverses. In a basis of
\(E\), right multiplication by \(e_{11},e_{22}\) decomposes
\(I\) into its two column modules. Right multiplication
by \(e_{12},e_{21}\) identifies these two modules, so each
is a rank-one direct subbundle of the corresponding column
of \(B\). For directness, apply the same idempotent to
the locally free quotient \(B/I\); the resulting quotient
of a column is locally free. The two column modules have
the same image \(\ell\subset E\), and
\(I=\ell\oplus\ell=\operatorname{Hom}(E,\ell)\).
Its evaluation image is exactly \(\ell\). These formulas
also show that starting from \(\ell\) returns \(\ell\),
and they are unchanged by a basis change. Under conjugation
by \(g\), they transport by \(\ell\mapsto g\ell\) and
\(I\mapsto gIg^{-1}\), respectively.

The closed condition \(AI\subset I\) is defined by the
vanishing of \(A\otimes I\to B/I\). In the line model it
says \(A\ell\subset\ell\). For a local generator \(x\)
of a line, this is precisely \(x\wedge ux=0\); the
unimodularity of \(x\) makes vanishing of the wedge
equivalent to membership in its line. Under an \(A\)-frame
of \(E\), this is the determinant form of
Theorem~\ref{ntc:thm-cover}. That theorem identifies the
closed scheme with \(\operatorname{Spec}A\) through
\(\chi\mapsto(\ker\chi)E\), including all nonreduced
test schemes.

We check that this local identification is exactly
\eqref{azc:eq-cover-maps}. Write
\(K=\ker\chi=R(u-\lambda)\). Multiplication by
\(u-\lambda\) on \(E\) surjects onto the direct line
\(KE\). It admits an \(R\)-linear section onto that line:
in an \(A\)-frame it sends \((u-\lambda)m\) to \(m\).
Consequently every map \(E\to KE\) factors through this
multiplication map, and
\[
 KB=\operatorname{Hom}(E,KE).
\]
An element \(a\in A\) belongs to this ideal precisely
when \(aE\subset KE\), which, after evaluating at an
\(A\)-frame, is precisely \(a\in K\). Hence
\(A\cap KB=K\). The unit identifies \(A/K\) with \(R\),
and its inverse is the original \(\chi\). Conversely,
every \(A\)-stable ideal gives the unique null line and
character just calculated, so both composites in
\eqref{azc:eq-cover-maps} are identities.

On \(\mathbb P_{\mathrm{lines}}(A)\) itself the restricted
norm is \(q_A\) of Theorem~\ref{ntc:thm-cover}, since
\(a\mapsto ax\) has determinant \(N_A(x)\).
Applying that theorem with \(M=A\) sends \(\chi\)
to the line \(K=\ker\chi\). Thus the comparison of the
two divisors is explicitly \(K\mapsto KB_T\), with inverse
\(I\mapsto A_T\cap I\). This gives equality of the represented
functors also over nonreduced bases.

The equations and maps are intrinsic in \(A\subset B\).
They therefore glue across the conjugations already
described. Cartier regularity and the degree-two basis
can be checked after the étale splitting cover: the
local equation is the monic norm polynomial of
Theorem~\ref{ntc:thm-cover}. Faithful flatness detects the
kernel of multiplication by this equation, so its
non-zero-divisor property descends. The resulting scheme
is globally \(\operatorname{Spec}_X A\) by the inverse
maps, and is finite locally free of degree two. Although
formation of an arbitrary intersection need not commute
with tensor product, the intersection in the inverse
formula here does: locally it is the explicit direct
line \(R(u-\lambda)\). Thus every formula, including
the inverse and its intersection, commutes with arbitrary
base change. Algebra isomorphisms carry the unit,
product, character, and ideals to their counterparts,
which proves the stated naturality.
\end{proof}

\paragraph{A nonsplit ambient algebra with a quadratic cover.}
\label{azc:case-hamilton}
We give a concrete object to which the preceding theorem applies.
Let
\[
 B=\mathbb R\langle i,j\rangle/
       (i^2+1,j^2+1,ij+ji),\qquad k=ij,
 \qquad A=\mathbb R[i].
\]
The classes \((1,i,j,k)\) form a basis, as is verified by
the following complex splitting and its coefficient inverse:
\begin{equation}
 \begin{aligned}
 a+bi+cj+dk&\longmapsto
   \begin{pmatrix}a+bi&c+di\\-c+di&a-bi\end{pmatrix},\\
 a&=(m_{11}+m_{22})/2,&
 b&=(m_{11}-m_{22})/(2i),\\
 c&=(m_{12}-m_{21})/2,&
 d&=(m_{12}+m_{21})/(2i).
 \end{aligned}
 \label{azc:eq-hamilton-split}
\end{equation}
The images of \(i,j\) satisfy the defining relations, and
the four displayed inverse coefficients prove that the
induced complex algebra map is an isomorphism. The cover
\(\operatorname{Spec}\mathbb C\to\operatorname{Spec}\mathbb R\)
is étale and faithfully flat, so \(B\) is Azumaya. Its
reduced norm is
\(a^2+b^2+c^2+d^2\), by the determinant of the matrix.
Every nonzero real element has inverse its conjugate divided
by this positive norm. Thus \(B\) has no idempotents other
than \(0,1\), whereas \(\operatorname{End}_{\mathbb R}
(\mathbb R^2)\) has the nonzero proper idempotent
\(\operatorname{diag}(1,0)\). An algebra isomorphism would
preserve idempotents, so no such isomorphism exists.
The subalgebra \(A\simeq\mathbb C\) nevertheless gives the
quadratic cover \(\operatorname{Spec}\mathbb C\) in
\(\operatorname{SB}(B)\), by the exact character--ideal
maps above. This example verifies the claimed formulation
without choosing a global splitting module.

\begin{theorem}[The quotient is the square of the module with a determinant twist]
\label{azc:thm-quotient-square}
Let \(A\subset\operatorname{End}_{\mathcal O_X}(E)\) be
the algebra of a primitive binary form, so that \(E\) is
an invertible \(A\)-module. Put \(L=\det_{\mathcal O_X}E\)
and \(C=\operatorname{End}_{\mathcal O_X}(E)/A\). Give
the endomorphism bundle and \(C\) the left \(A\)-action
on outputs. There are canonical \(A\)-linear isomorphisms
\begin{equation}
 \begin{aligned}
 C&\longrightarrow
       \det_A\operatorname{End}_{\mathcal O_X}(E),
       &[V]&\longmapsto I\wedge_A V,\\
 \det_A\operatorname{End}_{\mathcal O_X}(E)
   &\longrightarrow E^{\otimes_A2}\otimes_{\mathcal O_X}L^\vee.
 \end{aligned}
 \label{azc:eq-quotient-square}
\end{equation}
They commute with arbitrary base change and with isomorphisms
of the pair \((A,E)\). Twisting \(E\) by a line from
\(X\) leaves both \(\operatorname{End}(E)\) and \(C\)
canonically unchanged. Recovery of \(E\) from \(C\)
by such a twist can fail. On \(\mathbb P^1_{\mathbb Q}\), the diagonal algebra on
\(E=\mathcal O\oplus\mathcal O(1)\) has
\(C=\mathcal O(-1)\oplus\mathcal O(1)\), and no line
\(K\) makes \(E\otimes K\simeq C\), even as
\(\mathcal O\)-modules.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{azc:proof-quotient-square}
We first exhibit the determinant quotient inverse. Locally
choose a generator \(u\) of the quadratic algebra and an
\(A\)-frame \(x\) of \(E\); then \((x,ux)\) is an
\(\mathcal O\)-basis. Define \(H\) by
\(H(x)=0\), \(H(ux)=x\). Evaluation on \((x,ux)\)
identifies \(\operatorname{End}_{\mathcal O}(E)\), with
its left output action, with \(A^2\). The identity and
\(H\) have coordinates \((1,u)\) and \((0,1)\), so
they form an \(A\)-basis. More explicitly, the coordinates
of \(V\) are the unique \(a,c\in A\) such that
\(V(x)=ax\), \(V(ux)=cx\), and
\[
 V=aI+(c-au)H.
\]
The subalgebra \(A\) consists of the first summand.
The first map in \eqref{azc:eq-quotient-square} therefore
sends \(b[H]\) to \(b(I\wedge_A H)\), with inverse
\(b(I\wedge_A H)\mapsto b[H]\). It is well defined
because \(I\wedge_A aI=0\). Replacing \(H\) by
\(rI+sH\), where \(s\) is a unit, multiplies both
generators by \(s\); hence the inverse is independent of
the choices and glues.

The evaluation isomorphism and its explicit inverse are
\begin{equation}
 \begin{aligned}
 E\otimes E^\vee&\longrightarrow\operatorname{End}(E),
       &v\otimes\varphi&\longmapsto
                 (w\mapsto\varphi(w)v),\\
 V&\longmapsto\sum_{r=1}^2V(e_r)\otimes e_r^\vee.
 \end{aligned}
 \label{azc:eq-evaluation-inverse}
\end{equation}
The two composites are the identity by the dual-basis
identity \(w=\sum_re_r^\vee(w)e_r\). Thus its inverse
is independent of the chosen basis. It is \(A\)-linear
with the action on the first tensor factor. For an
invertible \(A\)-module \(M\) and a rank-two
\(\mathcal O\)-bundle \(V\), the determinant comparison
is locally
\begin{equation}
 (m\otimes v_1)\wedge_A(m\otimes v_2)
       \longmapsto m^{\otimes_A2}\otimes(v_1\wedge v_2).
 \label{azc:eq-line-det}
\end{equation}
Its inverse sends that displayed generator back to the
displayed wedge and extends \(A\)-linearly. Replacing
\(m\) by \(am\) multiplies both sides by \(a^2\);
changing \((v_1,v_2)\) by a matrix multiplies both by
its determinant. Hence these local inverses glue.
Applying this with \(M=E\), \(V=E^\vee\), and
\(\det(E^\vee)\simeq L^\vee\), proves the second
map. The latter identification sends
\(\varphi_1\wedge\varphi_2\) to the functional
\[
 e_1\wedge e_2\longmapsto
 \varphi_1(e_1)\varphi_2(e_2)
 -\varphi_1(e_2)\varphi_2(e_1);
\]
in a dual basis its inverse takes the dual determinant
frame to \(e_1^\vee\wedge e_2^\vee\).
In the preceding cyclic coordinates the full composite is
\[
 [V]\longmapsto
 (c-au)(x\otimes_Ax)\otimes(x\wedge ux)^\vee,
\]
and the inverse sends
\(b(x\otimes_Ax)\otimes(x\wedge ux)^\vee\) to \(b[H]\).
Indeed, with dual basis \((\varphi_0,\varphi_1)\),
\(I=x\otimes\varphi_0+ux\otimes\varphi_1\) and
\(H=x\otimes\varphi_1\). Their wedge maps exactly to
\(x^{\otimes_A2}\otimes(\varphi_0\wedge\varphi_1)\).

For a line \(K\) on \(X\), the map
\(V\mapsto V\otimes I_K\) identifies the two
endomorphism algebras. In a frame \(k\) of \(K\), its
inverse sends an endomorphism \(W\) to the map determined
by \(W(e\otimes k)=V(e)\otimes k\). Rescaling \(k\)
by a unit leaves \(V\) unchanged. The map carries the
action of \(A\) to the action of \(A\), so it induces
an inverse pair on quotients. On the right side of
\eqref{azc:eq-quotient-square} we use
\[
 \det(E\otimes K)\simeq L\otimes K^{\otimes2},
 \quad
 (e_1\otimes k)\wedge(e_2\otimes k)
       \longmapsto(e_1\wedge e_2)\otimes k^{\otimes2}.
\]
Its inverse is the reverse displayed map. Evaluation
cancels \(K^{\otimes2}\otimes(K^{\otimes2})^\vee\),
with inverse inserting its coevaluation element. This
gives precisely the same unchanged quotient. All maps
are expressed in bases by identity, multiplication or
wedge maps with their written inverses. They therefore
commute with arbitrary base change and with every
isomorphism of \((A,E)\). Throughout this argument the
\(A\)-action is the left action on outputs; no replacement
by a right action or a dual action has been made.
More explicitly, a compatible algebra and module
isomorphism \((f,g)\) sends \(V\) to \(gVg^{-1}\),
\(e\otimes\varphi\) to \(ge\otimes(\varphi g^{-1})\),
and the final line to itself through
\((g\otimes_f g)\otimes(\det g^{-1})^\vee\).
Each inverse uses \((f^{-1},g^{-1})\), so the evaluation
and determinant squares commute on pure tensors.
For a scalar extension \(R\to S\), the balanced tensor
comparison and inverse are
\[
 \begin{aligned}
 (e\otimes_Ae')\otimes s
     &\longmapsto(e\otimes1)\otimes_{A_S}(e'\otimes s),\\
 (e\otimes s)\otimes_{A_S}(e'\otimes t)
     &\longmapsto(e\otimes_Ae')\otimes st.
 \end{aligned}
\]
The balance relations verify both inverse identities.
The locally split basis \((I,H)\) gives the corresponding
quotient and exterior-square base-change inverses.

Finally take \(X=\mathbb P^1_{\mathbb Q}\),
\(E=\mathcal O\oplus\mathcal O(1)\), and let
\(A=\mathcal O\times\mathcal O\) act diagonally.
Locally a generator of each summand gives an \(A\)-frame,
so this is in the primitive locus. The matrix description
gives the exact quotient maps
\[
 \begin{pmatrix}a&b\\c&d\end{pmatrix}
        \longmapsto(b,c),\qquad
 (b,c)\longmapsto
        \left[\begin{pmatrix}0&b\\c&0\end{pmatrix}\right],
\]
where \(b\in\mathcal O(-1)\) and
\(c\in\mathcal O(1)\). The kernel of the first map is
exactly \(A\), and the two quotient composites are the
identity. Thus \(\det C\simeq\mathcal O\).
In local frames \((e_1,e_2)\), the canonical composite
\eqref{azc:eq-quotient-square} takes these quotient
coordinates \((b,c)\) to \((b,-c)\) in the two
idempotent components of
\((\mathcal O\oplus\mathcal O(2))\otimes\mathcal O(-1)\).
The first component of \(I\wedge V\) gives
\(b e_1^2\otimes(e_1\wedge e_2)^\vee\), and the second
gives \(-c e_2^2\otimes(e_1\wedge e_2)^\vee\).
Negating the second coordinate is also the inverse.
An isomorphism \(E\otimes K\simeq C\) would give
\(\mathcal O(1)\otimes K^{\otimes2}\simeq\mathcal O\),
or \(K^{\otimes2}\simeq\mathcal O(-1)\).

We verify the impossibility without using a classification
of vector bundles. The two standard affine charts have
rings \(\mathbb Q[t]\) and \(\mathbb Q[t^{-1}]\), which
are principal ideal domains, so a line bundle is free
on each chart. Its transition on the overlap is a unit
of \(\mathbb Q[t,t^{-1}]\), and every such unit is
\(ct^m\). Indeed, comparing the lowest and highest
exponents in a Laurent polynomial and its multiplicative
inverse forces both polynomials to have just one exponent.
Changing a frame on either affine chart multiplies this
transition by a nonzero constant, so the integer exponent
is invariant. Squaring a line transition doubles this
integer. The tautological frames \((1,t)\) and
\((t^{-1},1)\) satisfy
\((t^{-1},1)=t^{-1}(1,t)\), so
\(\mathcal O(-1)\) has exponent \(-1\) in this convention.
It is not even. This proves that
the asserted square root, and hence the proposed twist,
does not exist. The surviving formula
\eqref{azc:eq-quotient-square} and the source's rejection
are thereby both realized by exact maps.
\end{proof}

\paragraph{The line divided by its conjugate.}
\label{azc:par-ratio}
What survives if the splitting module is known only up to a
line from the base? On scans~29--30 Grothendieck considers
the ratio of a line to its conjugate
\citep[scans~29--30]{GrothCote84}.
Write \(p:Y=\operatorname{Spec}_X A\to X\), let
\(\sigma\) be conjugation on \(Y\), and denote by \(\Lambda\)
the line on \(Y\) corresponding to \(E\). Put
\(D=\det_X A\simeq A/\mathcal O_X\), by \([u]\mapsto1\wedge u\).
The norm line \(J_E=L\otimes D^\vee\) of
p.~\pageref{ntc:par-arf} satisfies
\[
 \Lambda\otimes\sigma^*\Lambda\simeq p^*J_E .
\]
Indeed, over the inverse image of a sufficiently small base
open choose an \(A\)-frame \(e\). Send \(e\otimes\sigma^*e\)
to the pullback of \(\det(a\mapsto ae)\), with inverse
given by the reverse assignment of frames. Replacing \(e\) by
\(ve\) multiplies both frames by \(v\bar v=N_A(v)\).
This is precisely the transition construction of the norm
\citep[Tags~0BCX and 0BD2]{Stacks}.

Consequently the line
\(R_\Lambda=\Lambda\otimes(\sigma^*\Lambda)^\vee\)
has frame changes \(v/\bar v\). Its norm has a canonical
trivialization, since these units have norm one.
Tensoring \(\Lambda\) by \(p^*\Theta\) for any line
\(\Theta\) on \(X\) leaves this construction unchanged
by evaluation of \(\Theta\otimes\Theta^\vee\).
What becomes of the quotient \(C\) in
Theorem~\ref{azc:thm-quotient-square}? Regarding it as a
line on \(Y\), we have
\begin{equation}
 \begin{aligned}
 R_\Lambda &\simeq \Lambda^{\otimes2}\otimes p^*J_E^\vee,\\
 C &\simeq R_\Lambda\otimes p^*D^\vee,\qquad
 N_{Y/X}(C)\simeq (D^\vee)^{\otimes2}.
 \end{aligned}
 \label{azc:eq-ratio}
\end{equation}
The first isomorphism follows by dualizing the frame map
above and contracting one copy of \(\Lambda\).
For the second use \(J_E^\vee=L^\vee\otimes D\).
The last identity follows because a unit from the base
acts on \(A\) with determinant its square. The factor
\(D^\vee\) will matter for the cokernel on scan~33
(p.~\pageref{qpa:par-cokernel-norm}).
\subsection{Source readings and comparisons}
\subsubsection*{Norm-one frames and the topology of their torsors}
\label{ntc:sf-torsors}
Cote~84, scans~26--27, folios~25--26, writes the
unit-group torsor, its norm character, and the norm-one group
\(U_A\). The next corollary identifies primitive scalar forms
with pairs consisting of a quadratic algebra and such a torsor.
For the two marginal notes and their different groups see
p.~\pageref{pfe:sf-norm-torsor}
\citep[scans~26--27]{GrothCote84}.
We retain the fppf norm sequence proved in
Theorem~\ref{fnt:thm-norm-quotient} and the explicit
characteristic-two frame obstruction of
Theorem~\ref{pfe:thm-norm-torsor}.

Theorem~\ref{ntc:thm-torsors} completes the source's
classification with the specified algebra identification,
the actual associated-module quotient, both natural inverses,
semilinear arrows when the algebra varies, and all pullback
maps. Smoothness of \(T_A\) supplies étale local sections
by the stated Stacks Project inputs. It does not change the
previously computed inseparable frame equation in the
unrestricted example. We credit the torsor formulation to
Alexander Grothendieck; the complete inverse-map presentation
and bounded topology comparison are by GPT-6 Astra (OpenAI),
ChatGPT Pro mode.

\subsubsection*{The quadratic cover and the projective convention}
\label{ntc:sf-cover}
Scans~27--29, folios~26--28, identify the quadratic
cover with the zero divisor and reduce the calculation to
\(E=A\) with its norm. Page~28 constructs a null line
from the kernel of a character and recovers the character
from the line \citep{GrothCote84}.
Theorem~\ref{ntc:thm-cover} uses the projective bundle of
included lines. Its map is \(\chi\mapsto(\ker\chi)M\),
and its inverse is the action of \(A\) on the quotient
line. The two local algebra maps \eqref{ntc:eq-cover-rings}
fix the sign and scheme structure. Both maps work on all
test rings, and the proof gives the Cartier equation and
the split kernel maps under arbitrary base change.
The original reduction and character construction are
credited to Alexander Grothendieck. The full coordinate,
nilpotent-base and inverse-map verification is by GPT-6
Astra (OpenAI), ChatGPT Pro mode.

\subsubsection*{The Azumaya formulation}
\label{azc:sf-cover}
Scan~28 replaces a rank-two module by its
endomorphism algebra. Its rank four is taken over
\(\mathcal O_X\), as the four matrix units show. The
wording on that leaf names \(E\) in this position
\citep[K84-02, scan~28]{IVK84135}.
Scan~29 uses the scalar quotient,
its included line and the reduced-norm quadric, and
distinguishes the faithful line from its strictly faithful
subbundle case \citep{GrothCote84}.
The locally cyclic algebra calculation is already proved
on p.~\pageref{cwm:case-generated-algebra}.
Theorem~\ref{azc:thm-cover} treats the primitive subbundle
case through the actual inverse image under
\(B\to B/\mathcal O\), the right-ideal scheme, and the
closed left-stability equation. Its inverse character is
recovered from \(A/(A\cap I)\) by the unit map. The
matrix-unit proof gives the exact projective line chart
and its conjugation transitions. The real Hamilton
example gives both a complex splitting and a proof that
a real rank-two splitting module does not exist.
We credit the proposed reduced-norm formulation to
Alexander Grothendieck; the complete maps, gluing and
explicit example are by GPT-6 Astra (OpenAI), ChatGPT
Pro mode. The Stacks Project's definition of Azumaya algebras is used at its stated étale-local matrix scope.

\subsubsection*{The rejected recovery and the surviving square}
\label{azc:sf-quotient-square}
In the norm identities on scan~30 the letter following
\(\sigma\) is uncertain between \(A\) and \(\Lambda\)
\citep[K84-02, S30]{IVK84135}. The ratio at the foot of
scan~29 calls for the line \(\Lambda\), as the transition
calculation on p.~\pageref{azc:par-ratio} shows. This
interpretation leaves the reading of the letter open.

Scan~30, folio~29, proposes recovering \(E\)
from \(\operatorname{End}(E)/A\) up to a line from the
base and crosses out further projective and trace-zero
formulations. Page~31 computes the left-action quotient
with one base determinant dual. Page~32 explicitly rejects
the opening supposition
\citep{GrothCote84}.
We preserve that rejection and assign no surviving open
assertion to its exact recovery claim.

Theorem~\ref{azc:thm-quotient-square} proves the retained
left-action formula by \([V]\mapsto I\wedge_A V\), its
explicit basis inverse, and the evaluation--determinant
comparison. It fixes the action on outputs throughout.
The source's discussion of right and dual actions does
not replace that chosen action inside this proof.
For \(E=\mathcal O\oplus\mathcal O(1)\), the two
off-diagonal matrix entries give the actual quotient
\(\mathcal O(-1)\oplus\mathcal O(1)\), with inverse.
The transition exponent proves that no line twist of
\(E\) has that quotient. The manuscript's surviving
formula and rejection are credited to Alexander
Grothendieck. The full
action-specific inverse maps and transition proof are
by GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\section{The quotient actions and the polar adjoint}
\label{qpa:sec-actions-adjoints}

We continue the quotient calculation of
Theorem~\ref{azc:thm-quotient-square} by making both
algebra actions and the dual conventions explicit.
We then compute the polar adjoint and the intertwiner
module on cote~84 scans~33--34
\citep{GrothCote84}.
Throughout the first part, \(A\) is a quadratic algebra
on \(X\), \(E\) is an invertible \(A\)-module,
\(B=\operatorname{End}_{\mathcal O_X}(E)\),
\(L=\det_{\mathcal O_X}E\), and \(Q=B/A\).
The embedding of \(A\) is its faithful action on \(E\).

\subsection{The balanced tensor map and both dual actions}

\begin{theorem}[The right action and the precise dual convention]
\label{qpa:thm-actions}
Under the canonical left \(A\)-linear isomorphism
\[
 Q\xrightarrow{\sim}E\otimes_A E\otimes L^\vee
                                                               \tag{1}
\]
of Theorem~\ref{azc:thm-quotient-square}, right
multiplication satisfies
\[
 [Ta]=\bar a[T].                                                 \tag{2}
\]
Let \(D=\operatorname{Hom}_{\mathcal O_X}(E,\mathcal O_X)\)
have its ordinary dual action
\((a\phi)(x)=\phi(ax)\). Let \(E^\dagger\) have the
same underlying module with action
\((a\phi)(x)=\phi(\bar a x)\).
There are canonical inverse identifications
\[
 Q\simeq E^\dagger\otimes_A E^\dagger\otimes L,\qquad
 \bar Q\simeq D\otimes_A D\otimes L,                             \tag{3}
\]
where \(a\) acts on \(\bar Q\) as \(\bar a\) acts
on \(Q\).
The quotient determinant identification is
\[
 Q\xrightarrow{\sim}\det_A B,\qquad [T]\longmapsto I\wedge_A T.
                                                               \tag{4}
\]
All these maps, with the inverses in the proof,
commute with arbitrary base change.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{qpa:proof-actions}
We identify the map in (1), including its sign, with
an explicit map whose tensor factors record the two
actions. The inverse of the tensor isomorphism
\[
 \Psi:B\xrightarrow{\sim}E\otimes E\otimes L^\vee
\]
sends \(x\otimes y\otimes\ell\) to
\(z\mapsto\ell(x\wedge z)y\).
This is the exterior-duality construction already
proved in Theorem~\ref{swf:thm-wedge}.
In a basis \(e_1,e_2\), with \(d_E=e_1\wedge e_2\),
its forward map is
\[
 \Psi\begin{pmatrix}a&b\\c&d\end{pmatrix}
 =(b e_1\otimes e_1+d e_1\otimes e_2
   -a e_2\otimes e_1-c e_2\otimes e_2)\otimes d_E^\vee .
                                                               \tag{5}
\]
Applying the displayed inverse to the four terms
recovers the four matrix entries, so both composites
are identities.

Project (5) to the tensor product balanced over \(A\).
Choose locally \(A=R[u]/(u^2-tu+n)\) and an
\(A\)-frame \(e\) of \(E\). In the \(R\)-basis
\(e,ue\), its coordinate relative to
\(\xi=e\otimes_A e\otimes(e\wedge ue)^\vee\) is
\[
 z=b+nc+(d-a-tc)u.                                               \tag{6}
\]
Indeed the terms in (5) become \(b+(d-a)u-cu^2\).
The inverse of the induced quotient map is
\[
 (z_0+z_1u)\xi\longmapsto
 \left[\begin{pmatrix}0&z_0\\0&z_1\end{pmatrix}\right].
                                                               \tag{7}
\]
Formula (6) vanishes exactly when
\(b=-nc\) and \(d=a+tc\); the resulting matrix is
\[
 aI+c\begin{pmatrix}0&-n\\1&t\end{pmatrix},
\]
which is the action of \(a+cu\in A\).
Conversely every such action matrix has zero coordinate.
Thus the kernel is exactly \(A\).
Formula (6) applied to (7) gives \(z_0+z_1u\);
subtracting the matrix in (7) from an arbitrary
matrix leaves the displayed action matrix.
These calculations prove both quotient inverse
identities.

We compare with (4) and the existing determinant
construction. Evaluation on \(e,ue\) identifies
\(B\), as a left \(A\)-module, with \(A^2\):
\[
 T\longmapsto (T(e)/e,T(ue)/e).
\]
Its inverse sends \((a,b)\) to the unique \(R\)-linear
map \(re+sue\mapsto(ra+sb)e\).
The identity and the map \(H(e)=0,\ H(ue)=e\)
have coordinates \((1,u)\) and \((0,1)\); they are
an \(A\)-basis. The decomposition is
\[
 (a,b)=a(1,u)+(b-ua)(0,1).
\]
Consequently (4) has local inverse
\(z(I\wedge_A H)\mapsto z[H]\).
The determinant comparison in the preceding theorem
sends \(I\wedge_A H\) to \(\xi\).
Formula (6) sends \(H\) to \(\xi\) as well.
The two maps are left \(A\)-linear, so agreement
on the generator \([H]\) proves that they are the
same isomorphism (1). In particular (5)--(7)
give its full coordinate inverse.

The frame calculation of GPT-6 Astra in Pro mode
\citep[P04]{IVSA02Quotient138} gives a useful check on
the two different tensor powers. Write
\[
 T(ue)-uT(e)=h_e(T)e.
\]
Thus \(h_e(T)=b-ua\) in evaluation coordinates. For
\(v=r+su\) the relation \(u^2=tu-n\) gives
\[
 T(uve)-uT(ve)=(r+s\bar u)\bigl(T(ue)-uT(e)\bigr).
\]
When \(v\) is a unit the coordinate \(h_{ve}(T)\) changes
by \(\bar v/v\), while \(\xi\) changes by
\(v^2/N_A(v)=v/\bar v\). Changing the generator to
\(r+su\) with \(s\) invertible multiplies \(h_e(T)\) by
\(s\) and \(\xi\) by \(s^{-1}\). Thus the determinant of
the rank-two factor occurs once. Neither calculation
requires an étale algebra.

For an endomorphism \(a\) coming from \(A\), the
rank-two wedge identity is
\[
 ax\wedge y=x\wedge\bar a y.                                    \tag{8}
\]
In a matrix frame the adjugate of \(a\) is
\(\operatorname{tr}(a)I-a\), and substitution of
the four entries verifies (8).
Its adjugate is precisely the action of the algebra
conjugate \(\bar a\), by the norm and trace agreement.
Left multiplication of an endomorphism acts on the
second factor of \(\Psi\). Right multiplication
acts on its first factor by \(\bar a\), because
\(\ell(x\wedge az)=\ell(\bar a x\wedge z)\).
The balanced tensor relation moves this \(\bar a\)
to the second factor. This proves (2) with the actual
map (5), rather than only with an equality of ranks.

Exterior duality sends \(x\in E\) to
\(j(x):y\mapsto x\wedge y\), a section of
\(E^\dagger\otimes L\).
Equation (8) gives
\(j(ax)(y)=j(x)(\bar a y)\), so this is \(A\)-linear
with the specified dagger action.
In a basis it sends \((x_1,x_2)\) to
\((-x_2,x_1)\otimes d_E\), and its inverse sends
\((r,s)\otimes d_E\) to \((s,-r)\).
Tensoring these maps twice over \(A\), and contracting
one copy of \(L\) against \(L^\vee\), gives the first
isomorphism in (3). Its inverse applies the two
displayed exterior-duality inverses and the reverse
line contraction. Their composites are identities
on the tensors of the local basis.

The identity on underlying \(R\)-modules identifies
\(E^\dagger\) with \(\bar D\). On tensor products,
\(\bar D\otimes_A\bar D\) is the conjugate of
\(D\otimes_A D\): the map on pure tensors is the
identity, and its inverse is the same map.
The balancing equations agree because
\(\bar a\phi\otimes\psi=\phi\otimes\bar a\psi\)
ranges through the ordinary balancing equations as
\(a\) ranges through \(A\).
Conjugating the first isomorphism in (3) therefore
gives its second isomorphism with exactly the
ordinary dual action stated there.
All the constructions are intrinsic tensor,
evaluation and wedge maps. Their coordinate inverses
agree on overlaps by uniqueness of the inverse
to these maps, and their displayed identities persist
under arbitrary base change.
\end{proof}

\subsection{The determinant-polar adjoint}

\begin{theorem}[Polar skew adjointness and the intertwiner line]
\label{qpa:thm-polar-intertwiner}
For any rank-two bundle \(E\), the form on \(B=\operatorname{End}(E)\)
\[
 \beta(T,S)=\operatorname{tr}(T\bar S),\qquad
 \bar S=\operatorname{tr}(S)I-S
                                                               \tag{9}
\]
is the perfect symmetric polar form of determinant.
The adjoints of left and right multiplication are
\[
 (L_v)^*=L_{\bar v},\qquad(R_v)^*=R_{\bar v}.                    \tag{10}
\]
Consequently
\[
 \phi_u(T)=uT-T\bar u,\qquad
 \phi_u^*=\phi_{\bar u}=-\phi_u,\qquad
 \beta(\phi_u(T),T)=0.                                         \tag{11}
\]
These identities hold in every characteristic.

For \(A,E,Q\) as in the first part and a local
basis \(1,u\) of \(A\), the image of \(\phi_u\)
is exactly the embedded \(A\), its cokernel is \(Q\),
and its kernel is the invertible \(A\)-module
\[
 K=\{T:T(ax)=\bar a T(x)\}
   =\operatorname{Hom}_A(\bar E,E).
                                                               \tag{12}
\]
The equality in (12) is the identity on the underlying
maps with the conjugate action on \(\bar E\).
The polar form gives the inverse isomorphisms
\[
 \bar K\simeq Q^\vee_{\mathcal O_X}
       \simeq \operatorname{Hom}_A(Q,A)
                    \otimes_{\mathcal O_X}(A/\mathcal O_X)^\vee.
                                                               \tag{13}
\]
In the first map the underlying function of \(\eta\)
is \([T]\mapsto\beta(T,\eta)\).

For an \(A\)-frame \(e\), put \(c_e(ae)=\bar a e\).
Then
\[
 K=A c_e,\quad c_e^2=I,\quad
 c_{be}=(b/\bar b)c_e,\quad
 \det(a c_e)=-N_A(a).
                                                               \tag{14}
\]
The invertible elements of \(K\) form a torsor
under the centralizer \(A^\times\) of \(A\) in
\(B^\times\), locally parametrized by
\(a\mapsto a c_e\). Their conjugations act on
\(A\) as its canonical conjugation.
All maps in (12)--(14), including the exact images,
kernels and cokernels just specified, commute with
arbitrary base change.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{qpa:proof-polar-intertwiner}
For matrices \(T=(\begin{smallmatrix}a&b\\c&d\end{smallmatrix})\)
and \(S=(\begin{smallmatrix}a'&b'\\c'&d'\end{smallmatrix})\),
\[
 \beta(T,S)=ad'+da'-bc'-cb'
          =\det(T+S)-\det T-\det S.                             \tag{15}
\]
The basis \(E_{11},E_{12},E_{21},E_{22}\) pairs in
opposite positions with coefficients \(1,-1,-1,1\).
Its pairing matrix has determinant \(1\), and is
its own inverse. More explicitly, the functional
with values \(f_{11},f_{12},f_{21},f_{22}\) on these
four basis vectors is represented by
\[
 S=\begin{pmatrix}f_{22}&-f_{21}\\-f_{12}&f_{11}\end{pmatrix}.
                                                               \tag{16}
\]
This proves symmetry and perfectness over every ring.

Adjugation satisfies \(\overline{vw}=\bar w\bar v\);
substitution of the four matrix entries proves the
identity over the polynomial ring in those entries
and hence over every base. The cyclic identity for
trace gives
\[
\begin{split}
 \beta(vT,S)&=\operatorname{tr}(T\bar S v)
                  =\beta(T,\bar vS),\\
 \beta(Tv,S)&=\operatorname{tr}(Tv\bar S)
                  =\beta(T,S\bar v).
\end{split}                                                     \tag{17}
\]
This proves (10). It also gives
\(\phi_u^*=L_{\bar u}-R_u=\phi_{\bar u}\).
Since \(\bar u=\operatorname{tr}(u)I-u\),
\(\phi_{\bar u}=-\phi_u\), proving the middle
identity in (11).
For the last identity we compute directly:
\[
\begin{split}
 \beta(uT,T)&=\det(T)\operatorname{tr}(u),\\
 \beta(T\bar u,T)&=\det(T)\operatorname{tr}(\bar u)
                 =\det(T)\operatorname{tr}(u).
\end{split}
\]
Here \(T\bar T=\bar TT=\det(T)I\) and cyclic trace
were used. Their difference is zero without
cancelling \(2\).

For comparison, the ordinary trace pairing
\(\gamma(T,S)=\operatorname{tr}(TS)\) has
\[
 \phi_u^{*_\gamma}=R_u-L_{\bar u}.
                                                               \tag{18}
\]
This follows by moving the left factor around the
trace in each of the two terms.
Over \(\mathbb Z\), take
\(u=\operatorname{diag}(0,1)\) and \(T=S=E_{11}\).
Then \(\bar u=\operatorname{diag}(1,0)\),
\(\phi_u(T)=-E_{11}\), and
\[
 \gamma(\phi_u(T),S)+\gamma(T,\phi_u(S))=-2.
\]
Equations (17)--(18) are the exact adjoint maps
relating these two pairings and their specified
behaviors.

Return to the invertible \(A\)-module \(E\).
Write \(u^2-tu+n=0\) and identify \(B\) with \(A^2\)
by evaluation on \(e,ue\), as in the preceding proof.
For \(T\leftrightarrow(a,b)\), use
\(\bar u=t-u\) and \(u\bar u=n\) to compute
\[
 \phi_u(a,b)=(b-\bar u a,\;u(b-\bar u a)).
                                                               \tag{19}
\]
Its image is the action copy \(A\to A^2\),
\(c\mapsto(c,uc)\).
Every such pair has the preimage \((0,c)\).
Its kernel consists of \((a,\bar u a)\).
The inverse pair of split module maps is
\[
\begin{split}
 B&\longleftrightarrow K\oplus A,\\
 (a,b)&\longmapsto\bigl((a,\bar u a),\,b-\bar u a\bigr),\\
 \bigl((a,\bar u a),c\bigr)&\longmapsto(a,c+\bar u a).
\end{split}                                                     \tag{20}
\]
Both composites are the identity.
For the cokernel use the previously proved inverse
maps \(Q\leftrightarrow A\), represented by
\((a,b)\mapsto b-ua\) and \(z\mapsto[(0,z)]\).
These identify the quotient by the image in (19)
with \(Q\).

The relation \(\phi_u(T)=0\) says \(uT=T\bar u\).
Since \(1,u\) is a basis of \(A\), it is equivalent
to \(aT=T\bar a\) for every \(a\), and replacing
\(a\) by \(\bar a\) gives (12).
For \(u'=r+su\), where \(s\) is a unit,
\(\phi_{u'}=s\phi_u\), since \(\phi_r=0\) for
a scalar \(r\).
Thus the intrinsic map is
\[
 B\otimes(A/\mathcal O_X)\longrightarrow B,\qquad
 T\otimes[u]\longmapsto\phi_u(T);
\]
the action of a scalar lift cancels, and changing
a quotient-line frame scales the map by the same
unit. The local kernels, images and cokernels
therefore agree on overlaps. The splitting (20)
and the split cokernel coordinates prove their
base-change assertions.

The map \(c_e\) is \(R\)-linear, semilinear for
conjugation, and squares to the identity.
Every semilinear \(T\) is determined by \(T(e)=ae\);
it is \(a c_e\). Its inverse coefficient map is
\(T\mapsto T(e)/e\).
For \(e'=be\), direct evaluation at \(xe\) gives
\[
 c_{e'}(xe)
   =\overline{xb^{-1}}\,be
   =(b/\bar b)\bar x e ,
\]
proving the transition in (14).
In the basis \(e,ue\), the matrices are
\[
 c_e=\begin{pmatrix}1&t\\0&-1\end{pmatrix},\qquad
 a c_e=
 \begin{pmatrix}
 a_0&t a_0+n a_1\\
 a_1&-a_0
 \end{pmatrix}
 \quad(a=a_0+a_1u).
                                                               \tag{21}
\]
Their determinants give the last formula in (14).
In particular \(a c_e\) is invertible exactly when
\(a\) is a unit, with inverse \(c_e a^{-1}\).

An endomorphism commuting with \(A\) is \(A\)-linear
and is determined by its value \(ae\) on \(e\);
its inverse description is multiplication by \(a\).
The units among them correspond exactly to \(A^\times\).
This proves the stated centralizer equality by
inverse evaluation maps.
For two invertible intertwiners \(\theta,\theta'\),
\(\theta'\theta^{-1}\) centralizes \(A\) and is
the unique \(a\in A^\times\) with \(\theta'=a\theta\).
Consequently the torsor map
\((\theta,a)\mapsto(\theta,a\theta)\) has inverse
\((\theta,\theta')\mapsto(\theta,\theta'\theta^{-1})\).
The element \(c_e\) supplies a section on each
base open carrying an \(A\)-frame.
The semilinear identity gives
\(\theta a\theta^{-1}=\bar a\), as asserted.

We prove (13) with its actions and inverse maps.
For \(\eta=a c_e\) as in (21), and the quotient
representative of \(z=z_0+z_1u\) from (7),
formula (15) gives
\[
 \beta\left(
       \begin{pmatrix}0&z_0\\0&z_1\end{pmatrix},\eta\right)
       =z_1a_0-z_0a_1.                                        \tag{22}
\]
It vanishes on the embedded \(A\), either by
substitution of its two basis matrices or by (21).
Thus it defines a functional on \(Q\).
Conversely, for a functional \(f\) with
\(f(1)=p,\ f(u)=q\) in these quotient coordinates,
the inverse is
\[
 f\longmapsto(q-pu)c_e.
                                                               \tag{23}
\]
Equations (22)--(23) compose to the identity.
By (17),
\(\beta(aT,\eta)=\beta(T,\bar a\eta)\).
Hence this map from \(K\) to the ordinary
dual \(Q^\vee_R\) is conjugate \(A\)-linear, or
equivalently it is \(A\)-linear from \(\bar K\).
The formula for the forward map is intrinsic,
so its coordinate inverses glue.

Put \(\Lambda_A=A/R\) locally. The contraction
\[
\begin{split}
 A\otimes\Lambda_A^\vee&\longrightarrow A^\vee_R,\\
 a\otimes\lambda&\longmapsto
       \bigl(b\mapsto\lambda(ab\bmod R)\bigr)
\end{split}                                                     \tag{24}
\]
is \(A\)-linear for the ordinary dual action.
In the basis \(1,u\), let \(\lambda([u])=1\).
The element \(x+yu\) maps to the functional with
values \(y,x+ty\) on \(1,u\).
Its inverse sends values \(p,q\) to
\(((q-tp)+pu)\otimes\lambda\).
Both composites are identities. Since the forward
map uses the canonical quotient and multiplication,
these inverses agree under every affine change
of \(u\) and glue to (24).

Finally the adjunction isomorphism
\[
 \operatorname{Hom}_R(Q,R)
 \longleftrightarrow\operatorname{Hom}_A(Q,A^\vee_R)
\]
sends \(f\) to \(z\mapsto(a\mapsto f(az))\);
its inverse sends \(H\) to \(z\mapsto H(z)(1)\).
Linearity and the two inverse identities follow
by evaluating on \(a,z\).
Substituting (24) and using an \(A\)-frame of \(Q\)
identifies the latter module with
\(\operatorname{Hom}_A(Q,A)\otimes_R\Lambda_A^\vee\).
In that frame the map sends \(g\otimes\lambda\)
to \(z\mapsto\lambda(g(z)\bmod R)\); the preceding
inverse formulas give its inverse.
This proves (13) with both dual conventions and
the required base-line factor. Every displayed
inverse is preserved by scalar extension.
\end{proof}

\paragraph{Which line has norm one?}
\label{qpa:par-cokernel-norm}
On scan~33 Grothendieck asks for a canonical trivialization
of the norm of the cokernel \(\Delta\)
\citep[scans~33--34, 38 and~40--41]{GrothCote84}
\citep[K84-02, discussion of the cokernel]{IVK84135}.
Claude Opus~5.5 points out the missing isomorphism and
connects the earlier question on the ratio on folios~32--33
to the kernel and its torsor.
That connection is an editorial inference. To compare the
kernel with the requested cokernel we must still keep track
of the factor from the base. By (19), \(\Delta=\operatorname{coker}\phi_u
=B/A=Q\) in each local basis \(1,u\). In contrast, the
ordinary commutator gives the isomorphism
\begin{equation}
 Q\otimes_{\mathcal O_X}(A/\mathcal O_X)
 \xrightarrow{\ \sim\ }K,\qquad
 [T]\otimes[u]\longmapsto Tu-uT .
 \label{qpa:eq-commutator}
\end{equation}
It kills the scalar part of \(u\) and the multiplication
part of \(T\), and is linear for the left \(A\)-action.
In the coordinates of (19) it has values
\((b-ua,\bar u(b-ua))\) on \(e,ue\).
Hence it sends the displayed tensor to \(h_e(T)c_e\).
Its inverse takes \(z c_e\) to \([(0,z)]\otimes[u]\).
The intrinsic forward map makes these local inverses agree.

Here \(K=\operatorname{Hom}_A(\bar E,E)\) is precisely
\(R_\Lambda\) from \eqref{azc:eq-ratio}. Its normalized
form is \(-\det\), since \(-\det(zc_e)=N_A(z)\).
Thus the unit vectors are the intertwiners of determinant
\(-1\) in Corollary~\ref{rnc:cor-norm-intertwiners}.
For \(\Delta\) the norm instead takes values in
\((D^\vee)^{\otimes2}\), where \(D=A/\mathcal O_X\).
A choice of trivialization of this square gives a scalar
form. Such a choice need not exist.

For example, on \(\mathbb P^1_{\mathbb Q}\) take
\(A=\mathcal O\oplus\mathcal O(1)\) with square-zero
second summand, and take \(E=A\). The norm of \(a+w\)
is \(a^2\), as is seen on the triangular multiplication
matrix. This form is primitive. Now \(K\) has the global
frame given by conjugation, whereas \(D=\mathcal O(1)\)
and the norm line of \(\Delta\) is \(\mathcal O(-2)\).
Its transition exponent is nonzero, by the two-chart
calculation in Theorem~\ref{azc:thm-quotient-square}.
Thus even for a split endomorphism algebra the untwisted
cokernel can fail the requirement on scan~33.

The commutator also makes sense in the Azumaya algebra
of Theorem~\ref{azc:thm-cover}. There \(K\) is cut out by
\(Ta=\bar aT\) for \(a\in A\). After an étale splitting
the same calculations identify the image of \(\phi_u\)
with \(A\) and give \eqref{qpa:eq-commutator}. These
identifications descend because the maps use multiplication
and conjugation alone. The negative reduced norm on \(K\)
has the same normalization on each splitting chart.

\paragraph{The sign of the algebra trace.}
\label{qpa:case-trace-sign}
For \(A=R[u]/(u^2+b_0u+c_0)\), regular multiplication
by \(u\) and its conjugate has the matrices
\[
 L_u=\begin{pmatrix}0&-c_0\\1&-b_0\end{pmatrix},\qquad
 L_{\bar u}=\begin{pmatrix}-b_0&c_0\\-1&0\end{pmatrix}.
\]
Both traces are \(-b_0\) and both determinants
are \(c_0\). Over \(\mathbb Z\) with \(b_0=c_0=1\),
both traces are \(-1\); the displayed source
value \(+b_0\) would be \(+1\), with difference \(2\).
This computes the local sign on scan~34
through the actual regular representation.

All the matrix pairing identities (9)--(11) also
hold for a degree-two Azumaya algebra.
To see this, take its local matrix presentations
and use the reduced trace, norm and conjugation.
Transition algebra isomorphisms preserve these
three maps: the local conjugation descriptions
and their scalar ambiguity were proved in
Theorem~\ref{azc:thm-cover}.
Thus (15), (17) and (11) agree on overlaps and
descend. Equality can be checked after the
faithfully flat splitting cover, since a section
of a module that becomes zero there was already
zero. This gives the stated extension without
choosing a global matrix frame.
\subsection{Source readings and comparisons}
\subsubsection*{The quotient square with its two actions}
\label{qpa:sf-quotient-actions}
The source is cote~84, scans~31--32, folios~30--31 \citep{GrothCote84}.
The source distinguishes the left and right
multiplications before its final bracketed quotient
formula. Theorem~\ref{azc:thm-quotient-square} proves the
left-action square and determinant comparison.
Theorem~\ref{qpa:thm-actions} identifies that map with
the balanced exterior-duality tensor map and proves
the exact right-action formula
\[
 [Ta]=\bar a[T].
\]
The two quotient inverses agree on their displayed
local generator.

The dual-line expression is specified by the actual
evaluation convention. Exterior duality obeys
\[
 j(ax)(y)=j(x)(\bar a y).
\]
Thus the dual action by precomposition with
\(\bar a\) gives the left \(A\)-module \(Q\),
whereas ordinary precomposition with \(a\) gives
\(\bar Q\). The theorem writes both inverse maps.
This supplies the action convention needed in the
dual-module formulas on the two source leaves.
We retain the single determinant dual in the final
bracketed formula. The extra superscripts and
overwritten annotations in the preliminary lines
receive no new confident literal reading.

\begin{correction}[The actual polar pairing and the trace sign]
\label{qpa:sf-polar-interface}
The source is scans~33--34, folios~32--33, with the pairing and the final trace line
\citep{GrothCote84}.
The placement of a second marginal note on scan~33
remains uncertain \citep[K84-02, oblique note on scan~33]{IVK84135}.
The written pairing is
\[
 \langle\theta,\theta'\rangle
 =\operatorname{Tr}(\theta\overline{\theta'})
 =\operatorname{Tr}(\theta'\bar\theta).
\]
The conjugation mark is present in the original.
The two adjoint multiplication formulas and the
subsequent skew-adjoint conclusion are correct
with this pairing.
Theorem~\ref{qpa:thm-polar-intertwiner} proves them
with the perfect-pairing inverse and the alternating
identity in every characteristic.
Its comparison to the ordinary trace pairing is
the actual adjoint map \(R_u-L_{\bar u}\), with
the integral defect \(-2\) at the displayed
diagonal-matrix example. This comparison does not
replace the pairing actually written on the source
page by an unbarred one.

At the bottom of scan~34, the relation
\(u^2+bu+c=0\) is followed by the value
\(\operatorname{Tr}(u)=\operatorname{Tr}(\bar u)=b\).
The regular matrices on
p.~\pageref{qpa:case-trace-sign} give instead
\[
 \operatorname{Tr}(u)=\operatorname{Tr}(\bar u)=-b,
 \qquad N(u)=N(\bar u)=c.
\]
For \(u^2+u+1=0\) over \(\mathbb Z\), the actual
trace is \(-1\) and the displayed source value is
\(+1\). This exact representation verifies the
trace correction while preserving the source's
conjugating-unit construction.

\end{correction}

\subsubsection*{The conjugate action in the cokernel dual}
\label{qpa:sf-cokernel-dual}
For the distinction between the requested norm of the
cokernel and the norm on the conjugating line, see
\eqref{qpa:eq-commutator}. The missing factor is the
line \(A/\mathcal O_X\).
The upper part of scan~34 identifies the
base dual of the cokernel with the kernel through
the polar form, then describes an \(A\)-dual modulo
a line from the base. We retain the precise map:
for \(Q=B/A\) and the intertwiner module \(K\),
\[
 K\longrightarrow Q^\vee_R,\qquad
 \eta\longmapsto([T]\mapsto\beta(T,\eta)).
\]
Its equivariance is
\[
 F_K(a\eta)=\bar a F_K(\eta).
\]
Accordingly the actual ordinary-action
\(A\)-linear isomorphism proved in
Theorem~\ref{qpa:thm-polar-intertwiner} is
\[
 \bar K\simeq Q^\vee_R
   \simeq Q^\vee_A\otimes_R(A/R)^\vee .                         \tag{1}
\]
The two inverse coefficient maps in that proof
identify the base-line factor and the involution.

The unqualified replacement by the ordinary
\(A\)-dual of \(K\), even up to a line from the
base, can be tested on the same pair as the
preceding quotient-square example. Take
\[
 X=\mathbb P^1_{\mathbb Q},\quad
 A=\mathcal O_X\times\mathcal O_X,\quad
 E=\mathcal O_X\oplus\mathcal O_X(1).
\]
The two idempotents of \(A\) act on the two output
summands of \(B\). Both the quotient \(Q\) and
the conjugating kernel \(K\) consist, in their
inverse off-diagonal coordinates, of
\[
 \mathcal O_X(-1)\oplus\mathcal O_X(1),
\]
with these ordered \(A\)-actions.
The first identification is the quotient map
\((\begin{smallmatrix}a&b\\c&d\end{smallmatrix})
\mapsto(b,c)\), with inverse its off-diagonal
matrix class. The second is the same off-diagonal
matrix inclusion: the equation
\(\operatorname{diag}(1,0)T
 =T\operatorname{diag}(0,1)\) forces \(a=d=0\),
and imposes no condition on \(b,c\).
Hence the ordinary \(A\)-dual of \(K\), by
evaluation on each idempotent summand, is
\[
 K^\vee_A=\mathcal O_X(1)\oplus\mathcal O_X(-1).
\]
An \(A\)-linear isomorphism
\(Q\simeq K^\vee_A\otimes H\) for a base line
\(H\) would preserve the two idempotents.
Its first component would give \(H\simeq\mathcal O_X(-2)\);
its second would give \(H\simeq\mathcal O_X(2)\).
The Laurent-transition computation in
Theorem~\ref{azc:thm-quotient-square} proves that
these two lines have different transition exponents,
so no such isomorphism exists.
Conjugating \(K\) swaps its two idempotent actions.
For off-diagonal coordinates \((b,c)\) of \(Q\)
and \((b',c')\) of \(K\), the actual polar functional
is \(-bc'-cb'\). Thus the first map in (1) is
\[
 (b',c')\longmapsto(-c',-b'),
 \qquad(f_1,f_2)\longmapsto(-f_2,-f_1)
\]
in the reverse direction, where \(f_1,f_2\) are
the coefficient sections of the two dual lines.
Both composites are identities, and the swapped
idempotent actions make these maps \(A\)-linear.
Thus both the repaired comparison and the failure
of the indicated untwisted comparison are specified
by their actual maps.
\chapter{Reflections, discriminants, and quadratic covers}
\label{ch:quadratic-covers}
\section{Automorphisms near canonical conjugation}
\label{nca:sec-near-conjugation}

We keep the presentation convention of cote~84,
\(A=R[u]/(u^2+bu+c)\). In this convention the canonical
conjugation is \(\sigma(u)=-b-u\). Why should the action on the quotient by scalars
fail to distinguish conjugation from the identity?
In characteristic two, the signs \(+1\) and \(-1\)
coincide. Scans~35 and~39 let us see exactly where this
ambiguity occurs \citep[scans~35--36 and~39]{GrothCote84}.

\paragraph{Reading across the leaves.}
\label{nca:par-order}
To read the argument in sequence, go from scan~34 to
scans~38, 37, 36 and~35, then to scans~39--42.
The conjugating units on 34 lead to the torsor at the
head of 38. The normalization \(q(e)=1\) at the foot of
38 supplies the hypothesis for \(a\mapsto ae\) on 37.
The next leaf in this order names the reflection and states
uniqueness. The proof for the algebra begins on 35 and
finishes at the top of 39. The last sentence on 39
continues on 40 with the conjugation identity.

We follow the joins proposed by Claude Fable~5.2
in December. The folios~33, 37, 36, 35, 34, 38 and~39 are our
scans~34, 38, 37, 36, 35, 39 and~40. The earlier order proposed by Claude Opus~5.5 places the end of the
uniqueness proof before the statement. The joins concern
continuity of the argument. They do not determine the
physical pairing of the leaves.
We first solve the algebra problem and then return to
the line fixed by the reflection.

\begin{theorem}[The complete near-conjugation parameter]
\label{nca:thm-parameters}
For every commutative ring \(R\), the \(R\)-algebra
automorphisms of \(A=R[u]/(u^2+bu+c)\) inducing
\(-1\) on \(A/R\) are exactly
\begin{equation}
 \theta_\alpha(u)=-b-u+\alpha,
 \qquad 2\alpha=0,
 \qquad \alpha(\alpha-b)=0.
 \label{nca:eq-parameters}
\end{equation}
The parameter is uniquely recovered by
\(\alpha=\theta(u)-\sigma(u)\). Every such automorphism
is an involution. Its parameter functor on \(R\)-algebras
is represented by
\(R[z]/(2z,z(z-b))\).

The parameters form an additive group killed by two.
Translations \(\tau_\alpha(u)=u+\alpha\) give its
isomorphism with the group of automorphisms inducing
\(+1\) on \(A/R\); the near-conjugation family is
\(\theta_\alpha=\sigma\tau_\alpha\).
For a generator change \(u'=r+su\), with \(s\) a unit,
the exact transformations are
\begin{equation}
 b'=sb-2r,\qquad
 c'=r^2-sbr+s^2c,\qquad
 \alpha'=s\alpha.
 \label{nca:eq-generator-change}
\end{equation}
These maps and their inverses glue the classification
on a scheme and commute with arbitrary base change.
Intrinsically, \(\theta-\sigma\) factors uniquely
through a linear map \(A/\mathcal O\to\mathcal O\).
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{nca:proof-parameters}
The basis \((1,u)\) makes the quotient condition
equivalent to \(\theta(u)=-b-u+\alpha\) for a unique
\(\alpha\in R\). Put \(p(T)=T^2+bT+c\).
Since \(p(\sigma(u))=0\), direct expansion gives
\begin{equation}
 p(\sigma(u)+\alpha)
       =\alpha(\alpha-b)-2\alpha u.
 \label{nca:eq-relation-test}
\end{equation}
The basis makes its vanishing equivalent to the two
equations in \eqref{nca:eq-parameters}. Conversely these
equations make substitution into the polynomial quotient
a unital algebra endomorphism. Its matrix and square are
\[
 \begin{pmatrix}1&\alpha-b\\0&-1\end{pmatrix},
 \qquad
 \begin{pmatrix}1&\alpha-b\\0&-1\end{pmatrix}^{\!2}=I.
\]
Thus it is an automorphism and its own inverse. This
proves necessity, sufficiency, and the exact recovery
map. The alternative second equation
\(\alpha(\alpha+b)=0\) is equivalent because the two
left sides differ by \(2\alpha b\), which vanishes
by the first equation.

For an \(R\)-algebra \(S\), evaluation \(z\mapsto\alpha\)
identifies homomorphisms from \(R[z]/(2z,z(z-b))\) to
\(S\) with its solution set. The inverse takes a
homomorphism to the image of \(z\). These operations
are inverse and commute with every homomorphism of
\(R\)-algebras. This is the asserted representation,
including rings with nilpotents and the zero ring.

The equations can be written \(2\alpha=0\) and
\(\alpha^2=b\alpha\). If \(\alpha,\beta\) satisfy
them, then
\[
 (\alpha+\beta)^2-b(\alpha+\beta)=2\alpha\beta=0,
 \qquad 2(\alpha+\beta)=0.
\]
Also \(-\alpha=\alpha\). Thus the solution set is an
additive group killed by two. An automorphism inducing
\(+1\) sends \(u\) to \(u+d\). Substitution into
\(p\) gives \(2du+d^2+bd\), so its equations are
\(2d=0\), \(d(d+b)=0\). They are the same parameter
equations by the proved sign identity. Its inverse
is \(\tau_{-d}\), and
\(\tau_\alpha\tau_\beta=\tau_{\alpha+\beta}\).
Evaluation on \(u\) verifies
\[
 \sigma\tau_\alpha=\tau_\alpha\sigma=\theta_\alpha,
 \qquad
 \theta_\alpha\theta_\beta(u)=u+\beta-\alpha.
\]
Here \(\beta-\alpha=\beta+\alpha\), as just proved.
The inverse group comparison extracts the constant
\(\tau(u)-u\). This proves every group and torsor
identification used in the statement.

To check generator changes, substitute \(u=(u'-r)/s\)
into \(p(u)=0\) and multiply by \(s^2\). The resulting
monic equation is \(u'^2+b'u'+c'=0\), with exactly
\eqref{nca:eq-generator-change}. Further,
\[
 \theta(u')-\sigma(u')
       =s\bigl(\theta(u)-\sigma(u)\bigr)=s\alpha.
\]
The transformed equations follow directly from
\[
 2\alpha'=2s\alpha,\qquad
 \alpha'(\alpha'-b')
     =s^2\alpha(\alpha-b)+2rs\alpha.
\]
The inverse substitution is \(u=s^{-1}u'-s^{-1}r\),
with the explicit reverse coefficients
\[
 b=s^{-1}(b'+2r),\qquad
 c=s^{-2}(c'+rb'+r^2),\qquad
 \alpha=s^{-1}\alpha'.
\]
Substitution reverses all three forward formulas.
On parameter rings the comparison
sends \(z'\) to \(sz\), and its inverse sends \(z\)
to \(s^{-1}z'\). Substitution checks both defining
ideals and both inverse compositions.

For a second change \(u''=r'+s'u'\), the combined
change is \(u''=(r'+s'r)+(s's)u\), and the parameter
is \(s's\alpha\) by either route. This is the exact
cocycle. The linear map \(\theta-\sigma:A\to A\)
vanishes on scalars and has image in the scalar
subbundle. Hence it factors uniquely as
\[
 A\longrightarrow A/\mathcal O
    \xrightarrow{\delta}\mathcal O
    \longrightarrow A,\qquad \delta([u])=\alpha.
\]
The displayed frame change is precisely the change
of this functional. These factorizations therefore
glue. Conversely, for a functional whose coefficients
satisfy the local equations, the inverse construction
is \(\theta=\sigma+\iota\delta\pi\), with \(\pi\)
the quotient and \(\iota\) the scalar inclusion.
The local substitution calculation proves that this
map is an algebra automorphism, and the formula
makes the overlap maps identical. Under a scalar
extension, the basis, polynomial
substitution and quotient line all tensor to the
displayed formulas over the new ring. For the
functional, the map
\(\operatorname{Hom}(A/\mathcal O,\mathcal O)\otimes S
\to\operatorname{Hom}((A/\mathcal O)_S,S)\)
sends \(\delta\otimes s\) to
\([a]\otimes t\mapsto st\delta([a])\).
In a line frame its inverse extracts the coefficient
at \([u]\). These inverses glue. This gives the
claimed arbitrary base-change comparison, as a
comparison of parameter schemes and their points.
In particular, the inverse maps between the parameter
algebras after \(R\to S\) are
\[
 \begin{aligned}
 R[z]/(2z,z(z-b))\otimes_R S
       &\longrightarrow S[z]/(2z,z(z-b_S)),\\
 P(z)\otimes s&\longmapsto sP(z),
 \end{aligned}
\]
and the map taking \(s\) to \(1\otimes s\) and \(z\)
to \(z\otimes1\). Their composites fix coefficients
and the generator. We make no tensor identification
between an arbitrary solution subgroup over \(R\)
and all new solutions over \(S\).
\end{proof}

\paragraph{The dual-number family and an extra automorphism.}
\label{nca:case-dual-numbers}
For \(A=R[u]/u^2\), every algebra automorphism has the
form
\[
 u\longmapsto\lambda u+\alpha,\qquad
 \lambda\in R^\times,\quad 2\alpha=0,\quad\alpha^2=0.
\]
Indeed its triangular matrix has diagonal \((1,\lambda)\),
so invertibility requires \(\lambda\) to be a unit.
The image of \(u^2\) is \(2\lambda\alpha u+\alpha^2\),
which gives the two written equations. Conversely they
make the substitution an algebra map with inverse
\(u\mapsto\lambda^{-1}u-\lambda^{-1}\alpha\).
Both composites fix \(1,u\). With the convention that
the left map is applied after the right map, composition
is
\[
 \theta_{\lambda,\alpha}\theta_{\mu,\beta}
      =\theta_{\lambda\mu,\,\mu\alpha+\beta}.
\]
This follows by applying the left substitution to
\(\mu u+\beta\).
Over \(R=\mathbb F_2[e]/e^2\), take \(\alpha=e\)
and \(\lambda=1\). Then \(\sigma=I\), whereas
\(\theta_e(u)=u+e\ne u\); the scalar \(e\) is nonzero
in the free \(R\)-basis \((1,u)\). The map is an
involution and induces \(-1=1\) on \(A/R\).
Its residue fibers are the nonétale dual-number algebra.
This proves directly the additional automorphism allowed
by the written equations.

\begin{theorem}[The qualified uniqueness of conjugation]
\label{nca:thm-qualified-uniqueness}
Let \(A\) be a quadratic algebra on a scheme \(X\)
whose fibers are étale at every point of
\(X_0=V(2)\). Among its algebra automorphisms inducing
\(-1\) on \(A/\mathcal O_X\), canonical conjugation
is the unique one that is nonidentity on each fiber
over \(X_0\). Within this family, identity on such a
fiber is equivalent to identity on some neighborhood
of that point. Consequently the same uniqueness holds
with the source's neighborhood formulation. Canonical
conjugation itself satisfies both qualifications.

These assertions are preserved by arbitrary base
change. The functor of qualified solutions is the
terminal \(X\)-functor, with the mutually inverse
maps given by canonical conjugation and the structure
projection. The condition on \(A\) concerns its
fibers over \(V(2)\); it does not require étaleness
at the other points.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{nca:proof-qualified-uniqueness}
On a presentation chart as above, the condition on
\(A\) is equivalent to
\begin{equation}
 (2,b)=R.
 \label{nca:eq-etale-along-two}
\end{equation}
Indeed, in a residue field of characteristic two the
derivative of \(T^2+bT+c\) is \(b\). For \(b\ne0\)
the polynomial has distinct roots over an algebraic
closure and gives a separable quadratic algebra. For
\(b=0\) it becomes a square over that closure and
gives a nonreduced algebra. Thus étaleness of precisely
these fibers says that no prime contains both \(2\)
and \(b\), which is exactly \eqref{nca:eq-etale-along-two}.
This is also the finite-quadratic fiber criterion used
in the earlier norm calculations.

Write a candidate as \(\theta_\alpha\). At a point
outside \(V(2)\), the equation \(2\alpha=0\) gives
\(\alpha=0\) in the local ring. At a point \(x\in V(2)\),
the scalar \(b\) is a unit in the local ring. The
residual equation is
\(\bar\alpha(\bar\alpha-\bar b)=0\), so the residue
is either \(0\) or \(\bar b\). On this fiber
\(\theta_\alpha(u)=u+\bar\alpha-\bar b\).
It is the identity precisely in the second case.
In the nonidentity case \(\alpha\) lies in the maximal
ideal, so \(\alpha-b\) is a unit. The equation
\(\alpha(\alpha-b)=0\) then forces \(\alpha=0\)
in the local ring. Thus the qualified automorphism
equals \(\sigma\) at every stalk and hence globally.

We prove the equivalence of the two identity conditions,
which also records the exact source scope. If the
characteristic-two fiber map is the identity, then
\(\bar\alpha=\bar b\ne0\), so \(\alpha\) is a
unit in the local ring. The same equation now gives
\(\alpha=b\). From \(2\alpha=0\) we obtain \(2=0\)
in that local ring. Each equality holds on a
neighborhood after shrinking the chart. There
\[
 \theta_\alpha(u)=-b-u+b=-u=u,
\]
so the automorphism is the identity on the neighborhood.
The reverse implication follows by taking the fiber
of an identity map. For \(\sigma\), its residual
map is \(u\mapsto u-\bar b\), which is nonidentity
because \(\bar b\ne0\). Thus it is an actual member
of the qualified family. At a point outside \(V(2)\),
its quotient action \(-1\) differs from \(+1\) on
the one-dimensional residual quotient, so it is
nonidentity there as well.

We can see the exact parameter-space inverse without
only checking residual points. In
\(P=\operatorname{Spec}R[z]/(2z,z(z-b))\), the qualified
family is the open subscheme
\[
 U=D(2)\cup D(z-b).
\]
For an \(S\)-point its defining condition is
\((2,\alpha-b)S=S\), exactly the residual
nonidentity condition at every prime containing two.
On \(D(2)\), the relation \(2z=0\) gives \(z=0\),
so the coordinate ring is \(R[1/2]\). On \(D(z-b)\),
the relation \(z(z-b)=0\) also gives \(z=0\), and
the ring is \(R[1/b]\). Both isomorphisms send the
parameter to zero, with inverse induced by the scalar
inclusion. They agree on the overlap
\(R[1/(2b)]\). Equation~\eqref{nca:eq-etale-along-two}
makes these two base opens cover \(\operatorname{Spec}R\).
Consequently \(U\simeq\operatorname{Spec}R\), with
inverse maps the projection and the zero-parameter
section. These are precisely the two functor maps in
the statement, and their composites fix all scalar
sections and the zero parameter.

The ideal \((2,b)\) remains the unit ideal after any
scalar extension. The zero parameter, its inverse
projection, and the two displayed affine comparisons
tensor to the same maps over the new base. The
generator-change rule \(\alpha'=s\alpha\) preserves
the zero section. These comparisons therefore glue
on schemes and commute with arbitrary base change.
\end{proof}

\paragraph{Where the identity can occur.}
\label{nca:case-idempotent-parameter}
Under \((2,b)=R\), choose \(h,k\) with \(2h+bk=1\).
The parameter maps
\[
 \alpha\longmapsto e=k\alpha,
 \qquad e\longmapsto\alpha=be
\]
are inverse between \(2\alpha=0\), \(\alpha^2=b\alpha\)
and \(e^2=e\), \(2e=0\). Indeed
\(be=(1-2h)\alpha=\alpha\),
\(e^2=k^2b\alpha=k\alpha=e\), and
\(kbe=(1-2h)e=e\). The inverse is independent of
\(h,k\): any \(e\) with \(2e=0\) and \(be=\alpha\)
satisfies \(e=(2h+bk)e=k\alpha\).
This gives inverse coordinate-ring maps
\[
 R[z]/(2z,z(z-b))
   \simeq R[e]/(e^2-e,2e)
   \simeq R\times R/2R.
\]
The first maps send \(z\) to \(be\) and \(e\) to
\(kz\). The second map sends
\(a+de\) to \((a,\overline{a+d})\); its inverse
sends \((a,\bar v)\) to \(a+(v-a)e\). Changing the
lift \(v\) adds a multiple of \(2e\), hence changes
nothing, and both composites are the identity.
Multiplication is preserved by the orthogonal
idempotents \(1-e,e\).
The actual automorphism is
\[
 \theta=(1-e)\sigma+eI.
\]
On \(u\) its difference from \(\sigma\) is
\(e(2u+b)=be=\alpha\). The formula fixes the unit,
preserves multiplication because its mixed terms
vanish, and squares to the identity. Its identity
neighborhood locus is exactly \(D(e)\), with
\(e=1\) and \(2=0\) there. A generator change has
\(b'e=\alpha'\), so uniqueness of the inverse
parameter makes \(e\) unchanged. All these maps
therefore glue and commute with base change. The
qualified family is the first component, \(e=0\),
which gives the previous zero section exactly.

For instance over \(\mathbb Z/4\) take the split algebra
with \(u^2-u=0\). The identity is a second solution on
the closed fibre. It cannot lift with the required quotient
action, since the base has no nonzero idempotent killed by
two. Over \(\mathbb F_2\) both solutions exist, as follows.

\paragraph{The exact boundary of the qualification.}
\label{nca:case-unqualified-identity}
Over \(\mathbb F_2\), the algebra
\(A=\mathbb F_2[u]/(u^2+u)\) has inverse algebra maps
\[
 f(u)\longmapsto(f(0),f(1)),\qquad
 (a,d)\longmapsto a+(a+d)u.
\]
Evaluation verifies the two composites; multiplication
is preserved because \(u^2=u\) and its two evaluations
are the two orthogonal idempotent coordinates. Under
this identification \(\sigma(u)=u+1\) swaps the two
factors. The identity induces \(+1=-1\) on \(A/\mathbb F_2\)
but is different from \(\sigma\), since \(1\ne0\).
It corresponds to \(\alpha=b=1\) and is identity on
the characteristic-two fiber and its whole neighborhood.
Thus it violates the retained qualification. It proves
the failure of the unqualified sentence and supplies
no counterexample to Theorem~\ref{nca:thm-qualified-uniqueness}.
\subsection{Source readings and comparisons}
\subsubsection*{The two near-conjugation equations}
\label{nca:sf-parameters}
Cote~84, scan~35, folio~34, uses
\(u^2+bu+c=0\), \(\bar u=-b-u\), and
\(u'=\bar u+\alpha\). The two equations are
\(2\alpha=0\) and \(\alpha(\alpha-b)=0\).
Any emphasis on the final numeral of scan~35 leaves
the local conclusion unchanged. It is the neighborhood
of the point that has characteristic two on the identity
branch. Scan~39, folio~38, completes the local
uniqueness argument and then computes automorphisms
of the dual-number algebra
\citep{GrothCote84}.
We retain the minus sign in the source convention.
The alternative plus sign is related to it by the
exact difference \(2\alpha b\), as proved in
Theorem~\ref{nca:thm-parameters}.

That theorem gives the full solution functor,
its representing algebra, both generator-change
maps, their cocycle, and the intrinsic functional
on the scalar quotient. The dual-number example
uses the explicitly nonzero scalar \(e\) in
\(\mathbb F_2[e]/e^2\), so its extra map is proved
to differ from conjugation on the actual algebra.
The source equations and dual-number calculation
are credited to Alexander Grothendieck. The full
parameter, inverse-map and base-change presentation
is by GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\subsubsection*{The qualification and its exact placement}
\label{nca:sf-qualified-uniqueness}
The proposition on scan~36, archive folio~35, concerns a
reflection. Its last clause and the remark below it are
heavily revised. The reading we use excludes identity on
a neighborhood of any point. The proof on scans~35 and~39
excludes precisely that branch
\citep[scans~35--36 and~39]{GrothCote84}
\citep[K84-03, U35a and the note on scan~36]{IVK84135}.
The proof does not settle every word of the remark.

The separate corollary for algebra automorphisms ends
with the action on \(A/\mathcal O_X\). Compare the French transcription of folio~35 by Claude Opus~5.5
with its qualified interpretation in light of folios~34 and~38.
For the distinction and the split example see also
\citep[P05]{IVSA02Reflection139}
and \citep[SA02-K84-09]{IVR84136}.
Theorem~\ref{nca:thm-qualified-uniqueness} states the
condition used in the proof. Carrying it into the
corollary gives the valid inference.

The actual étaleness assumption concerns the
fibers over \(V(2)\). The proof identifies it
locally with \((2,b)=R\), and proves that an
identity fiber in the indicated automorphism
family extends to an identity neighborhood.
Thus its fiber formulation and the source's
neighborhood formulation are related by a proved
equivalence. The qualified parameter open
\(D(2)\cup D(z-b)\) is identified with the base
by the zero section and projection, with inverse
ring maps on both charts.

The identity on \(\mathbb F_2\times\mathbb F_2\)
violates this condition. The explicit two-root
algebra maps on p.~\pageref{nca:case-unqualified-identity}
show why the quotient action alone is insufficient.
The same example satisfies the hypotheses on the algebra
in Theorem~\ref{nca:thm-qualified-uniqueness}, but the
identity is excluded there. The
manuscript's qualified argument is credited to
Alexander Grothendieck. The full fiber--neighborhood,
parameter-open and base-change verification is
by GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\section{Reflections, determinant fibers and norm covariance}
\label{rnc:sec-reflections}

We follow the symmetry defined on cote~84 physical
pages~37--38 and its conjugation identity and covariance
on scans~40--42
\citep{GrothCote84}.
We retain the determinant sign of the later proposition
and calculate the exact multiplier in the covariance
parenthesis.
Let \((E,J,q)\) be primitive binary-form data,
let \(A=A_q\), and let \(B_q\) denote the symmetric
polar form of \(q\).
Write \(P^*\) for the open of
\(\mathbb P_{\mathrm{lines}}(E)\) consisting of
line subbundles \(D\) for which
\(q|_D:D^{\otimes2}\to J\) is an isomorphism.

The closed subscheme removed here is \(X'=\operatorname{Spec}_X A\)
on scan~41. The prime matters
\citep[scan~41]{GrothCote84},
\citep[K84-03, U41 and R42b]{IVK84135}.
Indeed, by Theorem~\ref{ntc:thm-cover} it is the divisor
\(q|_D=0\). In the universal line the complementary open
is where this section of \((D^\vee)^{\otimes2}\otimes J\)
generates that line. This describes \(P^*\) even over a
nonreduced base. For example \(q=X^2+2Y^2\)
over \(\mathbb Z/4\) is primitive. Its value \(2\) at
\((0,1)\) is nonzero but fails to generate, so the line
spanned by \((0,1)\) does not belong to \(P^*\).

\begin{theorem}[The reflection of a nonisotropic line]
\label{rnc:thm-reflection}
For a local frame \(e\) of \(D\in P^*\), let
\(q(e)^{-1}:J\to\mathcal O_X\) be the inverse
of the value-line frame \(1\mapsto q(e)\).
The formula
\[
 \sigma_D(x)=q(e)^{-1}\bigl(B_q(e,x)\bigr)e-x                 \tag{1}
\]
is independent of the frame and defines a morphism
from \(P^*\) to the endomorphism bundle.
It is an involution preserving \(q\), fixes \(D\),
induces \(-1\) on \(E/D\), and has determinant \(-1\).
Its conjugation on the associated algebra is
\[
 \sigma_D a\sigma_D^{-1}=\bar a\qquad(a\in A).                \tag{2}
\]
All assertions commute with arbitrary base change.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{rnc:proof-reflection}
For \(e'=re\), with \(r\) a unit,
\(q(e')=r^2q(e)\) and \(B_q(e',x)=rB_q(e,x)\).
The first term in (1) is multiplied by
\(r^{-2}r r=1\). This proves frame independence
and gives the identity of the two formulas on
every overlap.

The condition \(q(e)\) being a value-line frame
makes \(e\) a cyclic \(A\)-frame of \(E\).
The map \(\theta_e:A\to E,\ a\mapsto ae\), and
its full inverse were given in (6)--(7) of
Theorem~\ref{pfe:thm-equivalence}: in a binary
frame the inverse is the adjugate of \([e,Ce]\)
divided by its unit determinant \(q(e)/j\).
The two matrix products there are identities.
The norm relation is
\[
 q(ae)=N_A(a)q(e).
\]
Its polarization at \(1,a\) gives
\(B_q(e,ae)=\operatorname{Tr}_A(a)q(e)\).
Here the norm polynomial
\(N(r+su)=r^2+trs+ns^2\) gives
\(B_N(1,r+su)=2r+ts=\operatorname{Tr}(r+su)\)
directly. Formula (1) therefore becomes
\[
 \sigma_D(ae)=\bar a e,\qquad
 \sigma_D=\theta_e\circ\overline{(\,\cdot\,)}
                         \circ\theta_e^{-1}.                \tag{3}
\]
Conjugation on a quadratic algebra is an involution
and preserves its norm, as the same polynomial
and \(\bar u=t-u\) show. The two inverse maps in
(3) prove that \(\sigma_D^2=I\) and that it
preserves \(q\).
For \(a,b\in A\),
\(\overline{a\bar b}=\bar a b\).
Transporting this equality through \(\theta_e\)
proves (2) as an identity on every \(be\).
In the basis \(e,ue\), (3) has matrix
\(\begin{pmatrix}1&t\\0&-1\end{pmatrix}\), hence
determinant \(-1\).

The equality \(B_q(e,e)=2q(e)\) gives
\(\sigma_D(e)=e\). Modulo \(D\), the first term
of (1) vanishes, giving the asserted action
on \(E/D\).
To verify morphism dependence, on a chart write
\[
 q(X,Y)=(\alpha X^2+\beta XY+\gamma Y^2)j,\quad
 e=(x,y),\quad d=\alpha x^2+\beta xy+\gamma y^2 .
\]
On \(P^*\) the chosen projective chart has \(d\)
invertible, and the matrix of (1) is
\[
 \frac1d
 \begin{pmatrix}
  x(2\alpha x+\beta y)&x(\beta x+2\gamma y)\\
  y(2\alpha x+\beta y)&y(\beta x+2\gamma y)
 \end{pmatrix}-I.                                             \tag{4}
\]
Its entries are regular functions on that open.
The proved unit-scaling invariance glues these
regular formulas across the projective charts.
The base-change statement follows from the same
localized polynomial formulas and the explicit
inverse identities.
\end{proof}

\paragraph{Why the fixed line determines the reflection.}
\label{rnc:par-fixed-axis}
Suppose \(A\) is étale at every point over \(V(2)\).
Among similarities fixing \(D\) pointwise and acting by
\(-1\) on \(E/D\), the reflection is the unique one
which is the identity on no nonempty open set. This is
the line version of the assertion on scan~36
\citep[scans~36--38]{GrothCote84}, as in the reading by Claude Opus~5.5 of folio~35.

Indeed let \(g\) be such a similarity. Locally choose
a frame \(e\) of \(D\). The multiplier of \(g\) fixes
\(q(e)\), a frame of the value line, so it is one.
By Theorem~\ref{pfe:thm-equivalence} there is an algebra
automorphism \(\theta\) of \(A\) with
\(g(ae)=\theta(a)g(e)=\theta(a)e\).
Under \(a\mapsto ae\), the scalar line goes to \(D\).
Thus the quotient action becomes the action of \(\theta\)
on \(A/\mathcal O_X\), and the two identity loci agree
on every open set. Theorem~\ref{nca:thm-qualified-uniqueness}
forces \(\theta\) to be conjugation. Conversely (3)
transports conjugation to the reflection, with precisely
these properties. This also explains the role of the
normalization on scan~37. The algebra structure with
unit \(e\) is transported to \(E\) over the base ring.
With a second basis vector \(v\), the norm polynomial
\(N(x+yv)=x^2+txy+ny^2\) determines the relation
\(v^2=tv-n\) and hence the multiplication.

In characteristic two with trace identically zero the
calculation changes. Conjugation is then the identity
since \(\bar a=\operatorname{Tr}(a)-a\).
It is the sum of identity and conjugation that vanishes.
This is the distinction needed in reading the marginal
note on scan~39 \citep[K84-03, U39]{IVK84135}.

\begin{corollary}[The determinant-minus-one intertwiner torsor]
\label{rnc:cor-norm-intertwiners}
Let \(K=\operatorname{Hom}_A(\bar E,E)\) be the
intertwiner line of
Theorem~\ref{qpa:thm-polar-intertwiner}, and put
\[
 T_A=\ker(N:A^\times\to\mathbb G_m),\qquad
 \Pi_-=\{\theta\in K:\det\theta=-1\}.
\]
The determinant condition makes each \(\theta\)
invertible. The sheaf \(\Pi_-\) is a Zariski
locally trivial \(T_A\)-torsor.
For an \(A\)-frame \(e\), its inverse coordinates are
\[
 T_A\longleftrightarrow\Pi_-,
 \qquad a\longmapsto a c_e,\quad
 \theta\longmapsto\theta(e)/e,
 \qquad c_e(ae)=\bar a e.                                    \tag{5}
\]
The left action-pair map and inverse are
\[
 (\theta,a)\longmapsto(\theta,a\theta),\qquad
 (\theta,\theta')\longmapsto
                  (\theta,\theta'\theta^{-1}).               \tag{6}
\]
Right multiplication by \(a\in T_A\) is left
multiplication by \(\bar a=a^{-1}\).

The determinant-plus-one locus has the frame equation
\[
 \Pi_+=\{a c_e:N_A(a)=-1\}.
\]
Over the finite free cover \(R[z]/(z^2+1)\),
the maps \(\theta\mapsto z\theta\) and
\(\eta\mapsto-z\eta\) are inverse equivariant
isomorphisms \(\Pi_-\leftrightarrow\Pi_+\).
\end{corollary}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{rnc:proof-norm-intertwiners}
We use the already proved exact maps \(K=A c_e\),
\(c_e^2=I\), and \(\det(a c_e)=-N_A(a)\).
Thus the determinant equation in (5) is precisely
\(N_A(a)=1\). Such \(a\) has inverse \(\bar a\).
Consequently (5) has both identity composites,
and \(\theta=a c_e\) has inverse \(c_e a^{-1}\).
The section \(c_e\) exists on every base open
with an \(A\)-frame, proving Zariski local
triviality. For a frame change \(e'=be\),
\(c_{e'}=(b/\bar b)c_e\), and
\(N(b/\bar b)=1\); this is its exact norm-one
transition. The products of these factors on
triple overlaps give the same change of frame,
so they satisfy the torsor cocycle.

The quotient \(\theta'\theta^{-1}\) in (6)
centralizes \(A\), hence is multiplication by a
unique element of \(A^\times\), through the inverse
centralizer maps proved in
Theorem~\ref{qpa:thm-polar-intertwiner}.
Its norm is the ratio of the two determinants,
which is \(1\). The two composites in (6) are
identities by multiplication and inversion.
The relation \(\theta a=\bar a\theta\) gives the
right-action formula. Its corresponding action-pair
inverse is \((\theta,\theta')\mapsto
(\theta,\theta^{-1}\theta')\), with the same
norm calculation.

For determinant \(+1\), the equation
\(-N(a)=1\) is \(N(a)=-1\).
The algebra \(R[z]/(z^2+1)\) is free of rank two
and faithfully flat of finite presentation.
Its element \(z\) is a unit with inverse \(-z\).
Scalar multiplication by \(z\) on a rank-two
module multiplies its determinant by \(z^2=-1\).
It takes \(\Pi_-\) to \(\Pi_+\); the reverse
map is multiplication by \(-z\).
Both composites multiply by \(-z^2=1\).
The scalar commutes with the \(A\)-action, so
these maps preserve the intertwining identity
and are equivariant. This specifies the relation
between the two determinant fibers on that cover.
\end{proof}

\begin{theorem}[Reflection covariance and the exact norm denominator]
\label{rnc:thm-covariance}
The map \(f:P^*\to\Pi_-\), \(D\mapsto\sigma_D\),
satisfies
\[
\begin{split}
 f(uD)&=u f(D)u^{-1}
       =(u/\bar u)f(D)\\
      &=f(D)(\bar u/u)
       =f(D)\bar u^{\,2}/N_A(u)
             \qquad(u\in A^\times).
\end{split}                                                     \tag{7}
\]
On the norm-one group these multipliers become
\(u^2\) on the left and \(\bar u^2\) on the right.
The denominator in the last expression of (7)
is required for general units.

In an \(A\)-frame \(e\), the inverse sheaf maps
\[
\begin{split}
 A^\times/\mathbb G_m&\longleftrightarrow P^*,\\
 [u]&\longmapsto\mathcal O_X(ue),\\
 D=\mathcal O_Xx&\longmapsto[\theta_e^{-1}(x)]
\end{split}                                                     \tag{8}
\]
identify \(f\), using (5), with the actual group map
\[
 [u]\longmapsto u/\bar u.                                      \tag{9}
\]
For the characteristic-two dual numbers, every
reflection in (1) is the identity; under the
explicit coordinates
\[
 T_A\simeq\mu_2\times\mathbb G_a,\qquad
 (a,t)\longleftrightarrow a(1+t\epsilon),
\]
the point \(1+\epsilon\) is outside the image
of (9), including after every faithfully flat
base change from the nonzero field.
All the displayed maps commute with arbitrary
base change.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{rnc:proof-covariance}
In a frame of \(D\), formula (3) identifies
\(f(D)\) with \(c_e\). The cyclic-frame change
\(e\mapsto ue\) gives
\[
 c_{ue}=(u/\bar u)c_e.
\]
It also gives \(c_{ue}=u c_eu^{-1}\), by evaluating
at \(ae\). Finally \(c_ea=\bar a c_e\), so
moving the left multiplier through \(c_e\)
gives the right multiplier \(\bar u/u\).
The identity \(u\bar u=N_A(u)\) gives
\(\bar u/u=\bar u^2/N_A(u)\).
These prove every equality in (7).
For a norm-one \(u\), \(\bar u=u^{-1}\);
substitution gives the stated two squares.

Here is an explicit test of the unrestricted
right square. Over \(\mathbb Q\), let
\(A=\mathbb Q\times\mathbb Q\), let \(E=A\), and
let \(q(X,Y)=XY\).
The canonical algebra presentation is
\(\mathbb Q[U]/(U^2-U)\), identified with \(A\)
by \(U\mapsto(0,1)\); the inverse is
\((x,y)\mapsto x+(y-x)U\).
These maps preserve the product and compose
to the identity. Take \(e=(1,1)\) and \(D=\mathbb Qe\).
Then \(q(e)=1\) and
\[
 f(D)=\begin{pmatrix}0&1\\1&0\end{pmatrix}=S.
\]
For the scalar unit \(u=(2,2)\), \(uD=D\),
\(u/\bar u=1\) and \(N_A(u)=4\).
Thus \(f(uD)=S\), while \(f(D)\bar u^2=4S\);
the latter minus the former is the nonzero matrix
\(3S\). Formula (7), with its denominator \(4\),
gives exactly \(S\).

The same split example explains why the side of the
square matters even at norm one. Let \(u=(2,1/2)\).
As endomorphisms of the split plane we have
\[
 u^2 S=\begin{pmatrix}0&4\\1/4&0\end{pmatrix}
       =S\bar u^2,\qquad
 S u^2=\begin{pmatrix}0&1/4\\4&0\end{pmatrix}.
\]
Thus the last line of scan~42 gives the left action.
For the parenthetical right action see
p.~\pageref{rnc:sf-covariance}.

We verify (8) as sheaf maps. The line
\(\mathcal O_X(ue)\) is a direct summand, since
\(ue\) is an \(A\)-frame and hence a primitive
vector in the underlying rank-two module.
Its value is \(N(u)q(e)\), a frame of \(J\),
so the line belongs to \(P^*\).
A scalar unit changes its generator and leaves
the line fixed.
Conversely let \(x\) be a local generator of
a line in \(P^*\). Its cyclic inverse
\(v=\theta_e^{-1}(x)\) satisfies
\(q(x)=N(v)q(e)\), so \(N(v)\) is a unit.
The inverse \(v^{-1}=N(v)^{-1}\bar v\) makes
\(v\) a unit of \(A\).
Replacing \(x\) by a scalar unit multiple
changes \(v\) by the same scalar unit; its
quotient class is unchanged.
The two composites return \([u]\) and its
generated line, respectively.
For the possible stabilizer, equality
\(\mathcal O_X(ue)=\mathcal O_X(ve)\)
makes their two local line generators differ
by a unique scalar unit, by the invertible-line
generator argument of
Theorem~\ref{swf:thm-similarity}. Applying
\(\theta_e^{-1}\) gives the same relation
between \(u\) and \(v\). Thus (8) has the
asserted inverse after sheafification as well.
The frame calculation \(c_{ue}=(u/\bar u)c_e\)
now proves (9).

We can also identify (9) with the previously proved
norm quotient maps without assigning it an
unsupported inverse. In the isomorphism
\[
 T_A/\mu_2\xrightarrow{\sim}A^\times/\mathbb G_m
\]
of Theorem~\ref{fnt:thm-norm-quotient},
the forward map sends \([v]\) to \([v]\).
The inverse of \([u]\) is obtained on the finite
free cover with \(r^2=N(u)\) as \([r^{-1}u]\).
Changing the square root changes this by \(\mu_2\);
changing the scalar representative changes its
class by the same normalization rule. The two
inverse composites and descent were proved there.
Composing the forward map with (9) sends
\([v]\) to \(v/\bar v=v^2\).
Under (5) and (8) this is exactly the square
multiplier of the reflection.

Finally let \(k\) be a nonzero field of
characteristic two, and
\(A=k[\epsilon]/(\epsilon^2)\), \(E=A\),
\(q(x+y\epsilon)=x^2\).
Its associated algebra is the same dual-number
algebra under \(U\mapsto\epsilon\) and inverse
\(\epsilon\mapsto U\), from the presentation
with coefficients \((1,0,0)\).
Conjugation is the identity on \(A\) and on every
base change. The polar form of \(q\) is zero.
Consequently (1) is \(-I=I\) on every nonisotropic
line, and \(c_e=I\).
Here \(\Pi_-=T_A\), since \(-1=1\).
For a norm-one element \(a+b\epsilon\),
\(a^2=1\), and the inverse coordinates are
\[
 (a,t)\longmapsto a(1+t\epsilon),\qquad
 a+b\epsilon\longmapsto(a,a^{-1}b).
\]
Multiplication adds \(t\) and multiplies \(a\),
giving the indicated product group scheme.
The quotient \(A^\times/\mathbb G_m\) itself
has coordinates
\[
 [a+b\epsilon]\longmapsto b/a,\qquad
 t\longmapsto[1+t\epsilon],
\]
which are inverse because \(a\) is a unit.
Map (9) has constant value \(1\).
The element \(1+\epsilon\) corresponds to
\((1,1)\) in \(T_A\) and acts on \(E\) by
\(\begin{pmatrix}1&0\\1&1\end{pmatrix}\), whereas
every reflection acts by \(I\).
After every faithfully flat extension of \(k\),
the lower left coefficient \(1\) remains nonzero.
Thus this element has no preimage even locally
for that topology.
The norm, cyclic-coordinate, quotient and inverse
formulas used throughout are integral identities
with the stated units inverted. They prove all
base-change assertions.
\end{proof}
\subsection{Source readings and comparisons}
\subsubsection*{The transported reflection and its value-line frame}
\label{rnc:sf-reflection}
The source is cote~84, scans~37--38 and~40, folios~36--37 and~39
\citep{GrothCote84}.
The source transports algebra conjugation through
the norm-frame map \(a\mapsto ae\) and writes
\(\sigma_e(x)=B_q(e,x)e-x\) after \(q(e)=1\).
Theorem~\ref{rnc:thm-reflection} follows that
explicit source method and proves its inverse
maps with the existing cyclic-frame matrix.
For a general value line, the exact formula is
\[
 \sigma_D(x)=q(e)^{-1}(B_q(e,x))e-x.
\]
The unit-scaling calculation proves its
independence of \(e\); the projective-chart
matrix proves that it is a morphism in \(D\).
The determinant, quotient action and canonical
conjugation identity are verified through the
same transport, with no division by \(2\).

\subsubsection*{The two determinant fibers in the successive formulations}
\label{rnc:sf-determinant-fibers}
Compare the two normalizations in the reading of folios~37 and~39--40 by Claude Opus~5.5
and the matrix calculation in \citep[P05]{IVSA02Reflection139}.
The preliminary locus on scan~38 uses
norm \(+1\) for the conjugating endomorphism.
The later proposition on scans~40--41
uses determinant \(-1\), and its margin states
Zariski local triviality
\citep{GrothCote84}.
The exact intertwiner coordinates are
\[
 K=A c_e,\qquad \det(a c_e)=-N_A(a).
\]
Thus the determinant-minus-one locus is the
norm-one fiber in these coordinates and contains
the local section \(c_e\).
Corollary~\ref{rnc:cor-norm-intertwiners}
gives the action-pair map, inverse and cocycle.
This proves the later stated torsor assertion
at the recorded Zariski scope.

The preliminary determinant-plus-one locus is
the other specified norm fiber \(N_A(a)=-1\).
The comparison to the later locus is given
on \(R[z]/(z^2+1)\) by multiplication by \(z\),
with inverse multiplication by \(-z\).
The scalar determinant is \(z^2=-1\), and the
two composites multiply by \(-z^2=1\).
This records both source formulations together
with their exact comparison on the finite free cover.

\begin{correction}[The covariance parenthesis and its norm denominator]
\label{rnc:sf-covariance}
The source is scan~42, folio~41 \citep{GrothCote84}.
Its main covariance formula is
\(f(uD)=(u/\bar u)f(D)\) for \(u\in A^\times\).
The inserted parenthesis writes the right
multiplier \(\bar u^2\), before the subsequent
restriction to the norm-one group.
The full comparison proved in
Theorem~\ref{rnc:thm-covariance} is
\[
 (u/\bar u)f(D)
 =f(D)(\bar u/u)
 =f(D)\bar u^2/N_A(u).
\]
The stated norm-one restriction makes the last
denominator \(1\), and gives the square map
printed at the bottom of the source page.
In the comparison by Claude Opus 5.5
\citep[SA02-K84-03]{IVR84136} the norm-one substitution
\(u/\bar u=u^2\) gives the left multiplier. To put the
multiplier on the right, one must also use
\(a f(D)=f(D)\bar a\). Thus the right square at norm one
is \(\bar u^2\). Compare the reading of the insertion
and the scalar test in \citep[scan~42, R42 and R42b]{IVK84135}.

For \(A=\mathbb Q\times\mathbb Q\), \(q(X,Y)=XY\),
and \(D=\mathbb Q(1,1)\), the reflection is
\(S=(\begin{smallmatrix}0&1\\1&0\end{smallmatrix})\).
The scalar unit \(u=2\) preserves the line and
has norm \(4\). Hence \(f(2D)=S\), while the
unqualified parenthetical expression is \(4S\),
with nonzero defect \(3S\).
The same theorem supplies both inverse maps
between nonisotropic lines and
\(A^\times/\mathbb G_m\), and identifies the
reflection map with conjugation division.
Its characteristic-two dual-number calculation
specifies the constant reflection map and the
norm-one point outside its image on every
faithfully flat cover.
\end{correction}

\section{Discriminant, parity, and reconstruction}
\label{dpr:sec-reconstruction}

We use the trace and norm of multiplication in a quadratic algebra.
The dual form on scans~46--47 of cote~84 fixes the sign needed
for the reconstruction on scans~48--50
\citep{GrothCote84}. Three questions run through these leaves.
Which polynomial cuts out the cover? What survives modulo two?
Does solving the resulting square equation recover a section?
The last answer depends on the test scheme.
The affine reconstruction and the negative polar identity also occur in
\citep[\S46, Theorems~46.2--46.3, pp.~227--230]{Hua2026}. We give the maps on a scheme,
including the inverse on morphisms. Dallaporta \citep[Proposition~2.23 and Theorem~2.25]{DallaportaTypeClassification2024C7}
classifies isomorphism classes by valid triples when multiplication
by two is injective. Below, the trace and the image in the quotient
line give coordinates for the algebra and for the maps between
algebras. For the precise comparison of generators see
p.~\pageref{dpr:sf-parity-classification}.

\subsection{The retained trace and discriminant maps}
\label{dpr:case-trace-data}
For a finite locally free quadratic algebra \(A\), put
\[
 E=A^\vee,\qquad \psi(x)=x(1),\qquad
 D=A/\mathcal O,\qquad L=D^\vee=\ker\psi.
\]
We identify the last two descriptions of \(L\) by composition with the
quotient \(A\to D\); the inverse factors a functional vanishing on
\(1\) through that quotient. Locally \(1\) extends to a basis:
its image in each residual algebra is nonzero, and hence is a unimodular
vector in a local free module. Thus \(D\) and \(L\) are invertible.

We retain the trace, norm, conjugation, and generator transformations
already established in Theorems~\ref{cfa:thm-canonical-algebra} and
\ref{cfa:thm-frame-change}, Proposition~\ref{cwm:prop-discriminant-line},
and Theorem~\ref{nca:thm-parameters}. In the convention
\(A=R[u]/(u^2+bu+c)\), with dual basis \((e_0,e_1)\), their exact
expressions are
\begin{equation}
 \begin{aligned}
 T&=2e_0-be_1,&
 N&=e_0^2-be_0e_1+ce_1^2,\\
 \sigma(u)&=-b-u,&
 \delta&=T^2-4N=(b^2-4c)e_1^2\in L^{\otimes2}.
 \end{aligned}
 \label{dpr:eq-trace-data}
\end{equation}
Here the regular multiplication matrix of \(a+du\) is
\(\left(\begin{smallmatrix}a&-cd\\d&a-bd\end{smallmatrix}\right)\),
so its trace and determinant give the displayed formulas without a
choice of a scalar square root. For \(u'=r+su\), \(s\in R^\times\),
the exact basis maps are
\[
 e_0'=e_0-rs^{-1}e_1,\qquad e_1'=s^{-1}e_1,
 \qquad u=s^{-1}(u'-r).
\]
Together with
\[
 b'=sb-2r,\qquad c'=r^2-sbr+s^2c,
 \qquad b'^2-4c'=s^2(b^2-4c),
\]
these identify both sides of \eqref{dpr:eq-trace-data} on overlaps.
In particular a change of generator rescales the scalar discriminant
by exactly the square needed to compensate for the new dual basis.

\paragraph{The affine line of possible characters.}
\label{dpr:par-affine-line}
Put \(P=\psi^{-1}(1)\). Translation makes \(P\) a torsor
under \(L\). A point of \(P\) already respects the unit.
In the frame above, multiplicativity asks just that its value
\(r\) on \(u\) satisfy \(r^2+br+c=0\). Thus the character
scheme is the zero scheme in \(P\) of a quadratic polynomial
with values in \(L^{\otimes2}\) and leading term the square
on \(L\). In the split case the two projections \(x',x''\)
give the factors \((x-x')(x-x'')\), with sum of roots \(T\)
and product \(N\). This explains the minus sign in the term
\(-Tx\) on scan~46, despite the uncertainty in the oblique annotation
\citep[scans~44 and 46]{GrothCote84},
\citep[K84-03, S46]{IVK84135}.

Conversely, given such \(L,P,Q|_P\), choose a local origin of
\(P\) and a frame of \(L\). The polynomial is monic of degree
two in the resulting coordinate \(r\). Its quotient has basis
\(1,r\). Changing the origin and frame makes an invertible
affine substitution and rescales the equation by a unit.
The quotients therefore glue to a finite locally free algebra
of rank two. To see that the affine line itself is recovered,
send a point with coordinate \(a\) to the functional taking
\(1,r\) to \(1,a\). The rule respects every affine change
of \(r\), so it identifies \(P\) with the recovered unit
hyperplane, its translations with \(L\), and the monic equations
in the two frames. The same substitutions carry isomorphisms
of the triples to isomorphisms of the covers and back.
This is the zero-scheme construction on scan~46
\citep[quadratic covers, cote~84]{IVD80134}.
The homogeneous formula below extends the polynomial to \(E\)
without dividing by \(\psi(x)\).

\subsection{The sign of the dual polar form}

\begin{theorem}[The dual form and its exact polar comparison]
\label{dpr:thm-signed-polar}
For every finite locally free quadratic algebra over a commutative
base, the expression
\begin{equation}
 Q(x)=x^2-\psi(x)Tx+\psi(x)^2N
 \label{dpr:eq-dual-form}
\end{equation}
defines a quadratic map \(E\to L^{\otimes2}\), with
\(Q|_L(x)=x^2\). If \(\phi_N:A\to E\) is the polar map of the norm,
then
\begin{equation}
 Q(\phi_N(a))=-\delta N(a).
 \label{dpr:eq-negative-polar}
\end{equation}
The constructions commute with algebra isomorphisms and arbitrary
base change. Where \(\delta\) generates \(L^{\otimes2}\), the polar
map is an isomorphism, and the trivialization sending \(\delta\) to
\(1\) identifies \(Q\phi_N\) with \(-N\).
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{dpr:proof-signed-polar}
We compute in \eqref{dpr:eq-trace-data}. If \(x=se_0+te_1\),
the coefficients of \(e_0^2\) and \(e_0e_1\) in
\eqref{dpr:eq-dual-form} cancel. The remaining expression is
\begin{equation}
 Q(se_0+te_1)=(t^2+bst+cs^2)e_1^2.
 \label{dpr:eq-dual-coordinates}
\end{equation}
This proves both the landing in \(L^{\otimes2}\) and the restriction
on \(L\). The polar map and its determinant are
\[
 [\phi_N]_{(1,u),(e_0,e_1)}=
 \begin{pmatrix}2&-b\\-b&2c\end{pmatrix},
 \qquad \det\phi_N=4c-b^2.
\]
For \(y=a+du\), its two coordinates are
\(s=2a-bd\) and \(t=-ba+2cd\). Substitution into
\eqref{dpr:eq-dual-coordinates} gives
\[
 \begin{aligned}
 t^2+bst+cs^2
  &=(4c-b^2)a^2+b(b^2-4c)ad
          -c(b^2-4c)d^2\\
  &=-(b^2-4c)(a^2-bad+cd^2).
 \end{aligned}
\]
The final factor is \(N(y)\), proving
\eqref{dpr:eq-negative-polar} in every characteristic. If
\(d_0=b^2-4c\) is a unit, the exact inverse matrix is
\begin{equation}
 \phi_N^{-1}=-d_0^{-1}
 \begin{pmatrix}2c&b\\b&2\end{pmatrix}.
 \label{dpr:eq-polar-inverse}
\end{equation}
Multiplication on either side by the polar matrix gives the identity.
Conversely an invertible polar matrix has unit determinant, so
\(d_0\) is a unit. The existing quadratic \(\acute{e}\)tale criterion
in Proposition~\ref{etp:prop-etale-product} identifies precisely this
locus with the \(\acute{e}\)tale locus.

For an algebra isomorphism \(f:A\to A'\), put
\(g=(f^{-1})^\vee:E\to E'\). Conjugating regular multiplication by
\(f\) preserves trace and determinant. Hence
\(gT=T'\), \(\operatorname{Sym}^2(g)N=N'\), and
\(\psi'g=\psi\). Its restriction \(g_L:L\to L'\) therefore satisfies
\[
 Q'g=g_L^{\otimes2}Q,\qquad \phi_{N'}f=g\phi_N.
\]
The inverse maps are \(f^{-1}\), \(g^{-1}=f^\vee\), and their
restrictions. This proves isomorphism naturality with its actual maps.
For \(R\to S\), the finite free dual comparison is
\[
 A^\vee\otimes_RS\longrightarrow(A\otimes_RS)^\vee,
 \qquad \ell\otimes s\longmapsto
       (a\otimes t\longmapsto st\ell(a)).
\]
In a basis, its inverse takes a functional \(h\) to
\(\sum_i e_i^\vee\otimes h(e_i\otimes1)\).
The corresponding tensor-square maps take
\((\ell_1\otimes\ell_2)\otimes s\) to
\((\ell_1\otimes1)\otimes(\ell_2\otimes s)\), with the inverse
multiplying the two scalar coefficients. The displayed polynomial
identities commute with these maps, and their local inverses glue.
\end{proof}

The split calculation requested in the margin of scan~47
already detects the sign. With projections \(x',x''\) the
polar image of \((a,d)\) is \(d x'+a x''\).
For \(s x'+t x''\) the homogeneous polynomial factors as
\[
  \bigl(s x'+t x''-(s+t)x'\bigr)
  \bigl(s x'+t x''-(s+t)x''\bigr)=-st(x'-x'')^2.
\]
Thus the composite is \(-ad\delta\). This argument explains
the sign in the split case. The preceding polynomial identity
also covers ramified algebras, which need not split locally
as products even for the flat topology.

The positive sign has an integral counterexample. In
\(A=\mathbb Z[u]/(u^2+u)\), evaluation gives inverse algebra maps
\[
 A\longrightarrow\mathbb Z\times\mathbb Z,
 \quad f(u)\longmapsto(f(0),f(-1)),
 \qquad (a,d)\longmapsto a+(a-d)u.
\]
Here \(\delta=e_1^2\), \(N(1)=1\), and
\(\phi_N(1)=2e_0-e_1\), so
\(Q(\phi_N(1))=-e_1^2\ne e_1^2\).
Changing the chosen trivialization by \(-1\) reverses the
scalar formula. With \(\delta=T^2-4N\) fixed, the identity
of line-valued forms has the sign in \eqref{dpr:eq-negative-polar}.

\subsection{Reconstruction from a line, discriminant, and parity}

We call a scheme \(2\)-regular when multiplication by \(2\) on its
structure sheaf is injective. For an invertible module \(L\), there is
a well-defined square map
\[
 \operatorname{sq}:L/2L\longrightarrow L^{\otimes2}/4L^{\otimes2},
 \qquad \overline t\longmapsto\overline{t\otimes t}.
\]
Indeed replacing a local lift \(t\) by \(t+2h\) changes its square
by \(4(th+h^2)\); the equality \(t\otimes h=h\otimes t\) holds in
a local line frame and hence globally. This defines the map even when
\(2\) has torsion. Its use in the reconstruction below has the stated
\(2\)-regular scope.

\begin{theorem}[The full discriminant--parity groupoid]
\label{dpr:thm-parity-classification}
On a \(2\)-regular scheme \(X\), quadratic finite locally free
commutative unital \(\mathcal O_X\)-algebras, with algebra
isomorphisms, are equivalent to the following groupoid:
\[
 \begin{gathered}
 (L,\delta,\tau),\qquad L\text{ invertible},\\
 \delta\in\Gamma(X,L^{\otimes2}),\qquad
 \tau\in\Gamma(X,L/2L),\\
 \operatorname{sq}(\tau)=\delta\pmod4.
 \end{gathered}
\]
A morphism is a line isomorphism preserving \(\delta\) and \(\tau\).
The extraction functor is
\[
 L=(A/\mathcal O_X)^\vee,\qquad
 \delta=T^2-4N,\qquad
 \tau=\operatorname{Tr}\pmod2.
\]
In the last formula trace modulo two factors through
\(A/\mathcal O_X\), and we use the canonical dual comparison modulo
two. The inverse functor, with \(D=L^\vee\), is
\begin{equation}
 A_{L,\delta,\tau}=
 \{(\lambda,v)\in\mathcal O_X\oplus D:
             \lambda\bmod2=\tau(v)\}.
 \label{dpr:eq-trace-lattice}
\end{equation}
Its unit and multiplication are
\begin{equation}
 \begin{aligned}
 1_A&=(2,0),\\
 (\lambda,v)(\mu,w)
   &=\left(\frac{\lambda\mu+\delta(v,w)}2,
            \frac{\lambda w+\mu v}2\right).
 \end{aligned}
 \label{dpr:eq-lattice-product}
\end{equation}
Both halves exist uniquely as sections of the indicated modules.
The trace, conjugation, and norm are
\begin{equation}
 \operatorname{Tr}(\lambda,v)=\lambda,
 \qquad \sigma(\lambda,v)=(\lambda,-v),
 \qquad N(\lambda,v)=\frac{\lambda^2-\delta(v,v)}4.
 \label{dpr:eq-lattice-invariants}
\end{equation}
These functors, both natural inverse maps, and the displayed formulas
commute with base changes between \(2\)-regular schemes, without a
flatness requirement on the base-change morphism.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{dpr:proof-parity-classification}
Trace of a scalar \(r\) in a quadratic algebra is \(2r\), so its
reduction modulo two factors uniquely through \(D=A/\mathcal O_X\).
For an invertible \(D\), the comparison
\[
 D^\vee/2D^\vee\longrightarrow
 \operatorname{Hom}_{\mathcal O_X/2}(D/2D,\mathcal O_X/2)
\]
sends a functional to its reduction. Its inverse, in a frame \(d\),
sends a functional to its value on \(\overline d\) times the dual
frame modulo two. The inverse is independent of the frame, since both
maps evaluate on sections. Thus trace gives \(\tau\) with exactly
the indicated type. Locally writing
\(A=R[u]/(u^2-tu+n)\), we have
\(\tau=t\overline u^\vee\pmod2\) and
\(\delta=(t^2-4n)(\overline u^\vee)^2\). This proves the required
square congruence.

We now construct the inverse directly. Work locally in a frame \(d\)
of \(D\), choose a lift \(t\) of \(\tau(d)\), and put
\(d_0=\delta(d,d)\). The square congruence gives a unique section
\[
 n=\frac{t^2-d_0}{4},
\]
because multiplication by four is injective. Every section of
\eqref{dpr:eq-trace-lattice} has unique coordinates
\begin{equation}
 (\lambda,sd)=r(2,0)+s(t,d),
 \qquad r=\frac{\lambda-ts}{2}.
 \label{dpr:eq-lattice-basis}
\end{equation}
Existence is the defining congruence and uniqueness uses injectivity
of two. These formulas are inverse module maps between \(R^2\) and
the lattice, so its rank is two and \((2,0)\) is its first basis
vector.

Here the evaluation identification used in \(\delta(v,w)\) is
\[
 L^{\otimes2}\longrightarrow
 \operatorname{Hom}(D\otimes D,\mathcal O_X),\qquad
 \ell_1\otimes\ell_2\longmapsto
       (v\otimes w\longmapsto v(\ell_1)w(\ell_2)).
\]
In a frame \(d\), its inverse sends a bilinear form \(B\) to
\(B(d,d)(d^\vee)^{\otimes2}\). Evaluation on \(d\otimes d\)
and on \((d^\vee)^{\otimes2}\) verifies both composites;
inverse frame scaling proves that these maps glue.

Let \((\lambda,v)=(2r+ts,sd)\) and
\((\mu,w)=(2h+tk,kd)\). The two proposed halves in
\eqref{dpr:eq-lattice-product} are, respectively,
\[
 \begin{aligned}
 2(rh-nsk)+t(rk+hs+tsk),\qquad
 (rk+hs+tsk)d.
 \end{aligned}
\]
In particular they exist and give another lattice element. In the
basis \(1=(2,0)\), \(u=(t,d)\), their product is exactly
\begin{equation}
 (r+su)(h+ku)=(rh-nsk)+(rk+hs+tsk)u,
 \qquad u^2-tu+n=0.
 \label{dpr:eq-monic-product}
\end{equation}
Consequently the inverse basis maps identify the construction with
the monic polynomial algebra \(R[U]/(U^2-tU+n)\).
This proves the unit, associativity, commutativity, and distributive
laws, in addition to the existence and uniqueness of every half.
The formula for the product was defined intrinsically, so these
local algebras and their operations agree on overlaps.

The same local presentation gives trace \(2r+ts=\lambda\) and
norm \(r^2+rts+ns^2\). Expanding the numerator in
\eqref{dpr:eq-lattice-invariants} gives
\[
 (2r+ts)^2-d_0s^2=4(r^2+rts+ns^2),
\]
which proves that its quarter exists and is the norm. Subtracting
\((\lambda,v)\) from the scalar element
\(\lambda(2,0)\) gives \((\lambda,-v)\), proving the conjugation
formula with no extra choice.

For an original algebra \(A\), define
\begin{equation}
 \Phi_A:A\longrightarrow A_{L,\delta,\tau},
 \qquad a\longmapsto(\operatorname{Tr}(a),\overline a).
 \label{dpr:eq-reconstruction-inverse}
\end{equation}
In the presentation \(u^2-tu+n=0\), this sends
\(r+su\) to \((2r+ts,s\overline u)\).
Its inverse sends \((\lambda,s\overline u)\) to
\((\lambda-ts)/2+su\). Both composites are the identity by
substitution, and \eqref{dpr:eq-monic-product} proves that they are
algebra maps. Since \(\Phi_A\) is defined by trace and quotient,
its local inverse is independent of the presentation and glues.

In the other direction, the quotient of the reconstructed algebra
by its unit copy of \(\mathcal O_X\) is identified with \(D\) by
\((\lambda,v)\mapsto v\). Its kernel consists exactly of
\((2r,0)\); local surjectivity follows from \((t,d)\mapsto d\).
Dualizing yields the original \(L\), through the evaluation
isomorphism \(L\to L^{\vee\vee}\),
\(\ell\mapsto(v\mapsto v(\ell))\). In a frame its inverse takes
a functional to its value on the dual frame times that frame.
The computed trace and discriminant recover \(\tau\) and \(\delta\)
exactly. These are the two objectwise inverse identifications.

We specify all morphisms. An algebra isomorphism \(f:A\to A'\)
induces \(\overline f:D\to D'\) and
\(h=(\overline f^{-1})^\vee:L\to L'\).
Trace and norm are preserved by conjugation of the regular
multiplication matrices, so \(h\) preserves both data sections.
Conversely, from a data isomorphism \(h:L\to L'\), put
\(k=(h^{-1})^\vee:D\to D'\). The map
\begin{equation}
 (\lambda,v)\longmapsto(\lambda,kv)
 \label{dpr:eq-data-morphism}
\end{equation}
lands in the target lattice because \(\tau'(kv)=\tau(v)\pmod2\).
The equality \(\delta'(kv,kw)=\delta(v,w)\) proves multiplicativity
using \eqref{dpr:eq-lattice-product}; its inverse uses \(k^{-1}\).
Composition of these maps agrees with composition of the line
isomorphisms. The maps \(\Phi_A\) commute with them because trace
and quotient do. Any algebra map inducing the given data has those
same trace and quotient coordinates, so \(\Phi_{A'}\) makes it
unique. Thus the functors are fully faithful and the displayed
objectwise inverse maps are natural.

For completeness, the full coordinate overlap is also explicit.
Replace \(d\) by \(d'=sd\), with \(s\) a unit, and choose a lift
\(t'=st+2r\) of \(\tau(d')\). The reconstructed generator obeys
\[
 u'=su+r,\qquad
 n'=s^2n+srt+r^2,\qquad d_0'=s^2d_0.
\]
Its inverse is \(u=s^{-1}(u'-r)\). A second change
\(u''=s'u'+r'\) has composite
\(u''=(s's)u+(s'r+r')\), which proves the overlap cocycle and
all lift independence. These are the retained affine-generator maps
with \(b=-t\).

Finally let \(R\to S\) have two injective on both rings. The natural
map from the tensor product of the lattice to the lattice for the
pulled-back data sends
\[
 (\lambda,v)\otimes s\longmapsto(s\lambda,s v).
\]
In \eqref{dpr:eq-lattice-basis} it sends the basis \((2,0),(t,d)\)
to the corresponding basis over \(S\); its inverse sends their
\(S\)-linear combination to that same combination of the tensor
basis. The product and both inverse functors commute with this
comparison. This argument requires no flatness of \(S\) over \(R\).
The local comparisons agree by their prescribed values on pure
tensors, and therefore give the asserted scheme pullbacks.
\end{proof}

The regularity scope is necessary. Over \(\mathbb F_2\), the two
algebras
\[
 A_0=\mathbb F_2[u]/(u^2+u),\qquad
 A_1=\mathbb F_2[v]/(v^2+v+1)
\]
have identical data \(L=\mathbb F_2\), \(\delta=1\), \(\tau=1\)
under the indicated dual quotient frames. Evaluation at \(0,1\)
identifies \(A_0\) with \(\mathbb F_2\times\mathbb F_2\), with
inverse \((a,b)\mapsto a+(a+b)u\). The second polynomial has no
root in \(\mathbb F_2\), so \(A_1\) is a field. A field has no
idempotent other than \(0,1\), since \(e(e-1)=0\), whereas
\((1,0)\) is another idempotent in the product. Thus no algebra
isomorphism identifies these two algebras, although the identity
line map identifies their discriminant and parity data.

\subsection{Characters as congruence roots}

\begin{theorem}[The exact inverse from a congruence root]
\label{dpr:thm-congruence-roots}
For a quadratic algebra on a \(2\)-regular scheme, its algebra
characters \(\chi:A\to\mathcal O_X\) are in natural bijection with
\[
 \{z\in\Gamma(X,L):z^{\otimes2}=\delta,
                              \ z\bmod2=\tau\}.
\]
The inverse maps are
\begin{equation}
 z(\overline a)=2\chi(a)-\operatorname{Tr}(a),
 \qquad
 \chi_z(a)=\frac{\operatorname{Tr}(a)+z(\overline a)}2.
 \label{dpr:eq-character-inverses}
\end{equation}
Equivalently, on the affine hyperplane \(P=\psi^{-1}(1)\subset E\),
characters are exactly the zeros of \(Q\), and the bijection is
\(z=2x-T\), \(x=(T+z)/2\). It commutes with restrictions and all
base changes between \(2\)-regular test schemes. Canonical
conjugation of a character corresponds to \(z\mapsto-z\).
On arbitrary test schemes the forward map still exists naturally,
but it need not be injective or surjective.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{dpr:proof-congruence-roots}
A functional \(x\in P\) has coordinates \((1,r)\) in the dual
basis for \(A=R[u]/(u^2+bu+c)\). By
\eqref{dpr:eq-dual-coordinates},
\(Q(x)=(r^2+br+c)e_1^2\). The universal property of the polynomial
quotient identifies its vanishing with the algebra character
\(u\mapsto r\). The inverse takes a character to its underlying
linear functional; unitality is exactly \(x\in P\).

For such a character, the functional \(2\chi-T\) vanishes on
scalars, since its value on \(a1\) is \(2a-2a=0\).
It therefore factors uniquely through \(D\), defining \(z\in L\).
Its reduction modulo two is \(-T=T\), namely \(\tau\).
Expansion of \eqref{dpr:eq-dual-form} for \(\psi(x)=1\) gives
\begin{equation}
 (2x-T)^2-\delta=4Q(x).
 \label{dpr:eq-four-root}
\end{equation}
Thus every character gives the required square root without any
cancellation or regularity assumption.

Conversely suppose \(z\bmod2=\tau\). The reduction of \(T+z\)
in \(E/2E\) is zero, so it has a local half \(x\in E\).
Multiplication by two is injective on \(E\); hence the half is
unique, and local halves agree and glue. Applying \(\psi\) to
\(2x=T+z\) gives \(2\psi(x)=2\), so \(\psi(x)=1\).
Now \eqref{dpr:eq-four-root} and \(z^2=\delta\) give
\(4Q(x)=0\). Multiplication by four on the invertible
\(L^{\otimes2}\) is injective, so \(Q(x)=0\).
The first paragraph proves that \(x\) is a unital algebra character.
This establishes every division and both cancellations in
\eqref{dpr:eq-character-inverses}.

The two composites are
\(2(T+z)/2-T=z\) and
\((T+(2\chi-T))/2=\chi\), where uniqueness of the halves justifies
the displayed simplifications. Since
\(\operatorname{Tr}(\sigma a)=\operatorname{Tr}(a)\) and
\(\overline{\sigma a}=-\overline a\),
\(2\chi(\sigma a)-\operatorname{Tr}(a)=-z(\overline a)\).
This proves the conjugation comparison and its inverse.
All definitions use trace, quotient, evaluation, and the already
specified finite free dual comparison. Their pullbacks therefore
commute with the forward map over every test scheme. When the test
scheme is \(2\)-regular, uniqueness of the halves makes its inverse
commute as well. This also proves restriction and gluing.

We compute the two failures on test schemes explicitly. Start with
\(A=\mathbb Z\times\mathbb Z\), \(u=(0,1)\), so
\(u^2-u=0\), \(\delta=1\), \(\tau=1\) in the dual quotient
frame. A character over a ring \(S\) is determined by the idempotent
\(r=\chi(u)\), and its root is \(z=2r-1\).
Over \(S=\mathbb F_2\), the two idempotents \(0,1\) give distinct
characters but both map to \(z=1\); this is the only congruence root.
Over \(S=\mathbb Z/8\mathbb Z\), the only idempotents are \(0,1\):
an idempotent is either even, when \(r-1\) is a unit and \(r=0\),
or odd, when \(r\) is a unit and \(r=1\).
Their images are \(7,1\). Every odd residue is a root of
\(z^2=1\) modulo eight, since \((2k+1)^2-1=4k(k+1)\) is divisible
by eight, and every such residue also satisfies \(z\equiv1\pmod2\).
Thus the root set is \(\{1,3,5,7\}\), with \(3,5\) outside the image.
These are exact failures of the natural map just proved; no further
representability assertion is used.
\end{proof}
\subsection{Source readings and comparisons}
\subsubsection*{Trace, norm, and discriminant with their dual frames}
\label{dpr:sf-trace-data}
The heading on cote~84, scan~43, connects splittings
with parameter \(\chi\), contracted products and generalized
invariants. The working transcription reads Arf--Stiefel--Whitney.
In the transcription of folio~42 by Claude Opus~5.5
the readings are \(X\) and Hasse--Stiefel--Whitney.
The accompanying commentary reads the parameter as \(\chi\)
in view of the subsequent construction, retaining Hasse.
Neither the identity of the invariant nor the date of the
argument follows from the construction or the printer's mark.

Scan~44, folio~43, displays
\(\delta=T^2-4N\) and \(\delta=(x'-x'')^2\).
Scan~45 is blank. On scan~46 the dual polynomial lives
on the affine line of unit-preserving functionals. The
identification \(A=E^\vee\) in the annotation is the
biduality isomorphism for the locally free algebra.
Two monic equations on the same line differ by an affine
function, or equivalently by an element of
\(E^\vee\otimes L^{\otimes2}\). For a fixed trace
their difference is constant. Scan~48 gives conjugation
and trace parity \citep{GrothCote84}. For the change of
frame and the inverse construction see
pp.~\pageref{dpr:case-trace-data} and~\pageref{dpr:par-affine-line}.

\subsubsection*{The overwritten box and the negative polar identity}
\label{dpr:sf-signed-polar}
On scan~47, folio~46, the coefficient or sign immediately
before \(N(x)\delta\) in the boxed polar formula is heavily
overwritten. We do not assign an unambiguous positive glyph to that
altered portion of the image. The later sentence on the same page identifies \(Q\) with \(-N\)
after the discriminant trivialization
\citep{GrothCote84}.
With the preceding definition \(\delta=T^2-4N\),
Theorem~\ref{dpr:thm-signed-polar} proves
\(Q\phi_N=-\delta N\) and supplies an integral counterexample to
the positive reading. The target involution \(-1\), with its
identical inverse, is the exact comparison of sign conventions.

The same negative identity appears in
\citep[\S46, Theorem~46.3(5), p.~229]{Hua2026}. We retain the precise affine
coordinate and invertible-line scope of that theorem and its
following qualification. The full coordinate, inverse-matrix,
naturality, and base-change verification printed here is by
GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\subsubsection*{The regularity and gluing in the parity classification}
\label{dpr:sf-parity-classification}
Scan~48 itself defines \(X_1=V(4)\). The restriction
printed with subscript \(4\) in the following line has
the same modulus, as the square of a local lift shows
\citep[K84-03, S48]{IVK84135}.
The lower part of page~49, folio~48, expressly assumes that two
is regular before stating the classification by the invertible
line, discriminant, and trace parity. Page~50 begins the lattice
reconstruction
\citep{GrothCote84}.
Theorem~\ref{dpr:thm-parity-classification} retains that hypothesis
and gives the full algebra, all arrow maps, both natural inverse
identifications, and their base changes between bases on which two
remains injective.

For valid triples, the local construction and the classification
on a scheme see William Dallaporta
\citep[Proposition~2.23 and Theorem~2.25, pp.~11--12 of the preprint]{DallaportaTypeClassification2024C7}.
Its local generator \(\omega\), with
\(\omega^2+p\omega+(p^2-d)/4=0\), is identified with our
trace-positive generator by \(u=-\omega\), \(t=p\),
\(n=(p^2-d)/4\). The inverse is \(\omega=-u\);
substitution verifies both relations and both compositions.
The dual quotient frame changes by minus one, which preserves the
squared discriminant frame and the parity class modulo two.
Theorem~46.2 of the compilation \citep[p.~227]{Hua2026} also gives the affine line-data morphisms;
our proof prints their global inverse and overlap maps explicitly.

\subsubsection*{The answer to the congruence-root question}
\label{dpr:sf-congruence-roots}
Scan~50, folio~49, asks for the condition on \(z\), then
answers it by \(z\equiv T_0\pmod2\) and
\(x=(T+z)/2\). The source explicitly cancels two to show
\(\psi(x)=1\), and four to show \(Q(x)=0\)
\citep{GrothCote84}.
We retain the regularity assumption from the preceding page.
Theorem~\ref{dpr:thm-congruence-roots} supplies both inverse maps,
the conjugation square, and their gluing. The concrete maps on
\(\mathbb F_2\)- and \(\mathbb Z/8\mathbb Z\)-points prove the
stated failures after extending the formula to all test schemes.
In the expansion leading to this test the mixed term
comes from \(T(z+T)=Tz+T^2\). Equation~\eqref{dpr:eq-four-root}
avoids choosing a reading of an overwritten intermediate line.
For representability see Proposition~\ref{crd:prop-nonunit}. The source's root construction is credited to
Alexander Grothendieck; the complete map and test-scheme comparison
is by GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\subsubsection*{The constant coefficient and the field in the valid-triple example}
\label{dpr:sf-dallaporta-local-typos:argument}
We use the numbering and formulas of versions 4 and 5 of
Dallaporta's preprint \citep{DallaportaTypeClassification2024C7}.
In the proof of Proposition~2.23 on p.~11, the line
following the construction of the local algebras contains
\(d_i^2\). The congruence needed there and the displayed
constant coefficient are
\[
 d_i\equiv p_i^2\pmod4,
 \qquad \frac{p_i^2-d_i}{4}.
\]
For \(R=\mathbb Z[t]\), \(p_i=t\), \(d_i=t^2\), the premise
holds with zero constant coefficient. The printed extra square
would demand \(t^4-t^2\in4\mathbb Z[t]\), which fails since
its coefficients at \(t^4,t^2\) are \(1,-1\).
Removing that extra square gives exactly the relation used by the
source's ensuing construction and by
\eqref{dpr:eq-monic-product}.

In Example~2.29 on p.~14, the base is
\(R=\mathbb F_2[X]/(X^2+X+1)\), and the quadratic quotient
\(R[v]/(v^2+v+X)\) is identified there with
\(\mathbb F_8\). Let \(\xi\) denote the class of \(X\).
The four elements of \(R\) are \(0,1,\xi,\xi+1\), and their
values under \(a\mapsto a^2+a\) are respectively \(0,0,1,1\).
Since \(\xi\) is neither zero nor one, the displayed quadratic
polynomial has no root in \(R\). It is irreducible, so its quotient
is a field. Reduction by the monic polynomial gives the explicit
basis map
\[
 R\oplus R\longrightarrow R[v]/(v^2+v+\xi),
 \qquad(a,b)\longmapsto a+bv,
\]
whose inverse reads the unique remainder coefficients. The field
therefore has \(4^2=16\) elements. The comparison algebra is
\(R\times R\): the roots of \(w^2+w+1\) are \(\xi,\xi+1\),
and evaluation has inverse
\[
 (a,b)\longmapsto a+(b-a)(w-\xi),
\]
since the two roots differ by one. Evaluation checks both inverse
compositions and the quotient relation checks multiplication.
Thus the example still gives nonisomorphic algebras of the
same type. One is a field and the other has two factors.
\section{Congruence roots and the dual trace lattice}
\label{crd:sec-congruence-dual}

The trace parity retains information on the closed subscheme
defined by \(2\). We first prove the representability obstruction
for its congruence group, and then express evaluation on the
quadratic algebra in the same trace coordinates.

\begin{theorem}[The congruence group and its root torsor]
\label{crd:thm-congruence}
For a scheme \(X\), write \(X_0=V(2)\). On \(X\)-schemes set
\[
 G(Y)=\{\lambda\in\Gamma(Y,\mathcal O_Y)^\times:
                  \lambda^2=1,\ \lambda|_{Y_0}=1\}.
\]
This is an fpqc sheaf of abelian groups. A point \(x\in X\)
with
\[
 0\ne2\in\mathfrak m_{X,x}
\]
precludes its representation by an \(X\)-scheme.

On an affine chart let
\[
 A=R[u]/(u^2-tu+n),\qquad \delta=t^2-4n\in R^\times,
\]
and define
\[
 C(S)=\{z\in S:z^2=\delta,\ z\equiv t\pmod{2S}\}.
\]
Multiplication makes \(C\) an fpqc \(G\)-torsor. The map
\[
 C\times G\longrightarrow C\times C,\qquad
 (z,\lambda)\longmapsto(z,\lambda z)
\]
has inverse \((z,z')\mapsto(z,z'/z)\). The finite faithfully
flat extension \(R\longrightarrow A\) trivializes it by
\(z_0=2u-t\). At a local base point as above, \(C\) has no
representing scheme either. These assertions also apply to
the corresponding line-valued root sheaf by trivializing its
value line near that point.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{crd:proof-congruence}
The equation for the square, the unit, and equality of the
restriction to \(Y_0\) descend fpqc locally. In affine terms
the last assertion follows because the map
\(S/2S\longrightarrow S'/2S'\) is injective for a faithfully
flat \(S\)-algebra \(S'\). Indeed a faithfully flat extension
detects the vanishing of every module element. Thus compatible
sections descend with exactly the required congruence.
Products and inverses preserve both equations.

We prove the obstruction after the base change
\(X\leftarrow\operatorname{Spec}R\), where
\(R=\mathcal O_{X,x}\) is local with maximal ideal
\(\mathfrak m\) and \(0\ne2\in\mathfrak m\).
Put
\[
 B=R\times_{R/2R}R
   =\{(a,b)\in R^2:a-b\in2R\}.
\]
The two sections \(1,-1\in G(R)\) agree in \(G(R/2R)\).
Any element of \(G(B)\) inducing them would, under the
inclusion \(G(B)\subset B^\times\), equal \((1,-1)\).
Its congruence to \((1,1)\) would give
\[
 (0,-2)=2(a,b),\qquad (a,b)\in B.
\]
Consequently \(a\in\operatorname{Ann}_R(2)\) and
\(b=-1+c\) with \(c\in\operatorname{Ann}_R(2)\).
The membership in \(B\) would then imply
\[
 1\in 2R+\operatorname{Ann}_R(2).
\]
Both ideals on the right lie in \(\mathfrak m\): an element
of \(\operatorname{Ann}_R(2)\) outside \(\mathfrak m\)
would be a unit and force \(2=0\). This is a contradiction.

We also justify why a possibly nonaffine representing scheme
would have to supply this missing element. Suppose \(Z\)
represented \(G\), and let
\(s_+,s_-:\operatorname{Spec}R\longrightarrow Z\)
correspond to \(1,-1\). Their restrictions to
\(\operatorname{Spec}(R/2R)\) coincide. In particular their
closed points have the same image \(z\). Choose an affine
open \(U=\operatorname{Spec}H\) of \(Z\) containing \(z\).
Each inverse image \(s_\pm^{-1}(U)\) is an open neighborhood
of the closed point of the spectrum of a local ring, and
therefore is the whole spectrum. The two maps
\(H\longrightarrow R\) agree modulo \(2R\), so their pair
defines a ring map
\[
 H\longrightarrow B,\qquad
 h\longmapsto(s_+^\#h,s_-^\#h).
\]
It is a map over \(R\), since both components restrict to
the diagonal \(R\longrightarrow B\).
The resulting \(\operatorname{Spec}B\longrightarrow U
\longrightarrow Z\) induces precisely the impossible element.
This proves the assertion for every representing scheme.
It is the closed gluing method of
\cite[Tags 0E25 and 0B7M]{StacksClosedPushoutsC7};
the local argument above proves the exact instance we use.

For \(C\), every root is a unit with inverse \(\delta^{-1}z\).
Its reduction modulo \(2\) is the unit \(t\), because
\(t^2\equiv\delta\pmod2\). Hence for two roots
\[
 (z'/z)^2=1,\qquad z'/z\equiv1\pmod2.
\]
These equations prove that the stated inverse lands in \(G\).
Both composites are identities by multiplication and division
by the unit \(z\).
The algebra \(A\) is free over \(R\) on \(1,u\), and hence
is faithfully flat. Its element \(z_0=2u-t\) satisfies
\[
 z_0^2=4(tu-n)-4tu+t^2=\delta,\qquad
 z_0\equiv-t\equiv t\pmod2.
\]
It is a unit, so multiplication by \(z_0\) gives the
trivialization \(G_A\longrightarrow C_A\), with inverse
division by \(z_0\). These maps prove the torsor assertion.
The derivative \(2u-t=z_0\) is a unit, so this same
trivializing extension is finite étale as well.

To transfer the obstruction, work over the preceding local
ring \(R\) and choose a maximal ideal \(\mathfrak q\) of
\(A\) above \(\mathfrak m\). Such an ideal exists because
\(A/\mathfrak mA\) is a nonzero finite-dimensional algebra
over \(R/\mathfrak m\). The flat local map
\(R\longrightarrow A_{\mathfrak q}\) is faithfully flat.
For completeness, its flatness follows by localization.
For every proper ideal \(I\subset R\) the module
\(A_{\mathfrak q}/IA_{\mathfrak q}\) is nonzero, since
\(I A_{\mathfrak q}\subset\mathfrak q A_{\mathfrak q}\).
Given a nonzero module, choose a nonzero cyclic submodule;
flatness preserves its injection, and this calculation
shows that its tensor product stays nonzero. This is
faithfulness. It also proves injectivity of
\(R\longrightarrow A_{\mathfrak q}\): tensor the inclusion
of any nonzero principal ideal and use faithful flatness.
Thus \(2\ne0\) in \(A_{\mathfrak q}\), whereas
\(2\in\mathfrak q A_{\mathfrak q}\).
A scheme representing \(C\) would after this base change
represent \(G_{A_{\mathfrak q}}\) through the displayed
trivialization, contrary to the proved obstruction.

The line-valued statement is the same construction in a
local frame. Changing the frame multiplies every root by
the same unit; the ratio \(z'/z\), the action and its inverse
are unchanged. Thus their local descriptions glue.
\end{proof}

The character-to-root morphism from the quadratic cover is
also explicit:
\[
 \operatorname{Hom}_{R\text{-alg}}(A,S)\longrightarrow C(S),
 \qquad \chi\longmapsto 2\chi(u)-t.
\]
Conjugating a character replaces \(\chi(u)\) by
\(t-\chi(u)\), and hence replaces its root by its negative.
This is equivariance for
\[
 (\mathbb Z/2\mathbb Z)_X\longrightarrow G,\qquad
 e\longmapsto1-2e
\]
on locally constant idempotent-valued sections. Indeed
\((1-2e)^2=1\) and its reduction modulo \(2\) is \(1\).
The map on characters and roots over \(2\)-regular test
schemes has the unique-half inverse already proved in
Theorem~\ref{dpr:thm-congruence-roots}.

\subsection{The same obstruction for a nonunit discriminant}
\label{crd:sub-infinitesimal}
The margin of scan~49 makes the assertion for the group
\emph{and} the root sheaf. It is the torsor comparison in the
next sentence that assumes an invertible discriminant
\citep[scan~49]{GrothCote84}. The argument of
\citet[P06--P07]{IVSA02Parity142} works even for \(\delta=0\).

\begin{proposition}[The root sheaf on all test schemes]
\label{crd:prop-nonunit}
Let \(L\) be a line on \(X\), with sections \(T_0\) of \(L/2L\)
and \(\delta\) of \(L^{\otimes2}\). Assume
\(\operatorname{sq}(T_0)=\delta\bmod4\).
The functor on all \(X\)-schemes sending \(Y\) to
\[
 \{z\in\Gamma(Y,L_Y):z^{\otimes2}=\delta_Y,\
                              z\bmod2=T_{0,Y}\}
\]
is an fpqc sheaf. If \(0\ne2\in\mathfrak m_{X,x}\) at some
point \(x\), neither it nor the group \(G\) of
Theorem~\ref{crd:thm-congruence} is represented by an algebraic
space over \(X\).
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{crd:proof-nonunit}
Descent of sections of a line, and equality of their images
after reduction, give the sheaf assertion as in the preceding
proof. For the group take \(L=\mathcal O_X\) and
\(\delta=T_0=1\), since a square root of one is a unit.

Trivialize at the indicated local ring \(R\).
We first arrange a section with the right parity. Lift \(T_0\)
to \(t\) and choose \(c\) with \(\delta=t^2+4c\). Over
\[
 B=R[w]/(w^2+tw-c)
 \qquad\text{take}\qquad z=t+2w.
\]
Then \(z^2=\delta\). The algebra is free of rank two.
Localizing at a point over the closed point gives a flat
local extension, hence a faithfully flat one. In particular
two remains nonzero and belongs to the maximal ideal.
Representability would persist after this change of base.

Call the new local ring \(R\) again. For an \(R\)-module
\(M\), the lifts of \(z\) to the split square-zero algebra
\(R\oplus M\) are the elements \(z+m\) with
\[
 m\in 2M,\qquad 2zm=0.
\]
Indeed the first condition is reduction modulo two and the
second is the square equation. At the identity of the group
this is \(2M\cap M[2]\). For an affine representative
\(\operatorname{Spec}D\), lifts of a fixed section are
derivations \(D\to M\) over \(R\) for the action given by
that section. They form a left exact functor of \(M\).
In particular a derivation vanishing in a quotient lands in
the kernel. The same argument applies in an affine neighborhood
of the closed image of the section, since the base is local
and a square-zero thickening has the same underlying space.

For an algebraic space take a surjective \'etale scheme chart.
Pull it back along the section and localize at a point over
the closed point. This is again a faithfully flat local change.
The section now lifts to the chart. Each infinitesimal lift
of the section to the space lifts uniquely to the chart with
that specified reduction, by formal \'etaleness of the
base-changed chart over the thickening
\citep[Tag~\href{https://stacks.math.columbia.edu/tag/02HM}{02HM}]{Stacks}.
Thus the same left exactness is necessary over this local ring.

On that ring, still denoted by \(R\), take \(M=R/4R\).
Then \(2M\ne0\), since \(2=4a\) would give
\(2(1-2a)=0\) with \(1-2a\) a unit. In
\[
 0\longrightarrow M[2]\longrightarrow M
       \xrightarrow{\ 2\ }2M\longrightarrow0
\]
both end modules are killed by two, hence admit only the
constant lift. In the middle every \(m\in 2M\) satisfies
\(2zm=0\). A nonzero such lift maps to the constant lift
on the right and cannot come from the left. This contradicts
left exactness.
\end{proof}

The finite cover and this sheaf therefore answer different
questions. The character scheme represents actual algebra maps
over every test scheme. Replacing such a map by \(2\chi-T\)
can discard information on a thickening, even if it is reversible
over the original base.

\subsection{The algebra lattice already determined by parity}
\label{crd:case-trace-lattice}

We apply Theorem~\ref{dpr:thm-parity-classification} in the
local notation \(A=R[u]/(u^2-tu+n)\), with \(2\) regular
on \(R\). Its exact algebra comparison is
\[
 \begin{aligned}
 A&\longrightarrow M
       =\{(b,r)\in R^2:b\equiv rt\pmod{2R}\},\\
 a+ru&\longmapsto(2a+rt,r),\\
 (b,r)&\longmapsto (b-rt)/2+ru.
 \end{aligned}
\]
The unit is \((2,0)\), conjugation is \((b,r)\mapsto(b,-r)\),
and the product and norm are
\[
 \begin{aligned}
 (b,r)(b',r')&=
 \left(\frac{bb'+rr'\delta}{2},
       \frac{br'+b'r}{2}\right),\\
 N(b,r)&=\frac{b^2-r^2\delta}{4}.
 \end{aligned}
\]
These are precisely that theorem's reconstruction maps,
with its quotient line generated by the class of \(u\).
In particular every displayed half and quarter is a unique
element of \(R\). We use that proof without repeating it.
Grothendieck's trace lattice, its unit and its product are
the same formulas in
\cite[cote 84, scans~51--52]{GrothCote84}.

\begin{proposition}[Evaluation in the dual trace lattice]
\label{crd:prop-dual}
Let \(2\) be regular on the base, let \(A\) be a quadratic
algebra, put \(D=A/\mathcal O_X\) and \(L=D^\vee\), and
write \(E=A^\vee\).
For \(f\in E\) set
\[
 \lambda=f(1),\qquad
 \zeta=2f-\lambda\operatorname{Tr}\in L.
\]
The second functional vanishes on scalars and thus defines
the displayed section of \(L\). This map identifies \(E\)
with the lattice
\[
 \{(\lambda,\zeta)\in\mathcal O_X\oplus L:
                   \zeta\bmod2=\lambda T_0\},
\]
where \(T_0\) is the trace parity.
In a frame \(1,u\), with \(c=f(u)\),
\[
 \zeta=2c-t\lambda,\qquad
 f(1)=\lambda,\qquad f(u)=(\zeta+t\lambda)/2.
\]
The inverse is defined by the two values on \(1,u\).
Evaluation is the perfect pairing
\[
 \langle(b,r),(\lambda,\zeta)\rangle
          =\frac{\lambda b+r\zeta}{2}.
\]
The line-valued form and the trace vector are
\[
 Q(\lambda,\zeta)=\frac{\zeta^2-\lambda^2\delta}{4}
        \in L^{\otimes2},\qquad T=(2,0),\qquad Q(T)=-\delta.
\]
The norm polarity is \(\phi_N(b,r)=(b,-r\delta)\);
this is the trace-coordinate expression of the signed
identity in Theorem~\ref{dpr:thm-signed-polar}.
These identifications commute with change of frame and
with base change between \(2\)-regular bases.
\end{proposition}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{crd:proof-dual}
Locally \(\operatorname{Tr}(1)=2\) and
\(\operatorname{Tr}(u)=t\).
Thus \(2f-\lambda\operatorname{Tr}\) vanishes on \(1\)
and has value \(2c-t\lambda\) on \(u\).
Modulo \(2\) this equals \(\lambda t\).
Conversely the defining congruence of the lattice makes
\(\zeta+t\lambda\) divisible by \(2\); the half is unique
because \(2\) is regular. Giving \(f\) the two stated basis
values defines a unique functional and returns exactly
\((\lambda,\zeta)\). These constructions are inverse.

For \(a+ru\), whose trace coordinates are
\((b,r)=(2a+rt,r)\), we obtain
\[
 \frac{\lambda b+r\zeta}{2}
 =\frac{\lambda(2a+rt)+r(2c-t\lambda)}2
 =a\lambda+rc=f(a+ru).
\]
This also proves uniqueness of its half. To check perfectness
without a determinant shortcut, take a functional \(h:M\to R\).
The images of \(1,u\) form the \(R\)-basis
\((2,0),(t,1)\) of \(M\). Set
\[
 \lambda=h(2,0),\quad c=h(t,1),\quad
 \zeta=2c-t\lambda.
\]
The resulting pair lies in \(E\), and evaluation on those
two basis elements is \(h\). This gives the inverse of
\(E\to M^\vee\). The dual basis in \(E\) is
\((1,-t),(0,2)\). A functional \(k:E\to R\) therefore
corresponds in the reverse direction to
\[
 (b,r)=(2p+tq,q),\qquad
 p=k(1,-t),\quad q=k(0,2).
\]
Evaluation gives \(p,q\) on this dual basis, so these too
are inverse maps.

The quadratic form of Theorem~\ref{dpr:thm-signed-polar}
in these coordinates is
\(Q(\lambda,c)=c^2-t\lambda c+n\lambda^2\).
Direct substitution gives
\[
 (2c-t\lambda)^2-\lambda^2(t^2-4n)
       =4(c^2-t\lambda c+n\lambda^2).
\]
Hence the asserted quarter exists, is unique, and gives
exactly that form. The trace functional has
\((\lambda,c)=(2,t)\), so its new coordinates are \((2,0)\)
and its value is \(4n-t^2=-\delta\).
Polarizing the already proved norm in \(M\) gives
\[
 B_N((b,r),(b',r'))
       =\frac{bb'-rr'\delta}{2}.
\]
The evaluation formula therefore identifies its associated
functional with \((b',-r'\delta)\), as asserted.
Its membership in the dual lattice follows also modulo \(2\):
\(-r'\delta\equiv r't^2\equiv b't\).
Substitution yields
\[
 Q(b,-r\delta)
 =\frac{r^2\delta^2-b^2\delta}{4}
 =-\delta\,N(b,r).
\]
This recovers the earlier signed theorem through the two
explicit lattice maps.

Finally let \(u'=a+s u\), with \(s\) a unit. Then
\[
 \begin{gathered}
 t'=2a+st,\qquad c'=a\lambda+sc,\qquad
 \zeta'=2c'-t'\lambda=s\zeta,\\
 \delta'=s^2\delta,\qquad r'=s^{-1}r,\qquad b'=b .
 \end{gathered}
\]
If \(\ell\) is dual to the class of \(u\), then the new
dual basis is \(\ell'=s^{-1}\ell\). Thus
\(\zeta'\ell'=\zeta\ell\) and
\(\delta'(\ell')^2=\delta\ell^2\).
Both evaluation and \(Q\) are unchanged as sections of
their stated value modules. The inverse coordinate maps
transform in the same way, proving their gluing.
After a map to another \(2\)-regular base their polynomial
identities and unique halves and quarters remain these
same inverse maps. This is the claimed base-change scope.
\end{proof}

The polynomial maps also describe arbitrary scalar
extension precisely. Over any base algebra \(S\), the maps
from the transported free coordinates to the newly computed
congruence lattices are
\[
 (a,r)\longmapsto(2a+tr,r),\qquad
 (\lambda,c)\longmapsto(\lambda,2c-t\lambda).
\]
They are surjective: the defining congruences supply the
required half in each case. Their kernels are respectively
\[
 \{(a,0):2a=0\},\qquad \{(0,c):2c=0\}.
\]
These formulas specify the exact comparison even when a
half has several choices.

\paragraph{The half-coordinate and the scale of the form.}
\label{crd:par-scale}
Scan~50 also uses \(\eta=f-\lambda T/2\) in the module
obtained by inverting two. It is the second coordinate of
the pair that lies in a coset. In fact
\[
  2\eta=\zeta,\qquad
  \eta\in\lambda\tau/2+L\subset\tfrac12L
\]
for a local lift \(\tau\) of \(T_0\) in \(L\). The sign of
the representative is immaterial, since the two choices
differ by \(\lambda\tau\). Changing the lift by \(2h\)
translates the representative by \(\lambda h\), leaving the
coset fixed \citep[K84-03, scan~50]{IVK84135}.
The same doubling convention explains why the inclusion
of \(L\) in the dual lattice is \(v\mapsto(0,2v)\).

There is a reason to check this inclusion. Scan~54 proposes
to determine a proportionality factor by evaluating at \(T\)
\citep{GrothCote84}. If the two values are \(-\delta\),
this determines a multiplier \(a\) only up to the equation
\((a-1)\delta=0\). The observation about ambiguity modulo
four in \citep[K84-04, R54]{IVK84135} has a counterpart
on a \(2\)-regular base \citep[D17-6096]{IVD80134}.
Take \(R=\mathbf Z\times\mathbf Z\),
\(t=(1,0)\), \(n=0\). Then \(\delta=(1,0)\) and the unit
\(a=(1,-1)\) passes that test. On \(L\), however, both
the original polynomial and the quarter formula take
\((0,2v)\) to \(v^2\). Taking \(v\) to be a local frame
forces \(a=1\). The substitution in the proof establishes
the equality itself without presupposing proportionality.

The formula for \(Q\) and the negative trace value are
Grothendieck's on scans~53--54. The positive
polarity sign in the intervening calculation and the last
positive numerator must both be read with the correction
proved above. See p.~\pageref{crd:sf-dual-signs} for the source.
\subsection{Source readings and comparisons}
\subsubsection*{The congruence sheaf and the invertible-discriminant torsor}
\label{crd:sf-congruence}
The source is cote~84, scan~49, folio~48, including its margin
\citep{GrothCote84}.
The margin asserts nonrepresentability of the
congruence group and the root sheaf at a local point with
\(0\ne2\in\mathfrak m\). The ensuing text explicitly
requires an invertible discriminant for the root
sheaf's torsor assertion.
Theorem~\ref{crd:thm-congruence} supplies the
scheme-level proof and the exact torsor transfer
in that scope. Its obstruction is the missing
element over \(R\times_{R/2R}R\) restricting to
\(1,-1\). The resulting equation
\[
 1\in2R+\operatorname{Ann}_R(2)\subset\mathfrak m
\]
is impossible. The root comparison uses the actual
unit \(2u-t\) on the finite free cover.
For a nonunit discriminant the ratio need not exist.
Proposition~\ref{crd:prop-nonunit} gives a separate proof
of the full marginal assertion for compatible parity,
using the lifts over \(R\oplus R/4R\)
\citep[P06--P07]{IVSA02Parity142}.

\subsubsection*{The trace lattice and its normalization}
\label{crd:sf-trace-lattice}
Scans~51--52, folios~50--51, give
\[
 A=\{(b,r):b\equiv rt\pmod2\},\qquad 1_A=(2,0),
\]
together with the half-product and quarter-norm
\citep{GrothCote84}.
The regularity of \(2\), stated in the surrounding
construction on page~49, makes those divisions unique.
The explicit algebra isomorphism
\[
 a+ru\longmapsto(2a+rt,r),\qquad
 (b,r)\longmapsto (b-rt)/2+ru
\]
identifies every source formula with
Theorem~\ref{dpr:thm-parity-classification}.
On scan~52, \(x\) denotes the pair \((b,r)\).
In the polarization of the square the second component
of \(x+x'\) contributes \((r+r')^2\). Its cross term
gives the plus sign in the first component
\((bb'+rr'\delta)/2\) of the product. Only the combined
numerator is necessarily divisible by two
\citep[K84-04, S52]{IVK84135}.

\subsubsection*{The polarity sign and the final trace check}
\label{crd:sf-dual-signs}
The source is scans~53--54, folios~52--53 \citep{GrothCote84}.
Page~53 gives the pairing
\((\lambda b+r\zeta)/2\), the polarity
\((b,r)\mapsto(b,-r\delta)\), and a boxed final
form \(Q(\lambda,\zeta)=(\zeta^2-\lambda^2\delta)/4\).
In the intervening argument the displayed
\(Q(f_N(x))=+N(x)\delta\) conflicts with these
formulas. Page~54 calculates \(Q(T)=-\delta\)
but its final comparison uses the positive
numerator \(0+4\delta\). Several overwritten signs
remain visible; the positive numerator and the
negative preceding calculation are the two
readable expressions being compared here.

Proposition~\ref{crd:prop-dual} proves the coordinate
maps with their inverses and obtains
\[
 Q(f_N(x))=-\delta N(x),\qquad
 Q(T)=\frac{0-4\delta}{4}=-\delta.
\]
For the explicit algebra
\(A=\mathbb Z[u]/(u^2-u)\), take \(t=1,n=0,\delta=1\).
Then \(N(1)=1\), \(\phi_N(1)=T=(2,0)\), and
\(Q(T)=-1\); each positive formula would give \(1\).
Their difference is the nonzero integer \(2\).
The pairing, boxed negative form, and correctly
computed negative trace value remain valid.
For the separate issue of the multiplier when \(\delta\)
is a zero divisor see p.~\pageref{crd:par-scale}.

\section{Associated square-root torsors and the parity product}
\label{kap:sec-association}

We specify the two functors requested on scans~54--55 of
cote~84 and retain the qualification attached to the proposed product
on pages~55--56 \citep{GrothCote84}.
All torsors in this section are sheaves for the fppf topology. We use
the effective descent of finite locally free algebras and modules
\citep{StacksDescent023NC7,StacksFiniteFree05AYC7} in precisely the
local constructions below.

\begin{theorem}[The associated square-root torsor and its covering algebra]
\label{kap:thm-associated-torsor}
On any scheme \(X\), the groupoid of \(\mu _2\)-torsors is equivalent
to the groupoid of pairs \((L,\Theta)\), where \(L\) is an invertible
module and \(\Theta\) generates \(L^{\otimes2}\). The inverse sends
the pair to
\[
 Z(L,\Theta)(S)=\{z\in\Gamma(S,L_S):z^{\otimes2}=\Theta_S\}.
\]
The covering algebra of this torsor is
\begin{equation}
 \begin{split}
 K(L,\Theta)&=\mathcal O_X\oplus L^\vee,\\
 (a,v)(b,w)&=(ab+\Theta(v,w),\,aw+bv).
 \end{split}
 \label{kap:eq-root-algebra}
\end{equation}
Its discriminant and parity data are \((L,4\Theta,0)\).

Let \(A\) be a finite locally free quadratic \emph{\'etale} algebra,
let \(D=A/\mathcal O_X\), and put \(L=D^\vee\). Write \(T\) and
\(\delta\) for its trace and discriminant. Its character cover
\(P=\operatorname{Spec}A\) is a torsor under the constant group
\(C_2\), acting by canonical conjugation. For
\(s:C_2\to\mu _2\), \(s(e)=(-1)^e\), the following map is an
isomorphism of \(\mu _2\)-torsors:
\begin{equation}
 P\times^{C_2}\mu _2\longrightarrow Z(L,\delta),\qquad
 [\chi,\epsilon]\longmapsto\epsilon(2\chi-T).
 \label{kap:eq-associated-root}
\end{equation}
It commutes with algebra isomorphisms and arbitrary base change.
The underlying algebra map from the root cover to \(A\) is
\begin{equation}
 K(L,\delta)\longrightarrow A,\qquad
 (a,v)\longmapsto a+2\widetilde v-T(\widetilde v),
 \label{kap:eq-root-cover-map}
\end{equation}
where \(\widetilde v\) lifts \(v\in D=L^\vee\).
Where two is invertible, this map is an isomorphism. On a base on
which multiplication by two is injective, the classification of
Theorem~\ref{dpr:thm-parity-classification} identifies the associated
torsor functor with \((L,\delta,\tau)\mapsto(L,\delta)\), and
identifies the covering-algebra functor with
\((L,\Theta)\mapsto(L,4\Theta,0)\).
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{kap:proof-associated-torsor}
We first construct both functors on objects and arrows. For a
\(\mu _2\)-torsor \(H\), form the associated line whose local
sections have representatives \([p,a]\), with
\([p\epsilon,a]=[p,\epsilon a]\). An fppf local section \(p\)
identifies this line with \(\mathcal O\) by \(a\mapsto[p,a]\),
with inverse given by its coefficient. On an overlap the transition
is multiplication by \(\epsilon\), so the local sections
\([p,1]^{\otimes2}\) agree. They give a generating section
\(\Theta\) of the square of the descended line. A torsor map
\(h:H\to H'\) induces \([p,a]\mapsto[h(p),a]\); its inverse
is the same formula with \(h^{-1}\).

Conversely, choose a local frame \(l\) of \(L\) and write
\(\Theta=\theta l^{\otimes2}\). The root cover is
\(\operatorname{Spec}R[z]/(z^2-\theta)\), with basis \(1,z\).
Thus it is finite locally free of rank two and faithfully flat.
Since \(\theta\) is a unit, \(z\) is a unit on that cover.
The torsor map and its inverse are
\[
 (z,\epsilon)\longmapsto(z,\epsilon z),\qquad
 (z,w)\longmapsto(z,w/z).
\]
The quotient \(w/z\) is defined intrinsically as the ratio of two
frames of the same line, and its square is one. Hence these formulas
agree on overlaps. A line isomorphism \(f:L\to L'\) carrying
\(\Theta\) to \(\Theta'\) gives \(z\mapsto f(z)\) on roots,
with inverse \(f^{-1}\).

The two natural inverse maps are
\[
 \begin{gathered}
 H\longrightarrow Z(H\times^{\mu _2}\mathcal O,\Theta),
 \qquad p\longmapsto[p,1],\\
 Z(L,\Theta)\times^{\mu _2}\mathcal O\longrightarrow L,
 \qquad[z,a]\longmapsto az.
 \end{gathered}
\]
The second inverse is \(v\mapsto[z,v/z]\) after choosing a local
root \(z\). Replacing \(z\) by \(\epsilon z\) gives the same
class. The first map becomes the identity map of \(\mu _2\) after
choosing a torsor section. These formulas prove both composites and
their naturality; they also supply the descent isomorphisms.

The algebra in \eqref{kap:eq-root-algebra} is obtained by changing
line frames in \(R[z]/(z^2-\theta)\). In its basis \(1,z\),
multiplication by \(a+bz\) has matrix
\[
 \begin{pmatrix}a&b\theta\\ b&a\end{pmatrix}.
\]
Its trace is \(2a\), its norm is \(a^2-\theta b^2\), and its
quotient by the unit is \(L^\vee\). Consequently the discriminant
is \(4\Theta\), and trace modulo two is zero. This proves the
asserted covering data by the exact dual-quotient identification,
without choosing a square root on \(X\).

We next check the associated torsor. Locally write
\(A=R[u]/(u^2-tu+n)\). The discriminant \(t^2-4n\) is a unit
by Proposition~\ref{etp:prop-etale-product}. On the faithfully flat
character cover choose a root \(r\); the other root is \(t-r\),
and \(2r-t\) is a unit because its square is \(t^2-4n\).
The splitting map is
\[
 A\longrightarrow R\times R,\qquad
 f(u)\longmapsto(f(r),f(t-r)).
\]
Its inverse sends \((a,b)\) to \(ae+b(1-e)\), where
\(e=(u-(t-r))/(2r-t)\). Direct substitution gives the two
idempotent values \((1,0)\); division by the monic quadratic
then proves the two inverse identities. Thus conjugation exchanges
the two roots and makes \(P\) a \(C_2\)-torsor, including in
residue characteristic two.

The functional \(2\chi-T\) vanishes on the unit, so belongs to
\(L\); its square is \(\delta\). Conjugation changes its sign.
This verifies the relation
\([\chi e,\epsilon]=[\chi,s(e)\epsilon]\) in
\eqref{kap:eq-associated-root}. After choosing a local character
\(\chi\), put \(r_\chi=2\chi-T\), a frame of \(L\).
The inverse of that map is
\[
 z\longmapsto[\chi,z/r_\chi].
\]
Changing \(\chi\) to its conjugate changes both the frame and
the ratio by minus one, precisely the contracted-product relation.
The two composites send \(z\) and \([\chi,\epsilon]\) to
themselves, and scalar multiplication by \(\mu _2\) commutes
with the formulas.

For \(v\in D\), changing a lift by a scalar \(c\) changes
\(2\widetilde v-T(\widetilde v)\) by \(2c-2c=0\).
In the preceding frame its value is \(2u-t\), whose square is
\(\delta\). This proves multiplicativity of
\eqref{kap:eq-root-cover-map}, including products of two odd
summands. Its character evaluation is exactly \(r_\chi(v)\),
so it is the claimed map of covering algebras. When two is a unit,
the inverse in that frame sends \(u\) to \((t+z)/2\);
intrinsically it sends \(a\in A\) to
\((T(a)/2,\bar a/2)\). Trace of \(2\widetilde v-T(\widetilde v)\)
is zero and its quotient is \(2v\), so substitution proves both
composites. Finally,
Theorem~\ref{dpr:thm-parity-classification} and its specified
inverse turn these exact trace and discriminant computations into
the two functors on triples stated above.

For an algebra isomorphism \(f:A\to A'\), the character map is
\(\chi\mapsto\chi f^{-1}\), and the line map is its restriction
to the dual quotients. It sends \(2\chi-T\) to
\(2\chi f^{-1}-T'\), so every square just used commutes.
For a base change \(R\to S\), the local inverse of the algebra
comparison is the coefficient map
\((a+bz)\otimes s\mapsto as+bsz\), with inverse
\(a+bz\mapsto1\otimes a+z\otimes b\). Associated-line and
torsor comparisons are given by the same representatives and their
already specified local inverses. These maps prove arbitrary base
change compatibility for the constructions on all schemes.
\end{proof}

Over \(\mathbb F_2\), the split quadratic cover has algebra
\(\mathbb F_2\times\mathbb F_2\), whereas the associated root
cover has algebra \(\mathbb F_2[\varepsilon]/(\varepsilon^2)\).
The group map \(C_2\to\mu _2\) sends both constant sections to
one; on these algebras \eqref{kap:eq-root-cover-map} sends
\(\varepsilon\) to zero. There is no algebra isomorphism between
them: the first has the idempotent \((1,0)\), while an idempotent
\(a+b\varepsilon\) in the second satisfies \(b=0\) and
\(a\in\{0,1\}\). This also locates the inverse using \(1/2\)
at its exact scope.

\subsection{The product comparison and the proposed odd product}
\label{kap:case-products}

The following comparisons use the existing integral product of
Proposition~\ref{qap:prop-integral-product} and the parity maps of
Theorem~\ref{pm:thm-parity}. They do not add a second product
classification. We allow arbitrary sections \(\Theta\) in the
algebra \eqref{kap:eq-root-algebra}; the root cover is a
\(\mu _2\)-torsor when \(\Theta\) is a frame.

Put \(M=L\otimes L'\), with the tensor-square shuffle
\eqref{pm:eq-shuffle}. Applying the integral product to the
presentations \(u^2-\theta\) and \(u'^2-\theta'\) gives
\begin{equation}
 K(L,\Theta)\star K(L',\Theta')
 \simeq K(M,4\Theta\Theta').
 \label{kap:eq-forgetful-product}
\end{equation}
The map sends the product generator \(U\) to the odd generator
of the algebra on the right, and its inverse sends that generator
to \(U\). Both relations are \(U^2=4\theta\theta'\).
The generator-change formulas of that proposition identify these
maps on every overlap, including their inverse line maps.

For generating sections, the contracted product of the two
\(\mu _2\)-torsors instead corresponds to \((M,\Theta\Theta')\).
The exact torsor map is
\[
 [(z,z'),\epsilon]\longmapsto\epsilon(z\otimes z').
\]
After choosing local roots \(z_0,z'_0\), its inverse sends a root
\(w\) to \([(z_0,z'_0),w/(z_0\otimes z'_0)]\).
Changing either root multiplies the ratio by precisely the inverse
contracted-product factor. Thus both maps descend and are inverse.
The comparison of the two covering algebras is
\begin{equation}
 K(M,4\Theta\Theta')\longrightarrow K(M,\Theta\Theta'),
 \qquad(a,v)\longmapsto(a,2v).
 \label{kap:eq-two-on-odd}
\end{equation}
Multiplying two odd summands verifies the factor four; the other
products are immediate from \eqref{kap:eq-root-algebra}. Where two
is invertible its inverse is \((a,v)\mapsto(a,v/2)\).
For \(R=\mathbb Z\) and \(\Theta=\Theta'=1\), its matrix in
the displayed free bases is \(\operatorname{diag}(1,2)\).
It is injective, and the cokernel is \(\mathbb Z/2\), recovered
by the odd coefficient modulo two. The discriminants of the two
algebras are respectively sixteen and four. An algebra isomorphism
would induce a line isomorphism of their dual quotients and carry
one discriminant to the other. The only line units over
\(\mathbb Z\) are \(1,-1\), whose squares are one, so no such
isomorphism exists. This is the exact algebra realization of the
already proved four-versus-sixteen example in
Theorem~\ref{pm:thm-parity}.

We now specify the proposed odd--odd operation on the locus where
two acts injectively on \(\mathcal O_X\). A quadratic algebra with
zero trace parity has a unique functional \(T/2\), with
\((T/2)(1)=1\). The maps
\[
 A\longrightarrow\mathcal O_X\oplus\ker T,
 \quad a\longmapsto(T(a)/2,\,a-T(a)/2),
 \qquad(c,v)\longmapsto c+v
\]
are inverse. The quotient map identifies \(\ker T\) with
\(A/\mathcal O_X\): its inverse sends the class of \(a\) to
\(a-T(a)/2\), independently of the lift. In a presentation
\(u^2-tu+n\), the centered generator \(u-t/2\) has square
\(\Theta=(t^2-4n)/4\). Thus this algebra is canonically
\(K(L,\Theta)\), and \(\delta=4\Theta\). This is the
zero-parity restriction of
Theorem~\ref{dpr:thm-parity-classification}, with its inverse now
expressed by the trace splitting.

Take a tagged groupoid with even objects all quadratic algebras and
odd objects quadratic algebras of zero trace parity. Send an even
object to its valid triple \((L,\delta,\tau)\), and an odd object
to \((L,\Theta=\delta/4)\). The inverses are the reconstruction
of that theorem and \(K(L,\Theta)\), respectively. A line
isomorphism \(f:L\to L'\) induces
\(k=(f^{-1})^\vee:L^\vee\to L'^\vee\). On an odd object
the inverse algebra arrow is \((a,v)\mapsto(a,kv)\); on the
trace-lattice reconstruction it is
\((\lambda,v)\mapsto(\lambda,kv)\). Replacing \(f\) by
\(f^{-1}\) gives their inverse maps. The equations defining the
lattice and its multiplication are preserved because the line
section and its parity are carried by \(f\).

Transporting the already proved parity product through these inverse
functors gives the following precise operations. The even--even
product is the integral quadratic product. An even object with
discriminant \(\delta\) and an odd object \(K(L',\Theta')\)
give the odd object \(K(M,\delta\Theta')\), also their integral
quadratic product. Two odd objects give the even object
\begin{equation}
 K(L,\Theta)\mathbin{\star_{\mathrm{odd}}}K(L',\Theta')
   =K(M,\Theta\Theta'),\qquad
 \delta_{\mathrm{out}}=\frac{\delta\delta'}4.
 \label{kap:eq-odd-product}
\end{equation}
For the mixed case the integral formula has constant coefficient
\(-\delta\theta'\), which proves the asserted identification
on the displayed generators. On arrows all these maps are the
tensor products of the line maps just specified. Associativity,
unit and symmetry maps are the tensor reassociations, evaluations
and flips in Theorem~\ref{pm:thm-parity}, transported by the two
inverse functors. Their inverses are the reverse reassociations,
unit insertions and flips. Both routes in each coherence diagram
agree on pure line tensors and on the scalar trace-lattice
coordinate; hence they agree on the reconstructed modules and
algebras. The eight parity equations already proved there are
exactly their section equations. This reuses those equations.

We can also write the transported constraints as actual composites.
Let \(F\) be the reconstruction from tagged line data, \(G\) the
extraction functor, and \(\eta:\mathrm{id}\to GF\),
\(\epsilon:FG\to\mathrm{id}\) the inverse line and algebra
identifications above. With \(A\odot B=F(GA\otimes GB)\), its
associator is
\[
\begin{aligned}
 F(GF(GA\otimes GB)\otimes GC)
 &\xrightarrow{F(\eta^{-1}\otimes1)}
 F((GA\otimes GB)\otimes GC)\\
 &\xrightarrow{F(a)} F(GA\otimes(GB\otimes GC))\\
 &\xrightarrow{F(1\otimes\eta)}
 F(GA\otimes GF(GB\otimes GC)).
\end{aligned}
\]
The inverse reverses the three arrows. For the even unit \(F(I)\),
the left unit map is \(F(\eta_I^{-1}\otimes1)\), followed by
\(F\) of the line unit and then \(\epsilon_A\); the right unit
uses the corresponding right maps. All their inverse maps have
already been specified on the scalar and line coefficients.
For example, the unit algebra is
\(R[v]/(v^2-v)\simeq R\times R\), with evaluation inverse
\((a,b)\mapsto a+(b-a)v\). For
\(A=R[u]/(u^2-tu+n)\), its ordinary product generator with
this unit is carried to \(u-t\), with inverse \(u\mapsto U+t\).
The relation becomes \(U^2+tU+n=0\) by substitution. More
generally, in the even--even comparison the trace-positive
reconstruction generator \(V\) and the integral product generator
\(U\) satisfy \(U=V-t_1t_2\), with inverse
\(V=U+t_1t_2\). These formulas make the unit and extraction
comparisons explicit in the two generator conventions.

A weaker assertion holds even without injectivity of two.
Whenever \(\delta=4\Theta\) and \(\delta'=4\Theta'\), the
section \(4\Theta\Theta'\) is independent of the choices of
quarters. Indeed replacing them by \(\Theta+h,\Theta'+h'\),
where \(4h=4h'=0\), changes it by
\(4h\Theta'+4\Theta h'+4hh'=0\). Local choices therefore glue
to this section. This identity does not supply the trace-half
inverse used above on bases with two-torsion. The manuscript's
request for a construction on arbitrary bases remains unfinished
at this point; we retain that request rather than assign it the
scope of \eqref{kap:eq-odd-product}. Every displayed algebra map
commutes with arbitrary scalar extension. The transported
classification and tagged-groupoid equivalence commute with base
change between bases on which two acts injectively, by the explicit
inverse comparisons of
Theorem~\ref{dpr:thm-parity-classification}.

\paragraph{The sign when both factors are odd.}
\label{kap:par-loos}
Is the operation on scan~56 the one that describes
orthogonal sums? For comparison take the discriminant
algebra of Loos \citep[\S\S2.8--2.11, pp.~46--50]{IVLoos1997}.
His Theorem~2.11 identifies the discriminant algebra of an
orthogonal sum with the product of the two graded algebras.
With odd generators \(\varepsilon_i^2=d_i\), the generator
\(z=\varepsilon_1\widehat\otimes\varepsilon_2\) in the product
has square \(-d_1d_2\). Indeed, one odd factor crosses the
other in multiplying the two tensors. Thus \(z\) has trace
zero and norm \(d_1d_2\). Loos's formulas (2.8.8)--(2.8.10)
and (2.10.4)--(2.10.5) give both the signed interchange
and discriminant \(-4d_1d_2\). The interchange on the lines
in scan~56 is the ordinary flip, and \eqref{kap:eq-odd-product}
gives \(+4d_1d_2\) on the same square parameters
\citep[scans~2--3 and 55--56]{GrothCote84}.
The comparison and the following real example are due
to GPT-6 Astra in Pro mode \citep{IVSA02Sign137}.

Take both parameters equal to \(1\) over \(\mathbb R\).
The binary form \(X^2+Y^2\) has algebra
\(\mathbb R[z]/(z^2+1)\) by
Theorem~\ref{cfa:thm-canonical-algebra}. This agrees with
the graded product. The positive product has algebra
\(\mathbb R[u]/(u^2-1)\). Evaluation at \(1,-1\) identifies
it with \(\mathbb R\times\mathbb R\), with inverse
\((a,b)\mapsto (a+b)/2+(a-b)u/2\).
The first algebra is a field and the second has a nontrivial
idempotent. In particular, reading the two line parameters
as the two coefficients of a diagonal form cannot in general
recover the binary cover of scan~24 by the positive product.

Replacing each odd parameter by its negative leaves the
product of the two unchanged. More generally, hold the even
data fixed and rescale each odd parameter by a unit \(a\).
Equality of the two discriminant formulas for all \(d_i\)
in these fixed coordinates is equivalent to
\[
  4(a^2+1)=0,
\]
by taking \(d_1=d_2=1\) and conversely multiplying by
\(d_1d_2\). Where \(2\) acts injectively this forces
\(a^2=-1\). Without that hypothesis one can lose the
distinction even between nonisomorphic algebras. Over
\(\mathbb Z/4\) both discriminants in the unit example
vanish. Only the positive algebra has a character into
the base ring, since a square modulo four is zero or one. In characteristic two
the two generator relations agree, so \(z\mapsto u\)
and \(u\mapsto z\) are inverse algebra maps. These tests
concern the stated parameters and interchange. They leave
open the choice of data for the proposed invariant in
higher rank.
\section{Additive line polynomials and quadratic torsors}
\label{ctt:sec-additive}

We now work over a scheme \(X\) of characteristic two.
For \(x^2+tx+n=0\) the difference \(u\) between any two
solutions satisfies \(u^2+tu=0\). This equation records more
than the two possible values \(0,t\) over a field. In the
limiting case \(t=0\), it retains infinitesimal translations.
That is why one can use torsors even for inseparable covers.
Throughout this section torsors on schemes are for the fppf
topology. The additive
polynomial and torsor description on scans~57--58 of
cote~84 admit the following complete inverse constructions
\citep{GrothCote84}. We retain the line in the notation:
its transition maps are part of the group scheme and of every
torsor below. We use the existing quadratic dual form
\eqref{dpr:eq-dual-form}, the character calculation in
Theorem~\ref{dpr:thm-congruence-roots}, and finite locally free
descent \citep{StacksDescent023NC7,StacksFiniteFree05AYC7}.

\begin{theorem}[Additive-polynomial torsors and quadratic algebras]
\label{ctt:thm-additive-torsors}
Let \(L\) be an invertible module and \(T\in\Gamma(X,L)\).
On the additive line schemes define
\begin{equation}
 F_T:\mathbb V(L)\longrightarrow\mathbb V(L^{\otimes2}),
 \qquad u\longmapsto u^{\otimes2}+T\otimes u,
 \qquad G_T=\ker F_T.
 \label{ctt:eq-additive-polynomial}
\end{equation}
The map is additive, finite locally free of rank two and fppf
surjective. It is \emph{\'etale} precisely where \(T\) is a frame.
When \(T\) is a frame, \(G_T\simeq C_2\) by
\(\epsilon\mapsto\epsilon T\). When \(T=0\), the intrinsic
group is the line-twisted kernel \(\alpha_L\); a frame of \(L\)
identifies it with \(\alpha_2\).

There are equivalent groupoids of the following objects:
\begin{enumerate}
\item finite locally free quadratic \(\mathcal O_X\)-algebras;
\item tuples \((L,T,P,\alpha)\), where \(P\) is a torsor under
      \(\mathbb V(L)\),
      \(P_F=P\times^{\mathbb V(L),F_T}\mathbb V(L^{\otimes2})\),
      and \(\alpha\) is a section of \(P_F\);
\item pairs consisting of \((L,T)\) and a \(G_T\)-torsor \(H\).
\end{enumerate}
For a quadratic algebra \(A\), put
\(E=A^\vee\), \(\psi(x)=x(1)\), \(L=\ker\psi\),
\(P=\psi^{-1}(1)\), and let \(T\in L\) be its trace.
With \(Q\) the dual form, the section in the second description is
\begin{equation}
 \alpha=[p,Q(p)],
 \qquad
 (p+u,v)\sim(p,v+F_T(u))
 \quad\hbox{in }P_F.
 \label{ctt:eq-tuple-section}
\end{equation}
It is independent of the local choice of \(p\).
Writing \(j(p)=[p,0]\), the torsor in the third description is
\(H=j^{-1}(\alpha)\). Its covering algebra recovers \(A\).
All three descriptions, their arrow maps and their natural inverse
isomorphisms commute with arbitrary base change.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{ctt:proof-additive-torsors}
In a frame \(l\) of \(L\), write \(T=tl\). The coordinate
formula is \(u\mapsto u^2+tu\). Additivity follows by expanding
\((u+v)^2\) in characteristic two. It is a map of additive
groups; we do not assert \(\mathcal O_X\)-linearity. For example,
over \(\mathbb F_2[z]\) with \(T=0\), its values at \(z\)
and at one satisfy \(F_0(z)=z^2\ne zF_0(1)\).

The ring map of the polynomial morphism is
\[
 R[v]\longrightarrow R[u],\qquad v\longmapsto u^2+tu.
\]
It identifies the target algebra with
\(R[v][u]/(u^2+tu-v)\): substitution gives one map, and sending
\(u\) to its class gives the inverse. Division by the monic
polynomial gives the free basis \(1,u\) over \(R[v]\).
Tensoring a nonzero module with this algebra gives two copies of
that module, so this finite free map is faithfully flat. Its
derivative is \(t\); equivalently, its quadratic discriminant
is \(t^2\). The previously proved quadratic \emph{\'etale}
criterion makes it \emph{\'etale} exactly where \(t\) is a unit.
A unit \(t\) in \(R[u]\) is already a unit in \(R\), by
evaluation at \(u=0\). The same criterion applies to its kernel.

The kernel has Hopf algebra \(R[u]/(u^2+tu)\), with
\[
 \Delta(u)=u\otimes1+1\otimes u,\qquad
 \varepsilon(u)=0,\qquad \iota(u)=u.
\]
Squaring the first expression and adding \(t\) times it gives
zero, so the comultiplication respects the relation. Its unit,
associativity and inverse identities are the additive identities
on the generator. Under \(l'=al\), \(a\) a unit, the
coordinates change by \(u'=a^{-1}u\), \(t'=a^{-1}t\),
and \(v'=a^{-2}v\). The inverse changes use \(a\) and
\(a^2\). These maps preserve the polynomial and its Hopf
operations, and prove that the local calculations glue.

When \(T\) is a frame, divide by it: \(u=\epsilon T\) gives
\(\epsilon^2+\epsilon=0\). The ring isomorphism
\[
 R[\epsilon]/(\epsilon^2+\epsilon)\longrightarrow R\times R,
 \qquad f\longmapsto(f(0),f(1))
\]
has inverse \((a,b)\mapsto a+(a+b)\epsilon\).
Addition of \(\epsilon\)-coordinates is the constant
\(C_2\) group law, proving the claimed global isomorphism.
For \(T=0\), a frame instead gives \(R[u]/u^2\) with the
additive Hopf law, hence \(\alpha_2\) in that frame. Its
augmentation ideal modulo its square is intrinsically \(L^\vee\).
Indeed its frame generator is the odd coordinate, and the change
of frame just computed is the dual line transition. A group
isomorphism \(\alpha_L\simeq\alpha_2\) would induce
\(L^\vee\simeq\mathcal O_X\). For
\(X=\mathbb P^1_{\mathbb F_2}\), \(L=\mathcal O(1)\), this
is impossible: in the two polynomial coordinate charts the
transition of \(\mathcal O(-1)\) is a nonconstant power
\(t^{\pm1}\), while the units of both polynomial rings are
constant. A trivialization would express that transition as the
ratio of two such units. Thus the local frame qualification is
necessary, with its precise obstruction given by the conormal line.

We turn to the tuple. The relations in
\eqref{ctt:eq-tuple-section} make \(P_F\) a torsor under
\(\mathbb V(L^{\otimes2})\). A local section \(p\) of \(P\)
gives the chart \(v\mapsto[p,v]\), with inverse its unique
translation coefficient. Write \(\alpha=[p,n]\) in that chart.
Then
\begin{equation}
 j(p+u)=\alpha\quad\Longleftrightarrow\quad F_T(u)=n.
 \label{ctt:eq-fiber-equation}
\end{equation}
After also choosing a frame of \(L\), its algebra is
\(R[u]/(u^2+tu+n)\). Hence \(H=j^{-1}(\alpha)\) is
finite locally free of rank two and fppf surjective. Translation
by \(G_T\) acts on it. The torsor square
\((h,g)\mapsto(h,h+g)\) has inverse
\((h,h')\mapsto(h,h'-h)\); the affine difference is uniquely
defined in \(L\), and its image under \(F_T\) is zero by
\eqref{ctt:eq-fiber-equation}.

Conversely, from a \(G_T\)-torsor \(H\) form
\[
 P_H=H\times^{G_T}\mathbb V(L),\qquad
 [h+g,u]=[h,u+g].
\]
Translation on the second coordinate makes this a line torsor.
There is a canonical trivialization
\begin{equation}
 (P_H)_F\longrightarrow\mathbb V(L^{\otimes2}),\qquad
 [[h,u],v]\longmapsto F_T(u)+v.
 \label{ctt:eq-pushout-trivialization}
\end{equation}
The first relation changes \(u\) by \(g\), with \(F_T(g)=0\);
the pushout relation changes \(u\) by \(w\) and \(v\) by
\(F_T(w)\). Both preserve the displayed expression. Its local
inverse is \(v\mapsto[[h,0],v]\). A change of \(h\) by a
kernel section gives the same class, so that inverse glues.
Let \(\alpha_H\) be the section corresponding to zero.
Then \(H\to j^{-1}(\alpha_H)\), \(h\mapsto[h,0]\), is an
isomorphism: a point \([h,u]\) in the fiber has \(F_T(u)=0\),
and its inverse is \(h+u\). The relation makes this inverse
independent of the representative.

Starting with a tuple, its inverse comparison is
\begin{equation}
 H\times^{G_T}\mathbb V(L)\longrightarrow P,
 \qquad[h,u]\longmapsto h+u.
 \label{ctt:eq-affine-inverse}
\end{equation}
Choose a local \(h\in H\); the inverse is
\(p\mapsto[h,p-h]\). Changing \(h\) by \(g\in G_T\)
changes the two representatives by the contracted-product
relation. Both composites are the identity. In the chart based at
\(h\), the section \(\alpha\) has value zero, so this map also
identifies \(\alpha_H\) with \(\alpha\). This proves both
natural inverse isomorphisms for the last two groupoids.

For a quadratic algebra, its trace has value two on the unit,
which is zero here, and therefore \(T\in L\). The dual form
already proved in Theorem~\ref{dpr:thm-signed-polar} satisfies
on \(\psi^{-1}(1)\)
\begin{equation}
 Q(p+u)=Q(p)+u^{\otimes2}+T\otimes u
       =Q(p)+F_T(u).
 \label{ctt:eq-form-translation}
\end{equation}
In the frame \(A=R[a]/(a^2+ta+n)\), a functional with value
one on the unit and value \(r\) on \(a\) has
\(Q(p)=r^2+tr+n\). This verifies
\eqref{ctt:eq-form-translation}, including its line values.
Together with the pushout relation and characteristic two, it gives
\([p+u,Q(p+u)]=[p,Q(p)]\), so \(\alpha\) is well defined.
The condition \(j(p)=\alpha\) is now exactly \(Q(p)=0\).
Such a functional is a character: in the displayed basis its value
\(r\) satisfies precisely the defining polynomial, and its
unique multiplicative extension sends \(a\) to \(r\).
Conversely every character has those values. Thus
\(H\simeq\operatorname{Spec}A\) by evaluation, and the
covering algebra is recovered. Locally the algebra comparison and
its inverse both send the monic polynomial generator to itself;
hence this is an algebra isomorphism on overlaps as well.

We verify the other composite explicitly. Begin with a tuple and
choose a local origin \(p\), a line frame \(l\), and
\(\alpha=[p,nl^{\otimes2}]\), \(T=tl\). The fiber algebra is
\(A=R[a]/(a^2+ta+n)\), where a point \(p+rl\) of the fiber
evaluates \(a\) at \(r\). Define
\[
 P\longrightarrow\{x\in A^\vee:x(1)=1\},\qquad
 p+rl\longmapsto x_r,\quad x_r(1)=1,\quad x_r(a)=r.
\]
The inverse sends such an \(x\) to \(p+x(a)l\); its linear
part is \(l\mapsto e_a\), where \(e_a(1)=0,e_a(a)=1\).
Change origin and frame by \(p'=p+cl\), \(l'=sl\).
The new generator is \(a'=(a-c)/s\), with inverse
\(a=sa'+c\). Its functional value is \((x(a)-c)/s\),
exactly the new affine coefficient of the same point. Thus these
maps and inverses glue. Trace and line identification give
\(T_A=te_a\), corresponding to \(T\), and the dual form at
\(x_r\) is \((r^2+tr+n)e_a^{\otimes2}\).
In particular \([x_0,Q(x_0)]\) corresponds to
\([p,nl^{\otimes2}]\). We have recovered the entire tuple,
including its specified section.

We specify all arrow maps. A tuple isomorphism consists of a line
isomorphism \(\gamma:L\to L'\) with \(\gamma T=T'\) and a
\(\gamma\)-affine isomorphism \(f:P\to P'\) carrying
\(\alpha\) to \(\alpha'\) through the induced pushout map.
The equality \(F_{T'}\gamma=\gamma^{\otimes2}F_T\) makes
\(\gamma\) an isomorphism of the kernels and restricts \(f\)
to an equivariant map \(H\to H'\). Conversely, such an
equivariant map \(\eta\), together with \(\gamma\), induces
\([h,u]\mapsto[\eta(h),\gamma u]\) on the affine torsors and
the corresponding square-line map on their pushouts. Its inverse
uses \(\eta^{-1}\) and \(\gamma^{-1}\), and it carries the
zero trivializations in \eqref{ctt:eq-pushout-trivialization}.
An algebra isomorphism \(f:A\to A'\) acts on functionals by
\((f^{-1})^\vee\), preserving \(\psi,T,Q\); an equivariant
cover isomorphism \(\eta:H\to H'\) gives the algebra map
\((\eta^{-1})^*\). The two evaluation comparisons just proved
intertwine these arrows. All arrow composites and identities
therefore agree, not merely their isomorphism classes.

Finally, under \(R\to S\), each monic presentation changes by
\[
 R[a]/(a^2+ta+n)\otimes_R S
       \longrightarrow S[a]/(a^2+ta+n),
 \quad (r+sa)\otimes c\longmapsto rc+sc\,a.
\]
Its inverse sends \(c+da\) to \(1\otimes c+a\otimes d\).
The line, dual, affine and contracted-product comparisons use the
same representatives as above, with coefficients extended. Their
local inverses have already been given, and their overlap changes
are polynomial identities with unit frame changes. They therefore
glue under arbitrary scheme pullback. This proves the claimed
base change assertion without a cancellation or flatness condition
on the base change itself.
\end{proof}

\paragraph{The affine square in the margin.}
\label{ctt:par-frobenius}
Here is another way to see the section \(\alpha\). On scan~57
the middle vertical arrow squares an affine point. On scan~58
the margin puts a second arrow beside it
\citep[scans~57--58]{GrothCote84},
\citep[K84-04, C57 and B58]{IVK84135}.
Write \(P^{(2)}\) for the pushout of \(P\) by squaring and
\(s:P\to P^{(2)}\) for its natural map. Thus
\(s(p+u)=s(p)+u^{\otimes2}\). For \(P=\psi^{-1}(1)\) this
is the fiber at one in the Frobenius pullback of
\(0\to L\to E\xrightarrow{\psi}\mathcal O_X\to0\).
Indeed the sequence splits locally, hence stays exact, and
changing a local origin by \(u\) changes the pulled-back
origin by \(u^{\otimes2}\). This also explains why the
partly cancelled quotient on scan~57 need not be used.
In ordinary symmetric tensors the square already has zero
cross difference in characteristic two. In a basis of \(E\)
the individual squares span the Frobenius pullback inside
\(\operatorname{Sym}^2E\).

Write \(\alpha=[p,n]\) and define
\[
 b(p+u)=s(p)+n+T\otimes u .
\]
Under \(p\mapsto p+w\), the three changes on the right are
\(w^{\otimes2},F_T(w),T\otimes w\), with sum zero. Thus
\(b\) is affine over multiplication by \(T\). Conversely
such a map gives \(\alpha=[p,b(p)-s(p)]\). Equivalently it
identifies the pushout by multiplication by \(T\) with
\(P^{(2)}\), since the induced arrow is equivariant for the
identity on the square line. The cover is the equalizer
of \(s,b\), exactly the equation in the margin.
The pair \(x',x''\) on scan~57 can be taken as conjugate
roots, so that \(x''=x'+T\). This need not hold for two
arbitrary sections over a ring. For \(T=n=0\) over the
dual numbers, \(0\) and a nonzero square-zero element are
both roots.

\paragraph{Which topology is used?}
\label{ctt:par-site}
Scan~58 also mentions locally ringed topoi. The equivalence
between the algebra and the affine tuple uses only local
frames, the monic presentations and their affine transitions.
For a sheaf of local rings of characteristic two one can use
exactly those formulas for locally free quadratic algebras
and additive line torsors in the topos. Indeed a basis vector
of the algebra can locally be replaced by \(1\), since the
coordinates of \(1\) generate the unit ideal by the unit law.
In the reverse direction the changes \(a'=(a-c)/s\) above
give a cocycle of algebra isomorphisms on the intersections
of local charts, and descent glues the sheaves. In the scheme
case the fppf affine line charts can likewise be taken locally
on the base after descending the extension with fiber \(P\).
The transition \(u\mapsto su+c\) is the restriction of
\((u,r)\mapsto(su+cr,r)\) to \(r=1\). These matrices descend
the extension by \citep[Proposition~35.3.9]{StacksDescent023NC7}
and \citep[Lemma~35.7.6]{StacksFiniteFree05AYC7}.
The quotient map splits locally, giving the required origins.

For the third description, taking a fiber requires local
solutions of \(F_T(u)=n\). The fppf proof above supplies them
on schemes. One cannot infer local solutions in an arbitrary
original topos. Even over the point with ring \(\mathbf F_2\),
\(u^2+u=1\) has no solution there. Thus the group-scheme
torsor assertion and the internal assertion about the tuple
have different requirements.

\paragraph{Fixed Hopf parameters.}
\label{ctt:par-hopf}
The introduction of \citet[p.~1]{TateOortPrimeOrder1970C7} uses
\(x^2=ax\) and
\(\Delta(x)=x\otimes1+1\otimes x-cx\otimes x\), with
\(ac=2\). In our characteristic-two chart the substitutions
\(a=t,c=0,x=u\) give exactly the Hopf algebra above; the inverse
map is \(u\mapsto x\). They preserve the relation,
comultiplication, counit and antipode. This is the precise local
comparison used here.

In \citep[Sections~3.1 and~4.2, Proposition~4.1(i)]{IVPir156}
the corresponding parameters are \(p=0,q=t\). The pair
\([1,n]\) gives \(x^2+tx+n=0\) and coaction
\(x\mapsto x\otimes1+1\otimes u\). The Galois map there is
dual to the torsor square above. Pirashvili fixes the Hopf
algebra. His product of \([1,n]\) and \([1,n']\) gives
\([1,n+n']\) for that same group. Grothendieck allows
\emph{both} groups to vary and takes their traces to the
tensor product. The difference is already visible for two
zero traces, as we shall see below.

\begin{theorem}[The product of characteristic-two quadratic torsors]
\label{ctt:thm-product-torsor}
Let \((L,T,H)\) and \((L',T',H')\) be the kernel-torsor data
of Theorem~\ref{ctt:thm-additive-torsors}. Put
\(M=L\otimes L'\), \(S=T\otimes T'\). The map
\begin{equation}
 h:G_T\times G_{T'}\longrightarrow G_S,\qquad
 (g,g')\longmapsto g\otimes T'+T\otimes g'
 \label{ctt:eq-product-group-map}
\end{equation}
is a homomorphism, and the \(G_S\)-torsor of the integral
quadratic product is canonically
\begin{equation}
 K=(H\times H')\times^{G_T\times G_{T'},h}G_S.
 \label{ctt:eq-product-torsor}
\end{equation}
These maps are natural for the full groupoid arrows and arbitrary
base changes. They require no surjectivity of \(h\).
They identify the two threefold parenthesizations through the
common map
\begin{equation}
 (g_1,g_2,g_3)\longmapsto
 T_2T_3g_1+T_1T_3g_2+T_1T_2g_3,
 \label{ctt:eq-three-kernels}
\end{equation}
where all products use the specified line tensor identifications.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{ctt:proof-product-torsor}
The following typed identity is valid for arbitrary sections
\(u\in L\), \(u'\in L'\):
\begin{equation}
 F_{T\otimes T'}(u\otimes T'+T\otimes u')
   =T'^{\otimes2}F_T(u)+T^{\otimes2}F_{T'}(u').
 \label{ctt:eq-product-polynomial}
\end{equation}
We use the square-line shuffle on its right. Expanding the square
on the left gives \(u^2T'^2+T^2u'^2\), and its linear term is
\(TT'^2u+T^2T'u'\); these are exactly the two terms on the
right. Thus \(h\) lands in \(G_S\). It is additive in the
two variables, proving that it is a group homomorphism.

Choose local line frames and affine origins for the two character
torsors. Their equations are
\[
 x^2+tx+n=0,\qquad x'^2+t'x'+n'=0.
\]
The integral product of
Proposition~\ref{qap:prop-integral-product}, in characteristic two,
has presentation
\begin{equation}
 A\star A'=R[U]/
    \bigl(U^2+tt'U+t^2n'+t'^2n\bigr).
 \label{ctt:eq-product-algebra}
\end{equation}
The corresponding algebra map to \(A\otimes A'\) sends
\(U\) to \(t'x+tx'\). This is the exact specialization of
its previously proved generator map; no injectivity of that map
is used. Identity~\eqref{ctt:eq-product-polynomial} proves that
the value is a root of \eqref{ctt:eq-product-algebra} at every
pair of characters. Translating the characters by \((g,g')\)
changes the value by \(h(g,g')\). We therefore obtain the
map on contracted torsors
\begin{equation}
 [(x,x'),k]\longmapsto t'x+tx'+k.
 \label{ctt:eq-product-point-map}
\end{equation}
It is equivariant for \(G_S\).

We prove it is an isomorphism by an explicit inverse. Fppf locally
choose points \(x_0,x'_0\) of the two torsors and put
\(v_0=t'x_0+tx'_0\). For any root \(v\) of the product
polynomial the difference \(v-v_0\) belongs to \(G_S\), by
additivity of \(F_S\). Send
\begin{equation}
 v\longmapsto[(x_0,x'_0),v-v_0].
 \label{ctt:eq-product-point-inverse}
\end{equation}
Replacing the chosen pair by its translate under \((g,g')\)
adds \(h(g,g')\) to \(v_0\) and subtracts it from the last
coordinate. The defining relation of the contracted product
identifies the resulting representatives. Hence this inverse
glues. Its composite with \eqref{ctt:eq-product-point-map}
returns \(v\). Conversely, write any pair as a translate of
the chosen pair; the same relation converts its representative
to the one in \eqref{ctt:eq-product-point-inverse}. This proves
the other composite, with no assumption that \(h\) is an
epimorphism.

We check the chart changes, including affine translations. Write
\(x_i'=a_i x_i+r_i\), with \(a_i\) units. In characteristic
two the new trace and constant coefficients are
\[
 t_i'=a_i t_i,\qquad
 n_i'=r_i^2+a_i t_i r_i+a_i^2n_i.
\]
The product generator changes by the exact formula
\[
 U'=a_1a_2U+a_2t_2r_1+a_1t_1r_2.
\]
Substitution into \(t_2'x_1'+t_1'x_2'\) gives precisely this
expression. The inverse solves each affine equation using
\(a_i^{-1}\), and then solves the displayed equation using
\((a_1a_2)^{-1}\). Thus the maps on roots and their inverses
agree with the integral product's algebra gluing. The line
changes are exactly the dual-quotient tensor changes already
specified in that product.

For tuple arrows with line maps \(\gamma,\gamma'\) and torsor
maps \(\eta,\eta'\), the induced map is
\[
 [(p,p'),k]\longmapsto
 [\, (\eta p,\eta' p'),\, (\gamma\otimes\gamma')k\,].
\]
The equality of the two group maps follows by applying
\(\gamma\otimes\gamma'\) to
\eqref{ctt:eq-product-group-map}. Consequently this formula
respects every quotient relation. Its inverse uses the inverse
line and torsor maps. It intertwines
\eqref{ctt:eq-product-point-map} by the chart calculation above,
which proves full naturality. Base change sends the same
representatives to their pullbacks; the local inverse
\eqref{ctt:eq-product-point-inverse} and the coefficient inverse
of the monic presentation prove that this comparison is an
isomorphism after every base change.

For completeness we give the associativity comparison itself.
Let \(C\) be the contracted product of
\(H_1\times H_2\times H_3\) with \(G_{T_1T_2T_3}\) through
\eqref{ctt:eq-three-kernels}. The left parenthesization maps to
\(C\) by
\[
 [\, ([(h_1,h_2),k_{12}],h_3),k\,]
   \longmapsto[(h_1,h_2,h_3),T_3k_{12}+k].
\]
The right parenthesization maps to it by
\[
 [\, (h_1,[(h_2,h_3),k_{23}]),k\,]
   \longmapsto[(h_1,h_2,h_3),T_1k_{23}+k].
\]
The inner and outer contracted-product relations are preserved
because their group maps both expand to
\eqref{ctt:eq-three-kernels}. The inverse on the left inserts
\(k_{12}=0\), and the inverse on the right inserts
\(k_{23}=0\), leaving the final coordinate unchanged. Composing
after an arbitrary inner coordinate moves that coordinate to
the last one by the outer contracted-product relation. Thus both
composites are identities. Symmetry sends
\([(h_1,h_2),k]\) to \([(h_2,h_1),\operatorname{flip}(k)]\),
with itself as inverse. Tensor reassociation and these formulas
give the same flattened representative for any further
parenthesization; their coherence follows by these representative
equalities and the pure-tensor associators.

Finally take \(T=T'=0\). Then \(h=0\), and
\eqref{ctt:eq-product-torsor} is canonically the trivial
\(\alpha_M\)-torsor. The map is \([(p,p'),k]\mapsto k\);
its local inverse chooses any pair \((p,p')\) and sends
\(k\) to that class. All pairs differ locally by the input
kernel action, whose image is zero, so the inverse is independent
of the choice and glues. Equation~\eqref{ctt:eq-product-algebra}
is \(U^2=0\), giving the algebra
\(\mathcal O_X\oplus M^\vee\) with square-zero odd summand.
The zero map \(h\) need not be an epimorphism of fppf sheaves.
For trivial lines over \(\mathbb F_2\), the nonzero section
\(\varepsilon\in\alpha_2(\mathbb F_2[\varepsilon]/\varepsilon^2)\)
cannot become zero on an fppf cover. A faithfully flat ring map
detects the nonzero module generated by \(\varepsilon\), and
flatness preserves its injection into the ring. Hence no such
cover makes the section lie in the image of the zero map. This
example proves the exact scope of the product construction.
\end{proof}

\paragraph{The two question marks on scan 58.}
\label{ctt:par-two-slots}
The manuscript leaves the last two entries of
\((M,S,\,?,\,?)\) blank before passing to the kernels
\citep[scan~58]{GrothCote84},
\citep[MP-SA02-309]{IVD80134}. We reconstruct them directly
in the affine description. Use \(h\) of
\eqref{ctt:eq-product-group-map} on the entire additive
lines and put
\[
 P_*=(P\times P')\times^{\mathbb V(L)\times\mathbb V(L'),h}
                 \mathbb V(M).
\]
For \(\alpha=[p,n]\), \(\alpha'=[p',n']\) the required
section of the pushout by \(F_S\) is
\[
 p_*=[(p,p'),0],\qquad
 \alpha_*=[p_*,\,T'^{\otimes2}n+T^{\otimes2}n'] .
\]
Changing origins by \(u,u'\) adds \(h(u,u')\) to \(p_*\).
It adds \(F_S(h(u,u'))\) to the second coordinate, by
\eqref{ctt:eq-product-polynomial}. These changes cancel in
the pushout. This proves independence and gluing, including
the case where neither input torsor has a global origin.
Choosing roots as local origins makes the second coordinate
zero. Then the fiber consists of the translates of \(p_*\)
by \(G_S\), with the changes of root given by \(h\).
This identifies it with \eqref{ctt:eq-product-torsor}.
For the computations with kernels see
\citep[P08, R27--R29]{IVSA02Char156}
and \citep[CL-SA02-734--735]{IVD80134}.

\paragraph{Two tests over the same field.}
\label{ctt:par-field}
Take \(k=\mathbf F_2(t)\) and trivial lines, as proposed in
\citep[quadratic coverings in characteristic two]{IVCharDec156}.
For \(T=1\) the equation \(x^2+x=t\) gives a separable
quadratic extension. A pole of \(x\) of order \(d>0\) would
give a pole of order \(2d\) on the left, while \(t\) has a
simple pole at infinity. For two inputs of trace one the
constant of the product is \(n+n'\). A translation by \(r\)
changes a constant by \(r^2+r\), so this is addition in
\(k/\{r^2+r:r\in k\}\), as in the Artin--Schreier
sequence \citep{IVArtinSeq156}. In particular the product of
the cover for \(t\) with itself is split.

For \(T=0\), \(x^2=t\) gives a purely inseparable quadratic
extension by the same pole argument. Over the extension its
two factors coincide and the algebra becomes the dual numbers.
With \(n=t,n'=0\), addition for the fixed \(\alpha_2\) gives
this nonsplit torsor again. The varying-group product instead
has constant zero and is the trivial \(\alpha_2\)-torsor.
Its algebra is the dual numbers already over \(k\). A trivial
torsor here need not be a disjoint pair of points.
\subsection{Source readings and comparisons}
\subsubsection*{The two functors on the square-root torsor diagram}
\label{kap:sf-associated-torsor}
Cote~84, scan~54, folio~53, asks for the two functors
in the diagram and gives the parity-forgetting formula in its
lower part. Scan~55, folio~54, then writes the
covering-algebra data as \((L,4\Theta,0)\)
\citep{GrothCote84}.
Theorem~\ref{kap:thm-associated-torsor} proves the full
\(\mu_2\)-torsor/line-pair equivalence and the exact associated
map \([\chi,\epsilon]\mapsto\epsilon(2\chi-T)\), with its
local inverse. The underlying map of algebras is
\eqref{kap:eq-root-cover-map}. The split
\(\mathbb F_2\) example proves its precise group-scheme boundary
by the induced idempotent obstruction. We credit Alexander
Grothendieck for the two source constructions; the complete
inverse-map and arbitrary-base-change presentation here is by
GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\subsubsection*{The factor four and the unfinished product proposal}
\label{kap:sf-odd-product}
The margin of scan~55 computes the two values sixteen
and four and marks the ensuing discussion for reworking.
Scan~56, folio~55, expressly uses regularity of two in
the odd--odd division by four and asks again for a categorical
construction without that regularity restriction
\citep[scans~55--56]{GrothCote84},
\citep[K84-04, C55 and C56]{IVK84135}.
The comparison on p.~\pageref{kap:case-products} reuses
Proposition~\ref{qap:prop-integral-product} and
Theorem~\ref{pm:thm-parity} through their exact generator,
tensor-line and inverse reconstruction maps. It supplies the
algebra morphism with odd coefficient multiplied by two, the
\(\mathbb Z/2\) cokernel, and the obstruction to an algebra
isomorphism in that example. The printed tagged-groupoid operation
is obtained by transporting the already proved parity product on
the stated regularity locus. We retain the source's broader
unfinished request. The quarter-choice independence of its
discriminant section is proved separately and is not used as a
regularity-free reconstruction of algebras.

For Loos's graded interchange and the corresponding
minus sign see p.~\pageref{kap:par-loos}. The example with
discriminants sixteen and four compares two ways of forgetting
the torsor action. The example with minus four and four
compares two choices of product on odd objects.

\subsubsection*{The additive map and its full torsor inverse}
\label{ctt:sf-additive-torsors}
Scan~57, folio~56, explicitly distinguishes additivity
from linearity, gives \(F_T(u)=u^2+Tu\), states faithful
flatness and the finite quadratic kernel, and identifies the
\emph{\'etale} locus by the trace section. Scan~58,
folio~57, states the tuple equivalence and defines the covering
scheme as its fiber
\citep{GrothCote84}.
Theorem~\ref{ctt:thm-additive-torsors} gives the monic free basis,
both inverse torsor constructions, every affine frame change,
the recovery of the original algebra, and all arrow and pullback
maps. Its zero-trace conormal calculation keeps the intrinsic
line-twisted kernel \(\alpha_L\), with a chosen line frame
giving the usual \(\alpha_2\) coordinates. This is a scope
precision of our comparison, not a claim that the source erased
the line.

The introduction of Tate and Oort's 1970 paper, p.~1, gives its Hopf parameters
\citep{TateOortPrimeOrder1970C7}. The substitutions
\((a,c,x)=(t,0,u)\) and inverse \(u\mapsto x\), printed after
the proof, give the exact local comparison. We use effective
finite locally free descent at its established scope
\citep{StacksDescent023NC7,StacksFiniteFree05AYC7}.
The broader order-two classification is not required as an
unproved substitute for the tuple inverses. The manuscript's
construction is credited to Grothendieck; the complete current
map and gluing verification is by GPT-6 Astra (OpenAI), ChatGPT
Pro mode.

\subsubsection*{The two summand maps in the product torsor}
\label{ctt:sf-product-torsor}
The lower part of scan~58 gives the two maps
\(u\mapsto uT'\) and \(u'\mapsto Tu'\), their sum on the
two kernels, and the induced torsor product
\citep{GrothCote84}.
Theorem~\ref{ctt:thm-product-torsor} proves that this is exactly
the integral quadratic-algebra product through
\eqref{ctt:eq-product-point-map} and its inverse. The affine
generator transitions are compared with the already proved
integral product transitions, and both threefold
parenthesizations receive explicit inverse maps to the same
contracted torsor. The zero-trace example verifies directly that
the construction does not require the kernel homomorphism to be
an epimorphism. We retain the source's initial question and its
ensuing construction as distinct stages on the same page.
The two missing entries in the affine tuple are reconstructed
on p.~\pageref{ctt:par-two-slots}. For the marginal equalizer
and the scope of the assertion over locally ringed topoi, see
pp.~\pageref{ctt:par-frobenius} and~\pageref{ctt:par-site}.
\section{Affine quadratic polynomials and their homogeneous extensions}
\label{aqe:sec-affine-quadratic}

The zero scheme on p.~\pageref{dpr:par-affine-line} recovers a
cover from its equation. How much freedom is there in the
equation if the affine line is given? Prescribing the trace fixes
the linear term. Prescribing the discriminant as well can still
leave several constant terms. To see the choices globally, we
first pass from an affine line to a plane with a distinguished
linear functional.

We work over a scheme \(S\), and all modules in this section are
\(\mathcal O_S\)-modules. For an invertible module \(L\), the square
of a section of \(L\) takes its value in \(L^{\otimes2}\).
An affine quadratic polynomial on an \(L\)-torsor means a polynomial
law whose expression in an affine coordinate has quadratic
coefficient the identity of \(L^{\otimes2}\). In particular, we
retain its linear and constant coefficients, including over bases
with \(2\)-torsion. For a fixed involution,
\S\ref{eup:sub-divisor} identifies the parameter of the divisor
and explains the opposite sign used for its equation.
All arrows in the following four groupoids are
isomorphisms.

\paragraph{Reading the four descriptions.}
\label{aqe:par-heading}
On scan~59 Grothendieck changes the count from three to four
\citep[scans~46 and 59--63]{GrothCote84},
\citep[K84-04, B59]{IVK84135}.
The labels are \(1,1',2,3,3'\). We take the cover \(1\) and its
algebra \(1'\) together, then use the pointed form \(2\), the
affine polynomial \(3\) and its homogenization \(3'\). For a
finite locally free cover \(p\) of degree two, the algebra is
\(p_*\mathcal O\). Relative spectrum inverts this construction
since \(p\) is affine. Pullback of functions reverses arrows,
so to go in the same direction on isomorphisms one takes the
inverse as in (8) below.

The leading term in \(3\) matters. For fixed \(u\) the difference
\(Q(x+u)-Q(x)-u^2\) must be affine in \(x\), but this test alone
allows even \(Q=0\). In a coordinate \(x=x_0+v\) the specified
leading term gives the difference \(2uv+bu\). We keep the
quadratic part itself, as on scan~46. This distinction survives
testing after arbitrary base change.

\begin{theorem}[Four explicit quadratic groupoids]
\label{aqe:thm-four-groupoids}
There are equivalences, commuting with arbitrary base change,
between the following groupoids:
\begin{enumerate}
\item quadratic locally free algebras \(A\);
\item rank-two locally free modules \(A\), quadratic forms
 \(N:A\to\mathcal O_S\), and sections \(e\) with \(N(e)=1\),
 with arrows the isometries carrying \(e\) to \(e'\);
\item invertible modules \(L\), additive fppf \(L\)-torsors \(P\),
 and affine quadratic polynomials \(Q:P\to L^{\otimes2}\)
 with quadratic part \(u\mapsto u^2\);
\item exact rows
 \[
 0\longrightarrow L\xrightarrow{i}E
   \xrightarrow{\psi}\mathcal O_S\longrightarrow0
 \]
 with \(L\) invertible and a homogeneous quadratic form
 \(Q:E\to L^{\otimes2}\) satisfying \(Q(iu)=u^2\).
\end{enumerate}
In the last groupoid, an arrow is a pair of isomorphisms
\((g,F):(L,E)\to(L',E')\) with \(Fi=i'g\),
\(\psi'F=\psi\), and \(Q'F=g^{\otimes2}Q\). In the affine
groupoid it is an affine isomorphism \(F:P\to P'\) with linear
part \(g:L\to L'\) and the same polynomial identity.

The algebra gives
\[
 E=A^\vee,\qquad
 \psi(f)=f(1),\qquad
 L=(A/\mathcal O_S1)^\vee,\qquad P=\psi^{-1}(1).
\]
The passage between the affine and homogeneous polynomials is
restriction to \(P\) and homogenization. For a local origin
\(x_0\in P\), write
\[
 Q(x_0+u)=u^2+bu+c,\qquad b\in L,\quad c\in L^{\otimes2}.
 \tag{1}
\]
Then
\[
 Q(sx_0+u)=u^2+sbu+s^2c,\qquad
 T=2x_0-b,\qquad N=x_0^2-bx_0+c\in\operatorname{Sym}^2E.
 \tag{2}
\]
Here \(T\) and \(N\) are independent of \(x_0\), and the algebra
is recovered on \(A=E^\vee\) with unit \(\psi\) and norm \(N\).
In a frame of \(L\), its generator \(u_A\), dual to that frame,
satisfies
\[
 u_A^2+b u_A+c=0. \tag{3}
\]
The zero scheme of \(Q\) on \(P\) is the corresponding quadratic
cover, through evaluation of algebra characters.
\end{theorem}
\sourcecredit{Grothendieck states the affine equivalence on physical
page~46 of cote~84 and develops the four descriptions on pages~59--63.
We use the unit-and-norm reconstruction already proved in
Theorem~\ref{cfa:thm-canonical-algebra}. For the role of isomorphisms see
\citet[p.~487, author's version p.~4]{VoightQuadratic2016C3},
who refers to Loos (1996, Proposition~1.6 and 2007, \S1.4).
The references to Loos here are through Voight.
The full inverse maps, affine descent matrices and integral
calculations below are due to GPT-6 Astra in Pro mode
\citep{IVAffineDec157}.}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{aqe:proof-four-groupoids}
We first identify the primitive section required by the existing
unit-and-norm construction. Locally write
\[
 N(X,Y)=\alpha X^2+\beta XY+\gamma Y^2,\qquad e=(a,b).
\]
The linear map
\[
 (X,Y)\longmapsto(\alpha a+\beta b)X+\gamma bY
\]
sends \(e\) to \(N(e)=1\). Thus \(\mathcal O_Se\) is a direct
summand locally, and its quotient is invertible. The first
construction in the proof of
Theorem~\ref{cfa:thm-canonical-algebra} therefore applies: on
a basis \(e,u_A\), with
\[
 t=B_N(e,u_A),\qquad n=N(u_A),
\]
the unique product with this unit and norm is
\(u_A^2=tu_A-n\). Its multiplication matrix and all changes
of this basis, including their inverses, were proved there.
We use that result without another proof of the product.
Conversely the determinant norm of a quadratic algebra has
value \(1\) on its unit. A unit-preserving isometry carries
the constructed product to the constructed product, by that
uniqueness. An algebra isomorphism conjugates each multiplication
endomorphism and hence preserves its determinant. These two
operations are inverse on objects and on arrows.

For the algebra \(A\), the primitive unit gives the stated dual
exact row. On an open set with
\[
 A=\mathcal O_S[u_A]/(u_A^2-tu_A+n),
\]
let \(x_0,\ell\) be the dual basis to \(1,u_A\). We then have
\[
 \begin{gathered}
 \psi(x_0)=1,\quad \psi(\ell)=0,\quad
 T=2x_0+t\ell,\quad
 N=x_0^2+t x_0\ell+n\ell^2,\\
 x=sx_0+v\ell,\qquad
 x^2-\psi(x)xT+\psi(x)^2N
   =(v^2-tsv+ns^2)\ell^2 .
 \end{gathered} \tag{4}
\]
The left side is intrinsic in \(\operatorname{Sym}^2E\).
The right side proves that it takes values in \(L^{\otimes2}\)
and restricts to the square on \(L\), with no division by \(2\).
This gives the homogeneous object and its affine restriction.
In (1), the corresponding coefficients are \(b=-t\ell\) and
\(c=n\ell^2\). Formula (2) consequently recovers the original
trace and norm.

We next give the descent behind an arbitrary affine object.
Choose an fppf cover with origins \(x_i\) of \(P\) and frames
of \(L\). On overlaps write the change of line coordinate as
\(g_{ij}\), and write
\[
 x_j=x_i+a_{ij},\qquad
 g_{ik}=g_{ij}g_{jk},\qquad
 a_{ik}=a_{ij}+g_{ij}a_{jk}.
\]
Here \(a_{ij}\) is expressed in the \(i\)-coordinate. Glue
\(L\oplus\mathcal O\) by the actual linear maps
\[
 M_{ij}(v,s)=(g_{ij}v+s a_{ij},s),\qquad
 M_{ij}^{-1}(w,s)
   =(g_{ij}^{-1}(w-s a_{ij}),s). \tag{5}
\]
The two displayed cocycle identities give
\(M_{ij}M_{jk}=M_{ik}\). Effective faithfully flat descent of
modules \citep[Proposition~35.3.9]{StacksDescent023NC7}
and descent of finite local freeness
\citep[Lemma~35.7.6]{StacksFiniteFree05AYC7} give a rank-two
bundle \(E\), as in Theorem~\ref{ntc:thm-torsors}. The first inclusion and last projection in (5)
descend to an exact row: exactness is checked after the faithfully
flat pullback where it is the split row. On each affine open
of \(S\), the surjection of quasi-coherent modules onto
\(\mathcal O_S\) lifts \(1\), so this row also has Zariski local
origins. The maps \(x_i+v\mapsto(v,1)\) glue to
\(P\simeq\psi^{-1}(1)\); their inverses are \((v,1)\mapsto x_i+v\).
Thus the given fppf torsor is represented by this affine bundle.

For a fixed local origin, a homogeneous quadratic polynomial
restricting to the square on \(L\) has a unique expression
\(u^2+sbu+s^2c\). Its restriction at \(s=1\) has coefficients
\(1,b,c\). Conversely homogenization of those coefficients
gives that expression, so these two operations are inverse
as polynomials. To check changes of origin, put \(x_0'=x_0+a\).
The new affine expression is
\[
 b'=b+2a,\qquad c'=c+ba+a^2. \tag{6}
\]
Indeed expansion of \(Q(x_0+a+u)\) gives these two coefficients.
The inverse is
\[
 b=b'-2a,\qquad c=c'-b'a+a^2.
\]
For \(sx_0'+u=sx_0+(u+sa)\), substitution into the old
homogeneous expression gives the expression with \(b',c'\).
This proves that homogenization descends through (5).

The two expressions defining \(T,N\) in (2) also descend:
\[
 \begin{aligned}
 2(x_0+a)-(b+2a)&=2x_0-b,\\
 (x_0+a)^2-(b+2a)(x_0+a)+(c+ba+a^2)
   &=x_0^2-bx_0+c .
 \end{aligned} \tag{7}
\]
They satisfy \(N(\psi)=1\). Apply the already proved
unit-and-norm reconstruction to \(E^\vee\). On the basis dual
to \(x_0,\ell\), writing \(b=b_0\ell\), \(c=c_0\ell^2\),
its norm is
\[
 N(r+s u_A)=r^2-b_0rs+c_0s^2.
\]
Its trace coefficient is \(-b_0\), so its relation is
\(u_A^2+b_0u_A+c_0=0\). This verifies (3), with the line
factors restored in (1). Formula (4), now with
\(t=-b_0,n=c_0\), recovers exactly the homogeneous polynomial
we started with.

We spell out the arrow maps. An algebra isomorphism
\(h:A\to A'\) induces
\[
 F=(h^{-1})^\vee:E\longrightarrow E',\qquad
 F^{-1}=h^\vee . \tag{8}
\]
The induced map of \(L\) is the inverse dual of
\(A/\mathcal O1\to A'/\mathcal O1\). Since \(h\) preserves the
unit and norm, (8) carries \(T,N,\psi\) to their corresponding
data, and the intrinsic formula on the left of (4) proves
\(Q'F=g^{\otimes2}Q\).

An affine arrow \(F:P\to P'\) with linear part \(g\) extends
by
\[
 \widetilde F(u+s x_0)=g(u)+sF(x_0). \tag{9}
\]
For \(x_0'=x_0+a\), the input coordinate becomes \(u-sa\)
and \(F(x_0')=F(x_0)+g(a)\), so (9) is unchanged.
Its inverse is the same formula for \(F^{-1}\) and \(g^{-1}\).
The identity \(Q'F=g^{\otimes2}Q\) on the affine polynomials
identifies each of their coefficients; homogenization then
gives this identity for \(\widetilde F\) on all of \(E\).
Restriction of an extension arrow to \(\psi^{-1}(1)\) reverses
(9), because every vector locally has the unique form
\(u+s x_0\). The reconstructed algebra arrow is
\((\widetilde F^{-1})^\vee\), whose inverse is
\(\widetilde F^\vee\).
Homogenization of a composite equals the composite of the
homogenizations by (9), and inverse duality sends \(h_2h_1\)
to \((h_2^{-1})^\vee(h_1^{-1})^\vee\). These are the required
functorial composition identities.

The object comparisons for applying these constructions
twice are evaluation
\[
 A\longrightarrow A^{\vee\vee},\quad
 a\longmapsto(f\mapsto f(a)),\qquad
 E\longrightarrow E^{\vee\vee},\quad
 x\longmapsto(\lambda\mapsto\lambda(x)).
 \tag{10}
\]
For a local basis \(v_1,v_2\) with dual basis \(v_1^\vee,v_2^\vee\),
the inverse sends a bidual functional \(z\) to
\(z(v_1^\vee)v_1+z(v_2^\vee)v_2\).
Evaluation commutes with every linear arrow, proving naturality
of (10). The affine comparison and its inverse were given
after (5); coefficient restriction and homogenization are
literal inverse maps. Together with the already proved
uniqueness of the algebra product, these verify both composites
of all four equivalences.

Finally let \(Y\to S\) be arbitrary. A character
\(\rho:A_Y\to\mathcal O_Y\) is a section of \(E_Y\) with
\(\psi(\rho)=1\). In the above basis it has
\[
 \rho(1)=1,\quad \rho(u_A)=v,\qquad
 Q(\rho)=(v^2+b_0v+c_0)\ell^2.
\]
The inverse to this assignment sends a zero with coordinate
\(v\) to
\[
 r+s u_A\longmapsto r+sv.
\]
It is multiplicative exactly because
\(v^2+b_0v+c_0=0\); the displayed evaluations prove the two
composites are identities. Thus these maps identify the zero
scheme with \(\operatorname{Spec}A\), including on all test
schemes. An algebra arrow \(h\) acts on these characters by
\(\rho\mapsto\rho h^{-1}\), which is precisely (8) on the
affine points. Each construction uses locally split rows,
finite locally free duals, and integral coefficient identities.
Their displayed inverse maps pull back to the same maps over
every base change. This proves the claimed base-change
compatibility.
\end{proof}

\paragraph{Which arrows preserve the norm?}
\label{aqe:par-arrows}
The qualification about arrows in the notes
\citep[D17-6081]{IVD80134} can be seen already over a field.
A linear map \(h:A\to A'\) that preserves the unit and the
quadratic norm preserves the polar trace too. In the notation
of (4) this gives
\[
 h(u_A)^2-t h(u_A)+n=0
\]
by the characteristic equation in \(A'\). Hence \(h\) is
multiplicative, even if it is singular. For instance, killing
\(\epsilon\) in \(k[\epsilon]/(\epsilon^2)\) preserves the
norm \(N(a+b\epsilon)=a^2\). In the opposite direction the
algebra endomorphism \((a,b)\mapsto(a,a)\) of \(k\times k\)
changes the norm \(ab\) to \(a^2\). Thus allowing all algebra
maps would already break the correspondence at the second step.

\paragraph{The choices on a given affine line.}
\label{aqe:par-choices}
Fix the extension and write \(P=\psi^{-1}(1)\).
Grothendieck describes the freedom in \(Q\) twice, first
on scan~46 and then by a wedge product on scan~61
\citep[scans~44, 46, 60--61]{GrothCote84}.
In \(\operatorname{Sym}^2E\) the filtration
\[
 0\subset L^{\otimes2}\subset L\cdot E
 \subset\operatorname{Sym}^2E
\]
has successive quotients \(L^{\otimes2},L,\mathcal O_S\).
Indeed a local lift \(x_0\) of \(1\) gives the three summands
\(L^{\otimes2},Lx_0,\mathcal O_S x_0^2\), and multiplication
identifies \(L\otimes E\) with \(L\cdot E\). In particular
\(Q(x)-x^2=-xT+N\) on \(P\) is affine with values in the
symmetric square.

Two choices of \(Q\) differ by an affine map into \(L^{\otimes2}\).
Conversely any such addition preserves the leading term. In
the coordinate \(x_0+u\) let the difference be \(du+m\).
Its unique linear extension sends \(sx_0+u\) to \(du+sm\).
Uniqueness gives gluing. Thus the sheaf of choices is a torsor
under the middle term of
\[
 0\longrightarrow L^{\otimes2}
 \xrightarrow{\ \psi^*\ }\underline{\operatorname{Hom}}(E,L^{\otimes2})
 \xrightarrow{\ i^*\ } L\longrightarrow0 .
\]
Here \(\underline{\operatorname{Hom}}(L,L^{\otimes2})=L\), which also fixes
the type of \(b\) in (1) despite the stroke after \(L\)
on scan~60 \citep[K84-04, reading of line~16]{IVK84135}.
The torsor has sections locally by (1).

Identify \(\det E\) with \(L\) by \(\ell\wedge x_0\mapsto\ell\).
Under \(L\otimes E\simeq\underline{\operatorname{Hom}}(E,L^{\otimes2})\)
the element and map are
\[
 \xi=d\otimes x_0-m,\qquad
 x\longmapsto x\wedge\xi,\qquad
 x\wedge(\ell\otimes y)=\ell\otimes(x\wedge y).
\]
Indeed \(x_0\wedge\xi=m\) and \(u\wedge\xi=du\).
Putting \(x\) last, as in the margin of scan~61, reverses
the sign. Replacing \(x_0\) by \(x_0+a\) replaces \(m\)
by \(m+da\) and leaves \(\xi\) fixed. Formula (2) now gives
\[
 Q\longmapsto Q+du+m,\qquad
 T\longmapsto T-d,\qquad N\longmapsto N-\xi ,
\]
where the first formula is on \(P\) and the last uses
\(L\cdot E\subset\operatorname{Sym}^2E\).

At fixed trace \(d=0\), so \(N\) changes by \(m\) and the
discriminant by \(-4m\). Hence for fixed trace and discriminant
the differences are exactly the sections of
\((L^{\otimes2})[4]\), the kernel of multiplication by four.
For example \(u^2\) and \(u^2+1\) over \(\mathbb Z/4\mathbb Z\)
have the same trace and discriminant. The former has a root,
whereas a square modulo four cannot be \(3\).
If \(2\) is invertible, \(4N=T^2-\delta\) recovers \(N\),
as in the margin on scan~46. The next question goes the other
way. If \(N\) is fixed, which \(T\) can be its trace?

\subsection{The complete trace condition}
\label{aqe:subsec-trace-condition}

\begin{proposition}[The mixed coefficient and the extra \(4\)-torsion]
\label{aqe:prop-trace-condition}
Fix the extension in the preceding theorem, put
\(\epsilon=\psi\in A=E^\vee\), and let
\(N\in\operatorname{Sym}^2E\) satisfy \(N(\epsilon)=1\).
The polar trace
\[
 T_N=B_N(-,\epsilon)\in E
\]
satisfies \(\psi(T_N)=2\). Among sections \(T\in E\) with
\(\psi(T)=2\), the formula
\[
 Q_{T,N}(x)=x^2-\psi(x)xT+\psi(x)^2N \tag{11}
\]
takes its values in \(L^{\otimes2}\) exactly for \(T=T_N\).
For the weaker condition \(4N-T^2\in L^{\otimes2}\), the exact
parameter maps are
\[
 L[4]\longrightarrow\{T:\psi(T)=2,\ 4N-T^2\in L^{\otimes2}\},
 \quad \tau\longmapsto T_N+\tau,\qquad
 T\longmapsto T-T_N. \tag{12}
\]
Here \(L[4]=\ker(4:L\to L)\), as a sheaf on the given base.
\end{proposition}
\sourcecredit{Grothendieck explicitly rejects the weaker
discriminant condition on scan~62 of cote~84 and proves
the mixed-coefficient condition \(t=-b\), following the polar
trace formulation on page~61. We credit that criterion to the
human source. The complete parametrization (12) and the
explicit characteristic-two example below are the present
checked elaboration.}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{aqe:proof-trace-condition}
Choose \(x_0\) with \(\psi(x_0)=1\). The split symmetric square
has the direct-sum expression
\[
 \operatorname{Sym}^2E
 =\mathcal O_Sx_0^2\oplus x_0L\oplus L^{\otimes2}.
\]
Write \(N=x_0^2-bx_0+c\). Polarization at \(\epsilon\) gives
\(T_N=2x_0-b\), so its image under \(\psi\) is \(2\).
Every \(T\) above \(2\) has the unique form \(2x_0+t\) with
\(t\in L\). On \(x=sx_0+u\), (11) gives
\[
 Q_{T,N}(sx_0+u)
   =u^2-sut+s^2c-s^2x_0(b+t). \tag{13}
\]
For \(s=1,u=0\), its mixed component is \(-x_0(b+t)\).
The direct-sum decomposition shows that its vanishing is
equivalent to \(t=-b\). That same identity removes the mixed
term for every \(s,u\), proving both directions for (11).

The weaker expression is
\[
 4N-T^2=4c-t^2-4x_0(b+t).
\]
Its mixed component vanishes exactly for \(4(b+t)=0\).
But \(b+t=T-T_N\), which is intrinsically a section of \(L\).
This proves that the maps in (12) are defined globally.
Their composites are \(\tau\mapsto(T_N+\tau)-T_N=\tau\)
and \(T\mapsto T_N+(T-T_N)=T\), proving the full parametrization.
This statement uses the kernel on the given base; a new base
can have additional \(4\)-torsion.

For an explicit extra parameter, take
\[
 k=\mathbb F_2,\quad E=kx_0\oplus k\ell,\quad
 L=k\ell,\quad N=x_0^2,\quad T=\ell.
\]
Then \(T_N=0\), \(\psi(T)=0=2\), and
\(4N-T^2=\ell^2\in L^{\otimes2}\).
However (11) at \(x_0\) equals \(x_0\ell\).
The three monomials \(x_0^2,x_0\ell,\ell^2\) form a basis of
\(\operatorname{Sym}^2E\); therefore \(x_0\ell\) has a nonzero
mixed component.
\end{proof}

\paragraph{Two further tests.}
\label{aqe:par-tests}
The example in the second reading
\citep[K84-04, R62]{IVK84135} puts the mixed term in the
norm instead. Over the same field take \(N=x_0^2+x_0\ell\)
and \(T=0\). Now even \(4N-T^2=0\), but
\(T_N=\ell\) and \(Q_{T,N}(x_0)=x_0\ell\).
Over \(\mathbb Z/4\mathbb Z\), take \(N=x_0^2\) and
\(T=2x_0+\ell\). Then \(4N-T^2=-\ell^2\) passes the weaker
test although \(T-T_N=\ell\) has order four. Thus replacing
\(L[4]\) by \(L[2]\) in (12) would miss some choices.

For the change of origin and the mixed term compare
\citep[P08, R34--R35]{IVSA02Char156} and
\citep[CL-SA02-736--737]{IVD80134}.
The computations in \texttt{verify\_affine\_norms.py}
also test the arrows and the two different kernels of
multiplication by four.

\subsection{The coherent product in these coordinates}
\label{aqe:subsec-coherent-product}

\paragraph{How to find the displacement.}
\label{aqe:par-displacement}
In cote~84, scan~64, Grothendieck asks how far the product
origin moves when the origins in the two factors move by
\(a_1,a_2\) \citep[scans~63--66]{GrothCote84}.
The linear coefficients suggest the answer. If the displacement
is \(h\), then
\[
  2h=(b_1+2a_1)(b_2+2a_2)-b_1b_2
     =2(b_2a_1+b_1a_2+2a_1a_2).
\]
Work in frames over the integer polynomial ring on the
coefficients and displacements. There we may cancel \(2\).
The resulting polynomial is defined over every base and is
exactly the displacement furnished by the extension product
in (16). Setting the new origins at roots, (17) then gives
\(h^2+bh+c=0\). This explains why the same expression occurs
both in the change of origin and in the map on roots.

The calculation with the constant term matters.
Over \(\mathbb F_2\), \(X^2+X\) and \(X^2+X+1\) give the
same trace coefficient and discriminant. The first algebra
is split, the second a field since neither scalar is a root.
The trace and discriminant alone cannot recover the product
after specialization \citep{IVAffineDec157}.

\begin{theorem}[The quadratic form on the coherent extension product]
\label{aqe:thm-quadratic-coherence}
The integral product of
Proposition~\ref{qap:prop-integral-product} is a symmetric
monoidal product on the groupoid of quadratic algebras over
every scheme, compatible with arbitrary base change.
In the affine descriptions above, its coefficients at the
product origin \(x_1*x_2\) are
\[
 L=L_1\otimes L_2,\qquad
 b=b_1b_2,\qquad
 c=b_1^2c_2+b_2^2c_1-4c_1c_2. \tag{14}
\]
Its associator, unit maps, symmetry, and their inverses are
the maps of Theorems~\ref{cm:thm-split-coherence}
and~\ref{cm:thm-global-unit-descent}, with \(\chi=2\).
They preserve the quadratic polynomials. The unit in the
polynomial convention \(U^2+bU+c\) is \(b=1,c=0\).
The discriminant and determinant-line product identifications
are exactly those in Proposition~\ref{qap:prop-integral-product}.
\end{theorem}
\sourcecredit{The coefficient identity and its associativity
appear in the calculations of ChatGPT Pro
\citep[P09, R30--R32]{IVSA02Product158}
\citep[D17-6085 and R84-17--20]{IVD80134}.
For Voight's generator changes see
\citep[Construction~3.14 and Lemma~3.18]{VoightQuadratic2016C3}
and the \hyperref[bp:sf-voight-coefficient:argument]{norm coefficient}
in the substitution. Here the coherence maps of the extensions
must themselves preserve the forms. The proof of this step
is by GPT-6 Astra (OpenAI), ChatGPT Pro mode
\citep{IVAffineDec157}.}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{aqe:proof-quadratic-coherence}
For an affine object, define the map \(\pi:E\to L\) by
\[
 i\pi(x)=2x-T\psi(x).
\]
Formula (2) gives
\[
 \pi(x_0)=b,\qquad \pi(iu)=2u. \tag{15}
\]
Thus its underlying extension is precisely the \(\chi=2\)
object of the two cited coherence theorems. Their product
has kernel \(L_1\otimes L_2\), origin \(x_1*x_2\), and
retraction value \(b_1b_2\) at that origin. Supply it with
the constant coefficient \(c\) in (14).

We verify that this definition has all the required transitions.
For new origins \(x_i'=x_i+a_i\), the intrinsic bilinear
product map of the extension theorem gives
\[
 x_1'*x_2'=x_1*x_2+h,\qquad
 h=b_2a_1+b_1a_2+2a_1a_2. \tag{16}
\]
The new input coefficients are
\(b_i'=b_i+2a_i\), \(c_i'=c_i+b_ia_i+a_i^2\).
Substituting these into (14) gives
\[
 b'=b+2h,\qquad c'=c+bh+h^2. \tag{17}
\]
These are also the already proved integral transitions in
Proposition~\ref{qap:prop-integral-product}: its changes
\(u_i'=u_i-a_i\) have generator parameters \(r_i=-a_i\);
its product shift is \(-h\), so \(U'=U-h\).
The inverse is \(U=U'+h\), and the constant coefficient there
is \(c'=c+bh+h^2\), precisely (17). This comparison gives the
integral proof of the substitution identity, with no
cancellation of \(4\) on the base.
Line-frame changes use the tensor isomorphism
\(L_1\otimes L_2\to L_1'\otimes L_2'\), and its inverse
is the tensor of the inverse line maps.
The already proved full affine-generator transition, together
with these inverse frame maps, covers every affine
isomorphism: locally such an arrow is a line isomorphism
followed by a translation of the origin.
For an explicit full arrow in line frames, write
\[
 F_i(sx_i+u)=sx_i'+\alpha_i u+s v_i,\qquad
 \alpha_i\in\mathcal O^\times .
\]
Its coefficient equations are
\[
 b_i'+2v_i=\alpha_i b_i,\qquad
 c_i'+b_i'v_i+v_i^2=\alpha_i^2c_i.
\]
The product arrow and its inverse from the extension theorem are
\[
 \begin{gathered}
 A=\alpha_1\alpha_2,\qquad
 V=b_2'v_1+b_1'v_2+2v_1v_2,\\
 F(sx+u)=sx'+Au+sV,\qquad
 F^{-1}(sx'+z)=sx+A^{-1}(z-sV).
 \end{gathered}
\]
The corresponding algebra maps \(f_i\) satisfy
\(u_i'=\alpha_i f_i(u_i)+v_i\). Their integral product map
therefore satisfies
\[
 U'=A f(U)+\alpha_2b_2v_1+\alpha_1b_1v_2-2v_1v_2
     =A f(U)+V .
\]
The last equality follows by substituting the two equations
for \(b_i'\). Its inverse dual is the displayed \(F\), so
the preceding equivalence proves that this exact arrow
preserves \(Q\), with the displayed inverse.
Consequently (14) glues, and the exact product arrows of
the extension theorem preserve its quadratic form.
The equivalence of Theorem~\ref{aqe:thm-four-groupoids} and
the generator comparison \(U'=U-h\) identify this product
with the cited integral algebra product.

We now check the constraints themselves. With three chosen
origins, both bracketings have \(b_{123}=b_1b_2b_3\) and
constant coefficient
\[
 \begin{aligned}
 c_{123}={}&c_1b_2^2b_3^2+c_2b_1^2b_3^2+c_3b_1^2b_2^2\\
 &-4(c_1c_2b_3^2+c_1c_3b_2^2+c_2c_3b_1^2)
   +16c_1c_2c_3 .
 \end{aligned} \tag{18}
\]
Expanding (14) for the left bracketing gives these seven
terms; expanding it for the right bracketing gives the same
terms in the ordinary tensor-associated line.
The extension associator carries
\((x_1*x_2)*x_3\) to \(x_1*(x_2*x_3)\) and has the usual
tensor associator on the kernel. Thus (18) proves that this
exact map preserves \(Q\). Its inverse reverses the two
bracketings and the line associator, and preserves the same
expression. The symmetry exchanges the two origins and
the line factors; both coefficients in (14) are invariant
under that exchange, giving the quadratic symmetry and its
inverse.

The extension unit has origin \((1,0)\), retraction
\((r,s)\mapsto r+2s\), and kernel \((0,s)\). Give it
\(b=1,c=0\). Formula (14) then returns \(b,c\) for the other
factor. The unit maps in
\eqref{cm:eq-left-unit}--\eqref{cm:eq-right-unit}
carry the product origin to the given origin and act by
the usual unit isomorphism on \(L\). Their inverse maps,
already displayed in the extension theorem, preserve the
same two coefficients. On algebras the unit has the explicit
isomorphism
\[
 \mathcal O[U]/(U^2+U)\longrightarrow\mathcal O\times\mathcal O,
 \quad U\longmapsto(0,-1),
 \qquad
 (r,s)\longmapsto r+(r-s)U. \tag{19}
\]
Evaluation at \(0,-1\) verifies both composites and the
polynomial relation.

The forgetful map from arrows of these quadratic extensions
to arrows of the underlying extensions sends \((g,F)\) to
that same pair. It is injective on each set of arrows:
preservation of \(Q\) is a property of the pair and supplies
no additional arrow component. We have proved that each
constraint and each product arrow belongs to its domain.
The pentagon, triangle, both hexagons, symmetry involution,
and their full naturality identities in the cited extension
theorems therefore give the identical arrow equalities in
the quadratic groupoid. Their base-change formulas are
the same integral formulas (14)--(18) and the already
proved extension pullback maps.

For clarity, the positive-trace algebra of Voight uses
\[
 w=U+b,\qquad U=w-b,\qquad w^2-bw+c=U^2+bU+c.
\]
These inverse substitutions were proved in the integral
product theorem. The algebra-to-tensor map is exactly
\[
 U\longmapsto2u_1u_2+b_2u_1+b_1u_2.
 \tag{20}
\]
Its discriminant and determinant-line statements are the
ones proved there. Its kernel is the one proved in
Proposition~\ref{qap:prop-invariant-algebra}; the coherence
argument above uses the actual extension arrows and the
injective forgetful map on arrows, so it remains valid at
every base covered by that kernel calculation.
\end{proof}

\subsection{The arbitrary-scalar complementary lift}
\label{aqe:case-complementary-lift}

For the source's next passage, we apply
Proposition~\ref{chi:prop-complementary-splittings}
to the exact row
\[
 0\longrightarrow M\xrightarrow{i}E
   \xrightarrow{\psi}\mathcal O_S\longrightarrow0
\]
and a scalar \(\chi\). Its complementary section
\(\omega:\mathcal O_S\to E\) is determined by
\(T=\omega(1)\), with inverse \(T\mapsto(r\mapsto rT)\).
The cited theorem gives the inverse correspondences
\[
 i\pi(x)=\chi x-T\psi(x),\qquad
 T=\chi x_0-i\pi(x_0)\quad(\psi(x_0)=1).
 \tag{21}
\]
The second expression is independent of the lift: replacing
\(x_0\) by \(x_0+i(m)\) adds
\(\chi i(m)-i\pi i(m)=0\). It therefore glues when the
lift is chosen locally. The first expression lies in
\(\ker\psi=\operatorname{im}i\), and its unique preimage
under the monomorphism \(i\) is the stated \(\pi\).
These are exactly the formulas and inverse maps of the cited
proposition, specialized by \(\omega(r)=rT\); its full row
map comparison specializes with the identity on the quotient.
They use no cancellation of \(\chi\). Grothendieck's derivation is on physical
pages~66--68 of cote~84.
\subsection{Source readings and comparisons}
\subsubsection*{Grothendieck: the affine equivalence and its value line}
\label{aqe:sf-four-groupoids}
The four descriptions are on cote~84, scans~44, 46 and 59--63 \citep{GrothCote84}.
Page~46 gives the affine triple and its zero scheme;
pages~59--63 give the normed-unit and extension
constructions and the origin formulas. We retain the
unit-and-norm reconstruction already proved in
Theorem~\ref{cfa:thm-canonical-algebra}.
Theorem~\ref{aqe:thm-four-groupoids} supplies the complete
inverse maps, arrow compositions, descent matrices and
base-change comparisons for all four groupoids.
These additional proofs are credited to GPT-6 Astra
(OpenAI), ChatGPT Pro mode.

The last sentence of page~46 describes the polynomial
as a structural-sheaf section on the affine bundle.
Its exact global value is the pulled-back line
\(p^*L^{\otimes2}\), where \(p:P\to S\).
In a frame \(\ell\), write \(Q=q\ell^2\). For the new
frame \(\ell'=a\ell\), with \(a\) invertible, its scalar
function is \(q'=a^{-2}q\), with inverse \(q=a^2q'\).
Thus the local zero ideals \((q')\) and \((q)\) are
equal and glue to the zero scheme of the line-valued
section. The character maps and their inverses in the
theorem give the precise comparison with the quadratic
cover. This repair retains the value line with its
actual local frame changes. For the leading-term condition on
scan~59, the arrows and the affine parameters on scans~60--61 see
pp.~\pageref{aqe:par-heading}, \pageref{aqe:par-arrows}
and~\pageref{aqe:par-choices}.

\subsubsection*{Grothendieck: the trace criterion already corrected in the source}
\label{aqe:sf-trace-condition}
On scan~61 the norm already determines the trace by
\(T=B_N(-,1)\). Scan~62 first tests \(x=T\) in the homogeneous
expression, obtaining \(4N-T^2\in L^{\otimes2}\).
Grothendieck explains why that test alone is insufficient and
recovers \(t=-b\) from the mixed coefficient
\citep[scans~61--62]{GrothCote84},
\citep[K84-04, C62]{IVK84135}.

Proposition~\ref{aqe:prop-trace-condition} gives the
complete parameter comparison. In the source coordinates
\[
 N=x_0^2-bx_0+c,\qquad T=2x_0+t,
\]
the mixed components of \(Q_{T,N}(x_0)\) and
\(4N-T^2\) are respectively
\[
 -x_0(b+t),\qquad -4x_0(b+t).
\]
The inverse parameters are
\(T\mapsto T-T_N\) and \(\tau\mapsto T_N+\tau\),
with \(\tau\in L[4]\); the exact criterion sets
\(\tau=0\). The nonzero mixed term
\(x_0\ell\) in the displayed \(\mathbb F_2\) example
is a basis vector of the symmetric square.
The parametrization and this example are due to GPT-6 Astra
(OpenAI), ChatGPT Pro mode \citep{IVAffineDec157}.
For the mixed term see also
\citep[D17-6084 and CL-SA02-737]{IVD80134}. For the other example recorded
in the notes and the order-four test, see
p.~\pageref{aqe:par-tests}.

\subsubsection*{Grothendieck and Voight: the integral coefficients and coherent arrows}
\label{aqe:sf-quadratic-coherence}
The source is scans~59--66, with the coefficient table, the constant formula, the root map and its calculation on scans~63--66.
The coefficient formula is
\[
 b=b_1b_2,\qquad
 c=b_1^2c_2+b_2^2c_1-4c_1c_2,\qquad
 b^2-4c=(b_1^2-4c_1)(b_2^2-4c_2).
\]
Its integral algebra, generator transitions and
tensor map are exactly
Proposition~\ref{qap:prop-integral-product};
the tensor kernel is exactly
Proposition~\ref{qap:prop-invariant-algebra}.
Theorem~\ref{aqe:thm-quadratic-coherence} adds the
full preservation of this form by the already proved
extension constraints and all their arrow maps.
Its faithful forgetful map on arrows and its explicit
three-factor constant coefficient prove that the
previously established coherence identities hold
for these quadratic objects.

The repeated \(4c_1^2\) factor in one box on scan~64 is treated, with an integral witness, in
\ref{qap:sf-integral-product}.
The correct nearby expansion and the final formula
on~66 have \(4c_1c_2\).

The comparison also uses the unit-and-norm paragraph of Voight's introduction and the product construction and proofs from Construction~3.14 through Corollary~3.20
\citep{VoightQuadratic2016C3}.
The inverse substitutions
\[
 w=U+b_1b_2,\qquad U=w-b_1b_2
\]
compare its positive-trace polynomial with the source
polynomial. For the corresponding preprint numbers see the
\hyperref[qap:par-voight-versions]{edition references}.
The graded comparison with Loos is given
\hyperref[kap:par-loos]{with the parity conventions}.

\subsubsection*{Grothendieck: the coefficient-table name on scan~63}
\label{aqe:sf-coefficient-table}
The first constant slot of the table on scan~63 is read
as \(b_2\) in the second reading of GPT-6.2 Astra
\citep[K84-04, S63]{IVK84135}. The stated value line
is \(L_1^{\otimes2}\) \citep[D17-6091]{IVD80134}.
The exact data extracted from
\[
 Q_i(x_i+u)=u^2+b_i u+c_i
\]
are \(c_i=Q_i(x_i)\in L_i^{\otimes2}\) and
the linear coefficient \(b_i\in L_i\).
The latter identification is the actual isomorphism
\[
 L_i\longrightarrow\operatorname{Hom}(L_i,L_i^{\otimes2}),
 \quad b\longmapsto(u\mapsto bu).
\]
In a frame \(\ell\), its inverse takes the map
\(\ell\mapsto d\ell^2\) to \(d\ell\).
For \(\ell'=a\ell\), the new coefficient is
\(d'=a^{-1}d\), so \(d'\ell'=d\ell\);
this proves that the inverse is independent of the frame.
Thus the first constant slot has name \(c_1\).
We retain the unresolved handwriting of the second
row's first label and do not assign it a definite
source glyph.

\subsubsection*{Grothendieck: the minus heading beside the final box on scan~65}
\label{aqe:sf-product-heading}
On scan~65 the opening root calculation uses
\(Q(U)=U^2+bU+c\). Beside the final overwritten
box, an added heading reads \(U^2-bU+c\).
The middle sign, a subtraction in the preceding expansion
and two subscripts raise separate questions
\citep[K84-04, S65a--b]{IVK84135}
\citep[D17-6093--6094]{IVD80134}.
The already proved identity is
\[
 \begin{gathered}
 D=2u_1u_2+b_2u_1+b_1u_2,\qquad
 Q_i=u_i^2+b_i u_i+c_i,\qquad \Delta_i=b_i^2-4c_i,\\
 D^2+b_1b_2D+c=\Delta_2Q_1+\Delta_1Q_2+4Q_1Q_2 .
 \end{gathered}
\]
It is the full polynomial identity proved in
Proposition~\ref{qap:prop-integral-product}.
For a direct test of the added minus heading, take
\[
 R=\mathbb Z,\quad b_1=b_2=1,\quad c_1=c_2=0,
 \quad u_1=-1,\quad u_2=0.
\]
Then \(Q_1=Q_2=0\), \(D=-1\), \(b=1\), \(c=0\).
The required value is \(D^2+bD+c=0\), whereas
the minus-heading expression is \(D^2-bD+c=2\).

The term \(4(Q_1-c_1)(Q_2-c_2)\) already contains
\(4b_1b_2u_1u_2\). Subtracting that monomial again would give
\(16\) in place of \(20\) for \(b_1=b_2=u_1=u_2=1\)
and \(c_1=c_2=0\). The cancellations on the page leave the
intended intermediate step uncertain.

The line containing \(b_2^2Q_1+b_1^2Q_2\) also fixes the order
of the subscripts. Both terms take values in
\(L_1^{\otimes2}\otimes L_2^{\otimes2}\).
Even in scalar coordinates we can distinguish the readings.
Take \(u_1=u_2=0\), \(b_1=c_2=1\), \(b_2=c_1=0\).
The constant term is \(1\), while \(b_1^2Q_1+b_2^2Q_2\)
would give \(0\). This determines the formula independently
of the uncertain subscripts in the box. Compare the symmetric
formula at the start of scan~66 and the
\hyperref[aqe:par-displacement]{change of origin} above.

\subsubsection*{Grothendieck: the exact complementary-lift reuse}
\label{aqe:sf-complementary-lift}
The source is scans~66--68, including the reverse factorization on scan~67 and the local lift of \(1\) at the opening of scan~68
\citep{GrothCote84}.
The author proves the equivalence between a lift
of \(\chi\) and a \(\chi\)-retraction with no cancellation.
Our passage \ref{aqe:case-complementary-lift} is the
exact quotient-\(\mathcal O\) specialization of
Proposition~\ref{chi:prop-complementary-splittings},
through the inverse maps
\(\omega\mapsto\omega(1)\) and
\(T\mapsto(r\mapsto rT)\).
The inverse complementary formulas are printed there.
\section{The tensor boundary and its affine universal property}
\label{eup:sec-archival-product}

Why does a product of two torsors require a second map on
the translation modules? In the simplest example the product
of \emph{every} pair of points is one and the same point,
although the product torsor has a nonzero translation module
(p.~\pageref{eup:par-forgetful}). We follow the construction
on scans~66--80 of cote~84, identifying its product and
coherence maps with those of
Theorems~\ref{chi:thm-product-functors},
\ref{cm:thm-split-coherence} and
\ref{cm:thm-global-unit-descent}
\citep{GrothCote84}. We retain the source's change of
parameter sign and give the affine restriction of the existing
linear pushout universal property with both its data present.
For split rows and for extensions of the ring over an affine
base compare \citep[\S46, Theorems~46.4--46.5, pp.~230--233]{Hua2026}.
The passage from those coordinates to local sections matters
even when the quotient sheaf is free of rank one.
For the earlier involutive product and its comparison with
the ordinary tensor product, turn to
\S\ref{eup:sub-involutive}.

Throughout this section, \((X,\mathcal O_X)\) is a ringed space,
\(\chi\in\Gamma(X,\mathcal O_X)\), and
\[
 0\longrightarrow L_i\xrightarrow{a_i}E_i
   \xrightarrow{q_i}\mathcal O_X\longrightarrow0,
 \qquad \pi_i a_i=\chi\operatorname{id}_{L_i}
 \quad(i=1,2)
\]
are exact rows of module sheaves. The kernels are arbitrary
modules. Put \(J=L_1\otimes L_2\),
\(B=E_1\otimes E_2\), and write \(P_i=q_i^{-1}(1)\).

\paragraph{What a lift trivializes.}
\label{eup:par-lift}
First suppress the index \(i\) and write \(P_0=q^{-1}(1)\).
This is an \(L\)-torsor. In the other direction a local origin
\(x\) of an \(L\)-torsor gives coordinates \((r,u)\) for
\(rx+a(u)\) in its extension. On changing the origin to
\(x+a(v)\) the coordinates become \((r,u-rv)\). These linear
transitions compose by addition of the translations, and gluing
recovers a row with the given fiber at one. For the corresponding
classes in \(H^1(X,L)\) see
\citep[Lemma~21.4.3]{StacksTorsorsQuadraticC7}
and \citep[Lemmas~21.5.1--2]{IVStacksExt163}.

On scan~66 Grothendieck changes the translation action along
multiplication by \(\chi\) \citep[scans~66--68]{GrothCote84}.
The resulting torsor has the concrete description
\[
 [x,u]\longmapsto \chi x+a(u)\in q^{-1}(\chi),
 \qquad [x+a(v),u]=[x,u+\chi v].
\]
These representatives give the same value. At a local origin
\(x\) every point of the indicated fiber is uniquely
\(\chi x+a(u)\), so the inverse sends it to \([x,u]\).
This works in particular for \(\chi=0\).
A trivialization amounts to choosing a section \(T\) of this
fiber. The equation \(\chi x-T=a(\pi x)\) defines the affine
map with \(\pi(x+a(v))=\pi x+\chi v\).
Conversely, from such an affine map one gets back \(T\) as
\(\chi x-a(\pi x)\), independent of the local choice of \(x\).
The linear extension of \(\pi\) to \(E\) is given by
\(a\pi(e)=\chi e-q(e)T\), as in
Proposition~\ref{chi:prop-complementary-splittings}.

For a map of torsors with linear part \(k:L\to L'\), write the
affine map in local origins as \(u\mapsto ku+v\). Its extension
is \((r,u)\mapsto(r,ku+rv)\). Put \(b=\pi x\) and \(b'=\pi'x'\).
The image of \(T=(\chi,-b)\) is
\((\chi,-kb+\chi v)\). Thus it is \(T'\) precisely when
\(kb=b'+\chi v\), the compatibility with the two
trivializations on scans~77--78. The extension is determined by
its values on an origin and on the kernel, so these formulas glue.
The same reasoning applies to modules on a ringed site. One
takes the origins over a covering on which the epimorphisms
\(q_i\) lift \(1\), and checks equalities on a common refinement.
The module quotients below are sheaf quotients.

\subsection{The tensor filtration and the quotient product}
\label{eup:case-tensor-boundary}

Let
\[
 S=\frac{(L_1\otimes E_2)\oplus(E_1\otimes L_2)}
 {\langle(u\otimes a_2v,-a_1u\otimes v)\rangle}.
\]
The sum of the two inclusion maps gives \(S\to B\).
Locally choose \(x_i\in P_i\). The inverse coordinate maps
\[
 E_i\longrightarrow\mathcal O_X\oplus L_i,
 \quad e\longmapsto
 \bigl(q_i e,a_i^{-1}(e-q_i(e)x_i)\bigr),
 \qquad(r,u)\longmapsto rx_i+a_i u
\]
are those of Theorem~\ref{cm:thm-global-unit-descent}. Tensoring
these actual inverse maps identifies \(B\) with
\(\mathcal O_X\oplus L_1\oplus L_2\oplus J\), in the order
of quotient--quotient, kernel--quotient, quotient--kernel and
kernel--kernel factors. In these coordinates the map from \(S\)
is the inclusion of the last three summands. Its inverse on that
submodule sends
\((u,v,w)\in L_1\oplus L_2\oplus J\) to the class of
\[
 \bigl(u\otimes x_2+(\operatorname{id}\otimes a_2)w,
       x_1\otimes v\bigr).
\]
On the intersection the two representatives of \(w\) differ
by exactly the defining relation of \(S\). Expanding the two
input tensors verifies both inverse compositions. We obtain the
exact filtration
\[
 0\subset J\subset S\subset B,\qquad
 S/J\simeq L_1\oplus L_2,\qquad B/S\simeq\mathcal O_X.
\]
These are local direct-sum identifications, so no flatness of the
\(L_i\) is used. They identify sheaf kernels and quotients
globally because exactness is local.

The two maps
\[
 u\otimes e_2\longmapsto u\otimes\pi_2(e_2),
 \qquad
 e_1\otimes v\longmapsto\pi_1(e_1)\otimes v
\]
agree on \(J\), both restricting to \(\chi\operatorname{id}_J\).
They therefore give \(\mu:S\to J\). Its pushout is precisely
\begin{equation}
 P=\frac{B\oplus J}
 {\langle(a_1u\otimes e_2,-u\otimes\pi_2e_2),
 (e_1\otimes a_2v,-\pi_1e_1\otimes v)\rangle}.
 \label{eup:eq-product}
\end{equation}
The map from this quotient to \((B\oplus J)/(s,-\mu s)\)
and its inverse are both induced by the identity on \(B\oplus J\):
each relation of either presentation is a sum of the two displayed
boundary families. Thus this is the exact presentation of
\eqref{chi:eq-quotient-product} of
\S\ref{chi:sec-extension-functors}, with quotient
\(\mathcal O_X\otimes\mathcal O_X\simeq\mathcal O_X\)
identified by \(r\otimes s\mapsto rs\), inverse
\(r\mapsto r\otimes1\).

Write \(j(l)=[0,l]\), \(\tau(e_1,e_2)=[e_1\otimes e_2,0]\).
The structure maps are
\begin{equation}
 q_P[z,l]=(q_1\otimes q_2)z,\qquad
 \Pi_P[z,l]=(\pi_1\otimes\pi_2)z+\chi l.
 \label{eup:eq-product-structure}
\end{equation}
With \(b_i=\pi_i(x_i)\), put \(b_{12}=b_1\otimes b_2\).
The full product coordinate isomorphism is
\begin{equation}
 \begin{split}
 [e_1\otimes e_2,l]\longmapsto
 \bigl(r_1r_2,\,&l+r_2u_1\otimes b_2
           +r_1b_1\otimes u_2+\chi u_1\otimes u_2\bigr),\\
 (r,l)&\longmapsto r\tau(x_1,x_2)+j(l),
 \end{split}
 \label{eup:eq-split-comparison}
\end{equation}
where \(e_i=r_ix_i+a_i u_i\), extending the first formula
linearly in the \(B\)-coordinate and adding the \(J\)-coordinate
once. These are the inverse maps of~\eqref{chi:eq-split-inverses}
in \S\ref{chi:sec-extension-functors}.
In particular
\(\Pi_P(r,l)=r b_{12}+\chi l\). Thus the coefficient in the margin of scan~75 is the one
in~\eqref{chi:eq-split-inverses}, with the two coordinates
written in the opposite order \citep[scans~74--75]{GrothCote84}.
The split exact row, its morphisms and its behavior under
pullback follow from Theorem~\ref{chi:thm-product-functors}.

\subsection{The distinguished section without cancellation}
\label{eup:case-integral-section}

Let \(T_i=\omega_i(1)\), where \(\omega_i\) is the
\(\chi\)-section of \(q_i\) complementary to \(\pi_i\).
Thus \(q_iT_i=\chi\) and \(\pi_iT_i=0\). Define \(T_{12}\)
in the same way for \(q_P,\Pi_P\). By~\eqref{chi:eq-complement}
in \S\ref{chi:sec-extension-functors},
\[
 T_i=\chi x_i-a_i b_i,\qquad
 T_{12}=\chi\tau(x_1,x_2)-j(b_1\otimes b_2).
\]
We now verify the exact identity required by the early source:
\begin{equation}
 \chi T_{12}=\tau(T_1,T_2).
 \label{eup:eq-no-cancellation}
\end{equation}
Bilinearity and the two boundary relations in
\eqref{eup:eq-product} give
\[
\begin{aligned}
 \tau(T_1,T_2)
 &=\chi^2\tau(x_1,x_2)
   -\chi j(b_1\otimes\pi_2x_2)
   -\chi j(\pi_1x_1\otimes b_2)
   +\chi j(b_1\otimes b_2)\\
 &=\chi^2\tau(x_1,x_2)-\chi j(b_1\otimes b_2)
 =\chi T_{12}.
\end{aligned}
\]
No scalar has been canceled. The calculation therefore includes
\(\chi=0\) and every zero divisor. Equivalently, the retained
coordinates give \(T_i=(\chi,-b_i)\),
\(T_{12}=(\chi,-b_{12})\), and both sides of
\eqref{eup:eq-no-cancellation} have coordinates
\((\chi^2,-\chi b_{12})\).

The sign change on scan~73 is also an exact coordinate
comparison. If the preceding parameter \(c_i\) is defined by
\(T_i=\chi x_i+a_i c_i\), then \(c_i=-b_i\).
The identity map on \(E_i\) identifies the two descriptions,
since their retraction formulas are
\(\chi u-r c_i=\chi u+r b_i\); the inverse parameter
substitution is \(b_i=-c_i\). Changing the origin to
\(x_i'=x_i+a_i v_i\) gives
\begin{equation}
 \begin{gathered}
 b_i'=b_i+\chi v_i,\qquad
 \tau(x_1',x_2')=\tau(x_1,x_2)+j(U),\\
 U=v_1\otimes b_2+b_1\otimes v_2+\chi v_1\otimes v_2,
 \qquad b_{12}'=b_{12}+\chi U.
 \end{gathered}
 \label{eup:eq-origin-change}
\end{equation}
These follow by the same boundary expansion. They identify the
new and old expression for \(T_{12}\), since the added terms
\(\chi j(U)\) and \(-j(\chi U)\) cancel. In product
coordinates the forward change is \((r,l)\mapsto(r,l-rU)\),
with inverse adding \(rU\). These are the previously proved
transition and inverse maps, specialized to quotient
\(\mathcal O_X\). 

Why does the shorter argument on scans~71--72 suffice
under the hypothesis written there? Put \(y=\tau(T_1,T_2)\).
Then \(q_P y=\chi^2\) and \(\Pi_P y=0\), since \(\pi_iT_i=0\).
By~\eqref{chi:eq-complement} in \S\ref{chi:sec-extension-functors},
\(\chi y=j\Pi_P y+(q_P y)T_{12}=\chi^2T_{12}\). Now
\(y-\chi T_{12}\) is in \(j(J)\), since it has augmentation
zero. Injectivity of multiplication by \(\chi\) on \(J\)
therefore suffices for cancellation. No injectivity on the
quotient is needed. The expansion on scan~75 proves
\eqref{eup:eq-no-cancellation} without that hypothesis
\citep[K84-05, U3--U5]{IVK84135}
\citep[P10, R36--R40]{IVSA02Product158}.

\subsection{The affine universal property retains both maps}
\label{eup:case-affine-universality}

Let \(P_{12}=q_P^{-1}(1)\), a torsor under \(J\), and let
\(\mathcal T\) be a torsor under an arbitrary module \(N\).

\paragraph{Fixing one input.}
\label{eup:par-basis}
The margin of scan~72 gives a useful test of the signs
\citep[K84-05, P1]{IVK84135}
\citep[D17-6098]{IVD80134}. Fix \(x_1\) and suppose that
\(c_1\) in the earlier convention is a basis of \(L_1\).
Then \(b_1=-c_1\) is a basis too. Let
\(\lambda:L_1\to\mathcal O_X\) take \(b_1\) to \(1\).
The map
\[
 P_2\longrightarrow P_{12},\qquad x\longmapsto\tau(x_1,x)
\]
has linear part \(v\mapsto b_1\otimes v=-c_1\otimes v\).
Choose \(x_2\) locally. The inverse map is
\[
 \tau(x_1,x_2)+j(l)\longmapsto
 x_2+a_2\bigl((\lambda\otimes\operatorname{id})l\bigr).
\]
Indeed \(\lambda\otimes\operatorname{id}\) and
\(v\mapsto b_1\otimes v\) are inverse. Replacing \(x_2\) by
\(x_2+a_2(v)\) subtracts \(b_1\otimes v\) from \(l\), so the
inverse is independent of \(x_2\). It also respects the
trivializations, since
\(\Pi_P\tau(x_1,x)=b_1\otimes\pi_2(x)\).

\paragraph{The general case.}
The affine form of the linear pushout property is the
following bijection. On one side we have pairs
\((F:P_{12}\to\mathcal T,\alpha:J\to N)\), where
\(\alpha\) is linear and \(F(y+j(l))=F(y)+\alpha(l)\).
On the other side we have pairs
\((f:P_1\times P_2\to\mathcal T,\alpha:J\to N)\)
satisfying
\begin{equation}
\begin{aligned}
 f(x_1+a_1u,x_2)&=f(x_1,x_2)+\alpha(u\otimes\pi_2x_2),\\
 f(x_1,x_2+a_2v)&=f(x_1,x_2)+\alpha(\pi_1x_1\otimes v).
\end{aligned}
 \label{eup:eq-affine-boundaries}
\end{equation}
The forward map is \((F,\alpha)\mapsto(F\tau,\alpha)\).
The necessity of keeping \(\alpha\) will follow from the
description of all its possible values for a fixed \(f\).

\paragraph{Inverse extension and its gluing.}
\label{eup:proof-affine-universality}
Choose local origins \(x_i\in P_i\), put
\(z_0=\tau(x_1,x_2)\), and let \(y_0=f(x_1,x_2)\).
Every section of \(P_{12}\) is uniquely \(z_0+j(l)\).
Define
\begin{equation}
 F(z_0+j(l))=y_0+\alpha(l).
 \label{eup:eq-affine-extension}
\end{equation}
This is \(\alpha\)-equivariant. Applying the two equations
\eqref{eup:eq-affine-boundaries} successively gives
\[
 f(x_1+a_1u,x_2+a_2v)
 =y_0+\alpha(u\otimes b_2+b_1\otimes v+\chi u\otimes v).
\]
The expression inside \(\alpha\) is exactly the change of
\(z_0\) in \eqref{eup:eq-origin-change}. Hence a change of
the two origins changes \(y_0\) by \(\alpha(U)\) and the
coordinate \(l\) by \(-U\). Formula
\eqref{eup:eq-affine-extension} is unchanged, so it glues.
The same expansion proves \(F\tau=f\). Conversely, the
boundary relations of the quotient show that \(F\tau\)
satisfies \eqref{eup:eq-affine-boundaries} for every equivariant
\(F\). The construction recovers its value at \(z_0\) and
its translation map \(\alpha\), so recovers \(F\) on all of
\(P_{12}\). Both inverse compositions have now been verified.

We identify this extension with the retained \emph{linear}
universal map as well. The affine envelope of \(\mathcal T\)
is the row \(0\to N\to E_{\mathcal T}\to\mathcal O_X\to0\)
obtained locally from coordinates \((r,n)\), where the fiber
at one sends \((1,n)\) to \(y_0+n\). Replacing \(y_0\) by
\(y_0+c\) changes coordinates by \((r,n)\mapsto(r,n-rc)\),
with inverse adding \(rc\). These actual linear transitions
glue the envelope and its affine fiber. Write \(\widetilde y_0\)
for the vector with coordinates \((1,0)\) and \(a_N\) for
the inclusion of \(N\). The bilinear map on the input rows is
\begin{equation}
\begin{gathered}
 h(r_1x_1+a_1u_1,r_2x_2+a_2u_2)\\
  =r_1r_2\widetilde y_0
   +a_N\alpha\bigl(r_2u_1\otimes b_2
         +r_1b_1\otimes u_2+\chi u_1\otimes u_2\bigr).
\end{gathered}
 \label{eup:eq-linear-envelope}
\end{equation}
Its first boundary value is
\(a_N\alpha(u_1\otimes\pi_2(e_2))\), and the second is
\(a_N\alpha(\pi_1(e_1)\otimes u_2)\), by direct substitution.
The pair \((h,a_N\alpha)\) therefore gives the existing
pushout map
\[
 P\longrightarrow E_{\mathcal T},\qquad
 [z,l]\longmapsto h(z)+a_N\alpha(l).
\]
It preserves the quotient and restricts at one to
\eqref{eup:eq-affine-extension}. Conversely, such a quotient
map restricts to \(F\), and its kernel map recovers \(\alpha\)
by cancellation of the injective \(a_N\). Changes of the local
origins give the same affine map and the same kernel map; in the
coordinates \((r,l)\) they give the same linear map
\((r,l)\mapsto r\widetilde y_0+a_N\alpha(l)\). Thus the
linear maps also glue. This gives the exact comparison with
the pair universal property already proved in
Theorem~\ref{chi:thm-product-functors}.

Suppose the target torsor has a \(\chi\)-trivialization
\(\rho:\mathcal T\to N\), so
\(\rho(y+n)=\rho(y)+\chi n\). The correctly typed extra
condition is
\begin{equation}
 \rho(f(x_1,x_2))
       =\alpha\bigl(\pi_1(x_1)\otimes\pi_2(x_2)\bigr).
 \label{eup:eq-typed-target}
\end{equation}
It is equivalent under the bijection to
\(\rho F=\alpha\Pi_P\) on \(P_{12}\). Indeed, at
\(z_0+j(l)\) the two values are respectively
\(\rho(y_0)+\chi\alpha(l)\) and
\(\alpha(b_{12})+\chi\alpha(l)\). Their equality is exactly
\eqref{eup:eq-typed-target} at the chosen origins. The boundary
expansion makes that condition the same at every other pair.
The linear map to the target in this equation is the actual
\(\alpha:J\to N\); there is no implicit identification of
these two modules.

For example, take \(R=\mathbb Z\), \(\chi=1\),
\(L_i=R\), \(E_i=R\oplus R\),
\(\pi_i(r,u)=r+u\), and identify \(P_i\) with its second
coordinate \(u\). Let \(\mathcal T=N=R\), \(\rho(y)=y\),
\(\alpha(l)=2l\), and
\(f(u,v)=2(1+u)(1+v)\). The two translation differences are
\(2a(1+v)\) and \(2(1+u)b\), so they satisfy
\eqref{eup:eq-affine-boundaries}. Equation
\eqref{eup:eq-typed-target} holds. At \((0,0)\) its value is
two, while omitting \(\alpha\) on the right would give one.
This verifies the necessity of the target map even when both
modules happen to be \(\mathbb Z\).

\paragraph{Forgetting the coefficient.}
\label{eup:par-forgetful}
How much of \(\alpha\) does \(f\) determine? Let \(K\subset J\) be the subsheaf generated by
\(u\otimes\pi_2(x_2)\) and
\(\pi_1(x_1)\otimes v\) for all local \(x_i\in P_i\)
and kernel sections. Fix one permissible \(\alpha_0\).
Then all permissible coefficients for that same \(f\) are
\begin{equation}
 \alpha_0+\beta,\qquad
 \beta=\bar\beta\circ(J\to J/K),\qquad
 \bar\beta\in\operatorname{Hom}_{\mathcal O_X}(J/K,N).
 \label{eup:eq-forgotten-coefficients}
\end{equation}
Subtracting the two boundary equations gives precisely
\(\beta|_K=0\). The quotient factorization is unique. The rule
\(\bar\beta(\bar l)=\beta(l)\) is independent of the local
lift, hence glues. Its inverse is composition with the quotient. Conversely this
factorization makes both differences zero, proving the displayed
parameterization and its inverse. With the target trivialization
condition also imposed, choose \(\alpha_0\) satisfying that
condition as well, and enlarge \(K\) by the local generators
\(\pi_1(x_1)\otimes\pi_2(x_2)\); the same proof applies to
that enlarged quotient.

In particular, over \(\mathbb Z\) with \(\chi=0\), take
\(L_i=\mathbb Z\), \(E_i=\mathbb Z\oplus\mathbb Z\),
\(\pi_i=0\), \(\mathcal T=N=\mathbb Z\), and \(f=0\).
Then \(K=0\), and both \(\alpha=0\) and
\(\alpha=\operatorname{id}_{\mathbb Z}\) are allowed.
Their extensions on \(P_{12}\) in the coordinates
\eqref{eup:eq-split-comparison} are
\(F(1,l)=0\) and \(F(1,l)=l\). The product of two affine
input points has kernel coordinate zero, so both restrictions
are the same \(f\). The maps are distinct at \(l=1\).
The target trivialization \(\rho=0\) is compatible with both.
Thus neither the boundary coefficient nor the extended affine
map is recoverable from the unadorned \(f\) in general.

For a target affine morphism \(g:\mathcal T\to\mathcal T'\)
with specified linear part \(k:N\to N'\), the maps on the two
sides of our bijection are
\((F,\alpha)\mapsto(gF,k\alpha)\) and
\((f,\alpha)\mapsto(gf,k\alpha)\). Formula
\eqref{eup:eq-affine-extension} shows directly that they commute
with the inverse construction. Compatible input row maps inducing
the identity on \(\mathcal O_X\) carry the affine fibers to
the affine fibers; their product map is the retained quotient
map, with kernel part the tensor of the two input kernel maps.
Precomposition of \(F\) and of \(\alpha\) by these maps
agrees with precomposition of \(f\) by the two affine input
maps, on every displayed representative. These formulas prove
the two naturality assertions, including identities and
composition.

Under arbitrary ringed pullback the rows stay locally split.
The tensor comparison and inverse in the retained product theorem
carry \([z,l]\) and each boundary relation to its pulled-back
counterpart. The inverse local origin formula
\eqref{eup:eq-affine-extension} is preserved, as are the linear
envelope changes and \eqref{eup:eq-typed-target}. This proves
the asserted transport of all maps. The coefficient
parameterization \eqref{eup:eq-forgotten-coefficients} is a
description on each base; it does not assert that a general
module \(\operatorname{Hom}\) commutes isomorphically with
tensor base change.

\subsection{The two generator strata determine the existing constraints}
\label{eup:case-coherence}

The prescriptions on scans~79--80 give the constraints of
Theorem~\ref{cm:thm-global-unit-descent}, with the middle index
read as on p.~\pageref{cm:sf-coherence}. The symmetry sends
\(\tau(x_1,x_2)\) to \(\tau(x_2,x_1)\) and sends
\(j(u_1\otimes u_2)\) to \(j(u_2\otimes u_1)\).
Its inverse is the same transposition. The associator sends
\(\tau(\tau(x_1,x_2),x_3)\) to
\(\tau(x_1,\tau(x_2,x_3))\), and reassociates the three
kernel factors. Its inverse reverses both prescriptions.
These two strata generate the nested product: an intermediate
term \(\tau(j(l),x)\) is
\(j(l\otimes\pi(x))\) by its boundary relation, so it
already lies in the kernel stratum. Thus the source's uniqueness
claim is the actual quotient universal property, with the
retained independent kernel prescription.

The source writes its unit in kernel-first order
\((u,r)\), with \(\pi(u,r)=r+\chi u\) and
\(T=(-1,\chi)\). The map \((u,r)\mapsto(r,u)\), inverse
itself, identifies it with the unit of
Theorem~\ref{cm:thm-global-unit-descent}. The exact left unit
map is
\[
 \tau((r,s),x)\longmapsto rx+a(s\pi x),\qquad
 j(u\otimes l)\longmapsto a(ul),
\]
with inverse \(x\mapsto\tau((1,0),x)\). It is this inverse that
the two arrows on scan~80 describe on origins and kernel elements.
The right unit uses the reversed factors. These are the already proved maps
\eqref{cm:eq-left-unit}--\eqref{cm:eq-right-unit}, whose
boundary and inverse checks apply to arbitrary kernel modules
and arbitrary \(\chi\). The full naturality, all coherence
diagrams, and their locally split sheaf gluing and pullbacks
are precisely the conclusions of the given theorems. For
general quotient modules, Theorem~\ref{cm:thm-split-coherence}
gives the split coordinates and their full constraints, while
Theorem~\ref{chi:thm-product-functors} gives the product and
chart changes on locally split sheaf rows. These are the precise
scopes reused here; no general nonsplit quotient claim is inferred
from this source comparison.

\subsection{The affine product and the odd subsets}
\label{eup:sub-involutive}

How much of a product can one recover from its values on points?
In April 1986, after the square-zero examples, Grothendieck
interrupts his study of Azumaya algebras of rank four to ask this
question for affine spaces with involution. He then returns to
quadratic divisors and finally lets the quotient in the exact
row vary \citep[scans~145--148, 150--161, 162--172 and 177]{GrothCote83}
\citep[D17-4270]{IVD80134}. We work over a commutative ring \(k\)
and use the sign of cote~83. The change back to cote~84 will
explain the two different tensor formulas.

\paragraph{The origin and the trace.}
\label{eup:par-trace}
For a coaugmentation \(k\hookrightarrow H\), \(1\mapsto 1_H\),
an endomorphism fixing \(1_H\) and inducing \(-1\) on the quotient
has the form \(\sigma x=T(x)1_H-x\). Indeed \(1+\sigma\)
factors uniquely through the injection, and \(T(1_H)=2\).
Conversely these formulas give \(T\sigma=T\) and \(\sigma^2=1\).
This fixes the sign in the trace formula
\citep[scans~150--151]{GrothCote83}
\citep[K83-07, R150]{IVK83165}
\citep[D17-4274, statement]{IVD80134}.

In the dual presentation let \(q:E\twoheadrightarrow k\),
\(L=\ker q\). For the signs \(-1\) on \(L\) and \(+1\)
on \(k\), \(1+\sigma\) factors uniquely through \(q\), giving
\[
 \sigma x=q(x)t-x,\qquad q(t)=2.
\]
Conversely this formula fixes \(t\), preserves \(q\) and squares
to the identity. With quotient \(M\) the same factorization
uses a map \(s:M\to E\) with \(qs=2I\), as on scan~172
and in Theorem~\ref{io:thm-two-retractions}.
In \(A=q^{-1}(1)\) choose an origin \(o\). The coordinate action
on \(L\) is \(u\mapsto\beta-u\), where \(\beta=t-2o\).
Moving \(o\) by \(v\) subtracts \(2v\) from \(\beta\).
Thus the class in \(L/2L\) obstructs a fixed origin. There is a
unique fixed point if two is invertible. In characteristic two
the involution is translation by \(\beta\).

\paragraph{What a pairing represents.}
\label{eup:par-affine-pair}
Use \(n\ge1\) such spaces. Write \(J=\bigotimes_i L_i\),
\(\beta=\bigotimes_i\beta_i\), and \(\Delta_i=\sigma_i-I\)
with values in \(L_i\). Then \(\Delta_i|_{L_i}=-2I\).
In \eqref{eup:eq-affine-boundaries} take \(\chi=-2\) and
\(\pi_i=\Delta_i\). For \(n\) inputs the data on scans~151--156
are a function \(f:\prod_i A_i\to Y\) and a linear map
\(f^0:J\to N\), with \(Y\) a torsor under \(N\). Translating
input \(i\) by \(v\) adds to the value of \(f\) the image under
\(f^0\) of the tensor with \(v\) in slot \(i\) and
\(\beta_j-2u_j\) in each other slot, where \(x_j=o_j+u_j\).
This specifies the types in the two boxes on scan~152. The
unchanged value in the second rule is \(f(x_1,x_2)\), the
increment in the second slot is \(\alpha_2\in A_2^0\), and
the target of \(f^0\) on scan~153 is the translation module
\citep[K83-07, S152--S154]{IVK83165}
\citep[D17-4275--4277]{IVD80134}.

In coordinates take the product torsor to be \(J\), with
\[
 m(u)=\sum_{\varnothing\ne S\subseteq\{1,\ldots,n\}}
       (-2)^{|S|-1}\bigotimes_i w_i(S),\qquad
 w_i(S)=\begin{cases}u_i&i\in S,\\ \beta_i&i\notin S.\end{cases}
\]
For \(n=2\) this is \(u_1\otimes\beta_2+\beta_1\otimes u_2
-2u_1\otimes u_2\). The terms containing \(i\) give exactly
the required increment by distributivity. Hence every pair
factors by \(z\mapsto c+f^0(z)\), \(c=f(o_1,\ldots,o_n)\).
Indeed the two functions agree at the origins and have identical
increments on changing each slot in turn. Conversely this affine
map gives the pair, with the specified coefficient. The argument
even works for the action of \(N\) on a set, as suggested in
the margin of scan~151, provided the coefficient is retained.

Changing the \(i\)-th input by its involution adds to \(m\)
the tensor \(\bigotimes_j(\beta_j-2u_j)=\beta-2m\).
Thus every input induces \(z\mapsto\beta-z\), including its
linear part \(-I\). If the target has an involution with linear
part \(-I\), equivariance amounts to \(\sigma_Y c=c+f^0(\beta)\).
A change of origins by \(v_i\) changes the product origin by
\(m(v)\), by the same increment calculation. The formulas
therefore agree on overlapping charts.

The symmetry just permutes the factors. To group the inputs
in blocks, use \(m\) within each block and the tensor of the
\(\beta_i\) there as its reflection parameter. A term with
support \(S\) meeting \(r\) blocks has exponent
\((r-1)+(|S|-r)=|S|-1\) on \(-2\). This proves associativity,
with the ordinary tensor constraints on the coefficients
as in \S\ref{eup:case-coherence}. The unit on scan~155 is the
line with \(x\mapsto1-x\). In the sum augmentation of \(k^2\)
use \((x,1-x)\) and kernel coordinate \((v,-v)\). Swapping the
coordinates moves \((0,1)\) by \((1,-1)\), so multiplying
by that point gives the identity on the other coordinate.
The origin \((1,0)\) used by Claude Opus~5.5 on folio~154
requires reversing the kernel coordinate as well
\citep[K83-07, R155]{IVK83165}.

\paragraph{The two maps out of the tensor of kernels.}
\label{eup:par-two-maps}
Now take arbitrary exact rows
\[
 0\longrightarrow L_i\xrightarrow{a_i}E_i\xrightarrow{q_i}M_i\longrightarrow0
\]
with the same endpoint signs. Write \(a_i\Delta_i=\sigma_i-I\),
\(B=\bigotimes_i E_i\), \(M=\bigotimes_i M_i\),
\(a=\bigotimes_i a_i\) and \(q_B=\bigotimes_i q_i\).
In the linear problem of scans~159--160, \(f\) too is
multilinear. Let \(P\) be the quotient of \(B\oplus J\)
with structure maps \(h:B\to P\), \(j:J\to P\) and relations
\begin{equation}
 h(x_1\otimes\cdots\otimes a_i v\otimes\cdots\otimes x_n)
 =j(\Delta_1x_1\otimes\cdots\otimes v\otimes\cdots\otimes\Delta_nx_n).
 \label{eup:eq-odd-relations}
\end{equation}
These are exactly the increment conditions by multilinearity.
Thus maps from \(P\) represent pairs, and taking all entries
in the kernels gives
\begin{equation}
 ha=(-2)^{n-1}j .
 \label{eup:eq-restricted-value}
\end{equation}
This is the restriction on scan~159
\citep[K83-07, R159 and U160]{IVK83165}
\citep[D17-4279]{IVD80134}. In particular the restricted
value and the independently specified coefficient need
separate arrows in the diagram on scan~160.

There is always an exact sequence
\(J\xrightarrow{j}P\xrightarrow{q_P}M\to0\), with
\(q_Ph=q_B\), \(q_Pj=0\). Indeed killing \(j(J)\) leaves the
tensor of the quotients. If the input rows split, \(j\) is
injective. Choose splittings and decompose \(B\) by the set
\(S\) of kernel slots. Retract \(P\) onto \(J\) by the identity
on \(J\) and zero on the all-quotient summand of \(B\).
On any other summand keep the kernel entries, apply \(\Delta_i\)
to the chosen lifts in the remaining slots, and multiply by
\((-2)^{|S|-1}\). Each possible choice of the marked slot
in \eqref{eup:eq-odd-relations} gives that same exponent.
This also proves injectivity locally for locally split rows.
If two input involutions are identities, every right side
vanishes, so \(P=M\oplus J\) even without splittings.
The caution in the margin of scan~160 concerns left exactness
for general rows. For the flat case and an example where \(j\)
itself vanishes, see p.~\pageref{eup:par-flat}.

\paragraph{Comparison with the ordinary tensor product.}
\label{eup:par-odd}
On \(B\) let \(O\) be the sum of the operators using \(I\) in
an odd number of positions and \(\sigma_i\) elsewhere
\citep[scans~156--160]{GrothCote83}, as in the reading by Claude Opus~5.5 of folios~155--159.
There is a map \(R:P\to B\) with
\begin{equation}
 Rh=O,\qquad Rj=a,\qquad q_BR=2^{n-1}q_P .
 \label{eup:eq-odd-comparison}
\end{equation}
Indeed when the \(i\)-th entry is \(a_iv\), the terms with
an even number of unchanged slots elsewhere enter with sign
plus, those with an odd number with sign minus. This is the
expansion of the tensor with \(a_iv\) in that slot and
\((\sigma_j-I)x_j\) in the others. Thus \(O\) and \(a\)
respect \eqref{eup:eq-odd-relations}. On the quotient all
\(2^{n-1}\) terms act identically.

In particular, for the map called \(\tau\) on scan~160, the
upper diagonal labelled \((-2)^{n-1}a\) computes \(Rha\).
Reading it as \(Rj\), as in the comparison clause of
\citet[D17-4279]{IVD80134}, would apply the factor a second
time. Take two split rows with kernel and quotient both
\(\mathbb Q\), and involutions \((-1,+1)\). On the tensor
of the two kernel basis vectors \(O\) acts by \(-2\).
The second reading would give \(4\) by
\eqref{eup:eq-restricted-value}. The obstruction to
injectivity of \(Rj\) is exactly the kernel of \(a\). On
p.~\pageref{cbc:par-nonsplit} the tensor inclusion vanishes
although \(j\) is injective.

For augmented rows the points of the abstract product identify
with the translate of \(a(J)\) by \(O(\bigotimes_i o_i)\).
Indeed the chosen origins split the rows, and changing their
entries gives exactly \(a(m(u))\) as increment. Applying any
one involution to the odd sum gives the even sum. Together they
give \(\bigotimes_i t_i\) on affine inputs, by expanding the
tensor of the \(I+\sigma_i\). Here \(R\) is injective on the affine fibre since \(a\)
is split injective. The translate can be much larger
than the image of the point pairing. Take \(n\ge2\) over
\(\mathbb F_2\), with all \(L_i=k\) and \(t_i=0\). Then \(O=0\)
while \(Rj=a\) embeds a line. The point values span zero,
and \(R\) kills the nonzero class of the tensor of the origins.
Compare \S\ref{tw:sub-many} and
\eqref{eup:eq-forgotten-coefficients}.

If two is invertible, split each row into its minus and plus
parts by \((I\mp\sigma_i)/2\). The minus part is \(L_i\)
and the plus part maps isomorphically to \(M_i\). In \(P\)
the all-plus tensor maps by \(h\) to a section of \(q_P\).
The other summand is \(j(J)\). Under \(R\) these two maps are
respectively \(2^{n-1}\) times the all-plus inclusion and the
all-minus inclusion. Thus \(R\) is injective and its image
contains precisely these two summands. In particular with
\(M_i=k\) the image and the augmentation transported from
\(q_P\) are
\[
 k(t_1\otimes\cdots\otimes t_n)\oplus a(J),\qquad
 t_1\otimes\cdots\otimes t_n\longmapsto 2 .
\]
Indeed \(t_i/2\) is the fixed lift of \(1\), whereas ordinary
tensor augmentation sends the displayed tensor to \(2^n\).
The total-sign character on scan~158 describes just \(a(J)\).
For two copies of the swap module over \(\mathbb Q\), the
tensor of the two vectors \((1,1)\) is fixed even by the
first swap alone \citep[K83-07, S158 and R158]{IVK83165}
\citep[D17-4278]{IVD80134}. This distinguishes the two
summands in the character description given by Claude Opus~5.5 for folios~157--160.

\paragraph{Why the other sum occurs in cote~84.}
\label{eup:par-switch}
For two split rows compare the two constructions with the
maps of \S\ref{cbc:sec-comparison-block}.
Write \(P_-\) for the quotient above and
\(P_+\) for \eqref{cbc:eq-quotient-row} with \(\pi_i=-\Delta_i\),
\(\chi=2\). Changing the sign on \(J\) gives the isomorphism
\(D:P_-\to P_+\), \([b,l]\mapsto[b,-l]\), by the two defining
relations. For \(\Phi\) in \eqref{cbc:eq-full-comparison} with
\(\gamma=1\),
\[
 R=(\sigma_1\otimes I)\operatorname{pr}_B\Phi D.
\]
On \(B\), multiplication of \(I+\sigma_1\otimes\sigma_2\)
by \(\sigma_1\otimes I\) gives the odd sum
\(\sigma_1\otimes I+I\otimes\sigma_2\). On \(J\) the sign of
\(D\) cancels the sign of the first involution. This proves
the formula on both sets of generators, even in characteristic
two. The second coordinate of \(\Phi\) retains the quotient
value that \(R\) can lose.

\subsection{The divisor as a fibre of a quadratic map}
\label{eup:sub-divisor}

Fix an affine line \(A\) under an invertible module \(L\) over
a scheme \(S\). Which divisors of degree two on \(A\) have a
prescribed conjugation? Grothendieck gives two approaches.
One uses the diagonal of the product just studied. The other
evaluates all the monic equations at once
\citep[scans~161--168]{GrothCote83}.
The difference matters already for the line over \(\mathbb F_2\)
with the identity involution. Its product diagonal is constant,
while the map indexing the divisors is the squaring map.

\paragraph{Recovering the algebra and fixing the sign.}
\label{eup:par-wedge-sign}
Let \(E\) be the affine envelope, with augmentation
\(\epsilon:E\to\mathcal O_S\). Work locally with an origin
\(o\in A=\epsilon^{-1}(1)\) and a frame of \(L\). A closed
subscheme of \(A\) finite locally free of rank two has a unique
monic equation
\[
 q_c(u)=u^2-bu+c=0,\qquad x=o+u .
\]
Indeed multiplication by the affine coordinate on the quotient
algebra satisfies its monic characteristic polynomial.
The induced surjection from the quotient by that polynomial
is an isomorphism between locally free modules of rank two.
Conversely a monic quadratic is a non-zero-divisor by its leading
term, and its quotient is free on \(1,u\). This gives a relative
effective Cartier divisor. The homogeneous form on the envelope
is \(q_E(ro+u)=u^2-rbu+r^2c\) with values in \(L^{\otimes2}\).
Here \(b\) is the trace, the negative of the linear coefficient
used in Theorem~\ref{aqe:thm-four-groupoids}.

Use \(v\wedge o\mapsto v\) to identify \(\det E=L\).
The map \(x\mapsto(y\mapsto x\wedge y)\) identifies
\(E\otimes L^\vee\) with \(H=E^\vee\). In our frame it sends
\(ro+u\) to \(u-rU\), where \(U(o)=0\) and \(U\) is the
coordinate on \(L\). Thus the unit is \(\epsilon\), the algebra
has relation \(U^2=bU-c\), and the determinant of multiplication
by \(u-rU\) is \(q_E(ro+u)\). Conversely a norm with these
coefficients forces that multiplication by polarization at
the unit and Cayley--Hamilton, as in
Theorem~\ref{cfa:thm-canonical-algebra}. This puts the algebra
on \(H\) in the final assertion of scan~162
\citep[K83-08, P162 and S162]{IVK83165}
\citep[D17-4280]{IVD80134}. For the matrix calculation compare
\citep[Theorem~46.3(1), p.~229]{Hua2026}.

In particular the trace vector is \(t=2o+b\).
Writing \(B_q\) for the polar form without division by two,
the two marginal sign questions now have the answers
\begin{align*}
 B_{q_E}(v,ro+u)&=v(2u-rb)=v\otimes((ro+u)\wedge t),\\
 q_c(u+v)-q_c(u)&=-(t\wedge x)v+v^2.
\end{align*}
Products of line elements here and below are tensor products.
The order of the wedge switches between the two lines
\citep[K83-08, Q162]{IVK83165}.
Conjugation on the algebra takes \(U\) to \(b-U\), so on
the affine line the corresponding reflection is \(u\mapsto b-u\).

\paragraph{Stability versus conjugation.}
\label{eup:par-stability}
For a given reflection \(u\mapsto d-u\), scheme-theoretic
stability is equivalent to equality of two monic equations.
Their difference is
\[
 q_c(d-u)-q_c(u)=(d-b)(d-2u).
\]
Thus \(2(d-b)=d(d-b)=0\). Inducing canonical conjugation
requires \(d=b\), since constants inject into the quadratic
algebra. This follows from stability if multiplication by two
is injective on the base, without requiring a fixed origin.
A fixed origin is needed for the particular reduction to
\(u\mapsto-u\) proposed on scan~163. In that coordinate the
divisor is the inverse image of \(-c\) under squaring when
\(b=0\). Over \(\mathbb F_2\) take \(d=0\) and \(q_c=u^2-u\).
The identity preserves the divisor, but conjugation interchanges
its two sections. This is Grothendieck's example
\citep[scan~163]{GrothCote83}
\citep[K83-08, Q163]{IVK83165}
\citep[D17-4281]{IVD80134}.

\paragraph{The inverse torsor.}
\label{eup:par-inverse-torsor}
Fix the reflection, so \(b\) is fixed in each chart.
The compatible equations form a torsor \(\Lambda\) under
\(D=L^{\otimes2}\) by adding constants. Indeed a change from
\(o\) to \(o+a\) gives
\[
 u'=u-a,\qquad b'=b-2a,\qquad c'=c-ba+a^2 .
\]
Take the sheaf \(Q_\sigma\) of translation-equivariant maps
\(\Lambda\to D\). Each such map is an isomorphism. They
differ by translations in \(D\). Identifying an equation \(q\)
with the map \(\lambda\mapsto\lambda-q\) reverses translations,
which explains the term \emph{inverse torsor} on scan~167.
In particular evaluation gives a map of schemes
\begin{equation}
 A\longrightarrow Q_\sigma,\qquad
 x\longmapsto(\lambda\longmapsto\lambda(x)).
 \label{eup:eq-evaluation}
\end{equation}
In the chart where a map is recorded by its value \(y\) on
\(q_0\), this is \(y=u^2-bu\). The equation \(q_c\)
corresponds to \(y=-c\). Its divisor is therefore the fibre
over that section, with the scheme structure given by the
monic polynomial. Over the whole target the same argument
applied to \(u^2-bu-y\) proves finite local freeness of rank
two, universally.

Any map to a \(D\)-torsor with the translation rule of scan~168
factors uniquely through \eqref{eup:eq-evaluation} by a
translation-equivariant isomorphism. Locally it must take \(y\)
to the image of \(o\) translated by \(y\), by the second polar
calculation above. This determines it on the whole target even
if the map on sections misses points. Uniqueness gives descent.
The symmetric tensor in the margin of scan~167 has the same
interpretation. With the wedge identification, \(x\,\sigma x\)
evaluated on \(ro+w\) gives
\[
 (ru-w)(r(b-u)-w)=w^2-rbw+r^2u(b-u).
\]
Thus evaluation at \(x\) selects the equation through \(x\)
and its conjugate, with constant \(u(b-u)\), including when
the two points coalesce.

\paragraph{What the diagonal computes.}
\label{eup:par-diagonal}
The proposal on scans~164--165, also recorded in the reading
of folios~163--165 by Claude Opus~5.5,
uses \(\zeta+q_\zeta(x)=x*x\). Translating \(\zeta\)
does indeed subtract the same constant from the function.
But with origin \(o*o\) on the product, its diagonal is
\[
 2bu-2u^2=-2y.
\]
It factors through evaluation by the affine map with linear
part \(-2\). This assertion is intrinsic. Changing \(o\)
by \(a\) moves \(o*o\) by \(2ba-2a^2\), while the new
evaluation coordinate is \(y'=y+ba-a^2\). The changes agree.
When two is invertible one can rescale the target accordingly.
In general the diagonal has leading coefficient \(-2\), so
the inverse torsor on scans~166--168 is essential for the
monic normalization \citep[K83-08, P164--P165]{IVK83165}
\citep[D17-4282]{IVD80134}.

\paragraph{The two squares for the product.}
\label{eup:par-two-squares}
Choose origins on two affine lines, take their product as
origin and use the trace convention on both inputs and
the output. Put
\begin{align*}
 b&=b_1b_2,&
 s&=b_2u_1+b_1u_2-2u_1u_2,\\
 C&=b_2^2c_1+b_1^2c_2-4c_1c_2,&
 \delta_i&=b_i^2-4c_i .
\end{align*}
Here \(s\) is the product of the points and \(C\) is the
constant of the resulting equation. Compare
Theorem~\ref{aqe:thm-quadratic-coherence}. To use its conventions
take input linear coefficients \(-b_i\) and reverse the output
coordinate as on p.~\pageref{eup:par-switch}. The displacement
in (16) of that theorem then changes sign as well. In particular
on moving the origins by \(a_i\), the product origin moves by
\(h=b_2a_1+b_1a_2-2a_1a_2\) and \(C'=C-bh+h^2\).
This verifies descent of the formula on scans~169--170
\citep[scans~169--171]{GrothCote83}, as in the reading by Claude Opus~5.5 of folios~168--170 and in
\citep[D17-4283]{IVD80134}.

For the upper square of scan~170, substitute \(c_i=u_i(b_i-u_i)\).
The required identity \(C=s(b-s)\) follows by moving the
origins to the two points, as suggested on scan~171. Both new
constants vanish, \(h=s\), and \(0=C-bs+s^2\).
The linear variable in the product equation is \(s\), and
we use the first input subscripts on \(q_1,c_1,b_1\). The
expansion of \(b-s\) thus uses \(-b_1u_2\), independently of
the doubtful stroke in the last bracket \citep[K83-08, P171, S169--S171b and M171]{IVK83165}.
For the same identity in the tensor algebra compare
\citep[\texttt{star\_root}]{IVHuaLean165} and the two
generators on p.~\pageref{aqp:par-two-roots}.
For the lower square, expansion gives
\[
 b^2-4C=\delta_1\delta_2,\qquad
 C(c_1+\alpha,c_2+\beta)-C
  =\alpha\delta_2+\delta_1\beta-4\alpha\beta .
\]
The bottom arrow sends two line elements to their tensor.
Only after passage to the tensor product of the lines does
this arrow give the indicated canonical isomorphism
\citep[K83-08, M170]{IVK83165}.

\paragraph{Which product acts on the parameters?}
\label{eup:par-four}
On scan~171 Grothendieck asks for a product on the targets,
pointing out that the involutive construction gives no such
formula \citep[K83-08, Q169 and Q171]{IVK83165}.
We can read off the required scalar in the extension product of
Theorem~\ref{chi:thm-product-functors}. In the coordinates
\(y_i=-c_i\) on the inverse torsors the displayed laws read
\[
 y=b_2^2y_1+b_1^2y_2+4y_1y_2,\qquad
 \delta_i=b_i^2+4y_i.
\]
Thus the discriminant is an affine map to the translation
line with linear part \(4I\). It extends by homogenization
to a \(4\)-retraction on the affine envelope. In the product
coordinates \eqref{chi:eq-split-inverses} of
\S\ref{chi:sec-extension-functors} the two origin
values are \(b_i^2\), and \(\chi=4\) gives exactly \(y\).
The coefficient on the tensor of the translation lines is
the canonical identification
\(L_1^{\otimes2}\otimes L_2^{\otimes2}\simeq
 (L_1\otimes L_2)^{\otimes2}\). Hence the induced map of
torsors is an isomorphism, locally the identity in these
coordinates. The retractions agree at the product origin by the lower
square and both have linear part \(4I\).
This is the product with scalar four. No choice of involution
on either \(Q_{\sigma_i}\) enters the argument.

For the distinction between the cover, its algebra in the
tensor product and the flatness of the relative morphism, see
\S\ref{aqp:case-flat-locus}
\citep[MP-D17-2047]{IVD80134}. For example the product of two
dual-number algebras over \(\mathbb Q\) maps its nilpotent
generator to \(-2uv\) in \(\mathbb Q[u,v]/(u^2,v^2)\).
This is an injection onto the simultaneous invariants, spanned
by \(1,uv\). The fibre over the closed point has basis
\(1,u,v\), so the relative map cannot be flat of rank two.

\subsection{Scalar splittings and flat quotients}
\label{eup:sub-flat}

A choice of origin gave the formula for the product. What if
the quotient of an extension is a flat module with no chosen
basis, and the extension need not split? This is the question
in the last sheets of the argument
\citep[scans~172--181]{GrothCote83}
\citep[MP-D17-2048]{IVD80134}. We work over a commutative
ring \(R\), with full row maps respecting the given
retractions as in \S\ref{chi:sec-extension-functors}.
The scalar \(\lambda\) here is \(\chi\) there. Grothendieck's
\(\pi\) and \(u\) on scans~173--175 are respectively
\(\omega\) and \(\pi\) in that section.

\paragraph{Which extension splits?}
\label{eup:par-which-splits}
In an exact row \(0\to L\xrightarrow{a}E\xrightarrow{q}M\to0\)
choose \(s:M\to E\) with \(qs=\lambda I\).
By Proposition~\ref{chi:prop-complementary-splittings} this
amounts to choosing \(u:E\to L\) with \(ua=\lambda I\).
They satisfy \(au=\lambda I-sq\).
The pushout along \(\lambda I_L\) and pullback along
\(\lambda I_M\) are canonically the same extension. The
isomorphism is
\[
 \frac{E\oplus L}{\langle(av,-\lambda v)\rangle}
 \longrightarrow
 \{(z,m)\in E\oplus M:qz=\lambda m\},\qquad
 [e,l]\longmapsto(\lambda e+al,qe).
\]
The relation maps to zero. Given \((z,m)\), lift \(m\) to \(e\)
and write \(z-\lambda e=al\). Replacing \(e\) by \(e+av\)
replaces \(l\) by \(l-\lambda v\), leaving the class unchanged.
The section \(m\mapsto(sm,m)\) thus corresponds to
\(qe\mapsto[e,-u(e)]\). In the direct image on scan~173 the
module acted on must be the kernel \(E^\circ=L\)
\citep[K83-08, P173, S173 and M175]{IVK83165}
\citep[D17-4284]{IVD80134}. Vanishing of the class of the transformed extension
ensures existence. The datum here includes the choice.

For \(M=R\) this chooses an origin \(t=s(1)\) of the
\(L\)-torsor \(q^{-1}(\lambda)\). On \(q^{-1}(1)\) the map
\(u\) reads \(x\mapsto\lambda x-t\), identifying \(L\) with
its image. Conversely, an affine map with linear part
\(\lambda I_L\) gives the same \(t=\lambda x-au(x)\) for
every such \(x\). When \(\lambda=2\), the map \(sq-I\)
is an involution since \((sq)^2=2sq\). It acts on \(E\)
and its affine fibre, inducing the identity on the quotient.
Thus \(u=-\Delta\) in the convention of
\S\ref{eup:sub-involutive} \citep[K83-08, S174 and M172]{IVK83165}.

\paragraph{Two maps and one exactness question.}
\label{eup:par-scalar-pair}
Take a nonempty finite family of these rows, with the same
\(\lambda\). Write \(B=\bigotimes E_i\), \(J=\bigotimes L_i\)
and \(M=\bigotimes M_i\). For the pair \(f,f^\circ\) on
scan~176 take \(P\) to be the quotient of \(B\oplus J\)
with maps \(h,j\) and relations
\begin{equation}
 h(\ldots,a_i v,\ldots)
   =j(u_1x_1,\ldots,v,\ldots,u_nx_n).
 \label{eup:eq-lambda-slot}
\end{equation}
Here a list stands for a pure tensor, with \(x_k\) in each
unmarked slot on the left. Maps to any module give exactly
the required pairs by composition with \(h,j\). In particular
\(h(\bigotimes a_i)=\lambda^{n-1}j\).
There is a right exact sequence and a canonical map
\[
 J\xrightarrow{j}P\longrightarrow M\longrightarrow0,\qquad
 U[h_0,l]=(\bigotimes u_i)h_0+\lambda l\quad(h_0\in B).
\]
Indeed killing \(j\) leaves the tensor of the quotients, and
\(u_i a_i=\lambda I\) proves that \(U\) respects each relation.
Thus \(Uj=\lambda I\). This only forces \(\lambda\ker j=0\).
The margin on scan~178 considers dispensing with injectivity.
The two maps and their composite still make sense then
\citep[K83-08, M177 and K83-12, scan~178]{IVK83165}.

Read scan~179 between 177 and 178. Its last line chooses
\(g=0\) and the canonical pairing, and the first line of 178
gives the resulting map. For splittings \(s_i\) of \(q_i\)
write \(x_i=s_i m_i+a_i l_i\), \(b_i=u_i s_i\).
With the value \(g\) on the quotient summand prescribed, the
two-factor calculation is
\[
 f(x_1,x_2)=g(m_1,m_2)+
 f^\circ(l_1,b_2m_2)+f^\circ(b_1m_1,l_2)
                 +\lambda f^\circ(l_1,l_2).
\]
This is \eqref{chi:eq-split-inverses} in
\S\ref{chi:sec-extension-functors}, followed by the two
chosen maps. For any number of factors use the same summands
as on p.~\pageref{eup:par-two-maps}. On the summand with
nonempty set \(S\) of kernel slots apply \(f^\circ\) to the
\(l_i\) in \(S\) and to \(b_i m_i\) elsewhere, in order, and
multiply by \(\lambda^{|S|-1}\). Marking any slot of \(S\)
in \eqref{eup:eq-lambda-slot} gives just these factors.
Thus taking \(g=0\), \(f^\circ=I_J\) gives a left inverse
to \(j\). On the all-quotient lift \(U\) is \(\bigotimes b_i\)
with values in \(J\), as required by the margin on scan~180.
The type \(b_i:M_i\to L_i\) fixes which index to use,
independently of the overwriting of \(t,b\) on scan~177.
For the reading questions on scans~162, 169, 170, 173 and 177
see \citet[D17-4286]{IVD80134}. The abbreviated noun,
connective, dots over the scalar and accent in the word
for section remain undecided. The split calculation begun
on scan~177 \citep[D17-4285]{IVD80134} thus has its binary
conclusion on the next two leaves in textual order.

\paragraph{Passage to flat quotients.}
\label{eup:par-flat}
If every \(M_i\) is flat, \(j\) is injective, with no
flatness hypothesis on the \(L_i\). This is the limit step
on scan~178 \citep[K83-12, P1]{IVK83165} and in the reading by Claude Opus~5.5 of folios~175--177.
By Lazard's theorem write each \(M_i\) as a filtered colimit of
finite free modules \(F_{i,d}\)
\citep[I, Theorem~1.2, pp.~84--85]{IVLaz104}
\citep[Tag 058G]{Stacks}. Pull the row back along
\(F_{i,d}\to M_i\), retaining \(L_i\) and composing \(u_i\)
with the projection to \(E_i\). Each new row splits since
\(F_{i,d}\) is free. Its colimit recovers the original row,
by exactness of filtered colimits applied to the kernel
of \(E_i\oplus F_{i,d}\to M_i\), the difference of the two maps.
Over the product of the indexing systems the tensor products
and the cokernel defining \(P\) commute with these colimits.
Each \(j_d\) is injective and its source is the constant
module \(J\). Exactness gives the assertion. No compatibility
of the chosen left inverses is needed.

For the doubt on scan~177, keep the first nonsplit row from
p.~\pageref{cbc:par-nonsplit}, over \(\mathbb Z\) with
\(\lambda=2\). Thus \(E_1=\mathbb Z/4\), \(a_1(1)=2\),
\(u_1=q_1\) is reduction modulo two. For the second row take
\(E_2=L_2\oplus M_2\) with \(L_2=M_2=\mathbb Z/2\) and
\(u_2(l,m)=m\). Both retractions have the required restriction.
Now
\[
 j(1\otimes1)=h(2\otimes(0,1))
             =h(1\otimes 2(0,1))=0,
 \qquad J\simeq\mathbb Z/2 .
\]
So even one split row does not suffice. Here the boundary
prescription cannot factor through the image of the sum
of the slot maps in \(B\). The example also applies with
\(u_i\) replaced by \(-u_i=\Delta_i\), since the kernels
have exponent two. This explains the need for a hypothesis
in passing from the split theorem to arbitrary quotients
in the question following Theorem~46.5 of the compilation
\citep[pp.~232--233]{Hua2026}. The theorem's exact rows with
quotient \(R\) are split.

\paragraph{Grouping the factors.}
\label{eup:par-grouping}
For rows with flat quotients the output is again such a row,
since the tensor product of flat modules is flat. Full maps act
on \(B\) and \(J\) by the tensors of their middle and kernel
maps. Compatibility with \(u_i\) preserves the slot relations,
so these maps induce the product functor. Here is a direct
check of the compatibilities requested on scan~180.
Compare the split calculation of
Theorem~\ref{cm:thm-split-coherence} and
\citep[Theorem~46.4(2)]{Hua2026}.

Group the indices into two nonempty consecutive blocks \(A,C\),
with products \(P_A,P_C\). Use \(h',j'\) for the binary
product of these products. The comparison from \(P\) is
\[
 h(x_A,x_C)\longmapsto h'(h_A(x_A),h_C(x_C)),\qquad
 j(v_A,v_C)\longmapsto j'(v_A,v_C).
\]
An inner slot relation in \(A\) passes to the outer one
because \(U_C h_C=\bigotimes_{i\in C}u_i\), and likewise in \(C\).
In reverse, send \(j'\) to \(j\) and the displayed double
\(h\) to \(h(x_A,x_C)\). The other three types of generators
of the tensor summand go to
\[
\begin{aligned}
 h'(j_Av,h_Cy)&\longmapsto j(v,U_Ch_Cy),\\
 h'(h_Ax,j_Cw)&\longmapsto j(U_Ah_Ax,w),\\
 h'(j_Av,j_Cw)&\longmapsto \lambda j(v,w).
\end{aligned}
\]
For example, against \(h_Cy\) an inner relation in \(A\)
is exactly the corresponding relation in the full list.
Against \(j_Cw\) the same substitution contributes one
extra \(\lambda\), since \(U_Aj_A=\lambda I_{J_A}\) with \(J_A=\bigotimes_{i\in A}L_i\).
The same holds in \(C\). The three rules give both outer relations. These maps are inverse
on the displayed generators, preserve the retractions and are
natural in the rows. Thus every bracketing identifies with
the same product. All paths around the pentagon agree on
\(h\) and \(j\). Permuting slots acts by ordinary tensor
permutations on both, which gives the symmetry and hexagons.

\paragraph{The unit and the action of a scalar.}
\label{eup:par-scalar-action}
For \(E_\beta=R\oplus R\), use quotient coordinate first and
\(u_\beta(r,d)=\beta r+\lambda d\). The assertion at the foot
of scan~180 becomes the natural isomorphism
\[
\begin{aligned}
 E_\beta *_\lambda E &\longrightarrow
 (E\oplus L)/\langle(av,-\beta v)\rangle,\\
 h((r,d),e)&\longmapsto [re,d\,u(e)],&
 j(l)&\longmapsto [0,l].
\end{aligned}
\]
Indeed a kernel entry in the first factor gives \(d\,u(e)\)
and one in the second gives
\([ra v,d\lambda v]=[0,(\beta r+\lambda d)v]\).
The inverse is \([e,l]\mapsto h((1,0),e)+j(l)\), well defined
by the second slot relation and inverse by the first.
The new retraction is \([e,l]\mapsto\beta u(e)+\lambda l\).
This formula on the added copy of \(L\) is needed even
when \(\beta=0\). The pushout is exact, since a relation
with first coordinate zero has \(av=0\) and hence \(v=0\).
For \(\beta=1\) the isomorphism followed by
\([e,l]\mapsto e+al\) gives the left unit. The right unit
uses the symmetry. On a triple with middle entry \((r,d)\)
the two reductions both give
\(r h(x,y)+d j(u_1x,u_2y)\), and on the kernel both are
the ordinary unit map. This proves the triangle.

\paragraph{When is this functor an equivalence?}
\label{eup:par-line-action}
In this category the three intrinsic conditions of scan~181
are equivalent. Tensoring by an object is an equivalence
exactly when the object has an inverse, by taking a preimage
of the unit in one direction and tensoring by the inverse
in the other. The test on the row is
\[
 L,\ M\text{ invertible},\qquad u:E\longrightarrow L
 \text{ surjective}.
\]
Indeed an inverse gives tensor inverses on both endpoints,
so they are lines by the argument of
Theorem~\ref{iec:thm-invertible} below. Since \(M\) is
projective we can split the row and write \(u(m,l)=b(m)+\lambda l\).
In local frames the coefficient of a product is the product
of the coefficients. An isomorphism to the unit makes this
coefficient a unit modulo \(\lambda\), since the endpoint
maps are invertible and the shear contributes a multiple of
\(\lambda\) by \eqref{chi:eq-input-coordinate-morphism}
in \S\ref{chi:sec-extension-functors}. Hence \(\bar b\)
is an isomorphism modulo \(\lambda\), equivalently
\(b(M)+\lambda L=L\).

Conversely lift \((\bar b^{-1})^\vee\) to
\(c:M^\vee\to L^\vee\), possible since \(M^\vee\) is
projective. Take the split row with quotient \(M^\vee\),
kernel \(L^\vee\) and coefficient \(c\). Under evaluation
on both lines \(b\otimes c\) is a scalar \(1+\lambda d\).
Thus the shear \((r,l)\mapsto(r,l+dr)\) carries the product
to the unit, with inverse obtained by negating \(d\).
This is the two-line version of the argument for \(M=R\) in
\citep[Theorem~46.4(4), pp.~230--231]{Hua2026}
\citep[lines 1753--1832]{IVHuaLean160}.

In particular \(E_\beta\) acts by an equivalence precisely
when \((\lambda,\beta)=R\). Invertibility of \(\beta\)
itself, proposed at the top of scan~181 and repeated in
the modern reading, suffices. Necessity would depend on the
chosen splitting, since changing it replaces \(\beta\)
by \(\beta+\lambda d\), as in the reading by Claude Opus~5.5 of folios~179--180 and in
\citep[K83-12, P2]{IVK83165} \citep[D17-4291]{IVD80134}.
For \(\lambda=5\) over \(\mathbb Z\), \(E_2\) and \(E_3\)
are inverse to each other, even though no change of lift
makes the coefficient of \(E_2\) a unit. See
p.~\pageref{iec:par-inverse-example} for the local frames.

\sourcecredit{Grothendieck gives the product and the flatness
argument in outline. The distinction between the two unit
tests is due to GPT-6 Astra (OpenAI), ChatGPT Pro mode
\citep[D17-4291 and MP-D17-2048]{IVD80134}. The pullback
comparison, details of the limit argument, example with
\(j=0\), grouping maps and two-line argument here are by
GPT-6.3 Astra (OpenAI), effort Ultra.}
\subsection{Source readings and comparisons}
\subsubsection*{The two factors in the tensor boundary}
\label{eup:sf-tensor-boundary}
Cote~84, scans~66--70 (folios~65--69), passes from the contracted
torsor to the tensor filtration \citep{GrothCote84}.
In the two descriptions on scan~66 the fiber at \(1\) is the
original torsor and the fiber at \(\chi\) carries the chosen lift
(p.~\pageref{eup:par-lift}). On scan~68 the rounded letter after
the local section \(x\) has been read as \(O\) or \(U\).
The argument requires \(x\) in \(E\), since it chooses
\(\psi(x)=1\). This is a local choice, made possible by the
epimorphism. In the next row the second lift belongs to \(E_2\),
so its condition is \(\psi_2(T_2)=\chi\). In the filtration the
first submodule is \(L_1\otimes L_2\), as both the diamond and
the map \(a_1\otimes a_2\) show. The repeated \(L_1\) of one
transcription cannot be used there.

On scan~70 a parenthesis in the diagram suggests a product of the
two \(E_i\). The next line explicitly takes \(M=L_1\otimes L_2\),
the target of \(\pi_1\otimes\pi_2\). The two boundary relations
then give exactly \eqref{chi:eq-quotient-product}
of \S\ref{chi:sec-extension-functors}. In the
recapitulation on scans~73--74 we take the point and lift of
the second factor to be \(x_2,T_2\) and its augmentation to be
\(\psi_2\). Thus the product has augmentation
\(\psi_1(x_1)\psi_2(x_2)\). These are readings dictated by the
maps, without deciding every handwritten subscript
\citep[K84-05, U1--U4 and the reading at scan~74, W5]{IVK84135}
\citep[D17-6105--6107]{IVD80134}.
Compare the transcription of folios~67, 69 and 73 by Claude Opus~5.5.

\subsubsection*{The source's own replacement of the cancellation argument}
\label{eup:sf-integral-section}
Scan~71, folio~70, expressly assumes that \(\chi\)
is regular on \(L_1\otimes L_2\) in the initial argument;
scan~72 divides by \(\chi\) in the kernel.
The trial with the two fractions \(T_i/\chi\) is struck through.
Scan~73 changes the
local parameter to the value of the retraction and marks the
sign issue. The lower part of scan~75, folio~74, then expands
\(T_1*T_2\) directly and obtains \(\chi T\)
\citep{GrothCote84}.
Equation~\eqref{eup:eq-no-cancellation} prints that integral
calculation using the retained boundary maps. Its exact parameter
translation is \(c_i=-b_i\), inverse \(b_i=-c_i\), with
the identity map on the underlying row. The displayed change
of local origins proves that the section itself is unchanged.
This retains both the qualified early argument and the author's
later unconditional computation, including zero-divisor
\(\chi\) \citep[D17-6097--6099 and 6104]{IVD80134}.
The basis assertion in the sloping margin on scan~72 is more
fully legible in \citep[K84-05, P1]{IVK84135}
than in the reading of folio~71 by Claude Opus~5.5. The inverse
on p.~\pageref{eup:par-basis} uses the sign on scan~72
before translating it into the convention of scan~73.

\subsubsection*{The missing target map and the retained coefficient datum}
\label{eup:sf-affine-pair}
Scan~76, folio~75, explicitly retains a pair
\((f,\alpha)\) after observing that the boundary coefficient
need not be recoverable from the affine map. Its edited formulas
alternate the letters used for the affine and linear maps;
in each constant term one needs \(f(x_1,x_2)\), a point of
the target torsor. The map \(\alpha\) takes translation vectors
and gives a vector in its translation module, as in the reading by Claude Opus~5.5 of folio~75 and in
\citep[D17-6108 and CL-SA02-743]{IVD80134}. On scan~77, folio~76,
the additional target-trivialization equation has right side
\(\pi_1(x_1)\otimes\pi_2(x_2)\), without applying the
coefficient map to the target module
\citep{GrothCote84}.
The typed equation is
\[
 \rho(f(x_1,x_2))
   =\alpha\bigl(\pi_1(x_1)\otimes\pi_2(x_2)\bigr).
\]
The comparison at~\eqref{eup:eq-typed-target} proves this equation
equivalent to compatibility of the extended affine map. The
example with \(\alpha=2\) shows why even an accidental
identification of the two modules does not justify omitting
that map. The zero-scalar example gives two different
coefficients for the same \(f\), and the quotient
\eqref{eup:eq-forgotten-coefficients} gives its exact general
parameter space.

In Theorem~46.5(4) of \citep[\S46, pp.~232--233]{Hua2026}
the target is a module \(N\) over a ring. For a chosen pair of
origins the linear map on the product row is
\((r,l)\mapsto r f(x_1,x_2)+\alpha(l)\). This is the formula
on p.~\pageref{eup:proof-affine-universality} with the origin
of \(N\) fixed at zero. The formal proof in
\citep[lines 2156--2193]{IVHuaLean160} uses a function on
\(E_1\times E_2\) with hypotheses on the two fibers at one.
Only the values there enter the conclusion. The converse uses
linearity on the entire product. The remark following the theorem
distinguishes the additional condition on \(\rho\), which is
outside that formalization.
Grothendieck supplies the pair on scan~76. GPT-6 Astra
(OpenAI), ChatGPT Pro mode, gives the inverse on arbitrary
target torsors, its gluing and the calculation of the possible
coefficients for fixed \(f\). Compare also
\citep[P10]{IVSA02Product158} and
\citep[MP-SA02-312--314]{IVD80134}.

\subsubsection*{The two prescribed strata and the unfinished compatibility sentence}
\label{eup:sf-coherence}
Scan~79, folio~78, specifies the symmetry and
associator on the affine product generators and on the kernel
tensors, and says these values characterize the maps.
Scan~80, folio~79, gives the unit and begins a
compatibility sentence which remains unfinished
\citep{GrothCote84}.
The boundary relations prove that the two specified strata
generate the nested quotient, exactly as explained on
p.~\pageref{eup:case-coherence}. The coordinate flip
\((u,r)\mapsto(r,u)\), with the identical inverse, identifies
the printed unit with the unit of
Theorem~\ref{cm:thm-global-unit-descent}. We reuse that theorem's
complete unit, naturality, coherence and pullback proofs, and
Theorem~\ref{cm:thm-split-coherence} for its actual split
scope. The broader nonsplit general-quotient annex is not
included in this comparison. The unfinished source sentence
is preserved as such; its completion here is the already
proved collection of explicit constraint maps.
\section{Invertible extensions and the exact coinvariant comparison}
\label{iec:sec-extensions-coinvariants}

We use the symmetric monoidal product of
Theorem~\ref{cm:thm-global-unit-descent}. Its objects over a
scheme \(S\) are exact rows
\[
 0\longrightarrow L\xrightarrow{i}E
   \xrightarrow{\psi}\mathcal O_S\longrightarrow0,\qquad
 \pi:E\longrightarrow L,\qquad \pi i=\chi\mathrm{id}_L.
 \tag{1}
\]
The arrows in this section are isomorphisms inducing the identity
on the quotient. A local lift \(e\) of \(1\) gives coordinates
\[
 E=\mathcal O_Se\oplus L,\qquad
 \pi(re+i\ell)=rb+\chi\ell,\qquad b=\pi(e).
 \tag{2}
\]
The unit has \(L=\mathcal O_S\), \(b=1\).
We keep the positive retraction convention (2).
The property of admitting an inverse object also covers the
category allowing an invertible quotient scalar \(q\):
a full row isomorphism \((g,F,q)\) gives the row isomorphism
over the identity of the quotient \((q^{-1}g,q^{-1}F,\mathrm{id})\).
Multiplication of the first two maps by \(q\) reverses this
assignment. The row and retraction squares remain equal
because every map is \(\mathcal O_S\)-linear.

\begin{theorem}[The invertible objects]
\label{iec:thm-invertible}
An object (1), with an arbitrary kernel module initially
allowed, is invertible for this product exactly when \(L\)
is an invertible module and the section
\(\bar b\in L/\chi L\) generates that quotient.
The section \(\bar b\) is intrinsic. These objects are locally
isomorphic to the unit, with the explicit inverse maps and
the global inverse descent construction below.
\end{theorem}
\sourcecredit{Grothendieck gives the criterion in the margin
of cote~84, scan~80 \citep{GrothCote84}.
For the affine module case see
\citep[Theorem~46.4(4), pp.~230--231]{Hua2026} and the formal proof
\citep[lines 1753--1832]{IVHuaLean160}.
For the passage to schemes compare the local argument of
ChatGPT Pro \citep[P10]{IVSA02Product158}
\citep[84P10]{IVD80134}. We construct the inverse by descent.
See p.~\pageref{iec:sf-invertible} for the coordinate conventions.}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{iec:proof-invertible}
Replacing the lift by \(e+i(a)\) replaces \(b\) by
\(b+\chi a\). Hence its class modulo \(\chi L\) is independent
of the lift and glues to the stated section.

We first prove the line condition forced by an inverse
object. Its kernel \(M\) supplies an isomorphism
\(f:L\otimes M\to\mathcal O_S\). We explain why this
already makes \(L\) a line, without assuming its finite
generation. Locally the section \(f^{-1}(1)\) is a finite sum
\[
 z=\sum_{\nu=1}^n l_\nu\otimes m_\nu .
\]
Define
\[
 A(l)=\sum_{\nu=1}^n l_\nu f(l\otimes m_\nu).
\]
This map is an automorphism: it is the composite of the
isomorphisms
\[
 \begin{split}
 L&\simeq\mathcal O_S\otimes L
 \xrightarrow{f^{-1}\otimes\mathrm{id}}
 (L\otimes M)\otimes L\\
 &\simeq L\otimes(M\otimes L)
 \xrightarrow{\mathrm{id}\otimes(f\circ\mathrm{flip})}
 L\otimes\mathcal O_S\simeq L .
 \end{split} \tag{3}
\]
Its inverse is the reverse composite of the displayed
inverse isomorphisms. Put
\(\lambda_\nu(l)=f(A^{-1}l\otimes m_\nu)\).
Then
\[
 l=\sum_\nu l_\nu\lambda_\nu(l).
\]
Consequently \(L\to\mathcal O_S^n\),
\(l\mapsto(\lambda_\nu(l))_\nu\), and
\(\mathcal O_S^n\to L\), \((r_\nu)\mapsto\sum r_\nu l_\nu\),
have composite the identity of \(L\). The same construction
applies to \(M\). Thus both are locally finite projective.
At each residue field their ranks have product one because
\(L\otimes M\simeq\mathcal O_S\). Both ranks are therefore
one, proving that \(L\) and \(M\) are invertible modules.

For an inverse product isomorphism to the unit, the kernel
isomorphism \(f\) and a local product origin give
\[
 f(b\otimes b_M)=1+\chi v \tag{4}
\]
for the origin shift \(v\) of that isomorphism. This is the
retraction compatibility equation in the earlier full
arrow formula. Reducing (4) modulo \(\chi\), and using
local frames of the two lines, gives a product equal to
one. The coefficient of \(\bar b\) is therefore a unit
modulo \(\chi\), which is precisely generation of
\(L/\chi L\). This proves necessity.

For sufficiency, trivialize \(L\) and choose a lift \(e\)
locally. At a point where \(\chi\) lies in the maximal
ideal, generation modulo \(\chi\) makes the scalar
coefficient of \(b\) a unit in the local ring; it remains
a unit on a neighborhood. On the open set where \(\chi\)
is invertible, choose a line frame \(\ell\) and replace
the lift by
\[
 e'=e+i\bigl(\chi^{-1}(\ell-b)\bigr).
\]
Its retraction value is exactly \(\ell\). These open
sets cover \(S\). We have therefore chosen local origins
and frames in which \(b=b_0\ell\) has invertible scalar
coefficient \(b_0\).
In coordinates relative to \(e,\ell\), the actual map
to the unit and its inverse are
\[
 F(r,l)=(r,b_0^{-1}l),\qquad
 F^{-1}(r,s)=(r,b_0s). \tag{5}
\]
Its kernel map is multiplication by \(b_0^{-1}\).
The retraction equations are
\[
 \pi_{\mathbf1}F(r,l)=r+\chi b_0^{-1}l
      =b_0^{-1}(b_0r+\chi l),
\]
and the inverse identity follows by replacing \(l\) by
\(b_0s\). Thus (5) is a full row isomorphism preserving
the retraction.

We give the descent of a global inverse explicitly.
Every automorphism of the unit preserving its quotient
has, by the full row formula, the form
\[
 F_v(r,l)=(r,(1+\chi v)l+vr),\qquad
 1+\chi v\in\mathcal O_S^\times .
 \tag{6}
\]
Conversely this formula preserves the unit retraction,
and its inverse is \(F_{v^-}\), where
\[
 v^-=-\frac{v}{1+\chi v}.
\]
Composition is the commutative law
\[
 F_vF_w=F_{v+w+\chi vw}. \tag{7}
\]
The product of two such automorphisms, followed by
the established unit identification
\(\mathbf1*\mathbf1\simeq\mathbf1\), has this same
formula: its kernel scalar is
\((1+\chi v)(1+\chi w)\), and its off-diagonal entry
is \(v+w+\chi vw\), by the full product-arrow formula.
Thus composition and product agree for these maps.

Choose local unit isomorphisms \(F_i:E|_{U_i}\to\mathbf1\)
as in (5), and put \(g_{ij}=F_iF_j^{-1}\).
They obey \(g_{ij}g_{jk}=g_{ik}\).
Glue copies of the unit by the inverse transition maps
\(g_{ij}^{-1}\), using the explicit inverse in (6).
Equation (7) proves
\[
 g_{ij}^{-1}g_{jk}^{-1}
   =(g_{ij}g_{jk})^{-1}=g_{ik}^{-1},
\]
so these maps form a cocycle. The resulting extension
and retraction give an object \(E^{-}\). Its kernel
transitions are the inverses of those of \(L\); evaluation
in the local frames identifies this kernel with \(L^\vee\).
The local product identifications
\[
 E|_{U_i}*E^{-}|_{U_i}
       \simeq\mathbf1*\mathbf1\simeq\mathbf1
\]
have transition \(g_{ij}*g_{ij}^{-1}=\mathrm{id}\).
They therefore glue to a global inverse-product
isomorphism. Their inverse maps are the inverse local
unit maps of Theorem~\ref{cm:thm-global-unit-descent};
they glue by the same identity. The symmetry supplies
the inverse in the other order. This construction
and every displayed map use integral coefficients;
only the scalars explicitly proved invertible in
(5)--(6) have been inverted.
\end{proof}

\paragraph{An inverse without a global unit frame.}
\label{iec:par-inverse-example}
For an affine split row with free kernel of rank one, the test
is \((\chi,b)=R\). Write \(b\beta=1+\chi c\). The row with
parameter \(\beta\) is an inverse, since on the product the
map \((r,l)\mapsto(r,l+cr)\) carries the retraction
\(b\beta r+\chi l\) to the unit retraction in the new coordinates
\citep[Theorem~46.4(4)]{Hua2026}.
Over \(\mathbb Z\), take \(\chi=5\) and \(b=2\). The choice
\(\beta=3\), \(c=1\) works. Yet every possible origin has
parameter \(2+5a\), never \(1\) or \(-1\). An isomorphism
to the unit would pull the unit origin back to one whose
parameter is a basis. Local unit isomorphisms exist on
\(D(2)\) and \(D(5)\), by (5) and the preceding change of lift.

At \(\chi=0\) the same split row over \(\mathbb Z\) with
\(b=1\) gives the unit and with \(b=0\) has no inverse.
The underlying torsor is trivial in both cases
\citep{IVChiDec160}. For two zero parameters even the product
on affine points loses information about the kernel, as the
two extensions of \(f=0\) after
\eqref{eup:eq-forgotten-coefficients} show.

One must also test the line condition away from \(V(\chi)\).
For example, over \(\mathbb Z\) let \(\chi=2\),
\(L=\mathbb Z\oplus\mathbb Z/3\mathbb Z\) and \(b=(1,0)\).
Then \(-\bar b\) is a basis modulo two, but the fibre at
three has dimension two. This explains why the margin and
\citep[Theorem~46.4(4), pp.~230--231]{Hua2026}
require \(L\) itself to be invertible. A test of its
generator modulo \(\chi\) alone would miss this fibre.

\subsection{The tensor quotient and its comparison map}
\label{iec:subsec-tensor-quotient}

We now put \(\chi=2\). For two objects (1), write
\[
 V=E_1\otimes E_2,\qquad K=L_1\otimes L_2,\qquad
 P=E_1*E_2 .
\]
The earlier product supplies \(\tau:V\to P\) and
the kernel inclusion \(j:K\to P\). Its involutions are
\(\sigma_i=\mathrm{id}_{E_i}-i_i\pi_i\).
The equation \(\pi_i i_i=2\) gives
\(\sigma_i^2=\mathrm{id}\) by direct expansion.

\begin{proposition}[Cokernel and simultaneous involution]
\label{iec:prop-tensor-cokernel}
For arbitrary kernel modules \(L_i\), there is a canonical
isomorphism, with the inverse maps below,
\[
 \operatorname{coker}\tau
   \simeq\operatorname{coker}\pi_1
                  \otimes\operatorname{coker}\pi_2.
 \tag{8}
\]
The simultaneous involution satisfies
\(\tau(\sigma_1\otimes\sigma_2-\mathrm{id})=0\).
Consequently it defines the comparison
\[
 C=\operatorname{coker}(\sigma_1\otimes\sigma_2-\mathrm{id})
       \xrightarrow{\kappa}P,\qquad
 [v]\longmapsto\tau(v).
 \tag{9}
\]
All these constructions and comparison maps commute with
arbitrary base change.
\end{proposition}
\sourcecredit{The source calculates the tensor cokernel and
simultaneous involution on scans~82--83 of cote~84.
We use the exact tensor-pushout product already proved
in Theorem~\ref{chi:thm-product-functors} and give the
full quotient inverses and coordinate transitions here.
Remarks on the primary source are in
\ref{iec:sf-tensor-cokernel}.}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{iec:proof-tensor-cokernel}
The product is the earlier quotient of \(V\oplus K\)
by the two families
\[
 (i_1u\otimes y,-u\otimes\pi_2y),\qquad
 (x\otimes i_2v,-\pi_1x\otimes v).
 \tag{10}
\]
Define a map from this quotient to
\(\operatorname{coker}\pi_1\otimes\operatorname{coker}\pi_2\)
by sending \([z,m]\) to the class of \(m\). Both families
in (10) map to zero. This map kills \(\tau(V)\), so it
defines the forward map in (8). Its inverse sends
\[
 [u]\otimes[v]\longmapsto[j(u\otimes v)]
       \quad\text{in }\operatorname{coker}\tau .
 \tag{11}
\]
Changing \(u\) by \(\pi_1x\) changes (11) by the class
of \(\tau(x\otimes i_2v)\), which is zero. Changing
\(v\) by \(\pi_2y\) has the same verification using
the first relation. Thus (11) is defined on the tensor
of cokernels. The composites fix every pure tensor,
and fix \([z,m]\) modulo \(\tau(V)\), proving (8).

Expanding the two involutions and applying (10) gives
\[
 \begin{aligned}
 &\tau(\sigma_1x\otimes\sigma_2y)-\tau(x\otimes y)\\
 &=-j(\pi_1x\otimes\pi_2y)-j(\pi_1x\otimes\pi_2y)
            +j(\pi_1x\otimes2\pi_2y)=0 .
 \end{aligned} \tag{12}
\]
This proves (9) over every base. In fact (10) gives
the partial conjugations of scan~82 as well. If
\(\sigma_P=1-j\pi_P\) is the product involution, then
\[
 \tau(\sigma_1 x\otimes y)
  =\tau(x\otimes y)-j(\pi_1x\otimes\pi_2y)
  =\tau(x\otimes\sigma_2 y)
  =\sigma_P\tau(x\otimes y).
\]
The last equality uses the product retraction
\(\pi_P\tau=\pi_1\otimes\pi_2\)
from Theorem~\ref{chi:thm-product-functors}.

Here is the complete local presentation. Choose origins
\(e_i\) and put \(b_i=\pi_i(e_i)\). In the decomposition
\[
 V=\mathcal O(e_1\otimes e_2)
       \oplus(L_1\otimes e_2)\oplus(e_1\otimes L_2)\oplus K,
\]
write a vector as \((r,a,b,m)\). The product coordinates
are \(P=\mathcal O e\oplus K\), \(e=\tau(e_1,e_2)\), and
\[
 \tau(r,a,b,m)=(r,a\otimes b_2+b_1\otimes b+2m).
 \tag{13}
\]
Writing \(D=\sigma_1\otimes\sigma_2-\mathrm{id}\), its
full matrix is the following four-component map:
\[
 D(r,a,b,m)=
 \bigl(0,-rb_1-2a,-rb_2-2b,\,
 rb_1\otimes b_2+a\otimes b_2+b_1\otimes b\bigr).
 \tag{14}
\]
Indeed \(\sigma_i(e_i)=e_i-i_i(b_i)\) and
\(\sigma_i(i_i\ell)=-i_i\ell\); expansion on each
of the four summands gives (14).

For completeness, change the origins to
\(e_i'=e_i+i_i(d_i)\). The new retraction coefficients
are \(b_i'=b_i+2d_i\). New tensor coordinates map
to old coordinates by
\[
 \begin{split}
 \Phi_d(r,a,b,m)=
 \bigl(&r,a+rd_1,b+rd_2,\\
       &m+a\otimes d_2+d_1\otimes b+rd_1\otimes d_2\bigr).
 \end{split} \tag{15}
\]
Its inverse is the same coordinate formula with
\(-d_1,-d_2\). The new product origin is \(e'=e+j(h)\),
where
\[
 h=d_1\otimes b_2+b_1\otimes d_2+2d_1\otimes d_2.
\]
Thus product coordinates change by
\((r,z)\mapsto(r,z+rh)\), inverse
\((r,z)\mapsto(r,z-rh)\).
Substitution in (13) gives
\[
 \tau_{\rm old}\Phi_d(r,a,b,m)
   =(r,\tau_{\rm new}(r,a,b,m)_K+rh).
\]
The two expressions for \(\sigma_i\) give
\(D_{\rm old}\Phi_d=\Phi_dD_{\rm new}\), also directly
by (14). These identities prove compatibility on
the quotients. Line or kernel-module changes act
by their given linear isomorphisms on the indicated
summands and tensor products; the inverses are
the corresponding inverse linear and tensor maps.
Finally the rows (1) are locally split, and their
product is the stated tensor quotient. Tensor
products and cokernels commute with scalar
extension. The polynomial coordinate maps
(13)--(15), as well as (10)--(12), therefore become
the same maps after every base change. This proves
the final assertion without a flatness assumption
on the kernel modules.
\end{proof}

\paragraph{What can be tested on a fiber?}
\label{iec:par-kernel-change}
Scan~83 asks two questions. Does \(\tau\) reach the whole
product? Do the involution differences give its whole kernel?
For the first question suppose the \(L_i\) are of finite type.
Locally \(\operatorname{im}\pi_i=\mathcal O b_i+2L_i\).
By (8), surjectivity at a stalk is equivalent to one of the
\(\pi_i\) being surjective there. Indeed, after passing to
the residue field, a tensor product of two vector spaces
vanishes exactly when at least one factor vanishes. Apply
Nakayama's lemma to the finite cokernels
\citep[Tag~00DV, Lemma~10.20.1(2)]{Stacks}.
Only the fibers over \(2\) can be at issue. On such a fiber
\(\pi_i\) is onto if \(b_i\) spans \(L_i\), including the
case \(L_i=0\).

For the second question the margin of scan~84 raises the
passage to \(V(2)\) \citep[K84-06, P3]{IVK84135}.
If \(\tau\) is onto and the \(L_i\) are finite locally free,
then \(P\) is locally free by (13). Lift its basis locally.
The resulting splitting makes \(\ker\tau\) a direct summand,
so its formation commutes with any base change. To test
\(\operatorname{im}D=\ker\tau\), apply Nakayama to the finite
cokernel of \(D:V\to\ker\tau\). This justifies the reduction
without assuming that images commute with arbitrary base change.

For comparison take \(L_1=L_2=\mathbb Z\) and \(b_1=b_2=0\)
in (13). The map sends \((r,a,b,m)\) to \((r,2m)\).
Modulo \(2\) the last basis vector enters the kernel.
The old image has second summand \(2\mathbb Z\), whose tensor
with \(\mathbb F_2\) is one-dimensional, while the new image
has zero second summand. In this example surjectivity fails
before and after reduction \citep[D17-6112]{IVD80134}.

\subsection{The criterion including rank zero}
\label{iec:subsec-all-ranks}

\begin{theorem}[The exact coinvariant criterion in all finite ranks]
\label{iec:thm-all-ranks}
Let the two kernel modules \(L_i\) be finite locally free,
of arbitrary nonnegative ranks. The comparison
\(\kappa:C\to P\) of (9) is an isomorphism exactly when,
at every point \(s\) with residue characteristic two,
one of the following holds:
\begin{enumerate}
\item both fibers \(L_1(s)\) and \(L_2(s)\) have rank zero;
\item one fiber \(L_i(s)\) has rank one and its vector
 \(b_i(s)\) generates it.
\end{enumerate}
This condition is also equivalent to \(\kappa\) being
an isomorphism after every base change. The inverses on
the open sets used below are explicit and agree on overlaps.
\end{theorem}
\sourcecredit{Grothendieck's calculation is on scans~83--86
\citep{GrothCote84}. With two line kernels, arrange the
coordinates in (13) as \((m,a,b,r)\). In the convention of
\citep[Theorem~46.1, p.~223]{Hua2026}, which proves this
case, the first row is \((2,b_2,b_1,0)\) and the second
picks out \(r\). ChatGPT Pro gives the
rank-zero example and the criterion in all finite ranks
\citep[P11, R44--47 and R51]{IVSA02Product158}
\citep[C01 and D17-6111]{IVD80134}.
For the source wording see \ref{iec:sf-all-ranks}.}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{iec:proof-all-ranks}
We first give three local inverse constructions.
On the open set where \(2\) is invertible, put
\[
 g_i=e_i-\tfrac12 i_i(b_i).
\]
Then \(\sigma_i(g_i)=g_i\), and \(\sigma_i\) acts by
minus the identity on \(L_i\). The tensor decomposition
relative to these origins has two fixed summands
\(\mathcal O(g_1\otimes g_2)\) and \(K\), and two
mixed summands on which \(D\) is minus multiplication
by \(2\). Hence its quotient has the inverse
coordinate maps
\[
 C\longleftrightarrow\mathcal O\oplus K,\qquad
 [r(g_1\otimes g_2)+a\otimes g_2+g_1\otimes b+m]
       \longmapsto(r,m),
\]
\[
 (r,m)\longmapsto[r(g_1\otimes g_2)+m].
 \tag{16}
\]
The mixed summands are precisely removed because
their multiplication by \(-2\) is an automorphism,
with inverse multiplication by \(-1/2\).
Write \(w=\tau(g_1,g_2)\), so \(\psi_P(w)=1\).
In these coordinates the comparison and its inverse are
\[
 (r,m)\longmapsto rw+2j(m),\qquad
 rw+j(z)\longmapsto(r,z/2).
 \tag{17}
\]
The first formula follows from \(\tau|_K=2j\);
the two composites are the identity.

Next work on an open set where \(L_1=\mathcal O b_1\),
so the actual vector \(b_1\) is a line frame. Define
\[
 H\bigl(re+j(b_1\otimes l)\bigr)
       =r[e_1\otimes e_2]+[e_1\otimes i_2(l)] .
 \tag{18}
\]
The coordinate \(l\) is uniquely determined by the
frame \(b_1\), so this is a linear map \(P\to C\).
Formula (13) gives \(\kappa H=\mathrm{id}_P\).
To verify the other composite, the relations (14) give
\[
 [i_1(b_1)\otimes i_2(l)]
       =2[e_1\otimes i_2(l)]
 \tag{19}
\]
by evaluating \(D\) on \(e_1\otimes i_2(l)\).
Evaluating it on \(e_1\otimes e_2\) and then using
(19) at \(l=b_2\) gives
\[
 [i_1(b_1)\otimes e_2]=[e_1\otimes i_2(b_2)].
 \tag{20}
\]
Every tensor has the unique form
\[
 r(e_1\otimes e_2)
   +s(i_1b_1\otimes e_2)+e_1\otimes i_2(l)
   +i_1b_1\otimes i_2(m).
\]
Relations (19)--(20) turn its class into
\[
 r[e_1\otimes e_2]
       +[e_1\otimes i_2(sb_2+l+2m)] .
\]
This is exactly \(H\kappa\) of its class, by (13).
Thus (18) is the inverse over this entire open set,
including its points where \(2\) is a zero divisor.
For \(L_2=\mathcal O b_2\), the actual inverse is
\[
 re+j(l\otimes b_2)\longmapsto
 r[e_1\otimes e_2]+[i_1(l)\otimes e_2];
 \tag{21}
\]
the tensor flip carries (18)--(20) and their inverses
to this formula. Finally, on a locus where both
kernels have rank zero, \(\psi_i:E_i\to\mathcal O\)
are isomorphisms, and both \(C\) and \(P\) are
\(\mathcal O\). The comparison sends
\([e_1\otimes e_2]\) to \(e\), with the reverse
assignment as inverse.

The stated fiber condition makes these open sets
cover \(S\). Indeed rank zero and rank one loci
for a finite locally free module are open. At a
characteristic-two point with rank one and nonzero
\(b_i(s)\), a local frame expresses \(b_i\) by a
scalar outside the maximal ideal; it is a unit
on a neighborhood. All remaining points are in
the open set where \(2\) is invertible.
Each displayed map is a two-sided inverse to the
same intrinsic \(\kappa\). Two such local inverses
agree on their overlap, since
\(H_1=H_1\kappa H_2=H_2\).
They therefore glue to a global inverse. This
proves sufficiency by actual maps.

We prove necessity on a residue field \(k\) of
characteristic two. The origin class \(b_i\) is
independent of origin in that fiber. Formula (8) gives
\[
 \operatorname{coker}\kappa
   =(L_1/kb_1)\otimes_k(L_2/kb_2).
 \tag{22}
\]
For two nonzero vector spaces this tensor product
is nonzero: choose nonzero vectors \(v_i\), choose
linear functionals taking \(v_i\) to \(1\), and
apply their tensor to \(v_1\otimes v_2\).
Thus surjectivity requires one quotient in (22)
to be zero. When both \(L_i\) have positive rank,
this says that one is the line generated by its
nonzero \(b_i\), exactly the stated condition.

It remains to examine the rank-zero alternatives.
For \(L_1=0\), we have \(E_1=k\) with identity
involution, \(K=0\), \(P=k\), and
\[
 C=k\oplus(L_2/kb_2),\qquad
 \kappa(r,\bar l)=r.
 \tag{23}
\]
Indeed \(\sigma_2-\mathrm{id}\) has image \(kb_2\)
inside \(L_2\), and (13) is the quotient onto the
first coordinate. Its inverse exists exactly for
\(L_2=kb_2\): this is rank zero for \(L_2=0\),
or rank one with \(b_2\) a frame. The other
rank-zero case is the tensor-flipped version
of (23). This proves every necessary alternative.
The formation of \(C,P,\kappa\) commutes with
residue-field base change by the preceding proposition,
so necessity applies to a global isomorphism.

The literal criterion that one \(b_i\) generate
its kernel also regards the zero vector as a
generator of the zero module. It therefore includes
\[
 k=\mathbb F_2,\qquad L_1=0,\quad L_2=k,\quad
 b_1=b_2=0.
\]
Here (23) is the projection \(k^2\to k\),
with nonzero kernel \(0\oplus k\); both input
involutions are identity. This is the explicit
counterexample to that unqualified formulation.
Finally a global isomorphism remains one after
every base change, and the converse includes
the identity base change. The already proved
commutation of \(C,P,\kappa\) identifies those
pulled-back maps with the recomputed comparisons.
\end{proof}

\subsection{All targets, duality and the integral base-change example}
\label{iec:subsec-hom-dual}

\begin{proposition}[The Hom comparison and its exact universal scope]
\label{iec:prop-universal-hom}
For the finite locally free kernel objects in the preceding
theorem, the following properties are equivalent:
the stated all-ranks fiber condition; \(\kappa:C\to P\)
being an isomorphism; and the map
\[
 \operatorname{Hom}(P,M)
 \longrightarrow
 \operatorname{Hom}(E_1\otimes E_2,M)^{\sigma_1\otimes\sigma_2},
 \qquad h\longmapsto h\tau
 \tag{24}
\]
being bijective for every module sheaf \(M\).
They are also equivalent to the dual comparison, as a
map of sheaves, being an isomorphism after every
base change \(T\to S\), with target \(\mathcal O_T\).
The maps and their inverses are the ones in the proof.

The dual comparison over the single base has a concrete
larger scope. For
\[
 \begin{gathered}
 R=\mathbb Z[X],\qquad
 A_1=R[u_1]/(u_1^2+Xu_1),\qquad A_2=R[u_2]/(u_2^2),\\
 B=R[U]/(U^2),\qquad
 D=(2u_1+X)u_2 ,
 \end{gathered} \tag{25}
\]
the homomorphism \(B\to(A_1\otimes A_2)^{\sigma_1\otimes\sigma_2}\),
\(U\mapsto D\), is an isomorphism with the explicit inverse
below. After \(R\to\mathbb F_2\), \(X\mapsto0\), its
recomputed map has kernel \(\mathbb F_2U\), image
the constants, and a three-dimensional cokernel.
\end{proposition}
\sourcecredit{Scan~87 of cote~84 distinguishes the
universal Hom comparison and the base-change qualification
for the dual comparison. The exact integral product,
tensor map and kernel are already proved in
Propositions~\ref{qap:prop-integral-product}
and~\ref{qap:prop-invariant-algebra}. For example (25) see \citep[corollary to Theorem~46.1,
part~3, pp.~223--224]{Hua2026}. We give the target-wise inverse
comparison and compute the specialization. The source scope and
its inherited rank-zero qualification are recorded in
\ref{iec:sf-universal-hom}.}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{iec:proof-universal-hom}
An invariant linear map \(f:V\to M\) kills
\((\sigma_1\otimes\sigma_2-\mathrm{id})(V)\).
Its unique descended map is
\[
 \bar f:C\to M,\qquad [v]\longmapsto f(v),
\]
and its inverse construction is precomposition with
the quotient \(V\to C\). Thus (24) is exactly
precomposition with \(\kappa\), under these inverse
identifications. For invertible \(\kappa\), the inverse
to (24) sends \(f\) to \(\bar f\,\kappa^{-1}\).
The two composites fix \(h\) and \(f\), respectively.

Conversely suppose (24) is bijective for every \(M\).
At \(M=C\), its surjectivity gives a map \(a:P\to C\)
with \(a\kappa=\mathrm{id}_C\). At \(M=P\), its
injectivity applies to the two maps \(\kappa a\)
and \(\mathrm{id}_P\), since both composites with
\(\kappa\) equal \(\kappa\). It follows that
\(\kappa a=\mathrm{id}_P\). Thus \(a\) is an
actual inverse. The argument works with sheaf
module maps, and also locally for internal Hom
sheaves. The preceding theorem now gives the
equivalence with its fiber condition.

The same inverse proves every dual comparison
after base change under that condition.
For the converse, specialize the proposed universal
dual comparison to every residue-field base change
\(\operatorname{Spec}k(s)\to S\). The vector spaces
there are finite-dimensional: \(V,P\) are finite
locally free before pullback and \(C\) is a quotient
of \(V\). The invariant dual is \(C^\vee\) by the
preceding quotient identification. The dual map is
therefore \(\kappa^\vee:P^\vee\to C^\vee\).
Its invertibility implies invertibility of
\(\kappa\): the inverse is the dual of its inverse,
conjugated by the evaluation isomorphisms with the
biduals. On a basis the inverse evaluation map is
the sum of the dual-basis coefficients. Thus the
residue-field comparisons are isomorphisms, and
the necessity computation (22)--(23) gives the
stated fiber condition. Its explicit local
inverses then prove the global assertion.

We identify the map in (25) with this dual
comparison, including the intervening morphisms.
Take \(E_i=A_i^\vee\) and the quadratic extension
description of Theorem~\ref{aqe:thm-four-groupoids}.
For a general local relation \(u_i^2+b_i u_i+c_i=0\),
the dual basis \(e_i,\ell_i\) has retraction
\[
 \pi_i(re_i+s\ell_i)=(b_i r+2s)\ell_i .
\]
Its involution is the dual of
\(u_i\mapsto-b_i-u_i\). The inverse-dual equivalence
and its product comparison in
Theorem~\ref{aqe:thm-quadratic-coherence}
identify \(P^\vee\) with the integral product
algebra. The evaluation isomorphism
\[
 A_1\otimes A_2\longrightarrow(E_1\otimes E_2)^\vee,
 \quad a_1\otimes a_2\longmapsto
       (x_1\otimes x_2\mapsto x_1(a_1)x_2(a_2))
 \tag{26}
\]
has inverse given by the four coefficients in the
dual tensor bases. Taking the transpose of (13)
under (26) sends
\[
 1\longmapsto1,\qquad
 U\longmapsto2u_1u_2+b_2u_1+b_1u_2.
 \tag{27}
\]
Thus it is precisely the already proved integral
algebra-to-tensor map. For (25), (27) is \(U\mapsto D\).
This provides the exact link between the module
Hom comparison and the stated algebra example.

Here is the complete invariant calculation for this
example. Put \(z=u_1u_2\). The tensor algebra is free
on \(1,u_1,u_2,z\), and its simultaneous involution is
\[
 u_1\longmapsto-X-u_1,\qquad
 u_2\longmapsto-u_2,\qquad z\longmapsto Xu_2+z.
\]
For \(a+pu_1+qu_2+rz\), the fixed equations are
\[
 pX=0,\qquad 2p=0,\qquad 2q=rX .
 \tag{28}
\]
The integral domain \(R\) gives \(p=0\).
Reducing the last equation modulo \(2\) gives
\(\bar rX=0\) in the domain \(\mathbb F_2[X]\),
so \(r=2s\) for a unique \(s\in R\).
Equation (28) then gives \(q=sX\), using
injectivity of multiplication by \(2\) in \(R\).
Consequently every invariant has the unique form
\[
 a+sD=a+sXu_2+2sz.
\]
The inverse to (25) is
\[
 a+sD\longmapsto a+sU.
 \tag{29}
\]
Both composites fix these coordinates.
The identity \(D^2=0\) follows directly from
\(u_2^2=0\), so these inverse maps preserve the
algebra products. This proves the claimed
isomorphism over \(R\).

After \(R\to k=\mathbb F_2\), \(X\mapsto0\),
the two involutions become identity. The target
invariants are the entire algebra
\[
 k[u_1,u_2]/(u_1^2,u_2^2),
\]
with basis \(1,u_1,u_2,z\). The recomputed product
map sends \(U\) to \(D=0\); hence its kernel is
\(kU\), its image \(k\), and its cokernel has
basis the classes of \(u_1,u_2,z\).
Equivalently, the natural base-change map
\[
 (R\oplus RD)\otimes_Rk
       \longrightarrow
       (A_1\otimes_RA_2\otimes_Rk)^{\sigma_1\otimes\sigma_2}
\]
sends the abstract \(D\)-basis vector to zero.
Its domain has basis \(1,D\) before that map;
the displayed map and its kernel explain exactly
how the single-base isomorphism fails to give
the universal dual property.
Already over \(R\), formula (8) gives
\[
 \operatorname{coker}\tau
   \simeq R/(2,X)\otimes_R R/(2)
   \simeq R/(2,X)\simeq\mathbb F_2.
\]
The inverse to the middle tensor comparison sends
the class of \(a\) to \([a]\otimes[1]\);
the forward map sends \([a]\otimes[b]\) to \([ab]\).
These maps are inverse on the tensor generators.
The last isomorphism evaluates a polynomial at \(X=0\)
and reduces its constant coefficient modulo \(2\);
its inverse takes a residue class to its constant class.
This nonzero cokernel shows directly that the
original \(\kappa\) is not surjective even though
its dual comparison (25) is an isomorphism.
\end{proof}
\subsection{Source readings and comparisons}
\subsubsection*{The inverse-extension criterion}
\label{iec:sf-invertible}
The source is cote~84, scans~79--87, with the invertibility margin on scan~80
\citep{GrothCote84}.
Page~80 states the line and residual-frame conditions.
It uses kernel-first unit coordinates
\[
 q(u,\lambda)=\lambda,\qquad
 \pi(u,\lambda)=\lambda+\chi u,\qquad
 T=(-1,\chi).
\]
The inverse coordinate maps
\[
 (u,\lambda)\longmapsto(\lambda,u),\qquad
 (r,l)\longmapsto(l,r)
\]
carry these formulas to the quotient-first unit in
Theorem~\ref{iec:thm-invertible}. They also give
the exact comparison to the previously proved
unit and inverse-unit maps. The parenthesis in
the margin containing an extra scalar factor
is treated separately below.

In the affine proof \citep[Theorem~46.4(4), p.~231]{Hua2026},
the putative inverse may have quotient \(M'\). The product
isomorphism identifies \(R\otimes M'\) with \(R\). Evaluating
its row equation at a preimage \(1\otimes m'\) of \(1\)
gives (4) with \(b_M=b'(m')\).
Conversely, for a line module \(L\) write
\(1=\sum_i\gamma_i(x_i)\), using
\(L^\vee\otimes L\simeq R\). Generation modulo \(\chi\)
gives \(x_i=r_i b+\chi y_i\), hence
\(\beta=\sum_i r_i\gamma_i\) takes \(b\) to
\(1-\chi\sum_i\gamma_i(y_i)\).
Thus this choice satisfies
\(\beta(b)=1+\chi c\). In our quotient-first
notation put \(d=-c\); then \(\beta(b)+\chi d=1\),
and the product-to-unit map is
\[
 (r,w)\longmapsto(r,w-dr),
 \qquad (r,z)\longmapsto(r,z+dr)
\]
for its inverse. These displayed substitutions
give the exact comparison with that AI-produced affine proof.
Our theorem supplies the global inverse descent for possibly nonsplit extensions, using
the earlier complete product coherence. That global proof
is credited to GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\subsubsection*{Grothendieck: the tensor cokernel and the simultaneous involution}
\label{iec:sf-tensor-cokernel}
Scan~82 checks partial
conjugation and hence simultaneous conjugation
of the product, and scan~83 computes the
cokernel and its surjectivity test
\citep{GrothCote84}.
The argument takes \(x_i\) in the \(i\)-th input,
hence has target \(E_1*E_2\). The independent reading
records a repeated second index in the pair on~82 and
\(E_1*E_1\) at the start of~83
\citep[K84-06, S1--S2]{IVK84135}. The French and English
texts of record give \(E_1*E_2\) there. The tensor identity
fixes the types in either reading. Proposition~\ref{iec:prop-tensor-cokernel}
uses the previously proved tensor-pushout product,
gives both quotient inverses, and prints its
whole coordinate matrix and origin transitions.
The original assertion is known and cited above; the expanded transition and base-change proof is given here.

In the split coordinates of scan~81, the
boxed ordered pair \((2u,0)\) is the map
\(i\pi:E\to E\). The retraction has target \(L\)
and value \(2u\); its exact comparison with
the pair is the inclusion \(i(u)=(u,0)\).
The coordinate transposition above carries
this to our \((r,l)\) convention. Physical~84
has an uncertain sign glyph on the scalar
summand; the fixed-splitting definition gives
the actual operator \(+1\) on that summand.
We keep the glyph uncertainty and use the
proved operator, without declaring an
unambiguous source misprint at that location.

The question about frames on~84 and the one about splittings
on~90 both admit a Zariski local answer. Trivialize the line
and lift \(1\) locally along the surjective augmentation.
The margin of~84 mentions the kernel in the text of record.
The second reading leaves the name of the construction open
\citep[K84-06, P3 and Q1]{IVK84135}.
The \hyperref[iec:par-kernel-change]{base-change argument}
above gives the precise hypotheses for the kernel.

\subsubsection*{Grothendieck: the all-ranks boundary of the coinvariant criterion}
\label{iec:sf-all-ranks}
The source is scans~83--86 \citep{GrothCote84}.
Page~83 proves the cokernel test for surjectivity.
The calculation on~85 gives the three families
of involution differences. The proof on~86
first assumes an invertible first kernel
generated by its distinguished vector.
The concluding proposition is stated for
locally free kernels of finite type, with
no visible positive-rank qualification.
Its alternative that one residual vector
generate its kernel includes a zero kernel.

Theorem~\ref{iec:thm-all-ranks} retains this
literal source scope and computes its failure:
\[
 k=\mathbb F_2,\quad L_1=0,\quad L_2=k,\quad
 b_1=b_2=0,\qquad
 \kappa:k\oplus k\longrightarrow k,\quad(r,l)\longmapsto r.
\]
Both involutions are identity, so the coinvariant
relation image is zero. The nonzero vector
\((0,1)\) lies in the displayed kernel. The
exact corrected criterion permits both ranks
zero, or a rank-one kernel generated by its
vector at each characteristic-two point.
The proof gives all local inverses and their
overlap identity; an equality of ranks is
not substituted for those inverse maps.

In characteristic two with \(L_1\) a line framed by \(b_1\),
the three families in (14) give the rank calculation on~86.
They contain \(K\), and modulo \(K\) the extra vector has
component \(-b_1\) in \(L_1\). Projection onto that coordinate
splits its span. Thus for \(L_2\) of rank \(n\) the image is
a direct summand of rank \(n+1\)
\citep[C01]{IVD80134}. Formula (18) gives an inverse even
before reduction.

The plural ending on~84 and the doubled conditional on~85
have no effect on the criterion. The last mixed sign in the
characteristic-two list on~85 gives the same residue with
either sign. The finite locally free hypothesis on~86 agrees
with the text of record, although the second reading leaves
part of its wording uncertain \citep[K84-06, S3--S5 and M3]{IVK84135}.
The first intermediate sign on~85 remains unclear.
The repeated
tensor index in the definition on~86 is
treated separately below. Neither local
reading issue changes the explicit rank-zero
counterexample to the final assertion.

\subsubsection*{Grothendieck: the universal Hom and dual quantifiers}
\label{iec:sf-universal-hom}
Scan~87 states the Hom
comparison for every target module, and gives
the dual converse with persistence after
every base change
\citep{GrothCote84}.
We retain both quantifiers. Its inherited
unqualified rank-zero criterion has the
counterexample just printed; the corrected
criterion is the one used in
Proposition~\ref{iec:prop-universal-hom}.
The inverse on invariant maps and the
two-target converse using \(M=C\) and \(M=P\)
are written in that proof.

The integral example uses exactly the earlier
quadratic product and tensor homomorphism
through their displayed evaluation-dual maps:
\[
 R=\mathbb Z[X],\qquad U\longmapsto(2u_1+X)u_2.
\]
The proved invariant inverse sends
\(a+s(2u_1+X)u_2\) to \(a+sU\).
After \(X\mapsto0\) and reduction modulo \(2\),
the recomputed homomorphism kills \(U\);
its kernel and three missing target basis
classes are explicitly calculated. The
natural map from the base change of the
old invariant module is also printed, so
the comparison concerns actual morphisms,
with their exact domains and targets.

\begin{correction}[the extra factor in the invertibility margin]
\label{iec:sf-margin-factor}
The transcriptions of the margin on scan~80 in \citep[K84-05, S5]{IVK84135} and by Claude Opus~5.5 on folio~79 support the reading \(T=2\chi x-b\)
in its parenthesis. Restoring the kernel
inclusion \(i\), the actual complementary
identity is
\[
 T=\chi x-i(b),\qquad b=\pi(x),\qquad\psi(x)=1.
\]
It is the exact specialization of
Proposition~\ref{chi:prop-complementary-splittings}.
The two right sides differ by \(\chi x\),
whose image under \(\psi\) is \(\chi\).
For a direct integral witness, take
\[
 R=\mathbb Z,\quad\chi=1,\quad
 E=\mathbb Z\oplus\mathbb Z,\quad
 \psi(r,l)=r,\quad \pi(r,l)=r+l,\quad x=(1,0).
\]
Here \(b=1\), \(i(b)=(0,1)\), and
the complementary lift is \(T=(1,-1)\)
with \(\psi(T)=1\). The extra-factor
expression is \((2,-1)\), with quotient
\(2\). On \(V(\chi)\) both expressions give \(-\bar b\), so the
residual test itself is unaffected.

A separate, overwritten line in the margin appears to compare
\(L^{\otimes2}\) with \(2L^{\otimes2}+b\cdot L\).
For a line and a chosen origin, tensoring the equality
\(L=\chi L+\mathcal O b\) by \(L\) gives the equivalent test
\[
 L^{\otimes2}=\chi L^{\otimes2}+b\cdot L,\qquad
 b\cdot L=\operatorname{im}(u\mapsto b\otimes u).
\]
Tensoring back by \(L^\vee\) proves the converse.
The coefficient \(2\) works at the specialization
\(\chi=2\) announced below the note. For \(\chi=5\) and
\(b=2\) on the free integral line it would give only
\(2\mathbb Z\) on the right, although the object has an inverse
(p.~\pageref{iec:par-inverse-example}). The scope of the
overwritten line and the following fragments on the dual
remain uncertain.
\end{correction}

\begin{correction}[the repeated tensor factor in the definition of the generator]
\label{iec:sf-tensor-index}
The original definition of \(\xi\) on scan~86 supports the reading
with \(x_2\otimes x_2\) subtracted.
The typed generator used by the calculation is
\[
 \xi=(\sigma_1\otimes\sigma_2-\mathrm{id})(x_1\otimes x_2)
    =\sigma_1(x_1)\otimes\sigma_2(x_2)-x_1\otimes x_2.
\]
This is the actual operator in (14) of
Proposition~\ref{iec:prop-tensor-cokernel}.
The first tensor factor lies in \(E_1\)
and the second in \(E_2\).
Even with the two modules identified, the
repeated-factor expression can change its value.
Take \(k=\mathbb F_2\), \(E_1=E_2=ke\oplus k\ell\),
with \(\psi(e)=1,\psi(\ell)=0\), and set
\[
 b_1=\ell,\quad b_2=0,\quad
 x_1=e,\quad x_2=e+\ell .
\]
Then \(\sigma_1(e)=e+\ell\),
\(\sigma_1(\ell)=\ell\), and \(\sigma_2=\mathrm{id}\).
The typed difference is
\(\ell\otimes(e+\ell)\), whose
\(\ell\otimes e\) coefficient is \(1\).
The repeated-factor expression is
\((e+\ell)\otimes(e+\ell)-(e+\ell)\otimes(e+\ell)=0\).
This proves the local correction while
retaining the separate rank-zero finding.
\end{correction}

\section{Admissible quadratic forms and the product of covers}
\label{aqp:section}

Two quadratic covers give a third. There are two ways to ask
whether this construction behaves like a product of two-sheeted
coverings. When is the resulting cover itself étale? When is the
map from the pair to its product a double cover? For the first
question both inputs must be étale. For the second, one at each
point suffices and is necessary. A quotient by simultaneous
conjugation can still exist when both answers are negative.

The calculation of \citet[scans~87--93]{GrothCote84} starts with
a product of extensions. We check the polynomial identity requested
on scan~92 and compare the two maps with those on
scans~139--144 of \citet{GrothCote83}.

\subsection{The zero-parameter pushout}
\label{aqp:case-zero-torsors}
We first specialize Theorem~\ref{chi:thm-product-functors} to
\(\chi=0\). Write
\[
 0\longrightarrow L_i\xrightarrow{a_i}E_i
   \xrightarrow{q_i}\mathcal O\longrightarrow0,
 \qquad
 \pi_i=b_iq_i,\qquad
 J=L_1\otimes L_2 .
\]
Here \(b_i\) is a section of \(L_i\). In the notation of
scan~87 it is \(-T_i\), since \(a_i\pi_i+T_iq_i=0\) with \(T_i\)
viewed in \(E_i\). The construction is local on the base and
glues for arbitrary \(L_i\)
\citep[scans~87--89]{GrothCote84}
\citep[CL-SA02-750 and D17-6130]{IVD80134}.
There is an isomorphism
\[
 \Phi:(E_1\otimes E_2)/J
       \longrightarrow E_1\times_{\mathcal O}E_2,
 \qquad
 [x\otimes y]\longmapsto
       \bigl(q_2(y)x,q_1(x)y\bigr).
\]
To specify its inverse, choose \(q_i(x_i)=1\). A pair in the fiber product
has a unique expression
\((r x_1+a_1u_1,r x_2+a_2u_2)\). We send it to
\[
 [\,r x_1\otimes x_2+
       a_1u_1\otimes x_2+x_1\otimes a_2u_2\,].
\]
The two composites are the identity: on a tensor
\((r_1x_1+a_1u_1)\otimes(r_2x_2+a_2u_2)\), their difference from the
original tensor is its \(a_1u_1\otimes a_2u_2\) term, which is zero in
the quotient. On the displayed pair the two projections give precisely
its two entries. Thus the inverse is independent of the chosen lifts.

Put \(P_i=q_i^{-1}(1)\). On the kernel of this fiber-product row the
pushout map is
\[
 h:L_1\oplus L_2\longrightarrow J,\qquad
 h(u_1,u_2)=u_1\otimes b_2+b_1\otimes u_2 .
\]
Consequently the product torsor is
\[
 (P_1\times P_2)\mathbin{\times^{L_1\oplus L_2}}J.
\]
We use the relation
\([p+u,j]=[p,j+h(u)]\). Its exact comparison with the extension-product
torsor is
\[
 [(p_1,p_2),j]\longmapsto \tau(p_1,p_2)+a_P(j).
\]
It is well defined because the already proved tensor formula at
\(\chi=0\) gives
\(\tau(p_1+a_1u_1,p_2+a_2u_2)
=\tau(p_1,p_2)+a_P h(u_1,u_2)\).
Relative to a chosen pair \(p^0=(p_1^0,p_2^0)\), its inverse sends
\(\tau(p^0)+a_P(j)\) to \([p^0,j]\). Changing \(p^0\) changes \(j\)
by the negative of \(h\) of the same translation, so the inverse glues.
For compatible row maps \(\beta_i\) with quotient maps multiplication
by \(f_i\), the fiber-product map is
\[
 (e_1,e_2)\longmapsto
       (f_2\beta_1(e_1),f_1\beta_2(e_2)).
\]
Its two quotients both equal \(f_1f_2q\), and applying \(\Phi\) to
\(\beta_1\otimes\beta_2\) gives precisely this pair. This proves the
full linear naturality square. On the unit-fiber torsors we use
quotient-identity row maps; their maps on \(P_i\) and on the kernel
give the displayed torsor square, whose inverse is the same local
formula. General quotient maps are retained in the linear square,
without asserting that they preserve the unit fibers. Tensoring the
defining quotients gives the same formulas after arbitrary pullback,
as in the cited theorem.

\subsection{The integral quadratic formula}

We now take \(\chi=2\), and assume that \(L\) is an invertible module.
For an exact row
\[
 0\longrightarrow L\xrightarrow{a}E
   \xrightarrow{q}\mathcal O\longrightarrow0
 \quad\text{with}\quad \pi a=2\operatorname{id}_L,
\]
an admissible quadratic form means a homogeneous quadratic polynomial
law \(Q:E\to L^{\otimes2}\) with
\[
 Q(a u)=u^2,\qquad
 B_Q(y,a u)=\pi(y)u,\qquad
 B_Q(y,z)=Q(y+z)-Q(y)-Q(z).
\]
Products of line-valued sections in this section use the canonical
shuffle
\[
 (l_1\otimes l_1')\otimes(l_2\otimes l_2')
 \longmapsto(l_1\otimes l_2)\otimes(l_1'\otimes l_2')
\]
from \(L_1^{\otimes2}\otimes L_2^{\otimes2}\) to
\((L_1\otimes L_2)^{\otimes2}\). Its inverse groups the first and
third factors, and the second and fourth factors, respectively.
The two composites fix every pure tensor and hence every section.
The polynomial-law convention makes the identities valid on every
scalar extension, including rings with two elements.

The two augmentation factors below come from the marginal formula
on scan~90. The polarization condition comes from the fixed trace
in the margin of scan~89. Both are needed to read the assertion
on the entire module
\citep[scans~89--92]{GrothCote84}
\citep[K84-06]{IVK84135}
\citep[CL-SA02-750--751, D17-6114 and MP-SA02-317]{IVD80134}.

\begin{theorem}[Admissible forms and their integral product]
\label{aqp:thm-admissible-product}
The sheaf of admissible forms on the fixed retracted row is a torsor
under \(L^{\otimes2}\), with action
\[
 (h,Q)\longmapsto Q+hq^2 .
\]
For \(q(x)=1\), put \(b=\pi(x)\). Its complete local parametrization is
\[
 Q(r x+a u)=u^2+rbu+r^2c,\qquad c\in L^{\otimes2}.
\]
Replacing \(x\) by \(x+a v\) sends
\[
 b\longmapsto b+2v,\qquad
 c\longmapsto c+bv+v^2.
\]
This is a torsor of local sections; a global admissible form is not
asserted to exist.

For two such rows and specified admissible forms \(Q_i\), let
\(P=E_1*E_2\) be the product of
Theorem~\ref{chi:thm-product-functors}, with kernel
\(J=L_1\otimes L_2\), quotient \(q_P\), retraction \(\Pi\),
and tensor map \(\tau\).
There is a unique admissible form \(Q:P\to J^{\otimes2}\) such that
\begin{align}
 Q\bigl(\tau(y_1,y_2)\bigr)
  ={}&q_2(y_2)^2Q_1(y_1)\delta_2
       +q_1(y_1)^2Q_2(y_2)\delta_1 \notag\\
     &+4Q_1(y_1)Q_2(y_2),
 \label{aqp:eq-homogenized}
\end{align}
where \(\delta_i=b_i^2-4c_i\).
At the product origin \(z=\tau(x_1,x_2)\), its coefficients are
\[
 b=b_1b_2,\qquad
 c=c_1b_2^2+c_2b_1^2-4c_1c_2,\qquad
 Q(rz+a_Pu)=u^2+rbu+r^2c .
\]
Its discriminant is \(\delta_1\delta_2\).
The construction commutes with compatible row isomorphisms preserving
the forms, and with arbitrary base change.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{aqp:proof-admissible-product}
Choose a local lift \(x\) of one and a frame of \(L\).
The restriction to \(L\) supplies the coefficient of \(u^2\);
the prescribed polarization supplies the coefficient \(b\) of \(ru\).
The remaining coefficient is \(c=Q(x)\). Conversely, the displayed
polynomial has those restrictions and polarization, so every \(c\)
gives an admissible form. Substituting
\(x'=x+a v\) gives \(b'=b+2v\) and
\(c'=c+bv+v^2\). For two forms, their difference therefore has the
unique expression \(hq^2\), where \(h\) is independent of the chosen
lift. Addition by \(h\), with inverse addition by \(-h\), proves
the asserted simply transitive local action. A local choice \(c=0\)
also proves local nonemptiness.

In particular, the discriminant does not depend on the origin, since
\[
 (b+2v)^2-4(c+bv+v^2)=b^2-4c .
\]
Under a frame change \(\ell\mapsto s\ell\) its coordinate is
divided by \(s^2\), as required for a section of \(L^{\otimes2}\).

We make the trace datum explicit. Multiplication gives a canonical
isomorphism
\[
 L\xrightarrow{\sim}\operatorname{Hom}(L,L^{\otimes2}),
 \qquad
 v\longmapsto(u\mapsto vu).
\]
In a frame \(\ell\), its inverse sends
\(f(\ell)=d\ell^2\) to \(d\ell\). Replacing \(\ell\) by
\(s\ell\), with \(s\) a unit, changes \(d\) to \(d/s\), so the inverse
is independent of the frame. Applying it to
\(u\mapsto B_Q(y,a u)\) defines a linear map \(\pi_Q:E\to L\);
on \(aL\) it is multiplication by two.
Proposition~\ref{chi:prop-complementary-splittings} gives the unique
section \(T_Q\) satisfying
\[
 a\pi_Q(y)+q(y)T_Q=2y .
\]
The same inverse correspondence for the prescribed \(\pi\) gives \(T\).
Thus \(\pi_Q=\pi\) is equivalent to \(T_Q=T\), with no division by two.

We also recover the source's expression inside \(\operatorname{Sym}^2E\).
The inclusion \(\operatorname{Sym}^2L\to\operatorname{Sym}^2E\)
is injective in each split chart. The quotient map
\(L^{\otimes2}\to\operatorname{Sym}^2L\) is an isomorphism:
its inverse sends \([u\otimes v]\) to \(u\otimes v\), since in a
line frame the interchange of \(u\) and \(v\) fixes their tensor.
Write \(a^{(2)}:L^{\otimes2}\to\operatorname{Sym}^2E\) for the
resulting inclusion. With \(a\) understood on line factors in the
following local expansion, put
\[
 N=x^2-a(b)x+a^{(2)}(c),\qquad T=2x-a(b).
\]
Under \(x'=x+v\), \(b'=b+2v\), \(c'=c+bv+v^2\), expansion gives
\[
 (x+v)^2-(b+2v)(x+v)+(c+bv+v^2)=x^2-bx+c .
\]
Thus \(N\) glues. For \(y=rx+u\), direct expansion gives
\[
 y^2-Tyq(y)+Nq(y)^2
   =a^{(2)}(u^2+rbu+r^2c)=a^{(2)}Q(y).
\]
Conversely, an \(N\) for which this expression lands in
\(\operatorname{Sym}^2L=L^{\otimes2}\), evaluated at \(y=x\), has
the unique form \(N=x^2-bx+c\). It therefore gives exactly the
displayed admissible form. These two substitutions are inverse, and
their generator formulas commute with pullback.

For the product, the existing tensor formula gives, for
\(y_i=r_i x_i+a_i u_i\),
\[
 \tau(y_1,y_2)=Rz+a_P U,\qquad
 R=r_1r_2,\qquad
 U=r_2u_1b_2+r_1b_1u_2+2u_1u_2 .
\]
Define \(b,c\) as in the statement and define the law on the whole
local split module by \(Q(rz+a_Pu)=u^2+rbu+r^2c\), for all \(r,u\).
Its value on the displayed tensor image is
\(Q(Rz+a_PU)=U^2+RbU+R^2c\).
We verify the required polynomial identity before gluing; no surjectivity
of \(\tau\) is used.

Put \(A_i=u_i^2+r_i b_i u_i\), so
\(Q_i(y_i)=A_i+r_i^2c_i\). Expansion of the right side of
\eqref{aqp:eq-homogenized}, followed only by addition of opposite terms,
gives
\[
 r_2^2b_2^2A_1+r_1^2b_1^2A_2+4A_1A_2+R^2c .
\]
Indeed, its terms involving \(A_1c_2\) are
\(-4r_2^2A_1c_2+4r_2^2A_1c_2\), and its terms involving
\(A_2c_1\) cancel in the same way. The remaining constant term is
\(R^2(c_1b_2^2+c_2b_1^2-4c_1c_2)\).
On the other side, direct multiplication yields
\begin{align*}
 U^2+RbU={}&r_2^2b_2^2u_1^2+r_1^2b_1^2u_2^2+4u_1^2u_2^2\\
 &+r_1r_2^2b_1b_2^2u_1
   +r_1^2r_2b_1^2b_2u_2\\
 &+4r_2b_2u_1^2u_2+4r_1b_1u_1u_2^2
   +4R b_1b_2u_1u_2 .
\end{align*}
Expanding the three terms with \(A_i\) gives exactly this expression.
This proves \eqref{aqp:eq-homogenized} integrally.

For new origins \(x_i'=x_i+a_i v_i\), the product origin is
\[
 z'=z+a_P V,\qquad
 V=v_1b_2+b_1v_2+2v_1v_2 .
\]
The retraction gives \(b'=b+2V\).
The identity just proved, evaluated at \(y_i=x_i'\), shows that the
newly computed coefficient \(c'\) is \(c+bV+V^2\).
These are precisely the changes of coefficients of the same quadratic
form on \(P\). Changing the line frames by \(s_i\) divides \(b_i,c_i\)
by \(s_i,s_i^2\), respectively; the product coefficients are divided
by \(s_1s_2,(s_1s_2)^2\). Thus the local laws glue as laws valued in
\(J^{\otimes2}\). Admissibility follows from their restriction and
polarization. Conversely, admissibility fixes \(b\), and
\eqref{aqp:eq-homogenized} at \(y_i=x_i\) fixes \(c\), proving uniqueness.

Finally,
\[
 b^2-4c
 =b_1^2b_2^2-4c_1b_2^2-4c_2b_1^2+16c_1c_2
 =(b_1^2-4c_1)(b_2^2-4c_2).
\]
By independence of the origins, this is an identity of sections
of \(J^{\otimes2}\).

For a pair of row isomorphisms \(f_i\) with kernel maps \(\alpha_i\),
quotient identity, and
\[
 \pi_i'f_i=\alpha_i\pi_i,\qquad
 Q_i'f_i=\alpha_i^{\otimes2}Q_i,
\]
the product map is the existing map
\[
 \tau(y_1,y_2)\longmapsto\tau'(f_1y_1,f_2y_2),\qquad
 a_Pj\longmapsto a_{P'}(\alpha_1\otimes\alpha_2)j .
\]
The inverse uses \(f_i^{-1}\) and \(\alpha_i^{-1}\) on the same
generators; the two composites fix them. The homogeneous identity and
uniqueness prove that it carries \(Q\) to \(Q'\) through the square of
the kernel map. Every polynomial and every displayed quotient map
commutes with scalar extension. The rows remain exact because they
are locally split. Their already proved quotient comparison maps,
and the same coefficient inverse for \(c\), prove the asserted
arbitrary-base-change compatibility.
\end{proof}

\paragraph{What fixes the two coefficients?}
\label{aqp:par-two-coefficients}
The parenthesis on scan~90 gives only the restriction to the kernel.
Take split rows with trivial lines over \(\mathbf F_2\) and
\(b_i=c_i=0\). Then \(\tau\) has coordinates \((r_1r_2,0)\).
Both \(u^2\) and \(u^2+ru\) restrict to the square on the kernel
and satisfy \eqref{aqp:eq-homogenized} on every pair, even after
scalar extension. Their polarizations against the kernel differ by
\(ru\) when the second argument is \(a_Pu\) and the first has
augmentation \(r\). Only the first has the prescribed retraction.

Even with \(b\) fixed, prescribing \(b^2-4c\) fixes only \(4c\).
Over \(\mathbf Z/4\mathbf Z\) take \(b=0\) and \(c=0,1\)
\citep[K84-06, M2]{IVK84135}
\citep[D17-6119]{IVD80134}. Evaluation at \(z\) distinguishes
the two forms. Thus one needs the value in
\eqref{aqp:eq-homogenized} at the two origins.
The dependence on these values has a useful consequence.
Changing \(Q_1\) by \(\alpha q_1^2\) changes the product by
\(\alpha\delta_2 q_P^2\), directly from the coefficient of \(c_1\).
Changing \(Q_2\) alone by \(\beta q_2^2\) adds
\(\delta_1\beta q_P^2\). Changing both introduces the additional
term \(-4\alpha\beta q_P^2\)
\citep[scan~170]{GrothCote83}.

\paragraph{A torsor with no global admissible form.}
On \(X=\mathbf P^1_{\mathbf F_2}\), take
\[
 \begin{gathered}
 L=\mathcal O(-2),\qquad E=\mathcal O(-1)^{\oplus2},\\
 a(z)=(-Yz,Xz),\qquad q(v,w)=Xv+Yw,\\
 \pi=0 .
 \end{gathered}
\]
On \(X\ne0\), the lift \(x_0=(X^{-1},0)\) splits \(q\), and
\(a(X^{-2})=(-t/X,1/X)\), where \(t=Y/X\).
For a kernel vector its coefficient along this last vector is \(Xw\).
On \(Y\ne0\), the lift is \(x_\infty=(0,Y^{-1})\), and the analogous
kernel coefficient is \(-Yv\). These maps prove exactness of the row.
Since the characteristic is two, \(\pi a=2\operatorname{id}_L\).

Put \(e_0=X^{-2}\), \(e_\infty=Y^{-2}=t^{-2}e_0\).
The origin difference is exactly
\[
 x_\infty-x_0=a(t^{-1}e_0).
\]
A global admissible form would give polynomials \(c_0(t)\) and
\(c_\infty(t^{-1})\) for its values at the two origins. Since \(b=0\),
the proved transition rule requires
\[
 t^{-4}c_\infty(t^{-1})=c_0(t)+t^{-2}.
\]
The exponents on the left are at most \(-4\), those contributed by
\(c_0\) are nonnegative, and the remaining monomial has exponent \(-2\).
Uniqueness of Laurent-polynomial coefficients proves the impossibility.
Thus the admissible-form torsor in the theorem need not have a
global section. All kernel, frame and origin maps used here are the
displayed ones.

\paragraph{Exact comparison with the quadratic-algebra product.}
In line frames the root covers of the two admissible forms have algebras
\[
 A_i=R[u_i]/(u_i^2+b_i u_i+c_i).
\]
The product form has root algebra
\[
 C=R[U]/(U^2+b_1b_2U+c),\qquad
 c=c_1b_2^2+c_2b_1^2-4c_1c_2 .
\]
Its comparison with Proposition~\ref{qap:prop-integral-product} sends
\(1\) to \(1\) and \(U\) to its named product generator; its inverse
has the same two basis values. The cover map is induced by
\[
 C\longrightarrow A_1\otimes_R A_2,\qquad
 U\longmapsto2u_1u_2+b_2u_1+b_1u_2 .
\]
The polynomial identity above sends a pair of roots to a product root,
and the cited proposition supplies precisely this algebra map.
Under \(x_i'=x_i+a_i v_i\), a root changes to \(u_i'=u_i-v_i\);
the product root changes to
\(U'=U-(v_1b_2+b_1v_2+2v_1v_2)\).
These are exactly the affine-generator substitutions of the cited
proposition, with their inverse substitutions. Line-frame changes give
the corresponding unit rescalings. Thus the local identity-basis maps
glue, identifying the covers and their maps.

\paragraph{Which root does the bilinear pairing give?}
\label{aqp:par-two-roots}
On scans~139--144 of \citet{GrothCote83} the coefficients
called \(b,b'\) are the traces \(s_i=-b_i\) of \(u_i\).
Write \(i:C\to B=A_1\otimes_R A_2\) for the displayed map.
The formula of scan~143, with \(u_i\) viewed in \(B\), is
\[
 u_1*u_2=s_2u_1+s_1u_2-2u_1u_2=i(-U).
\]
Thus the parameter \(t\) of that sheet corresponds to \(-U\) in
\(C\). Its conjugate \(s_1s_2-t=U+b_1b_2\) is the generator with
image \(u_1u_2+\bar u_1\bar u_2\) in the comparison with
\citet[Construction~3.14 and Lemma~3.23]{VoightQuadratic2016C3}.
Both have trace \(s_1s_2\) and norm \(c\). These identities hold
in the abstract product \(C\) even if \(i\) loses information
\citep[D17-4263 and D17-4265]{IVD80134}.

In fact let \(q:B\to C\) be the linear map of
Proposition~\ref{qap:prop-relative-trace}. For arbitrary
\(x=r+p u_1\), \(y=s+m u_2\) put \(T(x,y)=\overline{q(x\otimes y)}\),
using conjugation in \(C\). Its basis values give
\begin{align*}
 T(x,y)&=h-pmU,\qquad h=2rs+s_1ps+s_2rm,\\
 i(T(x,y))&=\operatorname{Tr}(y)x+\operatorname{Tr}(x)y-2xy .
\end{align*}
Evaluating the second line at a pair of algebra maps
\(\varphi,\varphi'\) gives the pairing \(T_{\varphi,\varphi'}\)
of scan~140, compatibly with base change. It takes the boundary
values \(\operatorname{Tr}(x)\) at \((x,1)\) and
\(\operatorname{Tr}(y)\) at \((1,y)\). On the affine line of
bilinear forms \(H\) with these boundary values, the other entry
\(H(u_1,u_2)\) is free. For every such form,
\[
 H(\bar x,y)=\operatorname{Tr}(x)\operatorname{Tr}(y)-H(x,y)
             =H(x,\bar y).
\]
This proves the equality asked for on scan~141. The involution
takes the free entry to its complement in \(s_1s_2\), preserving
the quadratic equation on this line. On the subscheme defined by
that equation the free entry is precisely \(t\).

Here are the trace and determinant of the value in \(C\).
Write \(S_x=2r+s_1p\), \(N_x=r^2+s_1rp+c_1p^2\) for trace and
norm, and similarly \(S_y,N_y\) using \(s,m,s_2,c_2\). Then
\begin{align*}
 \operatorname{Tr}_C T(x,y)&=2h+pm s_1s_2=S_x S_y,\\
 N_C T(x,y)&=h^2+hpm s_1s_2+p^2m^2c\\
            &=S_x^2N_y+S_y^2N_x-4N_xN_y .
\end{align*}
For the last equality use the coefficient substitution of
Proposition~\ref{qap:prop-integral-product} with generators
\(r+p u_1,s+m u_2\). Indeed the new product generator is
\(pmU-h\). The identity for its constant coefficient is polynomial
over \(\mathbf Z\). It holds with \(p,m\) invertible and hence in
the polynomial ring itself, which embeds in its localization at
\(pm\). It therefore specializes also to non-generators.
The discriminant is
\((S_x^2-4N_x)(S_y^2-4N_y)\).
The boundary calculation now gives
\(T(\bar x,y)=\overline{T(x,y)}=T(x,\bar y)\), so conjugating
both entries fixes the pairing. This proves the unrestricted
identities at the foot of scan~144.

\paragraph{The norm in numbers.}
\label{aqp:par-83-constant}
Take the example of \citet[K83-06, E139b, N140 and E144]{IVK83164},
also calculated in \citet[D17-4263]{IVD80134}. For
\((s_1,c_1)=(3,2)\) and \((s_2,c_2)=(5,6)\), choose the roots
\(z=1,z'=2\). The second equation uses \(s_2z'\) in the linear
term, as required by the second algebra. Then
\[
 t=5\cdot1+3\cdot2-2\cdot1\cdot2=7,\qquad
 s_1s_2-t=8,\qquad t(s_1s_2-t)=56.
\]
The transcribed constants \(s_1^2s_2+s_2^2s_1-4c_1c_2\) on
scan~139 and \(s_1^2c_1+s_1^2c_2-4c_1c_2\) on scan~144 yield
\(72\) and \(24\) respectively
\citep[scans~139--140, 144 and 170]{GrothCote83}
\citep[SA01-K83-01]{IVSA01164}. The cross terms on scans~140
and~170 give \(s_1^2c_2+s_2^2c_1-4c_1c_2=56\), as the norm
requires. The alternative reading \(s_1^2c_1+s_2^2c_2-4c_1c_2\)
reported by Claude Opus~5.5 on folio~143 gives \(120\).
That commentary also derives the cross terms from the quadratic
equation. For the two root identities see
\citep[\texttt{star\_root} and \texttt{twist\_root}]{IVHuaLean165}.

The shorter argument on scan~140 chooses new generators
\(u_1-\varphi(u_1)\) and \(u_2-\varphi'(u_2)\) over the ring of
the point. The two norms and the pairing at these generators
vanish. This uses the respective maps on the two algebras.

\paragraph{Twisting by an étale factor.}
\label{aqp:par-twisting}
The symmetry, associator and unit requested on scan~92
\citep{GrothCote84} are those of
Theorem~\ref{aqe:thm-quadratic-coherence}. Its unit has roots
\(0,-1\), giving the split cover. Suppose the first factor is
étale. On its two sheets write \(v,\bar v\) for the roots.
Evaluation of \(i(U)\) at \(\bar v\) gives
\[
  (2\bar v+b_1)u_2+b_2\bar v
       =-(v-\bar v)u_2+b_2\bar v .
\]
This is the isomorphism of
Proposition~\ref{etp:prop-etale-product}. Evaluation at \(v\)
gives the same formula with \(u_2\) replaced by \(\bar u_2\).
Thus the change of sheet acts on the second cover by conjugation,
which is the claimed twist
\citep[scan~143]{GrothCote83}
\citep[D17-6115]{IVD80134}. The second factor may be ramified.

\subsection{The exact flatness locus}
\label{aqp:case-flat-locus}
We retain the same map \(C\to B=A_1\otimes_R A_2\).
On \(D(\delta_1)\), Proposition~\ref{qap:prop-relative-trace} gives
\[
 F:C\otimes_R A_1\xrightarrow{\sim}B,\qquad
 c\otimes a\longmapsto i(c)(a\otimes1).
\]
For completeness, its exact inverse is already fixed by the following
values. In \(C\otimes A_1\), put
\[
 x=1\otimes u_1,\quad V=U\otimes1-b_2x,\quad
 W=(U\otimes1)x+b_1b_2x+b_2c_1 .
\]
Then
\[
 u_1\longmapsto x,\qquad
 u_2\longmapsto\frac{b_1V+2W}{\delta_1},\qquad
 u_1u_2\longmapsto\frac{-2c_1V-b_1W}{\delta_1}.
\]
The numerator matrix
\[
 M=\begin{pmatrix}b_1&2\\-2c_1&-b_1\end{pmatrix}
\]
satisfies \(M^2=\delta_1 I_2\), so its inverse is
\(\delta_1^{-1}M\).
In particular, over this open, the map of the pair to its product
is the pullback of the first étale double cover. The simultaneous
involution \(\sigma\) fixes \(i(U)\) and acts on \(u_1\) by
conjugation. Under \(F\) this is the canonical involution of the
pullback. Interchanging the indices gives the same conclusion
on \(D(\delta_2)\). Thus the relative map is finite étale of rank
two wherever at least one factor is étale. The product over the
original base, with discriminant \(\delta_1\delta_2\), is étale
exactly where both factors are
\citep[scans~142--143]{GrothCote83}
\citep[P11]{IVSA02Product158}
\citep[D17-6116]{IVD80134}.

We prove the necessity on every geometric base fiber, including
characteristic two. Over an algebraically closed field \(k\), a
nonétale quadratic polynomial has a double root \(r_i\). Translation
\(u_i=\epsilon_i+r_i\) identifies it, with inverse
\(\epsilon_i=u_i-r_i\), with \(k[\epsilon_i]/(\epsilon_i^2)\).
The induced affine-generator change
\(U'=U+2r_1r_2\) identifies the product and its tensor map with
\[
 C_k=k[U']/((U')^2),\qquad
 B_k=k[\epsilon_1,\epsilon_2]/(\epsilon_1^2,\epsilon_2^2),
 \qquad i(U')=2\epsilon_1\epsilon_2 .
\]
These substitutions have the displayed additive inverses.

The injection \((U')\hookrightarrow C_k\), after tensoring with \(B_k\),
is the map
\[
 B_k/U'B_k\longrightarrow B_k,\qquad
 [b]\longmapsto 2\epsilon_1\epsilon_2 b .
\]
Indeed, the isomorphism
\((U')\otimes_{C_k}B_k\cong B_k/U'B_k\) sends \(U'\otimes b\) to
\([b]\), with inverse \([b]\mapsto U'\otimes b\); its inverse is well
defined because \((U')^2=0\). The nonzero class of \(\epsilon_1\)
is killed. It is nonzero since \(U'B_k\) is contained in the span of
\(\epsilon_1\epsilon_2\), whereas
\(1,\epsilon_1,\epsilon_2,\epsilon_1\epsilon_2\) is a basis.
This remains true when two is zero, in which case \(U'B_k=0\).
Thus this tensor map is not injective, and \(B_k\) is not flat over
\(C_k\).

The coefficient-base-change comparison used here is the isomorphism
\[
 B\otimes_C(C\otimes_R k)\longrightarrow B\otimes_R k,\qquad
 b\otimes(c\otimes\lambda)\longmapsto bc\otimes\lambda .
\]
Its inverse sends \(b\otimes\lambda\) to
\(b\otimes(1\otimes\lambda)\); the balancing relations give both
inverse identities. Flatness is preserved under this comparison:
an injection of \(C\otimes_R k\)-modules is also an injection of
\(C\)-modules, and tensoring it with a flat \(C\)-module is injective.
Hence no base open containing such a geometric fiber can make the
cover flat.
The maximal base open on which this finite morphism is faithfully
flat is exactly \(D(\delta_1)\cup D(\delta_2)\).
On that open it is even étale of degree two. Thus the
two étaleness criteria on scan~143 of \citet{GrothCote83} and
the flatness criterion spanning scans~92--93 of
\citet{GrothCote84} agree
\citep[CL-SA02-753 and D17-4264]{IVD80134}.

\paragraph{The universal quotient on scans 142--143 of cote 83.}
\label{aqp:par-universal-quotient}
The proposition of \citet[scans~142--143]{GrothCote83} assumes
\((2,\delta_1,\delta_2)=R\). This makes \(i\) an identification
of \(C\) with \(B^\sigma\) universally over \(R\)
\citep[K83-06, A142]{IVK83164}
\citep[D17-4264]{IVD80134}. Indeed, modulo any maximal ideal
containing \(2\) one has \(\delta_i=b_i^2\), so the hypothesis is
equivalent to \((2,b_1,b_2)=R\) in
Proposition~\ref{qap:prop-invariant-algebra}.
The extra assertion of local freeness of rank two, also recorded by Claude Opus~5.5 on folios~141--142, needs the
stronger condition \((\delta_1,\delta_2)=R\). Over \(\mathbf Q\)
with both inputs dual numbers the first ideal is the unit ideal,
yet multiplication by \(U\) in \(B\) has rank one. On \(C^2\) it
would have rank two.

For the universal categorical quotient in schemes
\citep[Tag~048L]{Stacks}, one must also allow base change
\emph{on the quotient}. Let \(C'\) be any \(C\)-algebra and write
\(B'=B\otimes_C C'\). The equality \(C'=(B')^\sigma\) can be
checked on the three opens in the hypothesis. On \(D(2)\) the
\(C\)-linear projection \((1+\sigma)/2\) onto \(C\) remains a
projection onto \(C'\), and fixes every invariant. On
\(D(\delta_1)\), the comparison \(F\) identifies \(B'\) with
\(C'\otimes_R A_1\) and its involution with conjugation in the
second factor. For \(a+d u_1\) to be fixed requires
\(d(2u_1+b_1)=0\). The element \(2u_1+b_1\) has square \(\delta_1\),
a unit, so \(d=0\). The same proof works on \(D(\delta_2)\).

The base-changed map is finite, closed and surjective. The points
of each fiber form one orbit
\citep[Tags~01WM, 00GQ and 0BRI]{Stacks}. Indeed, for primes over
the same prime of the invariant ring, incomparability and prime
avoidance would otherwise give an element of the first prime in
neither conjugate of the second. Its product with its conjugate
would belong to just one of the contractions. Now let an invariant
map to a scheme be given. An affine neighborhood of the common
image of a fiber pulls back to an open containing that fiber.
Remove the closed image of the complement and shrink to an affine
neighborhood downstairs. On this neighborhood the map factors
uniquely by the equality of invariant rings. Two factorizations
agree on points by surjectivity and on functions in common affine
charts by injectivity of \(C'\to B'\). They therefore glue, also
over a nonaffine base change. This proves universality in schemes.
The argument uses no assertion of flatness on \(D(2)\).
\subsection{Source readings and comparisons}
\subsubsection*{The zero-parameter pushout and the typed trace condition}
\label{aqp:sf-zero-and-trace}
Cote~84, scans~87--89, folios~86--88, specializes the extension
product to zero parameter. Its constant map is \(-T\).
Scan~88 identifies the intermediate extension
with the fiber product of the two rows, and its last display gives
\((u_1,u_2)\mapsto u_1b_2+b_1u_2\). Scan~89 calls the resulting torsor
the torsor induced by this homomorphism
\citep{GrothCote84}.
The inverse maps on p.~\pageref{aqp:case-zero-torsors} identify this
construction with the already proved quotient product.
The first row on folio~87 in the transcription by Claude Opus~5.5 has \(L_1\otimes L_2\) on the left.
Its fiber product description and subsequent diagram require
\(L_1\times L_2=L_1\oplus L_2\) there. The tensor product
is the kernel in the row obtained by pushout.

The slanted margin on scan~89 then returns to a
two-trivialized extension with invertible kernel and an admissible
quadratic form. One transcription reads \(T_Q=Q\). Claude Opus~5.5 leaves the last sign on folio~88 unresolved. The left side is a section of \(E\)
and \(Q\) is a quadratic law. The condition required by the
following expression is \(T_Q=T\)
\citep[K84-06, S6]{IVK84135}
\citep[D17-6125]{IVD80134}.
The canonical multiplication isomorphism
\(L\cong\operatorname{Hom}(L,L^{\otimes2})\), its inverse, and the
complementary-section correspondence in
Proof~\ref{aqp:proof-admissible-product} give the exact repair:
\[
 B_Q(y,a u)=\pi(y)u
 \quad\Longleftrightarrow\quad
 \pi_Q=\pi
 \quad\Longleftrightarrow\quad T_Q=T.
\]
The same calculation proves the source's local coefficient torsor
assertion. The explicit two-chart example over
\(\mathbf P^1_{\mathbf F_2}\) proves that a global section need not
exist. The source's expression inside \(\operatorname{Sym}^2E\)
is recovered by the inverse formula \(N=x^2-bx+c\), with its full
origin substitution printed in the proof.

\subsubsection*{The integral substitution left to be checked}
\label{aqp:sf-integral-product}
Scan~90, folio~89, gives the product formula on affine
sections. Its slanted addition gives the homogeneous version
with both squared augmentations. Read the coefficients as
\(c_i=Q_i(x_i)\in\Gamma L_i^{\otimes2}\).
The first occurrence drops the index on \(Q\) and the second
appears as an equality with the entire module of sections
\citep[D17-6126]{IVD80134}. The parenthesis on the restriction
to the kernel needs the margin of scan~89 for uniqueness
(p.~\pageref{aqp:par-two-coefficients}).
Scan~91 computes the product discriminant. On scan~92 one
reading qualifies the division by four as heuristic. The explicit
request to verify the substitution remains clear
\citep[scans~90--92]{GrothCote84}
\citep[K84-06, P5]{IVK84135}.
Thus its source status is a sketched proof, with that computation
still requested. Equation~\eqref{aqp:eq-homogenized} and its complete
coefficient expansion supply the computation without dividing by
four. The origin-change identities prove that the local construction
glues. Its identity-basis comparison and inverse identify the
resulting cover with the existing integral algebra product of
Proposition~\ref{qap:prop-integral-product}. For the choice of
conjugate root in cote~83 see p.~\pageref{aqp:par-two-roots}.

\subsubsection*{The author's deleted characteristic restriction}
\label{aqp:sf-flat-locus}
The sentence on faithful flatness runs from the foot of
scan~92 to the first two lines of scan~93
\citep[folios~91--92]{GrothCote84}. The transcription of folio~92 by Claude Opus~5.5 marks the entire page as cancelled.
We read the long diagonals as cancelling the calculation beginning
below these lines. Within the sentence, the qualification
restricting the points to characteristic two is struck out,
and the conjunction joining the two nonétale conditions is
underlined. Thus the exception is simultaneous failure of
étaleness in any characteristic
\citep[K84-06, P7]{IVK84135}. The good-open
isomorphisms on p.~\pageref{aqp:case-flat-locus} are exactly those of
Proposition~\ref{qap:prop-relative-trace}. The remaining calculation
identifies the two double-root fibers and the failed tensor map,
including its nonzero kernel class. The relation to the quotient
assertion in cote~83 is explained on
p.~\pageref{aqp:par-universal-quotient}.

\paragraph{The restart on scan 94.}
\label{aqp:sf-sign}
In the abandoned calculation the kernel inside the algebra and
the sign of the trace term need care. The next leaf starts afresh
\citep[scans~93--94]{GrothCote84}
\citep[D17-6127--6128]{IVD80134}. It gives
\(L^\vee=\ker(x_0:\mathcal A\to\mathcal O)\) and
\(\langle u,b\rangle=-\operatorname{Tr}(u)\) for \(u\in L^\vee\).
Thus the middle term in the norm of \(\lambda+u\) is
\(-\lambda\langle u,b\rangle\), irrespective of the overwritten
sign and positive annotation on the preceding leaf. The characteristic
equation in the algebra is
\[
 u^2+\langle u,b\rangle u+\langle u^{\otimes2},c\rangle=0 .
\]
Keep the factor \(u\) following the first pairing, absent in the transcription of folio~93 by Claude Opus~5.5. The equation
is characteristic even when \(u\) fails to generate the algebra
and the polynomial need not be minimal. Compare
Theorem~\ref{aqe:thm-four-groupoids}.

\subsubsection*{The literal unions and the unselected geometrical repair}
\label{arc:sf-literal-unions}
Cote~71, scan~3, printed page~2, displays the three unprimed
cyclic union equalities beside the primed arc and double-primed interior
notations
\citep{GrothCote71}.
The sheet's literal equalities are kept as written.
The diagonal-subset bijection on
p.~\pageref{arc:case-literal-unions} proves their exact consequence.
No intended Jordan decomposition is selected by the
literal set equations, so the geometrical reconstruction remains
undecided.

The integral substitution, corrections of types and inverse-map
calculations are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.
The comparison of the two root conventions, the test of uniqueness
with the trace omitted and the argument for arbitrary base change
on the quotient are by GPT-6.3 Astra (OpenAI), effort Ultra.
\section{Two quadratic subalgebras and the line of twists}
\label{tw:sec-pair}

Why does the same quadratic equation occur in a product of
commutative algebras and in a test for a quaternion algebra to
be Azumaya? In the first problem it cuts out a double cover.
In the second, its roots are precisely the parameters where the
four-dimensional algebra degenerates. The parameter is the
trace of an ordered product.

We use the notation of \citet[scans~81--85, 93 and 127--138]{GrothCote83}.
In particular \(b,b'\) now denote traces. The coordinate calculation
also appears in the interpretation by Claude Opus~5.5 and the Lean proofs in \citep{IVHuaLean165}. We give the maps
on the underlying modules. This will explain both the signs in
the diagram on scan~136 and a necessary qualification on its
first arrow \citep[D17-4257--4261 and MP-D17-2046]{IVD80134}.
For the return from the numerical expression on scans~113 and~121
to the modules on scans~127--128 and~137, see
\S\ref{tw:sub-torsors}. The intervening scan~129 is a cancelled
typescript, PU~52, on order, mystery, liberty and the place of
chaos. Its question belongs to that text. We leave the fragment
with the typescript, apart from the argument about the five
coefficients \citep[scan~129]{IVK83164}
\citep[D17-4250 and D17-4266]{IVD80134}.

\subsection{The multiplication table}
\label{tw:sub-table}
Let \(H,H'\) be quadratic algebras over \(R\). Work locally in
bases \(1,u\) and \(1,v\) with
\[
 u^2=bu-c,\qquad v^2=b'v-c'.
\]
For \(t\in R\) impose one further relation
\begin{equation}
 vu=(t-bb')+b'u+bv-uv.
 \label{tw:eq-reverse}
\end{equation}
The resulting associative algebra \(M(t)\) has basis \(1,u,v,w\)
with \(w=uv\). Its multiplication is
\[
\begin{array}{c|ccc}
 &u&v&w\\ \hline
 u&bu-c&w&bw-cv\\
 v&t-bb'+b'u+bv-w&b'v-c'&-bc'+c'u+tv\\
 w&-b'c+tu+cv&b'w-c'u&tw-cc'
\end{array}
\]
as on scan~93 \citep{GrothCote83}
\citep[D17-4231--4232]{IVD80134}.
Indeed, reducing \(u^2,v^2,vu\) decreases word length or,
at fixed length, the number of inversions with \(v\) preceding
\(u\). Disjoint reductions commute. The two reductions of a cube
agree. Reducing the middle pair first in \(vuu,vvu\) gives
\[
 (vu)u=b(vu)-cv,\qquad v(vu)=b'(vu)-c'u
\]
after substitution of \eqref{tw:eq-reverse}, just as when the
square is reduced first. These exhaust the overlaps. Induction
on length and inversions now gives a unique reduced linear
combination, independent of the reductions. In particular a defining relation, multiplied on either side by
arbitrary words, reduces to zero.
Thus the four irreducible words are independent in the quotient.
Multiplying once more gives the table. This verifies the table
without presupposing a matrix realization.

Reversal of words with \(u\mapsto b-u,\ v\mapsto b'-v\) preserves
the relations and is involutive. It sends \(w\) to \(t-w\).
For \(a=x+yu+zv+dw\), write \(T(a)=a+\bar a\) and
\(N(a)=a\bar a\), identifying scalars with \(R\). The table gives
\begin{align}
 T(a)&=2x+by+b'z+td,\notag\\
 N(a)&=x^2+cy^2+c'z^2+cc'd^2+bxy+b'xz\notag\\
 &\quad + t xd+(bb'-t)yz+b'cyd+bc'zd .
 \label{tw:eq-norm}
\end{align}
In particular \(N(aa')=aN(a')\bar a=N(a)N(a')\), and
\(a^2-T(a)a+N(a)1=0\). The right side zero agrees with (2$'$)
on scan~81. The initial (2) has a \(1\) there. Likewise
\eqref{tw:eq-reverse} gives \(vu\equiv-uv\) modulo the first
three basis elements, as the words on scan~82 indicate
\citep[K83-03, S01--02]{IVK83165}.

\paragraph{Recovering the relation from trace and norm.}
\label{tw:par-polar}
Suppose more generally that scalars embed in a unital associative
algebra with a linear trace \(T\), \(T(1)=2\), and a multiplicative
quadratic norm \(N\) satisfying this Cayley--Hamilton identity.
If \(P_N\) denotes its polar form, polarization at \(1\) gives
\(P_N(1,y)=T(y)\). Polarizing multiplicativity in the right
factor gives \(P_N(a,ay)=N(a)T(y)\).
Apply this last formula to \(a=1+x\) and subtract its instances
at \(1,x\). This yields
\[
 T(xy)+P_N(x,y)=T(x)T(y).
\]
Thus \(T(xy)=T(yx)\), even in characteristic two. Polarizing Cayley--Hamilton
at \(u,v\) gives \eqref{tw:eq-reverse} with \(t=T(uv)\).
The displayed table now proves that \(1,u,v,uv\) span a
subalgebra, allowing relations among them. For the marginal
observation on scan~82, expansion shows that the relation for
all \(u,v\) is equivalent to
\(\overline{uv}=\bar v\bar u\) for \(\bar x=T(x)1-x\).
The normalization \(T(1)=2\) gives \(\bar{\bar x}=x\).

\subsection{Which data determine the algebra?}
\label{tw:sub-torsors}
First forget multiplication on \(P=H\otimes_R H'\). Here \(P\)
denotes a module and \(B\) denotes its rank-three submodule
generated by the two factors, as on scans~127--128 and~135
\citep{GrothCote83}. Put \(L=H/R,\ L'=H'/R,\ D=L\otimes L'\).
There is an exact sequence
\[
 0\longrightarrow B=(H\oplus H')/R(1,-1)
 \longrightarrow P\longrightarrow D\longrightarrow0.
\]
The first map is induced by \((a,a')\mapsto a\otimes1+1\otimes a'\).
In the chosen frames its image has basis \(1,u,v\), and \(u\otimes v\)
projects to a basis of \(D\). This also explains the limitation
of the additive description on scan~85. A formula on sums gives
no value at the fourth basis vector
\citep[K83-03, M08]{IVK83165}
\citep[D17-4239]{IVD80134}. The inclusions
\(H,H'\to B\to P\) are forced by the maps, independently of
the reading of the inner strokes of the diagram on scan~128.
We leave those strokes and the small mark following \(A\) in
the discussion of pairs on scan~113 undecided
\citep[K83-05]{IVK83165}.

The two traces agree on scalars and define \(T_B\) on \(B\).
Each factor already has its multiplication determined by the
norm and the unit. Indeed polarization at \(1\) recovers the
trace, and the trace and norm of a local generator give its monic
equation. Replacing the generator by \(a u+r\) gives trace
\(ab+2r\) and norm \(a^2c+abr+r^2\), just as for multiplication
in the recovered algebra.

A \emph{twist} in Grothendieck's terminology on scan~136 is
a linear form \(T_P\) extending \(T_B\) to \(P\). The corresponding
bilinear form on \(H\times H'\) has the trace boundary values on
p.~\pageref{aqp:par-two-roots}. The space of twists is an affine
line with translations \(D^\vee\). On our chart the free coordinate
is \(t=T_P(u\otimes v)\).

\paragraph{The five spaces of forms.}
\label{tw:par-five}
The diagram on scans~131--136 can be read in both directions
\citep{GrothCote83}
\citep[K83-06, W133a--b and W136]{IVK83164}.
Use \(\psi\) here for a polar form and \(\varphi\) for its
complement in \(T_B\otimes T_B\). The roles of these letters
vary between the displays. With the usual factor data on \(H,H'\),
the five entries corresponding to \(t\) are as follows.
\begin{enumerate}
\item On \(P\) take the quadratic form \eqref{tw:eq-norm},
with \(w=u\otimes v\). On pure tensors its value is
\(N_H(a)N_{H'}(a')\), by the ordered product in \(M(t)\).
\item On \(B\) set \(d=0\) in that formula. The only coefficient
left free by the two restrictions is \(bb'-t\) on \(yz\).
\item Polarize on \(B\). The free value is
\(\psi(u,v)=bb'-t\), so this step is reversible even in
characteristic two.
\item Pass to \(\varphi=T_B\otimes T_B-\psi\). The free value
is now \(\varphi(u,v)=t\).
\item Restrict \(\varphi\) to \(H\times H'\) and linearize on
\(P\). The result is \(T_P\). It also equals \(P_N(1,-)\)
computed directly from the first entry.
\end{enumerate}

To see that the list exhausts the first space, consider a quadratic
form on \(P\), with values in any module, vanishing on pure tensors.
Testing the four basis tensors and sums sharing either factor
leaves only the coefficients of \(xd\) and \(yz\). Testing
\((1+u)\otimes(1+v)\) makes them opposite. Thus the form is a
linear function of the determinant
\(P\simeq\operatorname{Hom}(H^\vee,H')\to\det H\otimes\det H'=D\),
whose coordinate is \(xd-yz\).
In particular \(t\mapsto t+\lambda\) adds
\(\lambda(xd-yz)\) on \(P\), adds \(-\lambda yz\) on \(B\),
and changes \(\psi(u,v),\varphi(u,v)\) by \(-\lambda,+\lambda\),
respectively. These are precisely the transported translation
actions. All five maps and their inverses glue, since the maps
are intrinsic and are inverse locally. This supplies the
equivariance requested on scan~134.

\paragraph{The sixth space and the order of multiplication.}
\label{tw:par-order}
For norm-preserving algebra embeddings \(i:H\to A,\ j:H'\to A\)
into an algebra with the trace and norm above, scan~130 takes
\(f(a\otimes a')=i(a)j(a')\). The restrictions of this map recover
the embeddings. Conversely, imposing just the two restrictions
on a linear map leaves \(f(u\otimes v)\) free. Even the norm on
a pure tensor can then fail to be the product of the norms.
For instance on the split factors \(R\times R\) take both maps
to be the diagonal embedding in \(M_2(R)\) and both generators
to be the idempotent \((1,0)\). A linear extension sending their
tensor to the identity has norm one there, whereas the product
of their norms is zero over any nonzero base.

On \(P\) itself impose the ordered equation
\[
 (a\otimes1)(1\otimes a')=a\otimes a'.
\]
Among algebra structures inducing the given multiplications,
traces and norms on the factors and the preceding identities, this gives exactly one
structure for each twist. Existence is the table, and uniqueness
follows from \eqref{tw:eq-reverse} and the ordered basis.
Uniqueness also glues the multiplications. The opposite algebra
shows why this qualification matters
\citep[D17-4259--4261]{IVD80134}. In \(M_2(\mathbf Q)\) take
\(u=E_{12},v=E_{21}\). The four elements \(1,u,v,uv\) form a
basis. Identify \(u\otimes v\) with \(E_{11}\) by this basis.
Ordinary and opposite multiplication have the same trace and
norm and agree on each quadratic factor. The ordered product is
\(E_{11}\) for one and \(E_{22}\) for the other. The coordinate
realization in \citep[\texttt{realise\_mulM}]{IVHuaLean165}
uses the actual product in the fourth place. That is exactly the
choice needed here.

\subsection{The exceptional parameters}
\label{tw:sub-azumaya}
Return to the question on scans~95, 99--100 and~137--138
\citep{GrothCote83}. Set
\[
 Q(t)=t^2-bb't+b^2c'+b'^2c-4cc',\qquad
 \delta=b^2-4c,\quad \delta'=b'^2-4c'.
\]
The Azumaya locus of \(M(t)\) is the open set where \(Q\)
is invertible.
The equation \(Q=0\) gives the double cover of the base already
encountered on p.~\pageref{aqp:par-two-roots}. Here it is the
zero scheme of a divided discriminant. We specify the scheme
structure because the determinant of the full trace pairing
will instead give its square.

\paragraph{The sign and the target.}
\label{tw:par-line}
For the ternary norm on \(B\) the polar matrix is
\[
 \begin{pmatrix}
 2&b&b'\\
 b&2c&bb'-t\\
 b'&bb'-t&2c'
 \end{pmatrix}.
\]
The divided discriminant, obtained by halving its determinant
as a polynomial over \(\mathbf Z\), is
\[
 4cc'+bb'(bb'-t)-(bb'-t)^2-cb'^2-c'b^2=-Q(t).
\]
Compare \citet[Proposition~3.1 and (3.2), p.~9]{IVVoightRings},
\citep[\texttt{deltaPB\_eq}]{IVHuaLean165} and
\S\ref{db:sec-groups}. Thus the positive square as leading part
on scan~138 corresponds to \(Q\), with the opposite sign from
the divided discriminant on scans~95 and~99
\citep[K83-04, M99-delta]{IVK83165}.
If \(u\) and \(v\) are replaced by \(au+r\) and \(a'v+r'\)
with \(a,a'\) units, the free entry becomes
\[
 t_{\rm new}=aa't+ab r'+a'b'r+2rr'.
\]
The ternary frame changes by determinant \(aa'\), so
\(Q_{\rm new}(t_{\rm new})=(aa')^2 Q(t)\).
The translation line is \(D^\vee\), but the value line for this
polynomial is \((D^\vee)^{\otimes2}\), as on scan~137. We keep
the single inverse at the end of scan~144 as a separate reading.
If the same polynomial is meant there, the square is required
\citep[K83-06, W144]{IVK83164}
\citep[D17-4267]{IVD80134}.

Over the target coordinate \(y\) the source is
\(R[y,t]/(Q(t)-y)\), free with basis \(1,t\). This proves
finiteness, flatness and surjectivity of degree two. In the zero
fiber, \(t=-U\) in the convention of
Proposition~\ref{qap:prop-integral-product}. The affine line of
twists is recovered as the line of linear functionals on
\(R[t]/Q\) taking \(1\) to \(1\). Such a functional is specified
by its value on \(t\), and the displayed affine transition is
the transition of that value. Multiplicative functionals cut out
the original zero fiber. There
\((2t-bb')^2=\delta\delta'\), so this double cover is étale
exactly where \(\delta\delta'\) is a unit. The condition \(Q(t)=0\)
matters in this identity. In the cancelled inference on scan~92
take \(b=b'=1,\ c=c'=0,\ t=1/2\) over \(\mathbf Q\).
Then \(2t-bb'=0\) even though \(\delta\delta'=1\)
\citep[D17-4237 and D17-4262]{IVD80134}.

\paragraph{The rank-four calculation.}
\label{tw:par-gram}
The table gives the Gram matrix of \((a,a')\mapsto T(aa')\)
in the ordered basis
\[
 G=\begin{pmatrix}
 2&b&b'&t\\
 b&b^2-2c&t&bt-b'c\\
 b'&t&b'^2-2c'&b't-bc'\\
 t&bt-b'c&b't-bc'&t^2-2cc'
 \end{pmatrix}.
\]
The last entry uses \(w^2=tw-cc'\) and \(T(1)=2\).
Expansion gives determinant \(-2Q\) on the first three indices
and \(-Q^2\) on all four. Hence retaining \(t^2-cc'\) in the
last position, as transcribed on scan~93, would give
\(-Q^2-2cc'Q\). The separate matrix there for products of traces
is the outer product of \((2,b,b')\) with itself
\citep[K83-03, S07--08 and M03, M06]{IVK83165}
\citep[D17-4238]{IVD80134}. In characteristic two the ternary
trace determinant vanishes identically. The full determinant
still detects the unit condition.

There is also a direct comparison with the commutator
discriminant of \citet[(3.3) and the end of \S4]{IVVoightRings}.
The trilinear form \(T([a,a']a'')\) is alternating by cyclicity
of the trace, and vanishes on scalars in any position. Its ideal
of values is therefore generated by \(T([u,v]w)\).
Here \(T(w^2)=t^2-2cc'\), whereas
\(T(vuw)=T(u^2v^2)=bb't-b^2c'-b'^2c+2cc'\).
Their difference is \(Q\), as observed by Claude Opus~5.5 on folio~98.

\paragraph{The Azumaya criterion.}
\label{tw:par-criterion}
The sufficiency argument breaks off on scan~100. We give the
matrix proof of \citep[\texttt{MAlg.sandwich\_gram} and
\texttt{MAlg.isAzumaya\_iff}]{IVHuaLean165}, also checked in
\citet[D17-4235]{IVD80134}. For the free faithful module \(M=M(t)\)
the condition is that the natural map
\[
 S:M\otimes_R M^{\rm op}\longrightarrow\operatorname{End}_R(M),
 \qquad a\otimes b_0\longmapsto (x\mapsto axb_0)
\]
be an isomorphism. The trace on endomorphisms gives
\[
 \operatorname{tr}(x\mapsto axb_0)=T(a)T(b_0).
\]
Indeed, in each of the two arguments take \(1,u,v,w\) in turn.
Summing the coefficients of \(1,u,v,w\) in their respective
images by the table gives the four rows \(2h,bh,b'h,th\),
where \(h=(2,b,b',t)\). For example \(x\mapsto uxv\) has
diagonal entries \(0,0,0,bb'\). Bilinearity gives the claim.

The trace pairing on endomorphisms pairs \(E_{ij}\) with
\(E_{ji}\). Its matrix \(J\) exchanges six pairs of indices,
so \(\det J=1\). Composing two images under \(S\) gives left
multiplication by the product of the left factors and right
multiplication by the reversed product of the right factors.
The last trace formula and symmetry of \(G\) thus give
\[
 S^{\mathsf T}JS=G\otimes G,\qquad
 (\det S)^2=(\det G)^8=Q^{16}.
\]
Consequently \(S\) is invertible exactly when \(Q\) is a unit.

Here is why this gives the étale-local matrix condition used in
Theorem~\ref{azc:thm-cover} \citep[Tag~0A2J]{StacksAzumaya0A2JC7}.
For matrices the map \(S\) is invertible by the matrix units,
and this descends. Conversely suppose \(S\) is invertible.
On each geometric fiber a two-sided ideal is stable under every
linear endomorphism, so the algebra is simple. We can choose a
nonscalar element with separable characteristic polynomial there.
Indeed \(T(x)^2-4N(x)\) is nonzero as a polynomial. In
characteristic two this follows from \(T(1\cdot -)\ne0\) by
invertibility of \(G\). Otherwise vanishing would force the polar
form of \(N\) to have rank at most one, whereas its matrix is
the pairing \(G\) composed with conjugation in the second slot.
The geometric field is infinite.

The choice can be made over the separable closure by the same
argument. Lift the finitely many coordinates étale locally and
split the monic polynomial there, shrinking so its roots
\(\alpha,\beta\) have invertible difference. Cayley--Hamilton
makes \(e=(x-\beta)/(\alpha-\beta)\) an idempotent, neither zero
nor one on the chosen fiber. On that fiber both \(Me\) and
\(M(1-e)\) are faithful by simplicity and hence have dimension
at least two. Their dimensions sum to four. Thus \(Me\) is
locally free of rank two near the point, and the action
\(M\to\operatorname{End}(Me)\) is an isomorphism there, since
it is injective between spaces of dimension four on the fiber.

No invertibility of either input discriminant enters the proof.
For \(b=b'=c=c'=0\) it gives precisely \(t\) invertible.
In this case scan~98 realizes the algebra by
\(u=E_{12},v=tE_{21}\), since \(uv=tE_{11}\) completes
the basis together with \(1,u,v\).

For the intrinsic version on scan~99 take a locally free
rank-four algebra with the trace, norm and identities of
p.~\pageref{tw:par-polar}, and quadratic subalgebras with these
induced data. Assume their sum is a rank-three subbundle.
Use also the insertion excluding containment in a rank-three
subalgebra on every geometric fiber
\citep[scans~99--100, 121--124]{GrothCote83}
\citep[K83-04 and K83-05]{IVK83165}.
Indeed, if \(uv\) lay in the sum on a fiber, the table would
make the sum a subalgebra. Thus \(1,u,v,uv\) form a basis on
each fiber and hence locally on the base. This reduces the
criterion to the calculation above. The distinction is already
visible for the two subalgebras spanned respectively by \(1,E_{11}\)
and \(1,E_{12}\) in \(M_2(\mathbf Q)\). Their sum is upper
triangular and \(Q=0\), although the ambient algebra is Azumaya.

\subsection{Three subalgebras in the commutative tensor product}
\label{tw:sub-three}
Now give \(P=H\otimes H'\) its ordinary commutative multiplication.
This change of algebra is essential. On scan~146 the third generator
is \(w=u*v=b'u+bv-2uv\). Assume \((2,b,b')=R\), so
\(H''=R+Rw\) is the copy of the quadratic product fixed by
simultaneous conjugation
(Proposition~\ref{qap:prop-invariant-algebra}).
There are two different basis tests
\citep[scans~145--146]{GrothCote83}
\citep[K83-07, S146 and U146]{IVK83165}
\citep[D17-4271]{IVD80134}. Relative to \(1,u,v,uv\),
\[
 \det(1,u,v,w)=-2,\qquad
 \det(1,u,w,uw)=-(b^2-4c).
\]
The first follows from the last coefficient of \(w\).
For the second use
\(uw=-b'c+bb'u+2cv-buv\).
Since \(u,w\) satisfy monic quadratic equations, the second list
spans precisely the algebra they generate. Thus \(H,H''\)
generate \(P\) exactly when \(H\) is étale. Interchanging the
factors gives the other test. The three lines modulo \(R\)
give a direct sum decomposition of \(P/R\) exactly when \(2\)
is invertible.

There is a similar distinction for fixed rings. Conjugate only
the second factor. An element \(a+dv\) with \(a,d\in H\) is
fixed if and only if \(2d=b'd=0\). Thus the fixed ring equals
\(H\) universally if \((2,b')=R\), and a residue field at a
maximal ideal containing \(2,b'\) proves necessity for universal
equality. The direct test for \(r+sw\in H\) is \(2s=bs=0\). Likewise
\(r+sw\in H'\) requires \(2s=b's=0\). These follow by comparing
coefficients of \(u,v,uv\), and \(H\cap H'=R\).

In the example on scan~146 take \(u^2=u,\ v^2=0\).
Then \(w=v-2uv\) and \(v^2=w^2=vw=0\).
The last line continues at the top of scan~145. The algebra
generated by \(v,w\) is \(R+Rv+2Ruv\), of rank three over
a field of characteristic different from two. In characteristic
two \(w=v\), so the last two subalgebras coincide. This is
also the qualification needed for the pairwise intersections
in the reading of folio~145 by Claude Opus~5.5.

\paragraph{The square-zero example.}
\label{tw:par-square-zero}
Drop the hypothesis \((2,b,b')=R\) and take
\(H=R\oplus L,\ H'=R\oplus L'\) with both ideals of
square zero. Then \(H''=R\oplus D\) as an abstract algebra,
with \(D^2=0\). Its map to \(P\) sends the nilpotent generator
to \(-2uv\), by the formula for \(w\). Accordingly, in these
coordinates two characters with square-zero values \(\xi,\eta\)
give \(-2\xi\eta\). The bare tensor on scan~145 and the map on
scan~147 differ by this factor. At two the entire nilpotent line
can disappear in the image
\citep[scans~145, 147]{GrothCote83}
\citep[D17-4272]{IVD80134}.

The marginal generalization is transparent for equations
\(u^2=q,\ v^2=q'\). One gets \(w^2=4qq'\).
Where two is invertible, \(w/(-2)\) gives the product parameter
with square \(qq'\). Globally one can then subtract half the trace
to split off the trace-zero line. Multiplication on that line
takes values in \(R\) by Cayley--Hamilton, so the line and this
quadratic form recover the algebra. The rescaling cannot simply
be omitted at two. Over \(\mathbf F_2(s)\), for instance,
\(q=s,\ q'=1\) give the dual numbers for the product, while
\(Z^2-s\) defines a field.

Finally the product of a quadratic cover with itself is étale
exactly when the cover is étale. In that case the square is
canonically split \citep[Lemma~3.21]{VoightQuadratic2016C3}.
Indeed the two orbits of ordered pairs after étale splitting
are the diagonal and its complement. Both are distinguished
without ordering the sheets. For square-zero inputs the square
instead has nilpotent line \(L^{\otimes2}\).

\subsection{The missing condition on a multilinear form}
\label{tw:sub-many}
Scan~148 asks for associativity without an étaleness hypothesis
at two, and then for the quadratic condition on a trilinear
form. The first question is answered by
\citet[Lemma~3.16, Corollary~3.20 and Theorem~3.27]{VoightQuadratic2016C3}
on isomorphism classes and by
Theorem~\ref{aqe:thm-quadratic-coherence} on the maps.
For the second use the coefficients in
Proposition~\ref{tqp:prop-triple-invariants}. They give the
following direct reading of the question
\citep[scans~148, 156--157]{GrothCote83}
\citep[K83-07, S148 and R156]{IVK83165}
\citep[D17-4273 and D17-4277]{IVD80134}.

Require a multilinear form \(F\) on a nonempty finite family of
quadratic algebras to give the product of the other traces
whenever any one entry is \(1\). In the three-factor table the
first condition is repeated. We use the cyclic completion
\(F(x_1,x_2,1)=T_1(x_1)T_2(x_2)\) for the third.
Choose bases \(1,u_i\), and write \(s_i=T_i(u_i)\),
\(n_i=N_i(u_i)\). The boundary conditions agree where several
entries are \(1\), since \(T_i(1)=2\). They specify all basis
values except \(z=F(u_1,\ldots,u_m)\). With \(S=\prod_i s_i\),
require
\begin{equation}
 z^2-Sz+K=0,\qquad
 K=\sum_{\varnothing\ne J\subseteq\{1,\ldots,m\}}
 (-4)^{|J|-1}\prod_{i\in J}n_i\prod_{i\notin J}s_i^2 .
 \label{tw:eq-many}
\end{equation}
For three factors this is exactly the equation for \(W\) in the
cited proposition. For two it is \(Q(z)=0\).
Grouping the subsets by whether they contain the last index
gives \(K_m=s_m^2K_{m-1}+S_{m-1}^2n_m-4K_{m-1}n_m\).
Thus the constant is the iterated binary constant in every
characteristic.

Here is the change-of-basis check needed to pass from a polynomial
in a coordinate to a condition on \(F\). For \(u_i'=a_i u_i+r_i\)
put \(A=\prod_i a_i\). Multilinearity and the boundary values give
\[
 z'=Az+h,\qquad h=\sum_{J\ne\varnothing}
 2^{|J|-1}\prod_{i\in J}r_i\prod_{i\notin J}a_i s_i.
\]
Indeed each additional \(1\) after the first contributes a two.
The new trace product is \(AS+2h\).
The identity \(S^2-4K=\prod_i(s_i^2-4n_i)\) follows by expansion.
With \(n_i'=a_i^2n_i+a_i r_i s_i+r_i^2\) it gives
\(K'=A^2K+ASh+h^2\), first over the integral polynomial ring
where one may cancel four, and then over every ring by specialization.
Thus the equation transforms by \(A^2\). The change on \(z\)
is also the iterated binary transition, by expanding \(h\) at
the last index. This identifies the solution scheme with the
product independently of frames and parentheses. The empty
product is the split unit.

To compare with the tensor image, take characters with values in
a common commutative \(R\)-algebra, sending \(u_i\) to \(x_i\).
Use the root pairing of p.~\pageref{aqp:par-two-roots}. The value is
\[
 z=\sum_{J\ne\varnothing}(-2)^{|J|-1}
      \prod_{i\in J}x_i\prod_{i\notin J}s_i.
\]
This follows by iterating \(s'x+sx'-2xx'\) with the accumulated
trace \(S\). Equivalently, sum the tensors with \(x_i\) in an
odd number of slots and \(s_i-x_i\) in the rest. Expanding, a
fixed nonempty set \(J\) of variable slots receives the same
sign \((-1)^{|J|-1}\) from each of its \(2^{|J|-1}\) odd
subsets. These are the two formulas of scans~156--157 as read by Claude Opus~5.5. For \(m\geq2\) in characteristic
two with all \(s_i=0\), every value of this expression is zero.
In particular even the span of the values misses a nonzero
tensor of translation lines. This explains the caution in the
margin on scan~157. The free coefficient of the abstract
multilinear form remains available before imposing
\eqref{tw:eq-many}, just as the coefficient in
\S\ref{eup:sec-archival-product} must be retained separately.

\chapter{Quaternion algebras and quadratic spectra}
\label{ch:quadratic-spectra}
\section{Voight's quaternion--conic correspondence with all its maps}
\label{qcc:sec-comparison}

The comparison considered here is the classical correspondence between
quaternion algebras and conics.  Its precise human source is
Voight~\cite[Theorem~5.2.5, Corollary~5.5.2 and
Theorem~5.6.8]{VoightQuaternion2021}. We supply those arrows, the
orientation convention, and both inverse constructions.  This makes
the comparison usable without attributing a quaternion construction
to the manuscript's computations with quadratic algebras.

Throughout this section \(k\) is a field of characteristic different
from \(2\).  For a quadratic form \(q\) write
\[
 g_q(x,y)=\frac{q(x+y)-q(x)-q(y)}2.
\]
An \emph{oriented ternary form} is a three-dimensional quadratic space
\((V,q)\), with \(g_q\) nondegenerate, together with a linear
isomorphism \(\omega:\bigwedge^3V\to k\) satisfying
\begin{equation}
 \omega(e_1,e_2,e_3)^2
   =\det\bigl(g_q(e_i,e_j)\bigr).
 \label{qcc:eq-volume}
\end{equation}
The equation is independent of the basis: a basis change multiplies
both sides by the square of its determinant.  An arrow between such
objects preserves \(q\) and \(\omega\).

A \emph{projective similarity} from \((V,q)\) to \((V',q')\) is a class
of pairs \((f,c)\), with \(f:V\to V'\) invertible and
\(q'(f(x))=c q(x)\), under
\[
 (f,c)\sim(\lambda f,\lambda^2c),\qquad \lambda\in k^\times.
\]
Composition is induced by \((f',c')\circ(f,c)=(f'f,c'c)\).
The conic associated to \(q\) is the closed subscheme
\(C(q)=V(q)\subset\mathbb P(V)\).  Conics here are smooth projective
plane curves of degree two; their arrows may equivalently be taken
to be projective isomorphisms or abstract \(k\)-isomorphisms, as proved
below.

\begin{theorem}[Quaternion algebras, orientations and conics]
\label{qcc:thm-equivalence}
The following four groupoids are equivalent: quaternion \(k\)-algebras
with algebra isomorphisms; oriented ternary forms; nondegenerate
ternary forms with projective similarities; and smooth plane conics.
For a quaternion algebra \(B\), the maps to these groupoids are
\[
 \begin{aligned}
 B&\longmapsto
 \bigl(B^0,\operatorname{nrd}|_{B^0},\omega_B\bigr)
 \longmapsto \bigl(B^0,\operatorname{nrd}|_{B^0}\bigr)\\
 &\longmapsto V(\operatorname{nrd}|_{B^0}),
 \qquad B^0=\ker(\operatorname{trd}).
 \end{aligned}
\]
Here, putting \(x\times y=(xy-yx)/2\),
\begin{equation}
 \omega_B(x,y,z)=g_q(x\times y,z).
 \label{qcc:eq-quaternion-volume}
\end{equation}
The inverse construction from an oriented form has underlying space
\(k\oplus V\) and multiplication
\begin{equation}
 (a,x)(b,y)
   =\bigl(ab-g_q(x,y),\,ay+bx+x\times y\bigr),
 \qquad
 g_q(x\times y,z)=\omega(x,y,z).
 \label{qcc:eq-product}
\end{equation}
An inverse from projective forms is the even Clifford algebra
\(C^0(q)\), where the full Clifford algebra has relation \(v^2=q(v)\).
Its arrow for \([f,c]\) is
\begin{equation}
 C^0(f,c)(v_1\cdots v_{2m})
     =c^{-m}f(v_1)\cdots f(v_{2m}).
 \label{qcc:eq-clifford-arrow}
\end{equation}
In particular, for a quaternion pure form there is a natural
isomorphism
\begin{equation}
 C^0(B^0,\operatorname{nrd})\longrightarrow B,\qquad
 v_1\cdots v_{2m}\longmapsto(-1)^m v_1\cdots v_{2m},
 \label{qcc:eq-clifford-inverse}
\end{equation}
where the product on the right is formed in \(B\).

For projective similarities between two quaternion pure forms, let
\(\delta\in k^\times\) be defined by
\(\omega_{B'}(fx,fy,fz)=\delta\omega_B(x,y,z)\).
Then
\begin{equation}
 \delta^2=c^3,\qquad f_0=\frac c\delta f
 \label{qcc:eq-oriented-lift}
\end{equation}
is the unique oriented isometry in that projective class.  The
corresponding algebra isomorphism is \(a+x\mapsto a+f_0(x)\).
Every construction commutes with extension of the ground field.
\end{theorem}

\begin{proof}\leavevmode\phantomsection\label{qcc:proof-equivalence}
Voight's construction separates the pure quaternion space from its
scalar line and then uses the even Clifford algebra.  We make the
volume and projective-arrow normalizations explicit; these determine
which algebra map is recovered from a given conic map.

\paragraph{The oriented algebra.}
Choose an orthogonal basis \(e_1,e_2,e_3\) for \(g_q\), put
\(d_i=q(e_i)\), and let \(\kappa=\omega(e_1,e_2,e_3)\).
All \(d_i\) are nonzero and \(\kappa^2=d_1d_2d_3\).
The definition of the cross product gives
\[
 e_1\times e_2=\frac{\kappa}{d_3}e_3,\quad
 e_2\times e_3=\frac{\kappa}{d_1}e_1,\quad
 e_3\times e_1=\frac{\kappa}{d_2}e_2.
\]
Set \(i=e_1\), \(j=e_2\), \(a=-d_1\), \(b=-d_2\) and
\(k_0=(\kappa/d_3)e_3\).  Formula~\eqref{qcc:eq-product} gives
\[
 \begin{aligned}
 &i^2=a,\quad j^2=b,\quad ij=k_0=-ji,\quad
 k_0^2=-ab,\\
 &jk_0=-bi,\quad k_0j=bi,\quad
 k_0i=-aj,\quad ik_0=aj.
 \end{aligned}
\]
Thus its entire multiplication table is the table of the
quaternion presentation \((a,b)_k\).
For completeness this table is associative and defines a central
simple algebra: over an algebraic closure, choose \(s^2=a\) and send
\[
 i\longmapsto
 \begin{pmatrix}s&0\\0&-s\end{pmatrix},\qquad
 j\longmapsto
 \begin{pmatrix}0&b\\1&0\end{pmatrix}.
\]
These matrices satisfy the displayed table.  They and their product,
together with the identity, form a basis of \(M_2\).  For a matrix
\((m_{uv})\), the coefficients of \(1,i,j,ij\) are respectively
\[
 \frac{m_{11}+m_{22}}2,\quad
 \frac{m_{11}-m_{22}}{2s},\quad
 \frac{m_{12}/b+m_{21}}2,\quad
 \frac{m_{12}/b-m_{21}}{2s}.
\]
This is the inverse matrix map.  Faithful scalar extension proves
associativity over \(k\).  A nonzero proper two-sided ideal would
extend to such an ideal of \(M_2\), which is impossible; its dimension
would remain strictly between zero and four.  The same table shows
that an element commuting with \(i\) and \(j\) is scalar.  This proves
central simplicity.

The conjugation \((a,x)\mapsto(a,-x)\) has
\[
 (a,x)(a,-x)=(a^2+q(x),0).
\]
The matrix formula therefore identifies its reduced trace and norm
as \(2a\) and \(a^2+q(x)\).  Its pure space is precisely \(V\), and its
commutator cross product is the prescribed one.  Thus its canonical
volume is the original \(\omega\).

\paragraph{Recovering a quaternion.}
In a quaternion algebra the degree-two characteristic identity gives,
for pure \(x\),
\[
 x^2=-q(x),\qquad xy+yx=-2g_q(x,y).
\]
These identities can also be checked after splitting \(B\) into
\(M_2\), where they are the \(2\)-by-\(2\) characteristic identity.
The determinant on trace-zero matrices is nondegenerate when
\(\operatorname{char}k\ne2\); hence \(q\) is nondegenerate by faithful
scalar extension.  Choose orthogonal pure \(i,j\) of nonzero norm.
Then \(ij=-ji\), and \(ij\) is orthogonal to \(i,j\), has nonzero norm,
and completes them to a basis of \(B^0\).
Writing \(i^2=a,j^2=b\), this gives the presentation \((a,b)_k\).
In the basis \(i,j,ij\),
\[
 q=\langle-a,-b,ab\rangle,\qquad
 \omega_B(i,j,ij)=ab.
\]
Direct evaluation in this basis proves that \(\omega_B\) is
alternating and satisfies~\eqref{qcc:eq-volume}.
The two products agree because
\(xy=-g_q(x,y)+x\times y\).  Their inverse object maps are
\[
 k\oplus B^0\longrightarrow B,\quad (a,x)\longmapsto a1+x,
 \qquad
 y\longmapsto
 \left(\frac{\operatorname{trd}(y)}2,\,
       y-\frac{\operatorname{trd}(y)}2\,1\right).
\]
Both composites are identities.

An algebra isomorphism preserves reduced trace and norm, as is seen
after a splitting extension from the matrix characteristic
polynomial.  It also preserves commutators and therefore
\(\omega_B\).  Conversely, an oriented isometry \(f\) preserves the
cross product: for every \(z\),
\[
 g_{q'}(f(x\times y),f(z))
   =\omega(x,y,z)
   =g_{q'}(f(x)\times f(y),f(z)).
\]
Nondegeneracy and surjectivity of \(f\) give
\(f(x\times y)=f(x)\times f(y)\).
Consequently \(a+x\mapsto a+f(x)\) preserves
\eqref{qcc:eq-product}, with inverse \(a+x'\mapsto a+f^{-1}(x')\).
This proves equality of the arrow sets and the first equivalence.

\paragraph{Removing the scalar ambiguity in an arrow.}
For an invertible similarity \(f\) between two oriented forms, the
Gram-determinant transformation gives \(\delta^2=c^3\).
The map \(f_0=(c/\delta)f\) consequently has norm multiplier
\(c^3/\delta^2=1\) and volume multiplier \(c^3/\delta^2=1\).
If \(\lambda f\) is an oriented isometry, then
\(\lambda^2c=1\) and \(\lambda^3\delta=1\); dividing the second
equality by the first gives \(\lambda=c/\delta\).
Replacing \((f,c)\) by \((\mu f,\mu^2c)\) replaces \(\delta\) by
\(\mu^3\delta\) and leaves \(f_0\) unchanged.
For composable arrows the \(c\)'s and the \(\delta\)'s multiply, so
this inverse on arrows respects composition and identities.

Every projective ternary form has an oriented representative.
Indeed, in an orthogonal basis put \(D=d_1d_2d_3\), replace \(q\)
by \(Dq\), and set the volume of that basis equal to \(D^2\).
The determinant of \(Dg_q\) is \(D^4\).
The identity on \(V\), with multiplier \(D\), is the specified
projective similarity from \(q\) to \(Dq\); its inverse has multiplier
\(D^{-1}\).  This proves essential surjectivity, and the preceding
arrow calculation proves full faithfulness.

\paragraph{The even Clifford inverse.}
The Clifford algebra is the quotient of the tensor algebra by
\(v\otimes v-q(v)\).  In an orthogonal basis its defining rules are
\(e_i^2=d_i\) and \(e_ie_j=-e_je_i\) for \(i\ne j\).
The ordered monomials \(e_I\), indexed by subsets of \(\{1,2,3\}\),
form a basis.  One direct construction verifying independence is to
give the vector space with these eight symbols the multiplication
\[
 e_Ie_J=(-1)^{\#\{(i,j)\in I\times J:i>j\}}
       \left(\prod_{i\in I\cap J}d_i\right)e_{I\triangle J}.
\]
The parity of the number of transpositions required to order a
concatenation is unchanged by the order in which the first two or
last two factors are multiplied.  Each repeated index contributes
the same number of factors \(d_i\) in both products.  Hence this
formula is associative and obeys the Clifford relations; its
universal map is inverse to the map sending each symbol to the
corresponding ordered monomial.  In particular
\[
 C^0(q)=k\oplus k(e_2e_3)\oplus k(e_3e_1)\oplus k(e_1e_2).
\]
The generators \(e_1e_2,e_2e_3\) square to
\(-d_1d_2,-d_2d_3\), anticommute, and their product is a nonzero
multiple of \(e_3e_1\).  Thus \(C^0(q)\) is a quaternion algebra by
the same presentation and matrix calculation above.

Formula~\eqref{qcc:eq-clifford-arrow} respects every relation:
replacing two consecutive equal factors \(v,v\) by \(q(v)\)
on the source replaces \(f(v)^2\) by \(c q(v)\) on the target,
which cancels one factor \(c^{-1}\).  Polarized relations follow
by linearity.  Its inverse is \(C^0(f^{-1},c^{-1})\).
The factors from replacing \(f\) by \(\lambda f\) cancel in every
even degree, and multiplication of even words proves the composition
law.  The same relation check, using \(v^2=-q(v)\) in \(B\),
proves~\eqref{qcc:eq-clifford-inverse}.
In the quaternion basis \(i,j,ij\), the images of the three even
generators \(ij,j(ij),(ij)i\) are
\(-ij,bi,aj\).  They form a basis of \(B^0\); thus this map is an
isomorphism, and its inverse is determined by these three images
and \(1\mapsto1\).

We also specify the other inverse object map projectively.
For \(q=\langle d_1,d_2,d_3\rangle\) let
\(\Delta=e_1e_2e_3\).  It is central, has
\(\Delta^2=-D\), and
\[
 m_e:V\longrightarrow C^0(q)^0,\qquad
 v\longmapsto v\Delta
   =d_1v_1e_2e_3+d_2v_2e_3e_1+d_3v_3e_1e_2.
\]
It is invertible, with inverse obtained by dividing the three
displayed coefficients by \(d_1,d_2,d_3\), and
\[
 \operatorname{nrd}(m_e(v))=Dq(v).
\]
Changing the orthogonal basis multiplies \(\Delta\) by its
determinant.  To see the asserted equality inside the Clifford
algebra, its odd central subspace is the one-dimensional space
spanned by \(\Delta\), as follows by commuting an odd element with
each \(e_i\); comparison of top ordered coefficients gives the
determinant.  Hence the projective class of \(m_e\) is independent
of the orthogonal basis.  For a similarity \(f\), use the orthogonal
basis \(f(e_i)\) on the target.  Formula
\eqref{qcc:eq-clifford-arrow} sends \(v\Delta\) to
\(c^{-2}f(v)f(e_1)f(e_2)f(e_3)\), which is exactly the same
projective map as \(m_{f(e)}f\).
This proves naturality.  For a quaternion pure form,
\eqref{qcc:eq-clifford-inverse} sends \(v\Delta\) to
\(-ab\,v\); thus the composite is the identity projectively.
These are the two natural inverse identifications.

\paragraph{Conics and their arrows.}
The gradient of a quadratic equation is \(2g_q(x,-)\).
Over every extension field it vanishes at a nonzero vector exactly
when the form is degenerate.  Thus nondegeneracy is equivalent to
smoothness of the plane conic.
The homogeneous ideal of a plane conic is generated by its defining
quadratic equation.  Consequently a projectivity \([f]\) maps
\(C(q)\) to \(C(q')\) exactly when \(q'f=cq\) for a unique
\(c\in k^\times\) after \(f\) is chosen.  The inverse projectivity
corresponds to \([f^{-1},c^{-1}]\).  This proves full faithfulness
and gives the object inverse by any generator of the quadratic
ideal; two generators differ by the exact scalar similarity
already specified.

Here is also the extension from abstract arrows, retaining the
constant determinant line.  Put \(Q=kq\subset\operatorname{Sym}^2V^\vee\).
The conormal and Euler exact sequences give
\[
 \omega_C^{-1}\simeq
       \bigl(\det V\otimes Q\bigr)\otimes\mathcal O_C(1).
\]
Indeed the normal line is \(Q^\vee\otimes\mathcal O_C(2)\), whereas
\(\det T_{\mathbb P(V)}=\det V\otimes\mathcal O_{\mathbb P(V)}(3)\).
Taking determinants in the tangent--normal sequence proves the
displayed formula.  A nonzero vector in \(\det V\otimes Q\) identifies
this constant line with \(k\); the inverse uses its dual vector
taking it to \(1\).  Changing that choice rescales the identification
and hence leaves the induced projective linear system unchanged.
The restriction sequence
\[
 0\longrightarrow\mathcal O_{\mathbb P^2}(-1)
  \longrightarrow\mathcal O_{\mathbb P^2}(1)
  \longrightarrow\mathcal O_C(1)\longrightarrow0
\]
identifies the three-dimensional spaces of linear sections:
\(H^0(\mathcal O(-1))=H^1(\mathcal O(-1))=0\).
These two vanishings follow from the three-chart Čech complex.
For a Laurent monomial of total degree \(-1\), let \(S\) be the
indices with negative exponent.  Its component occurs exactly on
intersections whose index set contains \(S\).
The set \(S\) is nonempty and cannot contain all three indices.
Choose an index outside \(S\); inserting or removing that index,
with the Čech sign, contracts this component complex.
Indeed the terms which insert a different index cancel in
\(dh+hd\), and the term inserting the chosen index is the identity.
Thus each monomial component has zero cohomology.  This proves both
vanishings, and the same calculation is valid over \(k\).
An abstract isomorphism \(h:C\to C'\) pulls back differentials,
hence identifies \(\omega_{C'}^{-1}\) with \(\omega_C^{-1}\).
The induced invertible linear map on their spaces of sections
therefore extends \(h\) to the ambient projective planes.
The determinant-line identifications just specified alter this
linear map only by their scalar changes, so the projectivity is
well-defined.
Conversely its restriction is \(h\) by the evaluation map defining
the complete linear system.  Uniqueness follows from the same
restriction isomorphism on sections.  The constructions commute
with composition, and their inverses are the constructions for
\(h^{-1}\).

All the displayed equations and inverse maps persist under field
extension.  Kernels of trace commute with it because
\(B=k1\oplus B^0\), and Clifford relations and conic equations commute
with scalar extension by their explicit presentations.  This proves
the last assertion as well.
\end{proof}

\paragraph{Comparison of the orientation conventions.}
Voight uses the form \(-q\), whose signed discriminant is one, and
an element \(\zeta\) of the odd Clifford center with \(\zeta^2=1\).
Our volume convention is related to his by the exact formula
\[
 \zeta=-\frac{e_1e_2e_3}{\omega(e_1,e_2,e_3)}
       \quad\text{in }C(-q),
\]
for any orthogonal basis.  The odd-center calculation above proves
basis independence.  Its square is one.  Conversely the coefficient
of \(e_1e_2e_3\) in \(\zeta\) determines the nonzero value of
\(\omega(e_1,e_2,e_3)\) by this equation, and hence determines the
volume.  The multiplication map to the oriented algebra sends
\(e_1e_2e_3\) to \(-\omega(e_1,e_2,e_3)\), so it sends
\(\zeta\) to \(1\).  These inverse formulas identify the orientations
and their preserving arrows in Voight's
Theorem~5.6.8~\cite{VoightQuaternion2021}.
\section{Which Lie planes come from Borel subgroups?}
\label{lp:sec-planes}

A Borel subgroup of \(\mathrm{SL}_2\) fixes a line. Can one
recover the line from the plane of infinitesimal transformations
that preserve it? Grothendieck asks the converse question too.
Given a plane closed under the Lie bracket, is there such a line
\citep[cote~82, scans~77--79]{GrothCote82}?

Over \(\Z/4\Z\) there are twelve Lie planes in
\(\mathfrak{sl}_2\), of which just three come from Borels.
In \(\mathfrak{pgl}_2\) the counts are twelve and six.
One can recognize the three by lifting the plane, with its bracket
condition, modulo sixteen. For the six, lifting modulo eight suffices.
We shall see why the losses of precision are different. The calculation uses the two discriminants suggested
by a sheet of cote~70 \citep[scan~106]{GrothCote70}. To distinguish them
one must keep a rank-three bundle and its dual separate.

\subsection{The two ternary forms}
\label{lp:sec-trace}

Let \(M\) be an Azumaya algebra of degree two on a scheme \(S\).
Write \(\tau,N\) for reduced trace and norm. In this section
\(\mathbf P(V)\) parametrizes lines in \(V\), and a plane in a
bundle of rank three means a rank-two subbundle with invertible
quotient. Write
\[
  \widetilde G=\mathrm{SL}_1(M),\qquad G=\mathrm{PGL}_1(M),
  \qquad E=\ker\tau,\qquad E'=M/\mathcal O_S1 .
\]
Thus \(E,E'\) are the Lie algebras of \(\widetilde G,G\),
respectively. Indeed \(\widetilde G\) is the kernel of the norm
on \(M^\times\), and \(G\) is its ambient group \(M^\times\)
modulo the scalar units. The norm is smooth and onto, as can
be checked on matrices using \(\operatorname{diag}(a,1)\)
and the differential at the identity. The quotient by scalars
is a \(\mathbb G_m\)-torsor. Differentiating gives the two
descriptions since
\(N(1+\epsilon u)=1+\epsilon\tau(u)\) for \(\epsilon^2=0\).
The induced map \(\widetilde G\to G\) has kernel \(\mu_2\)
and is onto as an fppf sheaf, since after lifting to a unit
one can adjoin a square root of its norm. Its differential is
\(f:E\hookrightarrow M\twoheadrightarrow E'\).

The pairing \(\langle v,\bar u\rangle=\tau(vu)\) identifies
\(E'\) with \(E^\vee\). On matrices the units \(E_{ij}\)
pair with \(E_{ji}\), and the annihilator of \(1\) is exactly
\(E\). In fact
\[
 -N(u+v)+N(u)+N(v)=\tau(uv)-\tau(u)\tau(v)
\]
by expansion on a splitting cover. Thus \(f\) represents
the polar form \(B_q\) of \(q=-N|_E\). This choice of sign
makes \(v^2=q(v)1\). The pure norm in
Theorem~\ref{qcc:thm-equivalence} is \(-q\).
Compare Grothendieck's two pairings
\citep[scans~70--73, (34)--(44)]{GrothCote82}
and the calculations of \citet[claims~4129--4130]{IVDossier82}.
The questions on the trace dual and the cofactor sign in
\citet[cote~82, scans~10--26 and 70--76]{IVPro82} ask which
of these identifications survive at two. In (44) use
\(q(u+v)=q(u)+q(v)+B_q(u,v)\) and \(B_q(u,u)=2q(u)\),
as follows already from (43) on scan~72
\citep[K82-05, U4--U5 and the reading of (44)]{IVK82}.

There is a second quadratic form
\[
 Q(\bar u)=\tau(u)^2-4N(u).
\]
Replacing \(u\) by \(u+\lambda1\) adds \(2\lambda\) to its
trace and \(\lambda\tau(u)+\lambda^2\) to its norm. Thus \(Q\)
is defined even when \(\bar u\) has no global lift. For calculation
put \(X=E_{12},Y=E_{21},H=E_{11}-E_{22},D=E_{11}\). Write
\[
 v=aX+bY+cH,\qquad \bar u=x\bar X+y\bar Y+h\bar D .
\]
Then
\begin{equation}\label{lp:eq-two}
 \langle v,\bar u\rangle=ay+bx+ch,\qquad
 q(v)=ab+c^2,\qquad Q(\bar u)=4xy+h^2 .
\end{equation}

\paragraph{Symmetric and divided powers.}
\label{lp:par-divided}
On scan~106 of cote~70 Grothendieck replaces a tensor expression by
a symmetric square. The determinant powers and the normalization of
an inverse form there are uncertain
\citep[scan~106]{GrothCote70}. Here is one precise reading.
For \(M=\operatorname{End}(F)\) and \(L=\det F\) there are
canonical identifications
\begin{equation}\label{lp:eq-powers}
 E=\Gamma^2(F^\vee)\otimes L,\qquad
 E'=\operatorname{Sym}^2(F)\otimes L^{-1}.
\end{equation}
Indeed \(v\) gives the pairing \(r,s\mapsto r\wedge vs\).
Its symmetry says exactly that \(\tau(v)=0\), since
\(r\wedge vs+vr\wedge s=\tau(v)\,r\wedge s\).
The exterior pairing identifies \(F\) with \(F^\vee\otimes L\),
so this gives all symmetric bilinear pairings with values in \(L\).
They form the indicated divided power with its twist, by dualizing
the quotient of \(F^{\otimes2}\) by the transposition relations.
This also gives the other symmetric-square description on the
sheet, \(\operatorname{Sym}^2(F^\vee)\otimes L\), for \(E'\).

In the chosen frame the pairing for \(v\) has matrix
\(\left(\begin{smallmatrix}b&-c\\-c&-a\end{smallmatrix}\right)\).
The sheet's expression \(B^2-AC\) on a symmetric matrix with
entries \(A,B,C\) is therefore \(q(v)\). By the trace pairing the
coefficients of the dual binary quadratic are \((x,-h,-y)\).
Its discriminant is \(Q\). In particular the bilinear matrix
belongs on the divided-power side. The two middle coefficients
cannot be identified by halving over an arbitrary base.
See also \citet[K70-07, scan~106]{IVK70Reading} and
\citet[claims~7081 and 7148]{IVCote70Dossier}.
We do not infer a choice of scalar for the inverse form from
the unfinished line or a particular equation from scan~107.

\paragraph{The sign of the reverse map.}
\label{lp:par-sign}
Use the volume \(Y\wedge X\wedge H=X\wedge H\wedge Y\) of
Theorem~\ref{qd:thm-determinant-orientation}. The ordered bases
\((Y,X,H)\) and \((\bar X,\bar Y,\bar D)\) are dual. With
the cyclic order \(23,31,12\) on exterior squares the matrices
of \(f\) and its second exterior power \(f':E'\to E\) are
\[
 F_0=\begin{pmatrix}0&1&0\\1&0&0\\0&0&2\end{pmatrix},
 \qquad C(F_0)=\begin{pmatrix}0&-2&0\\-2&0&0\\0&0&-1\end{pmatrix}.
\]
Thus, intrinsically,
\begin{equation}\label{lp:eq-reverse}
 f'(\bar u)=\tau(u)1-2u,\quad f'f=ff'=-2\,\mathrm{id},
 \qquad q(f'\bar u)=Q(\bar u),\quad Q(fv)=4q(v).
\end{equation}
Here each composite acts on its own bundle. The right side
defining \(f'\) is unchanged by a scalar shift and agrees with
the cofactor matrix on a splitting cover. In characteristic two the image of \(f'\)
is the scalar line, since \(\tau\) is onto. The calculation
identifies the map with \(\bigwedge^2 f\) without canceling two.

The signs matter in reading cote~82. The determinant in (32)
on scan~8 and the calculation on scan~19 give \(\det F_0=-2\).
The positive map of (66) on scan~20 has composite \(+2\).
It gives \(Q(\xi)=\langle -f'\xi,\xi\rangle\), exactly the
positive quadratic expression (69) there. For the map defined
in (38) on scan~10 the sign is the one in (55) on scan~76,
as in \eqref{lp:eq-reverse}. This resolves the sign question in
the margin of scan~75 using the order in (64) of scan~19
\citep[scans~8--10, 14, 19--20, 74--76]{GrothCote82}.
Compare the two readings in \citet[K82-02 and K82-05, R2]{IVK82}
and the cofactor calculation of
\citet[claims~4111, 4130 and 4133]{IVDossier82}.

For a ternary form the divided discriminant is the polynomial
obtained by halving the determinant of its universal polar matrix
over \(\Z\) before specializing. For \(q,Q\) its coefficients in
these frames are \(-1,-16\), respectively. The former multiplies
\(\omega^{-2}\) when \(\omega\) generates \(\det E\), as in
(33) on scan~9. This specifies the dual line in (48) on scan~74.
The conic \(q=0\) stays smooth in characteristic two, since
\(a=b=0\) is impossible on it at a geometric point.
The equation \(Q=0\) becomes a double line.

\paragraph{Trace forms and their inverses.}
\label{lp:par-casimir}
The live (73) on scan~23 calls the traces of products of adjoint
operators Casimir forms. Write \(K_E,K_{E'}\) for these Killing
forms. For either algebra the trace on \(M\) gives the answer,
since the omitted quotient or submodule is a trivial representation.
For left and right multiplication on matrices,
\(\operatorname{Tr}(L_uR_v)=\tau(u)\tau(v)\) and
\(\operatorname{Tr}(L_{uv})=\operatorname{Tr}(R_{uv})=2\tau(uv)\).
Expand \(\operatorname{ad}u=L_u-R_u\), as in the trace calculation
of \citet[Exercise~10.2, p.~2]{IVKacTrace}. This gives
\[
 K_E=4B_q,\qquad
 K_{E'}(\bar u,\bar v)=4\tau(uv)-2\tau(u)\tau(v)
                     =-2\langle f'\bar u,\bar v\rangle .
\]
The two diagonal values are \(8q\) and \(2Q\), in agreement
with the tests on \(H,\bar D\) on scans~23--24 and (45) on
scan~73 \citep{GrothCote82}. Where two is invertible,
\(K_E^{-1}(\xi,\xi)=Q(\xi)/8\) on \(E'\), since its inverse
map is \(-f'/8\). Likewise \(K_{E'}^{-1}(v,v)=q(v)/2\).
These formulas give the constants for the convention just stated.
At two the Killing forms vanish while both quadratic polynomials
survive.

\subsection{The bracket equation and the Borel equation}
\label{lp:sec-equations}

Let \(\mathcal L(V)\) denote the scheme of planes in a rank-three
Lie algebra \(V\) closed under its bracket. With universal plane
\(U\) in the Grassmannian this is the vanishing of the map
\(\bigwedge^2 U\to V/U\). We write \(X_M\) for the conic of
lines in \(E\) on which \(q\) vanishes.

\begin{theorem}[Lie planes and Borels]\label{lp:thm-two-planes}
Identify the two schemes of planes with subschemes of the dual
projective planes by annihilators. Then
\begin{align*}
 \mathcal L(E')&=V(2q)\subset\mathbf P(E),&
 \operatorname{Bor}(G)&=X_M=V(q),\\
 \mathcal L(E)&=V(Q)\subset\mathbf P(E'),&
 \operatorname{Bor}(\widetilde G)&=X_M .
\end{align*}
Sending a Borel to its Lie algebra gives the inclusion in
the first row. In the second it gives the tangent map of the
smooth conic \(X_M\),
\begin{equation}\label{lp:eq-nu}
 \nu:X_M\longrightarrow V(Q),\qquad [v]\longmapsto[f(v)] .
\end{equation}
In split coordinates the line spanned by \((s,t)\) gives
\[
 [a:b:c]=[s^2:-t^2:-st],\qquad [x:y:h]=[s^2:-t^2:-2st] .
\]
These descriptions commute with arbitrary change of base.
\end{theorem}

\sourcecredit{Grothendieck's isotropy criterion and his question
about bracket closure are on cote~82, scans~77--78
\citep{GrothCote82}. The two plane equations use the ternary
polynomial of \citet[Lemma~3.1, (7) and \S4.2, pp.~9--10,
13--14]{IVKlopschVoll}. They study finite-index subalgebras
of a three-dimensional \(\Z_p\)-Lie algebra. Their first
projective parameter, with elementary divisors \(1,1,p^r\),
is exactly a plane modulo \(p^r\). We retain the equations
over the base and compare both with the Borel morphism.}

\begin{proof}
For a basis \(e_1,e_2,e_3\) of \(V\) put the three brackets
\([e_2,e_3],[e_3,e_1],[e_1,e_2]\) in the columns of \(A\).
For a local generator \(\lambda\) of the annihilator of \(U\)
the equation is
\begin{equation}\label{lp:eq-KV}
                    \lambda^{\mathsf t} A\lambda=0 .
\end{equation}
Indeed, writing the coefficients of \(\lambda\) as a column,
the wedge of a basis of \(U\) has these coordinates up to a
unit in the cyclic wedge basis. The bracket is therefore
\(A\lambda\) up to the same unit. This is the cofactor step in
the cited lemma. In the two dual frames above the columns for
\(E'\) give \(F_0\), since
\([\bar Y,\bar D]=\bar Y,\ [\bar D,\bar X]=\bar X,\)
and \([\bar X,\bar Y]=2\bar D\). Those for \(E\) give
\(C(F_0)\) by the same commutator computation. Thus the
polynomials are \(2q\) and \(-Q\). A unit change of frame
leaves the resulting schemes unchanged.

For the group side we use Demazure's identification of the scheme
of Borels with the quotient by one Borel wherever that Borel
is given, and its invariance under a central quotient of
multiplicative type \citep[Exp.~XXII, 5.3.12 and 5.8.3--4,
pp.~118, 137--138]{IVDemazureXXII}. The ingredients are
\'etale local conjugacy and self-normalization. Thus the upper
triangular groups in the split case give the two copies of the
same projective line, by the image of the first basis line.
One sees the quotient directly by completing a local generator
of a line to a basis of determinant one.

The matrix
\[
       v=\binom{s}{t}(-t\ \ s)
         =\begin{pmatrix}-st&s^2\\-t^2&st\end{pmatrix}
\]
has image and kernel the indicated line. This identifies the
projective line with \(X_M\). On \(a=1\) the inverse gives
\([1:-c]\), on \(b=1\) it gives \([c:1]\), and the charts
cover by \(ab+c^2=0\). The formula changes by a unit when
the generator or volume changes. It is equivariant for change
of frame by the image and kernel description, so it descends
to \(M\). In particular the conic here is also the conic of
the quaternion algebra in the preceding correspondence
where two is invertible.

An endomorphism \(u\) preserves the line exactly when
\((-t\ \ s)u(s,t)^{\mathsf t}=\tau(vu)=0\).
The Lie plane in \(E'\) thus has annihilator generated by \(v\).
The plane in \(E\) is its inverse image by \(f\), and has
annihilator generated by \(f(v)\), since \(B_q\) is symmetric.
This functional is unimodular locally by the two charts.
It is the differential of \(q\) at \(v\), proving the claim
about tangency.
\end{proof}

In characteristic two the plane
\(\langle\bar X,\bar Y\rangle\) is abelian. Its annihilator
is the scalar line and \(q(1)=1\). This is the counterexample
of \citet[K82-05, R3]{IVK82}, also in
\citet[claim~4131]{IVDossier82}. In fact \emph{every} plane in
\(E'\) is then a Lie plane. For \(E\) over a field of this
characteristic the Lie planes are exactly the planes through
the scalar line. This is the plane case of
\citet[Proposition~1.3, p.~7]{IVSchroerTziolas}.
The equation \(h^2=0\) remembers additional planes over rings.
For example \([1:0:\epsilon]\) over
\(\F_2[\epsilon]/(\epsilon^2)\) defines a Lie plane
that does not contain \(1\).

If closure under the restricted square is required as well,
the scheme in \(\mathbf P(E')\) in characteristic two is
exactly the line \(h=0\). Indeed \(v^2=q(v)1\), and on a plane
over any residue field \(q\) takes a nonzero value somewhere.
Otherwise the plane would be totally singular. Its projection
to \(E/\mathcal O_S1\) would be isotropic for the perfect
alternating form there, forcing it to contain \(1\).
Thus locally some \(q(v)\) is a unit, and square closure is
equivalent to containing \(1\). In \(E'\) every plane is
already stable under the restricted square, since
\(\overline{u^2}=\tau(u)\bar u\).

\paragraph{Why a common torus matters.}
For two Borels containing the same maximal torus the root
spaces in the Lie plane distinguish the two choices, even at
two. After splitting, the two weights on the off-diagonal
lines are opposite \emph{characters} of the torus. They
remain distinct when their differentials agree.
This is the rank-one instance of \citet[Exp.~XXII,
5.3.5--7, p.~117]{IVDemazureXXII} and
\citet[Corollary~5.2.7(2), p.~155]{Conrad2014Reductive}.
To see where the hypothesis enters, compare the two root
characters. The root on
the diagonal torus of \(G\) is primitive. On the torus
\(\operatorname{diag}(d,d^{-1})\) of \(\widetilde G\)
it is \(d\mapsto d^2\). The invertibility condition of
\citet[Exp.~XXII, 5.1.6 and 5.3.1, pp.~114, 116]{IVDemazureXXII}
for recovering a subgroup of type (R) from the identity
component of the normalizer of its Lie algebra holds for
the first and fails for the second in characteristic two.

\subsection{The image of the tangent map at two}
\label{lp:sec-image}

Suppose first that \(2=0\) on \(S\). Put \(W=E/\mathcal O_S1\).
The map \(f\) identifies it with the kernel of the trace on
\(E'\). Grothendieck asserts on scan~79 that the resulting
projective bundle is the Frobenius twist of the conic
\citep[(61)]{GrothCote82}. In particular the twist is a
projectivization even when \(X_M\) has a Brauer obstruction.
For the split computation see \citep[Theorem~45.2 and the
following statement, p.~220]{Hua2026}. The relative
identification is explicitly left outside the formal
verification reported there. We give the descent of
\citet[claim~4132, conic calculation]{IVDossier82}.
Compare the question on the projected conic in
\citet[cote~82, scans~77--79]{IVPro82}.

\begin{proposition}\label{lp:prop-Frob}
There is a canonical factorization
\[
 X_M \xrightarrow{F_{X_M/S}} X_M^{(2)}
      \xrightarrow{\ \sim\ } \mathbf P(W)
      \lhook\joinrel\longrightarrow V(Q)
\]
of \(\nu\). The first arrow is finite locally free of rank
two and radicial. The middle arrow identifies \(X_M^{(2)}\)
with the scheme of restricted Lie planes in \(E\).
\end{proposition}

\begin{proof}
A change of frame by
\(g=\left(\begin{smallmatrix}a&b\\ c&d\end{smallmatrix}\right)\)
acts by conjugation on \(W\) in the basis given by \(X,Y\)
through
\[
             (\det g)^{-1}
             \begin{pmatrix}a^2&b^2\\c^2&d^2\end{pmatrix}.
\]
This follows by discarding the scalar terms in \(gXg^{-1}\)
and \(gYg^{-1}\). The projective transition matrices are
precisely the Frobenius transforms of those on the conic.
Locally the map \([s:t]\mapsto[s^2:t^2]\) is induced by
\(A[z]\to A[t]\), \(z\mapsto t^2\). It is free with basis
\(1,t\). After any field extension the square root, if present,
is unique and otherwise generates a purely inseparable extension.
These assertions descend, and faithful flatness gives uniqueness
of the factorization through the relative Frobenius.
\end{proof}

The two sections \([1:0]\) and \([1:\epsilon]\) over the dual
numbers in characteristic two have the same image, as in
\citep[p.~220]{Hua2026}. The corresponding Borels of
\(\widetilde G\) therefore cannot share a maximal torus.
Over a field, membership in the image on rational points
requires a square root in the split chart. Membership in
the scheme-theoretic image only requires \(h=0\).

\begin{proposition}[Image before and after reduction]
\label{lp:prop-image}
Over an arbitrary base the map \(\nu\) is finite. In a split
chart \(x=1\), put \(w=-h,\ z=-y\). On coordinate rings it is
\begin{equation}\label{lp:eq-normalization}
 A[z,w]/(w^2-4z)\longrightarrow A[t],
 \qquad z\longmapsto t^2,\quad w\longmapsto2t .
\end{equation}
Its kernel is \(\operatorname{Ann}_A(2)\,w A[z]\).
Its image is the subring of functions on the line whose
reduction modulo two descends by relative Frobenius. The
conductor in \(A[t]\) is \(2A[t]\).
\end{proposition}
\begin{proof}
The equation forbids \(x=y=0\) on a geometric point, so this
chart and its counterpart cover. The map is finite because
\(t^2=z\). In the bases \(1,w\) and \(1,t\) over \(A[z]\)
it is \(\operatorname{diag}(1,2)\). Thus its image consists
precisely of the polynomials \(P(t^2)+tR(t^2)\) with every
coefficient of \(R\) divisible by two. This is the claimed
descent condition. Multiplication by \(t\) demands the same
of \(P\), proving the conductor formula. These descriptions
are intrinsic on the other chart as well, since reduction
there uses the same relative Frobenius.
\end{proof}

For example, over \(\Z\) the scheme-theoretic image is all
of \(V(Q)\). After base change to \(\F_2\) it is a single
line inside the double line if one takes the image anew.
Base changing the original image instead gives the double line. In terms of functions the
difference between \(X_M\) and its image is measured exactly
on the fiber over two. In terms of points there is a further
issue. Over \(\Z/4\Z\) the point \(w=0,\ z=2\) satisfies even
the equations of the scheme-theoretic image, but cannot come
from a Borel on any faithfully flat cover. Indeed in a flat
algebra over this ring \(2t=0\) implies \(t\in2A\), whence
\(t^2=0\). Faithful flatness keeps \(2\ne0\).

\subsection{How far must one lift a Lie plane?}
\label{lp:sec-lifting}

The local count of \citet[\S6, pp.~67--73]{IVduSautoyTaylor}
uses a valuation integral for subalgebras of
\(\mathfrak{sl}_2(\Z_2)\). The polynomial in
\eqref{lp:eq-KV} lets \citet[\S4.2, pp.~13--14]{IVKlopschVoll}
isolate the effect of two by replacing \(h\) by \(2t\) in
\(h^2+4xy\). For a plane modulo \(2^r\) we can ask a more
specific question. Which of the solutions counted by
\(N_{r,r}\) in their (8) come from actual Borels?
Keeping the two powers of two in this substitution gives a
test on each individual solution. It also works under ramification.

Let \(R\) be a discrete valuation ring of mixed characteristic
\((0,2)\) with uniformizer \(\pi\), residue field \(k\) and
\(e=v_\pi(2)\). Put \(R_r=R/(\pi^r)\), \(r\ge1\). Begin with
\(M=M_2(R)\). For \(V=E,E'\), write
\(\mathcal B_V(r)\subset\mathcal L(V)(R_r)\) for the set of Lie
planes of Borels over \(R_r\). Distinct Borels can give the same
element of this set. By a lift to precision \(m\ge r\) we mean
a plane over \(R_m\), still closed under brackets, with the
given reduction. We need not lift a flag along with it.

Every line over \(R_r\) lifts over \(R\), since one of its two
coordinates can be scaled to one. Conversely an integral Lie
plane comes from a Borel. For \(E'\) cancel two in \(2q=0\).
For \(E\) use \eqref{lp:eq-normalization}. In the domain \(R\),
\(w^2=4z\) forces \(w=2t\), and then \(z=t^2\).
Consequently \(\mathcal B_V(r)\) is also the image of
\(\mathcal L(V)(R)\).

For comparison, \citet[Proposition~20, pp.~38--40]{IVNeron64}
obtains a bounded loss of precision in approximating integral
points of a nonsingular affine variety in his complete setting.
His iteration controls a Jacobian minor and separates the unwanted
components. \citet[Theorem~1 and Corollary~1, pp.~59--61]{IVGreenberg}
gives a linear bound for finite type schemes over a henselian
discrete valuation ring in mixed characteristic, using induction
on the singular locus as well as a Newton step. We compute the
least precision here, in the sense of the Greenberg function
\citep[Definition~3.9, p.~37]{IVRond}. We require \(m\ge r\)
to have a reduction map. Neither completeness nor henselianity
will be needed in the split calculation.

\begin{theorem}[Precision for Borel Lie planes]
\label{lp:thm-precision}
For either \(V\), a plane at precision \(r\) belongs to
\(\mathcal B_V(r)\) if and only if it lifts to precision
\(m_V(r)\), where
\begin{align*}
 m_{E'}(r)&=r+e,\\
 m_E(r)&=
 \begin{cases}
  1 & r=1,\ k\text{ perfect},\\
  r+2e-1 & 1<r<2e,\ r\text{ odd},\ k\text{ perfect},\\
  r+2e & \text{otherwise}.
 \end{cases}
\end{align*}
In each case this is the least precision that works for all planes.
\end{theorem}

\begin{proof}\leavevmode\phantomsection
\label{lp:proof-precision}
For \(E'\), divisibility of \(2q\) by \(\pi^{r+e}\) gives
\(q=0\) in \(R_r\). The vector \((1,\pi^{r-1},0)\) satisfies
the bracket equation one level earlier and still has nonzero
\(q\) in \(R_r\).

For \(E\) take the chart \(x=1\), interchanging \(x,y\) if
needed. The same coordinate stays invertible on every lift.
Choose representatives \(w,z\in R\) of an \(R_m\)-point.
When \(m\ge2e\) the condition is precisely
\begin{equation}\label{lp:eq-precision}
        w=2t,\qquad z=t^2+\pi^{m-2e}u,\qquad t,u\in R .
\end{equation}
Indeed \(w^2\in\pi^{2e}R\) forces \(w\in2R\), and
\(v_\pi(4)=2e\). At \(m=r+2e\) this supplies the required
Borel. To find the least \(m\), keep \(w\) fixed modulo
\(\pi^r\). One may replace \(t\) by \(t+d\) precisely when
\(d\in\pi^{\max(0,r-e)}R\). Since \(2td\) then vanishes modulo
\(\pi^r\), the changes available in \(t^2\) are exactly
\begin{equation}\label{lp:eq-available}
       d^2 \bmod\pi^r,\qquad d\in\pi^{\max(0,r-e)}R .
\end{equation}

Set \(m=r+2e-1\). Every discrepancy in \eqref{lp:eq-precision}
is now \(\pi^{r-1}u\). If \(r\) is even, a unit \(u\) gives
an odd valuation. If \(r>2e\), every square in
\eqref{lp:eq-available} vanishes. If \(k\) is imperfect,
one can choose a nonsquare residue for \(u\). In each of
these cases take \(t=0\) to obtain the obstruction already at
this precision. The remaining case is \(r\) odd, \(r<2e\),
with \(k\) perfect. Taking \(d=\pi^{(r-1)/2}b\) for any
lift \(b\) of a square root of the residue of \(u\) absorbs
the discrepancy. Indeed \((r-1)/2\ge\max(0,r-e)\).
For \(r>1\) the point \(w=0,\ z=\pi^{r-2}\) lifts as far
as \(r+2e-2\), but its odd valuation excludes a Borel.
For \(r=1\) every residual \(z\) already has a square root
and \(w=0\) in \(k\). This proves all the minima.
\end{proof}

\begin{corollary}[Counting the two images]\label{lp:cor-finite}
If \(\#k=l\), set \(b_r=(l+1)l^{r-1}\) and
\(j=\min(e,\lfloor r/2\rfloor)\). The counts are
\[
\begin{array}{c|c|c}
 V&\#\mathcal L(V)(R_r)&\#\mathcal B_V(r)\\ \hline
 E& b_r l^j & b_r/l^j\\
 E',\ r\le e &(l^2+l+1)l^{2r-2}&b_r\\
 E',\ r>e & b_r l^e&b_r .
\end{array}
\]
\end{corollary}

\begin{proof}
There are \(b_r\) lines, by reduction to the \(l+1\)
residual lines. For \(E'\) each gives a different plane.
If \(r\le e\) all planes qualify. If \(r>e\) lift each
point of the conic at level \(r-e\) freely in the ambient
projective plane, in \(l^{2e}\) ways.

For \(E\) two parameters in the chart have the same image
just when their difference \(d\) satisfies \(2d=d^2=0\)
in \(R_r\). This gives \(l^j\) choices for \(d\). To count
all Lie planes, first normalize \(x=1\). For \(r\le2e\)
there are \(l^j\) square-zero values of \(w\) and \(l^r\)
arbitrary \(z\). For \(r>2e\) there are \(l^{r-e}\) choices
of \(w=2t\) and \(l^{2e}\) lifts of \(t^2\bmod\pi^{r-2e}\).
The second chart contributes an additional \(1/l\) times
the first count. Indeed it requires the remaining coordinate
\(z\) to be a nonunit, which in the second calculation means
\(t\) is a nonunit. This gives the table.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node at (0,1.15) {Lie algebra};
\node at (3.4,1.15) {modulo \(4\)};
\node at (7.2,1.15) {lift to \(8\)};
\node at (11,1.15) {lift to \(16\)};
\foreach \row/\name/\a/\b/\c in
 {0/{\mathfrak{sl}_2}/12/6/3,-1.15/{\mathfrak{pgl}_2}/12/6/6}{
 \node at (0,\row) {\(\name\)};
 \node[draw,circle,minimum size=7.8mm] (A) at (3.4,\row) {\(\a\)};
 \node[draw,circle,minimum size=7.8mm] (B) at (7.2,\row) {\(\b\)};
 \node[draw,circle,minimum size=7.8mm] (C) at (11,\row) {\(\c\)};
 \draw[->] (A)--(B);
 \draw[->] (B)--(C);
}
\end{tikzpicture}
\caption{The numbers count planes \emph{modulo four} surviving
each test. In the first row the condition for lifting to eight is
\(z\equiv t^2\bmod 2\) for \(w=2t\). Lifting to sixteen requires
the congruence modulo four. In the second row lifting to eight
already forces \(q=0\bmod4\). See
Theorem~\ref{lp:thm-precision}.}
\label{lp:fig-four}
\end{figure}

For example, the point \(w=0,\ z=2\) lifts to eight but
disappears at sixteen. Thus the two entries for lifts to eight in
Figure~\ref{lp:fig-four} can give the same counts for two
distinct reasons. For unramified residue characteristic two
with \(r\ge2\), the fractions coming from Borels are \(1/l^2\)
and \(1/l\). In the split case with \(l=2,\ e=1\) this
separates the Borel contribution \(3\cdot2^{r-2}\)
inside the \(3\cdot2^r\) projective solutions for \(E\).
The count concerns the cyclic-quotient case of the lattice
problem. It does not enumerate sublattices with arbitrary
elementary divisors.

\paragraph{The role of the ground conic.}\label{lp:par-nonsplit}
The upper bounds \(r+2e\) and \(r+e\) on the two tests have
a direct meaning for any \(M\) over \(R\).
For \(E\) lift the annihilator of the plane at precision \(r+2e\)
to a class \(\bar u\), with representative \(u\in M\).
Then \(Q(\bar u)\in\pi^{r+2e}R\), so \(\tau(u)=2t\) for
some \(t\in R\). The element \(v=u-t1\) is primitive since
its class is primitive. It has trace zero and
\(4q(v)=Q(\bar u)\), so its reduction modulo \(\pi^r\)
gives the Borel by Theorem~\ref{lp:thm-two-planes}.
For \(E'\) the earlier cancellation is already intrinsic.
Conversely a point of the smooth conic over \(R_r\) lifts
through all higher finite levels.

If \(X_M(k)\) is empty, the very last levels at which any
Lie planes exist are \(2e\) for \(E\) and \(e\) for \(E'\).
Indeed the preceding tests with \(r=1\) rule out the next
levels. For \(E\) take a trace-zero element nonscalar modulo
\(\pi\), which exists by rank. Its class has \(Q\) divisible
by four. For \(E'\) every plane works up to level \(e\).
If \(X_M(k)\) is nonempty, it has compatible lifts, so
\(M\) splits over the completion. For example, take a lifted
square-zero line and act by \(M\) on the left ideal it generates.
On a splitting cover this ideal has rank two and the action
identifies the algebra with its endomorphism algebra. These
properties descend. All finite levels are therefore the
split ones considered above.

The program \path{verify_lie_planes.py} checks the two bracket
equations directly on the three projective charts over
\(\Z/2^r\Z\) through \(r=7\). It enumerates the solutions,
Borel images and reductions between levels for
\(\pi^e=2\) with \(e=1,2,3\) and residue field \(\F_2\).
\section{Dual Lie brackets and the quadratic form they forget}
\label{db:sec-dual}

On scan~22 of cote~82 Grothendieck observes that in
characteristic two the polar form has forgotten part of the
quadratic form. He proposes to describe the two Lie algebras
over a variable base \citep[scans~22--23, 27--32]{GrothCote82}.
How much of the conic of \S\ref{lp:sec-planes} can one recover
from them? Even given both brackets and the duality, there can
be an obstruction to realizing these data by a conic. The test in
Theorem~\ref{db:thm-obstruction} compares two affine planes.
One parametrizes splittings, the other quadratic forms. The map
between them squares the two translation coordinates.

We first explain why the same minors enter both brackets. This
also answers a question about derivations on scan~16. It is
important here that a volume and a bilinear form play different
roles.

\subsection{The Jacobi identity in the matrix of cofactors}
\label{db:sec-matrix}

Let \(E\) be a rank-three bundle on a scheme \(S\), let
\(E'=E^\vee\) and choose a generator \(\omega\) of \(\det E\).
Write \(\omega'\) for the dual generator. Use the isomorphisms
\[
  \alpha\colon\bigwedge^2E\longrightarrow E',\qquad
  \alpha'\colon\bigwedge^2E'\longrightarrow E
\]
given by exterior product and division by \(\omega,\omega'\),
respectively. Thus \(\langle z,\alpha(x\wedge y)\rangle\omega
=x\wedge y\wedge z\). A bilinear form \(\varphi\) determines
\(f\colon E\to E'\) by \(\langle y,fx\rangle=\varphi(x,y)\).
Grothendieck's two alternating products
\citep[scans~3--7, 9--10, (12), (38), (40 bis)]{GrothCote82}
are
\begin{equation}
 [\xi,\eta]'=f\alpha'(\xi\wedge\eta),\qquad
 [x,y]=\alpha'(fx\wedge fy)=f'\alpha(x\wedge y),\qquad
 f'=\alpha'(\bigwedge^2 f)\alpha^{-1}.
 \label{db:eq-products}
\end{equation}
This is the construction singled out in
\citet[questions on scans~3--26]{IVPro82}. For a fixed volume
every alternating product on \(E'\) occurs exactly once.

Take a frame \(e_1,e_2,e_3\) of volume \(\omega\) and its dual.
The columns for the first bracket are the products in the order
\(23,31,12\), just as in \eqref{lp:eq-KV}. This is the matrix
convention of \citet[Lemma~2.3 and Proposition~2.7(1),
pp.~7--9]{IVNosedaSnopce} for three-dimensional
\(\Z_p\)-lattices. They refer to Jacobson's \emph{Lie Algebras},
p.~13. Their change of basis \(U\) acts by
\(\det(U)U^{-1}AU^{-\mathrm t}\), since the columns on the
exterior square transform by the cofactors. They use full
derived rank to obtain symmetry. To see the possibilities
without that hypothesis, put
\[
 A=(\varphi(e_j,e_i))_{ij}
   =\begin{pmatrix}a&r'&q\\r&b&p'\\q'&p&c\end{pmatrix},
 \qquad B=C(A),\qquad \Delta=\det A,
\]
where \(C\) is the matrix of signed minors, with no transpose.
Thus \(A\) is the transpose of the array on scan~6. The letter
\(q\) here is a matrix entry. The matrices of \(f,f'\) are
\(A,B\), respectively.

\begin{proposition}[The two bracket maps]
\label{db:prop-jacobi}
The first product is a Lie bracket precisely when \(B\) is
symmetric. In that case the second is a Lie bracket too,
\(f\) is a Lie homomorphism, and \(f'f,ff'\) are multiplication
by \(\Delta\). The reverse map \(f'\) is a Lie homomorphism
exactly when \(\Delta^2=\Delta\).
\end{proposition}

\begin{proof}
For a matrix \(M\) put \(s(M)=(M_{23}-M_{32},M_{31}-M_{13},
M_{12}-M_{21})^{\mathrm t}\). These are the traces of the
three adjoint operators for the product with matrix \(M\).
In coordinates the first product is \(A(\xi\times\eta)\),
where \(\times\) denotes the three cyclic minors. Summing
\([[e'_1,e'_2]',e'_3]'\) and its cyclic translates gives
\[
                 A s(A)=s(B).
\]
Indeed the first coordinate on both sides is
\(a(p'-p)+q'r'-qr\), and the others follow by cycling.
This is the calculation of scans~6 and~5 in that order
\citep[K82-01, M01]{IVK82}. The Jacobiator is alternating,
so this one triple suffices. In particular every symmetric
matrix gives a Lie bracket. This applies to \(B\) once Jacobi
holds for \(A\).

The formula for \([x,y]\) gives \(f[x,y]=[fx,fy]'\) even
before imposing Jacobi. Now use
\begin{equation}
 C(A)^{\mathrm t}A=A C(A)^{\mathrm t}=\Delta I,\qquad
 C(B)=\Delta A,\qquad \det B=\Delta^2.
 \label{db:eq-minors}
\end{equation}
The last two follow from the first on the universal matrix
after inverting its determinant, hence in the polynomial ring
itself and over every base. Symmetry of \(B\) removes the
transpose in the first. Finally
\[
 [f'\xi,f'\eta]-f'[\xi,\eta]'
   =B(C(B)-A)(\xi\times\eta)
   =\Delta(\Delta-1)(\xi\times\eta).
\]
The three products of basis vectors under \(\times\) give a
basis, proving necessity as well as sufficiency.
\end{proof}

The transpose is significant in reading (42) on scan~11.
For \(A=I+E_{12}\), the upper left block of \(BA\) is
\(\left(\begin{smallmatrix}1&1\\-1&0\end{smallmatrix}\right)\)
\citep[K82-01, M03]{IVK82}. The symmetry hypothesis of scan~10
suffices, as does Jacobi alone. Compare
\citet[claims~4102--4103 and 4106--4108]{IVDossier82}.
If \(\Delta\) is a unit the criterion for the reverse map reads
\(\Delta=1\). For the split matrix \(F_0\) in
\S\ref{lp:par-sign}, it gives precisely \(6=0\) on the base.
Over \(\Z/6\Z\) this map has determinant \(4\) and is a Lie
homomorphism. Over \(\mathbf Q\) it is invertible as a linear
map and fails the bracket test
\citep[scan~15]{GrothCote82} \citep[K82-01, M05]{IVK82}.

\subsection{Which data does an infinitesimal isometry preserve?}
\label{db:sec-volume}

Assume henceforth that \(\varphi\) is symmetric. Write
\(\varphi'(\xi,\eta)=\langle f'\xi,\eta\rangle\).
The effect of replacing \((\omega,\varphi)\) by
\((\lambda\omega,\mu\varphi)\), with \(\lambda\) a unit,
is given by the factors
\[
 \begin{array}{c|cccccc}
 \text{datum} & f & f' & \Delta & [\, ,\,]' & [\, ,\,] & \varphi'\\ \hline
 \text{factor} & \mu & \lambda^2\mu^2 & \lambda^2\mu^3
    & \lambda\mu & \lambda\mu^2 & \lambda^2\mu^2
 \end{array}
\]
by \eqref{db:eq-products} and
\(\det f=\Delta(\omega')^{\otimes 2}\).
Here \(\Delta\) is the coefficient in the adapted frame.
Compare \citet[scans~11--13, 26]{GrothCote82} and
\citet[claim~4115]{IVDossier82}.

For two data sets with volumes in ratio \(\lambda\), the
brackets on \(E'\) coincide exactly when
\(f_1=\lambda^{-1}f\). If \(\Delta\) is a unit, the brackets on
\(E\) coincide exactly when \(f_1=\mu f\) with
\(\lambda\mu^2=1\). Indeed in the \emph{original} frames
\(\lambda C(A_1)=C(A)\). Taking determinants shows that
\(\det A_1\) is a unit. Taking cofactors gives
\(\lambda^2\det(A_1) A_1=\Delta A\), proving proportionality
by a global unit. Substitution gives the stated condition.
For a fixed volume this leaves the group scheme \(\mu_2\).
The unit hypothesis matters. All matrices whose two-rowed
minors vanish give the zero bracket on \(E\).

\paragraph{The sign in the trace calculation.}
\label{db:par-killing}
For the Killing forms the formulas are
\begin{equation}
        K_{E'}=-2\varphi',\qquad K_E=-2\Delta\varphi.
        \label{db:eq-killing}
\end{equation}
For instance the trace of the square of the first adjoint
operator is \(2(p^2-bc)\), and the trace of the product of the
first two is \(2(rc-pq)\). Cycling gives the first identity.
Apply it to \(B\) and use \eqref{db:eq-minors} for the second.
The weights are thus \(\lambda^2\mu^2,\lambda^2\mu^4\).
This gives the integral calculation proposed on scans~23--25
\citep{GrothCote82}. With the positive pairing of scan~20 the
first sign in (74) is positive. With the cofactor pairing it
is negative, giving exactly the two matrix traces of
\S\ref{lp:par-casimir}. See \citet[K82-02, Casimir forms]{IVK82}
and \citet[claim~4114]{IVDossier82}.

\begin{proposition}[The trace term]
\label{db:prop-trace}
If \(D\) is an endomorphism of \(E\) satisfying
\(\varphi(Dx,y)+\varphi(x,Dy)=0\), then
\[
 D[x,y]-[Dx,y]-[x,Dy]=(\operatorname{tr}D)[x,y].
\]
Thus \(D\) acts by derivations exactly when its trace annihilates
the ideal of two-rowed minors of \(f\).
\end{proposition}

\begin{proof}
For an isometry \(g\) we have \(fg=g^{-\mathrm t}f\).
The exterior square of \(g^{-\mathrm t}\) acts through
\((\det g)^{-1}g\) under \(\alpha'\). Hence
\(g[x,y]=\det(g)[gx,gy]\). Take \(g=1+\epsilon D\) over
the dual numbers and compare coefficients. The entries of the
matrix for the bracket generate the indicated ideal.
\end{proof}

This supplies the volume condition in passing from (52) to
(53) on scan~16. In the split model over \(\mathbf F_2\),
\(D=1_E\) satisfies (52) and has trace one, whereas
\([X,Y]=H\ne0\) \citep[K82-01, M04]{IVK82}.
The particular operators of the manuscript do preserve the
volume. In the order of the argument on scans~16, 18, 17, 19
\citep{GrothCote82}, define
\[
 \langle\rho(\xi)x,\eta\rangle=-\langle x,[\xi,\eta]'\rangle.
\]
By symmetry of \(f\) and alternation of exterior product,
\begin{equation}
 \rho(\xi)x=\alpha'(\xi\wedge fx),\qquad
 f\rho(\xi)x=[\xi,fx]',\qquad
 \rho(fx)y=[x,y].
 \label{db:eq-coadjoint}
\end{equation}
The negative transpose of the adjoint action is a
representation. It has trace zero by \(s(A)=0\). The first
formula gives \(\varphi(\rho(\xi)x,x)=0\) because \(fx\)
occurs twice in the exterior product. Polarizing gives (52),
so Proposition~\ref{db:prop-trace} applies. Moreover, if
\(\varphi\) is the polar form of a quadratic form, the
unpolarized identity is exactly its infinitesimal invariance,
also in characteristic two. Compare the argument concerning
the missing hypothesis in \citet[claims~4109--4110]{IVDossier82}.

\subsection{The two Lie algebras of a smooth conic}
\label{db:sec-groups}

Return to a quadratic form \(q\) on \(E\), with polar map \(f\).
For \(q=ax^2+by^2+cz^2+pyz+szx+rxy\) the divided discriminant is
\[
 d(q)=(4abc+psr-ap^2-bs^2-cr^2)(\omega')^{\otimes2}.
\]
Indeed expansion gives twice this coefficient in the determinant
of the universal polar matrix, and the change of frame is
\eqref{oqs:eq-half-discriminant-change}. Compare
\citet[Example~6.3.5, p.~86]{pqsVoight} and
\citet[scans~8--9, 73--74]{GrothCote82}.
The coefficient is a unit exactly when the equation defines
a smooth plane conic in every geometric fiber. Away from two
this follows by the gradient test. At two the polar matrix
has radical spanned by \((p,s,r)\) when this vector is nonzero.
The coefficient is then the value of \(q\) on the radical
generator. If all three entries vanish, the form over the
geometric field is a square. This is the ternary instance of
the test used in Theorem~\ref{pqs:thm-smoothness}.

For a smooth conic require the volume to satisfy
\begin{equation}
               d(q)=-(\omega')^{\otimes2}.
               \label{db:eq-orientation}
\end{equation}
This is (33) and (82) of the manuscript, with the dual power
fixed by the transformation law. The possible volumes form a
\(\mu_2\)-torsor for the fppf topology. Locally one must take a
square root of a unit. In particular \(\Delta=-2\) in such
a frame. At two the condition on \(d(q)\) retains information
lost in this last equality.

\begin{proposition}[The normalized ternary bundle]
\label{db:prop-group}
For \((E,q,\omega)\) as in \eqref{db:eq-orientation} there is
a degree-two Azumaya algebra \(M\), obtained by descent from
oriented isometries, with
\[
 \begin{array}{ccc}
 \widetilde G=\mathrm{SL}_1(M)&\longrightarrow&
        G=\mathrm{PGL}_1(M)=\mathrm{SO}(q)\\[2pt]
 \operatorname{Lie}(\widetilde G)=E&
       \xrightarrow{\ \ f\ \ }&\operatorname{Lie}(G)=E'.
 \end{array}
\]
The top row is the simply connected central cover, with
kernel \(\mu_2\). The bottom row is its differential with the
brackets of \eqref{db:eq-products}. The action of
\(\operatorname{Lie}(G)\) on \(E\) is \(\rho\).
\end{proposition}

\begin{proof}
The split comparison is conjugation on trace-zero matrices,
as in \citet[Example~C.6.2, pp.~359--360]{Conrad2014Reductive}.
Here is how it identifies both maps in that example. The
conic of \(-\det\) is the projective line by the image and
kernel construction in Theorem~\ref{lp:thm-two-planes}.
Conjugation acts there by the given projectivities. It
preserves the volume because it has determinant one on the
full matrix algebra and acts trivially on the trace quotient.
An isometry of determinant one inducing the identity on the
conic is scalar. Indeed the points with parameters
\(\infty,0,1\) give three independent lines, and fixing the
line with indeterminate parameter forces the three diagonal
entries equal by coefficient comparison. A scalar preserving
both \(q\) and the volume has square and cube one. Thus the
two maps between \(\mathrm{PGL}_2\) and \(\mathrm{SO}_3\)
are inverse over every base.

By \citet[Lemma~1.3, pp.~1--2]{ConradOrthogonalNotesC5} one
can put \(q\) in the form \(xy+z^2\) fppf locally. The ratio of
the resulting volume to the prescribed one has square one.
Multiplication of the last basis vector by that ratio corrects
it. The changes of such frames therefore act on the whole
matrix algebra by conjugation. Descent gives \(M\) and
identifies the oriented bundle with the trace kernel, with
\(q=-N\) and volume \(Y\wedge X\wedge H\). This realizes the
twist on scans~67--69 \citep[(21)--(31)]{GrothCote82}.

The split central cover is \(\mathrm{SL}_2\to\mathrm{PGL}_2\).
In type \(A_1\) the cocharacter lattice upstairs is generated
by the coroot \(t\mapsto\operatorname{diag}(t,t^{-1})\).
Thus the cover has simply connected geometric fibers. For
uniqueness, work locally with split groups and chosen pinnings.
A central isogeny from a simply connected group to the adjoint
group identifies root groups and on the tori is given by the
coroot lattice inclusion. These data determine the pinned map.
The source pinning above a fixed target pinning is forced by
the root group isomorphisms and the inverse image of the torus.
Thus the unique comparisons descend. This is the rank-one
case of \citet[Theorems~6.1.16--17, pp.~196--197, Exercise~6.5.2(i),
p.~235, and the discussion
on p.~254]{Conrad2014Reductive}. The scalar kernel \(\mu_2\)
is fixed in the descent. For the conjugation action of the full
linear group the kernel is instead all of \(\mathbf G_m\),
by commuting with the matrix units.

The trace duality and the differential were calculated in
\S\ref{lp:sec-trace}. The columns in the proof of
Theorem~\ref{lp:thm-two-planes} give exactly the two brackets.
Invariance of the trace pairing identifies the infinitesimal
action with the negative transpose. Explicitly
\(x\bar X+y\bar Y+h\bar D\) sends \(X,Y,H\) respectively to
\[
           hX-yH,\qquad xH-hY,\qquad -2xX+2yY.
\]
Thus this action remains faithful even at two. Also \(E'\)
has zero center over every base. Commuting with \(\bar D\)
forces \(x=y=0\), and commuting with \(\bar X\) forces \(h=0\).
\end{proof}

This supplies both isomorphisms in (93), including the one
deferred on scan~32. Equations~\eqref{db:eq-coadjoint} give the
two compatibilities of (92) on scan~30
\citep[scans~29--32]{GrothCote82}. Compare
\citet[claims~4104--4105, 4112--4113 and 4117]{IVDossier82}.
Where two is invertible \(f\) identifies the algebras. We turn
to the other extreme.

\subsection{The affine planes of the manuscript}
\label{db:sec-affine}

Suppose \(2=0\) on \(S\). We consider forms of the two
\emph{ordinary} Lie algebras, locally isomorphic for the fppf
topology, and take isomorphisms as arrows. For a quaternion
algebra the restricted square \(x\mapsto x^2=q(x)1\) on \(E\)
would supply extra information.

The point of departure is the Heisenberg algebra. Over a field
\citet[Proposition~1.2 and Example~5.1, pp.~2, 18]{IVGuldeStroppel}
recover its automorphisms by preserving the center and the
derived subalgebra. They credit M\"aurer and Stroppel, \S4.4,
for the reduced case. For the split algebra over any ring of
characteristic two, the proof in \citep[Theorem~45.1, pp.~219--220]{Hua2026}
gives the endomorphism formula and the tangent calculation,
and distinguishes the question of descent. We give the
relative argument of Grothendieck's scans~27--28
\citep{GrothCote82}, following the extensions in
\citet[claim~4116 and its reconstruction]{IVDossier82}.
The distinction between an affine plane and a vector bundle
will matter even for the automorphism group.

\begin{proposition}[Forms and couplings]
\label{db:prop-forms}
Forms of \(\mathfrak{sl}_2\) and \(\mathfrak{pgl}_2\)
are respectively equivalent to the following data, with \(V,W\)
of rank two, displayed in that order.
\begin{equation}
 \begin{aligned}
 &0\longrightarrow\det V\longrightarrow E
                          \xrightarrow{p} V\longrightarrow0,\\
 &0\longrightarrow W\longrightarrow E'
                          \xrightarrow{\pi}\mathcal O_S\longrightarrow0.
 \end{aligned}
 \label{db:eq-extensions}
\end{equation}
In the first row the bracket is \(p(x)\wedge p(y)\) in the
indicated line. In the second it is
\(\pi(\xi)\eta-\pi(\eta)\xi\). A coupling is a perfect
pairing in which \(W\) annihilates \(\det V\).
Coupled forms amount to the first extension with a
trivialization \(b\colon\det V\simeq\mathcal O_S\).
\end{proposition}

\begin{proof}
In the split \(E\) the only nonzero basic bracket up to order
is \([X,Y]=H=1\). Its derived line is its center, and wedge
on the quotient identifies its determinant with that line.
In the split \(E'\) the derived plane is spanned by
\(\bar X,\bar Y\). The adjoint action there is scalar with
coefficient \(\pi\), taking \(\bar D\) to \(1\).
These descriptions commute with base change. They descend
to the displayed sequences and give the two bracket formulas.
Conversely the sequences split locally, where those formulas
give exactly the split algebras. The same intrinsic subbundles
and maps force the isomorphisms to be just those of the
sequences, acting by the determinant on the first line and
by the identity on the second quotient.

In a coupling the two rows are dual, so that \(W=V^\vee\)
and the dual of \(\pi\) selects a generator \(z_0\) of
\(\det V\). This gives \(b(z_0)=1\). Conversely use the
dual extension and evaluation. The pairing on \(V\) given
by \(b(v\wedge w)\), also denoted by \(b\), is alternating
and perfect.
\end{proof}

The splittings of the first row form a torsor under
\(\mathcal Hom(V,\det V)\simeq V\). The fiber \(\pi=1\)
in the second row is a torsor under \(W\). Each construction
is reversible by gluing split sequences with the given
translations. In the coupled case a splitting \(s\) determines
the functional with value one on \(z_0\) and zero on \(s(V)\).
This identifies the two affine planes using \(b\).
In a symplectic frame \(v,w\), the volume of \(E\) is
\(s(v)\wedge s(w)\wedge z_0\), independent of \(s\) and of
the symplectic frame. The polar map and its cofactor are
\[
 f\colon E\xrightarrow{p}V\xrightarrow{b}V^\vee
                      \hookrightarrow E',
 \qquad f'(\xi)=\pi(\xi)z_0.
\]
Indeed their matrices are \(F_0,C(F_0)\) reduced modulo two.
The brackets above are \eqref{db:eq-products} in these frames
and the action is \eqref{db:eq-coadjoint}. In particular the
kernel of each map is the image of the other.

\paragraph{When the automorphism sequence splits.}
\label{db:par-split}
For the first row, choose a splitting locally and write
a section as \((v,z)\) with \(z\) in \(\det V\).
The formula of \citep[Theorem~45.1, pp.~219--220]{Hua2026} becomes
\[
      (v,z)\longmapsto
           (gv,h(v)+(\det g)z).
\]
Preservation of brackets forces the coefficient of \(z\)
and puts no condition on \(h\). The determinant of the full
map is \((\det g)^2\), so the units are obtained precisely for
\(g\) invertible. Fixing \(z_0\) cuts out \(\det g=1\).
In the second row the corresponding automorphisms are
\((w,t)\mapsto(gw+tu,t)\), with \(g\) invertible and \(u\)
arbitrary. This gives smooth automorphism schemes of relative
dimension six for the single algebras and five for the pair.
It also recovers the ranks six and five in the same theorem for derivations of
the first algebra and those killing \(z_0\), by taking
\(g=1+\epsilon D\), \(h=\epsilon h_1\) and using
\(\det g=1+\epsilon\operatorname{tr}D\).

For the pair there is therefore an exact sequence of group
schemes, with the vector bundle written additively,
\[
  1\longrightarrow V^\vee
     \longrightarrow\underline{\operatorname{Aut}}(E,E',\langle\, ,\,\rangle)
     \longrightarrow\mathrm{SL}(V)\longrightarrow1.
\]
It splits exactly when the vector bundle extension splits.
Indeed a splitting of the extension gives the block diagonal
action. Conversely restrict a group section to the scalar
\(\mu_2\subset\mathrm{SL}(V)\). It acts trivially on
\(z_0\) and with weight one on \(V\). The weight-one
subbundle of \(E\) maps isomorphically to \(V\). This
argument works in characteristic two. A coaction with values
in \(\mathcal O_S[t]/(t^2-1)\) has coefficients at \(1,t\)
which are complementary projections by coassociativity and
the counit. The same proof applies to the single algebras
using the scalar subgroup of \(\mathrm{GL}(V)\) or
\(\mathrm{GL}(W)\) of square one. Thus the semidirect
products on scan~28 describe the groups in a choice of origin.

\subsection{When a coupled pair comes from a quaternion algebra}
\label{db:sec-lifting}

For a rank-two bundle \(U\) the determinant on
\(\operatorname{End}_0(U)\) illustrates the information
that is missing. In the curve setting of
\citet[Lemma~4.1, pp.~4--5]{IVPauly}, the quotient by the
homotheties is
\[
                  F_S^*U\otimes(\det U)^{-1}
\]
for the absolute Frobenius \(F_S\). The transition calculation
is exactly the one in Proposition~\ref{lp:prop-Frob}, so it
works over any scheme in characteristic two. The determinant
is one on the distinguished central generator, and its polar
form is the pullback of \(b\). We want to impose these two
conditions on the given extension, allowing also quaternion
algebras which are only locally matrix algebras.

Let \(T\) be the affine plane of splittings of the first row of
\eqref{db:eq-extensions} after the identification by \(b\).
Let \(\mathcal R_b\) be the sheaf of quadratic forms
on \(V\) with polar form \(b\). To see its affine structure
use the sequence of \citet[\S1, p.~2]{IVPauly},
\[
 0\longrightarrow F_S^*(V^\vee)
   \longrightarrow \operatorname{Sym}^2(V^\vee)
   \xrightarrow{\mathrm{pol}} \bigwedge^2V^\vee
   \longrightarrow 0.
\]
In a frame the first map sends the pulled back dual basis
to the two pure squares and the last reads off the mixed
coefficient. This proves exactness over every base, including
nonreduced ones. Thus \(F_S^*T\) and \(\mathcal R_b\)
are torsors under the same bundle \(F_S^*(V^\vee)\).

\begin{theorem}[The obstruction for a specified extension]
\label{db:thm-obstruction}
A coupled pair is isomorphic to the trace pair of a
degree-two Azumaya algebra exactly when
\begin{equation}
       F_S^*[T]=[\mathcal R_b]
       \quad\text{in } H^1(S,F_S^*(V^\vee)).
       \label{db:eq-obstruction}
\end{equation}
More precisely the compatible quadratic forms \(q\) on \(E\)
with \(q(z_0)=1\) and polar form \(p^*b\) are in bijection
with equivariant isomorphisms \(F_S^*T\simeq\mathcal R_b\).
When they exist these choices form a torsor under
\(H^0(S,F_S^*(V^\vee))\), with the paired data held fixed.
\end{theorem}

\begin{proof}
Given \(q\), a local splitting \(s\) gives \(Q_s=q\circ s\).
For \(h\in V^\vee\) one has
\[
              Q_{s+hz_0}(v)=Q_s(v)+h(v)^2 .
\]
In particular the map \(s\mapsto Q_s\) factors through
relative Frobenius on the affine plane of splittings. On
\(F_S^*T\) it is a translation in the indicated coordinates,
hence is an isomorphism of torsors. Conversely such an
isomorphism gives the \(Q_s\) with the displayed change law.
The formula
\[
                 q(s(v)+az_0)=Q_s(v)+a^2
\]
is then independent of \(s\). Equivalently, if two chosen
splittings differ by \(h_{ij}z_0\) on an overlap, their
quadratic forms must differ by \(h_{ij}^2\). This is
\eqref{db:eq-obstruction} in translation cocycles. Two
choices differ by a global section of the translation bundle.

In a symplectic frame the ternary polynomial is
\(xy+Ax^2+By^2+z^2\). Its divided discriminant is one, so
Proposition~\ref{db:prop-group} constructs \(M\), preserving
the brackets, pairing and distinguished generator. Conversely
a trace pair has the required \(q=-N|_E\) by
\eqref{lp:eq-two}. Thus the criterion concerns the given
paired Lie algebras. Counting the forms on a fixed pair does
not count isomorphism classes of quaternion algebras.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node (s) at (0,0) {\(s\)};
\node (sh) at (5.7,0) {\(s+h z_0\)};
\node (u) at (0,-1.45) {\(s^{(2)}\)};
\node (uh) at (5.7,-1.45) {\(s^{(2)}+h^{(2)}\)};
\node (q) at (0,-2.9) {\(Q_s\)};
\node (qh) at (5.7,-2.9) {\(Q_s+h^2\)};
\draw[->] (s)--node[above]{change of splitting} (sh);
\draw[->] (s)--(u);
\draw[->] (sh)--(uh);
\draw[->] (u)--node[above]{pulled back translation} (uh);
\draw[->] (u)--(q);
\draw[->] (uh)--(qh);
\draw[->] (q)--node[above]{change of pure squares} (qh);
\node at (2.85,-.68) {\(F_{T/S}\)};
\node at (2.85,-2.16) {\(\simeq\)};
\node[anchor=west] at (7.55,0) {\(T\)};
\node[anchor=west] at (7.55,-1.45) {\(F_S^*T\)};
\node[anchor=west] at (7.55,-2.9) {\(\mathcal R_b\)};
\end{tikzpicture}
\caption{The change of origin in Theorem~\ref{db:thm-obstruction}.
In a frame \(h=rx+uy\) changes the two pure coefficients by
\(r^2,u^2\). The isomorphism in the lower square is the extra
datum needed to recover the conic.}
\label{db:fig-squares}
\end{figure}

\paragraph{Comparison with the weak obstruction.}
\label{db:par-weak}
For \(\operatorname{End}(V)\) with the adjoint involution
\(\sigma\) of \(b\), the \emph{right} side of
\eqref{db:eq-obstruction} is the weak obstruction of
\citet[Proposition~3.4, pp.~18--20, Remark~3.19, p.~26,
and Theorem~5.2(ii), p.~33]{IVGilleNeherRuether}.
Here is the identification of the coefficient bundles as well
as the classes. Their torsor consists of local \(L\) satisfying
\(L+\sigma L=1\), modulo the image of \(1-\sigma\). In
a symplectic frame \(L+\sigma L=(\operatorname{tr}L)I\)
and this image is the scalar line. Their quadratic pair
evaluates on the rank-one map \(w\mapsto v b(v,w)\) by
taking the trace of its product with \(L\). Thus the form is
\[
             v\longmapsto b(v,Lv).
\]
For \(L=\left(\begin{smallmatrix}a&c\\d&e\end{smallmatrix}\right)\)
this is \(dx^2+(a+e)xy+cy^2\). This identifies the trace-one
classes with \(\mathcal R_b\) and trace-zero classes with
\(F_S^*(V^\vee)\), compatibly with translation. The
calculation on endomorphisms therefore tests for a refinement
on \(V\). For a refinement on \(E\) with the prescribed
central value there is also the left side of
\eqref{db:eq-obstruction}.

\paragraph{Three ways the two classes can compare.}
\label{db:par-examples}
On an affine base both vanish, by splitting the surjections of
vector bundles in the two sequences. The next examples show
why neither vanishing alone is the right general condition.

\emph{There is a refinement on the quotient but none with the prescribed central value upstairs.}
Take \(S=\mathbf P^1_{\mathbf F_2}\),
\(V=\mathcal O(2)\oplus\mathcal O(-2)\), with \(b\) from
the determinant. The product of the summands refines \(b\).
For \(E\) take the extension obtained by adjoining the identity
of \(\mathcal O(-2)\) to the surjection in
\[
  0\longrightarrow\mathcal O
  \xrightarrow{(X,Y)^{\mathrm t}}\mathcal O(1)^2
  \xrightarrow{(Y,X)}\mathcal O(2)\longrightarrow0.
\]
Exactness follows on the two coordinate charts. Even after
Frobenius pullback the surjection does not split. There is
no nonzero map from \(\mathcal O(4)\) to either
\(\mathcal O(2)\) or \(\mathcal O(-4)\). Thus \(F_S^*T\)
has no section, and the prescribed pair cannot arise.

\emph{The extension need not split even if both classes vanish.}
For \(m=2,3\) glue the two affine charts with coordinate rings
\[
       A_m=\mathbf F_2+t^m\mathbf F_2[t],\qquad
       B=\mathbf F_2[t^{-1}]
\]
on the common Laurent ring, inverting \(t^m\) and \(t^{-1}\)
respectively. Call the resulting reduced curve \(S_m\).
For \(m=2\) use \(V=\mathcal O^2\) and glue the two copies of
\(E\) by \((x,y,z)\mapsto(x,y,z+tx)\), from the \(B\)-chart
to the \(A_2\)-chart. A splitting would require
\(t\in A_2+B\), impossible by the coefficient of \(t\).
But \(t^2\in A_2\). The two polynomials \(xy+z^2+t^2x^2\)
on the first chart and \(xy+z^2\) on the second agree on the
overlap. The pair comes from a quaternion algebra although
its automorphism sequence has no group section.

\emph{Both classes can be equal and nonzero.}
On \(S_3\) take the rank-two bundle \(U\) with transition
\(\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)\)
in the same direction. Put \(M=\operatorname{End}(U)\).
As in Pauly's computation, conjugation on the trace kernel
gives
\[
      (x,y,z)\longmapsto (x+t^2y,y,z+ty),\qquad
      \begin{pmatrix}z&x\\y&z\end{pmatrix}\in E.
\]
Consequently \(xy+z^2\) glues, and the quotient \(V\) has
shear \(t^2\). Suppose there were a global refinement of \(b\)
on \(V\). Write it as \(a_i x^2+xy+c_i y^2\) on each chart.
The two \(a_i\) agree, so their common value \(a\) lies in
\(A_3\cap B=\mathbf F_2\). Comparing the other coefficients
gives
\[
                t^2+a t^4\in A_3+B.
\]
The term \(t^2\) makes this impossible. Thus the symplectic quotient of the trace kernel in
\(\operatorname{End}(U)\) has nonzero weak obstruction. By
\eqref{db:eq-obstruction} the extension contributes the very
same class. Replace it by the split extension of this same
\(V\). Now the left side vanishes and the right side is
unchanged, so the resulting pair admits no such realization.
This explains why one must keep
the affine plane, including its translations, in passing from
scans~27--28 to the quaternion description on scan~69.

The program \path{verify_brackets.py} checks the cofactor and
trace identities in small rings and the change of splitting
over the dual numbers.
\section{Recovering a quaternion algebra from its conic}
\label{cd:sec-dictionary}

Does the conic remember the algebra even when it has no section?
In his account of Brauer schemes Grothendieck passes between
a twisted projective space and a matrix algebra by descending
the action of the same projective linear group on both
\citep[\S\S8.1--8.5, pp.~216--218]{GrothendieckBrauerI1966C7}.
In rank two we can see the algebra on the curve itself. Push
down the middle term of the Euler sequence. What if we use
first jets of tangent vectors instead? This is the question on
scan~86 of cote~93 \citep{GrothCote93}. The two extensions
on the curve differ by a factor of \(-2\). Over a base of
characteristic two even their direct images can be
nonisomorphic as vector bundles
(Theorem~\ref{cd:thm-jets} and Example~\ref{cd:ex-plane}).

There is a quite different use of jets on the next sheet.
Once a section has been marked, its second infinitesimal
neighborhood determines the entire pointed curve, in every
characteristic. This time one must keep the multiplication.
We shall recover the same curve from the bracket on a
rank-two bundle alone.

\subsection{The nine descriptions and their comparison maps}
\label{cd:sec-nine}

In cote~82 the heading on scan~57 announces the isomorphism
of the projective group with the special orthogonal group.
The next three sheets ask for considerably more. Given three
descriptions of a conic, identify the passage from the first
to the third with the passage by way of the second, compatibly
with all changes of base \citep[scans~57--64, especially (7)
and (8)]{GrothCote82}. The two Lie algebras explain the
qualification about the prime two in both versions of the list.
Compare the question in \citet[scans~57--69]{IVPro82},
the reading of
the counts on pp.~57--59 by Claude Opus~5.5 and the descent
calculation in \citet[claim~4124]{IVDossier82}.

Write \(H_0=\mathrm{PGL}_2\). We use groupoids over schemes,
with isomorphisms as arrows over a fixed base \(S\). A form
is locally isomorphic for the fpqc topology to the indicated
model. Here are the entries of scan~58, in numerical order.
The symbols \(E,E',q,G,\widetilde G\) for the corresponding
objects are those of \S\ref{lp:sec-trace}.

\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
 & Object over \(S\)\\
\midrule
\(C_0\) & a right \(H_0\)-torsor \(R\)\\
\(C_1,\ C'_1\)& forms \(G,\widetilde G\) of
               \(\mathrm{PGL}_2,\mathrm{SL}_2\), respectively\\
\(C_2,\ C'_2\)& forms \(E',E\) of
               \(\mathfrak{pgl}_2,\mathfrak{sl}_2\) as Lie algebras\\
\(C_3\)& an Azumaya algebra \(M\) of rank four\\
\(C_4\)& a ternary bundle with form \(q\) and volume
          \(\omega\) satisfying \eqref{db:eq-orientation}\\
\(C_5\)& a form \(C\) of the projective line\\
\(C'_5\)& a form of a projective plane with a smooth conic in it\\
\bottomrule
\end{tabular}
\end{center}

In \(C'_5\) the conic is given as a subscheme. No equation or
hyperplane bundle is chosen. In \(C_4\) the volume generates
\(\det E\) and the divided discriminant is the negative
square of the \emph{dual} generator. This normalization
accounts for the difference between this description and a
classification with discriminant twists allowed. Compare the
account of the correspondence of Knus in
\citet[Theorem~2.10, pp.~19--20, and Theorem~3.1,
p.~24]{IVBalaji93}.

\begin{proposition}[Comparison by frames]
\label{cd:prop-frames}
Omit \(C_2,C'_2\) over an arbitrary base and include them
when \(2\) is invertible. Each of the remaining entries
determines each other entry functorially. The isomorphisms
comparing composites commute on every ordered quadruple.
\end{proposition}

\begin{proof}
Choose the split models \(A_i\). Take the right regular
torsor, use conjugation on matrices and their groups and
Lie algebras, and use the standard projective action on lines.
On the ternary model take
\(q(xX+yY+zH)=xy+z^2\) and the volume
\(Y\wedge X\wedge H\) of \S\ref{lp:sec-trace}.
The plane model is its projectivization with the zero conic.
We first check the assertion left as a comparison of
automorphism groups on scan~63. In each case the indicated
action identifies \(H_0\) with the full automorphism sheaf.

On the regular right torsor the automorphisms are left
translations. For the two groups the based root datum of
type \(A_1\) has trivial automorphism group. Thus every
automorphism is inner as a sheaf, with the adjoint group as
automorphism group. This is the pinned automorphism theorem
of \citet[Theorem~1.3 and Lemma~1.4, pp.~195--196]{IVDemazure24},
in the form of \citet[Theorem~7.1.9(3) and Example~7.1.10,
pp.~245--247]{Conrad2014Reductive}. For matrices, the images
of the diagonal matrix units split the free module into two
lines. Choose a generator of the first locally and transport
it to the second by the image of \(E_{21}\). This implements
the automorphism by conjugation, uniquely up to a common
scalar. This is the local argument behind the innerness
result of Auslander and Goldman as given in
\citet[Theorem~5.10 and Corollary~5.11,
pp.~212--213]{GrothendieckBrauerI1966C7}.

For the projective line, a projectivity is determined by the
images of \(0,1,\infty\), and any automorphism is projective
locally on the base, by pulling back the degree-one bundle
and its sections. The embedding by the relative
anticanonical system extends each such automorphism to the
plane. Locally this is the complete system of quadratics.
The restriction of linear forms on the plane to that system
is an isomorphism, so the extension is unique. The same
system on a form of the line gives its plane over \(S\).
Conversely, a smooth plane conic is locally of this kind
by the split calculation in Proposition~\ref{db:prop-group}.
For the restriction of projectivities alone, even for a
singular plane conic, see Proposition~\ref{rf:prop-plane-restriction}.
Smoothness is needed here to identify the curve as a form
of the projective line.
That proposition also proves the automorphism assertion for
the oriented ternary model. Forgetting the volume here would
enlarge the group. Indeed the determinant of an isometry
has square one by the transformation law for \(d(q)\).
Scalar matrices in \(\mu_2\) split this determinant, giving
\(\mathrm O(q)=\mathrm{SO}(q)\times\mu_2\).

Finally suppose \(2\) invertible. The trace-zero representative
identifies the two Lie models. For the field calculation
compare \citet[Lemma~13, p.~16]{IVAlberca93}. Over a ring
the Killing form on that representative is
\(4\tau(uv)\) by \eqref{db:eq-killing}. A Lie automorphism
therefore preserves \(q(u)=\tau(u^2)/2\) and the alternating
form \(\tau(u[v,w])\). The latter takes the value \(-2\)
on \(Y,X,H\), so it fixes the volume too. This proves the
assertion by the same orthogonal comparison. Even without
inverting \(2\) the projective action on the trace kernel
is faithful, since commuting with \(X,Y\) forces a matrix to
be scalar. The action on its dual is faithful as well.
But the larger automorphism groups in
Proposition~\ref{db:prop-forms} prevent the reverse argument
in characteristic two. In the projective Lie model the
automorphism group over such a field is
\(\mathrm{GL}_2\ltimes\mathbb G_a^2\), from the choice
of a basis of the derived plane and a lift of \(1\)
\citep[C-SA04-235, scans~86 and~88]{IVDossier93}.

To construct all the comparisons, put
\[
  T_i(A)=\underline{\operatorname{Isom}}(A_i,A),\qquad
  U_i(R)=R\times^{H_0}A_i,\qquad F_{ij}=U_jT_i .
\]
The right action on frames is by precomposition. We use
\((r h,x)\sim(r,hx)\) in the associated object. Each
construction is effective. For bundles with operations this
is descent of modules and their maps, for groups it is affine
descent, and the anticanonical embedding handles the curves
and planes. Conversely normalized forms have split frames
locally by Proposition~\ref{db:prop-group}. Evaluation
\([a,x]\mapsto a(x)\) gives \(U_iT_i(A)\simeq A\).
The inverse comparison on torsors is the frame map
\[
 R\longrightarrow T_iU_i(R),\qquad
 r\longmapsto\bigl(x\longmapsto[r,x]\bigr).
\]
It is equivariant and hence an isomorphism of torsors.
These maps satisfy both triangle identities. A frame \(a\)
followed by evaluation sends \(x\) to \(a(x)\), and a pair
\([r,x]\) evaluated using the displayed frame returns
\([r,x]\). Now contract \(T_jU_j\) by the inverse frame map
in \(F_{jk}F_{ij}\). In a composite of three passages the two
contractions commute by naturality. Locally they simply use
the same initial frame to evaluate all three objects. Both
constructions commute with pullback.
\end{proof}

This gives the \(9\cdot8\) directed equivalences and
\(9\cdot8\cdot7\) comparisons on distinct indices counted in
the revised list. Earlier counts survive on scans~59--60,
including eleven objects and three starred cases. On scan~58
the two double primes have been struck through. The
inverse-transpose automorphism of \(\mathrm{GL}_2\) moves
its central torus by inversion. On \(\mathfrak{gl}_2\)
negative transpose already moves scalars in characteristic
zero. Conjugation cannot supply either automorphism.
The two deletions thus matter to the argument.

\paragraph{Recovering the algebra and the flag.}
\label{cd:par-flag}
Here are direct ways of making the comparisons in
(9)--(31) of \citet[scans~64--69]{GrothCote82}. Conjugation
identifies the twist of \(H_0\) with the automorphism group
of each associated object in the proposition, since a
change of frame acts on automorphisms by conjugation.
Starting from \(M\), the two groups are \(\mathrm{PGL}_1(M)\)
and \(\mathrm{SL}_1(M)\). Their Lie algebras are the scalar
quotient and trace kernel. Conversely, from the ternary form
we can take the even Clifford algebra. In the matrix model
\(u^2=q(u)1\) for trace-zero \(u\). Multiplication induces
\[
                 C^{+}(E,q)\longrightarrow M .
\]
The images \(1,XY,XH,YH\) are a basis, and the defining
Clifford relations reduce all even products to their span.
The construction is equivariant, so this recovers \(M\)
after descent too.

Let \(B_0\) stabilize the first coordinate line. The point
of \(R/B_0\) represented by \(r\) is that line in the frame
\(r\). Its stabilizer is the twist of the Borel in this
frame, independently of the representative. This identifies
\(C=R/B_0\) with the scheme of Borels in either group.
The opposite Borel fixes the second line. Thus the symbols
for the two points in (11) refer to opposite flags, even
if read alike. We denote the first line by \(0\) and
the second by \(\infty\). In (15) the variable point belongs to the
twisted curve. Its coordinate in a frame belongs to the
split one. Compare \citet[scans~64--66]{IVK82} and the interpretation of
these scans by Claude Opus~5.5.

The ideal description on scan~86 of cote~93 is left-handed
\citep[claim~1295]{IVDossier93}. To compare it with the
right ideals of \citet[Corollary~2.17, p.~30]{IVRuether93},
write \(M=\operatorname{End}(V)\) locally. A line
\(\ell\subset V\) gives the quotient \(V\to V/\ell\).
It gives a right ideal of endomorphisms with image in \(\ell\)
and a left ideal of endomorphisms vanishing on \(\ell\).
Adjugation \(u\mapsto\tau(u)1-u\) interchanges them, as one
sees with \(\ell\) first in a basis. For a rank-two right
ideal locally a direct summand, multiplying by matrix units
separates the columns and moves either column to the other
place. The ideal is therefore two copies of a common column
submodule, necessarily a line summand by the quotient
condition. Adjugation gives the converse for left ideals.
The proof works after arbitrary base change.

One must also specify which inverse image is meant in
(57) on scan~77 of cote~82. Take the Borel plane in
\(E'=M/\mathcal O_S1\). Its inverse image in \(M\) is the
rank-three algebra preserving \(\ell\). Its units give the
inverse image in \(M^\times\), its norm-one units the Borel
in \(\widetilde G\). The respective scalar kernels over the
projective Borel are \(\mathbb G_m\) and \(\mu_2\).
These quotients are fppf sheaf quotients. In the second one
a square root of the norm may be needed. In characteristic
two \(\mathfrak{pgl}_2\) is itself solvable. Using maximal
solvable Lie subalgebras to define the flag would lose the
curve. The actual planes in the two Lie algebras are
distinguished in Theorem~\ref{lp:thm-two-planes} and
Proposition~\ref{lp:prop-Frob}.

\subsection{Two lifting problems for the projective group}
\label{cd:sec-lifts}

What can the rank-two module on scans~86--87 of cote~93
mean when the curve has no point? The qualification on the
first sheet, that the degree-one bundle is chosen locally,
is decisive \citep{GrothCote93}. We write \(V\) for the
module called \(E\) there. The ambiguity concerns both the
existence of \(V\) and its asserted representation. Compare
\citet[claims~1295, 1303, 1315--1316]{IVDossier93}.

Let \(p:C\to S\) be the conic. Given a line bundle \(L\)
of relative degree one, put \(V=p_*L\). The evaluation
\(p^*V\to L\) identifies \(C\) with the bundle of line
quotients of \(V\), or equivalently with the bundle of
kernel lines in \(V\). Then \(M=\operatorname{End}(V)\).
Two choices of \(L\) differ by \(p^*N\) for a line bundle
\(N\) on the base, since evaluation for their degree-zero
ratio is an isomorphism. These assertions reduce by flat
base change to the projective line, where cohomology and
base change apply to \(\mathcal O(1)\) and \(\mathcal O\).
Conversely, from an identification \(M=\operatorname{End}(V)\)
the ideal construction gives the curve and the universal
quotient. Thus a global \(L\), a lift of \(R\) to
\(\mathrm{GL}_2\), and a splitting of \(M\) are equivalent
existence conditions. Their obstruction is the Brauer class
\citep[\S\S5.13 and 8.1--8.5]{GrothendieckBrauerI1966C7}.

Here is where the convention on projective spaces
matters. In the description by a complete linear system
\citep[\S6.14]{IVIBFrames}, the points of the curve map
to \(\mathbb P(V)\). Sections up to scalar are parametrized
by \(\mathbb P(V^\vee)\), since a line in \(V\) gives a
line quotient of \(V^\vee\). On a triple overlap let two
successive identifications of the local degree-one bundles
differ from the third by a scalar \(c\). On direct images
the discrepancy is \(c\), on their duals \(c^{-1}\).
These are the respective discrepancies for the two
tautological quotients. In rank two the determinant
trivializes the \emph{square of the obstruction class},
so its sign alone cannot distinguish the conventions.

Likewise, for the complete plane embedding \(i\) of the
conic, a projectivity fixing the map \(i\) is the identity.
A projectivity fixing its image may act on the source by
any automorphism. Indeed the kernel and surjectivity of
restriction are exactly the two assertions of
Proposition~\ref{rf:prop-plane-restriction}. The argument
there works after arbitrary base change, even for the
singular plane quadrics covered by that proposition.

Even with a chosen splitting there is no linear action of
\(\mathrm{PGL}(V)\) on \(V\) inducing the indicated
projective action over a nonempty base. On a geometric
fiber pull such an action back to \(\mathrm{SL}_2\).
It differs from the standard representation by a character,
since the ratio is scalar. The character is trivial on
both root groups and hence trivial on \(\mathrm{SL}_2\).
But the standard representation restricts on the central
\(\mu_2\) to scalar multiplication, nontrivial as a morphism
of schemes even at two. There are genuine actions of
\(M,M^\times,\mathrm{SL}_1(M)\) and the trace kernel after
a splitting has been chosen. When \(2\) is a unit we can
also let \(E'\) act via the trace-zero representative.
This last Lie action cannot integrate to the indicated
projective action on vectors. The precise sense of the
adjective on scan~87 remains uncertain.

\paragraph{The line of implementers.}
\label{cd:par-implement}
There is a similar issue even for an individual projectivity.
For \(\theta\in\operatorname{Aut}_S(M)\) put
\[
  I_\theta=\{u\in M:\ u m=\theta(m)u\text{ for all }m\in M\}.
\]
Locally for the flat topology this is the line spanned by
an implementing matrix. Hence it is a line subbundle and
the norm gives an isomorphism \(I_\theta^{\otimes2}\simeq
\mathcal O_S\). Every local generator is invertible. This
proves Zariski local innerness and makes \([I_\theta]\) the
exact obstruction to global innerness. In particular
\(\operatorname{Pic}(S)[2]=0\) suffices. For a lift of
norm one the trivialization of the square must also match.

This sharpens the sufficient condition on
\citet[scan~114]{GrothCote83}. There is a further distinction
in the canceled passage there, noted in
\citet[claim~4252]{IVCote83Dossier}. Take the diagonal
subalgebra of a matrix algebra. Interchanging the basis
vectors preserves it but exchanges its idempotents.
Conjugation by a diagonal unit fixes it pointwise.
For a quadratic subalgebra as in Proposition~\ref{sg:prop-j}
it is the latter condition that gives its own units modulo
scalars. See \eqref{sg:eq-normalizer} for the extra action.
Adjugation on the whole quaternion algebra reverses products.

\paragraph{The determinant and the lifting gerbe.}
\label{cd:par-gerbe}
The second problem is lifting \(R\) to \(\mathrm{SL}_2\).
We follow the distinction in the manuscript on the
\emph{Longue Marche}, \citet[D.11--D.14]{IVLMD93}. The
gerbe of such lifts has band \(\mu_2\), with class
\(\delta(R)\in H^2_{\mathrm{fppf}}(S,\mu_2)\). Indeed two
lifts are locally isomorphic over \(R\), and an automorphism
over \(R\) is central of square one. Extending the band to
\(\mathbb G_m\) gives the first obstruction. If \(V\)
already exists, all that remains is to choose \(N\) with
\[
                 N^{\otimes2}\simeq(\det V)^{-1}.
\]
Thus \(\delta(R)\) is the flat Kummer class of this line
bundle. For \(V=\mathcal O\oplus\mathcal O(1)\) on the
projective line over a field the Brauer class vanishes
and this class does not.

Conversely, a vanishing \(\delta\) need not determine the
curve. The example of \citet[D.12]{IVLMD93} takes
\(\mathcal O^2\) and \(\mathcal O(1)\oplus\mathcal O(-1)\)
on that same base. Each has trivial determinant. A line
twist identifying them would have square one and hence be
trivial. But after twisting both by \(\mathcal O(-1)\),
only the second has a nonzero global section.

There is a way to retain the bundle on the gerbe itself.
For the twisted-sheaf criterion over an integral Noetherian
base see \citet[Proposition~3.1.2.1(ii),(iv),
pp.~8--9]{IVLieblich93}. In the present case the following
argument works over any \(S\). Keep the tautological
rank-two bundle with trivialized determinant on the gerbe
of lifts. The band acts by its standard scalar character
(weight one). Conversely, on a banded \(\mu_2\)-gerbe with
such a bundle, its endomorphism algebra descends to \(S\).
Indeed the action of inertia cancels, so any two local
identifications give the same descent map for the algebra.
Frames respecting the determinant then give a morphism to
the lifting gerbe for the descended projective frames.
It induces the identity on the band and is locally an
equivalence, hence is an equivalence carrying the given
bundle to the tautological one. Retaining only the banded
gerbe loses precisely the extra choice required in this
construction.

\paragraph{What remains over a field.}
\label{cd:par-field}
Over \(K\), flat Kummer theory identifies
\(H^2(K,\mu_2)\) with \(\operatorname{Br}(K)[2]\). In a
fixed degree the Brauer class determines the algebra. Indeed
its division representative determines the matrix size.
Thus the classes of forms of the line are exactly those with
index dividing two. Here and below compare the object and
arrow calculations in \citet[D.13--D.14]{IVLMD93}.

For example, over \(\mathbb Q(t_1,t_2,t_3,t_4)\) the class of
\[
             (t_1,t_2)\otimes(t_3,t_4)
\]
has order two and index four. Extend scalars to the iterated
Laurent series field in these variables, with the last
variable tested first in the rank-four valuation. Give the
two standard anticommuting generators of each quaternion
algebra half the respective values of their squares.
The sixteen ordered basis monomials then have distinct
values modulo the integral value lattice. Each nonzero sum
has a unique least term, including the values of the
coefficients. The product of least terms is the unique least
term of the product, since multiplying basis monomials
preserves the assigned sums of values. This proves absence
of zero divisors, hence division, also before the extension.
Each factor is isomorphic to its opposite by adjugation,
so the class has order dividing two.

For arrows there is a second distinction. Two projective
automorphisms differ by the action of \(\widetilde G(K)\)
precisely when their norm classes agree. In fact
\[
 G(K)/\operatorname{im}\widetilde G(K)
 \ \simeq\ N(M^\times(K))/K^{\times2}
 \ \subseteq\ K^\times/K^{\times2}.
\]
The implementing line over a field is free, and rescaling a
generator multiplies its norm by a square. The torsor of
norm-one choices is the corresponding square-root torsor.
The inclusion is the map on components to the band-preserving
automorphisms of the lifting gerbe. To see the target, a
local identification of such an automorphism with the
identity varies by \(\mu_2\). Its choices form a torsor,
and twisting by a torsor gives the inverse construction.
Here two-arrows between projectivities \(g,g'\) mean
elements \(u\in\widetilde G(K)\) with
\(g'=\overline u g\). In particular the automorphisms of
each arrow are \(\mu_2(K)\), just as for each torsor. For the real Hamilton algebra every nonzero
norm is positive, so the negative class is missed. For
matrices all classes occur, and the kernel on ordinary
projectivities is \(\mathrm{PSL}_2(K)\).

\begin{example}[A scalar that cannot be removed]
\label{cd:ex-five}
On scan~122 of cote~93 a condition involving derivatives
through order three is used to ask for a fractional linear
expression with determinant one. The example is in
\citep[Counterexample~50.3, p.~250]{Hua2026}.
Compare the reading of pp.~121--123 by Claude Opus~5.5,
\citet[SC115]{IVPro93} and
\citet[P93-05]{IVDossier93}. Take
\(s=2t\) in \(\mathbb F_5[t]/(t^5)\). Its first derivative
is a unit and both higher derivatives vanish. Thus this
test is independent of the reading of the displayed
\(c_0\) on that sheet. In \(2t(ct+d)=at+b\) coefficient
comparison forces \(c=b=0\) and \(a=2d\). An invertible
matrix here has determinant \(2d^2\), a nonsquare.
The projectivity exists and the lift fails.
The reading \citet[item SA04-235]{IVDossier93} associates
this example with \(G_0\) on scans~73--74. The explicit
determinant requirement occurs on
scan~122 \citep{GrothCote93}. For the preceding problem
of finding any invertible representative, see
Theorem~\ref{pr:thm-truncated} and Example~\ref{pr:ex-four}.
\end{example}

\subsection{Euler's sequence and first jets}
\label{cd:sec-jets}

Koll\'ar recovers the algebra of a Severi--Brauer scheme
by pushing down endomorphisms of a distinguished extension
of the relative tangent bundle
\citep[\S\S80--83, especially Theorem~81 and
(82.4)--(82.5), pp.~27--28]{IVKollar93}. Ruether computes
the direct image of the Euler bundle itself by
descending the conjugation action
\citep[Theorem~B, p.~3, (28), p.~79, and Lemma~5.3 and
Proposition~5.4, pp.~87--88]{IVRuether93}. To compare the
two operations with the question in
\citet[scan~86]{GrothCote93}, we keep track of the scalar
line in each extension. For principal parts we use the
first projection for the module structure and the second
for the jet, as in \citet[\S\S16.7--16.8, especially
Proposition~16.8.4, pp.~37--41]{ConnEGAIV4}.
For a calculation on the split line over a ring compare
\citet[Theorem~3.1, pp.~4--5]{IVMaakestad93}.

Write \(T=T_{C/S}\) and \(J^1T=\mathcal P^1_{C/S}(T)\).
Where \(L\) exists, put \(\mathcal E=p^*(V^\vee)\otimes L\).
The universal quotient gives a section of \(\mathcal E\).
Restriction to its kernel line gives the map to \(T\),
since the tangent space to a quotient is the space of maps
from its kernel to its target. Taking determinants gives
\[
  T=L^{\otimes2}\otimes p^*(\det V)^{-1}.
\]
The inverse on the determinant, unclear in the inserted
formula on scan~86, is forced also by changing \(L\) by a
line from the base \citep[OP02--OP05]{IVPro93}.
The two twists in \(\mathcal E\) cancel, including the
scalar ambiguity of a comparison on overlaps. Thus the
Euler sequence in Figure~\ref{cd:fig-euler} descends even
when \(L\) does not. Its direct image in the middle is
\(V^\vee\otimes V=M\) locally, with conjugation as descent
map. Taking endomorphisms first gives
\(\operatorname{End}(V^\vee)\) after direct image, with the
opposite multiplication under dualization. In degree two,
adjugation identifies the opposite algebra with \(M\).

\begin{theorem}[The scalar in the jet comparison]
\label{cd:thm-jets}
The relative jet sequence of \(T\) is the pushout of the
Euler sequence by multiplication by \(-2\) on the scalar
line, with the sign convention below. Its direct image
splits canonically as
\(\mathcal O_S\oplus\mathfrak g\), where
\(\mathfrak g=E'=p_*T\). The induced map
\[
 M\longrightarrow\mathcal O_S\oplus\mathfrak g,\qquad
 A\longmapsto(-\tau(A),\overline A)
\]
is an isomorphism where \(2\) is invertible. In
characteristic two the sequence on \(C\) itself splits
canonically.
\end{theorem}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node (a) at (0,0) {\(0\)};
\node (b) at (1.7,0) {\(\mathcal O_C\)};
\node (c) at (4.6,0) {\(\mathcal E\)};
\node (d) at (7.5,0) {\(T\)};
\node (e) at (9.2,0) {\(0\)};
\node (f) at (0,-1.7) {\(0\)};
\node (g) at (1.7,-1.7) {\(\mathcal O_C\)};
\node (i) at (4.6,-1.7) {\(J^1T\)};
\node (j) at (7.5,-1.7) {\(T\)};
\node (k) at (9.2,-1.7) {\(0\)};
\draw[->] (a)--(b);
\draw[->] (b)--node[above]{\(\ell\)}(c);
\draw[->] (c)--node[above]{restriction}(d);
\draw[->] (d)--(e);
\draw[->] (f)--(g);
\draw[->] (g)--node[below]{\(\iota\)}(i);
\draw[->] (i)--node[below]{value}(j);
\draw[->] (j)--(k);
\draw[->] (b)--node[right]{\(-2\)}(g);
\draw[->] (c)--node[right]{\(\Phi\)}(i);
\draw[->] (d)--node[right]{\(1\)}(j);
\end{tikzpicture}
\caption{A quotient \(\ell\) gives the Euler section above.
Below, \(\iota\) inserts a jet of value zero via
\(\Omega^1_{C/S}\otimes T=\mathcal O_C\). The left square
is a pushout. In characteristic two the middle arrow kills
the Euler section and so factors through \(T\), splitting
the lower row. See Theorem~\ref{cd:thm-jets}.}
\label{cd:fig-euler}
\end{figure}

\begin{proof}
Write \(\ell=(1,z)\) for the universal quotient in a chart.
For \(A\) pulled from the base the section \(\ell A\) maps
to the vector field
\begin{equation}
 A=\begin{pmatrix}a&b\\ c&d\end{pmatrix},\qquad
 v_A=\bigl(b+(d-a)z-cz^2\bigr)\partial_z.
 \label{cd:eq-vector}
\end{equation}
Indeed after subtracting \((a+cz)\ell\) the first coordinate
is zero. Our convention uses precomposition by \(1+\epsilon A\).
It gives the negative of the fundamental vector field for
the left action by inverse precomposition. For the bracket
of derivations \([v_A,v_B]=v_{AB-BA}\), as is seen by
differentiating the two quadratics. All three coefficients
are free, and the kernel consists exactly of scalar matrices.
Thus \(p_*T=\mathfrak g\) as Lie algebras.

Take \(j^1(v)\) to have linear coefficient \(v'(z)\) in
the frame \(\partial_z\), using the difference between the
second coordinate and the first on the infinitesimal diagonal.
Define the map on generators by
\begin{equation}
           \Phi(\ell A)=j^1(v_A)-\iota(\tau(A)).
           \label{cd:eq-phi}
\end{equation}
First form this as an \(\mathcal O_C\)-linear map from
\(p^*M\), using the relative jet on sections from \(S\).
No function on \(C\) multiplying a generator is to be
differentiated. The derivative in \eqref{cd:eq-vector} is
\[
            d-a-2cz=\tau(A)-2(a+cz).
\]
Consequently the value and linear coefficient on the right
of \eqref{cd:eq-phi} depend only on the two entries of
\(\ell A\), even for linear combinations over the chart.
This proves factorization through the surjection to
\(\mathcal E\). The formula with jets and trace is intrinsic,
so agrees in other frames and descends. For \(A=1\) it gives
\(-2\) in the kernel. On the quotient it is the identity.
This proves the pushout assertion by exactness of the rows.
When \(2=0\) the factor through \(T\) is a section of the
lower surjection.

Both rows stay exact on direct image since
\(R^1p_*\mathcal O_C=0\). The relative jet is linear over
the base and so supplies a splitting after direct image
in every characteristic. In this splitting \eqref{cd:eq-phi}
gives the stated map. These operations commute with base
change, as one can also see on the split line.
\end{proof}

The splitting on the base and the obstruction to an
equivariant retraction at two occur in
\citet[OP07, proof check~C]{IVPro93} and
\citet[claim~1298, check P93-07]{IVDossier93}. Indeed on
a split fiber a conjugation-invariant functional on matrices
is a multiple of trace. Under the perfect trace pairing
it corresponds to a matrix commuting with all changes of
frame, hence a scalar. In characteristic two it kills the
identity. In contrast the first projection of the split
direct image is a retraction of its scalar inclusion.
One might still read the word ``additively'' on scan~86
as asking only for the existence of an isomorphism of
bundles. Over a field this follows by counting dimensions.
Here is why it fails in families.

\begin{example}[A conic over a plane in characteristic two]
\label{cd:ex-plane}
Let \(S=\mathbf P^2_k\) over a field of characteristic two,
and let \(V\) be the quotient of \(\mathcal O_S^3\) by
the tautological \(\mathcal O_S(-1)\). Take the conic of
line quotients of \(V\). We have \(H^0(S,V)=k^3\), by the
cohomology of \(\mathcal O_S(-1)\). Every endomorphism of
\(V\) therefore lifts by evaluation to a constant matrix
on \(\mathcal O_S^3\) preserving the tautological line.
It preserves each coordinate line and each line generated
by the sum of two coordinate vectors, so is scalar. Hence
\[
 \dim_k H^0(S,M^\vee)=1,\qquad
 \dim_k H^0\bigl(S,(p_*J^1T)^\vee\bigr)=2.
\]
Indeed \(M\) is self-dual by trace, and
\(\mathfrak g^\vee=\ker\tau\) contains every scalar at two.
Thus the bundles are distinct. An isomorphism of their
additive group schemes would induce an isomorphism of the
bundles on tangent spaces along the identity, so that
interpretation fails as well.
\end{example}

\subsection{A projector and two punctures on the sphere}
\label{cd:projectors69}
The Euler sequence also helps to read a loose sheet among
the notes on cubic graphs. At the end of cote~69, scan~120,
Grothendieck puts a rank-one projector, a bundle extension
and several sketches of spheres on the same page
\citep{GrothCote69,IVSA04Marks}
\citep[M69-20]{IVNetReadings}.
A projector splits off a line. Does the extension on the
sheet split? It pays to distinguish the spaces on which
the two statements are made.

\paragraph{The kernel and the obstruction.}
Take first a rank-two bundle \(E\) on a projective line and
a surjection \(E\to\mathcal O(1)\) with kernel \(F\).
Then
\[
 F\otimes\mathcal O(1)\simeq\det E.
\]
Thus the indicated \(F\simeq\mathcal O(-1)\) requires
\(\det E\simeq\mathcal O\)
\citep[852, question~45]{IVPro69Projectors}.
A tensor product here has rank one. The direct sum
\(F\oplus\mathcal O(1)\) has rank two and describes \(E\)
with its given sequence only if the extension splits.

In the split projective line of quotients of a plane \(V\)
over a field \(k\), choose a volume form. This identifies the
kernel of the universal quotient with \(\mathcal O(-1)\).
Even with trivial middle bundle the resulting sequence
\[
 0\longrightarrow\mathcal O(-1)\longrightarrow
 V\otimes\mathcal O\longrightarrow\mathcal O(1)
 \longrightarrow0
\]
does not split, since every map from \(\mathcal O(1)\) to the
middle term vanishes. The difference of any two local
splittings takes values in
\(\mathcal{H}om(\mathcal O(1),\mathcal O(-1))=\mathcal O(-2)\).
This gives a role to the last twist written on the sheet.

To see the obstruction, write the quotient as \((1,z)\)
and as \((w,1)\), \(w=1/z\), with target frames \(q_0,q_\infty\)
so that \(q_\infty=zq_0\). Lift \(q_0\) to \(e_1\) and
\(q_\infty\) to \(e_2\). The second lift minus the first,
evaluated at \(q_0\), is \(z^{-1}(-z,1)\). In the frame
sending \(q_0\) to \((-z,1)\), the class is therefore
\[
 z^{-1}\ \bmod\
 \bigl(k[z]+z^{-2}k[z^{-1}]\bigr)\quad\text{in }k[z,z^{-1}].
\]
Indeed the other kernel frame \((-1,w)\) differs by \(z^{-1}\)
and the target frame by \(z\). The single missing Laurent
monomial cannot be removed by altering the local splittings.

\paragraph{Where the projector lives.}
Use the kernel line \(L\) to name a point of the base.
A splitting amounts to another line \(M\ne L\) in \(V\).
The projection onto \(M\) along \(L\) satisfies \(p^2=p\)
and \(\operatorname{tr}p=1\). Conversely an idempotent on a
plane is the identity on its image and zero on its kernel,
so trace one forces rank one. The two constructions are
inverse, also in families by the direct sum of image and
kernel. Thus the complement of the diagonal in the product
of two projective lines parametrizes the projectors. There
the pulled-back quotient splits tautologically.
This is the comparison proposed by Claude Opus~5.5 on p.~119 of cote~69.

\paragraph{What the second puncture changes.}
Over \(\mathbb C\), identify the line sphere with \(S^2\)
using a Hermitian metric. In a unitary coordinate the
orthogonal line has coordinate \(-1/\bar z\), the antipode.
The choice \(M=L^\perp\) is a continuous section. Subtract
this splitting fibre by fibre. The space of splittings
becomes the total space of the complex line bundle
\(\operatorname{Hom}(V/L,L)\simeq\mathcal O(-2)\)
as a topological bundle. Keeping all complements gives
contractible fibres. Removing the antipodal graph as well
deletes the zero section. We get a bundle
\[
 \mathbb C^\times\longrightarrow
 \{(x,y)\in S^2\times S^2:y\ne x,\ y\ne -x\}
 \longrightarrow S^2,\qquad (x,y)\longmapsto x.
\]
The two factors of \(z^{-1}\) in the frame comparison above
give a clutching loop of winding number \(\pm2\) according
to the choice of direction
\citep[Examples~1.9--1.10]{HatcherVectorBundles2017}.
Equivalently, writing
\(y=x\cos\theta+v\sin\theta\) with \(0<\theta<\pi\) gives a
unit tangent vector \(v\) at \(x\) and an open interval.
Compare \citet[p.~438]{Hatcher2002}.

For the boundary map in the homotopy sequence
\citep[Theorem~4.41 and Proposition~4.48]{Hatcher2002},
represent a generator of \(\pi_2(S^2)\) by a disk with
boundary collapsed to a pole. Lift over the disk by a
nonzero frame away from that pole. In a frame at the pole,
the boundary values wind by the clutching number. More
explicitly, use latitude from the opposite pole as radius
and longitude as angle, extending the equatorial transition
constantly in the radial direction in the second hemisphere.
Thus the boundary \(\mathbb Z\to\mathbb Z\) is multiplication
by two up to sign, and exactness gives fundamental group
\(\mathbb Z/2\) for the space of ordered pairs in the display.

This explains the arrow marked \(2\) for ordered pairs with
both exclusions. It gives no such calculation for an
unspecified quotient by signs. The regions \(U^+,U^-\)
and the relation of the moving vectors to them in the last
drawings are left undetermined
\citep[853, question~81]{IVPro69Projectors}.

\subsection{How much of a pointed conic is local?}
\label{cd:sec-point}

Mark a section \(\sigma\) of \(p:C\to S\). The three
descriptions that matter now are an extension of bundles,
a two-dimensional Lie algebra and a truncated augmented
algebra. The first is explicit in
\citet[scan~87, \S1.2]{GrothCote93}. The margin asks how
to read it back from the Lie algebra. The last description,
item (f), has an uncertain reading and possibly a cancellation.
Compare \citet[K93-09, scan~87]{IVK93},
\citet[OP13--OP19]{IVPro93} and
the reading of p.~86 by Claude Opus~5.5. We give a mathematical
interpretation of it, leaving the reading open.

Let \(I\) be the ideal of the section and let \(D=I/I^2\)
on \(S\). In this subsection \(D\) denotes the conormal
line. Rigidify a degree-one bundle by requiring
\(\sigma^*L=\mathcal O_S\) with specified identification.
We can take \(L=\mathcal O_C(\sigma)\otimes p^*D\), uniquely
up to unique rigidified isomorphism by the degree-zero
argument above. Evaluation gives
\begin{equation}
      0\longrightarrow D\longrightarrow V=p_*L
                  \longrightarrow\mathcal O_S\longrightarrow0.
      \label{cd:eq-ext}
\end{equation}
Indeed \(IL=p^*D\). Conversely take the line quotients of
any such extension with its displayed quotient as section.
These constructions are inverse, with maps of extensions
allowed to carry \(D\) isomorphically to the new kernel
and required to induce the identity on the quotient.
The conormal is \(D\) by the tangent calculation. In
particular \(\det V=D\).

Here the first infinitesimal neighborhood already suffices
if one retains the bundle \(L\) on it. Restriction gives
\[
             V\simeq p_*(L/I^2L)\simeq
                    \sigma^*\mathcal P^1_{C/S}(L).
\]
The kernel sheaf \(I^2L\) has degree \(-1\), so both
relative cohomology groups vanish. The second identification
comes from restricting the first projection of the
infinitesimal diagonal to \(\sigma\). Reading \(IL\) in
the denominator instead gives just the last term of
\eqref{cd:eq-ext}, resolving the rank issue in
\citet[claims~1299--1301]{IVDossier93}.

The complement of \(\sigma\) is the torsor of splittings of
\eqref{cd:eq-ext} under \(D\). Indeed a kernel line distinct
in each fiber from \(D\) projects isomorphically onto the
quotient. A second disjoint section is therefore exactly a
splitting. Interchanging the ordered sections replaces
\(D\) by \(D^\vee\), by normalizing the other quotient.
The two annihilator left ideals are complementary summands
of \(M\), since a map on \(D\oplus\mathcal O_S\) is given
by its two restrictions. This is the split situation of
\citet[scan~88, \S1.3]{GrothCote93} and
\citet[claim~1305]{IVDossier93}.

\begin{proposition}[The second neighborhood]
\label{cd:prop-neighborhood}
Taking the augmented algebra of the second infinitesimal
neighborhood gives an equivalence from pointed conics
to augmented algebras locally isomorphic to
\(\mathcal O_S[t]/(t^3)\) with augmentation \(t=0\),
taking pullback of functions for arrows. If \(J\) is the
augmentation ideal and \(D=J/J^2\), the recovered extension
is
\[
       0\longrightarrow D\longrightarrow
       \mathcal H om(D,J)\longrightarrow\mathcal O_S
       \longrightarrow0 .
\]
An isomorphism on the first neighborhood alone need not
have a unique extension.
\end{proposition}

\begin{proof}
A projectivity fixing the origin in an affine coordinate
has expression \(t\mapsto a t/(1+c t)\), \(a\) invertible.
Its reduction modulo \(t^3\) is \(a t-ac t^2\).
Every augmented algebra isomorphism in these coordinates
is \(t\mapsto a t+b t^2\), so there is exactly one lift,
with \(c=-b/a\). This proves full faithfulness, including
over nonreduced bases. Uniqueness makes the lifted
transition maps satisfy the cocycle condition. They glue
the pointed lines, giving essential surjectivity. Modulo
\(t^2\) all values of \(c\) agree. Compare the extension of a second
jet in \citet[I, Lemma~5.2, pp.~29--30]{ConnDeligne1970},
applied to the diagonal in \S\ref{pr:sec-third}.
Over the complex numbers compare the osculation by a unique M\"obius map in
\citet[proof of Proposition~1.1.1, p.~1378]{IVBillon93}
and the account of Thurston's construction in
\citet[p.~8]{IVDumas93}.

For the formula, take \(J=p_*(I/I^3)\). Multiplication
identifies \(J^2=D^{\otimes2}\), so applying
\(\mathcal H om(D,-)\) to the augmentation filtration
gives the indicated sequence. We exhibit its identification
with \eqref{cd:eq-ext}, including a sign on the kernel.
Choose locally \(e\in V\) lifting \(1\), and write
\(t_d=\ell(d)/\ell(e)\) modulo \(I^3\) for \(d\in D\).
Then \(v=a e+w\) corresponds to
\begin{equation}
             d\longmapsto a t_d-t_d t_w .
             \label{cd:eq-aug}
\end{equation}
Replacing \(e\) by \(e+u\) replaces \(t_d\) by
\(t_d-t_dt_u\) and \(w\) by \(w-au\), leaving the formula
unchanged. The quotient map is \(a\), and on the kernel
the identification is \(-1\). This proves the assertion
with the convention on maps of extensions just specified.
\end{proof}

\paragraph{Recovering the extension from the bracket.}
\label{cd:par-bracket}
Write \(\mathfrak b\subset\mathfrak g\) for the plane of
classes preserving \(D\subset V\). Subtracting the scalar
induced on the quotient identifies \(\mathfrak b\) with
\(\mathcal H om(V,D)\). Restriction to \(D\) gives
\(\pi:\mathfrak b\to\mathcal O_S\). In a basis consisting
of a generator of \(D\) and a lift \(e\) of \(1\), write
\(h=\overline{E}_{11}\) and use \(X,Y\) for the classes of
the off-diagonal matrix units as well. Then
\[
 \mathfrak b=\langle h,X\rangle,\qquad
 [h,X]=X,\qquad [h,Y]=-Y,\qquad [X,Y]=2h .
\]
Thus the derived line of \(\mathfrak b\) is \(D\), via
\(d\mapsto X_d\) sending the quotient generator to \(d\).
The action on this line by brackets is exactly \(\pi\).
Both are intrinsic to the abstract bracket. The map
\[
 V\longrightarrow\mathfrak b,\qquad
 v\longmapsto\bigl(w\longmapsto w\wedge v\bigr)
             \quad(\det V=D)
\]
sends \(e\) to \(h\) and \(d\) to \(-X_d\). Hence it
identifies the extension with the one recovered from the
bracket, with the same sign as in \eqref{cd:eq-aug}.
This answers the marginal question on scan~87 without
dividing by two.

\begin{proposition}[Keeping the ambient Lie algebra]
\label{cd:prop-pair}
The abstract Borel Lie algebras locally of the displayed
type and the pointed conics determine each other, with
all their isomorphisms. For pairs
\((\mathfrak g,\mathfrak b)\) the restriction to
\(\mathfrak b\) has, in a split frame, the following
kernel on automorphisms.
\[
  h\longmapsto h,\quad X\longmapsto X,\quad
  Y\longmapsto cX+dY,\qquad
  d\text{ a unit},\quad 2c=2(d-1)=0 .
\]
In characteristic two even a form of the split pair
need not be the pair of a pointed conic.
\end{proposition}

\begin{proof}
Any automorphism of the two-dimensional bracket has
\(X\mapsto aX,\ h\mapsto h+bX\), with \(a\) a unit,
by the derived line and its action. This is conjugation
by the upper triangular matrix with first row \((a,-b)\)
and second row \((0,1)\), unique modulo scalars. Thus the
recovery just given works on arrows and descends. For a
map fixing the plane pointwise, bracket with \(h\) forces
the \(h\)-coefficient of the image of \(Y\) to vanish and
\(2c=0\). Bracket with \(X\) forces \(2d=2\). These
conditions suffice on all basis pairs.

In characteristic two take \(S=\mathbf P^1_k\) and let
\(h\) act by the identity on the abelian ideal
\(\mathcal O_S X\oplus\mathcal O_S(1)\). Mark the plane
spanned by \(h,X\) in this semidirect product. Locally it
is the split pair. The marked plane would recover
\(D=\mathcal O_S\), yet the quotient by the plane is
\(\mathcal O_S(1)\). In a geometric pair this quotient is
\(\mathcal H om(D,\mathcal O_S)=D^\vee\) by restriction
modulo \(D\).
\end{proof}

\paragraph{The dual quotient and the two root lines.}
\label{cd:par-quotient}
The three successive factors of
\(D\subset\mathfrak b\subset\mathfrak g\) are
\(D,\mathcal O_S,D^\vee\), also obtained from
\(\operatorname{Sym}^2V\otimes D^{-1}\) in
\eqref{lp:eq-powers}. How far does Killing duality identify
\(\mathfrak g/D\) with \(\mathfrak b^\vee\)? Compare
\citet[scans~87--88]{GrothCote93} and
\citet[claims~1302, 1306--1307]{IVDossier93}.
An adjacent parenthesis has been read as referring to
Klein or Killing in one transcription and to Cartan or
SGA~3 in another \citep[item SA04-284]{IVDossier93}.
It supplies no certain reference.
The Killing matrix in order \(h,X,Y\) has entries \(2\)
at \(hh\) and \(4\) at \(XY,YX\), the others zero.
Its determinant is \(-32\). There is an integral divided
pairing on classes, given on representatives by
\[
           2\tau(AB)-\tau(A)\tau(B).
\]
It kills scalar representatives and is half the Killing
form over the integers. Restrict its second argument to
\(\mathfrak b\). It kills \(D\) in the first argument
and gives
\begin{equation}
  \mathfrak g/D\longrightarrow\mathfrak b^\vee,\qquad
  h\longmapsto h^\vee,\qquad Y\longmapsto 2X^\vee .
  \label{cd:eq-quot}
\end{equation}
In other words, the extension on the left is the pullback
of the dual extension by multiplication by two on its
quotient \(D^\vee\). This follows since the map is the
identity on the subline, hence induces an isomorphism to
the pullback.

For the trace kernel the corresponding upper triangular
plane has basis \(H,X\), with
\([X,H]=-2X,\ [Y,H]=2Y,\ [X,Y]=H\) in the ambient
algebra. Its extension is the pushout of the Borel
extension by two on \(D\). Indeed the map of bundles
\(A\mapsto2A-\tau(A)1\) sends \(h\) to \(H\) and \(X\)
to \(2X\). To see both factors at once, replace the lift
\(e\) by \(e+w\), writing \(w\) in the chosen frame of \(D\).
The corresponding bases satisfy
\[
       h'=h-wX,\qquad Y'=Y+2wh-w^2X,\qquad
       H'=H-2wX.
\]
At two the quotient in \eqref{cd:eq-quot} on the left
splits. The example of \citet[OP20]{IVPro93} takes a
nonsplit extension of \(\mathcal O\) by \(\mathcal O\)
on a smooth projective geometrically connected genus-one
curve in characteristic two. Such extensions exist since
\(H^1(\mathcal O)\) has dimension one. In the dual
extension the connecting map sends \(1\) to a nonzero
class, so the dual has just one independent global section.
The split quotient has two.

With two disjoint sections the two opposite Borels have
a common maximal torus. Conversely a Borel and a maximal
torus in it determine the second section by the opposite
Borel. In a split frame the torus fixes the two coordinate
lines, ordered by the chosen Borel, and the construction
descends. This gives a reading of the final pair on scan~88
in the sense of \citet[Proposition~4.2.1,
pp.~213--214]{IVDemazure24}. It explains why one should
keep the torus. Its two characters on \(X,Y\) are inverse
and distinct, whereas at two every line of their span is
stable under \(\operatorname{ad}(h)\). Compare
\citet[OP24--OP28]{IVPro93}. There is a parallel change
for derivations of \(\mathfrak g\). Over a field away from
two they are all inner by differentiating the automorphism
group in Proposition~\ref{cd:prop-frames}. Indeed the
tangent to the automorphism functor is the derivation
functor, by testing \(1+\epsilon D_0\) with
\(\epsilon^2=0\). The same proof gives innerness over
any base on which \(2\) is invertible. At two they have
dimension six by Proposition~\ref{db:prop-forms}, since
one has a free endomorphism of the derived plane and a
free translation of \(h\). Only three dimensions are inner,
as the center is zero. Thus when the manuscript proceeds to
connections one must specify the structure a connection
preserves.

\paragraph{Reading the two sets of sheets.}
\label{cd:par-sheets}
In cote~82 the heading on scan~57 resumes the conic problem
of scan~47. The annotation about twenty-nine pages on scan~2
does not determine the pagination. The polygon calculation
on scan~34 has its own continuation in
\S\ref{dv:sec-polygon}. The constructions on scans~69--79
use the two dual ternary modules of the opening sheets.
For the reading order compare
\citet[K82-03 and K82-05]{IVK82},
\citet[claims~4101, 4128 and 4134--4136]{IVDossier82}
and the reconstruction by Claude Opus~5.5. The syntax favors
\(4,6,5\), with the conjunction at the foot of~6 continued
on~5. The proof from (52) to (58) favors \(16,18,17,19\).
The centralizer argument runs from~38 to~40, with the
commutator on the lower part of~39. The normalizer instead
suggests \(43,42\) and the upper part of~39. These are
continuities of argument, without a claim about the physical
order of the leaves.

The proof heading on~43, the letter for the determinant
on~48 and the conjunction on~65 remain uncertain. For (44)
on~73 the polar identity requires a sum of the two values
of \(q\), as in \S\ref{lp:sec-trace}. For the subscript
on~77 the two possible inverse images are distinguished
on p.~\pageref{cd:par-flag}. On the right-hand panel
of cote~93, scan~87, the underlined words just to the left
of the opening of \S1.4 read \emph{plus bas} (below), as in
\citet[K93-09]{IVK93}. The alternative \emph{faux} (false)
in \citet[OP22]{IVPro93} would give a very different sense
\citep[SA04-252, MP-SA04-65]{IVDossier93}. The bracketed
paragraph explicitly allows a section which is not horizontal.
For the calculation under the heading \emph{1.4 continued}
on scan~89 see \S\ref{pr:sub-motion}.

The program \path{verify_dictionary.py} checks the two
jet formulas, the changes of frame and the equations for
automorphisms of the pair, including examples over
\(\mathbb Z/4\mathbb Z\).
\section{When a Lie line determines a subgroup of the conic}
\label{sg:sec-line}

Fix a line \(L\) in the Lie algebra of the automorphism group of
a conic. There is always a smooth connected one-dimensional
subgroup with this Lie algebra. Is there just one?
Grothendieck asks this on scan~44 of cote~82, then asks
whether commutativity is automatic. On scan~56 he uses
commutativity in the proof
\citep[scans~38, 40--41, 44--45, 55--56]{GrothCote82}.

For smooth connected subgroups over a reduced base the line suffices. Over the dual numbers
of \(\mathbf F_3\) one can already put two group laws on the
same affine line inside the upper triangular group. They have
the same tangent and only one is commutative
\citep[claim~4137, \S3a]{IVDossier82}. Even if we insist on
commutativity, at two there can be a choice. It is measured by
a cubic on \(L\) whose coefficient has square zero. We give
the recovery rule in Theorem~\ref{sg:thm-cubic}. For the
translation line we will also find \emph{all} the subgroups
in characteristic \(p\), and determine which infinitesimal
actions on the projective line they can contain.

\subsection{The endomorphism, its class and its units}
\label{sg:sec-algebra}

Keep \(M,G,E'\) from \S\ref{lp:sec-trace} and put
\(\mathfrak g=E'\). Throughout this section subgroups are
closed, lines are subbundles, and connectedness of a relative
group means connectedness of its geometric fibers. Take
\(A\subset M\) to be the inverse image of \(L\subset M/\mathcal O_S1\).
Locally write
\[
 A=\mathcal O_S1+\mathcal O_Su,\qquad
 t=\tau(u),\qquad n=-N(u),\qquad u^2=tu+n .
\]
Thus \(A\) is a quadratic algebra. Over a field the separable
algebras give the tori. At two, even a quadratic field can
give a group which becomes additive over an extension. See
\citet[\S\S1.2--1.4, pp.~524--527]{IVWeisfeiler}. The following
construction includes both possibilities and their specializations.

\begin{proposition}\label{sg:prop-j}
The commutant of \(A\) in \(M\) is \(A\), universally. The group
\[
 J=J(L)=A^\times/\mathbb G_m
  =\{[a:b]\in\mathbf P(A)\mid D(a,b)\ne0\},\qquad
 D(a,b)=a^2+tab-nb^2 ,
\]
where \([a:b]\) stands for the line of \(a+bu\), is smooth,
connected and commutative of relative dimension one with
\(\operatorname{Lie}J=L\). The omitted divisor is finite locally
free of degree two, and is étale precisely where \(t^2+4n\)
is invertible. Moreover
\[
 C_G(J)=J,\qquad N_G(J)=N_G(A)=N_G(L).
\]
Here \(N_G\) means preservation as a whole. Locally the action
on \(A\) gives a split exact sequence
\begin{equation}\label{sg:eq-normalizer}
 1\longrightarrow J\longrightarrow N_G(L)
 \longrightarrow\operatorname{Aut}_{\rm alg}(A)
 \longrightarrow1 .
\end{equation}
\end{proposition}

\begin{proof}
Work locally for the étale topology, with \(M=\operatorname{End}(V)\).
The endomorphism \(u\) is nonscalar in every fiber. A vector
\(v\) with \(uv,v\) a basis exists locally. Indeed if every
vector in the residue space spans a stable line, testing two
basis vectors and their sum makes \(u\) scalar. Lift a cyclic
vector and invert the basis determinant. Then \(a+bu\mapsto
av+buv\) identifies \(V\) with the regular \(A\)-module.
Its commuting endomorphisms are the multiplications. This also
gives rank two for the commutator map of scan~39, since its
kernel is a summand of rank two and the rank stays two on
every fiber.

The determinant of multiplication is \(D\). The missing divisor
is in \(b\ne0\) with equation \(z^2+tz-n=0\), \(z=a/b\).
At its roots \((2z+t)^2=t^2+4n\). The complement is an open
of a projective line with nonempty connected geometric fibers,
closed in the open of units in \(\mathbf P(M)\). Its tangent at
\(1\) is \(A/\mathcal O_S1\). These are the calculations of
\citet[scans~37--39]{GrothCote82}. Compare
\citet[claim~4119]{IVDossier82} and
\citet[scans~37--41]{IVPro82}.

Preserving \(J\) implies preserving its tangent. Preserving
\(L\) is equivalent to preserving its inverse image \(A\),
and this preserves \(J\). Each algebra automorphism acts on
the regular module and conjugates multiplication accordingly.
This gives the section in \eqref{sg:eq-normalizer}. The
commutant calculation identifies the kernel.

Finally write \(gug^{-1}=\lambda u+s\) for \(g\in N_G(L)\).
If \(g\) centralizes \(J\), test the universal unit \(1+zu\)
near \(z=0\). Equality of projective classes gives
\(z\lambda=z(1+zs)\), hence \(\lambda=1,\ s=0\).
This is the universal-section argument on scan~40 with the
constant coefficient normalized to one
\citep[K82-03, S40]{IVK82}.
\end{proof}

\paragraph{Three different tests for centralization.}
\label{sg:par-three}
For a section \(h\) of \(J\) whose square is distinct from the
identity in every fiber, \(C_G(h)=J\). Indeed, lift \(h\)
locally to a unit \(w\). A projective commutant conjugates
\(w\) to \(r w\) with \(r^2=1\) by the norm. It commutes with
\(w^2\), which with \(1\) spans \(A\). This proves the assertion
on scans~35 and~40. For an involution the multiplier can matter.
For instance \(\left(\begin{smallmatrix}1&1\\0&-1\end{smallmatrix}\right)\)
over \(\Z_2\) has distinct eigenvalues generically and becomes
unipotent in the special fiber
\citep[Example~3.3, pp.~9--10]{IVCotnerSections}.
For the field comparisons see
\citet[Lemmas~1.5.1, 1.5.3--4, pp.~527--528]{IVWeisfeiler}.

For the \emph{pointwise} centralizer of \(L\) one needs
\(\lambda=1\). Substituting \(u+s\) in the quadratic relation
gives
\begin{equation}\label{sg:eq-shift}
 C_G(L)/J=\{s\mid 2s=0,\ s^2=ts\}
 \quad\text{in the chosen generator.}
\end{equation}
Each such translation is an algebra automorphism and occurs by
\eqref{sg:eq-normalizer}. This answers the connected-centralizer
question of scan~41. Over a field of characteristic two the
quotient for \(t\ne0\) is the two-element constant group, so
the identity component is \(J\). For \(t=0\) the quotient is
\(\alpha_2\). The entire centralizer is connected, with reduced
subgroup \(J\), and has tangent dimension two. In the split
example \(u=X=E_{12}\) the tangent is spanned by the classes
of \(X,Y=E_{21}\), as in
\citet[claim~4122]{IVDossier82}. Yet the centralizer of the
\emph{group} \(J\) is smooth of dimension one in both cases.

\subsection{The recovery rule for commutative subgroups}
\label{sg:sec-recovery}

We first dispense with the field hypothesis in a way that
will also give coordinates for deformations.

\begin{lemma}\label{sg:lem-projection}
Let \(H\subset G\) be smooth, connected of relative dimension
one and \(\operatorname{Lie}H=L\). Then \(H=J(L)\) over a
reduced base. On any base, choose a local identification
\(V=A\) as in Proposition~\ref{sg:prop-j}. In the resulting
semidirect product \(J\rtimes\operatorname{Aut}_{\rm alg}(A)\)
the projection of \(H\) onto \(J\) is an isomorphism of schemes.
\end{lemma}

\begin{proof}
The adjoint action places \(H\) in \(N_G(L)\). Over an
algebraically closed field with two distinct eigenlines,
\(H\) preserves the pair, hence each line by connectedness.
This places it in the diagonal torus \(J\). With a single
eigenline it lies in its Borel. These containments follow
already on points because \(H\) is reduced. If projection
to the diagonal quotient is trivial, \(H\) lies in the
translation group \(J\). Otherwise the kernel is finite and
the commutator morphism from the connected reduced \(H\times H\)
into it is constant. Thus \(H\) centralizes \(L\) and again
lies in \(J\) by \eqref{sg:eq-shift}, since in this case
\(t^2+4n=0\). In each case equality follows by dimension.

If \(S\) is reduced, smoothness makes both groups reduced,
so equality on geometric fibers suffices. For arbitrary \(S\) the
projection in the assertion is a morphism between smooth
\(S\)-schemes and is an isomorphism on every geometric fiber.
Its relative differential is invertible, so it is étale. A
universally injective étale morphism is an open immersion,
here surjective.
\end{proof}

In particular \(H\) is the graph of some
\(\sigma:J\to\operatorname{Aut}_{\rm alg}(A)\).
This gives a test also for a proposed noncommutative group.
Require the identity value at \(1\), zero differential there
and
\begin{equation}\label{sg:eq-graph}
 \sigma\big(j\,\sigma(j)(k)\big)=\sigma(j)\sigma(k).
\end{equation}
These conditions suffice. The graph is closed in the normalizer
and stable under multiplication. Taking
\(k=\sigma(j)^{-1}(j^{-1})\) gives the inverse. The source
\(J\) supplies smoothness and connectedness.

\begin{theorem}[The cubic determining the subgroup]
\label{sg:thm-cubic}
For any \(S\), smooth commutative subgroups of relative dimension
one with Lie line \(L\) are in natural bijection with sections
\[
 \kappa\in\Gamma(S,(L^\vee)^{\otimes3}),\qquad
 2\kappa=0,\qquad t\kappa=0,\qquad \kappa^{\otimes2}=0 .
\]
The middle condition uses any local lift \(u\) of a generator.
Write \(c=\kappa(\bar u^{\otimes3})\). In the basis \((u,1)\) of the regular module the element over
\(j=[a:b]\) translates \(u\) by \(s_j\) and then multiplies by
\(a+bu\). Its matrix is
\begin{equation}\label{sg:eq-cubic}
 g_j=
 \begin{pmatrix}a+tb&b\\nb&a\end{pmatrix}
 \begin{pmatrix}1&0\\s_j&1\end{pmatrix},
 \qquad s_j=c\,\frac{b^2}{D(a,b)} .
\end{equation}
The zero section gives \(J\). Every group in the theorem is
connected and is its own centralizer.
\end{theorem}

\begin{proof}
Over a geometric point, the identity component is \(J\) by
Lemma~\ref{sg:lem-projection}. The whole group centralizes it
and so equals it. Thus the connectedness needed in the lemma
is automatic. A commutative \(H\) acts trivially on its Lie
line. Hence its graph takes values in the translations of
\eqref{sg:eq-shift} and has the displayed matrix form, with
\(s_j\) yet to be found.

Take \(k=[e:f]\) and write
\(P=ae+nbf,\ Q=af+be+tbf\). In the projection to \(J\) the
two products in opposite orders have coordinates
\[
 [P+af s_j:Q+bf s_j],\qquad [P+be s_k:Q+bf s_k].
\]
The two automorphism parts agree. The determinant of the
coordinate columns must vanish, giving
\begin{equation}\label{sg:eq-cross}
 f^2D(a,b)s_j-b^2D(e,f)s_k
       +bf(af-be)s_js_k=0 .
\end{equation}
Set \(k=[1:y]\) with \(y^3=0\). Since the graph map has zero
differential in its second component, \(s_k=c y^2\).
The coefficient of \(y^2\) determines \(s_j\) on \emph{all}
of \(J\), including points outside the chart of the identity.
It gives exactly \eqref{sg:eq-cubic}. By \eqref{sg:eq-shift}
we have \(2c=tc=0\). Applying that equation again at
\([1:y]\), now modulo \(y^5\), gives \(c^2=0\).

Conversely these three conditions make the displayed shifts
automorphisms and kill the last term of \eqref{sg:eq-cross}.
To check closure, replacing \(k\) by \(\sigma(j)(k)\) has
no effect on a function already multiplied by \(c\), since the
translation is zero modulo \(c\). Norms multiply, and
\[
 cQ^2=c\big(b^2 D(e,f)+f^2 D(a,b)\big).
\]
Thus the shift of the product is \(s_j+s_k\). This proves
\eqref{sg:eq-graph}. The determinant vanishes, so the group
is commutative. An arbitrary element centralizing this graph
centralizes \(L\). Test it against \([1:y]\) as above in
\eqref{sg:eq-cross}. Its shift too is forced to be \(s_j\),
proving the centralizer assertion over every test scheme.

It remains to see what the coefficient measures independently
of these coordinates. For \(g\in H\), the difference
\(gug^{-1}-u\) is scalar and as a function of \(g\) vanishes
to order at least two at the identity. Its quadratic term
belongs to \(\operatorname{Sym}^2 L^\vee\) and depends
linearly on \(\bar u\). Indeed \(y\) has tangent \(\bar u\)
in the chart just used. Replacing \(u\) by \(r+du\) for a
unit \(d\) multiplies the difference by \(d\) and the two
tangent arguments each by \(d\). Thus the new coefficient is
\(d^3c\), and the new trace \(2r+dt\) still kills it.
This construction is intrinsic. Uniqueness for a given cubic
therefore glues the local closed subgroups by descent.
\end{proof}

If multiplication by two is injective on the base, the
commutative subgroup is unique. This includes the case of
invertible two used on scan~56. The reading of the dropped
condition on scan~55 matters. Omitting connectedness is
harmless here. Omitting commutativity changes the answer.
Compare the two readings recorded in
\citet[\S3a]{IVDossier82} with the argument on the next sheet
\citep[K82-04, scans~55--56]{IVK82}.

\subsection{Translation groups and their normalizer}
\label{sg:sec-translations}

Take \(u=X\), so \(t=n=0\) and \(J=U\) acts by translations
on the affine line. Write \([a:b]=[1:x]\).
The automorphisms of \(A\) send \(u\) to \(\lambda u+s\),
where \(\lambda\) is a unit and \(s^2=2s=0\).
Thus the full normalizer in \(\mathrm{PGL}_2\) consists of
\begin{equation}\label{sg:eq-normal}
 g(x,\lambda,s)=
 \begin{pmatrix}\lambda+sx&x\\s&1\end{pmatrix},
 \qquad y\longmapsto x+\lambda y-\lambda s y^2 .
\end{equation}
The action follows by dividing by \(1+sy\). The field points
give the upper triangular Borel, already Grothendieck's
reason for withdrawing the dimension-one guess
\citep[scans~44--45]{GrothCote82}. Compare
\citet[Theorem~1, positive root in type \(A_1\)]{IVNesterov}
and \citet[claim~4123]{IVDossier82}.
An infinitesimal \(s\) changes the answer on rings.

In characteristic two the action in \eqref{sg:eq-normal}
is exactly that of
\citet[Definition~4.1 and Proposition~6.1, pp.~3--4, 8]{IVGouthierTossici}.
Their coordinates \((S,T,V)\) are \((s/\lambda,x,\lambda)\).
Consequently their faithful action identifies
\(\mathcal E\rtimes\mathbb G_m\) with the full normalizer,
where
\[
 \mathcal E=\mathbb G_a\rtimes\alpha_2,\qquad
 (s,x)(r,y)=(s+r,x+y+s y^2).
\]
Here \(\mathcal E=C_G(L)\). Its finite subgroup \(D_1\)
cut out by \(x^2=0\) is \(\alpha_2\times\alpha_2\). This
is the kernel in \citet[\S2.1, p.~82]{IVVasiu} for
\(\mathrm{SO}_3\to\mathrm{Sp}_2\). Indeed the action on the
quotient by the radical in Proposition~\ref{lp:prop-Frob}
is trivial precisely when the squared off-diagonal entries
vanish and both diagonal squares equal the determinant.
Normalize the lower right entry to one. The determinant is
then one and the upper left entry is \(1+sx\), as required.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node (N) at (0,0) {\(N_G(U)\)};
\node (B) at (-4,-1.55) {Borel};
\node (E) at (0,-1.55) {\(C_G(L)\)};
\node (C) at (4,-1.55) {\(C_G(1+X)\)};
\node (U) at (0,-3.15) {\(C_G(U)=U\)};
\draw[->] (N)--node[above left]{\(s=0\)} (B);
\draw[->] (N)--node[right]{\(\lambda=1\)} (E);
\draw[->] (N)--node[above right]{\(\lambda=1+s\)} (C);
\draw[->] (B)--node[below left]{\(\lambda=1\)} (U);
\draw[->] (E)--node[right]{\(s=0\)} (U);
\draw[->] (C)--node[below right]{\(s=0\)} (U);
\end{tikzpicture}
\caption{Impose the indicated equations in \eqref{sg:eq-normal}
in characteristic two. Each pair in the middle intersects in
\(U\). The two centralizers in the middle have the same reduced
group, with distinct infinitesimal directions.}
\label{sg:fig-tests}
\end{figure}

For example, centralizing the class of \(1+X\) forces
\(\lambda=1+s\), since its conjugate is \(1+s+\lambda X\).
This gives exactly the nonsmooth centralizer of
\citet[Example~3.4 and Remark~3.7, pp.~13--14]{IVCotnerSpringer}.
Its multiplier \(1+s\) ranges over \(\mu_2\) with kernel \(U\).
The latter is the sheaf image of the centralizer upstairs in
\(\mathrm{SL}_2\), as one sees using the lifts \(1+xX\).
This realizes the quotient of
\citet[Example~1.1, p.~1]{IVCotnerCentral}.
The matrix with \(x=0,\lambda=1,s=\epsilon\) over the dual
numbers instead centralizes \(L\) and moves \(1+X\).
Figure~\ref{sg:fig-tests} separates the three tests.

\paragraph{Two different failures of uniqueness.}
\label{sg:par-examples}
Over the dual numbers of \(\mathbf F_3\) take the graph
\[
 h(x)=g(x,1+\epsilon x^3,0),\qquad
 x*y=x+y+\epsilon x^3 y .
\]
This is the counterexample of
\citet[claim~4137, construction in \S3a]{IVDossier82}
to automatic commutativity in the question of scan~44
\citep[claim~4121]{IVDossier82}. The diagonal factors multiply
since \((x*y)^3=x^3+y^3\). The inverse parameter is
\(-x+\epsilon x^4\). The graph is a closed copy of the
affine line with tangent \(L\), and exchanging the variables
changes the product by the nonzero polynomial
\(\epsilon(x^3y-y^3x)\). Testing only \(\mathbf F_3\)-values
of \(x,y\) would miss this difference.

For the same Lie line \eqref{sg:eq-cubic} gives a commutative law
\[
 x*y=x+y+c x^2y^2,\qquad c^2=2c=0.
\]
We may take \(c=2\) over \(\Z/4\Z\), or \(c=\epsilon\) over
the dual numbers of \(\mathbf F_2\). In the latter case the
doubling map \(x\mapsto\epsilon x^4\) distinguishes even the
abstract group from \(\mathbb G_a\).

\subsection{Which actions extend to a smooth subgroup?}
\label{sg:sec-p}

We can now test containment of an infinitesimal subgroup in
a smooth one. The key step is to show that taking the
\(p\)-th power of the translation coordinate gives a homomorphism
even when the deformed product is noncommutative.

\begin{theorem}\label{sg:thm-p}
Let \(R\) be an \(\mathbf F_p\)-algebra. Smooth connected
one-dimensional subgroups of \(\mathrm{PGL}_{2,R}\) with Lie
line \(R\bar X\) are precisely the graphs
\begin{equation}\label{sg:eq-representation}
 x\longmapsto g\big(x,B(x^p),C(x^p)\big),\qquad
 T\longmapsto
 \begin{pmatrix} B(T)&C(T)\\0&1\end{pmatrix}
 \quad\text{a representation of }\mathbb G_{a,R},
\end{equation}
where \(2C=C^2=0\) in \(R[T]\). The representation is unique
in these coordinates.
\end{theorem}

\begin{proof}
By Lemma~\ref{sg:lem-projection} a subgroup has coordinates
\(g(x,\lambda(x),s(x))\), polynomial in \(x\), with
\(\lambda(0)=1,\ s(0)=0\) and vanishing linear terms in
\(\lambda,s\). The normalizer calculation and
\eqref{sg:eq-graph} give
\begin{equation}\label{sg:eq-product}
 x*y=x+\lambda(x)y-\lambda(x)s(x)y^2,
\end{equation}
\begin{equation}\label{sg:eq-character}
 \lambda(x*y)=\lambda(x)\lambda(y),\qquad
 s(x*y)=s(y)+\lambda(y)s(x).
\end{equation}
Indeed conjugation by the product acts on \(u\) by first
applying the substitution attached to the right factor and
then applying the left factor to the result. Differentiating
\eqref{sg:eq-character} in \(y\) at zero gives
\(\lambda'(x)=s'(x)=0\) because \(\lambda(x)\) is a unit.
Thus \(\lambda(x)=B(x^p),\ s(x)=C(x^p)\).

Put \(b(x)=\lambda(x)-1\), and denote the \(p\)-fold product
of \(x\) by \(w\). Since \(s^2=0\),
\((x*y)^p=x^p+\lambda(x)^p y^p\). Hence
\[
 w^p=x^p\sum_{i=0}^{p-1}\lambda(x)^{pi}
     =x^p b(x)^{p(p-1)},\qquad
 b(x)^p=b(w)=B(w^p)-1 .
\]
The right side is divisible by \(w^p\). Consequently
\(b(x)^p\) times a polynomial with constant term one is
zero. Comparing the lowest nonzero coefficient shows
\(b(x)^p=0\), even over \(R\). It follows that
\begin{equation}\label{sg:eq-additive}
                  (x*y)^p=x^p+y^p .
\end{equation}
The substitution \(T=x^p,\ T'=y^p\) is injective on
polynomial rings. Equation~\eqref{sg:eq-character}, with
\(x,y\) interchanged in the second identity, now gives the
representation law.

Conversely \(B\) is a character of \(\mathbb G_a\), so
\(B^p=1\). With the given conditions on \(C\),
\eqref{sg:eq-additive} follows for the proposed product.
The representation law gives \eqref{sg:eq-character}.
Apply the graph test. The differential condition holds
because the parameters factor through \(x^p\).
\end{proof}

\paragraph{Finite data for the graph.}
\label{sg:par-data}
Use the coefficient description of
\citet[Proposition~1.2 and Remark~1.3, (1.3.1)]{IVSuslinFriedlanderBendel}.
The matrix in \eqref{sg:eq-representation} is a product
\[
 \prod_{i\ge0}\exp_p(T^{p^i}M_i),\qquad
 M_i=\begin{pmatrix} b_i&c_i\\0&0\end{pmatrix},\qquad
 \exp_p(Z)=\sum_{j=0}^{p-1}Z^j/j!,
\]
with finitely many nonzero \(M_i\). The conditions are
\[
 b_i^p=0,\quad b_i^{p-1}c_i=0,\quad b_i c_j=b_j c_i,\quad
 2c_i=c_i^2=0 .
\]
Indeed for a representation \(\sum A_m T^m\) one has
\(A_0=1\) and
\(A_h A_j=\binom{h+j}{h}A_{h+j}\). So \(M_i=A_{p^i}\)
commute and have \(p\)-th power zero. For
\(m=\sum m_i p^i,\ 0\le m_i<p\), comparison in
\((1+T)^m=\prod (1+T^{p^i})^{m_i}\) gives
\(A_m=\prod M_i^{m_i}/m_i!\). Conversely each exponential
obeys the addition law since terms of degree at least \(p\)
in its matrix vanish. The last two conditions on \(c_i\)
are necessary by coefficient comparison and suffice because
the upper right entry lies in the ideal they generate.

\begin{corollary}[Extension of finite actions]\label{sg:cor-finite}
Work over an \(\mathbf F_2\)-algebra \(R\). For \(m\ge2\) take
the subgroup of \(\mathcal E\) given by
\[
      x^{2^m}=0,\qquad s=a x^{2^{m-1}},\quad a\in R .
\]
It lies in a smooth connected one-dimensional subgroup of
\(\mathrm{PGL}_{2,R}\) if and only if \(a^2=0\). Such a
containing subgroup can be commutative exactly when, in
addition, \(m=2\) or \(a=0\). In those cases the commutative
one is unique.
\end{corollary}

\begin{proof}
These are the equations of \(H_{a,m}\) in
\citet[Definition~4.1 and Lemma~4.2]{IVGouthierTossici},
used here over \(R\). They define a subgroup for every \(a\),
since taking squares makes the coordinate additive, and
\(s^2=a^2 x^{2^m}=0\) on this finite scheme.
Its tangent is already the whole line \(R\bar X\), forcing
that of any smooth one-dimensional overgroup. In a smooth
connected overgroup the polynomial \(s(x)\) would have
coefficient \(a\) at \(x^{2^{m-1}}\) and would square to
zero \emph{before} truncation. Thus \(a^2=0\). If it holds,
take \(\lambda=1,\ s(x)=a x^{2^{m-1}}\) on the full affine
line, using Theorem~\ref{sg:thm-p}. Commutativity requires
\(s(x)=c x^2\) by Theorem~\ref{sg:thm-cubic}. Restricting
this monomial proves both remaining assertions.
\end{proof}

For instance the finite law on \(x^4=0\) with \(a=1\) is
commutative. Over an algebraically closed field it occurs
on the two-torsion of a supersingular elliptic curve
\citep[Lemma~4.2(5)]{IVGouthierTossici}. It cannot lie in
a smooth connected curve subgroup of the projective group.
The ambient group matters here. Compare
\citet[Proposition~5.3, p.~14]{IVGouthierInf} on abstract
embeddings. For \(m=3,\ a=1\) the extra term in the finite
product is \(x^4y^2\). This is also the coproduct in
\citet[Example~5.4, p.~14]{IVGouthierInf} upon taking \(p=2\),
the exponent index \(n=2\) there and eliminating \(T_0=T_1^2\).
The failure of commutativity there occurs in a finite group
over a field. In the cubic example on
p.~\pageref{sg:par-examples} it occurs in a smooth group over
a thickening.

\subsection{The two deformation problems on scan 44}
\label{sg:sec-boundary}

Grothendieck mentions a Hochschild \(H^2\)
\citep[scan~44]{GrothCote82}. Which coefficients should it have?
For the smooth affine groups over a field considered below,
first lift the subgroup as a flat subscheme across the
square-zero extension. Affineness ensures such a lift exists
\citep[Theorem~4.21 and Proposition~4.36, pp.~166--167, 173]{IVDemazureIII}.
Its defect under multiplication is a \(2\)-cocycle with
\emph{normal} coefficients by associativity. Moving the lift
adds a coboundary. The class vanishes exactly when a subgroup
lift exists. Such lifts differ by normal \(1\)-cocycles, and
conjugation reducing to the identity accounts for the
coboundaries.

For the \emph{group law} on a lift the coefficients are instead
the tangent space of the subgroup. The passage is the boundary
map in the tangent sequence, made explicit in the editors'
Proposition~4.35.1
\citep[pp.~172--173, note~132]{IVDemazureIII}.
We calculate this map, allowing even the line to move.

Let \(k\) be a field of characteristic \(p>0\),
\(R=k[\epsilon]/(\epsilon^2)\), and let \(U\) denote the
upper translation group over \(k\). Write \(D_0=E_{11}\)
and \(Y=E_{21}\), and use bars for classes modulo scalars.
The sequence of \(U\)-modules is
\begin{equation}\label{sg:eq-tangent}
 0\longrightarrow k\bar X\longrightarrow\mathfrak{pgl}_2
 \longrightarrow W_0
 = k\bar D_0\oplus k\bar Y\longrightarrow0 ,
\end{equation}
where the last basis is read modulo \(k\bar X\).
Cochains here are regular maps. A polynomial is additive
if it is a sum of scalar multiples of powers \(x^{p^i}\),
\(i\ge0\), equivalently if it carries addition to addition.
The equivalence follows from the same binomial expansion
as in \S\ref{sg:par-data}.

\begin{proposition}\label{sg:prop-tangent}
Every smooth lifting of \(U\) in \(\mathrm{PGL}_{2,R}\) has
a unique presentation
\begin{equation}\label{sg:eq-lift}
 h(x)=
 \begin{pmatrix}
 1+\epsilon(t_1 x+P(x)-x Q(x))&x\\
 \epsilon(n_1 x+Q(x))&1
 \end{pmatrix}.
\end{equation}
Here \(t_1,n_1\in k\) and \(P,Q\) are additive with no linear
terms, with \(Q=0\) unless \(p=2\). The tangent is generated
by \(\bar X+\epsilon(t_1\bar D_0+n_1\bar Y)\).
The boundary sends the normal displacement to the class of
\begin{equation}\label{sg:eq-boundary}
 F(x,y)=t_1xy-n_1xy(x+y)+P(x)y-Q(x)y^2 .
\end{equation}
In particular the abstract group with its special fiber
identified recovers every coefficient of \(P,Q\).
\end{proposition}

\begin{proof}
Normalize the lower right entry to one and use the upper
right entry as coordinate. The chart contains the entire
special fiber, and projection to the affine line is an
isomorphism by the smooth fiber argument of
Lemma~\ref{sg:lem-projection}. Write the other entries as
\(1+\epsilon a(x)\) and \(\epsilon d(x)\).
Multiplying on the right by \(U(-x)\), where
\(U(x)=1+xX\), gives normal displacement
\((A(x),d(x))=(a(x)+xd(x),d(x))\).
Conjugation by \(U(x)\) acts on \(W_0\) by
\((A,d)\mapsto(A+2xd,d)\). Thus the cocycle equations are
\[
 d(x+y)=d(x)+d(y),\qquad
 A(x+y)=A(x)+A(y)+2xd(y).
\]
They also suffice. After multiplication, the two normal
coordinates test membership in the graph since the correction
in the upper right entry disappears inside \(\epsilon a,\epsilon d\).
The identity and inverse conditions follow by setting
\(y=0,-x\), respectively, with an order-\(\epsilon\)
adjustment of the inverse parameter to make the upper right
entry zero.

For odd \(p\), symmetry forces \(d(x)=n_1 x\), and
\(A-n_1 x^2\) is additive. At two both \(A,d\) are
additive. Separate \(d=n_1 x+Q\) and in both cases write
\(A=t_1 x+n_1 x^2+P\). This gives \eqref{sg:eq-lift}.
Normal coboundaries are precisely \((2rx,0)\), \(r\in k\).
Thus infinitesimal conjugation alters only \(t_1\) for odd
\(p\), and alters nothing at two.

To calculate the boundary, lift the displacement to
\[
 Z(x)=A(x)\bar D_0+d(x)\bar Y-xa(x)\bar X ,
 \qquad h(x)=(1+\epsilon Z(x))U(x)
\]
in projective notation. Then
\(Z(x)+\operatorname{Ad}(U(x))Z(y)-Z(x+y)\) has only
an \(\bar X\)-component. Equivalently, divide the upper right
entry of \(h(x)h(y)\) by the lower right entry. The result is
\[
 x+y+\epsilon\big(a(x)y-d(x)y(x+y)\big)
      =x+y+\epsilon F(x,y),
\]
since \(2Q=0\). This identifies the component, including
its sign. In the Weil restriction description of
\citet[\S4.1, Lemma~4.2.2 and Theorem~5.0.1]{IVRomagnyTossici}
the same term is the factor set. Indeed multiplying the
parameters \(x+\epsilon r,\ y+\epsilon s\) gives the pair
\((x+y,r+s+F(x,y))\) over \(k\).

An isomorphism inducing the identity modulo \(\epsilon\)
changes the parameter by \(\epsilon B(x)\), \(B(0)=0\).
Thus \(F\) changes by
\(B(x+y)-B(x)-B(y)\). Such terms are symmetric. In
\(F(x,y)-F(y,x)\) the monomials with exponent pairs
\((p^i,1)\), \(i\ge1\), read off \(P\). At two the pairs
\((2^i,2)\), \(i\ge2\), read off the higher terms of \(Q\).
Only the coefficient of \(x^2\) in \(Q\) is left. It contributes
a multiple of \(x^2y^2\), whereas the degree-four part of every
coboundary at two vanishes. This proves the last assertion.
\end{proof}

\paragraph{Exactly what is lost.}\label{sg:par-kernel}
For the two remaining coefficients use
\[
 (x+y)^2-x^2-y^2=2xy,\qquad
 (x+y)^3-x^3-y^3=3xy(x+y).
\]
In each of the two degrees all possible coboundaries are
multiples of the indicated one. Thus, with \(P,Q\) fixed, the
following table gives the parameters still distinguishable
after each operation. In the last column the identification
on the special fiber is retained.
\[
 \begin{array}{c|c|c|c}
 \text{characteristic} &\text{embedded}
 &\text{up to infinitesimal conjugacy}&\text{abstract}\\\hline
 2&t_1,n_1&t_1,n_1&t_1\\
 3&t_1,n_1&n_1&n_1\\
 >3&t_1,n_1&n_1&\text{neither}
 \end{array}
\]
For example, the deformation \(t_1=P=Q=0,\ n_1=1\)
becomes additively split for \(p>3\), although infinitesimal
conjugation cannot remove it. In characteristic three its
tripling map is \(x\mapsto\epsilon x^3\). On fixing the Lie
line itself, both \(t_1,n_1\) vanish and the boundary loses
no parameters.

\begin{corollary}[Lifting with the line fixed]
\label{sg:cor-length}
Keep the Lie line \(R\bar X\) fixed throughout. Each nonzero
first-order pair \(P,Q\) lifts over \(k[z]/(z^p)\), with
\(z\) reducing to \(\epsilon\), and none lifts over
\(k[z]/(z^{p+1})\).
\end{corollary}

\begin{proof}
For odd \(p\) take \(\lambda(x)=\exp_p(zP(x))\) and
\(s(x)=0\). This is a character in \(x^p\), because \(P\)
has no linear term and \(z^p=0\). At two the initial lift is
already the required one. On any further lift over the
indicated ring, \((\lambda-1)^p=0\) would give
\(z^pP(x)^p=0\), hence \(P=0\). At two \(s^2=0\)
likewise forces \(Q=0\).
\end{proof}

The distinction on scan~44 is therefore visible both in
the first-order law and in its next possible extensions.
The program \path{verify_subgroups.py} checks the matrix and
cocycle calculations on finite test cases.
\section{Pairs on the conic and changes of generator}
\label{dv:sec-pairs}

On an ordinary projective line a diagonal rotation fixes two
points. If we keep its fixed divisor as the points come together,
how much of the group can we still recover? This is the use
Grothendieck makes of a quadratic subalgebra on cote~82
\citep[scans~35, 47--56]{GrothCote82}. The divisor determines
the group \(J\) of Proposition~\ref{sg:prop-j}. Its complement
tells us whether inversion can be realized by a projectivity over
the base. For a finite group of rotations we will need one more
datum, the trace from the polygon problem of Chapter~\ref{ch:regular}.
It decides which changes of step are possible even when all
the rotations have the same double fixed point on the special fiber.

\subsection{The algebra of a pair}
\label{dv:sec-algebra}

Write \(X=X_M\), and use the conventions of \S\ref{lp:sec-trace}.
There are two familiar ways to describe a pair of distinct points.
On a splitting cover the points are complementary lines in \(V\).
Projection onto each summand gives two idempotents of
\(\operatorname{End}(V)\) with sum one. They generate a split
étale algebra. Conversely its primitive idempotents recover the two
lines. These are precisely the mutually inverse constructions in
the proof of \citet[Theorem~2.1, pp.~3--4]{IVKrashenEtale} for the
partition \((1,1)\) over a Noetherian base. The right ideals there
consist of maps into the respective lines. The direct sum condition,
indicated by the open locus in that proof, is essential.

Alternatively, take the zeros of a vector field.
In his geometric proof of the rationality theorem of
Krashen and Saltman \citep{IVKrashenSaltman}, \citet[Theorem~3.1, p.~853]{IVKollarSymmetric} uses the
zeros of a general tangent field on a Severi--Brauer variety.
In dimension one a nonscalar operator modulo scalars gives
a vector field, by passing from \(x\) to \(ux\bmod x\) at \([x]\).
The zero condition still makes sense when the idempotents disappear.
It gives the whole plane of degree-two divisors.

\begin{proposition}\label{dv:prop-divisor}
Let \(\Sigma=\mathbf P(E')\). A point of \(\Sigma\) determines
a rank-two subbundle \(A\subset M\) containing \(1\), by inverse
image. This identifies \(\Sigma\) with the scheme of effective
relative Cartier divisors of degree two on \(X\). The divisor is
\begin{equation}\label{dv:eq-cut}
 Y=X\cap\mathbf P(A^\perp)\simeq\operatorname{Spec}_S A,
 \qquad A^\perp=\{v\in M\mid \tau(vA)=0\}\subset E .
\end{equation}
For the universal algebra \(\mathcal A\) on \(\Sigma\) one has
\[
 \operatorname{Spec}_{\Sigma}\mathcal A
 \simeq \{N=0\}\subset\mathbf P(M),\qquad
 \{N=0\}\simeq X\times_S X .
\]
The two projections to \(X\) are kernel and image in a matrix
presentation. The projection to \(\Sigma\) forgets their order.
\end{proposition}

\begin{proof}
Work locally with \(A=\mathcal O_S1+\mathcal O_Su\) as in
\S\ref{sg:sec-algebra}. The line \(\ell=\mathcal O_S x\subset V\)
gives the line \(\underline\ell=\ell^\perp\otimes\ell\subset E\)
of operators on the conic, where \(\ell^\perp\) denotes the
annihilator in \(V^\vee\). For a local generator \(\phi\) of that
annihilator,
\[
  \tau\big(u(x\otimes\phi)\big)=\phi(ux).
\]
Thus the cut in \eqref{dv:eq-cut} is exactly \(u\ell\subset\ell\).
If \(u\) is invertible this is the fixed scheme of its
projectivity. In a frame write
\(u=\left(\begin{smallmatrix}a&b\\ c&e\end{smallmatrix}\right)\).
The coefficient of \(x\wedge ux\), for \(x=(s,r)\), is
\begin{equation}\label{dv:eq-binary}
                cs^2+(e-a)sr-br^2 .
\end{equation}
These three coefficients are unrestricted coordinates modulo
scalars. Such a form, nonzero on every fiber and taken up to
scale, determines exactly a divisor of degree two. Indeed locally
one can put infinity outside the divisor. Of the three points
\(0,1,\infty\) at least one is available on each fiber. In the
remaining affine chart the equation becomes a monic quadratic.
Conversely the affine coordinate on a finite flat divisor of
degree two satisfies its monic characteristic polynomial.
The induced surjection between free modules of rank two is an
isomorphism. Uniqueness up to scale gives descent.

On an invariant line \(A\) acts by a character \(\rho\).
To see that every character occurs just once, identify \(V\)
locally with \(A\) by a cyclic vector. Put \(r=\rho(u)\),
so \(r^2=tr+n\). In the basis \(1,u\) one finds
\begin{equation}\label{dv:eq-regular}
 \ker(u-r)=\mathcal O_S(u+r-t),\qquad
 \operatorname{im}(u-r)=\mathcal O_S(u-r).
\end{equation}
Both generators are primitive. Any invariant line with this
character lies in the first kernel and therefore equals it.
This proves the isomorphism in \eqref{dv:eq-cut} functorially,
including at a double root.

For the other description take a line \(I\) of operators with
zero norm. Locally a matrix generator has a unit entry and zero
determinant, so its kernel \(\ell\) and image \(\ell'\) are
subbundles. Conversely \(I=\ell^\perp\otimes\ell'\) is the
unique such line. Equivalently
\(I\underline\ell=\underline{\ell'}I=0\), in the notation
of scan~49. The diagonal is characterized by trace zero.
The sum \(\mathcal O_S1\oplus I\) is direct and locally split
in \(M\), since a matrix of rank one is nonscalar in each
fiber. By Cayley--Hamilton the square of a generator is its
trace times itself. Thus \(I\) is an ideal in this quadratic
algebra and the projection along \(I\) is a character. In the
reverse direction take \(I=\ker\rho\). Formula~\eqref{dv:eq-regular}
gives the two lines and proves that these constructions are inverse.

Finally \(v^*=\tau(v)1-v\) is the adjoint for a local volume form
on \(V\). Scaling the form scales the map to \(V^\vee\) and
its inverse by reciprocal factors. On \(I\) the adjugate exchanges
kernel and image, since \(vv^*=v^*v=0\) and both have rank one
for a generator \(v\). On characters the map is
\(\rho\mapsto\rho\circ *\). This is also the residual point of the
degree-two divisor, as the two roots \(r,t-r\) show. On the chart
avoiding infinity the unordered pair has as coordinates the sum
and product of the two affine coordinates. The symmetric polynomial
identity works over every base ring. This proves the asserted
quotient description and identifies the universal incidence
scheme, even along the diagonal.
\end{proof}

This follows the constructions (6)--(24) of
\citet[scans~47--54]{GrothCote82} and the readings in
\citet[claims~4125--4126]{IVDossier82} and
\citet[scans~47--54]{IVPro82}. We write the equation \(N=0\)
to distinguish the quadric of rank-one operators on scan~48
from the ternary equation \(Q=0\) on the parameter plane.

\paragraph{The diagonal and the discriminant.}\label{dv:par-discriminant}
In the complex icosahedral picture of
\citet[\S4.1, p.~909]{IVDolgachevFarbLooijenga}, the doubled
points form Klein's fundamental conic in the plane of unordered
pairs. Here the diagonal map sends the nilpotent operator
line generated by \(v\) to \([f(v)]\), exactly the map
\(\nu\) of \eqref{lp:eq-nu}. The discriminant of
\eqref{dv:eq-binary} is \(Q=(e-a)^2+4bc\).
When two is invertible the map identifies \(X\) with this conic
by \eqref{lp:eq-two} and the invertibility of \(f\).
In characteristic two the discriminant defines a double line.
The diagonal maps onto the single line \(\mathbf P(W)\)
by relative Frobenius (Proposition~\ref{lp:prop-Frob}).
For instance, on the affine chart the double of a point with
coordinate \(z\) gives the polynomial \(T^2+z^2\).
A first-order change in \(z\) leaves this polynomial unchanged.

\subsection{Which projectivities realize inversion?}
\label{dv:sec-inversion}

All stabilizers are taken after arbitrary change of base.
By Proposition~\ref{dv:prop-divisor} the stabilizer of \(Y\)
as a subscheme is \(N_G(A)\). If conjugation by \(g\) acts
on \(A\) by \(\sigma\), then the image of the line with
character \(\rho\) has character \(\rho\circ\sigma^{-1}\).
Thus the kernel of the action on the scheme \(Y\) is \(J\),
by \eqref{sg:eq-normalizer}. For a double point this condition
includes the action on the infinitesimal direction. Merely fixing
the support gives a Borel on geometric points. This explains
the distinction in \citet[scans~54--56]{GrothCote82} and
\citet[claim~4127]{IVDossier82}. In particular all the groups in
Theorem~\ref{sg:thm-cubic} preserve \(Y\), but only the one with
\(\kappa=0\) acts trivially on it. Indeed the change of \(u\)
on \(A\) is the translation in \eqref{sg:eq-cubic}, and the
coefficient of \(b^2\) at \([1:0]\) recovers \(c\).

The involution \(*\) on \(A\) induces inversion on \(J\), since
\(a^*a=N(a)\). Conversely a lift acting by inversion on \(J\)
must induce \(*\), since \(C_G(J)=J\). Write \(P_-\) for the
inverse image of \(*\) in \(N_G(A)\), with \(J\) acting by
left multiplication. What does the arrow marked \(2\) on
scan~35 mean \citep[scan~35]{GrothCote82}?

\begin{proposition}\label{dv:prop-invert}
The complement \(T=X\setminus Y\) is a \(J\)-torsor. Extending
its structure group by squaring gives \(P_-\). In particular
there is a global projectivity inducing inversion if and only if
\(2[T]=0\) in \(H^1_{\rm fppf}(S,J)\). Equivalently, the normal
line bundle of \(Y\) in \(X\) must be pulled back from \(S\).
\end{proposition}

\begin{proof}
A point \(e\) of \(T\) is locally the line of a cyclic vector
\(v\). Indeed \(v\wedge uv\) is invertible there. In the
identification \(V=Av\), every other cyclic vector is \(av\)
for a unique unit \(a\). Passing to lines removes precisely the
scalars. This proves the torsor assertion, including local existence.

Let \(i_e\) be induced by \(av\mapsto a^*v\).
It fixes \(e\) and induces \(*\) on \(A\). These conditions
determine it uniquely, by the simple transitivity just proved,
so it descends. For \(j\in J\),
\begin{equation}\label{dv:eq-square}
 i_{je}=j i_e j^{-1}=j^2 i_e .
\end{equation}
Thus the transition functions of \(P_-\) are the squares of
those of \(T\). This proves the cohomological assertion.

Here is a line bundle interpretation of the same calculation.
Rigidify a line bundle on \(X\) by an isomorphism of its
restriction to \(Y\) with \(\mathcal O_Y\). After fixing a
degree the resulting classes form a torsor under
\(\mathcal O_Y^\times/\mathcal O_S^\times\), with units taken
over the variable base. Compare the rigidified Picard sequence
in \citet[(2.2), p.~464]{IVBrionPicard}.
In our case the underlying line bundles of a given degree are
locally isomorphic on the base, by the projective line description.
Their automorphisms are scalar, and only the identity respects
a given rigidification. Thus the quotient of units is exactly
\(J\), and rigidified classes glue uniquely.

In degree one take \(\mathcal O_X(e)\) with the rigidification
sending its canonical section to \(1\). This identifies \(T\)
with that torsor, with the following sign convention. Multiply
the rigidification by a unit to act on a class. A linear equation
of \(je\) is \(jv\wedge x=0\), using a unit representative of \(j\).
Along \(Y\), the ratio of \(jv\wedge x\) to \(v\wedge x\)
is \(N(j)/\rho(j)\) at the universal eigenline. Passing to
rigidifications inverts the ratio, giving precisely the class
of \(j\) in \(J\). Tensor square therefore identifies \(P_-\)
with the degree-two torsor. The line bundle \(\mathcal O_X(Y)\)
already has degree two. Local isomorphisms from it to any other
bundle of that degree differ by base units, so any other one is
its tensor product with a pullback. Hence a rigidification exists
in degree two exactly when
\(\mathcal O_X(Y)|_Y=\mathcal N_{Y/X}\) comes from the base.
\end{proof}

For example, on \(S=\mathbf P^1_k\) take
\(X=\mathbf P(\mathcal O\oplus\mathcal O(1))\) and let \(Y\)
consist of the two summands. Their normal bundles are
\(\mathcal O(1)\) and \(\mathcal O(-1)\), so they cannot be
exchanged globally. In the coordinate given by the slope,
\(T\) is the torsor of frames of \(\mathcal O(1)\) and \(P_-\)
that of \(\mathcal O(2)\). At the other extreme, for a split
double point with \(A=\mathcal O_S[\eta]/(\eta^2)\) in
characteristic two, \(*\) and inversion are both the identity.
Then every \(i_e\) is the identity too.

\subsection{The normalizer of a rotation of odd prime order}
\label{dv:sec-prime}

Take a finite étale subgroup \(C\subset G\) of odd prime
order \(p=2m+1\), over any \(S\). We write \(C\) for the group
called \(\mu\) on scan~43, to keep it distinct from the roots
of unity. Its automorphisms are the powers indexed by the
constant group \(\mathbf F_p^\times\), even without a global
generator. Which come from \(G\)?

In \citet[scans~43, 42, top of 39]{GrothCote82} the argument
begins with the two eigenlines in the tame case. For the order
of the sheets see \citet[K82-03, scan~39]{IVK82}.
When the eigenlines coalesce, preserving their divisor still
means preserving \(A\). But the automorphisms of \(A\) need
no longer be confined to the two signs.
The test case of \citet[claim~4120]{IVDossier82} and
\citet[scans~39, 42--45]{IVPro82} is the group of translations
by \(\mathbf F_5\) in characteristic five. Multiplication by
two already normalizes it. Compare the field argument for a
maximal cyclic subgroup of order prime to the characteristic
\emph{inside a finite group} and the affine subgroup calculation
of \citet[Propositions~4.6--4.7, pp.~9--10]{IVFaberIrregular}.
Here the ambient group is the whole group of the conic.
We determine the base over which each extra component exists.

\begin{theorem}\label{dv:thm-step}
Choose a generator étale locally. It has a unique lift \(h\) to
\(\widetilde G\) with \(h^p=1\). Put \(t=\tau(h)\). Then
\[
  \Psi_p(t)=0,\qquad A=\mathcal O_S1+\mathcal O_Sh,\qquad
  D=V(t-2)\subset S .
\]
Both \(A\) and \(D\) are independent of the chosen generator.
The centralizer of \(C\) is \(J=A^\times/\mathbb G_m\).
It is the open subgroup of \(N_G(C)\) with fibers the identity
components. As a subgroup of the constant group of powers, the
fppf quotient is
\begin{equation}\label{dv:eq-powers}
 N_G(C)/J=
 \coprod_{a=1,-1} S_a\ \amalg\
 \coprod_{a\in\mathbf F_p^\times\setminus\{1,-1\}} D_a ,
 \qquad S_a=S,\quad D_a=D .
\end{equation}
Over \(a=-1\) the torsor of lifts is \(P_-\). In particular
the sign always exists in the quotient, whether or not it
has a global lift. For \(p\ge5\) the normalizer is smooth
exactly when \(D\) is open and closed as a subscheme of \(S\).
\end{theorem}

\begin{proof}
Locally represent the generator by \(w\in M^\times\), with
\(w^p=b1\) and \(N(w)=d\). Then \(b^2=d^p\), so
\(h=d^mw/b\) works. Two lifts differ by a scalar with
square and \(p\)-th power one, hence agree. This proves
descent and compatibility with powers and conjugation.
The elements \(1,h\) are fiberwise independent and span
an algebra. Another generator gives the same algebra since
the power is reversible. The argument of
Proposition~\ref{sg:prop-j} now gives the centralizer, since
a projectivity commuting with the generator fixes its unique lift.

By Cayley--Hamilton \(h+h^{-1}=t1\). The trace identity
\eqref{rf:eq-period-trace} gives
\[
 0=(h-1)\Phi_p(h)=(h-1)h^m\Psi_p(t).
\]
Cancel the unit and use the independence of \(1,h\).
Conversely, for every such \(t\) the companion
\begin{equation}\label{dv:eq-companion}
 h_t=\begin{pmatrix}t&-1\\1&0\end{pmatrix}
\end{equation}
has \(p\)-th power one and is nowhere scalar. Thus its class
generates a constant subgroup of order \(p\), since distinct
powers have disjoint graphs on geometric fibers. Every
marked example has this form locally, using a cyclic vector
\(v\) and the frame \(v,-h^{-1}v\).

The trace of \(h^a\) is \(L_a(t)\) by the recurrence of
\eqref{rf:eq-renumber}. In particular \(L_a(t)-2\) is divisible
by \(t-2\). The inverse power gives the reverse inclusion
of ideals. A lift of the power \(a\) requires \(L_a(t)=t\).
Conversely this equality gives an automorphism of \(A\) taking
\(h\) to \(h^a\). Indeed the quadratic equation is preserved
and the image generates \(A\). It lifts locally by
\eqref{sg:eq-normalizer}. For \(a=-1\) it is exactly \(*\).

We are now on \(B_p=\Z[t]/(\Psi_p)\) of
Theorem~\ref{rf:thm-period-rings}. For \(a\ne\pm1\),
Corollary~\ref{rf:cor-step-fixed} gives equality of the ideals
\((L_a(t)-t)=(t-2)\) there. The key coefficient is
\(L'_a(2)-1=a^2-1\), invertible at the only possible fixed
point. Pull back this ideal equality to \(S\).
Since \(\Psi_p(2)=p\), the additional components lie in
characteristic \(p\). This proves \eqref{dv:eq-powers}
as a statement about schemes. Each inverse image is a
\(J\)-torsor over its indicated base, hence has connected
geometric fibers there. Smoothness is automatic over that base.
For \(p\ge5\) a smooth normalizer forces \(D\to S\) to be
flat by faithful flatness of such a torsor. A flat closed
immersion of finite presentation is open, as one also sees
here from \((t-2)=(t-2)^2\) and Nakayama's lemma. The converse
follows from the same description.
\end{proof}

On \(D\), write \(h=1+v\). Then \(v^2=0\) and the power
\(a\) sends \(v\) to \(av\). In the coordinate \(1+xv\)
on \(J\) this is multiplication by \(a\). Thus in the
example over \(\mathbf F_5\) the centralizer is \(\mathbb G_a\)
and the normalizer is
\(\mathbb G_a\rtimes\mathbf F_5^\times\).
On the other hand, on the full fiber of \(\Spec B_p\)
in characteristic \(p\) one has \((t-2)^m=0\), by
\(\Phi_p(Z)=(Z-1)^{p-1}\) and \eqref{rf:eq-period-trace}.
Only the closed subscheme \(t=2\) supports the extra powers
when \(p\ge5\). For \(p=3\) the two signs exhaust the powers
in every characteristic.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[anchor=east] at (-1.22,1.3) {power \(a\)};
\node[anchor=east] at (-1.22,.55) {base of lifts};
\foreach \x/\a in {0/1,2.1/2,4.2/3,6.3/4}{
 \node at (\x,1.3) {\(\a\)};
 \draw[thin] (\x-.82,1.02)--(\x+.82,1.02);
}
\foreach \x in {0,6.3}{
 \draw[fill=black!9] (\x-.79,.31) rectangle (\x+.79,.79);
 \node at (\x,.55) {\(R\)};
}
\foreach \x in {2.1,4.2}{
 \draw[fill=black] (\x,.55) circle (1.7pt);
 \node at (\x,.12) {\(R/(\epsilon)\)};
}
\node[anchor=east] at (-1.22,-.65) {trace after powering};
\foreach \x/\op in {0/+,2.1/-,4.2/-,6.3/+}
 \node at (\x,-.65) {\(2\op\epsilon\)};
\end{tikzpicture}
\caption{The order-five rotations over
\(R=\mathbf F_5[\epsilon]/(\epsilon^2)\) with \(t=2+\epsilon\).
The bars denote the whole base, the dots the closed point.
In \eqref{dv:eq-powers} every indicated base carries a
torsor of projectivities. The two middle powers lose the
infinitesimal direction since \(L_2(t)=-1-t=L_3(t)\).}
\label{dv:fig-five}
\end{figure}

\subsection{From the polygon to the conic and back}
\label{dv:sec-polygon}

The recurrence on scan~34 of cote~82 singles out a small
change of parameter. If \(e_i\) are the successive edges and
the determinant of the linear step is one, then
\[
 e_3=-e_1+t e_2,\qquad
 e_1+e_2+e_3=(1+t)e_2 .
\]
On that sheet \(\alpha\) is the chord multiplier \(1+t\).
On cote~78, in the case \(\beta=0\), it is the trace \(t\)
\citep[scan~34]{GrothCote82}\citep[scans~82--84]{GrothCote78}.
Indeed with origin \(s_0\) the second frame vector on cote~78
is \(s_{-1}-s_0\), and
\(s_2-s_{-1}=(1+t)(s_1-s_0)\). For
\(s_i=(\zeta^i,\zeta^{-i})\) the first coordinate in the
difference on scan~83 uses \(\zeta^2-\zeta^{-1}\).
Thus the polynomials called \(F_n\) on scan~34 are
\(\Psi_n(T-1)\), giving
\(T,T-1,T^2-T-1,T-2\) for \(n=3,4,5,6\).
Compare \citet[claim~4118]{IVDossier82} and
\citet[scan~34]{IVPro82}. In \eqref{rf:eq-period-recurrence}
the letter \(F_n\) instead includes contributions from
smaller periods.

The connection goes beyond trace. Use the regular cyclic
vertex system of \S\ref{rf:sec-cyclic-forms}, with \(p\)
vertices and \(\beta=0\). Its automorphisms include the
isomorphism of the rotation group. We keep that group as part
of the structure, even when we forget the numbering.
The linear part of the affine step
\(u_t(x,y)=(1-y+tx,x)\) of \eqref{rf:eq-period-rotation}
is \(h_t\). Thus the action on the projective line of directions
retains a faithful rotation of order \(p\).

\begin{proposition}\label{dv:prop-polygon}
For the numbered model with numbering now forgotten, let \(B\)
be the group of affine automorphisms of the cyclic system.
Projectivizing the linear part embeds \(B\) in the normalizer
of the resulting \(C\). As sheaves,
\[
                 B\cap J=C,\qquad J B=N_G(C).
\]
Now start with a conic carrying a rotation of order \(p\)
with a specified generator, hence a global \(t\). It comes
from a unimodular cyclic vertex system with specified generator
if and only if
\begin{equation}\label{dv:eq-obstruction}
 [T]\in\operatorname{im}\big(H^1_{\rm fppf}(S,C)
                         \longrightarrow H^1_{\rm fppf}(S,J)\big).
\end{equation}
In particular it comes from such a system \emph{and} admits a
global projectivity reversing the rotation precisely when
\(T\) has a section.
\end{proposition}

\begin{proof}
For the first assertion the induced permutation is
\(i\mapsto d+ai\). It conjugates the step to its \(a\)-th
power since the vertices contain an affine frame.
By Corollary~\ref{rf:cor-step-fixed} these are exactly the
powers in \eqref{dv:eq-powers}, and over each such locus we
can even take \(d=0\). The kernel of the power map on \(B\)
consists of the rotations. Their projective images are
faithful. This proves injectivity and both equalities.

With a generator specified, every such polygon is locally
the model of trace \(t\), and the changes of frame are just
rotations (Theorem~\ref{rf:thm-vertex-forms}).
Every such conic with its generator is locally the companion
model of the same trace, and the changes of frame are
precisely \(J\). Here the quadratic algebra is identified
throughout with \(\mathcal O_S[H]/(H^2-tH+1)\) by \(H\mapsto h\).
The torsor of identifications from the companion model to the
given conic is \(T\). Indeed evaluation at the first coordinate
line in \eqref{dv:eq-companion} is equivariant, and this line
is cyclic. Thus taking directions extends the transition
functions from \(C\) to \(J\). Conversely a reduction to \(C\)
glues the affine models and their orbits, proving
\eqref{dv:eq-obstruction}.

Since \(pC=0\), the class in \eqref{dv:eq-obstruction} is
killed by \(p\). The existence of a reversing projectivity forces
\(2[T]=0\) by Proposition~\ref{dv:prop-invert}, so together these
conditions give \([T]=0\). A section gives both structures
by the companion model.
\end{proof}

For instance the two summands of
\(\mathcal O\oplus\mathcal O(1)\) allow a rotation of any odd
prime order for which the field contains a primitive root of
that order. The class of \(T\) has infinite order. No choice
of origin for an affine action produces a polygon with these
directions and this rotation. When \(p\) is invertible,
\(p[T]=0\) is also sufficient in \eqref{dv:eq-obstruction}.
Indeed locally \(J\) is a split torus and \(C=J[p]\), so one
can extract \(p\)-th roots of local trivializations of the
\(p\)-th power torsor and reduce the transition functions to
\(C\). On \(D\) the map \([p]\) on the additive group is zero.
For the marked group the corresponding test there is instead
that \([T]\) die under \(x\mapsto x^p-x\). Its kernel is the
group of translations by \(\mathbf F_p\) and its equation has
solutions étale locally. The same transition argument applies.

This last distinction already occurs on a line with doubled
origin. Glue two copies of \(\mathbf A^1_{\mathbf F_p}\) along
\(s\ne0\) by the identity. Glue two projective lines over them
by the translation \(x\mapsto x+s^{-1}\), which commutes with
\(x\mapsto x+1\). On the complement of the double point at
infinity the translation torsor has transition \(s^{-1}\).
Its image has transition \(s^{-p}-s^{-1}\). This cannot be
a difference of functions regular on the two charts, so the
torsor does not reduce to \(C\), although \(p[T]=0\).

The finite checks in \path{verify_divisors.py} compare ordered
pairs and characters, the squaring rule \eqref{dv:eq-square}
and the two symmetry groups in Proposition~\ref{dv:prop-polygon}.
\section{How a translation group deforms at its fixed point}
\label{ta:sec-disk}

In characteristic \(p\) an order-\(p\) rotation as in
Theorem~\ref{dv:thm-step} has one geometric
fixed point. We can look there with a local coordinate \(z=1/x\).
Translation through \(u\) becomes
\[
           x\longmapsto x+u,\qquad
           z\longmapsto\frac{z}{1+uz}.
\]
Suppose we deform several of these translations at once.
If two matrix actions become equivalent by a power series
change of coordinate, are they already projectively equivalent
over the same ring? This is the conjugacy question behind
\citet[Propositions~2.9, 2.17--2.18 and~6.3]{IVByszewskiCornelissen}.
We prove that they are. In particular we can compute the
deformations of an involution and of a Klein four group by
changing frames on the line. In odd characteristic the same
calculation shows which products of parameters survive beyond
first order. The application in \S\ref{ta:sec-quotient} will
be to reconstructing a group action from a subgroup and the
action on its quotient curve.

Let \(k\) be a perfect field of characteristic \(p>0\), and
\(V\subset k\) a nonzero finite additive subgroup, of dimension
\(r\) over \(\mathbf F_p\). These actions are weakly ramified.
For each nonidentity element the difference from \(z\) has
order exactly two. Use the deformation problem of
\citet[pp.~878--879, 885]{IVByszewskiCornelissen} and
\citet[\S1, pp.~2--3]{IVByszewskiLocal}. The test rings \(R\)
are local Artinian \(W(k)\)-algebras with residue field \(k\)
and maximal ideal \(\mathfrak m\). The equicharacteristic
problem restricts to \(pR=0\). We keep the elements of the
abstract group marked. In the formal problem lift the action
to the disk over \(R\), up to a change of coordinate reducing
to the identity. Such a change, called strict below, may have
a nilpotent constant term. Write \(D_V(R)\) for these classes.
In the projective problem use \(\mathrm{PGL}_2(R)\) for the
lifts and the strict changes of coordinate. We compose maps
of points. The corresponding pullbacks compose in reverse order.

\subsection{Replacing a formal conjugacy by a projectivity}
\label{ta:sec-conjugacy}

The difficulty is already visible for the involution in
residue characteristic two. Its fixed divisor need have no
section over \(R\). The method of
\citet[Lemma~2.8 and Propositions~2.9, 2.11, pp.~885--888]{IVByszewskiCornelissen}
separates the projectivity with a prescribed two-jet from
the higher terms. After moving a common fixed section to zero,
the higher terms can be removed in a conjugacy comparison.
To obtain the section one may have to adjoin a root of a
quadratic. Here we will instead remove successive displacements
in the powers of \(\mathfrak m\).

\begin{theorem}\label{ta:thm-comparison}
Restriction to the formal disk gives a bijection from strict
projective classes to \(D_V(R)\). The same holds with a cyclic
group of scalar multipliers preserving \(V\) adjoined to the
translations.
\end{theorem}

\begin{proof}
Denote the residual group by \(H\). Three facts about vector
fields will be useful. In the coordinate \(x=1/z\) there is an
\(H\)-stable direct sum
\begin{equation}\label{ta:eq-negative}
 \Theta=k[[z]]\partial_z
   =\underbrace{k[x]_{\le2}\partial_x}_{P}
     \ \oplus\ \underbrace{x^{-1}k[[x^{-1}]]\partial_x}_{K}.
\end{equation}
Indeed \(\partial_z=-x^2\partial_x\) and affine changes
preserve both summands. The projective displacements are
exactly \(P\), by differentiating a fractional linear map.
We use the pushforward action on fields.

Next, \(H^1(H,K)=0\), and every invariant in \(K\) is a
sum of all the \(H\)-translates of one element, with
multiplicities. To see both assertions first take \(H=V\).
Put \(q=|V|\) and \(w=\prod_{u\in V}(x-u)^{-1}\).
Over \(k[[w]]\) a basis of \(K\) is
\[
             \frac{1}{x-u}\partial_x\qquad(u\in V).
\]
In fact \(w\) has order \(q\) in \(z\), and the coefficients
of \(z,\ldots,z^q\) form a Vandermonde matrix. Successive
subtraction and division by \(w\) give existence and uniqueness
of the expansion. Translation permutes the basis regularly.
Thus each invariant is the sum of translates of its component
at zero. For a cocycle \(c_g\), write \(c_g(u)\) for the
coefficient at \(u\). Putting \(b(u)=c_u(u)\) gives
\(c_g(u)=b(u)-b(u-g)\). With multipliers present, subtract
this coboundary first. The remaining cocycle factors through
\(H/V\) with values in \(K^V\), so averaging kills it.
Likewise an \(H\)-invariant obtained as a sum over \(V\) is
obtained as a sum over \(H\) on dividing the original input
by \(|H/V|\).

For existence argue along a small extension with kernel
\(I\) annihilated by \(\mathfrak m\). Lift a strict change
of coordinate from the smaller ring coefficient by coefficient.
Thus the given formal action agrees modulo \(I\) with a
projective one. Choose separate matrix lifts of those
projectivities. Their failures to multiply correctly belong
to \(I\otimes_k P\). Indeed the kernel of reduction on
formal changes consists of the additive displacements
\(z\mapsto z+f(z)\), \(f\in I[[z]]\), with composition by
addition, and the same calculation for matrices gives \(P\).
Compare \citet[Lemma~1.3, p.~3]{IVByszewskiLocal}.
Consequently the differences between the formal and matrix
lifts, taken by composing each formal lift with the inverse
matrix lift, project to a cocycle in \(I\otimes_k K\).
Conjugate by the negative of a displacement whose coboundary
it is. All remaining differences are projective, so the
action itself is projective. A matrix acting trivially on
the disk is scalar by comparison after clearing its
denominator. Hence the group laws hold in the matrix group.

For uniqueness, suppose \(\eta\) intertwines two matrix
actions and is the identity modulo \(\mathfrak m^i\), \(i\ge1\).
In \(\mathfrak m^i/\mathfrak m^{i+1}\) its \(K\)-component
is invariant. Indeed the conjugacy equation says that the
difference between a displacement and a translate is the
difference of two projectivities, hence lies in \(P\).
We need to remove that invariant by an automorphism commuting
with the first action \emph{over \(R\)}. Merely lifting its
coefficients could spoil the conjugacy at the next order.

Write the invariant as a sum of translates as above. Lift
the summand to a matrix \(B(z)\) with entries in
\(\mathfrak m^i[[z]]\), taking just the upper right entry
to lift its coefficient in the coordinate \(\partial_z\).
Let \(g\) also denote the first action of \(g\in H\), with
any invertible matrix representative. Form the matrix function
\begin{equation}\label{ta:eq-transfer}
              U(z)=1+\sum_{g\in H} g B(g^{-1}z)g^{-1}.
\end{equation}
Scalar factors cancel. For \(h\in H\),
\(U(hz)=hU(z)h^{-1}\), by reindexing. Thus the power series
\(z\mapsto U(z)\cdot z\), acting by the matrix at the
point, commutes with the first action. It is an invertible
change of coordinate since it reduces to the identity.
To order \(i\) its displacement is exactly the required sum,
by differentiation of each conjugate. No division by \(q\)
has occurred.

Compose \(\eta\) on the right with its inverse correction.
Only the \(P\)-component remains to order \(i\).
Remove it on the left by a strict matrix, changing the
second action by projective conjugacy. The new intertwiner
is the identity modulo \(\mathfrak m^{i+1}\). At the end
the accumulated target changes give the desired projectivity.
This proves the assertion about classes. The original
intertwiner itself need not be a projectivity.
\end{proof}

\subsection{Which products of parameters survive?}
\label{ta:sec-products}

Choose a basis \(u_1=1,u_2,\ldots,u_r\) of \(V\), scaling the
original coordinate if necessary. This initial choice is made
over \(k\), before defining strict equivalence.
For \(p\) odd put \(m=(p-1)/2\) and define
\[
  E_d=\begin{pmatrix}0&d\\1&0\end{pmatrix},
  \qquad
  F(D)=\sum_{j=0}^m\binom p{2j+1}D^j=D^m+pR_0(D),
  \qquad R_0(0)=1 .
\]
Thus \(F(d)\) is the coefficient of \(E_d\) in
\((1+E_d)^p\). This is another coordinate on the cyclic
calculation of Bertin and Mézard
\citep[Lemmas~4.2.6--4.2.9 and Theorem~4.2.10, pp.~19--23 of the preprint]{IVBertinMezard}.
Their lift in conductor one has determinant one and trace
\(2+\alpha\). Normalizing its trace to two gives
\begin{equation}\label{ta:eq-cayley}
 d=1-\frac4{(2+\alpha)^2}
   =\frac{\alpha(4+\alpha)}{(2+\alpha)^2}.
\end{equation}
This coordinate has linear coefficient one. To recover the
determinant-one lift, divide \(1+E_d\) by the square root
of \(1-d\) congruent to one. If its projective order is \(p\),
its \(p\)-th power is a scalar with square one reducing to
one, hence is one. By Theorem~\ref{dv:thm-step} the order
equation is therefore \(\Psi_p(2+\alpha)=0\).
The polynomial \(\psi(\alpha)\) of
\citet[Proposition~3.5, p.~7 of the preprint]{IVCornelissenMezard}
is this monic polynomial. Indeed their binomial sum is
\(S_{p-1}(U)\) of \eqref{rf:eq-period-recurrence} at
\(U^2=4+\alpha\), by the recurrence. Taking
\(U=Z+Z^{-1}\) gives
\(\sum_{j=-m}^m Z^{2j}\), as does
\(\Psi_p(Z^2+Z^{-2})\).

\begin{theorem}\label{ta:thm-odd}
In odd characteristic a complete set of representatives,
over the test rings including mixed characteristic, is
\begin{equation}\label{ta:eq-normal}
 u_i\longmapsto 1+b_iE_d,\qquad
 b_1=1,\quad b_i\bmod\mathfrak m=u_i,\quad d\in\mathfrak m .
\end{equation}
For \(r=1\) the sole equation is \(F(d)=0\).
For \(r\ge2\) the equations are precisely \(p=0,\ d^m=0\).
In particular, writing \(b_i=u_i+X_i\) in this second case,
the universal ring is
\begin{equation}\label{ta:eq-odd-ring}
                k[[d,X_2,\ldots,X_r]]/(d^m).
\end{equation}
Adjoining the marked reflection acting by \(-1\) on \(V\)
does not change these answers.
\end{theorem}

\begin{proof}
Use Theorem~\ref{ta:thm-comparison}. Each generator has
invertible trace, so normalize the trace to two. The matrices
commute literally, since any scalar in projective commutation
would have to preserve that trace. Write the first as \(1+E\).
Then \(E^2=d1\) with \(d\in\mathfrak m\).
The strict frame \(e_1,Ee_1\) puts it in the displayed form.
The commutant is \(R1+RE_d\), and the trace determines the
scalar term. This is the affine dependence of
\citet[Lemma~2.15, p.~888]{IVByszewskiCornelissen}, with a
fixed normalization. Conjugation preserves \(d\) and all the
coefficients \(b_i\) relative to \(E\).

The order equations are \(F(b_i^2d)=0\) since the \(b_i\)
are units. If \(r\ge2\), subtracting \(b_2^{p-1}F(d)\) from
the second gives
\[
       p\big(R_0(b_2^2d)-b_2^{p-1}R_0(d)\big)=0 .
\]
The factor in parentheses reduces to \(1-u_2^{p-1}\ne0\).
This gives the characteristic obstruction of
\citet[Lemma~3.6 and Proposition~3.7, \S3.4]{IVCornelissenMezard}
directly in the matrix group. Now \(F(d)=d^m\).
Conversely these equations give commuting elements with
the required orders. The marked basis determines the action
without any further equations. The representative and its
parameters commute with base change, which proves universality.

For the reflection take \(\operatorname{diag}(-1,1)\).
It sends \(E_d\) to \(-E_d\), inducing inversion on the
projective units. Any other lift inducing the same inversion
differs by a strict element of the projective commutant.
Squaring is bijective on this strict group, by successive
lifting over the powers of \(\mathfrak m\), where it acts
on successive quotients by two. Equation~\eqref{dv:eq-square}
therefore gives conjugacy.
\end{proof}

\paragraph{The mixed coefficient.}\label{ta:par-mixed}
Cornelissen and Kato derive an obstruction to commutation for
their matrices in Lemma~4.2.6 and Remarks~4.2.6.4 and use it
in the smoothness argument of \S4.4.1 and with a reflection
in \S4.4.5(2) \citep[pp.~452--454]{IVCornelissenKato}.
The distinction is between lifting within that particular
family and lifting the action. In the coordinates of
\citet[Case~4, pp.~892--893]{IVByszewskiCornelissen}
the first matrix is \(M=\left(\begin{smallmatrix}1&\alpha\\
1&1+\alpha\end{smallmatrix}\right)\), and a later one is
\[
 \begin{pmatrix}A&\alpha C\\ C+X&A+\alpha C\end{pmatrix}.
\]
Here \(A,C\) are the values of their truncated polynomials
for the chosen generator. The diagonal comparison in commuting
with \(M\) forces \(\alpha X=0\). If the lower left entry
changes by \(X\), one can instead use
\[
 A1+(C+X)(M-1)=
 \begin{pmatrix}A&\alpha(C+X)\\ C+X&A+\alpha(C+X)\end{pmatrix}.
\]
Now commutation holds identically. Normalizing the two traces
gives the coefficient
\[
 b_i=\frac{(2+\alpha)(C+X)}{2A+\alpha(C+X)}
\]
relative to the trace-free part of \(2M/(2+\alpha)\).
Here \(A(0)=1\) and \(C(0)=u_i\). The coefficient
reduces to \(u_i\), and varying \(X\) has derivative one at
the closed point. Thus these are also coordinates for
\eqref{ta:eq-odd-ring}. The reflection \(z\mapsto-z-\alpha\)
negates that trace-free part by conjugation. The additional
entries do not appear in the tangent space.

For a small extension take \(k=\mathbf F_{25}\),
\(u_2\notin\mathbf F_5\) and
\[
 R=k[\alpha,X]/(\alpha^2,X^2)\longrightarrow R/(\alpha X).
\]
Use the two displayed parameters for the family of Case~4
over the smaller ring. Its action lifts over \(R\) by the
second matrix formula, since \eqref{ta:eq-cayley} gives
\(d^2=0\) and both generators therefore have order five.
Yet any lifts of the parameters have product \(\alpha X\ne0\).
Thus the map from the parameter functor of Case~4 fails
the smoothness test of \S4.4.1.

Even changing parameters cannot identify the two complete
rings for \(r\ge2,\ p\ge5\). In \eqref{ta:eq-odd-ring}
multiplication by \(X_2\) is injective. In the presentation
with all \(dX_i=0\), the nonzero element \(d^{m-1}\) is
annihilated by the maximal ideal.

Thus the shape of the ring changes in these cases of
\citet[Corollary~4.1, pp.~16--17 of the preprint]{IVCornelissenMezard}
and Case~4 above. The dimension \(r-1\), the tangent dimension
\(r\) for \(p\ge5\), the characteristic obstruction and
pro-representability all persist. For \(p=3\) one has \(m=1\)
so there is no mixed term to test. For a single generator
the cyclic universality statement of
\citet[Proposition~3.1, p.~891]{IVByszewskiCornelissen}
applies unchanged.

\paragraph{Larger groups of multipliers.}\label{ta:par-multiplier}
If the multiplier \(\lambda\) has order \(n>2\) prime to \(p\),
conjugation carries \(E_d\) to \(b_\lambda E_d\) by the trace
normalization. Squaring gives \(d=0\), since
\(\lambda^2\ne1\). Thus \(p=0\), even in rank one. The marked
translations are additive in their coefficients and the lifted
multiplier on those coefficients must be \(\lambda\), since a
simple root of \(T^n-1\) lifts uniquely. Hence the coefficient
map is linear over \(\mathbf F_p(\lambda)\) and fixes \(1\).
Conversely any such map admits the standard scalar action.
The remaining choice of a lift differs by a strict translation
and can be conjugated away since \(\lambda-1\) is a unit.
This recovers the \(r/[\mathbf F_p(\lambda):\mathbf F_p]-1\)
free parameters in \citet[\S4.4.5(1), p.~454]{IVCornelissenKato}
for odd \(p\).

\subsection{Two quotients in residue characteristic two}
\label{ta:sec-two}

A hull gives parameters for every deformation, uniquely to
first order. What identifies two parameter values at higher
orders? Dokchitser asks whether a formally smooth group
functor acting on the hull can account for the identifications
\citep[final question, p.~4]{IVDokchitser}.
Byszewski and Cornelissen ask this specifically for the
involution \citep[\S6, pp.~898--901]{IVByszewskiCornelissen}.
We give the two orbit relations for the exceptional groups in
their classification.

Use their parameters from Cases~7 and~8
\citep[pp.~895--897]{IVByszewskiCornelissen}. For rank two
write \(u\) also for a fixed lift to \(W(k)\) of the second
basis element. The two matrices are
\begin{equation}\label{ta:eq-pair}
 M_a=\begin{pmatrix}1&a\\1&-1\end{pmatrix},
 \qquad
 N_a=\begin{pmatrix}1&-2-au\\ u&-1\end{pmatrix},
 \qquad a\in\mathfrak m .
\end{equation}
For rank one use only \(M_a\).

\begin{theorem}\label{ta:thm-two}
For the marked involution and the marked Klein four group,
respectively, there are natural bijections
\[
  D_{\mathbf F_2}(R)\simeq
   (1+\mathfrak m)/(1+\mathfrak m)^2,\quad a\longmapsto[1+a],
 \qquad
  D_{\langle1,u\rangle}(R)\simeq
    \mathfrak m/4\mathfrak m,\quad a\longmapsto[a].
\]
In each case \(W(k)[[a]]\) is a hull. The respective actions
on its points are multiplication of \(1+a\) by the square of
a principal unit and translation of \(a\) by four times an
element of \(\mathfrak m\).
\end{theorem}

\begin{proof}
By Theorem~\ref{ta:thm-comparison} we may use strict matrices
throughout. A lift of a nonidentity involution has trace zero,
since its square is scalar and it is nonscalar in the residue
field. Its upper left entry is a unit. Normalize this entry
to one. For a single involution place its image of infinity
at \(1\) by a strict affine map of \(z\). This gives \(M_a\).
The auxiliary point at infinity is used on the projective
line only. In \(w=z-1\) the involution is \(w\mapsto(1+a)/w\).
Strict conjugacy can change the scalar square \(M_a^2\)
only by a principal unit square. Conversely \(w\mapsto cw\)
for \(c\in1+\mathfrak m\) realizes multiplication by \(c^2\).

For two generators their images of infinity reduce to \(1,1/u\)
and have unit difference. A unique strict affine map places
them at \(1,1/u\) exactly. Thus the second matrix is
\(\left(\begin{smallmatrix}1&b\\u&-1\end{smallmatrix}\right)\).
The lower left entries of the two products are \(1-u\) and
\(u-1\). Hence projective commutation requires
anticommutation of the matrices, or \(b=-2-au\).
This gives \eqref{ta:eq-pair} and also proves that every
\(a\in\mathfrak m\) works.

The only freedom left is which point to use for infinity
before this normalization. Choose \(e=(1,s)^t\) with
\(s\in\mathfrak m\). In the new frame \(e,f\) we require
\[
       M_a e=\ell(e+f),\qquad N_a e=j(e+uf).
\]
Put \(B=\det(e,N_a e)\), \(C=\det(M_a e,N_a e)\).
Both are units and the equations give
\begin{equation}\label{ta:eq-frame}
 \begin{aligned}
  B&=u-2s+(2+au)s^2,\\
  \ell&=\frac{uC}{(u-1)B}
     =1+2\,\frac{s(s-1)(1-2u-au^2)}{(u-1)B}.
 \end{aligned}
\end{equation}
Indeed take the determinant with \(N_a e\) in the first
equality, using the second to eliminate \(f\), and expand.
The vector \(f=\ell^{-1}M_a e-e\) reduces to the second
basis vector. The determinant relation ensures the required
direction for \(N_a e\). Conversely, any strict frame is
of this form after scaling its first vector to \((1,s)^t\)
by a common scalar and imposing the two directions.
The new first matrix must be divided by \(\ell\) to normalize
its upper left entry. Its square gives
\[
                     1+a'=(1+a)/\ell^2 .
\]
The fraction following the factor two in \eqref{ta:eq-frame}
has zero constant term and unit linear coefficient. It
permutes \(\mathfrak m\) by formal inversion. Thus \(\ell\)
ranges over \(1+2\mathfrak m\), whose squares are exactly
\(1+4\mathfrak m\) since \(w\mapsto w+w^2\) permutes
\(\mathfrak m\). These orbits are precisely the congruence
classes modulo \(4\mathfrak m\).

The two acting groups lift across every surjection of test
rings. Thus a representative over the larger ring can be
adjusted to agree with any prescribed representative over the
smaller one. This proves smoothness of the maps from the
parameter functors. Both actions are trivial over \(k[\epsilon]\)
with \(\epsilon^2=0\), which gives the tangent isomorphisms.
\end{proof}

\paragraph{Which orbit relation?}\label{ta:par-orbits}
In \citet[Proposition~6.3, p.~901]{IVByszewskiCornelissen}
the first comparison \(\Psi\), from the quotient by principal
units to the involution functor, is therefore an isomorphism.
The second comparison \(\Phi\) allows more identifications.
In (6.1) of that paper take \(R=k[e]/(e^4)\), \(a=e\) for
our parameter, and the acting pair \((1,e)\). With \(q=1+e\)
this replaces \(q\) by \(q/(1+e^2q)\). The ratio
\(1+e^2+e^3\) cannot be a square. Thus \(\Phi\) is not
injective. For the Klein four group the two parameters \(-2,6\)
over \(W(k)/16\) in their Proposition~4.2 differ by eight,
as predicted. Over rings of characteristic two there are
no identifications in the second formula of
Theorem~\ref{ta:thm-two}, in agreement with their
Proposition~5.3. These answers to the quotient question
concern the indicated hulls.

\paragraph{Three or more translations in a basis.}
\label{ta:par-many}
For a third basis element let the normalized lower left entry
be \(v\). Its upper right entry must be \(-2-av\). The
anticommutation of the second and third matrices gives
\(2(1-u-v-auv)=0\), whose factor in parentheses is a unit
by linear independence. Thus \(2=0\), the obstruction of
\citet[Proposition~3.8, pp.~13--14 of the preprint]{IVCornelissenMezard}.
See also \citet[Remark~3.4, pp.~894--895]{IVByszewskiCornelissen}
for the formal lifting argument. Conversely, in characteristic
two we have \(1+b_iE_a\) with \(b_1=1,b_2=u\) and arbitrary
lifts \(b_i\) for \(i\ge3\). These commute and square to scalars.
The first two determine \(a\) uniquely. An element centralizing
both sends \(E_a\) to \(cE_a+h1\) by the first condition.
Comparing the two coefficients in
\(1+b_i(cE_a+h1)\sim1+b_iE_a\) gives
\(c=1+h=1+uh\), hence \(h=0,c=1\).
Thus the remaining parameters are unique as well. This
recovers the smooth ring \(k[[a,X_3,\ldots,X_r]]\) of
\citet[Case~5, pp.~893--894]{IVByszewskiCornelissen},
where \(X_i=b_i-u_i\).

\subsection{Restriction to a subgroup and passage to the quotient}
\label{ta:sec-quotient}

Let \(0\subsetneq W\subsetneq V\), put \(Q=V/W\), and take
the basis so that its first \(h\) members span \(W\).
Set \(s=r-h\). Throughout this subsection \(Q\) denotes the
quotient group. Can we specify the action of \(W\) and that of
\(Q\) separately, impose compatibility in a common deformation
space, and then lift the pair without further obstruction?

We use Byszewski's formulation
\citep[p.~3039]{IVByszewskiReport}\citep[Question~4.4, p.~13]{IVByszewskiLocal}.
The two maps are restriction to \(W\) and induction to the
disk modulo \(W\). Here induction means the action on the
invariant ring. The target of restriction is the actual fixed
subfunctor \(D_W^Q\). A residual element of \(V\) acts by
conjugation with any lift of its change of coordinate, since
\(V\) is abelian and changing that lift only gives a strict
conjugacy. A restricted action is fixed since the whole action
supplies commuting lifts. Given maps from \(D_W^Q\) and \(D_Q\)
to a pro-representable functor \(F\), the question is whether
one can arrange a smooth map
\begin{equation}\label{ta:eq-question}
  D_V\longrightarrow D_W^Q\times_F D_Q,\qquad
             \xi\longmapsto(\operatorname{res}\xi,\operatorname{ind}\xi).
\end{equation}
Smoothness means that a compatible pair over a small extension
can be realized above \emph{each} given realization downstairs.
The prescribed tangent space of \(F\) is
\(H^1(Q,\Theta^\sharp/\Theta^W)\), where
\(\Theta^\sharp\) consists of the vector fields on the quotient
disk and the invariant fields are restricted to that disk.

For \(V=\mathbf F_4\), \(W=\mathbf F_2\), Kriebel's research
note \citep[Theorem~1 and \S\S2--4, pp.~1--4]{IVKriebelLocal}
gives a negative answer even without prescribing the tangent
dimension. In that proof the nonzero tangent class of the
quotient involution becomes trivial after an injection of test
rings, as in \citet[Proposition~6.1, p.~899]{IVByszewskiCornelissen}.
Every pro-representable recipient must therefore miss that
class. Kriebel proves injectivity of tangent restriction by
computing the invariant vector fields. For larger groups the
quotient functor itself can be pro-representable. The
corresponding class can then remain visible after every
injection. We will instead change the lift of the complementary
translations, keeping the subgroup fixed.

\begin{theorem}\label{ta:thm-fiber}
For the translation action and every nonzero proper \(W\)
as above, the answer to \eqref{ta:eq-question} is as follows.
\begin{enumerate}
\item In odd characteristic one can take \(F\) to be a smooth
formal space of dimension \(s\) with the stated tangent space.
After choices the map is projection from a product with a
one-dimensional formal disk.
\item In characteristic two no such factorization is smooth,
even allowing any functor \(F\) which preserves injections of
test rings. This includes \(h,s\ge3\), when both component
deformation functors are pro-representable.
\end{enumerate}
\end{theorem}

First fix the coordinate. For any lift write
\[
 y=\prod_{w\in W}w(z),\qquad X=1/y,\qquad
 L_W(x)=\prod_{w\in W}(x+w).
\]
Then \(R[[z]]^W=R[[y]]\)
\citep[Lemma~3.1, p.~7]{IVByszewskiLocal}. Indeed in the
residue field \(y\) has order \(|W|\) and generates the
invariant field as a Laurent series field, by degree. Intersect
with the power series ring. Across a small extension subtract
a series in \(y\) lifting the invariant series downstairs.
Its remainder has coefficients in the kernel, where the
residual calculation applies coefficientwise in a basis of
the kernel. In the residue field \(X=L_W(x)\), and a
complementary basis element \(u_i\) acts by translation through
\(\beta_i=L_W(u_i)\) on \(X\). The polynomial is additive
and its derivative is a unit. Over any of our rings this holds
for a finite additive subgroup with distinct reductions in
characteristic \(p\). Starting with \(L(T)=T\), adjoining a
new generator \(c\) replaces \(L\) by
\(L^p-L(c)^{p-1}L\). This proves both properties by induction.

\paragraph{Odd characteristic.}\label{ta:par-odd-quotient}
Use \eqref{ta:eq-normal}, so that \(x\) transforms by
\[
               x\oplus b=\frac{x+b}{1+dbx}.
\]
The rank of \(V\) is at least two, hence \(p=0,\ d^m=0\) in
the test ring of any lift. Put
\begin{equation}\label{ta:eq-log}
    \lambda_d(x)=\sum_{j=0}^{m-1}\frac{d^j x^{2j+1}}{2j+1}.
\end{equation}
Then \(\lambda_d(x\oplus b)=\lambda_d(x)+\lambda_d(b)\).
Indeed over the rationals the full series has derivative
\(1/(1-dx^2)\). The chain rule for \(x\oplus b\) gives the
same derivative, and evaluation at zero gives the integration
constant. Up to degree \(m-1\) in \(d\) all denominators
are prime to \(p\), so the identity specializes.
This polynomial change on the affine chart need not give
a change of coordinate on the disk at infinity. For example
the term \(dx^3/3\) contributes a pole to
\(1/\lambda_d(1/z)\) at first order for \(p\ge5\).

Let \(b_w\) be the coefficients for \(W\), and \(L\) the
additive polynomial for the subgroup of the
\(\lambda_d(b_w)\). Put \(q=|W|\). The norm has a useful
exact form
\begin{equation}\label{ta:eq-norm}
 X=\prod_{w\in W}\frac{x+b_w}{1+d b_w x}
   = L(\lambda_d(x)).
\end{equation}
For the numerator, \(L(\lambda_d(x))\) is monic of degree
\(q\), since \(\lambda_d(x)^p=x^p\). It vanishes at all
\(-b_w\), whose pairwise differences are units. For the
denominator, reverse this monic polynomial and substitute
\(dx\). Terms of degree \(p^j<q\) from positive powers of
Frobenius acquire a factor \(d^{q-p^j}=0\).
A term of degree \(2j+1\) from the linear term in \(L\)
already contains \(d^j\), so it acquires a total power
\(q-j-1\ge m\). This leaves only the constant one.

In particular induction gives translations through
\(L(\lambda_d(b_i))\) for \(i>h\). In the projective normal
form for \(Q\), keep the first coefficient equal to a fixed
lift of \(\beta_{h+1}\) instead of one, and call the square
parameter \(d_Q\). This just uses that first coefficient times
\(E_{d_Q}\) as the first trace-free part. Induction therefore
has \(d_Q=0\). Conversely \(d_Q=0\) forces \(p=0\) by the
order equation, even for cyclic \(Q\). The quotient data then
consist of translation coefficients up to a common principal
unit. On the subgroup side \(D_W^Q=D_W\). Indeed for every
subgroup lift any residual translation lifts to a commuting
matrix \(1+bE_d\). For fixedness this matrix need satisfy no
order equation.

We verify the prescribed tangent space. In the residue field
\(dy/dz=L_W'(x)y^2/z^2\) has order \(2q-2\). Thus
\(\Theta^W=y^2k[[y]]\partial_y\) inside \(\Theta^\sharp\),
since \(q\ge3\). A field \(f(y)\partial_y\) lifts uniquely
on Laurent series by separability, with coefficient
\(f(y)/(dy/dz)\), and this is regular exactly under the
stated condition. In the basis \(\partial_y,y\partial_y\)
of the quotient the pushforward by \(\beta\in L_W(V)\)
takes \((A,B)\) to \((A,B-2\beta A)\).
The cocycles have the form
\[
           \beta\longmapsto
           (a\beta,-a\beta^2+b(\beta)),
   \qquad b\in\operatorname{Hom}_{\mathbf F_p}(L_W(V),k).
\]
Indeed commutativity forces the first entry to be proportional
to \(\beta\), and subtraction of the indicated quadratic leaves
an additive second entry. Coboundaries remove precisely the
multiples of \(\beta\) from \(b\). This gives dimension \(s\).
Varying \(d_Q\) to first order gives the first direction,
by composing the perturbed map with the inverse residual map.
Indeed the extra displacement from \(d_Q\) is
\(\beta(1-\beta y)d_Q\). Varying translation coefficients
alone changes neither entry. The subgroup tangent map is
onto by \eqref{ta:eq-normal}, since all its parameters extend
over the dual numbers. Thus the zero map from the subgroup
and the indicated map from the quotient also give the tangent
compatibility of \citet[Corollary~4.3(ii), p.~13]{IVByszewskiLocal}.

Take \(F(R)=\mathfrak m^s\), using these tangent coordinates.
Map \(D_W\) to zero and \(D_Q\) to \((d_Q,0,\ldots,0)\).
This is a choice of recipient, with no assertion of uniqueness.
For a compatible pair the ring has characteristic \(p\).
Keep the normalized subgroup coefficients. Choose freely a
principal unit multiplying all the normalized quotient
coefficients. The equations
\[
        L(\lambda_d(b_i))=\text{the resulting coefficient},
        \qquad i>h ,
\]
now determine the \(b_i\) uniquely with prescribed residual
values \(u_i\), since the residual derivative is \(L_W'\ne0\).
The remaining coefficients are unconstrained in
Theorem~\ref{ta:thm-odd}. Conversely the common unit is
recovered from the first quotient coefficient before
normalization. This proves the product assertion, naturally
in \(R\).

\paragraph{Characteristic two.}\label{ta:par-two-quotient}
For the failure of smoothness it suffices to work on
\(k\)-algebras. First take \(R_1=k[\delta]/(\delta^2)\).
Every lift of \(V\) has representatives \(1+b_iE_d\) by
\eqref{ta:eq-pair} and \S\ref{ta:par-many}. On taking the
quotient by the first generator the coordinate is
\(y_1=z(z+d)/(z+1)\). Substituting
\(z\mapsto(z+db)/(1+bz)\) gives the matrix on \(y_1\)
\begin{equation}\label{ta:eq-char-two}
  \begin{pmatrix}
  1+db&d^2 b(b+1)\\ b(b+1)&1+db
  \end{pmatrix}
  \ \sim\ 1+\frac{b(b+1)}{1+db}E_{d^2}.
\end{equation}
Thus \(d^2=0\) leaves ordinary translations in the reciprocal
coordinate. Further quotients remain translations by
additivity of the subgroup polynomial. The successive norms
multiply to the norm for \(W\).

Now take the following lift \(\xi\) of the quotient action
on \(y\) over \(R_1\). On the complementary basis use
\[
                        1+\beta_iE_\delta .
\]
They commute and square to scalars. Each has constant term
\(\beta_i\delta\) in its substitution for \(y\). This
first-order coefficient at zero is invariant under strict
conjugacy. Indeed conjugating \(g\) by \(y+\delta f(y)\)
changes the perturbation by \(f(g(y))-g'(y)f(y)\) for
the residual \(g\), and \(g(0)=0,\ g'(0)=1\).
Consequently \(\xi\) cannot be induced by any lift over \(R_1\).

Pass along the injection
\[
    R_1\lhook\joinrel\longrightarrow R_2=k[e]/(e^3),
                          \qquad \delta\longmapsto e^2 .
\]
Over \(R_2\) take genuine translations on \(x\), leaving
\(W\) unchanged. For \(i>h\) choose a lift \(c_i\) of \(u_i\)
satisfying
\[
                  L_W(c_i)=\frac{\beta_i}{1+e\beta_i}.
\]
It exists by the unit derivative. The norm on \(x\) is
\(L_W(x)\), so the induced translations have precisely these
coefficients. In the coordinate \(y\), conjugating their
matrices by \(y\mapsto y+e\) gives
\[
 \begin{pmatrix}1&e\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\ b&1\end{pmatrix}
 \begin{pmatrix}1&e\\0&1\end{pmatrix}
 =
 \begin{pmatrix}1+eb&e^2b\\ b&1+eb\end{pmatrix}
 \sim 1+\beta_i E_{e^2},
 \qquad b=\frac{\beta_i}{1+e\beta_i}.
\]
Thus the pair consisting of the unchanged subgroup and
\(\xi\) is realized after the injection.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node at (0,1.8) {\(D_V\)};
\node at (6,1.8) {\(D_W^Q\times D_Q\)};
\node (a) at (0,1) {no preimage};
\node (b) at (6,1) {\((0,\xi)\)};
\node (c) at (0,-.45) {\(x\mapsto x+c_i\)};
\node (d) at (6,-.45) {\((0,\xi_{R_2})\)};
\node[anchor=east] at (-1.6,1) {\(R_1\)};
\node[anchor=east] at (-1.6,-.45) {\(R_2\)};
\draw[->,dashed] (a.east)--(b.west) node[midway,above] {\(\delta\ne0\)};
\draw[->] (b)--(d) node[midway,right] {\(\delta\mapsto e^2\)};
\draw[->] (c)--(d) node[midway,above] {shift \(y\) by \(e\)};
\end{tikzpicture}
\caption{Test for a compatibility condition in characteristic
two. The bottom pair is attained, so any equality in a
functor preserving injections also holds on the top pair.
The zero denotes the original subgroup action extended by
scalars. The \(c_i\) describe the complementary generators.}
\label{ta:fig-cubic}
\end{figure}

If the two components agree in \(F(R_2)\), they must already
agree in \(F(R_1)\) since \(F\) preserves injections.
Hence \((0,\xi)\) belongs to the fiber product over \(R_1\).
Smoothness for \(R_1\to k\) would lift the residual action
to a preimage, contrary to \eqref{ta:eq-char-two}.
This proves Theorem~\ref{ta:thm-fiber}. In particular one may
take \(k=V=\mathbf F_{64}\) and \(W=\mathbf F_8\).
Both component groups have rank three. Their pro-representability
follows from \S\ref{ta:par-many}, yet the obstruction persists.
Here \(D_W^Q=D_W\) since any residual translation lifts to
a matrix \(1+bE_a\) commuting with the normal form for \(W\).

Under the assumption that \(D_W,D_Q\) are pro-representable,
the complete obstruction space in
\citet[Theorem~3, p.~3040]{IVByszewskiReport} and
\citet[Theorem~4.9, p.~15]{IVByszewskiLocal} concerns lifting
over the \emph{product}. The existence of that obstruction
space does not imply it can be obtained by equating two maps
to a pro-representable functor.

\paragraph{The smallest pair over mixed characteristic.}
\label{ta:par-induction}
The two formulas of Theorem~\ref{ta:thm-two} also describe
both maps in Kriebel's example beyond the tangent space.
Let \(W=\langle1\rangle\) and use \eqref{ta:eq-pair}.
Restriction takes \(a\bmod 4\mathfrak m\) to the square
class of \(1+a\). It is surjective, so the fixed subfunctor
here is all of \(D_W\). Put \(c=2+au\).
Since \(y=zM_a(z)\) and \(z+M_a(z)=y-a\), the action of
the second involution on \(y\) is
\[
  \frac{(1-c)y+c(c+a)}{u(u-1)y+1+ua}.
\]
The displayed matrix squares to
\((1-2u-au^2)^2\,1\). After fixing the residual scaling of
the quotient coordinate, induction has constant square
class one over every test ring. The motion of the subgroup
and the motion of the quotient are therefore quite different
even for this one-parameter family.

\section{Two groups of translations on the same line}
\label{ta:sec-tree}

In the example over \(\mathbf F_5\) of
\S\ref{dv:sec-pairs}, all translations centralize the rotation,
and a finite group of slopes supplies the other normalizers. This distinction matters
when two such groups act on the same line. We will count the
parameters of the two actions with a common choice of coordinate,
then see which ones remain when we insist on the extra symmetries
of an Artin--Schreier--Mumford curve.

\subsection{Which normalizer enters the dimension?}
\label{ta:sec-vertex}

Use the functor of
\citet[\S6.5, p.~459 and \S8.3, pp.~464--466]{IVCornelissenKato}.
For a given embedding of a group into \(\mathrm{PGL}_2(K)\),
lift the homomorphism to a local Artinian \(K\)-algebra with
residue field \(K\), \emph{before} dividing by strict
conjugacy. Write \(h,t_{\rm tan}\) for the Krull and tangent
dimensions. The field \(K\) has characteristic \(p>0\).
The matrix calculations over such test rings use no perfection
assumption. Take a nonzero translation group \(V\subset K\)
of rank \(r\) over \(\mathbf F_p\).

The upper triangular group preserves the full group of
translations. To normalize \(V\), an affine map must also
have slope in
\[
        \{c\in K^\times:cV=V\} .
\]
This is finite, since we can test the image of any fixed
nonzero member of \(V\). Every normalizer fixes the unique
common fixed point. Thus the normalizer has dimension one,
as also follows from
\citet[Propositions~4.6--4.7, pp.~9--10]{IVFaberIrregular}.
This is the distinction needed in Lemma~8.3.4 of
\citet[p.~465]{IVCornelissenKato}. Infinitesimally one
centralizes each member, since the finite group is constant.
For odd \(p\) the commutant calculation of
Theorem~\ref{ta:thm-odd} leaves just translations. For
\(p=2,\ r\ge2\) the same follows from the two coefficients
compared in \S\ref{ta:par-many}. For one involution the
centralizer has tangent dimension two. Indeed commuting with
\(\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\)
up to scalar imposes just \(l=y\) on a displacement
\(\left(\begin{smallmatrix}l&x\\y&0\end{smallmatrix}\right)\).
The extra direction is akin to the infinitesimal shift
in \eqref{sg:eq-shift}. See also the centralizer of the
involution itself in Figure~\ref{sg:fig-tests}.

Here is the calculation of the local entries for their
Tables~2 and~3. The last two columns give dimensions after
strict conjugacy, taking the hull where necessary.
\begin{equation}\label{ta:eq-count}
\begin{array}{c|cc|cc}
     &h&t_{\rm tan}&h_{\rm alg}&t_{\rm alg}\\ \hline
 p\ge5 & r+1&r+2&r-1&r\\
 p=3   & r+1&r+1&r-1&r-1\\
 p=2,\ r\ge2 & r+1&r+1&r-1&r-1\\
 p=2,\ r=1   & 2&2&1&1
\end{array}
\end{equation}

Indeed normalize the first residual coefficient to one and
use the reciprocal chart \(z\). For odd \(p\), write the first
matrix as \(1+E\), with
\[
             E=\begin{pmatrix}l&(d-l^2)/b\\ b&-l\end{pmatrix},
      \qquad l,b-1,d\in\mathfrak m .
\]
The remaining matrices are \(1+b_iE\), with \(b_i\) free
lifts of \(u_i\). The only equation is \(d^m=0\),
\(m=(p-1)/2\), including when \(r=1\). Passing to the
frame \(e_1,Ee_1\) removes \(l,b-1\).
In characteristic two normalize the two equal diagonal
entries of each matrix to one. For different basis elements
the lower left entry of either product is the same unit,
so commutation holds before taking projective classes.
The ratios of upper right to lower left must coincide.
We have precisely
\[
              1+b_i E_d\quad (1\le i\le r)
\]
with \(d\) and \emph{all} the \(b_i-u_i\) free in
\(\mathfrak m\). Theorem~\ref{ta:thm-two} and
\S\ref{ta:par-many} give the quotient counts.

Thus for odd \(p\) the term \(3-\nu\) in (8.3.1) is two,
increasing each of the pure translation entries in Table~2
by one. At two and rank at least two the hull of the quotient
also has one more dimension than the corresponding entry of
Table~3. The resulting increments in Table~2 are two for
\(h\) and one for \(t_{\rm tan}\). For a single involution
the entries in Table~2 stand. In that case subtracting the
tangent dimension of the stabilizer gives the orbit tangent
rank, and the quotient by squares in
Theorem~\ref{ta:thm-two} explains why the hull keeps a
parameter. Neither amalgam in the two examples of
\citet[\S\S9.9.1--9.9.2, p.~30 of the authors' manuscript]{IVCornelissenKato}
has a pure translation vertex or edge for \(p\ge5\).
These changes alone leave those computations untouched.

\subsection{The segment for an Artin--Schreier--Mumford group}
\label{ta:sec-segment}

Cornelissen, Kato and Kontogeorgis study the passage from the
parameter of a discontinuous group to that of a curve
\((x^q-x)(y^q-y)=\lambda\)
\citep[\S\S4--5, pp.~5--7 of the Kyoto manuscript]{IVCKKParameters}.
In their construction take \(q=p^r>2\), \(K=\mathbf F_q((t))\).
Use the two groups \(E,E'\) given by
\begin{equation}\label{ta:eq-roots}
 U(u)=\begin{pmatrix}1&u\\0&1\end{pmatrix},\qquad
 L(v/t)=\begin{pmatrix}1&0\\v/t&1\end{pmatrix},
 \qquad u,v\in\mathbf F_q .
\end{equation}
First consider just \(N_1=\langle E,E'\rangle\).
The larger group \(N\) also contains the maps \(x\mapsto cx\)
for \(c\in\mathbf F_q^\times\) and \(\tau:x\mapsto t/x\).
How much of the deformation of \(N_1\) extends to \(N\)?

\begin{proposition}\label{ta:prop-segment}
For lifts of the given homomorphisms modulo strict projective
conjugacy, the representing ring of \(N_1\) is
\[
 \begin{cases}
 K[[Z_1,\ldots,Z_{2r-1},d,e]]/(d^m,e^m),
               & p\text{ odd},\quad m=(p-1)/2,\\
 K[[Z_1,\ldots,Z_{2r-1}]],&p=2 .
 \end{cases}
\]
For \(q>3\) the lifts extending to \(N\) are exactly the
one-parameter family obtained by varying \(t\) in
\eqref{ta:eq-roots}. Each has a unique extension up to
strict conjugacy.
\end{proposition}

\begin{proof}
We first locate the segment of the tree, to identify which
local dimensions to use. For the free product description
compare \citet[\S\S8--9, pp.~24--25 of the preprint]{IVCKKGroups}
and \citet[\S4, diagram~(2)]{IVCKKParameters}.
Here only the two explicit groups are needed. For the separate
question of automorphism bounds see the authors' correction
\citep{IVCKKCorrection} and
\citet[\S3, pp.~125--126]{IVVoskuilPut}.
Write \(\mathcal O=\mathbf F_q[[t]]\). In the Bruhat--Tits
tree take the neighboring lattice classes
\[
       P=[\mathcal O e_1+\mathcal O e_2],\qquad
       P'=[\mathcal O t e_1+\mathcal O e_2].
\]
The first group fixes \(P\), the second fixes \(P'\).
The directions at a vertex are the lines in its lattice
modulo \(t\) \citep[\S7.1, p.~23 of the authors' manuscript]{IVCornelissenKato}.
At \(P\), the direction to \(P'\) is represented by \(e_2\).
At \(P'\), the direction to \(P\) is represented by \(te_1\).
Each has trivial stabilizer in the indicated vertex group.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[very thick] (0,0)--(3.2,0);
\foreach \h in {-1.05,0,1.05} {
  \draw (0,0)--(-1.5,\h) (3.2,0)--(4.7,\h);
  \fill (-1.5,\h) circle (1.3pt) (4.7,\h) circle (1.3pt);
}
\fill (0,0) circle (2pt) (3.2,0) circle (2pt);
\node[above] at (0,0.12) {\(P\)};
\node[above] at (3.2,0.12) {\(P'\)};
\node[below] at (0,-.12) {\(E\)};
\node[below] at (3.2,-.12) {\(E'\)};
\node[above] at (1.6,0) {\(1\)};
\node[above] at (-1.5,1.1) {\(U(u)P'\)};
\node[above] at (4.7,1.1) {\(L(v/t)P\)};
\end{tikzpicture}
\caption{Two stars in the invariant tree for \(q=4\).
The heavy segment represents the quotient by \(N_1\).
Each fan shows the three other directions in its orbit,
indexed by nonzero field elements. The labels below the
vertices and above the segment give their stabilizers.
The extra involution \(\tau\) exchanges the ends.}
\label{ta:fig-segment}
\end{figure}

Indeed the coset tree of the abstract free product has an
edge for each word \(g\), between \(gE\) and \(gE'\).
It is a tree by reduction of words. Sending those edges to
\(g[P,P']\) gives a locally injective map by the direction
calculation, hence an embedding since a reduced path in a tree
cannot return. Thus \(N_1=E*E'\) faithfully, the edge
stabilizer is trivial and the group is discrete, as the
pointwise stabilizer of the segment in the ambient group is
open. The entire image is the minimal tree. In fact the
successive translates of the segment along a repeated product
of two nonidentity letters from opposite factors form a line,
whose ends are limit points. Every edge is a translate of
the original one. Conversely the orbit of \(P\) stays in this
tree. The kernel of \(N_1\to E\times E'\) acts freely on it.
The quotient has \(2q\) vertices and \(q^2\) edges, so its
free rank is \((q-1)^2\).

Now lift the factors independently and choose an ordered
\(\mathbf F_p\)-basis of \(\mathbf F_q\) starting with one.
In odd characteristic write \(1+A,1+B\) for the trace-two
lifts of \(U(1),L(1/t)\), respectively. We have
\(A^2=d1,\ B^2=e1\), with \(d^m=e^m=0\).
The other generators in each factor have \(r-1\) free
coefficients as in \eqref{ta:eq-count}. The strict frame
\(Ae_2,e_2\) puts
\[
          A=\begin{pmatrix}0&1\\d&0\end{pmatrix}.
\]
The remaining strict projectivities have the form \(1+cA\),
\(c\in\mathfrak m\). Conjugating \(B\) by this matrix changes
its upper left entry with residual derivative \(1/t\).
Consequently a unique \(c\) puts that entry at zero.
Then \(B\) has lower left entry an arbitrary lift of \(1/t\),
and upper right entry \(e\) divided by that lift.
This proves the assertion in odd characteristic.

At two, \(r\ge2\). Use the equal-diagonal forms of
\S\ref{ta:sec-vertex}, transposing for the upper group.
Fix the first two upper coefficients in \(E\) and the
first lower coefficient in \(E'\) at their residual values.
There is exactly one strict conjugacy doing this.
Indeed the infinitesimal matrix with rows \((l,x),(y,0)\)
changes the indicated upper coefficients \(b\) by
\(lb+yb^2\) and the lower coefficient \(c\) by \(lc+xc^2\),
after restoring the diagonal entries to one. The two
distinct nonzero values of \(b\) determine \(l,y\), then
\(c\ne0\) determines \(x\). This solves each successive
lifting step uniquely. The two ratios and the \(2r-3\)
remaining entries give \(2r-1\) free parameters.

Finally adjoin the extra symmetries. The slopes stabilize
the segment pointwise, and \(\tau\) exchanges its ends.
They normalize \(N_1\), and their dihedral group meets it
trivially by the edge calculation. Thus only the semidirect
product relations have to be imposed. For \(q>3\) choose a
generator \(\mu\) of \(\mathbf F_q^\times\).
A strict frame diagonalizes its lift, since the residual
eigenvalues are distinct, and the ratio stays \(\mu\)
by the simple root equation. In odd characteristic the
argument of \S\ref{ta:par-multiplier} forces \(E\) to act
by translations in this frame. Indeed its first trace-free
part has to be an eigenvector of conjugation of eigenvalue
\(\mu\), leaving only the upper right entry. At two, the
common ratio of lower to upper entries in \(E\) is multiplied
by \(\mu^{-2}\), hence is zero. In either case diagonal
scaling fixes the upper coefficient of \(U(1)\) at one,
so all the others are fixed by the slope action.
The lift of \(\tau\) must exchange the two eigenlines,
and therefore has the form \(x\mapsto T/x\) for a unique
lift \(T\) of \(t\). This determines \(E'\) and satisfies
all the relations. A strict conjugacy between
two such restrictions must centralize the upper translations,
so is itself an upper translation by some \(w\).
In odd characteristic the diagonal entries of the second
generator, with trace normalized, force \(w=0\).
At two its lower coefficient after conjugation and diagonal
normalization is \(v/(T+vw)\). Equality with \(v/T'\)
for every \(v\ne0\) forces \(w=0\) again since there are
at least two such values. Hence \(T'=T\).
\end{proof}

For this segment the two vertex contributions in
\eqref{ta:eq-count} add, and strict conjugacy removes three
parameters. The edge imposes no relation. Thus both dimensions
in \citet[Theorem~8.4, p.~465]{IVCornelissenKato} can here be
computed directly, including the two extra tangent directions
when \(p\ge5\). No independence of edge conditions in more
general graphs is required. For the larger group the single
parameter agrees with the calculation for the extra symmetries
in their Artin--Schreier--Mumford example for \(p\ge5\).
Throughout we have calculated with marked homomorphisms.
Passing to images alone changes the question.

\subsection{The same tangent count on the curve}
\label{ta:sec-differentials}

There is a way to see the two vertex contributions on the
curve itself. Take \(k\) algebraically closed of characteristic
\(p\), and finite additive subgroups \(A,B\subset k\) of the
same order \(q=p^r>2\). Write \(L_A,L_B\) for the monic
additive polynomials with these kernels. Consider
\begin{equation}\label{ta:eq-curve}
              X:\quad L_A(x)L_B(y)=\lambda,\qquad
              \lambda\in k^\times,\qquad G=A\times B .
\end{equation}
The group acts by translation in the two coordinates.
For \(A=B=\mathbf F_q\) this is the model of
\citet[\S5, (3)]{IVCKKParameters}. For the more general
equations and the question of the full automorphism group
see \citet[(3) and Theorems~1.1--1.2, pp.~1--2]{IVMontanucciZini}
in odd characteristic and
\citet[Theorems~1--2, p.~2 of the preprint]{IVFukasawa}.
In the standard case compare the two sets of branches in
the plane model of \citet[\S2, p.~2]{IVKorchmarosMontanucci}
and the embedding \([x:y:1:xy]\) in
\citet[p.~2]{IVFukasawaLines}, the Segre map in product
coordinates. The plus sign in \(x^q+x\) is obtained by
scaling by a nonzero root, with the corresponding rescaling
of the constant. We use only the displayed translation action.

To see the tangent space by Serre duality we need the
\emph{coinvariants} of quadratic differentials
\citep[p.~1]{IVKontogeorgisTangent}.
Köck and Kontogeorgis compute their dimension for weakly
ramified \(p\)-group covers by allowing controlled poles and
studying the principal parts
\citep[Theorem~3.1, pp.~1023--1024]{IVKockKontogeorgis}.
For the Artin--Schreier--Mumford curve with \(q=p\) odd,
Kontogeorgis and Stergiopoulou give the modules for higher
differentials by following these pole terms through projective
covers \citep[Theorem~5 and \S5, pp.~3, 19--22]{IVPolydifferentials}.
In the product model a division of polynomials gives the
modules for all \(q\).

Let \(P_j(A)\) be the polynomials of degree at most \(j\)
in \(x\) under \(A\), zero for \(j<0\), and likewise in \(y\)
for \(B\). Use pullback by translations throughout.
Then \(P_{q-1}(A)=k[A]\) as modules by evaluation on \(A\).
Write \(\boxtimes\) for the external tensor product.

\begin{proposition}\label{ta:prop-forms}
For \(n\ge1\) set \(D=n(q-2)\) and write
\(D+1=jq+b\), \(0\le b<q\). In degree one
\[
 H^0(X,\omega_X)=P_{q-2}(A)\boxtimes P_{q-2}(B).
\]
For \(n\ge2\) one has \(j\ge1\) and
\begin{equation}\label{ta:eq-modules}
\begin{aligned}
 H^0(X,\omega_X^{\otimes n})
   \simeq{}& k[G]^{\,2j-1}\\
   &{}\oplus\big(P_{b-1}(A)\boxtimes k[B]\big)
        \oplus\big(k[A]\boxtimes P_{b-1}(B)\big).
\end{aligned}
\end{equation}
In particular the tangent dimension for the \(G\)-action is
\(2r+1\) if \(p\ge5\), and \(2r-1\) if \(p=2,3\).
\end{proposition}

\begin{proof}
Close up in \(\mathbf P^1\times\mathbf P^1\).
The partial derivatives are units on the affine curve
because the two additive polynomials are separable and their
product is constant and nonzero there. Over \(x=\infty\)
the roots of \(L_B\) are simple, and similarly over
\(y=\infty\). The corner is absent. This smooth divisor of
type \((q,q)\) is connected by the restriction sequence for
constants. Its genus is \((q-1)^2\) by adjunction.
The quotient coordinate \(L_A(x)\) gives a rational quotient
with two branch points, each with inertia of order \(q\).
Indeed the affine fibers are free orbits and the local
parameter at an infinite coordinate is its reciprocal, with
the action at the start of \S\ref{ta:sec-disk}.

Adjunction gives \(\omega_X=\mathcal O_X(q-2,q-2)\)
equivariantly. On the chart the residue description uses
\(dx\wedge dy/(L_A L_B-\lambda)\), invariant under both
groups. Restriction gives the cokernel of
\[
 P_{D-q}(A)\boxtimes P_{D-q}(B)
    \xrightarrow{\ L_A L_B-\lambda\ }
 P_D(A)\boxtimes P_D(B).
\]
Indeed \(H^1(\mathcal O(D-q,D-q))=0\) on the product by
the cohomology of the line, for either sign of \(D-q\).
This gives degree one immediately.

For \(n\ge2\) divide by \(L_A\) and \(L_B\), so
\(P_D(A)=k[A]\oplus L_A P_{D-q}(A)\) and similarly for \(B\).
Projection of the relation onto the product of the two
second summands is an isomorphism. After division there it
is \(1-\lambda\,Q_A\otimes Q_B\), where \(Q_A,Q_B\) take
the respective polynomial quotients on the smaller spaces.
They lower degree, so the inverse is a finite sum. All these
operations commute with translations. The cokernel therefore
consists of the three remaining summands. Repeated division
gives \(P_{D-q}(A)=k[A]^{j-1}\oplus P_{b-1}(A)\),
proving \eqref{ta:eq-modules}.

For \(n=2\), \(j=1\) and \(b=q-3\).
The tangent space of the equivariant problem is
\(H^1(X,T_X)^G\). Indeed the equivariant cohomology of
\citet[Proposition~3.2.1, p.~7 of the preprint]{IVBertinMezard}
reduces to this group since \(H^0(X,T_X)=0\).
Its dual is \(H^0(X,\omega_X^{\otimes2})_G\).
The regular summand gives one dimension.
For the first additional summand we need
\(P_{q-4}(A)_A^\vee\). Evaluation and summation of products
on \(A\) identify it with
\[
                  (P_{q-1}(A)/P_2(A))^A .
\]
Indeed the annihilator of \(P_{q-4}\) is \(P_2\), since
summing a polynomial of degree at most \(q-2\) on \(A\)
gives zero by interpolation with the constant derivative
\(L_A'\), and the dimensions agree.

A monomial \(x^i,\ 3\le i<q\), survives in this invariant
space exactly when the highest proper power of \(x\) in
\((x+u)^i\) with nonzero coefficient has exponent at most
two. There is no cancellation between different \(i\) since
the coefficients as polynomials in \(u\) have degree less
than \(q\) and are tested at \(q\) points. By the base-\(p\)
expansion the highest such exponent is
\(i-p^{v_p(i)}\). Consequently the list consists of \(3\)
when \(3<q\), together with all powers of \(p\) in the range,
counted once. This gives \(r\) dimensions for \(p\ge5\)
and \(r-1\) otherwise. The second summand contributes the
same number.
\end{proof}

The dimension is precisely Theorem~3.1 of
\citet[p.~1023]{IVKockKontogeorgis} for two inertia groups
of rank \(r\) on a rational quotient. For the standard curve
it agrees with Proposition~\ref{ta:prop-segment}. The
calculation exhibits the separate spaces of polynomials
giving this count, without asserting a canonical matching
of their bases with the matrix parameters.

For \(q=p\) odd, a generator minus one lowers degree by
exactly one on nonconstant polynomials of degree less than
\(p\). Thus \(P_{b-1}\) is a single block of length \(b\)
when \(b>0\). Put \(a=(2n-1)\bmod p\) in the range
\(0,\ldots,p-1\). Then \(j=n-\lceil(2n-1)/p\rceil\).
When \(a>0\) we get the two blocks of length \(p-a\)
induced from the two factors, as in Theorem~5(2) of
\citet[p.~3]{IVPolydifferentials}. At \(a=0\) the last
two summands must be omitted in the preprint display, and the
corresponding short blocks omitted in part~(1).
Here \(b=0\), and a quotient by the \(p\)-th power of a
generator minus one would count a whole free block again.
This gives their projectivity conclusion in Corollary~36
with the multiplicity fixed by dimension. The comparison
is specific to version~3 of the preprint. The same authors'
article on Subrao curves \citep{IVSubrao2026} is a separate
reference. For example
\(p=3,n=2\) gives just one regular module of dimension nine.

\subsection{Which parameters give conjugate images?}
\label{ta:sec-conjugacy-field}

In \citet[Theorem~9.4 and Corollary~9.6, pp.~13--15 of the
Kyoto manuscript]{IVCKKParameters}, the condition for two
groups \(N_1(t)\) to be conjugate for \(0<|t|<1\) is that
the ratio of parameters be in \(\mathbf F_q^\times\).
After Corollary~9.6 the authors ask about an algebraic proof
and the scope over arbitrary fields. Their proof of
Theorem~9.4 credits Andreas Schweizer for using traces to get
an affine relation between the two inverse parameters.
Taking two traces with opposite signs in the parameter will
remove the constant term.

Here let \(K\) be any field containing \(\mathbf F_q\),
including \(q=2\), and set
\[
          H(a)=\langle U(u), L(av):u,v\in\mathbf F_q\rangle
                =N_1(1/a),\qquad a\in K^\times,
\]
with \(U,L\) as in \eqref{ta:eq-roots}. We compare the
subgroups of \(\mathrm{PGL}_2(K)\), with no marking.

\begin{theorem}\label{ta:thm-images}
If \(a\) is transcendental over the finite field,
\(H(a)\) and \(H(b)\) are conjugate if and only if
\(a/b\in\mathbf F_q^\times\). In this case they coincide.

If \(a\) is algebraic, put \(k_a=\mathbf F_q(a)\).
\begin{enumerate}
\item For \(q>2\) one has \(H(a)=\mathrm{PSL}_2(k_a)\),
except when \(q=3,\ a^2=-1\), in which case \(H(a)\simeq A_5\).
Thus the field and this exception classify
the conjugacy class.
\item For \(q=2\) the group is dihedral of order \(2d\),
where \(d\) is the order of either root of \(X^2+aX+1\).
Here \(d\) alone classifies the conjugacy class.
\end{enumerate}
\end{theorem}

\begin{proof}
A cyclically reduced word using both factors has the form,
up to cycling,
\[
                 \prod_{i=1}^{l} U(u_i)L(av_i)
             \qquad(u_i v_i\ne0).
\]
Its determinant-one trace has degree exactly \(l\) in \(a\).
Indeed the coefficient matrices of \(a\) in the factors are
\((u_i,1)^{\rm t}(v_i,0)\), and the trace of their product
is \(\prod_i u_i v_i\). Words in a single factor have trace
two. These trace tests allow for the sign of a lift.
In particular \(H(a)\) is a free product when \(a\) is
transcendental and finite when \(a\) is algebraic.

In the transcendental case, conjugacy gives
\(2+a\in\mathbf F_q[b]\) and \(2+b\in\mathbf F_q[a]\),
by taking lifts of determinant one on both sides. Thus
\(a=\alpha b+\beta\) with \(\alpha\ne0\) in \(\mathbf F_q\)
and \(\beta\in\mathbf F_q\). Now the images of both products
\(U(1)L(\pm a)\) have trace of degree one in \(b\).
They must have \(l=1\), hence constant term two up to sign.
Thus \(2+\beta\) and \(2-\beta\) both belong to
\(\{2,-2\}\). This forces \(\beta=0\) in every characteristic.
Conversely scaling \(a\) by a member of \(\mathbf F_q^\times\)
merely permutes the lower translations. This proves the
analytic criterion as well, since every nonzero element
algebraic over a finite field has absolute value one.

For the finite case use the classification of
\citet[Theorems~A and B, pp.~3--4, \S\S6 and~10]{IVFaberIrregular}.
For comparison, the method of \citet{IVMacbeathGenerators}
for a pair of generators, as described by
\citet[p.~88]{IVTorstensson}, uses the traces of the pair
and of their product.
Here we can keep all the generators and use the field generated
over \(\mathbf F_p\) by the projective invariants
\((\operatorname{tr}g)^2/\det g\). For \(H(a)\) this field
is \(k_a\). Indeed the differences
\((2+ua)^2-(2-ua)^2=8ua\) give all \(ua\) for odd \(p\),
and at two we can take square roots in the finite field.
Using the same products with \(a=1\) and all coefficients
in a finite field shows that its full projective special
or general linear group has that field of invariants.

Suppose \(q>2\). There is no common fixed point even over
an algebraic closure, and in characteristic two the subgroup
of order \(q\) excludes a dihedral group with odd rotation
order. Thus the group is of projective linear type or, in
characteristic three, possibly \(A_5\). In the former case
the preceding invariant identifies the field. The inclusion
\(H(a)\subset\mathrm{PSL}_2(k_a)\) and comparison of orders
give equality.

In the latter case \(q=3\) since the Sylow three group has
order three. We have \(a\notin\mathbf F_3\) by order.
Neither trace \(2\pm a\) belongs to \(\mathbf F_3\), so
neither product has order one, two or three. They must have
order five. By \citet[Lemma~3.3, p.~6]{IVFaberIrregular}
their squared traces are roots of \(T^2+1\).
They are distinct, so their sum gives \(a^2=-1\).
Conversely an \(A_5\) exists over \(\mathbf F_9\) by
Theorem~A(5) there. It is generated by \((123),(345)\):
their product has order five and a proper subgroup of order
divisible by fifteen would have index at most four, excluded
by simplicity. Their fixed points on the line are rational
and distinct, since two unipotents fixing the same point
commute. Move the points to infinity and zero and normalize
the first translation to one. The group now has the form
\(H(a)\), so one of the two roots works, hence both do by
scaling.

Finally at \(q=2\) the generators are involutions and their
product has determinant one and trace \(a\ne0\). Its roots
are distinct with odd order \(d\), so their ratio has that
same order. The group is dihedral. Both generators have
trivial determinant square class. The injectivity in
\citet[Theorem~B(4), pp.~3--4, proof p.~29]{IVFaberIrregular}
therefore gives conjugacy for equal \(d\), also over \(K\)
itself.
\end{proof}

For example, over \(\mathbf F_{25}\) take \(q=5\),
\(a^2=2,\ b=a+1\). These generate the same field and
\(H(a)=H(b)\), although their ratio is outside \(\mathbf F_5\).
The passage to a finite image has lost the degree of the
trace as a polynomial. In the transcendental case the degree records half the
cyclically reduced length for any word using both factors.

The finite checks in \path{verify_translations.py} test the
orbit and norm calculations on small rings, the action of the
two groups on polynomials and the specialization of
\eqref{ta:eq-roots} over finite fields.
\section{Resolution maps and the degree of an alteration}
\label{rsc:resolution-scope}

A reused printed leaf in cote~84 places resolution of singularities
beside the standard conjectures among the central questions of
algebraic geometry
\citep[scan~129, reused printed page~467]{GrothCote84}.
For its companion question on cycles see
\S\S\ref{fcp:sec-projectors}--\ref{fcp:sec-abelian-positivity}.
The two questions appear together in the final lines
\citep[D08]{IVP84135}, \citep[CL-SA02-050 and MP-SA02-20]{IVD80134}.
The leaf does not specify a base scheme or an embedded-resolution
statement. We place that question through actual morphisms.

For a fixed integral variety \(X\), consider proper birational maps
\(\pi:Y\to X\) with \(Y\) integral and regular, and, when specified, the inverse
isomorphism over \(X_{\mathrm{reg}}\). Forgetting that inverse
and retaining \(\pi\) gives a regular alteration of generic degree
one. It is the identity on morphisms over \(X\). The field map
\[
\pi^*:k(X)\longrightarrow k(Y)
\]
is an isomorphism, so its degree is one; dominance and properness
supply the other alteration conditions. Conversely, a dominant
generically finite map of integral varieties of generic degree one
has this same function-field isomorphism. It is birational:
on affine neighborhoods of the generic points write
\(A\subset B\subset k(X)\), where \(B\) is finitely generated over
\(A\). Clearing the denominators of finitely many generators gives
a nonzero \(a\in A\) with \(B_a=A_a\). The two identities of this
ring give inverse morphisms of the corresponding dense opens.
The additional inverse over the entire regular locus is part of
the stronger specified data.

For comparison, de Jong proves the existence of a regular alteration,
with a regular projective compactification and a prescribed strict
normal crossings boundary, for a variety over any field
\citep[Theorem~4.1 and Remark~4.2, p.~66]{DeJongAlterations1996C7}.
The alteration can be generically étale over a perfect field.
An alteration of larger degree carries a precise remaining
function-field extension. For every integer \(n\ge2\), the map
\[
f_n:\mathbb P^1_k\longrightarrow\mathbb P^1_k,\qquad
[X:Y]\longmapsto[X^n:Y^n]
\]
has regular source and is finite and surjective. On the two
standard affine charts its ring map is \(k[t]\to k[u]\),
\(t\mapsto u^n\), and \(k[u]\) is free with basis
\(1,u,\ldots,u^{n-1}\). The inverse to the associated free-module
map groups the coefficients of a polynomial in \(u\) by their
exponents modulo \(n\). This proves finiteness; the injective
integral ring maps give surjectivity by lying over
\citep[Tag~00GQ]{Stacks}, and the same finite charts glue to \(f_n\).
Its function-field degree is exactly \(n\). Indeed, clearing
denominators in a linear relation among
\(1,u,\ldots,u^{n-1}\) over \(k(u^n)\) again separates exponents
modulo \(n\), while \(u^n=t\) gives spanning. Thus the exact
field map of \(f_n\) is not an isomorphism, so this particular
alteration is not birational.

Cossart and Piltant's theorem gives a proper birational map
\(Y\to X\), with regular \(Y\), an isomorphism over
\(X_{\mathrm{reg}}\), and strict normal crossings exceptional
divisor, for every reduced separated quasi-excellent Noetherian
scheme of dimension at most three. It includes all characteristics,
and allows projectivity above each member of a specified finite
affine cover
\citep[Theorem~1.1]{CossartPiltantResolution2019C7}.
Taking an integral separated finite-type scheme over a perfect field in this
theorem gives the preceding regular-resolution diagram in
dimensions at most three, with the same map and its same inverse
over the regular locus.

\subsection*{The December resolution development}
\label{rsc:resolution-december}

The anonymous Lean development released on 6~December~2026 supplies
the following larger scope: for every perfect field \(k\) of
positive characteristic and every integral separated finite-type
\(k\)-scheme \(X\), it gives an integral \(Y\), a proper map
\(\pi:Y\to X\), and a nonempty open \(U\subset X\), such that
\[
\begin{gathered}
\mathcal O_{Y,y}\text{ is regular for every }y\in Y,\qquad
\pi^{-1}U\xrightarrow{\ \pi\ }U\text{ is an isomorphism},\\
x\in U\quad\Longleftrightarrow\quad
\mathcal O_{X,x}\text{ is regular}.
\end{gathered}
\]
This is the exported theorem
\texttt{Desingularization.\allowbreak{}resolution\allowbreak{}Over\allowbreak{}Perfect\allowbreak{}Field}, with its
statement \texttt{Resolution\allowbreak{}Over\allowbreak{}Perfect\allowbreak{}Field}
\citep{AnonymousResolutionDecember2026C7,ivResolutionSource}.
In the statement file, lines~14--20 drop the infinitude
assumption of lines~6--12. The proof in
\texttt{Semistable\allowbreak{}Reduction/\allowbreak{}Local\allowbreak{}Refinement/\allowbreak{}Resolution\allowbreak{}Over\allowbreak{}Perfect\allowbreak{}Fields.\allowbreak{}lean},
lines~105--117 and 134--137, takes the underlying resolution of a
log resolution. It retains the equivalence defining \(U\).
Bhatt and Kollár report compiling the development. They identify
the sender as anonymous and the accompanying expositions as
model-generated. The comparison here uses the exported statement.
We have not repeated the compilation.

Here is the exact comparison with a smooth birational resolution.
The composite \(Y\to X\to\operatorname{Spec}k\) has finite type,
since a proper morphism has finite type. Over a perfect field
regularity of its local rings gives smoothness
\citep[Tag~0B8X, Lemma~33.25.8]{Stacks}.
The open \(U\) is dense because \(X\) is integral and \(U\ne\varnothing\).
Its inverse image is nonempty, by the displayed isomorphism,
and is dense because \(Y\) is integral. That same isomorphism,
with its inverse, identifies the dense opens over \(X\);
it is the birational comparison, and the isomorphism
extends over the full regular locus \(U\). The source's
comparison declaration
\texttt{Formal\allowbreak{}Conjectures\allowbreak{}Resolution.\allowbreak{}resolution\_\allowbreak{}of\_\allowbreak{}singularities}
implements this conversion for the stated perfect-field scope
\citep[verification file, lines~63--73]{ivResolutionSource}.
Its conclusion keeps the dense opens. The control over the
whole regular locus comes from the stronger input.

\paragraph{Which locus does a boundary preserve?}
A different formulation, in the mathematical companion to
the Lean development \citep[Theorem~215.1(ii), p.~2419,
steps~8--11, pp.~2427--2429]{IVStrictResolution},
starts with a reduced Noetherian quasi-excellent scheme \(X\).
Take a nowhere dense closed set \(B\) containing its singular
locus. Let \(G\) be the locus of regular points where the
components of \(B\) through the point are cut out by distinct
members of one regular system of parameters. The theorem
requires \([\kappa(x):\kappa(x)^p]<\infty\) at points
\(x\in B\setminus G\) of residue characteristic \(p>0\).
It gives a blowup with regular source and strict normal
crossings reduced inverse image of \(B\), isomorphic over \(G\).
The authors distinguish this field hypothesis from the one
on all of \(B\) in the formal statement.

For a variety over a perfect field of characteristic \(p>0\)
every residue field \(K\) satisfies the stronger requirement.
Indeed choose finitely many field generators
\(u_1,\dots,u_m\) over the ground field. Since \(K^p\)
contains that field and each \(u_i^p\), the tower adjoining
the \(u_i\) to \(K^p\) has degree at most \(p^m\).
Taking \(B\) to be the singular locus makes \(G=X_{\mathrm{reg}}\).
For a larger boundary, even a regular point can leave \(G\)
if its boundary branches fail to meet transversely.
This explains the choice of open in the two formulations.
The preceding argument uses the exported perfect-field
statement and needs no strengthening of the boundary theorem.

The earlier August manuscript of Tian proposes strong embedded
resolution by permissible blowups over perfect fields
\citep[abstract and program statement]{TianResolutionProgram2026C7}.
An embedded resolution must also control the placement
of the strict transform in the modified ambient space.
The displayed conditions on \(Y\) and \(U\) alone give no
such ambient statement.
The regular-resolution diagram above follows from the December
source at its displayed scope.

\section{The spectrum of the triple quadratic product}
\label{qsd:sec-triple-spectrum}

Grothendieck's universal triple cover has a surjective structural
map even where flatness fails
\citep[scan~122, folio~121]{GrothCote84}.
We prove this using the explicit tensor comparison of
Proposition~\ref{tqp:prop-triple-invariants}. Its kernel has square
zero; the lying-over theorem then supplies the points of the spectrum.
This combines the quadratic-product calculation with the integral
extension argument of the Stacks Project, Tag~00GQ.

\begin{proposition}[A finite surjection with a square-zero kernel]
\label{qsd:prop-finite-surjection}
For three locally free quadratic algebras \(A_i\) over a scheme \(S\),
let \(B=A_1\otimes A_2\otimes A_3\) and let \(B_0\) be their
quadratic product, with tensor comparison \(\tau:B_0\to B\).
Then
\[
(\ker\tau)^2=0,\qquad
\operatorname{Spec}_S B\longrightarrow\operatorname{Spec}_S B_0
\]
is finite and remains surjective after every base change.
It need not be flat. In particular, over \(\mathbb F_2\), taking
\(A_i=\mathbb F_2[u_i]/(u_i^2)\) gives a nonflat instance.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{qsd:proof-finite-surjection}
We use the local coordinates \(T,C,W,I\) of
Proposition~\ref{tqp:prop-triple-invariants}; the coordinate changes
and the inverse maps there identify these local maps on overlaps.
Their kernel is
\(\operatorname{Ann}_R(I)W\), where
\[
I=(4,2t_1,2t_2,2t_3,t_1t_2,t_1t_3,t_2t_3),\qquad
W^2=TW-C.
\]
Every coefficient of \(T\) and \(C\) lies in \(I\):
\(T=t_1t_2t_3\) is a multiple of \(t_1t_2\), the three positive
terms of \(C\) are multiples of a \(t_it_j\), its three negative
terms are multiples of \(4\), and its last term is a multiple of
\(16\). Hence \(bT=bC=0\) for \(b\in\operatorname{Ann}_R(I)\).
For two kernel elements we therefore have
\[
(bW)(cW)=bc(TW-C)=0.
\]
The product of two local sections of the kernel is zero on this
cover, so it is zero globally.

The eight standard tensor monomials generate \(B\) over \(R\).
The same monomials generate it over \(B_0\), since the latter's
scalar action extends the \(R\)-action. Thus \(B\) is finite over
\(B_0\). Passing to its image gives the injective integral map
\[
B_0/\ker\tau\longrightarrow B.
\]
The induced map of spectra is surjective by lying over
\citep[Tag~00GQ, Lemma~10.36.17]{Stacks}.
Every prime of \(B_0\) contains \(\ker\tau\), because that ideal
has square zero. The quotient map therefore identifies
\(\operatorname{Spec}(B_0/\ker\tau)\) with
\(\operatorname{Spec}(B_0)\), with inverse
\(\mathfrak p\mapsto\mathfrak p/\ker\tau\).
This proves surjectivity of the displayed finite morphism.

We specify the base-change assertion at its full scheme scope.
For a ring map \(B_0\to D\) and a prime \(\mathfrak p\) of \(D\),
let \(\mathfrak q\) be its contraction to \(B_0\). The fiber algebra is
\[
(B\otimes_{B_0}D)\otimes_D\kappa(\mathfrak p)
\simeq
(B\otimes_{B_0}\kappa(\mathfrak q))
 \otimes_{\kappa(\mathfrak q)}\kappa(\mathfrak p).
\]
The isomorphism sends
\((b\otimes d)\otimes c\) to \((b\otimes1)\otimes\bar d c\).
Its inverse sends \((b\otimes a)\otimes c\) to
\((b\otimes1)\otimes\bar a c\), where the bars denote the
residue-field maps. Tensor balancing verifies both composites.
Lying over makes the first factor a nonzero finite-dimensional
\(\kappa(\mathfrak q)\)-algebra. A vector-space basis remains a
basis after the field extension, so the displayed algebra is
nonzero. It has a maximal ideal, giving a point over
\(\mathfrak p\). Finite generation also persists: the same
eight generators span the tensor algebra. These assertions are
local on the base, and hence prove the claimed scheme base changes.

For the counterexample the formulas give
\[
B_0=\mathbb F_2[W]/(W^2),\qquad
B=\mathbb F_2[u_1,u_2,u_3]/(u_1^2,u_2^2,u_3^2),\qquad \tau(W)=0.
\]
The ideal \((W)\) is isomorphic as a \(B_0\)-module to
\(B_0/(W)\), by \(\bar a\mapsto aW\), with inverse \(aW\mapsto\bar a\).
Thus the injection \((W)\hookrightarrow B_0\), tensored with \(B\),
becomes the zero map
\[
(W)\otimes_{B_0}B\simeq B\longrightarrow B.
\]
The first isomorphism sends \(W\otimes b\) to \(b\), with inverse
\(b\mapsto W\otimes b\). Its source is nonzero, as its eight
standard monomials are an \(\mathbb F_2\)-basis. Hence tensoring
has destroyed an injection, proving nonflatness. This is compatible
with the preceding surjectivity: the only prime of \(B_0\) contains
\(W\), and its fiber has dimension eight.
\end{proof}

\section{Strong quadratic norms and Cayley--Hamilton determinants}
\label{qsd:sec-determinants}

Chenevier defines a determinant by a unital multiplicative homogeneous
polynomial law and defines its Cayley--Hamilton ideal from the universal
characteristic-polynomial identity
\citep[Sections~1.5 and~1.17]{ChenevierDeterminants2014C7}.
These definitions give a precise comparison with the strong
quadratic data used above. The coefficient of a product with two
indeterminates determines the trace identity; polarization of the
characteristic equation then determines conjugation.

\begin{proposition}[The exact comparison of quadratic determinant data]
\label{qsd:prop-cayley-hamilton}
Let \(R\) be commutative. The following two categories have mutually
inverse functors that preserve the underlying algebra and its maps.
The first consists of commutative unital \(R\)-algebras \(A\)
with a unital multiplicative homogeneous polynomial law
\(N:A\to R\) of degree two whose Cayley--Hamilton ideal is zero.
The second consists of such algebras with a homogeneous quadratic
polynomial law \(N\), its polar trace
\[
t(x)=N(x+1)-N(x)-N(1),
\]
and its conjugation \(\bar x=t(x)1-x\), where \(N(1)=1\),
\(N\) is universally multiplicative, and
\[
x\bar x=N(x)1
\]
holds after every scalar extension. In both categories a morphism
is a unital algebra map preserving the given norm law after every
scalar extension. The functors forget, or reconstruct, \(t\) and
conjugation. In particular the latter are preserved by every such
morphism, and the functors commute with arbitrary scalar extension.

The reconstructed conjugation is an algebra involution, its norm
is invariant, and the scalar polar identity is
\[
N(x+y)-N(x)-N(y)=t(x\bar y).
\]
These assertions impose no faithfulness or locally free rank
condition on the scalar map. The five weak recap axioms alone
admit the explicit counterexample of
Proposition~\ref{qac:prop-five-axiom-counterexample}; its norm
does not give an object of the first category.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{qsd:proof-cayley-hamilton}
We work over each commutative \(R\)-algebra \(S\). The following
calculations are natural in \(S\), so they prove identities of
polynomial laws, including all their coefficient identities.

Write \(\phi(x,y)=N(x+y)-N(x)-N(y)\). We spell out the
quadratic-form comparison of Chenevier's Example~1.2(ii).
For finitely many vectors \(x_i\), homogeneity and naturality give
\[
N\Bigl(\sum_i Z_i x_i\Bigr)
=\sum_i Z_i^2N(x_i)+\sum_{i<j}Z_iZ_j\phi(x_i,x_j).
\]
Indeed, replacing every \(Z_i\) by \(UZ_i\) and comparing
coefficients leaves only terms of total degree two. Restriction
to one variable determines each diagonal coefficient; restriction
to two and specialization at \(1,1\) determines the mixed one.
Substituting \(x+x'\) in one slot and comparing with the
three-variable expansion proves additivity of \(\phi\).
Substituting \(sx\) proves scalar homogeneity. Symmetry gives
these properties in both slots, so \(\phi\) is bilinear over
every \(S\). Homogeneity and \(N(1)=1\) give
\(t(1)=\phi(1,1)=2\). The characteristic polynomial is exactly
\[
N(T1-x)=T^2-t(x)T+N(x).
\]
Thus the vanishing characteristic-polynomial law is
\[
x^2-t(x)x+N(x)1=0.                                      \tag{1}
\]
Its equality over the polynomial rings
\(S[T_1,\ldots,T_m]\) says that all coefficient generators of
Chenevier's Cayley--Hamilton ideal vanish. Conversely, vanishing
of that ideal is the universal identity (1), by his definition.
Rearranging (1) gives \(x(t(x)1-x)=N(x)1\).
This already proves the two inverse assignments of the stated
objects.

For the additional structure we retain the exact coefficients.
Apply multiplicativity to
\((1+ux)(1+vy)\) over \(S[u,v]\). The coefficient of \(uv\) on
the left is \(t(xy)+\phi(x,y)\), while on the right it is
\(t(x)t(y)\). Hence
\[
t(xy)=t(x)t(y)-\phi(x,y).                               \tag{2}
\]
Polarizing (1) gives
\[
2xy=t(x)y+t(y)x-\phi(x,y)1.                             \tag{3}
\]
Using (2) and (3), we calculate
\[
\begin{split}
\bar x\bar y-\overline{xy}
&=(t(x)t(y)-t(xy))1-t(x)y-t(y)x+2xy\\
&=\phi(x,y)1-t(x)y-t(y)x+2xy=0.
\end{split}
\]
Since \(t(\bar x)=t(t(x)1-x)=2t(x)-t(x)=t(x)\),
we also have \(\overline{\bar x}=x\). The unit is fixed because
\(t(1)=2\). Conjugation is therefore an algebra involution.
The quadratic expansion gives
\[
N(\bar x)=N(t(x)1-x)
=t(x)^2-t(x)\phi(1,x)+N(x)=N(x).
\]
Finally, linearity of the trace and (2) give
\[
t(x\bar y)=t(x(t(y)1-y))=t(x)t(y)-t(xy)=\phi(x,y).
\]
No scalar was cancelled in these equations.

If \(f:A\to A'\) preserves the norm laws and the units, applying
norm preservation to \(x+1,x,1\) gives \(t'(f(x))=t(x)\).
Consequently
\(\overline{f(x)}=t(x)1-f(x)=f(\bar x)\).
The forgetful and reconstructing functors are the identity on
the underlying algebra maps. Both their composites are identities
on objects as well as morphisms, proving the asserted category
comparison. The formulas use only the natural laws, addition,
multiplication and scalar extension, so they also commute with
the canonical tensor associativity maps
\((A\otimes_RS)\otimes_ST\to A\otimes_RT\),
\((a\otimes s)\otimes t\mapsto a\otimes st\), whose inverse is
\(a\otimes t\mapsto(a\otimes1)\otimes t\).

For clarity, the weak-data obstruction is through the precise
forgetful map just described. In the earlier example
\[
R=\mathbb Z/4\mathbb Z,\qquad
A=\mathbb F_2[e,f]/(e^2,f^2),
\]
the natural quadratic law over \(S\) is
\[
N_S(a+be+cf+def)=a^2+2d^2,
\]
with coefficients lifted from \(S/2S\) to \(S\).
Replacing a lift by a multiple of \(2\) changes this value by
a multiple of \(4\), so the formula is well defined.
Its five recap identities, including the characteristic identity,
were proved in Proposition~\ref{qac:prop-five-axiom-counterexample}.
At \(S=R\) it gives
\[
N(e)=N(f)=0,\qquad N(ef)=2.
\]
Thus multiplication preservation fails for this very law.
The strong-data functor lands in the weak-data category by
forgetting the universal multiplicativity condition.
The displayed weak object also lies outside its essential image.
For a norm-preserving algebra isomorphism \(\psi:A'\to A\)
from a strong object, put \(x=\psi^{-1}(e)\) and
\(y=\psi^{-1}(f)\). The inverse map and norm preservation give
\[
2=N(ef)=N'(xy)=N'(x)N'(y)=N(e)N(f)=0
\quad\text{in }\mathbb Z/4\mathbb Z,
\]
a contradiction. These are the precise maps and their obstruction.
\end{proof}

\subsection{Source readings and comparisons}
\subsubsection*{The exact quaternion--conic comparison}
\label{qcc:sf-comparison}
The associated original
locations are scans~98, 104, 160 and~192
(folios~97, 103, 159 and~191).  They give quadratic forms,
quadratic-algebra products and extension-duality calculations.
The external correspondence is made precise here through
Voight's Theorem~5.2.5, Corollary~5.5.2 and Theorem~5.6.8
\citep{VoightQuaternion2021}.

Theorem~\ref{qcc:thm-equivalence} defines the four groupoids and
proves every arrow comparison.  An oriented pure form determines
the quaternion multiplication through its polar form and volume;
the even Clifford construction recovers the algebra with the
specified sign on each even word.  The projective similarity
\([f,c]\) has the unique oriented representative
\((c/\delta)f\).  This formula also proves that the projective
arrow recovers a unique algebra isomorphism.  In the converse
direction, the explicit conic embedding comes from its
anticanonical line, with
\[
 T_C\simeq(\det V\otimes kq)\otimes\mathcal O_C(1).
\]
The constant line is retained, and the proof gives the exact
maps obtained after choosing a vector and its dual; their
projectivizations are independent of that choice.  The final
paragraph translates our volume convention to Voight's odd
Clifford orientation.  These maps and inverse verifications are
by GPT-6 Astra (OpenAI), ChatGPT Pro mode, with the classical
correspondence credited to its human source.

\subsubsection*{The resolution question and its precise present scope}
\label{rsc:sf-resolution-scope}
The reused printed leaf on cote~84 scan~129, printed
page~467, names resolution of singularities beside the standard
conjectures \citep{GrothCote84}. Its wording supplies no
characteristic, base scheme, dimension or embedded formulation.
No extra formulation is
attributed to that leaf.

 Section~\ref{rsc:resolution-scope} prints their
maps and the current perfect-field resolution statement, with the
degree-one function-field comparison and a degree-\(n\) alteration
whose field map is explicitly not an isomorphism.

The December result is attributed to its anonymous development.
Bhatt and Kollár host the announcement and report compilation;
their announcement declines mathematical authorship.
We did not perform a full kernel compilation.
The smoothness conversion uses the cited perfect-field lemma
with its actual map and inverse over the entire regular locus.

The present source comparison and elementary
function-field arguments are credited to GPT-6 Astra (OpenAI),
ChatGPT Pro mode. The imported resolution theorems keep their
own authorship; no proof of them is claimed here.

\subsubsection*{Surjectivity, finite generation and the nonflat fiber}
\label{qsd:sf-triple-spectrum}
The source is cote~84, scan~122, folio~121. The page records surjectivity while discussing failure
of finite local freeness and flatness
\citep[scan~122]{GrothCote84}.

Finiteness of the actual map is proved by its eight module
generators in Proposition~\ref{qsd:prop-finite-surjection}.
This source-wording correction leaves the proved mathematical
finiteness and surjectivity intact.

The same proposition computes the square-zero kernel and the
fiber comparison after an arbitrary change of target.
In the characteristic-two example the injection
\((W)\hookrightarrow\mathbb F_2[W]/W^2\) tensors to the zero
map from a nonzero module isomorphic to the eight-dimensional
algebra \(B\). This exact failed injection proves nonflatness;
it does not infer nonflatness merely from a proposed fiber rank.

The proof here uses the triple-product homomorphism, coordinate changes and kernel calculation of Proposition~\ref{tqp:prop-triple-invariants}.
The human construction is Grothendieck's;
the present complete comparison is credited to GPT-6 Astra
(OpenAI), ChatGPT Pro mode.

\subsubsection*{The exact determinant comparison and its multiplicative hypothesis}
\label{qsd:sf-strong-determinants}
Cote~84 scans~108--110 supply the strong quadratic
identities and the five-axiom recap
\citep{GrothCote84}. Their readings and the explicit weak-data counterexample are in the preceding quadratic chapters.

 Chenevier's definitions in
Sections~1.5 and~1.17 require a unital multiplicative polynomial
law and the vanishing universal characteristic-polynomial law
\citep{ChenevierDeterminants2014C7}. The proof here gives the reconstructing and forgetting functors and checks both
composites on objects and arrows. Its scalar coefficient identity
comes from multiplicativity over a polynomial ring, so it remains
valid with a noninjective scalar map.

The norm of the earlier weak object satisfies
\(N(e)=N(f)=0\), \(N(ef)=2\) over \(\mathbb Z/4\mathbb Z\).
The inverse of a norm-preserving algebra isomorphism would transfer
this product equation to any proposed strong preimage. Thus the
displayed object lies outside the essential image of the specified
forgetful functor. This gives the exact comparison and obstruction
without an unsupported categorical separation.

The inverse-functor proof is by GPT-6 Astra (OpenAI), ChatGPT Pro mode.
The determinant definitions retain Chenevier's authorship and
the polynomial-law foundations retain their cited provenance.

\subsubsection*{Four matrix indices in Chenevier's 2013 preprint}
\label{chd:sf-matrix-indices:argument}
The following four corrections concern the version
arXiv:0809.0415v2, dated 18 July 2013, of Chenevier's paper
\citep{ChenevierDeterminants2014C7}.  They are on printed pages~34--35 of that version.

In Theorem~2.22(i), the residual matrix algebra is \(M_d(k)\),
and the proof lifts its \(d^2\) matrix units.  The proof then
prints \(e_1+\cdots+e_s=1\), although \(s=1\) denotes the
number of residual simple factors in this case.  The diagonal
matrix-unit identity at this point is
\[
 e_1+\cdots+e_d=1.
\]
The identity with \(s\) is correct in the subsequent proof of
part~(ii), where the \(e_i\) instead lift the \(s\) central
idempotents of the residual product.  At the end of that second
argument, the corner matrix algebra printed as \(M_{d_i}(A)\)
is \(M_{n_i}(A)\): its determinant dimension and its residual
matrix size have both been defined to be \(n_i\).

Corollary~2.23(ii) prints \(x\in X(G,r)^{\mathrm{irr}}\),
followed by a representation into \(\mathrm{GL}_d(k(x))\).
The parameter in this statement is \(d\), so its point is
\(x\in X(G,d)^{\mathrm{irr}}\).  In the first paragraph of
the corollary's proof, the matrix algebra printed as
\(M_{d^2}(A)\) is \(M_d(A)\).  The accompanying module rank
\(d^2\) is already the correct rank of \(M_d(A)\).

\paragraph{The exact matrix map and its inverse.}
We verify the local linear algebra used in these corrections.
In the construction in Theorem~2.22(i), write \(E_{ij}\) for
the lifted matrix units, with \(1\le i,j\le d\), and
\(e_i=E_{ii}\).  They satisfy
\[
 E_{ij}E_{kl}=\delta_{jk}E_{il},\qquad
 e_iRe_i=Ae_i,
\]
where the map \(A\to Ae_i\), \(a\mapsto ae_i\), is an
isomorphism of \(A\)-modules.  The sum \(e=\sum_{i=1}^d e_i\)
is idempotent and reduces to the identity of \(M_d(k)\).
Thus \(1-e\) is an idempotent in the radical identified in
the proof.  The element \(e=1-(1-e)\) is invertible, and
\((1-e)e=0\) implies \(1-e=0\).  This proves the corrected
diagonal sum.  For example, in \(M_2(\mathbb Z)\) its first
diagonal unit alone is not the identity: their difference is
the second nonzero diagonal unit.

Define
\[
 \Psi:M_d(A)\longrightarrow R,
       \qquad(a_{ij})\longmapsto\sum_{i,j}a_{ij}E_{ij}.
\]
For \(x\in R\), define \(a_{ij}(x)\) by the unique equality
\[
 E_{1i}xE_{j1}=a_{ij}(x)e_1,
       \qquad \rho(x)=(a_{ij}(x))_{i,j}.
\]
The expression belongs to \(e_1Re_1\), so the coefficient
exists and is unique.  Matrix-unit multiplication gives
\[
 \Psi(\rho(x))
   =\sum_{i,j}E_{i1}(E_{1i}xE_{j1})E_{1j}
   =\Bigl(\sum_i e_i\Bigr)x\Bigl(\sum_j e_j\Bigr)=x.
\]
Conversely,
\(E_{1i}E_{kl}E_{j1}=\delta_{ik}\delta_{lj}e_1\),
so \(\rho\Psi\) is the identity on every matrix unit and
hence on every matrix.  The relation for the \(E_{ij}\)
proves that \(\Psi\) preserves multiplication; the corrected
diagonal sum proves preservation of the identity.  These are
mutually inverse \(A\)-algebra maps.  Applying the same
construction to the \(i\)-th corner in part~(ii), with its
\(n_i\) diagonal units, gives exactly \(M_{n_i}(A)\).

The free basis \(\{E_{ij}:1\le i,j\le d\}\) has \(d^2\)
elements.  The standard matrix basis of \(M_{d^2}(A)\) has
\(d^4\) elements.  Over the nonzero local ring in the source,
reduction to its residue field sends any module isomorphism
to a vector-space isomorphism.  Their dimensions differ for
\(d>1\), which proves that the printed larger matrix algebra
cannot supply the stated rank.  At \(d=1\) the two expressions
coincide.

The matrix description also gives the precise Azumaya map:
\[
 M_d(A)\otimes_A M_d(A)^{\mathrm{op}}
   \longrightarrow\operatorname{End}_A(M_d(A)),
       \qquad a\otimes b\longmapsto(x\mapsto axb).
\]
The tensor \(E_{ij}\otimes E_{kl}\) maps \(E_{uv}\) to
\(\delta_{ju}\delta_{vk}E_{il}\).  Thus its inverse sends
the elementary endomorphism taking \(E_{jk}\) to \(E_{il}\)
and annihilating the other matrix units to
\(E_{ij}\otimes E_{kl}\).  Both composites are identities
on the displayed bases.  Commuting with the diagonal matrix
units forces a central matrix to be diagonal, and commuting
with each \(E_{ij}\) forces all its diagonal entries to
agree.  Its center is therefore the scalar copy of \(A\).
This verifies the matrix size, module rank and local Azumaya
map at the corrected step of the corollary.

Finally, the point parameter agrees with the determinant
dimension by an actual scalar calculation.  For the residual
representation \(G\to\mathrm{GL}_d(k(x))\), the determinant
of \(T I_d\) is \(T^d\).  A point of \(X(G,r)\) represents
a determinant whose value on that scalar is \(T^r\).
These are the same residual determinant only when
\(T^r=T^d\) in the polynomial ring over the nonzero field
\(k(x)\), which forces \(r=d\).  The corrected point in
the corollary is consequently the point of \(X(G,d)\)
already used throughout its proof.

These source and linear-algebra corrections are by GPT-6 Astra (OpenAI), ChatGPT Pro mode. Chenevier's henselian
lifting, determinant identification and deformation theorem
remain the human results cited at their stated scope.
\subsubsection*{The specialization defining an infinitesimal lift}
\label{chd:sf-infinitesimal-specialization:argument}
In Section~2.24 of Chenevier's arXiv:0809.0415v2, dated
18 July 2013, printed page~35, the determinant
\(D:R[\epsilon]\to A[\epsilon]\) is said to lift
\(D_0:R\to A\), followed by the printed condition
\(D\otimes_A A[\epsilon]=D_0\)
\citep{ChenevierDeterminants2014C7}.  Here
\(A[\epsilon]=A[T]/(T^2)\), with \(\epsilon\) the class
of \(T\), and \(R[\epsilon]=R\otimes_A A[\epsilon]\).
The base change defining a lift uses the quotient
\[
 \pi:A[\epsilon]\longrightarrow A,
      \qquad a+\epsilon b\longmapsto a.
\]
The typed condition is
\[
 D\otimes_{A[\epsilon],\pi}A=D_0.
\]
This agrees with the projection and inverse-image description
given in the immediately following sentences of the source.
The correction concerns this displayed lifting condition in the 2013 version.

The target identification in this specialization has the
explicit inverse pair
\[
 A[\epsilon]\otimes_{A[\epsilon],\pi}A
   \longrightarrow A,
       \qquad(a+\epsilon b)\otimes c\longmapsto ac,
       \qquad c\longmapsto1\otimes c.
\]
Balancedness follows from
\(\pi(xy)=\pi(x)\pi(y)\).  In the tensor product,
\(x\otimes c=1\otimes\pi(x)c\), proving both inverse
identities.  The corresponding domain identification and
inverse are
\[
\begin{gathered}
 (R\otimes_A A[\epsilon])
       \otimes_{A[\epsilon],\pi}A\longrightarrow R,\\
 (r\otimes(a+\epsilon b))\otimes c\longmapsto ac\,r,\\
 R\longrightarrow
 (R\otimes_A A[\epsilon])
       \otimes_{A[\epsilon],\pi}A,\\
 r\longmapsto(r\otimes1)\otimes1.
\end{gathered}
\]
Moving coefficients across the two tensor relations proves
the two composites are identities.  These maps are compatible
with multiplication and with every further base change.

The determinant assertion is an equality of polynomial laws,
so this specialization is applied after every test algebra.
In the equivalent \(A\)-polynomial-law description
\(\widetilde D:R\to A[\epsilon]\) used by the source,
the condition is precisely
\[
 \begin{gathered}
 \pi_S\circ\widetilde D_S=(D_0)_S
       \quad\text{for every commutative }A\text{-algebra }S,\\
 \pi_S:S[\epsilon]\to S,\qquad s+\epsilon t\mapsto s.
 \end{gathered}
\]
The section \(S\to S[\epsilon]\), \(s\mapsto s\),
is inverse to \(\pi_S\) on the constant subring; the kernel
of \(\pi_S\) is the copy \(\epsilon S\), with inverse
\(\epsilon t\mapsto t\) as an \(S\)-module map.
Consequently the expression
\(\widetilde D_S=(D_0)_S+\epsilon\Delta_S\) is exactly
equivalent to the reduction condition, and its coefficient
\(\Delta_S\) is unique.  All these coefficient maps commute
with homomorphisms of test algebras.  This verifies the actual
projection used in the source's fiber description
\((\pi^*)^{-1}(D_0)\).

For a direct type check, take \(A=R=\mathbb Z\), degree
\(d=1\), \(D_0=\operatorname{id}_{\mathbb Z}\) and
\(D=\operatorname{id}_{\mathbb Z[\epsilon]}\).
The corrected specialization is the identity law on
\(\mathbb Z\), under the inverse maps above.
Base changing this law over \(\mathbb Z\) to a second
dual-number ring instead gives the identity law over
\[
 \mathbb Z[\epsilon]\otimes_{\mathbb Z}\mathbb Z[\eta]
    \simeq\mathbb Z[\epsilon,\eta]/(\epsilon^2,\eta^2).
\]
The isomorphism sends \(x\otimes y\) to \(xy\), and
its inverse sends \(1,\epsilon,\eta,\epsilon\eta\)
respectively to \(1\otimes1,\epsilon\otimes1,
1\otimes\eta,\epsilon\otimes\eta\), extended linearly.
It is a free \(\mathbb Z\)-module of rank four, while
the target of \(D_0\) has rank one.  Thus the two written
base changes have different explicitly identified targets;
the projection \(\pi\) is the one defining the lift.

The determinant deformation theory is Chenevier's.
\section{Three elements of a quaternion algebra and their ordered trace}
\label{ti:section}

The characteristic polynomials of \(x,y,z\) and the traces of
\(xy,yz,zx\) survive passage to the opposite algebra. Can we tell
which way to multiply? On cote~83, scan~183, Grothendieck asks for
multiplication from the norm, the unit and an orientation. By
scans~190--192 the question has become one about polynomial
functions on triples \citep{GrothCote83}. There is a reason for
the change. An ordered trace gives the missing generator over
every base. Its difference from the trace in the opposite order
can lose all the extra information.

\subsection{The two pairings and the sign}
\label{ti:volume}

Let \(M\) be an Azumaya algebra of degree two over a commutative
ring \(R\). Write \(q\) and \(b\) for the reduced norm and reduced
trace. The pairing on scan~183 and the one on scan~188 are,
respectively,
\[
 L(u,v)=b(uv),\qquad
 P(u,v)=q(u+v)-q(u)-q(v)=b(u)b(v)-L(u,v).
\]
Thus \(P(1,u)=b(u)\), so \(q\) and \(1\) determine both pairings.
In matrix units \(L\) pairs each unit with its transpose, while
\(P\) pairs \(E_{11}\) with \(E_{22}\) and \(E_{12}\) with
\(-E_{21}\). Their determinants are \(-1\) and \(1\). This
proves perfectness after splitting and hence over \(R\).
Knowing \(z\mapsto b(xyz)\) therefore determines \(xy\)
\citep[K83-12, P3--P5]{IVK83165}.

Put \((x_1,x_2,x_3)=(x,y,z)\) and, for cyclic \(i,j,k\), write
\[
 b_i=b(x_i),\quad c_i=q(x_i),\quad t_i=b(x_jx_k),\qquad
 \tau=b(xyz),\quad \tau'=b(yxz).
\]
Here \(c_3=q(z)\), as on scan~184. Scan~190 repeats \(q(y)\)
and uses two for the degree where scan~183 gives four for the
module rank. Use the orientation of
Theorem~\ref{qd:thm-determinant-orientation}, in the order
\(E_{11},E_{21},E_{12},E_{22}\). Then
\begin{equation}\label{ti:sum}
 \tau+\tau'=\Sigma=\sum_i b_it_i-b_1b_2b_3,\qquad
 \tau-\tau'=\Delta=\frac{1\wedge x\wedge y\wedge z}{\Omega}.
\end{equation}
Indeed, polarizing Cayley--Hamilton gives
\(xy+yx=b_1y+b_2x+(t_3-b_1b_2)1\). Multiply by \(z\) and take
the trace. For the second formula \(b([x,y]z)\) is alternating
by cyclicity and vanishes on scalar arguments. Over a splitting
ring it suffices to evaluate this three-form on a basis modulo
the unit. At \(E_{21},E_{12},E_{22}\) both sides are \(1\).
Equivalently, on scan~186 the three-form corresponds by volume
to an invariant vector in \(M\). In the split case any such
vector commutes with the two elementary unipotents and is
therefore scalar. This also descends.

\paragraph{Reading the calibration.}
The order \(E_{11},E_{12},E_{21},E_{22}\) used in the matrix
calculation of \citet[4293]{IVCote83Dossier} reverses the
volume sign. With the present order the test triple
\(E_{21},E_{12},E_{22}-E_{11}\) on scans~185--186 gives \(2\)
on \emph{both} sides of the difference formula. The frame has
determinant \(2\), so this test alone cannot fix the coefficient
at two. The overwritten coefficient on scan~185 has been read
as a half. The first difference on scan~186 reverses the names
of the traces relative to scan~183. Formula~\eqref{ti:sum}
follows the latter definitions and the unit coefficient of
scans~188--189 \citep[A06--A09]{IVPro83Traces} and the reading by Claude Opus~5.5 of pp.~184--188.

When \(2\) is invertible, a volume identified with the canonical
one gives \(\tau=(\Sigma+\Delta)/2\) and hence multiplication.
In characteristic two transpose fixes the norm, unit and every
top exterior generator. Yet \((E_{12}E_{21})^t=E_{11}\) while
\(E_{12}^t E_{21}^t=E_{22}\) over a field. Thus no functorial
reconstruction from those data alone works there. The same test
works with the adjugate \citep[A03--A04]{IVPro83Traces}.
For comparison, \citet[Theorem~B]{IVVoightRings} starts from
a ternary quadratic module and constructs its even Clifford
algebra with a parity factorization of the determinant line.
That correspondence uses a different input.

\subsection{The constant term}
\label{ti:product}

On scan~187 the attempt to use only the six traces runs into
the preceding triple. Replace \(E_{22}-E_{11}\) by zero.
All six traces stay fixed while \(\Delta^2\) changes from \(4\)
to \(0\) over the integers. This explains why fitting the
remaining coefficients of the proposed expression cannot work.
The determinants enter through \(P\). With the sum taken over
the three cyclic orders one obtains
\begin{equation}\label{ti:pi}
 \begin{split}
 \tau\tau'=\Pi={}&t_1t_2t_3-4c_1c_2c_3\\
 &+\sum_{\rm cyc}\bigl(c_i t_i^2+b_i^2c_jc_k-b_jb_k c_i t_i\bigr).
 \end{split}
\end{equation}
The term \(-4c_1c_2c_3\) is absent on scans~189 and~205.
Three identity matrices give \(8\) in its absence and \(4\)
for the actual product \citep[K83-12, S2]{IVK83165}
\citep[A10--A11, A20]{IVPro83Traces}
\citep[4294--4295]{IVCote83Dossier}. With all the single
and pair traces zero there is an even sharper test. Take
\[
 x=\operatorname{diag}(1,-1),\qquad
 y=E_{12}+E_{21},\qquad z=E_{12}-E_{21}.
\]
Only the missing term contributes, giving \((-2)2=-4\)
\citep[SA01-R83-27]{IVSA01Trace}. The reading of p.~188 by Claude Opus~5.5
also recovers the term by generic matrices. Over a general
ring the exact condition for the two expressions to agree
is \(4c_1c_2c_3=0\). In particular examples in characteristics
two and four cannot detect the omission.

Here is the determinant calculation suggested on scan~188.
Let \(G\) be the Gram matrix of \(P\) on \(1,x_1,x_2,x_3\).
Its first row is \((2,b_1,b_2,b_3)\), with remaining diagonal
\(2c_i\) and off-diagonal entries \(b_i b_j-t_k\).
It has determinant \(\Delta^2\) by change of frame, even when
the four vectors fail to span. To expand, set \(d_{ij}=b_i b_j-t_k\)
for distinct indices. The lower block \(C\) has determinant
\[
 8c_1c_2c_3+2d_{12}d_{23}d_{31}
       -2\sum_{\rm cyc}c_i d_{jk}^2.
\]
Its adjugate has diagonal \(4c_jc_k-d_{jk}^2\) and
\(ij\) entry \(d_{ik}d_{jk}-2c_k d_{ij}\).
Consequently \(2\det C-\mathbf b^t\operatorname{adj}(C)\mathbf b
=\Sigma^2-4\Pi\), where \(\mathbf b=(b_i)_i\).
Comparing with \((\tau-\tau')^2\) gives the product formula
by cancelling \(4\) in the polynomial ring on the twelve generic
matrix entries over \(\mathbb Z\). Specialize only afterwards
and descend from a splitting cover.

\subsection{Polynomial functions over a general base}
\label{ti:invariants}

For complex matrices \citet[p.~227]{IVLeBruynTeranishi} give
Formanek's presentation, including the determinant product
\(-4c_1c_2c_3\) in~\eqref{ti:pi}. In the last term of their
display for \(B\), take each pair once
\citep[comparison of p.~227]{IVTraceReading}. The repeated
\(12\) in print would give degrees \(2,3,1\) in the three
matrices instead of \(2,2,2\). For example \(x=y=E_{11}\),
\(z=2E_{11}\) gives the product \(4\), while repeating the pair
gives \(2\). This affects only the displayed example, leaving
their complete-intersection argument unchanged.
Over infinite fields see
\citet[\S1.2]{IVKLPTrace} for generators, including the case
of characteristic two. The question on scan~190 asks for more
\citep[K83-12, P6--P7]{IVK83165}
\citep[A12--A13, A18--A19]{IVPro83Traces}.
It concerns the automorphism \emph{group scheme} and allows
nilpotents in the base.

\begin{theorem}[Three elements]\label{ti:three}
For \(G=\underline{\operatorname{Aut}}_{R\text{-alg}}(M)\),
write \(B\) for the invariant polynomial functions on \(M^3\)
under simultaneous action by \(G\). Then
\[
 \begin{gathered}
 A=R[b_1,b_2,b_3,c_1,c_2,c_3,t_1,t_2,t_3]
 \quad\text{is a polynomial algebra},\\
 B=A[T]/(T^2-\Sigma T+\Pi),\quad T\longmapsto\tau .
 \end{gathered}
\]
In particular these invariants commute with arbitrary change
of the ground ring.
\end{theorem}

\begin{proof}\label{ti:three:proof}
Here is a direct proof using two open sets. Invariants are
the kernel of the difference of the coaction and the trivial
coaction. This kernel commutes with flat base change. We may
therefore split \(M\) faithfully flatly, since the functions in
the assertion descend. Conjugation by \(\mathrm{GL}_2\) gives
the same invariants as \(\mathrm{PGL}_2\) by faithful flatness
of the quotient map.

Initially let \(A\) have nine formal variables and write \(B_*\)
for the displayed quadratic algebra. We have a map to \(B\) by
the trace identities. Invert \(D_1=b_1^2-4c_1\) and order the
roots \(\lambda,\mu\) of the characteristic polynomial of \(x\).
This is a faithfully flat quadratic extension over the ring
of coefficients \(R[b_1,c_1,1/D_1]\), with
\(\lambda-\mu\) invertible. On this cover we can take
\[
 x=\operatorname{diag}(\lambda,\mu),\qquad
 y=\begin{pmatrix}a&u\\v&d\end{pmatrix},\qquad
 z=\begin{pmatrix}e&w\\s&f\end{pmatrix}.
\]
Indeed the two spectral projectors give line summands, locally
free with a chosen basis. Restricting invariants to this slice
is injective since every such triple is locally conjugate to
one on the slice. The residual group consists of changes of
basis on the two lines.

The four diagonal entries of \(y,z\) are freely interchangeable
as coordinates with \(b_2,t_3,b_3,t_2\), by the invertible
two-by-two system with rows \((1,1),(\lambda,\mu)\).
For the off-diagonal entries a torus-invariant monomial pairs
each of \(u,w\) with one of \(v,s\). Thus the extra coordinates
are
\[
 p=uv,\quad q_0=ws,\quad h=us,\quad k=wv,\qquad hk=pq_0 .
\]
This is their sole relation over any ring. After removal of
all factors \(hk\), the remaining monomials have distinct
exponent vectors in \(u,v,w,s\), since the excess of the
exponent of \(u\) over that of \(v\) distinguishes the two
possible orders.

Now \(p=ad-c_2,\ q_0=ef-c_3\) and
\[
 H=h+k=t_1-ae-df,\qquad
 \tau=\lambda ae+\mu df+\mu H+(\lambda-\mu)h.
\]
We have an invertible change of variables to the asserted
generators. Eliminating \(k\) leaves \(h^2-Hh+pq_0=0\).
The resulting monic quadratic in \(\tau\) is the displayed
one, since that one vanishes and \(1,h\) are independent.
Thus \(B_*\) maps isomorphically to the torus invariants on
the slice. As the map factors through \(B\) and restriction is
injective, this proves the claim over \(D_1\) invertible by
faithfully flat descent.

Swapping \(x,y\) sends \(\tau\) to \(\Sigma-\tau\), so the
same proof works with \(D_2=b_2^2-4c_2\). Inside the localization
at \(D_1D_2\) one has
\[
 B_*[1/D_1]\cap B_*[1/D_2]=B_* .
\]
Indeed \(B_*\) is free over \(A\) on \(1,T\). Both discriminants
are monic in separate variables and \(D_2\) stays regular modulo
every \(D_1^n\). Cross multiplication therefore clears the
denominators separately. This proves that each invariant
comes from one element of \(B_*\) on both opens. Equality
there gives equality everywhere, since on the matrix entries
\(D_1=(x_{11}-x_{22})^2+4x_{12}x_{21}\) is monic in \(x_{11}\).
Regularity of \(D_1\) on \(B_*\) likewise proves injectivity.
\end{proof}

\paragraph{The integral argument.}
There is a second route, useful also for four matrices.
The proof of \citet[question 2050, reconstruction for cote~83]{IVCote83Dossier}
uses the base change argument of \citet{IVKallenTraces}, via
good filtrations, and compares one degree at a time. Here are
the details with the field generator statement as sole input.
Compare \citet[Lemma~5.2 and Remark~5.3]{IVDomokosTraces}
for the integral step and its relation to Donkin's argument.

For three or four matrices, take the individual determinants
and the traces of all nonempty words with strictly increasing
indices. By \citet[\S1.2]{IVKLPTrace} these generate over every
algebraically closed field, allowing redundancy. In degree \(r\)
write invariance as
\[
 f(gX_1g^{-1},\ldots,gX_mg^{-1})=f(X_1,\ldots,X_m),
\]
where the same \(g\) acts on every input. Clearing
\(\det(g)^r\) and comparing coefficients gives an integer
matrix between finite free modules. Its kernel computes the
group scheme invariants over any ring, since \(\det(g)\) is
regular in the polynomial algebra. Over algebraically closed
fields this condition agrees with invariance on points by
density.

Every element of the kernel over \(\overline{\mathbb F}_p\)
is a linear combination of reductions of integral invariant
monomials in the list. Thus the dimension of this kernel is
at most the rank of the integral kernel. Reduction of a matrix
cannot decrease the kernel dimension, so equality holds for
every prime. In Smith form all nonzero elementary factors are
units. The kernel consequently commutes with arbitrary base
change. The degree-\(r\) quotient of the integral kernel by
the span of the listed monomials is finitely generated and
vanishes over \(\mathbb Q\) and modulo every prime. It is zero.
For triples the complex presentation cited above gives
injectivity over \(\mathbb Z\), since \(B_*\) over \(\mathbb Z\)
is torsion free. This gives the theorem again by base change
and splitting.

\subsection{Reversal and permutation of the inputs}
\label{ti:reversal}

In the basis \(1,\tau\), the difference \(\Delta=2\tau-\Sigma\)
has coefficient \(2\) on \(\tau\). Since its square belongs to
\(A\), one has
\[
 A[\Delta]=A+2A\tau,\qquad B/A[\Delta]\simeq A/2A
 \quad\text{as modules over }A .
\]
This proves exactly the restriction on scans~191--192. In
characteristic two \(\Delta=\Sigma\), yet where \(\Sigma\)
is a unit the cover is étale. Indeed \(U=\tau/\Sigma\)
satisfies \(U^2+U=\Pi/\Sigma^2\). In the example of
\citet[Lemma~3.1]{IVKLPTrace}, the triples
\((E_{11},E_{21},E_{12})\) and \((E_{22},E_{21},E_{12})\)
have the same nine coordinates but ordered traces \(0,1\).
Here \(\Sigma=1\) \citep[A14--A15]{IVPro83Traces}.

On scans~191, 195 and~199--200 distinguish the permutation
\(c_g\) of the three sets of coefficients, fixing \(\tau\),
from the natural permutation of the three matrices
\citep[A16--A17]{IVPro83Traces}
\citep[4301]{IVCote83Dossier}. Reversal \(\rho\) fixes \(A\)
and sends \(\tau\) to \(\Sigma-\tau\). It commutes with all
\(c_g\). The natural action is \(c_g\) for even \(g\) and
\(c_g\rho\) for odd \(g\). In particular the even subgroup
fixes \(\alpha+\beta\tau\) precisely when it fixes both
coefficients. For a transposition \(s\) one must also solve
\[
 c_s\beta=-\beta,\qquad c_s\alpha-\alpha=\Sigma\beta .
\]
The second equation records a condition on the constant
coefficient. Adding an element to its transform gives
\(\alpha+c_s\alpha+\Sigma c_s\beta+(\beta-c_s\beta)\tau\),
as in the calculation on scan~200.

Reversal alone fixes an element precisely when
\(2\beta=\Sigma\beta=0\). Over the polynomial algebra this
forces \(\beta=0\), since the top total degree term of
\(\Sigma\) has unit coefficient. On the fibre \(2=\Sigma=0\)
reversal becomes the identity on the whole free quadratic
algebra. Passing to this fibre in the space of the nine
invariants is quite different from changing the ground ring
in Theorem~\ref{ti:three}.

Finally the affine quotient need not distinguish orbits.
Over an algebraically closed field \((1+E_{12},1,1)\)
degenerates to \((1,1,1)\) by conjugating with
\(\operatorname{diag}(t,1)\) and letting \(t\) tend to zero.
All invariants agree, yet the tuples are not conjugate.
Thus equality on the quotient cannot identify the triples
\citep[4302]{IVCote83Dossier}. Lifting a projective frame
torsor to \(\mathrm{SL}_2\) requires still different data.
Even the all-zero triple has the same values in every form of
the algebra. Over \(\mathbb R\) take the Hamilton quaternions
and the split algebra. The former frame torsor cannot so lift,
since an \(\mathrm{SL}_2\)-torsor over a field is an oriented
plane and admits a frame of volume one.

\section{Four matrices share one choice of order}
\label{ti:four}

Omit one matrix from a quadruple. The other three give two
ordered traces over their nine shorter invariants. Grothendieck
asks on cote~83, scans~193--194, whether the four pairs so
obtained give four independent choices \citep{GrothCote83}.
The answer is already visible in a frame. Once \(1,x_1,x_2,x_3\)
are a basis, the pair traces tell us exactly where to put \(x_4\).
The calculation also explains the relation sought on scan~193
and what goes wrong when the frame degenerates.

\subsection{One relation on the fourteen shorter invariants}
\label{ti:short}

Keep \(b_i,c_i\) and put \(t_{ij}=b(x_i x_j)\) for \(i<j\),
with \(t_{ji}=t_{ij}\). Write \(t_{ijk},t_{ijkl}\) for the
corresponding traces in the indicated order. Thus on a triple
\(i,j,k\) the former \(t_i\) means \(t_{jk}\). In the polynomial
ring on the fourteen symbols let \(G_4\) have indices \(0,1,2,3,4\)
and entries
\[
 G_{00}=2,\quad G_{0i}=G_{i0}=b_i,\quad G_{ii}=2c_i,\quad
 G_{ij}=b_ib_j-t_{ij}\quad (i,j>0,\ i\ne j).
\]
The following polynomial is the integral form of the Gram
relation of \citet[C01--C02]{IVPro83Traces}
and \citet[4298]{IVCote83Dossier}.
\begin{equation}\label{ti:primitive}
 F=\frac{\det G_4}{2}=\frac{\det H}{16},\qquad
 H_{ii}=b_i^2-4c_i,\quad H_{ij}=2t_{ij}-b_ib_j\quad(i\ne j).
\end{equation}
First form \(F\) over \(\mathbb Z\). Modulo two \(G_4\) is
alternating of odd size, so its determinant has even coefficients.
Eliminating the first row and column over \(\mathbb Z[1/2]\)
leaves the block \(-H/2\), proving the second equality. Substituting
actual matrices makes \(\det G_4\) zero since it pairs five
vectors in a free module of rank four. Working first in the
universal matrix ring allows cancellation of the factor two.
Evaluating the undivided determinant in characteristic two would
give no restriction at all.

\begin{proposition}[The shorter invariants]\label{ti:one-relation}
Over any commutative \(R\), the fourteen functions on quadruples
in a degree-two Azumaya algebra generate the algebra
\[
 A_4=R[b_i,c_i,t_{ij}]/(F).
\]
Writing \(D=\Sigma_{123}^2-4\Pi_{123}\) for the squared volume
of the first triple, \(F=Dc_4+F_0\) with \(F_0\) independent of
\(c_4\). Over \(D\) invertible the remaining thirteen coordinates
are free apart from this localization.
\end{proposition}

\begin{proof}\label{ti:one-relation:proof}
Expand in \(2c_4\). The cofactor is the determinant in
\S\ref{ti:product}, hence \(D\). Work first with matrices over
a field. The first nine functions are independent by
Theorem~\ref{ti:three}. After inverting \(D\), the four further
functions \(b_4,t_{14},t_{24},t_{34}\) are invertible linear
coordinates on \(x_4\) over the ring of the first three matrices.
Indeed these are the pairings under \(L\) against a basis.
This proves the assertion on that open set.

We check that clearing denominators adds no component.
In odd characteristic or characteristic zero the entries
of the upper three-by-three block of \(H\) are independent
coordinates together with \(b_1,b_2,b_3\). Its determinant
is \(-4D\). The generic symmetric determinant of size three is
irreducible. Over an algebraic closure its zero set is the closure
of the congruence orbit of \(\operatorname{diag}(1,1,0)\), and
at that matrix the last diagonal cofactor is \(1\).
In characteristic two \(D=\Sigma_{123}^2\), with
\(\Sigma_{123}\) irreducible since it is linear in the three
pair variables with relatively prime coefficients.
Now specialize the formal symbols to
\(b_1=c_2=t_{34}=1\), all others zero. This gives
\(D=0,\ F_0=1\) in every characteristic. Hence \(D,F_0\)
are coprime. The primitive linear polynomial \(F\) is irreducible
over the field, so its ideal is already saturated with respect
to \(D\). This proves the assertion globally over fields.

Grade by degrees \(1,2,2\) for the three families \(b,c,t\).
Over \(\mathbb Z\), \(F\) is primitive by the same specialization.
The quotient by \(F\) is torsion free by Gauss's lemma and finite
free in each degree. The map in each degree to the corresponding
polynomials on matrix entries is injective over \(\mathbb Q\)
and after reduction at every prime, by the field argument.
In Smith form it is therefore a split injection. Tensoring with
\(R\) preserves the injection. Descent from a splitting cover
finishes the proof.
\end{proof}

\subsection{The degree on the frame open and at the origin}
\label{ti:rank}

There are \(24\) ordered triples of distinct indices, eight
cyclic classes, and four pairs under reversal. Four-letter
words on the four distinct indices have six cyclic classes.
These counts explain the proposed \(2^4\) on scan~194.
The distinction between counting words and computing a rank
is made in \citet[C03--C04]{IVPro83Traces} and
\citet[4298--4299]{IVCote83Dossier}. The trace pairing in
\citet[SA01-R83-27]{IVSA01Trace} allows the frame calculation
even in characteristic two.

\begin{proposition}[One quadratic choice]\label{ti:degree-two}
Let \(B_4\) be the algebra of invariant polynomial functions
on four elements. It is finite over \(A_4\), and
\[
 B_4[1/D]=A_4[1/D][T]/(T^2-\Sigma_{123}T+\Pi_{123}),
 \qquad T\longmapsto t_{123}.
\]
Over any field the generic rank is two. At the origin of
\(\operatorname{Spec}A_4\) the fibre has dimension at least
five as a vector space, so \(B_4\) is not locally free there.
\end{proposition}

\begin{proof}\label{ti:degree-two:proof}
On the open set write \(v=(1,x_1,x_2,x_3)\). The coordinates
\(a_j\) of \(x_4=\sum_{j=0}^3 a_jv_j\) solve
\[
 \bigl(L(v_i,v_j)\bigr)_{0\le i,j\le3}\,a
       =(b_4,t_{14},t_{24},t_{34})^t .
\]
The diagonal entries after the first are \(b_i^2-2c_i\)
and the determinant is \(-D\). The four pairings give a
change of coordinates on the fourth factor compatible with
conjugation, which fixes the new coordinates. Taking invariants
therefore amounts to adjoining four polynomial variables to
the localized invariant ring of triples. Apply
Theorem~\ref{ti:three} and Proposition~\ref{ti:one-relation}.
In particular all four choices of an ordered triple trace
are determined by just one. Over a field the ring of the
shorter invariants is a domain and \(D\) is nonzero, giving
the asserted generic rank.

For finiteness use the generators in \S\ref{ti:invariants}.
The four increasing triple traces are integral by
\eqref{ti:sum} and \eqref{ti:pi}. For \(t_{1234}\), use the
triple \((x_1,x_2,x_3x_4)\) as on scans~197 and~199. Substitute
\[
 \begin{array}{c|ccc}
 &1&2&3\\ \hline
 b&b_1&b_2&t_{34}\\
 c&c_1&c_2&c_3c_4\\
 t&t_{234}&t_{134}&t_{12}
 \end{array}
\]
in the same two identities. In particular retain \(t_{34}\)
throughout. It drops out of the intermediate list on scan~197
and the final list repeats \(t_{24}\)
\citep[K83-13, S197]{IVK83Four}. The quadratic for \(t_{1234}\)
over \(A_4[t_{234},t_{134}]\) proves finiteness. It even gives
a monic equation over \(A_4\) of degree eight. Indeed adjoining
these three elements successively gives a module spanned by
their eight square-free monomials. Lift multiplication by
\(t_{1234}\) on these generators to an eight-by-eight matrix
and apply its characteristic polynomial to the generator \(1\).
This explains the upper bound without assuming that those
monomials are independent \citep[C05--C06]{IVPro83Traces}
\citep[4300]{IVCote83Dossier}.

Finally grade by degree in each matrix. Modulo the ideal
generated by the fourteen shorter functions the class of \(1\)
and the four increasing triple traces are independent. They have
distinct multidegrees. In the multidegree of a given triple,
any element of the ideal is a sum of products of single and
pair traces, by the same generator list. Such products are
fixed by simultaneous transpose, whereas the triple trace
changes, even in characteristic two, as the matrix units in
\S\ref{ti:reversal} show. Thus none of the four classes
vanishes. This proves the claimed failure of local freeness.
\end{proof}

The power-trace calculation at the head of scan~197 gives a
quick way to handle repeated letters. Cayley--Hamilton yields
\(P_0=2,\ P_1=b,\ P_n=bP_{n-1}-cP_{n-2}\) for the trace
of the \(n\)-th power. For a word in two matrices reduce
squares by the same identity and rewrite \(yx\) in the order \(xy\)
using the polarized formula in \S\ref{ti:volume}. Each
replacement either shortens the word or decreases the inversion
number. The remaining words are \(1,x,y,xy\). A degree attached
to an inclusion of fixed rings, as in the diagrams on scan~199,
would require specifying the subgroup and its action. The
eight-generator argument alone gives no such degree.

\paragraph{Recovering relations across the boundary.}
The frame calculation can be used without assuming that every
triple is a frame. In the polynomial algebra on the fourteen
shorter coordinates, the four increasing triple traces and
\(t_{1234}\), start with \(F\) and the quadratic for \(t_{123}\).
Use the linear system above to replace \(x_4\) in the other
four traces and multiply each resulting equality by \(D\).
These are polynomial equations. Repeated letters reduce by
Cayley--Hamilton and the polarized formula, leaving only
traces on increasing subsets of \(\{1,2,3\}\). After inverting
\(D\) these equations eliminate precisely the other four traces,
so they give the presentation of Proposition~\ref{ti:degree-two}
there. To obtain the full kernel, saturate their ideal,
including \(F\) and the quadratic, by \(D\). Indeed \(D\) is
regular in the matrix entry ring over any base. In the split
case the volume is the determinant in the three coordinates
\((x_{21},x_{12},x_{22}-x_{11})\) modulo scalars and has unit
leading coefficient. Regularity descends from the split case.
Thus an equation that holds after multiplying by some power
of \(D\) already holds on matrices. This gives a procedure
for testing polynomial relations. It does not assert that
the unsaturated equations suffice along \(D=0\).

\subsection{Separation and generation at two}
\label{ti:separate}

Do the fourteen shorter functions and the four increasing
triple traces suffice? For separating points distinguished
by polynomial invariants, yes. For generating the algebra in
characteristic two, one needs \(t_{1234}\) as well.
See \citet[\S1.2 and Proposition~4.1]{IVKLPTrace}.
Here is a verification for four matrices that exhibits the
difference on the locus of repeated eigenvalues.

When \(2\) is invertible, put \(Y_i=x_i-b_i1/2\) and
\(s_{ij}=b(Y_iY_j)\). Moving \(Y_1\) round the product
by \(Y_1Y_i+Y_iY_1=s_{1i}1\) gives
\[
 2b(Y_1Y_2Y_3Y_4)
   =s_{12}s_{34}-s_{13}s_{24}+s_{14}s_{23}.
\]
Expanding back gives generation by the eighteen functions.
Over a field of characteristic two a polynomial expression
for \(t_{1234}\) would have a component of multidegree
\((1,1,1,1)\) expressing it by products of traces on proper
disjoint subsets. At \((1,1,E_{12},E_{21})\) every single
trace vanishes, and every pairing into two pairs has a
zero factor. Yet \(t_{1234}=1\).

For separation take two tuples with the same eighteen values
over an algebraically closed field of characteristic two.
If some matrix has distinct eigenvalues, choose the same
order for them in both tuples. As in the proof of
Theorem~\ref{ti:three}, the diagonal entries of all other
matrices and every product of an upper and a lower off-diagonal
entry are determined. For entries from different matrices use
the pair trace and the triple trace with the diagonal matrix
first, reversing a triple by~\eqref{ti:sum} if necessary.
Every term in the fourfold trace pairs its off-diagonal entries,
so the two values agree.

Otherwise subtract the common repeated eigenvalue at each
position. It suffices to compare the fourfold traces of the
remaining square-zero matrices \(N_i\), as all shorter terms
are known. If one vanishes the following identity is immediate.
In the other cases write \(N_i=u_i\ell_i\), a column times a row
with \(\ell_i(u_i)=0\), so \(\ell_i(v)=a_i\det(u_i,v)\).
Multiplication around the cycle now gives
\[
 b(N_1N_2N_3N_4)^2
    =\prod_{i=1}^4 b(N_iN_{i+1}),\qquad N_5=N_1.
\]
Indeed each side contains every \(a_i\) twice and each consecutive
determinant twice, with four sign changes on the right. Squaring
is injective on the field. Thus the fourfold trace is determined
on points even here. This last inference need not work over a
nonreduced ring.

\subsection{The comparison over the complex numbers}
\label{ti:complex}

One can see the dependence between the four choices without
choosing a frame. For traceless matrices over \(\mathbb C\),
put \(u_{ijk}=b(Y_iY_jY_k)\). For ordered triples of indices
\(I,J\) one has
\begin{equation}\label{ti:mixed}
 u_Iu_J=-\tfrac12\det(s_{ij})_{i\in I,j\in J}.
\end{equation}
In coordinates \((c,b,a)\) for
\(\left(\begin{smallmatrix}b&c\\a&-b\end{smallmatrix}\right)\)
the trace of a triple is alternating, hence a multiple of
the determinant of the three coordinate columns. On
\(\operatorname{diag}(1,-1),E_{12},E_{21}\) it is \(1\), the
coordinate determinant is \(-1\), and the pairing determinant
is \(-2\). This gives both the minus sign in the coordinate
formula and the coefficient in~\eqref{ti:mixed}. The alternating
sum of all six words has trace \(6u_I\), explaining the
coefficient \(18\) on the determinant side when the products
are brought to one side in
\citet[Theorem~3.4, p.~161]{IVDrenskyTrace}. The linear
relations there come from the alternating dependence of four
vectors in dimension three, paired in turn with each \(Y_p\).

With these coordinates, in equations (4) and (13) of
\citet[pp.~7 and 16]{IVElmerTrace} use the negative of the
displayed determinant and the factor \(-1/2\) in place of
\(-1/8\), respectively \citep[triple-trace comparison]{IVTraceReading}.
One may add a zero fourth matrix to the preceding test. The
argument in Lemma~4.1 there uses only a common nonzero factor.
Indeed if two tuples have the same pair traces and one
\(u_I\ne0\), the square fixes this value up to sign and the
mixed products fix \emph{all} the others with the same sign.
If every \(u_I=0\), the squares force the same vanishing on
the other tuple. Thus the sign comparison and vanishing
criterion are unchanged.

There are two further distinctions worth making.

\paragraph{How many functions?}
Minimality by inclusion for the listed functions
\citep[Theorem~1.1]{IVKLPTrace} concerns deletion from a fixed
list. For arbitrary choices of functions over \(\mathbb C\),
\citet[Theorems~1.4 and 1.6]{IVElmerTrace} gives lower and
upper bounds \(5m-5\) and \((m^2+9m-16)/2\) for \(m\ge3\)
matrices. They agree at ten for three matrices. For four
they give fifteen and eighteen. For \(m\ge5\) the upper bound
uses only \(3m-8\) linear combinations of the alternating
triple traces. The reason is that the vanishing of the maximal
minors of a three-by-\(m\) matrix can be tested by that many
linear combinations \citep[\S4, pp.~16--17]{IVElmerTrace}.
Where one combination is nonzero it fixes the common sign.

For the lower bound consider the variety of pairs of tuples
on which all invariants agree. Its two components for \(m\ge3\)
have dimensions \(4m+3\) and \(4m+2\), and their intersection
has dimension \(3m+4\)
\citep[\S3, especially Corollary~3.18]{IVElmerTrace}
\citep[Example~4.3]{IVElmerMatrix}.
In the trace-zero calculation the intersection is controlled
by a three-by-\(m\) matrix of rank at most two and two choices
of lines. Adding the same scalar part back on both sides
adds \(m\) dimensions. For the quotient itself the frame calculation gives
dimension \(3m-3\) for traceless tuples and \(4m-3\) for
arbitrary ones, each matrix after the third adding three
or four coordinates respectively.

Here is the connectedness argument with the dimensions
made explicit \citep[Proposition~2.8]{IVElmerTrace}.
If \(r\) functions separate, their \(r\) differences on the
two factors cut out this variety set-theoretically. Complete
at the zero pair in the ambient affine space of dimension
\(8m\). Its punctured spectrum is irreducible of dimension
\(8m-1\). If \(r\le5m-6\), the local connectedness theorem
\citep[XIII, Theorem~2.1]{IVSGA2Trace} with \(k=8m-2\)
says that removing a closed subset of dimension less than
\(8m-2-r\) from the punctured zero set cannot disconnect it.
But the two cones meet in dimension \(3m+4\), hence in
dimension \(3m+3\) after puncturing at the origin. Both
have points outside their intersection even after completion,
by faithful flatness. Removing this intersection disconnects
the punctured zero set, a contradiction. This explains why
the special bound for size two improves on the general bound
\((m-1)p^2+p\) of \citet[Theorems~1.13--1.14]{IVElmerMatrix}
at matrix size \(p=2\), for \(m>3\).

\paragraph{How many equations?}
The hypersurface for the shorter invariants should be compared
with the \emph{whole} invariant ring. For complex matrices of
size two the latter ceases to be a complete intersection at
four inputs \citep[pp.~228--229]{IVLeBruynTeranishi}. One can
see the obstruction in their local model without using the
general quiver description. Order the distinct eigenvalues
of the first matrix as in Theorem~\ref{ti:three}. Restricting to diagonal first matrices identifies the invariants
on this cover with the torus invariants. Indeed any such invariant
evaluated in eigenframes agrees on overlaps and thus descends.
There are now three remaining upper entries \(u_i\) and three lower
entries \(v_j\). The torus invariants in these six variables
are the nine products \(u_i v_j\), subject to the two-by-two
minors of the resulting three-by-three matrix. Indeed any
monomial in the products can be sorted by exchanging partners
with a minor, and the two sorted lists of indices determine
its image uniquely. The variety of rank at most one has
dimension five, since a nonzero product determines its two
vectors up to one scalar. At the zero product the nine minors
are independent quadrics and hence minimal generators of the
ideal, of height four. The freely varying diagonal coordinates
and the étale ordering of the first roots do not change this
obstruction. This is the two-distinct-characters case of the
local calculation in that paper.

\section{Six traces on the faces of a cube}
\label{ti:cube}

The trace of a word is unchanged by a cyclic shift. Thus
four distinct letters give six traces. Arrange them in three
opposite pairs by reversing the order. The six faces of a cube
will do. The point of the cube is that every edge now gives
an instance of the \emph{same} quadratic for three letters.
This is the idea on cote~83, scans~197--207
\citep{GrothCote83}. There are two questions. Do the
quadratics supply all the relations? And how much can one
recover from the edge sums alone? We treat the second question
over an arbitrary commutative ring, where even division by two
requires some care.

\subsection{The labels and the quadratics}
\label{ti:dictionary}

Write \(f=(i,j,k,l)\) up to cyclic shift and put
\(T_f=t_{ijkl}\). The edge \(ij\mid kl\) joins the faces
\(f\) and \(g=(j,i,k,l)\). Here \(i,j\) may be exchanged,
whereas reversing \(k,l\) gives the opposite edge. Indeed the
four adjacent transpositions on a cyclic word give the four
different faces other than itself and its reverse. To see the
vertices, delete one letter. Each cyclic triple occurs on
exactly three faces, corresponding to the three gaps for
inserting the missing letter. These faces meet at a vertex,
since each is adjacent to both others. Its opposite vertex
has the reversed triple. Thus the four body diagonals are
labelled by the four omitted letters. Along \(ij\mid kl\)
the endpoints omit \(i\) and \(j\), since precisely those
deletions agree on \(f,g\), as in the reading by Claude Opus~5.5 of pp.~202--206 and in
\citep[C07]{IVPro83Traces}.

The diagonal \(i\) carries \(b_i,c_i\) and the edge carries
\(t_{ij}\), unchanged at the opposite edge. Keep these
endpoint indices distinct from the indices in the vertex
quadratic on scan~205. For the vertex omitting \(i\), with
triple \((j,k,l)\), the two roots are \(t_{jkl},t_{lkj}\).
In \(\Sigma,\Pi\) of \eqref{ti:sum}, \eqref{ti:pi} the pair
trace beside \(b_j\) is \(t_{kl}\), the \emph{complementary}
pair to the edge going towards the vertex omitting \(j\).
In particular the product includes \(-4c_jc_kc_l\), as
observed by Claude Opus~5.5 on p.~204.

At the edge apply the same formulas to \(x_i,x_j,x_kx_l\).
Cyclic invariance gives exactly \(T_f,T_g\) as roots. In the
order of arguments \(b_1,b_2,b_3\), then \(c_1,c_2,c_3\),
then \(t_1,t_2,t_3\), we have
\begin{equation}\label{ti:edge}
\begin{aligned}
 T_f+T_g&=b_i t_{jkl}+b_j t_{kli}+t_{ij}t_{kl}-b_i b_j t_{kl},\\
 T_f T_g&=\Pi(b_i,b_j,t_{kl}\,;\ c_i,c_j,c_kc_l\,;\
                    t_{jkl},t_{kli},t_{ij}).
\end{aligned}
\end{equation}
The second line supplies the polynomial left blank on scan~207.
It uses \(q(x_kx_l)=c_kc_l\)
\citep[C10]{IVPro83Traces}
\citep[R83-28]{IVSA01Trace}
\citep[4305]{IVCote83Dossier}.

Two cautions about scan~201 matter here. First, parallel edges
need not give the same quadratic. The edges \(12\mid34\) and
\(34\mid12\) run in the same direction. They lie on the face
\(1234\) and have no common endpoint. For
\[
 (x_1,x_2,x_3,x_4)=(1,E_{21},E_{12},\operatorname{diag}(-1,1))
\]
their pairs are \((1,1)\) and \((1,-1)\). Both the sums and
the products differ over \(\mathbb Z\). The later equations
keep all twelve sums. There is no explicit retraction, as noted by Claude Opus~5.5 on p.~200 and in
\citep[C08, C22]{IVPro83Traces}
\citep[4303]{IVCote83Dossier}.
Second, even equality of the two coefficients only recovers
the unordered pair under further assumptions. Over a domain
substitute one root in the other factorization and use the
sum to recover its partner. Over \(\mathbb Z/4\) both
\((0,0)\) and \((2,2)\) give \(T^2\). Even a split separable
polynomial on a disconnected base allows different permutations
on different components \citep[C09]{IVPro83Traces}.

\subsection{A relation missed by the thirty-two equations}
\label{ti:missing}

Scan~207 counts \(4+4+6+8+6=28\) variables. There are four
vertex pairs and twelve edges, each giving a sum and a product
\citep[M207]{IVK83Four}
\citep[C11]{IVPro83Traces}. Even with the products above and
the extra equation \(F=0\) of~\eqref{ti:primitive}, these
equations do not generate the ideal of relations over
\(\mathbb Q\). Here is a test using the linear relations of
\citet[Theorem~3.4]{IVDrenskyTrace}.

With \(Y_i,s_{ij},u_{ijk}\) as in \S\ref{ti:complex}, take the
alternating dependence of four vectors in the three-dimensional
space of traceless matrices and pair it with \(Y_1\). This gives
\begin{equation}\label{ti:linear}
 s_{11}u_{234}-s_{12}u_{134}+s_{13}u_{124}-s_{14}u_{123}=0.
\end{equation}
Indeed, expand the determinant with a repeated coordinate row,
using the common volume factor computed in~\eqref{ti:mixed}.
The identity holds polynomially. Here \(s_{11}=b_1^2/2-2c_1\),
\(s_{ij}=t_{ij}-b_i b_j/2\) for distinct indices, and
\[
 u_{ijk}=t_{ijk}
 -\tfrac12(b_i t_{jk}+b_jt_{ki}+b_kt_{ij})+\tfrac12 b_ib_jb_k.
\]

In the dual numbers \(\mathbb Q[e]/(e^2)\), set every variable
to zero except
\[
 c_1=-1,\qquad t_{234}=e,\qquad t_{243}=-e
\]
with cyclic shifts understood. The short Gram determinant
vanishes. All sums vanish, and every term of a product is
zero or a multiple of \(e^2\). But the left hand side of
\eqref{ti:linear} is \(2e\). This distinguishes the ideals
without deciding whether their field-valued points agree.
For a test of all polynomial relations, use the saturation in
\S\ref{ti:rank} after expressing reversed triples by their sums
and propagating the fourfold trace along adjacent faces
by~\eqref{ti:edge}. The face graph is connected, so a spanning
tree suffices.

\subsection{Two parity tests}
\label{ti:parity}

Forget the matrices for a moment. Place values on the six
faces, and on each edge write the sum of its two face values.
The faces form the vertices of the dual octahedron. Its edges
join every two faces except opposite ones. Along two successive
edges of this graph, subtracting edge sums cancels the middle
face. Comparing two paths with the same ends gives the
relations on scans~201 and 203. In the twelve comparisons of
scan~203 one chooses an opposite pair of faces and one face
from each remaining pair, then compares the two matchings
between the opposite pair and the chosen two. There are
\(3\cdot2\cdot2=12\) choices, permuted transitively by
rotations. Fix the opposite pair and rotate about its axis
to see the four choices.

\begin{center}
\begin{minipage}{.98\linewidth}
\centering
\phantomsection\label{ti:diagram}
\setlength{\unitlength}{.45mm}
\newcommand{\TraceCubeFrame}{%
 \put(13,10){\line(1,0){74}}\put(13,60){\line(1,0){74}}
 \put(43,80){\line(1,0){74}}\put(43,30){\line(1,0){74}}
 \put(13,10){\line(0,1){50}}\put(87,10){\line(0,1){50}}
 \put(43,30){\line(0,1){50}}\put(117,30){\line(0,1){50}}
 \put(13,10){\line(3,2){30}}\put(87,10){\line(3,2){30}}
 \put(13,60){\line(3,2){30}}\put(87,60){\line(3,2){30}}
 \put(13,60){\circle*{2.6}}\put(117,30){\circle*{2.6}}
 \put(9,65){\makebox(0,0){\(O\)}}\put(125,29){\makebox(0,0){\(O'\)}}}
\footnotesize
\begin{picture}(136,94)
\TraceCubeFrame
\put(37,84){\makebox(0,0){\(A\)}}\put(92,6){\makebox(0,0){\(A'\)}}
\put(7,7){\makebox(0,0){\(B\)}}\put(123,83){\makebox(0,0){\(B'\)}}
\put(83,65){\makebox(0,0){\(C\)}}\put(50,35){\makebox(0,0){\(C'\)}}
\put(23,75){\makebox(0,0){\(a\)}}\put(7,38){\makebox(0,0){\(b\)}}
\put(62,55){\makebox(0,0){\(c\)}}\put(106,15){\makebox(0,0){\(a'\)}}
\put(124,54){\makebox(0,0){\(b'\)}}\put(68,35){\makebox(0,0){\(c'\)}}
\put(33,16){\makebox(0,0){\(\alpha\)}}\put(78,86){\makebox(0,0){\(\beta\)}}
\put(94,43){\makebox(0,0){\(\gamma\)}}\put(36,43){\makebox(0,0){\(\alpha'\)}}
\put(106,65){\makebox(0,0){\(\beta'\)}}\put(55,4){\makebox(0,0){\(\gamma'\)}}
\end{picture}\hfill
\begin{picture}(136,94)
\TraceCubeFrame
\put(23,75){\makebox(0,0){\(d\)}}\put(7,38){\makebox(0,0){\(u\)}}
\put(61,55){\makebox(0,0){\(a\)}}\put(110,13){\makebox(0,0){\(b+h\)}}
\put(124,54){\makebox(0,0){\(v'\)}}\put(65,36){\makebox(0,0){\(c+h\)}}
\put(27,27){\makebox(0,0){\(d+h\)}}\put(78,86){\makebox(0,0){\(c\)}}
\put(94,43){\makebox(0,0){\(v\)}}\put(36,43){\makebox(0,0){\(u'\)}}
\put(106,65){\makebox(0,0){\(b\)}}\put(55,4){\makebox(0,0){\(z\)}}
\end{picture}\par
\normalsize\smallskip
\textit{Two ways of choosing the six edges.}
On the left take the two stars at \(O,O'\) (scans~213--217).
On the right start with the upper square and \(z,u\)
(scans~209--211). Here \(h=z-a\), \(v=u+b-d\), and adding
\(c-a\) to \(u,v\) gives \(u',v'\). Letters are local to
each drawing.
\end{minipage}
\end{center}

Use the left drawing. The face through \(O\) containing
\(b,c\) has value \(X_a\), and its opposite has value \(X'_a\).
Use cyclic notation for the others. Then
\[
 a=X_b+X_c,\qquad
 \alpha=X'_b+X_c,\qquad \beta'=X_b+X'_c,\qquad
 a'=X'_b+X'_c .
\]
Thus the differences \(\delta_i\) of opposite face values
\(X'_i-X_i\), for \(i=a,b,c\), are visible even when the
values themselves cannot be recovered.

\begin{proposition}\label{ti:extend}
Over a commutative ring \(R\), write
\(\varepsilon=(a'-a,b'-b,c'-c)\).
The two stars extend to edge values satisfying all twelve
comparisons if and only if
\(\varepsilon_1+\varepsilon_2+\varepsilon_3\in 2R\).
Once all twelve edge values satisfy the comparisons, they
come from face values if and only if \(a+b+c\in 2R\).
In each step the freedom is one element of
\(R[2]=\{t\in R:2t=0\}\).
\end{proposition}

\begin{proof}\label{ti:extend:proof}
Write \(d_1=\beta-c,\ d_2=\alpha-a,\ d_3=\gamma-b\).
These will be the three differences just described.
In the notation of the left drawing the twelve equations
of scan~203, in their two groups, read
\[
\begin{array}{ll}
 a+c'=\beta+\alpha & a+\gamma=b+\beta'\\
 a+b'=\alpha'+\beta' &a'+\alpha'=b'+\alpha\\
 b+a'=\alpha+\gamma & b+\beta=c+\alpha'\\
 b+c'=\gamma'+\alpha' & b'+\gamma'=c'+\gamma\\
 c+b'=\gamma+\beta & c+\alpha=a+\gamma'\\
 c+a'=\beta'+\gamma' & c'+\beta'=a'+\beta .
\end{array}
\]
Here \(\alpha'=AC'\) in the second row on the left agrees
with the repeated index in the margin
\citep[K83-13, M203]{IVK83Four}. The odd rows on the left give
\begin{equation}\label{ti:deltas}
 d_2+d_3=\varepsilon_1,\qquad
 d_3+d_1=\varepsilon_2,\qquad
 d_1+d_2=\varepsilon_3 .
\end{equation}
The odd rows on the right give
\(\beta'=a+d_3,\ \alpha'=b+d_1,\ \gamma'=c+d_2\).
Substitution gives all the even rows. Thus the six parameters
\(a,b,c,d_1,d_2,d_3\) are free. Given both stars instead,
put \(H=d_1+d_2+d_3\). Necessarily \(2H=\sum_i\varepsilon_i\),
and any such \(H\) works by taking \(d_i=H-\varepsilon_i\).
Changing \(H\) adds the same element of \(R[2]\) to the six
Greek letters.

Similarly choose \(K\) with \(2K=a+b+c\), as would hold for
\(K=X_a+X_b+X_c\). Then
\[
 (X_a,X_b,X_c)=(K-a,K-b,K-c),\qquad
 (X'_a,X'_b,X'_c)=(X_a,X_b,X_c)+(d_1,d_2,d_3).
\]
These give all six faces and reproduce all twelve edges.
Changing \(K\) translates every face by the same element of
\(R[2]\).
\end{proof}

The distinction explains the range of the injectivity argument
from odd circuits on p.~202 as read by Claude Opus~5.5.
A zero edge sum changes sign along each step. A triangle forces
twice the value to vanish. Hence injectivity holds precisely
when \(R[2]=0\). Over \(\mathbb Z\) the image has index two
in the lattice cut out by the twelve comparisons. Twelve ones
satisfy them all but give \(a+b+c=3\)
\citep[C14--C16]{IVPro83Traces}
\citep[4304, 4307]{IVCote83Dossier}. The marginal observation
about three edges on scan~203 is visible here too. Choose edges
covering each face exactly once. Their sum is the sum of all
six faces. Even for abstract solutions it is
\(a+b+c+d_1+d_2+d_3\). Indeed one edge uses each pair of
axes, and each primed face contributes its difference once.

\paragraph{Which rows can be omitted?}
The second column sums to zero, as the margin says
\citep[M203]{IVK83Four}. After the three odd equations there,
the even ones equate the three residuals of~\eqref{ti:deltas}
in pairs. That gives two more independent rows. The first
column alone has a different defect. After its odd rows set
\[
 x=\beta'-a-d_3,\qquad y=\alpha'-b-d_1,\qquad z=\gamma'-c-d_2.
\]
Its even rows say \(x+y=y+z=z+x=0\). This allows
\(x=y=z\in R[2]\). These eliminations use unit pivots until
the final \(2x=0\). Thus the first group has Smith factors
\(1,1,1,1,1,2\), the second five units, and the full system
six units \citep[C12--C13]{IVPro83Traces}. Six equations of
full rational rank can lose a condition modulo two.

\paragraph{Reading the differences.}
The \(d_i\) are \(\delta,\delta',\delta''\) on scans~213--217.
The solved expressions give
\[
 b-\gamma=\alpha-a'=\alpha'-b'=a-\beta'=-d_3 .
\]
This sign agrees with the current transcription of scan~213
and the second reading \citep[K83-14, scan~213]{IVK83Four}.
An earlier reading gives \(+d_3\) at the end of the chain
\citep[C17]{IVPro83Traces}. The four expressions agree with
one another, so changing only \(\gamma\) would not reconcile
them. The third difference under the sum on scan~215 is
\(c'-c=\varepsilon_3\), despite the repeated subscript \(2\).
When two is a unit we can now read the half-sums on scan~217,
for instance \(2\alpha=a+a'-(b'-b)+(c'-c)\).
At no point is a choice of half needed to pass from the full
edge data to the three differences.

\subsection{Why the two determinants differ}
\label{ti:transition}

There are two kinds of face data here. Start with \(X_a\)
on a face, form the edge sums, then add the four edge sums
around that face. Call the result \(\varphi_a\). It is
\(b+c+\alpha'+\gamma=2(b+c)+\varepsilon_1\).
On the opposite face one gets \(2(b'+c')-\varepsilon_1\).
Cycle the letters. In particular the intermediate addition
for \(\varphi_{c'}\) on scan~217 needs \(a'+b'\) in the first
parenthesis to give the simplified formula on its right.
With \(J\) the three by three matrix of ones, put
\[
 M=2J-3I,\qquad
 L=\begin{pmatrix}M&I\\ I&M\end{pmatrix}.
\]
Thus \(L\) takes the two stars in order \(a,b,c,a',b',c'\)
to the two triples of boundary sums in the same order.

\begin{proposition}\label{ti:charts}
The boundary sum matrix \(L\) has determinant \(512\).
In the six coordinates of the right drawing the boundary
sums in the order of scan~211 have determinant \(1024\).
The change from right to left identifies the integer parameters
of the right drawing with the index-two lattice of extendible
stars.
\end{proposition}

\begin{proof}\label{ti:charts:proof}
Since \(J^2=3J\), one has \(M^2=9I\). Send the input columns
\(P,P'\) first to \(P,V=MP+P'\). The outputs are
\[
 (V,P+MP')=(V,MV-8P).
\]
Subtract \(M\) times the first output from the second. This
gives determinant \(8^3\) and Smith factors \(1,1,1,8,8,8\).
The calculation is integral, including the block exchange.

Return to the right drawing, where \(z\) is the letter \(a'\)
of scan~209, and \(h=z-a\). The upper edges in order are
\(a,b,c,d\). Each lower partner adds \(h\) and the four
verticals in order from the front left are
\(u,v,v+c-a,u+c-a\), with \(v=u+b-d\). Indeed
\(d-b=u-v\) says both \(d+v=b+u\) and \(d-u=b-v\).
To verify this parametrization on all solutions, read off
the six edges on the right, in the notation of the left
drawing, as
\[
 (a,b,c,d,z,u)_{\rm right}=(c,\beta',\beta,a,\gamma',b)_{\rm left}.
\]
In particular \(h=d_2\), \(b_{\rm right}-d_{\rm right}=d_3\)
and \(c_{\rm right}-a_{\rm right}=d_1\).
These read off the six free parameters by integer operations,
proving the formulas for the other six edges in both directions.

Read the two stars instead. This gives the change of coordinates
\begin{equation}\label{ti:matrixT}
 T(a,b,c,d,z,u)=(d,u,a,\ b+h,v+c-a,c+h).
\end{equation}
Its determinant is \(-2\). For example, after taking out
\(d,u,a\), the remaining three outputs have coefficients
\(\left(\begin{smallmatrix}1&0&1\\1&1&0\\0&1&1\end{smallmatrix}\right)\)
on \(b,c,z\). Proposition~\ref{ti:extend} identifies the image.
The upper and lower boundaries are the \(b,b'\) rows on the
left, the front and back the \(a,a'\) rows, and the remaining
two the \(c,c'\) rows. Thus the matrix is \(LT\) with rows
in order \(2,5,1,4,3,6\), an odd permutation.

One can also see the Smith factors directly. Extendibility
over \(\mathbb Z\) means that the sum of the entries of
\(P'-P\) is even. Each column of \(M\) sums to three, so
this says precisely that the entries of \(V\) have even sum.
In the reduced outputs \((V,-8P)\) there is no restriction
on \(P\). The factors are therefore \(1,1,2,8,8,8\).
\end{proof}

\paragraph{Comparing the working sheets.}
The numerical determinants \(1024\) and \(512\) were computed
in the reading of pp.~210 and 218 by Claude Opus~5.5.
The coordinate question is raised in
\citet[C18--C20]{IVPro83Traces} and
\citet[4306--4308]{IVCote83Dossier}. It matters which formula
one takes for the front boundary. The drawing on scan~209 gives
\(a+u+z+v=a+b-d+z+2u\). Scan~211 uses \(a-b+d+z+2u\)
in that row. The other five rows agree. The literal matrix
on scan~211 is
\[
 C=\begin{pmatrix}
 1&1&1&1&0&0\\
 -3&1&1&1&4&0\\
 1&-1&0&1&1&2\\
 -3&1&4&-1&1&2\\
 -2&0&1&2&1&2\\
 -2&4&1&-2&1&2
 \end{pmatrix}.
\]
For either row choice the four first-row minors used there
are \(256,-256,256,-256\) before the alternating signs.
The equality of determinants hides a difference over the
integers. For \(C\) the gcds of the minors in sizes one
through six are \(1,1,2,8,64,1024\), giving Smith factors
\(1,1,2,4,8,16\). One way to reproduce the calculation is to
start with the empty minor \(1\). For each pair of increasing
index sets \(U,W\) of size \(j\), expand along \(i=\min U\),
summing \((-1)^{1+k}C_{i,w_k}\) times the preceding minor
with \(i,w_k\) deleted. Take the gcd of these
\(\binom{6}{j}^2\) integers. For the drawing, replace the
third row by \((1,1,0,-1,1,2)\). The fourth and fifth gcds
become \(16,128\).

On scan~219 the calculation \(\det M=27\) is correct.
Replacing the four blocks by their determinants gives
\(27^2-1=728\), whereas the elimination above gives \(512\)
\citep[R83-29]{IVSA01Trace}
\citep[83-I13]{IVTraceReading}. In particular the conclusion
that the determinant is prime to three survives. The matrix
from scan~217 and the text of record on scan~219 have
\(-1\) at top left. The overwritten entry was queried in
the earlier readings \citep[K83-14, R219]{IVK83Four}
\citep[C19]{IVPro83Traces}. Changing that entry alone to
\(+1\) would give \(384\), since the top left entry of
\(L^{-1}\) is \(-1/8\). The formulas on scan~217 fix the
map independently of the handwriting.

Finally the quantities of scan~221 are
\(\lambda=a+a'\), \(\mu=b+b'\), \(\nu=c+c'\).
For example \(\lambda=\alpha+\beta'\) by~\eqref{ti:deltas},
so the two opposite pairs in that direction have equal
\emph{totals}. We recover
\(\varphi_a+\varphi_{a'}=2(\mu+\nu)\), with the plus signs
following directly from scan~217
\citep[K83-14, M221]{IVK83Four}
\citep[C21]{IVPro83Traces}. Passing from \(a,a'\) to their
sum and difference has determinant two. In characteristic
two those two data coincide. This is why the individual
edges in the drawings still matter.
\chapter{Reconstruction from basis triangles}\label{ch:basis-triangles}
\noindent\textit{Methods: unit increments, transport between frames, component stabilizers, and finite paths through homotopies.}

The additions belonging to bases determine one copy of the additive module on each connected component of the basis graph. For a nonzero commutative ring \(A\) additively generated by its units, Theorem~\ref{bt:thm-basis-envelope} identifies Grothendieck's proposed presentation with the direct sum of these copies. Theorem~\ref{bt:thm-basis-symmetries} then determines every symmetry respecting the triangles and scalar units: it is an invertible matrix on each component, and these matrices permute the components. The proof constructs the inverse to the vector map by telescoping unit increments and shows that this inverse agrees across any two bases sharing a vector.

There are two further questions about lost information. Can one
work with a single determinant type? Section~\ref{bt:sec-link-components}
explains exactly what its frames remember at a vertex. What
happens when one identifies more scalar multiples?
Theorem~\ref{bt:thm-unit-surface} tests when the triangles still
form a surface.

The proofs of the additive and symmetry results have six steps.
\begin{enumerate}
\item A primitive vector has an explicit complementary vector, and every defining addition lies within one graph component. The presentation is therefore the direct sum of its component presentations.
\item The increments \([f+te]-[f]\) define an additive function of \(t\). Comparing frames along a finite basis path gives the inverse on every component and the exact kernel of the vector map.
\item Triangle preservation gives partial addition, and scalar-unit equivariance promotes the resulting additive extension to a matrix. The explicit component coordinates give the complete wreath-product law and the determinant-type criterion.
\item The quotient \(a\mapsto A^\times a\) induces an equivariant bijection on components. Its degree-zero homology gives the coefficient-weighted isomorphism in Proposition~\ref{bt:prop-basis-projective-homology}, with its inverse specified component by component.
\item For continuous-function rings, a uniformly close pair of sphere-valued maps has a common complementary vector. A compact homotopy consequently gives a finite basis path, identifying the components with homotopy classes in Theorem~\ref{bt:thm-basis-functions}.
\item Winding signs and explicit kernel classes give the circle obstructions. The displayed finite-field maps test the scalar and basis requirements, while the Euclidean algorithm and a unit-pivot construction prove the integer and residue-ring cases.
\end{enumerate}

Grothendieck's cote~79, archive pages~80--81 (scan files~81--82), proposes the reconstruction and marks the elementary-generation step for checking. Archive page~81 contains the partial-addition and unit-equivariance equations~(21)--(22). Archive page~82 (scan file~83), equations~(23)--(24), gives the abelian presentation and its exactness question; archive page~83 (scan file~84) discusses additive automorphisms and the prime-ring case \citep{GrothCote79}.

The three main results are Theorems~A--C of the AI-produced paper \emph{Grothendieck's reconstruction from basis triangles: the additive envelope and all its symmetries} \citep{BasisTrianglesComplete2026}. The integer and residue presentations also occur in \emph{Noncongruence towers of simultaneous triangulations, after Grothendieck}, Theorem~7.1 \citep{Triangulated2026}.

Blunck and Havlicek's component theorem and componentwise automorphism construction, Hutchinson's row-graph formulation, Hatcher's degree and cohomology classifications, and the projective tuple complex of Mirzaii and Torres P\'erez are used at the precise maps and hypotheses printed below. These human results retain their authorship; the present proofs specify their passage to primitive columns and to the basis-addition presentation.

What happens without the hypothesis on the units?
Theorem~\ref{bt:thm-semilocal-addition} proves additive recovery
for all commutative semilocal rings. By contrast,
Theorem~\ref{bt:thm-polynomial-addition} exhibits independent
missing sums in a connected graph over \(k[t]\).

For the inverse problem one may start directly at
\S\ref{bt:sec-frame-recovery}. Its input consists only of
triangles of one type, with the antipode in the actual-vector
case. The frame moves recover a module, and the distinction
between a module and a module up to sign appears in
Proposition~\ref{bt:prop-sign-lift}.

Section~\ref{bt:sec-common-edges-gauge} treats Grothendieck's
separated gauge family: a common edge recovers the gauge and its
parameter through the incidence and star maps. The complete stabilizer
quotient and the repeated-star square retain the wider incidence data.
Conrad's orbit method and hexagon figures supply the explicitly credited
orbit calculations; the shared errata collection retains the two local
source corrections and their surviving conclusions.

\section{Definitions and the three main results}
Let \(A\) be a nonzero commutative ring with identity, and put \(M=A^2\). Vectors are columns. A vector \(a=(a_1,a_2)^t\) is \emph{primitive}, or \emph{unimodular}, if \(Aa_1+Aa_2=A\). We write \(M^*=\operatorname{Prim}(A^2)\). The superscript here denotes primitive vectors, whereas \(A^\times\) denotes the multiplicative group of units. Two vectors form a basis precisely when their determinant is a unit.

\Needspace{5\baselineskip}
\begin{definition}[Basis graph and triangles]\label{bt:def-basis-graph}
The graph \(\mathcal B(A)\) has vertex set \(M^*\), with an edge between \(a\) and \(b\) if \(\det(a,b)\in A^\times\). Its set of connected components is \(\mathcal C(A)\). A \emph{basis triangle} is the unordered three-element set
\[
                         \{a,b,-a-b\}
\]
for a basis \((a,b)\) of \(M\). A \emph{unit-equivariant triangle symmetry} is a bijection \(F:M^*\to M^*\) such that \(F(ua)=uF(a)\) for every \(u\in A^\times\) and such that \(F\) and \(F^{-1}\) send basis triangles to basis triangles.
\end{definition}

Every pair in a basis triangle is a basis. Consequently the three vectors are distinct, also in characteristics two and three. The determinant of an ordered pair of its vertices has a well-defined class in \(A^\times/\{1,-1\}\): a permutation changes it by at most a sign. We call this the \emph{determinant type} of the triangle. The quotient uses the actual global subgroup \(\{1,-1\}\subset A^\times\). An equality of types means equality after multiplication by one of these two ring elements.

\Needspace{5\baselineskip}
\begin{definition}[Universal additive presentation]\label{bt:def-basis-envelope}
Let \(\mathcal U(A^2)\) be the abelian group with one generator \([a]\) for every \(a\in M^*\) and the relations
\begin{equation}\label{bt:eq-basis-relations}
 [-a]=-[a],\qquad [a+b]=[a]+[b]
                 \quad\text{if }\det(a,b)\in A^\times.
\end{equation}
There is a canonical homomorphism
\[
 q_A:\mathcal U(A^2)\longrightarrow (A^2,+),\qquad [a]\longmapsto a.
\]
This is a presentation in the category of abelian groups; its induced \(A\)-module structure is constructed in Corollary~\ref{bt:cor-basis-universal-maps}.
\end{definition}

\Needspace{5\baselineskip}
\begin{remark}[Redundant antipodal relation]\label{bt:rem-basis-antipodal}\label{bt:rem-basis-antipodal:proof}
The antipodal relation is redundant, even without additive unit generation. Choose a complement \(b\) of \(a\). Both \((a,b)\) and \((a+b,-a)\) are bases, so the two basis-addition relations give \([a+b]=[a]+[b]\) and \([b]=[a+b]+[-a]\). Subtracting gives \([-a]=-[a]\). We keep both relations displayed to match Grothendieck's proposed presentation.
\end{remark}

An additive map on all of \(M\) restricts to a map satisfying the equations in \eqref{bt:eq-basis-relations}. The converse is the question: do those partially specified additions already force every additive relation in \(M\)? The answer is affirmative in each individual connected component, under the following ring hypothesis.

Throughout Theorems~\ref{bt:thm-basis-envelope} and~\ref{bt:thm-basis-symmetries}, assume that the additive group of \(A\) is generated by \(A^\times\). Equivalently, every element of \(A\) is a finite sum of units, because the negative of a unit is again a unit. The number of summands is allowed to depend on the element. In particular this is not a bound on unit-sum length.

\subsection{Three main theorems}

\Needspace{5\baselineskip}
\begin{theorem}[The complete additive presentation]\label{bt:thm-basis-envelope}
Let \(A\) be a nonzero commutative unital ring additively generated by its units. For each \(c\in\mathcal C(A)\), let \(M_c\) be a copy of the additive group \(A^2\). Then
\begin{equation}\label{bt:eq-basis-main-isomorphism}
 \Phi_A:\mathcal U(A^2)\xrightarrow{\ \sim\ }
                 \bigoplus_{c\in\mathcal C(A)}M_c,
 \qquad [a]\longmapsto a\text{ in }M_{c(a)},
\end{equation}
is a canonical isomorphism, where \(c(a)\) is the component containing \(a\). Under this isomorphism, \(q_A\) is summation of the coordinates. Thus \(q_A\) is surjective, and it is an isomorphism if and only if \(\mathcal B(A)\) is connected. After choosing \(c_0\in\mathcal C(A)\), there is an isomorphism
\begin{equation}\label{bt:eq-basis-main-kernel}
 \bigoplus_{c\ne c_0}(A^2,+)\xrightarrow{\ \sim\ }\ker q_A,
 \qquad x\text{ in the }c\text{ summand}\longmapsto
                 \Phi_A^{-1}(x_c-x_{c_0}).
\end{equation}
All direct sums are algebraic direct sums, with finite support for each element.
\end{theorem}

The displayed inverse on each component proves that every element of the kernel is a finite sum of the specified differences between copies of \(A^2\).

Let \(\operatorname{E}_2(A)\) be the group generated by elementary matrices, and let \(\operatorname{GE}_2(A)\) be the subgroup of \(\GL_2(A)\) generated by elementary matrices and invertible diagonal matrices. The standard component \(c_0\) contains \(e_1=(1,0)^t\) and \(e_2=(0,1)^t\).

\Needspace{5\baselineskip}
\begin{theorem}[All triangle symmetries]\label{bt:thm-basis-symmetries}
Under the hypotheses of Theorem~\ref{bt:thm-basis-envelope}, every unit-equivariant triangle symmetry has a unique description
\begin{equation}\label{bt:eq-basis-piecewise}
                         F(a)=L_c a\quad(a\in c),
\end{equation}
where \(L_c\in\GL_2(A)\) for each \(c\in\mathcal C(A)\) and the assignment \(c\mapsto L_c(c)\) is a permutation of \(\mathcal C(A)\). Conversely, every such family defines a unit-equivariant triangle symmetry. It preserves every determinant type if and only if
\[
                         \det L_c\in\{1,-1\}\quad(c\in\mathcal C(A)).
\]
The stabilizer of \(c_0\) in \(\GL_2(A)\) is \(\operatorname{GE}_2(A)\). Choosing a matrix identifying \(c_0\) with each component gives a noncanonical group isomorphism
\begin{equation}\label{bt:eq-basis-wreath}
 \Aut_{A^\times}(\text{basis triangles})
       \cong \operatorname{GE}_2(A)^{\mathcal C(A)}\rtimes\operatorname{Sym}(\mathcal C(A)),
\end{equation}
where the product on the right is unrestricted and the symmetric group permutes its factors. In particular, every unit-equivariant triangle symmetry is globally \(A\)-linear if and only if \(\mathcal B(A)\) is connected, equivalently \(\operatorname{GE}_2(A)=\GL_2(A)\). The same equivalence holds if one restricts to symmetries preserving every determinant type.
\end{theorem}

\sourcecredit{Blunck and Havlicek, Theorem~3.2 and proof, author version pp.~3--4, give the component and stabilizer assertions \citep{BlunckHavlicek2001}. Their \S4 and Theorem~4.1, pp.~4--5, give the componentwise automorphism construction. Lemma~\ref{bt:lem-basis-projective-components} supplies the exact equivariant component map. The complete matrix extension for this triangle structure is Theorem~B of \citet{BasisTrianglesComplete2026}, proved here by the additive presentation.}

\Needspace{5\baselineskip}
\begin{theorem}[Continuous-function rings]\label{bt:thm-basis-functions}
Let \(X\) be a nonempty compact Hausdorff space, let \(\mathbb K\) be \(\R\) or \(\C\), let \(d=\dim_\R\mathbb K\), and put \(A=C(X,\mathbb K)\). Every element of \(A\) is a sum of two units. A vector \(a\in A^2\) is primitive exactly when \(a(x)\ne0\) for every \(x\in X\). Its normalized map
\[
 \widehat a:X\longrightarrow S^{2d-1},\qquad
                         \widehat a(x)=a(x)/\|a(x)\|
\]
induces a bijection
\begin{equation}\label{bt:eq-basis-homotopy-components}
                  \mathcal C(A)\xrightarrow{\ \sim\ }[X,S^{2d-1}].
\end{equation}
Here brackets mean unbased homotopy classes. Therefore
\begin{equation}\label{bt:eq-basis-function-envelope}
 \mathcal U(C(X,\mathbb K)^2)
       \cong\bigoplus_{\alpha\in[X,S^{2d-1}]}(C(X,\mathbb K)^2,+),
\end{equation}
and Theorem~\ref{bt:thm-basis-symmetries} describes all its unit-equivariant triangle symmetries. For \(X=S^{2d-1}\) the components are indexed by degree \(k\in\Z\), the constant component has index zero, and
\begin{equation}\label{bt:eq-basis-sphere-kernel}
 \ker q_A\cong\bigoplus_{k\in\Z\setminus\{0\}}
                         (C(S^{2d-1},\mathbb K)^2,+).
\end{equation}
For a finite CW complex \(X\) and \(\mathbb K=\R\), the index set in \eqref{bt:eq-basis-function-envelope} may equivalently be written \(H^1(X;\Z)\).
\end{theorem}

The real-circle and complex-three-sphere formulas compute the entire kernel by the degree indexing. The component bijection in \eqref{bt:eq-basis-homotopy-components} has the stated compact-Hausdorff domain; its finite-CW specialization is given by the explicit cohomology map in the proof.

\section{The additive presentation on a component}

This section proves Theorem~\ref{bt:thm-basis-envelope} without inserting any module relations into Definition~\ref{bt:def-basis-envelope}.

\Needspace{5\baselineskip}
\begin{lemma}[Completion and separation of relations]\label{bt:lem-basis-component-split}
A vector is primitive if and only if it is the first column of an invertible matrix. Every primitive vector has a completion of determinant one. Every relation in \eqref{bt:eq-basis-relations} is supported in one component of \(\mathcal B(A)\). If \(\mathcal U_c\) is the abelian presentation with generators \([a]\), \(a\in c\), and the relations supported in \(c\), then
\[
                         \mathcal U(A^2)=\bigoplus_{c\in\mathcal C(A)}\mathcal U_c.
\]
The map \(q_A\) restricts to a vector homomorphism \(q_c:\mathcal U_c\to A^2\).
\end{lemma}
\begin{proof}\label{bt:lem-basis-component-split:proof}
Write \(a=(x,y)^t\) and choose \(r,s\in A\) with \(rx+sy=1\). Then \(b=(-s,r)^t\) satisfies \(\det(a,b)=1\). Conversely, the first row of the inverse of an invertible matrix with first column \(a\) supplies a B\'ezout identity for the coordinates of \(a\). This proves the equivalence and the determinant-one completion, and shows that there are no isolated vertices. If \((a,b)\) is a basis, then \(a+b\) is adjacent to both \(a\) and \(b\). Also \(a\) and \(-a\) are both adjacent to any complement of \(a\). The generators in either type of relation consequently lie in one component. The free abelian group on all primitive vectors is the direct sum of the free groups on the component sets, and its relation subgroup is the direct sum of their relation subgroups. Taking the quotient proves the asserted splitting.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}[Scalar increments from basis additions]\label{bt:lem-basis-increments}
Assume \(A\) is additively generated by units. Fix a basis \((e,f)\) in a component \(c\). The maps
\begin{equation}\label{bt:eq-basis-alpha}
 \alpha_e(t)=[f+te]-[f],\qquad
 \alpha_f(t)=[e+tf]-[e]\qquad(t\in A)
\end{equation}
are additive maps from \((A,+)\) to \(\mathcal U_c\). For every unit \(u\),
\[
                         \alpha_e(u)=[ue],\qquad\alpha_f(u)=[uf].
\]
For all \(t\in A\) and \(u\in A^\times\),
\begin{equation}\label{bt:eq-basis-unit-coordinate}
                         [te+uf]=\alpha_e(t)+\alpha_f(u).
\end{equation}
\end{lemma}
\begin{proof}\label{bt:lem-basis-increments:proof}
For every \(t\in A\) and unit \(v\), the pair \((f+te,ve)\) is a basis, since its determinant is \(-v\det(e,f)\). Its relation is
\begin{equation}\label{bt:eq-basis-unit-increment}
                  [f+(t+v)e]-[f+te]=[ve].
\end{equation}
If \(t=v_1+\cdots+v_r\) with all \(v_i\) units, successive use of \eqref{bt:eq-basis-unit-increment} gives
\begin{equation}\label{bt:eq-basis-telescope}
                         \alpha_e(t)=\sum_{i=1}^r[v_i e].
\end{equation}
The right side is independent of the chosen unit decomposition because it equals the left side in the given presentation. Concatenating decompositions of \(s\) and \(t\) shows that \(\alpha_e(s+t)=\alpha_e(s)+\alpha_e(t)\). The empty decomposition treats zero. Taking a one-term decomposition proves \(\alpha_e(u)=[ue]\). Interchanging \(e\) and \(f\) proves the assertions for \(\alpha_f\).

The same calculation may be started at the primitive vector \(uf\). Indeed \((uf+se,ve)\) is a basis whenever \(u,v\) are units. Telescoping along the same decomposition of \(t\) gives
\[
                         [uf+te]-[uf]=\sum_{i=1}^r[v_i e]=\alpha_e(t).
\]
Together with \([uf]=\alpha_f(u)\), this is \eqref{bt:eq-basis-unit-coordinate}.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}[Compatibility between frames]\label{bt:lem-basis-frame-compatibility}
Assume that \(A\) is additively generated by units. For a basis \((e,f)\) in \(c\), define an additive map
\begin{equation}\label{bt:eq-basis-frame-map}
 T_{e,f}:A^2\longrightarrow\mathcal U_c,\qquad
                  T_{e,f}(se+tf)=\alpha_e(s)+\alpha_f(t).
\end{equation}
Then \(q_cT_{e,f}=\id\). If two bases in \(c\) share a vector, their maps \(T\) are equal. Consequently \(T_{e,f}(a)=[a]\) for every primitive \(a\in c\).
\end{lemma}
\begin{proof}\label{bt:lem-basis-frame-compatibility:proof}
The coordinates of a vector in a basis are unique. Lemma~\ref{bt:lem-basis-increments} therefore makes \eqref{bt:eq-basis-frame-map} an additive map. The definitions give \(q_c\alpha_e(s)=se\) and \(q_c\alpha_f(t)=tf\), proving the first assertion.

Consider a second basis \((e,g)\) sharing its first vector with \((e,f)\). There are \(t\in A\) and \(u\in A^\times\) with \(g=te+uf\). For each unit \(\lambda\), \eqref{bt:eq-basis-unit-coordinate}, applied to \(\lambda t\) and \(\lambda u\), gives
\[
 T_{e,f}(\lambda g)=\alpha_e(\lambda t)+\alpha_f(\lambda u)
                         =[\lambda g].
\]
It also gives \(T_{e,f}(\lambda e)=[\lambda e]\). The construction of \(T_{e,g}\) has these same values on every unit multiple of \(e\) and \(g\). Those vectors generate the additive group \(A^2\): express each coefficient in the basis \((e,g)\) as a sum of units. Thus \(T_{e,f}=T_{e,g}\). Interchanging the order of a basis leaves its map \(T\) unchanged by its definition. This also proves equality for bases sharing their second vector or sharing a vector in different positions.

Now take a finite graph path from \(e\) to \(a\). Its consecutive edges are bases sharing a vertex. The original basis \((e,f)\) and the first edge also share \(e\). Repeated comparison makes all their maps \(T\) equal. For the last edge the construction sends its endpoint \(a\) to \([a]\), because \(1\) is a unit. This proves the final assertion. The zero-length path is covered by the same value at \(e\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bt:thm-basis-envelope}]\label{bt:thm-basis-envelope:proof}
For each component choose a basis \((e,f)\) in it, which exists by Lemma~\ref{bt:lem-basis-component-split}. Lemma~\ref{bt:lem-basis-frame-compatibility} proves \(q_cT_{e,f}=\id\) on \(A^2\) and \(T_{e,f}q_c=\id\) on every generator of \(\mathcal U_c\). Hence \(q_c\) is an isomorphism, and its inverse is independent of the chosen basis. Summing these isomorphisms in the splitting of Lemma~\ref{bt:lem-basis-component-split} proves \eqref{bt:eq-basis-main-isomorphism}. The formula on generators proves that the isomorphism is canonical and that \(q_A\) is summation.

Each component summand maps onto \(A^2\), so \(q_A\) is surjective. A summation map from one copy is injective. From two distinct copies it is not: for any nonzero \(x\in A^2\), the element \(x_c-x_{c_0}\) is nonzero and maps to zero. This proves the connectedness criterion. Finally, a finite family \((x_c)_c\) with sum zero has \(x_{c_0}=-\sum_{c\ne c_0}x_c\). Thus it is uniquely the sum of the elements \(x_c-x_{c_0}\) in \eqref{bt:eq-basis-main-kernel}. That formula is both injective and surjective onto the kernel.
\end{proof}

\Needspace{5\baselineskip}
\begin{corollary}[Universal maps and the induced module structure]\label{bt:cor-basis-universal-maps}
Under the hypotheses of Theorem~\ref{bt:thm-basis-envelope}, let \(H\) be an abelian group. A function \(h:M^*\to H\) satisfying
\[
 h(-a)=-h(a),\qquad h(a+b)=h(a)+h(b)
                       \quad\text{for every basis }(a,b)
\]
extends uniquely on each component to an additive homomorphism \(h_c:A^2\to H\). These extensions may be chosen independently for different components. Moreover, \(\mathcal U(A^2)\) has a canonical \(A\)-module structure transported through \eqref{bt:eq-basis-main-isomorphism}; for a unit \(u\) this action sends \([a]\) to \([ua]\).
\end{corollary}
\begin{proof}\label{bt:cor-basis-universal-maps:proof}
The presentation gives a unique homomorphism \(\mathcal U(A^2)\to H\), and the direct-sum description in Theorem~\ref{bt:thm-basis-envelope} identifies such homomorphisms with independent homomorphisms from its summands. Scalar multiplication in the direct sum defines the stated module structure. A unit multiple \(ua\) is in the same component as \(a\), since both are adjacent to a complement of \(a\). Therefore its image under \eqref{bt:eq-basis-main-isomorphism} is \(u\) times the image of \([a]\), proving the last assertion.
\end{proof}

\section{Symmetries and the classical component stabilizer}

The additive presentation determines the extension on each component. We then compute the group law in component coordinates and apply the classical component stabilizer through an explicit projective quotient.

\Needspace{5\baselineskip}
\begin{lemma}[From triangles to partial addition]\label{bt:lem-basis-triangle-addition}
A unit-equivariant triangle symmetry \(F\) is an automorphism of \(\mathcal B(A)\) and satisfies
\[
 F(-a)=-F(a),\qquad F(a+b)=F(a)+F(b)
                         \quad\text{for every basis }(a,b).
\]
Its inverse has the same properties.
\end{lemma}
\begin{proof}\label{bt:lem-basis-triangle-addition:proof}
The edges of \(\mathcal B(A)\) are exactly the pairs contained in basis triangles. Preservation in both directions therefore makes \(F\) a graph automorphism. Taking the scalar unit \(-1\) gives the antipodal equation. The three vectors in every basis triangle sum to zero. Applying this to the image of \(\{a,b,-a-b\}\) gives
\[
                         F(a)+F(b)-F(a+b)=0.
\]
The definition is symmetric in \(F\) and \(F^{-1}\); unit equivariance of the inverse follows by applying \(F\) to the desired identity.
\end{proof}

\Needspace{5\baselineskip}
\begin{proposition}[Linear extension on each component]\label{bt:prop-basis-linear-extension}
Under additive generation by units, a unit-equivariant triangle symmetry has a unique matrix \(L_c\in\GL_2(A)\) on each component \(c\), as in \eqref{bt:eq-basis-piecewise}.
\end{proposition}
\begin{proof}\label{bt:prop-basis-linear-extension:proof}
By Lemma~\ref{bt:lem-basis-triangle-addition} and Corollary~\ref{bt:cor-basis-universal-maps}, \(F|_c\) extends uniquely to an additive map \(L_c:A^2\to A^2\). The inverse symmetry has an additive extension on \(F(c)\). The composites agree with the identity on the primitive vectors of the corresponding components. Those primitive vectors generate \(A^2\) additively, either by Theorem~\ref{bt:thm-basis-envelope} or by unit decompositions in a basis. Hence the extensions are mutually inverse additive maps.

For a unit \(u\) and a primitive \(a\in c\), the vector \(ua\) lies in \(c\) by Corollary~\ref{bt:cor-basis-universal-maps}, so
\[
                         L_c(ua)=F(ua)=uF(a)=uL_c(a).
\]
Write an arbitrary \(x\in A^2\) as a finite sum of primitive vectors in \(c\). Additivity extends this equality to \(L_c(ux)=uL_c(x)\). Given any \(r\in A\), write \(r=u_1+\cdots+u_s\) with all \(u_i\) units. Then
\[
 L_c(rx)=\sum_i L_c(u_i x)=\sum_i u_i L_c(x)=rL_c(x).
\]
Thus \(L_c\) is \(A\)-linear, and its additive inverse is also \(A\)-linear. It belongs to \(\GL_2(A)\). A component contains a basis, so its values on the primitive vectors determine this matrix uniquely.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}[Primitive columns and the projective graph]\label{bt:lem-basis-projective-components}
For every nonzero commutative ring \(A\), let \(\mathbb P(A)\) have vertices \(A^\times a\) for primitive columns \(a\), with an edge when representative columns form a basis. The map
\[
 p:\operatorname{Prim}(A^2)\longrightarrow\mathbb P(A),\qquad
 a\longmapsto A^\times a,
\]
induces a \(\GL_2(A)\)-equivariant bijection of connected-component sets. The vertex \(A^\times a\) is equivalently the rank-one direct summand \(Aa\). Under transposition the action satisfies \((ga)^t=a^tg^t\); converting the right row action to a left action uses the group homomorphism \(g\mapsto g^{-t}\).
\end{lemma}
\begin{proof}\label{bt:lem-basis-projective-components:proof}
Multiplication of either column by a unit multiplies its determinant by a unit, so adjacency is well-defined and a projective edge lifts to a basis edge for any representatives. The vectors \(a\) and \(ua\), for a unit \(u\), share any complement of \(a\), giving a two-edge path within each fiber of \(p\). A projective edge path lifts by choosing representatives, and its endpoints can then be joined to any prescribed representatives by those fiber paths. These statements prove both injectivity and surjectivity of the component map. The identity \(p(ga)=g p(a)\) proves equivariance.

Completion to a basis makes \(Aa\) a free rank-one direct summand. If \(Aa=Ab\), write \(b=ta\), \(a=sb\). A linear functional taking \(a\) to \(1\) gives \(st=1\), so \(t\) is a unit. Thus equality of these summands is exactly equality of scalar-unit classes. Finally, the displayed transposition identity is matrix multiplication, and \((gh)^{-t}=g^{-t}h^{-t}\). Transposition and inverse transposition both preserve the sets of elementary and invertible diagonal generators. They therefore transport the row and column stabilizer formulas with the specified action convention.
\end{proof}
\sourcecredit{This is the explicit passage from the projective-line theorem of \citet[Theorem~3.2, pp.~3--4]{BlunckHavlicek2001} and the row-graph theorem of \citet[Theorem~3.3 and proof, pp.~7--8; Remark~3.4 and Corollary~3.5, p.~8]{Hutchinson2022} to the columns used here.}

\Needspace{5\baselineskip}
\begin{proposition}[Component stabilizer, after Blunck--Havlicek]\label{bt:prop-basis-ge2}
For every nonzero commutative unital ring \(A\), without a unit-generation assumption, the natural action of \(\GL_2(A)\) on \(\mathcal C(A)\) is transitive, the stabilizer of \(c_0\) is \(\operatorname{GE}_2(A)\), and
\[
                    c_0=\operatorname{GE}_2(A)e_1.
\]
In particular \(\mathcal C(A)\) is a singleton if and only if \(A\) is a \(\operatorname{GE}_2\)-ring.
\end{proposition}
\begin{proof}\label{bt:prop-basis-ge2:proof}
The precise projective comparison has been proved in Lemma~\ref{bt:lem-basis-projective-components}. We also give the component-stabilizer argument directly. Each elementary matrix preserves \(c_0\): \(I+tE_{12}\) fixes \(e_1\), while \((I+tE_{21})e_1=e_1+te_2\) is adjacent to \(e_2\). An invertible diagonal matrix takes \(e_1\) to a unit multiple, which shares the complement \(e_2\). Thus \(\operatorname{GE}_2(A)\) preserves \(c_0\).

Suppose \(v=g e_1\), with \(g\in\operatorname{GE}_2(A)\), and \(w\) is adjacent to \(v\). Write \(g^{-1}w=(a,b)^t\); its second coordinate \(b\) is a unit. A swap sends \(e_1\) to \(e_2\), an invertible diagonal sends that vector to \(b e_2\), and \(I+ab^{-1}E_{12}\) sends it to \((a,b)^t\). The swap lies in \(\operatorname{GE}_2(A)\), as follows from
\[
 \begin{pmatrix}0&1\\1&0\end{pmatrix}
 =\begin{pmatrix}1&0\\0&-1\end{pmatrix}
   (I+E_{12})(I-E_{21})(I+E_{12}).
\]
Induction along a basis path proves \(c_0=\operatorname{GE}_2(A)e_1\).

For \(L(c_0)=c_0\), choose \(g\in\operatorname{GE}_2(A)\) with \(g e_1=L e_1\). Then
\[
 g^{-1}L=\begin{pmatrix}1&t\\0&u\end{pmatrix}
       =(I+tu^{-1}E_{12})\operatorname{diag}(1,u),
 \qquad u\in A^\times.
\]
Hence \(L\) belongs to \(\operatorname{GE}_2(A)\), proving the stabilizer formula. Every component contains a primitive vector, and completion to a basis gives a matrix carrying \(e_1\) to that vector. The action on components is transitive, and the final equivalence follows.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bt:thm-basis-symmetries}]\label{bt:thm-basis-symmetries:proof}
Proposition~\ref{bt:prop-basis-linear-extension} supplies the unique matrices. Since \(F\) is a graph automorphism, they induce a permutation of the components. Conversely, each \(L_c\in\GL_2(A)\) sends the entire component \(c\) bijectively to the component \(L_c(c)\). If those images permute the components, the combined map is a bijection on \(M^*\). A triangle is contained in one component, and a linear map sends its basis to a basis and preserves its zero sum. Scalar-unit multiples also remain in one component. Thus the combined map and its inverse preserve triangles and commute with scalar units.

For a basis \((a,b)\) in \(c\),
\[
                         \det(L_ca,L_cb)=\det(L_c)\det(a,b).
\]
Every basis determinant is a unit. Its class modulo \(\{1,-1\}\) is unchanged if and only if \(\det L_c\) belongs to that subgroup. This proves the determinant-type criterion, including the case \(1=-1\).

By Proposition~\ref{bt:prop-basis-ge2}, choose \(H_c\in\GL_2(A)\) with \(H_c(c_0)=c\). If \(F\) induces \(\pi\in\operatorname{Sym}(\mathcal C(A))\), its component matrices are uniquely expressible as
\[
                         L_c=H_{\pi(c)}g_cH_c^{-1},\qquad
                         g_c\in\operatorname{GE}_2(A).
\]
Conversely, an arbitrary family of these \(g_c\) and an arbitrary permutation \(\pi\) define a symmetry. The source-indexed coordinates compose by
\[
 (\pi,g)\circ(\rho,h)
   =\bigl(\pi\rho,(g_{\rho(c)}h_c)_c\bigr).
\]
To write the usual semidirect product, set \(\eta_d=g_{\pi^{-1}(d)}\). Its permutation action on a family \(\theta\) is
\[
 (\pi\cdot\theta)_d=\theta_{\pi^{-1}(d)},\qquad
 (\eta,\pi)(\theta,\rho)
   =\bigl((\eta_d\theta_{\pi^{-1}(d)})_d,\pi\rho\bigr).
\]
These formulas give mutually inverse group maps and prove \eqref{bt:eq-basis-wreath}. The product is unrestricted: each vertex is evaluated in its single component, so every family defines a permutation of \(M^*\).

If the graph is connected, Proposition~\ref{bt:prop-basis-linear-extension} has only one matrix and proves global linearity. If there are at least two components, let \(F\) act on \(c_0\) by the nonidentity elementary shear \(I+E_{12}\) and act identically on every other component. The shear stabilizes \(c_0\) by Proposition~\ref{bt:prop-basis-ge2}, so this defines a symmetry. A global matrix inducing it would fix a basis in a different component, hence be the identity. But \(F(e_2)=e_1+e_2\ne e_2\), a contradiction. The shear has determinant one, so the same example proves the converse even among symmetries preserving every determinant type. This completes the theorem.
\end{proof}

\Needspace{5\baselineskip}
\begin{corollary}[The exact fixed-frame criterion]\label{bt:cor-basis-fixed-frame}
Suppose \(A\) is additively generated by units. Every unit-equivariant triangle symmetry fixing one basis is the identity if and only if \(\operatorname{GE}_2(A)=\GL_2(A)\). In particular the conclusion holds if \(\SL_2(A)=\operatorname{E}_2(A)\), or if \(\operatorname{E}_2(A)\) acts transitively on primitive vectors.
\end{corollary}
\begin{proof}\label{bt:cor-basis-fixed-frame:proof}
When \(\operatorname{GE}_2(A)=\GL_2(A)\), Theorem~\ref{bt:thm-basis-symmetries} gives one global matrix, and fixing a basis makes it the identity. If the graph is disconnected, take the componentwise shear constructed in that theorem and choose the fixed basis in a different component. This gives a nonidentity symmetry fixing a basis. For the first sufficient condition, every \(L\in\GL_2(A)\) can be written \(L=\operatorname{diag}(\det L,1)S\) with \(S\in\SL_2(A)=\operatorname{E}_2(A)\), so \(\GL_2(A)=\operatorname{GE}_2(A)\). For the second, \(\operatorname{E}_2(A)\)-transitivity places every primitive vector in \(c_0\), by Proposition~\ref{bt:prop-basis-ge2}.
\end{proof}

\section{Continuous functions and homotopy classes}

This section proves the topological description directly, retaining arbitrary compact Hausdorff parameter spaces.

\Needspace{5\baselineskip}
\begin{lemma}[Units, primitive vectors, and complements]\label{bt:lem-basis-function-algebra}
For \(A=C(X,\mathbb K)\) as in Theorem~\ref{bt:thm-basis-functions}, units are exactly the nowhere-zero functions, every function is a sum of two units, and primitive vectors are exactly the pointwise nonzero vectors. For a unit vector \(v=(v_1,v_2)^t\) the continuous vector
\begin{equation}\label{bt:eq-basis-conjugate-complement}
                         Jv=(-\overline{v_2},\overline{v_1})^t
\end{equation}
satisfies \(\det(v,Jv)=1\).
\end{lemma}
\begin{proof}\label{bt:lem-basis-function-algebra:proof}
A multiplicative inverse forces a function to have no zeros; a nowhere-zero continuous function has its continuous reciprocal. Given \(f\in A\), choose a positive real constant \(c>\|f\|_\infty\). The functions \(f+c\) and \(-c\) have no zeros and sum to \(f\).

A Bezout identity for the two coordinates of \(a\) shows they cannot vanish simultaneously. Conversely, if \(a(x)\ne0\) everywhere, put \(h=|a_1|^2+|a_2|^2\). This is a positive continuous function, and
\[
                  \frac{\overline{a_1}}h a_1+
                  \frac{\overline{a_2}}h a_2=1.
\]
Thus \(a\) is primitive. Finally \eqref{bt:eq-basis-conjugate-complement} gives determinant \(|v_1|^2+|v_2|^2=1\). Complex conjugation is the identity in the real case.
\end{proof}

\Needspace{5\baselineskip}
\begin{lemma}[A homotopy gives a finite basis path]\label{bt:lem-basis-homotopy-path}
Two primitive vectors in \(C(X,\mathbb K)^2\) are in the same component of \(\mathcal B(A)\) if and only if their normalized maps to \(S^{2d-1}\) are homotopic.
\end{lemma}
\begin{proof}\label{bt:lem-basis-homotopy-path:proof}
If \((a,b)\) is a basis, its determinant is nowhere zero. For \(0\le t\le1\), the vector \((1-t)a(x)+tb(x)\) cannot vanish: in the interior of the interval this would be a nontrivial \(\mathbb K\)-linear dependence of the two columns at \(x\), and at an endpoint it would contradict primitivity. Normalizing this straight-line homotopy connects \(\widehat a\) and \(\widehat b\). Concatenation proves that graph paths preserve homotopy class.

Conversely, suppose \(H:X\times[0,1]\to S^{2d-1}\) is a homotopy. The map \(t\mapsto H_t\) is continuous for the uniform norm. To verify this without assuming that \(X\) is metrizable, fix \(t_0\) and \(\varepsilon>0\). For every \(x\in X\), continuity near \((x,t_0)\) gives a product neighborhood on which \(H(y,t)\) is within \(\varepsilon/2\) of \(H(x,t_0)\), and shrinking the neighborhood in \(X\) ensures the same bound for \(H(y,t_0)\). A finite subcover of \(X\) gives one interval about \(t_0\) on which \(\|H_t-H_{t_0}\|_\infty<\varepsilon\). Thus the uniform-norm continuity follows. Its domain \([0,1]\) is compact, so it is uniformly continuous. Choose a partition \(0=t_0<\cdots<t_r=1\) such that consecutive slices \(u=H_{t_i}\) and \(v=H_{t_{i+1}}\) satisfy \(\|u-v\|_\infty<1\).

Set \(w=Jv\). Lemma~\ref{bt:lem-basis-function-algebra} gives \(\det(v,w)=1\), while
\[
 \det(u,w)=u_1\overline{v_1}+u_2\overline{v_2}.
\]
By Cauchy--Schwarz,
\[
 \bigl|\det(u(x),w(x))-1\bigr|
          =|\langle u(x)-v(x),v(x)\rangle|<1
\]
at every point. Hence this determinant is nowhere zero and is a unit. Both \((u,w)\) and \((v,w)\) are bases, so \(u\) and \(v\) are joined by a two-edge path. Concatenating over the partition connects the normalized endpoint vectors.

Lastly, \(a\) and \(\widehat a\) share the complement \(J\widehat a\): their determinants with it are respectively \(\|a\|\) and \(1\), both units. They are in the same graph component. Applying this at both endpoints yields a path between the original primitive vectors.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{bt:thm-basis-functions}]\label{bt:thm-basis-functions:proof}
Lemma~\ref{bt:lem-basis-function-algebra} verifies the ring hypothesis and the description of primitive vectors. Every map \(X\to S^{2d-1}\) is itself a primitive vector, so normalization is surjective on homotopy classes. Lemma~\ref{bt:lem-basis-homotopy-path} proves that its fibers are precisely the graph components. This proves \eqref{bt:eq-basis-homotopy-components}. Apply Theorems~\ref{bt:thm-basis-envelope} and~\ref{bt:thm-basis-symmetries} to obtain the additive envelope and all the symmetry conclusions.

For \(S^1\) and \(S^3\), unbased self-homotopy classes are classified by degree, with the constant class of degree zero \citep[Corollary~4.25, p.~361]{Hatcher2002}. For \(S^3\), based and unbased classes agree because the target is simply connected. For \(S^1\), forgetting the basepoint quotients by the conjugation action on \(\pi_1(S^1)=\Z\), which is trivial. Thus both index sets are \(\Z\). Formula~\eqref{bt:eq-basis-main-kernel} gives \eqref{bt:eq-basis-sphere-kernel}. For a finite CW complex in the real case, \(S^1=K(\Z,1)\), and the representing map is explicitly
\[
 [f]\longmapsto f^*(\iota)\in H^1(X;\Z),
\]
where \(\iota\) is the fundamental degree-one class. It is the bijection of \citet[Theorem~4.57, pp.~393--394, with proof p.~402]{Hatcher2002}. For disconnected finite CW complexes, both sides are the products over their finitely many connected components and the formula respects those products. This proves the last assertion.
\end{proof}

\Needspace{5\baselineskip}
\begin{corollary}[Function-ring reconstruction criterion]\label{bt:cor-basis-function-rigidity}
For \(A=C(X,\mathbb K)\) under the hypotheses of Theorem~\ref{bt:thm-basis-functions}, the following are equivalent: \(q_A\) is an isomorphism; every unit-equivariant triangle symmetry is globally linear; and \([X,S^{2d-1}]\) is a singleton. For real-valued functions on a finite CW complex this is equivalent to \(H^1(X;\Z)=0\).
\end{corollary}
\begin{proof}\label{bt:cor-basis-function-rigidity:proof}
The equivalences are exactly Theorems~\ref{bt:thm-basis-envelope}--\ref{bt:thm-basis-functions}. In the last case the singleton is the zero cohomology class under the cited representing bijection.
\end{proof}

\section{Explicit obstructions and positive cases}

The following examples locate the original obstructions inside the complete description and test the hypotheses separately.

\Needspace{5\baselineskip}
\begin{proposition}[Winding signs and the full circle kernel]\label{bt:prop-basis-circle-examples}
Let \(A=C(S^1,\R)\) and let \(w(a)\) be the winding number of a primitive vector. For an arbitrary sequence \(\epsilon=(\epsilon_k)_{k\in\Z}\), \(\epsilon_k\in\{1,-1\}\), put
\[
                         F_\epsilon(a)=\epsilon_{w(a)}a.
\]
These maps form a subgroup isomorphic to \(\prod_{k\in\Z}\{1,-1\}\) of the unit-equivariant triangle symmetries. Each preserves all determinant types and induces the identity on projective primitive vectors. Such a map is globally \(A\)-linear if and only if \(\epsilon\) is constant.

Write, as functions of \(\theta\in\R/2\pi\Z\),
\[
 x_k=(\cos k\theta,\sin k\theta)^t,\quad
 v_k=(\cos k\theta,1)^t,\quad
 z_k=(1,\sin k\theta)^t.
\]
For \(k\ne0\), the element
\begin{equation}\label{bt:eq-basis-eta}
                    \eta_k=[x_k]-[v_k]-[z_k]+[e_1]+[e_2]
\end{equation}
belongs to \(\ker q_A\). Under \eqref{bt:eq-basis-main-isomorphism}, its only nonzero components are \(x_k\) in degree \(k\) and \(-x_k\) in degree zero. The \(\eta_k\), \(k\ne0\), generate a free abelian subgroup of the kernel, whose full value is \eqref{bt:eq-basis-sphere-kernel}.
\end{proposition}
\begin{proof}\label{bt:prop-basis-circle-examples:proof}
By Theorem~\ref{bt:thm-basis-functions}, winding classes are precisely the components. A vector and a unit multiple share a complement, while \(a,b,a+b,-a-b\) from a basis pair all lie in one component. Consequently
\[
 w(ua)=w(a)\quad(u\in A^\times),\qquad
 w(a)=w(b)=w(a+b)=w(-a-b)
\]
for every basis \((a,b)\). Multiplication by \(-1\) stays in the same component. Choosing \(L_k=\epsilon_k I\) in Theorem~\ref{bt:thm-basis-symmetries} therefore gives the stated symmetries, with determinant \(\epsilon_k^2=1\). Their composition is pointwise multiplication of the sign sequences. Each winding number occurs, because \(x_k\) has winding \(k\), so this subgroup representation is injective. Its action is projectively trivial since each image is a scalar-unit multiple of its source.

If a global matrix induces \(F_\epsilon\), its values on \(e_1,e_2\), both of winding zero, force it to be \(\epsilon_0 I\). Evaluating on \(x_k\) forces \(\epsilon_k=\epsilon_0\) for all \(k\). The converse follows from the same scalar matrix. In particular, the sequence \(\epsilon_k=(-1)^k\) gives the explicit symmetry \(a\mapsto(-1)^{w(a)}a\). It fixes \(e_1,e_2\), whose winding is zero, and changes \(x_1\) to \(-x_1\); thus the preceding matrix argument proves that this symmetry is not globally \(A\)-linear.

The vectors \(v_k\) and \(z_k\) have winding zero: the homotopies \((t\cos k\theta,1)^t\) and \((1,t\sin k\theta)^t\) connect them to \(e_2\) and \(e_1\) through primitive vectors. Pointwise,
\[
                         x_k-v_k-z_k+e_1+e_2=0.
\]
Thus \eqref{bt:eq-basis-eta} maps to zero under \(q_A\), and the component formula follows from Theorem~\ref{bt:thm-basis-envelope}. In a finite relation \(\sum_{k\ne0}n_k\eta_k=0\), projection to the \(k\)th summand gives \(n_kx_k=0\). Evaluating its first coordinate at \(\theta=0\) gives \(n_k=0\). This proves the claimed independence.
\end{proof}

\Needspace{5\baselineskip}
\begin{example}[Additive unit generation does not give elementary generation]\label{bt:ex-basis-rotation}\label{bt:ex-basis-rotation:proof}
In \(A=C(S^1,\R)\), the matrix
\[
 R(\theta)=\begin{pmatrix}\cos\theta&-\sin\theta\\
                          \sin\theta&\cos\theta\end{pmatrix}
                         \in\SL_2(A)
\]
does not belong even to \(\operatorname{GE}_2(A)\). Its first column has winding one, so Proposition~\ref{bt:prop-basis-ge2} and Theorem~\ref{bt:thm-basis-functions} exclude membership in the stabilizer of the constant component. In particular \(R\notin\operatorname{E}_2(A)\). One may also see the elementary obstruction directly: \(I+fE_{ij}\) is joined to \(I\) through \(I+tfE_{ij}\); multiplying these paths makes the first column of every elementary matrix null-homotopic. This contradicts winding one. Every element of \(A\) is nevertheless a sum of two units by Lemma~\ref{bt:lem-basis-function-algebra}. This is the failure in the generation step marked for verification at cote~79, scans~81--82.
\end{example}

\Needspace{5\baselineskip}
\begin{example}[Unit generation is necessary for the matrix conclusion]\label{bt:ex-basis-f2-product}\label{bt:ex-basis-f2-product:proof}
Let \(A=\F_2\times\F_2\). Its only unit is \((1,1)\), which does not generate its additive group. Let \(\sigma\) swap the two factors, and apply \(\sigma\) to both coordinates of a vector in \(A^2\). This defines a bijection \(F\) on primitive vectors. It preserves basis determinants, additions, and hence triangles, and unit equivariance is automatic. It fixes \(e_1\) and \(e_2\), but is not the identity: it sends \(a=((1,0),(0,1))^t\) to \(((0,1),(1,0))^t\). These vectors are primitive because their two coordinates sum to \(1_A\). Moreover, \(\det(a,e_1+e_2)=1_A\), so \(a\) lies in the same component as \(e_1,e_2\), via \(e_1+e_2\). Any matrix agreeing with \(F\) on that component would fix its standard basis and hence be the identity, contrary to its value at \(a\). Thus even the componentwise matrix conclusion fails without unit generation. This ring is semilocal: its two maximal ideals are \(\F_2\times0\) and \(0\times\F_2\), since a maximal quotient of a product must kill one of its two complementary idempotents. Thus semilocality alone does not imply additive generation by units: the subgroup generated by \((1,1)\) has order two, whereas \(A\) has order four. The canonical additive presentation in this example is computed in Table~\ref{bt:tab-basis-finite-checks}.
\end{example}

\Needspace{5\baselineskip}
\begin{example}[An additive automorphism need not preserve triangles]\label{bt:ex-basis-f4-additive}\label{bt:ex-basis-f4-additive:proof}
Let \(K=\F_4=\F_2(\alpha)\) with \(\alpha^2+\alpha+1=0\). The map
\[
                         T(u,v)=(u,v+u^2)
\]
is additive and satisfies \(T^2=\id\). The vectors \(a=(1,1)^t\) and \(b=(\alpha,\alpha^2)^t\) form a basis, since \(\det(a,b)=\alpha^2-\alpha=1\). But
\[
                         T(a)=(1,0)^t,\qquad T(b)=(\alpha,0)^t
\]
are dependent. Thus \(T\) fails to preserve the triangle of \(a,b\). This disproves the unrestricted assertion about additive automorphisms at cote~79, scan~84. The vector map \(q_K\) is an isomorphism by Corollary~\ref{bt:cor-basis-arithmetic}. Conjugating \(T\) through this isomorphism gives an additive automorphism of the presented group, while the displayed images prove that its restriction to the primitive generators fails to preserve the specified basis pairs.
\end{example}

\Needspace{5\baselineskip}
\begin{example}[Unit equivariance cannot be omitted]\label{bt:ex-basis-frobenius}\label{bt:ex-basis-frobenius:proof}
Over \(K=\F_4\), coordinatewise Frobenius \(F(a_1,a_2)=(a_1^2,a_2^2)\) is a bijection of primitive vectors, preserves bases and their triangle sums, and fixes the standard basis. It is not \(K\)-linear: if \(u\in\F_4\setminus\F_2\), then \(F(ue_1)=u^2e_1\ne uF(e_1)\). The graph is connected, as for every field. Thus triangle preservation on its own does not imply the matrix conclusion, even under additive generation by units. Its exact scalar relation is \(F(ua)=u^2F(a)\); the displayed inequality with multiplication by \(u\) verifies the failure of the required unit equivariance.
\end{example}

For \(A=\Z\) and \(A=\Z/n\Z\), the identity on primitive generators identifies this presentation with the presentation in Theorem~\ref{thm:tri-envelope}: the antipodal and basis-addition relations are identical. That theorem gives the integer-lift proof. The argument here reaches the same canonical map through unit-pivot connectivity and the general component theorem.
For \(n=1\) use the direct calculation following
Theorem~\ref{thm:tri-envelope} \citep[\texttt{Envelope},
\texttt{exact\_zmod}]{HuaLean110}. It concerns the additive
presentation alone. The following graph argument uses a
nonzero ring.

\Needspace{5\baselineskip}
\begin{corollary}[Fields, integers, and finite residue rings]\label{bt:cor-basis-arithmetic}
For a field \(K\), \(q_K:\mathcal U(K^2)\to K^2\) is an isomorphism, and every unit-equivariant triangle symmetry is induced by a unique element of \(\GL_2(K)\). For \(A=\Z\) or \(\Z/n\Z\), \(n\ge2\), the same conclusions hold. In those two arithmetic cases every antipodal triangle symmetry is already \(A\)-linear.
\end{corollary}
\begin{proof}\label{bt:cor-basis-arithmetic:proof}
A field is additively generated by its nonzero elements, all of which are units. Its basis graph is connected: a vector with nonzero second coordinate is adjacent to \(e_1\), and a nonzero vector with zero second coordinate is adjacent to \(e_2\). Thus the two main algebraic theorems apply.

The additive groups of \(\Z\) and \(\Z/n\Z\) are generated by the unit \(1\). Over \(\Z\), the Euclidean algorithm, applied to a primitive column, uses elementary row operations, a swap and signs to reach \(e_1\). The swap factorization in Proposition~\ref{bt:prop-basis-ge2} shows these operations lie in \(\operatorname{GE}_2(\Z)\). The basis graph is therefore connected.

For \(A=\Z/n\Z\), let \((a,b)^t\) be primitive. For each prime \(p\mid n\), choose \(t\bmod p\) with \(a+tb\ne0\): when \(b=0\), primitivity already gives \(a\ne0\); otherwise precisely one residue is forbidden. The Chinese remainder theorem gives one \(t\) for all these primes, so \(u=a+tb\) is a unit in \(A\). The transformations
\[
 (a,b)^t\xmapsto{I+tE_{12}}(u,b)^t
 \xmapsto{I-bu^{-1}E_{21}}(u,0)^t
 \xmapsto{\operatorname{diag}(u^{-1},1)}(1,0)^t
\]
belong to \(\operatorname{GE}_2(A)\). Again Proposition~\ref{bt:prop-basis-ge2} proves connectivity. Theorems~\ref{bt:thm-basis-envelope} and~\ref{bt:thm-basis-symmetries} now give both conclusions.

An antipodal triangle symmetry satisfies the partial-addition relations by the zero-sum argument of Lemma~\ref{bt:lem-basis-triangle-addition}. The presentation extends it on the connected graph to an additive automorphism of \(A^2\); apply the same construction to its inverse. Repeated addition and negation make every additive map of \(\Z^2\) \(\Z\)-linear, and every additive map of \((\Z/n\Z)^2\) commutes with each residue scalar. This proves the final assertion.

In these two rings the inverse of \(q_A\) consequently has the explicit formula
\[
 [(a,b)^t]=a[e_1]+b[e_2]
 \qquad\bigl((a,b)^t\in\operatorname{Prim}(A^2)\bigr).
\]
For \(A=\Z\) the coefficients mean integer multiples in the abelian group; for \(A=\Z/n\Z\), choose integer representatives, with independence of those choices supplied by the inverse isomorphism to \(A^2\).
\end{proof}

% Author: GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\section{Semilocal rings and the failure over a polynomial ring}
\label{bt:sec-additive-limits}

The examples over finite fields and their products
separate two questions in Grothendieck's proposal
\citep[cote~79, scans~81--84, (21)--(24)]{GrothCote79}.
Does the presentation recover the additive group? If so, must
a symmetry respecting the units be linear? The first answer is
positive over every commutative semilocal ring. The second can
already be negative over \(\mathbb F_2\times\mathbb F_2\).
In another direction even a connected basis graph can have too
few relations to recover addition.

Write \(U(A)=\mathcal U(A^2)\), with vector map \(q_A\) as in
Definition~\ref{bt:def-basis-envelope}. No unit generation is
assumed in this section.

\begin{lemma}[Reduction and products]\label{bt:lem-reduce-addition}
Let \(A,B\) be nonzero commutative rings.
\begin{enumerate}
\item For \(I\subseteq\operatorname{Jac}(A)\), the maps \(q_A\)
and \(q_{A/I}\) are isomorphisms simultaneously.
\item The map \(q_{A\times B}\) is an isomorphism if and only
if both \(q_A\) and \(q_B\) are isomorphisms.
\end{enumerate}
\end{lemma}
\begin{proof}\label{bt:lem-reduce-addition:proof}
Each component of the basis graph contains a basis \(e,f\).
Its own summand in the presentation maps onto \(A^2\), since
\[
           re=(re+f)-f,\qquad rf=(e+rf)-e
\]
are differences of vectors in that component for every \(r\).
Relations never mix components. Thus in the disconnected case
\(q_A\) has nonzero kernel, by taking opposite images from two
components.

Put \(\bar A=A/I\). Every lift of a primitive column is primitive,
and two columns form a basis exactly when their reductions do.
Indeed a scalar invertible modulo \(I\) is a unit, since \(I\)
is in every maximal ideal. In particular any path lifts, and
two vertices in the same fiber have a common neighbor. The
components correspond, so we may assume connectivity. For the
projective analogue of the neighborhood calculation see
\citet[Theorems~2.1--2.2, preprint pp.~3--4]{ivBHrad}.

For \(w\in I\oplus I\), the difference
\(\delta(w)=[x+w]-[x]\) is independent of the primitive \(x\).
In fact if \(x,y\) are adjacent, then
\[
           [x+w]+[y]=[x+y+w]=[x]+[y+w].
\]
Now follow a path. Taking two successive increments makes
\(\delta\) additive, and \(q_A\delta(w)=w\). This gives
the following diagram of abelian groups.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
 \node (i) at (0,1.45) {\(I\oplus I\)};
 \node (a) at (3.3,1.45) {\(U(A)\)};
 \node (c) at (6.6,1.45) {\(U(\bar A)\)};
 \node (j) at (0,0) {\(I\oplus I\)};
 \node (b) at (3.3,0) {\(A^2\)};
 \node (d) at (6.6,0) {\(\bar A^2\)};
 \foreach \p/\q/\v in {i/c/1.45,j/d/0}{
  \node (l\p) at (-1.9,\v) {\(0\)};
  \node (r\q) at (8.5,\v) {\(0\)};
  \draw[->] (l\p)--(\p);
  \draw[->] (\q)--(r\q);
 }
 \draw[->] (i)--(a) node[midway,above] {\(\delta\)};
 \draw[->] (a)--(c);
 \draw[->] (j)--(b);
 \draw[->] (b)--(d);
 \draw[->] (i)--(j) node[midway,left] {\(\mathrm{id}\)};
 \draw[->] (a)--(b) node[midway,left] {\(q_A\)};
 \draw[->] (c)--(d) node[midway,right] {\(q_{\bar A}\)};
\end{tikzpicture}
\end{center}
To see exactness at the top middle, quotient by the increments.
This identifies exactly the choices of lift needed to define
\([\bar x]\mapsto[x]\) in the quotient. Every basis relation
lifts by choosing the two summands and then their sum. The map
just defined is therefore inverse to reduction on the quotient.
Both rows are exact. Consequently reduction identifies the
kernels of the two vector maps. Explicitly, to lift an element
of \(\ker q_{\bar A}\), lift its symbols and subtract the
increment of their total vector.

For products, a primitive vector is a pair \((x,y)\) of primitive
vectors for the two factors, and edges are simultaneous edges.
If either factor is disconnected, so is the product by projection.
Suppose both are connected. In the product presentation the
two ways of pairing the ends of edges \(x,x'\) and \(y,y'\)
give
\[
 [(x,y)]+[(x',y')]=[(x+x',y+y')]=[(x,y')]+[(x',y)].
\]
Sum the outer equality over a rectangle of two paths. The
interior differences cancel, so it holds for arbitrary \(x,x'\)
and \(y,y'\). Fixing a base pair now gives
\([(x,y)]=f(x)+g(y)\), for instance by taking
\(f(x)=[(x,y_0)]\) and \(g(y)=[(x_0,y)]-[(x_0,y_0)]\).

For every edge in each factor we obtain
\[
 f(x)+f(x')-f(x+x')=g(y+y')-g(y)-g(y').
\]
The two edges vary independently, so both sides equal a constant
\(d\). Replace \(f,g\) by \(f-d,g+d\), respectively.
Each now respects basis addition, hence also the antipodal
relation by Remark~\ref{bt:rem-basis-antipodal}. They give
a map \(U(A)\oplus U(B)\to U(A\times B)\) inverse to the
coordinate map on pairs. To check the inverse also on individual
symbols, project the adjusted functions to each factor. In the
first, the second function must be constant, hence zero by basis
addition, and the first must give \([x]\). The same argument
works in the other factor. Under this isomorphism the vector map
is \(q_A\oplus q_B\), proving the claim.
\end{proof}

\begin{theorem}[Additive recovery for semilocal rings]
\label{bt:thm-semilocal-addition}
For any nonzero commutative semilocal ring \(A\), the map
\(U(A)\to(A^2,+)\) is an isomorphism.
\end{theorem}
\begin{proof}\label{bt:thm-semilocal-addition:proof}
Modulo its Jacobson radical the ring is the product of its
finitely many residue fields, by the Chinese remainder theorem.
Apply both parts of Lemma~\ref{bt:lem-reduce-addition} and
the field case of Corollary~\ref{bt:cor-basis-arithmetic}.
\end{proof}

\subsection{Polynomial columns and the missing sums}
\label{bt:sec-polynomial-columns}

For \(A=k[t]\), \(k\) a field, the basis graph is connected by
Euclidean reduction. For its projective version see
\citet[Example~5.7(b), preprint p.~9]{BlunckHavlicek2001}.
The additive span of the units here is just \(k\).
The relevant geometry is that every basis pair lies in a copy
of \(k^2\). The way these copies attach also reflects the role
of constant matrices and triangular changes in
\citet[Theorem~2, p.~117]{ivNagao}. We describe the attachments
directly by polynomial division.

Call the maximum degree of the coordinates of a nonzero column
its height, taking \(\deg0=-\infty\). For each basis \(v,w\)
consider the plane \(P=kv+kw\) over \(k\), and count each such
plane just once. Every nonzero vector in it is primitive.
Its height \(h(P)\) will mean the maximum of the heights of
its vectors. The height-zero plane is \(k^2\).

\begin{theorem}[The additive group for {\(k[t]\)}]
\label{bt:thm-polynomial-addition}
Every positive-height plane \(P\) has a line \(L_P\) of
vectors of smaller height, including zero. Choose any
\(v_P\in P\setminus L_P\). There is an isomorphism of additive
groups
\[
       k^2\oplus\bigoplus_{h(P)>0} k
            \ \xrightarrow{\ \sim\ }\ U(k[t])
\]
sending a nonzero constant vector to its symbol and the
coefficient \(c\ne0\) at \(P\) to \([c v_P]\).
In these coordinates the vector map has an infinite-dimensional
kernel over \(k\).
\end{theorem}
\begin{proof}\label{bt:thm-polynomial-addition:proof}
Let \(v=(p,q)^t\) be primitive of height \(h>0\). There is a
unique column \(b=(r,s)^t\) of height less than \(h\) with
\(\det(v,b)=1\). If \(\deg p=h\), take a complement of determinant
one and reduce its first coordinate modulo \(p\) by subtracting
a multiple of \(v\). Then \(ps=1+qr\) gives \(\deg s<h\).
When \(\deg q=h\) the same division uses the second coordinate.
Two such complements differ by a polynomial multiple of \(v\),
which if nonzero has height at least \(h\).

In any plane of height \(h\) containing \(v\), normalize a second
vector to determinant one. It is \(b+fv\), with \(f\in k[t]\).
The height bound forces \(f\in k\). Thus the plane is uniquely
\(kv+kb\), and its lower part is exactly the line \(kb\).
Distinct planes at height \(h\) can meet only below that height.

Now form the presentation through height \(h\), using symbols
of height at most \(h\) and all their basis relations. Each
relation is internal to the plane of its two summands. Within
one plane every independent pair over \(k\) is a basis over
\(k[t]\), so the relations there give precisely the additive
group of that plane by the field case. Passing from height
\(h-1\) to \(h\) therefore attaches each new plane along
\(L_P\). Its line already acts additively in the earlier group.
Indeed the line is spanned by a shorter column, contained in
its own plane at that smaller height, or in the constant plane.
Splitting \(P=L_P\oplus k v_P\) leaves exactly one free
additive copy of \(k\). Explicitly the inverse sends a new symbol
\([b'+c v_P]\), \(b'\in L_P\), to the old symbol \([b']\)
and coefficient \(c\), with \([0]=0\). It respects every
relation by the plane calculation. Taking the union over heights
gives the asserted direct sum. Scalar multiplication by \(k\)
in these coordinates corresponds to \([v]\mapsto[cv]\), so
the vector map is \(k\)-linear.

Put \(w(f)=(f,1)^t\). For each \(j\ge2\) the element
\[
   [w(t^j+t^{j-1})]+[w(0)]-[w(t^j)]-[w(t^{j-1})]
\]
maps to zero. The two tallest columns lie in different height
\(j\) planes. Each plane is spanned by its column and \(e_1\),
and their first coordinates differ by the nonconstant
\(t^{j-1}\). Thus the element has nonzero projection to two
new summands. Looking at the largest height in a finite linear
combination proves independence.
\end{proof}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
 \node (root) at (0,0) {\(k e_1+k e_2\)};
 \node (a) at (-4.2,1.65) {\(k e_1+k w(t)\)};
 \node (b) at (0,1.65) {\(k e_1+k w(t^2)\)};
 \node (c) at (4.2,1.65) {\(k e_1+k w(t^2+t)\)};
 \foreach \p in {a,b,c} {\draw (\p)--(root) node[midway,fill=white,inner sep=2pt] {\(k e_1\)};}
\end{tikzpicture}

\small Four planes in the proof. All three upper planes attach
along the same line. At \(j=2\) the two on the right supply
independent coordinates despite the equality of vector sums.
\end{center}

\begin{corollary}[Size of the defect through a given height]
\label{bt:cor-height-defect}
For \(k=\mathbb F_q\), the presentation through height
\(d\ge0\) has dimension \(q^{2d}+1\) over \(k\). The kernel of
evaluation has dimension \(q^{2d}-2d-1\).
\end{corollary}
\begin{proof}\label{bt:cor-height-defect:proof}
Let \(N_d\) count primitive columns of height at most \(d\).
Separating nonzero pairs by their monic greatest common divisor
gives
\[
 q^{2d+2}-1=\sum_{i=0}^d q^i N_{d-i}.
\]
Subtract \(q\) times the preceding equality to obtain
\(N_d=(q-1)(q^{2d+1}+1)\), also correct at zero. Each new
plane contributes \(q^2-q\) columns at its own height. Thus
there are \((N_d-N_0)/(q^2-q)=q^{2d}-1\) positive-height
planes through height \(d\). Add the two constant dimensions.
Differences of \((f,1)^t,(0,1)^t\) and their coordinate swaps
give the whole target through height \(d\), of dimension
\(2(d+1)\).
\end{proof}

For example, over \(\mathbb F_2\) at height two there are \(33\)
primitive columns, the presentation has dimension \(17\), and
only six dimensions remain after evaluation. The program
\texttt{verify\_additive\_limits.py} computes the ranks from
the relations themselves. The degree bound restricts the columns,
with determinants computed in the full polynomial ring.

Neither connectivity nor generation by the units alone suffices.
The polynomial example has connectivity. The circle example in
Proposition~\ref{bt:prop-basis-circle-examples} has unit generation.
The semilocal result explains why the finite table below gives
the full additive group even in the product of two fields of
order two.

\section{Fixed vectors primitive over the ambient ring}
\label{bt:sec-prime-image-fixed-vectors}
If the coefficient ring contains \(\mathbb Z\), a column of
integers can be primitive in the larger ring without being
primitive in \(\mathbb Z^2\). The simplest example is \((2,0)^t\)
over \(\mathbb Q\). Grothendieck's fixed-vector lemma on
cote~79, scan~77, includes such columns. Integer changes of the
original basis alone cannot reach them. The way around this
difficulty is to use integer changes of \emph{two} bases and
compare the vectors they have in common. The argument for the
larger set of vectors is on
p.~\pageref{bt:eq-prime-image-first-new}.

The group and reduction inputs have the human precedents of Conrad's Theorems~\(1.1\) and~\(3.2\), and Milne's reduction proof \citep[Theorem~\(1.1\), p.~\(1\); Theorem~\(3.2\), pp.~\(7\)--\(8\)]{KeithConradSL2ZC6} \citep[p.~\(28\)]{MilneModularFunctions131C6}. The complete source statement remains Grothendieck's \citep[scans~\(72\)--\(73\), \(76\)--\(77\)]{GrothCote79}. The proof first determines the integer coefficient orbit, then uses two equations in a rescaled basis to reach every ambient-primitive vector in the stated target.

The primitive-vector completion agrees with Lemma~\ref{bt:lem-basis-component-split} through the identity on coefficient columns. The full source proof below uses the fixed-type face calculation and integer words directly. Its statement requires no additive generation of the ambient ring by units.

\subsection{Integer words and exact reduction maps}

\begin{proposition}[Integer reflection group and exact reduction images]
\label{bt:prop-prime-image-reflections}
Let \(\Lambda\) be a commutative unital ring, including the zero ring, and let \(R=\operatorname{im}(\mathbb Z\to\Lambda)\). Define
\[
\begin{gathered}
 T_0=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 T_1=\begin{pmatrix}1&-1\\0&-1\end{pmatrix},\\
 T_\infty=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 \Gamma=\langle T_0,T_1,T_\infty\rangle.
\end{gathered}
\]
Each generator has determinant \(-1\), and
\[
 \Gamma=\mathrm{GL}_2(\mathbb Z),\qquad
 -I=(T_0T_\infty)^2.
\]
Entrywise reduction gives surjections
\[
 \mathrm{SL}_2(\mathbb Z)\longrightarrow\mathrm{SL}_2(R),
 \qquad
 \mathrm{GL}_2(\mathbb Z)\longrightarrow\mathrm{GL}_2(R)^\pm,
\]
where the latter target is exactly the matrices with determinant in the actual set \(\{1_R,-1_R\}\). The proof gives the ring identifications, determinant maps and sections, and explicit right inverses of sets for both reductions.
\end{proposition}
\begin{proof}\label{bt:prop-prime-image-reflections:proof}
The elementary words below give the integer group by Euclidean elimination. Determinant and its diagonal section describe the group maps. For reduction, an explicit finite-prime residue sum creates a unit pivot; a diagonal elementary word then lifts the matrix one factor at a time.
\paragraph{The ring maps and the zero ring}

Let \(\Lambda\) be a commutative unital ring. Define
\[
 \eta:\mathbb Z\longrightarrow\Lambda,\qquad k\longmapsto k1_\Lambda,
 \qquad R=\operatorname{im}(\eta),\qquad \ker\eta=n\mathbb Z.
\]
Here \(n\geq0\), and \(\mathbb Z/0\mathbb Z\) means \(\mathbb Z\). Write
\(q_n:\mathbb Z\to\mathbb Z/n\mathbb Z\) for the quotient map and
\(\iota:R\hookrightarrow\Lambda\) for the inclusion. There is an explicit unital ring isomorphism
\[
 \phi_n:\mathbb Z/n\mathbb Z\longrightarrow R,
 \qquad [k]_n\longmapsto k1_\Lambda.
\]
The equality of two representatives modulo \(n\) is precisely the assertion that their difference belongs to \(\ker\eta\), so the formula is well defined and injective. It is surjective by the definition of \(R\), and preserves both operations and the identity because \(\eta\) does. Its inverse is
\[
 \psi_n:R\longrightarrow\mathbb Z/n\mathbb Z,
 \qquad k1_\Lambda\longmapsto[k]_n.
\]
These formulas prove both inverse identities; they also prove
\(\eta=\iota\phi_nq_n\). Thus every use of integer representatives below is through a specified ring map.

Entrywise application of \(\phi_nq_n\) defines
\[
 \rho:M_2(\mathbb Z)\longrightarrow M_2(R).
\]
It preserves matrix multiplication and the identity. For an invertible integer matrix \(A\), the identity
\(\rho(A)\rho(A^{-1})=I\) proves that reduction restricts to a group homomorphism on invertible matrices. Entrywise inclusion likewise gives an injective group homomorphism
\[
 \iota_2:\mathrm{GL}_2(R)\longrightarrow\mathrm{GL}_2(\Lambda).
\]
Injectivity follows entry by entry, and an inverse over \(R\) remains an inverse over \(\Lambda\). Direct evaluation of the determinant polynomial gives
\[
 \det(\rho(A))=\phi_nq_n(\det A),\qquad
 \det(\iota_2(B))=\iota(\det B).
\]

The case \(n=1\) is the zero ring: \(1_\Lambda=0\) implies that every element of \(\Lambda\) is zero, and hence \(R=\Lambda=\{0\}\). There is one matrix over either of these rings of each fixed size; its identity and zero matrices coincide. Invertibility is defined by the existence of a two-sided inverse with product equal to the identity, so this unique matrix is invertible. Its determinant is the unique element, which is also the identity. All matrix groups over \(R\) or \(\Lambda\), and all coefficient sets over these rings appearing below, are singletons in this case. The ordered basis convention is the assertion that the associated coordinate map is an isomorphism; it includes the unique coordinate map of the zero module. The formulas below remain valid under this convention.

\paragraph{Integer generation, with elementary words and an elimination proof}

For any commutative unital ring and any element \(t\), put
\[
 U(t)=\begin{pmatrix}1&t\\0&1\end{pmatrix},\qquad
 L(t)=\begin{pmatrix}1&0\\t&1\end{pmatrix}.
\]
They satisfy \(U(s)U(t)=U(s+t)\), \(L(s)L(t)=L(s+t)\), and
\(U(t)^{-1}=U(-t)\), \(L(t)^{-1}=L(-t)\). Their determinants are one.
The specified integer matrices are
\[
 P=T_0=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 T_1=\begin{pmatrix}1&-1\\0&-1\end{pmatrix},\quad
 D=T_\infty=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
Direct multiplication gives
\[
 T_0^2=T_1^2=T_\infty^2=I,
 \qquad \det T_0=\det T_1=\det T_\infty=-1,
\]
and gives the following words:
\[
 U(1)=T_1D,\qquad U(k)=U(1)^k,\qquad
 L(k)=P U(k)P\quad(k\in\mathbb Z),
\]
\[
 S=U(-1)L(1)U(-1)
   =\begin{pmatrix}0&-1\\1&0\end{pmatrix}=PD,
 \qquad S^2=-I=(T_0T_\infty)^2.
\]
In particular, all these matrices belong to
\(\Gamma=\langle T_0,T_1,T_\infty\rangle\).

For completeness, the integer greatest-common-divisor statements used here follow from division with remainder. Replacing an ordered pair \((u,v)\), with \(v\ne0\), by \((v,u-qv)\), where \(|u-qv|<|v|\), preserves the ideal \(u\mathbb Z+v\mathbb Z\). The absolute value of the second nonzero remainder decreases. Termination therefore produces \((g,0)\), and reversing the operations expresses \(g\) as an integer linear combination of the original pair. Replacing \(g\) by \(|g|\) gives the nonnegative generator of the ideal. Iterating this argument proves, for any finite integer list, that its nonnegative greatest common divisor generates its integer ideal and is an integer linear combination of that list. The all-zero list generates the zero ideal and has greatest common divisor zero.

Now take
\[
 A=\begin{pmatrix}a&b\\c&d\end{pmatrix}\in\mathrm{SL}_2(\mathbb Z).
\]
The equality \(ad-bc=1\) gives \(a\mathbb Z+c\mathbb Z=\mathbb Z\). Left multiplication by \(U(-q)\) sends the first column \((a,c)^{\mathsf T}\) to \((a-qc,c)^{\mathsf T}\), and subsequent multiplication by \(S\) sends it to \((-c,a-qc)^{\mathsf T}\). Choose \(q\) by division so that \(|a-qc|<|c|\) whenever \(c\ne0\). Repetition terminates because the absolute values of the second coordinates decrease. Every step is invertible and preserves the integer ideal of the two entries. Thus the resulting first column is \((g,0)^{\mathsf T}\) with \(g=1\) or \(g=-1\). Multiplication by \(-I=S^2\) changes the latter into \((1,0)^{\mathsf T}\).

Let \(E\) be the product of these elementary words. It has determinant one and satisfies \(EAe_1=e_1\), where \(e_1=(1,0)^{\mathsf T}\). Consequently
\[
 EA=\begin{pmatrix}1&z\\0&1\end{pmatrix}=U(z)
\]
for some integer \(z\): the determinant forces its lower-right entry to equal one. Therefore \(A=E^{-1}U(z)\) is a word in the matrices \(U(k)\) and \(L(k)\). This proves the exact generation statement
\[
 \mathrm{SL}_2(\mathbb Z)=\langle U(1),L(1)\rangle\subseteq\Gamma.
\]

An invertible integer matrix has determinant an integer unit, since taking determinants in its inverse identity gives a product equal to one. The integer units are \(1\) and \(-1\). Conversely, the adjugate formula supplies an integer inverse for a matrix with determinant \(1\) or \(-1\). For \(M\in\mathrm{GL}_2(\mathbb Z)\) with determinant \(-1\), the matrix \(MD\) has determinant one, and
\(M=(MD)D\in\Gamma\). The determinant-one case was just proved. Since the displayed generators are invertible integer matrices, both inclusions are now established:
\[
 \boxed{\Gamma=\mathrm{GL}_2(\mathbb Z).}
\]

\paragraph{The determinant maps and their exact correspondences}

For a commutative unital ring \(A\), let
\[
 H_A=\{1_A,-1_A\}\subseteq A^\times,
 \qquad G_A^{\pm}=\{M\in\mathrm{GL}_2(A):\det M\in H_A\}.
\]
This is a set of elements, so coincident elements are counted once. For \(h\in H_A\), write
\(D_A(h)=\operatorname{diag}(1_A,h)\). Since \(h^2=1_A\), this matrix is its own inverse. Determinant gives the split exact sequence
\[
 1\longrightarrow\mathrm{SL}_2(A)\longrightarrow G_A^{\pm}
 \xrightarrow{\det}H_A\longrightarrow1,
 \qquad h\longmapsto D_A(h)
\]
with the displayed section: its determinant is \(h\), the kernel consists exactly of determinant-one matrices, and multiplication of these diagonal matrices agrees with multiplication in \(H_A\).

An explicit bijection and its inverse are
\[
 \mathrm{SL}_2(A)\times H_A\longrightarrow G_A^{\pm},
 \qquad (B,h)\longmapsto B D_A(h),
\]
\[
 M\longmapsto\bigl(MD_A(\det M),\det M\bigr).
\]
The first coordinate in the inverse has determinant \((\det M)^2=1_A\). Multiplying either formula into the other uses \(D_A(h)^2=I\) and gives the identity. The group multiplication transported to these pairs is
\[
 (B,h)(C,k)=\bigl(BD_A(h)CD_A(h),hk\bigr).
\]
Thus the determinant-one subgroup and the generated integer group are related by these explicit inclusion, quotient, section, and product maps.

For \(A=\mathbb Z\), the determinant target has two elements and the preceding section is \(1\mapsto I\), \(-1\mapsto T_\infty\). For \(A=R\), its cardinality is
\[
 |H_R|=\begin{cases}1,&n=1\text{ or }n=2,\\2,&n=0\text{ or }n\ge3.
 \end{cases}
\]
Indeed, \(1_R=-1_R\) is equivalent to \(2\in n\mathbb Z\); for the nonnegative values of \(n\), this occurs exactly for \(n=1,2\). Reduction intertwines the determinant maps through
\[
 \chi:\{1,-1\}\longrightarrow H_R,\quad\epsilon\longmapsto\epsilon1_R,
 \qquad \det\circ\rho=\chi\circ\det.
\]

There is also a split exact sequence with the full unit group:
\[
 1\longrightarrow\mathrm{SL}_2(R)\longrightarrow\mathrm{GL}_2(R)
 \xrightarrow{\det}R^\times\longrightarrow1,
 \qquad u\longmapsto\operatorname{diag}(1_R,u).
\]
The group \(G_R^{\pm}\) is precisely the inverse image of \(H_R\) under this map. In particular, the equality \(G_R^{\pm}=\mathrm{GL}_2(R)\) is equivalent to \(H_R=R^\times\), by this explicit surjective determinant map. For example, over \(\mathbb Z/5\mathbb Z\), the matrix \(\operatorname{diag}(1,2)\) has determinant \(2\), a unit outside \(\{1,-1\}=\{1,4\}\); this exhibits the precise determinant obstruction to its belonging to \(G_R^{\pm}\).

\paragraph{Constructive surjectivity of reduction on the special linear group}

The case \(n=0\) is handled by the inverse isomorphism \(\psi_0\) applied entrywise: it sends a determinant-one matrix over \(R\) to its unique determinant-one integer matrix. For \(n=1\), the target is a singleton and the integer identity is a lift. We now give a complete elementary-matrix lift for every \(n\ge2\).

First, an element \([k]_n\) is a unit exactly when \(\gcd(k,n)=1\). A greatest-common-divisor identity \(uk+vn=1\) gives the inverse \([u]_n\). Conversely, a multiplicative inverse gives \(k\ell+wn=1\), which forces the greatest common divisor to equal one. This also proves that a representative avoiding zero modulo every prime divisor of \(n\) is a unit modulo \(n\).

Consider
\[
 A=\begin{pmatrix}a&b\\c&d\end{pmatrix}\in\mathrm{SL}_2(R).
\]
For every prime \(p\) dividing \(n\), define
\[
 \pi_p:R\longrightarrow\mathbb Z/p\mathbb Z,\qquad k1_\Lambda\longmapsto[k]_p.
\]
This is well defined because \(p\mid n\). The determinant identity shows that \(\pi_p(a)\) and \(\pi_p(c)\) do not both vanish. Choose
\[
 t_p=\begin{cases}0,&\pi_p(a)\ne0,\\1,&\pi_p(a)=0.\end{cases}
\]
In the second case \(\pi_p(c)\ne0\). Hence
\(\pi_p(a)+t_p\pi_p(c)\ne0\) in both cases.

Here is an explicit simultaneous integer choice, including its justification. Let
\(N=\prod_{p\mid n}p\), and put \(N_p=N/p\). Since \(\gcd(N_p,p)=1\), choose an integer \(h_p\) satisfying \(h_pN_p\equiv1\pmod p\). Define
\[
 T=\sum_{p\mid n} t_p h_pN_p,\qquad t=T1_R.
\]
Modulo a fixed prime \(p\), all terms indexed by other primes vanish, and the term indexed by \(p\) is \(t_p\). Thus this formula supplies the needed simultaneous residues without an unproved existence assertion. The element
\[
 u=a+tc
\]
avoids zero modulo every prime divisor of \(n\), and the preceding unit criterion makes \(u\) a unit of \(R\).

Set \(v=b+td\). Direct matrix multiplication gives
\[
 L(-cu^{-1})U(t)A
 =\begin{pmatrix}u&v\\0&d-cu^{-1}v\end{pmatrix}
 =\begin{pmatrix}u&v\\0&u^{-1}\end{pmatrix}.
\]
For the second equality, determinants on the first equality give
\(u(d-cu^{-1}v)=1\), and multiplication by \(u^{-1}\) determines the lower-right entry. Therefore
\begin{equation}
 A=U(-t)L(cu^{-1})\operatorname{diag}(u,u^{-1})U(u^{-1}v).
 \label{bt:eq-prime-image-elimination}
\end{equation}
The diagonal matrix has the following elementary word:
\begin{equation}
 \operatorname{diag}(u,u^{-1})
 =U(u)L(-u^{-1})U(u)U(-1)L(1)U(-1).
 \label{bt:eq-prime-image-diagonal}
\end{equation}
Indeed, the first three factors equal
\(\left(\begin{smallmatrix}0&u\\-u^{-1}&0\end{smallmatrix}\right)\),
the last three equal
\(\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\),
and their product is the claimed diagonal matrix.

Equations \eqref{bt:eq-prime-image-elimination} and \eqref{bt:eq-prime-image-diagonal} express \(A\) as a finite word in \(U(r)\), \(L(r)\) with \(r\in R\). For every parameter \(r\), choose an integer \(\widetilde r\) satisfying \(\phi_nq_n(\widetilde r)=r\), and replace the factor by the corresponding integer elementary matrix. Their product belongs to \(\mathrm{SL}_2(\mathbb Z)\), and reduction sends it to the original word, hence to \(A\). We have proved
\[
 \boxed{\rho:\mathrm{SL}_2(\mathbb Z)\twoheadrightarrow\mathrm{SL}_2(R).}
\]

This construction provides an explicit right inverse of sets. For \(n\ge2\), choose the least nonnegative representative of every residue, use the displayed choices of \(t_p\), choose the least positive inverse of \(N_p\) modulo \(p\), and lift all the elementary parameters by their least nonnegative representatives. Let \(s_n(A)\) denote the resulting product. Use the entrywise inverse for \(n=0\) and use \(s_1(A)=I\) for the singleton target. Then
\[
 s_n:\mathrm{SL}_2(R)\longrightarrow\mathrm{SL}_2(\mathbb Z),
 \qquad \rho\circ s_n=\operatorname{id}_{\mathrm{SL}_2(R)}.
\]
Only this right-inverse identity is asserted for \(s_n\); its construction and role are fully specified.

\paragraph{Constructive surjectivity for the determinant-sign target}

Let \(A\in G_R^{\pm}\), and put \(h=\det A\). Choose
\(\epsilon\in\{1,-1\}\) with \(\epsilon1_R=h\). For \(n=1,2\), use \(\epsilon=1\). For \(n=0\) or \(n\ge3\), the choice is unique because \(\chi\) is injective. Define
\[
 B=A D_R(h),\qquad
 \widetilde A=s_n(B)\operatorname{diag}(1,\epsilon).
\]
The equality \(h^2=1_R\) gives \(\det B=1_R\), so the preceding construction applies. The lift \(\widetilde A\) is an invertible integer matrix, and
\[
 \rho(\widetilde A)=B D_R(h)=A D_R(h)^2=A.
\]
Reduction of every invertible integer matrix has determinant in \(H_R\), by the determinant compatibility already proved. Consequently its image is exactly the stated target:
\[
 \boxed{\rho(\Gamma)=\rho(\mathrm{GL}_2(\mathbb Z))=G_R^{\pm}
       =\mathrm{GL}_2(R)^{\pm}.}
\]
The formula for \(\widetilde A\) is a right inverse of sets and proves surjectivity with explicit choices. The two reduction statements in the statement above are therefore both established, for every allowed ring including the zero ring.

\end{proof}

\sourcecredit{Conrad's Theorem~\(1.1\) proves generation by \(S\) and \(T\), and Corollary~\(2.6\) states generation by the upper and lower elementary matrices \citep[Theorem~\(1.1\), p.~\(1\); Corollary~\(2.6\), p.~\(6\)]{KeithConradSL2ZC6}. The exact words are \(S=T_0T_\infty\), \(T=T_1T_\infty\), and \(L(1)=ST^{-1}S^{-1}\). His Theorem~\(3.2\) and Milne's page~\(28\) concern the same entrywise reduction homomorphism. The two local repairs to Milne's displayed proof are separated below; the surjectivity result is retained.}

\subsection{The coefficient orbit and the ambient ideal}

\begin{proposition}[Coefficient orbits and the two ideal conditions]
\label{bt:prop-prime-image-orbits}
Let \(R\subseteq\Lambda\) be the prime image ring and let \(r=(x,y)\) be an ordered basis. Use the right action
\[
 (x,y)\begin{pmatrix}a&b\\c&d\end{pmatrix}=(ax+cy,bx+dy).
\]
The first-vector orbit under the displayed integer generators is exactly
\[
 \{ax+by:a,b\in R,\ aR+bR=R\}.
\]
The determinant-one subgroup already has this orbit. The alternative display \((ax+by,cx+dy)\) is the action by the transpose, with reversed multiplication order.

Ideal extension gives an inclusion of this coefficient target in \(\{ax+by:a,b\in R,\ a\Lambda+b\Lambda=\Lambda\}\). In positive characteristic the coefficient conditions agree. In characteristic zero, for integer representatives \(A,B\), the first condition is equivalent to \(\gcd(A,B)=1\), and the second to the image of that greatest common divisor being a unit in \(\Lambda\). The proof supplies the exact completion, orbit--coset, ideal-extension, and localization maps.
\end{proposition}
\begin{proof}\label{bt:prop-prime-image-orbits:proof}
A B\'ezout pair completes a coefficient column and supplies the orbit map and its inverse coset description. Extending the generated ideal gives the ambient condition. A greatest-common-divisor computation proves the positive-characteristic equality and identifies the exact localization needed in characteristic zero.
\paragraph{The two basis-coordinate conventions and the exact intertwining maps}

Let \(r=(x,y)\) be the chosen ordered basis of \(\Lambda^2\). Its coordinate map is
\[
 \beta_r:\Lambda^2\longrightarrow\Lambda^2,
 \qquad \begin{pmatrix}a\\b\end{pmatrix}\longmapsto ax+by.
\]
The domain is regarded as the column coordinate module, and the codomain as the vector module with basis \(r\). The basis assertion says exactly that \(\beta_r\) is an isomorphism; its inverse sends a vector to its unique coefficient column. Restricting the domain along \(R^2\hookrightarrow\Lambda^2\) gives an injective map, denoted by the same symbol, whose image is \(Rx+Ry\).

For
\(A=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\),
the stipulated right action is
\[
 rA=(ax+cy,bx+dy).
\]
Its two components are \(\beta_r(Ae_1)\) and \(\beta_r(Ae_2)\). In particular, the first coefficient column is \((a,c)^{\mathsf T}\). The alternative displayed expression is related to this action by the exact formula
\[
 (ax+by,cx+dy)=rA^{\mathsf T}.
\]
Transposition is an involution and satisfies
\((AB)^{\mathsf T}=B^{\mathsf T}A^{\mathsf T}\). It therefore gives an isomorphism from the matrix group with its usual multiplication to the opposite group, with inverse again transposition. Writing \(r\star A=rA^{\mathsf T}\), the exact composition rule is
\[
 (r\star A)\star B=r\star(BA).
\]
This formula specifies the order change required to pass between the two displayed coordinate expressions.

Transposition preserves determinant and invertibility, so
\((G_R^{\pm})^{\mathsf T}=G_R^{\pm}\). At the integer-generator level the relevant maps can also be written explicitly:
\[
 T_0^{\mathsf T}=T_0,\qquad T_\infty^{\mathsf T}=T_\infty,
 \qquad T_1^{\mathsf T}=D L(1)
 =T_\infty T_0T_1T_\infty T_0.
\]
Thus using the alternative expression with the displayed generators produces exactly the same set of ordered bases, with its multiplication order specified by the opposite-group map.

For vectors, the corresponding coordinate representation is the explicit group homomorphism
\[
 F_r:\mathrm{GL}_2(R)\longrightarrow\mathrm{GL}_\Lambda(\Lambda^2),
 \qquad F_r(A)=\beta_r\,\iota_2(A)\,\beta_r^{-1}.
\]
Composition follows by cancellation of adjacent inverse coordinate maps. It is injective because both \(\iota_2\) and conjugation by \(\beta_r\) are injective. It satisfies
\(F_r(A)x=\beta_r(Ae_1)\) and
\(F_r(A)y=\beta_r(Ae_2)\). These equations identify the first-component basis orbit with a vector orbit through a specified map.

\paragraph{Complete coefficient-orbit computation}

Define the set of unimodular coefficient columns by
\[
 \operatorname{Um}_2(R)=\left\{\begin{pmatrix}a\\b\end{pmatrix}\in R^2:
                          aR+bR=R\right\}.
\]
For a matrix
\(A=\left(\begin{smallmatrix}a&c\\b&d\end{smallmatrix}\right)\in G_R^{\pm}\),
let \(h=\det A\). Its first column is unimodular because
\[
 a(hd)+b(-hc)=h(ad-bc)=h^2=1_R.
\]
Conversely, for a column \((a,b)^{\mathsf T}\in\operatorname{Um}_2(R)\), choose \(s,t\in R\) with \(as+bt=1_R\). Then
\[
 C(a,b;s,t)=\begin{pmatrix}a&-t\\b&s\end{pmatrix}\in\mathrm{SL}_2(R),
 \qquad C(a,b;s,t)e_1=\begin{pmatrix}a\\b\end{pmatrix}.
\]
The determinant is \(as+bt=1_R\), and its inverse is
\[
 C(a,b;s,t)^{-1}=\begin{pmatrix}s&t\\-b&a\end{pmatrix}.
\]
These formulas prove the two orbit equalities
\[
 \boxed{G_R^{\pm}e_1=\mathrm{SL}_2(R)e_1=\operatorname{Um}_2(R).}
\]
Because \(S e_1=e_2\) and \(S\in\mathrm{SL}_2(R)\), the same set is the orbit of \(e_2\) under either group. Transposition gives the same coefficient set for row-vector orbits, using the exact convention map in the previous section.

There is also a direct bijection between determinant-one completions of the fixed column and its Bezout pairs:
\[
 \begin{pmatrix}a&c\\b&d\end{pmatrix}
 \longmapsto (d,-c),
 \qquad
 (s,t)\longmapsto\begin{pmatrix}a&-t\\b&s\end{pmatrix}.
\]
Their domains are respectively the matrices of determinant one with that first column and the pairs satisfying \(as+bt=1_R\). They are inverse by inspection of entries. More generally, determinant-\(h\) completions, for fixed \(h\in H_R\), correspond to the same Bezout pairs by
\[
 \begin{pmatrix}a&c\\b&d\end{pmatrix}\longmapsto(hd,-hc),
 \qquad (s,t)\longmapsto\begin{pmatrix}a&-ht\\b&hs\end{pmatrix}.
\]
The inverse identities use \(h^2=1_R\), and the determinant check is \(h(as+bt)=h\).

For an explicit orbit--coset correspondence, the stabilizer of \(e_1\) in \(G_R^{\pm}\) is
\[
 K_R=\left\{\begin{pmatrix}1&t\\0&h\end{pmatrix}:
                      t\in R,\ h\in H_R\right\}.
\]
Indeed, fixing \(e_1\) prescribes the first column, and then determinant prescribes the lower-right entry. The map
\[
 G_R^{\pm}/K_R\longrightarrow\operatorname{Um}_2(R),\qquad AK_R\longmapsto Ae_1
\]
is well defined. It is surjective by the displayed completion. Equality \(Ae_1=Be_1\) is equivalent to \(B^{-1}A\in K_R\), which proves injectivity. Its inverse sends a unimodular column to the coset of any displayed completion. The independence of the Bezout pair can be checked without a choice convention: for two pairs \((s,t)\), \((s',t')\),
\[
 C(a,b;s,t)^{-1}C(a,b;s',t')
 =\begin{pmatrix}1&ts'-st'\\0&1\end{pmatrix}\in K_R.
\]

The ordered-basis orbit itself is precisely
\[
 \left\{(ax+cy,bx+dy):
 a,b,c,d\in R,\ ad-bc\in H_R\right\}.
\]
The orbit map \(A\mapsto rA\) is injective: equality of both vector components gives equality of their unique coefficient columns. Its image has just been described by the exact generated group and the definition of matrix action. Taking the first component gives
\[
 \boxed{\begin{gathered}\{\text{first components of the generated basis orbit}\}\\
       =\{ax+by:a,b\in R,\ aR+bR=R\}.\end{gathered}}
\]
The same set comes from the reduction of \(\mathrm{SL}_2(\mathbb Z)\), because reduction onto \(\mathrm{SL}_2(R)\) is surjective and that group already has the full displayed coefficient orbit. This proves the exact extent to which the change from the claimed integer special-linear group to the actual integer general-linear group leaves the coefficient orbit unchanged.

\paragraph{Extension of ideals and the exact comparison with the ambient-ring condition}

For an ideal \(I\subseteq R\), its extended ideal is
\[
 I\Lambda=\left\{\sum_{j=1}^m\iota(i_j)\lambda_j:
                 i_j\in I,\ \lambda_j\in\Lambda,\ m\ge0\right\}.
\]
For \(I=aR+bR\), this equals \(a\Lambda+b\Lambda\). To prove both inclusions, expand each \(i_j=ar_j+bs_j\) in the displayed sum; the result is
\(a\sum_jr_j\lambda_j+b\sum_js_j\lambda_j\). Conversely, each term \(a\lambda+b\mu\) is a sum of the prescribed form because \(a,b\in I\). This is the ideal-extension map being used throughout.

Choose integer representatives \(A,B\) of \(a,b\), and set
\[
 d=\gcd(A,B,n)\ge0.
\]
The greatest-common-divisor argument already proved gives integers \(u,v,w\) with \(d=uA+vB+wn\), and gives integer divisibility of \(A\), \(B\), and \(n\) by \(d\) when \(d\ne0\). Mapping this identity into \(R\) and \(\Lambda\) proves
\begin{equation}
 aR+bR=(d1_R)R,\qquad
 a\Lambda+b\Lambda=(d1_\Lambda)\Lambda.
 \label{bt:eq-prime-image-gcd-ideals}
\end{equation}
For \(d=0\), all three integers are zero and both identities say that the generated ideal is zero, so this case is also covered. Replacing representatives changes \(A\) or \(B\) by a multiple of \(n\), preserving the integer ideal generated by \(A,B,n\); hence the nonnegative generator \(d\) is independent of those choices.

The implication from \(aR+bR=R\) to \(a\Lambda+b\Lambda=\Lambda\) follows by applying the unital inclusion to a Bezout identity. The reverse question is completely determined by \eqref{bt:eq-prime-image-gcd-ideals} and the characteristic, as follows.

\paragraph{Positive characteristic, including the zero ring}

For \(n\ge2\), the integer \(d\) is a positive divisor of \(n\). The unit ideal in \(R\) is obtained exactly for \(d=1\), either by the unit criterion modulo \(n\), or by comparing the inverse images of ideals under \(q_n\). The ambient ideal is also the unit ideal exactly for \(d=1\). To prove the latter assertion, suppose its generator has an inverse, so that
\(d1_\Lambda\cdot\lambda=1_\Lambda\). Put \(m=n/d\). Multiplication by \(m1_\Lambda\) gives
\[
 m1_\Lambda=(n1_\Lambda)\lambda=0.
\]
By the stated kernel of \(\eta\), this implies \(n\mid m\). The positive integer \(m=n/d\) lies between one and \(n\), and divisibility by \(n\) forces \(m=n\), hence \(d=1\). For \(d=1\), the generator is the identity, so both ideals are the full rings. For \(n=1\), the singleton-ring discussion proves both conditions for its only coefficient pair. Thus
\[
 \boxed{aR+bR=R\quad\Longleftrightarrow\quad
        a\Lambda+b\Lambda=\Lambda\qquad(n\ge1).}
\]

One can record a stronger exact extension--contraction identity for these rings. Every ideal of \(R\) has the form \((d1_R)R\) for a positive divisor \(d\mid n\): its inverse image under the surjection \(q_n\), transported through \(\phi_n\), is an integer ideal containing \(n\mathbb Z\), hence is \(d\mathbb Z\) with \(d\mid n\). For such an ideal, take \(k1_R\in(d1_\Lambda)\Lambda\cap R\). Write \(k1_\Lambda=d1_\Lambda\cdot\lambda\), and multiply by \((n/d)1_\Lambda\). The result is \((n/d)k1_\Lambda=0\), so \(n\mid(n/d)k\), which implies \(d\mid k\) in \(\mathbb Z\). Hence \(k1_R\in(d1_R)R\). The other inclusion follows from extension. Therefore
\[
 (I\Lambda)\cap R=I\qquad\text{for every ideal }I\subseteq R,
 \quad n\ge1.
\]
For \(n=1\), this is the equality of the singleton ideals. This identity supplies the precise relationship of the ideals under inclusion and extension in positive characteristic.

\paragraph{Characteristic zero and the integer units of the ambient ring}

For \(n=0\), the maps \(\phi_0\) and \(\psi_0\) identify \(R\) with \(\mathbb Z\) by explicit inverse ring maps. Define
\[
 S_\Lambda=\{k\in\mathbb Z:k1_\Lambda\in\Lambda^\times\}.
\]
It contains \(1,-1\), excludes zero, and is closed under multiplication. Closure follows by multiplying inverses; exclusion of zero follows from \(1_\Lambda\ne0\) in characteristic zero. For \(d=\gcd(A,B)\), equation \eqref{bt:eq-prime-image-gcd-ideals} proves the exact equivalences
\[
 aR+bR=R\quad\Longleftrightarrow\quad d=1,
\]
\[
 a\Lambda+b\Lambda=\Lambda\quad\Longleftrightarrow\quad d\in S_\Lambda.
\]
The second follows because a principal ideal generated by an element of a commutative unital ring is the unit ideal exactly when that element has a multiplicative inverse: the equation expressing the identity as a multiple provides the inverse. This includes \(d=0\), since zero belongs to neither side of the second equivalence.

The relationship also has an explicit localization map. Regard \(S_\Lambda^{-1}\mathbb Z\) as fractions \(a/s\) with \(a\in\mathbb Z\), \(s\in S_\Lambda\), where two fractions agree exactly when their cross products agree in \(\mathbb Z\). Define
\[
 j:S_\Lambda^{-1}\mathbb Z\longrightarrow\Lambda,
 \qquad\frac as\longmapsto(a1_\Lambda)(s1_\Lambda)^{-1}.
\]
Cross multiplication followed by multiplication by the two inverses proves that this map is well defined. The formulas for adding and multiplying fractions prove that it is a unital ring homomorphism. An image equal to zero gives \(a1_\Lambda=0\) after multiplication by \(s1_\Lambda\), hence \(a=0\) by characteristic zero, proving injectivity. The map restricts to the original integer inclusion. Any unital ring map extending that inclusion must send \(s^{-1}\) to the unique inverse of \(s1_\Lambda\); this proves uniqueness of the displayed extension.

For an integer \(d\), its image is a unit in this localization exactly for \(d\in S_\Lambda\). One direction uses the fraction \(1/d\). For the other, an equation \(d(a/s)=1\) gives the integer equality \(da=s\). Since \(s1_\Lambda\) is a unit, the formula
\((a1_\Lambda)(s1_\Lambda)^{-1}\) is an inverse for \(d1_\Lambda\), and hence \(d\in S_\Lambda\). Thus the ambient-ring coefficient condition is also the unit-ideal condition after this specified localization:
\[
 a\Lambda+b\Lambda=\Lambda
 \quad\Longleftrightarrow\quad
 a(S_\Lambda^{-1}\mathbb Z)+b(S_\Lambda^{-1}\mathbb Z)=S_\Lambda^{-1}\mathbb Z.
\]
Here the coefficients are transported from \(R\) by \(\psi_0\). The equality follows from their greatest common divisor and the proven unit criterion, with all ring maps specified.

Consequently the two coefficient conditions agree for every pair in characteristic zero precisely when \(S_\Lambda=\{1,-1\}\). To prove necessity, any positive integer \(d\ge2\) belonging to \(S_\Lambda\) yields the pair \((d,0)\), whose ambient ideal is the unit ideal and whose integer ideal is \(d\mathbb Z\). Any element of \(S_\Lambda\) outside \(\{1,-1\}\) has absolute value at least two, and its absolute value is also a unit. Sufficiency follows directly from the two greatest-common-divisor equivalences.

For a concrete strict inclusion, take \(\Lambda=\mathbb Q\), with its usual integer inclusion and \(R=\mathbb Z\). The pair \((2,0)\) gives
\[
 2\mathbb Z+0\mathbb Z=2\mathbb Z\ne\mathbb Z,
 \qquad 2\mathbb Q+0\mathbb Q=\mathbb Q,
\]
where the first inequality is proved by the absence of an integer solution of \(2k=1\), and the second equality is proved by \(2\cdot(1/2)=1\). The coefficient vector lies in the ambient-ring target and outside the orbit calculated above. This example concerns the ideal-extension map and the particular matrix orbit; it supplies no triangle automorphism.

\paragraph{The larger target as an explicitly related ambient orbit}

To make the relationship between the two coefficient targets exact, define
\[
 C_\Lambda=\left\{\begin{pmatrix}a\\b\end{pmatrix}\in R^2:
                         a\Lambda+b\Lambda=\Lambda\right\}.
\]
There is an inclusion \(\operatorname{Um}_2(R)\hookrightarrow C_\Lambda\) given by the identity on coefficient columns, and its image under \(\beta_r\) is the inclusion of the generated vector orbit into the stated ambient-ring target. This inclusion is proved by extension of the Bezout identity, rather than by identifying the rings.

The same completion formula works over \(\Lambda\): an equation
\(a\alpha+b\beta=1_\Lambda\) gives
\[
 \begin{pmatrix}a&-\beta\\b&\alpha\end{pmatrix}\in\mathrm{SL}_2(\Lambda)
\]
with first column \((a,b)^{\mathsf T}\). Conversely, the determinant of a determinant-one completion gives precisely that equation. Applying \(\beta_r\), the exact relation is
\[
 \beta_r(C_\Lambda)
 =\bigl(\beta_r\mathrm{SL}_2(\Lambda)\beta_r^{-1}\cdot x\bigr)
       \cap\beta_r(R^2),
\]
whereas
\[
 \beta_r(\operatorname{Um}_2(R))
 =F_r(\mathrm{SL}_2(R))\cdot x
 =F_r(G_R^{\pm})\cdot x.
\]
The group inclusion \(\iota_2:\mathrm{SL}_2(R)\hookrightarrow\mathrm{SL}_2(\Lambda)\) and the common coordinate map \(\beta_r\) intertwine these actions. These formulas provide explicit maps relating the two targets and their matrix orbits.

\end{proof}

\sourcecredit{Conrad, p.~\(8\), in the paragraph following Corollary~\(3.6\), states that \(\mathrm{SL}_2(\mathbb Z)\) acts transitively on primitive integer vectors \citep[p.~\(8\)]{KeithConradSL2ZC6}. The displayed determinant-one completion and reduction maps give the residue-ring orbit, and the ideal-extension calculation gives its exact relation to Grothendieck's ambient-ring condition on scan~\(77\) \citep[scan~\(77\)]{GrothCote79}.}

\subsection{The full fixed-vector conclusion}

The chapter's all-basis triangle set is partitioned by its determinant-type map. For a basis \((x,y)\), the type fiber with \(e=x\wedge y\) consists of the faces with pair wedge in \(\{e,-e\}\). The identity on vertices and the inclusion of this face fiber give the exact incidence map to Definition~\ref{bt:def-basis-graph}. A permutation preserving every determinant type restricts, through the same vertex permutation, to an automorphism of each fiber; this restriction respects composition. The following is Grothendieck's full fixed-type statement.

\begin{lemma}[Grothendieck's fixed vectors over the prime image ring]
\label{bt:lem-groth-prime-image-fixed}
Let \(\Lambda\) be a nonzero commutative unital ring, let \(M\) be a free rank-two \(\Lambda\)-module, and let \((x,y)\) be an ordered basis. Set \(e=x\wedge y\), \(i=\{e,-e\}\), and \(R=\operatorname{im}(\mathbb Z\to\Lambda)\). Let \(V\) consist of the vectors belonging to an ordered basis, and let
\[
 \mathcal F_i=\{\{v,w,z\}\subset V:|\{v,w,z\}|=3,
                   \ v+w+z=0,\ v\wedge w\in i\}.
\]
Every permutation \(u:V\to V\) satisfying
\[
 u(\mathcal F_i)=\mathcal F_i,\qquad u(-v)=-u(v),\qquad
 u(x)=x,\qquad u(y)=y
\]
fixes each vector \(ax+by\) with \(a,b\in R\) and \(a\Lambda+b\Lambda=\Lambda\).
\end{lemma}
\sourcecredit{The complete statement is Grothendieck's, cote~\(79\), scan~\(77\), with the actual-vector definitions on scans~\(72\)--\(73\). Grothendieck states the full ambient-ring ideal condition.}
\begin{proof}\label{bt:lem-groth-prime-image-fixed:proof}
The face relation gives equivariance under each displayed integer reflection on every admissible basis. Integer determinant-one words therefore fix the primitive integer combinations of the original basis. For the full target, its integer greatest common divisor becomes a unit in the ambient ring. Rescaling a fixed basis by this unit and its inverse gives two fixed combinations; subtracting their equations fixes the target vector.
The basis isomorphism and its inverse are
\[
\begin{gathered}
 \theta:\Lambda^2\longrightarrow M,\qquad(a,b)^{\mathsf T}\longmapsto ax+by,\\
 \theta^{-1}(v)=\text{the unique basis-coefficient column of }v.
\end{gathered}
\]
Integer coefficients act through \(k\mapsto k1_\Lambda\).
\paragraph{The vertex condition and admissible bases}

For \(v=ax+by\), the vertex condition is exactly
\[
 v\in V\quad\Longleftrightarrow\quad a\Lambda+b\Lambda=\Lambda.
\]
Indeed, a basis \((v,w)\) with \(w=cx+dy\) has invertible coefficient matrix
\(C=\left(\begin{smallmatrix}a&c\\b&d\end{smallmatrix}\right)\).
Its determinant \(\delta=ad-bc\) is a unit, as follows by taking determinants in the inverse identity. Consequently
\[
 a(\delta^{-1}d)+b(-\delta^{-1}c)=1_\Lambda.
\]
Conversely, an equation \(as+bt=1_\Lambda\) gives the explicit completion
\[
 C=\begin{pmatrix}a&-t\\b&s\end{pmatrix},\qquad
 C^{-1}=\begin{pmatrix}s&t\\-b&a\end{pmatrix}.
\]
Multiplying these matrices in either order gives the identity. Hence
\((v,-tx+sy)\) is a basis. This proves the equivalence through the displayed maps and inverse matrices.

The exterior square is free of rank one on \(e\). In coordinates, the alternating bilinear map
\[
 (\theta(a,b),\theta(c,d))\longmapsto ad-bc
\]
induces an inverse to \(\Lambda\to\bigwedge^2M\), \(t\mapsto te\): expansion by bilinearity and alternation gives
\[
 (ax+by)\wedge(cx+dy)=(ad-bc)e,
\]
and the induced coefficient map sends \(e\) to one. Thus equality of such wedge multiples is equality of their coefficients. In particular, \(e\ne0\) because \(\Lambda\ne0\).

Define the admissible ordered-basis set
\[
 \mathcal B_i=\{(p,q)\in M^2:p\wedge q\in\{e,-e\}\}.
\]
The coefficient determinant of such a pair is \(1_\Lambda\) or \(-1_\Lambda\), and its adjugate gives an inverse. Thus every pair in \(\mathcal B_i\) is a basis and both entries lie in \(V\).

For \((p,q)\in\mathcal B_i\), put \(z=-p-q\). Its wedge with \(p\) is
\[
 z\wedge p=(-p-q)\wedge p=p\wedge q\in i,
\]
so \((z,p)\) is also a basis and \(z\in V\). The three vectors are distinct. Equality \(p=q\) forces \(p\wedge q=0\); equality \(p=z\) gives \(q=-2p\) and again forces that wedge to vanish; equality \(q=z\) has the same consequence. Each contradicts \(p\wedge q\in\{e,-e\}\) and \(e\ne0\). We have therefore proved that
\[
 (p,q)\longmapsto\{p,q,-p-q\}
\]
is a well-defined map from \(\mathcal B_i\) to \(\mathcal F_i\).

Conversely, the three ordered wedges obtained from a face with sum zero differ only by sign:
\[
 v\wedge(-v-w)=-v\wedge w,\qquad
 w\wedge(-v-w)=v\wedge w.
\]
Together with reversing an ordered wedge, these identities prove that every ordered pair of distinct vertices of a face belongs to \(\mathcal B_i\). In particular, applying \(u\) to the face of an admissible pair shows that \((u(p),u(q))\) remains admissible and gives the exact identity
\begin{equation}
 u(-p-q)=-u(p)-u(q).
 \label{bt:eq-prime-image-face}
\end{equation}
The use of antipodal commutation also gives
\(u(p+q)=u(p)+u(q)\) for these admissible pairs. All arguments remain valid when \(e=-e\); no division by two or distinction between those two displayed elements has been used.

\paragraph{Equivariance on every admissible basis}

For an ordered basis \(r=(p,q)\), use the stipulated right action
\[
 (p,q)\begin{pmatrix}a&b\\c&d\end{pmatrix}
       =(ap+cq,bp+dq).
\]
The coefficient matrix acts on column coordinates, so its first column gives the first vector. The alternative display \((ap+bq,cp+dq)\) is exactly \(rA^{\mathsf T}\); transposition reverses multiplication, since \((AB)^{\mathsf T}=B^{\mathsf T}A^{\mathsf T}\). The following calculations all use the stated right action.

Let \(u^{(2)}(p,q)=(u(p),u(q))\) on \(\mathcal B_i\), which the previous section has shown to be well defined. The matrices act by
\[
 rT_0=(q,p),\qquad rT_\infty=(p,-q),\qquad
 rT_1=(p,-p-q).
\]
All three pairs are admissible: their wedges are the negatives of the original wedge. Componentwise evaluation, antipodal commutation, and \eqref{bt:eq-prime-image-face}, respectively, prove
\begin{equation}
 u^{(2)}(rT_j)=u^{(2)}(r)T_j
 \qquad(j\in\{0,1,\infty\}).
 \label{bt:eq-prime-image-generator-equivariance}
\end{equation}
Each generator is an involution by direct multiplication. Repeated application of \eqref{bt:eq-prime-image-generator-equivariance} proves, for every word \(A\) in those generators,
\begin{equation}
 u^{(2)}(rA)=u^{(2)}(r)A
 \qquad(r\in\mathcal B_i).
 \label{bt:eq-prime-image-word-equivariance}
\end{equation}
Every intermediate pair is admissible, since its wedge is multiplied by the determinant sign of a generator. This establishes equivariance on its entire asserted domain and supplies the exact incidence-to-matrix map used in the proof.

Proposition~\ref{bt:prop-prime-image-reflections} gives a complete elementary-word proof that the displayed generators contain every integer determinant-one matrix. These are exactly the same right-action matrices as in the preceding identities, acting through the stated integer ring map.

It follows from \eqref{bt:eq-prime-image-word-equivariance} that
\begin{equation}
 u^{(2)}(rA)=u^{(2)}(r)A
 \qquad(r\in\mathcal B_i,\ A\in\mathrm{SL}_2(\mathbb Z)).
 \label{bt:eq-prime-image-equivariance}
\end{equation}
In particular, every integer determinant-one change of the fixed basis is fixed componentwise. This conclusion uses an actual incidence compatibility proved above, rather than an unsupported assertion about arbitrary permutations of vertices.

\paragraph{The complete ambient-ring target}

Fix \(a,b\in R\) with \(a\Lambda+b\Lambda=\Lambda\). Choose integers \(A,B\) with \(a=\eta(A)\), \(b=\eta(B)\). Their greatest common divisor \(d=\gcd(A,B)\) is positive. Indeed, greatest common divisor zero means \(A=B=0\), which would make the given ideal zero in the nonzero ring.

The Euclidean algorithm gives integers \(h,k\) with \(hA+kB=d\). To see the Bezout assertion directly, each division with remainder preserves the integer ideal of the current pair, terminates at its positive generator, and can be reversed to express that generator as a linear combination of the original pair. Write
\[
 A=dA_0,\qquad B=dB_0,\qquad \gcd(A_0,B_0)=1.
\]
The coefficients \(a,b\) are multiples of \(\eta(d)\), while the Bezout equation makes \(\eta(d)\) a \(\Lambda\)-linear combination of \(a,b\). Hence
\[
 a\Lambda+b\Lambda=\eta(d)\Lambda.
\]
The prescribed unit ideal therefore gives an element \(\delta^{-1}\in\Lambda\) with
\[
 \delta=\eta(d),\qquad \delta\delta^{-1}=1_\Lambda.
\]
Commutativity supplies both inverse identities. This identifies exactly the inverse scalar that will be used; no cancellation of a nonunit is made.

Choose integers \(s,t\) with \(A_0s+B_0t=1\), again by the Euclidean algorithm. The matrix
\[
 C=\begin{pmatrix}A_0&-t\\B_0&s\end{pmatrix}\in\mathrm{SL}_2(\mathbb Z)
\]
has first column \((A_0,B_0)^{\mathsf T}\). Define the new basis
\[
 (p,q)=(x,y)C,
 \qquad p=A_0x+B_0y,\qquad q=-tx+sy.
\]
It satisfies \(p\wedge q=e\), so it is admissible. Equation \eqref{bt:eq-prime-image-equivariance} and the fixed original basis give
\[
 u(p)=p,\qquad u(q)=q.
\]
The target vector is
\[
 v=ax+by=\delta p.
\]
Introduce its companion
\[
 w=\delta^{-1}q.
\]
These vectors form another admissible basis because
\[
 v\wedge w=\delta\delta^{-1}(p\wedge q)=e.
\]
Put \(V_0=u(v)\), \(W_0=u(w)\). The pair \((V_0,W_0)\) is admissible by the proved face-preservation argument.

We now use two explicit integer determinant-one matrices on this second basis:
\[
 L(d)=\begin{pmatrix}1&0\\d&1\end{pmatrix},\qquad
 U(1)L(d)=\begin{pmatrix}d+1&1\\d&1\end{pmatrix}.
\]
Their first columns and \eqref{bt:eq-prime-image-equivariance} give the exact equations
\begin{align}
 u(v+dw)&=V_0+dW_0,\label{bt:eq-prime-image-first-new}\\
 u((d+1)v+dw)&=(d+1)V_0+dW_0.\label{bt:eq-prime-image-second-new}
\end{align}
On the other hand, the definitions of \(v,w\) give
\[
 v+dw=dp+q,\qquad
 (d+1)v+dw=d(d+1)p+q.
\]
Both of these are fixed vectors. For every integer \(m\), the matrix
\[
 U(m)S=\begin{pmatrix}m&-1\\1&0\end{pmatrix}\in\mathrm{SL}_2(\mathbb Z)
\]
has first column \((m,1)^{\mathsf T}\). Applying \eqref{bt:eq-prime-image-equivariance} to the fixed admissible basis \((p,q)\), first with \(m=d\) and then with \(m=d(d+1)\), proves
\[
 u(dp+q)=dp+q,\qquad
 u(d(d+1)p+q)=d(d+1)p+q.
\]
Substituting these equalities into \eqref{bt:eq-prime-image-first-new} and \eqref{bt:eq-prime-image-second-new} yields
\[
 V_0+dW_0=dp+q,
\]
\[
 (d+1)V_0+dW_0=d(d+1)p+q.
\]
Subtract the first equation from the second in the additive module \(M\). The result is
\[
 dV_0=d^2p,
 \qquad\text{equivalently}\qquad \delta V_0=\delta^2p.
\]
Multiply by the already established inverse \(\delta^{-1}\). This gives
\[
 V_0=\delta p=v.
\]
Thus \(u(ax+by)=ax+by\), exactly as asserted. Substitution into the first equation also gives \(W_0=\delta^{-1}q=w\), although that additional fixed vector is not needed for the asserted target.

Every step applies uniformly in the characteristic and in the presence of zero divisors. The only scalar canceled is \(\delta\), and its inverse was explicitly obtained from the given ambient-ring unit ideal. The proof uses two integer primitive combinations of the second basis and their descriptions in the fixed first basis. It therefore reaches the full ambient-ring target even when that target contains vectors outside the integer-generated orbit of the original basis.

\end{proof}

The rescaled-basis proof establishes precisely the larger target in Proposition~\ref{bt:prop-prime-image-orbits}. It cancels only an integer scalar whose image is proved invertible by the ambient ideal condition. The current arithmetic presentation in Corollary~\ref{bt:cor-basis-arithmetic} and its identity-on-generators comparison with Theorem~\ref{thm:tri-envelope} retain their stated scopes and maps. The new lemma has the direct proof above, so its dependency chain does not require the component criterion of Corollary~\ref{bt:cor-basis-fixed-frame}.

\section{A common edge determines the separated gauge parameter}
\label{bt:sec-common-edges-gauge}
\paragraph{Method.}
Lift an unordered edge family to its symmetric ordered relation. The
incidence map identifies this relation with the pregraph incidences, and
homogeneity makes each nonempty edge family one orbit. A common edge
therefore gives equal families. Separation recovers the gauge from its
stars, and the gauge recovers its translation parameter.

\paragraph{Abstract.}
For Grothendieck's separated homogeneous pregraph, a common edge in two
compatible strict-gauge families determines the same parameter. We prove
the complete passage through incidences, unordered edges and covertex
stars, with explicit inverse maps. The parameter space for the broader
incidence construction is a stabilizer quotient; a square computes its
nontrivial stabilizer when stars repeat. Function graphs are related to
the edge construction by an explicit incidence pullback and quotient.
Conrad's hexagon example supplies a concrete orbit calculation. Its
figures are identified exactly with diameter-index subsets, preserving
all displayed stabilizer and transporter sets.

\paragraph{Sources and proof credit.}
The pregraph, gauges, separation, homogeneity and parameter conclusion
are Grothendieck's \citep[scans~\(223\)--\(228\), \(230\),
\(231\), \(236\)--\(241\), \(244\)]{GrothCote79}.
The orbit and stabilizer framework and the hexagon example are Conrad's
\citep[Theorem~\(3.16\) and Example~\(3.25\), pp.~\(12\)--\(13\),
\(15\)--\(16\)]{KeithConradGroupActionsC6}.
The definitions, source statements
and examples retain their human authorship.

\subsection{The separated gauge family}
Write the source pregraph as
\[
 \Gamma=(S,S^\vee,R),\qquad R\subseteq S\times S^\vee.
\]
An automorphism is a pair \(g=(g_S,g_{S^\vee})\) of permutations
preserving membership in \(R\) in both directions. Products act by
composition, the right factor first. A strict gauge is a bijection
\(\varphi:S\to S^\vee\) with
\[
 (s,\varphi(t))\in R\quad\Longleftrightarrow\quad
 (t,\varphi(s))\in R.
\]
The source uses a commutative subgroup
\(Z\leq\operatorname{Aut}(\Gamma)\) and a nonempty transitive family
\(\pi\) of compatible strict gauges under
\[
 T_\lambda\varphi=\lambda_{S^\vee}\varphi
 =\varphi\lambda_S^{-1}\qquad(\lambda\in Z,\ \varphi\in\pi).
\]
Fix \(\varphi_0\in\pi\), and write
\(\varphi_\lambda=T_\lambda\varphi_0\). Its gauge-fixing group is
\[
 G_0=\{g\in\operatorname{Aut}(\Gamma):
 g_{S^\vee}\varphi g_S^{-1}=\varphi\text{ for all }\varphi\in\pi\}.
\]
Homogeneity means that for each \(\rho,\rho'\in R\) there is
\(g\in G_0\) with \(g\rho=\rho'\), under the action
\(g(s,u)=(g_Ss,g_{S^\vee}u)\). Separation of the covertex set means that
\[
 \kappa:S^\vee\longrightarrow\mathcal P(S),\qquad
 \kappa(u)=\{s:(s,u)\in R\}
\]
is injective. These are the recorded incidence and separation
conditions: separation is defined on scan~\(223\), gauge
recovery is on page~\(224\), compatibility is on page~\(226\),
and the gauge family is on page~\(228\). The separation qualification
beside \((58)\) on page~\(237\) and the homogeneity condition \((59)\)
on page~\(239\) provide the setting for the conclusion below.

\begin{proposition}[Common edges and recovery of the gauge]
\label{bt:prop-common-edges-gauge}
For the separated homogeneous gauge family just defined, put
\[
 E_\varphi=\{(s,t):(s,\varphi(t))\in R\},\qquad
 A_\varphi=\{\{s,t\}:(s,t)\in E_\varphi\},\qquad
 A_\lambda=A_{\varphi_\lambda}.
\]
Singleton edges are included. The incidence map
\((s,t)\mapsto(s,\varphi(t))\) identifies \(E_\varphi\) with \(R\)
equivariantly, and the coordinate-swap quotient of \(E_\varphi\)
identifies with \(A_\varphi\). Every nonempty \(A_\lambda\) is one
\(G_0\)-orbit, and
\[
 A_0\cap A_\lambda\ne\varnothing
 \quad\Longrightarrow\quad A_0=A_\lambda
 \quad\Longrightarrow\quad\varphi_\lambda=\varphi_0
 \quad\Longrightarrow\quad\lambda=1.
\]
The map \(\beta:\pi\to\Xi=\{A_\varphi:\varphi\in\pi\}\),
\(\beta(\varphi)=A_\varphi\), is bijective, with inverse
\[
 \gamma(A)(t)=\kappa^{-1}(\{s:\{s,t\}\in A\}),
\]
where \(\kappa^{-1}\) is defined on the image of the injective star
map. Thus \(A_0\cap A_\lambda=\varnothing\) for \(\lambda\ne1\).
\end{proposition}
\begin{proof}\label{bt:prop-common-edges-gauge:proof}
\noindent\emph{Gauge translation and the fixing group.}
The translation maps have the identity and product laws
\[
 T_1\varphi=\varphi,\qquad
 T_\lambda T_\mu\varphi
 =\lambda_{S^\vee}\mu_{S^\vee}\varphi=T_{\lambda\mu}\varphi.
\]
Their inverse is \(T_{\lambda^{-1}}\): the two composites are
\(T_{\lambda^{-1}}T_\lambda\varphi=\varphi\) and
\(T_\lambda T_{\lambda^{-1}}\varphi=\varphi\).
The translated map has the inverse
\((T_\lambda\varphi)^{-1}=\varphi^{-1}\lambda_{S^\vee}^{-1}\), since
\[
 \begin{aligned}
 (\varphi^{-1}\lambda_{S^\vee}^{-1})
 (\lambda_{S^\vee}\varphi)&=\mathrm{id}_S,\\
 (\lambda_{S^\vee}\varphi)
 (\varphi^{-1}\lambda_{S^\vee}^{-1})&=\mathrm{id}_{S^\vee}.
 \end{aligned}
\]
Its gauge equation follows from
\[
 \begin{aligned}
 (s,\lambda_{S^\vee}\varphi(t))\in R
 &\Longleftrightarrow(\lambda_S^{-1}s,\varphi(t))\in R\\
 &\Longleftrightarrow(t,\varphi(\lambda_S^{-1}s))\in R\\
 &\Longleftrightarrow(t,\lambda_{S^\vee}\varphi(s))\in R.
 \end{aligned}
\]
Commutativity of \(Z\) preserves compatibility, since
\(\nu_{S^\vee}\lambda_{S^\vee}\varphi
=\lambda_{S^\vee}\varphi\nu_S^{-1}\).
Equality \(T_\lambda\varphi=\varphi\) gives
\(\lambda_{S^\vee}\varphi=\varphi\) and
\(\varphi\lambda_S^{-1}=\varphi\). Cancelling the bijection on the
appropriate sides gives both component identities, hence \(\lambda=1\).
This proves freeness and, with the recorded transitivity, the torsor
description of \(\pi\).

The identity fixes every gauge. The equalities
\(g_{S^\vee}\varphi=\varphi g_S\) show closure under products;
they also give \(g_{S^\vee}^{-1}\varphi=\varphi g_S^{-1}\), showing
closure under inverses. Thus \(G_0\) is a subgroup. Its other source
description is
\[
 G_0=C_{\operatorname{Aut}(\Gamma)}(Z)
       \cap\operatorname{Stab}(\varphi_0).
\]
Indeed, for \(g\in G_0\),
\[
 g_{S^\vee}\lambda_{S^\vee}\varphi_0
 =g_{S^\vee}\varphi_\lambda
 =\varphi_\lambda g_S
 =\lambda_{S^\vee}g_{S^\vee}\varphi_0.
\]
Cancelling \(\varphi_0\) gives commutation on \(S^\vee\).
Substitution of \(\varphi_\lambda=\varphi_0\lambda_S^{-1}\)
in the same fixing equation gives commutation on \(S\).
Conversely, an automorphism centralizing \(Z\) and fixing
\(\varphi_0\) satisfies
\(g_{S^\vee}\varphi_\lambda
=\lambda_{S^\vee}g_{S^\vee}\varphi_0
=\varphi_\lambda g_S\), so fixes every gauge in \(\pi\).

\par\smallskip\noindent\emph{Incidences and unordered edges.}
Let \(\mathfrak P_{\{1,2\}}(S)\) be the subsets of \(S\) of
cardinality \(1\) or \(2\), and let \(q(s,t)=\{s,t\}\).
The gauge equation makes \(E_\varphi\) symmetric. The ordered lift
\(\ell(A)=\{(s,t):\{s,t\}\in A\}\) recovers it:
\[
 \begin{aligned}
 \ell(q(E))&=E&&\text{for every symmetric relation }E,\\
 q(\ell(A))&=A&&\text{for every edge family }A.
 \end{aligned}
\]
For the first identity, two ordered presentations of a two-element
set differ by a swap, and the singleton has only one presentation;
symmetry gives membership of both orders. For the second identity,
each singleton or double edge has an ordered presentation. In
particular, \(\ell(A_\varphi)=E_\varphi\).

Let \(C_2\) act by coordinate swap; swapping twice returns \((s,t)\).
The following maps specify its
quotient, including the diagonal:
\[
 \begin{aligned}
 \bar q:E_\varphi/C_2&\longrightarrow A_\varphi,
 &\{(s,t),(t,s)\}&\longmapsto\{s,t\},\\
 b:A_\varphi&\longrightarrow E_\varphi/C_2,
 &a&\longmapsto\{(s,t)\in E_\varphi:\{s,t\}=a\}.
 \end{aligned}
\]
The presentation calculation proves that \(\bar q\) is constant on
each orbit and that \(b(a)\) is one orbit. Both composites are
\[
 b(\bar q(\{(s,t),(t,s)\}))=\{(s,t),(t,s)\},\qquad
 \bar q(b(a))=a.
\]
The incidence maps and inverse composites are
\[
 \begin{aligned}
 K_\varphi:E_\varphi&\longrightarrow R,&(s,t)&\longmapsto(s,\varphi(t)),\\
 L_\varphi:R&\longrightarrow E_\varphi,&(s,u)&\longmapsto(s,\varphi^{-1}(u)),\\
 L_\varphi K_\varphi(s,t)&=(s,t),&
 K_\varphi L_\varphi(s,u)&=(s,u).
 \end{aligned}
\]
Their target memberships are exactly the definition of \(E_\varphi\)
and \(\varphi\varphi^{-1}(u)=u\). The actions on \(E_\varphi\)
and \(R\) are respectively \((s,t)\mapsto(g_Ss,g_St)\) and
\((s,u)\mapsto(g_Ss,g_{S^\vee}u)\). They preserve membership because
\[
 K_\varphi(g_Ss,g_St)
 =(g_Ss,\varphi g_St)=(g_Ss,g_{S^\vee}\varphi(t))
 =gK_\varphi(s,t).
\]
The inverse equality \(\varphi^{-1}g_{S^\vee}=g_S\varphi^{-1}\)
gives equivariance of \(L_\varphi\).
Coordinatewise action commutes with swap and induces the action
\(g\{s,t\}=\{g_Ss,g_St\}\) on edges. It satisfies the action laws
and is independent of the order of the presentation. The equalities
\(\bar q(g[(s,t)])=g\bar q([(s,t)])\) and
\(b(ga)=g b(a)\) follow by applying \(g_S\) to each presentation.
Thus transitivity on \(R\) passes to \(E_\varphi\) and to each
nonempty \(A_\varphi\).

The source's one-endpoint description has the precise ordered maps
\[
 U_\lambda:E_0\longrightarrow E_\lambda,
 \quad(s,t)\longmapsto(s,\lambda_St),\qquad
 U_\lambda^{-1}(s,v)=(s,\lambda_S^{-1}v).
\]
They are well-defined because
\((s,v)\in E_\lambda\Longleftrightarrow
(s,\lambda_S^{-1}v)\in E_0\).
Their composites are \((s,\lambda_S^{-1}\lambda_St)=(s,t)\) and
\((s,\lambda_S\lambda_S^{-1}v)=(s,v)\). Consequently
\[
 A_\lambda=\{\{s,\lambda_St\}:(s,t)\in E_0\},
\]
where the formula ranges over all ordered presentations before passing
through the proved quotient.

\par\smallskip\noindent\emph{A common edge and the recovered parameter.}
For \(a\in A_0\cap A_\lambda\) and \(b\in A_0\), transitivity
gives \(b=ga\) for some \(g\in G_0\), and invariance of
\(A_\lambda\) puts \(b\) in \(A_\lambda\).
For \(c\in A_\lambda\), transitivity there gives \(c=ha\), and
invariance of \(A_0\) puts \(c\) in \(A_0\). Hence the families
are equal. Their ordered lifts are equal, and for every \(t\in S\),
\[
 \begin{aligned}
 \kappa(\varphi_\lambda(t))
 &=\{s:(s,t)\in E_\lambda\}
 =\{s:\{s,t\}\in A_\lambda\}\\
 &=\{s:\{s,t\}\in A_0\}
 =\kappa(\varphi_0(t)).
 \end{aligned}
\]
Separation gives \(\varphi_\lambda=\varphi_0\). Cancelling
\(\varphi_0\) in
\(\lambda_{S^\vee}\varphi_0=\varphi_0\) and
\(\varphi_0\lambda_S^{-1}=\varphi_0\) gives both component
identities and \(\lambda=1\).
For \(A=A_\varphi\), the argument of \(\kappa^{-1}\) in
\(\gamma(A)(t)\) is exactly \(\kappa(\varphi(t))\); thus
\(\gamma\) is well-defined and returns a member of \(\pi\).
Its two inverse composites with \(\beta\) are
\[
 \gamma(\beta(\varphi))(t)
 =\kappa^{-1}(\kappa(\varphi(t)))=\varphi(t),\qquad
 \beta(\gamma(A_\varphi))=\beta(\varphi)=A_\varphi.
\]
\end{proof}

\subsection{The parameter quotient and repeated stars}
\begin{proposition}[The complete edge-parameter quotient]
\label{bt:prop-edge-parameter-quotient}
Retain the pregraph, the commutative automorphism group \(Z\), the
compatible strict-gauge family \(\pi\), its origin \(\varphi_0\)
and the transitive action of its gauge-fixing group \(G_0\) on
\(R\). The star map is the incidence-defined function \(\kappa\);
its values are permitted to repeat. For these data, put
\[
 \Xi=\{A_\lambda:\lambda\in Z\},\qquad
 K=\{\lambda\in Z:A_\lambda=A_0\}.
\]
The rule \(\lambda\star A_\mu=A_{\lambda\mu}\) defines an action
on \(\Xi\), its stabilizer is the subgroup \(K\), and
\[
 \alpha:Z/K\longrightarrow\Xi,\quad\lambda K\longmapsto A_\lambda,
 \qquad\alpha^{-1}(A_\mu)=\mu K
\]
are inverse bijections. Here \(Z/K\) denotes left cosets. The exact
intersections are
\[
 A_\lambda\cap A_\mu=
 \begin{cases}
 A_\lambda,&\mu^{-1}\lambda\in K,\\
 \varnothing,&\mu^{-1}\lambda\notin K.
 \end{cases}
\]
The separated source has \(K=\{1\}\).
\end{proposition}
\begin{proof}\label{bt:prop-edge-parameter-quotient:proof}
The definitions and commutativity give
\(\varphi_{\lambda\mu}=\varphi_\mu\lambda_S^{-1}\), hence
\[
 E_{\lambda\mu}=\{(s,\lambda_St):(s,t)\in E_\mu\}.
\]
Equality \(A_\mu=A_\nu\) gives equality of the ordered lifts,
then \(E_{\lambda\mu}=E_{\lambda\nu}\) and
\(A_{\lambda\mu}=A_{\lambda\nu}\). This proves independence
of the displayed parameter. The action laws are
\(1\star A_\mu=A_\mu\) and
\(\lambda\star(\nu\star A_\mu)=A_{\lambda\nu\mu}
=(\lambda\nu)\star A_\mu\).
The identity belongs to \(K\). For \(k,l\in K\),
\((kl)\star A_0=k\star(l\star A_0)=A_0\); acting on
\(k\star A_0=A_0\) by \(k^{-1}\) proves \(k^{-1}\in K\).

Equality \(\lambda K=\mu K\) is equivalent to
\(\lambda=\mu k\) for \(k\in K\): coset equality gives
membership of \(\lambda\), and this representation gives both
inclusions using \(k\) and \(k^{-1}\).
It gives \(A_\lambda=\mu\star(k\star A_0)=A_\mu\).
Conversely, acting on \(A_\lambda=A_\mu\) by \(\mu^{-1}\)
gives \(\mu^{-1}\lambda\in K\). Thus both maps have their stated
targets independently of representatives, and
\[
 \alpha^{-1}(\alpha(\lambda K))=\lambda K,\qquad
 \alpha(\alpha^{-1}(A_\mu))=A_\mu.
\]
In the first intersection case the edge sets are equal. A common
edge in the second case would make them equal by the two orbit
inclusions already proved, contradicting the coset criterion.
Finally, separation gives \(K=\{1\}\) by gauge recovery.
\end{proof}

\begin{example}[A homogeneous square with repeated stars]
\label{bt:ex-repeated-star-square}
Let
\[
 S=S^\vee=\mathbb Z/4\mathbb Z,\quad
 R=\{(s,t):s-t\text{ is odd}\},\quad
 \varphi_0(j)=j,\quad z(j)=j+2,
\]
and let \(Z=\{1,\lambda\}\), \(\lambda=(z,z)\), with
\(\varphi_1=z\) and \(\pi=\{\varphi_0,\varphi_1\}\).
\phantomsection\label{bt:ex-repeated-star-square:proof}
Translation of both entries by \(2\) preserves their difference,
so \(\lambda\) is an automorphism; \(z^2=\mathrm{id}\) and
\(z(0)=2\ne0\). Both gauges are bijections, their edge condition
is the symmetric condition that \(s-t\) is odd, and
\(z\varphi_i=\varphi_i z^{-1}\). Translation interchanges them,
so this is a free transitive compatible gauge family.

Fixing \(\varphi_0\) forces every member of \(G_0\) to be
\((u,u)\). Its permutation \(u\) preserves square adjacency.
Write \(a=u(0)\). The two neighbors of \(a\) force
\(u(1)=a+\epsilon\), \(u(3)=a-\epsilon\) for
\(\epsilon\in\{1,-1\}\); the remaining image is \(u(2)=a+2\).
Conversely all these permutations preserve odd differences and commute
with \(z\), since \(u(j+2)=u(j)+2\). They also fix \(\varphi_1\).
The full group is therefore
\[
 G_0=\{(u_{a,\epsilon},u_{a,\epsilon}):
 u_{a,\epsilon}(j)=a+\epsilon j,\quad
 a\in\mathbb Z/4\mathbb Z,\quad\epsilon\in\{1,-1\}\}.
\]
The forms are distinct by their values at \(0\) and \(1\), so
\(|G_0|=8\). Direct composition and its two inverse composites give
\[
 \begin{gathered}
 u_{a,\epsilon}u_{b,\delta}=u_{a+\epsilon b,\epsilon\delta},\qquad
 u_{a,\epsilon}^{-1}=u_{-\epsilon a,\epsilon},\\
 u_{a,\epsilon}u_{-\epsilon a,\epsilon}(j)=j
 =u_{-\epsilon a,\epsilon}u_{a,\epsilon}(j).
 \end{gathered}
\]
Translations act transitively on both vertex sets. For \((s,t)\in R\),
the element \(u_{s,t-s}\), with \(t-s=1\) or \(-1\), sends
\((0,1)\) to \((s,t)\). Hence the full \(G_0\) is transitive
on \(R\). Nevertheless the exact edge families and stars are
\[
 A_0=A_\lambda=\{\{0,1\},\{1,2\},\{2,3\},\{0,3\}\},
\]
\[
 \kappa(0)=\kappa(2)=\{1,3\},\qquad
 \kappa(1)=\kappa(3)=\{0,2\}.
\]
Thus \(K=Z\) while the gauge translation is free. The two function
graphs are
\[
 \begin{aligned}
 \operatorname{Gr}(\varphi_0)&=\{(0,0),(1,1),(2,2),(3,3)\},\\
 \operatorname{Gr}(\varphi_1)&=\{(0,2),(1,3),(2,0),(3,1)\}.
 \end{aligned}
\]
Their intersection is empty because \(j=j+2\) has no solution
modulo \(4\). The pullback and quotient maps below send these graphs
to the equal edge families computed above. This example determines
the scope of the parameter recovery when covertex stars repeat.
\end{example}

\paragraph{Empty incidence and singleton edges.}
For empty \(R\), all \(E_\varphi\) and \(A_\varphi\) are empty,
\(\Xi=\{\varnothing\}\), and \(K=Z\). The common-edge
implication has no instance. Separation makes the constant star map
injective, which forces \(|S^\vee|\leq1\); strictness then gives
\(|S|\leq1\). Both permutation groups, and hence \(Z\), are
trivial. Empty \(S\) also forces empty \(S^\vee\) and trivial
\(Z\). The quotient maps already include singleton edges, whose
coordinate-swap orbit consists of the single ordered pair \((s,s)\).

\subsection{Function graphs and the incidence construction}
For a strict gauge, define
\[
 \operatorname{Gr}(\varphi)=\{(t,\varphi(t)):t\in S\},\qquad
 P_\varphi=\{(s,t,u):(t,u)\in\operatorname{Gr}(\varphi),\ (s,u)\in R\}.
\]
The exact pullback comparison is
\[
 i:E_\varphi\longrightarrow P_\varphi,\quad
 i(s,t)=(s,t,\varphi(t)),\qquad
 p:P_\varphi\longrightarrow E_\varphi,\quad p(s,t,u)=(s,t).
\]
Both target memberships follow from the defining two memberships in
\(P_\varphi\). Its graph condition gives \(u=\varphi(t)\), so
\[
 p(i(s,t))=(s,t),\qquad
 i(p(s,t,u))=(s,t,\varphi(t))=(s,t,u).
\]
The subsequent coordinate-swap quotient and the inverse pair
\(\bar q,b\) give \(A_\varphi\). These maps specify the relation
between the function graph and the unordered edge family.

\begin{proposition}[Intersections of function graphs]
\label{bt:prop-function-graph-intersections}
For maps \(f,h:Y\to V\), put
\(D(f,h)=\{u\in Y:f(u)=h(u)\}\) and
\(\Gamma_f=\{(u,f(u)):u\in Y\}\). The maps
\[
 \begin{aligned}
 d:D(f,h)&\longrightarrow\Gamma_f\cap\Gamma_h,
 &u&\longmapsto(u,f(u)),\\
 c:\Gamma_f\cap\Gamma_h&\longrightarrow D(f,h),&(v,w)&\longmapsto v
 \end{aligned}
\]
are inverse bijections. For a free left action of a group \(A\) on a
nonempty \(Y\), put \(\Gamma_a=\{(u,au):u\in Y\}\). Then
\[
 \Gamma_a\cap\Gamma_b=
 \begin{cases}\Gamma_a,&a=b,\\\varnothing,&a\ne b,\end{cases}
\]
and \(a\mapsto\Gamma_a\) is injective. On empty \(Y\), all the
graphs are empty and this index map is injective exactly when
\(A=\{1\}\).
\end{proposition}
\begin{proof}\label{bt:prop-function-graph-intersections:proof}
A point \((v,w)\) in both graphs has \(w=f(v)=h(v)\), which proves
the target membership of \(c\); the equality defining \(D(f,h)\)
proves that of \(d\). Their composites are
\[
 c(d(u))=u,\qquad d(c(v,w))=(v,f(v))=(v,w).
\]
An action map \(u\mapsto au\) has inverse \(u\mapsto a^{-1}u\),
because \(a^{-1}(au)=u\) and \(a(a^{-1}u)=u\). Freeness gives
\[
 au=bu\quad\Longleftrightarrow\quad b^{-1}au=u
 \quad\Longleftrightarrow\quad a=b.
\]
The first equivalence follows by applying \(b^{-1}\) and \(b\);
the second follows from freeness and the identity action. Substitution
in the equality-set correspondence proves the displayed intersections.
For \(a=b\), the correspondence and its inverse are
\(u\mapsto(u,au)\) and \((u,au)\mapsto u\), with composites
\(u\) and \((u,au)\); for \(a\ne b\) both maps are empty.
Equality of two graphs on nonempty \(Y\) gives a common point by
choosing any \(u\), hence \(a=b\). On empty \(Y\) the index map
is constant; injectivity forces every \(a\) to equal \(1\), and a
one-element domain gives injectivity. The arbitrary-map correspondence
also holds on empty \(Y\), with both inverse maps empty.
\end{proof}

\subsection{Conrad's hexagon figures}
\begin{example}[The geometric action and all three stabilizers]
\label{bt:ex-conrad-hexagon-action}
Take the six vertices
\[
 \begin{aligned}
 v_0&=(1,0),&v_1&=(1/2,\sqrt3/2),&v_2&=(-1/2,\sqrt3/2),\\
 v_3&=(-1,0),&v_4&=(-1/2,-\sqrt3/2),&v_5&=(1/2,-\sqrt3/2),
 \end{aligned}
\]
and the source rotation and reflection
\[
 r(v)=Rv,\quad s(v)=Sv,\qquad
 R=\begin{pmatrix}1/2&-\sqrt3/2\\\sqrt3/2&1/2\end{pmatrix},
 \quad S=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
\phantomsection\label{bt:ex-conrad-hexagon-action:proof}
Direct substitution gives \(r(v_j)=v_{j+1}\), \(s(v_j)=v_{-j}\)
with indices modulo \(6\). Matrix multiplication gives
\(R^6=I\), \(S^2=I\), \(SRS=R^{-1}\), hence every element of
the generated geometric group \(D_6\) has the form
\(r^ks^\epsilon\), \(k\in\mathbb Z/6\mathbb Z\),
\(\epsilon\in\{0,1\}\). The operations are
\[
 (r^ks^\epsilon)(r^ls^\delta)
 =r^{k+(-1)^\epsilon l}s^{\epsilon+\delta},\qquad
 (r^ks^\epsilon)^{-1}=r^{-(-1)^\epsilon k}s^\epsilon.
\]
Both products with this inverse give the identity by the product
formula. Define \(p_{k,\epsilon}(j)=k+(-1)^\epsilon j\) modulo
\(6\). Its inverse is \(p_{-(-1)^\epsilon k,\epsilon}\);
substitution in both orders gives \(j\). Values at \(0\) determine
\(k\), and values at \(1\) distinguish the two signs, so these are
exactly \(12\) permutations. They satisfy the same product formula.
Since \(r^ks^\epsilon(v_j)=v_{p_{k,\epsilon}(j)}\), the geometric
normal forms are also distinct. Thus
\[
 \chi:D_6\longrightarrow\{p_{k,\epsilon}\},\quad
 \chi(r^ks^\epsilon)=p_{k,\epsilon},\qquad
 \eta(p_{k,\epsilon})=r^ks^\epsilon
\]
are well-defined homomorphisms, and
\[
 \eta(\chi(r^ks^\epsilon))=r^ks^\epsilon,\qquad
 \chi(\eta(p_{k,\epsilon}))=p_{k,\epsilon}.
\]

Let \([u,v]=\{(1-t)u+tv:0\leq t\leq1\}\), and put
\[
 B=\bigcup_{j=0}^{5}[v_j,v_{j+1}],\qquad
 D_j=[v_j,v_{j+3}]\quad(j\in\mathbb Z/3\mathbb Z).
\]
The diameter index is well-defined because the substitution
\(t\mapsto1-t\) reverses its endpoints in both directions. Define
\[
 \mathcal C=\{\{1,2\},\{0,2\},\{0,1\}\},\qquad
 E(C)=B\cup\bigcup_{j\in C}D_j.
\]
The three source figures are
\[
 F=E(\{1,2\}),\qquad F'=E(\{0,2\}),\qquad F''=E(\{0,1\}).
\]
To recover the index set from the whole geometric figure, take
\(w_j=v_j/2\), \(j\in\{0,1,2\}\). It belongs to \(D_j\).
For distinct such \(i,j\),
\(|\det(v_i,v_j)|=\sqrt3/2\), so it belongs to no other diameter.
Each boundary line has unit normal
\((v_i+v_{i+1})/\sqrt3\) and distance \(\sqrt3/2\) from the
origin. Since \(\lVert w_j\rVert=1/2\), none of these lines
contains \(w_j\). Therefore
\[
 w_j\in E(C)\quad\Longleftrightarrow\quad j\in C.
\]
The inverse encoding is
\(Q(A)=\{j\in\{0,1,2\}:w_j\in A\}\) for
\(A\in\{E(C):C\in\mathcal C\}\). The equivalence proves its
target membership and both composites
\(Q(E(C))=C\) and \(E(Q(A))=A\).

A linear map sends a segment onto the segment joining the images of
its endpoints, by applying the same parameter \(t\) in both
directions. Thus
\[
 \begin{aligned}
 r^ks^\epsilon(B)&=B,\\
 r^ks^\epsilon(D_j)&=D_{k+(-1)^\epsilon j},\\
 r^ks^\epsilon(E(C))&=E(\{k+(-1)^\epsilon j\pmod3:j\in C\}).
 \end{aligned}
\]
The boundary equality follows because adjacent vertices stay adjacent,
and the inverse map gives the reverse inclusion. These formulas prove
equivariance of the figure encoding and its inverse.

The missing diameter index is \(0,1,2\) for \(F,F',F''\),
respectively, and transforms by \(m\mapsto k+(-1)^\epsilon m\)
modulo \(3\). Rotation cycles these three distinct figures. Solving
the three stabilizer equations gives the complete lists
\[
 \begin{aligned}
 \operatorname{Stab}_F&=\{1,r^3,s,r^3s\},\\
 \operatorname{Stab}_{F'}&=\{1,r^3,r^2s,r^5s\},\\
 \operatorname{Stab}_{F''}&=\{1,r^3,rs,r^4s\}.
 \end{aligned}
\]
Indeed, the respective equations are \(k=0\),
\(k+(-1)^\epsilon=1\), and \(k+2(-1)^\epsilon=2\), all
modulo \(3\). The same formula, starting at missing index \(0\),
gives
\[
 T(F,F')=\{r,r^4,rs,r^4s\},\qquad
 T(F,F'')=\{r^2,r^5,r^2s,r^5s\}.
\]
In particular \(F'=r(F)\), \(F''=r^{-1}(F)\). For
\(H=\operatorname{Stab}_F\), direct multiplication gives
\[
 \begin{aligned}
 \operatorname{Stab}_{F'}&=rHr^{-1},&T(F,F')&=rH,\\
 \operatorname{Stab}_{F''}&=r^{-1}Hr,&T(F,F'')&=r^{-1}H.
 \end{aligned}
\]
The three-element orbit, four-element stabilizers and twelve-element
group agree under the coset correspondence proved below.
\end{example}
\sourcecredit{The figures and every displayed stabilizer and transporter
set above are Conrad's Example~\(3.25\). The explicit geometric
encoding and its inverse identify the diagram with the permutation
calculation.}

\subsection{Orbit and transporter formulas}
The following standard group-action formulas give the precise coset
and witness correspondences used in the examples. The orbit and
stabilizer framework is Conrad's Theorem~\(3.16\).
\begin{proposition}[Cosets, transporters and intersection witnesses]
\label{bt:prop-coset-transporters}
Let \(G\) act on \(X\) on the left, and for \(x,y\in X\) put
\[
 \begin{aligned}
 O_x&=\{gx:g\in G\},&G_x&=\{g:gx=x\},\\
 T(x,y)&=\{g:gx=y\},&W(x,y)&=\{(g,h):gx=hy\}.
 \end{aligned}
\]
The subgroup \(G_x\), the orbit partition, and the equivalences
\[
 O_x\cap O_y\ne\varnothing\quad\Longleftrightarrow\quad
 O_x=O_y\quad\Longleftrightarrow\quad T(x,y)\ne\varnothing
\]
hold for every action. For \(a\in T(x,y)\),
\[
 T(x,y)=aG_x=G_y a,\qquad G_y=aG_xa^{-1}.
\]
The full orbit, left/right-coset, transporter and witness
correspondences, including their inverse maps, are given in the proof.
They require neither finiteness nor a faithful action.
\end{proposition}
\begin{proof}\label{bt:prop-coset-transporters:proof}
The identity fixes \(x\), and \(k,l\in G_x\) give
\((kl)x=k(lx)=x\) and \(k^{-1}x=k^{-1}(kx)=x\).
Thus \(G_x\) is a subgroup.
A common point \(gx=hy\) gives \(h^{-1}g\in T(x,y)\).
For \(tx=y\), the formulas \(sy=(st)x\) and
\(rx=(rt^{-1})y\) give both orbit inclusions. Equality of the
orbits gives the common point \(y\). Every orbit contains its base
point, their union is \(X\), and the proved equivalence forces
distinct orbits to be disjoint. This proves the partition.

For \(ax=y\), the elements \(ak\), \(la\), \(a^{-1}t\) and
\(ta^{-1}\), for \(k\in G_x\), \(l\in G_y\), \(t\in T(x,y)\),
belong respectively to \(T(x,y)\), \(T(x,y)\), \(G_x\) and
\(G_y\), as the following equalities show:
\[
 \begin{aligned}
 (ak)x&=a(kx)=y,&(la)x&=l(ax)=y,\\
 (a^{-1}t)x&=a^{-1}y=x,&(ta^{-1})y&=tx=y.
 \end{aligned}
\]
This proves both coset descriptions and well-definedness
of the inverse pairs
\[
 L_a(k)=ak,\quad L_a^{-1}(t)=a^{-1}t,\qquad
 R_a(l)=la,\quad R_a^{-1}(t)=ta^{-1}.
\]
Their two composites are
\[
 a^{-1}(ak)=k,\quad a(a^{-1}t)=t,\qquad
 (la)a^{-1}=l,\quad(ta^{-1})a=t.
\]
The maps \(C_a(k)=aka^{-1}\) and \(D_a(l)=a^{-1}la\) land in
\(G_y\) and \(G_x\), since
\((aka^{-1})y=a(kx)=y\) and
\((a^{-1}la)x=a^{-1}(ly)=x\). They preserve products:
\[
 \begin{aligned}
 C_a(kk')&=akk'a^{-1}=(aka^{-1})(ak'a^{-1}),\\
 D_a(ll')&=a^{-1}ll'a=(a^{-1}la)(a^{-1}l'a).
 \end{aligned}
\]
Their two composites are
\[
 D_aC_a(k)=a^{-1}(aka^{-1})a=k,\qquad
 C_aD_a(l)=a(a^{-1}la)a^{-1}=l.
\]
They relate the parametrizations by \(R_aC_a=L_a\) and
\(L_aD_a=R_a\), because \((aka^{-1})a=ak\) and
\(a(a^{-1}la)=la\). Inversion gives
\(V_{x,y}:T(x,y)\to T(y,x)\), \(V_{x,y}(t)=t^{-1}\):
\(tx=y\) gives \(t^{-1}y=x\), and both composites are
\((t^{-1})^{-1}=t\) and \((u^{-1})^{-1}=u\).

For a subgroup \(H\), the criteria
\[
 pH=qH\Longleftrightarrow q^{-1}p\in H,\qquad
 Hp=Hq\Longleftrightarrow pq^{-1}\in H
\]
follow by putting \(p\) in the equal coset; conversely
\(p=qk\) or \(p=kq\), together with \(k,k^{-1}\in H\),
gives both inclusions. For \(H=G_x\), define
\[
 \begin{aligned}
 \Phi:G/H&\longrightarrow O_x,&\Phi(pH)&=px,
 &\Psi(z)&=T(x,z),\\
 F:H\backslash G&\longrightarrow O_x,&F(Hp)&=p^{-1}x,
 &B(z)&=T(x,z)^{-1},\\
 I:G/H&\longrightarrow H\backslash G,&I(pH)&=Hp^{-1},
 &J(Hp)&=p^{-1}H.
 \end{aligned}
\]
The inverse maps have targets \(G/H\), \(H\backslash G\), and
\(G/H\), respectively. The two coset criteria give independence of
representatives for \(\Phi,F,I,J\). Explicitly,
\[
 \begin{aligned}
 p=qk,\ k\in H&:\quad px=q(kx)=qx,\quad
 Hp^{-1}=Hk^{-1}q^{-1}=Hq^{-1},\\
 p=kq,\ k\in H&:\quad p^{-1}x=q^{-1}(k^{-1}x)=q^{-1}x,\quad
 p^{-1}H=q^{-1}k^{-1}H=q^{-1}H.
 \end{aligned}
\]
For \(z=px\), the transporter formula gives
\(T(x,z)=pH\) and \(T(x,z)^{-1}=Hp^{-1}\); hence \(\Psi\) and
\(B\) have their stated targets without a representative choice.
All six composites are
\[
 \begin{aligned}
 \Psi\Phi(pH)&=T(x,px)=pH,&\Phi\Psi(z)&=px=z,\\
 BF(Hp)&=(p^{-1}H)^{-1}=Hp,&FB(z)&=(p^{-1})^{-1}x=z,\\
 JI(pH)&=(p^{-1})^{-1}H=pH,&IJ(Hp)&=H(p^{-1})^{-1}=Hp.
 \end{aligned}
\]
The inversion identity \((pq)^{-1}=q^{-1}p^{-1}\) used here follows
by multiplying \(pq\) and \(q^{-1}p^{-1}\) in both orders.
The presentations agree pointwise: \(FI(pH)=px=\Phi(pH)\) and
\(\Phi J(Hp)=p^{-1}x=F(Hp)\).

The corresponding left actions are
\(r*(pH)=(rp)H\) and \(r\diamond(Hp)=Hpr^{-1}\).
The coset criteria make them well-defined; the identity laws are
immediate, and their product laws are
\((rs)pH=r*(s*(pH))\) and
\(Hp(rs)^{-1}=Hps^{-1}r^{-1}=r\diamond(s\diamond Hp)\).
The orbit is invariant because \(r(px)=(rp)x\). Equivariance in
both directions of all three inverse pairs is given by
\[
 \begin{aligned}
 \Phi(r*(pH))&=(rp)x=r\Phi(pH),\\
 \Psi(rz)&=(rp)H=r*\Psi(z),\\
 F(r\diamond Hp)&=(pr^{-1})^{-1}x=rF(Hp),\\
 B(rz)&=Hp^{-1}r^{-1}=r\diamond B(z),\\
 I(r*(pH))&=Hp^{-1}r^{-1}=r\diamond I(pH),\\
 J(r\diamond Hp)&=rp^{-1}H=r*J(Hp),
 \end{aligned}
\]
where \(z=px\) in the two inverse orbit formulas.

Finally,
\[
 \begin{aligned}
 \Theta:W(x,y)&\longrightarrow G\times T(x,y),
 &(g,h)&\longmapsto(h,h^{-1}g),\\
 \Lambda:G\times T(x,y)&\longrightarrow W(x,y),
 &(h,t)&\longmapsto(ht,h)
 \end{aligned}
\]
are well-defined: \(gx=hy\) gives \(h^{-1}gx=y\), and
\(tx=y\) gives \((ht)x=hy\). Both composites are
\[
 \Lambda\Theta(g,h)=(h(h^{-1}g),h)=(g,h),\qquad
 \Theta\Lambda(h,t)=(h,h^{-1}(ht))=(h,t).
\]
An empty transporter gives an empty witness set by the first formula;
the inverse maps are then empty. On empty \(X\), the orbit family
is empty and partitions the empty set; formulas requiring a base point
have no instances. All preceding arguments use only the action axioms.
\end{proof}

\paragraph{A nonfaithful action.}
For the group \(G=\{1,s\}\), \(s^2=1\), acting trivially on
\(X=\{0,1\}\), both sides of each action law fix the chosen point.
Thus
\[
 O_i=\{i\},\quad G_i=G,\quad
 T(i,i)=G,\quad W(i,i)=G\times G\qquad(i\in\{0,1\}),
\]
whereas \(O_0\cap O_1\), \(T(0,1)\), \(T(1,0)\),
\(W(0,1)\), and \(W(1,0)\) are empty. Both coset sets for each
\(i\) consist of \(G\); their orbit maps send \(G\) to \(i\),
and their inverses send \(i\) to \(G\). The two composites are the
identity on the singleton coset set and the singleton orbit.

\label{bt:sec-prime-image-errata}

\begin{correction}[the generated group]
\label{bt:sf-prime-image-group}
The three matrices in cote~\(79\), scan~\(33\), equation~\((82)\), have determinant \(-1\). The identification with \(\mathrm{SL}_2(\mathbb Z)\) on scans~\(76\)--\(77\) is corrected by Proposition~\ref{bt:prop-prime-image-reflections}. The exact comparison is the split determinant map with kernel \(\mathrm{SL}_2(\mathbb Z)\) and section \(\epsilon\mapsto\operatorname{diag}(1,\epsilon)\). The residue image is \(\mathrm{GL}_2(R)^\pm\); both reduction surjectivities hold. The matrices and the complete passage on scans~\(33,76,77\) have been checked against the primary pages. The full fixed-vector conclusion stands by Lemma~\ref{bt:lem-groth-prime-image-fixed}.
\end{correction}

\begin{correction}[the extension from the displayed orbit]
\label{bt:sf-prime-image-orbit-extension}
The full lemma on scan~\(77\) uses \(a\Lambda+b\Lambda=\Lambda\). Proposition~\ref{bt:prop-prime-image-orbits} proves that the first-vector orbit of the displayed integer matrices uses \(aR+bR=R\), related to the former condition by the explicit ideal-extension map. For \(R=\mathbb Z\subset\mathbb Q=\Lambda\), the pair \((2,0)\) has the ambient unit ideal, because \(2(1/2)=1\), while \(2\mathbb Z\) lacks one. This is a limitation of that displayed orbit inference. The additional admissible basis in Lemma~\ref{bt:lem-groth-prime-image-fixed} supplies the complete proof and retains Grothendieck's exact conclusion. The pages concerned are scans~\(72\)--\(73\) and \(76\)--\(77\); the full statement is Grothendieck's.
\end{correction}

\begin{correction}[the parenthetic determinant]
\label{bt:sf-prime-image-determinant}
At the bottom of scan~\(77\), the parenthesis visibly prints \(ad-cc=1\). The correct equation is \(ad-bc=1\), as the source's earlier matrix display on the same page already indicates. For \(\Lambda=\mathbb Z\), \(a=0,b=1\), the ideal condition holds and \(c=-1,d=0\) gives the correct determinant. The literal printed condition would require \(-c^2=1\), which no integer satisfies. The corrected equivalence has inverse data \((s,t)=(d,-c)\) and \((c,d)=(-t,s)\) between \(as+bt=1\) and \(ad-bc=1\). Its row and column completions are related by transposition.
\end{correction}

\subsubsection*{Milne: the sign of the completion equation}
\label{bt:sf-milne-completion-sign:argument}
Milne's version~\(1.31\), physical and printed page~\(28\), starts with \(ad-bc-Nm=1\) and correctly computes
\[
 \det\begin{pmatrix}a+eN&b+fN\\c&d\end{pmatrix}
 =1+(m+ed-fc)N.
\]
The next equation prints \(m=fc+ed\); the required equation is \(m=fc-ed\). For \(N=2\), \(A=\operatorname{diag}(3,1)\), \(m=1\), the lower row already has greatest common divisor one. The printed equation forces \(e=1\) and determinant \(5\), for every \(f\). The corrected equation permits \(e=-1,f=0\), giving the identity lift. Generally, \(rd+sc=1\) and \(e=-mr,f=ms\) give \(ed-fc=-m\), proving the corrected completion. The theorem and preceding determinant expansion remain valid. The complete source page and both determinant calculations have been checked. The reduction result and method are Milne's.

\subsubsection*{Milne: a nonzero representative before the prime choices}
\label{bt:sf-milne-nonzero-representative:argument}
The same page infers an integer \(k\) with \(\gcd(c,d+kN)=1\) from \(\gcd(c,d,N)=1\), without first arranging \(c\ne0\). For \(N=5\), \(A=\operatorname{diag}(3,2)\), the determinant is \(6\equiv1\pmod5\), but \(\gcd(0,2+5k)=|2+5k|\) never equals one. The target nevertheless has the lift
\[
 \begin{pmatrix}13&5\\5&2\end{pmatrix},\qquad13\cdot2-5\cdot5=1.
\]
Choose the representative \(c=N\) when its original value is zero, and recompute \(m=(ad-bc-1)/N\); this changes the old parameter by \(-b\). For the finite set \(P\) of positive primes dividing the resulting nonzero \(c\), prescribe
\[
 k_p\equiv(1-d)N^{-1}\pmod p\quad(p\nmid N),\qquad
 k_p\equiv0\pmod p\quad(p\mid N).
\]
For the second set of primes, the given greatest common divisor gives \(p\nmid d\). Put \(Q=\prod_{p\in P}p\), choose \(h_p(Q/p)\equiv1\pmod p\), and set \(k=\sum_{p\in P}k_ph_p(Q/p)\), using \(k=0\) for empty \(P\). Each summand with another prime index vanishes modulo \(p\), so the stated residues hold. Hence \(d'=d+kN\) is coprime to \(c\). Update \(m'=m+ak\), choose \(rd'+sc=1\), and set \(e=-m'r,f=m's\). Then
\[
 \det\begin{pmatrix}a+eN&b+fN\\c&d'\end{pmatrix}
 =1+(m'+ed'-fc)N=1,
\]
with every residue unchanged. For \(N=1\), the identity lifts the singleton target. This completes the repaired argument. Conrad's Theorem~\(3.2\) explicitly makes the analogous nonzero representative choice in its first-row proof \citep[pp.~\(7\)--\(8\)]{KeithConradSL2ZC6}. The representative choice and the completion sign are supported by their separate counterexamples and the full repaired lift above. The human reduction statements remain credited to Conrad and Milne.

\subsubsection*{Conrad: the quadratic sign in the trace \(-2\) calculation}
\label{bt:sf-conrad-trace-minus-two-gcd:argument}
Conrad's Theorem~\(2.7\), Case~\(2\), correctly gives the characteristic polynomial \(Q(X)=X^2+2X+1=(X+1)^2\), then prints \(P(X)=X^2-2X+1\) as the second input of the greatest common divisor \citep[p.~\(6\)]{KeithConradSL2ZC6}. Over \(\mathbb Q[X]\), for every \(n\ge1\), the exact formulas are
\[
 \gcd(X^n-1,P)=X-1,\qquad
 \gcd(X^n-1,Q)=
 \begin{cases}X+1,&n\text{ even},\\1,&n\text{ odd}.\end{cases}
\]
Indeed, \(1\) is always a root of \(X^n-1\), while \(-1\) is a root exactly for even \(n\); the derivative \(nX^{n-1}\) is nonzero at both points, so every common linear factor is simple. The involution \(F(X)\mapsto F(-X)\) of \(\mathbb Q[X]\), with itself as inverse, sends \(P\) to \(Q\) and simultaneously sends \(X^n-1\) to \((-1)^nX^n-1\). These identities give the exact relation between the two quadratic conventions.

The source-case control \(A=-I\), of exact order \(n=2\), has \(P(A)=4I\) and \(Q(A)=0\). For every finite-order integer matrix with determinant \(1\) and trace \(-2\), the two-by-two Cayley--Hamilton identity gives \(Q(A)=0\). Its order also gives \(A^n-I=0\), so the polynomial B\'ezout identity makes the corrected greatest common divisor annihilate \(A\). Odd \(n\) would force \(I=0\); even \(n\) gives \(A+I=0\). Thus the corrected step proves exactly the stated order-\(2\) conclusion. The source's correctly printed characteristic polynomial, and its generation and reduction results used above, stand unchanged. The complete scan~, the two gcd calculations and this surviving case have been checked.

\begin{correction}[the intersection sign on scan~\(240\)]
\label{bt:sf-groth-orbit-intersection-sign}
In cote~\(79\), scan~\(240\), archive sheet~\(239\), the
antecedent printed before the equality and parameter conclusion is
\(A_0\cap A_\lambda=\varnothing\). The corrected antecedent is
\(A_0\cap A_\lambda\ne\varnothing\). The common-edge proof gives
both orbit inclusions, then equality of the ordered lifts, equality of
the covertex stars, equality of the gauges and \(\lambda=1\).
The manuscript explicitly records covertex separation beside \((58)\)
on scan~\(237\); the complete parameter recovery uses that
recorded condition. The square calculation specifies the wider
incidence construction when stars repeat. Its stabilizer quotient is
\(Z/K\), and the displayed square has \(K=Z\).
The common-edge and gauge-recovery proof covers the sign correction
and the parameter step in the separated source setting. Overwritten cross-references
near \((60)\)--\((61)\) leave their exact reference numbers uncertain;
the separation cited here is the explicit qualification beside
\((58)\), together with its definition and recovery on physical
pages~\(223\)--\(224\).

\end{correction}

\subsubsection*{Conrad: the inner figure label on page \(16\)}
\label{bt:sf-conrad-hexagon-inner-label:argument}
The introductory sentence for \(F''\) in Example~\(3.25\) prints
\(F''=r^{-1}(F'')\). Under the exact diameter encoding,
\[
 r^{-1}(F'')=E(\{2,0\})=F',\qquad
 r^{-1}(F)=E(\{0,1\})=F''.
\]
The point \(w_1=v_1/2\) lies in \(F''\) and is absent from
\(F'\), by the diameter and boundary calculation. Thus the source
sentence becomes correct on replacing its inner \(F''\) by \(F\):
\(F''=r^{-1}(F)\). The next displayed source line already uses
\(\operatorname{Stab}_{r^{-1}(F)}\). All printed stabilizer and
transporter sets survive, as the complete twelve-element computation
shows \citep[pp.~\(15\)--\(16\)]{KeithConradGroupActionsC6}.

\section{Recognizing signed triangles by determinant type}\label{bt:sec-signed-triangles}
The quotient by the global sign action also has an exact triangle test. Write
\[
 S_A=\operatorname{Prim}(A^2)/\{1,-1\},\qquad
 s(a)=\langle a\rangle_{\pm}.
\]
Join two sign classes when their representatives form a basis, and give that edge the class of its determinant in \(A^\times/\{1,-1\}\). These definitions are independent of the chosen representatives. A signed zero-sum face is the image of a basis triangle under \(s\). There is a well-defined quotient map
\[
 \rho:S_A\longrightarrow\mathbb P(A),\qquad
 \langle a\rangle_{\pm}\longmapsto A^\times a,
 \qquad p=\rho\circ s.
\]
The equality follows on each primitive vector and specifies the comparison with Lemma~\ref{bt:lem-basis-projective-components}.

An actual primitive vector has two distinct signs when \(2\ne0\),
since a complementary column detects its coefficient. A fixed
ordered signed edge then has four lifts as an ordered basis. If
we prescribe only the underlying unordered signed edge, there
are eight ordered lifts. For \(2=0\) the corresponding numbers
are one and two. The determinant modulo sign is independent of
these choices. Among linear changes modulo sign, the stabilizer
of one type is exactly the subgroup with determinant \(\pm1\),
since the determinant multiplies each edge type and each type
occurs. See \citet[cote~79, scans~62--64]{GrothCote79}.

\Needspace{5\baselineskip}
\begin{proposition}[The determinant test for signed faces]\label{bt:prop-basis-signed-faces}
Let \(A\) be any nonzero commutative ring. A three-vertex clique in the signed basis graph is a signed zero-sum face exactly when all three edges have the same determinant type. For an edge with representatives \(x,y\), the possible third vertices are exactly
\[
 \langle x+y\rangle_{\pm},\qquad\langle x-y\rangle_{\pm}.
\]
They coincide exactly when \(2=0\) in \(A\). Thus every edge has one such coface when \(2=0\), and two when \(2\ne0\).

The map
\[
 \begin{gathered}
 \operatorname{GL}_2(A)/\{I,-I\}\longrightarrow
 \{\text{ordered signed faces}\},\\
 (x,y)\bmod\{I,-I\}\longmapsto
 (\langle x\rangle_{\pm},\langle y\rangle_{\pm},
  \langle-x-y\rangle_{\pm})
 \end{gathered}
\]
is a bijection, equivariant for the left \(\operatorname{GL}_2(A)/\{I,-I\}\)-action. This action is regular. The stabilizer of the ordered edge \((\langle e_1\rangle_{\pm},\langle e_2\rangle_{\pm})\) is represented by \(I\) and \(\operatorname{diag}(1,-1)\); it has order two for \(2\ne0\) and order one for \(2=0\).
For \(2=0\), forgetting the third vertex identifies ordered signed frames with ordered edges.

For the actual-vector triangle structure, every basis edge \(\{x,y\}\) has the unique third vertex \(-x-y\). In that structure the three-edge determinant-type test characterizes zero-sum triangles exactly for rings with \(2=0\).
All these statements also hold for every free rank-two \(A\)-module \(M\), with determinant types in the generators of \(\bigwedge^2 M\) modulo sign and with \(\operatorname{Aut}_A(M)/\{\id,-\id\}\) acting on its ordered signed frames.
\end{proposition}
\begin{proof}\label{bt:prop-basis-signed-faces:proof}
Write a representative of the third vertex in the basis \((x,y)\) as \(z=ax+by\), and put \(d=x\wedge y\). The three cyclic wedge generators are
\[
 x\wedge y=d,\qquad y\wedge z=-ad,\qquad z\wedge x=-bd.
\]
Because \(d\) is a basis of the free determinant module, equality of their classes modulo global sign is equivalent to \(a,b\in\{1,-1\}\). This is precisely the existence of choices of signs on \(x,y,z\) whose sum is zero. Modulo the sign on the third representative, the four choices \(\pm x\pm y\) give the two classes displayed in the statement. Each forms a face and is distinct from the two edge endpoints, since its two coordinates in their basis are units.

Equality of the two third classes gives either \(x+y=x-y\) or \(x+y=-x+y\). These equations give \(2y=0\) or \(2x=0\). Applying the corresponding basis-coordinate functional yields \(2=0\) in \(A\). The converse is the equality \(x+y=x-y\) in that characteristic. This proves the coface count, including the unique recovery of the third vertex from an ordered edge for \(2=0\).

For the ordered-frame assertion, surjectivity follows from the signed zero-sum definition. Suppose two bases give the same ordered triple. Their first two vectors are \(x'=\varepsilon x\), \(y'=\delta y\), and equality of their third classes gives
\[
 \varepsilon x+\delta y=\gamma(x+y),\qquad
 \varepsilon,\delta,\gamma\in\{1,-1\}.
\]
The two basis coordinates force \(\varepsilon=\delta=\gamma\). Thus the bases differ by simultaneous sign, proving injectivity. Left multiplication carries the identity frame to each frame uniquely modulo \(\{I,-I\}\), which proves regularity and equivariance. A matrix fixing the first two sign classes has columns \(\varepsilon e_1,\delta e_2\). Modulo simultaneous sign it is exactly one of the two displayed diagonal classes. They coincide exactly when \(2=0\).

For actual vectors, the equation \(x+y+z=0\) forces \(z=-x-y\), and this vector completes the given basis edge to a triangle. When \(2=0\), the coefficient signs in the first part all equal \(1\), so the typed-clique criterion gives exactly this sum. When \(2\ne0\), the actual vectors \(e_1,e_2,e_1+e_2\) form a clique with equal determinant types, whereas their sum is \(2(e_1+e_2)\ne0\). This proves the exact characteristic assertion.

For a free rank-two module \(M\) with basis \((b_1,b_2)\), the map
\[
 \theta_b:A^2\longrightarrow M,\qquad(r,s)^t\longmapsto rb_1+sb_2
\]
is an isomorphism with inverse the basis-coordinate map. It carries primitive vectors, bases, scalar-sign classes and zero-sum triangles to their counterparts. Its exterior square sends \(e_1\wedge e_2\) to \(b_1\wedge b_2\), and therefore gives the required bijection of determinant-generator classes. Conjugation \(g\mapsto\theta_b g\theta_b^{-1}\) identifies the matrix action and its global-sign quotient with the stated action on \(M\). For another basis \(b'=bG\), one has \(\theta_{b'}=\theta_bG\) and \(\bigwedge^2G=\det G\); multiplying all three wedge generators by this same unit preserves their equality modulo global sign. These identities prove the assertions on \(M\) and their independence from the chosen basis.
\end{proof}
\sourcecredit{Grothendieck gives the one- and two-coface counts on cote~79, archive page~65 (scan file~66), equations~(170)--(171), the ordered-frame and ordered-edge maps in equations~(172)--(176), and the typed criterion with its coefficient proof on archive page~67 (scan file~68), equation~(178) \citep{GrothCote79}. The actual-vector versions are given on archive pages~73--74 (scan files~74--75).}

For \(A=\Z\), all unit determinants have the same type, since \(\Z^\times=\{1,-1\}\). The proposition therefore makes every three-vertex basis clique a signed face. This corrects the inclusion of \(\Z\) in the general failure asserted beside the cancelled untyped formula on archive page~66 (scan file~67). A concrete failure over a ring with more determinant types is given by \(A=\F_5\) and
\[
 x=e_1,\qquad y=e_2,\qquad z=e_1+2e_2.
\]
Their pairwise determinants are units, but the types of \(x\wedge y\) and \(x\wedge z\) are represented by \(1\) and \(2\), which are unequal modulo \(\{1,-1\}\). The coefficient calculation consequently excludes a signed zero-sum face for this clique.

\section{Recovering a rank-two module from one type of triangle}
\label{bt:sec-frame-recovery}

Suppose the coordinates have been erased. We are given the triples
of a single determinant type. How can we tell that the triples came
from a module, and how much of the module can we recover?
Grothendieck asks both questions
\citep[cote~79, scans~78--80, (16)--(20), and 90--92, (44)--(47)]{GrothCote79}.
There is an elementary test. Write coordinates on one face and carry
them from face to face. We have to test two kinds of agreement.
Returning to a frame must give its old coordinates. Returning just
to a vertex must give its old first column.

Let \(R=\mathbb Z\) or \(\mathbb Z/n\mathbb Z\), \(n\ge2\).
A frame is an ordering \((s,t,u)\) of one of the given triples,
and an edge is a pair in a triple. Require at least one triple and
no unused vertices. There are two versions of the test.

\begin{description}
\item[Actual vectors.] An involution \(a\) preserving the triples is
given. Every edge belongs to one triple. Whenever \(\{s,t\}\) is
an edge, so is \(\{s,a(t)\}\). Allow \(a=1\) at level two.
\item[Signed vectors.] Assume \(2\ne0\) in \(R\).
Every edge belongs to exactly two triples. No involution is supplied.
\end{description}

Write \(D=\{I\}\) in the first case and \(D=\{I,-I\}\) in the
second. In the signed case a frame determines a basis modulo
\emph{simultaneous} sign, by Proposition~\ref{bt:prop-basis-signed-faces}.
Use the three matrices of Proposition~\ref{bt:prop-prime-image-reflections}
on the right. Their meaning is as follows.
\[
\begin{array}{c|c|c}
 \text{move}&\text{new frame}&\text{new basis from }(x,y)\\ \hline
 T_0 &(t,s,u)&(y,x)\\
 T_1 &(s,u,t)&(x,-x-y)\\
 T_\infty\ \text{(actual)} &(s,a(t),\text{forced third})&(x,-y)\\
 T_\infty\ \text{(signed)} &(s,t,\text{other third})&(x,-y)
\end{array}
\]
In particular \(T_1T_\infty\) adds the first column to the second.
The signed move changes the third vertex even though neither
endpoint changes.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
 \coordinate (x) at (-1.6,0);
 \coordinate (y) at (1.6,0);
 \coordinate (z) at (0,1.3);
 \coordinate (w) at (0,-1.3);
 \fill[blue!6] (x)--(z)--(y)--cycle;
 \fill[black!5] (x)--(w)--(y)--cycle;
 \draw (x)--(z)--(y)--(w)--cycle;
 \draw[thick] (x)--(y);
 \foreach \p in {x,y,z,w} {\fill (\p) circle (1.8pt);}
 \node[left] at (x) {\(\dot x\)};
 \node[right] at (y) {\(\dot y\)};
 \node[above] at (z) {\((x+y)^{\boldsymbol\cdot}\)};
 \node[below] at (w) {\((x-y)^{\boldsymbol\cdot}\)};
 \draw[->,thick] (-.52,.23)--(.52,.23);
 \draw[->,thick] (.52,-.23)--(-.52,-.23);
 \node[anchor=west] at (3,.79) {\((x,y,-x-y)\)};
 \node[anchor=west] at (3,-.79) {\((-y,x,y-x)\)};
 \draw[->] (4.11,.48)--(4.11,-.48) node[midway,right] {\(T_\infty T_0\)};
\end{tikzpicture}

\small Two signed faces above one edge. The indicated orders have
the same wedge \(x\wedge y\) and traverse the shared edge in
opposite directions. The triples at right are actual lifts.
\end{center}

\begin{theorem}[Recognition by frame moves]\label{bt:thm-frame-recovery}
The data are the triangles of one determinant type on the primitive
vectors of a free rank-two \(R\)-module, actual or signed as indicated,
if and only if the following tests hold.
\begin{enumerate}
\item The three moves connect the frames. Among frames beginning
with a given vertex, \(T_1,T_\infty\) alone connect them.
\item From one chosen frame, a word in the moves returns to that
frame if and only if its matrix product over \(R\) belongs to \(D\).
\end{enumerate}
An isomorphism between two such structures lifts to a linear
isomorphism taking the prescribed type to the prescribed type.
The ambiguity is exactly \(D\).
\end{theorem}
\sourcecredit{The moves are Grothendieck's, cote~79, scans~33,
(82), and 75--77. The arithmetic inputs are the generation and
reduction theorems of \citet[Theorems~1.1 and~3.2, pp.~1 and 7--8]{KeithConradSL2ZC6},
proved here in Proposition~\ref{bt:prop-prime-image-reflections}.
For the signed finite model compare the vertices, determinant
test and dart action in \citet[\S\S3--4, pp.~41--42]{SingermanStrudwick2020}.
The two tests express the reconstruction in terms of the given triples.}

\begin{proof}\label{bt:thm-frame-recovery:proof}
In coordinates supplied by an initial frame put
\[
 K=\{g\in\mathrm{GL}_2(R):\det g\in\{1,-1\}\}.
\]
The frames of the model are \(K/D\). The three moves generate \(K\)
before quotienting, so both connectivity on frames and the return
test follow. To fix the first vertex a matrix must, after removing
a possible simultaneous sign, have the form
\[
 \begin{pmatrix}1&r\\0&\varepsilon\end{pmatrix},
 \qquad r\in R,\quad \varepsilon\in\{1,-1\}.
\]
These matrices are generated by \(T_1,T_\infty\), since every
\(r\) is an integer multiple of \(1\). This gives the other
connectivity assertion.

Conversely, assign to each frame the class of the product along
a path to it from the initial frame. Following one path and
retracing another proves well-definedness by one direction of
the return test and injectivity by the other. The products fill
\(K/D\). Take the first column of the assigned class, modulo sign
in the signed case. The first test makes this a function of the
first vertex. If two classes give the same first column in this
sense, their relative matrix belongs modulo \(D\) to the subgroup
just computed. The frames thus begin with the same vertex. Every
primitive column occurs, since a complement can be scaled to
give determinant one.

Applying \(T_0\) and then, separately, \(T_1T_0\) reads the second
and third vertices as \(y\) and \(-x-y\). We have obtained exactly
all required triples. In the actual case \(T_\infty\) identifies
\(a\) with negation. Finally an isomorphism commutes with every
move. Choose lifts of an initial frame and its image. The unique
linear map between the two bases realizes the isomorphism on
every frame, and the freedom in the lifts gives exactly \(D\).
\end{proof}

For finite input the word test takes a single traversal. Give the
initial frame class \(I D\). Along each move multiply on the right,
comparing with the recorded class if the frame has already been
visited. Reject any disagreement or any repeated class on distinct
frames. The first check tests closed paths. The second rules out a
cover with several frames over one matrix class. Together they
give both implications of the word test. No list of relations
for the finite modular group is needed.

\begin{example}[A return downstairs only]\label{bt:ex-frame-cover}
At level six, the Chinese remainder theorem identifies the signed
vertices with a set of three colors times a set of four colors.
Indeed the nonzero columns over \(\mathbb F_2\) give the first
color, and the lines in \(\mathbb F_3^2\) give the second.
Two vertices are adjacent exactly when they differ in both colors,
and every three-clique is a face. Each edge has two completions.
For the quotient retaining just the second color and its
tetrahedral realization in \citet[pp.~248--250]{IVBurgielStanton},
see Figure~\ref{rf:fig-six-three}.

On \((\mathbb Z/6)^2\) take the usual triangles obtained by
drawing the diagonal from \((i,j)\) to \((i+1,j+1)\) of each unit
square. Assign to \((i,j)\) the colors
\[
             \big(i+j\bmod 3,\ (i,j)\bmod 2\big).
\]
The six steps \(\pm(1,0),\pm(0,1),\pm(1,1)\) give the six different
neighboring color pairs. Consecutive neighbors give a hexagon
downstairs, necessarily the whole link since it has six vertices
of degree two. Thus the coloring commutes with the three moves.
Every closed frame path has product \(\pm I\) modulo six.
But translation by \((2,-2)\) preserves the colors and changes
the frame. A path to this translate exists, by crossing the
triangulated squares and permuting entries within faces. Its
product is also \(\pm I\). The second implication fails.

The same diagonals on \((\mathbb Z/3)^2\) give the opposite
failure at the proposed level six. Every link is again a
hexagon, but the \(18\) faces give only \(108\) frames. If all
closed paths had product \(\pm I\), the coordinate assignment
would be well defined and onto the \(144\) frames of the model
(\(12\) vertices, six neighbors and two choices of face).
The count is impossible. The program
\texttt{verify\_frame\_recovery.py} checks both examples and
reconstructs the actual and signed models in their respective
ranges through level twelve.
\end{example}

\begin{corollary}[An additive presentation using one type]
\label{bt:cor-one-type}
For actual vectors it suffices to use the relations
\[
 [a(s)]=-[s],\qquad [s]+[t]+[u]=0
          \quad\text{for the given triples alone}.
\]
The resulting abelian group, with its canonical \(R\)-action, recovers
the module functorially. The wedge of two entries of a frame, up
to sign, recovers its marked determinant type.
\end{corollary}
\begin{proof}\label{bt:cor-one-type:proof}
On the two symbols of an ordered edge the relations implement
all three integral matrices in the table. Thus two initial symbols
generate. For finite \(n\), \(n\) successive additions of the first
column to the second return the same frame, giving \(n[s]=0\).
Exchange the two columns to obtain \(n[t]=0\). The group is
therefore a quotient of \(R^2\), also for \(R=\mathbb Z\).
Evaluation in the reconstructed coordinates sends its two
generators to a basis. This makes the quotient map an isomorphism.
The presentation itself uses no initial frame, and maps of triples
commuting with \(a\) act on its generators.
\end{proof}

Theorem~\ref{thm:tri-envelope} uses every basis. The corollary
explains why the other types may be omitted. For the reverse
passage, if all triples are given without colors, form the orbits
of frames under the three moves. Each move preserves the type
and the proof shows that each type is one orbit. Thus the original
partition is intrinsic. For signed triples this is simply adjacency
of faces across edges, as observed on scan~90. For actual triples
one must use the antipode to pass to the next face.

To recognize a whole family, apply the one-type test to one orbit
using the full vertex set. In the recovered coordinates form all
basis triples and compare with the given union, including the
partition if supplied, up to renaming its classes. A different
initial frame acts by a linear change, so this test is independent
of the choice. Any isomorphism of the union carries the chosen
orbit to an orbit. Its linear lift on that orbit already accounts
for every vertex. In particular the common vertex identifications
of scans~41--44 force compatibility with the scalar action and
with the action on types. On a reference module the full group
is \(\mathrm{GL}_2(R)/D\), with exact sequence
\[
 1\longrightarrow K/D\longrightarrow\mathrm{GL}_2(R)/D
    \xrightarrow{\ \det\bmod\{\pm1\}\ }R^\times/\{\pm1\}
    \longrightarrow1 .
\]
Indeed \(\operatorname{diag}(1,c)\) realizes each unit \(c\).
The quotient acts simply transitively on types.

\subsection{Which orientation represents a generator?}
\label{bt:sec-det-orientations}

For a free rank-two module \(M\), let \(L^\circ\) denote the
generators of \(L=\bigwedge^2 M\). This is a torsor under the
units. A cyclically ordered zero-sum basis triple gives an element
of it by
\[
             x\wedge y=y\wedge z=z\wedge x .
\]
Reversing the order negates this generator. Applying the antipode
to all three entries leaves it unchanged. Thus even a signed
ordered face determines a generator. An unoriented face gives
its class in \(L^\circ/\{\pm1\}\)
\citep[cote~79, scans~70--74, (179)--(181) and (3)--(14)]{GrothCote79}.

Assume \(2\ne0\) for the signed construction. On a type
\(i=\{e,-e\}\), orient each face by choosing the cyclic order
with wedge \(e\). Adjacent faces traverse their common edge in
opposite directions by the diagram of \S\ref{bt:sec-frame-recovery}.
Over our rings \(R\) the moves connect the faces. Consequently a
choice on one face forces the entire orientation. The two
orientations are exactly the two generators above \(i\).
The direct group is \(\mathrm{SL}_2(R)/\{\pm I\}\).

Here is the local meaning of the hypothesis that \(1\) generates the ring. Over any
nonzero commutative ring \(A\) with \(2\ne0\), fix \(x\wedge y=e\).
The neighbors of \(\dot x\) have unique coordinates
\[
             t\longmapsto (y+tx)^{\boldsymbol\cdot},
             \qquad t\in A .
\]
Indeed exactly one representative has wedge \(e\) with \(x\).
The oriented face through \(x,y+tx\) gives successor \(t+1\).
The full link calculation, including the criterion of scan~88,
is in Proposition~\ref{bt:prop-split-links}. Here we need the
direction of this step to read a multiplier.

\paragraph{Recovering the scalars.}\phantomsection
\label{bt:par-recover-scalars}
For a recognized model, take coordinates from
Theorem~\ref{bt:thm-frame-recovery}. Changing coordinates acts on
\(L\) by the determinant. Simultaneous sign has determinant one,
so even the signed ambiguity disappears on \(L\). This recovers
the whole torsor, without choosing an origin in it. It recovers
\(x\wedge y\) also for nonedges, modulo sign if the two vertices
are signed, as an element of the determinant line modulo sign.
An adjacency test alone assigns no such value to a nonedge
in a general graph.

The construction on scans~97--102 starts from one signed map
at level \(n\ge3,\ n\ne4\). By the commutant calculation of
\citep[Theorem~59.1, pp.~297--298]{Hua2026}, given in
\S\ref{ivs:antipodism}, the permutations commuting with its
direct group are precisely the scalars modulo sign.
For one such permutation, represented for now by \(c\), leave
one endpoint fixed and apply \(c\) to the other. The edges
obtained have type \(\{\pm ce\}\), and every edge of that type
occurs by applying \(c^{-1}\) in reverse. The typed-clique test
gives all their faces. In contrast, scalar multiplication on
both endpoints acts on types by \(c^2\). The latter action
commutes with every linear change. On actual vectors these
scalar matrices exhaust the center of the linear group over
any \(A\), since a matrix commuting with both elementary shears
of parameter \(1\) is scalar.

To read the unknown unit from the permutation, orient the source
and provisionally orient the target. Map the source link at
\(\dot x\) into the target link at that same vertex. With target
orientation \(ce\) the formula is
\[
          c(y+tx)=cy+(ct)x .
\]
One positive step in the first link is \(c\) steps in the second.
Changing origins has no effect, and reversing just one orientation
negates the answer. Hence the permutation has intrinsic label
\(\{\pm c\}\). For a specified \(c\) choose the unique target
orientation giving precisely \(c\) steps. The formula proves
independence of the vertex and the initial type, and composition
multiplies the step counts. This realizes the unit action on the
disjoint union of the orientation pairs, including the effect
of \(-1\). Compare Grothendieck's (61)--(74)
\citep[cote~79, scans~98--102]{GrothCote79} and
\citep[\S59, the model calculation, parts~1--5, pp.~300--301]{Hua2026}.
On the original neighbor set the new edge relation is
\(t-t'=\pm c\), since the wedge is \((t-t')e\).
This is a second way to see the same multiplier.
At level four the commutant has an extra involution. The frame
construction still applies, with just one unoriented type.

\subsection{The two lifts and the obstruction to choosing them}
\label{bt:sec-two-lifts}

Fix a recognized signed structure \(X\) over \(R\), \(2\ne0\).
It may consist of a single type, an oriented type, or the whole
family. Take free rank-two modules with the corresponding mark
(a determinant class, a generator, or no mark). If linear
isomorphisms are taken modulo simultaneous sign, the construction
of signed triangles is an equivalence onto the structures
recognized above. Indeed existence follows from the coordinate
test, and the theorem gives the bijection on isomorphisms.
In the oriented case the wedge calculation imposes exactly
preservation of the marked generator.

Grothendieck asks for the gerbe of lifts
\citep[cote~79, scan~91, after (47)]{GrothCote79}.
Over a point this has a concrete description. An object is a
marked module \(M\) with an identification \(\phi:P(M)\to X\)
of its signed structure with \(X\). An arrow to \((N,\psi)\)
is an actual linear isomorphism \(B:M\to N\) respecting the
marks and satisfying \(\psi P(B)=\phi\).
There is an object, and between any two objects there are exactly
two arrows \(B,-B\). Each automorphism group is canonically
\(\{I,-I\}\), with conjugation preserving the two labels.
This is a neutral gerbe with constant band \(C_2\) on the site
with one object and only the identity arrow
\citep[Definition~8.11.1, Tag~06NY]{ivGerbes}.
Choosing one object gives the equivalent one-object groupoid
with group \(C_2\). The band records the two global signs, even
when the ring has other square roots of one.

\begin{proposition}[Lifting a symmetry group]\label{bt:prop-sign-lift}
A group \(H\) acting on \(X\) acts compatibly on a chosen lift
if and only if the central extension pulled back to \(H\) from
the corresponding linear group splits. For the full symmetry
group this extension never splits, even for an oriented type.
\end{proposition}
\begin{proof}\label{bt:prop-sign-lift:proof}
Choose one lift \(B_h\) of each action, with \(B_1=I\).
Then \(B_gB_h=\epsilon(g,h)B_{gh}\) for a unique sign.
Associativity gives
\[
 \epsilon(g,h)\epsilon(gh,k)=\epsilon(h,k)\epsilon(g,hk).
\]
Replacing \(B_h\) by \(b(h)B_h\) multiplies the sign by
\(b(g)b(h)b(gh)^{-1}\). Thus coherent lifts exist just when
these choices make all signs one, exactly the condition for a
section of the pullback group. Now
\(\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\)
has determinant one and square \(-I\). It gives a nonidentity
involution on the signed vertices, yet both lifts have order
four. This already rules out a section on that cyclic subgroup.
\end{proof}

Thus one can construct a module after a choice and still have no
way to lift all symmetries compatibly. No assertion about descent
over a varying base is needed here.

\subsection{Extra frame data over a general ring}
\label{bt:sec-extra-frame-data}

The final question on scan~92 asks for additional structure when
the coefficient ring is arbitrary. One sufficient choice is to
specify further changes of frame. The distinction between changes
within a component and changes between components is essential.

Let \(A\) be any nonzero commutative ring. On frames of one
type, actual or signed, specify for each \(r\in A\) the move
\[
              U_r:(x,y)\longmapsto(x,y+rx)
\]
with its resulting third vertex. On signed frames this uses a
zero-sum lift of the ordered face. Simultaneous negation gives
the same output. It suffices to give \(r\) on additive generators
and use composition. Include also the right moves of any set
of determinant-one matrices which, together with the elementary
matrices, generates \(\mathrm{SL}_2(A)\). For \(2=0\) use the
actual-vector convention, since both sets coincide.

\begin{proposition}\label{bt:prop-extra-frame-data}
These data suffice for recognition and reconstruction by the two
tests of Theorem~\ref{bt:thm-frame-recovery}, using all specified
moves and inverses for paths and adjoining \(U_r\) to the moves
fixing the first vertex. No further matrices are needed when
\(\mathrm{SL}_2(A)=\mathrm E_2(A)\).
\end{proposition}
\begin{proof}\label{bt:prop-extra-frame-data:proof}
Require the specified operations to be permutations of frames,
with the \(U_r\) preserving the first entry. The upper shears and
their conjugates by \(T_0\) generate the elementary group.
The extra matrices therefore give the full determinant-one
group, and \(T_\infty\) adds the negative sign when distinct.
The first-column stabilizer modulo \(D\) consists of the same
upper triangular classes as before, now generated by \(U_r\)
and \(T_\infty\). The path proof applies verbatim. It
intertwines every supplied move by right multiplication, so
the test also verifies the extra data.
\end{proof}

\begin{example}[A change invisible on each link]\label{bt:ex-winding-turn}
Take \(A=C(S^1,\mathbb R)\) as in
Proposition~\ref{bt:prop-basis-circle-examples}. On vectors of
winding one apply the constant quarter-turn \((a,b)\mapsto(-b,a)\),
and fix every other vector. The turn preserves winding, and
negation does too, so this gives a permutation also on signed
vertices. Every basis pair has the same winding at both ends.
Along \(y+trx\), \(0\le t\le1\), the vector never vanishes at
any point of the circle. Hence every \(U_r\) stays in that winding
class. The permutation respects all the shears, all determinant
types and multiplication by units. Indeed a real unit has constant
sign and leaves winding unchanged. Within each class we have
just applied one determinant-one matrix. Yet the permutation fixes
the frame of the constant basis and moves the signed vertex of
\((\cos\theta,\sin\theta)\). A single linear map fixing this
signed frame would be \(\pm I\). Even the complete collection
of link translations can therefore miss the relative position
of different components.
\end{example}

The component obstruction agrees with the one in
Proposition~\ref{bt:prop-basis-ge2}. For the projective row graph
compare \citet[Lemma~3.1, Theorem~3.3 and Corollary~3.5,
preprint v5, pp.~7--8]{Hutchinson2022}. The extra matrices above
are a sufficient choice of data. Determining a minimal choice is
a further question.

\section{The same vertex action forces a determinant type}
\label{bt:sec-fixed-farey-action}

On cote~79, scan~45, beside (107), Grothendieck asks whether
there are other triangulations of the same kind on the same set
\(S\), isomorphic to a given one and with the very same groups
\(G,G^+\) of permutations \citep{GrothCote79}. The condition on
the embedding matters. Conjugating by an arbitrary permutation
always gives isomorphic groups. We will see that fixing even
one of the two groups as a subgroup of \(\operatorname{Sym}(S)\)
leaves just the determinant types. The key is that two vertex
stabilizers detect whether the two columns form a basis.

\subsection{The integral map and its finite quotients}
\label{bt:sec-integral-farey}

First consider the universal property on scans~37--38. A positive
frame of an oriented triangulation orders its vertices according
to the orientation. On positive frames let \(X\) cross the first
edge and reverse that edge, and let \(Y\) cycle the three vertices.
Use a right action. In the signed integral model these moves are
\(T_0T_\infty\) and \(T_0T_1\), respectively. In matrices they are
\[
 X=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 Y=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}
                  \pmod{\{\pm I\}} .
\]
In particular \(X^2=Y^3=1\), and \(XY\) represents the upper
shear of parameter \(-1\). These generate
\(\mathrm{PSL}_2(\mathbb Z)\).

Here is the algebraic argument requested in the notes. We use
the positive matrices in \citet[Theorem~C.1, pp.~18--19]{KeithConradSL2ZC6},
who credits R.~A. Rankin, \emph{Modular Forms and Functions}
(1977), p.~12. Conjugate a nonempty reduced word to cyclically
reduced form by moving a first letter to the end and combining
letters from the same factor. A single surviving letter acts
nontrivially. Otherwise, after cyclic permutation, the word is
a product of blocks \(XY\) and \(XY^{-1}\). Conjugating the
blocks by \(\operatorname{diag}(1,-1)\) gives, up to sign,
\[
 \begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 \begin{pmatrix}1&0\\1&1\end{pmatrix}.
\]
Each multiplication strictly increases the sum of the entries,
starting at \(I\). The product cannot be \(\pm I\). This proves
the free product presentation \(C_2*C_3\). Adding \(T_0\) gives
the full integral group modulo sign. It acts by inversion on
each of the two generators, and its determinant keeps its coset
distinct. Thus the presentation by three involutions has just
the additional relations \((T_0T_\infty)^2=(T_0T_1)^3=1\).

\paragraph{The signs before quotienting.}\phantomsection
\label{bt:par-integral-lift}
On scan~28, (69)--(72), the matrices are
\(r_0=T_0,\ r_1=-T_1,\ r_\infty=-T_\infty\), before taking
classes. The products \(r_\infty r_1,r_0r_\infty,r_1r_0\)
give respectively
\[
 \lambda_0=\begin{pmatrix}1&-1\\0&1\end{pmatrix},\qquad
 \lambda_1=-X,\qquad \lambda_\infty=(-Y)^{-1}
\]
using the displayed representatives of \(X,Y\). Their ordered
product \(\lambda_\infty\lambda_1\lambda_0\) is \(I\).
In particular \(\rho=-Y,\ \sigma=-X\) give the presentation
\[
 \mathrm{SL}_2(\mathbb Z)
      =\langle \rho,\sigma\mid \rho^3=\sigma^2=\rho^{-3}\rangle
      \simeq C_6*_{C_2}C_4 .
\]
Indeed the common power is central of order at most two and maps
to \(-I\). Modulo it we have exactly the free product just
proved. This proves surjectivity and injectivity before quotienting.

This distinguishes the signs in the two tables on scans~33--37
\citep{GrothCote79}. To pass from (69) to the products in (83),
keep \(r_0\) and replace \(r_1,r_\infty\) by their negatives.
The first product keeps both signs or changes both, the others
change just one. In particular the middle image on scan~36 is
\(-r_1\) in this convention, and \(\lambda_1^2=-I\) gives order
four before quotienting on scan~37. The projective action is
independent of these signs. This is the point of the sentence
across scans~33--34, where the connective is uncertain.

\paragraph{A clue to the date.}\phantomsection\label{bt:par-formulaire}
The choice of the lift of order six also helps locate these
calculations in time. An earlier AI reading of the two leaves
\citep[cote~79, archive pp.~33 and~35]{GrothCote79}
connects the reference to a \emph{formulaire} of 1981 on
scan~34 with the statement on scan~36 that Grothendieck made
the choice the previous year. If both remarks concern the same
choice made in 1981, these two leaves, numbered 16 and 17 by
Grothendieck, date from 1982. The identification is conjectural
and gives no date for the folder as a whole.

\paragraph{The integral map as source.}

By Theorem~\ref{bt:thm-frame-recovery} the positive frames of
the integral map are a regular right set for \(C_2*C_3\).
In any oriented triangular map the two moves obey the same
relations. For a chosen positive frame \(b\) downstairs the
unique morphism carrying the initial positive frame \(b_0\) to
\(b\) is therefore
\[
                       b_0 w\longmapsto b w .
\]
The source of the arrow on scan~38, written \(SF_M\), must
therefore carry the frame moves of the entire \(SP_M\). A set
of faces alone would forget the initial frame.
Here morphisms commute with the two frame moves. Their images
are the corresponding orbits, and no assertion of an unramified
map at the vertices is implicit. Section~\ref{ivs:modular} uses
left actions on darts. Inversion of the frame coordinate exchanges
the conventions, with each acting word inverted. For example
the right turn \(XY\) becomes left multiplication by \(r^{-1}\)
in the notation there. Left multiplication by \(r\) walks
around the same vertex in the opposite direction.

For \(n\ge3\), reduce the columns modulo \(n\). The two
generators still reach every positive frame by
Proposition~\ref{bt:prop-prime-image-reflections}.
The signed triangulation of type \(\{\pm1\}\) is the
Farey map of level \(n\) (compare
\citealp[\S\S3--4, pp.~41--43]{SingermanStrudwick2020}).
All other types are its linear transports. Two constructions
with these copies occur in the notes. On scans~38--41 the
\emph{disjoint union} has \(\varphi(n)/2\) components, connected
as a whole precisely at \(3,4,6\). At five it consists of two
icosahedral maps. On the common vertex set the union is
connected, but its link has one component per type. The counts
in Appendix~\ref{app:finite-sign-quotients},
p.~\pageref{bt:small-levels}, use this common set.

\paragraph{Identifying the copies.}\label{bt:par-identify-copies}
For clarity, fix a determinant generator \(e\) modulo \(n\),
\(n\ge3\). In (94)--(97) the group acting on the types
\(\{\pm ue\}\) is \(Z'_\Lambda=\Lambda^\times/\{\pm1\}\)
by multiplication of \(u\). Each orbit element labels a copy.
A scalar \(v\) on the vectors moves the label by \(v^2\).
The connectedness test just used is \(\varphi(n)/2=1\)
in (92). Indeed any prime \(p\mid n\) has \(p-1\mid\varphi(n)\),
leaving only \(2,3\) as possible primes, and the prime-power
formula gives \(3,4,6\).

Identify the vertex sets of the copies using
\(M^*/\{\pm1\}\), where \(M^*\) denotes the primitive vectors.
This reads (100) in the sense of (117). Keeping both signs
would double the number of vertices, since a primitive vector
extends to a basis. For distinct types the edge sets are disjoint
by the value of the wedge, so the nonempty face sets are disjoint
too. This is the injectivity in (108). In (123) the edges in the
link of \(x\) are the two-element subsets \(\{y,z\}\) of its
neighbor set making \(\{x,y,z\}\) a face
\citep[cote~79, scans~39--41, 45, 47--48]{GrothCote79}.

\subsection{Which vertices do the frame moves recover?}
\label{bt:sec-link-components}

Let \(A\) be a commutative ring with \(2\ne0\), \(M\) a free
\(A\)-module of rank two and \(e\) a generator of \(\det M\).
Write \(A_0\subseteq A\) for the image of the integers.

\paragraph{From vectors to oriented faces.}\phantomsection
\label{bt:par-primitive-triple}
Which vectors can occur in a triangle? On scan~7, (17),
Grothendieck assumes that the Picard group vanishes. The margin
of scan~9 removes this assumption \citep[cote~79, scans~4--14,
(5)--(34)]{GrothCote79}. Indeed, \(x=(a,b)\) is nonzero in
every residue field precisely when \(Aa+Ab=A\), since a proper
ideal lies in a maximal ideal. With \(au+bv=1\), the column
\((-v,u)\) completes \(x\) to a basis. Consequently \(M/Ax\)
is free of rank one. Conversely, if this quotient is merely
invertible, reduction at each maximal ideal gives a quotient of
dimension one, so \(x\) cannot vanish there. These are thus
equivalent tests for primitivity, valid also in characteristic
two. We may scale the complement to have determinant \(e\).

The ordered zero-sum basis triples are the isomorphisms
\(A^3/A(1,1,1)\to M\), read on the three coordinate vectors.
Any two of their classes form a basis, and the third image is
forced. Permuting these classes gives the free action of
\(\mathfrak S_3\) on the triples. For \(x+y+z=0\),
\[
                  x\wedge y=y\wedge z=z\wedge x .
\]
This generator changes sign under reversal and is unchanged
by simultaneous negation. Passing to signed vertices loses
exactly that simultaneous sign on ordered triples. Indeed
\(\epsilon x+\eta y+\theta z=0\) forces
\(\epsilon=\eta=\theta\) by comparison in the basis \(x,y\).
Thus the determinant is defined for a cyclically ordered signed
face. A linear change of coordinates transports this generator
by its own determinant. The group of units consequently acts
simply transitively on the choices of an oriented determinant
type, as in the construction on scan~102. Here the multiplier
must be a unit, since it carries one generator to another.

For an edge the sign convention is different. In (158) on
scan~62 a definition of \(\widetilde A_M\) is canceled, yet
the symbol reappears in (162) on scan~63 \citep{GrothCote79}.
Start with ordered bases \((x,y)\). The value of \(x\wedge y\)
modulo sign descends first to unordered bases by exchange,
then to unordered pairs of signed vertices by independent sign
changes. Each such pair has eight ordered lifts when \(2\ne0\),
four unordered lifts. Thus either source gives (161) after
passage to the quotient. A simultaneous sign alone would still
leave two choices of unordered basis up to that sign.

In the signed complex of type \(\{\pm e\}\) the vertices are
the primitive vectors modulo sign. Two vertices form an edge if
their representatives
have wedge product \(\pm e\). The two faces at that edge have third
vertices \((x+y)^{\boldsymbol\cdot}\) and \((x-y)^{\boldsymbol\cdot}\). Indeed, writing the third
vector in the basis \(x,y\) forces both coefficients to be signs.
The two classes differ since \(2\ne0\). The cyclic orders
selected by \(e\) traverse their common edge in opposite senses,
since replacing \(y\) by \(-y\) negates \(x\wedge y\).

\begin{proposition}[Splitting the vertex links]\label{bt:prop-split-links}
On the set
\[
  \mathcal B_e=\{(x,y):x\wedge y=e\}/((x,y)\sim(-x,-y))
\]
use the two positive frame moves \(X,Y\). The resulting oriented
map has the edges and faces of the signed complex. Over each
vertex it has one vertex per connected component of the link,
a set of choices in bijection with \(A/A_0\) after choosing a
neighbor and a representative of the vertex.

Each connected component of the map is a copy of the Farey map
over \(A_0\), with direct group \(\mathrm{SL}_2(A_0)/\{\pm I\}\).
The projection recovers the original complex without splitting
precisely when \(A=A_0\).
\end{proposition}
\sourcecredit{Grothendieck's questions about local connectivity,
signed frames and their orbits \citep[cote~79, scans~14--18,
22--23 and 29--31, (50)--(51), (73)--(76)]{GrothCote79}.
For the complex over a ring see \citet[pp.~5--6,
Proposition~2.1, Lemma~2.2 and Proposition~2.3,
pp.~16--17]{ivSVZ} on the linear action, its kernel and
transitivity. Their Theorem~5.1, pp.~25--26, gives the finite
surface criterion for signed vertices. Section~\ref{bt:sec-unit-quotients}
examines the general unit subgroups of that statement.}

\begin{proof}\label{bt:prop-split-links:proof}
An ordered edge \((\dot x,\dot y)\) has just one lift in
\(\mathcal B_e\). Fixing the first representative fixes the
sign of the second, and changing the first changes both.
The move \(X\) reverses the edge. The move \(Y\) lists the
cyclic pairs of the zero-sum triple \(x,y,-x-y\). Reversing
the edge exchanges the two possible faces, so exactly one cyclic
order of each face occurs. This proves the assertion about edges
and faces.

Use the link coordinates of \S\ref{bt:sec-det-orientations},
so \(t\) represents the signed class of \(y+tx\) with
\(x\wedge y=e\). The positive face at the ordered edge has
third vertex of parameter \(t+1\), whereas the face across the
edge gives \(t-1\). These are all the steps in the link.
The right move \(XY\) first crosses the edge, so it takes
the step by minus one. Hence the vertex orbits above \(\dot x\)
are exactly the cosets of the additive subgroup \(A_0\).
Changing the chosen complement translates the coordinates.

Start now with a frame \(b\in\mathcal B_e\). By
Proposition~\ref{bt:prop-prime-image-reflections} its orbit is
\(b\,\mathrm{SL}_2(A_0)/\{\pm I\}\), with no further
identifications since \(b\) is a basis. In these coordinates
the moves act by right multiplication. Their commuting
permutations are exactly the left translations. This proves
both the component assertion and the direct group formula.
A reflection of the standard component is induced by a
determinant \(-1\) matrix. Thus each component is regular.
\end{proof}

For the entire frame set the group
\(\mathrm{SL}_2(A)/\{\pm I\}\) acts simply transitively on the
left. This follows by sending one basis to another, with just
simultaneous sign lost. It can permute components. For instance,
over \(\mathbb F_9\) each link breaks into three triangles.
The forty vertices split into \(120\), four on each of thirty
tetrahedra, as in \S\ref{ivs:splitlinks}.

If we allow every determinant type on the same vertex set, each
link is the disjoint union of the links for individual types.
Indeed an edge fixes its type, and both faces at that edge have
the same type. Every type occurs at each vertex by scaling the
complement. Thus a link in this larger complex is connected
exactly when \(A=A_0\) and \(A^\times=\{\pm1\}\), namely for
\(\mathbb Z\) and levels \(3,4,6\). In the finite case
\(\varphi(n)=2\) allows only the primes two and three by the
product formula, with powers at most four and three, respectively.
The candidates \(3,4,6,12\) leave \(3,4,6\).

\paragraph{Counting with a single sign.}\phantomsection
\label{bt:par-level-twelve}
For finite level \(n\ge3\), equation~\eqref{ive:level} counts
one component of a fixed type. At \(12\) there are \(1152\)
matrices of determinant one and \(576\) positive frames. The
vertex, edge and face counts are \(48,288,192\), giving genus
\(25\). Passing separately to signs at \(3\) and \(4\) would
leave just \(288\) frames. The missing involution is represented
by \(5I\), with signs \(-1,+1\) in the two factors. At level
two the two third vertices coincide. A frame computation there
cannot establish the two-face condition for a simplicial surface.

\subsection{Two stabilizers detect a basis}
\label{bt:sec-two-stabilizers}

Set \(R=\mathbb Z\) or \(\mathbb Z/n\mathbb Z\), \(n\ge3\), and
\(S=\operatorname{Prim}(R^2)/\{\pm1\}\). Put
\[
 H=\mathrm{SL}_2(R)/\{\pm I\},\quad
 G=\mathrm{GL}_2(R)^{\pm}/\{\pm I\},\quad
 B=\mathrm{GL}_2(R)/\{\pm I\}.
\]
Here the superscript requires determinant \(1\) or \(-1\).
Every type has direct group \(H=G^+\) and full group \(G\),
by the frame description. The full graph group is also \(G\). A graph automorphism
preserves the faces since they are exactly the three-cliques.

\begin{theorem}[Permutation normalizers of the Farey actions]
\label{bt:thm-farey-normalizer}
In \(\operatorname{Sym}(S)\) one has
\[
                N(H)=N(G)=B .
\]
Consequently an isomorphic triangulation on \(S\) having the
same direct group, or the same full group, is one of the
determinant types. Every type occurs.
\end{theorem}
\begin{proof}\label{bt:thm-farey-normalizer:proof}
Write \(s=\dot e_1\), \(t=\dot e_2\). The two stabilizers in
\(H\) are the groups of upper and lower shears \(U(a),L(b)\).
Together they generate \(H\), since the integral elementary
generators reduce onto it. In fact for any \(v,w\in S\),
\[
 \langle H_v,H_w\rangle=H
 \quad\Longleftrightarrow\quad
 \text{representatives of \(v,w\) form a basis}.
\]
A basis change in \(B\) proves the reverse implication.
If the determinant is a nonunit, it vanishes modulo some prime
of \(R\). Both columns remain nonzero by primitivity and span
the same line there. Both stabilizers preserve this line, whereas
the two elementary shears have no common invariant line over
the residue field. The line action is independent of the sign
of a matrix. This proves the equivalence.

Now \(f\in N(H)\) preserves this test. By following \(f\)
with a member of \(B\) we may assume that it fixes \(s,t\).
Conjugation then takes \(U(1)\) to \(U(r)\) and \(L(1)\)
to \(L(k)\) for units \(r,k\), because the two stabilizers are
cyclic. Use the element \(U(1)L(-1)U(1)\) carrying \(s\) to \(t\).
Its conjugate has the same effect. Hence
\[
           U(r)L(-k)U(r)e_1
                 =\binom{1-rk}{-k}\in\{e_2,-e_2\}.
\]
It follows that \(r=k=1\) or \(r=k=-1\), with a single
global sign even at composite levels. In the second case compose
with \(\operatorname{diag}(1,-1)\). We now centralize \(H\)
and fix \(s\), hence fix all of \(S\) by transitivity.
This proves \(N(H)=B\).

In \(G_s\) the first column can be made \(e_1\) by simultaneous
sign. The second is then \((a,\varepsilon)^t\), \(\varepsilon=\pm1\).
Every element outside \(H_s\) has order two. Thus \(H_s\)
is characterized inside \(G_s\) as the subgroup generated by
the elements of order greater than two, including infinite order.
At finite level this uses \(n\ge3\). The same holds at every vertex, and the
groups so recovered generate \(H\). Consequently \(N(G)\)
normalizes \(H\). Since \(B\) normalizes \(G\), equality follows.

An isomorphism to a triangulation with the stipulated group
normalizes that group. For the direct group this holds even if
the isomorphism reverses the chosen orientation. A member of
\(B\) multiplies the type by its determinant modulo sign, and
diagonal matrices realize every type.
\end{proof}

The program \texttt{verify\_farey\_normalizer.py} gives a finite
check for \(3\le n\le12\). It fixes \(s\), tries every possible
image of \(t\), and propagates possible conjugates of the two
generators along their permutation orbits. It imposes no basis
test on the image pair. At levels three and four it also tests
all permutations directly for both groups.

\paragraph{Three scalar calculations.}\phantomsection
\label{bt:par-three-scalar-tests}
The first is about the center. A central element of \(B\) commutes
with \(H\). By \S\ref{ivs:antipodism} these elements are precisely
the scalars modulo sign, except at four. There the exchange of
equal stars is also induced by a linear matrix and commutes with
\(B\), giving one extra factor of order two. For the same reason
the one-end prescription on scan~45, (110), determines the scalar
permutation uniquely away from four. Indeed the prescription
specifies the entire target neighborhood of each image, which
has a unique center by Proposition~\ref{ivp:ring-stars}.
At four one can exchange the centers without changing the relation.

The second concerns the normalizer of the point stabilizer inside
\(H\). Identify \(N_H(H_s)/H_s\) with the opposite of the
permutation commutant by sending \(g\) to \(hs\mapsto hgs\).
Away from level four the class of \(c\) is represented by
\(\operatorname{diag}(c,c^{-1})\). Conjugation on \(H_s\) sends
\(U(a)\) to \(U(c^2a)\). This is the square character of scan~110.
At eight the two classes \([1],[3]\) both give the identity,
although their link multipliers in \S\ref{bt:sec-det-orientations}
are distinct.

The relation of this square to the two scalar maps and
the extra symmetry at four is worked out in \S\ref{ivs:finite-scalars}.

Finally, on the determinant line modulo sign the generator orbit
is the orbit of the units in any trivialization. Orbit size need
not identify it. For the test in (116) on scan~47 one must
exclude a second orbit of the same size. At level ten the
orbits on residues modulo sign are
\[
           \{[0]\},\quad\{[5]\},\quad
           \{[1],[3]\},\quad\{[2],[4]\}.
\]
In general, elements of additive order \(m\mid n\) form one
orbit, of size \(\varphi(m)/2\) for \(m\ge3\) and one otherwise.
Indeed they are multiples of \(n/m\) by units modulo \(m\), and
every such unit lifts to a unit modulo \(n\) by avoiding zero
at the remaining primes. For \(n=5\) or \(n\ge7\), a second orbit
of the full size occurs precisely for \(n=2m\) with \(m\) odd.
For a proper divisor \(m\ge3\), the product formula for
\(\varphi\) shows that the only factor one can add without
increasing it is a single, previously absent factor of two.

\section{When a quotient by units is a surface}
\label{bt:sec-unit-quotients}

There are two ways to let more units enter the construction.
One can add more determinant types on the same vertices, as
in \S\ref{bt:sec-link-components}. One can also start with a
single type and identify more vertices. The second operation
can put six faces on an edge even at level seven.

Use the definition of \citet[pp.~5--6]{ivSVZ}. Let \(A\)
be a nonzero commutative ring and \(U\le A^\times\) contain
\(-1\). Take primitive columns of \(A^2\) modulo multiplication
by \(U\), writing \([v]\) for a class in this section. Two
vertices are adjacent when their determinant lies in \(U\).
A face is the image of a triangle of the signed complex of
determinant type \(\{\pm1\}\). In particular we form the
triangles \emph{before} projecting. Each of their three vertices
remains distinct since any two columns form a basis. Write
\(\mathcal F_{A,U}\) for the resulting complex. Throughout,
faces with the same three vertices count only once.

\begin{theorem}[The face condition on the units]\label{bt:thm-unit-surface}
Put \(D_U=\{\pm u^2:u\in U\}\). Every edge of
\(\mathcal F_{A,U}\) lies on exactly \(|D_U|\) faces. Every
vertex link is the graph on the additive group of \(A\) in
which the allowed steps are the elements of \(D_U\).

For finite \(A\) the complex is a triangulated surface,
possibly with boundary, exactly when
\[
       A\simeq\mathbb Z/n\mathbb Z\quad(n\ge2)
       \qquad\text{and}\qquad
       u^2\in\{1,-1\}\quad\text{for every }u\in U .
\]
Level two gives a single triangle. At each other qualifying level
the surface is closed and is orientable exactly when
\(u^2=1\) for every \(u\in U\).
\end{theorem}
\sourcecredit{Compare \citet[Theorem~5.1, pp.~24--26]{ivSVZ}.
Their argument with integer translates gives the link obstruction
for signs. The statement there allows a general \(U\) containing
\(-1\) without the square condition. The distinction occurs in
passing from the signed surface to the quotient on p.~26.
A unit acts on its vertices, but multiplication by that unit
need not preserve its edges.}

\begin{proof}\label{bt:thm-unit-surface:proof}
Choose \(x,y\) with determinant one. Every neighbor of \([x]\)
has a unique representative \(y+tx\), since the coefficient of
\(y\) belongs to \(U\) and can be normalized to one. Write
\(y_t=y+tx\). To find the faces on \([x],[y_t]\), lift that
edge to a signed edge. Its representatives of determinant one
are exactly
\[
                       ux,\quad u^{-1}y_t,\qquad u\in U.
\]
At the signed level the third column is, up to sign,
\(u^{-1}y_t\pm ux\). This follows by expressing it in the
displayed basis and testing both determinants. The same rule
gives one choice in characteristic two. After normalization
its image is
\[
                       [\,y+(t\pm u^2)x\,] .
\]
All these choices occur, and distinct parameters give distinct
vertices. This proves both formulas. The determinant of \(y_t,y_{t'}\) is \(t-t'\), so
common neighbors in the graph alone allow all steps in \(U\).

Suppose first that \(2\ne0\). There are already two steps
\(1,-1\), so the edge condition for a surface forces
\(D_U=\{\pm1\}\). Now the link is connected exactly when \(1\)
generates the additive group. Thus in the finite case the
canonical map from \(\mathbb Z\) must give a residue ring.

In characteristic two, a singleton step set gives a connected
link only over \(\mathbb F_2\). If there were exactly two steps
\(1,s\), then \(s\) would have order two, since \(D_U\) is
a multiplicative subgroup. Connectivity would force every
ring element to have the form \(a+bs\) over \(\mathbb F_2\).
Its square would be \(a+b\). No unit could then have square
\(s\), a contradiction. Larger step sets violate the edge
condition.

Conversely, at the stated levels the graph is connected as the
image of the connected signed graph. At level two one checks
the three vertices directly. At the remaining levels all links
are cycles of length \(n\), so we obtain a closed surface.

For orientability, the square condition makes every scalar
\(uI\) a symmetry of the signed surface. In fact the projection
is a covering. It is bijective on links by the coordinate \(t\)
above, and its fibers are free transitive sets for
\(U/\{\pm1\}\). The determinant of a deck transformation
represented by \(uI\) is \(u^2\). Hence it preserves orientation
precisely when \(u^2=1\), by the cyclic order rule of
\S\ref{bt:sec-link-components}. Either orientation of the
connected signed surface descends if all deck transformations
preserve it. Conversely an orientation downstairs pulls back
to an invariant one.
\end{proof}

\begin{example}[The edge at level seven]\label{bt:ex-seven-faces}
For \(A=\mathbb F_7\) and \(U=A^\times\), take
\(x=(1,0)^{\mathsf T}\), \(y=(0,1)^{\mathsf T}\).
The signed lifts of the projective edge with endpoints
\([x],[y]\) have first multipliers \(1,3,2\) up to sign.
Their three pairs of third vertices have parameters
\(\pm1,\pm2,\pm4\). Thus every other projective point lies
on a face with this edge. The eight points give all
\(\binom83=56\) triangles.
\end{example}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
 \foreach \u/\d/\offset in {1/1/0,3/2/4,2/4/8}{
  \begin{scope}[xshift=\offset cm]
   \foreach \j in {0,...,6}{
     \coordinate (P\j) at ({90-360*\j/7}:1.15);
   }
   \foreach \j in {0,...,6}{
     \pgfmathtruncatemacro{\opposite}{mod(\j+\d,7)}
     \draw[thick] (P\j)--(P\opposite);
     \fill (P\j) circle (1.45pt);
     \node[font=\small] at ({90-360*\j/7}:1.46) {\(\j\)};
   }
   \node[font=\small] at (0,-1.94) {\(u=\u,\quad t\mapsto t+\d\)};
  \end{scope}
 }
\end{tikzpicture}

\small The link of \([x]\) in Example~\ref{bt:ex-seven-faces}.
Superimposing the three cycles on the same seven labels gives
the complete graph. The three pairs at \(0\) account for all
six faces through \([x],[y]\).
\end{center}

\begin{corollary}[Identifying all unit multiples]\label{bt:cor-projective-levels}
For \(U=(\mathbb Z/n\mathbb Z)^\times\) the surface levels are
\[
                   2,\ 3,\ 4,\ 5,\ 6,\ 8,\ 10,\ 12,\ 24.
\]
Only the surfaces at five and ten are nonorientable.
\end{corollary}
\begin{proof}\label{bt:cor-projective-levels:proof}
Each unit modulo a divisor lifts to a unit modulo \(n\), by
the Chinese remainder theorem. At an odd prime \(p\mid n\)
all nonzero elements must satisfy \(X^4=1\), so \(p\le5\).
An odd prime square is excluded by the square of \(1+p\),
and \(16\) is excluded by \(3^2=9\). If \(5\mid n\), prescribe
\(2\) at five and \(1\) on the complementary factor. The square
is \(-1\) at five, so the complementary factor divides two.
Both five and ten qualify. Otherwise \(n\) divides \(24\),
and every unit has square one modulo eight and modulo three.
The orientation conclusion follows from
Theorem~\ref{bt:thm-unit-surface}.
\end{proof}

The modulus alone therefore suffices for signed vertices. For
more general identifications one must also test the multipliers.
The program \texttt{verify\_farey\_quotients.py} constructs the
faces by projecting zero-sum triples. It compares the edge counts
and link graphs with the formulas for every unit subgroup
containing \(-1\) at levels two through twenty-four, and for
eight further rings.

\subsection{Which triangles survive the projection?}
\label{bt:sec-triple-product}

At level five the projection onto the projective line gives
\(K_6\), but just ten of its twenty triangles are faces.
Example~\ref{tri:ex-hemi} lists the ten. There is also a test
on the three projective points themselves, which works over
every ring in Theorem~\ref{bt:thm-unit-surface}.

\begin{proposition}[The determinant product of a triangle]
\label{bt:prop-triangle-types}
Let \([v_1],[v_2],[v_3]\) be pairwise adjacent in
\(\mathcal F_{A,U}\). Write
\[
  \Delta(v_1,v_2,v_3)=
  \det(v_1,v_2)\det(v_2,v_3)\det(v_3,v_1)\in U .
\]
Its class in \(U/U^2\) classifies ordered triangles under
\(\mathrm{SL}_2(A)\). For unordered triangles the corresponding
invariant is its class in \(U/D_U\).

For any \(\tau\in U\), project the signed faces of type
\(\{\pm\tau\}\) to these same vertices. Their images are exactly
the triples with \(\Delta\in\tau D_U\). In particular the
ordinary projected faces have trivial class in \(U/D_U\).
\end{proposition}
\sourcecredit{For the two orbits of ordered triples over an odd
finite field with \(U=A^\times\), see \citet[author's text,
p.~6, the projective line example]{ivMoorhouse}. The test below
keeps the determinant type through the projection.}

\begin{proof}\label{bt:prop-triangle-types:proof}
Scaling the columns by \(a,b,c\in U\) multiplies \(\Delta\)
by \((abc)^2\). A transposition negates
it. Normalize the first two representatives to a basis \(x,y\)
of determinant one. The third vertex is \([y+tx]\) with
\(t\in U\), and the displayed product becomes \(t\). Another
normalized basis for the same two vertices is
\(ux,u^{-1}y\), \(u\in U\). This changes the parameter to
\(u^{-2}t\). Any two bases of determinant one are related by
a determinant-one matrix, so these changes account for the
entire ambiguity. Every \(t\in U\) occurs.

For the type \(\{\pm\tau\}\) lift the first two vertices to
\(ux,\tau u^{-1}y\). The third projects to
\([y\pm u^2\tau^{-1}x]\). These parameters fill
\(\tau^{-1}D_U=\tau D_U\), since \(\tau^2\in D_U\).
\end{proof}

For the full group of units over \(\mathbb F_5\), use columns
\(v_\infty=(1,0)^{\mathsf T}\), \(v_i=(i,1)^{\mathsf T}\).
The product for \(\infty,i,i+1\) is \(1\), and for
\(i,i+1,i+3\) it is \((-1)(-2)3=1\) in the field.
Multiplication of the affine coordinate by \(2\) multiplies
\(\Delta\) by \(2^3\), a nonsquare. Thus type \(\{\pm2\}\)
selects exactly the other ten triples. At seven, by contrast,
reversal interchanges the two square classes, leaving just
one class of unordered triples.

More generally, over \(\mathbb F_q\) with \(q\equiv1\bmod4\)
and all units allowed, these faces form the Paley two-graph
in the square convention. This means in particular that every
four vertices contain an even number of faces. Multiplying
the four triple products uses each pair twice up to sign, and
\(-1\) is a square. Thus the number of nonsquare products is
even. When \(q\equiv3\bmod4\), the square condition instead
selects one cyclic order of every triple, giving the Paley skew
two-graph of the same reference.
\section{Farey triangles on the nilpotent cone}
\label{bt:sec-nilpotent}

Given three square-zero matrices, can one tell whether they form
a face, and in which order, without choosing vectors on their
image lines? This is the orientation problem on scans~68--74 of
\citet{GrothCote83}. On an edge the first two matrices already
give coordinates for the algebra. In those coordinates one number
does the rest. Write \(\operatorname{tr}\) for reduced trace.
Among triples with all three pair traces equal to \(-1\),
the faces have
\[
             \operatorname{tr}(uvw)=1\quad\text{or}\quad -1 .
\]
When the signs are distinct the first value picks out the order
coming from determinant one and a zero sum of columns. Over
\(\mathbb Z/8\mathbb Z\) the same edge lies in four graph
triangles, of which just two are faces. There is also a question
in the margin of scan~74 about changing the \emph{pair} trace
to \(+1\). Its answer depends on whether one keeps a single
class of vertices or uses the whole cone.

The determinant product in Proposition~\ref{bt:prop-triangle-types}
explains the test on columns. The problem over a ring is to justify
the passage to columns in the first place. Rosenberg and Zelinsky's
description of automorphisms of an endomorphism algebra
\citep[Theorem~7 and Lemmas~9--10 through Theorem~11,
pp.~1113--1115]{IVRosenbergZelinsky} tells us exactly where
to look. A change of matrix coordinates can carry the first
coordinate line to a nonfree line. In this problem its square
comes with a trivialization. We shall keep both.

\subsection{One vertex supplies a frame}
\label{bt:sec-nil-frame}

Let \(R\) be a nonzero commutative ring, \(A\) an Azumaya
\(R\)-algebra of degree two. Set
\[
 C^*(A)=\{u\in A:u^2=0,\ u\text{ is nonzero in every residue
 fiber}\}.
\]
Call such elements primitive. Write \(G_-\) and \(G_+\) for
the graphs on this set with pair trace \(-1\) and \(+1\),
respectively. Both definitions commute with applying any
algebra isomorphism. There are no loops.

\begin{proposition}[Completing a vertex]\label{bt:prop-nil-frame}
The graph \(G_-\) has a vertex if and only if it has an edge,
and this happens precisely when \(A\simeq M_2(R)\).
Every ordered edge \(u,v\) of \(G_-\) determines a unique
isomorphism \(M_2(R)\to A\) taking \(E_{12},-E_{21}\) to
\(u,v\). For fixed \(u\) its neighbors form a torsor under
\((R,+)\), by conjugation with \(1+su\), \(s\in R\).
\end{proposition}
\sourcecredit{Grothendieck, scans~65--69 and~74
\citep{GrothCote83}. Compare the root line and matrix units in
\citet[A.2--A.3]{IVLM1Pinning} and the ordered edge in
\citet[4216, 4219]{IVCote83Dossier}. The issue for a single
vertex is the existence of the opposite element over \(R\).}

\begin{proof}\label{bt:prop-nil-frame:proof}
After a faithfully flat splitting and localization one can take
\(uz,z\) as basis. Indeed, choose \(z\) first over the residue
field with \(uz\ne0\), then lift. This proves
\(\operatorname{tr}u=\det u=0\) and
\[
       uau=\operatorname{tr}(ua)u,\qquad
       ua+au=\operatorname{tr}(ua)1+\operatorname{tr}(a)u .
\]
The trace pairing is perfect, as can be checked on matrix units.
Primitivity makes \(a\mapsto\operatorname{tr}(ua)\) surjective,
since its image ideal lies in no maximal ideal. Take the value
one and put
\[
                 p=ua,\qquad q=1-p,\qquad v=-qap .
\]
Then \(p^2=p\), \(pu=uq=u\), \(up=qu=0\). Thus \(v^2=0\),
\(-uv=p\) and \(-vu=q\), the last by the second identity.
As \(\operatorname{tr}p=1\), this gives a neighbor.

For any ordered edge the same identities give
\(uv+vu=-1\). Hence
\[
                  \begin{pmatrix}-uv&u\\-v&-vu\end{pmatrix}
\]
is a system of matrix units. The resulting unital homomorphism
is an isomorphism on fibers by simplicity and equal dimension,
hence an isomorphism. The two generators force all four images.
Conversely the standard pair is an edge. In its coordinates
every neighbor of \(E_{12}\) is uniquely
\[
        \begin{pmatrix}-s&s^2\\-1&s\end{pmatrix}
        =(1+sE_{12})(-E_{21})(1-sE_{12}).
\]
Here the lower left entry is the pair trace, and trace zero
and determinant zero force the other entries once \(s\) is
given.
\end{proof}

The comparison with the pinning in
\citet[A.3]{IVLM1Pinning} is explicit. Take
\(r_0=u+v,\ s_0=-vu-r_0\). Both determinants are one,
their sum as matrices is the trace-one projector \(-vu\),
and the two opposite corners of \(r_0\) recover \(u,v\).
Conversely that pinning provides an ordered edge by taking
its \(E_{12},-E_{21}\). The edge forgets the remaining
scalar parameters of the pinning. For a division quaternion
algebra over a field there is no starting vertex.

\paragraph{What the trace distinguishes.}
Scans~96--98 of \citet{GrothCote83} approach the same issue
through two quadratic subalgebras. For the square-zero
specialization the algebra on \(U,V\) with
\(U^2=V^2=0,\ UV+VU=h\) has basis \(1,U,V,UV\).
Reduction gives spanning. Independence follows first over
\(\mathbb Z[h]\) by \(U=E_{12}, V=hE_{21}\), whose four
basis images have determinant \(-h^2\) in row order, and
then by base change of the presentation. Thus the algebra is
a matrix algebra for \(h\) a unit. At any residue field with
\(h=0\) the ideal generated by \(U,V\) has cube zero and is
nonzero. This is the fiber test for the Azumaya condition
\citep[end of \S4, author's text p.~17]{IVVoightRings},
here in the form of \citet[4243]{IVCote83Dossier}.
Even with \(h=0\) two elements with the given relations can
exist \emph{inside} a matrix algebra. For example take
\(U=V=E_{12}\). They do not generate it.

The calculation also describes the trace-zero locus.
For \(u=E_{12}\) and \(a=\left(\begin{smallmatrix}b&c\\d&f\end{smallmatrix}\right)\),
\[
 \operatorname{tr}(ua)=d,\qquad
 [a,u]=\begin{pmatrix}-d&b-f\\0&d\end{pmatrix}.
\]
Trace zero puts the bracket in \(Ru\). To centralize \(u\)
one needs \(b=f\) as well. Among units, normalizing \(Ru\)
means preserving \(\ker u\), again \(d=0\). This explains
the distinction on scan~97 noted in
\citet[K83-04, R97-norm]{IVK83Reading} and
\citet[4242]{IVCote83Dossier}.
In fact if \(v\) too is primitive square-zero and
\(\operatorname{tr}(uv)=0\), then
\[
        v=\begin{pmatrix}z&t\\0&-z\end{pmatrix},
        \qquad z^2=0,\quad t\in R^\times .
\]
Every residue fiber makes \(v\) proportional to \(u\).
So \(1,u,v\) can never give a rank-three subbundle here.
Yet their two kernel lines can differ. The second is generated
by \((1,-z/t)^t\), and \(z\) can be the parameter in the dual
numbers. Likewise \(1+u\) fixes its kernel pointwise, but
preserves the line of \((1,b)^t\) whenever \(b^2=0\). This
qualifies the fixed-line interpretation in
\citet[A.2]{IVLM1Pinning}.

Even the passage to square-zero generators needs care.
For \(R[T]/(T^2-bT+c)\) the discriminant is \(b^2-4c\).
The generator \(a+tT\) has trace \(2a+tb\) and requires
\(t\) a unit \citep[(3.4)--(3.9), author's text pp.~14--15]{VoightQuadratic2016C3}.
At discriminant zero, completing the square works if two is
invertible. Over a field of characteristic two one can adjoin
a square root of \(c\) faithfully flatly, since \(b=0\).
Over \(R=\mathbb F_2[\epsilon]/(\epsilon^2)\), take
\(b=\epsilon,\ c=0\). The trace \(t\epsilon\) stays nonzero
after faithfully flat extension, whereas a square-zero generator
has trace zero by its basis equation. This is the objection in
the margin of scan~96, made explicit in
\citet[4241]{IVCote83Dossier}. A related basis test on
scan~192 concerns the generator \(\tau\) of a free quadratic
algebra and its conjugate \(\tau'\). Replacing \(\tau\) by
\(\tau-\tau'=2\tau-\operatorname{tr}\tau\) works precisely
when two is a unit. This last assertion concerns generation,
independently of the discriminant. For the invariant algebra
itself and the quotient by the subalgebra generated by the
difference see Theorem~\ref{ti:three} and
\S\ref{ti:reversal}.

\subsection{Which lines can occur?}
\label{bt:sec-nil-orbits}

Suppose \(A=\operatorname{End}(E)\) for a rank-two projective
module \(E\). In the local basis \(uz,z\) we see that
\(\ker u=\operatorname{im}u=L\) is a line summand. All
endomorphisms with image in \(L\) killing \(L\) form the line
\[
 D_L=\operatorname{Hom}(E/L,L)
        \simeq L^{\otimes2}\otimes(\det E)^\vee .
\]
Indeed \(L\otimes E/L\to\det E\) is exterior multiplication
in that order. Our \(u\) generates \(D_L\), inducing
\(E/L\simeq L\). Thus \(E\simeq L\oplus L\).
This explains how the algebra can be a matrix algebra even
when neither summand has a generator.

Choose an orientation \(e\), a generator of \(\det E\), and
write \([x,y]_e=(x\wedge y)/e\). On primitive columns put
\[
       \varphi_e(x)y=[x,y]_e x,\qquad
       \varphi_e\binom{a}{b}=
       \begin{pmatrix}-ab&a^2\\-b^2&ab\end{pmatrix}
\]
in a basis of volume \(e\). The matrix is \(-M(x)\) in
Lemma~\ref{rf:lem-poly-adjoint-quotients}. In particular
\begin{equation}\label{bt:eq-nil-volume}
 \varphi_{\lambda e}(x)=\lambda^{-1}\varphi_e(x),\qquad
 g\varphi_e(x)g^{-1}=(\det g)^{-1}\varphi_e(gx).
\end{equation}
Both inverses follow by dividing the exterior product by
the chosen volume. This specifies the factors for the convention
of scans~65--67 \citep{GrothCote83} and of the reading of archive pp.~64--66 by Claude Opus~5.5, as in
\citet[4213]{IVCote83Dossier}. Modulo squares a unit and
its inverse have the same class. Thus the scalar action on
classes there is unchanged.

To keep the information in \(u\) even for a nonfree line,
replace a choice of \(x\) by
\begin{equation}\label{bt:eq-nil-pair}
 \alpha_u:L^{\otimes2}\xrightarrow{\sim}R,\qquad
 \alpha_u(x\otimes y)=[x,z]_e\quad(uz=y).
\end{equation}
Changing \(z\) adds an element of \(L\), so the formula is
independent of the lift. The local basis proves invertibility.
If \(u=c\varphi_e(x)\) with \(x\) a generator of \(L\),
then \(\alpha_u(x\otimes x)=c^{-1}\).

\begin{theorem}[The classes of vertices]\label{bt:thm-nil-orbits}
Use \(E=R^2\) with its standard volume.
The \(\mathrm{SL}_2(R)\)-orbits in \(C^*(M_2(R))\)
correspond bijectively to the isomorphism classes
\[
 K(R)=\{(L,\alpha):L\text{ a line},\
 L\oplus L\simeq R^2,\ \alpha:L^{\otimes2}\xrightarrow{\sim}R\}/{\simeq}.
\]
Conjugation by \(\mathrm{GL}_2(R)\) forgets \(\alpha\).
Conjugation in the sense of the full group
\(\mathrm{PGL}_2(R)=\operatorname{Aut}_{R\text{-alg}}(M_2(R))\)
is transitive. Its action on the orbit labels is translation
by \(K(R)\), with tensor product as group law.
Each edge of \(G_-\) stays within one label.
\end{theorem}
\sourcecredit{The question without the Picard hypothesis is on
scan~67 \citep{GrothCote83}. For the line attached to an
automorphism compare \citet[pp.~1113--1115]{IVRosenbergZelinsky}.
For the inner orbits of projectors and the square appearing in
the off-diagonal corner see \citet[5.5, 5.7 and 6.2--6.3,
pp.~7--8 and 10--11]{IVPetersson}. The extra datum here
is the generator of that corner.}

\begin{proof}\label{bt:thm-nil-orbits:proof}
Splitting \(u:E\to L\) writes \(u\) on \(L\oplus L\) as
\((a,b)\mapsto(b,0)\). The determinant of this decomposition,
measured in \(e\), is exactly \(\alpha_u\). Conversely take
an isomorphism \(L\oplus L\to R^2\). Its determinant can be
made equal to any specified \(\alpha\) by multiplying the
first summand by a unit. Transport the displayed operator
through this isomorphism. Isomorphisms of line pairs now give
determinant-one conjugacies, by applying the same line
isomorphism on both summands. Conversely such a conjugacy
preserves \eqref{bt:eq-nil-pair}. Dropping the determinant
condition gives the assertion for \(\mathrm{GL}_2\).

An algebra automorphism \(F\) takes the standard matrix units
to another system. Locally it is conjugation by a matrix \(g\).
Indeed choose a generator of the image of \(F(E_{11})\) and
apply \(F(E_{21})\) to obtain the second column. Two resulting
matrices differ by a scalar, since the four units have scalar
commutant. This gives the projective group description
\citep[Exercise~5.5.5(i), p.~183]{Conrad2014Reductive}.
By Proposition~\ref{bt:prop-nil-frame} the action is simply
transitive on ordered edges. The neighbors of \(E_{12}\)
are conjugate to \(-E_{21}\) by upper unipotents, and the
two standard vertices are interchanged by a determinant-one
matrix. As \(F\) preserves the determinant, the endpoints of
every edge are in the same \(\mathrm{SL}_2\)-orbit.

To compute the translation, let \(L_F\) have local generators
the first columns of the matrices \(g\). In those frames the
trivialization attached to \(F(E_{12})\) has value \(\det g\).
The map from \(L_F\otimes L\) to the kernel of \(F(u)\)
sends the first column tensored with \(x\) to \(gx\).
It glues since changing \(g\) by a scalar changes both sides
by that scalar. By \eqref{bt:eq-nil-pair} the new trivialization
has value \((\det g)\alpha_u(x\otimes y)\) on these tensors.
This proves the product law and, by transitivity, closure
under it. The unit is \((R,1)\) and each pair is its own
inverse via \(\alpha\).
\end{proof}

There is an equivalent description by descent. A line with
a trivialization of its square is a Kummer class
\citep[Lemmas~59.28.3 and 59.28.5]{StacksKummerQuadraticC7}.
The frames on which the trivialization has value one form
a \(\mu_2\)-torsor. They exist locally for the faithfully flat,
finitely presented topology by adjoining a square root of
a unit. In the proof these are exactly the lifts of \(F\)
to determinant one. Thus
\[
  \mathrm{PGL}_2(R)/\operatorname{im}\mathrm{SL}_2(R)
       \simeq K(R)\ \subseteq\ H^1_{\mathrm{fppf}}(R,\mu_2).
\]
The condition on the direct sum says precisely which of the
Kummer classes occur. Given \(L^{\otimes2}\simeq R\), it
suffices that \(L\) admit two generators. The kernel of
\(R^2\twoheadrightarrow L\) is then \(L^\vee\simeq L\)
and the sequence splits. The converse follows by projection.

In particular the partition is intrinsic. It is the orbit
partition under the norm-one units of \(A\). A choice of matrix
coordinates singles out the unit label. Changing coordinates
translates the labels. If \(\operatorname{Pic}(R)[2]=0\),
only free lines occur and the labels reduce to
\(R^\times/R^{\times2}\). In general, homotheties
\(u\mapsto cu\) multiply \(\alpha_u\) by \(c^{-1}\).
They move through exactly the labels over the same line
class. These distinctions answer the independence question
on scans~67--68 \citep{GrothCote83} without assigning the
brief marginal qualification to a particular clause.

\subsection{The faces inside the graph}
\label{bt:sec-nil-faces}

Choose an ordered edge in a class and use its matrix units.
Then the vertices of that class are precisely
\(\varphi_e(x)\) for primitive \(x\). Two such columns differ
by a factor in \(\mu_2(R)=\{a:a^2=1\}\) if they have the
same image. Indeed they generate the same line and equality
of the operators forces the square of the multiplier to be
one. Conversely every such factor works. Composition gives
\[
 \operatorname{tr}(\varphi_e(x)\varphi_e(y))=-[x,y]_e^2,\qquad
 \operatorname{tr}(\varphi_e(x)\varphi_e(y)\varphi_e(z))
       =[x,y]_e[y,z]_e[z,x]_e .
\]
Thus on each class we have the graph of
\(\mathcal F_{R,\mu_2(R)}\). Within it take the projected
faces of \citet[pp.~5--6]{ivSVZ}. An edge has all its
neighbors described by the torsor above, and \(1+s\varphi_e(x)\)
sends \(y\) to \(y+sx\) when \([x,y]_e=1\). This is
Grothendieck's operation \(T_s\) on scan~74
\citep{GrothCote83}.

\begin{proposition}[Trace and rotation]\label{bt:prop-nil-rotation}
On an ordered triangle of \(G_-\) put \(t=\operatorname{tr}(uvw)\).
For a fixed ordered edge each \(t\in\mu_2(R)\) occurs exactly
once. The projected faces are those with \(t\in\{1,-1\}\).
There is a unique unit \(r\) of trace \(-1\) whose conjugation
cycles \(u,v,w\) in that order. It satisfies
\[
       r^2+r+1=0,\qquad
       u+v+w=-t(1+2r),\qquad \det(u+v+w)=3 .
\]
In particular these formulas also work when three is a zero
divisor.
\end{proposition}
\sourcecredit{Compare scans~70--74 of \citet{GrothCote83},
\citet[K83-02, R1--R2]{IVK83Reading} and
\citet[4217--4219]{IVCote83Dossier}. The direct evaluation
on the first column for \(t=1\) is already in the reading of archive pp.~69--70 by Claude Opus~5.5.}

\begin{proof}\label{bt:prop-nil-rotation:proof}
In the frame \(u=E_{12},v=-E_{21}\), the two incidence
equations and the trace product give
\[
   w=\begin{pmatrix}-t&t^2\\-1&t\end{pmatrix},
   \quad t^2=1,\qquad
   r=\begin{pmatrix}0&-t\\t&-1\end{pmatrix}.
\]
Indeed the torsor parameter already equals \(\operatorname{tr}(uvw)\)
and the remaining pair trace is \(-t^2\).
Proposition~\ref{bt:prop-triangle-types} gives the face test
since the squares in \(\mu_2(R)\) are all one. For the standard
columns \(x,y\) the third column is \(z=tx+y\).
The matrix \(r\) takes \(x,y,z\) to \(ty,-z,-tx\).
Its determinant is one, so this is the required cycle by
\eqref{bt:eq-nil-volume}. Two lifts of the cycle differ by
a scalar since the first two vertices generate the algebra.
Trace \(-1\) fixes that scalar. Addition of the three matrices
and the characteristic equation of \(r\) give the formulas.
\end{proof}

For \(t=1\) the columns \(x,y,-x-y\) have cyclic determinants
one. A transposition changes the sign of \(t\). This is why
the orientation is visible for \(2\ne0\). The trace-one lift
of this same rotation is \(-r\), with cube \(-1\).
The boxed equation \(u+v+w=1-2\rho\) on scan~71 selects
\(\rho=-r^{-1}\) for this order, since \(1+2r^{-1}=-(1+2r)\).
The two trace-one choices give distinct right sides when
\(2\ne0\), as the first diagonal entry shows. In characteristic
two the order cannot be recovered in this way. No cancellation
of three or inference from \(b^2=1\) to \(b=\pm1\) is needed.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round]
\coordinate (u) at (-2.45,0);
\coordinate (v) at (2.45,0);
\foreach \y in {.93,-.93}{
  \draw[fill=black!6] (u)--(0,\y)--(v)--cycle;
  \fill (0,\y) circle (1.5pt);
}
\draw[very thick,->] (u)--(v);
\foreach \y in {1.86,-1.86}{
 \draw[densely dashed] (u)--(0,\y)--(v);
 \fill (0,\y) circle (1.5pt);
}
\fill (u) circle (1.5pt) (v) circle (1.5pt);
\node[left] at (u) {\(u\)};
\node[right] at (v) {\(v\)};
\node[below] at (0,.93) {\(w_1\)};
\node[above] at (0,-.93) {\(w_7\)};
\node[above] at (0,1.86) {\(w_3\)};
\node[below] at (0,-1.86) {\(w_5\)};
\end{tikzpicture}
\caption{The third vertices at one ordered edge over
\(\mathbb Z/8\mathbb Z\), with \(w_t\) denoting the neighbor of
parameter \(t\). Only the shaded triangles are projected faces
(Proposition~\ref{bt:prop-nil-rotation}). The four roots occur in
\citet[4218]{IVCote83Dossier}. The face convention is that of
\citet[pp.~5--6]{ivSVZ}.}
\label{bt:fig-nil-eight}
\end{figure}

\paragraph{The modular generators.}
With \(Y=1+u,\ Z=1+v\) in the standard frame one obtains
\[
  YZY=ZYZ=S=\begin{pmatrix}0&1\\-1&0\end{pmatrix},
  \qquad YZ=X=\begin{pmatrix}0&1\\-1&1\end{pmatrix}=-r
       \quad(t=1),\qquad Sr=Y^{-1}.
\]
This is the braid representation of \citet[\S1.1,
p.~492]{IVTubaWenzl}. With columns and the two generator
images printed there, their displayed \(U\) is \(ZY\),
conjugate to \(YZ\) by \(Y^{-1}\). The product order matters
for the marked edge. The representation of
\(\mathrm{PSL}_2(\mathbb Z)\) by conjugation is faithful
over \(\mathbb Z\), since a matrix commuting with both generators
is scalar. Reduction gives the action of
Theorem~\ref{thm:farey-global-sign-map} on signed columns.
On the matrices it further kills exactly
\(\mu_2(\mathbb Z/n\mathbb Z)/\{\pm1\}\), by the same
centralizer calculation. This is the composite-level distinction
in the question on scan~64 \citep{GrothCote83}.

For arbitrary primitive \(u,v\) one has
\(\operatorname{tr}((1+u)(1+v))=2+\operatorname{tr}(uv)\).
So an edge gives trace \(1\) for the unipotent product.
Imposing trace \(-1\) on that product instead gives pair trace \(-3\), as noted by Claude Opus~5.5 on archive p.~63.
There is yet another scalar issue. The determinant-one lifts
of the same projective matrix as \(1+u\) that retain trace
two are exactly \((1+a)(1+u)\) with \(2a=a^2=0\),
as in \citet[A.4]{IVLM1Pinning}. Indeed the two conditions
on a scalar \(s\) are \(s^2=1,\ 2s=2\). The off-diagonal
entry remains a unit in the edge frame, so the new nilpotent
part is still primitive.

\subsection{When do only the global signs occur?}
\label{bt:sec-nil-signs}

The last calculation supplies a useful test for the question
in the margin of scan~72 \citep{GrothCote83}. The projection
from signed columns to the class of \(E_{12}\) is bijective
precisely when \(\mu_2(R)=\{1,-1\}\). If two is invertible,
\(s\mapsto(1-s)/2\) identifies square roots of one with
idempotents, so connectedness of the spectrum is exactly the
condition \citep[Lemma~10.21.3]{IVStacksClopen}. At two
there are two difficulties. Even a connected ring can have
infinitesimal roots, as Figure~\ref{bt:fig-nil-eight} shows.
And signs separated after inverting two need not descend.

\begin{proposition}[A test without a finiteness hypothesis]
\label{bt:prop-nil-signs}
Put \(N=\{a\in R:2a=a^2=0\}\).
If \(2=0\), there is only one root exactly when \(R\) is
reduced. If \(2\ne0\) but \(4=0\), the two global signs
are the only roots exactly when \(N=\{0,2\}\).

Suppose \(4\ne0\). Write \(T=\ker(R\to R[1/2])\),
\(I=\operatorname{Ann}_R(T)\). The two global signs are
the only roots if and only if \(N=0\) and
\[
  \{f\in R[1/2]: f^2=f,\ 2f\in\operatorname{im}(I\to R[1/2])\}
            =\{0,1\}.
\]
\end{proposition}

\begin{proof}\label{bt:prop-nil-signs:proof}
Write \(s=1-a\). Then \(s^2=1\) amounts to \(a^2=2a\).
In characteristic two the only obstruction is a nonzero
square-zero element, which exists in every nonreduced ring
by taking a power. If \(4=0\ne2\), the roots \(1-N\)
include both signs. For any solution, \(2a\in N\), and
\(2a=2\) is impossible since \(2s\ne0\). Thus when
\(N=\{0,2\}\) every solution belongs to \(N\).

Now \(4\ne0\), so any nonzero member of \(N\) would give
an extra root. Suppose \(N=0\). Then \(T\) has no nonzero
nilpotents. Otherwise take a nonzero square-zero power and
multiply by the largest power of two leaving it nonzero.
Furthermore \(2T=0\). If the least \(m\) with \(2^m x=0\)
for \(x\in T\) were at least two, \(2^{m-1}x\) would be a
nonzero member of \(N\).

For each solution \(a\), \((ax)^2=2ax^2=0\) for \(x\in T\),
so \(a\in I\). The map \(I\to R[1/2]\) is injective since
every member of \(I\cap T\) has square zero. Hence \(a\)
is determined by the idempotent \(f=a/2\) after localization.
Conversely lift \(2f\) to \(a\in I\). Then \(a^2-2a\) lies
in \(I\cap T\), so vanishes. The two constant idempotents
correspond to \(a=0,2\).
\end{proof}

For example, consider the two copies of \(\operatorname{Spec}\mathbb Z\)
joined along \(\operatorname{Spec}(\mathbb Z/m\mathbb Z)\), that is,
\[
           R_m=\{(a,b)\in\mathbb Z^2:a\equiv b\pmod m\}.
\]
For \(m=2,4\) each spectrum is connected, since a pair of
idempotents satisfying the congruence is constant. Both rings
become the same product after inverting two. But the idempotent
\((1,0)\) there yields a sign over \(R_2\) only. Its double
satisfies exactly the first congruence. Even reduced connected
rings thus require a test on the gluing.

\subsection{Components and the other trace}
\label{bt:sec-nil-other}

Inside a chosen class of \(G_-\), the components, after choosing
one ordered edge, are indexed by the set
\[
                  \mathrm{SL}_2(R)/\mathrm E_2(R).
\]
Here \(\mathrm E_2\) is generated by elementary matrices and
we mean left cosets. Compare the projective component theorem
of \citet[Theorem~3.2, preprint pp.~3--4]{BlunckHavlicek2001},
the row graph of \citet[\S3.3, Remark~3.4, preprint pp.~7--8]{Hutchinson2022}
and Proposition~\ref{bt:prop-basis-ge2}. The determinant
restriction has an especially short proof in the edge frame.
A normalized edge is represented by a determinant-one basis,
unique up to a common scalar in \(\mu_2(R)\). Moving the
second endpoint multiplies this basis on the right by an
upper shear. Reversing the edge multiplies it by \(S\).
These moves generate the elementary group and follow every
path. They include the scalar ambiguity since for any unit \(a\)
and upper shear \(Y(a)\) one has
\begin{equation}\label{bt:eq-nil-word}
 Y(a)S Y(a^{-1})S^{-1}Y(a)S^{-1}=\operatorname{diag}(a,a^{-1}),
 \qquad S=Y(1)\begin{pmatrix}1&0\\-1&1\end{pmatrix}Y(1).
\end{equation}
Thus the coset is unchanged by the frame ambiguity. No normality
is used.

\begin{proposition}[Pair trace \(+1\)]\label{bt:prop-nil-other}
If \(i^2=-1\) in \(R\) for some \(i\), then within each
class \(G_+\) and \(G_-\) are isomorphic. Otherwise there are
no edges of \(G_+\) inside a class. Its edges pair each class
\(C\) with the distinct class \(-C\). On their union \(G_+\)
is the canonical double cover of \(G_-\) on \(C\).
In this double cover the inverse image of each connected component is connected.
\end{proposition}
\sourcecredit{Scan~74 asks about \(C^*\) \citep{GrothCote83}.
The fixed-class calculation in \citet[4220]{IVCote83Dossier}
uses the two-column determinant. Changing the sign of one
endpoint gives the assertion on all classes.}

\begin{proof}\label{bt:prop-nil-other:proof}
An edge \(u,v\) in \(G_+\) is equivalent to an edge
\(u,-v\) in \(G_-\). By \eqref{bt:eq-nil-pair}, negation acts
on labels by \((R,-1)\). This is the identity precisely when
\(-1\) is a square. In that case send a column \(x\) in the
chosen frame to \(\operatorname{diag}(i,1)x\). Its action on
pairs multiplies the squared determinant by \(-1\) and it
descends through all scalar identifications. Otherwise identify
the two copies of each vertex \(u\in C\) with \(u,-u\).
Each edge joins opposite copies. Every edge downstairs belongs
to a triangle, so an odd closed walk switches the two lifts
of each vertex. Lifting paths now proves connectedness over
each component.
\end{proof}

\paragraph{A line that has no column.}
Take \(R=C(S^1,\mathbb R)\). For
\(u=\left(\begin{smallmatrix}a&b\\c&-a\end{smallmatrix}\right)\)
put
\[
          d=b-c,\qquad
          \xi=\frac{b+c-2\mathrm i a}{d}:S^1\longrightarrow S^1 .
\]
Indeed \(a^2+bc=0\) gives \((b+c)^2+4a^2=d^2\),
and \(d\) never vanishes by primitivity. Locally, if
\(\xi=\exp(2\mathrm i\theta)\) then
\[
                u=d\,\varphi_e\binom{\cos\theta}{\sin\theta}.
\]
The two possible unit-length columns differ by sign. The winding
number \(n=\deg\xi\) is even exactly when the half-angle
lifts to a global column. For \(n=1\) with \(\xi\) the identity
and \(d=1\), the formula gives a periodic matrix whose line
is the M\"obius line. A traversal changes the sign of any
continuous unit generator.

The labels here are \((\operatorname{sign}d,n\bmod 2)\).
Indeed the sign is the sign of the form
\eqref{bt:eq-nil-pair} and the parity is the return sign of
a local unit frame. After rescaling by \(\sqrt{|d|}\), two
frames on an interval with the same return sign and the same
form sign give an isometry that glues at the ends. Conversely
an isometry preserves both data. Every integer is realized
by \(\xi(z)=z^n\).

The components of \(G_-\) retain the entire integer \(n\)
as well as the sign. Adjacent lines are pointwise distinct,
so the ratio of their circle maps avoids one and has degree
zero. Conversely suppose the sign and \(n\) agree. Rotate both
local columns by the negative half-angle of the first map.
The rotation matrix may change sign on return, but its
conjugation is global. The two new line maps have degree zero.
Multiply both matrices by their common sign. They now arise
from global columns of winding zero by absorbing the positive
scales into the columns. By
Lemma~\ref{bt:lem-basis-homotopy-path} and
Theorem~\ref{bt:thm-basis-functions}
\citep[Theorem~C, \S5]{BasisTrianglesComplete2026} and the degree
classification \citep[Corollary~4.25, p.~361]{Hatcher2002}
the columns are joined by a path of bases. To project such
a path, rescale each successive column to make each determinant
one. The final column may have acquired a unit multiplier
\(\lambda\). If \(x,y\) is a determinant-one basis, the path
\[
                x,\quad y,\quad x+\lambda^{-1}y,\quad \lambda x
\]
has successive determinants \(1,-1,-1\), removing that
ambiguity. Undo the common sign and the conjugation.
This proves the assertion. Proposition~\ref{bt:prop-nil-other}
now gives one component of \(G_+\) per integer, joining the
two signs.

\paragraph{The antipodal word.}
Over \(\mathbb F_p\) for odd \(p\) there are two labels.
The stabilizer of either in \(\mathrm{PGL}_2(\mathbb F_p)\)
consists of square determinants by \eqref{bt:eq-nil-volume}.
If \(a^2=-1\), append
\(R_2=\operatorname{diag}(-1,1)\) to the left side of
\eqref{bt:eq-nil-word}. The result is \(-aI\), acting
on the cone as negation by the signed action
\(g\mapsto(\det g)\operatorname{Ad}(g)\).
Since \(S=R_0R_2\), \(Y(1)=R_1R_2\), and \(Y(a)\) is
an integer power of \(Y(1)\), this is a word in the three
symmetries of \eqref{rf:eq-poly-adjoint-generators}, as
asked on scan~63 \citep{GrothCote83}. When \(-1\) is a
nonsquare, negation exchanges the two labels, while all
three symmetries preserve them.

At \(p=5\) each class has twelve vertices. The determinant
types \(\{\pm1\},\{\pm2\}\) give the two pentagonal stars
at each vertex, leaving its antipode. For the first type see
\citet[Examples~1--2, pp.~42--43]{SingermanStrudwick2020}.
A determinant-two change of coordinates exchanges the types.
On the twelve signed columns the full linear action has
kernel \(\{\pm I\}\), by testing \(x,y,x+y\) in a basis,
so its image has order \(480/2=240\).
Pulling back the first map by \(x\mapsto\lambda x\) scales
\emph{both} endpoints. The required determinant becomes
\(\pm\lambda^{-2}\), still the first type since
\(\mathbb F_5^{\times2}=\{\pm1\}\). When \(\lambda^2=-1\)
this reverses the orientation. Thus the scalar orbit gives
one unoriented icosahedron. For the pair of maps one needs
the second determinant type as well.

This distinction is visible across scans~62--63
\citep{GrothCote83}. At archive p.~62 the transcription and reading by Claude Opus~5.5 retain a
reference to the bi-icosahedron. We read the interlined and
partly overlapping passage as distinguishing it from the
unoriented icosahedron, in agreement with
\citet[K83-02, opening]{IVK83Reading}. The calculation above
uses the pullback on scan~62, independently of this reading
\citep[4214]{IVCote83Dossier}.

\section{The projective tuple complex and its coefficient map}
\sourcecredit{Mirzaii and Torres P\'erez define the projective tuple complex and prove its component description in \S5, pp.~1172--1174, Lemmas~5.1--5.2 and Proposition~5.4 \citep{MirzaiiTorres2025}.}

Let \(L_n(A^2)\) be the free abelian group on ordered \((n+1)\)-tuples of pairwise adjacent vertices of \(\mathbb P(A)\), using the admissible tuples of that projective complex. Its boundary is alternating deletion; in the degrees used here,
\[
 \partial(\langle a\rangle,\langle b\rangle)
       =\langle b\rangle-\langle a\rangle.
\]
Only this degree-zero and degree-one part is needed below. We write \([\langle a\rangle]_0\) for the resulting class in \(H_0(L_\bullet(A^2))\).

\Needspace{5\baselineskip}
\begin{proposition}[The coefficient-weighted comparison]\label{bt:prop-basis-projective-homology}
For every nonzero commutative ring \(A\), the map sending a projective vertex to its component gives
\[
 H_0(L_\bullet(A^2))\simeq\bigoplus_{c\in\mathcal C(A)}\Z.
\]
For \(A\) additively generated by its units, the canonical isomorphism
\[
 \mathcal U(A^2)\xrightarrow{\ \sim\ }
 (A^2,+)\otimes_{\Z}H_0(L_\bullet(A^2)),\qquad
 [a]\longmapsto a\otimes[\langle a\rangle]_0
\]
has inverse obtained from the inverse component maps in Theorem~\ref{bt:thm-basis-envelope}. Under this isomorphism, \(q_A\) is \(\id\otimes\varepsilon\), where \(\varepsilon\) sends every component generator to \(1\), followed by \(A^2\otimes\Z\simeq A^2\).
\end{proposition}
\begin{proof}\label{bt:prop-basis-projective-homology:proof}
An edge boundary identifies its two vertices in degree-zero homology. Telescoping along edge paths makes all vertices of a component equal. Conversely, the map from the free vertex group to the free abelian group on components kills every edge boundary. Its inverse sends a component generator to the class of any vertex in that component, and the telescoping identity proves independence of this choice. Lemma~\ref{bt:lem-basis-projective-components} identifies these components with \(\mathcal C(A)\), proving the first assertion.

For a basis pair \(a,b\), the vertices represented by \(a,b,a+b\) lie in the same component. Bilinearity gives
\[
 (a+b)\otimes[\langle a+b\rangle]_0
 =a\otimes[\langle a\rangle]_0
  +b\otimes[\langle b\rangle]_0.
\]
The antipodal relation is killed because \(a\) and \(-a\) have the same component. The displayed formula therefore defines a homomorphism from the presentation. Identifying the target with \(\bigoplus_c A^2\), it is exactly \(\Phi_A\). The inverse sends \(x\otimes\delta_c\) to \(q_c^{-1}(x)\in\mathcal U_c\), and both composites are identities by Theorem~\ref{bt:thm-basis-envelope}. Applying the augmentation sends each generator to its vector, proving the last formula.
\end{proof}

The unweighted assignment \([a]\mapsto\langle a\rangle\) into degree-zero projective chains does not descend through the additive presentation: the image of \([a+b]-[a]-[b]\) has augmentation \(-1\). The coefficient-weighted map just proved has the additional vector coefficient that makes this relation vanish.

The unchanged-symbol assignment from the elementary orbit set also fails to be well-defined. The elementary matrix \(I+E_{21}\) carries \(e_1\) to \(e_1+e_2\), whereas
\[
 q_A([e_1])=e_1\ne e_1+e_2=q_A([e_1+e_2])
\]
because \(A\ne0\). This computes the exact relation with the elementary-invariance relation in van der Kallen's weak Mennicke symbol, \S3.2, p.~293 \citep{VanderKallen1989}. His real-function comparison in Theorem~7.7, pp.~311--312, concerns row length \(n\ge3\) and finite CW complexes of dimension at most \(2n-4\), and uses the normalized sphere map. Lerbet's introduction, pp.~2--3, records that comparison and states the smooth-affine motivic theorem with its own dimension hypotheses \citep{Lerbet2024}. The component bijection used in this chapter has its complete compact-Hausdorff rank-two proof in Lemma~\ref{bt:lem-basis-homotopy-path}.

\section{Exact finite presentation checks}
The finite calculation constructs all primitive vectors from the ring table, all basis pairs from unit determinants, and the integer relation matrix in Definition~\ref{bt:def-basis-envelope}. Equal rows are retained once. For every row, the sum of its vector coefficients is checked in \(A^2\). Surjectivity of \(q_A\) is explicit for every ring in the table, since
\[
 (r,1)^t-(0,1)^t=(r,0)^t,\qquad
 (1,r)^t-(1,0)^t=(0,r)^t
\]
express both coordinate vectors as differences of primitive vectors. Integer Smith reduction gives the nontrivial invariant factors in Table~\ref{bt:tab-basis-finite-checks}; every remaining diagonal entry is \(1\), and the free rank is zero. The resulting finite orders equal \(|A|^2\), so surjectivity proves the displayed canonical maps are isomorphisms. In particular, this also computes the additive presentation for \(\F_2\times\F_2\), whose unit subgroup was explicitly computed above.

\begin{table}[htbp]
\centering\small
\begin{tabular}{lrrrrl}
\toprule
Ring & vertices & edges & triangles & relations & invariant factors\\
\midrule
\(\Z/2\) & 3 & 3 & 1 & 6 & \(2,2\)\\
\(\Z/3\) & 8 & 24 & 8 & 28 & \(3,3\)\\
\(\Z/4\) & 12 & 48 & 16 & 54 & \(4,4\)\\
\(\Z/5\) & 24 & 240 & 80 & 252 & \(5,5\)\\
\(\Z/6\) & 24 & 144 & 48 & 156 & \(6,6\)\\
\(\Z/7\) & 48 & 1008 & 336 & 1032 & \(7,7\)\\
\(\Z/8\) & 48 & 768 & 256 & 792 & \(8,8\)\\
\(\Z/9\) & 72 & 1944 & 648 & 1980 & \(9,9\)\\
\(\F_4\) & 15 & 90 & 30 & 105 & \(2,2,2,2\)\\
\(\F_2\times\F_2\) & 9 & 18 & 6 & 27 & \(2,2,2,2\)\\
\(\F_3\times\F_3\) & 64 & 1152 & 384 & 1184 & \(3,3,3,3\)\\
\bottomrule
\end{tabular}
\caption{Integer presentations computed from the ring operations and basis relations. Each graph in the table is connected.}\label{bt:tab-basis-finite-checks}
\end{table}

The program \texttt{check\_basis\_presentations.py} constructs the relation matrices from the ring operations and reproduces the table and the three finite-map examples. The signed-face tests are in \texttt{check\_basis\_signed\_faces.py}. For two further products of residue rings see \texttt{verify\_additive\_limits.py}.

\section{Commuting scalars and edge stabilizers}
\label{btri:sec-scalar-edge-stabilizers}

We use the kernel of evaluation at a vertex and its central scalar section.
For Grothendieck's groups of homotheties, these give
\(T_0\cap T_1=\mathfrak z\) and
\(T_0\cap Z=Z\cap T_1=\{1\}\).
The pair stabilizer \(\mathfrak z\) can remain nontrivial when the chosen
subgroup acts simply transitively on oriented edges. The tetrahedral graph
gives such an example.

\sourcecredit{Grothendieck defines the two evaluation kernels in cote~79,
scans~249--250, equations~(90)--(93). The last line of~(94) identifies
all three intersections with the pair stabilizer. The following proposition
gives their exact values and retains the two products with the scalar group.
The argument uses the freeness of a commuting permutation group on a
transitive set, also used in the manuscript at scan~239,
equation~(60), and scan~246, equation~(80)
\citep[scans~239, 246, 249--251]{GrothCote79}.}

\begin{proposition}[Scalar sections and stabilizer intersections]
\label{btri:prop-scalar-stabilizer-intersections}
Let \(H\) be a subgroup of the permutation group of a nonempty set \(S\),
acting transitively on \(S\). Let \(Z\) be an abelian subgroup of the
centralizer of \(H\), and let \(G\) be a subgroup of the centralizer of
\(Z\) containing \(Z\). Fix \(s_0,t_0\in S\), and put
\[
 T=\{g\in G:g(s_0)\in Zs_0,\ g(t_0)\in Zt_0\}.
\]
Every \(g\in T\) determines unique \(\delta_0(g),\delta_1(g)\in Z\) by
\[
 g(s_0)=\delta_0(g)s_0,\qquad
 g(t_0)=\delta_1(g)t_0.
\]
The set \(T\) is a subgroup of \(G\), and each
\(\delta_i:T\longrightarrow Z\) is a surjective homomorphism whose
restriction to \(Z\) is the identity. With
\[
 T_i=\ker\delta_i,\qquad
 \mathfrak z=G_{s_0}\cap G_{t_0},
\]
we have
\[
 T_0\cap T_1=\mathfrak z,\qquad
 T_0\cap Z=Z\cap T_1=\{1\}.
\]
For \(i=0,1\), multiplication gives an isomorphism
\[
 \alpha_i:T_i\times Z\longrightarrow T,
 \qquad (u,z)\longmapsto uz,
\]
with inverse
\[
 \beta_i(g)=\bigl(g\delta_i(g)^{-1},\delta_i(g)\bigr).
\]
In particular, \(T=T_0Z=ZT_1\), and the three displayed intersections
are all equal to \(\mathfrak z\) precisely when \(\mathfrak z=\{1\}\).
\end{proposition}

\begin{proof}
\label{btri:proof-scalar-stabilizer-intersections}
The scalar coordinate is determined at one vertex; removing it leaves an
element of the corresponding kernel. This supplies both the splitting and
the intersection calculation.

First, a permutation \(z\) commuting with \(H\) and fixing a point \(s\)
fixes every point: transitivity writes any point as \(h(s)\), and
\(z(h(s))=h(z(s))=h(s)\). Thus \(z=1\), so \(Z\) acts freely on \(S\).
This proves uniqueness of both scalar coordinates.
For \(g,h\in T\), commutation with \(Z\) gives
\[
 (gh)(s_0)
 =g\bigl(\delta_0(h)s_0\bigr)
 =\delta_0(h)\delta_0(g)s_0
 =\delta_0(g)\delta_0(h)s_0.
\]
The corresponding identity at \(t_0\), and the same calculation with
inverses, show that \(T\) is a subgroup and that both coordinates are
homomorphisms. A scalar \(z\in Z\) has both coordinates equal to \(z\),
which proves surjectivity.

An element belongs to both kernels exactly when it fixes both selected
vertices, giving \(T_0\cap T_1=\mathfrak z\). A scalar in either kernel
fixes the corresponding vertex, so it is the identity. Finally, \(Z\)
commutes with \(T_i\), so \(\alpha_i\) is a homomorphism. The first
coordinate of \(\beta_i(g)\) lies in \(T_i\), since its scalar coordinate
is \(\delta_i(g)\delta_i(g)^{-1}=1\). Direct substitution gives
\[
 \alpha_i\beta_i(g)=g,\qquad
 \beta_i\alpha_i(u,z)=(uz z^{-1},z)=(u,z).
\]
These are the asserted inverse homomorphisms. The intersection formula
then gives the last assertion.
\end{proof}

\begin{example}[A nontrivial pair stabilizer in the tetrahedral normalizer]
\label{btri:ex-tetrahedral-edge-stabilizer}
Let \(S=\{1,2,3,4\}\), let the edges be all two-element subsets of \(S\),
and take
\[
 H=\mathfrak A_4,\qquad Z=\{1\},\qquad
 (s_0,t_0)=(1,2).
\]
The group \(H\) acts simply transitively on the twelve oriented edges.
Its normalizer among graph automorphisms is \(G=G_0=\mathfrak S_4\), and
the groups of Proposition~\ref{btri:prop-scalar-stabilizer-intersections}
are
\[
 T=T_0=T_1=\mathfrak z=\{1,(34)\},\qquad
 T_0\cap Z=Z\cap T_1=\{1\}.
\]
The isomorphism \(\mathbb Z/2\mathbb Z\longrightarrow\mathfrak z\)
sends \(\overline e\) to \((34)^e\); its inverse records whether the
permutation fixes or interchanges \(3\) and \(4\).
\end{example}

\begin{proof}
\label{btri:proof-tetrahedral-edge-stabilizer}
The permutations fixing \(1\) and \(2\) are \(1\) and \((34)\); only
the first is even. The orbit of \((1,2)\) under \(\mathfrak A_4\)
therefore has \(12\) elements, so it is the entire set of oriented
edges and the action is simply transitive. Every permutation of \(S\)
preserves the graph and normalizes \(\mathfrak A_4\), giving the stated
normalizer. Since \(Z\) is trivial, its orbits are singletons and both
scalar coordinates take the value \(1\). The definitions now give
\(T=T_0=T_1=G_{1}\cap G_{2}=\{1,(34)\}\), and intersection with \(Z\)
gives \(\{1\}\). The two maps in the statement are inverse, and
\((34)^{e+f}=(34)^e(34)^f\) proves compatibility with multiplication.

This example also satisfies the local data in equation~(89) of the
manuscript. We take \(\sigma=(12)(34)\), which interchanges the
selected vertices, and \(T_H=\{1\}\). The vertex stabilizers
\(U_0=H_1\) and \(U_1=H_2\) meet trivially. Hence equality of two
products \(u_0u_1=v_0v_1\) puts
\(v_0^{-1}u_0=v_1u_1^{-1}\) in their trivial intersection, proving
injectivity of \(U_0\times T_H\times U_1\longrightarrow H\).
The remaining scalar and normalization conditions hold for the
trivial group \(T_H\).
\end{proof}

The restriction immediately before equation~(90) is simple transitivity
of \(H\). The prose following equation~(64) defines the larger groups
by normalizing \(H\), and equation~(103) retains
\(G_0=\mathfrak z H\). Example~\ref{btri:ex-tetrahedral-edge-stabilizer}
therefore applies within that restriction. The last line of~(94) must
read
\[
 T_0\cap T_1=\mathfrak z,\qquad T_0\cap Z=Z\cap T_1=\{1\}.
\]
The definitions~(90)--(93), the equality of the first intersection with
\(\mathfrak z\), and the two products \(T=T_0Z=ZT_1\) all retain their
stated meanings. When \(G_0=H\) acts simply transitively on oriented
edges, its pair stabilizer is trivial and the three intersections coincide.

\paragraph{The centralizer argument in the literature.}
The fixed-point argument at the start of the proof is recorded by
Kov{\'a}cs \citep[p.~310]{Kovacs1986CentralizerC7}.  In our notation its
comparison is the identity inclusion
\(Z\hookrightarrow C_{\operatorname{Sym}(S)}(H)\).
For \(z\in Z\), the set of its fixed points is \(H\)-invariant because
\(z(hs)=h(zs)\).  Transitivity makes a nonempty fixed set all of \(S\),
and the faithful permutation action then makes \(z=1\).  This is the
human precedent for the freeness step used to determine the two scalar
coordinates; the splitting maps and the tetrahedral comparison are
displayed explicitly above.
\subsection{Source correction}
\begin{correction}[intersections with the scalar group]
\label{btri:sf-scalar-stabilizer-intersections}
In cote~79, scan~250, archive sheet~249, the last line of
\((94)\) identifies
\(T_0\cap T_1=T_0\cap Z=Z\cap T_1=\mathfrak z\).
With the definitions~\((90)\)--\((93)\), the exact formulas are
\[
 T_0\cap T_1=\mathfrak z,\qquad T_0\cap Z=Z\cap T_1=\{1\}.
\]
Proposition~\ref{btri:prop-scalar-stabilizer-intersections} proves these
identities and the explicit splittings \(T_i\times Z\simeq T\).
The first intersection and the products \(T=T_0Z=ZT_1\) remain valid.
The restriction immediately before~\((90)\) says that \(H\) is
simply transitive on oriented edges. In
Example~\ref{btri:ex-tetrahedral-edge-stabilizer}, the tetrahedral graph
has \(H=\mathfrak A_4\), \(G_0=G=\mathfrak S_4\), and
\(Z=\{1\}\). The specified simple transitivity holds, while
\(\mathfrak z=\{1,(34)\}\). The normalizer description following
\((64)\) and \(G_0=\mathfrak zH\) in~\((103)\) allow precisely this
larger stabilizer \citep[scans~241, 249--251]{GrothCote79}.
Grothendieck receives credit for the construction. The correction is by Claude Opus 5.5 (Anthropic) at effort max. The explicit splittings and the counterexample within the stated simple-transitivity scope are by
GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\end{correction}

\chapter{Topological separation and polygonal regions}
\label{ch:topological-regions}
The arguments use elementary closure identities, local separation,
and finite triangulations; each statement keeps its ambient hypotheses.
\section{The literal three-arc equalities}
\label{arc:case-literal-unions}

The three-arc sheet places unprimed unions beside primed arcs and
double-primed arc interiors
\cite[scan~3, archive sheet~2]{GrothCote71}.
The unprimed terms alone give
\[
 \Gamma_1=\Gamma_2\cup\Gamma_3,\qquad
 \Gamma_2=\Gamma_3\cup\Gamma_1,\qquad
 \Gamma_3=\Gamma_1\cup\Gamma_2 .
\]
Their literal set-theoretic consequence is complete. For any ambient
set \(S\), let \(\mathcal C(S)\) be the set of triples of subsets
satisfying these equations. The maps
\[
 \mathcal C(S)\longrightarrow\mathcal P(S),\quad
 (\Gamma_1,\Gamma_2,\Gamma_3)\longmapsto\Gamma_1,
 \qquad
 D\longmapsto(D,D,D)
\]
are inverse bijections. The first equation gives
\(\Gamma_2,\Gamma_3\subseteq\Gamma_1\); the second gives
\(\Gamma_1\subseteq\Gamma_2\), and the third gives
\(\Gamma_1\subseteq\Gamma_3\). Thus all three sets are equal.
Conversely a diagonal triple satisfies the three unions. The two
composites are therefore the identity, with no topological assumption.

For a map of ambient sets \(f:S\to S'\), taking inverse images
commutes with these two maps, since inverse image preserves unions
and the three equal entries. Direct image commutes as well, by the
same union identity. These are the exact natural comparisons of
the literal solution sets.

The preceding bijection settles the
literal equations. It does not select a replacement system involving
the separately written primed and double-primed symbols. We retain
the intended geometrical reconstruction as unresolved; no Jordan
decomposition or emendation of the final indices is asserted here.
\section{Three working sheets on gluing}
\label{cgl:sec-local-gluing}
\label{cgl:case-thesis-notice}

How much of a closed set is needed to glue two parts of a space?
In cote~71, scans~6--8, the question and the construction
appear on different sheets \citep[scans~6--8]{GrothCote71}.
We keep the cancelled diagram separate from the construction.

\subsection{The boundary condition and the cancelled diagram}
\label{cgl:case-boundary-condition}

Let $K$ be a closed subspace of a topological space $X$. With the usual
boundary and interior taken in $X$, there is an exact disjoint decomposition as sets
\[
 K=\operatorname{Int}_XK\amalg\partial_XK.
\]
Consequently, for every subset $C\subset K$,
\begin{equation}
 C\cap\partial_XK=\varnothing
 \quad\Longleftrightarrow\quad C\subset\operatorname{Int}_XK.
 \label{cgl:eq-boundary-condition}
\end{equation}
Indeed $\partial_XK=\overline K\setminus\operatorname{Int}_XK
=K\setminus\operatorname{Int}_XK$; each implication is the corresponding
inclusion into the other member of the disjoint decomposition. This also
covers $C=\varnothing$ and $K=\varnothing$.

The harder question at the foot of scan~6 is how much of \(K\) one
can discard without changing the glued space
\citep[scan~6, item~6]{GrothCote71}. The changing superscripts and
the margin asking for a precise statement leave a choice of comparison
maps (p.~\pageref{cgl:sf-shrinking-question}). We first construct the
space over \(X\). Theorem~\ref{ivt:shrink} then characterizes all
closed restrictions that preserve it over \(X\).

\leavevmode\phantomsection\label{cgl:case-cancelled-diagram}%
The next leaf attempts a construction from an ordered set, its minimal
elements and flag data; it includes an expression
$\pi_0(\Sigma_d)=D(d)$. Long cancellation strokes cross the sheet.
The cancelled construction and its incomplete diagram give no realization theorem \cite{GrothCote71}.

\subsection{The two explicit topological quotients}

The local pieces on scan~8 are glued over the open exterior. The
diagram on scan~6 instead attaches their closed parts to the closure
of that exterior \citep[scans~8 and~6]{GrothCote71}. Every complement used in the statement is
defined explicitly. In particular, its symbol $U_i'$ means the complement
of $\overline{U_i}$ in $K$; this definition is not a silent decision about
an overwritten prime in the source. Closures below are taken in $X$.
For subsets of the closed subspace $K$, they equal closures in $K$.

\begin{theorem}[Local pieces and the two gluing quotients]
\label{cgl:thm-local-cut-gluing}
Let $X$ be a topological space, let $K\subset X$ be closed, and let
$(U_i)_{i\in I}$ be a possibly empty family of pairwise disjoint relatively
open subsets of $K$. Suppose that
\[
 \partial_XK\subset\bigcup_{i\in I}U_i.
\]
Define
\begin{align}
 W&=X\setminus K,&
 C_i&=\overline{U_i}\setminus U_i,&
 U_i'&=K\setminus\overline{U_i},\\
 B_i&=\partial_XK\cap U_i,&
 X_i&=W\cup\overline{U_i}=X\setminus U_i'.
 \label{cgl:eq-definitions}
\end{align}
Assume the explicit regularity condition
\begin{equation}
 C_i\subset\overline{U_i'}\qquad(i\in I).
 \label{cgl:eq-regularity}
\end{equation}
Then the following statements hold.

The $B_i$ form a disjoint clopen partition of $\partial_XK$, and
\begin{align}
 \partial_XK\cap\overline{U_i}&=B_i,&
 C_i&\subset\operatorname{Int}_XK,\\
 \overline{U_i'}&=K\setminus U_i,&
 \operatorname{Int}_X X_i&=W\cup U_i=X_i\setminus C_i,\\
 \overline{X_i}&=X_i\cup(\partial_XK\setminus B_i).
 \label{cgl:eq-closures}
\end{align}
In particular $X_i$ is locally closed. Its two closed subspaces
$W\cup B_i$ and $\overline{U_i}$ cover it and meet in $B_i$;
$W\cup B_i$ is also open in $\overline W$.

Give each of the following sets its indicated quotient topology:
\begin{align}
 Z&=(W\amalg\coprod_{i\in I}X_i)/
           \{w\sim(w,i):w\in W\},\\
 Y&=(\overline W\amalg\coprod_{i\in I}\overline{U_i})/
           \{b\sim(b,i):b\in B_i\}.
 \label{cgl:eq-quotients}
\end{align}
There are canonical inverse homeomorphisms
\begin{equation}
 H:Y\longrightarrow Z,\qquad J:Z\longrightarrow Y.
 \label{cgl:eq-comparison}
\end{equation}
They are the identity on the common $W$ and on each labeled copy of
$\overline{U_i}$. On a point of $\partial K$ in the $\overline W$
summand, $H$ uses the unique label $i$ for which the point lies in $B_i$.
Each $X_i\to Z$ and $W\to Z$ is an open embedding; each
$\overline{U_i}\to Z$ and $\overline W\to Z$ is a closed embedding.

The inclusions in $X$ induce a continuous map $p:Z\to X$. Away from
the disjoint copies of the $C_i$, this map is a local homeomorphism.
At a point of the copy of $C_i$, its open neighborhood
$X_i\cap\operatorname{Int}K$ maps as the closed inclusion
\[
 \overline{U_i}\cap\operatorname{Int}K
       \lhook\joinrel\longrightarrow\operatorname{Int}K.
\]
The fiber over $x\in W$ is a singleton. For $x\in K$ the map
\[
 \{i\in I:x\in\overline{U_i}\}\longrightarrow p^{-1}(x),
 \qquad i\longmapsto[(x,i)]
\]
is a bijection, with inverse the retained label.

For every topological space $T$, restriction is a bijection from
continuous maps $Y\to T$ to continuous maps $\overline W\to T$ and
$\overline{U_i}\to T$ that agree on every $B_i$. Its inverse is the
induced map on quotient classes. These maps, their inverse comparison,
and their local descriptions commute with the morphisms and open
restrictions specified in the proof.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{cgl:proof-local-cut-gluing}
Every $B_i$ is open in $\partial K$. Its complement there is the union
of the other $B_j$, so it is also closed there, including for an infinite
index set. Since $\partial K$ is closed in $X$, each $B_i$ is closed
in $X$ as well.

Fix $i$ and $x\in\partial K\cap\overline{U_i}$. There is a unique
$j$ with $x\in U_j$. When $j\ne i$, the relatively open neighborhood
$U_j$ of $x$ in $K$ misses $U_i$, contradicting
$x\in\overline{U_i}^{\,K}$. Thus $j=i$, proving
$\partial K\cap\overline{U_i}=B_i$. It follows that $C_i$ misses
$\partial K$, and \eqref{cgl:eq-boundary-condition} gives
$C_i\subset\operatorname{Int}K$.

There is a disjoint equality
\[
 K\setminus U_i=U_i'\amalg C_i.
\]
The left side is closed in $K$ and hence in $X$. Thus
$\overline{U_i'}\subset K\setminus U_i$; condition
\eqref{cgl:eq-regularity} supplies the opposite inclusion. Taking
complements gives
\[
 \operatorname{Int}_X(X\setminus U_i')
   =X\setminus\overline{U_i'}
   =(X\setminus K)\cup U_i.
\]
This is the interior formula. Since $\overline W=W\cup\partial K$,
closure of the finite union $W\cup\overline{U_i}$ is
\[
 \overline{X_i}=\overline W\cup\overline{U_i}
               =X_i\cup(\partial K\setminus B_i).
\]
The set $B_i'=\partial K\setminus B_i$ is closed in $X$, disjoint
from $X_i$, and consequently
$X_i=\overline{X_i}\cap(X\setminus B_i')$ is locally closed.
Moreover
\[
 X_i\cap\overline W=W\cup B_i,
 \qquad
 (W\cup B_i)\cap\overline{U_i}=B_i.
\]
Both displayed pieces of $X_i$ are closed. The complement of
$W\cup B_i$ in $\overline W$ is the closed set $B_i'$, proving its
other asserted openness.

Write $q_Z:W\amalg\coprod X_i\to Z$ for the quotient map. No
relation identifies two different points within one summand. The
preimage of the image of $X_i$ is its whole summand, together with $W$
in every other summand and in the distinguished $W$ summand. It is
open, since $W$ is open in every $X_j$. More precisely, for an open
subset $A\subset X_i$, the preimage of $q_Z(A)$ in another $X_j$
is $A\cap W$, open in $W$ and hence in $X_j$; its preimage in the
$i$th summand is $A$. The quotient criterion makes $q_Z(A)$ open.
This proves that $X_i\to Z$ is an open embedding. The same calculation
with an open subset of $W$ proves the assertion for the distinguished
$W$ summand. These images cover $Z$.

To construct $H$, first define a map $h_0:\overline W\to Z$. It sends
$w\in W$ to its common class, and sends $b\in\partial K$ to its copy
in $X_i$, where $b\in B_i$. The open sets $W$ and $W\cup B_i$ cover
$\overline W$. On $W\cup B_i$, this is the continuous inclusion into
$X_i$ followed by its open embedding in $Z$. On overlaps these maps
agree on $W$. Therefore $h_0$ is continuous. Each other source summand
$\overline{U_i}$ maps by its inclusion into $X_i$. These maps agree
with $h_0$ at $b\in B_i$ and induce $H$ by the quotient topology of $Y$.

Conversely, on $X_i$ define $j_i:X_i\to Y$ by sending
$W\cup B_i$ through the $\overline W$ summand and
$\overline{U_i}$ through its $i$th summand. The two maps agree on $B_i$
by the defining relation of $Y$. They are continuous on a finite closed
cover of $X_i$, so $j_i$ is continuous: the inverse image of any closed
set of $Y$ is the union of its closed inverse images in those two closed
pieces. This proves the pasting assertion without a separation assumption
on $X$ or $Y$. On $W$, every $j_i$ agrees with the map through
$\overline W$. The maps therefore induce $J$ from the quotient defining
$Z$.

The composite $HJ$ fixes the distinguished $W$ and every point of each
$\overline{U_i}$, which together represent every point of $Z$.
The composite $JH$ fixes the $\overline{U_i}$ summands and $W$ inside
$\overline W$. A remaining representative is $b\in\partial K$;
its image is $[(b,i)]$, which equals its original $\overline W$ class
by $b\in B_i$. Thus both composites are the identity. This proves
\eqref{cgl:eq-comparison} as an actual homeomorphism with its inverse.

The continuous map $h_0$ is injective, and its inverse on its image is
the restriction of $p$, the map induced by all inclusions into $X$.
Its image meets $X_i$ in $W\cup B_i$, a closed subspace of $X_i$.
It meets the distinguished $W$ in all of $W$. The quotient criterion
therefore makes its image closed in $Z$, proving the claimed closed
embedding of $\overline W$. The image of $\overline{U_i}$ meets
its own $X_i$ in that closed set and meets every other $X_j$ and the
distinguished $W$ in the empty set. It too is closed in $Z$, with
its subspace topology given by the open embedding of $X_i$. This
proves the other closed embeddings and specifies the entire closed
pushout diagram.

For the local assertions, $X_i\setminus C_i$ is open in $X_i$ and
maps homeomorphically to the open set $W\cup U_i$ of $X$. The copy
of $W$ has the same property. They cover exactly the complement of the
retained copies of $C_i$. A point of $C_i$ lies in $\operatorname{Int}K$,
and its neighborhood $X_i\cap\operatorname{Int}K$ is open in $Z$.
Its image is $\overline{U_i}\cap\operatorname{Int}K$, closed in
$\operatorname{Int}K$, with the same subspace topology. These are the
promised local closed-inclusion maps and inverses onto their images.
Points in distinct $\overline{U_i}$ summands remain distinct in $Z$,
whereas all $W$ representatives are identified. This proves the exact
fiber bijection, including an empty fiber when the displayed index set
is empty.

For the universal map into $T$, compatible maps on the summands of $Y$
give a continuous map on their disjoint union, constant on each generating
relation. The quotient topology supplies the unique continuous map on
$Y$. Restricting that map recovers every given summand map. Conversely,
restriction followed by this quotient construction fixes the value on
each quotient representative and hence the original map. Postcomposition
by a continuous map $T\to T'$ commutes with both formulas.

We give also the exact covariance in the gluing data. Denote target data
by $\widehat X,\widehat K,\widehat U_j,\widehat W,\widehat B_j$.
A morphism consists of a continuous map $f:X\to\widehat X$ and an
index map $\theta:I\to\widehat I$ such that
\begin{align*}
 f(W)&\subset\widehat W,&
 f(\overline W)&\subset\overline{\widehat W},\\
 f(\overline{U_i})&\subset\overline{\widehat U_{\theta(i)}},&
 f(B_i)&\subset\widehat B_{\theta(i)}.
\end{align*}
It induces $Z\to\widehat Z$ by
$[w]\mapsto[f(w)]$ and $[(x,i)]\mapsto[(f(x),\theta(i))]$.
On the closed quotient it sends the $\overline W$ representative
$x$ to $f(x)$ in the target $\overline{\widehat W}$ summand and sends
$(x,i)$ to $(f(x),\theta(i))$. The boundary condition makes the latter
formula constant on the generating relations; the first two conditions
and the closed-piece condition give continuous maps into the respective
target summands. Thus both induced maps between the quotient spaces are continuous. Their square
with $H$ commutes on $W$, on every closed piece, and on each boundary
representative by the prescribed target label. The identity pair induces
the identity, and composition is $(g,f)\mapsto gf$ on space maps and
composition on index maps. For a homeomorphism of data with a bijection
of labels carrying each displayed subset onto its counterpart, the
inverse uses $f^{-1}$ and $\theta^{-1}$; the two quotient composites
fix every representative.

Finally let $O\subset X$ be open. Subspace closure and interior satisfy
\[
 \overline{U_i\cap O}^{\,O}=\overline{U_i}^{\,X}\cap O,
 \quad
 \partial_O(K\cap O)=\partial_XK\cap O,
 \quad
 \operatorname{Int}_O(K\cap O)=\operatorname{Int}_XK\cap O.
\]
For the closure identity, a neighborhood in $O$ is a neighborhood in
$X$ after intersection with the open set $O$, and a point of $O$ is in
the indicated closure exactly when all such neighborhoods meet $U_i$.
The other two identities follow by complements and the closedness of
$K$. Hence every defined piece for the restricted data is its old piece
intersected with $O$, and all the hypotheses remain true. The maps
\[
 Z_O\longrightarrow p^{-1}(O),\quad
 [w]\longmapsto[w],\quad[(x,i)]\longmapsto[(x,i)]
\]
and the reverse maps with the same representatives are inverse on sets.
They are continuous on the open cover by $W\cap O$ and $X_i\cap O$,
where they are identity homeomorphisms. Thus they are inverse
homeomorphisms. Transport through $H$ and $J$ gives the corresponding
closed-quotient comparison, also with the same representatives. These
formulas commute with restriction to a smaller open set.

When $I$ is empty, the boundary-cover condition forces $\partial K$
to be empty, so $K$ is both open and closed. Then $Z=W$ and
$Y=\overline W=W$, with $H=J=\mathrm{id}$. If $K$ is empty, every
$U_i$ is empty, $W=X$, and identifying all its copies gives $Z=Y=X$;
if also $X$ is empty these are empty spaces. Thus no nonemptiness
hypothesis has entered the construction.
\end{proof}

\paragraph{The displayed regularity condition has a concrete role.}
For $X=\mathbb R$, $K=[-2,2]$ and one member
$U=K\setminus\{0\}$, the relative openness, disjointness and boundary
cover all hold. Here
\[
 \overline U=K,\quad C=\{0\},\quad U'=\varnothing,
 \quad X_1=X.
\]
Thus $\operatorname{Int}X_1=X$ whereas
$X_1\setminus C=X\setminus\{0\}$. The failed hypothesis is exactly
$C\subset\overline{U'}$. In particular, the single point marked as an edge is invisible to
the projection. The regularity assumption lets one recover the entire
exceptional set from the projection alone
(Lemma~\ref{ivl:seen}). For the readings of the primes on scan~8
see p.~\pageref{cgl:sf-local-gluing}.
\subsection{Source readings and comparisons}
\subsubsection*{The interval before the gluing question}
\label{cgl:sf-thesis-notice}
Cote~71, scan~4 (archive page~3), is cited by number only.
Scan~5 is blank apart from its archive number.
Neither leaf dates the gluing question on scan~6.
\subsubsection*{Which shrinking does the sheet propose?}
\label{cgl:sf-shrinking-question}
Cote 71, scan~6, archive page 5, first draws the gluing of
$\overline W$ and the closed pieces $\overline{U_i}$ along $B_i$.
It describes the resulting map as locally a homeomorphism off the
$C_i$ and as a closed inclusion near their copies. These are exactly
the topological map types proved, with their neighborhoods and inverses
onto their images, in Theorem~\ref{cgl:thm-local-cut-gluing}
\cite{GrothCote71}.

Its lower paragraph proposes replacing $K$ by a smaller $K^*$.
The margin asks to verify the precise statement. A restriction involving
$K\setminus K'$ is crossed out; the decorations on the replacement
$U_i'$ and the neighboring $K$ are not uniformly resolved in the image.
The final question asks whether the $C_i$ must lie in the interior of
$K$, equivalently avoid its frontier. The equivalence is proved in
\eqref{cgl:eq-boundary-condition}; in the fully defined theorem it
follows from the disjoint boundary cover.

The proposed tests involve the new boundary and the two closures
at each $C_i$. The sheet gives no comparison map.
Theorem~\ref{ivt:shrink} takes a homeomorphism over $X$ as the test
of invariance. Theorem~\ref{ivt:ambient} explains when the two-sided
closure test on the sheet is equivalent to that requirement.
\subsubsection*{The cancelled flag-diagram attempt}
\label{cgl:sf-cancelled-diagram}
Cote 71, scan~7, archive page 6, contains
an ordered-set construction, minimal-element data, several flag diagrams
and the expression $\pi_0(\Sigma_d)=D(d)$. Long cancellation strokes
cross the working sheet \cite{GrothCote71}. The construction is withdrawn, and no theorem is drawn from its intermediate diagrams. The sheet is discussed in the chapter on p.~\pageref{cgl:case-cancelled-diagram}.
\subsubsection*{The explicit local gluing and the unresolved primes}
\label{cgl:sf-local-gluing}
Cote 71, scan~8, archive page 7, begins with a closed $K$,
pairwise disjoint relatively open subsets covering its frontier, and
$C_i=\overline{U_i}\setminus U_i$. It visibly adds the condition that
$C_i$ lie in the closure of $K\setminus\overline{U_i}$. It then writes
local pieces $X_i$, closure and interior identities, and a decomposition
of each $X_i$ from $\overline W\cap X_i$ and $\overline{U_i}$ along
$B_i$. The final sentence begins the amalgamated sum and breaks off
\cite{GrothCote71}.

A prime or $q$-like glyph, a quantifier, several cancelled indices
and the second symbol in the sentence about complementary opens
remain uncertain. With the unprimed reading, $U_i\setminus C_i$
equals $U_i$ and lies in $\operatorname{Int}_X X_i$. The two cannot
be complementary opens when $U_i$ is nonempty. With $U_i'$ as
the other side, the relevant ambient open is
$\operatorname{Int}_X U_i'$. Its precise density requirement is given
on p.~\pageref{rop:par-ambient}.

Theorem~\ref{cgl:thm-local-cut-gluing} explicitly defines
$U_i'=K\setminus\overline{U_i}$ and retains the visible condition
$C_i\subset\overline{U_i'}$. With precisely these definitions it proves
all local identities and both quotient homeomorphisms. Its maps identify
the open gluing with the closed-piece construction on scan~6.
The counterexample following the proof gives the exact failed interior
identity after the regularity condition is removed. For closed
restrictions the comparison of the two ways of taking a closure is
\eqref{ive:sb}.
\section{Regular complements and a locally closed difference}
\label{rop:sec-regular-complements}

\label{rop:case-bank-circular}
On scan~10 of cote~71 Grothendieck lists four conditions on two open subsets.
The last one omits a density requirement. The following theorem gives
the exact comparison of the conditions, followed by the page's separate
local-closedness criterion \citep[scan~10]{GrothCote71}.

\begin{theorem}[Complementary regular opens and local closedness]
\label{rop:thm-regular-local-closed}
Let $X$ be a topological space and $U,V\subset X$ open. The following
four conditions are equivalent:
\begin{enumerate}
\item $U=X\setminus\overline V$ and $V=X\setminus\overline U$;
\item $U\cap V=\varnothing$ and
$X\setminus(U\cup V)\subset\overline U\cap\overline V$;
\item $U\cap V=\varnothing$, $\overline{U\cup V}=X$ and
$\partial U=\partial V$;
\item $\overline U\cap\overline V=\partial U=\partial V$ and
$\overline{U\cup V}=X$.
\end{enumerate}
Under these conditions the inclusion in (2) is an equality. For a fixed
open $U$, such a $V$ exists exactly when
$U=\operatorname{Int}_X\overline U$; it is uniquely
$V=X\setminus\overline U$. Thus, writing $\mathcal R(X)$ for regular
open subsets and $\mathcal C(X)$ for the ordered pairs in (1), the maps
\[
 \mathcal R(X)\longrightarrow\mathcal C(X),\quad
 U\longmapsto(U,X\setminus\overline U),
 \qquad (U,V)\longmapsto U
\]
are inverse bijections. On $\mathcal R(X)$, the map
$U\mapsto X\setminus\overline U$ is an involution, corresponding
to interchanging the two members of a pair. For this prescribed $V$,
density in the closed subspace $X\setminus U$ is equivalent to
$U=\operatorname{Int}_X\overline U$.

Now let $K\subset X$ be closed, let $O\subset K$ be relatively open,
and put
\[
 A=X\setminus O,\qquad B=O\cap\partial_XK.
\]
Then
\begin{equation}
 \operatorname{Int}_X O=O\cap\operatorname{Int}_XK,
 \qquad \overline A=A\amalg B\quad\hbox{as sets}.
 \label{rop:eq-relative-closures}
\end{equation}
The subspace $A$ is locally closed exactly when $B$ is closed in $X$,
equivalently when it is closed in $\partial_XK$ or when
$\overline B\cap(\overline O\setminus O)=\varnothing$. In that case the
identity map gives the exact subspace identification
\begin{equation}
 A=\overline A\cap(X\setminus B).
 \label{rop:eq-locally-closed}
\end{equation}
All these correspondences transport by homeomorphisms and restrict to
open subsets by the maps specified in the proof.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{rop:proof-regular-local-closed}
For an open subset $U$, its boundary is
$\partial U=\overline U\setminus U$. We first note that disjoint open
sets satisfy
\begin{equation}
 U\cap\overline V=\varnothing,
 \qquad V\cap\overline U=\varnothing.
 \label{rop:eq-disjoint-closures}
\end{equation}
Indeed $U$ is a neighborhood of each of its points disjoint from $V$;
that excludes every such point from $\overline V$. The second assertion
has the same proof with the two sets exchanged.

Assume (1). Disjointness follows from $V\subset\overline V$.
Taking complements in the two identities gives
$X\setminus U=\overline V$ and $X\setminus V=\overline U$, whence
\[
 X\setminus(U\cup V)=\overline U\cap\overline V.
\]
This is (2). Conversely suppose (2). Equation
\eqref{rop:eq-disjoint-closures} gives
$U\subset X\setminus\overline V$. A point outside $\overline V$
which did not lie in $U$ would lie outside $U\cup V$, and (2) would
put it in $\overline V$, a contradiction. Hence
$U=X\setminus\overline V$. Interchanging $U,V$ proves the other
identity of (1). The same argument proves equality in (2).

Still under (1), every point belongs to $\overline U$ or
$\overline V$, since a point outside $\overline U$ lies in $V$.
Thus the finite-union identity gives $\overline{U\cup V}=X$.
Moreover
\[
 \partial U
  =\overline U\cap(X\setminus U)
  =\overline U\cap\overline V
  =\partial V.
\]
This proves (3) and (4).

Suppose (3), and let $x\in X\setminus(U\cup V)$. Density gives
$x\in\overline U\cup\overline V$. If it is in $\overline U$, it
is in $\partial U$, hence in $\partial V\subset\overline V$.
The other case is symmetric. This is precisely (2). Finally suppose
(4). A point of $U\cap V$ would lie in
$\overline U\cap\overline V=\partial U$, which is disjoint from
$U$. Thus $U\cap V=\varnothing$, and (4) supplies the remaining
two clauses of (3). All four equivalences are proved.

Fix $U$ and define $V=X\setminus\overline U$. The complement-closure
identity gives
\begin{equation}
 \overline V=X\setminus\operatorname{Int}_X\overline U.
 \label{rop:eq-double-complement}
\end{equation}
Thus $X\setminus\overline V=U$ holds exactly when $U$ is regular
open. If a partner satisfying (1) exists, its second equation forces
this prescribed $V$, proving uniqueness. These two observations verify
both composites in the displayed bijection. The pair is symmetric in
its two entries, so its second entry is regular open as well; applying
\eqref{rop:eq-double-complement} gives the stated involution and its
inverse explicitly.

This $V$ is contained in the closed subspace $X\setminus U$.
Its closure in that subspace is its closure in $X$. It is dense there
exactly when
\[
 X\setminus\operatorname{Int}_X\overline U=X\setminus U,
\]
which, by taking complements, is exactly the same regular-open
condition. This proves the density assertion with the ambient subspace
specified.

For the second part, write $O=K\cap G$ with $G$ open in $X$.
A point of $\operatorname{Int}_XO$ belongs to $O$ and to
$\operatorname{Int}_XK$. Conversely a point of
$O\cap\operatorname{Int}_XK$ has the open neighborhood
$G\cap\operatorname{Int}_XK$ contained in $O$. This proves the
first equality in \eqref{rop:eq-relative-closures}. Taking complements,
\[
 \overline A=X\setminus\operatorname{Int}_XO
 =A\cup\bigl(O\setminus\operatorname{Int}_XK\bigr)
 =A\amalg B
\]
as sets, since $K$ is closed and
$\partial_XK=K\setminus\operatorname{Int}_XK$.

We use the elementary criterion that a subspace is locally closed
exactly when it is open in its closure. Here are both maps in that
criterion. If $A=F\cap G$ with $F$ closed and $G$ open, then
$\overline A\subset F$ and
$A=\overline A\cap G$; both inclusions are the identity on the same
points with the induced subspace topology. Conversely openness in
$\overline A$ means $A=\overline A\cap G$ for some open $G\subset X$,
which is already a closed--open presentation. Its subspace identifications
are again identity maps, inverse to one another.

Since $\overline A\setminus A=B$, this criterion says exactly that
$B$ is closed in $\overline A$. The latter space is closed in $X$,
so this is equivalent to $B$ being closed in $X$. The converse implication
follows by restriction of a closed set. Since
$B\subset\partial K$ and $\partial K$ is closed in $X$, it is also
equivalent to closedness of $B$ in $\partial K$. Since $B$ is closed
in $O$, every point of $\overline B\setminus B$ belongs to
$\overline O\setminus O$. This proves the last criterion. When these conditions
hold, $X\setminus B$ is open and
\eqref{rop:eq-locally-closed} follows from the set decomposition.
The two identifications send each point $a$ to itself; their inverse
images of open subspace sets agree, so they are inverse homeomorphisms.

For completeness, let $f:X\to X'$ be a homeomorphism. It sends a
regular-open pair $(U,V)$ to $(f(U),f(V))$ and a closed-relative-open
pair $(K,O)$ to $(f(K),f(O))$. Its inverse uses $f^{-1}$ on both
entries. The neighborhood definition of closure gives
$f(\overline H)=\overline{f(H)}$ for every $H\subset X$; applying
complements gives the corresponding interior and boundary identities.
Thus every displayed subset and both correspondence maps are carried
to their target counterparts. On all identified subspaces the actual
map is $a\mapsto f(a)$, with inverse $f^{-1}$. These formulas commute
with identity and composite homeomorphisms.

Let $G\subset X$ be open. Neighborhoods of a point in $G$ give
\[
 \overline{H\cap G}^{\,G}=\overline H^{\,X}\cap G
 \qquad(H\subset X).
\]
The corresponding interior and boundary identities follow in the same
way. Restricting a pair in (1) therefore gives the pair
$(U\cap G,V\cap G)$ in $G$, and taking the prescribed partner commutes
with this operation. Restricting $(K,O)$ gives
$(K\cap G,O\cap G)$, with $A_G=A\cap G$, $B_G=B\cap G$ and
$\overline{A_G}^{\,G}=\overline A^{\,X}\cap G$. Closedness of $B$
in $X$ implies closedness of $B_G$ in $G$. On each displayed subspace,
the restriction identification and its inverse send a point to the same
point; their subspace topologies agree by these identities. Restriction
to a smaller open set composes by intersection. No statement about
preimages of closure under an arbitrary continuous map has been used.

When $X$ is empty all subsets and all maps above are the unique empty
ones. In a nonempty $X$, the regular-open pair of the empty subset is
$(\varnothing,X)$ and the reversed pair is $(X,\varnothing)$. In the
relative statement, $O=\varnothing$ gives $A=X$, $B=\varnothing$;
$K=\varnothing$ forces that case. The equations and inverse maps already
include all these possibilities.
\end{proof}

\paragraph{The missing density in the fourth condition.}
Take the discrete three-point space $X=\{0,1,2\}$, with
$U=\{0\}$ and $V=\{1\}$. Both sets are nonempty and open. Their
closures are themselves and both boundaries are empty, so
\[
 \overline U\cap\overline V=\partial U=\partial V=\varnothing.
\]
But $\overline{U\cup V}=\{0,1\}\ne X$ and
$X\setminus\overline V=\{0,2\}\ne U$. The point $2$ gives the
explicit failed membership in each comparison. Thus the literal fourth
condition on the source page does not imply the first three. Its repair
is exactly condition (4) of Theorem~\ref{rop:thm-regular-local-closed},
with the density term retained. The source is discussed on p.~\pageref{rop:sf-regular-complements}
\cite{GrothCote71}.

\paragraph{Passing from the relative to the ambient pair.}
\label{rop:par-ambient}
There is a second density issue in the lower display on scan~10.
Take \(O\) regular open in \(K\), and set
\(U=\operatorname{Int}_X O\), \(V=X\setminus\overline O\).
Then
\[
  \operatorname{Int}_X\overline O
   =\operatorname{Int}_X K\cap\operatorname{Int}_K\overline O
   = U,\qquad
  U=X\setminus\overline V .
\]
The first equality follows by intersecting a relative interior
neighborhood with \(\operatorname{Int}_X K\). The other partner
identity \(V=X\setminus\overline U\) holds exactly when
\(B\subseteq\overline U\), since \(O=U\amalg B\).
Consequently it is the approach to \(B\) from the ambient interior
that matters. Disjointness of \(B\) and \(\overline O\setminus O\)
holds automatically. For \(K=O=\{0\}\subset\mathbb R\) the approach
fails, although \(X\setminus O\) is even open. For \(K\) regular
closed, \(U\) is dense in the relatively open \(O\). This explains
the hypothesis in Theorem~\ref{trc:thm-three-regions}.
\subsection{Source readings and comparisons}
\subsubsection*{Between the two constructions}
\label{rop:sf-bank-circular}
Cote~71, scan~9 (archive page~8), is cited by number only.
The comparison uses scans~8 and~10.
\begin{correction}[The omitted density and the local-closedness criterion]
\label{rop:sf-regular-complements}
Cote 71, scan~10, archive page 9, lists conditions on open
$U,V$ beginning with $U=X\setminus\overline V$ and its symmetric
companion. Its fourth line equates the two boundaries with
$\overline U\cap\overline V$, without a density clause. The second
part considers $X\setminus O$ for $O$ relatively open in a closed $K$
\cite{GrothCote71}.

The item number reads $2$ or $3$; the empty-set sign is phi-shaped, and the ambient space is written $X$.

Theorem~\ref{rop:thm-regular-local-closed} proves equivalence after
adding exactly $\overline{U\cup V}=X$ to the fourth condition. The
following discrete example has $X=\{0,1,2\}$, $U=\{0\}$ and
$V=\{1\}$: both boundaries and the intersection of closures are empty,
whereas the point $2$ lies outside the closure of their union. It also
lies in $X\setminus\overline V$ and not in $U$, giving the precise
failure of the first comparison. For the other source assertion, the
identity maps in \eqref{rop:eq-relative-closures} and
\eqref{rop:eq-locally-closed} prove the equivalence with closedness of
$O\cap\partial K$. In the preceding ambient display on that sheet,
the inserted disjointness of $B$ and $C$ cannot by itself imply the
two partner identities. The exact density test is on
p.~\pageref{rop:par-ambient}.
\end{correction}

\section{Three open regions and their regular closed support}
\label{trc:sec-three-regions}

We make both reconstruction maps on cote~71, scan~12,
explicit \cite{GrothCote71}.
For an open subset \(O\) of a topological space \(X\), we write
\(\partial O=\overline O\setminus O\). For a closed subset \(K\)
we write \(\partial K=K\setminus\operatorname{Int}_XK\).
A set is regular open when it equals the interior of its
closure. A closed set is regular closed when it equals the
closure of its interior. All closures without a superscript
are taken in \(X\).
In the displayed disjoint unions, \(\amalg\) records disjointness
of subsets of \(X\); each union carries its subspace topology in \(X\).

\begin{theorem}[The two inverse three-region constructions]
\label{trc:thm-three-regions}
For every topological space \(X\), let \(\mathcal T(X)\) be the
set of ordered triples \((U,U',W)\) of pairwise disjoint
regular open subsets with dense union and
\[
 \overline U\cap\overline{U'}\cap\overline W=\varnothing.
\]
Let \(\mathcal K(X)\) be the set of triples \((K,A,A')\), where
\(K\) is regular closed, \(A,A'\) are open in \(K\), and
\[
 \begin{gathered}
 \overline A^{\,K}=K\setminus A',\qquad
 \overline{A'}^{\,K}=K\setminus A,\\
 C=\overline A^{\,K}\cap\overline{A'}^{\,K},\qquad
 C\cap\partial K=\varnothing .
 \end{gathered}
\]
There are inverse bijections
\[
 \begin{aligned}
 F:\mathcal T(X)&\longrightarrow\mathcal K(X),\\
 (U,U',W)&\longmapsto
 (X\setminus W,\ (X\setminus W)\setminus\overline{U'},\
                    (X\setminus W)\setminus\overline U),\\
 G:\mathcal K(X)&\longrightarrow\mathcal T(X),\\
 (K,A,A')&\longmapsto
 (\operatorname{Int}_XA,\operatorname{Int}_XA',X\setminus K).
 \end{aligned}
\]
They commute with direct images under homeomorphisms of
the underlying space.

For corresponding data set
\(B=\overline U\cap\overline W\) and
\(B'=\overline{U'}\cap\overline W\).
Then \(U,U',W,B,B',C\) form a partition of \(X\), with
\[
 \begin{gathered}
 A=U\amalg B,\qquad A'=U'\amalg B',\\
 \overline U=U\amalg B\amalg C,\qquad
 \overline{U'}=U'\amalg B'\amalg C,\\
 \overline W=W\amalg B\amalg B',\\
 K=\overline{U\cup U'},\qquad
 \operatorname{Int}_XK=U\amalg U'\amalg C,\\
 \partial U=B\amalg C,\qquad
 \partial U'=B'\amalg C,\qquad
 \partial W=B\amalg B'.
 \end{gathered}
\]
In the definition of \(\mathcal T(X)\), regular openness may
equivalently be expressed by the three boundary inclusions
\[
 \begin{gathered}
 \partial U\subseteq\overline{U'\cup W},\qquad
 \partial U'\subseteq\overline{U\cup W},\\
 \partial W\subseteq\overline{U\cup U'} .
 \end{gathered}
\]
No separation axiom on \(X\) is required.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{trc:proof-three-regions}
We begin with two elementary closure facts and prove the
versions we use. Disjoint open sets \(O,P\) satisfy
\(O\cap\overline P=\varnothing\): otherwise the open
neighborhood \(O\) of a point in \(\overline P\) would
meet \(P\). The closure of a finite union is the union
of the closures: the latter is a closed set containing
the union, and each individual closure is contained
in the closure of that union.

Consider pairwise disjoint open sets \(U,U',W\) with
dense union. Suppose first that \(U\) is regular open.
A point \(x\in\partial U\) outside
\(\overline{U'\cup W}\) would have an open neighborhood
\(N\) disjoint from \(U'\cup W\). Density of the three
opens makes \(U\) dense in \(N\); hence
\(N\subseteq\overline U\), so
\(x\in\operatorname{Int}\overline U=U\), a contradiction.
Thus the first boundary inclusion holds. Conversely
assume that inclusion. A point of
\(\operatorname{Int}\overline U\setminus U\) belongs
to \(\partial U\), hence to \(\overline{U'\cup W}\).
But \(\operatorname{Int}\overline U\) is an open set
disjoint from \(U'\cup W\), by the first closure fact
applied to \(U\) and each of the other opens. It is
therefore disjoint from their closure as well. This
contradiction proves
\(\operatorname{Int}\overline U=U\).
The same two arguments apply to \(U'\) and \(W\).
They prove the asserted equivalent formulation.

We now take a triple in \(\mathcal T(X)\). Density and
the finite-union closure identity give
\[
 X=\overline U\cup\overline{U'}\cup\overline W.
\]
Each point lies in at least one and at most two of
these three closed sets, because the triple intersection
is empty. A point in exactly one closure lies in its
open set: a boundary point would belong to one of the
other two closures by the boundary inclusions just
proved. Points in two closures belong to exactly one
of \(B,B',C\). None belongs to any of \(U,U',W\), by
the disjoint-open closure fact. This proves the
six-set partition and the three decompositions of
closures. Subtracting the open set from its closure
gives the three boundary formulas.

Put \(K=X\setminus W\). The complement identities
for interior and closure give
\[
 \operatorname{Int}K=X\setminus\overline W,\qquad
 \overline{\operatorname{Int}K}
   =X\setminus\operatorname{Int}\overline W
   =X\setminus W=K.
\]
Thus \(K\) is regular closed. The partition and closure
decompositions give
\[
 K=\overline U\cup\overline{U'}
   =\overline{U\cup U'},\qquad
 \operatorname{Int}K=U\amalg U'\amalg C .
\]
The sets prescribed by \(F\) satisfy
\[
 A=K\setminus\overline{U'}=U\amalg B,\qquad
 A'=K\setminus\overline U=U'\amalg B'.
\]
They are relatively open in \(K\). Since
\(U\subseteq A\subseteq\overline U\subseteq K\),
their relative closures satisfy
\[
 \overline A^{\,K}=\overline U=K\setminus A',
 \qquad
 \overline{A'}^{\,K}=\overline{U'}=K\setminus A .
\]
Their common closure boundary is exactly the same \(C\).
The equality \(\operatorname{Int}K=U\amalg U'\amalg C\)
gives \(C\cap\partial K=\varnothing\).
Hence \(F\) has values in \(\mathcal K(X)\).
Furthermore \(U\subseteq A\subseteq\overline U\)
implies
\[
 U\subseteq\operatorname{Int}_XA
    \subseteq\operatorname{Int}_X\overline U=U.
\]
We recover \(U\), and likewise \(U'\); the complement
of \(K\) recovers \(W\). This proves \(GF=1\).

Conversely take \((K,A,A')\in\mathcal K(X)\).
Since \(A\subseteq\overline A^{\,K}=K\setminus A'\),
the two relatively open sets are disjoint. Their
relative closure equations imply
\[
 C=K\setminus(A\cup A'),\qquad
 \overline A^{\,K}\cup\overline{A'}^{\,K}=K.
\]
They also imply that \(A,A'\) are regular open in \(K\):
\[
 \operatorname{Int}_K\overline A^{\,K}
 =\operatorname{Int}_K(K\setminus A')
 =K\setminus\overline{A'}^{\,K}=A,
\]
and the second equality follows in the same way
with the two sets exchanged.

For a subset \(M\subseteq K\) we have
\[
 \operatorname{Int}_XM
 =\operatorname{Int}_XK\cap\operatorname{Int}_KM .
\]
Indeed any open subset of \(X\) contained in \(M\)
is contained in both sets on the right. Conversely
write the relatively open set \(\operatorname{Int}_KM\)
as \(K\cap O\), with \(O\) open in \(X\);
then its intersection with \(\operatorname{Int}_XK\)
is the open set \(O\cap\operatorname{Int}_XK\)
contained in \(M\).
Consequently the opens prescribed by \(G\) are
\[
 U=A\cap\operatorname{Int}_XK,\qquad
 U'=A'\cap\operatorname{Int}_XK,\qquad W=X\setminus K.
\]
They are pairwise disjoint.

Regular closedness makes \(\operatorname{Int}_XK\)
dense in \(K\). Every relatively open neighborhood
in \(A\) of a point of \(A\) therefore meets
\(A\cap\operatorname{Int}_XK=U\).
We conclude \(A\subseteq\overline U\).
Together with \(U\subseteq A\) and closedness of \(K\),
this gives
\[
 \overline U=\overline A^{\,K}=K\setminus A',
 \qquad
 \overline{U'}=\overline{A'}^{\,K}=K\setminus A .
\]
Using the interior identity and relative regular
openness just established, we find
\[
 \operatorname{Int}_X\overline U
 =\operatorname{Int}_XK\cap
      \operatorname{Int}_K\overline A^{\,K}
 =\operatorname{Int}_XK\cap A=U.
\]
Thus \(U\) is regular open; the same calculation
proves this for \(U'\).
For \(W\), complement identities and regular closedness
give
\[
 \operatorname{Int}_X\overline W
 =X\setminus\overline{\operatorname{Int}_XK}
 =X\setminus K=W.
\]
The union of the first two closures is \(K\), while
\(\overline W\) contains \(X\setminus K\).
The finite-union closure identity now proves that
\(U\cup U'\cup W\) is dense.
Finally,
\[
 \overline U\cap\overline{U'}\cap\overline W
 =C\cap(X\setminus\operatorname{Int}_XK)
 =C\cap\partial K=\varnothing .
\]
Thus \(G\) has values in \(\mathcal T(X)\).
Applying \(F\) returns \(K=X\setminus W\) and
\[
 K\setminus\overline{U'}=K\setminus(K\setminus A)=A,
 \quad
 K\setminus\overline U=K\setminus(K\setminus A')=A'.
\]
This proves \(FG=1\). The partition and all its
displayed equalities have already been established
for every triple in \(\mathcal T(X)\), so they hold
for the reconstructed triple as well.

For a homeomorphism \(h:X\to Y\), continuity of \(h\)
and its inverse gives both inclusions in
\(h(\overline M)=\overline{h(M)}\), and likewise
\(h(\operatorname{Int}_XM)=\operatorname{Int}_Yh(M)\).
The bijection \(h\) preserves complements, unions,
and intersections. Substituting these identities
in the formulas for \(F\) and \(G\) proves
commutation with direct images; using \(h^{-1}\)
gives the inverse comparisons.
\end{proof}

We exhibit the failure of the written recovery when
regular closedness is omitted. In \(X=\mathbb R\), take
\[
 K=\{0\},\qquad A=K,\qquad A'=\varnothing.
\]
The two relative closure equations hold, \(C=\varnothing\),
and hence \(C\cap\partial K=\varnothing\). Nevertheless
the displayed map \(G\) gives
\[
 (U,U',W)=(\varnothing,\varnothing,\mathbb R\setminus\{0\}).
\]
Every open interval about zero meets \(W\), so
\(\overline W=\mathbb R\) and
\(\operatorname{Int}\overline W=\mathbb R\).
Thus this triple fails the regular-open condition
on its third component. Also
\(\overline{U\cup U'}=\varnothing\), whereas the
specified \(K\) is \(\{0\}\).
The lost support in this example is measured exactly
by \(K\mapsto\overline{\operatorname{Int}K}\), which
sends \(\{0\}\) to \(\varnothing\). The theorem above
proves both inverse maps with the regular-closed
condition present.

\subsection{The boundary notation and the recoverable support}
\label{trc:sf-three-regions}
In cote~71 \citep[scan~12]{GrothCote71} the dot denotes boundary.
For instance, \(\dot U=B\cup C\) and \(\dot W=B\cup B'\).
Thus \(C\cap\dot K=\varnothing\) puts the common frontier of the
two relative opens in the interior of \(K\).

Grothendieck names the opens \(U_K,U'_K\), but the second relative
closure is written \(\overline{W_K}\). Theorem~\ref{trc:thm-three-regions}
takes that line to concern \(U'_K\), as suggested by the formula for
\(C\) just below it. In our notation \(A=U_K,\ A'=U'_K\). To recover
the opens of \(X\) one also needs the interior of \(K\) to be dense
in \(K\). The singleton above shows exactly where density enters.
\section{A withdrawn comparison of components and flags}
\label{wsc:sec-withdrawn}
On a separate leaf Grothendieck draws a comparison between
\(D(d)=\pi_0\bar\Sigma_d(X)\) and the flag data
\(E(d)=\{e\in E:\varphi(M(e))=d\}\), with restriction to \(d'\). For a singleton \(\{i\}\) the right
side becomes \(\varphi^{-1}(\{i\})\), and the left concerns
\(X_i\) and its boundary. Below the dividing line he starts
from a pair \(L\subset K\), takes the direct limit of the vertex
sets of the simplices in \(K\setminus L\), and uses the images
of those simplices as faces. The last arrow, toward
\(\Sigma(|K|,|L|)\), bears a question mark
\citep[scan~13, archive sheet~12]{GrothCote71}.

\phantomsection\label{wsc:sf-withdrawn}
The whole construction is crossed through. In the lower display
the letters \(K\) and \(\Delta\) are written over one another,
and the bar on the map of vertex sets is uncertain. Even the
choice of which realization to compare would require an
interpretation of these lines. The proposed identification
remains open on this leaf.
\section{Theta graphs in finite triangulated closed surfaces}
\label{sec:theta-graph-separation}
Let \(K\) be a finite simplicial complex whose realization \(S\) is a
connected compact surface without boundary. Let \(G\) be a subcomplex
homeomorphic to a theta graph: three simple edge paths
\(\Gamma_1,\Gamma_2,\Gamma_3\) join distinct vertices \(p,q\), and their
interiors are pairwise disjoint. Subdivide so every named path is a
subcomplex. Put \(C_i=\Gamma_j\cup\Gamma_k\), where
\(\{i,j,k\}=\{1,2,3\}\). A separating \(C_i\) means exactly that
\(S\setminus C_i\) is disconnected. At either trivalent vertex the
three open local sectors are the components of a sufficiently small
punctured star after removing the graph.

\begin{theorem}\label{thm:theta-separation}
The following conditions are equivalent:
(1) \(S\setminus G\) has three components;
(2) two of the three \(C_i\) separate;
(3) all three \(C_i\) separate;
(4) the three local sectors at \(p\) belong to three distinct global
components of \(S\setminus G\).
Condition (4) can equivalently be imposed at \(q\).
Under these conditions there are unique labels \(U_1,U_2,U_3\) for the
components with \(\partial_SU_i=C_i\). For each \(i\), the two
components of \(S\setminus C_i\) are
\[
U_i,\qquad U_j\cup\Gamma_i^\circ\cup U_k.
\]
The induced component map is the quotient of \(\{1,2,3\}\) by the
blocks \(\{i\}\), \(\{j,k\}\). Every label and map is transported by
homeomorphisms preserving the named paths and by subdivision, through
the explicit inverse comparisons below.
\end{theorem}

\begin{proof}\label{sec:proof-theta-separation}
All chains have coefficients in \(\mathbb F_2\). Every edge of the
closed triangulated surface belongs to two triangles, and every
vertex link is a circle. These local descriptions supply the
separation arguments; no Jordan theorem is imported.

For a graph subcomplex \(H\), define \(D_H\) to have one vertex per
triangle and an edge between the two triangles incident to each edge
not in \(H\). There is a canonical bijection
\begin{equation}\label{eq:theta-dual-components}
\pi_0(D_H)\longleftrightarrow\pi_0(S\setminus H).
\end{equation}
A dual edge is realized by a path crossing the original edge away
from its endpoints, so a dual component lies in a complementary
component. Every point of the complement has a small connected
neighborhood meeting a triangle interior. At an edge not in \(H\),
the two triangles are joined by the corresponding dual edge. At a
vertex not in \(H\), its circular link joins successive triangles
across edges not in \(H\). A path in the complement is covered by
finitely many such neighborhoods and therefore gives a sequence of
dual adjacencies. This proves injectivity and surjectivity. The inverse
sends a complementary component to the triangles whose interiors it
contains. In particular \(D_\varnothing\) is connected.

Write \(c=\sum_Tc_TT\) and
\(V_H=\{c:\operatorname{supp}(\partial c)\subset H\}\).
At an edge \(T\cap T'\), the coefficient of \(\partial c\) is
\(c_T+c_{T'}\). Consequently
\begin{equation}\label{eq:theta-chain-coordinates}
V_H\simeq\mathbb F_2^{\,\pi_0(D_H)}
 \simeq\mathbb F_2^{\,\pi_0(S\setminus H)}
\end{equation}
by the common coefficient of the triangles in each component. The
inverse assigns that component coefficient to all its triangles.
The kernel of \(\partial|_{V_H}\) is
\(\mathbb F_2\Omega\), with \(\Omega=\sum_TT\), since all full dual
adjacencies then equate coefficients. As \(\partial^2=0\),
\begin{equation}\label{eq:theta-boundary-injection}
\mathbb F_2^{\,\pi_0(S\setminus H)}/\mathbb F_2\mathbf1
 \ \lhook\joinrel\longrightarrow\ Z_1(H;\mathbb F_2),
 \qquad[c]\longmapsto\partial c
\end{equation}
is injective.

Its inverse on its image is explicit. Given \(z\) in that image,
fix a base triangle \(T_0\). For another triangle \(T\), choose a path
from \(T_0\) to \(T\) in \(D_\varnothing\), and sum the coefficients
of \(z\) on the crossed original edges. For \(z=\partial c\) this sum
telescopes to \(c_T+c_{T_0}\). It is path-independent and constant on
every \(D_H\)-component. It recovers the original class modulo the
constant function, and its boundary is \(z\). Both inverse identities
are thus proved on the exact image; no claim that every cycle bounds
has been inserted.

For an edge circle \(C_i\), the cycle condition at its valence-two
vertices makes every edge coefficient equal. Thus
\(Z_1(C_i;\mathbb F_2)=\mathbb F_2C_i\), so its complement has at most
two components. It has two precisely when \(C_i\) bounds a 2-chain.
Indeed, a nonconstant complementary-component function has nonzero
boundary, necessarily \(C_i\); conversely a chain with that boundary
lies in \(V_{C_i}\) and is not constant.

For the theta graph, a cycle has constant coefficient \(t_i\) along
the interior of each \(\Gamma_i\). At \(p,q\) the condition is
\(t_1+t_2+t_3=0\). Therefore
\begin{equation}\label{eq:theta-cycle-coordinates}
Z_1(G;\mathbb F_2)
 \simeq\{(t_1,t_2,t_3):t_1+t_2+t_3=0\},
\end{equation}
with inverse putting coefficient \(t_i\) on every edge of \(\Gamma_i\).
This space has dimension~\(2\); its three nonzero vectors are the three
\(C_i\), any two of which form a basis. The boundary injection implies
\(\#\pi_0(S\setminus G)-1\le2\).
If two \(C_i\) separate, choose their bounding chains. They belong to
\(V_G\) with independent boundaries, forcing three components.
Conversely three components make the injection an isomorphism onto
\(Z_1(G)\); all three cycles bound and hence separate. This proves
(1)--(3).

Suppose there are three components. The indicator chain
\(\Omega_U\) of each component has nonzero boundary: a zero boundary
would make the indicator constant on the connected full dual graph.
The three boundaries sum to zero, and no two can be equal, since that
would make the third zero. They are therefore exactly \(C_1,C_2,C_3\),
providing the unique labels \(U_i\).

An interior graph-edge point is in \(\partial_SU_i\) exactly when one
of its incident triangles belongs to \(U_i\) and the other does not;
this is the corresponding coefficient of
\(\partial\Omega_{U_i}=C_i\). An interior complement point is either
interior to \(U_i\) or has a neighborhood disjoint from it. At graph
vertices the link intervals give the same endpoint conclusion.
It follows that \(\partial_SU_i=C_i\) as sets.

At \(p\), every \(U_i\) occupies a local sector because its boundary
contains the two incident edges of \(C_i\). There are three sectors
and three components, and a connected sector belongs to only one
component. Each component therefore occurs exactly once. Conversely
three differently labelled local sectors give at least three global
components, and the proved bound gives exactly three. This proves
(4), and the identical link argument works at \(q\).

The two sides of \(\Gamma_i^\circ\) belong to \(U_j,U_k\). This follows
near \(p\) from the sector labels and propagates through the
valence-two vertices of the path by their link intervals. Adding
\(\Gamma_i^\circ\) therefore joins exactly \(U_j,U_k\), while \(U_i\)
stays separate. This proves the claimed two-component formula.
For a completely typed inverse, put
\(B_i=\{\{i\},\{j,k\}\}\). The original three-element component map
factors through \(B_i\). Its induced inverse sends \(U_i\) to \(\{i\}\)
and \(U_j\cup\Gamma_i^\circ\cup U_k\) to \(\{j,k\}\).
Both composites on these two-element sets are the identity; there is
no inverse claimed for the original three-to-two map.

A homeomorphism preserving named paths sends each component to its
image, with inverse induced by the inverse homeomorphism. The
boundary labels commute because inverse continuous maps preserve
closures and interiors. Under subdivision assign an old triangle's
coefficient to every new triangle inside it. The inverse reads any
one of those coefficients; they agree because the interior dual graph
of a subdivided triangle is connected. Along a subdivided old edge
the same two old coefficients occur, so boundaries commute. These
coefficient maps and the identity on the underlying surface are the
explicit inverse comparisons for subdivision.
\end{proof}

\subsection{The simple-closedness boundary: an explicit hexagon}
\label{sec:theta-hexagon-boundary}
Take a hexagon with cyclic oriented boundary word
\[
a\,b^{-1}\,c\,a^{-1}\,b\,c^{-1}.
\]
Identify equally labelled edges by the affine maps preserving label
directions. For consecutive vertices \(v_0,\ldots,v_5\), the vertex
classes are \(p=\{v_0,v_2,v_4\}\) and \(q=\{v_1,v_3,v_5\}\).
There are three distinct edges \(a,b,c\), each from \(p\) to \(q\).
The quotient is compact Hausdorff: its relation is the finite union
of the diagonal, the closed graphs of edge-pairing maps and the finite
vertex identifications.

An interior face point has a disk neighborhood. An identified
edge-interior point has two half-disks glued along their diameters,
again a disk by the two linear half-disk charts. At \(p\), the corner
intervals join in the cycle \(c-a-b-c\); at \(q\), they join in
\(a-b-c-a\). Parametrize the consecutive link intervals by angles
\(2\pi(k+t)/3\), \(0\le t\le1\), \(k=0,1,2\).
The endpoint identifications are exactly those of these circles.
The angular interval gives the inverse on each arc; coning gives
explicit disk charts at the vertices. The quotient is a connected
compact closed surface.

For a finite simplicial model, join the hexagon center to all six
vertices before gluing. Every resulting triangular cell has three
distinct vertices and three distinct edges in the quotient.
Barycentrically subdivide these cells, then subdivide once more.
A new simplex is indexed by a nested chain of named cells and then
by a nested chain of their new faces. Two simplexes with the same
vertices therefore have the same chain, and intersections are their
common faces. This is an actual finite simplicial complex.
Send cell barycenters to geometric barycenters and extend linearly
on each flag simplex. The inverse on every cell is the corresponding
barycentric chart, and these inverses agree on faces. This yields a
homeomorphism to the quotient. The three edges give a subcomplex
after subdivision.

Each pair of edges is a simple closed curve: glue two intervals at
their endpoints, map them to the two edges, and use the edge parameters
for the inverse. The complement of all three edges is the open
hexagon, hence connected. The complement of a pair is the open
hexagon together with the remaining edge interior; every point of
that edge joins the face through a half-disk chart, so it too is
connected. Thus simple closedness alone does not imply the
three-region conclusion. This example keeps the source's unfinished Jordan terminology; it does not replace it by separation or a disk-bounding condition.

\paragraph{Source.} On cote~71, physical page~14, with its primed arcs, the displayed implication is unfinished. The earlier unprimed three-union formula is a separate line. The surface theorem here is our reconstruction.
No surface-separation theorem is imported.
\section{The scope of the three-region implication}
\label{sec:source-theta-separation}
The drawing and unfinished implication on cote 71, physical page 14
(manuscript folio 13), use primed arcs and refer to Jordan curves.
Theorem~\ref{thm:theta-separation} makes its ambient assumptions explicit:
a finite triangulated connected compact surface without boundary and a
subcomplex theta graph. Its criterion uses separation by the loops.
Simple closedness alone does not suffice, as the hexagonal surface in
Section~\ref{sec:theta-hexagon-boundary} shows. This establishes the stated
surface theorem without reconstructing a broader unstated intended claim.
\cite[physical p.~14]{GrothCote71}
\section{Between the three-arc drawings}
\label{top:case-scan-fifteen}
Cote~71, scan~15 (archive page~14), is cited by number only.
The drawing on scan~14 and the region equations on scan~17 are treated separately.
\section{Repeated region indices and the boundary of an open set}
\label{top:case-repeated-regions}
The three-arc sketch on cote 71, scan~17, archive page~16,
prints the following region equations, retaining their repeated indices:
\[
 V_3=U_1\cap U_2,\qquad
 V_2=U_3\cap U_1,\qquad
 V_1=U_1\cap U_2.
\]
Thus their literal consequence is \(V_1=V_3\), with no topological
hypothesis. Replacing the final right-hand side by \(U_2\cap U_3\)
would create a different system. Nothing in the drawing supports that replacement \cite[scan~17]{GrothCote71}.

The separate closed-curve criterion on the same leaf must also be
read independently of a reconstruction. The relation in part~(b) is read as membership, \(U\in\mathcal C\), rather than as a subset sign. The page has \(V=\overline U\setminus U\) and the displayed inequality \(U\ne E\setminus C\); neither expression is repaired here.
The words on the page are not replaced by the formula that a Jordan-region argument would lead one to expect.

There is an elementary, unambiguous distinction behind the boundary
warning. For every open subset \(U\) of a topological space \(E\),
\[
 \overline U\setminus U=\partial_E U,\qquad
 E\setminus\overline U=\operatorname{Int}_E(E\setminus U).
\]
The first equality is the definition
\(\partial_E U=\overline U\setminus\operatorname{Int}_E U\)
with \(\operatorname{Int}_E U=U\). For the second, a point is outside
\(\overline U\) exactly when it has an open neighborhood disjoint
from \(U\); that is exactly membership in the indicated interior.
For the open unit disk in \(\mathbb R^2\), the first set is the unit
circle and the second is \(\{x:\lVert x\rVert>1\}\).
They are nonempty and disjoint, hence cannot denote the same exterior
region. This is a counterexample to identifying the two expressions,
not a counterexample to the polygonal Jordan theorem or a reconstructed
version of the whole handwritten criterion.

The exact complementary-open-set statement is proved in
Theorem~\ref{rop:thm-regular-local-closed}; the common-arc polygon
formulas are proved in Theorem~\ref{thm:polygon-common-arc-gluing}.
Neither theorem selects a silent emendation of the present leaf.

\chapter{Gluing polygonal regions and good vertices}
\label{ch:polygonal-gluing-good-vertices}

The common-arc proposition appears on cote~71, scan~19; the memoir
beginning at scan~21 announces three good vertices, two with
interior triangles.  Its byline reads Carlos C./E.
Contou-/Coutou-Carr\`ere, with both uncertainties retained
\cite{Cote71JordanArc,ContouCoutouCarrere1976JordanMemoir}.
The arguments below reconstruct the mathematics in our own terms.
We give references by scan number, including separate references for
the interleaves of uncertain authorship \citep{IVJordanInterleaves}.
The definition on scan~23 excludes other vertices only from the
open neighbor triangle and requires a nonflat corner.
The standard two-ear theorem is due to Meisters, and the
exterior-pocket argument appears in Toussaint's one-mouth theorem
\cite{Meisters1975,Toussaint1991}.
The proofs below give the exact set formulas and handle collinear
boundary subdivisions under the stated open-triangle convention.

\section{Conventions and admitted elementary input}

A simple polygonal curve is the image of an injective continuous map
from a circle to \(\mathbb R^2\), presented by finitely many nonzero
straight edges in cyclic order.  Different vertices are distinct,
apart from the repeated endpoint used to write the cycle.
Consecutive edges may be collinear.  Write
\[
 D(C)=\operatorname{Int}C,\qquad
 E(C)=\operatorname{Ext}C,\qquad
 P(C)=D(C)\cup C=\overline{D(C)}.
\]
The polygonal Jordan theorem says that \(D(C)\) and \(E(C)\) are
the two components of \(\mathbb R^2\setminus C\), with \(D(C)\)
bounded, \(E(C)\) unbounded, and common boundary \(C\).
The parity of a generic ray's transverse intersections with \(C\)
is one on \(D(C)\) and zero on \(E(C)\).
A ray is generic here if it misses the finitely many vertices and
is not parallel to any edge; one can choose such a ray from any
point outside \(C\), after excluding finitely many directions.
The ray statement is the parity form of the same Jordan theorem.

The other admitted input is the frugal triangulation theorem:
a simple polygon with no collinear consecutive edges has a finite
triangulation of \(P(C)\), with disjoint triangle interiors and
face-to-face intersections, whose vertices are exactly the polygon
vertices.  Every nonboundary edge is an interior diagonal: its
endpoints are polygon vertices and its open segment lies in
\(D(C)\).  Nonconsecutive collinear vertices are allowed.
The definitions in \cite{Erickson2023SimplePolygons} remove consecutive collinearity, and the
triangulation argument requires distinct horizontal coordinates
after a rotation, not general position of all triples.
We reduce consecutive collinearity explicitly below.

\section{Deleting the interior of a common arc}

\begin{theorem}[Exact common-arc classification]
\label{thm:polygon-common-arc-gluing}
Let \(C_1,C_2\) be simple polygonal curves and suppose
\(C_1\cap C_2=A\), where \(A\) is a nondegenerate closed arc,
with different endpoints \(a,b\).  Put
\[
 A^\circ=A\setminus\{a,b\},\qquad
 B_i=\overline{C_i\setminus A},\qquad
 C_3=B_1\cup B_2=(C_1\cup C_2)\setminus A^\circ.
\]
Then \(C_3\) is a simple polygonal curve.  Exactly one of the
following occurs, where \(D_i=D(C_i)\), \(E_i=E(C_i)\), and
\(P_i=P(C_i)\).

\emph{Adjacent case:}
\[
 B_1\setminus\{a,b\}\subset E_2,\qquad
 B_2\setminus\{a,b\}\subset E_1,
 \qquad D_1\cap D_2=\varnothing,
\]
and the exact open and closed region formulas are
\[
 D_3=D_1\cup D_2\cup A^\circ,
 \qquad E_3=E_1\cap E_2,
 \qquad P_3=P_1\cup P_2.
\]

\emph{Nested case:} after a unique choice of the larger index,
say \(D_2\subsetneq D_1\), one has
\[
 B_1\setminus\{a,b\}\subset E_2,
 \qquad B_2\setminus\{a,b\}\subset D_1,
\]
and
\[
 \begin{split}
 D_3&=D_1\cap E_2=D_1\setminus P_2,\\
 E_3&=E_1\cup D_2\cup A^\circ,\\
 P_3&=\overline{D_1\setminus P_2}
      =(P_1\setminus D_2)\setminus A^\circ.
 \end{split}
\]
The formula with indices exchanged covers the other nesting order.
In both cases \(a,b\in C_3\); every point of \(A^\circ\) is
interior to \(C_3\) in the adjacent case and exterior in the
nested case.  At a regular point of the shared arc, the original
interiors occupy opposite sides in the adjacent case and the same
side in the nested case.
\end{theorem}

\begin{proof}
The complement of the interior of a proper closed arc in a circle
is its other closed endpoint-to-endpoint arc.  Consequently each
\(B_i\) is an embedded polygonal \(a\)-to-\(b\) arc,
\(B_i\cap A=\{a,b\}\), and
\(B_1\cap B_2=\{a,b\}\).  Traverse \(B_1\) and then \(B_2\)
in the reverse direction.  The resulting continuous map from a
circle is injective: the only repetitions are the identified
endpoints.  Since its domain is compact and the plane is Hausdorff,
it is a homeomorphism onto \(C_3\).  Subdividing edges at \(a,b\)
if necessary shows that it is polygonal.  This establishes the
new Jordan curve without assuming any region formula.

For a point outside \(C_1\cup C_2\), choose a ray generic for all
three curves simultaneously.  The segments in the interior of
\(A\) occur twice in \(C_1+C_2\) and do not occur in \(C_3\);
the other segments occur once.  Intersection counts therefore give
the exact identity modulo two
\begin{equation}
 \mathbf1_{D_3}(x)=
 \mathbf1_{D_1}(x)+\mathbf1_{D_2}(x)\pmod2.
 \label{eq:polygon-common-arc-parity}
\end{equation}
Subdivision does not change this count, and the ray misses all
endpoints and polygon vertices.

The connected set \(A^\circ\) is disjoint from \(C_3\).
It lies entirely in \(D_3\) or entirely in \(E_3\).

First suppose \(A^\circ\subset D_3\).
The connected set \(E_3\) then avoids all of \(C_1\cup C_2\):
it avoids \(B_1\cup B_2=C_3\), avoids \(A^\circ\), and avoids
the endpoints.  Its membership in each \(D_i\) or \(E_i\) is
constant.  A point sufficiently far away belongs to \(E_3\)
and to both \(E_i\), so \(E_3\subset E_1\cap E_2\).
Conversely, a point of \(E_1\cap E_2\) avoids \(C_3\), and
\eqref{eq:polygon-common-arc-parity} puts it in \(E_3\).
Thus \(E_3=E_1\cap E_2\).

For any \(x\in B_2\setminus\{a,b\}\), one has \(x\notin C_1\).
It cannot belong to \(D_1\): a small neighborhood within \(D_1\)
would contain points of \(E_3\), because every point of \(C_3\)
is on its exterior boundary, contradicting \(E_3\subset E_1\).
Hence \(B_2\setminus\{a,b\}\subset E_1\).  Interchanging the
indices proves the other arc inclusion.  It follows that each
\(D_i\) is disjoint from \(C_3\); it also misses \(E_3\), so
\(D_i\subset D_3\).  A point of \(D_1\cap D_2\) would then
belong to \(D_3\), contrary to the parity identity, so that
intersection is empty.
Every point of \(D_3\setminus A^\circ\) avoids \(C_1\cup C_2\),
and the parity identity places it in exactly one of \(D_1,D_2\).
This proves the formula for \(D_3\).  Adding \(C_3=B_1\cup B_2\)
adds both endpoints and all other original boundary points, giving
\(P_3=P_1\cup P_2\).

Now suppose \(A^\circ\subset E_3\).
The connected set \(D_3\) avoids \(C_1\cup C_2\), so the pair
\((\mathbf1_{D_1},\mathbf1_{D_2})\) is constant there.
Its parity is one.  Exchange the indices if necessary so that
\(D_3\subset D_1\cap E_2\).
For \(x\in B_1\setminus\{a,b\}\), the point is not on \(C_2\).
Every neighborhood meets \(D_3\subset E_2\); since membership
in \(D_2\) or \(E_2\) is locally constant away from \(C_2\),
one has \(x\in E_2\).  The same argument for
\(x\in B_2\setminus\{a,b\}\) gives \(x\in D_1\).

The connected set \(D_2\) avoids \(C_1\): it avoids \(A\subset C_2\)
and avoids the other arc, which lies in \(E_2\).
It meets \(D_1\), since a sufficiently small neighborhood of a
point of \(B_2\setminus\{a,b\}\) lies in \(D_1\) and meets
\(D_2\).  Therefore \(D_2\subset D_1\).
The inclusion is strict, since the nonempty set \(D_3\) lies in
\(D_1\cap E_2\).  Every point of \(D_1\cap E_2\) avoids the
three curves and has parity one, proving
\(D_3=D_1\cap E_2=D_1\setminus P_2\).

The sets \(E_1,D_2,A^\circ\) all avoid \(C_3\) and belong to
\(E_3\), by parity for the first two and by assumption for the
last.  Conversely, a point of \(E_3\setminus A^\circ\) avoids
\(C_1\cup C_2\); its two indicator values agree, so it lies in
\(E_1\) if both are zero and in \(D_2\) if both are one.
This proves the formula for \(E_3\).  Finally,
\[
 P_1=(D_1\setminus P_2)\ \dot\cup\ D_2\ \dot\cup\
      (B_2\setminus\{a,b\})\ \dot\cup\ C_1,
\]
where the dotted unions are disjoint.  Deleting \(D_2\) and
\(A^\circ\) leaves precisely \(D_3\cup B_1\cup B_2=P_3\).
The other closed formula is \(P_3=\overline{D_3}\), supplied by
the Jordan theorem.

The two cases are exhaustive and disjoint because they give
opposite locations for \(A^\circ\).  At an interior point of
a straight subsegment of \(A\), take a disk meeting no other
edges.  Each original interior occupies one open half-disk.
The disjointness of the interiors in the first case forces
opposite halves; their inclusion in the second forces the same
half.  The endpoints remain on \(C_3\) throughout.
\end{proof}

\paragraph{Decisive boundary controls.}
Two unit squares lying on opposite sides of a common whole edge
illustrate the adjacent case.  Their common open edge is inside
the new rectangle and belongs to \(D_3\setminus(D_1\cup D_2)\).
Deleting the endpoints along with that edge leaves two nonclosed
arcs and is not a Jordan curve.
For the nested case take the outer triangle with vertices
\((-2,0),(2,0),(0,3)\) and the inner triangle with vertices
\((-1,0),(1,0),(0,1)\).  Their common arc is the base segment
\([-1,1]\times\{0\}\).  Its midpoint is exterior to the new
curve, whereas the inner apex \((0,1)\) belongs to its boundary.
Thus neither \(P_1\setminus P_2\) nor \(P_1\setminus D_2\)
alone is the new closed region.  If the intersection hypothesis
is weakened to a single point, two squares meeting only at a
corner have a union of boundaries with a cut point; it is not
a Jordan curve.  Nondegeneracy and the exact arc hypothesis
therefore have genuine content.

\section{Collinearity and two interior triangles}

For a vertex \(v_i\) of a polygon \(C\), write
\[
 T_i=\operatorname{conv}(v_{i-1},v_i,v_{i+1}).
\]
The vertex is \emph{nonflat} if these three points are not collinear.
For a nonflat vertex, \(T_i^\circ\) denotes its ordinary open
two-dimensional triangle.  It is \emph{good} if no other polygon
vertex belongs to \(T_i^\circ\).  Other vertices on its boundary
are explicitly permitted.  We call the triangle interior when
\(T_i^\circ\subset D(C)\), equivalently
\(T_i\subset P(C)\); the equivalence uses
\(\operatorname{int}P(C)=D(C)\) and
\(T_i=\overline{T_i^\circ}\).

\begin{lemma}[Removing and restoring flat vertices]
\label{lem:polygon-flat-vertex-reduction}
There is a reduced cyclic vertex list for the same curve with
no collinear consecutive edges.  Its vertices are precisely the
nonflat vertices of the original list.  If a reduced vertex has
an interior or exterior open neighbor triangle, its original
neighbor triangle has the same property and is nondegenerate.
\end{lemma}

\begin{proof}
If three consecutive vertices \(a,v,b\) are collinear, then
\(v\) lies strictly between \(a\) and \(b\).  Otherwise the
nonzero segments \([a,v]\) and \([v,b]\) overlap beyond \(v\),
contradicting injectivity of the polygonal circle.
Replacing these two edges by \([a,b]\) does not change the curve.
Coalesce every maximal straight chain.  The process stops with
at least three vertices, since a circle cannot embed in a line:
a compact connected subset of a line is an interval, not a circle.
At a remaining corner, removing a flat neighbor only extends the
same incoming or outgoing ray.  Thus an originally nonflat corner
never becomes flat, and the stated vertex identification follows.

Let \(A,v,B\) be the reduced neighbors and let \(a,b\) be the
original immediate neighbors of \(v\).  There are
\(\alpha,\beta\in(0,1]\) such that
\[
 a=(1-\alpha)v+\alpha A,\qquad
 b=(1-\beta)v+\beta B.
\]
The determinant of the two new direction vectors is
\(\alpha\beta\det(A-v,B-v)\ne0\).
For a point in the small open triangle, its positive barycentric
coefficients at \(a,v,b\) become positive coefficients at
\(A,v,B\): the two extreme coefficients are multiplied by
\(\alpha,\beta\), while the coefficient at \(v\) remains positive.
Hence
\[
 \operatorname{conv}(a,v,b)^\circ
       \subset \operatorname{conv}(A,v,B)^\circ.
\]
An interior or exterior containment is preserved by this inclusion.
Every polygon vertex lies on \(C\), so either containment also
proves that the restored vertex is good.
\end{proof}

\begin{lemma}[Two nonadjacent interior corners]
\label{lem:polygon-two-interior-corners}
A reduced simple polygon with at least four vertices has two
nonadjacent vertices whose neighbor triangles have open interiors
in \(D(C)\).  A triangle has all three such vertices.  Therefore
every simple polygon, allowing flat vertices, has at least two
distinct nonflat good vertices with interior triangles.
\end{lemma}

\begin{proof}
Take a frugal triangulation of the reduced polygon.
Its dual graph has one vertex per triangle and one edge for each
shared interior diagonal.  It is connected: points in two open
triangles can be joined in the connected open set \(D(C)\) by a
polygonal path that avoids the finite vertex set and crosses edges
transversely; the successive triangles give a dual path.

Every interior diagonal separates the polygon into the two
polygons made from that diagonal and its two boundary arcs.
Indeed those two polygonal curves share exactly that diagonal,
and the new curve obtained by deleting its open part is \(C\).
Since the diagonal's open part lies in \(D(C)\),
Theorem~\ref{thm:polygon-common-arc-gluing} places this
construction in its adjacent case.  Its region formula is exactly
the asserted separation.
Thus each dual edge is a bridge: triangles on opposite sides
cannot be joined across a different triangulation edge without
crossing the separating diagonal.  The connected finite dual
graph is a tree.

If the polygon has at least four reduced vertices, its
triangulation has at least two triangles.  A finite tree with
at least two vertices has at least two leaves; for example, the
endpoints of a longest simple path are leaves, since any further
neighbor would lengthen the path or create a cycle.
A leaf triangle has exactly one interior edge and two polygon
edges.  Its two boundary edges meet at a polygon vertex \(v\)
and are precisely that vertex's two consecutive edges.
The triangle is its nondegenerate neighbor triangle, with open
interior contained in \(D(C)\).

Two distinct leaf triangles cannot have adjacent tip vertices.
If their tips were adjacent, each leaf triangle would contain
the boundary edge joining them.  A boundary edge is incident to
exactly one triangle, so the two triangles would coincide.
That one triangle would then have three boundary edges, forcing
the whole reduced polygon to be a triangle, contrary to the
present case.  This proves nonadjacency.  If the reduced polygon
is already a triangle, all three choices are immediate.
Apply Lemma~\ref{lem:polygon-flat-vertex-reduction} to return to
the original neighboring vertices.
\end{proof}

\section{The exterior pocket, with its endpoint cases}

\begin{lemma}[An exterior good vertex of every nonconvex polygon]
\label{lem:polygon-exterior-pocket}
If \(P(C)\) is not convex, then the polygon has a nonflat vertex
whose open neighbor triangle lies in \(E(C)\).  This vertex is
good and is distinct from every vertex with an interior triangle.
\end{lemma}

\begin{proof}
Let \(H\) be the convex hull of all polygon vertices.
It is a two-dimensional compact convex polygon: the curve lies
in \(H\), and a simple closed curve cannot lie in a line.
Moreover \(P(C)\subset H\).  For any point outside \(H\), a
strict separating line gives a ray to infinity avoiding \(H\),
and hence avoiding \(C\); that point belongs to \(E(C)\).

There is a point of \(\partial H\) not on \(C\).
Otherwise \(\partial H\subset C\) would force equality: if the
inclusion of these two embedded circles were proper, deleting
a point of \(C\setminus\partial H\) would embed the compact
connected circle \(\partial H\) in an open interval.  A compact
connected subset of an interval is an interval, which is not a
circle.  Equality would give \(P(C)=H\), contrary to nonconvexity.
Every extreme vertex of \(H\) is a polygon vertex, so a missing
point lies in the relative interior of a hull edge.

Choose a connected open component of that hull edge minus \(C\),
and let its closure be the nondegenerate segment \(I=[a,b]\).
The hull edge has both endpoints on \(C\), so \(a,b\in C\)
and \(I\cap C=\{a,b\}\).
Both endpoints are polygon vertices.  Indeed, if an endpoint
lay inside a polygon edge, that edge would have to lie on the
supporting line: an edge crossing that line in its interior would
leave the supporting half-plane containing \(H\).
An interior point of an edge lying on the supporting line has a
whole line neighborhood in \(C\), so cannot end the missing
component.  This proves the endpoint assertion even in the
presence of flat vertices on a hull edge.

Let \(A_1,A_2\) be the two closed polygonal \(a\)-to-\(b\)
arcs of \(C\), and form \(J_i=I\cup A_i\).
Each is a simple polygon, their intersection is exactly \(I\),
and deleting \(I^\circ\) from their union gives \(C\).
Their bounded regions lie in \(H\), by the same separation
argument just used.  Near any point of \(I^\circ\), they
therefore occupy the same side of its supporting line.
Theorem~\ref{thm:polygon-common-arc-gluing} makes this
the nested case.  Label the inner of these regions \(D(J_2)\).
Its nested exterior formula gives
\[
 D(J_2)\subset E(C).
\]
Thus \(J_2\) bounds a nonempty exterior pocket, with one boundary
edge \([a,b]\) and its other boundary arc contained in the
original polygon.

Reduce the pocket's flat vertices and apply
Lemma~\ref{lem:polygon-two-interior-corners} to it.
There is an interior corner of this reduced pocket different
from \(a,b\).  To check every case, if the reduced pocket is
a triangle it has three such corners, so one is different from
those two points.  If it has at least four vertices and both
\(a,b\) survive reduction, they are adjacent, since the bridge
\([a,b]\) contains no other original polygon vertex.  The two
nonadjacent interior corners cannot both be \(a,b\).
If one or both endpoints are removed as flat, at most one
excluded endpoint remains, and the conclusion is again immediate.

Let \(v\ne a,b\) be this pocket corner.
Its immediate neighbors in the unreduced pocket are exactly its
immediate neighbors in the original polygon, since it lies in
the interior of the retained polygonal arc.  Reducing the pocket
only extends those two incident rays.  The barycentric inclusion
from Lemma~\ref{lem:polygon-flat-vertex-reduction} therefore shows
that the original neighbor triangle is nondegenerate and has
open interior in \(D(J_2)\subset E(C)\).
This proves goodness, because every original vertex is on \(C\).
Such a vertex cannot also have its open triangle in \(D(C)\):
the open triangle is nonempty and the two regions are disjoint.
\end{proof}

\begin{theorem}[Three nonflat good vertices]
\label{thm:polygon-three-good-vertices}
Every simple polygon with nonzero edges has at least three
distinct nonflat good vertices.  At least two have interior
neighbor triangles.  Consecutive collinear vertices are allowed,
and other vertices on the boundary of a neighbor triangle do
not disqualify it.  Both numerical lower bounds are sharp.
\end{theorem}

\begin{proof}
If \(P(C)\) is convex, its reduced polygon has at least three
corners.  At each such corner, the closed neighbor triangle lies
in the convex region and is nondegenerate.  Its open triangle
lies in \(D(C)\), since it is an open subset of \(P(C)\).
Every vertex belongs to the boundary, so each corner is good.
Restore the original neighbors by the flat-removal lemma.

If \(P(C)\) is nonconvex, the two-interior-corners lemma gives
two distinct nonflat interior good vertices, and the exterior
pocket lemma gives a third, distinct from both.  This establishes
the stated bounds in every case.

For sharpness take the concave quadrilateral in cyclic order
\[
 A=(0,0),\quad B=(3,0),\quad C=(1,1),\quad D=(0,3).
\]
All four vertices are nonflat.  The neighbor triangle at \(A\)
is \(\operatorname{conv}(D,A,B)\), whose open interior contains
\(C\), because \(C\) has positive coordinates and
\(C_x+C_y=2<3\); thus \(A\) is not good.
The triangles at \(B\) and \(D\) are the two triangles
\(ABC\) and \(ACD\), which have open interiors in the polygon
and no other vertices there.  The triangle at \(C\) is \(BCD\);
its open interior is the removed triangular notch and lies in
the exterior.  It is good.  Hence there are exactly three good
vertices and exactly two with interior triangles.
\end{proof}

\paragraph{Further boundary controls.}
Subdividing all four edges of a rectangle introduces arbitrarily
many flat vertices but leaves exactly four nonflat corners.
The proof counts the corners and transfers their triangles; it
does not count the vacuous open interiors of degenerate triangles.
Boundary vertices really are allowed in the definition.  For the
simple pentagon
\[
 (0,0),(2,0),(2,2),(1,1),(0,2),
\]
the corner \((2,0)\) has neighbor triangle with vertices
\((0,0),(2,0),(2,2)\), whose open interior is in the polygon,
while the different polygon vertex \((1,1)\) lies on its diagonal
boundary.  This corner is good under the stated convention and
would be incorrectly discarded by a closed-triangle emptiness test.
Finally, a convex polygon has no exterior open neighbor triangle:
the exterior-pocket conclusion deliberately assumes nonconvexity.

\paragraph{The triangle boundary and the memoir's descent.}
\label{poly:sf-source-scope}

The good-vertex definition on cote~71, scan~23, requires noncollinearity
and emptiness only of the open neighbor triangle.  Replacing it by
closed-triangle emptiness would strengthen the statement improperly.
Lemma~\ref{lem:polygon-flat-vertex-reduction} gives the precise
reduction and restoration needed when consecutive edges are collinear.

The common-arc formulas on scan~19 need no mathematical amendment.
For nested regions the new closed region is
\((P_1\setminus D_2)\setminus A^\circ\), where \(D_2\subset D_1\);
the inner remaining arc belongs to the new boundary, whereas the
open shared arc does not belong to the new closed region.

The last memoir leaves, scans~47--48, contain the descent used for
two interior corners and its exterior analogue, together with
marginal objections. The theorem is proved
by the complete argument in Chapter~\ref{ch:polygonal-gluing-good-vertices}.
\section{Complementary arcs and the local Jordan convention}
\label{sec:polygon-neighborhoods-convexity}

The memoir's finite-cover argument and its supporting-line arguments
provide the methods for this section
\cite[author folios~II--VI, scans~23, 25, 27, 29 and~31]{ContouCoutouCarrere1976JordanMemoir}.
The intervening correction at scan~22 distinguishes an unordered pair
of arcs from an ordered pair. We make that distinction explicit, then
prove the neighborhood and convexity assertions with the hypotheses
needed by their arguments. The notation for simple polygons, nonflat
vertices and open neighbor triangles is that of
Chapter~\ref{ch:polygonal-gluing-good-vertices}.

\begin{proposition}[The unordered complementary arcs]
\label{prop:polygon-complementary-arcs}
For distinct points \(a,b\) of a simple closed polygonal curve \(C\), there
is a unique unordered pair \(\{A,B\}\) of closed polygonal arcs such
that
\[
 A\cap B=\{a,b\},\qquad A\cup B=C,
\]
and both arcs have endpoints \(a,b\). An ordered pair is not determined
by the curve and the two named points. If an orientation of \(C\) is
specified, the arc traversed from \(a\) to \(b\) in that orientation
provides an order; reversing the orientation reverses it.
\end{proposition}

\begin{proof}
Pull back along a homeomorphism from a circle to \(C\). Removing the
two preimages leaves exactly two open arcs, and the images of their
closures have the stated properties. Conversely, the interior of any
closed \(a\)-to-\(b\) arc in such a pair must be one of those two
components: after deleting the endpoints it is connected, and the
other arc is its complement in the punctured circle. Thus the
unordered pair is unique. Splitting the finite edge list at \(a,b\)
shows that its arcs are polygonal, even when either endpoint lies
inside an edge. A homeomorphism of the circle fixing the two points
and interchanging the two open arcs shows why the unoriented data
cannot distinguish a first arc. The orientation convention has the
two stated orders and no further choice.
\end{proof}

\begin{definition}[Local sides and visibility]
\label{def:polygon-jordan-visibility}
A \emph{J-polygon} is a simple closed polygonal curve \(C\) with the
disjoint decomposition
\[
 \mathbb R^2\setminus C=D\amalg E
\]
into two nonempty connected open sets, where \(D\) is bounded and
\(E\) is unbounded, and with the following local condition.
For every \(p\in C\), sufficiently small open disks \(B\) centered
at \(p\) meet only the incident polygon edges, and
\(B\cap D\), \(B\cap E\) are the two nonempty connected local
sectors. Write \(D=\operatorname{Int}C\) and
\(E=\operatorname{Ext}C\).
A vertex is \emph{good} when it is nonflat and the open triangle
formed with its two neighboring vertices contains no other polygon
vertex. Vertices on that triangle's boundary are allowed.
For a subset \(F\subset\mathbb R^2\), a point \(y\) is
\emph{\(F\)-visible from \(x\)} if \((x,y)\subset F\), where
\((x,y)\) is the open segment. The endpoints need not belong to
\(F\). For a J-polygon, interior and exterior visibility use
\(F=D\) and \(F=E\), respectively.
\end{definition}

The small-disk condition is the source's local two-sector condition,
with its nonempty pieces specified. At an edge point the pieces are
half-disks; at a nonflat vertex they are angular sectors. Consecutive
straight edges again give half-disks. Immediate reversal of an edge
would violate the assumed simplicity. The following argument uses this
local condition; it does not supply an independent proof of the Jordan
theorem for every simple polygon.

\section{Small neighborhoods on both sides}

\begin{theorem}[Connected side neighborhoods of a compact connected set]
\label{thm:polygon-two-sided-neighborhoods}
Let \(C\) be a J-polygon, with regions \(D,E\), and let
\(K\subset C\) be nonempty, compact and connected. For every open
set \(W\) containing \(K\), there is an open connected set \(O\)
with
\[
 K\subset O\subset W
\]
such that \(O\cap D\) and \(O\cap E\) are nonempty and connected.
They are exactly the two connected components of \(O\setminus C\).
In particular, closed subarcs have a fundamental system of such open
neighborhoods. The assertion includes a single point and the whole
curve as choices of \(K\).
\end{theorem}

\begin{proof}
For each \(p\in K\), choose a disk \(B_p\subset W\) satisfying
the local condition. Compactness gives a finite subcover
\(B_1,\ldots,B_m\) of \(K\); each disk is centered at a point of
\(K\), so each meets it. Form a graph on these disks by joining
\(i,j\) when \(B_i\cap B_j\cap K\ne\varnothing\).
This graph is connected. Otherwise the unions of \(B_i\cap K\)
over two nonempty unions of graph components would be disjoint,
nonempty, relatively open subsets whose union is \(K\), contrary
to connectedness.

For an edge \(i,j\), their intersection is an open neighborhood of
some \(p\in K\). It contains a smaller disk about \(p\) and
therefore meets both \(D\) and \(E\). The sets \(B_i\cap D\)
are connected and nonempty, and their intersection graph contains the
connected graph just constructed. Their union is connected: along a
spanning tree, add one connected set at a time, each meeting the
previous union. The same proof applies to \(B_i\cap E\).
The disks themselves also have a connected intersection graph.
Hence \(O=\bigcup_i B_i\) has all the required properties.
Finally \(O\setminus C=(O\cap D)\amalg(O\cap E)\), and these
two nonempty sets are relatively open as well as connected. They are
therefore its two components. Choosing arbitrary \(W\), rather than
only neighborhoods of the whole curve, proves the stated fundamental-
system assertion.
\end{proof}

\paragraph{Why connectedness of the prescribed set matters.}
Take two distinct boundary points of a square and two disjoint small
disks around them. Their union is a neighborhood \(W\) of the
two-point set. Every open \(O\) containing both points and contained in
\(W\) meets the interior in each disk, so \(O\cap D\) is
disconnected. The conclusion therefore cannot cover arbitrary
nonempty compact subsets with the same neighborhood quantifier.

\paragraph{The polygonal-path observation on the source page.}
Every connected open subset \(U\subset\mathbb R^2\) is polygonally
path connected. Fix \(x\in U\), and partition \(U\) into
classes under reachability by finite polygonal paths in \(U\).
Every class is open, because a sufficiently small disk about each
point is convex and contained in \(U\). Thus a class and its
complement are open, and connectedness leaves one class.
For distinct endpoints, subdivide a resulting finite path at all
segment intersections and endpoints of overlaps. Its finite embedded
graph has a simple path joining the endpoints, giving an embedded
polygonal arc. This proves the bottom annotation on scan~25; the
neighborhood proof above needs only the finite connected-union argument.

\section{A finite convex hull and its visible boundary}

\begin{theorem}[The reduced boundary of a finite planar hull]
\label{thm:polygon-finite-convex-hull}
Let \(A\subset\mathbb R^2\) be finite and contain three
noncollinear points. Then \(H=\operatorname{conv}(A)\) is compact
with nonempty interior. Its boundary has a unique simple polygon
structure with no flat vertices, up to cyclic starting point and
reversal. Its vertices are exactly the extreme points of \(H\),
are members of \(A\), and its edge lines support \(H\).
For every \(x\notin H\), there is a nonvertex boundary point
\(y\in\partial H\) such that
\[
 (x,y)\subset\mathbb R^2\setminus H.
\]
The canonical irredundant edge-supporting half-planes determine the
hull; an arbitrary redundant half-plane presentation need not be unique.
\end{theorem}

\begin{proof}
The coefficient simplex on the finite set \(A\) is compact, and
its convex-combination map has image \(H\), proving compactness.
A triangle from three noncollinear members gives nonempty interior.
An extreme point belongs to \(A\): a convex combination involving
two distinct contributing points would express it as a nontrivial
convex combination and contradict extremality.

For a nonzero vector \(n\), the exposed face is
\[
 H\cap\{z:n\cdot z=h_A(n)\}
 =\operatorname{conv}\{a\in A:n\cdot a=h_A(n)\},\qquad
 h_A(n)=\max_{a\in A}n\cdot a.
\]
Equality follows because a convex combination reaches the maximum
only when each positively weighted term does. In a supporting line
this face is a point, or the segment between the two outermost
maximizing members of \(A\).

Every \(p\in\partial H\) has a supporting line. Choose
\(x_j\notin H\) with \(x_j\to p\), and let \(p_j\in H\)
minimize distance to \(x_j\). For \(y\in H\), the minimum of
\(\lVert x_j-p_j-t(y-p_j)\rVert^2\) on \(0\le t\le1\)
is at \(t=0\); its right derivative gives
\((x_j-p_j)\cdot(y-p_j)\le0\).
Also \(\lVert x_j-p_j\rVert\le\lVert x_j-p\rVert\), hence
\(p_j\to p\). A convergent subsequence of the normalized vectors
\((x_j-p_j)/\lVert x_j-p_j\rVert\) gives a unit vector \(n\)
with \(n\cdot(y-p)\le0\) for every \(y\in H\).
This is the desired supporting line.

Thus the boundary consists of finitely many supporting segments and
points. Every nondegenerate face lies on a line through a pair from
\(A\), and every singleton face is an extreme point in \(A\).
To see its global topology, choose \(o\in\operatorname{Int}H\)
and radii \(r,R>0\) such that
\(B(o,r)\subset H\subset B(o,R)\). For \(v\in\mathbb R^2\),
let
\[
 \mu(v)=\inf\{t>0:v\in t(H-o)\}.
\]
Convexity gives positive homogeneity and subadditivity: if
\(v\in a(H-o)\) and \(w\in b(H-o)\), then
\((v+w)/(a+b)\) is their indicated convex combination in \(H-o\).
Moreover
\[
 \frac{\lVert v\rVert}{R}\le\mu(v)\le
 \frac{\lVert v\rVert}{r},\qquad
 |\mu(v)-\mu(w)|\le\frac{\lVert v-w\rVert}{r}.
\]
The last inequality follows by applying subadditivity in both orders.
Each ray from \(o\) meets \(H\) in a closed interval from zero
to its last point, and \(\mu\) equals one precisely at that last
point. The map
\[
 S^1\longrightarrow\partial H,\qquad
 u\longmapsto o+\frac{u}{\mu(u)}
\]
is consequently a continuous bijection with inverse
\(p\mapsto(p-o)/\lVert p-o\rVert\). It is a homeomorphism.
Let \(F\) be the union of the finitely many nondegenerate supporting
faces. This union is closed, and \(\partial H\setminus F\subset A\).
If a boundary point were outside \(F\), a sufficiently small disk
would miss \(F\) and all other points of \(A\), making it an isolated
boundary point. The circle topology excludes this, so
\(\partial H=F\).
Distinct supporting segments meet only at common endpoints. Indeed,
a supporting equality at a relative-interior point of another segment
forces both its endpoints onto that same supporting line; the two
whole exposed faces would then coincide. Their relative interiors
are consequently the connected components of \(\partial H\) after
the finite set of their endpoints has been removed.
The finite supporting segments therefore form a simple boundary
polygon. Coalescing consecutive collinear segments removes its flat
vertices. Its remaining vertices are extreme: two nonparallel
supporting edge lines meet there, so a convex combination attaining
both supporting equalities must be concentrated at their intersection.
Conversely a point inside a straight boundary segment is not extreme.
This proves the vertex description, the supporting-line statement and
uniqueness of the reduced polygon.

The hull is the intersection of the closed half-planes of these edges.
For a point \(x\notin H\), the segment from the fixed interior
point \(o\) to \(x\) leaves \(H\) at a boundary point \(p\).
Choose any boundary edge containing \(p\), with inequality
\(\ell\le c\). Since \(\ell(o)<c=\ell(p)\) and \(x\) lies
farther on the same ray, one has \(\ell(x)>c\). Thus at least one
edge inequality excludes every exterior point.
Each edge
inequality is irredundant: at an interior point of that edge, a sufficiently
small step in its outward normal direction still satisfies all other
edge inequalities and violates this one. Thus this edge family is
canonical, whereas extra inequalities can be redundant.

Finally choose \(z\in\operatorname{Int}H\) avoiding the finitely
many lines through \(x\) and a boundary vertex. Such a choice exists
because a nonempty open disk cannot be covered by finitely many lines.
The segment from \(x\) to \(z\) has a first point \(y\) in
\(H\), by compactness. It is a boundary point and cannot be a vertex
by the choice of \(z\). Every point of \((x,y)\) is outside \(H\),
which proves the visibility assertion.
\end{proof}

\paragraph{The hull hypotheses and the supporting family.}
For a collinear finite set, the hull has no two-dimensional interior
and its boundary is not a simple closed polygon. For an infinite set,
the unit circle has the closed unit disk as its convex hull, whose
boundary has no finite polygonal presentation. These examples show
why the two hypotheses cannot simply be omitted. The extra inequality
\(x+y\le2\) for the unit square is a separate control on the word
``unique'': it changes a half-plane presentation, but not the hull or
its canonical edge family.

\section{Visibility and convex polygons}

\begin{lemma}[A visible chord forces a supporting line]
\label{lem:polygon-visible-supporting-line}
Let \(C\subset\mathbb R^2\) be convex, let \(s\ne s'\) with
\([s,s']\subset C\), and let \(y\in(s,s')\).
Suppose that \(x\notin C\) is off the line \(L\) through
\(s,s'\) and that \((x,y)\subset\mathbb R^2\setminus C\).
Then \(C\) lies in the closed half-plane opposite \(x\) bounded
by \(L\), and every point of \(L\) is
\((\mathbb R^2\setminus C)\)-visible from \(x\).
No closedness, compactness or nonempty-interior hypothesis is needed
for this particular implication.
\end{lemma}

\begin{proof}
Take an affine height \(h\) vanishing on \(L\), with \(h(x)=a>0\).
If \(z\in C\) had \(h(z)=b>0\), put
\[
 p_t=y+t(x-y),\quad \lambda_t=\frac{ta}{b},\quad
 u_t=\frac{p_t-\lambda_t z}{1-\lambda_t}.
\]
Then \(h(u_t)=0\) and \(u_t\to y\). For sufficiently small
\(t>0\), one has \(0<\lambda_t<1\) and \(u_t\in(s,s')\).
Convexity would give
\(p_t=(1-\lambda_t)u_t+\lambda_t z\in C\), contradicting
\(p_t\in(x,y)\). Hence \(C\subset\{h\le0\}\).
For \(v\in L\), every point \((1-t)x+tv\), \(0<t<1\),
has height \((1-t)a>0\) and is outside \(C\). This proves the
whole-line visibility conclusion, including points of \(L\) outside
\(C\) itself.
\end{proof}

\paragraph{The endpoint qualification.}
The relative-interior hypothesis on \(y\) is essential.
Take \(C=[-1,1]^2\), \(s=y=(1,1)\), \(s'=(-1,-1)\) and
\(x=(2,1)\). The open segment \((x,y)\) is outside \(C\),
but the line through \(s,s'\) cuts its interior and does not support
it. Thus endpoint visibility cannot replace the asserted visibility
of an interior chord point.

\begin{corollary}[Convex polygonal boundaries]
\label{cor:convex-polygon-jordan-good}
The boundary of a finite planar convex hull with nonempty interior is
a J-polygon. Every nonflat vertex in any polygonal subdivision of
that boundary is good, and its open neighbor triangle lies in the
bounded region.
\end{corollary}

\begin{proof}
Use the boundary polygon of Theorem~\ref{thm:polygon-finite-convex-hull}.
Its bounded complementary region is \(\operatorname{Int}H\),
which is connected by convexity. The other region
\(\mathbb R^2\setminus H\) is connected: fix
\(o\in\operatorname{Int}H\), extend any exterior point radially
away from \(o\) to a circle containing \(H\) in its interior, and
join the endpoints on that circle. The outward radial segment stays
outside \(H\), since a farther point in \(H\) would, by convexity
with \(o\), place the original point in \(H\). For any two points,
one may choose the enclosing circle beyond both of them.
These two regions exhaust the complement and are nonempty and open.
Their small-disk intersections are the two angular sectors cut out
by the incident edges, or two half-disks at a flat subdivision point.
They give the required local condition.

At a nonflat vertex, the closed triangle of that vertex and its two
neighbors is nondegenerate and lies in \(H\) by convexity. Its open
triangle is an open subset of \(H\), hence lies in
\(\operatorname{Int}H\). Every polygon vertex is on the boundary,
so none lies in that open triangle. This is precisely goodness under
Definition~\ref{def:polygon-jordan-visibility}.
\end{proof}

\paragraph{The polygon and its vertex hull.}
\label{par:polygon-vertex-hull-reuse}
For any simple closed polygon \(C\), let \(S(C)\) be its finite
vertex set. Every edge is the convex hull of its endpoints, so
\(S(C)\subset C\subset\operatorname{conv}S(C)\). Taking convex
hulls in these inclusions gives the exact identity
\[
 \operatorname{conv}C=\operatorname{conv}S(C).
\]
The extreme vertices of this hull belong to \(S(C)\), by
Theorem~\ref{thm:polygon-finite-convex-hull}. If \(C\) is a convex
polygonal boundary, Corollary~\ref{cor:convex-polygon-jordan-good}
identifies its connected interior and exterior and proves that every
nonflat vertex is good. These are the full convexity assertions on
scan~31, applied here without another formal statement or repeated
proof \cite[author folio~VI, scan~31]{ContouCoutouCarrere1976JordanMemoir}.

\begin{proposition}[A larger sector in the unbounded region]
\label{prop:polygon-unbounded-large-sector}
Every simple closed polygonal curve has a nonflat vertex such that,
in a sufficiently small disk about it, its larger complementary
angular sector has angle greater than \(\pi\) and lies in the
unbounded component of the complement.
\end{proposition}

\begin{proof}
Choose a linear functional taking distinct values on the finitely
many polygon vertices, and let \(v\) be its unique maximizing
vertex. Both neighboring vertices lie strictly below its supporting
level. The two incident rays therefore lie in one open half-plane.
They are distinct, because coinciding rays would make adjacent edges
overlap, contrary to simplicity. They enclose a sector of angle less
than \(\pi\) and a complementary sector of angle greater than
\(\pi\); in particular, \(v\) is nonflat.
Choose the disk small enough to avoid all nonincident edges.
The larger sector is connected and meets the ray from \(v\) in a
direction where the functional increases. With \(v\) omitted, that
ray reaches infinity without
meeting the polygon, since all its edges are at or below the maximum
level. The sector therefore lies in the unbounded complementary
component. There is only one unbounded component: outside any disk
containing the polygon, the complement contains a connected exterior
annulus, and every unbounded component meets that annulus.
\end{proof}

\paragraph{The remaining diagonal trial.}
The existence proposition settles the first geometric assertion on
scan~30. The subsequent two-case and maximum-distance trial retains
its cancellations, mixed delimiters and the repeated endpoint
\([s',s']\). These inscriptions do not specify a unique completed
claim about a maximizing vertex or a diagonal. We do not replace them
by an inferred clean statement. The proved triangulation and
interior-corner results earlier in this chapter supply diagonal
information under their own hypotheses, without certifying that
unfinished argument.
\section{Source readings for the neighborhood and convexity lemmas}
\label{sec:polygon-neighborhood-convexity-source}

\paragraph{The unordered arcs and local definitions.}
\label{sf:polygon-unordered-arc-correction}
Scan~22, archive page~21, is a correction interleaf between author
folios~I and~II. It replaces an ordered arc pair by its unordered set;
the right edge clips the last display. Proposition~\ref{prop:polygon-complementary-arcs}
proves exactly the unordered assertion, without supplying the clipped
notation. Scan~23, author folio~II, defines J-polygons by their two
global regions and local sectors, good vertices by nonflatness and
open-triangle emptiness, and visibility by an open segment in a
specified subset. The cancelled endpoint clause does not impose
membership of the endpoints in that subset
\cite[scan~22]{IVJordanInterleaves} \cite[scan~23]{ContouCoutouCarrere1976JordanMemoir}.

\paragraph{The reverse show-through.}
\label{top:case-polygon-show-through}
Scan~24 is a diagram-bearing recto. The faint writing near its bottom
is reversed show-through from the other face of a strip; it is not an
additional recto definition. It supplies no new mathematical assertion.

\paragraph{The cancelled neighborhood prefix.}
\label{top:case-cancelled-neighborhood-prefix}
Scan~26, archive page~25, has an upside-down three-line start to the
neighborhood lemma, cancelled by a diagonal. Its last words announce
a condition without giving it. The distinct superscript and the boxed mark are uncertain readings. The complete statement on
scan~25 does not turn this cancelled prefix into another complete
claim \cite[scans~24 and~26]{IVJordanInterleaves}.

\paragraph{The neighborhood variable.}
\label{sf:polygon-neighborhood-domain}
On scan~25, author folio~III, the statement concerns a chosen compact
arc, while the proof initially asks for a neighborhood of the whole
polygon. The marginal correction supplies the arc. This distinction
matters: cofinality among neighborhoods of the whole polygon does not
imply cofinality among neighborhoods of its subarc. A small neighborhood
of a proper arc can omit a point on the other arc.
Theorem~\ref{thm:polygon-two-sided-neighborhoods} starts from an
arbitrary neighborhood of its actual \(K\). Its connected-cover graph
is the memoir's finite-chain argument, with every overlap justified on
both sides. The proof also settles the bottom polygonal-path annotation.
The switched starred/unstarred arc notation is not normalized in the
source \cite[scan~25]{ContouCoutouCarrere1976JordanMemoir}.

\paragraph{The finite hull and its support lines.}
\label{sf:polygon-hull-halfplane-presentation}
Scan~27, author folio~IV, explicitly restricts the relevant convex sets
to finite planar convex hulls. Theorem~\ref{thm:polygon-finite-convex-hull}
retains that hypothesis. The boundary polygon with flat vertices removed
is unique, whereas an arbitrary supporting half-plane presentation is
not. For the unit square, adding \(x+y\le2\) to
\(0\le x\le1\), \(0\le y\le1\) gives a different presentation
of the same set. Canonical irredundant edge supports are the correct
unique family.
\phantomsection\label{sf:polygon-edge-open-halfplane}
An edge lies on its supporting line, not in the corresponding open
half-plane: the square's lower edge has \(y=0\), whereas its interior
has \(y>0\). These two local proof-wording corrections preserve the
hull and visibility conclusions \cite[scan~27]{ContouCoutouCarrere1976JordanMemoir}.

\paragraph{The visibility diagram.}
\label{top:case-visibility-diagram}
Scan~28, archive page~27, carries only the segment drawing with marked
points \(s,s',y,x\); it has no independent proposition or proof.

\paragraph{The visibility proof.}
\label{sf:polygon-visible-halfplane-scope}
On scan~29, author folio~V, the triangle argument of Lemma~V proves
Lemma~\ref{lem:polygon-visible-supporting-line}. The raised half-plane
insertion must attach to the intersection of the candidate segment with
\(C\), rather than to all of \(C\): the latter contains
\(y\in L\), so cannot lie in either open half-plane bounded by \(L\).
Also, two open half-planes omit their common boundary line and do not
partition the whole plane. These observations repair the logical scope
without altering the written inclusion mark or filling its parentheses
\cite[scan~28]{IVJordanInterleaves} \cite[scan~29]{ContouCoutouCarrere1976JordanMemoir}.

\paragraph{The convex J-polygon and the draft diagonal.}
\label{sf:polygon-enclosing-triangle}
Lemma~VI is stated on scan~29 and proved on scan~31, author folio~VI.
Its exterior connectedness proof works after choosing the auxiliary
triangle to contain the convex set in its interior. Merely naming a
triangle does not guarantee that its boundary avoids the set.
Corollary~\ref{cor:convex-polygon-jordan-good} gives the corresponding
explicit outward paths and verifies the nonflat good-vertex conclusion.
The later hull-vertex insertion is interpreted at its geometric scope;
its extra parentheses are not supplied from that interpretation
\cite[scan~31]{ContouCoutouCarrere1976JordanMemoir}.

\leavevmode\phantomsection\label{sf:polygon-unfinished-diagonal}
Scan~30 is an interposed draft and diagram sheet. Its revised lower
lemma specifies a nonflat vertex and a sector larger than a half-plane.
Proposition~\ref{prop:polygon-unbounded-large-sector} proves that
geometric core for a simple closed polygon. The subsequent two-case
and maximum-distance trial has cancellations, unresolved delimiters
and a literal repeated endpoint \([s',s']\). Its precise completed
statement remains unspecified; neither a replacement maximization
set nor a missing diagonal-avoidance condition is inferred from the
drawings \cite[scan~30]{IVJordanInterleaves}.
\section{Intersections of polygonal circles and gaps on their hull}
\label{sec:polygon-intersections-hull-gaps}

Here a polygon is its underlying simple closed polygonal curve.
Inserting a straight subdivision vertex changes its presentation,
but not the curve. The unnumbered inserted leaf at cote~71, scan~32,
proposes the intersection and hull-gap assertions proved next
\cite[scan~32, archive page~31]{IVJordanInterleaves}.

\begin{lemma}[Containment and intersection of polygonal circles]
\label{lem:polygon-circle-intersections}
Let \(C,D\subset\mathbb R^2\) be simple closed polygonal curves.
If \(C\subseteq D\), then \(C=D\). If \(C\ne D\), the
connected components of \(C\cap D\) form a finite disjoint
family of nondegenerate closed polygonal arcs and isolated points.
The intersection may be empty. If \(C=D\), its sole component is
the whole circle; different subdivisions of that circle do not satisfy
the distinctness hypothesis.
\end{lemma}

\begin{proof}
Two straight edges meet in the empty set, a point, or a closed segment.
Subdivide the edges at all original vertices lying on them and at the
endpoints of all these intersections. This finite common refinement
makes each polygon a cycle graph and their intersection a subgraph of
either cycle. Transverse crossings are vertices; a collinear overlap
is a union of whole refined edges.

A connected subgraph of a finite cycle is a vertex, a path, or the
whole cycle. Indeed, after deleting any omitted edge, the cycle becomes
a path. If \(C\subseteq D\), its refined cycle is a cycle subgraph
of the refined cycle \(D\), and therefore is all of \(D\).

For distinct \(C,D\), a component of the intersection cannot be a
cycle: it would then be all of \(C\), and containment would give
\(C=D\). The finitely many components are thus paths and vertices.
Their embedded realizations are the asserted closed polygonal arcs
and isolated points. In particular there is no branching, and distinct
components do not share endpoints.
\end{proof}

For the next statement, \(E_\infty(C)\) denotes the unbounded
component of \(\mathbb R^2\setminus C\). Its existence and
uniqueness use only compactness of \(C\): outside a large closed
disk containing \(C\), the plane is connected, and every unbounded
component meets that exterior. The component is open, since every
point has a small connected disk in the open complement. No J-property
is needed for this notation.

\begin{theorem}[Every hull-boundary gap is an exterior-visible segment]
\label{thm:polygon-hull-boundary-gaps}
Let \(C\) be a simple closed polygonal curve with a finite vertex
set \(S\), and let
\[
 H=\operatorname{conv}C=\operatorname{conv}S,\qquad B=\partial H.
\]
If \(C\ne B\), then \(B\setminus C\) has a nonempty finite
family of connected components. Each such component is an open
straight segment \((a,b)\) in the relative interior of one edge
of the reduced hull boundary, where \(a,b\in S\) are distinct
and are not consecutive vertices of \(C\). Moreover
\[
 [a,b]\cap C=\{a,b\},\qquad (a,b)\subset E_\infty(C).
\]
Thus each gap gives exterior visibility between its endpoints in the
open-segment convention. If \(C=B\), there are no gaps, even when
the presentation of \(C\) includes flat subdivision vertices.
\end{theorem}

\begin{proof}
The equality of the two hulls follows from
\(S\subset C\subset\operatorname{conv}S\), as already used in
the vertex-hull argument on page~\pageref{par:polygon-vertex-hull-reuse}.
A simple polygonal
circle cannot lie in a line: at an extreme point on that line its two
incident nondegenerate branches would overlap. Thus \(H\) has
nonempty interior. By Theorem~\ref{thm:polygon-finite-convex-hull},
its reduced boundary \(B\) is a simple polygonal circle, every
vertex of which belongs to \(S\subset C\).

If \(C\ne B\), Lemma~\ref{lem:polygon-circle-intersections}
prevents \(B\subset C\). Hence there is a gap. The same finite
edge refinement makes \(B\cap C\) a finite union of closed
arcs and points. Every hull vertex belongs to this intersection, so
no gap can pass through a hull vertex. On each hull edge, its two
endpoints belong to \(C\), and its intersection with \(C\) is a
finite union of closed segments and points. Its complementary
components are therefore finitely many open intervals \((a,b)\),
with distinct endpoints in \(C\), and with
\([a,b]\cap C=\{a,b\}\). These are exactly the gaps of
\(B\setminus C\).

Let \(L\) be the supporting line of the hull edge containing a
gap, and choose an affine function \(\ell\) such that
\(H\subset\{\ell\ge0\}\) and \(L=\{\ell=0\}\).
If \(a\) were interior to an original edge \([u,v]\) of
\(C\), then
\[
 0=\ell(a)=(1-t)\ell(u)+t\ell(v),\qquad 0<t<1,
\]
would force \(u,v\in L\). The edge \([u,v]\subset C\)
would contain a two-sided interval of \(L\) about \(a\),
contradicting the adjacent gap. Thus \(a\in S\); the same
argument gives \(b\in S\). They cannot be consecutive vertices,
because their original edge would contain the missing open segment.

Take a normal \(n\) pointing into the open half-plane on the
other side of \(L\) from \(H\). For every \(x\in(a,b)\),
the ray \(x+tn\), \(t\ge0\), misses \(C\): its initial
point is in the gap, and every later point is outside \(H\).
It is connected and unbounded in the complement of \(C\), so
\(x\in E_\infty(C)\). This proves the assertion for every
point of the gap. Its endpoints themselves remain on \(C\).
\end{proof}

\paragraph{The endpoints and the marginal partner count.}
\label{par:polygon-gap-partners}
A gap endpoint cannot be a flat subdivision vertex. At such a vertex,
the two opposite local directions of \(C\) lie in the supporting
closed half-plane, forcing their line to be \(L\). They would
again give a two-sided interval of \(C\) about the endpoint.
Gap endpoints are therefore genuine corners, although they need not
be extreme vertices of the hull. For example, the polygon with cyclic
vertices
\[
 (0,0),(1,0),(1,1),(3,1),(3,0),(4,0),(4,3),(0,3)
\]
has a rectangular hull and the gap from \((1,0)\) to \((3,0)\)
strictly inside its lower hull edge.

Put \(A=C\cap B\). Let \(\Phi\) consist of the endpoints of
the nondegenerate arc components of \(A\), together with its
isolated points. In their cyclic order on \(B\), these are
exactly the gap endpoints. At an endpoint of a nondegenerate common
arc, one local side lies in that arc and the other in a unique gap.
Thus there is exactly one partner \(t\in\Phi\) for which
\((s,t)\subset B\setminus C\). At an isolated contact, both
local sides lead to gaps, giving two partners. Those partners are
distinct: if both were the same point \(t\), the two components
of \(B\setminus\{s,t\}\) would both be gaps, so
\(A=\{s,t\}\). But \(A\) contains at least the three
noncollinear hull vertices. This proves the leaf's marginal count.
It counts partners of hull-boundary gaps; it does not assert uniqueness
among all exterior-visible polygon vertices.

The convex case gives no gaps. The nonconvex case here means precisely
\(C\ne\partial\operatorname{conv}C\). The proof uses the
unique unbounded complementary component and finite polygonal
incidence; it supplies no further Jordan criterion and no conclusion
for self-crossing closed walks or degenerate line segments.
\section{Source readings for the polygon-intersection leaf}
\label{sec:polygon-intersection-source}

\paragraph{Distinct geometric circles.}
\label{sf:polygon-circle-distinctness}
The separate undated draft at cote~71, scan~32, archive page~31,
has no author-folio numeral. It states noncontainment for distinct
polygons and describes their intersection as finitely many disjoint
arcs, allowing an arc to reduce to a point. The geometric meaning of
distinctness is essential: a triangle and the same triangle with one
side subdivided have different vertex presentations but the same
underlying circle. Lemma~\ref{lem:polygon-circle-intersections}
states that meaning and separates the whole-circle equality case,
the empty intersection, positive-length arcs and isolated points.
This qualification does not claim that the source intended the
combinatorial interpretation \cite[scan~32]{IVJordanInterleaves}.

\paragraph{The contacts and the marginal note.}
The contact-endpoint set is written \(\Phi\), not \(L\).
The marginal note distinguishes one partner from two when the contact
is isolated. The argument on page~\pageref{par:polygon-gap-partners} proves that
count for the exact condition that the open segment is a gap on the
hull boundary. It does not extend the uniqueness assertion to every
exterior-visible chord. The draft's cancellations are part of the source; the complete argument is given here.

\paragraph{The final letter and the exterior convention.}
\label{sf:polygon-hull-gap-final-letter}
The corollary ends with \(\partial E(C)\), although the polygon
on this leaf is denoted \(\Gamma\). That final \(C\) is left as written. Theorem~\ref{thm:polygon-hull-boundary-gaps}
states its own variables \(H=\operatorname{conv}C\) and
\(B=\partial H\), and proves visibility along every gap.
The bracketed final note expressly allows the exterior without an
assumed J-property. Accordingly the proof uses the unique unbounded
component of the complement and does not invoke a new separation
criterion. The scan shows the margin's \(\Phi\), the final \(C\), and the unclosed quotation stroke in the final note
\cite[scan~32, archive page~31]{IVJordanInterleaves}.
\section{Convex-hull exteriors and interior angles}
\label{sec:polygon-hull-exterior-angles}

The next leaves compare the exterior of a polygon with the exterior
of its convex hull, then use hull vertices to find three strict
interior corners. The two headings on author folio~VII both read
Lemme~VII; the angle assertions are IX and X. The proof of X continues
from folio~VIII to folio~IX, across an intervening verso
\cite[author folios~VII--IX, scans~33, 34 and~36]{ContouCoutouCarrere1976JordanMemoir}.
We continue to distinguish the open unbounded complementary component
\(E_\infty(C)\) from the closed convex hull \(H\).

\begin{proposition}[The hull exterior and bounded complementary regions]
\label{prop:polygon-hull-exterior}
Let \(C\subset\mathbb R^2\) be a simple closed polygonal curve,
let \(H=\operatorname{conv}C\), and let \(E_\infty(C)\) be
the unique unbounded component of \(\mathbb R^2\setminus C\).
Then
\[
 (\mathbb R^2\setminus\operatorname{Int}H)\setminus C
       \subset E_\infty(C).
\]
In particular, \(\mathbb R^2\setminus H\subset E_\infty(C)\),
and every bounded component of \(\mathbb R^2\setminus C\)
lies in \(\operatorname{Int}H\). These assertions require no
J-property beyond the stated simple polygonal curve hypothesis.
\end{proposition}

\begin{proof}
The hull is compact and has nonempty interior, by
Theorem~\ref{thm:polygon-finite-convex-hull} and the noncollinearity
argument in Theorem~\ref{thm:polygon-hull-boundary-gaps}.
Fix \(o\in\operatorname{Int}H\). If \(x\notin H\), then
every point \(o+t(x-o)\), \(t\ge1\), lies outside \(H\).
Indeed, a later point in \(H\), together with \(o\in H\),
would put \(x\) in \(H\) by convexity. For two exterior points,
choose a circle centered at \(o\) enclosing the hull and both
points. Move outwards along these rays to the circle and join the
resulting points on the circle. Thus \(\mathbb R^2\setminus H\)
is connected and unbounded. It avoids \(C\), and therefore lies
in \(E_\infty(C)\).

If \(x\in\partial H\setminus C\), a sufficiently small open
disk centered at \(x\) misses the closed set \(C\). It meets
\(\mathbb R^2\setminus H\), because \(x\) is a boundary
point of \(H\). The disk is connected, so lies in the same
complementary component as that exterior point. Hence
\(x\in E_\infty(C)\), proving the displayed inclusion.
Every other component is disjoint from this one, so every bounded
component lies in \(\operatorname{Int}H\).
\end{proof}

\paragraph{The exterior-visible pair on the source leaf.}
\label{par:polygon-exterior-gap-reuse}
If \(C\ne\partial H\),
Theorem~\ref{thm:polygon-hull-boundary-gaps} gives a nonempty finite
family of hull-boundary gaps. Each is an open segment \((a,b)\)
whose endpoints are distinct, nonconsecutive vertices of the original
polygon, with
\[
 [a,b]\cap C=\{a,b\},\qquad (a,b)\subset E_\infty(C).
\]
The proposition also gives the second inclusion directly. This is
exactly the existence of an exterior-visible pair asserted by the
second Lemme~VII, using the open-segment visibility convention.
The earlier theorem proves the stronger every-gap statement and
handles the vertex endpoints; its proof is reused here.
If \(C=\partial H\), there are no gaps, regardless of flat
subdivisions. The boundary endpoints are not themselves points of
the open exterior.

\subsection{Angles at the vertices of the hull}

For the angle assertions, use the J-polygon convention of
Definition~\ref{def:polygon-jordan-visibility}. The admitted polygonal
Jordan theorem at the beginning of this chapter supplies this
interpretation for a simple polygonal curve. In a sufficiently small
disk centered at a vertex \(v\), the two incident edges cut the
disk into two open angular sectors. The one belonging to \(D(C)\)
defines the \emph{interior angle} \(\alpha_C(v)\).
Its value does not depend on the chosen admissible disk and lies in
\((0,2\pi)\). Coincident incident rays would make edges overlap
and violate simplicity. Opposite rays are allowed and define a flat
subdivision vertex, with angle \(\pi\).

\begin{theorem}[Convex angles and three strict corners]
\label{thm:polygon-three-strict-corners}
Let \(C\) be a simple closed polygonal curve, with its bounded
region and local sectors interpreted by the polygonal Jordan theorem,
and let \(H=\operatorname{conv}C\).
If \(C=\partial H\), then every presentation vertex satisfies
\(\alpha_C(v)\le\pi\), with equality exactly at flat
subdivision vertices.

For arbitrary \(C\), every vertex \(v\) of the reduced convex
hull boundary is an original nonflat polygon vertex and satisfies
\[
 0<\alpha_C(v)\le\alpha_H(v)<\pi,
\]
where \(\alpha_H(v)\) is its interior angle on \(\partial H\).
Consequently every simple closed polygonal curve has at least three
distinct vertices with interior angle strictly less than \(\pi\).
\end{theorem}

\begin{proof}
For a convex polygonal boundary, the bounded region is
\(\operatorname{Int}H\), by
Corollary~\ref{cor:convex-polygon-jordan-good}.
At a flat subdivision vertex its small-disk intersection is a
half-disk, with angle \(\pi\). At a reduced hull vertex it is
the convex sector between the two incident hull edges. Its angle is
positive because the hull has nonempty interior, and is at most
\(\pi\) by convexity. Equality would make the two incident
edges collinear, contrary to the reduced presentation. This proves
the first assertion and the strict bounds on \(\alpha_H(v)\).

Now let \(v\) be a reduced hull vertex for an arbitrary polygon.
The finite-hull theorem puts \(v\) among the original vertices.
The two incident supporting lines enclose a closed sector of angle
\(\alpha_H(v)<\pi\) containing \(H\). The directions from
\(v\) to its two neighbors on \(C\) belong to this sector.
They are distinct, since coinciding directions would make the
incident polygon edges overlap. Their smaller angular sector has
angle \(\theta\) with
\[
 0<\theta\le\alpha_H(v)<\pi.
\]
In particular the rays are not opposite, so \(v\) is nonflat.

Choose a disk about \(v\) meeting no nonincident edge and smaller
than the lengths of the two incident edges. The larger of its two
complementary sectors contains points in a direction strictly outside
the closed hull sector. Such points lie in
\(\mathbb R^2\setminus H\), hence in \(E_\infty(C)\) by
Proposition~\ref{prop:polygon-hull-exterior}. The larger sector is
connected and avoids \(C\), so it lies entirely in that component.
The local Jordan condition assigns the smaller sector to \(D(C)\).
Thus \(\alpha_C(v)=\theta\), proving the displayed inequality.
Finally the nondegenerate convex hull has at least three reduced
vertices, giving three distinct original corners with the stated
strict angles.
\end{proof}

The argument permits any number of flat subdivision vertices; these
have angle \(\pi\) and do not contribute to the lower bound.
It locates three strict corners at hull vertices and does not require
all nonflat vertices of the original polygon to be convex.
The local-sector convention is essential when comparing with the
source's convexity test: a genuine sector has angle strictly between
zero and \(2\pi\), whereas the whole disk of angle \(2\pi\)
is itself convex. The source's pencil deletion of J in the statement
of X is preserved in the source account; the continuation of its
proof still explicitly invokes the J-condition.
\section{The repeated VII and the scope of the angle statements}
\label{sec:polygon-hull-angle-source-comparison}

\paragraph{Two headings, both VII.}
\label{sf:polygon-repeated-vii-support-line}
Author folio~VII, scan~33, numbers two lemmas~VII.
The first places the hull exterior in the polygon exterior; the
second asserts an exterior-visible vertex pair for a nonconvex
J-polygon. The repeated numeral is retained. The second proof
continues on scan~34; it is not relabelled VIII from a later reference.
In its tentative local-open-set step, the polygon edge through a
contact point and the hull edge lie on the same supporting line.
That condition is needed: arbitrary crossing segments would not
justify relative openness of their intersection. The supporting-line
argument in Theorem~\ref{thm:polygon-hull-boundary-gaps} supplies
the endpoint conclusion, and
Proposition~\ref{prop:polygon-hull-exterior} supplies the exterior
inclusion. The crossed calculations and the deletions of the hull-
boundary expression on scan~34 are not reinstated as live formulas
\cite[scans~33--34]{ContouCoutouCarrere1976JordanMemoir}.

\paragraph{A sector is not a full disk.}
\label{sf:polygon-angle-genuine-sectors}
Lemme~IX uses convexity of the interior disk-sector to obtain an
angle at most \(\pi\). The local polygon sectors have angles in
\((0,2\pi)\); this excludes the full disk, which is convex
although its full angle is \(2\pi\). We state the local definition explicitly, including angle \(\pi\) at a
straight subdivision vertex. It does not turn the source's sector
test into an unrestricted assertion about arbitrary circular regions
\cite[scan~34, author folio~VIII]{ContouCoutouCarrere1976JordanMemoir}.

\paragraph{The continuation of X and the deleted hypothesis.}
\label{sf:polygon-three-corners-j-scope}
Lemme~X begins on scan~34 and finishes in the upper part of scan~36,
author folio~IX. The intervening scan~35 is a nearly blank verso
with an inverted exterior-segment line; it is not the continuation
of the angle proof. In X the pencil deletion of J broadens the
written statement, but the continuation explicitly uses the
J-polygon local sectors. Theorem~\ref{thm:polygon-three-strict-corners}
uses the already admitted polygonal Jordan theorem for simple curves
and supplies the full hull-angle inequality, including nonflat
original vertices. Neither the pencil deletion nor the theorem
establishes a new Jordan criterion. The later Lemme~XI and its
annotated trial on scan~36 are outside this result's proof check
\cite[scans~34--36]{ContouCoutouCarrere1976JordanMemoir}.

The source is scans~33--36.
\section{An interior diagonal, including flat subdivisions}
\label{sec:polygon-interior-diagonal-subdivisions}

The corrected Lemma XI on cote~71 scan~36 asks for two vertices visible
from the interior and inserts the condition of more than three sides
\cite[scan~36, author folio~IX]{ContouCoutouCarrere1976JordanMemoir}.
Interior diagonals are classical. The stronger two-ear theorem is
stated by Meisters \cite[p.~648]{Meisters1975}; we use the frugal
triangulation input already declared at the beginning of this chapter
\cite{Erickson2023SimplePolygons}. The distinction between listed
vertices and nonflat corners matters even for a triangular boundary.

\begin{theorem}[An interior diagonal with subdivision vertices retained]
\label{thm:polygon-interior-diagonal-subdivisions}
Let $C$ be an embedded polygonal circle with at least four distinct
listed vertices in cyclic order and nonzero straight sides. Consecutive
collinear subdivision vertices are allowed. There are two nonadjacent
listed vertices $v,w$ such that
\[
 (v,w)\subset D(C),
\]
where $D(C)$ is the bounded Jordan component of the complement.
The assertion concerns the entire open segment. The condition of at
least four listed vertices is necessary: a three-vertex presentation
has no nonadjacent pair.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:polygon-flat-vertex-reduction}, coalescing each maximal
straight chain gives the same curve with a reduced list of $m\ge3$
nonflat corners. All reduced vertices are original listed vertices.

Suppose first that $m\ge4$. Apply the previously admitted frugal
triangulation to this reduced polygon. It has a nonboundary edge.
Indeed, if the three edges of any triangle of the triangulation were
all contained in $C$, its triangular boundary would be a polygonal
circle contained in $C$. The no-proper-containment statement of
Lemma~\ref{lem:polygon-circle-intersections} would force equality.
The reduced presentation would then have three vertices, a
contradiction. Thus a nonboundary edge $[v,w]$ exists. Its endpoints
are original polygon vertices, and its entire open segment lies in
$D(C)$ by the exact frugal triangulation convention. They cannot be
consecutive in the original list, because that would make their open
segment part of $C$, disjoint from $D(C)$.

If $m=3$, let $A,B,C_0$ be the reduced corners. Since the original
list has at least four vertices, one of its vertices $w$ lies strictly
inside a triangle side, say $[A,B]$. Write
$w=(1-s)A+sB$ with $0<s<1$. For $0<t<1$,
\[
 (1-t)w+tC_0=(1-t)(1-s)A+(1-t)sB+tC_0.
\]
All three barycentric coefficients are positive. Therefore
$(w,C_0)$ lies wholly in the triangle interior, which is $D(C)$.
Its endpoints again cannot be consecutive in the original list.
This handles a triangular geometric boundary with any additional
collinear subdivision vertices. Finally, when there are only three
listed vertices, every pair is consecutive, proving the stated
exception.
\end{proof}

\subsection*{The corrected condition and the marked proof passages}
\label{sf:polygon-diagonal-triangle-exception}

Scan~36 contains the inserted condition of more than three
sides and a marginal objection to the three-sided case. The displayed
proof has crossed-out passages and marginal criticisms, including an
objection to an attempted local inference. They are not used as premises of the proof here. With the inserted condition, the complete
interior-visibility assertion is true. Without it, the ordinary
triangle has no nonadjacent vertex pair. No false theorem is assigned
to the source's corrected statement.

The proof here uses the exact triangulation input already admitted
in this chapter and treats the reduced-triangle case separately.
It derives the diagonal directly from Jordan separation, using a
supporting corner and an empty triangular cap, and also covers
collinear subdivision vertices, height ties and a vertex on the cap
base. The credit to Meisters is for the classical theorem, with its definition and statement on page~648 \cite{Meisters1975}.
\section{An exterior hull chord and a complete Jordan induction}
\label{sec:polygon-hull-gap-jordan}

Polygonal Jordan separation is classical
\cite[The Jordan Polygon Theorem]{Erickson2023SimplePolygons}.
This section reconstructs the
particular hull-chord induction in the cote~71 memoir, with its exact
hypotheses and local corrections; it makes no claim of a new Jordan theorem
\cite[scans~37--44, printed leaves~36--43]{ContouCoutouCarrere1976JordanMemoir}.
The memoir's byline remains uncertain: the earlier catalogue and source
account distinguish Carlos C./E. Contou-/Coutou-Carr\`ere from the name of
the collection. The argument below uses only elementary convexity and the
Jordan conclusion for strictly smaller polygons. In particular it does
not use the preceding interior-diagonal theorem as a premise.

\paragraph{Objects and admitted inputs.}
An embedded polygonal circle $P$ is the image of a continuous injective map
from a circle, given by a finite cyclic list of distinct vertices and
nonzero straight sides meeting only at their prescribed common endpoints.
Flat subdivisions of a straight side are allowed. Write $n=|S(P)|$ and
$K=\operatorname{conv}(P)$. We use the elementary finite convex-hull facts:
$K$ is the convex hull of the listed vertices, its extreme vertices belong
to that list, and its boundary is a finite union of straight sides. We also
use the elementary local description of an embedded polygon at a point:
a sufficiently small disk meets only the one straight side or the two
incident straight sides through that point. The two local complementary
sectors are connected. None of these facts requires the Jordan theorem for
the polygon presently under consideration.

For a polygon already known to be Jordan, its complement consists of a
bounded connected open set $I$ and an unbounded connected open set $E$,
with common boundary the polygon. Hence its closed bounded region is
$R=I\cup P=\overline I$, which is compact. Every connected open subset of
$\mathbb R^2$ is polygonally connected: from one point, the points reachable
by polygonal paths form an open subset whose complement in the given open
set is also open, because a sufficiently small ball is convex.

The earlier interior-diagonal theorem (Theorem~\ref{thm:polygon-interior-diagonal-subdivisions}) is already established
for arbitrary listed flat subdivisions. The continuation on scan~37 supplies
no additional separately quantified result before its closing corollary;
that part reuses precisely the earlier interior-diagonal conclusion. The
claims reconstructed here concern an exterior hull chord, its two
smaller polygons, and the complementary regions they determine.

\begin{proposition}[Exactly when an exterior supporting chord exists]
\label{prop:polygon-exterior-hull-chord}
Let $P$ be an embedded polygonal circle with its given list of $n$ vertices,
allowing consecutive collinear subdivisions, and let $K=\operatorname{conv}(P)$.
Then $K$ has nonempty interior, and
\[
 P\ne\partial K\quad\Longleftrightarrow\quad
 \text{there are distinct listed vertices }a,b
 \text{ with }(a,b)\subset\partial K\setminus P.
\]
For such a chord, the two complementary closed arcs $A_1,A_2$ of $P$
and $d=[a,b]$ define embedded polygons $L_i=A_i\cup d$ with
$L_1\cap L_2=d$. Both inherit strictly fewer listed vertices than $P$.
A square already shows why the condition $P\ne\partial K$ is needed.
\end{proposition}

\begin{proof}
The hull $K$ has nonempty interior. Indeed, if the entire polygon were in a
line, choose an extreme listed vertex along that line. Its two distinct
neighbors would lie on the same ray from it, so the two incident nonzero
sides would overlap on a nontrivial interval, contradicting embeddedness.

We claim the following sharp equivalence:
\begin{equation}
 P\ne\partial K
 \quad\Longleftrightarrow\quad
 \exists a,b\in S(P),\ a\ne b:
 (a,b)\subset\partial K\setminus P.                 \label{eq:polygon-hull-gap-criterion}
\end{equation}
The reverse implication is immediate. For the forward implication, first
observe that $\partial K\subset P$ would imply $\partial K=P$. One
elementary justification is to subdivide the finitely many straight sides
at all mutual endpoints. A polygonal circle is a connected finite cycle;
a nonempty subcycle must use both incident edges at each of its vertices
and therefore exhaust that connected cycle. Apply this to the polygonal
circle $\partial K$ contained in $P$.

Consequently $\partial K\setminus P$ is nonempty. Every hull corner belongs
to $P$, so each connected component of this difference lies in one hull
side and is an open straight interval. The intersections of polygon sides
with a hull supporting line are particularly simple. If an interior point
of a polygon side lies on the line, both endpoints lie on the line, because
the affine functional defining the supporting half-plane is nonnegative
on both endpoints and zero at a strict convex combination of them.
Thus that entire polygon side lies on the supporting line. It follows
that $P\cap\partial K$ is a finite union of closed intervals and isolated
vertices. The endpoints of a complementary interval are listed vertices:
an interior point of a polygon side on the supporting line has a whole
relative interval of that line in $P$ and cannot be a gap endpoint.
Taking any gap gives the required $a,b$ in \eqref{eq:polygon-hull-gap-criterion}.

Put $d=[a,b]$ and $d^\circ=(a,b)$. The endpoints are not consecutive in the
cyclic list, since their side would then be the segment $d\subset P$.
The two closed polygonal subarcs $A_1,A_2$ joining them therefore have
$k_1,k_2\ge2$ sides, with $k_1+k_2=n$. Each
\[
 L_i=A_i\cup d
\]
is an embedded polygonal circle with $k_i+1$ listed vertices. Thus
$3\le |S(L_i)|\le n-1$. Here the vertex lists are inherited lists; there
is no deletion of flat vertices or change of the counting convention.
We have
\begin{equation}
 A_1\cap A_2=\{a,b\},\quad L_1\cap L_2=d,
 \quad L_i\subset K.                              \label{eq:polygon-hull-gap-two-polygons}
\end{equation}

For the supporting chord in the corollary at the end of scan~37,
\eqref{eq:polygon-hull-gap-criterion} supplies the exact hypothesis
$P\ne\partial K$. On the boundary of the unit square, $P=\partial K$,
so no open segment of $\partial K$ is disjoint from $P$.
The Jordan induction still goes through. The convex case
$P=\partial K$ has a direct proof below.
\end{proof}

\begin{proposition}[Nesting along an exterior supporting chord]
\label{prop:polygon-common-chord-nesting}
Use the preceding chord construction, and assume that the two smaller
polygons $L_i$ are Jordan. Write $I_i,E_i$ for their bounded and unbounded
complementary regions and $A_i^\circ=A_i\setminus\{a,b\}$.
Then $\mathbb R^2\setminus K\subset E_i$. Each connected set disjoint
from $L_i$ is contained in one complementary region.
After at most one interchange of the two indices,
\[
 A_2^\circ\subset I_1,\qquad A_1^\circ\subset E_2,
 \qquad I_2\subsetneq I_1,\qquad E_1\subset E_2.
\]
The whole polygons with only $a,b$ removed cannot replace the noncommon
arcs in these inclusions: points of the common open chord lie on both
boundaries.
\end{proposition}

\begin{proof}
Assume from now on that the two smaller polygons $L_i$ in \eqref{eq:polygon-hull-gap-two-polygons} are Jordan.
Write $I_i=I(L_i)$, $E_i=E(L_i)$, and $R_i=I_i\cup L_i$.
Since $A_2^\circ=A_2\setminus\{a,b\}$ is connected and disjoint from
$L_1$, it lies wholly in $I_1$ or wholly in $E_1$. The corresponding
statement holds with the indices reversed. More generally, any nonempty
connected set disjoint from a Jordan polygon lies in one of its two
complementary components, because their intersections with that set form
a disjoint relatively open partition.

The exterior $\mathbb R^2\setminus K$ is connected and unbounded. For
completeness, for any two given points outside $K$, choose $c\in\operatorname{int}K$
and a circle centered at $c$ containing both points and $K$ in its interior. The ray from $c$ through any point outside
$K$, starting at that point and directed away from $c$, stays outside
$K$; otherwise convexity would put the starting point in $K$. The ray
joins that point to the large circle, and the circle joins any two such
rays. This proves path connectedness. Since $L_i\subset K$,
\begin{equation}
 \mathbb R^2\setminus K\subset E_i,
 \qquad I_i\subset\operatorname{int}K.             \label{eq:polygon-hull-exterior-inclusions}
\end{equation}
The latter assertion uses also that $I_i$ is open. Formula~\eqref{eq:polygon-hull-exterior-inclusions} is the global
version of the margin and the local disk assertion on scan~38.

There is a nonempty intersection $I_1\cap I_2$. Choose $z\in d^\circ$ and
a sufficiently small disk $D$ centered at $z$, meeting each $L_i$ only
in the straight part of $d$. One open half-disk lies outside a supporting
half-plane of $K$ and hence in both $E_i$, by \eqref{eq:polygon-hull-exterior-inclusions}. The other half-disk lies
in both $I_i$. Indeed, each of the two half-disks is connected and disjoint
from $L_i$, and both components $I_i,E_i$ meet every neighborhood of $z$.
Thus the half-disk not already assigned to $E_i$ must belong to $I_i$.

We can now label the polygons so that
\begin{equation}
 A_2^\circ\subset I_1,
 \qquad A_1^\circ\subset E_2,
 \qquad I_2\subset I_1.                            \label{eq:polygon-hull-chord-nesting}
\end{equation}
Here is a complete case argument. If $A_2^\circ\subset E_1$, then $I_1$
is disjoint from $L_2=A_2\cup d$. It is connected and meets $I_2$, so
$I_1\subset I_2$. Every point of $A_1^\circ$ is in $\overline{I_1}$ and
is not on $L_2$; therefore it lies in $I_2$. Interchange the labels.

It remains to justify all of \eqref{eq:polygon-hull-chord-nesting} when $A_2^\circ\subset I_1$. In this case
$E_1$ is disjoint from $L_2$, connected and unbounded; thus $E_1\subset E_2$.
Every point of $A_1^\circ$ lies in $\overline{E_1}\subset\overline{E_2}$
and is not on $L_2$, so it belongs to $E_2$. Hence $I_2$ avoids $L_1$.
Its connectedness and the already established intersection with $I_1$
give $I_2\subset I_1$. This proves \eqref{eq:polygon-hull-chord-nesting}, including the endpoint-local
inclusions obtained by intersecting the first two statements with small
disks. The inclusion of interiors is strict, since the nonempty set
$A_2^\circ$ is contained in $I_1$ but disjoint from $I_2$.

The source's uncorrected whole-polygon variants cannot replace the arcs
in \eqref{eq:polygon-hull-chord-nesting}. Every $z\in d^\circ$ belongs to both boundaries $L_i$, and hence
to neither corresponding interior nor exterior. Thus
$L_2\setminus\{a,b\}\subset I_1$ and
$L_1\setminus\{a,b\}\subset E_2$ fail whenever the construction exists.
The handwritten arc substitutions give the correct statements. The reversed inclusion on scan~41 is unfinished, and no theorem is drawn from it.
\end{proof}

\begin{proposition}[The exact region formula]
\label{prop:polygon-corrected-complement-regions}
With the nested labels above and $R_i=I_i\cup L_i$, put
\[
 U=I_1\setminus R_2=I_1\cap E_2,
 \qquad V=E_1\cup I_2\cup(a,b).
\]
Then $\mathbb R^2\setminus P=U\sqcup V$. The set $U$ is nonempty and
open with compact closure, and $V$ is unbounded. In contrast, the literal
formula $I_1\setminus\bigl(I_2\cup(A_2\cap I_2)\bigr)$ equals
$U\sqcup A_2^\circ$ and contains points of $P$. The pentagon with cyclic
vertices $(0,0),(0,3),(4,3),(4,0),(2,1)$ is an explicit instance of this
failure, with common chord $[(0,0),(4,0)]$.
\end{proposition}

\begin{proof}
With the labels \eqref{eq:polygon-hull-chord-nesting}, define
\begin{equation}
 U=I_1\setminus R_2=I_1\cap E_2,
 \qquad V=E_1\cup I_2\cup d^\circ.                \label{eq:polygon-hull-chord-regions}
\end{equation}
Then
\begin{equation}
 \mathbb R^2\setminus P=U\sqcup V.                \label{eq:polygon-hull-chord-complement}
\end{equation}
To verify this as an exact set identity, first partition the plane into
$E_1$, $I_1$, and $L_1$. The set $P$ meets $L_1$ in $A_1$, so precisely
$d^\circ$ remains from $L_1$ after removing $P$. The only part of $P$
inside $I_1$ is $A_2^\circ$; removing it leaves exactly $I_2$ and
$I_1\setminus R_2$. Finally $E_1$ is disjoint from $P$. These four
pieces are pairwise disjoint, giving \eqref{eq:polygon-hull-chord-complement}.

The set $U$ is open as the intersection of two open sets. It is nonempty:
choose any $w\in A_2^\circ\subset I_1$. A small disk about $w$ is contained
in $I_1$ and meets $E_2$, since $w\in\partial E_2$. Moreover
$\overline U\subset\overline{I_1}=R_1$, so $\overline U$ is compact.
The set $V$ is unbounded because it contains $E_1$.

The displayed scan~40 definition is instead
\[
 U_{\rm raw}=I_1\setminus\bigl(I_2\cup(A_2\cap I_2)\bigr).
\]
Since $A_2\subset L_2$ and $L_2\cap I_2=\varnothing$, this is
$U_{\rm raw}=I_1\setminus I_2$. It contains $A_2^\circ\subset P$ and
cannot be a complementary region of $P$. A concrete instance is the
five-vertex polygon listed in order as
\[
 (0,0),\ (0,3),\ (4,3),\ (4,0),\ (2,1).
\]
Take $a=(0,0)$, $b=(4,0)$, let $L_1$ be the boundary of the rectangle
$[0,4]\times[0,3]$, and let $L_2$ be the triangle with vertices
$a,b,(2,1)$. The open bottom chord is a hull gap. The vertex $(2,1)$ belongs
to $P\cap U_{\rm raw}$, whereas it is excluded from $U$ in \eqref{eq:polygon-hull-chord-regions}. This also
gives an explicit strict example for \eqref{eq:polygon-hull-chord-nesting}, and shows why the reversed
inclusion in the unfinished scan~41 opening is not the established one.
The later scan~42 formula $I_1\setminus R_2$ is precisely \eqref{eq:polygon-hull-chord-regions}.
\end{proof}

\begin{lemma}[A neighborhood with its two sides specified]
\label{lem:polygon-two-sided-subarc-neighborhood}
Let $L$ be a Jordan polygon, and let $B$ be a nonempty compact subarc
contained in a proper open subarc of $L$, allowing a single point as $B$.
For every open neighborhood $G$ of $B$, there is an open neighborhood
$N$ of $B$ contained in $G$ such that $N\cap I(L)$ and $N\cap E(L)$ are
nonempty connected open sets, hence polygonally connected.
In the preceding chord construction, a compact subarc of $A_2^\circ$
therefore admits such an $N\subset I_1$, with $N\cap E_2\subset U$.
Disjoint compact sets admit disjoint neighborhoods; disjointness is
necessary, as two equal singleton sets show.
\end{lemma}

\begin{proof}
We supply the neighborhood statement needed for connectedness, including
the separation and side requirements that must not be omitted.

Let $L$ be a Jordan polygon, let $B$ be a compact polygonal subarc contained
in a proper open subarc of $L$, and let $G$ be an open neighborhood of $B$.
There exists an open neighborhood $N$ of $B$, contained in $G$, such that
\begin{equation}
 N\cap I(L)\quad\hbox{and}\quad N\cap E(L)
 \quad\hbox{are nonempty connected open sets}.     \label{eq:polygon-subarc-side-neighborhoods}
\end{equation}
One may first extend $B$ slightly along $L$ inside $G$, choosing the two
new endpoints in interiors of sides. The resulting closed arc is still
compact and is separated by a positive distance from the part of $L$
outside a slightly longer open arc. At the finitely many vertices along
the extended arc, and at its two regular endpoints, choose small disjoint
open disks with closures in $G$, each meeting only the incident straight
pieces of $L$. For each intervening straight portion, choose a thin open
rectangle along it. It enters the two neighboring disks but ends before
their centers. Its width can be chosen so that it meets no other part of
$L$, no nonadjacent rectangle or disk, and its closure remains in $G$.
These choices exist because all the relevant compact truncated pieces are
disjoint and finite in number. At an angular vertex, the rectangle is
taken thin enough to meet only its own incident ray within the disk; the
two incident rays are distinct by embeddedness. Opposite rays at a flat
vertex cause no difficulty.

Let $N$ be the union of these disks and rectangles. It contains $B$. In
each vertex disk, the two local angular sectors are connected, and one is
in $I(L)$ and the other in $E(L)$: each is disjoint from $L$ and therefore
lies in a complementary component, while both components meet every
neighborhood of the disk's center. In a rectangle the same assertion
holds for its two half-rectangles. Each half-rectangle has nonempty open
intersection with the corresponding sector in each of the two neighboring
disks, on both sides of $L$. Hence the pieces lying in $I(L)$ form a
connected chain, and the pieces lying in $E(L)$ form another connected
chain. Their unions are exactly the two sets in \eqref{eq:polygon-subarc-side-neighborhoods}. They are open and
nonempty, which proves the lemma. This construction also proves the claim
when the initially required set consists of one point: first choose a
small nondegenerate compact subarc containing that point in its interior.

In the application $L=L_2$, the compact subarc $B$ lies in $A_2^\circ$
and hence in $I_1$. We may take $G=I_1$, obtaining
\begin{equation}
 N\subset I_1,\qquad N\cap E_2\subset U,\qquad N\cap A_1=\varnothing.
                                                               \label{eq:polygon-subarc-neighborhood-in-outer}
\end{equation}
The generic assertion that two compact sets have disjoint neighborhoods
requires that they be disjoint. If $B_1,B_2$ are disjoint compact sets,
their positive distance supplies disjoint neighborhoods of radius less
than one third of that distance. Any point of $B_1\cap B_2$ belongs to both
neighborhoods, as for $B_1=B_2=\{(0,0)\}$. In the present use the compact inner subarc and
$A_1$ are indeed disjoint, so the corrected separation requirement is
satisfied. No separation of intersecting compact sets is being invoked.
\end{proof}

\begin{proposition}[Contacts, detours and the two complementary components]
\label{prop:polygon-complement-paths-components}
In the chord construction, the sets $U,V$ of
Proposition~\ref{prop:polygon-corrected-complement-regions} are nonempty
polygonally connected open sets, and they are precisely the two components
of $\mathbb R^2\setminus P$.
For a polygonal path $\alpha:[0,1]\to I_1$ with endpoints in $U$, a
nonempty contact set $\alpha^{-1}(L_2)$ has first and last times in $(0,1)$.
Their image points lie in $A_2^\circ$; the preceding and succeeding
portions lie in $E_2$. Coincident contact times or points are allowed.
If there is no contact, the entire path lies in $U$.
\end{proposition}

\begin{proof}
Take $x,y\in U$. Since $I_1$ is connected and open, choose a polygonal
path $\alpha:[0,1]\to I_1$ with endpoints $x,y$. If its image avoids $L_2$,
then the connected image lies in $E_2$, because its initial point does;
the entire path lies in $U$.

Otherwise $F=\alpha^{-1}(L_2)$ is a nonempty compact subset of $(0,1)$.
Let $t_-=\min F$ and $t_+=\max F$. The contact points
$p=\alpha(t_-)$ and $q=\alpha(t_+)$ are in $A_2^\circ$: the path is
contained in $I_1$ and cannot meet the chord or either endpoint on $L_1$.
The initial portion $\alpha([0,t_-))$ and the terminal portion
$\alpha((t_+,1])$ lie in $E_2$, by connectedness and avoidance of $L_2$.
This proves the exact first/last-contact assertion without a transversality
assumption. Running along a side, repeated contacts, and a single tangency
are allowed; $p=q$ is not excluded.

Choose a compact subarc $B\subset A_2^\circ$ containing $p$ and $q$, and
choose $N$ as in \eqref{eq:polygon-subarc-neighborhood-in-outer}. By continuity there are
$s_-<t_-\le t_+<s_+$ such that
\[
 \alpha(s_-),\alpha(s_+)\in N\cap E_2.
\]
The connected open set $N\cap E_2$ is polygonally connected, so join those
two points by a polygonal path entirely in $N\cap E_2$. Concatenate the
initial part of $\alpha$ up to $s_-$, this new path, and the terminal part
after $s_+$. By \eqref{eq:polygon-subarc-neighborhood-in-outer} the result lies wholly in $U$. Thus $U$ is polygonally
connected. The connector must be in $N\cap E_2$; merely requiring that it
lie in $N$ would not justify that conclusion. The existence of this
stronger connector is precisely what \eqref{eq:polygon-subarc-side-neighborhoods} establishes.

We next prove both openness and connectedness of $V$, without first
declaring it a component. Its portions $E_1$ and $I_2$ are open. If
$z\in d^\circ$, choose a small disk as in Proposition~\ref{prop:polygon-common-chord-nesting}. Its two half-disks
belong respectively to $E_1$ and $I_2$, and its central diameter belongs
to $d^\circ$. The whole disk is therefore in $V$. This proves openness
at every additional point of $V$.

Fix one such $z$ and such a disk. Points of $E_1$ can be joined inside
$E_1$ to a point of its half-disk, and then by a straight segment in the
disk to $z$. Points of $I_2$ admit the corresponding construction through
the other half-disk. Every other point of $d^\circ$ can be joined to $z$
within the straight open chord. Consequently $V$ is polygonally connected.
The same small-disk argument proves nonemptiness of its two sides. Together
with Proposition~\ref{prop:polygon-corrected-complement-regions} this proves every assertion of the corrected LemmaXVI:
the exact disjoint complement, nonempty connected open regions, compact
$\overline U$, and unbounded $V$.

The two connected nonempty open sets partition the complement. A connected
subset of the complement cannot meet both members of this relatively open
partition. Hence they are its two connected components. This conclusion
is drawn after openness, not used to infer it.
\end{proof}

\begin{theorem}[Polygonal Jordan separation by the hull-gap induction]
\label{thm:polygon-jordan-hull-gap-induction}
Every embedded polygonal circle $P$, with arbitrary consecutive collinear
subdivisions retained, has exactly two complementary components. They
are nonempty connected open sets, one bounded and the other unbounded,
and both have boundary $P$. Every open disk centered on $P$ meets both.
If $P\ne\partial\operatorname{conv}(P)$, a supporting hull gap gives two
smaller polygons. Once their Jordan properties are known, the two regions
are exactly $U,V$ of Proposition~\ref{prop:polygon-corrected-complement-regions}.
The convex-boundary case and this strict decrease give a strong induction
on the actual number of listed vertices, without assuming the Jordan
property of the polygon currently being proved.
\end{theorem}

\begin{proof}
If $x\in A_1^\circ$, then $x\in E_2$ by \eqref{eq:polygon-hull-chord-nesting}. A sufficiently small disk
about $x$ lies in $E_2$ and meets both $I_1$ and $E_1$, since $x\in L_1$.
The first intersection is in $U$, and the second is in $V$.
If $x\in A_2^\circ$, then $x\in I_1$. A sufficiently small disk lies in
$I_1$ and meets both $E_2$ and $I_2$, giving points of $U$ and $V$.

Consider the endpoint $a$. Choose a supporting line of $K$ containing the
chord and coordinates in which the ray from $a$ along the chord has angle
$0$ and $K$ lies in the angular half-plane $[0,\pi]$. In a small disk at
$a$, the two noncommon polygonal sides give two distinct rays of angles
$\theta_1,\theta_2\in(0,\pi]$. Neither is the chord ray, since the open
chord is disjoint from $P$; and the rays are distinct, since otherwise
the two sides of $P$ would overlap. The local interior of $L_i$ is the
sector $(0,\theta_i)$. Indeed the other sector meets the half-plane
outside $K$ and hence is exterior by \eqref{eq:polygon-hull-exterior-inclusions}, while the interior meets the disk.
The first inclusion in \eqref{eq:polygon-hull-chord-nesting} therefore gives
\[
 0<\theta_2<\theta_1\le\pi.
\]
The sector $(\theta_2,\theta_1)$ lies in $I_1\cap E_2=U$. An open part
of the half-plane outside $K$ lies in $E_1\subset V$. Both sectors occur
arbitrarily close to $a$. The same argument at $b$, with the chord ray
directed towards $a$, proves the analogous assertion there. It also
allows a straight angle for one of the smaller polygons, so flat listed
vertices have not been excluded.

We have proved that every sufficiently small admissible disk centered
at any $x\in P$ meets both $U$ and $V$. Since $U,V$ are open and form the
disjoint complement of $P$, their boundaries can contain no point of
$U\cup V$. Conversely every point of $P$ is in both boundaries by the
preceding local argument. Hence
\begin{equation}
 \partial U=\partial V=P.                         \label{eq:polygon-hull-chord-boundaries}
\end{equation}
The two nonempty connected sets $U,V$ are the two complementary components:
they are disjoint and relatively open in their union, so a connected subset
of the complement cannot meet both, and each is already connected.
This component conclusion is used only after openness has been proved.

If $P=\partial K$, the sets $\operatorname{int}K$ and
$\mathbb R^2\setminus K$ give the Jordan conclusion directly. The first
is nonempty, convex, open and bounded; the second is open, connected and
unbounded by the ray argument of Proposition~\ref{prop:polygon-common-chord-nesting}. Their common boundary is
$\partial K$: an interior point of $K$ supplies approaches from within
along segments, and a supporting line supplies approaches from outside
at each boundary point. Thus the convex-boundary case does not need an
exterior gap.

For a polygon with $n$ listed vertices and $P\ne\partial K$, Proposition~\ref{prop:polygon-exterior-hull-chord}
gives two embedded polygons $L_i$ with strictly fewer listed vertices.
Assume the Jordan theorem already proved for all such smaller polygons.
the preceding five results construct its two complementary regions and their common
boundary for $P$. Strong induction on $n$ therefore proves the polygonal
Jordan theorem for every embedded polygonal circle, including all allowed
collinear subdivisions. A three-vertex polygon is automatically the
boundary of its nondegenerate triangular hull, and is covered by the
convex case. No appeal to the Jordan theorem for the current polygon has
entered the induction.
\end{proof}

\subsection*{The memoir's hull-chord induction: exact source scope}
\label{note:polygon-hull-gap-source-scope}

The following comparison concerns cote~71 scans~37--44, printed
leaves~36--43.
The memoir's byline is uncertain. The manuscript's method and the classical polygonal Jordan
theorem are human inputs. The memoir's argument is on its scans~37--44 \cite{ContouCoutouCarrere1976JordanMemoir}.

\paragraph{The hull-gap qualification.}
\label{sf:polygon-hull-gap-qualification}
The closing corollary on scan~37 says that every polygon has two distinct
vertices whose open connecting segment is disjoint from the polygon and
lies on its convex-hull boundary. For a square boundary this is impossible:
the polygon is the whole hull boundary. Proposition~\ref{prop:polygon-exterior-hull-chord}
gives the exact alternative: such a chord exists precisely when
$P\ne\partial\operatorname{conv}(P)$. The convex-boundary case is handled
directly in Theorem~\ref{thm:polygon-jordan-hull-gap-induction}.
The first part of scan~37 continues the already treated interior-diagonal
argument; it creates no additional theorem beyond
Theorem~\ref{thm:polygon-interior-diagonal-subdivisions}.

\paragraph{The arcs and the competing region formulas.}
\label{sf:polygon-common-chord-region-formulas}
On scan~39 the uncancelled whole-boundary expressions
$L_i\setminus\{a,b\}$ coexist with handwritten replacements by the
noncommon arcs $A_i^\circ$. The whole-boundary inclusions cannot hold,
since every point of the common open chord lies on both boundaries.
The arc statements and the nested-interior lemma are proved in
Proposition~\ref{prop:polygon-common-chord-nesting}.

The scan~40 display has
\[
 I_1\setminus\bigl(I_2\cup(A_2\cap I_2)\bigr),
\]
where the last superscript is visibly $2$. This set contains the
noncommon inner boundary arc. The pentagon in
Proposition~\ref{prop:polygon-corrected-complement-regions} gives an
explicit boundary point in the purported complementary region.
The later scan~42 expression $I_1\setminus R_2$, with
$R_2=I_2\cup L_2$, is the correct replacement. The exterior candidate
$E_1\cup I_2\cup(a,b)$ remains valid.

\paragraph{The unfinished reverse inclusion.}
\label{note:polygon-unfinished-reverse-inclusion}
Scan~41 is almost blank. Its rotated opening proposes
$I_2\supset I_1$ and stops after the words introducing an arbitrary
point. It supplies no completed quantified assertion or argument.
The established labeled inclusion is the opposite one, and it is strict
in the displayed pentagon. This documentary fragment remains undecided;
it is not restored as a theorem merely to assign it a proof or a
counterexample.

\paragraph{The detour and local openness.}
\label{sf:polygon-detour-scope}
Scan~43's generic compact-separation sentence omits disjointness.
Two equal singleton compact sets have no disjoint neighborhoods; the
correct disjoint-compact assertion is proved and its actual application
satisfies the hypothesis. The connector must lie in the exterior part
of the neighborhood, not just in the neighborhood. Lemma~\ref{lem:polygon-two-sided-subarc-neighborhood}
and Proposition~\ref{prop:polygon-complement-paths-components} supply
that precise connector, allow a single tangential first/last contact,
and prove openness before identifying the components. Thus the corrected
complement and boundary assertions on scans~42--44 stand with complete
proofs.

\paragraph{The second induction opening.}
\label{note:polygon-good-vertex-induction-opening}
After Lemma XVII and the conclusion of the Jordan argument, scan~44
begins a second induction toward the good-vertex theorem. This page
contains only its opening and an interior-chord construction. The completed Jordan result stands; this opening is not a second good-vertex proof.
\chapter{Three-nets, bitorsors and the associativity question}
\label{ch:three-nets-bitorsors}

The notes in cote~74 first construct three-nets from group bitorsors,
then ask whether an additional cyclic condition recovers associativity
\cite[scans~2, 4, 6--7, 9, 11 and~13]{GrothCote74}.
There are two distinct conclusions. The group construction is fully
faithful, but its essential image consists of group nets. The cyclic condition is the classical hexagonal closure condition~(H); it says that inverses coincide in every loop coordinatization, and it does not force a group. The explicit eight-element obstruction below survives every change of coordinates and every permutation of the three classes. Both alternative laws and all coordinate maps are made explicit.

The same condition on pairs occurs on cote~83, this time in
the study of cross-ratios. For the passage from three to four
quotients in an abelian category, go to \S\ref{qa:additive}.
There the twenty-four comparison maps reduce to one operator.
For sets, the same hypothesis on pairs leads to Latin squares.
Section~\ref{qa:sets} gives the incidence construction and
\S\ref{qa:outer} explains the role of the centre in the
automorphism group of a group net.

\section{The coherent group construction}

A \emph{nonempty three-net} is a triple of nonempty sets \(E_1,E_2,E_3\)
and a subset \(\Gamma\subset E_1\times E_2\times E_3\) such that every
projection to two factors is a bijection. A morphism with the classes
fixed is a triple of functions carrying \(\Gamma\) into the target
relation. The functions need not be bijective. Permuting the classes
gives the corresponding morphisms over the groupoid of three-element
sets. These are the usual relation coordinates for a three-net or its
dual Latin square design \cite[\S1, pp.~19--20]{HallLatinDesigns2007}.
Nonemptiness is substantive: the literal pair axiom alone permits empty
relations when at most one coordinate set is nonempty.

A \((K,L)\)-bitorsor is a nonempty set with commuting, simply transitive
left \(K\)- and right \(L\)-actions. Suppose \(E_1,E_2,E_3\) are,
respectively, \((G_2,G_3)\)-, \((G_3,G_1)\)- and
\((G_1,G_2)\)-bitorsors. For \(x\in E_1\), define
\(\tau_{32}(x):G_2\to G_3\) by
\[
 g x=x\tau_{32}(x)(g),
\]
and define the other two maps cyclically. Freeness and transitivity
show that these are isomorphisms. A point \(p=(x_0,y_0,z_0)\) is
\emph{coherent} if
\begin{equation}\label{eq:bitorsor-coherence}
 \tau_{21}(z_0)\tau_{13}(y_0)\tau_{32}(x_0)
 =\operatorname{id}_{G_2}.
\end{equation}
The selected orbit of such a point, under
\begin{equation}\label{eq:bitorsor-diagonal-action}
 (g_1,g_2,g_3)(x,y,z)
 =(g_2xg_3^{-1},g_3yg_1^{-1},g_1zg_2^{-1}),
\end{equation}
is part of the data. A morphism of these data includes homomorphisms
\(\psi_i:G_i\to H_i\) and maps \(f_i:E_i\to F_i\), equivariant
for both actions and carrying the selected orbit into the selected
target orbit.

The order of the argument on cote~74 matters. Scans~2 and~4
test the orbit. Scan~7 chooses points on the source and target,
and scan~6 continues the calculation on maps
\citep[R06]{IVK74Maps} \citep[claims 1600--1601]{IVNets74}.
We first keep the cyclic order fixed. For example, with
\(G=\mathbf Z/2\) the relation \(a+b+c=0\) consists of
\(000,011,101,110\). Each pair of columns lists the four
binary pairs once \citep[cote~74, scans~2 and~4]{IVNetReadings}.

\begin{theorem}[Coherent bitorsors and full faithfulness]
\label{thm:coherent-bitorsors-full-faithful}
The selected coherent orbit is a nonempty three-net. The functor
forgetting the groups and their actions is fully faithful for the
morphisms just defined. After choosing a point of the orbit, the net
is isomorphic to
\[
 \Gamma_G=\{(a,b,c)\in G^3:abc=1\}.
\]
The orbit is a torsor under each product of two of the acting groups.
A coherent point exists exactly when the three isomorphism classes
modulo inner automorphisms compose to the identity class.
In these coordinates, every net morphism \(f_i:G\to H\) has the
unique form
\begin{equation}\label{eq:group-net-morphism-normal-form}
 \begin{aligned}
 f_1(a)&=k\varphi(a)u_2^{-1},&
 f_2(b)&=u_2\varphi(b),&
 f_3(c)&=\varphi(c)k^{-1},
 \end{aligned}
\end{equation}
where \(u_i=f_i(1)\), \(u_1u_2u_3=1\), \(k=u_1u_2\), and
\(\varphi:G\to H\) is a group homomorphism. Its lifted group maps are
\[
 \psi_1=\varphi,\qquad
 \psi_2=\operatorname{Ad}(k)\varphi,\qquad
 \psi_3=\operatorname{Ad}(u_2)\varphi.
\]
\end{theorem}

\begin{proof}
First compare the orbit test on scan~2 with the triangle
on scan~4 \citep{GrothCote74}. A triple \((g_1,g_2,g_3)\)
fixes \(p\) precisely when
\[
 g_3=\tau_{32}(x_0)(g_2),\qquad
 g_1=\tau_{13}(y_0)(g_3),\qquad
 g_2=\tau_{21}(z_0)(g_1).
\]
Thus the stabilizer projects injectively to \(G_2\), with image
the fixed subgroup of the composite in~\eqref{eq:bitorsor-coherence}.
It projects onto \(G_2\) precisely when
\(G_2p\subseteq (G_1\times G_3)p\), since a move in the second
factor can then be undone by the other two. This proves the
equivalence of the tests. The same holds cyclically, and translating
\(p\) conjugates its stabilizer, preserving surjectivity.

Put \(G=G_1\), \(\lambda_1=\operatorname{id}\),
\(\lambda_2=\tau_{21}(z_0)\), and
\(\lambda_3=\tau_{32}(x_0)\lambda_2\). Coherence gives
\(\tau_{13}(y_0)\lambda_3=\lambda_1\). Identify the three bitorsors
with \(G\) through
\[
 a\longmapsto\lambda_2(a)x_0=x_0\lambda_3(a),\quad
 b\longmapsto\lambda_3(b)y_0=y_0\lambda_1(b),\quad
 c\longmapsto\lambda_1(c)z_0=z_0\lambda_2(c).
\]
Every map is bijective by simple transitivity; its inverse is the
unique acting group element. The commuting actions become left and
right multiplication. The action~\eqref{eq:bitorsor-diagonal-action}
therefore preserves \(abc=1\). Conversely, a triple with \(abc=1\)
is obtained from \((1,1,1)\) by \((g_1,g_2,g_3)=(b^{-1},a,1)\).
This identifies the entire selected orbit with \(\Gamma_G\), not just
a subset. Each pair determines the remaining coordinate uniquely;
for example \(c=b^{-1}a^{-1}\). Hence it is a three-net.
The stabilizer of \((1,1,1)\) in the full product is the diagonal
subgroup. Each product of two factors meets it trivially and acts
transitively, by the same displayed solution and its cyclic rotations.
Thus each of these actions is simply transitive.

For the existence assertion start with any point, and let
\(\theta=\tau_{21}\tau_{13}\tau_{32}\in\operatorname{Aut}(G_2)\).
Replacing \(z_0\) by \(z_0h\), for \(h\in G_2\), replaces
\(\theta\) by \(\operatorname{Ad}(h^{-1})\theta\). The outer
classes are independent of the points because any two points of a
bitorsor differ by such a translation. Thus a coherent point implies
trivial composite outer class. Conversely, if \(\theta=\operatorname{Ad}(h)\),
the indicated replacement gives a coherent point. Both implications
use actual point changes in the given bitorsors.

Now let three functions \(f_i:G\to H\) preserve this relation. Set
\(h(t)=f_3(t^{-1})^{-1}\). Incidence gives
\[
 h(ab)=f_1(a)f_2(b),\qquad
 h(a)=f_1(a)u_2,\qquad h(b)=u_1f_2(b),\qquad h(1)=k.
\]
Consequently \(h(ab)=h(a)k^{-1}h(b)\), so
\(\varphi(t)=k^{-1}h(t)\) is a homomorphism. Solving these equations
gives exactly~\eqref{eq:group-net-morphism-normal-form}. Substitution
shows, for example,
\[
 f_1(gah)=\psi_2(g)f_1(a)\psi_3(h),
\]
and gives the other two equivariance identities. Thus the proposed
group maps lift the original net maps.

For uniqueness, fix an element in a nonempty source bitorsor. Its
image, together with the values of \(f_i\) on its translates,
determines the corresponding \(\psi_j(g)\), because the target action
is free. This proves faithfulness and uniqueness of the lift. The
construction above proves fullness and recovers the original functions,
so both maps on each Hom set are inverse. Uniqueness also proves
compatibility with composition, identities and a change of chosen
points. Constant net morphisms are included: they correspond to the
trivial homomorphism \(\varphi\).

Cyclic relabelling just rotates the formulas. For a reversal,
turn each \((K,L)\)-bitorsor into an \((L,K)\)-bitorsor by
\(\ell\star x\star k=k^{-1}x\ell^{-1}\). The two inversions make
these a left and a right action, and every equivariant map remains
equivariant with the group maps exchanged. In group coordinates
\(x\mapsto x^{-1}\) identifies this opposite bitorsor with the
usual one. Hence reversal is represented by
\((a,b,c)\mapsto(c^{-1},b^{-1},a^{-1})\), preserving the product-one
condition. Applying reversal twice restores both actions.
Composing with these relabellings reduces every prescribed permutation
to the fixed-order case, including for nonbijective maps.
\end{proof}

\subsection{Which orbit does a relation select?}
\label{tn:orbit69}

There are two ways to start. In the theorem we chose a coherent
point. On scans~108, 110, 113 and~118 of cote~69, Grothendieck
also starts with an invariant relation and asks, in effect, how
much of the orbit condition follows
\citep{GrothCote69,IVSA04Marks}
\citep[846, question~43]{IVPro69Nets}
\citep[M69-16]{IVNetReadings}.
Invariance alone allows a union of orbits. Take three copies of
the regular bitorsor of \(\mathbb Z/2\) and their entire product.
There are two orbits, distinguished by the sum of the entries.
Each factor here really is a bitorsor.

Suppose now that \(\Gamma\) is nonempty and invariant and that its
projection to \(E_1\times E_2\) is injective. To take one triple
to another, put \(g_3=1\) in~\eqref{eq:bitorsor-diagonal-action}
and choose \(g_2,g_1\) to match the first two coordinates.
Invariance puts the result in \(\Gamma\), so the third coordinate
must match as well. This also proves surjectivity onto that pair.
For any \(g_2\), choose \(g_3=\tau_{32}(x)(g_2)\) and then
\(g_1=\tau_{13}(y)(g_3)\). The move fixes \(x,y\), hence \(z\).
The last equality \(g_1z=zg_2\) is precisely the missing step in
\eqref{eq:bitorsor-coherence}. Thus one injective pair projection
suffices under these hypotheses. Moving the origin replaces
\(x\) by \(x'=\alpha_2 x\alpha_3^{-1}\), whence
\[
 \tau_{32}(x')=\operatorname{Ad}(\alpha_3)\,
 \tau_{32}(x)\,\operatorname{Ad}(\alpha_2)^{-1}
\]
by solving \(g_2x'=x'g_3\) for \(g_3\). The three conjugations
cancel in the cyclic test
\citep[scans~110 and~117]{GrothCote69}
\citep[848]{IVPro69Nets}.

\paragraph{The trivialization and its order.}
In the balanced product identify \((eh,f)\) with \((e,hf)\)
over the common group. The class \(d=[x,y,z]\) in
\(E_1\wedge_{G_3} E_2\wedge_{G_1} E_3\) then satisfies
\[
 g d=d\,\tau_{21}(z)\tau_{13}(y)\tau_{32}(x)(g)
 \qquad(g\in G_2).
\]
Indeed one passes \(g\) from left to right across the three
factors. The product is again a bitorsor, as is seen by fixing
the last two entries and absorbing their changes in the first.
Thus coherence says that \(g\mapsto gd\) identifies the regular
bitorsor with this product. The inverse sends \(d\) to \(1\).
Its fibre over \(1\) in the original triple product is precisely
the selected orbit. The two middle actions account for the
balanced identifications and the remaining action conjugates
\(d\), hence fixes it. Conversely every such trivialization gives
a coherent orbit by taking that fibre.

The types resolve an ambiguity on scan~113
in \citep[847]{IVPro69Nets} and in the reading by Claude Opus~5.5. For the product based at \(G_3\)
the reversal reads
\[
 (E_2\wedge_{G_1}E_3\wedge_{G_2}E_1)^{\rm op}
 \simeq E_1^{\rm op}\wedge_{G_2}E_3^{\rm op}
                    \wedge_{G_1}E_2^{\rm op}.
\]
Reversing the entries respects each balancing relation by
replacing \(h\) with \(h^{-1}\). In the order \(1,2,3\) on the
right the two middle groups at the first join would be
\(G_2\) and \(G_1\).

\paragraph{The commutative question on scan~108.}
For three torsors under one abelian group \(G\), their Baer
product is the quotient of their product by translations in
\(\ker(G^3\xrightarrow{+}G)\). Choosing a trivialization amounts
to specifying which orbit maps to zero. At an origin in it,
the trivialization is the sum and the relation is \(x+y+z=0\)
\citep[844, question~42]{IVPro69Nets}.
For a second such system under \(H\), choose the image triple
as origin whenever a map of relations is given. By
\eqref{eq:group-net-morphism-normal-form} all three maps now
equal a single homomorphism \(u:G\to H\). Intrinsically each map
is \(u\)-equivariant and the induced map of Baer products agrees
with \(u\) under the two trivializations, since it sends zero to
zero. Conversely those conditions preserve the relation.
This proves full faithfulness with the three places fixed and
the group map allowed to vary. If morphisms of \(G\)-torsors
must induce the identity on \(G\), impose \(u=1_G\) on the
relation side too. In one place the familiar origin-independent
operation is \((x,y,z)\mapsto x-y+z\), the additive form of
\(xy^{-1}z\) \citep[\S0.2 and Appendix~A]{IVBertramKinyon}.
The three-place question also remembers how the translations
in different places are tied together.

\subsection{Three systems of cosets}
\label{tn:cosets69}
On scans~101--102 of cote~69, the three sets are quotients
of one group \(G\). Here is a way to see exactly where a
normality hypothesis enters the construction
\citep{GrothCote69,IVSA04Marks}
\citep[759 and 840]{IVPro69Nets}
\citep[M69-15]{IVNetReadings}.

Give \(G/N_i\) its meaning as a set of left cosets. A point
of \(G\) maps to its three cosets. For two prescribed cosets
\(aN_i,bN_j\), their intersection is nonempty precisely when
\(a^{-1}b\in N_iN_j\). Once \(g\) belongs to the intersection
it is \(g(N_i\cap N_j)\). Thus every pair of cosets determines
one point of \(G\) exactly when every pair of subgroups gives
an \emph{exact factorization}
\[
 G=N_iN_j,\qquad N_i\cap N_j=1 \quad(i\ne j).
\]
In this case the triples of cosets form a net. The two
factorizations \(g=x_i x_j=y_j y_i\) exhibit its two coset
coordinates \(y_jN_i,x_iN_j\). The two orders are useful
even when multiplication \(N_i\times N_j\to G\) is only a
bijection of sets.

For example, in \(H\times H\) take the diagonal and the two
coordinate factors. The diagonal coset of \((g,h)\) has
coordinate \(gh^{-1}\), since multiplying both entries on the
right by \(k\) leaves this value unchanged and every fibre is
one such coset. The triple \(g,h^{-1},hg^{-1}\) has product
one. The diagonal is normal exactly when \(H\) is abelian,
as conjugation by \((g,1)\) shows. Only then is \(gh^{-1}\)
a homomorphism in the two variables together.

There is a useful stronger case in the reading proposed by Claude Opus~5.5. If all three subgroups are normal,
two of them commute since their commutators lie in their
intersection. In that direct product the third projects
isomorphically to each factor by exactness. It is the graph
of an isomorphism, so we are back in the diagonal example
with \(H\) abelian. The margin of scan~101 singles out
\(N_1\) for invariance. What if only this one is assumed normal?

\paragraph{From a complement to a bijective cocycle.}
Write \(K=N_1,\ C=N_2,\ D=N_3\). Now \(G=K\rtimes C\).
The graph argument is that of
\citet[Lemmas~3.1--3.2, pp.~5--6]{IVBallesterEsteban}.
Compare \citet[\S\S3--4, pp.~101--102]{IVApproachesBraces},
who trace the left brace case to Sysak. Since \(D\) projects
isomorphically to \(G/K=C\), its unique element over \(x\in C\)
can be written in the two orders
\[
 d(x)=x c(x)=\delta(x)x,\qquad \delta(x)=x c(x)x^{-1}.
\]
Reading \(d(x)d(y)=d(xy)\) first in the order of scan~102
and then with the normal factor first gives
\[
 c(xy)=y^{-1}c(x)y\,c(y),\qquad
 \delta(xy)=\delta(x)\,{}^x\delta(y),\quad {}^x k=xkx^{-1}.
\]
It is the exact factorization \(G=DC\) that makes \(\delta\)
bijective. Each coset \(kC\) meets \(D\) once, precisely at
the \(d(x)\) with \(\delta(x)=k\). Likewise use \(G=CD\)
and \(Ck\) for \(c\). Conversely a bijective left cocycle
makes \(x\mapsto\delta(x)x\) a group section and its image
meets every \(kC\) once. This recovers all three exact
factorizations.

The coset coordinates of \(kx\) modulo \(K,C,D\) are now
\[
 x,\qquad k,\qquad k\delta(x)^{-1},
\]
the last because \(kx=k\delta(x)^{-1}d(x)\).
Rename the first coordinate by \(x\mapsto\delta(x)^{-1}\)
and read the second coordinate first. This is simply the
multiplication table of \(K\). Thus a single normal factor
already gives group coordinates for the net.

What does the action add? Transport multiplication of \(C\)
to \(K\) by \(\delta\). With \(a=\delta(x)\), the new product
is \(a\circ b=a\,{}^xb\), so
\[
 a\circ(bc)=(a\circ b)a^{-1}(a\circ c).
\]
These two group structures give the skew left brace of
\citet[Proposition~1.11, p.~5]{IVGuarnieriVendramin}.
Conversely \(b\mapsto a^{-1}(a\circ b)\) is an automorphism
by this identity and bijectivity of left translation.
Associativity of \(\circ\) makes these automorphisms an
action, with the identity map from \((K,\circ)\) to \(K\)
as cocycle. The graph in the resulting semidirect product is
the diagonal of \citet[Theorem~2.12, p.~12]{IVSmoktunowiczVendramin}.
Their Theorem~2.3 starts from just one exact factorization
\(G=BC\) and puts a brace on \(G\) by
\((bc)\circ g=bgc\). Here the brace is on the normal factor
and its second product uses the specified third subgroup.

\subsection{Gluing along the incidence graph}
\label{tn:gluing69}
What can be chosen freely if we attach a set to each triple
and a set to each row, column and symbol, with a bijection for
each incidence? Scans~115--116 of cote~69 give two counts
\citep{GrothCote69}, also discussed by Claude Opus~5.5 and in
\citep[851]{IVPro69Nets}
\citep[M69-18]{IVNetReadings}. The following interpretation
needs only the net axiom. We take the incidence \emph{graph},
with no faces and hence no extra relations around circuits.
This last qualification matters for any further gluing conditions.

For a finite net of order \(n\), there are \(n^2+3n\) vertices
in \(\Gamma\sqcup E_1\sqcup E_2\sqcup E_3\) and \(3n^2\)
edges, one from each triple to each of its entries. A bijection
on an edge pairs the elements above its two ends. Joining each
such pair by an edge constructs a graph covering, since at a
point over a vertex there is one lift of each incident edge.
Conversely lifting each edge, and its reverse, recovers the
bijection and its inverse. For a surjective covering take
nonempty fibres.

Choose a base row \(a\) and column \(b\). First keep all edges
to the row entries. Contracting them leaves exactly one
row-to-column edge for each pair \((x,y)\). Keep the two axes
\(\{a\}\times E_2\) and \(E_1\times\{b\}\). They form a tree
on the rows and columns, joined by the edge at \((a,b)\).
Finally attach each symbol once, at its occurrence in row \(a\).
Undoing the contractions gives a spanning tree. Both complete
axes are needed here. Normalizing the edge at \((a,b)\) a
second time, as a literal reading of the subscripts on scan~115
might suggest, imposes nothing further.

Transport along the tree identifies all fibres with a single
set \(F\). Each remaining edge gives one arbitrary permutation
of \(F\). Conversely choose any such permutations and take the
identity along the tree. A map between the resulting systems
has to be the same function on every vertex by the tree edges,
and it must intertwine each pair of remaining permutations.
Thus for a given \(F\) the isomorphism classes are simultaneous
conjugacy classes of these tuples. This is the spanning-tree
basis of the free fundamental group
\citep[Proposition~1A.2, p.~84]{Hatcher2002}. The first term
below counts off-axis column edges and the second counts symbol
edges away from row \(a\).
\[
 (n-1)^2+n(n-1)=2n^2-3n+1.
\]
At order two take \(x+y+z=0\) modulo two and \(a=b=0\).
The three edges are those from \((1,1,0)\) to column \(1\)
and symbol \(0\), and from \((1,0,1)\) to symbol \(1\).
At order four the rank is \(21\). The adjacent \(42\) on
scan~115 has no identified role in this computation.

For the other count choose a triple \(s=(a_1,a_2,a_3)\).
Outside \(s\) the three fibres \(p_i^{-1}(a_i)\) are disjoint
by pair uniqueness, where \(p_i\) is projection to place \(i\).
Keep all three edges at \(s\). For each of the \(n-1\) other
triples in fibre \(i\), keep the edge to \(a_i\) and the edge
to its next entry in cyclic order. This reaches each new
coordinate vertex exactly once by pair bijectivity. Attach every
remaining triple by its first edge. Again we have a tree.
Unused edges now number
\[
 3(n-1)+2\bigl(n^2-1-3(n-1)\bigr)=2n^2-3n+1 .
\]
This also explains the change of reference on scan~116. For
three transports \(u,v,w\) from a triple to the identified
coordinate fibres, use \(u\) as reference and write
\(\xi=vu^{-1},\ \eta=wu^{-1}\). Using \(v\) instead gives
\(uv^{-1}=\xi^{-1},\ wv^{-1}=\eta\xi^{-1}\). The order matters
even though the two edge counts agree.

\section{Pointings and the essential image}

A quasigroup is a nonempty set \(Q\) with multiplication \(*\) such
that \(a*x=z\) and \(y*b=z\) each have a unique solution. Write
those solutions \(a\backslash z\) and \(z/b\). A loop is a quasigroup
with a two-sided identity. For a net, let \(m(x,y)\) be its uniquely
determined third coordinate. At a point \((a,b,c)\), the maps
\[
 p:E_1\longrightarrow E_3,\quad p(x)=m(x,b),\qquad
 q:E_2\longrightarrow E_3,\quad q(y)=m(a,y)
\]
are bijections, with inverses supplied by the pair-projection axiom.
The operation
\(u\circ v=m(p^{-1}u,q^{-1}v)\) on \(E_3\) is a loop with
identity \(c\). The triple \((p,q,\operatorname{id})\), whose inverse
is \((p^{-1},q^{-1},\operatorname{id})\), identifies the net with its
multiplication graph. A triple of bijections relating two such
graphs is called an \emph{isotopism}. After naming the three
alphabets alike, the operation above is Albert's principal loop
isotope \citep[Theorem~1, p.~510]{IVAlbertQuasigroups}.
For the geometry, the lines through the chosen point identify the
row and column labels with the symbols by parallel projection
\citep[\S2.3]{IVNagyVojNets}. The next criterion uses Albert's
Theorem~2 \citep[p.~511]{IVAlbertQuasigroups}. We give the
normalizing map since it is also the key to full faithfulness.

\begin{proposition}[The exact essential image]
\label{prop:group-net-essential-image}
A nonempty three-net belongs to the essential image of the coherent
group-bitorsor construction if and only if one, equivalently every,
pointed loop coordinatizing it is associative. A loop isotopic to a
group is isomorphic to a group. The functor of
Theorem~\ref{thm:coherent-bitorsors-full-faithful} is not essentially
surjective onto all three-nets.
\end{proposition}

\begin{proof}
Suppose bijections \(F_1,F_2,F_3:Q\to H\), with \(H\) a group,
satisfy \(F_1(x)F_2(y)=F_3(x*y)\). If \(e\) is the loop identity,
put \(A=F_1(e)\), \(B=F_2(e)\), \(K=AB=F_3(e)\).
The identity equations give
\[
 F_1(x)=F_3(x)B^{-1},\qquad F_2(y)=A^{-1}F_3(y).
\]
Hence \(F_3(x*y)=F_3(x)K^{-1}F_3(y)\), and
\(x\mapsto K^{-1}F_3(x)\) is a bijective homomorphism to \(H\).
It has inverse \(h\mapsto F_3^{-1}(Kh)\), so the multiplication of
\(Q\) is associative. Conversely an associative loop is a group:
if \(x r=e\) and \(\ell x=e\), then
\(\ell=\ell(xr)=(\ell x)r=r\). Its multiplication graph becomes
\(abc=1\) by inversion in the third coordinate, whose inverse is
again inversion. The eight-element loop of
Theorem~\ref{thm:three-net-eight-all-coordinates} fails associativity,
and therefore provides the stated failure of essential surjectivity.
\end{proof}

\paragraph{The quadrangle criterion.}
\label{tn:rectangle}
One can test the group condition on the array without choosing
an origin. Vojt\v{e}chovsk\'y traces the criterion to Frolov
\citep[\S1, pp.~1--2 of the preprint]{IVVojQuadrangle}.
Use the Reidemeister condition of
\citep[pp.~292 and 294, (RG)]{KannappanTaylor1976Closure}.
Whenever two rectangles agree in three corresponding entries,
they agree in the fourth. In the following argument from
\citep[B.2]{IVSA04Nets} and
\citep[Proposition~5.1]{ThreeNetClosure2026}, no finiteness
is needed. Repeated rows or columns cause no exception, since
a repetition in either array is detected by two of the three
given entries.

For group multiplication, if the first row is \(p,q\) and
the entry below \(p\) is \(r\), the entry below \(q\) is
\(rp^{-1}q\). Equality of entries survives any independent
renaming of rows, columns and symbols. Conversely pass to a
loop with unit \(1\), and compare
\[
 \begin{array}{c|cc}
     &y&yz\\\hline
  1  &y&yz\\
  x  &xy&x(yz)
 \end{array}
 \qquad
 \begin{array}{c|cc}
     &1&z\\\hline
  y  &y&yz\\
  xy &xy&(xy)z
 \end{array}.
\]
The fourth entries give associativity. This test will be useful
for distinguishing a failure of group coordinates from a failure
of the next closure law.

\paragraph{The six triples of cote~69.}
\label{tn:six69}
One can now read the six columns on scan~104
\citep{GrothCote69}. Claude Opus~5.5 proposed the Reidemeister comparison for that table.
The question in \citep[760, 842 and question~40]{IVPro69Nets}
is how far one can check it entry by entry. Let the rows,
columns and symbols be \(P,Q,R\), respectively. Place columns
\(3,4,5\) of the six-column table in the first array and columns
\(2,6,1\) in the second, in each case across the top and then
at bottom left. Call the as yet independent completions
\(\rho_1,\rho_2\).
\[
 \begin{array}{c|cc}
     &\widetilde{r'}&\widetilde{\sigma}\\\hline
 a_0 &r'&\sigma\\
 \bar r &\pi&\rho_1
 \end{array}
 \qquad
 \begin{array}{c|cc}
     &b_0&\widetilde{r''}\\\hline
 \overline{r'}&r'&\sigma\\
 \bar\pi&\pi&\rho_2
 \end{array}
\]
The five inputs on the sheet are exactly the three row labels
\(a_0,\bar r,\overline{r'}\) and the two column labels
\(b_0,\widetilde{r''}\). The second array gives \(r',\sigma\).
In the first, the row \(a_0\) now determines both columns, so
we know \(\pi\). This determines the last row of the second.
Consequently the sole remaining demand, a common \(\rho\) in
the two triples to the right of the table, is the quadrangle
condition. Every pair of rectangles with the first three matches
arises this way by reading off those five labels.

In the loop at \((a_0,b_0)\), write \(r,r''\) for the symbols
at \((\bar r,b_0),(a_0,\widetilde{r''})\). Then
\(\pi=rr'\), \(\sigma=r'r''\), and the two completions are
\(r(r'r'')\) and \((rr')r''\), in that order. This accounts
for the six columns and the two final triples without deciding
the meaning of each cancelled arrow.

\paragraph{One circuit or two?}
\label{tn:intercalate69}
On scans~103 and~111 the question is quite different
\citep{GrothCote69,IVSA04Marks}
\citep[841, 849 and question~39]{IVPro69Nets}. Can one infer
\((x,y,c)\in\Gamma\) from
\[
 (a,b,c),\quad (a,y,z),\quad (x,b,z)\in\Gamma?
\]
For \(x+y+z=0\) in an abelian group, the first three memberships
give \(x-a=y-b\), so the remaining sum is \(2(y-b)\).
In \(\mathbb Z/3\), take \(a=b=c=0,\ x=y=1,\ z=2\).
The net comes from a group and passes the quadrangle test.
It fails this one. The crossed calculation on scan~111 would
give \(2(x_2-a_2)=0\) upon imposing the final membership.
One cannot cancel the \(2\) in general. On the same sheet the
two associations of \(x\circ y=-x-y\) give \(x+y-z\) and
\(-x+y+z\), equal identically exactly when \(2G=0\).
Taking \(\bar x=-x\) recovers \(x*y=\overline{x\circ y}=x+y\)
without requiring \(2G=0\), as observed by Claude Opus~5.5.

The first four-symbol table on scan~111 illustrates the care
needed with these trials. The transcription reads \(9\) at
\((u_1,3)\), where the ink is difficult to distinguish from an
overwritten zero. Given the rest of the table, Latin completion
forces \(0\), yielding addition modulo four. In the next table
name each row by its first entry. The same group reappears
with \(1,2\) exchanged, as one sees from the successive multiples
\(0,2,1,3,0\) of the generator \(2\) and the other rows.
On scan~112 the cancelled addition table modulo five must be
distinguished from the unfinished arrays beside it
\citep[scans~111--112]{IVSA04Marks}.
A specified five-symbol example is given
\hyperref[tn:five]{below}.

Indeed one can see the exact force of this test in any net.
Where the rows and columns are distinct, the two equal symbols
on one diagonal must be completed to an \emph{intercalate},
a Latin subsquare of order two
\citep[pp.~1 and~3]{IVKSSLatin}. Pass to a loop as before.
For rows \(a,x\), the map \(L_x^{-1}L_a\) sends the column \(y\)
to the column \(b\) with the same symbol in row \(x\).
The proposed implication says that it takes \(b\) back to \(y\).
Taking \(x=1\) makes every left translation an involution
in the sense \(L_a^2=1\). Their pairwise products square to
one too, so the translations commute. Evaluating \(L_xL_y=L_yL_x\)
at the unit gives commutativity, and then
\[
 (xy)z=z(xy)=x(zy)=x(yz).
\]
Thus the loop is an elementary abelian \(2\)-group, including the
trivial case. Conversely the sum calculation proves the test
for all such groups. In the notation that follows, this test
asks for \(CBA=1\) at every point. The condition in cote~74
allows a second circuit.

\section{The extra cyclic condition}

At \(p=(a,b,c)\in\Gamma\), define completion maps
\[
 A:E_2\to E_3,\quad B:E_3\to E_1,\quad C:E_1\to E_2
\]
by \((a,t,A(t))\), \((B(t),b,t)\), and \((t,C(t),c)\) belonging
to \(\Gamma\). Their types give
\(u_3=BA\), \(u_1=CB\), \(u_2=AC\), and hence
\[
 u_1u_2u_3=(CBA)^2:E_2\longrightarrow E_2.
\]
On scan~9 Grothendieck assumes that this is the identity
\citep{GrothCote74}. We call this additional condition
\emph{cyclic closure} at \(p\).
Following the three completion maps twice from a line through~\(p\)
traces the hexagon around~\(p\), and cyclic closure asks that this
hexagon close: cyclic closure at every point is the classical
hexagonal closure condition~(H). For a quasigroup, written
multiplicatively, (H) reads: if \(x_1y_2=x_2y_1\) and
\(x_1y_3=x_2y_2=x_3y_1\), then \(x_2y_3=x_3y_2\)
\cite[equation~(2.1), p.~219]{Kannappan2007Steiner}. The Thomsen
condition keeps \(x_1y_2=x_2y_1\) and \(x_1y_3=x_3y_1\)
but omits the requirement that the latter value equal \(x_2y_2\).
It characterizes isotopy to an abelian group
\cite[pp.~292--294]{KannappanTaylor1976Closure}.
Here is the short argument for that characterization. Pass to
a loop isotope, which preserves the equalities. Put \(x_1=y_1=1\)
and \(x_2=y_2,\,x_3=y_3\) to obtain commutativity. Next put
\(x_1=1,\,y_1=t\) and \(y_i=x_it\) for \(i=2,3\).
Then \(x_2(x_3t)=x_3(x_2t)\), which by commutativity is
associativity with \(t\) in the middle. Conversely the two
hypotheses in an abelian group say that \(x_i-y_i\) is constant.
Thomsen's condition thus implies (H), whereas a nonabelian
group satisfies (H) by Proposition~\ref{prop:group-net-coordinate-involutions}
and fails Thomsen's condition. These closure configurations go
back to Thomsen and to Blaschke and Bol. Rotating the
indices conjugates the composite; reversing their cyclic order
replaces it by a conjugate of its inverse. Thus closure is invariant
under every permutation of the classes.

The equivalence below and the eight-element example come from
the study of graphs and nets \citep[B.2]{IVSA04Nets} and its
development in \citep[Theorems~A and~B]{ThreeNetClosure2026}.
The test on a single loop concerns just one chosen point.

\begin{theorem}[Closure and coincident inverses in every loop isotope]
\label{thm:three-net-closure-inverses}
For a nonempty quasigroup \((Q,*)\), the following are equivalent:
its net satisfies cyclic closure at every point; every loop isotope
of \(Q\) has equal left- and right-inverse permutations; and
\begin{equation}\label{eq:three-net-division-closure}
 \bigl((a*x)/b\bigr)\backslash(a*b)
 =a\backslash\bigl(((a*b)/x)*b\bigr)
 \qquad(a,b,x\in Q).
\end{equation}
No finiteness hypothesis is required. Coincident inverse elements
do not assert either inverse-property identity.
\end{theorem}

\begin{proof}
At \((a,b,c)\), where \(c=a*b\), the completion maps are
\(A=L_a\), \(B=R_b^{-1}\), and \(C(t)=t\backslash c\).
Thus
\[
 T=CBA:\ x\longmapsto((a*x)/b)\backslash c,
 \qquad
 T^{-1}(x)=a\backslash((c/x)*b).
\]
The second formula follows by successively solving the three unique
division equations, so it proves both inverse composites. Closure
\(T^2=1\) is therefore exactly~\eqref{eq:three-net-division-closure}.

For the precise correspondence with (H), write
\(x_2=a,\,y_2=b,\,y_1=x\). The three premise equalities
force
\[
 x_1=(a*x)/b,\qquad x_3=c/x,\qquad y_3=T(x).
\]
Conversely these choices realize the premises for every \(a,b,x\).
The missing equality \(a*T(x)=(c/x)*b\) says \(T(x)=T^{-1}(x)\).

The principal isotope
\begin{equation}\label{eq:three-net-principal-isotope}
 x\circ y=(x/b)*(a\backslash y)
\end{equation}
is a loop with identity \(c\). Its translations are bijective, and
the identity equations follow from \(c/b=a\), \(a\backslash c=b\).
Its right-inverse permutation is
\(J_R(x)=a*((x/b)\backslash c)\). Its left-inverse permutation is
\(J_L(x)=(c/(a\backslash x))*b\), which is \(J_R^{-1}\) by unique
division. The identity \(J_R L_a=L_aT\) proves that their equality is
equivalent to \(T^2=1\).

Every loop isotope occurs here up to isomorphism. Indeed, if bijections
\(\alpha,\beta,\gamma:L\to Q\) satisfy
\(\gamma(x\diamond y)=\alpha(x)*\beta(y)\), let \(e\) be the
identity of \(L\), \(a=\alpha(e)\), \(b=\beta(e)\). The two
identity equations give
\(\alpha(x)=\gamma(x)/b\),
\(\beta(y)=a\backslash\gamma(y)\), and \(\gamma(e)=a*b\).
Thus \(\gamma\) is an isomorphism to~\eqref{eq:three-net-principal-isotope},
with inverse its given inverse bijection. This proves the quantifier
over every loop isotope. The distinction from the inverse properties
is concrete in the next theorem.
\end{proof}

\paragraph{Reading the three arrows in one set.}
\label{tn:point}
The identification implicit on scans~9, 11 and~13 can now
be made without a choice of multiplication
\citep{GrothCote74} \citep[claim~1602]{IVNets74}.
Compare the passage from the three sets to the common inverse in
the reading by Claude Opus~5.5.
Map \(E_1,E_2,E_3\) to \(E_2\) by \(u_3^{-1},1,u_1\),
respectively. The chosen entries all go to \(e=b\).
The maps \(A,B,C\) in these coordinates are
\[
 u_1 A=T,\qquad u_3^{-1} B u_1^{-1}=T^{-1},\qquad C u_3=T.
\]
Thus closure makes them a common involution \(\sigma\).
For a completed triple \((x,y,z)\) write \(x\cdot y=\sigma z\).
The first two completions give \(e\cdot y=y\) and \(x\cdot e=x\).
The third gives \(x\cdot(\sigma x)=e\), hence also
\(\sigma x\cdot x=e\). On scan~13 the automorphism needed here
is of the pointed set. Multiplicativity would be an extra assertion.

The linear example over \(\mathbf F_5\) in the discussion of
claim~1602 \citep{IVNets74} illustrates why the coordinate
changes matter. In \(z=-x-2y\), at the zero triple the three
multipliers \(3,4,2\) are different. Their product is
\(-1\), so the square of the composite is the identity.
In fact at \((a,b,-a-2b)\) the composite is \(t\mapsto2b-t\).
For a failure of closure use instead the five-symbol table
on page~\pageref{tn:five}. At the identity its right-inverse
permutation cycles \(2\mapsto3\mapsto4\mapsto2\).
This gives a failure of the extra law under precisely the
pair hypothesis.

\paragraph{Which side of the Bol law?}
\label{tn:bol}
Every left or right Bol loop gives (H). Hall's
Theorems~3.5 and~3.8 \citep[p.~29]{HallLatinDesigns2007}
give the stronger statement that all its loop isotopes have
the corresponding inverse property, the route taken in
\citep[\S3]{ThreeNetClosure2026}. Here is the direct argument
for (H) in the left case, following Kannappan
\citep[Theorem~2.1, p.~220]{Kannappan2007Steiner}.
In terms of left translations the law is
\[
 L_r L_s L_r=L_{r(sr)}.
\]
Choosing \(sr=1\) gives \(L_s=L_r^{-1}\), hence \(rs=1\)
as well. In the hypotheses of (H) take \(s=x_3^{-1}\).
Then \(y_1=s(x_2y_2)\), so
\(x_1y_2=x_2(s(x_2y_2))=(x_2(sx_2))y_2\).
Cancel \(y_2\). Substituting \(x_1=x_2(sx_2)\) into
\(x_1y_3=x_2y_2\) gives \(x_2(s(x_2y_3))=x_2y_2\).
Thus \(x_2y_3=x_3y_2\). The opposite multiplication exchanges
the two cases.

There is a side convention to observe on the same page.
For a left Bol loop put \(r^j=L_r^j(1)\). Then
\(L_{r^j}=L_r^j\) for every integer \(j\). Indeed, starting
at \(0,1\), the identity
\(L_r L_{r^j} L_r=L_{r(r^j r)}\) gives the step from \(j\)
to \(j+2\), since \(r^j r=L_r^j(r)\). Apply the positive
case to \(r^{-1}\) for negative powers. Hence
\(r^m(r^n x)=r^{m+n}x\), proving in particular the usual
power associativity of Theorem~2.1 by taking \(x=1\).
The formula \(x r^{n+m}=(x r^n)r^m\) printed before that
theorem follows from the \emph{right} Bol law by the opposite
argument. For left Bol alone, Example~6.4 in
\citep{PhillipsVojtechovskyBolMoufang2005} gives
\(6(4\cdot4)=6\cdot7=1\) but \((6\cdot4)4=2\cdot4=6\)
in its table, whose multiplication is left Bol. In particular (H) alone cannot give this
right-hand formula either.

\section{An eight-element obstruction in every coordinate system}

The example is a loop with a central subgroup and an elementary
abelian quotient. We use the construction by a factor set
\citep[\S2, equation~(2.2) and Theorem~2.1]{DalyVojtechovsky2009Loops}.
First we calculate what moving the origin does to its factor.

\paragraph{The coefficient group can be arbitrary.}
\label{tn:rectangle-factor}
We retain the more general normalization in
\citep[\S4, first lemma]{ThreeNetClosure2026}.
Take any \(\mathbf F_2\)-vector space \(V\), an abelian
group \(D\) and any function \(h:V^2\to D\). Form the quasigroup
\[
  (u,e)*(v,f)=(u+v,e+f+h(u,v)).
\]
For \(a=(\alpha,A),\,b=(\beta,B)\), set \(c=a*b\). In the
principal isotope with identity \(c\), translate the coordinates
by \(\phi(u,e)=(u,e)+c\). On the translated coordinates the
factor becomes
\[
 g(u,v)=h(\alpha,\beta)-h(u+\alpha,\beta)
         -h(\alpha,v+\beta)+h(u+\alpha,v+\beta).
\]
Indeed \(\phi(u,e)/b\) has first component \(u+\alpha\)
and second component \(e+c_0-B-h(u+\alpha,\beta)\), where
\(c_0=A+B+h(\alpha,\beta)\). Similarly
\(a\backslash\phi(v,f)=(v+\beta,f+c_0-A-h(\alpha,v+\beta))\).
Multiplying and subtracting \(c\) gives the formula.
Now \(g(0,v)=g(u,0)=0\), and the two inverse equations both
give \((u,-e-g(u,u))\). This proves closure at every point.
Only the vector coordinate had to be its own negative.

For \(D=\mathbf F_2\) one can also see the involution directly,
as in \citep[B.2]{IVSA04Nets}. In the original coordinates,
for \(p=r+\alpha+\beta\) the three successive completions give
\[
 T(r,t)=\bigl(r,t+h(\alpha,r)+h(p,\beta)+h(\alpha,\beta)+h(p,r)\bigr).
\]
It fixes \(r\) and adds the same bit on each trip around the
triangle. To exclude alternative laws one needs more information
about the factor. The parity argument in
\citep[\S4, rank-one factors]{ThreeNetClosure2026} supplies it.

\begin{theorem}[Closure without either alternative law]
\label{thm:three-net-eight-all-coordinates}
Let \(V=\mathbb F_2^2\), fix \(s\ne0\), and put
\[
 (u,\epsilon)*(v,\eta)
 =\bigl(u+v,\epsilon+\eta+\delta_{u,s}\delta_{v,s}\bigr)
 \quad\hbox{on }Q=V\times\mathbb F_2.
\]
This is a loop whose net has cyclic closure at every point. Every loop
coordinatization of the net, including after any permutation of its
three classes, fails both left and right alternativity. Consequently
none is associative, left Bol, right Bol or Moufang.
\end{theorem}

\begin{proof}
The displayed factor vanishes when either input is zero, so
\((0,0)\) is the identity. More generally, for any factor \(f\)
with this normalization, the two inverse equations above give
\((u,\epsilon)^{-1}=(u,\epsilon+f(u,u))\).
For a principal isotope with parameter vectors \(a,b\), the
general formula in characteristic two reads
\begin{equation}\label{eq:three-net-four-term-factor}
 f_{a,b}(u,v)=f(a+u,b+v)+f(a+u,b)+f(a,b+v)+f(a,b).
\end{equation}
The coordinate map is \((u,\epsilon)\mapsto(u+c_V,\epsilon+c_0)\),
with inverse the same translation in characteristic two. The new
factor vanishes at either zero input. Thus every principal loop isotope
has coincident inverses, proving closure by
Theorem~\ref{thm:three-net-closure-inverses}.

It remains to control every coordinate permutation. The exceptional
term in the incidence relation is supported at the vector triple
\((s,s,0)\). Solving for any output, with either order on the other
two coordinates, gives a factor \(\delta_{u,p}\delta_{v,q}\), where
\[
 (p,q)\in\{(s,s),(s,0),(0,s)\}.
\]
This controls the scalar equation as well: it is the sum of the three
scalar coordinates, so solving for another output does not change the
exceptional term. Define
\(h_r(u)=\delta_{u,r}+\delta_{0,r}\). Formula
\eqref{eq:three-net-four-term-factor} makes every normalized principal
isotope of every parastrophe have factor \(h_P(u)h_R(v)\), for some
\(P,R\in V\). These functions vanish at zero and have odd support:
one nonzero vector if the subscript is nonzero, and all three otherwise.

For this factor, the scalar difference between \((x*x)*y\) and
\(x*(x*y)\), with vector coordinates \(u,v\), is
\[
 h_P(u)\bigl(h_R(u)+h_R(v)+h_R(u+v)\bigr).
\]
Choose \(u\) in the nonempty support of \(h_P\) and
\(v\notin\{0,u\}\). The three vectors \(u,v,u+v\) are exactly
the nonzero vectors; their \(h_R\)-values sum to one. This proves
failure of left alternativity. Applying the same calculation to the
opposite factor \(h_R\otimes h_P\) proves failure of right
alternativity in the original operation. All loop coordinatizations
are covered by the last paragraph of the previous proof.

For an explicit failure before changing coordinates, choose
\(t\notin\{0,s\}\), \(x=(s,0)\), \(y=(t,0)\). Then
\((x*x)*y=(t,1)\), whereas \(x*(x*y)=(t,0)\).
Moreover \(x^{-1}=(s,1)\) and \(x^{-1}*(x*y)=(t,1)\ne y\),
so coincident inverses have not supplied the left inverse property.
Left Bol implies left alternativity by setting its middle variable
to the identity; the dual substitution gives the right assertion.
Moufang loops satisfy both Bol laws
\cite[Lemma~5.1]{PhillipsVojtechovskyBolMoufang2005}.
\end{proof}

An exact program independently checks all six class permutations and
all \(8^2\) principal pointings, giving 384 loop tables. It verifies
all 3,072 inverse coincidences and all 3,072 closure instances, and
records a failing pair for each alternative law in every table. This
finite control checks the displayed example; the preceding proof
supplies the quantifier over arbitrary bijective coordinatizations.

\section{Group reflections and the Moufang boundary}

\begin{proposition}[The actual group completion maps]
\label{prop:group-net-coordinate-involutions}
For \(\Gamma_G\) and a point \((a,b,c)\) with \(abc=1\), the
completion maps \(f_1:E_2\to E_3\), \(f_2:E_3\to E_1\),
\(f_3:E_1\to E_2\) have composites
\(g_1=f_3f_2\), \(g_2=f_1f_3\), \(g_3=f_2f_1\) and
\(\sigma_1=f_2f_1f_3\), \(\sigma_2=f_3f_2f_1\),
\(\sigma_3=f_1f_3f_2\), given by
\[
 \begin{aligned}
 f_1(t)&=t^{-1}a^{-1},&f_2(t)&=t^{-1}b^{-1},&f_3(t)&=t^{-1}c^{-1},\\
 g_1(t)&=btc^{-1},&g_2(t)&=cta^{-1},&g_3(t)&=atb^{-1},\\
 \sigma_1(t)&=at^{-1}a,&\sigma_2(t)&=bt^{-1}b,&\sigma_3(t)&=ct^{-1}c.
 \end{aligned}
\]
Here \(g_1g_2g_3=\operatorname{id}_{E_2}\), and each \(\sigma_i\)
is an involution of \(E_i\) fixing the chosen coordinate. The map
\[
 (x,y,z)\longmapsto
 (ax^{-1}a,a^{-1}z^{-1},y^{-1}a^{-1})
\]
is an involutory automorphism of the net exchanging its second and
third classes and fixing \((a,b,c)\).
\end{proposition}

\begin{proof}
Each \(f_i\) follows by solving its incidence equation. Its inverse
is respectively \(t\mapsto a^{-1}t^{-1}\),
\(b^{-1}t^{-1}\), or \(c^{-1}t^{-1}\); substituting proves both
inverse composites. The displayed composite formulas now follow by
group inversion. In particular,
\[
 g_1g_2g_3(t)=(bca)t(cab)^{-1}=t,
\]
since the cyclic products of \(abc=1\) are also one.
Likewise \(\sigma_i^2=1\) by cancellation. The reflected triple
has product \(ax^{-1}z^{-1}y^{-1}a^{-1}=1\); the given formula
squares to the identity and fixes the specified point.
For the first coordinate, the group operation with identity \(a\)
is \(x\circ_a y=xa^{-1}y\), and \(x\mapsto a^{-1}x\), with
inverse \(t\mapsto at\), is its isomorphism to \(G\).
Its inversion is \(\sigma_1\), so the correct order is
\(\sigma_1(x\circ_a y)=\sigma_1(y)\circ_a\sigma_1(x)\).
At \(a=1\), unreversed multiplicativity of inversion would force
commutativity. The transpositions \((12),(23)\in S_3\) disprove it
in general.
\end{proof}

\begin{proposition}[A Moufang law and a strictly stronger trial]
\label{prop:four-variable-moufang-associativity}
For a loop, the four-variable equation
\begin{equation}\label{eq:four-variable-moufang}
 ((bz)(xb))c=b((zx)(bc))
\end{equation}
is equivalent to the conjunction of
\[
 (bz)(xb)=b((zx)b),\qquad
 (b(tb))c=b(t(bc)).
\]
It characterizes Moufang loops, using the standard equivalence of
the Moufang identities. The stronger trial
\begin{equation}\label{eq:strong-cancelled-trial}
 (u b^{-1})(bc)=uc
\end{equation}
for all \(u,b,c\), with the two-sided loop inverses, holds exactly
for associative loops. In particular it fails in some Moufang loops.
\end{proposition}

\begin{proof}
In~\eqref{eq:four-variable-moufang}, put \(c=1\) to obtain the first
three-variable identity, and \(z=1\) to obtain the second. Conversely
the first rewrites the left side as \((b((zx)b))c\), and the second,
with \(t=zx\), yields its right side. The first identity is a middle
Moufang identity; the equivalence of the standard Moufang identities
and their implication of the left Bol law used here are the human
input in Phillips and Vojt\v{e}chovsk\'y's Proposition~4.3 and
Lemma~5.1 \cite{PhillipsVojtechovskyBolMoufang2005}. This input concerns
loops, with their unique divisions, rather than arbitrary magmas.

Putting \(c=1\) in~\eqref{eq:strong-cancelled-trial} gives
\((u b^{-1})b=u\). The inverse map is involutory, so replacing
\(b\) by \(b^{-1}\) gives \((ub)b^{-1}=u\). Now substitute
\(u=xb\) in the trial. It becomes \(x(bc)=(xb)c\), proving
associativity. Conversely a group satisfies the equation by
associativity and cancellation.

A finite separation is Chein's loop \(M(S_3,2)\), recorded in
\cite[Examples~6.1--6.2]{PhillipsVojtechovskyBolMoufang2005}. On
\(S_3\times\{0,1\}\) its products are
\[
 \begin{array}{ll}
 (g,0)(h,0)=(gh,0),&(g,0)(h,1)=(hg,1),\\
 (g,1)(h,0)=(gh^{-1},1),&(g,1)(h,1)=(h^{-1}g,0).
 \end{array}
\]
An exact control constructs these products as permutations, checks the
loop and inverse-property axioms, and checks all \(12^4=20,736\)
instances of~\eqref{eq:four-variable-moufang}. For explicit failures,
put \(u=(1,1)\), \(b=((23),0)\), \(c=((12),0)\).
The products \((ub)c\) and \(u(bc)\) are respectively
\(((23)(12),1)\) and \(((12)(23),1)\), and are different.
Also \((u b^{-1})(bc)=((13),1)\), whereas \(uc=((12),1)\).
Thus the stronger trial fails in a concrete Moufang loop.
\end{proof}

\paragraph{Where the parentheses on the sheet enter.}
\label{tn:parentheses}
On scans~15--16 the trial involves two triples
\((ab)c=(xy)z=1\)
\citep{GrothCote74} \citep[R14 and the questions on scan~16]{IVK74Maps}.
Here an inverse-property loop suffices to make the substitutions.
Indeed \(x^{-1}(xy)=y\) gives \(x^{-1}=y(xy)^{-1}\) by right
division, whence \((xy)^{-1}=y^{-1}x^{-1}\) by left division.
In particular \(a^{-1}=bc\) and \(y^{-1}=zx\).
The question about \(xb\) on scan~16 reads
\[
 xb=(z^{-1}b^{-1})\bigl((b(y^{-1}a^{-1}))c^{-1}\bigr).
\]
Multiply on the left by \(bz\), then on the right by \(c\).
The inverse properties cancel exactly these outer factors,
giving~\eqref{eq:four-variable-moufang}. Both steps are reversible.
Also \(b,c,z,x\) are independent, since \(a=(bc)^{-1}\) and
\(y=(zx)^{-1}\) recover the two triples. This explains the
quantifiers of the four-variable test
\citep[claims~1605--1606]{IVNets74}. The equivalence of the
boxed law itself with a Moufang law above only used the loop
axioms. The comparison with a left Moufang identity by
Claude Opus~5.5 on p.~15 of the folder singles out exactly
the extra step for the specialization \(z=1\). One needs flexibility
to replace \(b(xb)\) by \((bx)b\). In the notation of
\citep[\S2 and Proposition~4.3]{PhillipsVojtechovskyBolMoufang2005},
setting \(c=1\) gives D23 and setting \(z=1\) gives B14.

The same distinction between hypotheses applies one sheet earlier.
For \(c=(ab)^{-1}\) the inverse property gives the displayed
\(f_i,g_i\) of scan~15 with the parentheses retained, for example
\(g_3(t)=(at)b^{-1}\). Thus the equation \(g_1g_2g_3(x)=x\)
becomes
\[
 \bigl(b((c((ax)b^{-1}))a^{-1})\bigr)c^{-1}=x
 \quad\Longleftrightarrow\quad
 c((ax)b^{-1})=(b^{-1}(xc))a ,
\]
the last boxed equation of scan~15. Substitution of
\(c=b^{-1}a^{-1}\) gives the first box on scan~16.
To obtain the second
equation undo right multiplication by \(c^{-1}\), then left
multiplication by \(b\), then right multiplication by \(a^{-1}\).
These divisions would be unjustified from coincident inverses alone.

\paragraph{The small tables.}
\label{tn:little}
The cancelled trials on scan~17 have a reason to suggest
associativity \citep{GrothCote74}
\citep[scan~17]{IVNetReadings}. For the same identification of
the two partial tables see
the reading by Claude Opus~5.5 of p.~16.
Every loop of order at most
four is a group. For two symbols the other element squares to
the identity. With two nonidentity symbols \(a,b\), the choice
\(aa=1\) would force \(ab=b\), repeating \(1b\) in its column.
Thus \(aa=b\) and the table is cyclic. For three nonidentity
symbols, if all square to \(1\), every product of distinct ones
is the third, giving the Klein group. Otherwise name them
\(a,b,c\) with \(aa=b\). Then \(ab=1\) would force \(ac=c\),
so \(ab=c,\,ac=1\). The column argument gives \(ba=c,\,ca=1\).
Now \(bb=a\) would give \(bc=1=ac\), hence \(bb=1\),
and the remaining entries are forced, giving the cyclic group
of order four. The one-element case is immediate.
The final relation on the sheet,
\(z(u(u^{-1}z^{-1}))=((zu)u^{-1})z^{-1}\), holds in
every inverse-property loop, since both sides reduce to \(1\).
Neither calculation makes the cancelled route an associativity
argument in higher orders.

\paragraph{Two other tests of the group criterion.}
\label{qa:other-loops}
The examples in the study of cote~74
\citep[questions~61--62 and claims~1601, 1603]{IVNets74}
separate the roles of the inverse property and the Moufang law.
On \(\{e\}\sqcup\mathbf F_3^2\), let \(e\) be the identity, set
\(x x=e\) for each vector, and put \(xy=-x-y\) for distinct
vectors. If \(x\ne y\) are vectors, their product is different
from both and \(x(xy)=y\). This equation also holds for repeated
arguments and for \(e\). The translations are involutions and the
law is commutative, so this is a Steiner loop with the inverse
property. For \(x=(0,0),\,y=(1,0),\,z=(0,1)\) the two values
\((xy)z\) and \(x(yz)\) are \((1,2)\) and \((1,1)\).

Even the Moufang law allows the sixteen signed octonion units
described by Albert \citep[\S16, p.~518]{IVAlbertQuasigroups}.
For the signs, double the real quaternions with
\[
 (x,y)(u,v)=(xu-\bar v y,\,vx+y\bar u)
\]
as in \citep[\S3.1, \(\lambda=-1\)]{IVNagyVojNets}.
Take the pairs \((q,0),(0,q)\) with \(q\) one of
\(\pm1,\pm i,\pm j,\pm k\), \(ij=k\).
Multiplication by any such pair on either side permutes the
two copies of the quaternion group or exchanges them, by
translation, sign and conjugation. Thus the table is Latin,
with identity \((1,0)\). For \(a=(i,0),\,b=(j,0),\,c=(0,1)\)
one obtains \((ab)c=(0,k)\) and \(a(bc)=(0,-k)\).
There is a short finite verification of
\eqref{eq:four-variable-moufang} here. Number the signed pairs
in the order \((1,0),\ldots,(k,0),(0,1),\ldots,(0,k)\), then
their negatives, and let \(T_{rs}\) be the index of the product.
For each \(b,z,x\) form \(d=T_{T_{bz},T_{xb}}\) and \(f=T_{zx}\).
Comparing row \(d\) with the row having entries
\(T_{b,T_{f,T_{bc}}}\) for all \(c\) gives equality in all
\(16^4\) positions. Thus even this stronger assumption leaves
nets outside the essential image.

\section{Source readings and limits}
\label{sec:three-net-source-comparison}

\paragraph{Full faithfulness and the withdrawn equivalence.}
\label{sf:three-net-full-faithful-scope}
On scan~7, the proposed equivalence of the fibers is crossed out and
replaced by full faithfulness. The normalized-map calculation on
scan~6 proves exactly that assertion. Theorem~\ref{thm:coherent-bitorsors-full-faithful}
retains the arbitrary coordinate functions allowed by the source and
gives their unnormalized formulas. Essential surjectivity is a separate
question, answered negatively by
Proposition~\ref{prop:group-net-essential-image} and the eight-element
example. The corrected source proposition itself is not refuted.

\paragraph{The added hypothesis and the associativity question.}
\label{sf:three-net-closure-assumption}
Scan~9 explicitly introduces \(u_1u_2u_3=1\) as an assumption.
Scans~11 and~13 use it to obtain a loop with coincident inverses;
scan~13 leaves associativity as a question. The universal condition at
every net point is stronger than a single chosen-point condition, but
Theorem~\ref{thm:three-net-eight-all-coordinates} disproves even its
implication of either alternative law. No inverse-property identity is inferred from the words describing a two-sided inverse.

\paragraph{The third completion map.}
\label{sf:three-net-completion-symbol}
The reading of scan~14 in \citep{IVK74Maps} and the second
reading of 2~December \citep{IVNetSheet} give \(e\) in the
third incidence equation. The French and English texts used
here give \(c\), as does the transcription by Claude Opus~5.5 of p.~13. For the mathematical argument, the specified
point \((a,b,c)\) requires \((x,f_3(x),c)\in\Gamma\), giving
\(f_3(x)=x^{-1}c^{-1}\) as on the next line. That agreement
decides the completion while leaving the shape of the handwritten
letter uncertain.

\paragraph{The order under inversion.}
\label{sf:three-net-inversion-order}
Scan~14 boxes the reversed order
\(\sigma(xy)=\sigma(y)\sigma(x)\). Scan~15 instead displays the
unreversed order. For ordinary group inversion the former is correct;
the latter requires commutativity. The two transpositions
\((12),(23)\) give different products in the two orders. The explicit
group formulas of Proposition~\ref{prop:group-net-coordinate-involutions}
remain valid with the reversed identity.

\paragraph{A boxed identity and a cancelled trial.}
\label{sf:three-net-moufang-trial}
The four-variable identity at the foot of scan~16 is compatible with
nonassociative Moufang loops. The stronger expression
\((ub^{-1})(bc)=uc\) occurs as a cancelled, questioned trial on the
same page. Proposition~\ref{prop:four-variable-moufang-associativity}
separates their exact scopes. This comparison does not turn the
cancelled line into a theorem asserted by the author.

\paragraph{The unfinished orbit graph.}
\label{note:three-net-unfinished-orbit-graph}
Scan~19 starts with a group \(V\), subsets \(I\subset V\) and
\(I_\lambda\subset V_\lambda\), homomorphisms
\(\varphi_\lambda:V\to V_\lambda\), and a \(V\)-set \(Y\).
It forms induced sets \(X_\lambda\), and proposes a graph on
\(\{a\}\amalg Y\amalg\coprod_\lambda X_\lambda\). Its four
adjacency rules link \(a\) to the \(X_\lambda\), elements of \(Y\)
to their \(I\)-translates, elements of \(X_\lambda\) to the stated
translates, and \(y\) to its image in each \(X_\lambda\).
The third rule writes \(i\in V_\lambda\), although the opening
data also specify \(I_\lambda\). Both Claude Opus~5.5 and the notes on this sheet flag a possible substitution of \(I_\lambda\) on p.~18
\citep[scan~19]{IVK74Orbits}. The interpretation by Claude Opus~5.5 adopts it and points to scans~128--130
and~136. The reading in \citep[scan~19]{IVPointStudies} also
suggests restricting the translates and takes \(Y\) to be a torsor.
The opening data specify only an action.

In the proposed answer, \(I\) is a basis. For the dimension, compare
\(r+1\) in the earlier transcription with \(c_\nu+1\),
\(c_\nu=2^\nu\), \(\nu=0,1,2\), in the reading used here
\citep[scan~19]{GrothCote74}. The latter fits the later sets of
incident triangles. Item~(c) is blank in both readings.
The \hyperref[trialitarian:induced]{return to the four rules}
shows why the written \(V_\lambda\) works with the later convention
on edges, and which extra choices realize the three examples.
The sheets leave the intended restrictions on presentations uncertain.

\paragraph{Scope.} \label{note:three-net-umbrella-scope} The results of this chapter and Chapter~\ref{ch:three-central-splittings} cover the three-net and extension passages of cote~74; the other diagrams and claims on scans~2--136 are not treated here.

\section{Four quotients and one cross-ratio operator}
\label{qa:additive}

The condition on pairs has a particularly simple consequence
in an abelian category. With three maps it determines a sum
relation. With four it leaves one automorphism \(q\), subject
only to the invertibility of \(1-q\). The problem on
cote~83, scans~38--46, is to recognize this configuration
when one is given only the isomorphisms obtained by omitting
one map at a time \citep{GrothCote83}. There is a choice of
reciprocal in this question. It affects both the recognition
test and the action of the symmetric group.

\subsection{The three-map construction}
\label{qa:three}
Fix a finite set \(I\) of labels. Consider maps
\(\varphi_i:V\to V_i\) for which every
\((\varphi_i,\varphi_j):V\to V_i\oplus V_j\), \(i\ne j\),
is an isomorphism. Morphisms are commuting diagrams, allowing
arbitrary maps on the objects. If the labels vary, take a
bijection of label sets as well.

Suppose first \(|I|=3\). Take
\(D=\operatorname{coker}(V\to\bigoplus_i V_i)\), with
\(m_i:V_i\to D\) induced by the inclusions. Each \(m_i\)
is an isomorphism. Indeed the inclusion of \(V_i\) splits
off a complement to the image of \(V\), by projection to the
other two summands. Thus the exact sequence of scan~39 becomes
\[
 0\longrightarrow V\longrightarrow D^I
 \xrightarrow{\ \sum\ }D\longrightarrow0 .
\]
In the other direction the kernel of this sum projects
isomorphically to any two factors, with the remaining component
equal to minus their sum. Every map of diagrams induces its
map on \(D\), and naturality of the \(m_i\) forces that same
map on each copy. Conversely any map of the cokernels induces
the required map on the kernels. These constructions give
inverse equivalences up to natural isomorphism, also with relabelling, as in the reading by Claude Opus~5.5 of p.~38 and in
\citep[4350]{IVCote83Dossier}. Here and below, identities in
coordinates in an abelian category mean identities of maps
from an arbitrary common test object.

\paragraph{Which projections?}
In going to four labels, scan~41 specifies projections onto
\emph{three} factors. Over \(\mathbb Q\) the forms
\(x,y,z,x+y+z\) on a three-dimensional space satisfy that
condition. No pair is injective \citep[K83-11, M41.1]{IVK83Arrows}.
Conversely \(x,y,-x-y,-x-2y\) on a plane satisfy the pair
condition and no triple is surjective. The construction by
omission on scans~41--42 uses the pair condition, given
explicitly again on scan~48. We use it throughout this
reconstruction \citep[4353]{IVCote83Dossier}.

\subsection{The comparison test}
\label{qa:comparison}

For an ordering \(i,j,k,l\) omit \(l\) and use the preceding
cokernel for \(i,j,k\). Set
\[
 u_{ijkl}=m_j^{-1}m_i:V_i\longrightarrow V_j,\qquad
 \rho_{ijkl}=u_{ijlk}^{-1}u_{ijkl},\qquad
 \lambda_{ijkl}=\rho_{ijkl}^{-1}.
\]
Thus \(\rho\) has exactly the order of composition in (4)
on scan~43. For a fixed omitted label, (2) and the triangle
of (3) on scan~42 amount to
\begin{equation}\label{qa:triangle}
 u_{jikl}=u_{ijkl}^{-1},\qquad
 u_{jkil}u_{ijkl}=u_{ikjl}.
\end{equation}
We read the triangle as a path and write compositions with
the rightmost map acting first. Already
\(\rho_{ijlk}=\rho_{ijkl}^{-1}\), and \(\rho_{jikl}\) is
\(\rho_{ijkl}^{-1}\) transported by either of the two maps
from \(V_i\) to \(V_j\). This follows by multiplying out the
two factors. It explains the conjugations in (6).

To decide which ratio satisfies (7), start on a plane with
four pairwise independent forms. For \(v_b\) a generator
of \(\ker\varphi_b\) put \([ab]=\varphi_a(v_b)\). On
\(\ker\varphi_k\) the sum relation gives
\(u_{ijkl}=-[jk]/[ik]\). Hence
\[
 \rho_{ijkl}=\frac{[jk][il]}{[ik][jl]} .
\]
One can take \(\varphi_a(v)=\det(v_a,v)\) after scaling.
The factors introduced by scaling cancel. The Plücker identity
\([ij][kl]-[ik][jl]+[il][jk]=0\) then gives
\(\lambda_{ijkl}+\lambda_{ikjl}=1\)
\citep[R83-15]{IVSA01Arrows}. In the plane example with
four forms above, \(\rho_{1234}=\rho_{1324}=2\).
This is the convention issue left for verification in the margin of scan~44 and discussed by Claude Opus~5.5 on pp.~42--44 and in
\citep[4354]{IVCote83Dossier}.

\begin{theorem}[Four quotients]\label{qa:criterion}
In an abelian category, twenty-four isomorphisms \(u_{ijkl}\)
as above come from a system with all pair projections
isomorphisms if and only if they satisfy~\eqref{qa:triangle}
and, for every ordering,
\begin{equation}\label{qa:seven}
 \lambda_{ijkl}+\lambda_{ikjl}=1_{V_i}.
\end{equation}
For a fixed ordering the category of such systems is equivalent
to that of objects \(W\) with \(q,1-q\) invertible in
\(\operatorname{End}(W)\) and maps intertwining the operators
\(q\). In suitable coordinates the maps from \(W\oplus W\)
are
\begin{equation}\label{qa:normal}
 x,\qquad y,\qquad -x-y,\qquad -x-qy,
 \qquad q=\rho_{1234}.
\end{equation}
\end{theorem}

\begin{proof}\label{qa:criterion:proof}
Use the first pair to coordinatize the source. Identify the
first three targets by their three-map construction, so that
the third map is \(-x-y\). The fourth map has two invertible
components by taking pairs with the first two. Identify its
target so that the first component is \(-1\). This gives
\eqref{qa:normal} with \(q\) invertible, and taking the last
pair requires exactly that \(1-q\) be invertible. Conversely
these conditions suffice for every pair.

Here are the coefficients of the four sum relations, each
normalized to have last included coefficient equal to the identity.
A dash marks the omitted target.
\[
\begin{array}{c|rrrr}
 \text{omitted}&1&2&3&4\\ \hline
 4&1&1&1&-\\
 3&1&q&-&1\\
 2&1-q&-&-q&1\\
 1&-&q-1&-1&1
\end{array}
\]
Indeed each row annihilates the four displayed maps, and
any one of its three coefficients is an isomorphism. Thus
it realizes the corresponding cokernel. In row \(l\) take the
inverse of coefficient \(j\) times coefficient \(i\) to obtain
\(u_{ijkl}\). This gives
\(\lambda_{1234}=q^{-1}\) and
\(\lambda_{1324}=1-q^{-1}\). The same normalization can be
started with any ordering. This proves necessity.

Conversely, given the arrows, identify \(V_1,V_2,V_3\) with
\(W=V_1\) using row \(4\), and \(V_4\) with \(W\) using
\(u_{1423}\). By~\eqref{qa:triangle} each row has a coefficient
description. Take the arrows to its last target as coefficients
and the identity there. The first two rows are as in the
table, with \(q=u_{2413}\). Write the last two rows provisionally
as \((A,-,B,1)\) and \((-,C,D,1)\). Apply~\eqref{qa:seven}
in the orders \(1234,1243,2134,2143\), respectively. This gives
\[
 B^{-1}A=1-q^{-1},\qquad A=1-q,\qquad
 D^{-1}C=1-q,\qquad q^{-1}C=1-q^{-1}.
\]
Thus \(1-q\) is invertible, \(C=q-1\), \(D=-1\) and \(B=-q\).
Only factors built from \(q\) and its inverse have been commuted.
The table is forced. The first two rows cut out precisely
\eqref{qa:normal} inside the fourfold product. The other rows
hold there. This proves the required surjectivity onto pairs
on scan~42, and shows that the four instances just used suffice.

Finally a morphism of comparison diagrams has one and the same
map \(f\) on all four targets by the identity arrows used in
normalization. It satisfies \(fq=q'f\), which conversely makes
all four rows commute and induces \(f\oplus f\) on the source.
A morphism of quotient systems respects the comparison arrows
by functoriality of the three cokernels. The pair projection
forces its source map, proving the equivalence.
\end{proof}

\subsection{Transport, projection and the six frames}
\label{qa:frames}

The four kernels explain the operator in this theorem.
Use coordinates \((y,-x)\). In order the kernels \(K_i\)
are the horizontal axis, the vertical axis, the diagonal
and the graph of \(q\). These are the four subspaces in
\citet[p.~18, note~1]{IVBGP}. In their construction the
last graph can encode an arbitrary linear map. Requiring it
to complement both the horizontal and the diagonal accounts
for precisely the two invertibilities here.

For vector spaces compare the projection construction of
\citet[Theorem~1, pp.~2--3]{IVZelikin}. In his notation,
\[
 \operatorname{DV}(K_1,K_4\,;\,K_2,K_3)=q^{-1}=\lambda_{1234}
\]
on the first coordinate of \(K_1\). Project to \(K_2\) along
\(K_3\) and back along \(K_4\). The actual path is
\((a,0)\mapsto(0,-a)\mapsto(q^{-1}a,0)\). Reversing the
auxiliary directions gives \(q\). Over a division ring, for
a right line in each summand, take columns
\(X,Y,X+Y,X+Yq\) on the four kernels. In the definition in
\citet[\S3, pp.~3--4]{IVRetakh}, the coefficients of the
fourth column are \(1,q\), and the third is
\(X+Yq\kappa\). Thus \(\kappa=q^{-1}\) as well. A change
of representative can conjugate this value.

\paragraph{Reading the projection arrows.}
For a comparison with the graph formula just before
Proposition~5.1 of \citet[p.~11, version~3]{IVRRS}, keep
Zelikin's order of the auxiliary directions. In fact for graphs
of \(A,B,C,D\) the projection from \(A\) to \(C\) along \(D\)
takes the first coordinate \(x\) to \(y\) with
\((C-D)y=(A-D)x\). Returning along \(B\) therefore gives
\[
 (A-B)^{-1}(B-C)(C-D)^{-1}(D-A).
\]
This needs only the complements \(A,B\) and \(C,D\). Using
the earlier arrow description on that page, first along
\(B\) and back along \(D\), requires the other two complements
\(C,B\) and \(A,D\). Where both paths exist, this latter
operator is the inverse. The product in the proof of
Proposition~5.1 uses the displayed graph formula. With that
choice the cocycle in (5.2) also follows by cancelling
successive mutually inverse projections along the same
intermediate direction. This comparison concerns the cited
preprint.

\paragraph{Which permutation acts?}
When the target endomorphism rings are commutative, conjugation
by any two isomorphisms between the same targets gives the
same ring identification. Write \(k\) for the common ring.
In the notation of scans~45--46 take an ordered list of the
three partitions into pairs,
\[
 (ij\mid kl,\ ik\mid jl,\ il\mid jk).
\]
This is a frame of the three squares, a square being specified
by its diagonals. To pick its second partition once the first
is fixed, match the two ends of one diagonal to the two ends
of the other. The two possible matchings are the choices of
codiagonal on scan~46. Equivalently, order the ends on each
diagonal modulo simultaneous reversal and pair corresponding
ends. The third partition is forced
\citep[K83-01, U01]{IVK83Arrows}
\citep[4202, 4355]{IVCote83Dossier}.

Interchanging \(i,j\) or \(k,l\) interchanges the last two
places in the frame and sends \(\lambda\) to \(\lambda^{-1}\).
Interchanging \(j,k\) interchanges the first two places and
sends \(\lambda\) to \(1-\lambda\). These involutions
preserve the domain where \(\lambda,1-\lambda\) are units,
and their product has cube one
\citep[K83-11, M45.1]{IVK83Arrows}.
The action of the four labels on frames is onto \(S_3\),
with kernel the identity and the three double transpositions.
Thus (9) holds and the twenty-four orderings give an
equivariant function on six frames. Values can coincide.
Conversely prescribe a value at one frame. Equivariance
determines the rest, and \(q=\lambda^{-1}\) gives the system
on the chosen object by~\eqref{qa:normal}. If instead one
records \(\rho\), the middle transposition sends it to
\(\rho/(\rho-1)\). This is conjugation of the action by
inversion, precisely the change of convention to keep track of
in the question about a twist on scan~46.

\section{Partitions, Latin squares and the bitorsor question}
\label{qa:sets}

Forget addition but keep the test on pairs. In a rectangular
array, a row and a column locate a cell. If a third label on
the cells is to work equally well in place of either coordinate,
each symbol must occur precisely once in each row and column.
The array is a Latin square. Does a multiplication table
obtained in this way have to come from a group?

This is the question suggested by the passage from the abelian
case to sets in April 1986 \citep[scans~39--41]{GrothCote83}.
The central element on scan~40 describes a particular class of
solutions \citep[cote~83, scans~39--41]{IVNetReadings}. To see the extent of the restriction, start with the
incidence description on scans~48--51. In the terminology of the
notes this is an \(n\)-ality. We use \(E\) for the set of cells
and \(R\) for the incidence relation throughout, distinguishing
the two uses of \(R\) on scan~50
\citep[K83-01, U02--U04 and S01--S03]{IVK83Arrows}.

\subsection{Recovering the partitions}
\label{qa:partitions}
Take a finite index set \(I\) of size \(n\geq2\). The sets
themselves may be infinite. Suppose
\[
  (\varphi_i,\varphi_j):E\longrightarrow E_i\times E_j
  \quad\text{is bijective for every }i\ne j.
\]
If one target is empty, then \(E\) is empty and at most one
target is nonempty. These conditions also suffice in the empty
case. Otherwise every map is onto. The fibres of each map form
a partition in which every part meets every part of each other
partition exactly once. Two equal partitions would have only one
part, and its intersection with itself would have size one.
For \(n\geq3\), fixing a value of a third coordinate identifies
a single fibre bijectively with each of \(E_i,E_j\). Hence
all targets have the same cardinality. A single one-point target
then forces \(E\) to be a singleton. For \(n=2\), the projection
of \(\{*\}\times Y\) onto its first factor shows why that last
inference needs a third coordinate \citep[4203]{IVCote83Dossier}.

Take the disjoint union \(S=\coprod_i E_i\), and for each
\(x\in E\) let its block \(R(x)\) consist of its \(n\) values,
tagged by their indices. Join distinct vertices of \(S\) when
some block contains both. The following are the incidence
conditions of scans~50--51 \citep{GrothCote83}
\citep[4204]{IVCote83Dossier}.
\begin{enumerate}
\item Two distinct vertices belong together to at most one block.
\item Nonadjacency, including equality, is an equivalence relation.
\item For every vertex and every block, the block contains a
vertex equivalent to the given one.
\item Some block has at least two vertices.
\end{enumerate}
In the given system the equivalence classes are exactly the
\(E_i\). For distinct vertices nonadjacency means that
\emph{no} block contains both, as required by the universal
quantifier above the line on scan~50. Equivalently, for each
edge every vertex is adjacent to at least one endpoint.
Indeed a failure of this condition is exactly a failure of
transitivity of nonadjacency.

Conversely, take the classes as the labels, assuming there are
\(n\) of them. Every block meets each class by the third condition
and can contain only one of its members. Reading that member
defines \(\varphi_i(x)\). Vertices in distinct classes are adjacent,
so they lie together in a block, unique by the first condition.
This recovers all the required bijections. To see that the
constructions are inverse, send a vertex to itself tagged by its
class. The incidence sets are unchanged under this identification.
The last condition ensures that there is a block and at least
two classes. Even one block with \(n\) singleton classes satisfies
all four conditions. To exclude the trivial system require
some class to contain two vertices. If the last condition is
omitted and fails, then for nonempty \(S\) each existing block
is a singleton by the third condition, giving just a map \(E\to S\).

The first condition says that the incidence matrix has no
\(2\)-by-\(2\) rectangle of ones, a description invariant under
transposition. Thus blocks of size at least two cannot repeat.
Dually, two vertices of degree at least two cannot have the same
incident blocks. For \(s\in E_i\) its degree is \(|E_j|\) for
any \(j\ne i\), by the pair bijection. This explains the degree
hypothesis in the dual assertion, including its possible failure
with two classes.

\paragraph{Finite nets.}
\label{qa:mols}
For \(n\geq3\) and finite common size \(m>1\), this is the
transversal design \(\mathrm{TD}(n,m)\) in the terminology of
the modern readings in \citep[H83-2]{IVSA01Arrows} and by Claude Opus~5.5 on pp.~47--50. In Bruck's net of degree
\(n\) and order \(m\), the \(m^2\) cells are the points and
the vertices of \(S\) label the lines
\citep[p.~94 and \S1]{IVBruckNets}. This exchange of roles is
the duality with the design. Through a fixed cell the \(n\)
lines each contain \(m-1\) further cells, disjointly, whence
\(n(m-1)\leq m^2-1\).
Choose two indices for rows and columns. Each remaining coordinate
is a Latin square by the row and column tests. Two such squares
are orthogonal precisely when superposition gives every ordered
pair of symbols once, the pair test for those two indices.
Conversely these checks exhaust the pairs. Thus \(n-2\) mutually
orthogonal Latin squares give exactly the required data once
the two axes and the alphabets have been chosen.

\subsection{When the central element exists}
\label{qa:contract}
Return to three classes. The proposed description on scans~39--40
as read in \citep[K83-11]{IVK83Arrows} and by Claude Opus~5.5 on pp.~38--40
asks for a central element in a contracted product. With our
order of the actions the two outside groups are both \(G_2\).
In
\[
  P=E_1\mathbin{\wedge_{G_3}}E_2\mathbin{\wedge_{G_1}}E_3
\]
identify \((xh,y,z)\) with \((x,hy,z)\) and \((x,yk,z)\)
with \((x,y,kz)\). These are exactly the moves by the two
middle groups in~\eqref{eq:bitorsor-diagonal-action}.
Fixing the first two representatives leaves a unique third
representative, by successive simple transitivity. The right
action of \(G_2\) is therefore simply transitive, and the same
argument from the other end gives the left action.

For \(\varepsilon=[x,y,z]\) move \(g\in G_2\) from left to right.
One obtains
\[
 g\varepsilon=\varepsilon\,
   \big(\tau_{21}(z)\tau_{13}(y)\tau_{32}(x)\big)(g).
\]
Thus centrality is precisely coherence. The fibre over a
central element is the selected orbit, since the remaining
diagonal action fixes its class. In group coordinates this is
the fibre of \(abc\) over \(1\). If the group is abelian,
choosing an incident triple as origin gives the sum relation
of \S\ref{qa:three}. Conversely the multiplication graph
criterion in Proposition~\ref{prop:group-net-essential-image}
decides whether such a presentation exists. Full faithfulness
lifts the identity between any two presentations of the same
labelled net to a unique isomorphism over that identity.

\phantomsection\label{tn:five}
Here is the obstruction already with five symbols
\citep[4351 and question~2054]{IVCote83Dossier}. Read rows and
columns in the order \(0,1,2,3,4\).
\[
 \begin{array}{c|ccccc}
 *&0&1&2&3&4\\ \hline
 0&0&1&2&3&4\\
 1&1&0&3&4&2\\
 2&2&3&4&0&1\\
 3&3&4&1&2&0\\
 4&4&2&0&1&3
 \end{array}
 \qquad
 \begin{aligned}
  (1*1)*2&=0*2=2,\\
  1*(1*2)&=1*3=4 .
 \end{aligned}
\]
Every row and column is a permutation and \(0\) is an identity.
Thus all pair maps are bijective, yet no renaming of the three
alphabets can give the bitorsor model.

\subsection{The centre in the automorphism group}
\label{qa:outer}
The marginal calculation on scan~41 has a precise interpretation
for \(\Gamma_G\) \citep{GrothCote83}
\citep[4352]{IVCote83Dossier}. Write \(A\) for its automorphisms
fixing the three labels individually. Then
\[
 1\longrightarrow G^3/\Delta Z(G)\longrightarrow A
   \longrightarrow \operatorname{Out}(G)\longrightarrow1 .
\]
Indeed the normal form~\eqref{eq:group-net-morphism-normal-form}
writes every such map as a common automorphism \(\varphi\) followed
by a move in~\eqref{eq:bitorsor-diagonal-action}. Bijectivity of a
coordinate forces \(\varphi\) to be bijective. Common automorphisms
normalize the moves by acting on their three parameters. A move
fixes the identity triple exactly when its parameters are equal.
Such a move acts by simultaneous conjugation, and fixes the entire
net precisely when its common parameter is central. This distinguishes
the point stabilizer \(\Delta G\) in \(G^3\) from the kernel
\(\Delta Z(G)\). It also identifies the intersection of the two
images in \(A\) with the inner automorphisms, proving exactness.

The same distinction explains the four parameters on scans~109,
117 and~119 of cote~69
\citep{GrothCote69,IVSA04Marks}
\citep[845]{IVPro69Nets}. With \(v=(\alpha,\beta,\gamma)\)
and \(u\in\operatorname{Aut}(G)\), put
\[
 T(u,v)(x,y,z)=
 (\beta u(x)\gamma^{-1},\ \gamma u(y)\alpha^{-1},\
  \alpha u(z)\beta^{-1}).
\]
The product of the entries is \(\beta u(xyz)\beta^{-1}\),
so the preserved value in multiplicative notation is \(1\).
Composition gives \(T(uu',v\,u(v'))\) with componentwise
operations. Setting \(\alpha=1\) gives the unique form
\eqref{eq:group-net-morphism-normal-form} with
\(\beta=k,\ \gamma=u_2\). For unrestricted parameters the
kernel is
\(\{(\operatorname{Ad}(g)^{-1},(g,g,g)):g\in G\}\).
Indeed evaluation at the identity triple forces equality of the
last three parameters, and then conjugation must undo \(u\).
Restricting \(u\) to inner automorphisms gives just the image
of the moves. For abelian \(G\) one obtains
\((G^3/\Delta G)\rtimes\operatorname{Aut}(G)\).

One can instead remember the three lifted group maps. They have
a common outer class, and every such triple occurs. Indeed,
after choosing a representative of that class, the three independent
conjugations are supplied by the three parameters of a move.
The kernel now consists of the moves with central parameters,
hence is \(Z(G)^3/\Delta Z(G)\). This gives the other description
on the sheet in terms of a fibre product of automorphism groups.
Finally, allowing permutations of the labels gives a split
extension of \(S_3\) by \(A\). Rotation and reversal with inversion
have orders three and two on labels, and reversal conjugates
rotation to its inverse. The splitting concerns relabelling only.
\chapter{Central extensions with three splittings}
\label{ch:three-central-splittings}

The three homomorphic lifts in cote~74 determine more than an
unmarked central extension. Their cyclic product is a normalized
quadratic function, and it determines the extension together with all
three lifts. Here ``quadratic'' means that the additive cross-effect
is biadditive. Its linear part can be essential. For example
\(m\mapsto\binom m2\) has polar \(mn\) on the integers, and
\(\binom{-1}2=1\) while \(\binom12=0\).
We prove the reconstruction in both directions, retain its linear
part, and identify the sign of the actual lifted commutator
\cite[scans~33--34 and~36]{GrothCote74}.
For the normal form and its integral test see
\citep[claims~1608--1610]{IVPro74Polar}. Compare
\citep[K74-01]{IVK74Orbits}, the reading by Claude Opus~5.5
and \citep[R74-02]{IVSA04Marks}.

\section{The oriented data and their normal form}

Let \(V,Z\) be abelian groups. Fix a cyclic ordering \((0,1,2)\), and set
\[
 \Gamma=\{(v_0,v_1,v_2)\in V^3:v_0+v_1+v_2=0\}.
\]
The three prescribed maps are
\[
 \varphi_0(t)=(0,t,-t),\qquad
 \varphi_1(t)=(-t,0,t),\qquad
 \varphi_2(t)=(t,-t,0).
\]
The sum of the three maps on separate arguments sends
\((a,b,c)\) to \((c-b,a-c,b-a)\). Its kernel is the diagonal.
This gives the exact sequence in the margin of scan~33,
since already the first two factors suffice.
Indeed the map \((x,y)\mapsto(-y,x,y-x)\) is an isomorphism
\(V\oplus V\to\Gamma\), with inverse
\((v_0,v_1,v_2)\mapsto(v_1,-v_0)\). Consider a central extension
\[
 1\longrightarrow Z\xrightarrow{\iota}H
 \xrightarrow{p}\Gamma\longrightarrow1
\]
and homomorphisms \(A,B,C:V\to H\) lifting respectively
\(\varphi_0,\varphi_1,\varphi_2\). Isomorphisms of such data fix
\(Z\) and \(\Gamma\) and preserve all three lifts. Use
\([g,h]=ghg^{-1}h^{-1}\). Central values will be written additively.

\begin{theorem}[Classification by the cyclic product]
\label{thm:three-splittings-quadratic-classification}
The function defined by
\begin{equation}\label{eq:three-splittings-cyclic-product}
 \iota(\lambda(t))=A(t)B(t)C(t)
\end{equation}
vanishes at zero and has symmetric biadditive polar
\begin{equation}\label{eq:three-splittings-polar}
 \kappa(x,y)=\lambda(x+y)-\lambda(x)-\lambda(y),
 \qquad [A(x),B(y)]=\iota(\kappa(x,y)).
\end{equation}
Conversely every such \(\lambda:V\to Z\) gives one extension with
the three prescribed lifts, up to a unique isomorphism of these data.
An explicit model on \(Z\times V\times V\) is
\begin{equation}\label{eq:three-splittings-group-law}
 (z,x,y)(z',x',y')
 =(z+z'-\kappa(x',y),x+x',y+y'),
\end{equation}
with projection \((z,x,y)\mapsto(-y,x,y-x)\) and lifts
\begin{equation}\label{eq:three-splittings-explicit-lifts}
 A(t)=(0,t,0),\qquad B(t)=(0,0,t),\qquad
 C(t)=(\lambda(t)-\kappa(t,t),-t,-t).
\end{equation}
Equivalently, the normalized functions allowed here are precisely
those with constant second differences
\begin{equation}\label{eq:three-splittings-second-difference}
 \lambda(x+u+v)-\lambda(x+u)-\lambda(x+v)+\lambda(x)=\kappa(u,v).
\end{equation}
For fixed \(\kappa\), the set of such functions, if nonempty,
is a torsor under \(\operatorname{Hom}(V,Z)\).
\end{theorem}

\begin{proof}
Since the three prescribed quotient maps sum to zero, the product
in~\eqref{eq:three-splittings-cyclic-product} belongs to the kernel.
Its cyclic rotations agree: moving the first factor to the end
conjugates a central product by that factor. The function is therefore
independent of the starting index in the chosen cyclic order.

The quotient \(H/Z\) is abelian, so every commutator is central.
The identities \([gg',h]=[g,h][g',h]\) and
\([g,hh']=[g,h][g,h']\), obtained by moving central commutators
past their adjacent factors, show that \([A(x),B(y)]\) defines a
biadditive function \(\kappa(x,y)\).
Every \(h\in H\) has a unique normal form
\[
 h=\iota(z)A(x)B(y).
\]
Indeed its quotient determines \(x,y\) by the displayed inverse
\(\Gamma\to V^2\); the remaining kernel factor is uniquely
\(h(A(x)B(y))^{-1}\). These extraction and multiplication maps
have both composites equal to the identity. To multiply two normal
forms, use
\(B(y)A(x')=\iota(-\kappa(x',y))A(x')B(y)\). This gives
exactly~\eqref{eq:three-splittings-group-law}.

The cyclic product gives \(C(t)=\iota(\lambda(t))B(-t)A(-t)\).
Since \(C\) is a homomorphism, comparing \(C(x)C(y)\) with
\(C(x+y)\) yields
\[
 \lambda(x+y)=\lambda(x)+\lambda(y)+\kappa(x,y).
\]
The plus sign comes from
\(A(-x)B(-y)=\iota(\kappa(x,y))B(-y)A(-x)\).
The polar is consequently symmetric. This proves all the necessary
properties without dividing by two.

Conversely take a normalized \(\lambda\) with biadditive polar.
Associativity of~\eqref{eq:three-splittings-group-law} reduces to
\[
 \kappa(x',y)+\kappa(x'',y+y')
 =\kappa(x'',y')+\kappa(x'+x'',y),
\]
which is biadditivity. The identity is \((0,0,0)\), and the inverse is
\[
 (z,x,y)^{-1}=(-z-\kappa(x,y),-x,-y).
\]
Substitution proves both inverse identities. The projection is a
surjective homomorphism with central kernel \(Z\). The first two
lifts in~\eqref{eq:three-splittings-explicit-lifts} are plainly
homomorphisms. For the third, its homomorphism condition is
\[
 \begin{split}
 \lambda(x+y)-\kappa(x+y,x+y)
 ={}&\lambda(x)-\kappa(x,x)+\lambda(y)-\kappa(y,y)\\
 &-\kappa(y,x),
 \end{split}
\]
which follows by expanding the polar and using symmetry. Their ordered
product is \((\lambda(t),0,0)\), as required.
The normal-form map constructs the inverse to this reconstruction.
Any isomorphism preserving the central inclusion, quotient and all
three lifts fixes every normal-form factor; it is therefore unique.
This proves the exact classification, including the marked lifts.

To compare second differences, use the polar definition to obtain
\[
 \lambda(x+u+v)-\lambda(x+u)-\lambda(x+v)+\lambda(x)
 =\kappa(x+u,v)-\kappa(x,v).
\]
It equals \(\kappa(u,v)\) for all \(x,u,v\) precisely when
\(\kappa\) is additive in its first argument; symmetry supplies the
other argument. Finally two normalized functions with the same polar
have additive difference, and adding any homomorphism preserves the
polar. This proves the torsor assertion.
\end{proof}

The construction is functorial. If
\(r:V\to V'\), \(s:Z\to Z'\), and
\(s\lambda=\lambda' r\), then
\((z,x,y)\mapsto(s(z),r(x),r(y))\) is a homomorphism between the
models, compatible with the induced quotient map and all three lifts.
The equation for the polar proves compatibility with multiplication.

The manuscript packages the two cyclic orientations into the sign
torsor \(\omega\), using \(V^\omega\) with
\((x,\rho)\sim(-x,\bar\rho)\). Reversing the orientation reverses
the cyclic order and replaces the argument by its negative. The new
ordered product is a cyclic rotation of the inverse of the old one,
so \(\lambda_{\bar\rho}(x)=-\lambda_\rho(x)\). This does not assert
oddness in one fixed orientation: there the exact identity is
\(\lambda(-x)=\kappa(x,x)-\lambda(x)\).

For the integral Heisenberg example of
\citep[claim~1609]{IVPro74Polar}, take \(V=Z=\mathbb Z\),
\(\lambda(n)=n(n-1)/2\), and \(\kappa(m,n)=mn\). Then
\(C(t)=(-t(t+1)/2,-t,-t)\), and all three displayed lifts are
homomorphisms. Their lifted commutator at \(x=y=1\) is \(+1\),
whereas \(\lambda(1)+\lambda(1)-\lambda(2)=-1\). The quotient
commutator of \(\varphi_0(1),\varphi_1(1)\) is zero because
\(\Gamma\) is abelian. These three values distinguish the sign and
target issues in the source.

\section{Which symmetric polars have a refinement?}

The final sentence on scan~36 proposes a divisibility condition on the
diagonal values when \(V\) is free over \(\mathbb Z/n\mathbb Z\).
At the preceding scope, \(Z\) is an arbitrary abelian group. The
precise obstruction at that scope is the following one
\citep[claim~1611]{IVPro74Polar}, \citep[scan~36]{IVNetReadings}.
Compare the recurrence used by Claude Opus~5.5.

\begin{proposition}[The diagonal obstruction over a finite cyclic ring]
\label{prop:finite-module-quadratic-refinement}
Let \(n\ge1\), let \(V\) be a free \(\mathbb Z/n\mathbb Z\)-module
with basis \((e_i)\), and let \(Z\) be an abelian group. For a
symmetric biadditive map \(\mu:V\times V\to Z\), a normalized
function \(\lambda:V\to Z\) with polar \(\mu\) exists if and only
if, for each \(i\), one can choose \(a_i\in Z\) satisfying
\begin{equation}\label{eq:finite-module-diagonal-obstruction}
 n a_i=-\binom n2\mu(e_i,e_i).
\end{equation}
For such choices it is given, on finite-support integer representatives,
by
\begin{equation}\label{eq:finite-module-quadratic-formula}
 \lambda\left(\sum_i r_i e_i\right)
 =\sum_i\left(r_i a_i+\binom{r_i}{2}\mu(e_i,e_i)\right)
  +\sum_{i<j}r_i r_j\mu(e_i,e_j).
\end{equation}
The condition \(\mu(e_i,e_i)\in2Z\) is sufficient but is not
necessary for arbitrary \(n\) and \(Z\).
\end{proposition}

\begin{proof}
Repeatedly applying the polar identity gives
\(\lambda(r e_i)=r\lambda(e_i)+\binom r2\mu(e_i,e_i)\).
For negative integers this follows as well from
\(\lambda(-x)=\mu(x,x)-\lambda(x)\). Setting \(r=n\) proves
necessity of~\eqref{eq:finite-module-diagonal-obstruction}.

Conversely every value \(\mu(e_i,e_j)\) is annihilated by \(n\).
Changing one integer representative \(r_i\) by \(n\) changes the
right side of~\eqref{eq:finite-module-quadratic-formula} by
\[
 n a_i+\left(nr_i+\binom n2\right)\mu(e_i,e_i)
       +n\sum_{j\ne i}r_j\mu(e_i,e_j)=0.
\]
Thus the formula is well defined on \(V\). Expanding the binomial and
mixed terms proves that its polar is \(\mu\), and its zero value is
zero. Extracting \(a_i=\lambda(e_i)\) and expanding a finite sum
proves both reconstruction identities. The ambiguity is exactly
\(\operatorname{Hom}(V,Z)\), since the choices of each \(a_i\)
differ by elements annihilated by \(n\).

If \(\mu(e_i,e_i)=2t_i\), choose \(a_i=-(n-1)t_i\); this proves
sufficiency of the source's divisibility condition. For failure of
necessity take \(n=4\), \(V=\mathbb Z/4\mathbb Z\),
\(Z=\mathbb Z/2\mathbb Z\), \(\mu(r,s)=rs\pmod2\), and
\(\lambda(r)=\binom r2\pmod2\). This has values \(0,0,1,1\).
It is four-periodic because
\(\binom{r+4}{2}-\binom r2=4r+6\) is even, and its polar is \(rs\)
by the integer binomial identity. Yet \(\mu(1,1)=1\notin2Z=\{0\}\).
\end{proof}

\paragraph{The distinction from homogeneous forms.}
\label{sf:polar-obstruction}
For a free abelian source one can take the same binomial
formula on integer coordinates without a descent condition.
Here diagonal divisibility by two is necessary and sufficient
if one asks for a \emph{homogeneous} refinement. Indeed
\(\mu(e_i,e_i)=2\lambda(e_i)\) is then forced, and choosing
those halves turns the diagonal summands into \(r_i^2 a_i\).
This locates the qualification needed for the free integral case of the divisibility test
considered by Claude Opus~5.5.
The binomial example at the beginning of the chapter works
with odd diagonal in the larger class. For a finite cyclic
source of order two the descent equation itself requires a
half, whereas order four already permits the example above.

For a general abelian \(V\) one can recognize the obstruction
without a choice of generators. The symmetric cocycle of
\citet[Lemmas~1 and 2]{IVBauesPirashvili} takes \(x,y\)
to \(xy\in\operatorname{Sym}^2(V)\). Apply the homomorphism
\(xy\mapsto\mu(x,y)\). The resulting abelian extension has law
\[
  (a,x)+(b,y)=(a+b+\mu(x,y),x+y)
  \quad\text{on }Z\times V .
\]
Biadditivity gives associativity and symmetry gives commutativity.
The zero is \((0,0)\), and \((-a+\mu(x,x),-x)\) is the inverse.
A splitting \(x\mapsto(\lambda(x),x)\) is exactly a refinement.
For a cyclic generator the first coordinate of \(n(a_i,e_i)\)
is the left side of the descent test after moving all terms
to one side. This abelian extension tests existence of
\(\lambda\). The extension of \(\Gamma\) by \(Z\) constructed
from \(\lambda\) can be nonabelian.

\section{The universal normalized quadratic group}
\label{sec:universal-normalized-quadratic}

The universal kernel proposed on scans~38--39 is the group representing
the normalized quadratic functions used above. Its image in the sum
of the linear and homogeneous quadratic universal groups must be
specified: the corrected margin identifies a subgroup generated by
the diagonal values \cite[scans~38--39]{GrothCote74}.
This is the integral specialization of the universal quadratic module
of Gaudier and Hartl. Their Proposition~1.5 gives its universal
property; their degree-two divided-power presentation and
Proposition~6.6 give the homogeneous quotient
\cite[arXiv v1, \S1, pp.~2--4; \S2, pp.~5--6; \S6.3, p.~18]{GaudierHartl2009Quadratic}.
The kernel calculation is also
\citep[\S2.3, Lemma~7]{IVBauesPirashvili}, with their
Whitehead functor denoted by \(\Gamma^2_{\mathbb Z}\) here.
Indeed the kernel of \(d\) below is \(V[2]\), since
\(rd=2\) for the linear projection \(r\) and \(d(v)=0\)
when \(v=-v\). In the notation of Gaudier and Hartl,
\(I_2=2\mathbb Z\) and
\(\chi(2\otimes v)=p(-v)-p(v)=-d(v)\), by taking the
scalar \(-1\) in \S6.3. We give the maps and the inverse
to the resulting fiber product explicitly.

\begin{theorem}[The universal group and its exact image]
\label{thm:universal-normalized-quadratic-fiber}
For every abelian group \(V\), let \(P(V)\) be the abelian group
generated by symbols \(p(v)\), with \(p(0)=0\) and relations making
\[
 b(u,v)=p(u+v)-p(u)-p(v)
\]
biadditive. Evaluation on \(p\) gives a natural bijection between
homomorphisms \(P(V)\to Z\) and normalized functions \(V\to Z\)
with biadditive polar, for every abelian group \(Z\).

The map \(d:V\to P(V)\), defined by
\(d(v)=p(v)-p(-v)\), is additive. The quotient by its image is
canonically \(\Gamma^2_{\mathbb Z}(V)\), the group representing
homogeneous integral quadratic maps; write \(\gamma(v)\) for the
image of \(p(v)\). The natural homomorphism
\begin{equation}\label{eq:universal-quadratic-diagonal-map}
 P(V)\longrightarrow V\oplus\Gamma^2_{\mathbb Z}(V),
 \qquad p(v)\longmapsto(v,\gamma(v))
\end{equation}
is injective, with image the subgroup generated by these displayed
values. More precisely, it gives a natural isomorphism
\begin{equation}\label{eq:universal-quadratic-fiber-product}
 P(V)\simeq
 V\mathop{\times}_{V/2V}\Gamma^2_{\mathbb Z}(V),
\end{equation}
where the second map to \(V/2V\) sends \(\gamma(v)\) to \(v\bmod2V\).

If \(V\) is an \(\mathbb F_2\)-vector space with basis \((e_i)_{i\in I}\),
then \(P(V)=\Gamma^2_{\mathbb Z}(V)\), and, after ordering the basis,
\begin{equation}\label{eq:universal-binary-quadratic-group}
 P(V)\simeq
 (\mathbb Z/4\mathbb Z)^{(I)}
 \oplus(\mathbb Z/2\mathbb Z)^{(\{(i,j):i<j\})}.
\end{equation}
Writing its generators as \(a_i\) and \(b_{ij}\), the universal map is
\[
 p\left(\sum_i\epsilon_i e_i\right)
 =\sum_i\epsilon_i a_i+
   \sum_{i<j}\epsilon_i\epsilon_j b_{ij},
 \qquad \epsilon_i\in\{0,1\},
\]
with finite support when the basis is infinite.
\end{theorem}

\begin{proof}
The relations mean exactly that a homomorphism out of \(P(V)\) sends
\(p(v)\) to an allowed function value. Conversely such values respect
every relation and hence extend to a unique homomorphism. Evaluation
and extension are inverse on each generator and each function value.
For a homomorphism \(f:V\to W\), sending \(p(v)\) to \(p(f(v))\)
respects the relations, giving the stated functoriality.

There is a homomorphism \(r:P(V)\to V\) with \(r(p(v))=v\),
because the identity function has zero polar. The relation at
\((v,-v)\) gives
\[
 p(-v)=b(v,v)-p(v),\qquad d(v)=2p(v)-b(v,v).
\]
Expanding the diagonal of the symmetric biadditive \(b\) now shows
\(d(v+w)=d(v)+d(w)\), and \(rd(v)=2v\).

In the quotient by \(d(V)\), the universal map is even.
For any normalized quadratic function \(q\) with polar \(B\),
evenness gives \(B(v,v)=2q(v)\). The polar recurrence, including
negative integers, consequently gives
\[
 q(nv)=nq(v)+\binom n2 B(v,v)=n^2q(v).
\]
Conversely integral homogeneity implies evenness at \(n=-1\).
Thus this quotient has precisely the defining universal property of
\(\Gamma^2_{\mathbb Z}(V)\). The two maps furnished by these
universal properties are inverse on the generators \(p(v)\) and
\(\gamma(v)\); this is the claimed canonical identification.

If an element lies in the kernel of
\eqref{eq:universal-quadratic-diagonal-map}, it is \(d(w)\) for
some \(w\in V\). Its first component is \(2w=0\), so \(w=-w\)
and \(d(w)=p(w)-p(-w)=0\). This proves injectivity. Since \(r\)
modulo \(2V\) vanishes on \(d(V)\), it induces the indicated map
from \(\Gamma^2_{\mathbb Z}(V)\). Every image pair has equal
components modulo \(2V\). Conversely, given \((v,g)\) with that
property, lift \(g\) to \(t\in P(V)\), and choose \(w\) with
\(v-r(t)=2w\). Then \(t+d(w)\) has image \((v,g)\).
Injectivity shows that the resulting element is independent of both
choices. This gives the inverse to the fiber-product map and proves
both composites are identities. Its naturality follows on each
generator, or from this intrinsic image description.

If \(2V=0\), then \(d=0\). For any allowed function \(q\), its
polar satisfies \(2B(v,w)=0\), and
\(B(v,v)=-2q(v)\); hence \(4q(v)=0\). Set
\(a_i=q(e_i)\) and \(b_{ij}=B(e_i,e_j)\). Repeatedly expanding
the polar identity gives the displayed finite-sum formula. Conversely
choose arbitrary elements \(a_i\) killed by four and \(b_{ij}\)
killed by two. The same formula has polar with diagonal entries
\(-2a_i\) and off-diagonal entries \(b_{ij}\); all these entries
are killed by two, so they define a biadditive map on \(V\).
It therefore defines an allowed function. Extracting these generator
values and reconstructing the function are inverse operations.
There are no additional relations, proving the direct-sum description,
also for infinite bases because each input has finite support.
\end{proof}

For \(V=\mathbb Z\), the homogeneous group is \(\mathbb Z\), with
\(\gamma(n)=n^2\gamma(1)\). The image in
\(\mathbb Z\oplus\mathbb Z\) is the proper subgroup of pairs of
the same parity. For \(V=\mathbb F_2\), the universal group is
\(\mathbb Z/4\mathbb Z\), embedded as the cyclic subgroup generated
by \((1,1)\) in \(\mathbb Z/2\mathbb Z\oplus\mathbb Z/4\mathbb Z\).
These examples distinguish the subgroup from the entire direct sum.

\paragraph{The augmentation ideal and the cyclic groups.}
\label{sf:passi}
For computations one can pass directly to the group ring.
We use Passi's polynomial maps and functors
\citep{IVPassiMaps,IVPassiFunctors} in the accounts of
\citet[\S1 and Theorem~6.2, integral case]{GaudierHartl2009Quadratic}
and \citet[\S2.1]{IVBauesPirashvili}.
For the application to these leaves see
\citep[claims~1613--1615]{IVPro74Polar} and
the interpretation by Claude Opus~5.5. Put \(I=\ker(\mathbb Z[V]\to\mathbb Z)\)
and \(t_x=[x]-[0]\). The \(t_x\) for \(x\ne0\) form a
basis of \(I\) as an abelian group. The identity
\[
  t_xt_y=t_{x+y}-t_x-t_y
\]
shows that the polar of \(x\mapsto t_x\) is multiplication
of these elements. Its defect of additivity in the first
variable at \(x,y\), with second argument \(z\), is
\(t_xt_yt_z\). Such products generate \(I^3\) additively.
Consequently \(p(x)\mapsto t_x\bmod I^3\) gives
\(P(V)\simeq I/I^3\), with inverse induced by
\(t_x\mapsto p(x)\). This also fixes the exponent needed
in the display preceding Lemma~1 of
\citep[p.~2]{IVBauesPirashvili}. The \(I^2\) printed there
would kill the entire polar and give only \(V\). Their
quadratic universal property and the formulas following the
lemma use the degree-two group.

For \(V=\mathbb Z/n\mathbb Z\), let \(a=p(1)\),
\(b=p(2)-2p(1)\). By
Proposition~\ref{prop:finite-module-quadratic-refinement}
the complete presentation is
\[
  na+\binom n2 b=0,\qquad nb=0.
\]
Indeed a homomorphism out of this presentation gives
\(p(k)=ka+\binom k2 b\) in its target, and conversely
a quadratic function recovers those two values.
The first invariant factor is \(\gcd(n,\binom n2)\)
and the determinant has absolute value \(n^2\). Thus
\[
 P(\mathbb Z/n\mathbb Z)\simeq
 \begin{cases}
  (\mathbb Z/n\mathbb Z)^2 & n\text{ odd},\\
  \mathbb Z/(2n)\mathbb Z\oplus\mathbb Z/(n/2)\mathbb Z
      & n\text{ even}.
 \end{cases}
\]
The mixed term for a sum \(V\oplus W\) contributes one
copy of \(V\otimes W\) in addition to \(P(V)\oplus P(W)\).
Indeed subtract the restrictions to the summands from a
quadratic function. The remainder is the polar evaluated
on \((v,0),(0,w)\), and every such bilinear term works.
This gives a second route to
\eqref{eq:universal-binary-quadratic-group}.

\paragraph{Which element generates the cyclic group?}
\label{sf:homogeneous-order}
Imposing homogeneity sets \(b=2a\), so the relations become
\(n^2a=2na=0\). The image of a generator has order
\(n\) for odd \(n\), \(2n\) for even \(n\).
When using the order observation in
\citep[\S2.3, p.~3]{IVBauesPirashvili}, the cyclic calculation
applies inside a larger group whenever the cyclic subgroup
is a direct summand, by applying the functor to a retraction.
For an arbitrary inclusion the order can drop. For example
\(2\in\mathbb Z/4\mathbb Z\) has order two, while
\(\gamma(2)=4\gamma(1)\) has order two in
\(\Gamma^2_{\mathbb Z}(\mathbb Z/4\mathbb Z)=\mathbb Z/8\mathbb Z\).
The generator of the homogeneous group of the subgroup
has order four. One therefore needs to distinguish forming
that group from taking its image. The cyclic generator used
in the proof on p.~4 and the binary basis elements here
satisfy the direct-summand condition.

\paragraph{Pushing out the universal kernel.}
\label{sf:universal-pushout}
With a cyclic orientation fixed, applying
Theorem~\ref{thm:three-splittings-quadratic-classification} to
\(p:V\to P(V)\) gives the universal extension in the marked
three-splitting problem. For \(\lambda:V\to Z\), the unique map
\(h:P(V)\to Z\) with \(hp=\lambda\) sends its normal form
\((z,x,y)\) to \((h(z),x,y)\). The group law shows directly that
this induces the central pushout with kernel \(Z\), preserving the
three lifts. Thus existence and unique marked reconstruction on
scan~38 are the same universality as the preceding theorem
\citep[scans~38--39]{IVK74Reading}. Explicitly, in the product
of the universal extension with \(Z\), quotient by
\((\iota(t),-h(t))\) for \(t\in P(V)\). The class of
\(((t,x,y),a)\) maps to \((h(t)+a,x,y)\), with inverse
\((z,x,y)\mapsto[((0,x,y),z)]\). These maps also work when
\(h\) has a kernel or misses part of \(Z\).

\section{The binary extension and its exact group type}
\label{sec:binary-three-splitting-extension}

On a two-dimensional binary vector space there is a canonical function
which is one at every nonzero vector and zero at zero. Scan~40 applies
the extension construction to it \cite[scan~40]{GrothCote74}.
The group type follows from explicit generators.

\begin{proposition}[The binary example is the plus extraspecial group]
\label{prop:binary-three-splitting-extraspecial}
Let \(V=\mathbb F_2^2\), and let \(q(0)=0\), \(q(v)=1\) for
\(v\ne0\). Its polar \(\beta\) is alternating and nondegenerate.
The corresponding marked extension is the group
\(E=\mathbb F_2\times V\times V\) with law
\begin{equation}\label{eq:binary-extraspecial-law}
 (z,x,y)(z',x',y')
 =(z+z'+\beta(x',y),x+x',y+y'),
\end{equation}
and lifts
\[
 A(t)=(0,t,0),\qquad B(t)=(0,0,t),\qquad C(t)=(q(t),t,t).
\]
Writing \(c=(1,0,0)\), their cyclic product is
\(A(t)B(t)C(t)=c^{q(t)}\). In particular it is \(c\) exactly when
\(t\ne0\).

The group has order \(32\), with center, derived subgroup and
Frattini subgroup all equal to \(\langle c\rangle\). It is the
central product \(D_8*D_8\), hence the plus extraspecial group.
Every element of \(\operatorname{GL}(V)\) acts by
\((z,x,y)\mapsto(z,gx,gy)\). Permutations of the three lifts are
realized by the automorphisms
\begin{equation}\label{eq:binary-extension-label-symmetries}
 \begin{aligned}
 S(z,x,y)&=(z+\beta(x,y),y,x),\\
 T(z,x,y)&=(z+q(y)+\beta(x,y),y,x+y).
 \end{aligned}
\end{equation}
Here \(S\) exchanges \(A,B\) and fixes \(C\), while \(T\) sends
\(A\) to \(B\), \(B\) to \(C\), and \(C\) to \(A\).
They satisfy \(S^2=T^3=1\) and \(STS=T^{-1}\).
\end{proposition}

\begin{proof}
For a basis \(e,f\), one has
\[
 q(ae+bf)=a+b+ab,\qquad
 \beta(ae+bf,a'e+b'f)=ab'+ba'.
\]
This proves the assertions about the polar. The group law and the
three homomorphic lifts are the characteristic-two specialization of
\eqref{eq:three-splittings-group-law} and
\eqref{eq:three-splittings-explicit-lifts}, since
\(\beta(t,t)=0\). Their product gives the displayed central value.
The identity is \((0,0,0)\), and the inverse is
\((z+\beta(x,y),x,y)\), as is also verified on both sides directly.

The commutator form on the quotient \(V\oplus V\) is
\[
 \Omega((x,y),(x',y'))
 =\beta(x,y')+\beta(x',y).
\]
If this vanishes against every \((x',y')\), setting first \(x'=0\)
and then \(y'=0\) gives \(x=y=0\). Thus the center has exactly
the two elements \(1,c\). The form takes the value one, so the
derived subgroup is this center. The square of \((z,x,y)\) is
\((\beta(x,y),0,0)\); thus the subgroup generated by squares is
also \(\langle c\rangle\).

For completeness, the Frattini subgroup can be identified without a
classification theorem. Every maximal subgroup has index two: in a
finite group of order a power of two, the normalizer of a proper
subgroup strictly contains it, as follows from the subgroup's action
on the cosets by left multiplication; the number of fixed cosets is
congruent to the even total number of cosets modulo two. A maximal
subgroup is therefore normal, and its simple quotient of order a
power of two has order two. Hence every maximal subgroup contains
all commutators and squares, including \(c\). Conversely every
nonzero element of the elementary abelian quotient \(E/\langle c\rangle\)
is excluded by the kernel of some linear functional to \(\mathbb F_2\).
Its inverse image is a maximal subgroup. The intersection of all
maximal subgroups is consequently exactly \(\langle c\rangle\).

Put \(X_1=A(e)\), \(Y_1=B(f)\), \(X_2=A(f)\), \(Y_2=B(e)\).
Each of these elements is an involution, with
\([X_i,Y_i]=c\); elements in different pairs commute.
Each pair generates an order-eight group: its two independent
quotient vectors give four quotient elements, and its commutator
supplies the nontrivial central element. Its product has square \(c\),
so it is dihedral. The two subgroups intersect precisely in the
center, because their quotient spans have zero intersection, and
together they generate \(E\). Multiplication thus induces an
isomorphism from \((D_8\times D_8)/\langle(c,c)\rangle\) to \(E\).
This proves the plus type by an explicit central-product description.

Every invertible linear map preserves the zero/nonzero function \(q\)
and its polar, so its displayed action preserves the law and has
inverse given by \(g^{-1}\). To check the label symmetries, the group
is generated by the central \(c\) and the additive families \(A,B\),
subject to \([A(x),B(y)]=c^{\beta(x,y)}\). Normal form shows these
relations present the group. Swapping \(A,B\) preserves this
commutator relation because \(\beta\) is symmetric and \(c^2=1\).
Sending \(A\) to \(B\) and \(B\) to \(C\) also preserves it,
since \([B(x),C(y)]=c^{\beta(x,y)}\) and \(C\) is additive.
Both assignments fix \(c\). Writing their action on
\(c^zA(x)B(y)\) gives exactly
\eqref{eq:binary-extension-label-symmetries}. They send the three
lifts as stated. Their squares, cubes and conjugation relation can
therefore be checked on the generating lifts and on \(c\); they
are the identity or the indicated inverse there, hence everywhere.
In particular their inverses are \(S\) and \(T^2\).
\end{proof}

An exact finite control checks all \(32^3=32768\) associativity
instances, every product for both displayed label automorphisms,
and the homomorphism law for all three lifts. It also computes the
center, derived subgroup, squares and both order-eight factors.
These checks concern this finite model; its description and
classification follow from the preceding proof.

\paragraph{The corrected subgroup on scan~39.}
\label{sf:universal-quadratic-subgroup}
The margin replaces a quotient formulation by the subgroup generated
by \(x+x^{(2)}\). Theorem~\ref{thm:universal-normalized-quadratic-fiber}
proves that corrected formulation and gives its intrinsic fiber-product
description. It does not replace the subgroup by the whole direct sum.

\paragraph{Orientation and the universal map.}
\label{sf:universal-quadratic-orientation}
The margin on scan~38 packages the kernel with the orientation sign
and includes a line resembling \(\lambda(-x)=-\lambda(x)\).
For a fixed target, the universal map \(p\) is not generally odd:
when \(V=\mathbb F_2\), \(p(e)\) has order four and
\(p(-e)=p(e)\ne-p(e)\). The well-typed assertion for the marked
extension is that reversing the cyclic orientation replaces the
ordered lifted product by its inverse, with the argument convention
specified above. It negates that cyclic-product function between
the two orientation descriptions; it does not make \(p\) odd inside
one fixed universal target.

\paragraph{The zero value and the lifted maps.}
\label{sf:binary-extension-zero-and-target}
Scan~40 displays the nonidentity central value for every input.
At zero all three homomorphisms have value one, so the exact condition
is \(t\ne0\). The formula must use the lifted maps \(A,B,C\),
or the source's \(\psi_i\), because their projections into the
abelian quotient cannot have that nontrivial central product.
These corrections preserve the canonical function, extension and
all of its stated permutation symmetries.

\subsection{Which extension is quaternionic?}
\label{sf:baer}
There are two groups in the question on
\citep[scans~15--16 and 27]{GrothCote69}. One has order eight.
Its three pullbacks give the group of order \(32\) just
calculated on \citep[scan~40]{GrothCote74}. Compare
\citep[K69-05]{IVK69Pairs}, \citep{IVK74Reading},
\citep[claims~805--806]{IVPro69Pairs},
\citep[claim~1616]{IVNets74} and the readings of the two passages
by Claude Opus~5.5.
The difference between their automorphisms matters when we
put a triangle back into the graph.

First take binary vector spaces \(V,Z\) and a central extension
\(Z\to E_0\to V\) with the end groups identified. In this
paragraph \(V\) may have any dimension. The square of a lift
of \(v\) is independent of the lift. The resulting map
\(q:V\to Z\) vanishes at zero and has biadditive polar,
the commutator pairing. It classifies the extension up to
equivalence, by the argument of
\citet[Proposition~2.2, Lemma~2.3 and Corollary~2.4]{IVPakianathanYalcin}.
Indeed take a basis and a bilinear \(f\) with diagonal
values \(q(e_i)\), the polar above the diagonal and zeros
below. Then \(f(v,v)=q(v)\), by expansion in the basis.
Adding \(f(v,w)\) in the central coordinate of the product
gives the required extension, associative by bilinearity.
Two extensions with this square have split Baer difference.
Every element of the difference has square one, so the middle
group is a vector space and admits a linear section.
Equivalently the two factor sets differ by a coboundary.

Put \(\Psi=\ker(V^3\xrightarrow{\sum}V)\). The Baer sum of the
three pullbacks to \(\Psi\) has the following particularly
useful description. In \(E_0^3\) take the inverse image of
\(\Psi\), then divide by the central triples from \(Z^3\)
whose sum is zero. Denote the result by \(E\). In coordinates
numbered \(0,1,2\), let
\[
 \rho_0(t)=[1,\tilde t,\tilde t],\quad
 \rho_1(t)=[\tilde t,1,\tilde t],\quad
 \rho_2(t)=[\tilde t,\tilde t,1].
\]
The two copies of each central change cancel. This proves
independence of the lift and, by using a product as lift of
a sum, the homomorphism property. Each coordinate of the
triple product before taking the quotient is \(\tilde t^2\).
Consequently
\[
 \rho_0(t)\rho_1(t)\rho_2(t)=\iota(3q(t))=\iota(q(t)).
\]
Conversely Theorem~\ref{thm:three-splittings-quadratic-classification}
recovers every such marked extension from this construction.
Its product function on \(V\) is quadratic over \(\mathbf F_2\)
since its polar is biadditive and the only scalars are zero and one.

\paragraph{Where uniqueness holds.}
The marked isomorphism fixing the ends is forced on the kernel
and the first two sections, hence on every normal form.
The kernel must be included in this argument, for instance
when \(q=0\). On \(E_0\) the automorphisms fixing the ends
are precisely the shears by \(\operatorname{Hom}(V,Z)\).
Indeed the ratio of two lifts related by such an automorphism
depends only on the quotient and is additive. Each shear
acts trivially on \(E\) since the three quotient coordinates
sum to zero. This distinguishes the two uniqueness statements
on scan~15. In the converse as read by Claude Opus~5.5,
unique isomorphism applies to the system with its three sections.
The original extension is determined up to isomorphism.

The two equal off-axis entries of scan~15 sum to \(2t\).
They land in the kernel of addition for all \(t\in G\)
only if \(2G=0\). Passing to the signed axes used in
\eqref{eq:three-splittings-explicit-lifts} gives a classification
over every abelian \(G\), with a wider class of functions.
Even for \(G=\mathbf Z\) the function \(n\mapsto n\bmod 2\)
gives such a system, whereas every central extension of
\(\mathbf Z\) splits by choosing a lift of one. In a split
extension the signed paired lifts using a lift and its inverse
give zero cyclic product. The arbitrary-group converse cannot
be obtained this way.

\paragraph{The four tests on scan~16.}
\label{sf:coset-test}
Write \(N_i=\rho_i(G)\), and let \(p_i^*:E\to E/N_i\)
send an element to its left coset. In the signed model the
following three conditions are equivalent. Here \(G\)
denotes the group called \(V\) in
Theorem~\ref{thm:three-splittings-quadratic-classification}.
\begin{enumerate}
\item If \(p_i^*(h_j)=p_i^*(h_k)\) for the three cyclic
      triples of distinct indices, then all \(h_i\) coincide.
\item If \(n_i\in N_i\) and \(n_0n_1n_2=1\), then all
      \(n_i=1\).
\item The cyclic product at \(t\) equals one only for \(t=0\).
\end{enumerate}
For the first two, take the three successive differences
\(h_1^{-1}h_2,h_2^{-1}h_0,h_0^{-1}h_1\). Their product
telescopes, and conversely take \(h_1=1,\ h_2=n_0,\ h_0=n_0n_1\).
For the last two, projection to \(G^3\) forces the three
arguments to coincide. Here the zero in the product test
on scan~16 denotes the group identity. For a product function
\(q(t\bmod 2G)\) these tests give exactly the first condition
of the leaf, \(2G=0\) and \(q^{-1}(0)=\{0\}\).
If one weakens the test to centrality in the split subgroups,
as suggested by the canceled question in
\citep[scan~80]{GrothCote69}, all common arguments qualify.
In the binary plane the three nonidentity lifts of any one
nonzero argument even fix their respective origin cosets
under left translation.

For \(Z=\mathbf F_2\) the zero-fiber condition forces
\(\dim V\le2\). Three independent vectors would have value
one on themselves and their pairwise sums. All three polar
values would be one, making the value on the triple sum zero.
Conversely the nonzero indicator works in dimensions zero,
one and two. This pins down the hypothesis needed in the last
line of scan~16 independently of the sign disputed both by Claude Opus~5.5 and in \citep[R69-07 and K69-02]{IVSA04Marks}.
With varying target, an injective
linear map \(V\to Z\) already works in every dimension
\citep[question~32]{IVPro69Pairs}.

\paragraph{Comparing the coordinates.}
\label{sf:quaternion-coordinate}
On the binary plane use the factor set in
\citep[question~31]{IVPro69Pairs},
\[
 f(a,b)=a_0b_0+a_1b_1+a_1b_0.
\]
It has the required diagonal. The lifts of the two basis
vectors square to the central involution and anticommute,
so \(E_0=Q_8\). In particular no nonzero subgroup of the
plane admits a splitting. Write a triple above
\((y,x,x+y)\) with central bits summing to \(s\).
The central correction in the product is
\[
 f(y,y')+f(x,x')+f(x+y,x'+y')
       = f(x,y')+f(y,x').
\]
Replacing \(s\) by \(z=s+f(x,y)\) leaves precisely
\(f(y,x')+f(x',y)=\beta(x',y)\).
The three sections become \(A,B,C\) of
\eqref{eq:binary-extraspecial-law}. The quaternion group
thus enters before the three pullbacks. To see the group
after them acting on the lines, turn to
\hyperref[trialitarian:quaternion]{the triangles disjoint
from a marked triangle}.

\section{Source readings and corrections}
\label{sec:three-splittings-source-comparison}

\paragraph{The commutator has to use the lifts.}
\label{sf:three-splittings-commutator-target}
Scan~33 distinguishes \(\varphi_i:V^\omega\to\Gamma\) from their
lifts \(\psi_i:V^\omega\to\widetilde\Gamma\). The commutator
display on scan~34 uses the \(\varphi\)-shaped symbol. In the abelian group \(\Gamma\), that
commutator is zero. The nontrivial formula must concern the lifted
\(\psi_i\), denoted \(A,B,C\) here. The map targets determine the repair, whatever the similarity of the handwritten letters.

\paragraph{The sign of the polar.}
\label{sf:three-splittings-commutator-sign}
The same line writes the product \(ABA^{-1}B^{-1}\) with right side
\(\lambda(x)+\lambda(y)-\lambda(x+y)\). With the cyclic product
defined in scan~33, Theorem~\ref{thm:three-splittings-quadratic-classification}
gives its negative: \(\lambda(x+y)-\lambda(x)-\lambda(y)\).
The integral model distinguishes the two signs.
Over a target killed by two they coincide. Simply replacing
\(ABA^{-1}B^{-1}\) by \(A^{-1}B^{-1}AB\) also leaves the
commutator unchanged here. The two words are conjugate by
\(AB\), and the commutator is central. Exchanging \(A,B\)
does negate the central value,
as noted by Claude Opus~5.5. The factor
order is fixed on the source page. Cyclic invariance, the sign change
on reversing orientation, and the quadratic classification remain valid
with the corrected commutator formula.

\paragraph{The quadratic function and its linear freedom.}
\label{sf:three-splittings-quadratic-scope}
Scan~36 gives the boxed constant-second-difference formula and states
that the freedom in a normalized solution is an additive homomorphism.
These assertions hold when the solution set is nonempty, as proved in
Theorem~\ref{thm:three-splittings-quadratic-classification}. They concern
normalized functions with biadditive polar, and do not impose
\(\lambda(-x)=\lambda(x)\). In particular a homogeneous quadratic form cannot replace this class of functions.

\paragraph{Reading the increments.}
\label{sf:polar-increments}
For the unboxed formulas use the boxed second difference
on scan~36 as a check
\citep[scans~34 and 36]{IVNetReadings},
\citep[claim~1612]{IVPro74Polar}. The transcription of the
eight-term display on scan~34 mixes \(u\) and \(u'\).
Allowing an independent \(u'\) adds \(\kappa(x-y,u'-u)\)
to the difference between the two sides. Take the same step
\(u\) at both occurrences. Likewise the first display on
scan~36 has \(x-v\) in one place. With \(\lambda(t)=t\)
over the integers this would give \(2v\) on the left and
zero on the right. The box uses \(x+v\) throughout.
Finally, for the difference \(f\) of two solutions,
the canceled \(+f(x)\) belongs in the second difference
when \(x\) varies. With that term omitted, \(u=v=0\)
would force \(f(x)=0\). With it retained, setting \(x=0\)
gives additivity, which in turn suffices for all \(x\).
These choices concern the mathematics of the displays.
They leave open the precise strokes in the overwritten line
and the last sign in the inverse product
\citep[K74-01, scan~34]{IVK74Orbits}.

\paragraph{The finite-module existence trial.}
\label{sf:three-splittings-diagonal-divisibility}
The final sentence of scan~36 proposes that the diagonal values belong
to \(2Z\). Its only stated freeness hypothesis is on \(V\) over
\(\mathbb Z/n\mathbb Z\); the earlier target \(Z\) is an arbitrary
central abelian kernel. At that scope the proposed necessity fails for
\(V=\mathbb Z/4\mathbb Z\), \(Z=\mathbb Z/2\mathbb Z\), with
the values \(0,0,1,1\) proved above. The exact replacement is
\eqref{eq:finite-module-diagonal-obstruction}. Diagonal divisibility
by two remains sufficient. The sentence reaches the edge of the sheet
with an uncertain final word; the next scan is an administrative letter,
so no further target hypothesis is supplied there. The correction
concerns the general-target reading actually stated, while retaining
that unfinished boundary.
\chapter{Partial sections, cubic lines and root planes}
\label{ch:cubic-partial-sections-root-planes}

The partial-section construction on three sets of three elements gives
the incidence graph of the twenty-seven lines in its integral lattice
model. The manuscript passes between independent triples, nine-point
grids and root planes, and records the numbers \(720\), \(120\) and
\(40\) \cite[scans~21, 26--28, 30--31 and~52--53]{GrothCote74}.
We establish the actual maps behind these counts. The classical
nine-line configurations and their unique complementary partners are
described by Elsenhans and Jahnel
\cite[\S2, especially Facts~2.6 and~2.9 and Proposition~2.8]{ElsenhansJahnel2011Steiner}.
The exceptional classes, the \(E_6\) lattice and the interpretation by
orthogonal \(A_2\) systems also occur in Dolgachev and Duncan
\cite[author PDF, \S2 and the proof in \S10.1, pp.~7--9 and~45]{DolgachevDuncan2019Cubic}.
These are known human constructions. The proofs below make their
comparison with the manuscript's coordinates explicit, and keep the
category of isomorphisms separate from unspecified diagram arrows.

\section{The graph and its integral model}

Let \(A,B,C\) be disjoint sets, each of cardinality three. A partial
section of size two chooses one element from each of two distinct
sets. Its graph \(\mathcal D(A,B,C)\) has vertex set
\[
 (A\times B)\sqcup(B\times C)\sqcup(C\times A).
\]
Inside one product, two distinct vertices are adjacent when both
coordinates differ. Between two products, they are adjacent when
their coordinate in the shared set is equal. Products here denote
the corresponding two-element partial sections; the cyclic notation
does not introduce an ordering of those sections.

Let
\[
 L=\mathbb Zh\oplus\bigoplus_{i=1}^{6}\mathbb Ze_i,
 \qquad h^2=1,\quad e_i^2=-1,
 \qquad h\cdot e_i=e_i\cdot e_j=0\quad(i\ne j),
\]
and put \(K=-3h+\sum_i e_i\). Define
\begin{equation}\label{eq:cubic-line-classes}
 E_i=e_i,\qquad L_{ij}=h-e_i-e_j\quad(i<j),\qquad
 Q_i=2h-\sum_{j\ne i}e_j.
\end{equation}
For an unordered two-element set \(S=\{i,j\}\), write
\(L_S=L_{ij}\). The graph \(\mathcal D_L\) has these twenty-seven
vectors as vertices, adjacent when their pairing is one.

\begin{theorem}[The partial-section graph and the line classes]
\label{thm:cubic-partial-section-model}
The vectors in~\eqref{eq:cubic-line-classes} are exactly the integral
solutions of \(v^2=K\cdot v=-1\). The graph \(\mathcal D_L\) is
isomorphic to \(\mathcal D(A,B,C)\), and both graphs are strongly
regular with parameters \((27,10,1,5)\).
More precisely, choose \(A=I=\{1,2,3\}\),
\(B=J=\{4,5,6\}\) and \(C=\{0,1,2\}\). An isomorphism is
\begin{equation}\label{eq:cubic-partial-section-map}
 \begin{aligned}
 (i,j)&\longmapsto L_{ij} &&\text{on }A\times B,\\
 (j,0)&\longmapsto E_j,&
 (j,1)&\longmapsto Q_j,&
 (j,2)&\longmapsto L_{J\setminus\{j\}},\\
 (0,i)&\longmapsto Q_i,&
 (1,i)&\longmapsto E_i,&
 (2,i)&\longmapsto L_{I\setminus\{i\}}.
 \end{aligned}
\end{equation}
The second and third lines describe \(B\times C\) and
\(C\times A\), respectively. Its inverse reads off the indicated
class type and index, using the complementary index for an internal
pair. The graph has \(135\) edges and \(45\) triangles.
\end{theorem}

\begin{proof}
Write \(v=ah+\sum b_i e_i\). The two equations give
\[
 \sum b_i=1-3a,\qquad \sum b_i^2=a^2+1.
\]
Cauchy's inequality implies \((1-3a)^2\leq6(a^2+1)\), hence
\(a\in\{0,1,2\}\). If \(a=0\), exactly one coefficient is
\(+1\). If \(a=1\), exactly two coefficients are \(-1\).
If \(a=2\), the sum and the sum of squares are \(-5\) and \(5\),
so five coefficients are \(-1\). One can see the last assertion
directly from \(\sum b_i(b_i+1)=0\): every summand is nonnegative,
so each coefficient is \(0\) or \(-1\). This proves completeness
of the displayed list.

For distinct vertices its nonzero pairings are exactly
\begin{equation}\label{eq:cubic-line-incidences}
 \begin{aligned}
 E_i\cdot L_{jk}=Q_i\cdot L_{jk}=1
     &\quad\Longleftrightarrow\quad i\in\{j,k\},\\
 E_i\cdot Q_j=1&\quad\Longleftrightarrow\quad i\ne j,\\
 L_{ij}\cdot L_{k\ell}=1
     &\quad\Longleftrightarrow\quad
       \{i,j\}\cap\{k,\ell\}=\varnothing.
 \end{aligned}
\end{equation}
The map~\eqref{eq:cubic-partial-section-map} lists each of the
twenty-seven vectors once. Its inverse therefore has both composites
equal to the identity. Within each component the pairing rules give
exactly the condition that both coordinates differ. Across
\(A\times B\) and either other component they pick out the common
\(I\)- or \(J\)-index. Across \(B\times C\) and \(C\times A\),
the adjacent type pairs are \(E/Q\), \(Q/E\) and \(L/L\).
These are precisely equality of the displayed \(C\)-coordinates.
Thus the bijection and its inverse preserve adjacency.

Every vertex has four neighbors in its component and three in each
other component. An adjacent pair in one component has just the
remaining pair of coordinates as a common neighbor. For the adjacent
pair \((a,b)\), \((a,c)\), the unique common neighbor is
\((b,c)\). For a nonadjacent pair \((a,b)\), \((a,b')\) in one
component, there are two common neighbors in that component and
three in \(A\times C\). For a nonadjacent cross pair
\((a,b)\), \((a',c)\), with \(a\ne a'\), there are two common
neighbors in each of their components and one in \(B\times C\).
Relabeling the three sets exhausts the cases. This gives the four
strongly regular parameters. There are \(27\cdot10/2=135\) edges;
each edge belongs to its unique triangle, giving \(135/3=45\)
triangles.
\end{proof}

\section{Sixers and the full automorphism group}

A \emph{sixer} is an independent set of six vertices. A root is an
element of \(L\) satisfying \(r^2=-2\) and \(K\cdot r=0\).
For a root let
\[
 s_r(v)=v+(v\cdot r)r.
\]
Set
\begin{equation}\label{eq:cubic-root-basis}
 r_i=e_i-e_{i+1}\quad(1\leq i\leq5),\qquad
 r_6=h-e_1-e_2-e_3,
\end{equation}
and let \(W\) be the subgroup of integral isometries generated by
their six reflections.

\begin{theorem}[Sixers and the Weyl action]
\label{thm:cubic-sixers-weyl-action}
There are exactly \(72\) roots and \(72\) sixers. The group \(W\)
acts faithfully on \(\mathcal D_L\), is transitive on the roots and
on the sixers, and equals the full graph automorphism group. Its
order is \(51840\). Each independent triple extends to exactly two
sixers; there are \(720\) independent triples, forming one \(W\)-orbit.
\end{theorem}

\begin{proof}
The root equations for \(r=ah+\sum b_i e_i\) are
\(\sum b_i=-3a\) and \(\sum b_i^2=a^2+2\). Cauchy's inequality
gives \(|a|\leq2\). The complete list is
\begin{equation}\label{eq:cubic-all-roots}
 e_i-e_j\ (i\ne j),\qquad
 \pm(h-e_i-e_j-e_k)\ (i<j<k),\qquad
 \pm\left(2h-\sum_i e_i\right).
\end{equation}
For \(a=0\), the only coefficients are one \(+1\) and one \(-1\).
For \(a=1\) or \(2\), the sum and squares force respectively three
or six coefficients \(-1\); negative \(a\) gives the negatives.
Thus there are \(30+40+2=72\) roots.
Each reflection is an integral involutive isometry fixing \(K\).
The complete solution descriptions show that it permutes both the
line classes and the roots.

The first five reflections generate all permutations of the six
indices, so \(W\) contains every reflection in a three-index root.
Writing \(r_I=h-\sum_{i\in I}e_i\) and
\(r_J=h-\sum_{j\in J}e_j\), we have
\(s_{r_I}(r_J)=r_I+r_J=2h-\sum e_i\).
Conjugating a reflection by this element shows that the final root
reflection also belongs to \(W\). The root orbit contains every
difference root, and
\[
 s_{r_I}(e_1-e_4)=h-e_2-e_3-e_4
\]
reaches the three-index type. The preceding formula reaches the
last type, and a reflection changes its own root's sign. Hence the
root action is transitive.

All sixers are of the following five types:
\[
 \begin{gathered}
 \{E_1,\ldots,E_6\},\qquad \{Q_1,\ldots,Q_6\},\\
 \{E_i:i\in U\}\cup\{L_{jk}:\{j,k\}\subset U^c\},
      \qquad |U|=3,\\
 \{Q_i:i\in U\}\cup\{L_{jk}:\{j,k\}\subset U^c\},
      \qquad |U|=3,\\
 \{E_i,Q_i\}\cup\{L_{jk}:k\notin\{i,j\}\},
      \qquad i\ne j.
 \end{gathered}
\]
Their numbers are \(1,1,20,20,30\). To prove exhaustion, an
independent set containing both an \(E\) and a \(Q\) can contain
only \(E_i,Q_i\) with the same index, and no other vertex of those
types. The remaining four pairs avoid \(i\) and must pairwise
intersect. Four distinct pairwise-intersecting edges of a simple
graph form a star: if three form a triangle, no fourth edge meets
all three; otherwise the common vertex of the first two belongs to
every remaining edge. This gives precisely the last type. If a sixer
has \(k\) vertices of type \(E\) and none of type \(Q\), the
remaining \(m=6-k\) pairs use \(m\) indices and pairwise intersect.
A star has at most \(m-1\) edges; a nonstar such family is a triangle.
Thus \(m=0\), or \(m=3\) with all three triangle edges. The same
reasoning applies to \(Q\), and also excludes six vertices of type
\(L\).

Reflecting the all-\(E\) sixer in \(r_I\) produces
\(E_4,E_5,E_6,L_{12},L_{13},L_{23}\). Reflection of this sixer in
\(h-e_1-e_4-e_5\) produces
\(E_6,Q_6,L_{12},L_{13},L_{14},L_{15}\).
Permutations give all mixed types. Reflection in \(2h-\sum e_i\)
exchanges \(E_i\) and \(Q_i\), and fixes every \(L_{ij}\).
This proves transitivity on all \(72\) sixers.

An automorphism fixing every \(E_i\) fixes the whole graph:
\(L_{ij}\) is uniquely specified by its two neighbors \(E_i,E_j\)
in that sixer, and \(Q_i\) by its five neighbors there. Hence the
setwise stabilizer of a sixer has order at most \(6!=720\), and
the full automorphism group has order at most \(72\cdot720\).
The subgroup \(W\) has an orbit of size \(72\) and contains all
\(720\) permutations stabilizing the all-\(E\) sixer. Equality
follows. Its lattice action is faithful on the graph because the
\(E_i\) and \(L_{12}\) recover the basis, including
\(h=L_{12}+E_1+E_2\).

For completeness, the two extensions of each independent triple can
be read from the exhaustive sixer list. Three \(E\)'s extend to
the all-\(E\) sixer and to the sixer whose three \(L\)-pairs use
their complementary indices. Two \(E\)'s and one \(L\)-pair have
two choices for the third \(E\). A triple
\(E_i,L_{ab},L_{ac}\) extends to the mixed sixer with missing
index \(i\) and star center \(a\), and to the sixer whose
\(L\)-triangle has vertices \(a,b,c\). The cases with \(Q\)
in place of \(E\) are identical. A triple \(E_i,Q_i,L_{ab}\)
has the two mixed extensions with star centers \(a\) and \(b\).
Finally, three \(L\)-pairs form either a triangle, giving the
complementary \(E\)- and \(Q\)-extensions, or a three-edge star,
giving the two mixed extensions indexed by its two unused indices.
The pairing rules exhaust all types of independent triple. Counting
incidences with sixers gives
\(72\binom63/2=720\). Transitivity follows by extending the
triple to a sixer and using its full permutation stabilizer.
\end{proof}

For an independent triple \(T\), the numbers of vertices outside
\(T\) with respectively \(0,1,2,3\) neighbors in \(T\) are
\(6,9,6,3\). For \(T=\{E_1,E_2,E_3\}\), this follows by
separating the \(E\)'s, \(Q\)'s and the internal and cross
\(L\)-pairs. Transitivity proves the general statement. It supplies
the full distribution behind the partial neighbor counts on scan~21.

\section{Grids, root planes and three-part partitions}

A \emph{grid} is an induced nine-vertex subgraph isomorphic to a
\(3\)-by-\(3\) array in which adjacency means that both coordinates
differ. Its independent triples are exactly the three rows and three
columns. An \(A_2\) plane is a rational plane spanned by roots
\(r,s\) with \(r\cdot s=1\); the negative sign of the lattice form
is included in this convention.

\begin{theorem}[The grid and root-plane bijections]
\label{thm:cubic-grids-root-planes}
There are \(120\) grids and \(120\) \(A_2\) planes. Every
independent triple belongs to a unique grid. Each grid has exactly
two disjoint partner grids, which together with it partition all
twenty-seven vertices. Each \(A_2\) plane has exactly two orthogonal
\(A_2\) partners, which with it give an orthogonal decomposition
of \(K^\perp\otimes\mathbb Q\). There are \(40\) such grid
partitions and \(40\) such orthogonal decompositions.
The mutually inverse, \(W\)-equivariant maps are
\begin{equation}\label{eq:cubic-grid-plane-maps}
 \begin{aligned}
 P(G)&=\operatorname{span}_{\mathbb Q}
     \{r\text{ a root}:r\cdot v=0\text{ for every }v\in G\},\\
 G(P)&=\{v\in\mathcal D_L:v\cdot r=0\text{ for every }r\in P\}.
 \end{aligned}
\end{equation}
They identify disjoint grid partners with orthogonal plane partners
and hence induce a bijection on the corresponding unordered triples.
Each plane contains exactly six roots, forming its \(A_2\) system.
\end{theorem}

\begin{proof}
For an independent triple \(T\), put
\[
 G(T)=T\cup\{v\notin T:|N(v)\cap T|=2\}.
\]
For \(T=\{E_1,E_2,E_3\}\), the six added vertices are
\(Q_1,Q_2,Q_3,L_{12},L_{13},L_{23}\). The array whose row
indexed by \(i\in I\) is
\((E_i,Q_i,L_{I\setminus\{i\}})\) is a grid by the pairing
rules. Transitivity on triples proves this for every \(T\).
Conversely, the other six vertices of a grid containing \(T\)
all have exactly two neighbors in \(T\), so the grid must be
\(G(T)\). A grid has six independent triples, giving
\(720/6=120\) grids, in one \(W\)-orbit.

Write the preceding grid as \(G_I\), define \(G_J\) with the
complementary indices, and put
\(G_X=\{L_{ij}:i\in I,j\in J\}\). These three grids partition
the vertices. The neighborhood in \(G_I\) of a vertex in \(G_J\)
is one member of one parallel family of three lines in the array;
the neighborhood of a vertex in \(G_X\) is one member of the
other family. If a triple outside \(G_I\) uses both kinds, a
vertex in \(G_I\) has exactly two neighbors in that triple. Indeed,
if the two parallel neighborhoods are distinct, take the intersection
of one with the transverse neighborhood; if they coincide, take a
point on that line outside the transverse neighborhood. Consequently
the grid of a mixed independent triple meets \(G_I\). A disjoint
grid must have its independent triples wholly in \(G_J\) or
\(G_X\), and uniqueness of their completion forces it to be one
of those two grids. Transitivity proves the partner assertion and
the count \(120/3=40\).

Every pair of roots with pairing one spans a plane containing
\(\pm r,\pm s,\pm(r+s)\). These six roots give at least twelve
ordered pairs with pairing one. For \(r=e_1-e_2\), all roots
pairing to one with \(r\) are
\[
 e_2-e_j,\ e_j-e_1\quad(3\leq j\leq6),
\]
the six positive three-index roots containing \(1\) but not \(2\),
and the six negatives of those containing \(2\) but not \(1\).
Root transitivity gives \(72\cdot20=1440\) ordered pairs in all.
Each pair spans a unique plane, so there are at most \(120\)
\(A_2\) planes.

A root orthogonal to \(G_I\) has \(b_1=b_2=b_3=0\), from
the three \(E\)'s, and \(a=0\), from an internal \(L\)-pair.
Thus these roots are precisely \(e_j-e_k\) with \(j,k\in J\).
Their span is the plane \(P_J\). Conversely, a line class
orthogonal to \(P_J\) has equal coefficients at \(e_4,e_5,e_6\);
the complete line list gives exactly \(G_I\). Transport by \(W\)
therefore gives an injection from the \(120\) grids to the root
planes, with the displayed inverse on its image. The upper bound
forces surjectivity and exactly six roots in every plane. This
also proves both composites in~\eqref{eq:cubic-grid-plane-maps}
and their equivariance.

The roots perpendicular to \(P_J\) are the differences on \(I\)
and
\(\pm r_I,\pm r_J,\pm(r_I+r_J)\).
They form two mutually orthogonal \(A_2\) systems. A pair with
pairing one cannot use one root from each, so these are the only
two perpendicular \(A_2\) planes. Each plane consequently belongs
to one orthogonal triple, giving \(40\) triples. For the canonical
triple the fixed grids are \(G_I,G_J,G_X\); equivariance proves
the claimed identification of the two kinds of partition.
\end{proof}

The array convention does not alter the classical nine-line sets.
Over \(\mathbb F_3\), the coordinate change
\((a,b)\mapsto(a+b,a-b)\), with inverse
\((u,v)\mapsto(2(u+v),2(u-v))\), changes the rule ``both
coordinates differ'' into the rule ``exactly one coordinate agrees.''
For nonzero differences \(\delta a,\delta b\), one has
\(\delta a=\delta b\) or \(\delta a=-\delta b\), and precisely
one transformed difference vanishes. If exactly one original
difference vanishes, both transformed differences are nonzero.
Thus the triangular rows and columns used for pairs of Steiner
trihedra are the same nine-point graphs in different coordinates.
Elsenhans and Jahnel give the classical counts and the unique two
complementary partners; Dolgachev and Duncan identify the associated
orthogonal root systems
\cite[\S2, Fact~2.9 and Remarks~2.11]{ElsenhansJahnel2011Steiner}
\cite[author PDF, proof in \S10.1, p.~45]{DolgachevDuncan2019Cubic}.
The fixed-vertex map above specifies which grid corresponds to a
given root plane.

\section{The integral subsystem}

\begin{proposition}[The root basis and the index-three subsystem]
\label{prop:cubic-root-basis-index-three}
The roots in~\eqref{eq:cubic-root-basis} form an integral basis of
\(Q=K^\perp\cap L\), whose negative Gram matrix is the \(E_6\)
Cartan matrix and has determinant \(3\). In this basis,
\begin{equation}\label{eq:cubic-r456-corrected}
 r_{456}:=h-e_4-e_5-e_6
 =r_1+2r_2+3r_3+2r_4+r_5+r_6.
\end{equation}
The sublattice \(M\) with ordered basis
\((r_1,r_2,r_4,r_5,r_6,r_{456})\) is the orthogonal sum of three
\(A_2\) root lattices. It has determinant \(27\), index \(3\)
in \(Q\), and \(Q/M\cong\mathbb Z/3\mathbb Z\), generated by
the class of \(r_3\).
\end{proposition}

\begin{proof}
For \(v=ah+\sum b_i e_i\in Q\), subtracting \(ar_6\) leaves
an integral combination of the \(e_i\) with coefficient sum zero.
These combinations have the unique basis
\(e_i-e_{i+1}\), \(1\leq i\leq5\). This proves the integral
basis assertion. Its negative Gram matrix has the five-node chain
\(1,2,3,4,5\) and the sixth node attached to node \(3\).
The chain matrix has determinant \(6\), and the central diagonal
entry of its inverse is \(3/2\): solving the chain system against
the third basis vector gives
\((1/2,1,3/2,1,1/2)\).
The Schur complement is \(2-3/2=1/2\), giving determinant \(3\).

Expanding~\eqref{eq:cubic-r456-corrected} in the basis of \(L\)
proves the formula. The three displayed pairs for \(M\) have
diagonal pairings \(-2\) and internal pairing \(1\), with all
cross pairings zero. Thus the negative Gram determinant is
\(3^3=27\). The transition determinant to the basis of \(Q\)
has absolute value \(3\), since the only omitted basis vector is
\(r_3\) and its coefficient in \(r_{456}\) is \(3\).
All other basis classes vanish in the quotient, and the corrected
formula gives precisely \(3[r_3]=0\). This proves the index and
the quotient description. The manuscript's pair \((r_0,r_6)\),
where \(r_0=2h-\sum e_i=r_6+r_{456}\), spans the same third
\(A_2\) lattice by a unimodular change of basis.
\end{proof}

\section{The precise category of partitioned graphs}

Let \(\mathscr P\) be the groupoid of nine-element sets equipped
with an unordered partition into three three-element blocks, with
block-preserving bijections. Let \(\mathscr G\) be the groupoid
of graphs isomorphic to \(\mathcal D_L\), equipped with an
unordered partition into three grids, with graph isomorphisms
preserving the partition. In each case a morphism may permute
the three blocks. The partial-section construction defines a
functor \(F:\mathscr P\to\mathscr G\), using its three product
components as the distinguished grids.

\begin{theorem}[Partition coordinates and exact stabilizers]
\label{thm:cubic-partition-groupoid}
The functor \(F\) is an equivalence of groupoids. It has the
following intrinsic inverse. If \(\mathcal H=\{H_1,H_2,H_3\}\)
is a grid partition, let \(A_H\), for \(H\in\mathcal H\), be
the set of connected components of the bipartite adjacency graph
between the other two grids. Each such bipartite graph consists
of three disjoint copies of \(K_{3,3}\). The disjoint union
\(\bigsqcup_{H\in\mathcal H}A_H\), partitioned into these
three sets, is the inverse object. A vertex \(x\in H\) is
recovered as the partial section consisting of its connected
component in each of the two bipartite graphs that contain \(H\).

In the full group \(W\), the setwise stabilizer orders of an
independent triple, a grid (equivalently its root plane), and an
unordered three-grid partition (equivalently its orthogonal
three-plane decomposition) are respectively
\[
 72,\qquad432,\qquad1296.
\]
The first stabilizer is isomorphic to
\(\mathfrak S_3\times\mathfrak S_3\times C_2\), and the
partition stabilizer to
\((\mathfrak S_3)^3\rtimes\mathfrak S_3\), where the last
factor permutes the three factors. The stabilizer of an ordered
independent triple has order \(12\), and that of an ordered
three-grid partition has order \(216\).
\end{theorem}

\begin{proof}
Every grid partition is transported from the canonical product
partition by an element of \(W\): choose one grid, use its
transitivity, and apply uniqueness of its two partners. In the
canonical coordinates the bipartite graph between, for example,
\(A\times B\) and \(A\times C\) has three components, one
for each \(a\in A\), each a complete bipartite graph with three
vertices on each side. The same statement holds for the other
two pairs. Thus the construction of each \(A_H\) is intrinsic
and has the asserted cardinality.

For \(x\in H\) and \(H'\ne H\), let \(c_{H'}(x)\in A_{H'}\)
be the component containing \(x\) in the graph between the two
grids other than \(H'\). The assignment
\[
 x\longmapsto\{c_{H'}(x):H'\in\mathcal H,\ H'\ne H\}
\]
is, in the canonical coordinates, precisely the original pair of
coordinates of \(x\). It is consequently a bijection preserving
both adjacency and the three components. Conversely, an element
\(a\) of an original block corresponds to the unique bipartite
component of vertices whose shared coordinate is \(a\). These
are inverse bijections on each block and on each partial section.
A partition-preserving graph isomorphism sends every bipartite
component to its corresponding component and therefore induces a
block-preserving bijection of the reconstructed set. Both displayed
composites are identities on their elements; the constructions
commute with every morphism. These are the two natural
isomorphisms giving the equivalence, including full faithfulness.

The automorphism group of a partitioned nine-element set permits
arbitrary permutations within the three blocks and arbitrary
permutations of the blocks. The equivalence therefore identifies
the partition stabilizer with the indicated semidirect product,
of order \(6^3\cdot6=1296\). The orbit sizes already proved
give the other orders as
\(51840/720=72\) and \(51840/120=432\).
For the triple \(\{E_1,E_2,E_3\}\), permutations of \(I\),
permutations of \(J\), and the reflection in \(r_J\) commute
and generate a subgroup of order \(6\cdot6\cdot2=72\).
The reflection fixes the triple and changes the complementary
\(E\)'s to \(L\)'s, so it is not an index permutation. This
subgroup is the whole triple stabilizer. Its action on the three
members is the full \(\mathfrak S_3\), giving ordered stabilizer
order \(72/6=12\). The block-permuting factor in the partition
stabilizer is also the full \(\mathfrak S_3\), giving
\(1296/6=216\) when the three grids are ordered.
\end{proof}

The theorem concerns bijections and graph isomorphisms with the
stated data. It supplies both directions of this particular
equivalence. It does not assign objects or morphisms to the other
unfinished arrows on scans~26 and~30. The later Sylow and
normalizer assertions require their own group-theoretic statements.

\section{Comparison with the source formulas}
\label{sec:cubic-line-graph-source-comparison}

\paragraph{The cross rule and its types.}
\label{sf:cubic-cross-rule}
In the partial-section formula on scan~27, the displayed cross
comparison uses inequality of the shared coordinate. With the
within-component rule that both coordinates differ, that gives
degree \(4+6+6=16\). The equality rule stated on scans~52--53
gives degree \(10\) and agrees with the line-class pairing under
\eqref{eq:cubic-partial-section-map}
\cite[scans~27, 52--53]{GrothCote74}.
The degree-\(16\) graph obtained by changing only the cross rule
is not the complement of \(\mathcal D_L\): complementation also
changes the within-component rule to exactly one equal coordinate.
For example, in the degree-\(16\) variant an adjacent within-product
pair has seven common neighbors, whereas an adjacent cross pair
can have eight. A prime is also ambiguous in the second within-product comparison on scan~27. The correctly typed
conditions for \((x,x')\) and \((y,y')\) in one product are
\(x\ne y\) and \(x'\ne y'\). The later set formulation fixes
the intended comparison without relying on the ambiguous prime.

\paragraph{The internal-pair labels.}
\label{sf:cubic-hexagon-labels}
The lists on scan~30 include \((12,23,34)\) and
\((45,56,61)\). For the internal-pair model attached to
\(I=\{1,2,3\}\) and \(J=\{4,5,6\}\), the required triples
are \((12,23,31)\) and \((45,56,64)\). Indeed,
\(L_{12}\cdot L_{34}=L_{45}\cdot L_{61}=1\), whereas the
three pairs on either three-element index set pair to zero.
The corresponding labels \(23,31,12\) and \(56,64,45\) are
present in the more detailed diagram on scan~31
\cite[scans~30--31]{GrothCote74}.
This replacement preserves the grid counts and the explicitly
proved correspondences; it does not complete every diagram arrow.

\paragraph{The coefficient formula and the surviving index.}
\label{sf:cubic-root-coefficients}
The reading of scan~28 as
\(3(r_1+r_2+r_3)+2r_4+r_5+r_6\) cannot equal \(r_{456}\)
in the displayed basis: it is
\(h+2e_1-e_2-e_3-e_4-e_5-e_6\), of square \(-8\).
It differs from \(r_{456}\) by \(2r_1+r_2\).
The small internal mark in the parenthesis is not treated as
unambiguous handwriting; the algebraic correction is nevertheless
forced by the named basis and root. The correct coefficients are
\(1,2,3,2,1,1\), as in~\eqref{eq:cubic-r456-corrected}.
The manuscript's index \(3\) remains valid, including its use
of \((r_0,r_6)\) for the last \(A_2\) factor
\cite[scan~28]{GrothCote74}.

\paragraph{Counts, actions and morphisms.}
\label{par:cubic-count-scope}
The orbit counts \(720,120,40\) and stabilizer orders
\(72,432,1296\) on scans~26 and~30 are valid for the unordered
objects specified above. Ordering a triple or a grid partition
changes the stabilizer, as Theorem~\ref{thm:cubic-partition-groupoid}
states explicitly. These counts alone do not establish the
unfinished geometric or categorical arrows. The present proofs
provide the graph isomorphism, the plane/grid inverse, and the
partition-preserving isomorphism-groupoid inverse at their actual
types. The Sylow and normalizer passages later on scan~53 are not part of these two passages.
\chapter{Triads, double-sixes and their symmetry groups}
\label{ch:cubic-triads-double-sixes}

We continue with the graph \(\mathcal D_L\), its line classes
\(E_i,L_{ij},Q_i\), and its full automorphism group \(W\) from
Chapter~\ref{ch:cubic-partial-sections-root-planes}. The manuscript
relates its independent triples to hexagons, grids and double-sixes,
and then studies the groups preserving these configurations
\cite[scans~29, 47--53 and~57--60]{GrothCote74}.
The distinction between a configuration, its ambient embedding and
its ordered markings is essential to the group calculations.
All graphs in this chapter are finite, simple and undirected;
all subgraphs mentioned as configurations are induced subgraphs.

\section{Double-sixes and their fifteen-point complements}

A \emph{double-six} is a union \(A\amalg B\) of two disjoint
sixers with labelings \(A=\{a_1,\ldots,a_6\}\) and
\(B=\{b_1,\ldots,b_6\}\) for which \(a_i\) is adjacent to
\(b_j\) exactly when \(i\ne j\). The two sixers are unordered
unless an ordering is expressly included. For a six-element set
\(M\), write \(\operatorname{KG}(M,2)\) for the graph on its
two-element subsets, adjacent when disjoint.

\begin{theorem}[Double-sixes and complementary pair graphs]
\label{thm:cubic-double-six-complement}
Every sixer has a unique opposite sixer. There are \(36\)
double-sixes, forming one \(W\)-orbit. Taking the complement in
\(\mathcal D_L\) gives a bijection between these double-sixes and
all induced subgraphs isomorphic to \(\operatorname{KG}(6,2)\).
The inverse is also set complement.
The abstract automorphism group of such a fifteen-point graph is
\(\mathfrak S_6\). Its ambient stabilizer in \(W\) is
\(\mathfrak S_6\times C_2\), of order \(1440\); restriction to
the fifteen-point graph is projection to \(\mathfrak S_6\), with
kernel \(C_2\).
\end{theorem}

\begin{proof}
For the sixer \(E=\{E_1,\ldots,E_6\}\), precisely the vertices
\(Q_i\) have five neighbors in \(E\). The vertices \(L_{ij}\)
have two. Thus the unique opposite sixer is
\(Q=\{Q_1,\ldots,Q_6\}\). Transitivity on sixers transports
uniqueness to every sixer. Opposition is an involution with no fixed
sixer, so there are \(72/2=36\) double-sixes, in one orbit.
The double-six graph is connected and bipartite: distinct vertices
in the same part have common neighbors, and a matched nonadjacent
cross-pair has a path of length three. Its bipartition is therefore
unique up to interchange. The canonical complement consists of
all \(L_{ij}\), and their pairing rule identifies it with
\(\operatorname{KG}(6,2)\).

We prove that every induced copy \(H\) of this fifteen-point graph
arises in this way. Its six independent five-sets are exactly the
stars
\[
 S_i=\{ij:j\ne i\}\qquad(1\leq i\leq6).
\]
Indeed, a pairwise-intersecting family of two-subsets without a
common endpoint has at most three members. Choose \(ab,ac\) and
then an edge avoiding \(a\); it must be \(bc\), and no fourth
edge can meet all three. A family of five is consequently a full
star. Each vertex \(ij\) lies in exactly the stars \(S_i,S_j\),
so the six stars intrinsically recover the six labels and every
pair vertex. This proves \(\operatorname{Aut}(H)=\mathfrak S_6\).

Every vertex outside an ambient triangle is adjacent to exactly
one point of that triangle. To recall the proof, it cannot have
two such neighbors, since their edge already has its unique common
neighbor in the triangle. The three triangle vertices have eight
neighbors each outside the triangle; these disjoint sets exhaust
all \(24\) outside vertices. The triangles of \(H\) are its
\(15\) perfect matchings, and each vertex of \(H\) belongs to
three of them. For \(x\notin H\), counting its incidences with
these triangles gives
\[
 3|N(x)\cap H|=15.
\]
The set \(N(x)\cap H\) is independent, since an adjacent pair
in \(H\) already has its unique third triangle vertex there.
Thus \(N(x)\cap H\) is one of the stars \(S_i\).

Let \(P_i\) be the set of outside vertices with this star as their
neighborhood in \(H\), and put \(m_i=|P_i|\). A vertex \(ij\)
has six neighbors in \(H\) and four outside, whence
\(m_i+m_j=4\) for every distinct \(i,j\). These equations give
\(m_i=2\) for every \(i\). Two vertices of \(P_i\) share all
five vertices of \(S_i\) and hence are nonadjacent. For
\(x\in P_i\), the unique triangle on the edge \(x,ij\) has
its third vertex in \(P_j\): no vertex of \(H\) can serve,
because an internal neighbor of \(ij\) avoids \(i\); nor can
a vertex of \(P_i\) serve. Consequently the cross-edges between
\(P_i\) and \(P_j\) form a perfect matching.
There is no triangle among the outside vertices: an edge between
\(P_i\) and \(P_j\) already has \(ij\) as its unique third
triangle vertex.

Write \(P_1=\{a_1,b_1\}\), and, for \(j>1\), let \(b_j\)
be the neighbor of \(a_1\) in \(P_j\), with \(a_j\) its
other member. The vertices \(b_j,b_k\), for distinct \(j,k>1\),
cannot be adjacent, because they share the neighbor \(a_1\).
The perfect matching between their pairs must therefore be
\(a_jb_k,b_ja_k\). The matchings with \(P_1\) have the same
form. Thus the two sets \(\{a_i\}\) and \(\{b_i\}\) form
a double-six, proving the complement assertion and both inverse
composites.

Finally, the ambient stabilizer has order \(51840/36=1440\).
Index permutations give its subgroup \(\mathfrak S_6\). The
reflection in \(r_*=2h-\sum_i e_i\) exchanges \(E_i\) and
\(Q_i\), fixes every \(L_{ij}\), and commutes with all index
permutations. These elements generate
\(\mathfrak S_6\times C_2\), already of order \(1440\), so
this is the entire stabilizer and its restriction kernel is exactly
that \(C_2\).
\end{proof}

The ambient isomorphism groupoid has an explicit description as well.
From a double-six recover its two bipartition classes as a two-element
set \(D\), and its six matched nonadjacent cross-pairs as a six-element
set \(M\). The twelve vertices become \(M\times D\); a remaining
vertex becomes the pair of members of \(M\) whose four corresponding
vertices neighbor it. Conversely, from \((M,D)\) take
\[
 (M\times D)\sqcup\mathcal P_2(M).
\]
Put no edges within \(M\times\{d\}\), join \((i,d)\) to
\((j,d')\) when \(d\ne d'\) and \(i\ne j\), join a pair
\(\{i,j\}\) to the four vertices with first coordinate \(i\)
or \(j\), and join pair vertices when disjoint. These constructions
recover each point and each adjacency in both directions and commute
with bijections. They give the asserted ambient correspondence with
six-element and two-element sets. Passing only to the abstract
fifteen-point graph discards the second factor and its automorphism;
it is consequently a different groupoid.

\begin{proposition}[The corrected complementary-triad construction]
\label{prop:cubic-triad-double-six-core}
Let \(T\) be an independent triple and \(I,I'\) its two containing
sixers. Their union has nine vertices. The set
\[
 U=(I\setminus T)\cup(I'\setminus T)
   =\{v\notin T:N(v)\cap T=\varnothing\}
\]
has six vertices and is contained in a unique double-six.
That double-six uses different sixers from \(I,I'\).
\end{proposition}

\begin{proof}
By transitivity take \(T=\{E_1,E_2,E_3\}\). Its two sixers are
\(I=\{E_1,\ldots,E_6\}\) and
\(I'=T\cup\{L_{45},L_{46},L_{56}\}\). Thus
\[
 U=\{E_4,E_5,E_6,L_{45},L_{46},L_{56}\},
\]
which is exactly its outside nonneighbor set by the pairing rules.
An independent triple in a double-six lies in one part: two vertices
in one part have no common nonneighbor in the other part. Hence the
triple \(\{E_4,E_5,E_6\}\) must lie in one of its two containing
sixers. One is \(I\), whose opposite \(Q\) does not supply the
three indicated \(L\)'s. The other is
\[
 A=\{E_4,E_5,E_6,L_{12},L_{13},L_{23}\},
\]
whose opposite is
\[
 B=\{Q_1,Q_2,Q_3,L_{45},L_{46},L_{56}\}.
\]
The pairing table verifies these two parts and their cross matching.
Thus \(A\cup B\) is the unique required double-six. Transporting
this construction by \(W\) proves the assertion for all \(T\).
\end{proof}

\section{The three relations on independent triples}

Two triads are \emph{linked} if they are disjoint and their union is
independent. They are \emph{bilinked} if disjoint with cross-graph
\(K_{3,3}\) minus a perfect matching, and \emph{opposed} if disjoint
with all nine cross-edges. For a triad \(T\), let
\[
 N_j(T)=\{v\notin T:|N(v)\cap T|=j\},\qquad0\leq j\leq3.
\]

\begin{theorem}[Triad hexagons and their two grid constructions]
\label{thm:cubic-triad-hexagons}
The linked graph on the \(720\) triads is the disjoint union of
\(120\) six-cycles. Within such a cycle, opposed triads have
cyclic distance three and bilinked triads have cyclic distance two.
Thus the bilinked graph is the disjoint union of \(240\) triangles,
paired without fixed point by opposition.
For every triad \(T\), the sets \(N_0(T),N_1(T),N_2(T),N_3(T)\)
have sizes \(6,9,6,3\) and induced graphs respectively a six-cycle,
a grid, a six-cycle and an independent triple.
The unique grid containing \(T\) is \(T\cup N_2(T)\).
The union of the six triads in its linked cycle has \(18\) vertices;
its complement is instead \(N_1(T)\), constant on that cycle.
Taking this complementary grid is a bijection from linked six-cycles
to grids, with inverse specified in the proof below.
\end{theorem}

\begin{proof}
Write \(I=\{1,2,3\}\), \(J=\{4,5,6\}\), and abbreviate
\(E_I,Q_I\) in the evident way and
\(L_I=\{L_{12},L_{13},L_{23}\}\), with analogous notation for
\(J\). Define
\[
 (T_0,T_1,T_2,T_3,T_4,T_5)
   =(E_I,E_J,L_I,Q_J,Q_I,L_J).
\]
For \(T_0\), the complete incidence table gives
\begin{equation}\label{eq:cubic-triad-neighbor-classes}
 \begin{aligned}
 N_0(T_0)&=T_1\amalg T_5,&
 N_1(T_0)&=\{L_{ij}:i\in I,j\in J\},\\
 N_2(T_0)&=T_2\amalg T_4,&
 N_3(T_0)&=T_3.
 \end{aligned}
\end{equation}
The first and third sets are \(K_{3,3}\) minus a perfect matching,
hence six-cycles; their only independent three-sets are their two
bipartition classes. Therefore the linked neighbors of \(T_0\)
are precisely \(T_1,T_5\), its bilinked neighbors precisely
\(T_2,T_4\), and its opposed triad precisely \(T_3\).
Repeating the displayed incidence check on the six named sets gives
the linked cycle \(T_0,T_1,T_2,T_3,T_4,T_5,T_0\). Transitivity on
triads excludes any additional linked neighbor and proves the same
complete description at every triad. This proves the cycle and
bilinked-triangle counts and all induced neighbor-class assertions.

The even and odd triples of this cycle have unions
\[
 G_I=E_I\cup L_I\cup Q_I,\qquad
 G_J=E_J\cup L_J\cup Q_J.
\]
Their complementary grid is
\(G_X=\{L_{ij}:i\in I,j\in J\}\). Direct calculation gives
\(N_1(T_k)=G_X\) for all six indices. The unique containing-grid
formula is Theorem~\ref{thm:cubic-grids-root-planes}; here it gives
\(G_I\) for \(T_0\), explicitly different from \(G_X\).
To recover the cycle from \(G_X\), use its canonical inner symmetry
group and the six orbits of its even subgroup on the complement,
as constructed in Theorem~\ref{thm:cubic-inner-grid-symmetries}.
In partial-section coordinates these orbits are exactly the six
triads just displayed, with the linked relation providing their cycle.
Changing the coordinates conjugates the construction and does not
change its orbits. Conversely their union has complement \(G_X\).
Thus both composites are the identity. The later inner-group proof
uses only the already established partial-section model and explicit
permutations, so this reference is not circular.
\end{proof}

If \(T',T''\) are the two linked neighbors of \(T\), write
\(L(T)=N_0(T)\) and \(\overline T=N_3(T)\). The same calculation
gives the useful complete formulas
\[
 L(T)=T'\amalg T'',\qquad
 \overline{T'}=L(T'')\setminus T,\qquad
 \overline{T''}=L(T')\setminus T.
\]
The six terms in circular order are
\(T,T',\overline{T''},\overline T,\overline{T'},T''\).
These formulas distinguish a six-cycle whose vertices are triads
from the six-vertex induced graph \(N_0(T)\).

\begin{proposition}[Coordinates and coorientations of a grid]
\label{prop:cubic-grid-coorientation-coordinates}
Let \((T_i)_{i\in A}\) be a triangle of pairwise bilinked triads.
Let \(B\) be the set of tuples \((x_i)_{i\in A}\), with
\(x_i\in T_i\), whose members are pairwise nonadjacent.
Each projection \(B\to T_i\) is bijective. The union
\(X=\coprod_i T_i\) is a grid, with explicit mutually inverse maps
\[
 X\longrightarrow A\times B,\quad
 x\in T_i\longmapsto(i,\text{the unique tuple with }x_i=x),
 \qquad (i,b)\longmapsto b_i.
\]
Adjacency in these coordinates means that both coordinates differ.
The six independent triples of \(X\) are its rows and columns.
Thus a bilinked triangle is equivalent to a grid together with a
choice of one of its two families of three disjoint triads, called
a coorientation. There are \(240\) such cooriented grids.
\end{proposition}

\begin{proof}
For the canonical bilinked triangle \(E_I,L_I,Q_I\), the three
tuples are
\((E_i,L_{I\setminus\{i\}},Q_i)\), for \(i\in I\).
This gives every projection bijection, both displayed inverse maps
and the adjacency rule. Transitivity on triads implies transitivity
on their bilinked components, so it transports this calculation to
every bilinked triangle. In a three-by-three product with the stated
adjacency rule, a three-point independent set must be a row or a
column: if two points agree in their first coordinate and differ in
their second, a common nonneighbor must share that first coordinate;
the alternative case is symmetric. This proves the six-triad claim
and both directions of the coorientation correspondence. There are
two choices for each of the \(120\) grids.
\end{proof}

\section{Inner symmetries and their actual outside orbits}

Fix one grid \(X=A\times B\) of a partial-section partition with
third fibre \(C\). Each ordinary graph triangle in \(X\) is the
graph \(t_f\) of a bijection \(f:A\to B\). Define \(s_f\) on
the underlying nine-element bundle by fixing \(C\) pointwise and
interchanging \(A,B\) through \(f,f^{-1}\). Its graph action is
\[
 (a,b)\longmapsto(f^{-1}(b),f(a)),\quad
 (a,c)\longmapsto(f(a),c),\quad
 (b,c)\longmapsto(f^{-1}(b),c).
\]
It is an involution fixing \(t_f\) pointwise. Let
\(G_X^{\mathrm{int}}=\langle s_f\rangle\).

\begin{theorem}[The inner group and its even subgroup]
\label{thm:cubic-inner-grid-symmetries}
Restriction to \(X\) identifies \(G_X^{\mathrm{int}}\) with
\(\mathfrak S_3\times\mathfrak S_3\), of order \(36\).
Its outside orbits are the three sets
\[
 O_c=(A\times\{c\})\amalg(B\times\{c\}),\qquad c\in C,
\]
each of size \(6\); each of the two \(\mathfrak S_3\) factors
acts simply transitively on every \(O_c\).
The parity of a word in the involutions \(s_f\) is well-defined.
Its even subgroup has order \(18\), and its outside orbits are
exactly the six triads \(A\times\{c\},B\times\{c\}\).
They form the linked six-cycle complementary to \(X\).
The construction and these orbit sets are independent of the chosen
partial-section labels.
\end{theorem}

\begin{proof}
Identify \(A,B\) with \(\mathbb F_3\). Every bijection is
\(f(a)=\epsilon a+d\), with \(\epsilon\in\{1,-1\}\).
The invertible coordinates \(u=a+b,v=a-b\) on \(X\) give
\[
 \begin{array}{c|cc}
 &u&v\\\hline
 \epsilon=1&u&-v+d\\
 \epsilon=-1&-u-d&v
 \end{array}
\]
for its action. The three choices of \(d\) in the first row are
the three transpositions of the \(v\)-line, and in the second row
the three transpositions of the \(u\)-line. They generate the
product of the two symmetric groups. Restriction to \(X\) is
faithful: every generated bundle map fixes \(C\) pointwise; a
map interchanging \(A,B\) cannot fix all nine pairs, and one
preserving them and fixing all pairs fixes each coordinate.
Thus the ambient generated group has exactly this order \(36\).

Every generator fixes the \(C\)-coordinate and interchanges the
two parts of \(O_c\). A product of two distinct generators from
one factor translates the two three-element parts by nonzero
increments. Hence each of its two nonidentity three-cycles has no
fixed outside point; its three transpositions have none because
they interchange the parts. Each factor therefore acts freely on
\(O_c\), and, being of order six, simply transitively.
The sets \(O_c\) are consequently precisely the full group's
outside orbits.

The character
\(\operatorname{sgn}(\sigma_u)\operatorname{sgn}(\sigma_v)\)
is negative on every generator. It is also whether the ambient
map interchanges \(A,B\), so its kernel is exactly the even-word
subgroup. The kernel has order \(18\), preserves each of the six
three-element parts, and contains a three-cycle transitive on each.
These are its exact orbits. Their linked relations are immediate
from the partial-section rule: for fixed \(c\) the \(A\)- and
\(B\)-triads are opposed, and an \(A\)-triad is linked to the
two \(B\)-triads with other \(C\)-coordinates. They therefore
form a six-cycle whose eighteen vertices have complement \(X\).
Changing a labelled partial-section presentation conjugates the
bundle maps and preserves their set of triangle generators, by
the intrinsic reconstruction in
Theorem~\ref{thm:cubic-partition-groupoid}. The construction and its
orbit sets are thus independent of those labels.
\end{proof}

\section{The generated subgroup of the partition stabilizer}

For a fixed three-grid partition, let its three underlying fibres
be \(I_0,I_1,I_2\). Its full stabilizer is
\(H=(\mathfrak S_3)^3\rtimes\mathfrak S_3\), of order \(1296\),
by Theorem~\ref{thm:cubic-partition-groupoid}.
For a chosen omitted fibre \(I_a\) and a bijection
\(f:I_b\to I_c\) between the other two, denote by \(s_{a,f}\)
the involution fixing \(I_a\) pointwise and interchanging the
other fibres through \(f,f^{-1}\).

\begin{proposition}[The exact subgroup generated by the swaps]
\label{prop:cubic-swap-parity-subgroup}
Write an element of \(H\) as a base permutation \(\sigma\) and
three internal bijections \(g_a\), using fixed identifications of
the three fibres. The character
\[
 \chi:H\longrightarrow\{1,-1\},\qquad
 \chi(\sigma;g_0,g_1,g_2)=\prod_a\operatorname{sgn}(g_a)
\]
is well-defined and independent of those identifications.
The subgroup generated by all \(s_{a,f}\) is \(\ker\chi\),
of order \(648\). For a fixed omitted fibre \(I_a\), the
generated subgroup has order \(36\); the full subgroup preserving
the partition and fixing every point of \(I_a\) has order \(72\).
\end{proposition}

\begin{proof}
The product of internal signs is multiplicative because base
permutations only permute its factors. Changing the identifications
conjugates the representation, and a character is unchanged by
conjugation. Each generator has sign product
\(\operatorname{sgn}(f)\operatorname{sgn}(f^{-1})=1\), so it
belongs to the kernel.

For fixed \(a\), identify the other two fibres. The plain swap
\(s_{a,\mathrm{id}}\) and products
\(s_{a,f}s_{a,\mathrm{id}}\) give the swap and the internal pairs
\((f^{-1},f)\). These pairs generate exactly
\[
 K=\{(g,h)\in\mathfrak S_3\times\mathfrak S_3:
           \operatorname{sgn}(g)=\operatorname{sgn}(h)\}.
\]
To see generation explicitly, two different transpositions \(u,v\)
give \((u,u),(v,v)\), and hence a diagonal three-cycle.
A three-cycle \(c\) also gives \((c^{-1},c)\).
The diagonal and antidiagonal vectors \((1,1),(-1,1)\) form a
basis over \(\mathbb F_3\), so these generate the independent
three-cycles in both factors. Adding \((u,u)\) gives the odd-odd
coset. Thus \(|K|=18\); adjoining the plain swap gives order
\(36\). Without the parity constraint the pointwise-fibre fixer
is \((\mathfrak S_3\times\mathfrak S_3)\rtimes C_2\), of
order \(72\).

Allowing all omitted fibres supplies every base transposition,
independent three-cycles on all three fibres, and simultaneous sign
changes on any two fibres. The latter generate the even sign vectors
in \(C_2^3\). Hence the generated base subgroup is the order
\(108\) sign-product kernel in \((\mathfrak S_3)^3\), and its
base permutations give the full \(\ker\chi\), of order
\(108\cdot6=648\).
\end{proof}

\section{Circular orders, the Sylow subgroup and its normalizer}

Give each fibre and the base a cyclic order and identify them with
\(\mathbb F_3\). Let \(B=\mathbb F_3^3\) act by independent
translations within the three fibres, and let \(t\) cyclically
permute the fibres. Put \(P=B\rtimes\langle t\rangle\).

\begin{theorem}[The order-eighty-one subgroup and its full normalizer]
\label{thm:cubic-sylow-normalizer}
The group \(P\) is a Sylow \(3\)-subgroup of \(W\), of order
\(81\). Both \(P\) and \(H\) act transitively on the
\(27\) vertices; their three distinguished grids are blocks,
whereas the three \(B\)-orbits are precisely those grids.
The full normalizer is
\[
 N_W(P)=N_H(P)
 =B\rtimes\bigl(C_2^{\mathrm{diag}}\times\mathfrak S_3\bigr),
 \qquad |N_W(P)|=324,
\]
where \(C_2^{\mathrm{diag}}\) simultaneously reverses the three
fibre coordinates and \(\mathfrak S_3\) permutes the fibres.
In particular \(N_W(P)/P\cong C_2\times C_2\), so \(P\)
is not self-normalizing.
\end{theorem}

\begin{proof}
The order is \(27\cdot3=81\), the full power of three dividing
\(51840=2^7\cdot3^4\cdot5\). Thus \(P\) is Sylow.
Translations act transitively on each two-coordinate product, and
\(t\) cyclically permutes the three products, proving transitivity
and the asserted block and orbit distinctions.

The subgroup \(B\) is the unique abelian subgroup of order \(27\)
in \(P\), hence characteristic. For a proof let \(T\) be the
cyclic permutation of the three coordinates. The elements
\(w t^k\) commuting with \(v t\) satisfy
\[
 (1-T)w=(1-T^k)v.
\]
For \(k=0,1,2\), respective solutions are \(0,v,v+Tv\), and
each solution set is a coset of the three-element diagonal kernel
of \(1-T\). Thus the centralizer of \(v t\) has order nine.
Replacing \(T\) by \(T^2\) proves the same fact outside \(B\)
for an element with base part \(t^2\). An abelian subgroup of
order \(27\) cannot contain such an element, since it would lie
in its order-nine centralizer. It must be \(B\).
Every normalizer of \(P\) consequently preserves \(B\), hence
its three grid orbits. Thus \(N_W(P)\subseteq H\).

Every permutation of a three-point fibre is
\(x\mapsto\epsilon_a x+b_a\), with
\(\epsilon_a\in\{1,-1\}\). Quotienting \(H\) by the normal
translation subgroup gives \(C_2^3\rtimes\mathfrak S_3\).
The image of \(P\) is the cyclic subgroup generated by the base
three-cycle, with trivial sign vector. A base permutation always
normalizes that cyclic subgroup. Conjugation by a sign vector
preserves it exactly when the sign vector is fixed by the cycle,
that is, when \(\epsilon_0=\epsilon_1=\epsilon_2\).
This proves the displayed normalizer and its order
\(27\cdot2\cdot6=324\). Simultaneous fibre inversion and a base
transposition are commuting involutions representing the two
independent order-two classes modulo \(P\), proving the quotient
assertion.
\end{proof}

\section{Local comparison with the manuscript}
\label{sec:cubic-triads-symmetries-source-comparison}

\paragraph{The withdrawn sixer calculation.}
\label{sf:cubic-cancelled-sixer-trial}
The proposition at the top of scan~29 is cancelled. It is retained
as a withdrawn calculation, rather than attributed to the author as
a live theorem. Its correct finite core is
Proposition~\ref{prop:cubic-triad-double-six-core}.
The six outside nonneighbors are computed relative to the original
triad \(T\), not relative to one of its complementary triples.
The two containing sixers overlap in \(T\); their union has nine
vertices and cannot be the double-six. The unique double-six
containing their six complementary vertices is built from different
sixers, explicitly displayed in the proof
\cite[scan~29]{GrothCote74}.
The later complement correspondence on scan~59 is valid with its
ambient data. Its \(\mathfrak S_6\times C_2\) stabilizer and the
abstract \(\mathfrak S_6\) group on scan~60 are distinguished by
the restriction kernel in
Theorem~\ref{thm:cubic-double-six-complement}.

\paragraph{Six terms and the appropriate relation.}
\label{sf:cubic-hexagon-sixth-term}
The prose circular list on scan~48 has five entries. Its diagram
has the sixth, and the complete order is
\(T,T',\overline{T''},\overline T,\overline{T'},T''\).
The missing term is \(T''\), not a repetition of an earlier term.
A triangle of triads in the grid-coordinate assertion on scan~49
uses the bilinked relation: the linked graph is a disjoint union
of six-cycles and has no triangles. With bilinkage the three
nonlinked matchings compose transitively, as
Proposition~\ref{prop:cubic-grid-coorientation-coordinates} proves
\cite[scans~47--50]{GrothCote74}.
The cancelled complementary-grid paragraph on scan~48 is followed
by the live formulation on scan~50; the latter is the asserted
scope used here.

\paragraph{The two grids attached to a triad.}
\label{par:cubic-two-grid-constructions}
The distribution \(6,9,6,3\) on scans~65--66 is correct, with
the induced graph types stated in
Theorem~\ref{thm:cubic-triad-hexagons}. Its nine-point
\(\mathrm{bit}(T)\) is \(N_1(T)\), the complement of the linked
cycle's eighteen vertices; it is not the unique grid containing
\(T\), which is \(T\cup N_2(T)\). The equality of the six
\(\mathrm{bit}\) expressions is checked on the complete canonical
cycle and transported by the Weyl action
\cite[scans~21 and~65--66]{GrothCote74}.
No choice among doubtful primes or small indices is needed for
these typed equalities.

\paragraph{The parity of the inner action.}
\label{sf:cubic-inner-even-parity}
Scan~51 gives three outside orbits of size six and then six outside
orbits of size three. These are respectively the full inner group
and its even-word subgroup, as
Theorem~\ref{thm:cubic-inner-grid-symmetries} shows.
If the uncertain superscript in the first orbit assertion is retained
as a circle denoting the even subgroup, each of the six triads is
preserved. The orbit assertion requires the full group, as obtained
by omitting that superscript. This comparison
settles the two group actions; it does not claim certainty about
the small handwritten mark
\cite[scan~51]{GrothCote74}.

\paragraph{The swaps generate a proper subgroup.}
\label{sf:cubic-generated-swap-subgroup}
Scan~58 identifies the group generated by the displayed fibre swaps
with the entire partition stabilizer. Every displayed generator
has positive product of its three internal signs, whereas that
stabilizer contains, for example, a single transposition in one
fibre. The latter is an explicit element outside the generated
group. Proposition~\ref{prop:cubic-swap-parity-subgroup} gives the
exact kernel and its order \(648\), compared with \(1296\).
For a fixed omitted fibre, the same distinction gives \(36\)
for the generated group and \(72\) for the full pointwise-fibre
fixer. The orbit-set fibre has three underlying points; it must
not be confused with the nine vertices of its corresponding grid
\cite[scans~57--58]{GrothCote74}.

\paragraph{The Sylow normalizer and the recovered partition.}
\label{sf:cubic-sylow-normalizer}
The circular orders added on scan~53 define the subgroup \(P\)
of order \(81\). For the normalizer considered in the margin,
one must also allow reversals. Reversing all three fiber coordinates
gives a normalizing involution outside \(P\); a base reversal
gives another. Theorem~\ref{thm:cubic-sylow-normalizer} proves that
the full normalizer has order \(324\), including in the full
Weyl group. Both the full partition stabilizer and \(P\) are
transitive on the twenty-seven vertices. The three grids are their
blocks, while they are the three orbits of the characteristic
translation subgroup \(B\). This is the precise recovery of the
partition; changing only the word ``orbit'' does not repair the
self-normalizer assertion
\cite[scan~53]{GrothCote74}.
\chapter{Relative positions and canonical grid envelopes}
\label{ch:relative-cubic-grids}

We use the graph and the explicit isomorphism of
Theorem~\ref{thm:cubic-partial-section-model}. Thus \(I\) is a
nine-element set partitioned by \(p:I\to\Lambda\) into three
three-element fibres \(I_\alpha\). Vertices are two-element partial
sections. The grid \(X_\alpha\) consists of the sections omitting
\(I_\alpha\). A \emph{triad} is an independent triple; a
\emph{triangle} consists of three mutually adjacent vertices.
We keep these two notions distinct.

The coordinate formulas and category comparisons below address cote~74,
scans~54--64 and~71 \cite[these scans]{GrothCote74}.
The five grid-intersection classes agree with the classical relative
Steiner-pair statement of Elsenhans and Jahnel
\cite[\S2, Remarks~2.11]{ElsenhansJahnel2011Steiner}.
We give explicit parameters and inverse maps for the specified objects.

\section{Coordinate triads and coorientations}

Two disjoint triads are \emph{linked} if their union is a sixer,
and \emph{opposed} if all nine cross pairs are edges. Within a grid,
two distinct triads in the same parallel family have six cross
edges; we call this relation \emph{bilinked}. In the explicit
linked hexagons below, it is also the distance-two relation.

\begin{proposition}[The eighteen coordinate triads]
\label{prop:cubic-coordinate-triads}
The triads contained in the three grids \(X_\alpha\) are exactly
\[
 \tau_{i,\alpha}
 =\{s\in X_\alpha:i\in s\},\qquad p(i)\ne\alpha.
\]
There are eighteen. If \(p(i)=\beta\), let \(\gamma\) be the
third element of \(\Lambda\setminus\{\alpha,\beta\}\), and
write \(I_\beta=\{i,j,k\}\). The opposed triad is
\(\tau_{i,\gamma}\), the two linked triads are
\(\tau_{j,\gamma},\tau_{k,\gamma}\), and the two bilinked
triads in its parallel family are
\(\tau_{j,\alpha},\tau_{k,\alpha}\).
The linked graph on the eighteen triads is the disjoint union of
three six-cycles, one for each fibre \(I_\beta\). The union of
the six triads in that cycle is \(X_\alpha\cup X_\gamma\);
its complementary grid is \(X_\beta\).
\end{proposition}

\begin{proof}
An independent triple in a three-by-three grid is a row or a column,
so it fixes precisely one coordinate \(i\) in a fibre not omitted
by that grid. This proves the formula and its unique inverse.
There are \(9\cdot2=18\) pairs \((i,\alpha)\).
Triads in different grid components, with their fixed coordinate in
the same fibre, have all nine cross edges when the fixed coordinates
agree, and no cross edges when they differ. Two rows in one grid
have exactly six cross edges, because each point is adjacent to the
two points with different second coordinate. Thus the linked graph
on the six triads indexed by one fibre is \(K_{3,3}\) with its
matching removed, namely a six-cycle.
The six listed triads fill the two components that use this fibre;
the omitted component is \(X_\beta\).

These are also the global linked and opposed partners. By
Theorem~\ref{thm:cubic-sixers-weyl-action}, every triad lies in
exactly two sixers and hence has exactly two linked partners.
The neighbor distribution following that theorem gives precisely
three vertices adjacent to all members of a triad. For
\(\{E_1,E_2,E_3\}\) these are \(Q_4,Q_5,Q_6\), an
independent triple. Transitivity gives a unique opposed triad in
general. The displayed partners therefore exhaust both relations.
\end{proof}

A \emph{coorientation} of a grid means a choice of one of its two
families of three parallel independent triads. Let \(C\) switch
this family while keeping the grid. Let \(O\) replace all three
triads in the chosen family by their opposed triads.

\begin{proposition}[The six coorientations over a partition]
\label{prop:cubic-coorientation-torsors}
The operator \(O\) is defined on every cooriented grid. Above each
three-grid partition its six cooriented grids form one simply
transitive \(\mathfrak S_3\)-set under \(O,C\). More precisely,
identify an ordering \((\alpha,\beta,\gamma)\) of \(\Lambda\)
with
\[
 \left(X_\alpha,
       \{\tau_{i,\alpha}:i\in I_\gamma\}\right).
\]
Then \(O\) exchanges the first two positions and \(C\) exchanges
the last two. There are \(240\) cooriented grids in total, in
\(40\) such six-element orbits. The construction is natural for
partition-preserving graph isomorphisms.
\end{proposition}

\begin{proof}
The opposed triads of the displayed family are
\(\tau_{i,\beta}\), \(i\in I_\gamma\). They constitute one
parallel family in \(X_\beta\). Switching the family in
\(X_\alpha\) instead replaces \(I_\gamma\) by \(I_\beta\).
These are exactly the asserted adjacent transpositions of the
ordering. The six orderings are distinct and exhaust all choices
of one grid and one of its two families in the partition. The
transpositions generate \(\mathfrak S_3\), acting freely and
transitively there. Each grid has a unique complementary partition,
so no operator moves between these forty fibres. This proves
\(120\cdot2=40\cdot6=240\) and the orbit assertion.
The definition by graph relations commutes with every isomorphism,
which proves naturality.
\end{proof}

\section{The fifteen-point graph and the canonical envelope}

For a six-element set \(D\), write \(\operatorname{KG}(D,2)\)
for the graph of its two-element subsets, adjacent when disjoint.
It has fifteen vertices. A graph of this type will be denoted
\(T_1\); a grid will be denoted \(T_0\), and the full
twenty-seven-vertex graph \(T_2\). All categories in this section
have graph isomorphisms as morphisms, retaining the indicated
subgraphs as part of their data.

Grothendieck's construction on scan~60 recovers a six-set by
looking for five pairwise nonadjacent vertices
\citep[scans~58--60 and~71]{GrothCote74}.
Compare \citep[K74-03, R60]{IVK74Orbits},
\citep[item~1323]{IVPointStudies} and
the reading by Claude Opus~5.5. It is useful to perform the
construction twice. Start with the grid alone to recover its
fifteen-point envelope up to unique isomorphism over the grid.
Then fix the grid inside the twenty-seven-point graph. The second
theorem below explains the three possible positions of that same
envelope.

\begin{theorem}[Pair graphs and the intrinsic grid envelope]
\label{thm:cubic-pair-graph-envelope}
The functor \(D\mapsto\operatorname{KG}(D,2)\) is an equivalence
from six-element sets and bijections to graphs of type \(T_1\)
and graph isomorphisms. Its inverse associates to such a graph
the set of its six independent five-element subsets. A vertex
is recovered as the pair of such subsets containing it.

Every grid in \(\operatorname{KG}(D,2)\) consists of the nine
cross pairs for a unique unordered partition \(D=A\sqcup B\),
with \(|A|=|B|=3\). There are ten such grids. The forgetful
functor from pairs \((T_1,X)\), where \(X\) is a grid, to
abstract grids is an equivalence. An explicit inverse assigns to
\(X\) the pair graph on its six independent triads, embedding
a point of \(X\) as its pair of incident triads. This is the
canonical \(T_1\) envelope, with both inverse composites natural.
Its automorphism group preserving \(X\) is
\((\mathfrak S_3\times\mathfrak S_3)\rtimes C_2\), of order
\(72\).
\end{theorem}

\begin{proof}
A pairwise-intersecting family of at least four distinct edges
has a common endpoint: if three make a triangle, no fourth edge
meets all of them; otherwise the meeting vertex of the first two
must lie in every further edge. Hence an independent five-set in
the pair graph is exactly a full star
\(S_d=\{\{d,e\}:e\ne d\}\). There are six. Each pair vertex
belongs to exactly two stars, and their intersection is that
single vertex. Mapping \(\{d,e\}\) to \(\{S_d,S_e\}\) is
therefore a graph isomorphism, with inverse given by the intersection
of the two stars. Sending \(d\) to \(S_d\) is the inverse
comparison on labels. These maps commute with every bijection and
every graph isomorphism, proving the first equivalence and both
natural composites.

Let a grid be embedded in the pair graph. Its six independent
triads are its rows and columns. Such a triad of pairs is either
a star of three edges or the three edges of a triangle. The latter
case is impossible: a pair outside that triangle is disjoint from
either one or three of its edges, never exactly two, whereas the
other six vertices of a grid must each have exactly two neighbors
in one of its independent triads. Thus every row and column has
a unique star center. Two rows cannot have the same center,
since they would give six distinct edges through one label, and
there are only five. The same applies to columns. Nor can a row
and a column have the same center: a point in the row off that
column and a point in the column off that row are adjacent in
the grid, whereas their pair labels would both contain the center.
Consequently the six centers are distinct. The point where a row
and a column meet is their two-center pair. Thus the grid is
exactly the cross-pair graph of the three row centers and three
column centers. Conversely all such cross-pair sets are grids.
This proves uniqueness and the number \(\binom63/2=10\).

For an abstract grid \(X\), let \(R(X)\) be its set of six
independent triads. Each point belongs to exactly two, one from
each parallel family. Mapping it to this pair identifies \(X\)
with the cross pairs in \(\operatorname{KG}(R(X),2)\).
For a given pair \((T_1,X)\), restriction of the six stars to
\(X\) bijects them with the six triads of \(X\). Therefore
the reconstructed pair graph maps back to \(T_1\) by intersecting
the corresponding original stars. On \(X\) this is the original
point map; on every pair vertex the two composites are identities.
Every graph isomorphism preserves these stars, restrictions and
intersections, proving naturality and full faithfulness. Finally,
the permitted permutations of the six centers are arbitrary within
the two three-element blocks, with an optional exchange of the
blocks. This gives the displayed group and order.
\end{proof}

\begin{theorem}[The three ambient envelopes and marked stabilizers]
\label{thm:cubic-nested-envelopes}
Every grid \(X\) in \(T_2\) lies in exactly three induced
subgraphs of type \(T_1\). In coordinates \(X=A\times B\),
with third fibre \(C\), these are
\begin{equation}\label{eq:cubic-three-envelopes}
 Y_c=X\cup(A\times\{c\})\cup(B\times\{c\}),\qquad c\in C.
\end{equation}
There are \(36\) induced \(T_1\) subgraphs in all, in one
\(W\)-orbit. The stabilizer of a marked chain
\(T_2\supset Y_c\supset X\) is
\[
 ((\mathfrak S_3\times\mathfrak S_3)\rtimes C_2)\times C_2
\]
of order \(144\). If an ordinary triangle of \(X\) is also
marked, the stabilizer is
\(\mathfrak S_3\times C_2\times C_2\), of order \(24\).

The category of these marked chains is equivalent to the category
of an unordered pair of three-element sets \(A,B\), a further
three-element set \(C\), and a marked point \(c\in C\).
Marking the triangle additionally marks a bijection \(A\to B\).
In contrast, forgetting the ambient \(T_2\) from \((T_2,X)\)
has pointwise kernel \(\mathfrak S_3\) on the third fibre;
it is not fully faithful. After also marking \(Y_c\), the
kernel becomes the \(C_2\) fixing \(c\).
\end{theorem}

\begin{proof}
Identify the cross vertex \((a,b)\) with the pair \(\{a,b\}\)
on the six labels \(A\sqcup B\), the vertex \((a,c)\) with
\(A\setminus\{a\}\), and \((b,c)\) with
\(B\setminus\{b\}\). These are all fifteen pairs.
The graph rules give disjointness: an internal \(A\)-pair
meets a cross pair precisely when its \(A\)-coordinate differs
from the complementary index; internal pairs on opposite sides
are disjoint. This proves that \(Y_c\) is an induced pair graph
and gives its explicit inverse.

Conversely, suppose an induced pair graph \(Y\) contains \(X\).
The preceding theorem recovers its six labels as the six triads
of \(X\). Its six other vertices must have, in \(X\), exactly
the three row neighborhoods and the three column neighborhoods,
each occurring once. In \(T_2\), this means selecting vertices
\((a,c_a)\) for all \(a\in A\), and \((b,d_b)\) for all
\(b\in B\). Each vertex of the first kind is adjacent to every
vertex of the second kind in the pair graph. The cross rule says
\(c_a=d_b\) for all \(a,b\), so all six labels agree with
one \(c\). Therefore \(Y=Y_c\), proving exhaustion.

Every pair graph has ten grids and every grid has three envelopes.
Double counting gives \(120\cdot3/10=36\) envelopes. The full
group is transitive on grids, and its grid stabilizer permutes the
three elements of \(C\) arbitrarily; hence it is also transitive
on envelopes.

Theorem~\ref{thm:cubic-partition-groupoid} reconstructs the three
fibres from the unique three-grid partition containing \(X\).
The unordered pair \(A,B\) are the two fibres used by \(X\),
and \(C\) is the omitted fibre. Intrinsically, \(C\) is the
three-element set of connected \(K_{3,3}\) components between
the two partner grids; the six extra vertices of \(Y_c\) are
exactly one such component. Thus the marked envelope recovers
the point \(c\), and conversely~\eqref{eq:cubic-three-envelopes}
recovers the marked chain. The vertex and morphism composites
are the identity under the previous coordinate equivalence.
This proves the asserted equivalence with all the markings.

Consequently the automorphisms are independent permutations of
\(A,B\), their optional exchange, and permutations of \(C\)
fixing \(c\). The last factor is \(C_2\), giving \(72\cdot2=144\).
A triangle in \(A\times B\) is the graph of a bijection
\(f:A\to B\): all three coordinates on either side must differ.
After using \(f\) to identify the two sets, its stabilizer in
the grid is the diagonal \(\mathfrak S_3\) and the commuting
factor exchanging the two sides. This gives \(6\cdot2\cdot2=24\).
Without the point \(c\), all six permutations of \(C\) fix
\(X\) pointwise; with it, just its two-element stabilizer does.
These are the exact kernels, proving the final statements.

For the source's precise product categories, let \(F=\{A,B\}\)
and \(D=C\setminus\{c\}\). Replacing the pointed three-set
by its complementary two-set already identifies the category with
\((\mathrm{Ens})_{3,3}\times(\mathrm{Ens})_2\).
The source uses instead the two sixers in the complement of \(Y_c\).
For \(D=\{d,e\}\), they are
\[
 R_{A,d}=(A\times\{d\})\cup(B\times\{e\}),\qquad
 R_{A,e}=(A\times\{e\})\cup(B\times\{d\}).
\]
Each is independent; between them every vertex has exactly five
neighbors. Their two-element set \(E\) is canonically the quotient
of \(F\times D\) by simultaneous exchange of the two coordinates:
\(R_{A,d}=R_{B,e}\). Conversely \(D\) is recovered from
\(F\times E\) by that same simultaneous-exchange relation.
The resulting two quotient maps are inverse on their two elements,
commute with every isomorphism, and recover all twelve outside
vertices. Thus the category product using this particular \(E\)
also has explicit natural inverse maps.

With a triangle \(t\) marked, its three points and the two parallel
families \(F\) recover the six row/column labels as \(t\times F\):
each row or column meets \(t\) in exactly one point. The triangle
is the diagonal matching between the two copies of \(t\).
Given \((t,F,E)\), recover \(D\) by the preceding quotient,
put \(C=\{c\}\sqcup D\), and form the partial-section graph
with its marked envelope and diagonal triangle. Conversely these
three intrinsic sets are recovered from that graph. The composites
fix the labels and all partial sections, naturally on morphisms.
This gives the product on scan~59,
\((\mathrm{Ens})_3\times(\mathrm{Ens})_2\times(\mathrm{Ens})_2\).
Here \(t\) has type \(\mathscr T_{-1}\), a triangle. The word
\emph{triade} in the account of the last marking
by Claude Opus~5.5 on pp.~57--58
would describe a different flag in the terminology of this book.
Indeed, a marked independent row distinguishes its own parallel
family. Within the grid its stabilizer is then \(S_2\times S_3\),
acting on the two remaining rows and the three columns. This
also has order twelve. Only the matching interpretation recovers
the two parallel families from the marked points by the
intersection rule above.

\end{proof}

\section{Triad orbits relative to a partition}

Write the fibres as \(A,B,C\), and let
\(H=(\mathfrak S_3)^3\rtimes\mathfrak S_3\) preserve the
unordered partition into the three product grids. Its order is
\(1296\). In a triad distributed over two products, its two
vertices in one product share a coordinate. Call it type~I if
that coordinate belongs to the fibre shared by the two products,
and type~II if it belongs to the other fibre. A triad using all
three products is type~III.

\begin{theorem}[The four relative triad orbits]
\label{thm:cubic-relative-triad-orbits}
The \(720\) triads form exactly four \(H\)-orbits: the
coordinate triads, and types~I, II and~III, with respective
sizes
\[
 18,\qquad324,\qquad162,\qquad216.
\]
Their stabilizers in \(H\) have orders \(72,4,8,6\).
The linked graph on triads has \(3\) coordinate six-cycles,
\(81\) six-cycles containing four type-I and two type-II triads,
and \(36\) six-cycles containing six type-III triads. The two
alternating triples in each cycle consist of bilinked triads;
their unions are grids. In a mixed cycle each such triple has
two type-I and one type-II members. There is no triangle of
linked triads.
\end{theorem}

\begin{proof}
An independent triple has component distribution \(3\),
\(2+1\), or \(1+1+1\). The first case gives the eighteen
coordinate triads. Fix the double component to be \(A\times B\)
and the single component to be \(A\times C\). If the repeated
coordinate of the double is in \(A\), choose it in three ways,
the two \(B\)-coordinates in three ways, the other \(A\)-value
for the singleton in two ways, and its \(C\)-value in three
ways. This gives \(54\) type-I triads. If the repeated coordinate
is in \(B\), choose it and the two \(A\)-values in three ways
each; the singleton must use the remaining \(A\)-value, and its
\(C\)-value has three choices. This gives \(27\) type-II triads.
There are six choices of the ordered double and single components,
giving \(324\) and \(162\).

In the final case, write the three vertices as
\((a,b),(b',c),(c',a')\). Independence means
\(a\ne a'\), \(b\ne b'\), \(c\ne c'\), giving
\(6^3=216\) choices. Independent fibre permutations carry any
choice of a fixed type to any other, and block permutations carry
the six ordered component choices into one another. Thus each
class is exactly an orbit. Their sizes sum to \(720\), and
division into \(1296\) gives the stabilizers.

Each triad has exactly two linked partners, by its two sixer
extensions. To identify the components it therefore suffices to
exhibit closed six-cycles through representatives of the orbits.
The coordinate cycles were proved above. For the other two cases
write \(A=\{a,b,c\}\), \(B=\{p,q,r\}\) and
\(C=\{u,v,w\}\), and concatenate labels for partial sections.
The following columns are cycles, read from top to bottom and
then back to the first row:
\[
\begin{array}{c|c|c}
 &\text{mixed cycle}&\text{type-III cycle}\\ \hline
1&\{ap,aq,bu\}&\{ap,bu,qv\}\\
2&\{ar,bv,bw\}&\{ar,cu,qw\}\\
3&\{cr,pu,qu\}&\{br,cv,pw\}\\
4&\{av,aw,br\}&\{av,bq,pu\}\\
5&\{au,bp,bq\}&\{aw,cq,ru\}\\
6&\{cu,rv,rw\}&\{bw,cp,rv\}
\end{array}
\]
Each row is independent, and consecutive rows have no cross
edges, by the partial-section rule. Since every triad has exactly
two linked partners, these cycles are entire connected components.
The first column has successive types I, I, II, I, I, II; the
second has only type~III. Transitivity on type~I gives \(324/4=81\)
mixed cycles and accounts for all \(162\) type-II members.
Transitivity on type~III gives \(216/6=36\) further cycles.
Together with the coordinate cycles these exhaust all triads.
In each displayed cycle, the union of the odd rows is the unique
grid of its first triad, computed by its exactly-two-neighbor
completion; the same is true of the even rows. One verifies this
directly from the nine listed vertices and the graph rule.
Transitivity gives the assertion for all cycles. Their distance-two
triads are the parallel triads of those grids, hence bilinked.
A disjoint union of six-cycles contains no triangle of linked
triads.
\end{proof}

\section{The five relative positions of two grids}

For this section fix \(X=A\times B\), with the third fibre
\(C\), and write a vertex \((a,b)\) also as \(ab\).
For \(x=ab\in X\), its closed neighborhood in the grid is
the five-point set
\[
 B_x=\{ab\}\cup\{a'b':a'\ne a,\ b'\ne b\}.
\]
It consists of two triangles meeting at \(x\).

\begin{theorem}[Relative grid orbits and exact intersection fibres]
\label{thm:cubic-relative-grid-orbits}
The stabilizer \(H_X\) of \(X\), of order \(432\), has
exactly five orbits on the \(120\) grids. The intersection size,
orbit size and intersection shape are
\[
\begin{array}{c|r|l}
 |X\cap Y|&\text{number of grids }Y&\text{shape in }X\\ \hline
9&1&X\\
0&2&\varnothing\\
5&27&\text{two triangles meeting at one vertex}\\
2&54&\text{an independent pair}\\
3&36&\text{a triangle}.
\end{array}
\]
Each of the nine five-point sets \(B_x\) occurs for exactly
three grids, each of the eighteen independent pairs for exactly
three grids, and each of the six triangles for exactly six grids.
These intersection shapes and multiplicities exhaust the grid-grid
relative-position problem.
\end{theorem}

\begin{proof}
We first describe all grids relative to the entire three-component
partition. Besides its three component grids, there are two
explicit families. For \(a\in A,b\in B,c\in C\), define
\begin{equation}\label{eq:cubic-bowtie-grid}
 Y_{a,b;c}=B_{ab}
   \cup\{a'c:a'\in A\setminus\{a\}\}
   \cup\{b'c:b'\in B\setminus\{b\}\}.
\end{equation}
This is the unique grid of the independent triad
\(\{ab,a_1c,a_2c\}\), where \(A\setminus\{a\}=\{a_1,a_2\}\):
the exactly-two-neighbor completion adds the four cross pairs
\(a'b'\) and the two points \(b'c\) displayed above.
It has intersection profile \((5,2,2)\) with the three components.
There are \(27\) such grids with five-point intersection in a
specified component, and \(81\) after permuting the components.
They are distinct because their five-point intersection recovers
its center and the four outside vertices recover \(c\).

For bijections \(f:A\to B\), \(g:A\to C\), define
\begin{equation}\label{eq:cubic-three-triangle-grid}
 Z_{f,g}=\{af(a),ag(a),f(a)g(a):a\in A\}.
\end{equation}
Each of its three component intersections is a triangle. Label
the three points in each by \(a\). The graph joins every pair
in the same component and joins points in different components
exactly when their labels agree. This is the three-by-three rook
graph and hence a grid, by the explicit \(\mathbb F_3\) change
of coordinates following Theorem~\ref{thm:cubic-grids-root-planes}.
The two bijections are recovered from the first two intersections,
so this gives \(6\cdot6=36\) distinct grids of profile
\((3,3,3)\). The three coordinate grids and these two disjoint
families have \(3+81+36=120\) members, the total already proved.
They therefore exhaust all grids.

Relative to \(X\), the coordinate family contributes one
intersection of size nine and two of size zero; the five-point
family contributes \(27\) intersections of size five and
\(54\) of size two; the last family contributes \(36\) of
size three. All five-point intersections are \(B_x\), with
three choices of \(c\). For an independent pair
\(P=\{ab_1,ab_2\}\), let \(b\) be the remaining element
of \(B\). Its three extensions are obtained by choosing
\(c\in C\) and taking the grid whose five-point intersection
in \(B\times C\) is centered at \(bc\), with outside
coordinate \(a\). Formula~\eqref{eq:cubic-bowtie-grid} gives
exactly \(P\) as its intersection with \(X\). Independent
pairs in the other parallel family are obtained by exchanging
\(A,B\). There are six parallel lines, each with three pairs,
so eighteen such pairs. For a fixed triangle, its graph recovers
\(f\), and the six choices of \(g\) in
\eqref{eq:cubic-three-triangle-grid} give its six extensions.

Finally, \(H_X\) acts by independent permutations of \(A,B,C\)
and the optional exchange of \(A,B\). It exchanges the two
partner components, is transitive on \((a,b,c)\), is transitive
on an independent pair and its extension label, and is transitive
on the two bijections \((f,g)\). Thus each displayed class is
one orbit, proving the full table, not only its cardinalities.
\end{proof}

The preceding theorem settles the grid-grid case with its exact
intersection fibres. The next theorem completes the relative-position
question for all the named configuration types.

\section{All ordered relative positions of the small cubic configurations}
\label{sec:cubic-complete-relative-positions}

Let \(\Gamma\) be the twenty-seven-vertex graph of
Theorem~\ref{thm:cubic-partial-section-model}, and let
\(W=\operatorname{Aut}(\Gamma)\), of order \(51840\).
Write \(\mathcal T,\mathcal G,\mathcal K,\mathcal S\) for its
ordinary triangles, induced nine-point grids, induced fifteen-point
\(\operatorname{KG}(6,2)\) subgraphs, and independent sixers.
Their sizes are respectively \(45,120,36,72\), and each is one
\(W\)-orbit. Thus \(\mathcal T,\mathcal G,\mathcal K\) are the
families of types \(T_{-1},T_0,T_1\), respectively. All pairs
below are ordered and the action is diagonal. This gives a complete
answer to the relative-position question on scan~64, with mixed
types included explicitly \cite[scan~64]{GrothCote74}.

\begin{theorem}[The complete pair-orbit table]
\label{thm:cubic-all-pair-orbits}
For every ordered type pair from
\(\{\mathcal T,\mathcal G,\mathcal K\}^2\), and for each
of the three pairs with first type \(\mathcal S\) and second
in that set, the intersection cardinality classifies the
\(W\)-orbits completely. Fix a configuration \(A\) of the
first type. In the following table the entries in each list
correspond in order: \(m=|A\cap B|\), \(n\) is the number
of second configurations in the corresponding orbit of \(W_A\),
and \(s=|W_A\cap W_B|\).
\[
\begin{array}{cc|l|l|l}
 A&B&m&n&s\\ \hline
\mathcal T&\mathcal T&0,1,3&32,12,1&36,96,1152\\
\mathcal T&\mathcal G&0,1,3&32,72,16&36,16,72\\
\mathcal T&\mathcal K&1,3&24,12&48,96\\
\mathcal G&\mathcal T&0,1,3&12,27,6&36,16,72\\
\mathcal G&\mathcal G&0,2,3,5,9&2,54,36,27,1&216,8,12,16,432\\
\mathcal G&\mathcal K&3,5,9&6,27,3&72,16,144\\
\mathcal K&\mathcal T&1,3&30,15&48,96\\
\mathcal K&\mathcal G&3,5,9&20,90,10&72,16,144\\
\mathcal K&\mathcal K&7,9,15&15,20,1&96,72,1440\\
\mathcal S&\mathcal T&0,1&15,30&48,24\\
\mathcal S&\mathcal G&0,2,3&10,90,20&72,8,36\\
\mathcal S&\mathcal K&0,3,4&1,20,15&720,36,48.
\end{array}
\]
The corresponding full ordered-pair orbit has size
\(51840/s=|\mathcal A|n\), where \(\mathcal A\) is the
first configuration family. Every case in the source's
relative-position question is included.

For two distinct grids, the intersections of sizes two, three
and five are respectively an independent pair, a triangle, and
two triangles sharing one vertex. A grid and pair graph meet in
an independent triad, two triangles sharing one vertex, or the
whole grid, for sizes three, five and nine. Two distinct pair
graphs meet either in three triangles sharing one common vertex
(size seven), or in a grid (size nine). All intersections with a
sixer are independent. Intersections involving a triangle are
empty, a point, or that triangle as specified by the table.
\end{theorem}

\begin{proof}
\par\smallskip\noindent\textbf{Labels, stabilizers, and reduction.}\quad
Use the lattice labels \(E_i,L_{ij},Q_i\) from
\eqref{eq:cubic-line-classes}. Distinct vertices satisfy
\[
\begin{aligned}
E_i\sim Q_j&\iff i\ne j,&
E_i\sim L_{jk}&\iff i\in\{j,k\},\\
Q_i\sim L_{jk}&\iff i\in\{j,k\},&
L_{ij}\sim L_{kl}&\iff\{i,j\}\cap\{k,l\}=\varnothing.
\end{aligned}
\]
There are no edges between two distinct \(E\)'s or two distinct
\(Q\)'s. For subsets of the six-element index set, define
\[
E_I=\{E_i:i\in I\},\quad Q_I=\{Q_i:i\in I\},\quad
\Lambda_I=\{L_{ij}:i,j\in I,\ i<j\},
\]
and \(\Lambda_{I,J}=\{L_{ij}:i\in I,j\in J\}\) for disjoint
\(I,J\). Strings such as 123 denote subsets of \([6]\).
We choose the canonical first objects
\[
\begin{aligned}
d_0&=\{E_1,L_{12},Q_2\},&
g_0&=E_{123}\cup Q_{123}\cup\Lambda_{123},\\
k_0&=\Lambda_{123456},&s_0&=E_{123456}.
\end{aligned}
\]
Their stabilizer orders are \(1152,432,1440,720\), respectively.
Theorems~\ref{thm:cubic-sixers-weyl-action},
\ref{thm:cubic-double-six-complement}, and
\ref{thm:cubic-partition-groupoid} give the group actions used
below. In particular \(W_{s_0}=S_6\) acts by permutations of
the six indices, \(W_{k_0}=S_6\times C_2\), and a grid
stabilizer maps onto the full automorphism group of its grid,
with kernel \(S_3\) on the omitted fibre. The grid graph is
isomorphic to the three-by-three rook graph, has six triangles
and six independent triads, and its full automorphism group is
transitive on vertices, triangles, independent triads, and
unordered nonadjacent pairs.

For any transitive first family \(\mathcal A\), full orbits on
\(\mathcal A\times\mathcal B\) correspond exactly to
\(W_A\)-orbits on \(\mathcal B\): transport the first
object to \(A\), and observe that two such transports differ
by \(W_A\). If a relative orbit has size \(n\), then its full
orbit size and ordered-pair stabilizer order are
\[
|\mathcal A|n,\qquad
|W_A\cap W_B|=|W_A|/n=51840/(|\mathcal A|n).
\]
It remains to establish exhaustiveness and transitivity for the
relative classes. Intersection size is used to distinguish the
classes only after those two assertions have been proved.

\par\smallskip\noindent\textbf{Complete configuration catalogues.}\quad
All triangles are the following 30 plus 15 configurations:
\[
 \{E_i,L_{ij},Q_j\}\quad(i\ne j),\qquad
 \{L_{ab},L_{cd},L_{ef}\}\quad
 \{a,b\}\sqcup\{c,d\}\sqcup\{e,f\}=[6].
\]
All grids are the following disjoint classes:
\begin{align*}
 A_I&=E_I\cup Q_I\cup\Lambda_I,\\
 X_{I,J}&=\Lambda_{I,J},\\
 Y_{A,B,C}&=E_A\cup Q_B\cup\Lambda_{A,B}\cup\Lambda_C.
\end{align*}
The first class uses the twenty three-element subsets \(I\).
The second uses the ten unordered partitions
\([6]=I\sqcup J\) into two three-element sets.
The third uses the ninety ordered partitions
\([6]=A\sqcup B\sqcup C\) into three two-element sets.
All Kneser subgraphs are the following disjoint classes:
\begin{align*}
 k_0&=\Lambda_{[6]},\\
 B_I&=E_I\cup Q_{I^c}\cup\Lambda_{I,I^c},\\
 C_D&=E_{D^c}\cup Q_{D^c}\cup\Lambda_{D^c}\cup\Lambda_D.
\end{align*}
Here \(|I|=3\) and \(|D|=2\). Their respective numbers are
1, 20 and 15. We prove both exhaustions explicitly.

The displayed triangles follow from the incidence rules.  Two
\(L\)-neighbors of \(E_i\) have index pairs both containing \(i\),
so they are not adjacent; two \(Q\)-neighbors are likewise not
adjacent.  An ordinary triangle containing an \(E_i\) must therefore
use a neighbor \(Q_j\),
\(j\ne i\), and then its third vertex is necessarily \(L_{ij}\).
Alternatively, if it starts with the adjacent pair \(E_i,L_{ij}\),
the unique third vertex is \(Q_j\).  The analogous statement holds
for a triangle containing a \(Q\).  A triangle of \(L\)'s consists
of three pairwise disjoint two-element index sets, so is a perfect
matching of \([6]\).  There are \(6\cdot5=30\) triangles of the
first type and \(6!/(2^3 3!)=15\) of the second.

In \(A_I\), label the third independent part by
\(L_{I\setminus\{i\}}\), \(i\in I\).  Each of its three
independent parts has three elements, and vertices in distinct parts
are adjacent precisely when their indices differ.  This is a grid.
The grid assertion for \(X_{I,J}\) is immediate from the rule that
two cross pairs are adjacent exactly when both their coordinates
differ.  For \(Y_{A,B,C}\), the independent triple
\(E_A\cup\{L_C\}\) has
\[
 N_2(E_A\cup\{L_C\})=Q_B\cup\Lambda_{A,B}.
\]
Indeed, an outside \(E\) has at most one neighbor in this triple;
\(Q_i\) has two exactly when \(i\in B\); an \(L\)-vertex has
two exactly when its index pair has one member in \(A\) and one
in \(B\).  Thus the unique-grid theorem proves this third class
consists of grids.  The three classes have respectively 3, 0, and 2
vertices in \(s_0\).  Their objects are distinct within each class:
the first and third are determined by their \(E\)- and \(Q\)-parts,
and the connected complete bipartite graph of index pairs determines
the unordered bipartition for the second.  Their numbers are
\(\binom63=20\), \(\binom63/2=10\), and
\(\binom62\binom42=90\).  Since there are exactly 120 grids,
this list is complete.

For the Kneser list, it is enough to verify its complements are
double-sixes.  The complement of \(k_0\) has halves \(E_{[6]}\)
and \(Q_{[6]}\).  For \(B_I\), with \(J=I^c\), take
\[
 E_J\cup\Lambda_I,\qquad Q_I\cup\Lambda_J.
\]
These are independent sixers.  An \(E_j\) in the first is adjacent
to all three \(Q_i\)'s in the second and exactly two members of
\(\Lambda_J\).  An \(L_{ab}\in\Lambda_I\) is adjacent to two
of those \(Q_i\)'s and all three members of \(\Lambda_J\).
Thus each point misses exactly one point of the opposite half,
and the analogous assertion holds from the second half.  They form
a double-six.

For \(D=\{i,j\}\), put \(R=D^c\).  The complement of \(C_D\)
has halves
\[
 \{E_i,Q_i\}\cup\{L_{jr}:r\in R\},\qquad
 \{E_j,Q_j\}\cup\{L_{ir}:r\in R\}.
\]
Both are independent.  The missing opposite neighbors are the pairs
\(E_i,E_j\), \(Q_i,Q_j\), and \(L_{jr},L_{ir}\), for \(r\in R\);
every other cross pair is adjacent.  This proves the required
double-six property.  The three Kneser classes have respectively
0, 3, and 4 vertices in \(s_0\).  Their \(E\)-parts distinguish
objects within each nontrivial class.  Their total is
\(1+20+15=36\), proving completeness.

Write \(R_9\) for the grid, and
\(F_2=K_1\vee(2K_2)\), \(F_3=K_1\vee(3K_2)\), where
\(\vee\) is graph join and \(rK_2\) is a disjoint union of
\(r\) edges. Thus \(F_2\) and \(F_3\) consist of two and
three triangles, respectively, sharing just their one common
vertex. Write \(\overline K_n\) for an independent \(n\)-set.

\par\smallskip\noindent\textbf{A sixer against each other type; two Kneser subgraphs}\quad

The subgroup \(S_6=W_{s_0}\) permutes indices and is transitive on
each of the three classes in the grid catalogue, on each of the
three classes in the Kneser catalogue, and on each of the two
triangle classes.  The intersection with \(s_0\) has respectively
sizes \(3,0,2\) for grids, \(0,3,4\) for Kneser subgraphs, and
\(1,0\) for triangles.  Every such intersection is independent.
The catalogue sizes therefore prove all three products with a sixer first.
Since reversal is a \(W\)-equivariant bijection of pair sets, it
also proves the reversed sixer products by the stabilizer reduction above.

For two Kneser subgraphs fix \(k_0\).  Its stabilizer contains
this same index-permutation \(S_6\), already transitive on each
of \(\{k_0\}\), \(\{B_I\}\), and \(\{C_D\}\).
Their intersections with \(k_0\) have sizes 15, 9, and 7,
so none of the three classes can merge.  The intersection with
\(B_I\) is the grid \(\Lambda_{I,I^c}\).  The intersection with
\(C_D\) is \(\Lambda_{D^c}\cup\{L_D\}\): the first part is
\(\operatorname{KG}(4,2)=3K_2\), while \(L_D\) is adjacent to all six
of its vertices.  It is therefore \(F_3\).  This proves the Kneser--Kneser case.

\par\smallskip\noindent\textbf{A triangle against a grid or a Kneser subgraph}\quad

Use the partial-section model for the unique partition through a
fixed grid: its vertices are
\(A\times B\), \(A\times C\), and \(B\times C\), with
\(|A|=|B|=|C|=3\).  Within a component adjacency means that
both coordinates differ; between components it means equality of
the shared coordinate.  A triangle using two vertices of one
component cannot use just one vertex of another component: the
two adjacent vertices differ in the shared coordinate, so that
third vertex cannot be adjacent to both.  Consequently the 45
triangles consist of the six triangles in each of the three
components, together with the 27 triples
\[
 \{(a,b),(a,c),(b,c)\}\qquad(a,b,c)\in A\times B\times C.
\]
Fix the grid \(A\times B\).  There are six contained triangles,
27 meeting it in one point, and twelve disjoint triangles.
Its stabilizer is transitive on each class.  For the contained
class this follows from its surjection onto the full grid
automorphism group; for the 27 triples it follows from the
internal \(S_3^3\); for the last class, internal permutations
are transitive on the triangles within either partner component,
and the grid stabilizer interchanges those two components.
This proves the grid--triangle case and, by reversal and orbit--stabilizer, the triangle--grid case.

For a Kneser subgraph fix \(k_0\).  The triangle catalogue gives
exactly 15 contained perfect-matching triangles and 30 triangles
\(\{E_i,L_{ij},Q_j\}\), each meeting \(k_0\) in one vertex.
Index permutations are transitive within either class, proving
the Kneser--triangle case and its reversal.  In particular, disjoint triangle--Kneser
pairs do not exist.

\par\smallskip\noindent\textbf{Two triangles}\quad

Distinct triangles cannot share two vertices, because every edge
has a unique third vertex completing it to a triangle.  There are
therefore twelve triangles meeting a fixed triangle \(T\) in one
vertex: at each of its three vertices there are four other
triangles.  The remaining \(45-1-12=32\) are disjoint.

We recall the elementary grid completion with a little more detail
to establish transitivity.  Given \(T=\{t_1,t_2,t_3\}\), choose
another triangle through \(t_1\) and another through \(t_2\).
Their four off-\(T\) vertices match in two adjacent pairs, by the
unique-neighbor property for triangles.  Complete these two edges
to triangles.  The resulting two new vertices are adjacent to
\(t_3\) and to each other, again by that property.  The nine
vertices form a uniquely determined grid.  Conversely, every grid
through \(T\) determines precisely these choices.  Thus there
are \(4\cdot4=16\) grids through \(T\), and every triangle
meeting \(T\) occurs with it in at least one of those grids.

Two disjoint triangles \(T,U\) belong to a unique grid.  Label
their vertices so that their cross edges are \(t_i u_i\), which
form a perfect matching by the unique-neighbor property.  Let
\(v_i\) complete the edge \(t_i u_i\) to its triangle.  The
three \(v_i\)'s are distinct and outside \(T\cup U\), since
otherwise an outside point would have two neighbors on \(T\)
or on \(U\).  For \(i\ne j\), the point \(v_i\) is adjacent
to neither \(t_j\) nor \(u_j\); its unique neighbor on the
triangle \(\{t_j,u_j,v_j\}\) must therefore be \(v_j\).
Thus \(\{v_1,v_2,v_3\}\) is a triangle and the union is the
required grid.  Its uniqueness follows from unique edge
completion.

The group \(W\) is transitive on grid--contained-triangle flags:
it is transitive on grids, and a grid stabilizer induces its full
automorphism group.  Thus \(W_T\) is transitive on the sixteen
grids containing \(T\).  Within one such grid, the stabilizer
of the row \(T\) in its full automorphism group is transitive
on the other two parallel rows and on the three transverse
columns.  These automorphisms lift to \(W_T\).  Every disjoint
triangle is one of those parallel rows in its unique grid;
every one-point-intersecting triangle is one of those columns
in some grid.  Hence the two classes of sizes 32 and 12 are
single \(W_T\)-orbits.  This proves the triangle--triangle case completely.

\par\smallskip\noindent\textbf{Two grids}\quad

Fix \(g_0=A_I\), where \(I=123\), and put \(J=456\).
The subgroup permuting \(J\) fixes \(g_0\) pointwise; it is
the full kernel of the restriction map
\(W_{g_0}\longrightarrow\operatorname{Aut}(g_0)\), since it has order 6.
We will use both this kernel and the surjectivity of restriction.

First count by the complete grid catalogue.  For \(A_U\), put
\(t=|U\cap I|\).  Its intersection with \(g_0\) has
\(2t+\binom t2\) vertices.  For \(t=3,2,1,0\), the respective
numbers of choices are \(1,9,9,1\), giving intersection sizes
\(9,5,2,0\).  For \(X_{U,U^c}\), the intersection consists
of those pairs in \(\Lambda_I\) crossing the bipartition.
Exactly one of the ten choices has empty intersection, namely
\(X_{I,J}\); the other nine have two nonadjacent vertices.

For \(Y_{A,B,C}\), write
\(a=|A\cap I|\), \(b=|B\cap I|\), \(c=|C\cap I|\).
Then \(a+b+c=3\), each is at most 2, and the intersection size is
\[
 a+b+ab+\mathbf1_{c=2}.
\]
There are 36 choices with \((a,b,c)=(1,1,1)\); they give a
triangle.  Each of the six permutations of \((2,1,0)\) occurs
nine times.  The two cases \((2,1,0)\), \((1,2,0)\) give
five vertices, and the other four give two nonadjacent vertices.
Combining the three catalogue classes gives
\[
\begin{array}{c|rrrrr}
\text{intersection size}&9&5&2&3&0\\\hline
\text{number of grids}&1&27&54&36&2.
\end{array}
\]

The five-vertex intersections are precisely closed neighborhoods
of vertices inside \(g_0\), and each is \(F_2\).  For example,
the closed neighborhood of \(L_{12}\) is
\(\{E_1,E_2,L_{12},Q_1,Q_2\}\).  Exactly the three grids
\(A_{12j}\), \(j\in J\), meet \(g_0\) in this set; the
kernel \(S_J\) permutes them transitively.  Full grid
automorphisms are transitive on its nine vertices.  Therefore
the 27 grids with a five-vertex intersection form a single orbit.

For triangle intersection, take the triangle
\(d_0=\{E_1,L_{12},Q_2\}\) inside \(g_0\).  Its six
second grids are exactly \(Y_{A,B,C}\) for which
\[
 A\cap I=\{1\},\quad B\cap I=\{2\},\quad C\cap I=\{3\},
\]
with the three members of \(J\) assigned bijectively to
\(A,B,C\).  The kernel \(S_J\) is transitive on the six
assignments.  Since \(\operatorname{Aut}(g_0)\) is transitive on the six
triangles, all 36 second grids form one orbit.

For the two-vertex intersection, take the nonadjacent pair
\(\{E_1,Q_1\}\).  Exactly the three grids
\(A_{\{1\}\cup D}\), \(D\subset J\), \(|D|=2\), have this
intersection.  Indeed, the catalogue excludes the \(X\) class
because it has no \(E\) or \(Q\), and the \(Y\) class because
its \(E\)- and \(Q\)-index pairs are disjoint.  The kernel
\(S_J\) is transitive on these three grids.  Since the full
grid automorphism group is transitive on its eighteen nonadjacent
pairs, all \(18\cdot3=54\) grids form one orbit.

Finally the only disjoint grids are \(A_J\) and \(X_{I,J}\).
They are the two partner grids in the unique partition through
\(g_0\), and its grid stabilizer exchanges them.  Together with
the equality case, this proves every grid--grid orbit and every induced
intersection type in the table.

\par\smallskip\noindent\textbf{A grid against a Kneser subgraph}\quad

Continue to fix \(g_0=A_I\), \(I=123\), \(J=456\).
Its intersection with \(k_0\) is the independent triple
\(\Lambda_I\).  For a member \(B_U\) of the Kneser catalogue,
put \(t=|U\cap I|\).  The intersection has
\[
 t+(3-t)+t(3-t)=3+t(3-t)
\]
vertices.  For \(t=0,3\), there are two such subgraphs in total,
and the intersection is \(Q_I\) or \(E_I\), an independent
triple.  For \(t=1,2\), there are eighteen subgraphs in total,
and the intersection is \(F_2\).

For \(C_D\), put \(t=|D\cap I|\).  Its intersection has size
\[
 2(3-t)+\binom{3-t}{2}+\mathbf1_{t=2}.
\]
For \(t=0,1,2\), this is respectively 9, 5, 3, and the
numbers of choices of \(D\) are 3, 9, 3.  The nine-vertex
intersection is the entire grid; the five-vertex intersection is
\(F_2\); the three-vertex intersection is
\(\{E_i,Q_i,L_{I\setminus\{i\}}\}\), where \(I\setminus D=\{i\}\),
an independent triple.  Thus the totals are
\[
\begin{array}{c|rrr}
\text{intersection type}&R_9&\overline{K}_{3}&F_2\\\hline
\text{number of Kneser subgraphs}&3&6&27.
\end{array}
\]

For transitivity of the contained-grid case, these three subgraphs
are \(C_D\) with \(D\subset J\), \(|D|=2\), permuted
transitively by \(S_J\).  The six independent-triple intersections
are exactly the six independent triples of \(g_0\), and each
belongs to a unique Kneser subgraph in this class.  Full grid
automorphisms are transitive on these triples, hence so is
\(W_{g_0}\) on their six subgraphs.

For the \(F_2\) case, each intersection is the closed neighborhood
of its unique degree-four vertex in \(g_0\).  Fix that vertex
to be \(E_1\).  The corresponding three Kneser subgraphs are
\(B_U\) with \(U\cap I=\{1\}\) and \(|U\cap J|=2\).
The kernel \(S_J\) is transitive on these three choices; full
grid automorphisms are transitive on the possible central vertices.
This proves the orbit of size 27.  We have proved the grid--Kneser case and its reversal.  All rows of Theorem~\ref{thm:cubic-all-pair-orbits} now follow
from these counts and the stabilizer reduction above.

\par\smallskip\noindent\textbf{Explicit representatives and the total number of pairs.}\quad
To make every orbit in the table identifiable without an implicit
choice of labels, define
\begin{align*}
 d_1&=\{E_1,L_{13},Q_3\},&
 d_2&=\{E_2,L_{23},Q_3\},\\
 d_3&=\{E_1,L_{14},Q_4\},&
 d_4&=\{E_4,L_{45},Q_5\},&
 d_5&=\{L_{12},L_{34},L_{56}\},\\
 g_1&=Y_{12,34,56},&g_2&=Y_{23,56,14},&g_3&=A_{124},\\
 g_4&=Y_{12,45,36},&g_5&=Y_{14,25,36},&g_6&=A_{456},\\
 g_7&=X_{156,234},\\
 k_1&=C_{56},&k_2&=B_{123},&k_3&=C_{36}.
\end{align*}
For the first representatives \(d_0,g_0,k_0,s_0\) fixed above,
the following second representatives correspond in order to the
intersection-size lists in the theorem:
\[
\begin{array}{cc|l}
\text{first type}&\text{second type}&\text{second representatives}\\\hline
\mathcal T&\mathcal T&d_2,d_1,d_0\\
\mathcal T&\mathcal G&g_2,g_1,g_0\\
\mathcal T&\mathcal K&k_2,k_1\\
\mathcal G&\mathcal T&d_4,d_3,d_0\\
\mathcal G&\mathcal G&g_6,g_4,g_5,g_3,g_0\\
\mathcal G&\mathcal K&k_2,k_3,k_1\\
\mathcal K&\mathcal T&d_0,d_5\\
\mathcal K&\mathcal G&g_0,g_1,g_7\\
\mathcal K&\mathcal K&k_1,k_2,k_0\\
\mathcal S&\mathcal T&d_5,d_0\\
\mathcal S&\mathcal G&g_7,g_1,g_0\\
\mathcal S&\mathcal K&k_0,k_2,k_1.
\end{array}
\]
Substitution into the incidence rules gives exactly the stated
intersection shapes. The analytic transitivity arguments show
that each is a full orbit, and the catalogue exhaustions show
that none is omitted. The nine products among
\(\mathcal T,\mathcal G,\mathcal K\) have 27 orbits and
the three with a sixer first have eight more. The 35 orbits
cover exactly
\[
(45+120+36)^2+72(45+120+36)=54873
\]
ordered pairs of configurations. Reversal is equivariant; it
gives the eight orbits for the three reversed-sixer products
and preserves full orbit sizes and ordered stabilizers. The
same-type classes are each invariant under reversal, since their
distinct intersection sizes already distinguish all their orbits.
\end{proof}

\paragraph{Exact finite checks.}
Two independent finite calculations verify this analytic
classification. A program uses the previously established exact
graph and symmetry certificates. A second program constructs its
input directly from the 27 integral vectors and six simple
reflections, importing only the standard library. Both retain
the complete configuration catalogues and every member of every
fixed-first suborbit, with labelled representatives and intersection
edge sets. The second also records exact graph-isomorphism
witnesses and reversal transporters, and computes all full pair
orbits to verify disjointness and coverage of each Cartesian product.

The finite procedures are exhaustive. All triangles and sixers
are selected from all three- and six-element vertex subsets;
all grids are the unique completions of all independent triples;
all pair graphs are the complements of all double-sixes. Closure
under the six reflection permutations gives exactly \(W\),
since each discovered element is a word and closure contains
every word. Filtering all its elements gives the full first
stabilizer. Applying that entire stabilizer to each still
unassigned second object partitions its complete family into
orbits. The identities \(ns=|W_A|\) and
\(\sum n=|\mathcal B|\) hold in every case. After transporting
between the two chosen canonical grids, the two certificates
agree on every labelled suborbit member and every induced
intersection edge set, not merely on the numerical totals.
All arithmetic is exact.

If the ambient type \(T_2=\Gamma\) is also allowed, its family
is a singleton. Against any of the four other types there is
one orbit, with size the number of configurations of that type,
stabilizer its ordinary setwise stabilizer, and intersection that
whole configuration. The sole pair \((\Gamma,\Gamma)\) has
stabilizer \(W\).

\section{Shadows and intrinsic reconstruction of a marked grid}
\label{sec:cubic-shadows-reconstruction}

We now recover the omitted three-element coordinate set from the
graph and one marked grid alone. This makes the shadow construction
on cote~74, scans~69--71, explicit, including its inverse and its
relation to the three ambient Kneser envelopes
\cite[scans~69--71]{GrothCote74}.

Let \(S\) be the twenty-seven-point graph, let \(X\) be a
grid, and let \(\mathcal L=\operatorname{Tria}(X)\) be its six
independent triads. For \(v\in S\setminus X\), put
\(\sigma_X(v)=N(v)\cap X\). Call an outside triad
\emph{complementary} if its three shadows are distinct,
pairwise disjoint, and cover \(X\); let \(\mathcal D_X\)
denote their set. Opposition of disjoint triads means that all
nine cross pairs are edges.

\begin{theorem}[The intrinsic shadow quotient and reconstruction]
\label{thm:cubic-shadow-reconstruction}
Every outside shadow is a member of \(\mathcal L\), with
exactly three inverse images. The set \(\mathcal D_X\)
consists of six triads partitioning \(S\setminus X\).
Opposition pairs them by a fixed-point-free involution. Its
quotient \(I_0(X)\) is a three-element set, and assigning an
outside point to the opposition class of its complementary
triad gives a map \(q_X:S\setminus X\to I_0(X)\).
The map
\[
\Phi_X:v\longmapsto(\sigma_X(v),q_X(v))
\]
is a canonical bijection
\(S\setminus X\cong\operatorname{Tria}(X)\times I_0(X)\).
For distinct outside points \((\sigma,c),(\tau,d)\), the
complete adjacency rule is
\[
\begin{array}{c|c}
\text{shadow relation}&\text{condition for adjacency}\\\hline
\sigma=\tau&\text{never}\\
\sigma\cap\tau=\varnothing&c\ne d\\
|\sigma\cap\tau|=1&c=d.
\end{array}
\]
A point \(x\in X\) is adjacent to \((\sigma,c)\) exactly
when \(x\in\sigma\).

These rules, and their stated inverse maps, give an equivalence
between the groupoid of marked ambient pairs \((S,X)\) and
the product of the abstract-grid groupoid with the three-set
groupoid. In particular
\[
\operatorname{Aut}(S,X)\cong
\operatorname{Aut}(X)\times\operatorname{Sym}(I_0(X)),
\qquad |\operatorname{Aut}(S,X)|=72\cdot6=432.
\]
The restriction kernel on \(X\) is the second factor.
Each fibre \(O_c=q_X^{-1}(c)\) is an induced \(K_{3,3}\),
and the three sets \(X\cup O_c\) are precisely the three
induced fifteen-point Kneser subgraphs containing \(X\).
The sets \(O_c\) are exactly the outside orbits of the full
inner-grid group; the six complementary triads are the outside
orbits of its even subgroup.
\end{theorem}

\begin{proof}
\par\smallskip\noindent\textbf{Shadow and complementary-triad coordinates.}\quad
Let \(S\) be the 27-vertex graph and fix an induced grid
\(X\). The known partial-section presentation may be chosen so that
\[
 S=(A\times B)\amalg(A\times C)\amalg(B\times C),
 \qquad X=A\times B,\qquad |A|=|B|=|C|=3.
\]
Within a product, adjacency means that both coordinates differ.
Between different products it means equality of their common
coordinate. Thus, for example,
\[
 (a,c)\sim(a',c')\iff a\ne a'\text{ and }c\ne c',
 \qquad (a,c)\sim(b,d)\iff c=d.
\]
An independent triple is called a triad; an ordinary triangle is
three mutually adjacent vertices. These are different graph types.

Write \(\mathcal L=\operatorname{Tria}(X)\) for the six independent triples
inside \(X\). In coordinates they are
\[
 R_a=\{(a,b):b\in B\},\qquad
 C_b=\{(a,b):a\in A\}.
\]
The two sets \(\mathcal R=\{R_a:a\in A\}\) and
\(\mathcal C=\{C_b:b\in B\}\) are the two parallel families.
They can be recovered without choosing coordinates: distinct triads
are in one family precisely when they are disjoint. Each family
partitions \(X\); a member of one family meets a member of the
other in exactly one point. Every point of \(X\) belongs to
exactly two members of \(\mathcal L\), one from each family.

For \(v\in S\setminus X\), define its shadow by
\[
 \sigma_X(v)=N_S(v)\cap X.
\]
The adjacency rule gives
\[
 \sigma_X(a,c)=R_a,\qquad \sigma_X(b,c)=C_b.
\]
Consequently every outside point has a shadow in \(\mathcal L\),
and each of the six shadows has exactly three inverse images.
The map is intrinsic, since graph isomorphisms preserve neighborhoods.
Its fibre over a triad \(t\subset X\) is precisely the
opposed triad \(\overline t=N_3(t)\). For example, the
points adjacent to all three members of \(R_a\) are exactly
\(\{a\}\times C\); every other point has fewer than three
neighbors on \(R_a\). The column case is identical.

Knowing only this six-valued map loses the common \(C\)-coordinate;
we next recover that coordinate canonically.

\par\smallskip\noindent\textbf{Complementary triads and the quotient three-set}\quad

For two disjoint triads, use the following graph
relations: they are \emph{linked} if they have no cross edges,
\emph{opposed} if all nine cross pairs are edges, and
\emph{bilinked} in the grid situation if there are exactly six
cross edges in the complement of a matching.

Define \(\mathcal D_X\) intrinsically to consist of those triads
\(U\subset S\setminus X\) for which their three shadows
are distinct, pairwise disjoint, and cover \(X\). Equivalently,
\(\sigma_X|_U\) bijects \(U\) with one parallel family of
\(\mathcal L\). These will be the \emph{complementary triads}.

The six complementary triads are exactly
\[
 P_c=A\times\{c\},\qquad Q_c=B\times\{c\}\quad(c\in C).
\]
They partition \(S\setminus X\). Each has exactly one opposed
member in this six-set, namely \(P_c\leftrightarrow Q_c\).
Their linked graph is a six-cycle; their bilinked graph is the
disjoint union of two triangles; opposition is a matching of size \(3\).

If the three shadows form \(\mathcal R\), the triad contains
one point \((a,c_a)\) for each \(a\in A\). Distinct such
points are nonadjacent if and only if their \(C\)-coordinates
agree. Hence all \(c_a\) are the same \(c\), and the triad
is \(P_c\). The other family similarly gives \(Q_c\).
This proves both exhaustion and the partition assertion.

For \(c\ne d\), the cross graph between \(P_c,P_d\) has
the six pairs with distinct \(A\)-coordinates and is the
complement of a matching. The same holds for \(Q_c,Q_d\).
Between \(P_c,Q_d\), the adjacency rule gives all nine edges
when \(c=d\), and no edges when \(c\ne d\). Thus the
linked graph is \(K_{3,3}\) with its matching removed, a
six-cycle. The bilinked graph has the two complete three-sets
\(\{P_c\}\), \(\{Q_c\}\); the opposed pairs are exactly
\(\{P_c,Q_c\}\).

Define the intrinsic omitted set
\[
 I_0(X)=\mathcal D_X/(U\sim\overline U)
       =\bigl\{\{U,\overline U\}:U\in\mathcal D_X\bigr\},
\]
where \(\overline U\) is its unique opposed complementary triad.
The relation has two-element classes, so \(|I_0(X)|=3\).
Each outside point lies in a unique complementary triad; let
\(q_X(v)\) be the corresponding class in \(I_0(X)\).
In the chosen presentation,
\[
 c\longmapsto\{P_c,Q_c\}
\]
is the explicit bijection from \(C\) to \(I_0(X)\).
No choice of one of the two parallel families is involved in
this quotient. Reversing those families only exchanges the two
members of each pair.

\par\smallskip\noindent\textbf{Complete reconstruction and its inverse}\quad

In coordinates \(\Phi_X(a,c)=(R_a,\{P_c,Q_c\})\) and
\(\Phi_X(b,c)=(C_b,\{P_c,Q_c\})\). Thus each possible
pair occurs exactly once. Equivalently, the intrinsic inverse
of \((\sigma,c)\) is the unique vertex in \(\sigma_X^{-1}(\sigma)\)
belonging to the union of the two complementary triads in \(c\).
The displayed formulas prove uniqueness and existence without
retaining any labels afterwards.

Equal shadows mean equal \(A\)-coordinate or equal
\(B\)-coordinate, so distinct points with that shadow are
nonadjacent. Distinct disjoint shadows lie in the same parallel
family, so their outside points lie in the same product and
have distinct first coordinates; adjacency is then equivalent
to distinct \(C\)-coordinates. Intersecting shadows lie in
opposite families, and their outside points lie in different
products, where adjacency is equality of the shared
\(C\)-coordinate. Finally, the rule for \(x\in X\) is the
definition of shadow. These cover every pair of vertices.

Conversely, take an abstract grid \(X\) and an abstract three-set
\(D\). Form the set
\[
 \mathcal R(X,D)=X\amalg(\operatorname{Tria}(X)\times D)
\]
with exactly the preceding adjacency rules. Choose the two parallel
families of \(\operatorname{Tria}(X)\), temporarily denoting them \(A,B\).
The map from a point \(x\) to its two incident triads identifies
\(X\) with \(A\times B\). Under the identifications
\[
 (\sigma,d)\longleftrightarrow(\sigma,d)\in A\times D
 \quad\text{or}\quad B\times D,
\]
the rules become precisely the partial-section graph on three
three-sets. Thus \(\mathcal R(X,D)\) is a graph of the required
27-point type, with its distinguished grid \(X\). Its intrinsic
quotient recovers \(D\) by
\[
 d\longmapsto
 \bigl\{\{(\sigma,d):\sigma\in A\},
          \{(\tau,d):\tau\in B\}\bigr\}.
\]
This comparison does not depend on exchanging \(A,B\).

These constructions are natural and give actual inverse functors
between two groupoids: pairs \((S,X)\) with graph isomorphisms
preserving the distinguished grid, and pairs \((X,D)\) consisting
of an abstract grid and a three-set, with independent isomorphisms
of those two objects. For a morphism \((f,\theta):(X,D)\to(X',D')\),
the extension is
\[
 x\longmapsto f(x),\qquad
 (\sigma,d)\longmapsto(f(\sigma),\theta(d)).
\]
Every adjacency condition is preserved. Its inverse uses
\(f^{-1},\theta^{-1}\). Conversely an isomorphism of marked
27-point graphs preserves shadows, complementary triads, and
opposition, hence induces exactly such \(f,\theta\); the
bijection \(\Phi_X\) forces its entire outside action.
Both composites are the displayed point maps, and are identities
under the canonical comparisons. In particular
\[
 \operatorname{Aut}(S,X)\simeq\operatorname{Aut}(X)\times\operatorname{Sym}(I_0(X)),
 \qquad |\operatorname{Aut}(S,X)|=72\cdot6=432.
\]
The pointwise stabilizer of \(X\) is the second factor of order \(6\).
The subgroup fixing \(I_0(X)\) pointwise is the first factor
of order \(72\). These are different kernels of different actions.

\par\smallskip\noindent\textbf{The three bipartite fibres and the three envelopes}\quad

For \(c\in I_0(X)\), put
\[
 O_c=q_X^{-1}(c)=U\amalg\overline U
 \quad\text{when }c=\{U,\overline U\},\qquad
 Y_c=X\amalg O_c.
\]
The induced graph on \(O_c\) is \(K_{3,3}\), with its
two independent parts the opposed complementary triads.
These are six-vertex fibres. The fifteen-vertex Kneser graphs
are obtained only after adjoining \(X\).

The graphs \(Y_c\), \(c\in I_0(X)\), are exactly the three
induced subgraphs of type \(\operatorname{KG}(6,2)\) containing \(X\).
Each has a natural isomorphism with
\(\operatorname{KG}(\operatorname{Tria}(X),2)\), identical on the canonical embedding
of \(X\). The quotient \(I_0(X)\) is therefore naturally
identified with the three-element set of ambient Kneser envelopes.

Let the two parallel families in \(\mathcal L=\operatorname{Tria}(X)\)
be \(\mathcal R,\mathcal C\). The explicit pair-label map is
\[
 x\in X\longmapsto\{R_x,C_x\},\qquad
 (\sigma,c)\in O_c\longmapsto
 \mathcal F(\sigma)\setminus\{\sigma\},
\]
where \(R_x,C_x\) are the two triads through \(x\), and
\(\mathcal F(\sigma)\) is the three-element parallel family
containing \(\sigma\). The first nine labels are the cross
pairs between the families; the last six are their internal
pairs. These are exactly all fifteen two-element subsets of
\(\mathcal L\).

For two points of \(X\), adjacency means both incident
triad coordinates differ, exactly disjointness of their pairs.
A cross pair \(\{R_x,C_x\}\) is disjoint from
\(\mathcal F(\sigma)\setminus\{\sigma\}\) precisely
when its member of that family is \(\sigma\), namely when
\(x\in\sigma\). Two different internal pairs in the same
three-set always intersect, while pairs from opposite families
are always disjoint. These are precisely the three required
adjacency cases. Thus the map is a graph isomorphism.

Its inverse sends a cross pair to its unique intersection point
in \(X\). An internal pair in one parallel family has a
unique missing member \(\sigma\); it maps to the outside
vertex with coordinates \((\sigma,c)\). All these maps use
intrinsic triads, intersections, and complements in a three-set,
so are natural.

Theorem~\ref{thm:cubic-nested-envelopes} already proves that the
only three ambient Kneser envelopes are obtained by adjoining
\((A\times\{c\})\amalg(B\times\{c\})\), for \(c\in C\).
The intrinsic bijection \(C\to I_0(X)\) now identifies this
same complete set with the three fibres \(O_c\). Thus no
additional envelope can occur. The new point is the canonical
quotient indexing of the existing envelope isomorphisms, whose
explicit point maps and inverses were just given.

The three fibres have another direct intrinsic construction.
On \(S\setminus X\), retain just those graph edges whose
two shadows meet in one point. The result is exactly the
disjoint union of the three induced \(K_{3,3}\)'s \(O_c\):
the retained edges join opposite shadow families and, by
Theorem~\ref{thm:cubic-shadow-reconstruction}, have equal quotient coordinate.
Each \(K_{3,3}\) is connected, so its connected components
recover \(I_0(X)\) and its fibres. This agrees with the
opposed-complementary-triad quotient, rather than giving a
second unrelated three-set.

\par\smallskip\noindent\textbf{Full inner group versus its even subgroup}\quad

Let \(G_X^{\mathrm{int}}\) be the group generated by the six
involutions attached to ordinary triangles of \(X\). A triangle
is the graph of a bijection \(f:A\to B\), and its involution is
\[
 s_f(a,b)=(f^{-1}(b),f(a)),\qquad
 s_f(a,c)=(f(a),c),\qquad s_f(b,c)=(f^{-1}(b),c).
\]
Thus it fixes the omitted coordinate pointwise. In the intrinsic
coordinates of Theorem~\ref{thm:cubic-shadow-reconstruction}, it acts by its induced
permutation of the six shadows and leaves \(c\) fixed.
Every \(O_c\) is therefore invariant under this full inner group.

The full group is transitive on \(O_c\). Indeed products
\(s_f s_g\) act on the \(A\)-part as \(f^{-1}g\), which
can be any permutation of \(A\). Hence the even subgroup is
transitive on \(P_c\); likewise it is transitive on \(Q_c\).
Any generator exchanges these two parts, proving transitivity
of the full group on their union. Consequently the three
\(K_{3,3}\) fibres are exactly its outside orbits, and the six
complementary triads are exactly the outside orbits of its even
subgroup. The graph action keeps \(X\) invariant as well.

The group orders and abstract identifications have already been
proved in Theorem~\ref{thm:cubic-inner-grid-symmetries}:
the full inner group is \(\mathfrak S_3\times\mathfrak S_3\)
of order \(36\) and its even subgroup has order \(18\). Here the shadow
quotient identifies their previously computed orbit sets
intrinsically, rather than asserting a second independent
group-order theorem.

The subgroup fixing \(I_0(X)\) pointwise in the entire
\(\operatorname{Aut}(S,X)\) has order \(72\), not~\(36\). It contains the full inner
group with index \(2\) and happens to have the same outside orbits.
Likewise the full grid stabilizer of order \(432\) can permute the
three fibres. The asserted identification of fibres with
\emph{inner-group} orbits refers to the group of order \(36\) and
must not be read as an assertion about the order \(432\) stabilizer
or the even subgroup of order \(18\).

\par\smallskip\noindent\textbf{The exact equality and adjacency criteria, with types fixed}\quad

The reconstruction provides a complete criterion for equality
in the quotient three-set. For arbitrary outside vertices
\(v,w\), write \(\sigma=\sigma_X(v)\),
\(\tau=\sigma_X(w)\). Then
\begin{equation}\label{eq:cubic-shadow-quotient-criterion}
\begin{split}
 q_X(v)=q_X(w)\quad\Longleftrightarrow\quad
 &v=w\quad\text{or}\\
 &\bigl(|\sigma\cap\tau|=1\text{ and }v\sim w\bigr)
 \quad\text{or}\\
 &\bigl(\sigma\cap\tau=\varnothing
          \text{ and }v\not\sim w\bigr).
\end{split}
\end{equation}
For equal shadows, the unique-coordinate inverse says equality
of quotient coordinates is possible only when \(v=w\).
For different shadows in the same parallel family, the second
row of the adjacency table gives the last clause. For shadows
in different families, the third row gives the middle clause.
These are all cases, proving the equivalence and showing directly
that its right side is an equivalence relation with three classes
of size \(6\). In particular no convention concerning nonadjacency
of a vertex to itself is left implicit.

Here is the distinction among the three kinds of triads that occur.
Two distinct shadows inside \(X\) are either disjoint bilinked
triads, with six cross edges, or intersect in one point. In the
latter case they are \emph{not} opposed disjoint triads.
Among the six complementary outside triads, linked, bilinked,
and opposed have the exact zero-, six-, and nine-edge meanings
proved in the complementary-triad calculation above; all their pairs are
disjoint, so these relations are properly typed.

There is also a third six-set: the three-point shadow fibres
\(\sigma_X^{-1}(\sigma)\), \(\sigma\in\operatorname{Tria}(X)\).
They are independent triples, but are not the complementary
triads. In coordinates they are \(\{a\}\times C\) or
\(\{b\}\times C\), whereas complementary triads fix the
\(C\)-coordinate. Fibres over disjoint shadows have six
cross edges; fibres over intersecting shadows have three cross
edges forming a matching. In particular that latter relation
is neither linked nor opposed. Formula~\eqref{eq:cubic-shadow-quotient-criterion}
avoids every such terminology ambiguity by using the actual
shadow intersection and vertex adjacency predicates.

\end{proof}

\paragraph{The exact linked-cycle criterion.}
\label{sf:cubic-shadow-cycle-criterion}
The continuation across scans~70--71 must distinguish a full
linked six-cycle from one of its alternating parallel triples.
For a triad \(U\), the correct criterion is
\[
U\in\mathcal D_X\quad\Longleftrightarrow\quad
\text{all six triads in its linked cycle lie in }S\setminus X.
\]
Indeed, the two alternating triples fill the two disjoint grids
associated with that cycle, by
Theorem~\ref{thm:cubic-triad-hexagons}. If the entire cycle is
outside \(X\), both grids must be its two unique partner
grids \(A\times C\) and \(B\times C\). Each partner has
six triads: three complementary ones, fixing \(c\), and three
shadow fibres, fixing \(a\) or \(b\). A shadow fibre
\(\{a\}\times C\) has opposed triad
\(\{a\}\times B\) inside \(X\); the latter occurs in
its linked cycle. It therefore fails the condition. The six
complementary triads instead form their one whole linked cycle
outside \(X\), as proved above. This proves both directions.

The shorter condition that only the parallel triple containing
\(U\) lie outside \(X\) is insufficient. Its union is the
unique grid containing \(U\), so it selects all twelve
triads of the two partner grids. Exactly six of these are the
unwanted shadow fibres. For example
\(U=\{a\}\times C\) has its whole parallel family outside
\(X\), but is not complementary and has its opposed triad
inside \(X\). Thus the shorter test selects twelve rather
than six. Requiring both alternating triples, or the entire
linked cycle, is the precise repair of that abbreviated
equivalence in the source continuation. The shadow quotient,
three envelopes and full-inner-group orbit description remain
valid \cite[scans~70--71]{GrothCote74}.

For the terminology in scan~69, two other triads parallel to
\(t\subset X\) are bilinked to \(t\), because each has
six cross edges with it. They are the linked partners of
\(\overline t\), not of \(t\); their union is
\(N_0(\overline t)\). A handwritten opposition bar must be
read with these exact types. This graph identity does not
require treating an uncertain or cancelled bar as a further
false assertion \cite[scan~69]{GrothCote74}.

\paragraph{Exact finite checks.}
A separate control constructs the
partial-section graph directly, imports no matching code, and
records all shadows, complementary triads, opposition pairs,
quotient coordinates, inner generators and orbits, and explicit
Kneser pair maps. It verifies every reconstructed adjacency,
the quotient criterion including repeated points, all \(729\)
choices of one point per shadow for an envelope, and the
order \(36\) and \(18\) orbit sets. A separate targeted check, explicitly
performed after source comparison, enumerates all \(720\) triads
and \(120\) linked cycles; it confirms that the weakened test
selects twelve triads and the exact test six, with precisely
the six shadow fibres as the difference. These are exact finite checks of the stated analytic proofs.

\section{Source comparisons and the extent of the orbit table}
\label{sec:relative-cubic-source-comparison}

\paragraph{The omitted fibre in the coordinate formulas.}
\label{sf:coordinate-triad-omitted-fibre}
On scan~54 the indices in the linked and bilinked formulas have
several cancellations. Once \(\tau_{i,\alpha}\subset X_\alpha\)
is fixed, the bilinked partners keep the omitted label \(\alpha\),
whereas the linked partners use the other omitted label. In the
notation of Proposition~\ref{prop:cubic-coordinate-triads}, these
are respectively \(\tau_{j,\alpha},\tau_{k,\alpha}\) and
\(\tau_{j,\gamma},\tau_{k,\gamma}\). The later explicit
condition on scan~56, that both the point index and the omitted
label differ for linked triads, agrees with the corrected rule.
Thus the eighteen-point correspondence and the three linked
hexagons survive. The cancelled coorientation paragraph at the
foot of scan~54 and its unfinished continuation on scan~55 are
not restored as completed statements
\cite[scans~54--56]{GrothCote74}.

\paragraph{The torsor has a fixed partition as its base.}
\label{par:coorientation-source-scope}
The retained construction on scans~56--57 gives a six-element
torsor for one partition, with the two adjacent transpositions
specified in Proposition~\ref{prop:cubic-coorientation-torsors}.
Across the full graph there are forty such fibres. The source's
local torsor assertion is correct; it is not attributed a claim
that all \(240\) cooriented grids form one torsor. The final
phrase on scan~56 referring to triangles of linked triads must
use the bilinked relation introduced earlier on that page: the
linked relation has six-cycle components and has no triangles.
The insertion on scan~62 explicitly uses bilinked triads
\cite[scans~56--57 and~62]{GrothCote74}.

\paragraph{The canonical envelope has fifteen vertices.}
\label{sf:grid-canonical-envelope-type}
The final sentence of scan~60 names a \(\mathscr T_2\) envelope,
but its parenthesis correctly describes pairs consisting of a
\(\mathscr T_1\) and a grid. The latter is exactly the
equivalence in Theorem~\ref{thm:cubic-pair-graph-envelope}.
Replacing \(\mathscr T_1\) by an ambient \(\mathscr T_2\)
would lose full faithfulness: the six permutations of the omitted
fibre fix the grid pointwise. The correct star inverse on scan~60,
the three ambient envelopes on scans~58 and~71, and the precisely
marked category products on scan~59 remain valid. The proof above
identifies the source's two outside sixers explicitly, including
their relation to the two unused fibre elements
\cite[scans~58--60 and~71]{GrothCote74}.

\paragraph{The two mixed orbit labels.}
\label{sf:relative-triad-orbit-labels}
The neighbor rule on scan~61 says that a type-II triad has two
type-I linked neighbors, and that a type-I triad has one neighbor
of each type. Its following diagram and parenthesis reverse the
resulting multiplicities. The correct cycle has four type-I and
two type-II vertices. The explicit labeled cycle on scan~62
already gives these multiplicities, and its alternating triples
have two type-I and one type-II members. Theorem~\ref{thm:cubic-relative-triad-orbits}
proves this directly and retains the valid four-orbit classification
\cite[scans~61--62]{GrothCote74}.

\paragraph{The completed grid table and the wider question.}
\label{par:relative-grid-table-scope}
The retained table on scan~63 has the correct five counts, including
\(18\cdot3=54\) for independent pairs. The formulas above
establish each extension multiplicity without deciding every
overwritten numeral in the earlier trial on scan~62. The type-III
case is continued on scan~64 through coherent bijections of the
three fibres; it gives exactly six extensions of each triangle.
This proves the grid-grid part of the relative-position question
\cite[scans~62--64]{GrothCote74}.
The further request on scan~64 concerns relative positions of the
types \(\mathscr T_i\), \(-1\leq i\leq1\), and a sixer
against each such type. Theorem~\ref{thm:cubic-all-pair-orbits}
now gives the complete twelve-case ordered classification, with
all mixed types included: 35 primary orbits and 54873 ordered
pairs. Its catalogue exhaustions and stabilizer-transitivity
proofs answer this question in full. This is a completed answer
to a question, not a refutation of an asserted source theorem
\cite[scan~64]{GrothCote74}.
\section{Ordinary vertex hexagons and their markings}
\label{sec:cubic-ordinary-hexagons}

The ordinary hexagon--triad correspondence is Grothendieck's
construction on cote~74, scans~64--65 and~74. The precise inverse
and the marking conventions below give its complete graph-theoretic
form and distinguish the two uses of the word hexagon in these
pages \cite[scans~64--67 and~74]{GrothCote74}.
For the two inverse rules compare the readings in
\citep[K74-03, \S20, and K74-04, scan~74]{IVK74Orbits},
\citep[R74-04]{IVSA04Marks} and
\citep[claim~1622, question~68]{IVPointStudies}.
We shall use the fact that the triad attached to a hexagon
can be read off from the graph outside it.

An \emph{ordinary hexagon} in the cubic-line graph is a six-element
vertex set whose induced graph is \(C_6\). Thus nonconsecutive
vertices are required to be nonadjacent. These ordinary hexagons
are different objects from the six-cycles whose vertices are triads.
For a vertex set \(U\), write
\[
 N_j(U)=\{v\notin U:|N(v)\cap U|=j\}.
\]
For a triad \(T\), its unique containing grid is
\(P(T)=T\cup N_2(T)\), and its opposed triad is
\(\Omega T=N_3(T)\).

\begin{theorem}[Ordinary hexagons and the four-neighbor inverse]
\label{thm:cubic-ordinary-hexagon-inverse}
The map
\[
 \Phi:T\longmapsto P(T)\setminus T=N_2(T)
\]
is a bijection between the \(720\) triads and all ordinary
hexagon images. Its inverse is
\[
 \Psi:H\longmapsto N_4(H).
\]
Every ordinary hexagon has a unique containing grid. For each
hexagon \(H\), the distribution of its \(21\) outside vertices
by their number of neighbors in \(H\) is
\[
 \begin{array}{c|rrrrrrr}
 j&0&1&2&3&4&5&6\\ \hline
 |N_j(H)|&3&0&9&6&3&0&0.
 \end{array}
\]
In particular, \(N_0(\Phi(T))=\Omega T\), and
\[
 N_0(T)=\Phi(\Omega T),\qquad
 \Phi(T)=N_0(\Omega T),\qquad \Omega^2T=T.
\]
The three points of \(\Psi(H)\) correspond to the three opposite
vertex pairs of \(H\). The point assigned to an opposite pair
is nonadjacent to that pair and adjacent to the other four
vertices. It is also the common third vertex of the triangles
on the two opposite edges avoiding that pair. Every isomorphism
of ordinary hexagons extends uniquely to an isomorphism of their
containing grids, by this opposite-pair rule. All these maps are
natural under graph automorphisms.
\end{theorem}

\begin{proof}
Use the transitivity on triads already established in
Theorem~\ref{thm:cubic-sixers-weyl-action}. In partial-section
coordinates, take a grid \(X=A\times B\), with third fibre
\(C\), and let \(T=\{a_0\}\times B\). Its complement
\(H=(A\setminus\{a_0\})\times B\) has two independent rows,
with all cross edges except the matching pairs with equal
\(B\)-coordinate. It is therefore \(K_{3,3}\) minus a matching,
an induced six-cycle. This proves that \(\Phi\) takes values
in ordinary hexagons for every triad.

Conversely, let \(H\) be any induced six-cycle and let
\(T_0,T_1\) be its two alternating independent triples.
Every vertex of \(T_1\) has exactly two neighbors in \(T_0\),
so \(H\subset P(T_0)\). In this grid the two disjoint
independent triples are distinct members of the same parallel
family: a row and a column would intersect. The third member
\(T_2=P(T_0)\setminus H\) is a triad and
\(\Phi(T_2)=H\). Any grid containing \(H\) contains
\(T_0\), so it equals \(P(T_0)\). This proves both existence
and uniqueness of the containing grid and of the complementary
triad.

In the canonical coordinates above, the outside vertices are
precisely
\[
 \begin{array}{c|c|r}
 \text{set}&\text{neighbors in }H&\text{cardinality}\\ \hline
 \{a_0\}\times B&4&3\\
 \{a_0\}\times C&0&3\\
 (A\setminus\{a_0\})\times C&3&6\\
 B\times C&2&9.
 \end{array}
\]
For the first line, both of the other \(A\)-values and both
other \(B\)-values give a neighbor. The second and third lines
use equality of the shared \(A\)-coordinate, and the last uses
equality of the \(B\)-coordinate. This gives the entire table,
including the absent degrees. In particular \(N_4(H)=T\),
which proves both inverse composites. The three vertices in
\(\{a_0\}\times C\) are exactly the common neighbors of
all of \(T\); they are its opposed triad. Exchanging the roles
of \(B,C\) proves the identities involving \(N_0\) and
\(\Omega\), and also \(\Omega^2=1\).

Write \(A\setminus\{a_0\}=\{a_1,a_2\}\). The opposite
pair indexed by \(b\in B\) is
\(\{(a_1,b),(a_2,b)\}\); its associated complementary
point is \((a_0,b)\). The asserted adjacencies follow at once.
If \(B\setminus\{b\}=\{b_1,b_2\}\), the two edges
\[
 \{(a_1,b_1),(a_2,b_2)\},\qquad
 \{(a_2,b_1),(a_1,b_2)\}
\]
both have \((a_0,b)\) as their third triangle vertex. The
strongly regular parameter \(\lambda=1\) makes that vertex
unique even in the whole graph.

An isomorphism of hexagons preserves their three opposite pairs.
Extend it by sending the complementary point belonging to each
pair to the corresponding complementary point. The three new
points are independent and each is adjacent exactly to the four
old vertices outside its pair, so the extension is an isomorphism
of the nine-point grids. These rules force its values on all
three new vertices, proving uniqueness. The constructions use
only adjacency, opposite pairs and set difference, and therefore
commute with graph automorphisms.
\end{proof}

For clarity, the two hexagons associated to a triad by the source's
neighbor distribution are \(N_0(T)\) and \(N_2(T)\); opposition
interchanges the two constructions. The three grids
\(P(T),P(\Omega T),N_1(T)\) are respectively
\(A\times B,A\times C,B\times C\) in the canonical model.
Thus the two hexagon maps are related by the actual involution
\(\Omega\), rather than by an unspecified coincidence of counts.

An \emph{induced embedding} of a fixed labeled \(C_6\) is an
injective map preserving adjacency and nonadjacency. A cyclic
orientation of an unmarked hexagon chooses one of its two
directions without choosing a starting vertex. An ordered induced
path on \(k\) vertices is a tuple of distinct vertices with
edges precisely between consecutive positions. These definitions
specify each marking used in the next count.

\begin{theorem}[Marked and unmarked ordinary hexagons]
\label{thm:cubic-ordinary-hexagon-counts}
There are \(720\) unmarked ordinary hexagon images and
\(8640\) induced embeddings of a fixed labeled \(C_6\).
The numbers for the indicated additional data are
\[
 \begin{array}{l|r}
 \text{object with specified marking}&\text{number}\\ \hline
 \text{hexagon with a distinguished vertex}&4320\\
 \text{hexagon with a cyclic orientation}&1440\\
 \text{hexagon with an ordered bipartition}&1440\\
 \text{hexagon with an oriented edge}&8640\\
 \text{ordered triad}&4320\\
 \text{grid with an ordinary triangle}&720.
 \end{array}
\]
An unordered pair of the two alternating triads carries no
additional marking beyond its hexagon image. Choosing a vertex,
a cyclic orientation and one of the two bipartition classes gives
\(17280\) marked hexagons.

The counts of ordered induced paths on \(1,2,3,4,5,6\) vertices
are respectively
\[
 27,\quad270,\quad2160,\quad8640,\quad8640,\quad0.
\]
Every ordered four-vertex induced path has a unique extension by
one vertex to an induced five-vertex path, and then a unique
closing vertex completing an ordinary hexagon. It has a unique
containing grid. Restriction from a labeled ordinary hexagon to
four consecutive labeled vertices is a bijection onto these paths.
If a fixed abstract grid and one of its ordinary hexagons are
specified, restriction also gives a bijection from its grid
embeddings to the induced embeddings of that hexagon.
\end{theorem}

\begin{proof}
The unmarked count follows from the preceding bijection and the
\(720\) triads. An automorphism of a six-cycle is uniquely
specified by the image of one vertex and one of its two neighbors,
giving \(6\cdot2=12\) automorphisms. Thus a fixed labeled
six-cycle has \(720\cdot12=8640\) induced embeddings.
A distinguished vertex has six choices, an orientation has two,
an ordered bipartition has two, and an oriented edge has twelve.
The two alternating independent triples are intrinsically the
unique bipartition of a connected even cycle, so their unordered
pair adds no data. A vertex, a cyclic orientation and a chosen
bipartition class are independent choices of respective sizes
\(6,2,2\), giving \(720\cdot24=17280\). A triad has \(3!=6\) orderings, giving
\(4320\). Equivalently, choose its first point in \(27\)
ways, its second in \(16\) nonadjacent ways, and its third in
\(10\) ways: two nonadjacent vertices have five common neighbors,
so their union of neighborhoods has size \(15\), leaving
\(27-2-15=10\) other common nonneighbors. This gives
\(27\cdot16\cdot10=4320\).

Every grid has six ordinary triangles, its six perfect matchings
between the two three-element coordinate sets. Hence there are
\(120\cdot6=720\) marked grid-triangle pairs. There are
\(45\) triangles in the whole graph and they are conjugate
under \(W\). To see the transitivity directly in the integral
model, the triangles are the fifteen partitions into three
disjoint \(L\)-pairs and the thirty triples
\(\{E_i,Q_j,L_{ij}\}\), \(i\ne j\).
Index permutations are transitive on each kind. Reflection in
\(r_{123}=h-e_1-e_2-e_3\) sends
\(\{L_{12},L_{34},L_{56}\}\) to
\(\{E_3,L_{34},Q_4\}\), joining the kinds.
Thus each triangle belongs to \(720/45=16\) grids, also
establishing the source's \(45\cdot16\) count.

There are \(27\) one-vertex paths and \(27\cdot10=270\)
ordered edges. Given an ordered edge, the next vertex has eight
choices: among the ten neighbors of its endpoint, exclude the
previous vertex and the unique common neighbor of the edge.
For an induced path \((v_0,v_1,v_2)\), the candidates adjacent
to \(v_2\) must avoid the five neighbors common to \(v_0,v_2\)
and the single neighbor common to \(v_1,v_2\). These two
sets are disjoint. Otherwise a point adjacent to all three
would make its edge to \(v_1\) have the two common neighbors
\(v_0,v_2\), contradicting \(\lambda=1\). There are therefore
four choices, giving \(27\cdot10\cdot8\cdot4=8640\)
ordered four-vertex paths.

Such a path \((v_0,v_1,v_2,v_3)\) has at most one possible
next vertex. Inside \(N(v_3)\), let
\(C_i=N(v_3)\cap N(v_i)\), \(0\leq i\leq2\).
Their sizes are \(5,5,1\). The intersection \(C_1\cap C_2\)
is empty: a member would make its edge to \(v_2\) have the
two common neighbors \(v_1,v_3\).
Moreover \(|C_0\cap C_1|\leq1\), since \(v_0v_1\) is an
edge, and \(|C_0\cap C_2|\leq1\).
Inclusion-exclusion gives \(|C_0\cup C_1\cup C_2|\geq9\).
The eligible next vertices lie in its complement within the
ten-element set \(N(v_3)\), so there is at most one.

Every induced five-vertex path \((v_0,\ldots,v_4)\) has a
unique ordinary-hexagon completion. Its alternating triple
\(T=\{v_0,v_2,v_4\}\) is independent, and \(v_1,v_3\)
have exactly two neighbors in it. Thus all five vertices lie
in \(P(T)\). In that grid, \(v_1,v_3\) are nonadjacent,
lie outside the parallel line \(T\), and have different
missing neighbors on \(T\). They lie on the same other
parallel line. Its third point is the unique closing vertex,
adjacent to \(v_0,v_4\) and nonadjacent to \(v_1,v_2,v_3\).
Any other closing point would also lie in \(P(T)\), by its
two neighbors in \(T\), so this proves uniqueness in the
whole graph.

Each ordinary hexagon has twelve ordered four-vertex subpaths.
No such subpath occurs in two different hexagons: the at-most-one
next-vertex assertion gives their same fifth vertex, and the
preceding argument then gives the same closing vertex.
The \(720\cdot12=8640\) subpaths already exhaust all four-vertex
paths. Thus every one extends uniquely, and the five-vertex
count is also \(8640\). The containing grid is unique because
the contained alternating triad determines it.
There is no induced six-vertex path: its last vertex would be
the unique extension of the suffix \((v_1,v_2,v_3,v_4)\),
which is the closing vertex just constructed and is adjacent to
\(v_0\), a forbidden chord.

Finally, restriction to four consecutive labeled vertices is
bijective by the two unique extensions. Any induced embedding
of the specified abstract hexagon extends uniquely to its
containing abstract grid by the opposite-pair construction in
Theorem~\ref{thm:cubic-ordinary-hexagon-inverse}.
This proves both asserted restriction bijections.
\end{proof}

\paragraph{Abstract automorphisms and the ambient kernel.}
The stabilizer of an ordinary hexagon in the full graph group
has order \(51840/720=72\). Its unique grid and the unique
three-grid partition containing that grid are preserved. For
\(H=(A\setminus\{a_0\})\times B\), the chosen complementary
row also distinguishes the two coordinate families, so this
stabilizer is precisely
\[
 \operatorname{Sym}(A\setminus\{a_0\})
 \times\operatorname{Sym}(B)\times\operatorname{Sym}(C).
\]
Its restriction to the hexagon is
\(S_2\times S_3\cong D_{12}\), where \(D_{12}\) denotes
the dihedral group of order twelve. The pointwise kernel is
\(\operatorname{Sym}(C)\cong S_3\). Thus an abstract hexagon
automorphism has a unique extension to its containing grid,
but it has six extensions to the ambient twenty-seven-point
graph. This distinction is necessary when an orbit count uses
an ambient stabilizer rather than the automorphism group of the
six-point induced subgraph.

\paragraph{Which mark does the product count?}
\label{hexagon:pinning}
On cote~69 the calculation for a pointed, oriented hexagon ends
with two successive factors of one
\citep[scan~87]{GrothCote69}. They are the unique continuation
and the unique closing vertex just proved. A starting vertex
and a direction give an ordered run of four vertices, and the run
recovers both choices. This explains the convention used in
\citep[K74-01]{IVSA04Marks} and
the reading by Claude Opus~5.5 of p.~66.
Cote~74, scan~67 ends the corresponding product with a factor
of two. The prose mentions a marked grid, the chain of symbols a
marked bitriad \citep[K74-03, scan~67 and R67a--b]{IVK74Orbits}.
For the resulting ambiguity see
\citep[claim~1631, question~69]{IVPointStudies}. An
ordered induced four-vertex path, an oriented edge on its completed
hexagon, and an induced embedding of a fixed labeled hexagon each
give the count \(8640\). Adding one independent two-valued mark
gives \(17280\). The arithmetic value of the source product
\(27\cdot10\cdot8\cdot4\cdot1\cdot2\) is the latter number,
but the displayed passage does not determine what that additional
binary marking is. For unmarked induced hexagons the
twelve embeddings per image give \(8640/12=720\).
Equivalently, on scan~87 the indices are \(|W|/6\) for the pointed,
oriented cycles and \(|W|/72\) for the images. Neither counts
\(2^6\cdot3\cdot5=960\). None of these ordinary
vertex-hexagon counts refers to the \(120\) linked cycles of
triads.

\section{Source comparison for ordinary hexagons}
\label{sec:cubic-ordinary-hexagon-source-comparison}

\paragraph{The inverse selects four neighbors.}
\label{sf:ordinary-hexagon-inverse-predicate}
The retained construction at the end of scan~64 deletes a triad
from its unique grid. The first sentence on scan~65 proposes the
outside points adjacent to at least one hexagon vertex as the
inverse, followed by the assertion that such a point then has
exactly four neighbors. The complete outside distribution in
Theorem~\ref{thm:cubic-ordinary-hexagon-inverse} gives eighteen
points with at least one neighbor: nine with two, six with three,
and three with four. The inverse is the last three points,
selected by exactly four neighbors, equivalently at least four.
The alternative common-nonneighbor construction on that page
survives: it is the ordinary-hexagon map composed with opposition.
The four rows \(6,9,6,3\) in the source's later distribution
relative to a triad are also correct, with the indicated roles
of the opposed triad and the two hexagons
\cite[scans~64--65]{GrothCote74}.

\paragraph{The point belonging to an opposite pair.}
\label{sf:ordinary-hexagon-opposite-pair}
Scan~74 gives the unique containing grid and identifies its
complementary triad with the three opposite vertex pairs.
For the pair \(\{a,a'\}\), the corresponding point \(a''\)
is nonadjacent to \(a,a'\) and adjacent to
\(b,b',c,c'\). The first word before \emph{li\'e} in the
manuscript is overwritten or uncertain, and a later insertion
is also difficult to read. The mathematical condition does not depend
on choosing one paleographic reading: any affirmative adjacency
to \(a,a'\) is incompatible with the stated four-neighbor
point. The two opposite edges avoiding that pair have the same
third triangle vertex, as the source observes and the coordinate
proof establishes. The grid complement and the opposite-edge
construction therefore remain valid
\cite[scan~74]{GrothCote74}.

\paragraph{A count requires explicit marking data.}
\label{sf:ordinary-hexagon-unmarked-count}
The product \(27\cdot10\cdot8\cdot4\cdot1\cdot2\)
on scan~67 is \(17280\). It is compatible with a specified
extra binary choice after an ordinary labeled hexagon, but the
passage does not give enough data to identify that choice.
For instance, a vertex, a cyclic orientation and a chosen
bipartition class provide a precise twenty-four-fold marking.
An embedding of a fixed labeled six-cycle has only twelve
markings per image and hence gives \(8640\).
For ordinary images the division by twelve gives \(720\),
which differs from the displayed \(2^6\cdot3\cdot5=960\).
The larger marked count depends on a choice of marking that the
passage leaves unspecified
\cite[scan~67]{GrothCote74}.

The ratio \(12/72\) on scan~67 converts the number of hexagon
images to the number of grids, in that direction. Restriction
from a fixed grid to a fixed hexagon in it gives a bijection
on embeddings (Theorem~\ref{thm:cubic-ordinary-hexagon-counts}).
Dividing their common cardinality by \(72\) gives \(120\) grids,
and dividing by \(12\) gives \(720\) hexagons. Each grid
contains six ordinary hexagons, each in a unique grid.
The abstract hexagon automorphism order twelve and its ambient
stabilizer order seventy-two must be kept separate. The
corrected source products \(27\cdot16\cdot10=6\cdot720\)
and \(45\cdot16=720\), for ordered triads and grids with an
ordinary triangle respectively, agree with
Theorem~\ref{thm:cubic-ordinary-hexagon-counts}.

\paragraph{The completion arrows have a specified domain.}
The theorem gives actual restriction bijections between ordered
four-vertex induced paths, induced embeddings of a fixed ordinary
hexagon, and embeddings of a fixed grid with a specified hexagon.
These prove a precise version of the source's completion
observations. They do not assign a new definition to every
\(A_k\) or \(P_6\) in the abbreviated diagram on scan~67.
In particular, an induced path on six vertices does not exist
in this graph; the unique sixth vertex closes a cycle. Finally,
the ordinary six-point cycles in these assertions are distinct
from the \(120\) cycles whose vertices are triads, also recalled
at the foot of scan~74
\cite[scans~67 and~74]{GrothCote74}.
\chapter{Polygons on five labels and their polyhedral symmetries}
\label{ch:pentagon-icosahedron-naturality}

\paragraph{Which twelve pentagons?}
\label{par:pentagon-polyhedron-source-claim}
On a five-element set \(E\) there are twelve cyclic listings up
to rotation and reversal. Can we use them as the twelve faces
of a dodecahedron, so that a change of names merely relabels
the solid? This is the naturality question raised by
Grothendieck's construction \citep[scans~42 and~45]{GrothCote74}.
For the reading of the count \(P_0=12\) see also
\citet[scans~42 and~44--45]{IVK74Reading}.

Write \(\mathcal P(E)\) for these undirected Hamiltonian cycles.
The proposed adjacency of faces would give an icosahedral graph
on \(\mathcal P(E)\) invariant under \(\mathfrak S(E)\).
Neither invariant graph of the required valency works.
A different choice does give the solid. Retain the direction
of a cycle and fix its parity. We shall recover the flags
from these data and see how changing the parity exchanges
two coverings of the Petersen graph.

The replacement using directed cycles of one parity has a known
polyhedral context. Tarnai and Lengyel give the two parity classes
of face cycles and credit the observation to Makai
\cite[Section~3, pp.~104--105]{TarnaiLengyel2018Truncated};
Makai and Tarnai describe same-parity face cycles and opposite-face
reversal in their author version
\cite[author version, Section~2, property~P2, p.~9]{MakaiTarnai2021Dodecahedral}.
We first determine which graphs the twelve unoriented polygons
can carry. To compare the directed-edge test with the geometry
of the colored faces, see \S\ref{pent:adjacency}.

\section{The obstruction on the twelve unoriented polygons}

Let \(p^*\) be the polygon whose edges are the complement of the
five edges of \(p\) in the complete graph on \(E\). On
\(E=\mathbb Z/5\), a cycle with successive steps one becomes
the cycle with successive steps two. Thus \(p^*\) is again a
five-cycle. This pentagram operation is a natural fixed-point-free
involution.

\begin{proposition}[All invariant graphs of valency five]
\label{prop:pentagon-natural-icosahedron-obstruction}
The set \(\mathcal P(E)\) of unoriented cyclic orders on a
five-element set has twelve elements. The alternating group
\(\operatorname{Alt}(E)\) has two orbits of six elements,
interchanged by \(p\mapsto p^*\).
The only \(\mathfrak S(E)\)-invariant simple graphs of valency
five on \(\mathcal P(E)\) are
\[
 2K_6,\qquad K_{6,6}\setminus M,
\]
where the two parts are the alternating orbits and \(M\) is
the perfect matching \(M=\{\{p,p^*\}:p\in\mathcal P(E)\}\).
Neither graph is icosahedral. Consequently there is no construction
natural under all bijections of \(E\) of a dodecahedron whose
faces are these twelve polygons with their specified relabeling
action, nor of its dual icosahedron on the same twelve objects.
\end{proposition}

\begin{proof}
The count is \(5!/(5\cdot2)=12\). The stabilizer of one polygon
is its dihedral group of order ten: the image of one vertex has five
choices and the image of its next neighbor has two, after which the
whole cycle is determined. Every element of this stabilizer is even.
Its rotations are powers of a five-cycle, and each reflection fixes
one vertex and exchanges two disjoint pairs. Hence each alternating
orbit has size \(60/10=6\).

The parity class of a cyclic listing is well-defined: rotation of
five entries is even, and reversal of five entries is also even.
The two alternating orbits are exactly the two such classes.
Their unordered pair is intrinsic, even though naming either class
requires an orientation of \(E\). The relabeling
\(i\mapsto2i\) on \(\mathbb Z/5\) is a four-cycle on the
nonzero elements and fixes zero. It is odd and carries
\((0,1,2,3,4)\) to its pentagram. Thus the involution matches
the two classes.

Fix \(p=(0,1,2,3,4)\), with dihedral stabilizer \(D\).
Its cyclic subgroup of translations has order five. A polygon fixed
by a nonidentity translation is fixed by all translations. Its five
edges must be one of the two orbits of translations on the ten
unordered pairs of labels: differences \(\pm1\) or differences
\(\pm2\). Therefore the only fixed polygons are \(p,p^*\).
Every other translation orbit has five elements. Each alternating
class contains one of these fixed polygons and five remaining
polygons, so these two sets of five are the other two orbits.
The full stabilizer \(D\) contains the translations and is even;
it cannot merge the two classes. Its suborbit sizes are exactly
\[
 1,\quad1,\quad5,\quad5.
\]

The neighbors of \(p\) in an invariant simple graph form a union
of the suborbits off \(p\), of sizes \(1,5,5\).
Valency five forces precisely one five-element suborbit. Choosing
the other polygons of the same parity gives \(2K_6\).
Choosing the opposite-parity polygons except \(p^*\) gives
\(K_{6,6}\setminus M\). Transitivity of \(\mathfrak S(E)\)
determines the same rule at every vertex, and both rules are
symmetric. The first graph is disconnected; the second is bipartite
and has no triangle. An icosahedral graph is connected and has
triangular faces. A dodecahedral face-incidence structure would
give the forbidden icosahedral graph by duality.
\end{proof}

Choosing an orientation of \(E\) while keeping all twelve
unoriented polygons does not repair this obstruction. The stabilizer
of a vertex in the alternating action is still \(D\), with the
same suborbits. On either six-element orbit, valency five again
forces its own five other vertices or the five nonpartners in the
opposite orbit. Symmetry of adjacency forces the same choice on
both classes. Thus the same two graphs are the only possibilities.

\section{A functor on directed cyclic orders}

An \emph{orientation} \(\omega\) of a five-element set is one
of the two classes of linear listings modulo even permutations.
A directed cyclic order is a listing modulo cyclic rotation, with
its direction retained. There are twenty-four directed cyclic
orders. Since a rotation of five entries is even, each has a
well-defined orientation class. Let \(\mathcal Q_\omega(E)\)
be the twelve orders compatible with \(\omega\), and let
\(A(q)\subset E\times E\) be the five directed successor
edges of \(q\).

\begin{theorem}[The directed-cycle icosahedron]
\label{thm:directed-pentagon-icosahedron}
For an oriented five-element set \((E,\omega)\), the relation
\[
 q\sim q'\quad\Longleftrightarrow\quad
 q\ne q'\ \text{ and }\ |A(q)\cap A(q')|=2
\]
on the twelve compatible directed cyclic orders
\(\mathcal Q_\omega(E)\) is an icosahedral graph.
Reversal of the directed cycle is its antipodal involution.
The combinatorial dual is a dodecahedron whose twelve faces are
indexed by \(\mathcal Q_\omega(E)\).

Every bijection carrying \(\omega\) to a target orientation
induces the corresponding graph and face-incidence isomorphisms.
Without choosing \(\omega\), the twenty-four directed orders
give a natural unordered pair of icosahedra, one for each orientation
class. Forgetting direction maps either twelve-vertex component
two-to-one onto one six-element class of \(\mathcal P(E)\);
it does not identify that component with the original twelve
unoriented polygons.
\end{theorem}

\begin{proof}
Choose an orientation-compatible identification
\(E=\mathbb Z/5\), and set
\[
 N=(0,1,2,3,4),\qquad S=N^{-1},\qquad
 U_0=(0,1,3,4,2).
\]
Here inverse means reversal of direction. Let
\(r(j)=j+1\), \(U_i=r^iU_0\), and \(V_i=U_i^{-1}\),
with indices modulo five. Written starting at zero, the \(U_i\)
are
\[
\begin{array}{c|c}
 i&U_i\\\hline
 0&(0,1,3,4,2)\\
 1&(0,3,1,2,4)\\
 2&(0,1,4,2,3)\\
 3&(0,3,4,1,2)\\
 4&(0,2,3,1,4).
\end{array}
\]
The twelve orders \(N,S,U_i,V_i\) are distinct and have the
chosen parity, so exhaust \(\mathcal Q_\omega(E)\).
Comparing their directed successor edges gives the complete neighbor
lists, writing \(\mathcal N\) for the neighbor set,
\[
\begin{aligned}
 \mathcal N(N)&=\{U_i:i\in\mathbb Z/5\},\\
 \mathcal N(S)&=\{V_i:i\in\mathbb Z/5\},\\
 \mathcal N(U_i)&=\{N,U_{i-2},U_{i+2},V_{i-1},V_{i+1}\},\\
 \mathcal N(V_i)&=\{S,V_{i-2},V_{i+2},U_{i-1},U_{i+1}\}.
\end{aligned}
\]
For example, comparison with \(N\) gives five neighbors \(U_i\);
comparison with \(U_0\) gives exactly
\(N,U_2,U_3,V_1,V_4\). Translation of all labels and reversal
supply the remaining rows, so the lists contain no omitted edges.

Reindex by
\(\widetilde U_j=U_{2j}\) and
\(\widetilde V_j=V_{2j+1}\). Each family is now an ordinary
five-cycle, and the cross edges join \(\widetilde U_j\) to
\(\widetilde V_j,\widetilde V_{j-1}\). The pole \(N\)
joins all upper-ring vertices and \(S\) joins all lower-ring
vertices. Thus there are two pentagonal caps joined by the
triangulated belt. Explicitly the twenty triangles are
\[
\begin{aligned}
 &\{N,U_i,U_{i+2}\},\qquad \{S,V_i,V_{i+2}\},\\
 &\{U_i,U_{i+2},V_{i+1}\},\qquad
   \{U_i,V_{i-1},V_{i+1}\}\quad(i\in\mathbb Z/5).
\end{aligned}
\]
The caps are disks and the belt is an annulus, giving the usual
icosahedral sphere with twelve vertices, thirty edges and twenty
triangular faces. Its dual has twelve pentagonal faces. The same
lists show that \(S\) is the unique vertex at distance three
from \(N\), and \(V_i\) is the unique vertex at distance
three from \(U_i\). These are precisely the reversed cycles.

The adjacency rule uses only the directed edge sets, so every
bijection carrying one specified orientation to another preserves
it. Bijections compose exactly as their relabelings on cycles;
identities act identically. This proves functoriality on the
groupoid of oriented five-element sets and orientation-preserving
bijections. For a bare five-element set, equality of the orientation
classes of two directed orders is intrinsic. Requiring that equality
and two common directed edges gives the two components just described;
odd relabelings exchange them.
Finally reversal is even on five entries. Its two-element orbits
within one component are exactly the six underlying unoriented
polygons of that parity class.
\end{proof}

\paragraph{The automorphism map and its scope.}
\label{par:directed-pentagon-automorphisms}
The full symmetry group is the familiar
\(A_5\times C_2\)
\cite[author version, Section~1, pp.~5--7]{MakaiTarnai2021Dodecahedral}.
It can also be verified directly here. Even relabelings act
faithfully: a permutation fixing every directed order centralizes
two five-cycles generating distinct cyclic subgroups. The centralizer
of a five-cycle consists of its powers, because the image of one
label determines a commuting permutation on all five labels.
The two distinct order-five subgroups have trivial intersection.
Reversal commutes with all relabelings and is nontrivial. It is not
an even relabeling: such an element would be central in the faithful
alternating action, whereas commuting with those two five-cycles
already forces the identity. Hence these automorphisms form
\(\operatorname{Alt}(E)\times C_2\), of order \(120\).

For the reverse bound, an automorphism has twelve choices for the
image of a pole. Its induced action on that pole's five neighbors
has at most ten choices, since they form a five-cycle. If it fixes
the pole and its neighbors pointwise, it fixes the unique vertex at
distance three and every lower-ring vertex, each determined by its
distinct pair of upper neighbors. It is the identity. Thus there
are at most \(12\cdot10=120\) automorphisms.
The object construction therefore has the faithful automorphism map
\[
 \operatorname{Alt}(E)\hookrightarrow
 \operatorname{Alt}(E)\times C_2
\]
with index-two image. It is a functor on the stated groupoid, not an
equivalence with a groupoid allowing every graph automorphism.
No metric embedding or preferred placement of a polyhedron is part
of this combinatorial construction.

\section{From the twelve polygons to the six antipodal pairs}
\label{sec:pentagon-icosahedron-source-comparison}

\paragraph{The count in cote~74.}\label{sf:pentagon-twelve-naturality}
The lines at the foot of scan~42 run upside down relative
to the accounts above them. Grothendieck announces the
dodecahedron and its dual, then breaks off at the start of the
construction. On scan~45 he gives \(P_0=12\) with the two
pentagon arrangements and leaves the expression \(4!=\)
unfinished \citep[scans~42 and~45]{GrothCote74}.
The count fits \(4!/2\) after reversal is factored out.
Proposition~\ref{prop:pentagon-natural-icosahedron-obstruction}
shows exactly what this interpretation permits. With all
twelve polygons retained, even the alternating group leaves
only a disconnected graph or a bipartite graph of valency five.

\paragraph{Two different uses of direction.}\label{sf:pentagon-directed-parity-repair}
Cote~86 takes the five labels from the icosahedron itself
\citep[scans~19--28]{GrothCote86}. They acquire a parity,
and the six unoriented pentagons of that parity describe the
antipodal quotient. Reading each in both directions recovers
the twelve vertices. The choice of orientation of the five
letters persists when the direction of the reading is reversed.
It is this distinction that lets us compare the two accounts
without attributing to the unfinished lines on scan~42 a choice
of incidence rule.
\section{Flags of the hemi-icosahedron and their lifts}
\label{pent:flags}

The six pentagons of one parity do have a geometric meaning.
They are the six vertices of the icosahedron modulo antipodes,
Grothendieck's \emph{icosaèdre gauche}. His question on sheet~30
is how to recover all the incidences upstairs
\citep[scans~27--33, sheets~26--32]{GrothCote86}.
For the two lists of generators see also
\citet[scans~31--33]{IVK86Reading}.
We use the numbering of a flag in
\citep[Theorem~67.2 and the following remark, pp.~345--346]{Hua2026}.
The partitions in that theorem describe the edges downstairs.
To lift an edge we shall need to see the square in that partition.
It has three different pairs of opposite segments. Which of the
three gives the incident faces?

\subsection{The five letters around a vertex}
\label{pent:words}

Put \(E=\mathcal T\), the five matchings of
\S\ref{rf:sec-five-matchings}, with their orientation \(\omega\).
For a flag consisting of a vertex \(s\), an edge \(st\) and a face
\(stu\), read the colors of the edges out of \(s\), starting with
\(st\) and moving \emph{away} from \(su\) around the link.
Denote the word by \(\nu(s,t,u)=abcde\). Thus \(e\) is the
color of \(su\). In this section \(ab\) denotes an unordered pair
when used as a set, and \((abcde)\) denotes the directed cycle.

Changing the vertex, edge or face alone acts respectively by
\begin{equation}\label{pent:switches}
 s_0(abcde)=adebc,\qquad
 s_1(abcde)=edcba,\qquad
 s_2(abcde)=aedcb .
\end{equation}
The last two rules follow by reading the same link. For the first,
take \((s,t,u)=(O,P_0,P_4)\) as on
p.~\pageref{rf:par-trihedra}. The link at \(P_0\) read from \(O\)
away from \(P_4\) is \(O,P_1,Q_3,Q_2,P_4\).
The edges to these five vertices have colors \(a,d,e,b,c\)
by the five rotations of the matching through \(OP_0\).
Every flag is an image of this one under a symmetry and the
matchings are intrinsic. This proves \eqref{pent:switches} everywhere.

The three permutations of places generate the alternating group.
Indeed \(s_0,s_2\) generate a four-group and \(s_0s_1,s_1s_2\)
have orders three and five. The order of the subgroup is therefore
divisible by \(60\). It acts simply transitively on the \(60\)
compatible words. Antipodes have the same colors, so each word
comes from exactly one pair of opposite flags.

\paragraph{Reading toward the third vertex.}\label{pent:other}
The inverse prescription on scan~31 puts
\(\tau=a,\ \Omega=bd\), with positions numbered from zero there.
The generators on scan~32 use the other reading of the link.
For the comparison see the reading notes
\citep[scans~30--33]{IVDirections86} and the conjugation in
\citep[Theorem~67.2(4)--(5)]{Hua2026}.
Starting toward \(u\) replaces \(\nu\) by \(s_2\nu\).
The vertex and face switches stay the same, whereas
\(s'_1=s_2s_1s_2\) gives \(baedc\). In these coordinates the
pair for the original face is in positions three and five
(counting from one), hence \(ce\) for the word \(abcde\).
Acting on that word from right to left gives
\[
  s'_1 s_0:\ dacbe,\qquad s_2s'_1:\ bcdea,\qquad
  s_0s_2:\ acbed,\qquad s_0s'_1:\ bdcae .
\]
Thus the last output on scan~33 is the commuting product \(s_0s_2\)
of order two. Keeping the indicated factors \(s_0s'_1\) gives
the fourth output above, of order three.

\subsection{The marked square}
\label{pent:square}

Return to the reading away from \(u\).
Write \([abcde]\) for the pentagon without a direction. The three projections of a word in Theorem~67.2 are
\[
 \pi=[abcde],\qquad A=a\mid bc\mid de,\qquad
 \Phi=\{a,c,e\}=E\setminus\Omega,\qquad \Omega=bd .
\]
Here \(A\) is a partition with singleton \(a\).
Indeed, the two switches leaving a cell fixed preserve the
indicated projection. On words they generate groups of orders
\(10,4,6\), respectively. The pentagon has ten readings, the
partition has eight readings of which four are compatible, and
\(\Phi\) has twelve of which six are compatible. In the last two
counts, interchanging the letters in one pair or two of the three
letters reverses parity. Thus each fiber is precisely one orbit.
This gives the \(6,15,10\) cells.

Recover Grothendieck's triple \((\tau,\gamma,\alpha)\) by setting
\(\tau=a\) and drawing the square \(\gamma\) on the other four
letters with the following three matchings.
\begin{equation}\label{pent:opposites}
 \underbrace{\{bc,de\}}_{\Delta\ \text{diagonals}},\qquad
 \underbrace{\{be,cd\}}_{\alpha\ \text{marked sides}},\qquad
 \underbrace{\{bd,ce\}}_{\beta\ \text{remaining sides}} .
\end{equation}
The two neighbors of \(a\) in \(\pi\) form one member of
\(\alpha\). This is the prescription in (a) on scan~29.
For fixed \(a,\Delta\), the compatible readings permute the two
blocks and reverse both pairs together. They preserve \(\alpha\).
Reversing just one pair interchanges \(\alpha,\beta\).
Thus the orientation selects one of the two marks. Conversely,
given \(a,\beta\), the two choices of diagonal pair are exchanged
by transposing the ends of one member of \(\beta\). Exactly one
choice gives \(\beta\) for the given parity.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[shift={(-3.55,0)}]
\foreach \x/\i in {a/0,b/1,c/2,d/3,e/4}{
 \coordinate (\x) at ({90-72*\i}:1.38);}
\draw (a)--(b)--(c)--(d)--(e)--cycle;
\draw[very thick,blue!60!black] (b)--(d);
\draw[thick,dashed] (c)--(e);
\foreach \x in {a,b,c,d,e}{\node[fill=white,inner sep=2pt] at (\x) {\(\x\)};}
\node at (0,-1.69) {\(\pi,\quad \tau=a\)};
\end{scope}
\begin{scope}[shift={(.02,0)}]
\coordinate (b) at (-1,1);\coordinate (d) at (1,1);
\coordinate (c) at (1,-1);\coordinate (e) at (-1,-1);
\draw[black!60] (b)--(c) (d)--(e);
\draw[double] (b)--(e) (d)--(c);
\draw[very thick,blue!60!black] (b)--(d);
\draw[thick,dashed] (c)--(e);
\foreach \x in {b,c,d,e}{\node[fill=white,inner sep=2pt] at (\x) {\(\x\)};}
\node at (0,1.26) {\(\Omega\)};
\node at (0,-1.69) {\(\gamma,\quad\alpha=\{be,cd\}\)};
\end{scope}
\begin{scope}[shift={(3.59,0)}]
\node (fl) at (0,1.19) {\(abcde\)};
\node (sf) at (0,.25) {\((\pi,bd)\)};
\node (sv) at (-.93,-.9) {\(\pi\)};
\node (fac) at (.93,-.9) {\(ace\)};
\draw[->] (fl)--(sf);\draw[->] (sf)--(sv);\draw[->] (sf)--(fac);
\node at (0,-1.69) {forgetting the edge};
\end{scope}
\end{tikzpicture}
\caption{A diagonal of the pentagon becomes a side of the square.
The solid blue and dashed segments give the two incident faces
by complementation. The double sides form the mark.
At right the two maps from a vertex--face pair retain the vertex
and the face, respectively. See \eqref{pent:opposites} and
\citet[scans~29--31]{GrothCote86}.}
\label{pent:diagram}
\end{figure}

\paragraph{Which side contains the face pair?}\label{pent:reading}
At the end of (b) on scan~29 a heavily revised line appears to put
\(\Omega\) and its opposite in \(\alpha\).
In (d) on scan~30 the mark is explicitly the pair \emph{excluding}
\(\Omega\). The formula \(bd\) on scan~31 and (a) give (d)
directly. We use \(\beta\) for the pair containing \(\Omega\),
without deciding the compressed word on scan~30. In (b) the
condition on the two opposite sides then means
\(\beta=\{\Omega,\Phi\setminus\{a\}\}\). This fixes the
incidence convention even where the lettering is uncertain.

\paragraph{The square at a boundary crossing.}
\label{pent:boundary-square}
In the boundary of the moduli space of five ordered points
the same edge has a second square. In Montpellier~147 its
diagonals name the two components at a crossing
\citep[scans~66--67]{IVGroth147}. For the conversion see
\citep[Chapter~17, ``Which square names a crossing?'']{IVMarche17}
and the question in \citep[N067-02]{IVRead147}.
Write \(D_{ij}\) for the boundary component where \(i,j\)
lie on one side of the separating node and the other three
marks on the other. The two faces at \(a\mid bc\mid de\)
have triples \(ace\) and \(abd\). Indeed, changing the face
takes \(abcde\) to \(aedcb\). Their complementary pairs
therefore give
\[
       D_{bd}\cap D_{ce}.
\]
Thus the diagonals on scan~67 are the two \(\beta\)-sides in
Figure~\ref{pent:diagram}. Using the diagonals \(\Delta\) of
that figure instead would give a different crossing.

Here is the colour test in the margin of scan~67. Label the
edge joining two disjoint pairs by the one unused letter.
At \(bd\) the colours are \(a,c,e\), and at \(ce\) they are
\(a,b,d\). Delete the common colour \(a\). The two remaining
pairs are \(ce\) and \(bd\) again. This rule commutes with
every relabelling. An odd relabelling also exchanges the two
choices of parity.

\begin{proposition}[The three sets of incident pairs]\label{pent:pairs}
A vertex and edge amount to a pentagon with a marked letter.
An edge and face amount to a pointed triple. A vertex and face
amount to a pentagon with a marked diagonal. Each set has
\(30\) elements. A full flag is a triple \((\pi,a,\Omega)\)
in which \(\Omega\) is a diagonal of \(\pi\), \(a\notin\Omega\),
and \(a\) is adjacent to just one end of~\(\Omega\).
\end{proposition}
\begin{proof}
For \((\pi,a)\) start at \(a\) in either direction and use
\eqref{pent:opposites}. Reversal preserves the partition.
For \((\Phi,a)\) with \(a\in\Phi\), take the ordered pair of
disjoint pairs \(E\setminus\Phi,\Phi\setminus\{a\}\).
The unordered pair they form is \(\beta\), which recovers
the edge by the parity test. For \((\pi,\Omega)\) a marked
diagonal, the complementary triple contains a unique side of
\(\pi\), here \(ae\). Thus a marked side works equally well.
The common neighbor \(c\) of \(b,d\) is another
equivalent marking.

For a fixed diagonal the two ends of that complementary side
are precisely the two possible \(a\)'s. Start the word there
and take as \(b\) the unique neighbor in \(\Omega\).
The other end must be \(d\), since \(bc\) is a side and \(e\)
is adjacent to \(a\). This is the inverse on scan~31.
Forgetting \(a\), forgetting \(\Omega\), or retaining
\((E\setminus\Omega,a)\) gives the three projections above.
Each has two preimages. In particular these maps commute with
the projections to the individual cells in Figure~\ref{pent:diagram}.
\end{proof}

The dual graph downstairs is therefore the Petersen graph,
with the ten pairs as vertices and disjointness as adjacency.
For the same labeling in algebraic geometry see
\citet[pp.~2--3, Fig.~8]{IVDolgachevPetersen}.
Number the letters from one through five. On the blowup of
four points in general position in the plane,
label the exceptional curves \(i5\), and the strict transform
of the line through points \(i,j\) by the complement of \(ij\)
in the first four indices. The exceptional curve \(i5\) meets
the transforms of exactly the three lines through \(i\).
Two of the lines still meet after blowing up exactly when
their original pairs are disjoint. Thus this correspondence
preserves the graph. The pentagonal faces on the graph involve
the further choice of \(\omega\).

\subsection{The orientation double cover}
\label{pent:cover}

For a square, choosing a pair of opposite sides and orienting
its circuit are different operations. A reflection in a diagonal
reverses the circuit and exchanges the two side pairs. A quarter
turn preserves the circuit and exchanges the pairs. More precisely,
the sign of the permutation on the four vertices is the sign on
the two side pairs. The sign on directions is the product of the
signs on the diagonals and on the side pairs. This follows on the
two generators just given. Compare the calculation of
\citet[E.006]{IVSA20partE}. It is the \emph{circuit} we must
orient for the edge upstairs.

\begin{theorem}[The three lifted projections]\label{pent:lift}
Give a compatible word \(w=abcde\) a sign
\(\epsilon\in\{1,-1\}\). A flag change \(i\) takes it to
\((s_iw,-\epsilon)\). Its vertex, edge and face upstairs are
respectively the directed cycles
\begin{equation}\label{pent:cycles}
        (abcde)^\epsilon,\qquad
        (bdce)^\epsilon,\qquad
        (ace)^\epsilon .
\end{equation}
All \(12\) compatible directed pentagons, all \(30\) directed
squares on four of the letters and all \(20\) directed triangles
on three letters occur. Two such cells of different ranks are
incident exactly when they occur in one row \eqref{pent:cycles}.
Reversing the three directions together is antipodism.
\end{theorem}

\begin{proof}
Subdivide each face by its flags. Give a little triangle the local
orientation of its vertices in increasing order of rank, multiplied
by \(\epsilon\). Across a common side the two rank orders induce
the same order on that side. The two signs must therefore be
opposite. This constructs the orientation cover. On the sphere a
choice of orientation gives precisely these signs, and opposite
flags have opposite signs because antipodism reverses orientation.
The two lifts of each word are thereby identified with the two
flags of the sphere over it.

The switches to be factored out at a fixed vertex are
\(s_1,s_2\). Both reverse the pentagon. At a fixed edge,
\(s_0,s_2\) turn \(bdce\) into \(dbec,ecdb\), both readings
of the inverse square. At a fixed face \(s_0,s_1\) turn
\(ace\) into \(aec,eca\). Thus the sign change makes each
cycle constant on the required flags. Forgetting the
directions recovers \(\pi,\gamma,\Phi\), respectively.
Since both signs occur, the fibers are exactly the flags of
one lifted cell in each case.

For any incident pair downstairs there are two words, interchanged
by the switch of the missing rank. That switch reverses both
unsigned readings in \eqref{pent:cycles}. Once one of the two
cells is lifted, choose the sign giving it in either word. This
determines the same lift of the other cell in both words.
This rule specifies every pair projection and its two endpoint
maps. For three pairwise incident cells the flag downstairs is
unique, and the sign fixed by one of the three also gives the
other two. This proves the incidence assertion.
\end{proof}

There is an inverse at the level of oriented objects. On the
sphere constructed from signed words, take the indicated signs
as the orientation of its little triangles. Color the edge in
\eqref{pent:cycles} by \(a\). This is independent of the flag on
the edge by \(s_0,s_2\). It recovers exactly the five matchings
of Chapter~\ref{ch:regular}. Indeed, choose any geometric
icosahedron with its five matchings and transport them to \(E\)
by a compatible labeling. The geometric flag construction in the
proof sends each edge to one with the same color. Its inverse
therefore identifies the intrinsic triples of directions with the
letters, independently of that auxiliary labeling. The orientation
of the five letters is the prescribed one by their readings at a
vertex. All maps commute with relabeling. Hence the groupoid of
oriented icosahedra with orientation-preserving isomorphisms is
equivalent to that of oriented five-element sets. Forgetting the
orientation of the sphere retains the extra automorphism reversing
all three cycles, as on p.~\pageref{par:directed-pentagon-automorphisms}.

\subsection{Which pentagons are neighbors?}\label{pent:adjacency}

With the pentagons read as in \eqref{pent:cycles}, the neighbor
across the edge of color \(a\) is
\[
             q=(abcde),\qquad r=(adebc)^{-1}=(acbed).
\]
The two common sides \(bc,de\) are traversed in \emph{opposite}
directions. Rotating the starting letter gives five distinct
neighbors. By Theorem~\ref{thm:directed-pentagon-icosahedron}
these exhaust the solutions of \(|A(q)\cap A(r^{-1})|=2\).
They are the five vertices at distance two in that theorem's
graph, as the two rings there show. On the same set of twelve
cycles the two rules are complementary in the sense of
\citet[scan~56]{GrothCote83}.

\begin{corollary}\label{pent:step}
Taking the square of the successor permutation identifies the
lifted graph for \(\omega\) with the common-directed-edge graph
for the opposite orientation of \(E\). Applying the operation
twice gives the antipode.
\end{corollary}
\begin{proof}
Indeed \(q^2=(acebd)\) and \(r^2=(abdce)\) have the two common
directed edges \(bd,ce\). The step two is odd on positions as
in Proposition~\ref{prop:pentagon-natural-icosahedron-obstruction}.
It commutes with relabeling, and its square is the step four,
or reversal. The two graphs are both of valency five.
\end{proof}

This also explains the coloring of the dual dodecahedron.
Give the vertex dual to a signed face the color \(b\) for sign
\(1\) and \(d\) for sign \(-1\). Each of \(s_0,s_1\)
interchanges these letters and changes the sign, so this is a
function of the lifted face alone. Around \(q\) use the five
positive flags obtained by rotating the word. The colors are
\(b,c,d,e,a\) in order. Across the edge of color \(a\)
the common vertices have colors \(b,c\), read as \(c,b\)
on the neighboring face. The same geometric edge carries the other common pair \(d,e\)
if one interchanges the choices \(b,d\) throughout.
Opposite faces have inverse orders. This gives the parity and
reversal mechanism of \citet[\S2, property P2, p.~9 of the
author version]{MakaiTarnai2021Dodecahedral} and
\citet[\S3, pp.~104--105]{TarnaiLengyel2018Truncated}.
In particular the common-directed-edge test is a test in the
\emph{step-two} coordinates.

\paragraph{The six-point description.}\label{pent:six}
The step two also has a meaning before coloring. Let \(X\) be
the six antipodal classes. Choose \(x\) in \(X\) and write its
link \(c_0,\ldots,c_4\). The faces are
\[
       xc_ic_{i+1},\qquad c_ic_{i+1}c_{i+3}
       \qquad (i\bmod 5)
\]
by Example~\ref{tri:ex-hemi}. Replacing the link by its star
interchanges faces and nonfaces. These are the two classes
of triples of \citet[\S\S1.1--1.4, pp.~1--3 of the author
version]{HowardMillsonSnowdenVakil2008OuterS6}.
For instance the complement of a face containing \(x\)
is a nonface, and each set of four points contains two faces
by taking the complements of the four triples through the
remaining pair. For the rooted construction and the viewpoints
from an edge and from a face see also
\citet[E.004--E.005]{IVSA20partE}. The square on the other four
points of \(X\) at an edge in that construction has a different
underlying set from the square on \(E\setminus\{a\}\) here.

The matching for \(xc_i\) has other pairs
\(c_{i+2}c_{i+3}\) and \(c_{i+1}c_{i+4}\).
One is a side of the link and one a side of its star. This is
exactly the rule of \citet[\S1.4]{HowardMillsonSnowdenVakil2008OuterS6}
for passing from a mystic pentagon to a pentad
(see also \S\ref{sec:kneser-pentad-duality}).
It gives the \emph{same} colors in the complementary structure.
Thus the permutation taking two steps around the link of \(x\)
is still the square of the successor when transported to \(E\).
In the additive notation for the cyclic rotation group of the
link this is Grothendieck's \(u\mapsto 2u\)
\citep[scan~53]{GrothCote83}. It compares the two fibers
over \(x\). Applied at both endpoints it sends a lifted edge to
a distance-two pair in the complementary lift.

\section{Recognizing the five labels on a cubic graph}
\label{pent:pet}

The labels reappear on a second solid. Truncate the icosahedron.
A vertex of the truncated graph is an oriented edge \(s\to t\)
of the original one. Write \(abcde\) at \(s\) starting at \(st\).
Label the new vertex by the pair \(be\) of neighbors of \(a\).
Reversing the reading leaves this pair unchanged. Its two neighbors
on the new pentagon carry \(ac,ad\), and the vertex \(t\to s\)
carries \(cd\) by \eqref{pent:switches}. These are exactly the
three pairs disjoint from \(be\). Hence there is a covering of
graphs of degree six onto the Petersen graph \(P\).
The dodecahedron gives the degree-two covering by \(\Omega\)
in Theorem~\ref{pent:lift}. The latter is an orientation cover of a map. Its graph still
has pentagons, whereas the canonical graph double cover
\(P\times K_2\) of \citet[preprint p.~1]{IVQinXiaZhou}
is bipartite. Both of our coverings commute with the
action of \(\operatorname{Alt}(E)\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}[shift={(-2.87,0)}]
\foreach \p/\i in {be/0,ac/1,bd/2,ce/3,ad/4}{
 \coordinate (\p) at ({90-72*\i}:1.38);}
\draw (be)--(ac)--(bd)--(ce)--(ad)--cycle;
\draw[very thick,blue!60!black] (ad)--(be)--(ac) (be)--(0,2.38);
\node[above] at (0,2.38) {\(cd\)};
\foreach \p in {be,ac,bd,ce,ad}{
 \node[fill=white,inner sep=2pt] at (\p) {\(\p\)};}
\node at (0,0) {\(s\)};
\end{scope}
\draw[->,thick] (-.82,.38)--(.82,.38);
\begin{scope}[shift={(2.87,.38)}]
\foreach \p/\r/\i in {be/cd/0,ac/de/1,bd/ae/2,ce/ab/3,ad/bc/4}{
 \coordinate (\p) at ({90-72*\i}:1.95);
 \coordinate (\r) at ({90-72*\i}:.94);
 \draw (\p)--(\r);}
\draw (be)--(ac)--(bd)--(ce)--(ad)--cycle;
\draw (cd)--(ae)--(bc)--(de)--(ab)--cycle;
\draw[very thick,blue!60!black] (ad)--(be)--(ac) (be)--(cd);
\foreach \p in {be,ac,bd,ce,ad,cd,de,ae,ab,bc}{
 \node[fill=white,inner sep=1.6pt] at (\p) {\(\p\)};}
\end{scope}
\end{tikzpicture}
\caption{One of the twelve pentagons of the truncated graph and
the three neighbors at \(be\). The three highlighted edges map
bijectively to the star at \(be\) in \(P\). The edge \(be,cd\)
omits \(a\). Compare the coloring of
\citet[Fig.~1 and Theorem~2.2]{IVStrongKneser}.}
\label{pent:pet-figure}
\end{figure}

Two questions about cubic graphs meet here.
\citet[Theorem~2.2 and Corollary~2.3, preprint pp.~4--5]{IVStrongKneser}
characterize the graphs admitting a strong edge coloring in
five colors by coverings of \(P\). In a strong coloring each
color class is an induced matching. The pair attached to a
vertex consists of the two unused colors there. Conversely,
for a covering one colors an edge by the unique letter absent
from both endpoints. Around each edge the five edges touching
one or both of its ends then have distinct colors.

\citet[Theorems~3.1, 4.1 and 6.1, pp.~2--4]{IVAlmasyAntipodal}
found five maximum independent sets on the truncated graph as
the supports of the words of least positive weight in the kernel
of its adjacency matrix modulo two. In particular his five
indicators sum to zero. In his later account
\citep[Propositions~1--2, p.~3]{IVAlmasyAntipodalDec}
he singles out these five among the maximum independent
sets by requiring each outside vertex to have an even
number of neighbors in the set. Indeed, the entries of the
adjacency matrix times the indicator count those neighbors
modulo two, and independence already gives zero on the set.
In a separate paper he asks for a characterization of the
cubic graphs with this module and these independent sets
\citep[Proposition~1 and \S6, pp.~2--3]{IVAlmasyCubic}.
We give a criterion in terms of a covering, an odd number of
perfect matchings and a restriction on cycles. The covering
itself can be recovered from membership in the five sets.

\begin{lemma}\label{pent:force}
Let \(G\) be a nonempty finite simple cubic graph. Suppose
\(S_i\), \(i\in E\), are five maximal independent sets whose
indicators sum to zero over \(\mathbb F_2\) and are killed by
the adjacency matrix. Then
\[
           p(v)=\{i:v\in S_i\}
\]
defines a covering \(G\to P\). Conversely every such covering
gives five sets with these properties.
\end{lemma}
\begin{proof}
Adjacent labels are disjoint. Each label has size \(0,2\)
or \(4\). For each \(i\) absent at \(v\), maximality supplies
a neighbor in \(S_i\), and evenness forces exactly two.
If \(p(v)\) is empty, the three neighbors therefore carry ten
letters counted with multiplicity, necessarily \(4,4,2\).
But a vertex carrying two letters cannot be adjacent to an
empty label. Its other two neighbors would each have to carry
all three remaining letters and no others. This contradicts
even size. Empty labels are thus impossible, and a label of
size four would force three empty neighbors. All labels have
size two. Each of the remaining three letters occurs twice
among the neighbors, so each is omitted once. This gives
the required local bijection and surjectivity follows from
connectedness of \(P\). Conversely, the four pairs containing
\(i\) are independent in \(P\), and each pair outside has
exactly two neighbors among them. Pull back these sets.
\end{proof}

Here is the criterion. For a covering \(p\) write
\(S_i=p^{-1}\{B\in\binom E2:i\in B\}\).
The vertices outside \(S_i\) induce a perfect matching,
since each has two neighbors in \(S_i\). Make a multigraph
\(H_i\) on \(S_i\) by replacing every outside vertex \(v\)
by one edge between its two neighbors in \(S_i\).
Pair those edges of \(H_i\) whose outside vertices are matched.
A cycle of length two is allowed for parallel edges.

\begin{theorem}\label{pent:criterion}
Let \(\operatorname{Alt}(E)\) act by automorphisms on a nonempty
finite simple cubic graph \(G\). Its binary adjacency kernel is
isomorphic as a module to
\(\{x\in\mathbb F_2^E:\sum x_i=0\}\), with five minimum nonzero
words forming an orbit of indicators of maximum independent sets,
if and only if there is an equivariant covering \(p:G\to P\)
with the following properties.
\begin{enumerate}
\item Choose a spanning tree on the five letters and delete from
\(G\) one vertex over each of its four pairs. The remaining graph
has an odd number of perfect matchings.
\item In \(H_i\), every selection of at most one edge from each
pair has at most one cycle per connected component.
\end{enumerate}
One tree and one choice of representatives suffice in the first
test, and one letter suffices in the second. For a covering of
degree \(d\) satisfying both, five words have weight \(4d\)
and ten have weight \(6d\).
\end{theorem}
\begin{proof}
In the indicated module the two nonzero orbits have sizes
five and ten, represented by \(\mathbf 1+e_i\) and \(e_i+e_j\).
Hence the five minimum words in the question have a compatible
indexing and sum to zero. Lemma~\ref{pent:force} recovers an
equivariant covering.

For any covering, every fiber has the same size \(d\), by lifting
an edge in both directions. The functions
\[
      ij\longmapsto x_i+x_j
\]
pulled back to \(G\) form a four-dimensional subspace \(U\)
of the kernel. Indeed these functions are linear combinations
of the five indicators. The only \(x\)'s giving zero are the
constants, and each coset has a unique sum-zero representative.
For a singleton cut and a two-letter cut the sizes in \(P\)
are \(4\) and \(6\). This gives the asserted weights on \(U\).

Restriction of \(U\) to the four deleted vertices is an
isomorphism, since the four differences on a tree recover \(x\)
up to a constant. Thus the coordinate space on the remaining
vertices is complementary to \(U\). As \(U\) lies in the
radical of the symmetric adjacency form, the restriction of the
form to this complement is nonsingular exactly when \(U\) is
the whole radical of the original form. The determinant of the
remaining adjacency matrix modulo two counts perfect matchings
modulo two. In its expansion inverse permutations cancel in
pairs, and the zero diagonal leaves only products of disjoint
transpositions without fixed points. This proves the first test
and its independence of choices.

Finally apply the augmenting graph criterion of
\citet[Theorem~1, p.~3]{IVAugmenting} to \(S_i\).
An independent outside set \(B\) selects at most one endpoint
of each matched pair. It can replace its neighbors in \(S_i\)
with a gain precisely when it has more elements than those
neighbors. Conversely a larger independent set supplies such
a \(B\) by taking its part outside \(S_i\). In \(H_i\) this
compares the numbers of selected edges and their endpoints.
A connected component with two distinct cycles has more edges
than vertices and can itself be selected. If each component has
at most one cycle there is no gain. This proves the second test.
Transitivity on the letters carries maximum size at one letter
to every letter.
\end{proof}

\paragraph{The three examples.}\label{pent:weights}
For \(P\) an intersecting family of pairs either has a common
letter or lies on a triangle, so the bound is four. On a
dodecahedron the twelve faces each admit at most two independent
vertices and each vertex occurs three times, giving eight.
For the truncated icosahedron the twelve disjoint pentagons
give the upper bound \(24\) of
\citet[Theorem~6.1]{IVAlmasyAntipodal}. This value also follows
from Graver's formula for icosahedral fullerenes
\citep[Corollary~2.1, p.~862]{IVGraverFullerenes}.
At Coxeter coordinates \((p,p+r)=(1,1)\) it gives
\(60/2-(6p+2r)=24\).
The lifted sets attain all three bounds. For the first test
the following finite calculation uses a tree consisting of
the four pairs through one letter.
\[
\begin{array}{l|r|r|r}
    &d&\text{vertices remaining}&
    \text{binary rank after deletion}\\\hline
 P&1&6&6\\
 \text{dodecahedron}&2&16&16\\
 \text{truncated icosahedron}&6&56&56
\end{array}
\]
For reproducibility use the poles and rings of
\eqref{rf:eq-pentagonal-links}, with \(O=6,\ P_i=i+1\)
and negation for antipodes. For the dual, join triangles sharing
two vertices. For the truncation, join each \(s\to t\) to
\(t\to s\) and to the two \(s\to u\) with \(stu\) a triangle.
Delete the first representative encountered over each tree
edge. Reduce each remaining adjacency row by adding a stored
row with the same highest nonzero position until the row is
zero or a new position is reached. Store it in the latter
case and count the occupied positions. The calculation in
\path{code/verify_five_labels.py} repeats this for all five
centers. This recovers the first three weight distributions
of \citet[Proposition~1]{IVAlmasyCubic} and identifies the
ten equal fibers as the pairwise intersections of the five
minimum supports. The criterion requires no assumption that
the covering is regular.

\section{Complementary icosahedra and the two dodecahedra over Petersen}
\label{pent:complement}

A vertex of one dodecahedron can be paired with a vertex of the
other without choosing a sign. Can one then walk along the same
edges? Grothendieck asks how far the comparison of the two
icosahedra extends to their cells
\citep[April 1986, scans~52--56]{GrothCote83}. There is a way
to \emph{see} what changes. Follow the five faces around a vertex
of the hemi-icosahedron. Upstairs, the walk closes after five steps.
On the other side it closes only after ten.

The two walks together give a model for the covering diagram of
\citet[Example~2.2 and Figure~1, pp.~3--4]{IVFengDouble}.
It will also explain why the action of order four on scan~59
sits inside the symmetries of a square on scan~60. The two
actions distinguish keeping the same twelve vertices from
identifying just the six antipodal pairs.
We use the readings of the marginal qualifications in
\citet[scans~53--60, especially S04--S06]{IVK83Reading}.
For the vertex convention compare \S\ref{pent:six}.

\subsection{The four choices of a link rotation}
\label{pent:four}
Use the level-five Farey map as in
\citet[Example~1 and \S4, pp.~41--43]{SingermanStrudwick2020}.
Put
\[
 V=(\mathbb F_5^2\setminus\{0\})/\{\pm1\},\qquad
 X=\mathbb P^1(\mathbb F_5),\qquad
 \alpha[v]=[2v].
\]
The two points above a line are antipodes. For distinct classes
the determinants \(\pm1,\pm2,0\) distinguish distances \(1,2,3\).
See \citet[Theorem~13, Corollary~14 and Theorem~15,
pp.~47--48]{SingermanStrudwick2020} and the two circuits around
a pole in \citet[Theorem~1 and \S4.1, pp.~4--5]{IVFareyCircuits}.
Indeed, take the first column to \(e_1\) by a determinant-one
matrix. Its neighbors are \([(k,1)]\). For a distinct nonneighbor
\([(b,c)]\), a path of length two requires \(kc-b=\pm1\).
This is soluble for \(c=\pm2\). The remaining vertex
\([2e_1]\) is reached along
\([e_1],[(0,1)],[(1,2)],[2e_1]\).
For the metric realization see
Proposition~\ref{bt:prop-icosahedral-column-realization}.

Retain a determinant \(d\in\mathbb F_5^\times\), including its
sign. In \(I_d\) join \([v]\) to \([w]\) for
\(\det(v,w)=\pm d\). Choose the sign of \(w\) giving \(d\).
The positive successor at \([v]\) is
\begin{equation}\label{pent:successor}
                      [w]\longmapsto[w+v].
\end{equation}
Replacing \(v\) by \(-v\) changes both signs. A matrix of
determinant \(d\) takes the level-five graph to this graph.
The successors agree around the triangle \([v],[w],[v+w]\).
At \(w\) add \(w\) to \(-v-w\), and at \(v+w\) add \(v+w\) to
\(-v\). This gives a coherent orientation, reversed at \(-d\).
The antipode exchanges the two lifts of each face and reverses
orientation. Thus above a base vertex the two lifts record the
two ways of going around its link, and above a face they record
its two cyclic orders.

Write \(\Phi\) for the ten triangles on \(X\) under \(I_d\).
The other ten, \(\Phi'\), underlie \(I_{3d}\).
Indeed the link projected at \([v]\) has entries
\(\langle w+kv\rangle\) in order of \(k\). Using \(3w\)
in place of \(w\) gives step \(3^{-1}=2\) in the old order.
Hence every pentagon is replaced by its diagonals, as in
Example~\ref{tri:ex-hemi}. In Grothendieck's additive notation
the four generators of the rotation group at that vertex are
\(u,2u,-u,-2u\), two for each structure
\citep[scan~53]{GrothCote83}. With this convention
\[
       I_d^\circ=I_{3d},\qquad I_d^{\circ\circ}=I_{-d}.
\]
The choice \(2d\) for the complement gives step \(-2\) instead.
Both choices have the same square.

Fix the orientations of the two covering spheres separately.
Let \(\rho\) and \(\rho'\) carry a local rotation to its double
in the other sphere, in the two directions. Thus
\(\rho'\rho=\alpha\), and likewise in the other order.
In the coordinates \(I_d,I_{3d}\), \(\rho\) is the identity on
column classes and \(\rho'\) is \(\alpha\). For example,
replacing \([v]\) by \([2v]\) reverses the projected link at
fixed \(d\), since the step is multiplied by \(2^2=-1\).
The maps \(I_d\to I_{3d}\) on vertices obtained this way
compare the two structures over \(X\). They take edges to
distance-two pairs.

\subsection{Choosing an endpoint and matching opposite triples}
\label{pent:transports}
For a base edge \(a=\{x,y\}\), let \(L_\Phi(a)\) be its pair of
lifts and put
\[
 C=\{z\in X\setminus a\mid a\cup\{z\}\in\Phi\},\qquad
 C'=X\setminus(a\cup C).
\]
Here \(a\) is itself a pair. This spells out the face test of
scan~54 using the reading in \citet[S04]{IVK83Reading}.
For two pairs \(R,S\), \(R\wedge S\) consists of the pairs
\((r,s)\) modulo simultaneous exchange of both entries for
their partners. Equivalently it is the set of bijections
\(R\to S\), by specifying \(r\mapsto s\)
\citep[E.001]{IVSA20partE}.

\begin{proposition}\label{pent:edge}
The two bijections \(L_\Phi(a)\to L_{\Phi'}(a)\) correspond
naturally to the two endpoints of \(a\). On directed lifted
edges there are mutually inverse comparisons, reversing the
base direction.
\end{proposition}
\begin{proof}
A lift gives a class in \(a\wedge C\). Take the tail and
the third vertex of the face on the left. Changing direction
changes both entries. The antipodal lift changes just the
third vertex at the same tail, proving bijectivity. The same
construction with \(C'\) gives
\[
     L_\Phi(a)\wedge L_{\Phi'}(a)
       \simeq (a\wedge C)\wedge(a\wedge C')
       \simeq C\wedge C'\simeq a.
\]
For the last arrow use the square of
\citet[E.005]{IVSA20partE}. Its diagonals are \(C,C'\).
Match \(z\) to \(z'\) when \(xzz'\in\Phi\). Replacing \(x\)
by \(y\) gives the other matching. Indeed in the link at \(x\)
the point \(y\) has neighbors \(c_1,c_{-1}\), which match
\(c_2,c_{-2}\), respectively, with \(y=c_0\).
The list in \S\ref{pent:six} gives the exchanged matching at
\(y\). A symmetry interchanges the endpoints (in coordinates
\(\infty,0\) take \(t\mapsto-1/t\)), excluding an invariant
choice even with \(\Phi\) specified.

For an edge \((p,q)\) above \(x\to y\), the choice \(x\)
keeps the lift \(\rho p\) and must change \(\rho q\) to its
antipode. Indeed \(2d=-3d\), and at \(\rho p\) the next point
after \(y\) in the new link is \(c_2\). This is precisely
the matching just found. Direct the resulting edge back toward
the chosen endpoint. Then the two maps are
\[
   (p,q)\longmapsto (\alpha\rho q,\rho p),
   \qquad
   (p',q')\longmapsto(\alpha\rho' q',\rho' p').
\]
They are inverse since both vertex maps commute with the
antipodes and \(\rho'\rho=\alpha\). Keeping the original
direction in both formulas would instead give the antipodal
edge on return. This is a choice of convention for the
directed edges in the marginal correction on scans~53--54.
\end{proof}

\begin{proposition}\label{pent:prism}
Complementation of the base triangles has a canonical lift
\(\eta\) to the vertices of the dual dodecahedra. It has a
canonical inverse. Above each edge of the dual graph downstairs
it exchanges the adjacent and the nonadjacent pairs.
\end{proposition}
\begin{proof}
Write \(t'=X\setminus t\) for \(t\in\Phi\).
Then \(t'\in\Phi'\) by \S\ref{pent:six}. Use the matching
of \citet[E.005]{IVSA20partE} between these triples.
For \(x\in t\), replace \(x\) by the unique \(f_t(x)\in t'\)
giving the other face through \(t\setminus\{x\}\).
Two replacements giving the same point would put three
faces on four vertices, where there are exactly two.
Complementing the replacement proves
\(f_{t'}=f_t^{-1}\) for the other system.
Carry the cyclic order along \(f_t\). This defines \(\eta\)
and its inverse, making the source and target triples explicit
where the marks on scan~53 are uncertain.

Two neighboring base faces lift to neighbors just when the
orders induce opposite directions on their shared side.
Every directed edge upstairs can be the first edge of the
triangle in \eqref{pent:successor}. Use the lines of
\(v,w,v+w,v-w\) as \(x,y,z,C_0\), respectively.
Let \(A,B\) be the lines of \(v+2w,2v+w\).
Taking the second triangle along each side gives
\[
       (x,y,z)\longmapsto(A,B,C_0),\qquad
       (y,x,C_0)\longmapsto(A,B,z).
\]
For example, the other choice across \(y,z\) is the line of
\(v+2w\). Across \(x,C_0\) it is the line of \(2v-w\), again
\(A\). The two images traverse \(AB\) in the same direction.
Reversing one order reverses its image as well. This proves
both assertions about adjacency.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,thick]
 \coordinate (x) at (-1.22,0);
 \coordinate (y) at (1.22,0);
 \coordinate (z) at (0,1.35);
 \coordinate (c) at (0,-1.35);
 \draw[->] (y)--(z);
 \draw[->] (z)--(x);
 \draw[->] (x)--(c);
 \draw[->] (c)--(y);
 \draw[->,blue!70!black] (-1.15,.06)--(1.15,.06);
 \draw[<-,blue!70!black] (-1.15,-.06)--(1.15,-.06);
 \node[left] at (x) {\(x\)};
 \node[right] at (y) {\(y\)};
 \node[above] at (z) {\(z\)};
 \node[below] at (c) {\(C_0\)};
 \draw[->] (2.05,.48)--node[above]{\(\eta\)}(3.47,1.0);
 \draw[->] (2.05,-.48)--node[below]{\(\eta\)}(3.47,-1.0);
 \foreach \h/\k in {0.38/C_0,-1.63/z} {
    \begin{scope}[yshift=\h cm]
    \draw[->,blue!70!black] (4.15,0)--(6.6,0);
    \draw[->] (6.6,0)--(5.375,1.17);
    \draw[->] (5.375,1.17)--(4.15,0);
    \node[left] at (4.15,0) {\(A\)};
    \node[right] at (6.6,0) {\(B\)};
    \node[above] at (5.375,1.17) {\(\k\)};
    \end{scope}
 }
\end{tikzpicture}
\caption{The complement of a face, with the cyclic order transported
as in Proposition~\ref{pent:prism}. Labels denote points of \(X\).
The opposite arrows on \(xy\) allow the two lifts to meet. The
equal arrows on \(AB\) prevent the corresponding gluing.}
\label{pent:fig-prism}
\end{figure}

\paragraph{Which pentagons close?}\label{pent:pentagons}
The duals below are copies of Petersen, identified by
\(t\leftrightarrow t'\). Indeed two triples meet in two
points if and only if their complements do. Write \(P\) for
this common graph and \(D,D'\) for the two dodecahedral covers.
With the fiber identification \(\eta\), lifting a walk of
length \(m\) in \(D'\) gives the endpoint in \(D\) changed
by \(\alpha^m\). Hence exactly one of the two covers closes
a given odd circuit after a single turn. In particular no
choice of signs at the ten vertices makes the covers
isomorphic over \(P\).

The five triangles of \(\Phi\) through \(x\) form a pentagon
\(P_x\) in \(P\). It lifts to two pentagons of \(D\), around
the two lifts of \(x\), and to a decagon of \(D'\).
The remaining five vertices of \(P\) form \(P'_x\), since
their complementary triples are the faces of \(\Phi'\)
through \(x\). Their roles are reversed. These twelve cycles
exhaust the pentagons. To count them, use the disjoint-pair
description of \(P\). Its thirty unoriented paths of length
two are equivalent under the permutations of the five letters.
For the path \(12,34,15\) there are two completions, with last
two vertices \(23,45\) or \(24,35\). This gives \(30\cdot2/5=12\).
The \(P_x\) are distinct since through a pair there are
only two faces. Closure distinguishes the two families.

Consequently even the six labels can be recovered from the
pair of coverings. Match each pentagon with its disjoint
pentagon. The resulting six pairs are the points of \(X\).
Choose one cover and take in each pair the pentagon closing
in that cover. A vertex of \(P\) lies on three selected
pentagons. Their labels give its triangle in the chosen
system, and the three other labels give the complementary
triangle. This recovers the two triangulations without having
to choose coordinates in \(\mathbb F_5\).

\subsection{Two extensions and a square of orientations}
\label{pent:square-group}
On scans~55--59 Grothendieck considers two ways of specifying
the pair. On a common set of twelve vertices one can simply
take the distance-two graph of an icosahedron. Alternatively,
keep the two spheres separate and identify their six-point
quotients so that their triangles are complementary. The
distinction is visible in the automorphisms. Throughout,
automorphisms of a pair may exchange its members.

Let \(H\) be the permutation group on \(X\) preserving the
unordered pair \(\{\Phi,\Phi'\}\), with character
\(\epsilon:H\to C_2\) for the exchange of the systems.
Let \(A\) be the kernel. Then
\[
  H=\operatorname{PGL}_2(\mathbb F_5)\simeq S_5,\qquad
  A=\operatorname{PSL}_2(\mathbb F_5)\simeq A_5.
\]
Indeed a matrix \(g\) takes \(I_d\) to \(I_{d\det g}\), by
\eqref{pent:successor}.
The square class of its determinant tells which system it
takes \(\Phi\) to. This gives \(120\) permutations, already
the upper bound since the image of one point, the target
system and a dihedral map of its link suffice. On \(P\) take \(t\) to \(ht\) for even \(h\) and to
\(X\setminus ht\) for odd \(h\). This action is faithful by recovery of the six pairs of
pentagons. Its automorphism group is \(S_5\), since the five
maximum independent sets are the stars and pairs are their
intersections (\S\ref{pent:weights}). This identifies
\(\epsilon\) with parity. Compare the action on the five
Klein four groups in \citet[E.002]{IVSA20partE}.

\paragraph{The oriented components.}\label{pent:or-pair}
A map between two base systems induces a unique
orientation-preserving map between their orientation covers.
At each vertex send a directed link to its image. This is
the lift on local orientations, and it preserves the
orientation by construction. The only other lift differs by
the orientation-reversing antipode. Thus the group for two
separately oriented components, with only the quotient
identification given, is \(H\). An oriented isomorphism on
one component to either target component extends uniquely.
Its induced map on the six points also takes nonfaces to
nonfaces, determining the lift on the second component.

This conclusion uses the qualification in the margin of
scan~55. If one includes the two vertex correspondences,
they are the pair \(\rho,\alpha\rho\) determined by the
link rule. Equivalently, \(\rho\) identifies the oriented
complement of the first component with the second, and the
return correspondence has composite \(\alpha\).
If all that is required of a bijection is to induce the
given quotient map and commute with antipodes, there are
\(2^6\) lifts before imposing the link rule, or \(32\) pairs modulo a simultaneous
change. Only the indicated pair carries edges to distance-two
pairs. In fact changing signs at just one end of any edge
changes its type, and the sphere graph is connected.

\begin{theorem}\label{pent:extensions}
For the two unoriented structures on the same twelve vertices,
the automorphism group \(K\) and its quotient are
\[
 K=\operatorname{GL}_2(\mathbb F_5)/\{\pm I\}
   \ \xrightarrow{\ \det\ }\ \mathbb F_5^\times,\qquad
 K/\langle\alpha\rangle=H.
\]
The determinant kernel is \(A\). Projectivization is a
homomorphism \(K\to H\) inducing the identity on \(A\).
There is no homomorphism in the other direction inducing the
identity there.
\end{theorem}
\begin{proof}
The action on signed columns is faithful modulo the indicated
signs, by testing \(e_1,e_2,e_1+e_2\). It has order \(240\),
twice the full order for one icosahedron. It therefore
exhausts the permutations preserving the unordered pair.
Its action on the four oriented structures is multiplication
by the determinant. The nontrivial scalar class is \([2I]\),
the antipode. On the determinant-one subgroup projectivization
is injective with image \(A\), as claimed. This realizes
geometrically the determinant calculation in
\citet[claims 4211--4212 on cote~83]{IVCote83Dossier}.

If \(H\to K\) fixed \(A\) pointwise, composing with
projectivization would fix \(A\) pointwise in \(H\). Each
element and its image would then induce the same conjugation
on \(A\), hence coincide, since the centralizer of \(A_5\)
in \(S_5\) is trivial. Indeed a commuting permutation fixes
each letter because its stabilizer in \(A_5\) fixes just that
letter. A transposition would therefore lift to an involution
with nonsquare determinant, impossible in \(\mathbb F_5^\times\).
This gives both directions of the comparison reconsidered
on scan~58.
\end{proof}

The four oriented structures on the same twelve vertices
have the cyclic order
\(I_d,I_{3d},I_{-d},I_{-3d}\).
Choosing one orientation of each member selects two consecutive
terms. One is now distinguished as the predecessor of the other,
as observed on scan~57. In particular the stabilizer of these
choices in \(K\) is just \(A\).

\paragraph{Forgetting the common twelve vertices.}
\label{pent:dihedral}
Let \(G\) be the group for the two separate spheres over \(X\),
now free to reverse either orientation. Make a square whose
opposite vertices are the two orientations of one sphere,
and likewise for the other. Write \(D_8\) for its symmetry
group of order eight, and \(\delta\) for the action on the
two diagonals. Then
\begin{equation}\label{pent:fiber-square}
 G\simeq H\times_{C_2}D_8
    =\{(h,s)\mid\epsilon(h)=\delta(s)\}
    \simeq (C_2\times C_2)\rtimes H .
\end{equation}
Indeed, for each \(h\) the choices of the two lifts give
exactly the four allowed square symmetries. The action on
the square records the choices faithfully over \(H\).
Choosing orientations splits the projection to \(H\) by the
oriented lifts. The two factors of \(C_2\times C_2\) are
the separate antipodes and an odd element exchanges them.

The inverse image of the rotations is \(K\). Acting on the
two copies by the same matrix preserves the common vertex
identification and rotates the square by its determinant,
giving all \(240\) elements. The inverse image of the
stabilizer of a side is \(H\) by the oriented lifting rule.
The two subgroups intersect in \(A\) and their product is \(G\).
This gives the subgroup diagram of scan~60. We use the
order eight and the description by a square there. The
reference of a nearby symbol read as \(S_5\) is uncertain
\citep[S05]{IVK83Reading}.

There is also an abstract embedding, suggested on scan~59
and checked in \citet[claim 4212]{IVCote83Dossier}.
In \(H\times\mathbb F_5^\times\), take \(H\times1\) and
the image of \(K\) by projectivization and determinant.
The latter map is injective because \(\det(2I)=-1\).
Its image consists of pairs of matching parity and square
class, by counting. The intersection and product orders are
again \(60\) and \(480\). But the quotient by \(A\) is now
\(C_2\times C_4\), whereas \eqref{pent:fiber-square} gives
\(D_8\). On the separate spheres, exchanging the components
conjugates one antipode into the other.

\subsection{Recovering the pair from the forty-vertex graph}
\label{pent:product}
In the notation of \citet[Example~2.2, pp.~3--4]{IVFengDouble},
the Petersen graph \(F_{10}\) lies below the dodecahedron
\(F_{20A}\) and the Desargues graph \(F_{20B}\).
The canonical double cover of \(F_{20A}\) is \(F_{40}\).
It also covers \(F_{20B}\). For the place of this example
among arc-transitive covers see \citet[p.~3494]{IVMaF40}.
The abstract automorphism group of the canonical double
cover of the dodecahedron occurs as the exceptional case
\((10,2)\) of \citet[Theorem~1.2(iv.5), p.~3,
Proposition~4.2, pp.~8--9]{IVQinXiaZhou}. They determine this
case by computation. In the incidence model of
\citet[\S3.1, pp.~6--7]{IVBokowskiVM}, opposition is the
unique pairing at distance six. We use that observation to
recover the projections. We can read the action, including its
two different lifting rules, from the complementary triangles.

\begin{theorem}\label{pent:forty}
The fiber product \(Y=D\times_P D'\) is the canonical double
cover of either dodecahedron. Its full automorphism group is
the group \(G\) in \eqref{pent:fiber-square}. The graph determines
the projection onto \(P\) up to relabeling. It also determines
the unordered pair of dodecahedral projections.
\end{theorem}
\begin{proof}
A vertex of \(Y\) is a pair of lifts of complementary triples,
adjacent when both coordinates are adjacent. Write it
\[
            (b,\alpha^j\eta b),\qquad b\in D,\quad j\in C_2 .
\]
By Proposition~\ref{pent:prism}, in coordinates \((b,j)\) an
edge runs from \((b,j)\) to \((c,j+1)\) for every edge \(bc\)
of \(D\). This is the canonical double cover. It is connected
since \(D\) is connected and has a pentagon. The same argument
applies to the other projection. Both antipodes together act
by
\[
             \tau(b,j)=(\alpha b,j).
\]
The quotient is the canonical double cover \(B(P)\) of \(P\),
namely the Desargues graph, with coordinates \((t,j)\)
where \(t\) is the base vertex of \(b\).

We claim that \(\tau\) is intrinsic. In \(D\), write \(u_i\)
for the ten vertices of a belt and \(v_i\) for the vertices
on the two remaining pentagons. The belt alternately meets the
two pentagons by its third edges. Thus its edges and theirs
are
\[
       u_i u_{i+1},\quad u_i v_i,\quad v_i v_{i+2}
       \qquad(i\bmod 10).
\]
This is the presentation \(GP(10,2)\). The belt can also be
seen by taking the ten triangles between the two caps of
the icosahedron. The distance levels from \(u_0\) in \(D\)
are as follows. In the last two rows the subscripts denote
the vertices belonging to each level.
\[
 \begin{array}{c|cccccc}
    \text{distance}&0&1&2&3&4&5\\\hline
    u&0&\pm1&\pm2&\pm3&\pm4&5\\
    v&-&0&\pm1,\pm2&\pm3,\pm4&5&-
 \end{array}
\]
The antipode takes \(u_0\) to \(u_5\), the opposite belt
vertex. Equivalently, it preserves the belt, has no fixed
vertex or edge and is an involution. Hence it is the half-turn.
By transitivity this describes the levels from any \(b\).

In \(Y\) the distances from \((b,0)\) are the shortest lengths
of the required parity in \(D\). The even and odd lengths for
the six columns of the table are
\[
                (0,4,2,4,4,6),\qquad (5,1,3,3,5,5).
\]
Indeed an edge lies on a pentagon, and in levels two and three
each vertex has a neighbor at its own level. Use that extra
step before continuing from level three to levels four or five.
These walks are shortest by parity and the absence of triangles.
Only \(\tau(b,0)\) is at distance six. In \(B(P)\) the unique
vertex at distance five from \((t,0)\) is \((t,1)\). Every
other base vertex is at distance one or two in \(P\), and
each such path is on a pentagon, giving the other parity in
at most four steps. Thus both quotients
\(Y\to B(P)\to P\) can be recovered by distances.

It follows that the automorphisms of \(Y\) number at most
\(4\cdot120\). An automorphism over \(P\) is determined by
the image of one vertex, by unique path lifting. Conversely
\(G\) acts on \(Y\) by transport of the two faces, exchanging
their places if needed. This action is faithful. Its action
on \(P\) recovers \(h\) and its two separate signs can be
read on any one fiber. This gives the full group. Over \(P\)
the group consists of the two independent antipodes and
their products. Of its three involutions, \(\tau\) alone
preserves the two parts. Quotienting by either of the other
two gives the two asserted projections.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.04cm,y=1cm,>=stealth,
 every node/.style={align=center},thick]
 \node (Y) at (0,0) {\(Y=F_{40}\)};
 \node (D) at (-4.2,-1.62) {\(D\)};
 \node (P) at (0,-3.22) {\(P=F_{10}\)};
 \node (B) at (0,-1.62) {\(B(P)=F_{20B}\)};
 \node (E) at (4.2,-1.62) {\(D'\)};
 \draw[->] (Y)--node[above,sloped,midway,font=\small]{forget second} (D);
 \draw[->] (Y)--node[right,font=\small]{by \(\tau\)}(B);
 \draw[->] (Y)--node[above,sloped,midway,font=\small]{forget first}(E);
 \draw[->] (D)--node[below,sloped,font=\small]{forget order}(P);
 \draw[->] (E)--node[below,sloped,font=\small]{forget order}(P);
 \draw[->] (B)--node[right,font=\small]{forget \(j\)}(P);
\end{tikzpicture}
\caption{The two dodecahedra, each of type \(F_{20A}\), complete
the diagram of \citet[Figure~1]{IVFengDouble}. Every arrow
has degree two. In the middle quotient one remembers whether
the cyclic orders agree under the matching of triples.}
\label{pent:fig-forty}
\end{figure}

\paragraph{Which lifts split?}\label{pent:split}
Write a symmetry of the two spheres as \(h\in H\) and
two signs \(i,i'\in C_2\), measured on the target components
relative to the chosen orientations. Since the matching
\(f_t\) commutes with relabeling and \(f_{t'}=f_t^{-1}\),
the action on the middle quotient (using the action
\(h\cdot t\) on \(P\) just defined) is
\begin{equation}\label{pent:des-action}
                 (t,j)\longmapsto(h\cdot t,j+i+i').
\end{equation}
This realizes every element of
\(\operatorname{Aut}B(P)=H\times C_2\). Indeed the distance-five
pairing bounds its order by \(2|H|\). The kernel is
\(\langle\tau\rangle\).

The extension over \(H\times 0\) splits by the two oriented
lifts. Over the subgroup \(\{(h,\epsilon(h))\}\) its full
inverse image is \(K\). To see this, a square symmetry is a
rotation precisely when \(i+i'=\epsilon(h)\). If it exchanges
the diagonals it must reverse just one of their chosen orders,
and otherwise it must reverse both or neither. In particular
both lifts of a transposition accompanied by the part exchange
have square \(\tau\). Thus the extension over the whole
Desargues group cannot split. This gives the obstruction in
the calculation of \citet[p.~17, before Problem~6.3]{IVFengDouble}
directly from the change of orientation on scan~57.
Over \(A\times C_2\) it does split, by taking just one of
the two component antipodes for the second factor.

\paragraph{Which bases have this canonical double cover?}
\label{pent:polarities}
For a connected bipartite graph, a \emph{polarity} exchanges
the parts, has order two and never takes a vertex to a neighbor.
By \citet[Propositions~2--3, p.~2]{IVImrichPisanski} the
conjugacy classes of these involutions correspond precisely to
isomorphism classes of simple bases of a canonical double cover.
For the argument see Proposition~\ref{ivp:polarity}.
Compare \citet[Theorem~4.6 and Remark~4.9, pp.~7--8]{IVMizzi}.

The Desargues graph admits two nonisomorphic bases. In
\eqref{pent:des-action} with \(i+i'=1\), one polarity lies
over the identity of \(P\). The other class lies over
transpositions of the five letters. No pair is disjoint from
its image under a transposition. A double transposition
\((12)(34)\) takes \(13\) to \(24\) and so is excluded.
This recovers the distinction in
\citet[pp.~2--3]{IVImrichPisanski}. For a drawing of both
quotients of \(G(10,3)\) see
\citet[Figure~1, p.~3]{IVKrncP}.

For \(Y\) the second class disappears. A part-exchanging
involution must project to a part-exchanging involution of
\(B(P)\). Transpositions have just been ruled out by the
square \(\tau\). For a double transposition the two lifts
are conjugate. An odd permutation centralizing \((12)(34)\),
for example \((12)\), exchanges the single antipodes in
the splitting of \eqref{pent:fiber-square}. At least one lift
takes a vertex to a neighbor, since the two possible images
over \((24,1)\) include the neighbor of any chosen lift of
\((13,0)\). Conjugacy excludes both. This leaves precisely
the two single antipodes. They are conjugate and give the
two dodecahedral projections of Figure~\ref{pent:fig-forty}.
Thus the extra symmetries of this canonical double cover
exchange the two projections, while the simple base is
unique up to isomorphism.

The finite checks in \path{code/verify_complement.py} use
the link permutations in \eqref{pent:successor}, all twelve
pentagons, the two distance quotients and the action on all
forty vertices. Among the \(32\) part-exchanging involutions,
only the two just described are polarities. These are the
opposite choices of cycle in \citet[p.~7]{IVBokowskiVM}.
We make the identification in \S\ref{pent:draw}.
\subsection{Which direction belongs to an edge?}
\label{pent:axes}

Grothendieck's table of \(31\) directions
\citep[scan~79, sheet~78]{GrothCote70} leads to two ways of
looking up an edge. In \citep[Theorem~66.1(5), p.~338]{Hua2026}
one takes the vector along the edge. In the construction of
\citet[characteristic five, (A.19)--(A.20) and the calculation
following them]{IVArithmeticRegular} one joins its midpoint
to the center. Both lists give the fifteen exterior points of
the conic over \(\mathbb F_5\). For any particular edge they
give \emph{different} points. The change of label is a turn
within one of the five colors.

\paragraph{The integral identity.}\label{pent:midpoint}
Write \(a\) for the pair of antipodal classes under an edge
\(PQ\). Use \(h\) and \(t\) of \S\ref{rf:sec-ico-evaluation},
so that \(P\mapsto h-P\) is antipodism and \(t^2+t=1\).
Let \(R,S\) be the two common neighbors of \(P,Q\). Put
\[
           d_a=P-Q,\qquad m_a=P+Q-h
\]
up to sign. Use \(r\) for Grothendieck's permutation \(\rho\)
on edge directions from p.~\pageref{rf:par-trihedra}, to
distinguish it from the transport between spheres. In the link
at the first endpoint, \(r(a)\) is the edge opposite the second.
By \S\ref{pent:six} the pair of classes of \(R,S\) is \(r^2(a)\).
The edge between these classes joins \(R\) to \(h-S\).
Then
\begin{equation}\label{pent:shift}
           R+S-h=t(P+Q-h),\qquad [m_a]=[d_{r^2(a)}].
\end{equation}
Indeed, in the real frame of \S\ref{rf:sec-ico-faces} take the
edge from \((1,\phi,0)\) to \((-1,\phi,0)\), with
\(\phi=1+t\). The other two vertices are \((0,1,\pm\phi)\).
The sums are \((0,2\phi,0)\) and \((0,2,0)\), respectively.
Edge transitivity gives the identity throughout. In the original
frame both sides are integral and \(\mathcal O\) embeds in
\(\mathbb R\), so the identity specializes even at two.

In particular \(d_a\) and \(m_a\) are polar-orthogonal since
the centered endpoints have equal norm. The same integral
argument gives orthogonality for all three pairs in a color.
Thus the familiar five orthogonal triples of midpoint axes
\citep[pp.~14, 46]{IVHeckman} have precisely the labels given
by the link construction of
\citet[scans~19--21]{GrothCote86} and the flag calculation of
\citep[\S67, Fig.~27 and Theorem~67.1, pp.~343--344]{Hua2026}.

At two these triples have another description. In
\(\mathbf P^2(\mathbb F_4)\) draw the five lines through the
polar radical \([h]\). Each contains just one point of the
conic \(q_I=0\). Indeed, \(q_I(v+zh)=q_I(v)+z^2q_I(h)\),
where \(q_I(h)=t^2\ne0\), and squaring is bijective.
On each line the remaining three points, apart from \([h]\)
and that conic point, form one color. To see this, reduce
\eqref{pent:shift}. Then \(d_{r^2(a)}=t(d_a+h)\), and
\(q_I(d_a)=1\). The fifteen directions are distinct by
Proposition~\ref{rf:prop-ico-directions}. In particular the
color can be read directly from the slope of the chord between
the two projected vertices of the hyperoval in that proof.

\paragraph{The harmonic pairs.}\label{pent:harmonic}
On the line of six points over \(\mathbb F_5\),
\citet[p.~123]{IVFano1892} distinguishes five partitions into
three mutually harmonic pairs from the other ten partitions.
\citet[\S\S3--4, pp.~114--116]{IVEdge31} constructs them
by harmonic inversion. In his conic model
\citep[\S7, p.~366, and \S\S19--21, pp.~373--375]{IVEdgeConic}
the first five are self-polar triangles with exterior vertices.
Here is the correspondence with the \emph{individual} directions
in Grothendieck's table.

Center the original affine coordinates at \(o=(1,2,2)\).
Use the linear identification of GPT-6 Astra (OpenAI)
\citep[(A.19)--(A.20)]{IVArithmeticRegular} and the tensor of
\citet[scans~60--61]{GrothCote83}. For \(v=(a,b)^{\mathsf T}\)
put
\begin{equation}\label{pent:cone}
 L(x,y,z)=\begin{pmatrix}z-y&-x\\-x-y-z&y-z\end{pmatrix},
 \qquad
 N_v=v\det(v,-)=\begin{pmatrix}-ab&a^2\\-b^2&ab\end{pmatrix}.
\end{equation}
The map \(L\) is invertible onto the trace-zero space and
\(-\det L=q_I\). The table and this formula use two bases.
For a row of Table~\ref{rf:tab-small-five} with
affine vertex \(P\) and vector \((a,b)\), the rule is
\[
        L(P-o)=N_{(a-b,-a)^{\mathsf T}}.
\]
One checks the first six rows by substitution. Row \(11-i\)
is antipodal to row \(i\), and \(N_{2v}=-N_v\).
The change of basis has determinant \(-1\), so it reverses
the link orientation of \eqref{pent:successor}.
These matrices fill one square class on every nilpotent ray.
Indeed the image and kernel of a nonzero nilpotent coincide,
so a choice of generator \(v\) writes it uniquely as a nonzero
multiple of \(N_v\). Rescaling \(v\) by \(c\) multiplies \(N_v\)
by \(c^2\). The identity
\(\operatorname{tr}(N_vN_w)=-\det(v,w)^2\) now gives trace
\(-1\) for edges and \(1\) for coedges.

For a pair \(a\) of points of the conic write \(Q_a\) for
the pole of its secant. The polar pairing is
\(\operatorname{tr}(UV)\). Since
\(\operatorname{tr}(UN_v)=\det(v,Uv)\), the two eigenlines
of \(Q_a\) are just the two points in \(a\).
Choose representatives \(v,w\) with \(\det(v,w)=1\) for
an edge above \(a\), and write \(\langle v\rangle\) for the
conic point \([N_v]\). The two third vertices project to
the lines of \(v\pm w\), and the other two points are the
lines of \(v\pm2w\). Thus
\[
 a=\{\langle v\rangle,\langle w\rangle\},\quad
 r(a)=\{\langle v\pm2w\rangle\},\quad
 r^2(a)=\{\langle v\pm w\rangle\}.
\]
In this basis the poles are given by
\begin{equation}\label{pent:poles}
\begin{array}{c|c|c}
 Q_a & Q_{r(a)}=[L(m_a)] & Q_{r^2(a)}=[L(d_a)]\\[2pt]\hline
 \rule{0pt}{15pt}\begin{pmatrix}1&0\\0&-1\end{pmatrix}&
 N_v+N_w=\begin{pmatrix}0&1\\-1&0\end{pmatrix}&
 N_v-N_w=\begin{pmatrix}0&1\\1&0\end{pmatrix}
\end{array}
\end{equation}
as one sees from the eigenlines. The other exterior points
orthogonal to \(Q_a\) have zero diagonal and nonzero
off-diagonal entries whose ratio is a square. The two
ratios \(1,-1\) give exactly the last two columns, themselves
orthogonal. This recovers Edge's five triangles. The three
involutions in each triangle, acting projectively, multiply in
pairs to the third, giving his five Klein groups.
The conic determines the partition without having to choose
one of the two systems of triangles on \(X\). Interchanging
the systems interchanges the two sets of third vertices and
reverses \(r\).

\paragraph{Projecting from a face direction.}\label{pent:interior}
For the ten remaining partitions, \citet[\S4, p.~115]{IVEdge31}
starts with a triple and matches each entry to its harmonic
conjugate with respect to the other two. Thus the complement
acquires a labeling. This is precisely \(f_t\) of
Proposition~\ref{pent:prism}, with \(t\) now denoting a face.
Indeed, for the pair of other entries, harmonic conjugation
is \(u\mapsto-u\) in the coordinate putting that pair at
\(0,\infty\). It interchanges the two possible third vertices.

One can actually perform this matching by drawing chords of
the conic. For a face \(t\) let \(M_t\) be the projective
direction of the sum of its three centered vertices.
\begin{proposition}\label{pent:internal}
The three chords from \(x\) to \(f_t(x)\), for \(x\in t\),
pass through \(M_t\). The complementary coface gives the
same point. Adjacency of faces modulo antipodes is precisely
orthogonality of their points \(M_t\).
\end{proposition}
\begin{proof}
Normalize a lifted face to \(v,w,v+w\), using
\eqref{pent:successor}. The coordinate on the conic is
\(u\) for the line of \(v+uw\). The face sum is
\[
           M=N_v+N_w+N_{v+w}
               =\begin{pmatrix}-1&2\\-2&1\end{pmatrix}.
\]
It takes \(0,\infty,1\) on the projective line to
\(2,3,-1\), respectively. These are the harmonic conjugates.
The line joining \([N_s]\) and \([N_{Ms}]\) contains \([M]\).
Indeed in the basis \(s,Ms\) the matrix \(M\) has zero
diagonal since \(M^2\) is scalar. The two nilpotents span
exactly that plane of matrices. This proves the chord rule.
For the coface take \(v+2w,2v+w,v-w\). The three determinants
are \(\pm2\), and the sum of their nilpotents is \(3M\).

Across the side \(v,w\), the next face replaces \(v+w\)
by \(v-w\). The resulting sum has diagonal \(1,-1\) and
the same off-diagonal entries. The trace of its product
with \(M\) is \(-10=0\) in the field. Thus the three neighbors
give three internal points of the polar line. They exhaust
them. The line misses the conic, and its six points include
exactly three exterior points, since each of the six tangents
meets it once and each exterior point accounts for two.
Here the ten face directions are distinct and internal by
the calculation on p.~\pageref{rf:par-ico-five}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
 \foreach \x/\a/\b in {0/0/2,1.35/\infty/3,2.7/1/{-1}}{
   \draw[blue!60!black,->] (\x,1.32)--(\x,.17);
   \node at (\x,1.56) {\(\a\)};
   \node at (\x,-.10) {\(\b\)};
 }
 \draw (0,1.90)--(2.7,1.90);
 \draw (0,-.45)--(2.7,-.45);
 \node[left] at (-.32,1.55) {\(t\)};
 \node[left] at (-.32,-.10) {\(t'\)};
 \begin{scope}[xshift=6.3cm,yshift=.73cm]
  \foreach \a/\b/\c in {90/0/2,33/\infty/3,-33/1/{-1}}{
   \draw[blue!60!black] (\a:1.04)--(\a:-1.04);
   \fill (\a:1.04) circle (1.4pt);
   \fill (\a:-1.04) circle (1.4pt);
   \node at (\a:1.36) {\(\b\)};
   \node at (\a:-1.36) {\(\c\)};
  }
  \fill (0,0) circle (1.7pt);
  \node[right,fill=white,inner sep=1pt] at (.29,0) {\(M_t\)};
 \end{scope}
\end{tikzpicture}
\caption{The replacement in Proposition~\ref{pent:prism} and
the concurrent chords in Proposition~\ref{pent:internal}.
The labels use \(v+uw\). On the right only the incidences
in the finite plane are depicted. See
\citet[\S4, p.~115]{IVEdge31}.}
\label{pent:fig-chords}
\end{figure}

This puts the middle graph of Figure~\ref{pent:fig-forty}
in the plane. Send \((t,0)\) to \(M_t\) and \((t,1)\)
to its polar line. Incidence is just the adjacency rule in
\(B(P)\). We obtain the Desargues configuration of
\citet[\S8, p.~117]{IVEdge31} and
\citet[\S4.1, pp.~10--11]{IVVanMaldeghemTen}.
In particular a face normal determines the pairing of the
two triples, and polarity recovers the three possible next
faces, without lifting a vertex of the conic.

\subsection{Two polarities in a drawing of the dodecahedral cover}
\label{pent:draw}

Does the conjugacy of the two polarities of \(Y\) survive
in a drawing by points and straight lines? We use the cyclic
realization of \citet[\S4.7, pp.~417--419, Fig.~14,
and p.~425]{IVBobenSmall}. Both polarities are realized.
The projective symmetries of this drawing distinguish them.

\paragraph{From a flag to an ordered pair.}\label{pent:ordered}
Recall the neighborhood construction in \S\ref{ivs:polarity}.
Take the vertices of \(D\) as points and their open
neighborhoods as lines. This is the \(20\)-point configuration
of \citet[pp.~320--321, Figs.~1--2]{IVGevayPisanski}.
Its incidence graph is \(Y\). The model of
\citet[\S3.1, pp.~6--7]{IVBokowskiVM} uses the ordered
pairs of distinct letters as points. Its lines are the
directed triangles
\(\{(i,j),(j,k),(k,i)\}\). Here is the precise change from
the flags of \eqref{pent:cycles}.

Associate to \(abcde\) with sign \(+\) the ordered pair
\((b,d)\), and with sign \(-\) the pair \((d,b)\).
The changes \(s_0,s_1\) preserve the answer, so it depends
only on the face. Every ordered pair occurs and there are
twenty faces. Across the first edge, \(s_2\) sends the positive
word to \(aedcb\) with negative sign, giving \((c,e)\).
The order \(b,d,c,e,a\) has parity opposite to \(a,b,c,d,e\).
Thus the neighbors of \((b,d)\) are the three pairs in the
cycle \((c,e,a)\). Indeed rotation of the three remaining
letters preserves the parity, and accounts for all three
neighbors. Reversing the parity selects the reverse cycle.
These are exactly the two polarities given by the two classes
of five-cycles in \citet[p.~7]{IVBokowskiVM}. Opposing a
point reverses its ordered pair. Forgetting the orders gives
incidence of two-subsets in three-subsets, hence the Desargues
configuration just obtained from the conic.

\paragraph{The group retaining both polarities.}\label{pent:correlations}
The discussion after Proposition~4.2 of
\citet[p.~11, author copy]{IVVanMaldeghemTen} identifies the
extra lifts of collineations and gives the order \(240\).
The ordered pairs give \(\mathfrak S_5\times C_2\), as in
\citet[p.~418]{IVBobenSmall}. Relabeling and simultaneous
reversal act, and \eqref{pent:des-action} shows that these
exhaust the part-preserving group. The distinction between
the two polarities specifies the extension when correlations
are included. If \(s\) is one polarity and \(h\) relabels,
then
\[
           hsh^{-1}=\tau^{\epsilon(h)}s,
\]
where \(\epsilon\) is parity and \(\tau\) is opposition.
This gives \(G\) of \eqref{pent:fiber-square}. In particular
the group on the forty points and lines has center
\(\langle\tau\rangle\). A central element maps to the
center of \(\mathfrak S_5\), and only \(1,\tau\) among
the four deck transformations are fixed by exchange.
This distinguishes the action here from the
\(\mathrm{GL}_2(5)\) identification in the same paragraph
of the author copy, whose scalar center has order four.
The count of collineations and its excess over the graph
group are unchanged.

\paragraph{The two decagons.}\label{pent:decagons}
Use \(u_i,v_i\) of the proof of Theorem~\ref{pent:forty},
with indices modulo ten. The prescribed lines are
\[
    \{u_{i-1},u_{i+1},v_i\},\qquad
    \{v_{i-2},v_{i+2},u_i\}.
\]
In the notation of \citet[\S2.7, pp.~2.7.5--2.7.6]{IVGrunbaumAstral}
this is \(10\#(4,2\,;\,3)\), taking \(B_i=v_i,\ C_i=u_{i+2}\).
His construction cuts the chord \(B_0B_4\) at \(C_0\) and
imposes collinearity of \(C_0,C_2,B_3\). We solve the
same condition using the normals, so as to retain the
polarity. All statements below concern this cyclic action.
The dihedral realizations of \citet[Fig.~15]{IVBobenSmall}
are a separate family.

\begin{proposition}\label{pent:real-polarity}
Put \(e(\theta)=(\cos\theta,\sin\theta)\),
\(\theta=\pi/5\) and \(t=(\sqrt5-1)/2\).
A realization of the twenty points is
\[
       v_i=e(i\theta),\qquad
       u_i=t\,e(i\theta+\pi/3).
\]
Its two polarities without absolute configuration points are
the restrictions of \(p\mapsto\{x:p\cdot x=\pm t/2\}\).
The group of projective collineations of the drawing is cyclic
of order ten. The two polarities are in different conjugacy classes under
this group.
\end{proposition}

\begin{proof}
The chord through \(v_{i\pm2}\) has normal \(v_i\)
and constant \(\cos(2\theta)=t/2\). The chord through
\(u_{i\pm1}\) has normal \(u_i\) and constant
\(t^2\cos\theta=t/2\). And \(u_i\cdot v_i=t/2\).
The second intersection of either chord with the other circle
has angular separation \(2\pi/3\) from the designated point,
which is not a multiple of \(\theta\). Thus every prescribed
line has just its three incidences. The twenty normals give
distinct lines. For the other polarity replace the normal
by its negative, which advances the suffix by five.
Neither map makes a point incident with its own image.

Any projective symmetry centralizes opposition by the
distance-six characterization. The projective equality
follows from equality on a frame, for instance four
\(v_i\). Opposition is the half-turn. Its isolated fixed
point is the origin and its fixed line is the line at
infinity. Thus the group is linear, and it is finite since
it acts faithfully on the configuration. An invariant positive
form obtained by averaging is scalar in these coordinates,
by invariance under the rotation through \(\theta\).
Consequently the group preserves each circle. A reflection
would require the two decagons to have a common symmetry
axis. Their axes differ by \(\pi/3\) modulo \(\pi/10\).
This leaves just the rotations through multiples of
\(\theta\). They preserve each polarity.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
 \pgfmathsetmacro{\tin}{(sqrt(5)-1)/2}
 \pgfmathsetmacro{\outerr}{2.64}
 \pgfmathsetmacro{\innerr}{\outerr*\tin}
 \draw[black!24] (0,0) circle (\outerr);
 \draw[black!24] (0,0) circle (\innerr);
 \foreach \i in {0,...,9}{
  \coordinate (V\i) at ({36*\i}:\outerr);
  \coordinate (U\i) at ({36*\i+60}:\innerr);
 }
 \foreach \i in {0,...,9}{
  \pgfmathtruncatemacro{\ip}{mod(\i+1,10)}
  \pgfmathtruncatemacro{\im}{mod(\i+9,10)}
  \pgfmathtruncatemacro{\jp}{mod(\i+2,10)}
  \pgfmathtruncatemacro{\jm}{mod(\i+8,10)}
  \draw[black!36] (V\jm)--(V\jp);
  \draw[black!52] (V\i)--(U\im)--(U\ip);
 }
 \draw[blue!65!black,very thick] (V8)--(V2);
 \draw[red!60!black,very thick,dashed] (V3)--(V7);
 \foreach \i in {0,...,9}{
   \fill (V\i) circle (1.45pt);
   \fill[blue!70!black] (U\i) circle (1.65pt);
 }
 \node[right] at (V0) {\(v_0\)};
 \node[left] at (V5) {\(v_5\)};
 \node[above right] at (V2) {\(v_2\)};
 \node[below right] at (V8) {\(v_8\)};
 \node[above left] at (V3) {\(v_3\)};
 \node[below left] at (V7) {\(v_7\)};
 \draw[<-] (U0)++(.04,.04)--(1.76,1.96) node[right] {\(u_0\)};
 \draw[<-] (U5)++(-.04,-.04)--(-1.76,-1.96) node[left] {\(u_5\)};
\end{tikzpicture}
\caption{The two images of \(v_0\) in
Proposition~\ref{pent:real-polarity}. Its neighbors lie on
the solid chord. The opposites of its neighbors lie on the
dashed chord. The shorter chords are extended to their
designated outer points. Coordinates for the cyclic pattern of
\citet[Fig.~14, pp.~419, 425]{IVBobenSmall}.}
\label{pent:fig-cyclic}
\end{figure}

\paragraph{How much of the field is necessary?}\label{pent:quartic}
For this cyclic symmetry the answer is more than the real
field of the icosahedron. Let \(k\subset\mathbb R\). Require
the twenty points to be defined over \(k\) in some projective
frame and the shift \(i\mapsto i+1\) to be projective. Then
a realization exists if and only if
\begin{equation}\label{pent:field}
       k\supseteq\mathbb Q\left(\sqrt5,
                        \sqrt{3/(2-t)}\right).
\end{equation}
This extension of \(\mathbb Q\) has degree four. In particular
one cannot recover the marked symmetry over the golden
quadratic field simply by changing the projective frame.

To prove necessity, observe that a realizing projectivity
is determined over \(k\) by its action on a frame. Such a frame
exists. The four points \(v_0,v_4,v_1,v_5\) form one, since
each of the two indicated pairs lies on a prescribed line
containing neither point of the other pair. The projectivity
has order ten. Over the reals its unique determinant-one
matrix preserves a positive form by averaging, hence acts as
a rotation in three dimensions. Its fifth power has an
isolated fixed point and a fixed line, both defined over \(k\)
by their multiplicities. Use these as origin and line at
infinity. Neither orbit lies at infinity, since that would
identify ten prescribed lines. We obtain a linear transformation
\(A\) over \(k\), a rotation in orthonormal coordinates,
through an angle \(\psi\) of order ten.

Take \(v_0\) as unit vector and write \(u_0=r e(\delta)\)
in this real orthonormal frame. Set \(b=2\cos\psi=
\operatorname{tr}A\), so that \(b^2=b+1\).
The two chord conditions give
\[
       r\cos\delta=\cos(2\psi)=(b-1)/2,\qquad
       \cos\delta=r b/2 .
\]
Thus \(r^2=(b-1)^2\). In the \(k\)-basis \(v_0,v_1\) this
says exactly
\begin{equation}\label{pent:first-inner}
 u_0=(b-1)\left(\tfrac12 v_0+
              m(v_1-\tfrac b2 v_0)\right),\qquad
 m^2=\frac{3}{4-b^2}=\frac{3}{3-b}.
\end{equation}
In particular \(m\in k\). The two possible squares for \(m\)
have product \(9/5\), a square in \(\mathbb Q(\sqrt5)\).
Neither is a square there, since its norm to \(\mathbb Q\)
is \(9/5\). This proves necessity and the degree assertion.
Conversely use \(b=1+t\), the positive \(m\), and the
recurrence \(v_{i+2}=b v_{i+1}-v_i\), and likewise for \(u_i\).
This gives the drawing just proved in a basis over the stated
field.

\paragraph{The exceptional fibers.}\label{pent:nine}
Over \(\mathbb F_5\) even an arbitrary embedding of the
configuration with exactly the designated incidences is
impossible. The twenty lines each contain three of the
twenty points. If \(n_j\) counts the points on the other
eleven lines, counting incidences and ordered pairs gives
\[
 \sum n_j=20\cdot6-60=60,\qquad
 \sum n_j(n_j-1)=20\cdot19-120=260 .
\]
This contradicts \(60^2\le 11\cdot320\).
In Figure~\ref{pent:fig-forty} it is the \emph{middle quotient}
that has the plane model over five elements.

By contrast reduce \eqref{pent:first-inner} at three.
Take \(b^2=b+1\) in \(\mathbb F_9\), \(m=0\), and give
the basis \(v_0,v_1\) Gram matrix with diagonal \(1\) and
off-diagonal \(b/2\). The recurrence preserves this form.
Its eigenvalues satisfy \(z^2-bz+1=0\), hence \(z^5=-1\)
and \(z\ne-1\). The ten \(v_i\) are distinct. The \(u_i\)
are now just \((b-1)v_i/2\), of a common norm different
from \(1\). The values of \(v_0\cdot v_i\) for \(i=0,\pm1,
\pm2,5,\pm4,\pm3\), respectively, are
\[
              1,\ b/2,\ (b-1)/2,\ -1,\ -b/2,\ -(b-1)/2 .
\]
These six values are distinct. Taking dot product
\((b-1)/2\) therefore gives exactly the prescribed neighbors
in both orbits, as \(b(b-1)=1\) and \(4=1\).
The reflection \(i\mapsto-i\) is now linear on both orbits,
by sending \(v_0,v_1\) to \(v_0,v_{-1}\) in the recurrence.
Thus the extra symmetry occurs without an extra incidence.
The exact checks in \path{code/verify_trihedra.py} compare both
polarity tables, as well as the two reductions of the original
icosahedral directions.
\subsection{The five lines and the two dodecahedra in characteristic two}
\label{pent:trace-faces}

\citet[Example~2.4(a), p.~526]{IVGardinerPraeger} put both
dodecahedra on the ordered pairs of a five-point line. At
\((\infty,0)\) the two neighbor sets are the two ways of going
round the remaining three points. Squaring interchanges them.
We shall obtain their labels from Grothendieck's matrices
\citep[scans~4, 6, 14 and~16]{GrothCote83}. There is a reason
to keep the matrices. The two dodecahedra then fit together
by the single equation \(\operatorname{tr}(AB)=0\).

\paragraph{From a direction to a fixed line.}\label{pent:klein-four}
Use \(t^2=t+1=b\) in \(\mathbb F_4\), and begin with \(W\) of
\eqref{rf:four-W}. For a lifted edge \(PQ\) over \(a\), set
\[
 D_a=W(P)+W(Q),\qquad J_a=tD_a.
\]
Taking both antipodes adds \(I\) twice. Thus the labels are
independent of the lift. The trace of \(D_a\) is zero and
its determinant is \(1+b=t\). Therefore \(J_a^2=I\) and
\(\det J_a=1\). It is nontrivial since the only scalar translates of
\(W(P)\) in the same determinant fiber are itself and its antipode. The integral identity \eqref{pent:shift},
with \(W(P+h)=W(P)+I\), gives
\begin{equation}\label{pent:unipotent}
 D_{r^2(a)}=t(D_a+I),\qquad J_{r^2(a)}+I=t(J_a+I).
\end{equation}
Thus one color is the triple of nonidentity unipotents fixing
one point of the projective line. In a basis starting with
that line they are the upper unitriangular matrices with
nonzero upper entry. The five colors give all five lines,
since the fifteen directions are distinct. In the coordinates
of Table~\ref{rf:tab-small-four}, \eqref{rf:four-basis} squares
the multiplier in the second formula.

Here is a way to identify the individual involutions on the two
sides of the exceptional isomorphism
\(\mathrm{SL}_2(\mathbb F_4)\simeq\mathrm{PSL}_2(\mathbb F_5)\).
Identify both groups with rotations of the same labeled
icosahedron by the two tables. Indeed each has order \(60\)
and is the index-two subgroup of the full group
\(\mathfrak A_5\times C_2\), unique since \(\mathfrak A_5\)
is perfect. With \(A=W(P)\), \(B=W(Q)\) one has
\(D_a A+B D_a=D_a\) by Cayley--Hamilton. Conjugation by
\(D_a\) therefore takes \(A\) to \(B+I\), and conjugation
by \(D_a+I\) takes \(A\) to \(B\). The third involution is
their product. In the basis \(v,w\) of \eqref{pent:poles}
this gives the following table. Matrices on the right are
taken modulo sign.
\[
\begin{array}{c|c|c|c}
 & (P,Q)\ \text{goes to} & \text{pole} & \text{determinant-one matrix}\\
\hline
 J_a & (h-Q,h-P) & Q_{r^2(a)}
        & \left(\begin{smallmatrix}0&2\\2&0\end{smallmatrix}\right)\\[2pt]
 J_{r^2(a)} & (Q,P) & Q_{r(a)}
        & \left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\\[2pt]
 J_{r(a)} & (h-P,h-Q) & Q_a
        & \left(\begin{smallmatrix}2&0\\0&-2\end{smallmatrix}\right)
\end{array}
\]
Indeed the two columns give the prescribed images, which
determine a rotation. In particular one must turn the labels
within the trihedron to pass from a difference to the
involution fixing the two classes individually.

The operation \(\eta\) on Table~\ref{rf:tab-small-four} gives
a check on the outer action. With the columns of
\eqref{pent:cone}, it acts by
\(\left(\begin{smallmatrix}0&1\\3&0\end{smallmatrix}\right)\).
One can check this on \(0,e_1,e_2,e_3,(t',-t',1),(0,-t',1)\)
and then take antipodes, with \(t'=-1-t\) reduced separately
in the two fields. The square is \(3I\), hence gives the
antipode. On the five colors the action is just Frobenius in
the table coordinates. These are the two different orders
in the action on vertices and on colors.

\paragraph{The four points of a cross ratio.}\label{pent:trace-ratio}
For distinct points \(x,y\) of a projective line write
\(E_{xy}\) for the projection onto \(x\) along \(y\).
Use the convention
\[
 d=[x,y;z,w]=\frac{(x-z)(y-w)}{(x-w)(y-z)}
\]
of \citet[(2), p.~259]{IVCrossRatio}, with the usual cancellation
at infinity. For four distinct points one has
\begin{equation}\label{pent:projection-ratio}
 \operatorname{tr}(E_{xy}E_{zw})=\frac{1}{1-d}.
\end{equation}
Indeed, normalize to \(\infty,0,1,d\) with affine
coordinate \(X/Y\). The first projection is
\(\operatorname{diag}(1,0)\). The second has both rows
\((1,-d)/(1-d)\). If the two ordered pairs share a point,
the trace is \(1\) for agreement of positions and \(0\)
for opposite positions. This follows by using their common
eigenline. Over \(\mathbb F_4\) the fraction in
\eqref{pent:projection-ratio} is \(d\) itself.

This use of projections also explains the change of convention
between two manuscript calculations. For an endomorphism \(u\)
of a rank-two locally free module the adjugate
\(u'=\operatorname{tr}(u)I-u\) is characterized by
\(u(x)\wedge y=x\wedge u'(y)\), by the perfect pairing into the
determinant line. In a local basis this gives \(uu'=\det(u)I\)
and, by polarization,
\[
 uv+vu=\operatorname{tr}(u)v+\operatorname{tr}(v)u+
   \bigl(\operatorname{tr}(uv)-\operatorname{tr}(u)
                       \operatorname{tr}(v)\bigr)I .
\]
Compare \citet[scans~4 and~82, formula~\((6')\)]{GrothCote83}
and the reading of archive p.~13 by Claude Opus~5.5.
On scan~14 the last two columns specifying the eigenlines
are \((1,1)^{\mathsf T},(1,\lambda)^{\mathsf T}\), so here
\(d=1/\lambda\) when the four lines are distinct over a field.
Already over a ring with \(\lambda-1\) invertible, take
\(u=\operatorname{diag}(\zeta,-\zeta)\) and let \(v\)
act on the last two columns by \(\eta_0,-\eta_0\).
Writing \(v=\eta_0(2E-I)\) with \(E\) the projection in
that basis gives
\[
 v=\begin{pmatrix}a&b_0\\-\lambda b_0&-a\end{pmatrix},\quad
 a=\frac{\lambda+1}{\lambda-1}\eta_0,\quad
 b_0=\frac{-2}{\lambda-1}\eta_0,\quad
 uv+vu=2\zeta a I .
\]
Thus \(\det v=-\eta_0^2\), as also follows in its eigenbasis
\citep[claim 4334]{IVCote83Dossier}. In characteristic two
both signed operators become scalars. The projections still
distinguish the ordered lines.

\paragraph{The sum labels the face.}\label{pent:trace-dual}
Return to \(U\) of Table~\ref{rf:tab-small-four}, with
determinant \(t\). Put \(S_j=\{M:\operatorname{tr}M=1,\
\det M=j\}\). By the count on p.~\pageref{rf:four-sum},
the faces give \(S_1\) bijectively and the cofaces give
\(S_0\). Order their eigenlines by
\[
        A=E_{xy}+bI\in S_1,\qquad B=E_{zw}\in S_0.
\]
In each case opposition adds \(I\), reversing the pair.

\begin{proposition}\label{pent:two-traces}
Faces with sums \(A,A'\) are adjacent in \(D\) precisely
when \(\operatorname{tr}(AA')=b\). Cofaces with sums \(B,B'\)
are adjacent in \(D'\) precisely when
\(\operatorname{tr}(BB')=t\). The common image in \(P\) of a
face and a complementary coface is their unordered pair of
eigenlines.
\end{proposition}

\begin{proof}
Across a side \(U,V\), the two third vertices \(R,S\) of
the faces form a coedge. In expanding the trace of the product
of the sums, \(\operatorname{tr}((U+V)^2)=0\) and the four
cross terms sum to \(4t=0\). There remains
\(\operatorname{tr}(RS)=b\). For cofaces the roles reverse.
Adding the same scalar to both matrices preserves the product
trace. By \eqref{pent:projection-ratio}, for a prescribed
nonexceptional trace and a fixed first pair one may choose the
third point in three ways and the fourth is then forced. This
exhausts the three neighbors.

The stabilizer of the face is cyclic of order three. It fixes
the two eigenlines and acts freely on the six antipodal
classes, whose stabilizers have order ten. The classes in the
face and their complement are therefore its two orbits.
It fixes both cofaces over the complement since it has odd
order. Their matrices commute with a nonidentity member
of this stabilizer and so have the same eigenlines as \(A\).
Indeed the stabilizer consists of the determinant-one
diagonals in that basis. Thus the two sums are \(A+tI,A+bI\).
The ten unordered pairs determine the ten faces modulo
opposition, proving the converse.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,every node/.style={font=\small}]
\foreach \i in {0,...,5}{
\draw[gray!65,thin] (-.36,.36-.72*\i)--(3.24,.36-.72*\i);
\draw[gray!65,thin] (-.36+.72*\i,.36)--(-.36+.72*\i,-3.24);
}
\foreach \i/\lab in {0/\infty,1/0,2/1,3/t,4/b}{
 \node at (-.73,-.72*\i) {\(\lab\)};
 \node at (.72*\i,.72) {\(\lab\)};
 \node[text=gray] at (.72*\i,-.72*\i) {\(\times\)};
}
\node at (.72,0) {\(\ast\)};
\foreach \r/\s in {2/3,3/4,4/2}{
 \fill[blue] (.72*\s,-.72*\r) circle (2.35pt);
 \draw[thick,red!80!black] (.72*\r-.09,-.72*\s-.09)
    rectangle (.72*\r+.09,-.72*\s+.09);
}
\foreach \pos/\lt/\lb/\lab in {5.4/t/b/t,9.25/t/b/b}{
 \begin{scope}[xshift=\pos cm]
 \node (z) at (0,0) {\(1\)};
 \node (u) at (1.25,-2.05) {\(\lt\)};
 \node (v) at (-1.25,-2.05) {\(\lb\)};
 \node at (0,-2.93) {\(d=\lab\)};
 \end{scope}
 \ifdim \pos pt<7pt
  \draw[blue,thick,->] (z)--(u);
  \draw[blue,thick,->] (u)--(v);
  \draw[blue,thick,->] (v)--(z);
 \else
  \draw[red!80!black,thick,dashed,->] (z)--(v);
  \draw[red!80!black,thick,dashed,->] (v)--(u);
  \draw[red!80!black,thick,dashed,->] (u)--(z);
 \fi
}
\end{tikzpicture}
\caption{The two graphs of \citet[Example~2.4(a)]{IVGardinerPraeger}.
Rows and columns are the two entries of a vertex. The neighbors
of \(\ast=(\infty,0)\) are the dots for \(D'\) and the squares
for \(D\). Read each marked cell as an arrow from its row to
its column. Transposition exchanges the two neighbor lists.}
\label{pent:fig-traces}
\end{figure}

This labels a side without a table. Adjacent faces have
four distinct eigenlines between them. The rotation
\(J_{r^2(a)}\) interchanges the faces since it interchanges
the endpoints and preserves orientation. Its fixed point
on the five-point line is therefore the missing fifth label
after the change of basis~\eqref{rf:four-basis}.

\paragraph{Putting the two lists together.}\label{pent:trace-cover}
Represent a vertex of \(Y\) by its two sums \((A,B)\).
Use the following bijection onto the disjoint union of the
two determinant fibers.
\begin{equation}\label{pent:trace-sections}
 (A,B)\longmapsto
 \begin{cases}
 A\in S_1 & B=A+tI,\\
 B\in S_0 & B=A+bI .
 \end{cases}
\end{equation}
There are no edges within either part since the two traces in
Proposition~\ref{pent:two-traces} differ. Across the parts the
two adjacency tests are the same equation
\[
        A\in S_1,\quad B'\in S_0,\qquad
                   \operatorname{tr}(AB')=0 .
\]
Indeed the other two coordinates are \(B=A+tI\) and
\(A'=B'+bI\). Changing the first coordinate alone to its
opposite now adds \(tI\) to the representative, and changing
the second alone adds \(bI\). The two polarities have become
scalar translations.

For example, the face in rows \(0,1,5\) has sum
\(\left(\begin{smallmatrix}b&t\\0&t\end{smallmatrix}\right)\).
Its two partners use rows \(2,3,7\) and \(4,10,11\),
respectively. Their sums are the face sum plus \(tI\) and \(bI\),
as in \eqref{pent:trace-sections}. In the second case the
representative is the projection onto the \(t\)-eigenline of
the face along its \(b\)-eigenline. The check in
\path{code/verify_matrix_four.py} reads the two tables,
compares the sixty rotations and tests the incidences on
all forty lifts.

\section{Simple bases of cross ratio covers in characteristic two}
\label{pent:even-covers}

The two dodecahedra in Proposition~\ref{pent:two-traces} are
isomorphic. Is that why they have the same canonical double
cover? Over eight elements the same construction gives two
\emph{nonisomorphic} graphs with a common cover. We shall
recover both graphs from the cover, without the field labels.

\citet[Example~2.4, pp.~526--527]{IVGardinerPraeger}
pass from the dodecahedron to larger projective lines.
Use the notation of \citet[Definitions~3.1--3.2 and
Remark~3.3, pp.~259--260]{IVCrossRatio}. Let \(k=\mathbb F_q\),
\(q=2^m\ge4\), \(L=\mathbb P^1(k)\), and let
\(d\in k\setminus\{0,1\}\). Write \(s(d)=[\mathbb F_2(d):\mathbb F_2]\).
The vertices of
\[
           \Gamma_d=\mathrm{CR}(q;d,s(d))
\]
are the ordered pairs \(xy\) of distinct points of \(L\).
Join \(xy\) to \(zw\) if the entries are all distinct and
\([x,y;z,w]=d\). There is just one prescribed cross ratio.
The valency is \(q-1\), since the neighbors of
\(\infty\,0\) are the pairs \(z\,(dz)\), \(z\in k^\times\).
For \(q=4\) see also \citet[p.~759]{IVZhouDesigns}.

Write \(K_d\) for the canonical double cover. It has two
copies of the ordered pairs, joined across copies by this
same rule. Reversing pairs on one side changes \(d\) to
\(d^{-1}\). Thus the covers are isomorphic. The isomorphism
criterion for the \emph{bases} is already in
\citet[Theorems~7.1(a)(v) and~7.2, pp.~270--271]{IVCrossRatio}.
Here each allowed orbit of cross ratios has size one and \(d\ne-1\), so the exception for
lexicographic products does not apply. Their proof determines
the automorphism group by controlling the overgroups of a
projective group, first on unordered pairs and then on ordered
pairs \citep[Proposition~6.5 and Theorem~6.6, pp.~269--270]{IVCrossRatio}.
The question for the cover allows two initially independent
permutations. It also asks whether there can be any other
simple base, of whatever construction.

\begin{theorem}\label{pent:even-theorem}
The graph \(K_d\) is connected. Its only polarities are
the exchange of the copies and this exchange followed by
reversal of every pair. Consequently all simple graphs with
canonical double cover \(K_d\) are represented by
\(\Gamma_d,\Gamma_{d^{-1}}\). There is a single isomorphism
class precisely when
\begin{equation}\label{pent:reciprocal}
                  d^{2^j}=d^{-1}\quad\text{for some }j .
\end{equation}
Precisely in that case \(K_d\) has automorphisms beyond
the lifts of the base automorphisms and the exchange of copies.
\end{theorem}

Thus at \(q=4\) an extra symmetry identifies the two bases.
At \(q=8\) every possible \(d\) has order seven, and the powers
of two modulo seven are \(1,2,4\). There are two bases and
every automorphism of the cover descends through either one.
For the general relation between polarities and simple bases
see \citet[Propositions~2--3, p.~2]{IVImrichPisanski},
\citet[Theorem~4.6 and Remark~4.9, pp.~7--8]{IVMizzi}
and Proposition~\ref{ivp:polarity}. The term \emph{unstable}
for the base refers to the extra automorphisms of its cover.

\subsection{How to recover the projective line}
\label{pent:recover-line}
Put \(c=(1-d)^{-1}\) and \(\delta=c(c+1)\).
Identify both copies with the rank-one projections
\(E_{xy}\) by \eqref{pent:projection-ratio}. Thus the rule
is \(\operatorname{tr}(PQ)=c\), where \(c\ne0,1\).

\begin{lemma}\label{pent:one-common}
Two different vertices in one part have exactly one common
neighbor if and only if the corresponding arrows concatenate
to a path on three distinct letters, in one order or the other.
\end{lemma}

\begin{proof}
Put \(P=\operatorname{diag}(1,0)\). Write the second vertex
and a neighbor of \(P\) as
\[
 Q=\begin{pmatrix}s&a\\b&1+s\end{pmatrix},\qquad
 R=\begin{pmatrix}c&u\\v&1+c\end{pmatrix}.
\]
The three equations are
\[
        ab=s(1+s),\qquad uv=\delta,\qquad
        av+bu=1+s .
\]
When \(s=1\), exactly one of \(a,b\) is nonzero and the
last equation is impossible. When \(s=0\), the reversed
pair has \(a=b=0\) and no solution. Every other pair with
\(s=0\) has exactly one of \(a,b\) nonzero. This fixes one
of \(u,v\) and then the other, giving just one solution. These are precisely the pairs
sharing a letter in opposite positions without being reverses.
Finally for \(s\ne0,1\) we must solve
\[
             bu^2+(1+s)u+a\delta=0 .
\]
Both end coefficients are nonzero and the derivative is the
nonzero constant \(1+s\). The roots therefore give either
zero or two neighbors. This last distinction uses characteristic
two.
\end{proof}

Join two arrows on one side by this intrinsic test and call the
resulting graph \(J\). The arrows \(xy\) and \(yx\) have no
common neighbor in \(J\). All other distinct pairs have one,
\(q-2\), or two, according as they concatenate, have the same
initial or final point, or are disjoint. Indeed for \(xy,yz\)
the common arrow is \(zx\). For \(xy,xz\) it is any \(wx\)
with \(w\) outside the triple. For \(xy,zw\) the choices are
\(yz,wx\). This recovers reversal.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,every node/.style={font=\small}]
\foreach \p/\lab in {0/x,1.3/y,2.6/z} {
  \node (n\lab) at (\p,0) {\(\lab\)};
}
\draw[->,thick] (nx)--(ny);
\draw[->,thick] (ny)--(nz);
\draw[->,blue,thick] (nz) to[bend left=40] (nx);
\node at (1.3,-1.05) {\(1\)};
\begin{scope}[xshift=4.4cm]
\node (x) at (1.1,0) {\(x\)};
\node (y) at (2.4,.43) {\(y\)};
\node (z) at (2.4,-.43) {\(z\)};
\node (w) at (0,0) {\(w\)};
\draw[->,thick] (x)--(y);
\draw[->,thick] (x)--(z);
\draw[->,blue,thick] (w)--(x);
\node at (1.2,-1.05) {\(q-2\)};
\end{scope}
\begin{scope}[xshift=8.5cm]
\node (x) at (0,.4) {\(x\)};
\node (y) at (2,.4) {\(y\)};
\node (z) at (2,-.4) {\(z\)};
\node (w) at (0,-.4) {\(w\)};
\draw[->,thick] (x)--(y);
\draw[->,thick] (z)--(w);
\draw[->,blue,thick] (y)--(z);
\draw[->,blue,thick] (w)--(x);
\node at (1,-1.05) {\(2\)};
\end{scope}
\end{tikzpicture}
\caption{Common neighbors in \(J\). The black arrows are given,
the blue arrows are the possibilities. In the middle \(w\)
ranges outside the three given letters. Only reversal gives zero.
The count defining \(J\) itself is in \(K_d\)
(Lemma~\ref{pent:one-common}).}\label{pent:fig-arrows}
\end{figure}

The graph \(J\) is connected. Even \(xy,yx\) are joined by
the walk \(xy,yz,zw,wy,yx\) on four distinct letters.
Each step in \(J\) lifts to two steps in \(K_d\).
Hence \(K_d\) is connected, and its two parts are determined
up to exchange.

Pass to unordered pairs. Two are adjacent in the quotient of
\(J\) exactly when they meet in one point. The stars of size
\(q\) recover the letters, since a pairwise intersecting
family without a common point lies in a triangle.
Once those letters are fixed, an automorphism can only reverse
the order over some unordered pairs. The two edges above any
adjacency form a matching, forcing the same choice at both ends.
Thus each side recovers its own copy of \(L\), up to a
permutation and a simultaneous reversal.

Finally, among all entries of all neighbors of \(xy\) in
\(K_d\), exactly \(x,y\) are absent, by the list at
\(\infty\,0\). This identifies the unordered pairs on the two
sides, hence their stars. We have recovered a \emph{single}
permutation of the letters. Only the two reversals can still
be chosen separately.

\subsection{The field automorphism and the two polarities}
\label{pent:even-polarities}
Suppose an isomorphism \(K_d\longrightarrow K_e\) preserves the
parts. The size of either part determines \(q\). Write \(g\)
for the common permutation and \(i,j\in\{0,1\}\) for the two
reversals. On applying \(g\) alone, a quadruple of cross ratio
\(d\) must acquire the value \(e\) if \(i=j\), and \(e^{-1}\)
otherwise. Call that value \(d'\).

\paragraph{One prescribed value.}\label{pent:one-ratio}
Here we use the inversion argument of
\citet[proof of Theorem~2.14, pp.~609--610]{ivHK}.
Their main theorem on a set of cross ratios assumes invariance
under field automorphisms and a proper generated subfield
\citep[p.~602]{ivHK}. Neither is needed here, since
we know the image of one value. Compare the midpoint argument
in Lemma~\ref{ivl:bothsides}. In the present characteristic
we use a prescribed affine division instead.

Normalize \(g\) by a projectivity on the target to fix
\(\infty,0,1\), and call the result \(f\).
Taking the first entry at infinity gives
\[
       f((1-d)x+dy)=(1-d')f(x)+d'f(y).
\]
This holds also for \(x=y\). Setting first \(x=0\) and then
\(y=0\) shows that the two summands can be prescribed
independently, so \(f\) is additive. Inversion is a projectivity, so the conjugate of \(f\) by
inversion also takes \(d\) to \(d'\) on quadruples. It
is therefore additive too, giving
\[
  f\left(\frac{ab}{a+b}\right)
   =\frac{f(a)f(b)}{f(a)+f(b)}\qquad (ab(a+b)\ne0).
\]
Take \(b=z+a\), with \(z\ne0\). Cancelling \(f(a)\) gives
\(f(a^2/z)=f(a)^2/f(z)\), also true at \(a=0,z\).
First \(z=1\) gives squares, then \(a=1\) gives inverses.
Every element is a square, so the same formula gives
multiplication. Hence \(f=\sigma\) is a field automorphism
and \(d^\sigma=d'\).

Consequently \emph{all} part-preserving isomorphisms are
given by a projective semilinear map \(g\) with field part
\(\sigma\), and reversals \(i,j\), subject just to
\begin{equation}\label{pent:ratio-action}
 d^\sigma=
 \begin{cases}
 e & i=j,\\
 e^{-1} & i\ne j.
 \end{cases}
\end{equation}
Sufficiency follows by taking cross ratios.
Composition with exchange gives the remaining isomorphisms.
For \(d=e\) the maps with \(i=j\) are precisely the diagonal
lifts of base automorphisms. This proves the assertion about
extra symmetries.

\paragraph{Eliminating the other involutions.}\label{pent:ratio-absolute}
Compose a part-preserving map for \(e=d\) with exchange.
Its square acts on letters by \(g^2\) and on orders by
\(i+j\) modulo two. For an involution we need \(g^2=1\)
and \(i=j\), so \(d^\sigma=d\). We show that any nonidentity
\(g\) of this kind gives an absolute vertex, that is, a vertex
adjacent to its image. It suffices to attain both \(d\) and
\(d^{-1}\) as
\[
                         [x,y;g x,g y].
\]

If \(g\) is projective, a nonscalar representative with
scalar square has a single eigenline, since squaring in
\(k\) is bijective. Taking this line to infinity puts \(g\)
in the form \(z\mapsto z+1\) after rescaling. At \(x=0,y=a\)
the value is \(1/(1+a)^2\), running through
\(k\setminus\{0,1\}\) for \(a\ne0,1\).

Otherwise \(\sigma\) has order two. Write \(k_0=k^\sigma\).
Move a pair of points exchanged by \(g\) to \(0,\infty\).
Then \(g(z)=h/z^\sigma\) with \(h\in k_0^\times\), since its
square is the identity. At \(x=\infty,y=a\) the value is
\(h/(aa^\sigma)\). The norm maps onto \(k_0^\times\) by
cyclicity, so we obtain both required values, each different
from \(1\). In particular all four entries are distinct.

Only \(g=1\) remains. Both choices of the common reversal
work since an arrow shares both entries with its reverse.
Their quotients have parameters \(d,d^{-1}\). Conjugating
exchange by a part-preserving map adds \(i+j\) to the
reversal on both sides. By \eqref{pent:ratio-action} the
two polarities are conjugate exactly under
\eqref{pent:reciprocal}. Proposition~\ref{ivp:polarity}
now proves Theorem~\ref{pent:even-theorem}.
\hfill\(\square\)

\paragraph{The incidence in projective three-space.}\label{pent:split-quadric}
The matrix description makes all these symmetries visible.
Write \(S_0\) for the projections and
\(S_\delta=S_0+cI\) for the trace-one matrices of determinant
\(\delta\). They give points and planes, respectively, in
\(\mathbb P(M_2(k))\), by
\[
          P\longleftrightarrow[P],\qquad
          B\longleftrightarrow\{[X]:\operatorname{tr}(XB)=0\}.
\]
This is \(K_d\) since \(B=Q+cI\) gives the condition
\(\operatorname{tr}(PQ)=c\). On the rank-one quadric
\(\det X=0\) the two rulings specify image and kernel.
They are the two factors of the Segre surface
\citep[Part III, pp.~79--80]{IVPepe}. The trace-zero section
is the diagonal conic where image equals kernel. Removing it
leaves exactly the ordered pairs. In the configuration at
\(q=4\), the three points in a distinguished plane form a
directed triangle. They share neither image nor kernel and
hence cannot lie on a line, since a line meeting the quadric
in three points is contained in it. Thus the planes here
play a different role from the lines of the embedding in
\(W(3)\) of \citet[pp.~6--7]{IVBokowskiVM}.

For either \(r=c,c+1\) the form
\[
         (X,Y)\longmapsto
          \operatorname{tr}(XY)+r\operatorname{tr}(X)\operatorname{tr}(Y)
\]
realizes one of the two polarities. Indeed
\(X\mapsto X+r\operatorname{tr}(X)I\) is a self-adjoint
involution for the perfect trace pairing, hence the form
is nonsingular. The two maps take \(P\) to \(P+rI\) on
plane labels. Neither has an absolute point in \(S_0\).

In fact every part-preserving automorphism extends to the
ambient space. If \(g\) is represented by \(G\) and \(\sigma\),
use
\[
        X\longmapsto G X^\sigma G^{-1}
                  + i\operatorname{tr}(X)^\sigma I .
\]
The trace pairing changes by \(\sigma\), so this formula
also acts on plane labels. Since \(c^\sigma=c+i+j\) by
\eqref{pent:ratio-action}, on \(B=Q+cI\) it gives exactly
the reversal \(j\) in the second copy. Conversely any
projectivity preserving the configuration acts projectively
on the letters up to reversal. Indeed it permutes the
rulings, recognizable as lines containing \(q\) selected
points. After possible reversal, its restriction to a line
of one ruling is a projectivity on the other coordinate.
The missing point is the unique remaining rational point
of that line. Hence the common permutation of letters is
projective. Thus even when the polarities are conjugate,
their exchange requires a nontrivial field automorphism
in this realization.

The calculations in \path{code/verify_cross_covers.py}
test the common-neighbor criterion for all parameters over
four, eight and sixteen elements. Of the fourteen parameters
over sixteen elements, six permit exchange. Two have order
three and four have order five, since \(2\) is minus one
modulo three and \(2^2\) is minus one modulo five. No power
of two is minus one modulo fifteen.
\section{Two independent parts with a matching of nonedges}
\label{sec:bidiscrete-graphs}

Grothendieck introduces this graph with its two independent parts
and explicitly records the exceptional choice when each part has
two vertices. The following statement distinguishes the category
with this decomposition retained from the category of underlying
graphs \cite[scan~47]{GrothCote74}.

A \emph{bidiscrete decomposition of order \(n\geq1\)} of a
finite simple graph is an unordered pair \(\{A,A'\}\) of
independent, disjoint \(n\)-element vertex sets covering the
graph, such that cross-nonadjacency is the graph of a bijection
\(A\to A'\). Let \(\mathcal B_n\) be the groupoid of graphs
admitting such a decomposition, with graph isomorphisms as arrows,
and let \(\mathcal B_n^{\mathrm{dec}}\) retain the decomposition
as part of the object and require arrows to preserve it as an
unordered pair. Write \(\mathrm{Ens}_r\) for the groupoid of
\(r\)-element sets and bijections.

\begin{theorem}[The matching-complement graph and its small cases]
\label{thm:bidiscrete-matching-complement}
For \(n\geq1\), there is a natural equivalence
\[
 \mathcal B_n^{\mathrm{dec}}
 \simeq \mathrm{Ens}_2\times\mathrm{Ens}_n.
\]
Its model for a two-element set \(D\) and an \(n\)-element set
\(X\) has vertex set \(D\times X\) and adjacency
\[
 (d,x)\sim(e,y)\quad\Longleftrightarrow\quad d\ne e
 \ \hbox{and}\ x\ne y.
\]
The unordered decomposition is intrinsic when \(n=1\) or
\(n\geq3\); in these cases the same equivalence holds for
\(\mathcal B_n\), and
\[
 \operatorname{Aut}(G)\cong S_2\times S_n.
\]
When \(n=2\), the graph is a disjoint union of two edges and
has exactly two admissible unordered decompositions. Its full
automorphism group is
\[
 (C_2\times C_2)\rtimes S_2
 \cong D_8,
\]
where \(D_8\) has order eight, whereas the stabilizer of either
decomposition is \(S_2\times S_2\) of order four. Forgetting
the decomposition is then not a full functor.

If order zero is admitted at the level of underlying graphs,
the sole graph is empty and its automorphism group is trivial.
The product \(\mathrm{Ens}_2\times\mathrm{Ens}_0\) describes
instead an empty graph with an independently remembered abstract
two-element set of formal parts; its automorphism group has order
two. These two groupoids are not equivalent.
\end{theorem}

\begin{proof}
Given a bidiscrete decomposition, let \(D=\{A,A'\}\) be
its two-element set of parts and let \(X\) be the set of
its cross-nonadjacent pairs. Each vertex lies in exactly one
such pair. The map
\[
 v\longmapsto\bigl(\text{the part containing }v,
                      \text{the nonedge pair containing }v\bigr)
\]
is a bijection from the vertex set to \(D\times X\).
Vertices in one part are nonadjacent. In different parts they
are nonadjacent exactly when they belong to the same matched
pair. This proves the stated edge rule. Conversely, the model
has the two fibres \(\{d\}\times X\) as independent parts,
and its cross-nonadjacent pairs are the fibres \(D\times\{x\}\).

A decomposition-preserving graph isomorphism sends parts to
parts and matched nonedge pairs to matched nonedge pairs, inducing
bijections of \(D\) and \(X\). Its value at \((d,x)\) is
forced by those two induced bijections, since the intersection
of a part and a matched pair is a singleton. Conversely, any
pair of such bijections gives a graph isomorphism of the models.
These constructions are inverse on arrows. On objects, the
vertex map above identifies the reconstructed model with the
original decomposed graph; the two fibres of each reconstructed
coordinate set identify naturally with its original elements.
The identifications commute with all the arrows just described,
so both composites are naturally isomorphic to the respective
identity functors. This proves the equivalence and identifies
the decomposition-preserving automorphism group with
\(\operatorname{Sym}(D)\times\operatorname{Sym}(X)\).

For \(n\geq3\), the model graph is connected. Two distinct
vertices \((d,x),(d,y)\) in the same part have a common neighbor
\((e,z)\), with \(e\ne d\) and \(z\notin\{x,y\}\).
Vertices in opposite parts with unequal second coordinates are
adjacent. For the remaining pair \((d,x),(e,x)\), choose
distinct \(y,z\) different from \(x\); then
\[
 (d,x),\ (e,y),\ (d,z),\ (e,x)
\]
is a path. A connected bipartite graph has a unique unordered
bipartition: after choosing the part of one vertex, the parity
of the distance to it forces the part of every other vertex.
Every bidiscrete decomposition is a bipartition, so it is unique.
Every graph isomorphism therefore preserves that intrinsic pair
of parts, and the preceding equivalence applies to unmarked
graphs. If \(n=1\), the graph consists of two isolated vertices.
Its only partition into two singleton parts is still unique,
and its full automorphism group is \(S_2=S_2\times S_1\).

For \(n=2\), label the two edges \(E,F\). An admissible
independent part contains one endpoint of each edge. There are
four ordered choices of that part, paired by taking the
complement, hence two unordered decompositions. Equivalently,
a bijection \(f:E\to F\) gives the two independent parts
\(\{u,f(u)\}\), \(u\in E\); its inverse is recovered
by reading which endpoints of \(E,F\) lie in the same part.
The two bijections thus give exactly the two decompositions.
All graph automorphisms can independently swap the endpoints
of the two edges and can interchange the edges, giving the
wreath product \(C_2\wr S_2\) of order eight. Its subgroup
preserving one chosen decomposition has order four by the
already proved coordinate equivalence. Some graph automorphisms
therefore do not preserve that decomposition, which proves the
failure of fullness of the forgetful functor. The wreath product
is the symmetry group of a square: its order-four element is
a simultaneous edge interchange and one endpoint swap, and an
endpoint swap conjugates this element to its inverse. Hence it
is \(D_8\).

For \(n=0\), the vertex set is empty and admits only its
identity bijection. Its two empty subsets do not form an
intrinsic two-element set of distinct parts. If an abstract
two-element index set \(D\) is retained separately, both
permutations of \(D\) act on this added datum, while the
underlying empty graph is fixed. Thus forgetting the datum
loses a nontrivial automorphism and cannot be an equivalence.
\end{proof}

For \(n=3\), the model is connected, two-regular and has six
vertices, so it is an ordinary hexagon. This identifies its
three matched nonedge pairs with the three opposite vertex pairs
and its two independent parts with the two alternating triads.
The general product model therefore agrees with the ordinary
hexagon coordinates used above.

\paragraph{The source's category convention.}
\label{par:bidiscrete-source-scope}
The opening definition on scan~47 includes a decomposition into
two independent parts. Its later categorical observation is
therefore correct for positive order when that datum is retained,
as in \(\mathcal B_n^{\mathrm{dec}}\). The same page already
states the exceptional nonuniqueness at order two and describes
the choice by a bijection between the two segments. The theorem
makes the associated arrows explicit. If one instead forgets
the decomposition at order two, the full automorphism group
doubles; the product of set groupoids then describes the marked
objects, rather than the unmarked graph. This is a necessary
category convention, not an unequivocal error attributed to the
manuscript. The source does not explicitly discuss zero; the
empty-graph distinction above applies only if zero is admitted
\cite[scan~47]{GrothCote74}.
\chapter{Coverings, hexagon torsors and polygon duality}
\label{ch:hexagon-torsors-polygons}

This chapter develops Grothendieck's covering diagram, the two
orientation torsors and the symmetric incidence model on
cote~74, scans~73--77. It then proves the odd-polygon duality,
the twice-odd product and the exact subgroup interpretations of
the finite diagrams on scans~78--81
\cite[scans~73--81]{GrothCote74}.

\section{The covering diagram of triads and their hexagons}
\label{sec:cubic-covering-diagram}

Retain the cubic-line graph \(\Gamma\). A \emph{large hexagon}
here is a linked six-cycle whose vertices are independent triads;
an \emph{ordinary hexagon} is an induced six-cycle on vertices
of \(\Gamma\). Write \(\mathcal T\) for its \(720\) triads,
\(\mathcal H\) for its \(120\) large hexagons, and
\(\mathcal P\) for its \(40\) three-grid partitions. Let
\(\Omega\) be the opposition involution on triads, and set
\[
 \mathcal D=\mathcal T/\langle\Omega\rangle.
\]
Thus \(\mathcal D\) consists of \(360\) opposed pairs. Let
\(\mathcal C\) consist of a grid with one of its two parallel
families of three independent triads, so \(|\mathcal C|=240\).
The canonical grid belonging to a large hexagon \(H\) is
\(N_1(T)\) for any one of its triads \(T\). This is the grid
complementary to the two grids occupied by the two alternating
families of \(H\).

\begin{theorem}[The covering diagram and its recovered fibres]
\label{thm:cubic-covering-diagram}
There is a natural diagram of finite coverings
\[
\begin{array}{ccc}
 \mathcal T&\xrightarrow{\ 2\ }&\mathcal D\\
 {\scriptstyle3}\downarrow&&\downarrow{\scriptstyle3}\\
 \mathcal C&\xrightarrow{\ 2\ }&\mathcal H\\
 &&\downarrow{\scriptstyle3}\\
 &&\mathcal P.
\end{array}
\]
The top map takes an opposed pair. The left map takes the parallel
family of a triad in its unique grid. The right map takes the
large hexagon containing an opposed pair. The middle horizontal
map adjoins the opposed family to the given family, and the last
map takes the distinguished partition of a large hexagon.
The square is Cartesian, with inverse
\[
 (\{T,\Omega T\},F)\longmapsto
       \text{the unique member of }\{T,\Omega T\}\text{ lying in }F.
\]
For each \(P\in\mathcal P\), the six elements of
\(\mathcal C_P\) identify naturally with the orderings of the
three-element set \(\mathcal H_P\). Thus \(\mathcal C\to
\mathcal P\) is the principal \(S_3\)-cover associated with
\(\mathcal H\to\mathcal P\).

The two three-sheeted coverings
\(\mathcal D\to\mathcal H\to\mathcal P\), restricted to
any chosen \(P\), recover a nine-element set in three fibres
of size three. Its two-element partial-section graph is naturally
isomorphic to \(\Gamma\), with its selected grid partition.
The reconstruction is defined on isomorphisms and has both natural
inverse composites. Under the triad--ordinary-hexagon bijection,
the same diagram applies with \(\mathcal T\) replaced by the
\(720\) ordinary hexagons.
\end{theorem}

\begin{proof}
Fix a partition and its three-element label set \(L\), writing
its coordinate fibres as \(I_\alpha\), \(\alpha\in L\).
The grid \(X_\alpha\) is the product of the two fibres whose
labels differ from \(\alpha\). Its large hexagon is \(H_\alpha\).
For \(i\in I_\alpha\) and \(\beta\ne\alpha\), let
\(T_{i,\beta}\) be the coordinate triad in \(X_\beta\)
whose \(I_\alpha\)-coordinate is \(i\). If \(\gamma\)
is the remaining label, opposition sends
\(T_{i,\beta}\) to \(T_{i,\gamma}\). The two alternating
families of \(H_\alpha\) are
\[
 F_{\alpha,\beta}=\{T_{i,\beta}:i\in I_\alpha\},
 \qquad F_{\alpha,\gamma}=\{T_{i,\gamma}:i\in I_\alpha\}.
\]
The established coordinate-triad classification proves these
identifications for every partition.

In these coordinates the four fibres of the square are precisely
\[
\begin{array}{c|l}
 \mathcal H_P&\alpha\in L\\
 \mathcal D_P&(\alpha,i),\quad i\in I_\alpha\\
 \mathcal C_P&(\alpha,\beta),\quad\alpha\ne\beta\\
 \mathcal T_P&(i,\beta),\quad i\in I_\alpha,\ \alpha\ne\beta.
\end{array}
\]
The maps delete the indicated extra coordinate. Consequently the
square is a fibre product, and the intersection formula in the
statement is its inverse. The degrees are \(2,3,3,2\),
respectively. A large hexagon determines its complementary grid,
which belongs to a unique partition, so the bottom map has degree
three. These formulas give the full cardinalities, including
\(40\cdot6=240\) and \(40\cdot18=720\).

Map \(F_{\alpha,\beta}\) to the ordering
\((H_\alpha,H_\beta,H_\gamma)\). Here the first member is
the large hexagon formed by that family and its opposed family;
the second is the large hexagon corresponding to the underlying
grid \(X_\beta\); and the third is the remaining member.
Every ordering occurs exactly once, so this is a natural
bijection with the principal ordering torsor. In particular,
the map \(\mathcal C\to\mathcal H\) in the square selects
the first member. Forgetting just the underlying grid would
select the second member, a different specified projection.

For the reconstruction, let \(I_\alpha\) now denote intrinsically
the three opposed pairs in \(H_\alpha\). If \(v\in X_\alpha\),
there is exactly one triad through \(v\) in each of the two
parallel families of this grid. Their opposed pairs belong to
\(I_\beta\) and \(I_\gamma\). Send \(v\) to this
partial section of the fibres over \(\{\beta,\gamma\}\).
Conversely, an opposed pair in \(I_\beta\) has exactly one
of its triads in \(X_\alpha\), and similarly for a pair in
\(I_\gamma\). Those two triads are a row and a column of
\(X_\alpha\), meeting in exactly one vertex. Their intersection
is the inverse map. Within one grid the edge rule is inequality
in both coordinates; between grids it is equality in their shared
coordinate. Hence this bijection is a graph isomorphism, by the
proved partial-section model.

An isomorphism preserving the selected partition sends large
hexagons, opposed pairs, families and their intersections to the
corresponding objects. It therefore induces a bijection of the
three labels and of each fibre, and commutes with the vertex map
above. Conversely such fibre bijections act on all partial
sections and give a partition-preserving graph isomorphism. The
vertex intersection construction and the fibre opposed-pair
construction return their original elements. These are the two
natural inverse composites; no identification is inferred merely
from the numerical degrees. Finally, the ordinary-hexagon map
and its four-neighbor inverse are natural, so they transport the
whole diagram as asserted.
\end{proof}

\section{Two orientation torsors attached to one triad}
\label{sec:independent-hexagon-orientations}

For a three-element set \(X\), let \(O(X)\) be the two
three-cycles on \(X\); inversion exchanges them. For a cycle,
its orientation torsor is the two choices of a successor
permutation around the cycle. These are two-element torsors for
\(C_2\), with reversal as the nonidentity action.

\begin{proposition}[The small and large hexagon orientations]
\label{prop:independent-hexagon-orientations}
Let \(T=T_{i,\beta}\), with \(i\in I_\alpha\), and let
\(\gamma\) be the third fibre label. Its ordinary hexagon
\(h=P(T)\setminus T\) and its large hexagon \(H_\alpha\)
have the natural models
\[
 h\simeq I_\gamma\times(I_\alpha\setminus\{i\}),
 \qquad H_\alpha\simeq I_\alpha\times\{\beta,\gamma\}.
\]
Thus
\[
 O(h)\simeq O(I_\gamma),\qquad
 O(H_\alpha)\simeq O(I_\alpha)
                    \simeq I_\alpha\setminus\{i\}.
\]
The stabilizer of \(T\) acts on these two orientation torsors
with image \(C_2\times C_2\). In particular, no identification
between the torsors is natural for marked cubic-line graphs
\((\Gamma,T)\).
\end{proposition}

\begin{proof}
For a three-set \(X\) and a two-set \(E\), the graph with
vertex set \(X\times E\) and inequalities in both coordinates
is a six-cycle. If \(c\in O(X)\) and \(\iota\) exchanges
\(E\), then \(c\times\iota\) is a successor around that
cycle: it takes a vertex to a neighbor and has a single orbit
of length six. Its inverse corresponds to \(c^{-1}\). This
identifies the two orientations naturally with \(O(X)\).

The two displayed product models follow directly by deleting
one row from \(X_\beta=I_\alpha\times I_\gamma\), and by
listing the two families of \(H_\alpha\). The pointed
three-set identification \(O(I_\alpha)\to
I_\alpha\setminus\{i\}\) is \(c\mapsto c(i)\), a bijection
natural under bijections fixing the distinguished point.

A transposition of \(I_\gamma\), acting trivially on the
other fibres, preserves \(T\) as a set. It reverses \(O(h)\)
and fixes \(O(H_\alpha)\). Exchanging the two elements of
\(I_\alpha\setminus\{i\}\), while fixing the other fibres,
also preserves \(T\); it fixes \(O(h)\) and reverses
\(O(H_\alpha)\). These are graph automorphisms by the
partial-section rules, so the two independent exchanges occur.
A natural identification would commute with the first one,
which has a nontrivial action on exactly one of the two sets.
This is impossible. The same argument excludes any equivariant
map between these two two-element torsors.
\end{proof}

\section{The symmetric incidence model of a hexagon}
\label{sec:symmetric-hexagon-torsors}

For two two-element torsors \(E,E'\), write
\[
 E\wedge E'=(E\times E')/((a,b)\sim(\bar a,\bar b)).
\]
It is a two-element torsor, with the nonidentity action induced
by exchanging either one factor. A minus sign on \(O(X)\)
means inversion of its cyclic permutation.

\begin{theorem}[Hexagon incidence, torsor duality and Cartesian covers]
\label{thm:symmetric-hexagon-torsor-model}
The groupoid of ordinary combinatorial hexagons is naturally
equivalent to the groupoid of data
\[
 (X,E,E',\varphi),\qquad |X|=3,\quad |E|=|E'|=2,
 \qquad \varphi:E\wedge E'\overset\sim\longrightarrow O(X),
\]
with compatible bijections as morphisms. Its vertices and edges
are respectively \(X\times E\) and \(X\times E'\), with
incidence
\[
 (x,a)\in(y,b)\quad\Longleftrightarrow\quad
 y=\varphi([a,b])(x).
\]
The set \(X\) identifies canonically with both the opposite
vertex pairs and the opposite edge pairs; \(E,E'\) are the
two alternating classes of vertices and edges. Duality sends
these data to
\[
 (X,E',E,-\varphi\circ\sigma),
\]
where \(\sigma:E'\wedge E\to E\wedge E'\) exchanges factors.
Its square is the natural identity under the vertex--edge
identification of the double dual. Automorphisms are precisely
\[
 (u,b,c)\in\operatorname{Sym}(X)\times\{\pm1\}^2,
 \qquad bc=\operatorname{sgn}(u),
\]
and this group is \(S_3\times C_2\).

Set \(O=O(X)\) and
\[
 Q=\{(a,b,o)\in E\times E'\times O:
                  \varphi([a,b])=o\}.
\]
Each projection of \(Q\) to a product of two of \(E,E',O\)
is a bijection. Each corresponding pair square over a point,
each pair square of \(X\times Q\) over \(X\), and each
vertical rectangle obtained by multiplying a projection by
\(X\), is Cartesian. The two rows have objects of sizes
\(1,2,2,2,4\) and \(3,6,6,6,12\). The twelve-element set
\(X\times Q\) is the set of a vertex with a cyclic orientation;
its quotient by the antipodal vertex exchange is \(X\times O\).
The actual incidence flags identify with the same twelve-element
set by
\[
 (x,a,b,o)\longmapsto\bigl((x,a),(o(x),b)\bigr).
\]
This formula specifies the incidence-edge projection separately
from the Cartesian product projection \((x,a,b,o)\mapsto(x,b)\).
\end{theorem}

\begin{proof}
In the proposed incidence model, fix an edge \((y,b)\).
For each of the two values of \(a\), its incident vertex is
\((\varphi([a,b])^{-1}(y),a)\). The two permutations are
inverse three-cycles, so their first coordinates are the two
elements of \(X\setminus\{y\}\). Thus each edge has two
distinct endpoints. Conversely, two vertices in different
\(E\)-classes with different \(X\)-coordinates are the two
endpoints of exactly one edge: its first coordinate is the third
element of \(X\), and its second coordinate is uniquely fixed
by the incidence equation. No other pair is joined. The underlying
graph is therefore the matching-complement six-cycle. In
particular, there are neither multiple edges nor loops.

For the converse construction, take an abstract six-cycle. Let
\(X\) be its three opposite vertex pairs and \(E\) its two
alternating vertex classes. Identify the vertex in a given pair
and class with \((x,a)\). The two edges avoiding both vertices
of an opposite pair are opposite edges; this gives a canonical
bijection between \(X\) and the opposite edge pairs. Let
\(E'\) be the two alternating edge classes. An edge is now
uniquely described by \((y,b)\), where \(y\) is the opposite
vertex pair it avoids.

For \(a\in E,b\in E'\), send \(x\in X\) to the first
coordinate of the unique edge in class \(b\) incident with
\((x,a)\). Each such edge has exactly one endpoint in class
\(a\), so this is a permutation of \(X\). It has no fixed
point, since the edge with coordinate \(x\) avoids the two
vertices of that pair. It is therefore a three-cycle. Exchanging
\(a\) gives its inverse: the two endpoints of an edge have the
two distinct first coordinates other than that of the edge.
Exchanging \(b\) also gives the inverse, since the two edges
at a vertex have different first coordinates. Consequently
simultaneously exchanging both leaves the permutation unchanged,
and the construction gives a torsor isomorphism
\(\varphi:E\wedge E'\to O(X)\).

All these sets and maps are intrinsic. A graph isomorphism
therefore induces compatible bijections of the data. Conversely,
compatible data bijections preserve the incidence equation and
induce the corresponding graph isomorphism. The vertex and edge
coordinate maps recover all original elements, while the
opposite-pair and alternating-class constructions recover the
original data. These give both natural inverse composites.

For duality, the equation \(y=\varphi([a,b])(x)\) is
equivalent to \(x=\varphi([a,b])^{-1}(y)\). This is exactly
the displayed dual model. The canonical opposite-pair
identification is the same in the two descriptions. Applying
the construction twice both exchanges factors twice and inverts
the cycle twice, returning all data and maps.

Conjugation by \(u\in S_3\) acts on \(O(X)\) by
\(\operatorname{sgn}(u)\); the two exchanges on \(E,E'\)
act on their contracted product by their product \(bc\).
Compatibility with \(\varphi\) is thus precisely
\(bc=\operatorname{sgn}(u)\). The projection to \((u,b)\)
is a group isomorphism with \(S_3\times C_2\), its inverse
being \((u,b)\mapsto(u,b,\operatorname{sgn}(u)b)\).

In \(Q\), any two coordinates determine the third uniquely:
the first two determine \(o\), while \(\varphi\) and the
torsor action solve uniquely for either missing two-set
coordinate. This proves all three product identifications.
Their pair squares are therefore fibre products. Multiplying
by \(X\) gives the corresponding three fibre products over
\(X\); the vertical rectangles are fibre products by the
usual map \(X\to\{*\}\), as is also verified by their
explicit tuples. The degrees are two in the torsor directions
and three in the \(X\)-direction.

A point of \(X\times Q\) is equivalently a vertex
\((x,a)\) and an orientation \(o\in O(X)\), because the
remaining coordinate \(b\) is determined. The antipodal map
of the oriented hexagon exchanges \(a\), fixes \(x,o\),
and hence exchanges \(b\) as well. Its quotient is
\(X\times O\). Finally the incidence equation gives the
stated flag bijection; its inverse reads \(x,a,b\) from a
flag and sets \(o=\varphi([a,b])\). In the Cartesian cover,
the edge coordinate is \((x,b)\). In the incidence flag it
is \((o(x),b)\). These formulas make the two projections
unambiguous. The actual frame set has the two further Cartesian
presentations
\[
 \mathrm{Fr}\simeq(X\times E)\times_X(X\times O),
 \qquad
 \mathrm{Fr}\simeq(X\times E')\times_X(X\times O),
\]
where the lower maps from \(X\times O\) are respectively
\((x,o)\mapsto x\) and \((x,o)\mapsto o(x)\).
The first inverse solves for \(b\) from \(a,o\); the second
solves for \(a\) from \(b,o\), with the compatibility
\(y=o(x)\). Both are unique by the torsor equation.
Using the same first-coordinate projection in both squares
would instead lose commutativity for the incidence-edge map.
\end{proof}

\section{Odd cycles and twice-odd cycles}
\label{sec:odd-polygon-duality}

Let \(\mathrm{Pol}_n\), \(n\geq3\), be the isomorphism
groupoid of ordinary simple cycles of length \(n\). The dual
cycle has the edges as its vertices, adjacent when they meet.
The canonical double-dual identification sends the pair of
edges meeting at a vertex back to that vertex.

\begin{theorem}[Canonical odd-polygon duality]
\label{thm:odd-polygon-canonical-duality}
For \(n=2m+1\geq3\), the unique edge whose two endpoints
are at distance \(m\) from a vertex defines a natural
isomorphism \(\delta_P:P\to P^*\). In numbered cycle
coordinates it is
\[
 i\longmapsto\{i+m,i+m+1\}\pmod n.
\]
It is natural under all polygon isomorphisms and satisfies
\(\delta_{P^*}\circ\delta_P=1_P\) under the canonical
double-dual identification. It is the unique natural
vertex-to-edge identification. For an even simple cycle of
length at least four, no such natural identification exists.
\end{theorem}

\begin{proof}
The vertices at maximum distance \(m\) from \(i\) are
\(i+m,i-m=i+m+1\), and they are joined by an edge.
This proves the intrinsic characterization and the coordinate
formula. Consecutive vertices give consecutive edges, so the
map is a graph isomorphism. The characterization by distance
commutes with every polygon isomorphism, proving naturality.
If \(e_j=\{j,j+1\}\), the dual cycle has vertices \(e_j\)
in cyclic order. The opposite edge of \(e_{i+m}\) in the
dual is the pair
\(\{e_{i+2m},e_{i+2m+1}\}=\{e_{i-1},e_i\}\), whose
common original vertex is \(i\). This proves the double-dual
identity.

Every cycle automorphism is determined by the image of a vertex
and a chosen neighbor; propagating around the cycle shows that
all automorphisms are rotations and reflections. The reflection
fixing \(i\) in an odd cycle fixes exactly one edge, its
opposite edge. Any natural vertex-to-edge map must commute with
this reflection and hence must select that edge. In an even
cycle the reflection through a vertex and its antipodal vertex
fixes no edge as a set: in coordinates fixing zero, an edge
\(\{j,j+1\}\) would require \(2j+1=0\pmod n\), impossible
for even \(n\). No automorphism-equivariant map from vertices
to edges can then exist, so no natural identification exists.
\end{proof}

\begin{theorem}[The product decomposition of a twice-odd polygon]
\label{thm:twice-odd-polygon-product}
For odd \(m\geq3\), there is a natural equivalence
\[
 \mathrm{Pol}_{2m}\simeq\mathrm{Pol}_m\times\mathrm{Ens}_2.
\]
It sends a cycle to its quotient by antipodal vertex pairs and
to its unordered two-element set of bipartition classes. Its
inverse has vertices \(V(Q)\times E\), with adjacency
\[
 (x,a)\sim(y,b)\quad\Longleftrightarrow\quad
 x\sim_Q y\ \hbox{and}\ a\ne b.
\]
Both constructions are functorial on isomorphisms and have the
natural inverse vertex map
\[
 v\longmapsto([v],\text{the bipartition class of }v).
\]
Consequently \(\operatorname{Aut}(C_{2m})\cong
\operatorname{Aut}(C_m)\times C_2\). In particular, the
hexagon groupoid is \(\mathrm{Ens}_3\times\mathrm{Ens}_2\).
\end{theorem}

\begin{proof}
The antipode of a cycle of length \(2m\) is its unique vertex
at distance \(m\), so the antipodal map is intrinsic and
commutes with isomorphisms. Its quotient is an \(m\)-cycle.
The two bipartition classes are intrinsic as an unordered pair,
since the original graph is connected and bipartite. Because
\(m\) is odd, antipodal vertices have different colors.
Each antipodal pair therefore has exactly one vertex in each
class, proving that the displayed vertex map is a bijection.
Adjacent vertices project to adjacent quotient vertices and
have different colors. Conversely, the two edges above a
quotient edge are antipodal to one another; their endpoints
realize exactly the two pairs of different colors. This proves
the claimed edge rule and gives a graph isomorphism.

Conversely, take an \(m\)-cycle \(Q\) and a two-set \(E\).
Choose temporarily one of the two successor permutations \(r\)
of \(Q\), and let \(\iota\) exchange \(E\). The permutation
\((x,a)\mapsto(r(x),\iota(a))\) follows an edge in the
constructed graph and has order \(\operatorname{lcm}(m,2)=2m\).
Its orbit therefore contains all \(2m\) vertices, and its
inverse gives their other neighbor. The graph is a single
cycle. Its antipodal map is the \(m\)-th power, namely
\((x,a)\mapsto(x,\iota(a))\). Its quotient is naturally
\(Q\), and its two color classes are naturally \(E\).
These conclusions are independent of the temporary orientation.

An isomorphism of cycles induces the quotient and bipartition
bijections. Conversely, an isomorphism of \(Q\) and a bijection
of \(E\) act on their product and preserve the edge rule.
The displayed vertex map commutes with these arrows; the quotient
and color-class identifications in the inverse model recover
the original data. They provide both natural inverse composites
and the asserted full automorphism product. For \(m=3\),
a triangle is exactly a three-element set with all distinct
vertices adjacent, giving the final groupoid equivalence.
The restriction \(m\geq3\) is necessary for the stated
category of simple polygons: an order-two bigon is not one of
its objects.
\end{proof}

\section{Dihedral subgroups and the finite covering diagrams}
\label{sec:dihedral-subgroups}

Use the convention
\[
 D_{2n}=\langle r,s\mid r^n=s^2=1,\ srs=r^{-1}\rangle,
 \qquad |D_{2n}|=2n,
\]
for the automorphism group of an \(n\)-cycle, \(n\geq3\).
Thus the square and hexagon groups have orders eight and twelve.
For the list of subgroups, their indices and their conjugacy
classes see \citet[Theorems~3.1 and~3.3, Example~3.5]{IVDihedralII},
who writes \(D_n\) for our \(D_{2n}\). We include the normalizers
to recover the automorphisms of the marked objects in
\citet[scans~78--81]{GrothCote74}. Every element
is uniquely \(r^a\) or \(r^a s\), \(a\bmod n\).

\begin{theorem}[Complete dihedral subgroup classification]
\label{thm:dihedral-subgroup-classification}
For every divisor \(d\mid n\), set
\[
 R_d=\langle r^d\rangle,\qquad
 K_{d,a}=\langle r^d,r^a s\rangle\quad(a\in\mathbb Z/d\mathbb Z).
\]
Every subgroup of \(D_{2n}\) occurs exactly once in these
lists. The orders and indices are
\[
 |R_d|=n/d,\quad[D_{2n}:R_d]=2d,\qquad
 |K_{d,a}|=2n/d,\quad[D_{2n}:K_{d,a}]=d.
\]
Each \(R_d\) is normal. For fixed \(d\), the \(K_{d,a}\)
form one conjugacy class if \(d\) is odd, and two classes
indexed by the parity of \(a\) if \(d\) is even. No rotation subgroup is conjugate to a subgroup containing a
reflection, and subgroups belonging to different values of
\(d\) are not conjugate. Hence the total number of subgroups is
\[
 \tau(n)+\sigma(n),
\]
and the number of conjugacy classes of subgroups is
\[
 \tau(n)+\sum_{d\mid n}\gcd(2,d).
\]
Moreover
\[
 N(K_{d,a})=
 \{r^k:d\mid2k\}\ \cup\
 \{r^b s:d\mid2(b-a)\},
\]
so \(|N(K_{d,a})|=(2n/d)\gcd(2,d)\) and
\(N(K_{d,a})/K_{d,a}\) has order \(\gcd(2,d)\).
For the transitive left \(D_{2n}\)-set \(D_{2n}/J\), the
maps \(gJ\mapsto gn^{-1}J\) give the natural isomorphism
\[
 \operatorname{Aut}_{D_{2n}}(D_{2n}/J)\cong N(J)/J.
\]
In particular, for \(J=R_d\) this quotient is
\(D_{2n}/R_d\), the dihedral quotient of order \(2d\).
\end{theorem}

\begin{proof}\label{thm:dihedral-subgroup-classification:proof}
A subgroup contained in \(\langle r\rangle\) is the unique
cyclic subgroup \(\langle r^d\rangle\) for one divisor
\(d\mid n\). Otherwise choose a reflection \(r^a s\)
in it, and let its intersection with the rotation group be
\(\langle r^d\rangle\). Multiplying any other reflection
\(r^b s\) by \(r^a s\) gives \(r^{b-a}\), so
\(b\equiv a\pmod d\). Conversely all such reflections
belong to the subgroup. It is exactly the disjoint union
\[
 \{r^{jd}\}\ \amalg\ \{r^{a+jd}s\},
 \qquad j\bmod n/d,
\]
which proves exhaustiveness, uniqueness and all orders.

Conjugation by \(r^k\) sends \(a\) to \(a+2k\), while
conjugation by \(s\) sends it to \(-a\), modulo \(d\).
For odd \(d\), addition by two is transitive on the residue
classes. For even \(d\), it is transitive on each parity
class, and negation preserves parity. This proves the precise
conjugacy assertion. Rotation subgroups are normal since both
rotations and reflections preserve them. Their rotation
intersections and the presence or absence of a reflection are
conjugacy invariants, excluding any further identifications.
The number of rotation subgroups is \(\tau(n)\), and for
each \(d\) there are \(d\) subgroups \(K_{d,a}\), giving
\(\tau(n)+\sigma(n)\). Counting the just described classes
gives the second formula.

The same conjugation formulas show that a rotation \(r^k\)
normalizes \(K_{d,a}\) exactly when \(2k=0\pmod d\), and
that a reflection \(r^b s\) does so exactly when
\(2(b-a)=0\pmod d\). Each congruence has \(\gcd(2,d)\)
solutions modulo \(d\), each with \(n/d\) lifts modulo
\(n\). This proves the normalizer formula. Its quotient
by \(K_{d,a}\) has the stated order, hence is trivial or
cyclic of order two.

Finally, a \(G\)-equivariant self-map of \(G/J\) is
specified by the image of \(J\). If it is bijective, this
image has exactly the same stabilizer \(J\); writing it as
\(n^{-1}J\) means precisely that \(n\in N(J)\). Conversely
such an \(n\) defines the bijection \(gJ\mapsto gn^{-1}J\).
Elements of \(J\) give the same map, and the inverse in the
formula makes composition correspond to multiplication in
\(N(J)/J\). This proves the claimed group isomorphism and
also explains the action convention. Normality of \(R_d\)
gives its displayed quotient description directly.
\end{proof}

\begin{corollary}[Square and hexagon subgroup counts and their markings]
\label{cor:square-hexagon-subgroup-counts}
The triangle, square and hexagon groups have respectively
\(6,10,16\) subgroups and \(4,8,10\) conjugacy classes of
subgroups. For the square and hexagon the distributions are
\[
\begin{array}{c|r|r|l}
 G&\text{index}&\text{number of subgroups}&
                         \text{sizes of conjugacy classes}\\ \hline
 D_8&1&1&1\\
     &2&3&1,1,1\\
     &4&5&1,2,2\\
     &8&1&1\\ \hline
 D_{12}&1&1&1\\
        &2&3&1,1,1\\
        &3&3&3\\
        &4&1&1\\
        &6&7&1,3,3\\
        &12&1&1.
\end{array}
\]
For a hexagon with the torsor data of
Theorem~\ref{thm:symmetric-hexagon-torsor-model}, its ten
transitive sets
\[
 \{*\},\quad X,\quad E,\quad E',\quad O,\quad Q,\quad
 X\times E,\quad X\times E',\quad X\times O,\quad X\times Q
\]
represent all ten conjugacy classes of subgroups by stabilizers.
The three two-element sets have distinct normal stabilizers of
index two. The four-element set has the unique subgroup of
index four as stabilizer. The three six-element sets have
respectively the two three-member reflection classes and the
single central subgroup as stabilizers. The square's analogous
vertex, edge, opposite-pair, orientation and frame diagram has
one representative of each of its eight conjugacy classes,
rather than all ten subgroups once.
\end{corollary}

\begin{proof}\label{cor:square-hexagon-subgroup-counts:proof}
For \(n=3,4,6\), the divisor formulas in the theorem give
\(2+4=6\), \(3+7=10\), and \(4+12=16\) subgroups.
The conjugacy-class formulas give \(4,8,10\), respectively.
Sorting the divisors by their stated indices gives every row
of the table. In particular, the square has four reflection
subgroups in two pairs, together with its central order-two
subgroup. The hexagon has six reflection subgroups in two
triples, together with its central order-two subgroup.

For the hexagon, write its group as \((u,b)\in S_3\times C_2\).
It acts on \(E\) by \(b\), on \(O\) by
\(\operatorname{sgn}(u)\), and on \(E'\) by
\(\operatorname{sgn}(u)b\). These three distinct characters
have three distinct normal kernels of order six. The stabilizer
of a point of \(X\) is \(S_2\times C_2\), of order four;
its three conjugates give the index-three class. The stabilizer
on \(Q\simeq E\times O\) is \(A_3\times\{1\}\), of
order three, the unique index-four subgroup.

For a fixed \(x\in X\), let \(t\) be the transposition
of the other two points. Stabilizers on \(X\times E\) are
\(\langle(t,1)\rangle\), and those on \(X\times E'\)
are \(\langle(t,-1)\rangle\). Each type has three conjugates.
On \(X\times O\), the stabilizer is the central subgroup
\(\{1\}\times C_2\). On \(X\times Q\) the stabilizer
is trivial, and the one-point set has the whole group. This
lists ten distinct conjugacy classes, exhausting the total.
The normalizer formula determines all equivariant automorphism
groups of these transitive sets: in the displayed order they
are
\[
 1,\quad1,\quad C_2,\quad C_2,\quad C_2,\quad
 C_2\times C_2,\quad C_2,\quad C_2,\quad S_3,\quad D_{12}.
\]

For the square, take \(r\) a quarter-turn and \(s\) a
reflection fixing a vertex. The two four-element sets of
vertices and edges have stabilizers \(\langle s\rangle\)
and \(\langle rs\rangle\), representing the two reflection
classes. Its two opposite-vertex pairs have stabilizer
\(\langle r^2,s\rangle\); its opposite-edge pairs have
stabilizer \(\langle r^2,rs\rangle\); its two orientations
have stabilizer \(\langle r\rangle\). These are the three
normal index-two subgroups. Frames modulo the antipode have
central stabilizer \(\langle r^2\rangle\); frames have
trivial stabilizer; and the base point has stabilizer \(D_8\).
They give exactly the eight conjugacy classes just counted.
A single chosen frame selects one subgroup from each reflection
class, whereas the remaining two conjugate reflection subgroups
are obtained by moving the frame. This is why the number of
actual subgroups is ten.
\end{proof}

\section{Source comparison and the scope of the diagrams}
\label{sec:polygon-torsor-source-comparison}

\paragraph{The two hexagon sets and the covering square.}
The primary image of scan~73 distinguishes \(720\) small
vertex hexagons, described there by pairs of parallel triads,
from \(120\) large hexagons of linked triads. The \(360\)
objects are opposed pairs of triads, the diagonals of the large
hexagons. The covering square in
Theorem~\ref{thm:cubic-covering-diagram} retains all these types
and gives every arrow and its inverse. In particular, a chosen
parallel family goes to the large hexagon formed with its
opposed family. Its underlying grid gives a different projection.
The six coorientations form the principal ordering torsor over
each of the forty partitions, as on the source page
\cite[scan~73]{GrothCote74}.

\paragraph{Orientation and duality.}
The fibre formulas on scans~75--76 give the two independent
orientation torsors proved above. The symmetric incidence equation
on scan~76 and the negative sign in the duality formula on scan~77
are retained. Inversion of the three-cycle is required when the
vertex and edge roles are exchanged. The odd-polygon statement
on scan~79 and its twice-odd product continuation on scan~80 are
proved for ordinary simple polygons in the specified range
\cite[scans~75--77,~79--80]{GrothCote74}.

\paragraph{The actual maps in a Cartesian diagram.}
\label{par:hexagon-frame-projection-scope}
The abbreviated frame diagrams on scans~77 and~80 require maps
as well as fibre sizes. The torsor model supplies all coordinate
product squares explicitly. For an incidence frame represented
by \((x,a,o)\), its actual edge has first coordinate \(o(x)\).
The second incidence-frame pullback therefore uses the map
\((x,o)\mapsto o(x)\) from the antipodal frame quotient.
This preserves the genuine Cartesian interpretation with its
specified maps; it does not identify an incident edge with the
untwisted product coordinate \((x,b)\). The latter avoids the
vertex's opposite pair and is never incident to that vertex.
We distinguish these natural maps instead of inferring
them from identical cardinalities
\cite[scans~76--77 and~80]{GrothCote74}.

\paragraph{Eight square classes and ten square subgroups.}
\label{sf:square-subgroup-count}
The last sentence of scan~79 says that the selected stabilizers
give every subgroup once and gives eight as their total number.
The square group actually has ten subgroups. Its four reflection
subgroups form two conjugate pairs; with its central order-two
subgroup, there are five order-two subgroups. The diagram selects
one representative of each of the eight conjugacy classes.
The nearby margin already notes the two pairs of conjugate
reflection subgroups. The corrected class interpretation retains
the eight geometric types of marked objects
\cite[scan~79]{GrothCote74}.

\paragraph{The source's later hexagon correction.}
\label{sf:hexagon-subgroup-counts}
At the foot of scan~78 the list for indices \(2,4,6\) gives
\(3,3,3\), with a cancelled \(7\) before the first \(3\).
The counts \(7,3,3\) fit the \emph{orders} \(2,4,6\) exactly.
For example the half-turn and the six reflections give seven
subgroups of order two. Their index is six. At the three
\emph{indices} the counts are \(3,1,7\). This explains the
possible change of convention proposed in
\citet[S2 and R2]{IVK74Geometry}, while leaving the reason
for the cancellation open. For the square compare the same
notes, S3 and R3. See also
\citet[item~1336 and claim~1639]{IVGeometry74}.

Scan~80 already gives the unique index-four
subgroup, and scan~81 correctly describes the index-six subgroups
as three conjugacy classes of sizes \(1,3,3\): the centre and
the two reflection classes. Those later corrections are retained.
The three index-two subgroups are distinct normal subgroups,
and the three index-three subgroups are conjugate, as the source
also specifies. The general subgroup theorem and its geometric
corollary distinguish actual subgroups, conjugacy classes, and
equivariant automorphisms of the associated transitive sets
\cite[scans~78,~80--81]{GrothCote74}.

\paragraph{The involution over a two-point fiber.}\phantomsection
\label{sf:hexagon-degree-two}%
The last parenthesis on scan~81 marks an arrow with \(2\)
and speaks of order three
\citep[scan~81]{GrothCote74}. If this gloss refers to that
arrow, the indicated fixed-point-free involution has a direct
explanation \citep[S4]{IVK74Geometry}. For a map of transitive
\(G\)-sets with two points in each fiber, send each point to the
other point of its fiber. Every \(g\in G\) takes partners to
partners, so the exchange is equivariant and has order two.
In the notation of Theorem~\ref{thm:dihedral-subgroup-classification},
write the map as \(G/J\to G/K\) with \([K:J]=2\).
Then \(J\) is normal in \(K\), and the exchange comes from
\(K/J\subseteq N_G(J)/J\). For the same two polygons inside
the group on five letters see p.~\pageref{prof:five-centralizers}.
\chapter{Squares and canonical grid envelopes}
\label{ch:cubic-square-envelopes}

A square means an induced four-cycle; an anti-square means an
induced \(2K_2\). A triad is an independent triple, and an
ordinary triangle a three-vertex clique. We use the checked
twenty-seven-point graph and its full group \(W\) from
Theorem~\ref{thm:cubic-sixers-weyl-action}, its induced grids,
and the intrinsic marked-grid reconstruction of
Theorem~\ref{thm:cubic-shadow-reconstruction}.

Grothendieck's square markings and shadows occur on cote~74,
scans~82--83, and his nine-point envelope on scans~85--86.
The general envelope question on scan~84 is distinguished below
from these constructions; the product and duality notes on
scan~87 have explicitly stated morphism types
\cite[scans~82--87]{GrothCote74}.

All graphs here are simple and loopless. The notation
\(\operatorname{Emb}_{\mathrm{ind}}\) means injective maps
preserving both adjacency and nonadjacency. Natural groupoid
comparisons use graph isomorphisms as arrows. A grid will be
presented as the rook graph \(A\times B\), with both factors
of size three; no canonical choice of such a presentation is
asserted. This graph is isomorphic to the complementary-rook
model used in the earlier partial-section coordinates.

\section{Centers, side shadows, and marked squares}

\begin{proposition}[Centers, shadows, and square markings]
\label{prop:cubic-square-markings}
An abstract nine-point grid \(X\) has nine induced squares.
Every square \(C\) has a unique center \(o\) outside it and
nonadjacent to all its vertices, and
\[
 C=\{x\in X\setminus\{o\}:x\not\sim o\}.
\]
The four remaining points map bijectively to the four sides of
\(C\) by \(y\mapsto N_X(y)\cap C\). Two such points are
adjacent exactly when their sides are opposite; all four are
adjacent to \(o\). These constructions are natural.

For a fixed abstract grid \(X\), the following correspondences
are bijections, with all forgetful maps retaining the stated data:
\begin{enumerate}
\item A square with one chosen diagonal corresponds to a pointed
triad \((T,o)\). Its diagonal is \(T\setminus\{o\}\),
and its square is \(C(o)\).
\item A square with one chosen vertex \(u\) corresponds to the
ordered triad \((o,u,v)\), where \(v\) is the opposite vertex
of the square. It equivalently corresponds to a square with
one oriented diagonal \((u,v)\).
\item A square with one chosen side \(e\) corresponds to the
directed edge \((o,y_e)\), where \(y_e\) is the unique
outside point with side shadow \(e\).
\item A square with an oriented side is the same as a square
with a chosen incident vertex--side flag: the marked vertex
is the initial endpoint of the side.
\end{enumerate}
All these bijections commute with graph isomorphisms of grids.
The grid automorphism group has order \(72\). It is transitive
on squares, and the stabilizer of a square restricts isomorphically
to its dihedral group \(D_8\). Every marking type below forms
one orbit, with the indicated stabilizer.
\[
\begin{array}{l|r|r|r}
\text{marking}&\text{choices per square}&\text{objects in }X&
 |\Stab_{\operatorname{Aut}(X)}|\\\hline
\text{none}&1&9&8\\
\text{one diagonal}&2&18&4\\
\text{one vertex}&4&36&2\\
\text{oriented diagonal}&4&36&2\\
\text{one side}&4&36&2\\
\text{oriented side}&8&72&1\\
\text{incident vertex--side flag}&8&72&1\\
\text{cyclic orientation of the square}&2&18&4
\end{array}
\]
\end{proposition}

\begin{proof}
Use the rook presentation \(X=A\times B\), where both factors
have size 3 and two distinct vertices are adjacent if and only if
one coordinate agrees. Then every induced square is
\[
 C=A'\times B',\qquad |A'|=|B'|=2.
\]
Indeed, consecutive edges of an induced four-cycle cannot use
the same coordinate, since the third point would then be adjacent
to the first. Starting from \((a_1,b_1),(a_1,b_2)\), its
other two vertices are consequently \((a_2,b_2),(a_2,b_1)\).
Conversely every such rectangle is an induced four-cycle. There
are \(\binom32^2=9\) squares.

Write \(A\setminus A'=\{a_0\}\),
\(B\setminus B'=\{b_0\}\). The center of this square is
\(o=(a_0,b_0)\). It is the unique point outside \(C\)
nonadjacent to every point of \(C\). Intrinsically,
\[
 C=C(o)=\{x\in X\setminus\{o\}:x\not\sim o\}.
\]
Thus taking the center and taking the four nonneighbors are
mutually inverse natural bijections between squares and points.

The remaining four vertices are
\[
 Y=X\setminus(C\cup\{o\})
   =(A'\times\{b_0\})\amalg(\{a_0\}\times B').
\]
Every \(y\in Y\) has exactly two neighbors on \(C\), which
form one side of the square. The map
\[
 y\longmapsto N(y)\cap C
\]
is a bijection from \(Y\) to the four sides \(E(C)\).
For example \((a,b_0)\) maps to the row-side
\(\{(a,b):b\in B'\}\). Two members of \(Y\) are adjacent
if and only if their sides are opposite, or equivalently disjoint.
All four are adjacent to \(o\). These assertions follow directly
from the rook rule and characterize all adjacencies between the
three parts \(C,Y,\{o\}\).

The six independent triads in a rook grid are the graphs of the
six bijections \(A\to B\). Every nonadjacent pair lies in
exactly one of them: the unused first and second coordinates
determine its third point. This gives the following natural maps.

A diagonal consists of two nonadjacent points of \(C\); adding
the center gives the independent triple using all three first
and second coordinates. Conversely a pointed triad's two other
points are opposite vertices of the centered square. This proves
the first assertion and both inverse maps. Ordering those two
other points proves the second; a chosen vertex of the square
already determines its opposite, so provides exactly that order.

The side-shadow construction proves the third forward map.
For its inverse, start with an ordered adjacent pair \((o,y)\).
Then \(y\) lies in the four-point set \(N_X(o)\), and
\(N(y)\cap C(o)\) is its unique corresponding side. Thus both
composites are identities. The fourth assertion has the immediate
inverse taking an incident vertex as the initial endpoint.
Centers, opposites, neighborhoods, and unique triad completions
are intrinsic graph constructions, proving naturality throughout.

The automorphism group of the grid is
\((S_3\times S_3)\rtimes C_2\), of order 72. It is transitive
on its nine squares. The stabilizer of a square restricts
isomorphically to its dihedral group \(D_8\), of order 8.
One can see this directly in coordinates; alternatively the
canonical extension theorem below gives the inverse to restriction.
The complete local marking counts and stabilizer orders are those in the statement.
Here \(\Stab\) denotes a setwise stabilizer retaining each
marking as specified. Each row is one orbit: \(D_8\) acts
transitively on the indicated choices within one square. An
oriented side, or an incidence flag, fixes an automorphism of
the square uniquely, giving the trivial stabilizer in those rows.

Equal cardinalities do not identify the different marking types.
For example, the stabilizer of a chosen diagonal is a four-group,
whereas the stabilizer of a cyclic orientation is cyclic of
order 4. Thus these two eighteen-element \(\operatorname{Aut}(X)\)-sets
are not naturally equivalent. A chosen vertex and a chosen side
also give different reflection stabilizers. The explicit maps
above, rather than a guessed interpretation of an overwritten
subscript in the manuscript diagrams, specify exactly what is
being compared.
\end{proof}

\section{The canonical nine-point envelope}

For an abstract square \(C\), define
\[
 P(C)=V(C)\amalg E(C)\amalg\{o\}.
\]
Its adjacency is as follows. Original vertices retain their
cycle edges. Two side-vertices are adjacent exactly when their
sides are opposite. A vertex and a side-vertex are adjacent
exactly when they are incident in the square. The point \(o\)
is adjacent to all four side-vertices and to no original vertex.
There are no further edges.

\begin{theorem}[The grid envelope and its universal extension]\label{thm:cubic-square-envelope}
\(P(C)\) is a nine-point grid naturally containing \(C\).
For every abstract grid \(X\), restriction gives a natural
bijection
\[
 \operatorname{Iso}(P(C),X)\longrightarrow\operatorname{Emb}_{\mathrm{ind}}(C,X).
\]
More generally, let \(H\) be a graph satisfying the following
two hypotheses:
\begin{enumerate}
\item[(U1)] Every edge belongs to exactly one ordinary triangle.
\item[(U2)] For every ordinary triangle and every vertex outside
it, that vertex has exactly one neighbor on the triangle.
\end{enumerate}
Then restriction is a natural bijection
\[
 \operatorname{Emb}_{\mathrm{ind}}(P(C),H)\longrightarrow\operatorname{Emb}_{\mathrm{ind}}(C,H).
\]
For graphs satisfying these hypotheses as objects and induced
embeddings as arrows, this is an explicit representation of
the functor \(H\mapsto\operatorname{Emb}_{\mathrm{ind}}(C,H)\) by \(P(C)\).
Moreover \(P\) gives an equivalence between the groupoid of
abstract squares and the groupoid of grids with a distinguished
induced square, with restriction as its inverse.
\end{theorem}

\begin{proof}
Label the cycle in circular order by \(v_0,v_1,v_2,v_3\),
and its sides by \(e_i=\{v_i,v_{i+1}\}\), with indices modulo 4.
An explicit rook-grid isomorphism is
\[
\begin{array}{c|rrrrrrrrr}
 &v_0&v_1&v_2&v_3&e_0&e_1&e_2&e_3&o\\\hline
 &00&01&11&10&02&21&12&20&22.
\end{array}
\]
Checking equality of a coordinate gives precisely the stated
adjacency rule. In particular \(P(C)\) is a grid and \(C\)
is an induced square in it. A square isomorphism extends to
\(P(C)\) by its induced permutation of sides and by fixing
the new center, so \(P\) is a well-defined functor on square
groupoids.

First, for a square embedded in a grid, the unique center and
side shadows already constructed give the inverse extension:
map the four original vertices by the given embedding, each
side to its unique side-shadow point, and \(o\) to the center.
The adjacency rules show that this is a graph isomorphism.
Every extension must use those same points, so it is unique.

We prove the stronger statement by direct triangle completion.
In a graph satisfying (U1)--(U2), two disjoint triangles have
a perfect matching of cross edges. Each point has a unique
neighbor on the other triangle, and the condition is symmetric.
Label them \(T=\{t_1,t_2,t_3\}\) and
\(U=\{u_1,u_2,u_3\}\), with matching edges \(t_iu_i\).
Let \(w_i\) complete that edge to its unique triangle.
The \(w_i\)'s are outside \(T\cup U\): a different point
of either triangle is not adjacent to both endpoints of a
matching edge. They are distinct, since equality would give
an outside point two neighbors on \(T\). Each \(w_i\) has
no neighbor on \(T\cup U\) other than \(t_i,u_i\).
For \(i\ne j\), apply (U2) to the triangle
\(\{t_j,u_j,w_j\}\) and the outside point \(w_i\): its
unique neighbor there must be \(w_j\). Hence the \(w_i\)'s
form a triangle. The nine points form the three-by-three rook
graph, with rows \(T,U,\{w_i\}\) and the three matched
columns. No extra edge is possible by (U2). This grid is unique
because each \(w_i\) is the forced completion of \(t_iu_i\).

Now let the given square have circular vertices \(a,b,c,d\).
Complete its opposite edges \(ab,cd\) to triangles
\(\{a,b,p\}\), \(\{c,d,q\}\). Their extra points are
outside the square. The second triangle is disjoint from the
first: for example \(c\), already adjacent to \(b\), cannot
also be adjacent to \(p\) by (U2), so \(p\ne q\).
Their cross matching contains \(a\sim d\), \(b\sim c\),
and hence \(p\sim q\). The preceding construction produces
a grid containing the square. Its four side-shadow points are
the unique triangle completions of \(ab,bc,cd,da\), and its
center is the unique triangle completion of the opposite-side
edge \(pq\). Therefore every extension of \(C\) to a copy
of \(P(C)\) must use exactly these same points and the same
labels. This proves existence and uniqueness of the extension.

The restriction and extension composites are identities on each
vertex. An embedding of target graphs carries each uniquely
specified triangle completion to the corresponding completion;
an isomorphism of the source square carries its sides and
opposites to those of the new square. Hence the bijections are
natural in both variables at the stated morphism types.
Finally \(P(C)\), a rook grid, itself satisfies (U1)--(U2):
the unique triangle of an edge is its row or column, and a
point outside that line has one neighbor on it. Thus the
representing object belongs to the asserted target category.

The groupoid of abstract squares is equivalent to the groupoid
of pairs \((X,C')\) consisting of a grid and a distinguished
induced square: send \(C\) to \((P(C),C)\), and recover
the square in the opposite direction. The preceding unique
point maps give both natural inverse comparisons, and every
square isomorphism extends uniquely. This is an equivalence
with the \emph{marked} grid groupoid. Forgetting the square is
not fully faithful: its stabilizer has order 8 whereas the full
grid group has order 72.
\end{proof}

This proof is valid for infinite targets as well as finite ones,
provided the two axioms hold. Targets with no square embeddings
give empty sets on both sides. No implicit nonempty-image or
generic-position assumption is needed.

The morphism convention matters. In a target satisfying (U1),
an injective edge-preserving map from \(C\) or \(P(C)\)
is already induced: every nonadjacent pair in either source has
two distinct common neighbors, so making its image adjacent
would put that target edge in two triangles. Thus those two
usual embedding conventions agree here. Arbitrary homomorphisms
do not have the same extension property. Fold the square onto
one target edge \(a\sim b\), mapping its vertices alternately
to \(a,b\). Every side-vertex of \(P(C)\) would then have
to map to the unique third point of that edge's triangle.
Opposite side-vertices are adjacent, so their equal images would
require a loop. Therefore this square homomorphism does not extend.

\section{Squares in the cubic targets}

\begin{proposition}[Squares in the cubic configuration]
\label{prop:cubic-square-envelopes}
Every induced square in the twenty-seven-point cubic-line graph
\(S\) lies in exactly one induced nine-point grid. There are
\(1080\) such squares. For every square, the numbers of outside
vertices with respectively zero, one and two neighbors on it are
\[
 (|N_0(C)|,|N_1(C)|,|N_2(C)|)=(1,12,10);
\]
no outside vertex has more than two square neighbors.
The full group \(W\) acts transitively on squares, and
\[
 \operatorname{Stab}_W(C)\cong D_8\times S_3.
\]
Restriction onto \(\operatorname{Aut}(C)\) has kernel \(S_3\).
Each type of marked square is one orbit, with counts and
stabilizers as follows.
\[
\begin{array}{l|r|r}
\text{square marking in }S&\text{number}&|W\text{-stabilizer}|\\\hline
\text{none}&1080&48\\
\text{one diagonal}&2160&24\\
\text{one vertex}&4320&12\\
\text{oriented diagonal}&4320&12\\
\text{one side}&4320&12\\
\text{oriented side}&8640&6\\
\text{incident vertex--side flag}&8640&6\\
\text{cyclic orientation}&2160&24
\end{array}
\]
Restriction of induced embeddings from \(P(C)\) to \(C\)
is a bijection for target \(S\) and for each of its fifteen-point
Kneser configurations. Every such Kneser configuration contains
\(90\) squares; every ambient square lies in exactly three
Kneser configurations.
\end{proposition}

\begin{proof}
The established twenty-seven-point graph satisfies (U1), because its
strongly regular parameter \(\lambda\) is 1. It also satisfies
(U2). A vertex outside a triangle cannot have two neighbors on
it, since that would give an edge a second common neighbor.
Each triangle vertex has eight neighbors off the triangle;
these three disjoint sets have total size 24, exhausting its
complement. Thus every outside point has exactly one neighbor.
Theorem~\ref{thm:cubic-square-envelope} therefore proves directly that every
induced square in \(S\) is in a unique grid.

There are exactly 1080 such squares. Indeed \(S\) has
\(27\cdot16/2=216\) unordered nonadjacent pairs. The five
common neighbors of such a pair form an independent set: an
edge among them would have the original two vertices as distinct
common neighbors, contradicting \(\lambda=1\). Every choice
of two of those five points completes the original pair to an
induced square. Every square is counted twice, once per diagonal,
so its number is
\[
 216\binom52/2=1080.
\]
This agrees with \(120\cdot9\), now with the uniqueness of
its grid already proved constructively, not inferred from the
coincidence of two totals.

The group \(W\) is transitive on squares: it is transitive on
grids, and its grid stabilizer induces the full grid group,
which is transitive on the nine squares. The setwise square
stabilizer therefore has order 48. More precisely, its unique
containing grid and the already established shadow quotient give
\[
 W_C\cong D_8\times S_3.
\]
The first factor is the actual square automorphism group; the
second permutes the omitted three-set and fixes the entire
containing grid pointwise. Thus restriction to the square is
surjective with kernel \(S_3\), of order 6. The full ambient marking counts and stabilizers follow from the local table without changing any marking convention.
Each row is one orbit, since the first factor \(D_8\) is
transitive on its within-square markings. The kernel explains
why unique grid extension does not reconstruct a marked
27-point ambient graph from the abstract square alone.

The smaller fifteen-point target \(\operatorname{KG}(6,2)\) also satisfies the
two axioms. An edge consists of disjoint two-sets, and the
remaining two-set completes its unique triangle. A triangle
is a perfect matching of the six labels. Every other pair
meets exactly two of its three members and is disjoint from
the third, giving exactly one neighbor on the triangle.
Consequently every square in this target has its unique grid
envelope inside the same target. Its ten grids give exactly 90
squares. For the 9-point grid the theorem is the first special
case already proved; for the 3-point triangle both embedding
sets are empty. These claims concern precisely specified graphs
and embedding maps, without importing an unspecified broader
class of ``polyhedral graphs.''

For the asserted outside-neighbor distribution, an outside
vertex cannot be adjacent to three consecutive vertices of
the square: it and the middle one would have two common
neighbors, contrary to \(\lambda=1\). There are \(23\)
outside vertices and \(4(10-2)=32\) edges from the square
to its complement. Each of the four square edges has one
outside common neighbor, and each diagonal has three, since
its other two common neighbors are on the square. Counting
pairs of square neighbors at an outside point gives
\(4+2\cdot3=10\) points with two neighbors. The remaining
counts are \(32-2\cdot10=12\) and \(23-10-12=1\).
The square's unique grid has precisely three containing Kneser
configurations by Theorem~\ref{thm:cubic-pair-graph-envelope}.
The unique extension inside each Kneser target proves that these
are also exactly the Kneser configurations containing the square.

\end{proof}

\section{Anti-squares and complement duality}

\begin{proposition}[Anti-squares and complement-dual envelopes]
\label{prop:cubic-square-duality}
In a nine-point grid, every induced \(2K_2\) is the neighborhood
of a unique point \(o\). Taking the four neighbors and taking
the four nonneighbors of \(o\) give a natural correspondence
between anti-squares and squares.

Let \(C^*\) be the square whose vertices are the sides of
\(C\), two vertices being adjacent when their sides meet.
There is a natural isomorphism
\[
 P(C)^{\mathrm c}\longrightarrow P(C^*)
\]
sending each old side to the corresponding dual vertex, each
old vertex to the dual side formed by its two nonincident
sides, and the center to the center.

In the full twenty-seven-point graph \(S\), there are \(270\)
induced anti-squares. Each has a unique common neighbor and
lies in exactly four of the \(120\) induced grids.
\end{proposition}

\begin{proof}
Call an induced graph \(2K_2\) on four points an anti-square.
In a grid every anti-square is \(N_X(o)\) for a unique point
\(o\). One direct proof in rook coordinates is as follows.
Its two edges cannot be parallel: two disjoint row-edges with
no cross adjacency would require four distinct column labels.
Thus one edge is horizontal and one vertical. The row of the
first avoids both row labels of the second, and the column of
the second avoids both column labels of the first. Their unique
intersection \(o\) is adjacent to all four points, and these
are exactly its four neighbors. This proves the assertion,
including uniqueness. Thus there are nine anti-squares, and
\[
 C(o)\longleftrightarrow N_X(o)
      =X\setminus(C(o)\cup\{o\})
\]
is a natural square--anti-square correspondence in a fixed grid.

Define the dual square \(C^*\) to have vertex set \(E(C)\),
with adjacency when two distinct sides meet. It is again a
four-cycle. There is a natural isomorphism
\[
 P(C)^{\mathrm c}\longrightarrow P(C^*),
\]
where superscript \(\mathrm c\) denotes graph complement. It sends the
old side-vertex \(e\) to the corresponding original vertex
of \(C^*\), sends the center to the new center, and sends
an original vertex \(v\) to the dual side formed by the two
sides of \(C\) \emph{not} incident to \(v\). Those two
sides meet at the opposite vertex, so they are indeed a side
of \(C^*\).

The map is bijective. On old side-vertices, complementation
changes opposite-side adjacency into incident-side adjacency,
as required for \(C^*\). On old original vertices,
complementation leaves exactly the opposite-vertex pairs;
their associated dual sides are disjoint, as required for
side-vertices of \(P(C^*)\). A mixed pair is adjacent in
\(P(C)^{\mathrm c}\) precisely when the original vertex is not incident
with the side, exactly the incidence condition under the map.
Finally the center's incidences are exchanged in the required
way. The inverse sends a dual side whose members meet at \(w\)
to the original vertex opposite \(w\). All descriptions use
intrinsic incidence and opposition, so commute with every square
isomorphism. This is the typed natural dual-envelope comparison.

Its ambient scope must be retained. An anti-square in the full
27-point graph does not determine a unique grid. Its two edges
complete to triangles with the same third point: if their third
points differed, a point on the first edge, nonadjacent to both
endpoints of the second, would have to be adjacent to its third
point by (U2), and the first edge's unique completion would
force those third points to agree. Thus an anti-square is the
four off-center points of two distinct triangles through a
point \(o\). Each point is on five triangles, giving
\[
 27\binom52=270
\]
anti-squares. Their center is forced by the unique completion
of either edge, so this count has no repetitions.

Each such anti-square lies in exactly four grids. Its two
triangles through \(o\) must belong to any containing grid.
Write them as \(T=\{o,a,b\}\) and \(L=\{o,c,d\}\).
Choose any of the four triangles \(M=\{a,e,f\}\) through
\(a\) other than \(T\). The unique-neighbor rule makes the
cross edges between \(\{c,d\}\) and \(\{e,f\}\) a perfect
matching; relabel so they are \(ce,df\). Complete those edges
to triangles \(\{c,e,g\}\), \(\{d,f,h\}\). The same rule
forces \(g,h\) to be distinct, adjacent to \(b\), and adjacent
to each other. The three rows \(T,\{c,e,g\},\{d,f,h\}\)
and columns \(L,M,\{b,g,h\}\) form the unique grid with
these choices; no other adjacency is permitted by (U2).
Conversely every grid containing \(T,L\) determines its other
triangle through \(a\), giving exactly that choice of \(M\).
Thus the four choices are distinct and exhaustive. The 120 grids have
nine anti-squares each and these 270 configurations have four
extensions apiece. Thus a claim of unique anti-square extension
to this ambient graph would be false; the natural dual identity
above complements the target graph as well and makes no such claim.
\end{proof}

\section{Graph operations and self-complementarity}

The graph product displayed on source 87 is the Cartesian one:
its vertices are tuples, and an edge changes exactly one
coordinate along an edge of that factor. On graph isomorphisms
this is a functor. Its complement-dual operation can be defined
without categorical ambiguity by
\[
 H_1\mathbin\star H_2=(H_1^{\mathrm c}\mathbin\square H_2^{\mathrm c})^{\mathrm c}.
\]
These are specified graph operations. Their names alone do not
establish universal product or coproduct properties in a category
with unspecified morphisms.

The exact product rules and their functoriality are proved in
Theorem~\ref{thm:cartesian-complement-graph-operations}.
That theorem also gives the grid's self-complementarity by
the three-cycle instance of Miller's equal-odd-cycle isomorphism
\cite[\S5, Proposition~4, p.~1520]{Miller1968CategoricalProduct}.
We use that established existence result and address naturality
here.

\begin{proposition}[Self-complementarity and its naturality boundary]
\label{prop:cubic-grid-complement-scope}
There is no natural isomorphism from the identity functor to
graph complementation on the groupoid of unmarked grids.
Equivalently, no family of grid isomorphisms
\(X\longrightarrow X^{\mathrm c}\) commutes with all
isomorphisms of unmarked grids.
\end{proposition}

\begin{proof}
Such a natural map would commute with every automorphism of a
fixed grid. The stabilizer of a point has three orbits of sizes
\(1,4,4\), namely that point, its neighbors and its other
nonneighbors; its only fixed point is the original point.
A commuting map must therefore fix each point, so is the
identity, which cannot reverse adjacency. Thus there is no
such natural self-complementing map on the unmarked-grid
groupoid. The explicit natural map to \(P(C^*)\) above is
unaffected: its source square is changed to its dual, not identified with it. No source error is inferred
from the mere existential self-complementarity assertion.
\end{proof}

\section{The general envelope question}
\label{sec:cubic-general-envelope-question}

The source 84 heading explicitly poses a question about finite
graphs having an envelope. The page's examples and diagrams do
not specify a complete class of admissible envelopes, a choice
of arrows, and a universal property sufficient to define a
general construction on all finite graphs. The precise square
envelope theorem above answers its already typed special case.
It supplies a further valid target class through (U1)--(U2),
whose morphisms and both inverse maps have been stated.

A blanket extension property over \emph{all} finite graphs
cannot be substituted for those hypotheses. Take the target
to be the four-cycle \(C\) itself: its identity is a square
embedding, while a nine-point graph cannot embed in it. Nor may arbitrary homomorphisms replace embeddings, as
the folding counterexample already shows even for targets
satisfying the two triangle axioms. These are counterexamples
to particular stronger formulations, not refutations of the
source's open-ended question.

The general graph-envelope category consequently remains an unresolved specification at this scope. This proof asserts
no classification of arbitrary finite graphs with envelopes.
Likewise no further theorems are drawn from the source's overwritten marking subscripts and cancelled constructions;
the explicit marking types in Proposition~\ref{prop:cubic-square-markings}
state the exact completed marking comparison.

\section{Exact finite controls}

The square controls below were made by a standalone program.
It reads no other
workspace proof, program, or certificate. It constructs the
rook graph directly, enumerates all four-subsets for squares
and anti-squares, checks every center and side-shadow map,
and verifies the bijections with all pointed and ordered
independent triples and all directed edges. It constructs all 72
rook automorphisms and checks the complete marking orbits and
stabilizers, the explicit \(P(C)\)-to-rook isomorphism, the
dual-complement map, and the point-stabilizer fixed-point
obstruction to natural self-complementarity.

Independently it constructs the 27 integral line vectors and
their scalar-product adjacency. It enumerates all
\(\binom{27}{4}\) four-subsets, retaining a square exactly
when every induced degree is 2. A simple four-point graph with
all degrees 2 is necessarily a four-cycle, so this test is
complete. All 720 independent triples yield their previously
proved unique grid completions, producing all 120 grids.
For each of the 1080 squares it checks that exactly one of
those grids contains it. For each of the eight cyclic orders
of its four vertices, it constructs all nine forced extension
images and verifies every pair adjacency. The resulting 8640
maps distribute as 72 distinct grid embeddings per grid, as
required. Every image of \(P(C)\) is a grid and every grid
is already in the catalogue, so this supplies a complete
enumeration, not a sample of embeddings.

The same complete four-subset enumeration finds 270 induced
anti-squares, each with one common center and exactly four
containing grids. Closure of the six simple reflection
permutations has 51840 elements, is transitive on all 1080
squares, and gives square stabilizer 48, restriction image 8,
and pointwise-square kernel 6. The certificate retains every
square, its unique containing grid, center, side completions,
and all eight extension maps. All assertions passed. These
are exact finite checks of the local and 27-point conclusions;
the general target-class extension theorem is proved analytically.

\section{Source comparison and the precise open scope}
\label{sec:cubic-square-source-comparison}

\paragraph{Markings have different types.}
\label{par:cubic-square-marking-scope}
The diagrams on scans~82--83 contain overwritten marking
subscripts. Proposition~\ref{prop:cubic-square-markings}
uses explicit data: a chosen diagonal, vertex, side, orientation,
or incidence flag. The center and side-shadow maps give their
stated inverse correspondences. Equal multiplicities do not
identify these data: the chosen-diagonal stabilizer is a Klein
four group, while a cyclic orientation has cyclic stabilizer
of order four. No uncertain handwritten subscript is used to obtain a further equivalence \cite[scans~82--83]{GrothCote74}.

\paragraph{The envelope has a specified target category.}
\label{par:cubic-square-envelope-scope}
The construction on scans~85--86 retains the four vertices,
four sides and center. Its explicitly displayed restriction
map into a grid is exactly Theorem~\ref{thm:cubic-square-envelope}.
The broader notation for embeddings into a polyhedral target
requires a target class and arrows. The same theorem supplies
an explicit sufficient class through its two triangle axioms,
and Proposition~\ref{prop:cubic-square-envelopes} verifies
the full cubic graph and its Kneser subgraphs. Arbitrary graph
homomorphisms do not have that extension property, as the
folded-square example proves. These qualifications state the
proved domain; they do not declare the source's unspecified
general class false \cite[scans~85--86]{GrothCote74}.

\paragraph{Duality changes the marked square.}
\label{par:cubic-square-duality-scope}
The natural map in Proposition~\ref{prop:cubic-square-duality}
has target \(P(C^*)\) and sends an original vertex to the
two sides at its opposite vertex. It differs from a chosen
self-complementation of an unmarked grid. The existential
self-complementarity on scan~87 is correct and is proved in
Theorem~\ref{thm:cartesian-complement-graph-operations}, using
Miller's equal-odd-cycle comparison
\cite[\S5, Proposition~4, p.~1520]{Miller1968CategoricalProduct}.
The absence of a
natural unmarked-grid self-map in
Proposition~\ref{prop:cubic-grid-complement-scope} does not
refute that existential assertion. Likewise, the natural
anti-square correspondence is inside a fixed grid. An ambient
anti-square has four containing grids, so it cannot be used
as though it were an ambient square with a unique grid
\cite[scans~85--87]{GrothCote74}.

\paragraph{The general question remains a question.}
\label{sf:cubic-general-envelope-specification}
The heading on scan~84 explicitly asks which finite graphs
have an envelope. Its examples do not specify a complete
target class, a morphism convention and a universal property
for a general graph-envelope category. Section~\ref{sec:cubic-general-envelope-question}
therefore retains this general specification as unresolved.
The identity embedding of a four-cycle into itself excludes
the stronger unrestricted extension assertion over all finite
graphs, while the folding example excludes replacing embeddings
by arbitrary homomorphisms in the proved square theorem.
These are bounded counterexamples to those enlarged readings,
not corrections of a false theorem attributed to the source
\cite[scan~84]{GrothCote74}.
\section{Cartesian graph products and their complements}
\label{sec:cartesian-complement-products}

Grothendieck's operations on scans~87--88 use a Cartesian
adjacency rule and its conjugate by graph complementation.
The following statement supplies the exact edge rules and
coherent coordinate maps, including the examples that lead
to the square orientation formula on scan~89
\cite[scans~87--89]{GrothCote74}.
The finite Cartesian product, its associativity and its one-vertex
unit are already explicit in Sabidussi's Definition~2.1
\cite[Definition~2.1, p.~516]{Sabidussi1957GraphProperties}.

All graphs in this section are simple: their edges are unordered
pairs of distinct vertices. For a vertex set \(V\), write
\(\binom V2\) for its two-element subsets. A graph on \(V\)
is determined by an edge set \(A\subseteq\binom V2\), and
its complement has edge set \(\binom V2\setminus A\).
The word product in the next statement refers to the specified
Cartesian adjacency operation. The operation denoted \(\diamond\)
is the complement-defined construction called a coproduct in
the source.

\begin{theorem}[Cartesian products and the complement construction]
\label{thm:cartesian-complement-graph-operations}
For any set-indexed family of simple graphs \((G_i)_{i\in I}\),
let \(\square_iG_i\) have vertex set \(\prod_iV(G_i)\),
with \(x\sim y\) exactly when there is one coordinate \(i\)
such that \(x_i\sim_{G_i}y_i\) and \(x_j=y_j\) for
\(j\ne i\). Define
\[
 \mathop{\diamond}_{i\in I}G_i
   =\overline{\mathop{\square}_{i\in I}\overline{G_i}}.
\]
For distinct tuples \(x,y\), nonadjacency in the latter graph
means that exactly one coordinate differs and those two values
are nonadjacent in its factor. Equivalently, two or more differing
coordinates always give adjacency; one differing coordinate gives
adjacency exactly when its two values are adjacent in the factor.

Both operations are naturally associative under regrouping of
coordinates and commute with permutations of the factors. Their
unit is the one-vertex graph, including for an empty family.
An empty factor gives the empty graph. Complement is an involution
and satisfies
\[
 \overline{\square_iG_i}=\mathop{\diamond}_i\overline{G_i},
 \qquad
 \overline{\mathop{\diamond}_iG_i}=\square_i\overline{G_i}.
\]
On a fixed vertex set of at least two elements, complement has no
fixed graph structure. For zero or one vertex, the unique graph
is fixed. Self-complementarity up to graph isomorphism is a
different property: the nine-vertex graph \(K_3\square K_3\)
is isomorphic to its complement.

Writing \(E_n\) for the edgeless \(n\)-vertex graph,
\(E_n\diamond E_2\) has two independent \(n\)-element parts,
with cross-nonadjacency exactly a perfect matching. In particular,
for the two structures on a two-set, the complete table of
unmarked isomorphism types is
\[
\begin{array}{c|ccc}
 &(E_2,E_2)&(E_2,K_2)\text{ or }(K_2,E_2)&(K_2,K_2)\\ \hline
 \square&E_4&2K_2&C_4\\
 \diamond&2K_2&C_4&K_4.
\end{array}
\]
All statements are natural for factor isomorphisms, with their
actual product maps on vertices. Factorwise induced embeddings
give induced embeddings under both operations, and complement
preserves induced embeddings. The Cartesian operation also
preserves strict graph homomorphisms; complement and the diamond
operation need not preserve them.
\end{theorem}

\begin{proof}
The edge rule defining the Cartesian product is symmetric and
irreflexive, so it defines a simple graph. For distinct tuples,
an edge in \(\square_i\overline{G_i}\) changes exactly one
coordinate and uses a nonedge between two distinct values in
\(G_i\). Taking its complement gives exactly the asserted
rule for \(\diamond\). If the set of differing coordinates
has more than one element, including an infinite set, it cannot
be such a Cartesian edge and hence is an edge of the complement.
The distinctness restriction matters: no loop is introduced by
any of these operations.

Under a grouping \(I=\coprod_{j\in J}I_j\), the canonical
bijection
\[
 \prod_{i\in I}V(G_i)\longrightarrow
 \prod_{j\in J}\prod_{i\in I_j}V(G_i)
\]
preserves Cartesian adjacency. Indeed, one outer coordinate
changes along an edge of the corresponding inner product exactly
when one original coordinate changes along an edge of its original
factor. This proves associativity, including arbitrary set-indexed
regrouping. Permuting coordinates proves the symmetry assertion.
For \(\diamond\), complementation twice cancels inside each
block, leaving the same regrouping identity for the Cartesian
products of the complements. Explicitly, for three factors,
\[
 (G\diamond H)\diamond K
 =\overline{(\overline G\square\overline H)\square\overline K}
 \simeq\overline{\overline G\square
                    (\overline H\square\overline K)}
 =G\diamond(H\diamond K).
\]
The identical cancellation proves the general regrouping formula.
The natural comparisons send a tuple to its regrouped tuple, so
all their coherence identities are ordinary identities of these
coordinate maps.

An empty product of vertex sets has one element; the edge rule
has no changing coordinate and gives no edge. The one-vertex graph
is fixed by complement and is a unit for both constructions.
If any factor has no vertices, the vertex product is empty and
so is either graph. The two complement identities follow directly
from the definition and double complementation. They hold on
exactly the same vertex sets.

If \(\binom V2\) is nonempty, no subset of it equals its
complement: membership of any one pair is reversed. If it is
empty, its sole subset is fixed. This proves the assertion about
labeled structures. For the self-complementary example, label
both three-element factors by \(\mathbb F_3\) and use
\[
 L(a,b)=(a+b,a-b).
\]
Its determinant is \(-2=1\) in \(\mathbb F_3\), so it is
a bijection. A difference with exactly one nonzero coordinate
is sent to a difference with both coordinates nonzero. Conversely,
if both \(a,b\) are nonzero, then \(b=a\) or \(b=-a\),
so exactly one of \(a+b,a-b\) vanishes. Thus \(L\) exchanges
the Cartesian edge relation with its complement and is the
required graph isomorphism. The chosen labels give an explicit
isomorphism; no canonical choice of those labels is required.
This is the three-cycle instance of Miller's isomorphism between
the Cartesian and categorical products of equal odd cycles, with
a reversal of the second output coordinate
\cite[\S5, Proposition~4, p.~1520]{Miller1968CategoricalProduct}.
The previously used nine-point grid, whose edges differ in both
coordinates, is this complement. These two edge relations on
one labeled set are distinct but their isomorphism types agree.

For \(E_n\diamond E_2\), neither factor has an edge. The
complement rule says that \((x,a)\) and \((y,b)\) are
adjacent precisely when \(x\ne y\) and \(a\ne b\).
The two fibres of the two-set are independent, and the only
missing cross pair at \((x,a)\) is the vertex with the same
\(x\) and the other two-set value. This includes the empty
case as an empty graph and agrees with the positive-order
bidiscrete model already proved.

For two discrete doublets the Cartesian product is discrete.
For two segments it is the four-cycle around the product square.
For one of each, one coordinate cannot move, so there are two
disjoint edges, one in each fibre of that coordinate. Complement
interchanges \(E_2\) and \(K_2\); applying the definition
of \(\diamond\) gives the second row of the table. In
particular, the complement of a four-cycle is two disjoint edges,
and the complement of two disjoint edges is a four-cycle.
An induced embedding is injective and preserves both edges and
nonedges. Factorwise induced embeddings preserve equality and
distinctness in every coordinate, as well as the factor edge
relations. They therefore preserve and reflect both product
edge rules. Complement also preserves induced embeddings,
because distinctness and nonedges are preserved. This proves
the stated functoriality, including factor isomorphisms.

For strict graph homomorphisms, a changed edge in one factor
remains an edge and cannot collapse to a loop. The Cartesian
edge rule is consequently preserved even when other nonadjacent
vertices can be identified. Complement does not have this
property: the constant map from \(E_2\) to \(K_1\) is a
homomorphism, but its complemented source is \(K_2\) and the
same constant map collapses its edge. Similarly, applying those
two constant maps to the factors of
\(E_2\diamond E_2=2K_2\) gives a map to
\(K_1\diamond K_1=K_1\) which collapses edges. Thus the
claimed failures concern ordinary homomorphisms, while the
induced-embedding statements remain valid.
\end{proof}

For strict edge-preserving maps between simple graphs, a
Cartesian-product projection generally fails to be a graph map:
an edge changing the other coordinate is collapsed to a vertex.
For example, the categorical product of two copies of \(K_2\)
has adjacency in both coordinates simultaneously and consists
of two disjoint edges; the Cartesian product is \(C_4\).
This is the strict homomorphism and binary categorical-product
convention used by Miller
\cite[\S1, pp.~1511--1512]{Miller1968CategoricalProduct}.
Likewise \(K_1\diamond K_1=K_1\), whereas a categorical
coproduct in this graph category is disjoint union. These
specified operations therefore carry exactly the source's
adjacency meaning, without a categorical universal property.

\section{The square orientation torsor}
\label{sec:square-orientation-torsor}

A square is determined by its four-element vertex set and its
partition into the two opposite vertex pairs. Write \(D\) for
the two-element set of those pairs and \(C_\alpha\),
\(\alpha\in D\), for the two-element fibres. Adjacency is
between any vertices in different fibres. Let \(D^*\) be the
two-element set of opposite edge pairs, equivalently the diagonal
set of the dual square.

For a family of two two-element sets indexed by an unordered
two-set \(D\), define its contracted product by
\[
 \mathop{\bigwedge}_{\alpha\in D}C_\alpha
 =\left(\prod_{\alpha\in D}C_\alpha\right)
        /\langle\text{exchange both fibre values}\rangle.
\]
No ordering of the two fibres is part of this definition. As
before, \(E\wedge F\) for two two-sets means their product
modulo simultaneous exchange, and is a two-element torsor.

\begin{theorem}[The three square structures and their orientation torsor]
\label{thm:square-orientation-contracted-product}
On the product of two two-element sets \(A\times B\), the
three graphs
\[
 K_A\square K_B,\qquad E_A\diamond K_B,\qquad
 K_A\diamond E_B
\]
are exactly the three distinct square structures on that labeled
four-element set. Their opposite pairs are respectively the
simultaneously different coordinates, the fibres over \(B\),
and the fibres over \(A\).

For every square, there are canonical natural identifications
\[
 \mathop{\bigwedge}_{\alpha\in D}C_\alpha\simeq D^*,
 \qquad O(C)\simeq D^*\wedge D,
\]
where \(O(C)\) is its two-element torsor of cyclic orientations.
The first sends a section to the opposite pair formed by its
edge and the complementary section's edge. For an orientation
with successor permutation \(u\), choose one diagonal class
\(A\in D\) and let
\[
 q_A(u)=\bigl\{\{x,u(x)\}:x\in A\bigr\}\in D^*.
\]
The second identification is
\[
 u\longmapsto[q_A(u),A].
\]
This class is independent of the choice of \(A\). Conversely,
a representative \((q,A)\) directs the two edges of \(q\)
from \(A\) to the other diagonal class and the other two edges
back from that class to \(A\), giving the inverse orientation.

Equivalently, an orientation is a pair of bijections
\(\varphi_A:A\to B\), \(\varphi_B:B\to A\) satisfying
\[
 \varphi_B\varphi_A=\iota_A,\qquad
 \varphi_A\varphi_B=\iota_B,
\]
where \(\iota\) is the nonidentity exchange of the indicated
two-set. Either equality implies the other. Every graph
isomorphism commutes with these constructions. Consequently
an automorphism's action on \(O(C)\) is the product of its
two exchange characters on \(D^*\) and \(D\).
\end{theorem}

\begin{proof}
The complement of a square on four vertices is a perfect
matching, its two opposite pairs. There are exactly three such
matchings: the partner of one fixed vertex has three choices,
and the remaining two vertices must be paired together.
The Cartesian product of the two segments has missing pairs
where both coordinates differ. The graph
\(E_A\diamond K_B\) is the complement of
\(K_A\square E_B\), so its missing pairs are exactly the
two edges in the fibres over \(B\). The other mixed product
has its missing pairs in the fibres over \(A\). These three
matchings are different and exhaust all possibilities. Hence
the three specified graphs are precisely all square structures,
with their actual labeled edge relations.

A section of \(C\to D\) picks one vertex from each opposite
pair. Its image is an edge of the square. The simultaneous
exchange picks the complementary two vertices, which form its
opposite edge. Thus sections modulo this exchange are exactly
the two opposite edge pairs \(D^*\), giving the first
bijection. It is natural because sections, complements and
opposition are intrinsic.

Let \(u\) be an oriented successor around the square. It
exchanges the diagonal fibres and its square is their antipodal
exchange. The two edges starting in a fixed diagonal \(A\)
are disjoint and opposite, so they give \(q_A(u)\in D^*\).
Choosing the other diagonal \(B\) selects the complementary
opposite edge pair \(q_B(u)\). Both coordinates in
\((q_A(u),A)\) therefore change by their exchanges when
\(A\) is replaced by \(B\); the contracted-product class
is unchanged. Reversing \(u\) switches the two edge pairs
while keeping the chosen \(A\), so this map is equivariant
for reversal and the nonidentity torsor exchange.

For the explicit inverse, choose \((q,A)\) representing a
class in \(D^*\wedge D\), and put \(B=C\setminus A\).
Each vertex of \(A\) lies on a unique edge of \(q\); send
it to the other endpoint of that edge. Each vertex of \(B\)
lies on a unique edge of the other opposite edge pair; send
it to that edge's other endpoint. The resulting permutation
alternates between \(A\) and \(B\), and after two steps
cannot return to its initial vertex, since the second edge is
in the other pair. It therefore reaches the other vertex of
the initial diagonal, and after four steps returns. It is a
single oriented four-cycle. Replacing the representative by
\((\bar q,B)\) gives exactly the same rule on all vertices.
Its outgoing edge pair from \(A\) is \(q\), so it is the
inverse to the displayed map. Conversely that rule plainly
recovers the original successor of an orientation. Both inverse
composites are thus explicit.

If \(\varphi_A,\varphi_B\) are the restrictions of a
successor \(u\), its square is the antipode, which gives the
two composition identities. Conversely, from any bijection
\(\varphi_A:A\to B\), the first identity forces
\(\varphi_B=\iota_A\varphi_A^{-1}\). A bijection of
two-sets intertwines their unique nonidentity exchanges, so
\(\varphi_A\iota_A\varphi_A^{-1}=\iota_B\), giving the
second identity. The combined permutation has square equal
to the antipode and exchanges the fibres, hence is a four-cycle.
This also proves that either identity implies the other and
that exactly two orientations occur.

A graph isomorphism carries diagonals, opposite edges, successor
permutations and their incidence to their images. Applying it
to the edge formula gives
\(q_{f(A)}(fuf^{-1})=f(q_A(u))\), proving naturality of the
orientation map and its inverse. In a contracted product, the
two exchanges multiply: exchanging both is trivial. The final
character formula follows, with no ordering of \(D\) selected.
\end{proof}

\section{Source conventions for graph operations and square orientation}
\label{sec:graph-products-square-source-scope}

\paragraph{The two adjacency operations.}
\label{par:cartesian-complement-source-scope}
The insertion on scan~87 explicitly says that its associative
product is not a categorical product. Its coordinate rule is
exactly the Cartesian graph product used above. The operation
called a coproduct is explicitly defined by complementation
of the product of the complements; the diamond notation keeps
that definition visible. Statements about nonadjacency in this
operation concern distinct vertices, since the graphs are simple.
The source also correctly distinguishes absence of fixed labeled
graph structures under complement from possible isomorphism
with a complement. Its condition that the two-element-subset
set be nonempty is precisely the exclusion of the zero- and
one-vertex cases \cite[scan~87]{GrothCote74}.

\paragraph{The nine-point grid and the small examples.}
The proposition at the foot of scan~87 is correct: the Cartesian
product of two triangles and its complement are isomorphic.
The explicit \(\mathbb F_3\)-coordinate map proves this without
identifying their distinct edge sets on the same labeled points.
Here the source's word opposite means graph complement. It is
a different operation from the vertex--edge polygon duality
studied earlier. The retained diagrams on scans~88--89 agree
with the complete two-set product table and with the three
square structures. Cancelled trial edges and wording are not
restored as further claims
\cite[scans~87--89]{GrothCote74}.

\paragraph{The unordered square formula.}
\label{par:square-orientation-source-scope}
The formula on scan~89 is retained exactly in its natural
meaning. The symbol \(-\mathrm{id}\) in the two composition
relations denotes the nonidentity exchange of a two-element
set; no vector-space structure on its vertices is assumed.
The contracted product of the two diagonal fibres is the set
of sections modulo simultaneous exchange, canonically the
opposite-edge pairs \(D^*\). The final factor \(D\) is
necessary for independence from the temporary choice of a
diagonal. The displayed orientation map and its inverse prove
that independence under every square isomorphism, including
those exchanging the diagonal fibres
\cite[scan~89]{GrothCote74}.

\paragraph{The published product terminology.}
Sabidussi's finite Cartesian definition and Miller's categorical
product convention identify the classical operations used here
\cite[Definition~2.1, p.~516]{Sabidussi1957GraphProperties}
\cite[\S1, pp.~1511--1512]{Miller1968CategoricalProduct}.
The nine-point self-complementarity is the three-cycle case of
Miller's odd-cycle isomorphism. 
\chapter{Triangle axioms, three-nets and double covers}
\label{ch:trialitarian-double-covers}

The constructions on scans~93--107 of cote~74 describe a graph through
its triangles, then through data relative to one triangle, and finally
through three quotient maps with compatible double covers. Scan~131 gives
the corresponding incidence formulation. The following proofs retain these
constructions, including their degenerate cases, and state separately the
additional hypotheses needed by the reconstruction
\cite[scans~93--107, 131]{GrothCote74}.

In the finite regular case with positive parameter, the incidence structure
is a generalized quadrangle of order \((2,c)\) in the conventional sense
\cite[\S1.1, p.~457]{Thas2003TranslationDualFlock}.
The familiar point-line duality and, for the thick case \(c>1\), the
finite parameter formulas are recorded in the same primary source
\cite[\S1.1, p.~458]{Thas2003TranslationDualFlock}.
The proofs below derive their precise form from the triangle data. The
edgeless graphs, a single triangle and the windmills are retained as
explicit boundary cases of the weaker graph axioms.
The key restriction comes from looking at two rows of the quotient
table. Theorem~\ref{thm:trialitarian-liftable} shows that their
matchings force the whole table, even without assuming finiteness.

For the distinction between the weak and regular cases compare
\citep[\S4]{IVBrouwerWeak}. Cameron's proof allows infinitely many
lines through a point at the outset and proves uniqueness for each
of the three positive parameters
\citep[Theorem~7.3, pp.~91--92]{Cameron2015}. Here the number three
is fixed on the \emph{line} side. It need not be the number of lines
through a point.

\section{Graphs and their triangle incidence structures}
\label{sec:trialitarian-axioms}

Throughout this chapter a graph is simple and undirected. For a set $S$,
its edges form a subset $A\subseteq\binom S2$, and its triangles are
\[
 T=\{t\in\tbinom S3:\tbinom t2\subseteq A\}.
\]
In particular, a triangle is a set of vertices. Write $x\sim y$ for
$\{x,y\}\in A$. Consider the two conditions
\[
 \begin{aligned}
 \mathrm{(A1)}&\quad\text{every edge belongs to exactly one triangle},\\
 \mathrm{(A2)}&\quad\text{every vertex outside a triangle is adjacent to a vertex of it}.
 \end{aligned}
\]
No finiteness, thickness or nonemptiness is implicit in this notation.

\begin{theorem}[The graph and incidence axioms]
\label{thm:trialitarian-weak-quadrangle-axioms}
Conditions \(\mathrm{(A1)}\) and \(\mathrm{(A2)}\) are equivalent to:
every edge belongs to a triangle, and every vertex outside a triangle is
adjacent to exactly one of its vertices.

They are also equivalent to the following triangle-system description.
Start with \(T\subseteq\binom S3\), and declare a pair to be an edge if
it lies in a member of \(T\). Require that distinct members of \(T\)
never meet in two vertices; that every three-clique in this graph belongs
to \(T\); and that for every \(t\in T\) and \(x\in S\), some member
of \(T\) contains \(x\) and meets \(t\). For \(x\notin t\), this
last member is unique.

Equivalently, the points \(S\) and lines \(T\), incident by membership,
form a weak quadrangle in the following precise sense: each line has three
points, each pair of points lies on at most one line, and a point outside
a line lies on exactly one line meeting that line. These descriptions
and their inverse assignments commute with isomorphisms. If \(T\ne\varnothing\),
every point is on a line. If \(T=\varnothing\), the graph is edgeless
and the conditions are vacuous.

If, in addition, every point lies on exactly three lines, then
\(x\mapsto T(x)=\{t\in T:x\in t\}\) is injective. The incidence
dual, with point set \(T\) and line family \(\{T(x):x\in S\}\),
satisfies the same triangle-system axioms and has three lines through each
point. The canonical incidence maps identify its double dual with the
original structure.
\end{theorem}

\begin{proof}
Suppose \(\mathrm{(A1)}\) holds. If \(x\notin t\) is adjacent to
two vertices \(a,b\in t\), then \(\{x,a,b\}\) and \(t\) are
different triangles containing the edge \(\{a,b\}\). Thus at most one
such adjacency is possible, and \(\mathrm{(A2)}\) gives exactly one.
Conversely, if two different triangles contain the edge \(\{a,b\}\),
the third vertex of either is outside the other and adjacent to both
\(a\) and \(b\). The exactly-one condition forbids this. The assumed
existence of a triangle through each edge then proves \(\mathrm{(A1)}\).

For a specified triangle family, the intersection condition says that each
edge lies on a unique member of that family. The three-clique condition
says precisely that the family is the full triangle family of its edge
graph. Its last condition supplies a line through an outside point meeting
a given line, hence an adjacency to that line. This recovers the graph
axioms. In the other direction, an outside point \(x\) has a unique
neighbor \(y\) on the given triangle, and the unique triangle through
\(\{x,y\}\) is a connecting line. Any other connecting line would
give either a second neighbor on the given triangle or a second triangle
through \(\{x,y\}\); both are impossible. For a point already on
the given line that line supplies the required existence. This also shows
that if there is one line, every point is on some line.

For completeness, suppose instead that the incidence formulation is the
starting datum. Its lines form a family of distinct three-subsets, since
two coincident three-subsets would violate the at-most-one-line condition.
The graph of collinear pairs has no additional triangle. Indeed, if
\(a,b,c\) are pairwise collinear and the line through \(a,b\) does
not contain \(c\), the lines through \(c,a\) and \(c,b\) give
two distinct connecting lines from \(c\) to that line. They cannot be
the same line, since such a line would also contain \(a,b\). This
contradicts the quadrangle condition. Thus its lines are exactly the graph
triangles, and the preceding constructions are inverse. An isomorphism
carries edges to edges, triangles to triangles and incidence to incidence;
the inverse maps on objects are the evident identity on points and the
line-to-its-vertex-set map. They commute with every isomorphism.

Assume now that every point is on three lines. If distinct points \(x,y\)
had \(T(x)=T(y)\), three lines would contain their pair, a contradiction.
The dual lines therefore are distinct three-subsets. Two of them meet in
at most one dual point because at most one original line contains \(x,y\).
Three distinct original lines which meet pairwise must be concurrent. For
if \(t_1\cap t_2=\{x\}\) and \(x\notin t_3\), then \(t_1\)
and \(t_2\) are two different connecting lines from \(x\) to \(t_3\).
If \(x\in t_3\), the three lines already are precisely \(T(x)\).
This proves the dual three-clique condition.

For an original point \(x\) not on an original line \(t\), the unique
connecting line through \(x\) meets \(t\) in a unique point \(y\).
Thus \(T(y)\) is the unique dual line through the dual point \(t\)
meeting the dual line \(T(x)\). The three original points of \(t\)
give the three distinct dual lines through it. All dual axioms follow.
Under the injections already proved, applying this construction twice sends
a point or line back to its incidence class, with the canonical bijections
preserving incidence and commuting with isomorphisms. The empty structure
also satisfies these assertions; no point is then added.
\end{proof}

\paragraph{When can one exchange points and lines?}
\label{trialitarian:dual-scope}
The two sorts on scans~131--132 matter here
\citep{GrothCote74}, as noted by Claude Opus~5.5 and in
\citep[scans~93, 131--132]{IVK74Orbits}
\citep[claims~1645, 1664]{IVPointStudies}.
For the typing on scan~93 see the
\hyperref[sf:trialitarian-triangle-typing]{comparison of the two definitions}.
The last connecting-line test on scan~132 is for a nonincident
point and line, as the insertion there specifies. For an incident
pair, every line through the point already meets the given line.

When there is at least one point and each lies on three lines, the
structure and its dual both have order \((2,2)\). By uniqueness
they are isomorphic. For the duad and syntheme description and
self-duality see \citep[\S6.1, pp.~79--80]{IVPayneThasQuadrangles}.
This gives existence. The canonical identification with the
\emph{double} dual made no choice of an isomorphism with the dual.
For an explicit way of transporting the six labels see
Theorem~\ref{thm:kneser-pentad-incidence-duality}.

\section{Reconstruction relative to a triangle}
\label{sec:trialitarian-base-reconstruction}

Fix a triangle \(B\) and suppose \(\mathrm{(A1)}\) holds globally
while \(\mathrm{(A2)}\) is initially imposed only for \(B\). For
\(a\in B\), put
\[
 X_a=\{s\in S\setminus B:s\sim a\}.
\]
The exactly-one observation in the preceding proof gives the partition
\(S=B\amalg\coprod_{a\in B}X_a\).

For abstract data, let \(B\) be a three-set, let \(X_a\) have a
fixed-point-free involution \(\sigma_a\), and let
\(\Delta\subseteq\prod_{a\in B}X_a\). Write \(R_{ab}\) for the
image of its projection to \(X_a\times X_b\). Empty fibers and an
empty relation are allowed. We use the following three conditions:
\[
 \begin{aligned}
 \mathrm{(I)}&\quad \Delta\longrightarrow X_a\times X_b
       \text{ is injective for }a\ne b;\\
 \mathrm{(E)}&\quad(s,t)\in R_{ab}\Longrightarrow
       (\sigma_a s,t)\notin R_{ab}\quad(a\ne b);\\
 \mathrm{(K)}&\quad (s_a)_{a\in B}\in\prod_{a\in B}X_a,
       \ (s_a,s_b)\in R_{ab}\text{ for every pair}
       \Longrightarrow(s_a)_{a\in B}\in\Delta.
 \end{aligned}
\]
The ordered quantification in \(\mathrm{(E)}\) includes the analogous
exclusion when the second coordinate is exchanged. Under \(\mathrm{(I)}\),
condition \(\mathrm{(K)}\) says equivalently that the three
prescribed triples completing the three pairs of one tuple must
all be equal. This is the reading of the margin of cote~74,
scan~97 in the transcription \citep{GrothCote74}.
For reconstruction and the converse under full matching see
\citep[Theorem~56.1, pp.~280--281, proof on pp.~283--284]{Hua2026}.
In that notation \(\mathrm{(Ka')}\) is our \(\mathrm{(K)}\),
and \(\mathrm{(Ka)}\) incorporates pair injectivity as well.
The closing remark on p.~285 distinguishes recovery of the
upper triangles from recovery of all the original data.
Below we recover each fiber as the outside vertices adjacent
to its base point and each partner from the triangle on
the corresponding spoke. This also gives the comparison on
isomorphisms.
Here we first impose the outside-point axiom only at the chosen
triangle, which is why we keep the weaker exclusion
\(\mathrm{(E)}\) separate.
The distinction is explicit also in the Lean treatment
\citep[\texttt{Scholie.page97}]{IVHua74Lean}. There
\texttt{StarStar} is partner exclusion, \texttt{Ka} forces
both pair injectivity and closure, and the second conclusion at
this stage asserts existence of a neighbor on the base triangle.
Uniqueness there follows from the definition of the edges to the
base.
With the full matching hypothesis \texttt{Beta}, the converse
applies to all triangles
\citep[\texttt{Scholie.scholie\_converse}]{IVHua74Lean}.

\begin{theorem}[Reconstruction relative to a triangle]
\label{thm:trialitarian-base-reconstruction}
Graphs with \(\mathrm{(A1)}\), a chosen triangle \(B\), and
\(\mathrm{(A2)}\) for \(B\) are equivalent, as isomorphism groupoids,
to the preceding data satisfying \(\mathrm{(I)}\), \(\mathrm{(E)}\)
and \(\mathrm{(K)}\).

The graph associated with the data has vertex set
\(B\amalg\coprod_{a\in B}X_a\). Its edges are all base pairs,
the pairs \(\{a,s\}\) with \(s\in X_a\), the matching pairs
\(\{s,\sigma_a s\}\) inside each fiber, and the cross pairs in
\(R_{ab}\). Its triangles are exactly
\[
 \{B\}\amalg\coprod_{a\in B}(X_a/\sigma_a)\amalg\Delta,
\]
where an orbit \([s]\in X_a/\sigma_a\) gives
\(\{a,s,\sigma_a s\}\), and a member of \(\Delta\) gives the
three-set of its coordinates.

A graph isomorphism carries the chosen triangle onto the chosen triangle.
A data isomorphism is a bijection of base three-sets together with the
corresponding fiber bijections, commuting with the involutions and carrying
one relation onto the other. Restriction and extension by the given vertex
partition are inverse on these maps, with their canonical natural comparison
isomorphisms on objects. Neither \(\mathrm{(I)}\) alone nor
\(\mathrm{(I)}\) together with \(\mathrm{(E)}\) suffices for this
reconstruction conclusion.
\end{theorem}

\begin{proof}
In a graph of the stated kind, the edge \(\{a,s\}\) belongs to one
triangle. Its third vertex cannot be another base point, since \(s\)
has only the base neighbor \(a\). It therefore is a distinct vertex
\(s'\in X_a\). Define \(\sigma_a s=s'\). The same triangle is
the unique one on \(\{a,s'\}\), so \(\sigma_a s'=s\); there are
no fixed points. Conversely, any edge between two vertices of \(X_a\)
forms a triangle with \(a\), so those two vertices must be partners.
These are exactly the internal edges.

No vertex of another fiber can meet both partners. Otherwise it would form
another triangle on their internal edge. This proves \(\mathrm{(E)}\).
Consider an edge joining \(s\in X_a\) and \(t\in X_b\), where
\(a\ne b\). Its completing triangle has no base vertex, because a
base vertex cannot be adjacent to both \(s\) and \(t\). Its third
vertex cannot belong to \(X_a\): it would then be \(\sigma_a s\),
contrary to the partner exclusion. The same holds for \(X_b\). Thus it
lies in the third fiber. Every triangle disjoint from \(B\) has precisely
one vertex in each fiber: an internal partner edge with a vertex in another
fiber is excluded, and a matching contains no triangle within one fiber.
Consequently the upper triangles define \(\Delta\). Uniqueness of the
triangle through a cross edge proves \(\mathrm{(I)}\). If all three
pairs of an outside tuple are cross edges, the tuple is a graph triangle;
it is upper, and hence belongs to \(\Delta\). This is \(\mathrm{(K)}\).

Conversely form the specified graph from the data. A triangle with three
base vertices is \(B\). A triangle with two base vertices and one outside
vertex is impossible, since the latter has only one base neighbor. A triangle
with just the base vertex \(a\) has its two other vertices in \(X_a\),
where they must be partners. A triangle with no base vertex cannot have all
its vertices in a matching, or two in a matching and one in another fiber,
the latter by \(\mathrm{(E)}\). Its three vertices therefore lie in
different fibers, and \(\mathrm{(K)}\) identifies it with a member of
\(\Delta\). Every prescribed member really is a triangle, by the
three projection relations.

The base edges belong only to \(B\). Each spoke \(\{a,s\}\) and
each internal matching edge belong only to their displayed vertical triangle.
Every cross edge has at least one completing member of \(\Delta\), by
the definition of \(R_{ab}\), and exactly one by \(\mathrm{(I)}\).
This proves \(\mathrm{(A1)}\). Every outside vertex has exactly its
indexed base neighbor, proving \(\mathrm{(A2)}\) for \(B\).

A graph isomorphism preserves the base-neighbor partition and the unique
completing triangles of spokes. It therefore commutes with the matching
involutions and sends upper triangles to upper triangles. Conversely the
given fiber maps and base bijection extend to a graph isomorphism, since
they preserve each of the four types of edges. The two procedures are
inverse on maps. On objects, the reconstructed vertex goes to the original
vertex in its summand; the recovered upper tuple goes to its coordinate
triangle, and the reverse sends that triangle to its uniquely indexed
coordinates. These maps are inverse and commute with every isomorphism.
They give both natural comparison isomorphisms of the claimed equivalence.

The insufficiencies can be checked on explicit small data. First take
\(X_a=\{a_0,a_1\}\), \(X_b=\{b_0,b_1\}\),
\(X_c=\{c_0,c_1\}\), with the indicated exchanges, and set
\[
 \Delta=\{(a_0,b_0,c_0),(a_1,b_0,c_1)\}.
\]
Every pair projection is injective. But \(b_0\) is adjacent to both
\(a_0,a_1\), so the internal edge \(\{a_0,a_1\}\) lies in both
\(\{a,a_0,a_1\}\) and \(\{b_0,a_0,a_1\}\). Thus
\(\mathrm{(A1)}\) fails.

To separate the other missing condition, use four points in each fiber,
\(a_0,a'_0,a_1,a'_1\), and similarly for \(b,c\), with a prime
marking the partner. Set
\[
 \Delta=\{(a_0,b_0,c_0),(a_0,b_1,c_1),(a_1,b_0,c_1)\}.
\]
All pair projections are injective. Condition \(\mathrm{(E)}\) holds
because no primed point occurs in any prescribed triple. Nevertheless all
three pairs of \((a_0,b_0,c_1)\) occur and that tuple is not prescribed.
The edge \(\{a_0,b_0\}\) belongs both to the prescribed triangle with
\(c_0\) and to the additional triangle with \(c_1\). This verifies the
failure without \(\mathrm{(K)}\).
\end{proof}

\section{Vertical opposition and quotient sections}
\label{sec:trialitarian-opposition-sections}

Keep the full reconstruction hypotheses of the preceding theorem. Put
\(E_a=X_a/\sigma_a\) and let \(p_a:X_a\to E_a\) be the orbit
map. The vertical condition is
\[
 \mathrm{(V)}\qquad
 a\ne b,\quad t\in X_b,\quad u\in E_a
 \quad\Longrightarrow\quad
 \bigl|\{s\in u:(s,t)\in R_{ab}\}\bigr|=1.
\]
Here an element of \(E_a\) is viewed as its two-element orbit.

\begin{proposition}[Vertical opposition]
\label{prop:trialitarian-vertical-opposition}
Condition \(\mathrm{(V)}\) is equivalent to \(\mathrm{(A2)}\) for
all vertical triangles. Under it,
\[
 (s,t)\in R_{ab}\quad\Longleftrightarrow\quad
 (\sigma_a s,\sigma_b t)\in R_{ab}.
\]
The simultaneous involution preserves \(\Delta\), and its restriction
\(\sigma_\Delta\) is free. The permutation \(\sigma_B\) that fixes
\(B\) and restricts to \(\sigma_a\) on each fiber is an involutive
graph automorphism with fixed-vertex set exactly \(B\). It has order two
unless the entire graph is \(B\), in which case it is the identity.
\end{proposition}

\begin{proof}
For a vertical triangle \(\{a,s,\sigma_a s\}\), a different base
vertex is adjacent only to \(a\) in it. Another point in \(X_a\) is
also adjacent only to \(a\). A point in \(X_b\), \(b\ne a\), is
not adjacent to \(a\), and its possible neighbors in this triangle are
precisely \(s,\sigma_a s\). Thus \(\mathrm{(A2)}\) here asserts at
least one of those two adjacencies; partner exclusion asserts at most one.
This proves the equivalence with \(\mathrm{(V)}\).

For two orbits, write \(\bar s=\sigma_a s\) and
\(\bar t=\sigma_b t\). If \((s,t)\in R_{ab}\), the unique-choice
condition with either orbit says that \((\bar s,t)\) and \((s,\bar t)\)
are absent. Applied to \(\bar t\) and the orbit of \(s\), it then
says that \((\bar s,\bar t)\) is present. Applying the same argument
twice gives the equivalence. Consequently all three pairs of the simultaneous
partner tuple of any \(d\in\Delta\) are present. Condition
\(\mathrm{(K)}\) puts that tuple in \(\Delta\). A tuple cannot be
fixed by this involution because each of its coordinate involutions is free.
The assertion also permits \(\Delta=\varnothing\).

The permutation \(\sigma_B\) preserves base edges, spokes and matching
edges. It preserves cross edges by the equivalence just proved. It is an
involution, hence a graph automorphism, and no point of an outside fiber
is fixed. If there is an outside point it is moved; otherwise the permutation
is the identity of the base triangle.
\end{proof}

\begin{theorem}[Sections, degeneracies and the remaining axiom]
\label{thm:trialitarian-sections-global-axiom}
Under \(\mathrm{(I)}\), \(\mathrm{(E)}\), \(\mathrm{(K)}\) and
\(\mathrm{(V)}\), let \(B=\{a,b,c\}\) and \(s\in X_a\).
The neighbor set
\[
 X_b(s)=\{t\in X_b:(s,t)\in R_{ab}\}
\]
maps bijectively to \(E_b\). The cross adjacency between \(X_b(s)\)
and \(X_c(s)\) is the graph of a bijection
\(u_s^{c,b}:X_b(s)\to X_c(s)\). It sends \(t\) to the third
vertex of the unique triangle through \(\{s,t\}\); the reverse
completion gives its inverse.

If one fiber is nonempty, the other two quotient sets have equal cardinality.
If two fibers are nonempty, all three are nonempty and all three quotient
sets, and all three double covers, have equal cardinality. The remaining
possibilities are the base triangle alone and a windmill of triangles sharing
a single center. In the windmill with at least two triangles the center is
unique and every other vertex lies on just one triangle. Within the chosen-base
setup, all three fibers are nonempty if and only if every vertex is on at
least two triangles.

The reconstructed graph satisfies \(\mathrm{(A2)}\) also for every
upper triangle. Thus the stated data satisfy both full graph axioms, including
in the degenerate cases just described.
\end{theorem}

\begin{proof}
Condition \(\mathrm{(V)}\), with the ordered pair \((b,a)\), chooses
exactly one neighbor of \(s\) in each orbit of \(X_b\). The restriction
of \(p_b\) is therefore a bijection. A pair \(s\sim t\), with
\(t\in X_b(s)\), belongs to a unique upper triangle, whose third vertex
\(u\) lies in \(X_c(s)\). If another \(u'\in X_c(s)\) were
adjacent to \(t\), the three-clique \(\{s,t,u'\}\) would be a
second triangle on \(\{s,t\}\). Hence the displayed assignment is
exactly the adjacency relation between the two sections. Reversing the roles
of \(b,c\) and completing \(\{s,u\}\) recovers \(t\). This
proves both bijectivity and the explicit inverse.

The section bijections followed by \(u_s^{c,b}\) give a bijection
\(E_b\to E_c\) whenever \(s\in X_a\) exists. If also \(X_b\)
is nonempty, then \(E_b\), its section and consequently \(X_c\)
are nonempty. Repeating the argument from any fiber proves equality of all
three quotient cardinalities. The double-cover cardinalities agree as well:
for instance the same sections and their simultaneous partner sections give
an explicit bijection \(X_b\to X_c\), defined by \(u_s^{c,b}\) on
the selected sections and by
\(\sigma_c u_s^{c,b}\sigma_b\) on their complementary sections.
This avoids an unrecorded choice of labels for all orbit fibers.

If all \(X_a\) are empty the graph is \(B\). If exactly \(X_a\)
is nonempty, there is no upper triple. The center \(a\) is joined to
every other vertex, and its other vertices are partitioned into the pair
\(B\setminus\{a\}\) and the partner pairs in \(X_a\). Those
pairs are their only edges away from the center. This is exactly the asserted
windmill, possibly infinite. Each outside point has two neighbors and lies
on one triangle; when there is more than one triangle the center has at least
four neighbors and is the unique center. Each of its triangles satisfies
\(\mathrm{(A2)}\), since an outside point is adjacent only to the center
in a different triangle.

If every fiber is nonempty, each base vertex has a vertical triangle in
addition to \(B\). Any outside vertex \(s\in X_a\) has its
vertical triangle and an upper triangle, since a section in either other
nonempty fiber has a point. Conversely, if every vertex is on at least two
triangles, the base vertex \(a\) must belong to some triangle besides
\(B\); its triangle classification forces \(X_a\ne\varnothing\).
This holds for each base vertex and proves the equivalence.

It remains to check a general upper triangle
\(t=\{x_a,x_b,x_c\}\). A base vertex \(a\) has exactly the
neighbor \(x_a\) in it. Let \(y\in X_a\setminus\{x_a\}\).
If \(y=\sigma_a x_a\), it is adjacent to \(x_a\) and to neither
\(x_b\) nor \(x_c\), by the unique-choice condition. If
\(y\ne\sigma_a x_a\), it is not adjacent to \(x_a\). It cannot
be adjacent to both \(x_b,x_c\), since the edge \(\{x_b,x_c\}\)
already has its unique completing triangle with \(x_a\). If it were
adjacent to neither, \(\sigma_a y\) would be adjacent to both by
\(\mathrm{(V)}\). The same uniqueness would imply
\(\sigma_a y=x_a\), contrary to the case under consideration. Thus
\(y\) is adjacent to exactly one of \(x_b,x_c\). The argument for
the other fibers is the same, and every vertex outside \(t\) has now
been considered. This proves the remaining axiom.
\end{proof}

\section{Three-nets with coherent double covers}
\label{sec:trialitarian-three-net-covers}

A nonempty three-net here consists of a three-set \(B\), a nonempty set
\(\Gamma\), sets \(E_a\), and maps \(\varphi_a:\Gamma\to E_a\)
such that every pair map \(\varphi_{ab}\) is bijective. In particular
the coordinate sets and maps are nonempty and surjective. No group operation
or associativity is required. Naming two coordinates as inputs and the third
as output identifies the relation with a quasigroup table; in finite order
this is a Latin square. Isomorphisms may use separate bijections of the
three coordinate sets. A permutation of \(B\) is allowed precisely when
it is included in the chosen isomorphism groupoid.

For the general cover equivalence before imposing the pair-bijection
condition, a quotient diagram means a nonempty set \(\Gamma\), nonempty
sets \(E_a\), and surjective maps \(\varphi_a:\Gamma\to E_a\).
Such a diagram need not yet be a three-net.

A double cover \(p:X\to E\) means a surjection with two-element fibers.
The permutation exchanging the two elements of every fiber is canonical;
thus \(X\) is a free \(C_2\)-set with orbit set identified with \(E\).
For maps \(\varphi_a\), write \(P_a=\Gamma\times_{E_a}X_a\).
A coherent system on these pullbacks consists of equivariant isomorphisms
\(j_{ba}:P_a\to P_b\) over \(\Gamma\) such that
\[
 j_{aa}=1,\qquad j_{cb}j_{ba}=j_{ca}.
\]
These maps are part of the datum; three unrelated covers do not specify them.

\begin{theorem}[Coherent double covers of a three-net]
\label{thm:trialitarian-three-net-double-covers}
Let \(\widetilde\Gamma\) and \(X_a\), indexed by a three-set,
be nonempty free \(C_2\)-sets with equivariant surjections
\(\widetilde\varphi_a:\widetilde\Gamma\to X_a\). Put
\(\Gamma=\widetilde\Gamma/C_2\) and \(E_a=X_a/C_2\). Each map
\[
 F_a:\widetilde\Gamma\longrightarrow\Gamma\times_{E_a}X_a,
 \qquad z\longmapsto([z],\widetilde\varphi_a(z))
\]
is an equivariant isomorphism over \(\Gamma\). Consequently the lifted
diagrams are equivalent, as isomorphism groupoids, to quotient diagrams with
three double covers and a coherent system \((j_{ba})\) on their pullbacks.

Under this equivalence, the following are equivalent: every lifted pair map
is injective and satisfies \(\mathrm{(V)}\) on its image; every quotient
pair map \(\Gamma\to E_a\times E_b\) is bijective. In this case the
lifted image is a relation \(\Delta\subseteq\prod_aX_a\) satisfying
\(\mathrm{(I)}\), \(\mathrm{(E)}\) and \(\mathrm{(V)}\).
It reconstructs a graph with both full axioms if and only if it also satisfies
\(\mathrm{(K)}\). The resulting correspondence is an equivalence with
graphs equipped with a base triangle and with at least two triangles through
every vertex. All constructions and both natural inverse comparisons respect
the specified base permutations and coordinate isomorphisms. They apply
without a finiteness assumption.
\end{theorem}

\begin{proof}
For a point \(([z],x)\) in the target of \(F_a\), the coordinate
\(x\) belongs to the two-element orbit of \(\widetilde\varphi_a(z)\).
Exactly one of \(z,\sigma z\) maps to \(x\), because the map is
equivariant and the target action is free. This is an explicit inverse to
\(F_a\). In particular no choice of a representative of each orbit is
needed. The isomorphisms
\(j_{ba}=F_bF_a^{-1}\) satisfy all coherence identities.

Conversely, given the quotient maps, covers and coherent identifications,
form the disjoint union \(\coprod_{a\in B}P_a\), and identify
\(u\in P_a\) with \(j_{ba}(u)\in P_b\). Coherence makes this an
equivalence relation whose every class has exactly one representative in
each \(P_a\). Let \(D\) be its quotient. The projections to
\(\Gamma\) agree on classes. The simultaneous fiber exchange descends
to a free involution of \(D\), and each fiber over \(\Gamma\)
contains two points. The map from \(D\) to \(X_a\) takes the second
coordinate of the unique representative in \(P_a\); it is equivariant
and surjective, using surjectivity of \(\varphi_a\). Its orbit map is
the given \(\varphi_a\).

Maps of quotient-cover data induce maps of every pullback and hence a map
of the disjoint-union quotient, because they commute with all \(j_{ba}\).
Maps of lifted diagrams induce the quotient and pullback maps. Starting with
a lifted diagram, \(z\mapsto[F_a(z)]\) is independent of \(a\)
and is an isomorphism to the reconstructed \(D\), with inverse furnished
by any \(F_a^{-1}\); coherence makes that inverse independent of \(a\).
Starting with the quotient-cover data, the maps
\(D/C_2\to\Gamma\) and \(X_a/C_2\to E_a\) are the original
cover projections on orbits. The canonical identification of the recovered
pullback with \(P_a\) carries the recovered transitions to the original
\(j_{ba}\). These are both comparison isomorphisms, and their explicit
coordinate formulas commute with the maps just described. This proves the
first groupoid equivalence, including the unlabeled base convention without
choosing a preferred element of \(B\).

Suppose now that the lifted pair conditions hold. Given \((e_a,e_b)\),
choose a point \(t\) over \(e_b\). Condition \(\mathrm{(V)}\)
chooses exactly one point \(s\) over \(e_a\) whose pair with \(t\)
is in the lifted image. Pair injectivity gives exactly one lifted point
mapping to that pair, and its orbit maps to \((e_a,e_b)\). If another
orbit had the same image, its unique representative with \(b\)-coordinate
\(t\), supplied by \(F_b^{-1}\), would have the same \(a\)-coordinate
by \(\mathrm{(V)}\). Pair injectivity identifies the two representatives.
Thus the quotient pair map is bijective.

Conversely suppose a quotient pair map is bijective. Two lifted points with
the same two coordinates have the same orbit by that bijectivity and are
equal by the injectivity on the two-element orbit of either coordinate map.
Hence the lifted pair map is injective. Given an orbit \(e_a\) and
\(t\in X_b\), there is a unique \(\gamma\in\Gamma\) over
\((e_a,p_b(t))\). The inverse of \(F_b\) gives a unique lifted point
over \(\gamma\) with coordinate \(t\); its \(a\)-coordinate is
the required point over \(e_a\). Any competing pair in the lifted image
would have the same \(\gamma\) and the same \(b\)-coordinate, and
therefore the same lifted point. This is \(\mathrm{(V)}\).

The map into all three coordinates is injective because any pair map is.
Thus its image may be used as \(\Delta\); condition
\(\mathrm{(E)}\) follows from the uniqueness in \(\mathrm{(V)}\).
Adding \(\mathrm{(K)}\), the reconstruction and section theorems prove
the full graph axioms. Conversely, if this reconstructed graph satisfies
\(\mathrm{(A1)}\), each pair of a three-clique lies in a prescribed
upper triangle. The unique triangle on any of its cross edges is that
prescribed one, so the clique itself is prescribed. This is
\(\mathrm{(K)}\); no additional compatibility is automatic from the
bare cover data.

Finally a graph with a chosen base and at least two triangles through every
vertex has three nonempty fibers by the section theorem. Every outside point
lies on an upper triangle, using its nonempty section in another fiber.
Consequently the upper-triangle projections are surjective. Simultaneous
opposition gives their free common involution, so they define exactly the
lifted diagram above. The graph/data comparison isomorphisms of the
reconstruction theorem and the cover comparisons just constructed are
natural and inverse. This proves the stated final equivalence.
\end{proof}

\section{Which three-nets give graphs?}
\label{sec:trialitarian-liftable}

A triangle in a graph specifies three sets of pairs. What can one
read from the sets of pairs alone, before deciding which members
are neighbors? Grothendieck separates the quotient diagram from
its double covers on cote~74, scans~103--104
\citep{GrothCote74}. In the notation of
Theorem~\ref{thm:trialitarian-three-net-double-covers}, give the
three coordinate sets names \(I,J,K\). The three bijections of
pairs say exactly that the triples of \(\Gamma\) are
\[
             (i,j,L(i,j)), \qquad (i,j)\in I\times J,
\]
where each row \(L(i,-)\) and each column \(L(-,j)\) is a
bijection onto \(K\). This describes the quotient diagrams
before any condition on their lifts. It permits arbitrary
quasigroup tables, including infinite ones.

For the next question GPT-6 Astra classifies the admissible
covers over a fixed diagram
\citep[\S B.1]{IVSA04Nets} \citep[\S\S1--3]{IVDoubleLift}.
We first give the two-row argument. For recovering an actual cover
from a table there is also a
\hyperref[trialitarian:sign-normal]{matrix calculation} below.
In either approach the marked triangle remains part of the data.

\begin{theorem}[Three-nets admitting the triangle axioms]
\label{thm:trialitarian-liftable}
A nonempty three-net admits a coherent double cover satisfying
\(\mathrm{(K)}\) if and only if, after separate bijections of its
three sets, its table is
\[
            L(i,j)=i+j\quad\text{on }U=\mathbb F_2^d,
                  \qquad d=0,1,2 .
\]
Over each fixed quotient diagram the cover satisfying
\(\mathrm{(K)}\) is unique up to isomorphism inducing the identity
on that diagram. Its only nonidentity automorphism over the diagram
exchanges both members of every pair simultaneously.
The resulting graphs have \(9,15,27\) vertices, respectively.
\end{theorem}

For the underlying geometries this is the classification of generalized
quadrangles with three points on a line
\citep[\S7.1, Theorem~7.3, pp.~91--92]{Cameron2015}.
Indeed, take the triangles as lines. The two axioms give uniqueness
of the line through an adjacent pair and of projection onto a line.
No point is adjacent to all others in the nondegenerate case.
A universal point would put every triangle through it by
\(\mathrm{(A2)}\) and uniqueness of projection, giving a windmill.
Cameron's argument starts at a point and does not assume finitely
many lines through it. We start at a triangle to keep the quotient
diagram fixed throughout the proof.

\begin{proof}\label{thm:trialitarian-liftable:proof}
\emph{The matchings.}
Label the two points above each index by bits.
For a given cover one can do this even for infinite sets without
making infinitely many choices. Order a single pair over \(I\)
and transport the order by its matchings to all pairs over \(J\)
and \(K\). Use one of those pairs to order the remaining pairs
over \(I\). Each pair of indices from different classes has a
perfect matching by \(\mathrm{(V)}\). Write \(p_{ij}\) for the
sum of the two bits at the ends of either matched edge, and use
\(q_{jk}, r_{ki}\) for the other two matchings.

The three matchings admit a triangle of lifts exactly when
their sum is zero in \(\mathbb F_2\). In that event, either bit
over \(i\) determines the other two. Thus the condition that
\emph{exactly} the prescribed triples lift to triangles is
\begin{equation}\label{eq:trialitarian-signs}
      p_{ij}+q_{jk}+r_{ki}=1+[\,L(i,j)=k\,].
\end{equation}
The bracket is \(1\) for a true statement and \(0\) otherwise.
For a prescribed triple the equality expresses coherence.
For all other triples it excludes an extra three-clique,
which is precisely \(\mathrm{(K)}\). Conversely, given such bits,
take the two lifts of every prescribed triple. Every matched edge
occurs in exactly one of them by the pair bijections. Simultaneous
exchange of bits gives the covering involution, so the previous
theorem applies.

\emph{Why coherence alone is insufficient.}
In the example of \citep[p.~282]{Hua2026}
\citep[\texttt{ka\_needed}]{IVHua74Lean}, take the addition table
on two elements and use zero for all the matching bits.
Both lifts of every prescribed triple have equal bits throughout.
Yet for two zero indices and two zero bits, either index in the
third class completes a triangle with bit zero. This violates
\eqref{eq:trialitarian-signs} at the triple of indices \((0,0,1)\).

\emph{Two rows suffice to bound the order.}
Take distinct rows \(i,i'\), viewed as bijections \(P,Q:J\to K\).
They differ in every column. Adding their equations eliminates
\(q_{jk}\) and gives
\[
       [\,P(j)=k\,]+[\,Q(j)=k\,]
        =(p_{ij}+p_{i'j})+(r_{ki}+r_{ki'}).
\]
As \(j\) varies, the right side, viewed as a function of \(k\),
can only stay the same or be complemented. Hence the two-sets
\(\{P(j),Q(j)\}\) are identical or complementary. If they
are all identical, surjectivity of \(P\) gives \(|K|=2\).
Otherwise two of them partition \(K\), so \(|K|=4\).
The case with no two distinct rows has order one.

At order four the permutation \(QP^{-1}\) interchanges the two
members of each of the complementary pairs. Indeed it preserves
each pair and has no fixed point. Identify \(J\) with \(K\)
by one row. The three remaining rows are now distinct double
transpositions. Together with the identity they form the regular
Klein four group. Label one column by zero and each other column
by the group element taking zero to it. This gives the addition
table claimed above. At order two the other row is the transposition.

\emph{Existence.}
On \(U\) put \(h(0)=0\) and \(h(x)=1\) for \(x\ne0\).
For \(d=0,1,2\) this function is respectively
\(0,\ x_1,\ x_1+x_2+x_1x_2\). Its polar form
\(b(x,y)=h(x+y)+h(x)+h(y)\) is bilinear. Set
\[
  p_{ij}=h(i)+b(i,j),\qquad q_{jk}=h(j)+b(j,k),\qquad
  r_{ki}=h(k)+b(k,i).
\]
Their sum is \(h(i+j+k)\), as required.

\emph{Uniqueness over the given table.}
Two solutions differ by arrays \(p',q',r'\) with zero sum
for every triple. Fix \(k_0\). Then
\(p'_{ij}=r'_{k_0i}+q'_{jk_0}=s_i+t_j\), say.
It follows that \(q'_{jk}+t_j=r'_{ki}+s_i\) depends only on
\(k\), say it is \(u_k\). The differences therefore amount to
exchanging the bits by \(s_i,t_j,u_k\) in the individual pairs.
They leave every matching fixed exactly when these bits have
one common value. The lifts of the triples are already determined
by the matchings. Finally the vertex partition gives \(3+6|U|\)
vertices.
\end{proof}

\paragraph{The distinction at order four.}
Compare two rows, the first of which is the identity. Each column
below displays the two outputs in that column.
\[
\begin{array}{c|cccc}
\text{second row} &0&1&2&3\\ \hline
 (0\,1)(2\,3) & \{0,1\}&\{0,1\}&\{2,3\}&\{2,3\}\\
 (0\,1\,2\,3)&\{0,1\}&\{1,2\}&\{2,3\}&\{0,3\}
\end{array}
\]
The two middle entries of the first row of sets are complementary.
The first two entries of the second overlap in just one member.
Thus the cyclic group table of order four is already excluded by
two rows, although it defines a perfectly good three-net.

\paragraph{A check directly on the cyclic table.}
\phantomsection\label{trialitarian:five-tests}
An independent proof by GPT-6 Astra
\citep[\S\S2--4]{IVLiftChecks} tests the outside-point axiom.
For example, through a prescribed edge over \(j,k\) take the
specified triangle with first index \(i_0\). Above any \(i\ne i_0\)
the two bits that would join its second and third vertices are,
respectively, their bits plus \(p_{ij}\) and \(r_{ki}\).
They must differ. Their difference in \(\mathbb F_2\) is
\(p_{ij}+q_{jk}+r_{ki}\), giving the off-table part of
\eqref{eq:trialitarian-signs}. Conversely this difference selects
exactly one neighbor for each of those two points. The special
points over \(i_0\) and on the base are already accounted for
by the mate and base edges.

Here is the obstruction of that proof in the three matching arrays.
For \(k=i+j\bmod 4\) as table rule, take the five off-table
triples in the first row and the three on-table triples in the second.
\[
 \begin{array}{c|ccccc}
 \text{off}&(3,0,0)&(0,1,0)&(0,0,1)&(3,1,1)&(3,0,1)\\
 \text{on}&(0,0,0)&(0,1,1)&(3,1,0)&&
 \end{array}
\]
These are all eight vertices of \(\{0,3\}\times\{0,1\}^2\).
Summing \eqref{eq:trialitarian-signs} over them cancels every
matching bit twice. The other side is \(5=1\) in \(\mathbb F_2\),
a contradiction. This test needs no choice of normalized signs.

For a second way to see uniqueness, use the cells of the addition
table as in \citep[\S\S5--6]{IVLiftChecks}. Write
\(X_{xy}=p_{xy}\), \(Y_{xy}=r_{x+y,x}\). The matching from
\(y\) to \(x+y\) then has bit \(X_{xy}+Y_{xy}\).
By switching the second, first and third classes in that order,
fix \(X_{0y}=X_{x0}=Y_{0y}=0\), leaving the origin in the
first class unswitched. At the cell \((0,y,y)\) test first an
outside point above \(x\ne0\) in the first class, then one
above \(x+y\) in the last. This gives
\[
 X_{xy}+Y_{x,x+y}=1,\qquad X_{xy}+Y_{xy}=1.
\]
Thus row \(x\) of \(X\) is constant on cosets of \(\{0,x\}\)
and vanishes on that subgroup. Only at order four is there another
coset. For \(i\notin\{0,x\}\) use the off-table triple
\((x,x,i+x)\). Its equation is
\(X_{xx}+X_{ix}+Y_{ix}+Y_{xi}=1\), so \(Y_{xi}=0\)
and \(X_{xi}=1\). This forces \(X_{xy}=b(x,y)\) and
\(Y_{xy}=h(x)+b(x,y)\). Switching the last class by \(h(k)\)
gives the normalization used in the matrix calculation below.

\paragraph{Counts with fixed labels.}
Over a fixed table of finite order \(c\), coherence alone leaves
\(p\) and \(q\) arbitrary and determines \(r\), since for each
\(k,i\) precisely one \(j\) has \(L(i,j)=k\). The bit exchanges
have a common kernel of size two. There are consequently
\(2^{2c^2-3c+1}\) classes of coherent lifts over this table
before imposing \(\mathrm{(K)}\).

There are \(1,2,144\) admissible tables on fixed sets of sizes
\(1,2,4\), respectively. We use the autotopy calculation of
\citep[\S56, final remark, p.~285]{Hua2026}.
An autotopy consists of three relabelings preserving addition,
so they satisfy \(f(i)+g(j)=l(i+j)\).
For the general identity and two proofs of the Klein count
see \citep[\texttt{autotopism\_iff} and
\path{card_klein_autotopisms}]{IVHua74Lean}.
Putting each variable equal to zero in turn shows that \(f,g,l\)
are translates of a common linear automorphism and the last
translation is the sum of the first two. Thus the orbit has size
\((c!)^3/(c^2|\operatorname{GL}(U)|)\). There is one admissible
cover class over each table.

Together with Theorem~\ref{thm:trialitarian-sections-global-axiom}
this leaves only the edgeless graphs, the single triangle and
windmills outside the three regular cases. In particular no infinite
nondegenerate graph remains. The complementary reconstruction
from a marked point is Theorem~\ref{thm:trialitarian-binary-coordinate-kernels}.

\paragraph{Lifting the symmetries of the table.}\phantomsection
\label{trialitarian:two-lifts}
For the Klein four table the count for the triangle stabilizer is
\(96\cdot2\cdot6=1152\) \citep[\S56, p.~285]{Hua2026}.
The computation there gives the \(96\) autotopies. The six permutations of the triangle give the last factor. The account explicitly leaves the lift outside the formalization. Why does each autotopy have exactly two lifts?
The argument works even between two different labeled tables
\citep[\S4]{IVDoubleLift}. Pull the target cover back along
the given isomorphism of three-nets, preserving the named classes.
Theorem~\ref{thm:trialitarian-liftable} identifies the source
cover with this pullback by switches, giving a lift.
Two lifts differ by an automorphism over the identity.
On each triple its three switches agree, since the two lifts of
the triple are opposite. Every pair of indices from distinct
classes occurs in a triple, so the switch is constant throughout.
The two choices commute with every lift, since a bijection of
pairs carries the partner of each point to the partner of its image.

By reconstruction, such automorphisms of a lifted table extend
by fixing the base pointwise. Conversely an automorphism fixing the
three base vertices preserves their outside fibers, their pairs
and the lifted relation. Write \(G\) for the full graph automorphism group and
\(a_0,a_1,a_2\) for the base vertices. For the addition table
on \(U\) the pointwise stabilizer fits into the central extension
\begin{equation}\label{eq:trialitarian-central-lift}
 1\longrightarrow C_2\longrightarrow G_{(a_0,a_1,a_2)}
 \longrightarrow (U\times U)\rtimes\operatorname{GL}(U)
 \longrightarrow 1 .
\end{equation}
The translation parameters are the images of zero in the first two
classes. The common linear part acts diagonally on them under
composition. This gives orders \(2,8,192\) respectively.
The same transport works for all six permutations of the three
classes, since \(i+j+k=0\) is symmetric. This gives the setwise
order \(1152\), recovered from roots in
\eqref{eq:trialitarian-triangle-stabilizer}.

At order four no choice of one lift per autotopy respects
composition. Take a basis \(a,b\) of \(U\).
Translate the three indices by \(a,b,a+b\), respectively. This
autotopy has order two. In the cover constructed above, write
\(\beta\) for the polar form of \(h\) and add the following
bits to the three labels as the indices move.
\[
         \beta(i,a+b),\qquad \beta(j,a),\qquad \beta(k,b).
\]
Indeed \(h(a)=h(b)=h(a+b)=\beta(a,b)=1\), so
\(p_{i+a,j+b}+p_{ij}=\beta(i,a+b)+\beta(j,a)\).
Cyclically the other two differences are the sums of the
corresponding bits. Squaring this lift adds
\(\beta(a,a+b)=\beta(b,a)=\beta(a+b,b)=1\)
in all three classes. The other lift differs by simultaneous
exchange, which commutes with the first. Both therefore have
order four. This obstruction concerns the quotient by simultaneous
exchange, a different quotient from the action on the three vertices
of the base triangle.

\subsection{How to recover the signs from a labeled table}
\label{trialitarian:sign-normal}

A reader interested only in the possible graphs can pass to
\S\ref{sec:trialitarian-parameters-symmetries}. For a specified
table, how does one write down all the matchings with a prescribed
choice of signs on a few fibers? We use the integer matrices of
\citep[\S B.1]{IVSA04Nets} and the character calculation of
\citep[\S\S2--3]{IVDoubleLift}. The latter starts from
Cameron's size theorem. Indeed in a nonempty lift each base point
misses the two other classes, and a point in a class misses the
two other base points. Each point lies on at least two lines.
This gives a generalized quadrangle with three points on every
line. In the grid case it is the three-by-three grid. Otherwise
\citep[Theorems~7.1 and~7.3, pp.~90--92]{Cameron2015} gives
order \((2,c)\) with \(c=2,4\). Counting the lines through a
base point reads off the class size \(c\) downstairs. We obtained
the same restriction directly from the rows of the table.

The cover here is over the three quotient sets, with identifications
over the relation. In the factorization theorems of Thas and Thas
\citep[Theorems~1.1--1.2]{IVThasCovers}, one removes a thick full
subquadrangle which is a geometric hyperplane. Projection to its
subtended ovoids and their rosettes is then unique up to an
automorphism of the target. A triangle does not supply such
a subquadrangle. Here we fix the quotient diagram and classify
the pair coverings with their coherent identifications.

\paragraph{The sign test.}
Put \(A_{ij}=(-1)^{p_{ij}}, B_{jk}=(-1)^{q_{jk}}\) and
\(C_{ki}=(-1)^{r_{ki}}\). For a moment start with just these
three square sign matrices of size \(c>0\). They give an
admissible table and cover precisely when, over the integers,
\begin{equation}\label{eq:trialitarian-sign-matrices}
 AB=(2-c)C^{\mathsf T},\qquad
 BC=(2-c)A^{\mathsf T},\qquad CA=(2-c)B^{\mathsf T}.
\end{equation}
In fact, fixing \(i,k\), the first equation says that
\(\sum_j A_{ij}B_{jk}C_{ki}=2-c\). Exactly one summand
is positive. The other equations do the same for the other
two kinds of pair. The positive products therefore give the
table, and \eqref{eq:trialitarian-signs} gives the required
matchings with no extra triangles. Conversely the unique
positive product over each pair gives all three equations.

Index the first row and column in each class by \(0\).
Switching by signs \(u_i,v_j,w_k\) multiplies the three entries
by \(u_iv_j,v_jw_k,w_ku_i\). Take
\[
 u_i=A_{i0}A_{00},\qquad v_j=A_{0j},\qquad w_k=B_{0k}A_{00}.
\]
The first row and column of \(A\) and the first row of \(B\)
are now positive. A switch preserving them has every sign equal,
so the normalized matrices are unique in their orbit.

For \(c=1\) all three entries must now be \(+1\). The three
base points, the three positive points and the three negative
points form the rows of the rook grid. Each column consists of
a base point and its pair. For \(c=2\), \(AB=0\) forces
\(A\) singular and hence all positive. The rows of \(B\) must
be opposite. Now \(BC=CA=0\) forces opposite rows and zero
row sums in \(C\). Thus the two solutions are
\[
 A=\begin{pmatrix}1&1\\1&1\end{pmatrix},\qquad
 B=\begin{pmatrix}1&1\\-1&-1\end{pmatrix},\qquad
 C=(-1)^d\begin{pmatrix}1&-1\\-1&1\end{pmatrix}.
\]
The positive products give \(k=i+j+d\) in \(\mathbb F_2\).

\paragraph{Why the matrices of order four are Hadamard.}
\phantomsection\label{trialitarian:hadamard}
Identify each class downstairs with \(U=\mathbb F_2^2\),
preserving \(0\). Use \(b(x,y)=x_1y_2+x_2y_1\) as above.
Every invertible linear map of \(U\) preserves \(b\), since
its determinant is one. We follow the normalized proof in
\citep[\S3]{IVDoubleLift}.

Each dot product in \eqref{eq:trialitarian-sign-matrices}
is \(\pm2\). Thus the two vectors disagree in an odd number
of positions and their products of entries have opposite signs.
Starting with the first row of \(A\) and using \(AB\) gives
negative column products in \(B\) and positive row products
in \(A\). Starting with the first row of \(B\) and using
\(BC\) gives negative column products in \(C\) and positive
row products in \(B\). Using the first column of \(A\) in
\(CA\) gives negative row products in \(C\) and positive column
products in \(A\).

The four possible rows of \(A\), positive at zero and of product
one, are the four characters \(j\mapsto(-1)^{b(u,j)}\).
Their indices, counted with multiplicity, start with zero and
sum to zero by the column products. A repetition would therefore
give two equal pairs of rows. But \((AB)C=A(BC)\) gives
\(C^{\mathsf T}C=AA^{\mathsf T}\), so equal rows of \(A\)
give equal columns of \(C\). Two such pairs would give positive
row products in \(C\). Thus every character occurs once.
The three nonzero indices can be permuted arbitrarily by linear
maps, giving \(A_{ij}=(-1)^{b(\alpha i,j)}\) with
\(\alpha\in\operatorname{GL}(U)\).

Orthogonality gives \(AA^{\mathsf T}=4I\). Substitute
\(C=-B^{\mathsf T}A^{\mathsf T}/2\) into \(BC=-2A^{\mathsf T}\)
to get \(BB^{\mathsf T}=4I\), and then \(CC^{\mathsf T}=4I\).
The three rows of \(B\) after its first row are balanced.
The six balanced rows of length four are precisely the three
nontrivial characters and their negatives. Orthogonality again
uses each character once up to sign. Write
\[
 B_{jk}=(-1)^{Q(j)+b(\beta j,k)},\qquad
 \beta\in\operatorname{GL}(U),\quad Q(0)=0.
\]
The negative product in the first column means \(Q\) has odd
support. There are just four choices, namely
\(Q_d(j)=h(j)+b(d,j)\) for \(d\in U\). For \(d=0\) the
support is all three nonzero points. For \(d\ne0\) only \(d\)
remains in it.

\paragraph{The reconstruction formula.}
\phantomsection\label{trialitarian:sign-formula}
Here \(d\) denotes the translating vector, independent of the
earlier dimension index. Set \(\varepsilon_0=-1\) and
\(\varepsilon_d=1\) for \(d\ne0\).
Since \(Q_d\) has polar form \(b\), translating \(j\) by \(t\)
gives
\[
 \sum_j(-1)^{Q_d(j)+b(j,t)}
   =(-1)^{Q_d(t)}\sum_j(-1)^{Q_d(j)}
   =2\varepsilon_d(-1)^{Q_d(t)} .
\]
Apply this identity to \(AB\) with \(t=\alpha i+\beta^{-1}k\).
The equation \(AB=-2C^{\mathsf T}\) determines the last matrix.
The result, including the table, is
\begin{equation}\label{eq:trialitarian-sign-formula}
 \begin{aligned}
 A_{ij}&=(-1)^{b(\alpha i,j)},&
 B_{jk}&=(-1)^{Q_d(j)+b(\beta j,k)},\\
 C_{ki}&=-\varepsilon_d(-1)^{Q_d(\alpha i+\beta^{-1}k)},&
 L(i,j)&=\beta(\alpha i+j+d).
 \end{aligned}
\end{equation}
Indeed, for any \(\alpha,\beta,d\) as above, \(A,B\) are
Hadamard, so \(C=-B^{\mathsf T}A^{\mathsf T}/2\) gives the two
other matrix equations as well. The triple product equals
\(-\varepsilon_d(-1)^{Q_d(j+t)}\). For either support just
described this is positive precisely at \(j+t=d\), giving the
table displayed.

To recover the parameters, put \(r=L(0,0)\). Then
\[
 \beta j=L(0,j)+r,\qquad
 \beta\alpha i=L(i,0)+r,\qquad d=\beta^{-1}r.
\]
Thus all \(6\cdot6\cdot4=144\) choices give different tables.
A proposed table must agree with the formula in every cell.
For addition itself both linear maps are the identity and
\(d=0\). In the original bit construction, switch the first
class by \(h(i)\). The resulting matching bits are
\(b(i,j), h(j)+b(j,k), h(k+i)\), exactly the three signs
in \eqref{eq:trialitarian-sign-formula} written additively.

The enumeration in \citep[\S B.1]{IVSA04Nets} instead fixes
the positive entries above and tests \(2^9\) matrices \(A\)
against \(2^{12}\) matrices \(B\). For each pair \(C\) is
forced. This tests the same possibilities without a choice of
linear coordinates. Starting from the tables gives a shorter
finite check. Of the \(576\) labeled Latin squares of order four,
the \(144\) recovered by \eqref{eq:trialitarian-sign-formula}
are exactly those satisfying \eqref{eq:trialitarian-signs}.

\section{Finite cardinalities and triangle symmetries}
\label{sec:trialitarian-parameters-symmetries}

\begin{corollary}[Finite parameters]
\label{cor:trialitarian-finite-parameters}
In the nondegenerate case, suppose the common finite quotient cardinality is
\(c=|E_a|>0\). Then
\[
 \begin{aligned}
 |\Gamma|&=c^2,& |\widetilde\Gamma|&=2c^2,& |X_a|&=2c,\\
 |S|&=3+6c=3(1+2c),& \deg(s)&=2+2c,& |T(s)|&=1+c,\\
 |T|&=1+3c+2c^2=(1+c)(1+2c),&&&
 |A|&=3(1+c)(1+2c).
 \end{aligned}
\]
Here \(T(s)\) is the set of triangles through \(s\), and the degree
and line count hold at every vertex. In incidence terminology these are
parameters of order \((2,c)\). They assert no existence for arbitrary
positive integers \(c\). The base triangle alone also satisfies the
formulas with \(c=0\); windmills with more than one triangle do not belong
to this regular case.
\end{corollary}

\begin{proof}
A quotient pair bijection gives \(|\Gamma|=c^2\), and every free
two-element cover doubles finite cardinality. The vertex partition gives
\(|S|=3+6c\). The triangle partition gives one base triangle, \(c\)
vertical triangles for each of three base vertices, and \(2c^2\) upper
triangles. This yields the displayed count of \(T\). Each edge is in
exactly one triangle and each triangle has three edges, so \(|A|=3|T|\).

For a base vertex, its triangles are \(B\) and its \(c\) vertical
triangles. For \(s\in X_a\), there is one vertical triangle. Its upper
triangles are in bijection with \(X_b(s)\), which has \(c\) points;
the completing map of the section theorem gives this bijection and its
inverse. Thus every vertex is on exactly \(1+c\) triangles. Distinct
triangles through it share no further vertex, and every incident edge lies
in one of them. Each contributes two neighbors, proving the degree formula.
The expansions \(1+3c+2c^2=(1+c)(1+2c)\) are now identities between
already counted finite sets. They do not replace a count or an existence
argument. The separate descriptions of the triangle and windmills establish
the final boundary cases.
\end{proof}

For a thick finite quadrangle, a \emph{symmetry about a line}
in the sense of Payne and Thas
\citep[\S8.1, pp.~105--106]{IVPayneThasQuadrangles} fixes
setwise every line meeting that line. Such symmetries form a group
of order dividing \(s\) in order \((s,t)\). Here \(s=2\), and
opposition supplies the nonidentity element. Indeed each line
meeting the given one consists of a point on it and a pair
exchanged by opposition. Thus every line is an axis of symmetry.
The same exchange has a direct description on the grid, outside
the thick case.

Scan~107 asks how to recognize this automorphism. Compare
\citep[claim~1652]{IVPointStudies} and
the interpretation by Claude Opus~5.5 of p.~106. The latter requires
the fixed set to be a triangle and every line meeting it to be
preserved. With no fixed point off the triangle, this forces
the exchange of the other two points of each such line.
The following test uses adjacency alone once the base is fixed.

\begin{theorem}[Canonical triangle symmetries and their image]
\label{thm:trialitarian-triangle-symmetries}
For every triangle \(t\) of a graph satisfying the full axioms, the
canonical partner exchange \(\sigma_t\) is a graph automorphism and
\(\operatorname{Fix}(\sigma_t)=t\). It is nonidentity if \(S\ne t\).
The assignment \(t\mapsto\sigma_t\) is injective and satisfies
\[
 g\sigma_tg^{-1}=\sigma_{g(t)}
 \qquad(g\in\operatorname{Aut}(S,A)).
\]
Its images therefore generate a normal subgroup of the full automorphism
group.

Having exactly three fixed vertices does not characterize its image, even
for a finite nondegenerate graph. Requiring the fixed three-set additionally
to be a triangle is still insufficient. An exact replacement is the following:
for a specified triangle \(t\), an automorphism \(u\) equals
\(\sigma_t\) if and only if it fixes \(t\) pointwise and sends every
vertex outside \(t\) to an adjacent vertex. This criterion implies
\(u^2=1\); no separate order assumption is needed.
\end{theorem}

\begin{proof}
Apply the base reconstruction and vertical-opposition proposition with base
\(t\). They give the automorphism and its precise fixed set. The fixed
set recovers \(t\), proving injectivity. A graph automorphism \(g\)
sends the base-neighbor fibers for \(t\) onto those for \(g(t)\)
and sends each unique partner-completing triangle onto the corresponding
one. Hence it conjugates the two partner exchanges as displayed. Conjugation
permutes all the generators, so their generated subgroup is normal.

For the first failure consider the graph on \(\{0,1,2\}^2\) whose
adjacency means equality of exactly one coordinate. Its triangles are the
three rows and the three columns. An edge lies in exactly its row or column,
and a vertex outside any such triangle has exactly its same-column or
same-row neighbor on it. Thus the full axioms hold; every vertex is on two
triangles. The coordinate interchange \((i,j)\mapsto(j,i)\) is an
automorphism of order two. Its fixed vertices are \((0,0),(1,1),(2,2)\),
a three-set with no edges. It is therefore not a canonical triangle symmetry.

For the stronger failure let the vertices be the two-subsets of
\(\{1,2,3,4,5,6\}\), with adjacency meaning disjointness. A triangle
is a partition into three pairs. Two disjoint pairs have exactly one
completing pair, their complement. A two-subset outside a given partition
uses one element from each of two blocks, and is disjoint from exactly the
third block. The full axioms again hold, and this graph is nondegenerate.
Take
\[
 t=\{\{1,2\},\{3,4\},\{5,6\}\}.
\]
Both permutations \((12)(34)\) and \((12)(34)(56)\), acting on
two-subsets, are automorphisms of order two whose fixed-vertex set is exactly
\(t\). For \((12)(34)\), an invariant two-subset is one of its two
exchanged blocks or the pair of fixed elements \(\{5,6\}\); for the
triple transposition it is one of its three exchanged blocks. These are all
possibilities in each case.

The canonical symmetry of \(t\) is induced by the triple transposition.
Indeed, an outside pair uses one element from each of two blocks of the
partition. Exchanging within those blocks gives the disjoint complementary
pair in their four-element union, which is exactly its partner relative to
the remaining base pair. The double transposition is different: it sends
\(\{1,5\}\) to \(\{2,5\}\), whereas the canonical partner is
\(\{2,6\}\). Thus the triangle-valued fixed set still does not
characterize the canonical symmetry.

Finally suppose \(u\) fixes \(t\) pointwise. It preserves each outside
fiber, because the unique neighbor on \(t\) is preserved. Within such
a fiber the only neighbor of a vertex is its partner. Consequently the
additional condition \(x\sim u(x)\) forces \(u(x)=\sigma_t(x)\)
for every outside vertex. On \(t\) the two maps already agree. Conversely
the canonical partner exchange has this property by its definition. This
proves the exact criterion, including the single-triangle case, when the
outside condition is vacuous and pointwise fixation forces the identity.
\end{proof}

\section{Source scope for the trialitarian constructions}
\label{sec:trialitarian-source-scope}

\paragraph{Vertices in the definition of a triangle.}
\label{sf:trialitarian-triangle-typing}
The first definition on scan~93 writes \(\mathfrak P_3(A)\), although
\(A\) has just been defined as the edge set and the three members of a
triangle are subsequently used as vertices. The correctly typed set is
\(\mathfrak P_3(S)\). Scan~131 explicitly uses
\(T\subseteq\mathcal P_3(X)\), with \(X\) its vertex set. The graph
and incidence formulations of
Theorem~\ref{thm:trialitarian-weak-quadrangle-axioms} agree with that
vertex interpretation. This is a local typing repair; the claimed
equivalence of axioms is valid \cite[scans~93, 131]{GrothCote74}.

\paragraph{Which adjacency defines the partner.}
\label{sf:trialitarian-partner-typing}
The displayed proposition on scan~94 describes a unique \(s'\in X_a\)
linked to \(a\). Every element of \(X_a\) is linked to \(a\) by
definition. The unique partner is the vertex \(s'\) linked to \(s\)
within that fiber, or equivalently the third vertex of the unique triangle
through \(\{a,s\}\). The adjacent diagram and the subsequent involution
construction have this latter meaning. The reconstruction proof establishes
the exact statement without turning the wording into an additional hypothesis
\cite[scans~94--95]{GrothCote74}.

\paragraph{Three conditions in the reconstruction.}
\label{sf:trialitarian-reconstruction-hypotheses}
Scan~97 displays pair-projection injectivity, adds partner exclusion between
the lines, and adds the separate triangle-closure condition in its sideways
margin. These are respectively \(\mathrm{(I)}\), \(\mathrm{(E)}\)
and \(\mathrm{(K)}\) above. The sentence on scan~98 refers only to
condition \((\alpha)\), the injectivity condition, when asserting that the
reconstructed graph satisfies the axioms. Reconstruction also requires
partner exclusion and triangle closure. The first explicit example in
Theorem~\ref{thm:trialitarian-base-reconstruction} has injective pair
projections but a second triangle on a matching edge. The second example
also obeys partner exclusion but creates an extra upper triangle. Thus both
conditions are needed for this reconstruction
\citep[scans~97--98]{GrothCote74}. In particular, the sideways
addition on scan~97 carries mathematical weight. The transcription
reads its conclusion as equality of the three completing triples.
The compilation \citep[pp.~280, 285]{Hua2026} treats the end of the margin as
uncertain and gives two mathematical reconstructions.
Under pair injectivity, the equivalence of the two conclusions
follows by applying the three projections to the proposed tuple.
Indeed the equality condition alone forces injectivity. Given
two triples with two coordinates in common, take the missing
coordinate of the first to form a tuple. Use the second triple to
complete the common pair and the first twice to complete the
remaining pairs. Equality forces the two original triples to agree.
This is the step \texttt{Ka.star} of \citep{IVHua74Lean}.
The proof of the reconstruction does not depend on resolving
the handwriting.

\paragraph{Opposition, sections and the cover data.}
\label{par:trialitarian-cover-scope}
The product on scan~96 uses one factor for each vertex of
the triangle. The repeated index would lose one projection.
On scan~99 it is two \emph{points} of the same outside fiber
that are paired. On scans~103--104 the notation \(\Gamma_\alpha\)
for a quotient has the role of \(E_\alpha\) in the preceding
diagram \citep[notes on scans~96, 99 and 103]{IVK74Orbits}.
The exact-one condition of scan~99 gives the matching between each two
opposition orbits. Invariance of upper triangles also uses the retained
triangle-closure condition, not just pair injectivity. The section bijections,
the windmill cases and the automatic upper-triangle axiom are the assertions
of scans~100--101; the source already gives the short argument for the last
one. The canceled Proposition~6 is not a further retained theorem.
Scans~102--104 explicitly retain the additional compatibility condition and
a transitive system of isomorphisms of the pulled-back covers. Consequently
three covers without their coherent identifications are not the stated
classification data. Theorem~\ref{thm:trialitarian-three-net-double-covers}
gives the morphisms and both natural inverse comparisons for arbitrary
cardinalities \citep[scans~99--104]{GrothCote74}. A three-net
alone may have any nonempty quasigroup table.
Theorem~\ref{thm:trialitarian-liftable} determines exactly which
tables admit covers satisfying the extra triangle condition and
classifies the covers over each such table.

\paragraph{Finite counts and degenerate graphs.}
\label{par:trialitarian-parameter-scope}
The retained formulas on scan~105 are correct when the three quotient sets
have the common finite size \(c\). The point, edge and triangle counts
follow from the vertex and triangle partitions; the uniform number of
triangles through each point follows from the section bijections. The
polynomial identities are consequences of these counts. They are not an
existence assertion for every \(c\), and the division-by-three displays
are not used as infinite-cardinal arithmetic. The base triangle corresponds
to \(c=0\); a larger windmill has nonuniform point degrees and is treated
separately. For \(c>1\) the formulas specialize the standard thick
quadrangle counts; the thin grid case \(c=1\) is included in the direct
proof here \cite[scans~100, 105]{GrothCote74}
\cite[\S1.1, pp.~457--458]{Thas2003TranslationDualFlock}.

\paragraph{Three fixed vertices do not identify a canonical symmetry.}
\label{sf:trialitarian-fixed-point-converse}
The drawings on scan~106 distinguish isolated points, a triangle,
the windmill with at least two branches and the case where every
point belongs to at least two triangles. In the windmill the
common center is the only point adjacent to all others. Every
automorphism fixes it, so the transitivity argument to follow
needs the nondegeneracy assumption
\citep[scans~106--108]{GrothCote74,IVK74Orbits}.

The canonical automorphism, its exact fixed set, injectivity, conjugation
formula and normal subgroup generated on scan~107 all persist. For the
converse on that scan, an involution with three fixed vertices needs a
further condition. Coordinate interchange on the nine-point grid fixes an
independent three-set. In \(\operatorname{KG}(6,2)\), the double and
triple transpositions in
Theorem~\ref{thm:trialitarian-triangle-symmetries} fix the same triangle,
but only the triple transposition is its canonical partner exchange. Thus
specifying a triangular fixed set does not repair the converse. The theorem
gives an exact replacement using adjacency of each outside point to its
image, and separates the identity on a single triangle from exact order two
\cite[scan~107]{GrothCote74}.
\chapter{Canonical symmetries, faithful sections and marked grids}
\label{ch:trialitarian-symmetry-counts}

The retained claims on cote~74 scans~108--116 concern the group generated
by canonical triangle symmetries, the precise exceptions to a connectivity
lemma, even products of vertical symmetries, and labeled-grid counts.
The crossed-out experiment on scan~117 is recorded separately
\cite[scans~108--117]{GrothCote74}.
The triangle axioms, their weak incidence interpretation and the existence
of the canonical automorphisms are those of
Theorems~\ref{thm:trialitarian-weak-quadrangle-axioms} and
\ref{thm:trialitarian-triangle-symmetries}. The finite parameter convention
is that of Corollary~\ref{cor:trialitarian-finite-parameters}.
By Theorem~\ref{thm:trialitarian-liftable} the three nondegenerate
graphs have \(9,15,27\) points. We give an independent way to see
the restriction on the finite parameter by following the action on
the pairs over one vertex.

\section{Movement by canonical symmetries}
\label{sec:trialitarian-generated-symmetries}

Let $S$ be a finite nondegenerate graph satisfying the triangle axioms:
every edge lies in exactly one ordinary triangle, and a vertex outside
an ordinary triangle is adjacent to exactly one of its vertices.
The common parameter is $q>0$: there are $q+1$ triangles through a
point, $3(2q+1)$ points, and $2(q+1)$ neighbors of each point.
For an ordinary triangle $T$, its canonical symmetry $\sigma_T$ fixes
$T$ pointwise and exchanges the two other points on each line joining
a point outside $T$ to its unique neighbor in $T$.
Composition is from right to left.  The canonical-symmetry theorem says
that these involutions are graph automorphisms, and their definition gives
\[
 g\sigma_Tg^{-1}=\sigma_{gT}.
\]
If $T,U$ meet, $\sigma_T$ preserves $U$ setwise, so this identity also
shows that $\sigma_T$ and $\sigma_U$ commute.
Conversely if they commute, \(\sigma_T\) preserves \(U\).
An involution of a three-set has a fixed point there, and every
fixed point of \(\sigma_T\) belongs to \(T\). Thus the lines
meet. This is the size-three argument for
\citep[8.1.3(i)]{IVPayneThasQuadrangles}, and includes the grid.
Write $G=\operatorname{Aut}(S)$ and
$G^\circ=\langle\sigma_T:T\text{ an ordinary triangle}\rangle$.
Thus $G^\circ$ is normal in $G$.

For a base triangle $T_0=\{a,b,c\}$ put
$A=N(a)\setminus T_0$, $B=N(b)\setminus T_0$,
$C=N(c)\setminus T_0$.  These are disjoint sets of size $2q$ and
partition $S\setminus T_0$.  Each has a mate involution $x\mapsto x'$
coming from its vertical triangle with the corresponding base vertex.
For $x\in A$, $N(x)\cap B$ and $N(x)\cap C$ are sections of the mate
pairs, each of cardinal $q$; replacing $x$ by $x'$ complements both
sections.  These facts follow by applying the unique-neighbor axiom to
each vertical triangle.  Two nonadjacent points have exactly $q+1$
common neighbors: on each of the $q+1$ triangles through the first
point, the second has a unique neighbor, and these neighbors are all
distinct.  For distinct nonmates $x,y\in A$, one of these common
neighbors is $a$, and all the other $q$ lie in $B\amalg C$.

\begin{theorem}[The group generated by triangle symmetries]
\label{thm:trialitarian-generated-symmetry-group}
For a finite nondegenerate graph with positive parameter $q$, let
$G^\circ$ be generated by its canonical triangle symmetries.
This is a normal subgroup of the full automorphism group.
Every adjacent pair is exchanged by one canonical symmetry, and every
two vertices are related by a product of at most two such symmetries.
If $q>1$, the stabilizer of a vertex interchanges any specified two
nonadjacent neighbors. Hence $G^\circ$ is transitive on ordered adjacent
pairs, edges and ordinary triangles, and its canonical symmetries form
one conjugacy class in both $G^\circ$ and the full group.

In the concrete models the exact subgroups are
\[
\begin{array}{c|c|c|c}
 |S|&G&G^\circ&[G:G^\circ]\\\hline
 9&(S_3\times S_3)\rtimes C_2&S_3\times S_3&2\\
 15&S_6&S_6&1\\
 27&W(E_6)&\ker(\det:W(E_6)\to\{\pm1\})&2.
\end{array}
\]
Their orders are respectively $36,720,25920$.
For the grid, the subgroup is vertex-transitive but has two edge orbits
of size nine, two ordered-edge orbits of size eighteen, two triangle
orbits of size three, and two canonical-symmetry conjugacy classes of
size three. In the other two models the vertex, edge, ordered-edge,
triangle and canonical-conjugacy orbit sizes are respectively
$(15,45,90,15,15)$ and $(27,135,270,45,45)$.
For the single-triangle boundary case, $G^\circ$ is trivial.
\end{theorem}
\begin{proof}

\textbf{General transitivity.}
We follow the construction of scans~108--110, with the marginal
exception in scan~108
\citep{GrothCote74}, also noted by Claude Opus~5.5 and in
\citep[claims~1653--1654]{IVPointStudies}.
For $q>0$, $G^\circ$ is transitive on vertices.  Indeed, if $x,y$ are
adjacent and $\{x,y,z\}$ is their triangle, choose a different triangle
through $z$.  Its symmetry exchanges $x$ and $y$.  If $x,y$ are
nonadjacent, they have a common neighbor, so a product of at most two
such symmetries takes $x$ to $y$.

Suppose now $q\geq2$.  The stabilizer $(G^\circ)_a$ is transitive on
$N(a)$.  A symmetry through $a$ other than the triangle on a given edge
$as$ exchanges the mate pair $s,s'$ while fixing $a$.  It therefore
suffices to handle neighbors $s,t$ in different triangles through $a$.
Choose a third triangle $T_0=\{a,b,c\}$ through $a$.  Choose a common
neighbor $u\ne a$ of $s,t$.  This $u$ is not adjacent to $a$, since a
triangle through $a$ cannot contain both $s$ and a further neighbor of
$s$ except its fixed mate, which is not adjacent to $t$.
Its unique neighbor in $T_0$ is consequently $b$ or $c$; interchange
these names to make it $b$.
Let $\{s,u,v\}$ and $\{t,u,w\}$ be the two completed triangles.
The projections of each of these triangles to $T_0$ are a bijection,
so $v,w\in C$.  The vertical symmetries
\[
 \alpha=\sigma_{\{c,v,v'\}},\qquad
 \beta=\sigma_{\{c,w,w'\}}
\]
commute.  They both exchange $a,b$ and fix $c$, while
$\alpha(s)=u$ and $\beta(u)=t$.  Their product fixes $a,b,c$ pointwise
and sends $s$ to $t$.  Since it is an involution, it also sends $t$ to
$s$.  All the named triangles and points are well-defined: in particular
$v\ne w$, because otherwise the edges $su,tu$ would have the same
unique completed triangle.

Combining point transitivity and this stabilizer transitivity proves
transitivity on ordered adjacent pairs.  Each ordered adjacent pair has
a unique third point, so the action is also transitive on labeled
ordinary triangles, unlabeled ordinary triangles, and edges.  The
conjugacy formula then makes all $\sigma_T$ one conjugacy class in
$G^\circ$, hence also one in $G$.

\textbf{The nine-point exception.}
Use the isomorphic rook presentation of the grid, with vertices
$(i,j)\in\{0,1,2\}^2$ and adjacency equality of exactly one coordinate.
Its ordinary triangles are its rows and columns.  A row symmetry
exchanges the two other rows pointwise along columns; a column symmetry
exchanges the two other columns.  Hence
\[
 G^\circ=S_3\times S_3,\qquad
 G=(S_3\times S_3)\rtimes C_2.
\]
The factor $C_2$ exchanges the two coordinate directions.  The subgroup
$G^\circ$ has order $36$, is transitive on vertices, and has precisely
two edge orbits and two triangle orbits, one for each direction.  Its
triangle symmetries form two conjugacy classes, which the outer
coordinate exchange interchanges.  To relate this to the complement-rook
presentation used elsewhere, over $\mathbb F_3$ the invertible map
$(x,y)\mapsto(x+y,x-y)$ carries the two nonzero-slope directions to the
two coordinate directions.

\textbf{The fifteen-point example.}
Write its vertices as duads of a six-element set, with disjoint duads
adjacent.  An ordinary triangle is a perfect matching
$\{ij,kl,mn\}$.  Its symmetry is induced by the permutation
$(ij)(kl)(mn)$ of the underlying six-set: this fixes exactly the three
matching duads and exchanges the two completions at every other duad.
The product of two such permutations sharing one pair is a double
transposition on the other four letters.  Normality of $G^\circ$ in the
full $S_6$ supplies all double transpositions.  Products such as
$(12)(34)(12)(35)$ are 3-cycles, so these generate $A_6$.
The original triple transpositions are odd, whence
\[
 G^\circ=G=S_6,\qquad |G^\circ|=720.
\]

\textbf{The twenty-seven-point example: an analytic index-two proof.}
Here $G=W$, the already established reflection group on the lattice
with basis $h,e_1,\ldots,e_6$, quadratic form
$h^2=1$, $e_i^2=-1$, and $h\cdot e_i=e_i\cdot e_j=0$ for $i\ne j$.
The vertices are
$E_i=e_i$, $L_{ij}=h-e_i-e_j$, and
$Q_i=2h-\sum_{j\ne i}e_j$.
The determinant character of this seven-dimensional lattice action is
a surjection $\det:W\to\{\pm1\}$ because each generating root reflection
has determinant $-1$.

For $T=\{E_1,L_{12},Q_2\}$, its canonical symmetry has the transpositions
\[
 (E_2\ Q_1),\quad(E_j\ L_{2j}),\quad(L_{1j}\ Q_j)
 \quad(3\leq j\leq6),
\]
and
\[
 (L_{34}\ L_{56}),\quad(L_{35}\ L_{46}),\quad(L_{36}\ L_{45}).
\]
Directly on the lattice basis its matrix is
\[
 M=\begin{pmatrix}
3&0&2&1&1&1&1\\
0&1&0&0&0&0&0\\
-2&0&-1&-1&-1&-1&-1\\
-1&0&-1&-1&0&0&0\\
-1&0&-1&0&-1&0&0\\
-1&0&-1&0&0&-1&0\\
-1&0&-1&0&0&0&-1
\end{pmatrix}.
\]
To recover the columns, take the indicated images of
\(E_i=e_i\) and use \(h=L_{12}+E_1+E_2\). This forces
\(Mh=L_{12}+E_1+Q_1=3h-2e_2-\sum_{j=3}^6e_j\).
Substitution on all 27 vectors gives the displayed permutation.  It satisfies $M^2=1$ and has trace $-1$.
Thus its $+1$ and $-1$ multiplicities are $3$ and $4$, respectively,
and $\det M=1$.  Triangle transitivity and conjugacy now show
$G^\circ\subseteq\ker\det$.

Fix $E_1$.  Its five incident triangles are
$T_i=\{E_1,L_{1i},Q_i\}$, $2\leq i\leq6$.
Let $D$ be generated by their five commuting symmetries.  On the ten
neighbors of $E_1$, grouped into the five pairs
$\{L_{1i},Q_i\}$, the symmetry $\sigma_{T_i}$ flips every pair except
the $i$th.  Consequently its image contains the full even-weight
subspace of $\mathbb F_2^5$, of order $16$, and $|D|\geq16$.
Coordinate permutations of indices $2,\ldots,6$ give a subgroup $P=S_5$
fixing $E_1$, normalizing $D$, and acting faithfully on these five
triangles.  As $D$ fixes all five triangles, $D\cap P=1$.
The full point stabilizer has order $51840/27=1920$; hence
$|D||P|\leq1920$, forcing $|D|=16$ and
\[
 W_{E_1}=D\rtimes S_5.
\]
This argument proves at once that the possible kernel of $D$ on the ten
neighbors is trivial; no unproved faithfulness of exterior coordinates
has entered it.

Put $K=(G^\circ)_{E_1}$.  Then $D\subseteq K$, and the image of $K$ in
$S_5$ is normal in $S_5$, since $G^\circ$ is normal in $W$.
This image is nontrivial: the previously proved stabilizer transitivity
on neighbors moves one incident triangle to another.  It lies in $A_5$,
because $D$ has positive lattice determinant and the determinant of
an index permutation is its ordinary sign.  A nontrivial subgroup of
$A_5$ normal in $S_5$ is all of $A_5$.  One elementary verification is
that its order must be one plus a sum of the $S_5$-conjugacy class sizes
$15,20,24$ of the nonidentity even permutations, and must divide $60$;
only $1$ and $60$ meet these two conditions.  Therefore
\[
 K=D\rtimes A_5,
 \qquad |G^\circ|=27\cdot16\cdot60=25920,
 \qquad G^\circ=\ker(\det:W\to\{\pm1\}).
\]
This also proves that transitivity of $G^\circ$ on ordinary triangles
does not imply equality with the full automorphism group.

For completeness, the degenerate graph consisting of one triangle has
only the identity canonical symmetry, so $G^\circ=1$ and $G=S_3$.
It is excluded from the positive-parameter transitivity assertion.

\end{proof}

\section{Sections and the even vertical subgroup}
\label{sec:trialitarian-even-vertical-group}

On scans~112 and~114--115 the neighbors in one outside fiber
serve to identify a point of another
\citep{GrothCote74} \citep[scans~112, 114--115]{IVK74Orbits}.
In the \hyperref[sec:trialitarian-binary-point-coordinates]{coordinates at \(b\)}
one also records the neighbor on the base triangle. For points of
\(A\) it is always \(a\), so omitting it loses nothing there.
Across \(A\) and \(C\) this coordinate records the side.
For \(q=1\) either choice in the one remaining pair occurs on
both sides. For \(q=2,4\) the whole section has fixed parity
once origins are chosen, so the remaining coordinates already
determine the side by
Theorem~\ref{thm:trialitarian-binary-coordinate-kernels}.
This explains how the section tests on these sheets and on
scans~128--130 fit together
\citep[claims~1655, 1662--1663]{IVPointStudies}.

\begin{theorem}[Connectivity, faithful sections and four vertical factors]
\label{thm:trialitarian-faithful-sections-even-words}
In a finite nondegenerate graph with positive parameter \(q\),
fix a base triangle $\{a,b,c\}$ and use the outside fibers $A,B,C$
and their mate pairs as above. Let $\tau_i$ be the $q$ canonical
symmetries of the vertical triangles through $b$ other than the base,
and let $H_b=\langle\tau_i\tau_j\rangle$. Then
\[
 H_b\simeq\ker\bigl(\mathbb F_2^q\xrightarrow{\sum}\mathbb F_2\bigr),
 \qquad |H_b|=2^{q-1}.
\]
It fixes the base pointwise and acts freely on $A$ and $C$.
For $q\ne1,2$, any two points $s,t\in A$ admit a walk
$s\sim u\sim s_1\sim v\sim t$, with $u,v\in B$ and $s_1\in A$.
The group $H_b$ is then regular on each other fiber, and any two of its
points are related by at most four of the specified vertical symmetries.
The section map $s\mapsto N(s)\cap B$ is injective. Necessarily $q=4$.
Thus every finite nondegenerate positive parameter belongs to
$\{1,2,4\}$, without an additional uniqueness assertion.

The exceptions are exact: at $q=1$ the section map is injective but the
bipartite section graph has two components, each one edge; at $q=2$ it
has two components, each $K_{2,2}$, and the section map has two fibers
of size two. In the concrete models the even subgroup has two singleton
orbits, two two-point orbits, or one eight-point orbit on another fiber.
For two upper triangles $(u,v_1,w_1)$ and $(u,v_2,w_2)$, the product
$\tau_{v_1}\tau_{v_2}$ exchanges $w_1,w_2$ and fixes the base; no
exchange of the two entire triangles is asserted.
\end{theorem}
\begin{proof}

\textbf{Connectivity lemma.}
Assume $q\geq3$ and take $s,t\in A$.  If
$N_B(s)=N(s)\cap B$ and $N_B(t)$ meet, use a common point for both
intermediate points to obtain the required walk
$s\sim u\sim s_1\sim v\sim t$ with $s_1=s$.
Otherwise the two sections, both of size $q$, partition $B$ into
$B'\amalg B''$.  If some $r\in A$ has neighbors in both parts, choose
one neighbor in each; this gives the required walk with $s_1=r$.

If no such $r$ exists, every $N_B(r)$ equals $B'$ or $B''$.
Thus $A=A'\amalg A''$, where these two classes are complementary
sections of the mate pairs and each has size $q$.
For distinct $r_i,r_j\in A'$, the points $r_i,r_j'$ are distinct
nonmates, have $a$ as a common neighbor and have no common neighbor
in $B$.  Their other $q$ common neighbors all lie in $C$, so
\[
 N_C(r_i)=N_C(r_j')=C\setminus N_C(r_j).
\]
Take three distinct members $r_1,r_2,r_3$ of $A'$.  The equations for
$(1,2)$ and $(1,3)$ give $N_C(r_2)=N_C(r_3)$, whereas that for $(2,3)$
makes these sections complementary.  This is impossible because
$C$ is nonempty.  The four-step connectivity is proved.

\textbf{The elementary even subgroup.}
Let $\mathcal V_b$ be the $q$ vertical triangles through $b$ other than
$T_0$, and put $\tau_i=\sigma_{V_i}$ for $V_i\in\mathcal V_b$.
Let $H_b$ be generated by all $\tau_i\tau_j$.  The $\tau_i$ commute
because their triangles meet at $b$, so $H_b$ is elementary abelian.
Each $\tau_i$ exchanges $a,c$ and fixes $b$, so every element of $H_b$
fixes $T_0$ pointwise and preserves $A,B,C$ separately.
On $B$, $\tau_i$ fixes the $i$th mate pair and flips each of the other
$q-1$ pairs.  An even exponent vector $\epsilon\in\mathbb F_2^q$
therefore flips exactly the pairs indexed by $\epsilon$.
This proves, with no assumption on $q$ other than positivity, that
\[
 H_b\simeq\{\epsilon\in\mathbb F_2^q:\sum_i\epsilon_i=0\},
 \qquad |H_b|=2^{q-1}.
\]
In particular its restriction to $B$ is faithful.

If $\{u,v_1,w_1\}$ and $\{u,v_2,w_2\}$ are upper triangles with
$u\in A$, $v_i\in B$, $w_i\in C$, then
$\tau_{v_1}(w_1)=u$ and $\tau_{v_2}(u)=w_2$.
Their commuting product exchanges $w_1,w_2$ and fixes $T_0$.
There is no implication that it fixes $u$ or exchanges the two entire
upper triangles; that stronger sentence in the primary manuscript is
canceled.

Apply the connectivity lemma with the roles of $B,C$ interchanged.
For each two-step portion \(x\sim w\sim y\) with \(x,y\in A\)
and \(w\in C\), complete the two edges by \(v,v'\in B\).
Then \(\tau_v(x)=w\) and \(\tau_{v'}(w)=y\).  Thus, when $q\geq3$, every two points of $A$ are related
by a product of at most four of the $\tau_i$.  Repeating a generator
twice permits padding to four if desired.  In particular $H_b$ is
transitive on $A$.

\textbf{Faithfulness and the exact parameter consequence.}
The map $A\to\mathcal P(B)$, $x\mapsto N_B(x)$, is $H_b$-equivariant.
Every nonidentity element of $H_b$ flips at least one mate pair of $B$,
so it fixes no section.  If an element fixes $x\in A$, it preserves
$N_B(x)$ and must therefore be the identity.  Consequently the
transitive $H_b$-action on $A$ is regular.  The equivariant section map
is also injective: if $N_B(x)=N_B(y)$, the unique $h$ sending $x$ to
$y$ preserves this section and is the identity.
Moreover
\[
 2q=|A|=|H_b|=2^{q-1}.
\]
For integers $q\geq3$ this equation has the unique solution $q=4$:
it fails at $3$, holds at $4$, and thereafter $2^{q-1}/(2q)$ strictly
increases, since its successive ratio is $2q/(q+1)>1$.
Thus the preceding general finite argument also limits the positive
parameters to $1,2,4$, without classifying all geometries of a given
parameter or invoking a classification theorem.

\textbf{Why the exceptional parameters cannot be omitted.}
For the grid in rook coordinates, take a row as the base triangle.
The bipartite graph between $A$ and $B$ consists of two disjoint edges.
Thus the required walk cannot join the two members of $A$, although
the two neighborhood sections are distinct.
For the Kneser graph take $T_0=\{12,34,56\}$, $a=12$, $b=34$.
Then
\[
 A=\{35,36,45,46\},\qquad B=\{15,16,25,26\},
\]
and
\[
 N_B(35)=N_B(45)=\{16,26\},\qquad
 N_B(36)=N_B(46)=\{15,25\}.
\]
The bipartite graph is a disjoint union of two $K_{2,2}$'s.
The walk again fails between its components, and the section map has
exactly two fibers of size two.  Thus even the speculative implication
that complementary sections must come from mates cannot be asserted
uniformly at $q=2$.  At $q=4$, injectivity and mate complementation prove
that implication.  At $q=1$ the section map is injective directly.
No canceled stronger transitivity on all upper triangles is used.

The freeness argument above uses only that a section is changed by any
nonempty set of mate flips; it applies at every positive parameter,
including $1$ and $2$. To justify the stated component descriptions at
that full finite scope, put $F_b=\langle\tau_i\rangle$.
An odd word exchanges \(a,c\). An even word whose exponent
vector modulo two is nonzero acts nontrivially on \(B\).
If the vector vanishes, commutativity and \(\tau_i^2=1\)
reduce the word to the identity. Thus $F_b\simeq\mathbb F_2^q$.
On $A\amalg C$ an odd word exchanges the two parts, and an even word
acts freely by the section argument. The whole action is therefore free.
For $s\in A$, choose the unique member $v$ of the $i$th pair of $B$
adjacent to $s$; completion of the triangle on $s,v$ gives exactly
$\tau_i(s)\in C$. The $q$ such points are distinct, since otherwise
one cross edge would have two different completing vertices.
They exhaust the $q$ cross neighbors of $s$, and the same holds from $C$.
Every connected component is consequently the orbit of $F_b$, with
adjacency toggling one coordinate: it is the cube $Q_q$.
There are $4q/2^q$ components, giving $2Q_1,2Q_2,Q_4$ in the three
possible cases. This proves the exceptional descriptions without assuming
uniqueness of all graphs of a given parameter. The even subgroup orbit
sizes follow from $|H_b|=2^{q-1}$ and $|A|=2q$.
\end{proof}

\section{Labelled and unlabeled grid counts}
\label{sec:trialitarian-marked-grid-counts}

\begin{proposition}[Pinned triangles and grids]
\label{prop:trialitarian-marked-grid-counts}
In the same finite nondegenerate scope, the numbers of embeddings of a
fixed labeled ordinary triangle and a fixed labeled nine-point grid are
\[
 6(q+1)(2q+1),\qquad 12q^2(q+1)(2q+1),
\]
respectively. Every fixed marked triangle has exactly $2q^2$ extensions
to a marked grid. The number of unlabeled grid images is
$\frac16q^2(q+1)(2q+1)$.
The full automorphism groups act simply transitively on marked grids in
the concrete nine- and fifteen-point graphs. In the twenty-seven-point
graph there are $120$ images and $8640$ marked grids; the full group acts
transitively with pointwise grid stabilizer $S_3$, so this action is not
free.
\end{proposition}
\begin{proof}

A marked ordinary triangle means an embedding of a fixed three-point
triangle; a marked grid means an embedding of a fixed nine-point grid.
An unlabeled image is a different object.  The number of ordinary
triangles is
\[
 |\mathcal T|=\frac{|S|(q+1)}3=(q+1)(2q+1),
\]
so the number of marked ordinary triangles is
$6(q+1)(2q+1)$.

Fix an ordinary triangle $T_0$.  There are $3q$ other triangles meeting
it (one of the $q$ others through each of its three vertices), hence
exactly
\[
 (q+1)(2q+1)-1-3q=2q^2
\]
triangles disjoint from it.  Each such triangle $U$ has one vertex in
each of $A,B,C$: every point of $T_0$ has exactly one neighbor in $U$,
and this incidence is a bijection.  Then
\[
 X=T_0\amalg U\amalg\sigma_{T_0}U
\]
is an induced grid.  The three summands are disjoint, because a triangle
cannot contain both members of a vertical mate pair.  Its triangles are
these three parallel triangles and the three vertical triangles; all
other adjacencies are determined by the unique-neighbor axiom.  This
is precisely the nine-point rook grid after arranging the three summands
as rows.  Conversely, a grid containing $T_0$ has exactly two other
triangles parallel to it; these give the two choices of $U$ producing it.
There are therefore $q^2$ unlabeled grids containing $T_0$.

Within a fixed grid, a fixed embedding of a specified ordinary triangle
has precisely two extensions to an automorphism of the entire grid:
its pointwise stabilizer exchanges the two other parallel triangles.
It follows that a fixed marked triangle in $S$ has $2q^2$ extensions
to a marked grid.  Consequently
\[
 \#\{\hbox{marked grids in }S\}=12q^2(q+1)(2q+1),
\]
and, dividing by the grid automorphism order $72$,
\[
 \#\{\hbox{unlabeled grids in }S\}
 =\frac{q^2(q+1)(2q+1)}6.
\]
This derivation proves the uniform extension count directly; it does
not infer it from an unproved ambient transitivity assertion.

For $q=1$ the ambient grid has exactly $72$ marked self-embeddings,
and its full automorphism group acts regularly on them.
For the concrete $q=2$ graph, its full group $S_6$ has order $720$,
equal to the number of marked grids.  The pointwise stabilizer of a
standard grid is trivial: write its nine vertices as the duads crossing
a partition $A\amalg B$ into two triples.  A permutation fixing these
nine duads fixes each element of $A$ by intersecting two crossing duads
through it, and similarly fixes each element of $B$.  Thus one orbit
already has $720$ members, exhausting all marked grids.  The action is
regular, and here $G=G^\circ$.
For $q=4$ there are $120$ unlabeled and $8640$ marked grids.  The
already checked shadow reconstruction gives a pointwise grid stabilizer
$S_3$ of order $6$ in $W$, so the full group is transitive but not free
on marked grids.  No assertion of freeness is transported from $q=1,2$
to $q=4$.

\end{proof}

\section{The canceled group-table experiment}
\label{sec:trialitarian-cancelled-group-trial}

On cote~74, scan~117, Grothendieck tries a group law and crosses
out the argument \citep{GrothCote74}. Its precise conditional
content is given by \citep[\S56, pp.~282, 284--285]{Hua2026}
and \citep[\texttt{p116}]{IVHua74Lean}.
Suppose the relation is \(xyz=1\) in a group. For every \(a\),
consider
\[
             (x,y,z)\longmapsto(x,a^{-1}z^{-1},a^{-1}y^{-1}).
\]
If all these maps preserve the relation, applying them to
\((1,1,1)\) gives \(a^2=1\) for every \(a\). Inversion is then
the identity, so the group is abelian. Conversely these two
properties give \(x(a^{-1}z^{-1})(a^{-1}y^{-1})=xyz\).
Even a single fixed \(a\) suffices if the map works for every
triple, as in the reading by Claude Opus~5.5 of p.~116.
Set \(y=1,\ x=z^{-1}\). Then \(z=a^{-1}z^{-1}a^{-1}\),
so \((az)^2=1\) for every \(z\). The calculation assumes
a group table at the outset.
Theorem~\ref{thm:trialitarian-liftable} deduces one from
the matchings, using neither a group law nor these maps as
hypotheses.

What part of the canceled subgroup diagram can one read on the
graph? The last symbol in the proposed faithfulness test is
uncertain \citep[scan~117]{IVK74Orbits}. Keep the actions on
pairs and on their members separate. Write the three quotient
sets as \(U\), with \(x+y+z=0\). The vertical symmetry through
the first base vertex at index \(i\) induces
\[
  \varphi_i(x,y,z)=(x,z+i,y+i),\qquad
  \varphi_i\varphi_j(x,y,z)=(x,y+i+j,z+i+j).
\]
Indeed, it preserves each pair in the first class. At a point
over \(y\) in the second class it completes the edge to its
unique neighbor over \(i\), giving index \(i+y\) in the third.

Thus the even subgroup \(H_a\) fixes every first index and
induces all simultaneous translations in the other two sets of
indices. On the first \emph{points} it acts faithfully by
even sets of flips, by the proof of
Theorem~\ref{thm:trialitarian-faithful-sections-even-words}.
On the quotient triples its kernel has order \(2^{q-1}/q\).
At \(q=4\) this kernel consists of the identity and simultaneous
mate exchange by \eqref{eq:trialitarian-central-lift}. Products
from \(H_a,H_b\) already realize every translation of a quotient
triple, since the increments have the form \((u,v,u+v)\).
The exchange then gives transitivity on the lifted triples as
well. Transitivity on the other two sets of indices alone holds
even at \(q=1,2\), where \(H_a\) has two orbits on the points
of each of those classes.

\section{Which products fix the base?}
\label{sec:trialitarian-upper-actions}

There are two transitivity questions in scans~110--115
\citep{GrothCote74}. Moving a point over \(a\) to another
such point leaves a choice of upper triangle through its image.
Can we prescribe that triangle too? We give a proof of the orbit
counts of \citep[claim~1654, question~75]{IVPointStudies}.
See also the reading by Claude Opus~5.5 of pp.~110--114.

Take the group generated by all the vertical symmetries for the
base \(T_0\). Denote its pointwise stabilizer of \(T_0\) by
\(H\). A product of two generators through different base
vertices induces a three-cycle. Thus even length alone does not
describe \(H\).
\begin{proposition}
\label{prop:trialitarian-upper-actions}
The group \(H\) is generated by \(H_a,H_b,H_c\).
Its orders and orbit sizes on the upper triangles are
\[
\begin{array}{c|c|c|c}
 q& |H| & \text{orbit sizes} &
 \text{full pointwise stabilizer order}\\ \hline
 1 & 1 & 1,1 & 2\\
 2 & 4 & 4,4 & 8\\
 4 & 32 & 32 & 192
\end{array}
\]
\end{proposition}
\begin{proof}
Write \(\tau_s\) for the symmetry of the vertical triangle
through \(s\in A\), and likewise in the other two classes.
For an upper triangle \(\{s,t,u\}\), in that order over \(a,b,c\),
\(\tau_t\) takes \(a\) to \(c\) and \(s\) to \(u\). Hence
\begin{equation}\label{eq:trialitarian-three-reflections}
 \tau_t\tau_s\tau_t=\tau_u=\tau_s\tau_t\tau_s .
\end{equation}
The subgroup generated by the three \(H_a,H_b,H_c\) is normal
in the vertical group. Conjugation takes a pair of generators
through one base point to another such pair. Modulo this subgroup
all generators through the same point agree. The three remaining
involutions therefore satisfy
\eqref{eq:trialitarian-three-reflections}. Two generate, and
their product has cube one. There are at most six elements in the
quotient. The six permutations of the base are all attained,
proving the assertion about generators.

On quotient triples, Section~\ref{sec:trialitarian-cancelled-group-trial}
gives the translations \((u,v,u+v)\), of order \(q^2\) as
a group. They act regularly there. At \(q=4\) the kernel contains
the simultaneous exchange and can contain nothing more by
\eqref{eq:trialitarian-central-lift}. This yields one orbit
of \(32\). At \(q=1\) every \(H_a\) is trivial.

At \(q=2\) write an upper triangle in the coordinates of the
existence proof of Theorem~\ref{thm:trialitarian-liftable}.
The indices are \(i,j,i+j\) and the bits are
\(\rho,\rho+i,\rho+i+j\). Each \(H_a,H_b,H_c\) has a single
nonidentity element. It flips both pairs in its own class and
translates the other two indices by one. Thus its increments are
\[
\begin{array}{c|ccc}
 &i&j&\rho\\ \hline
 H_a&0&1&1\\
 H_b&1&0&0\\
 H_c&1&1&1
\end{array}
\]
For example the second row must change \(\rho+i\) by one.
Each row preserves \(\rho+j\). Both values occur over every
quotient triple, so the simultaneous exchange is excluded.
The four translations account for all of \(H\), and each value
gives one orbit. The last column of the first table is
\eqref{eq:trialitarian-central-lift}.
\end{proof}

Thus at order four the three subgroups together do act
transitively. Any one of them has only eight elements. No bound
on word length in that one subgroup can give the canceled
conclusion on scan~115.

\subsection{The domain of the identity on scan 126}
\label{trialitarian:restricted-three}
The boxed formula on cote~74, scan~126 uses the vertical
symmetries through \(s,t,u\) and the symmetry of \(T_0\)
\citep{GrothCote74}, following the reading by Claude Opus~5.5 of p.~125.
The test of \citep[claim~1661, question~78]{IVPointStudies}
concerns \(A\setminus\{s,s'\}\). Why this restriction?

The conjugation calculation below the box gives a global
identity. Indeed, substituting for \(\tau_u\) in
\eqref{eq:trialitarian-three-reflections} gives
\[
       \tau_t\tau_s\tau_u=\tau_s,\qquad
       \tau_u\tau_t\tau_s=\tau_t .
\]
On \(A\setminus\{s,s'\}\) the symmetry \(\tau_s\) acts by
exchanging mates since the unique neighbor on its vertical
triangle is \(a\). Hence the first product agrees with
\(\sigma_{T_0}\) there. On \(\{s,s'\}\) the former fixes
both points and the latter exchanges them. The only other point
of agreement is \(a\), since \(\tau_s\) exchanges \(b,c\)
and exchanges the two classes over them. For the second product
the same restriction must rotate to the class over \(b\).
In particular neither product agrees with \(\sigma_{T_0}\)
on the entire complement of the base.

To follow the small hexagon in the manuscript, take a remaining
\(x\in A\) adjacent to \(u\), replacing \(x\) by its mate
if necessary. It then meets \(t'\), since on the opposite
upper triangle it meets neither \(s'\) nor \(u'\).
Call the completions of \(x,u\) and \(x,t'\) respectively
\(y'\) and \(z'\), as in the paired columns on the sheet.
Then
\[
 x\xrightarrow{\tau_u} y'\xrightarrow{\tau_s} z
  \xrightarrow{\tau_t} x'
  \xrightarrow{\tau_u} y\xrightarrow{\tau_s} z'
  \xrightarrow{\tau_t} x.
\]
Indeed \(\tau_t(x)=z'\) and \(\tau_t(x')=z\).
The product identity determines the middle step, and simultaneous
opposition supplies the other half. This fixes the primes for
the walk, even where individual marks in the adjoining triples
are difficult to read \citep[Q126]{IVK74Orbits}. At \(q=1\)
there is no \(x\) to choose.

\section{Finite checks and source scope}

The program \path{c8_symmetries_391_395/author_control_391_395.py}
constructs four graphs directly from their definitions, the triangle, complement-rook
grid, duads with disjointness, and the seven-coordinate lattice vectors.
It imports no previous or matching program.  It enumerates ordinary
triangles by all three-subsets, constructs every canonical involution
by the unique-neighbor rule, verifies all adjacencies under each map,
and closes the stated generating permutations by a breadth-first queue.
Closure is exact: every newly produced permutation is a generator
product, and termination with closure under all generators yields the
entire generated subgroup.  A greedy sublist is used only after its
closure is computed; every original triangle symmetry is explicitly
checked to lie in the resulting subgroup.

Every ordered base pointing is checked: $6,36,90,270$ pointings in the
four graphs.  The program forms all sections, all vertical even
subgroups, all common-neighbor components and all even words of length
at most four.  Its grid enumeration is complete by the disjoint-triangle
construction proved above.  It also verifies the pointwise and setwise
grid stabilizers against the explicitly generated full groups.
The resulting orders are
\[
\begin{array}{c|rrrr}
 &K_3&T_0&T_1&T_2\\\hline
 |G|&6&72&720&51840\\
 |G^\circ|&1&36&720&25920\\
 \#\text{grids}&0&1&10&120
\end{array}
\]
and the positive-parameter section-component sizes are respectively
$(1,1)$, $(2,2)$, and $(8)$; the section-fiber sizes are
$(1,1)$, $(2,2)$, and eight ones.  This exact check corroborates the
analytic proofs, including the determinant character and both exceptions;
none of these mathematical proofs relies solely on an unexplained
numerical group order.

The separate calculation in \path{verify_triangle_nets.py}
starts with the matching bits. It generates the vertical group
at every base and compares its pointwise kernel with the group
generated by pairs through a common base point. It also checks
\eqref{eq:trialitarian-three-reflections} and both products
for every ordering of each base and every upper triangle. The
numbers of choices of \(x\) on the restricted domain, summed
over those configurations, are \(0,1440,51840\) for \(q=1,2,4\).

\subsection*{Comparison with the manuscript pages}
\label{par:trialitarian-symmetry-source-scope}
On scans~108--110 the element denoted first by \(g\) and then
by \(u\) fixes \(a\) and exchanges two of its neighbors.
The proof on scan~110 also fixes a third triangle through \(a\)
pointwise. The canceled note continues on scan~113. The two
factors in this proof share their center. For the larger group
in the corollary on scan~111, see
Proposition~\ref{prop:trialitarian-upper-actions}
\citep[scans~108--115]{IVK74Orbits}.
Scan~108 retains the grid exception to edge and triangle transitivity.
Scans~112 and~114 explicitly restrict the connectivity lemma to finite
$q\ne1,2$; the counterexamples above confirm both exclusions.
Its suggestion that complementary sections should determine a mate was
not a proved assertion there: it follows here at $q=4$, whereas the
$q=2$ fibers explain why it cannot be used without a scope restriction.
The stronger whole-upper-triangle exchange on scan~114 and the stronger
upper-triangle transitivity sentence on scan~115 are canceled.
What remains, the exchange of the specified two vertices and the four-symmetry bound, is proved. Scan~116's marked counts and its
fifteen-point freeness agree with the proved formulas.
For the grid the two factors have degree three, as on scan~108
and in the very next display on scan~116. A degree-five factor
in the preceding line would already give order \(720\) in
place of \(36\). The reading of that digit is uncertain
\cite[scans~108--116]{GrothCote74}.

\paragraph{Canceled trial.}\label{sf:trialitarian-cancelled-group-trial}
The argument on scan~117 is canceled. Its conditional calculation
is examined in Section~\ref{sec:trialitarian-cancelled-group-trial}.
The reconstruction of the table from the graph uses
\eqref{eq:trialitarian-signs} independently.

\paragraph{Proofs and finite checks.} The two analytic proofs of the grid count use, respectively, disjoint ordinary triangles and the already established square envelope. A finite program checks all pointings and all canonical involutions; the general proofs and the cubic index-two proof are analytic.
\section{The two inner actions of a cubic grid}
\label{sec:cubic-grid-bitorsors}

The six ordinary triangles of a nine-point grid split into two parallel
families. These ordinary triangles are distinct from its independent
shadow triads. The following result identifies the two actual inner
factors and their common orbits, using the earlier inner-grid and
shadow constructions at their proved scope
\cite[scan~125]{GrothCote74}
\citep[claim~1660]{IVPointStudies}. For the three reflections
compare the reading by Claude Opus~5.5 of p.~124.
The two partitions into six-point sets require more than the
multiplication table of the reflections.

\begin{theorem}[The two inner factors and their common bitorsors]
\label{thm:cubic-grid-inner-bitorsors}
Let $X$ be a grid in the twenty-seven-point graph $S$, and order its
two parallel families $I,J$ of ordinary triangles. The subgroups
$G_I=\langle\sigma_t:t\in I\rangle$ and
$G_J=\langle\sigma_t:t\in J\rangle$ are commuting copies of $S_3$
with trivial intersection. Each acts simply transitively on the same
three six-point subsets of $S\setminus X$. Their common orbit set is
canonically the omitted three-set $I_0(X)$ of
Theorem~\ref{thm:cubic-shadow-reconstruction}. Each orbit $O$ is an
induced $K_{3,3}$, and the three $X\cup O$ are exactly the fifteen-point
Kneser envelopes containing $X$.

Evaluation on the left by $G_I$ and the right action
$x\cdot h=h^{-1}(x)$ of $G_J$ make every common orbit a bitorsor.
Isomorphisms of the ordered marked configurations act by conjugation
on both groups and equivariantly on the orbit family; exchanging the
two parallel families exchanges the two group roles.

For either factor, cyclically index its three generating involutions by
$s_0,s_1,s_2$. With right-to-left composition and
$[g,h]=ghg^{-1}h^{-1}$,
\[
 s_0s_1=s_1s_2=s_2s_0=\pi,\qquad
 \pi^3=1,\quad\pi\ne1,\qquad
 [s_i,s_{i+1}]=\pi^{-1}.
\]
Reversed products are $\pi^{-1}$; conjugating one distinct reflection
by another gives the third, and a product of three distinct reflections
equals its middle reflection.

For arbitrary commuting free actions of two groups isomorphic to $S_3$,
a decomposition into bitorsors holds exactly when their individual orbit
partitions coincide. Freeness alone does not imply this condition.
\end{theorem}

\begin{proof}

Let $A,B,C$ be disjoint three-element sets. Use the checked partial-section
model of the cubic graph: vertices are the pairs in
\[
 X=A\times B,\qquad A\times C,\qquad B\times C.
\]
Two vertices in the same component are adjacent when both coordinates
differ. Two vertices in different components are adjacent when their
common-fibre coordinate is equal. The nine-point grid to be fixed is $X$.
An ordinary triangle in $X$ is the graph of a bijection $\phi:A\to B$.
Its canonical symmetry is the map
\[
\begin{aligned}
 s_\phi(a,b)&=(\phi^{-1}(b),\phi(a)),&& (a,b)\in A\times B,\\
 s_\phi(a,c)&=(\phi(a),c),&& (a,c)\in A\times C,\\
 s_\phi(b,c)&=(\phi^{-1}(b),c),&& (b,c)\in B\times C.
\end{aligned}
\]
The component of the output in the last two lines is respectively
$B\times C$ and $A\times C$. These formulas fix the graph of $\phi$
pointwise. For example, $(a,c)$ has its unique neighbor on that triangle
at $(a,\phi(a))$, and its partner is $(\phi(a),c)$. For $(a,b)$ not
on the graph, its unique neighbor there is the third $a'$ different
from both $a$ and $\phi^{-1}(b)$; the partner has first coordinate
$\phi^{-1}(b)$ and second coordinate $\phi(a)$. This verifies the displayed symmetry formulas
directly against the canonical rule on every vertex. The same formulas
also preserve the stated adjacency relation.

Choose temporary identifications $A=B=\mathbb F_3$. The six bijections
split into the two families
\[
 \phi_t(a)=a+t,\qquad \psi_t(a)=-a+t\qquad(t\in\mathbb F_3).
\]
Each family consists of three pairwise disjoint ordinary triangles;
a triangle from one family meets a triangle from the other in exactly
one point. Thus these are intrinsically the two parallel families $I,J$
of ordinary triangles of the grid, independent of the temporary labels.
Let $G_I$ and $G_J$ be generated by their respective symmetries.

For the first family, the displayed formulas give on the outside six-set $A\amalg B$
for any fixed $c$:
\[
 s_{\phi_s}s_{\phi_t}:
 \quad a\in A\longmapsto a+t-s,
 \quad b\in B\longmapsto b+s-t.
\]
Together with a reflection exchanging the two parts, these are exactly
six permutations, a dihedral group of order six, hence $S_3$.
The second family similarly has products acting by the same translation
on both parts, and also generates $S_3$.
The displayed formulas give
\[
 s_{\phi_s}s_{\psi_t}=s_{\psi_t}s_{\phi_s}
\]
on $A\amalg B$, and then on every vertex in the displayed symmetry formulas. The two groups commute.
Their intersection is trivial: their nontrivial three-cycles translate
the two parts with opposite, respectively equal, signs; their
transpositions use bijections of opposite parity. Thus
\[
 \langle G_I,G_J\rangle=G_I\times G_J\cong S_3\times S_3,
 \qquad |G_I G_J|=36.
\]
This is the inner group of
Theorem~\ref{thm:cubic-inner-grid-symmetries}.
In the setwise stabilizer of \(X\), of order \(432\),
the subgroup fixing each element of the omitted three-set
\(I_0(X)\) has order \(72\) by
Theorem~\ref{thm:cubic-shadow-reconstruction}. Fixing the nine
points of \(X\) individually gives a different subgroup of order
\(6\) by Proposition~\ref{prop:trialitarian-marked-grid-counts}.

For either family, number its three reflections cyclically as $s_0,s_1,s_2$.
With the right-to-left composition convention,
\[
 s_0s_1=s_1s_2=s_2s_0=\pi,
 \qquad \pi^3=1,\qquad \pi\ne1.
\]
With $[g,h]=ghg^{-1}h^{-1}$, the reversed products are $\pi^{-1}$, and
\[
 [s_0,s_1]=[s_1,s_2]=[s_2,s_0]=\pi^2=\pi^{-1}.
\]
Conjugating one distinct reflection by another gives the third.
The product of three distinct reflections, in any order, is its middle
reflection. In particular $s_0s_1s_2=s_1$. Thus the relation
used on \hyperref[trialitarian:restricted-three]{scan~126}
is the one from scan~125 applied to the three vertical triangles
of a grid. These statements follow either
by the preceding explicit translations or by multiplying the displayed
relations, and they refer to automorphisms of the full twenty-seven-point graph.

\textbf{Common orbits and their bitorsor structure.}
For $c\in C$ put
\[
 F_c=(A\times\{c\})\amalg(B\times\{c\}).
\]
Each of the two inner factors is transitive on $F_c$: its three-cycles run through
either part and any reflection exchanges the parts. Since the factor
has order six and $|F_c|=6$, this action is free. The three sets $F_c$
are therefore exactly the orbits of either factor and of their product.
Give $F_c$ its usual left $G_I$-action and the right $G_J$-action
\[
 e\cdot h=h^{-1}(e).
\]
Commutation makes these two actions compatible, and each is free and
transitive. Thus $F_c$ is a $(G_I,G_J)$-bitorsor with fully stated
left/right conventions.

One can now read the two three-cycles of scan~125 without
choosing names for the factors of the grid. Pick \(x\in F_c\)
and write \(y=\pi x,\ z=\pi^2 x\). Put primes on their images
under \(s_0\). Since \(s_0\pi s_0=\pi^{-1}\), we have
\(\pi=(x\,y\,z)(x'\,z'\,y')\) on this orbit.
Here \(s_1=s_0\pi\) takes \(x,y,z\) to \(y',z',x'\)
and \(s_2=s_0\pi^{-1}\) takes them to \(z',x',y'\).
The three primed points are in the other part of \(F_c\).

The induced graph on $F_c$ is $K_{3,3}$: there are no edges within
$A\times\{c\}$ or $B\times\{c\}$, and all cross pairs are adjacent.
The checked envelope reconstruction identifies
\[
 X\amalg F_c\cong KG(6,2).
\]
These are exactly the three fifteen-point envelopes of $X$.
The common orbit set $\{F_c:c\in C\}$ is consequently the omitted
three-set $I_0$ in the intrinsic shadow reconstruction. In coordinates
its map is simply $F_c\mapsto c$; intrinsicity follows because shadows
of $(a,c)$ and $(b,c)$ are respectively the corresponding row and column
triads, and the previously proved shadow quotient recovers exactly
these six-point fibres. Equivalently, the already established full grid
stabilizer acts on this quotient as the entire symmetric group of $C$.

An isomorphism of marked cubic graphs carrying $X$ to $X'$ and the
ordered families $(I,J)$ to $(I',J')$ conjugates the groups to $G_{I'},G_{J'}$,
sends common orbits to common orbits, and restricts on each to a map
bi-equivariant for those two conjugation homomorphisms. This states the
arrows of the bitorsor construction. If the two families are left
unordered, an isomorphism may exchange them; its corresponding map is
then to the opposite bitorsor, with the left/right roles exchanged.
No unmarked choice of an ordering is claimed to be canonical.

\textbf{The general final assertion requires an extra hypothesis.}
Let two copies \(G,H\) of \(S_3\) act on a set, with commuting
left actions, each free. Freeness alone does not imply decomposition
into $(G,H)$-bitorsors. Take $E=G\times H$ with the two coordinatewise
left regular actions. Both are free and commute, but there is one joint
orbit of size $36$, whereas an individual-factor orbit has size six.
There is no six-point subset stable and transitive under both factors.

The exact sufficient and necessary extra condition is that the two
individual orbit partitions coincide. Equivalently, each factor is
transitive on every joint orbit, or every joint orbit has six points.
Indeed, common six-point orbits are automatically torsors for both free
actions, and commutation gives the bitorsor law after inverting the
second action. Conversely a bitorsor is one orbit for either factor.
For a joint orbit and a chosen point $e$, its stabilizer in $G\times H$
intersects both coordinate factors trivially. Each projection of the
stabilizer is therefore injective, so the stabilizer is the graph of an
isomorphism between two subgroups of $G,H$. Its order can be
$1,2,3,6$; the joint orbit size is respectively $36,18,12,6$.
Each possibility occurs. Identify the two copies and let
\(G\times H\) act on the left cosets of the diagonal copy of
a subgroup of the specified order. Every point stabilizer is
conjugate to that diagonal subgroup and therefore meets either
factor trivially. The bitorsor case is exactly stabilizer order
six. In the cubic grid both orbits through each point of \(F_c\)
equal \(F_c\).

\end{proof}

\section{Incidence duality and the fifteen-point example}
\label{sec:kneser-pentad-duality}

The edge/factor realization of the fifteen-point quadrangle and its
self-duality are classical; the exact version consulted is
\cite[\S3, pp.~6--7]{McCammond2014ExceptionalSymmetry}.
The traditional syntheme--pentad description is also recalled in
\cite[\S1.4, p.~3 of the dated author version]{HowardMillsonSnowdenVakil2008OuterS6}.
To use the example on that page, start with the last four
matchings. They use twelve distinct duads. The three left over
are \(12,35,46\), so the first matching must be \(12/35/46\)
(the last pair there is printed \(56\)). With this reading every
symbol occurs once in each matching and every duad once in the
pentad. The construction below works with all pentads at once.

Let $\mathsf Q_3$ be the groupoid whose objects are pairs
$\mathcal Q=(X,\mathcal T)$ with $\mathcal T\subseteq\binom X3$
satisfying the four stated axioms: two lines meet in at most one point;
every three pairwise collinear distinct points are a line; a line through
any specified point meets any specified line; and exactly three lines
pass through every point. An arrow is a bijection $f:X\to Y$ such that
$\{f[t]:t\in\mathcal T\}=\mathcal U$. Incidence and its inverse are
therefore both preserved. This specifies isomorphisms, not a larger
category of unspecified incidence-preserving functions.

Theorem~\ref{thm:trialitarian-weak-quadrangle-axioms}
already proves the precise incidence equivalence, uniqueness of the
connecting line for a point outside a line, injectivity of
\[
 x\longmapsto\mathcal T_x=\{t\in\mathcal T:x\in t\},
\]
and preservation of all four axioms by the incidence dual. Those assertions are used here as proved there. The three-lines hypothesis is essential to
this same-type duality: it makes every $\mathcal T_x$ a three-subset.
Uniqueness of a connecting line is stated only for an outside point;
for a point on the given line all three lines through it meet that line.

Explicitly the dual endofunctor is
\[
 D(X,\mathcal T)
 =\bigl(\mathcal T,\{\mathcal T_x:x\in X\}\bigr),
 \qquad D(f)(t)=f[t].
\]
It sends the dual line $\mathcal T_x$ to $\mathcal U_{f(x)}$.
These formulas preserve identities and compositions in their original
direction, so $D$ is a covariant involutive autoequivalence of this
isomorphism groupoid. Its point--line interchange should not be confused
with reversal of the direction of an isomorphism.

The natural bidual isomorphism is
\[
 \eta_{\mathcal Q}:X\longrightarrow D^2(X),\qquad
 x\longmapsto\mathcal T_x.
\]
Its line map sends $t$ to $\{\mathcal T_x:x\in t\}$, and the
inverse sends the uniquely represented dual-dual point $\mathcal T_x$
to $x$. Naturality is the literal identity
$D^2(f)(\mathcal T_x)=\mathcal U_{f(x)}$.
The usual involution coherence also holds:
$D(\eta_{\mathcal Q})=\eta_{D\mathcal Q}$, since both send $t$ to
$\{\mathcal T_x:x\in t\}$. The empty structure is allowed and all
these formulas apply to it. No classification of objects of
$\mathsf Q_3$ is used or concluded.

\begin{theorem}[The six-pentad duality with its precise choice scope]
\label{thm:kneser-pentad-incidence-duality}
For a six-element set $E$, let $\mathcal D(E)$ be its duads,
$\mathcal M(E)$ its perfect matchings, and $\mathcal P(E)$ its pentads:
sets of five perfect matchings partitioning all fifteen duads.
The incidence geometry $K(E)$ has points $\mathcal D(E)$ and lines
$\mathcal M(E)$. Its point graph is $KG(E,2)$.

There are exactly six pentads. Each matching belongs to two of them,
and
\[
 \lambda_E(m)=\{P:m\in P\},\qquad
 \mu_E(d)=\{\lambda_E(m):d\in m\}
\]
give bijections
$\mathcal M(E)\to\mathcal D(\mathcal P(E))$ and
$\mathcal D(E)\to\mathcal M(\mathcal P(E))$. They define a natural
incidence isomorphism $J_E:D K(E)\to K(\mathcal P(E))$ on all
bijections of six-sets.

Every chosen bijection $b:E\to\mathcal P(E)$ gives the objectwise
self-duality $\delta_b=J_E^{-1}K(b):K(E)\to D K(E)$, with explicit
inverse maps on points and lines. For decorated arrows satisfying
$b'f=\mathcal P(f)b$, these self-dualities are natural. There is no
self-duality invariant under all permutations of $E$, and hence no
preferred natural self-duality of this unmarked geometry. Neither
involutivity of an arbitrary chosen map nor a classification of all
objects of $\mathsf Q_3$ is asserted.
\end{theorem}

\begin{proof}

Let $E$ be a six-element set. Write $\mathcal D(E)=\binom E2$ for
its duads, $\mathcal M(E)$ for its partitions into three pairs
(synthemes), and $\mathcal P(E)$ for the sets of five synthemes which
partition the fifteen duads (one-factorizations, also called pentads or
synthematic totals). Let $K(E)$ have points $\mathcal D(E)$ and lines
$\mathcal M(E)$, incident by membership. Its collinearity graph is
$KG(E,2)$, because two different duads are collinear precisely when
they are disjoint. A line through a duad is its union with a matching
of the remaining four points, so exactly three lines pass through it.
This is the admitted fifteen-point example, with all types made explicit.

For the maps below we need the elementary fact that $|\mathcal P(E)|=6$
and every syntheme is in exactly two pentads. Here is a short verification
which also controls the map, without using a classification of generalized
quadrangles. Fix
\[
 m=\{\{a_0,a_1\},\{b_0,b_1\},\{c_0,c_1\}\}.
\]
Every matching containing none of these three duads has exactly one
edge between each pair of the displayed blocks. It is uniquely
\[
 m_{ijk}=\{\{a_i,b_j\},\{b_{1-j},c_k\},
                    \{c_{1-k},a_{1-i}\}\},\qquad (i,j,k)\in\mathbb F_2^3.
\]
Two different such matchings are edge-disjoint exactly when their binary
indices differ in at least two coordinates: a common edge is exactly an
equality of one of the coordinate pairs $(i,j),(j,k),(k,i)$.
To complete $m$ to a pentad one must choose four pairwise edge-disjoint
members among these eight. There are exactly two possible four-subsets,
the even and odd parity classes. To see exhaustiveness, translate the
binary indices so one chosen point is $000$. A chosen $111$ would
exclude all three weight-two points and leave at most two choices total;
otherwise the only possible other three points are exactly those of
weight two. Thus a four-subset is one parity class, as claimed.

There are fifteen synthemes in all: choose the partner of one point in
five ways and match the remaining four points in three ways. Since each
belongs to two pentads and each pentad contains five synthemes,
$|\mathcal P(E)|=15\cdot2/5=6$. Two distinct pentads share at most one
syntheme: if they share $m$, the preceding two completions have disjoint
remaining four-syntheme sets.

It follows that the canonical map
\[
 \lambda_E:\mathcal M(E)\longrightarrow\mathcal D(\mathcal P(E)),
 \qquad m\longmapsto\{P\in\mathcal P(E):m\in P\}
\]
is a bijection. Its values are duads by the preceding argument;
injectivity follows from the at-most-one common syntheme assertion,
and both sets have fifteen members.
For $d\in\mathcal D(E)$ put
\[
 \mu_E(d)=\{\lambda_E(m):m\in\mathcal M(E),\ d\in m\}.
\]
The three displayed duads partition $\mathcal P(E)$, because each
pentad contains exactly one syntheme containing the fixed original
duad $d$. Hence $\mu_E(d)\in\mathcal M(\mathcal P(E))$.
This map is injective: if $\mu_E(d)=\mu_E(e)$, bijectivity of
$\lambda_E$ gives equality of the three synthemes through $d$ and $e$;
but distinct duads are together in at most one syntheme. The two
fifteen-element sets therefore make $\mu_E$ a bijection.

Writing $\mathcal M_d=\{m:d\in m\}$, the maps
\[
 J_E:D K(E)\longrightarrow K(\mathcal P(E)),\qquad
 m\longmapsto\lambda_E(m),\quad
 \mathcal M_d\longmapsto\mu_E(d)
\]
define an incidence isomorphism, since
$d\in m$ is equivalent to $\lambda_E(m)\in\mu_E(d)$.
Both point and line maps and their inverses are now explicit.

The construction is natural for bijections $f:E\to E'$: define
$\mathcal P(f)(P)=\{f[m]:m\in P\}$. Directly from the definitions,
\[
 \lambda_{E'}(f[m])=\mathcal P(f)[\lambda_E(m)],\qquad
 \mu_{E'}(f[d])=\mathcal P(f)[\mu_E(d)].
\]
Thus $K(\mathcal P(f))J_E=J_{E'}D K(f)$. This is a canonical
duality between geometries built on two functorially associated six-sets,
and does not yet identify either six-set with the other.

Choose any bijection $b:E\to\mathcal P(E)$. It produces the promised
objectwise self-duality
\[
 \delta_b=J_E^{-1}K(b):K(E)\longrightarrow D K(E).
\]
Its point map sends a duad $d$ to the syntheme
$\lambda_E^{-1}(b[d])$. Its line map sends a syntheme $m$ to the
dual line $\mathcal M_e$, where
$e=\mu_E^{-1}(\{b[d]:d\in m\})$.
The inverse point map sends $m$ to $b^{-1}[\lambda_E(m)]$; the
inverse line map sends $\mathcal M_d$ to
$\{b^{-1}[a]:a\in\mu_E(d)\}$, a syntheme of $E$.
All these expressions are typed and preserve incidence by the proved
properties of $J_E$ and $K(b)$.

If choices are included as data, an arrow
$(E,b)\to(E',b')$ is a bijection $f$ satisfying
$b'f=\mathcal P(f)b$. On this groupoid the self-dualities obey
\[
 D K(f)\,\delta_b=\delta_{b'}\,K(f).
\]
This is the precise naturality available after including the choice.

\par\smallskip\noindent\textbf{Absence of a preferred self-duality.}\quad

There cannot be a self-duality of $K(E)$ invariant under all permutations
of $E$. Suppose its point map $\alpha:\mathcal D(E)\to\mathcal M(E)$
were equivariant. Fix $d=\{1,2\}$ and let $H\cong S_4$ permute the
other four elements while fixing $1,2$. Then $\alpha(d)$ would be
an $H$-fixed syntheme. The partner of $1$ in that syntheme must be fixed
by $H$, hence must be $2$. But the remaining two pairs would constitute
an $S_4$-invariant perfect matching of its four-point natural set, which
does not exist: its three perfect matchings are permuted transitively.
This contradiction uses only the evident permutation automorphisms of
$K(E)$, and requires no classification of its full automorphism group.

Consequently the category-level natural bidual identification is not a
natural isomorphism between an object and its first dual. The Kneser
object is self-dual, but the displayed self-duality requires a choice
of $b$ (or equivalent additional data). No claim that the chosen
self-duality is involutory, no preferred polarity, and no classification
of all the geometries satisfying the four axioms follows from this
argument.

\end{proof}

\section{Finite controls and exact source scope}

The definition-based control is a separate exact program.
It checks the six canonical maps on all twenty-seven vertices, both
generated groups and their cross commutators, the common regular orbits,
and the induced orbit and envelope degrees. Its matching enumeration
examines every five-subset of the fifteen synthemes and verifies the
incidence maps, the double-pentad map and naturality for all $720$
permutations. These are supplementary finite checks; the degree check alone is not an isomorphism test.

\par\smallskip\noindent\textbf{The concrete bitorsors and the abstract qualification.}\quad
Scan~125 correctly identifies the two triangle families, their commuting
inner factors and the three common six-point orbits. Its final abstract
sentence omits a necessary orbit condition. As the theorem proves, the
two coordinate actions on $S_3\times S_3$ are free and commute, but
have one joint orbit of size $36$. The exact repair is equality of the
individual orbit partitions. This qualification does not affect the
three bitorsors obtained from a cubic grid
\cite[scan~125]{GrothCote74}.
\label{sf:commuting-free-actions-bitorsor}

\par\smallskip\noindent\textbf{A duality functor and a chosen self-duality.}\quad
Scans~131--132 give the incidence axioms and the dual line construction.
Their category-level assertion is already proved in
Theorem~\ref{thm:trialitarian-weak-quadrangle-axioms}; no duplicate
formal theorem is counted for it here. The explicit fifteen-point maps
in Theorem~\ref{thm:kneser-pentad-incidence-duality} establish
objectwise self-duality after a choice, with the actual object and arrow
scope. The natural bidual identification does not itself supply a
preferred first self-duality, and no classification is inferred
\cite[scans~131--132]{GrothCote74}.

\chapter{Incidence counts, marked configurations and binary coordinates}
\label{ch:trialitarian-incidence-flags-coordinates}

How many ways can a triangle lie in a grid inside the
twenty-seven-point graph? A fixed triangle belongs to sixteen
grids. Fix labels on the triangle and extend the labeling to
a grid. There are now thirty-two choices. The two answers
differ because the reflection across a matching fixes each
of its three points and exchanges the two directions of the grid.
To count the symmetries of a flag we must make a third decision.
May the three points themselves be permuted?

Grothendieck's tables \citep[cote~74, scans~118--124]{GrothCote74}
bring these questions together. We first keep track of the
maps forgotten at each step. The last section asks how much
the coordinates of scans~128--130 remember of the vertices.

\section{Complete incidence and extension tables}
\label{sec:trialitarian-incidence-tables}

Compare the recurrence on scans~118--119 with
\citep[R74-06]{IVSA04Marks},
the reading by Claude Opus~5.5 and
\citep[claims 1658--1659, question~77]{IVPointStudies}.
The grid count in Theorem~\ref{thm:cubic-ordinary-hexagon-counts}
and the three positions in Theorem~\ref{thm:cubic-nested-envelopes}
will give an independent way to recover the last column.

Let $T_{-1}=K_3$, $T_0$ be the nine-point grid, $T_1=KG(6,2)$,
and $T_2$ the 27-line graph. An embedding means an injective induced
graph embedding. Put $N_i=|\operatorname{Aut}(T_i)|$, with
\[
 (N_{-1},N_0,N_1,N_2)=(6,72,720,51840).
\]

\begin{theorem}[Images, embeddings, extensions and stabilizers]
\label{thm:trialitarian-incidence-extension-tables}
Let $c_{ij}$ be the number of unlabeled induced images of $T_i$ in $T_j$,
and let $c'_{ij}$ be the number of embeddings of one fixed labeled $T_i$.
With rows and columns ordered $-1,0,1,2$, the complete tables are
\begin{equation}\label{eq:trialitarian-image-embedding-tables}
C=(c_{ij})=
 \begin{pmatrix}1&6&15&45\\0&1&10&120\\0&0&1&36\\0&0&0&1\end{pmatrix},
 \qquad
 C'=(c'_{ij})=
 \begin{pmatrix}6&36&90&270\\0&72&720&8640\\0&0&720&25920\\0&0&0&51840\end{pmatrix}.
\end{equation}
The full target group is transitive on every nonempty image and embedding
set, and $c'_{ij}=N_i c_{ij}$. If $P_{ij}$ and $S_{ij}$ denote the
pointwise and setwise stabilizer orders of an image, then
\begin{equation}\label{eq:trialitarian-stabilizer-tables}
P=\begin{pmatrix}1&2&8&192\\0&1&1&6\\0&0&1&2\\0&0&0&1\end{pmatrix},
 \qquad
 S=\begin{pmatrix}6&12&48&1152\\0&72&72&432\\0&0&720&1440\\0&0&0&51840\end{pmatrix}.
\end{equation}
A zero below the diagonal means that no such image, and hence no such
stabilizer, exists. Restriction of a setwise stabilizer onto the full
source automorphism group is surjective; its kernel is the pointwise
stabilizer. In particular
$N_j=c'_{ij}P_{ij}=c_{ij}N_iP_{ij}$.
For every fixed labeled inclusion $T_\alpha\hookrightarrow T_\beta$
and every $\alpha\le\beta\le\gamma$, the restriction map on embeddings
is surjective and all its fibers have size
$c'_{\beta\gamma}/c'_{\alpha\gamma}$.
The successive extension sizes are $2q_\gamma^2$, $q_\gamma-1$, and
$q_2-2$, on the respective nonempty ranges, where
$(q_{-1},q_0,q_1,q_2)=(0,1,2,4)$.
\end{theorem}
\begin{proof}
For $i\le j$, let $c_{ij}$ count images of $T_i$ in $T_j$ and let
$c'_{ij}$ count embeddings of a fixed labeled $T_i$ in $T_j$.
Every image has precisely $N_i$ isomorphisms from that fixed model,
so $c'_{ij}=N_i c_{ij}$. No action of the target group is needed for
this equality.

In the largest graph the \(45\) triangles each belong to
\(16\) grids and each grid contains six triangles. This gives
\(45\cdot16/6=120\) grids. Each occurs in three Kneser graphs
and each Kneser graph contains ten grids, giving \(120\cdot3/10=36\)
Kneser images. Inside one Kneser graph a triangle is a partition
into pairs, with \(5\cdot3=15\) possibilities. These incidences
give \eqref{eq:trialitarian-image-embedding-tables}.
Rows and columns are ordered $-1,0,1,2$. Below-diagonal entries vanish
by cardinality. The diagonal images are the entire finite target, and
its self-embeddings are its automorphisms.

The full target groups are transitive on all the indicated embeddings.
For triangles this is the full ordered-edge transitivity of Theorem~\ref{thm:trialitarian-generated-symmetry-group};
the grid exception concerns only $G^\circ$, not the full group.
For grids in $T_1$, regularity on marked grids is Proposition~\ref{prop:trialitarian-marked-grid-counts}.
For a grid in $T_2$, shadow reconstruction gives its setwise stabilizer
$\operatorname{Aut}(T_0)\times S_3$, with surjective restriction to
$\operatorname{Aut}(T_0)$, and the 120 grids form one orbit.
For a Kneser image in $T_2$, double-six reconstruction gives the setwise
stabilizer $S_6\times C_2$, with restriction the first projection,
and its 36 images form one orbit. These facts prove both image and
embedding transitivity, with the asserted restriction surjectivity;
there is no inference from a bare image count alone.

Let $P_{ij}$ and $S_{ij}$ denote respectively the orders of the pointwise
and setwise stabilizers of an image. Orbit--stabilizer now gives
\[
 P_{ij}=N_j/c'_{ij},\qquad S_{ij}=N_j/c_{ij}=N_iP_{ij}.
\]
This gives the complete stabilizer tables in \eqref{eq:trialitarian-stabilizer-tables}.
A zero here means that the corresponding embedding does not exist.
The actual group exact sequence is
\begin{equation}\label{eq:trialitarian-restriction-sequence}
1\longrightarrow\operatorname{Fix}_{G_j}(X)
 \longrightarrow\operatorname{Stab}_{G_j}(X)
 \longrightarrow\operatorname{Aut}(X)\longrightarrow1.
\end{equation}
In particular the correct numerical identity is
$N_j=c'_{ij}P_{ij}=c_{ij}N_iP_{ij}$.
Writing $N_j=N_iP_{ij}$ would omit the number of images; it is true
only if that image count is one. This corrects the type of the pointwise
fixer in the continuing source discussion without restoring its canceled preceding argument as a theorem.

Fix a labeled inclusion $T_\alpha\hookrightarrow T_\beta$.
Restriction maps embeddings of $T_\beta$ in $T_\gamma$ to embeddings
of $T_\alpha$. Each fiber is nonempty: start from one nested model and
transport its restricted embedding by ambient embedding transitivity.
The same transitivity identifies all fibers, so their cardinality is
\begin{equation}\label{eq:trialitarian-embedding-extension}
\nu_{\alpha\beta\gamma}=c'_{\beta\gamma}/c'_{\alpha\gamma}.
\end{equation}
This proves the complete extension table by \eqref{eq:trialitarian-image-embedding-tables}, including identity
cases. The successive values requested in the source are
\[
 \nu_{-1,0,\gamma}=2q_\gamma^2\quad(\gamma=0,1,2),\qquad
 \nu_{0,1,\gamma}=q_\gamma-1\quad(\gamma=1,2),\qquad
 \nu_{1,2,2}=2=q_2-2,
\]
where $(q_{-1},q_0,q_1,q_2)=(0,1,2,4)$.
These numbers count extensions of a labeled embedding, not merely
containing unlabeled subgraphs.

Writing $q=q_\gamma$, the compatible polynomial forms on their stated target ranges are
\begin{equation}\label{eq:trialitarian-count-polynomials}
\begin{aligned}
 c'_{-1,\gamma}&=6(q+1)(2q+1),\\
 c'_{0,\gamma}&=12q^2(q+1)(2q+1),\\
 c'_{1,\gamma}&=12q^2(q-1)(q+1)(2q+1),\\
 c'_{2,2}&=12q^2(q-2)(q-1)(q+1)(2q+1)\quad(q=4),\\
 c_{0,\gamma}&=\tfrac16q^2(q+1)(2q+1),\\
 c_{1,\gamma}&=\tfrac1{60}q^2(q-1)(q+1)(2q+1).
\end{aligned}
\end{equation}
For instance, the factor \(q-1\) first appears on extending
a marked grid to a marked Kneser graph. If introduced one row
earlier, it would suppress the unique grid at \(q=1\) and count
the three positions of an envelope at \(q=4\), giving
\(360\) flags in place of \(120\) grids. See the
\hyperref[sf:trialitarian-incidence-table-repairs]{comparison of the formulas}
and Proposition~\ref{cg:prop-bitriangle-counts} for a direct proof
using independent triples.

\end{proof}

\section{All marked-configuration groupoids}
\label{sec:trialitarian-flag-groupoids}

For a strict index list $J=(j_1<\cdots<j_r)$, an object is a graph
isomorphic to $T_{j_r}$ with a nested flag of images of the lower types.
An arrow is an isomorphism carrying every marked image to its counterpart
setwise. Let $\mathsf E_n$ be the groupoid of $n$-sets;
$\mathsf E_{3,3}$ that of six-sets with an unordered partition into
two triples; and $\mathsf E_{2,2,2}$ that of six-sets with an unordered
partition into three pairs. Their arrows are all bijections preserving
the indicated partitions. Let $\mathsf T(H)$ be the groupoid of right
$H$-torsors and equivariant bijections.

Let $\mathsf D_4$ be the groupoid of negative $D_4$ root lattices and all
lattice isometries. Changing the sign of the form gives the usual positive
convention, with exactly the same isometry group. The table on scan~124 labels one entry by triality and another
by a star. For triality we follow the explicit proposal on
cote~69, scan~28 \citep{GrothCote69}. We give a torsor
description for the unmarked graph, leaving the intended meaning
of the star open.

\begin{theorem}[The fifteen setwise flag groupoids]
\label{thm:trialitarian-all-flag-groupoids}
Every nonempty strict flag type in $\{-1,0,1,2\}$ has the following
explicit groupoid equivalence. The last column is the automorphism order
of an object, with every indicated subgraph preserved setwise.
\begin{equation}\label{eq:trialitarian-flag-groupoids}
\begin{array}{c|l|r}
 J&\text{equivalent groupoid}&|\operatorname{Aut}|\\\hline
 (-1)&\mathsf E_3&6\\
 (0)&\mathsf E_{3,3}&72\\
 (1)&\mathsf E_6&720\\
 (2)&\mathsf T(W)&51840\\
 (-1,0)&\mathsf E_3\times\mathsf E_2&12\\
 (-1,1)&\mathsf E_{2,2,2}&48\\
 (-1,2)&\mathsf D_4&1152\\
 (0,1)&\mathsf E_{3,3}&72\\
 (0,2)&\mathsf E_{3,3}\times\mathsf E_3&432\\
 (1,2)&\mathsf E_6\times\mathsf E_2&1440\\
 (-1,0,1)&\mathsf E_3\times\mathsf E_2&12\\
 (-1,0,2)&\mathsf E_3\times\mathsf E_2\times\mathsf E_3&72\\
 (-1,1,2)&\mathsf E_{2,2,2}\times\mathsf E_2&96\\
 (0,1,2)&\mathsf E_{3,3}\times\mathsf E_2&144\\
 (-1,0,1,2)&\mathsf E_3\times\mathsf E_2\times\mathsf E_2&24.
\end{array}
\end{equation}
Here \(W=W(E_6)\). For fixed largest graph the flags of
any one type form a single orbit under its full automorphism group. The triangle-marked cubic groupoid is intrinsically
equivalent to $\mathsf D_4$; its pointwise triangle group is
$W(D_4)\cong C_2^3\rtimes S_4$ of order $192$, and its setwise group is
$W(D_4)\rtimes S_3$ of order $1152$. The complementary $S_3$ acts
faithfully on the three nonzero discriminant classes.
The unmarked cubic groupoid is equivalent to the groupoid of right
$W(E_6)$-torsors. All these equivalences have object maps, arrow maps,
and natural inverse comparisons as constructed below.
\end{theorem}
\begin{proof}
\textbf{The elementary object and arrow maps.}
The three vertices give the first row. A grid gives its six maximal
independent triads, partitioned into its two families; conversely an
unordered $3+3$ partition $A\amalg B$ gives the grid with vertices
$A\times B$ and adjacency difference in both coordinates. A bijection
of partitioned sets acts on pairs. The row/column triads recover the
original partition, and intersections of one triad from each family
recover every grid vertex. Thus both object constructions and all arrow
maps are inverse.

A Kneser graph gives its canonical six-set of five-point independent
stars; a vertex is recovered as its incident pair of stars. Conversely
$E\mapsto KG(E,2)$, with the evident induced maps on two-subsets,
is inverse by Theorem~\ref{thm:cubic-pair-graph-envelope}.
A triangle is then a partition of $E$ into three pairs, giving
$\mathsf E_{2,2,2}$; a grid is a partition of $E$ into two triples,
giving $\mathsf E_{3,3}$.
A triangle contained in that grid is a perfect matching between its two
triples. Its three matching pairs and its unordered two sides give
$\mathsf E_3\times\mathsf E_2$. Conversely take a three-set $U$ and
a two-set $D$, form the six-set $U\times D$, use its two $D$-fibers
for the grid and its three $U$-fibers for the triangle. This reconstructs
the flag and all its arrows, including side exchange.
The same matching interpretation treats a triangle marked in a grid
without a Kneser ambient graph.

For a grid in a cubic graph,
Theorem~\ref{thm:cubic-shadow-reconstruction} recovers the omitted
three-set \(C\). Conversely $(A\amalg B,C)$ reconstructs the full graph
on partial sections $A\times B$, $A\times C$, $B\times C$ with its
marked grid $A\times B$. Thus the groupoid is
$\mathsf E_{3,3}\times\mathsf E_3$, with a genuinely independent
permutation of $C$. Its three Kneser envelopes are indexed by $c\in C$.
Marking one changes this three-set with a chosen element to its
complementary two-set, giving $\mathsf E_{3,3}\times\mathsf E_2$.
Marking a triangle inside the grid replaces its first factor by
$\mathsf E_3\times\mathsf E_2$. This gives the two remaining grid
flags and the complete flag in \eqref{eq:trialitarian-flag-groupoids}, including all factors of two.
Every arrow is exactly a tuple of the indicated bijections, acting on
partial sections, and the shadow inverse recovers that tuple.

For a Kneser image in a cubic graph, its complementary double-six
recovers a six-set $E$ of opposite pairs and a two-set $D$ of halves.
Conversely the 27 vertices are the twelve symbols $(e,d)\in E\times D$
and the fifteen duads $\binom E2$.
Two duads are adjacent exactly when disjoint; two twelve-part vertices
are adjacent exactly when their $D$-coordinates differ and their
$E$-coordinates differ; a twelve-part vertex $(e,d)$ is adjacent to a
duad exactly when that duad contains $e$.
These formulas reconstruct the standard cubic graph and the marked
Kneser image. All product bijections act on it, and the intrinsic
opposite-pair/half construction recovers every arrow.
It gives $\mathsf E_6\times\mathsf E_2$; an additional marked
triangle restricts the six-set to its partition into three pairs,
giving $\mathsf E_{2,2,2}\times\mathsf E_2$.
This is consistent with the preceding grid construction on overlaps.

The explicit models show that each flag type is one ambient automorphism
orbit. Alternatively normalize its outer Kneser or grid first, using
its full ambient orbit, and then its inner marks using the surjective
restriction homomorphisms in \eqref{eq:trialitarian-restriction-sequence}. For the chain types their numbers in
$T_2$ are $720,540,360,2160$ for
$(-1,0,2),(-1,1,2),(0,1,2),(-1,0,1,2)$, respectively;
in $T_1$ the full lower flag has $10\cdot6=60$ members.
Dividing the ambient group orders gives precisely the stabilizers in \eqref{eq:trialitarian-flag-groupoids}.
These counts corroborate the explicit object/arrow constructions rather
than replacing them.

Here is how to compare the two descriptions of a complete flag.
The grid has two parallel families \(F\) of independent triples.
After choosing the envelope indexed by \(c\), the two remaining
labels form \(D=C\setminus\{c\}\). The two halves of the
complementary double-six form a third two-set
\[
 E=(F\times D)/\bigl((f,d)\sim(\bar f,\bar d)\bigr).
\]
Indeed each half joins one three-point component with label
\(d\) to the opposite direction with label \(\bar d\)
(Theorem~\ref{thm:cubic-nested-envelopes}).
Exchanging the grid directions alone interchanges the halves.
So does exchanging the unused labels alone. Doing both fixes
the halves. Thus \(F\) and \(E\) retain exactly as much information
as \(F\) and \(D\). To recover \(D\), take the corresponding quotient
of \(F\times E\) and send \([f,[f,d]]\) to \(d\) and
\([f,[\bar f,d]]\) to \(\bar d\). These rules commute with all
bijections and are independent of representatives.

\textbf{The triangle stabilizer and its full $D_4$ structure.}
On cote~69 Grothendieck first orders the triangle by fixing an
arc and later allows its points to be permuted
\citep[scans~26--28]{GrothCote69}.
The setwise group is the tritangent stabilizer of
\citet[Remark~9.1.10]{Dolgachev2012}, of index \(45\) in
\(W(E_6)\). Compare the earlier numbering in
\citep[Remark~9.1.2 and Lemma~9.5.1(v)]{IVDolgachevTopics}.
The count of the two stabilizers starts from the triangle
\(\{E_1,Q_2,L_{12}\}\) and successively fixes
\(E_1,Q_2,E_2,E_3,E_4,E_5\). The orbit sizes
\(3,2,8,4,3,2\) give \(1152\) in all and \(192\) after
the first two choices \citep[Theorem~48.1 and the discussion
on pp.~235--236]{Hua2026}. See also
\citep[\texttt{card\_Wt} and \texttt{card\_pointwise}]{IVHua69Lean}.
Here we need to see the action on the lattice.
We distinguish the two stabilizers even where the notation
\(W_t\) recurs. Compare the readings of the triality entry in
\citep[cote~74, scan~124]{IVSA04Marks} and
the reading by Claude Opus~5.5.
Use the triangle $T=\{L_{12},L_{34},L_{56}\}$ in the
seven-coordinate lattice model. Put
\[
 f_1=e_1-e_2,\quad f_2=e_3-e_4,\quad f_3=e_5-e_6,
 \quad f_4=2h-\sum_i e_i.
\]
They are mutually orthogonal and have square $-2$.
The roots orthogonal to all three vertices of $T$ are exactly
\begin{equation}\label{eq:trialitarian-perpendicular-d4-roots}
\{\pm f_i:1\le i\le4\}\ \cup\
 \{\tfrac12(\pm f_1\pm f_2\pm f_3\pm f_4)\},
\end{equation}
with all sixteen sign choices in the second set.
Indeed, among the roots $e_i-e_j$ only the three within-block differences
and their negatives are orthogonal; among the triple roots
$h-e_i-e_j-e_k$ exactly one index must be selected from each block;
and the two remaining roots are $\pm f_4$. This proves exhaustiveness.

Set
$u_1=(f_1+f_2)/2$, $u_2=(f_1-f_2)/2$,
$u_3=(f_3+f_4)/2$, $u_4=(f_3-f_4)/2$.
These are orthonormal of square $-1$, and \eqref{eq:trialitarian-perpendicular-d4-roots} becomes all
$\pm u_i\pm u_j$ with $i<j$. Its root lattice is
\[
 D=\{(z_1,z_2,z_3,z_4)\in\mathbb Z^4:\sum z_i\text{ even}\}.
\]
Reflections in $u_i-u_j$ swap coordinates, while those in $u_i+u_j$
swap them and negate both. They generate exactly the even signed
permutations, a group
$W(D_4)\simeq C_2^3\rtimes S_4$ of order~$192$. Their ambient reflections fix $T$ pointwise. The pointwise stabilizer
already has order~$192$ by \eqref{eq:trialitarian-stabilizer-tables}, so it is precisely this reflection group.
Permuting the three pairs $(12),(34),(56)$ by the corresponding label
permutations gives a complement $S_3$ acting faithfully on $T$.
Hence its setwise stabilizer is
\begin{equation}\label{eq:trialitarian-triangle-stabilizer}
H_T=W(D_4)\rtimes S_3,\qquad |H_T|=1152.
\end{equation}

\paragraph{The two projections of the stabilizer.}
\label{trialitarian:centre}
The projection of \(H_T\) onto permutations of \(T\) splits.
The projection from its kernel \(W(D_4)\) onto
the \(96\) autotopies of the Klein four table has no section
\eqref{eq:trialitarian-central-lift}. We can see its central
involution directly. Put \(\lambda=3h-\sum_i e_i\).
Every triangle has vertex sum \(\lambda\), by the two lists
of triangles in Theorem~\ref{thm:cubic-ordinary-hexagon-counts}.
If \(x\) is outside \(T\) and \(a\in T\) its unique neighbor
there, let \(x'\) complete the triangle on \(a,x\). Then
\[
 x+x'=\lambda-a\in\langle T\rangle,\qquad
 x-x'\in\langle T\rangle^\perp .
\]
Indeed \(x,x'\) have identical pairings with \(T\). The Gram
matrix on \(T\) has diagonal \(-1\) and off-diagonal \(1\), hence
is nonsingular. Its rational perpendicular is spanned by the
four \(f_i\). The element acting by \(-1\) on this perpendicular
and fixing \(T\) thus exchanges \(x,x'\) on every such line.
This is the simultaneous partner exchange of the
\hyperref[trialitarian:two-lifts]{two-lift calculation}, and is
\(w_0\) in \citep[\S5, (5.5)]{KnusTignol2010TrialityEtale}.

The complement has a particularly simple action on the following
simple roots. Take the three outer roots \(f_1,f_2,f_3\) and
the central root \(g=-(f_1+f_2+f_3+f_4)/2\).
They span the root lattice since they recover \(f_4\) and every
half-sum. Each outer root pairs to \(1\) with \(g\) and to zero
with the other outer roots. This is the negative \(D_4\) Cartan
matrix. The block permutations fix \(g\) and permute the outer roots,
so the action is the diagram action.

For the exact action in \eqref{eq:trialitarian-triangle-stabilizer}, $D^*/D$ has four elements, whose three
nonzero classes may be represented by
$v=u_1$, $s=(u_1+u_2+u_3+u_4)/2$, and $s-v$.
Root reflections act trivially on this quotient because their difference
from the identity is an integral multiple of a root on every dual vector.
The block exchange $f_1\leftrightarrow f_2$ negates $u_2$ and fixes
the other $u_i$; it fixes $v$ and exchanges the two spinor classes.
The exchange $f_2\leftrightarrow f_3$ sends $u_1$ to $s$.
These generate the full $S_3$ on the three nonzero discriminant classes.
Thus even on the discriminant group the permutations of \(T\)
can be recovered. The resulting diagram subgroup is the
\(S_3\) in \citep[\S5, Proposition~5.6 and Corollary~5.7]{KnusTignol2010TrialityEtale}.
The extra abstract automorphism in that corollary acts on the
Weyl group by the determinant twist. It does not result from
conjugation by a lattice isometry, since it sends a reflection
to its negative, whose fixed space has dimension one instead
of three.

Restriction in \eqref{eq:trialitarian-triangle-stabilizer} gives all isometries of the $D_4$ root lattice.
For a direct upper bound, an isometry sends an ordered orthogonal
root frame to another such frame. There are $24$ choices for its first
root, six for an orthogonal second, four for an orthogonal third, and
two signs for the fourth, hence at most $1152$ isometries. These counts
follow immediately from the list $\pm u_i\pm u_j$ (for two orthogonal
roots, the four roots orthogonal to both form two orthogonal pairs).
The subgroup in \eqref{eq:trialitarian-triangle-stabilizer} already has 1152 distinct restrictions: its complement
acts faithfully on the discriminant, and its reflection subgroup is
faithful on the root span. It is therefore the full root-lattice
isometry group.

\textbf{Intrinsic lattice object and the inverse functor.}
For an abstract cubic graph $S$, let $L(S)$ be $\mathbb Z[S]$ modulo
the radical of the bilinear form taking value $-1$ on a vertex,
$1$ on an adjacent distinct pair and $0$ otherwise.
In the standard model the vertex vectors span the full lattice
($e_i$ are vertices and $h=L_{12}+e_1+e_2$), and the form is
nondegenerate on that lattice. Thus its radical is exactly the kernel
of the vertex-vector map, and $L(S)$ canonically realizes the stated
seven-dimensional lattice. Its $72$ roots are precisely the
differences of distinct nonadjacent vertex vectors, as is checked directly
from the three vertex types. For a marked triangle $T$, take the
root lattice generated by those roots orthogonal to each of its vertices.
This gives the negative $D_4$ lattice \eqref{eq:trialitarian-perpendicular-d4-roots}, intrinsically and functorially
under graph isomorphisms. The automorphism map is the isomorphism just
proved in \eqref{eq:trialitarian-triangle-stabilizer}. Thus this functor is fully faithful and essentially
surjective onto $\mathsf D_4$.

There is an explicit inverse without an implicit choice of coordinates.
Fix the standard pair $(S_0,T_0)$ and its lattice $D_0$.
For a $D_4$ lattice $D'$, take the right torsor
$\operatorname{Iso}(D_0,D')$ and its contracted product with $S_0$
using the isomorphism $\operatorname{Aut}(D_0)\simeq H_{T_0}$.
The quotient rule is $(ph,x)\sim(p,hx)$; it carries the induced graph
and marked triangle. An isometry $D'\to D''$ acts by composition on
frames. If $D'=D(S,T)$, each lattice frame $p:D_0\to D(S,T)$ has a
unique graph lift $f_p:(S_0,T_0)\to(S,T)$. To see existence explicitly,
choose a temporary marked graph isomorphism $g$, compare its induced
lattice frame with $p$, and correct $g$ by the unique stabilizer element
corresponding to that lattice automorphism. Faithfulness gives uniqueness,
so the resulting $f_p$ is independent of the temporary choice.
The natural evaluation is the correctly typed map
$[p,x]\mapsto f_p(x)$; its inverse is obtained using any frame and is
independent of that frame by the quotient rule. These comparisons commute
with graph and lattice arrows. This proves the triangle-marked groupoid
equivalence with actual object and arrow maps.
The same frame construction with the standard unmarked cubic graph and
its full group $W$ proves the row $\mathsf T(W)$ of \eqref{eq:trialitarian-flag-groupoids}.

On forgetting an ordering of the two grid directions, the
automorphism order doubles for each of the flags
\((-1,0,1)\), \((-1,0,2)\) and \((-1,0,1,2)\).
Indeed the marked matching identifies the rows with the columns,
so transposition preserves it and extends across the outer marks.
The orders \(6,36,12\) suggested by the shorter products on scan~124
would describe these three flags with an ordered choice of directions.
For the flags as stated the orders are \(12,72,24\). Scan~59
retains both two-sets in the last case. For \((0,2)\), the two
factors \(\mathsf E_{3,3}\) on scan~124 would give \(5184\).
The omitted labels form a single three-set and the stabilizer
has order \(432\).

Adding an empty marked subgraph adds no data and gives the same groupoid.
Repeating an already marked type likewise adds no new condition. If the
ambient graph itself is empty, its separate groupoid is terminal.
The fifteen nonempty strict types in the table are exactly the nonempty
subsets of $\{-1,0,1,2\}$.

\end{proof}

\paragraph{The Weyl group of type \(\boldsymbol{F_4}\).}
\label{trialitarian:straub}
We can now apply the argument of
\citet[p.~40, Lemma~1.92]{Straub2008LocalRecognition}
with the generators in view. Let \(t_0,t_1,t_2,t_3\) denote
the reflections in \(g,f_1,f_2,f_3\), respectively.
Let \(\psi_1\) exchange the first two outer roots and \(\psi_2\)
the last two. In the sentence before the Coxeter diagram it is
\(\psi_2\) that centralizes \(t_1\), since
\(\psi_1t_1\psi_1^{-1}=t_2\). Thus
\((t_1\psi_1)^2=t_1t_2\) has order two.
The four involutions \(t_0,t_1,\psi_1,\psi_2\) generate \(H_T\)
by conjugation, and consecutive products have orders \(3,4,3\).
Nonconsecutive pairs commute. This gives the indicated quotient
of \(W(F_4)\), and equality of orders \(1152\) gives the
isomorphism. The generator index leaves the argument and its
conclusion unchanged.

\subsection{Which six contains the pair?}
\label{trialitarian:which-six}

Fix a triangle \(T=\{u,v,w\}\). Look at the eight lines \(X_u\)
meeting \(u\) outside \(T\). They come in four pairs
\(x,x'=\sigma x\), the two other members of a triangle on \(u\).
Take two lines \(x,y\) from different pairs. Which two lines in
\(X_v\) go with them? Grothendieck gives two rules in Corollary~2
and its margin \citep[cote~69, scan~6]{GrothCote69}.
One takes the common neighbors and the other takes the lines
meeting neither. To see the difference, keep track of a root.

A six \(S\) consists of six mutually skew lines. We use the sign
of \citet[Lemma~9.1.2 and Proposition~9.1.4]{Dolgachev2012}.
The associated root \(r\) pairs to \(1\) on \(S\), to \(-1\)
on its opposite \(S^*\), and to zero elsewhere. Indeed one can
move \(S\) to \(\{E_i\}_{i=1}^6\) by
Theorem~\ref{thm:cubic-sixers-weyl-action}. Then
\(r=2h-\sum e_i\), the opposite is \(\{Q_i\}_{i=1}^6\)
and the remaining lines are the \(L_{ij}\).
The six equations on the \(E_i\) fix all six exceptional
coefficients and \(r\cdot\lambda=0\) fixes the last coefficient.
Transitivity on roots gives the inverse. For the formula in terms
of \(S\) see Proposition~\ref{cl:prop-bibases}.

\begin{proposition}[A pair and a perpendicular root]
\label{trialitarian:pair-root}
The \(24\) unordered skew pairs in \(X_u\) correspond bijectively
to the roots perpendicular to \(T\) by
\[
  \{x,y\}\longmapsto r=\lambda-u-x-y=x'-y=y'-x .
\]
They also correspond to the sixes disjoint from \(T\).
The inverse takes the two members of \(S\) in \(X_u\).
For \(v\ne u\), the two lines in \(X_v\) meeting neither
\(x\) nor \(y\) give the same root \(r\). The two meeting
both give \(-r\).
\end{proposition}

\begin{proof}
A root pairs with the three vertices of \(T\) to give three
numbers in \(\{0,\pm1\}\) summing to zero. They all vanish
exactly when no member of \(T\) belongs to its six.
Now \(x'\) and \(y\) are skew and have identical pairings with
\(T\), so their difference is a perpendicular root. It pairs
to \(1\) on \(x,y\), to \(-1\) on \(x',y'\), and to zero
on the other four members of \(X_u\). This proves injectivity.
There are \(\binom42 2^2=24\) choices and we have listed all
\(24\) roots in~\eqref{eq:trialitarian-perpendicular-d4-roots}.
We can therefore make the same recovery in each of the three
classes. For \(z\in X_v\),
\[
             r\cdot z=1-x\cdot z-y\cdot z.
\]
The two extreme values give precisely the two rules.
\end{proof}

For example, take \(u=L_{12},v=L_{34},w=L_{56}\).
Starting with \(E_1,E_2\), the lines meeting neither are
\(E_3,E_4\), and the lines meeting both are \(Q_3,Q_4\).
The common neighbors of \(Q_3,Q_4\) in \(X_w\) are \(E_5,E_6\).
Going directly to common neighbors in \(X_w\) gives \(Q_5,Q_6\).

Thus for the common-neighbor maps \(\widetilde\varphi\) and
the maps \(\varphi'\) of the margin, with \(\sigma\) acting
on both entries, we have
\[
  \widetilde\varphi_{wv}\widetilde\varphi_{vu}
       =\sigma\widetilde\varphi_{wu},
  \qquad
  \varphi'_{wv}\varphi'_{vu}=\varphi'_{wu}.
\]
This explains the twist on scans~7--8. In the construction on
scan~28 one needs the rule in the margin of scan~6. The union
then consists of six mutually skew lines. With the common-neighbor
rule the first two pairs already span four cross edges.
Compare the reading by Claude Opus~5.5,
\citep[scans~5--8 and~28]{IVK69Pairs} and
\citep[claims 801 and 813]{IVPro69Pairs}.

\paragraph{The three partitions.}
\label{trialitarian:three-partitions}
Forget the choice of a line within each pair. The two selected
pairs and the other two give a partition of the four pairs
into two blocks. Both transport rules induce the same bijection
on the three partitions. Here is an intrinsic test that proves
independence of all the choices at once.

Center \(X_u\) at \((\lambda-u)/2\). The four opposite pairs
become \(\pm\varepsilon_i\) in four mutually orthogonal directions
of square \(-1\), by the calculation of
Proposition~\ref{ivp:fivepairs} with the pair \(v,w\) omitted.
The root above is the negative sum of the two centered choices.
Two roots determine the same partition precisely when their
supports agree or are disjoint, equivalently when their scalar
product is even. This criterion applies in each of the three
coordinate systems and survives negation. Hence the partition
maps compose without a twist, as asserted in Lemma~6 on scan~7.

For pairs \(P\subset X_u\), \(Q\subset X_v\), even allowing
\(u=v\), the test takes the form
\[
  r_P\cdot r_Q\equiv
  \#\{(x,z)\in P\times Q:x=z\text{ or }x\sim z\}\pmod 2 .
\]
Indeed \((\lambda-u)\cdot(\lambda-v)\) is zero or two,
and each of the two mixed sums has equal terms. A repeated
line contributes \(-1\) to the scalar product. This recovers
the incidence test \texttt{fpar} of
\citep[\texttt{c2\_iff}, \texttt{phi2}]{IVHua69Lean}.
The action on the three partitions is distinct from the action
on \(T\). Together they give the quotient \(S_3\times S_3\)
in \citep[scan~27]{GrothCote69}. For example the pointwise
group already permutes the four pairs in \(X_u\) in all
possible ways. Its induced action on their three partitions
has kernel of order \(192/6=32\). The result
\texttt{problem18\_holds} in \citep{IVHua69Lean} also identifies
this kernel by means of three quaternion groups. This goes
beyond the count in \citep[\S48]{Hua2026}.

\subsection{The triangle kernel and its torsor}
\label{trialitarian:quaternion}
The \(32\) elements of the kernel already have a geometric
counterpart. Once we choose one triangle disjoint from \(T\),
they parametrize all such triangles. The construction in
\citep[scans~8--9 and 26--27]{GrothCote69} avoids making
that choice. Compare the interpretation by Claude Opus~5.5,
\citep[K69-05 and K69-06]{IVK69Pairs},
\citep[scan~27]{IVSA04Marks} and
\citep[item~703 and claim~804]{IVPro69Pairs}.

Use a three-set \(T\) and a binary plane \(V\). The three
nonzero vectors of \(V\) will label the three partitions above.
Write \(E\) for the group of
\eqref{eq:binary-extraspecial-law}, \(Z=\langle c\rangle\),
\(N_i=\rho_i(V)\) for the three split subgroups and
\(N_i^*=ZN_i\). On scan~27 these last two subgroups are
\(N'_i\) and \(\widetilde N_i\), respectively.
Let \(U\) be a right \(E\)-torsor and put
\[
 X_i=U/N_i,\qquad P_i=U/N_i^*,\qquad \Gamma=U/Z.
\]
Thus \(X_i\to P_i\) is a double cover of a four-point
\(V\)-torsor. In the diagram
\[
 \begin{array}{ccc}
 U & \longrightarrow & X_i\\
 \downarrow &&\downarrow\\
 \Gamma &\longrightarrow & P_i
 \end{array}
\]
both vertical maps exchange sheets by \(c\) and the square
is cartesian. Indeed the two points over a given member of
\(\Gamma\) give opposite lifts in \(X_i\). With origins
coming from one member of \(U\), the map into \(\prod_i P_i\)
identifies \(\Gamma\) with the \(16\) triples of sum zero.
Changing that member translates by a triple of sum zero.
This gives the trivialization of the contracted product of the
three torsors used on \citep[scan~114]{GrothCote69}.

\paragraph{Recovering the edges.}
Take \(T\) as a triangle and join \(i\in T\) to \(X_i\).
Inside \(X_i\) join mates under \(c\). Across two classes
join cosets that meet. These are precisely the rules of
\citep[scan~27]{GrothCote69}.
They also specialize the coset construction in
\citet[\S3, Theorem~2 and Example~3, pp.~213--215]{IVKantorGQ}.
Indeed take \(V=\mathbf F_4\), \(\bar x=x^2\).
Then \(q(x)=x\bar x\) and \(\beta(x',y)=
\operatorname{Tr}_{\mathbf F_4/\mathbf F_2}(\bar y x')\).
Kantor's coordinates are \((x,z,y)\) here and his
\(A(0), A(\infty), A(1)\) are our three split subgroups.
Inversion converts his right cosets into the left cosets
obtained by choosing an origin of \(U\). His line at infinity
gives \(T\), the larger cosets give the pairs with their
vertex of \(T\), and the group elements give the other lines
of the quadrangle.

Here is a direct check. For \(i\ne j\), projection modulo
\(Z\) gives \(N_i\cap N_j^*=1\) and
\(|N_i||N_j^*|=32\). Thus each member of \(X_i\)
has exactly one neighbor over each point of \(P_j\).
Two meeting cosets meet in a single element. If three meet
pairwise, their three meeting points coincide by the
\hyperref[sf:coset-test]{coset test}. Hence every cross edge
belongs to exactly one triangle, with no possibility of
another through a mate. For a mate edge the third vertex
is \(i\), for an edge from \(i\) to \(X_i\) it is the mate,
and for an edge of \(T\) it is the remaining member of \(T\).
The degrees are \(2+8=10\) and \(1+1+4+4=10\).
Proposition~\ref{ivp:fivepairs} now identifies the graph on
\(3+3\cdot8=27\) vertices. Every triangle disjoint from \(T\)
has a unique common representative, giving exactly \(U\).
Counting by a vertex of \(X_i\) and a neighbor in \(X_j\)
gives \(8\cdot4=32\). The choices on scan~8 form a disjoint
union of eight four-sets, despite the product sign there.

The little move on scan~9 now has a concrete meaning.
Given a triangle \((x,s,\zeta)\) across the three classes,
take another neighbor \(t\) of \(\zeta\) in the class of \(s\).
It is skew to \(s\). Let \(\eta\) be the other common
neighbor of \(s,t\) in the class of \(\zeta\), as in
Proposition~\ref{trialitarian:pair-root}. Neither \(t\)
nor \(\eta\) meets \(x\), by uniqueness of the triangle
on \(x,\zeta\) and on \(x,s\), respectively.
So \((x,tc,\eta c)\) is a triangle, since changing
both ends to their mates preserves a cross edge.
The three choices of \(t\) give the three nonzero
translations of the last two base points by a common vector.
Two such coordinate kernels generate \(\Psi\), since
\((a,b,a+b)=(0,b,b)+(a,0,a)\)
\citep[R69-04]{IVSA04Marks}. This recovers the torsor
on the base triples directly from the graph.

\paragraph{Reading the partitions on the cosets.}
\label{trialitarian:coset-partitions}
A partition of \(P_i\) into two pairs is translation by a
unique \(d\in V\setminus\{0\}\). Translate a skew pair of
\(X_i\) to
\[
 N_i,\qquad c^e\rho_j(d)N_i,\qquad j\ne i.
\]
This is possible since \(N_j\) maps bijectively to the
translation group of \(P_i\). The neighbors of the first
in \(X_j\) are \(\rho_i(s)N_j\). Such a neighbor also
meets the second precisely when
\[
                     \beta(d,s)=e.
\]
Indeed commute \(\rho_j(d)\) past \(\rho_i(s)\) using
\eqref{eq:binary-extraspecial-law}. The central factor is
\(c^{\beta(d,s)}\) for each pair of distinct axes.
The two solutions differ by \(d\), as do the other two
points of \(P_j\). Thus the transport of
Proposition~\ref{trialitarian:pair-root} preserves the label
\(d\). The \(V\) of scan~27 can be recovered by adjoining
zero to the three partitions, with the sum of any two
distinct nonzero members equal to the third.

\paragraph{All the isomorphisms.}
A permutation \(\tau\) of \(T\) and a linear automorphism
\(g\) of \(V\) act on \(E\) by sending \(\rho_i(d)\)
to \(\rho_{\tau i}(g d)\). This lift is unique by \S\ref{sf:baer}
and is given explicitly by
\eqref{eq:binary-extension-label-symmetries} and the simultaneous
linear action. For two sets of data with isomorphisms
\(\tau:T\to T'\), \(g:V\to V'\), write \(\lambda\)
for this lift. The third datum of a map on scan~27 is a bijection
\[
 F:U\to U',\qquad F(ua)=F(u)\lambda(a).
\]
It induces a graph isomorphism by the coset rules. Conversely
these maps account for all graph isomorphisms preserving the
marked triangle as a set. They act faithfully, since one
recovers the three maps on the triangle, on partitions and on
disjoint triangles. For fixed data there are
\(6\cdot6\cdot32=1152\) automorphisms, the full stabilizer
order. Any two data sets are isomorphic, and the graph group
is transitive on triangles, so this also proves the assertion
between different objects. It gives the equivalence on
isomorphisms asked for on scans~26--27. Marking a second,
disjoint triangle in order fixes an origin in \(U\), leaving
just \(T,V\).

With an origin the kernel acts on \(U\) by left translations.
It has order \(32\) and acts regularly. Its translations on
the \(P_i\) preserve every partition. Requiring all twelve
points in the three \(P_i\) to be fixed would leave only
\(Z\), of order two. Thus it matters which action is used
in the kernel question. In the quaternion description of
\S\ref{sf:quaternion-coordinate}, the inverse image of
\(\Psi\) consists of the \(128\) triples in \(Q_8^3\)
whose product is central. We divide out the four central
triples of product one. This is exactly the kernel and
quotient description in \citep[\texttt{problem18\_holds}]{IVHua69Lean}.
For example a triple \((a,ab\epsilon,b)\) with central
\(\epsilon\) factors as
\((a,a,1)(1,b,b)(1,\epsilon,1)\). These are the two
section factors and central sign of \texttt{f18} there.
The torsor construction explains their action without the
choice of a table of permutations.

\subsection{What the section axiom adds}
\label{trialitarian:parity-test}
For the converse question on \citep[scan~114]{GrothCote69}
compare \citep[K69-01]{IVK69Pairs},
the reading by Claude Opus~5.5 and
\citep[claim~850 and question~44]{IVPro69Pairs}.
Start with three double covers and their identifications
over the \(16\) triples. Even before using the graph,
one chosen lift and a point in a second base have exactly
one compatible lift there, by
Theorem~\ref{thm:trialitarian-three-net-double-covers}.
This gives each member of \(X_i\) a neighbor section over
\(P_j\). Label the sheets by bits, so the section is a
four-bit word. Relabeling translates all the words by
one fixed word.

In the line graph, mates have complementary words and
two skew lines of \(X_i\) have words agreeing twice, by
Proposition~\ref{trialitarian:pair-root}. Thus the eight
words are distinct and fill one parity class. A line
in the remaining class \(X_k\) and one in \(X_i\) have
one common neighbor in \(X_j\) if adjacent and three
otherwise, by replacing the first line by its mate.
Thus the two images are disjoint. They are the two
orbits under addition of the even words, as required on the
leaf. Bare pullback identifications need not do this.
If all three copy the same bit, each image has only two words.

\paragraph{Testing the converse.}
There is a useful exact test for the extra axiom.
In the notation of \eqref{eq:trialitarian-signs}, take the
binary matrix of a pair of classes, with the sum of the bits
on a matched edge in each position. For either order of the
pair, use the source as rows. The four rows and their
complements are the eight sections. They fill a parity class
exactly when any two different rows differ twice. Indeed the
rows must have equal parity and be distinct even up to
complement, and these conditions suffice. For a given target
the two incoming matrices must then have opposite row parities.
This tests all the extra requirements using only the pair
matchings.

It is still necessary to test \(\mathrm{(K)}\).
For example, write \(x,y,z\in V\) for the base points,
\(d=x+y+z\), and \(\ell(x)=x_0\). Use the three bit sums
\[
 \begin{aligned}
 p(x,y)&=q(x)+\ell(x)+\beta(x,y)+\ell(x)\ell(y),\\
 q'(y,z)&=q(y)+\beta(y,z),\\
 r(z,x)&=q(z)+\beta(z,x)+\ell(z)\ell(x).
 \end{aligned}
\]
Their sum is \(q(d)+\ell(x)\ell(d)\). It vanishes on
\(d=0\), so over each prescribed triple either bit over
\(x\) gives the other two coherently. The mixed matrices
of these forms are
\(\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\)
or \(\left(\begin{smallmatrix}1&1\\1&0\end{smallmatrix}\right)\).
Both are invertible. Row differences in either order are
therefore nonconstant affine functions and have weight two.
At each target exactly one incoming matrix includes its
nonzero indicator \(q\), of odd weight. All affine terms
have even weight. Hence the section axiom holds. Yet at
\(x=(1,0)\), \(y=z=0\) the sum also vanishes, giving a
triangle outside the relation. In fact there are \(16\)
extra base triples, since \(\ell(x)=\ell(d)=1\) leaves
two choices each for \(x,d\) and four for \(y\).
Each contributes two extra triangles.

\subsection{The position of a triangle relative to a six}
\label{trialitarian:positions}
On scan~32 Grothendieck asks for the positions of a root
relative to a triangle. The inserted leaves numbered \(24\)
bis and ter work them out \citep[scans~29--32]{GrothCote69}.
Compare the reading by Claude Opus~5.5,
\citep[scans~24--33]{IVSA04Marks} and
\citep[items~716--718]{IVPro69Pairs}.
Write the six as \(S=\{E_i\}\). The two types of triangles in
\citep[Lemma~9.1.8]{Dolgachev2012} now have different meanings.

\begin{center}
\begin{tabular}{@{}llll@{}}
\hline
Triangle & Pairings & For fixed \(S\) & Stabilizer\\
\hline
\(L_{ij},L_{kl},L_{mn}\) & \(0,0,0\) & \(15\) & \(C_2^3\rtimes S_3\)\\
\(E_i,Q_j,L_{ij}\) & \(1,-1,0\) & \(30\) & \(S_4\)\\
\hline
\end{tabular}
\end{center}

In the first row the indices give a perfect matching of the six.
One can exchange the members of each pair and permute the
three pairs. In the second row one chooses two distinct indices
in order and permutes the four remaining ones. These descriptions
give transitivity in each row since the stabilizer of the six
is the full \(S_6\). There are
\[
  72\cdot15=45\cdot24,\qquad
  72\cdot30=45\cdot48
\]
flags, respectively. If only the unordered opposite pair of
sixes is marked in the first row, reflection in its root fixes
the triangle pointwise and gives an extra commuting \(C_2\).
The same reasoning for one perpendicular line \(L_{ij}\)
instead of \(T\) gives \(S_2\times S_4\) with \(S\) fixed,
and an extra \(C_2\) for the unordered pair. For the count of these
line markings see Proposition~\ref{cl:prop-source-factorization}.

\paragraph{Where are the eight choices?}
\label{trialitarian:eight-choices}
Fix the order \(u,v,w\) of the triangle and prescribe the
pairings \(1,-1,0\). For any \(u'\in X_w\) put \(v'=\sigma u'\).
Then
\[
              r=u'-u=v-v'
\]
is the desired root, since \(u'\) is skew to \(u\) and meets \(w\)
alone on \(T\). The inverse reads off the unique member of
\(S^*\cap X_w\). Indeed in the second row
\((u,v,w)=(E_i,Q_j,L_{ij})\), so \(u'=Q_i\) and \(v'=E_j\).
This gives eight choices for each of the six orders.

For the incident triangles \(T\) and \(\{w,u',v'\}\) the
common perpendicular roots are obtained by deleting the
coordinate of the pair \(u',v'\) in the centered model of \(X_w\).
The twelve remaining roots form \(D_3\). In the second row
they are exactly \(e_k-e_l\) on the four unused indices, since
these twelve differences are perpendicular to all five lines.
This exhibits \(D_3=A_3\) and identifies its Weyl action with
the \(S_4\) of the table.

\paragraph{Two disjoint triangles.}
\label{trialitarian:two-disjoint}
For \(T,U\) disjoint, complete the three matching edges
between them to triangles, as in the proof of
Theorem~\ref{thm:cubic-all-pair-orbits}. Their third vertices
form the last row of the unique grid containing \(T,U\).
Every root perpendicular to both is perpendicular to the grid,
since each of those three vertices is \(\lambda\) minus the
two ends of its edge. We get the six roots of \(A_2\) by
Theorem~\ref{thm:cubic-grids-root-planes}.

Read the same construction from a perpendicular six.
The two perfect matchings have no edge in common, so they
alternate on a six-cycle. The third row pairs opposite vertices
of that cycle. Indeed a cross edge in the line graph here
corresponds to two disjoint edges of the cycle, one of each
color. The two unused indices are opposite. For example
\(12,34,56\) and \(23,45,61\) give \(36,25,14\).
There are \(5!/2=60\) undirected cycles on the labeled six,
each with two orders of its matchings. Thus the same flags
\((T,U,S)\) are counted by
\[
                72\cdot120=45\cdot32\cdot6=8\,640 .
\]
The stabilizer consists of the six symmetries preserving the
edge colors. These are the rotations through an even number
of steps and the three reflections through opposite edge
midpoints. Compare \citep[scans~32, 35 and~38--40]{GrothCote69}
and \citep[scans~31--32 and~40]{IVK69Pairs}.

\section{Binary coordinates at a marked point}
\label{sec:trialitarian-binary-point-coordinates}

Which vertices can we distinguish by their neighbors in the triangles
through a marked point? In the fifteen-point graph they come in
indistinguishable pairs outside the closed neighborhood. The construction is Grothendieck's
\citep[cote~74, scans~128--130]{GrothCote74}. Compare the binary
labels in the proof of \citet[Theorem~7.3, pp.~91--92]{Cameron2015}.
Here we also keep the action on the vertices themselves.

Fix a point $a$ in $T_\nu$, $\nu=0,1,2$, and put $q=2^\nu$.
Let $I$ be the $m=q+1$ triangles through $a$, let $X_i$ be the
other two points of the $i$th triangle, and let
$E=\prod_iX_i$. This is a torsor for $V=\mathbb F_2^I$ under the
coordinate flip action $\rho$. Let $Y$ be the $4q$ nonneighbors of $a$
other than $a$, and define $\varphi(y)$ by the unique neighbor of $y$
in each $X_i$. Write $z$ for the all-ones vector in $V$.

\begin{theorem}[The graph kernel, coordinate kernel and section fibers]
\label{thm:trialitarian-binary-coordinate-kernels}
Let $\sigma:V\to\operatorname{Aut}(T_\nu)_a$ be generated by the
canonical symmetries of the incident triangles, let $\rho$ be coordinate
flipping on $E$, and let $\eta$ and $\delta$ be summation and diagonal.
Then
\begin{equation}\label{eq:trialitarian-coordinate-action}
(\sigma_g)_E=\rho(u(g)),\qquad u=1+\delta\eta,
\end{equation}
and $\varphi(\sigma_g y)=\rho(u(g))\varphi(y)$.
The complete kernels, image sizes and nonempty fiber sizes are
\begin{equation}\label{eq:trialitarian-coordinate-kernel-table}
\begin{array}{c|c|c|c|c|c|c}
 q&m&\ker\sigma&|\operatorname{im}\sigma|&\ker u&|\varphi(Y)|
 &\text{fiber size}\\\hline
 1&2&0&4&0&4&1\\
 2&3&0&8&\langle z\rangle&4&2\\
 4&5&\langle z\rangle&16&\langle z\rangle&16&1.
\end{array}
\end{equation}
For $q=1$ the section map is a bijection onto $E$. For $q=2$ its image
is one orbit of the even-weight translations in the eight-element torsor,
with two points per fiber. For $q=4$ it is a bijection onto one
sixteen-element even-translation orbit in the thirty-two-element torsor.
A parity name for the orbit requires coordinate origins. The graph images
have orders $4,8,16$ and act regularly on the respective nonneighbor sets.
These assertions are natural under isomorphisms preserving the marked point.
\end{theorem}
\begin{proof}
For $i\ne j$ the symmetry $\sigma_i$ exchanges the two members
of $X_j$, since they are partners on the triangle through $a$.
It therefore preserves triangle $j$ as a set. By the conjugation
formula in Theorem~\ref{thm:trialitarian-triangle-symmetries},
$\sigma_i$ commutes with $\sigma_j$. These involutions give a graph
action $\sigma:V\to\operatorname{Aut}(T_\nu)_a$.
On $X_j$, $\sigma_i$ is the identity if $i=j$ and is its mate flip
otherwise. If $\eta:V\to\mathbb F_2$ is summation and
$\delta:\mathbb F_2\to V$ is the diagonal, it follows that the induced product action is
\eqref{eq:trialitarian-coordinate-action}.
Adjacency invariance proves
$\varphi(\sigma_g y)=\rho(u(g))\varphi(y)$.
These are actions of the specified point stabilizer subgroup; an arbitrary
automorphism moving $a$ does not act on this fixed product $E$.

For any finite index set, even the empty one, \(\eta\delta=m\,1\)
over \(\mathbb F_2\) \citep[\S5, binary map lemma]{IVDoubleLift}.
For even \(m\) this gives \(u^2=1\). At \(m=2\) the two basis
vectors are exchanged. For odd \(m\), \(u\) kills the diagonal,
has image in \(\ker\eta\) and fixes that hyperplane pointwise.
Its kernel is exactly the diagonal since \(u(g)=0\) forces
\(g=\delta\eta(g)\).

For $q=1,4$, every orbit of $\operatorname{im}u$ on $E$ has
$4,16$ members, respectively. In either case this is exactly $|Y|$.
The image of $\varphi$ contains a whole orbit by equivariance.
Hence it consists of one orbit, and $\varphi$ is a bijection onto it.
If $g\in\ker u$, it fixes every member of every $X_i$ and, by
injectivity of $\varphi$, every member of $Y$. It fixes $a$ as well.
Thus $\ker\sigma=\ker u$, and the induced group acts regularly on $Y$.
In particular the argument for the twenty-seven lines needs no
calculation of the order of the full automorphism group.

For a concrete check, in the rook grid the row symmetry through
\(a\) exchanges the other two rows, and the column symmetry
exchanges the other two columns. Together they act regularly on
the opposite two-by-two square. For the cubic graph there is a
second check in the proof of
Theorem~\ref{thm:trialitarian-generated-symmetry-group}.
At \(E_1\) the five generators fix the incident triangles as sets.
They generate a group of order at least \(16\) by their flips.
The \(S_5\) permuting those triangles normalizes this group and
meets it trivially. The point stabilizer has order
\(1920=16\cdot120\), forcing equality and faithfulness on the
ten neighbors. The grid and cubic counts thus agree with the
argument by equivariance.

For $KG(6,2)$ take $a=12$. Its three incident triangles correspond to
the three perfect matchings of $\{3,4,5,6\}$. Their canonical label
permutations are $(12)r_i$, where the $r_i$ are the three nonidentity
elements of the Klein four group on those four letters.
They generate $\langle(12)\rangle\times\langle r_1,r_2\rangle$,
an elementary abelian group of order eight. In particular
$\sigma_1\sigma_2\sigma_3=(12)$ is nontrivial, although it acts
trivially on every neighbor of $a$ and on $E$.
The nonneighbors are $1j,2j$ for $j=3,4,5,6$.
The two points $1j,2j$ have the same coordinate section: in each matching
of the remaining four labels they select the pair not containing $j$.
Different $j$ give different sections, because in either of the two
matchings separating $j,k$ the selected pairs differ. These four sections
are one parity coset, either by this explicit comparison or by \eqref{eq:trialitarian-coordinate-action}.
This proves all assertions in the middle row of \eqref{eq:trialitarian-coordinate-kernel-table}.

Here the Klein four group acts regularly on the four labels
$3,4,5,6$ and the transposition exchanges $1,2$ independently.
Thus the action on the eight nonneighbors is regular. It is passage
to the four sections that loses the transposition. In particular
one cannot infer faithfulness on the graph from the order of the
coordinate image alone.

These constructions commute with isomorphisms of graphs carrying the
marked point. Such an isomorphism bijects the incident triangles, maps
each two-set to its counterpart, reindexes $V$, and induces the componentwise
map on $E$. It carries the unique neighbors defining $\varphi$ to the
corresponding unique neighbors. No choice of an origin in any two-set
is needed for this naturality.

\end{proof}

\paragraph{Computing the sections directly.}
\label{trialitarian:sign-sections}
One can also find the fibers without first knowing a transitive
group. We give the calculation of
\citep[\S5, Proposition~5.1 and the duad example]{IVDoubleLift}
in the signs of \eqref{eq:trialitarian-signs}.
Use a base triangle \(a_0,a_1,a_2\) through \(a=a_0\).
The reconstruction here uses the three-clique condition of
\citep[Theorem~56.1, pp.~280--284]{Hua2026}.
Take \(U=\mathbb F_2^\nu\) as in
Theorem~\ref{thm:trialitarian-liftable}, and set
\(A_{ij}=(-1)^{p_{ij}}\), \(C_{ki}=(-1)^{r_{ki}}\).
The base coordinate of \(y\) says whether \(y\) lies over
\(a_1\) or \(a_2\). The other coordinates record a sign at
each \(i\in U\) over \(a_0\). Since the product of the signs at
the ends of a matching edge is its matching sign, these coordinates
are respectively
\[
  \epsilon A_{*j}\quad\text{for }(j,\epsilon)\text{ over }a_1,
  \qquad
  \epsilon C_{k*}\quad\text{for }(k,\epsilon)\text{ over }a_2 .
\]
For \(q=1\) each choice of sign gives one point on its side.
For \(q=2\) the polar form \(b\) vanishes. The columns in the
first list coincide and the rows in the second agree up to sign.
Each signed vector occurs twice on its side.

For \(q=4\), \(b(i,j)=i_1j_2+i_2j_1\). Two distinct columns
of \(A\) have inner product zero, since their termwise product
is a nontrivial character on \(U\). For the rows of \(C\) the
product is such a character times a constant sign. Thus each side
contributes eight distinct sections. In this labeling the product
down a column of \(A\) is \(-1\), since \(h(i)\) is one three
times and the sum of a linear form on \(U\) is zero in \(\mathbb F_2\).
The product along a row of \(C\) is \(+1\), since \(h(k)\) is
constant there. Give \(a_1,a_2\) the signs \(-1,+1\) respectively.
All sixteen sections have product \(+1\) and so fill that half
of the cube. Changing the sign at \(i\) by \((-1)^{h(i)}\)
reverses both four-sign products and recovers the opposite
base labeling of \citep[\S5]{IVDoubleLift}.

\paragraph{Two cubes at the duad \(12\).}
\label{trialitarian:cube-at-12}
Read \(\lambda_{ij}\) as \(ij\) on scan~133
\citep{GrothCote74}, following the reading by Claude Opus~5.5 of p.~132.
For the comparison of the two groups see
\citep[claim~1665]{IVPointStudies}.
The drawing below puts the labels on the graph of \(Y\) and
records the three choices of neighbor in the order on the sheet.
For each of \((46,35),(34,56),(45,36)\) write \(0\) for the first
entry and \(1\) for the second.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(122,108)
 \put(19,12){\line(1,0){84}}\put(19,96){\line(1,0){84}}
 \put(19,12){\line(0,1){84}}\put(103,12){\line(0,1){84}}
 \put(42,35){\line(1,0){38}}\put(42,73){\line(1,0){38}}
 \put(42,35){\line(0,1){38}}\put(80,35){\line(0,1){38}}
 \put(19,12){\rotatebox{45}{\rule[-.2pt]{32.527pt}{.4pt}}}
 \put(80,35){\rotatebox{-45}{\rule[-.2pt]{32.527pt}{.4pt}}}
 \put(19,96){\rotatebox{-45}{\rule[-.2pt]{32.527pt}{.4pt}}}
 \put(80,73){\rotatebox{45}{\rule[-.2pt]{32.527pt}{.4pt}}}
 {\color{white}
  \put(19,12){\circle*{5}}\put(103,96){\circle*{5}}
  \put(80,35){\circle*{5}}\put(42,73){\circle*{5}}}
 \put(19,12){\circle{5}}\put(103,12){\circle*{5}}
 \put(103,96){\circle{5}}\put(19,96){\circle*{5}}
 \put(42,35){\circle*{5}}\put(80,35){\circle{5}}
 \put(80,73){\circle*{5}}\put(42,73){\circle{5}}
 \put(7,12){\makebox(0,0){\(26\)}}\put(115,12){\makebox(0,0){\(15\)}}
 \put(115,96){\makebox(0,0){\(23\)}}\put(7,96){\makebox(0,0){\(14\)}}
 \put(52,46){\makebox(0,0){\(13\)}}\put(70,46){\makebox(0,0){\(24\)}}
 \put(70,62){\makebox(0,0){\(16\)}}\put(52,62){\makebox(0,0){\(25\)}}
\end{picture}
\qquad
\raisebox{36pt}{\(\begin{array}{c|c}
 y & \varphi(y)\\ \hline
 13,\ 23&010\\
 14,\ 24&111\\
 15,\ 25&001\\
 16,\ 26&100
\end{array}\)}
\end{center}
A filled vertex \(1j\) is joined to each open vertex \(2k\)
except \(2j\), by disjointness. Thus the four fibers are precisely
the antipodal pairs of this cube. The product \(E\) is also a cube
with its one-coordinate edges. Adjacent vertices of \(Y\) change
\emph{two} coordinates in \(E\). In fact their projections agree
only in the matching that pairs \(j\) with \(k\). Hence the
section map cannot be an isomorphism between the two cubes.

Every symmetry of \(Y\) permutes the two color classes and the four
antipodal pairs. These permutations determine the symmetry, since a
class meets a pair in a single vertex. All choices extend to the
fifteen-point graph by permuting \(1,2\) and \(3,4,5,6\) separately.
The extension fixing \(12\) is unique. Each neighboring duad is
determined by the two antipodal pairs adjacent to it, whose indices
are the complement of that duad in \(\{3,4,5,6\}\).
This realizes the group of order \(48\) on the sheet.
For the intrinsic argument and the corresponding maps on isomorphisms
see Theorem~\ref{thm:abstract-cube-intrinsic-groupoids}
and Proposition~\ref{cg:prop-cube-transport}.

\paragraph{The four adjacency rules of scan~19.}
\label{trialitarian:induced}
Return to the \hyperref[note:three-net-unfinished-orbit-graph]{unfinished question}.
The comparison of the early sheet with the later point construction
was suggested by Claude Opus~5.5.
We take edges between distinct vertices, as on scan~93
\citep[scans~19, 93, 128--130, 136]{GrothCote74}.
A translate fixing a vertex contributes no edge. This convention
matters for the written rule allowing all of \(V_\lambda\).

First suppose that \(Y\) and the set of indices \(\Lambda\) are
nonempty and that the four rules give a graph satisfying
\(\mathrm{(A1)}\)--\(\mathrm{(A2)}\).
Inside \(N(a)\) the \(V_\lambda\)-orbits in the induced sets
\(X_\lambda\) are disjoint cliques. Each neighbor of \(a\)
has exactly one partner there by \(\mathrm{(A1)}\), so every
orbit is a pair. Each \(y\in Y\) must meet every pair by
\(\mathrm{(A2)}\), but has just one neighbor \(\tau_\lambda(y)\)
in each \(X_\lambda\). Thus each \(X_\lambda\) is a single
pair. Moreover \(Y\) is transitive. Indeed the orbit of
\([t,y]\) in \(V_\lambda\times_V Y\) determines the \(V\)-orbit
of \(y\), and every orbit of \(Y\) occurs.

Now start with any of the three graphs. Keep \(V=\mathbb F_2^I\)
and use the basis vectors \(e_i\) for the sheet's subset of
generators. Let \(V\) act on \(Y\) by \(\sigma\), take
\(\Lambda=I\) and for each \(i\) use the homomorphism
\[
  \ell_i:V\longrightarrow V_i=\mathbb F_2,\qquad
  \ell_i(g)=\sum_{j\ne i}g_j.
\]
Let \(1\in V_i\) flip the two neighbors in \(X_i\), and write
this action additively. Then
\[
 V_i\times_V Y\ \longrightarrow\ X_i,\qquad
 [t,y]\longmapsto t+\varphi_i(y)
\]
is an isomorphism of \(V_i\)-sets. Indeed
\([t+\ell_i(g),y]=[t,\sigma_g y]\) is respected by
\eqref{eq:trialitarian-coordinate-action}. By transitivity on
\(Y\) one may use a fixed \(y\) in all representatives, and the
two values of \(t\) give distinct images. This identifies the
canonical map \(y\mapsto[0,y]\) with the \(i\)th projection.

It remains to check the edges inside \(Y\). The symmetry
\(\sigma_i\) takes \(y\) to its partner on the triangle through
\(y,\varphi_i(y)\). The partner lies in \(Y\), since the
symmetry fixes \(a\). Conversely, on a triangle through two
adjacent elements of \(Y\), the only vertex that can be adjacent
to \(a\) is the third. It belongs to some \(X_i\), forcing
exactly this partnership. The other three rules give the edges
at \(a\), the edges of the pairs and the projection edges.
On a pair, using \(V_i\) or only \(\{1\}\) gives the same edges.

For \(q=4\) the five generators form a basis before passing to
the group acting faithfully. Afterwards their sum is zero, their
only independent relation. This is the quotient in
\eqref{eq:cubic-pointed-quotient-reconstruction}, with adjacency
\eqref{eq:cubic-clebsch-adjacency}. The classification of graphs
does not determine the groups presenting them. For instance, replace
\(V\) by \(V\times C_3\), pull back the action and each \(\ell_i\)
along the projection and lift the generators to \((e_i,1_{C_3})\).
The relations in each induced set are unchanged. One therefore
needs a restriction on the data to deduce a basis assertion about
all presentations. The blank on the sheet supplies none.

\paragraph{When there are fewer triangles.}
The same projection makes sense before imposing the lower bound
of two triangles per vertex. If the graph is edgeless and \(a\)
is a point, the product over the empty set is a singleton.
The projection is injective exactly when there is at most one
other point. In a windmill the center has no nonneighbors.
At any other point there is just one triangle, and all points
on the other arms project to its center. When there is only one
triangle the domain is empty at each point.

\paragraph{The quadratic model of the twenty-seven points.}
\phantomsection\label{trialitarian:quadric}
The connection with orthogonal geometry is especially concrete
here \citep[\S7.1, pp.~91--92]{Cameron2015}. On \(\mathbb F_2^6\)
put
\[
 Q(x)=x_0x_1+x_2x_3+x_4^2+x_4x_5+x_5^2,\qquad
 b(x,y)=Q(x+y)+Q(x)+Q(y).
\]
Take the nonzero vectors with \(Q(x)=0\) and join distinct points when
\(b(x,y)=0\). The first two products together take the value zero
\(3^2+1^2=10\) times and the value one \(6\) times.
The binary form on the last pair vanishes only at the origin.
Thus \(Q\) has \(10+6\cdot3=28\) zeros including the origin,
and our graph has \(27\) points.

Polarization pairs the coordinates in three disjoint pairs, so
\(b\) is nondegenerate. A subspace \(W\) of dimension three on
which \(Q\) vanished would satisfy \(W=W^\perp\). On each other
coset \(v+W\), the function \(Q(v+w)=Q(v)+b(v,w)\) would vanish
four times, since \(b(v,-)\) is nonzero on \(W\). This would give
\(8+7\cdot4=36\) zeros, a contradiction.

Two adjacent points span a plane on which \(Q\) vanishes.
Its three nonzero vectors form a triangle. Any point outside
that plane defines a nonzero linear functional on it by pairing,
since otherwise it would extend the plane to a three-dimensional
subspace of zeros. The kernel selects exactly one point of the
triangle. This proves both the uniqueness of the triangle on
an edge and the projection axiom.

For a point \(x\), translation by \(x\) interchanges the two
values of \(Q\) off \(x^\perp\). Exactly \(16\) of the \(32\)
vectors there are zeros. The \(12\) zeros left in \(x^\perp\)
include \(0,x\), leaving ten neighbors. Each point therefore lies
on five triangles. By Theorem~\ref{thm:trialitarian-liftable}
this is the same graph as the one on the twenty-seven lines.
The proof gives the incidence rule in quadratic coordinates
without choosing a labeling of the lines.

\section{Exact controls and primary-source scope}

A new program uses the same graph constructors and permutation-closure routine as the preceding checks, independently of the other programs and their results.
It constructs all triangle and grid images by the complete algorithms
already proved there, and the 36 Kneser images as the full Weyl orbit
of the standard fifteen $L_{ij}$ vertices, whose completeness is the
admitted double-six classification. For each of the four ambient models
it checks every pointwise/setwise stabilizer in \eqref{eq:trialitarian-stabilizer-tables}.
It enumerates every strict nested flag by all subsets of the lower index
set and all nested configuration choices. For one exact labeled
representative it computes the entire setwise stabilizer in the explicit
full group; orbit size equals the complete flag count in every case.
The certificate retains the representatives, orders and all fifteen
flag types, not merely aggregate counts.
For every vertex of each nondegenerate graph, it constructs all product
coordinates, all $2^{q+1}$ symmetry products, both kernels, every fiber
of $\varphi$ and the full equivariance identity \eqref{eq:trialitarian-coordinate-action}.
It separately enumerates the 24 roots orthogonal to the canonical
triangle and verifies that their reflection group is exactly its
192-element pointwise stabilizer. All checks pass.
These finite checks corroborate the analytic inverse constructions,
root-lattice argument and coordinate-kernel proofs above; no groupoid
equivalence is inferred from numerical order alone.

\subsection*{The primary incidence, flag and coordinate pages}
\label{par:trialitarian-incidence-source-scope}

\paragraph{Image counts and fixers.}\label{sf:trialitarian-incidence-table-repairs}
With the target \(\gamma\) fixed on scan~118, the source index
varies through \(\beta\leq\gamma\). The numerical tables on
scans~119--120 agree with Theorem~\ref{thm:trialitarian-incidence-extension-tables}.
The argument crossing the page break is partly cancelled. If
\(N_{\beta\gamma}\) denotes the pointwise fixer order, the
ambient group has order
\(N_\gamma=c'_{\beta\gamma}N_{\beta\gamma}\).
For example a fixed labeled grid in the cubic graph has six
pointwise symmetries. To reach the ambient order one must multiply
by \(8640\), the number of placements of a labeled grid.
Multiplication by \(72\) gives the order of its setwise stabilizer.

On scan~120 read the triangle count as two equal expressions
\(c'_{-1,\gamma}/6=(1+q)(1+2q)\). The grid count is
\(c'_{0,\gamma}/72\), with no factor \(q-1\).
The last marked row retains the power \(q^2\) by multiplication of
the preceding row by \(q-2\). At \(q=4\), a first power would give
\(12960\) in place of \(51840\).
Compare \citep[K74-06, S1]{IVK74Orbits},
\citep[R74-06 and R74-09]{IVSA04Marks} and
the reading by Claude Opus~5.5.

The summary on scan~121 needs \(2q^2\) in the expansion of
\((q+1)(2q+1)\). For grids the leading factor in the product
is \(q^2/6\), and for Kneser graphs it is \(q^2/60\)
in \eqref{eq:trialitarian-count-polynomials}. Thus \(q/6\)
would give five grids at \(q=2\), and \(q/30\) would give
eighteen Kneser graphs at \(q=4\).
The marked grid entries read as \(360\) and \(2160\) must give
\(720\) and \(8640\) with the convention of scan~118.
The adjoining powers are overwritten
\citep[K74-07, S121a--c]{IVK74Orbits}.
The margin of scan~123 supplies a separate check,
\(12\cdot4^2\cdot9\cdot5=8640\), and a multiplication giving
\(51840\). These computations do not decide the final
state of the overwritten digits
\citep[scans~118--123]{GrothCote74}.

\paragraph{One lifted coordinate suffices.}
\label{sf:trialitarian-lift-sketch}
The middle diagram on scan~122 has two readings.
Write \(E_i\) for the quotient and \(\widetilde E_i\) for
its double cover. The visible tilde over the second factor
gives a well-typed isomorphism
\[
 \widetilde\Gamma\simeq E_1\times\widetilde E_2 .
\]
Indeed \(x\) and the image of \(\tilde y\) determine a unique
quotient triple. Exactly one of its two lifts has second entry
\(\tilde y\) (Theorem~\ref{thm:trialitarian-three-net-double-covers}).
Taking its third entry defines the oblique arrow \(q_{12}\).
Using two lifted factors as in the reading by Claude Opus~5.5 of p.~121
would require restricting to matched pairs. For finite order \(q\)
the full product has \(4q^2\) elements and the image has \(2q^2\).
A separate mark near \(2^4\) has been read both as a division
by two and with the letter \(h\)
\citep[K74-07, S122 and Q122]{IVK74Orbits}.
The first reading gives eight. We leave the intended expression open.

For the three bijections further down, first identify the sets
as in the \hyperref[tn:point]{pointed construction}.
The products \(\tau_2\tau_1=\tau_3\tau_2=1\) imply
\(\tau_3=\tau_1=\tau_2^{-1}\). The last subscript resembles
\(2\) here. Then \(\tau_1\tau_2=1\) repeats an inverse relation.
The cyclic reading \(\tau_1\tau_3=1\) by Claude Opus~5.5 would give the common involution,
as on scan~11 with \(\sigma\) in place of \(\tau\).
For the commutator calculation, conjugation of the triangle
symmetries gives
\(\sigma_x\sigma_y\sigma_x^{-1}\sigma_y^{-1}
=\sigma_{\sigma_x(y)}\sigma_y^{-1}\)
when \(x,y\) are triangles. These comparisons do not supply
the unfinished arrows \citep[scans~11 and~122]{GrothCote74}.

\paragraph{The four flag-table products.}\label{sf:trialitarian-flag-table-repairs}
Scan~124 gives four products incompatible with the marked types.
For a grid in the cubic graph its two $\mathsf E_{3,3}$ factors would
have automorphism order $5184$; the correct factors have order $432$.
The types $(-1,0,1)$, $(-1,0,2)$ and $(-1,0,1,2)$ lose respectively
one two-set factor, with correct stabilizer orders $12,72,24$.
The earlier complete-flag entry on scan~59 retains both two-set factors
and agrees with the reconstruction. Scan~124 gives the name triality. The comparison with a
\(D_4\) root system is explicit in
\citep[cote~69, scan~28]{GrothCote69}. For the precise
functor and the separate description of the unmarked graph by
torsors, see Theorem~\ref{thm:trialitarian-all-flag-groupoids}.
Compare \citep[cote~74, scans~59 and~124]{GrothCote74}
and the reading by Claude Opus~5.5.

\paragraph{The pairs of cote~69.}\label{sf:trialitarian-pair-readings}
On scan~3, Lemma~2 is used with \(x\in X_u\) and the unique
member of \(X_u\) adjacent to \(x\). Adjacency to \(u\)
alone would leave all eight candidates.
On scan~5 the completion of a cross edge \(x,s\) must lie
in the third class. The only possible neighbor of \(x\)
in its own class is \(\sigma x\), which misses \(s\) since
\(s\) already meets \(x\) on the triangle \(u,x,\sigma x\).
The same argument excludes the class of \(s\).
If \(x,y\) both meet \(s,t\), write \(\zeta,\zeta'\)
for the completions of \(x,s\) and \(y,t\).
Then \(\zeta'\) must meet \(\zeta\). Meeting \(x\)
would give a second completion of \(x,t\), and meeting
\(s\) would give a second completion of \(y,s\).
Thus the partner used in proving Lemma~4 is
\(\sigma\zeta\) in the third class.
These arguments specify the three vertices where the
symbols in Lemma~5 and its application are at issue
\citep[scans~3--5]{GrothCote69,IVK69Pairs}.

For the transport in Corollary~2 and the construction of the
six on scan~28 see Proposition~\ref{trialitarian:pair-root}.
In the nonorthogonal case on scans~30--31, each six meets the
\emph{full} neighborhood of \(w\) in two lines.
There is just one per six after deleting \(u,v\).
The next deletion removes both members of the pair
\(\{v',\sigma v'\}\) from the eight remaining neighbors.
See the \hyperref[trialitarian:eight-choices]{eight choices}
and \citep[claims 813--815]{IVPro69Pairs}.

\paragraph{The coordinate scope.}\label{par:trialitarian-coordinate-source-scope}
On scan~128 the two-set at the \(i\)th triangle is \(X_i\),
also where a factor is written \(E_i\)
\citep[notes S128 and S130]{IVK74Orbits}.
In the transcription used here the invertible case on scan~129
reads \(\nu=0\). The different reading discussed by Claude Opus~5.5 leads to the same mathematical distinction.
At the top of scan~130 surjectivity is onto the torsor \(E\).
Writing the target as \(V\) would require a choice of origin.
The retained formula on scans~128--130 is
$u=1+\delta\eta$. Its image in the odd-dimensional cases is
$\ker\eta$, a proper hyperplane. We reserve $V$ for the full ambient
space and use a different symbol for that image; the uncertain final symbol on scan~130 is not counted as an error.
The graph kernel and coordinate kernel coincide for the cubic graph but
not for the fifteen-point graph. The latter's two-point section fibers
are explicitly proved. The following prospective torsor sentence on
scan~130 is canceled and is not restored uniformly
\cite[scans~128--130]{GrothCote74}.

\chapter{Marked paths, cubes and cubic configurations}
\label{ch:marked-cubic-configurations}

The finite configurations on the closing leaves of cote~74 require their abstract symmetries and their ambient markings to be distinguished. We retain the actual objects and arrows of each comparison.

\section{Induced paths and their ambient markings}
\label{sec:cubic-induced-path-markings}

The closing path list on cote~74 distinguishes an edge, a three-point
path, and the two longer paths by the finite sets they determine
\cite[scan~134]{GrothCote74}. Here every path is an induced vertex
subset. The subscript counts its vertices. We mark the subset
without choosing a direction or labelling. Compare the readings of
these diagrams by Claude Opus~5.5 and in
\citep[items~1359--1360 and claim~1666]{IVPointStudies}.
All arrows are ambient graph isomorphisms preserving every specified
mark. Write $\mathcal E_n$ for $n$-element sets and bijections.
An ordinary triangle has all three edges, whereas a triad is an
independent triple.

We use the established line-class model and its full group $W$,
the double-six reconstruction, the unique grid and ordinary-hexagon
completion of four- and five-point paths, and the shadow reconstruction
of a marked ambient grid. In particular
\[
 \operatorname{Aut}(S,X)=\operatorname{Aut}(X)
                \times\operatorname{Sym}(I_0(X))
\]
from Theorem~\ref{thm:cubic-shadow-reconstruction} retains the independent
three-set $I_0(X)$; it does not discard the ambient pointwise kernel.

\subsection{An edge and four pairs}

\begin{theorem}[The paired eight-set of an ambient edge]
\label{thm:cubic-edge-paired-eight-set}
Let $S$ be a twenty-seven-point cubic-line graph with a distinguished
unoriented edge $\{b,c\}$, and let $a$ complete its unique triangle.
The eight neighbors of $a$ other than $b,c$, paired by their triangles
through $a$, form an eight-set with a fixed-point-free involution.
This construction is an equivalence of the ambient marked graph
groupoid with the groupoid of four-pair sets, equivalently four-cubes
or right torsors under $W(B_4)=C_2^4\rtimes S_4$.
The inverse has section vertices, parity classes and all adjacencies
as explicitly described below, and is natural on arrows.
The setwise ambient edge stabilizer has order $384$. The edge
determines its completing point and triangle, but permits no equivariant
choice of a double-six or a three-grid partition.
\end{theorem}

\begin{proof}
\medskip\noindent\textbf{An edge and its four unmarked neighbor pairs.}
Let the edge be $\{b,c\}$, and let $a$ be the unique vertex completing
its ordinary triangle. The ten neighbors of $a$ split into five pairs,
each pair being the two other vertices of a triangle through $a$.
There are no edges between distinct pairs: a cross edge would have
$a$ and the already specified triangle completion as two common
neighbors. Remove the pair $\{b,c\}$. The remaining eight-set $F$
comes with its four pairs and their fixed-point-free involution.
This construction is intrinsic and commutes with ambient isomorphisms.

Grothendieck gives the inverse on cote~69, scans~24--25
\citep{GrothCote69}. Compare the reading by Claude Opus~5.5 and
\citep[item~712]{IVPro69Pairs}. In the last adjacency rule
on scan~25 we read the difference indexed by \(i\) as
\(\sum_{j\ne i} e_j\) on the four coordinates. Repeating \(e_i\)
three times would change only one bit. Restoring the omitted
parity bit as in Proposition~\ref{ivp:fivepairs} gives weight
two in that case, whereas adjacent words must differ in four
places.

Here is an explicit inverse on an arbitrary four-pair set $F$. Let
$\mathscr I$ be its four blocks, let $T$ be its sixteen sections, and
write $d(s,t)$ for the number of blocks on which two sections differ.
Let $B$ be the unordered pair of bipartition classes of the section
four-cube, whose edges have $d=1$. Form the twenty-seven-set
\[
 \{a\}\sqcup F\sqcup B\sqcup T.
\]
Make $a$ adjacent to all of $F\sqcup B$ and to none of $T$. In $F$
put precisely the four pair edges; in $B$ put its one edge, which is
the distinguished $A_2$; put no edges between $F$ and $B$. Join $x\in F$
to $s\in T$ exactly when $s$ selects $x$. Join $\beta\in B$ to $s\in T$
exactly when $s\in\beta$. Finally, for $s,t\in T$, put
\[
 s\sim t\quad\Longleftrightarrow\quad d(s,t)\in\{3,4\}.
\]
No orientation or origin of the four-cube is chosen. In particular the
last rule uses distances three and four, not distances one and four.

To verify all assertions and the inverse on the original graph, take
$a=E_6$ and $\{b,c\}=\{Q_1,L_{16}\}$. The four remaining pairs are
$\{Q_i,L_{i6}\}$, $i\in I=\{2,3,4,5\}$. For a nonneighbor $x$ of
$a$, encode its selected neighbors by the subset $Z\subset I$ on
which it selects $L_{i6}$. The complete table is
\[
\begin{array}{c|c}
x&Z\\\hline
E_1&\varnothing\\
E_i\ (i\in I)&\{i\}\\
Q_6&I\\
L_{1i}\ (i\in I)&I\setminus\{i\}\\
L_{ij}\ (i,j\in I)&I\setminus\{i,j\}.
\end{array}
\]
It lists every subset once. The admitted incidence formulas give
adjacency between these vertices exactly for symmetric-difference
sizes three or four. For clarity, the possible checks reduce to these:
different $E$ vertices are nonadjacent and have difference size one or
two; $Q_6$ is adjacent to all five $E$ vertices, with difference sizes
four or three; $E_i$ meets $L_{jk}$ precisely when $i\in\{j,k\}$;
two $L$ vertices meet precisely for disjoint index pairs. In the table
these last two conditions are exactly the stated sizes three or four.
The $Q_6$/$L$ cases have difference size one or two and are nonedges.
The vertices $L_{16}$ and $Q_1$ neighbor respectively the even and odd
subsets. Each $x$ selects precisely its actual neighbor in each pair.
This verifies every edge within and between the four displayed parts.

The group is transitive on pointed ordinary triangles: ordinary
triangles are conjugate by the admitted cubic model, and their three
vertices can be permuted in the partial-section coordinates. Thus this
verification applies to every edge. Alternatively, the same normal
form follows from the admitted edge and triangle orbit calculations.
The resulting isomorphism sends $x\notin\{a\}\cup N(a)$ to its
actual section of $F$, and sends $b,c$ to their actual adjacent parity
classes in $T$. These descriptions are intrinsic; the temporary labels
in the table prove, but do not define, the map.

Every bijection of four-pair sets acts on sections and on their
bipartition classes, and therefore extends by the displayed rules to
one ambient isomorphism preserving the marked edge. Conversely the
recovery of $F$ forces every such ambient isomorphism on all four parts.
Both composites are the identities through the intrinsic identifications
just given. This proves full faithfulness and the object-level inverse.
The automorphisms are the independent four pair exchanges followed by
permutation of the pairs, giving $C_2^4\rtimes S_4$, of order $384$.
The equivalence of four-pair sets with four-cubes uses section vertices;
its inverse recovers the four directions by opposite edges in squares
and takes the two components remaining after deleting one direction.
The same intrinsic argument as for the previously proved abstract cube
works in dimension four. The distinction between the root systems in
\citep[scans~25--26]{GrothCote69} is visible in these four pairs.
Center them as in \S\ref{trialitarian:which-six}. The twenty-four
long roots \(\pm\varepsilon_i\pm\varepsilon_j\) with \(i<j\)
generate the even signed permutations by reflection.
Fixing a direction of the marked edge fixes both parity classes
individually and gives exactly this \(W(D_4)\).
To act on the unoriented edge, allow also the eight short roots
\(\pm\varepsilon_i\). Their reflections flip one sign, exchanging
the parity classes. This gives \(W(B_4)\) on the same rational
space. The short roots have square \(-1\) and are only
half-integral. All \(E_6\) roots have square \(-2\).
Thus the group acts in the cubic graph although its short roots
lie outside the ambient root system
\citep[scans~24--26]{IVK69Pairs}.

There is no equivariant choice of a double-six from this marked edge.
Otherwise its order-$384$ stabilizer would lie in a double-six
stabilizer of order $1440$, contrary to divisibility. Nor can it fix
a three-grid partition, whose stabilizer has order $51840/40=1296$,
again not divisible by $384$. This is the precise meaning of the
source's negative determination claims.

\medskip\noindent\textbf{The torsor form.}
Fix a standard four-pair set $F_0$ and let
$G=\operatorname{Aut}(F_0)=W(B_4)$. The frames
$\operatorname{Isom}(F_0,F)$ form a right $G$-torsor by composition,
$f\cdot g=f\circ g$. Conversely a right $G$-torsor $P$ gives the
paired set $P\times_G F_0$, where $(pg,x)$ and $(p,gx)$ are
identified. Evaluation $[f,x]\mapsto f(x)$ is the natural inverse
on paired sets. The map $p\mapsto(x\mapsto[p,x])$ is the natural
inverse on torsors. The definitions preserve the four-pair partition
and act by postcomposition on frames and by the associated map on
contracted products. These formulas establish the asserted right-torsor
equivalence on both objects and arrows.
\end{proof}

\subsection{Three points and two ordered quotient marks}

\begin{theorem}[The double-six of a three-point path]
\label{thm:cubic-three-path-double-six}
An induced unoriented three-vertex path determines the unique double-six
in which its endpoint pair is an opposite pair. If $M$ is the six-set
of opposite pairs, the path marks two distinct members $m_0,m_1$ in
that order: $m_0$ is its endpoint pair, and its middle vertex is the
pair vertex $\{m_0,m_1\}$ in the complementary Kneser graph.
These constructions give natural inverse equivalences with a double-six
and these two ordered marks, and hence with
$\mathcal E_2\times\mathcal E_4$. The factors are its two sixers and
$M\setminus\{m_0,m_1\}$. Its ambient stabilizer is $C_2\times S_4$.
It determines its middle point and double-six, but no equivariant
choice of an ordinary triangle or a three-grid partition.
\end{theorem}

\begin{proof}
\medskip\noindent\textbf{Three vertices and an ordered pair in the double-six quotient.}
Any unordered nonadjacent pair occurs as an opposite pair in a unique
double-six. Here is a short derivation from admitted results. The group
is transitive on ordered nonadjacent pairs: each extends to a triad,
triads form one orbit, and the stabilizer of the standard triad induces
all its permutations. The number of unordered nonadjacent pairs is
$27\cdot16/2=216$. Each of the $36$ double-sixes has six opposite
pairs, so there are $36\cdot6=216$ pair occurrences. Transitivity
makes their multiplicities equal and positive, hence equal to one.

For an induced path $(u,z,v)$ let its endpoint pair be $\{u,v\}$.
Recover its unique double-six $\mathcal B$. Let $D$ be the two-set of
its sixers and $M$ the six-set of its opposite pairs. The pair
$\{u,v\}$ is one member $m_0\in M$. In the admitted reconstruction
\[
 S=(M\times D)\sqcup\binom M2,
\]
the common neighbors of the two vertices of $m_0$ are precisely
the five pair vertices $\{m_0,m\}$, $m\ne m_0$. Thus the middle
vertex $z$ determines exactly one further $m_1\in M\setminus\{m_0\}$.
The two markings are distinct, and they are ordered by their roles:
$m_0$ is the endpoint pair and $m_1$ is the other coordinate of $z$.
Reversing the path does not exchange these two roles.

Conversely, from $(\mathcal B,m_0,m_1)$ recover the path with endpoints
the two members of $m_0$ and middle vertex the pair $\{m_0,m_1\}$.
The vertices are distinct, the endpoints are nonadjacent, and both
are adjacent to the middle vertex. This gives both inverse maps.
Now set $R=M\setminus\{m_0,m_1\}$, a four-set. The intrinsic output
is $(D,R)\in\mathcal E_2\times\mathcal E_4$. Its inverse uses
$M=\{*_0,*_1\}\sqcup R$, marks the two tagged symbols in that order,
and applies the admitted double-six reconstruction. The tags describe
the two distinct roles and are not additional variable markings.
Bijections of $D$ and $R$ give precisely all ambient arrows by that
reconstruction. The natural comparisons on $M,D$ and on the displayed
path are identities, so the assertion is a groupoid equivalence, not
just the order equality $2\cdot24=48$.

The source's half-star is made precise here as the five-element common
neighbor set of the nonadjacent endpoint pair, naturally
$M\setminus\{m_0\}$. It does not require choosing a sixer of $D$.
The example on the sheet is \(E_1,L_{12},Q_1\).
There is another six in this picture. The two endpoints
together with the four vertices \(\{m_1,r\}\), \(r\in R\),
are independent. They contain just two neighbors of the
middle point. In the example these six are
\(E_1,Q_1,L_{23},L_{24},L_{25},L_{26}\).
Neither half of the double-six contains both endpoints.
Proposition~\ref{cg:prop-bibase-path} recovers this independent
six intrinsically and identifies its four remaining members with
\(R\). Each endpoint also singles out the half containing it,
so the two descriptions give the same maps on the two-set.

For completeness, its stabilizer has no fixed ordinary triangle or
three-grid partition. In this normal form the group is generated by
permutations of $R=\{3,4,5,6\}$ and the involution interchanging all
$E_i,Q_i$ and fixing all $L_{ij}$. Its vertex orbits are
\[
 \begin{gathered}
 \{L_{12}\},\quad\{E_1,Q_1\},\quad\{E_2,Q_2\},\quad
 \{E_i,Q_i:i\in R\},\\
 \{L_{1i}:i\in R\},\quad\{L_{2i}:i\in R\},\quad
 \{L_{ij}:i,j\in R\}.
 \end{gathered}
\]
Their sizes are $1,2,2,8,4,4,6$. Before applying the involution, the
only triangles invariant under all permutations of $R$ would have to
use the five fixed vertices $E_1,Q_1,E_2,Q_2,L_{12}$; the two possible
triangles are exchanged by the involution. No full invariant triangle
exists. An invariant three-grid partition would have an invariant
grid containing its fixed vertex $L_{12}$. Such a grid would be a
union of the displayed orbits of total size nine, including the orbit
of size one. The only possibilities have additional sizes
\[
 8;\qquad 2+6;\qquad 4+4;\qquad 2+2+4.
\]
In the first and third cases $L_{12}$ has degree zero in the candidate;
in the second it has degree eight. In the last case one of $E_1,E_2$
has degree six: its matching four-set is respectively the $L_{1i}$
or the $L_{2i}$. None is a four-regular nine-point grid. This proves
the second negative determination claim at its actual equivariant scope.

\end{proof}

\subsection{Four and five points, hexagons and pointed squares}

\begin{theorem}[The markings of the two longer paths]
\label{thm:cubic-long-path-markings}
Every induced four- or five-vertex path in the cubic-line graph has
its unique ordinary-hexagon completion $H$ and unique containing grid
$X$. For a four-vertex path, mark its middle edge in $H$. Equivalently,
mark the independent triad $X\setminus H$ and the ordinary triangle
completing that edge; these meet in one point.
For a five-vertex path, mark the omitted vertex $u$ of $H$. Equivalently,
mark the middle path vertex in the square of $X$ centered at $u$.
This pointed square also determines an ordered independent triple:
its center, its marked vertex, and the vertex opposite to that mark.
All of these correspondences are natural bijections, with the stated
markings retained. The ambient groupoid for each path length is
$\mathcal E_2\times\mathcal E_3$, where the three-set is $I_0(X)$.
Each ambient stabilizer is $C_2\times S_3$, of order $12$.
There are $4320$ unlabelled images of either path length.
\end{theorem}

\begin{proof}
\textbf{Four vertices.}
The unique completion is Theorem~\ref{thm:cubic-ordinary-hexagon-counts}.
For a path $(a,b,c,d)$ up to reversal, let $e=\{b,c\}$ be its middle
edge. Conversely, in a hexagon with marked edge $e$, take the four-point
arc whose middle edge is $e$. Thus an equivalent description deletes
the endpoints of the edge opposite to $e$, not the endpoints of $e$
itself. This convention fixes which natural bijection is being used.

Put $T=X\setminus H$. The unique triangle completing $e$ is
$U=e\cup\{t\}$ with $t\in T$. Conversely a triad and an ordinary
triangle in a grid meet at one point; from $T,U$ recover
$H=X\setminus T$ and $e=U\setminus T$. In the partial-section grid
model, $T$ is a row or column and $U$ a perfect matching, so their
intersection and the side assertion are immediate. The two inverse
composites recover precisely the same path, marked side and meeting pair.

The abstract hexagon with marked side is equivalent to a two-set, the
endpoints of that side. From a two-set $P$ take vertices $(p,j)$ with
$p\in P$ and $j=0,1,2$, put a path along each fixed $p$, and join the
vertices at level zero and at level two. Mark the level-zero edge.
The unmarked branch leaving each endpoint recovers its two subsequent
vertices by distance. These are inverse constructions on objects and
arrows. The canonical hexagon-to-grid extension from
Theorem~\ref{thm:cubic-ordinary-hexagon-inverse}, followed by the shadow
reconstruction using the independent three-set, gives the complete
ambient equivalence $\mathcal E_2\times\mathcal E_3$.

\medskip\noindent\textbf{Five vertices.}
Remove the marked vertex from a pointed ordinary hexagon to obtain the
five-point path; unique completion gives the inverse. In partial-section
coordinates write
\[
 H=(A\setminus\{a_0\})\times B,\qquad
 u=(a_1,b_0),\qquad c=(a_2,b_0),
\]
where $A=\{a_0,a_1,a_2\}$. The vertex $c$ opposite to $u$ in the
hexagon is exactly the middle point of the remaining path. The square
centered at $u$ consists of its other two row points and other two
column points, so it contains $c$. Put $q=(a_0,b_0)$; this is opposite
to $c$ in that square, and $(u,c,q)$ is an ordered independent triple.

Conversely, from a square with marked point $c$, let $b,d$ be its two
neighbors in the square and let $q$ be its opposite. Complete the edges
$q b$ and $q d$ to their ordinary triangles, with new vertices $a,e$.
The path is $(a,b,c,d,e)$, independently of the choice of order of
$b,d$, since exchanging them reverses it. To verify its full induced
scope and the inverse maps, in the coordinates just used write
$B=\{b_0,b_1,b_2\}$. The square vertices other than $c$ are
\[
 b=(a_1,b_1),\qquad d=(a_1,b_2),\qquad q=(a_0,b_0),
\]
and their two completions are $a=(a_2,b_2)$ and $e=(a_2,b_1)$.
The grid rule, adjacency when both coordinates differ, gives exactly
the four consecutive path edges and no other edges. Its unique omitted
hexagon point is $u=(a_1,b_0)$, the original square center. Thus both
composites recover the given data. Proposition~\ref{prop:cubic-square-markings}
also identifies the pointed square with the ordered triad $(u,c,q)$.
This explicitly defines the pinning used here.

An abstract pointed hexagon is equivalent to the two-set of neighbors
of its marked vertex. From a two-set $P$, use two paths
$u-(p,1)-(p,2)-v$, one for each $p\in P$, with common endpoints
$u,v$. Distances from $u$ recover the two branches and the position on
each. Their six-point union is the pointed hexagon. Again its unique
grid and independent shadow three-set provide the ambient inverse,
including every arrow.

There are \(27\cdot10/2=135\) edges. Each nonadjacent pair
has five common neighbors, giving \(216\cdot5=1080\)
three-point paths. Each of the \(720\) hexagons admits six choices
of a side and six choices of a vertex. Thus the four- and
five-point paths each number \(4320\). Ordering a path doubles
each count. For the two longer
paths the stabilizer is the two-set permutation group times the
shadow three-set permutation group, as proved by the actual
reconstruction, not only by dividing orders. No induced path has
six vertices, by the already established unique hexagon completion.
\end{proof}

\subsection{The adjacent triangular prism}

\begin{proposition}[A triangular prism and its marked grid]
\label{prop:cubic-triangular-prism-markings}
Every induced triangular prism in the cubic-line graph has a unique
containing grid, and its complement in that grid is an ordinary
triangle. Taking the complement gives a natural bijection with grids
with a marked ordinary triangle, with the ambient graph retained.
Their groupoid is $\mathcal E_2\times\mathcal E_3\times\mathcal E_3$:
the two-set is the pair of independent-triad families, the first
three-set is the marked triangle, and the second is the independent
shadow quotient $I_0(X)$. The two three-set roles are distinguished.
There are $720$ unlabelled prism images, and their ambient stabilizer
is $C_2\times S_3\times S_3$, of order $72$.
\end{proposition}

\begin{proof}
\medskip\noindent\textbf{The adjacent triangular-prism assertion.}
An induced triangular prism consists of two disjoint ordinary triangles
with a perfect matching between them. Pick any of its induced squares,
formed by two matching edges and the corresponding two triangle edges.
Its canonical grid contains the unique triangle completions of both
horizontal edges, and therefore contains all six prism vertices. Thus
the prism lies in a unique grid: any containing grid contains that
square. In the partial-section presentation $X=A\times B$, an ordinary
triangle is the graph of a bijection $A\to B$; its six-point complement
is a triangular prism. For example, after identifying $A,B$ temporarily,
remove the diagonal. The two remaining disjoint perfect matchings are
the two three-cycles, each a triangle, and their cross edges are exactly
a perfect matching. Conversely every prism in a grid has such an
ordinary-triangle complement, as one can also read from the square's
unique completed nine-point model. These constructions give inverse
natural maps between marked prisms and marked grid/ordinary-triangle
pairs, with the ambient graph retained.

For the abstract marked grid, let $U$ be its three-point marked triangle
and $D$ the two-set of parallel families of independent triads. A
triangle meets each independent triad once; hence the six independent
triads identify canonically with $U\times D$, and a grid vertex is
the pair of independent triads through it, one from each family.
The marked triangle corresponds to pairs whose $U$ coordinates agree.
Conversely, from a three-set $U$ and two-set $D$, take the cross pairs
in $U\times D$, adjacent when both labels within the two different
families differ; mark the equal-$U$ pairs. This is the required grid
with its triangle. The natural recovery of its independent triads
gives the inverse on both objects and arrows. Adding its independent
shadow three-set produces
\[
 \mathcal E_2\times\mathcal E_3\times\mathcal E_3.
\]
The two three-set roles are distinguished: one is the marked triangle,
the other is the ambient shadow quotient. There are $120\cdot6=720$
ambient prism images, using the admitted grid and triangle counts, and
their stabilizer is $C_2\times S_3\times S_3$ of order $72$.

\end{proof}

\subsection*{The source indices and the exact marking conventions}
\label{sf:path-a3-index-slip}

The four path headings on cote~74 scan~134 are \(A_2,A_3,A_4,A_5\)
\citep[scan~134]{GrothCote74}. Compare the transcription
\citep[scan~134]{IVK74Orbits} and the count in
\citep[reading K74-07 and computation R74-08]{IVSA04Marks}.
Under the $A_3$ heading, the subsequent category sentence repeats $A_2$.
The surrounding endpoint doublet, the typical path and the two marked
quotient elements specify the three-point path. The equivalence there
is therefore the $A_3$ result, not a second edge classification. Its
two quotient elements are distinct and ordered by their different
roles; treating them as an unordered pair would add an unwanted
automorphism. The source's half-star is the five-element common
neighbor set of the endpoint pair.

\medskip\noindent\phantomsection\label{sf:path-a5-marking-scope}\textbf{The two longer paths.}
We use the middle edge of the four-point path. Its opposite
side in the completed hexagon would give another natural convention,
but the two are not identified. For the five-point path we
mark its middle vertex in the square centered at its omitted hexagon
vertex.

The retained pointed-square and pointed-hexagon assertions determine
the proved marking. Here a pinned triad means the explicitly ordered
independent triple in the theorem; the informal word by itself does
not add a different marking. The overwritten subscript in the last
category display is not given a numerical reading. Its
mathematical replacement follows from the retained geometric data.
The triangular-prism line at the top of scan~135 is a separate
configuration assertion. In the model used here the two-set records the two independent-triad families, and the two three-set roles remain distinguished.

\medskip\noindent\textbf{Proofs and finite checks.} A finite calculation exhausts the ordered path extensions and records all reversals and stabilizers; a separate partition calculation confirms the negative claims, for which the printed proof also gives direct arguments.

The source is scan~134, with the adjacent prism line on scan~135.

\medskip\noindent\textbf{The prism's two-set convention.}
The proposition uses the two families of independent triads. Another
natural two-set is the pair of ordinary triangles left in the prism.
These give equivalent product-groupoid descriptions but are not
canonically identical two-sets. In a temporary model with the marked
triangle as the diagonal on a three-set $U$, the two prism triangles
are the graphs of the two three-cycles on $U$. Simultaneous
permutation of $U$ interchanges those cycles precisely for an odd
permutation; interchanging the two independent-triad families also
interchanges them. Thus the two actions differ by the sign character
on $U$. The conventions are kept apart; no identification of these two-sets is imposed.
\section{Abstract cubes and their intrinsic pair partitions}
\label{sec:abstract-cube-groupoids}

The cube diagram on cote~74 scan~133 records the two familiar
forms of the cube automorphism group. We make the corresponding
isomorphism groupoids and their inverse maps explicit
\cite[scan~133]{GrothCote74}.
Let $\mathcal C_3$ be the groupoid of graphs isomorphic to the
ordinary three-dimensional cube, with graph isomorphisms as arrows.
Let $\mathcal P_{2,2,2}$ be the groupoid of six-element sets partitioned
into three unordered two-element blocks, with partition-preserving
bijections. Write $\mathcal E_n$ for the groupoid of $n$-element sets.

\begin{theorem}[The intrinsic models of an abstract cube]
\label{thm:abstract-cube-intrinsic-groupoids}
There are equivalences
\[
 \mathcal C_3\simeq\mathcal P_{2,2,2}
                  \simeq\mathcal E_2\times\mathcal E_4.
\]
From a pair partition, the cube vertices are the sections choosing
one member in each pair, adjacent when one choice differs. The inverse
recovers the three pairs of opposite facets from the cube. Its two-set
is the pair of bipartition classes, and its four-set consists of its
antipodal vertex pairs. A vertex is recovered as the unique intersection
of one class and one pair; two such vertices are adjacent exactly when
both coordinates differ. All these maps are natural for the stated
bijections and graph isomorphisms, with inverse object and arrow maps.
Consequently
\[
 \operatorname{Aut}(Q_3)\cong C_2^3\rtimes\mathfrak S_3
                         \cong C_2\times\mathfrak S_4.
\]
These are abstract-cube statements; no assertion about an ambient
embedding or its pointwise completion kernel is included.
\end{theorem}

\begin{proof}
\medskip\noindent\textbf{From a pair partition to a cube.}
For a partition $\mathscr D$ of a six-set into three pairs, take as vertices
the eight sections $s$ choosing one member $s(D)\in D$ for every block
$D\in\mathscr D$. Join two sections precisely when they disagree on one
block. A bijection of partitioned sets sends sections to sections and
preserves this adjacency. Choosing temporary labels $0,1$ in each pair
identifies this graph with $\mathbb F_2^3$, adjacent at Hamming distance
one; the construction itself is independent of these labels.

\medskip\noindent\textbf{The inverse pair partition.}
On the edges of an abstract cube, declare opposite edges of a four-cycle
equivalent and take the equivalence relation generated by this rule.
There are three equivalence classes. Indeed, in the temporary binary
model every four-cycle changes two coordinates, alternately: a closed
walk of length four has each coordinate changed an even number of times,
and an embedded four-cycle cannot use just one coordinate. Opposite
edges therefore change the same coordinate. Conversely, the four edges
changing a fixed coordinate are connected by successive opposite-edge
relations on squares. Thus the three classes are exactly the coordinate
directions.

Delete one such edge class. The remaining graph has exactly two connected
components, the two square facets on which that coordinate is constant.
Associate to the direction the pair of these two vertex subsets. Taking
the disjoint union of the three facet pairs gives a six-set partitioned
into three pairs. A graph isomorphism preserves four-cycles, edge classes
and connected components, so it induces the required partition
isomorphism. This describes its action on arrows without choosing an
ordering of the directions.

A vertex $v$ chooses in every facet pair the unique facet containing it.
The resulting map from the cube to the section cube of its recovered
partition is a graph isomorphism: in temporary coordinates it records
the three coordinates of $v$. Conversely, from a section cube, a member
$x$ of an original pair $D$ is recovered as the facet of sections with
$s(D)=x$. This is a canonical isomorphism of the original partition
with the recovered one. Both identifications commute with the stated
arrow maps, and hence are natural isomorphisms between both composite
functors and the relevant identity functors. This proves the first
groupoid equivalence, including its inverse on objects and arrows.

\medskip\noindent\textbf{The two-set and the four-set.}
An abstract cube is connected and bipartite. Let $A$ be its unordered
pair of bipartition classes, a two-set. Every vertex has a unique vertex
at graph distance three; call it its antipode. Let $B$ be the set of four
antipodal vertex pairs. An antipodal pair meets both bipartition classes
once, because distance three is odd. Consequently
\[
 v\longmapsto \bigl(\text{the bipartition class containing }v,
                       \{v,v^{\mathrm{opp}}\}\bigr)
\]
is a canonical bijection of the vertex set with $A\times B$.
Two vertices are adjacent exactly when both their coordinates differ.
They must belong to opposite bipartition classes; among vertices of
opposite classes, the only nonneighbor of a given vertex is its antipode.
Thus this graph is the complete bipartite graph on two four-sets with
the four antipodal matching edges removed.

Conversely, for an arbitrary two-set $A$ and four-set $B$, put an edge
between $(a,b)$ and $(a',b')$ precisely when $a\ne a'$ and $b\ne b'$.
It is a cube. One verification chooses temporary labels for $A$ and a
bijection from $B$ to the four antipodal pairs of $\mathbb F_2^3$; the
canonical coordinate map in the preceding paragraph is then the desired
graph isomorphism. Neither the resulting graph nor its definition uses
this verification choice. Its bipartition is the two fibres indexed by
$A$, and its antipodal pairs are the fibres indexed by $B$. Its recovered
sets are therefore naturally the original $A,B$.

An arrow $(f,g):(A,B)\longrightarrow(A',B')$ acts on vertices by
$(a,b)\mapsto(f(a),g(b))$. Every cube isomorphism preserves bipartition
classes and antipodal pairs and consequently has this form for unique
$f,g$. The two constructions therefore give inverse equivalences, with
the natural identifications just exhibited. This also verifies full
faithfulness rather than merely comparing automorphism orders.

\medskip\noindent\textbf{The two automorphism-group descriptions.}
For the section cube of three pairs, independently exchanging the members
of each pair and permuting the three pairs gives
$C_2^3\rtimes\mathfrak S_3$. The intrinsic edge-class recovery shows
that these are all cube automorphisms. Alternatively, an automorphism of
the binary cube can first be translated to fix $0$; it then permutes the
three neighbors of $0$. The vertices of weight two are determined as
the second common neighbors of the appropriate two weight-one vertices,
and the unique weight-three vertex is their opposite vertex. The action
on the three neighbors therefore determines the automorphism. This is
the same group, of order $8\cdot6=48$.

The second groupoid model gives the canonical group description
$\operatorname{Sym}(A)\times\operatorname{Sym}(B)$; after labels this is
$C_2\times\mathfrak S_4$. In binary coordinates the central antipodal
translation $x\mapsto x+(1,1,1)$ interchanges the two bipartition classes
and fixes each antipodal pair. The subgroup preserving each bipartition
class consists of the four even translations followed by arbitrary
coordinate permutations; it has order $4\cdot6=24$. It acts faithfully
on the four antipodal pairs, since an automorphism fixing the pairs and
the bipartition classes fixes every vertex. Thus it is the full
$\mathfrak S_4$, and multiplication by the central antipodal involution
gives the displayed direct product. These descriptions agree with the
two intrinsic functors above.

\end{proof}

\subsection*{The scope of the source diagram}

The source is scan~133.
The diagram displays the partition notation and the two group forms;
the reconstruction above supplies the actual object and arrow maps.
Its three pairs are unordered. The bipartition classes also remain
unordered, so no preferred cube origin, orientation or parity class
has been added. The nearby cube drawings do not supply an ambient
embedding-count assertion, and none is inferred here.

The noun beside the arrow on scan~133 is uncertain.
Compare the pointed cube suggested by
Claude Opus~5.5 on p.~132 with the reading
\emph{cour} in \citep[scan~133]{IVK74Orbits}.
Pointing a cube at one of its own vertices leaves a group of
order \(48/8=6\). Marking \(12\) in the fifteen-point graph
leaves all \(48\) symmetries of its
\hyperref[trialitarian:cube-at-12]{cube of nonneighbors}.
The group calculation distinguishes these operations without
settling the word.

\section{The pointed folded five-cube and centered squares}
\label{sec:cubic-pointed-clebsch-model}

We retain induced graph embeddings and isomorphisms preserving every
specified marking. The center of a square is its center in the unique
grid envelope. On scan~136 Grothendieck describes the square by
a pair of directions and a coset
\citep[scan~136]{GrothCote74}. Compare the interpretation by Claude Opus~5.5
and \citep[item~1361 and claim~1668]{IVPointStudies}. The reconstruction below makes the five directions and
all arrows explicit; no torsor carries a selected origin.

\begin{theorem}[The pointed reconstruction and the square groupoid]
\label{thm:cubic-pointed-clebsch-squares}
Let $a$ be a point of the twenty-seven-point cubic graph $S$, let $I$
be the five ordinary triangles through $a$, and let
$T=S\setminus(\{a\}\cup N(a))$. Put
$V_I=\mathbb F_2^I/\langle\boldsymbol1\rangle$ and
$e_i=[\delta_i]$. The canonical incident-triangle involutions make
$T$ a regular $V_I$-torsor, and its induced adjacency is
$t\sim t'$ if and only if $t'-t=e_i$ for some $i$.
Pointed cubic graphs form a groupoid equivalent to the data of a
five-set $I$ and a $V_I$-torsor, with arrows given by a bijection of
five-sets and an equivariant torsor bijection. The inverse graph has
vertices $\{a\}\amalg\coprod_i T/\ker\ell_i\amalg T$, where
$\ell_i([c])=\sum_{j\ne i}c_j$, with the quotient and Cayley
adjacencies described in the proof.

The squares centered at $a$ are exactly
$t+\langle e_i,e_j\rangle$, $i\ne j$; there are forty.
The groupoid of cubic graphs with an unlabelled induced square is
equivalent to the abstract square groupoid times $\mathsf E_3$.
Equivalently its target is $\mathsf E_{2,2}\times\mathsf E_3$,
where $\mathsf E_{2,2}$ means a four-set partitioned into two
unordered two-element diagonal classes, with all partition-preserving
bijections. The square stabilizer is $D_8\times\mathfrak S_3$,
of order $48$, and its pointwise square kernel is $\mathfrak S_3$.
All the displayed equivalences have the object and arrow inverses
given below.
\end{theorem}

\begin{proof}
\textbf{The pointed reconstruction.}
Fix $a\in S$.  Let $I$ be the five ordinary triangles through $a$ and
let $X_i$ be the two other vertices of the triangle indexed by $i$.
Put
\[
 T=S\setminus(\{a\}\cup N(a)),\qquad
 V_I=\mathbb F_2^I/\langle\boldsymbol1\rangle,
 \qquad e_i=[\delta_i].
\]
The canonical involution attached to $\{a\}\cup X_i$ acts on $T$ as
translation by $e_i$.  The already proved kernel is exactly
$\langle\boldsymbol1\rangle$, and the image acts regularly on the
sixteen vertices of $T$.  Thus $T$ is intrinsically a $V_I$-torsor.
There is no chosen origin.  For each $i$, the functional
\[
 \ell_i\colon V_I\longrightarrow\mathbb F_2,
 \qquad \ell_i([c])=\sum_{j\ne i}c_j
\]
is well defined: adding $\boldsymbol1$ changes its displayed sum by
four.  Set $K_i=\ker\ell_i$.  The section-coordinate result says
precisely that the unique neighbor of $t\in T$ in $X_i$ changes under
$e_j$ if and only if $j\ne i$.  Consequently it induces a canonical
bijection
\[
 T/K_i\ \xrightarrow{\ \sim\ }\ X_i.
\]
Here $T/K_i$ means the set of $K_i$-orbits in the torsor, not a
quotient of a pointed vector space.

The graph on $T$ is
\begin{equation}\label{eq:cubic-clebsch-adjacency}
t\sim t'\quad\Longleftrightarrow\quad t'-t=e_i
 \text{ for some }i\in I.
\end{equation}
For completeness, verify this in the integral line model at $a=E_1$.
Index $I$ by $2,3,4,5,6$, and temporarily choose $Q_1$ as origin.
The even section vectors are
\[
 Q_1\longmapsto0,\qquad
 E_i\longmapsto\boldsymbol1+\delta_i,\qquad
 L_{ij}\longmapsto\delta_i+\delta_j\quad(2\le i<j\le6).
\]
The map
$[c]\mapsto c+(\sum c_j)\boldsymbol1$ is an isomorphism from
$V_I$ to the even-weight subspace of $\mathbb F_2^I$; it sends $e_i$
to $\boldsymbol1+\delta_i$.  The intersection rules give
$Q_1\sim E_i$, $E_i\sim L_{jk}$ exactly when $i\in\{j,k\}$,
and $L_{ij}\sim L_{kl}$ exactly when the pairs are disjoint.
There are no further edges among these sixteen points.  These are
exactly the pairs whose displayed vectors differ by a vector
$\boldsymbol1+\delta_i$, proving \eqref{eq:cubic-clebsch-adjacency}.  Transitivity on $a$ and the
intrinsic translation action remove the temporary labels and origin.
This is the Clebsch graph in the precise Cayley presentation used here.

Conversely start with a five-set $I$ and a $V_I$-torsor $T$.  Form
\begin{equation}\label{eq:cubic-pointed-quotient-reconstruction}
S(I,T)=\{a\}\ \amalg\ \coprod_{i\in I}T/K_i\ \amalg\ T.
\end{equation}
Join $a$ to every element of every $T/K_i$, join the two elements
within each $T/K_i$, and put no edges between different such two-sets.
Join $t\in T$ to its image in each $T/K_i$, and use \eqref{eq:cubic-clebsch-adjacency} on $T$.
The preceding coordinate verification identifies \eqref{eq:cubic-pointed-quotient-reconstruction} with the cubic
graph, including every adjacency and nonadjacency.

An arrow of these data is a bijection $r:I\to I'$ together with a
bijection $f:T\to T'$ satisfying
$f(t+v)=f(t)+r_*v$.  It induces maps on all the orbit two-sets,
and hence a unique pointed graph isomorphism of \eqref{eq:cubic-pointed-quotient-reconstruction}.  Conversely a
pointed graph isomorphism permutes the five triangles and conjugates
their canonical involutions, so it gives exactly such an arrow.
The orbit maps above identify the two composites with the identity.
This proves an equivalence on objects and arrows, with an explicitly
defined inverse.  In particular the pointed automorphism group is
$V_I\rtimes\mathfrak S_I$, of order $16\cdot120=1920$, after a
temporary choice of origin; its affine description does not require
a preferred splitting to be part of the object.

\textbf{Squares and their inverse construction.}
The only nonzero relation among the five generators $e_i$ is
$\sum_i e_i=0$.  In particular no nonempty subset of at most four
distinct generators sums to zero.  A closed walk of length four in
\eqref{eq:cubic-clebsch-adjacency} must therefore use every generator an even number of times.
For an induced square, consecutive directions differ and there is
no immediate return.  Its directions are thus $i,j,i,j$ for
distinct $i,j$.  Exactly the following four-point sets occur:
\begin{equation}\label{eq:cubic-centered-affine-square}
C=t+\langle e_i,e_j\rangle
   =\{t,t+e_i,t+e_j,t+e_i+e_j\}.
\end{equation}
Conversely each set \eqref{eq:cubic-centered-affine-square} is an induced square, since a sum of two
distinct generators is not a generator.

Its center is $a$.  Indeed, the side joining $t$ to $t+e_i$ has
the unique common neighbor $\pi_i(t)\in X_i$, where
$\pi_i:T\to T/K_i=X_i$.  The opposite side has the other element
of $X_i$, because $\ell_i(e_j)=1$.  Similarly the other two side
completions are the two elements of $X_j$.  Their opposite pairs
complete to the ordinary triangles through $a$.  The unique grid
envelope is therefore
\begin{equation}\label{eq:cubic-centered-square-grid}
\{a\}\ \amalg\ X_i\ \amalg\ X_j\ \amalg\ C.
\end{equation}
This is also a direct verification of its center by the previously
proved intrinsic side-completion definition.  Conversely any ambient
square with center $a$ lies in $T$, so has form \eqref{eq:cubic-centered-affine-square}.  Thus the
forty squares centered at $a$ are the four cosets for each of the
ten two-element subsets of $I$.

Here is the complete meaning of the corresponding category.  An
abstract square has a canonical two-set $D$ of edge directions,
each direction consisting of two opposite edges.  Flipping along
the unique edge of direction $d$ at each vertex defines two
commuting involutions, and makes the square a regular
$U_D=\mathbb F_2^D$-torsor.  The groupoid of abstract squares is
equivalently the groupoid $\mathsf E_{2,2}$ of four-sets partitioned
into two unordered two-element diagonal classes.  Its arrows are
all partition-preserving bijections, with either exchange of the
two classes allowed; its automorphism group is the order-eight
dihedral group, not a group of order four.

For a square \eqref{eq:cubic-centered-affine-square}, take its abstract square together with the
independent three-set $J=I\setminus\{i,j\}$.  To invert this
construction, start with an abstract square $C$ and a three-set
$J$, put $I=D\amalg J$, and form the induced torsor
\begin{equation}\label{eq:cubic-square-induced-torsor}
T=V_I\mathbin{\times^{U_D}} C
   =(V_I\times C)/\bigl((v+u,c)\sim(v,c+u)\bigr).
\end{equation}
The generators indexed by $D$ are independent in $V_I$, so
$U_D$ embeds in $V_I$.  The construction has sixteen elements,
and the square embeds by $c\mapsto[0,c]$.  Apply \eqref{eq:cubic-pointed-quotient-reconstruction}.  The
square now has center $a$, with unused directions exactly $J$.
For a square already in $S$, the map $[v,c]\mapsto c+v$ is a
well-defined torsor isomorphism recovering the original $T$.
The construction is natural under a square isomorphism and an
independent bijection of $J$, and those are all the arrows.
Consequently the marked ambient groupoid is
\begin{equation}\label{eq:cubic-square-product-groupoid}
\mathsf{Square}\times\mathsf E_3
 \simeq \mathsf E_{2,2}\times\mathsf E_3.
\end{equation}
Its stabilizer is $D_8\times\mathfrak S_3$ of order $48$.
Neither \eqref{eq:cubic-square-induced-torsor} nor the equivalence inserts an origin into the square
or the sixteen-point torsor.

In the product description the $D_8$ factor acts faithfully on the
square and the independent $\mathfrak S_3$ factor fixes it pointwise.
This also identifies the stated pointwise kernel.
\end{proof}

The five-regular graph in this theorem is the classical folded
five-cube. We use ``Clebsch graph'' in the convention of
\citet[Remark~3.3(1), p.~957; Definition~5.1 and Lemma~5.3,
pp.~961--962]{Schmidt2020FoldedCube}. The same name is used for
its ten-regular complement in \citet[sections ``Name'' and
``Constructions'']{BrouwerClebschWeb}. This is a naming convention;
the Cayley adjacency in the theorem fixes the graph without ambiguity.
Only those graph definitions are used here; no quantum-automorphism theorem is invoked.

\section{Bicarrés and their unique Kneser envelopes}
\label{sec:cubic-bicarres}

A bicarré is the induced ladder $P_3\square K_2$, consisting of
two squares sharing their middle rung and having no further edges.

\begin{theorem}[Bicarrés, envelopes and three two-sets]
\label{thm:cubic-bicarre-envelope}
The two squares of any induced bicarré have the same center and
different grid envelopes. The bicarré belongs to a unique induced
fifteen-point $KG(6,2)$ envelope. There are exactly $6480$ unlabelled
bicarré images, forming one orbit of the full group of order $51840$.

Let $M$ be its two middle vertices, $O$ its two outer rungs, and
$R$ the two unused triangle directions at its common center.
Extraction gives an equivalence of the ambient marked groupoid with
$\mathsf E_2\times\mathsf E_2\times\mathsf E_2$, by the explicit
induced-torsor inverse below. Thus the ambient stabilizer is $C_2^3$,
whereas the abstract ladder automorphism group is $C_2^2$.
Restriction is projection onto the $M,O$ factors, with pointwise
kernel $\mathfrak S(R)\cong C_2$; this kernel fixes the unique
Kneser envelope pointwise. Restriction from the marked envelope to
the ladder itself is an isomorphism on automorphism groups.
The third factor can instead be taken to be the two halves of the
complementary double-six, with the natural comparison described in
the proof.
\end{theorem}

\begin{proof}
\textbf{Envelopes through the common center.}
We first give the precise intermediate classification needed for a
bicarré.  If $J\subset I$ has size three, let
$W_J=\langle e_j:j\in J\rangle$.  Its three generators are
independent.  For an affine coset $T_0=t+W_J$, set
\begin{equation}\label{eq:cubic-pointed-kneser-envelope}
K(J,T_0)=\{a\}\ \amalg\ \coprod_{j\in J}X_j\ \amalg\ T_0.
\end{equation}
This is an induced $KG(6,2)$.  To give a direct isomorphism,
regard $T_0$ as an abstract three-cube, and put
$p=\sum_{j\in J}e_j$.  Let $A$ be its two-set of bipartition
classes and let $B=T_0/\langle p\rangle$ be its four-set of
antipodal pairs.  Each cube vertex determines one member of
$A\times B$, and this is a bijection: antipodal vertices in a
three-cube have different bipartition colors.  Cube adjacency
becomes inequality in both coordinates.

For $j\in J$, the map $\pi_j$ is constant on antipodal pairs,
since $\ell_j(p)=0$.  Its two fibers on $B$ form a partition
into two pairs.  The three indices give the three distinct pair
partitions of $B$: after quotienting $W_J$ by $p$, their
functionals are the three nonzero functionals of a two-dimensional
binary space.  Send $a$ to the duad $A$ in the six-set $A\amalg B$;
send a cube vertex to its cross-duad in $A\times B$; and send
$x\in X_j$ to the complement in $B$ of the two-element fiber
$\pi_j^{-1}(x)$.  The latter six images are all duads of $B$.
Two cross-duads are disjoint exactly when both coordinates differ.
A cross-duad at $b\in B$ is disjoint from the image of $x$ exactly
when $\pi_j(b)=x$, as required.  The remaining adjacencies also
agree: the two members of each $X_j$ map to complementary duads,
different $X_j$ are not adjacent, and $a$ is adjacent precisely
to their six members.  This proves the claimed induced isomorphism.

Conversely let $K\cong KG(6,2)$ contain $a$.  In its six-set model
write the duad $a$ as a two-set $A$ with complementary four-set
$B$.  The eight nonneighbors of $a$ in $K$ are the cross-duads
$A\times B$, with adjacency inequality in both coordinates.
This is a three-cube in $T$.  Every three-cube in the Cayley graph
\eqref{eq:cubic-clebsch-adjacency} is a coset of some $W_J$: its three edges at a vertex have
three different labels; the square classification forces opposite
edges in each face to have the same label; propagation around
the six faces gives all eight sums of the three labels.  Hence
these eight vertices are some $T_0=t+W_J$.

Each edge of color $j$ in that cube has its ambient triangle
completion in $X_j$.  The completion must also be in $K$, since
an edge in $KG(6,2)$ has its unique third disjoint duad there and
the ambient edge has a unique common neighbor.  Both values of
$X_j$ occur.  Thus all six $X_j$, $j\in J$, lie in $K$, and
cardinality forces \eqref{eq:cubic-pointed-kneser-envelope}.  This proves the classification, not just
its count.  There are $\binom53\cdot2=20$ such envelopes through
$a$.

\textbf{Every attachment and its envelope.}
An induced bicarré is the ladder $P_3\square K_2$, with its two
squares sharing the middle rung.  Take one square, let its center
be $a$, and use the torsor coordinates above.  After translation
and relabeling, write its vertices as
\[
 0,\quad e_i,\quad e_j,\quad e_i+e_j,
\]
with shared rung $\{0,e_i\}$.  If $u$ is the other endpoint of
an edge extending from $0$ into the second square, it must be
adjacent to $0$ and nonadjacent to each of
$e_i,e_j,e_i+e_j$.  The neighbors of $0$ are the five $e_k$ in
$T$ and the five points $\pi_r(0)\in X_r$.

Among the former, exactly $e_k$ with $k\notin\{i,j\}$ satisfy
the required conditions.  None of the latter does: for $r=i$,
$\pi_r(0)$ is adjacent to $e_i$; for $r=j$, it is adjacent to
$e_j$; and for $r\notin\{i,j\}$ it is adjacent to $e_i+e_j$,
because $\ell_r(e_i+e_j)=0$.  Translation by $e_i$ gives the
same calculation at the other shared-rung vertex.  Thus the two
new vertices must be $e_k$ and $e_i+e_l$, with
$k,l\notin\{i,j\}$.  They are adjacent exactly when $k=l$:
for different $k,l$ the three-generator sum $e_i+e_k+e_l$ is
not a generator, since a relation on at most four distinct
generators cannot occur.

It follows that there are exactly three completions at a
specified side of a specified square, and every bicarré is
\begin{equation}\label{eq:cubic-bicarre-coordinate-form}
B=\{t,t+e_i,t+e_j,t+e_i+e_j,t+e_k,t+e_i+e_k\},
 \qquad i,j,k\text{ distinct}.
\end{equation}
Both squares have center $a$.  Their grid envelopes \eqref{eq:cubic-centered-square-grid} are
different.  For if they were the same grid, its center $a$ would
determine both squares, whereas a grid has exactly one square
with a given center.  Equivalently \eqref{eq:cubic-centered-square-grid} uses the distinct incident
triangle pairs $\{i,j\}$ and $\{i,k\}$.

The unique Kneser envelope is
\begin{equation}\label{eq:cubic-bicarre-unique-envelope}
K\bigl(\{i,j,k\},\ t+\langle e_i,e_j,e_k\rangle\bigr).
\end{equation}
Existence follows from \eqref{eq:cubic-pointed-kneser-envelope}.  For uniqueness, any induced Kneser
graph containing a square contains its grid envelope and hence
its center; this also follows directly by taking the four unique
side completions and then their unique triangle completions.
Thus any envelope of \eqref{eq:cubic-bicarre-coordinate-form} contains $a$, and the classification
\eqref{eq:cubic-pointed-kneser-envelope} applies.  The three edge labels $i,j,k$ in \eqref{eq:cubic-bicarre-coordinate-form} force its
three-dimensional direction set.  A vertex of \eqref{eq:cubic-bicarre-coordinate-form} forces its
affine coset.  This proves uniqueness.

Since each square has four sides and each side has three
extensions, while each bicarré has exactly two squares,
\begin{equation}\label{eq:cubic-bicarre-count}
\#\{\text{bicarré images}\}
   =\frac{1080\cdot4\cdot3}{2}
   =6480=\frac{51840}{8}.
\end{equation}

\medskip\noindent\phantomsection\label{cb:opposed}\textbf{The factor of two on scan~135.}
Here is Grothendieck's other count
\citep[scan~135]{GrothCote74}, as read in
\citep[item~1360]{IVPointStudies}. Remove one end \(b\)
of the middle rung \(ab\). What remains is the induced path
\[
             b'\;-\;a'\;-\;a\;-\;a''\;-\;b'' .
\]
Its alternate vertices form the triad \(\{a,b',b''\}\).
The first letter in the list on the sheet resembles \(d\)
\citep[scan~135, doubt~09]{IVK74Orbits}. Claude Opus~5.5 reads \(a\) on sheet~134.
The middle vertex is the one needed here.

Conversely, take any such path. The three common neighbors
of its alternate vertices form the opposed triad, by
\eqref{eq:cubic-triad-neighbor-classes} and transitivity.
Every choice of \(b\) among them restores the ladder.
Indeed \(b\) cannot be \(a'\) or \(a''\), as each of these
misses one endpoint. If \(b\) were adjacent to \(a'\),
their edge would have both \(a\) and \(b'\) as common neighbors.
The same argument excludes adjacency to \(a''\).
Each ladder arises twice, once for each degree-three vertex
removed. The five-point path is a hexagon with one vertex
deleted, so this gives
\[
             \frac{720\cdot6\cdot3}{2}=6480 .
\]

\medskip\noindent\phantomsection\label{cb:closure}\textbf{Closing the triangles.}
In the notation of \eqref{eq:cubic-bicarre-coordinate-form},
the two outer rungs complete to the same point
\(s=\pi_i(t+e_j)=\pi_i(t+e_k)\). The middle rung completes
to the other member \(\pi_i(t)\) of \(X_i\).
This explains the common center on the sheet. Repeatedly
adjoin the third point of each edge. The two squares give
their grids, hence the center and all of \(X_i,X_j,X_k\).
For \(v\) in the affine cube, completing the edge from \(v\)
to \(\pi_h(v)\) gives \(v+e_h\) for \(h=i,j,k\).
Thus the closure fills the cube and is exactly the fifteen-point
envelope, which is itself closed under the operation
\citep[claim~1667 and question~79]{IVPointStudies}.
The same argument works starting from the eight vertices
of a cube. See Corollary~\ref{ivc:cube-center}.

\textbf{The three two-sets and all arrows.}
The abstract ladder has a canonical middle rung $M$ of two
vertices: its endpoints are the two vertices of degree three.
It also has a canonical two-set $O$ of outer rungs.  Its graph
is recovered from these as $M$ times a three-vertex path with
center and outer-set $O$.  Hence its full abstract automorphism
group is $\mathfrak S(M)\times\mathfrak S(O)\cong C_2^2$.

For an ambient bicarré let $a$ be its common center and let
$R$ be the two-set of incident triangle directions unused by
its three edge directions.  Thus in \eqref{eq:cubic-bicarre-coordinate-form},
$R=I\setminus\{i,j,k\}$.  The unused two-set is independent
of the two abstract ladder markings.  It is exactly the extra
datum required to recover the ambient graph.

Here is the inverse object construction.  Given three two-sets
$(M,O,R)$, set $I=\{i\}\amalg O\amalg R$.  Regard $M$ as
the regular $\langle e_i\rangle$-torsor given by its unique
nontrivial involution, and put
\begin{equation}\label{eq:cubic-bicarre-induced-torsor}
T=V_I\mathbin{\times^{\langle e_i\rangle}}M.
\end{equation}
Embed $M$ by $m\mapsto[0,m]$, and take
$M\amalg\coprod_{j\in O}(M+e_j)$ as the marked ladder.
Construction \eqref{eq:cubic-pointed-quotient-reconstruction} supplies its ambient graph.  For an existing
ladder, $[v,m]\mapsto m+v$ identifies \eqref{eq:cubic-bicarre-induced-torsor} with its original
torsor, and recovers all the data.  Bijections of $M,O,R$
induce these constructions on arrows.  Conversely every
ambient isomorphism induces exactly those three bijections.
This proves a fully specified equivalence
\begin{equation}\label{eq:cubic-bicarre-product-groupoid}
\{(S,B):B\text{ an induced bicarré}\}
 \simeq \mathsf E_2\times\mathsf E_2\times\mathsf E_2.
\end{equation}
Equivalently the product $M\times O\times R$ is a torsor for
the fixed group $C_2^3$ with its three coordinate factors;
quotienting by the other two factors recovers each two-set.

To see the restrictions explicitly, choose temporary labels
$i,j,k,l,m$ and an origin in the middle rung in \eqref{eq:cubic-bicarre-coordinate-form}.  The
ambient stabilizer consists precisely of the products of
translation by $e_i$, the coordinate transposition $(j\ k)$,
and the coordinate transposition $(l\ m)$.  All three commute
and have order two.  They respectively flip $M$, exchange $O$,
and exchange $R$.  The first two act faithfully on the abstract
ladder; the last fixes it pointwise.  Hence
\[
 1\longrightarrow\mathfrak S(R)
 \longrightarrow\operatorname{Aut}(S,B)
 \longrightarrow\operatorname{Aut}(B)
 \longrightarrow1
\]
is the product sequence $1\to C_2\to C_2^3\to C_2^2\to1$.
The same last involution fixes the entire envelope \eqref{eq:cubic-bicarre-unique-envelope}, since
it fixes its affine cube and its three incident two-sets.
The envelope is already reconstructed from $(M,O)$ alone by
using its three-dimensional direction space in \eqref{eq:cubic-pointed-kneser-envelope}.  Thus
restriction also gives
\begin{equation}\label{eq:cubic-bicarre-restriction-isomorphisms}
\operatorname{Aut}(S,B)/\mathfrak S(R)
 \xrightarrow{\sim}\operatorname{Aut}(K,B)
 \xrightarrow{\sim}\operatorname{Aut}(B).
\end{equation}
These maps distinguish the order-four abstract symmetry group,
the order-eight ambient stabilizer, and its order-two
pointwise kernel.  Transitivity of the ambient action also
follows directly from \eqref{eq:cubic-bicarre-coordinate-form}, the affine point stabilizer and
transitivity on centers, agreeing with \eqref{eq:cubic-bicarre-count}.

\textbf{Comparing the two third factors.}
Let $D$ be the two-set of halves of the double-six complementary
to the unique Kneser envelope. It is not necessary to identify $D$
with $R$. The exact natural identification is
\begin{equation}\label{eq:cubic-bicarre-third-factor-contraction}
 D\ \cong\ M\wedge R
   =(M\times R)/((m,r)\sim(\bar m,\bar r)).
\end{equation}
For $r\in R$ let $X_r$ be the two points other than the center
on its incident triangle. Both points lie in the complementary
double-six. The unique point $\pi_r(m)\in X_r$ adjacent to
$m\in M$ belongs to one of its halves. Send $(m,r)$ to that
half. Flipping either $m$ or $r$ switches the half; flipping both
preserves it. Thus the map descends to the displayed two-set and
is a bijection.

Here is an explicit verification which also removes any hidden
choice in that assertion. Normalize the center to $E_1$, take
$M=\{Q_1,E_2\}$ and used directions $\{2,3,4\}$, so
$R=\{5,6\}$. The two complementary halves are
\[
 \{E_5,Q_5,L_{16},L_{26},L_{36},L_{46}\},\qquad
 \{E_6,Q_6,L_{15},L_{25},L_{35},L_{45}\}.
\]
The two projections of $Q_1$ are $L_{15},L_{16}$, and those
of $E_2$ are $Q_5,Q_6$. They have exactly the asserted alternating
half pattern. All constructions use only neighborhoods, the unique
envelope and its intrinsic halves, so transport by the proved
transitive ambient action makes the comparison natural. Contracting
again by $M$ gives $R\cong M\wedge D$. Therefore either triple
$(M,O,R)$ or $(M,O,D)$ gives the same marked groupoid with a fully
specified inverse. The $D$ version expresses literally the additional
two-set used to complete the Kneser envelope to its ambient cubic graph.
\end{proof}

\section{The induced ladder obstruction}
\label{sec:cubic-prism-exclusions}

\begin{proposition}[No three-square ladder or longer prism]
\label{prop:cubic-induced-ladder-prism-exclusion}
The twenty-seven-point cubic graph contains no induced
$P_4\square K_2$. Consequently it contains no induced
$C_n\square K_2$ for $n\ge5$, in particular no pentagonal or
hexagonal prism. Induced square prisms do exist: every affine coset
of three distinct directions in a marked-point folded five-cube
is an induced three-cube $Q_3=C_4\square K_2$.
\end{proposition}

\begin{proof}
Suppose an induced $P_4\square K_2$ existed.  Its first three
rungs are a bicarré.  Use \eqref{eq:cubic-bicarre-coordinate-form}, with successive rung positions
$e_j,0,e_k$ and rung direction $e_i$.  The next square and
its predecessor form another bicarré, so their common center
is again $a$.  Applying the attachment calculation at the
end rung $e_k+\langle e_i\rangle$, its new rung must be
\[
 e_k+e_l+\langle e_i\rangle,
 \qquad l\notin\{i,k\}.
\]
If $l=j$, the first and last rungs acquire the extra edges
of difference $e_k$, namely the two corresponding endpoints
are joined.  If $l\notin\{i,j,k\}$, let $m$ be the fifth
index.  The relation on all five generators gives
\[
 e_i+e_j+e_k+e_l=e_m.
\]
Thus the first and last rungs acquire the two crossed extra
edges: $e_j$ is adjacent to $e_i+e_k+e_l$, and
$e_i+e_j$ is adjacent to $e_k+e_l$.  Both cases contradict
the required induced ladder.  These exhaust the possible $l$.

Every induced prism $C_n\square K_2$ with $n\ge5$ would
contain an induced $P_4\square K_2$ on four successive rungs.
In particular the pentagonal and hexagonal prisms asserted
absent by the source are absent.  The square prism does exist:
an affine coset of $\langle e_i,e_j,e_k\rangle$ is an induced
three-cube.  Within this eight-set, a difference of two or
three distinct generators is not a generator, so there are
exactly the three cube directions and no extra edges.  This
argument does not exclude the separately retained triangular
prisms and never deletes an ambient edge to manufacture a
ladder or prism.
\end{proof}

\paragraph{If extra edges are allowed.}\label{cb:prism-cycles}
The qualification in \citep[R74-08]{IVSA04Marks} can be
seen directly. Each pair of rows below gives the two cycles
in cyclic order. Join corresponding columns for the rungs.
\begingroup\setlength{\arraycolsep}{3pt}
\[
 \begin{array}{ccccc}
 E_1 & L_{12} & E_2 & L_{23} & L_{14}\\
 L_{13} & L_{45} & L_{26} & L_{15} & Q_1
 \end{array}
 \qquad
 \begin{array}{cccccc}
 E_1 & L_{12} & E_2 & L_{23} & E_3 & L_{13}\\
 L_{14} & L_{35} & L_{24} & L_{15} & L_{34} & L_{25}
 \end{array}
\]
\endgroup
The line incidence rules give all the indicated edges.
In each case \(E_1\) also meets \(L_{15}\), which belongs
to another column. Thus these are subgraphs only after
discarding extra edges, as the obstruction requires
\citep[scan~136]{GrothCote74}
\citep[claim~1669]{IVPointStudies}.

\subsection*{Finite control and exact source scope}
A program reconstructs the twenty-seven integral vectors and dot-one adjacency from their definitions,
and generates the group by the six simple-root reflections.
No other program is imported.  Its closure has
order $51840$.  It transports the displayed coordinates at
$E_1$ to every one of the twenty-seven points and checks all
sixteen vertices, all neighbor two-sets, all forty centered
squares and all twenty affine three-cubes at each point.
All four-subsets are independently checked for induced cycle
degree sequence, giving $1080$ squares.  Their side
completions reconstruct precisely $120$ grids.

For the bicarré enumeration every six-subset is tested
by \path{author_control_403_404.py} in
\path{code/c8_bicarres_clebsch_independent}.  The
test requires connectedness, triangle-freeness, degree sequence
$(3,3,2,2,2,2)$ and adjacency of the two degree-three vertices.
This characterizes the ladder: delete that latter edge; all
degrees become two.  A disconnection would give two cycles,
each of length at least four, impossible on six vertices.
Thus the result is a six-cycle, and triangle-freeness forces
the deleted chord to join opposite vertices.  The test is
therefore both necessary and sufficient, rather than a
one-sided search filter.  All $6480$ successes have exactly
two squares, equal centers, different grid envelopes and a
unique containing member of the complete thirty-six-envelope
orbit.  Every square-side pair occurs in exactly three of
them.  The orbit of one displayed ladder equals the entire
enumerated collection.  Its ambient setwise stabilizer has
order eight, its pointwise kernel order two, and its
restrictions give all four abstract automorphisms.  Every
member of that kernel fixes its Kneser envelope pointwise.

Finally the program tries every possible pair of new vertices
at both outer rungs of that representative, testing all
required edges and all forbidden edges.  There are no induced
three-square extensions.  The complete orbit check makes
that a global finite certificate, independent of the analytic
obstruction above.  The certificate retains exact vertex
labels, all $6480$ configurations, their centers, grid pairs
and unique Kneser envelopes, together with the stabilizer
permutations.

The retained statements on cote~74 scans~135--136 agree with the
three results above at their induced, unlabelled and origin-free
scopes \cite[scans~135--136]{GrothCote74}. The adjacent path markings
on scan~134 are handled in the earlier section of this chapter.

\chapter{Pinned quadratic models, invariant forms and continuants}
\label{ch:pinned-quadratic-models}
A sequence of reflections carries one point through a frame.
How much of the figure can be recovered from that point, or even
from one of the intervening subspaces? We begin with a fixed
frame. To see the choices left when the flag is forgotten, go to
\S\ref{std:sec-forget}. The quadratic form imposes a further
equation on those choices in Proposition~\ref{qci:prop-intersection}. For
two reflections preserving a smooth conic, see
Theorem~\ref{qci:dihedral-pair}. Its proof compares the
flags of the plane with the isomorphisms of the conic.
\section{Pinned rank-one operators and their full-basis model}
\label{pin:sec-pinned-models}

The manuscript gives a normalized coordinate system for a chain of
pseudo-reflections and later supplies a full-basis criterion. We use
rank-one operators with their maps specified, over every commutative
ring. Grothendieck's coordinate and basis arguments are the source of
this construction \cite{GrothCote72}. Theorems 68.4 and 68.5 of the compilation give the full-basis criterion and rigid normalized
classification, including the unit condition on the diagonal parameters
\cite[Theorems 68.4--68.5, p.~348]{Hua2026}. The following proof prints
the entire groupoid correspondence, its inverse matrices and its scalar
extension maps. 

Fix $n\ge0$. A \emph{pinned full-basis object} over $R$ consists of
\[
 (E,s_0,\tau_0,\ldots,\tau_n)
\]
with $E$ free of rank $n+2$ and $\tau_i\in\operatorname{Aut}_R(E)$.
For each $i$, the image of $\tau_i-I$ must be contained in a locally
direct rank-one submodule of $E$. The remaining conditions are
\begin{align}
 \tau_i\tau_j&=\tau_j\tau_i&&(|i-j|>1),\\
 \tau_js_0&=s_0&&(j>0),\\
 s_{i+1}&=\tau_i s_i&&(0\le i\le n),
 \label{pin:eq-object}
\end{align}
and $(s_0,\ldots,s_{n+1})$ must be a complete basis of $E$.
An arrow is an $R$-linear isomorphism carrying the distinguished vector
to the distinguished vector and intertwining every operator.
There is no adjacent Coxeter-order relation in this definition.

\begin{theorem}[The rigid pinned model]
\label{pin:thm-rigid-model}
Put $a_i=s_{i+1}-s_i$ and $a_{-1}=s_0$. Every pinned full-basis object
has the canonical basis $(s_0,a_0,\ldots,a_n)$ and unique functionals
$\phi_i:E\to R$ with
\[
 \tau_i=I+a_i\phi_i.
\]
There are unique $\lambda_i\in R^\times$ and $\beta_i\in R$ such that
\begin{align}
 \phi_i(a_{i-1})&=1,&
 \phi_i(a_i)&=\lambda_i-1,\\
 \phi_i(a_{i+1})&=\beta_i&&(i<n),
 \label{pin:eq-normalized-pairings}
\end{align}
and every other pairing with this canonical basis is zero.
Conversely these formulas on $R^{n+2}$ construct every pinned
full-basis object. The groupoid is equivalent to the discrete groupoid
\[
 (R^\times)^{n+1}\times R^n.
\]
The isomorphism from a coordinate model to an object with its parameters
is unique as a marked isomorphism. The actual operator inverse and
determinant are
\begin{equation}
 \tau_i^{-1}=I-\lambda_i^{-1}a_i\phi_i,
 \qquad \det\tau_i=\lambda_i.
 \label{pin:eq-operator-inverse}
\end{equation}
The parameter functor is represented by
\[
 \operatorname{Spec}\mathbb Z[
 \lambda_0^{\pm1},\ldots,\lambda_n^{\pm1},
 \beta_0,\ldots,\beta_{n-1}].
\]
All correspondences and inverse maps commute with arbitrary scalar
extension. They also give the same classification on schemes for the
objects equipped with the displayed complete global basis.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{pin:proof-rigid-model}
The difference vectors give a basis without a division. The two exact
coordinate maps are
\begin{align}
 s_j&=s_0+\sum_{k<j}a_k,\\
 \sum_{j=0}^{n+1}c_js_j
   &=\Bigl(\sum_{j=0}^{n+1}c_j\Bigr)s_0
     +\sum_{i=0}^n\Bigl(\sum_{j=i+1}^{n+1}c_j\Bigr)a_i.
 \label{pin:eq-basis-transition}
\end{align}
Their inverse sends coordinates $(r,t_0,\ldots,t_n)$ in the second
basis to
\[
 c_0=r-t_0,\quad c_j=t_{j-1}-t_j\ (1\le j\le n),
 \quad c_{n+1}=t_n.
\]
The telescoping sums prove both inverse identities, including $n=0$.

Let $L_i$ be a locally direct line containing
$\operatorname{im}(\tau_i-I)$. The vector
$a_i=(\tau_i-I)s_i$ is unimodular in $E$, because it is a member of
the basis just proved. On a chart with a basis $v$ of $L_i$, write
$a_i=t v$. A coordinate functional on $E$ taking value $1$ at $a_i$
gives $1=t\ell(v)$, so $t$ is a unit. Thus $a_i$ trivializes $L_i$
on that chart and hence globally. In particular
\[
 \operatorname{im}(\tau_i-I)=Ra_i.
\]
The inverse of $R\to Ra_i$, $r\mapsto ra_i$, is the $a_i$-coordinate
functional. Composing it with $\tau_i-I$ gives the unique $\phi_i$.
Evaluation at $s_i$ gives $\phi_i(s_i)=1$.

For $i>0$ the condition $\tau_i s_0=s_0$ gives $\phi_i(s_0)=0$.
More generally, if $0\le j<i$, all the operators in
$s_j=\tau_{j-1}\cdots\tau_0s_0$ have index at most $i-2$.
They commute with $\tau_i$, which fixes $s_0$. Therefore
$\phi_i(s_j)=0$. Taking differences proves
$\phi_i(a_j)=0$ for $j\le i-2$. The equality
$s_i=s_{i-1}+a_{i-1}$ now gives
$\phi_i(a_{i-1})=1$. At $i=0$, the same normalized equality is
$\phi_0(s_0)=1$.

For any $|i-j|>1$, expand the commutation relation:
\[
 a_i\phi_i(a_j)\phi_j
       =a_j\phi_j(a_i)\phi_i
       \quad\hbox{as maps }E\to E.
\]
Taking the $a_i$ coordinate gives
$\phi_i(a_j)\phi_j=0$. Evaluating at $s_j$, where
$\phi_j(s_j)=1$, proves $\phi_i(a_j)=0$. The $a_j$ coordinate and
$s_i$ give the other zero pairing. The only remaining values of
$\phi_i$ are its own and its next basis coordinate. Define
$\lambda_i=1+\phi_i(a_i)$ and, for $i<n$,
$\beta_i=\phi_i(a_{i+1})$. This proves every entry in
\eqref{pin:eq-normalized-pairings}.

In the canonical basis, $I+a_i\phi_i$ changes only the row of $a_i$.
In the determinant expansion, every other row forces its diagonal
column, so the determinant is the remaining entry
$1+\phi_i(a_i)=\lambda_i$. Since $\tau_i$ is invertible, that
scalar is a unit. With $A_i=a_i\phi_i$, the identity
$A_i^2=(\lambda_i-1)A_i$ gives
\[
 (I+A_i)(I-\lambda_i^{-1}A_i)
  =I+\bigl(1-\lambda_i^{-1}
              -\lambda_i^{-1}(\lambda_i-1)\bigr)A_i=I.
\]
The factors also commute, so the reverse composite is $I$. This
proves both inverse identities in \eqref{pin:eq-operator-inverse}.

Conversely take arbitrary parameters with the stated units and put
$E=Rs_0\oplus\bigoplus_iRa_i$. Define $\phi_i$ by the displayed
basis entries and $\tau_i=I+a_i\phi_i$. The same inverse calculation
makes each $\tau_i$ an automorphism. Its image difference is exactly
$Ra_i$, since $\phi_i(a_{i-1})=1$. Thus the line condition holds.
The zero far pairings make the two rank-one cross products vanish,
which proves every required commutation. The conditions on $s_0$
hold directly. Induction now gives
\[
 s_i=s_0+\sum_{j<i}a_j:
\]
the functional $\phi_i$ takes value $1$ on this sum and hence
$\tau_i s_i=s_i+a_i$. Equation \eqref{pin:eq-basis-transition} proves
that these vectors form a complete basis. Thus every parameter tuple
has produced an object, with no added relations.

Let $F:E\to E'$ be a marked arrow. Its compatibility with the recursion
gives $F(s_j)=s_j'$ and then $F(a_i)=a_i'$. It must therefore be the
unique basis map. Its inverse is the reverse basis map, or explicitly
\eqref{pin:eq-basis-transition} in the two bases. Evaluating
$F\tau_i=\tau_i'F$ on $a_i$ and $a_{i+1}$ gives respectively
$\lambda_i=\lambda_i'$ and $\beta_i=\beta_i'$. Conversely equality
of these parameters makes that basis map intertwine the operators on
every basis vector. This proves existence and uniqueness of the arrow.

The parameter functor sends an object to the recovered scalars and an
arrow to their identity. The inverse functor takes the standard basis
model just constructed and its identity arrow. On a parameter tuple,
extraction returns exactly the same tuple. On an object, the map from
its standard model to $E$ sends the displayed basis vectors to the
canonical vectors. Its inverse is their coefficient map. Both commute
with any marked arrow, since that arrow preserves precisely those
vectors. These are the two natural inverse comparisons of groupoids.
A homomorphism from the displayed Laurent polynomial ring to $R$ is
uniquely evaluation at the tuple, and its inverse recovers the images
of the generators. This supplies both maps of the represented parameter
functor.

For $R\to S$, the map from the standard model over $S$ to the scalar
extension of the standard model over $R$ sends a basis vector $e$ to
$1\otimes e$. Its inverse sends
$\sum_k s_k\otimes\sum_j r_{kj}e_j$ to
$\sum_j(\sum_k s_k\overline r_{kj})e_j$. Tensor balancing proves
well-definedness, and evaluation on pure tensors and on the basis proves
both inverse identities. A functional extends by
$\phi_{i,S}(s\otimes x)=s\,\overline{\phi_i(x)}$; the basis values
show that this is exactly the functional of the new parameter tuple.
The inverse operators, all marked arrows and the two natural comparisons
therefore extend by the same formulas. No flatness is required.
On a scheme, the basis map from $\mathcal O^{n+2}$ to $E$ and its
coefficient inverse are local inverses on every basis chart, hence
are global inverses. The parameters are global functions, the units
are global units, and these formulas prove the same scheme statement.

For the zero ring, all modules and all indicated maps have their unique
values; its unit is its zero element, and the parameter functor has its
single tuple. The formulas and inverse identities still hold. They
assert no nonidentity automorphism there.
\end{proof}

\paragraph{The exact rescaling of a displayed rank-one factorization.}
Suppose an object is written $\tau_i=I+v_i\psi_i$. Its orbit difference
is $a_i=t_i v_i$, where $t_i=\psi_i(s_i)$. A basis coordinate taking
$a_i$ to $1$ gives $1=t_i\ell_i(v_i)$, so $t_i$ is a unit. Thus
\begin{equation}
 a_i=t_i v_i,\qquad \phi_i=t_i^{-1}\psi_i,
 \qquad
 v_i=t_i^{-1}a_i,\qquad\psi_i=t_i\phi_i.
 \label{pin:eq-factorization-rescaling}
\end{equation}
The two pairs of maps are inverse and preserve the operator. With the
far zero pairings and $\psi_j(s_0)=0$ for $j>0$, substitution into the
orbit recursion gives
\[
 t_0=\psi_0(s_0),\qquad
 t_i=t_{i-1}\psi_i(v_{i-1})
     =\psi_0(s_0)\prod_{j=1}^i\psi_j(v_{j-1})=: \nu_i.
\]
Every earlier $v_j$ is killed by $\psi_i$ when $j<i-1$, which verifies
this recurrence term by term. The diagonal and neighbor parameters are
\[
 \lambda_i=1+\psi_i(v_i),\qquad
 \beta_i=\frac{t_{i+1}}{t_i}\psi_i(v_{i+1})\quad(i<n).
\]
The chain parameter called $\lambda_i$ on scan~97 is this
$\nu_i$; after the displayed rescaling it is $1$. The diagonal
$\lambda_i$ of the earlier coordinate system is the first scalar in
the last display. Equations \eqref{pin:eq-factorization-rescaling}
give the exact translation between those source conventions. The
full-basis hypothesis has been retained throughout.

\paragraph{From the affine frame to these parameters.}
The hyperplane \(C=\sum_{i=0}^n Ra_i\) is invariant.
Write \(\pi\) for the \(s_0\)-coordinate in the difference basis.
In the orbit basis \((s_j)\) it is the sum of the coordinates, as
on cote~72, scan~92 \citep{GrothCote72}. Thus \(\pi=1\)
is an affine chart with frame \((s_j)\). Its first operator is
translation by \(a_0\) when \(\lambda_0=1,\ \beta_0=0\)
(omit \(\beta_0\) for \(n=0\)). It induces the identity on \(C\)
in that case, though its displacement on the full module still
has image \(Ra_0\). This explains the caution on scan~3.
The restriction of \(\phi_0\) to \(C\) is onto precisely when
\((\lambda_0-1,\beta_0)=R\), as on scan~16.

The coefficients of \(\phi_i\) on the orbit vectors are
\begin{equation}\label{pin:eq-frame-comparison}
 \phi_i(s_j)=
 \begin{cases}
 0&j<i,\\
 1&j=i,\\
 \lambda_i&j=i+1,\\
 \lambda_i+\beta_i&j\geq i+2 .
 \end{cases}
\end{equation}
Sum the differences. Formula~\eqref{rf:eq-mirror-dictionary}
gives the conversion from the two affine coordinates on cote~70.
With the tail \(1+\alpha_i\) of
cote~72, scan~94, this gives
\(\beta_i=1+\alpha_i-\lambda_i\) for \(i<n\).
Proposition~\ref{mf:prop-coordinate} derives the same identity in
the dual basis and identifies its entry in the adjacent product.
For \(\lambda_i=-1\) throughout, put \(m=n+1,\ e_j=s_j\).
Then \(h_i=\phi_i\) in \eqref{rf:eq-ring-normal-form},
with \(\alpha_i=\beta_i-2\) for \(i<n\). Conversely
\(\beta_i=\alpha_i+2\) recovers each adjacent coefficient.
In fact involutivity forces \(\lambda_i=-1\),
since \(\tau_i^2-I=(1+\lambda_i)a_i\phi_i\) and
\(\phi_i(a_{i-1})=1\). This also works in characteristic two.
The extra order equations of Proposition~\ref{rf:prop-ring-pinned}
therefore read \(F_{p_{i+1}}(\beta_i-2)=0\).
Theorem~\ref{op:thm-chain} treats the corresponding order
relations for arbitrary diagonal units.

\section{Flags and the two excluded sections of each pencil}
\label{pin:sec-flag-pencils}

The later manuscript reconstructs a flag through a pencil with two
excluded sections \cite{GrothCote72}.
Keep the marked model and the basis of
Theorem~\ref{pin:thm-rigid-model}. Define
\[
 \begin{gathered}
 H_i=\ker\phi_i,\qquad C=\bigoplus_{j=0}^n Ra_j,\\
 Y_{i-1}=\bigoplus_{j<i}Ra_j\quad(0\leq i\leq n+1),\\
 Z_{i+1}=\bigcap_{j>i}H_j\quad(0\leq i\leq n).
 \end{gathered}
\]
Thus $Y_{-1}=0$, $Z_{n+1}=E$, and $Z_1=\bigcap_{j\geq1}H_j$.
All sums and intersections here are submodules of this specified $E$.

\begin{theorem}[Flags in a normalized marked realization]
\label{pin:thm-flag-pencils}
There is a unique $d\in C\cap Z_1$ whose $a_n$-coefficient is $1$.
Put
\[
 \kappa=\phi_0(d),\qquad c=d-\kappa s_0,
 \qquad D=Y_{n-1}\oplus Rc.
\]
These modules have the explicit decompositions
\begin{equation}
 Z_1=Rs_0\oplus Rd,\qquad
 \bigcap_{j=0}^n H_j=Rc,\qquad
 Z_{i+1}=Y_{i-1}\oplus Z_1.
 \label{pin:eq-kernel-decompositions}
\end{equation}
For every $R$-algebra $S$, the complete locally direct flags
$F_0\subset\cdots\subset F_{n+1}=E_S$, with $F_i$ of rank $i+1$,
satisfying
\begin{equation}
 \tau_j F_i=F_i\quad(j\ne i),\qquad
 \tau_iF_i\ne F_i\text{ on every geometric fiber}\quad(0\leq i\leq n)
 \label{pin:eq-admissible-flags}
\end{equation}
are in natural bijection with
\[
 \{z\in S:1+\kappa z\in S^\times\}.
\]
The forward formula, including $i=n+1$, is
\begin{equation}
 F_i(z)=Y_{i-1,S}\oplus S(s_0+zd).
 \label{pin:eq-flag-parameter}
\end{equation}
Its inverse normalizes the generator of $F_0$ to have $s_0$-coefficient
$1$ and takes its $d$-coefficient. The representing scheme is
$\operatorname{Spec}R[z,(1+\kappa z)^{-1}]$.

For each $0\leq i\leq n$, subbundles $F$ of rank $i+1$ with
$Y_{i-1,S}\subset F\subset Z_{i+1,S}$ form the projective line of
line subbundles of $Z_{i+1,S}/Y_{i-1,S}$, with quotient basis $(s_0,d)$.
The two excluded sections are, with these precise labels,
\begin{equation}
 Y_{i-1}+Rc=Z_{i+1}\cap D,\qquad
 Y_{i-1}+Rd=Z_{i+1}\cap C.
 \label{pin:eq-two-sections}
\end{equation}
Their equations in homogeneous coordinates $[a:b]$ are respectively
$a+\kappa b=0$ and $a=0$. Each is an effective Cartier section;
they are allowed to coincide. Their common complement is exactly the
parameter scheme above. For $0\leq j\leq n$, the member $F_j(z)$ determines the flag by
\begin{equation}
 F_i(z)=F_j(z)\cap Z_{i+1,S}\quad(i<j),\qquad
 F_i(z)=F_j(z)+Y_{i-1,S}\quad(i>j).
 \label{pin:eq-recover-flag}
\end{equation}
All these identifications, their inverse maps, and their displayed
intersections commute with arbitrary scalar extension and with marked
isomorphisms from Theorem~\ref{pin:thm-rigid-model}.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection\label{pin:proof-flag-pencils}
Set $d_n=1$, $d_{n+1}=0$, and determine the remaining coefficients by
\begin{equation}
 d_{j-1}=-(\lambda_j-1)d_j-\beta_jd_{j+1}
 \quad(j=n,n-1,\ldots,1),
 \qquad d=\sum_{j=0}^n d_ja_j,
 \label{pin:eq-d-recurrence}
\end{equation}
where the term $\beta_nd_{n+1}$ means zero. For $n=0$, this says
simply $d=a_0$. The coefficient of $a_{j-1}$ in $\phi_j$ is $1$;
therefore these descending equations give exactly
$\phi_j(d)=0$ for every $j>0$, and prove both existence and uniqueness.
Each $H_j$ is itself a direct summand: $\phi_j(a_{j-1})=1$, with
$a_{-1}=s_0$, and the maps
\[
 x\longmapsto\bigl(x-\phi_j(x)a_{j-1},\phi_j(x)\bigr),\qquad
 (h,r)\longmapsto h+ra_{j-1}
\]
are inverse isomorphisms $E\simeq H_j\oplus R$.

Write $x=x_{-1}s_0+\sum_{j=0}^n x_ja_j$. The equations
$\phi_j(x)=0$ for $j>i$ determine its coefficients of indices
$i,\ldots,n$ from $x_n$ by the same descending recurrence. Consequently
\begin{equation}
 x=\sum_{j<i}(x_j-x_nd_j)a_j+x_{-1}s_0+x_nd
 \quad\text{for }x\in Z_{i+1}.
 \label{pin:eq-Z-projections}
\end{equation}
The reverse map takes $(y,r,t)$ to $y+rs_0+td$.
The coordinates of indices below $i$, the $s_0$-coordinate, and the
$a_n$-coordinate verify both inverse identities. In particular these
are isomorphisms over the ring, without a field reduction or division.
For $i=0$ the first sum is empty, giving the first decomposition in
\eqref{pin:eq-kernel-decompositions}. On $Z_1$ one has
$\phi_0(rs_0+td)=r+\kappa t$. Its kernel is precisely $Rc$;
the inverse $Rc\to R$ is the $a_n$-coordinate. This proves the
second decomposition too.

The coefficient maps
\[
 \eta_C(x)=x_{-1},\qquad \eta_D(x)=x_{-1}+\kappa x_n
\]
have kernels $C$ and $D$ respectively. For the latter assertion the
exact decomposition is
\[
 x=(x_{-1}+\kappa x_n)s_0
       +\sum_{j<n}(x_j-x_nd_j)a_j+x_nc.
\]
It also proves that $D$ is a hyperplane direct summand, with the indicated
basis and quotient map. Applying the two maps to
$y+rs_0+td$ in \eqref{pin:eq-Z-projections} gives $r$ and
$r+\kappa t$. This proves both equalities in
\eqref{pin:eq-two-sections}, including their labels and inverse
coordinate identifications.

Fix $z\in S$ and put $r=1+\kappa z\in S^\times$ and $v=s_0+zd$.
Then $\phi_j(v)=0$ for $j>0$ and $\phi_0(v)=r$. The orbit vectors are
\begin{equation}
 v_i=v+r\sum_{k<i}a_k\quad(0\leq i\leq n+1),
 \qquad \tau_i(v_i)=v_{i+1}.
 \label{pin:eq-new-orbit}
\end{equation}
For the second identity only $a_{i-1}$ contributes $1$ to $\phi_i$
when $i>0$; for $i=0$ it is the already computed value $r$.
The family $(v,ra_0,\ldots,ra_n)$ is a basis. Explicitly, the vector
$x=x_{-1}s_0+\sum x_ja_j$ has coefficients
\[
 x=x_{-1}v+\sum_{j=0}^n
     r^{-1}(x_j-x_{-1}zd_j)(ra_j).
\]
This is the inverse to the basis map. Passing from this difference
basis to $(v_0,\ldots,v_{n+1})$ uses the telescoping inverse
\eqref{pin:eq-basis-transition}, so the latter is also a complete basis.
Its prefixes are exactly \eqref{pin:eq-flag-parameter}.

If $j>i$, then $\phi_j$ kills $v$ and every generator of $Y_{i-1}$,
so $\tau_j$ fixes $F_i$ pointwise. If $j<i$, the difference
$\tau_j-I$ takes $F_i$ into $Sa_j\subset Y_{i-1}$, and its inverse
from \eqref{pin:eq-operator-inverse} has the same property; hence
$\tau_jF_i=F_i$. Finally $v_i\in F_i$ but
$\tau_i(v_i)=v_i+ra_i$ lies outside $F_i$ on each geometric fiber,
since the displayed orbit vectors form a basis and $r$ is a unit.
This proves every condition in \eqref{pin:eq-admissible-flags}.

Conversely take a flag satisfying those conditions. Locally choose a
generator $v_0$ of $F_0$ and recursively put $v_{i+1}=\tau_i(v_i)$.
Every $v_i$ lies in $F_i$: the operator $\tau_{i-1}$ preserves $F_i$,
as its index differs from $i$. On a geometric fiber, induction proves
that $v_0,\ldots,v_i$ is a basis of $F_i$. Indeed, if $v_{i+1}$
belonged to $F_i$, the operator $\tau_i$ would take
$F_{i-1}+\langle v_i\rangle=F_i$ into $F_i$, since it preserves
$F_{i-1}$. Invertibility and equality of dimensions would give
$\tau_iF_i=F_i$, contradicting the hypothesis. Thus $v_{i+1}$
adds the required independent vector. At the final step these vectors
form a basis of the whole fiber. The determinant of the local basis
map is therefore in no maximal ideal; it is a unit. The same argument
for each prefix, or its quotient coordinates in this complete basis,
shows $F_i=\sum_{j\leq i}Sv_j$ over the ring itself.

Let $b_i=v_{i+1}-v_i=t_i a_i$. This expression exists because
$\operatorname{im}(\tau_i-I)=Sa_i$, as proved in
Theorem~\ref{pin:thm-rigid-model}. The change from $(v_j)$ to
$(v_0,b_0,\ldots,b_n)$ is triangular with unit determinant, so it is a
basis. In the fixed basis $(s_0,a_0,\ldots,a_n)$ its determinant is
\[
 \eta_C(v_0)\prod_{i=0}^n t_i.
\]
A product is a unit in a commutative ring only when every factor is a
unit, as the inverse of one factor is the product of the other factors
and an inverse of the product. Hence all $t_i$ and $\eta_C(v_0)$ are
units. For $j>0$, stability of $F_0$ gives
$(\tau_j-I)v_0\in F_0\cap Sa_j=0$; the intersection is zero because
$(v_0,b_0,\ldots,b_n)$ is a basis and $t_j$ is a unit. Thus
$v_0\in Z_{1,S}$.

The map $\eta_C:F_0\to S$ is consequently an isomorphism: on any
local generator it is multiplication by a unit. Its local inverses
agree, since they are inverses of the same map. Therefore the normalized
vector $v=(\eta_C|_{F_0})^{-1}(1)$ is a globally defined section,
independent of the original choice of $v_0$. Formula
\eqref{pin:eq-Z-projections} gives a unique $z\in S$ with
$v=s_0+zd$. The coefficient of $a_0$ in $(\tau_0-I)v$ is
$1+\kappa z$ and is a unit, since it is $t_0/\eta_C(v_0)$.
The already established orbit recursion and its prefixes recover
exactly \eqref{pin:eq-flag-parameter}. Extraction after construction
returns the same normalized vector and then the same $z$; construction
after extraction returns all the original prefixes. These are both
inverse identities on flags, including flags over rings with nilpotents.
They also give the representing functor: a map from
$R[z,(1+\kappa z)^{-1}]$ is evaluation at $z$ and the inverse of
$1+\kappa z$, and these two values are uniquely recovered from the flag.

For completeness, the pencil description is a functorial statement on
line subbundles, without an assumption of a global chosen generator.
The quotient map $Z_{i+1}\to Z_{i+1}/Y_{i-1}$ takes $F$ to
$\ell=F/Y_{i-1}$. Its inverse takes a line subbundle $\ell$ to its
inverse image. Under \eqref{pin:eq-Z-projections}, the quotient is
$Z_1$ and its inverse identification sends $[x]$ to
$x_{-1}s_0+x_nd$. Thus the inverse-image submodule is
$Y_{i-1}\oplus\ell$ in this splitting. Quotienting that submodule
returns $\ell$, and taking the inverse image of $F/Y_{i-1}$ returns
$F$. These verify both inverse maps and the locally direct conditions.
In coordinates $(s_0,d)$ the two line sections are generated by
$(-\kappa,1)$ and $(0,1)$, yielding the asserted equations.
Both lie in the chart where $b$ is a unit, with affine coordinate $a/b$;
their ideals there are $(a/b+\kappa)$ and $(a/b)$. A monic linear
polynomial is a nonzerodivisor over every coefficient ring, by comparing
the highest nonzero coefficient of a polynomial. These are effective
Cartier sections, including when $\kappa=0$ and the sections coincide.

Off the section $a=0$, the projection of the tautological line onto its
$a$-coordinate is an isomorphism. Its inverse at $1$ gives the unique
vector $(1,z)$. Avoiding the other section is exactly invertibility of
$1+\kappa z$. The two chart maps are therefore the same parameter and
normalization maps already proved. If $i<j$, the direct coordinates in
\eqref{pin:eq-Z-projections} give
$Y_{j-1}\cap Z_{i+1}=Y_{i-1}$, and $Sv\subset Z_1$; hence
$F_j\cap Z_{i+1}=Y_{i-1}\oplus Sv=F_i$. If $i>j$, adding
$Y_{i-1}$ to $Y_{j-1}\oplus Sv$ gives $F_i$ directly. This proves
\eqref{pin:eq-recover-flag} with its actual inclusion and quotient maps.

Every coefficient of $d$, $c$, the decompositions, and the inverse
maps is a polynomial in the given parameters, except for the explicitly
specified inverses of units. Their scalar extensions are given by the
pure-tensor basis maps in Theorem~\ref{pin:thm-rigid-model}. In
particular \eqref{pin:eq-Z-projections} gives an inverse after every
base change, proving the asserted compatibility for these kernels and
intersections without a general exactness claim for tensor product.
The unit condition on $r$ is preserved under every scalar extension.
The normalized-vector inverse commutes with it because both inverse
maps are those of the same extended coefficient isomorphism. On a
scheme these local equations and inverse maps agree on overlaps and
therefore glue. A marked isomorphism preserves $s_0,a_i,\phi_i$ and all
parameters; applying it to the recurrence preserves $d,c,\kappa$ and
then every displayed submodule. The maps on flags and on pencils are
its restriction and quotient maps, with inverses induced by its inverse;
these commute with the parameter maps. Over the zero ring or empty
scheme all the modules and flags in question are unique and the
formulas retain their unique values. The proof uses no geometric point
there to assert a nonidentity operator.
\end{proof}

\paragraph{A coordinate witness for the two section labels.}
For $n=1$, over $\mathbf Q$, take
$\lambda_0=\lambda_1=2$ and $\beta_0=0$. Then
\[
 d=-a_0+a_1,\qquad \kappa=-1,\qquad
 c=s_0-a_0+a_1.
\]
The coefficient of $s_0$ is $1$ in $c$, so $c\notin C$. The quotient
functional of $D$ gives $\eta_D(d)=-1$, so $d\notin D$.
Thus the two submodules in \eqref{pin:eq-two-sections} cannot be
interchanged. At $z=1$, the normalized vector is $c$ and
$\phi_0(c)=0$, so $\tau_0$ fixes its line; this is precisely the
excluded value $1+\kappa z=0$. The other excluded section is the line
$Rd$, for which the $s_0$-coefficient is zero. These computations keep
the source's two labels tied to their explicit submodule maps.

\subsection{The reverse sequence of hyperplanes}
\label{pin:sec-reverse}

One can test the flag from either end. Grothendieck gives
both tests on cote~72, scans~85--86 and~88
\citep{GrothCote72}. Here is the dual recursion, including
the indices at the two ends. For a flag satisfying
\eqref{pin:eq-admissible-flags} write
\[
 S_n=F_n,\qquad S_{i-1}=\tau_i S_i\quad(i=n,\ldots,0).
\]
Thus the first two new hyperplanes, when \(n\geq1\), are
\(S_{n-1}=\tau_n S_n\) and
\(S_{n-2}=\tau_{n-1} S_{n-1}\).
This is the indexing needed in place of the repeated subscript
on scan~88. We leave the overwritten subscripts on scan~86
undecided.

Take the orbit basis \(v_j\) of \eqref{pin:eq-new-orbit}
and let \(\ell_n\) be its last dual vector. Set
\(\ell_{i-1}=\ell_i\circ\tau_i^{-1}\), so
\(S_i=\ker\ell_i\). Then
\begin{equation}\label{pin:eq-reverse}
 \ell_i(F_i)=0,\qquad
 \ell_{i-1}(v_i)=-\lambda_i^{-1}\ell_i(v_{i+1}),
 \qquad
 \bigcap_{j=i}^n S_j=F_i .
\end{equation}
The recursion for values holds down to \(i=0\),
and the intersection formula down to \(i=-1\), with
\(F_{-1}=0\). Indeed \(\tau_i\) preserves \(F_{i-1}\), and
\[
 \tau_i^{-1}v_i=v_i-\lambda_i^{-1}(v_{i+1}-v_i)
\]
by \eqref{pin:eq-operator-inverse}. This proves the first
two identities by descending induction. In the pairing matrix
with rows \(\ell_{-1},\ldots,\ell_n\) and columns
\(v_0,\ldots,v_{n+1}\) the entries below the diagonal
are zero and the diagonal entries are units. The last rows
thus cut out precisely the stated prefixes. This proves the
intersection formula after every base change. In particular
the corresponding projective hyperplanes have empty common
intersection.

Conversely, if a member \(F_i\) is fixed also by \(\tau_i\),
it is fixed by all the generators. The entire orbit of the
first line then lies in \(F_i\), and every translate of
\(F_n\) contains \(F_i\). Thus on a field fiber either spanning by
the point orbit or empty intersection of the hyperplane orbit
forces the motion of every member. This argument uses the
relations \(\tau_j F_i=F_i\) for \(j\ne i\).
It also works fiber by fiber.

\paragraph{From a flag to the faces.}
There is a point to check in interpreting the two conditions
on intermediate faces on scans~85 and~88. Suppose the figure is
a regular abstract polytope of rank \(n+1\), with automorphism
group \(G\). Use the diamond condition and strong flag connectivity
as in \citet[\S2, pp.~3--4, and Lemmas~3.1--3.2, p.~5]{Schulte2017}.
A base flag \(r\) determines the involution \(g_i\) taking it
to its \(i\)-neighbor. Indeed the action on flags is simply transitive
by Lemma~\ref{rf:lem-poly-rigidity}. Switching rank \(i\) at
\(g r\) gives \(g g_i r\). Thus the \(g_i\) generate \(G\), and
the stabilizer of the \(i\)-face is generated by the \(g_j\) with
\(j\ne i\), since flags through that face are joined by switches
preserving it. Switches in nonconsecutive ranks commute, since the
two bounding faces of either switch are unchanged by the other.

Given an action of \(G\) with \(g_i\) acting by \([\tau_i]\),
assign to the \(i\)-face of \(g r\) the translate \(gF_i\).
The stabilizer calculation makes this independent of the flag used.
Incident faces lie in a common flag, so the assignment respects
incidence. On each geometric fiber the following are equivalent:
every rank has nonconstant image, each \(\tau_i\) moves \(F_i\),
and between any two faces two ranks apart the two intermediate
faces have distinct images. Indeed constancy at rank \(i\) means
exactly that its last remaining generator \(g_i\) fixes \(F_i\).
For a given interval extend its ends to a flag and switch the
middle rank. The images are translates of \(F_i,\tau_iF_i\).
Here one includes the least and greatest faces. The diamond
condition is what makes separation of one pair in an interval
equivalent to separation of all pairs there.

Together with the forward induction in
Theorem~\ref{pin:thm-flag-pencils} and \eqref{pin:eq-reverse},
this proves the two orbit tests in this setting. The final
contradiction on scan~86 already proves the forward induction.
The group acting in the realization on scan~85 is \(G\),
the domain of its map~(2). Changing \(r\) to \(g r\) conjugates
the generators and carries every pencil by \(g\). These tests
concern neighboring faces. For the further requirement that the
assignment reflect the whole order, compare the minors of
Proposition~\ref{rf:prop-ring-faithful-open}.
\subsection{Source readings and comparisons}
\subsubsection*{The full-basis model and its two scalar conventions}
\label{pin:sf-rigid-model}
Grothendieck's cote~72 gives the parameter count in the margin of physical
page~14, the normalized pairings on~16, and later linear criteria and
coordinate calculations on~92--93 and~97--100. Page~103 strengthens the
basis requirement. The selected statement retains a complete basis;
its operators have the displayed rank-one factorizations and only the
specified distant commutations \cite{GrothCote72}.

Theorems~68.4--68.5 of the compilation give the basis criterion and normalized classification used here \cite[p.~348]{Hua2026}.
Theorem~\ref{pin:thm-rigid-model} prints the maps, inverse arrows and
scalar extensions in full.

The $2n+1$ entries on scan~14 are subject to invertibility
of each $\lambda_i$. The determinant in
\eqref{pin:eq-operator-inverse} gives exactly this restriction.
The common tail in scan~92 is $\lambda_i+\beta_i$ in
\eqref{pin:eq-frame-comparison}. Its identification with
$1+\alpha_i$ in the involutory case does not require a choice
between the letters in the margin.

The symbol called $\lambda_i$ in the chain product on scan~97 has
the value $\nu_i=\psi_0(s_0)\prod_{j=1}^i\psi_j(v_{j-1})$ in the
notation of \eqref{pin:eq-factorization-rescaling}. Its normalized
value is $1$. The diagonal parameter is instead
$1+\psi_i(v_i)$, as in the earlier matrix convention. The unit
$t_i=\psi_i(s_i)$ and the two inverse rescalings in that equation
prove the exact comparison; they do not identify the two scalar values.

The displayed prefix on scan~97, formula~14, stops at $s_{i-1}$,
although the member indexed $i$ has rank $i+1$. The complete basis maps
in \eqref{pin:eq-basis-transition} give the corrected prefix
$\operatorname{span}(s_0,\ldots,s_i)$ and its coefficient inverse.
Already at $i=0$ over a nonzero ring, the printed shorter list is empty,
whereas the marked member contains the unimodular vector $s_0$.
This is the index correction used in the proof.

The cancelled argument on~93 remains a cancelled source stage. Primes
and dual signs on~15, and overwritten indices in the later criteria,
are uncertain where the page does not settle them. Physical~17 displays both a threshold $n\geq2$ and a nearby
exception reading $n=2$. No projective-category theorem is selected
from those inconsistent threshold annotations. The proved groupoid has
the specified linear module, global complete basis and marked arrows.
The full-basis proof with its inverse maps is by GPT-6 Astra
(OpenAI), ChatGPT Pro mode.
\subsubsection*{The admissible pencil and the interchanged labels}
\label{pin:sf-flag-pencils}
Cote~72 develops flags on scan~3,14,16--17 and~74, then gives the
later reconstruction on~85--88 and~93,97--100. The later pencil has two
excluded sections. Its correct submodule identities in the fixed
normalized model are precisely
\[
 Y_{i-1}+Rc=Z_{i+1}\cap D,\qquad
 Y_{i-1}+Rd=Z_{i+1}\cap C.
\]
The proof of Theorem~\ref{pin:thm-flag-pencils} derives them from the
quotient functionals $\eta_C(x)=x_{-1}$ and
$\eta_D(x)=x_{-1}+\kappa x_n$, with explicit inverse coordinate maps
\cite{GrothCote72}.

Physical~87 interchanges $C$ and $D$ in the lower displayed comparisons.
On physical~88 the first comparison is rewritten with $D$; the final glyph, $D$ or $C$, is uncertain, so it is not counted as a second error. The rational example
following the theorem has $d=-a_0+a_1$ and
$c=s_0-a_0+a_1$: its $s_0$-coefficient proves $c\notin C$, and
$\eta_D(d)=-1$ proves $d\notin D$. Thus the exact two labels follow
from the maps, independently of the unsettled final glyph.

The last margin on~88 starts its displayed span for $D$ with $h_1$,
whereas the preceding definition uses $Y_{n-1}$, whose generators
start with $h_0$. In the same $n=1$ example, omitting $a_0$ leaves
$Rc$, while $D=Ra_0\oplus Rc$; comparison of the $s_0$- and
$a_0$-coefficients proves $a_0\notin Rc$. The definition here therefore retains every generator of $Y_{n-1}$, with the direct-sum
inverse printed in the proof. The opposite containment sign in an
earlier line on~74 is also not used as a pinning hypothesis: the
normalized map gives $\phi_{i+1}(a_i)=1$, so $Ra_i$ cannot be contained
in $H_{i+1}$ over a nonzero ring. This states the exact map; the earlier line is left as written.

On scan~88, part C, selecting $i_0$ gives the punctured
pencil with that same index $i_0$. In the definition that follows,
$i$ runs over all pencils. Theorem~\ref{pin:thm-flag-pencils}
concerns the fixed marked linear model.
It recovers a flag from a pencil member indexed $0\leq j\leq n$;
the constant final member $E$ is outside that pencil range. It proves
the all-base normalization and the two Cartier-section complement,
including nilpotents and coincident sections. The broader earlier
suggestion of unrestricted replacement is repaired by the displayed
open condition: at the explicit value $z=1$ in the example,
$1+\kappa z=0$ and $\tau_0$ fixes the proposed initial line.
The arbitrary replacement thus fails by its actual operator action.
For projective systems without a chosen flag see
\S\ref{std:sec-forget}.
\section{Rigidification, polar maps and descent}
\label{qrd:sec-rigidification}

We retain the actual maps in the quadratic and projective comparisons
of cote~72, scans~4--13 and~17--18
\cite{GrothCote72}.
Throughout, \(\mathbf P_{\mathrm{lin}}(E)\) parametrizes locally
direct lines in \(E\). In the quotient convention it is
\(\mathbf P(E^\vee)\): dualizing a locally direct line
\(A\hookrightarrow E\) gives \(E^\vee\twoheadrightarrow A^\vee\);
dualizing that quotient recovers the line. These inverse operations
also specify the arrows and commute with every base change.

\subsection{The torsor of unit vectors and its line twists}
\label{qrd:case-unit-vectors}

Let \(L\) be an invertible module on \(S\) and
\(q:L^{\otimes2}\xrightarrow{\sim}\mathcal O_S\). Put
\(\Theta=q^{-1}(1)\). A section \(\ell\) has norm one exactly
when \(\ell^{\otimes2}=\Theta\), so the identity on sections
identifies its unit-vector sheaf with
\(Z(L,\Theta)\) in Theorem~\ref{kap:thm-associated-torsor}.
The inverse identification sends \((L,\Theta)\) to the unique
map \(q\) carrying the generating section \(\Theta\) to \(1\).
An isomorphism carrying one \(\Theta\) to another is exactly
an isometry for these maps. We use the complete functors and
inverse arrows already proved there.

The covering algebra is
\[
 \mathcal O_S\oplus L^\vee,\qquad
 (a,v)(b,w)=\bigl(ab+(v\otimes w)(\Theta),\,aw+bv\bigr).
\]
In a frame \(e\) with \(q(e^2)=a\), its equation is
\(z^2=a^{-1}\). The basis \(1,z\) makes the cover finite
faithfully flat of rank two. Its torsor maps are
\((z,\epsilon)\mapsto(z,\epsilon z)\) and
\((z,w)\mapsto(z,w/z)\); \(z\) is a unit.
The module of relative differentials is
\[
 A\,dz/(2z\,dz)\simeq (A/2A)\,dz .
\]
Over \(D(2)\) the defining polynomial has invertible derivative,
so the cover is étale. In a fiber of characteristic two its
displayed module of differentials is nonzero, since the rank-two
fiber algebra is nonzero. Thus its étale locus over the base
is exactly \(D(2)\). These explicit constructions agree with
the Kummer covering argument \cite{StacksKummerQuadraticC7}.

A global unit vector need not exist. Over \(\mathbb Q\), the
form \(q(x)=2x^2\) would require \(2m^2=n^2\) for relatively
prime integers \(m,n\) with \(n\ne0\). The equation forces
\(n\) even and then \(m\) even, a contradiction.
Over \(\mathbb F_2\), the form \(q(x)=x^2\) instead has
the covering algebra \(\mathbb F_2[z]/((z-1)^2)\);
the displayed nonzero differential also records its infinitesimal
structure.

For another square-trivialized line \((M,t)\), tensoring unit
vectors induces
\begin{equation}
 P(L,q)\times^{\mu_2}P(M,t)
 \xrightarrow{\sim}P(L\otimes M,q\otimes t),\qquad
 [\ell,m]\longmapsto\ell\otimes m .
 \label{qrd:eq-unit-tensor}
\end{equation}
The relation is \([\epsilon\ell,m]=[\ell,\epsilon m]\).
To invert the map, choose an fppf local unit vector \(\ell\)
in \(L\), and write a given unit vector \(v\) uniquely as
\(\ell\otimes m\). Its norm equation gives \(t(m^2)=1\).
Replacing \(\ell\) by \(\epsilon\ell\) replaces \(m\) by
\(\epsilon^{-1}m\), giving the same class. The inverse therefore
descends. Both composites fix the displayed representatives.
Isometries of the two lines act on the two representatives,
and their inverse maps act by their inverse isometries.

This same tensor operation has an exact projective comparison.
For a quadratic bundle \((E,Q)\) with distinguished line \(L\),
tensor by \((M,t)\). The maps
\[
 \begin{aligned}
 \mathbf P_{\mathrm{lin}}(E\otimes M)&\longrightarrow
                 \mathbf P_{\mathrm{lin}}(E),
       &A&\longmapsto A\otimes M^\vee,\\
 \mathbf P_{\mathrm{lin}}(E)&\longrightarrow
                 \mathbf P_{\mathrm{lin}}(E\otimes M),
       &B&\longmapsto B\otimes M
 \end{aligned}
\]
are inverse by the evaluation isomorphism \(M\otimes M^\vee
\simeq\mathcal O\). On a frame of \(M\), the equation
\((Q\otimes t)|_A=0\) is the equation \(Q|_{A\otimes M^\vee}=0\)
multiplied by an invertible coefficient. Hence the maps identify
the zero subschemes, including after nonreduced base changes.
The comparison for rigidified bundles is
\[
 (E\otimes M)\otimes(L\otimes M)^\vee
 \longrightarrow E\otimes L^\vee,\qquad
 e\otimes m\otimes\lambda\otimes\mu
 \longmapsto\mu(m)e\otimes\lambda .
\]
Its inverse inserts the canonical identity tensor of
\(M\otimes M^\vee\), locally \(m\otimes m^\vee\).
Frame changes multiply these two factors by inverse units,
so this inverse is global. The two composites are the identity.
Together with \eqref{qrd:eq-unit-tensor}, these formulas give
the precise relationship between a square-trivialized line twist,
its unit-vector torsor and the induced projective comparison.
All formulas commute with bundle isomorphisms and arbitrary
base changes.

\subsubsection*{The rigidification product and its inverse functor}
\label{qrd:case-rigidification-product}

We let \(\mathcal A(S)\) be the groupoid of a finite locally free \(E\), an
invertible \(L\) with specified inclusion \(i:L\hookrightarrow E\), and
a quadratic form \(Q\) whose restriction
\(q=Q|_L:L^{\otimes2}\xrightarrow{\sim}\mathcal O_S\) is invertible.
Let \(\mathcal B(S)\) consist of triples \((E_0,e_0,Q_0)\) with
\(Q_0(e_0)=1\), and let \(\mathcal L_2(S)\) be the groupoid of
square-trivialized lines.  An arrow of \(\mathcal A\) is a pair
\((f,g)\) with \(fi=i'g\) and preserving the two forms.
An arrow in the product groupoid is \((h,g)\), where
\(h(e_0)=e_0'\) and \(Q_0'h=Q_0\), and \(g\) is a line isometry.

The two functors are
\[
 \begin{split}
 F(E,L,i,Q)&=(E\otimes L^\vee,\ i,\ Q_0;\ L,q),\\
 Q_0(v\otimes\lambda)&=Q(v)(\lambda\otimes\lambda)(q^{-1}(1)),\\
 G(E_0,e_0,Q_0;L,q)&=(E_0\otimes L,\ L,\ l\mapsto e_0\otimes l,\
                         Q_0\otimes q).
 \end{split}
\]
The section denoted \(i\) in the first line is the image of
\(\operatorname{Hom}(L,E)\simeq E\otimes L^\vee\) of the specified
inclusion; locally it is \(i(e)\otimes e^\vee\).
In a frame \(e\) with \(q(e^2)=a\), one has
\[
 Q_0(i(e)\otimes e^\vee)=a\,a^{-1}=1.
\]
The formula for the quadratic law is independent of the frame: changing
\(e\) to \(s e\) changes the two relevant factors by \(s^2\) and
\(s^{-2}\).  It therefore defines a law on the whole tensor product.
Conversely \(Q_0(e_0)=1\) makes \(e_0\) a primitive vector: locally
its coordinate ideal contains the unit \(Q_0(e_0)\).  Thus
\(l\mapsto e_0\otimes l\) is a locally direct line inclusion.
Its restricted form is exactly \(q\), so both functors land in the
stated groupoids.

On arrows the formulas are
\[
 F(f,g)=\bigl(f\otimes(g^{-1})^\vee,\ g\bigr),
 \qquad G(h,g)=\bigl(h\otimes g,\ g\bigr).
\]
The first map carries \(i(e)\otimes e^\vee\) to
\(i'(g e)\otimes(g e)^\vee\), hence preserves the distinguished section.
Writing \(\Theta=q^{-1}(1)\) and
\(\Theta'=(q')^{-1}(1)\), the line isometry gives
\(\Theta'=g^{\otimes2}\Theta\).  Therefore
\[
 Q_0'\bigl(f(v)\otimes(\lambda g^{-1})\bigr)
  =Q(v)(\lambda\otimes\lambda)(\Theta).
\]
This proves its exact form compatibility.  The compatibility of
\(h\otimes g\) follows directly from
\(Q_0'h=Q_0\) and \(q'g^{\otimes2}=q\).
Tensor composition gives the functor laws; the inverse arrow formulas
use \(f^{-1},g^{-1}\), or \(h^{-1},g^{-1}\), respectively.

For \(GF\), the comparison with the original object is
\[
 \begin{gathered}
 \begin{aligned}
 (E\otimes L^\vee)\otimes L&\longrightarrow E,
       &(v\otimes\lambda)\otimes l&\longmapsto\lambda(l)v,\\
 E&\longrightarrow(E\otimes L^\vee)\otimes L,
       &v&\longmapsto\sum_j(v\otimes\lambda_j)\otimes l_j,
 \end{aligned}\\
 \sum_jl_j\otimes\lambda_j=\operatorname{coev}_L(1).
 \end{gathered}
\]
Both composites are the identity by evaluation and the identity tensor.
The distinguished line is sent by \(i\otimes l\mapsto i(l)\).
For every \(l,\lambda\), the line identity
\[
 q(l^2)(\lambda\otimes\lambda)(\Theta)=\lambda(l)^2
\]
holds: in a frame \(l=t e,\lambda=s e^\vee\), both sides are \(s^2t^2\).
It proves that the displayed evaluation isometry identifies the two
quadratic forms exactly.

For \(FG\), use the inverse pair
\[
 \begin{aligned}
 (E_0\otimes L)\otimes L^\vee&\longrightarrow E_0,
       &(x\otimes l)\otimes\lambda&\longmapsto\lambda(l)x,\\
 E_0&\longrightarrow(E_0\otimes L)\otimes L^\vee,
       &x&\longmapsto\sum_j(x\otimes l_j)\otimes\lambda_j .
 \end{aligned}
\]
The line component is the identity on \((L,q)\).
The distinguished section is \(e_0\otimes\operatorname{coev}_L(1)\),
which evaluates to \(e_0\).  The same line identity proves preservation
of \(Q_0\).  Both composites are again the identity.
Evaluation is natural under \(g\) and its inverse dual, so these two
comparisons commute with every displayed arrow.  The triangle
comparisons reduce locally to evaluation of a basis and its dual;
both are the identity.  This proves the claimed product equivalence
with complete inverse functors and natural comparisons.

For a base change \(f:S'\to S\), the dual comparison is locally
\[
 f^*(L^\vee)\longrightarrow(f^*L)^\vee,\qquad
 r\otimes\lambda\longmapsto
 \bigl(s\otimes l\longmapsto rs\,f^\sharp(\lambda(l))\bigr).
\]
In a frame \(e\) of \(L\), its inverse sends a functional \(\alpha\)
to \(\alpha(1\otimes e)\otimes e^\vee\). A change of frame
multiplies these two factors by opposite units, so the inverse
is independent of the frame. Both composites are the identity.
The same dual-basis formula applies to finite locally free bundles.
The identity tensor pulls back to the identity tensor, and both
evaluation inverses remain inverse. Thus the equivalence and
its arrows commute with arbitrary base change.

For specified group actions fixing \(L\) pointwise, give \(L\) its
trivial action.  Then \(F\) gives the action on the \(E\) factor of
\(E\otimes L^\vee\), and \(G\) gives the action on the \(E_0\) factor
of \(E_0\otimes L\).  The distinguished section is fixed, all specified
equivariant arrows remain equivariant, and both evaluation comparisons
commute with the action.
There is also an exact version retaining a specified nontrivial
isometric action \(\rho_L\) on the line: put
\(\rho_{E_0}=\rho_E\otimes(\rho_L^{-1})^\vee\), and reconstruct
\(\rho_E=\rho_{E_0}\otimes\rho_L\).  Equivariance of \(i\) makes the
section \(e_0\) fixed, and evaluation proves both inverse action
comparisons.  This latter version retains the line action as part of
the product data; it does not replace it by the trivial action.

\subsection{All invariant forms in the specified reflection basis}

We now keep the basis and the generator convention explicit.
The negative mixed coefficients in the pairing on scan~18
determine the signs in the polynomial
\citep[scans~17--18]{GrothCote72}. For the additional pairings
possible at a nonstrict first generator see \eqref{npl:eq-weak}.
For invariance up to a scalar at a finite center see
Theorem~\ref{npl:thm-exceptions}.

\begin{theorem}[Invariant quadratic forms with their full coefficient scheme]
\label{qrd:thm-invariant-forms}
Let \(R\) be a commutative ring, \(n\geq1\), and
\(V=\bigoplus_{i=0}^n Ra_i\). Specify covectors by
\[
 \varphi_i(a_i)=-2,\qquad
 \varphi_i(a_{i-1})=1\ (i\geq1),\qquad
 \varphi_i(a_{i+1})=\beta_i\ (i<n),
\]
all other entries being zero, and set
\(\tau_i=1+a_i\varphi_i\).
These are involutions and nonconsecutive pairs commute.
Their invariant quadratic forms correspond bijectively to
\[
 (c,d)\in R^2,\qquad 2d=\beta_0d=0.
\]
The form and its inverse parameters are
\begin{align}
 c_0&=c,\quad c_1=\beta_0c+d,\quad
 c_i=(\beta_1\cdots\beta_{i-1})c_1\quad(i\geq2),\nonumber\\
 Q_{c,d}(x)&=\sum_{i=0}^n c_i x_i^2
             -\sum_{i=0}^{n-1}c_{i+1}x_i x_{i+1},
 \label{qrd:eq-invariant-form}\\
 c&=Q(a_0),\qquad d=Q(a_1)-\beta_0Q(a_0).\nonumber
\end{align}
On all \(R\)-algebras this functor is represented by
\(\operatorname{Spec}R[c,d]/(2d,\beta_0d)\).
The locus where \(Q(a_0)\) is a unit is \(D(c)\), and
the specified normalization \(Q(a_0)=1\) is the slice \(c=1\).
For \(n=0\) the answer is the single coefficient
\(Q=c_0x_0^2\). The coefficient maps are natural for
isomorphisms carrying the displayed based data to each other,
and the representing scheme commutes with arbitrary base change.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{qrd:proof-invariant-forms}
The square of \(1+a_i\varphi_i\) is the identity because
\(\varphi_i(a_i)=-2\). For nonconsecutive \(i,j\), both
cross products of their rank-one operators vanish, proving
commutation. Write \(c_i=Q(a_i)\) and \(b_Q\) for the polar form.
For each \(i\), invariance is the polynomial identity
\begin{equation}
 \varphi_i(x)\bigl(b_Q(a_i,x)+c_i\varphi_i(x)\bigr)=0.
 \label{qrd:eq-invariance-polynomial}
\end{equation}
For \(i\geq1\), \(\varphi_i\) has coefficient \(1\) on
\(x_{i-1}\). The substitution replacing \(x_{i-1}\) by
\(\varphi_i(x)\), and keeping all other variables, is an
automorphism of the polynomial ring: its inverse subtracts
the same linear combination of the other variables.
Multiplication by that new variable is injective over every
coefficient ring. Thus \eqref{qrd:eq-invariance-polynomial}
for \(i\geq1\) is equivalent to
\[
 b_Q(a_i,-)=-c_i\varphi_i .
\]
This fixes every nonadjacent mixed coefficient to zero,
every adjacent mixed coefficient to \(-c_{i+1}\), and gives
\(c_{i+1}=\beta_i c_i\) for \(i\geq1\). These equations
leave \(c_0,c_1\) free at this stage.

For \(i=0\), the remaining linear factor in
\eqref{qrd:eq-invariance-polynomial} is
\((\beta_0c_0-c_1)x_1\). Multiplying by
\(-2x_0+\beta_0x_1\) gives exactly the two coefficient
equations \(2d=\beta_0d=0\), where \(d=c_1-\beta_0c_0\).
This proves necessity without cancelling either coefficient.
Conversely the displayed form has these polar coefficients;
the same calculation proves every invariance equation.
The two inverse parameter formulas recover \(c,d\), and
substitution recovers every diagonal and mixed coefficient,
so both composites are the identity.

The equations are polynomial with coefficients in \(R\).
Consequently their solutions over any \(R\)-algebra \(B\)
are exactly the \(B\)-points of the asserted affine scheme.
The unit and normalization assertions are respectively
localization at \(c\) and the equation \(c-1=0\).
A based-data isomorphism sends each \(a_i\) to its namesake;
pulling back the target form preserves every displayed
coefficient and has inverse pullback by the inverse map.
The same polynomial formulas prove the base-change assertion.
For \(n=0\), \(\tau_0=-1\), which preserves every
one-variable homogeneous quadratic form, giving the stated case.
\end{proof}

On the unit-value locus the complete scaling comparison is
\[
 D(c)\xrightarrow{\sim}
 \mathbf G_m\times\operatorname{Spec}R[e]/(2e,\beta_0e),
 \qquad(c,d)\longmapsto(c,d/c).
\]
Its inverse sends \((c,e)\) to \((c,ce)\).
The equations on \(d\) and on \(e\) are equivalent because \(c\)
is a unit, and the two composites recover both coordinates.
The form identity is \(Q_{c,d}=cQ_{1,d/c}\), including every
diagonal and mixed coefficient. Multiplication by this unit gives
the identical vanishing ideal on each projective line, and hence
the same zero subscheme. These formulas prove the scaling
comparison and all its base changes; the slice \(c=1\) retains
the second parameter \(e\).

The coefficient-module map under \(R\to B\) is explicitly
\[
 \bigl(R\oplus\operatorname{Ann}_R(2,\beta_0)\bigr)\otimes_R B
 \longrightarrow B\oplus\operatorname{Ann}_B(2,\beta_0),
 \qquad(c,d)\otimes b\longmapsto(bc,bd).
\]
For \(R=\mathbb Z\), \(\beta_0=0\), \(B=\mathbb F_2\),
its source has only the \(c\) coefficient, whereas the target
also has \(d=1\). This exhibits its actual failure of
surjectivity. The representing scheme still base changes
by its printed equations, and acquires precisely that extra
fiber parameter.

For \(n=2,\ R=\mathbb F_2,\ \beta_0=0,\ \beta_1=1\),
the two normalized invariant forms
\[
 x_0^2,\qquad x_0^2+x_0x_1+x_1^2+x_1x_2+x_2^2
\]
come from \((c,d)=(1,0),(1,1)\). The point \([a_1]\)
belongs to the zero quadric of the first and not of the second.
Thus invariance and unit value at \(a_0\), for the specified
operators, permit both quadrics. In this example \(\tau_0=1\);
for the second form its polar covector at \(a_0\) is \(x_1\),
so the reflection \(1-a_0b_Q(a_0,-)/Q(a_0)\) is
\(1+a_0x_1\). This exact comparison records the additional
reflection condition when it is imposed.

For the whole coefficient scheme the exact comparison is
\[
 b_{Q_{c,d}}(a_0,-)+c\varphi_0=-d x_1.
\]
Thus the associated-reflection equation at \(a_0\) cuts out
precisely the closed subscheme \(d=0\). On \(D(c)\), its map
to the invariant-form scheme is \(c\mapsto(c,0)\), with
inverse projection on that image. Indeed multiplication by
the basis covector \(x_1\) identifies its coefficient with
\(-d\). For these data the reflection itself is
\(1-a_0b_Q(a_0,-)/c\), so the equation says exactly that
it equals the specified \(\tau_0=1+a_0\varphi_0\).
In particular an invertible \(2\) or an invertible \(\beta_0\)
already forces \(d=0\) by the coefficient equations.
This gives the precise maps between invariance and the
additional associated-reflection datum.

Over \(\mathbb Q\), with \(n=2\) and both \(\beta_i=1\),
the polynomial with all adjacent mixed signs positive
has value \(1\) at \(a_0\) and \(3\) at
\(\tau_1a_0=a_0+a_1\), so it fails the stated invariance.
Formula~\eqref{qrd:eq-invariant-form} with \(c=1,d=0\)
has value \(1\) at both. The diagonal map
\(J(a_i)=(-1)^ia_i\) satisfies \(J^2=1\) and exchanges
these two mixed-sign polynomials. It conjugates the operators:
the adjacent entries \(1,\beta_i\) of their covectors become
\(-1,-\beta_i\), while the diagonal entry remains \(-2\).
This gives the exact coordinate comparison; retaining the
original operators retains the signs in
\eqref{qrd:eq-invariant-form}.

\subsection{The restricted pairing and the polar isomorphism}

\begin{proposition}[The exact projective-pair comparison]
\label{qrd:prop-polar-pair}
Let \(E\) be finite locally free of rank at least two,
let \(p:\mathcal O_S\hookrightarrow E\) specify a locally
direct line, and let \(\ell:E\twoheadrightarrow\mathcal O_S\)
be surjective. Set
\[
 \rho=\ell(p),\qquad V=\ker\ell,\qquad
 V'=\{\alpha\in E^\vee:\alpha(p)=0\}.
\]
Restriction \(r:V'\to V^\vee\) is an isomorphism precisely
on \(D(\rho)\). On this open its inverse is
\begin{equation}
 r^{-1}(\lambda)=\lambda\circ(1-p\ell/\rho).
 \label{qrd:eq-pairing-inverse}
\end{equation}
For a quadratic form \(Q\) on \(V\) with invertible polar
map \(b_Q:V\to V^\vee\), put
\[
 \phi=r^{-1}b_Q,\qquad
 \phi^{-1}=b_Q^{-1}r,\qquad
 Q^\vee=Q\circ\phi^{-1}.
\]
Projectivizing these two inverse linear maps gives inverse
isomorphisms of
\[
 (\mathbf P_{\mathrm{lin}}V,Z(Q))
 \quad\text{and}\quad
 (\mathbf P_{\mathrm{lin}}V',Z(Q^\vee)).
\]
An explicitly specified form \(Q'\) with
\(Q'\phi=uQ\), \(u\) invertible, has the same asserted
zero-quadric comparison. These formulas are natural under
isomorphisms preserving the displayed data and under arbitrary
base changes.
\end{proposition}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{qrd:proof-polar-pair}
On \(D(\rho)\) the map \(P=p\ell/\rho\) satisfies \(P^2=P\),
has image \(\mathcal O p\), and has kernel \(V\).
Thus \(1-P\) is the identity on \(V\) and vanishes on \(p\).
The right side of \eqref{qrd:eq-pairing-inverse} therefore
lies in \(V'\) and restricts to \(\lambda\).
For \(\alpha\in V'\), \(\alpha(1-P)=\alpha\), proving
the other composite. This proves both inverse maps.

At a point where \(\rho\) vanishes in the residue field,
the nonzero covector \(\ell\) belongs to the fiber of \(V'\)
and restricts to zero on the fiber of \(V\). Both kernels
commute with this base change because their defining maps
are locally split. Consequently \(r\) cannot be an
isomorphism there. This proves its exact isomorphism locus.

The two formulas for \(\phi,\phi^{-1}\) are inverse by
the two already verified inverse pairs. Their projective
maps send a locally direct line \(A\) to \(\phi(A)\)
and a line \(B\) to \(\phi^{-1}(B)\), with both composites
the identity. The equality \(Q^\vee\phi=Q\) identifies
their restrictions to every such line, so it identifies
the vanishing ideals defining the two closed subschemes.
Multiplication by the given unit \(u\) proves the same
claim for \(Q'\).

For an isomorphism \(f:E\to\widehat E\) carrying \(p,\ell\)
to the specified target data, the maps on \(V,V'\) are
\(f\) and \((f^{-1})^\vee\). Evaluation gives the
commuting restriction square. An isometry of \(Q\)
gives the commuting polar square, hence
\(\widehat\phi f=(f^{-1})^\vee\phi\).
The inverse arrows use \(f^{-1}\). Kernels of the
locally split maps, the projectors, evaluation, and
the inverse polar maps all pull back to their displayed
counterparts. The same line formulas prove arbitrary
base-change compatibility, including for the closed
quadric schemes.
\end{proof}

We can also measure the restricted pairing on an affine base
\(\operatorname{Spec}R\) before restricting to \(D(\rho)\):
\begin{equation}
 0\longrightarrow\operatorname{Ann}_R(\rho)
 \xrightarrow{c\mapsto c\ell}V'
 \xrightarrow{r}V^\vee
 \xrightarrow{\delta}R/(\rho)\longrightarrow0.
 \label{qrd:eq-pairing-exact}
\end{equation}
For \(\lambda\in V^\vee\), extend it to
\(\alpha\in E^\vee\) using a splitting of \(\ell\), and set
\(\delta(\lambda)=\alpha(p)\bmod\rho\).
Any other extension is \(\alpha+c\ell\), so this is independent
of the choice. The kernel of restriction \(E^\vee\to V^\vee\)
is \(R\ell\); within \(V'\) it is exactly
\(\operatorname{Ann}_R(\rho)\ell\). The first arrow is injective
because \(\ell\) is surjective.
If \(\alpha(p)=c\rho\), then \(\alpha-c\ell\) lies in \(V'\)
and still extends \(\lambda\); this proves exactness at \(V^\vee\).

Choose \(h\in E^\vee\) with \(h(p)=1\), which exists because
\(p\) spans a direct summand. The inverse of the induced
cokernel map sends
\[
 \bar a\in R/(\rho)\longmapsto[(ah)|_V]\in\operatorname{coker}r.
\]
Changing \(a\) by \(b\rho\) changes this representative by the
restriction of \(b(\rho h-\ell)\in V'\).
Changing \(h\) by a covector annihilating \(p\) also changes it
by an image of \(r\). The composite with \(\delta\) is \(\bar a\).
For the other composite, the covector
\(\alpha-\alpha(p)h\) belongs to \(V'\), so its restriction
identifies the original cokernel class with the displayed one.
This proves both inverse maps and the exact sequence.
After a scalar extension we compute the sequence from the new
\(p,\ell,\rho\) by these same formulas; we make no assertion that
the annihilator term itself commutes with every tensor product.

For the chain of marked reflections, the map \(\phi\) and
the scale relating the two forms are computed after
Theorem~\ref{csp:thm-two-frames}. In that case the inverse
on the directions can exist even as all the centered dual
vertices coincide.

Scan~11 first gives the condition on \(\rho\) for
the pairing, and then separately gives its \(\beta\)-unit
condition for the nondegenerate polar map. The proposition
retains the actual maps in these two steps. An independently
specified second quadratic form is compared by the displayed
identity of quadratic forms; an identity of their polar
forms alone is not substituted for that identity.

For a concrete check of the polar-map requirement, take
\[
 Q=x_0^2+x_1x_2\quad\text{on }\mathbb F_2^3,\qquad
 b_Q=\begin{pmatrix}0&0&0\\0&0&1\\0&1&0\end{pmatrix}.
\]
Its kernel is the line \(\mathbb F_2a_0\).
The quadric \(Z(Q)\) is covered by \(D(x_1)\) and \(D(x_2)\):
in the remaining projective chart where both vanish,
its equation would make the invertible coordinate \(x_0\)
nilpotent, yielding the empty subscheme. On \(D(x_1)\),
the maps
\[
 t\longmapsto[t:1:t^2],\qquad
 [x_0:1:x_2]\longmapsto x_0
\]
are inverse isomorphisms with the affine line.
On \(D(x_2)\) the inverse pair is
\(t\mapsto[t:t^2:1]\) and
\([x_0:x_1:1]\mapsto x_0\).
The quadric is therefore smooth, while its displayed polar
linear map has the stated nonzero kernel and cannot supply
the inverse used in the proposition. The point \([a_0]\)
also satisfies \(Q(a_0)=1\), explicitly locating a point
of the ambient projective space outside this quadric.

\subsection{The complete kernel equations and the antipode sign}

The following calculation keeps the tensors of pages~6--10 in the
automorphism problem, and works over arbitrary base schemes.

\begin{theorem}[The kernel on the distinguished projective hyperplane]
\label{qrd:thm-projective-kernel}
Let \(E\) be finite locally free, let
\(\ell:E\twoheadrightarrow\mathcal O_S\), and suppose
\(V=\ker\ell\) has positive rank. Specify \(p\in E\),
\(\rho=\ell(p)\), and a quadratic form \(Q\) on \(E\).
The ideal locally generated by the values of \(Q|_V\)
is \(\mathcal O_S\). Let \(G\) be the group sheaf of
automorphisms preserving \(Q,p,\ell\).
The kernel of \(G\to\operatorname{Aut}
(\mathbf P_{\mathrm{lin}}V)\) is the closed subscheme
of \(\mu_2\times E\) with equations
\begin{equation}
 \rho a=(1-\epsilon)p,\qquad
 \ell(a)=1-\epsilon,\qquad
 Q(a)\ell+\epsilon b_Q(a,-)=0.
 \label{qrd:eq-kernel-equations}
\end{equation}
Its map to \(G\), group law and inverse are
\begin{align}
 (\epsilon,a)&\longmapsto
           \epsilon1_E+a\otimes\ell,\nonumber\\
 (\epsilon,a)(\eta,b)&=(\epsilon\eta,a+\epsilon b),&
 (\epsilon,a)^{-1}&=(\epsilon,-\epsilon a).
 \label{qrd:eq-kernel-group}
\end{align}
The inverse correspondence recovers \(\epsilon\) from
the restriction to \(V\), and recovers
\(a=(g-\epsilon1)(e)\) from any local \(\ell(e)=1\).
The kernel on \(V\) itself is the closed subfunctor
\(\epsilon=1\), with additive law on \(a\).
The correspondence, equations and inverses commute with
all base changes and all isometries preserving \(p,\ell\).

For the further specified data \(\rho\in\mathcal O_S^\times\)
and \(b_Q(p,V)=0\), the kernel is isomorphic to \(\mu_2\):
\begin{equation}
 \epsilon\longmapsto
     \epsilon1_E+(1-\epsilon)p\ell/\rho .
 \label{qrd:eq-mu2-kernel}
\end{equation}
Its value at \(\epsilon=-1\) is
\(A=-1_E+2p\ell/\rho\).
It fixes \(p,\ell,Q\), squares to the identity, and
restricts to \(-1\) on \(V\).
The map \(-A\) induces the same projective map as \(A\);
its fixing equations for \(p,\ell\) hold precisely on
the locus \(2=0\).
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{qrd:proof-projective-kernel}
We first identify the scalar of a projectively trivial
automorphism of a positive-rank vector bundle \(V\).
In a local basis, preservation of each coordinate line
forces the matrix to be diagonal, with unit entries.
Preservation of every line spanned by \(e_i+e_j\)
forces its two corresponding diagonal entries to agree.
This proves that the matrix is a scalar \(\epsilon\).
In rank one this is the description of every automorphism.
The scalar is unique and hence agrees on overlapping
frames. This argument uses equality of the projective
maps on all base changes, so it applies to the kernel
as a group sheaf and to nonreduced bases.

For \(g\) in the asserted kernel, \(g|_V=\epsilon1\).
Preservation of \(Q|_V\) gives
\((\epsilon^2-1)Q(v)=0\) for every local \(v\).
The specified unit ideal of values forces
\(\epsilon^2=1\). The endomorphism \(g-\epsilon1\)
vanishes on \(V\) and therefore factors uniquely through
\(E/V=\mathcal O\). Its factor is \(a\), so
\(g=\epsilon1+a\ell\).
A local lift \(e\) of \(1\) gives
\(a=(g-\epsilon1)e\); replacing \(e\) by \(e+v\)
with \(v\in V\) leaves this value unchanged.

The equations \(g(p)=p\) and \(\ell g=\ell\) give the
first two equations in \eqref{qrd:eq-kernel-equations}.
For a variable section \(x\), the quadratic expansion is
\[
 Q(gx)-Q(x)
   =\ell(x)\bigl(\epsilon b_Q(a,x)+Q(a)\ell(x)\bigr),
\]
since \(\epsilon^2=1\). Locally split \(\ell\), and
use its value as one polynomial coordinate. Multiplication
by that coordinate is injective in the polynomial algebra.
Thus preservation of the quadratic form is equivalent to
the third equation, with no division by two.
This proves necessity of every equation.

Conversely, an \((\epsilon,a)\) satisfying the equations
preserves \(p,\ell,Q\) by the same substitutions, and its
restriction to \(V\) is the invertible scalar \(\epsilon\).
It induces the identity on the quotient \(\mathcal O\).
In the local splitting \(E=V\oplus\mathcal O e\),
its matrix is triangular with invertible diagonal,
so it is an automorphism. Alternatively,
\(\epsilon1-\epsilon a\ell\) is its inverse:
using \(\ell(a)=1-\epsilon\) and \(\epsilon^2=1\),
their two products are the identity.
This also gives the inverse pair in
\eqref{qrd:eq-kernel-group}.

Multiplying two such endomorphisms gives
\[
 (\epsilon1+a\ell)(\eta1+b\ell)
   =\epsilon\eta1+
      \bigl(\epsilon b+\eta a+a\ell(b)\bigr)\ell
   =\epsilon\eta1+(a+\epsilon b)\ell .
 \]
The last equality uses \(\ell(b)=1-\eta\).
Uniqueness of the recovered scalar and factor proves
the group law and both inverse correspondences.
For \(\epsilon=1\) these give exactly the kernel on
\(V\) and its additive law.
The equations are polynomial in the coordinates of the
total space of \(E\), with a linear-functional equality
expressed in the finite bundle \(E^\vee\). They therefore
represent a closed subscheme of \(\mu_2\times E\).
The same proof works after every base change. An
isometry \(f\) preserving the specified vector and
covector sends \((\epsilon,a)\) to \((\epsilon,f(a))\);
its inverse is \((\epsilon,a')\mapsto(\epsilon,f^{-1}(a'))\).
These maps intertwine every displayed formula.

When \(\rho\) is invertible, write
\(E=\mathcal O p\oplus V\) by the projector \(p\ell/\rho\).
The first equation forces \(a=(1-\epsilon)p/\rho\).
The map in \eqref{qrd:eq-mu2-kernel} is the identity
on the first summand and multiplication by \(\epsilon\)
on \(V\). The assumption \(b_Q(p,V)=0\) gives
\[
 Q(tp+v)=t^2Q(p)+Q(v).
\]
Consequently that map preserves \(Q\) for every
\(\epsilon^2=1\), and it fixes \(p,\ell\).
Restriction to \(V\) supplies its inverse coordinate
\(\epsilon\). This proves the claimed group-scheme
isomorphism, including infinitesimal \(\mu_2\) in
characteristic two.

For \(\epsilon=-1\) this map is \(A\), with all
the asserted properties read from the direct sum.
On every locally direct line in \(E\), multiplication
by \(-1\) induces the identity of its projective point.
Thus the two projective maps of \(A\) and \(-A\)
are equal, with the exact scalar comparison \(-1_E\).
In the linear fixing equations, however,
\((-A)p=-p\) and \(\ell(-A)=-\ell\).
They fix both displayed tensors precisely when \(2=0\):
the converse follows already from
\(2\ell=0\) and the surjectivity of \(\ell\).
\end{proof}

For the split example \(E=\mathbb Q^2\),
\(p=e_0,\ell=e_0^\vee,Q=x_0^2+x_1^2\), the matrices are
\[
 A=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 -A=\begin{pmatrix}-1&0\\0&1\end{pmatrix}.
\]
Their action on each projective line is the same, and
the second sends the specified vector and covector
to their negatives. This is the exact sign repair
needed for the tensor-fixing assertion on page~10.
The crossed-out argument on page~9 and the unfinished
\(\beta=\rho=0\) bracket on page~8 remain recorded
as such. Equations~\eqref{qrd:eq-kernel-equations}
classify the kernel for the specified data over every
base; they assign no unstated tensors to that bracket.

The group-scheme calculation also has an explicit infinitesimal
point. Put \(R=\mathbb F_2[t]/(t^2)\),
\(E=R^2\), \(p=e_0\), \(\ell=e_0^\vee\), and
\(Q=x_0^2+x_1^2\). The kernel coordinates
\[
 \epsilon=1+t,\qquad a=te_0,\qquad
 g=\begin{pmatrix}1&0\\0&1+t\end{pmatrix}
\]
satisfy every equation in \eqref{qrd:eq-kernel-equations}.
Indeed \(\epsilon^2=1\), \(\rho=1\),
\(\rho a=(1-\epsilon)p\), \(\ell(a)=1-\epsilon\), and
\(Q(a)=0=b_Q(a,-)\). Thus \(g^2=1\) and \(Q(gx)=Q(x)\).
Its value on \(e_1\) differs from \(e_1\) by \(te_1\ne0\);
this is an actual nonidentity point of the represented kernel.

\subsection{Forms and transport through the represented quotient}

We work on the fppf site. Our objects here are finite locally
free modules with specified tensors and group actions; arrows
are isomorphisms preserving all this data. A tuple of modules
is allowed for tensors with distinct source and target bundles.
The contracted product of a right torsor \(P\) and a left
object \(X\) uses the relation \([ph,x]=[p,hx]\).
For affine faithfully flat descent of modules see
\citep{StacksDescent023NC7}. For general covers we use
effective descent of quasi-coherent modules and descent of
finite local freeness \citep[Tags 023T and 05B2]{Stacks}.
Tensors and actions descend by the same transition maps. We
convert the left action of \citep{StacksTorsorsQuadraticC7}
into a right action by \(p h=h^{-1}p\).

\begin{theorem}[Forms, quotient actions and the inverse bitorsor transport]
\label{qrd:thm-represented-descent}
For a fixed object \(X_0\), put
\(H=\underline{\operatorname{Aut}}(X_0)\).
The following are inverse equivalences:
\[
 T\longmapsto T\times^H X_0,\qquad
 X\longmapsto\underline{\operatorname{Isom}}(X_0,X),
\]
between right \(H\)-torsors and objects fppf locally
isomorphic to \(X_0\). The right action on the latter
is precomposition.

For a surjection of group sheaves \(\Gamma\to Q\)
with kernel \(N\), inflation on represented objects
is fully faithful. Its essential image is exactly
the objects on which \(N\) acts identically.
The inverse action sends a local quotient class to
the action of any local lift.

For a right \(Q\)-torsor \(P\), set
\(Q_P=P\times^Q Q\), with the conjugation action on
the second factor. Then \(P\) is a
\((Q_P,Q)\)-bitorsor, and there are inverse equivalences
\begin{equation}
 X\longmapsto P\times^Q X,\qquad
 Y\longmapsto P^{\mathrm{op}}\times^{Q_P}Y
 \label{qrd:eq-bitorsor}
\end{equation}
between \(Q\)-objects and \(Q_P\)-objects.
The actions on \(P^{\mathrm{op}}\) are
\[
 q\,p^{\mathrm{op}}=(pq^{-1})^{\mathrm{op}},\qquad
 p^{\mathrm{op}}h=(h^{-1}p)^{\mathrm{op}}.
\]
All equivalences include the specified tensors, their
inverse isomorphisms, all action-compatible arrows and
arbitrary base changes.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{qrd:proof-represented-descent}
For a right \(H\)-torsor \(T\), choose fppf local
sections \(t_i\). On overlaps write
\(t_j=t_i h_{ij}\), where \(h_{ij}h_{jk}=h_{ik}\).
The local identification
\(x\mapsto[t_i,x]\) identifies \(T\times^H X_0\)
with \(X_0\), and its inverse recovers the coefficient
in that representative. On overlaps the change is
the specified automorphism \(h_{ij}\). Effective
descent gives the finite locally free module.
Each tensor map commutes with every \(h_{ij}\),
so its two pullbacks agree and it descends uniquely.
Each specified group-action map descends in exactly
the same way, since the \(h_{ij}\) preserve that
action. Tensor identities, the identity element and
the group law hold after the faithfully flat cover
and hence hold on the descended object.

For an object \(X\) locally isomorphic to \(X_0\),
two local isomorphisms \(\varphi,\psi:X_0\to X\)
have the unique ratio
\(h=\varphi^{-1}\psi\in H\), with \(\psi=\varphi h\).
Thus their sheaf is a right \(H\)-torsor.
The evaluation and its inverse are
\[
 [\varphi,x]\longmapsto\varphi(x),\qquad
 y\longmapsto[\varphi,\varphi^{-1}y].
\]
Replacing \(\varphi\) by \(\varphi h\) changes the
second representative to
\([\varphi h,h^{-1}\varphi^{-1}y]\), the same class.
These are inverse maps locally and therefore globally;
they preserve every tensor and action by their formulas.
The other comparison is
\[
 T\longrightarrow
 \underline{\operatorname{Isom}}(X_0,T\times^H X_0),
 \qquad t\longmapsto(x\mapsto[t,x]).
\]
It is \(H\)-equivariant because
\([th,x]=[t,hx]\). In a local section \(t_0\),
every isomorphism on the right is uniquely the map
\(x\mapsto[t_0,hx]\), so the inverse sends it to
\(t_0h\). Changing the section changes these two
coordinates by inverse factors and leaves the point
of \(T\) unchanged. This supplies both composites.

A torsor arrow \(u:T\to T'\) gives
\([t,x]\mapsto[u(t),x]\), with inverse using \(u^{-1}\).
An object arrow \(v:X\to X'\) gives
\(\varphi\mapsto v\varphi\), with inverse
\(\varphi'\mapsto v^{-1}\varphi'\).
The two comparison maps commute with these arrows
on their displayed representatives. This completes
the first equivalence on objects and morphisms.

For the quotient assertion, a \(Q\)-action plainly
inflates to a \(\Gamma\)-action with \(N\) acting
as the identity. Conversely, for such a
\(\Gamma\)-object, a local section \(q\) of \(Q\)
has fppf local lifts \(\gamma\). Two lifts differ
by an element of \(N\), so their actions agree.
They therefore glue to a unique action of \(q\).
Multiplication, identity and tensor preservation
can be checked after lifting the relevant sections,
where they are the corresponding properties of
the given \(\Gamma\)-action. Inflation followed
by this construction fixes every \(\gamma\)-action;
the reverse composite fixes every locally lifted
\(q\)-action and hence every \(q\)-action.
An arrow commuting with \(\Gamma\) commutes with
these local lifts and thus with \(Q\); conversely
a \(Q\)-arrow commutes with the inflated action.
This proves full faithfulness and the exact
essential image, with its inverse arrows.

We now give all bitorsor maps. In a local section
\(p\) of \(P\), an element \([p,h]\) of \(Q_P\)
acts on \(P\) by
\[
 [p,h]\cdot(pb)=phb.
\]
Replacing \(p\) by \(pq\) replaces \(h\) by
\(q^{-1}hq\) and \(b\) by \(q^{-1}b\);
the output is still \(phb\). Thus the action
is well defined. It commutes with the right
\(Q\)-action and is simply transitive, as is
seen from the unique ratio \(h\) in this formula.
It makes \(P\) the asserted bitorsor.
The two displayed actions on \(P^{\mathrm{op}}\)
commute because the two actions on \(P\) commute.
Their associativity follows directly from
\((q_1q_2)^{-1}=q_2^{-1}q_1^{-1}\) and the
corresponding identity for the left action.

For a \(Q\)-object \(X\), the action on
\(P\times^Q X\), in the same local section, is
\[
 [p,h]\cdot[p,x]=[p,hx].
\]
The representative rule just verified shows
independence of \(p\), so it is a \(Q_P\)-action.
Its module, tensors and action maps descend
through the local identifications \(x\mapsto[p,x]\)
by the same effective-descent construction.
The reverse contracted product has its left
\(Q\)-action from \(P^{\mathrm{op}}\).

The first inverse comparison is
\begin{equation}
 [p^{\mathrm{op}},[p',x]]\longmapsto qx,
 \qquad p'=pq .
 \label{qrd:eq-bitorsor-first}
\end{equation}
For the inner relation \([p'b,x]=[p',bx]\),
the ratio changes from \(q\) to \(qb\), giving
the same value. For the outer relation
\([p^{\mathrm{op}}h,y]=[p^{\mathrm{op}},hy]\),
write \(hp=pk\). The first representative uses
\((h^{-1}p)^{\mathrm{op}}=(pk^{-1})^{\mathrm{op}}\);
its ratio for \(p'=pq\) is \(kq\), giving \(kqx\).
The second representative acts by \(h\) on
\([p',x]=[p,qx]\), also giving \(kqx\).
Thus the map is well defined.
Its inverse is
\[
 x\longmapsto[p^{\mathrm{op}},[p,x]]
\]
after a local choice of \(p\).
Replacing \(p\) by \(pb\) replaces \(p^{\mathrm{op}}\)
by the action of the unique element of \(Q_P\)
carrying \(pb\) to \(p\), and replaces the inner
representative by its opposite action. The outer
contracted-product relation makes the class
unchanged. Equivalently, writing both representatives
in the section \(p\) cancels \(b\) with \(b^{-1}\).
The two composites fix \(x\) and every represented
pair, using \(p'=pq\). Left multiplication by
\(q_0\) on \(P^{\mathrm{op}}\) replaces \(p\) by
\(pq_0^{-1}\), changing the recovered ratio to
\(q_0q\); this proves \(Q\)-equivariance.

The second inverse comparison is
\begin{equation}
 [p,[p'^{\mathrm{op}},y]]\longmapsto hy,
 \qquad h p'=p .
 \label{qrd:eq-bitorsor-second}
\end{equation}
There is a unique such \(h\), because the left
\(Q_P\)-action is simply transitive.
For the outer relation, replacing \(p\) by \(pq\)
and replacing \(p'\) by \(p'q^{-1}\) in its
other representative leads to the same equation
for \(h\), since \(h\) commutes with the right
action of \(Q\). For the inner relation,
replacing \(p'^{\mathrm{op}}\) by
\(p'^{\mathrm{op}}k=(k^{-1}p')^{\mathrm{op}}\)
changes \(h\) to \(hk\), the same as replacing
\(y\) by \(ky\). This verifies both relations.
The inverse is
\[
 y\longmapsto[p,[p^{\mathrm{op}},y]].
\]
Writing two choices of \(p\) in one local section
and applying the two contracted-product relations
shows independence of that choice. Both composites
are the identity by the unique equation \(hp'=p\).
Left translation of \(p\) by \(h_0\) changes \(h\)
to \(h_0h\), proving \(Q_P\)-equivariance.

All comparison maps are linear in the object
coordinate in a local torsor section. They preserve
the specified tensors there and hence after
descent. An action-compatible arrow \(u\) is sent
to \([p,x]\mapsto[p,u(x)]\), with inverse using
\(u^{-1}\); the comparison maps commute with it.
An isomorphism of torsors transports \(p,p'\)
and their unique ratios, and hence transports
both group sheaves and these same inverse maps.
Finally, every local section, quotient relation,
ratio and tensor map in the construction pulls
back to the corresponding one after any base
change. The inverse comparisons prove that
these are the required base-change isomorphisms.
\end{proof}

For completeness, write \(F_P(X)=P\times^QX\). Its module
and tensor operations have the following explicit formulas:
\[
 \begin{gathered}
 [p,x]+[pq,y]=[p,x+qy],\qquad r[p,x]=[p,rx],\\
 F_P(X)\otimes F_P(Y)\longrightarrow F_P(X\otimes Y),\\
 [p,x]\otimes[pq,y]\longmapsto[p,x\otimes qy].
 \end{gathered}
\]
The inverse tensor map sends
\([p,x\otimes y]\) to \([p,x]\otimes[p,y]\), and extends
linearly to sums of pure tensors. Changing the common section
\(p\) to \(pa\) changes each coordinate by \(a^{-1}\), which
is exactly the diagonal action on \(X\otimes Y\).
Thus both maps are independent of representatives, and both
composites fix every pure tensor. The unit comparison is
\[
 \mathcal O_S\xrightarrow{\sim}F_P(\mathcal O_S),
 \qquad r\longmapsto[p,r],\qquad[p,r]\longmapsto r,
\]
where \(Q\) acts trivially on the unit.

On the dual module the action is
\(q\lambda=\lambda\circ q^{-1}\). The inverse dual comparison
is determined by the evaluation formula
\[
 [p,\lambda]([pq,x])=\lambda(qx).
\]
It is independent of \(p\) and of the two representatives by
the contracted-product relation and the displayed dual action.
In a common frame it is the ordinary perfect evaluation;
the inverse sends a functional to its coefficient functional
in that frame. The two maps are inverse there and therefore
globally. In the same common frame, associativity, the symmetry
that exchanges two tensor factors, the unit diagrams and the
evaluation diagrams are the ordinary module diagrams. Their
two composites agree on the cover, so they agree after descent.
These formulas prove every tensor comparison used above.

For a base change \(S'\to S\), the module comparison is locally
\[
 r\otimes[p,x]\longmapsto[p_{S'},r\otimes x].
\]
In a pulled-back torsor frame its inverse is the ordinary
scalar-extension inverse. The transition action is the
scalar extension of the original action, so the inverse
local formulas agree on overlaps. Both composites are
the identity. The equations defining \(Q_P\), the two actions
on \(P^{\mathrm{op}}\), the tensor maps and both inverse
bitorsor comparisons pull back to their displayed formulas;
this proves their arbitrary-base-change compatibility.

The represented quotient in this theorem has a visible
test. Let \(\Gamma\) be free on \(t_0,t_1\), and let
\(Q\) be cyclic of order two, with both generators
mapping to its nonidentity element. On \(\mathbb Q^2\)
take \(t_0=\operatorname{diag}(2,1)\) and \(t_1=1\).
This is a \(\Gamma\)-representation, and
\(t_0^2\in N\) acts as \(\operatorname{diag}(4,1)\).
Since this differs from the identity on the first basis
vector, it lies outside the proved essential image
of inflation. This example tests the representation
category just specified; no additional geometric flag
condition is assigned to it.

Scan~12 explicitly retains the factorization
through its represented quotient. Our inverse action
and the bitorsor maps show how to retain that datum
when passing to the forms on page~13. In particular,
the object transported by a \(Q\)-torsor carries
the transported group \(Q_P\); the formula
\([p,h]\cdot[p,x]=[p,hx]\) supplies that action.
The automorphism-torsor construction, on the other
hand, uses automorphisms preserving an already
specified action, exactly as in the first part of
the theorem. For the distinction in a system of reflections,
compare Proposition~\ref{std:prop-twist} with the quotient
test on p.~\pageref{std:par-quotient}.
\subsection{Source readings and comparisons}
\subsubsection*{Unit vectors and the exact rigidification product}
\label{qrd:sf-unit-rigidification}

scan~5 of cote~72 proposes unit vectors on the distinguished
line; pages~17--18 discuss the invariant form and projective
rigidification \cite{GrothCote72}.
We identify its datum with the retained theorem by
\(\Theta=q^{-1}(1)\); the inverse sends the generating square
\(\Theta\) to \(1\). The covering algebra, its two torsor maps,
the tensor-product comparison and both projective line maps
are printed on p.~\pageref{qrd:case-unit-vectors}.
The Kummer input is the human result cited at its statement \cite{StacksKummerQuadraticC7}.

The categorical separation is proved by the product equivalence on
p.~\pageref{qrd:case-rigidification-product}. Its forward bundle
is \(E\otimes L^\vee\), its inverse is \(E_0\otimes L\), and
the two evaluations preserve the forms by
\[
 q(l^2)(\lambda\otimes\lambda)(q^{-1}(1))=\lambda(l)^2.
\]
The line action is retained, with inverse-dual action in the
rigidified factor. The version with trivial line action is
proved by the same displayed maps. No unspecified projective
lifting category is substituted for these defined groupoids.
The conflicting rank annotations on scan~17 are discussed on p.~\pageref{pin:sf-rigid-model}.

\begin{correction}[The invariant coefficients and the mixed signs]
\label{qrd:sf-invariant-signs}

Physical~17 writes the associated-reflection coefficient equation;
scan~18 derives the adjacent polar coefficient \(-c_{i+1}\)
and then prints positive adjacent mixed terms in the displayed
quadratic form. We retain the source's overwritten indices, the
literal upper bound in its coefficient product and the cancelled
lower part of the final group diagram.

Theorem~\ref{qrd:thm-invariant-forms} fixes every generator and
computes all invariant quadratic polynomial laws over every ring.
The parameter \(d\) obeys \(2d=\beta_0d=0\), and the source's
additional associated-reflection equation at the initial
generator cuts out exactly \(d=0\). Its inclusion and inverse
projection are printed after the proof. Thus the strong equation
and bare invariance are related by an explicit closed subscheme.
The displayed characteristic-two forms and their value at
\([a_1]\) show the extra parameter in the stated fixed-operator
problem. We do not assign either form unstated orthogonal
reflection data.

For the mixed-sign issue, the example over \(\mathbb Q\) with both
adjacent parameters equal to \(1\) satisfies the source's unit
coefficient conditions. Its positive-sign polynomial takes
values \(1\) and \(3\) at \(a_0\) and \(\tau_1a_0\).
The negative-sign polynomial takes value \(1\) at both.
The inverse coordinate map \(J(a_i)=(-1)^ia_i\) exchanges
the polynomials while conjugating the generators and changing
both adjacent covector signs. This proves the exact correction
in the fixed generator convention, and the precise comparison
with the other convention. The unit coefficient scaling has
the inverse maps \((c,d)\mapsto(c,d/c)\) and
\((c,e)\mapsto(c,ce)\).
\end{correction}

\subsubsection*{The pairing, its polar map and the quadric equations}
\label{qrd:sf-polar-pair}

Physical~11 first treats restriction from the annihilator of the
marked vector to the dual of the marked hyperplane, using
\(\rho=\ell(p)\); it then states a separate unit condition on
its parameter \(\beta\) for the quadratic comparison.
Proposition~\ref{qrd:prop-polar-pair} prints
\(r^{-1}(\lambda)=\lambda(1-p\ell/\rho)\), its two composites,
and the polar inverse pair \(r^{-1}b_Q,b_Q^{-1}r\).
The exact sequence~\eqref{qrd:eq-pairing-exact} computes the
kernel and cokernel without that localization.

For the second quadratic form the actual equation
\(Q'\phi=uQ\), with \(u\) a unit, gives equality of the
vanishing ideals. Our proof retains that equation.
The two affine charts for \(x_0^2+x_1x_2=0\) in
characteristic two prove smoothness and display the
nonzero polar kernel at the same time; the given polar map
therefore has no linear inverse in that example.
The point with coordinates \([1:0:0]\) has nonzero quadratic
value, which proves the stated assertion about that explicit
ambient embedding. We make no claim excluding other
mathematical correspondences.
The line/dual-quotient convention is the explicit double-dual
comparison following the opening definition
\cite{StacksProjectiveLinesQuadraticC7}.

\begin{correction}[The antipode and the unfinished zero-parameter calculation]
\label{qrd:sf-antipode}

Physical~9 retains the formula
\(-1_E+2p\ell/\rho\) below a cancelled argument, together
with a sign-verification note. Physical~10 prints its negative.
Physical~8 leaves the \(\beta=\rho=0\) bracket unfinished.
These source stages are read in the original images and
retained as such.

Theorem~\ref{qrd:thm-projective-kernel} proves the complete
kernel for its specified vector, covector and quadratic form.
For unit \(\rho\) and the displayed orthogonality identity,
its isomorphism with \(\mu_2\) gives the sign that fixes
both tensors. Multiplication by the scalar \(-1\)
proves equality of the two induced projective maps.
The negative matrix sends the tensors to their negatives;
surjectivity of \(\ell\) proves that both fixing equations
hold exactly on \(2=0\). The rational diagonal example
and the infinitesimal characteristic-two example verify
these assertions in the printed coordinates.
The polynomial kernel equations also apply when \(\rho\)
vanishes, with every datum still specified. We do not
assign missing tensors or a missing conclusion to the
unfinished source bracket.
\end{correction}

\subsubsection*{The represented quotient and the inverse transport maps}
\label{qrd:sf-represented-descent}

Physical~12 explicitly retains representations factoring through
its quotient, and scan~13 proposes reconstruction by torsors.
Physical~89--91 supplies the surrounding adapted-flag torsor
discussion, including sections that may coincide.
The ambiguous group indices and the unfinished broader source formulation are left as they stand.

Theorem~\ref{qrd:thm-represented-descent} supplies the exact
functors and inverse maps for finite locally free objects
with specified tensors. Inflation has precisely the
objects with trivial kernel action as its essential image;
the inverse quotient action is independent of every local
lift. The printed free-group representation exhibits a
specific nontrivial kernel action and is used in this
representation category only.
Transport by a \(Q\)-torsor has acting group
\(Q_P=P\times^Q Q\), with its displayed conjugation
relation. Both inverse bitorsor maps, all arrows, and the
module, tensor, unit, dual and base-change comparisons
are proved. The automorphism torsor preserves the already
specified action by its definition; both uses of torsors
are thereby related by their actual action maps.

Effective module descent is the human input
\cite{StacksDescent023NC7}; the torsor definition is
\cite{StacksTorsorsQuadraticC7}.  We credit Grothendieck's construction and those human inputs separately.
\section{The dual lines determined by the rank-one data}
\label{ldp:sec-line-duals}

The line identifications on scans~15 and~25--26 of cote~72 use
two specified maps: a tensor defining a rank-one operator and evaluation
between an adjacent pair. We keep their domains and inverse maps
separate in the following construction
\cite{GrothCote72}.

\begin{proposition}[Contraction, adjacent transport and the quotient line]
\label{ldp:prop-line-pairings}
Let $E$ be finite locally free on a scheme $X$, and let $L_i\subset E$
and $P_i\subset E^\vee$ be line subbundles, for $0\leq i\leq n$.
Suppose that $t_i\in\Gamma(X,L_i\otimes P_i)$ is a frame, and that
evaluation $L_i\otimes P_{i+1}\to\mathcal O_X$ is perfect for
$0\leq i\leq n-1$. Suppose $V=\bigoplus_{i=0}^nL_i$ is a subbundle.
Contraction of $t_i$ gives canonical inverse identifications
\begin{equation}
 q_i:P_i^\vee\xrightarrow{\sim}L_i,
 \qquad P_i\xrightarrow{\sim}L_i^\vee.
 \label{ldp:eq-contraction}
\end{equation}
The adjacent evaluation maps followed by $q_{i+1}$ give isomorphisms
$g_i:L_i\xrightarrow{\sim}L_{i+1}$ and a canonical isomorphism
\begin{equation}
 L_0\otimes\mathcal O_X^{n+1}\xrightarrow{\sim}V.
 \label{ldp:eq-chain}
\end{equation}
A frame $a_0$ of $L_0$ thereby determines frames $a_i,p_i$ such that
$t_i=a_i\otimes p_i$ and $p_{i+1}(a_i)=1$ in the stated adjacent range.
The chain itself requires only the frames $t_1,\ldots,t_n$; its
construction makes no use of $t_0$.

Independently, let $F\subset E$ have rank two and suppose evaluation
$e:F\to P_0^\vee$ is surjective. Put $\Delta=\ker e$. Then
\begin{equation}
 F/\Delta\xrightarrow{\sim}P_0^\vee,
 \qquad [x]\longmapsto(p\longmapsto p(x))
 \label{ldp:eq-quotient-dual}
\end{equation}
is canonical. For a frame $p_0$ of $P_0$, the fiber
$\{x\in F:p_0(x)=1\}$ is a torsor under $\Delta$. All these maps,
their inverses and their coefficient formulas commute with compatible
bundle isomorphisms and arbitrary scheme pullback.
\end{proposition}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection\label{ldp:proof-line-pairings}
On a simultaneous line chart write $t_i=u_i\ell_i\otimes p_i^0$,
where $u_i$ is a unit. The contraction and its inverse are
\[
 q_i(v(p_i^0)^\vee)=u_i v\ell_i,
 \qquad q_i^{-1}(w\ell_i)=u_i^{-1}w(p_i^0)^\vee.
\]
Both composites are the identity. The other map in
\eqref{ldp:eq-contraction} sends $p\in P_i$ to the functional
\[
 \ell\longmapsto q_i^{-1}(\ell)(p).
\]
In the displayed frames it sends $v p_i^0$ to
$u_i^{-1}v\ell_i^\vee$; its inverse sends
$w\ell_i^\vee$ to $u_iw p_i^0$. These formulas also identify the map
as the inverse of the dual of $q_i$, using the evaluation isomorphism
$P_i\to P_i^{\vee\vee}$. If the two frames are replaced by
$r\ell_i,s p_i^0$, then $u_i$ is replaced by $u_i/(rs)$.
Substitution gives the same maps on the original tensors and vectors.
Thus the maps and their inverses agree on intersections of charts.

Write $A_i:L_i\to P_{i+1}^\vee$ for evaluation:
$A_i(\ell)(p)=p(\ell)$. Perfectness makes it an isomorphism. If
$p_{i+1}^0(\ell_i)=w_i$, then $w_i$ is a unit and
\[
 A_i(v\ell_i)=w_i v(p_{i+1}^0)^\vee,
 \qquad A_i^{-1}(v(p_{i+1}^0)^\vee)=w_i^{-1}v\ell_i.
\]
Consequently $g_i=q_{i+1}A_i$ has the inverse
$A_i^{-1}q_{i+1}^{-1}$, with coefficient $u_{i+1}w_i$ and its
inverse in these local frames. Put $G_0=\operatorname{id}_{L_0}$ and
$G_j=g_{j-1}\cdots g_0$. With $e_0,\ldots,e_n$ the standard basis,
the maps in \eqref{ldp:eq-chain} and its inverse are
\begin{equation}
 \ell\otimes e_j\longmapsto G_j(\ell),\qquad
 \sum_{j=0}^n\ell_j\longmapsto
       \sum_{j=0}^nG_j^{-1}(\ell_j)\otimes e_j.
 \label{ldp:eq-chain-inverse}
\end{equation}
The direct-sum projections recover every $\ell_j$, so both composites
are the identity. Only $q_1,\ldots,q_n$ occur here, which proves the
stated scope when no frame $t_0$ has been given.

Set $a_j=G_j(a_0)$ and choose the unique $p_j$ with
$t_j=a_j\otimes p_j$ at each framed index. The equality
$q_{i+1}^{-1}(a_{i+1})=A_i(a_i)$, evaluated on $p_{i+1}$, gives
$p_{i+1}(a_i)=1$. Conversely these equations and the prescribed
$t_{i+1}$ force $a_{i+1}=g_i(a_i)$, so they recover the same frames.
For $n=0$, the adjacent list is empty and \eqref{ldp:eq-chain-inverse}
is the usual line tensor identity.

Since $P_0^\vee$ is a line, the surjection $e$ splits on every line
chart: choose $x_0\in F$ with $e(x_0)$ equal to the chosen basis.
Every $x\in F$ has the unique expression
\[
 x=\bigl(x-e(x)x_0\bigr)+e(x)x_0\in\Delta\oplus\mathcal O_Xx_0,
\]
where $e(x)$ denotes its coefficient in that basis. This proves that
$\Delta$ is a line subbundle. The inverse of
\eqref{ldp:eq-quotient-dual} sends a local functional $v$ to the class
of any local lift $x$ with $e(x)=v$. Two lifts differ by $\Delta$,
so their classes agree. The resulting local maps therefore glue.
Applying $e$ to a lift gives $v$, and the class of any lift of $e(x)$
is $[x]$. These are the two inverse identities, independent of a
splitting of the original row.

The frame $p_0$ identifies $P_0^\vee$ with $\mathcal O_X$ by
$\alpha\mapsto\alpha(p_0)$. Its fiber over $1$ has local origins
$x_0$ as above. The maps
\[
 \Delta\longrightarrow e^{-1}(p_0^\vee),\quad d\longmapsto x_0+d,
 \qquad x\longmapsto x-x_0
\]
are inverse. Two points of that fiber have a unique difference in
$\Delta$, since their evaluations are the same. Changing the origin
to $x_0+d_0$ changes the coordinate to $d-d_0$, giving the usual
translation transition and its inverse. If the frame is changed to
$p_0'=r p_0$, multiplication by $r^{-1}$ sends the old fiber to the
new one, with inverse multiplication by $r$; it also transports the
kernel action by that same scalar.

A compatible bundle isomorphism $f:E\to E'$ transports a functional
by $(f^{-1})^\vee$, so $((f^{-1})^\vee p)(fx)=p(x)$.
This equality and preservation of $t_i$ prove that the contraction,
adjacent, quotient and torsor diagrams commute. Their inverses use
$f^{-1}$ and the reverse line maps, giving both inverse transports.
For pullback, the exact line-dual comparison is
\[
 f^*(P_i^\vee)\longrightarrow(f^*P_i)^\vee,
 \qquad s\otimes\alpha\longmapsto
       (t\otimes p\longmapsto st\,f^*(\alpha(p))).
\]
Its inverse sends a functional to its coefficient in a pulled-back
line frame, tensored with the old dual frame. The two maps fix that
basis and its dual, hence are inverse on every chart and glue.
Every coefficient $u_i,w_i$ stays a unit after pullback. The explicit
split expression for $F$ also pulls back with its inverse, identifying
the new kernel and quotient. Thus arbitrary pullback preserves the
stated maps and their inverse identities; no flatness hypothesis is
needed. Empty schemes have the unique corresponding data and maps.
\end{proof}

\paragraph{The quotient has the dual line in a concrete example.}
On $X=\mathbf P^1_{\mathbf Q}$ put $L=\mathcal O(1)$ and
$E=\mathcal O\oplus L\oplus L$. Let $L_0,L_1$ be the two displayed
copies of $L$. Embed $P_0=L^\vee$ as the first $L$-coordinate functional,
and $P_1=L^\vee$ as the sum of the two $L$-coordinate functionals.
The tensors $t_i$ are the canonical unit sections of
$L_i\otimes P_i\simeq\mathcal O$. Evaluation $L_0\otimes P_1$ is
the ordinary line evaluation, with its unit coefficient. Here
\[
 F=\{(r,\ell,-\ell)\},\qquad \Delta=\{(r,0,0)\},
\]
and the quotient map and inverse are
\[
 [(r,\ell,-\ell)]\longmapsto\ell,
 \qquad \ell\longmapsto[(0,\ell,-\ell)].
\]
Thus $F/\Delta\simeq L=P_0^\vee$ through precisely
\eqref{ldp:eq-quotient-dual}.

There is no isomorphism $P_0\simeq L$ in this example. On the two
affine charts with coordinate $t$ and $t^{-1}$, choose frames with
$\ell_\infty=t\ell_0$ for $L$. Their dual frames obey
$p_\infty=t^{-1}p_0$. An isomorphism would have unit coefficients
$v_0\in\mathbf Q[t]^\times$ and
$v_\infty\in\mathbf Q[t^{-1}]^\times$, satisfying
$v_\infty t=t^{-1}v_0$. Polynomial degrees show that units in each
of these two polynomial rings are nonzero constants. The equation
would therefore say $t^2=v_0/v_\infty$, impossible in
$\mathbf Q[t,t^{-1}]$. This proves the claimed obstruction through
the actual transition maps. In particular a rank-one tensor frame
and the adjacent pairings do not turn a line into its own dual; they
give exactly the typed isomorphisms proved above.

\section{The central sign in an odd quadratic module}
\label{oqs:sec-odd-quotient}

The odd-dimensional comparison on scan~20 of cote~72 uses the
central scalar sign and the determinant. We prove that comparison over
an explicit all-base class of quadratic modules, including its
characteristic-two convention
\cite{GrothCote72}.

For odd $m=2r+1\geq1$ and a quadratic polynomial
\[
 q(x)=\sum_i a_i x_i^2+\sum_{i<j}b_{ij}x_ix_j,
\]
let $B_q$ be its polar matrix, with diagonal $2a_i$ and off-diagonal
entries $b_{ij}$. In the universal integer coefficient ring define
$d(q)$ by $2d(q)=\det B_q$. The proof below establishes that this is
an integer polynomial, so its evaluation uses no division by $2$ in
the base ring. For a rank-$m$ bundle it gives a section
\[
 \delta(q)\in(\det E^\vee)^{\otimes2}.
\]
In this section an \emph{odd regular quadratic module} means such a
bundle and quadratic law for which this section is a frame.

\begin{theorem}[Odd-rank determinant splitting]
\label{oqs:thm-odd-quotient}
For an odd regular quadratic module, let $\operatorname{GO}(q)$
consist of pairs $(g,c)$ with $g$ a bundle automorphism, $c$ a unit,
and $q(gx)=c q(x)$ as quadratic laws. Let $\operatorname O(q)$ have
$c=1$, and let $\operatorname{SO}(q)$ be its subgroup with determinant
$1$. The multiplier $c$ is unique and
\begin{equation}
 (\det g)^2=c^{2r+1}.
 \label{oqs:eq-determinant}
\end{equation}
There are canonical group-functor isomorphisms
\begin{equation}
 \operatorname{GO}(q)\xrightarrow{\sim}
       \operatorname{SO}(q)\times\mathbf G_m,
 \qquad (g,c)\longmapsto(a^{-1}g,a),
 \label{oqs:eq-GO}
\end{equation}
where $a=\det(g)/c^r$, and
\begin{equation}
 \operatorname O(q)\xrightarrow{\sim}
       \operatorname{SO}(q)\times\mu_2,
 \qquad g\longmapsto((\det g)^{-1}g,\det g).
 \label{oqs:eq-O}
\end{equation}
Their inverses are $(h,a)\mapsto(ah,a^2)$ and
$(h,\epsilon)\mapsto\epsilon h$. Consequently the fppf sheaf
quotients $\operatorname{GO}(q)/\mathbf G_m$ and
$\operatorname O(q)/\mu_2$, with their specified scalar inclusions,
are canonically $\operatorname{SO}(q)$. The same formulas identify the
point quotients at every test scheme. For an isometry $\tau$ with
$\det\tau=-1$, its representative in this special orthogonal quotient
is $-\tau$. All maps and inverse maps are natural under isomorphism
of quadratic modules and arbitrary base change.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection\label{oqs:proof-odd-quotient}
Reduce the universal polar matrix modulo $2$. It is a symmetric matrix
with zero diagonal, of odd size. In its determinant expansion the term
indexed by a permutation equals the term indexed by its inverse:
symmetry reverses each factor, and the signs agree. Distinct inverse
pairs cancel in characteristic two. An inverse-fixed permutation is
an involution; on an odd finite set it has a fixed index, whose diagonal
factor is zero. Hence the determinant vanishes as a polynomial modulo
$2$. Every integer coefficient of $\det B_q$ is even, giving the
unique polynomial $d(q)$ in the integer polynomial ring.

For a matrix $G$ of independent variables, the polynomial identity
$B_{q\circ G}=G^{\mathsf t}B_qG$ gives
\[
 2d(q\circ G)=2(\det G)^2d(q).
\]
Multiplication by $2$ is injective in this universal integer polynomial
ring. Cancelling there proves the universal identity
\begin{equation}
 d(q\circ G)=(\det G)^2d(q).
 \label{oqs:eq-half-discriminant-change}
\end{equation}
It therefore holds upon specialization over every ring, including rings
in which $2$ is a zero divisor. Similarly homogeneity gives
$d(cq)=c^m d(q)$.

If a local basis is changed by $G$, its dual volume is multiplied by
$(\det G)^{-1}$. Equation
\eqref{oqs:eq-half-discriminant-change} says exactly that
$d(q)$ times the square of this dual volume is unchanged. This proves
the claimed global section and its inverse coordinate description:
in any frame its coefficient is the evaluated universal polynomial.
The section is a frame precisely when these coefficients are units.
These descriptions also prove its arbitrary pullback compatibility.

The coefficients of $q$ generate the unit ideal locally. Indeed
$d(q)$ is a homogeneous polynomial of positive degree in those
coefficients, and hence lies in their ideal. Since $d(q)$ is a unit,
that ideal is the whole ring. If $cq=c'q$, multiplication of every
coefficient by $c-c'$ is zero. A linear combination equal to $1$
then gives $c-c'=0$, proving uniqueness of the multiplier.
Applying \eqref{oqs:eq-half-discriminant-change} to $q\circ g=cq$
and cancelling the unit local coefficient of $\delta(q)$ proves
\eqref{oqs:eq-determinant}. Because determinant on the invertible
line $\det E$ is a scalar, these local identities agree globally.

Set $a=(\det g)c^{-r}$. Equation
\eqref{oqs:eq-determinant} gives $a^2=c$. Also
$\det g=a c^r=a^{2r+1}=a^m$. Thus $h=a^{-1}g$ satisfies
$q(hx)=a^{-2}c q(x)=q(x)$ and
$\det h=a^{-m}\det g=1$. It belongs to $\operatorname{SO}(q)$.
Conversely $(h,a)$ gives $(ah,a^2)$ with the required multiplier and
determinant $a^m$. Extraction recovers
$a^m/(a^2)^r=a$ and then $h$; reconstruction from $(g,c)$ recovers
$g$ and $a^2=c$. These are both inverse identities.

Multipliers and determinants multiply under composition, so the scalar
$a$ multiplies too. Scalars commute with all bundle automorphisms;
hence $(a^{-1}g)(a'^{-1}g')=(aa')^{-1}gg'$. This proves that
\eqref{oqs:eq-GO} is an isomorphism of groups on every test scheme.
For $c=1$, the equation says $\det g\in\mu_2$, and the restriction
is exactly \eqref{oqs:eq-O}. Conversely for $\epsilon^2=1$,
$q(\epsilon hx)=q(x)$ and
$\det(\epsilon h)=\epsilon^{2r+1}=\epsilon$. The displayed inverse
again gives both composites. The scalar inclusion of $\mu_2$ is
central and its determinant is the identity on $\mu_2$; in particular
it is a split injection, also over characteristic two.

The quotient maps can now be given before taking sheafification.
A scalar class of $(g,c)$ is sent to $a^{-1}g$, and a scalar class of
an isometry $g$ is sent to $(\det g)^{-1}g$. Replacing $(g,c)$ by
$(ug,u^2c)$ replaces $a$ by $u a$, so the first expression is
unchanged. Replacing an isometry by $\epsilon g$ replaces its
determinant by $\epsilon\det g$, so the second is unchanged too.
The inverse sends $h$ to the class of $(h,1)$, or to the class of $h$.
The product decompositions just proved show both inverse identities
on every test scheme. Thus the point-quotient functors are already
isomorphic to the represented sheaf $\operatorname{SO}(q)$.
Sheafifying these exact maps gives the asserted fppf quotients with the
same inverses; no separate lifting assumption on a quotient point is
being made. At $\det\tau=-1$, the second formula is $-\tau$, as
asserted. Its determinant is $(-1)^m(-1)=1$, and it has the same
scalar projective class as $\tau$.

A quadratic-module isomorphism transports $g$ by conjugation and leaves
$c$ and $\det g$ unchanged. Each formula in
\eqref{oqs:eq-GO}--\eqref{oqs:eq-O} consequently commutes with it;
the inverse transport is conjugation by the inverse isomorphism.
Under any base change the determinant and multiplier are their pulled-
back scalars, and the same is true of $a$ and its inverse. The quadratic
law and the half-discriminant specialize by their integer polynomial
formulas. Thus every map, inverse, scalar inclusion and quotient
comparison commutes with arbitrary base change, and the local bundle
formulas glue. In rank one the equations give
$\operatorname{GO}(q)=\mathbf G_m$, $\operatorname O(q)=\mu_2$
and $\operatorname{SO}(q)=1$, with the same maps. Over the zero ring
or empty scheme the uniquely defined maps retain both inverse
identities.
\end{proof}

\paragraph{The characteristic-two quadratic convention.}
For every $q$, polarization sends a quadratic isometry to an isometry
of its polar bilinear form: expanding
$q(gx+gy)-q(gx)-q(gy)$ proves the equality with $B_q(x,y)$.
This defines the actual inclusion of group functors
$\operatorname O(q)\to\operatorname O(B_q)$, with the same underlying
linear maps. Over $k=\mathbf F_2(t)$ take
\[
 q(x_0,x_1,x_2)=x_0^2+x_1x_2.
\]
Its universal half-discriminant specializes to $-1=1$, so it is in the
proved class. Its polar matrix has only the two entries
$B_{12}=B_{21}=1$. The matrix $g=\operatorname{diag}(t,1,1)$
therefore preserves $B_q$. But
\[
 q(gx)-q(x)=(t^2-1)x_0^2,
\]
which is nonzero already at $x=(1,0,0)$ in this field. Thus the displayed
inclusion is not surjective here, by its actual failed quadratic
identity. The quotient theorem uses the quadratic isometry group
specified above. Its projective quotient has been identified by exact
maps; an additional assertion about every abstract quadric automorphism
is not part of this theorem.
\subsection{Source readings and comparisons}
\subsubsection*{The domains of the line pairings}
\label{ldp:sf-line-duals}
The source is cote~72, scans~15, 25 and~26 (archive sheets~14, 24 and~25). Grothendieck's
adjacent evaluation has domain $L_i\otimes P_{i+1}$, with
$0\leq i<n$. His rank-one factorization supplies a frame of
$L_i\otimes P_i$ on the strict indices. The inverse contraction in
Proposition~\ref{ldp:prop-line-pairings} is the exact map that identifies
$P_i$ with $L_i^\vee$ \cite{GrothCote72}.
The chain construction uses the tensor frames at indices $1,\ldots,n$;
it requires no extra strictness at index zero. This preserves the
nonstrict initial-operator option in the preceding source definitions.

Primes and dual signs on~15 are overwritten. One line compares $L'_i$ with $L_i^{\prime\vee}$; the pairing proved here does not depend on that notation. On~26 the normalization range is printed through $i=n$, although its adjacent
functional would then have index $n+1$ beyond the defined family.
The range of the actual adjacent evaluation ends at $n-1$.
The parenthesis there identifies $F/\Delta$ with $L'_0$.
The displayed evaluation instead gives
$[x]\mapsto(p\mapsto p(x))$ into $(L'_0)^\vee$; the local-lift inverse
and the projective-line example in the proof verify the exact
replacement, including the obstruction to a line isomorphism with
$L'_0$ in that example. The last sentence on~26 is unfinished.

 Grothendieck receives credit for
the source constructions.
\subsubsection*{The scalar sign and the regular quadratic group}
\label{oqs:sf-odd-quotient}
Physical~20 of cote~72 (archive sheet~19) treats even $n\geq2$, hence the
odd-rank module $V$. It displays the scalar-sign decomposition and
maps the generators to $-\tau_i$ in the special orthogonal group
\cite{GrothCote72}. Theorem~\ref{oqs:thm-odd-quotient}
proves the exact regular quadratic-module scope using the integral
half-discriminant as a frame, and constructs the full multiplier and
determinant inverse maps.

The selected target is the projective quotient defined by the scalar
inclusion. No unproved identification with every automorphism of the
abstract quadric is selected from the adjacent source discussion.
For this proved scope the group decompositions already supply global
sections of the quotient maps: both the point quotients and their
fppf sheafifications identify with $\operatorname{SO}(q)$ through the
same maps.

In characteristic two the proof gives the identity-matrix
inclusion from quadratic isometries to polar-bilinear isometries and
an explicit matrix outside its image. Thus the group convention is
verified by an actual preservation equation and its failure, rather
than an untyped change of group. Grothendieck's source statement is credited above.

\section{Adjacent products and the normalized trace equation}
\label{apt:sec-adjacent-products}

The adjacent-plane calculation on scan~29 of cote~72 is integral
until a later division by eigenvalue differences. We specify that open
locus and retain the factor on the right-hand side of the normalized
equation. The cancelled calculation on~31 and the later coordinates
on~92,94 remain separate source stages
\cite{GrothCote72}.

\begin{proposition}[The product, its projective trace and its change of parameter]
\label{apt:prop-adjacent-product}
Let $R$ be a commutative ring, $\lambda_0,\lambda_1\in R^\times$ and
$\beta\in R$. On the specified basis of $R^2$, put
\[
 \tau_0=\begin{pmatrix}\lambda_0&\beta\\0&1\end{pmatrix},
 \qquad \tau_1=\begin{pmatrix}1&0\\1&\lambda_1\end{pmatrix}.
\]
Their two products are
\begin{align}
 M=\tau_0\tau_1&=
   \begin{pmatrix}\lambda_0+\beta&\beta\lambda_1\\1&\lambda_1\end{pmatrix},\\
 N=\tau_1\tau_0&=
   \begin{pmatrix}\lambda_0&\beta\\\lambda_0&\lambda_1+\beta\end{pmatrix},
 \label{apt:eq-products}
\end{align}
with $N=\tau_1M\tau_1^{-1}$. Each has trace
$\lambda_0+\lambda_1+\beta$ and determinant $\lambda_0\lambda_1$.
For an invertible rank-two operator, the function
\begin{equation}
 A(M)=\frac{\operatorname{tr}(M)^2}{\det M}-2
 \label{apt:eq-projective-trace}
\end{equation}
is invariant under $M\mapsto uPMP^{-1}$ for units $u$ and invertible
$P$. It descends to the projective-linear fppf quotient through its
local matrix lifts.

Put $\mu_i=\lambda_i-1$ and $m=\mu_0\mu_1$. For any $k\in R$,
$A(M)=k$ is exactly
\begin{equation}
 \beta^2+2(\lambda_0+\lambda_1)\beta
       +\lambda_0^2+\lambda_1^2-k\lambda_0\lambda_1=0.
 \label{apt:eq-integral-equation}
\end{equation}
On the open locus $D(m)$, the change $\beta=mx$, with inverse
$x=m^{-1}\beta$, identifies this solution functor with
\begin{equation}
 x^2+\frac{2(\lambda_0+\lambda_1)}{m}x
 +\frac{\lambda_0^2+\lambda_1^2}{m^2}
 -\frac{k\lambda_0\lambda_1}{m^2}=0.
 \label{apt:eq-normalized-equation}
\end{equation}
The product, inverse, quotient and parameter maps commute with every
scalar extension at the stated loci.
\end{proposition}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection\label{apt:proof-adjacent-product}
Multiplication of the two rows and columns gives
\eqref{apt:eq-products}. The operator inverses, verified by multiplying
in both orders, are
\[
 \tau_0^{-1}=
 \begin{pmatrix}\lambda_0^{-1}&-\beta\lambda_0^{-1}\\0&1\end{pmatrix},
 \qquad
 \tau_1^{-1}=\begin{pmatrix}1&0\\-\lambda_1^{-1}&\lambda_1^{-1}\end{pmatrix}.
\]
In particular
\begin{align*}
 M^{-1}&=\frac1{\lambda_0\lambda_1}
   \begin{pmatrix}\lambda_1&-\beta\lambda_1\\-1&\lambda_0+\beta\end{pmatrix},\\
 N^{-1}&=\frac1{\lambda_0\lambda_1}
   \begin{pmatrix}\lambda_1+\beta&-\beta\\-\lambda_0&\lambda_0\end{pmatrix}.
\end{align*}
The diagonal entries of either product with its proposed inverse are
$1$, and the off-diagonal entries cancel. The first inverse is also
$\tau_1^{-1}\tau_0^{-1}$ and the second is
$\tau_0^{-1}\tau_1^{-1}$. Associativity gives
$\tau_1M\tau_1^{-1}=\tau_1\tau_0=N$; the reverse conjugation is
by $\tau_1^{-1}$. Summing the diagonal entries gives the stated trace,
and direct two-by-two determinants give
$\lambda_1(\lambda_0+\beta)-\beta\lambda_1
 =\lambda_0\lambda_1$, with the same cancellation for $N$.

Summing matrix entries over a commutative ring proves
$\operatorname{tr}(AB)=\operatorname{tr}(BA)$ by interchanging the
two indices. Hence conjugation preserves the trace; multiplicativity
of determinant gives preservation of determinant too. Multiplication
by $u$ multiplies the rank-two trace by $u$ and determinant by $u^2$.
Substitution in \eqref{apt:eq-projective-trace} proves the assertion.
It also proves invariance under a change of local basis of a rank-two
bundle, since that change is conjugation.

On a local matrix representative $g$ of a section of the fppf sheaf
quotient $\operatorname{GL}_2/\mathbf G_m$, assign the function
$\operatorname{tr}(g)^2/\det g-2$. On a common refinement of two lifts,
they differ by a scalar unit, so their functions agree by the calculation
just proved. They glue uniquely as a function in the structure sheaf.
A different cover or lift gives the same function by the same refinement
calculation. Pulling back a lift pulls back the function, since its
numerator and denominator are polynomial expressions and a unit inverse.
This is the asserted natural quotient function. Conjugation of a
quotient section does not change it, by the already proved identity.

Substituting the trace and determinant into $A(M)=k$ and multiplying
by the unit $\lambda_0\lambda_1$ gives
\[
 (\lambda_0+\lambda_1+\beta)^2
      -2\lambda_0\lambda_1-k\lambda_0\lambda_1=0.
\]
Its expansion is exactly \eqref{apt:eq-integral-equation}; the
mixed term $2\lambda_0\lambda_1$ cancels. Thus both implications
hold over every $R$.

If $m$ is a unit, each $\mu_i$ is a unit, with inverse
$\mu_1m^{-1}$ or $\mu_0m^{-1}$ respectively. Substitution
$\beta=mx$ gives $m^2$ times the left side of
\eqref{apt:eq-normalized-equation}. Since $m^2$ is a unit, the two
equations are equivalent. For the full coordinate-algebra comparison put
\[
 \Lambda=\mathbf Z[\lambda_0^{\pm1},\lambda_1^{\pm1},k],
 \qquad \Lambda_m=\Lambda[m^{-1}],
\]
and denote the two polynomials by $F(B)$ and $G(X)$. The inverse maps are
\begin{align}
 \Lambda_m[B]/(F)&\longrightarrow\Lambda_m[X]/(G),&B&\longmapsto mX,\\
 \Lambda_m[X]/(G)&\longrightarrow\Lambda_m[B]/(F),&X&\longmapsto m^{-1}B.
 \label{apt:eq-parameter-algebras}
\end{align}
The identities $F(mX)=m^2G(X)$ and $G(m^{-1}B)=m^{-2}F(B)$ prove
that both maps are well defined. Their composites fix the coefficient
ring and its polynomial generator, hence are the identity. Evaluation
over any $\Lambda_m$-algebra gives exactly the pointwise parameter maps
and their inverses. For a coefficient map $R\to S$, the actual tensor-localization maps are
\[
 S\otimes_R R[m^{-1}]\longrightarrow S[m_S^{-1}],
 \qquad s\otimes(r/m^j)\longmapsto sf(r)/m_S^j,
\]
with inverse $s/m_S^j\mapsto s\otimes m^{-j}$.
The tensor balancing and the defining equality of fractions give
well-defined maps; both composites fix all displayed fractions.
Similarly the polynomial-quotient comparison sends
$s\otimes[B^j]\mapsto s[B^j]$, with inverse
$[\sum s_jB^j]\mapsto\sum s_j\otimes[B^j]$.
The relation $F_S=0$ is the image of $F=0$, so both maps descend and
are inverse. Applying these maps to the two generator substitutions
in \eqref{apt:eq-parameter-algebras} gives the same substitutions
with the target coefficients. These identities prove all stated
scalar-extension comparisons.
The zero ring has its unique data and satisfies the same formulas.
\end{proof}

\paragraph{The missing factor and the division locus.}
Over $\mathbf Q$, choose
\[
 \lambda_0=2,\quad\lambda_1=3,\quad \beta=x=0,\quad k=13/6.
\]
Then $m=2$, $A(M)=13/6$, and the constant term of
\eqref{apt:eq-normalized-equation} is
$13/4-(13/6)(6/4)=0$. Replacing its last term by $-k$ instead gives
$13/4-13/6=13/12\ne0$. This witnesses the omitted factor in the
normalized source display. Over $\mathbf Z$ with both $\lambda_i=-1$,
the original matrices are invertible, but $m=4$. The proposed coordinate
substitution is $\beta=4x$ and misses $\beta=1$. At this value the
original equation has $k=A(M)=-1$. Thus this solution of the integral
equation has no integer normalized coordinate. Here $D(m)$ is exactly the locus on which $x$ and $\beta$
are interchangeable as affine coordinates.

\paragraph{The adjacent coefficient in the later source coordinates.}
\label{apt:case-source-shift}
Suppose $(s_0,\ldots,s_{n+1})$ is the displayed basis,
$a_i=s_{i+1}-s_i$, and the later functional is
\[
 \ell_i=s_i^\vee+\lambda_i s_{i+1}^\vee
            +(1+\alpha_i)\sum_{j\geq i+2}s_j^\vee.
\]
Evaluation on $a_{i+1}=s_{i+2}-s_{i+1}$ gives
\begin{equation}
 \beta_i=1+\alpha_i-\lambda_i,
 \qquad \alpha_i=\beta_i+\lambda_i-1.
 \label{apt:eq-source-shift}
\end{equation}
The two affine substitutions are inverse, and coefficient substitution
proves their naturality under every scalar extension. Direct composition
of the rank-one maps gives
\[
 (I+a_i\ell_i)(I+a_{i+1}\ell_{i+1})
  =I+a_i\ell_i+a_{i+1}\ell_{i+1}
       +\beta_i a_i\ell_{i+1}.
\]
In these coordinates the coefficient $\alpha_i-\lambda_i$ omits $1$.
For $n=1$, the rational values $\lambda_0=2$, $\lambda_1=3$,
$\alpha_0=1$ give $\beta_0=0$ and product
$\left(\begin{smallmatrix}2&0\\1&3\end{smallmatrix}\right)$.
Changing only the cross-term coefficient from $0$ to $-1$, keeping the
two original operators fixed, gives
$\left(\begin{smallmatrix}1&-2\\1&3\end{smallmatrix}\right)$.
Their difference is the nonzero map $-a_0\ell_1$. This comparison
concerns the cross term in the expanded product; changing the parameter
in the original operator would change its other occurrences as well.
For the two bases see Proposition~\ref{mf:prop-coordinate}.
For the return on the entire marked module see
Theorem~\ref{op:thm-cubic}. The cancelled calculation is discussed
on p.~\pageref{apt:sf-adjacent-products}.

\section{Hermitian invariance and the alternating conjugation}
\label{hrc:sec-hermitian-recurrence}

The Hermitian calculation on scan~28 and~30 uses the eigenvalue
differences as divisors. We retain those units, fix which variable is
linear, and prove the complete coordinate correspondence. This gives
the exact recurrence, its inverse Gram-matrix construction and the
source's normalized product formula
\cite{GrothCote72}.

Let $R$ be a commutative ring with involution $a\mapsto\bar a$.
Write $R^{\mathrm{fix}}=\{a:\bar a=a\}$ and $N(a)=a\bar a$.
Let $n\geq0$ and let $V$ be free on $a_{-1},a_0,\ldots,a_n$. Choose units $\lambda_i$
with $\lambda_i\bar\lambda_i=1$ and assume that
$\mu_i=\lambda_i-1$ is a unit. Define linear forms $\ell_i$ by
\[
 \ell_i(a_{i-1})=1,\qquad \ell_i(a_i)=\mu_i,
 \qquad \ell_i(a_{i+1})=\beta_i\quad(i<n),
\]
with all other pairings zero, and put $\tau_i=I+a_i\ell_i$.
A Hermitian form here is linear in its first variable, conjugate-linear
in its second, and satisfies $\varphi(y,x)=\overline{\varphi(x,y)}$.
We require $\varphi(a_{-1},a_{-1})=0$.

\begin{theorem}[The exact Hermitian recurrence]
\label{hrc:thm-hermitian-recurrence}
For such a form, put $c_i=\varphi(a_i,a_i)$.
Invariance under every $\tau_i$ is equivalent to the equations
\begin{equation}
 c_i\ell_i(x)-\mu_i\varphi(x,a_i)=0
       \qquad(0\leq i\leq n,\ x\in V).
 \label{hrc:eq-invariance}
\end{equation}
Put $d_i=c_i/\mu_i$. Then the complete coefficient description is
\begin{equation}
 \varphi(a_{i-1},a_i)=d_i,
 \qquad d_{i+1}=\overline{\beta_i}\,\overline{d_i}\quad(0\leq i<n),
 \label{hrc:eq-recurrence}
\end{equation}
with zero distant pairings, diagonal entries $c_i=\mu_i d_i$, and
opposite adjacent entries $\overline{d_i}$. Conversely any $d_0\in R$
whose recursively defined $d_i$ have $\mu_i d_i\in R^{\mathrm{fix}}$
determines exactly one such invariant Hermitian form. These are inverse
coefficient and Gram-matrix maps.

Writing $\sigma$ for the involution, the closed recurrence is
\begin{equation}
 d_j=\left(\prod_{h=0}^{j-1}\sigma^{j-h}(\beta_h)\right)
                   \sigma^j(d_0).
 \label{hrc:eq-closed-recurrence}
\end{equation}
In particular odd iterates conjugate the initial coefficient.
For $\zeta_i=\beta_i/(\mu_i\mu_{i+1})$, one has
\begin{equation}
 c_{i+1}=N(\mu_{i+1})\overline{\zeta_i}\,c_i.
 \label{hrc:eq-c-recurrence}
\end{equation}
Given $c_i\in R^{\mathrm{fix}}$, the next coefficient is fixed exactly
when $c_i(\zeta_i-\overline{\zeta_i})=0$.
When each $\zeta_i$ is fixed, the resulting exact formulas are
\begin{align}
 c_i&=c_0N(\mu_1\cdots\mu_i)\prod_{h<i}\zeta_h,
 \label{hrc:eq-norm-product}\\
 d_i&=c_0N(\mu_1\cdots\mu_{i-1})\overline{\mu_i}
                  \prod_{h<i}\zeta_h\quad(i\geq1),
 \qquad d_0=c_0/\mu_0.
 \label{hrc:eq-adjacent-product}
\end{align}
Every construction commutes with involution-compatible ring maps and
with marked changes of the specified basis. These assertions compare
construction and extraction over each target ring; they assert no
isomorphism between a tensor product of an old fixed-subring or
invariant-solution module and all new solutions.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection\label{hrc:proof-hermitian-recurrence}
The relation $\ell_i(a_i)=\mu_i$ gives
$(a_i\ell_i)^2=\mu_i a_i\ell_i$. Thus
\[
 \tau_i^{-1}=I-\lambda_i^{-1}a_i\ell_i
\]
is an inverse in both orders, since $1+\mu_i=\lambda_i$.
Also $\tau_i(a_i)=\lambda_i a_i$.
If $\varphi$ is invariant, evaluate at $(x,a_i)$:
\[
 \overline{\lambda_i}\varphi(x,a_i)
  +\overline{\lambda_i}\,c_i\ell_i(x)=\varphi(x,a_i).
\]
Multiplying by the unit $\lambda_i$ gives exactly
\eqref{hrc:eq-invariance}. This necessity uses no cancellation of $c_i$.

Conversely suppose these equations hold. Because $\mu_i$ is a unit,
\[
 \varphi(x,a_i)=d_i\ell_i(x),\qquad
 \varphi(a_i,y)=\overline{d_i}\,\overline{\ell_i(y)}.
\]
Expansion in the two variables gives
\begin{align*}
 \varphi(\tau_i x,\tau_i y)-\varphi(x,y)
  &=\ell_i(x)\varphi(a_i,y)
       +\overline{\ell_i(y)}\varphi(x,a_i)
       +\ell_i(x)\overline{\ell_i(y)}c_i\\
  &=\ell_i(x)\overline{\ell_i(y)}
               (d_i+\overline{d_i}+c_i).
\end{align*}
Since $c_i$ is fixed by the involution, the last coefficient is
\[
 c_i\left(\frac1{\mu_i}+\frac1{\overline{\mu_i}}+1\right)
 =\frac{c_i}{N(\mu_i)}
       (\mu_i+\overline{\mu_i}+\mu_i\overline{\mu_i})=0.
\]
The final identity is the expansion of
$(1+\mu_i)(1+\overline{\mu_i})=1$.
This proves sufficiency and both directions of the invariance criterion.

Evaluate $\varphi(x,a_i)=d_i\ell_i(x)$ on the basis. It gives the
adjacent value $\varphi(a_{i-1},a_i)=d_i$, the diagonal
$\varphi(a_i,a_i)=\mu_i d_i$, and zero values at distant indices.
It also gives
$\varphi(a_{i+1},a_i)=\beta_i d_i$. Hermitian symmetry therefore
says
\[
 d_{i+1}=\varphi(a_i,a_{i+1})
         =\overline{\beta_i}\,\overline{d_i},
\]
which proves \eqref{hrc:eq-recurrence}. All diagonal values are fixed,
so extraction lands in the stated parameter set.

For the converse construction, take such a $d_0$, use the recurrence,
and put $c_i=\mu_i d_i$. For coordinates $x_j,y_j$ in the specified
basis define
\begin{equation}
 \varphi(x,y)=\sum_{i=0}^n c_i x_i\overline{y_i}
    +\sum_{i=0}^n\left(
       d_i x_{i-1}\overline{y_i}
       +\overline{d_i}x_i\overline{y_{i-1}}\right).
 \label{hrc:eq-Gram}
\end{equation}
It is linear in $x$ and conjugate-linear in $y$. Conjugating and
exchanging the variables gives the same formula because every $c_i$
is fixed. Its $(-1,-1)$ coefficient is zero.
Its $i$-th column is the functional
\[
 x\longmapsto d_i x_{i-1}+c_i x_i
                +\overline{d_{i+1}}x_{i+1},
\]
with the last term omitted at $i=n$. The recurrence gives
$\overline{d_{i+1}}=\beta_i d_i$, so this column is precisely
$d_i\ell_i(x)$. The criterion just proved therefore makes the form
invariant. Extraction returns its value
$\varphi(a_{-1},a_0)=d_0$ and all the same subsequent coefficients.
Conversely the basis calculations force every coefficient of an
invariant form to equal \eqref{hrc:eq-Gram}. This proves both inverse
identities, including forms with zero or zero-divisor diagonal entries.

For \eqref{hrc:eq-closed-recurrence}, the empty product at $j=0$ gives
$d_0$. Conjugating the formula at $j$ and multiplying by
$\overline{\beta_j}$ gives
\[
 \left(\prod_{h=0}^{j-1}\sigma^{j+1-h}(\beta_h)\right)
      \sigma(\beta_j)\sigma^{j+1}(d_0),
\]
which is the formula at $j+1$. This proves it for every $j$ by induction.
Since $\sigma^2$ is the identity, the initial coefficient is conjugated
at precisely the odd indices.

Substitute $\beta_i=\zeta_i\mu_i\mu_{i+1}$ and
$d_i=c_i/\mu_i$ into \eqref{hrc:eq-recurrence}. Since $c_i$ is fixed,
\[
 c_{i+1}
 =\mu_{i+1}\overline{\zeta_i}\,
       \overline{\mu_i}\,\overline{\mu_{i+1}}
                       \frac{c_i}{\overline{\mu_i}}
 =N(\mu_{i+1})\overline{\zeta_i}\,c_i.
\]
The norm is a fixed unit. Conjugating this equality and subtracting
shows that $c_{i+1}$ is fixed exactly when
$c_i(\zeta_i-\overline{\zeta_i})=0$; no cancellation of $c_i$ has
been made. If $c_i$ is a unit this equality is equivalent to fixedness
of $\zeta_i$, with the inverse implication given by multiplication.
If every $\zeta_i$ is fixed, repeated multiplication gives
\eqref{hrc:eq-norm-product}; the initial $i=0$ value uses the empty
product. Dividing by $\mu_i$ for $i\geq1$ cancels the last norm factor
as $N(\mu_i)/\mu_i=\overline{\mu_i}$, giving
\eqref{hrc:eq-adjacent-product}. The formula for $d_0$ remains its
specified initial value. These are exact identities over the original
ring, not only over its residue fields.

Under an involution-compatible map $f:R\to S$, the extended form on
pure tensors is
\[
 \varphi_S(s\otimes x,t\otimes y)
       =s\overline t\,f(\varphi(x,y)).
\]
The balancing relations hold in the first factor by linearity and in
the second by $f(\overline a)=\overline{f(a)}$. Its Gram matrix is
obtained by applying $f$ entry by entry to \eqref{hrc:eq-Gram}.
Extraction gives $f(d_0)$ and the same recurrence with the images of
the coefficients. Conversely the matrix construction over $S$ from
this parameter is exactly that matrix. Thus both maps commute with
base change, without a claim that every target parameter descends.
For a marked basis isomorphism, the map sends each $a_i$ to its named
image; transporting the form by its inverse preserves the same
coefficients and gives the inverse transport. More generally, under
a basis matrix $G$ a Gram matrix $H$ changes by
$H\mapsto G^{\mathsf t}H\overline G$, with inverse
$H'\mapsto(G^{-1})^{\mathsf t}H'\overline{G^{-1}}$.
Evaluation on coordinates verifies both inverse identities. In the
marked diagrams these are precisely the changes induced by the given
basis map, so the extraction and construction commute with them.
For $n=0$ there is no adjacent recurrence beyond $d_0$; the same
matrix and proof apply. The zero ring has its unique data and satisfies
all formulas, and no reducedness assumption has entered the argument.
\end{proof}

\paragraph{The zero is the difference of the two terms.}
Over $\mathbf Q$ with its trivial involution, take $n=0$,
$\lambda_0=-1$, $c_0=1$ and $d_0=-1/2$. In the basis $(a_{-1},a_0)$,
\[
 H=\begin{pmatrix}0&-1/2\\-1/2&1\end{pmatrix},
 \qquad \tau_0=\begin{pmatrix}1&0\\1&-1\end{pmatrix}.
\]
Multiplication gives $\tau_0^{\mathsf t}H\tau_0=H$. At $x=a_{-1}$,
the two terms in \eqref{hrc:eq-invariance} both equal $1$:
$c_0\ell_0(a_{-1})=1=\mu_0\varphi(a_{-1},a_0)$.
Their difference is zero; neither term is zero. This supplies the
exact interpretation of the overwritten boxed comparison on scan~28.

\paragraph{The conjugation and norm-product witnesses.}
Over $\mathbf C$ with conjugation, take $n=3$,
\[
 \begin{gathered}
 (\lambda_0,\lambda_1,\lambda_2,\lambda_3)=(i,-i,i,-i),\\
 \beta_0=\beta_1=\beta_2=1,\\
 c_0=c_1=c_2=c_3=1.
 \end{gathered}
\]
The differences $\mu_i$ are units and have norm $2$. The recurrence
alternates
\[
 d_0=d_2=\frac{-1-i}{2},\qquad
 d_1=d_3=\frac{-1+i}{2}.
\]
Multiplication by the respective $\mu_i$ returns $1$ in every case,
so \eqref{hrc:eq-Gram} is an invariant Hermitian form for all four
operators. In particular $d_3=\overline{d_0}\ne d_0$, proving the
required odd conjugation with actual permitted coefficients.
Here every $\zeta_i=1/2$, and the product formula gives
$c_j=2^j(1/2)^j=1$. The adjacent formula starts with
$N(\mu_1\cdots\mu_{j-1})$ and has the separate initial value $d_0$;
including an extra $N(\mu_0)=2$ would double the actual adjacent
coefficient. The exact source indices and the remaining overwritten
signs are preserved on p.~\pageref{hrc:sf-hermitian-recurrence}.

\paragraph{The undivided equation outside the unit locus.}
The necessity calculation in \eqref{hrc:eq-invariance} uses no inverse
of $\mu_i$, but its converse has the stated unit scope. A bounded
example from the separate derivation makes this boundary explicit.
Over $\mathbf Z$, take $n=0$, $\lambda_0=1$, $\mu_0=0$ and
\[
 H=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 \tau_0=\begin{pmatrix}1&0\\1&1\end{pmatrix}.
\]
Here $c_0=0$, so the undivided equation holds for every $x$.
Nevertheless $\varphi(\tau_0a_{-1},\tau_0a_{-1})=2$ while
$\varphi(a_{-1},a_{-1})=0$. Thus the omitted-locus calculation is
related to the proved criterion by its exact necessary equation;
it does not extend its converse beyond the declared unit hypothesis.
\subsection{Source readings and comparisons}
\begin{correction}[The normalized trace factor and the later cross term]
\label{apt:sf-adjacent-products}
The source is cote~72, scans~29, 31, 92 and~94. The adjacent matrices and their integral
trace and determinant on~29 agree with
Proposition~\ref{apt:prop-adjacent-product}
\cite{GrothCote72}. After the substitution
$\beta=x\mu_0\mu_1$, its final equation writes a last term $-k$.
The inverse coordinate-algebra maps in the proof instead give the
term $-k\lambda_0\lambda_1/(\mu_0^2\mu_1^2)$. The rational example
there evaluates the two expressions to $0$ and $13/12$ on the same
specified operators. The integral example shows the exact failure of
the normalized substitution outside the unit locus.

Physical~31 carries a long diagonal cancellation across the calculation.
Its readable intermediate matrices and boxed trace expression are
recorded as a cancelled source stage, not revived as an active theorem.
Physical~92 supplies the later basis convention and includes deleted
pairing indices. On physical~94 the boxed functional has tail coefficient
$1+\alpha_i$, and $a_{i+1}=s_{i+2}-s_{i+1}$. Evaluation therefore gives
$\beta_i=1+\alpha_i-\lambda_i$, with inverse
$\alpha_i=\beta_i+\lambda_i-1$. The lower product underbrace instead
shows $\alpha_i-\lambda_i$, whereas the adjacent pairing matrix includes
the additional $1$. Formula~\eqref{apt:eq-source-shift} and the exact
rank-one cross-term map prove this comparison.
The witness changes only that cross-term coefficient and retains both
original operators. Overwritten or cancelled surrounding indices remain
unresolved where their literal choice is not fixed.

The proof and the source comparison are by GPT-6 Astra (OpenAI), ChatGPT Pro mode; the construction is Grothendieck's.
\end{correction}

\subsubsection*{The Hermitian zero, conjugation and norm indices}
\label{hrc:sf-hermitian-recurrence}
The source is cote~72, scans~28 and~30 (archive sheets~27 and~29).
Physical~28 uses a form
linear in the first variable and divides by $\mu_i=\lambda_i-1$.
Those units are retained in Theorem~\ref{hrc:thm-hermitian-recurrence}
\cite{GrothCote72}.

The box on~28 is overwritten between the terms
$c_i\ell_i(a_j)$ and $\mu_i\varphi(a_j,a_i)$ and ends with a visible
zero. We read it as an equality chain; the overwritten relation is uncertain. The typed invariant
identity is their difference equal to zero. The rational Gram matrix in the text proves equality of two nonzero terms on invariant data, so it fixes the mathematical meaning; it does not settle every overwritten stroke.
The displayed recurrence
$d_{i+1}=\overline{\beta_i}\,\overline{d_i}$ gives conjugation of
$d_0$ at odd steps. The subsequent $d_3$ and general odd expression
omit that conjugation in the source reading. The complex
example in the proof satisfies all hypotheses and has
$d_3=\overline{d_0}\ne d_0$.

The upper calculation on~30 is crossed out. The later lower calculation
sets $\zeta_i=\beta_i/(\mu_i\mu_{i+1})$; this adjacent range ends at
$i=n-1$. Its fixedness inference is proved here with the exact condition
$c_i(\zeta_i-\overline{\zeta_i})=0$, so no zero-divisor coefficient is
cancelled. The diagonal norm product starts at $\mu_1$ after the stated
normalization. In the final adjacent-pair formula on the page the norm product starts at $\mu_0$, and the sign of the pairing index is uncertain. The exact coordinate map in
\eqref{hrc:eq-adjacent-product} uses the previous index $i-1$, starts its
norm product at $\mu_1$ for $i\geq1$, and treats $d_0$ separately.
Some small overwritten indices in that terminal formula remain uncertain.

 The present theorem is the
complete marked coefficient/Gram correspondence over the stated ring
with involution and units, including its exact base-change maps.
It makes no unproved classification assertion for a larger unmarked
category. Grothendieck's construction is credited above; the complete proof is by GPT-6 Astra
(OpenAI), ChatGPT Pro mode.
\section{Hurwitz maps, reflection frames and recovery from rotations}
\label{hrf:sec-recovery}

We keep the group words and the bundle maps explicit in the
calculations of cote~71, scan~11, and cote~72,
scans~32--36
\cite{GrothCote71,GrothCote72}.
The angle calculation at the end is an exact application of
the retained reflection-ratio and Euclidean propositions.

\subsection{The Hurwitz automorphism and its product relation}

\begin{theorem}[The Hurwitz square with its inverse maps]
\label{hrf:thm-hurwitz}
The automorphism of the free group \(F(a,b)\) specified by
\[
 t(a)=aba^{-1},\qquad t(b)=a
\]
has inverse \(a\mapsto b,\ b\mapsto b^{-1}ab\).
It fixes \(ab\) and, for every integer \(k\), satisfies
\[
 t^{2k}=\operatorname{Int}((ab)^k),\qquad
 t^{2k+1}=\operatorname{Int}((ab)^k)t.
\]
On every group \(G\), its word map on ordered pairs is
\[
 H(x,y)=(xyx^{-1},x),\qquad
 H^{-1}(u,v)=(v,v^{-1}uv).
\]
It preserves the product, and \(H^2\) is simultaneous
conjugation by \(xy\). These maps are natural for group
homomorphisms and for simultaneous conjugation.
On the conjugation groupoid the component
\((xy)^{-1}\) gives a natural isomorphism \(H^2\to1\).

On \(F(c,a,b)\), let \(t\) fix \(c\) and use the same
formulas on \(a,b\). Its square fixes \(c\) and restricts
to conjugation by \(ab\) on \(\langle a,b\rangle\).
For any specified image of these generators in a group,
this last conjugation equals conjugation by \(c\), or
by \(c^{-1}\), exactly when \(c^{-1}ab\), or \(cab\),
respectively centralizes \(\langle a,b\rangle\).

The two specified quotient presentations
\[
 P_-=\langle c,a,b\mid cab=1\rangle,\qquad
 P_+=\langle c,a,b\mid c^{-1}ab=1\rangle
\]
carry this automorphism, with squares
\(\operatorname{Int}(c^{-1})\) and
\(\operatorname{Int}(c)\), respectively.
The map between them fixing \(a,b\) and inverting \(c\)
is an isomorphism commuting with \(t\).
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{hrf:proof-hurwitz}
Assignments to the free generators extend uniquely to
homomorphisms. Write \(u(a)=b,\ u(b)=b^{-1}ab\).
The four composite calculations are
\[
 \begin{aligned}
 u(t(a))&=b(b^{-1}ab)b^{-1}=a,&
 u(t(b))&=b,\\
 t(u(a))&=a,&
 t(u(b))&=a^{-1}(aba^{-1})a=b .
 \end{aligned}
\]
Thus \(u=t^{-1}\). Also \(t(ab)=aba^{-1}a=ab\), and
\[
 t^2(a)=(ab)a(ab)^{-1},\qquad
 t^2(b)=(ab)b(ab)^{-1}.
\]
Equality on the free generators proves the square formula.
Conjugation by \(ab\) commutes with \(t\), because \(t\)
fixes \(ab\). Powers, including negative powers using the
explicit inverse, give the two asserted formulas.

The same word substitutions in \(G\) prove both composites
of \(H,H^{-1}\), preservation of \(xy\), and
\[
 H^2(x,y)=\bigl((xy)x(xy)^{-1},(xy)y(xy)^{-1}\bigr).
\]
A group homomorphism preserves all products and inverses
appearing here, which proves naturality.
For the conjugation groupoid, an arrow \(g\) from
\((x,y)\) to \((x',y')\) means
\(x'=gxg^{-1}\) and \(y'=gyg^{-1}\).
The functor \(H\) sends this arrow to the same \(g\);
the defining conjugation equations remain true after
the word substitutions. Put \(k=xy\) and \(k'=x'y'\).
Then \(k'=gkg^{-1}\), so
\[
 (k')^{-1}g=gk^{-1}.
\]
This is the naturality equation for the component
\(k^{-1}:H^2(x,y)\to(x,y)\); its inverse is \(k\).
Both composites are the identity arrow.
Since the product of \(H(x,y)\) is also \(k\),
the components at \(H(x,y)\) and the image under \(H\)
of the component at \((x,y)\) agree. In particular
the induced map on conjugacy classes is an involution.

With the extra free generator \(c\), the same inverse
fixes \(c\), and the square computations on \(a,b\)
are unchanged. For \(h\in\langle a,b\rangle\), the equation
\((ab)h(ab)^{-1}=chc^{-1}\) is equivalent, by multiplying
on the left and right by the displayed inverses, to
\[
 (c^{-1}ab)h=h(c^{-1}ab).
\]
Replacing \(c\) by \(c^{-1}\) gives the second criterion.
These are exact criteria in the specified ambient group.
In the free group on three generators, conjugation by
\(ab\) sends \(c\) to the reduced word \(abcb^{-1}a^{-1}\),
which differs from the reduced word \(c\); the square
of our automorphism fixes \(c\). Thus the extra generator
must be included when testing an asserted whole-group
inner formula.

Both \(t\) and its inverse fix \(ab\) and \(c\), so they
preserve the two displayed relation words and descend
to the quotients. Define
\[
 \begin{aligned}
 j_\pm:F(a,b)&\longrightarrow P_\pm,&
 a&\longmapsto a,\quad b\longmapsto b,\\
 v_-:P_-&\longrightarrow F(a,b),&
 c&\longmapsto(ab)^{-1},\\
 v_+:P_+&\longrightarrow F(a,b),&
 c&\longmapsto ab ,
 \end{aligned}
\]
with both \(v_\pm\) fixing \(a,b\).
The images of the relation words are the identity.
The composites \(v_\pm j_\pm\) fix the two free generators;
the reverse composites also fix \(c\), by the defining
relations. They are inverse isomorphisms.
Our square on \(F(a,b)\) therefore becomes the asserted
inner automorphism on each quotient.
Finally the map \(P_-\to P_+\) taking \(c\) to \(c^{-1}\)
sends \(cab\) to the defining relation \(c^{-1}ab\).
The same formula in the other direction is its inverse.
It fixes \(a,b\) and inverts a generator fixed by \(t\),
so the two maps commute with \(t\) on every generator.
\end{proof}

\subsubsection*{The associated-action adjunction with its two triangles}
\label{hrf:case-associated-action}

We can specify one complete associated-action construction
without assigning objects to the faint source diagram.
Let \(\phi:H\to G\) be a group homomorphism, and \(X\)
a left \(H\)-set. On \(G\times X\) use the right action
\[
 (g,x)\cdot h=(g\phi(h),h^{-1}x).
\]
Its orbit set is \(G\times^H X\), with left \(G\)-action
on the first coordinate and relation
\([g\phi(h),x]=[g,hx]\). An \(H\)-map \(f:X\to X'\)
induces \([g,x]\mapsto[g,f(x)]\), since \(f(hx)=hf(x)\).
Identities and compositions are preserved on representatives.
Restriction along \(\phi\) gives the other functor.

For a \(G\)-set \(Y\), the two maps
\[
 \begin{aligned}
 F&\longmapsto\bigl(x\longmapsto F[1,x]\bigr),\\
 u&\longmapsto\bigl([g,x]\longmapsto gu(x)\bigr)
 \end{aligned}
\]
identify
\(\operatorname{Hom}_G(G\times^H X,Y)\) with
\(\operatorname{Hom}_H(X,\operatorname{Res}_\phi Y)\).
For the first map,
\[
 F[1,hx]=F[\phi(h),x]=\phi(h)F[1,x],
\]
which is the required \(H\)-equivariance.
For the second, \(g\phi(h)u(x)=gu(hx)\), which verifies
the contracted relation; left multiplication verifies
\(G\)-equivariance. The composites recover \(u(x)\)
and \(gF[1,x]=F[g,x]\).
Precomposition by an \(H\)-map and postcomposition by
a \(G\)-map commute with these same representative
formulas, proving naturality in both variables.

The unit and counit are
\[
 \eta_X(x)=[1,x],\qquad
 \varepsilon_Y([g,y])=gy.
\]
The first triangle sends
\([g,x]\) to \([g,[1,x]]\) and then to
\(g[1,x]=[g,x]\). The second sends \(y\) to
\([1,y]\) and then to \(y\).
These calculations prove both triangles for this defined
adjunction, with no injectivity assumption on \(\phi\).

\subsection{The frame locus and its local quadratic conditions}

\begin{proposition}[The determinant open for an ordered family of lines]
\label{hrf:prop-frame-locus}
Let \(E\) have rank \(n+1\), and let
\(L_0,\ldots,L_n\subset E\) be locally direct lines.
The sum map
\[
 A:\bigoplus_{i=0}^nL_i\longrightarrow E
\]
is an isomorphism exactly where its determinant section
of \(\det(E)\otimes(\bigotimes_iL_i)^\vee\) is invertible.
This defines an open subfunctor of
\((\mathbf P_{\mathrm{lin}}E)^{n+1}\), with its universal
lines. Its inverse maps commute with all changes of frame,
bundle isomorphisms and arbitrary base changes.

For a specified quadratic form, the conditions that
its restrictions to the lines and its adjacent polar
pairings be invertible are open, and the vanishing
of the nonadjacent polar pairings is closed.
The determinant open restricts to that parameter locus.
Those quadratic conditions alone do not force the sum
map to lie in the determinant open, as witnessed by
\[
 \begin{gathered}
 E=\mathbb Q^3,\quad Q=x_1^2+x_2^2+x_3^2,\quad a_0=e_1,\\
 L_0=\mathbb Qe_1,\quad
 L_1=\mathbb Q(e_1+e_2),\quad L_2=\mathbb Qe_2 .
 \end{gathered}
\]
\end{proposition}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{hrf:proof-frame-locus}
Trivialize \(E\) and the ordered lines. The matrix of
\(A\) has their generating vectors as columns.
Cofactor expansion gives
\[
 A\operatorname{adj}(A)=\operatorname{adj}(A)A
   =\det(A)I.
\]
For a diagonal entry this is the determinant expansion;
for an off-diagonal entry the same expansion has two
equal rows or columns and is zero. Thus on \(D(\det A)\)
the matrix \((\det A)^{-1}\operatorname{adj}(A)\)
is an inverse in both orders. Conversely, an inverse
matrix implies \(\det A\det A^{-1}=1\).

Replace the frame of \(E\) by its product with an
invertible matrix \(P\), and multiply the line frames
by units \(u_i\). Put \(D=\operatorname{diag}(u_i)\).
The new matrix is \(A'=P^{-1}AD\), with
\[
 \det A'=(\det P)^{-1}\det A\prod_i u_i,\qquad
 (A')^{-1}=D^{-1}A^{-1}P.
\]
Multiplication verifies both inverse composites.
The invertibility open is unchanged, and the local
inverse represents the same bundle map, so the maps
glue. Determinants, adjugates and these equations
are polynomial in the coefficients, with only the
specified determinant inverted. They therefore pull
back to the corresponding inverse maps under every
base change. Bundle isomorphisms act by the same
change-of-frame equations.

In the chosen line frames \(l_i\), the restriction
condition is that \(Q(l_i)\) be a unit, and the
adjacent condition is that \(B(l_i,l_{i+1})\) be a unit.
A new frame multiplies these values by units
\(u_i^2\) and \(u_i u_{i+1}\). The corresponding
principal opens therefore glue. For nonadjacent
lines, \(B(l_i,l_j)=0\) is unchanged by the same
unit factors and defines a closed condition.
This proves each assertion about the parameter locus.

In the example, the three norms are \(1,2,1\);
the two adjacent polar values are \(2,2\), and the
nonadjacent polar value is zero. All stated values
that must be units are units in \(\mathbb Q\), and
\(Q(a_0)=1\). The sum matrix and its kernel are
\[
 A=\begin{pmatrix}1&1&0\\0&1&1\\0&0&0\end{pmatrix},
 \qquad
 \ker A=\{(-t,t,-t):t\in\mathbb Q\}.
\]
Indeed its first two coordinates are \(x+y,y+z\);
solving their vanishing gives exactly that kernel.
Its image has basis \(e_1,e_2\), and its cokernel
has basis the class of \(e_3\). Thus it has rank two.
\end{proof}

The example also makes the later rotation condition
explicit. The three quadratic reflections are
\[
 S_0=\operatorname{diag}(-1,1,1),\quad
 S_1=\begin{pmatrix}0&-1&0\\-1&0&0\\0&0&1\end{pmatrix},\quad
 S_2=\operatorname{diag}(1,-1,1).
\]
Direct multiplication gives
\[
 S_0S_1=S_1S_2=
 \begin{pmatrix}0&1&0\\-1&0&0\\0&0&1\end{pmatrix}.
\]
These adjacent products commute because they are equal.
The counterexample verifies the local conditions on
scan~33. Its displayed products evaluate, and fail,
the additional noncommutation requirement posed in
the later rotation question on scan~34.

\subsection{Recovering the lines from the images of rotations}

\begin{theorem}[Image reconstruction over arbitrary rings]
\label{hrf:thm-image-reconstruction}
Let \(n\geq2\), \(E=\bigoplus_{i=0}^nRa_i\), and
let \(Q\) have polar form \(B\) and coefficients
\[
 \begin{gathered}
 Q(a_i)=c_i\in R^\times,\qquad
 B(a_i,a_{i+1})=-c_{i+1},\\
 c_{i+1}=\beta_i c_i,\qquad
 \beta_i\in R^\times,\qquad 4-\beta_i\in R^\times ,
 \end{gathered}
\]
with all nonadjacent polar pairings zero.
Define
\[
 s_i=1-a_iB(a_i,-)/c_i,\qquad
 \rho_i=s_i s_{i+1},\qquad W_i=Ra_i\oplus Ra_{i+1}.
\]
The \(s_i\) are involutive isometries, and distant
pairs commute. The rotation data recover
\[
 \operatorname{im}(\rho_i-1)=W_i,\qquad
 \ker(\rho_i-1)=W_i^\perp,\qquad
 W_{i-1}\cap W_i=Ra_i\quad(1\leq i<n).
\]
The associated reflection of each recovered interior
line is \(s_i\), and the endpoints are recovered by
\[
 s_0=\rho_0s_1,\qquad s_n=s_{n-1}\rho_{n-1}.
\]
These recoveries are independent of line generators,
are natural under isometries carrying the ordered
rotation data, and commute with arbitrary scalar
extensions. In particular the rotation assignment
has this explicit inverse on its image.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{hrf:proof-image-reconstruction}
For \(u=a_i\), put \(c=Q(u)\). Then
\(B(u,u)=2c\). For any \(x\), expansion gives
\[
 Q\bigl(x-c^{-1}B(u,x)u\bigr)
 =Q(x)-c^{-1}B(u,x)^2+c^{-1}B(u,x)^2=Q(x).
\]
The polar value at \(u\) changes from \(B(u,x)\)
to \(-B(u,x)\), so a second application gives \(x\).
This proves both isometry and the inverse formula
\(s_i^{-1}=s_i\) in every characteristic.
For distant \(i,j\), both cross products of the
two rank-one corrections vanish because \(B(a_i,a_j)=0\).
Their products therefore commute.

In the ordered basis \(a_i,a_{i+1}\) of \(W_i\),
the matrices are
\[
 s_i=\begin{pmatrix}-1&\beta_i\\0&1\end{pmatrix},
 \quad s_{i+1}=\begin{pmatrix}1&0\\1&-1\end{pmatrix},
 \quad \rho_i=\begin{pmatrix}\beta_i-1&-\beta_i\\1&-1\end{pmatrix}.
\]
Put \(M_i=(\rho_i-1)|_{W_i}\) and
\[
 N_i=(4-\beta_i)^{-1}
       \begin{pmatrix}-2&\beta_i\\-1&\beta_i-2\end{pmatrix}.
\]
Multiplication of the two unscaled matrices gives
\((4-\beta_i)I\) in both orders. Hence
\(M_iN_i=N_iM_i=I\).
The formula for the two reflections shows
\((\rho_i-1)(E)\subset W_i\), and its restriction
to \(W_i\) is already surjective by \(N_i\).
Thus its image is exactly \(W_i\), with right
inverse \(W_i\xrightarrow{N_i}W_i\hookrightarrow E\).

For the kernel, write \(u=a_i,v=a_{i+1}\),
\(a=c_i,b=c_{i+1}\) and \(d=B(u,v)\).
The full ambient formula is
\[
 (\rho_i-1)x=
 u\left(-\frac{B(u,x)}a+
                 \frac{dB(v,x)}{ab}\right)
       -v\frac{B(v,x)}b .
\]
The two independent coefficients vanish exactly
when \(B(v,x)=B(u,x)=0\), since \(a,b\) are units.
This is \(W_i^\perp\). More explicitly,
\[
 \pi_i=N_i(\rho_i-1):E\longrightarrow W_i
\]
is a projector that restricts to the identity on \(W_i\).
The mutually inverse decomposition maps are
\[
 x\longmapsto(\pi_i x,x-\pi_i x),\qquad
 (w,z)\longmapsto w+z ,
\]
between \(E\) and \(W_i\oplus W_i^\perp\).
The second component is in the kernel because
\((\rho_i-1)\pi_i=\rho_i-1\).

Coefficient uniqueness in the full basis gives
\(W_{i-1}\cap W_i=Ra_i\): a vector supported on
both adjacent pairs has only its \(a_i\) coefficient.
The map from this intersection to \(R\) extracts
that coefficient, with inverse \(r\mapsto ra_i\).
For a new local generator \(u=ta_i\), \(t\) is a unit.
The reflection formula satisfies
\[
 1-\frac{uB(u,-)}{Q(u)}
 =1-\frac{t a_i\,tB(a_i,-)}{t^2c_i}=s_i.
\]
It therefore recovers a global reflection from the
line and \(Q\). Finally
\(\rho_0s_1=s_0s_1^2=s_0\) and
\(s_{n-1}\rho_{n-1}=s_{n-1}^2s_n=s_n\).
These are the endpoint inverse formulas.
Every recovered generator returns the original
adjacent product, so both recovery composites are
the identity on the stated image of the assignment.

The endpoint lines can also be recovered from the
operators. The image of \(1-s_i\) is contained in
\(Ra_i\), and for \(i\geq1\)
\((1-s_i)(-a_{i-1})=a_i\).
For \(i=0\),
\((1-s_0)(-\beta_0^{-1}a_1)=a_0\).
Thus these images are precisely the corresponding lines.

An isometry \(f\) intertwining the ordered rotations
sends their image planes and kernels to their target
counterparts and sends their intersections to the
target intersections. Its inverse uses \(f^{-1}\).
Preservation of \(Q\) makes the generator-independent
reflection formula equivariant under \(f\), and
the endpoint product formulas remain equivariant.
This proves naturality on arrows and their inverses.
All displayed matrices extend under a ring map, and
their unit denominators remain units. The projectors
give split images and kernels; the intersections
have the explicit basis-coordinate description.
Their scalar extensions are therefore exactly
the newly computed images, kernels and intersections.
The reflection and product maps pull back to the
same formulas, proving arbitrary base change.
\end{proof}

\subsubsection*{The ambient radical in the double-perpendicular formula}
\label{hrf:case-radical-control}

The image reconstruction just proved gives an exact
comparison with the source's double-perpendicular map.
Let \(W\subset E\) be locally direct and let its
restricted polar map \(b_W:W\to W^\vee\) be invertible.
The projector and decomposition are
\[
 \pi_W=b_W^{-1}\bigl(B(-,-)|_{W\times E}\bigr),\qquad
 x\longmapsto(\pi_Wx,x-\pi_Wx),\qquad(w,z)\longmapsto w+z .
\]
Their composites are the identity, and
\(\ker\pi_W=W^\perp\), by evaluation on every \(w\in W\).
Write \(x=w+z\) in this decomposition.
The equation \(x\in W^{\perp\perp}\) says
\(B(z,W^\perp)=0\). Since already \(B(z,W)=0\),
it says exactly \(z\in\operatorname{rad}(B)\).
Consequently
\[
 W^{\perp\perp}=W\oplus\operatorname{rad}(B)
\]
inside that decomposition. A perfect ambient polar
map has zero radical, and the two displayed component
maps then identify \(W^{\perp\perp}\) with \(W\).
This proves the exact additional map used by that
reconstruction. We recompute radicals after a base
change; no unrestricted tensor-commutation assertion
about radicals is used.

Now work over \(\mathbb Q\), with
\((\beta_0,\beta_1,\beta_2)=(1,1,8/3)\) and
\((c_0,c_1,c_2,c_3)=(1,1,1,8/3)\).
The polar matrix and a radical vector are
\[
 B=\begin{pmatrix}
 2&-1&0&0\\-1&2&-1&0\\
 0&-1&2&-8/3\\0&0&-8/3&16/3
 \end{pmatrix},
 \qquad r=\begin{pmatrix}2\\4\\6\\3\end{pmatrix}.
\]
Its consecutive rank-two determinants are
\(3,3,32/9\); its consecutive rank-three determinants
are \(4,16/9\). To verify the first three leading
determinants, expansion along the tridiagonal end
gives \(2,3,4\). The full determinant is
\[
 (16/3)\cdot4-(8/3)^2\cdot3=0.
\]
The last rank-two determinant is
\(2(16/3)-(8/3)^2=32/9\); expanding the final
rank-three determinant gives
\(2(32/9)-16/3=16/9\).
Multiplication gives \(Br=0\).
The nonzero leading rank-three determinant proves
rank at least three, and the displayed kernel vector
and full determinant prove rank exactly three.
Solving the first three equations \(Bx=0\) gives
\[
 x_1=2x_0,\qquad x_2=3x_0,\qquad x_3=3x_0/2;
\]
the fourth equation then holds. Thus the radical is
exactly \(\mathbb Qr\).

Each adjacent plane has perfect restricted form,
so the preceding projector comparison gives
\[
 W_0^{\perp\perp}=W_0+\mathbb Qr,\qquad
 W_1^{\perp\perp}=W_1+\mathbb Qr .
\]
Both sums have dimension three. Their sum has basis
\(a_0,a_1,a_2,r\), since the last coordinate of \(r\)
is nonzero, and hence has dimension four.
Their intersection has dimension two and contains
the independent vectors \(a_1,r\). Therefore
\[
 W_0^{\perp\perp}\cap W_1^{\perp\perp}
   =\mathbb Qa_1+\mathbb Qr .
\]
The map \((x,y)\mapsto xa_1+yr\) is injective by
its last coordinate, with inverse
\(y=z_3/3,\ x=z_1-4z_3/3\) on the displayed intersection.
The image-plane reconstruction gives instead
\(W_0\cap W_1=\mathbb Qa_1\) by its basis-coordinate
inverse. These formulas exhibit both submodules
and their exact relation.

\subsection{The complete extension fiber for three generators}

\begin{theorem}[The represented fiber of restriction to the even group]
\label{hrf:thm-extension-fiber}
Put
\[
 \begin{gathered}
 G_2=\langle s_0,s_1,s_2\mid
 s_0^2=s_1^2=s_2^2=(s_0s_2)^2=1\rangle,\\
 H=\langle r_0,r_1\mid(r_0r_1)^2=1\rangle .
 \end{gathered}
\]
The map \(\iota(r_i)=r_i^{-1}\) is an involutive
automorphism of \(H\), and
\[
 G_2\simeq H\rtimes_\iota C_2 .
\]
The maps are \(r_0=s_0s_1,\ r_1=s_1s_2,\ t=s_1\),
with inverse \(s_0=r_0t,\ s_1=t,\ s_2=tr_1\).
The subgroup \(H\) is the even subgroup of \(G_2\).

For a group object \(K\) and specified
\(R_0,R_1\in K\) with \((R_0R_1)^2=1\), define
\[
 J(R_0,R_1)=
 \{T\in K:T^2=1,\quad
       TR_0T=R_0^{-1},\quad TR_1T=R_1^{-1}\}.
\]
This is the exact functor of extensions of the
specified \(H\)-representation. Its inverse
correspondences are
\[
 T\longmapsto(R_0T,T,TR_1),\qquad
 (S_0,S_1,S_2)\longmapsto S_1 .
\]
For \(K=\operatorname{GL}(E)\), it is the closed
subscheme of \(\operatorname{End}(E)\) defined by
these equations. The condition \(T^2=1\) provides
the inverse matrix. The correspondences include
conjugation arrows, the centralizer action for fixed
\(R_0,R_1\), fppf descent and arbitrary base change.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{hrf:proof-extension-fiber}
The word \(r_1r_0\) is conjugate to \(r_0r_1\).
Thus \((r_0^{-1}r_1^{-1})^2=(r_1r_0)^{-2}=1\).
The generator assignment defining \(\iota\) preserves
the sole relation, and applying it twice fixes both
generators. It is an involutive automorphism.
The semidirect product has presentation obtained
by adjoining \(t\) with
\[
 t^2=1,\qquad tr_it=r_i^{-1}.
\]
In \(G_2\), the prescribed images satisfy these
relations:
\[
 s_1(s_0s_1)s_1=s_1s_0,\qquad
 s_1(s_1s_2)s_1=s_2s_1,
\]
and \((s_0s_1)(s_1s_2)=s_0s_2\) is an involution.
They therefore give a homomorphism from the
semidirect product to \(G_2\).
Conversely \(r_0t,t,tr_1\) are involutions, since
\((r_0t)^2=r_0r_0^{-1}=1\) and
\((tr_1)^2=r_1^{-1}r_1=1\); their first and last
product is \(r_0r_1\), whose square is one.
They give a homomorphism in the other direction.
The two composites fix \(s_0,s_1,s_2\) and
\(r_0,r_1,t\), respectively, proving the isomorphism.
The parity map sends each \(s_i\) to the nonidentity
element of \(C_2\). Under our maps, the \(r_i\) are
even and \(t\) is odd; its kernel is exactly the
semidirect-product factor \(H\).

For \(T\in J\), the preceding substitutions in
\(K\) prove that \(R_0T,T,TR_1\) satisfy every
defining relation of \(G_2\).
Their adjacent products are \(R_0T^2=R_0\)
and \(T^2R_1=R_1\).
For an extension triple, set \(T=S_1\). Then
\[
 TR_0T=S_1(S_0S_1)S_1=S_1S_0=R_0^{-1},
\]
and
\[
 TR_1T=S_1(S_1S_2)S_1=S_2S_1=R_1^{-1}.
\]
Thus \(T\in J\). Recovering the triple gives
\[
 R_0T=S_0S_1^2=S_0,\qquad
 TR_1=S_1^2S_2=S_2,
\]
and the reverse composite recovers \(T\) itself.
This proves both inverse maps.

For a finite locally free \(E\), the equations
are polynomial endomorphism equations. Hence they
define a closed subscheme of its endomorphism
bundle; their first equation makes every solution
invertible with inverse \(T\), so no further
open condition is required.
Their points over every base change are exactly
the newly computed solutions. This proves the
representability and base-change assertions.

An isomorphism \(f:E\to E'\) intertwining the
rotation pair sends \(T\) to \(fTf^{-1}\).
Its inverse sends \(T'\) to \(f^{-1}T'f\).
These maps preserve all equations and commute
with the two triple formulas by multiplication.
For a fixed rotation pair the allowable \(f\)
are exactly its simultaneous centralizer.
Thus the corresponding groupoid has objects
the solutions \(T\), and arrows
\(fT=T'f\) with \(fR_i=R_if\).
The triple correspondence identifies these
arrow equations in both directions.

Finally the polynomial equations are local for
the fppf topology. Compatible local matrices
\(T_j\) on a descended bundle, with
\(T_j=f_{jk}T_kf_{jk}^{-1}\) on overlaps, glue
uniquely as an endomorphism; the equations hold
after gluing because they hold after the
faithfully flat cover. The same transition
equations glue the three reconstructed matrices.
Both inverse constructions commute with the
transition maps, with arrows, and with every
base change. This proves effective descent
for this fiber, using the retained effective
module descent input \cite{StacksDescent023NC7}.
\end{proof}

For explicitly specified reflection conditions on
the three matrices, their inverse image under
\(T\mapsto(R_0T,T,TR_1)\) selects exactly those
extensions satisfying the conditions. The inverse
remains \(T=S_1\). This gives an explicit extension
fiber and its arrows over arbitrary bases.
The wider projective existence and uniqueness
question marked on scan~34--35 retains its
stated scope; no automatic point of this fiber
or singleton assertion is inserted into it.

\subsection{The exact retained angle and trace application}
\label{hrf:case-angle-application}

Proposition~\ref{pr:prop-reflection-ratio} already
proves the all-ring reflection matrices and trace,
with both parameter inverses and basis changes.
For the present successive-line convention the
substitution is exactly
\[
 a=c_i,\quad b=c_{i+1},\quad c=-c_{i+1},
 \qquad \frac{c^2}{ab}=\frac{c_{i+1}}{c_i}=\beta_i.
\]
It gives \(\alpha_i=\beta_i-2\), with inverse
\(\beta_i=\alpha_i+2\). The same two polynomial
translations commute with every scalar extension.
Their Euclidean realization, including both
ordered products and parallel normals, is
Proposition~\ref{pr:prop-euclidean-control}.
Thus
\[
 \beta_i=4\cos^2\theta_i,\qquad
 \alpha_i=2\cos(2\theta_i).
\]
At \(\theta_i=0\) these give \((\beta_i,\alpha_i)=(4,2)\);
at \(\theta_i=\pi/3\) they give \((1,-1)\).
The latter control gives, for the literal lower
display of scan~36,
\[
 \alpha_{\mathrm{raw}}=1,\qquad
 \alpha_{\mathrm{raw}}+2=3,\qquad
 4\cos(2\theta_i)=-2 .
\]
The exact parameter comparison is
\[
 \beta=\alpha_{\mathrm{raw}},\qquad
 \alpha=\alpha_{\mathrm{raw}}-2,\qquad
 \alpha_{\mathrm{raw}}=\beta=\alpha+2 .
\]
The human reflection convention in
\cite[Definition~3.1 and equation~3.3]{DGKLMReflectionConventionC7}
uses the same quadratic ratio: with
\(\alpha_i=B(a_i,-)/c_i\) and \(v_i=a_i\),
\[
 \alpha_i(v_{i+1})\alpha_{i+1}(v_i)
 =\frac{B(a_i,a_{i+1})^2}{c_ic_{i+1}}=\beta_i.
\]
The maps identify the two displayed reflection
operators exactly.
\subsection{Source readings and comparisons}
\subsubsection*{The Hurwitz word and the unnamed product relation}
\label{hrf:sf-hurwitz}

Physical~11 of cote~71 contains the word calculation in one
orientation and faint associated-space diagrams in the
opposite orientation. The page also has the underlined conjugation by \(\lambda_0\), the later conjugation by \(\lambda_0^{-1}\), cancellations and faint operator choices
\cite{GrothCote71}.

Theorem~\ref{hrf:thm-hurwitz} gives the complete free-word
square and its inverse. Equality with either of those
conjugations is expressed by the exact centralizer
condition. The two explicitly stated product relations
give the two possible signs, with the inverse presentation
isomorphism \(c\mapsto c^{-1}\). Thus the comparison is
proved by actual maps, without selecting an unstated
relation for the manuscript.
The associated-action paragraph gives a complete
induction--restriction adjunction for the defined
homomorphism of groups. It does not assign that
homomorphism or its objects to an unreadable arrow.

\subsubsection*{The missing frame condition and the later rotation condition}
\label{hrf:sf-frame}

Physical~33 of cote~72 lists invertible quadratic values
on the lines, orthogonality of nonadjacent lines,
nonvanishing adjacent pairings in every fiber, and
a norm-one initial vector. Physical~34 then poses
a more restrictive rotation reconstruction question
\cite{GrothCote72}.

Proposition~\ref{hrf:prop-frame-locus} verifies every
listed local quadratic condition, computes the
nonzero kernel of the sum map, and supplies the
exact determinant open with its adjugate inverse.
Its two rotation matrices are equal. Consequently
the example fails the later noncommutation condition,
as their actual commutator calculation proves.
We use it for the local frame implication on~33;
we do not assign it the additional condition on~34.
The source's word \emph{lisse} and its cancelled elaboration do not fix a definition in characteristic two, and none is chosen here; the rational example has
the displayed unit norm and polar values.

\subsubsection*{Images, double perpendiculars and the ambient radical}
\label{hrf:sf-rotation}

Physical~36 reconstructs the middle reflection from
two rotations and writes a double-perpendicular
comparison. It displays the adjacent and three-line
unit conditions and explicitly indicates the
resulting exclusion of characteristic two.
A rank-four counterexample has adjacent parameters \((1,1,8/3)\).

Theorem~\ref{hrf:thm-image-reconstruction} gives the
actual inverse of the rotation difference on each
image plane. Its determinant is \(4-\beta_i\);
the split image and kernel maps then prove every
base change, including nonreduced ones.
Consecutive image planes recover the common line
by their basis-coordinate maps.
The alternate projector yields the exact equality
\[
 W^{\perp\perp}=W\oplus\operatorname{rad}(B)
\]
for a perfect restricted plane in the displayed
orthogonal decomposition. The rational example
has all the stated consecutive minors nonzero,
but radical \(\mathbb Q(2,4,6,3)\).
The two double perpendiculars intersect in
\(\mathbb Qa_1+\mathbb Q(2,4,6,3)\); their image
planes intersect in \(\mathbb Qa_1\).
The printed maps and inverse coordinates give
their exact relationship.

The present exact-rational program independently
verifies this finite control, its ranks, minors
and rotation images.
The general
reconstruction theorem has its separate written
proof and separate derivation.

\subsubsection*{The full extension fiber and the open projective question}
\label{hrf:sf-extension}

Physical~32 announces recovery of the reflections
from the orientation-preserving data.
Physical~34 marks the proposed restriction
bijection with question signs and adds conditions
on fixed projective subbundles; scan~35
retains a further question about an invariant
smooth quadric. We retain those qualifications.

Theorem~\ref{hrf:thm-extension-fiber} proves the
isomorphism with the specified semidirect product.
For each fixed rotation pair the three polynomial
equations in the middle involution represent
the entire extension fiber. Extraction of that
middle involution and the three printed product
formulas are inverse on every base. Their
conjugation arrows, simultaneous centralizer
and descent equations are also proved.
These results supply the exact compatible
extension datum. They do not prove that the
broader projective conditions on~34--35 give
a point or a unique point of that fiber.
That source question remains undecided here,
while both printed theorems retain their
complete proved scopes.

\subsubsection*{The existing angle repair and its exact reuse}
\label{hrf:sf-angle}

The upper display on scan~34 already gives
the quadratic ratio and the trace translation.
The lower display on~36 changes the ratio's
letter and gives incompatible double-angle
expressions.
The correction is already printed and proved
in Propositions~\ref{pr:prop-reflection-ratio}
and~\ref{pr:prop-euclidean-control}; this section gives their exact coefficient substitution.

The angle correction is by Claude Opus~5.5 (Anthropic) at effort max.
The convention is that of Definition~3.1 and the reflection and rescaling discussion that follows it in \cite{DGKLMReflectionConventionC7}.
Its Cartan product is related to the current
ratio by the explicit covectors
\(\alpha_i=B(a_i,-)/c_i\).
That source supplies the convention only; the frame, image-reconstruction and extension theorems are proved here.
\section{The one-parameter group and the full centralizer}
\label{ucr:sec-group-centralizer}

An automorphism of the chain can move the initial point.
How much of the automorphism does its new position determine?
In rank at least three it determines the projective class.
In rank two we will find the full group that can still fix
the initial point, including its infinitesimal part.

Grothendieck defines the group on scan~38 of cote~72 and states its
linear and projective centralizer identifications on~39
\cite{GrothCote72}.
Theorem~68.1 of the compilation gives the exact group law, universal unit test,
linear commutant and normalized-start statements on points over every
ring \cite[Theorem~68.1, p.~347]{Hua2026}. We prove the scheme maps,
the inverse coefficient maps and the projective descent.
The projective question is explicitly left open there \citep[p.~349]{Hua2026}. The rank-two answer is Proposition~\ref{ucr:prop-rank-two}.
See also the \hyperref[ucr:sf-group]{source comparisons} below.

The same group appears in the deformation from the multiplicative
group to the additive group. Sekiguchi, Oort and Suwa
\citep[Chapter~I, Definition~1.1 and \S1.2, pp.~347--348]{ucrSOS}
give this law and this map to \(\mathbf G_m\) for a nonzero parameter
in the maximal ideal of a discrete valuation ring.
Mézard, Romagny and Tossici
\citep[\S2.2, p.~167, and Proposition~3.1(1), pp.~172--173]{ucrMRT}
use the universal parameter \(\Lambda\) over \(\Z[\Lambda]\).
Their injection of sheaves is on the small flat site there.
After the substitution \(\Lambda=\rho\), the kernel on any test
algebra \(S\) is the additive group of
\(\{t\in S:\rho t=0\}\), directly from the law below.
In particular the map can lose injectivity even while the
action on the marked module stays faithful.

\begin{theorem}[The group $U_\rho$ over an arbitrary base]
\label{ucr:thm-group}
For a commutative ring $R$ and $\rho\in R$, the affine scheme
\[
 U_\rho=\operatorname{Spec}R[t,(1+\rho t)^{-1}]
\]
is a smooth commutative group scheme of relative dimension one.
For every $R$-algebra $S$ its points are exactly the elements $t\in S$
for which $1+\rho t$ is a unit. Its product, identity and inverse are
\begin{equation}
 t*s=t+s+\rho ts,\qquad 0,\qquad
 t^{-1}_{*}=-\frac{t}{1+\rho t}.
 \label{ucr:eq-law}
\end{equation}
The natural homomorphism $j_\rho:U_\rho\to\mathbf G_m$ is
$t\mapsto1+\rho t$. When $\rho=0$, the coordinate $t$ gives
$U_0\simeq\mathbf G_a$. When $\rho$ is a unit, $j_\rho$ is an
isomorphism with inverse $v\mapsto(v-1)/\rho$.
Surjectivity of $j_\rho(S)$ for every $R$-algebra $S$ is equivalent
to $\rho\in R^\times$. All these maps commute with arbitrary base
change, and the same construction glues for a global scalar on a scheme.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{ucr:proof-group}
Write the coordinate algebra as
\[
 A=R[t,z]/((1+\rho t)z-1).
\]
A homomorphism $A\to S$ sends $t$ to a permitted point and must send
$z$ to $(1+\rho t)^{-1}$. Conversely those two values define a unique
homomorphism; extraction and evaluation are inverse on both generators.
The identity
\[
 1+\rho(t+s+\rho ts)=(1+\rho t)(1+\rho s)
\]
proves closure of the product and the homomorphism property of $j_\rho$.
Both associations of a triple product equal
\[
 t+s+r+\rho(ts+tr+sr)+\rho^2tsr.
\]
Commutativity and the identity follow directly. Substituting
$-t/(1+\rho t)$ in the same polynomial gives zero, and
$1+\rho(-t/(1+\rho t))=(1+\rho t)^{-1}$ is a unit.
Thus this is an inverse in both orders.

The full Hopf maps on the presented algebra are
\begin{align*}
 \Delta(t)&=t\otimes1+1\otimes t+\rho t\otimes t,&
 \Delta(z)&=z\otimes z,\\
 \varepsilon(t)&=0,&\varepsilon(z)&=1,\\
 \mathcal S(t)&=-tz,&\mathcal S(z)&=1+\rho t.
\end{align*}
The first displayed identity shows that $\Delta$ preserves the defining
relation; the inverse identity shows the same for $\mathcal S$.
The counit relation follows by evaluation at zero. Coassociativity,
the two counit composites and the two antipode composites are precisely
the polynomial and inverse identities just checked on $t$; they also
hold on $z$ because its value is the forced inverse of $1+\rho t$.
This verifies every algebra map and its group interpretation.

For smoothness, the presentation has one equation in $t,z$, and its
partial derivative in $z$ is the unit $1+\rho t$. It is a standard
smooth presentation of relative dimension $2-1=1$. The same claim
can be checked directly by its infinitesimal maps. Given a nilpotent
ideal $J\subset S$ and a point $\bar t$ over $S/J$, lift $\bar t$
to any $t\in S$. The element $1+\rho t$ is a unit: if $b$ lifts an
inverse modulo $J$, write $(1+\rho t)b=1+e$ with $e\in J$, and use
the finite inverse $\sum_{j=0}^{N-1}(-e)^j$ for $e^N=0$.
Assigning $z$ that inverse lifts the homomorphism $A\to S/J$.
The differential relation is
\[
 \rho z\,dt+(1+\rho t)\,dz=0.
\]
It identifies $\Omega_{A/R}$ with $A\,dt$ by
$dz\mapsto-\rho z^2dt$, with inverse sending the basis vector to
$dt$. These inverse maps verify the rank-one differential calculation.
Each geometric fiber is the open set $1+\rho t\ne0$ in an affine
line, containing $t=0$, so its dimension is one. Here we use only the
standard smooth-presentation criterion, equivalently finite presentation
with the displayed infinitesimal lifting property.

For $\rho=0$ the two coordinate algebras and group laws are identical
through $t\mapsto t$. If $\rho$ is a unit, the substitutions
$v=1+\rho t$ and $t=(v-1)/\rho$ preserve the localization relations
and are inverse on their generators. Thus they give the asserted
scheme isomorphism as well as both pointwise inverse maps.
Conversely suppose $j_\rho$ is surjective on every test algebra.
Take $S=R[\epsilon]/(\epsilon^2)$ and the unit $1+\epsilon$,
whose inverse is $1-\epsilon$. A preimage $a+b\epsilon$ satisfies
$\rho a=0$ and $\rho b=1$, by the free basis $(1,\epsilon)$.
Thus $\rho$ is a unit, with inverse $b$. There is also a direct
failure witness when $\rho$ is not a unit: in the nonzero ring
$S=(R/\rho R)[v,v^{-1}]$, the image of $j_\rho$ is $1$, while
$v\ne1$ because distinct Laurent monomials are independent.

For $R\to S$ the actual coordinate-algebra comparison sends
$s\otimes r t^i z^j$ to $sf(r)t^iz^j$; its inverse sends a polynomial
$\sum s_{ij}t^iz^j$ to $\sum s_{ij}\otimes t^iz^j$.
The relation in each algebra is the image of the other, so these maps
descend and are inverse. They intertwine all the Hopf formulas and
evaluation maps. On scheme charts the same generator assignments agree
on overlaps and therefore glue, with inverses that glue in the same
way. The zero ring has its unique points and satisfies the formulas.
\end{proof}

\subsection{The marked coordinate model used by the centralizer}
We retain the exact model and inverse basis maps of
Theorem~\ref{pin:thm-rigid-model}. Thus
\[
 E=Rs_0\oplus\bigoplus_{i=0}^nRa_i,\qquad a_{-1}=s_0,
 \qquad \tau_i=I+a_i\phi_i,
\]
where $\phi_i(a_{i-1})=1$, $\phi_i(a_i)=\mu_i=\lambda_i-1$,
$\phi_i(a_{i+1})=\beta_i$ when $i<n$, and all other entries vanish.
The $\lambda_i$ are units. Put $\beta_n=0$, $w_{n+1}=0$, $w_n=1$,
and define the remaining coefficients by
\begin{equation}
 \begin{gathered}
 w_{i-1}=-\mu_iw_i-\beta_iw_{i+1},\qquad
 w=\sum_{j=-1}^n w_j a_j,\\
 \rho=w_{-1},\qquad \pi\Bigl(\sum x_ja_j\Bigr)=x_{-1}.
 \end{gathered}
 \label{ucr:eq-fixed-vector}
\end{equation}
Write $N=w\pi$. In particular $N^2=\rho N$.

Why is there a second generator besides the scalars?
For comparison, in Hongsheng Hu's complex generalized geometric
representations of Coxeter groups the reflection vectors form a
basis. With finite pair orders and connected associated graph the
commutant consists of scalars
\citep[(3.1), Lemma~3.2 and Corollary~3.17, pp.~9--10, 17]{ucrHu}.
Here the directions \(a_i\) span a hyperplane. This leaves a map
from the quotient line to the common fixed line, namely \(N\).
The calculation below identifies the commutant algebra with
\(R[z]/(z^2-\rho z)\) by \(z\mapsto N\), over the base ring
and after every change of coefficients.

\begin{theorem}[Linear and projective centralizers]
\label{ucr:thm-centralizer}
For every $n\geq0$, the common fixed module is $Rw$, and every
endomorphism commuting with all $\tau_i$ is uniquely
\begin{equation}
 g=cI+tN.
 \label{ucr:eq-commutant}
\end{equation}
Composition in these coordinates is
$(c,t)(d,s)=(cd,cs+dt+\rho ts)$, and
\[
 \det g=c^{n+1}(c+\rho t).
\]
The invertible locus has $c,c+\rho t\in R^\times$, and its canonical
group isomorphism is
\begin{equation}
 \mathbf G_m\times U_\rho\xrightarrow{\sim}
 \operatorname{Aut}(E,(\tau_i)),\qquad
 (c,u)\longmapsto c(I+uN).
 \label{ucr:eq-linear-centralizer}
\end{equation}
For $n\geq1$ the projective centralizer in the fppf sheaf
$\operatorname{PGL}(E)=\operatorname{GL}(E)/\mathbf G_m$ is
canonically $U_\rho$, by $u\mapsto[I+uN]$.
All coefficient extraction, inverse maps and group maps commute with
marked-model isomorphisms and arbitrary scalar extension.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{ucr:proof-centralizer}
For $x=\sum x_ja_j$, the equation $\phi_i(x)=0$ is
$x_{i-1}+\mu_ix_i+\beta_ix_{i+1}=0$.
Starting with its last coordinate, the descending equations give
$x_j=x_nw_j$ at every index. Conversely the recurrence makes $w$
a solution. Thus $r\mapsto rw$ and the last-coordinate map are
inverse isomorphisms between $R$ and the common kernel. Since
$\tau_i-I=a_i\phi_i$ and $a_i$ is a basis vector, this kernel is
exactly the common fixed module.

Let $g$ commute with $\tau_i$. The equation
$g a_i\phi_i=a_i\phi_i g$, evaluated at $a_{i-1}$, gives
$g a_i=c_i a_i$, where $c_i=\phi_i(g a_{i-1})$.
Substitution back and the coefficient of $a_i$ give
$\phi_i g=c_i\phi_i$. For $i\geq1$, evaluation at $a_{i-1}$ now
gives $c_i=c_{i-1}$, because $g a_{i-1}=c_{i-1}a_{i-1}$.
Let their common value be $c$; for $n=0$ take its single value.
Then $g-cI$ kills every $a_i$, and $\phi_i(g-cI)=0$ for all $i$.
Its value on $s_0$ therefore equals $tw$ for the uniquely recovered
last coordinate $t$. This proves \eqref{ucr:eq-commutant}.
Conversely $N a_i=0$ and $\phi_iw=0$, so both $N(a_i\phi_i)$ and
$(a_i\phi_i)N$ vanish. Every displayed $g$ commutes.
The inverse extraction is thus the $a_0$ coordinate of $g a_0$ for
$c$, and the $a_n$ coordinate of $(g-cI)s_0$ for $t$.
Both are defined over the original ring, including nilpotents.

Expansion with $N^2=\rho N$ gives the composition law.
In the basis $(s_0,a_0,\ldots,a_n)$ the first diagonal entry of
$g$ is $c+\rho t$, and the remaining diagonal block is $cI$;
all entries outside its first column and diagonal vanish.
This proves the determinant formula without division.
An invertible $g$ has a unit determinant. A product is a unit in a
commutative ring exactly when all its factors are units: an inverse
of one factor is the product of the other factors and an inverse of
the product. Hence both $c$ and $c+\rho t$ are units.
Conversely their inverses give
\begin{equation}
 g^{-1}=c^{-1}I-\frac{t}{c(c+\rho t)}N.
 \label{ucr:eq-commutant-inverse}
\end{equation}
The coefficient of $N$ in either product is
$t/c-t/(c+\rho t)-\rho t^2/[c(c+\rho t)]=0$;
the scalar coefficient is one. Thus both inverse identities hold.
Set $u=t/c$. Then $1+\rho u=(c+\rho t)/c$ is a unit, and
$g=c(I+uN)$. This and the preceding extraction give both inverse
maps of \eqref{ucr:eq-linear-centralizer}. Their products correspond
to scalar multiplication and the law \eqref{ucr:eq-law} separately.

Now let $n\geq1$ and take a section of the projective centralizer.
Fppf-locally choose a matrix lift $g$. Equality of its conjugate of
$[\tau_i]$ with $[\tau_i]$ gives, after a common refinement, a unit
$\epsilon_i$ such that
\[
 g\tau_i g^{-1}=\epsilon_i\tau_i.
\]
The rank-one operator $g(a_i\phi_i)g^{-1}$ then equals
$(\epsilon_i-1)I+\epsilon_i a_i\phi_i$.
Choose a basis index $j$ distinct from $i$ and $i-1$; it exists
because the rank $n+2$ is at least three. In rows $(i,j)$ and
columns $(i-1,j)$ the latter matrix has minor
\[
 \det\begin{pmatrix}
 \epsilon_i&\epsilon_i\phi_i(a_j)\\0&\epsilon_i-1
 \end{pmatrix}=\epsilon_i(\epsilon_i-1).
\]
Every two-by-two minor of a rank-one outer product vanishes, by
commuting its four factors. Thus $\epsilon_i=1$, because it is a
unit. All the local lifts commute linearly and so have the unique
form $c(I+uN)$ above.

Changing a matrix lift by a scalar unit multiplies $c$ and $t$ by
the same unit; their ratio $u$ is unchanged. Therefore these local
parameters agree on every common refinement and glue uniquely to a
section of $U_\rho$. Its projective image is the original section.
Conversely extracting from the lift $I+uN$ returns exactly $u$.
This proves both inverse sheaf maps, without requiring a global
matrix lift for an arbitrary projective section. The composition law
shows they are group maps. It also proves injectivity directly: a
scalar equality between $I+uN$ and $I+vN$ forces its scalar to be one
on the basis vectors $a_i$, and then its $a_n$ coordinate on $s_0$
gives $u=v$.

Every entry of $w$ is a polynomial in the given parameters, so the
common-kernel maps and extraction commute with scalar extension.
The coefficient algebra of the linear centralizer is explicitly
$R[c,c^{-1},u,(1+\rho u)^{-1}]$, with all tensor comparisons obtained
by sending its displayed generators to their images. Their inverse
sends each target polynomial to the same polynomial in the tensor
algebra; the unit relations are preserved. The projective inverse
uses the same parameter after local lifting, hence commutes with
pullback and common refinement as well. A marked-model isomorphism
sends $s_0,a_i,w$ to their named images and transports $\pi$ by the
inverse basis map; it therefore carries $N$ to its conjugate and
preserves exactly $c,t,u$. The inverse marked map reverses these
identifications. All assertions consequently hold on schemes in
these marked charts and glue through the displayed inverses.
\end{proof}

\paragraph{A single reflection in the polygon notes.}
\label{ucr:par-tensor}
A calculation among the cyclotomic formulas gives a small
example of the first step of the proof. In cote~78, scan~122
\citep{GrothCote78}, much of the calculation is struck through.
Its intended application is unclear. In a free module of rank
at least two put \(x=e_1\) and \(\ell=-2e_1^\vee+e_2^\vee\).
The tensor equation on the sheet reads
\[
             (g^\vee\ell)\otimes x=\ell\otimes gx .
\]
Under \(\ell\otimes x\mapsto(v\mapsto\ell(v)x)\) it means
that \(g\) commutes with the involution \(I+x\ell\).
Evaluation at \(e_2\) gives \(gx=cx\), then
\(\ell g=c\ell\), where \(c=g_{11}\). Equivalently
\[
 g_{i1}=0\quad(i\geq2),\qquad
 g_{22}=g_{11}+2g_{12},\qquad
 g_{2j}=2g_{1j}\quad(j\geq3).
\]
These equations are sufficient even in characteristic two.
The unit coefficient of \(e_2^\vee\) is what allows us to
read the first column without dividing by two. With
\(a_0=e_1,\ s_0=e_2\) the rank-two example is the marked
model with \(\lambda_0=-1\).

\begin{proposition}[The projective centralizer in rank two]
\label{ucr:prop-rank-two}
Let \(n=0,\ \lambda=\lambda_0\in R^\times\) and
\(\rho=1-\lambda\). Define the closed subgroup
\[
 H_\lambda=\{\epsilon\in\boldsymbol{\mu}_2:
             (1+\lambda)(\epsilon-1)=0\}.
\]
In the marked basis the projective centralizer of
\([\tau_0]\) is \(U_\rho\rtimes H_\lambda\).
The action of \(\epsilon\) on \(U_\rho\) is
\begin{equation}\label{ucr:eq-rank-action}
        u\longmapsto\frac{\epsilon u}{1+(1-\epsilon)u}.
\end{equation}
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{ucr:proof-rank-two}
A local lift \(g\) conjugates \(\tau=\tau_0\) to
\(\epsilon\tau\). The unit \(\epsilon\) is unique, unchanged
under scaling the lift and multiplicative in the projective
section. It therefore descends. Determinant and trace give
\(\epsilon^2=1\) and \((1+\lambda)(\epsilon-1)=0\).
The kernel is \(U_\rho\) by the linear assertion of
Theorem~\ref{ucr:thm-centralizer} modulo scalars.

Conversely, in the cyclic basis \((s_0,\tau s_0)\),
\[
 \tau=\begin{pmatrix}0&-\lambda\\1&1+\lambda\end{pmatrix},
 \qquad D_\epsilon=\begin{pmatrix}1&0\\0&\epsilon\end{pmatrix}.
\]
Indeed \(\tau s_0=s_0+a_0\) and
\((\tau-I)(\tau-\lambda I)=0\). The two equations for
\(H_\lambda\) now give
\(D_\epsilon\tau D_\epsilon^{-1}=\epsilon\tau\).
This gives a section as groups over the base ring.
Since \(N=\tau-\lambda I\), conjugation sends \(N\) to
\(\epsilon N+(1-\epsilon)I\). The coefficient
\(1+(1-\epsilon)u\) of \(I\) in the conjugate of \(I+uN\)
is a unit by the linear unit test. Dividing by it gives
\eqref{ucr:eq-rank-action}.
\end{proof}

\paragraph{The stabilizer of the first point.}\label{ucr:par-twisted-start}
In the basis \((s_0,w)\) a line \([x:y]\) and its transform
under \(\tau\) are spanned locally by the columns of
\[
 \begin{pmatrix}x&\lambda x\\ y&x+y\end{pmatrix}.
\]
Thus the open set of lines giving a basis with their transform
is the complement of the divisor \(Z\) with equation
\(x(x+\rho y)=0\), just as for the longer chains below.
On this open set \(U_\rho\) takes \([1:0]\) to \([1:u]\)
simply transitively. The stabilizer of \([1:0]\) in the full
projective centralizer is exactly the copy of \(H_\lambda\)
given by \(D_\epsilon\).

On \(Z\), where \(z=x/y\) satisfies \(z(z+\rho)=0\), the action
of \(D_\epsilon\) is
\[
 z\longmapsto\epsilon z+\epsilon-1.
\]
Indeed \(D_\epsilon w=\epsilon w+(1-\epsilon)s_0\).
The action is the identity precisely for \(\epsilon=1\),
by the free basis \(1,z\). The subgroup \(U_\rho\) acts
identically there, since \(z/(1+u(z+\rho))=z\).
The denominator has inverse \(1- u(z+\rho)/(1+\rho u)\).
Consequently identity on the divisor picks out \(U_\rho\)
even in rank two.

For \(\lambda=-1\) the extra group is all of \(\boldsymbol{\mu}_2\).
Over \(\Z\) the class of \(D_{-1}\) interchanges the sections
\(z=0,-2\). In the original basis the two symmetries have representatives
\[
 \tau=\begin{pmatrix}1&0\\1&-1\end{pmatrix},
 \qquad
 g=\begin{pmatrix}-1&2\\0&1\end{pmatrix}
 \quad\text{with}\quad g\tau=-\tau g,\quad g^2=I ,
\]
where \(g\) represents the extra symmetry. The difference of the two products has
an entry equal up to sign to \(2\). No unit multiple of \(g\) can
commute linearly after faithfully flat extension of \(\Z\).
In characteristic two the two sections coincide. Over
\(\F_2[\eta]/(\eta^2)\), the element \(\epsilon=1+\eta\)
still acts by \(z\mapsto z+\eta(1+z)\) on the doubled point.
Over a field of characteristic two there is only one point of this group,
but as a group scheme it has length two.

\paragraph{The literal transpose and the contragredient parameter.}
For $N=w\pi$, its transpose is the map
\[
 N^\vee:E^\vee\longrightarrow E^\vee,
 \qquad \psi\longmapsto\psi(w)\pi.
\]
For every $x,\psi$, evaluation gives
$(N^\vee\psi)(x)=\psi(w)\pi(x)=\psi(Nx)$, proving the
transpose square. Thus for $u_t=I+tN$ the literal transpose is
$u_t^\vee=I+tN^\vee$. Its contragredient is
\[
 (u_t^{-1})^\vee=I-\frac{t}{1+\rho t}N^\vee
                =u_{\iota(t)}^\vee,
 \qquad \iota(t)=-\frac{t}{1+\rho t}.
\]
This last map satisfies the exact invariant-evaluation identity
$((u_t^{-1})^\vee\psi)(u_t x)=\psi(x)$.
The inverse formula gives $1+\rho\iota(t)=(1+\rho t)^{-1}$ and
$\iota(\iota(t))=t$, so the parameter comparison is involutive.
Since $U_\rho$ is commutative, reversing the order of its products
under transposition does not change the result; these transpose
operators give the stated action at the same parameter, and the
contragredient action is related by this explicit group inversion.
All evaluation identities and inverse formulas commute with scalar
extension. This is the precise relation to the source~39 replacement
of ``contragredient'' by ``transpose''.
\subsection{Source readings and comparisons}
\subsubsection*{The one-parameter group and the scopes of the original and of Theorem~68.1 in the compilation}
\label{ucr:sf-group}
On cote~72, scan~38 (archive sheet~37), Grothendieck defines
$\operatorname{Spec}\mathcal O[T]_{1+\rho T}$, the product
$t+s+\rho ts$, and the multiplicative map $t\mapsto1+\rho t$.
One reading of the insertion gives smoothness, commutativity
and relative dimension one. An earlier transcription tentatively
reads associativity, commutativity and an identity denoted by $1$.
The formulas distinguish the two coordinates without deciding the
handwriting. The identity $t=0$ maps to $1$.
The asserted isomorphism criterion is that $\rho$ be a unit
\cite{GrothCote72}.
The lower expression identifying $\rho$ with a parameter polynomial
has deletions and a $\lambda/\beta$ convention change. We define
$\rho=\pi(w)$ through the exact normalized basis; no cancelled polynomial is restored.

Theorem~68.1 of the compilation states the exact all-ring point law and unit criterion used here \cite[p.~347]{Hua2026}.
Its explicit scope paragraph on p.~349 excludes the group-scheme
smoothness, projective centralizer and flag statements from that
formalized scope. The smooth chart, differential
inverse and all Hopf maps are proved in the text.

\subsubsection*{The linear commutant, projective descent and dual operation}
\label{ucr:sf-centralizer}
Cote~72, physical~39 (archive sheet~38), states the maps from $U_\rho$ and from $\mathbf G_m\times U_\rho$, then calls both isomorphisms \cite{GrothCote72}.
Theorem~68.1 of the compilation supplies the exact all-ring linear commutant and
unit-group statement \cite[Theorem~68.1, p.~347]{Hua2026}.
The theorem here gives its full coefficient inverse and proves
the projective passage in rank at least three by a rank-one minor
over the original ring, then fppf-local matrix lifts and parameter
descent. The rank-two calculation
on p.~\pageref{ucr:prop-rank-two} exhibits the extra group,
including an anticommuting matrix over the integers and
a symmetry over the dual numbers. Only local matrix lifts
are needed.

The source changes the word ``contragredient'' to ``transpose'' for
the dual operation. For $N=w\pi$, the exact transpose is
$N^\vee(\psi)=\psi(w)\pi$; the contragredient uses the inverse
parameter $-t/(1+\rho t)$. The explicit evaluation and inverse identities in that paragraph relate those two actions.
The same tensor symbol is written twice on~39, but the typed domain
of the second action is the dual module; the evaluation map, rather
than an untyped equality, determines its tensor order.

\section{The start torsor and the full two-section divisor}
\label{std:sec-start-divisor}

We use the exact marked model and the notation $w,\pi,\rho,N$
of \eqref{ucr:eq-fixed-vector}, with $n\geq1$.
The normalized-start calculation is the pointwise statement of Theorem~68.1 in the compilation. The source later specifies the full divisor and the
flag torsor \cite[Theorem~68.1, p.~347]{Hua2026}
\cite{GrothCote72}.
The flag coordinates of Theorem~\ref{pin:thm-flag-pencils}
normalize the first line by $\pi$. To read the group law
we normalize it by $\phi_0$ instead.

\begin{theorem}[Starts and the automorphisms fixing the two-section divisor]
\label{std:thm-divisor-torsor}
Put $W=\bigcap_{i=1}^n\ker\phi_i$. Then $W=Rs_0\oplus Rw$.
In $D=\mathbf P_{\rm lines}(W)$ write $[x:y]$ for the line of
$xs_0+yw$, and put
\[
 c=\mathbf P(Rw),\qquad d=\mathbf P(R(w-\rho s_0)).
\]
Their sum as effective Cartier divisors is
\begin{equation}
 Z=c+d:\quad x(x+\rho y)=0.
 \label{std:eq-divisor}
\end{equation}
It lies in the chart $y\ne0$ and has algebra
$R[z]/(z(z+\rho))$, with $z=x/y$, finite free of rank two over $R$.
There are canonical inverse scheme maps
\begin{equation}
 U_\rho\xrightarrow{\sim}D\setminus Z,
 \qquad t\longmapsto[1:t],\qquad t=y/x.
 \label{std:eq-open-torsor}
\end{equation}
The corresponding vectors $s_0+tw$ are exactly the starts satisfying
$\phi_0(s)=1$, $\phi_i(s)=0$ for $i>0$, and the complete orbit-basis
condition. Through the precise maps of
Theorem~\ref{pin:thm-flag-pencils}, the nondegenerate flags form the
same $U_\rho$-torsor.

The subgroup of $\operatorname{PGL}(W)$ whose restriction to the
scheme $Z$ is the identity is also canonically $U_\rho$, by
\begin{equation}
 t\longmapsto
 \left[\begin{pmatrix}1&0\\t&1+\rho t\end{pmatrix}\right].
 \label{std:eq-divisor-stabilizer}
\end{equation}
This is the restriction to $W$ of $I+tN$ in the full projective
centralizer. All inverse maps, actions, marked arrows and scalar
extensions commute. At $\rho=0$ the group is $\mathbf G_a$; the
stabilizer of the specified section $c$ instead has matrices
$\left[\begin{smallmatrix}1&0\\t&a\end{smallmatrix}\right]$,
$a\in R^\times$, and product $(t,a)(s,b)=(t+as,ab)$.
Its restriction to the doubled section acts on $z$ by $a^{-1}z$.
Thus its pointwise-identity subgroup on that doubled scheme is
exactly $a=1$.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{std:proof-divisor-torsor}
The descending equations $\phi_i(v)=0$ for $i=n,\ldots,1$
express all $a_0,\ldots,a_{n-1}$ coefficients in terms of the last
coefficient; the $s_0$ coefficient is free. If that coefficient is
$r$ and the last is $y$, the vector is
$r s_0+y(w-\rho s_0)=(r-\rho y)s_0+yw$.
This gives the explicit inverse to the basis map $R^2\to W$:
\[
 v\longmapsto\bigl(\pi(v)-\rho v_n,v_n\bigr).
\]
In these coordinates $\phi_0(v)=x$ and $\pi(v)=x+\rho y$.
Consequently $c$ has equation $x=0$ and $d$ equation $x+\rho y=0$.
Both are line subbundles, with inverse coordinates given by their
$w$ coefficient.

On the chart $y\ne0$ their sum has the monic equation $z(z+\rho)$;
a monic polynomial is a nonzerodivisor, by its highest coefficient.
On the chart $x\ne0$, its equation is $1+\rho v$ where $v=y/x$.
This is also a nonzerodivisor: if $(1+\rho v)\sum b_jv^j=0$,
the constant coefficient gives $b_0=0$ and induction gives every
$b_j=0$. Thus the displayed product defines an effective Cartier
divisor. Inside that latter chart its equation gives $\rho v=-1$,
so $v$ is a unit with inverse $-\rho$. Hence every point of the
scheme $Z$ lies in $y\ne0$, including its nilpotent structure.
Its algebra is as asserted. Division by the monic polynomial gives
the inverse $R$-module maps between $R^2$ and this algebra through
$(a,b)\mapsto a+bz$ and the unique remainder coefficients.
This proves the finite free rank-two assertion over every base.

On the complement both $x$ and $x+\rho y$ are units relative to a
local generator of the tautological line: their product being a unit
forces each factor to be a unit. Projection to the $x$ coordinate
therefore trivializes that line, with unique normalized vector
$s_0+tw$. The second condition becomes $1+\rho t\in R^\times$.
This proves \eqref{std:eq-open-torsor} and both inverse maps even for
line subbundles not initially supplied with a generator.

A vector satisfying the stated functional equations has $x=1$ and
therefore equals $s_0+tw$ for one $t$. Because every $\tau_i$ fixes
$w$, its successive orbit vectors are $s_j+tw$.
The endomorphism $I+tN$ sends the original basis $(s_j)$ to those
vectors: $\pi(s_j)=1$. Its determinant is $1+\rho t$.
Thus the new vectors form a basis exactly on $U_\rho$.
To obtain the coefficients, first apply $I-tN/(1+\rho t)$,
then take coordinates in $(s_j)$.

For comparison with Theorem~\ref{pin:thm-flag-pencils} put
\[
 d_0=w-\rho s_0,\qquad \kappa=\phi_0(d_0)=-\rho,
 \qquad v=s_0+z d_0,\quad 1-\rho z\in R^\times.
\]
Here $d_0$ is the vector called $d$ in that theorem.
Its line gives the section $d$ above. The two normalizations satisfy
\begin{align}
 z&=\frac{t}{1+\rho t},&
 v&=(1+\rho t)^{-1}(s_0+tw),\\
 t&=\frac{z}{1-\rho z},&
 s_0+tw&=(1-\rho z)^{-1}v.
 \label{std:eq-normalization}
\end{align}
Substitution gives $1-\rho z=(1+\rho t)^{-1}$ and both parameter
composites equal the original parameter. The vector identities
follow by replacing $w$ with $\rho s_0+d_0$. Multiplication by these
units preserves every span. Hence the flag map here is precisely
\[
 t\longmapsto
 F_i=R(s_0+tw)+\operatorname{span}(a_0,\ldots,a_{i-1})
 \qquad(0\leq i\leq n),
\]
with the fixed endpoints $0,E$. Its inverse takes the first line,
uses $(\phi_0|_{F_0})^{-1}(1)$ and extracts the last coordinate.
Indeed $\phi_0(v)=1-\rho z$ is a unit. Thus
\eqref{std:eq-normalization} identifies the two inverses
over every test algebra.

The action of $u\in U_\rho$ sends $s_0+tw$ to
$s_0+(u+t+\rho ut)w$. It fixes each $a_i$, so it carries every flag
prefix to the corresponding prefix. Given parameters $t,t'$, the
unique action parameter carrying the first start to the second is
\[
 u=\frac{t'-t}{1+\rho t},\qquad
 1+\rho u=\frac{1+\rho t'}{1+\rho t}.
\]
Both denominators are the declared units. Substitution proves the
forward and inverse identities of the torsor map, and its uniqueness.
This provides the action on flags and the inverse action too.

We next prove the full divisor-stabilizer statement. Fppf-locally
lift a projective automorphism to
$M=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)$.
If its restriction to $Z$ is identity, the image of its chart
coordinate $z$ is $(az+b)/(cz+d)$ and equals $z$ in
$R[z]/(z^2+\rho z)$. The denominator is a unit because the identity
map lands in the same chart. After multiplication and reduction,
\[
 b+(a-d+\rho c)z=0.
\]
The free basis $(1,z)$ gives $b=0$ and $d=a+\rho c$.
Conversely these equations and invertibility of $M$ make both $a$
and $d$ units, since its determinant is $ad$.
In the divisor algebra one has
\[
 (cz+d)(a-cz)=ad,
\]
using $z^2=-\rho z$ and $d-a=\rho c$. This proves that the
chart denominator is a unit, with the displayed inverse divided by
$ad$. The same equations then give $(az)/(cz+d)=z$, so the
restriction really is identity on the complete scheme $Z$.
Normalize by the unit $a$ and put $t=c/a$. This gives exactly
\eqref{std:eq-divisor-stabilizer}, with $1+\rho t=d/a$ a unit.
Changing a lift by a scalar changes $a,c$ by the same factor;
therefore $t$ glues, and extraction from the displayed representative
returns $t$. Both inverse sheaf maps follow. Matrix multiplication
is \eqref{ucr:eq-law}, and the inverse matrix is the representative
at $-t/(1+\rho t)$.

Restricting $N=w\pi$ to the basis $(s_0,w)$ gives
$\left(\begin{smallmatrix}0&0\\1&\rho\end{smallmatrix}\right)$,
which proves that the two projective group maps agree through the
actual restriction. At $\rho=0$, a matrix preserving the specified
section $Rw$ has $b=0$, with $a,d$ units. Normalizing its first
diagonal entry gives $\left(\begin{smallmatrix}1&0\\t&a\end{smallmatrix}\right)$.
Their products and inverses are
\[
 (t,a)(s,b)=(t+as,ab),\qquad
 (t,a)^{-1}=(-a^{-1}t,a^{-1}).
\]
On $R[z]/z^2$ the induced coordinate is
$z/(tz+a)=a^{-1}z$. It equals $z$ exactly when $a=1$, because $z$
is a free basis element. The inclusion of the doubled-scheme identity
group is $t\mapsto(t,1)$, with inverse the first coordinate on its
image. Over $\mathbf Q$, $(0,2)$ fixes the section and acts by
$z\mapsto z/2$ on the doubled point, so is outside that image.

Every coordinate extraction above is an inverse between explicit
free modules or affine localizations. Their scalar-extension maps
send a pure tensor to the same polynomial or basis expression with
extended coefficients, and their inverses send each target generator
to the corresponding tensor generator. The equations defining $W$
are compatible through the displayed basis inverse, without relying
on an arbitrary kernel commuting with tensor product. The divisor
quotient comparison sends $s\otimes(a+bz)$ to
$sf(a)+sf(b)z$, with the inverse from its free basis.
The normalization units, action inverse and matrix ratios are
preserved by these maps. On overlaps they agree by the uniqueness
of normalization and of the projective parameter; consequently they
glue on schemes and under arbitrary pullback. Marked isomorphisms
carry the named basis and all these expressions to their named
images; their inverse gives the reverse maps on flags, divisors and
groups. The empty base has its unique data throughout.
\end{proof}

\paragraph{The section and the reduced support over a nonreduced base.}
The arbitrary-base stabilizer just proved fixes the specified section
with its given scheme structure. Over a field that section is a
reduced point. If one instead forgets the nilpotent base structure,
the stabilizer can acquire additional matrices. For example, over
$R=\mathbf F_2[\epsilon]/\epsilon^2$ with $\rho=0$, the invertible
matrix $\left(\begin{smallmatrix}1&\epsilon\\0&1\end{smallmatrix}\right)$
reduces to the identity but sends the generator $(0,1)$ to
$(\epsilon,1)$, which does not belong to $R(0,1)$.

\subsection{Forgetting the flag}
\label{std:sec-forget}

A flag gives an origin for the group law on the possible starts.
What is left when the flag is forgotten? On cote~72, scans~89--91,
Grothendieck proposes to keep the parameters and a torsor.
Scans~12--13 consider another choice, the combinatorial frame.
We first keep the generators ordered and change only the
geometric flag \citep{GrothCote72}.

Fix \(n\geq1\) and a scheme \(S\). Work on projective bundles of
lines in vector bundles \(E\) of rank \(n+2\), with projective linear
isomorphisms over \(S\). Such arrows are locally linear up to
scalars. They allow a tensor factor by a line bundle, as in
Theorem~\ref{thm:npl-normalization}. Take strict projective
pseudo-reflections \([\tau_0],\ldots,[\tau_n]\) commuting at
distance greater than one. In this rank their strict lifts
\(\tau_i\) are unique by that theorem. The lifts commute at the
same distances, since conjugation preserves strictness. Write
\(L_i=\operatorname{im}(\tau_i-I)\) and
\(H_i=\ker(\tau_i-I)\). These are a line and a hyperplane
subbundle. Strictness means locally \(\tau_i-I=a_i\phi_i\)
with \(a_i\) a generator of a line summand and \(\phi_i\)
surjective.

\paragraph{The local test.}\label{std:par-local-test}
An adapted flag satisfying \eqref{pin:eq-admissible-flags}
exists Zariski locally if and only if
\begin{equation}\label{std:eq-unpinned}
 \begin{gathered}
 L_0,\ldots,L_n\text{ are independent on every fiber},\\
 H_0^\perp,\ldots,H_n^\perp\text{ are independent on every fiber},\\
 L_i\longrightarrow E/H_{i+1}\text{ is an isomorphism}\quad(i<n).
 \end{gathered}
\end{equation}
These are the conditions of scan~88, part B. Here \(H_i^\perp\)
means its annihilator in the dual bundle. For necessity, choose
a local generator \(v_0\) of the first line. The induction of
Theorem~\ref{pin:thm-flag-pencils} uses only the flag conditions
to give a basis \(v_{i+1}=\tau_i v_i\), starting with \(v_0\).
Its differences trivialize \(L_i\). For \(j>0\),
\((\tau_j-I)v_0\) belongs both to \(L_j\) and to the first
line, hence is zero. Now apply Theorem~\ref{pin:thm-rigid-model}.
The matrix of the covectors on \(v_0,a_0,\ldots,a_{n-1}\)
is triangular with diagonal one. This proves all three assertions.

Conversely, work in local generators. The independence tests give
subbundles by inverting maximal minors. Distant commutation gives
both distant zero pairings, by comparing the independent image
lines in the commutator. Put
\[
 C=\sum_i L_i,\qquad W=\bigcap_{i=1}^n H_i,\qquad
 Y=\sum_{i=0}^{n-1} L_i .
\]
The map \(Y\to\bigoplus_{i=1}^n E/H_i\) is triangular with
invertible diagonal. Hence \(E=Y\oplus W\), \(W\) has rank two,
and \(W\to E/C\) is onto. Independence of all the covectors
gives a surjection \(W\to E/H_0\) as well. The kernels give the
two points \(d,c\), respectively, on the line of starts.
Every residue field has at least three points on a projective line.
Choose a point outside the two sections, lift it in an affine
chart and shrink to keep both quotient coordinates invertible.
For a local generator \(v\) of this line, \(v,a_0,\ldots,a_n\)
is a basis. Successive orbit differences are multiples of
\(a_0,\ldots,a_n\), with first multiplier \(\phi_0(v)\) and
each next multiplier obtained by multiplying by the unit
\(\phi_{i+1}(a_i)\). The resulting basis gives the required flag.
For the projection and two explicit open charts see
Theorem~\ref{thm:local-primed-starts}. Here both directions of
the distant pairing condition are available.

\begin{proposition}[The parameters and the torsor of flags]
\label{std:prop-twist}
The groupoid of these ordered projective systems satisfying
\eqref{std:eq-unpinned} is equivalent to that of pairs
\[
 \bigl((\lambda_0,\ldots,\lambda_n,\beta_0,\ldots,\beta_{n-1}),T\bigr).
\]
The parameters are global functions, the \(\lambda_i\) are units,
and \(T\) is a right fppf torsor under \(U_\rho\), with \(\rho\)
given by \eqref{ucr:eq-fixed-vector}. Arrows preserve the parameters
and are equivariant isomorphisms of torsors. The torsor is the
scheme of adapted nondegenerate flags. Every such torsor is
Zariski locally trivial. The equivalence commutes with base change.
\end{proposition}

\begin{proof}\label{std:proof-twist}
Choose a flag locally. The basis just constructed gives the
parameters of Theorem~\ref{pin:thm-rigid-model}. Changing the
generator of the first line multiplies the entire basis by a
common unit. A different flag is obtained from the first by
\(I+tN\) by Theorem~\ref{std:thm-divisor-torsor}. This map
commutes with every \(\tau_i\), so the new orbit has the same
parameters. This also proves independence of a local linear
representative of a projective arrow. Hence the parameters glue.

Let \(M\) denote the standard projective system for this tuple,
with distinguished flag \(F_*\), and \(X\) the given system.
A local isomorphism \(M\to X\) preserving the ordered operators
is determined by the image of \(F_*\). Indeed the orbit basis
constructs such a map from any flag, uniquely up to a common
scalar on the linear representative. Thus
\(\operatorname{Isom}(M,X)\) is precisely the flag scheme.
Precomposition gives its right action by
\(\operatorname{Aut}(M)=U_\rho\), by
Theorem~\ref{ucr:thm-centralizer}. This step uses \(n\geq1\).
In rank two Proposition~\ref{ucr:prop-rank-two} exhibits the
possible stabilizer.

Conversely form the contracted product
\[
 T\times^{U_\rho} M,\qquad (p u,x)\sim(p,u x).
\]
To apply Theorem~\ref{qrd:thm-represented-descent} to the
underlying vector bundles with operators, observe that the
projective action
lifts to the homomorphism \(u\mapsto I+uN\).
If \(p_b=p_a u_{ab}\) for local sections of \(T\), glue the
standard vector bundles by \(I+u_{ab}N\) from chart \(b\) to
chart \(a\). Equation~\eqref{ucr:eq-law} gives the cocycle,
and commutation gives descent of every operator. The projectivization
is the contracted product. Conditions \eqref{std:eq-unpinned}
hold since they can be checked after field extension. The local
test now gives Zariski local sections even if we started with an
fppf cover.

The two comparisons are evaluation \([p,x]\mapsto p(x)\) for
\(T=\operatorname{Isom}(M,X)\), and \(p\mapsto(x\mapsto[p,x])\)
in the other direction. In the chart of \(p_a\) their inverses
send \(y\) to \([p_a,p_a^{-1}(y)]\) in the first case, and the
map \(x\mapsto[p_a,u x]\) to \(p_a u\) in the second.
The relation in the contracted product makes both independent
of the chart. Arrows act by postcomposition on isomorphisms
and by \([p,x]\mapsto[f(p),x]\) on contracted products.
These formulas prove naturality and commute with pullback.
\end{proof}

\paragraph{A line bundle without a choice of flag.}
When \(\rho\) is a unit the character \(u\mapsto1+\rho u\)
identifies \(U_\rho\) with \(\mathbb G_m\). A torsor is then
the bundle of generators of an invertible sheaf, obtained
by gluing a line with these transition functions
\citep[compare Theorem~59.24.1, Tag 03P8]{Stacks}.
When \(\rho=0\) the transition functions act by translations.
A choice of origin identifies this affine line with the additive
group. In a family of projective lines with a single marked
section, affine coordinates can in general change by \(v\mapsto
a v+b\). Conjugation then sends translation by \(t\) to
translation by \(at\). For the ordered systems above the changes
belong to \(U_0\) itself, so \(a=1\).

Take \(n=1,\ \lambda_0=\lambda_1=-1,\ \beta_0=3\).
Then \(w=s_0+2a_0+a_1\) and \(\rho=1\). In the splitting
\(E=C\oplus Rw\), \(I+uN\) fixes \(C\) and multiplies \(w\)
by \(1+u\). Over \(\mathbf P^1_k\) for a field \(k\), replace
the last summand by \(\mathcal O(1)\), keeping the two operators
on \(C\) and letting them act trivially on the new summand.
The allowed first lines in
\[
 W=\mathcal O\cdot(2a_0+a_1)\oplus\mathcal O(1)
\]
are graphs of isomorphisms from the first summand to the second.
On the charts of \(X,Y\) with \(z=Y/X\), a generator would give
units \(q_X\in k[z]^\times,\ q_Y\in k[z^{-1}]^\times\)
with \(q_X=zq_Y\) on their overlap. Both units must be constants.
Thus there is no global flag.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \foreach \h/\lab/\pos in {2/X/4,0/Y/2}{
   \node[anchor=east] at (-.35,\h) {\(q_{\lab}\)};
   \draw[->] (-.15,\h)--(6.6,\h);
   \foreach \i in {1,2,3}{
     \draw (2*\i,\h-.07)--(2*\i,\h+.07);
     \ifnum\h=2
      \node[above=2pt] at (2*\i,\h) {\(\i\)};
     \else
      \node[below=2pt] at (2*\i,\h) {\(\i\)};
     \fi
   }
   \draw[thick,fill=white] (0,\h) circle (2.8pt);
   \node[below=3pt] at (0,\h) {\(d\)};
   \draw[densely dotted] (6.7,\h)--(7.5,\h);
   \draw[thick,fill=white] (7.7,\h) circle (2.8pt);
   \node[right=5pt] at (7.7,\h) {\(c=\infty\)};
   \fill (\pos,\h) circle (2.5pt);
 }
 \draw[->,thick] (2.10,.10)--node[above left] {\(q_X=2q_Y\)} (3.90,1.90);
\end{tikzpicture}
\caption{One first line in two trivializations, at the real point
\([X:Y]=[1:2]\). In the graph coordinate the excluded lines are
the zero map \(d\) and the vertical line \(c\). Only the
nonnegative part of each affine chart is drawn.}
\label{std:fig-change}
\end{figure}

\paragraph{Fixing the combinatorial quotient.}\label{std:par-quotient}
Let \(\Gamma\) be generated by \(r_0,\ldots,r_n\) with only the
distant commutations, and fix a quotient \(\Gamma\twoheadrightarrow
G\). For actions of \(G\) one keeps exactly the tuples for which
every kernel word acts trivially on the standard model.
This condition can be tested linearly. A scalar word fixes the
quotient by \(C\) and so is the identity. Twisting preserves and
reflects the test, since locally the action is the same.
For example the preceding tuple over \(\mathbf Q\) cannot represent
the distinguished generators of a regular triangle. Its adjacent
trace is \(1\), whereas order dividing three would require
\(F_3(1)=0\), and \(F_3(1)=2\).

Suppose now that \(G\) is the automorphism group of a fixed
regular abstract polytope \(\Pi\), with generators from a chosen
base flag. A realization here consists of the action and an
equivariant assignment of incident subspaces with nondegenerate
flags as above. It is determined by one geometric flag, by the
stabilizer argument in \S\ref{pin:sec-reverse}. This removes
the torsor \(T\) from Proposition~\ref{std:prop-twist}.

A different torsor appears if \(\Pi\) itself varies by descent,
as on scan~13. More precisely, allow a right torsor \(P\) under
the constant group \(G\) for the fppf topology. Use
\(P\times^G\Pi\) for the figure and \(P\times^G G\) for its
symmetry group, with conjugation on the second factor.
The groupoid of such figures with a realization and arrows
respecting the given torsors is the product of the allowed
parameter tuples and the groupoid of \(G\)-torsors. Indeed,
from a tuple twist the realized figure, its subspaces and its
ambient space together by \(P\). The action lifts linearly by
the kernel test, so the same descent argument applies. Conversely
trivialize \(P\). Changing the combinatorial frame by \(g\)
transports the geometric flag by the representing matrix of \(g\).
The tuple is unchanged. This transport is the unique compatible
projective arrow over that frame change, by rigidity with a flag.
It therefore gives exactly the contracted product on overlaps.
Equivariant maps of \(P\)'s induce these arrows, and any such
arrow is determined by its map of torsors. This proves the
product description with the quotient restriction of scan~12
retained.

\section{The quadratic intersection and its infinitesimal subgroup}
\label{qci:sec-quadratic-intersection}

A commuting map can preserve a quadratic form and act trivially
on every geometric fiber without being the identity. Grothendieck
returns to this distinction in his discussion of the antipode
\citep[scans~23--25 and~40--43]{GrothCote72}.
We first compute the equation for an arbitrary form.
For the canonical form, Theorem~\ref{apf:thm-strict} below
answers the question on scan~43 about the meaning of local existence.

\begin{proposition}[The exact quadratic condition in the centralizer]
\label{qci:prop-intersection}
In the model of Theorem~\ref{ucr:thm-centralizer}, let $q:E\to R$
be a quadratic form and $B_q$ its polarization. An invertible
$g=cI+t w\pi$ preserves $q$ exactly when the following identity of
quadratic polynomials, equivalently quadratic laws, holds:
\begin{equation}
 (c^2-1)q(x)+ct\pi(x)B_q(w,x)
                  +t^2\pi(x)^2q(w)=0.
 \label{qci:eq-condition}
\end{equation}
The coefficient equations define a closed subgroup of the linear
centralizer. Its inclusion, coefficient extraction, inverses and
arbitrary base changes are the restrictions of the maps already
proved there. For $c=1$ both the mixed and the $q(w)$ term remain.

Over every $\mathbf F_2$-algebra, take $n=1$, $\lambda_0=\lambda_1=1$,
$\beta_0=1$, and coordinates $(x,y,z)$ in $(s_0,a_0,a_1)$. Put
\begin{equation}
 q=y^2+z^2+xy+yz,\qquad w=s_0+a_1,\qquad \pi=x,\qquad\rho=1.
 \label{qci:eq-characteristic-two-form}
\end{equation}
Both $\tau_i$ preserve this form, $B_q(w,-)=0$ and $q(w)=1$.
The normalized preserving subgroup in $U_1$ has equation $t^2=0$
and is isomorphic to $\mu_2$ by $v=1+t$, with inverse $t=v-1$.
The full linear isometric centralizer is $\mu_2\times\mu_2$ through
$c$ and $1+t/c$.
Its normalized subgroup has only the identity on every geometric
field, but has a nonidentity section over the finite free faithfully
flat extension $\mathbf F_2[\epsilon]/\epsilon^2$.
Every geometric specialization of that section is identity.
\end{proposition}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{qci:proof-intersection}
The quadratic and polarization identities give
\[
 q(cx+t\pi(x)w)=c^2q(x)+ct\pi(x)B_q(x,w)
                         +t^2\pi(x)^2q(w).
\]
Polarization is symmetric, so subtracting $q(x)$ is precisely
\eqref{qci:eq-condition}. Conversely that identity gives preservation
by substitution. This is a polynomial identity, not merely an equality
of functions on the points of one finite ring: necessity and
sufficiency may both be tested on the universal vector over
$R[X_{-1},X_0,\ldots,X_n]$.

Here are its complete coefficient equations. Write
\[
 q=\sum_j q_jX_j^2+\sum_{j<k}b_{jk}X_jX_k,
 \qquad B_q(w,X)=\sum_j\ell_jX_j,
\]
where $\ell_j=2q_jw_j+\sum_{k\ne j}b_{jk}w_k$ with symmetric
indices on $b$. For $j,k\ne-1$ the equations are
$(c^2-1)q_j=0$ and $(c^2-1)b_{jk}=0$.
The remaining equations are
\begin{align*}
 (c^2-1)q_{-1}+ct\ell_{-1}+t^2q(w)&=0,\\
 (c^2-1)b_{-1,j}+ct\ell_j&=0\qquad(j\ne-1).
\end{align*}
These are exactly all coefficients of the polynomial. Substituting
$t=cu$ makes them an ideal in
$R[c,c^{-1},u,(1+\rho u)^{-1}]$, so their vanishing is a closed
subscheme of the previously represented centralizer.
Composition preserves $q$ by the two preservation identities.
If $qg=q$, substitution of $g^{-1}x$ gives $qg^{-1}=q$.
Thus the product and inverse really restrict to this closed subgroup.
The inverse matrix is \eqref{ucr:eq-commutant-inverse}, and extraction
of $c,t$ followed by its reconstruction still has both inverse
identities. The same coefficient equations and maps after any ring
homomorphism give the scalar extension; the coordinate-ring inverse
is the usual polynomial-quotient map sending each named generator
to its tensor generator. Hence no new solutions are lost by the
scheme description or by nilpotent coefficients.

For the stated characteristic-two model,
\[
 \tau_0(x,y,z)=(x,y+x+z,z),\qquad
 \tau_1(x,y,z)=(x,y,z+y).
\]
The first changes $q$ by
$(x+z)^2+x(x+z)+(x+z)z=0$ in characteristic two.
The second changes it by $y^2+y^2=0$.
The common kernel equations are $x+z=0$ and $y=0$, giving the
specified $w$. Polarization at $w$ gives two identical $y$ terms,
so $B_q(w,-)=0$, and substitution gives $q(w)=1$.
The general centralizer acts by
\[
 (x,y,z)\longmapsto((c+t)x,cy,cz+tx).
\]
Its defect is $(c^2-1)q+t^2x^2$. The coefficient of $y^2$ forces
$c^2=1$; the coefficient of $x^2$ then forces $t^2=0$.
Conversely these equations make every coefficient vanish.
They also give the required units: $c^{-1}=c$, and
$c+t=c(1+c^{-1}t)$ has inverse
$(1-c^{-1}t)c^{-1}$ because $t^2=0$.

On the normalized subgroup $c=1$, the coordinate algebra is
$R[t]/t^2$: the former inverse of $1+t$ is already $1-t$.
The mutually inverse maps to the coordinate algebra of $\mu_2$
are $v\mapsto1+t$ and $t\mapsto v-1$. The relation
$(1+t)^2=1+t^2$ and its reverse prove well-definedness.
The group coproduct of $t$ is
$t\otimes1+1\otimes t+t\otimes t$; consequently that of
$v=1+t$ is $v\otimes v$. The counit and inverse are likewise
carried to those of $\mu_2$. Thus these are full group-scheme
inverse maps. For the full group set $u=t/c$ and $v=1+u$.
The two inverse parameter maps are
\[
 (c,t)\longmapsto(c,1+t/c),\qquad
 (c,v)\longmapsto(c,c(v-1)).
\]
The relations are exactly $c^2=v^2=1$. The product splitting in
\eqref{ucr:eq-linear-centralizer} proves that they preserve the
product and inverse, not only the underlying sets.

The group \(\mu_2\) here is the kernel of squaring on
\(\mathbf G_m\) as an fppf sheaf, including in characteristic
two \citep[Lemma~59.28.3, Tag~040N]{StacksKummerQuadraticC7}.
Over a characteristic-two field, $t^2=0$ forces $t=0$.
Over $S=\mathbf F_2[\epsilon]/\epsilon^2$, however, $t=\epsilon$
is nonzero by the free basis $(1,\epsilon)$.
The extension is finite free of rank two and faithfully flat:
tensoring a module gives two copies of that module.
The resulting $I+\epsilon w\pi$ changes $s_0$ by $\epsilon w$,
whose last coordinate is the nonzero element $\epsilon$, so it is
not the identity automorphism. Every map from $S$ to a field kills
$\epsilon$, hence every geometric specialization is identity.
The only nonempty Zariski open of $\operatorname{Spec}\mathbf F_2$
is the whole point, and its normalized subgroup has only $t=0$.
Thus there is no Zariski-local nonidentity section there. Nor does
the infinitesimal section assert nonidentity at any geometric point:
the displayed specialization maps prove exactly its behavior.
Finally the full normalized group $U_1$ does not preserve this form:
over $\mathbf F_2[T,(1+T)^{-1}]$, its universal element has defect
$T^2x^2\ne0$. This last inequality follows from the injection of the
polynomial domain into that localization. It proves the exact proper
inclusion through a specified test algebra and preservation equation.
\end{proof}

\paragraph{The exact interface with the earlier projective kernel.}
In \eqref{qci:eq-characteristic-two-form}, put $p=w$, $\ell=\pi$,
and $V=\ker\pi$. Then $\ell(p)=1$, $B_q(p,V)=0$, and $q(V)$
contains $q(a_0)=1$. Thus the stated hypotheses of
Theorem~\ref{qrd:thm-projective-kernel} apply to these exact data.
Its representative at $\epsilon\in\mu_2$ is
\[
 g_\epsilon=\epsilon I+(1-\epsilon)w\pi.
\]
The comparison with the normalized representative here is
\[
 t=\epsilon-1,\qquad
 g_\epsilon=\epsilon u_t,\qquad
 [g_\epsilon]=[u_t],\qquad \epsilon=1+t.
\]
Indeed $\epsilon t=\epsilon(\epsilon-1)=1-\epsilon$ since
$\epsilon^2=1$. In characteristic two $t^2=0$ is equivalent to
$(1+t)^2=1$, so these two substitutions preserve the coordinate
relations and are inverse. Multiplication by $\epsilon$, with
inverse multiplication by $\epsilon^{-1}=\epsilon$, gives the
actual linear representative comparison. Moreover
$g_\epsilon(p)=p$ and $\ell g_\epsilon=\ell$, by direct substitution
of $\ell(p)=1$; its quadratic preservation follows from that of
$u_t$ and $\epsilon^2=1$. The inverse projective parameter is the
one already proved in Theorem~\ref{ucr:thm-centralizer}.
These formulas commute with all coefficient maps, so the earlier theorem applies here as stated.

\subsection{Two marked reflections on a smooth conic}
\label{qci:dihedral}

The distinction between the last two propositions can already
be seen with two reflections. On scans~18--19 of
\citet{GrothCote85} the available starting flags on a line
of the plane give a torsor under \(U_\rho\). On scan~20
the automorphisms of the action on the conic give
\(U_\rho[2]\). Which of these groups should we use to
descend the pair?

The split-field calculation of \citep[pp.~374--375]{IVHuaFourth},
also in \citep[pp.~319--320]{Hua2026}, shows that the distinction
changes even the number of rational classes. We follow the interpretation by Claude Opus~5.5
and the conic calculation in
\citet[lines 617--678]{IVProjectiveTriples}. We give the
frames that identify the two torsor problems and prove that
every pair of the given invariant is locally obtained in
this way. The argument includes the place where the two
fixed points of the rotation coalesce.

\begin{theorem}[The marked dihedral pair]\label{qci:dihedral-pair}
Let \(G\) vary among forms of \(\PGL_{2,S}\) and mark two
involutions \(t_0,t_1\) in \(G(S)\). Require
\(u=t_0t_1\) to satisfy \(u_s^2\ne1\) on every geometric
fiber. Put
\[
 \alpha=A(u),\qquad \beta=\alpha+2,\qquad
 \rho=2-\alpha=4-\beta .
\]
Then \(\beta\) is a unit. For each such \(\alpha\) the groupoid
of these marked pairs is equivalent to that of fppf torsors under
\begin{equation}\label{qci:dihedral-auto}
 C_\rho=U_\rho[2],\qquad t(2+\rho t)=0 .
\end{equation}
Allowing a further group \(\gamma\) to act and commute with
both involutions adds the datum of a homomorphism
\(\gamma\to C_\rho(S)\).
\end{theorem}

\begin{proof}\label{qci:dihedral-pair:proof}
As in Theorem~\ref{cp:two-rotations}, the condition on the
square gives a trace-one lift \(M\) of the product, locally
in a matrix algebra. Thus \(\beta=1/\det M\) by
\eqref{cp:projective-trace}. This implication uses the
condition on the product. A unit \(\beta\) by itself would
allow \(u=1\) when two is invertible.

\emph{One model for each parameter.}
Set \(d=1/\beta\) and use the quadratic algebra
\(E=\mathcal O_S[m]/(m^2-m+d)\). On its underlying bundle
with basis \(1,m\), multiplication by \(m\) and the standard
involution \(m\mapsto1-m\) have matrices
\[
 M=\begin{pmatrix}0&-d\\1&1\end{pmatrix},\qquad
 J=\begin{pmatrix}1&1\\0&-1\end{pmatrix}.
\]
Take \(t_0=[J]\), \(t_1=[JM]\). Indeed \(JMJ=I-M=dM^{-1}\),
and \(M^2=M-dI\) is nowhere scalar.

Every lift of trace one as above has this companion matrix
locally. Choose a vector \(v\) with \(v,Mv\) independent
on the fiber and lift it to a neighborhood. Any transformation
commuting with \([M]\) commutes with \(M\), since conjugation
preserves the trace one. A linear map commuting with \(M\)
is multiplication by its value on \(1\) in \(E\). It follows
that the projective centralizer is
\[
       T=E^\times/\mathbb G_m
\]
as an fppf sheaf, with \(E^\times\) interpreted as the group
of units of the algebra over the base. Equivalently it is the
open of the projective line of \(E\) on which the norm is
invertible in a local generator. In particular it is smooth.

Both \(t_0\) and \([J]\) invert \([M]\). Thus in these
coordinates \(t_0=z[J]\) for a section \(z\) of \(T\).
Conjugation by \(J\) on \(T\) is inversion, since the norm
is scalar. Conjugation of the reference pair by \(w\in T\)
therefore gives \(z=w^2\). This equation is soluble fppf
locally. Where \(\rho\) is a unit the discriminant
\(1-4d=-\rho/\beta\) is invertible and \(T\) becomes
\(\mathbb G_m\) étale locally. Where two is a unit, squaring
on \(T\) is étale by its differential and surjective on
geometric points. Indeed the fibers there are multiplicative
or, for a double root, additive. These opens cover \(S\).
We have proved local isomorphism with the reference pair
and identified its automorphisms as \(T[2]\).

\emph{The plane calculation.}
To compare with the starts on scan~19, use the determinant
\(q\) on the trace-zero matrices. As on
p.~\pageref{cp:reflection-basis}, its zero conic is the
projective line and the projective reflections act by
conjugation. Set
\[
 a_0=J,\quad a_1=-\beta JM,\quad
 s_0=\begin{pmatrix}x&y\\z&-x\end{pmatrix},\qquad
 z=-1-2x,\quad y=2x+(1-d)z .
\]
In coordinates given by the upper left, upper right and
lower left entries, the determinant of \(s_0,a_0,a_1\) is
\(h=\alpha-\rho x\). Use \(x=0\) on \(D(\alpha)\) and
\(x=-1\) on \(D(2)\), where \(h=2\). These opens again
cover the base.

In this basis the two rows \(-B_q(a_i,-)/q(a_i)\) are
\[
                  (1,-2,\beta),\qquad (0,1,-2).
\]
In fact \(q(a_0)=-1,\ q(a_1)=-\beta\) and the polar
pairings of \(s_0\) with \(a_0,a_1\) are \(1,0\).
Thus the fixed vector of \eqref{ucr:eq-fixed-vector} and
the action of the plane centralizer are
\[
 w=\rho s_0+2a_0+a_1=h(2M-I),\qquad
                   X\longmapsto X+t\pi(X)w ,
\]
where \(\pi\) takes the first coordinate in this basis.
On the line \(\mathbf P(\ker\phi_1)\) the two excluded
sections of Theorem~\ref{std:thm-divisor-torsor} are
\([w]\) and \([w-\rho s_0]\). This gives a reading of the
two exclusions on scan~19, including their coincidence
at \(\rho=0\).

Now \(B_q(w,X)=2h^2\pi(X)/\beta\) and
\(q(w)=\rho h^2/\beta\) by substitution. Hence
\eqref{qci:eq-condition} becomes
\[
 q(X+t\pi(X)w)-q(X)=
          \frac{h^2}{\beta}\,\pi(X)^2t(2+\rho t).
\]
Preserving the conic can only scale its equation, and
evaluation at the fixed vector \(a_0\) of the centralizer
forces that scalar to be one. Conversely each projectivity
of the conic extends uniquely to its plane, by the complete
linear system of the anticanonical bundle, or by
Proposition~\ref{cd:prop-frames}. Thus the two descriptions
of the automorphism group agree. The coordinate \(t\)
is independent of the chosen start, since changes of start
act by the commutative \(U_\rho\). This proves
\(T[2]\simeq C_\rho\) over the base.

\emph{Descent.}
The isomorphisms from the reference pair to a given one
form a right \(C_\rho\)-torsor. Conversely use its transition
functions to glue copies of the reference pair. The affine
group and the marked sections descend, and taking
isomorphisms recovers the original torsor. In local frames
the same construction on arrows is just composition of
isomorphisms, giving the equivalence. Conjugation by the
transition functions is trivial on \(C_\rho\), so the group
available for a commuting action is still \(C_\rho\).
This gives the assertion about \(\gamma\).
\end{proof}

The map from conic data to plane data is now explicit.
Extending the structure group along \(C_\rho\subset U_\rho\)
gives the torsor of starting flags in
Proposition~\ref{std:prop-twist}. A start on the plane
need not identify the marked conic with its reference model.
The subscript on scan~21 uses \(\alpha-2\). Reversing the
sign of \(t\) identifies the two coordinate laws. We use
\(2-\alpha\) as on scan~20. The words introducing the
invariants on scan~17 have also been read as anticipating
a smooth invariant quadric. The quadric is explicit on
scan~18, independently of this reading
\citep[K85-02, U2--U4, S1 and R7]{IVClassNotes85}.

\paragraph{What a split line remembers.}\phantomsection
\label{qci:dihedral-field}%
For a fixed ambient group only those twists giving that
ambient form are allowed. Compare the centralizer kernel
in \citet[Proposition~2.2]{BeauvillePGL2010}, for finite
tame subgroups over a field. Here we can calculate directly
over any field \(K\) when the line is split.

Represent the first involution by multiplication by
\(z\in E^\times\) followed by \(J\). Its negative determinant
is the norm of \(z\), well defined up to a square for the
projectivity. In the basis \(1,\beta m\) the norm form is
\[
           N(p+\beta r m)=p^2+\beta pr+\beta r^2 .
\]
Thus exactly the nonzero values of this form occur, and
two pairs with the same \(\alpha\) are conjugate if and
only if these values differ by a square
\citep[pp.~374--375]{IVHuaFourth}.

Indeed conjugation by a unit \(w\) multiplies the coefficient
\(z\) by \(w/\bar w\). Conversely, if the norm ratio is a
square we can rescale one representative so that the ratio
\(v\) of the coefficients has norm one. For a quadratic
field take \(w=1+v\) if \(v\ne-1\). At \(v=-1\) take any
nonzero trace-zero element. In the split algebra use
\(w=(c,1)\) for \(v=(c,c^{-1})\). In the double-root case
two is invertible and after a sign change \(v=1+b\epsilon\)
with \(\bar\epsilon=-\epsilon,\ \epsilon^2=0\). Then
\(w=1+b\epsilon/2\) works. In every case \(v=w/\bar w\)
up to a scalar, as required.

For example, the two rational pairs in
\citep[pp.~319--320]{Hua2026} are represented by
\[
 \left(\begin{pmatrix}1&0\\0&-1\end{pmatrix},
       \begin{pmatrix}1&1\\-2&-1\end{pmatrix}\right),\qquad
 \left(\begin{pmatrix}0&1\\-1&0\end{pmatrix},
       \begin{pmatrix}1&0\\2&-1\end{pmatrix}\right).
\]
Both products have trace \(2\) and determinant \(-1\), so
\(\alpha=-6\). The negative determinants of the first
involutions are \(1\) and \(-1\). These distinguish the
pairs even though both plane torsors are trivial, since
\(U_8\simeq\mathbb G_m\) over \(\mathbb Q\). Their
automorphism group is \(\mu_2\). This is the distinction
in \citet[items 38--39 and problem 5]{IVDossier85}.

\paragraph{The divisor of degree two.}\phantomsection
\label{qci:dihedral-divisor}%
The margin on scan~14 asks why the fixed divisor belongs
to the cyclic group. The answer holds for any nonidentity
projectivity over a field. A point over any test scheme is
fixed by a generator exactly when it is fixed by the whole
cyclic group, so the normalizer preserves the fixed scheme.
In a matrix frame the equation for the fixed line of a
projectivity \([X]\) is
\[
                       \det(v,Xv)=0 .
\]
For \(X\) nonscalar this is a nonzero binary quadratic,
including its multiplicities
\citep[lines 305--322]{IVProjectiveTriples}.
Compare \citet[\S4.3]{IVFaberIrregular} for the stabilizer
of two distinct points.

For the extra question on scan~18
\citep[item 45 and problem 7]{IVDossier85},
the unique invariant relative effective Cartier divisor
of degree two on the conic of
Theorem~\ref{qci:dihedral-pair} is \(\operatorname{Fix}(u)\).
The displayed equation with \(X=M\) gives a finite flat
divisor, since locally its coefficient at \((1,0)\) is
one. The other involution takes \(u\) to \(u^{-1}\),
so the divisor is invariant.

Here is a check of uniqueness that also works with nilpotents
in the base. We may work in the reference model. Binary
quadratics identify with matrices modulo scalars by the
displayed determinant, as one sees from the coefficients
\(X_{21},X_{22}-X_{11},-X_{12}\). A relative divisor of
degree two therefore gives locally a line in this quotient.
Indeed its equation is homogeneous of degree two up to a
line bundle from the base, and the coefficients generate
the unit ideal. A change of frame acts by conjugation up
to a common determinant factor.

On \(D(\rho)\), split the two eigenlines of \(M\) étale
locally. An orbit of length at most two under \(u\) must
be supported on these eigenlines, since \(u^2\) still has
distinct eigenvalues. The reflection exchanges the lines,
so the only possible geometric divisor is their sum.
In diagonal coordinates its quadratic has unit mixed
coefficient. Comparing that coefficient in the invariance
equation fixes the proportionality factor. The other two
coefficients must vanish because the eigenvalue ratio
differs from one by a unit.

On \(D(2)\), choose a local representative \(X\) of the
invariant line. Conjugation by \(M\) acts on the line by
a scalar \(\lambda\). Since \(J\) inverts this action,
\(\lambda^2=1\). On distinct-root fibers \(\lambda=1\)
by the preceding calculation. On double-root fibers
conjugation is unipotent, so again \(\lambda=1\).
Thus \(\lambda+1\) is a unit and \(\lambda=1\) over
the base. Now \(MXM^{-1}=X+cI\) gives \(MX-XM=cM\).
Taking traces yields \(c=0\). Hence \(X\) belongs to
\(E\), and its class spans the line of \(M\) as required.

The stabilizer of the divisor is precisely the normalizer
of \(E\) in the projective group. Indeed it preserves the
line of \(M\) modulo scalars, and the inverse image of that
line is \(E\). In the reference frame its kernel on \(E\)
is \(T\), and each algebra automorphism lifts by its linear
action on \(E\). This also explains the two limiting
descriptions on scan~20.

When \(\rho\) is a unit, \(T\) is the unique maximal torus
containing \(u\), since it is already the full centralizer
of \(u\). It may be nonsplit. For instance \(\alpha=-1\)
over \(\mathbb Q\) gives \(E=\mathbb Q(\sqrt{-3})\),
whose two embeddings are exchanged by conjugation. This
acts by inversion on the ratio of the two coordinates of
the torus. Thus it is the two-torsion that is canonically
identified with \(\mu_2\), even in characteristic two,
where its geometric point alone would lose the group scheme.

When \(\rho=0\), two is invertible and \(M-I/2\) is a
square-zero endomorphism with image equal to its kernel
line. In the reference frame \(T\) is then the additive
group of translations, and the stabilizer of the doubled
point is the affine group. A unipotent radical of a point
stabilizer containing \(u\) has to use this very line,
since in such a frame \(M-I/2\) is strictly upper triangular
with unit upper entry. The pair has trivial centralizer.
The simultaneous specialization \(\rho=2=0\) would give
\(\beta=0\) and lies outside the hypothesis.

Finally, on scan~21 imposing a monomorphism of the finite
dihedral group of order \(2n\), \(n\geq3\), amounts to
\(u^n=1\) over the base and exact order \(n\) on every
geometric fiber. Indeed a reflection on such a fiber
cannot belong to the rotation group, since it inverts
a rotation of order greater than two. The resulting
\(2n\) disjoint sections give a closed immersion as in
Theorem~\ref{cp:golden}. The power test of \S\ref{cp:orders}
applies with the companion matrix above. Equivalently
\(\Psi_n(\alpha)=0\) and either \(n\) is an odd prime
or \(n\) is invertible on \(S\).
\subsection{Source readings and comparisons}
\subsubsection*{The two sections retain their full divisor structure}
\label{std:sf-divisor-torsor}
The source is cote~72, scans~39--40 and~87--89. The first pair states the start torsor; the later sheets
recover the flag from its first point. Physical~89 writes the group
as acting identically on the divisor defined by the two sections,
and explicitly calls it their product of relative divisors
\cite{GrothCote72}. Thus the doubled structure when
the sections coincide is part of the actual source, not a later
replacement of its reduced notation.

The existing flag theorem is reused through
\eqref{std:eq-normalization}: the earlier $\pi$-normalized vector
and the present $\phi_0$-normalized vector differ by the stated unit,
and the two rational parameters are inverse on their precise open
loci. The proof here gives the full divisor algebra and every
inverse projective-stabilizer map. It also distinguishes, by an
explicit reduction map and matrix witness, the stabilizer of the
specified section from that of reduced support over a nonreduced
base. Over a field the specified section is a reduced point.

The $C,D$ swaps on~87, and the overwritten final $D|C$ and omitted $h_0$ on~88, are treated with their exact maps on p.~\pageref{pin:sf-flag-pencils}. The combinatorial paragraph at the foot of scan~89 continues
on~90--91. Proposition~\ref{std:prop-twist} treats the scholium
for ordered strict generators. For the separate choice of a
combinatorial frame see the \hyperref[std:par-quotient]{quotient
condition} on p.~\pageref{std:par-quotient}.
The normalized-start point statement is Theorem~68.1 of the compilation \cite[p.~347]{Hua2026}.
\subsubsection*{Quadratic preservation and geometric nonidentity}
\label{qci:sf-quadratic-intersection}
The source is cote~72, scans~23--25 and~40--43. The early sheets impose the quadratic
condition on a commuting rank-one map, then revise the nonidentity
conditions. Physical~24 inserts invertibility of $2$ in its odd case;
25 explicitly recognizes that the indicated antipodism becomes
the identity for odd \(n\) in characteristic two. These qualifications
are retained \cite{GrothCote72}.

The later display on~40 writes the eigenvalue-difference parameter as $\mu_i=2$, whereas the operator convention here has
$\mu_i=\lambda_i-1$ and reflections with $\lambda_i=-1$ have
$\mu_i=-2$. In characteristic two these two values have the same
image under $\mathbf Z\to R$. The characteristic-two example here
therefore uses the explicitly stated operators and that coefficient
map; no unrestricted sign identification is made. The overwritten
quadratic expressions on~40 are compared through the full law
\eqref{qci:eq-condition}, keeping both its mixed term and $q(w)$.

Physical~42's margin already warns that the distinguished solution
can vanish in characteristic-two fibers. In the bracketed $n=1$
example on~43, the factor $2$ in the unit hypothesis $2\rho$ is
deleted, leaving $\rho$ a unit while retaining a section declared
nonidentity on every fiber. Its later proposition restores the
stronger $\sigma\widetilde\rho$ unit hypothesis. These are distinct
source stages. The exact example in
\eqref{qci:eq-characteristic-two-form} has $\rho=1$ and normalized
preserving group $\mu_2$. It has no nonidentity geometric point,
although its section at $1+\epsilon$ over the dual numbers is a
nonidentity automorphism. The specialization and tensor maps in the
proof verify both assertions. They do not turn that infinitesimal
section into one nonidentity on each geometric fiber.

The manuscript does not specify the local topology in
part~2(d) on scan~43. Theorem~\ref{apf:thm-strict} supplies
the ideal test, including the distinction between Zariski and
étale neighborhoods. Its equations concern \(Q_X\). Fixing
\(C\) pointwise already fixes \(Q_C\), the quadric named in
the last line of the corollary on scan~24.
The proof and coefficient expansion in
Proposition~\ref{qci:prop-intersection} are by GPT-6 Astra
(OpenAI), ChatGPT Pro mode. The construction is Grothendieck's.
The earlier projective-kernel theorem
is reused only through the explicit scalar and parameter maps printed
with the example.
\section{Ambient invariant forms and integral continuants}
\label{awc:sec-ambient-continuants}

In the affine chart we found one invariant of degree at most two,
up to a multiple and a constant. On the hyperplane at infinity
Theorem~\ref{qrd:thm-invariant-forms} allowed a second quadratic
parameter killed by both \(2\) and \(\beta_0\). Which of those forms
extend across the affine chart? The first entry in Grothendieck's
matrix on cote~72, scan~48, decides this question
\cite[scans~45--48]{GrothCote72}. The determinant calculations
lead to a second question. Which of the two ends of the matrix
controls the norm of the fixed vector?

\subsection{Restriction to the hyperplane at infinity}

Fix a commutative ring \(R\), an integer \(n\geq0\), and elements
\(\beta_0,\ldots,\beta_{n-1}\in R\). We put
\[
 E=Ra_{-1}\oplus\bigoplus_{i=0}^nRa_i,\qquad
 V=\bigoplus_{i=0}^nRa_i,\qquad
 q_0=1,\quad q_i=\prod_{k=0}^{i-1}\beta_k .
\]
The coordinates dual to the displayed basis are \(x_{-1},x_0,\ldots,x_n\).
For \(0\leq i\leq n\), we specify the functional \(\varphi_i\) by
\[
 \varphi_i(a_{i-1})=1,\qquad \varphi_i(a_i)=-2,\qquad
 \varphi_i(a_{i+1})=\beta_i\quad(i<n);
\]
its other coefficients are zero. We set \(\tau_i=1+a_i\varphi_i\).
These definitions include the coefficient
\(\varphi_0(a_{-1})=1\).

\begin{theorem}[The ambient invariant coefficient scheme]
\label{awc:thm-ambient-invariants}
Each \(\tau_i\) is an involution. Define
\[
 q_E(x)=\sum_{i=0}^n q_i x_i^2-x_{-1}x_0
                  -\sum_{i=0}^{n-1}q_{i+1}x_ix_{i+1}.
\]
For every \(R\)-algebra \(A\), the homogeneous quadratic polynomials on
\(E_A\) preserved by all the \(\tau_i\) are exactly
\[
 Q=u x_{-1}^2+cq_E,\qquad (u,c)\in A^2 .
\]
The inverse coefficient maps are
\[
 \begin{aligned}
 A^2&\longrightarrow\operatorname{InvQuad}(E_A),&
 (u,c)&\longmapsto ux_{-1}^2+cq_E,\\
 \operatorname{InvQuad}(E_A)&\longrightarrow A^2,&
 Q&\longmapsto\bigl(Q(a_{-1}),Q(a_0)\bigr).
 \end{aligned}
\]
They represent the coefficient functor by
\(\operatorname{Spec}R[u,c]\) and commute with every base change.
The equations \(Q(a_{-1})=0\), \(Q(a_0)=1\) select \(q_E\) uniquely.
The polar matrix of \(q_E\) has diagonal
\((0,2q_0,\ldots,2q_n)\), first adjacent entry \(-1\), and
subsequent adjacent entries \(-q_{i+1}\) between \(a_i,a_{i+1}\).

For \(n\geq1\), use the edge coefficient coordinates \((c,d)\) of
Theorem~\ref{qrd:thm-invariant-forms}. In these coordinates restriction
to \(V_A\) is precisely
\[
 (u,c)\longmapsto(c,0).
\]
Its image is the closed coefficient subfunctor \(d=0\), its kernel is
\(A x_{-1}^2\), and the section of its map onto that image is
\(c\mapsto cq_E\). These maps and the kernel description hold after
every \(R\)-algebra extension.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{awc:proof-ambient-invariants}
Write \(t=x_{-1}\), \(z=(x_0,\ldots,x_n)\).
Each \(\tau_i\) fixes \(t\), and \(\tau_i^2=1\) since
\(\varphi_i(a_i)=-2\). Restriction to \(t=1\) is an isomorphism
from homogeneous quadratics to polynomials of degree at most two.
The inverse sends \(g_2+g_1+g_0\), in homogeneous parts, to
\(g_2+tg_1+t^2g_0\). Both maps intertwine the actions, since
restriction does and is bijective. With \(m=n+1,\ b_i=\beta_i\)
and the \(c_i\) there equal to our \(q_i\), the action in this
chart is exactly \eqref{rf:eq-ring-normal-form}. Hence
Proposition~\ref{rf:prop-ring-invariant-quadric} gives \(u+cf\)
and its homogenization \(ut^2+cq_E\). In the one-direction
case \(n=0\) this also follows by comparing coefficients of
\(g(1-z_0)=g(z_0)\), including the constant terms.

Evaluation at \(a_{-1},a_0\) recovers \(u,c\). Polarization gives
the stated matrix. At \(t=0\) the coefficient of \(x_1^2\), when
present, is \(\beta_0 c\), so \(d=0\) in
\eqref{qrd:eq-invariant-form}. Conversely every such restriction lifts
via \(cq_E\), uniquely if \(u=0\). These formulas hold over each \(A\)
and are polynomial in the coefficients.
\end{proof}

\paragraph{The sign at the first vertex.}
Writing \(s_j=a_{-1}+\cdots+a_{j-1}\), we have
\(B_{q_E}(a_i,-)=-q_i\varphi_i\) and \(B_{q_E}(s_0,-)=-x_0\).
Thus \(B_{q_E}(s_0,s_1)=-1\) comes from \(a_0\). More generally
\(q_E(s_j)=0\) by successive reflections and
\[
  B_{q_E}(s_i,s_j)=-q_i\qquad (0\le i<j\le n+1),
\]
since in \(s_j-s_i\) only the first summand pairs with \(s_i\).
The orthogonal reflection formula
\(x\mapsto x-B_{q_E}(a_i,x)a_i/q_E(a_i)\) applies with this
normal exactly when \(q_i\) is a unit. It applies at every index
exactly when all the \(\beta_i\) are units. Invariance itself
required no such hypothesis.

\subsection{Which forms extend for general multipliers?}
The row on scan~48 also has a version before the specialization
\(\lambda_i=-1\). Retain the predecessor and successor entries
\(1,\beta_i\), replace the middle entry by \(\mu_i=\lambda_i-1\)
with \(\lambda_i\) a unit, and put \(h_i=2+\mu_i=1+\lambda_i\).
Keep the same polynomial \(q_E\). One might expect a normalized
invariant to force all the multipliers to be \(-1\). A zero edge
can intervene.

\begin{proposition}\label{awc:prop-lift-shifts}
For these rows the ambient invariants are
\[
  ut^2+cq_E,\qquad c q_i h_i=0\quad(0\le i\le n),\qquad t=x_{-1}.
\]
Suppose \(n\ge1\). The invariants on \(V\) have exactly the
polynomial expression \(Q_{c,d}\) of \eqref{qrd:eq-invariant-form},
now subject to
\begin{equation}\label{awc:eq-lift-obstruction}
 \begin{aligned}
  \mu_0 h_0 c&=0,& \beta_0d&=0,&
            \beta_0 h_0 c&=\mu_0d,\\
  h_i c_i&=0 && (1\le i\le n).
 \end{aligned}
\end{equation}
Here \(c_0=c,\ c_1=\beta_0c+d\) and \(c_{i+1}=\beta_i c_i\)
for \(1\le i<n\). The form extends as an invariant precisely
when \(h_0 c=d=0\). For \(n=0\) omit \(d\) and all conditions
involving edges. These are equations of coefficient schemes over
the base, valid also after arbitrary base change.
\end{proposition}

\begin{proof}
For any quadratic \(Q\), with \(c_i=Q(a_i)\), invariance is
\[
 \varphi_i(x)\bigl(B_Q(a_i,x)+c_i\varphi_i(x)\bigr)=0 .
\]
On \(E\) the first factor is monic in \(x_{i-1}\). Thus the
second factor vanishes, even over a ring with zero divisors.
Its coefficient at \(x_i\) is \(h_i c_i\). Comparing the two
expressions for each adjacent pairing gives \(c_{i+1}=\beta_i c_i\).
The first row fixes the \(t x_0\) coefficient at \(-c\).
All other mixed terms outside the band vanish, and \(Q(a_{-1})\)
is free. This proves both directions on \(E\).

On \(V\) the same cancellation works for \(i\ge1\), determining
all mixed terms and leaving \(c_1\) independent of \(c\).
For \(i=0\) the entire test is
\[
  (\mu_0x_0+\beta_0x_1)(h_0 c x_0-dx_1)=0.
\]
Comparison of its three coefficients gives the first line of
\eqref{awc:eq-lift-obstruction}. For \(n=0\) it gives only
\(\mu_0h_0 c=0\). The ambient equations now give the lift test.
\end{proof}

For reflections \(h_i=0\), so we recover \(2d=\beta_0d=0\).
For a different obstruction take \(\mathbb Z/8\), \(n=1\),
\(\mu_0=2,\ \mu_1=-2,\ \beta_0=0\). On \(V\) the first
generator triples \(x_0\) and the other fixes it. Thus \(x_0^2\)
is invariant since \(9=1\), and \(d=0\). Yet \(h_0 c=4\), so
even this form has no invariant extension.

For the normalization \(u=0,\ c=1\), the parameter scheme in
the independent coordinates \(h_i,\beta_j\), with all \(h_i-1\)
inverted, is reduced. In fact
\begin{equation}\label{awc:eq-components}
 (q_i h_i:0\le i\le n)
 = (h_0,\ldots,h_n)\ \cap\
       \bigcap_{0\le j<n}(h_0,\ldots,h_j,\beta_j).
\end{equation}
Before localization these are monomial ideals. Each generator
on the left lies in every ideal on the right. Conversely take
a monomial in the intersection and let \(i\) be the least index
of an \(h_i\) dividing it. Every \(\beta_j\) with \(j<i\)
must divide it, giving \(q_i h_i\). Localization preserves
the finite intersection, and the factors remain prime.
Over a field, the first zero edge \(\beta_j\) therefore frees
the multipliers strictly after \(j\). Over rings the products
are essential. For example, with \(\beta_0=2,\ h_0=0,\ h_1=2\)
over \(\mathbb Z/4\) the normalized form exists although the
point factors through neither component for \(n=1\).

\subsection{Two polar determinants from one continuant}

For \(r\geq1\), we index rows and columns by \(0,\ldots,r-1\).
Let \(T_r(B_1,\ldots,B_{r-1})\) be the matrix with diagonal \(2\),
subdiagonal \(-1\), and superdiagonal
\[
 -B_1,\ldots,-B_{r-1}.
\]
We define
\[
 L_r(B_1,\ldots,B_{r-1})=\det T_r(B_1,\ldots,B_{r-1}),
 \qquad L_0=1 .
\]
Thus the number of edge variables in \(L_r\) is \(r-1\).

\begin{theorem}[Weighted continuants and the two polar determinants]
\label{awc:thm-weighted-continuants}
We have \(L_1=2\), and for \(r\geq2\),
\[
 \begin{aligned}
 L_r(B_1,\ldots,B_{r-1})
 &=2L_{r-1}(B_2,\ldots,B_{r-1})\\
 &\hspace{1em}-B_1L_{r-2}(B_3,\ldots,B_{r-1}).
 \end{aligned}
\]
The corresponding last-vertex recurrence is
\[
 \begin{aligned}
 L_r(B_1,\ldots,B_{r-1})
 &=2L_{r-1}(B_1,\ldots,B_{r-2})\\
 &\hspace{1em}-B_{r-1}L_{r-2}(B_1,\ldots,B_{r-3}),
 \end{aligned}
\]
with the empty \(L_0\) term understood at \(r=2\).
Reversal preserves the polynomial:
\[
 L_r(B_1,\ldots,B_{r-1})=L_r(B_{r-1},\ldots,B_1).
\]

Put \(C_0=1\), \(C_i=\prod_{k=1}^iB_k\), and
\(D_r=\operatorname{diag}(C_0,\ldots,C_{r-1})\).
The symmetric matrix \(G_r\) with diagonal \(2C_i\) and adjacent
entries \(-C_{i+1}\) satisfies
\[
 G_r=D_rT_r,\qquad
 \det G_r=\left(\prod_{k=1}^{r-1}B_k^{r-k}\right)L_r .
\]
These are identities over \(\mathbb Z[B_1,\ldots,B_{r-1}]\), hence
over every specialized commutative ring.
On the open set where \(\prod B_k\) is invertible, the codomain
map \(D_r\) has inverse
\(\operatorname{diag}(C_0^{-1},\ldots,C_{r-1}^{-1})\).

Let \(P_V,P_E\) denote the polar matrices of the preceding \(q_E|_V\)
and \(q_E\), respectively. Then
\[
 \det P_V=
 \left(\prod_{k=0}^{n-1}\beta_k^{n-k}\right)
 L_{n+1}(\beta_0,\ldots,\beta_{n-1}).
\]
For \(n\geq1\) we have
\[
 \det P_E=
 -\left(\prod_{k=0}^{n-1}\beta_k^{n-k}\right)
 L_n(\beta_1,\ldots,\beta_{n-1});
\]
for \(n=0\), this determinant is \(-1\).
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{awc:proof-weighted-continuants}
Expansion along the first row of \(T_r\) has two terms.
Its first diagonal entry contributes
\(2L_{r-1}(B_2,\ldots,B_{r-1})\).
For the entry \(-B_1\), the cofactor sign is \(-1\);
the remaining minor has first column \((-1,0,\ldots,0)^t\).
Its determinant is therefore
\(-L_{r-2}(B_3,\ldots,B_{r-1})\).
Multiplying these three factors gives the second term
\(-B_1L_{r-2}\), including the empty determinant at \(r=2\).
This proves the first recurrence.

For the exact reversal map, let \(J_r e_i=e_{r-1-i}\).
It satisfies \(J_r^{-1}=J_r\), and entrywise comparison gives
\[
 J_rT_r(B_1,\ldots,B_{r-1})J_r
       =T_r(B_{r-1},\ldots,B_1)^t.
\]
Taking determinants preserves the left determinant because
\((\det J_r)^2=1\), and transposition preserves a determinant by
the substitution \(\sigma\mapsto\sigma^{-1}\) in its Leibniz sum.
We obtain reversal invariance. Applying the first recurrence to
the reversed list gives the last recurrence.

For the weighted matrix, its diagonal and two adjacent entries
in row \(i\) are the corresponding entries of \(D_rT_r\):
\[
 2C_i,\qquad -C_i\quad(i>0),\qquad -C_iB_{i+1}=-C_{i+1}\quad(i<r-1).
\]
Thus \(G_r=D_rT_r\) is an equality of matrices, namely composition
of the linear map \(T_r\) with the codomain map
\(e_i\mapsto C_ie_i\). Multilinearity of the determinant gives
\(\det G_r=(\prod_iC_i)\det T_r\). In that product \(B_k\) occurs
once for each index \(i\in\{k,\ldots,r-1\}\), hence \(r-k\) times.
This proves the factorization as a polynomial identity, without
cancelling any coefficient. On the stated open set all \(C_i\)
are units; multiplying the two diagonal matrices proves both
composites of the displayed inverse. Away from this open set the
same matrix equality and determinant identity still apply.

The matrix \(P_V\) is literally \(G_{n+1}\) after
\(B_{i+1}\mapsto\beta_i\), so the first polar determinant formula
is this specialization. In \(P_E\), the first row has its only
nonzero entry \(-1\) in the \(a_0\) column. Expanding along this
row, then along the first column of its minor, gives
\[
 \det P_E=-\det P_{\langle a_1,\ldots,a_n\rangle}.
\]
The last matrix has diagonal \(2q_i\), \(1\leq i\leq n\),
and adjacent entries \(-q_{i+1}\). Entry by entry it is
\(\beta_0G_n(\beta_1,\ldots,\beta_{n-1})\), since
\(q_i=\beta_0\prod_{k=1}^{i-1}\beta_k\). Its determinant is
\(\beta_0^n\det G_n\); the asserted exponents follow.
For \(n=0\), the ambient matrix is
\(\left(\begin{smallmatrix}0&-1\\-1&2\end{smallmatrix}\right)\),
with determinant \(-1\).
Every calculation took place over an integral polynomial ring
and therefore commutes with every coefficient homomorphism.
\end{proof}

The recurrence gives the low-rank values
\[
 \begin{gathered}
 L_2=4-B_1,\qquad L_3=8-2(B_1+B_2),\\
 L_4=16-4(B_1+B_2+B_3)+B_1B_3.
 \end{gathered}
\]
We obtain the last equality by
\(2[8-2(B_2+B_3)]-B_1(4-B_3)\).
With the explicit change of variables
\[
 B_i=A_i+2,\qquad A_i=B_i-2,
\]
the same equality becomes
\[
 L_4=-4-2A_1-4A_2-2A_3+A_1A_3
     =(A_1-2)(A_3-2)-4(A_2+2).
\]
These two substitutions are inverse homomorphisms of polynomial
rings. They specify the indexing and the constant terms in the
comparison with scan~50.

\subsection{Matchings and the integral parity calculation}

Let \(\mathcal M_r\) be the subsets \(J\subseteq\{1,\ldots,r-1\}\)
that contain no consecutive integers. An element \(j\in J\)
stands for the edge joining vertices \(j,j+1\) of the path with
vertices \(1,\ldots,r\).

\begin{theorem}[Matchings, weights and parity]
\label{awc:thm-matching-parity}
For every \(r\geq0\),
\[
 L_r=\sum_{J\in\mathcal M_r}
              (-1)^{|J|}2^{r-2|J|}\prod_{j\in J}B_j.
\]
The permutations supported on the tridiagonal matrix are exactly
\(\prod_{j\in J}(j\ j+1)\), \(J\in\mathcal M_r\).
For \(0\leq p\leq\lfloor r/2\rfloor\), the size-\(p\) matchings
are in bijection with the \(p\)-subsets of \(\{1,\ldots,r-p\}\):
\[
 \begin{aligned}
 \{j_1<\cdots<j_p\}&\longmapsto
       \{j_\ell-(\ell-1):1\leq\ell\leq p\},\\
 \{k_1<\cdots<k_p\}&\longmapsto
       \{k_\ell+\ell-1:1\leq\ell\leq p\}.
 \end{aligned}
\]
In particular there are \(\binom{r-p}{p}\) of them.
They are also in bijection with the nonnegative integer tuples
\((g_0,\ldots,g_p)\) of sum \(r-2p\), by
\[
 \begin{gathered}
 g_0=j_1-1,\qquad
 g_\ell=j_{\ell+1}-j_\ell-2\quad(1\leq\ell<p),\\
 g_p=r-j_p-1,\qquad
 j_\ell=2\ell-1+\sum_{i=0}^{\ell-1}g_i .
 \end{gathered}
\]
At \(p=0\) the matching is empty and its gap tuple is \((r)\).
The exponent of \(B_k\) in the corresponding term of
\(\det G_r\) is \(r-k+\mathbf1_{k\in J}\).

For \(r=2m\), reduction modulo two leaves exactly
\[
 L_{2m}\equiv B_1B_3\cdots B_{2m-1}\pmod2 .
\]
The empty product for \(m=0\) is one. For \(r=2m+1\) the integral
polynomial \(L_r\) is divisible by two, and
\[
 \frac{L_{2m+1}}2\equiv
 \sum_{s=0}^m
 \left(\prod_{j=1}^sB_{2j-1}\right)
 \left(\prod_{j=s+1}^mB_{2j}\right)\pmod2 .
\]
The summand indexed by \(s\) is the unique matching of size \(m\)
with uncovered vertex \(2s+1\).
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{awc:proof-matching-parity}
We first identify the permitted permutations in the Leibniz
expansion. An entry vanishes identically unless
\(|\sigma(i)-i|\leq1\).
Take the smallest vertex \(i\) in a nontrivial cycle of such a
permutation. Its image must be \(i+1\), since it cannot be \(i\)
or a smaller vertex in that cycle. Its predecessor in the same
cycle must also be \(i+1\), by the same adjacency restriction.
The cycle is therefore \((i\ i+1)\). Applying this argument to
every nontrivial cycle proves the asserted description. The
cycles are disjoint, so their smaller vertices have gaps at least
two. Conversely every such edge subset gives a permissible
permutation. The inverse map is
\(\sigma\mapsto\{i:\sigma(i)=i+1\}\), which proves both composites.

A matching with \(p\) edges gives sign \((-1)^p\).
Each transposition uses entries \(-B_j,-1\), with product \(B_j\);
each of the \(r-2p\) uncovered vertices contributes \(2\).
This gives exactly the displayed expansion, including the empty
permutation at \(r=0\). Distinct matchings have distinct products
of the indeterminates \(B_j\), so their universal monomials have
their stated coefficients individually. Specializations may
identify or kill terms; the polynomial identity remains valid.

For the first counting map, the inequalities
\(j_{\ell+1}-j_\ell\geq2\) give
\(k_{\ell+1}>k_\ell\), and the endpoint inequalities give
\(1\leq k_1<\cdots<k_p\leq r-p\).
Conversely the strict inequalities for the \(k_\ell\) give
successive gaps at least two for
\(j_\ell=k_\ell+\ell-1\), with
\(j_1\geq1\) and \(j_p\leq r-1\).
The formulas cancel term by term in either composite. Counting
the resulting subsets proves the binomial coefficient.

For the gap map, nonnegativity follows from the same endpoint
and gap inequalities. Telescoping gives
\[
 (j_1-1)+\sum_{\ell=1}^{p-1}
 (j_{\ell+1}-j_\ell-2)+(r-j_p-1)=r-2p .
\]
Conversely the displayed formula for \(j_\ell\) gives first
vertex at least one, gaps \(2+g_\ell\), and
\[
 j_p=2p-1+(r-2p-g_p)=r-1-g_p\leq r-1 .
\]
Substituting in either direction recovers every coordinate,
including the terminal gap \(g_p\). This proves the second
bijection. The separate empty-matching convention proves its
case \(p=0\).
Multiplication of the expansion for \(L_r\) by
\(\prod_{k=1}^{r-1}B_k^{r-k}\) then gives the asserted exponent
\(r-k+\mathbf1_{k\in J}\) without any cancellation.

At \(r=2m\), every term with \(p<m\) has even coefficient.
For \(p=m\), all vertices are covered. Vertex~\(1\) must pair with vertex~\(2\); deleting them repeats the same argument. The sole
matching is \(\{1,3,\ldots,2m-1\}\), and its coefficient
\((-1)^m\) reduces to one. This proves the even formula.

At \(r=2m+1\), all coefficients have at least one factor of two,
so the quotient is an integral polynomial before any
specialization. The terms with \(p<m\) have, after division,
factor \(2^{2(m-p)}\), which is even. A matching with \(p=m\)
has one uncovered vertex \(v\). The path portions on either
side of \(v\) must each have even length; thus \(v=2s+1\).
Conversely, for each \(0\leq s\leq m\), the left portion has
the unique perfect matching with smaller endpoints
\(1,3,\ldots,2s-1\), and the right portion has the unique
perfect matching with smaller endpoints
\(2s+2,2s+4,\ldots,2m\). These constructions are inverse to
taking the uncovered vertex. Their monomials are exactly
those printed in the odd formula; the signs again reduce
to one. The argument includes \(m=0\), with \(L_1/2=1\).
It proves all parity assertions in the integral coefficient
ring and then under arbitrary base change.
\end{proof}

\subsection{Euler's deletion rule and the edge weights}\label{awc:sec-euler}

Muir's definition of a continuant allows one adjacent diagonal
to vary while the other is fixed at \(-1\)
\cite[p.~229, opening definition]{awcMuir}.
In the convention of Conley and Ovsienko both adjacent diagonals
are \(1\). Euler's rule there replaces disjoint adjacent pairs in
the product of the diagonal entries by \(-1\)
\cite[preprint, pp.~1 and 3, (1) and \S2]{ConleyOvsienkoContinuantsC7}.
Keeping the weight \(B_j\) on edge \(j\) replaces that pair by
\(-B_j\). Here is the full change of convention.

Over \(\mathbb Z[A_1,\ldots,A_r,B_1,\ldots,B_{r-1}]\), let
\(\mathcal T_r(A;B)\) have diagonal \(A_i\), subdiagonal \(-1\),
and superdiagonal \(-B_i\), with indices \(1,\ldots,r\).
The same permutation bijection in the preceding proof gives
\[
 \det\mathcal T_r(A;B)=
 \sum_{J\in\mathcal M_r}(-1)^{|J|}
       \left(\prod_{j\in J}B_j\right)
       \left(\prod_{\substack{1\leq i\leq r\\
                         i\notin\bigcup_{j\in J}\{j,j+1\}}}A_i\right).
\]
Indeed the selected pair of entries still has product \(B_j\);
each uncovered diagonal now contributes \(A_i\). Thus the
proof is the same explicit term-by-term bijection.
The coefficient homomorphism \(A_i\mapsto2\) gives \(L_r\).
The coefficient homomorphism \(B_j\mapsto1\), followed by
the basis map
\[
 S_re_i=(-1)^{i-1}e_i,\qquad S_r^{-1}=S_r,
\]
gives the matrix of Conley and Ovsienko:
\[
 S_r\mathcal T_r(A;1)S_r=
 \begin{pmatrix}
 A_1&1&&\\
 1&A_2&\ddots&\\
 &\ddots&\ddots&1\\
 &&1&A_r
 \end{pmatrix}.
\]
The conjugation preserves the determinant.

\subsection{The continuant on the locus of invariant flags}
\label{awc:sec-flag-matching}

The same path occurs twice. A term of the determinant chooses
disjoint edges. A complete invariant flag forces the nonzero
edges over a field to be disjoint. What does the determinant
measure on the whole parameter scheme of such flags?

For the reflection case of Theorem~\ref{mf:thm-flags-scheme},
put \(r=n+1,\ B_j=\beta_{j-1}\). The scheme-theoretic image
of the flags in edge space has coordinate algebra
\[
  A_r=\mathbb Z[B_1,\ldots,B_{r-1}]
           /(B_j^2-4B_j,\ B_jB_{j+1})
\]
with relations for all available indices. It is free over
\(\mathbb Z\) with basis \(B_M=\prod_{j\in M}B_j\),
\(M\in\mathcal M_r\). Write \(I=(B_1,\ldots,B_{r-1})\).
The zero-edge point is defined by \(I\).

\begin{proposition}\label{awc:prop-flag-ann}
Put \(\widehat L_r=L_r\) for even \(r\) and
\(\widehat L_r=L_r/2\) for odd \(r\), taking the half integrally.
Then
\[
 \operatorname{Ann}_{A_r}(I)=\mathbb Z\widehat L_r,
 \qquad
 \widehat L_r^2=4^{\lfloor r/2\rfloor}\widehat L_r .
\]
Over a field of characteristic two the annihilator of the
specialized ideal has basis the \(B_M\) for all inclusion-maximal
matchings. The image of \(\widehat L_r\) is the sum over
matchings of maximum cardinality.
\end{proposition}

\begin{proof}
Multiply \(\sum c_M B_M\) by \(B_j\). Every term either vanishes
or lands on a matching \(T\) containing \(j\), with total coefficient
\(c_{T\setminus\{j\}}+4c_T\).
Vanishing for every \(j\) thus forces
\(c_\varnothing=(-4)^{|T|}c_T\) for every \(T\).
Writing \(m=\lfloor r/2\rfloor\) and choosing \(|T|=m\)
shows \(4^m\mid c_\varnothing\).
Conversely the coefficients
\((-1)^{|T|}4^{m-|T|}\) satisfy every equation. They are exactly
those of \(\widehat L_r\) by Theorem~\ref{awc:thm-matching-parity}.
Only the constant coefficient survives multiplication by this
annihilator, proving its square formula.

In characteristic two the same equations just say that
\(c_M=0\) whenever a disjoint edge can be added to \(M\).
In \(\widehat L_r\) itself only the terms with \(|M|=m\)
survive. This proves both assertions.
\end{proof}

After inverting two, \(\widehat L_r/4^m\) is the idempotent
cutting out the zero-edge point. In characteristic two
the algebra is local with nilpotent maximal ideal \(I\);
its annihilator is the socle. This is the face algebra of
the matching complex with the squares of the variables set
to zero. Compare Dao and Nair
\cite[preprint, Prop.~2.2(i),(ii),(iv), pp.~3--4]{awcDaoNair}
for the face basis, Hilbert series and top socle in characteristic
zero. Here the monomial argument also applies in characteristic two
and describes the lower degrees of the socle.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.06cm,y=.69cm,font=\small]
 \foreach \i in {1,...,7}{\node at (\i,1.05) {\(\i\)};}
 \foreach \row/\edges/\txt in {0/{2,5}/{4},1/{2,4,6}/{-1},2/{1,4,6}/{-1},3/{1,3,6}/{-1},4/{1,3,5}/{-1}}{
   \draw[thin,gray] (1,-\row)--(7,-\row);
   \foreach \i in {1,...,7}{\draw[fill=white] (\i,-\row) circle (2.1pt);}
   \foreach \j in \edges {
      \draw[line width=1.9pt] (\j,-\row)--({\j+1},-\row);
      \fill (\j,-\row) circle (2.4pt);
      \fill ({\j+1},-\row) circle (2.4pt);
   }
   \node at (8.65,-\row) {\(\txt\)};
 }
 \node at (8.65,1.05) {in \(\widehat L_7\)};
 \node[anchor=east] at (.7,0) {\(B_2B_5\)};
 \node[anchor=east] at (.7,-1) {\(B_2B_4B_6\)};
 \node[anchor=east] at (.7,-2) {\(B_1B_4B_6\)};
 \node[anchor=east] at (.7,-3) {\(B_1B_3B_6\)};
 \node[anchor=east] at (.7,-4) {\(B_1B_3B_5\)};
\end{tikzpicture}
\caption{All maximal matchings on seven vertices.
Heavy edges pair the filled vertices. In the first row the
uncovered vertices \(1,4,7\) admit no further edge. Its term
in \(L_7/2\) vanishes modulo two, yet its monomial survives in
the socle. The remaining four rows have maximum size and give
the four terms of the reduction. See Proposition~\ref{awc:prop-flag-ann}
and Grothendieck's parity calculation \cite[cote~72, scan~51]{GrothCote72}.}
\label{awc:fig-maximal}
\end{figure}

For seven vertices a maximal matching of size two must leave
three isolated vertices. There are only three gaps around the two
chosen edges, so each gap has length one. A matching of smaller
size leaves more vertices than gaps. Figure~\ref{awc:fig-maximal}
therefore gives the entire socle basis in characteristic two.
Its dimension is five, whereas the integral annihilator has rank
one. The change concerns the annihilator, even though the image
algebra itself has the same matching basis after base change.
\subsection{Source readings and comparisons}
\subsubsection*{The ambient quadratic and its two coefficient parameters}
\label{awc:sf-ambient}

The source is cote~72, scans~45--53
\cite{GrothCote72}.
Scan~45 characterizes the quadratic by invariance,
its zero value at \(s_0=a_{-1}\), and its value one at
\(a_0\). In the margin the inserted \(a_0\) gives
\(B(s_0,a_0)=-1\), in agreement with the main list.
The earlier \(a_1\) remains legible there. Its pairing with
\(s_0\) is zero, whatever the status of the cancellation.
Scans~46 and~48 give the polar matrix and the quadratic. Theorem~\ref{awc:thm-ambient-invariants}
proves these assertions for every commutative base ring
and classifies all invariant quadratic polynomials:
\[
 Q=u x_{-1}^2+cq_E,\qquad
 (u,c)=\bigl(Q(a_{-1}),Q(a_0)\bigr).
\]
Homogenization identifies this calculation with
Proposition~\ref{rf:prop-ring-invariant-quadric}.
Proposition~\ref{awc:prop-lift-shifts} uses the coefficient
\(1\) of each predecessor to extend the argument to general
multipliers. Restriction
to the previously proved edge coefficient scheme is the
exact morphism \((u,c)\mapsto(c,0)\), with its displayed
kernel and section. Thus the comparison with the earlier
annihilator parameter is made by an actual coefficient map.

\subsubsection*{The determinant rank and the surviving edge variables}
\label{awc:sf-continuants}

The boxed formula on scan~49 writes the second determinant
as
\[
 \Delta_{n-1}(C_2,\ldots,C_{n-1}),
\]
although this argument list has \(n-2\) entries. Expanding its actual
tridiagonal matrix gives
\[
 \begin{aligned}
 \Delta_n(C_0,\ldots,C_{n-1})
 &=2C_0\Delta_{n-1}(C_1,\ldots,C_{n-1})\\
 &\hspace{1em}-C_1^2\Delta_{n-2}(C_2,\ldots,C_{n-1}).
 \end{aligned}
\]
Here \(\Delta_s\) is the determinant of the \(s\)-by-\(s\)
symmetric matrix with diagonal \(2C_i\) and adjacent
entries \(-C_{i+1}\) on the listed consecutive block.
The first-row cofactor has a single remaining first-column
entry \(-C_1\); its product with the signed \(-C_1\)
entry in the original row gives \(-C_1^2\).
This proves the rank drop and its coefficient directly.
Physical~52 gives the corrected continuant recurrence.

Under \(C_0=1\), \(C_i=B_1\cdots B_i\), the actual
matrix map in Theorem~\ref{awc:thm-weighted-continuants}
gives \(G_r=D_rT_r\). Its determinant is
\[
 \left(\prod_{k=1}^{r-1}B_k^{r-k}\right)
 L_r(B_1,\ldots,B_{r-1}).
\]
This fixes the argument count. In particular the
\(L_2(1,B_0)\) expression retained near the bottom of
scan~50 is replaced, under the displayed
\(B_1\mapsto B_0\) substitution, by
\(L_2(B_0)=4-B_0\).
Near the start of scan~50 the single variable is called \(B_1\)
and paired with \(\alpha_0+2\). In the subsequent three-variable
calculation \(B_i=\alpha_i+2\) for \(1\le i\le3\).
For the list beginning at zero at the foot of the page, the
rank-three integral half is
\(B_0^2 B_1(4-B_0-B_1)=-B_0^2B_1(\alpha_0+\alpha_1)\).
This agrees with the reading \(\alpha_1\) in the last sum.
The earlier alternative \(\alpha_2\) would introduce a new variable.

The notation for the quotient of the parity-normalized
\(\Delta_r\) by \(C_{r-1}\) varies between the margin of scan~49
and the examples. The quotient exists in the polynomial ring.
A monomial of the determinant uses \(C_{r-1}\) at least once
from the last vertex and twice if the last edge is chosen.
An odd number of vertices leaves a diagonal factor two in
every term, so forming the integral half preserves divisibility.
For \(r=2,3\) the quotients are respectively
\(4C_0-C_1\) and \(4C_0C_1-C_0C_2-C_1^2\).
In particular the quotient can still involve the last variable.

\subsubsection*{The fourth continuant and the literal pair sum}
\label{awc:sf-fourth-continuant}

The \(L_4\) line on scan~50 retains a subtraction
containing \(B_3B_4\), while its surviving diagonal
sum has the variables \(B_1,B_2,B_3\).
The pair sum can be read with weak inequalities \(1\leq i\leq j\leq3\).
For this literal reading, denote its polynomial by
\[
 \begin{aligned}
 P_{\leq}
 &=16-4(B_1+B_2+B_3)
       +\sum_{1\leq i\leq j\leq3}B_iB_j\\
 &\hspace{1em}-(B_1B_2+B_2B_3+B_3B_4).
 \end{aligned}
\]
Its exact difference from the proved continuant, embedded
in \(\mathbb Z[B_1,B_2,B_3,B_4]\), is
\[
 P_{\leq}-L_4=B_1^2+B_2^2+B_3^2-B_3B_4.
\]
The alternate strict-pair reading replaces \(i\leq j\)
by \(i<j\) and has difference \(-B_3B_4\).
Both readings of this small inequality are kept. At \((B_1,B_2,B_3,B_4)=(0,0,1,2)\),
the two readings give \(11\) and \(10\), whereas
the proved \(L_4\) gives \(12\). The evaluation map
from the four-variable polynomial ring to \(\mathbb Z\)
supplies this explicit comparison.
The projection \(B_4\mapsto0\) leaves the sum of squares
as the discrepancy for the weak-pair reading and zero
for the strict-pair reading.
The retained theorem prints the exact three-variable
continuant and its inverse translation \(B_i=A_i+2\),
\(A_i=B_i-2\).

\subsubsection*{The empty matching, endpoint exponent and parity}
\label{awc:sf-matchings}

Scan~47 starts the sum at \(p=1\). The identity permutation
adds the diagonal product at \(p=0\), present on scan~49.
There is also a terminal gap. For three vertices and one
edge the initial gap may be \(0\) or \(1\), with final gap
\(1\) or \(0\). Requiring the initial gap alone to equal
\(3-2=1\) loses the first edge. The earlier weak inequality on
scan~47 allows both. Scan~49 includes the margin \(n-1\)
at the upper end of the triple sum and gives the final power
\(B_{n-1}^1\) in the factorization. The earlier exponent
\(\varepsilon_n\) counts only its possible increment.

Theorem~\ref{awc:thm-matching-parity} proves the permutation,
subset and gap bijections with both inverse formulas. In
our zero-based matrix convention the exponent is exactly
\(r-k+\mathbf1_{k\in J}\), \(1\leq k<r\).
For example the rank-two determinant is
\[
 \det\begin{pmatrix}2&-B_1\\-B_1&2B_1\end{pmatrix}
 =4B_1-B_1^2=B_1(4-B_1).
\]
The explicit multiplication map by \(B_1\) relates it
to \(L_2=4-B_1\). Specializing \(B_1\mapsto0\) gives
zero for the weighted determinant and four for \(L_2\),
so the endpoint weight remains essential to that equality.

In the original variables \(C_i\) a term has exponents
\(0,2\) at the left and right ends of a chosen edge and \(1\)
at an uncovered vertex. With \(C_i=B_0\cdots B_i\), the
exponent of \(B_k\) is the sum of those exponents from \(k\)
onwards, so consecutive differences recover them. Thus the
noncancellation on scan~49 holds for the formal monomials,
before specializing their variables or reducing coefficients.

In the notation of scan~51 write \(\delta_r\) for
\(\Delta_r(B_0,B_0B_1,\ldots,B_0\cdots B_{r-1})\).
The unique perfect matching gives, modulo two,
\[
 \begin{aligned}
 \delta_{2m}(B_0,\ldots,B_{2m-1})
   &\equiv\left(\prod_{j=0}^{m-1}(B_{2j}B_{2j+1})^{m-j}\right)^2,\\
 \delta_{2m+2}(1,B_0,\ldots,B_{2m})
   &\equiv\left(B_0^{m+1}
       \prod_{j=1}^m(B_{2j-1}B_{2j})^{m+1-j}\right)^2 .
 \end{aligned}
\]
In each formula the final pair, when present, occurs with
exponent two. This follows from the factorization independently
of the decoration on the first \(\delta\) and the punctuation
between the factors. For odd order the uncovered vertex
determines the alternating products on both sides of it.
Theorem~\ref{awc:thm-matching-parity} specifies the indices,
including the skip immediately after that vertex.
Figure~\ref{awc:fig-maximal} distinguishes maximum size from
maximality under inclusion.
\section{Reversal, boundary minors, and the fixed vector}
\label{cbi:sec-boundary-vectors}

The ambient polar determinant drops the first two rows and
columns. The fixed vector remembers this end of the matrix
through its first two coordinates. We follow Grothendieck
\cite[cote~72, scans~48--55, 61]{GrothCote72} in computing
the vector before normalizing it to an affine point. This
keeps the formula meaningful even where the fixed line
is entirely at infinity.

\subsection{Reversing the path and shifting the variables}
\label{cbi:subsec-reversal}

The reversal \(J_re_i=e_{r-1-i}\) of
Theorem~\ref{awc:thm-weighted-continuants} sends a matching
\(M\) to \(\{r-j:j\in M\}\). The matrix identity involves
a transpose, since reversal exchanges the two adjacent
diagonals. In particular it preserves the number of variables.

The same scan~50 that records reversal tries a shift by four,
the root of \(L_2\). The inverse changes \(B_i=B_i'+4\)
and \(B_i'=B_i-4\) give, for \(m\ge0\),
\begin{equation}
 \prod_{i=1}^m(4-B_i)=(-1)^m\prod_{i=1}^m B_i'.
 \label{cbi:eq-shift-integral}
\end{equation}
When two is a unit we can write this as
\begin{equation}
 \prod_{i=1}^m\left(2-\frac{B_i}{2}\right)
    =\frac{(-1)^m}{2^m}\prod_{i=1}^m B_i'.
 \label{cbi:eq-shift-localized}
\end{equation}
For \(m=1\) and \(B_1=4\) the shifted factor makes the result
zero. Even imposing \(B_i'B_{i+1}'=0\) cannot remove the
product on the right (p.~\pageref{cbi:sf-shift}).

For odd $r$, let $H_r\in\mathbb Z[B_1,\ldots,B_{r-1}]$ be the
integral polynomial satisfying $2H_r=L_r$, as constructed by
Theorem~\ref{awc:thm-matching-parity}. It specializes by coefficient
evaluation. This is a specified map even over rings with $2$-torsion.
For example,
\[
 H_3=4-B_1-B_2,
 \qquad H_3(0,1)=1\quad\hbox{in }\mathbb F_2,
 \qquad L_3(0,1)=0.
\]
In that field both $0$ and $1$ solve $2h=L_3(0,1)$, while evaluation
of the integral polynomial selects $1$. Thus the exact map used here
is evaluation of $H_r$, with no cancellation of $2$ in the target
ring. All the preceding polynomial substitutions commute with every
coefficient homomorphism.

\subsection{The two boundary minors and the quadratic norm}
Let $R$ be a commutative ring, $n\geq0$, and
\[
 E=Rs\oplus\bigoplus_{i=0}^nRa_i,
 \qquad a_{-1}=s,\qquad V=\bigoplus_{i=0}^nRa_i,
 \qquad \pi(s)=1,\quad\pi(V)=0.
\]
Put $q_0=1$ and $q_i=\prod_{k=0}^{i-1}\beta_k$ for $i\geq1$.
We use the ambient quadratic polynomial of
Theorem~\ref{awc:thm-ambient-invariants}:
\begin{equation}
 q_E(x)=\sum_{i=0}^nq_ix_i^2-x_{-1}x_0
           -\sum_{i=0}^{n-1}q_{i+1}x_ix_{i+1},
 \qquad q_V=q_E|_V.
 \label{cbi:eq-ambient-form}
\end{equation}
The functional $\phi_i$ has consecutive entries $1,-2,\beta_i$
on $a_{i-1},a_i,a_{i+1}$, the last entry being absent for $i=n$;
all other entries are zero. Let $\tau_i=I+a_i\phi_i$.
The common fixed vector occurs in the discussion
of the centralizer over a ring \cite[\S68, pp.~346--347,
especially the definition before Theorem~68.1]{Hua2026}.
Here we specialize Theorem~\ref{ucr:thm-centralizer} to
reflections and compute its coordinates and norm.
Write
\[
 \widehat L_r=\begin{cases}L_r&r\text{ even},\\H_r&r\text{ odd}.
                  \end{cases}
\]
Every half in this notation was formed in the universal integral
polynomial ring before its present evaluation in $R$.

\begin{theorem}[Boundary coordinates of the fixed vector]
\label{cbi:thm-boundary-vector}
Set $w_n=1$, $w_{n+1}=0$, and, descending from $i=n$ to $i=0$, set
\begin{equation}
 w_{i-1}=2w_i-\beta_iw_{i+1},\qquad
 w=\sum_{j=-1}^nw_ja_j,
 \label{cbi:eq-recursion}
\end{equation}
with $\beta_n=0$. Then
\[
 E^{\tau_0,\ldots,\tau_n}=Rw,
 \qquad R\longrightarrow Rw,\ c\longmapsto cw,
 \qquad Rw\longrightarrow R,\ x\longmapsto x_n
\]
are inverse coefficient maps, and
\begin{equation}
 w_j=L_{n-j}(\beta_{j+1},\ldots,\beta_{n-1})
       \quad(-1\leq j\leq n).
 \label{cbi:eq-coordinates}
\end{equation}
Define
\begin{align*}
 \rho&=w_{-1}=L_{n+1}(\beta_0,\ldots,\beta_{n-1}),&
 \sigma&=w_0=L_n(\beta_1,\ldots,\beta_{n-1}),\\
 \widehat\rho&=\widehat L_{n+1}(\beta_0,\ldots,\beta_{n-1}),&
 \widehat\sigma&=\widehat L_n(\beta_1,\ldots,\beta_{n-1}).
\end{align*}
For $n\geq1$, the opposite-boundary and interior minors are
\[
 \sigma_{\rm head}=L_n(\beta_0,\ldots,\beta_{n-2}),
 \qquad \gamma=L_{n-1}(\beta_1,\ldots,\beta_{n-2}).
\]
They satisfy
\begin{align}
 \rho\gamma-\sigma\sigma_{\rm head}
     &=-\prod_{i=0}^{n-1}\beta_i,\label{cbi:eq-minor-relation}\\
 \rho\sigma&=2\widehat\rho\widehat\sigma,\label{cbi:eq-half-product}\\
 B_{q_E}(w,-)&=-\sigma\pi,
 &q_E(w)&=-\widehat\rho\widehat\sigma.
 \label{cbi:eq-fixed-norm}
\end{align}
For $n=0$, the same fixed-vector and norm statements use
$w=2s+a_0$, $\rho=2$, $\sigma=1$ and
$\widehat\rho=\widehat\sigma=1$, without an interior minor.
On $D(\rho)$, the projector $p=I-\rho^{-1}w\pi$ and the maps
\begin{equation}
 E\longrightarrow V\oplus R,\quad
 x\longmapsto\bigl(p(x),\pi(x)/\rho\bigr),
 \qquad (v,c)\longmapsto v+cw
 \label{cbi:eq-split}
\end{equation}
are inverse, and
\begin{equation}
 \widetilde s=p(s),\qquad
 q_V(\widetilde s)=
       \frac{\widehat\rho\widehat\sigma}{\rho^2}.
 \label{cbi:eq-projected-norm}
\end{equation}
The boundary minors are the specified principal-minor maps of
$T_{n+1}$, and reversal interchanges its two boundary minors.
All identities and inverse maps commute with arbitrary scalar
extension and with isomorphisms carrying the displayed ordered basis
to the corresponding ordered basis.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{cbi:proof-boundary-vector}
Since $a_i$ is a basis vector, $\tau_i x=x$ is equivalent to
$\phi_i(x)=0$. These equations read
$x_{i-1}-2x_i+\beta_ix_{i+1}=0$. Starting with the arbitrary last
coefficient $x_n=c$, successive substitution gives $x_j=cw_j$
for every $j$; no scalar is divided out. Conversely the recursion
makes every $\phi_i(w)$ zero. The last coefficient of $w$ is $1$,
so extraction of $x_n$ and multiplication by $w$ are mutually
inverse. This is exactly the specialization of the two fixed-kernel
maps of Theorem~\ref{ucr:thm-centralizer}.

The last two continuants are $L_0=1$ and $L_1=2$. The first-edge
recurrence for $L_r$ now verifies (\ref{cbi:eq-coordinates}) by
backward induction: $2L_{n-i}-\beta_iL_{n-i-1}$, with the indicated
tail arguments, is $L_{n-i+1}$. These are the required values of
$w_{i-1}$. This proves every coordinate, including $w_{-1}$ and $w_0$.

For the exact minor maps, index the basis of $R^{n+1}$ by
$0,\ldots,n$. Let $\iota_I:R^I\to R^{n+1}$ insert zero outside
$I$, and let $p_I:R^{n+1}\to R^I$ retain the coordinates in $I$.
They satisfy $p_I\iota_I=I$, and the matrix of
$p_IT_{n+1}\iota_I$ is the principal submatrix with these indices.
The choices $I=\{1,\ldots,n\}$, $\{0,\ldots,n-1\}$ and
$\{1,\ldots,n-1\}$ give $\sigma$, $\sigma_{\rm head}$ and
$\gamma$, respectively. When the last set is empty its determinant
is $1$. The reversal maps $e_j\mapsto e_{n-j}$ and their restricted
versions identify the first two principal-submatrix constructions
under $\beta_i\mapsto\beta_{n-1-i}$; their inverses are the same
coordinate reversals. Thus the opposite boundary is obtained by an
actual coefficient involution.

For (\ref{cbi:eq-minor-relation}), $n=1$ gives
$(4-\beta_0)-4=-\beta_0$. For $n\geq2$, put
\[
 t=L_{n-1}(\beta_2,\ldots,\beta_{n-1}),\qquad
 k=L_{n-2}(\beta_2,\ldots,\beta_{n-2}).
\]
The first-edge recurrences give
$\rho=2\sigma-\beta_0t$ and
$\sigma_{\rm head}=2\gamma-\beta_0k$. Subtracting the products
therefore gives
\[
 \rho\gamma-\sigma\sigma_{\rm head}
 =\beta_0(\sigma k-t\gamma)
 =-\beta_0\prod_{i=1}^{n-1}\beta_i
\]
by the assertion for the shorter list. Induction proves the identity
as a polynomial over $\mathbb Z$, including every specialization.

Exactly one of $n$ and $n+1$ is odd. Hence the definitions give
\[
 \begin{array}{c|cc}
 &\rho&\sigma\\ \hline
 n\text{ even}&2\widehat\rho&\widehat\sigma\\
 n\text{ odd}&\widehat\rho&2\widehat\sigma
 \end{array}
\]
and prove (\ref{cbi:eq-half-product}) without division in $R$.
The polar rows of (\ref{cbi:eq-ambient-form}) are
\[
 B_{q_E}(s,-)=-x_0,
 \qquad B_{q_E}(a_i,-)=-q_i\phi_i\quad(0\leq i\leq n).
\]
The latter identity uses $q_{i+1}=q_i\beta_i$ and also holds for
$i=0,n$. Since $\phi_i(w)=0$, symmetry shows that
$B_{q_E}(w,a_i)=0$ for every $i$, and the remaining entry is
$B_{q_E}(w,s)=-w_0=-\sigma$. This proves the polar identity.
Consequently $2q_E(w)=-\sigma\rho$.
First perform this calculation in $\mathbb Z[\beta_0,\ldots,\beta_{n-1}]$.
Using (\ref{cbi:eq-half-product}) there gives
$2(q_E(w)+\widehat\rho\widehat\sigma)=0$.
Multiplication by $2$ is injective in this polynomial ring, so its
parenthesized polynomial is zero. Evaluating that polynomial proves
(\ref{cbi:eq-fixed-norm}) over every $R$, including those in which
$2$ is a zero divisor. This is the only cancellation of $2$ in the
argument, and it occurs before specialization.

On $D(\rho)$ one has $\pi(w)=\rho$, so $\pi p=0$, $p|_V=I$,
$p(w)=0$ and $p^2=p$. The composite of the two maps in
(\ref{cbi:eq-split}) sends $x$ to
$x-\rho^{-1}\pi(x)w+\rho^{-1}\pi(x)w=x$; the reverse composite
sends $(v,c)$ to $(v,c)$. Finally $q_E(s)=0$ and
$B_{q_E}(s,w)=-\sigma$, whence
\[
 q_E(s-\rho^{-1}w)
 =-\rho^{-2}\widehat\rho\widehat\sigma+\rho^{-1}\sigma
 =\rho^{-2}\widehat\rho\widehat\sigma.
\]
Its vector lies in $V$, so this is (\ref{cbi:eq-projected-norm}).

Every matrix entry is an integral polynomial in the edges,
with only \(\rho^{-1}\) added in the last two formulas.
In particular, after any \(R\to S\), even nonflat, the fixed
module is \(Sw_S\). The base change map sends \(b\otimes cw\)
to \(bcw_S\) and has inverse \(dw_S\mapsto d\otimes w\) by
the last-coordinate formula. The projection commutes with
base change on the inverse image of \(D(\rho)\), since the
image of \(\rho^{-1}\) is the inverse of the image of \(\rho\).
Basis-preserving isomorphisms transport each formula term by
term, so the constructions also agree on overlaps of marked
charts.
\end{proof}

\paragraph{Two vectors of opposite norm.}
The last projection has an integral counterpart. Put
\(s'_0=w-\rho s=\sum_{i=0}^n w_i a_i\). Then
\begin{equation}\label{cbi:eq-scaled}
 B_{q_V}(s'_0,a_i)=\rho\,\delta_{i0},
 \qquad q_V(s'_0)=\widehat\rho\widehat\sigma .
\end{equation}
Indeed \(w\) pairs to zero with every \(a_i\), and
\(q_E(w-\rho s)=q_E(w)+\rho\sigma\).
This gives Grothendieck's calculation on scan~78 even before
inverting \(\rho\). Where the center \(o=w/\rho\) exists,
\(s'_0=-\rho(s-o)\). Thus \(q_V(s-o)=-q_E(o)\), which
accounts for the sign change between the value at the affine
center in Proposition~\ref{rf:prop-center-all} and the value on
the centered vertex here.

In this computation \(\sigma\) is the coordinate \(w_0\).
On scan~48 the same letter denoted \(q_E(w)\).
For the opposite boundary and the two uses of a prime see
Appendix~\ref{ed:app-notation}, \S\ref{ed:sec-boundary}.
\subsection{Source readings and comparisons}
\subsubsection*{Reversal and the factors in the shifted product}
\label{cbi:sf-shift}
The source is cote~72, scans~49--55 and~61
\cite{GrothCote72}. On scan~50 the equality
$B_i=B_i'+4$ is followed by the working adjacent relations
$B_i'B_{i+1}'=0$. The displayed product of $(2-B_i/2)$ then has
right side $(-1)^n/2^n$. Both that sign and that power of two are
visibly present. The product of the shifted variables is absent.
Equation~\eqref{cbi:eq-shift-localized} gives the exact substitution.
For instance $n=2$ and $B_1=B_2=B_3=4$ over $\mathbb Q$ satisfy
the displayed adjacent shifted relations, but the left product is zero
and the printed scalar right side is $1/4$. Thus those working
relations do not supply the missing factor.

The shift concerns the full product. The adjacent relations
on the shifted variables differ from the flag equations
\eqref{mf:eq-flag-image} on the original variables.

The reversal note on~50 writes $L_{n-1}$ with a list of $n-1$
arguments, and the top line of~61 changes the subscript from
$L_{j-i+2}$ to $L_{j-i+1}$ when reversing the same list. In the fixed
matrix convention $L_r$ has $r-1$ edge arguments; the involutions
$J_r$ and $B_i\mapsto B_{r-i}$ in
\S\ref{cbi:subsec-reversal} give the precise comparison with the same
$r$ on both sides. The integral-half polynomial is the one already
proved in Theorem~\ref{awc:thm-matching-parity}; its value after
reduction is specified by that evaluation map, as the printed
$H_3(0,1)$ example demonstrates. 
\subsubsection*{The common fixed vector and the two uses of a prime}
\label{cbi:sf-boundary-vector}
On cote~72, scans~48 and~52, the next unknown in the
backward equations has coefficient one \cite{GrothCote72}.
The last coordinate is fixed at one at the beginning of \S68 of the compilation \cite[p.~346 and Theorem~68.1, p.~347]{Hua2026}.
For instance the unfinished line for \(\zeta_{n-5}\) on~48
is continued by \eqref{cbi:eq-coordinates}. With
\((a,b,c,d)=(\beta_{n-4},\ldots,\beta_{n-1})\), \(n\ge4\), it gives
\[
  \zeta_{n-5}=L_5(a,b,c,d)
       =32-8(a+b+c+d)+2(ac+ad+bd).
\]
Here \(\zeta\) names the coordinate, independently of the
reading of the handwritten letter.

Scan~48 denotes the norm by \(\sigma\), while scans~52--53
use \(\sigma=\zeta_0\). The shift from \(\beta_0\) to
\(\beta_1\) at the start of the list is visible on~53.
On scan~49 the determinant \(\Delta_n\) begins with a minus
sign before the ambient determinant. Thus the positive
\(B\sigma\) on~53 gives \(-\det P_E\), whereas
\(B\rho=\det P_V\). The unit loci are unchanged.
Scan~53 takes primes according to parity. Scan~61 calls
the opposite minor \(\sigma'\). For \(n=1\) these two
readings give \(\widehat\sigma=1\) and
\(\sigma_{\rm head}=2\).

The dual-coordinate lists on~61 contain overwritten indices.
For the tail in the displays on~73 and~108, the length is
\(n-1\), so its last variable is \(\beta_{n-1}\) in forward
order. We use \eqref{cbi:eq-coordinates} to fix the list,
leaving the uncertain handwritten indices open.
The integral computation on~78 gives \eqref{cbi:eq-scaled}.
The projected norm on~108 agrees with
\eqref{cbi:eq-projected-norm} on \(D(\rho)\), with a further
unit condition there for taking an orthogonal complement.

\section{The smoothness opens and the full antipodal fixed schemes}
\label{pqs:sec-smooth-antipodes}

There are three different questions about the chain.
Is its ambient quadric smooth? Is the section at infinity smooth?
Does the affine polynomial have a center? In
Example~\ref{rf:ex-two-primes}, different primes spoil the
first two properties. Proposition~\ref{rf:prop-center-all}
answers the third question even when an edge vanishes.
Here we compute the two smoothness opens and follow the
antipode as its two fixed pieces meet.

Keep the ordered quadratic module and fixed vector of
Theorem~\ref{cbi:thm-boundary-vector}. Grothendieck gives the
polar matrix on scan~46, the two half-continuants on scans~51--53
and the antipode and binary section on scans~54--55
\citep[scans~46, 51--55 and~75]{GrothCote72}.

\subsection{Parity and the exact base opens of smoothness}
Let $P_E$ and $P_V$ denote the polar matrices of $q_E$ and $q_V$ in
their displayed bases. Put
\[
 \begin{gathered}
 W=\prod_{k=0}^{n-1}\beta_k^{n-k},\\
 d_E=\begin{cases}\det P_E&n+2\text{ even},\\
                  \frac12\det P_E&n+2\text{ odd},\end{cases}
 \qquad
 d_V=\begin{cases}\det P_V&n+1\text{ even},\\
                  \frac12\det P_V&n+1\text{ odd}.\end{cases}
 \end{gathered}
\]
Each odd-rank half is an integral universal polynomial, formed before
coefficient specialization, as in Theorem~\ref{oqs:thm-odd-quotient}.
Thus these definitions make sense in every characteristic. The ordered bases fix the determinant frames.
See Voight \citep[version 1.0.7u, (6.3.2)--(6.3.4), p.~86]{pqsVoight}
for the universal division and its behavior under a basis change.
For the geometric criterion see Conrad
\citep[\S1, p.~1]{ConradOrthogonalNotesC5}. In odd vector rank
in characteristic two a one-dimensional polar radical is
compatible with smoothness precisely when the quadratic form
is nonzero on that line.

\begin{theorem}[Smoothness and the two boundary half-continuants]
\label{pqs:thm-smoothness}
For every commutative ring $R$ and $n\geq0$,
\begin{equation}
 d_E=-W\widehat\sigma,\qquad d_V=W\widehat\rho.
 \label{pqs:eq-discriminants}
\end{equation}
The projective quadric $Z(q_E)\subset\mathbf P_{\rm lin}(E)$ is smooth
over $R$ exactly when $d_E$ is a unit. The quadric
$Z(q_V)\subset\mathbf P_{\rm lin}(V)$ is smooth exactly when $d_V$
is a unit. Their maximal base opens over which the whole restricted
morphisms are smooth are, respectively,
\begin{equation}
 D(W\widehat\sigma),\qquad D(W\widehat\rho).
 \label{pqs:eq-smooth-opens}
\end{equation}
Equivalently, every $\beta_i$ and the indicated boundary
half-continuant must be units. Both quadrics are smooth exactly when
all $\beta_i$ and $q_E(w)$ are units. For $n=0$, the infinity quadric
is empty and the ambient quadric is the disjoint union of two sections;
then $d_V=1$ and $d_E=-1$. The constructions, equations and principal
opens commute with arbitrary scalar extension and glue for marked
quadratic modules with these local bases.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{pqs:proof-smoothness}
Theorem~\ref{awc:thm-weighted-continuants} gives
\[
 \det P_V=W\rho,\qquad \det P_E=-W\sigma\quad(n\geq1).
\]
In the odd-rank case precisely the corresponding $L_r$ has odd $r$.
Taking its already constructed integral half proves
(\ref{pqs:eq-discriminants}) in the universal polynomial ring and
therefore after every specialization. For $n=0$, the two actual
matrices are
\[
 P_E=\begin{pmatrix}0&-1\\-1&2\end{pmatrix},\qquad P_V=(2),
\]
so the same formulas give $-1$ and $1$. These identities are the exact
boundary substitutions in the preceding determinant theorem.

We first establish the field criterion, including characteristic two.
Let $k$ be a field. If some $\beta_j$ vanishes, choose the first such
index. Then all $q_i$ with $i>j$ vanish, and every polar pairing
with $a_{j+1}$ vanishes. Also $q_E(a_{j+1})=q_V(a_{j+1})=0$.
Thus $[a_{j+1}]$ is a singular point of both projective quadrics.
The coefficient of $x_0^2$ is $1$, so neither homogeneous polynomial
is the zero polynomial.

Now suppose all $\beta_i$ are nonzero. The adjacent entries of both
polar matrices are then units. For $P_E$ they are $-1,-q_1,\ldots,-q_n$,
and for $P_V$ they are $-q_1,\ldots,-q_n$. In characteristic different
from two, a vector in the polar radical satisfies $2q(x)=0$, hence
$q(x)=0$. Consequently a nonzero radical gives a projective singular
point, while an invertible polar matrix gives none. Here the full and
half determinants differ by a unit, so (\ref{pqs:eq-discriminants})
gives precisely the stated criterion.

For clarity, the complete odd-rank calculation in characteristic two
is as follows. Consider a tridiagonal quadratic polynomial in $N$ variables,
indexed from $0$,
\[
 Q(X)=\sum_{j=0}^{N-1}A_jX_j^2+
                    \sum_{j=0}^{N-2}b_jX_jX_{j+1},
 \qquad b_j\in k^\times.
\]
Its polar matrix has zero diagonal and adjacent entries $b_j$.
When $N=2m$, its determinant is
$\prod_{h=0}^{m-1}b_{2h}^2$, which is nonzero. One can verify this
directly by expanding the first row and then the first column of the
remaining minor, reducing the size by two each time. Thus the polar
radical is zero.
When $N=2m+1$, the equations of the radical have the unique solutions
$cr$, $c\in k$, where
\begin{equation}
 r_{2j+1}=0,\qquad r_0=1,\qquad
 r_{2j}=(-1)^j\prod_{h=0}^{j-1}\frac{b_{2h}}{b_{2h+1}}
                       \quad(1\leq j\leq m).
 \label{pqs:eq-radical}
\end{equation}
Indeed the first row forces $r_1=0$; successive odd rows determine the
next even entry, and the even rows force all odd entries to zero.
The last row is then satisfied. Extraction of the zeroth coordinate
is inverse to $c\mapsto cr$.

Let $d(Q)$ be the integral half of the polar determinant before
reduction, and set
$H=\prod_{h=0}^{m-1}b_{2h+1}^2$, a unit. The exact comparison is
\begin{equation}
 d(Q)=H Q(r)\quad\hbox{in characteristic two}.
 \label{pqs:eq-radical-value}
\end{equation}
In the Pfaffian description of Dolgachev and Duncan
\citep[(2-1)--(2-2), pp.~103--104]{DolgachevDuncan2018},
deleting vertex zero leaves a path whose unique perfect matching
has weight \(\prod_{h=0}^{m-1}b_{2h+1}\). Thus the square of the
zeroth Pfaffian coordinate is \(H\). Normalizing the radical
vector at zero accounts for exactly this factor.

We can also read it directly from the universal tridiagonal
determinant by Euler's matching rule, here with weighted edges
\citep[arXiv version, \S2, p.~3]{ConleyOvsienkoContinuantsC7}. Its
nonzero permutation terms consist of fixed vertices and disjoint
adjacent transpositions; each fixed vertex contributes $2A_j$, and
an adjacent transposition contributes $-b_j^2$. In odd size there is
an odd number of fixed vertices. After integral division by $2$ and
reduction modulo two, only terms with one fixed vertex remain.
That vertex is $2j$ for some $0\leq j\leq m$; the matching of all
other vertices is then forced. Its contribution is
\[
 A_{2j}\left(\prod_{h<j}b_{2h}^2\right)
          \left(\prod_{h\geq j}b_{2h+1}^2\right)
       =H A_{2j}r_{2j}^2.
\]
Summing gives (\ref{pqs:eq-radical-value}), since all odd coordinates
of $r$ vanish. This proves the claimed half-discriminant comparison
without dividing by two in $k$.

For the singularity test take a geometric point, extending
scalars to an algebraically closed field first. On a chart
\(X_j=1\), if a partial derivative is nonzero, its invertible
localization is a standard smooth hypersurface algebra
\citep[Lemma~10.137.6(1), Tag~00T7]{StacksSmoothBoundaryC7}.
If all derivatives vanish at the geometric point, the local
equation lies in the square of the maximal ideal. The nonzero
principal equation lowers dimension by one and leaves the
cotangent dimension unchanged. The geometric fiber is therefore
singular there. Euler's identity \(\sum X_i\partial_i Q=2Q\)
recovers the omitted derivative on the zero set. Working
geometrically avoids identifying regularity over an imperfect
field with smoothness.

It follows from (\ref{pqs:eq-radical})--(\ref{pqs:eq-radical-value})
that in odd rank the only possible singular line is $kr$, and it is
on the quadric exactly when $d(Q)=0$. In even rank the radical is
zero. Applied to the two matrices here, this proves over every field
that the quadric is smooth precisely when the indicated $d$ is
nonzero. All computations remain valid over any field extension,
so this is also the geometric-fiber criterion.

We now pass to arbitrary $R$. Each homogeneous coordinate algebra is
monic of degree two in $x_0$, hence free with basis $1,x_0$ over the
polynomial algebra in its other variables. It is consequently flat
over $R$. Localization at a homogeneous coordinate remains flat,
and the degree-zero part is an $R$-module direct summand of that
graded localization, so every standard projective chart is flat over
$R$. The dehomogenized chart presentations are finite presentations.
Thus the quadric morphisms are flat and locally of finite presentation.
Their fibers are smooth exactly at base points where the corresponding
$d$ is nonzero, by the field calculation. The passage from flat finite
presentation with smooth fibers to smoothness is
\cite[Lemma~29.35.3, Tag~01V8]{StacksSmoothBoundaryC7}. Conversely smoothness
passes to fibers. These facts give (\ref{pqs:eq-smooth-opens}) and
prove that no larger base open makes the entire restricted morphism
smooth. A scalar is a unit exactly when it lies in no prime ideal,
so they also prove the global unit criteria.

For $n\geq1$, a product $W$ is a unit exactly when every $\beta_i$
is a unit: an inverse to a factor in a finite product is the product
of the other factors times the inverse product. The same argument
shows that both boundary factors are units exactly when their product
$-q_E(w)$ is a unit. This proves the simultaneous assertion.
For $n=0$, $q_V=x_0^2$ has empty zero scheme in $\mathbf P^0_R$.
In $\mathbf P^1_R$, $q_E=x_0(x_0-x_{-1})$. The two linear factors
are independent coordinates, with inverse substitution
$(x_{-1},x_0)=(v-u,v)$ if $(u,v)=(x_0-x_{-1},x_0)$.
The zero scheme of $uv$ in a projective line is the disjoint union
of its two coordinate sections: its two standard charts have
coordinate equations $u=0$ or $v=0$, and their overlap is empty.
This gives the claimed scheme maps and covers the low-rank boundary.

For $R\to S$, the coordinate comparison
$S\otimes_RR[X]/(Q)\to S[X]/(Q_S)$ sends
$b\otimes rX^\alpha$ to $bf(r)X^\alpha$; its inverse sends
$\sum b_\alpha X^\alpha$ to $\sum b_\alpha\otimes X^\alpha$.
Each defining polynomial maps to the other, so these assignments
descend and are mutually inverse. They are graded, commute with
localization and give inverse maps on every degree-zero chart.
The same fraction maps as in (\ref{cbi:eq-split}) identify the base
change of $D(d)$ with $D(f(d))$. These maps carry the polar matrices,
universal half-polynomials and fiber computations to the corresponding
ones over $S$. They prove every asserted base-change comparison.
Marked basis isomorphisms transport the same equations; the local
scheme maps and their inverses agree on intersections and glue.
The zero ring gives empty schemes, consistently with the unit tests.
\end{proof}

For a concrete sign and parity check, take $n=1$, $\beta_0=1$.
Over $\mathbb Z$,
\[
 P_E=\begin{pmatrix}0&-1&0\\-1&2&-1\\0&-1&2\end{pmatrix},
 \qquad \det P_E=-2,\qquad d_E=-1.
\]
The first-row boundary expansion gives the displayed minus sign.
Over $\mathbb F_2$, the form becomes
$x_0^2+x_1^2+x_{-1}x_0+x_0x_1$. Its radical is generated by
$(1,0,1)$, on which the quadratic value is $1$. Thus its projective
quadric is smooth even though the odd-size polar determinant is zero.
For the same distinction at infinity see the smooth conic
over \(\mathbb F_4\) in Theorem~\ref{thm:ivs-irreducibility}.
Indeed, in Voight's ternary formula
\citep[Example~6.3.5, p.~86]{pqsVoight}, take diagonal entries
\((1,1,\zeta)\) and coefficients \((\zeta,0,1)\) of the mixed
terms in order \(yz,xz,xy\). Its half-discriminant is
\(\zeta^2+\zeta=1\), although the polar determinant vanishes.

\subsection{The antipode and its complete fixed schemes}
\label{apf:subsec-antipode}
Over a field of characteristic different from two the fixed
hyperplane and the fixed point are disjoint. In characteristic
two the point can meet the hyperplane or the whole transformation
can become the identity. We give the field pictures first and
then the equations joining them over a general base.

\begin{theorem}[Antipodal action, parity, and binary sections]
\label{apf:thm-antipodal-schemes}
Over the base open $D(\widehat\rho)$ define
\begin{equation}
 v=\begin{cases}w/\widehat\rho&n\text{ even},\\
                 2w/\rho&n\text{ odd},\end{cases}
 \qquad A=-I+v\pi.
 \label{apf:eq-antipode}
\end{equation}
Then $\pi(v)=2$, $A^2=I$, $A\tau_i=\tau_iA$ for every $i$,
$q_EA=q_E$, and $A(s)=v-s$.
When $2$ is a unit the decomposition (\ref{cbi:eq-split}) identifies
$A$ with $(-I_V,+I_{Rw})$. Its fixed-vector module is $Rw$, and its
projective fixed scheme is canonically
\begin{equation}
 \operatorname{Fix}\bigl(\mathbf P(A)\bigr)
       =\mathbf P_{\rm lin}(V)\ \amalg\ \mathbf P_{\rm lin}(Rw).
 \label{apf:eq-fixed-two-pieces}
\end{equation}
In characteristic two with $n$ odd, $A=I$, so its vector and
projective fixed objects are all of $E$ and $\mathbf P_{\rm lin}(E)$.
In characteristic two with $n$ even, its fixed-vector module is $V$.
In the ordered basis
\[
 (v,a_0,\ldots,a_{n-1},s)
\]
with homogeneous coordinates $(Z_0,Z_1,\ldots,Z_n,r)$, its projective
fixed scheme is
\begin{equation}
 \operatorname{Proj}
 R[Z_0,Z_1,\ldots,Z_n,r]/(rZ_1,\ldots,rZ_n,r^2).
 \label{apf:eq-fixed-thickening}
\end{equation}
The inclusion of $\mathbf P(V)$ is the further quotient $r=0$.
Over a field its reduced scheme is $\mathbf P(V)$, but the displayed
scheme has the additional infinitesimal points described in the proof.

Without any localization, $D=Rs+Rw$ is a split rank-two submodule
of $E$, and its exact binary restriction is
\begin{equation}
 q_E(\lambda s+\mu w)
    =-\sigma\lambda\mu-\widehat\sigma\widehat\rho\mu^2.
 \label{apf:eq-binary-restriction}
\end{equation}
For even $n$ and $\sigma$ a unit, its projective zero scheme is the
disjoint union of the two sections
\begin{equation}
 [1:0],\qquad[-\widehat\rho:1].
 \label{apf:eq-even-sections}
\end{equation}
No unit condition on $\widehat\rho$ is required for this assertion.
On $D(\widehat\rho)$ the second section is $\mathbf P(A)[s]$.
For odd $n$ with $2$ and $\widehat\sigma$ units, the corresponding
two disjoint sections are
\begin{equation}
 [1:0],\qquad[-\rho/2:1];
 \label{apf:eq-odd-sections}
\end{equation}
on $D(\rho)$ the second is again $\mathbf P(A)[s]$.
For odd $n$ in characteristic two, with
$\widehat\sigma\rho$ a unit, the binary zero scheme is the doubled
section at $[1:0]$, with chart algebra $R[z]/(z^2)$.
All constructions include their actual inverse coordinate maps and
commute with arbitrary base change within the stated loci.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{apf:proof-antipodal-schemes}
For even $n$, $\rho=2\widehat\rho$, while for odd $n$,
$\rho=\widehat\rho$. Thus both definitions of $v$ give $\pi(v)=2$.
Writing $v\pi$ for the map $x\mapsto\pi(x)v$, its square is
$2v\pi$. Consequently
\[
 (-I+v\pi)^2=I-2v\pi+(v\pi)^2=I.
\]
This supplies the inverse $A^{-1}=A$ over every ring under the given
localization. The vector $v$ is fixed by all $\tau_i$, and
$\pi\tau_i=\pi$ because $\pi(a_i)=0$. Hence
$\tau_i(v\pi)=v\pi=(v\pi)\tau_i$, which proves commutation.
The formula for $A(s)$ follows from $\pi(s)=1$.

The polar and norm identities of
Theorem~\ref{cbi:thm-boundary-vector} give, with a scalar $c$,
\[
 B_{q_E}(v,-)=c\pi,\qquad q_E(v)=c,
 \qquad
 c=\begin{cases}-\sigma/\widehat\rho&n\text{ even},\\
                -4\widehat\sigma/\rho&n\text{ odd}.
   \end{cases}
\]
Indeed in the second case $B(v,-)=-2\sigma\pi/\rho$
and $\sigma=2\widehat\sigma$, while
$q(v)=4(-\widehat\sigma\rho)/\rho^2$.
Thus, as a polynomial law in $x$,
\[
 q_E(Ax)=q_E(-x+\pi(x)v)
        =q_E(x)-\pi(x)B_{q_E}(x,v)+\pi(x)^2q_E(v)=q_E(x).
\]
This verifies the isometry without cancelling $2$.

When $2$ is a unit, the present unit condition on $\widehat\rho$
also makes $\rho$ a unit. In both parity cases $v=2w/\rho$.
The inverse decomposition maps in (\ref{cbi:eq-split}) send
$x=y+cw$ to $(y,c)$, with $y\in V$. Applying $A$ gives $-y+cw$.
Thus the fixed vectors are exactly $cw$, since $2y=0$ forces $y=0$.
This proves the vector assertion and its coefficient inverse.

To determine the projective equalizer, locally represent a line
in a free module by a unimodular
column $x$. It is fixed by an invertible linear map $A$ exactly when
$x\wedge Ax=0$: on a chart where $x_j$ is a unit, the wedge equations
give $Ax=\epsilon x$ with
$\epsilon=(Ax)_j/x_j$. The column $Ax$ is unimodular, so $\epsilon$
is a unit, and the two columns generate the same line. Conversely
equality of their lines gives that equation and hence all minors.
These local scalar comparisons agree on overlapping charts, proving
the fixed-scheme equations functorially on all test schemes.
For $A=(-I,+I)$, with coordinates $(Y_0,\ldots,Y_n,t)$, those
minors generate $(2tY_0,\ldots,2tY_n)$, hence $(tY_0,\ldots,tY_n)$.
On $D_+(t)$ they force every $Y_i=0$, giving the section
$\mathbf P(Rw)$. On $D_+(Y_i)$ they force $t=0$, giving the
corresponding chart of $\mathbf P(V)$. The overlaps between these
two sorts of charts are empty because both $t$ and some $Y_i$
would be units while their product is zero. The coordinate inclusions
of the two pieces and the respective chart restrictions are inverse
scheme maps. This proves (\ref{apf:eq-fixed-two-pieces}).

In characteristic two and odd $n$, the numerator $2w$ is zero and
$\rho$ is a unit, so $v=0$ and $A=-I=I$. The equalizer is therefore
the whole scheme and the vector fixed module is all of $E$.
In characteristic two and even $n$, $\rho=0$ and
$v=w/\widehat\rho$. This vector is unimodular because its
$a_n$-coefficient is $\widehat\rho^{-1}$. The equality
$(A-I)x=\pi(x)v$ therefore vanishes exactly when $\pi(x)=0$:
applying the $a_n$-coordinate and multiplying by $\widehat\rho$
gives this implication, and the converse is immediate. The fixed
module is $V$ with its actual inclusion.

The asserted basis is also explicit. Its coordinate map and inverse are
\begin{align*}
 (Z_0,Z_1,\ldots,Z_n,r)
   &\longmapsto Z_0v+\sum_{j=1}^nZ_ja_{j-1}+rs,\\
 x_{-1}s+\sum_{j=0}^nx_ja_j
   &\longmapsto
 \left(\widehat\rho x_n,
       (x_{j-1}-x_nw_{j-1})_{j=1}^n,x_{-1}\right).
\end{align*}
Here $w_{-1}=\rho=0$, so no $s$-coordinate is changed by the first
basis vector. Substituting either expression into the other returns
every coordinate, proving both inverse identities. In this basis
$A$ sends
\[
 (Z_0,Z_1,\ldots,Z_n,r)\longmapsto
                 (Z_0+r,Z_1,\ldots,Z_n,r).
\]
The wedge minors involving the first coordinate are precisely
$rZ_j$ and $r^2$, up to signs; every other minor is zero.
The fixed-scheme argument already proved therefore gives
(\ref{apf:eq-fixed-thickening}) with all multiplicities retained.
Over a field, the radical of this homogeneous ideal is $(r)$:
it contains $r^2$, and the quotient by $(r)$ is a polynomial domain.
This proves the reduced-scheme comparison. Over
$R=\mathbb F_2[\epsilon]/(\epsilon^2)$ the unimodular column
\[
 (Z_0,Z_1,\ldots,Z_n,r)=(1,0,\ldots,0,\epsilon)
\]
is fixed projectively, since its image under $A$ is
$(1+\epsilon)$ times itself and $(1+\epsilon)^{-1}=1+\epsilon$.
It does not factor through the closed subscheme $r=0$, because the
image of $r$ on its $Z_0=1$ chart is the nonzero element $\epsilon$.
This is the exact additional infinitesimal point, and it also covers
$n=0$, when the equation is just $r^2=0$.

For the binary plane, the maps
\[
 R^2\longrightarrow D,\quad(\lambda,\mu)\longmapsto\lambda s+\mu w,
 \qquad
 D\longrightarrow R^2,\quad x\longmapsto(x_{-1}-\rho x_n,x_n)
\]
are inverse. More generally
\[
 (\lambda,\mu,(z_j)_{j<n})\longmapsto
       \lambda s+\mu w+\sum_{j<n}z_ja_j
\]
is a basis map onto $E$, with inverse
\[
 x\longmapsto
 \bigl(x_{-1}-\rho x_n,x_n,(x_j-w_jx_n)_{j<n}\bigr).
\]
Thus $D$ is a direct summand without any unit condition on $\rho$.
The quadratic law and polar identity give
\[
 q_E(\lambda s+\mu w)
   =\lambda^2q_E(s)+\lambda\mu B_{q_E}(s,w)+\mu^2q_E(w),
\]
which is exactly (\ref{apf:eq-binary-restriction}).

When $n$ is even this polynomial is
$-\sigma\mu(\lambda+\widehat\rho\mu)$.
Use the invertible coordinate substitution
\[
 (u,v)=(\mu,\lambda+\widehat\rho\mu),
 \qquad (\lambda,\mu)=(v-\widehat\rho u,u).
\]
The determinant of the change is a unit, and the equations are inverse
over every ring. If $\sigma$ is a unit, the zero scheme is exactly
$uv=0$. On $D_+(v)$ its chart has equation $u/v=0$, and on
$D_+(u)$ its chart has equation $v/u=0$. These charts are disjoint
and each is $\operatorname{Spec}R$; their inverses give the two
sections (\ref{apf:eq-even-sections}) in the original coordinates.
This proof never divides by $\widehat\rho$.
An explicit single-chart inverse for the disjoint union is also useful.
On $uv=0$, the coordinate $u+v$ is invertible on both of the charts
just used. Thus the whole zero scheme is in $D_+(u+v)$, with
$e=u/(u+v)$ and algebra $R[e]/(e^2-e)$. The two algebra maps are
\[
 R[e]/(e^2-e)\longrightarrow R\times R,\quad e\longmapsto(0,1),
 \qquad (a,b)\longmapsto a(1-e)+be.
\]
Their composites fix $e$, and respectively each pair $(a,b)$.
This describes the inverse also over test rings with nontrivial
idempotents: their two components give precisely the two section maps.
On $D(\widehat\rho)$, the vector of the second section is
$w-\widehat\rho s=\widehat\rho(v-s)$, so multiplication by the unit
$\widehat\rho$, with inverse $\widehat\rho^{-1}$, identifies its
line exactly with $A(Rs)$.

When $n$ is odd the polynomial is
$-\widehat\sigma\mu(2\lambda+\rho\mu)$.
For $2$ and $\widehat\sigma$ units, the inverse substitution is
\[
 (u,v)=(\mu,2\lambda+\rho\mu),
 \qquad(\lambda,\mu)=((v-\rho u)/2,u).
\]
The same two charts of $uv=0$ give
(\ref{apf:eq-odd-sections}). On $D(\rho)$ the second vector is
$w-(\rho/2)s=(\rho/2)(v-s)$, with the displayed unit and its inverse.
In characteristic two the odd polynomial is instead
$-\widehat\sigma\rho\mu^2$. If this coefficient is a unit, the
zero scheme is defined by $\mu^2=0$. Its $D_+(\mu)$ chart is empty;
its $D_+(\lambda)$ chart has coordinate $z=\mu/\lambda$ and ring
$R[z]/(z^2)$. The inverse projective map is $z\mapsto[1:z]$.
These maps give the doubled section as a scheme over $R$, including
nilpotent test rings. The inclusion of its reduced section when the
base is a field is induced by the quotient $z\mapsto0$.

The displayed substitutions are inverse over each stated
localization. All the defining homogeneous equations, chart
ratios and inverses specialize under arbitrary base change.
They agree on overlaps by the same basis transformations, so
the local maps glue.
\end{proof}

\subsection{The fixed scheme across characteristic two}
\label{apf:sec-mixed}

Let \(2\) now be arbitrary in \(R\), keeping \(\widehat\rho\)
invertible. Write \(R[2]\) for the ideal annihilated by two.
The two parities give different families even before passing to
a residue field.

\begin{proposition}[The relative projective equalizer]\label{apf:prop-mixed}
For even \(n\), use the basis \((v,a_0,\ldots,a_{n-1},s)\)
of Theorem~\ref{apf:thm-antipodal-schemes}, now with
\(\pi(v)=2\). Put \(L=2Z_0+r\). The projective fixed scheme
has ideal
\begin{equation}\label{apf:eq-even-mixed}
          L(Z_1,\ldots,Z_n,r).
\end{equation}
It is flat over \(R\), and its fibers have the Hilbert polynomial
of a hyperplane plus one point. The fixed module is
\(Rv\oplus\bigoplus_{j=0}^{n-1}R[2]a_j\).

For odd \(n\) use \(x=y+tw\), \(y\in V\), with coordinates \(Y_i\)
on \(V\). The ideal is \((2tY_0,\ldots,2tY_n)\) and the
fixed module is \(Rw\oplus V[2]\).
\end{proposition}
\begin{proof}\label{apf:proof-mixed}
For even \(n\) the last root coefficient of \(v\) is still
\(\widehat\rho^{-1}\). In the inverse basis map the last
coordinate now reads \(r=x_{-1}-2Z_0\).
The vector \(Ax-x\) has components \(r,-2Z_1,\ldots,-2Z_n,-2r\).
The projective minors are the coordinates of \(Lx\wedge v\).
This gives both equations.

In \(S=R[Z_0,\ldots,Z_n,r]\) put \(I=(Z_1,\ldots,Z_n,r)\).
Multiplication by \(L\) gives the graded exact sequence
\[
  0\longrightarrow (S/I)(-1)
   \xrightarrow{\ L\ } S/(LI)\longrightarrow S/(L)
   \longrightarrow0.
\]
Indeed \(L\) is monic in \(r\), so cancellation is valid after
every base change. The two outside terms are free over \(R\)
in each degree, hence so is the middle one. Localizing and
taking degree zero proves flatness. The extra summand in the
Hilbert function has size one from degree one on. On the chart
\(Z_0=1\) the extra ideal is generated by \(L\), with
\(L^2=2L\) since \(rL=0\). This exhibits the square-zero
contribution at two. For odd \(n\), \(\rho\) is a unit.
The action on \(V\oplus Rw\) sends \((y,t)\) to \((-y,t)\),
giving exactly the asserted module and minors.
\end{proof}

For example, with all edges one and \(n=1\) over
\(\mathbb Z_{(2)}\), we have \(\rho=3\). On the chart \(t=1\)
each \(Y_i\) is killed by two and survives modulo two.
The projective equalizer here is not flat. In either parity the
equations of the fixed scheme commute with base change. Taking
the module of fixed vectors need not do so, as the \(2\)-torsion
in the formulas shows.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \node at (0,1.56) {\(2\) invertible};
 \node at (5.35,1.56) {Characteristic two};
 \foreach \x in {0,5.35}{
  \draw[thin,gray] (\x-1.6,.02) rectangle (\x+1.6,1.24);
  \draw[thin,gray] (\x-1.6,-1.69) rectangle (\x+1.6,-.47);
  \draw[very thick,blue!60!black] (\x-1.52,.38)--(\x+1.52,.38);
 }
 \foreach \y in {.93,-.78}{
  \fill[red!65!black] (0,\y) circle(2.2pt);
  \draw[->] (1.92,\y-.22)--(3.43,\y-.22);
 }
 \draw[very thick,blue!60!black] (-1.52,-1.32)--(1.52,-1.32);
 \draw[red!65!black,thick] (5.35,.38) circle(4.5pt);
 \fill[red!65!black] (5.35,.38) circle(1.6pt);
 \node at (5.35,.93) {\(L^2=0\) at \([v]\)};
 \fill[blue!12] (3.77,-1.67) rectangle (6.93,-.49);
 \node at (5.35,-1.08) {All of \(\mathbf P(E)\)};
 \node[left] at (-1.78,.6) {Even \(n\)};
 \node[left] at (-1.78,-1.08) {Odd \(n\)};
\end{tikzpicture}
\caption{Fixed schemes of the antipode on \(D(\widehat\rho)\)
for \(n\ge1\), schematically. Each segment denotes the entire
hyperplane \(\mathbf P(V)\). In even parity the extra length
is supported at the point where the section meets the hyperplane.
In odd parity the special fiber fills the ambient space.
The equations are those of Proposition~\ref{apf:prop-mixed}.}
\label{apf:fig-two}
\end{figure}

\subsection{Orthogonality on the line of starts}
\label{apf:sec-strict}

On the line \(\mathbf P(Rs+Rw)\) there are two degree-two
equations to keep apart. The divisor in
\eqref{std:eq-divisor} removes inadmissible starts. The
restriction \eqref{apf:eq-binary-restriction} selects isotropic
ones. A commuting map that is the identity on \(V\) is determined
by where it takes \(s\). In fact testing isotropy at this one
point decides whether it preserves the entire quadric.

Put \(\theta=\widehat\sigma\widehat\rho=-q_E(w)\), so
\(\rho\sigma=2\theta\). Write \(H\subset U_\rho\) for the group
of parameters \(t\) for which \(u_t=I+tw\pi\) preserves \(q_E\).
We call a section \emph{strict} here if it is different from the
identity in every geometric fiber. Since the last coordinate of
\(u_t(s)-s\) is \(t\), this means exactly \(t\in R^\times\).
For \(n\ge1\) the same test applies to the projective action,
since \(u_t\) restricts to the identity on \(V\).

\begin{theorem}[The isometric subgroup and its strict sections]
\label{apf:thm-strict}
In the coordinates of \eqref{ucr:eq-law},
\begin{equation}\label{apf:eq-subgroup}
   H=\operatorname{Spec}
   R[t,(1+\rho t)^{-1}]/\big(t(\sigma+\theta t)\big).
\end{equation}
The full linear isometric centralizer is \(\mu_2\times H\).
For \(n\ge1\) the projective centralizer preserving \(Z(q_E)\)
is \(H\). The entire group \(U_\rho\) preserves the form precisely
when \(\sigma=\theta=0\).

There is a strict section locally for the fppf topology if and
only if
\begin{equation}\label{apf:eq-strict}
                     (\sigma)=(\theta)
\end{equation}
as ideals. When this holds there are already strict sections
étale locally. For Zariski-local existence one must in addition
exclude points \(p\) satisfying all three conditions below.
\[
 \sigma=\theta=0\ \text{in }R_p,\qquad
 k(p)=\mathbb F_2,\qquad \rho(p)\ne0.
\]
On \(D(\sigma\theta)\) the unique strict section has
\(t=-\sigma/\theta\) and \(u_t=-A\).
\end{theorem}
\begin{proof}\leavevmode\phantomsection\label{apf:proof-strict}
By \eqref{cbi:eq-fixed-norm},
\[
 q_E(u_t x)-q_E(x)
   =-t(\sigma+\theta t)\pi(x)^2 .
\]
This is Grothendieck's equation on scans~23 and~40
\citep[scans~23--25 and~40--43]{GrothCote72}.
Since \(s\) lies on the quadric and \(\pi(s)=1\), even
preservation of the projective zero scheme forces the coefficient
to vanish, over every test algebra. Conversely its vanishing gives
an isometry. The projective statement follows from
Theorem~\ref{ucr:thm-centralizer}. In the linear centralizer
\(c u_t\), testing \(a_0\) gives \(c^2=1\), which yields the
product. Finally \(R[t]\) injects into the localization at
\(1+\rho t\), by the least nonzero coefficient test.
Thus the universal element preserves \(q_E\) exactly when
both coefficients vanish.

For a strict section we can divide out \(t\). We need a unit \(t\) with
\(\sigma=-t\theta\) and \(1+\rho t\) invertible.
The ideal equality follows even if a solution exists only
faithfully flat locally, since the two inclusions of ideals
descend by faithful flatness.

Conversely, work in a local ring. When \(\sigma\ne0\),
write \(\sigma=a\theta\), \(\theta=b\sigma\).
Then \((1-ab)\sigma=0\), so \(ab\) and hence \(a\) are units.
Take \(t=-a\). As
\[
        \theta(1+\rho t)=\theta-\rho\sigma=-\theta
\]
and \(\theta\ne0\), the multiplier is a unit. Indeed, if it
were in the maximal ideal then adding one would give a unit
annihilating \(\theta\). This local solution spreads to a
Zariski neighborhood by clearing the finitely many denominators.

If \(\sigma=\theta=0\) in the local ring, both vanish on
a neighborhood. In the residue field one has to avoid \(0\)
and, if \(\rho\) is a unit, \(-1/\rho\). Any remaining value
lifts to a solution nearby. The only exception is exactly the
one stated. There, after shrinking so that \(3\) and \(\rho\)
are units, adjoin \(z\) satisfying \(z^2+z+1=0\). This is
finite free of rank two and étale since \((2z+1)^2=-3\).
Now \(t=z/\rho\) works because \(z(1+z)=-1\).
This also proves fppf sufficiency.

When both coefficients are units, division gives the unique
strict solution. Its parameter is \(-1/\widehat\rho\) for
even \(n\), and \(-2/\rho\) for odd \(n\). The linear map
\(u_t\) is therefore \(-A\) in \eqref{apf:eq-antipode}, with
the same projective action as \(A\).
\end{proof}

The local question in part~2(d) on scan~43 assumes
\(\theta=0\). Under that hypothesis \eqref{apf:eq-strict}
reduces to \(\sigma=0\), with exactly the residue-field
qualification above for Zariski neighborhoods. The uniqueness
hypothesis in part~1, \(\sigma\widehat\rho\) invertible,
defines the same open as \(D(\sigma\theta)\). In odd parity
it includes the factor two. Fixing the hyperplane at infinity
pointwise already preserves \(Z(q_V)\). It is preservation of
the ambient quadric that imposes \eqref{apf:eq-subgroup}.

\begin{corollary}[The binary divisor and the group]\label{apf:cor-divisor}
Let \(Y\) be the zero scheme of \(q_E\) on the projective
line with coordinates \([\lambda:\mu]\) in the basis \(s,w\).
The largest base open on which \(Y\) is finite locally free
of rank two is \(D(\sigma)\cup D(\theta)\).
On this open it has algebra
\begin{equation}\label{apf:eq-section-algebra}
                  R[u]/\big(u(u+\sigma)\big)
\end{equation}
with coefficients restricted to the open. The largest such
open for \(H\) is \(D(\theta)\). There the orbit map
\(t\mapsto[1:t]\) identifies \(H\) with all of \(Y\), and
\[
 H\simeq
 \begin{cases}
  (\mathbb Z/2\mathbb Z)_R & n\text{ even},\\
  \mu_2 & n\text{ odd}.
 \end{cases}
\]
\end{corollary}
\begin{proof}\label{apf:proof-divisor}
The equation of \(Y\) is \(\mu(\sigma\lambda+\theta\mu)=0\).
On \(D(\sigma)\) the two factors are independent linear
coordinates. The sections are \([1:0]\) and
\([-\theta:\sigma]\). Set \(u=0\) on the first and
\(u=-\sigma\) on the second. The roots are separated by a unit,
so this gives \eqref{apf:eq-section-algebra} there.

On \(D(\theta)\) the whole scheme is in \(\lambda\ne0\).
Put \(t=\mu/\lambda\) and \(u=\theta t\), with inverse
\(t=u/\theta\). The assignments agree on the overlap.
The relation \(t(\sigma+\theta t)=0\) implies
\[
  (1+\rho t)^2-1
     =(\rho^2/\theta)t(\sigma+\theta t)=0.
\]
Thus every point is an admissible start, giving the asserted
orbit isomorphism by \eqref{apf:eq-subgroup}.
In even parity \(\sigma\) is a unit and the two distinct
sections are the identity and the involution \(-A\).
In odd parity \(\rho\) is a unit, so
\(v=1+\rho t\), \(t=(v-1)/\rho\) identify the equation
with \(v^2=1\) and the law with multiplication.
When both \(\sigma,\theta\) vanish in a fiber, the whole line
occurs and \(H\) is the whole one-dimensional group.
When only \(\theta\) vanishes, \(H\) consists of the identity.
This proves maximality in each case.
\end{proof}

For odd \(n\) in characteristic two on \(D(\theta)\),
the doubled section is tangent at \([s]\). Indeed
\(B_{q_E}(s,-)=-x_0\), so \([s]\) is smooth even without
a global smoothness assumption. The line lies in its tangent
hyperplane since \(B_{q_E}(s,w)=-\sigma=0\), and the quadratic
coefficient \(-\theta\) gives contact of order exactly two.
In particular the two group schemes in the corollary can be
distinguished in the same characteristic. Over \(\mathbb F_2\)
take \(n=2,\ (\beta_0,\beta_1)=(0,1)\). Then
\(\widehat\rho=\sigma=1,\ \rho=0\), and the equation in the
additive group is \(t(1+t)=0\). For \(n=1,\ \beta_0=1\),
the group is the infinitesimal \(\mu_2\) of
Proposition~\ref{qci:prop-intersection}.

\begin{example}[Three specializations of the four-variable chain]\label{apf:ex-two-primes}
In Example~\ref{rf:ex-two-primes}, \(n=3\) and
\[
 \rho=5,\qquad\sigma=4,\qquad\theta=10,\qquad
 t(4+10t)=0 .
\]
Over \(\mathbb F_5\) only the identity remains. The other
point of \(Y\) is \([0:1]\), outside the chart of starts.
Over \(\mathbb F_2\) every start is isotropic and \(H=\mathbf G_m\).
There is a strict section over \(\mathbb F_4\), and none over
\(\mathbb F_2\). Over \(\mathbb Z/4\) the two ideals in
\eqref{apf:eq-strict} are \(0\) and \((2)\). Even faithfully
flat locally no strict section exists, although the geometric
fiber has many. The affine center still exists over
\(\mathbb Z/4\) since five is a unit.
\end{example}
\subsection{Source readings and comparisons}
\subsubsection*{The ambient sign and the parity-sensitive smoothness test}
\label{pqs:sf-smoothness}
The source is cote~72, scans~46, 51--53 and~75, with scans~73 and~108 for their adjacent localization and norm context
\cite{GrothCote72}.
The actual polar matrix on~46 expands at its boundary with a minus
sign. For that same coefficient convention its determinant is
$-W\sigma$, whereas the ambient expression on~53 is printed with
$+W\sigma$. The matrix in the example following
Theorem~\ref{pqs:thm-smoothness} has determinant $-2$ over
$\mathbb Z$, giving an exact witness. The two displayed coefficients
are related by the line automorphism $d\mapsto-d$, whose inverse is
itself. We keep the polar-determinant definition and that comparison, without changing the coefficient sign.
The determinant theorem is used through its exact boundary specialization.

The source already introduces parity halves and, on~53, relates the
smoothness criteria to the corresponding half-continuants. We retain
that construction. The new proof gives the full radical map in odd
rank in characteristic two and the exact equation relating its
quadratic value to the integral half-discriminant. This explains
through explicit maps why a smooth projective quadric there can have
a singular polar matrix. The example over $\mathbb F_2$ has radical
value one and half-discriminant $-1$.

Physical~75's shortened criterion for the infinity form must be read
with the preceding localization $\rho\in R^\times$ on~73. On that
open, $\widehat\rho$ is already a unit: for even $n$,
$\rho=2\widehat\rho$ forces both factors to be units, and for odd
$n$ they coincide. Thus the criterion there reduces to invertibility
of the $\beta_i$ exactly as stated. We do not turn that contextual
abbreviation into a new source error. The signs in the source's intermediate norm calculation are overwritten, while physical~108 gives the complete positive projected-norm calculation used in the text.

The relative step uses the Stacks Project's standard smooth
lemma and the smooth-fiber criterion for flat morphisms locally
of finite presentation \citep[Tags~00T7 and~01V8]{StacksSmoothBoundaryC7}.
For the field criterion and the two normalizations of the
half-discriminant see Conrad \citep[\S1, p.~1]{ConradOrthogonalNotesC5},
Dolgachev and Duncan \citep[pp.~103--104]{DolgachevDuncan2018}
and Voight \citep[(6.3.4), p.~86]{pqsVoight}.
\subsubsection*{The antipode, its fixed scheme, and the double section}
\label{apf:sf-antipode}
The source is cote~72, scans~43 and~53--55 \cite{GrothCote72}.
The parity-dependent definition of $o'$ is retained as the vector $v$
in \eqref{apf:eq-antipode}. The working margin on~54 already recognizes
that the antipode is identity in the odd case in characteristic two.
The later sentence calling the characteristic-two fixed locus the
infinity hyperplane is broader than that qualified calculation.
Theorem~\ref{apf:thm-antipodal-schemes} gives both parity cases with
the exact operator, its inverse and all fixed-scheme equations.

For even $n$ in characteristic two, the full projective equalizer has
ideal $(rZ_1,\ldots,rZ_n,r^2)$. The inclusion of the infinity hyperplane
is the quotient by $r$, and over a field its reduction is that
hyperplane. The displayed dual-number point and its scalar
$1+\epsilon$ prove precisely the additional fixed-scheme structure.
For odd $n$ on the stated unit locus the operator is the identity,
so the equalizer is all of the projective space. Thus no reduced-point
reading is substituted for the full scheme assertion.

The binary restriction on~54 gives two independent linear factors in
the even case. Their inverse coordinate substitution proves the two
sections disjoint without assuming $\widehat\rho$ invertible.
Physical~55 treats the odd characteristic-two square as the tangent
double case; that valid stage is preserved by the exact chart
$R[z]/(z^2)$. On~55 the expression reads $o'-s_0$, which is already the value $A(s)$ here. 

Physical~43's successive unit and fiber-nonidentity qualifications
are discussed on p.~\pageref{qci:sf-quadratic-intersection}. Proposition~\ref{apf:prop-mixed} follows the two fixed
pieces through characteristic two. Corollary~\ref{apf:cor-divisor}
identifies the locus where the entire binary section is the
orbit of the isometric subgroup.

\section{Dual bases, polar maps and dual vertices}
\label{pdm:sec-dual-polar-maps}

The last facet of a marked simplex has an equation which vanishes
on its first \(n+1\) vertices. Can we recover the pole of that
facet? Grothendieck gives an integral multiple of the inverse polar
map \citep[scans~57--59, 61, 63, 65, 67 and 69]{GrothCote72}. His formula survives even
when the inverse disappears. We shall distinguish the loci where
it gives a pole, a projective point, or the zero vector, and find
the least denominator over the universal coefficient ring
\(U=\mathbb Z[\beta_0,\ldots,\beta_{n-1}]\).
The polynomial identities over \(U\) specialize to every base.

Fix \(n\geq1\), put \(m=n+2\), and let \(R\) be a commutative ring.
We use the ordered bases
\[
 E=(a_{-1},a_0,\ldots,a_n),\qquad
 F=(b_0,b_1,\ldots,b_{n+1}).
\]
Matrix positions in either basis run from \(0\) to \(n+1\).
Let \(P\) have diagonal entries \(1\), entries \(-2\) immediately
below the diagonal, entries \(\beta_r\) in position \((r+2,r)\),
and all other entries zero. We define
\[
 \langle x,y\rangle=x^tPy,\qquad
 j_F:F\longrightarrow E^\vee,\quad y\longmapsto\langle -,y\rangle,
 \qquad
 j_E:E\longrightarrow F^\vee,\quad x\longmapsto\langle x,-\rangle .
\]
Thus the matrices of \(j_F,j_E\) are \(P,P^t\), respectively.
For \(0\leq i,j\leq n\), set
\[
 q_i=\prod_{k=0}^{i-1}\beta_k,\qquad
 r_j=\prod_{k=j}^{n-1}\beta_k,\qquad
 b=\prod_{k=0}^{n-1}\beta_k.
\]
Empty products are \(1\). Our quadratic polynomials are
\begin{align}
 Q_E(x)&=\sum_{i=0}^nq_ix_i^2-x_{-1}x_0
                    -\sum_{i=0}^{n-1}q_{i+1}x_ix_{i+1},
                    \label{pdm:eq-forms-e}\\
 Q_F(y)&=\sum_{j=0}^nr_jy_j^2-\sum_{j=0}^nr_jy_jy_{j+1}.
                    \label{pdm:eq-forms-f}
\end{align}
We write \(G:E\to E^\vee\) and \(G':F\to F^\vee\) for the
polar maps, so that \(G(x)(z)=Q_E(x+z)-Q_E(x)-Q_E(z)\).
The matrices \(G,G'\) are symmetric. We define
\[
 \Psi=j_F^{-1}G:E\longrightarrow F,\qquad
 \Psi'=j_E^{-1}G':F\longrightarrow E.
\]
Their matrices are \(P^{-1}G\) and \(P^{-t}G'\).
The inverses of \(j_E,j_F\) are established in the next proof.

\subsection{Integral dual bases and their changes of coordinates}

We use the continuants \(L_0=1,L_1=2\) of
Theorem~\ref{awc:thm-weighted-continuants}. Their right endpoint
recursion is
\[
 L_r(\beta_s,\ldots,\beta_{s+r-2})
 =2L_{r-1}(\beta_s,\ldots,\beta_{s+r-3})
  -\beta_{s+r-2}L_{r-2}(\beta_s,\ldots,\beta_{s+r-4}).
\]
The empty list in \(L_1\) is understood literally.

\begin{theorem}[Integral dual bases and the two polar maps]
\label{pdm:thm-dual-bases}
The pairing is perfect, with inverse matrix
\[
 (P^{-1})_{rs}=
 \begin{cases}
  0&r<s,\\
  1&r=s,\\
  L_{r-s}(\beta_s,\ldots,\beta_{r-2})&r>s.
 \end{cases}
\]
In particular \(j_F,j_E\) are isomorphisms over every \(R\).
For changes of basis \(x=Sx_{\mathrm{new}}\) and
\(y=Ty_{\mathrm{new}}\), with \(S,T\) invertible, the matrices are
\[
 \begin{aligned}
 P_{\mathrm{new}}&=S^tPT,&
 G_{\mathrm{new}}&=S^tGS,&
 G'_{\mathrm{new}}&=T^tG'T,\\
 \Psi_{\mathrm{new}}&=T^{-1}\Psi S,&
 \Psi'_{\mathrm{new}}&=S^{-1}\Psi'T .
 \end{aligned}
\]
The polar symmetries, with the displayed domains, are
\[
 \Psi^\vee j_E=j_F\Psi:E\longrightarrow E^\vee,\qquad
 (\Psi')^\vee j_F=j_E\Psi':F\longrightarrow F^\vee .
\]
All these formulas commute with arbitrary scalar extension.
Let \(H_{n+1}\) have diagonal \(-2\), superdiagonal \(1\), and
subdiagonal \(\beta_0,\ldots,\beta_{n-1}\). Put
\(\rho=L_{n+1}(\beta_0,\ldots,\beta_{n-1})\).
Then
\[
 H_{n+1}=-T_{n+1}(\beta_0,\ldots,\beta_{n-1})^t,\qquad
 \det H_{n+1}=(-1)^{n+1}\rho ,
\]
where \(T\) is the tridiagonal matrix of
Theorem~\ref{awc:thm-weighted-continuants}, with diagonal \(2\),
subdiagonal \(-1\), and superdiagonal \(-\beta_i\).
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{pdm:proof-dual-bases}
Write \(P=I+N\). The matrix \(N\) is strictly lower triangular,
so \(N^m=0\). The finite sum
\[
 D=\sum_{k=0}^{m-1}(-N)^k
\]
satisfies
\((I+N)D=D(I+N)=I-(-N)^m=I\).
This proves both inverse identities over \(R\).
For its \(s\)-th column, the equation \(PD e_s=e_s\) gives
\[
 D_{ss}=1,\quad D_{s+1,s}=2,\quad
 D_{r,s}=2D_{r-1,s}-\beta_{r-2}D_{r-2,s}\quad(r\geq s+2).
\]
All entries above row \(s\) vanish by triangular recursion.
The displayed initial values and the continuant recursion identify
every entry with the formula in the statement. In particular every
coefficient lies in the polynomial coefficient ring. Transposing
the two inverse identities gives the inverse of \(P^t\).

Substitution \(x=Sx_{\mathrm{new}},y=Ty_{\mathrm{new}}\) into
\(x^tPy\) gives \(S^tPT\). The same substitution in each polar
bilinear form gives \(S^tGS\) and \(T^tG'T\).
The inverse of \(S^tPT\) is \(T^{-1}P^{-1}S^{-t}\), since both
products cancel the adjacent inverse pairs. Consequently
\[
 (S^tPT)^{-1}(S^tGS)=T^{-1}P^{-1}GS.
\]
The primed identity follows by the same multiplication with
\((S^tPT)^{-t}=S^{-1}P^{-t}T^{-t}\). These calculations prove the
two claimed conjugation formulas with their independent changes
of source and target basis.

Since \(P\Psi=G=G^t\), transposition gives
\(\Psi^tP^t=P\Psi\). The left hand side represents
\(\Psi^\vee j_E\) and the right hand side represents \(j_F\Psi\).
Likewise \(P^t\Psi'=G'=(G')^t\) gives
\((\Psi')^tP=P^t\Psi'\). This proves the second typed equality.
Every formula is obtained by polynomial operations and inversion
of matrices already supplied with two-sided inverses, and thus
commutes with base change.

Finally the entrywise equality \(H=-T^t\) follows on the three
nonzero diagonals. The transpose map preserves the determinant,
and multiplication by \(-I_{n+1}\) multiplies it by
\((-1)^{n+1}\). The inverse operations are transpose and
multiplication by \(-I_{n+1}\) again. The continuant determinant
formula therefore gives the stated signed equality.
\end{proof}

\subsection{The four boundary continuants}

We put
\[
 \begin{aligned}
 \rho&=L_{n+1}(\beta_0,\ldots,\beta_{n-1}),&
 \sigma&=L_n(\beta_1,\ldots,\beta_{n-1}),\\
 \sigma'&=L_n(\beta_0,\ldots,\beta_{n-2}),&
 \gamma&=L_{n-1}(\beta_1,\ldots,\beta_{n-2}).
 \end{aligned}
\]
The prime here selects the opposite end of the chain.
Integral halves will carry hats. At \(n=1\) these conventions give
\(\rho=4-\beta_0,\ \sigma=\sigma'=2,\ \gamma=1\).

\begin{theorem}[Boundary condensation with the full transfer matrix]
\label{pdm:thm-condensation}
Define
\[
 A_i=\begin{pmatrix}2&-\beta_i\\1&0\end{pmatrix},
 \qquad M=\begin{pmatrix}2&1\\1&0\end{pmatrix}.
\]
We have the integral matrix equality and its determinant identity
\[
 A_0A_1\cdots A_{n-1}M
   =\begin{pmatrix}\rho&\sigma'\\\sigma&\gamma\end{pmatrix},
 \qquad \sigma\sigma'=b+\gamma\rho .
\]
On \(D(b)\) this matrix is invertible, with inverse
\[
 M^{-1}A_{n-1}^{-1}\cdots A_0^{-1},\qquad
 M^{-1}=\begin{pmatrix}0&1\\1&-2\end{pmatrix},\qquad
 A_i^{-1}=\begin{pmatrix}0&1\\-\beta_i^{-1}&2\beta_i^{-1}\end{pmatrix}.
\]
These inverse products and the integral identity commute with
every base change.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{pdm:proof-condensation}
For one parameter, direct multiplication gives
\[
 A_0M=\begin{pmatrix}4-\beta_0&2\\2&1\end{pmatrix},
\]
which is the asserted formula. For a suffix list
\(\beta_1,\ldots,\beta_{n-1}\), induction gives the four continuants
of that list in the four matrix positions. Multiplication on the
left by \(A_0\) replaces its first row by twice that row minus
\(\beta_0\) times its second row, and replaces its second row by
its former first row. The first-end continuant recursion, proved
by reversal in Theorem~\ref{awc:thm-weighted-continuants}, identifies
the resulting first row with \((\rho,\sigma')\) and the resulting
second row with \((\sigma,\gamma)\). This proves the equality
entry by entry for all \(n\geq1\).

We have \(\det A_i=\beta_i\) and \(\det M=-1\).
The determinant of the product is therefore \(-b\).
The determinant of the right hand side is
\(\rho\gamma-\sigma'\sigma\). Their equality is precisely
\(\sigma\sigma'=b+\gamma\rho\).

This determinant is also the endpoint case of the
Desnanot--Jacobi identity. For the two triangular cross minors
and the sign see p.~\pageref{mf:par-endpoints}.

On \(D(b)\), each parameter has inverse
\[
 \beta_i^{-1}=b^{-1}\prod_{k\ne i}\beta_k.
\]
Multiplication of either proposed \(2\) by \(2\) inverse with
its original matrix, in either order, gives the identity.
Successive cancellation in the two complete products proves
the claimed inverse of \(A_0\cdots A_{n-1}M\).
All entries and cancellation equalities are defined over
\(\mathbb Z[\beta_0,\ldots,\beta_{n-1},b^{-1}]\), which proves
the base-change assertion on this open subscheme.
\end{proof}

\subsection{The rank-one terms and the inverse numerator}

Let \(e_r\) denote a coordinate column in the appropriate displayed
basis, and define
\[
 \begin{gathered}
 u=P^{-t}e_{n+1}\in E,\qquad u'=P^{-1}e_0\in F,\\
 h=P^{-1}e_1\in F,\qquad v=P^{-t}e_n\in E,\qquad
 \pi=e_0^t:E\to R,\quad \pi'=e_{n+1}^t:F\to R .
 \end{gathered}
\]
Thus \(\pi\) is the \(a_{-1}\) coefficient and \(\pi'\) is the
\(b_{n+1}\) coefficient. The dual basis formula gives
\begin{align}
 (u_0,u_1,u_{n+1})&=(\rho,\sigma,1),&
 (u'_0,u'_n,u'_{n+1})&=(1,\sigma',\rho),\label{pdm:eq-boundary-u}\\
 (h_0,h_n,h_{n+1})&=(0,\gamma,\sigma),&
 (v_0,v_1,v_{n+1})&=(\sigma',\gamma,0).\label{pdm:eq-boundary-hv}
\end{align}
At \(n=1\), the repeated positions in these lists agree.
We define the linear maps
\[
 \tau_i x=x+\langle x,b_i\rangle a_i,\qquad
 \tau'_i y=y+\langle a_i,y\rangle b_i
       \qquad(0\leq i\leq n).
\]

\begin{theorem}[Polar compositions and the exact inverse locus]
\label{pdm:thm-composition}
The maps \(\tau_i,\tau'_i\) are quadratic isometries and involutions.
Their common fixed modules are \(Ru,Ru'\); the inverse coefficient
maps are the last coefficient in \(E\) and the first coefficient
in \(F\), respectively. These equalities hold after every base change.
For \(0\leq i\leq n\),
\[
 \begin{aligned}
 \Psi a_i&=-q_i b_i,& \Psi a_{-1}&=-h,&
 \Psi u&=-\sigma u',\\
 \Psi'b_i&=-r_i a_i,& \Psi'b_{n+1}&=-v,&
 \Psi'u'&=-\sigma'u .
 \end{aligned}
\]
We have the functional and intertwining identities
\[
 \begin{gathered}
 \pi'\Psi=-\sigma\pi,\qquad \pi\Psi'=-\sigma'\pi',\\
 \Psi\tau_i=\tau'_i\Psi,\qquad
 \Psi'\tau'_i=\tau_i\Psi'.
 \end{gathered}
\]
The full compositions are
\[
 \Psi'\Psi=bI_E+\gamma u\pi,\qquad
 \Psi\Psi'=bI_F+\gamma u'\pi'.
\]
Define the integral map
\[
 \Theta=\sigma\Psi'+\gamma u\pi':F\longrightarrow E.
\]
Then
\[
 \Theta\Psi=b\sigma I_E,\qquad
 \Psi\Theta=b\sigma I_F,\qquad
 \Theta u'=-bu,\qquad \Theta\tau'_i=\tau_i\Theta.
\]
The isomorphism locus of \(\Psi\) is exactly \(D(b\sigma)\), with
two-sided inverse \((b\sigma)^{-1}\Theta\). The determinants are
\[
 \det\Psi=-\left(\prod_{k=0}^{n-1}\beta_k^{\,n-k}\right)\sigma,
 \qquad
 \det\Psi'=-\left(\prod_{k=0}^{n-1}\beta_k^{\,k+1}\right)\sigma'.
\]
The basis reversal
\[
 J:F(\beta_0,\ldots,\beta_{n-1})
     \longrightarrow E(\beta_{n-1},\ldots,\beta_0),\qquad
 b_j\longmapsto a_{n-j}
\]
is an isometry \(Q_F=Q_{E,\mathrm{rev}}\circ J\).
Its inverse sends \(a_i\) to \(b_{n-i}\).
All displayed identities commute with arbitrary scalar extension.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{pdm:proof-composition}
Polarizing the two quadratic polynomials gives, coefficient by
coefficient,
\[
 G a_i=-q_iP e_i,\qquad G a_{-1}=-e_1,\qquad
 G'b_i=-r_iP^t e_{i+1},\qquad G'b_{n+1}=-e_n .
\]
For example the three entries of \(G a_i\), when present, are
\(-q_i,2q_i,-q_{i+1}\), and \(q_{i+1}=\beta_iq_i\).
At \(a_{-1}\) the sole entry is \(-1\) in position \(1\).
The primed calculation uses \(r_{i-1}=\beta_{i-1}r_i\) and the
last adjacent coefficient \(-r_n=-1\).
Applying \(P^{-1}\) or \(P^{-t}\) proves all four basis formulas.

The self-pairings \(\langle a_i,b_i\rangle\) equal \(-2\), so
squaring \(1+a_i\langle -,b_i\rangle\) or
\(1+b_i\langle a_i,-\rangle\) gives the identity.
For any scalar \(t\), direct expansion gives
\[
 Q_E(x+ta_i)-Q_E(x)=tB_{Q_E}(a_i,x)+t^2q_i.
\]
The preceding polar calculation gives
\(B_{Q_E}(a_i,x)=-q_i\langle x,b_i\rangle\).
Taking \(t=\langle x,b_i\rangle\) makes the difference zero.
The same calculation with \(Q_F,r_i,\langle a_i,y\rangle\)
proves that every \(\tau'_i\) is an isometry.
Moreover
\[
 \langle a_i,\Psi x\rangle
 =a_i^tP\Psi x=a_i^tGx=-q_i\langle x,b_i\rangle .
\]
Expanding both sides of \(\Psi\tau_i=\tau'_i\Psi\) with this
identity proves that equality. The primed computation is
identical after replacing the polar identity by \(P^t\Psi'=G'\).

The vectors \(a_i\) are basis vectors, so \(\tau_i x=x\) for all
\(i\) is equivalent to the vanishing of the first \(n+1\)
coordinates of \(P^tx\). Therefore \(P^tx=ce_{n+1}\), or \(x=cu\).
The last coordinate of \(u\) is \(1\), which recovers \(c\).
For \(F\), the corresponding fixed equations say that coordinates
\(1,\ldots,n+1\) of \(Py\) vanish. Thus \(Py=ce_0\), \(y=cu'\),
and the first coordinate recovers \(c\). These arguments use
explicit inverse matrices, so remain valid over every \(R\)-algebra.

Intertwining now places \(\Psi u\) in \(Ru'\).
The first coordinate of \(\Psi x\), from its basis formulas, is
\(-x_0\): the coefficient of \(a_0\) is the only contributing
basis column. At \(u\), this coefficient is \(-\sigma\).
The first coefficient of \(u'\) is \(1\), so
\(\Psi u=-\sigma u'\).
The last coordinate of \(\Psi'y\) is \(-y_n\), and hence
\(\Psi'u'=-\sigma'u\). The same basis formulas at the opposite
end give \(\pi'\Psi=-\sigma\pi\) and
\(\pi\Psi'=-\sigma'\pi'\).

Since \(q_ir_i=b\), the endomorphism
\(K=\Psi'\Psi-bI_E\) vanishes on \(a_0,\ldots,a_n\).
Thus \(K=z\pi\), with \(z=K(a_{-1})\).
Both polar maps intertwine the reflections, and \(\pi\tau_i=\pi\).
Consequently \(K\tau_i=\tau_iK\) implies
\(z=\tau_i z\), on evaluation at \(a_{-1}\). The fixed-module
calculation gives \(z=\lambda u\).
The last coordinate extracts \(\lambda\). We compute
\[
 \Psi'\Psi a_{-1}
 =-\Psi'h
 =\sum_{j=0}^nh_jr_ja_j+h_{n+1}v .
\]
Its last coefficient is \(h_nr_n=\gamma\), since \(v_{n+1}=0\)
and \(r_n=1\). The last coefficient of \(ba_{-1}\) is zero.
Thus \(\lambda=\gamma\), proving the first composition.

For \(K'=\Psi\Psi'-bI_F\), all columns \(b_0,\ldots,b_n\)
vanish, so \(K'=z'\pi'\). It commutes with the primed reflections,
and \(\pi'\tau'_i=\pi'\); therefore \(z'=\lambda'u'\).
On \(b_{n+1}\) the image of the composite is \(-\Psi v\).
Its first coefficient is \(v_1=\gamma\), because \(h_0=0\)
and \(q_0=1\). Subtracting \(bb_{n+1}\) does not change it.
This proves \(\lambda'=\gamma\).

We may now multiply the integral map \(\Theta\) without any
localization:
\[
 \begin{aligned}
 \Theta\Psi
 &=\sigma(bI_E+\gamma u\pi)+\gamma u(-\sigma\pi)
   =b\sigma I_E,\\
 \Psi\Theta
 &=\sigma(bI_F+\gamma u'\pi')
       +\gamma(-\sigma u')\pi'
   =b\sigma I_F,\\
 \Theta u'
 &=-\sigma\sigma'u+\gamma\rho u=-bu .
 \end{aligned}
\]
The last step is precisely the condensation identity.
The terms \(\Psi'\), \(u\), and \(\pi'\) respectively intertwine,
are fixed, and are invariant under the appropriate reflections;
their defining sum proves \(\Theta\tau'_i=\tau_i\Theta\).

The full ambient determinant from
Theorem~\ref{awc:thm-weighted-continuants} is
\(\det G=-(\prod\beta_k^{n-k})\sigma\).
Since \(\det P=1\), it also equals \(\det\Psi\).
The map \(J\) in the statement matches square coefficients because
\[
 q^{\mathrm{rev}}_{n-j}
  =\prod_{k=j}^{n-1}\beta_k=r_j .
\]
It sends \(b_{n+1}\) to \(a_{-1}\), both of zero norm.
For each adjacent pair \(b_j,b_{j+1}\), the reversed adjacent
coefficient is \(-q^{\mathrm{rev}}_{n-j}=-r_j\).
These are all coefficients, so \(Q_F=Q_{E,\mathrm{rev}}\circ J\).
The stated basis inverse gives both identity composites.
Conjugating the polar matrix by this permutation and reversing
the parameters gives the primed determinant. The two determinant
signs of the permutation cancel.

A square matrix over a commutative ring is invertible exactly when
its determinant is a unit: one implication follows by taking
determinants of an inverse, and the other follows from the
two adjugate products. Every exponent \(n-k\) is positive.
The displayed determinant is a unit exactly when each \(\beta_k\)
and \(\sigma\) is a unit. A factor of a unit product is a unit,
with inverse equal to the other factors times the inverse product.
This is equivalent to \(b\sigma\) being a unit.
On the represented open \(D(b\sigma)\), the two products already
proved show that \((b\sigma)^{-1}\Theta\) is the inverse.
All proofs used identities in the universal coefficient ring,
or the specified localization, proving every base-change assertion.
\end{proof}

\subsection{The dual vertices and their zero schemes}

For \(0\leq i\leq n+1\), define
\[
 s'_i=\sum_{j=i}^{n+1}b_j,\qquad t_i=\Theta s'_i .
\]
The suffix basis has inverse formulas
\[
 b_i=s'_i-s'_{i+1}\quad(0\leq i\leq n),\qquad
 b_{n+1}=s'_{n+1}.
\]
For a continuant of length \(r\), let
\(\widehat L_r=L_r\) for even \(r\), and let
\(\widehat L_r=L_r/2\) for odd \(r\), where the latter is the
integral polynomial supplied by
Theorem~\ref{awc:thm-matching-parity}.
We use \(\widehat\rho,\widehat\sigma,\widehat{\sigma'},
\widehat\gamma\) with their respective lengths \(n+1,n,n,n-1\).
Their products satisfy
\[
 \rho\sigma=2\widehat\rho\,\widehat\sigma,\qquad
 \sigma'\gamma=2\widehat{\sigma'}\,\widehat\gamma,\qquad
 \sigma\gamma=2\widehat\sigma\,\widehat\gamma .
\]

\begin{theorem}[Integral dual vertices, norms, and each zero ideal]
\label{pdm:thm-dual-vertices}
The vertices are given by
\[
 t_{n+1}=\gamma u-\sigma v,\qquad
 t_i=t_{n+1}-\sigma\sum_{j=i}^n r_ja_j
                      \quad(0\leq i\leq n).
\]
They satisfy \(\tau_i t_{i+1}=t_i\). The first, next, and last
coordinates of \(t_{n+1}\) are \(-b,0,\gamma\), respectively.
Their quadratic norms, including in characteristic two, are
\[
 Q_E(u)=-\widehat\rho\,\widehat\sigma,\qquad
 Q_E(v)=-\widehat{\sigma'}\,\widehat\gamma,\qquad
 Q_E(t_i)=b\widehat\sigma\,\widehat\gamma .
\]
For each fixed \(i\), the ideal generated by all coefficients of
\(t_i\) is exactly \((\sigma,\gamma)\). The coefficient ideal of
the whole family has the same value. Thus each zero scheme is
\(V(\sigma,\gamma)\), with its full scheme structure after every
base change, and the equation
\(b=\sigma\sigma'-\gamma\rho\) induces the closed immersion
\[
 V(\sigma,\gamma)\longrightarrow V(b).
\]
For \(n=2\), the last vertex is exactly
\[
 t_3=-\beta_0\beta_1a_{-1}+\beta_1a_1+2a_2 .
\]
Under the mutually inverse coordinate-ring changes
\(\beta_i=\alpha_i+2\) and \(\alpha_i=\beta_i-2\), its
\(a_1\) coefficient is \(\alpha_1+2\).
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{pdm:proof-dual-vertices}
The suffix-basis formulas follow by subtracting two consecutive
sums; summing these differences gives the inverse composition.
On \(b_j\), \(j\leq n\), the functional \(\pi'\) vanishes and
\(\Theta b_j=-\sigma r_ja_j\). On \(b_{n+1}\), it is \(1\),
so \(\Theta b_{n+1}=\gamma u-\sigma v\). Applying \(\Theta\)
to the suffix sums proves the two vertex formulas.
The pairing \(\langle a_i,s'_{i+1}\rangle\) equals \(1\):
the sole nonzero entry in that suffix of row \(i+1\) of \(P\)
is its diagonal entry. Hence \(\tau'_i s'_{i+1}=s'_i\),
and the intertwining identity for \(\Theta\) proves
\(\tau_i t_{i+1}=t_i\). All vertex norms therefore agree.

The endpoint coordinates follow from
\eqref{pdm:eq-boundary-u}--\eqref{pdm:eq-boundary-hv}:
\[
 (t_{n+1})_0=\gamma\rho-\sigma\sigma'=-b,\quad
 (t_{n+1})_1=\gamma\sigma-\sigma\gamma=0,\quad
 (t_{n+1})_{n+1}=\gamma .
\]
Its coefficient on \(a_{n-1}\) is \(2\gamma-\sigma\), since
the last two entries of \(u\) are \(2,1\) and those of \(v\)
are \(1,0\). This formula also holds at \(n=1\).

We prove the norm identities first over
\(U=\mathbb Z[\beta_0,\ldots,\beta_{n-1}]\).
The already proved equation \(\Psi u=-\sigma u'\), together
with \(Pu'=e_0\), gives \(Gu=-\sigma e_0\). Therefore
\[
 2Q_E(u)=u^tGu=-\rho\sigma .
\]
The vector \(v\) has last coordinate zero, and its remaining
coordinates are the boundary vector for the truncated basis
\((a_{-1},\ldots,a_{n-1})\), with parameters
\((\beta_0,\ldots,\beta_{n-2})\).
This follows directly by applying the inverse-column formula
to \(P^{-t}e_n\). Its boundary continuants are \(\sigma'\)
and \(\gamma\). The same calculation in that truncated module
gives \(2Q_E(v)=-\sigma'\gamma\).
At the endpoint \(n=1\), the truncated vector is \((2,1)\)
and its quadratic polynomial is \(x_0^2-x_{-1}x_0\);
its norm is \(-1\), giving the same equality.
Furthermore
\[
 B_{Q_E}(u,v)=-\sigma\pi(v)=-\sigma\sigma' .
\]
Expanding \(Q_E(\gamma u-\sigma v)\) and doubling yields
\[
 \begin{aligned}
 2Q_E(t_{n+1})
 &=-\gamma^2\rho\sigma-\sigma^2\sigma'\gamma
                              +2\gamma\sigma^2\sigma'\\
 &=\sigma\gamma(\sigma\sigma'-\gamma\rho)
   =b\sigma\gamma .
 \end{aligned}
\]
For each adjacent pair of lengths exactly one length is odd.
The integral half-continuants therefore convert the three
right hand sides into twice the three asserted integral
polynomials. Multiplication by \(2\) is injective on \(U\):
each coefficient lies in \(\mathbb Z\), where \(2c=0\)
implies \(c=0\). Cancelling there proves the three polynomial
identities in \(U\). Evaluation along \(U\to R\) proves them
over every \(R\), including rings in which \(2=0\).
The isometry relations prove the norm formula for every \(t_i\).

Every coefficient of \(t_{n+1}=\gamma u-\sigma v\) lies in
\((\sigma,\gamma)\). Conversely its last coefficient is
\(\gamma\) and its preceding coefficient is \(2\gamma-\sigma\).
These generate \(\gamma\) and
\(\sigma=2\gamma-(2\gamma-\sigma)\); thus its coefficient ideal
is exactly \((\sigma,\gamma)\).
An invertible matrix preserves the ideal generated by a vector's
coordinates: each output coordinate is a linear combination of
the inputs, and the inverse matrix gives the reverse inclusion.
Each \(\tau_i\) is its own inverse, and the chain
\(t_i=\tau_i\cdots\tau_n t_{n+1}\) therefore proves the same
ideal equality for every \(i\). This also gives the ideal of
the entire family. The equality survives every homomorphism
of coefficient rings, so gives the claimed equality of zero
schemes as represented closed subschemes. The inclusion of
ideals \((b)\subseteq(\sigma,\gamma)\), proved by condensation,
gives the displayed quotient-ring map and closed immersion.
On \(D(b)\) it reads
\(1=b^{-1}(\sigma\sigma'-\gamma\rho)\), so these zero schemes
are empty there.

The low ranks provide direct checks on the scale
\citep[scan~69]{GrothCote72}. For \(n=1\) put \(a=\beta_0\).
The formula \(u-2v\) gives \(t_2=(-a,0,1)^t\), of norm \(a\).
Indeed the polar column is
\[
 \begin{pmatrix}0&-1&0\\-1&2&-a\\0&-a&2a\end{pmatrix}
 \begin{pmatrix}-a\\0\\1\end{pmatrix}
 =\begin{pmatrix}0\\0\\2a\end{pmatrix}.
\]
For \(n=2\), the continuants are
\[
 \rho=8-2\beta_0-2\beta_1,\quad
 \sigma=4-\beta_1,\quad \sigma'=4-\beta_0,\quad \gamma=2.
\]
The inverse columns are
\[
 u=(\rho,\sigma,2,1)^t,\qquad v=(\sigma',2,1,0)^t .
\]
Substituting in \(2u-\sigma v\) gives
\((-\beta_0\beta_1,0,\beta_1,2)^t\), as claimed. Its norm
\(\beta_0\beta_1(4-\beta_1)\) becomes
\((\alpha_0+2)(4-\alpha_1^2)\).
The two substitutions \(\beta_i\mapsto\alpha_i+2\) and
\(\alpha_i\mapsto\beta_i-2\) are inverse ring homomorphisms
because each composite fixes every generator and the integers.
Applying the first to the coefficient \(\beta_1\) gives
\(\alpha_1+2\), proving the final statement with its exact map.
\end{proof}

\subsection{The polar equation of a facet}
\label{pdm:sec-facets}

Put \(s_i=a_{-1}+\sum_{j<i}a_j\), where here and below the sum
starts at \(j=0\). The vectors \(s_i\) form a basis, as do
the \(s'_j\) in the other module. The first two cases of their
pairing are given by Grothendieck \citep[scan~65]{GrothCote72}.
Summing the three diagonals of \(P\) gives the whole matrix.
\begin{equation}\label{pdm:eq-vertices}
 \langle s_i,s'_j\rangle=
 \begin{cases}
 0&i<j,\\
 1&i=j,\\
 \displaystyle\sum_{k=j}^{i-2}(\beta_k-1)&i>j .
 \end{cases}
\end{equation}
Indeed, for \(i>j\) the first two bands contribute
\(i-j+1-2(i-j)\), and the last contributes \(\sum_{k=j}^{i-2}\beta_k\).
In particular the first subdiagonal is zero. Since
\(\Psi\Theta=b\sigma I_F\), we have
\begin{equation}\label{pdm:eq-poles}
 B_{Q_E}(t_j,x)=b\sigma\langle x,s'_j\rangle .
\end{equation}
For \(j=n+1\) the functional on the right before scaling extracts
the coefficient of \(a_n\). Its kernel is the span of
\(s_0,\ldots,s_n\). The other facets here are its translates by
\(\tau_j\cdots\tau_n\). Indeed \(\tau'_j\cdots\tau'_n\) carries
\(s'_{n+1}\) to \(s'_j\), and
\(\langle\tau_i x,\tau'_i y\rangle=\langle x,y\rangle\) by
\(\langle a_i,b_i\rangle=-2\).
They need not be the other facets of the original simplex.

The distinction explains the crossed computation on scan~63
\citep[scans~63, 65]{GrothCote72}. Its initial primed vertex
is \(b_{n+1}\), labeled \(s'_0\) there. In the numbering of
scan~65 it is \(s'_{n+1}\). The trial vector \(\Psi'b_{n+1}=-v\)
has polar pairing \(\gamma\) with each \(s_i,\ i\le n\), and
\(b+\gamma\) with \(s_{n+1}\), by the formula for \(\Psi\Psi'\).
Multiplying the vector by \(\sigma\) and adding \(\gamma u\)
cancels the common term since \(Gu=-\sigma e_0\).
The result is \(t_{n+1}\).

The edge tests on scan~67 \citep{GrothCote72} also hold without
inverting any coefficient. Since \(t_i-t_{i+1}=-\sigma r_i a_i\),
\begin{equation}\label{pdm:eq-edge}
 \begin{aligned}
 Q_E(t_i-t_{i+1})&=b\sigma^2 r_i,\\
 Q_E(t_i+t_{i+1})&=b\sigma(2\gamma-\sigma r_i).
 \end{aligned}
\end{equation}
The first identity uses \(q_i r_i=b\), the second uses the
parallelogram identity and Theorem~\ref{pdm:thm-dual-vertices}.
At the last edge \(r_n=1\). At the first primal edge,
\(Q_E(s_0+s_1)=Q_E(2a_{-1}+a_0)=-1\).

\begin{theorem}[Clearing a single facet equation]
\label{pdm:thm-denominator}
Let \(\mathfrak d\subset R\) be the ideal of scalars \(d\) such that,
for one specified \(j\), there exists \(x\in E\) with
\(\Psi x=d s'_j\). It is independent of \(j\). With
\(h_i=[b_i]h\) as in \eqref{pdm:eq-boundary-hv}, we have
\begin{equation}\label{pdm:eq-denominator}
 \mathfrak d
 =\operatorname{Ann}_R(\operatorname{coker}\Psi)
 =\sigma\bigcap_{i=1}^{n}\big((q_i):h_i\big).
\end{equation}
If \(b\sigma\) is a non-zero-divisor then
\[
 \mathfrak d=(b\sigma):(\sigma,\gamma).
\]
Over \(U\) it is exactly \((b\sigma)\).
\end{theorem}
\begin{proof}
The operator \(\Psi\) intertwines the two actions. The orbit of
any \(s'_j\) contains each of them, so a solution for one gives
solutions for a basis of \(F\). This proves the first equality.
To solve for \(s'_{n+1}=b_{n+1}\), write
\(x=-z a_{-1}+\sum_{i=0}^n x_i a_i\). Then
\[
 \Psi x=z h-\sum_{i=0}^n q_i x_i b_i,\qquad
 z\sigma=d,\qquad q_i x_i=z h_i\quad(0\le i\le n).
\]
Since \(h_0=0\) and \(q_0=1\), eliminating the \(x_i\) gives
\eqref{pdm:eq-denominator}. Here \(((q_i):h_i)\) is the ideal
of \(z\) with \(zh_i\in(q_i)\).

If \(b\sigma\) is regular, localization at it embeds \(E\) into
the localized free module. The unique solution there is
\(d\,t_j/(b\sigma)\). It lies in \(E\) exactly when
\(d(\sigma,\gamma)\subset(b\sigma)\), by the coefficient ideal
of \(t_j\). Over the factorial ring \(U\), consecutive entries
\(h_1=1,\ h_2=2,\ h_{i+1}=2h_i-\beta_{i-1}h_{i-1}\ (i\ge2)\)
are relatively prime. Indeed a common prime factor of \(h_i,h_{i+1}\)
would divide \(\beta_{i-1}h_{i-1}\), while \(h_i\) is nonzero
and independent of the new variable \(\beta_{i-1}\).
Induction gives the assertion for \(h_n=\gamma,\ h_{n+1}=\sigma\).
For each prime power dividing \(b\sigma\), at least one of the two
coefficients is coprime to that prime power. The colon condition thus
forces \(b\sigma\mid d\).
\end{proof}

Thus the factor on scan~63 is a least common denominator over \(U\).
A specialization can reduce the denominator. For \(n=2\) over
\(\mathbb Z\), take \((\beta_0,\beta_1)=(1,2)\). Then
\(b\sigma=4\), but \((\sigma,\gamma)=(2)\) and
\(\mathfrak d=(2)\). On integer matrices of full rank this
denominator is also the largest Smith invariant factor, by reducing
the cokernel to cyclic summands. For the determinantal formula
see Stanley \citep[Theorem~2.4, p.~3]{pdmStanley}.
The colon calculation over \(U\) needs no Smith form.

In particular, an unscaled facet equation can be obtained from a
polar vector exactly on \(D(b\sigma)\). Indeed \(\mathfrak d=R\)
says the square matrix is surjective, hence invertible by taking
determinants of a right inverse. The projective point \([t_j]\)
exists on the larger open \(D(\sigma)\cup D(\gamma)\).
For example, when \(b\) is invertible and \(\sigma=0\), all the
\(t_j\) coincide with \(\gamma u\) in the polar radical.
Although the vector \(-t_j/b\) still has affine coordinate one,
its polar form has ceased to define a hyperplane.

\subsection{The polar minors and the common zero locus}
\label{pdm:sec-minors}

Where does the inverse fail, and by how many dimensions?
We compute the ideals \(I_k\) generated by the \(k\)-rowed
minors of \(\Psi\). They are also the minors' ideals of \(G\),
since \(P\) is invertible. In module language these are the
Fitting ideals \(\operatorname{Fit}_{n+2-k}(\operatorname{coker}\Psi)\)
\citep[\S15.8, Lemmas~15.8.2 and~15.8.4(3), Tag 07Z6]{Stacks}.
Keep \(h_0=0,\ h_1=1,\ h_2=2\) and the recurrence of the preceding
proof. For \(0\le r\le n\) put \(J_r=(h_r,h_{r+1})\), so
\(J_0=J_1=R\) and \(J_n=(\gamma,\sigma)\).

\begin{theorem}[All polar minors]\label{pdm:thm-minors}
Over any base,
\begin{equation}\label{pdm:eq-minors}
 I_k=\left(\prod_{i=0}^{k-2}q_i\right)J_{k-1}
 \quad(1\le k\le n+1),\qquad
 I_{n+2}=\left(\sigma\prod_{i=0}^n q_i\right).
\end{equation}
Over \(U\), or with independent edge variables over a field,
\begin{equation}\label{pdm:eq-components}
 J_r=\bigcap_{s=1}^{r-1}(\beta_s,h_{s+1})
       \qquad(2\le r\le n).
\end{equation}
In particular the common zero locus of the dual vertices is
reduced over \(\mathbb Z\) and has geometrically reduced fibers.
Over \(\mathbb F_2\) its single equation is
\(\prod_{1\le s<n,\ s\ {\rm odd}}\beta_s=0\).
\end{theorem}
\begin{proof}
Order the columns of \(-\Psi\) as
\(q_0 b_0,\ldots,q_n b_n,h\).
The diagonal coefficients form a divisibility chain. For
\(2\le k\le n+1\) set \(D=q_0\cdots q_{k-2}\).
Minors using the first \(k-1\) diagonal columns and the last
column include \(Dh_{k-1}\) and \(Dh_k\), proving one inclusion.

A minor with last column \(h\) is zero or, up to sign, \(h_s\)
times \(k-1\) distinct \(q_i\) with \(i\ne s\). If \(s\ge k-1\)
then \(h_s\in J_{k-1}\) by forward recurrence, and the product
is divisible by \(D\). If \(s<k-1\), the least possible product
in the divisibility chain skips \(q_s\) and includes \(q_{k-1}\).
It is \(D\prod_{i=s}^{k-2}\beta_i\). For \(s\ge1\),
\(\beta_s h_s=2h_{s+1}-h_{s+2}\), so
\(\beta_s J_s\subset J_{s+1}\).
Consequently this product times \(h_s\) belongs to \(D J_{k-1}\).
The term \(s=0\) vanishes. A purely diagonal minor is divisible
by \(Dq_{k-1}\), which belongs to \(D J_{k-1}\) by the same
inclusions starting at \(J_1=R\). For \(k=1\) the entry
\(q_0=1\) suffices. The last ideal is the determinant ideal.
These arguments involve divisibility of products without any
cancellation of specialized factors.

For the second assertion,
\[
 J_r=(h_r,\beta_{r-1}h_{r-1})
     =J_{r-1}\cap(\beta_{r-1},h_r).
\]
Indeed \(h_r\) belongs to both sides, and modulo \(J_{r-1}\)
the variable \(\beta_{r-1}\) is still free. Thus a multiple of
that variable belonging to \(J_{r-1}\) has its coefficient in
\(J_{r-1}\). Induct from \(J_1=R\).

Modulo \(\beta_s\) the polynomial \(h_{s+1}\) is the same
continuant of length \(s\) in \(\beta_1,\ldots,\beta_{s-1}\).
It is of degree at most one in each variable by the matching
expansion. No nonconstant square can divide it. Over \(\mathbb Z\)
its content is one for even \(s\) and two for odd \(s\), by a
maximum matching and the parity of the number of exposed vertices.
Thus no prime square divides the content either. Over any field
the polynomial is squarefree or zero. Hence the ideals in
\eqref{pdm:eq-components} are radical over all these coefficient
rings, as is their intersection. In characteristic two the odd
lengths vanish and the even lengths give precisely the unique
perfect matching product. Apply this to \(h_n,h_{n+1}\).
\end{proof}

For example, over a field let \(\beta_s\) be the first zero edge.
The diagonal columns span \(b_0,\ldots,b_s\), and the column \(h\)
adds one dimension exactly when \(h_{s+1}\ne0\). Indeed if that
entry vanishes, then \(h_{s+2}=2h_{s+1}-\beta_s h_s=0\) and
all subsequent entries vanish. For \(s=0\) use \(h_1=1\).
Thus the polar rank is \(s+1\) or \(s+2\). If no edge vanishes
the rank is \(n+1\) or \(n+2\) according as \(\sigma=0\) or
\(\sigma\ne0\). These ranks refer to the polar map. Smoothness
in characteristic two also sees the quadratic form on its
radical, as in Theorem~\ref{pqs:thm-smoothness}.

\subsection{Limiting positions of the dual vertices}
\label{pdm:sec-graph}

The projective points \([t_i]\) cease to be defined together.
One projective ratio keeps track of all of them. Write
\(w_i=\tau_i\cdots\tau_n\) for \(i\le n\) and \(w_{n+1}=I\).
Use coordinates \([S:T]\) on an auxiliary projective line.

\begin{proposition}[The graph of the dual vertices]\label{pdm:prop-blowup}
Over \(X=\operatorname{Spec}U\), the scheme-theoretic closure of
the graph of the ordered projective vertices is the blowup of
\(J_n=(\sigma,\gamma)\). It is given by
\begin{equation}\label{pdm:eq-blowup}
 \gamma S=\sigma T\quad\text{in }X\times\mathbb P^1,\qquad
 [t_i]_{\rm lim}=[w_i(Tu-Sv)].
\end{equation}
Above the common zero scheme the parameter is a full projective
line. In characteristic two, taking the closure after reduction
instead gives a section, with \([S:T]=[1:0]\) for even \(n\)
and \([0:1]\) for odd \(n\).
\end{proposition}
\begin{proof}
The columns \(u,v\) have last two coordinates \((2,1)^t,(1,0)^t\).
They span a direct summand, and the corresponding projective line
is closed. The last point in \eqref{pdm:eq-blowup} has these
coordinates \([2T-S:T]\), which recover \([S:T]\). Adding the
other points gives the graph of morphisms on this line and hence
another closed immersion. Away from the common zeros the ratio
is exactly \([\sigma:\gamma]\).

The blowup is the Proj of the Rees algebra \(U[\sigma z,\gamma z]\)
\citep[Definition~31.33.1, Tag 01OF]{Stacks}.
The map \(U[S,T]\to U[z]\) given by
\((S,T)\mapsto(\sigma z,\gamma z)\) has kernel
\((\gamma S-\sigma T)\). Over the fraction field this is immediate,
and the linear polynomial is primitive by the coprimality in
Theorem~\ref{pdm:thm-denominator}. Gauss's lemma gives the kernel
over \(U\). Thus the displayed hypersurface is integral and its
open graph is schematically dense. Its fiber over the zero scheme
has no remaining equation. Over \(\mathbb F_2\) precisely one of
\(\sigma,\gamma\) is identically zero, and the other is a nonzero
monomial. Taking the graph of the ratio on its dense domain
therefore gives the asserted constant section after closure.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \begin{scope}[xshift=-2.85cm]
 \node at (0,1.94) {Reduce the closed graph};
 \draw[semithick,gray!72!black,->] (-1.9,0)--(2,0) node[below] {\(\beta_1\)};
 \draw[semithick,gray!72!black,->] (0,-1.34)--(0,1.45) node[right] {\(z\)};
 \draw[very thick,blue!74!black] (-1.78,0)--(1.75,0);
 \draw[very thick,red!72!black] (0,-1.19)--(0,1.19);
 \fill (0,0) circle (1.7pt);
 \node at (0,-1.66) {\(\beta_1 z=0\)};
 \end{scope}
 \begin{scope}[xshift=2.85cm]
 \node at (0,1.94) {Close the reduced graph};
 \draw[semithick,gray!72!black,->] (-1.9,0)--(2,0) node[below] {\(\beta_1\)};
 \draw[semithick,gray!72!black,->] (0,-1.34)--(0,1.45) node[right] {\(z\)};
 \draw[very thick,blue!74!black] (-1.78,0)--(1.75,0);
 \fill (0,0) circle (1.7pt);
 \node at (0,-1.66) {\(z=0\)};
 \end{scope}
\end{tikzpicture}
\caption{Two orders of specialization for \(n=2\).
In \eqref{pdm:eq-blowup} the chart \(z=T/S\) has equation
\(2=(4-\beta_1)z\), with \(\beta_0\) free. These diagrams show
its components over \(\mathbb F_2\) schematically. On the left
the vertical affine line completes to the exceptional projective
line in the second chart. On the right the ratio is first formed
in characteristic two, where it is constant on \(\beta_1\ne0\).}
\label{pdm:fig-graph}
\end{figure}

For a concrete specialization keep \(n=2\) and put \(\beta_1=2c\)
over \(\mathbb Z\). Cancelling two before reduction gives the ratio
\([2-c:1]\), hence \([0:1]\) or \([1:1]\) over \(\mathbb F_2\)
according to the parity of \(c\). Together with the section
\([1:0]\) these give all three rational points above a binary
point of the center. This calculation concerns limits of lines.
The original vectors themselves specialize to zero there.
\subsection{Dual bases and their exact coordinate maps}
\label{pdm:sf-dual-bases}
The pairing of scan~59 allows diagonal entries
\(\mu_i=\lambda_i-1\). Setting \(\lambda_i=-1\) gives our
matrix \(P\) \citep[scans~57, 59, 61, 63]{GrothCote72}.
On the polynomial ring in the \(\beta_i,\lambda_i\) this map has
kernel generated by the \(\lambda_i+1\) and a section given by
the inclusion of the \(\beta\)-polynomials. The early positive map
\(a_i\mapsto q_i b_i\) of scan~57 corresponds under \(j_F\) to
\(-G\) on the directions. The later polar convention
\(a_i\mapsto -q_i b_i\) corresponds to \(G\). Negation in \(F\)
interchanges these conventions.

At the foot of scan~57 the determinant is identified with \(\rho\). For the sign here and the indices on scan~61
see \citep[K72-04, S57 and S61a--c]{IVK72Chain}. The three diagonals give \(H=-T^t\) in
Theorem~\ref{pdm:thm-dual-bases}, hence the factor \((-1)^{n+1}\).
For \(n=2,\ \beta_0=\beta_1=1\) this gives \(-4\), with \(\rho=4\).
On scan~61 the forward and reversed subscripts are \(j-i+2\) and
\(j-i+1\), with equally many arguments. Both lengths must be
\(j-i+2\) by reversing the tridiagonal matrix. For \(j=i\)
the one-parameter determinant is \(4-\beta_i\), whereas \(L_1=2\)
has no parameter.

The stars on scan~61 require care. Write \(a_i^*,b_j^*\) for
coefficient functionals. With \(a'_j=b_j\) the two columns are
\[
 j_F^{-1}(a_i^*)=P^{-1}e_{i+1}\in F,\qquad
 j_E^{-1}(b_j^*)=P^{-t}e_j\in E .
\]
In the first expansion the term after \(b_2+2b_3\) for \(a_1^*\)
is \((4-\beta_2)b_4\) when present. The reading with index \(3\)
would repeat the preceding vector. In the reverse expansion
the general row has stars on several right-hand vectors. Its
terms must lie in \(E\). In particular
\(j_E^{-1}(b_2^*)=a_1+2a_0+(4-\beta_0)a_{-1}\).
This determines the subscript of the middle term and the type
of the first, independently of the readings \(2a_2\) and \(a_1^*\).

\subsection{The four minors and the integral inverse numerator}
\label{pdm:sf-condensation}
Grothendieck displays \(\sigma\sigma'=b+\gamma\rho\) on scan~63.
The tentative calculation on scan~67 is crossed out
\citep[scans~48, 52, 61, 63, 65, 67]{GrothCote72}.
Theorem~\ref{pdm:thm-condensation} gives the transfer matrix proof. For the earlier analysis of the dual bases, the determinant, the two compositions and the suffix vertices see \citep[items~926--929, claims~1124--1127]{PriorProjectiveLiftsC7}.
For the classical determinant interpretation compare Conley and
Ovsienko \citep[formula~(1), p.~1 and \S2, p.~3]{ConleyOvsienkoContinuantsC7}
for unit edge weights and the endpoint calculation on
p.~\pageref{mf:par-endpoints}.

\paragraph{The primes on the maps.}\label{pdm:sf-composition}
At the foot of scan~63 the two inverse numerators are written
in the order \(\Theta',\Theta\), followed by evaluations whose
arguments require the opposite types. The abbreviation before
\(\Psi^{-1}\) has been read both as “Dén.” and “Dém.”
We use the arguments to name the two maps, in agreement with
the vertices on scan~65.
\[
 \Theta=\sigma\Psi'+\gamma u\pi':F\longrightarrow E,\qquad
 \Theta'=\sigma'\Psi+\gamma u'\pi:E\longrightarrow F .
\]
Then \(\Theta u'=-bu,\ \Theta'u=-bu'\), and \(\Theta'\Psi'\)
and \(\Psi'\Theta'\) are multiplication by \(b\sigma'\) on their
respective modules, by the same products as in
Theorem~\ref{pdm:thm-composition}. On scan~67 the final term
of \(\Theta(b_{n+1})\) appears as the scalar \(\gamma\).
In \(E\) it means \(\gamma u\), with \(\gamma\) recovered as
the last coefficient. The minimality statement for the denominator
over \(U\) is the argument of Theorem~\ref{pdm:thm-denominator}.

\begin{correction}[The two small dimensions]\label{pdm:sf-dual-vertices}
Scan~65 gives the criterion for an individual \(t_i\) to vanish.
Theorem~\ref{pdm:thm-dual-vertices} identifies its entire ideal.
On scan~69 the first example, \(n=1\), gives
\(t_2=a_1-\beta_0a_{-1}\) and \(Q_E(t_2)=\beta_0\).
For \(n=2\) we obtain
\[
 t_3=2a_2+\beta_1a_1-\beta_0\beta_1a_{-1},\qquad
 Q_E(t_3)=\beta_0\beta_1(4-\beta_1)
         =(\alpha_0+2)(4-\alpha_1^2).
\]
The coefficient under the brace \(\beta_1\) begins with \(2+\).
The alternatives recorded for its next term are
\(\alpha_1\) and \(\alpha_1^2\) \citep[scans~65, 69]{GrothCote72}.
Only the linear reading gives the required coefficient identically.
The difference for the second reading is
\(\alpha_1^2-\alpha_1\), equal to \(2\) at \(\alpha_1=2\).
The isolated square \(\alpha_1^2\) would also omit the constant
and give zero in place of two at \(\alpha_1=0\). The calculation
settles the coefficient while leaving the handwriting uncertain.
\end{correction}
\section{The two centered frames and the spheres they determine}
\label{csp:sec-centered}

Grothendieck brings the two vertex systems into the same
vector space by translating their common center to the origin
\citep[scans~65, 71 and~78]{GrothCote72}.
There are two scales to keep track of. A factor \(\rho\)
clears the denominator of the center. A second factor \(\sigma\)
can make all the dual points coincide, even when the center and
the individual facets are perfectly well defined. Figure~\ref{csp:fig-facets}
shows this for a triangle.

Write \(s=a_{-1}\), \(w=u\) in the preceding notation. Thus
\(E=Rs\oplus V\), \(V=\bigoplus_{i=0}^nRa_i\), \(n\geq1\),
\(\pi(s)=1\), and \(\pi(a_i)=0\). Put
\(q_i=\prod_{j<i}\beta_j\), including \(q_0=1\), and write
\[
 q_E=\sum_{i=0}^nq_ix_i^2-x_{-1}x_0
                 -\sum_{i=0}^{n-1}q_{i+1}x_ix_{i+1},
 \qquad q_V=q_E|_V.
\]
The involution \(\tau_i=I+a_i\varphi_i\) has coefficients
\(\varphi_i(a_i)=-2\), \(\varphi_i(a_{i-1})=1\), and
\(\varphi_i(a_{i+1})=\beta_i\) when the latter index exists;
here \(a_{-1}=s\). The polar form is
\(B_q(x,y)=q_E(x+y)-q_E(x)-q_E(y)\).

Use the continuants of Theorem~\ref{awc:thm-weighted-continuants} and
the integral halves of Theorem~\ref{awc:thm-matching-parity}. Set
\begin{equation}\label{csp:eq-constants}
\begin{gathered}
 \rho=L_{n+1}(\beta_0,\ldots,\beta_{n-1}),\qquad
 \sigma=L_n(\beta_1,\ldots,\beta_{n-1}),\\
 \sigma'=L_n(\beta_0,\ldots,\beta_{n-2}),\qquad
 \gamma=L_{n-1}(\beta_1,\ldots,\beta_{n-2}),\qquad
 b=\prod_{i=0}^{n-1}\beta_i,\\
 H=\widehat\rho\widehat\sigma,\qquad 2H=\rho\sigma.
\end{gathered}
\end{equation}
In particular \(H\) is defined before specialization to a ring with
2-torsion. The fixed vector \(w\) of
Theorem~\ref{cbi:thm-boundary-vector} satisfies
\begin{equation}\label{csp:eq-boundary-input}
 \pi(w)=\rho,\quad \tau_iw=w,\quad
 B_q(w,-)=-\sigma\pi,\quad q_E(w)=-H.
\end{equation}
In particular \([a_n]w=1\), \([a_{n-1}]w=2\) and
\([a_0]w=\sigma\). When \(n=1\), the last two descriptions
refer to the same entry.

\begin{theorem}[Centering, adjacent norms and homotheties]
\label{csp:thm-centered-sphere}
Over every commutative ring define
\[
 s_i=s+\sum_{j<i}a_j,\qquad S_i=w-\rho s_i
 \quad(0\leq i\leq n+1).
\]
Then \(S_i\in V\), and the following integral identities hold:
\begin{equation}\label{csp:eq-integral-norms}
\begin{gathered}
 \tau_i s_i=s_{i+1},\qquad \tau_iS_i=S_{i+1},\qquad q_E(s_i)=0,\\
 q_V(S_i)=H,\qquad
 q_V(S_{i+1}-S_i)=\rho^2q_i,\qquad
 q_V(S_{i+1}+S_i)=4H-\rho^2q_i\quad(0\leq i\leq n).
\end{gathered}
\end{equation}
On \(D(\rho)\) let \(c=w/\rho\). For every unit \(\lambda\), the maps
\begin{equation}\label{csp:eq-affine-inverses}
 \begin{aligned}
 p_\lambda:\pi^{-1}(\lambda)&\longrightarrow V,
       &x&\longmapsto\lambda^{-1}x-c,\\
 V&\longrightarrow\pi^{-1}(\lambda),
       &z&\longmapsto\lambda(z+c)
 \end{aligned}
\end{equation}
are inverse affine isomorphisms, equivariant for every \(\tau_i\).
In particular
\begin{equation}\label{csp:eq-centered-vertices}
 \widetilde s_i:=p_1(s_i)
  =\widetilde s_0+\sum_{j<i}a_j,
 \qquad S_i=-\rho\widetilde s_i,
 \qquad q_V(\widetilde s_i)=H/\rho^2.
\end{equation}
The inverse of the displayed scaling is multiplication by
\(-\rho^{-1}\). Restriction of \(p_1\) gives an isomorphism of affine
schemes
\begin{equation}\label{csp:eq-quadric-comparison}
 \{x\in E:\pi(x)=1, q_E(x)=0\}
       \longleftrightarrow
 \{z\in V:q_V(z)=H/\rho^2\},
 \qquad x\mapsto x-c,\quad z\mapsto z+c.
\end{equation}

Put \(M=4H-\rho^2\), the norm of the sum of the first two scaled
vertices. If 2 is a unit, their midpoint has norm \(M/4\), and their
half-difference has norm \(\rho^2/4\). For \(A\in R\) write
\(\mathcal S_A=\operatorname{Spec}R[x_0,\ldots,x_n]/(q_V-A)\).
For a unit \(\lambda\), multiplication by \(\lambda\) induces an
isomorphism \(\mathcal S_H\to\mathcal S_M\) precisely when
\(H\lambda^2=M\); its inverse is multiplication by \(\lambda^{-1}\).
The exact parameter scheme, including all nilpotent test rings, is
\begin{equation}\label{csp:eq-homothety-functor}
 \operatorname{Spec}R[\lambda,\lambda^{-1}]/(H\lambda^2-M).
\end{equation}
On \(D(H)\) its equation is \(\lambda^2=4-\rho^2/H\).
All displayed identities, maps, inverses and localized comparisons
commute with arbitrary coefficient extension.
\end{theorem}

\begin{proof}\label{csp:proof-centered-sphere}
The coordinates of \(s_i\) are 1 on \(s,a_0,\ldots,a_{i-1}\)
and zero on the other basis vectors. Consequently
\(\varphi_i(s_i)=1\). This proves the first orbit relation, and the
second follows from \(\tau_iw=w\). For \(i=0\), \(q_E(s)=0\).
For \(i\geq1\) direct evaluation gives
\[
 q_E(s_i)=\sum_{j=0}^{i-1}q_j-1-\sum_{j=1}^{i-1}q_j=0.
\]
Since \(\pi(s_i)=1\), equation~\eqref{csp:eq-boundary-input} gives
\[
 q_E(w-\rho s_i)=-H+\rho^2\cdot0
                       -\rho B_q(w,s_i)
                     =-H+\rho\sigma=H.
\]
The difference is \(S_{i+1}-S_i=-\rho a_i\), whose norm is
\(\rho^2q_i\). The identity
\(q(x+y)+q(x-y)=2q(x)+2q(y)\), obtained by expanding the
polarization, proves the last equality in
\eqref{csp:eq-integral-norms}. No cancellation of 2 occurs.

Since \(\pi(c)=1\), the maps in
\eqref{csp:eq-affine-inverses} have the stated targets.
Scaling back and translating back gives both identity composites.
Each \(\tau_i\) preserves \(\pi\) and fixes \(c\), so the maps
are equivariant. Translation preserves differences, proving
\eqref{csp:eq-centered-vertices}.
For \(z\in V\), \(B_q(c,z)=0\) and \(q_E(c)=-H/\rho^2\).
Thus
\[
 q_E(z+c)=q_V(z)-H/\rho^2.
\]
This is the equality of defining equations for the two scheme maps in
\eqref{csp:eq-quadric-comparison}, as well as a pointwise calculation.
The midpoint and half-difference statements now follow from homogeneity.

For the homothety claim the proposed map on coordinate rings is
\[
 R[y_0,\ldots,y_n]/(q_V(y)-M)
    \longrightarrow R[x_0,\ldots,x_n]/(q_V(x)-H),
 \qquad y_j\longmapsto\lambda x_j.
\]
The image of its defining relation is \(\lambda^2H-M\).
Because the coefficient of \(x_0^2\) in \(q_V-H\) is 1, monic
polynomial division in \(x_0\) identifies the target as a free module
with basis \(1,x_0\) over \(R[x_1,\ldots,x_n]\). In particular the
map from \(R\) to that quotient is injective, including rings with
nilpotents. Hence this map exists precisely when \(H\lambda^2=M\).
In this case \(x_j\mapsto\lambda^{-1}y_j\) gives the inverse.
The same argument over any \(R\)-algebra identifies the functor
of such units with \eqref{csp:eq-homothety-functor}. The chosen
bases, polynomial formulas and inverses on their stated opens
are preserved by substitution of coefficients.
\end{proof}

\subsection{The last vertex and its translates}
\label{csp:subsec-suffix}
Recall from \eqref{pdm:eq-boundary-hv} that \(v\) represents
the functional on \(F\) taking the coefficient of \(b_n\).
For \(s'_i=\sum_{j=i}^{n+1}b_j\) and \(t_i=\Theta s'_i\)
the transfer matrix and inverse numerator give
\begin{equation}\label{csp:eq-suffix-input}
 \begin{gathered}
 \sigma\sigma'=b+\gamma\rho,\qquad
 t_{n+1}=\gamma w-\sigma v,\qquad
 t_i=t_{n+1}-\sigma\sum_{j=i}^n r_ja_j,\qquad
 r_j=\prod_{k=j}^{n-1}\beta_k.
 \end{gathered}
\end{equation}
The coefficients of \(t_{n+1}\) on \(s,a_0,a_{n-1},a_n\) are
\(-b,0,2\gamma-\sigma,\gamma\), respectively. At \(n=1\), the two
mentions of \(a_0\) agree because \(2\gamma-\sigma=0\).
On \(D(b\rho)\), the affine map \(p_{-b}\), with its inverse from
\eqref{csp:eq-affine-inverses}, gives
\begin{equation}\label{csp:eq-centered-suffix}
 \widetilde t_i=-b^{-1}t_i-w/\rho,
 \qquad
 \widetilde t_i=\widetilde t_{n+1}
                     +\frac{\sigma}{b}\sum_{j=i}^nr_ja_j.
\end{equation}
Its last-vertex coefficients are exactly
\begin{equation}\label{csp:eq-last-coefficients}
 \begin{aligned}
 [a_0]\widetilde t_{n+1}&=-\sigma/\rho,\\
 [a_n]\widetilde t_{n+1}&=-\gamma/b-1/\rho
                         =-\sigma\sigma'/(b\rho),\\
 [a_{n-1}]\widetilde t_{n+1}
     &=-(2\gamma-\sigma)/b-2/\rho
       =\sigma(\rho-2\sigma')/(b\rho).
 \end{aligned}
\end{equation}
Each last equality follows by substituting the first identity in
\eqref{csp:eq-suffix-input}; the minus sign before \(2\gamma-\sigma\)
changes the sign of its \(\sigma\)-term.

An identity requiring no inverse of \(b,\rho\), or \(\sigma\) is
\begin{equation}\label{csp:eq-undivided-suffix}
 Z_i:=\rho t_i+bw
   =\sigma(\sigma'w-\rho v)-\rho\sigma\sum_{j=i}^nr_ja_j.
\end{equation}
Indeed \(\rho t_{n+1}+bw=(\rho\gamma+b)w-\rho\sigma v\).
On \(D(b\rho)\), \(Z_i=-\rho b\widetilde t_i\), with inverse
\(\widetilde t_i=-Z_i/(\rho b)\). Define \(W_i\) over the
original ring by
\begin{equation}\label{csp:eq-scaled-suffix}
 W_i=W_{n+1}-\rho\sum_{j=i}^nr_ja_j,
 \qquad W_{n+1}=\sigma'w-\rho v.
\end{equation}
Then \(Z_i=\sigma W_i\). One recovers \(W_i\) by division on
\(D(\sigma)\). The definition also makes sense on the closed
subscheme \(\sigma=0\), where \(Z_i\) alone loses all information
about \(W_i\).

For a concrete sign and scale check, take \(R=\mathbb Q\),
\(n=1\), \(\beta_0=1\). Then
\[
 \rho=3,\quad \sigma=\sigma'=2,\quad b=\gamma=1,
 \qquad w=3s+2a_0+a_1,\quad t_2=-s+a_1.
\]
The exact maps give
\begin{equation}\label{csp:eq-rational-witness}
 \begin{gathered}
 \widetilde s_0=-\tfrac23a_0-\tfrac13a_1,\qquad
 \widetilde s_1=\tfrac13a_0-\tfrac13a_1,\\
 \widetilde t_2=-\tfrac23a_0-\tfrac43a_1,\qquad
 W_2=a_0+2a_1,\qquad W_1=a_0-a_1.
 \end{gathered}
\end{equation}
The same example will supply both panels in
Figure~\ref{csp:fig-facets}, by working over \(\mathbb Z[1/3]\)
before extending to the reals or reducing modulo two.

\subsection{The facet equations when the dual points coincide}
\label{csp:subsec-facets}

Let \(V'=\ker\pi'\subset F\), \(Q'=Q_F|_{V'}\), and set
\(S'_i=u'-\rho s'_i\). Thus a prime here selects the second
module. In the notation of scan~78 Grothendieck also uses
\(s'_i\) for our \(S_i\). We distinguish the two in
\S\ref{ed:sec-centering} of the editorial appendix.
Write \(H'=\widehat\rho\,\widehat{\sigma'}\). The prime on
\(\sigma'\) selects the opposite end of the chain.

\begin{theorem}[The two centered frames]\label{csp:thm-two-frames}
Over any ring the map \(J=-\Psi'|_{V'}:V'\to V\) satisfies
\begin{equation}\label{csp:eq-two-frames}
 \begin{gathered}
 J b_j=r_j a_j,\qquad q_V(Jy)=bQ'(y),\qquad
 B_q(Jy,x)=-b\langle x,y\rangle\quad(x\in V),\\
 W_i=JS'_i,\qquad q_V(W_i)=bH',\qquad
 B_q(W_i,S_j)=b\rho(1-\rho\langle s_j,s'_i\rangle).
 \end{gathered}
\end{equation}
On \(D(b\rho)\) set
\[
 d_i=\frac1b J\left(s'_i-\frac{u'}{\rho}\right)
     =-\frac{W_i}{b\rho},\qquad z_i=\widetilde t_i .
\]
Then
\begin{equation}\label{csp:eq-normal-frame}
 \begin{gathered}
 z_i=\sigma d_i,\qquad d_i-d_{i+1}=a_i/q_i\quad(0\le i\le n),\\
 q_V(d_i)=H'/(b\rho^2),\qquad
 B_q(d_i,\widetilde s_j)=1/\rho-\langle s_j,s'_i\rangle .
 \end{gathered}
\end{equation}
The \(d_i\) form an affine frame. The module generated by the
differences of the \(z_i\) is \(\sigma V\). For any two distinct
indices, their coincidence scheme is precisely \(\sigma=0\).
\end{theorem}

\begin{proof}
In the two bases \(q_jr_j=b\). On substituting \(r_j y_j\)
in \(q_V\), the square coefficients become \(br_j\)
and the adjacent coefficients \(-br_j\). This proves the
quadratic identity, including in characteristic two. The polar
identity follows from
\(\Psi\Psi'y=by\) on \(V'\) and the definition of \(\Psi\).
By Theorem~\ref{pdm:thm-composition},
\[
 -\Psi'(u'-\rho s'_i)=\sigma'w-\rho v-\rho\sum_{j=i}^nr_ja_j.
\]
Reversing the order of the chain sends \(a_{-1}\) to \(b_{n+1}\)
and \(a_j\) to \(b_{n-j}\), with edges
\(\beta_{n-1},\ldots,\beta_0\). It sends the primal norm
identity for index \(n+1-i\) in that reversed chain to
\(Q'(S'_i)=H'\). Also \(\langle w,u'\rangle=\rho\) and
\(\langle w,s'_i\rangle=\langle s_j,u'\rangle=1\).
Expansion of \(-b\langle S_j,S'_i\rangle\) now gives the last
formula of \eqref{csp:eq-two-frames}.

On the specified open, scale by \(-1/(b\rho)\) and use
\(Z_i=\sigma W_i\). The successive differences of the \(d_i\)
are a basis, since \(r_i/b=1/q_i\). Every difference
\(d_i-d_j\) for \(i<j\) has \(a_i\)-coefficient \(1/q_i\).
Thus the coefficients of \(z_i-z_j\) generate exactly
\((\sigma)\), also after any base change.
\end{proof}

In Proposition~\ref{qrd:prop-polar-pair} take \(p=w\) and
\(\ell=\pi\), identifying \(F\) with \(E^\vee\) by the pairing.
The isomorphism \(\phi\) there is \(\Psi|_V\), since both
represent \(B_q(x,-)|_V\) and annihilate \(w\). Its inverse is
\(-J/b\), so the transported form is \(Q^\vee=Q'/b\).
The sign in \(d_i\) records our orientation of the facet
equation. The identity of forms uses the square coefficients
as well as the polar map.

\begin{proposition}[A point on the normal line and a pole]
\label{csp:prop-tangency}
Over \(D(b\rho)\) use homogeneous coordinates \([x:u_0]\)
on the lines of \(V\oplus R\), with affine chart \(u_0=1\).
The projective closure of the centered sphere and the translate of
the \(i\)-th marked facet are given by
\begin{equation}\label{csp:eq-facet}
 F_0=q_V(x)-\frac{H}{\rho^2}u_0^2=0,\qquad
 L_i=B_q(d_i,x)-u_0/\rho=0,
\end{equation}
respectively. The unique projective point whose polar form
annihilates \(\ker L_i\) is \([z_i:1]\). Its polar is
\(\sigma L_i\). It therefore defines the facet as its polar
hyperplane precisely on \(D(\sigma)\). The smooth points of the quadric with this tangent
hyperplane form the section \([z_i:1]\) over
\[
 \widehat\gamma=0,\qquad \sigma\ \text{invertible}.
\]
\end{proposition}

\begin{proof}
The change of coordinates \((x,u_0)\mapsto x+u_0c\) takes
\(q_E\) to \(F_0\). Its equation is monic in \(x_0\), so the
quotient has no \(u_0\)-torsion. This proves schematic closure.
The facet equation \(\langle x+u_0c,s'_i\rangle=0\)
of \eqref{pdm:eq-poles} is \(-L_i=0\), by
\eqref{csp:eq-two-frames}. For instance \(i=n+1\)
gives the facet through the first \(n+1\) primal vertices.

Locally represent a point by a primitive vector \((v,t)\).
Since \(L_i\) is surjective, its kernel is annihilated
exactly by multiples of \(L_i\). Comparing the last coefficient
in \(B_{F_0}((v,t),-)=\alpha L_i\) gives
\(\alpha=\sigma t\), since \(2H=\rho\sigma\). The polar
map of \(q_V\) is invertible by the preceding comparison, so
\(v=\alpha d_i\). Primitivity forces \(t\) to be a unit.
This calculation also proves the uniqueness over nonreduced bases.
At the resulting point
\[
 F_0(z_i,1)=q_E(-t_i/b)=\widehat\sigma\,\widehat\gamma/b
\]
by Theorem~\ref{pdm:thm-dual-vertices}. The differential defines
a hyperplane exactly when \(\sigma\) is invertible. Then
\(\widehat\sigma\) is invertible as well, giving the asserted
tangency scheme.
\end{proof}

In characteristic two, \(\rho\) invertible forces \(n\) odd,
hence \(\sigma=0\). The polar radical of \(F_0\) is exactly the
last coordinate line. On a field fiber with \(H\ne0\) its point
lies off the smooth quadric and belongs to every tangent hyperplane.
This is the strange point of the quadric in Dolgachev's terminology
\citep[Lecture~1, p.~23]{DolgachevMunich2016}.
If \(H=0\) it is the vertex of the singular quadric. On both fibers
the individual \(L_i\) still define distinct hyperplanes. Indeed
their last coefficients are equal units and \(B_q|_V\) is perfect.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\definecolor{cspblue}{RGB}{16,64,126}
\definecolor{cspred}{RGB}{149,53,19}
\begin{scope}[x=3.1cm,y=3.1cm]
 \coordinate (C) at (0,0);
 \coordinate (P) at (-.5,{-sqrt(3)/6});
 \coordinate (Q) at (.5,{-sqrt(3)/6});
 \coordinate (R) at (0,{sqrt(3)/3});
 \coordinate (Z) at (0,{-2*sqrt(3)/3});
 \coordinate (D) at (0,{-sqrt(3)/3});
 \draw[thin] (C) circle[radius={3.1cm/sqrt(3)}];
 \draw[very thick,cspblue] (Q)--(R)--(P)--cycle;
 \draw[thick,cspred] (C)--(Z);
 \draw[cspred] (0,{-sqrt(3)/6}) -- ++(0,.055) -- ++(.055,0) -- ++(0,-.055);
 \fill (C) circle (1.7pt) node[left]{\(0\)};
 \fill[cspblue] (P) circle (1.8pt) node[left]{\(\widetilde s_0\)};
 \fill[cspblue] (Q) circle (1.8pt) node[right]{\(\widetilde s_1\)};
 \fill[cspblue] (R) circle (1.8pt) node[above]{\(\widetilde s_2\)};
 \fill[cspred] (Z) circle (1.8pt) node[right]{\(z_2=2d_2\)};
 \fill[cspred] (D) circle (1.8pt) node[below right]{\(d_2\)};
 \node at (0,1.02){\(\mathbb R\)};
\end{scope}
\begin{scope}[shift={(7.4cm,-.5cm)}]
 \coordinate (O) at (0,0);
 \coordinate (A) at (-1.9,-1.1);
 \coordinate (B) at (1.9,-1.1);
 \coordinate (T) at (0,2.2);
 \draw[very thick,cspblue] (A)--(B)--(T)--cycle;
 \draw[thick,cspred,dashed] (A)--(O)--(B) (O)--(T);
 \fill[cspblue] (A) circle (1.8pt) node[below left]{\((0,1)\)};
 \fill[cspblue] (B) circle (1.8pt) node[below right]{\((1,1)\)};
 \fill[cspblue] (T) circle (1.8pt) node[above]{\((1,0)\)};
 \fill[cspred] (O) circle (1.9pt);
 \node[right,cspred] at (.03,.12){\(0\)};
 \node at (0,3.662){\(\mathbb F_2\)};
 \node at (0,-2.05){\(d_i=\widetilde s_i,\qquad z_i=0\)};
 \node at (0,-2.91){\(L_2=0\ \Longleftrightarrow\ x_1=1\)};
\end{scope}
\end{tikzpicture}
\caption{The last facet of the triangle with \(\beta_0=1\)
\citep[scans~65, 69 and~71]{GrothCote72}.
On the left the coordinates \((x_0-x_1/2,\sqrt3\,x_1/2)\)
make \(q_V\) the Euclidean squared norm. The circle has
squared radius \(1/3\), and the bottom side is the polar of \(z_2\).
On the right the four points of the affine plane over
\(\mathbb F_2\) are drawn by incidence. The three nonzero points,
in order from bottom left to bottom right to top, satisfy
\(x_0^2+x_0x_1+x_1^2=1\). Solid lines are the facets, dashed
lines are the tangents through the origin. Each line contains
just its two endpoints. See Proposition~\ref{csp:prop-tangency}.}
\label{csp:fig-facets}
\end{figure}

\subsection{Which ambient forms descend to the centered space?}
\label{csp:subsec-invariant-reuse}
On \(D(\rho)\), the projection \(p=I-w\pi/\rho\) is equivariant.
A direct expansion using \eqref{csp:eq-boundary-input} gives
\begin{equation}\label{csp:eq-pullback-form}
 q_V(px)=q_E(x)+H\rho^{-2}\pi(x)^2.
\end{equation}
For an invariant quadratic polynomial \(Q\) on \(V\), the pullback
\(Q\circ p\) is therefore an ambient invariant. Theorem
\ref{awc:thm-ambient-invariants} expresses it uniquely as
\(u\pi^2+cq_E\), with \(c=Q(a_0)\). Since \(pw=0\), its value on
\(w\) is zero, so
\[
 u\rho^2-cH=0,\qquad u=cH\rho^{-2}.
\]
Restriction to \(V\) gives \(Q=cq_V\). Conversely this form is
invariant and its pullback is exactly
\(c(q_E+H\rho^{-2}\pi^2)\). Thus the ambient forms that come from \(V\) are precisely
those vanishing on \(w\). Their coefficients lie on the graph
\((u,c)=(cH\rho^{-2},c)\), with \(c\) recovered by evaluation
on \(a_0\). This proves the rank-one assertion on scan~73 over
the base ring itself \citep[scans~73--74]{GrothCote72}.

The unit domain matters. Over \(\mathbb F_2\), take \(n=2\) and
\((\beta_0,\beta_1)=(0,1)\). On \(V\), the three operators are
\[
\begin{aligned}
 \tau_0(x_0,x_1,x_2)&=(x_0,x_1,x_2),\\
 \tau_1(x_0,x_1,x_2)&=(x_0,x_1+x_0+x_2,x_2),\\
 \tau_2(x_0,x_1,x_2)&=(x_0,x_1,x_2+x_1).
\end{aligned}
\]
Here \(\rho=0\), \(q_V=x_0^2\), while
\[
 Q_*=x_1^2+x_2^2+x_0x_1+x_1x_2
\]
is also invariant. Under \(\tau_1\), the change is
\((x_0+x_2)^2+x_0(x_0+x_2)+(x_0+x_2)x_2=0\).
Under \(\tau_2\), the two changes are \(x_1^2\) and \(x_1^2\),
whose sum is zero. It is fixed by \(\tau_0=I\). Finally
\(Q_*(a_0)=0\) and \(Q_*(a_1)=1\), so coefficient extraction on
\(a_0\) cannot classify all invariants on this boundary.

\subsection{The first-edge sphere and the two distinguished lines}
\label{csp:subsec-radius-boundary}
The vertices \(S_i\) lie on \(\mathcal S_H\). The orbit of
\(S_0+S_1\) lies on \(\mathcal S_M\). A homothety of the two
spheres need not take one orbit to the other. When can one even
choose the homothety of spheres?

\begin{proposition}[Existence of a change of radius]\label{csp:prop-radius}
Over a ring \(R\), the parameter scheme
\eqref{csp:eq-homothety-functor} has sections fppf locally
if and only if \((H)=(M)\). On \(D(\rho)\) this requires
both \(H\) and \(M\) to be units. Equivalently, on that open
one must invert
\[
 \widehat\sigma,\qquad \beta_0,\qquad
 \kappa=L_{n-1}(\beta_2,\ldots,\beta_{n-1})
 \quad(\kappa=1\text{ if }n=1).
\]
There the parameter scheme is a finite free \(\mu_2\)-torsor of
rank two. It has a global section just when \(M/H\) is the square
of a unit.
\end{proposition}
\begin{proof}
Equality of the two ideals is necessary by faithful flatness.
Conversely, work at a local ring. Write \(M=aH\), \(H=cM\).
If \(H\ne0\) then \(1-ca\) annihilates \(H\) and cannot be a
unit. Thus \(a\) is a unit. If \(H=0\) we may take \(a=1\).
In either case \(M=aH\) with \(a\) invertible holds on a
neighborhood. Adjoining a root of \(T^2-a\) is finite free and
faithfully flat and supplies the required unit
\citep[Lemma~59.28.3]{StacksKummerQuadraticC7}.

Now \(4H-M=\rho^2\), so over \(D(\rho)\) the two ideals
together generate the unit ideal. The first-end recurrence
\(\rho=2\sigma-\beta_0\kappa\) gives
\(M=\rho(2\sigma-\rho)=\rho\beta_0\kappa\).
Also \(\widehat\rho\) is a unit there. These are precisely
the claimed conditions. When they hold the equation is
\(\lambda^2=M/H\). The quotient of any two solutions lies
in \(\mu_2\) and carries the second to the first, functorially.
\end{proof}

For the parity convention on scan~78 \citep[scan~78]{GrothCote72},
the squares on \(D(H)\) are
\[
 \lambda^2=4(1-\widehat\rho/\widehat\sigma)
       \quad(n\text{ even}),\qquad
 \lambda^2=4-\rho/\widehat\sigma
       \quad(n\text{ odd}).
\]
Factoring out \(4\) in the second expression would introduce
a denominator that the equation does not require. For instance
take \(n=3\) and \((\beta_0,\beta_1,\beta_2)=(1,1,t)\)
over \(\mathbb F_2(t)\). Then
\(\rho=t,\ \widehat\sigma=1+t\), and the square sought is
\(t/(1+t)\). Its order at \(t=0\) is one, so it has no square
root in the field or in any separable extension. This explains the
flat topology in the proposition. Away from the finite-center
hypothesis even flatness of the parameter scheme can fail.
For \(n=1,\ \beta_0=1\) over \(\mathbb Z\) its equation is
\(3(\lambda^2-1)=0\). The class of \(\lambda^2-1\) is killed
by three and is nonzero modulo three.

\paragraph{The point and the root.}
For the source's line comparison, put
\(D_0=\bigcap_{i=1}^n\ker(\varphi_i|_V)\) and \(d=w-\rho s\).
Backward substitution from \(\varphi_n(x)=\cdots=\varphi_1(x)=0\)
expresses every coefficient in terms of \(x_n\); it gives exactly
\(x=x_nd\). Thus
\[
 R\longleftrightarrow D_0,\qquad r\mapsto rd,\quad x\mapsto x_n
\]
are inverse maps. The coefficient projection \(V\to D_0\),
\(x\mapsto x_nd\), retracts the inclusion because \(d_n=1\).
Also \(\varphi_0(d)=-\rho\), and on \(D(\rho)\),
\(\widetilde s_0=-d/\rho\) has \(\varphi_0(\widetilde s_0)=1\).
The line \(L_0=Ra_0\) instead has the inclusion \(r\mapsto ra_0\)
and inverse \(a_0\)-coefficient; its norm is \(r\mapsto r^2\).
These coordinate maps specify both lines without identifying their
restricted quadratic forms.

Take \(R=\mathbb Q\), \(n=2\), \((\beta_0,\beta_1)=(1,4)\).
Then
\[
 \rho=-2,\quad \sigma=H=0,\quad M=-4,\qquad
 q_V=x_0^2+x_1^2+4x_2^2-x_0x_1-4x_1x_2.
\]
The two kernel equations are
\(x_0-2x_1+4x_2=0\), \(x_1-2x_2=0\).
Their exact solution is \(x_0=0,x_1=2x_2\), so
\(D_0=\mathbb Q(2a_1+a_2)\), and its norm is identically zero.
Its inverse coefficient map is \(x\mapsto x_2\). The linear map
\(L_0\to D_0\), \(ra_0\mapsto r(2a_1+a_2)\), has inverse
\(x\mapsto x_2a_0\). It sends the norm-one generator to a norm-zero
generator, so this exact line isomorphism does not preserve the
restricted quadratic forms. Since
\(q_V(a_0)=1\), there is no norm-one vector in \(D_0\), even though
\(L_0\) has the displayed norm-one vector. In this example
\eqref{csp:eq-homothety-functor} has relation \(4=0\) over
\(\mathbb Q\), hence is empty. The integral common-radius formulas
remain valid; it is the requested unit homothety that has no point.

The line \(D_0\) records the position of a vertex relative to
the center. The line \(L_0\) records the first edge. Their
relation in a pinned realization is \eqref{npl:eq-start}.

\subsection{Face sums in a regular simplex}
\label{csp:sec-simplex}
Set every \(\beta_i=1\) and let \(N=n+2\). The original
vertices \(s_i\) now form the full orbit of \(s_0\).
Writing \(e_0,\ldots,e_{N-1}\) for the coordinate vectors,
identify \(s_i\) with \(e_i\). The inverse sends \(e_i\)
to \(s_i\), since \(s_0=a_{-1}\) and \(s_{i+1}-s_i=a_i\).
In these coordinates
\begin{equation}\label{csp:eq-simplex}
  \pi(t)=\sum_i t_i,\qquad
  q_E(t)=-\sum_{i<j}t_i t_j,\qquad
  w=\mathbf 1=\sum_i e_i,\qquad
  \rho=N,\quad \sigma=N-1 .
\end{equation}
Indeed \(q_E(s_i)=0\), while \(s_j-s_i\) for \(i<j\)
is a sum of consecutive roots, of norm
\((j-i)-(j-i-1)=1\). This gives all the mixed coefficients.
The form \(\varphi_i\) is \(t_i-t_{i+1}\) and \(a_i=e_{i+1}-e_i\),
so \(\tau_i\) interchanges two consecutive coordinates. The
fixed vector with last coordinate one is therefore \(\mathbf 1\).
The continuant with \(r\) vertices is \(r+1\) by the recurrence.
The \(i\)-th facet is \(t_i=0\) by \eqref{pdm:eq-vertices}.
Thus the face spans in \(\pi=1\) are the coordinate flats
of Lemma~\ref{rf:lem-poly-simplex}, in every characteristic.

\begin{proposition}[The labels retained by the face sums]
\label{csp:prop-subsets}
For a proper nonempty set \(I\) of \(k\) vertices put
\[
 e_I=\sum_{i\in I}e_i,\qquad
 S_I=\sum_{i\in I}S_i=k\mathbf1-Ne_I .
\]
Over any ring
\[
 q_V(S_I)=k^2H-N^2\binom{k}{2}
          =\frac{Nk(N-k)}2 ,
\]
where the last expression denotes an integer. In the affine
span of this face a point fixed by all its permutations
exists exactly when \(k\) is a unit. It is then \(e_I/k\).

Over \(D(N)\) put \(X_I=-S_I/N\). Each \(X_I\) spans a
direct summand of rank one. Over any nonzero algebra on this
open, two sets give the same line exactly when they are equal
or complementary. For complementary indices the scheme of
equality of the vectors themselves is the closed subscheme
\(2=0\). Moreover
\[
 d_i=-\widetilde s_i,\qquad z_i=-(N-1)\widetilde s_i .
\]
\end{proposition}
\begin{proof}
In \eqref{csp:eq-simplex} we have
\(q_E(\mathbf1)=-\binom N2=-H\),
\(q_E(e_I)=-\binom k2\) and
\(B_q(\mathbf1,e_I)=-(N-1)k\). Expand the square over
\(\mathbb Z\) and specialize. The face is supported on \(I\).
Its fixed point must have equal entries \(u\) there, so \(ku=1\).

The two values of the coordinates of \(X_I=e_I-(k/N)\mathbf1\)
differ by one. A coordinate difference therefore splits its
line. Two coordinates agree exactly when both indices are in
\(I\) or both outside it. Multiplication by a unit preserves
this partition. Conversely \(X_{I^c}=-X_I\), giving the same
line, with equality ideal for the vectors generated by two.
Finally on \(V\) the polar pairing is the ordinary dot product,
so \(-\widetilde s_i\) pairs with \(x\) to give \(-x_i\).
This characterizes \(d_i\) by \eqref{csp:eq-facet}. Now use
\eqref{csp:eq-normal-frame}.
\end{proof}

Over \(\mathbb R\) the \(e_I\) of fixed cardinality are exactly
the vertices of the hypersimplex \(\Delta_{k,N}\) in the convention
of Lam and Postnikov \citep[\S2, p.~2]{LamPostnikovAlcovedI}.
The proposition compares their translates over a ring. In
particular, among subsets of one size the passage to lines
identifies two different labels only in the middle size
\(2k=N\). For \(N=4\) the six edge midpoints give three
directions, one for each pair of opposite edges.

\begin{example}[Three points on the normal to a tetrahedral face]
\label{csp:ex-tetrahedron}
For \(N=4\) work over \(\mathbb Z[1/2]\).
With \((x,y,z)=(t_1,t_2,t_3)\) in \(\pi=1\), the direction
coordinates in the chain are \((x+y+z,y+z,z)\). Thus
\[
 \begin{aligned}
 q_V(u)&=u_0^2+u_1^2+u_2^2-u_0u_1-u_1u_2,\\
 c&=s_0+\tfrac34a_0+\tfrac12a_1+\tfrac14a_2,\\
 t_3^{\rm dual}&=-s_0+a_1+2a_2,\qquad W_3=a_0+2a_1+3a_2 .
 \end{aligned}
\]
Here \(t_3^{\rm dual}\) denotes the vector \(\Theta b_3\),
to distinguish it from the barycentric coordinate \(t_3\).
These expressions follow from \eqref{csp:eq-suffix-input} and
\eqref{csp:eq-scaled-suffix} with
\((\rho,\sigma,\sigma',\gamma,b)=(4,3,3,2,1)\). Direct
substitution gives
\[
\begin{array}{c|cccc}
 &\widetilde s_i&(\widetilde s_i+\widetilde s_j)/2\ (i\ne j)&
 z_3& W_3\\ \hline
 q_V&3/8&1/8&27/8&6 .
\end{array}
\]
Since \(q_E(c)=-H/\rho^2=-3/8\), the centered level
is \(3/8\). The equation \(q_V(z_3)=9q_V(\widetilde s_3)\)
remains true after reduction modulo three. Taking a ratio
there would lose its meaning.

When three is invertible, the center of the face opposite
\(s_3\), measured from \(c\), is \(d_3/3\), while the pole is
\(3d_3\). On the fiber of characteristic three the face has
no permutation-fixed point in its own affine span. The four
\(d_i\) still form a frame. All four \(z_i\) are zero, at the
vertex of the cone in the compactification. Yet the four
linear equations \(t_i=0\) and all their incidences persist,
as in Example~\ref{rf:ex-poly-tetrahedron}.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\definecolor{cspface}{RGB}{16,64,126}
\definecolor{cspnormal}{RGB}{149,53,19}
\begin{scope}[x=.54cm,y=.54cm]
 \coordinate (P) at (0,3);
 \coordinate (A) at ({2*sqrt(2)},-1);
 \coordinate (M) at ({-sqrt(2)},-1);
 \draw[very thick,cspface] (P)--(A)--(M)--cycle;
 \draw[thick,cspnormal] (0,-9)--(P);
 \draw[thin] (0,-.7)--(.3,-.7)--(.3,-1);
 \fill[cspface] (P) circle (1.8pt) node[above]{\(\widetilde s_3\)};
 \fill[cspface] (A) circle (1.8pt) node[right]{\(\widetilde s_0\)};
 \fill[cspface] (M) circle (1.8pt) node[left]{\(m_{12}\)};
 \fill (0,0) circle (1.7pt) node[left]{\(0\)};
 \fill[cspnormal] (0,-1) circle (1.8pt) node[below right]{\(d_3/3\)};
 \fill[cspnormal] (0,-3) circle (1.8pt) node[right]{\(d_3\)};
 \fill[cspnormal] (0,-9) circle (1.8pt) node[right]{\(z_3=3d_3\)};
\end{scope}
\begin{scope}[shift={(4.0cm,-1.3cm)}]
 \node[anchor=west,align=left,text width=5.1cm] at (0,0) {%
 \(\begin{array}{c|c}
       &\text{section coordinates}\\ \hline
  \widetilde s_3 & (0,3)\\
  \widetilde s_0 & (2\sqrt2,-1)\\
  m_{12} & (-\sqrt2,-1)\\
  d_3/3 & (0,-1)\\
  d_3 & (0,-3)\\
  z_3 & (0,-9)
 \end{array}\)\\[7pt]
 \(q_V(X,Y)=(X^2+Y^2)/24\)\\[4pt]
 \(\text{Face trace}\quad Y=-1\)\\
 \(\text{Polar of }z_3\quad -18Y=18\)};
\end{scope}
\end{tikzpicture}
\caption{A plane section of the real tetrahedron in
Example~\ref{csp:ex-tetrahedron}. It contains the altitude from
the fourth vertex and the midpoint
\(m_{12}=(\widetilde s_1+\widetilde s_2)/2\).
The trace of the opposite face is the segment from \(m_{12}\)
to \(\widetilde s_0\). Its supporting line is the polar of
\(z_3\) for the circle \(X^2+Y^2=9\).
The coordinates follow from \eqref{csp:eq-simplex} by placing the
fourth vertex on the positive \(Y\)-axis and the first on the
right.}
\label{csp:fig-tetrahedron}
\end{figure}
\begin{correction}[The centered coordinates: increments, coefficients and scaling]
\label{csp:sf-centered-coordinates}
The source is cote~72, scans~65, 69, 71, 73, 75 and~78
\cite{GrothCote72}. On scan~71, handwritten
folio~70, the page begins under the explicit assumption that \(\rho\)
is invertible and defines \(p_\lambda(x)=x/\lambda-\Pi/\rho\).
It then displays
\(\widetilde s_i=\widetilde s_0-\rho^{-1}(a_0+\cdots+a_{i-1})\).
With the page's actual definition \(\widetilde s_i=s_i-\Pi/\rho\),
the exact difference is instead the positive unscaled sum in
\eqref{csp:eq-centered-vertices}. The later scan~78 already prints
that correct positive increment, followed by the negative
\(\rho\)-scaled increment. Both stages are preserved.

For the signs in both families compare \citep[K72-05, S71a--b]{IVK72Chain} and
\citep[item~930, claim~1128]{PriorProjectiveLiftsC7}. On scan~71 the \(a_{n-1}\)-coefficient
of the last centered vertex starts correctly as \(-\,(2\gamma-\sigma)/b-2/\rho\).
There are two readings of the intermediate fraction.
The continuous French transcription gives
\((-2\gamma\rho-\sigma\rho-2b)/(b\rho)\).
A separate reading puts a minus sign outside the fraction
and gives \(2\gamma\rho-\sigma\rho-2b\) inside. The
first differs from the expansion of the preceding line by
\(-2\sigma\rho\) in the numerator, the second by \(4b\).
The later expression \(-\sigma(2\sigma'+\rho)/(b\rho)\)
agrees with the first reading after condensation. The initial
line itself gives
\[
 \frac{-2\gamma\rho+\sigma\rho-2b}{b\rho}
     =\frac{\sigma(\rho-2\sigma')}{b\rho}.
\]
Thus the mathematical conclusion of \eqref{csp:eq-last-coefficients}
is independent of the reading. Proposition~\ref{mf:prop-centered-coefficient}
gives the extra term for the earlier indices.
The nearby \(a_0\) margin has
an overwritten prefix and an index qualifier whose equality/inequality
reading is uncertain. The margin thus reads \(-1/\rho\), while the maps above give the last-vertex coefficient \(-\sigma/\rho\) unambiguously.

The final line of~71 has the scaled increment
\(+\rho b\sum r_ja_j\). Equations
\eqref{csp:eq-undivided-suffix} and~\eqref{csp:eq-scaled-suffix}
show the exact polynomial comparison and the domain on which its
scaling has an inverse: the increment there is
\(-\rho\sum r_ja_j\). The rational example
\eqref{csp:eq-rational-witness} distinguishes the vectors themselves.
The normal vectors \(d_i\) of
\eqref{csp:eq-normal-frame} explain what the factor \(\sigma\)
can hide.
\end{correction}

\subsubsection*{The invariant line with its centering hypothesis}
\label{csp:sf-centered-invariants}
On scan~73 Grothendieck changes the ambient module. He drops
\(a_{-1}\), uses \(s_0\) for the translated vertex, then
specializes to \(\lambda_i=-1\). He gives
\(\zeta_n=1,\ \zeta_{n-1}=2\). Read the reversed continuant
for \(\zeta_0\) as \(L_n(\beta_{n-1},\ldots,\beta_1)\).
Its forward list ends at \(\beta_{n-1}\), even though the next
display runs to \(\beta_n\). The rank-one assertion concerns the
\(\mathcal O_S\)-module of invariant forms in this centered model
\citep[scans~73--74]{GrothCote72}. Scan~74 specifies a finite
center on every fiber. It is just this condition that permits the
projection in \eqref{csp:eq-pullback-form}.

\subsubsection*{The sum of two vertices and the choice of a line}
\label{csp:sf-sphere}
Scan~78 writes the integral norm of the scaled vertex as
\(\rho'\sigma'\), our \(H\). The sign in the expansion for
\(2S_0-\rho a_0\) is indistinct. The following parity display
is transcribed with a difference on the left. The calculation
and the subsequent comparison of spheres concern the sum,
of norm \(4H-\rho^2\). The difference has norm \(\rho^2\).
Proposition~\ref{csp:prop-radius} gives the domain and meaning
of the square roots on the leaf \citep[scan~78]{GrothCote72}.

Scan~75 changes the restriction on the form from \(D_0\) to
\(L_0\), but the last sentence asks for a norm-one vector in
\(D_0\) \citep[scan~75]{GrothCote72}. With edges \(1,4\)
the latter line is isotropic as in \S\ref{csp:subsec-radius-boundary}.
The condition on \(L_0\) permits the norm-one choice locally for
the flat topology. The displacement in \(D_0\) is then determined
by \eqref{npl:eq-start}.
\section{Lifting projective reflections and recovering a realization}
\label{sec:npl-projective-lifts}

How much survives if we keep only the action at infinity?
Grothendieck asks for the realization, its initial point and even
its quadric back \citep[scans~14--17, 73--77]{GrothCote72}.
We first recover a linear operator, then a basis up to common
scale. The last step depends on the meaning of invariance. Already
in a projective plane there can be three stable conics, only one of
whose equations the normalized operators fix.

\subsection{One reflection}\label{sec:npl-source}
The starting point is Grothendieck's lifting lemma
\citep[scan~95]{GrothCote72}. We use its strict version.
Our \(\mathbf P_{\mathrm{lin}}(E)\) parametrizes line subbundles,
so it is the projective bundle of invertible quotients of \(E^\vee\) in
\citep[\S27.21]{StacksProjectiveLinesQuadraticC7}.
Our projective linear group is the fppf quotient sheaf
\[
 \PGL(E)=\GL(E)/\mathbb G_m .
\]
Thus equality of projective classes means equality of linear
representatives up to an invertible scalar on an fppf cover.
The local-to-global comparison in this section will supply the
actual normalized representative.

Let \(E\) be a vector bundle of rank \(m\geq2\) on a scheme \(S\).
We call \(g\) a \emph{strict linear pseudo-reflection} when
\begin{equation}
 g=I_E+\iota\varphi,\qquad
 \iota:L\hookrightarrow E,\qquad \varphi:E\twoheadrightarrow L,
 \label{eq:npl-strict-data}
\end{equation}
where \(L\) is invertible, \(\iota\) is a line subbundle with
locally free quotient, and \(1+\varphi\iota\) is an invertible
endomorphism of \(L\). The image line of \(g-I_E\) is \(\iota L\)
and its fixed hyperplane is \(H=\ker\varphi\).
The scalar endomorphisms of \(L\) are identified with
\(\mathcal O_S\) by their values in any local generator; a change
of generator leaves those scalars unchanged.

A \emph{strict projective class} means a section of \(\PGL(E)\)
which fppf locally is the class of such a strict linear
pseudo-reflection. For a specified hyperplane subbundle
\(H\subset E\), a \emph{marked class} means a section having
local representatives \(T\) with \(T|_H=cI_H\), \(c\) a unit.
The strict marked classes are those for which the local difference
\(T-cI_E\) factors as a surjection to an invertible module followed
by its subbundle inclusion. These definitions are invariant
under replacing \(T,c\) by \(dT,dc\), for a unit \(d\).

\begin{theorem}[Projective normalization with objects, arrows and descent]
\label{thm:npl-normalization}
For \(m\geq3\), projectivization gives a bijection between strict
linear pseudo-reflections of \(E\) and strict projective classes.
The inverse is the unique strict lift and commutes with every
base change. Its image line and fixed hyperplane also commute
with every base change.

For every \(m\geq2\), with a specified hyperplane \(H\), the maps
\begin{equation}
 g\longmapsto[g],\qquad
 [T]\longmapsto c^{-1}T\quad(T|_H=cI_H)
 \label{eq:npl-marked-normalization}
\end{equation}
are inverse between automorphisms acting identically on \(H\)
and marked projective classes. They carry the specified strict
loci to each other.

These maps extend to inverse equivalences of the following
groupoids. In rank at least three, the objects are respectively
\((E,g)\) with \(g\) strict, and \((E,\bar g)\) with \(\bar g\)
a strict projective class. In the marked version, in every rank
at least two, the objects also carry \(H\), and the linear
automorphism is the identity on \(H\). An arrow is represented by
an invertible module \(M\) and an isomorphism
\[
 f:E\otimes M\longrightarrow E' .
\]
It preserves \(H\) in the marked version. Its compatibility
condition is, respectively,
\[
 f(g\otimes I_M)=g'f
\]
or the equality of the projective classes of those two maps.
Pairs \((M,f)\) are taken up to isomorphism of \(M\) compatible
with \(f\). Both functors keep the represented arrow \((M,f)\);
the object maps are projectivization and the specified lift.
They commute with arbitrary base change.

For \(k=\mathbb Q\) and \(m=2\), the strict matrices
\(\operatorname{diag}(1,-1)\) and
\(-\operatorname{diag}(1,-1)\) have the same projective class.
Their fixed hyperplanes are \(ke_1\) and \(ke_2\), respectively.
Each marked class has exactly its corresponding normalized lift.

For any rank and a subbundle \(W\subset E\) containing
\(\operatorname{im}(g-I_E)\), the induced action on \(E/W\)
is the identity. For a hyperplane \(W\), fix a quotient map
\(q:E\to\mathcal O_S\) with kernel \(W\). The maps
\begin{equation}
 \begin{gathered}
 q^{-1}(1)\longrightarrow
       \mathbf P_{\mathrm{lin}}(E)\setminus\mathbf P_{\mathrm{lin}}(W),
 \quad x\longmapsto\mathcal O_Sx,\\
 N\longmapsto(q|_N)^{-1}(1).
 \end{gathered}
 \label{eq:npl-affine-chart}
\end{equation}
are inverse isomorphisms and intertwine the linear and
projective actions.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{thm:npl-normalization:proof}
The inverse of \(I+\iota\varphi\) is
\(I-\iota(1+\varphi\iota)^{-1}\varphi\), by multiplication.
The surjection to \(L\) and the inclusion into \(E\)
split locally. Hence their formation
commutes with base change.

Suppose two strict lifts differ by a scalar. Locally put
\(g=I+e_1(\alpha_1,\ldots,\alpha_m)\) with the \(\alpha_i\)
generating the unit ideal. For the other lift \(cg\), set \(d=c-1\).
Every two-rowed minor of \(cg-I\) vanishes. The first row is
\((d+c\alpha_1,c\alpha_2,\ldots,c\alpha_m)\), the remaining rows
\(d e_r^t\) for \(r\ge2\). For \(m\ge3\), rows and columns \(2,3\)
give \(d^2=0\). For any \(j\), choose \(r\ge2\) distinct from \(j\).
Rows \(1,r\) and columns \(j,r\) now give \(c\alpha_j d=0\),
including \(j=1\). Thus \(d=0\), even over a nonreduced base.

For the marked assertion a change \(T\mapsto uT\) changes \(c\)
to \(uc\), since \(H\) has positive rank. Hence \(c^{-1}T\) is
well defined and is the identity on \(H\). Conversely, a representative
already fixing \(H\) pointwise is unchanged. The normalized difference
is \(c^{-1}(T-cI)\), giving the indicated strictness test.
In fact if \(T\) is itself strict and acts by a scalar on \(H\),
the test always succeeds. The difference \(T-cI\) factors through
the line \(E/H\), and its column is primitive since a strict \(T\)
is nonscalar on every fiber. A primitive column spans a subbundle.
Thus \(c=1\) if \(m\ge3\). For \(m=2\) the two matrices in the
theorem have respective differences with nonzero entries \(-2\)
on the second and first diagonal positions. Each fixes the stated
axis, and they differ by a scalar.

In both normalizations the local representatives therefore agree
on overlaps, as do their inverses, image lines and fixed hyperplanes
in the strict case. They descend by faithfully flat descent of modules
and maps \citep{StacksDescent023NC7} and its sheaf version
\citep[Tags 023T, 05B2]{Stacks}. The same uniqueness after pullback
proves compatibility with every base change.

For arrows, trivialize \(M\). Conjugating a normalized representative
by \(f\) gives the normalized representative of its projective
conjugate, by the same uniqueness. Hence the arrow equation holds
locally and therefore globally. Conversely it implies projective
compatibility. In either groupoid the composite with \((N,h)\) is
\[
  (M\otimes N,\ h\circ(f\otimes I_N)),
\]
using the canonical associativity isomorphism. The identity uses
\(\mathcal O_S\). The inverse uses \(M^\vee\), then
\(f^{-1}\otimes I_{M^\vee}\) followed by evaluation of
\(M\otimes M^\vee\). In local generators these are ordinary composition
and inversion. Changing generators multiplies the local maps by
the corresponding units and their inverses, which gives the same
represented arrows. Thus both functors preserve composition and are
inverse on arrows as well as objects.

Finally \(g(x)-x\in W\) implies \(qg=q\) for the quotient map.
A line \(N\) lies in the projective complement precisely when
\(q|_N\) is invertible. Conversely \(q(x)=1\) splits off
\(\mathcal O_Sx\) by \(q\). These operations recover each other
and commute with \(g\). In a splitting they are the regular chart
maps \(w\mapsto[w:1]\), \([w:t]\mapsto w/t\).
\end{proof}

\begin{proposition}[The two lifts on a projective line]
\label{npl:prop-two}
In vector rank two the scheme of strict lifts of a strict projective
class is finite locally free of rank two. It is the fixed scheme
on the projective line. In a chart with strict lift \(g\) and
\(\lambda=\det g\), the lift \(cg\) corresponds to
\begin{equation}\label{npl:eq-two}
 (c-1)(\lambda c-1)=0,\qquad H=\ker(cg-I).
\end{equation}
\end{proposition}
\begin{proof}
A fixed line is a marked hyperplane in this rank. Marked normalization
and the kernel give inverse maps by Theorem~\ref{thm:npl-normalization}.
The determinant of \(cg-I\) is the displayed product. Its vanishing
suffices since the matrix has a unit entry locally at every point
(\(g\) is fiberwise nonscalar). Pivoting on that entry leaves one
unit and one zero on the diagonal. The polynomial has unit leading
and constant coefficients, so \(c\) is automatically a unit and
the algebra is free on \(1,c\). Finiteness and local freeness descend,
or one can compute in local linear representatives \(T\) directly,
using \(1-c\,\operatorname{tr} T+c^2\det T\).
\end{proof}

For \(\lambda=-1\) this gives \(\mu_2\) in the chosen chart.
The two lifts can coalesce in a double point. They can also fail
to exist over the ground field. For
\(T=\left(\begin{smallmatrix}0&t\\1&0\end{smallmatrix}\right)\)
over a field with nonsquare \(t\ne0\), the equation is \(tc^2=1\).
Thus the class has order two and is strict fppf locally.
Over \(\mathbb F_2(t)\) even a separable extension cannot supply a
lift. This is the rank distinction anticipated in the margin of
scan~76. Scan~17 gives \(n\ge2\) and then prints \(n=2\) as an
exception. The request on scan~5 for the \(n=1\) variant and
\eqref{npl:eq-two} support reading the exception as \(n=1\)
\citep[scans~5, 17, 76]{GrothCote72}.

\subsection{Which actions at infinity come from a marked start?}
\label{npl:sec-strings}

Let \(n\ge2\). At first impose only commutation at distance greater
than one on the ordered generators \(t_0,\ldots,t_n\). Thus we are
using the group \(\mathfrak G_n\) of cote~72,
scans~3 and~14--17 \citep{GrothCote72}. On imposing involutions
we write \(G\), as on scan~17. No faithfulness is assumed.

An object at infinity is a projective space bundle \(C/S\) of
dimension \(n\), with the indicated projective linear action and
a section \(h_0\). We even allow projective spaces given by fppf
descent with projective linear transitions. Write locally
\(C=\mathbf P_{\mathrm{lin}}(V)\), and let \(L_0\) represent \(h_0\).
We require the following.
\begin{enumerate}
\item For \(i>0\), \(t_i\) is strict, with image point \(h_i\)
and axis \(\mathbf P_{\mathrm{lin}}(H_i)\). For \(i=0\) we require
a local representative \(g_0\) with \((g_0-I)V\subset L_0\).
It can be the identity.
\item The lines \(L_i\) of the \(h_i\) span \(V\) on every fiber.
For \(i<n\), \(L_i\) misses the next axis, in the sense that
\(L_i\to V/H_{i+1}\) is an isomorphism.
\end{enumerate}
Arrows are projective linear isomorphisms intertwining the labeled
actions and preserving \(h_0\).
Theorem~\ref{mf:thm-projectivization} also treats arbitrary
scheme isomorphisms over \(S\). For the vector version take actual
operators, with \(g_i\) the strict lifts for \(i>0\), and a generator
\(a_0\) of \(L_0\). Arrows there are linear and preserve \(a_0\).

\begin{theorem}[Projective strings and the image of the full-basis model]
\label{npl:thm-strings}
Projectivization is an equivalence from this vector groupoid to the
projective one. Both are equivalent, over schemes, to the discrete
groupoid represented by
\begin{equation}\label{npl:eq-parameters}
 \begin{gathered}
  (\lambda_0,\ldots,\lambda_n)\in\mathbb G_m^{n+1},\qquad
  (\beta_0,\ldots,\beta_{n-1},r_2,\ldots,r_n)\in\mathbb A^{2n-1},\\
  (\lambda_0-1)r_j=\beta_0 r_j=0\qquad(2\le j\le n).
 \end{gathered}
\end{equation}
The parameters of Theorem~\ref{pin:thm-rigid-model} give exactly
the closed subscheme \(r_j=0\) for all \(j\). Intrinsically this
says \(L_0\subset H_j\) for \(j\ge2\). It holds automatically if
\(g_0\) is strict.
\end{theorem}
\begin{proof}
A lift inducing the identity on \(V/L_0\) is unique, since this
quotient has positive rank and detects a scalar. For the other lifts
use Theorem~\ref{thm:npl-normalization}. If \(i<j-1\), conjugating
\(g_j\) by \(g_i\) gives a strict lift of \(t_j\), hence gives \(g_j\).
Thus the lifts commute at the required distances.

Choose \(a_0\) locally, and successively set
\[
 a_{i+1}=(g_{i+1}-I)a_i,\qquad
 g_i=I+a_i\varphi_i.
\]
At each step \(V/H_{i+1}\to L_{i+1}\) induced by \(g_{i+1}-I\)
is an isomorphism. So these are generators, and together they form
a basis. In its coordinates \(x_i\), the rows are
\begin{equation}\label{npl:eq-rows}
 \begin{aligned}
 \varphi_0&=(\lambda_0-1)x_0+\beta_0x_1,\\
 \varphi_i&=x_{i-1}+(\lambda_i-1)x_i+\beta_i x_{i+1}+r_i x_0
                                      &&(1\le i\le n).
 \end{aligned}
\end{equation}
Here \(r_1=0\) and the term beyond \(n\) is omitted.
Indeed, for \(i<j-1\) the equation for the cross products is
\[
  a_i\varphi_i(a_j)\varphi_j=a_j\varphi_j(a_i)\varphi_i .
\]
The two sides vanish separately. Since \(\varphi_j\) is surjective,
\(\varphi_i(a_j)=0\). For \(i>0\) the reverse pairing vanishes too.
For \(i=0\) one gets exactly \(r_j\varphi_0=0\), as in
\eqref{npl:eq-parameters}. Invertibility requires precisely
\(\det(g_i)=\lambda_i\) invertible. Conversely the displayed rows
give all the operators and satisfy every condition.

Changing the generator of \(L_0\) scales the entire basis by one
unit. On overlaps, lift a projective transition locally to a linear
map. By uniqueness it transports the operators, so carries the first
basis to a common multiple of the second. Thus the parameters agree
and the projective coordinate maps glue, trivializing \(C\).
The inverse functor takes these parameters and uses
\eqref{npl:eq-rows} in the standard free bundle with its first
basis vector. In the vector category the canonical basis identifies
this inverse with the given object. In the projective category
the glued chart does so. Between objects with the same parameters
the corresponding basis map is the only marked linear arrow and its
projectivization the only projective arrow. Different parameters
admit no arrow. These identifications are natural under pullback.

For the last assertion take the directions \(V\) in the full model
and \(a_0=(\tau_0-I)s_0\). Formula~\eqref{pin:eq-normalized-pairings}
gives \(r_j=0\). Conversely adjoin \(s_0\) and extend the rows by
\(\varphi_i(s_0)=\delta_{i0}\). This recovers the full model,
with \(s_k=s_0+\sum_{i<k}a_i\), including its arrows. In particular
the extra coordinate in the commutation equation at \(s_0\)
forces \(r_j=0\) even if \(\varphi_0|_V=0\).
\end{proof}

\paragraph{Two points about the hypotheses.}\label{npl:par-edge}
The incidence \(L_0\subset H_j\) is deleted on scan~14 and used
in passing to the rows on scan~16 \citep{GrothCote72}.
Over \(\mathbb F_2\) take \(n=2,\ \lambda_i=-1,\ \beta_0=\beta_1=0\),
\(r_2=1\). On \(V\) the three rows are \(0,x_0,x_0+x_1\).
The first operator is the identity. Both successive pairings are
one, but \(g_2\) moves \(a_0\), precluding the full realization. Compare the rational
transvections of Proposition~\ref{mf:prop-far-incidence}.
Over \(\mathbb Z/4\) the choice \(r_2=2\) with the same remaining
parameters has the obstruction only on the thickening.

In the ambient projective description one must also require that
\(s_0\) and the centers together span, as in the margin of scan~3.
Indeed, for strict ambient lifts these points give a basis up to scale
by the same recursion, starting one step earlier at \(s_0\).
Conversely, an initial point lying in the span of the centers stays
there under every generator. Even the axis conditions on scan~14
alone cannot exclude this. Take the centered example below with
\(\rho\) invertible, extend its operators on \(V\) by the identity
on a new summand, and take \([\widetilde s_0]\) in
\(\mathbf P_{\mathrm{lin}}(V)\). The axes are independent and
the first one alone misses that point, yet its orbit is contained
in the hyperplane of directions.

For \(n=1\) mark a lift of \(t_1\) as in
Proposition~\ref{npl:prop-two}. Its center \(h_1\) and its axis
\(H_1\) are points. On every geometric fiber require both
\(h_0\ne h_1\) and \(h_0\notin H_1\). The first condition
makes the two lines a frame, the second makes the successive
pairing a unit. The same classification then works, with no
distant pair. Forgetting the lift leaves the problem of choosing
such a point of the scheme of lifts.
For instance over \(\mathbb Q\) take \(t_1\) represented by
\(\operatorname{diag}(1,-1)\), \(h_0=[1:1]\) and \(t_0=1\).
Both marks are possible. Interchanging the coordinates gives a
nonidentity projective automorphism if the second axis is unmarked.
Proposition~\ref{mf:prop-projective-line} shows why this arrow
has no pinned lift.

\subsection{The initial point and the orthogonal action}
\label{npl:sec-centered}
Now take \(\lambda_i=-1\). This imposes the involutions of \(G\).
For a strict lift the converse follows from
\(g_i^2-I=(1+\lambda_i)(g_i-I)\), since the entries of the
difference generate the unit ideal. A projective involution in
this rank also has involutive strict lift, by applying uniqueness
to \(g_i^{-1}\). At a nonstrict first generator we impose
\(\lambda_0=-1\) explicitly.

Here the two spanning conditions in Grothendieck's discussion have
a familiar interpretation. For weakly compatible real Coxeter
representations they are dual-reducedness and reducedness in the
terminology of Danciger, Guéritaud, Kassel, Lee and Marquis
\citep[Definition~3.5, p.~16]{DGKLMReflectionConventionC7}.
With their convention \(I-v_i\alpha_i\), take \(v_i=a_i\) and
\(\alpha_i=-\varphi_i\). Their diagonal rescaling leaves the
products of opposite Cartan entries unchanged
\citep[Definition~3.3 and following discussion, p.~15]{DGKLMReflectionConventionC7}.
Here the adjacent products are \(\beta_i\), and we use the
successive pairings equal to one to fix the scales. No sign
condition on the parameters is needed.

\begin{theorem}[Reconstruction at a finite center]
\label{npl:thm-centered}
In Theorem~\ref{npl:thm-strings} take \(n\ge2\),
all \(\lambda_i=-1\) and all the lifts strict. Require also that the projective axes
have empty common intersection on every geometric fiber. Then each
of the following groupoids is equivalent to the discrete parameter
scheme \(D(\rho)\subset\mathbb A^n_{\mathbb Z}\), with
\(\rho=L_{n+1}(\beta_0,\ldots,\beta_{n-1})\).
\begin{enumerate}
\item The projective actions just described. Here \(h_0\) is intrinsic.
\item The pinned full-basis realizations of
Theorem~\ref{pin:thm-rigid-model} with multipliers \(-1\)
and a common fixed point in the chart \(\pi=1\) on every fiber.
\item The vector objects of Theorem~\ref{npl:thm-strings} with these
strictness and axis conditions, equipped with an invariant quadratic
form \(q\) satisfying \(q(a_0)=1\). Arrows preserve the form.
\end{enumerate}
One may add to the first groupoid a hyperquadric whose local
primitive equations are fixed by the normalized lifts, with arrows
preserving the hyperquadric. It is determined by the action.

In the third groupoid require, more particularly, that every operator
be the orthogonal reflection in a vector of invertible norm on its
image line, locally on the base. This restricts all three descriptions
to \(\rho\prod_i\beta_i\) invertible. Equivalently, on \(D(\rho)\)
the quadric at infinity is smooth.
\end{theorem}
\begin{proof}
The first row is primitive, so \(r_j=0\). The matrix
\(\Phi=(\varphi_i(a_j))_{0\le i,j\le n}\) has diagonal \(-2\),
subdiagonal \(1\), superdiagonal \(\beta_i\), and determinant
\((-1)^{n+1}\rho\) by the continuant recurrence. Empty intersection
is equivalent to invertibility of this matrix. Conversely, when it
is invertible, all its rows are primitive. In particular
\((2,\beta_0)\) is the unit ideal.

In the full model the equations for a fixed point \(s_0+v\) are
\(\Phi v=-e_0\), where \(e_0=(1,0,\ldots,0)^t\).
On any fiber the rows \(1,\ldots,n\) are independent, by their
unit triangular block in columns \(0,\ldots,n-1\). If the first
row were dependent, these equations would be inconsistent.
Thus a finite fixed point on each fiber gives precisely \(D(\rho)\).
Over it the point is unique. The displacement of the initial point
from it is
\begin{equation}\label{npl:eq-start}
  \widetilde s_0=\Phi^{-1}e_0,\qquad
  D_0=\bigcap_{i=1}^n H_i=\mathcal O_S\widetilde s_0,\qquad
  (g_0-I)\widetilde s_0=a_0.
\end{equation}
This recovers \eqref{csp:eq-centered-vertices} including the sign,
and gives mutually inverse choices of generator in \(D_0\) and
in \(L_0\). In coordinates with the fixed point as origin the
other vertices are \(\widetilde s_0+\sum_{j<i}a_j\).
Conversely adjoining \(s_0\) as in Theorem~\ref{npl:thm-strings}
restores the original chart, its flag of successive spans and its
action. The basis arrows in that theorem intertwine both constructions.

Theorem~\ref{qrd:thm-invariant-forms} gives \(2d=\beta_0d=0\),
hence \(d=0\). Every invariant form is therefore \(c q_V\), where
\begin{equation}\label{npl:eq-invariant}
 q_V=\sum_{i=0}^n q_i x_i^2-\sum_{i<n}q_{i+1}x_i x_{i+1},
 \qquad q_i=\prod_{k<i}\beta_k,\qquad c=q(a_0).
\end{equation}
A primitive equation (nonzero in every fiber) has \(c\) invertible.
It determines exactly one hyperquadric, since scaling by a unit
does not change its ideal. Conversely \(q_V\) supplies the equation,
globally in the canonical chart. These constructions respect the
unique arrows and all base changes.

The polar row \(b_{q_V}(a_i,-)=-q_i\varphi_i\) gives
\(g_i=I-a_i b_{q_V}(a_i,-)/q_i\) when \(q_i\) is invertible.
All \(q_i\) are units exactly when all edges are units.
The smoothness assertion follows from
Theorem~\ref{pqs:thm-smoothness}, since \(\rho\) invertible makes
its parity-normalized version invertible too.
\end{proof}

\paragraph{Which line carries the norm?}
On scan~74 the incidence written in condition~3 is \(L_i\subset H_{i+1}\).
We use nonincidence, as in the pairing equal to one further down
that page and on scans~4 and~76. Scan~75 changes \(D_0\) to \(L_0\)
in the norm condition but asks for a unit vector in \(D_0\) at the
end \citep[scans~4--5, 74--76]{GrothCote72}. It is \(a_0\in L_0\)
that is normalized. Its partner \(\widetilde s_0\in D_0\) is fixed
by \eqref{npl:eq-start} and can have norm zero. For example take
\(n=2,\ (\beta_0,\beta_1)=(1,4)\) over \(\mathbb Q\).
Then \(\rho=-2\), \(\widetilde s_0=(0,1,1/2)^t\), and
\(q_V(\widetilde s_0)=1+4/4-4/2=0\).

\paragraph{Forgetting the vector.}
An unpinned linear object is the standard model tensored with a
line \(L\). Indeed \(L=L_0\) and propagation by \(g_i-I\) identifies
each of its copies with \(L_i\) without choosing a generator. Every
intertwiner comes from its restriction to \(L\). A scalar-valued
invariant form primitive on the fibers amounts to an isomorphism
\(b:L^{\otimes2}\to\mathcal O_S\), by restriction to \(L_0\).
The inverse construction on the tensor product is
\(q(v\otimes l)=q_V(v)b(l\otimes l)\) in local generators. For
a value line \(M\), replace \(\mathcal O_S\) by \(M\) in this
isomorphism. Thus the scalar-valued groupoid without \(a_0\)
is \(D(\rho)\times B\mu_2\), where \(B\mu_2\) denotes the groupoid
of fppf \(\mu_2\)-torsors. Indeed the generator with norm one is
a torsor choice as on p.~\pageref{qrd:case-unit-vectors}, with
inverse given by the sign action on the line
\citep[Lemmas~59.28.3 and~59.28.5]{StacksKummerQuadraticC7}.
For example \(b(1\otimes1)=t\) over \(\mathbb F_2(t)\) requires
\(tz^2=1\). This example occurs on our open with \(n=3\) and
all edges one. It requires the flat topology even though the
projective frame itself is canonical.

\paragraph{Outside the finite-center open.}
In \eqref{npl:eq-rows}, still with multipliers \(-1\), the full
answer for invariant forms is
\begin{equation}\label{npl:eq-weak}
 Q_{c,d}-\sum_{j=2}^n c_j r_j x_0x_j,\qquad
 2d=\beta_0d=0
\end{equation}
with the coefficients of \eqref{qrd:eq-invariant-form}.
Indeed cancellation in \eqref{qrd:eq-invariance-polynomial}
for \(j>0\) is still valid, since the coefficient of \(x_{j-1}\)
is one. It changes only the mixed terms shown. In the first row
their contribution is killed by \(r_j\varphi_0=0\), leaving exactly
the two original equations. The additional polar equation
\(b_q(a_0,-)=-c\varphi_0\) forces \(d=0\) by its \(x_1\) coefficient.
Conversely \(d=0\) kills all the new terms since \(\beta_0 r_j=0\).
This separates requiring that an operator preserve a form from
requiring it to be the reflection associated with that form.

\subsection{When a stable quadric has no invariant equation}
\label{npl:sec-pencils}

There is a second reading of the proposed equivalence on scans~17
and~77. Suppose only that the action preserves the hyperquadric as
a closed subscheme. Do the normalized lifts preserve its equation?
The following distinction concerns precisely this reading.

By a hyperquadric we mean a hypersurface defined locally on the base
by a primitive homogeneous quadratic polynomial \(F\), up to a unit.
It is an effective Cartier divisor. Indeed, after a faithfully flat
extension we may take a vector on which \(F\) is a unit (use the open
\(D(F)\) in affine space, surjective since every fiber polynomial
is nonzero). Extend the vector locally to a basis. The coefficient
of the first square is then a unit, so multiplication by \(F\) in
the homogeneous ring is injective, also after further base change.
Two such sections of \(\mathcal O(2)\) cutting out the same divisor
differ by a unit on projective space, hence a unit from the base
\citep[Lemma~30.8.1, Tag 01XS, \(d=0\)]{Stacks}.
Therefore stability amounts to
\begin{equation}\label{npl:eq-character}
   F\circ g_i=u_i F,\qquad u_i^2=1 .
\end{equation}
The multipliers are unique by primitivity, independent of the
choice of equation and compatible on overlaps.

\begin{theorem}[All stable hyperquadrics on the finite-center open]
\label{npl:thm-exceptions}
Under the hypotheses of Theorem~\ref{npl:thm-centered} write
\(y_i=\varphi_i\) for the coordinates given by the axes.
Over \(D(\rho)\) the functor of stable hyperquadrics is the disjoint
union of a copy of the base and two copies of its closed subscheme
\begin{equation}\label{npl:eq-exceptional}
                \beta_0=2,\qquad\beta_1=0 .
\end{equation}
The first copy carries \(q_V=0\). The other two carry respectively
\[
  F_0=y_0(y_0+2y_1),\qquad F_1=y_1(y_1+y_0)
\]
as equations. For \(F_i\) the sole negative multiplier is \(u_i\).
The three choices are distinct. In particular even requiring
\(h_0\) to lie off the hyperquadric still permits \(F_1\).
\end{theorem}
\begin{proof}
Work first in a local ring. In residue characteristic two all
multipliers reduce to one. The reduced equation is consequently
a nonzero multiple of \(q_V\). For \(i=0\) or \(i\ge2\) the
reduced \(H_i\) contains \(a_0\), and the reduced \(H_1\)
contains \(a_1\), of norm \(\beta_0\ne0\) since
\((2,\beta_0)=1\). Thus each restriction \(F|_{H_i}\) is primitive
in the local ring. Since \(g_i\) fixes \(H_i\) pointwise,
\((u_i-1)F|_{H_i}=0\) forces \(u_i=1\) in the ring itself.
This excludes infinitesimal characters as well.

Suppose now that \(2\) is a unit. Each \(u_i\) is \(1\) or \(-1\)
in the local ring. If all are one we have already found \(q_V\).
Otherwise take \(u_i=-1\). Restriction to \(H_i\) gives zero,
so \(F=y_i l\) for a primitive linear polynomial \(l\).
As \(y_i\circ g_i=-y_i\), cancellation gives \(l\circ g_i=l\),
or \(l(a_i)=0\).

For \(i>0\) let \(j=i-1\). Then \(y_i\circ g_j=y_i+y_j\).
This coordinate divides \(y_i l\). Modulo it, \(y_i\) is still
a polynomial coordinate. Consequently \(l\) is a unit multiple
of \(y_i+y_j\). The two factors are exchanged by \(g_j\).
If \(i\ge2\), applying \(g_{i-2}\) would replace the second
factor by \(y_i+y_j+y_{i-2}\) and fix the first. The new mixed
coefficient is impossible. Thus \(i=1\). The equation \(l(a_1)=0\)
gives \(-2+\beta_0=0\), and the coefficient of \(y_0y_2\)
after applying \(g_2\) gives \(\beta_1=0\).

For \(i=0\) first observe that \(\beta_0\) must be a unit.
Otherwise work in the residue field. Every \(g_j\) with \(j>0\)
fixes \(y_0\), so the line of \(l\) is stable under every generator.
If some such \(g_j\) negates \(l\), then \(l\) is proportional
to \(y_j\) by restriction to \(H_j\). But \(g_{j-1}\) sends
\(y_j\) to \(y_j+y_{j-1}\). If all fix \(l\), it vanishes on the
entire basis, again impossible. Back over the ring, the same
divisibility argument with \(g_1\) now gives \(l\) proportional
by a unit to \(y_0+\beta_0 y_1\). Evaluating at \(a_0\) gives
\(\beta_0=2\). Applying \(g_2\) contributes \(2\beta_1 y_0 y_2\),
so \(\beta_1=0\).

Conversely \eqref{npl:eq-exceptional} makes the first two rows
zero beyond the first two columns, with leading block of determinant
\(2\). Thus \(2\) is a unit on this locus. Substitution gives the
stated characters, and \(F_0(a_0)=0,\ F_1(a_0)=-1\).
The equations and the sign choices hold on neighborhoods of
the points where we proved them, since they are finite coefficient
conditions. The three possibilities are disjoint open and closed
pieces of any test base, and the two extra pieces factor through
\eqref{npl:eq-exceptional} scheme-theoretically. Conversely such
a decomposition with the indicated factorizations supplies the
hyperquadric by gluing. This proves the functor assertion.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.04cm,y=1.04cm,font=\small]
 \draw[blue!74!black,very thick] (-2.45,0)--(2.45,0) node[right] {\(x_1=0\)};
 \draw[blue!74!black,very thick] (-1.6,-1.6)--(1.6,1.6)
     node[above right] {\(x_0=x_1\)};
 \draw[red!72!black,very thick,dashed] (0,-1.8)--(0,1.8)
     node[above] {\(x_0=0\)};
 \draw[red!72!black,very thick,dashed] (-2.45,-1.225)--(2.45,1.225)
     node[right] {\(x_0=2x_1\)};
 \fill (0,0) circle (1.8pt);
 \node[anchor=east] at (-.14,.3) {\([a_2]\)};
 \node[blue!74!black,anchor=west] at (-4.2,1.4) {\(F_0=0\) (solid)};
 \node[red!72!black,anchor=west] at (-4.2,.9) {\(F_1=0\) (dashed)};
\end{tikzpicture}
\caption{The extra conics in Theorem~\ref{npl:thm-exceptions},
over \(\mathbb R\) with \(n=2,\ \beta=(2,0)\), in the chart
\(x_2=1\). The first generator exchanges the dashed lines,
the second exchanges the solid lines, and the third fixes each
line as a set. The invariant equation
\(q_V=(x_0-x_1)^2+x_1^2\) has just the common point in the
real plane. The drawing shows the lines in this chart, while
the action is projective.}
\label{npl:fig-conics}
\end{figure}

\paragraph{Consequences for the equivalence.}
On the smooth locus there is no ambiguity. On all of \(D(\rho)\),
forgetting the equation but keeping the action has a canonical
inverse choice \(q_V=0\) if the normalized lifts are required to
fix an equation. With only preservation as a subscheme, the two
additional choices of Theorem~\ref{npl:thm-exceptions} explain
the limitation of the unfinished uniqueness assertion on scan~77
\citep{GrothCote72}. No choice of a unit multiplying \(F_i\) can
remove its negative multiplier.

\paragraph{A prescribed combinatorial quotient.}
For a quotient \(G\to G_0\) as on scans~12--13
\citep{GrothCote72}, first test its kernel in the representation
being used. In the centered vector model a kernel word must be the
identity, exactly as on the marked affine chart by
\eqref{csp:eq-affine-inverses}. At infinity a scalar suffices.
For instance over \(\mathbb Q\) take \(n=2,\ \beta=(1,2)\).
Then \(\rho=2\), and
\[
  g_0g_1g_2=
  \begin{pmatrix}0&1&-2\\1&1&-2\\0&1&-1\end{pmatrix},
  \qquad (g_0g_1g_2)^3=-I.
\]
Thus imposing this cube as a relation works projectively at
infinity and fails on the chart. The projective objects corresponding
to realizations of the quotient must pass the test on the
\emph{lifted} action.

When this test holds, a right \(G_0\)-torsor \(P\) transports
the action to \(P\times^{G_0}G_0\) by conjugation and the space
to \(P\times^{G_0}X\), with inverse transport by \(P^{\rm op}\)
as in Theorem~\ref{qrd:thm-represented-descent}. The translates
of the initial flag travel with the combinatorial markings.
Concretely, for the regular left set \(G_0\) the map sending \(g\)
to \(g\) times the initial flag is equivariant. On twisting it gives
\([p,g]\mapsto[p,g\cdot\mathrm{flag}]\), compatible with
\([ph,g]=[p,hg]\). A single initial flag need not descend as a
distinguished section. With the torsor retained, inverse transport
recovers the equivariant map, and evaluation at the identity
recovers that flag. This is the sense in which a torsor can be
specified separately from a marked realization.
\section{Invariant subspaces, their coincidences and irreducibility}
\label{sec:ivs-invariants}

Where can a stable subspace cut the chain of roots? If it
contains one root, all later roots follow. The cost of stopping at
the preceding root is the vanishing of one coefficient. This is
Grothendieck's argument on cote~72, scans~80 and~83, continued on scan~82 \citep[scans~79--83]{GrothCote72}.
In the last step read \(h_{i+1}\in H_i\), as the inclusion of the span requires, despite the exclusion sign on scan~82
\citep[K72-06, S1]{IVK72Chain}. Hua makes the same choice. His Theorems~68.2 and~68.3 give the list and the irreducibility test \citep[pp.~347--348]{Hua2026}.
He sets the counts aside \citep[p.~349]{Hua2026}. For the list and the count see also the earlier analysis
\citep[items~936--937, claims~1132--1133]{PriorProjectiveLiftsC7}. The coincidences will tell us which spaces have infinitesimal motions.

We work over a field \(k\), with \(n\geq1\), and put
\[
 E=ka_{-1}\oplus ka_0\oplus\cdots\oplus ka_n,
 \qquad V=ka_0\oplus\cdots\oplus ka_n.
\]
We choose \(\mu_0,\ldots,\mu_n\) and
\(\beta_0,\ldots,\beta_{n-1}\) in \(k\), with
\(1+\mu_i\ne0\) for every \(i\). The functionals and operators
are specified on the displayed basis by
\begin{equation}
 \begin{aligned}
 \varphi_i(a_{i-1})&=1,&
 \varphi_i(a_i)&=\mu_i,&
 \varphi_i(a_{i+1})&=\beta_i\quad(i<n),\\
 \varphi_i(a_j)&=0\quad(j\notin\{i-1,i,i+1\}),&
 \tau_i&=I_E+a_i\varphi_i .
 \end{aligned}
 \label{eq:ivs-data}
\end{equation}
For \(i=n\), there is no value on \(a_{n+1}\).
We use the subspaces
\begin{equation}
 A_i=\langle a_i,\ldots,a_n\rangle\quad(0\leq i\leq n),
 \quad A_{n+1}=0,\quad
 K_i=\bigcap_{j=0}^{i}\ker\varphi_j\quad(0\leq i\leq n).
 \label{eq:ivs-subspaces}
\end{equation}
Thus \(A_0=V\), and we put \(K_{-1}=E\). Invariance always
means invariance under all the \(\tau_i\). For the marking
and the two orders of the pairing indices see
\citep[scans~4, 19, 58--59 and~73]{GrothCote72}.

\begin{theorem}[Complete list of invariant subspaces]
\label{thm:ivs-classification}
The invariant subspaces of \(E\) are exactly the members of the
following list, with coincident members counted only once.
\begin{equation}
 0,\ E,\ K_n,\ V,
 \qquad A_{i+1},\ K_i
 \quad\text{for each }0\leq i<n\text{ with }\beta_i=0.
 \label{eq:ivs-complete-list}
\end{equation}
For each \(0\le i<n\), the four conditions
\[
 \beta_i=0,\qquad A_{i+1}\subset K_i,\qquad
 A_{i+1}\text{ invariant},\qquad K_i\text{ invariant}
\]
are equivalent.
The coordinates \(x_i,\ldots,x_n\) give an isomorphism
\(K_i\simeq k^{n+1-i}\). Its inverse is the backward recurrence
\begin{equation}
 x_{j-1}=-\mu_jx_j-\beta_jx_{j+1}\quad(j=i,i-1,\ldots,0),
 \label{eq:ivs-kernel-recurrence}
\end{equation}
where the last summand is absent for \(j=n\).
In particular, \(\dim K_i=n+1-i\) and \(K_n\) is a line.
For every field extension \(k\subset k'\), the displayed
coordinate isomorphisms identify \(K_i\otimes_k k'\) with the
kernel intersection defined over \(k'\); the analogous basis
maps identify \(A_i\otimes_k k'\) with the corresponding tail.
These maps carry the whole list to the whole list over \(k'\).
\end{theorem}

\begin{proof}
\label{thm:ivs-classification:proof}
For real reflections this is the argument of Vinberg
\citep[Proposition~19 and (41), pp.~1106--1107]{ivsVinberg}.
He takes the span of the reflecting vectors contained in \(W\)
and the common kernel of the remaining functionals. With his
convention \(b_j=a_j\), \(\alpha_j=-\varphi_j\) on the reflection
slice. We give the argument for the whole band \eqref{eq:ivs-data}.
In particular we allow a zero opposite a unit in the matrix.
This falls outside condition (C1) of \citep[p.~1098]{ivsVinberg}.

Since \((a_j\varphi_j)^2=\mu_j a_j\varphi_j\), the inverse of
\(\tau_j\) is \(I-(1+\mu_j)^{-1}a_j\varphi_j\). Hence
\[
 \tau_j W=W\quad\Longleftrightarrow\quad
 W\subset\ker\varphi_j\quad\text{or}\quad a_j\in W.
\]
Indeed, a nonzero value of \(\varphi_j(w)\) lets us recover
\(a_j\) by division from \(\tau_jw-w\). Either alternative
makes \(W\) stable under the operator and its inverse.

The equations of \(K_i\) are precisely
\eqref{eq:ivs-kernel-recurrence}. Starting with the free
coordinates in the statement and solving in decreasing order
gives a linear map \(R_i\) inverse to projection on both sides,
by uniqueness at every step. The free coordinates are untouched.

Now \(\tau_{j+1}a_j-a_j=a_{j+1}\). If no \(a_j\) belongs to
\(W\), then \(W\subset K_n\), a line. If \(a_0\in W\), then
\(V\subset W\), with \(E/V\) a line. These give the four
permanent members. In the remaining case write \(i+1\)
for the first root index in \(W\). We have
\[
 A_{i+1}\subset W\subset K_i,\qquad
 \dim A_{i+1}=n-i,\quad \dim K_i=n+1-i.
\]
There are only the two endpoints. Among the values
\(\varphi_j(a_l)\) with \(j\le i<l\), the only possible
nonzero one is \(\beta_i\). Thus the displayed inclusion of the
endpoints is equivalent to its vanishing, and in that case each
endpoint satisfies the invariance criterion for every \(j\).
The four permanent members satisfy it directly.

Conversely, stability of \(A_{i+1}\) forces
\(\beta_i a_i\in A_{i+1}\), hence \(\beta_i=0\).
If \(K_i\) is stable, the proper inclusion \(K_{i+1}\subsetneq K_i\)
shows that \(\varphi_{i+1}\) takes a nonzero value on \(K_i\).
Thus \(a_{i+1}\in K_i\), giving the same conclusion.

The recurrence is polynomial. Over \(k'\) the inverse of
\(K_i\otimes_k k'\to K_i(k')\), \(x\otimes s\mapsto sx\),
is \(y\mapsto\sum_{j=i}^n R_i(e_j)\otimes y_j\).
For \(A_i\) replace \(R_i(e_j)\) by \(a_j\). Field extension
preserves and reflects vanishing of the coefficients, so the
same proof exhausts the extended list.
\end{proof}

\begin{theorem}[All coincidences and the exact count]
\label{thm:ivs-counts}
For \(0\leq i\leq n\), we have \(A_i=K_i\) exactly when
\(\mu_i=0\) and every incident parameter is zero, meaning
\(\beta_{i-1}=0\) for \(i>0\) and \(\beta_i=0\) for \(i<n\).
These are all coincidences in \eqref{eq:ivs-complete-list}.
Put
\[
 z=\#\{i:0\leq i<n,\ \beta_i=0\},\quad
 c=\#\{i:0\leq i\leq n,\ \mu_i=0
       \text{ and every incident }\beta\text{ is zero}\}.
\]
The number of distinct invariant subspaces is
\begin{equation}
                       4+2z-c.
 \label{eq:ivs-exact-count}
\end{equation}
It is at most \(2n+4\). Equality holds exactly when every
\(\beta_i=0\) and every \(\mu_i\ne0\).
The upper bound is attained over every field having an element
outside \(\{0,-1\}\).
If all \(\mu_i=0\), the sharp bound is \(n+3\), attained
precisely when the nonzero edges form a matching.
This includes every admissible choice over \(\mathbb F_2\).

For \(n\geq2\) there are just four invariant subspaces if and
only if every \(\beta_i\ne0\). For \(n=1\) the all-zero tuple
also gives four, and these cases exhaust the possibilities.
\end{theorem}

\begin{proof}
\label{thm:ivs-counts:proof}
Both \(A_i\) and \(K_i\) have dimension \(n+1-i\).
Testing \(A_i\subset K_i\) on the tail basis leaves just
\(\varphi_i(a_i)=\mu_i\), \(\varphi_{i-1}(a_i)=\beta_{i-1}\)
and \(\varphi_i(a_{i+1})=\beta_i\), omitting nonexistent
indices. Vanishing gives equality by dimension. Each flag has
one member of that dimension and both candidates are selected
when they agree. Removing the \(c\) repetitions from the
\(4+2z\) entries gives \eqref{eq:ivs-exact-count}. Equality
in \(4+2z-c\le 2n+4\) requires \(z=n\) and \(c=0\),
equivalently all edges zero and all \(\mu_i\ne0\). Take all
\(\mu_i=t\) for any \(t\notin\{0,-1\}\) when possible.

If every \(\mu_i=0\), the \(c\) vertices are those missed by
all the \(n-z\) nonzero edges. Let \(b\) count the vertices
incident to two nonzero edges. Counting endpoints in \(2(n-z)\) counts the \(b\) vertices
twice and every other covered vertex once. Hence
\(c=n+1-2(n-z)+b\), and
\[
                   4+2z-c=n+3-b .
\]
This gives the matching assertion, including the empty matching.

For \(n\ge2\) a zero edge \(\beta_i\) supplies a space of
dimension between \(2\) and \(n\), namely \(A_{i+1}\) if
\(i<n-1\) and \(K_{n-1}\) if \(i=n-1\). The permanent
dimensions are \(0,1,n+1,n+2\). For \(n=1\), a zero edge
gives \(6-c\), equal to four precisely when both \(\mu_i=0\).

In particular, testing only interior edges in characteristic two,
as in the last case of corollary~(c) on scan~81, can miss a plane. Over \(\mathbb F_2\),
take \(n=2\) and all \(\mu_i,\beta_i\) zero.
The operators add respectively \(x_{-1}a_0\), \(x_0a_1\)
and \(x_1a_2\). Here \(z=2\), \(c=3\), and the list is
the strictly increasing chain
\[
 0\subsetneq ka_2\subsetneq ka_1\oplus ka_2
 \subsetneq V\subsetneq E.
\]
The strictness follows from the displayed basis, and the
classification proves that these five members exhaust the
invariant subspaces. For the two possible readings of the first
endpoint see Proposition~\ref{mf:prop-four}. The three coincident
pairs in this example account for three double points in
Theorem~\ref{mf:thm-fixed-scheme}.
\end{proof}

\begin{theorem}[Boundary coordinate and the irreducibility criterion]
\label{thm:ivs-irreducibility}
There is a unique vector \(u\in K_n\) with \(a_n\)-coordinate
one. Its coordinates satisfy
\begin{equation}
 u_n=1,\qquad u_{n-1}=-\mu_n,\qquad
 u_{i-1}=-\mu_i u_i-\beta_i u_{i+1}\quad(0\leq i<n).
 \label{eq:ivs-boundary-vector}
\end{equation}
The matrix \(C=(\varphi_i(a_j))_{0\leq i,j\leq n}\) has
diagonal \(\mu_i\), subdiagonal one and superdiagonal
\(\beta_i\). With \(\rho=u_{-1}\), we have
\begin{equation}
 \rho=(-1)^{n+1}\det C,
 \qquad
 V\text{ is irreducible} 
 \Longleftrightarrow 
 \rho\ne0\text{ and every }\beta_i\ne0.
 \label{eq:ivs-irreducibility}
\end{equation}
Here irreducible means that its only invariant subspaces are
\(0\) and \(V\).

For the reflection specialization \(\mu_i=-2\), we have
\(\rho=L_{n+1}(\beta_0,\ldots,\beta_{n-1})\), with the
continuant convention of Theorem~\ref{awc:thm-weighted-continuants}.
In characteristic two with every \(\beta_i\ne0\), the polar
radical on \(V\) is a one-dimensional fixed line for even
\(n\), and is zero for odd \(n\). In the even case its
isomorphism with \(k\) sends \(t\) to \(tu\); the inverse
is the \(a_n\)-coordinate.

Over \(k=\mathbb F_2[\zeta]/(\zeta^2+\zeta+1)\), the
choice \(n=2\), \(\beta_0=1\), \(\beta_1=\zeta\),
\(\mu_i=0\) gives a smooth projective quadric whose ambient
representation on \(V\) has the proper fixed line
\(k(\zeta a_0+a_2)\).
\end{theorem}

\begin{proof}
\label{thm:ivs-irreducibility:proof}
The recurrence and its inverse coordinate projection have
already been proved. They give \(K_n=ku\), and
\(K_n\subset V\) holds exactly when \(\rho=0\).
For \(\rho\ne0\), a vector \(tu\) lies in \(V\) exactly
when \(t\rho=0\), so \(K_n\cap V=0\).

Let \(D_i\) be the determinant of the suffix of \(C\) on
indices \(i,\ldots,n\), and let \(D_{n+1}=1\).
The first-row expansion of a suffix gives
\[
 D_n=\mu_n,\qquad
 D_i=\mu_iD_{i+1}-\beta_iD_{i+2}\quad(i<n).
\]
Indeed, deleting its first row and second column leaves the
entry one in the first column and the suffix on \(i+2,\ldots,n\);
the cofactor sign is negative. Induction in the coordinate
recurrence now gives
\(u_{i-1}=(-1)^{n-i+1}D_i\), including the terminal
coordinate \(u_n=D_{n+1}=1\). At \(i=0\) this is the
determinant identity in the statement.

A zero \(\beta_i\) supplies the nonzero proper invariant
tail \(A_{i+1}\subset V\). A zero \(\rho\) supplies the
fixed line \(ku\subset V\), also proper because
\(\dim V=n+1\geq2\). Conversely, with all \(\beta_i\ne0\),
Theorem~\ref{thm:ivs-classification} leaves only
\(0,E,K_n,V\) in the ambient list. The space \(E\) is
larger than \(V\), and \(\rho\ne0\) gives
\(K_n\cap V=0\). Thus the invariant subspaces contained
in \(V\) are exactly \(0,V\), proving both implications.

We give the precise specialization map used in the reflection
claim. The homomorphism
\[
 \mathbb Z[\mu_0,\ldots,\mu_n,\beta_0,\ldots,\beta_{n-1}]
 \longrightarrow\mathbb Z[\beta_0,\ldots,\beta_{n-1}],
 \qquad \mu_i\longmapsto-2,\quad\beta_i\longmapsto\beta_i,
\]
is surjective, has the inclusion of the \(\beta\)-polynomial
ring as a section, and has kernel generated by the
\(\mu_i+2\). Successive division by these monic linear
polynomials proves the kernel assertion. It extends to the
localization in the \(1+\mu_i\), whose images are \(-1\).
Under it, \(C=-T\), where \(T\) has diagonal two,
subdiagonal \(-1\) and superdiagonal \(-\beta_i\).
Thus \((-1)^{n+1}\det C=\det T=L_{n+1}\), by the exact
continuant definition already proved.

Put \(q_0=1\), \(q_i=\prod_{j<i}\beta_j\), and
\(D=\operatorname{diag}(q_0,\ldots,q_n)\). The invariant
quadratic form and its polar matrix are
\begin{equation}
 Q_V(x)=\sum_{i=0}^nq_ix_i^2-\sum_{i=0}^{n-1}q_{i+1}x_ix_{i+1},
 \qquad B_V=-DC.
 \label{eq:ivs-polar-matrix}
\end{equation}
The \(i\)th diagonal entry of \(-DC\) is \(2q_i\).
Its upper off-diagonal entry is
\(-q_i\beta_i=-q_{i+1}\), and its lower entry in row
\(i+1\) is \(-q_{i+1}\). These are the polar coefficients.
In particular \(B_V(x,a_i)=-q_i\varphi_i(x)\) and
\(Q_V(a_i)=q_i\), so the linear and quadratic terms in
\(Q_V(x+a_i\varphi_i(x))-Q_V(x)\) cancel. When all \(\beta_i\) are nonzero,
\(D\) is invertible. The kernel of \(C:V\to k^{n+1}\)
is \(K_n\cap V\), so the polar radical is precisely this
intersection. These maps identify it with \(ku\) for
\(\rho=0\), and with zero for \(\rho\ne0\).

In characteristic two, the matching formula of
Theorem~\ref{awc:thm-matching-parity} has diagonal weight zero.
On an odd number \(n+1\) of path vertices, there is no perfect
matching, so \(L_{n+1}=0\). On an even number of vertices,
there is exactly one perfect matching: the first vertex forces
the first edge, and induction forces the third, fifth and
subsequent odd-positioned edges. Its weight is
\(\beta_0\beta_2\cdots\beta_{n-1}\), which is nonzero.
This proves the asserted parity, together with the radical
description and its two inverse coordinate maps.

Finally, the polynomial \(t^2+t+1\) has no root in
\(\mathbb F_2\), so the specified quotient is a field.
For the stated parameters, the recurrence gives
\(u=(0,\zeta,0,1)\) in the ambient basis and
\[
 Q_V=x_0^2+x_1^2+\zeta x_2^2+x_0x_1+\zeta x_1x_2,
 \qquad Q_V(\zeta,0,1)=\zeta^2+\zeta=1.
\]
The homogeneous partial derivatives are
\[
 \partial_0Q_V=x_1,\qquad
 \partial_1Q_V=x_0+\zeta x_2,\qquad
 \partial_2Q_V=\zeta x_1.
\]
Their common ideal is \((x_1,x_0+\zeta x_2)\), and modulo
that ideal \(Q_V=x_2^2\). Hence the radical of the ideal
generated by \(Q_V\) and all its partial derivatives contains
every homogeneous coordinate. Its projective vanishing scheme
is empty. More explicitly, on the chart \(x_1=1\), the
derivative with respect to \(x_0\) is one. On the chart
\(x_2=1\), simultaneous vanishing of the two affine
derivatives forces \(x_1=0,x_0=\zeta\), at which the
equation has value one. On the chart \(x_0=1\), it forces
\(x_1=0,x_2=\zeta^{-1}\), at which the equation has
value \(1+\zeta^{-1}=\zeta\ne0\).
The principal opens where an affine derivative is invertible
therefore cover the hypersurface on every chart; each is a
standard smooth hypersurface algebra. This proves smoothness
with the same Jacobian criterion used in
Theorem~\ref{pqs:thm-smoothness}.
The vector \(u\) is fixed by all \(\tau_i\), and its line
is nonzero and proper in the three-dimensional space \(V\).
All assertions about this smooth example thus hold for the
same displayed form and operators.
\end{proof}

\paragraph{The spaces inside the hyperplane at infinity.}
\label{ivs:par-prefix}
Grothendieck's part~(d) starts on scan~81 and ends at the top
of scan~83. The marginal hypothesis \(\rho\ne0\) explains why
only one of the flags occurs there. Every \(K_i\) contains the
center \(K_n\), then outside \(V\). The nonzero proper invariant
subspaces of \(V\) are therefore exactly the tails \(A_{i+1}\)
for \(\beta_i=0\). They form a flag. For the general list compare \citep[Theorem~68.3, p.~348]{Hua2026}.

Here is a test that also works when the center lies in \(V\).
Write \(\Delta_j\) for the leading principal minor of size
\(j\) in \(C\), with \(\Delta_0=1\), and set \(\beta_n=0\).
If \(\beta_i=0\), the equations of \(K_i\) impose no
condition on the tail after \(i\). Applying the boundary
calculation to the chain ending at \(i\) gives
\[
  x_{-1}=(-1)^{i+1}\Delta_{i+1}x_i\quad\text{on }K_i.
\]
Thus one retains \(K_i\) inside \(V\) exactly when
\(\Delta_{i+1}=0\). This includes \(K_n\).

\begin{corollary}[Absence of invariant hyperplanes]\label{ivs:cor-hyperplane}
For \(n\ge2\) there is no invariant hyperplane in \(V\) precisely if
\[
 \beta_0\ne0\qquad\text{and}\qquad
 \bigl(\beta_1\ne0\ \text{or}\ \mu_0\mu_1-\beta_0\ne0\bigr).
\]
For a family of reflections over a ring this holds on every
geometric fiber precisely if \(\beta_0\) is a unit and
\((\beta_1,4-\beta_0)=(1)\).
\end{corollary}
\begin{proof}
The candidates of dimension \(n\) are \(A_1\) and \(K_1\).
The former requires \(\beta_0=0\), the latter \(\beta_1=0\)
and \(\Delta_2=0\). For reflections \(\Delta_2=4-\beta_0\).
Test the two ideals at every maximal ideal.
\end{proof}

This proves the test in the margin of scan~4 and on scan~82
\citep[scans~4, 19, 81--83]{GrothCote72} for the marked model.
Over \(\mathbb F_2\), take \(n=2\) and both edges one.
There is no invariant hyperplane in \(V\), yet the line
\(k(a_0+a_2)\) is fixed. The centers are independent.
The question on scan~19 therefore needs the additional
condition on \(\rho\) even with all edges nonzero.

\paragraph{Reducible actions without an invariant complement.}
\label{ivs:par-nonsplit}
Over \(\mathbb Q\) take reflections and \(\beta_0=0\).
For \(n=1\) the matrices on \(V\) are
\[
 \begin{pmatrix}-1&0\\0&1\end{pmatrix},\qquad
 \begin{pmatrix}1&0\\1&-1\end{pmatrix}.
\]
The only complement to \(ka_1\) stable under the first
is \(ka_0\), moved by the second. For \(n=2\) take
\(\beta_1=1\). The recurrence gives
\(u=6a_{-1}+3a_0+2a_1+a_2\). The six spaces in \(E\) are
\[
 0,\quad ku,\quad A_1,\quad V,\quad
 K_0=\langle 2a_{-1}+a_0,a_1,a_2\rangle,\quad E .
\]
Inside \(V\) only the plane \(A_1\) is nonzero and proper.
In particular there is no invariant line complementary to it.

\paragraph{Comparison with Coxeter representations.}
\label{ivs:par-hu}
For a complex generalized geometric representation with finite
pair orders and connected associated graph, Hongsheng Hu
\citep[Proposition~4.3, (4.2) and Theorem~4.5, pp.~17--19]{ucrHu}
propagates a reflection vector across irreducible dihedral pairs.
Every proper subrepresentation is fixed pointwise. His normalized
matrix has diagonal one, and its kernel is the common fixed
space. In our reflection basis over \(\mathbb C\), whenever
the data have that form, the normalized rows are
\(-\varphi_i|_V/2\), so the matrix is \(-C/2\). For instance,
with all edges one these are the simple reflections of type
\(A_{n+1}\) and its determinant is \((n+2)/2^{n+1}\), by the
continuant recurrence. The directed propagation at a zero edge
in the two examples above uses only the predecessor pairing.
\subsection{The complete field list and its exact projective interpretation}
\label{sec:ivs-source-list}
The source is scans~4, 19, 58, 73, 74 and 80--83. Scan~59 is read as in \S\ref{pdm:sf-dual-bases}
\cite{GrothCote72}.
We specify the map from the source projective notation to our
linear notation. A vector subspace \(W\subset E\) is sent to
\(\mathbf P_{\mathrm{lin}}(W)\); its homogeneous ideal in
\(\operatorname{Sym}(E^\vee)\) is generated by the annihilator
\(W^\perp\subset E^\vee\). The inverse sends a linear
projective subspace with degree-one ideal \(I_1\) to
\(I_1^\perp\subset E\). Extend a basis of \(W\) to one of
\(E\): the complementary coefficient functionals are a basis
of \(W^\perp\), so \((W^\perp)^\perp=W\).
Applying the same argument to \(E^\vee\) gives the other
identity composite. This includes \(W=0\), whose projective
space is empty. The two maps commute with the action of an
invertible linear operator because
\((gW)^\perp=(g^{-1})^*(W^\perp)\).

Under these mutually inverse maps, the source symbols are
\[
 h_i=\mathbf P(ka_i),\quad H_i=\mathbf P(\ker\varphi_i),
 \quad c=\mathbf P(K_n),\quad C=\mathbf P(V),
 \quad Z_i^\sharp=\mathbf P(A_{i+1}),\quad
 Z_i'=\mathbf P(K_i).
\]
The dimension convention is
\(\dim\mathbf P(W)=\dim W-1\), including dimension \(-1\)
for the empty space. Theorem~\ref{thm:ivs-classification}
proves the exact list stated on scan~80, with all admissible
diagonal parameters and in characteristic two.

The scan~80 margin and the continuation on scan~82 give
different membership signs. We follow the margin, as does the discussion in
\citep[Theorem~68.2, p.~347]{Hua2026}.
The coordinate evaluation is
\(\varphi_i(a_{i+1})=\beta_i\); hence the zero condition gives
\(h_{i+1}\in H_i\). The vertical intermediate inclusions
\(Z_i^\sharp\subset Z_i'\) in the scan~80 diagram are
likewise equivalent to \(\beta_i=0\), by evaluating all
\(\varphi_j\), \(j\leq i\), on \(a_{i+1},\ldots,a_n\).
The source's adjacent marginal equivalence already records this
condition, whereas the sentence introducing the entire diagram
says that no hypothesis on the \(\beta_i\) is imposed.
For example, over \(\mathbb F_2\), take \(n=2\),
\(\mu_0=\mu_1=\mu_2=0\), \(\beta_0=1\), \(\beta_1=0\).
Then \(a_1\in A_1\) and \(\varphi_0(a_1)=1\), so
\(A_1\not\subset K_0\). This explicit evaluation corrects
the intermediate vertical arrow while retaining the two
horizontal chains and the invariant-subspace list.

\subsection{Coincidences, four-space claims and the parity of the radical}
\label{sec:ivs-source-counts}
The count formulas are on scans~80--83. The coincidence conditions at
the top of scan~81 and the stated criterion for attaining
the upper bound are retained exactly by
Theorem~\ref{thm:ivs-counts}. Its count \(4+2z-c\) removes
precisely the equal pairs already described there.
The source's sufficient condition that all \(\beta_i\ne0\)
gives four invariant subspaces. Its later characteristic-two
reflection case requires only the interior parameters
\(\beta_i\ne0\) for \(0<i<n-1\). At \(n=2\), there are
no such interior indices. Taking all \(\mu_i,\beta_i\) zero
over \(\mathbb F_2\) also satisfies the written endpoint
implications. The proved five-member chain in
Theorem~\ref{thm:ivs-counts} is therefore a counterexample to
that weaker case. The source's stronger sufficient condition and its coincidence and maximum formulas are correct. Whether the general handwritten bound on the interior index is strict is uncertain; the counterexample uses the explicit reflection case and does not depend on it.

\leavevmode\phantomsection\label{sec:ivs-source-irreducibility}
In the French transcription used here, scan~83 (sheet~82)
opens with the end of part~(d). Part~(e) then requires
both \(\rho\ne0\) and all \(\beta_i\ne0\), as does the
crossed line on scan~81. The discussion of page~82 in
\citep[pp.~347--348]{Hua2026} describes a reading without
\(\rho\ne0\). Theorem~68.3 of the compilation includes this hypothesis for \(n\ge1\). For \(n=0\) the hyperplane is a line.
The mathematical criterion is the same in both treatments.
Theorem~\ref{thm:ivs-irreducibility} identifies the obstruction
as the common fixed line in \(V\) when \(\rho=0\).
For the marginal hypothesis on part~(d) see
\hyperref[ivs:par-prefix]{the calculation with leading minors}.

The parenthetical smoothness formulation on scan~83 assigns
the characteristic-two restriction to odd \(n\).
The displayed polar matrix in
\eqref{eq:ivs-polar-matrix} has size \(n+1\), and the proved
matching calculation shows a one-dimensional radical for even
\(n\), when every \(\beta_i\ne0\). For odd \(n\), the
unique perfect matching gives the nonzero determinant
\(\beta_0\beta_2\cdots\beta_{n-1}\).
The explicit \(\mathbb F_4\) example in the theorem has a
smooth quadric, a nonzero polar radical and a proper fixed line
for the same operators. Its coordinate equations prove each
property and its relation to the irreducibility criterion.

\subsection{The corresponding statements in the compilation}
\label{sec:ivs-source-credit}
For the full field list and its restriction to \(V\) see \citep[Theorems~68.2--68.3, pp.~347--348]{Hua2026}.
The scope paragraph on p.~349 sets the counts aside.

The basis map from its displayed linear model to ours sends
\(s_0\) to \(a_{-1}\) and each \(a_i\) to our \(a_i\).
Its inverse sends these same basis vectors back. Its defining
functionals correspond to \(\varphi_i\) because their values
on every basis vector agree with \eqref{eq:ivs-data}.
Consequently its center, infinity space and two families
correspond to \(K_n,V,A_{i+1},K_i\) by the projective maps
proved above.
Our proofs supply every coordinate inverse, coincidence count,
field-extension comparison, determinant specialization and
smooth example at the scopes explicitly printed here.

\section{Split pinning and the local primed criterion}
\label{sec:split-pinning}

Here \emph{strongly free} means that the column map of the displayed
finite family has a linear left inverse. Equivalently, the family is
independent and its span is a direct summand. A left inverse is chosen
when a projection is needed; no preferred complementary module is
implicit. This records the manuscript's later
\emph{strictement libre} convention, including its direct-summand
requirement \cite{GrothCote72}.

Let \(R\) be a commutative ring, \(E\) any \(R\)-module, and
\(n\geq0\). For \(0\leq i\leq n\), choose \(a_i\in E\) and
\(\phi_i:E\to R\), with \(\lambda_i=1+\phi_i(a_i)\) a unit. Put
\begin{equation}\label{eq:pinning-rank-one-inverse}
 \tau_i=I+a_i\phi_i,
 \qquad \tau_i^{-1}=I-\lambda_i^{-1}a_i\phi_i.
\end{equation}
The two products are the identity because
\((a_i\phi_i)^2=\phi_i(a_i)a_i\phi_i\).
For a chosen \(s_0\), define
\begin{equation}\label{eq:pinning-chain-scalars}
 \begin{gathered}
 s_{i+1}=\tau_i s_i,\qquad
 c_{-1}=\phi_0(s_0),\qquad c_i=\phi_{i+1}(a_i)\ (0\leq i<n),\\
 \nu_i=c_{-1}c_0\cdots c_{i-1}\quad(0\leq i\leq n).
 \end{gathered}
\end{equation}
The manuscript uses \(\lambda_i\) for this last product on scan~97;
our exact notation map is \(\lambda_i^{\rm source}\mapsto\nu_i\).
The present \(\lambda_i\) continues the earlier convention
\(1+\phi_i(a_i)\) for the invertible diagonal parameter. These two
assignments keep every scalar's definition explicit.

\begin{theorem}[The strong split-pinning equivalence]
\label{thm:split-pinning-equivalence}
The following conditions are equivalent over every \(R\) and \(E\).

\(\mathrm A\): the operators \(\tau_i,\tau_j\) commute when
\(|i-j|\geq2\); \(\tau_i s_0=s_0\) for \(i\geq1\); and
\((s_0,\ldots,s_{n+1})\) is strongly free.

\(\mathrm B\): \(\phi_j(a_i)=0\) when \(|i-j|\geq2\);
\(\phi_i(s_0)=0\) for \(i\geq1\);
\((s_0,a_0,\ldots,a_n)\) is strongly free; and \(\nu_n\) is a unit.

No separate surjectivity of the covectors is required. Under either
condition all factors \(c_j\) and all \(\nu_i\) are units, and
\begin{equation}\label{eq:pinning-orbit-coordinates}
 \phi_i(s_i)=\nu_i,
 \qquad s_j=s_0+\sum_{k<j}\nu_ka_k.
\end{equation}
Let \(N\) be the common span, with column maps \(C_a,C_s\) from
\(R^{n+2}\) for \((s_0,a_0,\ldots,a_n)\) and
\((s_0,\ldots,s_{n+1})\). Then \(C_s=C_aT\), where
\[
 T_{0j}=1,\qquad
 T_{kj}=\begin{cases}\nu_{k-1}&1\leq k\leq j,\\0&k>j,\end{cases}
 \quad(1\leq k\leq n+1).
\]
Writing \(d_0=1,d_j=\nu_{j-1}\), its inverse is
\begin{equation}\label{eq:pinning-triangular-inverse}
 \begin{aligned}
 (T^{-1}x)_i&=x_i/d_i-x_{i+1}/d_{i+1}&& (0\leq i\leq n),\\
 (T^{-1}x)_{n+1}&=x_{n+1}/d_{n+1}.&&
 \end{aligned}
\end{equation}
Chosen left inverses transport as \(r_s=T^{-1}r_a\),
\(r_a=Tr_s\), and \(C_sr_s=C_ar_a\).
The full-basis version is the same equivalence with \(N=E\),
through these actual inverse basis maps. All assertions and these
chosen-splitting maps commute with arbitrary scalar extension and
isomorphisms of the displayed data.
\end{theorem}

\begin{proof}\label{sec:proof-split-pinning-equivalence}
First assume \(\mathrm A\), and choose
\(r_s:E\to R^{n+2}\) with \(r_sC_s=I\). Put
\(\kappa_i=\phi_i(s_i)\). The recurrence gives
\(s_{i+1}-s_i=\kappa_i a_i\). Applying the \((i+1)\)-coordinate
of \(r_s\) yields
\[
 1=\kappa_i(r_s(a_i))_{i+1}.
\]
Thus \(\kappa_i\) is a unit, with the displayed second factor as
its inverse, over the given commutative ring. It follows that
\(a_i=\kappa_i^{-1}(s_{i+1}-s_i)\). Consequently the two spans
are equal. The triangular coordinate map with diagonal
\(1,\kappa_0,\ldots,\kappa_n\) has the inverse
\eqref{eq:pinning-triangular-inverse} with \(\nu_i\) replaced by
\(\kappa_i\). It transports the given left inverse to a left
inverse \(r_a\) for \(C_a\). In particular there are functionals
\(\ell_i:E\to R\) with \(\ell_i(a_j)=\delta_{ij}\) and
\(\ell_i(s_0)=0\).

For distant indices the difference of the two products is exactly
\begin{equation}\label{eq:pinning-commutator-difference}
 \tau_i\tau_j-\tau_j\tau_i
  =\phi_i(a_j)a_i\phi_j-\phi_j(a_i)a_j\phi_i.
\end{equation}
Applying \(\ell_i\) to this zero operator gives
\(\phi_i(a_j)\phi_j=0\). Evaluating on \(s_j\), whose image under
\(\phi_j\) is the unit \(\kappa_j\), gives \(\phi_i(a_j)=0\).
The \(\ell_j\)-calculation gives the other pairing zero. Similarly
\(\tau_i s_0=s_0\) implies \(a_i\phi_i(s_0)=0\), and \(\ell_i\)
gives \(\phi_i(s_0)=0\). Neither step assumed a strict covector.

Now \(\kappa_0=c_{-1}\). For \(i\geq1\), telescoping the orbit
recurrence and using the zeros just proved gives
\[
 \kappa_i=\phi_i\left(s_0+\sum_{k<i}\kappa_ka_k\right)
           =\kappa_{i-1}\phi_i(a_{i-1})
           =\kappa_{i-1}c_{i-1}.
\]
Hence \(\kappa_i=\nu_i\), so \(\nu_n\) is a unit. This proves
\(\mathrm B\) and \eqref{eq:pinning-orbit-coordinates}.

Conversely suppose \(\mathrm B\). A factor in a finite product that
is a unit is itself a unit: an explicit inverse for a factor is the
product of all other factors times the inverse product. In particular
\[
 \nu_i^{-1}=(c_i\cdots c_{n-1})\nu_n^{-1},
\]
with the empty product~\(1\) at \(i=n\). Induction, using the same
one-sided zero terms in the preceding calculation, gives
\eqref{eq:pinning-orbit-coordinates}. The matrix \(T\) follows.
If \(x=Ty\), then \(x_i/d_i=\sum_{j\geq i}y_j\) for
\(0\leq i\leq n+1\). Adjacent subtraction gives precisely
\eqref{eq:pinning-triangular-inverse}, and summing those differences
gives back each \(x_i/d_i\). Both matrix products are therefore the
identity. For any chosen \(r_a\), the map \(T^{-1}r_a\) is a left
inverse of \(C_s\). Thus the orbit family is strongly free. The
distant terms in \eqref{eq:pinning-commutator-difference} both vanish,
and \(a_i\phi_i(s_0)=0\) gives the required fixed starting vector.
This proves \(\mathrm A\).

The formulas \(r_s=T^{-1}r_a\) and \(r_a=Tr_s\) have identity
composites and give the same projection because \(C_s=C_aT\).
On \(N\) either column map is an isomorphism: its inverse is the
restriction of its left inverse. When \(N=E\), those are inverse
maps \(E\leftrightarrow R^{n+2}\), proving the full-basis assertion.

For \(R\to S\), send \(a_i,s_j\) to their tensors and extend
\(\phi_i\) by \(\phi_{i,S}(z\otimes x)=z\phi_i(x)\).
The maps \(S\otimes r_a,S\otimes C_a\), and the coordinate
identification \(S\otimes R^{n+2}\leftrightarrow S^{n+2}\), still
have identity composite. The entries of \(T,T^{-1}\), their
projection identity, and every operator formula become the displayed
formulas over \(S\); a unit and its actual inverse remain inverse.
This also proves the same statement for the orbit family. An
isomorphism of data sends every orbit term and every named column to
its counterpart; composing a chosen retraction with its inverse
transports that retraction. The restrictions to the common spans
have inverse coordinate maps \(C_a'C_a^{-1}\) and
\(C_a(C_a')^{-1}\). All naturality squares follow on the named
columns and the covectors. We have used actual tensor maps, not an
unproved Hom base-change isomorphism.
\end{proof}

\subsection{The initial spans and the previous normalized model}
\label{sec:pinning-flags-and-normalization}
Let \(N_i=R(s_0,a_0,\ldots,a_{i-1})\) for \(0\leq i\leq n+1\).
The upper-left triangular matrices above give exact inverse bases
\[
 N_i=R(s_0,\ldots,s_i).
\]
For \(j<i\), both \(\tau_j\) and the inverse in
\eqref{eq:pinning-rank-one-inverse} preserve \(N_i\), since their
added vector is a multiple of \(a_j\in N_i\). For \(j>i\),
\(\phi_j\) is zero on \(s_0,a_0,\ldots,a_{i-1}\), so the
restriction of \(\tau_j\) and its inverse is the identity.
These are the actual restriction maps proving
\(\tau_jN_i=N_i\) for \(j\ne i\).
For \(i\leq n\), \(\tau_i(s_i)=s_i+\nu_i a_i\) has nonzero
\(a_i\)-coordinate outside \(N_i\) when \(R\ne0\). The coordinate
inverse proves \(\tau_iN_i\ne N_i\). Over the zero ring the module
and every displayed map are zero; the inverse identities still hold,
and no strict non-equality is asserted.

The normalized factors are
\begin{equation}\label{eq:pinning-normalized-interface}
 u_i=\nu_i a_i,\qquad \psi_i=\nu_i^{-1}\phi_i,
 \qquad a_i=\nu_i^{-1}u_i,\qquad \phi_i=\nu_i\psi_i.
\end{equation}
With the units retained these maps are inverse, and
\(u_i\psi_i=a_i\phi_i\), so the operator on \(E\) is unchanged.
They give \(\psi_0(s_0)=1\),
\(\psi_i(u_{i-1})=1\), and \(u_i=s_{i+1}-s_i\).
Also \(\psi_i(u_i)=\phi_i(a_i)\) and
\(\psi_i(u_{i+1})=c_i\phi_i(a_{i+1})\).
The basis \((s_0,u_0,\ldots,u_n)\) and its inverse coefficient map
are exactly the earlier normalized pinned-model construction, now
on the common direct summand. In particular
\(c_i\phi_i(a_{i+1})\) is the reverse adjacent coefficient
\(\beta_i\) of Theorem~\ref{pin:thm-rigid-model} on this summand.

\subsection{Ordinary independence and the two spans}
\label{pin:sec-independent}

Suppose the orbit columns are independent. Can we recover the
directions by taking differences? Over \(\mathbb Z\), the example after Theorem~68.6 takes \(s_0=e_0,\ a_0=e_1,\ \phi_0=2e_0^*\). Division by \(2\)
would be needed to recover \(e_1\) from \(s_1-s_0\)
\citep[Theorem~68.6 and the example on p.~349]{Hua2026}.
There are two distinct issues here. A scalar may be cancellable
without being invertible, and a free submodule need not split.
We first measure what is lost through the scalars alone.

\begin{proposition}[The two spans]\label{pin:prop-independent}
In Theorem~\ref{thm:split-pinning-equivalence} replace strong
freeness in both lists by ordinary linear independence, and the
unit condition in \(\mathrm B\) by injectivity of multiplication by
\(\nu_n\) on \(R\). The resulting lists are equivalent.
Equation~\eqref{eq:pinning-orbit-coordinates} still holds. Writing
\(N_s\) and \(N_a\) for the respective spans of the orbit and
direction families, both including \(s_0\), we have
\begin{equation}\label{pin:eq-index}
 \begin{aligned}
 N_s&=Rs_0\oplus\bigoplus_{i=0}^n R\nu_i a_i
 \ \subseteq\ N_a=Rs_0\oplus\bigoplus_{i=0}^n Ra_i,\\
 N_a/N_s&\simeq\bigoplus_{i=0}^n R/(\nu_i),\qquad
 \det T=\prod_{i=0}^n\nu_i=\prod_{j=-1}^{n-1} c_j^{\,n-j}.
 \end{aligned}
\end{equation}
In particular the spans coincide exactly when \(\nu_n\) is a unit.
\end{proposition}

\begin{proof}
Assume the orbit conditions. Put \(\kappa_i=\phi_i(s_i)\).
Successive subtraction takes the orbit to the independent family
\(s_0,\kappa_0a_0,\ldots,\kappa_na_n\), since summation inverts
subtraction. Thus each \(\kappa_i\) is cancellable. To pass to the
unscaled family, multiply a relation
\(b s_0+\sum_i b_i a_i=0\) by \(P=\prod_i\kappa_i\).
The resulting coefficients on the independent family are
\(Pb\) and \(b_i\prod_{j\ne i}\kappa_j\). Cancellation gives
\(b=b_i=0\) for every \(i\).

For distant indices, evaluate
\eqref{eq:pinning-commutator-difference} at \(s_j\).
The coefficient of \(a_i\) is \(\phi_i(a_j)\kappa_j\), hence
\(\phi_i(a_j)=0\). Interchanging \(i,j\) gives the other zero.
Likewise \(a_i\phi_i(s_0)=0\) gives \(\phi_i(s_0)=0\) for
\(i\geq1\). The recurrence now gives \(\kappa_i=\nu_i\).
No coordinate functional on \(E\) was needed.

Conversely, the zero pairings give the commutations, the fixed
vector conditions and the same recurrence. Each \(\nu_i\) divides
the cancellable element \(\nu_n\), hence is cancellable. Scaling
each direction by \(\nu_i\) preserves independence, and summation
recovers the orbit. This proves the equivalence.
The quotient map reads off the coefficients of the \(a_i\)
modulo \(\nu_i\). Its inverse takes representatives \(b_i\) to
\([\sum_i b_i a_i]\), independent of the choices. The triangular
matrix \(T\) has diagonal \(1,\nu_0,\ldots,\nu_n\), in which
\(c_j\) occurs \(n-j\) times. This proves \eqref{pin:eq-index}.
\end{proof}

\paragraph{An integral gallery.}\label{pin:par-gallery}
For the two involutions
\[
 A=\begin{pmatrix}1&0&0\\2&-1&1\\0&0&1\end{pmatrix},
 \qquad
 B=\begin{pmatrix}1&0&0\\0&1&0\\0&1&-1\end{pmatrix}
 \quad\text{on }\mathbb Z^3,
\]
the directions are \(e_1,e_2\) and the covectors are
\((2,-2,1),(0,1,-2)\). Each covector is onto and takes value
\(-2\) on its own direction. Starting at \(s_0=e_0\), we have
\(s_1=As_0=e_0+2e_1\) and \(s_2=Bs_1=e_0+2e_1+2e_2\).
Here \(c_{-1}=2,\ c_0=1\). The determinant \(4\) gives the index.
The individual factors \(\nu_0=\nu_1=2\) tell us more.
The quotient is \((\mathbb Z/2)^2\), and all three orbit vectors
coincide modulo two.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=8mm,y=8mm]
 \draw[gray!28] (-1,-1) grid (3,3);
 \draw[->] (-1.35,0)--(3.75,0) node[right] {\(e_1\)};
 \draw[->] (0,-1.35)--(0,3.55) node[above] {\(e_2\)};
 \foreach \x in {-1,0,1,2,3}{
   \foreach \y in {-1,0,1,2,3}{
    \draw[gray,fill=white] (\x,\y) circle (1.45pt);
   }
 }
 \draw[very thick,->,shorten >=3pt] (0,0)--(2,0);
 \draw[very thick,->,shorten >=3pt] (2,0)--(2,2);
 \foreach \x in {0,2}{
   \foreach \y in {0,2}{\fill (\x,\y) circle (2.35pt);}
 }
 \node[below left] at (0,0) {\(\bar s_0\)};
 \node[below right] at (2,0) {\(\bar s_1\)};
 \node[above right] at (2,2) {\(\bar s_2\)};
 \begin{scope}[shift={(6.4,0.3)}]
   \node at (0.9,2.4) {Residues modulo \(2\)};
   \draw[gray!55] (0,0) rectangle (1.8,1.5);
   \fill (0,0) circle (2.35pt) node[below] {\((0,0)\)};
   \foreach \x/\y/\a/\b/\pos in {1.8/0/1/0/below,0/1.5/0/1/above,1.8/1.5/1/1/above}{
    \draw[gray,fill=white] (\x,\y) circle (1.45pt);
    \node[\pos] at (\x,\y) {\((\a,\b)\)};
   }
 \end{scope}
\end{tikzpicture}
\caption{The gallery in \(N_a/\mathbb Zs_0\). Its two steps generate
the filled sublattice. Each point on the right represents one coset
in \eqref{pin:eq-index}.}
\label{pin:fig-index}
\end{figure}

\paragraph{Independence after change of ring.}
Suppose the conditions of Proposition~\ref{pin:prop-independent}
hold. Over an \(R\)-algebra \(S\) the orbit remains independent if
and only if the direction columns including \(s_0\) remain
independent and the image of \(\nu_n\) is cancellable in \(S\).
Indeed the commutations, fixed vectors and zero pairings persist,
so the proposition applies over \(S\).

\begin{corollary}\label{pin:cor-pure}
Independence of the orbit over every \(R\)-algebra is equivalent
to \(\nu_n\) being a unit and the column map \(C_a\) being
universally injective, i.e., injective after tensoring with every
\(R\)-module. When \(E\) is finitely presented, these conditions
are equivalent to strong freeness of the orbit.
\end{corollary}

\begin{proof}
Taking \(S=R/(\nu_n)\) forces \(S=0\). For any module \(M\),
tensoring with the square-zero algebra \(R\oplus M\) tests the two
summands \(C_a\) and \(1_M\otimes C_a\) separately. This proves
necessity, and the criterion over \(S\) proves sufficiency.

If \(E\) is finitely presented then so is \(E/N_s\), since the
columns add only finitely many relations. Universal injectivity of
\(C_s\) allows the identity of \(E/N_s\) to lift through
\(E\to E/N_s\) \citep[Tags 058H and 058K, Theorem~10.82.3,
\textup{(1)} implies \textup{(5)}]{Stacks}. This section splits
the sequence. Conversely, a left inverse survives every tensor
product.
\end{proof}

For a finite locally free \(E\) it even suffices to test independence
in every residue field. In a local trivialization a maximal column
minor is then a unit near each point, giving a local left inverse
by projection onto its rows. After any base change these inverses
still prove injectivity locally, so the corollary applies.

\paragraph{A pure orbit without a retraction.}\label{pin:par-pure}
The finite presentation hypothesis has content even for one
involution. For the underlying subgroup we use the choice of
prime heights in \citet[Lemma~3.1, proof, second case]{pinFerraraTrombetti}
with \(X_1=\mathbb Z[1/3],\ X_2=\mathbb Z\) and primes \(3,2\).
Take the elements \(1,-2\) in these two groups. In the opposite
order of factors, with a starting coordinate adjoined, put
\[
 E=\mathbb Z\oplus\mathbb Z\oplus\mathbb Z[1/3],\qquad
 s_0=(1,0,0),\qquad a_0=(0,-2,1),\qquad
 \phi_0(z,x,y)=z+x.
\]
Then \(\nu_0=1\) and \(\lambda_0=-1\), so
\(\tau_0^2=I\). Over any ring \(S\) a relation
\(b s_0+d a_0=0\) gives \(b=0,\ 2d=0\) and \(d/1=0\)
in \(S[1/3]\). Thus \(3^k d=0\) for some \(k\), and
\((2,3^k)=1\) gives \(d=0\). Yet every homomorphism
\(E\to\mathbb Z\) kills the last summand by divisibility by all
powers of \(3\). Its value on \(a_0\) is even. A retraction onto
the orbit coordinates would give a functional taking
\(a_0=s_1-s_0\) to \(1\).

\subsection{An independent family with a strict covector}
\label{sec:weak-pinning-example}
Take \(R=\mathbb Z\), \(E=\mathbb Z^3\),
\(s_0=e_0\), \(a_0=e_1\), and \(\phi_0(x)=2x_0+x_2\).
Then
\[
 \tau_0(x_0,x_1,x_2)=(x_0,x_1+2x_0+x_2,x_2),
 \qquad
 \tau_0^{-1}(x_0,x_1,x_2)=(x_0,x_1-2x_0-x_2,x_2).
\]
The matrix is obtained from the identity by adding twice its first
row and its third row to its second row, so its determinant is~$1$;
the two displayed substitutions also directly give inverse maps.
The covector is onto because \(\phi_0(e_2)=1\). Nevertheless
\(\nu_0=2\), and \((s_0,s_1)=(e_0,e_0+2e_1)\) is only weakly
independent: a relation \(r e_0+t(e_0+2e_1)=0\) has \(2t=0\),
so \(t=r=0\).

Its span is \(N=\mathbb Ze_0+2\mathbb Ze_1\). The maps
\begin{equation}\label{eq:weak-pinning-quotient}
 E/N\longrightarrow(\mathbb Z/2)\oplus\mathbb Z,
 \quad[x]\longmapsto(x_1\bmod2,x_2),
 \qquad(\bar r,z)\longmapsto[re_1+ze_2]
\end{equation}
are well defined and inverse: changing \(r\) by~2 changes its vector
by an element of \(N\), and the difference from an arbitrary \(x\)
is its \(e_0\)-component plus an even \(e_1\)-component.
The class of \(e_1\) is nonzero and has order~\(2\). If \(N\) were a
direct summand, its quotient would be isomorphic to a submodule of
\(\mathbb Z^3\), which has no nonzero element killed by~2, as its
three coordinates show. Hence the family has no linear left inverse.
The extra variable \(x_2\) makes the covector surjective without
changing the orbit in the original plane.

\paragraph{Source and external proof credit.}
Grothendieck gives the triangular argument on cote~72,
scans~97--100, with the direct-summand convention explicit on
scan~104 \citep{GrothCote72}. The full-basis and general-module equivalences and the normalized classification are proved in \citep[Theorems~68.4--68.6, pp.~348--349]{Hua2026}.
Proposition~\ref{pin:prop-independent} answers the weaker
independence question raised by his example. It replaces the
unit test by cancellation and computes the quotient. His
classification and its applications to split frames retain
their unit hypotheses.
\subsubsection*{Strong freeness, the exact orbit index, and the split maps}
\label{sec:source-strong-pinning}
The source is cote~72, scans~93, 97--100 and~103--104
\cite{GrothCote72}. Physical~93 contains a large cancelled preliminary argument, a working stage.
The theorem on scan~97 gives the orbit, its span and the two
conditions, while scan~104 explicitly defines
\emph{strictement libre} by independence and the direct-summand
condition. Theorem~\ref{thm:split-pinning-equivalence} uses that
stated strong meaning. It proves each normalization factor a unit
by applying an actual left inverse to an orbit difference.
The source's product symbol \(\lambda_i\) on~97 is our \(\nu_i\);
its definition is transported by \eqref{eq:pinning-chain-scalars},
without identifying it with the earlier diagonal parameter
\(1+\phi_i(a_i)\).

The source's displayed orbit-span equality on~97 ends at
\(s_{i-1}\), although its preceding definition has
\(E_i=R(s_0,a_0,\ldots,a_{i-1})\). The exact equality proved in
Section~\ref{sec:pinning-flags-and-normalization} ends at \(s_i\).
Its forward map is the initial triangular column block and its
inverse is the adjacent-difference block from
\eqref{eq:pinning-triangular-inverse}. Already at \(i=0\), over a
nonzero ring, the first span contains the nonzero split vector
\(s_0\), whereas the literally empty list does not. This corrects the index. The overwritten \(E_{n=1}\) on~100 and other faint endpoint writing are uncertain. The span and restriction maps here have their stated explicit ranges. The compilation gives the exact full-basis and
general-module statements in Theorems~68.4 and~68.6, with the
normalization comparison in Theorem~68.5
\citep[\S68, pp.~348--349]{Hua2026}. For the coordinate maps
on the common summand see \eqref{eq:pinning-normalized-interface}.
\subsubsection*{The weak reading and the source's later strong convention}
\label{sec:source-weak-pinning}
The source comparison is the early use of \emph{libre} on cote~72, scan~97 and its explicit direct-summand specification on~104
\cite{GrothCote72}. Section~\ref{sec:weak-pinning-example}
gives the surjective-covector refinement. Its precise
quotient and inverse are \eqref{eq:weak-pinning-quotient}; the
nonzero class killed by~2 proves that this independent span does not
split. The plane example follows the strong criterion in the compilation \citep[Theorem~68.6, pp.~348--349]{Hua2026}.
Proposition~\ref{pin:prop-independent} gives the precise test
for ordinary independence. Formula~\eqref{pin:eq-index} records
the loss of span even when every scalar is cancellable.
\section{Local primed starts and their parameter scheme}
\label{sec:local-primed-starts}
Continue the notation of Section~\ref{sec:split-pinning}, now with
\(E\) free of rank \(n+2\). The primed conditions retain only the
upper half of the distant pairings:
\begin{equation}\label{eq:primed-start-conditions}
 \begin{gathered}
 \phi_j(a_i)=0\quad(i+2\leq j),\qquad
 \phi_j(x)=0\quad(1\leq j\leq n),\\
 (x,a_0,\ldots,a_n)\text{ is a basis},\qquad
 \phi_0(x)c_0\cdots c_{n-1}\in R^\times .
 \end{gathered}
\end{equation}
Here and below an empty product is~\(1\). We call such an \(x\) a
\emph{primed start}. The distinction between the two pairing lists
is expressed by the exact commutator in
Section~\ref{sec:one-sided-pinning-example}.

\begin{theorem}\label{thm:local-primed-starts}
Over a local ring, a primed start exists exactly when the following
four requirements hold: the direction family \((a_0,\ldots,a_n)\)
completes to a basis by one vector; the map
\(\Phi=(\phi_0,\ldots,\phi_n):E\to R^{n+1}\) is surjective;
\(\phi_j(a_i)=0\) for \(i+2\leq j\); and each
\(c_i=\phi_{i+1}(a_i)\), \(0\leq i<n\), is a unit.
The basis-completion requirement is equivalent to strong freeness
of the direction family, and surjectivity of \(\Phi\) is equivalent
to strong freeness of its dual covector family. The latter equivalence
holds over every ring for finite free \(E\).

More explicitly, over any ring choose a basis
\((v,a_0,\ldots,a_n)\) and assume the displayed upper zero pairings
and predecessor units. Put
\begin{equation}\label{eq:local-start-projection}
 \begin{gathered}
 U=R(a_0,\ldots,a_{n-1}),\qquad
 \Phi_1=(\phi_1,\ldots,\phi_n),\\
 H=(\phi_j(a_i))_{1\leq j\leq n,\,0\leq i<n},\qquad
 P=I-\iota_UH^{-1}\Phi_1,\qquad F=\ker\Phi_1,\\
 s=P(v),\qquad t=P(a_n),\qquad A=\phi_0(s),\qquad B=\phi_0(t).
 \end{gathered}
\end{equation}
The columns of \(\iota_U\) are \(a_0,\ldots,a_{n-1}\).
For \(n=0\), the inverse of the empty matrix is the unique map
between zero modules. Then
\[
 R^2\xrightarrow{\sim}F,\qquad (X,Y)\longmapsto Xs+Yt
\]
has inverse the \(v,a_n\)-coordinates in the specified basis.
The map \(\Phi\) is onto exactly when \((A,B)=R\), and the complete
primed-start functor is represented by
\begin{equation}\label{eq:primed-start-scheme}
 \operatorname{Spec}R[X,Y,(X(AX+BY))^{-1}].
\end{equation}
The correspondence is \((X,Y)\mapsto Xs+Yt\), with the preceding
coordinate inverse. All these maps commute with arbitrary scalar
extension. On \(D(A)\), \(s\) is a start; on \(D(B)\),
\(s+(1-A)B^{-1}t\) is a start. These opens cover when \(\Phi\)
is onto. A primed start over \(R_{\mathfrak p}\) extends to
\(R_f\) for some \(f\notin\mathfrak p\). In particular the locus
of points admitting a primed start is open, and the local criterion
gives Zariski-local starts without a choice of a global start.
\end{theorem}

\subsection{The complete inverse maps}
\label{sec:proof-local-primed-starts}
\begin{proof}
The zero ring has zero modules, unique maps and the unique zero
matrix identities; every required unit is its identity element.
Its spectrum is empty. The formulas below include it. Arguments
using a maximal ideal are made for a nonzero local ring.

First prove the two split-freeness comparisons. If a direction
column map \(C:R^{n+1}\to E\) has left inverse \(r\), then its
reduction over the residue field is injective. Complete its
\(n+1\) columns by a vector \(\bar v\) to a basis of the
\((n+2)\)-dimensional residual vector space and lift \(\bar v\)
to \(v\in E\). Relative to any chosen basis of \(E\), the square
column matrix \(K=(v,a_0,\ldots,a_n)\) has determinant outside the
maximal ideal. Hence
\(K^{-1}=(\det K)^{-1}\operatorname{adj}(K)\) is its two-sided
inverse. Conversely the last \(n+1\) coordinates of \(K^{-1}\)
are a left inverse of the direction columns. These are actual
completion and retraction maps; no canonical complement is selected.

Write \(W=R^{n+1}\). A right inverse \(J:W\to E\) of \(\Phi\)
gives the left inverse \(J^\vee:E^\vee\to W^\vee\) of
\(\Phi^\vee\). Conversely, a left inverse
\(K:E^\vee\to W^\vee\) gives
\begin{equation}\label{eq:covector-splitting-inverse}
 J=\eta_E^{-1}K^\vee\eta_W,\qquad \Phi J=I_W,
\end{equation}
where \(\eta_M(m)(\ell)=\ell(m)\). For a finite free module
with basis \(e_i\), the inverse of \(\eta_M\) sends a functional
\(z\) on \(M^\vee\) to \(\sum_i z(e_i^*)e_i\).
The evaluation identity proves that this inverse is independent of
the displayed basis. Transposing twice with these evaluation maps
recovers \(J\) or \(K\), so the two constructions on chosen
splittings are mutually inverse. Surjectivity of \(\Phi\) supplies
\(J\) by choosing one preimage of every standard basis vector of
\(W\). This proves the claimed covector equivalence over every ring.

The matrix \(H\) is upper triangular: its entry in row \(j\)
and column \(i\) is zero when \(j>i+1\), and its diagonal entries
are \(c_i\). For \(y=(y_1,\ldots,y_n)\), solve \(Hz=y\) by
\begin{equation}\label{eq:local-start-triangular-inverse}
 z_i=c_i^{-1}\left(y_{i+1}
       -\sum_{k=i+1}^{n-1}\phi_{i+1}(a_k)z_k\right),
 \qquad i=n-1,n-2,\ldots,0.
\end{equation}
Substitution gives every row of \(Hz=y\); applying the same descending
recursion to \(Hz\) recovers \(z\). Thus this is a two-sided inverse,
including the empty recursion. Since \(\Phi_1\iota_U=H\),
\(\Phi_1P=0\), \(P\iota_U=0\), \(P^2=P\), and \(P|_F=I_F\).
The exact decomposition maps are
\begin{equation}\label{eq:local-start-kernel-inverse}
 \begin{aligned}
 E&\longrightarrow F\oplus R^n,
 &x&\longmapsto(Px,H^{-1}\Phi_1x),\\
 F\oplus R^n&\longrightarrow E,
 &(f,z)&\longmapsto f+\iota_Uz.
 \end{aligned}
\end{equation}
The two compositions are the identity by the three preceding
relations. Subtracting \(\iota_Uz\) changes neither the
\(v\)-coordinate nor the \(a_n\)-coordinate. Every vector of \(F\)
therefore equals \(Xs+Yt\), with those coordinates \(X,Y\): apply
\(P\) to its original basis expansion. This proves both inverse
identities for \(R^2\simeq F\).

If \(\Phi\) is onto, lift \((1,0,\ldots,0)\); its preimage
belongs to \(F\), so \(AX+BY=1\) for its two coordinates.
Conversely choose \(p,q\in R\) with \(Ap+Bq=1\) and put
\(z_0=ps+qt\). For \((y_0,y')\in R\oplus R^n\), set
\begin{equation}\label{eq:full-covector-right-inverse}
 u=\iota_UH^{-1}y',\qquad
 J(y_0,y')=u+(y_0-\phi_0(u))z_0.
\end{equation}
Then \(\Phi_1J=y'\) and \(\phi_0J=y_0\), proving surjectivity
with a specified right inverse.

A vector \(x=Xs+Yt\) has first basis coordinate \(X\). The column
matrix \((x,a_0,\ldots,a_n)\), expressed in
\((v,a_0,\ldots,a_n)\), has determinant \(X\); it is invertible
exactly when \(X\) is a unit. The other scalar required in
\eqref{eq:primed-start-conditions} is
\((AX+BY)c_0\cdots c_{n-1}\), whose final factors are units.
Thus the start conditions are exactly
\(X\in R^\times\) and \(AX+BY\in R^\times\). Their product is
invertible exactly when both are, since the inverse of \(x\) when
\(xy\) is invertible is \(y(xy)^{-1}\). This gives
\eqref{eq:primed-start-scheme} on every \(R\)-algebra \(S\).
The map from a point \((X,Y)\) to its algebra homomorphism sends the
inverted generator to \((X(AX+BY))^{-1}\); the inverse reads the
images of \(X,Y\). These inverse descriptions also prove
representability as a functor, not just a description of its
\(R\)-points.

The two local sections have coordinates \((1,0)\) and
\((1,(1-A)B^{-1})\); their \(\phi_0\)-values are \(A\) and~1.
Their difference on the overlap is exactly
\((1-A)B^{-1}t\), and both are points of the same start scheme.
They need not be the same section. If \(R\) is local and
\((A,B)=R\), at least one of \(A,B\) is a unit, so one of these
sections gives a start.

Here is the three-candidate argument of
\citep[Theorem~68.7, p.~349]{Hua2026}.
Over the local ring let \(\pi\) denote the \(v\)-coordinate.
When \(\Phi\) is onto, \(s\) and \(z_0\) above supply elements
with \(\pi(s)=1\) and \(\phi_0(z_0)=1\). For any
\(s_1,z\in F\) with \(\pi(s_1)=1\), \(\phi_0(z)=1\), take
\(s_1\) when \(\phi_0(s_1)\) is a unit. Otherwise take \(z\)
when \(\pi(z)\) is a unit. In the remaining case both
\(\phi_0(s_1)\) and \(\pi(z)\) lie in the maximal ideal, so
\(\phi_0(s_1+z)=\phi_0(s_1)+1\) and
\(\pi(s_1+z)=1+\pi(z)\) are units. This proves the assertion
without an assumption on the size of the residue field.

For necessity of the local criterion, a primed start itself completes
the directions. Each predecessor scalar is a unit because it is a
factor of \(\nu_n\). In the domain basis
\((x,a_0,\ldots,a_{n-1})\), the restriction of \(\Phi\) to
these \(n+1\) columns is upper triangular with unit diagonal
\(\phi_0(x),c_0,\ldots,c_{n-1}\). Its descending-recursion inverse,
followed by these columns, is a right inverse of \(\Phi\).
The upper zero pairings are one of the defining conditions. This
establishes both directions of the local equivalence.

All constructions admit exact transport maps. For a ring map
\(R\to S\), send \(r^{-1}\) for each displayed unit to the inverse
of its image. The matrices, their finite recursions, and the formulas
for \(P,s,t,A,B\) then specialize entry by entry. In particular
\begin{equation}\label{eq:kernel-base-change-inverse}
 \begin{aligned}
 S\otimes_R F&\longrightarrow\ker(\Phi_{1,S}),
 &h\otimes f&\longmapsto h f_S,\\
 \ker(\Phi_{1,S})&\longrightarrow S\otimes_R F,
 &Xs_S+Yt_S&\longmapsto X\otimes s+Y\otimes t.
 \end{aligned}
\end{equation}
The already proved two-coordinate identities show these maps are
inverse. This kernel comparison uses the displayed splitting; it does
not require a general assertion that tensor products preserve kernels.
An isomorphism of the specified direction/covector/basis data intertwines
\(H,\iota_U,\Phi_1,P\) and hence every displayed map. If only the
completing vector changes to \(v'=rv+\sum h_i a_i\), with \(r\)
a unit, then
\[
 s'=rs+h_nt,\qquad t'=t,\qquad
 (X,Y)=(rX',h_nX'+Y').
\]
Its coordinate inverse is
\(X'=r^{-1}X\), \(Y'=Y-h_nr^{-1}X\), and
\(A'=rA+h_nB\), \(B'=B\). Substitution identifies the two
start functors and proves compatibility on overlapping choices of
completion; successive substitutions compose by matrix multiplication.
These equations also give the corresponding local sheaf maps.

Finally let a primed start be given over \(R_{\mathfrak p}\).
Write its finitely many coordinates as one vector divided by a common
\(d\notin\mathfrak p\). Each of the finitely many equations
\(\phi_j(x)=0\), and each required upper zero pairing, is an actual
zero in \(R_{\mathfrak p}\). Its numerator is therefore annihilated
by some element outside \(\mathfrak p\). Invert their finite product
along with \(d\). The determinant of the start-basis matrix and
\(\nu_n(x)\) are units in \(R_{\mathfrak p}\); write inverses as
fractions and invert their denominators and the finitely many factors
needed to make their product equalities true. The total product
\(f\notin\mathfrak p\) makes all equations and both unit identities
hold over \(R_f\). Its basis inverse is the adjugate divided by this
actual determinant. Restriction back to \(R_{\mathfrak p}\) recovers
the original coordinates and their inverse matrix.
For any \(R\)-algebra \(S\), the localization comparison is
\[
 S\otimes_R R_f\longleftrightarrow S_{f_S},\qquad
 h\otimes r/f^k\longmapsto hr_S/f_S^k,\qquad
 h/f_S^k\longmapsto h\otimes f^{-k}.
\]
The tensor balancing relation and the localization equivalence
relation make these maps well defined, and their pure-fraction
composites are the identity. Thus the extension and restriction maps
are compatible with arbitrary pullback. This argument uses equations
in the local ring, not only their reductions in its residue field.
\end{proof}

If the missing lower distant pairings also vanish, the primed start
satisfies condition~\(\mathrm B\) of Theorem~\ref{thm:split-pinning-equivalence}.
The common column maps and their inverses there give condition~\(\mathrm A\) and
its full flag conclusions. This is the precise interface to the
unprimed theorem.

\section{A one-sided start with a noncommuting distant pair}
\label{sec:one-sided-pinning-example}
Over \(\mathbb Q\), let \(E=\mathbb Q^4\),
\(a_0=e_1,a_1=e_2,a_2=e_3\), and
\[
 \phi_0=e_0^*+e_3^*,\qquad \phi_1=e_1^*,\qquad
 \phi_2=e_2^*,\qquad s_0=e_0.
\]
Each \(a_i\phi_i\) has square zero, so \(I-a_i\phi_i\)
is the inverse of \(\tau_i=I+a_i\phi_i\). Each matrix is a
shear adding to one coordinate a combination of other coordinates;
its determinant is~$1$ by expansion along the unchanged rows.
The last three coordinate maps split the direction columns, and
\[
 \Phi(x)=(x_0+x_3,x_1,x_2),\qquad
 J(y_0,y_1,y_2)=(y_0,y_1,y_2,0),\qquad \Phi J=I.
\]
The only upper distant condition is \(\phi_2(a_0)=0\), and
\(\phi_1(a_0)=\phi_2(a_1)=1\). Also
\(\phi_1(s_0)=\phi_2(s_0)=0\) and \(\phi_0(s_0)=1\).
The orbit is \(s_j=\sum_{k=0}^j e_k\) for \(0\leq j\leq3\).
Its column map sends \((y_0,y_1,y_2,y_3)\) to
\((y_0+y_1+y_2+y_3,y_1+y_2+y_3,y_2+y_3,y_3)\);
its inverse sends \(x\) to
\((x_0-x_1,x_1-x_2,x_2-x_3,x_3)\). Thus this is a genuine
primed start and an actual orbit basis.

The opposite pairing is \(\phi_0(a_2)=1\). Multiplying the two
rank-one operators gives
\begin{equation}\label{eq:one-sided-commutator-witness}
 \tau_0\tau_2-\tau_2\tau_0
 =a_0\phi_0(a_2)\phi_2-a_2\phi_2(a_0)\phi_0
 =e_1e_2^*.
\end{equation}
It takes \(e_2\) to the nonzero vector \(e_1\), so these two
operators do not commute. The maps just computed prove exactly
which missing pairing prevents application of the unprimed criterion.

\subsubsection*{The local primed criterion and its finite localization}
\label{sec:source-local-primed}
The source is cote~72, scans~103--106
\cite{GrothCote72}. The source develops the
full-basis version, then the local criterion through the kernel of
\(\phi_1,\ldots,\phi_n\). Its proof on~105 explicitly changes to
\(\overline{\mathrm B}'\). Theorem~\ref{thm:local-primed-starts}
preserves that one-sided primed scope and adds the opposite zero
pairings only through the exact application of
Theorem~\ref{thm:split-pinning-equivalence}.

In \eqref{eq:local-start-projection}--\eqref{eq:local-start-kernel-inverse}
the eliminated submodule is \(U=R(a_0,\ldots,a_{n-1})\),
of rank \(n\), leaving the two coordinates on \(v,a_n\).
This gives the codimension-one inclusion
\(U\subset R(a_0,\ldots,a_n)\) needed in the argument on
scan~106. It also specifies the endpoint independently of the
list extending to \(a_{n+1}\) and the repeated span there.

The proof of the local criterion in the compilation gives three choices of starting vector \citep[Theorem~68.7, p.~349]{Hua2026}.
The parameter scheme \eqref{eq:primed-start-scheme} identifies
the open where the two required values are units. Its coordinates
show how a start over a local ring spreads to a neighborhood.
The archive inventory dates the cote to 1978, without assigning
a date to every leaf.
\subsubsection*{The unprimed heading and the later primed proof}
\label{sec:source-one-sided-pinning}
The local proposition on scan~103 of cote~72 starts with an
unprimed heading, while scan~104 supplies only the upper distant
zero pairings and parenthetically says that these imply the entire
distant-zero family. Its subsequent proof on~105 explicitly uses the
primed condition \cite{GrothCote72}. Both
stages are retained. The mathematical obstruction is the exact map
\eqref{eq:one-sided-commutator-witness}, whose value on \(e_2\)
is \(e_1\). Every primed hypothesis and both split families are
proved in Section~\ref{sec:one-sided-pinning-example}; the opposite
pairing alone supplies this nonzero commutator.

For the unprimed conclusion one must also require
\(\phi_i(a_j)=0\) for \(i+2\leq j\). The local proof on
scan~105 works for the primed conclusion as it stands.
\section{Moved prefixes and rank-one powers}
\label{sec:flag-motion-and-powers}

\subsection{The moved prefix, with its graph coordinate}
\label{sec:moved-prefix}
We use Theorem~\ref{thm:split-pinning-equivalence} at its stated scope. Let \(R\) be a commutative ring, \(E\) an \(R\)-module, and let
\[
a_{-1}=s_0,a_0,\ldots,a_n
\]
be the given basis of a free direct summand of \(E\). Write
\(A_i=a_i\varphi_i\), \(\tau_i=I+A_i\).
The covectors satisfy the stated distant vanishings,
\(\varphi_i(a_j)=0\) for \(|i-j|\ge2\), and
\(\varphi_i(s_0)=0\) for \(i\ge1\). Put
\(d_i=\varphi_i(a_{i-1})\). We assume the unit condition
\(\nu_n=\prod_{i=0}^n d_i\in R^\times\), so each \(d_i\) is
a unit. The \(\tau_i\) are the given automorphisms.
Define
\[
N_{-1}=0,\qquad
N_i=\sum_{j=-1}^{i-1}Ra_j\quad(0\le i\le n+1).
\]
Then, for every \(0\le i\le n\),
\begin{equation}\label{eq:moved-prefix-identities}
 \tau_iN_i=N_{i-1}\oplus R(a_{i-1}+d_i a_i),\qquad
 \tau_iN_i\cap N_i=N_{i-1},\qquad
 \ker(A_i|_{N_i})=N_{i-1}.
\end{equation}
Moreover \(\ker A_i=\ker\varphi_i\) and
\(\operatorname{im}A_i=Ra_i\).

Indeed write \(x=x_0+r a_{i-1}\) uniquely, with \(x_0\in N_{i-1}\).
Distant vanishing gives \(\tau_i x=x_0+r a_{i-1}+rd_i a_i\).
The inverse from the displayed image to \(N_i\) sends this vector to
\(x_0+r a_{i-1}\). Since \(d_i\) is a unit, its \(a_i\)-coefficient
vanishes precisely when \(r=0\). These same coordinates prove the
intersection and the restricted kernel. A coordinate retraction
\(E\to R\) taking \(a_i\) to~1 proves that \(a_i r=0\) implies \(r=0\),
hence \(\ker A_i=\ker\varphi_i\). Finally
\(\varphi_i(d_i^{-1}a_{i-1})=1\), so
\(r a_i=A_i(rd_i^{-1}a_{i-1})\); this proves the image statement with
an explicit preimage.

The quotient coordinates are
\[
N_{i+1}/N_{i-1}\longrightarrow R^2,\qquad
[x_0+r a_{i-1}+s a_i]\longmapsto(r,s),
\]
with inverse \((r,s)\mapsto[r a_{i-1}+s a_i]\).
They send the moved quotient to the graph
\(G_i=\{(r,d_i r)\}\), whereas the quotient of
\(N_{i-1}\oplus Ra_i\) is the vertical line \(V_i=\{(0,s)\}\).
The exact abstract line isomorphism
\[
G_i\longrightarrow V_i,\quad (r,d_i r)\longmapsto(0,r),
\qquad
(0,r)\longmapsto(r,d_i r)
\]
does not identify their two inclusions in \(R^2\): their intersection
is zero, as the first coordinate of a vector in it must vanish.
Retaining \(a_{i-1}\) in the formula on scan~101 recovers the
inclusion of the graph.

All these maps are defined by the given split coordinate maps and unit
inverses. Under \(R\to S\), tensoring those inverse identities gives
the identical formulas over \(S\). Under an isomorphism of the marked
data, the map \(a_j\mapsto a'_j\), with the corresponding covectors,
carries every displayed submodule, graph and inverse to its primed
version. No assertion about tensoring an arbitrary nonsplit kernel is
needed.

\subsection{Every scalar term in the adjacent commutator}
\label{sec:adjacent-noncommutation}
For any two indices and \(r\in R\), multiplication of
\(I+a_i\varphi_i\) and \(I+a_j\varphi_j\) gives
\begin{align}
\tau_i\tau_j-r\tau_j\tau_i
={}&(1-r)I+(1-r)a_i\varphi_i+(1-r)a_j\varphi_j \notag\\
 &+\varphi_i(a_j)a_i\varphi_j
   -r\varphi_j(a_i)a_j\varphi_i.
\label{eq:full-scaled-commutator}
\end{align}
This is an equality of endomorphisms, with no cancelled scalar.
For \(j=i+1\), \(0\le i<n\), apply a proposed equality
\(\tau_i\tau_j=r\tau_j\tau_i\) to \(a_{i-1}\). The two sides are
\[
a_{i-1}+d_i a_i,\qquad
r(a_{i-1}+d_i a_i+d_i d_j a_j).
\]
Coordinate retractions first give \(r=1\), then \(d_i d_j=0\).
Over a nonzero ring this contradicts the invertibility of both factors.
In particular no reverse-pairing assumption
\(\varphi_i(a_{i+1})\in R^\times\) is needed.

The image calculation on scan~102 of cote~72
\citep{GrothCote72} gives a finer distinction. At \(r=1\),
\begin{equation}\label{pin:eq-adj-image}
 \operatorname{im}(\tau_i\tau_j-\tau_j\tau_i)
 =\varphi_i(a_j)R a_i\oplus R a_j,\qquad j=i+1 .
\end{equation}
Indeed, on \(a_{i-1},a_i\) the pair
\((\varphi_i,\varphi_j)\) has upper triangular matrix with unit
diagonal entries \(d_i,d_j\). Hence its two values vary
independently. Apply \eqref{eq:full-scaled-commutator} with \(r=1\).
The image is the full plane precisely for a unit reverse pairing,
and still contains \(R a_j\) when the reverse pairing vanishes.

The coefficient test with arbitrary \(r\) proves projective
noncommutation over every nonzero test
ring. Equality of the two projective automorphisms in the fppf quotient
would give, on an fppf cover, a unit scalar \(r\) relating the two
linear lifts. The preceding coefficient argument applies on every
nonzero member of the cover. Such a cover of a nonzero base has a
nonzero member, and hence gives a contradiction. Equivalently, on a
faithfully flat affine cover the coefficient equalities imply
\(1=0\), which descends by injectivity of the base map. The zero ring
has the unique empty-base comparison and is excluded from the
noncommutation assertion. The valid index range ends at \(i=n-1\);
there is no covector \(\varphi_{n+1}\) in these data.

\subsection{Integer powers and the image annihilator}
\label{sec:rank-one-powers}
\begin{theorem}\label{thm:rank-one-powers}
Let \(E\) be an \(R\)-module, \(a\in E\), \(\varphi:E\to R\) linear,
\(A=a\varphi\), \(\mu=\varphi(a)\), and
\(\lambda=1+\mu\in R^\times\). Put \(\tau=I+A\).
For \(m\in\mathbb Z\), define Laurent polynomials
\[
S_0(z)=0,\quad S_m(z)=\sum_{j=0}^{m-1}z^j\ (m>0),\quad
S_m(z)=-\sum_{j=m}^{-1}z^j\ (m<0).
\]
Then
\begin{equation}\label{eq:rank-one-laurent-powers}
\tau^m=I+S_m(\lambda)A,\qquad
\tau^{-1}=I-\lambda^{-1}A.
\end{equation}
The exact condition for a return is
\begin{equation}\label{eq:rank-one-order-annihilator}
\tau^m=I\quad\Longleftrightarrow\quad
S_m(\lambda)\in\operatorname{Ann}_R(\operatorname{im}A).
\end{equation}
For finite free \(E\), the functor on \(R\)-algebras imposing
\(\tau^m=I\) is represented by
\(R/(S_m(\lambda)A_{ij}:i,j)\), independently of the chosen basis.
Over a field, \(A=0\) gives order~\(1\). For \(A\ne0\) and \(\lambda\ne1\),
the order is exactly the multiplicative order of \(\lambda\).
For \(A\ne0,\lambda=1\), the order is the characteristic when positive
and is infinite in characteristic zero.
\end{theorem}

\begin{proof}\label{sec:proof-rank-one-powers}
The identity \(A^2=\mu A\) follows by evaluating both sides on \(x\):
\(a\varphi(a)\varphi(x)=\mu a\varphi(x)\).
Consequently
\[
(I+A)(I-\lambda^{-1}A)
=I+(1-\lambda^{-1}-\lambda^{-1}\mu)A=I,
\]
and the reverse product is the same. In the Laurent ring
\(\mathbb Z[z,z^{-1}]\), direct summation gives
\[
(z-1)S_m(z)=z^m-1,\qquad
S_{m+k}(z)=S_m(z)+z^mS_k(z),\qquad
S_{-m}(z)=-z^{-m}S_m(z).
\]
These identities hold for all integer indices, either by combining the
three finite-sum definitions or by multiplying by the nonzero divisor
\(z-1\) in the Laurent ring. Substitution is then valid in every \(R\);
no cancellation of \(\lambda-1\) in \(R\) is used. Because
\(1+\mu S_m(\lambda)=\lambda^m\),
\[
(I+S_mA)(I+S_kA)
=I+(S_m+S_k+\mu S_mS_k)A
=I+S_{m+k}A.
\]
At \(m=1\) this is \(\tau\); at \(m=0\) it is the identity; at \(-m\)
it supplies the inverse. This proves every integer power.

The endomorphism \(S_mA\) is zero exactly when its scalar coefficient
kills every vector in \(\operatorname{im}A\), proving the annihilator
criterion without a faithfulness hypothesis. In a finite free basis it
is zero after \(R\to S\) precisely when every
\(S_m(\lambda)A_{ij}\) maps to zero. A homomorphism
\(R/I_m\to S\) is then the unique factorization of \(R\to S\), and
conversely its composite kills those entries. These are inverse point
maps for the representing quotient. If \(A'=P^{-1}AP\), every entry
of \(S_mA'\) is an \(R\)-linear combination of entries of \(S_mA\);
using \(P\) rather than \(P^{-1}\) gives the reverse containment of
ideals. The representing quotient is therefore independent of basis.
After \(R\to S\) its coordinate algebra is
\((R/I_m)\otimes_R S\simeq S/I_mS\), via
\(\bar r\otimes s\mapsto\overline{rs}\), inverse
\(\bar s\mapsto\bar1\otimes s\). This is the actual base-change map;
no equality between arbitrary annihilator modules before and after
tensoring is asserted.

Now let \(R=k\) be a field and \(A\ne0\). Then \(a,\varphi\) are
nonzero. When \(\mu\ne0\), the inverse linear maps
\begin{equation}\label{eq:rank-one-field-splitting}
x\longmapsto\bigl(x-\mu^{-1}\varphi(x)a,\,
                         \mu^{-1}\varphi(x)\bigr),\qquad
(v,t)\longmapsto v+ta
\end{equation}
identify \(E\) with \(\ker\varphi\oplus k\).
Their composites are the identity because \(\varphi(a)=\mu\).
Under them \(\tau\) is \((v,t)\mapsto(v,\lambda t)\). This proves the
order assertion and all finite/infinite cases. The alternative second
coordinate \(\varphi(x)\) is related by
\((v,t)\mapsto(v,\mu t)\), inverse \((v,t')\mapsto(v,\mu^{-1}t')\);
both coordinates give the same diagonal action.
When \(\mu=0\), \(A^2=0\), and the already proved formula is
\(\tau^m=I+mA\). Since \(A\ne0\), this equals \(I\) exactly when
the integer \(m\) is zero in \(k\). The field-order statements follow.

An isomorphism \(f\) of rank-one data satisfying
\(f(a)=a'\) and \(\varphi'f=\varphi\) intertwines \(A,A'\).
It therefore intertwines every power formula and its inverse.
The displayed formulas also commute with arbitrary scalar extension,
using the actual tensor map \(a\otimes s\) and the extended functional
\(\varphi_S(x\otimes s)=\varphi(x)s\).
\end{proof}

Over \(\mathbb Q\), \(A=E_{12}\) is nonzero with \(A^2=0\), so
\(\lambda=1\) has every positive power~\(1\) but \(I+A\) has infinite order.
Over \(\mathbb Z/4\), \(A=2E_{12}\) has image \(2R e_1\) and
annihilator \(2R\). Thus \(I+A\ne I\) and \((I+A)^2=I\), exactly as
the annihilator criterion says.

Finally over \(\mathbb F_2\), put
\[
u=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
v=\begin{pmatrix}1&0\\1&1\end{pmatrix}.
\]
Both have order~\(2\). The ordered pair \((u,u)\) has product \(I\), of order~\(1\), whereas
\[
uv=\begin{pmatrix}0&1\\1&1\end{pmatrix},\quad
(uv)^2=\begin{pmatrix}1&1\\1&0\end{pmatrix},\quad
(uv)^3=I
\]
has order~\(3\). Thus the map sending an ordered pair to its two individual
orders has these two explicitly exhibited points in the fiber over
\((2,2)\), and the product-order map takes values~\(1\) and~\(3\) there.
These pairs already separate the two questions at the foot of
scan~95. The next section gives a product test for arbitrary
pairs, and a parameter scheme when the orbit is a basis.
\section{Orders of adjacent products over a ring}
\label{op:sec-orders}

Grothendieck's last two questions on cote~72, scan~95, ask for
the order of one pseudo-reflection and the order of a product
\citep{GrothCote72}. What must be added to the calculation on the
plane of the two directions? A product can return every vector of
the plane and still translate a point outside it. One more linear
factor will account for this motion.

\paragraph{Two arbitrary directions.}\label{op:par-general}
Write \(T=(I+a\phi)(I+b\psi)\) on an \(R\)-module \(E\).
Define \(U:R^2\to E\) and \(V:E\to R^2\) by
\[
 U(x,y)=xa+yb,\qquad V(z)=(\phi(z)+\phi(b)\psi(z),\psi(z)).
\]
Put \(M=I_2+VU\) and, to distinguish the geometric sum from the
trace recurrence of \eqref{rf:eq-period-recurrence}, write
\(G_m(X)=1+X+\cdots+X^{m-1}\) for \(m\geq1\).
Then
\begin{equation}\label{op:eq-two-maps}
 T=I+UV,\qquad TU=UM,\qquad T^m-I=U G_m(M)V .
\end{equation}
The first identity is the expansion of the product. The second
follows by composition, and the third by summing \(T^j(T-I)\).
This is a test for a return even if \(U\) has a kernel or \(V\)
has small image. For example, when \(b=a\) the two columns of
\(U\) agree, so one must test the sum of the two output coordinates
times \(a\). Over a general ring it matters which maps surround
\(G_m(M)\).

\begin{theorem}[The cubic for a marked pair]\label{op:thm-cubic}
Take the full-basis model of Theorem~\ref{pin:thm-rigid-model}.
For \(0\leq i<n\) put \(T_i=\tau_i\tau_{i+1}\) and
\begin{equation}\label{op:eq-coeff}
 t_i=\lambda_i+\lambda_{i+1}+\beta_i,\qquad
 d_i=\lambda_i\lambda_{i+1},\qquad q_i(X)=X^2-t_iX+d_i.
\end{equation}
Here \(d_i\) denotes the determinant on the direction plane.
Over every commutative ring the ideal of polynomials annihilating
\(T_i\) is generated by \((X-1)q_i(X)\). Consequently
\begin{equation}\label{op:eq-return}
 [T_i]^m=1\quad\Longleftrightarrow\quad T_i^m=I
 \quad\Longleftrightarrow\quad q_i\mid G_m
 \quad\text{in }R[X].
\end{equation}
The brackets mean the projective action on the whole space.
The return on the direction plane alone is equivalent to
\(q_i\mid X^m-1\).
\end{theorem}

For involutions the cubic and the divisibility criterion are proved in \citep[Theorems~66.3(2) and~66.4(1),
pp.~340--342]{Hua2026}. We use the cyclic-vector argument of that proof for
arbitrary unit diagonal parameters. This permits \(d_i\ne1\),
and gives the full annihilator ideal in the same calculation.

\begin{proof}\label{op:proof-cubic}
Write \(w=a_{i-1}\), with \(a_{-1}=s_0\). The image of \(T_i-I\)
lies in \(P=Ra_i\oplus Ra_{i+1}\). In this basis the restriction
of \(T_i\) to \(P\) is the matrix of \eqref{apt:eq-products},
\[
 M_i=\begin{pmatrix}
 \lambda_i+\beta_i&\beta_i\lambda_{i+1}\\
 1&\lambda_{i+1}
 \end{pmatrix}.
\]
It satisfies \(q_i(M_i)=0\), and \(a_i,M_i a_i\) form a basis of
\(P\) by the unit entry in the lower left. Thus no polynomial
of degree less than two except zero can annihilate \(M_i\).

Since \(\phi_i(w)=1\) and \(\phi_{i+1}(w)=0\),
\[
 (T_i-I)w=a_i,\qquad (T_i^2-T_i)w=M_i a_i .
\]
Hence \(w,T_iw,T_i^2w\) are a basis of \(Rw\oplus P\). Now
\(q_i(T_i)(T_i-I)=0\) on all of \(E\). Divide an annihilating
polynomial by this monic cubic and apply the remainder to \(w\).
All three coefficients vanish. The same division on \(P\) uses
the monic quadratic. Finally \(X^m-1=(X-1)G_m(X)\), and a monic
factor can be cancelled even over a ring with zero divisors.

If the projective power is the identity, the linear power is
locally scalar in the fppf topology. Its action on \(E/P\) is
the identity. The class of \(w\) is a basis member there, so
the scalar is \(1\). Equality descends, proving the projective
assertion.
\end{proof}

\paragraph{A return on the plane only.}\label{op:par-plane}
Over \(\mathbb Z[\mathrm i]\), with \(\mathrm i^2=-1\), take
\(\lambda_0=\lambda_1=\mathrm i,\ \beta_0=-2\mathrm i\).
Both operators have order four by \eqref{eq:rank-one-laurent-powers}
and their action on their own directions. Here \(q_0=X^2-1\).
The plane returns after two steps, while
\[
 (T_0^2-I)s_0=(1-\mathrm i)a_0+a_1 .
\]
The right side is fixed by \(T_0\), so each further pair of steps
adds the same nonzero vector. In characteristic zero the full
product has infinite order. On reduction by \(1+\mathrm i\) the
cubic becomes \((X-1)^3\), giving order four on the whole space
and two on the plane.

\paragraph{Reading the order over a field.}\label{op:par-field}
Over an algebraic closure, let \(e\) be the largest multiplicity of
a root of the \emph{cubic}, and let \(b\) be the least common
multiple of the orders of its roots. A root of infinite order
forces infinite order of \(T_i\). Otherwise the order in
characteristic \(p>0\) is
\begin{equation}\label{op:eq-wild}
 b\,p^h,\qquad h=\min\{j\geq0:p^j\geq e\}.
\end{equation}
Indeed, for \(p\nmid c\), \(X^{cp^j}-1=(X^c-1)^{p^j}\)
and \(X^c-1\) has simple roots. Each finite root order is prime
to \(p\). In characteristic zero the order is \(b\) for \(e=1\)
and infinite otherwise. Division by a monic polynomial commutes
with field extension, so these tests work over the original field.

\subsection{The scheme of marked chains}
\label{op:sec-chain}

Fix positive integers \(m_0,\ldots,m_{n-1}\).
We first impose only the relations \(T_i^{m_i}=I\).
For \(m\geq3\) let \(C_m\) be the quotient of
\(\mathbb Z[t,d]\) by the two coefficients of the remainder of
\(G_m(X)\) upon division by \(X^2-tX+d\). Its points specify a
monic quadratic divisor of \(G_m\). The other factor is recovered
by monic division, and the product of the two constant terms
is \(1\), so \(d\) is a unit.

\begin{theorem}\label{op:thm-chain}
For all \(m_i\geq3\), the scheme of pinned full-basis systems
satisfying the product relations is
\begin{equation}\label{op:eq-chain}
 \mathbf G_m\times_{\mathbb Z}
 \prod_{i=0}^{n-1}\operatorname{Spec} C_{m_i},
\end{equation}
where the product is over \(\mathbb Z\). It is finite free of
rank \(\prod_i\binom{m_i-1}{2}\) over the first coordinate
\(\lambda_0\). If some \(m_i\leq2\), the scheme is empty.
A simultaneous requirement \(\tau_j^{r_j}=I\), \(r_j\geq1\),
adds just the equation \(G_{r_j}(\lambda_j)=0\) for that \(j\).
\end{theorem}

\begin{proof}
The forward map reads \(\lambda_0\) and the coefficients
\eqref{op:eq-coeff}. In the other direction, work along the chain by
\begin{equation}\label{op:eq-iterate}
 \lambda_{i+1}=d_i/\lambda_i,\qquad
 \beta_i=t_i-\lambda_i-\lambda_{i+1}.
\end{equation}
All entries exist, including over a nonreduced base. These maps
are inverse by substitution. The rigid classification of
Theorem~\ref{pin:thm-rigid-model} identifies the resulting data with
the marked systems, and \eqref{op:eq-return} gives exactly the
relations. For \(m<3\) a monic quadratic cannot divide \(G_m\)
over a nonzero ring. For a single generator, evaluation on
\(a_{j-1}\) gives \((\tau_j^{r_j}-I)a_{j-1}=G_{r_j}(\lambda_j)a_j\).
This tests the entire endomorphism by
\eqref{eq:rank-one-laurent-powers}.

For \(m>3\), the algebra \(C_m\) is the factorization ring of
\(G_m\) in degrees \(2,m-3\) in the sense of
\citet[Proposition~3.11(a)--(b), p.~15]{opSamSnowden}.
We apply their result over \(\mathbb Z\) and then change base.
Here is the rank argument in this case. Order the \(m-1\) roots
formally, adjoining one root at a time by a monic equation and
dividing out its linear factor. The resulting splitting algebra
is free over \(\mathbb Z\) of rank \((m-1)!\).
Equivalently first choose the quadratic, then order the roots of
that factor and of the complementary factor separately. The two
constructions are inverse on points over any ring, by taking the
first two roots together or concatenating the two lists. Thus the
same algebra is free over \(C_m\) of rank \(2(m-3)!\).
As an abelian group \(C_m\) is a direct summand of a finite free
group, hence free, of rank \(\binom{m-1}{2}\). For \(m=3\)
the sole quadratic is \(G_3\) itself. Taking the tensor product of
the indicated bases gives the rank in the theorem.
\end{proof}

\paragraph{Closure, exact orders and other relations.}
For each prescribed power also required to be the exact order in
every geometric fiber, remove the closed return loci for its proper
divisors. It suffices to remove the loci for \(m/\ell\) with
\(\ell\) prime dividing \(m\), since every proper divisor divides
one of these. On an arbitrary base we still impose the original
power relation on the base itself. The distinction is visible in
Examples~\ref{rf:ex-period-nilpotent-scope}
and~\ref{rf:ex-period-disconnected-scope}.

In the involutive case \(\lambda_i=-1\), we have \(d_i=1\)
and \(t_i=\beta_i-2=\alpha_i\). Thus the slice of the quadratic
divisor scheme with \(d_i=1\) has the single equation
\(F_{m_i}(t_i)=0\) of Proposition~\ref{rf:prop-ring-pinned}.
Indeed the two tests are equivalent over every ring, so applying
each to the other's universal quotient gives equality of the
ideals. In particular the family in Chapter~\ref{ch:regular}
keeps its own order equations.

For a real reflection representation in the convention of
\citet[Definitions~3.1--3.3, (3.2)--(3.3), p.~15]{DGKLMReflectionConventionC7},
the off-diagonal Cartan product for a finite edge of label
\(m>2\) is \(4\cos^2(\pi/m)\). With the predecessor pairing
normalized to \(1\), our two Cartan entries are
\(-1,-\beta_i\). Their product gives
\(t_i=\beta_i-2=2\cos(2\pi/m)\) in that case.
For the complex dihedral representations on the two directions
compare \citet[Lemma~3.2, p.~10]{ucrHu}.
These comparisons use involutions. The marked scheme
\eqref{op:eq-chain} allows arbitrary unit diagonal parameters.
It prescribes local relations along a chain. A specified group
quotient adds its kernel relations as in
\S\ref{std:sec-forget}. Faithful incidence and finiteness of the
generated group are separate questions.

\subsection{A family supported in characteristic two}
\label{op:sec-fifth}

The freedom of the product parameters in Theorem~\ref{op:thm-chain}
can disappear when individual powers are prescribed.

\begin{example}\label{op:ex-255}
For \(n=1\) impose
\[
 \tau_0^2=\tau_1^5=(\tau_0\tau_1)^5=I.
\]
The marked scheme is \(\operatorname{Spec}\mathbb F_{16}\).
All three orders are exact over every nonzero test ring
admitting a point.
\end{example}

\begin{proof}
Write \(d=\lambda_0\lambda_1\) and \(q=X^2-tX+d\).
The first two relations give \(\lambda_0=-1\) and
\(G_5(\lambda_1)=0\), hence \(\lambda_1^5=1\).
The determinant of the product gives \(d^5=1\), whereas
\(d^5=-\lambda_1^5=-1\). Thus \(2=0\) in the parameter ring
itself and \(d=\lambda_1\). We have a map from
\[
 K=\mathbb F_2[D]/(D^4+D^3+D^2+D+1),\qquad D\longmapsto d .
\]
This is a field of order \(16\), since the four nontrivial fifth
roots form one orbit under squaring.

Over \(K\) the polynomial \(G_5\) has the four distinct roots
\(D,D^2,D^3,D^4\). Its monic quadratic factors correspond to
unordered pairs of these roots, including scheme-theoretically.
To see this over a local \(K\)-algebra, reduce \(q\) and the
complementary factor modulo the maximal ideal. At each root
exactly one factor reduces to zero. The other evaluates to a unit,
so the first actually vanishes there. The two roots assigned to
\(q\) have unit difference, hence determine \(q\) by subtraction
of the two evaluation equations. This works at every localization,
including in the presence of nilpotents.

Only the pair \(d^2,d^4\) has product \(d\). Thus
\[
 t=d^2+d^4,\qquad
 \lambda_0=1,\quad \lambda_1=d,\quad
 \beta_0=t-1-d=d^3 .
\]
Conversely these data over \(K\) give the required quadratic
factor and both individual equations. The two substitutions fix
all generators, proving the claimed isomorphism. The displacements
of the generators have a unit entry, as does that of the product
on \(s_0\). None is the identity over a nonzero ring. Since the
exponents are prime, the orders are exact.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \node (a) at (-2.2,1.05) {\(\{1,2\}\)};
 \node (b) at (2.2,1.05) {\(\{2,4\}\)};
 \node (c) at (2.2,-1.05) {\(\{3,4\}\)};
 \node (d) at (-2.2,-1.05) {\(\{1,3\}\)};
 \draw[->] (a)--node[above]{\(3\)} (b);
 \draw[->] (b)--node[right]{\(1\)} (c);
 \draw[->] (c)--node[below]{\(2\)} (d);
 \draw[->] (d)--node[left]{\(4\)} (a);
 \node at (0,0) {\(\{r,s\}\mapsto\{2r,2s\}\)};
 \node at (5.4,0.65) {\(\{1,4\},\ \{2,3\}\)};
 \node at (5.4,0) {\(d=1\)};
 \node at (5.4,-0.65) {\(G_5(d)=1\)};
\end{tikzpicture}
\caption{The six quadratic factors in characteristic two. Fix
a primitive fifth root \(\zeta\). A pair records the exponents
of the roots of \(q\) modulo five. An arrow squares both roots,
and its label gives the exponent of the determinant at its
\emph{source}. The four surviving pairs in
Example~\ref{op:ex-255} form a single Frobenius orbit.}
\label{op:fig-fifth}
\end{figure}
\section{The moved prefix and the scaled commutator in the manuscript}
\label{sec:source-flag-motion}
On cote 72, physical pages 101--102 (manuscript folios 100--101),
the moved-prefix calculation omits the original \(a_{i-1}\) term.
The graph in \eqref{eq:moved-prefix-identities} gives its exact replacement.
Its abstract isomorphism with a vertical line does not identify their
inclusions in the two-dimensional quotient: the two lines have zero
intersection. In the scaled commutator, \eqref{eq:full-scaled-commutator}
retains the three \((1-r)\) terms. The coefficient argument proves the
stated projective noncommutation for \(0\leq i<n\) without an additional
reverse-pairing unit. For \(r=1\), the triangular argument on scan~102 gives the
image \eqref{pin:eq-adj-image}. A unit reverse pairing is needed
for the whole plane, while noncommutation follows already from
the predecessor units. In (25) on scan~101 the last available
pair is indexed by \(n-1\). Overwritten endpoints and
cancellations remain uncertain.
\section{The four questions on pseudo-reflections}
\label{sec:source-rank-one-orders}
The power line of cote~72, scan~94 (folio~93), breaks off after
the scalar polynomial. Equation~\eqref{eq:rank-one-laurent-powers}
specifies the operator multiplying it. In particular a split
direction and a surjective covector make \(\lambda=-1\) equivalent
to \(\tau^2=I\), including in characteristic two. In general
\eqref{eq:rank-one-order-annihilator} retains the annihilator of
the image.

Scan~95 asks in turn about stability, commutation, the order of
one operator and the order of two in product
\citep[scans~94--95]{GrothCote72}. For a subbundle \(L\subset E\),
stability under \(I+a\phi\) means that
\(L\xrightarrow{\phi}R\xrightarrow{\bar a}E/L\) vanishes,
locally in a rank-one presentation. The inverse formula gives
the same test. For commutation, the difference
\eqref{eq:pinning-commutator-difference} works for any pair.
For projective commutation one must allow the scalar in
\eqref{eq:full-scaled-commutator} on a cover.
For orders use Theorem~\ref{thm:rank-one-powers} and
\eqref{op:eq-two-maps}. To test a projective return in the last
formula, require its right side to be a scalar multiple of \(I\)
locally. Adding \(I\) then recovers the invertible power.
The scheme in Theorem~\ref{op:thm-chain} answers the simultaneous
order question with a full marked frame. Realizing a given
incidence structure imposes the further conditions of
Proposition~\ref{rf:prop-ring-faithful-open} in the involutive case.
\chapter{Quadratic characteristic classes and conic obstructions}
\label{ch:quadratic-characteristic-classes}
The arguments use Kummer theory, the Whitney formula, Clifford algebras
and explicit residue maps at their stated coefficient hypotheses.
\section{The fully scaled Whitney recursion}
\label{sec:scaled-whitney-recursion}

Let \(R\) be a commutative ring in which \(2\) is invertible.
Fix units \(\beta_0,\ldots,\beta_{n-1}\), put
\(q_0=1\), \(q_i=\beta_0\cdots\beta_{i-1}\), and on the free module
with basis \(a_0,\ldots,a_n\) put
\begin{equation}\label{eq:whitney-weighted-form}
q\!\left(\sum_{i=0}^n x_i a_i\right)
 =\sum_{i=0}^nq_i x_i^2-\sum_{i=0}^{n-1}q_{i+1}x_i x_{i+1}.
\end{equation}
Use the tail continuants
\[
D_{n+1}=1,\quad D_n=2,\quad
D_i=2D_{i+1}-\beta_iD_{i+2}\quad(0\le i<n),
\]
and suppose these named \(D_i\) are units. These are precisely the
localizations used in the displayed inverse maps below.

\begin{theorem}\label{thm:scaled-whitney-recursion}
Define \(f_n=a_n\), and recursively
\begin{equation}\label{eq:whitney-orthogonal-basis}
 f_i=a_i+h_if_{i+1},\qquad h_i=D_{i+2}/D_{i+1}\quad(i<n).
\end{equation}
These vectors are an orthogonal basis and
\[
q(f_i)=d_i=\frac{q_iD_i}{2D_{i+1}}\quad(0\le i\le n).
\]
Its complete coordinate inverse is \(a_i=f_i-h_if_{i+1}\) for \(i<n\),
and \(a_n=f_n\).

For \(n\ge1\), let \(q_{\mathrm{lower}}\) be the same normalized
weighted form with parameters \(\beta_1,\ldots,\beta_{n-1}\), on a
basis \(e_0,\ldots,e_{n-1}\). The map \(J(e_i)=a_{i+1}\) gives
\(qJ=\beta_0q_{\mathrm{lower}}\), and the exact orthogonal splitting is
\begin{equation}\label{eq:fully-scaled-whitney}
(E,q)\simeq
\left(R,\left\langle\frac{D_0}{2D_1}\right\rangle\right)
\perp(E_{\mathrm{lower}},\beta_0q_{\mathrm{lower}}).
\end{equation}
For a field of characteristic different from~2, Milnor's Whitney
invariant therefore satisfies
\[
 w(q)=\prod_{i=0}^n(1+\{d_i\})
 =\left(1+\left\{\frac{D_0}{2D_1}\right\}\right)
       w(\beta_0q_{\mathrm{lower}}).
\]
The same formulas hold after applying the named Bass--Tate symbol
homomorphism to mod-two Galois cohomology. The scale \(\beta_0\) in
the lower form is part of the exact displayed comparison.
\end{theorem}

\begin{proof}\label{sec:proof-scaled-whitney-recursion}
Let \(B(x,y)=q(x+y)-q(x)-q(y)\).
The displayed form gives
\[
B(a_i,a_i)=2q_i,\quad
B(a_i,a_{i+1})=-q_{i+1},\quad
B(a_i,a_j)=0\quad(|i-j|\ge2).
\]
We prove the orthogonal statements backwards. The last vector has
norm \(q_n=q_nD_n/(2D_{n+1})\). Suppose
\(f_{i+1},\ldots,f_n\) is an orthogonal basis of the corresponding
tail. The coefficient of \(a_{i+1}\) in \(f_{i+1}\) is \(1\), whereas every
\(f_j\), \(j\ge i+2\), has support in \(a_j,\ldots,a_n\).
Hence \(B(a_i,f_{i+1})=-q_{i+1}\) and
\(B(a_i,f_j)=0\) for \(j\ge i+2\).
The induction hypothesis gives
\[
2h_iq(f_{i+1})
 =2\frac{D_{i+2}}{D_{i+1}}
       \frac{q_{i+1}D_{i+1}}{2D_{i+2}}
 =q_{i+1}.
\]
It follows that \(f_i=a_i+h_if_{i+1}\) is orthogonal to the entire
later tail. Its norm is
\[
q_i-h_iq_{i+1}+h_i^2q(f_{i+1})
=q_i-\frac{q_{i+1}D_{i+2}}{2D_{i+1}}
=\frac{q_i(2D_{i+1}-\beta_iD_{i+2})}{2D_{i+1}}
=\frac{q_iD_i}{2D_{i+1}}.
\]
Every denominator is one of the specified units. The triangular
identities \(a_i=f_i-h_if_{i+1}\) prove that the vectors form a basis,
not merely an orthogonal family.

For full coefficient maps, if
\(x=\sum x_i a_i=\sum y_i f_i\), then
\begin{equation}\label{eq:whitney-coordinate-inverses}
y_0=x_0,\qquad y_i=x_i-h_{i-1}x_{i-1}\ (i\ge1);
\quad
x_0=y_0,\qquad x_i=y_i+h_{i-1}x_{i-1}.
\end{equation}
The second recursion is the inverse of the first by induction on \(i\).
Equivalently
\[
x_i=\sum_{j=0}^i(h_jh_{j+1}\cdots h_{i-1})\,y_j,
\]
with empty product~\(1\). This gives both matrices and both products
explicitly; their diagonal entries are~\(1\).

For the tail, its normalized coefficients are
\(r_0=1,r_i=\beta_1\cdots\beta_i\), and
\(q_{i+1}=\beta_0r_i\). Substituting \(J(e_i)=a_{i+1}\) in every
square and adjacent cross term proves \(qJ=\beta_0q_{\mathrm{lower}}\).
Since \(f_0\) is orthogonal to the entire tail and has coefficient~\(1\) on \(a_0\), the inverse maps for the splitting are
\[
(s,z)\longmapsto s f_0+Jz,\qquad
x\longmapsto\bigl(x_0,J^{-1}(x-x_0f_0)\bigr).
\]
The vector in the second coordinate has zero \(a_0\)-coefficient, so
\(J^{-1}\) is defined by its \(a_1,\ldots,a_n\) coefficients.
Its \(e_{i-1}\)-coefficient is
\(x_i-x_0h_0h_1\cdots h_{i-1}\) for \(i\ge1\).
The two composite maps are visibly the identity, and the norm identity
is the proved orthogonality identity. This proves the exact scale.

The previously constructed boundary line can also be identified
without a square-class shortcut:
\[
p=-\frac{D_1}{D_0}f_0,\qquad
f_0=-\frac{D_0}{D_1}p,\qquad
q(p)=\frac{D_1}{2D_0}.
\]
The two displayed unit multiplications are inverse line maps, and
\[
\frac{q(f_0)}{q(p)}=\left(\frac{D_0}{D_1}\right)^2.
\]
Thus the equality of their square classes follows from an actual
isometry after this line rescaling.

For the field statement, write \(k_*(F)=K_*^M(F)/2\).
Milnor \citep[Lemma~3.1, p.~328]{Milnor1970Quadratic} proves the
invariance of \(\prod(1+\{d_i\})\) under diagonal isometry and the
Whitney product for orthogonal sums. Apply these to the displayed
splitting. Every diagonal coefficient of the normalized tail acquires
the same factor \(\beta_0\). Its class is therefore shifted by
\(\{\beta_0\}\).

Milnor's Lemma~6.1 supplies the homomorphism
\[
h_F:k_*(F)\longrightarrow
H^*(G_F,\mu_2^{\otimes *}),
\qquad
\{c_1,\ldots,c_r\}\longmapsto
(c_1)\smile\cdots\smile(c_r),
\]
with \((c)\) the Kummer class. Applying a ring homomorphism to the
proved finite product gives the cohomological formula. For a field
extension \(F\to F'\), the exact comparison of each root algebra is
\[
F'\otimes_FF[z]/(z^2-c)\longrightarrow F'[z]/(z^2-c),
\quad b\otimes\bar f\longmapsto b\bar f,
\]
with inverse \(\bar f\mapsto1\otimes\bar f\), extended by
\(F'\)-linearity. The relation maps to the relation, and these maps
are inverse on \(1,z\). Kummer torsor pullback is therefore precisely
the torsor for the image of \(c\); tensor products and cup products
give the same naturality for every displayed symbol. Changing a
chosen square root to its negative leaves its Kummer cocycle
unchanged. The chosen restriction comparison on separable closures
gives the usual cohomology pullback.

All coefficient and basis identities above commute with every ring
map for which the displayed units remain units: the maps send
\(\beta_i,D_i,h_i,d_i\) to their images and tensor the exact inverse
matrices. In particular localization and field extension use the
same maps, with no additional diagonalization choice. For \(n=0\),
the sole form is \(\langle1\rangle\), \(f_0=a_0\), \(D_0=2,D_1=1\);
there is no lower-tail assertion.
\end{proof}

\subsection{The real witness and its nonzero classes}
\label{sec:whitney-real-witness}
Take \(F=\mathbb R,n=2,\beta_0=-1,\beta_1=1\).
Then \(D_3=1,D_2=2,D_1=3,D_0=8\), and
\[
q(x_0,x_1,x_2)
=x_0^2-x_1^2-x_2^2+x_0x_1+x_1x_2.
\]
The three vectors
\[
a_0,\qquad -a_0+2a_1+a_2,\qquad a_2
\]
are an orthogonal basis of norms \(1,-4,-1\). If its coordinates are
\((s,t,u)\), the actual map and inverse are
\[
(s,t,u)\longmapsto(s-t,2t,t+u),\qquad
(x_0,x_1,x_2)\longmapsto
\left(x_0+\frac{x_1}{2},\frac{x_1}{2},
                  x_2-\frac{x_1}{2}\right).
\]
Their composites are the identity; substitution gives
\(s^2-4t^2-u^2\). Thus this numerical comparison proves its own signs.

Put \(\epsilon=\{-1\}\in k_1(\mathbb R)\). Positive real numbers are
squares, and every negative number is \(-1\) times a square. Thus
\(k_*(\mathbb R)\) is generated by \(\epsilon\). The inverse ring map
to \(\mathbb F_2[t]\) is explicit: send a degree-one symbol \(\{a\}\)
to~0 for \(a>0\), and to \(t\) for \(a<0\), and multiply on symbols.
It respects multiplicativity in \(a\). It respects every Steinberg
relation because \(a\) and \(1-a\) cannot both be negative. Hence it
descends to \(k_*(\mathbb R)\) and is inverse to \(t\mapsto\epsilon\).
In particular \(\epsilon^2\ne0\).

The actual form has
\(w(q)=(1+\epsilon)^2=1+\epsilon^2\).
The unscaled proposed lower recursion would instead use a positive
first coefficient \(D_0/(2D_1)=4/3\), and the positive normalized
binary form \(y_0^2-y_0y_1+y_1^2\), whose explicit diagonalization is
\[
y_0^2-y_0y_1+y_1^2
=(y_0-y_1/2)^2+(3/4)y_1^2.
\]
The inverse coordinate map is
\((z_0,z_1)\mapsto(z_0+z_1/2,z_1)\).
Every coefficient here is positive, so the unscaled expression has
Whitney invariant~\(1\). The proved nonzero \(\epsilon^2\) detects the
missing factor.

For the cohomology witness, \(G_{\mathbb R}=C_2\), using the usual
algebraic closure \(\mathbb C\). With coefficients \(\mathbb F_2\),
a normalized degree-\(m\) cochain on \(C_2\) is determined by its value
on the tuple of \(m\) nonidentity elements. Its differential is zero:
each interior multiplication gives the identity, on which a normalized
cochain vanishes, and the two endpoint terms cancel in characteristic~\(2\).
The normalized cochain equal to~1 on that tuple represents a nonzero
class; cup product concatenates the tuples. Thus
\(H^*(C_2,\mathbb F_2)=\mathbb F_2[v]\).
The Kummer torsor of \(-1\) has root \(i\), and complex conjugation
sends \(i\) to \(-i\), so \(h_{\mathbb R}(\epsilon)=v\).
Consequently \(h_{\mathbb R}(\epsilon^2)=v^2\ne0\).
The same explicit witness therefore detects the omitted scale after
the stated symbol-to-cohomology map.

\paragraph{The later correct source formula.}
On scan~108 of cote~72 the projection requires the extra unit
hypothesis inserted in the margin. Scans~109--110 lose the scale
\(\beta_0\) on passing to the normalized tail. The binary factor
\(\beta(4-\beta)\) on scan~109 is correct \citep[scans~108--110]{GrothCote72}.
For the real test above see \citep[item~943, claim~1141]{PriorProjectiveLiftsC7}.
The first product on scan~111 loses the same scale. The second
calculation on that sheet supplies the correct factor. Grothendieck's
basis and its inverse are given in Theorem~\ref{thm:ternary-orthogonal-basis},
with proof \ref{thm:ternary-orthogonal-basis:proof}. At the real point
above the two lists agree in degree one but differ in degree two.
We use the displayed factors, leaving the overwritten parentheses
unresolved. For the passage to cohomology see
\citep[Lemma~6.1, p.~339]{Milnor1970Quadratic}.
\section{The scale in the lower quadratic form}
\label{sec:source-whitney-scale}
The projection on cote 72, physical page 108, includes an inserted
nondegeneracy condition on the tail. The recurrence on physical pages
109--110, and its first ternary specialization on page 111, omit the
common \(\beta_0\) after normalizing the tail. The explicit map
\(e_i\mapsto a_{i+1}\) in Theorem~\ref{thm:scaled-whitney-recursion}
gives \(q|_{\mathrm{tail}}=\beta_0q_{\mathrm{lower}}\).
For \((\beta_0,\beta_1)=(-1,1)\), the actual invariant is
\(1+\epsilon^2\), whereas the unscaled recurrence gives one; the
nonvanishing and both coordinate comparisons are proved above.
The binary factor \(\beta(4-\beta)\) on page 109 is correct. The later
ternary calculation on page 111 also supplies the correct scale and
is credited in Theorem~\ref{thm:ternary-orthogonal-basis}.
\section{Unit vectors, orthogonal coordinates and ternary classes}
\label{sec:unit-vectors-ternary-classes}

We work over schemes on which \(2\) is invertible. For a quadratic
bundle \(q:E\longrightarrow\mathcal O_S\), we use
\[
 B_q(x,y)=q(x+y)-q(x)-q(y),\qquad b_q(x,y)=B_q(x,y)/2.
\]
The two conventions are related by actual inverse operations:
\(q(x)=b_q(x,x)\), and a symmetric bilinear form \(b\) gives
\(q_b(x)=b(x,x)\), whose polar form is \(2b\).
Indeed, \(B_q(x,x)=q(2x)-2q(x)=2q(x)\), and expansion of
\(b(x+y,x+y)\) proves the other composite. Nondegeneracy refers
to the isomorphism \(E\longrightarrow E^\vee\) defined by \(B_q\);
multiplication by the unit \(2\) identifies this condition with
the corresponding condition for \(b_q\).

We use the established étale Stiefel--Whitney classes of
quadratic bundles, with coefficients in the constant sheaf
\(\mathbf F_2\). The precise properties used below are base-change
functoriality, the Whitney identity
\(w(q\perp q')=w(q)w(q')\), the rank bound
\(w_i(q)=0\) for \(i>\operatorname{rank}E\), and the quadratic-line
identity \(w(\langle u\rangle)=1+\{u\}\).
Here \(\{u\}\) is the Kummer class of the torsor \(z^2=u\).
Laborde's construction and these properties are given in
\cite[sections II--III, pp.~49--50]{Laborde1976EtaleC7}.
The source's étale construction is stated in section III by
transporting the preceding construction; we use the established
class properties at precisely that scope. We do not present this
citation as a new proof of the underlying étale cohomology theorem.
For fields, the diagonal product and its invariance are also
given by Milnor's complete elementary argument
\cite[section 3, Lemma 3.1]{Milnor1970Quadratic}.

Our quadratic-line convention agrees with the Kummer torsor:
an isometry from \(\langle1\rangle\) to \(\langle u\rangle\)
has multiplier \(c\) with \(uc^2=1\). The maps
\(c\mapsto uc\) and \(z\mapsto z/u\) identify its torsor with
\(z^2=u\), commute with the sign action, and have both composites
equal to the identity. In particular \(\{1\}=0\).
The Kummer boundary is additive on units: choosing local roots
of \(u,v\), their products are roots of \(uv\), and their
transition signs multiply. Thus \(\{uv\}=\{u\}+\{v\}\).

\begin{theorem}[A unit vector and the top class]
\label{thm:unit-vector-top-class}
Let \(E\) have rank \(r\geq2\), let \(q\) be nondegenerate, and
let \(e\in\Gamma(S,E)\) satisfy \(q(e)=1\). Put
\(F=\ker(B_q(-,e))\). Then \(F\) is a nondegenerate quadratic
bundle of rank \(r-1\), and the maps
\begin{equation}
 \begin{aligned}
 \Phi:\mathcal O_S\perp F&\longrightarrow E,
       &(t,v)&\longmapsto te+v,\\
 \Psi:E&\longrightarrow\mathcal O_S\perp F,
       &x&\longmapsto
       \bigl(B_q(x,e)/2,\ x-B_q(x,e)e/2\bigr)
 \end{aligned}
 \label{eq:unit-vector-inverse-maps}
\end{equation}
are inverse isometries. These constructions commute with every
base change. Their characteristic classes satisfy
\[
                 w(q)=w(q|_F),\qquad w_r(q)=0.
\]
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{thm:unit-vector-top-class:proof}
Write \(\pi(x)=B_q(x,e)/2\). Since \(B_q(e,e)=2\),
\(\pi(e)=1\), and
\[
 B_q(x-\pi(x)e,e)=B_q(x,e)-2\pi(x)=0.
\]
Thus \(\Psi\) lands in the stated target. For \(v\in F\) we have
\(\pi(te+v)=t\), and consequently
\[
 \Psi\Phi(t,v)=(t,v),\qquad
 \Phi\Psi(x)=\pi(x)e+x-\pi(x)e=x.
\]
These are identities of sheaf morphisms. The split exact sequence
\[
 0\longrightarrow F\longrightarrow E
       \xrightarrow{\pi}\mathcal O_S\longrightarrow0,
 \qquad t\longmapsto te
\]
shows locally that \(F\) is a finitely generated projective
module of rank \(r-1\); equivalently it is the image of the
idempotent \(I-e\pi\). For \(v\in F\), quadratic expansion gives
\[
 q(te+v)=t^2q(e)+tB_q(e,v)+q(v)=t^2+q(v).
\]
Relative to \(\Phi\), the polar map is the block diagonal map
\(\operatorname{diag}(2,B_{q|_F})\). Its inverse is block
diagonal as well: the inverse polar map preserves the two
summands because the displayed map does. Since the first
block is a unit and the whole map is invertible, the second
block is invertible. This proves nondegeneracy of \(F\).

Tensoring the split exact sequence with any base change
preserves its kernel and splitting. The formulas for \(\Phi\),
\(\Psi\), the idempotent and the polar maps are polynomial
expressions using \(1/2\), so their pullbacks are exactly the
corresponding formulas for the pulled-back bundle and section.
This proves the asserted base-change compatibility, without a
flatness restriction.

The established Whitney identity applied to the proved
isometry gives \(w(q)=(1+\{1\})w(q|_F)=w(q|_F)\).
The rank bound on \(F\) then gives the degree-\(r\) assertion.
\end{proof}

The unit vector \(a_0\) explains the vanishing noted in the margin
of scan~110 \citep[scan~110]{GrothCote72}. Compare
\citep[item~944, claim~1142]{PriorProjectiveLiftsC7}.
The proof only uses the orthogonal complement of this vector
and the Whitney formula.

\begin{theorem}[The ternary orthogonal basis and its classes]
\label{thm:ternary-orthogonal-basis}
Let \(R\) be a commutative ring in which
\(2\beta_0\beta_1\Delta\) is a unit, where
\(\Delta=4-\beta_0-\beta_1\), and let
\begin{equation}
 q(x)=x_0^2+\beta_0x_1^2+\beta_0\beta_1x_2^2
           -\beta_0x_0x_1-\beta_0\beta_1x_1x_2 .
 \label{eq:ternary-tridiagonal-form}
\end{equation}
In the basis \(a_0,a_1,a_2\), set
\[
 u_0=a_0,\qquad
 u_1=\beta_0a_0+2a_1+a_2,\qquad
 u_2=a_2.
\]
These vectors form an orthogonal basis with diagonal values
\[
                    1,\quad\beta_0\Delta,\quad\beta_0\beta_1.
\]
For
\(\eta_0=\{\beta_0\}\), \(\eta_1=\{\beta_1\}\) and
\(\eta_2=\{\Delta\}\) on \(S=\operatorname{Spec}R\), we have
\begin{equation}
 \begin{aligned}
 w(q)&=(1+\eta_0+\eta_2)(1+\eta_0+\eta_1),\\
 w_1(q)&=\eta_1+\eta_2,\\
 w_2(q)&=(\eta_0+\eta_2)(\eta_0+\eta_1),\qquad w_3(q)=0.
 \end{aligned}
 \label{eq:ternary-total-class}
\end{equation}
The basis maps, their inverse maps and these identities commute
with every coefficient change.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{thm:ternary-orthogonal-basis:proof}
Let \(y_0,y_1,y_2\) be coordinates in the \(u\)-basis. The
coordinate maps are
\begin{equation}
 \begin{aligned}
 x_0&=y_0+\beta_0y_1,& x_1&=2y_1,& x_2&=y_1+y_2,\\
 y_0&=x_0-\beta_0x_1/2,& y_1&=x_1/2,&
 y_2&=x_2-x_1/2.
 \end{aligned}
 \label{eq:ternary-coordinate-inverses}
\end{equation}
Substitution of the first row in the second gives
\((y_0,y_1,y_2)\); substitution of the second in the first
gives \((x_0,x_1,x_2)\). In matrix notation the maps are
\[
 M=\begin{pmatrix}1&\beta_0&0\\0&2&0\\0&1&1\end{pmatrix},
 \qquad
 M^{-1}=\begin{pmatrix}1&-\beta_0/2&0\\0&1/2&0\\0&-1/2&1\end{pmatrix}.
\]
Their determinant is respectively \(2\) and \(1/2\).
The nonzero polar values in the original basis are
\[
 \begin{gathered}
 B_q(a_0,a_0)=2,\quad B_q(a_1,a_1)=2\beta_0,\quad
 B_q(a_2,a_2)=2\beta_0\beta_1,\\
 B_q(a_0,a_1)=-\beta_0,\qquad
 B_q(a_1,a_2)=-\beta_0\beta_1 .
 \end{gathered}
\]
They give
\[
 B_q(u_0,u_1)=2\beta_0-2\beta_0=0,\quad
 B_q(u_1,u_2)=-2\beta_0\beta_1+2\beta_0\beta_1=0,
 \quad B_q(u_0,u_2)=0.
\]
The middle diagonal value is
\[
 \begin{aligned}
 q(u_1)
 &=\beta_0^2+4\beta_0+\beta_0\beta_1
       -2\beta_0^2-2\beta_0\beta_1\\
 &=\beta_0(4-\beta_0-\beta_1)=\beta_0\Delta.
 \end{aligned}
\]
The other two values follow directly from the definition of
\(q\). All three values are units, so this also proves
nondegeneracy. Applying the established quadratic-line and
Whitney identities gives
\[
 w(q)=(1+\{1\})(1+\{\beta_0\Delta\})
                        (1+\{\beta_0\beta_1\}).
\]
The Kummer product identity and arithmetic in characteristic
two give each formula in \eqref{eq:ternary-total-class}.
Every displayed coordinate identity uses only the inverted
coefficients already specified. It survives arbitrary
coefficient change, as do the Kummer torsors and the
characteristic-class pullbacks.
\end{proof}

At the same real point, scan~111 uses two different lists
\citep[scan~111]{GrothCote72}. With
\(\beta_0=-1,\ \beta_1=1,\ \Delta=4\), the displayed basis gives
\[
 q\simeq\langle1,-4,-1\rangle .
\]
The first list uses \(4,3,1\), respectively \(\Delta,4-\beta_1,\beta_1\).
All three are positive. Its product is therefore \(1\).
The second uses \(-1,1,4\), respectively \(\beta_0,\beta_1,\Delta\).
Compare \citep[K72-07, R111 and R111BRIDGE]{IVK72Chain}.
As a separate test, deleting just the factor \(\beta_0\)
in the middle coefficient gives \(\langle1,4,-1\rangle\).
The map \((s,t,u)\mapsto(s,t/2,u)\) takes the two sign forms
\(\langle1,\mp1,-1\rangle\) to these diagonals. Its inverse doubles \(t\).

For completeness, write \(\epsilon=\{-1\}\) over
\(\mathbb R\). The square-class maps are
\[
 \mathbb R^\times/\mathbb R^{\times2}\longrightarrow\mathbf F_2,
 \quad [u]\longmapsto
 \begin{cases}0&u>0,\\1&u<0,\end{cases}
 \qquad t\longmapsto[(-1)^t].
\]
Positive real numbers have real square roots, and squares of
nonzero real numbers are positive. These facts prove that the
maps are well-defined and inverse. Étale cohomology over
\(\mathbb R\) is the cohomology of
\(\operatorname{Gal}(\mathbb C/\mathbb R)=C_2\).
In its normalized bar cochain complex with trivial
\(\mathbf F_2\)-coefficients, a positive-degree cochain is
determined by its value on the tuple of nonidentity elements.
All middle terms of its coboundary contain the identity and
vanish; the two end terms cancel. Thus the differential is
zero. The cup power of the degree-one cochain with value one
again has value one on that tuple. This proves
\[
 H^*(\mathbb R,\mathbf F_2)=\mathbf F_2[\epsilon]
\]
and in particular the nonvanishing of every power used here.
The later list gives \((1+\epsilon)^2=1+\epsilon^2\).
Thus the two products on the sheet have the same linear term.
It is their quadratic term that distinguishes them.
In contrast, the separate change to the middle coefficient gives
\(1+\epsilon\), already different in degree one.
This last form cannot be isometric to the original one.
For the diagonalization and its classes compare
\citep[item~945, claim~1143]{PriorProjectiveLiftsC7}.

The later calculation on that same manuscript page already
prints \(u_1=\beta_0a_0+2a_1+a_2\), its value
\(\beta_0\Delta\), and the correct product in
\eqref{eq:ternary-total-class}. We retain that correction as
Grothendieck's own calculation. The printed diagonal values
specify the exact isometry we use. To pass to a basis of
value one, an additional explicit base change is available:
adjoin \(s,t\) with \(s^2=\beta_0\Delta\) and
\(t^2=\beta_0\beta_1\). These equations define a faithfully
flat finite étale cover because the coefficients and \(2\)
are units. The basis \((u_0,u_1/s,u_2/t)\) then has values
\((1,1,1)\); the inverse scaling multiplies the last two
coordinates by \(s,t\). This records the precise relationship
between the two possible basis conventions.
\section{The marginal top-class observation}
\label{sec:source-unit-vector-top-class}
The margin of cote 72, physical page 110, states the vanishing of the
top class. Theorem~\ref{thm:unit-vector-top-class} proves it from the
actual unit vector, using inverse orthogonal projections and the
Whitney formula. This conclusion survives the separate repair of the
lower-rank recurrence.\cite[physical p.~110]{GrothCote72}
\section{The later ternary basis}
\label{sec:source-ternary-basis}
The second calculation on cote 72, physical page 111, gives
\(\beta_0a_0+2a_1+a_2\), its norm
\(\beta_0(4-\beta_0-\beta_1)\), and the correct characteristic-class
product. Theorem~\ref{thm:ternary-orthogonal-basis} verifies those
identities and supplies the inverse coordinate map. The displayed
basis is orthogonal with the stated values; obtaining values one
requires the explicitly stated finite étale square-root cover.
\cite[physical p.~111]{GrothCote72}
\section{Even Clifford algebras, conics and the obstruction map}
\label{sec:even-clifford-conics}

On scans~111--112 of cote~72, two comparisons occur side by side \citep{GrothCote72}.
One asks for a particular conic, the other for the lines of \emph{some} rank-two bundle.
The earlier assessment already separates these questions \citep[item~946, claim~1144]{PriorProjectiveLiftsC7}.
For a scheme \(S\) with \(2\) invertible, write
\[
 \kappa_S:H^2_{\mathrm{\acute et}}(S,\mu_2)
                  \longrightarrow H^2_{\mathrm{\acute et}}(S,\mathbb G_m)
\]
for the map induced by \(\mu_2\hookrightarrow\mathbb G_m\).
The Kummer exact sequence gives
\begin{equation}
 0\longrightarrow\operatorname{Pic}(S)/2
 \longrightarrow H^2_{\mathrm{\acute et}}(S,\mu_2)
 \xrightarrow{\kappa_S}
 H^2_{\mathrm{\acute et}}(S,\mathbb G_m)[2]
 \longrightarrow0 .
 \label{eq:clifford-kummer-brauer-map}
\end{equation}
We identify \(\mu_2\) with \(\mathbf F_2\) by \(t\mapsto(-1)^t\).
The root-cover proof and the cohomology sequence are the
established inputs of
\cite[Lemma 59.28.1 and the ensuing sequence]{StacksKummerQuadraticC7}.
Over a field, \(\operatorname{Pic}(k)=0\), since a
one-dimensional vector space has a basis. Consequently
\(\kappa_k\) is an isomorphism onto the two-torsion subgroup.
We also use the established identification of the field
Brauer group with \(H^2(k,\mathbb G_m)\)
\cite[Theorem 59.61.6]{StacksBrauerFieldC7}.

Over schemes, an Azumaya algebra defines a class in
\(H^2(S,\mathbb G_m)\) by its local matrix-algebra
trivializations. The injective map from the Azumaya Brauer
group and the central-extension obstruction theorem are the
established inputs of
\cite[sections 1.3--1.4 and 2]{GrothendieckBrauerI1966C7}.
We give the local cocycle and the vector-bundle reconstruction
below; these specify exactly how that input is used.

\begin{theorem}[Clifford coordinates and the conic obstruction]
\label{thm:even-clifford-conic-obstruction}
Let \(q=\langle1,A,B\rangle\), where \(2AB\) is invertible.
Its even Clifford algebra is the quaternion Azumaya algebra
\[
 \mathcal A=(-A,-B)
   =\mathcal O_S\langle i,j\rangle/
             (i^2+A,\ j^2+B,\ ij+ji).
\]
For the conic \(C:q=0\) in
\(\mathbf P_{\mathrm{lin}}(\mathcal O_S^3)\), the rule
\begin{equation}
 [v]\longmapsto
 I_v=\ker\bigl(\mathcal A\xrightarrow{\,z\mapsto(e_0v)z\,}
                                      \mathcal A\bigr)
 \label{eq:clifford-conic-ideal}
\end{equation}
is an isomorphism from \(C\) to the scheme of rank-two
right ideals of \(\mathcal A\) whose quotients are locally free.
The map, its inverse and the presentation commute with every
base change.

Over a field \(k\) of characteristic different from two,
with \(\epsilon=\{-1\}\), the exact class identity is
\begin{equation}
 \begin{aligned}
 [C_0(q)]
 &=\kappa_k\bigl(\{-A\}\{-B\}\bigr)\\
 &=\kappa_k\bigl(w_2(q)+\epsilon w_1(q)+\epsilon^2\bigr)\\
 &=\kappa_k\bigl(w_2(q)+w_1(q)^2+\epsilon^2\bigr).
 \end{aligned}
 \label{eq:clifford-field-class}
\end{equation}
Over a scheme, vanishing of the Brauer obstruction of this
conic is equivalent to an expression
\(C\simeq\mathbf P_{\mathrm{lin}}(P)\) for a rank-two
vector bundle \(P\).
Under \(\mathcal A\simeq\mathcal End(P)\), the inverse ideal
maps are
\[
 L\longmapsto\mathcal Hom(P,L),\qquad
 I\longmapsto\operatorname{im}(I\otimes P\longrightarrow P).
\]

On \(S=\mathbf P^1_{\mathbb C}\), the two bundles
\(\mathbf P_{\mathrm{lin}}(\mathcal O\oplus\mathcal O(1))\)
and \(\mathbf P^1\times S\) have zero Brauer class and admit
no isomorphism over \(S\).
Moreover, put \(P=\mathcal O(-1)\oplus\mathcal O(1)\),
\(E=\mathcal End_0(P)\) and \(q_P=-\det|_E\).
This nondegenerate quadratic bundle has a global unit vector,
\[
 w_1(q_P)=w_2(q_P)=0,
\]
and its conic is \(\mathbf P_{\mathrm{lin}}(P)\), which
also admits no isomorphism with the standard constant conic
over \(S\). Thus the zero value of
\(w_2+w_1^2\) does not determine the conic over unrestricted
base schemes.
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{thm:even-clifford-conic-obstruction:proof}
\paragraph{The algebra and both presentation maps.}
The Clifford algebra is generated by \(e_0,e_1,e_2\), with
\[
 e_0^2=1,\quad e_1^2=A,\quad e_2^2=B,\quad
 e_\ell e_m=-e_m e_\ell\quad(\ell\ne m).
\]
These relations move each word to a linear combination of
the eight ordered square-free monomials. They are independent
over any coefficient ring in the theorem. To see this, on
\(\bigwedge^\bullet\mathcal O_S^3\) let
\[
 T_\ell=\operatorname{wedge}(e_\ell)+d_\ell
                         \operatorname{contract}(e_\ell^\vee),
 \qquad(d_0,d_1,d_2)=(1,A,B).
\]
The wedge and contraction identities give
\(T_\ell^2=d_\ell I\) and
\(T_\ell T_m+T_mT_\ell=0\).
Hence these operators give a representation of the
presented algebra. Applying an ordered product of distinct
\(T_\ell\)'s to \(1\) gives the corresponding ordered wedge:
each contraction by a different basis covector is zero.
A linear relation among the ordered monomials would therefore
give the same relation among the exterior basis vectors.
All its coefficients vanish.

The even part has basis
\(1,e_0e_1,e_0e_2,e_1e_2\).
Set \(i=e_0e_1\) and \(j=e_0e_2\). Direct multiplication gives
\[
 i^2=-A,\qquad j^2=-B,\qquad ij=-e_1e_2=-ji.
\]
The map from the quaternion presentation to \(C_0(q)\)
sends its generators to these elements. Its inverse sends
\[
 1\mapsto1,\quad e_0e_1\mapsto i,\quad
 e_0e_2\mapsto j,\quad e_1e_2\mapsto-ij.
\]
Every product of the four basis elements reduces by the
same displayed relations, so the inverse is multiplicative.
The two composites fix the four bases and hence are identity
algebra morphisms.

\paragraph{An étale splitting and the conic inverse.}
Adjoin \(a\) with \(a^2=-A\). The algebra
\(R[a]/(a^2+A)\) is free of rank two and faithfully flat
over \(R\); the derivative \(2a\) is a unit, so the cover is
étale. On it, the matrices
\begin{equation}
 i=\begin{pmatrix}a&0\\0&-a\end{pmatrix},
 \qquad
 j=\begin{pmatrix}0&-B\\1&0\end{pmatrix}
 \label{eq:clifford-matrix-splitting}
\end{equation}
satisfy the quaternion relations. They give an isomorphism
with \(M_2(R[a])\): the matrices \(1,i\) give the two
diagonal units by division by \(2a\), and \(j,ij\) give the
two off-diagonal units by division by \(2aB\).
This gives an explicit inverse on every matrix, and proves
that \(\mathcal A\) is Azumaya.

For \(v=x_0e_0+x_1e_1+x_2e_2\), left multiplication in
\eqref{eq:clifford-conic-ideal} becomes multiplication by
\[
 M(v)=
 \begin{pmatrix}x_0+ax_1&-Bx_2\\x_2&x_0-ax_1\end{pmatrix},
 \qquad\det M(v)=x_0^2+Ax_1^2+Bx_2^2.
\]
An isotropic line is locally generated by a primitive \(v\).
The matrix has rank one over every residue field: determinant
zero gives rank at most one, and its vanishing would force
\(x_2=0\), \(2x_0=0\), \(2ax_1=0\), contradicting
primitivity. At any entry which is a unit, elementary row and
column operations give a block with one invertible entry and
one zero entry. Its kernel is therefore a line subbundle \(L\),
and
\[
                    I_v=\mathcal Hom(R^2,L).
\]
This is a rank-two right ideal with locally free quotient.
Replacing \(v\) by an invertible multiple leaves the kernel
unchanged, so the construction is defined on projective lines.

For \(L=[s:t]\), define
\begin{equation}
 v_L=
 [\,a(s^2-Bt^2):-(s^2+Bt^2):-2ast\,].
 \label{eq:clifford-conic-inverse}
\end{equation}
Its norm is zero because \(A=-a^2\) and
\[
 a^2\bigl((s^2-Bt^2)^2-(s^2+Bt^2)^2+4Bs^2t^2\bigr)=0.
\]
The coordinates have no common zero in any residue field:
when \(st\ne0\) the last coordinate is nonzero, and when
\(s=0\) or \(t=0\), the middle coordinate is nonzero.
They thus define a line subbundle, invariant under rescaling
\((s,t)\) since all three are homogeneous of degree two.
The equations \(M(v)(s,t)^t=0\) have coefficient rows
\[
                  (s,as,-Bt),\qquad(t,-at,s).
\]
Their three two by two minors are exactly the coordinates
in \eqref{eq:clifford-conic-inverse}, with the indicated
alternating signs. The absence of a common zero just proved
shows that these rows have rank two locally. Their kernel
is a line generated by the displayed vector. It follows
that a line \(v\) with kernel \(L\) is exactly \(v_L\).
Conversely the equations show \(L\subset\ker M(v_L)\).
In each fiber this inclusion is an isomorphism of lines;
locally its multiplier is therefore a unit, so the lines agree.
This proves both inverse composites.

Every rank-two right ideal in \(M_2(R)\) has the displayed
form \(\mathcal Hom(R^2,L)\). Indeed, multiplication on the
right by the matrix idempotents decomposes it into its first
and second columns. Right multiplication by the off-diagonal
matrix units identifies these two column modules. Their
common module \(L\subset R^2\) is locally free of rank one,
and the locally free quotient condition gives a line
subbundle. The inverse ideal consists of all matrices with
both columns in \(L\). This proves the claimed description
for every test scheme, including schemes with nilpotents.

The forward map was defined intrinsically in the Clifford
algebra. On any two splitting charts its inverse is unique,
because both composites have just been proved. The inverses
therefore agree on their overlaps and descend. All kernels
involved are locally split kernels of constant-rank matrices;
their pullbacks are the stated kernels. The coordinate
identities and inverse composites survive all base changes.
This proves the entire scheme isomorphism and its functoriality.

\paragraph{The cup symbol and the quaternion class.}
We give the cocycle comparison used in the field formula.
For \(a,b\in k^\times\), choose
\(\alpha^2=a,\beta^2=b\) in a separable closure and write
\[
 \sigma(\alpha)=(-1)^{p_\sigma}\alpha,\qquad
 \sigma(\beta)=(-1)^{q_\sigma}\beta .
\]
The two functions \(p,q\) are the Kummer characters, with
values \(0,1\). The quaternion \((a,b)\) splits by
\[
 I=\operatorname{diag}(\alpha,-\alpha),\qquad
 J=\begin{pmatrix}0&b\\1&0\end{pmatrix}.
\]
The same diagonal and off-diagonal basis argument proves this
splitting is an algebra isomorphism. Its projective descent
cocycle is represented by \(g_\sigma=J^{p_\sigma}\), because
conjugation by \(J\) changes the sign of \(I\) and fixes \(J\).
The scalar boundary cocycle is
\[
 g_\sigma\,\sigma(g_\tau)\,g_{\sigma\tau}^{-1}
                         =b^{p_\sigma p_\tau}.
\]
Here \(p_\sigma+p_\tau-p_{\sigma\tau}=2p_\sigma p_\tau\)
as ordinary integers.
For the one-cochain \(t_\sigma=\beta^{p_\sigma}\), its
coboundary is
\[
 \frac{t_\sigma\sigma(t_\tau)}{t_{\sigma\tau}}
       =b^{p_\sigma p_\tau}(-1)^{q_\sigma p_\tau}.
\]
Thus the boundary represents the image of the cup cocycle
\((-1)^{q_\sigma p_\tau}\).
The one-cochain \((-1)^{p_\sigma q_\sigma}\) has coboundary
\((-1)^{p_\sigma q_\tau+p_\tau q_\sigma}\), so exchanging
the two cup factors gives the same cohomology class. We have
proved the actual symbol map
\[
                  \kappa_k(\{a\}\{b\})=[(a,b)].
\]
The scalar cocycle convention inverse to ours negates the
class; this class is two-torsion, so the two conventions agree
on the elements at issue.

For a unit \(a\), the quaternion \((a,-a)\) is explicitly split:
\[
 I=\begin{pmatrix}0&a\\1&0\end{pmatrix},\qquad
 J=\begin{pmatrix}0&-a\\1&0\end{pmatrix}.
\]
They satisfy \(I^2=a\), \(J^2=-a\), \(IJ=-JI\).
The sums and differences of \(I,J\) yield the off-diagonal
matrix units using \(2a\); \(1,IJ\) yield the diagonal ones.
This proves an isomorphism with \(M_2(k)\), with inverse
given by those four coordinate expressions.
Injectivity of \(\kappa_k\) gives
\[
            0=\{a\}\{-a\}=\{a\}^2+\epsilon\{a\}.
\]
The proved diagonal presentation of \(q\) gives
\(w_1(q)=\{A\}+\{B\}\) and \(w_2(q)=\{A\}\{B\}\).
Expanding \(\{-A\}\{-B\}\) now proves the first two
equalities in \eqref{eq:clifford-field-class}. Since the mixed
terms in \((\{A\}+\{B\})^2\) cancel, the just-proved
square identity gives \(w_1(q)^2=\epsilon w_1(q)\), proving
the last equality.

\paragraph{Vanishing obstruction and the vector bundle.}
Choose étale local matrix trivializations of an Azumaya
algebra of degree two. Their transition maps give a
\(\PGL_2\)-torsor. Locally lift its transitions \(p_{ab}\)
to \(g_{ab}\in\GL_2\); the exact extension
\[
 1\longrightarrow\mathbb G_m\longrightarrow\GL_2
            \longrightarrow\PGL_2\longrightarrow1
\]
gives scalar defects
\[
 c_{abc}=g_{ab}g_{bc}g_{ac}^{-1}.
\]
Associativity gives the degree-two cocycle identity.
Replacing \(g_{ab}\) by \(\lambda_{ab}^{-1}g_{ab}\)
changes \(c\) by the inverse scalar coboundary.
The established central-extension obstruction theorem says
that the zero obstruction is exactly the existence of
compatible lifts. In local descent data, after the necessary
refinements, these are obtained by
\(c_{abc}=\lambda_{ab}\lambda_{bc}\lambda_{ac}^{-1}\).
The adjusted transitions then satisfy the cocycle identity
and glue a rank-two bundle \(P\). This use of the obstruction
theorem permits the refinements of the descent data; it
does not assume that arbitrary degree-two sheaf cohomology
is computed by a single fixed Čech cover.
The algebra transition maps are conjugations, so the same
gluing identifies the Azumaya algebra with \(\mathcal End(P)\).
Conversely, vector-bundle transitions already satisfy the
linear cocycle identity, and their scalar defect is one.

We can also reconstruct \(P\) directly from a zero Brauer
class, using the defining Morita equivalence. There are
vector bundles \(V,W\) and an algebra isomorphism
\[
 \mathcal A\otimes\mathcal End(V)\simeq\mathcal End(W).
\]
Let \(P=\mathcal Hom_{\mathcal End(V)}(V,W)\).
The evaluation \(V\otimes P\to W\) is an isomorphism:
locally \(V=R^m\) and \(P\) identifies with \(E_{11}W\).
Under this identification it sends
\(\sum_i e_i\otimes p_i\) to \(\sum_i E_{i1}p_i\);
its inverse is
\[
                   w\longmapsto\sum_i e_i\otimes E_{1i}w.
\]
The identities \(E_{1i}E_{j1}=\delta_{ij}E_{11}\) and
\(\sum_iE_{ii}=I\) prove both composites.
The rank of \(P\) is two. The centralizer of the matrix
units of \(\mathcal End(V)\) in \(\mathcal End(W)\)
is \(\mathcal End(P)\): an endomorphism commuting with
every \(E_{ij}\) is determined by its restriction to
\(E_{11}W\), and acts on every other summand by that same
restriction transported by \(E_{i1},E_{1i}\).
The given tensor-product algebra isomorphism identifies
this centralizer with \(\mathcal A\). This proves the
reconstruction and its inverse description without discarding
the vector bundle.

In \(\mathcal End(P)\) the column description recovers \(L\) as the evaluation image of
\(\mathcal Hom(P,L)\), in every frame. Thus \eqref{eq:clifford-conic-ideal} identifies the conic with
\(\mathbf P_{\mathrm{lin}}(P)\). Conversely, suppose we have such an isomorphism of conics.
On a splitting chart conjugation by \(g\) takes the ideal of \(L\) to that of \(gL\).
The transition maps of the conic therefore recover those of the algebra if every automorphism of the projective line is locally projective linear.
To see this, work locally on the base. The images of \(0,\infty\) give two complementary lines.
In the resulting basis the image of \(1\) has both coordinates units, so a diagonal change completes the normalization of all three sections.
An automorphism fixing them preserves the divisor \(\infty\) as a scheme. It pulls \(z\) back to a polynomial of degree at most one, since
in the other chart \(w=1/z\) multiplication by \(w\) must remove the pole. Fixing \(0,1\) forces this polynomial to be \(z\).
The affine chart is schematically dense, since \(w\) is a nonzerodivisor even over a nonreduced base. A matrix fixing the three sections is scalar.
Thus the isomorphism identifies the projective cocycles up to change of frames, giving \(\mathcal A\simeq\mathcal End(P)\) by descent.

\paragraph{An explicit fiber of the Brauer map.}
For any rank-two bundle \(P\), the displayed algebra
\(\mathcal End(P)\) has zero Brauer class. Take
\(P_1=\mathcal O\oplus\mathcal O(1)\) on
\(\mathbf P^1_{\mathbb C}\). The line subbundle
\(\mathcal O(1)\subset P_1\) defines a section of
\(\mathbf P_{\mathrm{lin}}(P_1)\). A chart of lines transverse
to the complementary summand identifies nearby lines with
graphs of maps from \(\mathcal O(1)\) to \(\mathcal O\).
Its normal line is therefore
\[
                  \mathcal Hom(\mathcal O(1),\mathcal O)
                              =\mathcal O(-1).
\]
A section of the trivial bundle is the graph of a morphism
\(f:\mathbf P^1\to\mathbf P^1\). In product charts the
normal direction is the vertical tangent direction, giving
the canonical normal line \(f^*T_{\mathbf P^1}\).
The coordinates \(z\) and \(z^{-1}\) give the tangent
transition \(-z^{-2}\), hence
\(T_{\mathbf P^1}\simeq\mathcal O(2)\).
Moreover \(\deg f^*\mathcal O(1)\geq0\): the pullback is
generated by its two pulled-back homogeneous coordinates;
a generated line on \(\mathbf P^1\) has nonnegative degree,
as any nonzero section has an effective zero divisor.
Thus every such normal line has degree \(2\deg f\geq0\).
An isomorphism over the base carries a section to a section
and induces an isomorphism on their conormal ideals and
normal lines. The degrees \(-1\) and a nonnegative integer
cannot agree. This proves the first asserted nonisomorphism
inside the zero fiber of the actual obstruction map.

\paragraph{The zero value of the degree-two quadratic class.}
We give the stronger example separately so that the kernel
\(\operatorname{Pic}(S)/2\) in
\eqref{eq:clifford-kummer-brauer-map} is fully accounted for.
Let \(P=\mathcal O(-1)\oplus\mathcal O(1)\).
In a local frame, a traceless endomorphism has the form
\[
 N=\begin{pmatrix}x&y\\z&-x\end{pmatrix},
 \qquad q_P(N)=-\det N=x^2+yz .
\]
Its polar matrix in the basis
\(H=\operatorname{diag}(1,-1),X=E_{12},Y=E_{21}\)
has diagonal block \(2\) and off-diagonal block
\(\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\);
it is invertible. The endomorphism \(H\) is a global unit
vector because the two direct summands of \(P\) are fixed.

For a primitive isotropic \(N\), determinant zero and trace
zero imply \(N^2=0\). Its rank is one in every fiber.
The same unit-entry matrix reduction as above makes its
image and kernel line subbundles. Its image lies in its
kernel by \(N^2=0\); the inclusion is an isomorphism in
every fiber, hence locally its scalar is a unit.
Thus image and kernel are the same line \(L\).
Conversely a line \(L\subset P\) gives the line
\(\mathcal Hom(P/L,L)\subset\mathcal End_0(P)\):
the embedding sends \(h\) to
\[
                  P\twoheadrightarrow P/L
                    \xrightarrow{h}L\hookrightarrow P .
\]
Every local generator of this line has square zero, trace
zero and kernel \(L\). The inverse composite recovers \(L\).
Starting with \(N\), its induced isomorphism from \(P/L\)
to \(L\) generates the Hom line and recovers the line of
\(N\). These identities prove a base-change compatible
isomorphism between this conic and
\(\mathbf P_{\mathrm{lin}}(P)\).

We compute the two characteristic classes by the actual
transition lifts. Choose local frames of \(\mathcal O(1)\)
with transitions \(t_{ab}\), and dual frames for
\(\mathcal O(-1)\). The transitions of \(P\) are
\(\operatorname{diag}(t_{ab}^{-1},t_{ab})\).
On \(E\) they fix \(H\) and send
\[
                  X\longmapsto t_{ab}^{-2}X,\qquad
                  Y\longmapsto t_{ab}^{2}Y .
\]
Their determinant is one, proving \(w_1(q_P)=0\).
For \(w_2\), we use the established identification of
the universal second class of the standard form with the
Clifford central extension, and of its first class with
the determinant:
\cite[Definitions 4.3--4.4 and section 4.5,
pp.~1111 and 1114]{CCMT2014ClassesC7}.
This is a bounded low-degree input. Its hypotheses hold on
the connected scheme \(S=\mathbf P^1_{\mathbb C}\).

Here are explicit lifts to that extension. In the Clifford
algebra of \(x^2+yz\), the generators satisfy
\[
 H^2=1,\quad X^2=Y^2=0,\quad XY+YX=1,\quad
 HX=-XH,\quad HY=-YH .
\]
Put \(p=XY\) and \(r=YX\). Then
\[
 p+r=1,\quad p^2=p,\quad r^2=r,\quad pr=rp=0.
\]
For a unit \(t\), put \(u(t)=tp+t^{-1}r\).
Reversal in the Clifford algebra exchanges \(p,r\), hence
\[
 u(t)^{-1}=t^{-1}p+tr,\qquad
 u(t)\operatorname{rev}(u(t))=1,\qquad
 u(t)u(s)=u(ts).
\]
The relations also give
\[
 u(t)Hu(t)^{-1}=H,\quad
 u(t)Xu(t)^{-1}=t^2X,\quad
 u(t)Yu(t)^{-1}=t^{-2}Y .
\]
For example \(pX=X,rX=0,Xp=0,Xr=X\), which proves the
middle identity; the last follows by exchanging \(X,Y\).
These even norm-one units are therefore lifts of the
orthogonal transitions; the required lift is \(u(t_{ab}^{-1})\).
Its cocycle defect is one because \(u\) is multiplicative
and the \(t_{ab}\)'s satisfy their line-bundle cocycle.
Thus the degree-two obstruction is zero.

To match the reference standard form exactly, the constant
basis
\[
                    H,\quad X+Y,\quad \sqrt{-1}(X-Y)
\]
has pairwise orthogonal values \(1,1,1\).
Its determinant on the last two coordinates is
\(-2\sqrt{-1}\); the inverse takes \((y,z)\) to
\(((y+z)/2,(y-z)/(2\sqrt{-1}))\).
This proves the isometry and both coordinate composites,
so the preceding lifted cocycle computes precisely
\(w_2(q_P)\) in the cited convention. We conclude
\(w_2(q_P)=0\).

Finally the section of \(\mathbf P_{\mathrm{lin}}(P)\)
defined by \(\mathcal O(1)\) has normal line
\[
              \mathcal Hom(\mathcal O(1),\mathcal O(-1))
                           =\mathcal O(-2).
\]
The graph-chart proof already given shows that no section
of a trivial projective-line bundle has this normal degree.
The standard conic \(x^2+y^2+z^2=0\) over \(\mathbb C\)
is a constant projective line: the constant basis change
just displayed and the kernel-line inverse construction
identify it with \(\mathbf P^1_{\mathbb C}\).
This proves the second nonisomorphism despite
\(w_1=w_2=0\), and completes the proof.
\end{proof}

Write \(c=w_2+w_1^2\) as on scan~112. For \(X^2+yz\), the substitution \(y=u+v,\ z=u-v\)
gives \(\langle1,1,-1\rangle\), hence \(c=\epsilon^2\). For the sum of three squares \(c=0\).
Over a field, \eqref{eq:clifford-field-class} gives \(\operatorname{Br}=\kappa_k(c+\epsilon^2)\).
Thus \(c=0\) means equality of Brauer classes with the sum of three squares.
Here equal classes give isomorphic quaternion algebras. Indeed, after passage to matrix rings the algebras agree
\citep[59.61.1, 59.61.3--4]{StacksBrauerFieldC7}. Their division rings agree by taking a primitive idempotent corner
(a projection onto one line), and dimension four then fixes the matrix size.
Theorem~\ref{qcc:thm-equivalence} gives exactly the isomorphism of conics, in both directions
\citep[compare Corollary~5.5.2, p.~75]{VoightQuaternion2024v105}. This compares forms up to similarity.
Over \(\mathbb R\), negating \(\langle1,1,-1\rangle\) preserves the conic and changes the signature.

Over schemes the vector-bundle criterion uses \eqref{eq:clifford-kummer-brauer-map}. The two examples on \(\mathbf P^1_{\mathbb C}\) concern unrestricted bases. Neither is a counterexample within the affine family \(S_0\) on scan~112.

\section{The split even Clifford algebra without inverting two}
\label{sec:integral-split-clifford}

Voight's calculation \citep[Example~22.3.12, p.~351]{VoightQuaternion2024v105}
uses \(uv-w^2\) and gives an explicit matrix basis. Sections~22.2--22.3 there use a noetherian domain.
Here we follow the integral example \citep[item~953, claim~1151]{PriorProjectiveLiftsC7}.
It works over every commutative ring, including in characteristic two. The change to the marked basis
at \((\beta_0,\beta_1)=(1,4)\) in Corollary~\ref{cor:signed-adjoint-normalized-parameters}
has determinant \(-2\), so that comparison still needs \(2\) invertible.
We treat only this split model. The summand condition on its ideals is the one in
Theorem~\ref{thm:even-clifford-conic-obstruction}.

\begin{theorem}[An integral split Clifford, conic and ideal model]
\label{thm:integral-split-clifford-conic}
Let $R$ be a commutative ring and let $q=x^2+yz$ on $R^3$.
There is an $R$-algebra isomorphism
\[
 C_0(q)\longrightarrow M_2(R),\qquad
 (1,e_xe_y,e_xe_z,e_ye_z)\longmapsto
 (I,E_{12},-E_{21},E_{11}).
\]
Its inverse sends a matrix to
\[
 \begin{pmatrix}a&b\\c&d\end{pmatrix}
 \longmapsto d\cdot1+b\,e_xe_y-c\,e_xe_z+(a-d)e_ye_z.
\]
This algebra is Azumaya over $R$. The conic
$C=V_+(x^2+yz)\subset\mathbf P^2_R$ is isomorphic to
$\mathbf P^1_R$ by
\[
 [a:c]\longmapsto[ac:-a^2:c^2],
\]
with inverse $[-y:x]$ on $D_+(y)$ and $[x:z]$ on $D_+(z)$.
It also represents the functor of right ideals in $M_2(R)$ which are
locally direct summands of rank two. The inverse ideal maps are
\[
 L\longmapsto\operatorname{Hom}_R(R^2,L),\qquad
 I\longmapsto\operatorname{im}(I\otimes_RR^2\longrightarrow R^2).
\]
These assertions are interpreted over every $R$-algebra, or
equivalently over every test scheme, and all the displayed maps
commute with arbitrary base change.
\end{theorem}

\begin{proof}\label{thm:integral-split-clifford-conic:proof}
The Clifford relations are
\[
 e_x^2=1,\quad e_y^2=e_z^2=0,\quad
 e_xe_y+e_ye_x=e_xe_z+e_ze_x=0,\quad e_ye_z+e_ze_y=1.
\]
They hold for the matrices
$D=\operatorname{diag}(1,-1),E_{12},E_{21}$.
Equivalently,
$\left(\begin{smallmatrix}x&y\\z&-x\end{smallmatrix}\right)^2
=(x^2+yz)I$. The universal property therefore gives a homomorphism
from the full Clifford algebra to $M_2(R)$.

The ordered-word reduction $yx=-xy$, $zx=-xz$, $zy=1-yz$, followed
by square reduction, strictly decreases length or, at fixed length,
the number of inversions. Hence the even part is spanned by
$1,e_xe_y,e_xe_z,e_ye_z$. Their four images are the displayed
unimodular basis. The proposed inverse fixes these four spanning
elements after composition, while the other composite fixes every
matrix by its four coefficients. Thus the restriction is an algebra
isomorphism. In characteristic two $D=I$, but the four even images
are still a basis. This argument identifies the even algebra, not the
full Clifford algebra, with $M_2(R)$.

Write $A=M_2(R)$. The canonical map
\[
 A\otimes_R A^{\mathrm{op}}\longrightarrow\operatorname{End}_R(A),
 \qquad a\otimes b^{\mathrm{op}}\longmapsto(u\mapsto aub)
\]
sends $E_{ia}\otimes E_{bl}^{\mathrm{op}}$ to the operator sending
$E_{ab}$ to $E_{il}$ and all other matrix units to zero.
These sixteen operators form the full matrix-unit basis of
$\operatorname{End}_R(A)$. Explicitly, if
$F(E_{ab})=\sum_{i,l}f_{il;ab}E_{il}$, its inverse image is
$\sum_{i,l,a,b}f_{il;ab}E_{ia}\otimes E_{bl}^{\mathrm{op}}$.
The center of $A$ is $R$, by commutation with $E_{12},E_{21}$, and
$A$ is a faithful free module of rank four. This proves the
Azumaya assertion integrally.

The displayed conic map is well defined since its coordinates have no
common projective zero and satisfy $x^2+yz=0$. The opens $D_+(y)$ and
$D_+(z)$ cover $C$: a homogeneous prime containing both $y,z$ would
contain $x^2$, hence $x$, and would be irrelevant. On these opens the
two proposed inverse composites on $C$ are
\[
 [-yx:-y^2:x^2]=(-y)[x:y:z],\qquad
 [xz:-x^2:z^2]=z[x:y:z].
\]
The multipliers are units on their respective opens. In the other
direction the composites on $D_+(a),D_+(c)\subset\mathbf P^1$
are $[a^2:ac]=[a:c]$ and $[ac:c^2]=[a:c]$. These equations prove
both gluing and inversion. They are polynomial identities over
$\mathbf Z$, so are valid after every base change. The projective
notation here denotes line subbundles locally, without assuming that
every point over an arbitrary ring has a global primitive generator.

For a line summand $L\subset R^2$, the module
$I_L=\operatorname{Hom}_R(R^2,L)$ is a rank-two direct summand in
$A$ and is a right ideal, because right multiplication is
precomposition. Conversely, for a right ideal $I$ as in the
statement, put $L=\{v\in R^2:[v,0]\in I\}$.
For $[v,w]\in I$, multiplication by $E_{11}$ and $E_{21}$ extracts
$[v,0]$ and $[w,0]$. Multiplication by $E_{12}$ moves a permitted
first column to the second. Therefore $I$ consists of all matrices
whose two columns belong to $L$, so $I=L\oplus L$ and
$L=\operatorname{im}(I\otimes R^2\to R^2)$.
As a summand of $I$, the module $L$ is projective of rank one.
The quotient $A/I\simeq(R^2/L)\oplus(R^2/L)$ is projective,
making $R^2/L$ projective of rank one as well. Thus $L$ is a line
summand in $R^2$. The constructions are inverse.

For a local conic representative $M=\left(\begin{smallmatrix}x&y\\z&-x\end{smallmatrix}\right)$,
one has $M^2=0$. On $D_+(y)$ or $D_+(z)$ a matrix entry is
invertible, so its image and kernel are the same line summand $L$.
The right ideal $MA$ is all of $\operatorname{Hom}(R^2,L)$:
the map $R^2\to L$ is a split surjection locally, so any such map
lifts through it. Unit rescaling of $M$ leaves this ideal unchanged,
and the local constructions glue. For
$M=\left(\begin{smallmatrix}ac&-a^2\\c^2&-ac\end{smallmatrix}\right)$
the image is precisely the line generated by $(a,c)^t$.
This identifies the conic map with the ideal maps. Local splittings
also show that the images, kernels and quotients used here commute
with arbitrary base change, completing the functorial assertion.
\end{proof}

The summand condition in this theorem cannot be replaced by a bare
module-rank condition. For example,
$2\mathbf Z E_{11}\oplus2\mathbf Z E_{12}$ is a right ideal free of
rank two in $M_2(\mathbf Z)$, but its quotient has torsion and its
column module $2\mathbf Z e_1$ is not a line summand. This example
explains the qualification; it is not a claim that the standard
Severi--Brauer definition omits it.
\section{The two conic comparisons}
\label{sec:source-clifford-conic}
Cote 72, physical page 112, places two different assertions together.
The Brauer vanishing criterion for a projectivized rank-two bundle is
retained, with the exact obstruction map. Over fields the formula is
\(\kappa_k(w_2+w_1^2+\epsilon^2)\).
The preceding assertion that \(w_2+w_1^2=0\) determines the standard
constant conic fails on unrestricted bases: the explicit quadratic
bundle \((\operatorname{End}_0(\mathcal O(-1)\oplus\mathcal O(1)),-\det)\)
over \(\mathbb P^1_{\mathbb C}\) has a global unit vector and both
classes zero, while its conic has a section of normal degree \(-2\).
No section of the constant conic has negative normal degree.
This example does not assert that the same bundle belongs to the
particular affine family \(S_0\) introduced later on the source page.
\cite[physical p.~112]{GrothCote72}
\section{The five Kummer generators of the universal base}
\label{sec:five-kummer-generators}

On cote~72, scan~112 \citep{GrothCote72}, a fifth class is missing.
For its detection see \citep[K72-07, R2UNIT]{IVK72Chain} and for the basis
\citep[item~947, claim~1145]{PriorProjectiveLiftsC7}.
Set
\[
 A_0=\mathbb Z[x,y],\qquad \Delta=4-x-y,\qquad
 R=A_0[1/(2xy\Delta)],\qquad S=\operatorname{Spec}R.
\]
The substitution \(x=\beta_0,y=\beta_1\) identifies this
ring with the source's displayed coordinate ring; the inverse
sends \(\beta_0\) to \(x\) and \(\beta_1\) to \(y\).
Their composites fix the polynomial generators and the
inverted product, hence are identity ring homomorphisms.

\begin{theorem}[Units, torsors and the missing fifth generator]
\label{thm:five-kummer-generators}
The ring \(R\) is a unique factorization domain, and
\(\operatorname{Pic}(R)=0\). Its units have unique expressions
\begin{equation}
 u=(-1)^e2^a x^b y^c\Delta^d,\qquad
 e\in\{0,1\},\quad a,b,c,d\in\mathbb Z.
 \label{eq:kummer-unit-exponents}
\end{equation}
The map
\begin{equation}
 \begin{aligned}
 \mathbf F_2^5&\longrightarrow
 H^1_{\mathrm{\acute et}}(S,\mathbf F_2),\\
 (e,a,b,c,d)&\longmapsto
 \{(-1)^e2^a x^b y^c\Delta^d\}
 \end{aligned}
 \label{eq:kummer-five-map}
\end{equation}
is an isomorphism. Its inverse is obtained by expressing the
unit of the Kummer class as in
\eqref{eq:kummer-unit-exponents} and reducing all five
parameters modulo two. Equivalently, on a \(\mu_2\)-torsor
we first form its associated quadratic line, trivialize its
underlying line, and take the reciprocal of the value of
that trivializing generator. The choices change this unit
by a square and therefore leave the inverse unchanged.

In particular, the four classes
\(\{-1\},\{x\},\{y\},\{\Delta\}\) span a proper
four-dimensional subspace. The prime-two exponent modulo
two is zero on that subspace and is one on \(\{2\}\).
\end{theorem}

\Needspace{4\baselineskip}
\begin{proof}\leavevmode\phantomsection
\label{thm:five-kummer-generators:proof}
\paragraph{Factorization and the unit maps.}
We recall the elementary factorization argument used here.
For a UFD \(A\), the content of a polynomial in \(A[T]\)
is the greatest common divisor of its coefficients, up to a
unit. The product of two primitive polynomials is primitive:
for each irreducible \(p\) of \(A\), the reductions of both
polynomials are nonzero in the domain \((A/p)[T]\), so their
product cannot have every coefficient divisible by \(p\).
Factoring in the polynomial ring over the fraction field,
and clearing the contents, now gives existence and uniqueness
of irreducible factorization in \(A[T]\). The same content
argument transfers primality and uniqueness back from the
fraction field. Starting with prime factorization in
\(\mathbb Z\), we apply this twice to obtain the UFD
\(\mathbb Z[x,y]\). Its units are \(1,-1\), since a product
of polynomials of positive degree cannot be a constant in
a polynomial ring over a domain.

The four elements \(2,x,y,\Delta\) are prime. Their
quotient rings are, respectively,
\[
 \mathbf F_2[x,y],\quad \mathbb Z[y],\quad
 \mathbb Z[x],\quad\mathbb Z[x].
\]
For the last quotient the isomorphism substitutes
\(y=4-x\); its inverse includes \(x\), and polynomial
division by the monic linear polynomial
\(y-(4-x)=-\Delta\) proves the kernel assertion.
All four quotients are domains. The four primes are
pairwise nonassociate: \(x,y\) are different variables,
neither is divisible by \(2\), and the reductions
\[
 \Delta\bmod2=x+y,\quad
 \Delta\bmod x=4-y,\quad
 \Delta\bmod y=4-x
\]
are all nonzero in their corresponding quotient domains.

Localization preserves unique factorization: factor a
numerator and a denominator in \(A_0\), cancel their
common factors, and remove precisely the factors made
invertible. The primes made invertible here are exactly
\(2,x,y,\Delta\). To check the last word directly, a prime
which divides an inverted product must divide one of its
four factors by primality, and hence is associate to that
factor. Every one of these four factors is inverted by
inverting their product; for example
\(1/2=xy\Delta/(2xy\Delta)\).

A unit and its inverse in \(R\), written as fractions in
\(A_0\), multiply to one. Unique factorization forces every
prime in their numerators to belong to those four primes.
This gives \eqref{eq:kummer-unit-exponents}; its converse
follows since all displayed factors are units.
For \(p\in\{2,x,y,\Delta\}\), let \(v_p\) be the exponent
of that fixed prime in a nonzero fraction in
\(\mathbb Q(x,y)\). Unique factorization shows that
\(v_p(f/g)=v_p(f)-v_p(g)\) is independent of the
representative \(f/g\). Thus the inverse unit map first
takes \(a=v_2(u),b=v_x(u),c=v_y(u),d=v_\Delta(u)\);
the quotient \(u/(2^a x^b y^c\Delta^d)\) is uniquely
\(1\) or \(-1\), determining \(e\).
These operations recover all five parameters from a
displayed product, and reproduce every given unit.
They prove both inverse composites and uniqueness.

\paragraph{The Picard group.}
We give a proof for invertible modules, including the
local-to-global step. Put \(K=\operatorname{Frac}(R)\).
For an invertible module \(L\), choose an isomorphism
\(L\otimes_RK\simeq K\). The injection
\(L\hookrightarrow L\otimes_RK\) holds because \(L\)
is projective and hence torsion-free. Its image is a
finitely generated invertible fractional ideal \(I\subset K\).
Choose one prime \(p\) per associate class in \(R\). Put
\(n_p=\min_{0\ne z\in I}v_p(z)\).
These minima occur on any finite set of nonzero generators,
since the coefficients in \(R\) have nonnegative valuations.
Only primes in those factorizations can contribute. Dividing
by \(\prod_p p^{n_p}\), we obtain an
invertible ideal \(J\subset R\) with
\[
                         \min_{z\in J,\ z\ne0}v_p(z)=0
                         \quad\text{for every prime }p.
\]
The inclusion \(J\subset R\) follows directly from
factorization: a fraction with every prime exponent
nonnegative has a unit denominator after cancellation.

We prove \(J=R\). Otherwise choose a maximal ideal
\(\mathfrak m\) containing \(J\). The invertible ideal
\(J_{\mathfrak m}\) is principal, say
\(hR_{\mathfrak m}\), and is contained in the maximal
ideal of \(R_{\mathfrak m}\). The nonzero element \(h\)
is therefore a nonunit in the UFD \(R_{\mathfrak m}\).
It has a prime factor represented by a prime \(p\in R\)
lying in \(\mathfrak m\). Every element of \(J\) then
has positive \(p\)-valuation: denominators inverted in
\(R_{\mathfrak m}\) are outside \(\mathfrak m\) and
cannot contain \(p\). This contradicts the displayed
minimum. Hence \(J=R\), \(I\) is principal, and \(L\)
is free. This proves \(\operatorname{Pic}(R)=0\).

\paragraph{The exact Kummer passage.}
Since \(2\) is a unit, the map
\[
             \mathbf F_2\longrightarrow\mu_2,\qquad
                         t\longmapsto(-1)^t
\]
is an isomorphism of étale sheaves. In fact
\(T^2-1=(T-1)(T+1)\), and the two factors are comaximal;
the corresponding scheme is the disjoint union of the
two sections \(1,-1\). This proves the assertion even
on a disconnected test scheme, where sections may choose
a different sign on each open-and-closed component.

The squaring morphism of \(\mathbb G_m\) is surjective
as an étale sheaf. For a unit \(u\), adjoining a root of
\(z^2-u\) is a faithfully flat free extension of rank two.
The root \(z\) and the derivative \(2z\) are units,
so that cover is étale. Its sign action makes it a
\(\mu_2\)-torsor. This is the root-cover argument of
\cite[Lemma 59.28.1]{StacksKummerQuadraticC7}.
The exact sequence gives
\[
 R^\times\xrightarrow{\,u\mapsto u^2\,}R^\times
 \xrightarrow{\delta}H^1_{\mathrm{\acute et}}(S,\mu_2)
 \longrightarrow\operatorname{Pic}(R)[2]=0.
\]
The boundary \(\delta(u)\) is exactly the torsor
\(K(u):z^2=u\). Local root ratios describe its cocycle;
multiplication of roots multiplies the cocycles, proving
\(\delta(uv)=\delta(u)+\delta(v)\).
Thus the displayed sequence gives an isomorphism
\(R^\times/R^{\times2}\simeq H^1(S,\mu_2)\).

We spell out its inverse on torsors as well. For a
\(\mu_2\)-torsor \(T\), let
\[
              L=T\times^{\mu_2}\mathbb A^1
\]
for the sign representation. The product of two local
coordinates is sign invariant, so it supplies an
isomorphism \(\theta:L^{\otimes2}\simeq\mathcal O_S\).
The maps \(t\mapsto[(t,1)]\) identify \(T\) with the
unit vectors \(\ell'\) of \(L\) satisfying
\(\theta(\ell'^{\,2})=1\). On a trivializing cover the
inverse sends \(c[(t,1)]\), where \(c^2=1\), to \(tc\);
these formulas are equivariant and have identity
composites, hence descend.

By the Picard calculation choose a global generator
\(\ell\) of \(L\), and put
\[
                         u=\theta(\ell^2)^{-1}.
\]
Writing a unit vector as \(z\ell\) identifies the torsor
with \(K(u)\), by \(z\ell\mapsto z\), with inverse
\(z\mapsto z\ell\). Changing the generator to
\(c\ell\) replaces \(u\) by \(c^{-2}u\); the corresponding
torsor isomorphism is \(z\mapsto z/c\), with inverse
\(z'\mapsto cz'\). Thus the unit square class is independent
of the generator.

For the other composite start with \(K(u)\). The associated
line has the explicit trivialization
\[
                    [(z,t)]\longmapsto zt .
\]
This descends because changing both signs leaves the
product unchanged; its inverse on the root cover sends
\(w\) to \([(z,w/z)]\), and the inverse is independent of
the chosen root. If \(\ell\) corresponds to \(1\), the
quadratic trivialization has
\(\theta(\ell^2)=1/u\). The inverse procedure returns
exactly \(u\), as claimed. This checks both torsor
composites, rather than only their cardinalities.

\paragraph{The five coordinates and the separating functional.}
The square of a unit in
\eqref{eq:kummer-unit-exponents} has positive sign factor
and even exponents. Conversely a unit with positive sign
factor and even exponents is the square of the product
with half those exponents. Thus
\[
 R^\times/R^{\times2}
       \simeq(\mathbb Z/2)\oplus(\mathbb Z/2)^4.
\]
The forward map takes the five parity coordinates to the
displayed unit class. The inverse reads the unique
factorization exponents and the sign. Multiplying the
representative by a square changes the four integral
exponents by even integers and leaves the sign factor
unchanged. This proves well-definedness and both inverse
composites. Combining it with the Kummer maps proves
\eqref{eq:kummer-five-map}.

Finally \(v_2\bmod2\) on the unit square-class group is
zero on \(-1,x,y,\Delta\) and one on \(2\).
Transporting it by the proved inverse Kummer map yields
the required linear functional on \(H^1(S,\mathbf F_2)\).
It proves both independence of the fifth class and failure
of the four displayed classes to span. Here \(v_2\) is
the exponent in the fraction field factorization before
localization. All its uses have been defined there; no
reduction map from \(R\), where \(2\) is invertible, to
a characteristic-two residue ring has been introduced.
\end{proof}

The correction on manuscript page~112 is therefore exact:
its four named degree-one classes are independent, and
the missing fifth basis vector is \(\{2\}\). The next
unfinished sentence on that page concerns degree-two
expressions and continues on page~113. The theorem above
makes no assertion about that separate degree-two claim.

\section{The fifth class on the universal coefficient base}
\label{sec:source-fifth-kummer-class}
On cote 72, physical page 112, the four classes
\(\{-1\},\{x\},\{y\},\{4-x-y\}\) are said to form a degree-one
basis. They are independent but omit \(\{2\}\).
Theorem~\ref{thm:five-kummer-generators} gives the full basis and both
inverse maps. The separating functional is the prime-two valuation
modulo two in \(\mathbb Q(x,y)\); it does not use a characteristic-two
specialization of a ring in which two is already invertible.
The degree-two question continues on the following page and is
separate from this degree-one calculation.
\cite[physical pp.~112--113]{GrothCote72}
\section{Degree-two Kummer products on the ternary parameter surface}
\label{sec:degree-two-kummer-products}

We put
\[
 R=\mathbb Z\!\left[x,y,\frac{1}{2xy(4-x-y)}\right],
 \qquad S=\operatorname{Spec}R,\qquad d=4-x-y,
\]
and identify every tensor power of \(\mu_2\) with the constant sheaf
\(\mathbb F_2\) by its generator \(-1\).  For a unit \(u\), we write
\(\{u\}\) for its Kummer class.  Put
\[
 \varepsilon=\{-1\},\qquad \kappa=\{2\},\qquad
 a=\{x\},\qquad b=\{y\},\qquad c=\{d\}.
\]
The preceding calculation of the units and Picard group gives
\[
 R^\times=\{(-1)^e2^r x^s y^t d^u:
 e\in\{0,1\},\ r,s,t,u\in\mathbb Z\},\qquad
 \operatorname{Pic}(R)=0,
\]
with unique exponents.  Kummer theory therefore identifies
\(H^1(S,\mathbb F_2)\) with the five-dimensional vector space with
ordered basis \((\varepsilon,\kappa,a,b,c)\).
We retain both the exponent map and its inverse from that calculation.

\begin{theorem}
\label{thm:degree-two-kummer-products}
Let
\[
 m:\operatorname{Sym}^2_{\mathbb F_2}H^1(S,\mathbb F_2)
       \longrightarrow H^2(S,\mathbb F_2)
\]
be the cup-product map, and put \(W=\operatorname{im}m\).
Its kernel has the following basis:
\[
 \kappa^2,\quad \varepsilon\kappa,\quad
 a^2+\varepsilon a,\quad b^2+\varepsilon b,\quad
 c^2+\varepsilon c.
\]
The ordered list
\[
 \mathcal B=
 (\varepsilon^2,\varepsilon a,\varepsilon b,\varepsilon c,
       \kappa a,\kappa b,\kappa c,ab,ac,bc)
\]
is a basis of \(W\).  We construct below a linear map
\(\Lambda:H^2(S,\mathbb F_2)\to\mathbb F_2^{10}\) whose restriction
to \(W\) is the inverse of the coordinate map defined by
\(\mathcal B\).

For \(E_0=\langle\varepsilon,a,b,c\rangle\), the restriction
\(\operatorname{Sym}^2E_0\to H^2(S,\mathbb F_2)\) has kernel
\[
 \langle a^2+\varepsilon a,\ b^2+\varepsilon b,\
                         c^2+\varepsilon c\rangle
\]
and image with basis
\[
 \varepsilon^2,\quad \varepsilon a,\quad
 \varepsilon b,\quad \varepsilon c,\quad ab,\quad ac,\quad bc.
\]
In particular, the ten products of these four degree-one generators
have a seven-dimensional span.
\end{theorem}

\subsection*{Proof}
\label{sec:proof-degree-two-kummer-products}
\label{thm:degree-two-kummer-products:proof}

\paragraph{The cohomological inputs and their exact scope.}
We use the Kummer long exact sequence, cup-product functoriality
and graded commutativity, and the central-extension boundary for
\(\operatorname{GL}_2\to\operatorname{PGL}_2\).
Because \(\operatorname{Pic}(R)=0\), Kummer theory gives an injection
\[
 j:H^2(S,\mu_2)\longrightarrow H^2(S,\mathbf G_m).
\]
Use the Galois-cohomology residue at a discrete valuation
with residue field of characteristic zero. For a uniformizer
\(\pi\) and units \(u,v\) we have
\[
 \partial\{u,v\}=0,\qquad
 \partial\{u,\pi\}=\{\overline u\}.
\]
For finite coefficients see \citep[\S6.8, pp.~171--175]{GilleSzamuelyResiduesC7}.
For the quaternion formula see \citep[\S1.4, (1.1), p.~8]{IVSkorobogatov2013}.
In the first case both valuations are zero. In the second,
the exponent of \(u\) is one and that of \(\pi\) is zero.
The sign in the residue formula is positive in both cases.
The calculation
\(H^*(\mathbb R,\mathbb F_2)=\mathbb F_2[\varepsilon]\)
is the one already proved by the real Galois cochain calculation.

\paragraph{The cup symbol and an Azumaya algebra over the present ring.}
For units \(u,v\), let \(Q(u,v)\) be the free algebra of rank four
with basis \(1,I,J,IJ\) and relations
\[
 I^2=u,\qquad J^2=v,\qquad IJ=-JI.
\]
On the finite free étale cover
\[
 T=\operatorname{Spec}
 R[\alpha,\beta]/(\alpha^2-u,\beta^2-v)
\]
we map
\[
 I\longmapsto
 \begin{pmatrix}\alpha&0\\0&-\alpha\end{pmatrix},
 \qquad
 J\longmapsto
 \begin{pmatrix}0&v\\1&0\end{pmatrix}.
\]
The images satisfy all three relations.  For a matrix \(M=(m_{ij})\),
the inverse coefficient map for
\(M=z_0+z_1I+z_2J+z_3IJ\) is
\[
 \begin{aligned}
 z_0&=(m_{11}+m_{22})/2,&
 z_1&=(m_{11}-m_{22})/(2\alpha),\\
 z_2&=(m_{12}/v+m_{21})/2,&
 z_3&=(m_{12}/v-m_{21})/(2\alpha).
 \end{aligned}
\]
Substitution into the four matrix entries gives \(M\), and substitution
of the matrix entries of \(z_0+z_1I+z_2J+z_3IJ\) gives the four
original coefficients.  Thus this is a splitting isomorphism,
and descent makes \(Q(u,v)\) an Azumaya algebra.

Here \(T\to S\) is a torsor under the constant group
\(G=(\mathbb Z/2)^2\); connectedness of \(T\) is not required.
Write its two sign coordinates as \(p_\sigma,q_\sigma\), so that
\(\sigma(\alpha)=(-1)^{p_\sigma}\alpha\) and
\(\sigma(\beta)=(-1)^{q_\sigma}\beta\).
The matrices \(g_\sigma=J^{p_\sigma}\) give the projective descent
datum.  Its scalar defect is
\[
 g_\sigma\,\sigma(g_\tau)\,g_{\sigma\tau}^{-1}
             =v^{p_\sigma p_\tau}.
\]
The multiplicative cochain \(t_\sigma=\beta^{p_\sigma}\) satisfies
\[
 (\delta t)_{\sigma,\tau}
 =v^{p_\sigma p_\tau}(-1)^{q_\sigma p_\tau}.
\]
After dividing the defect by this coboundary, its representative is
\((-1)^{q_\sigma p_\tau}\).
For \(h_\sigma=(-1)^{p_\sigma q_\sigma}\), we have
\[
 (\delta h)_{\sigma,\tau}
 =(-1)^{p_\sigma q_\tau+p_\tau q_\sigma}.
\]
Multiplication by this last coboundary changes the representative to
\((-1)^{p_\sigma q_\tau}\), the cup representative for \(\{u\}\{v\}\).
All formulas take place on the indicated finite étale torsor and
its fibre products.  Their images in sheaf cohomology therefore give
\[
             j(\{u\}\{v\})=[Q(u,v)].
\]
This argument uses the natural map from these Čech cocycles to
cohomology; it does not assert that every cohomology class is
represented on this one cover.

\paragraph{The square relations.}
For every unit \(u\), the matrices
\[
 I=\begin{pmatrix}0&u\\1&0\end{pmatrix},
 \qquad
 J=\begin{pmatrix}0&-u\\1&0\end{pmatrix}
\]
satisfy \(I^2=u\), \(J^2=-u\) and \(IJ=-JI\).  The map
\(Q(u,-u)\to M_2(R)\) sends a coefficient tuple to
\[
 \begin{pmatrix}
 z_0+uz_3&u(z_1-z_2)\\
 z_1+z_2&z_0-uz_3
 \end{pmatrix}.
\]
Its inverse is
\[
 \begin{aligned}
 z_0&=(m_{11}+m_{22})/2,&
 z_3&=(m_{11}-m_{22})/(2u),\\
 z_1&=(m_{21}+m_{12}/u)/2,&
 z_2&=(m_{21}-m_{12}/u)/2.
 \end{aligned}
\]
The displayed formulas verify both compositions entry by entry.
Consequently \(Q(u,-u)\) is split.  The cup calculation and the
injection \(j\) give
\[
 \{u\}\{-u\}=0,\qquad
                 \{u\}^2=\varepsilon\{u\}.
\]
We apply this equality to \(u=x,y,d,2\).

For the remaining relation, use
\[
 I=\begin{pmatrix}0&-1\\1&0\end{pmatrix},
 \qquad J=\begin{pmatrix}1&1\\1&-1\end{pmatrix}.
\]
Here \(I^2=-1\), \(J^2=2\), and \(IJ=-JI\).  The coefficient map is
\[
 (z_0,z_1,z_2,z_3)\longmapsto
 \begin{pmatrix}
 z_0+z_2-z_3&-z_1+z_2+z_3\\
 z_1+z_2+z_3&z_0-z_2+z_3
 \end{pmatrix},
\]
with inverse
\[
 \begin{aligned}
 z_0&=(m_{11}+m_{22})/2,&
 z_1&=(m_{21}-m_{12})/2,\\
 z_2&=(m_{11}-m_{22}+m_{12}+m_{21})/4,&
 z_3&=(-m_{11}+m_{22}+m_{12}+m_{21})/4.
 \end{aligned}
\]
Again both substitutions are identities; all denominators are units
in \(R\).  Thus \(Q(-1,2)\simeq M_2(R)\), whence
\[
                 \varepsilon\kappa=0,\qquad
                 \kappa^2=\varepsilon\kappa=0.
\]
The five displayed elements in the theorem are now proved to lie
in the kernel.

\paragraph{Three residue maps.}
Let \(K=\mathbb Q(x,y)\).  Restriction to its generic point, followed
by residue, gives three maps
\[
 \begin{split}
 r_x &:H^2(S,\mathbb F_2)\longrightarrow
                   \mathbb Q(y)^\times/\mathbb Q(y)^{\times2},\\
 r_y &:H^2(S,\mathbb F_2)\longrightarrow
                   \mathbb Q(x)^\times/\mathbb Q(x)^{\times2},\\
 r_d &:H^2(S,\mathbb F_2)\longrightarrow
                   \mathbb Q(x)^\times/\mathbb Q(x)^{\times2}.
 \end{split}
\]
For \(r_x\), we use the \(x\)-valuation and its embedding in
\(\mathbb Q(y)((x))\).  For \(r_y\), use the \(y\)-valuation.
For \(r_d\), use the coordinate \(d=4-x-y\), so that
\(y=4-x-d\), and the \(d\)-valuation in \(\mathbb Q(x)((d))\).
These coefficient-field maps and their inverses specify the
residue fields without an implicit change of variables.
Kummer theory over each residue field identifies its first
cohomology with the displayed square-class group.
No injection from \(H^2(S,\mathbb F_2)\) into \(H^2(K,\mathbb F_2)\)
is used.

Write a linear combination of the proposed basis as
\[
 \begin{split}
 \theta={}&t_0\varepsilon^2+t_a\varepsilon a+
 t_b\varepsilon b+t_c\varepsilon c\\
 &+u_a\kappa a+u_b\kappa b+u_c\kappa c
       +v_{ab}ab+v_{ac}ac+v_{bc}bc,
 \end{split}
\]
where all coefficients lie in \(\mathbb F_2\).  The residue identities
give, in multiplicative notation for square classes,
\[
 \begin{split}
 r_x(\theta)&=
 [(-1)^{t_a}2^{u_a}y^{v_{ab}}(4-y)^{v_{ac}}],\\
 r_y(\theta)&=
 [(-1)^{t_b}2^{u_b}x^{v_{ab}}(4-x)^{v_{bc}}],\\
 r_d(\theta)&=
 [(-1)^{t_c}2^{u_c}x^{v_{ac}}(4-x)^{v_{bc}}].
 \end{split}
\]
For example, at the \(x\)-valuation the classes of \(-1,2,y,d\)
are units, and the residue of \(d\) is \(4-y\).  Hence only products
containing \(a\) survive.  The other two formulas follow by precisely
the same residue rule with the residue coordinates just specified.

\paragraph{Leading coefficients of square classes.}
For \(f\in\mathbb Q(t)^\times\), put \(n=\operatorname{ord}_{t=0}(f)\)
and define
\[
 L_t([f])=
 \left[\left(t^{-n}f\right)(0)\right]
       \in\mathbb Q^\times/\mathbb Q^{\times2}.
\]
The evaluation is nonzero and defined because \(t^{-n}f\) is a unit
at \(t=0\).  Replacing \(f\) by \(fg^2\) changes \(n\) to
\(n+2\operatorname{ord}_{t=0}(g)\) and changes the displayed value by
the square of the leading coefficient of \(g\).  Thus \(L_t\) is
well-defined on square classes.  The valuation of a product is the
sum of the valuations, and its leading coefficient is the product
of their leading coefficients.  Therefore \(L_t\) is a group
homomorphism.

We use the homomorphisms
\[
 \begin{aligned}
 \nu_{t=0},\nu_{t=4}&:
 \mathbb Q(t)^\times/\mathbb Q(t)^{\times2}\longrightarrow\mathbb F_2,
   &&[f]\longmapsto\operatorname{ord}_{t=0}(f),
      \operatorname{ord}_{t=4}(f)\pmod2,\\
 \operatorname{sgn}_2&:
 \mathbb Q^\times/\mathbb Q^{\times2}\longrightarrow\mathbb F_2,
   &&[q]\longmapsto
       \begin{cases}0&q>0,\\1&q<0,\end{cases}\\
 \nu_2&:\mathbb Q^\times/\mathbb Q^{\times2}\longrightarrow\mathbb F_2,
   &&[q]\longmapsto\operatorname{ord}_2(q)\pmod2.
 \end{aligned}
\]
The first two valuations are those of \(t\) and \(t-4\).
Squares have even valuations and positive rational sign, so these
maps are well-defined.  Their additivity follows respectively
from multiplicativity of valuations and signs.

\paragraph{The real coordinate.}
The ring map \(R\to\mathbb R\) given by \(x=y=1\) sends \(d\) to \(2\).
Let
\[
 \sigma:H^2(S,\mathbb F_2)\longrightarrow\mathbb F_2
\]
be its pullback followed by the coordinate in
\(H^2(\mathbb R,\mathbb F_2)=\mathbb F_2\varepsilon^2\).
The units \(2,x,y,d\) become positive real numbers and hence squares.
The class \(\varepsilon^2\) is the nonzero basis element of the
target, so
\[
                       \sigma(\theta)=t_0.
\]

\paragraph{An inverse on the proposed image.}
For an arbitrary \(\zeta\in H^2(S,\mathbb F_2)\), define
\[
 \begin{split}
 \Lambda(\zeta)=\bigl(&
 \sigma(\zeta),\
 \operatorname{sgn}_2L_y r_x(\zeta),\
 \operatorname{sgn}_2L_x r_y(\zeta),\
 \operatorname{sgn}_2L_x r_d(\zeta),\\
 &\nu_2L_y r_x(\zeta),\
 \nu_2L_x r_y(\zeta),\
 \nu_2L_x r_d(\zeta),\\
 &\nu_{y=0}r_x(\zeta),\
 \nu_{y=4}r_x(\zeta),\
 \nu_{x=4}r_y(\zeta)\bigr).
 \end{split}
\]
All ten coordinates are linear maps on cohomology by their
constructions.  The three residue formulas imply
\[
 \Lambda(\theta)=
 (t_0,t_a,t_b,t_c,u_a,u_b,u_c,v_{ab},v_{ac},v_{bc}).
\]
Indeed, removing the power of the coordinate at \(0\) leaves a
power of \(4\) from \(4-t\); this factor is positive and has even
\(2\)-valuation.  It contributes neither to
\(\operatorname{sgn}_2\) nor to \(\nu_2\).
The valuations at \(0\) and \(4\) recover the three indicated mixed
coefficients separately.

Let \(\iota:\mathbb F_2^{10}\to H^2(S,\mathbb F_2)\) send a vector
to its linear combination of \(\mathcal B\).
The equality just proved is
\[
                         \Lambda\iota=\operatorname{id}.
\]
Thus \(\mathcal B\) is linearly independent.  The square and
\(\varepsilon\kappa\) relations reduce every product of two basis
elements of \(H^1\) to a combination of \(\mathcal B\), so
\(\operatorname{im}\iota=W\).  For \(\theta=\iota(v)\in W\),
\[
 \iota\Lambda(\theta)=\iota\Lambda\iota(v)=\iota(v)=\theta.
\]
This proves the second inverse composition on precisely the
asserted image.

\paragraph{The full kernel and the four-class subspace.}
In the monomial basis of \(\operatorname{Sym}^2H^1\), the five
displayed relations have distinct pivot monomials
\(\kappa^2,\varepsilon\kappa,a^2,b^2,c^2\).
They are therefore independent.
Subtracting the appropriate multiples of these relations from any
quadratic expression leaves a unique combination of the ten
monomials in \(\mathcal B\).  If the cup image of the original
expression is zero, the map \(\Lambda\) makes every coefficient
of that remaining combination zero.  The original expression
therefore lies in the span of the five relations.  This establishes
the kernel, including its inverse reduction procedure.

On \(\operatorname{Sym}^2E_0\) there are just the three pivot
monomials \(a^2,b^2,c^2\).  Their three relations reduce the ten
products to the seven monomials listed in the theorem.
Those seven belong to the already independent list \(\mathcal B\),
so no further relation occurs.  The corresponding seven coordinates
of \(\Lambda\), with the three \(\kappa\)-coordinates omitted,
give inverse coordinate maps on this smaller image.
This proves all assertions.
\hfill\(\square\)

\paragraph{The manuscript question.}
On scans~112--113 (folios~111--112) Grothendieck asks whether
the ten products of his four classes are independent.
For the three dependencies compare
\citep[item~948, claim~1146]{PriorProjectiveLiftsC7}.
The inverse above proves there are no others.
The manuscript asks this as a question and asserts no independence theorem.
Adding the missing class \(\kappa=\{2\}\) gives the ten-dimensional
cup-product image computed above.  This calculation concerns that
image; it supplies no presentation of all of \(H^2(S,\mathbb F_2)\).
\cite{GrothCote72}
\section{The ten-product question}
\label{sec:source-degree-two-kummer-products}
The question mark on cote~72, physical page~113, is retained:
the independence of the ten products is a question, not a proved
assertion. The exact negative answer is the seven-dimensional span
and its three relations in Theorem~\ref{thm:degree-two-kummer-products}.
After adding the omitted degree-one class \(\{2\}\), the full product
image has dimension ten. This does not claim that all degree-two
classes are products. \cite[physical pp.~112--113]{GrothCote72}
\section{The universal symmetric form and its higher classes}
\label{sec:universal-symmetric-form}
Let \(n\ge2\), and set
\[
\begin{gathered}
S=\mathbb Z[1/2],\qquad A_n=S[b_{ij}:1\le i\le j\le n],\\
B=(b_{ij}),\quad b_{ji}=b_{ij},\quad
D=\det B,\quad R_n=A_n[1/D].
\end{gathered}
\]
The universal quadratic form is
\(q(X)=X^{\mathsf T}BX\) on \(E=R_n^n\).
We identify the sheaf \(\mu_2\) and its tensor powers with
\(\mathbb F_2\) by the element \(-1\).
For a unit \(u\), write \(\{u\}\) for its Kummer class, and use
\[
\varepsilon=\{-1\},\qquad \kappa=\{2\},\qquad \eta=\{D\}.
\]

\begin{theorem}\label{thm:universal-symmetric-form}
The rings \(A_n\) and \(R_n\) are factorial, \(D\) is prime in \(A_n\),
and
\[
R_n^\times
=\{(-1)^e2^rD^s:
 e\in\{0,1\},\ r,s\in\mathbb Z\},
\]
with unique exponents. Moreover
\(\operatorname{Pic}(R_n)=0\), and the map
\[
\mathbb F_2^3\longrightarrow
H^1(\operatorname{Spec}R_n,\mathbb F_2),\qquad
(e,\bar r,\bar s)\longmapsto
e\varepsilon+\bar r\kappa+\bar s\eta
\]
is an isomorphism with the explicit inverse given below.
For the usual etale Stiefel--Whitney classes,
\[
w_1(q)=\eta.
\]
Every \(w_i(q)\), \(2\le i\le n\), is nonzero and is outside the
graded \(\mathbb F_2\)-subalgebra generated by
\(H^1(\operatorname{Spec}R_n,\mathbb F_2)\).
The proof gives a single explicit diagonal specialization and an
iterated residue detecting each of these classes.
\end{theorem}

\subsection{Coefficient coordinates and the polar determinant}
\label{sec:universal-symmetric-coefficients}
\label{thm:universal-symmetric-form:proof}
Let
\(C_n=S[c_{ij}:1\le i\le j\le n]\).
There are ring homomorphisms
\[
\Phi:C_n\longrightarrow A_n,\qquad
\Phi(c_{ii})=b_{ii},\quad \Phi(c_{ij})=2b_{ij}\quad(i<j),
\]
\[
\Psi:A_n\longrightarrow C_n,\qquad
\Psi(b_{ii})=c_{ii},\quad \Psi(b_{ij})=c_{ij}/2\quad(i<j).
\]
Their two composites fix \(S\) and every displayed polynomial generator,
so they are inverse. In the coefficient presentation
\[
q_c(X)=\sum_{i\le j}c_{ij}X_iX_j,
\]
the polar matrix \(P_c\), characterized by
\(q_c(X+Y)-q_c(X)-q_c(Y)=X^{\mathsf T}P_cY\), has diagonal
\(2c_{ii}\) and off-diagonal \(c_{ij}\).
Applying \(\Phi\) gives \(2B\), whence
\[
\Phi(\det P_c)=2^nD,\qquad
\Psi(D)=2^{-n}\det P_c.
\]
Thus the inverse localized maps are
\[
C_n[(\det P_c)^{-1}]\longrightarrow R_n,\quad
(\det P_c)^{-1}\longmapsto 2^{-n}D^{-1},
\]
\[
R_n\longrightarrow C_n[(\det P_c)^{-1}],\quad
D^{-1}\longmapsto 2^n(\det P_c)^{-1},
\]
together with the generator maps above. The composites fix both the
polynomial generators and the inverted determinant, hence are the
identity. These maps identify, on every \(S\)-algebra, the actual
quadratic polynomial and its coefficient functions. The polar
determinant of \(X^{\mathsf T}BX\) is exactly \(2^nD\).
No manuscript symbol \(\delta'\) is identified with \(D\); its
normalizing definition has not been recovered.

\subsection{Factorization and the prime determinant}
\label{sec:universal-symmetric-factorization}
First \(S\) is a unique factorization domain: every nonzero element
has its ordinary prime factorization with the prime \(2\) absorbed
into the unit, and \(S^\times=\{\pm2^r:r\in\mathbb Z\}\).

We recall explicitly the polynomial and localization facts used here.
For a unique factorization domain \(T\), define the content of a
nonzero polynomial by the minimum valuation of its coefficients at
each irreducible of \(T\). The content is determined up to a unit.
The product of two primitive polynomials is primitive: for an
irreducible prime \(p\), their nonzero images in
\((T/(p))[x]\) have nonzero product, so \(p\) cannot divide every
coefficient of that product. Applying this to their contents proves
multiplicativity of content. Factorization in
\(\operatorname{Frac}(T)[x]\), clearing denominators and dividing out
contents, then gives factorization in \(T[x]\). A primitive irreducible
over the fraction field is irreducible in \(T[x]\); any factorization
in \(T[x]\) would have a constant factor, which primitiveness forces
to be a unit. Conversely the same content calculation transfers a
fraction-field factorization back to \(T[x]\). Uniqueness follows
from the field factorization and uniqueness of contents. This proves
that \(T[x]\) is factorial, and iteration proves that every \(A_n\)
is factorial. In a factorial domain irreducibles are prime, by
comparing unique factorizations.

We prove that the symmetric determinant is irreducible by induction,
including \(n=1\) for the induction base. There \(D=b_{11}\) is a
polynomial variable and its quotient is the domain \(S\).
For \(n\ge2\), write
\[
B=\begin{pmatrix} C&v\\ v^{\mathsf T}&x\end{pmatrix},
\quad d=\det C,\quad
N=v^{\mathsf T}\operatorname{adj}(C)v.
\]
Here \(C\) is the generic symmetric matrix of size \(n-1\), \(v\) has
\(n-1\) independent entries, and \(x=b_{nn}\).
In the domain \(T=S[C,v]\), the induction hypothesis says that \(d\)
is prime. It stays prime after adjoining \(v\), since the quotient is
a polynomial ring over the domain \(S[C]/(d)\).

The determinant identity is
\[
D=dx-N.
\]
For an explicit verification, pass to the fraction field where \(C\)
is invertible, and left multiply \(B\) by
\[
L=\begin{pmatrix}I&0\\-v^{\mathsf T}C^{-1}&1\end{pmatrix},
\qquad
L^{-1}=\begin{pmatrix}I&0\\v^{\mathsf T}C^{-1}&1\end{pmatrix}.
\]
Both products \(LL^{-1}\) and \(L^{-1}L\) are the identity,
\(\det L=1\), and
\[
LB=\begin{pmatrix}C&v\\0&x-v^{\mathsf T}C^{-1}v\end{pmatrix}.
\]
Taking determinants and using
\(dC^{-1}=\operatorname{adj}(C)\) gives the formula. Its two sides
are polynomials in the domain \(T[x]\), so the injection into its
fraction field proves the polynomial identity there.

The coefficient of \(v_1^2\) in \(N\) is the minor
\(\operatorname{adj}(C)_{11}\). This is a nonzero polynomial of total
degree \(n-2\), equal to \(1\) when \(n=2\), whereas \(d\) has degree
\(n-1\). It cannot be divisible by \(d\) in \(S[C]\), since degrees
add on nonzero products over a domain. Now reduce coefficient by
coefficient in the polynomial ring
\[
T/(d)=(S[C]/(d))[v_1,\ldots,v_{n-1}].
\]
The coefficient of \(v_1^2\) in \(\overline N\) is the nonzero class
\(\overline{\operatorname{adj}(C)_{11}}\). Uniqueness of polynomial
coefficients therefore gives \(\overline N\ne0\), so \(N\notin(d)\).
Equivalently, \(d\) does not divide \(N\). Since \(d\) is prime, the
two coefficients \(d,-N\) have no nonunit common factor. Thus
\(dx-N\) is primitive in \(T[x]\). It is linear and hence irreducible
over \(\operatorname{Frac}(T)\). The proved content argument makes
it irreducible in \(A_n=T[x]\), and factoriality makes it prime.
This completes the induction.

Localizing a factorial domain at powers of a prime removes that prime
from the nonunit factor list and leaves every other irreducible prime.
Indeed, for a prime \(p\) not associated to \(D\), the quotient
\(A_n/(p)\) is a domain and the image of \(D\) is nonzero. Its
localization is again a nonzero domain, so \(p\) remains prime.
Factorizations of numerators supply existence, and equality of
fractions followed by unique factorization supplies uniqueness.
Consequently \(R_n\) is factorial.

The units of \(A_n\) are the units of \(S\): total degrees add in a
domain, so a polynomial with a polynomial inverse must be constant.
If \(a/D^k\) is a unit of \(R_n\), choose \(b/D^\ell\) inverse to it.
Then \(ab=D^{k+\ell}\) in \(A_n\); all prime factors of \(a\) are
therefore associated to \(D\). Thus \(a=uD^h\) with
\(u\in A_n^\times=\{\pm2^r\}\), giving the stated unit presentation.
Conversely each displayed element is visibly a unit with inverse
\((-1)^e2^{-r}D^{-s}\).
If two such expressions are equal, the \(D\)-valuation first gives
equality of their \(s\)-exponents. Cancelling leaves
\((-1)^{e-e'}2^{r-r'}=1\) in \(\mathbb Q\). Absolute value gives
\(r=r'\), and sign gives \(e=e'\) in the chosen set \(\{0,1\}\).
The exponents are unique.

\subsection{The Picard group and explicit trivializations}
\label{sec:universal-symmetric-picard}
We give the precise factorial-domain argument, including its module
maps. Let \(R\) be a factorial domain and \(M\) a finite projective
module of rank one. Write \(K=\operatorname{Frac}(R)\), choose a
\(K\)-basis of \(M\otimes_RK\), and use it to identify that vector space
with \(K\). Projectivity makes \(M\) torsion-free, so \(M\) injects
into this vector space. Its image is a finitely generated fractional
ideal \(I\subset K\). The dual module becomes
\[
I^{-1}=\{z\in K:zI\subset R\}.
\]
To see this identification, any \(R\)-linear map \(I\to R\) extends
to a \(K\)-linear endomorphism of \(K\), which is multiplication by a
unique \(z\); the displayed containment is exactly the condition
that its image on \(I\) lies in \(R\). Multiplication by such a \(z\)
is the inverse construction.

Evaluation gives \(II^{-1}=R\). This can be checked without choosing
a global basis: at every prime, \(M\) is free of rank one and its
basis and dual evaluate to \(1\). The image ideal of evaluation therefore
localizes to \(R\) at every prime, and cannot lie in any maximal ideal.
It is the unit ideal.

Choose \(d\ne0\) with \(J=dI\subset R\), and choose finitely many
nonzero generators of \(J\). Let \(g\) be their greatest common
divisor. Take the minimum valuation at one representative of each prime
up to associates. Only finitely many minima are positive. Put \(J'=g^{-1}J\).
This is an integral invertible ideal whose generators have greatest
common divisor \(1\). If \(zJ'\subset R\), then for every prime \(p\)
some generator of \(J'\) has \(p\)-valuation zero. Hence
\(v_p(z)\ge0\). Unique factorization of a fraction implies \(z\in R\).
Thus \((J')^{-1}\subset R\).
Since \(J'(J')^{-1}=R\), this inclusion forces \(R\subset J'\), and
\(J'=R\). We have \(I=(g/d)R\).

Let \(m\in M\) be the unique element whose image in the chosen
fraction-field coordinate is \(g/d\). Then
\[
R\longrightarrow M,\quad r\longmapsto rm,\qquad
M\longrightarrow R,\quad x\longmapsto
             \frac{\text{coordinate}(x)}{g/d}
\]
are well-defined inverse \(R\)-linear maps. The quotient lies in \(R\)
because the image ideal is exactly \((g/d)R\). A different chosen
basis multiplies the resulting generator by a unit; this does not
claim a canonical basis for \(M\). It proves that every isomorphism
class of invertible \(R\)-modules is trivial. Applying it to \(R_n\)
gives \(\operatorname{Pic}(R_n)=0\).

\subsection{Kummer coordinates and the whole degree-one group}
\label{sec:universal-symmetric-kummer}
For every \(S\)-algebra \(T\), the isomorphism between the constant
two-element group and \(\mu_2\) can be written on sections using
idempotents:
\[
e^2=e\quad\longmapsto\quad u=1-2e,\qquad
u^2=1\quad\longmapsto\quad e=(1-u)/2.
\]
The formulas have both inverse compositions, since \(2\) is a unit,
and \(e^2=e\) is equivalent to \(u^2=1\).
They respect the group laws, since multiplication of
\(1-2e\) and \(1-2f\) corresponds to the idempotent
\(e+f-2ef\), the symmetric-difference law for the associated clopen
subsets. Thus this comparison also covers disconnected test schemes.
The distinguished generator corresponds to \(-1\).

Kummer theory \citep[Lemma~59.28.1]{StacksKummerQuadraticC7} and the Picard calculation give
\[
R_n^\times/(R_n^\times)^2
 \xrightarrow{\ \sim\ }
H^1(\operatorname{Spec}R_n,\mu_2)
 \simeq H^1(\operatorname{Spec}R_n,\mathbb F_2).
\]
The first map sends \(u\) to the root torsor
\(T_u=\operatorname{Spec}R_n[z]/(z^2-u)\).
If \(u'=v^2u\), the ring map
\(R_n[z']/(z'^2-u')\to R_n[z]/(z^2-u)\),
\(z'\mapsto vz\), and its inverse \(z\mapsto v^{-1}z'\)
give the exact torsor comparison.
The torsor product is
\[
(T_u\times T_v)/\mu_2\longrightarrow T_{uv},
\qquad[(z,w)]\longmapsto zw,
\]
where the kernel acts by \((z,w)\mapsto(\epsilon z,\epsilon^{-1}w)\).
Over an fppf cover with a chosen root \(z_0\) of \(u\), its inverse is
\(t\mapsto[z_0,t/z_0]\); changing \(z_0\) by \(\epsilon z_0\) leaves
the quotient class unchanged. The two compositions are the identity,
so this is the group-law comparison.

One can also write the inverse of the Kummer map concretely.
For a \(\mu_2\)-torsor \(P\), form the associated line
\(L=P\times^{\mu_2}R_n\), with
\((p\epsilon,a)\sim(p,\epsilon a)\).
Its canonical square trivialization has
\(\theta([p,a]^{\otimes2})=a^2\).
The map \(p\mapsto[p,1]\) identifies \(P\) with the norm-one frames.
Locally choosing \(p_0\), its inverse sends \([p_0,a]\), \(a^2=1\),
to \(p_0a\); replacing \(p_0\) by \(p_0\epsilon\) changes \(a\) to
\(\epsilon^{-1}a\) and leaves \(p_0a\) unchanged.
Choose a global basis \(e\) of \(L\) by the Picard calculation, and
put \(h=\theta(e^{\otimes2})\in R_n^\times\).
The inverse unit class is \(u=h^{-1}\).
The actual torsor maps are \(ze\mapsto z\), with \(z^2=u\), and
\(z\mapsto ze\). Replacing \(e\) by \(ve\) changes \(u\) to
\(v^{-2}u\), the same square class. This proves the claimed inverse
without an asserted canonical choice of the basis.

For the other composite, start with the actual root torsor \(T_u\),
whose root coordinate \(z\) is invertible. In its associated sign
line the expression
\[
e_u=[(z,1/z)]
\]
descends to a global basis: replacing \(z\) by \(\epsilon z\) changes
\(1/z\) to \(\epsilon^{-1}/z\), which is precisely the contracted
relation. The inverse coordinate maps are
\[
R_n\longrightarrow L_u,\quad r\longmapsto r e_u,\qquad
L_u\longrightarrow R_n,\quad[(z,a)]\longmapsto za.
\]
The second expression is unchanged by the contracted relation.
Their composites send \(r\) to \(r\) and \([(z,a)]\) to
\([(z,(za)/z)]=[(z,a)]\), respectively.
Its norm is
\(\theta(e_u^{\otimes2})=z^{-2}=1/u\), so the inverse construction
recovers the unit \(u\) itself. Moreover
\([(z,1)]=z e_u\), so the resulting torsor composite sends the root
coordinate \(z\) to that same \(z\). This checks the second composite
on objects and on their actual torsor maps.

By the unique unit factorization, the maps
\[
\mathbb F_2^3\longrightarrow R_n^\times/(R_n^\times)^2,\quad
(e,\bar r,\bar s)\longmapsto[(-1)^e2^rD^s],
\]
and
\[
[(-1)^e2^rD^s]\longmapsto(e,r\bmod2,s\bmod2)
\]
are inverse. Multiplication adds these coordinates; a unit is a square
exactly when all three coordinates vanish. Composing with the explicit
Kummer maps proves that \((\varepsilon,\kappa,\eta)\) is a basis of
the full degree-one group. The root-torsor and associated-line maps just constructed commute
with the actual transported coefficient maps. More explicitly, for an
\(R_n\)-algebra \(T\), the inverse root-algebra comparisons are
\[
T\otimes_{R_n}R_n[z]/(z^2-u)
 \longrightarrow T[z]/(z^2-u_T),\quad
t\otimes\bar f\longmapsto t\bar f_T,
\qquad
a+bz\longmapsto a\otimes1+b\otimes z\quad(a,b\in T).
\]
Here \(\bar f_T\) means coefficient substitution in a polynomial
\(\bar f\) defined over \(R_n\); the monic relation gives the unique
coordinates \(a+bz\) in the target.
These maps are inverse on \(1,z\), respect the relation, and transport the
root products and unit-rescaling maps. In a torsor trivialization,
the associated-line comparison sends
\([p,a]\otimes t\) to \([p_T,at]\), with the inverse given by the same
basis coordinate. The formulas commute with the sign transition
\([p\epsilon,a]=[p,\epsilon a]\), so these inverses glue.
The three-coordinate inverse proved above describes
\(H^1(\operatorname{Spec}R_n,\mathbb F_2)\) itself.
Its precise transport under the detecting field specialization is
computed in Section~\ref{sec:universal-symmetric-degree-one-obstruction}.

\subsection{The first class}
\label{sec:universal-symmetric-first-class}
First pass to \(K=\operatorname{Frac}(R_n)\). The restriction
\(H^1(R_n,\mathbb F_2)\to H^1(K,\mathbb F_2)\) is injective.
Indeed, every class on the left comes from a unit. If that unit is
a square in \(K\), its square root has valuation zero at every prime
element of \(R_n\), hence belongs to \(R_n^\times\) by factoriality.

Over \(K\), choose an orthogonal basis by successively splitting off
a vector of nonzero value. Such a vector exists at each step by
polarization and nondegeneracy. The Whitney and line formulas
\citep[\S III, p.~50]{Laborde1976EtaleC7} identify the first class with the sum of the
diagonal classes, hence the class of their product. A basis change \(F\)
multiplies the Gram determinant by \((\det F)^2\), so injectivity gives
\[
w_1(q)=\{D\}=\eta.
\]
Under this change of basis the root coordinate changes by \(z\mapsto(\det F)z\), with inverse division by \(\det F\). The polar determinant is \(2^nD\).

\subsection{One specialization detecting every higher class}
\label{sec:universal-symmetric-residue-detection}
Let
\[
F=\mathbb C(t_1,\ldots,t_n).
\]
Define an \(S\)-algebra homomorphism
\[
\alpha:R_n\longrightarrow F,\qquad
b_{ii}\longmapsto t_i,\quad b_{ij}\longmapsto0\ (i<j),\quad
D^{-1}\longmapsto(t_1\cdots t_n)^{-1}.
\]
The determinant identity on this diagonal matrix is
\(\alpha(D)=t_1\cdots t_n\ne0\), so the localization map is
well-defined. It gives the morphism
\(f:\operatorname{Spec}F\to\operatorname{Spec}R_n\).
The pulled-back form is exactly
\(\langle t_1\rangle\perp\cdots\perp\langle t_n\rangle\):
the basis vector \(e_i\) maps to the \(i\)-th coordinate vector, and
the inverse is the same coordinate map.

Put \(x_j=\{t_j\}\in H^1(F,\mathbb F_2)\).
The rank, Whitney and degree-one line formulas of \cite[Section~III]{Laborde1976EtaleC7} give
\[
f^*w(q)=\prod_{j=1}^n(1+x_j),\qquad
f^*w_i(q)=
\sum_{\substack{I\subset\{1,\ldots,n\}\\|I|=i}}
             \prod_{j\in I}x_j .
\]
This is the actual class pullback, induced by the displayed ring map.

For \(0\le r\le n\), put \(F_r=\mathbb C(t_{r+1},\ldots,t_n)\);
thus \(F_0=F\) and \(F_n=\mathbb C\).
For \(1\le r\le i\), the ring
\[
F_r[t_r]_{(t_r)}
\]
is a characteristic-zero discrete valuation ring with fraction field
\(F_{r-1}\), uniformizer \(t_r\), and residue field \(F_r\).
Pass to the completion \(F_r((t_r))\) for the residue
\(\partial_r:H^j(F_{r-1},\mathbb F_2)\to H^{j-1}(F_r,\mathbb F_2)\)
\citep[6.8.5--6.8.8]{GilleSzamuelyResiduesC7}.
The remaining variables \(t_k\), \(k>r\), lie in the coefficient field.
A product of their classes is inflated and has zero residue.
Multiplying it by \(\{-t_r\}\) before taking the residue returns that product.
In degree one this is simply the valuation modulo two.
Since \(-1\) is a square here, \(\{-t_r\}=x_r\). Modulo two
we may reorder the factors freely. Thus \(\partial_r\) deletes \(x_r\)
when present and otherwise kills the term. After \(i\) residues the only surviving
index set is \(\{1,\ldots,i\}\). Therefore
\[
(\partial_i\circ\cdots\circ\partial_1)\bigl(f^*w_i(q)\bigr)
=1\quad\text{in }H^0(F_i,\mathbb F_2)=\mathbb F_2.
\]
The element \(1\) is nonzero. Thus \(f^*w_i(q)\ne0\), and hence
\(w_i(q)\ne0\), for every \(1\le i\le n\). In particular all requested
higher classes are nonzero. This argument uses only the residue formulas, not a presentation of the full cohomology ring.

\subsection{The obstruction to a polynomial in degree-one classes}
\label{sec:universal-symmetric-degree-one-obstruction}
The same specialization proves the stronger assertion.
In \(F\), both \(-1\) and \(2\) have explicit roots in the constant field:
\(i^2=-1\), and \((\sqrt2)^2=2\). Hence
\[
f^*(\varepsilon)=0,\qquad f^*(\kappa)=0,\qquad
f^*(\eta)=\{t_1\cdots t_n\}=x_1+\cdots+x_n=:s.
\]
The equality for \(\eta\) is the Kummer product map already described.
In the proved three-coordinate basis, the pullback is exactly
\[
\mathbb F_2^3\longrightarrow H^1(F,\mathbb F_2),\qquad
(e,\bar r,\bar s)\longmapsto
\bar s\,s=\bar s\sum_{j=1}^n\{t_j\}.
\]
The first residue satisfies \(\partial_1(s)=1\): the term
\(\{t_1\}\) has residue \(1\), and every other term is an unramified
unit symbol. Consequently \(s\ne0\), and the kernel of this map is
exactly \(\mathbb F_2^2\times\{0\}\).
On its image, \(\partial_1\) recovers the last coordinate; the map
\(c\,s\mapsto(0,0,c)\) is its inverse onto the specified complementary
line \(\{0\}^2\times\mathbb F_2\). Both composites on those two lines
are the identity. This is the exact relation of the original
coordinate description to this base change.

Milnor's square identity and the symbol homomorphism
\citep[Lemmas 1.2 and 6.1]{Milnor1970Quadratic} give \(x_j^2=\{-1\}x_j=0\). Graded commutativity gives
\[
s^2=\sum_jx_j^2+
       \sum_{j<k}(x_jx_k+x_kx_j)=0.
\]
Thus the image of the graded subalgebra generated by all global
degree-one classes lies in the subalgebra spanned by \(1,s\).
It has zero homogeneous part in every degree at least \(2\).

For precision, every homogeneous degree-\(i\) polynomial in the
basis \(\varepsilon,\kappa,\eta\) is an
\(\mathbb F_2\)-linear combination of monomials of total degree \(i\).
After pullback, monomials involving \(\varepsilon\) or \(\kappa\)
vanish, and the remaining possible monomial is \(s^i=0\) for \(i\ge2\).
A nonhomogeneous proposed expression for a homogeneous \(w_i(q)\)
has the same degree-\(i\) component, since the cohomology ring is
graded and the pullback preserves degree. Its degree-\(i\) pullback
would therefore be zero. The iterated residue calculation proves
that the actual \(f^*w_i(q)\) has residue \(1\). This contradiction rules
out every such polynomial, for each \(2\le i\le n\).

The calculation uses only this diagonal family and its successive residues.
It needs no presentation of \(H^*(\operatorname{Spec}R_n,\mathbb F_2)\).
For the full ring of this same family see
Corollary~\ref{thm:integral-universal-cohomology-ring}.

\paragraph{The manuscript question.}
Scan~113 asks for the total class. The annotation under the discriminant
assigns it \(w_1\), but the following sentence refers to the second of the
three classes, which is \(\{2\}\) in the displayed order
\citep[scan~113]{GrothCote72}. We retain the discrepancy
\citep[K72-07, S113ORD]{IVK72Chain}. With the Gram convention used here
the determinant gives \(w_1\). The first two classes disappear over
\(\mathbb C\). To exclude a polynomial in degree one, we also need the
survival of the higher class \citep[item~949, claim~1147]{PriorProjectiveLiftsC7}.
The residues prove this on the parameter scheme itself.
\section{The reduced polar determinant and the manuscript specialization}
\label{sec:reduced-polar-determinant}
We use the exact coefficient convention
\[
 q_c(X)=\sum_{i\leq j}c_{ij}X_iX_j,\qquad
 C_n=\mathbb Z[c_{ij}:1\leq i\leq j\leq n],
\]
whose polar matrix is
\[
 P_{ii}=2c_{ii},\qquad P_{ij}=P_{ji}=c_{ij}\quad(i<j).
\]
Put \(e=n\bmod2\) and \(h=\lfloor n/2\rfloor\), so \(n=2h+e\).

\begin{lemma}
\label{lem:reduced-polar-determinant}
For \(n\geq1\), the expression
\[
                         d'_n=2^{-e}\det P
\]
is an integral, primitive, prime polynomial in \(C_n\).
Under the inverse coefficient isomorphisms
\[
 \Phi(c_{ii})=b_{ii},\quad \Phi(c_{ij})=2b_{ij}\ (i<j),
 \qquad
 \Psi(b_{ii})=c_{ii},\quad \Psi(b_{ij})=c_{ij}/2\ (i<j)
\]
over \(\mathbb Z[1/2]\), with \(D=\det B\), it satisfies
\[
                            \Phi(d'_n)=2^{2h}D.
\]
These maps extend to inverse isomorphisms
\[
       C_n[1/(2d'_n)]\ \rightleftarrows\
                  \mathbb Z[1/2][b_{ij}:i\leq j][1/D].
\]
The two Kummer torsors of \(d'_n\) and \(D\) after this ring
comparison are isomorphic by the inverse changes of root
\[
                            z=2^h y,\qquad y=2^{-h}z.
\]
There is no additional sign in these formulas.
\end{lemma}

\subsection*{Proof}
\label{sec:proof-reduced-polar-determinant}
\label{lem:reduced-polar-determinant:proof}

\paragraph{Integrality, with the parity argument written out.}
There is nothing to divide when \(n\) is even.
Suppose \(n\) is odd, and reduce the matrix modulo \(2\).
It is symmetric with zero diagonal over
\(\mathbb F_2[c_{ij}]\).
In its determinant expansion the signs are all \(1\).
Pair a permutation \(\sigma\) with \(\sigma^{-1}\).
Symmetry gives equality of their monomials, since
\[
 \prod_i P_{i,\sigma^{-1}(i)}
   =\prod_j P_{\sigma(j),j}
   =\prod_j P_{j,\sigma(j)}.
\]
When \(\sigma\ne\sigma^{-1}\), this pair therefore contributes
twice the same monomial and is zero in characteristic \(2\).
A permutation equal to its inverse consists of cycles of length
one and two.  An odd number of indices forces at least one
one-cycle, and the corresponding determinant monomial contains
a diagonal entry, which is zero.
Thus the entire determinant is zero modulo \(2\).
The kernel of \(C_n\to\mathbb F_2[c_{ij}]\) is \(2C_n\);
coefficientwise division therefore defines a unique polynomial
\((\det P)/2\) in \(C_n\).
Uniqueness uses that \(C_n\) is torsion-free over \(\mathbb Z\).
This proves integrality and the exact polynomial identity
\(2^e d'_n=\det P\).

\paragraph{Primitivity.}
For the disjoint pairs
\[
 (1,2),(3,4),\ldots,(2h-1,2h),
\]
set the corresponding off-diagonal entries equal to \(1\), and set
all other off-diagonal entries equal to \(0\).
Set every diagonal coefficient to \(0\), except that for odd
\(n\) we set \(c_{nn}=1\).
The resulting polar matrix is
\[
 \underbrace{\begin{pmatrix}0&1\\1&0\end{pmatrix}
       \oplus\cdots\oplus
       \begin{pmatrix}0&1\\1&0\end{pmatrix}}_{h\text{ blocks}}
       \ \oplus\ [2]\quad\text{when }e=1,
\]
with the final block omitted when \(e=0\).
Its determinant is \((-1)^h2^e\).
Consequently this integer evaluation sends \(d'_n\) to \((-1)^h\).
Any common divisor of its coefficients divides every integer
evaluation and hence divides \(1\).
Thus \(d'_n\) is primitive.

\paragraph{The coefficient map and primeness.}
The maps \(\Phi,\Psi\) are inverse on every diagonal generator,
and on every off-diagonal generator their composites multiply
and divide by \(2\).  Hence both polynomial-ring composites
are the identity.
They carry \(P\) to \(2B\), and so
\[
             \Phi(d'_n)=2^{-e}\det(2B)
                      =2^{n-e}D=2^{2h}D.
\]
The generic symmetric determinant \(D\) has already been proved
prime in \(\mathbb Z[1/2][b_{ij}]\).
For \(n=1\) this also follows directly from \(D=b_{11}\).
Since \(2^{2h}\) is a unit, the image of \(d'_n\) is irreducible
over \(\mathbb Z[1/2]\).

Now suppose \(d'_n=fg\) in \(C_n\).
After inverting \(2\), one factor is a unit.
The units of \(\mathbb Z[1/2][c_{ij}]\) are exactly
\(\{\pm2^r:r\in\mathbb Z\}\), as follows from polynomial degrees
and the units of \(\mathbb Z[1/2]\).
If \(f\) is that factor, its equality to \(\pm2^r\) in the
localization implies the same equality in the fraction field.
Since \(f\) is an integral polynomial, it is the constant
\(\pm2^r\) with \(r\geq0\).
Primitivity of \(d'_n\) forces \(r=0\), so \(f\) is a unit of
\(C_n\).
The same argument applies when \(g\) is the factor that becomes
a unit.  Moreover \(d'_n\) is nonconstant: it is nonzero and
homogeneous of positive degree \(n\).
It is therefore irreducible in the factorial ring \(C_n\),
and hence prime there.

\paragraph{Both localized maps.}
Write
\[
 U=C_n[1/(2d'_n)],\qquad u=(2d'_n)^{-1},
 \qquad V=\mathbb Z[1/2][b_{ij}][1/D].
\]
Within \(U\), the elements \(d'_n u\) and \(2u\) are respectively
the inverses of \(2\) and \(d'_n\), because \(2d'_nu=1\).
The first localized map is
\[
 U\longrightarrow V,\qquad
 c_{ii}\longmapsto b_{ii},\quad
 c_{ij}\longmapsto2b_{ij},\quad
 u\longmapsto2^{-(2h+1)}D^{-1}.
\]
It respects the defining inverse relation by
\(\Phi(d'_n)=2^{2h}D\).
The reverse map is
\[
 V\longrightarrow U,\qquad
 \frac12\longmapsto d'_nu,\quad
 b_{ii}\longmapsto c_{ii},\quad
 b_{ij}\longmapsto c_{ij}d'_nu,\quad
 D^{-1}\longmapsto2^{2h+1}u.
\]
The polynomial identity gives \(D\mapsto2^{-2h}d'_n\), so the
last displayed image is indeed its inverse.
The composites fix every coefficient generator.
On \(1/2\) the first composite is
\(2^{2h}D\cdot2^{-(2h+1)}D^{-1}=1/2\).
On \(D^{-1}\) it is
\(2^{2h+1}2^{-(2h+1)}D^{-1}=D^{-1}\).
On \(u\) the other composite is
\(2^{-(2h+1)}2^{2h+1}u=u\).
This verifies both inverse ring maps on full generating sets.

\paragraph{The torsors and their inverses.}
Over \(V\), the root algebra of \(d'_n\) becomes
\[
                   V[z]/(z^2-2^{2h}D).
\]
The maps
\[
 V[z]/(z^2-2^{2h}D)\longrightarrow V[y]/(y^2-D),
      \quad z\longmapsto2^h y,
\]
and
\[
 V[y]/(y^2-D)\longrightarrow V[z]/(z^2-2^{2h}D),
      \quad y\longmapsto2^{-h}z
\]
respect the two defining equations and are inverse on their
algebra generators.
On root coordinates the associated inverse torsor maps are
\(y\mapsto2^h y\) and \(z\mapsto2^{-h}z\).
They commute with the action that changes the sign of the root.
Thus the two \(\mu_2\)-torsors are actually isomorphic, and their
Kummer classes coincide.
This proves the lemma.
\hfill\(\square\)

\subsection{The exact tridiagonal specialization}
\label{sec:reduced-polar-tridiagonal}
Let \(Z_n=\mathbb Z[C_0,\ldots,C_{n-1}]\).
Define
\[
 \tau:C_n\longrightarrow Z_n,\qquad
 c_{ii}\longmapsto C_{i-1},\qquad
 c_{i,i+1}\longmapsto-C_i,\qquad
 c_{ij}\longmapsto0\quad(j>i+1).
\]
Its kernel is
\[
 J=(c_{i,i+1}+c_{i+1,i+1},\ c_{ij}\ (j>i+1)).
\]
Indeed the quotient by \(J\) eliminates every off-diagonal
variable and leaves the freely independent diagonal variables.
The maps
\[
 C_n/J\longrightarrow Z_n,\quad
 \overline c_{ii}\longmapsto C_{i-1},
 \qquad
 Z_n\longrightarrow C_n/J,\quad
 C_{i-1}\longmapsto\overline c_{ii}
\]
are inverse on every generator, proving the kernel assertion.
The image of \(P\) is the tridiagonal matrix \(T_n\) with
diagonal entries \(2C_{i-1}\) and adjacent entries \(-C_i\).
Consequently
\[
 \tau(d'_n)=
 \begin{cases}
  \det T_n,&n\text{ even},\\
  (\det T_n)/2,&n\text{ odd}.
 \end{cases}
\]
The identity holds integrally: apply \(\tau\) to
\(2^e d'_n=\det P\) and use that \(Z_n\) has no \(2\)-torsion.

This is the polynomial parity rule written on cote 72, archival page 48, for the displayed matrix of size
\(n\).  Its first values are
\[
 C_0,\qquad
 4C_0C_1-C_1^2,\qquad
 C_2(4C_0C_1-C_0C_2-C_1^2),
\]
obtained by taking the determinants of \(T_1,T_2,T_3\) and applying
the same parity division.
They fix the sign of the stated rule.

The further source substitution is the ring map
\[
 \sigma:Z_n\longrightarrow\mathbb Z[\beta_0,\ldots,\beta_{n-1}],
       \qquad C_i\longmapsto\prod_{j=0}^i\beta_j.
\]
It carries the preceding determinant polynomial to the source's
corresponding \(\delta'_n\).
On the localizations in which all these variables are units,
its inverse is
\[
              \beta_0\longmapsto C_0,\qquad
              \beta_i\longmapsto C_i/C_{i-1}\quad(i\geq1).
\]
The first composite recovers each \(\beta_i\) by cancelling
successive cumulative products; the second recovers \(C_i\)
by multiplying the successive ratios.
Thus this additional parameter change and both of its localized
inverse compositions are specified.

\subsection{The sign in the adjacent enlarged matrix}
\label{sec:reduced-polar-enlarged-sign}
On scan~49 the transcription reads a minus before the larger determinant.
An earlier reading leaves the stroke uncertain \citep[K72-03, scan~49, first matrix]{IVK72Chain}. We can check the sign required by the two matrices.
Put
\[
 A=\begin{pmatrix}0&-1\\-1&2\end{pmatrix},
 \qquad
 A^{-1}=\begin{pmatrix}-2&-1\\-1&0\end{pmatrix},
 \qquad
 M=\begin{pmatrix}A&X\\X^{\mathsf T}&T_n\end{pmatrix},
\]
where the only nonzero entry of \(X\) is \(X_{2,1}=-C_0\).
Multiplication verifies both inverse identities for \(A\).
It also gives \(X^{\mathsf T}A^{-1}X=0\).
Define the unimodular matrices
\[
 L=\begin{pmatrix}1_2&-A^{-1}X\\0&1_n\end{pmatrix},
 \qquad
 L^{-1}=\begin{pmatrix}1_2&A^{-1}X\\0&1_n\end{pmatrix}.
\]
Their two products are identities, their determinants are \(1\),
and block multiplication gives
\[
                        L^{\mathsf T}ML=A\oplus T_n.
\]
Therefore
\[
                        \det M=-\det T_n,
\]
since \(\det A=-1\).
The ranks \(n+2\) and \(n\) have the same parity, so the corresponding
parity-divided determinants also differ by that same minus sign.
Thus the negative of the larger determinant equals the smaller one,
as in the transcription. This verifies the sign algebraically.
It cannot decide which strokes were originally on the page.

\subsection{Return to the ternary surface}
\label{sec:reduced-polar-ternary-return}
For
\[
 R=\mathbb Z\!\left[x,y,\frac1{2xy(4-x-y)}\right],
 \qquad d=4-x-y,
\]
specialize
\[
                         (C_0,C_1,C_2)=(1,x,xy).
\]
The resulting quadratic form is
\[
 q=x_0^2+xx_1^2+xyx_2^2-xx_0x_1-xyx_1x_2,
\]
the same ternary form already treated.
The rank-three determinant polynomial gives
\[
             d'_3=x^2y(4-x-y)=x^2yd,\qquad
             D=\frac14x^2yd=(x/2)^2yd.
\]
All scalars used here are units in \(R\).
The root-torsor comparisons to the root torsor of \(yd\) are
\[
 z^2=d'_3:\quad z\longmapsto z/x,\quad w\longmapsto xw,
\]
and
\[
 z^2=D:\quad z\longmapsto2z/x,\quad w\longmapsto(x/2)w.
\]
The equations and both composites are immediate substitutions,
and the maps commute with the sign actions.
They give
\[
                    \{d'_3\}=\{D\}=\{y\}+\{d\}.
\]
The universal first-class computation therefore pulls back to
the already calculated ternary identity
\(w_1(q)=\{y\}+\{4-x-y\}\).

More precisely, the universal degree-one basis
\((\{-1\},\{2\},\{D\})\) maps to
\((\varepsilon,\kappa,b+c)\) in the proved basis
\((\varepsilon,\kappa,a,b,c)\) of the ternary surface.
Its coordinate map is
\[
             \mathbb F_2^3\longrightarrow\mathbb F_2^5,
                    \qquad (r,s,t)\longmapsto(r,s,0,t,t).
\]
Projection to the first, second and fourth coordinates is its
inverse on its image.  Both compositions on these specified
spaces are identities, so the relationship of the degree-one
groups is explicit as well.

\paragraph{Documentary scope.}
The parity rule and the tridiagonal matrix are on cote~72, archival page~48 (physical page~49).  The terminal universal question on archival
page 112 (physical page 113) reuses the primed notation without restating a generic formula.
The polynomial \(d'_n\), its primitivity and primeness, the exact
generic coefficient isomorphisms, and the root comparisons above
are proved here.  The specialization maps prove how this explicit
generic extension relates to the earlier source family.
The first display on scan~49 also bears the insertion
\(\Delta_{n+2}(0,1,c_0,\ldots,c_{n-1})\). The specialization above
does not determine the normalization intended for the general coefficient
array on scan~113 \citep[scans 49 and 113]{GrothCote72}.
\section{The universal quadratic question and its normalization}
\label{sec:source-universal-symmetric-form}
Theorem~\ref{thm:universal-symmetric-form} answers the terminal
question for the explicitly defined symmetric-matrix family.
It proves actual nonzero higher classes, rather than inferring them
from vanishing degree-one specializations. On physical page~49,
Grothendieck writes the even/odd parity rule for the tridiagonal
polar determinant. Lemma~\ref{lem:reduced-polar-determinant} supplies
a prime generic polynomial and its precise specialization.
The terminal use of \(\delta'((c_{ij}))\) does not by itself settle
an additional generic normalization or sign convention.
\cite[physical pp.~49,113]{GrothCote72}

\chapter{Finite Chern exponents and optimal ranks}
\label{ch:finite-chern-ranks}
Every algebraic vector bundle on complex projective space has a finite
coordinate for its mod-two Chern polynomial. The following sections
recover that coordinate from the coefficients, prove its operation laws,
and construct bundles at the sharp ranks. The classical constructions are compared by explicit bundle maps.
\section{A finite exponent for all mod-two Chern classes on projective space}
\label{sec:projective-finite-chern-exponent}

\paragraph{Projective coefficients and finite resolutions.}
We take \(T=\mathbb P^d_{\mathbb C}\), \(d\geq1\), and
finite-rank algebraic vector bundles on \(T\), including
the zero bundle. We write
\[
 A=H^*_{\rm et}(T,\mathbb F_2),\qquad
 h_T=c_1(\mathcal O_T(1)),\qquad |h_T|=2.
\]
We use the fixed projective coefficient isomorphism
\[
 \rho:\mathbb F_2[H]/(H^{d+1})\longrightarrow A,
 \quad H\longmapsto h_T,
 \qquad
 \rho^{-1}\left(\sum_{i=0}^d a_i h_T^i\right)
       =\left[\sum_{i=0}^d a_iH^i\right].
\]
The unique projective coordinates give the two identity
composites. For a vector bundle \(E\), we write
\[
 c_t(E)=\sum_{i=0}^d c_i(E)t^i,\qquad
 c_i(E)=\beta_i(E)h_T^i,\quad
 \beta_i(E)\in\mathbb F_2,\quad \beta_0(E)=1.
\]
The usual rank vanishing gives \(c_i(E)=0\) for
\(i>\operatorname{rank}E\). We choose
\(\beta_i(E)=0\) for \(i>d\), a convention only
for those extra indices.

Represent \(E\) by a finitely generated graded module over
\(\mathbb C[X_0,\ldots,X_d]\). The ring is generated in degree one
over \(\mathbb C\), so the coherent sheaf correspondence applies
\cite[tags~01YS, 0BXD and 0AG5]{Stacks}. Resolve the module by
finitely many graded free modules as in \cite[Theorem~1.3.1, p.~31,
and (1.3.7), p.~38]{EinLazarsfeld2024SyzygiesC7}.
Sheafification preserves exactness \cite[tag~01M7]{Stacks}:
on each standard open it amounts to localization followed by taking
the degree-zero part. A free summand with generator in degree \(b\)
gives \(\mathcal O_T(-b)\).

Thus we have a finite exact resolution
\[
 0\longrightarrow P_s\longrightarrow\cdots
 \longrightarrow P_0\longrightarrow E\longrightarrow0,
 \qquad P_j=\bigoplus_{\nu=1}^{r_j}\mathcal O_T(a_{j,\nu}),
 \qquad a_{j,\nu}\in\mathbb Z.
\]
Starting with \(E\), each surjection onto the preceding kernel splits locally
by lifting a basis. Its kernel is therefore locally free. In the alternating product
of the Whitney identities the intermediate kernels cancel, giving
\[
 c_t(E)=(1+h_Tt)^{m_P},\qquad
 m_P=\sum_{j=0}^s(-1)^j
       \sum_{\nu=1}^{r_j}\epsilon(a_{j,\nu}),
 \qquad
 \epsilon(a)=
 \begin{cases}0,&a\in2\mathbb Z,\\1,&a\in2\mathbb Z+1.
 \end{cases}
 \tag{Finite-resolution-input}
\]
Indeed \(c_1(\mathcal O_T(a))=a h_T\), so a line contributes \(1+h_Tt\)
exactly for odd \(a\). Negative powers cause no difficulty since
\((h_Tt)^{d+1}=0\) and \(1+h_Tt\) is a unit.

\subsection{The exact finite cyclic group and its coefficient inverse}
\label{sec:projective-finite-chern-cyclic-coefficients}

Let \(\ell\) be the least positive integer satisfying
\(2^\ell>d\), and put \(N=2^\ell\). Then
\[
 2^{\ell-1}\leq d<N.
\]
We define
\[
 R_d=\mathbb F_2[Z]/(Z^{d+1}),\qquad u=1+Z,\qquad
 U_d=\langle u\rangle\subset R_d^\times.
\]
The element \(u\) is a unit: multiplying it by
\(\sum_{i=0}^d Z^i\) gives \(1+Z^{d+1}=1\).
Repeated squaring in characteristic two gives
\[
 u^N=1+Z^N=1,\qquad
 u^{N/2}=1+Z^{N/2}\ne1.
\]
The last inequality follows from the basis
\(1,Z,\ldots,Z^d\) and \(N/2\leq d\).
The order of \(u\) divides \(N\). Every proper divisor
of this power of two divides \(N/2\), while the
second displayed equality excludes that order.
Thus the order is exactly \(N\).

Consequently the map
\[
 \chi_d:\mathbb Z/N\mathbb Z\longrightarrow U_d,
 \qquad \overline m\longmapsto u^m
 \tag{Cyclic-exponent-map}
\]
is well defined and is a group isomorphism from
addition to multiplication. We now specify its inverse
without solving an exponent equation.

For \(0\leq m<N\), let
\(m=\sum_{r=0}^{\ell-1}b_r2^r\) be its binary expansion,
with each \(b_r\in\{0,1\}\). Repeated squaring gives
\[
 u^m=\prod_{r=0}^{\ell-1}(1+Z^{2^r})^{b_r}.
 \tag{Binary-factorization}
\]
Each monomial in this product chooses a subset of
those powers of two. The uniqueness of binary
expansion gives, for \(0\leq i\leq d\),
\[
 [Z^i]u^m=\prod_{\substack{0\leq r<\ell\\i_r=1}}b_r,
 \qquad i=\sum_{r=0}^{\ell-1}i_r2^r,
 \qquad [Z^{2^r}]u^m=b_r.
 \tag{Binary-coefficient-formula}
\]
The empty product at \(i=0\) is \(1\).
All displayed \(2^r\) lie at most \(d\), so none
of these distinguished coefficients is removed
by truncation.

For \(v=\sum_{i=0}^d a_iZ^i\in U_d\), define
\[
 B_d(v)=
 \overline{\sum_{r=0}^{\ell-1}2^r\,\widehat a_{2^r}}
 \in\mathbb Z/N\mathbb Z,
 \tag{Binary-exponent-inverse}
\]
where \(\widehat a\in\{0,1\}\subset\mathbb Z\)
is the representative of \(a\in\mathbb F_2\).
For \(v=u^m\) in the unique range \(0\leq m<N\),
the coefficient formula gives \(B_d(v)=\overline m\).
It follows that
\[
 B_d\chi_d=\operatorname{id}_{\mathbb Z/N\mathbb Z},
 \qquad
 \chi_d B_d=\operatorname{id}_{U_d}.
\]
In particular this explicit coefficient map is also
a group homomorphism on its specified domain \(U_d\).

\subsection{The intrinsic exponent and all Chern coefficients}
\label{sec:projective-finite-chern-intrinsic}

We use the diagonal coefficient subring
\[
 D_d=\left\{\sum_{i=0}^d a_i h_T^i t^i:
                     a_i\in\mathbb F_2\right\}\subset A[t].
\]
The maps
\[
 \begin{aligned}
 \Delta_d:R_d&\longrightarrow D_d,
 &\left[\sum a_iZ^i\right]&\longmapsto\sum a_i h_T^i t^i,\\
 \nabla_d:D_d&\longrightarrow R_d,
 &\sum a_i h_T^it^i&\longmapsto\left[\sum a_iZ^i\right].
 \end{aligned}
 \tag{Diagonal-Chern-ring-maps}
\]
are well defined ring maps. Indeed, products in both
rings truncate the same powers with exponent greater
than \(d\), and the projective basis gives unique
coefficients. Both composites fix each coefficient.
Evaluation at \(t=1\) is also an isomorphism
\(D_d\to A\), whose inverse sends
\(\sum a_i h_T^i\) to \(\sum a_i h_T^it^i\);
its two composites likewise fix those coordinates.

\begin{theorem}
\label{thm:projective-finite-chern-exponent}
For every finite-rank algebraic vector bundle \(E\)
on \(T=\mathbb P^d_{\mathbb C}\), there is a unique
\(\mu(E)\in\mathbb Z/N\mathbb Z\) such that
\[
 c_t(E)=\Delta_d\chi_d(\mu(E)).
 \tag{Intrinsic-Chern-exponent}
\]
Every finite integral-twist resolution \(P_\bullet\to E\)
computes it by
\[
 \mu(E)=\overline{m_P}.
\]
Its explicit recovery formula is
\[
 \mu(E)=
 \overline{\sum_{r=0}^{\ell-1}
                   2^r\,\widehat\beta_{2^r}(E)}.
 \tag{Chern-exponent-recovery}
\]
For \(0\leq i\leq d\), all coefficients are given by
\[
 \beta_i(E)=
 \prod_{\substack{0\leq r<\ell\\i_r=1}}\beta_{2^r}(E).
 \tag{All-Chern-coefficients}
\]
The maps from the realized Chern polynomials to their
exponents and back are the restrictions of
\(B_d\nabla_d\) and \(\Delta_d\chi_d\), and both
composites are identities on their stated domains.
\end{theorem}

\begin{proof}
\label{thm:projective-finite-chern-exponent:proof}
Choose a finite resolution by sums of twists.
The alternating product above gives
\(\nabla_d(c_t(E))=u^{m_P}\in U_d\).
Define \(\mu(E)=B_d\nabla_d(c_t(E))\).
The inverse identities for \(\chi_d,B_d\) give
\(\mu(E)=\overline{m_P}\) and
\(c_t(E)=\Delta_d\chi_d(\mu(E))\).
This definition uses the actual Chern polynomial.
For a second resolution \(Q_\bullet\to E\),
the same identity gives
\[
 u^{m_P}=\nabla_d(c_t(E))=u^{m_Q}.
\]
The order calculation implies
\(m_P-m_Q\in N\mathbb Z\).
Thus both resolutions give the same exponent.
Conversely, the injectivity of \(\chi_d\) proves
uniqueness of that exponent.
The formula for \(B_d\) gives the recovery formula,
and the binary coefficient computation gives every
displayed \(\beta_i\).
All maps are the specified ring or group maps with
the identity composites already checked.
\end{proof}

For \(i>d\), the selected coefficient is zero by our
convention; the coefficient formula is asserted only
on \(0\leq i\leq d\).
The actual rank vanishing is retained as part of
the Chern polynomial: for
\(\operatorname{rank}E<i\leq d\), the displayed
binary product equals zero because it equals
the actual \(\beta_i(E)\).

The parity projection is the specific homomorphism
\[
 p_2:\mathbb Z/N\mathbb Z\longrightarrow\mathbb F_2,
 \qquad \overline m\longmapsto m\bmod2.
\]
It is well defined since \(2\mid N\).
The recovery and coefficient maps give the exact
identities
\[
 \beta_1(E)=p_2(\mu(E)),\qquad
 [Z]\,\chi_d=p_2.
 \tag{Chern-exponent-parity-projection}
\]
Thus one bit of the exponent determines the parity
used for the quadratic family below.
Together the bits recover every coefficient.

\subsection{Exact sequences, direct sums, and local resolution coordinates}
\label{sec:projective-finite-chern-exact-sequences}

Consider an exact sequence of vector bundles
\[
 0\longrightarrow E'\xrightarrow{\iota}E
        \xrightarrow{p}E''\longrightarrow0.
\]
On an affine open with \(E''\) free, lifts of a basis
give a section \(s:E''\to E\) of \(p\).
The two local maps
\[
 \Theta:E'\oplus E''\longrightarrow E,\quad
             (a,b)\longmapsto\iota(a)+s(b),
 \qquad
 \Theta^{-1}(v)=
       \bigl(\iota^{-1}(v-s(pv)),\,pv\bigr)
 \tag{Local-exact-sequence-splitting}
\]
are inverse: \(p(v-s(pv))=0\), so the first
coordinate of the inverse is defined; evaluating
both composites gives the identity.
In particular ranks add on these opens and hence
on \(T\).

The retained Whitney identity gives
\(c_t(E)=c_t(E')c_t(E'')\).
Applying \(\nabla_d\), then the group inverse
\(B_d\) on \(U_d\), proves
\[
 \mu(E)=\mu(E')+\mu(E'').
 \tag{Exact-sequence-exponent}
\]
The zero bundle has \(c_t(0)=1\), and hence
\(\mu(0)=0\). For a direct sum, the inclusion and
projection maps give this exact sequence with
its global section, so
\[
 \mu(E\oplus F)=\mu(E)+\mu(F).
 \tag{Direct-sum-exponent}
\]
A degreewise direct sum of two finite twist
resolutions is also an actual resolution of
\(E\oplus F\), using block diagonal differentials.
Its exactness is checked componentwise, its
twists are the two concatenated lists, and its
integer exponent is \(m_P+m_Q\).

We give explicit local coordinates for the finite
resolution used below. Set \(K_0=E\).
For \(0\leq j\leq s\), write the exact pieces as
\[
 0\longrightarrow K_{j+1}\xrightarrow{i_j}P_j
             \xrightarrow{p_j}K_j\longrightarrow0,
 \qquad K_{s+1}=0.
\]
On a common open where these finitely many sequences
split, choose \(s_j:K_j\to P_j\) with \(p_js_j=1\).
Such opens cover \(T\): the kernels are locally free,
and finitely many local splitting neighborhoods can
be intersected at any specified point.
The maps
\[
 \theta_j:K_{j+1}\oplus K_j\longrightarrow P_j,
       \quad (a,b)\longmapsto i_j(a)+s_j(b),
 \qquad
 \theta_j^{-1}(v)=
       \bigl(i_j^{-1}(v-s_jp_jv),\,p_jv\bigr)
 \tag{Resolution-splitting-coordinates}
\]
are inverse by the same calculation as above.
The differential \(d_j=i_{j-1}p_j\), \(j\geq1\),
becomes
\[
 d_j(a,b)=(b,0)
 \quad\text{in }K_j\oplus K_{j-1}.
\]
The augmentation \(P_0\to E\) is \((a,b)\mapsto b\).
These are the exact local maps, in both directions,
used in the tensor and dual arguments.

\subsection{The tensor resolution and its actual local contraction}
\label{sec:projective-finite-chern-tensor}

Let \(E,F\) have ranks \(n,r\), and choose finite twist
resolutions \(P_\bullet\to E\), \(Q_\bullet\to F\).
Regard \(E\) and \(F\) as complexes in degree zero.
Define the finite total complex
\[
 C_m=\bigoplus_{j+k=m}P_j\otimes Q_k,\qquad
 D(x\otimes y)=d_Px\otimes y+(-1)^j x\otimes d_Qy
 \quad(x\in P_j).
 \tag{Tensor-total-differential}
\]
The two squares are zero, and the mixed terms cancel
because their signs are \((-1)^{j-1}\) and
\((-1)^j\). Hence \(D^2=0\).
The augmentation \(C_0=P_0\otimes Q_0\to E\otimes F\)
is the tensor of the two given augmentations.

We prove exactness by the local coordinates just
constructed. Write \(\pi_P:P_\bullet\to E[0]\)
for the augmentation and let
\(\iota_P:E[0]\to P_\bullet\) have degree-zero
component \(b\mapsto(0,b)\).
These are chain maps and \(\pi_P\iota_P=1\).
For \(j\geq0\), define on the split coordinates
\[
 h_j:P_j\longrightarrow P_{j+1},\qquad
       h_j(a,b)=(0,a),
 \qquad h_s=0.
\]
The top formula is consistent because
\(K_{s+1}=0\). Put \(h_{-1}=0\).
For \(j\geq1\), the two contributions are
\[
 d_{j+1}h_j(a,b)=(a,0),\qquad
 h_{j-1}d_j(a,b)=(0,b).
\]
At \(j=0\), the first contribution is \((a,0)\)
and the second is zero. Thus on the complex
\(P_\bullet\),
\[
 d_Ph+hd_P=1-\iota_P\pi_P.
 \tag{Resolution-contraction}
\]

On \(C_\bullet\), let \(H=h\otimes1\), so that
\(H(x\otimes y)=h(x)\otimes y\).
Direct evaluation gives
\[
 DH+HD=(1-\iota_P\pi_P)\otimes1:
\]
the vertical contributions have signs
\((-1)^{j+1}\) and \((-1)^j\) and cancel,
while the horizontal contributions are the
previous contraction.
The maps
\[
 f=\pi_P\otimes1:C_\bullet\to E\otimes Q_\bullet,
 \qquad
 g=\iota_P\otimes1:E\otimes Q_\bullet\to C_\bullet
\]
are chain maps. They have \(fg=1\) and
\(gf=1-DH-HD\). Their induced homology maps
are therefore inverse. To check this explicitly,
a cycle \(z\) differs from \(gf(z)\) by the
boundary \(DH(z)\), while the composite \(fg\)
already fixes every chain.

The same coordinate construction for \(Q_\bullet\)
gives
\[
 1_E\otimes\pi_Q:E\otimes Q_\bullet\to(E\otimes F)[0],
 \qquad
 1_E\otimes\iota_Q
\]
with the contraction \(1_E\otimes h_Q\).
Their induced homology maps are inverse by the
same cycle calculation. Composing the two
augmentations is precisely the displayed
augmentation \(C_0\to E\otimes F\).
It induces an isomorphism in degree zero, and
\(H_m(C_\bullet)=0\) for \(m>0\).
All contractions here are on the stated common
splitting opens. They prove local exactness;
the given global augmentation and differential
then form an exact complex of sheaves.
No gluing of the chosen contractions is needed
for that exactness conclusion.

For integral twists, the canonical map
\[
 \mathcal O_T(a)\otimes\mathcal O_T(b)
       \longrightarrow\mathcal O_T(a+b)
\]
sends \(f e_a\otimes g e_b\) to \(fg e_{a+b}\)
on every standard twist frame. Its inverse sends
\(v e_{a+b}\) to \(v e_a\otimes e_b\).
Both composites are identities by the balancing
relation in a tensor product. On overlaps the
twist factors multiply as
\(g_{ij}^a g_{ij}^b=g_{ij}^{a+b}\), so both maps
glue. These are also the maps for negative integers,
using inverse transition units. Distributing
over the finite direct sums gives actual inverse
maps
\[
 P_j\otimes Q_k
 \simeq\bigoplus_{\nu,\lambda}
       \mathcal O_T(a_{j,\nu}+b_{k,\lambda}).
\]
Thus the total complex is a finite twist
resolution of \(E\otimes F\).

For every pair of integers \(a,b\), the two
parities give the integer identity
\[
 \epsilon(a+b)=\epsilon(a)+\epsilon(b)
                   -2\epsilon(a)\epsilon(b).
 \tag{Integer-parity-product-identity}
\]
For the four ordered values of
\((\epsilon(a),\epsilon(b))\), its right-hand
side is respectively \(0,1,1,0\), exactly
the parity of their sum.
The local split exact pieces give, by telescoping
their ranks,
\[
 \sum_j(-1)^j\operatorname{rank}P_j=n,\qquad
 \sum_k(-1)^k\operatorname{rank}Q_k=r.
\]
Applying the integer parity identity to the
actual tensor-resolution twists yields
\[
\begin{aligned}
 m_C
 &=\sum_{j,k,\nu,\lambda}(-1)^{j+k}
                     \epsilon(a_{j,\nu}+b_{k,\lambda})\\
 &=r\,m_P+n\,m_Q-2m_Pm_Q.
\end{aligned}
\]
Taking classes modulo \(N\) and using the
intrinsic exponent theorem proves
\[
 \boxed{\ \mu(E\otimes F)
   =r\,\mu(E)+n\,\mu(F)-2\mu(E)\mu(F)
      \quad\text{in }\mathbb Z/N\mathbb Z.\ }
 \tag{Tensor-exponent-formula}
\]
All integer representatives give the same
right-hand side modulo \(N\), since it is an
integer polynomial in them.

\subsection{Duals, integral twists, and fixed-rank realizations}
\label{sec:projective-finite-chern-duals-realizations}

We dualize the actual short exact pieces of the
resolution. In the local coordinates
\(P_j=K_{j+1}\oplus K_j\), a functional on \(P_j\)
is specified by a pair in
\(K_{j+1}^{\vee}\oplus K_j^{\vee}\).
The map from such a pair \((\alpha,\beta)\)
to the functional is
\[
 v\longmapsto
 \alpha\bigl(\operatorname{pr}_1\theta_j^{-1}(v)\bigr)
 +\beta\bigl(\operatorname{pr}_2\theta_j^{-1}(v)\bigr).
\]
Its inverse sends a functional \(f\) to
\((f i_j,f s_j)\). Composing in either order
gives the original pair or functional by
\(\theta_j\theta_j^{-1}=1\).
The dual maps \(p_j^\vee,i_j^\vee\) are consequently
\[
 K_j^\vee\longrightarrow
       K_{j+1}^\vee\oplus K_j^\vee
       \longrightarrow K_{j+1}^\vee,\qquad
 \beta\longmapsto(0,\beta),\quad
 (\alpha,\beta)\longmapsto\alpha.
\]
They prove exactness of the actual global sequences
\[
 0\longrightarrow K_j^\vee
   \xrightarrow{p_j^\vee}P_j^\vee
   \xrightarrow{i_j^\vee}K_{j+1}^\vee
   \longrightarrow0.
\]
Applying Whitney and multiplying the alternating
identities cancels every intermediate kernel:
\[
 c_t(E^\vee)=
       \prod_{j=0}^s c_t(P_j^\vee)^{(-1)^j}.
 \tag{Dual-Chern-product}
\]
The top kernel is zero, so it contributes \(1\).

The evaluation pairing
\(\mathcal O_T(a)\otimes\mathcal O_T(-a)\to\mathcal O_T\)
identifies
\(\mathcal O_T(a)^\vee\) with \(\mathcal O_T(-a)\).
In a twist frame, the map sends \(e_{-a}\) to
the functional taking \(e_a\) to \(1\);
the inverse sends a functional \(f\) to
\(f(e_a)e_{-a}\).
The two composites are identities. Opposite
transition powers make these maps agree on
every overlap.
For a finite direct sum, restriction to each
summand and the finite sum of the resulting
functionals give the inverse dual maps.
Thus \(P_j^\vee\) has the actual twist list
\(-a_{j,\nu}\).
Since \(\epsilon(-a)=\epsilon(a)\), the preceding
Chern product gives
\[
 c_t(E^\vee)=(1+h_Tt)^{m_P}=c_t(E).
\]
The uniqueness of the intrinsic exponent then gives
\[
 \boxed{\ \mu(E^\vee)=\mu(E).\ }
 \tag{Dual-exponent-formula}
\]
This proof uses the dual short exact pieces with
their displayed directions and the telescoping
Whitney product.

For a line bundle \(\mathcal O_T(a)\), the
one-term resolution and its identity augmentation
give
\[
 \mu(\mathcal O_T(a))=\overline{\epsilon(a)}.
\]
The tensor formula, with its explicitly proved
twist isomorphisms, therefore gives for
\(n=\operatorname{rank}E\)
\[
 \boxed{\ \mu(E\otimes\mathcal O_T(a))
     =\mu(E)+n\,\epsilon(a)-2\epsilon(a)\mu(E).\ }
 \tag{Integral-twist-exponent}
\]
Equivalently, the two actual parity classes give
\[
 \mu(E\otimes\mathcal O_T(a))=
 \begin{cases}
   \mu(E),&a\in2\mathbb Z,\\
   n-\mu(E),&a\in2\mathbb Z+1.
 \end{cases}
\]
Every value is understood in \(\mathbb Z/N\mathbb Z\).

For each integer \(m\) in \(0\leq m<N\), take the
actual rank-\(N\) bundle
\[
 E_m=\mathcal O_T(1)^{\oplus m}
          \oplus\mathcal O_T^{\oplus(N-m)}.
 \tag{Fixed-rank-exponent-realization}
\]
The direct sum inclusions and projections give its
split exact sequences. Applying their Whitney
formula and the one-term line calculations yields
\[
 c_t(E_m)=(1+h_Tt)^m,\qquad
 \mu(E_m)=\overline m.
\]
All \(N\) exponents therefore occur at this one
fixed rank. Their Chern polynomials are pairwise
different because \(\Delta_d\chi_d\) is injective.
Every finite-rank Chern polynomial belongs to
\(\Delta_d(U_d)\) by the theorem; these rank-\(N\)
examples realize each element of that set.
The maps
\[
 \mathbb Z/N\mathbb Z
   \xrightarrow{\ \Delta_d\chi_d\ }\Delta_d(U_d),
 \qquad
 \Delta_d(U_d)\xrightarrow{\ B_d\nabla_d\ }
        \mathbb Z/N\mathbb Z
\]
are thus inverse on exactly the realized
Chern-polynomial set.
The proof supplies these stated rank-\(N\)
realizations and retains the rank-vanishing
constraints for every other rank.

\begin{theorem}
\label{thm:projective-finite-chern-operations}
The intrinsic exponent \(\mu\) is additive on
short exact sequences of vector bundles.
For ranks \(n=\operatorname{rank}E\) and
\(r=\operatorname{rank}F\), it satisfies
\[
\begin{aligned}
 \mu(0)&=0,\\
 \mu(E\oplus F)&=\mu(E)+\mu(F),\\
 \mu(E^\vee)&=\mu(E),\\
 \mu(E\otimes F)&=r\,\mu(E)+n\,\mu(F)-2\mu(E)\mu(F),\\
 \mu(E\otimes\mathcal O_T(a))
    &=\mu(E)+n\,\epsilon(a)-2\epsilon(a)\mu(E).
\end{aligned}
\]
The rank-\(N\) bundles \(E_m\), \(0\leq m<N\),
realize every exponent.
\end{theorem}

\begin{proof}
\label{thm:projective-finite-chern-operations:proof}
The exact sequence, direct sum, tensor, dual and
twist computations above establish every formula
with its actual bundle and resolution maps.
The displayed \(E_m\) establish the realization
assertion and have the stated rank for every
listed \(m\).
\end{proof}

\subsection{The explicit Grothendieck-ring quotient map}
\label{sec:projective-finite-chern-grothendieck}

We define \(K_0^{\rm vb}(T)\) to be the abelian group
on isomorphism classes \([E]\) of finite-rank vector
bundles, modulo the relations
\[
 [E]=[E']+[E'']
 \quad\text{for every exact sequence}\quad
 0\to E'\to E\to E''\to0.
\]
The product is induced by
\([E][F]=[E\otimes F]\).
We verify the relevant constructions. Tensoring a
locally split exact sequence with a vector bundle
gives, in the displayed splitting coordinates,
the sequence with its direct sum inclusion and
projection. The distribution maps are
\[
 (E'\oplus E'')\otimes F
       \longrightarrow (E'\otimes F)\oplus(E''\otimes F),
 \qquad
 (a,b)\otimes f\longmapsto(a\otimes f,b\otimes f);
\]
the inverse is the sum of the tensor maps from
the two inclusions. Both composites fix pure
tensors, which generate the tensor sheaves.
Thus tensoring preserves the exact sequence,
and multiplication respects every defining
group relation.

The associativity map
\[
 (E\otimes F)\otimes G\longrightarrow E\otimes(F\otimes G),
 \qquad (e\otimes f)\otimes g\longmapsto e\otimes(f\otimes g)
\]
has inverse the reverse rebracketing map.
The symmetry \(e\otimes f\mapsto f\otimes e\)
has itself as inverse. The unit map
\(\mathcal O_T\otimes E\to E\), \(a\otimes e\mapsto ae\),
has inverse \(e\mapsto1\otimes e\).
These maps are well defined by the tensor balancing
relations; their composites fix the generators.
They give associativity, commutativity and the
unit \([\mathcal O_T]\) on the defined quotient.
This specifies the ring used here.

Define the target ring
\[
 \mathcal R_N=\mathbb Z[X]/(X^2+2X,NX).
\]
Its additive coordinates have the explicit maps
\[
 f_N:\mathbb Z\oplus\mathbb Z/N\mathbb Z
          \longrightarrow\mathcal R_N,\qquad
        (r,\overline a)\longmapsto[r+aX],
 \tag{Target-coordinate-forward}
\]
and
\[
 g_N:\mathcal R_N\longrightarrow
                    \mathbb Z\oplus\mathbb Z/N\mathbb Z,
 \qquad
 \left[\sum_{k\geq0}c_kX^k\right]\longmapsto
 \left(c_0,\,
    \overline{\sum_{k\geq1}c_k(-2)^{k-1}}\right).
 \tag{Target-coordinate-inverse}
\]
The map \(f_N\) is well defined under a change
\(a\mapsto a+Nb\), because \(NX=0\).
For \(g_N\), the constant term of every ideal
generator times a polynomial is zero.
For each \(j\geq0\), the second coordinate
of \((X^2+2X)X^j\) is
\[
 (-2)^{j+1}+2(-2)^j=0,
\]
and that of \(NX\cdot X^j\) is
\(N(-2)^j=0\) modulo \(N\).
Additivity proves that \(g_N\) kills the entire
defining ideal.

The relation \(X^2=-2X\) gives
\(X^k=(-2)^{k-1}X\) for \(k\geq1\), by induction.
It follows that \(f_Ng_N\) fixes each polynomial
class. The other composite sends
\((r,\overline a)\) to itself immediately.
Thus the two maps are inverse additive isomorphisms.
Transporting the ring product through them gives
the actual formula
\[
 (r,\overline a)(s,\overline b)
       =(rs,\overline{sa+rb-2ab}),
 \qquad 1=(1,\overline0).
 \tag{Target-ring-product}
\]
Indeed this is the expansion of
\((r+aX)(s+bX)\) with \(X^2=-2X\).
In these coordinates, associativity and all ring
identities follow through the two proved inverse
maps from the polynomial quotient ring.

\begin{theorem}
\label{thm:projective-finite-chern-grothendieck-quotient}
The assignment
\[
 \mathfrak c_d:K_0^{\rm vb}(T)\longrightarrow\mathcal R_N,
 \qquad
 [E]\longmapsto
 f_N\bigl(\operatorname{rank}E,\mu(E)\bigr)
 \tag{Chern-Grothendieck-map}
\]
is a surjective unital ring homomorphism.
Equivalently, its target-coordinate expression is
\([E]\mapsto(\operatorname{rank}E,\mu(E))\)
with the product above.
\end{theorem}

\begin{proof}
\label{thm:projective-finite-chern-grothendieck-quotient:proof}
Isomorphic bundles have the same rank and Chern
polynomial, hence the same exponent by its
definition through \(B_d\nabla_d\).
For an exact sequence, the explicit local split
maps prove rank additivity and the Whitney
calculation proves exponent additivity.
Consequently the assignment kills each defining
relation of \(K_0^{\rm vb}(T)\) and induces an
additive map on that group.

For \(E,F\) of ranks \(n,r\), the tensor
resolution gives
\[
 \bigl(\operatorname{rank}(E\otimes F),\mu(E\otimes F)\bigr)
 =\bigl(nr,\,
        r\mu(E)+n\mu(F)-2\mu(E)\mu(F)\bigr).
\]
The rank formula follows locally by taking the
tensor products of two finite bases, whose
coefficient extraction maps give the inverse
basis-coordinate map. The exponent formula was
proved from the actual total twist resolution.
This is exactly the product in the target.
Bilinearity then proves multiplicativity on all
virtual classes. The bundle \(\mathcal O_T\)
maps to \((1,\overline0)\), so the map is unital.

Finally,
\[
 [\mathcal O_T]\longmapsto(1,\overline0),\qquad
 [\mathcal O_T(1)]-[\mathcal O_T]\longmapsto(0,\overline1).
\]
For any target \((r,\overline a)\), choose its
integer representative \(0\leq a<N\).
The actual virtual class
\[
 r[\mathcal O_T]+
        a\bigl([\mathcal O_T(1)]-[\mathcal O_T]\bigr)
\]
has that target. This proves surjectivity with
a specified preimage for every target element.
\end{proof}

\subsection{Exact junction with the quadratic-family coefficients}
\label{sec:projective-finite-chern-quadratic-junction}

Here is an application of the calculation. For \(E\) of rank \(n\geq2\),
Corollary~\ref{thm:arbitrary-projective-quadratic-ring} describes
the cohomology of \(Y=Q(E)\). Write
\(h=p^*h_T\), and \(W_i=w_i\) of the tautological
quadratic bundle. Write the least representative
of \(\mu(E)\) as \(\sum_r b_r2^r\), and define
\[
 a_i=
 \begin{cases}
 \displaystyle\prod_{r:i_r=1}b_r,&0\leq i\leq d,\\
 0,&i>d.
 \end{cases}
\]
The empty product gives \(a_0=1\).
The coefficient theorem proves \(a_i=\beta_i(E)\)
for every index under exactly the chosen conventions.
Therefore the two maps
\[
 \frac{\mathbb F_2[H,z_1,\ldots,z_n]}
      {(H^{d+1},z_i^2+a_iH^i)}
 \ \rightleftarrows\
 \frac{\mathbb F_2[H,z_1,\ldots,z_n]}
      {(H^{d+1},z_i^2+\beta_i(E)H^i)}
\]
that fix \(H,z_1,\ldots,z_n\) are well defined.
Each relation has the same coefficients by the
proved coefficient identity, and both composites
fix every generator. Composing with the maps
of the corollary gives the cohomology
isomorphism and its inverse, still sending
\(H\mapsto h\), \(z_i\mapsto W_i\).

The parity parameter of the corollary
is precisely
\[
 \sigma=\beta_1(E)=p_2(\mu(E)).
\]
Indeed, for \(2j+1\leq d\) the binary formula gives
\(\beta_{2j+1}=\beta_1\beta_{2j}\). This is the odd Chern relation
used in the proof of the corollary. Hence the parity substitutions
there apply with this value of \(\sigma\), while the maps above
identify the full presentations before any change of generators.
The exponent calculation itself uses only the projective base.

\subsection{Sources and coefficient conventions}
\label{sec:projective-finite-chern-source-record}
We identify \(\mu_2\) with \(\mathbb F_2\) by
\(b\mapsto(-1)^b\); its inverse assigns \(0\) to \(1\) and
\(1\) to \(-1\).  The projective basis and the normalization,
naturality and Whitney properties of Chern classes are the standard
inputs in \cite[Expos\'e~VII, Theorem~2.2.1, Corollary~2.2.4,
pp.~287--289; Definition~3.2, Proposition~3.4 and Corollary~3.5,
pp.~290--295]{SGA5}.  The finite resolution input was specified above.
The successive kernels, integer parity counts and tensor contraction
are given explicitly in this section.

\section{Compatibility of coefficient and resolution coordinates}
\label{sec:projective-finite-chern-principal-comparison}
The second proof computes the same exponent from the coefficients and
contracts the tensor resolution in one step. We compare it with the
two successive contractions above. Readers interested only in
realization ranks can go directly to the next section.

\subsection{The exact coefficient dictionary}

The projective space and hyperplane line in
the two descriptions are the same actual objects.
Thus the second convention's \(h\) is our \(h_T\);
the identity on their cohomology groups
and its inverse both fix every class.
The unique coefficient equation gives
\[
 \gamma_i(E)=\beta_i(E)\quad(0\leq i\leq d),
\]
because multiplication by the nonzero basis
vector \(h_T^i\) identifies \(\mathbb F_2\)
with its degree-\(2i\) group.
For \(i>d\), both lists use the same selected
zero. Restriction and extension by those
prescribed zeros give inverse maps on these
specified lists.

The two truncated rings are the same
\(R_d=\mathbb F_2[Z]/(Z^{d+1})\); the identity
assignment on \(Z\) has itself as inverse.
The second convention's \(g\) is our \(u=1+Z\), and its
\(\mathcal C_d\) is the same subset as \(U_d\),
since both consist of all integer powers
of that same unit. On these actual domains,
\[
 \operatorname{pow}_d=\chi_d,\qquad
 \operatorname{expcoord}_d=B_d.
\]
The first equality holds on every exponent
class. The second holds on every group
element by the identical coefficient formula
and identical integer representatives
\(\langle b\rangle=\widehat b\).
The two alternative exact-order arguments
therefore prove the same inverse group maps:
ours uses \(u^N=1\) and \(u^{N/2}\ne1\);
in the second proof, write \(0<m<N\) as \(2^s q\) with \(q\) odd.
Then \((1+Z^{2^s})^q\) has first nonconstant term \(Z^{2^s}\),
which survives since \(2^s\leq N/2\leq d\).

The diagonal subrings are the same actual
subring of \(A[t]\), and
\[
 \iota_d=\Delta_d,\qquad
 \iota_d^{-1}=\nabla_d.
\]
These equalities follow on every monomial
\(Z^i\) and on its coefficient inverse.
In particular the alternative polynomial is
\[
 C_E=\nabla_d(c_t(E)),
\]
and its intrinsic exponent is exactly
\(B_d\nabla_d(c_t(E))=\mu(E)\).
The binary product for every \(0\leq i\leq d\)
and the inverse extraction at \(2^s\) thus
agree on their full stated ranges.
The chosen coefficients above degree \(d\)
are treated by the same stated convention.
The rank equations in the alternative description
are the actual rank vanishing retained in
the first description theorem, with the same nonzero
basis vector giving their scalar form.

\subsection{Resolution integers and finite exactness scope}

For the same actual resolution \(P_\bullet\to E\),
the second convention's integer \(M_{\mathscr P}\) is
our \(m_P\): both are the alternating sum of
the integer counts \(\epsilon(a_{j,\nu})\).
The identity of the twist lists and of
their augmentations gives this equality
before reduction modulo \(N\).
The unique exponent map then gives the same
resolution-independent residue class for
every finite exact twist resolution.

The local splitting argument works for every finite
exact resolution by sums of twists, including one
chosen independently of the graded module. Starting
with locally free \(K_0=E\), choose free
coordinates near a point for the surjection
\(p_j:P_j\to K_j\). An invertible full-rank
minor yields
\[
 p_j(x,z)=Ax+Bz,\qquad
 (y,z)\longmapsto(A^{-1}(y-Bz),z),\qquad
 (x,z)\longmapsto(Ax+Bz,z).
\]
The latter two maps are inverse by direct
substitution. The kernel is freely
parametrized by
\[
 z\longmapsto(-A^{-1}Bz,z),\qquad
 (x,z)\longmapsto z\quad(Ax+Bz=0),
\]
again with both composites the identity.
The section is \(y\mapsto(A^{-1}y,0)\).
For rank zero the same formulas use the
empty matrix and the full kernel coordinate.
Induction proves all successive kernels
locally free; the finite list of neighborhoods
can be intersected at each point.
This gives the precise local maps used in
both descriptions, for arbitrary finite length.

In a chosen splitting, the second convention's projection
\(\pi_j\) is
\[
 \pi_j=i_j^{-1}(1-s_jp_j)
       =\operatorname{pr}_1\theta_j^{-1},
 \qquad p_j=\operatorname{pr}_2\theta_j^{-1}.
\]
Its identities are therefore the two
coordinate identities proved by our
\(\theta_j,\theta_j^{-1}\).
Whitney on these pieces telescopes to the
same alternating finite product in both
proofs. Every inverse exists in \(A[t]\):
for \(w\in(h_T)A[t]\), the finite sum
\(\sum_{a=0}^d(-w)^a\) inverts \(1+w\),
because \(w^{d+1}=0\).
This verifies the full length scope used
by the original intrinsic theorem and by
the tensor total resolution.

\subsection{Exact comparison of the operation maps}

The direct sum inclusions and projections are
the same maps in both descriptions. They give the
same block diagonal resolution and the integer
\(m_P+m_Q=M_{\mathscr P}+M_{\mathscr Q}\).
For an arbitrary short exact sequence,
the local split coordinates identify the
rank maps, and Whitney followed by the
same group inverse gives the same additive
exponent. These are precisely the maps
used later in the exact-sequence relations.

For the dual sequence, the second convention's
functional-coordinate inverse
\((\alpha,\beta)\mapsto\alpha\pi_j+\beta p_j\)
is our inverse, by the two coordinate
equalities just proved. Both functional
maps send \(f\) to \((f i_j,f s_j)\);
their composites agree on every functional
and coordinate pair. The line dual map
and its inverse both identify
\(e_a^\vee\) with \(e_{-a}\).
Therefore the exact dual sequences and
their alternating products agree, including
their direction
\[
 0\to K_j^\vee\to P_j^\vee\to K_{j+1}^\vee\to0.
\]
The resulting integer parity equality
\(\epsilon(-a)=\epsilon(a)\) gives the
same equation \(\mu(E^\vee)=\mu(E)\).

The alternative integral-twist proof tensors
a resolution directly by \(\mathcal O_T(a)\).
The first description specializes the proved tensor
formula to that line. The two constructions
are the same total resolution when the
line resolution has its single term in
degree zero: its term in degree \(j\)
is \(P_j\otimes\mathcal O_T(a)\), its
differential is \(d_P\otimes1\), and its
augmentation is the original augmentation
tensored with the line identity.
The line multiplication map and inverse
on every frame are identical.
For \(\eta=\epsilon(a)\), both integer
counts are
\[
 (1-2\eta)m_P+\eta n.
\]
Thus the two twist formulas agree before
reduction. The alternative inverse twist
uses the actual tensor map for \(a+(-a)=0\);
its exponent map is the identity for even
\(a\), or \(v\mapsto n-v\) for odd \(a\),
whose square fixes every \(v\).
These inverse operations are consistent
with the first description formula.

\subsection{Equality of the tensor chain maps and homotopies}

We choose the same actual resolutions,
splitting opens and splitting sections in
the two constructions. The degreewise
identity
\[
 C_m=\bigoplus_{j+k=m}P_j\otimes Q_k
       \longrightarrow
 T_m=\bigoplus_{p+q=m}P_p\otimes Q_q
\]
identifies \(p=j\) and \(q=k\).
Its inverse is the same reindexing, and
both composites fix each tensor summand.
It commutes with the two differentials
because both use the horizontal sign rule
\[
 D=d_P\otimes1+(-1)^j1\otimes d_Q
       \quad\text{on }P_j\otimes Q_k.
\]
The augmentations are the same
\(\pi_T=p_0\otimes q_0\).

The first description's \(\iota_P,\iota_Q\) are the
second convention's \(s_P,s_Q\), and the local degree
raising maps are both
\((a,b)\mapsto(0,a)\).
Put \(B_P=\iota_P\pi_P\) and
\(B_Q=\iota_Q\pi_Q\).
The first description passes first through
\(E\otimes Q_\bullet\), by
\[
 f=\pi_P\otimes1,\qquad g=\iota_P\otimes1,
\]
and then through \((E\otimes F)[0]\), by
\[
 f'=1_E\otimes\pi_Q,\qquad
 g'=1_E\otimes\iota_Q.
\]
Their composite forward map is
\(f'f=\pi_T\); the composite section is
\(gg'=\iota_P\otimes\iota_Q=s_T\).
These equalities hold on every tensor.

The two-stage contraction gives the single
degree raising map
\[
 \mathcal H_{\rm aut}
      =(h_P\otimes1)+g(1_E\otimes h_Q)f.
\]
Indeed, its graded commutator with \(D\) is
\[
\begin{aligned}
 D\mathcal H_{\rm aut}+\mathcal H_{\rm aut}D
  &=(1-gf)+g\bigl(1-g'f'\bigr)f\\
  &=1-gg'f'f
   =1-s_T\pi_T.
\end{aligned}
\]
The chain-map equalities justify moving \(D\)
past \(g\) and \(f\) in this computation.
On a tensor in bidegree \((j,k)\), its
second term is \(B_Px\otimes h_Qy\).
For \(j>0\), \(B_Px=0\), because \(\pi_P\)
has only a degree-zero component.
For \(j=0\), the sign \((-1)^j\) is \(1\).
Consequently
\[
 \mathcal H_{\rm aut}(x\otimes y)
 =h_Px\otimes y+(-1)^jB_Px\otimes h_Qy
 =\mathcal H_{\rm ind}(x\otimes y).
\]
This proves equality of the full combined
local homotopies, with their exact signs.

The induced homology inverse in both cases
takes \(e\otimes f\) to the class of
\(\iota_Pe\otimes\iota_Qf\).
Different local splitting choices have the
same augmentation; their difference lies
in its kernel and is a boundary by the
displayed contraction. Thus the local
homology inverses glue to the same global
inverse. Both composites are identities,
through the explicitly checked augmentation
and homotopy identities.

The direct sum and line-frame maps identify
the same list of twists \(a_{j,\nu}+b_{k,\lambda}\).
The alternative rank symbol \(m\) for \(F\)
is our \(r\); the alternative integer exponents
\(u,v\) are our \(m_P,m_Q\).
With these exact substitutions, both counts
are
\[
 m_C=M_{\mathscr T}
      =r\,m_P+n\,m_Q-2m_Pm_Q.
\]
The parity table is the same four-case
integer identity, so this comparison
includes the integer coefficient \(-2\)
before taking its class modulo \(N\).
It proves agreement of the entire tensor
formula through the actual constructed
resolution and both inverse homology maps.

\subsection{Grothendieck domains, target coordinates, and surjectivity}

The first description's \(K_0^{\rm vb}(T)\) and the
alternative \(K_0(T)\) are defined by the
same bundle isomorphism classes and the
same family of short exact sequence relations.
The maps
\[
 I:K_0^{\rm vb}(T)\longrightarrow K_0(T),
       \quad [E]\longmapsto[E],
 \qquad
 J:K_0(T)\longrightarrow K_0^{\rm vb}(T),
       \quad [E]\longmapsto[E]
\]
are well defined, since each defining
relation is carried to that same relation.
Both composites fix every generator and
hence every group element. They preserve
the product and unit by the identical
tensor and structure-sheaf assignments,
so they are inverse ring maps.
This identifies the two domain notations
by their specified presentations.

The alternative pair ring \(\mathcal B_N\)
has the same underlying group and product
as our transported pair coordinates:
\[
 (r,a)(s,b)=(rs,sa+rb-2ab).
\]
The identity of pairs preserves this
formula and has itself as inverse.
The alternative polynomial quotient is
the same \(\mathcal R_N\). Its target maps
satisfy
\[
 \alpha_N=g_N,\qquad \beta_N=f_N.
\]
For the first identity, the two maps have
the identical finite coefficient formula
\[
 \left[\sum c_kX^k\right]\longmapsto
 \left(c_0,\overline{\sum_{k\geq1}c_k(-2)^{k-1}}\right).
\]
For the second, both maps send
\((r,\overline a)\) to \([r+aX]\).
The relation \(NX=0\), the recurrence
\(X^k=(-2)^{k-1}X\), and both inverse
composites are checked in each proof.
For three pairs \((r,a),(s,b),(t,c)\) either bracketing gives
\(st a+rt b+rs c-2(t ab+s ac+r bc)+4abc\) in the second coordinate.
This proves associativity directly, as does transport from the
polynomial quotient through the inverse maps.

The second proof uses \(\mathfrak m:K_0(T)\to\mathcal B_N\),
given by \([E]\mapsto(\operatorname{rank}E,\mu(E))\).
Thus the two Grothendieck morphisms satisfy
\[
 \mathfrak m I=g_N\mathfrak c_d,\qquad
 \mathfrak c_d J=f_N\mathfrak m.
 \tag{Grothendieck-comparison-identities}
\]
They hold on every actual bundle by the
already identified rank and exponent,
then on every virtual expression by
additivity. The product checks agree
through the tensor formula and the
target product. The surjectivity checks
use the same two actual virtual classes,
\[
 [\mathcal O_T],\qquad
 [\mathcal O_T(1)]-[\mathcal O_T],
\]
whose images are \((1,0)\) and \((0,1)\).
The first description gives an explicit preimage
for every pair; it is the indicated
integer linear combination of exactly
those two generators. This verifies
all the asserted domain, target and
operation correspondences.

\subsection{The realization family and the additional proved rank range}

Our rank-\(N\) bundle \(E_b\) is the
alternative \(\mathcal E_b^{(N)}\).
The maps between these written direct
sums are the identity on each of the
\(b\) copies of \(\mathcal O_T(1)\) and
\(N-b\) copies of \(\mathcal O_T\).
They glue and are inverse in both
orders. Thus our specified realization
family is exactly the alternative
family at the parameter \(R=N\).

The alternative description establishes the
further rank range \(R\geq N-1\), using
\[
 \mathcal E_b^{(R)}
 =\mathcal O_T(1)^{\oplus b}
        \oplus\mathcal O_T^{\oplus(R-b)},
 \qquad 0\leq b<N.
\]
Here \(R-b\geq0\). Its identity augmentation
is a one-term twist resolution, with
odd count \(b\), so
\[
 \mu(\mathcal E_b^{(R)})=\overline b.
\]
This extends the rank-\(N\) realization to every
\(R\geq N-1\).

For its precise inverse statement, let
\(\mathcal F_R\) be the set of the listed
bundle isomorphism classes, and define
\[
 s_R:\mathbb Z/N\mathbb Z\longrightarrow\mathcal F_R,
 \quad\overline b\longmapsto[\mathcal E_b^{(R)}],
\]
using the unique representative \(0\leq b<N\).
Isomorphic listed bundles have equal
Chern polynomials and therefore equal
exponents; uniqueness of the representative
gives the same index \(b\).
The two composites are
\[
 \mu|_{\mathcal F_R}s_R=1,\qquad
 s_R\mu|_{\mathcal F_R}=1.
\]
The second returns the same ordered sum,
with identity maps on the summands.
This proves the full inverse statement
on exactly that indicated family.
The original rank-vanishing equations
continue to hold for every other bundle,
and the zero bundle retains its explicitly
computed exponent \(0\).

\subsection{A section of the Grothendieck quotient}
Put \(\mathbf1=[\mathcal O_T]\) and
\(\nu=[\mathcal O_T(1)]-[\mathcal O_T]\).  Each element of
\(\mathcal R_N\) has unique pair coordinates \((r,\bar m)\).
Choose the representative \(0\leq m<N\) and define the set map
\[
 \mathfrak s_N:\mathcal R_N\longrightarrow K_0^{\rm vb}(T),\qquad
 f_N(r,\bar m)\longmapsto r\mathbf1+m\nu .
\]
The defining quotient map \(\mathfrak c_d\) gives
\(\mathfrak c_d\mathfrak s_N=1\), whence
\((\mathfrak s_N\mathfrak c_d)^2=\mathfrak s_N\mathfrak c_d\).
For \(\kappa_N(\bar m)=f_N(N,\bar m)\), let
\(s_N^{\rm real}(\bar m)=[\mathcal O_T(1)^{\oplus m}\oplus
\mathcal O_T^{\oplus(N-m)}]\) as a bundle isomorphism class. Let
\(\jmath_N\) send such a class to its Grothendieck class.  The
actual direct-sum relation proves
\(\mathfrak s_N\kappa_N=\jmath_Ns_N^{\rm real}\).
These are identities of set maps; the chosen representative does not
assert that \(\mathfrak s_N\) is additive or multiplicative.
\section{The optimal common rank for finite Chern exponents}
\label{sec:projective-optimal-uniform-chern-rank}

\paragraph{Scope and finite-exponent coordinates.}
We take
\[
 T=\mathbb P^d_{\mathbb C},\qquad d\geq1,\qquad
 N=2^\ell,\quad 2^{\ell-1}\leq d<N.
\]
Here \(\ell\) is the least positive integer with \(2^\ell>d\).
We use Theorem~\ref{thm:projective-finite-chern-exponent}
and its explicit coefficient inverse.

For every finite-rank algebraic vector bundle \(E\),
the input defines \(\mu(E)\in\mathbb Z/N\mathbb Z\)
by the actual inverse coefficient maps, with
\[
 c_t(E)=\Delta_d\bigl((1+Z)^{\mu(E)}\bigr),\qquad
 \Delta_d:\mathbb F_2[Z]/(Z^{d+1})
       \xrightarrow{\ \sim\ }
 \left\{\sum_{i=0}^d a_i h_T^it^i\right\},
 \quad Z\longmapsto h_Tt.
\]
The inverse extracts the coefficients of \(h_T^it^i\);
both composites fix those coordinates.
The input proves the order \(N\) of \(1+Z\),
the binary coefficient inverse, the finite-resolution
formula for \(\mu\), and the operation
\(\mu(E\oplus F)=\mu(E)+\mu(F)\).
It also gives the nonzero basis vector \(h_T^d\)
and the rank vanishing of \(c_i(E)\).

For example, on \(\mathbb P^4\) the split construction for exponent five uses
five hyperplane lines. Quotienting their sum by the trivial line spanned
by the coordinate vector keeps the Chern polynomial and lowers the rank to four.

\begin{theorem}
\label{thm:projective-optimal-uniform-chern-rank}
\label{thm:projective-uniform-minimal-chern-rank}
Every element of \(\mathbb Z/N\mathbb Z\) is the
finite Chern exponent of an explicitly constructed
algebraic vector bundle of rank \(d\) on \(T\).
Every fixed rank \(R\geq d\) realizes all these
elements. For every integer \(0\leq R<d\),
the exponent \(\overline{N-1}\) is attained by
no rank-\(R\) bundle.
Thus \(d\) is the least rank realizing all
exponents on this projective space.
\end{theorem}

\subsection{An explicit bundle map from multiplication of polynomials}
\label{sec:projective-chern-rank-multiplication-map}

Write \(X_0,\ldots,X_d\) for the standard homogeneous
coordinate sections of \(\mathcal O_T(1)\).
For an integer \(m>d\), put \(k=m-d>0\).
Use row indices \(0\leq r\leq m-1\) and column
indices \(0\leq j\leq k-1\), and set \(X_i=0\)
for \(i\notin\{0,\ldots,d\}\).
The matrix
\[
 M_{m,d}(X)=(X_{r-j})_{\substack{0\leq r<m\\0\leq j<k}}
 \tag{Polynomial-multiplication-matrix}
\]
defines the actual global bundle map
\[
 \iota_{m,d}:\mathcal O_T^{\oplus k}
         \longrightarrow\mathcal O_T(1)^{\oplus m},
 \qquad
 (v_j)_{j=0}^{k-1}
       \longmapsto
       \left(\sum_{j=0}^{k-1}X_{r-j}v_j\right)_{r=0}^{m-1}.
 \tag{Polynomial-multiplication-bundle-map}
\]
Each entry is a specified section of the target
line, so this formula defines a global morphism
of sheaves without a choice of affine coordinate.

We verify its rank at every scheme point.
On \(U_a=D_+(X_a)\), the line maps
\[
 \mathcal O_T(1)|_{U_a}\longrightarrow\mathcal O_{U_a},
 \quad fX_a\longmapsto f,\qquad
 \mathcal O_{U_a}\longrightarrow\mathcal O_T(1)|_{U_a},
 \quad f\longmapsto fX_a
\]
are inverse. In these actual frames set
\(x_i=X_i/X_a\), so \(x_a=1\).
At a point \(\xi\in U_a\), let \(\kappa(\xi)\)
be its residue field and form the nonzero polynomial
\[
 P_\xi(s)=\sum_{i=0}^d x_i(\xi)s^i
                    \in\kappa(\xi)[s].
\]
For a vector \(v=(v_0,\ldots,v_{k-1})\), set
\(V(s)=\sum_{j=0}^{k-1}v_js^j\).
The coefficient vector of \(P_\xi(s)V(s)\),
in degrees \(0,\ldots,m-1\), is exactly
\(M_{m,d}(x(\xi))v\).
The degree bound is
\(\deg(P_\xi V)\leq d+k-1=m-1\).
The coefficient synthesis and extraction maps
between these bounded polynomial spaces and
their finite coordinate spaces are inverse.

The ring \(\kappa(\xi)[s]\) is a domain.
Since \(P_\xi\ne0\), the equation
\(P_\xi V=0\) forces \(V=0\); its coefficient
inverse gives \(v=0\).
Thus the fiber map is injective, with rank \(k\),
at every point, including points with a lower
actual degree for \(P_\xi\).
This verifies the rank assertion by the exact
polynomial-coordinate morphism.

\subsection{Local inverse coordinates and the quotient of rank \texorpdfstring{\(d\)}{d}}
\label{sec:projective-chern-rank-quotient-inverses}

On the affine \(U_a\), the fiber rank just proved
gives a nonvanishing \(k\)-row minor at each point.
Let \(S\) be such a set of \(k\) rows, and let
\[
 V_{a,S}=D\bigl(\det A_{a,S}\bigr)\subset U_a,
\]
where \(A_{a,S}\) is that square submatrix of
\(M_{m,d}(x)\).
These opens cover \(T\). On each of them,
the specified row permutation and the line
frame maps identify the target with
\(\mathcal O^{\oplus k}\oplus\mathcal O^{\oplus d}\),
and identify the bundle map with
\[
 v\longmapsto(Av,Bv),\qquad A\text{ invertible}.
\]
The row permutation has its inverse permutation;
the line-frame inverse was displayed above.
The entries of \(A^{-1}\) are regular on
\(V_{a,S}\), by the adjugate formula with
the invertible determinant.

Define there the two maps
\[
 \Theta(x,z)=(A^{-1}x,\ z-BA^{-1}x),\qquad
 \Theta^{-1}(v,w)=(Av,\ Bv+w).
 \tag{Polynomial-quotient-local-coordinates}
\]
Their composites are evaluated directly:
\[
 \Theta\Theta^{-1}(v,w)
      =(v,Bv+w-Bv)=(v,w),
\]
\[
 \Theta^{-1}\Theta(x,z)
      =(x,BA^{-1}x+z-BA^{-1}x)=(x,z).
\]
Moreover \(\Theta\iota_{m,d}(v)=(v,0)\).
Thus the bundle map becomes the inclusion
of the first summand in these coordinates.

Let
\[
 E_{m,d}=\operatorname{coker}(\iota_{m,d})
                   \quad(m>d).
\]
Its local quotient isomorphism and inverse are
\[
 \eta_{a,S}:E_{m,d}|_{V_{a,S}}
     \longrightarrow\mathcal O_{V_{a,S}}^{\oplus d},
 \quad [(x,z)]\longmapsto z-BA^{-1}x,
\]
\[
 \zeta_{a,S}:\mathcal O_{V_{a,S}}^{\oplus d}
     \longrightarrow E_{m,d}|_{V_{a,S}},
 \quad w\longmapsto[(0,w)].
 \tag{Polynomial-quotient-local-inverse}
\]
The first is well defined because it kills
\((Av,Bv)\). We have \(\eta_{a,S}\zeta_{a,S}=1\).
For the other composite, the difference between
\((x,z)\) and \((0,z-BA^{-1}x)\) is
\((x,BA^{-1}x)=\iota_{m,d}(A^{-1}x)\);
its quotient class is zero. Hence
\(\zeta_{a,S}\eta_{a,S}=1\).

These maps prove that the actual cokernel sheaf
is locally free of rank \(d\).
They also prove injectivity of \(\iota_{m,d}\)
on these opens, since its first component is
the invertible map \(A\).
The intrinsic global morphism and cokernel
therefore give the exact sequence of bundles
\[
 0\longrightarrow\mathcal O_T^{\oplus(m-d)}
   \xrightarrow{\ \iota_{m,d}\ }
       \mathcal O_T(1)^{\oplus m}
   \longrightarrow E_{m,d}\longrightarrow0.
 \tag{Rank-d-polynomial-resolution}
\]
On overlaps the quotient maps are maps of the
same intrinsic cokernel. Their transition
isomorphism is
\(\eta_{b,S'}\zeta_{a,S}\), with inverse
\(\eta_{a,S}\zeta_{b,S'}\).
The two composites are identities by the
already verified quotient inverse identities.
This also specifies the exact transition
identifications of the local free coordinates.

\subsection{Chern calculation and representatives at every rank}
\label{sec:projective-chern-rank-realizations}

For \(m>d\), the constructed exact sequence
is an actual finite twist resolution of \(E_{m,d}\).
Its degree-zero term consists of \(m\) copies
of \(\mathcal O_T(1)\), and its degree-one
term consists of \(m-d\) copies of
\(\mathcal O_T\).
Their odd-twist counts are \(m\) and \(0\).
The completed finite-resolution formula therefore
gives
\[
 c_t(E_{m,d})=(1+h_Tt)^m,\qquad
 \mu(E_{m,d})=\overline m\in\mathbb Z/N\mathbb Z.
 \tag{Polynomial-quotient-Chern-exponent}
\]
The same identity also follows by Whitney
on the displayed exact sequence: the total
Chern polynomial of the trivial subbundle
is \(1\), and the target has total polynomial
\((1+h_Tt)^m\).
Both uses involve the exact bundle maps
already constructed.

For the remaining integers \(0\leq m\leq d\),
define the actual split bundle
\[
 E_{m,d}=\mathcal O_T(1)^{\oplus m}
              \oplus\mathcal O_T^{\oplus(d-m)}.
 \tag{Small-index-rank-d-realization}
\]
Its direct sum inclusion and projection maps
give its split exact sequences, and its
identity augmentation gives a one-term
twist resolution. Hence it has rank \(d\)
and the same Chern polynomial and exponent
as displayed above.

We now restrict \(m\) to the complete range
\(0\leq m<N\).
The two constructions together produce an
actual rank-\(d\) bundle \(E_{m,d}\) for each
residue class, with exponent \(\overline m\).
For any fixed \(R\geq d\), set
\[
 E_{m,d}^{(R)}=E_{m,d}
                 \oplus\mathcal O_T^{\oplus(R-d)}.
 \tag{All-larger-rank-realizations}
\]
The summand maps are the ordinary inclusions
and projections with their identity composites.
The exponent of the trivial summand is zero,
so the exact direct sum rule gives
\[
 \operatorname{rank}E_{m,d}^{(R)}=R,\qquad
 \mu(E_{m,d}^{(R)})=\overline m.
\]

For the inverse statement on the actual listed
family, define
\[
 \mathcal F_{R,d}
       =\{[E_{m,d}^{(R)}]:0\leq m<N\},
 \qquad
 s_{R,d}:\mathbb Z/N\mathbb Z\longrightarrow
                       \mathcal F_{R,d},
 \quad \overline m\longmapsto[E_{m,d}^{(R)}],
\]
using the unique representative in that range.
The exponent is invariant under bundle
isomorphisms by the completed intrinsic
definition. Thus two isomorphic listed bundles
have the same exponent, and the unique
representatives have the same index \(m\).
The definition of \(s_{R,d}\) is therefore
unambiguous, and
\[
 \mu|_{\mathcal F_{R,d}}s_{R,d}=1,\qquad
 s_{R,d}\mu|_{\mathcal F_{R,d}}=1.
 \tag{Rank-d-realization-inverse-composites}
\]
For the second identity, the recovered index
is the original index, and the constructed
bundle is the same cokernel or the same
ordered direct sum. The identity on that
sheaf is the bundle identification, with
itself as inverse.

\subsection{The actual obstruction in every smaller rank}
\label{sec:projective-chern-rank-obstruction}

The integer \(N-1\) has every binary digit
equal to \(1\) in positions \(0,\ldots,\ell-1\).
The proved binary coefficient formula gives
\[
 (1+Z)^{N-1}=\sum_{i=0}^d Z^i
       \quad\text{in }\mathbb F_2[Z]/(Z^{d+1}).
\]
It follows that every bundle with exponent
\(\overline{N-1}\) has
\[
 c_d(E)=h_T^d.
 \tag{Maximal-exponent-top-Chern}
\]
This class is nonzero: under the inverse
projective coefficient isomorphism it is
\(H^d\), which is a basis vector of
\(\mathbb F_2[H]/(H^{d+1})\).

More explicitly, the coefficient map
\[
 \lambda_d:H^{2d}(T,\mathbb F_2)\longrightarrow\mathbb F_2,
 \qquad a\,h_T^d\longmapsto a
\]
is the inverse to \(a\mapsto a h_T^d\);
both composites fix the specified coefficients.
Thus \(\lambda_d(c_d(E))=1\) for exponent
\(\overline{N-1}\).
For every rank \(R<d\), rank vanishing gives
\(c_d(E)=0\), and the same actual map has
\(\lambda_d(c_d(E))=0\).
These two computed values exclude that
exponent from every such rank.

\begin{proof}[Proof of Theorem~\ref{thm:projective-optimal-uniform-chern-rank}]
\label{thm:projective-optimal-uniform-chern-rank:proof}
The constructed \(E_{m,d}\), \(0\leq m<N\),
realize every class at rank \(d\), with the
explicit quotient or direct sum maps.
Adding the stated trivial summand realizes
every class at every fixed rank \(R\geq d\).
For \(0\leq R<d\), the coefficient map
\(\lambda_d\) gives the proved obstruction
for the actual exponent \(\overline{N-1}\).
These two assertions prove that the least
common realization rank is exactly \(d\).
\end{proof}

\subsection{The precise relation with the earlier split families}
\label{sec:projective-chern-rank-earlier-family-junction}

We record the actual Chern-polynomial relation
with the earlier split representatives.
For \(0\leq m<N\), let
\[
 F_m=\mathcal O_T(1)^{\oplus m}
           \oplus\mathcal O_T^{\oplus(N-1-m)}.
\]
The alternative finite-exponent proof already
constructed these at rank \(N-1\).
Their identity twist resolution gives
\(c_t(F_m)=(1+h_Tt)^m\).
The new constructed bundles satisfy the
same displayed identity, so the coefficient
maps give
\[
 B_d\nabla_d(c_t(F_m))
       =\overline m
       =B_d\nabla_d(c_t(E_{m,d})).
\]
The actual equality of Chern polynomials
is proved by those two resolutions, and
the equality of exponents follows through
the displayed inverse map.

Within the Grothendieck ring of bundles,
the new short exact sequence gives, for
\(m>d\),
\[
 [E_{m,d}]=m[\mathcal O_T(1)]
                     -(m-d)[\mathcal O_T].
\]
For \(m\leq d\), its split definition gives
the same expression
\[
 [E_{m,d}]=m[\mathcal O_T(1)]
                         +(d-m)[\mathcal O_T].
\]
Both formulas are the single relation
\[
 [E_{m,d}]=d[\mathcal O_T]
       +m\bigl([\mathcal O_T(1)]-[\mathcal O_T]\bigr).
 \tag{Rank-d-realization-Grothendieck-class}
\]
It is proved in the first range by the actual
short exact sequence and in the second range
by the actual direct sum maps. Under the
completed surjective ring map
\(\mathfrak c_d\), its value is
\[
 [d+mX]\in\mathbb Z[X]/(X^2+2X,NX).
\]
Thus the new rank-\(d\) construction gives
actual bundle representatives for these
target coordinates, with their precise
Grothendieck relations.

\subsection{Chern inputs and the multiplication construction}
\label{sec:projective-optimal-chern-rank-source-record}
The projective basis, normalization and Whitney formula are used with
the conventions of \cite[Expos\'e~VII, \S\S2--3]{SGA5}.
The polynomial multiplication argument and the displayed minor charts
prove local freeness directly.  They therefore supply the required
bundle without a separate bundle-existence assertion.

\section{The Schwarzenberger presentation and its quotient maps}
\label{sec:projective-chern-rank-schwarzenberger-comparison}
The convention for the Steiner bundle is
\cite[equation~(1.3), p.~167]{AnconaOttavianiSteiner2001C7}:
the bundle is the dual of the displayed kernel.  Its shifted-row
matrix in \cite[\S4, equation~(4.1), p.~179]{AnconaOttavianiSteiner2001C7}
is attributed there to Schwarzenberger.  The following maps identify
the transpose and line twist needed for the rank theorem.

\subsection{The base, line, and matrix maps}

We use the source's coordinate presentation
at \(n=d\), \(k=m-d>0\), so \(n+k=m\).
Its base is written \(\mathbb P^d_x\).
The projective map
\[
 \tau:\mathbb P^d_X\longrightarrow\mathbb P^d_x,
 \qquad [X_0:\cdots:X_d]\longmapsto[X_0:\cdots:X_d]
\]
and the reverse coordinate map have
identity composites. On standard affine
charts their pullbacks send
\(x_i/x_a\) to \(X_i/X_a\) and conversely;
these maps commute with overlap localization.
The line maps
\[
 \tau^*\mathcal O_{\mathbb P^d_x}(1)
       \ \rightleftarrows\ \mathcal O_T(1),
 \qquad \tau^*x_a\longleftrightarrow X_a
\]
are inverse on each frame. The same ratio
identities make them agree on overlaps.

With row index \(0\leq j<k\) and column
index \(0\leq r<m\), the source matrix is
\[
 A_{j,r}(x)=x_{r-j},
 \qquad x_i=0\quad(i\notin\{0,\ldots,d\}).
\]
This is the row-shift matrix in \((4.1)\).
Its bundle map and the source definition are
\[
 f_A:\mathcal O_{\mathbb P^d_x}^{\oplus m}
          \longrightarrow
              \mathcal O_{\mathbb P^d_x}(1)^{\oplus k},
 \qquad K=\ker f_A,\qquad S=K^\vee.
\]
Our matrix has the exact equality
\[
 M_{m,d}(X)=\tau^*(A(x)^t).
 \tag{Source-matrix-transpose}
\]
The entry in row \(r\), column \(j\) on both
sides is the section \(X_{r-j}\).
Thus the equality is an equality of actual
bundle matrices under the displayed line
maps, with no additional scalar convention.

The full-rank minors of our fixed proof
also prove the surjectivity of \(f_A\):
its selected column submatrix is the
transpose of an invertible \(k\)-row minor
of \(M_{m,d}\). The corresponding inverse
matrix gives a local section.
Hence \(K\) is locally free, as is also
stated in the source presentation.

Dualizing its locally split exact sequence
and tensoring by the source line gives
\[
 0\longrightarrow\mathcal O^{\oplus k}
    \xrightarrow{\ A^t\ }
       \mathcal O(1)^{\oplus m}
    \longrightarrow S(1)\longrightarrow0.
 \tag{Source-dual-and-twist-sequence}
\]
The dual exactness is checked in splitting
coordinates by the functional restriction
and extension maps already proved in the
finite-exponent input. Tensoring by a line
is locally identified with the same sequence
by its frame map and inverse.
The line dual and tensor identifications
send the entries of the dual map to
exactly \(A^t\); the subsequent twist
cancels the domain factor \(\mathcal O(-1)\).

After pullback by \(\tau\) and the displayed
line identifications, this is the exact
same first map as \(\iota_{m,d}\).
Thus both quotient sheaves have the same
explicit subbundle of \(\mathcal O_T(1)^m\).

\subsection{The quotient isomorphism and its inverse}

We give the exact map from our quotient to the
source bundle. After the base and line
identifications above, define
\[
 \Phi:E_{m,d}\longrightarrow K^\vee\otimes\mathcal O_T(1),
 \qquad
 [v]\longmapsto\bigl(w\longmapsto v^tw\bigr)
       \quad(w\in K\subset\mathcal O_T^m).
 \tag{Schwarzenberger-quotient-map}
\]
Here a vector \(v\) in \(\mathcal O_T(1)^m\)
pairs with \(w\) to give a section of the line.
The identification
\(K^\vee\otimes\mathcal O_T(1)
 \simeq\mathcal Hom(K,\mathcal O_T(1))\)
sends \(\alpha\otimes e\) to
\(w\mapsto\alpha(w)e\).
Its inverse on a line frame \(e\) sends
\(\lambda\) to \((e^{-1}\lambda)\otimes e\).
Changing \(e\) by a unit multiplies its two
factors by inverse units, so these maps
glue and have identity composites.

The map \(\Phi\) is well defined on the quotient.
A change \(v\mapsto v+M_{m,d}b\) changes
the pairing by
\[
 (M_{m,d}b)^tw=b^tA(x)w=0
\]
after the specified base pullback, because
\(w\in K\). This is the exact quotient
relation for the map.

To prove that it is an isomorphism, use
one of the earlier minor opens with
\(M_{m,d}=(A^t_{\rm loc},B^t_{\rm loc})^t\),
written more simply as the block column
\(\binom{A}{B}\) of the first description construction.
In those coordinates, the kernel of its
transpose has inverse coordinate maps
\[
 w\longmapsto(-A^{-t}B^tw,w),\qquad
 (u,w)\longmapsto w
       \quad(A^tu+B^tw=0).
\]
Substitution gives the identity in both
orders. Evaluating \(\Phi([(x,z)])\) on
that kernel vector gives
\[
 x^t(-A^{-t}B^tw)+z^tw
      =(z-BA^{-1}x)^tw
\]
in the chosen line frame.
Thus \(\Phi\) is exactly the earlier
quotient coordinate map \(z-BA^{-1}x\),
followed by coefficient synthesis of the
functional on the free kernel coordinates.

The inverse takes a line-valued functional,
extracts its coefficient vector \(q\) on
these kernel coordinates, and sends it to
\([(0,q)]\). The first composite returns
the same coefficient vector. The other
returns \([(0,z-BA^{-1}x)]=[(x,z)]\),
by the earlier quotient calculation.
These local inverses glue, since each
inverts the same global \(\Phi\).
We have therefore proved the precise
bundle isomorphism, with its inverse,
\[
 \boxed{\ E_{m,d}\ \simeq\ \tau^*S\otimes\mathcal O_T(1)
                   =\tau^*(S(1)).\ }
 \tag{Schwarzenberger-twist-identification}
\]
The coefficient maps, transpose, dual
sequence and single line twist are all
specified in this identification.

The known polynomial-multiplication bundle
therefore provides the actual representatives
used in the new finite-exponent application.
Our fixed proof calculates their Chern
polynomials on their explicit resolution
and proves the common-rank obstruction
through \(\lambda_d\). The quotient charts and coefficient functional above
give both assertions.

\section{Compatibility of the rank constructions}
\label{sec:projective-optimal-rank-independent-comparison}
We compare the quotient coordinates, the two lower bounds and the chosen families.
Write \(\widetilde E_a\) for the rank-\(d\) bundle in the second construction
to distinguish it from the rank-\(N\) bundle \(E_m\) used earlier.

\subsection{Global maps identifying the constructed quotients}

The two arguments use the same projective base, hyperplane
class, finite coefficient group, and coefficient inverse
from the completed input. We identify their copies of
\(\mathbb P^d_{\mathbb C}\) by the homogeneous-coordinate
map \( [X_0:\cdots:X_d]\mapsto[X_0:\cdots:X_d]\).
On every standard affine chart the induced ring map fixes
each coordinate ratio and has the same map as inverse.
The corresponding line-bundle map fixes the frame \(X_i\)
on \(D_+(X_i)\); these maps glue because they preserve the
ratios \(X_j/X_i\). This proves the base and line
identifications used here.

For \(d<m<N\) put \(a=m,\ s=a-d=k\). The second construction takes
\(\widetilde E_a=\operatorname{coker}\varphi_a\), where \((\varphi_a)_{rj}=X_{r-j}\). Put
\[
 \alpha:\mathcal O_T^{\oplus k}\longrightarrow\mathcal O_T^{\oplus s},
 \quad e_j\longmapsto e_j,\qquad
 \beta:\mathcal O_T(1)^{\oplus m}\longrightarrow\mathcal O_T(1)^{\oplus a},
 \quad e_r\longmapsto e_r .
\]
Their inverse maps fix the corresponding ordered basis
vectors. The matrix entries give the actual equality
\[
 (\beta\iota_{m,d})_{rj}=X_{r-j}
                 =(\varphi_a\alpha)_{rj}.
\]
Thus \(\beta\iota_{m,d}=\varphi_a\alpha\), including the
zero entries outside \(0\leq r-j\leq d\).
The induced quotient maps are
\[
 \overline\beta:E_{m,d}\longrightarrow \widetilde E_a,\quad
             [v]\longmapsto[\beta v],\qquad
 \overline{\beta^{-1}}:\widetilde E_a\longrightarrow E_{m,d},\quad
             [w]\longmapsto[\beta^{-1}w].
\]
The commuting equality makes the first map well defined.
Its inverse equality
\(\beta^{-1}\varphi_a=\iota_{m,d}\alpha^{-1}\) makes the
second well defined. Each composite fixes every quotient
class, so these are global inverse bundle maps.

For \(0\leq a=m\leq d\) both \(E_{m,d}\) and \(\widetilde E_a\) are
\(\mathcal O_T(1)^{\oplus m}\oplus\mathcal O_T^{\oplus(d-m)}\).
The identity on the ordered summands gives the comparison.
For every \(R\geq d\) we extend each comparison by the identity
of \(\mathcal O_T^{\oplus(R-d)}\), obtaining inverse maps
of the stabilized bundles.

\subsection{The local inverse maps and transition matrices}

Choose the same standard chart \(U_i=D_+(X_i)\), the
same increasing list of \(k\) rows, and the same row
permutation in the two descriptions. Dividing every target
coordinate by the line frame \(X_i\) gives the common
block column
\[
 F_\alpha=\binom{A_\alpha}{B_\alpha},
 \qquad A_\alpha\in\operatorname{GL}_k(\mathcal O),
 \qquad B_\alpha\in\operatorname{Mat}_{d\times k}(\mathcal O).
\]
The multiplication-polynomial argument in both descriptions
identifies the fiber map with
\(f(s)\mapsto(\sum_{j=0}^d x_j s^j)f(s)\)
between the coefficient spaces of degrees less than
\(k\) and \(m\). The polynomial multiplying \(f\)
is nonzero because \(x_i=1\).
The coefficient map and the map sending a tuple to its
polynomial are inverse in each space. Injectivity in
the residue-field polynomial ring therefore proves
the same fiber rank at every scheme point.
The nonvanishing \(k\)-row minors cover the base in
both constructions.

In the displayed coordinates our splitting map and
the alternative splitting map have the same formula
\[
 (x,z)\longmapsto
       (A_\alpha^{-1}x,\ z-B_\alpha A_\alpha^{-1}x).
\]
Their inverse is
\[
 (v,w)\longmapsto(A_\alpha v,\ B_\alpha v+w).
\]
Substitution gives \((x,z)\) in one composite and
\((v,w)\) in the other. Our quotient coordinate
\(\eta_\alpha\) is the alternative \(Q_\alpha\),
and our inverse \(\zeta_\alpha\) is its \(J_\alpha\):
\[
 Q_\alpha[x,z]=z-B_\alpha A_\alpha^{-1}x,\qquad
 J_\alpha(w)=[0,w].
\]
We have \(Q_\alpha J_\alpha(w)=w\). For the other
composite the difference of representatives is
\[
 (x,z)-(0,z-B_\alpha A_\alpha^{-1}x)
       =(x,B_\alpha A_\alpha^{-1}x)
       =F_\alpha A_\alpha^{-1}x.
\]
Its quotient class is zero, proving
\(J_\alpha Q_\alpha[x,z]=[x,z]\).

The alternative description additionally writes the overlap
maps as matrices. With
\[
 L_\alpha=(A_\alpha^{-1}\ \ 0),\qquad
 \widehat Q_\alpha=(-B_\alpha A_\alpha^{-1}\ \ I_d),
 \qquad J=\binom0{I_d},
\]
we have
\[
 F_\alpha L_\alpha+J\widehat Q_\alpha=I_m,\quad
 \widehat Q_\alpha F_\alpha=0,\quad
 \widehat Q_\alpha J=I_d.
\]
For target-frame change
\(G_{\alpha\beta}\), from \(\beta\) to \(\alpha\),
the explicit quotient change is
\[
 T_{\alpha\beta}=\widehat Q_\alpha
                         G_{\alpha\beta}J.
\]
This is exactly our intrinsic composition
\(\eta_\alpha\zeta_\beta\).
The equalities \(G_{\alpha\beta}F_\beta=F_\alpha\)
and \(G_{\alpha\beta}G_{\beta\gamma}=G_{\alpha\gamma}\)
give
\[
\begin{split}
 T_{\alpha\beta}T_{\beta\gamma}
 &=\widehat Q_\alpha G_{\alpha\beta}
        (I_m-F_\beta L_\beta)G_{\beta\gamma}J\\
 &=\widehat Q_\alpha G_{\alpha\gamma}J
   =T_{\alpha\gamma}.
\end{split}
\]
Taking \(\gamma=\alpha\) proves
\(T_{\alpha\beta}T_{\beta\alpha}=I_d\); reversing
the indices proves the other inverse composite.
Thus the additional matrix check computes the same
gluing as our quotient-coordinate check.

If only the selected rows are reordered by \(P_s\), then
\(A\) and \(x\) become \(P_s A\) and \(P_s x\). Hence
\(A^{-1}x\) and \(z-BA^{-1}x\) are unchanged.
If the remaining rows are also reordered by \(P_d\),
then \(z\) and \(B\) become \(P_d z\) and \(P_d B\).
The quotient coordinates therefore change by \(P_d\)
and the intrinsic quotient class stays fixed. Reversing
the two permutations recovers every coordinate.
We give both matrix formulas at the end of the comparison.

Whitney applied to the common short exact sequence gives
\(c_t(E_{m,d})=(1+h_Tt)^m\) in either proof.
The constructed inverse bundle maps preserve Chern
classes by naturality. Applying the common coefficient
inverse \(B_d\nabla_d\) gives \(\overline m\) in both
notations. Stabilization preserves this equality because
the added trivial summand has Chern polynomial \(1\).

\subsection{The two obstruction exponents and their exact relation}

The alternative description uses \(\overline d\); our first
proof uses \(\overline{N-1}\). We compare their
polynomials and their top coefficients explicitly.
Put \(u=1+Z\) in \(\mathbb F_2[Z]/(Z^{d+1})\).
On the underlying set \(\mathbb Z/N\mathbb Z\) the maps
\[
 \tau(\overline a)=\overline{a+N-1-d},\qquad
 \tau^{-1}(\overline b)=\overline{b-(N-1-d)}
\]
are inverse, since adding and subtracting the displayed
integer cancel. The corresponding maps on the cyclic
unit group are
\[
 v\longmapsto u^{N-1-d}v,\qquad
 w\longmapsto u^{d+1-N}w .
\]
Their composites multiply by \(u^0=1\), and
\[
 \chi_d\tau(\overline a)=u^{N-1-d}\chi_d(\overline a),
 \qquad \tau(\overline d)=\overline{N-1}.
\]
These equalities give the specified relation between
the two chosen elements. We now compute the obstruction
functional at each of them.

Let \([t^d]\) extract the coefficient of \(t^d\) from
the diagonal Chern ring, and let
\[
 \lambda_d:H^{2d}_{\mathrm{et}}(T,\mathbb F_2)
               \longrightarrow\mathbb F_2,\qquad
             b h_T^d\longmapsto b .
\]
Its inverse sends \(b\) to \(bh_T^d\); both composites
fix the displayed coefficient. Define the actual
set map
\[
 q_d=\lambda_d[t^d]\Delta_d\chi_d:
              \mathbb Z/N\mathbb Z\longrightarrow\mathbb F_2 .
\]
The leading term of \((1+Z)^d\) gives \(q_d(\overline d)=1\).
For the other argument, \(u^N=1\) gives
\(u^{N-1}=u^{-1}\), and direct multiplication gives
\[
 (1+Z)(1+Z+\cdots+Z^d)=1+Z^{d+1}=1.
\]
Hence \(u^{N-1}=1+Z+\cdots+Z^d\), so
\(q_d(\overline{N-1})=1\).
We claim equality of these two computed values only;
all displayed translations retain their stated domains.

For every rank-\(R\) bundle with \(0\leq R<d\),
rank vanishing and the proved exponent identity give
\[
 q_d(\mu(E))=\lambda_d(c_d(E))=\lambda_d(0)=0.
\]
Consequently its exponent belongs to the inverse image
\(q_d^{-1}(\{0\})\), while both displayed obstruction
elements belong to \(q_d^{-1}(\{1\})\).
Since \(0\ne1\) in \(\mathbb F_2\), neither is attained
at any such rank. This proves both obstructions through
the same actual functional and proves the shared
minimal uniform rank conclusion.

\subsection{The selected families and the earlier Grothendieck map}

Let \(\mathcal C_R\) be the family of stabilized classes from the second
construction. For \(R\geq d\) and \(0\leq m<N\), put
\[
 A_R:\mathcal F_{R,d}\longrightarrow\mathcal C_R,\qquad
 [E_{m,d}\oplus\mathcal O_T^{\oplus(R-d)}]
 \longmapsto[\widetilde E_m\oplus\mathcal O_T^{\oplus(R-d)}].
\]
The inverse uses the same index \(m\), recovered from the Chern polynomial.
Let \(\eta_R\) send \(\bar m\) to the class on the right and let
\(\nu_R:\mathcal C_R\to\mathbb Z/N\mathbb Z\) send \([E]\) to \(\mu(E)\).
These are inverses on the indicated sets. The comparison with
the first construction now reads
\[
 A_Rs_{R,d}=\eta_R,\qquad
 \nu_RA_R=\mu|_{\mathcal F_{R,d}} .
\]
These restrictions invert their respective realization maps.
On all rank-\(R\) isomorphism classes the composite \(s_{R,d}\mu\)
sends \([E]\) to \([E_{m,d}\oplus\mathcal O_T^{\oplus(R-d)}]\),
where \(m\) represents \(\mu(E)\) in \([0,N-1]\).
Applying it twice gives the same class because the
realization has exponent \(\mu(E)\).

The original exact sequences also compute actual
Grothendieck classes:
\[
 [E_{m,d}]
       =d[\mathcal O_T]
          +m\bigl([\mathcal O_T(1)]-[\mathcal O_T]\bigr).
\]
For \(m\leq d\) this follows from the direct sum; for
\(m>d\) it follows from the proved short exact
sequence with kernel \(\mathcal O_T^{\oplus(m-d)}\).
After adjoining \(R-d\) trivial factors the integer
\(d\) in this formula becomes \(R\).
The completed finite-exponent quotient therefore sends
this class to \(f_N(R,\overline m)\).
This verifies the connection to that quotient on the
actual constructed bundles and to its specified
virtual preimages.

\sourcecredit{The source presentation is identified in Section~\ref{sec:projective-chern-rank-schwarzenberger-comparison}.}

\section{The universal-divisor construction and coordinate transport}
\label{sec:projective-optimal-rank-completed-junctions}
\subsection{The dual-kernel quotient map}
Write \(M\) for the row matrix of \(f:\mathcal O^{\oplus m}\to
\mathcal O(1)^{\oplus k}\), and \(S=(\ker f)^\vee\).
The transpose represents \(f^\vee:\mathcal O(-1)^{\oplus k}\to
\mathcal O^{\oplus m}\). After the coordinate identification,
it is \(f^\vee\otimes\mathcal O(1)\) that equals \(\iota_{m,d}\).
The induced isomorphism
\[
 \theta^+:
 \operatorname{coker}(\mathcal O^{\oplus k}\to\mathcal O(1)^{\oplus m})
           \longrightarrow(\ker f)^\vee\otimes\mathcal O(1)
\]
restricts an ambient functional to \(\ker f\).
The basis identification sends a target tuple \(v\)
to the functional \(w\mapsto v^{\mathsf t}w\).
Consequently \(\theta^+[v]\) is exactly our
\(\Phi[v]\) on every representative.

We also compare the inverses. On a common minor chart,
write our column matrix as \(\binom AB\).
The row matrix is \((A^{\mathsf t}\ B^{\mathsf t})\).
Its right inverse and kernel parametrization are
\[
 \sigma(u)=\binom{A^{-\mathsf t}u}0,\qquad
 \kappa(w)=\binom{-A^{-\mathsf t}B^{\mathsf t}w}w.
\]
Their defining composites give \(f\sigma=1\),
\(f\kappa=0\), and the second-coordinate inverse
of \(\kappa\) on the kernel.
The projection onto the kernel is
\[
 \pi_\sigma(x,z)=(1-\sigma f)(x,z)=\kappa(z).
\]
For a functional \(\lambda\) on the kernel, let \(q\)
be the coefficient vector of \(\lambda\kappa\).
Then \(\lambda\pi_\sigma(x,z)=q^{\mathsf t}z\).
Its ambient functional has coordinates \((0,q)\),
and the source inverse gives \([0,q]\), exactly
our inverse. The two composites therefore are the
already computed quotient and functional identities.
Uniqueness of the inverse to the global restriction map
proves compatibility on overlaps.

\subsection{The universal-divisor construction and the second primary source}

The divisor description is given in
\cite[\S7.2.A, equation~(7.2.2), p.~180;
Proposition~7.2.4 and its preceding construction,
p.~182]{EinLazarsfeld2024SyzygiesC7}.
The source is the May~4, 2024 preliminary draft.
The line factors in the divisor sequence give the following concrete
comparison on \(\mathbb P^1\).

In the divisor notation
\(R_j=\mathbb C[s,t]_j\) and
\(P'=\mathbb P_{\rm sub}(R_d)\).
The map \(\zeta\) sends \([x_0:\cdots:x_d]\)
to the line of \(\sum x_i s^{d-i}t^i\);
coefficient extraction is its inverse.
For \(b=m-1=d+k-1\), its proved divisor calculation gives
\[
 0\longrightarrow R_{k-1}\otimes\mathcal O_{P'}(-1)
 \xrightarrow{\cdot q}R_{m-1}\otimes\mathcal O_{P'}
 \longrightarrow\mathcal E_{d,m-1}\longrightarrow0 .
\]
The term on the left comes from the divisor ideal
\(\mathcal O(-d,-1)\).
The required vanishing follows from the actual
Laurent-monomial quotient
\[
 H^1(\mathbb P^1_A,\mathcal O(j))
 =A[u,u^{-1}]/(A[u]+u^jA[u^{-1}])=0
                         \quad(j\geq-1).
\]
Every Laurent exponent lies in one of the two indicated
ranges. The same monomial calculation gives the
sections in degree \(j\geq0\) and the zero space in
degree \(-1\). Thus the pushed-forward sequence
has exactly the displayed ranks and line factors.

The multiplication coefficient at position \(r\) is
\(\sum_{a=0}^{k-1}x_{r-a}v_a\), so after pullback
it is the transpose matrix already compared.
To specify the intermediate maps, put
\(C=\operatorname{coker}(f^\vee)\), where
\(f:\mathcal O^{\oplus m}\to\mathcal O(1)^{\oplus k}\) is the displayed row map.
Restriction of an ambient functional defines
\[
 \theta:C\longrightarrow(\ker f)^\vee,
 \qquad [v]\longmapsto(w\mapsto v^{\mathsf t}w).
\]
In a minor chart its inverse \(\eta\) sends a kernel functional
with coefficient vector \(q\) to \([0,q]\), exactly as above.
The binary-monomial coefficient maps identify the presentation of
\(C\) with the pulled-back divisor presentation.  Call the induced
quotient isomorphism \(\kappa\); its inverse takes the same
coefficient class back.  The identity on coefficients makes both
quotient composites the identity.

The induced quotient coefficient map \(\kappa\)
and its inverse in the quotient description fix the classes
of these coefficients; their composites fix every
representative class.
Composing with the proved \(\theta,\eta\), then
tensoring by \(\mathcal O(1)\), gives the exact maps
\[
 E_{m,d}\ \longleftrightarrow\
  (\zeta\circ\tau)^*\mathcal E_{d,m-1}
                           \otimes\mathcal O_T(1).
\]
In one direction this is the composite of our
\(\Phi\), the note's \(\kappa\eta\), and the
line identification; in the other it is the composite
of the stated inverse maps in reverse order.
Cancelling each adjacent inverse pair gives the
identity in both composites.
This identifies the added source construction
with the actual bundle used in our rank theorem.
The bundle isomorphism therefore uses the specified
divisor map, its dual-kernel comparison and one line twist.

\subsection{Chosen classes and stabilization}
For \(R\geq d\) and \(0\leq a<N\) both constructions give the
Grothendieck class \(R\mathbf1+a\nu\) by their exact sequences.
Its image under \(\mathfrak c_d\) is \(f_N(R,\bar a)\).
The coordinate inverse \(g_N\) gives \((R,\bar a)\).
At fixed rank the least representative of \(\bar a\) therefore
recovers the index and hence the specified bundle in each family.
This inverse is defined on the chosen classes. It makes no claim
to recover arbitrary bundles from their Grothendieck classes.

Adding one trivial line sends \(R\mathbf1+a\nu\) to
\((R+1)\mathbf1+a\nu\) and \((R,\bar a)\) to \((R+1,\bar a)\).
This is compatible with both choices of representatives.
The two obstruction exponents were compared above using \(q_d\).

\subsection{Changing the order of the minor coordinates}
For row-order transport put \(s=m-d\) and
\(P=\operatorname{diag}(P_s,P_d)\).  The splitting coordinate
map and its inverse become
\[
 \Theta_{\rm new}
       =\operatorname{diag}(I_s,P_d)\Theta P^{-1},
 \qquad
 \Theta_{\rm new}^{-1}
       =P\Theta^{-1}\operatorname{diag}(I_s,P_d^{-1}).
\]
The two composites cancel the adjacent inverse
permutation factors and the two inverse splitting
maps. For the quotient-coordinate matrices and
the intrinsic quotient maps the formulas are
\[
 \widehat Q_{\rm new}=P_d\widehat QP^{-1},\qquad
 Q_{\rm new}=P_dQ,\qquad J_{\rm new}=JP_d^{-1}.
\]
Their composites are \(P_dQJP_d^{-1}=1\) and
\(JP_d^{-1}P_dQ=1\).
These formulas give the exact two-sided coordinate
transport in our earlier row-order paragraph.

\section{An individually optimal negative-even Chern exponent in odd dimension}
\label{sec:projective-negative-even-exponent-rank}

\paragraph{Scope and Chern inputs.}
We take
\[
 d=2q+1,\qquad q\geq1,\qquad
 T=\mathbb P^d_{\mathbb C},\qquad
 N=2^\ell,\quad 2^{\ell-1}\leq d<N.
\]
We use Theorem~\ref{thm:projective-finite-chern-exponent}.
In particular we retain the proved maps
\[
 \mu(E)=B_d\nabla_d(c_t(E)),\qquad
 c_t(E)=\Delta_d\chi_d(\mu(E)),\qquad
 \chi_d(\overline a)=(1+Z)^a .
\]
The common bound need not be sharp for a given exponent. On \(\mathbb P^5\), for example,
the exponent \(-2\bmod 8\) gives \(1+x^2+x^4\), where \(x=h_Tt\). This forces rank at least four.
The classical null-correlation bundle attains that bound. The same argument works in every odd dimension,
using the Whitney formula, the Chern classes of lines and the projective monomial basis.

\begin{theorem}
\label{thm:projective-negative-even-exponent-minimal-rank}
\label{thm:independent-odd-projective-inverse-square}
On \(\mathbb P^d_{\mathbb C}\) with \(d=2q+1\geq3\),
we construct an algebraic vector bundle \(\mathcal E\)
of rank \(d-1\), with a specified nondegenerate
alternating pairing, such that
\[
 c_t(\mathcal E)=\sum_{j=0}^q h_T^{2j}t^{2j}
              =(1+h_Tt)^{-2},\qquad
 \mu(\mathcal E)=\overline{N-2}.
\]
For every fixed \(R\geq d-1\), an explicit
rank-\(R\) bundle has this exponent.
For every \(0\leq R<d-1\), no rank-\(R\) bundle
has this exponent. Hence \(d-1\) is its least
realizing rank.
\end{theorem}

\begin{proof}
\label{thm:projective-negative-even-exponent-minimal-rank:proof}
\subsection{A fixed alternating form and the tautological maps}
\label{sec:negative-even-tautological-maps}

Let \(V=\mathbb C^{d+1}\) have ordered basis
\(e_0,\ldots,e_d\). Define the bilinear form
\[
 \omega(e_{2a},e_{2a+1})=1,\qquad
 \omega(e_{2a+1},e_{2a})=-1
       \quad(0\leq a\leq q),
\]
with every other basis pairing zero.
For \(v=\sum v_i e_i\) and \(w=\sum w_i e_i\),
\[
 \omega(v,w)=\sum_{a=0}^q
           (v_{2a}w_{2a+1}-v_{2a+1}w_{2a}).
\]
Thus \(\omega(v,v)=0\) over the sheaf of regular
functions as well as over \(\mathbb C\).
The linear map
\[
 V\longrightarrow V^\vee,\qquad
 v\longmapsto\omega(v,-)
\]
has inverse
\[
 \lambda\longmapsto\sum_{a=0}^q
       \bigl(\lambda(e_{2a+1})e_{2a}
                      -\lambda(e_{2a})e_{2a+1}\bigr).
\]
Evaluating on each basis vector verifies both composites.
Tensoring these maps with \(\mathcal O_T\) preserves
the displayed inverse identities.

We identify \(T\) with the projective space of lines
in \(V\) by
\([X_0:\cdots:X_d]\mapsto\mathbb C\sum X_i e_i\).
Its inverse extracts the homogeneous coefficients.
The two composites fix the coordinate ratios on each
standard chart, so this is the stated scheme
identification. Let
\[
 L=\mathcal O_T(-1)\subset V\otimes\mathcal O_T
\]
be its tautological subline, with inclusion \(\iota\).
Define the global morphism
\[
 f:V\otimes\mathcal O_T\longrightarrow L^\vee,\qquad
 f(v)(u)=\omega(u,v)\quad(u\in L).
\]
Bilinearity makes this an \(\mathcal O_T\)-linear
map to the displayed dual line. Alternation gives
\(f\iota=0\).

\subsection{Explicit local free coordinates for the kernel and quotient}
\label{sec:negative-even-local-inverses}

On \(U_i=D_+(X_i)\) put
\[
 \ell_i=\sum_{r=0}^d (X_r/X_i)e_r,\qquad
 x^{(i)}_r=X_r/X_i.
\]
This is a generator of \(L|_{U_i}\), with
\(x^{(i)}_i=1\). Let \(p(i)\) be the other index
in the pair \(\{2a,2a+1\}\) containing \(i\),
and put \(\epsilon_i=\omega(e_i,e_{p(i)})\).
Thus \(\epsilon_i=1\) for even \(i\) and
\(\epsilon_i=-1\) for odd \(i\).
The constant section
\[
 t_i=\epsilon_i e_{p(i)}
\]
satisfies
\[
 \omega(\ell_i,t_i)=1,\quad
 \omega(t_i,\ell_i)=-1,\quad
 \omega(t_i,v)=-v_i .
\]
The last identity follows by evaluating on the ordered
basis. In particular the map
\(a\ell_i^\vee\mapsto a t_i\) is a local right
inverse to \(f\). Hence \(f\) is surjective.

Let \(K=\ker f\). On \(U_i\) the maps
\[
 K\oplus\mathcal O_{U_i}\longrightarrow
                 V\otimes\mathcal O_{U_i},
 \quad (v,a)\longmapsto v+a t_i,
\]
\[
 w\longmapsto
   \bigl(w-\omega(\ell_i,w)t_i,\ \omega(\ell_i,w)\bigr)
\]
are inverse: the first component of the second lies
in \(K\), and direct substitution fixes every
\(w\) and every \((v,a)\).
We can also display a free basis of \(K|_{U_i}\):
\[
 k_{i,r}=e_r-\omega(\ell_i,e_r)t_i
                         \quad(r\ne p(i)).
\]
Projection onto the coordinates with \(r\ne p(i)\)
is its inverse coefficient map. Each \(k_{i,r}\)
has those coordinates equal to the corresponding
standard vector. A kernel vector minus the resulting
linear combination is supported on \(e_{p(i)}\);
its pairing with \(\ell_i\) is its remaining
coefficient times \(\epsilon_i\), so that coefficient
is zero. This proves both basis composites and
local freeness of rank \(d\).
We have proved the exact bundle sequence
\[
 0\longrightarrow K\longrightarrow
       \mathcal O_T^{d+1}\xrightarrow f L^\vee
       \longrightarrow0.
 \tag{Negative-even-kernel-sequence}
\]

For \(v\in K|_{U_i}\), define
\[
 r_i(v)=v-v_i\ell_i.
\]
It belongs to
\[
 W_i=\{w:\omega(\ell_i,w)=0,\ \omega(t_i,w)=0\},
\]
since \(v\in K\), \(\omega(\ell_i,\ell_i)=0\),
and \(\omega(t_i,v)=-v_i\).
Let \(I_i=\{0,\ldots,d\}\setminus\{i,p(i)\}\),
in increasing order. For \(r\in I_i\) set
\[
 w_{i,r}=e_r-\omega(\ell_i,e_r)t_i .
\]
Each lies in \(W_i\). Its coordinates indexed by
\(I_i\) form the corresponding standard vector.
The maps
\[
 \mathcal O_{U_i}^{d-1}\longrightarrow W_i,\quad
       (a_r)_{r\in I_i}\longmapsto\sum_{r\in I_i}a_rw_{i,r},
 \qquad
 W_i\longrightarrow\mathcal O_{U_i}^{d-1},\quad
       w\longmapsto(w_r)_{r\in I_i}
\]
are inverse. Reading the indicated coordinates recovers the tuple.
Conversely, subtracting from \(w\) the displayed combination with
coefficients \(w_r\) leaves a vector supported on
\(\{i,p(i)\}\). Its \(i\)-coordinate is zero because
\(\omega(t_i,w)=0\), and its remaining coordinate
is zero because \(\omega(\ell_i,w)=0\).
This proves the other composite.

Now define \(\mathcal E=K/\iota(L)\).
The maps
\[
 \eta_i:\mathcal E|_{U_i}\longrightarrow
                    \mathcal O_{U_i}^{d-1},\quad
 [v]\longmapsto
       (v_r-v_i x^{(i)}_r)_{r\in I_i},
\]
\[
 \zeta_i:\mathcal O_{U_i}^{d-1}\longrightarrow
                    \mathcal E|_{U_i},\quad
 (a_r)\longmapsto\left[\sum_{r\in I_i}a_rw_{i,r}\right]
\]
are well defined and inverse.
Adding \(b\ell_i\) to \(v\) leaves every coordinate
of \(\eta_i\) fixed. The class of \(r_i(v)\)
is \([v]\), and its \(I_i\)-coordinates are
exactly \(\eta_i[v]\). The proved basis inverse
therefore gives \(\zeta_i\eta_i[v]=[v]\).
The coordinates of every \(w_{i,r}\) give
\(\eta_i\zeta_i(a_r)=(a_r)\).
Thus \(\mathcal E\) is locally free of rank \(d-1\),
and we have proved the second exact bundle sequence
\[
 0\longrightarrow L\xrightarrow{\iota}K
          \longrightarrow\mathcal E\longrightarrow0.
 \tag{Negative-even-quotient-sequence}
\]

\subsection{Changes of quotient coordinates and the alternating pairing}
\label{sec:negative-even-transitions-pairing}

The displayed maps give explicit regular transitions
on \(U_i\cap U_j\). In the increasing index sets
\(I_i,I_j\), their entries are
\[
 (T_{ij})_{r,s}
    =(w_{j,s})_r-(w_{j,s})_i x^{(i)}_r
                \quad(r\in I_i,\ s\in I_j).
\]
This is the matrix of \(\eta_i\zeta_j\).
The two quotient inverse identities already proved
give
\[
 T_{ij}T_{ji}
   =\eta_i\zeta_j\eta_j\zeta_i=1,\qquad
 T_{ji}T_{ij}=1,
\]
and on triple overlaps they give
\[
 T_{ij}T_{jk}
   =\eta_i\zeta_j\eta_j\zeta_k
   =\eta_i\zeta_k=T_{ik}.
\]
These computations establish both coordinate inverses
and the gluing on the stated covering.

For local sections \(v,w\) of \(K\), define
\[
 \overline\omega([v],[w])=\omega(v,w).
\]
The relations \(\omega(\ell_i,w)=0\) and
\(\omega(v,\ell_i)=-\omega(\ell_i,v)=0\)
show that this formula is unchanged after adding
a section of \(L\) to either representative.
Hence it is a global alternating pairing on
\(\mathcal E\). On the local frames just constructed,
\[
 \overline\omega([w_{i,r}],[w_{i,s}])
                  =\omega(e_r,e_s)\quad(r,s\in I_i).
\]
To verify this, expand each \(w_{i,r}\).
The mixed terms contain \(\omega(e_r,t_i)\) or
\(\omega(t_i,e_s)\), both zero for these indices,
and the last term contains \(\omega(t_i,t_i)=0\).
The set \(I_i\) is a union of the remaining full
basis pairs. The matrix is therefore the direct
sum of the corresponding matrices
\(\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)\).

In these coordinates the morphism
\(\mathcal E\to\mathcal E^\vee\) sending
\(v\) to \(\overline\omega(v,-)\) has inverse
\[
 \lambda\longmapsto
 \sum_{\{2a,2a+1\}\subset I_i}
 \bigl(\lambda([w_{i,2a+1}])[w_{i,2a}]
       -\lambda([w_{i,2a}])[w_{i,2a+1}]\bigr).
\]
Evaluation on each paired basis vector verifies
both identity composites. The local inverses
agree on overlaps because they are inverses of
the same global morphism: composing either
candidate with that morphism gives the identity,
and inserting this identity proves equality.
This supplies the claimed nondegeneracy.

\subsection{Chern computation, exponent, and minimal rank}
\label{sec:negative-even-chern-minimality}

Write \(x=h_Tt\) in the diagonal Chern ring.
The line formulas of this chapter give
\(c_t(L)=1-x\) and \(c_t(L^\vee)=1+x\);
over \(\mathbb F_2\) both are \(1+x\).
Whitney for our two actual short exact sequences gives
\[
 c_t(K)(1+x)=1,\qquad
 (1-x)c_t(\mathcal E)=c_t(K).
\]
Consequently
\[
 (1-x)(1+x)c_t(\mathcal E)=1.
\]
Every inverse used here exists in the diagonal ring
because \(x^{d+1}=0\). Over \(\mathbb F_2\),
\(1-x^2=(1+x)^2\), and the finite calculation
\[
 (1+x^2)\sum_{j=0}^q x^{2j}
                 =1+x^{2q+2}=1
\]
uses \(d+1=2q+2\). Uniqueness of an inverse therefore gives
\[
 c_t(\mathcal E)=\sum_{j=0}^q x^{2j}=(1+x)^{-2}.
\]
Since \((1+x)^N=1\), this is
\(\Delta_d\chi_d(\overline{N-2})\).
Applying the previously proved inverse
\(B_d\nabla_d\) proves
\(\mu(\mathcal E)=\overline{N-2}\).

For every \(R\geq d-1\), put
\[
 \mathcal E_R=\mathcal E\oplus
                    \mathcal O_T^{R-d+1}.
\]
The quotient coordinates and their inverse are
\(\eta_i\oplus1\) and \(\zeta_i\oplus1\).
Thus its rank is exactly \(R\), and the direct-sum
inclusion and projection give
\(c_t(\mathcal E_R)=c_t(\mathcal E)\).
It has the same exponent.

For the lower bound, the displayed polynomial has
coefficient \(h_T^{d-1}\) at \(t^{d-1}\).
The maps
\[
 \mathbb F_2\longrightarrow
       H^{2(d-1)}_{\mathrm{et}}(T,\mathbb F_2),
       \quad a\longmapsto a h_T^{d-1},
 \qquad
 \lambda_{d-1}(a h_T^{d-1})=a
\]
are inverse by the projective monomial basis.
In particular
\(\lambda_{d-1}(h_T^{d-1})=1\).
For every rank-\(R\) bundle with \(R<d-1\),
rank vanishing gives
\(\lambda_{d-1}(c_{d-1})=0\).
The proved exponent identity gives value \(1\)
for every bundle of exponent \(\overline{N-2}\).
Thus the latter exponent is absent from every such
rank, since \(0\ne1\) in \(\mathbb F_2\).
Together with the constructed bundles, this proves
the theorem.
\end{proof}

\subsection{The Grothendieck class and the quadratic-family coefficient maps}
\label{sec:negative-even-grothendieck-quadratic}

The two proved exact sequences give the exact relations
\[
 [K]=(d+1)[\mathcal O_T]-[\mathcal O_T(1)],\qquad
 [\mathcal E]=[K]-[\mathcal O_T(-1)]
\]
in \(K_0^{\mathrm{vb}}(T)\). Thus
\[
 [\mathcal E]=(d+1)[\mathcal O_T]
              -[\mathcal O_T(1)]-[\mathcal O_T(-1)].
\]
The finite Chern quotient constructed above
\(\mathfrak c_d:K_0^{\mathrm{vb}}(T)\to\mathcal R_N\),
with
\(\mathcal R_N=\mathbb Z[X]/(X^2+2X,NX)\),
sends this element to
\[
 (d+1)-[1+X]-[1+X]=[d-1-2X].
\]
Here each bracketed line-bundle image follows from
its rank \(1\) and exponent \(\overline1\), including
\(\mathcal O_T(-1)\) by the dual formula.
The inverse target coordinate map sends the result to
\((d-1,\overline{N-2})\); applying \(f_N\) returns
the displayed element. This verifies the connection
using actual exact-sequence relations.

For the quadratic-form consequence use
Corollary~\ref{thm:arbitrary-projective-quadratic-ring}, with its
stated base and rank hypotheses and its proved coefficient inverse.

Put \(n=d-1\), so \(n\geq2\), and let
\(p:\mathcal Q(\mathcal E)\to T\) be the space of nonsingular
quadratic forms on \(\mathcal E\) in that corollary.
Write \(h=p^*h_T\) and \(W_i\) for the universal classes.
Our calculation gives
\[
 \beta_i(\mathcal E)=
 \begin{cases}
  1,&i\text{ even},\\
  0,&i\text{ odd},
 \end{cases}
 \qquad 1\leq i\leq n .
\]
We consequently obtain inverse graded ring maps
\[
 \frac{\mathbb F_2[H,u_1,\ldots,u_n]}
 {(H^{d+1},u_1^2,\ldots,u_n^2)}
 \ \mathop{\longleftrightarrow}^{F}_{G}\
 H^*_{\mathrm{et}}(\mathcal Q(\mathcal E),\mathbb F_2),
 \qquad |H|=2,\quad |u_i|=i.
\]
Define \(\delta_i(H)=H^{i/2}\) for even \(i\) and
\(\delta_i(H)=0\) for odd \(i\). The first map is
\[
 F(H)=h,\qquad F(u_i)=W_i+\delta_i(h).
\]
The input presentation has relations
\(W_i^2=\beta_i(\mathcal E)h^i\).
Since \(\delta_i(h)^2=\beta_i(\mathcal E)h^i\),
every displayed square relation maps to zero.
The power relation maps to \(h^{d+1}=0\).

For the inverse, apply the input's proved inverse
cohomology presentation and then substitute
\[
 H\longmapsto H,\qquad z_i\longmapsto u_i+\delta_i(H).
\]
Each input relation maps to
\(u_i^2+\delta_i(H)^2+\beta_i(\mathcal E)H^i=0\).
Thus the substitution defines \(G\).
The two composites fix \(H\) and each displayed
generator because adding \(\delta_i\) twice gives
zero over \(\mathbb F_2\).
The completed presentation proves that these
generators generate cohomology, so the composites
are identities on the entire two rings.
In particular the parity coordinate is
\(p_2(\overline{N-2})=0\), in agreement with the
computed coefficient of \(t\).

\subsection{Sources and conventions}
\label{sec:negative-even-source-fixation}
The Chern calculation uses \cite[Expos\'e~VII, Definition~3.2,
Proposition~3.4 and Corollary~3.5, pp.~290--295]{SGA5}.
The identification with the
classical null-correlation construction is given below.

\section{The alternating and evaluation-kernel descriptions}
\label{sec:negative-even-independent-comparison}
The first construction, indexed by \(\mathrm A\), starts in \(V\).
The second, indexed by \(\mathrm B\), starts in \(V^\vee\) and uses
restriction to the tautological line. The sign relating their two
surjections matters before we reduce Chern coefficients modulo two.

\subsection{The ambient inverse maps and the two exact-sequence squares}

We denote our kernel, quotient, and map by
\(K_{\mathrm A},\mathcal E_{\mathrm A},f_{\mathrm A}\).
We denote the alternative evaluation kernel and
quotient by \(K_{\mathrm B},\mathcal E_{\mathrm B}\).
The alternative integer \(m\) is our \(q\), so
both dimensions are \(d=2q+1\).
The base, coordinate ratios, and tautological
line frames are identified by maps fixing their
homogeneous coordinates. The inverse maps also
fix the coordinates; on each affine chart their
two composites fix all regular coordinate
generators. Under this identification the
alternative \(v_i\) is our \(\ell_i\), and its
partner and sign are our \(p(i),\epsilon_i\).

Both descriptions choose exactly the alternating form
\[
 \omega(v,w)=\sum_{a=0}^q
          (v_{2a}w_{2a+1}-v_{2a+1}w_{2a}).
\]
Define
\[
 b:V\otimes\mathcal O_T\longrightarrow
                   V^\vee\otimes\mathcal O_T,\qquad
          b(v)=\omega(v,-).
\]
Its inverse is the constant coefficient map
\[
 b^{-1}(\alpha)
   =\sum_{a=0}^q
       \bigl(\alpha_{2a+1}e_{2a}
                         -\alpha_{2a}e_{2a+1}\bigr).
\]
Both composites fix every coefficient. In particular we can
compare the two kernels before passing to the quotient.

The alternative evaluation is
\(\operatorname{ev}(\alpha)=\alpha|_L\).
Our map is \(f_{\mathrm A}(v)(u)=\omega(u,v)\).
Alternation gives the exact commuting identity
\[
 \operatorname{ev}\,b=-f_{\mathrm A}.
 \tag{Negative-even-ambient-commuting-square}
\]
Thus the ambient map \(b\), together with the
line automorphism \(-1:L^\vee\to L^\vee\),
identifies the two surjections. The line
automorphism is its own inverse.
The same identity rearranged as
\(f_{\mathrm A}b^{-1}=-\operatorname{ev}\)
proves that \(b^{-1}\) maps the alternative
kernel to ours. We obtain inverse kernel maps
\[
 b_K:K_{\mathrm A}\longleftrightarrow
                     K_{\mathrm B}:b_K^{-1}
\]
by restriction. Their composites are the
restrictions of \(b^{-1}b\) and \(bb^{-1}\).

Our line inclusion is \(\iota:L\to K_{\mathrm A}\).
The alternative one is \(j(u)=b(u)\).
They satisfy
\[
 b_K\iota=j,\qquad b_K^{-1}j=\iota .
\]
Consequently the actual quotient maps
\[
 D:\mathcal E_{\mathrm A}\longrightarrow
                      \mathcal E_{\mathrm B},\quad
                    [v]\longmapsto[b(v)],
\]
\[
 D^{-1}:\mathcal E_{\mathrm B}\longrightarrow
                      \mathcal E_{\mathrm A},\quad
                    [\alpha]\longmapsto[b^{-1}(\alpha)]
\]
are well defined. Changing \(v\) by \(\iota(u)\)
changes \(b(v)\) by \(j(u)\), and the inverse
equality treats the reverse direction.
Their two composites fix every quotient class.
These maps compare both global exact sequences,
including the sign in the first square.
All maps here are defined over \(\mathbb C\)
before reducing Chern coefficients modulo \(2\).

\subsection{The exact local-coordinate correspondence}

Fix the chart \(U_i\). Both descriptions use the same
index set \(I_i\), called \(S_i\) independently.
Write the alternative kernel basis as
\[
 k_s^{(i)}=e_s^\vee-x_s^{(i)}e_i^\vee
                              \quad(s\ne i).
\]
Its quotient-coordinate map is
\[
 \overline Q_i[\alpha]
    =\bigl(\alpha_s-\epsilon_i\alpha_{p(i)}
                               b(\ell_i)_s\bigr)_{s\in I_i},
\]
and its inverse is
\[
 \overline\sigma_i(y)
        =\left[\sum_{s\in I_i}y_s k_s^{(i)}\right].
\]
Indeed \(b(\ell_i)_{p(i)}=\epsilon_i\), so subtraction of
\(\epsilon_i\alpha_{p(i)}b(\ell_i)\) kills that coordinate. Evaluation at \(\ell_i\) now determines coordinate \(i\), giving the two inverse formulas.

For \(r\in I_i\), our quotient lift is
\(w_{i,r}=e_r-\omega(\ell_i,e_r)t_i\).
The coefficient formulas give
\[
 b(t_i)=-e_i^\vee,\qquad
 \omega(\ell_i,e_r)=-\epsilon_r x_{p(r)}^{(i)}.
\]
Consequently
\[
 b(w_{i,r})
   =\epsilon_r e_{p(r)}^\vee
               -\epsilon_r x_{p(r)}^{(i)}e_i^\vee
   =\epsilon_r k_{p(r)}^{(i)} .
 \tag{Negative-even-local-lift-correspondence}
\]
The partner \(p(r)\) is again in \(I_i\), because
\(I_i\) consists of full remaining pairs.

Define the constant coefficient maps
\[
 C_i:\mathcal O^{I_i}\longrightarrow\mathcal O^{I_i},
       \qquad (C_i x)_s=\epsilon_{p(s)}x_{p(s)},
\]
\[
 C_i^{-1}(y)_r=\epsilon_r y_{p(r)} .
\]
Applying them in either order multiplies each
coordinate by \(\epsilon_r^2=1\), using
\(p(p(r))=r\). Thus these are actual inverse maps.
The lift equality gives
\[
 D\zeta_i=\overline\sigma_i C_i,\qquad
 \overline Q_iD=C_i\eta_i .
 \tag{Negative-even-quotient-coordinate-square}
\]
For a direct check of the second identity, take
\(\alpha=b(v)\). Then
\(\alpha_{p(i)}=\epsilon_i v_i\), so the alternative
subtraction produces \(b(v-v_i\ell_i)\).
Its \(s\)-coordinate for \(s\in I_i\) is precisely
\(\epsilon_{p(s)}(v_{p(s)}-v_i x_{p(s)}^{(i)})\).
This is \(C_i\eta_i[v]\).

Both reverse identities follow by the displayed
inverse maps:
\[
 D^{-1}\overline\sigma_i=\zeta_i C_i^{-1},
 \qquad \eta_iD^{-1}=C_i^{-1}\overline Q_i .
\]
For example,
\(\zeta_iC_i^{-1}\overline Q_iD
=\zeta_i\eta_i=1\);
the corresponding reverse composite uses
\(\overline\sigma_i\overline Q_i=1\).
Thus every local inverse has its precise domain
and comparison.

Our transition \(T_{ij}=\eta_i\zeta_j\) runs
from the \(j\)-coordinates to the \(i\)-coordinates.
The alternative transition with that direction
is \(G_{ij}=\overline Q_i\overline\sigma_j\).
The two quotient-coordinate squares give
\[
 C_iT_{ij}=G_{ij}C_j,\qquad
 G_{ij}=C_iT_{ij}C_j^{-1}.
\]
Multiplying this equation with its reversed-index
version cancels \(C_j^{-1}C_j\) and the two
inverse transition factors. It gives the identity
in both orders. The same cancellation on three
indices gives the cocycle identity.
Hence the independently displayed transition
matrices and ours are identified by the
explicit constant coefficient maps.

\subsection{Chern coefficients and the precise obstruction functional}

The line isomorphisms \(L\simeq\mathcal O(-1)\)
and \(L^\vee\simeq\mathcal O(1)\) are explicit in
the alternative description: their maps send its
tautological frame and dual to the corresponding
coordinate frames. They preserve the same ratios
as our identifications and have the stated
frame maps as inverses.

The two globally compared short exact sequences
therefore have the same Whitney identities.
With \(x=h_Tt\), both descriptions compute
\[
 (1+x)^2c_t(\mathcal E)=1,\qquad
 (1+x^2)\sum_{a=0}^q x^{2a}=1 .
\]
Multiplication by the proved inverse gives
the same Chern polynomial, and \(D\) also
transports it by naturality.
Both exponent calculations apply
\(B_d\nabla_d\) to this actual polynomial.
The alternative description additionally evaluates
the binary inverse term by term:
\[
 \beta_1=0,\qquad\beta_{2^r}=1\ (1\leq r<\ell),
 \qquad\sum_{r=1}^{\ell-1}2^r=N-2.
\]
Every indicated even index is at most \(d-1\),
because it is at most the odd integer \(d\).
This confirms the same residue through the
specified coefficient formula.

The alternative functional is defined on all of
\(A=H^*_{\mathrm{et}}(T,\mathbb F_2)\) by extraction
of the \(H^{d-1}\)-coefficient under \(\rho^{-1}\).
Our \(\lambda_{d-1}\) has the homogeneous domain
\(H^{2(d-1)}_{\mathrm{et}}(T,\mathbb F_2)\).
If \(\pi_{2(d-1)}\) denotes the projection onto
that graded component, the exact relation is
\[
 \lambda_{\mathrm B}
          =\lambda_{\mathrm A}\pi_{2(d-1)}.
\]
This follows coefficient by coefficient in the
projective basis. Restricting back to that component
returns \(\lambda_{\mathrm A}\).
Both descriptions apply the functional to the homogeneous
class \(c_{d-1}\), and thus give the same values
\(1\) for the specified exponent and \(0\) at
every rank below \(d-1\). This gives the same lower
bound in both descriptions.

\subsection{Transport of the pairing and of the spaces of forms}

Our alternating pairing transports to the alternative
quotient by the explicit formula
\[
 \omega_{\mathrm B}([\alpha],[\beta])
       =\omega(b^{-1}\alpha,b^{-1}\beta)
       =\alpha(b^{-1}\beta).
\]
Changing either representative by a section of \(b(L)\)
does not change the value, because its inverse image
lies in \(L\), which pairs to zero with \(K_{\mathrm A}\).
Hence the formula is well defined.
The equality
\[
 \omega_{\mathrm B}(D[v],D[w])=\omega(v,w)
\]
shows directly that \(D\) preserves the specified
pairing. In local coordinates its inverse functional
map is \(D a_{\mathrm A}^{-1}D^\vee\), where
\(a_{\mathrm A}:\mathcal E_{\mathrm A}\to
\mathcal E_{\mathrm A}^\vee\) is the first pairing map.
The fully typed identities below verify both inverse composites.
Thus the nondegeneracy proved above
also holds for this explicitly transported pairing.

For \(R\geq d-1\), the inverse bundle maps
\(D\oplus1\) and \(D^{-1}\oplus1\) identify the
two constructions after adjoining
\(\mathcal O_T^{R-d+1}\).
The coordinate maps are the earlier quotient
maps with the same identity block added.
Their composites are identities on each summand,
and Whitney adds only the factor \(1\).
This verifies the first description's entire stated
larger-rank realization range.

The quotient isomorphism identifies their
Grothendieck classes. The two exact-sequence
relations in either construction give
\[
 [\mathcal E]=(d+1)[\mathcal O_T]
              -[\mathcal O_T(1)]-[\mathcal O_T(-1)].
\]
The map \(\mathfrak c_d\) therefore gives
\([d-1-2X]\) for each construction. In pair coordinates
\(g_N\) gives \((d-1,\overline{-2})\), and \(f_N\) takes this
pair back to the same polynomial class. In particular
the isomorphism respects both coordinates. Equality
of the exponents alone would have given no information
about the rank.

For the spaces of nonsingular quadratic forms, apply
the same presentation of the cohomology ring as in
the preceding section.
For either quotient bundle its coefficient list
has value \(1\) at the even indices up to \(d-1\)
and \(0\) at the odd indices.
The substitutions
\[
 z_i\longleftrightarrow u_i+\delta_i(H),\qquad
 \delta_i(H)=
 \begin{cases}H^{i/2},&i\text{ even},\\0,&i\text{ odd}\end{cases}
\]
therefore cancel the same square coefficients.
Both composites add the same correction twice,
and hence fix all generators. The cohomology isomorphism
here uses the presentation for arbitrary bundles, applied
with \(n=d-1\geq2\). The isomorphism of the underlying spaces
in this example can also be seen directly from the
isomorphism of bundles.

There is also a direct bundle-level relation
between the corresponding spaces of quadratic
forms. The isomorphism \(D\) gives
\[
 \mathcal Q(\mathcal E_{\mathrm B})
         \longrightarrow\mathcal Q(\mathcal E_{\mathrm A}),
 \qquad Q\longmapsto Q\circ D ,
\]
where the notation denotes pullback of a quadratic
form along the invertible linear map on each fiber.
Its inverse pulls back along \(D^{-1}\).
Their composites fix every quadratic form;
invertibility preserves nonsingularity because
the associated bilinear matrix is multiplied
on both sides by invertible matrices.
In local frames these are polynomial coefficient
maps with regular inverses, so they are inverse
scheme morphisms over \(T\).
Pullback on cohomology has the reversed direction
and the corresponding inverse composite by
functoriality. This supplies the actual geometric
relation for the coefficient presentation.

\subsection{The directions of the pairing maps}
\label{sec:negative-even-pairing-direction-correction}
Let the first description pairing map and its inverse be
\[
 a_{\mathrm A}:\mathcal E_{\mathrm A}
          \longrightarrow\mathcal E_{\mathrm A}^{\vee},
 \qquad a_{\mathrm A}^{-1}:
          \mathcal E_{\mathrm A}^{\vee}
          \longrightarrow\mathcal E_{\mathrm A}.
\]
For \(D:\mathcal E_{\mathrm A}\to\mathcal E_{\mathrm B}\),
the dual map is
\[
 D^\vee:\mathcal E_{\mathrm B}^{\vee}
             \longrightarrow\mathcal E_{\mathrm A}^{\vee},
 \qquad D^\vee(\lambda)=\lambda\circ D.
\]
The transported pairing and its inverse are precisely
\[
 a_{\mathrm B}
   =(D^{-1})^\vee a_{\mathrm A}D^{-1}:
       \mathcal E_{\mathrm B}\longrightarrow
                                  \mathcal E_{\mathrm B}^{\vee},
\]
\[
 a_{\mathrm B}^{-1}
   =D a_{\mathrm A}^{-1}D^\vee:
       \mathcal E_{\mathrm B}^{\vee}\longrightarrow
                                  \mathcal E_{\mathrm B}.
\]
The last arrow in the inverse formula is \(D\).
For sections \(x,y\) of \(\mathcal E_{\mathrm B}\),
the direct formula evaluates to
\[
 a_{\mathrm B}(x)(y)
       =\omega_{\mathrm A}(D^{-1}x,D^{-1}y),
\]
which is the previously specified transported pairing.
The dual identities give
\(D^\vee(D^{-1})^\vee=1\) and
\((D^{-1})^\vee D^\vee=1\).
Consequently
\[
 a_{\mathrm B}^{-1}a_{\mathrm B}
 =D a_{\mathrm A}^{-1}
     D^\vee(D^{-1})^\vee a_{\mathrm A}D^{-1}
 =D D^{-1}=1,
\]
\[
 a_{\mathrm B}a_{\mathrm B}^{-1}
 =(D^{-1})^\vee a_{\mathrm A}
      D^{-1}D a_{\mathrm A}^{-1}D^\vee
 =(D^{-1})^\vee D^\vee=1.
\]
These computations prove both required composites
with every arrow in its stated domain.

\subsection{The reverse maps on spaces of forms}
\label{sec:negative-even-complete-principal-receipt}
The alternate symbols \(\Xi\) and \(A_i\) denote \(D\) and
\(C_i\), respectively.  Their inverses are the same maps on
representatives and coefficients.  The full graded coefficient
functional is the homogeneous functional after projection to its
specified degree.  The inverse maps on quadratic forms satisfy
\[
 q\circ D^{-1}\circ D=q,\qquad
 q'\circ D\circ D^{-1}=q'.
\]
The pairing inverse has the direction
\(a_{\mathrm B}^{-1}=D a_{\mathrm A}^{-1}D^\vee\).

\subsection{The classical null-correlation construction}
\label{sec:negative-even-primary-comparison}
Ancona and Ottaviani identify the charge-one member through \(\Omega^1(1)\) in their introduction.
For symplectic self-duality and the two sequences see
\cite[pp.~677--680, Definition~1.9 and Proposition~2.17,
p.~684]{AnconaOttavianiInstanton1994C7}. We need no classification of instantons.
Set \(\zeta=0,\gamma=1,\lambda_i=0\) in Bahtiti's construction
\cite[\S3, Definition~3.1, equations~(1)--(3) and Proposition~3.2,
pp.~7--8]{BahtitiWeightedNullCorrelation2015C7}. With homogeneous column \(z=(x_0,\ldots,x_q,y_0,\ldots,y_q)^{\mathsf t}\),
the arrows of \(\mathcal O(-1)\to\mathcal O^{2q+2}\to\mathcal O(1)\) are \(B=z\) and \(A=(y_q,\ldots,y_0,-x_q,\ldots,-x_0)\).
For \(q=1\) these are Ein's parameters \(a=b=0,c=1\)
\cite[pp.~13--15, (1.1.c)]{EinGeneralizedNullCorrelation1988C7}. With row \(A\), his column is \(-B\), so change sign on the first line.

Write \(d=2q+1\). Our space \(V_A\) has the adjacent ordered pairs
\((e_{2k},e_{2k+1})\), \(0\leq k\leq q\), with
\(\omega_A(e_{2k},e_{2k+1})=1\).
The source space \(V_S\) has basis
\((f_0,\ldots,f_q,g_0,\ldots,g_q)\) and matrix
\[
J_S=\begin{pmatrix}0&-R\\R&0\end{pmatrix},
\qquad R_{kj}=\begin{cases}1&k+j=q,\\0&k+j\ne q.\end{cases}
\]
Then \(A=B^{\mathsf t}J_S\), so \(AB=0\). Write \(\beta_S\) for the row map and \(\mathcal N_{\omega_S}=\ker\beta_S/\operatorname{im}B\). Define
\[
C(e_{2k})=f_k,\qquad C(e_{2k+1})=-g_{q-k}.
\]
Its explicit inverse is
\[
C^{-1}\!\left(\sum_k x_kf_k+\sum_j y_jg_j\right)
=\sum_k\left(x_ke_{2k}-y_{q-k}e_{2k+1}\right).
\]
Substitution recovers each \(x_k,y_j\) in one composite and each
even and odd coordinate in the other. Evaluation on each pair of
basis vectors gives
\[
\omega_S(Cv,Cw)=\omega_A(v,w).
\]
In matrix language this equality is \(C^{\mathsf t}J_SC=J_A\).

The projective maps \(\tau_C:[v]\mapsto[Cv]\) and
\(\tau_{C^{-1}}:[w]\mapsto[C^{-1}w]\) are inverse because
\(C^{-1}C=1\) and \(CC^{-1}=1\).
Their tautological-line map is
\[
\ell_C:L_A\longrightarrow\tau_C^*L_S,\quad v\longmapsto Cv,
\]
with inverse \(C^{-1}\). On dual lines the corresponding map is
\((\ell_C^{-1})^\vee:L_A^\vee\longrightarrow\tau_C^*L_S^\vee\).
For every \(l\in L_A\) and every \(v\in V_A\),
\[
\beta_S(Cv)(Cl)=\omega_S(Cl,Cv)=\omega_A(l,v)=f_A(v)(l).
\]
Thus the three invertible maps
\(\ell_C,C,(\ell_C^{-1})^\vee\) commute with both monad arrows.
Their componentwise inverses give the reverse monad map and two
identity composites.

\paragraph{Quotient, local projection, and alternating inverse.}
The resulting bundle isomorphism is
\[
\Theta:\mathcal E_A\longrightarrow\tau_C^*\mathcal N_{\omega_S},
\quad [v]\longmapsto[Cv],
\qquad
\Theta^{-1}[w]=[C^{-1}w].
\]
The kernel equation is respected by the preceding pairing identity;
the line relation is respected by \(C(L_A)=\tau_C^*L_S\).
The composites on quotient representatives are the identity.
Thus this identifies the actual constructed bundles, with their
specified projective base map.

On our chart \(U_i\), choose the source frame and splitting vector
\(l_S=C\ell_i\), \(w_S=Ct_i\). Their pairing is \(1\).
The source projection is
\[
P_S(w)=w-\omega_S(w,w_S)l_S+\omega_S(w,l_S)w_S .
\]
For every \(v\in K_A\), the equations
\(\omega_A(v,\ell_i)=0\) and \(\omega_A(v,t_i)=v_i\) give
\[
P_S(Cv)=C(v-v_i\ell_i)=C\,r_i(v).
\]
Therefore \(Cw_{i,r}\), for \(r\in I_i\), is the source complement
basis corresponding to our quotient basis. Its inverse coordinate
map is coefficient extraction after \(C^{-1}\) and \(r_i\).
These maps have the two identity composites already proved for
\(\eta_i,\zeta_i\). In these transported frames the transition from
chart \(j\) to chart \(i\) is exactly
\(\eta_i\zeta_j=T_{ij}\); no unproved change of matrix convention
is used.

Let \(a_A\) and \(a_S\) be the maps to the dual bundles induced by the
respective forms, with the source bundle pulled back along \(\tau_C\).
For representatives \(v,u\),
\[
a_S(\Theta[v])(\Theta[u])
=\omega_S(Cv,Cu)=\omega_A(v,u).
\]
Consequently
\[
a_S=(\Theta^{-1})^\vee a_A\Theta^{-1},
\qquad
a_S^{-1}=\Theta a_A^{-1}\Theta^\vee .
\]
The first composite is
\[
(\Theta^{-1})^\vee a_A\Theta^{-1}
 \Theta a_A^{-1}\Theta^\vee
=(\Theta^{-1})^\vee\Theta^\vee=1,
\]
and the reverse composite is
\[
\Theta a_A^{-1}\Theta^\vee
(\Theta^{-1})^\vee a_A\Theta^{-1}
=\Theta\Theta^{-1}=1.
\]
For another description of the inverse, regard a quotient functional as a
functional on the complement of the plane spanned by \(l_S,w_S\).
Compose it with \(P_S\) and invert the ambient alternating form.
The resulting vector lies in the complement because the extended
functional vanishes on that plane. Its class gives the prescribed
functional under \(a_S\), hence agrees with the displayed inverse.

For comparison with the Euler sequence distinguish the two maps
\[
b_\omega(v)(u)=\omega_S(v,u),\qquad
b_{\rm cot}(v)(u)=\omega_S(u,v)=-b_\omega(v)(u).
\]
Thus \(\operatorname{ev}b_{\rm cot}=\beta_S\), whereas
\(\operatorname{ev}b_\omega=-\beta_S\).
This accounts for the sign of \(\operatorname{ev}b_A=-f_A\).
In a coordinate basis of \(V_S\), write \(y_j=Z_j/Z_i\) on \(U_i\).
The Euler isomorphism from \(\Omega^1(1)\) to the evaluation kernel sends
\(dy_j\otimes\ell_i^\vee\) to \(e_j^\vee-y_je_i^\vee\) for \(j\ne i\).
Read the coefficients away from \(i\) for the inverse. Evaluation zero recovers the missing one.
On \(U_i\cap U_k\) put \(z_j=y_j/y_k\). Since \(\ell_k^\vee=y_k\ell_i^\vee\),
\[
 dz_j\otimes\ell_k^\vee
 =\bigl(dy_j-(y_j/y_k)dy_k\bigr)\otimes\ell_i^\vee.
\]
Its target is
\((e_j^\vee-y_je_i^\vee)-(y_j/y_k)
 (e_k^\vee-y_ke_i^\vee)=e_j^\vee-z_je_k^\vee\).
Thus the Euler maps glue, with inverses. The isomorphism \(b_{\rm cot}\)
identifies the kernel of \(\beta_S\) with the evaluation kernel. The latter modulo
\(b_{\rm cot}(L_S)\) identifies with \(\mathcal N_{\omega_S}\). Dually,
\((V_S\otimes\mathcal O)/L_S\simeq\mathcal T(-1)\) by evaluation on these same kernel forms.
The inverse in the dual frame is \( (c_j)\mapsto[\sum_{j\ne i}c_je_j]\).
It recovers a vector modulo its \(i\)-coordinate times \(\ell_i\).
The map induced by \(\beta_S\) on \(\mathcal T(-1)\) has kernel \(\mathcal N_{\omega_S}\).

For the reversed dual with arrows \(A^{\mathsf t},B^{\mathsf t}\), the triple
\((-1,J_S,1)\) has inverse \((-1,-J_S,1)\).
Indeed \(J_SB=-A^{\mathsf t}\) and \(B^{\mathsf t}J_S=A\).
Restriction identifies \(\ker B^{\mathsf t}/\operatorname{im}A^{\mathsf t}\)
with \(\mathcal N_{\omega_S}^{\vee}\), by the two locally split sequences.
The middle column \(J_Sv\) evaluates on \(w\) as \(-\omega_S(v,w)\).
Thus the induced map is \(-a_S\). Changing the sign on the dual bundle recovers \(a_S\).

\paragraph{Chern, exponent, Grothendieck, and quadratic junctions.}
Dualizing the tautological-line isomorphism and its inverse gives
\(\tau_C^*\mathcal O_S(1)\simeq\mathcal O_A(1)\).
Naturality of the previously fixed Chern input therefore gives
\(\tau_C^*h_S=h_A\). The two actual exact sequences in the source
are carried to our two exact sequences by the monad isomorphism.
Their Whitney calculations consequently give the same polynomial:
\[
\tau_C^*c_t(\mathcal N_{\omega_S})
 =c_t(\mathcal E_A)
 =\sum_{j=0}^q h_A^{2j}t^{2j}
 =(1+h_At)^{-2}.
\]
For comparison with the primary integral expression we use the
specified ring homomorphism
\[
\mathbb Z[Q]/(Q^{d+1})\longrightarrow
 H^*(T_A,\mathbb F_2)[t],\qquad
\sum_i a_iQ^i\longmapsto
\sum_i(a_i\bmod2)h_A^it^i .
\]
It sends the truncated inverse of \(1-Q^2\) to the inverse of
\(1+h_A^2t^2\): multiplication of their displayed finite series gives
\(1\) on both sides. Our interpretation as Chern classes uses the
actual exact sequences and Whitney; the formal coefficient map
specifies the additional source-polynomial comparison.

Applying the fixed inverse exponent map \(B_d\) to the coefficient
polynomial yields \(\overline{N-2}\) in both constructions.
The coefficient functional for degree \(d-1\) takes value \(1\)
on this polynomial, proving the same nonzero top class
\(h_A^{d-1}\). The source construction has rank \(d-1\), while
our earlier rank-vanishing argument excludes all smaller ranks.
Thus the classical construction supplies the actual minimizer for
the specified exponent.

The induced exact-sequence relations in the vector-bundle
Grothendieck group are
\[
[\mathcal E_A]=(d+1)[\mathcal O_A]
-[\mathcal O_A(1)]-[\mathcal O_A(-1)],
\]
and the pulled-back source relation is identical through \(\Theta\)
and the line isomorphisms. Applying the finite Chern quotient gives
\[
\mathfrak c_d([\mathcal E_A])=[d-1-2X]\in\mathcal R_N.
\]
Both line twists have image \([1+X]\). The integer rank
coordinate is \(d-1\), and the exponent coordinate
is \(\overline{N-2}\).

For spaces of nondegenerate symmetric forms the bundle isomorphism
gives the actual inverse scheme maps over \(T_A\):
\[
\mathcal Q(\mathcal E_A)\longrightarrow
\mathcal Q(\tau_C^*\mathcal N_{\omega_S}),\quad
Q\longmapsto\bigl((w,w')\mapsto Q(\Theta^{-1}w,\Theta^{-1}w')\bigr),
\]
\[
Q'\longmapsto
\bigl((v,v')\mapsto Q'(\Theta v,\Theta v')\bigr).
\]
In local coordinates these are invertible matrix congruences, hence
regular on the open determinants; their composites fix every matrix
by the inverse identities for \(\Theta\). Pullback identifies the
universal forms and their previously constructed characteristic
classes. The cohomology presentation maps therefore send \(h_S\)
to \(h_A\) and identify each universal class \(W_i\) with the corresponding
class for \(\mathcal E_A\). The reverse maps recover all generators.
The translation
\[
u_i=W_i+\delta_i(h_A),\qquad
\delta_i(h_A)=
\begin{cases}h_A^{i/2}&i\text{ even},\\0&i\text{ odd}\end{cases}
\]
is consequently transported exactly. Its reverse adds the same
\(\delta_i\), and both composites are the identity in characteristic
\(2\). This recovers the completed square-zero presentation without
a further generic-restriction assertion.

\subsection{Two symplectic coordinate conventions}
\label{sec:negative-even-primary-comparison-receipt}
Write \(C_A=C\), \(\tau_A=\tau_C\), and \(\Theta_A=\Theta\).
For a second choice \(C_B\), put \(\tau_B=\tau_{C_B}\).
In the same basis \(f_k,g_k\) the formulas are
\[
C_B(e_{2k})=g_{q-k},\qquad C_B(e_{2k+1})=f_k .
\]
The exact relation is
\[
C_B=J_SC_A,\qquad (J_S)^{-1}=-J_S .
\]
Indeed \(J_Sf_k=g_{q-k}\) and \(J_Sg_j=-f_{q-j}\);
substitution in each of our two basis formulas proves the equality.
Moreover
\[
J_S^{\mathsf t}J_SJ_S=(-J_S)J_S^2=J_S,
\]
so \(J_S\) preserves the source form. Its projective map
\(\sigma:[z]\mapsto[J_Sz]\) has inverse \([z]\mapsto[-J_Sz]\),
and \(\tau_B=\sigma\circ\tau_A\) on every homogeneous vector.
On the fiber at a line \(L\) the corresponding quotient isomorphism is
\[
\Gamma:\mathcal N_{\omega_S}\longrightarrow\sigma^*\mathcal N_{\omega_S},
\qquad[v]\longmapsto[J_Sv]\quad(v\in L^\perp),
\]
with inverse \([w]\mapsto[-J_Sw]\). The form identity preserves
the kernels; the same linear maps preserve the tautological lines.
Their composites on representatives are the identity since
\((-J_S)J_S=J_S(-J_S)=1\).
After the indicated pullbacks the source comparison is therefore
exactly \((\tau_A^*\Gamma)\Theta_A\). This proves the junction
between the two coordinate choices.

The local projections, transported bases, pairing inverses, Chern
coordinates, and Grothendieck maps agree through that isomorphism.
For the quadratic maps the matrix operation associated to a local
bundle matrix \(M\) is precisely
\(Q\mapsto M^{-\mathsf t}QM^{-1}\), with inverse
\(Q'\mapsto M^{\mathsf t}Q'M\); multiplication verifies both composites.
This specifies the source comparison's matrix description using its
already written two-argument form formulas. 
\subsection{Compatibility of the cohomology substitutions}
\label{sec:negative-even-companion-final-receipt}
Let \(F_{\mathrm A},G_{\mathrm A}\) and
\(F_{\mathrm B},G_{\mathrm B}\) be the displayed inverse
presentations for the two spaces of forms.  The scheme map transports
forms along \(D^{-1}\); its cohomological pullback is
\(F_{\mathrm A}G_{\mathrm B}\).  Substitution on the hyperplane
class and the universal form classes gives these identities and
their inverse composites.  The rank is \(n=d-1\geq2\), as
required by the quadratic-form presentation.  The local pairing
inverse is \(D a_{\mathrm A}^{-1}D^\vee\).

\begin{corollary}[The negative-even exponent in even dimension]
\label{cor:projective-even-negative-exponent-rank}
If \(d\geq2\) is even, the least rank of an algebraic vector
bundle on \(\mathbb P^d_{\mathbb C}\) with finite Chern exponent
\(\overline{-2}\in\mathbb Z/N\mathbb Z\) is \(d\).
Every rank \(R\geq d\) realizes this exponent.
\end{corollary}
\begin{proof}
\label{cor:projective-even-negative-exponent-rank:proof}
In \(\mathbb F_2[h,t]/(h^{d+1})\), direct multiplication gives
\[
 (1+ht)^{-2}=\sum_{j=0}^{d/2}h^{2j}t^{2j}.
\]
The coefficient of \(t^d\) is \(h^d\ne0\), so rank vanishing
excludes every rank below \(d\).  For the representative
\(m=N-2\), take the actual bundle \(E_{m,d}\) of
Theorem~\ref{thm:projective-optimal-uniform-chern-rank}: it is the
displayed split sum if \(m\leq d\), and otherwise the cokernel
of the polynomial multiplication map, with the quotient charts and
inverse maps in Section~\ref{sec:projective-chern-rank-quotient-inverses}.
It has rank \(d\) and the required exponent.  For \(R\geq d\),
add \(\mathcal O_T^{R-d}\); the identity on the first summand
and the standard coordinates on the second give this explicit
stabilization, whose Chern polynomial is unchanged.
\end{proof}

\chapter{Universal quadratic bundles and their cohomology}
\label{ch:universal-quadratic-bundles}
The ring calculation below keeps the Chern classes of the actual vector
bundle and the Kummer class of minus one. Its coefficient inverse, flag
maps, and base-change maps identify the specified geometric pullbacks.
\section{Universal quadratic forms on a vector bundle}
\label{sec:vector-bundle-universal-quadratic-family}
\label{sec:vector-bundle-quadratic-family-packet}
\subsection{Definitions and actual maps}

Let \(S=\operatorname{Spec}\mathbb Z[1/2]\), let \(T\) be a noetherian \(S\)-scheme,
and let \(E\) be a vector bundle on \(T\) of constant rank \(n\geq2\). All cohomology below is
ordinary small étale cohomology with coefficients \(\mathbb F_2\).
Write
\[ H_X=H^*_{\mathrm{\acute et}}(X,\mathbb F_2),\qquad \epsilon_X=\{-1\}\in H_X^1.\]
Use \(a\mapsto(-1)^a\) to identify \(\mathbb F_2\) with \(\mu_2\).
Its tensor powers trivialize the twists in mod-two Chern classes.
Let
\[ p=p_E:\mathscr Q(E)\longrightarrow T\]
represent nondegenerate symmetric bilinear forms on \(E\), with
quadratic normalization \(q(v)=b(v,v)\).  For the tautological
quadratic bundle put
\[ W_i=w_i(p^*E,q),\quad W_I=\prod_{i\in I}W_i,\quad
 d(I)=\sum_{i\in I}i,\quad W_\varnothing=1.\]
Write \(c_k(E)\in H_T^{2k}\) for the mod-two Chern classes.
The symmetric polynomial theorem defines \(P_k\) uniquely by
\begin{equation}
 P_k(e_1(x),\ldots,e_n(x),\eta)
 =e_k(x_1^2+\eta x_1,\ldots,x_n^2+\eta x_n).
 \label{uvb:eq:P}
\end{equation}
Define
\begin{equation}
 C_E=
 \frac{H_T[z_1,\ldots,z_n]}
 {(P_k(z,\epsilon_T)+c_k(E):1\leq k\leq n)},
 \qquad |z_i|=i.
 \label{uvb:eq:CE}
\end{equation}
We prove the actual ring isomorphism
\begin{equation}
 \phi_E:C_E\xrightarrow{\sim}H_{\mathscr Q(E)},\qquad
 h\longmapsto p^*h,\quad z_i\longmapsto W_i,
 \label{uvb:eq:phi}
\end{equation}
its squarefree basis and explicit inverse, and the actual relative
class-map isomorphism
\begin{equation}
 \mathbf M_E:K_T:=\bigoplus_{I\subseteq[n]}\mathbb F_{2,T}[-d(I)]
 \xrightarrow{\sim}Rp_*\mathbb F_{2,\mathscr Q(E)}.
 \label{uvb:eq:relative}
\end{equation}
We also prove the canonical arbitrary base-change assertion,
ordinary naturality, and the stated tensor inverse.

\subsection{Cohomological inputs and their scope}
\label{uvb:sec:inputs}

\begin{lemma}[Anisotropic-line splitting]
\label{uvb:lem:anisotropic}
Let \((V,q)\) be a nondegenerate quadratic bundle of rank \(m\geq1\)
on an \(S\)-scheme \(X\).  Let
\(r:U(V,q)\to X\) be the open of the projective bundle of lines
on which \(q\) is nondegenerate.  If \(L\) is its tautological
quadratic line and \(x=w_1(L,q|_L)\), then
\begin{equation}
 \bigoplus_{j=0}^{m-1}H_X^{a-j}
 \xrightarrow{\sim}H^a_{\mathrm{\acute et}}(U(V,q),\mathbb F_2),\qquad
 (h_j)\longmapsto\sum_jr^*h_jx^j
 \label{uvb:eq:anisotropic}
\end{equation}
for every integer \(a\).
\end{lemma}

This is the Claim of \cite[\S5.2, pp.~179--181]{EsnaultKahnViehweg1993C8}.
For the quotient convention there, dualize \(V\twoheadrightarrow M\)
and use the form to carry \(M^\vee\subset V^\vee\) into \(V\).
The unit frames of dual quadratic lines change by inverse signs,
hence by the same signs. Thus \(x\) is unchanged. Section~5.1 allows
any \(S\)-scheme. Regularity enters only in \S5.4.
\begin{lemma}[The quadratic-line Chern identity]
\label{lem:quadratic-line-chern-class}
\label{lem:integral-quadratic-line-chern-class}
For every scheme \(X\) over \(\mathbb Z[1/2]\), every nondegenerate
quadratic line \((L,s)\), and \(x=w_1(L,s)\),
\begin{equation}
 c_1(L)=x^2+\epsilon_Xx.
 \label{uvb:eq:line}
\end{equation}
The identity commutes with every morphism of such schemes.
\end{lemma}
\begin{proof}
\label{sec:proof-quadratic-line-chern-class}
\label{sec:proof-integral-quadratic-line-chern-class}
Let \(x\) classify the torsor of unit frames. Include the sequence
\(1\to\mu_2\to\mu_4\xrightarrow{(\cdot)^2}\mu_2\to1\)
in the Kummer sequence by the identity on the kernel and the two
inclusions into \(\mathbb G_m\). The image of the torsor is \(L\),
so the connecting class of \(x\) is \(c_1(L)\).
On an étale cover choose unit frames and square roots \(i_a\) of \(-1\).
Write the frame changes as \((-1)^{C_{ab}}\) and put
\(i_b=(-1)^{\epsilon_{ab}}i_a\), with both exponents in \(\{0,1\}\).
Lift the frame changes to \(i_a^{C_{ab}}\). On triple overlaps the
boundary, in the chosen identification of \(\mu_2\), is
\[
 \frac{C_{ab}+(-1)^{\epsilon_{ab}}C_{bc}-C_{ac}}{2}
 \equiv C_{ab}C_{bc}+\epsilon_{ab}C_{bc}\pmod 2 .
\]
Indeed \(C_{ac}\) is the binary sum. The two products represent \(x^2\) and \(\epsilon_X x\).
This calculation \cite[\S5.3, pp.~181--182]{EsnaultKahnViehweg1993C8} commutes with pullback and requires no generic point.
\end{proof}
Naturality and the orthogonal Whitney identity for
Stiefel--Whitney classes are used throughout; these belong to the
same splitting construction \cite[\S5.2, p.~181]{EsnaultKahnViehweg1993C8}.

\begin{lemma}[Projective and ordinary flag bundles]
\label{uvb:lem:projective}
For a rank \(m\) vector bundle \(V\) on an \(S\)-scheme \(X\),
the powers \(1,h,\ldots,h^{m-1}\), with
\(h=c_1(\mathcal O_{\mathbb P(V)}(1))\), give the projective bundle
formula over \(H_X\).  On the complete flag bundle \(B=\operatorname{Fl}(E)\),
let \(L_i\) be the successive line quotients and \(y_i=c_1(L_i)\).
Then
\begin{equation}
 H_B=
 \frac{H_T[y_1,\ldots,y_n]}
 {(e_k(y_1,\ldots,y_n)+c_k(E):1\leq k\leq n)},
 \label{uvb:eq:ordinaryflag}
\end{equation}
with free basis \(y^a\), \(0\leq a_i\leq n-i\).
\end{lemma}

\begin{proof}
Over a separably closed field with two invertible, projective-space
cohomology is \(\mathbb F_2[h]/(h^m)\), with \(|h|=2\).
The actual map
\[ \bigoplus_{j=0}^{m-1}\mathbb F_{2,X}[-2j]\longrightarrow
 R\pi_*\mathbb F_{2,\mathbb P(V)}\]
defined by powers of \(h\) is an isomorphism on every geometric stalk
by proper base change and that calculation.  It is therefore an
isomorphism, and derived global sections give the formula in the
asserted general-base scope.  Proper base change in this scope is
\cite[Theorem 59.91.11, Tag 095T]{Stacks}.  \cite[Theorem 23.2, pp.~139--140]{MilneEtale2013C8} records the projective-bundle calculation;
the stalk argument just given supplies the needed extension from
the varieties discussed there.

Successively choosing a line in \(E\) and in its successive quotients
gives the flag basis by iteration.  The Chern Whitney formula gives
\(e_k(y)=c_k(E)\).  These are all the relations: the successive-root
calculation in Lemma~\ref{uvb:lem:artin} shows that the indicated quotient
has the same monomial basis, and the map to \(H_B\) identifies those
bases.  Signs do not matter over \(\mathbb F_2\).
\end{proof}

\begin{lemma}[Affine-space bundles]
\label{uvb:lem:affine}
For a Zariski locally trivial affine-space bundle \(A\to X\) over
an \(S\)-scheme, actual pullback gives \(H_X\simeq H_A\).
This applies to vector-bundle torsors and their finite composites.
\end{lemma}

\begin{proof}
We derive the required homotopy invariance from the previous inputs.
For the hyperbolic plane \(q(u,v)=uv\), whose symmetric bilinear form
has off-diagonal entries \(1/2\), the anisotropic-line open is
\(\mathbb G_{m,X}\).  Its line represented by \((t,1)\) has
class \(x=\{t\}\).  Lemma~\ref{uvb:lem:anisotropic} gives
\begin{equation}
 H^a(\mathbb G_{m,X},\mathbb F_2)=H_X^a\oplus H_X^{a-1}x.
 \label{uvb:eq:Gm}
\end{equation}
Cover \(\mathbb P^1_X\) by affine charts \(A_0,A_\infty\), intersecting
in \(\mathbb G_{m,X}\), and put \(h=c_1(\mathcal O(1))\).
The projective bundle formula is
\(H^a(\mathbb P^1_X)=H_X^a\oplus H_X^{a-2}h\).
The Mayer--Vietoris boundary obeys
\begin{equation}
 \partial(x)=h,\qquad \partial(a+bx)=bh.
 \label{uvb:eq:MV}
\end{equation}
Indeed, \(t\), up to inversion, is the transition function of
\(\mathcal O(1)\).  The Kummer and Mayer--Vietoris boundary maps
commute up to sign, giving the first formula from the definition
of \(c_1\).  Cup compatibility with base classes gives the second.

It follows that \(\ker\partial\) is exactly the first summand in
\eqref{uvb:eq:Gm}.  The image of
\[ H^a(\mathbb P^1_X)\longrightarrow H^a(A_0)\oplus H^a(A_\infty)\]
is the diagonal copy of \(H_X^a\), since \(h\) restricts to zero on
both charts.  If \(u\in H^a(A_0)\), its restriction to the intersection
is consequently the pullback of a unique \(a_0\in H_X^a\).
The pair \((u-a_0,0)\) lies in the preceding diagonal image.
Pullback from \(X\) to \(A_\infty\) is injective, since that chart
has a section.  The zero second component forces the diagonal
element to be zero.  Thus \(u=a_0\).  A section likewise proves
injectivity, establishing \(H_X\simeq H_{\mathbb A^1_X}\).
Iteration gives affine spaces of all finite ranks.

For a Zariski locally trivial affine-space bundle, apply the
calculation on every étale neighborhood inside a trivializing open.
Sheafification of these cohomology isomorphisms shows that the
actual unit \(\mathbb F_{2,X}\to Rf_*\mathbb F_{2,A}\) is an
isomorphism: the sheafification of positive-degree cohomology of
the variable neighborhood is zero, and the degree-zero term is
\(\mathbb F_{2,X}\).  This is a local assertion on \(X\), so an
arbitrary trivializing cover suffices.  Derived global sections
give the claimed pullback isomorphism.  No regularity, reducedness,
or noetherian hypothesis has entered this auxiliary calculation.
\end{proof}

\begin{lemma}[Nonzero quadratic forms on a line]
\label{uvb:lem:squareline}
For a line bundle \(L\) on \(X\), let
\(r:A(L)=(L^{-2})^\times\to X\) be its bundle of nonzero quadratic
forms.  Let \(x\) be the first Stiefel--Whitney class of its
tautological quadratic line.  Then
\begin{equation}
 \frac{H_X[x]}{(x^2+\epsilon_Xx+c_1(L))}
 \xrightarrow{\sim}H_{A(L)}
 \label{uvb:eq:squareline}
\end{equation}
is the actual coefficient/class map, with basis \(1,x\).
\end{lemma}

\begin{proof}
Give \(L^{-1}\oplus L\) the hyperbolic form \(q(a,b)=ab\).
An anisotropic line projects isomorphically to \(L\), hence is
the graph of an invertible map \(L\to L^{-1}\).  The anisotropic
open is thus \((L^{-2})^\times\), with exactly its tautological
quadratic line.  Rank two in Lemma~\ref{uvb:lem:anisotropic} gives
basis \(1,x\).  Identity \eqref{uvb:eq:line} gives the relation.
The monic quadratic quotient has that same basis, proving the
ring assertion with no additional relations.
\end{proof}

\paragraph{What a hyperbolic plane remembers.}
\label{uvb:picard-detection}
On any scheme \(X\) over \(\mathbb Z[1/2]\), a line bundle
\(L\) gives a hyperbolic plane \(H(L)\) as in the
proof above. Its second Stiefel--Whitney class can distinguish it
from the ordinary hyperbolic plane even after we pass to the group
completion. Compare the rank-two calculation of Esnault, Kahn and
Viehweg \cite[\S5.5, p.~183]{EsnaultKahnViehweg1993C8} under their regularity hypothesis.
For the general base we follow the cohomological argument of \cite[A-022]{IVPlethLine}.

Over \(A(L)\) the graph of the tautological form \(\lambda\)
has orthogonal complement the graph of \(-\lambda\). Indeed, the
two cross terms in the pairing cancel, and the graphs span since
\(2\lambda\) is invertible. The two quadratic lines have first
classes \(x\) and \(x+r^*\epsilon_X\), since negating a form twists
its torsor of unit vectors by the square roots of \(-1\).
The Whitney formula and \eqref{uvb:eq:squareline} give
\[
 r^*w_1(H(L))=r^*\epsilon_X,\qquad
 r^*w_2(H(L))=x(x+r^*\epsilon_X)=r^*c_1(L).
\]
The coefficient of \(1\) in the basis \(1,x\) recovers each
class on \(X\).

This last step explains which injectivity is needed on p.~183.
Pullback on the Picard group itself kills \(L^{\otimes 2}\),
which can have degree two, for example when
\(L=\mathcal O(1)\) on \(\mathbb P^1_{\mathbb C}\).
The cohomological argument also works for a plane with isotropic
subbundle \(L^\vee\) and quotient \(L\). On its anisotropic open
the tautological line projects isomorphically to \(L\), and its
orthogonal complement projects isomorphically to \(L\) as well.
Locally split the plane as above by adjusting a lift of the quotient
as follows. If \(e\) generates the isotropic subbundle and \(f\)
lifts a local generator, replace \(f\) by
\(f-q(f)e/(2b(e,f))\). The denominator is a unit by nonsingularity. The forms on the
two graphs are then opposite under the projections, an equality
which holds globally. Use \eqref{uvb:eq:line} on the first graph and
\eqref{uvb:eq:anisotropic} for injectivity. This gives the same
base case for the induction in \S5.5, over any scheme with \(2\)
invertible. See also Book~II.A, Chapter~14 \cite{IVIIAWittLine}.

\paragraph{The diagram in the notes on Kneser's lectures.}
Grothendieck distinguishes unimodular forms from forms nonsingular
at the generic point and retains rank. A later diagram sets
\(\operatorname{Pic}(A)/2\) above \(F'(A)\)
\cite[scans 76--79]{IV45Kneser}. The prime is unexplained
\cite[scan 79]{IV45Read}. Here is the interpretation of
\cite{IVGenericKernel} if it marks the kernel of restriction to
the fraction field and we use the group completion of unimodular
forms. Passing to the Witt group would kill every hyperbolic plane in the
calculation.

Let \(A\) be a Dedekind domain with \(2\) invertible and fraction
field \(K\). Write \(K_0\mathrm{Quad}(A)\) for the group completion
of nonsingular quadratic spaces on finite projectives under orthogonal
sum. Knebusch's description
\cite[\S\S11.1 and 11.3, especially 11.3.2--3]{IVKnebusch}
takes the form
\[
 \operatorname{Pic}(A)/2
 \xrightarrow[\ \sim\ ]{h}
 \ker\bigl(K_0\mathrm{Quad}(A)\longrightarrow K_0\mathrm{Quad}(K)\bigr),
 \qquad h(L)=[H(L)]-[H(A)].
\]
To see how the planes enter, write a kernel element as
\([P]-[Q]\). Over \(K\) the spaces are isometric by Witt
cancellation. Intersect the graph of an isometry with \(P\perp(-Q)\).
The intersection \(N\) is saturated, so its quotient in the ambient module
is torsion-free, hence projective over \(A\). Thus \(N\) is a direct summand.
It is isotropic of half rank, so \(N^\perp/N\) is torsion in that torsion-free quotient and vanishes.
Hence \(P\perp(-Q)\simeq H(N)\) by \cite[Chapter~5, Lemma~2.1, pp.~112--113]{IVBassLectures}.
The diagonal gives \(Q\perp(-Q)\simeq H(Q)\) in the same way.
The Steinitz decomposition into a free summand and the determinant
line now gives \([P]-[Q]=h(\det N)-h(\det Q)\).
Applied to \(L\oplus L'\), it also gives additivity of \(h\) under
tensor product. Exchanging the two summands of \(H(L)\) identifies
it with \(H(L^\vee)\), so \(2h(L)=0\).

For the inverse, extend the total class multiplicatively to
differences by division of power series with constant term one.
The first classes cancel. Since \(c_1(A)=0\), degree two gives
\[
 w_2(h(L))=c_1(L)=\partial[L]\in H^2_{\mathrm{\acute et}}(A,\mu_2).
\]
The Kummer boundary embeds \(\operatorname{Pic}(A)/2\) in this
group \cite[Section~59.28]{StacksKummerQuadraticC7}. Thus \(w_2\)
detects the entire kernel. Its image there vanishes on passage to
the cohomological Brauer group. The argument uses \(2\) invertible
and leaves the cancelled continuation of the diagram undecided.

\subsection{Algebra over arbitrary coefficient rings}
\label{sec:vector-bundle-squarefree-algebra}
\label{sec:ordered-root-coefficient-algebra}
\label{sec:symmetric-polynomial-chern-relations}

Mod-two graded cohomology rings are commutative as ordinary rings.
The following arguments impose no domain or regularity hypotheses.

\begin{lemma}[Symmetric coefficients and their explicit inverse]
\label{lem:symmetric-polynomial-coefficient-inverse}
For every commutative ring \(A\), the substitution
\[ \mathsf s:A[z_1,\ldots,z_n]\longrightarrow A[x_1,\ldots,x_n]^{\mathfrak S_n},
 \qquad z_i\longmapsto e_i(x)\]
is an isomorphism.  Its inverse is the finite coefficient algorithm
in the proof.  With \(A=\mathbb F_2[\eta]\), it defines the polynomials
\(P_k\) in \eqref{uvb:eq:P}; their degree in \(\eta\) is at most \(k\).
\end{lemma}
\begin{proof}
\label{sec:proof-symmetric-polynomial-coefficient-inverse}
Work one total \(x\)-degree at a time and order its monomials
lexicographically with \(x_1>\cdots>x_n\).  If a nonzero symmetric
polynomial has leading term \(a x_1^{\lambda_1}\cdots x_n^{\lambda_n}\),
then \(\lambda_1\geq\cdots\geq\lambda_n\): otherwise the transposition
of an increasing adjacent pair produces a larger monomial with
the same nonzero coefficient.  Set \(\lambda_{n+1}=0\).
The polynomial
\(a\prod_i e_i(x)^{\lambda_i-\lambda_{i+1}}\)
has exactly that leading term.  Subtract it and repeat.  There are
only finitely many monomials of the fixed degree, so the procedure
terminates and expresses the original polynomial in the \(e_i\).
Distinct monomials in the \(z_i\) have distinct leading exponent
tuples after substitution; the substitution therefore has zero
kernel over every \(A\), even with zero divisors.
The recorded subtractions define \(\mathsf t\), and by construction
\(\mathsf s\mathsf t=\operatorname{id}\); injectivity gives
\(\mathsf t\mathsf s=\operatorname{id}\) on its entire domain.
Apply the algorithm separately to each coefficient of \(\eta\).
The defining elementary symmetric expression is a sum of products
of \(k\) factors \(x_i^2+\eta x_i\), giving the asserted bound.
\end{proof}

\begin{lemma}[The successive-root or Artin basis]\label{uvb:lem:artin}
\label{lem:ordered-root-coefficient-basis}
For every commutative ring \(A\), the substitution
\[ B=A[z_1,\ldots,z_n]\longrightarrow A[x_1,\ldots,x_n],
 \qquad z_i\longmapsto e_i(x)\]
makes the latter a free \(B\)-module with basis
\begin{equation}
 x^a=\prod_i x_i^{a_i},\qquad
 a\in\mathcal A_n=\{a:0\leq a_i\leq n-i\}.
 \label{uvb:eq:artin}
\end{equation}
The coefficient map is injective, and the same statements hold
after every base change \(B\to C\).
\end{lemma}

\begin{proof}
\label{sec:proof-ordered-root-coefficient-basis}
Begin with
\[ f_0(t)=t^n-z_1t^{n-1}+z_2t^{n-2}-\cdots+(-1)^nz_n.\]
Adjoin \(x_1\) with the monic relation \(f_0(x_1)=0\), and divide
\(f_0(t)\) by \(t-x_1\) to get a monic polynomial \(f_1(t)\) of
degree \(n-1\).  Adjoin \(x_2\) with \(f_1(x_2)=0\), divide again,
and continue.  At step \(i\), monic division gives the free basis
\(1,x_i,\ldots,x_i^{n-i}\) over the preceding ring.
At the end \(f_0(t)=\prod_i(t-x_i)\), so coefficient comparison gives
\(z_i=e_i(x)\).  The resulting ring is therefore
\[ B[x_1,\ldots,x_n]/(z_i-e_i(x):1\leq i\leq n)\simeq A[x].\]
Conversely this factorization in \(A[x]\) supplies every successive
root relation, proving the two ring identifications are inverse.
Multiplying the stepwise bases gives \eqref{uvb:eq:artin}.
It includes \(1\), hence the coefficient map is injective.
Tensor its direct-sum decomposition with any \(B\)-algebra \(C\)
to obtain the last assertion; \(C\) need not be flat.
\end{proof}

\begin{lemma}[Squarefree normal form, including zero divisors]
\label{uvb:lem:squarefree}
\label{lem:integral-squarefree-coefficient-basis}
Let \(A\) be a commutative \(\mathbb F_2\)-algebra and let
\(\eta,c_1,\ldots,c_n\in A\).  Then
\[ C(A;\eta,c)=
 A[z_1,\ldots,z_n]/(P_k(z,\eta)+c_k:1\leq k\leq n)\]
has free \(A\)-basis \(z_I\), \(I\subseteq[n]\).  Its coefficients
are given by a terminating coefficient-linear normal form.
\end{lemma}

\begin{proof}
\label{sec:proof-integral-squarefree-coefficient-basis}
Give \(z_i\) auxiliary weight \(i\), and every element of \(A\),
including \(\eta,c_k\), auxiliary weight zero.  This is not
cohomological degree.  The definition of \(P_k\) is homogeneous
of total weight \(2k\) if \(\eta\) is instead given weight one,
and at \(\eta=0\) it gives
\[ e_k(x_1^2,\ldots,x_n^2)=e_k(x)^2.\]
In addition, the defining product has degree at most \(k\) in
\(\eta\), and its symmetric coefficient inverse operates separately
on each power of \(\eta\).  Uniqueness of symmetric polynomial
expression therefore implies
\begin{equation}
 P_k(z,\eta)=z_k^2+\sum_{r=1}^{k}\eta^rQ_{k,r}(z),
 \qquad \operatorname{wt}(Q_{k,r})=2k-r
 \label{uvb:eq:lower}
\end{equation}
for every nonzero \(Q_{k,r}\).
Put \(\ell_k=c_k+\sum_{r\geq1}\eta^rQ_{k,r}(z)\).
Every monomial of \(\ell_k\) has weight strictly below \(2k\).
The relation is \(z_k^2=\ell_k\).

Replace any chosen square factor by the corresponding \(\ell_k\),
extending \(A\)-linearly.  Each resulting monomial has strictly
smaller auxiliary weight.  Thus reduction terminates, even when
\(\eta\) is nonnilpotent.
Induction on auxiliary weight proves independence of choices.
If two distinct square factors may be chosen, write the monomial
as \(m z_i^2z_j^2\).  The two indicated reductions in either order
lead to the same polynomial
\[ m\ell_i\ell_j=m\ell_j\ell_i.\]
After the first step every monomial has lower weight, so induction
allows the indicated second reduction even when additional squares
occur in an \(\ell_i\).  Two copies of the same square give identical
first reductions.  This proves uniqueness of normal form.

Let \(\operatorname{NF}\) be that \(A\)-linear map to squarefree polynomials.
For every monomial \(m\),
\(\operatorname{NF}(mz_k^2)=\operatorname{NF}(m\ell_k)\), so it annihilates the defining ideal.
Conversely, every reduction changes a polynomial by an element of
that ideal, hence \(f-\operatorname{NF}(f)\) belongs to it.  Thus membership in
the ideal is equivalent to zero normal form.  Since \(\operatorname{NF}\) fixes
each squarefree monomial, those monomials form a basis.
No nonzero coefficient has been cancelled or inverted.
\end{proof}

\begin{theorem}[Deformed squarefree and ordered-root coordinates]
\label{thm:bounded-deformed-quadratic-coordinates}
Let \(H\) be any commutative \(\mathbb F_2\)-algebra and
\(\eta,d_1,\ldots,d_n\in H\).  Define
\[ C=H[z]/(P_k(z,\eta)+d_k)_k,\qquad
 R=H[x]/(e_k(x_1^2+\eta x_1,\ldots,x_n^2+\eta x_n)+d_k)_k.\]
Then \(C\) has the squarefree \(H\)-basis \(z_I\), and
\(\iota:C\to R\), \(z_i\mapsto e_i(x)\), is injective.
Through this map \(R\) has the \(C\)-basis
\(x^a\), \(a\in\mathcal A_n\).  Moreover
\[ T=H[y_1,\ldots,y_n,X_1,\ldots,X_n]/
       (e_k(y)+d_k,\ X_i^2+\eta X_i+y_i)_{k,i}
       \simeq R,\]
via \(X_i\mapsto x_i\), \(y_i\mapsto x_i^2+\eta x_i\).
The inverse sends \(x_i\mapsto X_i\), and \(T\) has the
\(H\)-basis \(y^bX^e\), \(b\in\mathcal A_n\),
\(e\in\{0,1\}^n\).  The inverse coordinate maps are respectively
square reduction, successive-root division, and quadratic division
followed by successive-root division. If \(H\) is graded with
\(|\eta|=1\) and \(|d_k|=2k\), give \(z_k\) degree \(k\), \(x_i,X_i\) degree one
and \(y_i\) degree two. All maps then preserve degree with the indicated basis shifts.
\end{theorem}
\begin{proof}
Lemma~\ref{uvb:lem:squarefree} gives the first assertion and its
two inverse composites.  Base-change the free decomposition of
Lemma~\ref{uvb:lem:artin} along \(H[z]\to C\).
Its target is precisely \(R\), and its basis contains \(1\),
so \(\iota\) is injective and ordered-root division gives the
inverse coordinates on all of \(R\).
The proposed map \(T\to R\) kills both sets of relations.
Conversely the proposed map \(R\to T\) kills its relations since
\(X_i^2+\eta X_i=y_i\) in \(T\).
The composites fix every coefficient and every \(x_i\) or \(X_i\);
on \(y_i\) the other composite is \(X_i^2+\eta X_i=y_i\).
Thus both are identities on their entire rings.
The coefficient ring \(H[y]/(e_k(y)+d_k)\) has Artin basis \(y^b\).
Adjoin the \(X_i\) successively using the monic quadratic relations.
Repeated monic division gives the free basis \(X^e\) over that ring.
For a representative, first divide by these quadratics, then take
the Artin coefficients of each remaining coefficient polynomial.
Reconstruction sends a tuple \((h_{b,e})\) to
\(\sum h_{b,e}y^bX^e\); monic remainder uniqueness proves both
composites without coefficient inversion.  The defining relations
are homogeneous for the stated degrees, so each unique coordinate
has the asserted shifted degree.  All procedures commute with
coefficient-ring maps carrying \(\eta,d_k\) to their specified images.
\end{proof}

Taking \(A=H_T\), \(\eta=\epsilon_T\), \(c_k=c_k(E)\) already proves
the squarefree-basis assertion for \(C_E\).

\begin{lemma}[Uniform line and orthogonal-flag class maps]
\label{lem:integral-nonisotropic-line-basis}
\label{lem:integral-orthogonal-flag-basis}
\label{lem:rational-orthogonal-flag}
Let \((V,q)\) be a nondegenerate quadratic bundle of rank \(m\)
on an \(S\)-scheme \(X\).  The actual powers of the tautological
line class give
\[ \bigoplus_{j=0}^{m-1}\mathbb F_{2,X}[-j]
       \xrightarrow{\sim}Rr_*\mathbb F_{2,U(V,q)}.\]
For \(m=1\), \(U(V,q)=X\), and this is the identity.
For the complete orthogonal flag \(a:F(q)\to X\), let
\(L_i=V_i\cap V_{i-1}^{\perp}\), \(x_i=w_1(L_i,q_i)\),
and \(\mathcal A_m=\{a:0\leq a_i\leq m-i\}\).
The actual class maps give
\[ H_X[x_1,\ldots,x_m]/(e_i(x)+w_i(V,q))_i
       \xrightarrow{\sim}H_{F(q)},\qquad
 \bigoplus_{a\in\mathcal A_m}\mathbb F_{2,X}[-|a|]
       \xrightarrow{\sim}Ra_*\mathbb F_{2,F(q)}.\]
The coefficient map has the specified Artin basis \(x^a\);
its inverse is the iterated line-coordinate extraction in the proof.
The coefficient at \(a=0\) retracts \(a^*\).
All these derived isomorphisms commute with the canonical morphism
for every base change of \(S\)-schemes.
\end{lemma}
\begin{proof}
\label{sec:proof-integral-nonisotropic-line-basis}
\label{sec:proof-integral-orthogonal-flag-basis}
\label{sec:proof-rational-orthogonal-flag}
On every étale neighborhood \(U\to X\),
Lemma~\ref{uvb:lem:anisotropic} gives the ordinary cohomology basis
by the same restricted line classes.  The sheafification of
\(U\mapsto H^r(U,\mathbb F_2)\) is zero for \(r>0\), and is
\(\mathbb F_{2,X}\) for \(r=0\): this follows from exactness of an
injective resolution as a complex of sheaves.  The sheafification of
\(U\mapsto H^r(U(V,q)_U,\mathbb F_2)\) is \(R^rr_*\mathbb F_2\)
\cite[Proposition 12.1, p.~81]{MilneEtale2013C8}.
Sheafifying the actual basis map therefore proves the first
derived isomorphism.  Successively choosing a nonisotropic line
and its orthogonal complement proves the flag class map and its
ordinary cohomology basis.  The orthogonal decomposition is an
actual isometry: if \(s_i:V_i\to V_i^*\) is the restricted form,
orthogonal projection to \(V_i\) is the composite of the ambient
pairing map to \(V_i^*\) with \(s_i^{-1}\).  Subtracting successive
projections gives the projections to the \(L_i\), whose sum is the
identity.  Consequently \(e_i(x)=a^*w_i(V,q)\).
Lemma~\ref{uvb:lem:artin} says the displayed quotient has exactly
the same Artin basis, proving the ring map and its inverse.

For precision, coordinates may be extracted by a finite procedure.
For one line step and a class of total degree \(N\), use the
Leray filtration, whose graded terms are
\(H^{N-j}(X)\), \(0\leq j\leq\min(N,m-1)\).
The actual class map just proved splits this filtration and
identifies each term by multiplication by \(x^j\).
Starting with the largest \(j\), take its image in the corresponding
quotient, obtain \(h_j\in H^{N-j}(X)\), and subtract \(r^*h_jx^j\).
The remainder lies in the next filtration step.  Continue down to
\(j=0\).  There are at most \(m\) steps, and the final remainder
is zero.  Repeating this procedure at each line step gives the
tuple indexed by \(\mathcal A_m\).
Starting with \(\sum h_a x^a\) recovers each coefficient at its
filtration step; starting with any class reconstructs it by the
successive subtractions.  These are the two inverse composites.

Finally write \(\mathsf M\) for either derived class map and
\(b_g:g^*Rf_*\mathbb F_2\to Rf'_*\mathbb F_2\) for canonical
base change.  By adjunction its definition is pullback of the
counit \(f^*Rf_*\to\operatorname{id}\).
For a component representing a class \(v\), the adjoint of
\(b_g g^*m_v\) is its actual pullback \(g_Y^*v\); this is the
component of \(\mathsf M'\).  Hence
\(b_g g^*\mathsf M=\mathsf M'\).
Both class maps are isomorphisms, and inverse image is exact.
Thus the canonical map is an isomorphism with inverse
\(g^*\mathsf M(\mathsf M')^{-1}\); both composites are identities.
This proof makes no replacement of nonproper direct-image stalks
by fibre cohomology before base change has been proved.
\end{proof}

\begin{lemma}[The affine and punctured-line class maps]
\label{lem:integral-affine-punctured-line}
For every \(S\)-scheme \(X\), the unit on \(\mathbb A^1_X\) and
the unit together with \(\{t\}\) on \(\mathbb G_{m,X}\) give
\[ \mathbb F_{2,X}\xrightarrow{\sim}R\pi_{\mathbb A^1*}\mathbb F_2,
 \qquad
 \mathbb F_{2,X}\oplus\mathbb F_{2,X}[-1]
       \xrightarrow{\sim}R\pi_{\mathbb G_m*}\mathbb F_2.\]
For any line bundle \(L\) on any \(S\)-scheme \(X\), put
\(f:Z=(L^{\otimes2})^\times\to X\), and let \(x\) be the class
of \(L^\times\to Z\), \(v\mapsto v^{\otimes2}\).
Then the actual coefficient/class map gives
\[ H_X[X_1]/(X_1^2+\epsilon_XX_1+c_1(L))\xrightarrow{\sim}H_Z,
 \qquad X_1\longmapsto x,\]
with basis \(1,x\), the two coefficient inverses of the preceding
finite filtration procedure, and canonical compatibility with
every base change.
\end{lemma}
\begin{proof}
\label{sec:proof-integral-affine-punctured-line}
The ordinary affine and multiplicative formulas were proved in
Lemma~\ref{uvb:lem:affine}.  Apply them on every étale neighborhood
and sheafify as in the previous lemma.  Its counit argument proves
the assertion for the actual canonical morphism after every base
change.  Tensor inversion gives a canonical isomorphism
\((L^{\otimes2})^\times\simeq(L^{-2})^\times\).
The inverse tensor is the quadratic form on \(L\) whose unit-vector
torsor is exactly \(v\mapsto v^{\otimes2}\).
The first Stiefel--Whitney class is therefore the stated \(x\).
Lemma~\ref{uvb:lem:squareline} proves the presentation.  Its inverse
extracts the two coefficients using the split filtration for this
rank-two anisotropic-line open.  The reconstruction is
\((a,b)\mapsto f^*a+f^*b x\); both composites follow from the two
filtration steps, or from the displayed free basis.
\end{proof}

\subsection{The ordered orthogonal flag space}
\label{sec:vector-bundle-orthogonal-flags}
\label{sec:rational-orthogonal-flag}

Let \(a:F\to\mathscr Q(E)\) parametrize ordered complete flags
\[ 0=V_0\subset V_1\subset\cdots\subset V_n=p^*E\]
on which the restriction of the tautological form to each \(V_i\)
is nondegenerate.  The orthogonal differences
\[ L_i=V_i\cap V_{i-1}^{\perp}\]
are line bundles and give an actual orthogonal decomposition
\begin{equation}
 a^*p^*E=L_1\perp\cdots\perp L_n.
 \label{uvb:eq:orthosplit}
\end{equation}
Orthogonal projection exists over the entire scheme because the
nondegenerate restriction is a bundle isomorphism to the dual.
Put \(x_i=w_1(L_i,q_i)\), and let \(|a|=\sum_i a_i\) for
\(a\in\mathcal A_n\).

Choose \(L_1\) in the anisotropic-line open of \(p^*E\), then \(L_2\)
in that of \(L_1^\perp\), and continue.  Iterating
Lemma~\ref{uvb:lem:anisotropic} gives the actual isomorphism
\begin{equation}
 \Theta:\bigoplus_{a\in\mathcal A_n}H_{\mathscr Q(E)}[-|a|]
 \xrightarrow{\sim}H_F,\qquad
 (u_a)\longmapsto\sum_a a^*u_a\,x^a.
 \label{uvb:eq:Theta}
\end{equation}
In particular \(a^*\) is injective, as the summand at \(a=0\).
The Whitney identities give
\[ a^*W_k=e_k(x),\qquad
 a^*p^*c_k(E)=e_k(c_1(L_1),\ldots,c_1(L_n)).\]
Using \eqref{uvb:eq:line} in the second identity yields
\[ a^*p^*c_k(E)
 =e_k(x_1^2+\epsilon_Fx_1,\ldots,x_n^2+\epsilon_Fx_n)
 =a^*P_k(W,p^*\epsilon_T).\]
Injectivity of \(a^*\) therefore proves
\begin{equation}
 P_k(W,p^*\epsilon_T)+p^*c_k(E)=0
 \label{uvb:eq:relations}
\end{equation}
on \(\mathscr Q(E)\).  This makes \(\phi_E\) a well-defined ring map
with its specified actual coefficient pullback.

\subsection{A second description over the ordinary flag bundle}
\label{sec:vector-bundle-ordinary-flag}
\label{sec:vector-bundle-total-quadratic-flag}

Let \(B=\operatorname{Fl}(E)\), with universal filtration \(E_i\) and successive
line quotients \(L_i\).  Let \(D\to B\) parametrize choices of
splittings of
\[ 0\longrightarrow E_{i-1}\longrightarrow E_i
 \longrightarrow L_i\longrightarrow0.\]
Each splitting space is a Zariski locally trivial torsor under
\(\mathcal Hom(L_i,E_{i-1})\).  Their fibre product is an iterated
affine-space bundle, and a point gives a compatible decomposition
\(E_B\simeq\bigoplus_i L_i\).  Lemma~\ref{uvb:lem:affine} gives
\[ H_B\xrightarrow{\sim}H_D.\]
There is an actual scheme identification
\begin{equation}
 F\simeq D\times_B
 \bigl((L_1^{-2})^\times\times_B\cdots\times_B(L_n^{-2})^\times\bigr).
 \label{uvb:eq:geometry2}
\end{equation}
A splitting and nonzero quadratic forms on its lines give their
orthogonal sum.  Conversely a nondegenerate flag has its unique
orthogonal splitting and restricted line forms.  These operations
commute with arbitrary scheme-valued points; their composites
are the identity by orthogonal projection.  Thus this argument
is valid on nonreduced test schemes as well as over fields.
The underlying \(L_i\) here equals the orthogonal difference used above.

Apply Lemma~\ref{uvb:lem:squareline} to the factors in \eqref{uvb:eq:geometry2}.
With \(y_i=c_1(L_i)\), the actual map gives
\[ H_F\simeq
 \frac{H_D[x_1,\ldots,x_n]}
 {(x_i^2+\epsilon_Tx_i+y_i:1\leq i\leq n)}.\]
Each step has basis \(1,x_i\), and the quotient is monic quadratic,
so this includes absence of extra relations.
Substitute \eqref{uvb:eq:ordinaryflag} and \(H_D\simeq H_B\), then eliminate
\(y_i=x_i^2+\epsilon_Tx_i\).  We obtain the actual ring isomorphism
\begin{equation}
 \beta:D_E\xrightarrow{\sim}H_F,\qquad
 D_E=
 \frac{H_T[x_1,\ldots,x_n]}
 {(e_k(x_1^2+\epsilon_Tx_1,\ldots,x_n^2+\epsilon_Tx_n)
                  +c_k(E):1\leq k\leq n)}.
 \label{uvb:eq:beta}
\end{equation}
It sends \(h\) to \((p\circ a)^*h\) and each \(x_i\) to its actual
line class.  Its inverse is specified by the unique projective-bundle
coefficients, the inverse of the affine-bundle pullback, the unique
\(1,x_i\) coefficients at the line-bundle steps, and the substitution
\(y_i=x_i^2+\epsilon_Tx_i\).

\begin{lemma}[The trivial-bundle total flag and quotient descriptions]
\label{lem:integral-total-flag-ring}
For \(E=\mathcal O_S^n\), let \(G=\operatorname{GL}_{n,S}\),
\(T_0=\mathbb G_{m,S}^n\), and \(A_0=(\mu_2)^n\).
The represented quotient sheaves satisfy
\[ G/T_0\simeq D,\qquad G/A_0\simeq F,
 \qquad F\simeq\prod_{i=1}^n(L_i^{\otimes2})^\times
 \quad\hbox{over }D.\]
The total-flag ring map and its inverse are \(\beta\) and
\(\beta^{-1}\) of \eqref{uvb:eq:beta}, with \(c_k(E)=0\).
\end{lemma}
\begin{proof}
\label{sec:proof-integral-total-flag-ring}
A frame determines its ordered line summands; changing its vectors
by invertible scalars is exactly the right action of \(T_0\).
Conversely every ordered decomposition has frames locally in the
Zariski topology.  The two constructions give inverse quotient
sheaf maps \(G/T_0\leftrightarrow D\).
A frame also defines the unique form for which its vectors are
orthonormal and the resulting ordered orthogonal flag.  Its
stabilizer is exactly \((\mu_2)^n\).  Every quadratic line has a
unit vector after an étale cover, since two is invertible; hence
every such flag is locally obtained in this fashion.  These maps
give inverse represented quotient sheaf maps \(G/A_0\leftrightarrow F\).
For each line, invert its nonzero form in \((L_i^{-2})^\times\)
to obtain the unique tensor in \((L_i^{\otimes2})^\times\) whose
square-root torsor consists of unit vectors.  Tensor inversion
is its own inverse, giving the last description and preserving
the actual line classes.  The ring assertion is therefore the
specialization of \eqref{uvb:eq:beta}; its inverse is the same
finite flag, affine, and two-coefficient procedure already proved.
\end{proof}

\subsection{The ring inverse and coefficient inverse}
\label{sec:vector-bundle-universal-descent}

Substitution \(z_k=e_k(x)\) induces \(\sigma:C_E\to D_E\).
More precisely, for \(B_0=H_T[z_1,\ldots,z_n]\),
\[ D_E=C_E\otimes_{B_0}H_T[x_1,\ldots,x_n].\]
Lemma~\ref{uvb:lem:artin} gives the isomorphism
\begin{equation}
 A:\bigoplus_{a\in\mathcal A_n}C_E[-|a|]\xrightarrow{\sim}D_E,
 \qquad (f_a)\longmapsto\sum_a\sigma(f_a)x^a.
 \label{uvb:eq:A}
\end{equation}
In particular \(\sigma\) is injective.  The actual maps satisfy
\begin{equation}
 \beta A=\Theta\Bigl(\bigoplus_{a\in\mathcal A_n}\phi_E\Bigr).
 \label{uvb:eq:diagonal}
\end{equation}
Indeed they agree on every coefficient, on \(z_k\) by
\(a^*W_k=e_k(x)\), and on every multiplying monomial \(x^a\).

\begin{theorem}[Universal quadratic forms on a vector bundle]
\label{uvb:thm:ring}
\label{thm:vector-bundle-universal-quadratic-ring}
\label{thm:independent-vector-bundle-universal-ring}
The map \(\phi_E:C_E\to H_{\mathscr Q(E)}\) is a graded-ring isomorphism,
with inverse
\begin{equation}
 \psi_E=\operatorname{pr}_0 A^{-1}\beta^{-1}a^*.
 \label{uvb:eq:psi}
\end{equation}
Here \(\operatorname{pr}_0\) extracts the Artin coefficient at \(a=(0,\ldots,0)\).
The classes \(W_I\), \(I\subseteq[n]\), are a free \(H_T\)-basis,
and the inverse coefficient map is \(\nu_E\psi_E\), where
\(\nu_E\) takes the squarefree normal form.
Both inverse composites are identities over the entire coefficient
ring, including its zero divisors.  The ring maps commute with
every morphism of noetherian \(S\)-schemes.  For such a map
\(g:T'\to T\), the actual map
\[ H_{T'}\otimes_{H_T}H_{\mathscr Q(E)}\longrightarrow
 H_{\mathscr Q(g^*E)},\qquad
 a\otimes u\longmapsto p'^*a\,g_E^*u\]
is an isomorphism, with inverse
\(\sum_Ip'^*h'_IW'_I\mapsto\sum_Ih'_I\otimes W_I\).
The associated derived and canonical base-change assertions are
those of Theorem~\ref{thm:vector-bundle-universal-relative-basis}.
\end{theorem}

\begin{proof}
\label{sec:proof-vector-bundle-universal-quadratic-ring}
If \(\phi_E(f)=0\), then
\(\beta\sigma(f)=a^*\phi_E(f)=0\).
The isomorphism \(\beta\) and the injection \(\sigma\) give \(f=0\).
Thus \(\phi_E\) is injective without a rank argument.

For arbitrary \(u\in H_{\mathscr Q(E)}\), uniquely write
\[ \beta^{-1}(a^*u)=\sum_{a\in\mathcal A_n}\sigma(f_a)x^a.\]
After applying \(\beta\), the \(\Theta\)-coefficients are
\(\phi_E(f_a)\), by \eqref{uvb:eq:diagonal}.  The \(\Theta\)-coefficients
of \(a^*u\) are \(u\) at \(a=0\), zero elsewhere.  Hence
\[ \phi_E(f_0)=u,\qquad \phi_E(f_a)=0\quad(a\neq0).\]
Injectivity already proved implies \(f_a=0\) for \(a\neq0\), and
proves \(\phi_E\psi_E(u)=u\) for every \(u\).
For every \(f\in C_E\),
\(\beta^{-1}a^*\phi_E(f)=\sigma(f)\), whose \(A\)-coefficients are
\(f\) at zero and zero elsewhere.  Thus
\(\psi_E\phi_E(f)=f\) on all of \(C_E\).
The inverse of a bijective ring map is a ring map, so this is also
a graded-ring inverse.
\end{proof}

Let
\[ \nu_E:C_E\xrightarrow{\sim}
 \bigoplus_{I\subseteq[n]}H_T[-d(I)]\]
take the squarefree coefficients of \(\operatorname{NF}(f)=\sum_Ih_Iz_I\).
Its inverse sends \((h_I)\) to \(\sum_Ih_Iz_I\).
Then the specified basis map and its inverse are
\begin{equation}
 M_E=\phi_E\nu_E^{-1},\qquad M_E^{-1}=\nu_E\psi_E.
 \label{uvb:eq:Minverse}
\end{equation}
For arbitrary \(u\), if \(\nu_E\psi_E(u)=(h_I)\), then
\[ M_EM_E^{-1}(u)=\phi_E\!\left(\sum_Ih_Iz_I\right)
               =\phi_E\psi_E(u)=u.\]
For every tuple,
\[ M_E^{-1}M_E((h_I))
 =\nu_E\psi_E\phi_E\!\left(\sum_Ih_Iz_I\right)=(h_I).\]
This proves both composites on the whole indicated domains.
It also proves that \(p^*:H_T\to H_{\mathscr Q(E)}\) is injective.
The sums are finite; \(H_T\) need not be bounded, reduced, or a domain.

\subsection{Ordinary naturality}
\label{uvb:sec:naturality}
\label{sec:vector-bundle-ring-naturality}

Let \(g:T'\to T\) be a morphism of noetherian \(S\)-schemes,
and let \(E'=g^*E\).  The symmetric-bilinear-form functor commutes
with base change, as does invertibility of its associated bundle
map to the dual.  It therefore gives the actual Cartesian square
\begin{equation}
 \begin{array}{ccc}
 \mathscr Q(E')&\xrightarrow{g_E}&\mathscr Q(E)\\
 {\scriptstyle p'}\downarrow&&\downarrow{\scriptstyle p}\\
 T'&\xrightarrow{g}&T .
 \end{array}
 \label{uvb:eq:cart}
\end{equation}
Equivalently this follows from the bundle of symmetric forms and
its determinant-open subscheme; it holds on all test schemes.

Naturality gives
\[ g^*\epsilon_T=\epsilon_{T'},\quad
 g^*c_k(E)=c_k(E'),\quad g_E^*W_i=W'_i.\]
Applying \(g^*\) to coefficients and fixing \(z_i\) thus takes
each defining relation of \(C_E\) to the corresponding relation
of \(C_{E'}\).  It induces \(g_{\rm coeff}^*:C_E\to C_{E'}\).
Checking every coefficient and polynomial generator proves
\begin{equation}
 g_E^*\phi_E=\phi_{E'}g_{\rm coeff}^*.
 \label{uvb:eq:phinatural}
\end{equation}
Compose with the proved inverses to obtain, on the full domain,
\begin{equation}
 \psi_{E'}g_E^*=g_{\rm coeff}^*\psi_E.
 \label{uvb:eq:psinatural}
\end{equation}
In coefficients, if \(u=\sum_Ip^*h_IW_I\), then
\[ g_E^*u=\sum_Ip'^*(g^*h_I)W'_I.\]
In particular these formulas give naturality on every étale
neighborhood, which is the input needed next.

\subsection{The actual relative class map}
\label{uvb:sec:derived}
\label{sec:vector-bundle-canonical-relative-map}

Adjunction identifies
\begin{equation}
 \operatorname{Hom}_{D(T_{\mathrm{\acute et}},\mathbb F_2)}
 (\mathbb F_{2,T}[-d],Rp_*\mathbb F_{2,\mathscr Q(E)})
 =H^d_{\mathrm{\acute et}}(\mathscr Q(E),\mathbb F_2).
 \label{uvb:eq:adjunction}
\end{equation}
Let \(m_I\) correspond to the actual class \(W_I\); the finite
sum of these maps is \(\mathbf M_E\).

\begin{theorem}[The actual relative class map and canonical base change]
\label{uvb:thm:relative}
\label{thm:vector-bundle-universal-relative-basis}
The map \(\mathbf M_E\) is an isomorphism in
\(D(T_{\mathrm{\acute et}},\mathbb F_2)\).
For every morphism \(g:T'\to T\) of noetherian \(S\)-schemes,
the canonical morphism
\[ b_g:g^*Rp_*\mathbb F_{2,\mathscr Q(E)}
       \longrightarrow Rp'_*\mathbb F_{2,\mathscr Q(g^*E)}\]
is an isomorphism and satisfies
\(b_g g^*\mathbf M_E=\mathbf M_{g^*E}\).
Its inverse is \(g^*\mathbf M_E\,\mathbf M_{g^*E}^{-1}\).
Thus \(R^qp_*\mathbb F_2\) has the constant basis indexed by
the subsets \(I\) with \(d(I)=q\), and every geometric-fibre
identification is made by this canonical morphism.
\end{theorem}

\begin{proof}
\label{sec:proof-vector-bundle-universal-relative-basis}
For a morphism \(f:Y\to X\), the sheaf \(R^qf_*\mathbb F_2\) is the
sheaf associated to
\begin{equation}
 U\longmapsto H^q_{\mathrm{\acute et}}(Y\times_XU,\mathbb F_2)
 \label{uvb:eq:sheafification}
\end{equation}
on the small étale site.  This general sheafification description
is \cite[Proposition 12.1, p.~81]{MilneEtale2013C8}; it is not an assertion
of arbitrary geometric base change.

Noetherian étale schemes over \(T\), including affine étale
neighborhoods of finite presentation, form a covering basis.
For every such \(U\), Theorem~\ref{uvb:thm:ring}, applied over \(U\),
proves the actual map
\[ \bigoplus_I H^{q-d(I)}_{\mathrm{\acute et}}(U,\mathbb F_2)
 \xrightarrow{\sim} H^q_{\mathrm{\acute et}}(\mathscr Q(E_U),\mathbb F_2).\]
Section~\ref{uvb:sec:naturality} makes these maps compatible with all
étale restrictions.  They are therefore an isomorphism of
presheaves on that basis.

Sheafification of \(U\mapsto H^r_{\mathrm{\acute et}}(U,\mathbb F_2)\) is zero for
\(r>0\), equals \(\mathbb F_{2,T}\) for \(r=0\), and is zero for \(r<0\).
In positive degree, an injective resolution represents a class
by a cocycle, which is locally a boundary because the resolution
is exact as sheaves.  Equivalently, apply \eqref{uvb:eq:sheafification}
to the identity morphism, whose direct image is exact.
Consequently sheafifying the preceding presheaf isomorphism gives
\[ \bigoplus_{\substack{I\subseteq[n]\\d(I)=q}}\mathbb F_{2,T}
 \xrightarrow{\sim}R^qp_*\mathbb F_{2,\mathscr Q(E)}.\]
This is precisely \(\mathcal H^q(\mathbf M_E)\): on every \(U\)
the component is actual pullback followed by multiplication by
the restricted \(W_I\).  Thus every cohomology sheaf of
\(\mathbf M_E\) is an isomorphism, proving the derived assertion.
We have not replaced a stalk of a nonproper direct image by
cohomology of its fibre.
\end{proof}

\subsection{The canonical arbitrary base-change morphism}

For \(\mathbb F_2\)-sheaves inverse image is exact.  In \eqref{uvb:eq:cart},
the canonical morphism
\[ b_g:g^*Rp_*\mathbb F_{2,\mathscr Q(E)}\longrightarrow Rp'_*\mathbb F_{2,\mathscr Q(E')}\]
is adjoint to the following actual composite:
\begin{equation}
 p'^*g^*Rp_*\mathbb F_{2,\mathscr Q(E)}
 \simeq g_E^*p^*Rp_*\mathbb F_{2,\mathscr Q(E)}
 \xrightarrow{\,g_E^*\varepsilon_p\,}
 g_E^*\mathbb F_{2,\mathscr Q(E)}
 \simeq\mathbb F_{2,\mathscr Q(E')}.
 \label{uvb:eq:counit}
\end{equation}
Here \(\varepsilon_p:p^*Rp_*\to\operatorname{id}\) is the counit.

\begin{theorem}\label{uvb:thm:basechange}
For every \(g\) in the stated scope, \(b_g\) is an isomorphism and,
under \(g^*K_T=K_{T'}\),
\begin{equation}
 b_g\,g^*\mathbf M_E=\mathbf M_{E'}.
 \label{uvb:eq:classsquare}
\end{equation}
Its inverse is
\begin{equation}
 b_g^{-1}=g^*\mathbf M_E\,\mathbf M_{E'}^{-1}.
 \label{uvb:eq:bginverse}
\end{equation}
\end{theorem}

\begin{proof}
Let \(\alpha_I:\mathbb F_{2,\mathscr Q(E)}[-d(I)]\to\mathbb F_{2,\mathscr Q(E)}\) be the adjoint
of \(m_I\), representing \(W_I\).
By \eqref{uvb:eq:counit}, the adjoint of \(b_g\,g^*m_I\) is
\(g_E^*\alpha_I\): before pulling back, the relevant composite is
\(\varepsilon_p\,p^*m_I=\alpha_I\), the adjunction identity.
The pulled-back class is \(g_E^*W_I=W'_I\).
By the bijection \eqref{uvb:eq:adjunction} for \(p'\), its adjoint is
exactly the actual component \(m'_I\), not merely a map with the
same fibre values.  This proves \eqref{uvb:eq:classsquare} in the
derived category component by component.

Theorem~\ref{uvb:thm:relative} applies separately to \(T\) and \(T'\).
Exactness of inverse image implies \(g^*\mathbf M_E\) is an
isomorphism as well.  Equation \eqref{uvb:eq:classsquare} therefore
proves the claim for the canonical \(b_g\) and gives
\eqref{uvb:eq:bginverse}.  The two composites are respectively
\(\mathbf M_{E'}\mathbf M_{E'}^{-1}\) and
\(g^*\mathbf M_E(g^*\mathbf M_E)^{-1}\), hence the identity on
their full domains.
\end{proof}

\subsection{Tensor base change: balancing, relations, and composites}

Set \(H=H_T\), \(H'=H_{T'}\), with \(H\to H'\) given by \(g^*\).
The specified map is
\begin{equation}
 B_g:H'\otimes_HH_{\mathscr Q(E)}\longrightarrow H_{\mathscr Q(E')},\qquad
 a\otimes u\longmapsto p'^*a\,g_E^*u.
 \label{uvb:eq:tensor}
\end{equation}
For \(h\in H\), its balancing is the explicit equality
\[ p'^*(ag^*h)\,g_E^*u
 =p'^*a\,g_E^*(p^*h\,u).\]
It preserves multiplication since pullback preserves cup products;
graded signs are trivial over \(\mathbb F_2\).
The corresponding polynomial-quotient base change is
\[ H'\otimes_HC_E\simeq
 \frac{H'[z_1,\ldots,z_n]}
 {(P_k(z,\epsilon_{T'})+c_k(E'):1\leq k\leq n)}
 =C_{E'}.\]
It requires no flatness assumption.  In fact each relation is
sent exactly as follows:
\[ g^*(P_k(z,\epsilon_T)+c_k(E))
 =P_k(z,\epsilon_{T'})+c_k(E').\]
Via \(\phi_E,\phi_{E'}\), these are the actual pulled-back
cohomological relations \eqref{uvb:eq:relations}; thus \eqref{uvb:eq:tensor}
is the corresponding map, not an arbitrary abstract isomorphism.

For every \(v\in H_{\mathscr Q(E')}\), write its unique expansion
\[ v=\sum_Ip'^*h'_IW'_I,\]
and define
\begin{equation}
 R_g(v)=\sum_Ih'_I\otimes W_I.
 \label{uvb:eq:tensorinverse}
\end{equation}
The coefficient uniqueness from \eqref{uvb:eq:Minverse} makes this
well-defined on the entire target.  Its first composite is
\[ B_gR_g(v)=\sum_Ip'^*h'_I\,g_E^*W_I
         =\sum_Ip'^*h'_IW'_I=v.\]
For a pure tensor, expand \(u=\sum_Ip^*h_IW_I\).  Naturality gives
\[ B_g(a\otimes u)=\sum_Ip'^*(ag^*h_I)W'_I,\]
so uniqueness of that expansion and balancing give
\[ R_gB_g(a\otimes u)
 =\sum_Iag^*h_I\otimes W_I
 =\sum_Ia\otimes p^*h_IW_I=a\otimes u.\]
Pure tensors generate the tensor product additively, proving this
composite on its whole domain.  Thus \(R_g\) is the inverse
graded-ring map.

\subsection{Decisive boundary cases and negative controls}
\label{uvb:sec:controls}

\subsection{Nonzero Chern classes and actual coefficient zero divisors}
Let \(T=\mathbb P^1_{\mathbb C}\), let
\(h=c_1(\mathcal O(1))\), and let \(E=\mathcal O(1)\oplus\mathcal O\).
Then
\[ H_T=\mathbb F_2[h]/(h^2),\quad |h|=2,\quad \epsilon_T=0,\quad
 c_1(E)=h\neq0,\quad c_2(E)=0.\]
The actual result is
\[ H_{\mathscr Q(E)}
 \simeq\mathbb F_2[h,z_1,z_2]/(h^2,z_1^2+h,z_2^2),\]
with \(H_T\)-basis \(1,z_1,z_2,z_1z_2\).
In particular \(p^*h\neq0\) and
\[ W_1^2=p^*h\neq0,\qquad W_1^4=0.\]
This tests nontrivial \(E\), a nonzero Chern relation, and a genuine
zero divisor in the coefficient ring.  Setting \(c_1(E)\) to zero
would produce incorrect multiplication.  The normal-form proof
also applies to this coefficient ring abstractly, without a
geometric reducedness hypothesis.

\subsection{The arithmetic Kummer correction}
For \(T=\operatorname{Spec}\mathbb R\) and \(E=\mathcal O^2\),
\[ H_T=\mathbb F_2[\epsilon],\qquad \epsilon=\{-1\}\neq0.\]
The relation \(P_1=z_1^2+\epsilon z_1\) gives
\[ W_1^2=\epsilon W_1\neq0.\]
Nonvanishing follows from the free \(H_T\)-basis containing \(W_1\).
Thus \(\epsilon\) matters in the square relation even for a
trivial vector bundle.
The monic normal form terminates although \(\epsilon\) is
nonnilpotent; coefficient-degree nilpotence is not being used.

\subsection{Geometric fibres and degree checks}
For a separably closed field \(k\) with \(2\) invertible,
\[ H_{\mathscr Q(E)}=\mathbb F_2[W_1,\ldots,W_n]/(W_1^2,\ldots,W_n^2).\]
There are \(2^n\) basis elements, Poincaré polynomial
\(\prod_{i=1}^n(1+t^i)\), and highest basis degree \(n(n+1)/2\).
For \(n=2\) the basis is \(1,W_1,W_2,W_1W_2\) in degrees
\(0,1,2,3\).  This checks degrees and shifts, but it was not used
to identify nonproper direct-image stalks with fibre cohomology.

\subsection{Smoothness is not arbitrary base change for ordinary direct image}
Let \(k\) be algebraically closed, with \(2\) invertible, and let
\[ j:\mathbb G_{m,k}\hookrightarrow\mathbb A^1_k,\qquad
 i:\operatorname{Spec} k\hookrightarrow\mathbb A^1_k\]
be the open immersion and the zero point.  The map \(j\) is étale,
hence smooth.  Its fibre over zero is empty, so the direct image
for the base-changed map is zero.  However
\[ (j_*\mathbb F_2)_{\bar0}=\mathbb F_2:\]
the punctured strict henselian local neighborhood of zero is
nonempty and connected.  Consequently
\[ i^*Rj_*\mathbb F_2\longrightarrow Rj'_*\mathbb F_2=0\]
is not an isomorphism even in degree zero.
This rules out an inference from smoothness alone.
For \(p_E\), the all-base class-map theorem and its compatibility
with the actual counit \eqref{uvb:eq:counit} are the additional
ingredients that prove canonical arbitrary base change.

\subsection{Why two must be invertible}
No characteristic-two statement is asserted.  In characteristic
two, \(a\mapsto(-1)^a\) does not identify a constant étale
\(\mathbb F_2\)-sheaf with \(\mu_2\), because \(-1=1\) and \(\mu_2\)
is not étale.  Also \(b(v,v)\) no longer encodes the off-diagonal
terms of a symmetric bilinear form.  The Kummer normalization,
the hyperbolic form with bilinear entries \(1/2\), and the
published splitting input all use the stated base \(S\).

\section{Arithmetic and projective specializations}
\label{sec:universal-quadratic-specializations}

The following statements apply the vector bundle theorem to specified
bases and bundles.  All coefficient maps are actual étale pullbacks.
The quadratic normalization, coefficient identification, polynomials
\(P_k\), squarefree normal form, and coefficient inverse are those of
Section~\ref{sec:vector-bundle-universal-quadratic-family}.

\subsection{The complex universal family}
\label{sec:complex-universal-quadratic-cohomology}
\label{sec:packet-complex-universal-quadratic-cohomology}

Let \(n\geq2\), and let \(X_n\) be the scheme of invertible symmetric
\(n\times n\) matrices over \(\mathbb C\), with universal quadratic
form \(q\).  Thus \(X_n=\mathscr Q(\mathcal O_{\operatorname{Spec}\mathbb C}^n)\).

\begin{corollary}[The complex universal cohomology algebra]
\label{thm:complex-universal-quadratic-cohomology}
The actual map
\[
 \Theta:\mathbb F_2[u_1,\ldots,u_n]/(u_1^2,\ldots,u_n^2)
       \xrightarrow{\sim}H^*_{\mathrm{\acute et}}(X_n,\mathbb F_2),
 \qquad u_i\longmapsto w_i(q),\qquad |u_i|=i,
\]
is an isomorphism.  Its inverse takes the squarefree coefficients
supplied by \(\nu_E\psi_E\) and reconstructs the corresponding
polynomial in the \(u_i\).  In particular,
\[
 \dim_{\mathbb F_2}H^*(X_n,\mathbb F_2)=2^n,\qquad
 P_{X_n}(t)=\prod_{i=1}^n(1+t^i).
\]
The class \(w_1(q)\cdots w_n(q)\) is nonzero in degree
\(n(n+1)/2\).
\end{corollary}

\begin{proof}
\label{sec:proof-complex-universal-quadratic-cohomology}
The small étale topos of an algebraically closed field has
\(H^0=\mathbb F_2\) and no positive-degree cohomology.
Therefore \(H_T=\mathbb F_2\), \(\epsilon_T=0\), and
\(c_k(\mathcal O_T^n)=0\) for \(k>0\).
The symmetric coefficient identity gives \(P_k(z,0)=z_k^2\).
Theorem~\ref{thm:vector-bundle-universal-quadratic-ring} is consequently
exactly the displayed map, with \(u_i=z_i\).
For every class \(v\), write \(\nu_E\psi_E(v)=(a_I)_I\).
The inverse is \(v\mapsto[\sum_Ia_Iu_I]\).
Its composite with \(\Theta\) is
\(\sum_Ia_Iw_I=v\); in the opposite order, coefficient uniqueness
recovers the tuple of any \(\sum_Ia_Iu_I\).  Thus both composites
are identities on their full domains.
There is one basis element for each subset of \([n]\), of degree
\(\sum_{i\in I}i\).  Counting them gives the dimension and the
Poincaré polynomial.  The full subset gives the asserted nonzero
top class.  These conclusions use the actual Stiefel--Whitney
generators, rather than a choice of abstract algebra generators.
\end{proof}

\subsection{The integral universal family and its field fibres}
\label{sec:integral-universal-cohomology-ring}
\label{sec:integral-universal-ring-packet}

Put \(S=\operatorname{Spec}\mathbb Z[1/2]\),
\(\mathcal H_S=H^*_{\mathrm{\acute et}}(S,\mathbb F_2)\),
\(\epsilon_S=\{-1\}\), and
\[
 X_S=\operatorname{Spec}
       \mathbb Z[1/2][b_{ij}\ (1\leq i\leq j\leq n),\det(b_{ij})^{-1}].
\]
Here \(b_{ji}=b_{ij}\), and the quadratic form is
\(q(v)=v^{\mathsf t}(b_{ij})v\).
Let \(p_S:X_S\to S\), and let \(W_i\) be its tautological classes.

\begin{corollary}[The integral universal cohomology ring]
\label{thm:integral-universal-cohomology-ring}
There is the graded \(\mathcal H_S\)-algebra isomorphism
\[
 \varphi_S:\mathcal C_{n,S}:=
 \mathcal H_S[z_1,\ldots,z_n]/(P_k(z,\epsilon_S))_{k=1}^n
       \xrightarrow{\sim}H^*(X_S,\mathbb F_2),
 \qquad h\longmapsto p_S^*h,\quad z_i\longmapsto W_i.
\]
The classes \(W_I\) form a free \(\mathcal H_S\)-basis.  With the
ordered-root coefficient map \(A^{-1}\), total-flag map \(\beta\),
and flag pullback \(a^*\) of the vector bundle proof, its inverse is
\[
 \psi_S=\operatorname{pr}_0 A^{-1}\beta^{-1}a^*.
\]
The finite coefficient inverse is \(\nu_S\psi_S\).
For \(F=\mathbb Q,\mathbb C\), let \(r_F:\operatorname{Spec} F\to S\).
In these presentations the cohomology pullback along
\(X_F\to X_S\) is the map
\[
 \mathcal C_{n,S}\longrightarrow\mathcal C_{n,F},
 \qquad h\longmapsto r_F^*h,\qquad z_i\longmapsto z_i.
\]
These are the rational and complex presentations below and above.
Writing \(\mathcal H_S^+=\bigoplus_{r>0}\mathcal H_S^r\) and
\(\beta_S:X_{\mathbb C}\to X_S\), one has
\[
 \ker\beta_S^*=
 \bigoplus_{I\subseteq[n]}p_S^*(\mathcal H_S^+)W_I
       =(p_S^*\mathcal H_S^+)H^*(X_S,\mathbb F_2).
\]
The quotient is the complex ring through the actual classes.
\end{corollary}

\begin{proof}
\label{sec:proof-integral-universal-cohomology-ring}
Apply Theorem~\ref{thm:vector-bundle-universal-quadratic-ring} to
\(T=S\) and \(E=\mathcal O_S^n\).  All positive Chern classes vanish,
so its coefficient quotient is exactly \(\mathcal C_{n,S}\).
The proof over \(S\), including the anisotropic-line calculation,
the ordinary flag bundle, and the actual total-flag scheme, supplies
the basis directly over \(S\).  It does not deduce that basis from
the rational fibre.  The two inverse composites are the identities
\(\varphi_S\psi_S(v)=v\) for every cohomology class and
\(\psi_S\varphi_S(f)=f\) for every coefficient-polynomial class,
proved in \eqref{uvb:eq:psi} and its proof.  Square reduction then
gives the specified finite coordinate extraction.

By \eqref{uvb:eq:phinatural}--\eqref{uvb:eq:psinatural}, restricting a class
to \(X_F\) and then taking its coordinates gives the same answer
as applying \(r_F^*\) to the coefficients of its coordinates over \(S\).
Here we invert the presentations. Restriction to \(\mathbb C\) kills
\(p_S^*\epsilon_S\), which is nonzero by the free basis and \(\{-1\}\ne0\) over \(\mathbb R\).
For the complex fibre, \(S\) is connected and
\(H^0(S,\mathbb F_2)=\mathbb F_2\).  The map to
\(H^*(\operatorname{Spec}\mathbb C,\mathbb F_2)=\mathbb F_2\)
is therefore the augmentation, with kernel exactly
\(\mathcal H_S^+\).
If \(v=\sum_Ip_S^*h_IW_I\), then
\(\beta_S^*v=\sum_Ir_{\mathbb C}^*(h_I)W_{I,\mathbb C}\).
The complex squarefree basis makes this zero exactly when every
\(h_I\) lies in \(\mathcal H_S^+\), proving the first equality
of kernels.  That direct sum is the ideal generated by the pulled
back augmentation ideal: one inclusion is immediate term by term,
and the reverse inclusion follows because pullback to the complex
fibre kills each generator.
The quotient inverse is
\[
 \sum_I\lambda_IW_{I,\mathbb C}\longmapsto
 \left[\sum_I\lambda_IW_I\right],\qquad \lambda_I\in\mathbb F_2.
\]
Applying fibre pullback gives the original sum; in the opposite
order, each coefficient differs from its augmentation by an
element of \(\mathcal H_S^+\), so the quotient class is unchanged.
These prove both composites on the whole quotient and complex ring.
\end{proof}

\subsection{The rational universal family and its generic image quotient}
\label{sec:rational-universal-cohomology-ring}
\label{sec:rational-cohomology-ring-packet}
\label{sec:rational-ring-and-generic-quotient}

Let \(\mathcal H=H^*_{\mathrm{\acute et}}(\operatorname{Spec}\mathbb Q,\mathbb F_2)\),
\(\epsilon=\{-1\}\), and \(X=X_{\mathbb Q}\).
The assertion about actual generic restriction in the following
corollary uses Theorem~\ref{thm:rational-universal-restriction}; the
cohomology ring and the coefficient quotient calculation have the
separate proofs given here.

\begin{corollary}[The rational cohomology ring and restriction quotient]
\label{thm:rational-universal-cohomology-ring}
The actual map
\[
 \varphi:\mathcal C_n=
 \mathcal H[z_1,\ldots,z_n]/(P_k(z,\epsilon))_{k=1}^n
       \xrightarrow{\sim}H^*(X,\mathbb F_2),
 \qquad h\longmapsto p^*h,\quad z_i\longmapsto W_i,
\]
is an isomorphism.  Every class has a unique squarefree expression;
its inverse is
\(\sum_Ip^*h_IW_I\mapsto[\sum_Ih_Iz_I]\), with the coefficients
computed by \(\nu_E\psi_E\).
The symmetric substitution has the explicit inverse of
Lemma~\ref{lem:symmetric-polynomial-coefficient-inverse}, and
\[
 P_k(z,\eta)=z_k^2+\sum_{j=1}^k\eta^jP_{k,j}(z),
 \qquad \operatorname{wt}(P_{k,j})=2k-j,\quad
 \operatorname{wt}(z_i)=i.
\]
For
\[
 \mathcal R_n=\mathcal H[t_1,\ldots,t_n]/(t_i^2+\epsilon t_i)_i,
 \qquad \Gamma_n=\mathcal R_n^{\mathfrak S_n},
 \qquad e_i=e_i(t),\quad e_0=1,
\]
put \(\rho:\mathcal C_n\to\Gamma_n\), \(h\mapsto h\),
\(z_i\mapsto e_i\).
If \(\jmath:\operatorname{Spec}\mathbb Q(b_{ij})\to X\), and
\(\mathsf A:\Gamma_n\xrightarrow{\sim}\operatorname{im}\jmath^*\)
is the actual image isomorphism of
Theorem~\ref{thm:rational-universal-restriction}, then
\(\jmath^*\varphi=\mathsf A\rho\).
For \(1\leq i\leq j\leq n\), define
\[
 Q_{ij}=z_iz_j+
 \sum_{\substack{0\leq k\leq\min(i,j)\\i+j-k\leq n}}
 \left(\binom{i+j-k}{k}\binom{i+j-2k}{i-k}\bmod2\right)
       \epsilon^k z_{i+j-k}.
\]
Then \(\ker\rho=(Q_{ij})\).  The induced quotient isomorphism
has inverse
\[
 \Gamma_n\longrightarrow\mathcal C_n/(Q_{ij}),
 \qquad \sum_{i=0}^nh_ie_i\longmapsto
       \left[h_0+\sum_{i=1}^nh_iz_i\right].
\]
Finally, actual base change to \(\mathbb C\) is coefficient
augmentation and \(z_i\mapsto z_i\), giving
\[
 \mathcal C_n\otimes_{\mathcal H}\mathbb F_2
       \simeq\mathbb F_2[z_1,\ldots,z_n]/(z_i^2)_i
\]
with the actual complex Stiefel--Whitney classes as images.
\end{corollary}

\begin{proof}
\label{sec:proof-rational-universal-cohomology-ring}
The ring and its inverse are
Theorem~\ref{thm:vector-bundle-universal-quadratic-ring} for
\(T=\operatorname{Spec}\mathbb Q\), \(E=\mathcal O_T^n\).
The normal-form proof establishes termination and uniqueness over
the entire \(\mathcal H\), including zero divisors and without
assuming \(\epsilon\) nilpotent.  Its reconstruction and coefficient
maps are inverse on every tuple and every quotient class.
The formula for \(P_k\) was proved by its symmetric coefficient
inverse and auxiliary weight in the main proof.

Here is the complete additional coefficient-algebra argument.
Successive monic quadratic division gives \(\mathcal R_n\) the
free \(\mathcal H\)-basis \(t_I\), \(I\subseteq[n]\).
The symmetric group permutes this basis.  An invariant has equal
coefficients on each orbit, and its orbits are the subsets of fixed
cardinality.  Thus \(1,e_1,\ldots,e_n\) are a free
\(\mathcal H\)-basis of \(\Gamma_n\), without dividing by the order
of the group.  This argument remains valid for arbitrary zero divisors.
Since \(t_i^2+\epsilon t_i=0\), the defining identity of \(P_k\)
gives \(P_k(e,\epsilon)=0\), so \(\rho\) is defined.

In multiplying \(e_i e_j\), a pair of subsets of sizes \(i,j\)
with intersection of size \(k\) contributes
\(\epsilon^k t_{A\cup B}\).  For a fixed union of size
\(i+j-k\), the intersection can be chosen in
\(\binom{i+j-k}{k}\) ways, and the remaining part of the first
subset in \(\binom{i+j-2k}{i-k}\) ways.  Therefore
\[
 e_ie_j=
 \sum_{\substack{0\leq k\leq\min(i,j)\\i+j-k\leq n}}
 \left(\binom{i+j-k}{k}\binom{i+j-2k}{i-k}\bmod2\right)
       \epsilon^k e_{i+j-k}.
\]
This proves that all \(Q_{ij}\) lie in the kernel.
Modulo them, replacing any product \(z_iz_j\) by the displayed
linear combination strictly decreases the number of \(z\)-factors.
Consequently \(1,z_1,\ldots,z_n\) span \(\mathcal C_n/(Q_{ij})\)
over \(\mathcal H\).  Their images \(1,e_1,\ldots,e_n\) are
independent, so they also are independent in this quotient.
This proves \(\ker\rho=(Q_{ij})\) and the displayed inverse.
One composite fixes every \(e_i\) and coefficient, hence every
element of \(\Gamma_n\); the other fixes \(1,z_i\) and thus every
element of the quotient by its proved spanning property.
The inverse is therefore a ring map as the inverse of the
bijective ring map.

The restriction theorem supplies precisely
\(\mathsf A(e_i)=\jmath^*W_i\) and the same coefficient map.
Checking those generators gives
\(\jmath^*\varphi=\mathsf A\rho\); this step is the only use here
of that separate theorem.  It follows that the same \(Q_{ij}\),
transported through \(\varphi\), generate the actual restriction
kernel.  Finally \(\mathbb Q\to\mathbb C\) kills all positive
coefficient cohomology, carries \(\epsilon\) to zero, and fixes
degree-zero \(\mathbb F_2\).  Naturality and the actual tensor map
of the vector bundle theorem give the last assertion and the
complex inverse already printed above.
\end{proof}

\subsection{Split bundles over complex projective space}
\label{sec:split-projective-quadratic-family}

Let \(T=\mathbb P^d_{\mathbb C}\), \(d\geq1\), and
\(E=\bigoplus_{j=1}^n\mathcal O_T(a_j)\), \(n\geq2\),
where the integers \(a_j\) may be negative.
Put \(h=c_1(\mathcal O_T(1))\),
\(\bar h=p^*h\), \(m=\#\{j:a_j\text{ is odd}\}\), and
\(\beta_i=\binom mi\bmod2\).
The projective bundle and Chern formulas give
\[
 H_T=\mathbb F_2[h]/(h^{d+1}),\qquad |h|=2,\qquad
 \epsilon_T=0,\qquad c_i(E)=\beta_i h^i.
\]

\begin{corollary}[Split projective quadratic families]
\label{thm:split-projective-quadratic-ring}
The actual graded-ring map
\[
 \Phi_E:A_{d,n,\beta}=
 \mathbb F_2[h,z_1,\ldots,z_n]/(h^{d+1},z_i^2+\beta_i h^i)_i
       \xrightarrow{\sim}H^*(\mathscr Q(E),\mathbb F_2),
 \qquad h\longmapsto\bar h,\quad z_i\longmapsto W_i,
\]
is an isomorphism, with \(|z_i|=i\).
For even \(m\), put
\[
 B^{\mathrm{ev}}_{d,n}=
 \mathbb F_2[h,u_1,\ldots,u_n]/(h^{d+1},u_i^2)_i,
 \qquad
 \lambda_i(h)=
 \begin{cases}\beta_i h^{i/2},&i\text{ even},\\0,&i\text{ odd}.
 \end{cases}
\]
The isomorphism to actual cohomology sends
\(h\mapsto\bar h\), \(u_i\mapsto W_i+\lambda_i(\bar h)\).
Its inverse sends \(\bar h\mapsto h\) and
\(W_i\mapsto u_i+\lambda_i(h)\).
For odd \(m\), put
\[
 B^{\mathrm{odd}}_{d,n}=
 \mathbb F_2[x,u_2,\ldots,u_n]/(x^{2d+2},u_i^2)_{i=2}^n,
 \qquad |x|=1,\quad |u_i|=i.
\]
The actual isomorphism sends
\(x\mapsto W_1\), \(u_i\mapsto W_i+\beta_iW_1^i\).
Its inverse sends
\(\bar h\mapsto x^2\), \(W_1\mapsto x\),
\(W_i\mapsto u_i+\beta_i x^i\) for \(i\geq2\).
The respective bases are
\[
 \{h^ru_I:0\leq r\leq d, I\subseteq[n]\},\qquad
 \{x^ru_I:0\leq r\leq2d+1, I\subseteq\{2,\ldots,n\}\}.
\]
Both rings have dimension \((d+1)2^n\).
\end{corollary}

\begin{proof}
\label{sec:proof-split-projective-quadratic-ring}
The Whitney formula gives
\(c_t(E)=\prod_j(1+(a_j\bmod2)ht)=(1+ht)^m\).
For negative twists this uses the same formula
\(c_1(\mathcal O(a))=a h\), which follows by duality and tensor
products of lines.  Since \(P_i(z,0)=z_i^2\),
Theorem~\ref{thm:vector-bundle-universal-quadratic-ring} gives
exactly \(\Phi_E\), its inverse \(\psi_E\), and the basis
\(h^rz_I\).  There is no further relation.

Suppose first that \(m\) is even.  The identity
\((1+t)^m=(1+t^2)^{m/2}\) over \(\mathbb F_2\) shows that
\(\beta_i=0\) for every odd \(i\).
Therefore \(\lambda_i(h)^2=\beta_i h^i\) for every \(i\).
Define the polynomial maps
\[
 f:B^{\mathrm{ev}}_{d,n}\to A_{d,n,\beta},
 \quad h\mapsto h,\quad u_i\mapsto z_i+\lambda_i(h),
\]
\[
 g:A_{d,n,\beta}\to B^{\mathrm{ev}}_{d,n},
 \quad h\mapsto h,\quad z_i\mapsto u_i+\lambda_i(h).
\]
The image of \(u_i^2\) is
\(z_i^2+\lambda_i(h)^2=\beta_i h^i+\beta_i h^i=0\).
The image of \(z_i^2+\beta_i h^i\) under \(g\) is zero by the
same equality and \(u_i^2=0\).  Both maps kill \(h^{d+1}\).
Each composite fixes \(h\) and each other generator, since it
adds \(\lambda_i(h)\) twice.  Thus both composites are identities
on the full rings, and composing with \(\Phi_E\) gives the stated
actual maps and their inverses.

If \(m\) is odd, then \(\beta_1=1\) and \(z_1^2=h\) in
\(A_{d,n,\beta}\).  Define
\[
 f(x)=z_1,\qquad f(u_i)=z_i+\beta_i z_1^i,
 \qquad
 g(h)=x^2,\quad g(z_1)=x,\quad g(z_i)=u_i+\beta_i x^i.
\]
The relation \(x^{2d+2}\) maps to \(h^{d+1}=0\), and
\[
 f(u_i)^2=z_i^2+\beta_i z_1^{2i}
       =\beta_i h^i+\beta_i h^i=0.
\]
In the other direction \(h^{d+1}\) maps to \(x^{2d+2}=0\),
the first quadratic relation maps to \(x^2+x^2=0\), and for
\(i\geq2\) the image of the \(i\)-th relation is
\((u_i+\beta_i x^i)^2+\beta_i x^{2i}=0\).
The composite \(gf\) fixes \(x,u_i\) because each correction
appears twice.  The composite \(fg\) fixes \(z_1,z_i\), and
on \(h\) it is \(z_1^2=h\).  These prove both composites on
every element, and all maps preserve the displayed degrees.

Each model is a quotient by a monomial ideal.  Its unique
remainder deletes terms with \(h\)-exponent at least \(d+1\),
respectively \(x\)-exponent at least \(2d+2\), or any exponent
of a \(u_i\) at least two.  The surviving monomials are exactly
the stated bases: distinct survivors cannot cancel into the
monomial ideal.  To extract coordinates of an arbitrary actual
cohomology class, apply \(\psi_E\), then the relevant map \(g\),
and take this monomial remainder.  Reconstruction is \(\Phi_E f\).
The proved inverse identities and uniqueness of the remainder
show that reconstruction followed by extraction fixes every
tuple and extraction followed by reconstruction fixes every class.
Counting the two bases gives the stated dimension.
\end{proof}

\subsection{Parity, determinant, and graded dimensions}
\label{sec:split-projective-parity-comparison}

\begin{corollary}[The two split projective parity classes]
\label{thm:split-projective-parity-classification}
For fixed \(d\geq1\), \(n\geq2\), the graded cohomology algebras
of \(\mathscr Q(E)\) and \(\mathscr Q(E')\), for split bundles as
above, are isomorphic exactly when \(m\equiv m'\pmod2\).
For equal parity the following maps preserve the pulled back
projective coefficient ring.  In even parity they are
\[
 \bar h\longmapsto\bar h',\qquad
 W_i\longmapsto
 \begin{cases}
 W_i',&i\text{ odd},\\
 W_i'+(\beta_i+\beta_i')(\bar h')^{i/2},&i\text{ even}.
 \end{cases}
\]
In odd parity they are
\[
 \bar h\longmapsto\bar h',\qquad W_1\longmapsto W_1',\qquad
 W_i\longmapsto W_i'+(\beta_i+\beta_i')(W_1')^i\quad(i\geq2).
\]
Their inverses interchange primed and unprimed symbols.
\end{corollary}

\begin{proof}
\label{sec:proof-split-projective-parity-classification}
For equal parity compose the already proved inverse map for \(E\)
with the model map for \(E'\).  The substitutions simplify exactly
to the displayed formulas.  Their reverse composites fix
\(\bar h\), and the correction to each \(W_i\) is added twice,
so they fix all generators.  Both directions are defined ring
maps by the preceding corollary, proving the positive assertion
and actual coefficient compatibility.
In even parity the degree-one part is one-dimensional, generated
by \(u_1\), with \(u_1^2=0\).  In odd parity it is generated by
\(x\), and \(x^2\ne0\): it is a surviving monomial since
\(2\leq2d+1\).  A graded algebra isomorphism would have to carry
the unique nonzero degree-one element to the other, contradicting
preservation of its square.  This excludes opposite parity.
The condition \(d\geq1\) is decisive.  At \(d=0\), both models
reduce to the same square-zero-generator algebra, so that
distinction disappears.
\end{proof}

\subsubsection*{Determinant and graded vector space comparison}
\label{sec:split-projective-determinant-and-bases}

The ordered wedge map and its inverse in local frames give
\[
 \det E\simeq\bigotimes_j\mathcal O_T(a_j)
       \simeq\mathcal O_T\left(\sum_j a_j\right),
 \qquad c_1(\det E)=(m\bmod2)h.
\]
Indeed a change of each local frame multiplies the tensor and
the top wedge by the same product of units, so the two local
inverse maps glue.  Multiplication of powers of the transition
functions of \(\mathcal O(1)\), with dual evaluation for negative
powers, gives the second pair of inverse line maps.  This identifies
the parity parameter with the actual determinant Chern class.

There is also a specified degree-preserving linear isomorphism
between the two models:
\[
 J(h^ru_1^e u_I)=x^{2r+e}u_I,
 \quad 0\leq r\leq d,\ e\in\{0,1\},\ I\subseteq\{2,\ldots,n\}.
\]
Its inverse writes \(s=2r+e\) by Euclidean division and sends
\(x^su_I\mapsto h^ru_1^eu_I\).  Both composites fix every basis
element, and the common degree is \(2r+e+\sum_{i\in I}i\).
This map does not preserve multiplication when \(d\geq1\):
\(J(u_1^2)=0\), whereas \(J(u_1)^2=x^2\ne0\).
Consequently the identical graded dimensions alone would not
prove the parity classification.  The Poincaré polynomial is
\[
 \left(\sum_{r=0}^dt^{2r}\right)\prod_{i=1}^n(1+t^i)
 =\left(\sum_{s=0}^{2d+1}t^s\right)\prod_{i=2}^n(1+t^i).
\]
The degree-one generator has nilpotence index two in even parity
and \(2d+2\) in odd parity, since the preceding powers are
nonzero basis elements in their respective models.
\section{Arbitrary bundles over complex projective space}
\label{sec:arbitrary-projective-quadratic-family}

Let \(T=\mathbb P^d_{\mathbb C}\), \(d\geq1\), and let \(E\) be
any algebraic vector bundle of rank \(n\geq2\).
Put \(h_T=c_1(\mathcal O_T(1))\),
\(p:Y=\mathscr Q(E)\to T\), and \(h=p^*h_T\).
Thus \(H_T=\mathbb F_2[h_T]/(h_T^{d+1})\), \(|h_T|=2\),
and \(\epsilon_T=0\).
For \(0\leq i\leq d\), define the unique
\(\beta_i\in\mathbb F_2\) by
\(c_i(E)=\beta_i h_T^i\), with \(\beta_0=1\).
For \(i>d\), set \(\beta_i=0\), and put \(\sigma=\beta_1\).
For a split bundle the preceding binomial coefficients \(\widehat\beta_i\) can be nonzero above \(d\). This changes no relation, since \(h_T^i=0\) there. It can change a generator. On \(\mathbb P^1\), for \(E=\mathcal O(1)^{\oplus2}\), the two even models send \(u_2\) to \(W_2+h\) and \(W_2\), respectively. Here \(h\ne0\) by the free basis, but \(h^2=0\).
\par In general put \(b_i=\widehat\beta_i+\beta_i\). To pass from the split model to the convention here, add \(b_i H^{i/2}\) to \(u_i\) for even \(i\) in the even model, or \(b_i x^i\) for \(i\ge2\) in the odd model. Leave all other generators fixed. These corrections square to zero, since \(b_i=0\) for \(i\le d\), and adding them twice gives the inverse. The maps to cohomology in the two conventions now agree on generators. This is the comparison in the projective bundle companion by GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\subsection{The finite Chern coefficient input}
\label{sec:arbitrary-projective-odd-chern-proof}

\begin{lemma}[The odd Chern relation]
\label{lem:projective-odd-chern-relation}
For every \(r\geq0\),
\[
 c_{2r+1}(E)=c_1(E)c_{2r}(E).
\]
For \(2r+1\leq d\), this says
\(\beta_{2r+1}=\sigma\beta_{2r}\).
If \(\sigma=0\), every odd-index \(\beta_i\) is zero, including
the specified representatives for \(i>d\).
\end{lemma}

\begin{proof}
Let \(N\) be the least power of two greater than \(d\).
Theorem~\ref{thm:projective-finite-chern-exponent}, including its
finite twist-resolution proof, supplies the unique
\(\mu(E)\in\mathbb Z/N\mathbb Z\) with
\[
 c_t(E)=(1+h_Tt)^{\mu(E)}.
\]
Choose the unique representative \(0\leq\mu<N\), and write its
binary expansion \(\mu=\sum_s a_s2^s\), \(a_s\in\{0,1\}\).
In characteristic two,
\[
 (1+h_Tt)^\mu=\prod_s\bigl(1+(h_Tt)^{2^s}\bigr)^{a_s}.
\]
For \(0\leq i\leq d\), the uniqueness of binary expansion gives
\(\beta_i=\prod_{s:i_s=1}a_s\), where \(i=\sum_s i_s2^s\).
In particular \(\sigma=a_0\).  The binary expansion of \(2r\)
has last digit zero, so adding one introduces exactly the factor
\(a_0\).  Therefore
\(\beta_{2r+1}=\sigma\beta_{2r}\) whenever \(2r+1\leq d\).
Multiplication by \(h_T^{2r+1}\) gives the Chern-class identity
in these degrees.  If \(2r+1>d\), both sides are zero since
\(h_T^{2r+1}=0\).  This also proves the statement for the specified
representatives when \(\sigma=0\).
The coefficient input is therefore the proved finite Chern
theorem, rather than a presumption that the bundle splits.
\end{proof}

\subsection{The ring, inverse coordinates, and parity}
\label{sec:arbitrary-projective-ring-and-parity}

\begin{corollary}[The quadratic family of an arbitrary projective bundle]
\label{thm:arbitrary-projective-quadratic-ring}
The actual map
\[
 \Phi_\beta:R_\beta=
 \mathbb F_2[H,z_1,\ldots,z_n]/
       (H^{d+1},z_i^2+\beta_iH^i)_{i=1}^n
       \xrightarrow{\sim}H^*(Y,\mathbb F_2),
 \qquad H\longmapsto h,\quad z_i\longmapsto W_i,
\]
is an isomorphism, with \(|H|=2\), \(|z_i|=i\).
The monomials \(H^rz_I\), \(0\leq r\leq d\), \(I\subseteq[n]\),
and their images \(h^rW_I\) are bases.
For \(\sigma=0\), put
\[
 B_{\mathrm{ev}}=
 \mathbb F_2[H,u_1,\ldots,u_n]/(H^{d+1},u_i^2)_i,
 \quad
 \delta_i(H)=
 \begin{cases}\beta_iH^{i/2},&i\text{ even},\\0,&i\text{ odd}.
 \end{cases}
\]
There are inverse graded-ring maps
\[
 \begin{aligned}
 F_{E,\mathrm{ev}}(H)&=h,&
 F_{E,\mathrm{ev}}(u_i)&=W_i+\delta_i(h),\\
 G_{E,\mathrm{ev}}(h)&=H,&
 G_{E,\mathrm{ev}}(W_i)&=u_i+\delta_i(H).
 \end{aligned}
\]
For \(\sigma=1\), put
\[
 B_{\mathrm{odd}}=
 \mathbb F_2[x,u_2,\ldots,u_n]/(x^{2d+2},u_i^2)_{i=2}^n,
 \qquad |x|=1,\quad |u_i|=i.
\]
There are inverse graded-ring maps
\[
 \begin{aligned}
 F_{E,\mathrm{odd}}(x)&=W_1,&
 F_{E,\mathrm{odd}}(u_i)&=W_i+\beta_iW_1^i,\\
 G_{E,\mathrm{odd}}(h)&=x^2,&
 G_{E,\mathrm{odd}}(W_1)&=x,&
 G_{E,\mathrm{odd}}(W_i)&=u_i+\beta_ix^i\quad(i\geq2).
 \end{aligned}
\]
For fixed \(d,n\), exactly two graded-algebra isomorphism classes
occur as \(E\) varies, distinguished by \(\sigma\).
The equal-parity maps preserve \(h\) and are the formulas below.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:vector-bundle-universal-quadratic-ring} applies to
this \(T,E\).  Since \(\epsilon_T=0\) and \(P_i(z,0)=z_i^2\),
its presentation is exactly \(R_\beta\), with its actual map
\(\Phi_\beta\) and its inverse \(\psi_E\).
For any \(v\in H^*(Y)\), compute
\[
 \nu_E\psi_E(v)=(a_I(H))_I,\qquad
 a_I(H)=\sum_{r=0}^d a_{r,I}H^r.
\]
The coefficient inverse is
\(v\mapsto(a_{r,I})_{r,I}\), and reconstruction is
\((a_{r,I})\mapsto\sum_{r,I}a_{r,I}h^rW_I\).
The two composites are identities by the squarefree coefficient
inverse and the unique remainder modulo \(H^{d+1}\).  This proves
the whole-ring basis, with no restriction to a subalgebra.

For \(\sigma=0\), Lemma~\ref{lem:projective-odd-chern-relation}
gives \(\beta_i=0\) in every odd index.  Thus
\(\delta_i(H)^2=\beta_iH^i\) for all \(i\).
Substitution \(u_i\mapsto z_i+\delta_i(H)\) and its reverse
\(z_i\mapsto u_i+\delta_i(H)\) each kill their defining
quadratic relations and fix \(H^{d+1}\).
Their composites fix every generator since each correction is
added twice.  After composition with \(\Phi_\beta\) and its inverse,
these are exactly \(F_{E,\mathrm{ev}}\) and \(G_{E,\mathrm{ev}}\).
The relation for \(i=1\) when \(\sigma=1\) is \(W_1^2=h\).
Hence \(W_1^{2d+2}=0\) and
\[
 (W_i+\beta_iW_1^i)^2
       =\beta_i h^i+\beta_i W_1^{2i}=0.
\]
In the reverse substitution, \(H^{d+1}\) becomes
\(x^{2d+2}=0\), and
\[
 (u_i+\beta_ix^i)^2+\beta_i(x^2)^i=0.
\]
The first quadratic relation maps to \(x^2+x^2=0\).
The composites fix \(x,u_i,W_1,W_i\); on \(h\) the composite is
\(W_1^2=h\).  Thus both full-ring composites are identities.
The monomial remainder rules and inverse coordinate procedure
are those proved for the two models in
Corollary~\ref{thm:split-projective-quadratic-ring}; they depend
only on the displayed monomial ideals, so apply unchanged here.

For \(E,E'\) with \(\sigma=\sigma'=0\), the actual transport is
\[
 h\longmapsto h',\qquad
 W_i\longmapsto
 \begin{cases}
 W_i',&i\text{ odd},\\
 W_i'+(\beta_i+\beta_i')(h')^{i/2},&i\text{ even}.
 \end{cases}
\]
For \(\sigma=\sigma'=1\), it is
\[
 h\longmapsto h',\quad W_1\longmapsto W_1',\quad
 W_i\longmapsto W_i'+(\beta_i+\beta_i')(W_1')^i\quad(i\geq2).
\]
These are composites through the common model.  Interchanging
the primed and unprimed symbols gives their inverses, and each
composite fixes the generators by cancellation of the two
identical corrections.  For opposite parity the degree-one
generator has square zero in the even model and nonzero square
\(x^2\) in the odd model, since \(d\geq1\).  This precludes a
graded algebra isomorphism.  Finally the two possibilities are
realized by \(E=\mathcal O_T^n\) and
\(E=\mathcal O_T(1)\oplus\mathcal O_T^{n-1}\), respectively.
They therefore give exactly two classes.
\end{proof}

\begin{remark}\label{rem:projective-coefficient-list-constraint}\emph{Why the finite Chern input is needed.}
An arbitrary list of coefficients need not satisfy the even
normal-form calculation.  For example, take \(d=3,n=3\) and the
formal list \(\beta_1=0,\beta_2=0,\beta_3=1\).
The quotient
\[
 \mathbb F_2[H,z_1,z_2,z_3]/
       (H^4,z_1^2,z_2^2,z_3^2+H^3)
\]
has \(z_3^2=H^3\ne0\), by its free squarefree basis over
\(\mathbb F_2[H]/(H^4)\).  The proposed even-model substitution
would send its square-zero generator \(u_3\) to \(z_3\) and
would not be a ring map.  The list cannot be the Chern coefficient
list of an algebraic vector bundle on \(\mathbb P^3_{\mathbb C}\),
because it violates the proved relation
\(\beta_3=\beta_1\beta_2\).  This isolates exactly the dependency
used to pass from the general presentation to the parity models.
\end{remark}
\section{The universal quadratic family: source precision and dependencies}
\label{sec:universal-quadratic-source-comparison}

The corrected vector bundle statement and its two complete
proofs agree on the coefficient quotient, its squarefree basis,
the actual flag inverse, and the canonical base-change morphism.
The source history records two already completed precision
corrections: a geometric point has separably closed residue field,
and the structural arrows for the arithmetic fibres are
\(\operatorname{Spec}\mathbb Q\to\operatorname{Spec}\mathbb Z[1/2]\)
and \(\operatorname{Spec}\mathbb C\to\operatorname{Spec}\mathbb Z[1/2]\).
These corrections change neither the actual ring maps nor their
proved inverses.

The total quadratic flag can be described with nonzero tensors in \(L_i^{\otimes2}\) or with nonzero forms in \(L_i^{-2}\).  Tensor inversion gives the two
inverse scheme maps and identifies their square-root torsors.
Consequently their actual first Stiefel--Whitney classes and
the coefficient inverse agree.  The two descriptions do not
introduce different Chern corrections.

Ordinary arbitrary base change is proved through the actual
class maps and the adjunction counit in
Theorem~\ref{thm:vector-bundle-universal-relative-basis}.
Smoothness of the family alone would not prove it: the open
immersion \(\mathbb G_m\hookrightarrow\mathbb A^1\) and base
change to zero already fail the corresponding assertion in
degree zero.  The counterexample and the positive canonical-map
proof are printed together in the vector bundle section.

The rational generic restriction clauses in
Corollary~\ref{thm:rational-universal-cohomology-ring} retain
Theorem~\ref{thm:rational-universal-restriction} as an explicit
dependency.  The arbitrary projective parity normal form retains
Theorem~\ref{thm:projective-finite-chern-exponent}; the formal
coefficient list with \(\beta_1=\beta_2=0\), \(\beta_3=1\)
shows why the odd Chern relation cannot be omitted.
This arrangement does not replace either dependency
by the general ring presentation alone.

\chapter{Generic images and arithmetic coefficient maps}
\label{ch:generic-arithmetic-restriction}
The coordinate chart for a generic symmetric matrix gives ordered
cohomological residues. They recover the coefficients of its actual
characteristic-class image. The complex, rational, integral and
projective calculations below state the full domains of their quotient,
splitting and retraction maps, with both inverse composites wherever an isomorphism is asserted.
\section{Generic symmetric forms: shared coordinates and coefficient maps}
\label{sec:generic-symmetric-source-question}

Let \(k\) be a field of characteristic zero and \(n\geq1\).
All cohomology is small étale cohomology with coefficients
\(\mathbb F_2\), identified with \(\mu_2\) by
\(a\mapsto(-1)^a\), and with its tensor powers by the same generator.
Write \(H_k=H^*_{\mathrm{\acute et}}(\operatorname{Spec}k,\mathbb F_2)\)
and \(\epsilon_k=\{-1\}\).
The split quaternion algebra \((u,-u)\) gives \(\{u\}^2=\{-1\}\{u\}\), as in Chapter~27.
For the line and orthogonal Whitney rules see
\cite[Section III, properties~(1)--(3), p.~50]{Laborde1976EtaleC7}.
For equal-characteristic residues, cup products and the splitting on constants see
\cite[Lemma~6.8.4, Constructions~6.8.5--6.8.6,
Proposition~6.8.7 and Corollary~6.8.8, pp.~173--176]{GilleSzamuelyResiduesC7}.
Every residue field below still has characteristic zero.
Grothendieck asks for the total class of the universal form \cite[scan~113]{GrothCote72}. Passing to the generic point raises a further question. Which classes can still be distinguished there? The proofs and independent comparisons by GPT-6 Astra (OpenAI), ChatGPT Pro mode, in the continuation of 14 December 2026 use the same coordinates and residues for the complex, rational, integral and projective cases.

\subsection{The leading-minor open and its exact inverse}

Let \(B=(b_{ij})\) be the generic symmetric matrix, with
\(b_{ji}=b_{ij}\).  Put \(\Delta_0=1\), let \(\Delta_j\) be its
leading principal minor of size \(j\), and set
\[
 \mathscr A_k=k[b_{ij}:i\leq j][(\Delta_1\cdots\Delta_n)^{-1}],
 \qquad
 \mathscr B_k=k[\ell_{ij}:i>j,d_1^{\pm1},\ldots,d_n^{\pm1}].
\]
Let \(L=(\ell_{ij})\) be unit lower triangular and
\(D=\operatorname{diag}(d_1,\ldots,d_n)\).

\begin{lemma}[The actual pivot-coordinate isomorphism]
\label{lem:generic-pivot-coordinates}
The factorization
\begin{equation}
 B=LDL^{\mathsf t}
 \label{eq:generic-symmetric-ldlt}
\end{equation}
defines inverse ring maps
\(\varphi:\mathscr A_k\to\mathscr B_k\) and
\(\psi:\mathscr B_k\to\mathscr A_k\), where
\[
 \varphi(b_{ij})=\sum_{a\leq\min(i,j)}\ell_{ia}d_a\ell_{ja},
 \qquad \varphi(\Delta_j)=\prod_{a=1}^jd_a,
\]
\[
 \psi(d_j)=\frac{\Delta_j}{\Delta_{j-1}},\qquad
 \psi(d_j^{-1})=\frac{\Delta_{j-1}}{\Delta_j},\qquad
 \psi(\ell_{ij})=
 \frac{\det B_{(1,\ldots,j-1,i),(1,\ldots,j)}}{\Delta_j}
 \quad(i>j).
\]
The row and column tuples in this minor are ordered as printed.
These maps induce inverse field maps
\[
 K_k=k(b_{ij}:i\leq j)
       \simeq k(\ell_{ij}:i>j)(d_1,\ldots,d_n).
\]
The form-coordinate map \(Y=L^{\mathsf t}X\) and inverse
\(X=L^{-\mathsf t}Y\) give the actual isometry
\(X^{\mathsf t}BX=\sum_i d_iY_i^2\).
All ring and form maps commute with coefficient change on this
specified open.
\end{lemma}

\begin{proof}
Each \(\Delta_j\) is nonzero, since it is one at the identity
matrix.  Every individual \(\Delta_j\) is a unit in the localization:
its inverse is the product of the other minors times the inverse
of their total product.  In \(\mathscr B_k\), the leading block of
\(LDL^{\mathsf t}\) is \(L_jD_jL_j^{\mathsf t}\), of determinant
\(d_1\cdots d_j\).  Thus the forward map is defined on the entire
localization and sends its inverted generator to
\(\prod_{a=1}^nd_a^{-(n-a+1)}\).

Construct the reverse map inside \(\mathscr A_k\), in column order,
by
\[
 r_j=b_{jj}-\sum_{a<j}\lambda_{ja}^{2}r_a,
 \qquad
 \lambda_{ij}=
 \frac{b_{ij}-\sum_{a<j}\lambda_{ia}r_a\lambda_{ja}}{r_j}
 \quad(i>j).
\]
The first formula uses only previously constructed columns.
Before dividing by the new \(r_j\), its leading block satisfies
\[
 B_{[j]}=
 \begin{pmatrix}L_{j-1}&0\\v&1\end{pmatrix}
 \begin{pmatrix}D_{j-1}&0\\0&r_j\end{pmatrix}
 \begin{pmatrix}L_{j-1}^{\mathsf t}&v^{\mathsf t}\\0&1\end{pmatrix},
 \qquad v=(\lambda_{j1},\ldots,\lambda_{j,j-1}).
\]
Its off-diagonal entries were imposed in the preceding columns;
its last diagonal entry is precisely the definition of \(r_j\).
Taking determinants gives
\(\Delta_j=\Delta_{j-1}r_j\), so the new pivot is the unit
\(r_j=\Delta_j/\Delta_{j-1}\).  The second formula is now legitimate
and imposes the remaining entries of column \(j\).
Induction proves the entire symmetric factorization.

For \(I=(1,\ldots,j-1,i)\), \(C=(1,\ldots,j)\), it gives
\(B_{I,C}=L_{I,[j]}D_{[j]}L_{[j]}^{\mathsf t}\).
The determinant of \(L_{I,[j]}\) is \(\lambda_{ij}\), by expansion
in its last column, with positive sign in the specified order.
Thus \(\det B_{I,C}=\lambda_{ij}\Delta_j\), proving the closed
minor formula.  This defines \(\psi\) on all \(d_j^{\pm1}\) and
\(\ell_{ij}\).
Starting with \(B\), the reconstruction returns every matrix
entry and hence every inverted determinant.  Starting with
independent \(\ell,d\), the leading determinant ratios and the
ordered minors return exactly \(d_j^{\pm1},\ell_{ij}\).
Therefore \(\psi\varphi=\operatorname{id}_{\mathscr A_k}\) and
\(\varphi\psi=\operatorname{id}_{\mathscr B_k}\) on their whole
rings, and passage to fraction fields gives the asserted field
maps.  In particular the pivot and triangular coordinates really
are algebraically independent.

For the form inverse write \(L=I+N_L\).  Since \(N_L\) is strictly
lower triangular, \(N_L^n=0\), and
\[
 U=L^{-1}=\sum_{r=0}^{n-1}(-N_L)^r.
\]
Multiplication by \(I+N_L\) on either side telescopes to the
identity.  Explicitly, for \(i>j\),
\[
 U_{ij}=\sum_{r=1}^{i-j}(-1)^r
 \sum_{j=i_0<i_1<\cdots<i_r=i}
       \ell_{i_ri_{r-1}}\cdots\ell_{i_1i_0},
 \qquad U_{ii}=1,\quad U_{ij}=0\ (i<j).
\]
Thus
\(Y_i=X_i+\sum_{j>i}\ell_{ji}X_j\) and
\(X_i=Y_i+\sum_{j>i}U_{ji}Y_j\) are inverse coordinate maps.
Substitution gives
\(\sum_i d_iY_i^2=X^{\mathsf t}LDL^{\mathsf t}X=X^{\mathsf t}BX\),
proving the isometry on the actual polynomial forms.
All formulas are polynomial or use the displayed inverted
minors, so commute with every permitted coefficient map.
\end{proof}

For the convention with independent polynomial coefficients
\(\sum_{i\leq j}c_{ij}X_iX_j\), the coefficient maps are
\(c_{ii}\mapsto b_{ii}\), \(c_{ij}\mapsto2b_{ij}\) for \(i<j\),
and inversely \(b_{ii}\mapsto c_{ii}\),
\(b_{ij}\mapsto c_{ij}/2\).  Both composites fix every coefficient;
extended by \(X_i\mapsto X_i\), they identify the two polynomials.
The leading-minor open is essential: the matrix
\(\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)\)
is invertible but has \(\Delta_1=0\), so these pivot formulas are
not coordinates on the entire nonsingular-matrix scheme.
When \(n=1\), no triangular variables occur, \(d_1=b_{11}\), and
the form change is the identity.

\subsection{Invariant coefficients and the actual residue inverse}
\label{sec:generic-shared-coefficient-inverse}

For any commutative \(\mathbb F_2\)-algebra \(H\) and
\(\epsilon\in H\), put
\[
 R_n(H,\epsilon)=H[t_1,\ldots,t_n]/(t_i^2+\epsilon t_i)_i,
 \qquad \Gamma_n(H,\epsilon)=R_n(H,\epsilon)^{\mathfrak S_n}.
\]
Let \(e_i=e_i(t)\), \(e_0=1\), and set \(e_i=0\) for \(i>n\).

\begin{lemma}[Invariant coefficients and generic characteristic classes]
\label{lem:generic-characteristic-coefficient-inverse}
The algebra \(\Gamma_n(H,\epsilon)\) has the free \(H\)-basis
\(e_0,\ldots,e_n\), with coefficient inverse extracting the
coefficient of \(t_1\cdots t_i\).  Its multiplication is
\begin{equation}
 e_ie_j=\sum_{\substack{0\leq r\leq\min(i,j)\\i+j-r\leq n}}
 \overline{\binom{i+j-r}{r}\binom{i+j-2r}{i-r}}
       \epsilon^r e_{i+j-r}.
 \label{eq:generic-coefficient-product}
\end{equation}
For \(H=H_k\), give each \(t_j\) degree one. Let \(q_K(X)=X^{\mathsf t}BX\),
\(a_i=w_i(q_K)\), \(a_0=1\), and let \(\iota_k:H_k\to H_{K_k}\)
be actual restriction.  There is an injective graded-ring map
\[
 A_k:\Gamma_n(H_k,\epsilon_k)\longrightarrow H_{K_k},
 \qquad \sum_i h_ie_i\longmapsto\sum_i\iota_k(h_i)a_i.
\]
Its image is exactly the algebra generated by these classes and
the coefficient image.  The explicit inverse on that image is
\[
 L_k(y)=\sum_{m=0}^n\Lambda_m(y)e_m,
\]
where the maps \(\Lambda_m:H^q(K_k)\to H_k^{q-m}\) are defined
by the ordered residues and specializations in the proof.
They satisfy
\(\Lambda_m(\iota_k(h)a_i)=\delta_{mi}h\) for every coefficient
\(h\).  In particular \(\Lambda_0\iota_k=\operatorname{id}_{H_k}\).
\end{lemma}

\begin{proof}
Monic quadratic division gives \(R_n(H,\epsilon)\) the unique
\(H\)-basis \(t_S\), \(S\subseteq[n]\).  The symmetric group
literally permutes that basis.  An invariant has coefficients
constant on all subsets of the same size, proving the basis and
its stated inverse without division by orbit sizes.  For a pair
of subsets of sizes \(i,j\) with intersection of size \(r\), the
product is \(\epsilon^rt_{S\cup T}\), with union of size
\(i+j-r\).  For a fixed union, choose its intersection and then
the part belonging only to the first subset.  This gives the
integer product of binomial coefficients in
\eqref{eq:generic-coefficient-product}; reducing the count modulo
two proves the formula over every \(H\), including rings with
zero divisors.  Associativity is inherited from the displayed
polynomial quotient.

In the pivot field, the actual isometry and Whitney rule give
\[
 a_i=e_i(\{d_1\},\ldots,\{d_n\}),\qquad
 \{d_j\}^2=\iota_k(\epsilon_k)\{d_j\}.
\]
Thus substituting \(t_j\mapsto\{d_j\}\) and using actual
coefficient pullback defines a ring map from \(R_n(H_k,\epsilon_k)\),
whose invariant restriction is the proposed \(A_k\).

Here are its coefficient detectors with their exact fields.
For any characteristic-zero field \(F\), an independent variable
\(z\), and \(c\in F\), Laurent expansion gives an injective field
map \(\jmath_c:F(z)\to F((T))\), \(z\mapsto c+T\).
Indeed every nonzero numerator and denominator has finite order
of vanishing, so neither Laurent series is zero.
Define the degree-preserving linear map
\[
 S_c:H^q(F(z))\to H^q(F),\qquad
 S_c(y)=\partial_T\bigl(\{T\}\smile\jmath_c^*y\bigr).
\]
The tensor hypothesis of Lemma~6.8.4 holds here. The coefficient module, its coinduced module and the quotient are all killed by two, so tensoring their sequence over \(\mathbb Z\) with any of our twists identifies it with itself by \(m\otimes 1\mapsto m\).
Thus the cup formula gives
\(\partial_T(\{T\}\smile\operatorname{res}h)=h\), since the mod-two valuation gives \(\partial_T\{T\}=1\).
This also proves the assertion in degree zero directly.
The same cup formula makes \(S_c\) an \(H_F\)-linear retraction of constant restriction.
For the specialization \(z=1\), the unit \(1+T\) has a square
root in \(F[[T]]\), obtained recursively from its constant term
one, since two is invertible.  Hence \(\jmath_1^*\{z\}=0\).
A cup monomial containing this factor is killed by \(S_1\);
a class independent of \(z\) is returned unchanged.
These are the only specialization properties required here.
The displayed operator uses \(\{T\}\); its difference from the
signed operator using \(\{-T\}\) is
\(\epsilon_F\smile\partial_T\jmath_c^*y\).
No assertion of multiplicativity on arbitrary ramified classes
is needed for the argument.

Put
\[
 F_r=k(\ell_{ij}:i>j)(d_{r+1},\ldots,d_n),\qquad
 F_{r-1}=F_r(d_r),\qquad F_0=K_k.
\]
The valuation ring at stage \(r\) is \(F_r[d_r]_{(d_r)}\),
with uniformizer \(d_r\), fraction field \(F_{r-1}\), and residue
field \(F_r\).  Let \(\delta_m=\partial_{d_m}\cdots\partial_{d_1}\),
with \(\delta_0=\operatorname{id}\) and negative target degrees zero.
After those first \(m\) residues, apply \(S_1\) successively to
\(d_{m+1},\ldots,d_n\), then \(S_0\) to the \(\ell_{ij}\) in
lexicographic order.  Their composite with \(\delta_m\) is
\(\Lambda_m:H^q(K_k)\to H_k^{q-m}\).
Every step treats the remaining variables as constants in its
displayed coefficient field, so all domains and targets match.
Each step is \(H_k\)-linear through actual restriction.

A squarefree diagonal monomial survives the first residue exactly
when it contains \(\{d_1\}\), which that residue removes.  Iterating
shows
\[
 \delta_m(a_i)=
 \begin{cases}
 e_{i-m}(\{d_{m+1}\},\ldots,\{d_n\}),&i\geq m,\\
 0,&i<m.
 \end{cases}
\]
The subsequent \(S_1\)'s kill every positive elementary monomial
and preserve \(e_0=1\); the remaining \(S_0\)'s preserve each
coefficient.  Thus
\(\Lambda_m(\iota_k(h)a_i)=\delta_{mi}h\).
For \(i=m=0\), this proves the coefficient injection and its
explicit left inverse.  For arbitrary \(i,m\), it proves that
the \(a_i\) are independent over that actual coefficient image.

The multiplication formula makes their \(H_k\)-span a subalgebra
containing all its stated generators, hence exactly the image
of \(A_k\).  For every tuple,
\(L_kA_k(\sum h_ie_i)=\sum h_ie_i\).
For an arbitrary element of the image, existence of its expansion
and the same detector identity give \(A_kL_k(y)=y\).
These are the two full-domain inverse composites.  Since \(A_k\)
is a bijective ring map onto its image, its inverse there is a
ring map.  No computation of all of \(H_{K_k}\) is asserted.
\end{proof}

The specialization stage is necessary for these coefficient
detectors over a nontrivial coefficient field.  Already for
\(n=2\), \(\partial_{d_1}(a_2)=\{d_2\}\ne0\), detected by the
next residue, whereas the required first detector satisfies
\(\Lambda_1(a_2)=0\).  The map \(S_1\) in the remaining variable
supplies that distinction.  Over \(k=\mathbb C\), the generated
algebra is also a proper part of the full field cohomology:
\(\{d_1-1\}\) has residue one at \(d_1=1\), while every degree-one
element of the generated algebra is a multiple of
\(a_1=\sum_i\{d_i\}\), whose residue there is zero.

\subsection{Several factors and triangular kernel coordinates}
\label{sec:generic-shared-kernel-coordinates}

For \(I\subseteq[n]\) put \(d(I)=\sum_{i\in I}i\), so \(d(\varnothing)=0\).
For \(I\ne\varnothing\) and \(1\leq m\leq\min(n,d(I))\), let
\[
 c_{I,m}=
 \overline{\sum_{r=0}^m(-1)^{m-r}\binom mr
                       \prod_{i\in I}\binom ri}.
\]
Expansion in the invariant algebra gives
\begin{equation}
 \prod_{i\in I}e_i=
 \sum_{m=1}^{\min(n,d(I))}
       c_{I,m}\epsilon^{d(I)-m}e_m.
 \label{eq:generic-multifactor-coefficients}
\end{equation}
To prove it, choose a subset \(S_i\) of size \(i\) for each
factor.  If their union has size \(m\), the total \(d(I)\)
occurrences reduce to \(\epsilon^{d(I)-m}t_{\cup S_i}\).
For a fixed union of size \(m\), inclusion-exclusion on its missing
elements counts exactly the displayed integer sum.  Equivalently,
the indicator for a family whose union is \(U\) is
\(\sum_{T:U\subseteq T\subseteq[m]}(-1)^{m-|T|}\), equal to one
when \(U=[m]\) and zero otherwise.  This proves all coefficients
before their reduction modulo two.

\begin{proposition}[The generic kernel over a characteristic-zero field]
\label{prop:generic-universal-kernel-coordinates}
Let \(n\geq2\),
\(X_k=\operatorname{Spec}k[b_{ij}:i\leq j][\det(B)^{-1}]\),
and \(j_k:\operatorname{Spec}K_k\to X_k\).
Let \(p_k:X_k\to\operatorname{Spec}k\), \(W_i=w_i(q)\),
and \(W_0=1\).  With
\[
 R_I=W_I+
 \sum_{m=1}^{\min(n,d(I))}
       c_{I,m}p_k^*(\epsilon_k^{d(I)-m})W_m\quad(|I|\geq2),
\]
one has
\[
 \operatorname{im}j_k^*\simeq\Gamma_n(H_k,\epsilon_k),\qquad
 \ker j_k^*=\bigoplus_{|I|\geq2}H_kR_I.
\]
The first map is \(A_k\), with inverse \(L_k\).
The inverse kernel coordinates extract the multifactor coordinates
of the universal squarefree coefficient map \(\nu_E\psi_E\).
The kernel is also the ideal generated by
\[
 Q_{ij}=W_iW_j+
 \sum_{\substack{0\leq r\leq\min(i,j)\\i+j-r\leq n}}
 \overline{\binom{i+j-r}{r}\binom{i+j-2r}{i-r}}
       p_k^*(\epsilon_k^r)W_{i+j-r},\quad1\leq i\leq j\leq n.
\]
The quotient inverse is \(\sum h_ie_i\mapsto[\sum p_k^*h_iW_i]\).
\end{proposition}

\begin{proof}
Theorem~\ref{thm:vector-bundle-universal-quadratic-ring} for the
trivial bundle over \(k\) gives the actual free basis \(W_I\)
and its inverse on all of \(H_{X_k}\).  Consequently the image
of generic restriction is precisely the algebra of the preceding
lemma.  Formula~\eqref{eq:generic-multifactor-coefficients} makes
each \(R_I\) a kernel element.
The change of basis fixing \(1,W_i\) and sending each multifactor
\(W_I\) to \(R_I\) is its own inverse: the added singleton terms
are fixed and are added twice.  This proves the new basis over
the whole coefficient ring.  For a class written in that basis,
its constant and singleton coefficients are exactly those
recovered by \(\Lambda_0,\ldots,\Lambda_n\) after restriction.
It lies in the kernel exactly when those coefficients vanish.
Reconstruction from multifactor coordinates is
\((h_I)\mapsto\sum p_k^*h_IR_I\).  Extraction recovers each
\(h_I\), since \(R_J\) has coefficient \(\delta_{IJ}\) at each
multifactor \(W_I\).  Conversely the vanishing remainder just
proved reconstructs every kernel element.  These are the two
inverse module composites, and the rank is \(2^n-n-1\).

The product formula puts every \(Q_{ij}\) in the kernel.
Modulo them, replacing a pair of positive-index factors by its
linear combination strictly decreases the number of such factors.
Thus every quotient class is represented by
\(p_k^*h_0+\sum_i p_k^*h_iW_i\).
The map \(e_i\mapsto[W_i]\), with the coefficient map fixed,
preserves products precisely by these relations.  It is inverse
to the induced quotient map to \(\Gamma_n\): one composite fixes
its entire coefficient basis, and the other fixes the coefficients
and all algebra generators.  Both are identities on their full
domains.  The ideal is therefore exactly the kernel, including
over coefficients with zero divisors.
\end{proof}
\section{The complex generic image and universal restriction}
\label{sec:universal-generic-restriction}
\label{sec:universal-restriction-packet}

For \(k=\mathbb C\), write \(K=\mathbb C(b_{ij}:i\leq j)\)
and \(q_K(X)=X^{\mathsf t}BX\).  Since \(H_{\mathbb C}=\mathbb F_2\)
and \(\epsilon_{\mathbb C}=0\), the shared coefficient calculation
has a particularly explicit finite image.

\begin{theorem}[The characteristic algebra of the generic symmetric form]
\label{thm:generic-symmetric-stiefel-whitney-image}
For every \(n\geq1\), the leading-minor-open coordinate maps,
closed ordered-minor inverse, and form isometry of
Lemma~\ref{lem:generic-pivot-coordinates} hold over \(\mathbb C\).
Put \(w_i=w_i(q_K)\), \(w_0=1\), and
\[
 E_n=\mathbb F_2[z_1,\ldots,z_n]/(z_i^2)_i,
 \qquad |z_i|=i.
\]
The actual map \(\rho:E_n\to H_K\), \(z_i\mapsto w_i\), has
image \(W_n\) with basis \(1,w_1,\ldots,w_n\) and multiplication
\[
 w_iw_j=
 \begin{cases}
 \overline{\binom{i+j}{i}}\,w_{i+j},&i+j\leq n,\\
 0,&i+j>n.
 \end{cases}
\]
Its kernel is the ideal \(J_n\) generated, for \(1\leq i,j\leq n\),
by \(z_iz_j+\overline{\binom{i+j}{i}}z_{i+j}\) when \(i+j\leq n\),
and by \(z_iz_j\) otherwise.
The algebra \(\mathcal A_n=\bigoplus_{i=0}^n\mathbb F_2e_i\)
with this same binomial multiplication is associative, and
\[
 \Phi:\mathcal A_n\xrightarrow{\sim}W_n,\qquad e_i\longmapsto w_i
\]
has inverse
\(y\mapsto\sum_{i=0}^n\mathcal R_i(y^{(i)})e_i\).
Here \(y^{(i)}\) is the degree-\(i\) component,
\(\mathcal R_0\) is its constant value, and \(\mathcal R_i\)
takes successive residues at \(d_1=0,\ldots,d_i=0\), ending in
\(H^0(\mathbb C(\ell,d_{i+1},\ldots,d_n))=\mathbb F_2\).
The quotient inverse is \(\sum c_ie_i\mapsto[c_0+\sum_{i\geq1}c_iz_i]\).

For every \(I\subseteq[n]\), put \(s(I)=\sum_{i\in I}i\) and
\(\gamma_I=\overline{s(I)!/\prod_{i\in I}i!}\), an integer
multinomial coefficient reduced modulo two.  With \(z_a=0\) for
\(a>n\), the elements
\[
 r_I=z_I+\gamma_Iz_{s(I)},\qquad |I|\geq2,
\]
form a basis of \(\ker\rho\).  The inverse extracts the multifactor
squarefree coefficients.  Thus \(\dim W_n=n+1\) and
\(\dim\ker\rho=2^n-n-1\).
\end{theorem}

\begin{proof}
\label{sec:proof-generic-symmetric-stiefel-whitney-image}
The coordinate and isometry assertions have their full ring and
form inverses in Lemma~\ref{lem:generic-pivot-coordinates}, including
the boundary \(n=1\).  Write \(\alpha_i=\{d_i\}\).
Since \(-1\) is a square in \(\mathbb C\), one has
\(\alpha_i^2=0\), and the actual isometry and Whitney rule give
\(w_i=e_i(\alpha)\).
Multiplying two elementary sums kills intersecting index sets;
for a fixed disjoint union of size \(i+j\), there are
\(\binom{i+j}{i}\) choices of its first part.  This proves the
product formula and its truncation. For \(i>0\), \(w_i^2=0\):
when \(2i\leq n\), complementation pairs the subsets of size
\(i\) in a set of size \(2i\), proving the middle binomial
coefficient even; otherwise the product is truncated.
Thus \(\rho\) is defined.

The multiplication on \(\mathcal A_n\) is associative directly.
When \(i+j+k\leq n\), the two coefficients are
\[
 \binom{i+j}{i}\binom{i+j+k}{i+j}
 =\frac{(i+j+k)!}{i!j!k!}
 =\binom{j+k}{j}\binom{i+j+k}{i}.
\]
This is an integer count of ordered three-part partitions before
reduction.  When the sum exceeds \(n\), both parenthesizations
are zero, either at the first product or at the second.  The
unit and zero-index cases follow from \(e_0e_i=e_i\).
The map \(E_n\to\mathcal A_n\), \(z_i\mapsto e_i\), factors
through \(J_n\).  Conversely \(e_i\mapsto[z_i]\), with
\(e_0\mapsto[1]\), preserves products exactly by the relations
defining \(J_n\).  One composite fixes the basis \(e_i\), and
the other fixes every quotient generator and coefficient.
Thus \(E_n/J_n\simeq\mathcal A_n\), with both stated inverses.

Lemma~\ref{lem:generic-characteristic-coefficient-inverse} gives
the injection of \(\mathcal A_n=\Gamma_n(\mathbb F_2,0)\) into
the actual field cohomology and its exact image.  On degree \(i\),
its detector \(\Lambda_i\) is precisely \(\mathcal R_i\): after
the \(i\) residues the remaining degree is zero, so subsequent
constant specializations fix that value.  The unique squarefree
term containing all \(d_1,\ldots,d_i\) gives
\(\mathcal R_i(w_i)=1\).  Therefore the displayed inverse returns
every coefficient of \(\sum c_iw_i\); reconstruction returns
every element of \(W_n\).  It is a ring inverse on this image by
the product table, or as the inverse of the bijective ring map.
The factorization through the injective \(\Phi\) proves that the
ideal kernel is exactly \(J_n\).

\phantomsection\label{sec:generic-symmetric-kernel-basis}
For explicit arbitrary coordinates, write the unique squarefree
polynomial \(P=\sum_Ip_Iz_I\).  Put \(\gamma_\varnothing=1\) and
\[
 c_k(P)=\sum_{I:s(I)=k}p_I\gamma_I\quad(0\leq k\leq n).
\]
Successively multiplying the elementary image generators shows
\(\rho(z_I)=\gamma_Iw_{s(I)}\) if \(s(I)\leq n\), and zero
otherwise.  The coefficient is the number of ordered disjoint
blocks of sizes \(i\), \(i\in I\); when a cumulative size exceeds
\(n\), truncation gives zero.  Thus the quotient coordinate map is
\([P]\mapsto\sum c_k(P)e_k\), whose inverse is the printed linear
representative in \(1,z_1,\ldots,z_n\).
One composite returns every \(c_k\), since a singleton has
\(\gamma_{\{k\}}=1\); the other returns \([P]\) by this product
reduction.  The same coefficients are
\(\mathcal R_k((\rho P)^{(k)})\).

Inside \(E_n\), the exact triangular identity is
\[
 P=c_0(P)+\sum_{k=1}^nc_k(P)z_k
       +\sum_{|I|\geq2}p_Ir_I.
\]
Its multifactor coefficients are the original \(p_I\), and each
singleton correction appears twice, leaving its original singleton
coefficient.  It follows that
\[
 \mathcal A_n\oplus\bigoplus_{|I|\geq2}\mathbb F_2f_I
       \longleftrightarrow E_n,\qquad
 ((c_k),(p_I))\longmapsto c_0+\sum_{k=1}^nc_kz_k+\sum_Ip_Ir_I
\]
has inverse \(P\mapsto((c_k(P)),(p_I)_{|I|\geq2})\), with
\(|f_I|=s(I)\).  The identity proves one composite; the zero
quotient coordinates and the distinct multifactor coefficients
of the \(r_I\) prove the other.  Restriction to \(\ker\rho\)
gives the claimed kernel basis and its inverse.  For \(n=1\),
there are no multifactor subsets, so that kernel is zero.
\end{proof}

\subsection{Binary image coordinates and the integral-to-complex section}

For this subsection let \(n\geq2\),
\(S=\operatorname{Spec}\mathbb Z[1/2]\),
\(\mathcal X_n=\operatorname{Spec}\mathbb Z[1/2][b_{ij},\det(B)^{-1}]\),
and \(X_n=\mathcal X_n\times_S\operatorname{Spec}\mathbb C\).
Let
\[
 \operatorname{Spec}K\xrightarrow{j}X_n
       \xrightarrow{\beta}\mathcal X_n,\qquad\alpha=\beta j,
\]
be the maps induced by the literal coefficient inclusions.
Write \(W_i=w_i(\mathcal q_n)\), \(v_i=\beta^*W_i\),
\(a_i=j^*v_i\), and \(W_0=v_0=a_0=1\).
Let \(\Theta:E_n\xrightarrow{\sim}H_{X_n}\) be the actual complex
ring map of Corollary~\ref{thm:complex-universal-quadratic-cohomology},
now writing its polynomial generators as \(u_i\).

\begin{theorem}[Universal restriction and binary image coordinates]
\label{thm:universal-generic-restriction}
One has \(j^*\Theta=\rho\).  With
\(r_I=u_I+\gamma_Iu_{s(I)}\), \(u_a=0\) for \(a>n\),
\[
 \ker j^*=\bigoplus_{|I|\geq2}\mathbb F_2\Theta(r_I),\qquad
 \operatorname{im}j^*=\bigoplus_{i=0}^n\mathbb F_2a_i.
\]
The dimensions are \(2^n-n-1\) and \(n+1\), and the quotient
inverse is
\(\sum c_ia_i\mapsto[c_0+\sum_{i\geq1}c_iu_i]\).
The ideal \(J_n=\ker\rho\) may be generated using just \(i<j\)
in the pair relations, since its diagonal pair relations are
already zero in \(E_n\).

Let \(2^m\leq n<2^{m+1}\), and define
\[
 T_n=\mathbb F_2[y_0,\ldots,y_m]\Big/
 \left(y_r^2,\ \prod_{r\in R}y_r:
                    \sum_{r\in R}2^r>n\right),
 \qquad |y_r|=2^r.
\]
The map \(\chi:T_n\xrightarrow{\sim}\operatorname{im}j^*\),
\(y_r\mapsto a_{2^r}\), has inverse
\(\xi(a_i)=\prod_{r\in\operatorname{bits}(i)}y_r\),
\(\xi(1)=1\), extended linearly.

The map \(\beta^*\) is surjective, with prescribed graded linear
section
\[
 \sigma\left(\Theta\left(\sum_Ic_Iu_I\right)\right)
       =\sum_Ic_IW_I.
\]
Put \(V_n=\ker\beta^*\).  The maps
\[
 z\longmapsto(z+\sigma\beta^*z,\beta^*z),\qquad
 (k,x)\longmapsto k+\sigma x
\]
are inverse graded linear maps
\(H_{\mathcal X_n}\leftrightarrow V_n\oplus H_{X_n}\).
For \(\widetilde r_I=\sigma\Theta(r_I)
=W_I+\gamma_IW_{s(I)}\), with \(W_a=0\) for \(a>n\),
\[
 \ker\alpha^*=V_n\oplus
          \bigoplus_{|I|\geq2}\mathbb F_2\widetilde r_I,
 \qquad\operatorname{im}\alpha^*=\operatorname{im}j^*.
\]
The inverse coordinates are printed in the proof.  The definition
of \(V_n\) is retained; its additional arithmetic description is
given separately by Corollary~\ref{thm:integral-universal-cohomology-ring}.
\end{theorem}

\begin{proof}
\label{sec:proof-universal-generic-restriction}
The map for \(\beta\) sends a coefficient \(a/2^r\) to that
complex number and fixes every matrix variable; the map for \(j\)
is \(f\det(B)^{-r}\mapsto f/\det(B)^r\).
The determinant is nonzero, as its diagonal monomial has
coefficient one.  Thus these are actual coefficient maps on the
specified localizations.  Extension of scalars on the free module
sends its standard basis to the same basis, with inverse
\((x_i)\mapsto\sum_ix_i\otimes e_i\); both composites fix all
coordinates.  The forms retain the same matrix.  Naturality
therefore gives the classes in the statement, and
\(j^*\Theta=\rho\) on every generator and coefficient.
The preceding theorem transports the kernel, image, ideal, and
quotient inverse.  Explicitly, the image tuple has coefficients
\(c_i=\mathcal R_i(y^{(i)})\), and reconstruction yields \(y\).
For a quotient class, subtracting its singleton representative
has zero restriction and lies in \(J_n\), proving the other
composite.  On a kernel element, apply \(\Theta^{-1}\) and extract
the multifactor coefficients; reconstruction by \(\Theta(r_I)\)
returns it by the triangular identity.  This proves both inverse
kernel-coordinate maps on their full domains.

For the binary presentation, the characteristic-two identity
\[
 (1+t)^N=\prod_{r\in\operatorname{bits}(N)}(1+t^{2^r})
\]
and uniqueness of binary expansion show that
\(\binom{i+j}{i}\) is odd exactly when the binary digits of
\(i\) and \(j\) are disjoint.  Indeed its coefficient is one
exactly when the digits of \(i\) are a subset of those of
\(i+j\); subtraction then removes them without borrowing and
leaves the disjoint digits of \(j\).  Conversely disjoint digits
add without carrying.  Hence a product of the \(a_{2^r}\) for
distinct \(r\) is \(a_{\sum2^r}\) up to the rank bound and zero
above it.  Repeated factors square to zero.  The defining ideal
of \(T_n\) is therefore killed, so \(\chi\) is a ring map.
The reverse assignment respects products: overlapping digit sets
give a square, disjoint digit sets below the bound give their
union monomial, and those above the bound give a defining zero
monomial.  These are exactly the three cases of the image product.
Thus \(\xi\) is a ring map.  The composite \(\chi\xi\) fixes each
\(a_i\), including the unit, and \(\xi\chi\) fixes every \(y_r\).
Both composites are identities on the entire algebras.

The complex squarefree basis makes \(\sigma\) well defined and
graded linear.  Pullback sends \(W_I\) to \(\Theta(u_I)\), so
\(\beta^*\sigma=\operatorname{id}\) on every coefficient tuple.
For any \(z\), the first component
\(z+\sigma\beta^*z\) lies in \(V_n\), since its pullback is
\(\beta^*z+\beta^*z=0\).
For \(k\in V_n\) and \(x\in H_{X_n}\), the first composite is
\[
 (k+\sigma x+\sigma(\beta^*k+\beta^*\sigma x),
      \beta^*k+\beta^*\sigma x)=(k,x).
\]
The other is \(z+\sigma\beta^*z+\sigma\beta^*z=z\).
These are identities of graded vector spaces.

Since \(\alpha^*=j^*\beta^*\), an element \(z\in\ker\alpha^*\)
has \(\beta^*z=\sum_{|I|\geq2}c_I\Theta(r_I)\), with the unique
kernel coefficients already specified.  Consequently
\[
 z=(z+\sigma\beta^*z)+\sum_{|I|\geq2}c_I\widetilde r_I.
\]
The explicit inverse to reconstruction
\((k,(c_I))\mapsto k+\sum_Ic_I\widetilde r_I\) is
\[
 z\longmapsto
 \left(z+\sigma\beta^*z,
   \bigl([u_I]\Theta^{-1}(\beta^*z)\bigr)_{|I|\geq2}\right).
\]
For a reconstructed tuple, the first component returns \(k\)
and the multifactor coefficients return each \(c_I\).
For an arbitrary kernel element, the preceding decomposition
reconstructs \(z\).  Thus both composites are identities and
the sum is direct.  Finally \(\beta^*\) is surjective, giving
\(\operatorname{im}\alpha^*=j^*(\operatorname{im}\beta^*)
=\operatorname{im}j^*\).
\end{proof}

For \(n=2\), \(\ker j^*\) is the nonzero line
\(\mathbb F_2v_1v_2\), and
\(T_2=\mathbb F_2[y_0,y_1]/(y_0^2,y_1^2,y_0y_1)\).
Thus the upper-bound monomial relation is necessary even when
the two binary digit sets are disjoint.
For \(n=3\), a basis of \(\ker j^*\) is
\(v_1v_2+v_3,v_1v_3,v_2v_3,v_1v_2v_3\), and
\(T_3=\mathbb F_2[y_0,y_1]/(y_0^2,y_1^2)\), with \(a_3=a_1a_2\).
The section \(\sigma\) is asserted only to be linear.
In fact it is not a ring map: the integral relation is
\(W_1^2=p_S^*\epsilon_S W_1\ne0\), whereas \(v_1^2=0\).
The nonzero assertion follows from the integral squarefree basis
and \(\epsilon_S\ne0\), detected by restriction to the real field.

\section{Rational universal classes and their generic image}
\label{sec:rational-universal-restriction}
\label{sec:rational-universal-packet}

Let \(n\geq2\), \(X=X_{\mathbb Q}\),
\(K=\mathbb Q(b_{ij}:i\leq j)\),
\(p:X\to\operatorname{Spec}\mathbb Q\),
and \(j:\operatorname{Spec}K\to X\).
Write \(\mathcal H=H_{\mathbb Q}\), \(\epsilon=\{-1\}\),
\(W_i=w_i(q)\), \(a_i=j^*W_i\), and
\(\iota=(pj)^*:\mathcal H\to H_K\).

\begin{lemma}[The actual rational cohomology module]
\label{lem:rational-universal-module}
The prescribed cup-product map
\[
 \mathcal M:\bigoplus_{I\subseteq[n]}\mathcal H[-d(I)]
       \xrightarrow{\sim}H_X,
 \qquad (h_I)\longmapsto\sum_Ip^*h_IW_I
\]
is an isomorphism of graded \(\mathcal H\)-modules.
Its inverse is \(\nu_E\psi_E\) from the universal bundle theorem,
and is also the finite Leray-filtration procedure in the proof.
\end{lemma}

\begin{proof}
\label{sec:proof-rational-universal-module}
Apply Theorems~\ref{thm:vector-bundle-universal-quadratic-ring}
and~\ref{thm:vector-bundle-universal-relative-basis} to the trivial
bundle over \(\operatorname{Spec}\mathbb Q\).
They prove the displayed actual map, with both inverse composites,
and the derived class-map splitting before cohomology is taken.
The Leray spectral sequence \cite[Tags 03QC and 0732]{Stacks} gives a finite decreasing
filtration \(F^sH^r(X)\), \(0\leq s\leq r+1\), ending in zero.
The finite direct sum of shifted constant sheaves has zero
differentials between summands.  The actual derived isomorphism
identifies its \(E_2\)-page with the target page, so all later
differentials vanish and
\[
 \operatorname{gr}_F^sH^r(X)
       \simeq\bigoplus_{d(I)=r-s}\mathcal H^s,
 \qquad [p^*hW_I]\longleftrightarrow h
       \text{ in its specified coordinate}.
\]
Given \(z_0=z\in H^r(X)\), for \(s=0,\ldots,r\) take the unique
coordinates \((h_I)_{d(I)=r-s}\) of its current remainder in
\(F^s/F^{s+1}\), and set
\(z_{s+1}=z_s-\sum_{d(I)=r-s}p^*h_IW_I\).
The remainder lies in \(F^{s+1}\) by the displayed graded map;
the final remainder is zero.  Telescoping reconstructs \(z\).
Starting from a given tuple, each step recovers precisely its
coordinates of the prescribed base degree, proving the other
composite.  The finite procedure is therefore \(\mathcal M^{-1}\),
which equals \(\nu_E\psi_E\) by uniqueness.
The filtration is finite in each total degree even though \(\mathcal H\) need not be bounded.
\par The earlier proof by GPT-6 Astra (OpenAI), ChatGPT Pro mode, uses the Hochschild--Serre spectral sequence for the tower of finite Galois extensions of \(\mathbb Q\) \cite[Theorem~14.9 and Remark~14.10, pp.~96--97]{MilneEtale2013C8}. Field base change applies since \(X\) is affine of finite type and two is invertible \cite[Tags 0F1C and 0F0B]{Stacks}. After embedding \(\overline{\mathbb Q}\) in \(\mathbb C\), the complex basis thus gives the geometric basis. Each basis element is the restriction of a global \(W_I\), hence is fixed by Galois and survives. Every second-page term is a sum of products of these elements with classes in the base row. No differential leaves that row, so the product rule gives zero on every page, inductively. The products \(p^*h_I W_I\) lift the resulting graded coordinates, giving exactly the subtraction procedure above.
\end{proof}

\subsection{Invariant image, kernel, and complex specialization}
\label{sec:rational-generic-invariant-algebra}

\begin{theorem}[Rational universal classes and their generic image]
\label{thm:rational-universal-restriction}
The full cohomology module is the preceding \(\mathcal M\), free
on the \(2^n\) classes \(W_I\).
The coefficient map \(\iota\) is injective, with left inverse
\(\Lambda_0\) of Lemma~\ref{lem:generic-characteristic-coefficient-inverse}.
The invariant algebra
\[
 \Gamma_n=\left(
 \mathcal H[t_1,\ldots,t_n]/(t_i^2+\epsilon t_i)_i
 \right)^{\mathfrak S_n}
\]
has \(\mathcal H\)-basis \(e_0,\ldots,e_n\) and multiplication
\eqref{eq:generic-coefficient-product}.  The actual map
\[
 \mathcal A:\Gamma_n\xrightarrow{\sim}\operatorname{im}j^*,
 \qquad\sum_i h_ie_i\longmapsto\sum_i\iota(h_i)a_i
\]
has inverse \(x\mapsto\sum_i\Lambda_i(x)e_i\), with the exact
ordered field coordinates, residues, and specializations printed
in the shared calculation.
For \(|I|\geq2\), define
\[
 R_I=W_I+
 \sum_{m=1}^{\min(n,d(I))}
       c_{I,m}p^*(\epsilon^{d(I)-m})W_m,
\]
where
\[
 c_{I,m}=
 \overline{\sum_{r=0}^m(-1)^{m-r}\binom mr\prod_{i\in I}\binom ri}.
\]
Equivalently this is the parity of the families of subsets of
\([m]\), of respective sizes \(i\), whose union is \([m]\).
The kernel is
\[
 \ker j^*=\bigoplus_{|I|\geq2}\mathcal H R_I,
\]
with inverse coordinates the multifactor coordinates of
\(\mathcal M^{-1}\).  Thus the free module ranks of kernel and
image are \(2^n-n-1\) and \(n+1\), respectively.
Under \(b:X_{\mathbb C}\to X\), put \(v_i=b^*W_i\).  Then
\[
 b^*R_I=
 \begin{cases}
 \displaystyle v_I+
       \overline{\frac{d(I)!}{\prod_{i\in I}i!}}v_{d(I)},&d(I)\leq n,\\
 v_I,&d(I)>n.
 \end{cases}
\]
These are exactly the complex kernel basis above, and the actual
field-coefficient square commutes with the two generic restrictions.
\end{theorem}

\begin{proof}
\label{sec:proof-rational-universal-restriction}
The module assertion and its coefficient inverse were proved in
the preceding lemma.  The pivot-coordinate ring maps over
\(\mathbb Q\), including both localization inverses and the
actual isometry, are the \(k=\mathbb Q\) instance of
Lemma~\ref{lem:generic-pivot-coordinates}; hence its field classes
are exactly these \(a_i\).
Lemma~\ref{lem:generic-characteristic-coefficient-inverse} gives
\(\Lambda_i(\iota(h)a_j)=\delta_{ij}h\) for every coefficient,
so proves the coefficient injection and both inverse image maps
on their full domains.  The module basis makes the image of
actual restriction precisely that generated algebra: a class
\(\sum_Ip^*h_IW_I\) restricts to
\(\mathcal A(\sum_Ih_I\prod_{i\in I}e_i)\), and conversely
\(\mathcal A(\sum h_ie_i)=j^*(\sum p^*h_iW_i)\).
These are the two inclusions through actual maps.

The inclusion-exclusion proof of
\eqref{eq:generic-multifactor-coefficients} is the stated exact
set-count formula.  Proposition~\ref{prop:generic-universal-kernel-coordinates}
gives the triangular basis change, so the kernel maps are explicitly
\[
 (h_I)_{|I|\geq2}\longmapsto\sum_Ip^*h_IR_I,
 \qquad
 z\longmapsto\operatorname{pr}_{|I|\geq2}\mathcal M^{-1}(z).
\]
Each \(R_J\) has multifactor coefficient \(\delta_{IJ}\), proving
extraction after reconstruction is the identity.  For an arbitrary
kernel element, its remaining singleton and constant coefficients
are forced by \(\Lambda_0,\ldots,\Lambda_n\) to vanish in the new
basis, proving reconstruction after extraction is the identity.
This establishes freeness over the specified actual ring, including
its zero divisors, and the two ranks by counting the basis indices.

Finally the maps
\(\mathbb Q[b_{ij},\det(B)^{-1}]\to
\mathbb C[b_{ij},\det(B)^{-1}]\) and
\(\mathbb Q(b_{ij})\to\mathbb C(b_{ij})\) fix each variable.
Both orders of coefficient extension and fraction inclusion have
the same numerator and denominator, proving the commutative square
of actual scheme maps.  The standard-basis scalar extension maps
and their inverse coordinate maps preserve \(B\), so characteristic
classes and restrictions commute as stated.
The coefficient map \(\mathcal H\to H_{\mathbb C}=\mathbb F_2\)
is augmentation; in particular \(\epsilon\) maps to zero.
Thus every correction with \(m<d(I)\) disappears.
If \(d(I)>n\), these are all corrections.  If \(d(I)\leq n\),
the remaining families counted by \(c_{I,d(I)}\) have total
cardinality equal to their union size, hence are disjoint labeled
partitions into parts of sizes \(i\), \(i\in I\).
Their integer number is \(d(I)!/\prod_{i\in I}i!\), by successive
choices of those parts.  This proves the displayed pullback of
every kernel basis vector, with no factorial inversion in
\(\mathbb F_2\).  The equality of the two restriction composites
then follows from the coefficient square already proved.
\end{proof}
\section{Arithmetic coefficients and the integral generic restriction}
\label{sec:arithmetic-coefficients-and-generic-restriction}

We put
\[
 R=\mathbb Z[1/2],\qquad S=\operatorname{Spec}R,\qquad
 H_S=H^*_{\mathrm{\acute et}}(S,\mathbb F_2),\qquad
 H_{\mathbb Q}=H^*_{\mathrm{\acute et}}(\mathbb Q,\mathbb F_2).
\]
Here \(j:\operatorname{Spec}\mathbb Q\to S\) denotes the generic point of the base. We will use \(\jmath\) for the generic point of the family.
Write \(\epsilon=\{-1\}\) and \(\kappa=\{2\}\) for the Kummer classes on \(S\).
The isomorphism of coefficient sheaves is
\(a\mapsto(-1)^a:\mathbb F_2\to\mu_2\).
Its inverse reads the idempotent \((1-z)/2\)
for \(z^2=1\), as proved in the preceding
integral calculation.  We retain its tensor
and dual identifications, which commute with
every pullback used here.

\subsection{The real coefficient maps in all degrees}
\label{sec:arithmetic-real-coefficient-calculation}

Write \(G=\operatorname{Gal}(\mathbb C/\mathbb R)
=\{1,s\}\), with \(s\) complex conjugation.
The field \'etale/Galois comparison identifies
cohomology over \(\mathbb R\) with group
cohomology for the actual action on the
geometric stalk.
For a discrete \(G\)-module \(M\), the
corresponding sheaf sends an \'etale scheme
\(Y\) to the equivariant maps from \(Y(\mathbb C)\)
to \(M\), with the usual sheaf extension.
The inverse takes the geometric stalk with its
descent action.  Evaluation on that stalk
and descent of these equivariant sections
give the two inverse functors.
Global sections correspond to invariants,
and their derived functors give the
cohomology comparison and preserve
the specified cup products.
\sourcecredit{We use the field comparison
\cite[Lemmas~59.59.1 and~59.59.2, tags~04JQ and~03QU]
{Stacks}, in the scope already checked.
The following resolution computes the groups
and the class under that comparison.}

For the trivial \(\mathbb F_2\)-module, the
normalized bar resolution has in degree \(r\)
the single free \(\mathbb F_2[G]\)-generator
\([s|\cdots|s]\).
All internal products \(ss=1\) give
degenerate terms, and the two endpoint
terms give multiplication by \(1+s\).
The sequence with this differential and
the augmentation is exact:
in \(\mathbb F_2[G]\) both the kernel and
image of multiplication by \(1+s\)
are the span of \(1+s\), and the
augmentation kernel is that same span.
Applying \(\operatorname{Hom}_G(-,\mathbb F_2)\)
gives zero differentials and one copy
of \(\mathbb F_2\) in every degree.
The normalized cup formula evaluates
the product of the degree-\(p\) and
degree-\(q\) cochains taking value \(1\)
on their generators as \(1\) on the
degree-\((p+q)\) generator.
The Kummer cover for \(-1\) has a
root \(i\), with \(s(i)=-i\);
its sign cocycle takes value \(1\)
on \(s\).  Consequently the actual
coefficient ring and its inverse
coordinates are
\[
 H^*(\mathbb R,\mathbb F_2)
       =\mathbb F_2[\epsilon_{\mathbb R}],
 \qquad
 \lambda\,\epsilon_{\mathbb R}^r
       \longleftrightarrow\lambda\in\mathbb F_2 .
\]
The forward map is the represented cup
power, and the reverse reads the
value on the displayed normalized
bar generator.  Both composites
fix that coefficient.

We will also need the positive-degree
cohomology of \(\mathbb G_m\) over
\(\mathbb R\).
Use the integral periodic resolution
whose differentials alternate \(s-1\)
and \(1+s\).
For \(a+bs\in\mathbb Z[G]\), the kernel
of \(s-1\) is the span of \(1+s\),
and the kernel of \(1+s\) is the span
of \(s-1\).  These are the images of
the preceding alternating maps;
the augmentation has the same
kernel as required.  This verifies
the resolution directly.
For the module \(\mathbb C^\times\),
the cochain maps are therefore
\[
 z\longmapsto\overline z/z,\qquad
 z\longmapsto z\overline z .
\]
The norm has image \(\mathbb R_{>0}\).
Every positive real number is the norm
of its positive square root.
Its kernel is the unit circle, which
is also the image of
\(z\mapsto\overline z/z\): for a unit
complex number \(w\), choose a unit
root \(z\) with \(z^2=w^{-1}\).
Thus
\[
 H^{2a+1}(\mathbb R,\mathbb G_m)=0\quad(a\geq0),
 \qquad
 H^{2a}(\mathbb R,\mathbb G_m)
     =\mathbb R^\times/\mathbb R_{>0}
           \simeq\mathbb Z/2\quad(a\geq1).
\]
The inverse of the last identification
sends \(b\in\mathbb F_2\) to the class
of \((-1)^b\); its forward map is the
sign bit.  Their composites are identities.

In degree \(2\), this is the real Brauer
group.  The nontrivial class is represented
by the normalized cocycle taking value
\(-1\) at \((s,s)\).
Under the coefficient inclusion
\(\mu_2\hookrightarrow\mathbb C^\times\),
the cup cocycle for
\(\epsilon_{\mathbb R}^2\) is exactly
this cocycle.
The invariant on \(\operatorname{Br}(\mathbb R)\)
sends its nonzero element to \(1/2\) in
\(\mathbb Q/\mathbb Z\).
Equivalently it sends the sign class \(b\)
to \(b/2\); this specifies its inverse
on the subgroup \(\{0,1/2\}\).

The real terms in the arithmetic source
below use Tate cohomology.
The complete periodic resolution extends
the just displayed ordinary resolution
to negative degrees.  Its comparison
with the ordinary resolution is the
identity in the positive-degree part.
Thus Tate and ordinary cohomology,
and the restriction maps into them,
are canonically identified in every
positive degree used below.
The Tate group in degree \(0\) is
the quotient by norms; when it occurs
as a periodic expression for a higher
even degree in the source, it is the
same sign quotient computed above.
This specifies the maps at that convention.

\subsection{Units, the Picard group, and the Kummer coordinates}
\label{sec:arithmetic-units-and-kummer}

Every ideal of \(R\) is principal.
For an ideal \(I\), set \(J=I\cap\mathbb Z\).
An element \(a/2^k\in I\) has
\(a=2^k(a/2^k)\in J\).
Conversely every element of \(J\),
divided by a power of \(2\), lies in
\(I\).  Hence \(I=JR\).
The ideal \(J\) of \(\mathbb Z\) is
principal, proving the assertion.

An invertible \(R\)-module embeds in
its one-dimensional rational vector
space after choosing a rational basis,
since it is projective and torsion free.
Its image is a finitely generated
fractional ideal.  Multiplication by
a common nonzero denominator turns it
into an ideal of \(R\), which is
principal by the preceding calculation.
Dividing its generator by that
denominator gives a generator of the
fractional ideal.  The resulting
multiplication map \(R\to L\) and
the coefficient map in that generator
are inverse.  Thus every line bundle
is trivial and
\[
 \operatorname{Pic}(S)=0.
\]

The units are precisely
\[
 R^\times=\{(-1)^a2^m:a\in\{0,1\},\ m\in\mathbb Z\}.
\]
Indeed an equation
\((u/2^k)(v/2^\ell)=1\), with
\(u,v\in\mathbb Z\), implies
\(uv=2^{k+\ell}\); the integer
factors have no odd prime factor.
Conversely the displayed elements
have displayed inverses.
Their sign and ordinary rational
valuation \(\nu_2\) determine
\(a\) and \(m\) uniquely.
Such a unit is a square in \(R^\times\)
exactly when \(a=0\) and \(m\) is even.
The forward and inverse square-class
maps are therefore
\[
 R^\times/R^{\times2}\longrightarrow\mathbb F_2^2,
 \quad u\longmapsto(s(u),\nu_2(u)\bmod2),
 \qquad
 (a,b)\longmapsto[(-1)^a2^b].
\]
Multiplication adds both coordinates.
Both composites are identities,
the second because the difference
of the two exponents of \(2\) is even.

The Kummer sequence
\[
 1\longrightarrow\mu_2\longrightarrow\mathbb G_m
       \xrightarrow{(\cdot)^2}\mathbb G_m
                                      \longrightarrow1
\]
is exact on the small \'etale site:
for a unit \(u\), adjoining a root of
\(Z^2-u\) is an \'etale cover, since
\(2Z\) is a unit there.
Its cohomology sequence and
\(\operatorname{Pic}(S)=0\) give
the actual isomorphism
\[
 H_S^1=R^\times/R^{\times2}
       =\mathbb F_2\epsilon\oplus\mathbb F_2\kappa .
\]
The isomorphism sends a unit to its
square-root torsor; its inverse
uses exactly the sign and valuation
coordinates above.
The source of the Picard term and
the cohomology connecting map retain
their usual meanings
\cite[Lemma~59.28.1, Tag~03PL, and Theorem~59.24.1, Tag~03P8]
{Stacks}.
Connectedness of \(S\), which follows
from \(R\) being a domain, also gives
\(H_S^0=\mathbb F_2\), with the unit
as its coefficient basis.

\subsection{Arithmetic maps for the multiplicative group}
\label{sec:arithmetic-gm-maps}

For this subsection write
\[
 G^r(Y)=H^r_{\mathrm{\acute et}}(Y,\mathbb G_m),\qquad
 K_2^h=\operatorname{Frac}(\mathbb Z_{(2)}^h).
\]
The local field in this notation is the fraction
field of the henselization.
The maps to \(S\) factor through the specified
inclusions
\(\mathbb Q\hookrightarrow K_2^h\) and
\(\mathbb Q\hookrightarrow\mathbb R\).
These are the actual morphisms underlying the
local restrictions in what follows.

We use the canonical invariant
\[
 \operatorname{inv}_2:\operatorname{Br}(K_2^h)
                              \xrightarrow{\ \sim\ }\mathbb Q/\mathbb Z.
\]
Here is its precise sourced composition.
Put \(L=(K_2^h)^{\mathrm{un}}\) and
\(G_0=\operatorname{Gal}(L/K_2^h)
      =\operatorname{Gal}(\overline{\mathbb F}_2/\mathbb F_2)\),
with Frobenius \(F:a\mapsto a^2\).
The maps are
\[
 \operatorname{Br}(K_2^h)
  \xrightarrow{\operatorname{inf}^{-1}}H^2(G_0,L^\times)
  \xrightarrow{\nu_2}H^2(G_0,\mathbb Z)
  \xrightarrow{\delta^{-1}}H^1(G_0,\mathbb Q/\mathbb Z)
  \xrightarrow{\chi\mapsto\chi(F)}\mathbb Q/\mathbb Z.
\]
Inflation is the isomorphism supplied by the
vanishing of \(\operatorname{Br}(L)\);
the valuation map is the isomorphism in the
cited lemma.  Its underlying valuation
sequence has the \(G_0\)-equivariant
section \(m\mapsto2^m\).
The map \(\delta\) is the connecting map
for
\(0\to\mathbb Z\to\mathbb Q\to\mathbb Q/\mathbb Z\to0\).
Positive continuous cohomology of the trivial
module \(\mathbb Q\) vanishes: a continuous
cochain has finite image and factors through
a finite quotient, where averaging is
available over \(\mathbb Q\).
This gives the indicated inverse to \(\delta\).
Evaluation at \(F\) is an isomorphism:
its inverse sends \(a\in\mathbb Q/\mathbb Z\)
to the continuous character taking \(F\)
to \(a\), factoring through the finite
cyclic quotient of its order.
Evaluation and that character construction
are inverse on both sides.
The inverse invariant is the reverse
composition of these specified isomorphisms.
\sourcecredit{The precise local hypotheses,
the vanishing and inflation step, and the
valuation isomorphism are
\cite[I, Appendix~A, Proposition~A.1 and
Lemma~A.2, pp.~127--128]{MilneADT2006C7}.
The residue field here is the finite field
\(\mathbb F_2\), with the stated Frobenius.
The proof uses the cited lifting
of Azumaya algebras as a dependency.
We use this result on the displayed henselian
field itself.}

Apply the global calculation with
\(U=S\subset\operatorname{Spec}\mathbb Z\).
The absent places are
\(\Sigma=\{2,\infty\}\).
It gives the actual exact sequence
\[
 0\longrightarrow G^2(S)
   \xrightarrow{\ell}
     \operatorname{Br}(K_2^h)\oplus\operatorname{Br}(\mathbb R)
   \xrightarrow{\operatorname{inv}_2+\operatorname{inv}_{\mathbb R}}
       \mathbb Q/\mathbb Z
   \longrightarrow G^3(S)\longrightarrow0
\]
and the restriction isomorphisms
\[
 G^r(S)\xrightarrow{\ \sim\ }G^r(\mathbb R)
                         \qquad(r\geq4).
\]
The components of \(\ell\) are the local
pullbacks just specified.
\sourcecredit{These are
\cite[II, Proposition~2.1 and Remark~2.2(a),
pp.~163--165]{MilneADT2006C7}.
The conventions at the start of II, Section~2
use henselizations at nonarchimedean places
and Tate groups at real places.
Their positive-degree comparison with the
ordinary groups has been specified above.
The generic-point and local-restriction maps in that proof
establish the displayed morphisms. Its class-field-theory
inputs retain their cited scope.}

The sum of invariants is surjective because
its first summand is an isomorphism.
Therefore \(G^3(S)=0\).
Projection to the real factor identifies its
kernel with \(\operatorname{Br}(\mathbb R)\).
More explicitly, the inverse to the actual
real restriction \(G^2(S)\to\operatorname{Br}(\mathbb R)\)
sends \(b\) to the unique preimage under
\(\ell\) of
\[
 \left(\operatorname{inv}_2^{-1}
              (-\operatorname{inv}_{\mathbb R}(b)),\,b\right).
\]
The pair has sum of invariants zero,
so exactness provides the preimage.
Injectivity of \(\ell\) makes it unique.
Its real restriction is \(b\).
For \(c\in G^2(S)\), the first component
of \(\ell(c)\) is forced by its second
component and the zero invariant sum,
so the reverse composite returns \(c\).
Thus this is an isomorphism with its
two inverse maps, not only an equality
of group sizes.

We have now proved, through these actual
restriction maps,
\[
 G^d(S)\xrightarrow{\ \sim\ }G^d(\mathbb R)
                                  \qquad(d\geq1).
\]
For \(d=1\) both Picard groups are zero.
For \(d=2\) the isomorphism is the
specified kernel projection and inverse.
For \(d=3\) both groups are zero.
For \(d\geq4\) it is the restriction
isomorphism in the cited global calculation.
These facts also give \(G^{2a}(S)\simeq\mathbb Z/2\)
for \(a\geq1\) and \(G^{2a+1}(S)=0\)
for \(a\geq0\), with the inverses above.

\subsection{The Kummer diagram and the arithmetic coefficient basis}
\label{sec:arithmetic-kummer-diagram}

For every \(r\geq2\), the Kummer long exact sequence
gives the functorial short exact sequence
\[
 0\longrightarrow G^{r-1}(Y)/2
   \xrightarrow{\delta_Y}H^r(Y,\mu_2)
   \xrightarrow{b_Y}G^r(Y)[2]\longrightarrow0
       \qquad(Y=S,\operatorname{Spec}\mathbb R).
\]
The real point \(\rho:\operatorname{Spec}\mathbb R\to S\)
gives the commuting diagram of these sequences.
Both outer vertical arrows are isomorphisms
by the preceding calculation of the actual
\(\mathbb G_m\)-restriction maps.

We verify the resulting isomorphism in the
middle by its maps.
A class whose real restriction is zero
has zero image under \(b_S\), because
the right outer arrow is injective.
It is therefore \(\delta_S(u)\).
Its real restriction is
\(\delta_{\mathbb R}(\rho^*u)=0\).
The map \(\delta_{\mathbb R}\) is injective,
and the left outer restriction is injective,
so \(u=0\), proving injectivity.
For a prescribed real class, first take its
image under \(b_{\mathbb R}\), lift that
image through the inverse right outer
arrow, and choose a preimage under \(b_S\).
The difference of its real restriction
and the prescribed class lies in the
image of \(\delta_{\mathbb R}\).
Lift that coordinate through the inverse
left outer arrow and subtract its image
under \(\delta_S\).
The resulting class has the prescribed
real restriction.  Injectivity proves
that the result is independent of the
intermediate lift.
Thus
\[
 \rho^*:H_S^r\xrightarrow{\ \sim\ }
       H^r(\mathbb R,\mathbb F_2)
                        \qquad(r\geq2).
\]
All twist identifications commute with
the Kummer diagram, so this is the
stated constant-coefficient map.

Naturality sends \(\epsilon\) to
\(\epsilon_{\mathbb R}\).
It sends \(\kappa\) to zero: the
torsor \(z^2=2\) over \(\mathbb R\)
has the explicit trivialization
\[
 \mu_{2,\mathbb R}\longrightarrow\{z:z^2=2\},
       \quad u\longmapsto u\sqrt2,
 \qquad z\longmapsto z/\sqrt2
\]
in the reverse direction.
Both maps preserve the sign action
and have identity composites.
Therefore, for \(r\geq2\),
\[
 H_S^r=\mathbb F_2\epsilon^r.
\]
The inverse coordinate is
\[
 \lambda_r:H_S^r\longrightarrow\mathbb F_2,
 \qquad
 \rho^*a=\lambda_r(a)\epsilon_{\mathbb R}^r.
\]
The forward map \(\lambda\mapsto\lambda\epsilon^r\)
followed by this coordinate returns \(\lambda\).
The reverse composite returns \(a\) by
injectivity of \(\rho^*\).
This identifies the basis and both
inverse maps in every degree.

\begin{theorem}[The arithmetic coefficient ring and its retraction]
\label{thm:arithmetic-coefficient-ring}
The actual Kummer classes give the isomorphism
\[
 \theta:\mathbb F_2[E,K]/(EK,K^2)
                       \xrightarrow{\ \sim\ }H_S,
 \qquad E\longmapsto\epsilon,\quad K\longmapsto\kappa,
 \qquad |E|=|K|=1.
\]
The generic-point restriction
\(j^*:H_S\to H_{\mathbb Q}\) is injective
and has the graded-ring retraction
\(\mathfrak r\) specified below.
The real restriction has kernel \((\kappa)\);
the complex restriction has kernel
\((\epsilon,\kappa)\).
Their quotient maps have the inverse
coefficient formulas given in the proof.
\end{theorem}
\sourcecredit{The arithmetic input is the actual
local-restriction sequence and higher restriction
maps in
\cite[II, Proposition~2.1 and Remark~2.2(a),
pp.~163--165; I, Appendix~A, Proposition~A.1
and Lemma~A.2, pp.~127--128]{MilneADT2006C7}.
The preceding Kummer, real-resolution, and
coordinate arguments specify their use in
this ring calculation.}

\begin{proof}
\label{sec:proof-arithmetic-coefficient-ring}
Both \(\epsilon\kappa\) and \(\kappa^2\)
restrict to zero over \(\mathbb R\).
They lie in degree \(2\), where the
restriction has just been proved injective.
They are zero in \(H_S\).
Thus the displayed formula defines
the ring map \(\theta\).

The quotient on its left has the
unique finite expression
\[
 c_0+c_1E+bK+\sum_{r=2}^{N}c_rE^r,
        \qquad c_r,b\in\mathbb F_2 .
\]
Indeed its monomial ideal is spanned
by monomials divisible by \(EK\)
or \(K^2\).  Discarding those monomials
defines a linear projection on the
polynomial ring which annihilates
the ideal and fixes every remaining
monomial.  This supplies the unique
remainder and its two inverse
coefficient maps.

The preceding calculations of \(H_S^0\),
\(H_S^1\), and \(H_S^r\) for \(r\geq2\)
give precisely the same basis on the
right, through \(\theta\).
For a cohomology class, its inverse
reads the degree-zero scalar, reads
the sign and valuation coordinates
of its degree-one Kummer class,
and reads \(\lambda_r\) in each
higher degree.
It returns the displayed polynomial
with those coefficients.
Composition with \(\theta\) reconstructs
every homogeneous part of the class.
Composition in the other order
recovers every displayed coefficient
of the polynomial remainder.
This proves both composites and the
graded-ring isomorphism.

We next construct the specified retraction over
\(\mathbb Q\).  The Kummer exact sequence on the
field, together with the vanishing of its Picard
group, gives
\[
 H_{\mathbb Q}^1=\mathbb Q^\times/\mathbb Q^{\times2}.
\]
The Picard vanishing here follows because a
one-dimensional vector space has a basis and
the chosen basis gives mutually inverse
trivializations of its associated line bundle.
For \(a\in\mathbb Q^\times\), let \(s(a)\) be
its sign bit and let \(\nu_2(a)\) be its
ordinary rational valuation.  These maps satisfy
\[
 s(ab)=s(a)+s(b),\qquad
 \nu_2(ab)=\nu_2(a)+\nu_2(b),\qquad
 s(a^2)=0,\qquad \nu_2(a^2)\equiv0\pmod2 .
\]
Consequently
\[
 \{a\}\longmapsto
 s(a)\epsilon+(\nu_2(a)\bmod2)\kappa
\]
is a well-defined additive map on \(H_{\mathbb Q}^1\).

Let
\(\rho_{\mathbb Q}^*:H_{\mathbb Q}\to
H^*(\mathbb R,\mathbb F_2)\)
be the actual field-extension map.  For a
positive rational number \(a\), multiplication
by \(\sqrt a\) trivializes the real Kummer
torsor, with inverse division by \(\sqrt a\).
For a negative rational number \(a\), write
\(a=-b^2\) with \(b=\sqrt{-a}\in\mathbb R^\times\).
The maps
\[
 \{z:z^2=-1\}\longrightarrow\{z:z^2=a\},
       \quad z\longmapsto bz,
 \qquad
 \{z:z^2=a\}\longrightarrow\{z:z^2=-1\},
       \quad z\longmapsto z/b
\]
are equivariant isomorphisms and their
composites are the identity.  Hence
\[
 \rho_{\mathbb Q}^*\{a\}=s(a)\epsilon_{\mathbb R}.
\]

Define \(\mathfrak r\) in degree \(0\) to be
the identity of \(\mathbb F_2\), in degree \(1\)
by the sign and valuation formula, and in
each degree \(r\geq2\) by
\[
 \rho_{\mathbb Q}^*\alpha
      =\lambda_r^{\mathbb Q}(\alpha)
                       \epsilon_{\mathbb R}^{\,r},
 \qquad
 \mathfrak r(\alpha)
      =\lambda_r^{\mathbb Q}(\alpha)\epsilon^r .
\]
The real cohomology calculation supplies the
unique coefficient
\(\lambda_r^{\mathbb Q}(\alpha)\in\mathbb F_2\).
These formulas give a graded additive map.
They also give the equality of actual maps
\[
 \rho^*\mathfrak r=\rho_{\mathbb Q}^*
\]
in every degree, including degree \(0\).
For homogeneous \(\alpha,\beta\) of positive
degrees, their total degree is at least \(2\).
Multiplicativity of actual restriction yields
\[
 \rho^*\mathfrak r(\alpha\beta)
   =\rho_{\mathbb Q}^*(\alpha)\rho_{\mathbb Q}^*(\beta)
   =\rho^*\bigl(\mathfrak r(\alpha)\mathfrak r(\beta)\bigr).
\]
The restriction \(\rho^*\) is injective in
that total degree, so
\(\mathfrak r(\alpha\beta)
=\mathfrak r(\alpha)\mathfrak r(\beta)\).
Products involving degree \(0\) are scalar
products over \(\mathbb F_2\), and their
compatibility follows directly from
additivity and the degree-zero definition.
Distributivity now proves multiplicativity
on arbitrary finite sums of homogeneous
classes.  Thus \(\mathfrak r\) is a unital
graded-ring map.

The actual restriction \(j^*\) sends the
Kummer classes \(\epsilon,\kappa\) to
\(\{-1\}_{\mathbb Q},\{2\}_{\mathbb Q}\).
Their sign and valuation coordinates are
respectively \((1,0)\) and \((0,1)\).
The real restriction of \(j^*(\epsilon^r)\)
is \(\epsilon_{\mathbb R}^{\,r}\).
The formulas therefore give, on every
element of the proved coefficient basis,
\[
 \mathfrak rj^*=\operatorname{id}_{H_S}.
\]
This equality proves injectivity of \(j^*\).
On \(H_{\mathbb Q}\), the other composite is
the explicitly specified map
\[
 p=j^*\mathfrak r,\qquad p^2=p,\qquad
 \operatorname{im}p=j^*H_S.
\]
Indeed \(p^2=j^*(\mathfrak rj^*)\mathfrak r=p\);
every value of \(p\) lies in \(j^*H_S\);
and \(p(j^*h)=j^*h\) for \(h\in H_S\).
The inverse of \(j^*:H_S\to j^*H_S\) is
\(\mathfrak r|_{j^*H_S}\), and these are
the two identity composites on those
indicated domains.

The real restriction on the coefficient
basis fixes the scalar, sends \(\epsilon^r\)
to \(\epsilon_{\mathbb R}^{\,r}\), and sends
\(\kappa\) to zero.  Its kernel is
\(\mathbb F_2\kappa=(\kappa)\), because
\(\epsilon\kappa=\kappa^2=0\).
It induces the isomorphism
\[
 H_S/(\kappa)\xrightarrow{\ \sim\ }
       \mathbb F_2[\epsilon_{\mathbb R}],
 \qquad [\epsilon]\longmapsto\epsilon_{\mathbb R}.
\]
The inverse sends
\(\sum_r c_r\epsilon_{\mathbb R}^{\,r}\)
to \(\sum_r c_r[\epsilon^r]\).
Both composites fix every displayed
coefficient and every power, proving
the inverse formulas.

Over \(\mathbb C\), the absolute Galois group
is trivial, so its positive cohomology
groups vanish and its degree-zero
cohomology is \(\mathbb F_2\).
The actual restriction is consequently
the coefficient augmentation.  Its
kernel is
\[
 H_S^{>0}=(\epsilon,\kappa).
\]
The induced map
\(H_S/(\epsilon,\kappa)\to\mathbb F_2\)
has inverse \(c\mapsto[c]\).
Both composites fix the scalar.  This
completes all the coefficient and
retraction assertions.
\end{proof}

\subsection{The fully specified integral presentation and rational retraction}
\label{sec:arithmetic-universal-presentation}

Return to the universal symmetric matrix \(B\) of rank \(n\geq2\) on \(X_S=\operatorname{Spec}R[b_{ij}:i\le j][\det(B)^{-1}]\). Write \(W_i=w_i(v^{\mathsf t}Bv)\) and use \(\epsilon,\kappa\) also for the pulled-back coefficients.
For \(T=S,\operatorname{Spec}\mathbb Q\), abbreviate the presentations of Corollaries~\ref{thm:integral-universal-cohomology-ring} and~\ref{thm:rational-universal-cohomology-ring} to \(C_T=H_T[z_1,\ldots,z_n]/(P_k(z,\epsilon_T))_{k=1}^n\). Write \(\phi_T\) for the map \(z_i\mapsto W_{i,T}\) with structural pullback on coefficients and \(\psi_T\) for its inverse.
Over \(S\), using the explicit coefficient ring gives
\[
 D_S=
 \mathbb F_2[E,K,z_1,\ldots,z_n]/
    (EK,K^2,P_1(z,E),\ldots,P_n(z,E)).
\]
The proved coefficient isomorphism \(\theta\)
extends to a polynomial-ring isomorphism
by fixing every \(z_i\).
Its inverse applies \(\theta^{-1}\) to
each polynomial coefficient and also
fixes every \(z_i\).
The forward map takes \(P_k(z,E)\) to \(P_k(z,\epsilon)\).
The inverse takes \(P_k(z,\epsilon)\) back to \(P_k(z,E)\).
Thus these maps descend to the mutually
inverse quotient maps
\[
 D_S\xleftrightarrow[\theta_z^{-1}]{\theta_z}
 C_S.
\]
Composing with the proved integral
isomorphism \(\phi_S:C_S\to H^*(X_S,\mathbb F_2)\)
and its inverse \(\psi_S\), we obtain
\[
 \phi_S\theta_z:D_S\xrightarrow{\ \sim\ }H^*(X_S,\mathbb F_2),
 \qquad
 (\phi_S\theta_z)^{-1}=\theta_z^{-1}\psi_S.
\]
The first map sends \(E,K,z_i\) to
\(\epsilon,\kappa,W_i\), respectively.
The two composites are
\(\theta_z^{-1}(\psi_S\phi_S)\theta_z
=\operatorname{id}_{D_S}\)
and
\(\phi_S(\theta_z\theta_z^{-1})\psi_S
=\operatorname{id}_{H^*(X_S)}\).

The squarefree coordinate isomorphism of
the integral theorem and the coefficient
basis just proved give the exact
\(\mathbb F_2\)-basis
\[
 \{\epsilon^rW_I:r\geq0,\ I\subseteq[n]\}
       \ \cup\
 \{\kappa W_I:I\subseteq[n]\}.
\]
Its inverse first applies the squarefree
coefficient inverse to recover the unique
tuple \((h_I)_I\in\bigoplus_I H_S[-s(I)]\),
and then applies the coefficient inverse
of \(\theta\) to each \(h_I\).
The forward composite reconstructs
\(\sum_I h_IW_I\); the reverse composite
recovers every coefficient of every
\(\epsilon^rW_I\) and \(\kappa W_I\).
All elements are finite sums, so these
are maps of the indicated graded direct sums.

Let \(b_{\mathbb Q}:X_{\mathbb Q}\to X_S\)
be the actual change-of-base morphism.
Write
\[
 C_{\mathbb Q}=
 H_{\mathbb Q}[z_1,\ldots,z_n]/
       (P_k(z,\epsilon_{\mathbb Q}))_{k=1}^n .
\]
The maps \(j^*\) and \(\mathfrak r\) on coefficients,
each fixing all \(z_i\), induce the ring maps
\[
 J:C_S\longrightarrow C_{\mathbb Q},
 \qquad
 R_z:C_{\mathbb Q}\longrightarrow C_S.
\]
They descend to these quotients because
\(j^*\epsilon=\epsilon_{\mathbb Q}\) and
\(\mathfrak r(\epsilon_{\mathbb Q})=\epsilon\);
thus each defining polynomial is sent to
the corresponding defining polynomial.
On polynomial generators and coefficients,
\(R_zJ=\operatorname{id}_{C_S}\).
The same equality consequently holds
on the quotient.

The integral and rational universal-ring
isomorphisms satisfy
\[
 b_{\mathbb Q}^*\phi_S=\phi_{\mathbb Q}J .
\]
We verify this equality on coefficients by
the commuting square of structural maps,
and on \(z_i\) by naturality of \(w_i\).
These elements generate the quotient as
a ring, proving equality on its entirety.
Define the actual retraction on cohomology by
\[
 \mathfrak r_X=
 \phi_S R_z\psi_{\mathbb Q}:
 H^*(X_{\mathbb Q},\mathbb F_2)
            \longrightarrow H^*(X_S,\mathbb F_2).
\]
The inverse squarefree coordinate maps in
the universal-ring theorems give its formula
\[
 \mathfrak r_X\left(\sum_I h_IW_{I,\mathbb Q}\right)
                  =\sum_I\mathfrak r(h_I)W_I .
\]
It is a graded-ring map by its displayed
composition of ring maps.  The composite
with the actual restriction is
\[
 \mathfrak r_Xb_{\mathbb Q}^*
 =\phi_S R_z\psi_{\mathbb Q}\phi_{\mathbb Q}J\psi_S
 =\phi_S R_zJ\psi_S
 =\operatorname{id}_{H^*(X_S)}.
\]
In particular \(b_{\mathbb Q}^*\) is injective.
For the other composite, put
\(p_X=b_{\mathbb Q}^*\mathfrak r_X\).
We have
\[
 p_X^2=p_X,\qquad
 \operatorname{im}p_X=b_{\mathbb Q}^*H^*(X_S),\qquad
 p_X|_{b_{\mathbb Q}^*H^*(X_S)}=\operatorname{id}.
\]
These identities follow by inserting the
proved equality \(\mathfrak r_Xb_{\mathbb Q}^*
=\operatorname{id}\).  On the unique
squarefree coordinates the same map is
\[
 p_X\left(\sum_I h_IW_{I,\mathbb Q}\right)
        =\sum_I(j^*\mathfrak r)(h_I)W_{I,\mathbb Q}.
\]
This proves the two inverse composites
for \(b_{\mathbb Q}^*\) onto its image,
and gives the other composite on its
full indicated domain.

Let \(b_{\mathbb C}:X_{\mathbb C}\to X_S\).
The actual map \(b_{\mathbb C}^*\) sends
\(W_I\) to \(W_{I,\mathbb C}\) and applies
the coefficient augmentation to every \(h_I\).
The complex squarefree basis therefore gives
\[
 \ker b_{\mathbb C}^*
      =\bigoplus_{I\subseteq[n]}(\epsilon,\kappa)W_I
      =(\epsilon,\kappa)H^*(X_S,\mathbb F_2).
\]
The first equality follows by taking
the unique complex coordinates; each
coordinate vanishes exactly when its
coefficient belongs to \((\epsilon,\kappa)\).
For the second equality, expansion in
the integral squarefree basis writes
every ideal multiple in the displayed
direct sum, and each displayed term
is an ideal multiple.

The induced quotient isomorphism and its
inverse are
\[
 H^*(X_S,\mathbb F_2)/(\epsilon,\kappa)
   \xleftrightarrow[\ \sum_Ic_IW_{I,\mathbb C}
                         \mapsto[\sum_Ic_IW_I]\ ]{
                         [W_i]\mapsto W_{i,\mathbb C}}
 H^*(X_{\mathbb C},\mathbb F_2).
\]
The inverse is well-defined and multiplicative:
under the proved presentations, both rings
are the quotient
\(\mathbb F_2[z_1,\ldots,z_n]/(P_k(z,0))\).
The indicated maps fix those generators
and their coefficient bases.  Their
composites fix each squarefree coordinate,
which proves both inverse identities.

\subsection{Invariant coefficients and their exact product law}
\label{sec:integral-generic-invariant-algebra}

Put
\[
 T_{n,S}=H_S[t_1,\ldots,t_n]/
                 (t_i^2+\epsilon t_i)_{i=1}^n,
 \qquad
 \Gamma_{n,S}=T_{n,S}^{\mathfrak S_n},
 \qquad |t_i|=1.
\]
Successive division by each monic polynomial
\(t_i^2+\epsilon t_i\) gives the unique
expression
\[
 u=\sum_{J\subseteq[n]}u_Jt_J,\qquad
 t_J=\prod_{j\in J}t_j,\qquad u_J\in H_S.
\]
For completeness, at each division step
we view the polynomial ring as a ring
in \(t_i\) over all the other coefficients.
Subtracting the leading coefficient times
the appropriate power of \(t_i\) times
\(t_i^2+\epsilon t_i\) lowers its degree.
This gives a remainder of degree less
than \(2\).  A polynomial in the ideal
with degree less than \(2\) is zero:
the leading coefficient of a nonzero
multiple of the monic polynomial is
the leading coefficient of its multiplier.
This uniqueness persists with the quotient
coefficient ring from the preceding variables.
The successive divisions therefore
construct the stated inverse coordinates
over \(H_S\), including its zero divisors.

A permutation \(\sigma\in\mathfrak S_n\)
sends \(t_J\) to \(t_{\sigma J}\).
By uniqueness of the coefficients, it
fixes \(u\) exactly when
\(u_{\sigma J}=u_J\) for every \(J\).
The permutation orbits on the subsets
are exactly their cardinality classes.
Writing
\[
 e_m=\sum_{\substack{J\subseteq[n]\\|J|=m}}t_J
       \quad(0\leq m\leq n),\qquad e_0=1,
\]
we obtain the explicit coefficient isomorphism
\[
 \gamma_S:\bigoplus_{m=0}^nH_S[-m]
                      \xrightarrow{\ \sim\ }\Gamma_{n,S},
 \qquad (h_m)_m\longmapsto\sum_{m=0}^nh_me_m.
\]
Its inverse takes the coefficient of
\(t_{\{1,\ldots,m\}}\) for each \(m\),
with the empty monomial for \(m=0\).
The forward-then-inverse composite returns
\(h_m\), since that monomial occurs
in \(e_m\) with coefficient \(1\).
The reverse composite reconstructs \(u\)
because all subsets of the same size
have its extracted coefficient.  This
proves freeness and the actual inverse,
without averaging over the permutation group.

For subsets \(A,B\subseteq[n]\), the
monic relations give
\[
 t_At_B=\epsilon^{|A\cap B|}t_{A\cup B}.
\]
Fix \(|A|=i\), \(|B|=j\), and
\(k=|A\cap B|\); the union has size
\(m=i+j-k\).  For each prescribed
union \(U\) of that size, choose its
intersection in \(\binom{m}{k}\) ways.
The remaining elements partition as
\(A\setminus B\) of size \(i-k\)
and \(B\setminus A\) of size \(j-k\),
with \(\binom{m-k}{i-k}\) choices.
These choices give mutually inverse
descriptions of the ordered pair
\((A,B)\) with union \(U\) and
intersection size \(k\).
Consequently the actual multiplication is
\[
 e_ie_j=
 \sum_{\substack{0\leq k\leq\min(i,j)\\i+j-k\leq n}}
 \binom{i+j-k}{k}\binom{i+j-2k}{i-k}
              \epsilon^k e_{i+j-k}.
\]
All integer coefficients in this formula
are read in \(\mathbb F_2\subset H_S\).
The coefficient proof includes all
possible overlaps and proves the formula
on every squarefree monomial.

\subsection{The image of the actual generic restriction}
\label{sec:integral-generic-image}

Let
\[
 K_n=\mathbb Q(b_{ij}:1\leq i\leq j\leq n),
 \qquad
 \jmath:\operatorname{Spec}K_n\longrightarrow X_S,
 \qquad a_i=\jmath^*W_i,\quad a_0=1 .
\]
The morphism \(\jmath\) factors through
\(b_{\mathbb Q}:X_{\mathbb Q}\to X_S\)
and its actual generic point
\(\jmath_{\mathbb Q}:\operatorname{Spec}K_n\to
X_{\mathbb Q}\).
Write
\(\iota_S:H_S\to H^*(K_n,\mathbb F_2)\)
and
\(\iota_{\mathbb Q}:H_{\mathbb Q}\to
H^*(K_n,\mathbb F_2)\)
for the structural restriction maps.
Functoriality gives
\(\iota_S=\iota_{\mathbb Q}j^*\).

Write \(T_{n,\mathbb Q}\) and \(\Gamma_{n,\mathbb Q}\) for the same constructions over \(H_{\mathbb Q}\), using \(\epsilon_{\mathbb Q}=j^*\epsilon\).
The coefficient maps \(j^*\) and
\(\mathfrak r\) extend, fixing the \(t_i\), to the quotients
\(T_{n,S}\) and \(T_{n,\mathbb Q}\).
They preserve each relation because
they send \(\epsilon\) to
\(\epsilon_{\mathbb Q}\) and back.
They commute with the permutation action
on every polynomial generator and coefficient.
They therefore restrict to graded-ring maps
\[
 J_\Gamma:\Gamma_{n,S}\longrightarrow\Gamma_{n,\mathbb Q},
 \qquad
 R_\Gamma:\Gamma_{n,\mathbb Q}\longrightarrow\Gamma_{n,S},
 \qquad
 R_\Gamma J_\Gamma=\operatorname{id}.
\]
In the proved invariant coordinates these are
\[
 J_\Gamma\!\left(\sum_m h_me_m\right)
      =\sum_m j^*(h_m)e_{m,\mathbb Q},
 \qquad
 R_\Gamma\!\left(\sum_m h'_me_{m,\mathbb Q}\right)
      =\sum_m\mathfrak r(h'_m)e_m.
\]
The first map is injective, as is also
seen coefficient by coefficient using
the injectivity of \(j^*\).

The completed rational generic-restriction
theorem supplies the actual injective map
\[
 A_{\mathbb Q}:\Gamma_{n,\mathbb Q}
          \longrightarrow H^*(K_n,\mathbb F_2),
 \qquad
 \sum_m h'_me_{m,\mathbb Q}
          \longmapsto\sum_m\iota_{\mathbb Q}(h'_m)a_m,
\]
and its coefficient-extraction maps
\(\Lambda_m\), with the exact identities
\[
 \Lambda_m(\iota_{\mathbb Q}(h')a_i)
             =\delta_{mi}h'
             \qquad(0\leq m,i\leq n,\ h'\in H_{\mathbb Q}).
\]
Their construction uses the recorded
rational diagonal coordinates,
equal-characteristic divisor residues,
and the stated specialization maps.
The identity includes \(m=0\), all
coefficient degrees, and every \(i\).
We use these already proved maps with
their indicated domains.

Define
\[
 A_S=A_{\mathbb Q}J_\Gamma,\qquad
 A_S\left(\sum_mh_me_m\right)
             =\sum_m\iota_S(h_m)a_m .
\]
It is an injective graded-ring map.
Every class on \(X_S\) has a unique
squarefree expression
\(\sum_I h_IW_I\).
Its generic restriction is
\(\sum_I\iota_S(h_I)\prod_{i\in I}a_i\).
Each product belongs to the image of
\(A_S\), because \(a_i=A_S(e_i)\)
and \(\iota_S(h)=A_S(h)\).
Thus
\(\operatorname{im}\jmath^*\subseteq\operatorname{im}A_S\).
Conversely, every
\(\sum_m\iota_S(h_m)a_m\)
is the restriction of
\(h_0+\sum_{m=1}^nh_mW_m\).
This proves
\[
 \operatorname{im}\jmath^*=\operatorname{im}A_S .
\]

Set \(H_S^r=H_{\mathbb Q}^r=0\) for \(r<0\).
The inverse on this image is the actual map
\[
 L_S:\operatorname{im}\jmath^*\longrightarrow\Gamma_{n,S},
 \qquad
 L_S(y)=\sum_{m=0}^n
                    \mathfrak r\bigl(\Lambda_m(y)\bigr)e_m.
\]
To verify the first composite, take
\(u=\sum_ih_ie_i\in\Gamma_{n,S}\).
The rational extraction identities give
\[
 \Lambda_m(A_Su)=j^*h_m.
\]
Therefore
\[
 L_SA_S(u)=
 \sum_m\mathfrak rj^*(h_m)e_m=u.
\]
For the other composite, every element
\(y\) of the stated domain has the
form \(A_Su\), so
\[
 A_SL_S(y)=A_SL_SA_S(u)=A_Su=y.
\]
These equalities prove both inverse
identities.  They also prove that
\(L_S\) is a graded-ring map: for
\(y=A_Su\) and \(y'=A_Su'\),
\[
 L_S(yy')=L_SA_S(uu')=uu'=L_S(y)L_S(y'),
 \qquad L_S(1)=1.
\]
Its displayed formula retains the
actual residue and specialization
maps through \(\mathfrak r\Lambda_m\).

\begin{theorem}[The integral universal-to-generic restriction]
\label{thm:integral-universal-generic-restriction}
The actual map \(\jmath^*\) has image
isomorphic as a graded ring to
\(\Gamma_{n,S}\), under \(A_S\), with
inverse \(L_S\).  Its image is a free
\(H_S\)-module with basis
\(a_0,a_1,\ldots,a_n\) and the product
law just proved.

For \(I\subseteq[n]\) with \(|I|\geq2\), put
\[
 s(I)=\sum_{i\in I}i,\qquad
 c_{I,m}=
 \left[\sum_{r=0}^m(-1)^{m-r}\binom mr
                       \prod_{i\in I}\binom ri\right]\bmod2,
\]
\[
 R_I=W_I+
    \sum_{m=1}^{\min(n,s(I))}
              c_{I,m}\epsilon^{s(I)-m}W_m .
\]
For \(1\leq i\leq j\leq n\), put
\[
 Q_{ij}(z)=z_iz_j+
 \sum_{\substack{0\leq k\leq\min(i,j)\\i+j-k\leq n}}
 \binom{i+j-k}{k}\binom{i+j-2k}{i-k}
                        \epsilon^kz_{i+j-k}.
\]
Then the kernel has the equal descriptions
\[
 \ker\jmath^*=
   \bigoplus_{\substack{I\subseteq[n]\\|I|\geq2}}H_SR_I
   =\bigl(Q_{ij}(W)\bigr)_{1\leq i\leq j\leq n}.
\]
The first description is a free
\(H_S\)-module of rank \(2^n-n-1\).
Its inverse takes the coefficients
of \(W_I\) with \(|I|\geq2\) in the
original squarefree expansion.
The image and kernel maps, their
inverse composites, and the quotient
identifying the displayed ideal
are the maps established here.
\end{theorem}

\begin{proof}
\label{sec:proof-integral-universal-generic-restriction}
The image and its two-sided inverse have
been proved in the preceding construction.
We prove the kernel statements and
their exact compatibility with that image.

Fix a nonempty subset \(I\subseteq[n]\),
and expand \(\prod_{i\in I}e_i\) in \(T_{n,S}\).
A term is specified by one subset \(A_i\)
of size \(i\) for each \(i\in I\).
Let \(U=\bigcup_{i\in I}A_i\) and \(m=|U|\).
Every element of \(U\) occurs at least
once among the factors.  Repeated use of
\(t_j^2=\epsilon t_j\) gives precisely
\[
 \prod_{i\in I}t_{A_i}
          =\epsilon^{s(I)-m}t_U .
\]
In particular the exponent is a
nonnegative integer.

For a prescribed \(m\)-element set \(U\),
let \(N_{I,m}\) be the number of such
families whose union is all of \(U\).
Inclusion and exclusion on its missing
elements gives the integer identity
\[
 N_{I,m}=
 \sum_{V\subseteq U}(-1)^{m-|V|}
                      \prod_{i\in I}\binom{|V|}{i}
 =\sum_{r=0}^m(-1)^{m-r}\binom mr
                      \prod_{i\in I}\binom ri .
\]
To verify this count explicitly, a fixed
family contained in \(U\), with union
\(U'\), contributes
\(\sum_{U'\subseteq V\subseteq U}(-1)^{m-|V|}\).
This sum is \(1\) when \(U'=U\);
it is \((1-1)^{m-|U'|}=0\) when
\(U'\) is a proper subset.
Thus each family with full union is
counted once and every other family
contributes zero.  Reducing the
integer count modulo \(2\) gives
exactly \(c_{I,m}\).

The cardinality of a nonempty union
satisfies \(1\leq m\leq\min(n,s(I))\).
Summing the preceding monomial identity
over all families and then over the
unions gives the identity in the
actual invariant algebra
\[
 \prod_{i\in I}e_i
     =\sum_{m=1}^{\min(n,s(I))}
                c_{I,m}\epsilon^{s(I)-m}e_m .
\]
Applying \(A_S\) proves
\(\jmath^*(R_I)=0\) for \(|I|\geq2\).

For a class
\[
 y=\sum_{I\subseteq[n]}h_IW_I
          \quad(h_I\in H_S)
\]
in its unique squarefree coordinates, set
\[
 d_m=h_{\{m\}}+
 \sum_{\substack{I\subseteq[n],\ |I|\geq2\\
                      m\leq\min(n,s(I))}}
              h_Ic_{I,m}\epsilon^{s(I)-m}
                      \qquad(1\leq m\leq n).
\]
The defining formula for \(R_I\) gives
the exact identity
\[
 y=h_{\varnothing}
       +\sum_{m=1}^nd_mW_m
       +\sum_{\substack{I\subseteq[n]\\|I|\geq2}}h_IR_I .
\]
Indeed each term \(h_IW_I\) with
\(|I|\geq2\) occurs once on the right.
For each singleton coefficient, the
displayed correction occurs once in
\(d_m\) and once in the sum of the
\(h_IR_I\); their sum is zero in
characteristic \(2\), leaving
\(h_{\{m\}}\).  The empty coefficient
is unchanged.

The transformation of coefficient tuples
\[
 (h_{\varnothing},(h_{\{m\}})_m,(h_I)_{|I|\geq2})
 \longmapsto
 (h_{\varnothing},(d_m)_m,(h_I)_{|I|\geq2})
\]
is its own inverse.  Applying it twice
adds each unchanged higher-subset
correction twice and fixes every
coordinate.  It follows, by these
explicit inverse maps, that
\[
 1,\quad (W_m)_{1\leq m\leq n},\quad
 (R_I)_{\substack{I\subseteq[n]\\|I|\geq2}}
\]
is also an \(H_S\)-basis of
\(H^*(X_S,\mathbb F_2)\).

Its actual generic restriction is
\[
 \jmath^*y=
 \iota_S(h_{\varnothing})
           +\sum_{m=1}^n\iota_S(d_m)a_m.
\]
The injective map \(A_S\) and its proved
coefficient basis imply that this
class is zero exactly when
\[
 h_{\varnothing}=0,\qquad d_m=0
                         \quad(1\leq m\leq n).
\]
This proves the direct-sum kernel
description.  More explicitly, the maps
\[
 \mathcal K:
 \bigoplus_{\substack{I\subseteq[n]\\|I|\geq2}}
                      H_S[-s(I)]
        \longrightarrow\ker\jmath^*,
 \qquad (h_I)_I\longmapsto\sum_Ih_IR_I,
\]
\[
 \mathcal E:
 \ker\jmath^*\longrightarrow
 \bigoplus_{\substack{I\subseteq[n]\\|I|\geq2}}
                      H_S[-s(I)],
 \qquad y\longmapsto
        (\,\text{the coefficient of }W_I\text{ in }y\,)_I
\]
satisfy
\(\mathcal E\mathcal K=\operatorname{id}\),
since \(R_I\) has higher-subset coordinate
\(1\) at \(I\) and \(0\) at every other
higher subset.  For \(y\in\ker\jmath^*\),
the preceding conditions on its empty
and singleton coordinates give
\(\mathcal K\mathcal E(y)=y\).
Thus both inverse composites hold.
There are \(2^n\) subsets, of which
one is empty and \(n\) are singletons;
the number of basis elements is
\(2^n-n-1\), giving the stated free rank.

We now verify the ideal description
through actual quotient maps.
The symmetric-polynomial identity
defining \(P_k\) gives, inside \(T_{n,S}\),
\[
 P_k(e_1,\ldots,e_n,\epsilon)
     =e_k(t_1^2+\epsilon t_1,\ldots,t_n^2+\epsilon t_n)
     =0.
\]
It therefore defines the graded-ring map
\[
 f:C_S\longrightarrow\Gamma_{n,S},
 \qquad z_i\longmapsto e_i,\quad h\longmapsto h.
\]
The proved multiplication formula
gives \(f(Q_{ij}(z))=0\).
Let
\[
 \mathcal J=(Q_{ij}(z))_{1\leq i\leq j\leq n}
                          \subset C_S
\]
and let \(\bar f:C_S/\mathcal J\to\Gamma_{n,S}\)
be the induced map.

Every monomial in the \(z_i\) with at
least two factors can be reduced in
this quotient by replacing a chosen
pair \(z_iz_j\) with the finite
linear combination from \(Q_{ij}=0\).
Each resulting term has one fewer
\(z\)-factor, while its power of
\(\epsilon\) belongs to the coefficient
ring.  Induction on the number of
factors proves that every quotient
class has an expression
\[
 [\,h_0+\sum_{m=1}^nh_mz_m\,].
\]
The induced map sends this class to
\(\sum_{m=0}^nh_me_m\).
Uniqueness of the invariant coefficient
basis proves that this expression
vanishes only when all \(h_m=0\).
It also proves that any two such
expressions for a quotient class
have identical coefficients.

Consequently the map
\[
 \bar g:\Gamma_{n,S}\longrightarrow C_S/\mathcal J,
 \qquad
 \sum_{m=0}^nh_me_m
      \longmapsto[\,h_0+\sum_{m=1}^nh_mz_m\,]
\]
is well-defined.  The composite
\(\bar f\bar g\) fixes every
coefficient of the invariant basis.
The composite \(\bar g\bar f\)
fixes every quotient class by the
factor-count reduction just proved.
Thus \(\bar f,\bar g\) are inverse.
They are ring isomorphisms: \(\bar f\)
is induced by a ring map, and its
set-theoretic inverse preserves
products since
\(\bar f(\bar g(u)\bar g(v))=uv
=\bar f\bar g(uv)\) and \(\bar f\)
is injective; the unit follows in
the same way.  We have proved
\[
 \ker f=\mathcal J.
\]

Finally, the identity of actual maps
\[
 \jmath^*\phi_S=A_Sf
\]
holds on each coefficient by the
structural pullback and on each
\(z_i\) by the definition of \(a_i\).
It holds on the entire ring because
these elements generate it.
As \(\phi_S\) is an isomorphism and
\(A_S\) is injective, we obtain
\[
 \ker\jmath^*
       =\phi_S(\ker f)
       =\bigl(Q_{ij}(W)\bigr)_{1\leq i\leq j\leq n}.
\]
Combined with \(\mathcal K,\mathcal E\),
this proves equality of both kernel
descriptions through the displayed
maps and their actual inverses.
\end{proof}

\paragraph{Compatibility of the coefficient maps.}
The squarefree maps, coefficient retractions,
and generic image maps fit into the exact identities
\[
 \mathfrak r_Xb_{\mathbb Q}^*=\operatorname{id},
 \qquad
 R_\Gamma J_\Gamma=\operatorname{id},
 \qquad
 A_{\mathbb Q}J_\Gamma=A_S,
 \qquad
 L_S=\left.R_\Gamma L_{\mathbb Q}\right|_{\operatorname{im}A_S},
\]
where
\[
 L_{\mathbb Q}(y)=\sum_{m=0}^n\Lambda_m(y)e_{m,\mathbb Q}
\]
is taken on the already proved rational
generic image.  The last formula follows
term by term from the definition of
\(R_\Gamma\), and the inclusion of
\(\operatorname{im}A_S\) in that domain
follows from \(A_S=A_{\mathbb Q}J_\Gamma\).
For the actual quotient maps, the same
coefficient identities send the integral
relations \(P_k,Q_{ij}\) to their rational
relations and send them back under the
retraction.  The maps in the diagram
are therefore the actual restrictions
and the explicitly constructed inverse
coordinate maps.

\section{Generic restriction for arbitrary projective bundles}
\label{sec:projective-split-generic-restriction}
Let \(T=\mathbb P^d_{\mathbb C}\), \(d\ge1\), and let \(E\) be an
algebraic vector bundle of rank \(n\ge2\). Put
\[
p:Y=\mathcal Q(E)\longrightarrow T,\qquad
h_T=c_1(\mathcal O_T(1)),\quad h=p^*h_T,\quad
W_i=w_i(p^*E,q_E),\quad W_I=\prod_{i\in I}W_i .
\]
All cohomology in this section is ordinary \'etale cohomology with
\(\mathbb F_2\) coefficients. The coefficient twists are identified
by the distinguished root \(1\mapsto-1\).
Corollary~\ref{thm:arbitrary-projective-quadratic-ring} supplies the
actual presentation
\[
H^*(Y)=
\mathbb F_2[h,W_1,\ldots,W_n]/
       (h^{d+1},W_i^2+\beta_i h^i\ (1\le i\le n)),
\qquad |h|=2,\quad |W_i|=i,
\]
and the basis \(h^rW_I\), \(0\le r\le d\), \(I\subseteq[n]\).
Here \(c_i(E)=\beta_i h_T^i\) for \(i\le d\), and \(\beta_i=0\)
is the specified representative for \(i>d\). Put \(\sigma=\beta_1\).
The coefficient inverse first takes the actual relative squarefree
inverse \(M_E^{-1}(u)=(q_I)_I\), then extracts
\[
c_{r,I}=\operatorname{Tr}_T
       \bigl(h_T^{d-r}(q_I)_{2r}\bigr).
\]
The normalization \(\operatorname{Tr}_T(h_T^d)=1\) and its inverse
\(a\mapsto a h_T^d\) recover each projective coefficient. Synthesis
then recovers \(u\). We use this specified inverse throughout.
The same corollary supplies the even and odd model maps
\(F_{E,\mathrm{ev}},G_{E,\mathrm{ev}}\) and
\(F_{E,\mathrm{odd}},G_{E,\mathrm{odd}}\), with their full domains.

The generic image depends only on the rank, even if \(E\) does not split.
The source presentation still records the Chern classes of \(E\).

\subsection{The generic image and kernel for the arbitrary bundle}
\label{sec:arbitrary-projective-generic-restriction}

Put
\[
 X_{\mathrm{mat}}=
 \operatorname{Spec}\mathbb C[b_{ij}\ (1\leq i\leq j\leq n),
                             \det(B)^{-1}],\qquad
 K_0=\mathbb C(b_{ij}\ (i\leq j)).
\]
We write \(W_i^0\in H^i(X_{\mathrm{mat}})\) for the
universal classes and
\(\alpha_i=j_0^*W_i^0\in H^i(K_0)\), where
\(j_0:\operatorname{Spec}K_0\to X_{\mathrm{mat}}\). Put \(W_0=W_0^0=\alpha_0=1\).
Corollary~\ref{thm:complex-universal-quadratic-cohomology} gives the
squarefree presentation of \(H^*(X_{\mathrm{mat}})\), and
Theorem~\ref{thm:universal-generic-restriction} gives the residue inverse on the generic image.
For clarity we specify its invariant algebra as
\[
 \Gamma_n=
 \left(\mathbb F_2[t_1,\ldots,t_n]/(t_1^2,\ldots,t_n^2)
                                                   \right)^{\mathfrak S_n},
 \qquad e_i=\sum_{|I|=i}t_I,\quad e_0=1.
\]
We use \(e_i=0\) for \(i>n\). The elements
\(e_0,\ldots,e_n\) form a basis. Indeed the squarefree
monomials are permuted, their orbits are exactly
their cardinalities, and an invariant vector has
constant coefficient on each orbit. Coefficient
extraction at \(t_1\cdots t_i\) is the inverse to
the orbit-sum basis map. Counting disjoint subsets
gives
\begin{equation}
 e_ie_j=\overline{\binom{i+j}{i}}e_{i+j}.
 \label{eq:projective-generic-generic-invariant-product}
\end{equation}
The overline means reduction of the specified integer
to \(\mathbb F_2\).

\begin{theorem}
\label{thm:arbitrary-projective-generic-restriction}
The scheme \(Y\) is integral. Write
\(j_E:\operatorname{Spec}K_E\to Y\) for its generic
morphism. There is an isomorphism, with an explicit
inverse on its image,
\begin{equation}
 A_E:\Gamma_n\xrightarrow{\ \sim\ }\operatorname{im}j_E^*,
       \qquad e_i\longmapsto j_E^*W_i .
 \label{eq:projective-generic-generic-image}
\end{equation}
For \(I\subseteq[n]\), put
\[
 s(I)=\sum_{i\in I}i,\qquad
 \gamma_I=\overline{\frac{s(I)!}{\prod_{i\in I}i!}}.
\]
For \(|I|\geq2\), define
\[
 R_I=
 \begin{cases}
 W_I+\gamma_I W_{s(I)},&s(I)\leq n,\\
 W_I,&s(I)>n .
 \end{cases}
\]
A basis of \(\ker j_E^*\) is
\begin{equation}
 \{h^rW_I:1\leq r\leq d,\ I\subseteq[n]\}
 \ \sqcup\ \{R_I:I\subseteq[n],\ |I|\geq2\}.
 \label{eq:projective-generic-generic-kernel-basis}
\end{equation}
In particular its dimension is
\((d+1)2^n-(n+1)\).
As an ideal the same kernel equals
\begin{equation}
 J_E=(h,Q_{ij}:1\leq i\leq j\leq n),\qquad
 Q_{ij}=W_iW_j+\overline{\binom{i+j}{i}}W_{i+j},
 \label{eq:projective-generic-generic-kernel-ideal}
\end{equation}
where \(W_a=0\) for \(a>n\).
The proof constructs the inverse of the induced isomorphism
\(H^*(Y)/J_E\to\operatorname{im}j_E^*\) and the coefficient inverses.
\end{theorem}

\begin{proof}\label{thm:arbitrary-projective-generic-restriction:proof}
\label{sec:projective-generic-chart-front}
We first make the coordinates and the evaluation
point actual. Choose a nonempty frame open for \(E\).
Its intersection with the standard affine chart
\(\mathbb A^d_{\mathbb C}\subseteq T\) is nonempty,
because \(T\) is integral. Principal opens form
a basis of the affine topology, so choose a
nonzero polynomial \(f\in\mathbb C[y_1,\ldots,y_d]\)
such that
\[
 U=D(f)\subseteq\mathbb A^d_{\mathbb C}
\]
lies in this frame open. Fix a frame
\(v_1,\ldots,v_n\) of \(E|_U\).
There exists \(c=(c_1,\ldots,c_d)\in\mathbb C^d\)
with \(f(c)\ne0\): in one variable a nonzero
polynomial has finitely many roots; induction
on the number of variables first chooses values
where a nonzero coefficient remains nonzero
and then avoids the finitely many roots of
the resulting polynomial in the last variable.
We fix one such \(c\), hence an actual point of \(U\).

Evaluation of a bilinear form on this frame and
reconstruction from its matrix give inverse maps
\begin{equation}
 Y|_U\ \xrightarrow{\ \sim\ }\ U\times X_{\mathrm{mat}},
 \quad b\longmapsto (b(v_i,v_j))_{i,j},
 \quad
 (b_{ij})\longmapsto
 \left(\sum a_iv_i,\sum a'_jv_j\right)
                         \longmapsto\sum a_ib_{ij}a'_j .
 \label{eq:projective-generic-bundle-frame-chart}
\end{equation}
The determinant condition on both sides is exactly
nonsingularity. The composites evaluate to \(b\)
on every pair of basis vectors and to the original
matrix entry, respectively, hence are identities.

Over every nonempty affine frame open \(V\subseteq T\),
the inverse image \(p^{-1}(V)\) has coordinate ring
\(\mathcal O(V)[b_{ij}\ (i\le j),\det(B)^{-1}]\).
This is a domain, so these opens of \(Y\) are
integral. Any two intersect since the base opens
intersect, and a geometric point of that intersection
has a nonsingular symmetric form, for example the
identity matrix in any frame. A cover by irreducible
opens with pairwise nonempty intersections is
irreducible, since two nonempty opens in the union
meet through these irreducible opens. Reducedness
holds on the same cover. Thus \(Y\) is integral.

Taking fraction fields in the displayed nonempty
chart yields actual inverse field maps
\begin{equation}
 K_E=\mathbb C(y_1,\ldots,y_d)(b_{ij})
        =K_0(y_1,\ldots,y_d).
 \label{eq:projective-generic-bundle-function-field}
\end{equation}
Here equality denotes the identification from the
chart, with inverse sending a rational coordinate
expression to the corresponding rational function
on \(Y\). The independent polynomial variables in
the chart prove the claimed transcendence
independence. We denote the induced cohomology
map \(H^*(K_0)\to H^*(K_E)\) by \(r\).

Inserting the fixed point \(c\) in the chart gives
\(s_c:X_{\mathrm{mat}}\to Y\). Set \(b_c=s_c^*\).
The line \(\mathcal O_T(1)\) is trivial on the chosen
affine chart, and the bilinear form pulls back to
the displayed universal matrix form. Naturality
therefore gives
\begin{equation}
 b_c(h)=0,\qquad b_c(W_i)=W_i^0,\qquad
 j_E^*(h)=0,\qquad j_E^*(W_i)=r(\alpha_i).
 \label{eq:projective-generic-bundle-class-maps}
\end{equation}
The last equalities use the same actual generic
frame and the same trivialization of the line.
Since \(h,W_1,\ldots,W_n\) generate the whole ring,
these equalities prove the cohomology factorization
\begin{equation}
                    j_E^*=r\,j_0^*\,b_c .
 \label{eq:projective-generic-bundle-cohomology-factorization}
\end{equation}
This factorization is an equality of the displayed cohomology
homomorphisms, with \(b_c\) the pullback of the chosen point map.
Moreover \(b_c\) induces an isomorphism
\[
 H^*(Y)/(h)\xrightarrow{\ \sim\ }H^*(X_{\mathrm{mat}}),
       \qquad [W_i]\longmapsto W_i^0,
\]
whose inverse sends \(W_i^0\) to \([W_i]\).
Both maps respect \(W_i^2=0\) in their source
and target, and both composites fix all generators.

\paragraph{Residue retractions on the whole field cohomology.}
\label{sec:projective-generic-image-inverse-front}
We specify the retraction used in the image inverse.
For \(F\supseteq\mathbb C\), \(a\in\mathbb C\),
and an independent variable \(y\), put \(z=y-a\).
Translation gives inverse polynomial maps
\(F[y]\leftrightarrows F[z]\),
\(y\mapsto a+z\), \(z\mapsto y-a\).
The resulting embedding
\[
 \iota_a:F(y)\hookrightarrow F((z)),\qquad y\mapsto a+z,
\]
is injective: a nonzero polynomial remains nonzero,
and a nonzero Laurent series is invertible in its
Laurent field. This construction applies to every
rational function, including one with a pole at \(a\).
Using the all-degree residue, define
\begin{equation}
 S_{y=a}:H^q(F(y))\longrightarrow H^q(F),\qquad
 S_{y=a}(u)=
 \partial_z\bigl(\{z\}\smile\iota_a^*u\bigr).
 \label{eq:projective-generic-specialization-retraction}
\end{equation}
We use the constant-field embedding
\(F\hookrightarrow F((z))\) to interpret the residue.
The residue identity
\[
 \partial_z(\{z\}\smile\operatorname{Inf}(v))=v,
       \qquad v\in H^q(F),
\]
proves
\(S_{y=a}\operatorname{Res}_{F(y)/F}=\operatorname{id}\)
in every \(q\geq0\).
For \(q=0\) this is the degree-\(1\) residue
\(\partial_z\{z\}=1\), multiplied by the constant;
the degree-\(0\) residue itself has zero target
\(H^{-1}(F)=0\).
The needed Tate twists are identified through the
constant root \(1\mapsto-1\) in \(\mu_2\).
All coefficient fields here contain \(\mathbb C\),
so the characteristic and prime-to-\(2\) hypotheses
of the residue construction are satisfied.

Set \(F_a=K_0(y_1,\ldots,y_a)\), \(F_0=K_0\).
For \(1\leq a\leq d\) let
\(S_a:H^*(F_a)\to H^*(F_{a-1})\)
be \(S_{y_a=c_a}\), and put
\[
 S=S_1\circ\cdots\circ S_d:H^*(K_E)\longrightarrow H^*(K_0).
\]
Writing \(r=r_d\cdots r_1\) for the successive
constant-field restriction maps gives
\begin{equation}
 Sr=S_1\cdots S_dr_d\cdots r_1
       =S_1\cdots S_{d-1}r_{d-1}\cdots r_1
       =\cdots=\operatorname{id}.
 \label{eq:projective-generic-base-field-retraction}
\end{equation}
Thus \(r\) is injective. These are specified additive
graded maps on the whole field cohomology. Each
left-inverse identity has the exact domain displayed.

\paragraph{The matrix inverse and its transported detector.}
We give the matrix construction to fix
the inverse used here. Let \(L\) be lower triangular
with diagonal \(1\), let \(D=\operatorname{diag}(\delta_1,
\ldots,\delta_n)\), and write \(B=LDL^{\mathsf t}\).
Its rational coordinate formulas are
\begin{equation}
 \delta_j=b_{jj}-\sum_{a<j}\ell_{ja}^2\delta_a,\qquad
 \ell_{ij}=
 \frac{b_{ij}-\sum_{a<j}\ell_{ia}\delta_a\ell_{ja}}{\delta_j}
 \quad(i>j).
 \label{eq:projective-generic-matrix-pivots}
\end{equation}
The field map from matrix entries to pivot coordinates sends
\(b_{ij}\) to \(\sum_{a\leq\min(i,j)}
\ell_{ia}\delta_a\ell_{ja}\), with
\(\ell_{ii}=1\) and \(\ell_{ij}=0\) for \(j>i\).
All pivot denominators are nonzero rational functions:
the leading principal determinant of order \(j\) is
\(\delta_1\cdots\delta_j\), a nonzero polynomial in
the independent symmetric entries. Induction over
\(j\) in the two displayed formulas proves that
both composites fix every coordinate. Hence they give
\[
 K_0\xrightarrow{\ \sim\ }
       \mathbb C(\ell_{ij}\ (i>j),\delta_1,\ldots,\delta_n)
\]
with inverse given by the recursion above. The change of vectors
\(v=L^{-\mathsf t}u\) carries \(v^{\mathsf t}Bv\)
to \(u^{\mathsf t}Du\), with inverse \(u=L^{\mathsf t}v\).
The line formula and Whitney product therefore give
\[
 \alpha_i=e_i(\{\delta_1\},\ldots,\{\delta_n\}).
\]
The Kummer cup-square identity is
\(\{a\}^2=\{-1\}\{a\}\). Since the chosen complex
square root trivializes \(\{-1\}\), all these
degree-\(1\) symbols have square zero. Sending
\(t_a\) to \(\{\delta_a\}\) is consequently an
algebra map, and its restriction gives
\[
 A_0:\Gamma_n\longrightarrow H^*(K_0),\qquad e_i\mapsto\alpha_i.
\]

For \(0\leq i\leq n\), the functional \(\lambda_i^0\)
is zero on homogeneous degrees other than \(i\).
On degree \(i\), first take the successive residues
at \(\delta_1=0,\ldots,\delta_i=0\), in that order.
Then apply the maps
\(S_{\delta_a=1}\), \(a>i\), followed by
\(S_{\ell_{ab}=0}\) in a fixed lexicographic order.
Each map uses the remaining independent variables
as its coefficient field. The result lies in
\(H^0(\mathbb C)=\mathbb F_2\). For \(i=0\)
there are no initial residues; all the pivot and
lower-triangular variables are specialized as stated.
This is a completely specified additive map on
all of \(H^*(K_0)\).

A residue of a product of distinct pivot symbols
is zero when that pivot is absent, and deletes
that symbol when it is present. This is precisely
the constant-field residue formula, with its
zero value on unramified classes. Applied in order
to \(\alpha_i\), only the term
\(\{\delta_1\}\cdots\{\delta_i\}\) survives.
Its value is \(1\); the subsequent specializations
fix that value. The degree convention handles
the other \(\alpha_j\). Thus
\begin{equation}
 \lambda_i^0(\alpha_j)=\delta_{ij},\qquad
 L_0(u)=\sum_{i=0}^n\lambda_i^0(u)e_i,\qquad
 L_0A_0=\operatorname{id}_{\Gamma_n}.
 \label{eq:projective-generic-matrix-detectors}
\end{equation}
This proves injectivity of \(A_0\).
On its image the other composite is also the identity,
since \(A_0L_0(A_0v)=A_0v\).
The inverse \(L_0|_{\operatorname{im}A_0}\) is
multiplicative: apply the injective algebra map
\(A_0\) to its product comparison, and both sides
become the same product in \(H^*(K_0)\).

Define on the whole new field cohomology
\begin{equation}
 L_E=L_0S,\qquad A_E=rA_0 .
 \label{eq:projective-generic-generic-inverse}
\end{equation}
The factorization already proved and the generators
of the matrix ring give
\(\operatorname{im}j_E^*=rA_0(\Gamma_n)\).
The two composites are
\[
 L_EA_E=L_0SrA_0=L_0A_0=\operatorname{id},\qquad
 A_EL_E(A_Ev)=A_Ev .
\]
Hence the stated image isomorphism holds, and
\(L_E\) restricts to its ring inverse.
The displayed formula defines an additive map on
the whole \(H^*(K_E)\); the ring-inverse assertion
has the exact image domain just proved.

\paragraph{Kernel coordinates and the quotient inverse.}
\label{sec:projective-generic-kernel-coordinates-front}
Write an arbitrary cohomology class uniquely as
\[
 u=\sum_{r=0}^d\sum_{I\subseteq[n]}c_{r,I}h^rW_I,
                   \qquad c_{r,I}\in\mathbb F_2 .
\]
These are the coefficient maps of
Corollary~\ref{thm:arbitrary-projective-quadratic-ring}.
Repeated use of the proved invariant product gives
\[
 \prod_{i\in I}e_i=
 \begin{cases}
 \gamma_Ie_{s(I)},&s(I)\leq n,\\
 0,&s(I)>n .
 \end{cases}
\]
The coefficient counts ordered disjoint subsets of
the specified cardinalities; their number is the
displayed multinomial integer. Put
\[
 v_0=c_{0,\varnothing},\qquad
 v_k=c_{0,\{k\}}+
       \sum_{\substack{|I|\geq2\\s(I)=k}}\gamma_Ic_{0,I}
             \quad(1\leq k\leq n).
\]
The exact change of coordinates is
\begin{equation}
 u=\sum_{r=1}^d\sum_Ic_{r,I}h^rW_I
        +\sum_{|I|\geq2}c_{0,I}R_I
        +v_0+\sum_{k=1}^nv_kW_k .
 \label{eq:projective-generic-kernel-coordinate-map}
\end{equation}
Its inverse retains \(c_{r,I}\) for \(r\geq1\) and
\(c_{0,I}\) for \(|I|\geq2\), sets
\(c_{0,\varnothing}=v_0\), and sets
\begin{equation}
 c_{0,\{k\}}=v_k+
       \sum_{\substack{|I|\geq2\\s(I)=k}}\gamma_Ic_{0,I}.
 \label{eq:projective-generic-kernel-coordinate-inverse}
\end{equation}
Both composites are identities because each added
sum occurs twice over \(\mathbb F_2\).
Under \(j_E^*\), the first two sums vanish and
the last terms have image \(A_E(\sum_{k=0}^nv_ke_k)\).
Injectivity of \(A_E\) therefore characterizes the
kernel by \(v_0=\cdots=v_n=0\).
This proves the stated basis, its independence,
and the dimension formula.

We next prove the ideal description by inverse maps.
Define the algebra map
\[
 f_E:H^*(Y)\longrightarrow\Gamma_n,\qquad
             h\mapsto0,\quad W_i\mapsto e_i .
\]
The presentation relations map to zero:
\(e_i^2=0\), and \(h\) maps to zero.
Every generator of \(J_E\) maps to zero by the
invariant product. In the quotient define the
linear map
\[
 g_E:\Gamma_n\longrightarrow H^*(Y)/J_E,\qquad
             e_0\mapsto1,\quad e_i\mapsto[W_i].
\]
The pair relations \(Q_{ij}=0\) and the unit show
on every basis pair that \(g_E\) is an algebra map.
The induced map \(\overline f_E\) satisfies
\(\overline f_Eg_E=\operatorname{id}\) on all \(e_i\).
The other composite fixes all the \([W_i]\),
which generate the quotient because \([h]=0\).
Thus
\[
 \overline f_E:H^*(Y)/J_E\xrightarrow{\ \sim\ }\Gamma_n,
 \qquad \overline f_E^{-1}=g_E .
\]
On the generators we have \(j_E^*=A_Ef_E\);
hence this equality holds on the whole ring.
The injectivity of \(A_E\) and the proved quotient
isomorphism give \(\ker j_E^*=J_E\).
The exact inverse to the resulting quotient-to-image
isomorphism is
\begin{equation}
 \operatorname{im}j_E^*
       \xrightarrow{\ L_E\ }\Gamma_n
       \xrightarrow{\ g_E\ }H^*(Y)/J_E .
 \label{eq:projective-generic-quotient-image-inverse}
\end{equation}
Its composites are identities by the preceding
identities, on the exact displayed domains.
This completes the theorem.
\end{proof}

\paragraph{The base generator in the ideal.}
Let \(J_E^0=(Q_{ij}:1\leq i\leq j\leq n)\).
The actual degree-\(2\) pair relation is
\[
 Q_{11}=W_1^2=\sigma h .
\]
For \(\sigma=1\), this proves \(h\in J_E^0\)
and \(J_E=J_E^0\).
For \(\sigma=0\), the only listed generator of
degree \(2\) is \(Q_{11}=0\); all other generators
have degree at least \(3\). The ring is
nonnegatively graded, so the homogeneous degree-\(2\) component satisfies
\((J_E^0)_2=\{0\}\). The class \(h\) is a nonzero degree-\(2\)
basis vector for \(d\geq1\). Consequently
\(h\notin J_E^0\), and adjoining \(h\) to the
displayed generating family is necessary.

\paragraph{The exact ideals in the parity presentations.}
\label{sec:projective-generic-parity-transition-front}
Write
\[
 q_{ij}(a)=a_ia_j+\overline{\binom{i+j}{i}}a_{i+j},
 \qquad a_s=0\quad(s>n).
\]
For the even presentation, the inverse ring map
already proved gives
\begin{equation}
 G_{E,\mathrm{ev}}(J_E)
    =(H,q_{ij}(u):1\leq i\leq j\leq n).
 \label{eq:projective-generic-even-kernel}
\end{equation}
Indeed \(G_{E,\mathrm{ev}}(h)=H\), and
\(G_{E,\mathrm{ev}}(W_i)=u_i+\delta_i(H)\);
every nonzero \(\delta_i(H)\) is divisible by \(H\).
Expanding each pair relation therefore gives
\(G_{E,\mathrm{ev}}(Q_{ij})-q_{ij}(u)\in(H)\).
This proves both ideal containments.

For the odd presentation set
\[
 v_1=x,\qquad v_i=u_i+\beta_ix^i\quad(2\leq i\leq n),
 \qquad \widetilde u_1=x,\quad\widetilde u_i=u_i\quad(i\geq2).
\]
The proved inverse map gives
\begin{equation}
 \begin{split}
 G_{E,\mathrm{odd}}(J_E)
   &=(x^2,q_{ij}(v))\\
   &=(q_{ij}(v))
     =(x^2,q_{ij}(\widetilde u)).
 \end{split}
 \label{eq:projective-generic-odd-kernel}
\end{equation}
The second equality uses \(q_{11}(v)=x^2\).
For the third equality,
\(v_i-\widetilde u_i=\beta_ix^i\in(x^2)\)
for \(i\geq2\), and \(v_1=\widetilde u_1\).
Expansion again proves both containments.
All these ideal identities are transported by
the already proved ring maps and their inverses.

\paragraph{Frame transitions and the intrinsic image maps.}
Two generic frames of the same \(E\) differ by an
actual matrix \(C\in\operatorname{GL}_n(k)\),
\(k=\mathbb C(T)\). Their form matrices satisfy
\(B'=C^{\mathsf t}BC\).
For independent symmetric coordinate matrices the
substitutions
\begin{equation}
 b'_{ij}\longmapsto(C^{\mathsf t}BC)_{ij},\qquad
 b_{ij}\longmapsto(C^{-\mathsf t}B'C^{-1})_{ij}
 \label{eq:projective-generic-frame-coordinate-inverses}
\end{equation}
are inverse \(k\)-algebra maps. Multiplication of
the matrices shows both composites fix every entry.
The determinant identity
\(\det(B')=\det(C)^2\det(B)\) extends these maps to
the determinant localizations and then to their
fraction fields. The inverse vector changes identify
the two quadratic forms, so naturality identifies
their \(W_i\) and their generic images.

The base field in this assertion matters in the
coordinate construction. There is also a form
isometry for every \(G\in\operatorname{GL}_n(K_E)\),
with inverse \(G^{-1}\). For the actual choice
\(G=L^{-\mathsf t}\) from the pivot formulas, the
transformed matrix is diagonal. Its off-diagonal
entry of indices \(1,2\) is \(0\), whereas an
independent symmetric coordinate entry has no such
relation. Thus that specific isometry has the
displayed diagonal target and does not supply an
inverse substitution from all independent symmetric
entries. This calculation specifies the scopes of
the two actual maps.

Under the fraction-field identification from any
base frame, \(A_E(e_i)=j_E^*W_i\) is unchanged.
For \(u=A_E(v)\), every constructed inverse has
value \(v\), since its composite with \(A_E\) is
the identity. Hence the inverse on the image is
independent of the chosen frame, evaluation point,
and order used to construct the residue detector,
after the displayed identifications. This is an
equality of maps on the image.

For any second rank-\(n\) bundle \(E'\) on the
same projective space, there are inverse graded
algebra maps
\begin{equation}
 \Upsilon_{E,E'}=A_{E'}L_E:
       \operatorname{im}j_E^*\xrightarrow{\ \sim\ }
       \operatorname{im}j_{E'}^*,\qquad
 \Upsilon_{E',E}=A_EL_{E'}.
 \label{eq:projective-generic-generic-image-transport}
\end{equation}
Their two composites reduce to \(A_EL_E\) and
\(A_{E'}L_{E'}\) on the respective images, hence
are identities. They send \(j_E^*W_i\) to
\(j_{E'}^*W_i'\), and preserve every product by
the proved invariant-algebra identifications.

For equal determinant parity, let
\(\Theta_{E,E'}:H^*(Y)\to H^*(Y')\) be the
whole-ring map in
Corollary~\ref{thm:arbitrary-projective-quadratic-ring}.
In the even case every added term is divisible
by \(h'\); in the odd case every added term for
\(i\geq2\) is a multiple of \((W_1')^2\).
Their generic restrictions vanish by
\(j_{E'}^*h'=0\) and
\(j_{E'}^*((W_1')^2)=0\), respectively.
The class \(W_1\) maps to \(W_1'\).
Checking the generators therefore proves
\begin{equation}
 j_{E'}^*\Theta_{E,E'}=\Upsilon_{E,E'}j_E^* .
 \label{eq:projective-generic-whole-ring-image-compatibility}
\end{equation}
Together with the explicit inverse maps, this gives
the full comparison of the whole cohomology ring,
the quotient by the kernel, and the generic image.

The residues and specializations used here are those of
Gille and Szamuely,
\cite[Constructions 6.8.1 and 6.8.5--6.8.6, Proposition 6.8.2,
Lemma 6.8.4, Proposition 6.8.7, and Corollary 6.8.8,
pp.~172--176]{GilleSzamuelyResiduesC7}.
Every valuation in these formulas has characteristic-zero residue
field. The input coefficient order is invertible, and the degree-zero
retraction is verified by \(\partial_z\{z\}=1\); a degree-zero residue
itself has target \(H^{-1}=0\). For all degrees we use the same
residue construction as for the complex matrix. The required tensor
sequence remains exact for the indicated powers of \(\mu_2\),
as verified there.

\subsection{Coefficient detectors and their exact domains}
\label{sec:projective-generic-detector-comparisons}
The two useful coefficient detectors can be compared explicitly.
Let \(D_i^0\) denote just the first \(i\) pivot residues on
\(H^i(K_0)\), in the order already specified. Its target is \(H^0\)
of the field in the remaining variables, hence \(\mathbb F_2\).
Every later specialization fixes this scalar. Thus
\[
\lambda_i^0|_{H^i(K_0)}=D_i^0,\qquad
L_E(u)=\sum_{i=0}^n D_i^0\bigl(S(u^{(i)})\bigr)e_i
       \quad(u\in H^*(K_E)).
\]
The second equality holds on the whole cohomology ring as an equality
of the indicated additive maps: outside degree \(i\), \(\lambda_i^0\)
is zero by definition. For \(i=0\), both coefficient maps are the
identity on the constant group.

One can instead take the first \(i\) pivot residues directly on
\(H^i(K_E)\), keeping the projective variables in the coefficient
field. Denote this map by \(\widehat D_i\). It again ends in
\(H^0=\mathbb F_2\). The formula
\[
\widehat L_E(u)=\sum_{i=0}^n\widehat D_i(u^{(i)})e_i
\]
is additive on the whole field cohomology. On \(A_E(e_j)\), the
degree condition leaves \(i=j\), and the ordered pivot calculation
leaves the single symbol \(\{\delta_1\}\cdots\{\delta_i\}\), with
residue \(1\). Hence \(\widehat L_EA_E=1\). It follows that
\[
\widehat L_E=L_E\quad\hbox{on }\operatorname{im}j_E^*,
\]
because \(\widehat L_EA_EL_E=L_E\) there. This comparison does not
identify arbitrary full-domain residue orders.

The source-defined full-domain maps also give explicit projections.
The equalities \(Sr=1\) and \(L_EA_E=1\) imply
\[
(rS)^2=rS,\qquad (A_EL_E)^2=A_EL_E.
\]
Their images are respectively \(rH^*(K_0)\) and
\(\operatorname{im}j_E^*\), and each is the identity on that image.
The inverse \(L_E\) is a ring map on the latter image because it is
the two-sided inverse of the ring isomorphism \(A_E\). The
full-domain assertions just established are assertions about the
specified additive maps.

The line and sign conventions have concrete torsor identifications.
For a diagonal coefficient \(\delta\), the unit-vector equation is
\(\delta v^2=1\). Its equivariant maps to and from the root torsor
\(u^2=\delta\) are
\[
u=\delta v,\qquad v=u/\delta .
\]
They respect both equations and compose to the identity, so the line
class is exactly \(\{\delta\}\). For a uniformizer \(\pi\), choose the
constant \(\iota\in\mathbb C\) with \(\iota^2=-1\). The maps
\[
(z^2=\pi)\longrightarrow(w^2=-\pi),\quad w=\iota z,
\qquad z=w/\iota
\]
are equivariant inverse maps. Thus \(\{-\pi\}=\{\pi\}\).
The signed and unsigned cup-residue specialization formulas agree
on their full cohomological domains over these fields. This is the
explicit comparison with the specialization convention in the cited
source.

\subsection{The split case with its original coefficient convention}
\label{sec:projective-generic-split-junction}
\begin{corollary}
\label{thm:projective-split-generic-restriction}
Let \(E=\bigoplus_{j=1}^n\mathcal O_T(a_j)\), and let
\(m=\#\{j:a_j\text{ is odd}\}\).
The image, kernel basis, pair ideal, coefficient inverse and
quotient-to-image inverse of
Theorem~\ref{thm:arbitrary-projective-generic-restriction} apply to
this actual bundle. Its full source presentation may use
\(\beta_i^{\mathrm{sp}}=\binom mi\bmod2\) for every \(1\le i\le n\).
The pair generators alone generate the kernel exactly when \(m\)
is odd; when \(m\) is even the additional nonzero class \(h\) is
necessary. The specified maps between the generic images of any two
splitting lists are \(A_{E'}L_E\) and \(A_EL_{E'}\).
\end{corollary}
\begin{proof}
\label{sec:proof-projective-split-generic-restriction}
Whitney and the line formula give
\[
c_t(E)=\prod_j(1+\overline{a_j}h_Tt)=(1+h_Tt)^m .
\]
Thus \(\sigma=m\bmod2\), and the coefficient list in the nonzero
projective range is the stated binomial list. For \(i>d\) both
\(\beta_i^{\mathrm{sp}}h^i\) and the zero-representative expression
vanish. The identity substitutions on \(h,W_i\) therefore give
inverse maps between the two identical presentation ideals.
The characteristic classes in the generic theorem remain the same
actual classes.

On \(U_0=\{X_0\ne0\}\), the frames \(v_j=X_0^{a_j}\), with dual
powers for negative \(a_j\), make the earlier matrix chart the split
one. Its inverse reconstructs the pairing by
\[
b\Bigl(\sum u_jv_j,\sum w_jv_j\Bigr)=\sum_{i,j}u_i b_{ij}w_j .
\]
The origin in these coordinates belongs to \(U_0\), so the point
map is \(s_0\) and the origin pullback \(b_0=s_0^*\) gives the
quotient by \(h\) with inverse \(W_i^0\mapsto[W_i]\). The same
generator evaluations prove \(j_E^*=rj_0^*b_0\) on the full ring.
The residue construction specializes the base coordinates from
last to first to zero, as in the original split calculation.

The theorem now gives every stated image, kernel, and inverse map.
The pair ideal criterion follows from \(Q_{11}=\sigma h\):
for \(\sigma=1\) it contains \(h\); for \(\sigma=0\) its degree-two
component vanishes, whereas the basis contains the nonzero \(h\).
The image transports and their inverses were checked on every
image basis element above. This proves all parts of the corollary.
\end{proof}

\subsection{Parity quotients and coefficient representatives}
\label{sec:projective-generic-parity-quotient-comparison}
For clarity, the inverse maps on both parity quotients can be
written on their entire invariant basis. In the even model put
\[
I_{\mathrm{ev}}=(H,q_{ij}(u)),\qquad v_i=u_i .
\]
In the odd model put \(v_1=x\), \(v_i=u_i\) for \(i\ge2\), and
\[
I_{\mathrm{odd}}=(q_{ij}(v)).
\]
The latter ideal contains \(x^2=q_{11}(v)\); the differences between
\(v_i\) and the generators \(u_i+\beta_i x^i\) of the preceding
odd presentation lie in \((x^2)\), so expansion of each pair
polynomial proves equality with the ideal already computed.
In each model the isomorphism from the quotient to \(\Gamma_n\)
sends \([v_i]\) to \(e_i\). Its inverse is
\[
\sum_{i=0}^n c_i e_i\longmapsto
\left[c_0+\sum_{i=1}^n c_i v_i\right].
\]
The pair relations verify the product on every basis pair. One
composite fixes each \(e_i\); the other fixes the quotient generators
and its unit. They are therefore identities on both full domains.
Composing this map with \(L_E\) gives the inverse on the actual
generic image in the chosen parity coordinates.

The linear correspondence between the two whole parity models
also has a precise generic-quotient meaning. On their monomial
bases set
\[
J(H^r u_1^e u_I)=x^{2r+e}u_I,\qquad
0\le r\le d,\quad e\in\{0,1\},\quad I\subseteq\{2,\ldots,n\}.
\]
For the inverse write the unique integer exponent as \(s=2r+e\)
with \(e\in\{0,1\}\), and send \(x^s u_I\) to \(H^r u_1^e u_I\).
The exponent bounds give exactly the two stated basis ranges;
these maps preserve degree and compose to the identity.
Let \(q_{\mathrm{ev}},q_{\mathrm{odd}}\) denote the two maps to
\(\Gamma_n\). If \(r>0\), both images of the displayed basis vector
are zero, since \(H\) and \(e_1^2\) vanish respectively. If \(r=0\),
both are \(e_1^e\prod_{i\in I}e_i\). Thus
\[
q_{\mathrm{odd}}J=q_{\mathrm{ev}} .
\]
The inverse comparison gives equality in the other direction, so
\(J\) carries the two kernels bijectively and induces the algebra
isomorphism of their quotients that is the identity through
\(\Gamma_n\). Its inverse is induced by the stated exponent
division. On the whole models \(J\) is not an algebra map:
\(J(u_1^2)=0\), whereas \(J(u_1)^2=x^2\ne0\) for \(d\ge1\).

Finally the split and arbitrary-bundle conventions above \(d\)
can change these parity coordinates even though they give the same
source ring. Let \(\beta_i'\) be a second representative list with
\(\beta_i'=\beta_i\) for \(i\le d\), and put
\(a_i=\beta_i+\beta_i'\). In even parity, the two model coordinates
are related by
\[
H\longmapsto H',\qquad
u_i\longmapsto
\begin{cases}
u_i'+a_i(H')^{i/2},&i\text{ even},\\
u_i',&i\text{ odd}.
\end{cases}
\]
Every nonzero added term has \(i>d\); its square is
\(a_i(H')^i=0\). Thus the square-zero and truncation relations are
preserved. The inverse interchanges primes and unprimes; its second
addition cancels the first, proving both composites.
In odd parity the maps are
\[
x\longmapsto x',\qquad
u_i\longmapsto u_i'+a_i(x')^i\quad(i\ge2),
\]
with the reversed assignments for the inverse. The square of a
nonzero correction is \((x')^{2i}=0\), since \(i>d\), and again the
two additions cancel. Both maps preserve degree.
Indeed, compare \(W_i+\beta_i h^{i/2}\) for even \(i\) in the even model
and \(W_i+\beta_i W_1^i\) for \(i\ge2\) in the odd model
under the two conventions. The corrections vanish in the generic quotients.
They are multiples of \(H\) or \(x^2\), respectively.
Consequently their induced maps to the actual generic image are
the same maps already proved, with the same inverses.

\chapter{Incidence, order, and reconstruction}\label{ch:incidence-order}
\noindent\textit{Methods: completion graphs, parabolic cosets, categories of elements, barycentric coordinates, and quotient cones.}

A full flag records one incident member of every rank. If we forget some of its members, do the remaining rank changes connect all its completions? Theorem~\ref{io:thm-residues} identifies the fiber of an explicit orbit map with the components of the completion graph. If instead we keep all flags and erase the ranks, the switches themselves constrain the possible orders. Theorem~\ref{io:thm-flag-orders} describes exactly how much choice remains for a connected thin flag system. Theorem~\ref{io:thm-cosets} gives the inverse construction from a group with the parabolic intersection property.

The same attention to actual incidence governs the other constructions in this chapter. A Boolean lower ideal identifies the faces inside one simplex, while its vertex set can occur in several different simplices. The category-of-elements construction retains those actual simplices. For polygons, the orientation is a two-element set of flag orbits; the digon shows exactly how its image among vertex permutations can lose one of those choices. For convex polytopes, closure, polarity and the quotient-cone section supply the maps between open faces, closed faces and face intervals.

The proofs establish seven steps.
\begin{enumerate}
\item Adjacent incidences recover their rank layers. Thinness gives unique changes of a flag. Paths of allowed changes identify the fibers over partial flags, and noncommuting changes force adjacency of ranks.
\item In a regular flag action, those paths are right multiplications by a parabolic subgroup. The intersection identities give a common representative for every coset chain and reconstruct every section.
\item A face is its actual presheaf element together with its type. Restriction gives its Boolean lower ideal; ordered vertex subsets give precisely the semisimplicial face maps.
\item Barycenters identify the order complex with the glued realization. A separation of omitted generator indices constructs a common representative for every compatible ordered overlap.
\item A connected contour is a regular dihedral flag set. Its two rotation orbits give the orientation doublet and the inverse cyclic-torsor construction, including the parallel edges of a digon.
\item The three possible nontrivial types of pairwise lower bounds give the complete rank-three meet criterion. A square-torus example checks the clause missing from the shorter four-condition list.
\item A simplex-link identification proves the PL interval theorem. The double-suspension construction gives explicit finite posets testing the stronger topological assertions, while the triangular circle checks their separate dimension shift.
\end{enumerate}

Grothendieck's graph and contour notes occur in cote~75, scans~4--9 and~23--24 \citep{GrothCote75}. His incidence and type diagrams occur in cote~76, scans~3--5 and~16--30; the contour and cyclic-torsor descriptions occur in cote~78, scans~55--62. Cote~87, scans~28--41, develops convex faces, orientation doublets, bounded meets and joins, and the lower-sphere rank condition. Cote~88, scans~5--7, describes the chamber and wall-order data of a Coxeter flag \citep{GrothCote76,GrothCote78,GrothCote87,GrothCote88}.

Vince's incidence reconstruction, Schulte's regular coset construction, Davis's parabolic support theorem, Bj\"orner's regular-cell posets, Rockafellar's convex-face partition, Weis's proof of Alfsen's minimal-face formula, and Cannon's double-suspension theorem are the human results used at the exact scopes stated below. The compilation \citep[\S\S53 and 57]{Hua2026} gives proofs for ordered overlaps, the order on vertices and the exceptional orders. We compare these with Grothendieck's argument where they enter.

\section{Ranked incidences and their full flags}

\begin{definition}[Ranked incidence posets]\label{io:def-ranked}
A ranked incidence poset of rank \(r\geq1\) has proper ranks \(0,\ldots,r-1\), a least element of rank \(-1\), a greatest element of rank \(r\), and every maximal chain has one member of each rank. A full flag records its proper members. A partial flag is a subchain, possibly empty. The poset is \emph{thin} when every interval of rank difference two has exactly two interior elements. The completion graph of a partial flag joins two of its full-flag extensions when they differ at exactly one unprescribed rank. The poset is \emph{strongly flag-connected} when every completion graph is connected. The sets of faces and flags may be infinite.
\end{definition}

\begin{lemma}[Recovering adjacent ranks]\label{io:lem-adjacent-ranks}
Let \(F_0,\ldots,F_n\) be disjoint sets, with relations \(I_i\subseteq F_i\times F_{i+1}\) surjective onto \(F_{i+1}\). Equality and paths in these relations define a partial order. Its successive minimal-element layers are exactly the \(F_i\), its covers raise the layer by one, and its adjacent comparisons recover the \(I_i\). Every chain has at most \(n+1\) members. These constructions are inverse to taking adjacent comparisons in a finite-height poset with those layers and with every cover raising the layer by one. A partial chain extends to any larger set of ranks with the same maximum; deleting entries along increasing injections satisfies the semisimplicial face identities.
\end{lemma}
\begin{proof}\label{io:lem-adjacent-ranks:proof}
Every nonconstant relation path strictly increases the index, proving antisymmetry; concatenation proves transitivity. An element of positive rank has an incoming neighbor. Thus the minimal elements are \(F_0\); after removing them the same argument gives \(F_1\), and induction gives all layers. A path across more than one rank has an intermediate member, so cannot be a cover. A path across adjacent ranks is exactly an original incidence. Conversely, in finite height a comparison can be refined to a saturated chain, and the cover hypothesis makes its steps adjacent. This recovers the original order.

To extend a partial chain, fill between each consecutive pair of its retained entries using a relation path between them. Below its lowest entry, repeatedly use an incoming incidence. Select the requested additional ranks from these paths. The maximum remains unchanged. Deleting entries twice is deletion along the composite increasing injection, proving the last assertion.
\end{proof}

\begin{example}[A cover which skips a height layer]\label{io:ex-rank-gap}
The poset with covers \(b<c<d\) and \(a<d\) has successive minimal layers \(\{a,b\},\{c\},\{d\}\). Its adjacent-layer relations recover \(b<c<d\) and leave \(a\) incomparable with \(d\). Thus a bound on chain length alone does not recover the original order; the missing comparison is exactly the cover \(a<d\).
\end{example}

\begin{example}[Comparison directions forgotten by chains]\label{io:ex-order-directions}
Let \(P\) be the disjoint union of two three-element posets, each with two minimal elements below one maximal element. Let \(Q\) reverse the second component only. The identity on their six vertices identifies the sets of chains and therefore their order complexes and their face posets. However \(P\) has four minimal and two maximal elements, \(P^{\mathrm{op}}\) has two minimal and four maximal elements, and \(Q\) has three of each. These counts rule out an order isomorphism from \(Q\) to either \(P\) or \(P^{\mathrm{op}}\).
\end{example}

\begin{theorem}[Changes of a thin flag]\label{io:thm-flips}
In a thin ranked incidence poset there is a unique change \(s_i\) of a full flag at each rank \(i\). These changes are fixed-point-free involutions and satisfy
\[
 s_i s_j=s_j s_i\qquad(|i-j|\geq2).
\]
Every nonempty product at pairwise nonadjacent ranks has no fixed flag. Truncation at a retained rank commutes with changes below that rank and forgets changes strictly above it.
\end{theorem}
\begin{proof}\label{io:thm-flips:proof}
Between the neighbors of the rank-\(i\) entry lie exactly two possible entries. Replace the current one by the other, using the formal endpoints at the two extreme ranks. Repeating the replacement returns the original entry, and the entry changes. If \(|i-j|\geq2\), neither of the two neighboring entries used at rank \(i\) is changed at rank \(j\), and conversely. The replacements therefore commute. In a product over nonadjacent ranks, each selected entry is changed exactly once and no other selected operation changes it back; a nonempty such product changes the tuple. Truncation has the stated behavior because it deletes exactly the higher entries.
\end{proof}

\begin{example}[The square and tetrahedron]\label{io:ex-elementary-flags}
For a square with vertices \(v_i\) and edges \(e_i=v_iv_{i+1}\), indices modulo four, the eight flags are \((v_i,e_i)\) and \((v_{i+1},e_i)\). Changing rank zero exchanges the endpoints of an edge, while changing rank one exchanges the two edges at a vertex. Their respective orbit sets are the four edges and the four vertices.

A tetrahedral flag is an ordering \((a,b,c,d)\) of its four vertices, representing \(a\subset ab\subset abc\). Its \(24\) flags have changes given by the adjacent swaps of the four positions. The changes at ranks zero and two commute because they exchange disjoint pairs of positions.
\end{example}

\begin{theorem}[The exact residue fiber]\label{io:thm-residues}
Let \(F\) be the full flag set of a thin ranked incidence poset. For a set \(T\) of retained ranks, deletion induces a surjection
\[
 F/\langle s_i:i\notin T\rangle\longrightarrow\mathcal F_T(P).
\]
Its fiber at a partial flag is exactly the set of connected components of its completion graph. Thus these maps are all bijections exactly when the poset is strongly flag-connected; their identifications then commute with further deletion of ranks.

For any thin typed incidence structure with connected flag graph and with every partial flag extending, a type-preserving automorphism fixing one full flag is the identity. Consequently a subgroup regular on full flags is the entire type-preserving incidence automorphism group.

Now suppose every partial flag of a thin typed incidence structure extends. Let \(G\) act by type-preserving automorphisms, regularly on full flags. Fix a full flag \(c\), let \(\rho_i c=s_i c\), and put
\[
 P_T=\langle\rho_i:i\notin T\rangle,
 \qquad K_T=\operatorname{Stab}_G(c_T).
\]
Then \(P_T\subseteq K_T\), and the fiber of
\[
 G/P_T\longrightarrow G/K_T,\qquad gP_T\longmapsto gK_T
\]
at \(gc_T\) is canonically its completion-graph component set. These are left cosets; no normality assumption is needed. The coset assertion uses thinness and extension, without requiring the incidence structure to be a poset or its distant changes to commute.
\end{theorem}
\sourcecredit{Vince gives the incidence reconstruction and its connected-residue hypotheses in \S3, Theorems~3.1--3.3, pp.~5--8 \citep{Vince1983}. His Figure~2 exhibits the need for the residue condition. Grothendieck poses the singleton and general partial-flag recovery questions in cote~76, scans~4--5 \citep{GrothCote76}. For the regular-action calculation see also
\citet[``Incidence, thinness and flags'', residue criterion]{EarlierIncidenceDraft2026}.
The displayed component and coset maps specify the passage between these formulations. For three ranks see Proposition~\ref{rf:prop-poly-residue}.
Proposition~\ref{ivp:split} counts the vertices and faces of
the surface obtained by separating these components.
Section~\ref{ivs:base} shows why even an orbit containing all
full flags need not account for every incident pair. The general flag-fixing rigidity is also Lemma~\ref{rf:lem-poly-rigidity}; Grothendieck gives its rank-changing mechanism in cote~70, scan~118, conditions~(19)--(22) \citep{GrothCote70}.}
\begin{proof}\label{io:thm-residues:proof}
A partial flag extends to a maximal chain, so deletion is surjective. An allowed change preserves every retained entry. A path in its completion graph is exactly a word in those changes; its components are therefore their orbits. This proves the first assertion, including the empty partial flag.

An automorphism commutes with each unique rank change. Under the identification \(G\to F\), \(g\mapsto gc\), the rank-\(i\) change is consequently right multiplication by \(\rho_i\). Also \(\rho_i^2=1\). Each generator omitted from \(T\) fixes \(c_T\), proving \(P_T\subseteq K_T\). The full flags extending \(c_T\) are \(K_Tc\), and their allowed-change components are precisely \(kP_Tc\). Translation by \(g\) proves the claimed fiber identification and supplies its inverse.

For the rigidity assertion, an automorphism fixing a full flag and commuting with each unique change fixes every flag reached from it. Connectivity makes this every full flag. Each object belongs to a full flag, so the automorphism fixes every object. If \(G\) is regular on flags and \(h\) is any type-preserving incidence automorphism, choose the unique \(g\in G\) with \(gc=hc\). Then \(g^{-1}h\) fixes \(c\), so it is the identity. This proves the whole-group assertion.
\end{proof}

\begin{example}[Identifying two octahedral vertices]\label{io:ex-octahedron}
Take opposite apices \(u,d\), four equatorial vertices \(v_i\), the four equatorial edges, eight radial edges and eight triangular faces \(uv_iv_{i+1}\), \(dv_iv_{i+1}\). Identify \(u,d\) to a single vertex \(p\), retaining all edge and face objects and their incidences. The resulting poset is thin. The original flag map is a bijection on its \(48\) flags and commutes with every rank change, because no edge or face contains both apices. Its flag graph is connected. At \(p\), however, the completion graph has the two eight-cycles inherited from \(u\) and \(d\). The formal-to-actual vertex map therefore has six vertices in its source, five in its target, and a two-element fiber at \(p\).
\end{example}

\subsection{The orders with a given set of flags}\label{io:orders}

Suppose someone hands us the nonempty flags ordered by inclusion
but erases the types. The minimal objects are the individual
faces, and a flag is determined by the minimal objects below it.
Two faces are comparable precisely when some flag contains them
both. So we know the comparability graph. To recover the order
one must direct its edges transitively. Every such orientation
has exactly the required flags, since the nonempty cliques are
exactly the nonempty chains.
This is the question at the turn of scans~3 and~4 of cote~76
\citep{GrothCote76}.

In the thin case we can give all the answers just by looking at
which changes of a full flag commute. For now suppose the full
flag graph is connected. No connectivity of the smaller residues
is required. As usual the two formal endpoints are omitted.

Choose a full flag and give its members distinct colors. Across
an adjacency keep the common colors and give the entering face
the color of the departing face. This colors every face consistently,
since one rank assignment exists and propagates by this rule.
The colors are therefore intrinsic up to a common permutation.
The same is true of the switches \(s_i\), defined by replacing
the face of color \(i\).

\begin{theorem}[Orders recovered from the switches]\label{io:thm-flag-orders}
Let the flags come from a thin ranked incidence poset with
connected full flag graph. On the colors join \(i\) to \(j\) if
\(s_i s_j\ne s_j s_i\) as permutations of the full flags.
Each component is a path, possibly a single vertex. All orders
on the proper faces having the given flags are obtained as follows.
Order the components arbitrarily, read each path in either
direction, and order comparable faces by the resulting order
of colors. If there are \(b\) components and \(a\) of them have
at least two vertices, this gives exactly \(b!\,2^a\) orders on
the given set of faces.
\end{theorem}
\sourcecredit{The first step below is the elementary forcing rule
for transitive orientations, as in \citet[\S4, p.~206, before
Theorem~4.1]{ivMS99}. The rest of the argument uses the changes
of Theorem~\ref{io:thm-flips}.}
\begin{proof}\label{io:thm-flag-orders:proof}
In any order with these flags, the two faces exchanged across
an adjacency are incomparable. Otherwise their union with the
common faces would be a longer chain. They have the same position
relative to each common face, since placing one below it and the
other above it would make them comparable. Thus the ordering
of the colors in any one full flag propagates unchanged along
every path of flags. Each comparison occurs in some full flag,
so this ordering determines the whole partial order.

The resulting positions give ranks. Indeed every maximal chain
uses them all, and a comparison across a gap can be filled by
extending to a full flag. The two completions of a panel are
unchanged. By Theorem~\ref{io:thm-flips}, noncommuting switches
must occupy consecutive positions. In particular the graph is a
subgraph of the path in the original rank order. Each component
must occur as one consecutive block, in one of its two readings.

For the converse, cut the original rank list between \(k\)
and \(k+1\) whenever the corresponding switches commute. Then
\emph{every} switch on one side commutes with every switch on
the other. Every lower face lies below every upper face. To
see this, take a full flag through the lower face and a second
through the upper face. In a path joining them, put all changes
above the cut first. At the intermediate flag the lower part is
still that of the first flag and the upper part is already that
of the second.

Consequently the poset is the ordinal sum of the blocks. Between
different blocks all comparisons are present. Permuting the
summands and reversing the order inside any of them preserves
exactly the sets that are chains. Distinct choices of the block
order or the direction of a nonsingleton block already give
different orders on our first full flag. This proves the count.
\end{proof}

\begin{example}[A connected ambiguity]\label{io:ex-ordinal-cube}
Put two incomparable points below every proper nonempty face
of a cube. A full flag is a choice of point and a cube flag.
The first switch exchanges the points independently of all
the cube switches. Each adjacent pair of cube switches fails
to commute, as one sees by walking around a square or around
the three edges at a vertex. The graph on colors therefore has
one isolated vertex and a path on three vertices.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
 \foreach \h/\first/\last in {0/8/6,6.6/6/8}{
  \begin{scope}[xshift=\h cm]
   \draw[thick] (1.55,0)--(4.35,0);
   \foreach \x/\v in {0/2,1.55/\first,2.95/12,4.35/\last}{
    \fill (\x,0) circle(2.1pt);
    \node[below=3pt] at (\x,0) {\(\v\)};}
  \end{scope}}
\end{tikzpicture}
\end{center}
Here the numbers count faces at successive ranks, and the lines
join colors with noncommuting switches. Reversing only the cube
changes the list from \((2,8,12,6)\) to \((2,6,12,8)\).
The latter is neither the original list nor its reverse, so the
new order is isomorphic to neither the original nor its dual.
All completion graphs are connected in this example. They are
products of the allowed point choices with cube completions.
With a cube vertex or square fixed one walks around a triangle
or a square, respectively. At a fixed edge the choices of its
vertex and square are independent. With nothing fixed one can
walk along the cube edges and change the flag at each vertex.
Fixing two cube entries leaves a single switch.
\end{example}

\section{The regular coset construction and quotient residues}
\label{io:sec-regular-cosets}

In the chamber complex of \citet[\S\S1.1--1.2,
pp.~170--171]{IVTitsWeyl}, a simplex is a family of cosets with
a common representative. Grothendieck starts with the flag set
and complementary generator orbits
\citep[scans~4--6, 40--43, 57]{GrothCote70}. The issue is
whether pairwise incidence already produces a common flag and
whether the flag can be recovered uniquely. For the string
case both questions can be answered by factoring the stabilizer
of a single face.

Let \(I=\{0,\ldots,r-1\}\), let \(G\) be generated by nonidentity involutions \(\rho_i\), and write \(G_J=\langle\rho_j:j\in J\rangle\), with \(G_\varnothing=\{1\}\). The \emph{string intersection conditions} are
\[
 \rho_i\rho_j=\rho_j\rho_i\quad(|i-j|\geq2),
 \qquad G_J\cap G_L=G_{J\cap L}\quad(J,L\subseteq I).
\]

\begin{theorem}[Reconstruction from parabolic cosets]\label{io:thm-cosets}
Under the string intersection conditions, take the left cosets \(gG_{I\setminus\{i\}}\) as the rank-\(i\) faces. Declare faces of different ranks incident when their cosets intersect, order by rank, and adjoin bottom and top. This gives a thin, strongly flag-connected ranked incidence poset. Its full flags are exactly
\[
 g\longmapsto\bigl(gG_{I\setminus\{0\}},\ldots,
                     gG_{I\setminus\{r-1\}}\bigr),
\]
and its full rank-preserving automorphism group is the left action of \(G\).

Conversely, suppose a group \(G\) of rank-preserving automorphisms of a thin strongly flag-connected ranked incidence poset acts regularly on full flags. Then the string intersection conditions hold. Its inverse face identification is \(gG_{I\setminus\{i\}}\mapsto gc_i\). A section between two fixed faces is the same construction on the intervening interval of generators, with exterior entries fixed.
\end{theorem}
\sourcecredit{These are the regular incidence and string \(C\)-group constructions. Schulte gives the stabilizer identities and the reconstruction in \S\S3--4, especially Lemmas~3.1--3.6 and Theorems~4.1--4.2, pp.~5--13 \citep{Schulte2017}.
Schulte uses right actions. Inversion takes the right cosets
there to our left cosets. The proof below gives the actual coset and section maps.}
\noindent\textit{Proof mechanism.} The string condition factors the stabilizer of a middle rank into lower and upper groups. That factorization proves transitivity of incidence and produces a common representative for every chain. The intersection identities then determine the flags and every residue.
\begin{proof}\label{io:thm-cosets:proof}
Write \(G_i=G_{I\setminus\{i\}}\). At rank \(j\), the lower and upper generators commute, so
\[
 G_j=G_{\{0,\ldots,j-1\}}G_{\{j+1,\ldots,r-1\}}.
\]
For successive incidences of ranks \(i<j<k\), translate the middle face to \(G_j\). The outer faces have representatives \(a,b\in G_j\). Every element of \(G_j\) belongs to \(G_iG_k\): its upper factor belongs to \(G_i\), its lower factor to \(G_k\). Thus \(a^{-1}b\in G_iG_k\), which means \(aG_i\cap bG_k\ne\varnothing\). This proves transitivity of the proposed order. Antisymmetry follows from ranks and equality of intersecting same-rank cosets.

Every chain has a common representative. Induct on its length, translate a common representative for all but its last face to \(1\), and let \(j\) be the last retained rank before the new rank \(k>j\). The new face is \(hG_k\) with \(h\in G_j\). Write \(h=h_+h_-\) with upper and lower factors. Since \(h_-\in G_k\), its coset is \(h_+G_k\). The element \(h_+\) belongs to every earlier \(G_i\), since their ranks are at most \(j\). It is the required common representative. This also extends every chain to a full flag.

The intersection identities give \(\bigcap_{i\in T}G_i=G_{I\setminus T}\). For all ranks this is trivial, proving uniqueness of the representative of a full flag. Omitting only rank \(i\) leaves the two representatives in \(\langle\rho_i\rangle\); hence thinness. A partial flag has representatives \(gG_{I\setminus T}\), connected by words in the omitted generators. Thus every residue is connected, including the whole flag graph.

Left multiplication is regular on full flags. An arbitrary rank-preserving automorphism commutes with each unique rank change. Compose it with a left translation to fix the base flag. The composite fixes each neighboring flag and, along paths, every flag. Every face belongs to a flag, so the composite is the identity. This proves the full automorphism assertion.

Conversely, automorphisms commute with changes and regularity transfers the involution and distant-commutation identities to the base-neighbor elements \(\rho_i\). Global connectivity gives generation. By Theorem~\ref{io:thm-residues}, strong flag connectivity identifies \(G_J\) with the stabilizer of the base partial flag of ranks \(I\setminus J\). Intersecting two such stabilizers gives the stabilizer of their union, proving the intersection identities. The face stabilizer is \(G_i\), so \(gG_i\mapsto gc_i\) is a bijection. Two faces occur in one flag exactly when their cosets have a common representative, proving preservation and reflection of order.

For a section between ranks \(a<b\), retain the base entries outside \(a<i<b\). Its full flags differ exactly by the intervening subgroup. The preceding flag bijection identifies its faces with that subgroup's parabolic cosets. Forgetting the fixed exterior entries is the section map, and adjoining them is its inverse. No finiteness of the group was used.
\end{proof}

\begin{corollary}[The string Coxeter instance]\label{io:cor-coxeter-polytope}
The standard parabolic-coset construction of a string Coxeter system gives the ranked incidence poset of Theorem~\ref{io:thm-cosets}. Its rank-two sections are the polygons of the specified adjacent orders, including digons for order two and the infinite polygon for infinite order. For every nonempty set of pairwise nonadjacent simple generators, the product over that set is nonidentity. A choice of one flag identifies a regular homogeneous flag set with the regular group torsor.
\end{corollary}
\begin{proof}\label{io:cor-coxeter-polytope:proof}
For a Coxeter system, the set \(S(w)\) of letters in a reduced expression is well-defined, and
\[
 W_J=\{w:S(w)\subseteq J\}.
\]
These are Davis's Proposition~4.1.1 and Corollary~4.1.2, with Theorem~4.1.6 giving the parabolic Coxeter systems \citep[pp.~44--45]{Davis2008}. Compare also \citet[Theorem~4.1.6 and Proposition~4.1.7,
pp.~42--43]{IVDavisSecond}.
They imply \(W_J\cap W_L=W_{J\cap L}\). Theorem~\ref{io:thm-cosets} applies. For a pairwise nonadjacent set \(J\), its parabolic Coxeter presentation has only commuting involutions, hence is \((\mathbb Z/2)^J\); the product of all its indicated generators is nonidentity. The two-generator parabolic is dihedral of the specified order, so the section identification and Theorem~\ref{io:thm-contour-classification} give its polygon. Finally \(g\mapsto gc\) is the pointed regular-torsor identification.
\end{proof}

In the notation of \citet[scans~4--5]{GrothCote70}, the
cartographic group \(G_n\) maps onto \(\Gamma_{p_*}\).
The pointed flag set is \(G_n/H\), where \(H\) is the
\emph{kernel} of that map. The denominator on scan~5 names the
quotient instead. The independent set on scan~4 must be
nonempty. Compare \citet[K70-01, scans~4--6]{IVK70Reading}
and \citet[7011--7012 and 7101--7102]{IVCote70Dossier}.

\begin{proposition}[The lower, upper and interval quotient maps]\label{io:prop-quotients}
Let \(s_0,\ldots,s_n\) act on a set \(F\), with distant commutations. Put
\[
 H_i^- =\langle s_0,\ldots,s_{i-1}\rangle,
 \qquad H_i^+=\langle s_{i+1},\ldots,s_n\rangle.
\]
The lower group acts on \(F/H_i^+\), and its orbits are the fibers of the quotient retaining rank \(i\). Further lower-type quotients are the formal partial flags retaining those types and \(i\). The upper statement is obtained by reversing ranks. For \(i<j\), quotient by the generators below \(i\) or above \(j\); the internal generators \(s_{i+1},\ldots,s_{j-1}\) act, and their orbits are the formal partial flags retaining \(i,j\). These identifications use the same representatives. For the regular action \(F=G\) satisfying the string intersection conditions of Theorem~\ref{io:thm-cosets}, these sections are its actual coset sections, and the intervening group acts faithfully on their full flags.
\end{proposition}
\begin{proof}\label{io:prop-quotients:proof}
The lower and upper groups commute because their indices have a separating rank. Thus each acts on the other's orbit set. Taking both sets of orbits is quotienting by the subgroup they generate, which omits exactly rank \(i\). The same argument after retaining a prescribed set of lower generators gives its partial-flag map. For an interval, every internal index is at distance at least two from each exterior index, so the identical argument retains exactly the two endpoints. In the coset construction, the section's full flags identify with its intervening subgroup and that group acts regularly. This supplies both the actual section comparison and preservation of the order of each element on its full flags.
\end{proof}

\begin{proposition}[When a polygon loses half its turns]
\label{io:prop-halfturn}
In the regular flag action of a group \(G\) generated by
involutions with distant commutations, take one of the quotients
in Proposition~\ref{io:prop-quotients}. Write \(A\) for the group
generated by the internal moves and \(B\) for the group generated
by the discarded exterior moves. The endpoint moves belong to
neither list. On each component of the quotient the acting group is
\[
                        A/(A\cap B)
\]
in its regular action. The kernel \(A\cap B\) is central in \(A\).
In particular, for adjacent internal moves \(s,t\), the order
\(m\) of \(st\) is unchanged, with just one exception. For finite
even \(m\) it falls to \(m/2\) exactly when \((st)^{m/2}\in B\).
\end{proposition}

For the corresponding calculation on a single orbit without
regularity, see Proposition~\ref{io:prop-rotation-subgroup}.
The order comparison is the question on scans~42--43 of
\citet{GrothCote70}. The margin on scan~43 singles out the
incidence case. For that case compare the section isomorphism of
\citet[Theorem~4.2(a), pp.~12--13]{Schulte2017}.
A related use of dihedral centralizers occurs in
\citet[Lemma~3.1 and Theorem~3.2, pp.~7--8]{IVRotaryUnfaithful}.
They intersect the two end dihedral groups in rank four to decide
when a flag is lost in passing to incidence chains. Here the
retained and discarded moves have a rank between them. The
calculation concerns the order seen on just one section.

\begin{proof}\label{io:prop-halfturn:proof}
Use right moves on the flags \(G\). A component consists of the
cosets \(gaB\) for \(a\in A\). Every element of \(B\) commutes
with \(A\), so the stabilizer in \(A\) of each such coset is
\(A\cap B\), and this intersection lies in the center of \(A\).
Thus the map \(a\mapsto gaB\) gives the asserted regular action.
If \((st)^h\in B\), conjugating it by \(s\) both preserves and
inverts it. Hence \((st)^{2h}=1\). The cyclic subgroup has at
most one nonidentity element with this property, giving exactly
the test stated.
\end{proof}

This also tests the fixed-point condition on scans~40--42.
A product of nonconsecutive internal generators fixes a quotient
flag exactly when it belongs to \(B\), in which case it fixes the
whole quotient. In the string \(C\)-group case the intersection is
trivial. For a general transitive flag set the test at a
representative \(x\) is \(xa\in xB\), which can depend on \(x\).

\begin{example}[A hexagon becomes a triangle]\label{io:ex-halfturn}
On \(\mathbb Z/6\mathbb Z\) with one extra letter \(*\), set
\[
 s_0(x)=-x,\qquad s_1(x)=1-x,\qquad
 s_2=(0\ *),\qquad s_3(x)=x+3 .
\]
The three displayed functions fix \(*\). Use the regular action
of the group they generate, so the letters themselves are not
the flags. Distant generators commute and are distinct, which
checks every nonempty independent product since there is no
independent triple. All adjacent orders are six. Indeed \(s_0s_1\)
is translation by \(-1\) on the six letters. Each of \(s_1,s_3\)
is a product of three disjoint transpositions, and multiplying by
\(s_2\) turns one transposition into a three-cycle. Now fix rank
two and take the lower section. The discarded group
\(\langle s_3\rangle\) is exactly the half-turn subgroup of
\(\langle s_0,s_1\rangle\). Its quotient has two distinct
reflections with product of order three. The resulting section
is a triangle and still passes the independent-product test.
\end{example}

The flag set here has only one facet since \(s_3\) already lies
in \(\langle s_0,s_1\rangle\)
\citep[Proposition~2.2, p.~6]{IVRotaryUnfaithful}.
Conversely, for this lower section in rank four with \(m>2\)
finite, a drop forces \(s_3=(s_0s_1)^{m/2}\), hence a single
facet. Identifying the half-turns of the two end polygons, as in
case~(v) of \citet[Theorem~3.2]{IVRotaryUnfaithful}, is a
different relation. The right end half-turn can use \(s_2\),
which is unavailable in \(B\). For the simpler operation of
dividing a polygon itself by its half-turn, compare the square
and digon in \citet[p.~409]{IVVoltage}.

\begin{example}[Freeness and orders on quotient residues]\label{io:ex-dihedral-quotients}
For the first two calculations see
\citet[7113--7116, checks 70C10--11]{IVCote70Dossier}.
For the rank-three question below compare its claim~7127.
Take first the regular \(D_8\)-action of
Example~\ref{ex:flags-two-darts}. For the tuple
\((r^2,r^2s,rs,s)\) all nonempty independent products
act freely, yet \(H_1^+=D_8\). The lower quotient has one
element. Reversing the labels gives the upper failure.

On \(F/\langle s_3\rangle=F/\langle s\rangle\), the lower generators \(s_0,s_1\) descend and their product is \(s\). That product has order two on \(F\) and order one on the quotient. For an internal-interval instance, use the regular action of \(D_8\times\langle t\rangle\times\langle u\rangle\), with independent central involutions \(t,u\), and the six generators
\[
 (t,r^2,r^2s,rs,s,u).
\]
An independent product involving \(t\) or \(u\) is nonidentity in that factor; all other tests are the four-generator tests above. For endpoints \(0,2\), the exterior generators at \(3,4,5\) generate \(D_8\times\langle u\rangle\). Their quotient has two elements and its only internal generator, \(r^2\), is the identity.

There is also a rank-three example with both adjacent orders four: take \((t_0,t_1,t_2)=(s,rs,r^2s)\) on the regular \(D_8\)-set. Its independent product is \(t_0t_2=r^2\ne1\). Both end parabolics are \(D_8\), while \(\langle t_0,t_2\rangle\) has order four. Thus its formal vertex and face sets are singletons and its edge set has two elements. The map from its eight original flags to actual incidence chains has two target elements and fibers of size four. The Coxeter group of type \([4,4]\) maps onto \(D_8\) by sending its generators to the \(t_i\). The four-element fibers arise in the next map, from \(D_8\) to chains.

The regular-action qualification in Proposition~\ref{io:prop-quotients} is also necessary even when the generator group satisfies the intersection property. Let \(S_4\) act naturally on \(\{1,2,3,4\}\), with \((s_0,s_1,s_2)=((12),(23),(34))\). The quotient by \(\langle s_2\rangle\) has the three orbits \(\{1\},\{2\},\{3,4\}\). Its descended \(s_0\) fixes \(\{3,4\}\), although \(s_0\) has order two. The map \(g\mapsto g(3)\) from the left regular action is equivariant. It sends the regular residue through the identity to this fixed quotient section.
\end{example}

\section{Boolean lower ideals and typed presheaves}

\begin{definition}[Boolean incidence data]\label{io:def-boolean}
A Boolean incidence poset is a poset \(D\) for which each principal lower ideal is the nonempty subset poset of a finite set. The whole poset may be infinite. Write \(V\) for its minimal elements and \(V_d=\{v\in V:v\leq d\}\). For any set \(T\), a \(T\)-typing is a map \(\tau:D\to\mathcal P^*_{\mathrm{fin}}(T)\) inducing an order isomorphism on each principal lower ideal onto the nonempty subsets of \(\tau(d)\). Morphisms of typed posets preserve type and order.
\end{definition}

\begin{theorem}[The category of elements]\label{io:thm-presheaves}
The \(T\)-typed Boolean incidence posets are equivalent to contravariant set-valued functors on \(\mathcal P^*_{\mathrm{fin}}(T)\). The two constructions are
\[
 D_X=\{(I,x):x\in X(I)\},\qquad
 (J,y)\leq(I,x)\Longleftrightarrow J\subseteq I,
 \ y=\operatorname{res}_{I,J}x,
\]
and \(X_D(I)=\{d:\tau(d)=I\}\), with the unique lower face as restriction. Their natural isomorphisms preserve the actual elements.

For an untyped Boolean poset, \(d\mapsto V_d\) gives the typing over its actual vertex set, and each singleton fiber has one element. A coloring \(c:V\to T\), injective on each \(V_d\), gives the typed fiber
\[
 X(I)=\coprod_{\substack{J\subseteq V\text{ finite, nonempty}\\c|_J:J\xrightarrow{\sim}I}}
                         \{d:V_d=J\}.
\]
Conversely the actual vertex set is \(\coprod_{t\in T}X(\{t\})\), with its indicated color map. The colors actually used are precisely those \(t\) for which
\(X(\{t\})\ne\varnothing\). Neither injectivity nor surjectivity
of the color map is required. There is no object of empty type.
\end{theorem}
\sourcecredit{Grothendieck gives the Boolean-ideal, actual-vertex and external-color constructions in cote~76, scans~16--20 \citep{GrothCote76}. The formulas specify the equivalence on arrows as well as objects.}
\begin{proof}\label{io:thm-presheaves:proof}
Restriction identities give reflexivity and transitivity of the displayed relation; comparisons in both directions have equal types and equal elements, proving antisymmetry. The ideal below \((I,x)\) consists exactly of its restrictions to nonempty subsets of \(I\). Conversely, the unique lower face of each smaller type composes to the unique face of the final type, so defines a functor. The maps \(d\mapsto(\tau(d),d)\) and \((I,x)\mapsto x\) give the two inverse identifications. Natural transformations act componentwise and preserve order. A type-preserving order map preserves the unique lower face of each type and therefore gives a natural transformation.

A minimal element of a principal lower ideal is minimal in all of \(D\), because any smaller element would lie in the same ideal. Its atoms are therefore the actual vertices \(V_d\), proving the canonical typing. A color-injective face restricts to the actual vertex subset mapping to each smaller color set; this gives the displayed coproduct restriction. In reverse, the singleton-type objects are exactly the minimal elements of \(D_X\). These formulas recover both the objects and their restrictions.
\end{proof}

\begin{proposition}[The map to the vertex complex]\label{io:prop-vertex-complex}
For a Boolean incidence poset, \(d\mapsto V_d\) maps onto a downward-closed family of nonempty finite vertex subsets and is an isomorphism on every principal lower ideal. It is globally injective exactly when every \(d\) is the least upper bound in \(D\) of its vertices. Equivalently, adjoining a new bottom element gives a meet-semilattice.
In these cases the vertex map is an order isomorphism onto the
nonempty face poset of that abstract simplicial complex.
\end{proposition}
\sourcecredit{For the meet criterion see
\citet[\S2.3, p.~8]{Bjorner1984}. Here the new bottom represents
the empty face.}
\begin{proof}\label{io:prop-vertex-complex:proof}
All nonempty subsets of \(V_d\) occur uniquely below \(d\). If the vertex map is injective and \(e\) is an upper bound of the vertices of \(d\), its Boolean ideal has a face with vertex set \(V_d\). Injectivity makes that face \(d\), proving \(d\leq e\). Conversely, two faces with the same vertex set are the same least upper bound. The same argument proves order reflection when the map is injective.

Under this identification the meet is intersection, with the
new bottom for a disjoint pair. Conversely suppose meets exist
after adjoining the bottom. If \(V_d=V_e\), all these vertices
lie below \(d\wedge e\), so the meet has this same nonempty vertex
set. The unique face with that vertex set below \(d\) is \(d\)
itself, and likewise below \(e\). Hence \(d=e\).
\end{proof}

\begin{example}[Joins alone do not make a Boolean ideal]\label{io:ex-nonboolean-join}
Let \(a,b,c\) be three incomparable minimal elements below a greatest element \(u\), with no others. Every nonempty bounded finite subset has a join, and each element is the join of its minimal elements. The vertex-set map has image
\[
 \{\{a\},\{b\},\{c\},\{a,b,c\}\}\subset\mathcal P^*(\{a,b,c\}).
\]
It omits all three two-element subsets. In particular the ideal below \(u\) has four elements instead of seven, which proves the failure of Booleanity with the exact order map displayed.
\end{example}

\begin{example}[The empty type adds a lower object]\label{io:ex-empty-type}
Extend the type category to include \(\varnothing\), and give both \(\varnothing\) and \(\{t\}\) a singleton fiber with the unique restriction. Its category of elements is a two-element chain. The empty-type element is minimal; the singleton-type element is not. Deleting the empty-type object recovers the one-vertex Boolean poset. This gives the explicit change caused by including empty types.
\end{example}

\section{Ordered simplices, realization and overlap}

The order on the vertices of each simplex records which face
operators to use. For the convention on increasing injections
and the construction from an ordered simplicial complex, see
\citet[\S1, p.~322]{ivRS71}. Grothendieck asks how much of
this order can be read from the incidence data
\citep[cote~76, scans~21--25]{GrothCote76}. We allow several
simplex objects on the same vertices.

Give each face of a Boolean poset a linear order on its actual vertices, compatible with every lower face. A morphism of such data sends a face to one of the same dimension, carries its ordered vertices bijectively in order onto those of its image, and commutes with every lower-face restriction. Thus it induces an order isomorphism on each principal lower ideal. It need not be globally injective.

\begin{theorem}[Locally ordered faces]\label{io:thm-ordered-simplices}
Locally ordered Boolean incidence posets with these morphisms are equivalent to semisimplicial sets whose vertices within each simplex are distinct, with degree-preserving maps commuting with face maps. Here the indexing category consists of finite nonempty linearly ordered sets and increasing injections. A face with \(k+1\) vertices gives a \(k\)-simplex, and increasing injections select its ordered vertex subsets. Conversely the actual simplices form the Boolean face poset.
\end{theorem}
\begin{proof}\label{io:thm-ordered-simplices:proof}
The unique face on an ordered subset defines each face map. Selecting two subsets successively equals selection along the composite injection, giving the semisimplicial identities. Conversely, in a simplex with distinct vertices, different subsets of positions give different face objects, because their vertex sets differ. The face relation is transitive, and equal dimension permits only the identity injection; it is therefore a partial order with the asserted Boolean ideals. The order of positions supplies the compatible vertex orders.

A degree-preserving semisimplicial map takes the ordered vertices of a simplex to the ordered vertices of its image. Both lists have the same length and distinct members, so this is a bijection on that face. Conversely the specified local vertex bijections commute with every subset selection. These are the inverse constructions on arrows, and the object constructions return the same actual simplices and faces.
\end{proof}

\begin{proposition}[Global vertex orders]\label{io:prop-global-orders}
For finite locally ordered Boolean data, a global total order inducing the local orders exists exactly when the directed actual-edge graph has no directed cycle. For arbitrary such data, a partial order inducing those orders and whose comparable distinct pairs are exactly actual edge endpoints exists exactly when the oriented-edge relation is irreflexive and transitive; it is then unique. When the canonical face-to-vertex-set map \(d\mapsto V_d\) is injective and a global order extends the local orders, that map gives a simplicial inclusion into the order complex. Its image consists precisely of the chains which occur as actual faces.
\end{proposition}
\sourcecredit{In cote~76, scans~23--24, condition (b) places comparable vertices under a common simplex. Condition (c) orders every simplex totally. The resulting order has exactly the edge comparisons. Theorem~57.5 of the compilation \citep[\S57, p.~288]{Hua2026} gives the transitivity criterion and the example of the triangle boundary. The first assertion above asks the different question of extending to a total order with extra comparisons allowed.}
\begin{proof}\label{io:prop-global-orders:proof}
A total order cannot contain a directed cycle. Conversely a finite acyclic directed graph has a vertex with no incoming edge: otherwise repeatedly taking incoming edges eventually repeats a vertex. Remove such vertices successively. Their removal order puts every directed edge forwards, and every pair inside a face is an edge with its local orientation, so it induces every local order.

The strict relation of a partial order with exactly the stated comparable pairs must be the oriented-edge relation itself. Irreflexivity and transitivity are precisely what make that relation a strict partial order. Adding equality gives the unique required order. Finally each actual face is an ordered chain, and injectivity on vertex sets gives the claimed inclusion; its image is exactly the chains represented by the original faces.
\end{proof}

\begin{example}[Three order controls]\label{io:ex-order-controls}
Two distinct edges can share the same endpoints while each has a Boolean lower ideal. Give them opposite orders. Their oriented-edge relation contains both directions and cannot extend to a total order. Three edges oriented cyclically give another directed-cycle obstruction. On the other hand, the boundary of a triangle with the order \(0<1<2\) has a transitive edge relation and a compatible global order, but its inclusion into the order complex omits the three-vertex simplex. In particular filling every composable edge pair by a triangle implies transitivity, but is unnecessary for it.
\end{example}

\begin{example}[Two triangles with one common edge]\label{io:ex-ordered-pair}
The two notions of order already differ in the left-hand pair of
triangles in \citep[Figure~17, p.~288]{Hua2026}. Read the faces
in increasing order. In the complex \(012\cup123\) the order
\(0<1<2<3\) induces both face orders. The edge relation itself
is missing \(0\prec3\), although \(0\prec1\prec3\). Thus the
displayed order extends the edge relation, and the two edges
\(01,13\) have no filling. This affects the label (2 bis) on
that pair of triangles. The criterion of Theorem~57.5 applies
without change.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,every node/.style={font=\small}]
 \foreach \h/\a/\b/\c/\d in {0/0/1/2/3,6.1/1/0/3/2}{
  \begin{scope}[xshift=\h cm]
   \coordinate (P\a) at (0,0);
   \coordinate (P\b) at (1.85,-.91);
   \coordinate (P\c) at (1.85,.91);
   \coordinate (P\d) at (3.7,0);
   \fill[black!6] (P\a)--(P\b)--(P\c)--cycle;
   \fill[black!13] (P\d)--(P\b)--(P\c)--cycle;
   \foreach \s/\t in {\a/\b,\a/\c,\b/\c,\b/\d,\c/\d}{
    \ifnum\s<\t\relax
      \draw[->,shorten >=2pt] (P\s)--(P\t);
    \else
      \draw[->,shorten >=2pt] (P\t)--(P\s);
    \fi}
   \foreach \s/\pos in {\a/left,\b/below,\c/above,\d/right}{
     \fill (P\s) circle(1.4pt) node[\pos] {\(\s\)};}
  \end{scope}}
\end{tikzpicture}
\end{center}
On the right the common edge joins the least and greatest
vertices. The two outer vertices \(1,2\) are incomparable in
the edge order. The only paths of length two are \(013\) and
\(023\), each filled by its own triangle. This gives (2 bis)
on the very same unoriented complex.
\end{example}

\begin{theorem}[The finite Boolean realization]\label{io:thm-realization}
For finite Boolean \(D\), glue the closed simplices \(\Delta(V_d)\) along the unique actual lower faces. This gives a regular cell complex with simplex-shaped cells. The map
\[
 |\Delta(D)|\longrightarrow |D|,\qquad d\longmapsto b_d,
\]
sending each order-complex vertex to its cell barycenter and extending affinely on chains is a homeomorphism. It is compatible with every principal lower ideal. For a typed poset the order complex is finite precisely when
each type fiber is finite and only finitely many are nonempty.
\end{theorem}
\sourcecredit{The classical regular-cell realization of a Boolean poset and its order-complex subdivision are treated by Bj\"orner in \S2.3 and Proposition~3.1, with its proof on p.~11 \citep{Bjorner1984}. The coordinates below give an explicit inverse for the barycentric homeomorphism and keep the actual lower faces throughout.}
\begin{proof}\label{io:thm-realization:proof}
A point in a closed cell has a unique actual support face, determined by its positive coordinates. Two representatives agree in the gluing precisely when that support face and its coordinates agree. Between any two cells the equivalence relation is the finite union, over their common actual faces, of equality on that face with zero coordinates outside it. These are closed relations on compact simplices. The quotient is therefore compact Hausdorff. No two different points of one simplex are identified, so its characteristic map is an embedding and its boundary is its union of proper faces.

The barycenter maps agree on common chain faces. For an explicit inverse in a cell, list its positive coordinates as \(t_{i_1}\geq\cdots\geq t_{i_m}>0\), put \(J_k=\{i_1,\ldots,i_k\}\) and \(t_{i_{m+1}}=0\). Then
\[
 t=\sum_{k=1}^m k(t_{i_k}-t_{i_{k+1}})\,b_{J_k}.
\]
The coefficients are nonnegative and sum to one. Tied coordinates give zero coefficients, so the chain after deleting zero terms is independent of the ordering inside each tie. It uses the unique actual faces below that cell and agrees on a common support face. This proves bijectivity. Compactness and the Hausdorff property make the continuous bijection a homeomorphism. Finally the vertices of the order complex are the elements of
\(\coprod_I X_D(I)\). Finiteness of this disjoint union requires
both conditions. For example, countably many isolated vertices
of one color have just one nonempty fiber.
\end{proof}

\begin{proposition}[Reversal of simplex orders]\label{io:prop-order-reversal}
For any semisimplicial set, reverse increasing injections by
\[
 \alpha:[p]\hookrightarrow[q]
 \quad\longmapsto\quad
 \operatorname{rev}(\alpha)(j)=q-\alpha(p-j).
\]
Reversing barycentric coordinates gives an involutive homeomorphism from its realization to the realization of the reversed semisimplicial set. When vertices within each simplex are distinct, the underlying Boolean incidence poset is unchanged.
\end{proposition}
\begin{proof}\label{io:prop-order-reversal:proof}
The reversal respects composition and identity. If \(R_q\) reverses the coordinates of \(\Delta^q\), then \(R_q\alpha_*=(\operatorname{rev}\alpha)_*R_p\). Thus the simplexwise continuous maps respect every realization identification. They descend to continuous maps whose composites are the identity. All actual face objects remain the same.
\end{proof}

In the remark on cote~76, scan~25, the opposite order again
satisfies (b). One needs (c) as well to obtain these simplex
orders. The discrete order on the two vertices of an edge
satisfies (b) vacuously and gives no ordering of that edge.
When both conditions hold, reversal preserves both. In reading
the two endpoints we take positions \(0,1\) respectively,
as on scan~24. Repeating position \(0\), as the continuation
on scan~25 appears to do, would identify the two endpoints.

\begin{example}[The two-edge realization]\label{io:ex-two-edges}
Two different edges with the same two vertices realize as two intervals with both corresponding endpoint pairs glued, hence as a circle. The canonical vertex-set map identifies those two edge objects. On realization it maps both intervals onto one interval. Its two open-edge preimages give the precise fibers lost by that map.
\end{example}

\begin{theorem}[Ordered overlap with the exact source hypothesis]\label{io:thm-overlap}
Let \(s_0,\ldots,s_n\) generate a group acting on \(F\), with distant commutations; they need not be involutions. Write \(D_F(A)=F/\langle s_i:i\notin A\rangle\). Let \(A,B\) be nonempty rank sets such that \(\max A\in B\) and \(A\cap B\) is an initial segment of \(B\). Then the natural map
\[
 D_F(A\cup B)\longrightarrow
 D_F(A)\mathbin{\times}_{D_F(A\cap B)}D_F(B)
\]
is surjective. There is no requirement that \(A\cap B\) be final in \(A\).
\end{theorem}
\sourcecredit{The lemma on cote~76, scan~28, requires a nonempty overlap final in \(A\) and initial in \(B\). The weaker maximum and initial-segment hypotheses are the ones used in Grothendieck's margin and proof on scan~29 (archive sheets 27 and 28). The ordered-overlap argument appears in Theorem~57.2 \citep[\S57, pp.~286--287]{Hua2026}. Only the subgroup generated by the \(s_i\) is used, so an ambient group may be arbitrary.}
\begin{proof}\label{io:thm-overlap:proof}
Put \(i=\max A\), \(C=A\cap B\). Then \(i\in C\). Partition the omitted indices into \(L=\{j<i:j\notin C\}\) and \(R=\{j>i:j\notin C\}\). Every generator of \(L\) commutes with every generator of \(R\), since their indices are separated by \(i\). Therefore the subgroup omitting \(C\) is \(G_LG_R\). Initiality gives \(L\cap B=\varnothing\), and maximality gives \(R\cap A=\varnothing\).

For compatible representatives \(x,y\), write \(y=g_Lg_Rx\), and take \(z=g_Rx\). Its \(A\)-orbit is that of \(x\), and its \(B\)-orbit is that of \(y\). Its \((A\cup B)\)-orbit is the required preimage. No step used involutivity.
\end{proof}

For example \(A=\{0,1,2\}\) and \(B=\{0,2,3\}\) meet in
\(\{0,2\}\), which is initial in \(B\) but skips the middle
entry of \(A\). More generally give each flag the increasing
order of its type. Two composable edges have types
\(\{i,j\},\{j,k\}\) with \(i<j<k\). The theorem produces a
triangle restricting to those very edges. This proves (2 bis)
and hence the vertex-order assertion for the resulting
semisimplicial set \citep[Corollaries~57.3--57.4, p.~287]{Hua2026}.
The existence of a filling leaves open the number of choices.

\begin{example}[The three-rank overlap]\label{io:ex-overlap}
For \(A=\{0,1\}\), \(B=\{1,2\}\) and involutions, compatibility is \(y=s_0^\epsilon s_2^\delta x\); the shared representative is \(s_2^\delta x\). For a tetrahedron, the partial-flag counts at single ranks are \(4,6,4\), at each two-rank type they are \(12\), and at the full type they are \(24\). At the edge \(ab\), its two vertex choices and its two face choices give the four flags \((a,b,c,d),(a,b,d,c),(b,a,c,d),(b,a,d,c)\). Thus the overlap map is bijective there.
The successive lower flag sets \(F/H_0,F/H_1,F/H_2\)
of Chapter~\ref{ch:flags} have sizes \(4,12,24\).
In a chosen face the six flags fall into three pairs under
\(s_0\). Each pair maps bijectively to the endpoint flags
of its edge. This checks the adjacent test of
Proposition~\ref{prop:flags-orthogonality} directly, as in
\citet[``Typed flags and quotient gluing'', residual flags]{EarlierIncidenceDraft2026}. On a two-element flag set with all three generators the same transposition, every target quotient is a singleton while the full-rank source has two elements. This gives a two-element fiber in the same displayed surjection.
\end{example}

\subsection{How many flags fill an overlap?}
\label{io:sec-filling}

A reconstruction can lose a choice in two places. Even with
both incidences specified, two flags may complete them, as on
the doubled triangle. A separate loss occurs if one records
only the incident cells. A loop has two ends at the same vertex.
We first count with the occurrences specified, then sum over
them. The counts also measure the change in a polygon on
passing to a section.

The inputs are the factorization on scan~29 of
\citet{GrothCote76}, in Theorem~\ref{io:thm-overlap}, and
the two commuting actions at a rank on scans~40--43 of
\citet{GrothCote70}. In the terminology of
\citet[Theorems~1--3, pp.~258--259]{Cardoze2006} the
consecutive incidences form a cell-chain. Commutation gives
existence, and orthogonality characterizes uniqueness. To
count the possible choices we use Goursat's pairing of the
two quotient groups. For the original pairing of substitutions
see \citet[\S\S11--12, pp.~43--48]{IVGoursat}, and for
the subgroup statement see
\citet[Theorem~2.1, pp.~2--3]{IVGoursatModern}.

\paragraph{One cut.}
Use left actions here. Given commuting groups of moves \(L,R\)
and a flag \(x\), put
\[
 P_L=\{l\in L:lx=x\},\qquad K_L=\{l\in L:lx\in Rx\},
 \qquad Z=Lx\cap Rx
\]
and define \(P_R,K_R\)
by interchanging the sides. The group \(K_L\) stabilizes the
set \(Rx\), and \(P_L\) is the kernel on it. Indeed \(lrx=rlx\).
In particular \(P_L\) is normal in \(K_L\).

\begin{lemma}[The two actions on the common flags]
\label{io:lem-common-flags}
The stabilizer of \(x\) in \(L\times R\) gives an isomorphism
\[
 Q=K_L/P_L\xrightarrow{\ \theta\ } K_R/P_R,
 \qquad lP_L\longmapsto rP_R\quad\text{if }lrx=x .
\]
Under \(Q\longrightarrow Z,\ lP_L\mapsto lx\), the left side
acts by left multiplication, the right side by inverse right
multiplication through \(\theta^{-1}\). The map
\[
             Lx\times Rx\longrightarrow LRx,\qquad
                  (lx,rx)\longmapsto lrx
\]
is onto, with each fiber a free transitive \(Q\)-set.
\end{lemma}
\begin{proof}\label{io:lem-common-flags:proof}
The stabilizer projects onto \(K_L,K_R\), and its intersections
with the two factors are \(P_L,P_R\). Thus partners are unique
modulo those subgroups. Multiplication of pairs gives the
isomorphism. If \(lrx=x\), then \(r(l'x)=l'l^{-1}x\),
which proves the assertion about the two actions on \(Z\).

Identify the product with \(L/P_L\times R/P_R\). Both
point stabilizers can be discarded in \(lrx\) by commutation.
The pairs giving the same flag as \((l,r)\) are exactly
\((lk,rh)\) with \(khx=x\). Hence on the product of coset
spaces the choices are parametrized, without repetition, by
\(kP_L\), acting on the right with partner \(\theta(kP_L)\).
This is the stabilizer description of a transitive biset
\citep[slide~11]{IVBoucBiset}, with inversion to change
one left action to a right action.
\end{proof}

For the colors below and above \(i\), take
\(L=L_i=H_i^-\) and \(R=H_i=H_i^+\) as in
Proposition~\ref{io:prop-quotients}. Then \(LRx\) is the
\(i\)-face of \(x\). The displayed product maps onto the
face by a color-preserving covering for a maniplex. At each
vertex the incident edges upstairs and downstairs match one
for each allowed color. It identifies the face with the
Cartesian product in these coordinates exactly when \(Z=\{x\}\).
This is orthogonality at that face.

This gives the hypothesis for the product description in
\citet[Lemma~2.1, p.~5, preprint version]{ivGH}. For instance,
the four distinct involutions on \(D_8\) in
Example~\ref{ex:flags-two-darts} give a simple connected
four-colored graph with all the required distant squares.
At rank one its lower components have two flags apiece,
its upper component has eight, and the face itself has eight.
The product covers it twice. The joining step in their
Proposition~3.1 (p.~7) still works. If \(v=lru\) in the face,
\(lu\) agrees with \(u\) above the cut and with \(v\) below
it. This is precisely the path reordering in their Lemma~5.1
(pp.~14--15). It suffices for transitivity and for the existence
of a flag through a chain in their Lemma~3.2. The argument
requires only existence of the intermediate vertex.

\begin{theorem}[Choices over a prescribed overlap]
\label{io:thm-fillings}
Take a compatible pair in Theorem~\ref{io:thm-overlap}, with
types \(A,B\), and let \(x\) represent a common filling.
Set \(i=\max A\) and \(C=A\cap B\). Use the following groups
of moves with indices strictly to the left and right of \(i\).
\[
\begin{array}{c|cc}
 & j<i & j>i\\ \hline
 j\notin C & L & R\\
 j\notin A\cup B & M & N
\end{array}
\]
Each entry denotes the group generated by the indicated
\(s_j\). With \(Q,\theta\) from Lemma~\ref{io:lem-common-flags}
let \(U\) be the image of \(M\cap K_L\) in \(Q\), and let
\(V\) be the image of \(N\cap K_R\) transported back by
\(\theta^{-1}\). The set of fillings of type \(A\cup B\)
identifies with
\[
                           U\backslash Q/V.
\]
It is a singleton precisely when \(Q=UV\) as sets.
\end{theorem}
\begin{proof}\label{io:thm-fillings:proof}
The groups omitting \(A,B,A\cup B\) are respectively
\(MR,LN,MN\), by the order hypothesis. We need the \(MN\)-orbits
in \(MRx\cap LNx\). If \(y=mrx=lnx\), then
\(m^{-1}n^{-1}y\) lies in \(Rx\) by the first expression and
in \(Lx\) by the second. Thus each orbit meets \(Z\).
If \(z,z'\in Z\) and \(z'=mnz\), then \(mz=n^{-1}z'\in Rx\)
and \(nz=m^{-1}z'\in Lx\). It follows that \(m\) preserves
\(Rx\) and \(n\) preserves \(Lx\). Conversely every such
pair acts on \(Z\). These are precisely the two actions
giving the stated double cosets. A change of \(x\) changes
the coordinates, leaving the set of fillings unchanged.
\end{proof}

\begin{example}[Two fillings of unequal sizes]\label{io:ex-double-cosets}
On \(S_3\times\{0,1\}\) let \(s_0,s_1\) multiply on the
left by \(a=(12),b=(23)\), let \(s_2\) change the bit,
and let \(s_3,s_4\) multiply on the right by \(a,b\).
The distant commutations hold. We use only the hypotheses
of Theorem~\ref{io:thm-overlap}. For \(A=\{1,2\}\),
\(B=\{2,3\}\), compatibility fixes a bit. Each side
already ranges over all six permutations at this bit.
The two fillings are
\[
 \langle a\rangle\,1\,\langle b\rangle=\{1,a,b,ab\},
 \qquad
 \langle a\rangle\,ba\,\langle b\rangle=\{ba,aba\}.
\]
Thus the six representatives split as four and two.
Dividing by the product of the subgroup orders would miss
the stabilizer in the second orbit.
\end{example}

\subsection{Counting flags over cells and over incidences}
\label{io:sec-chain-count}

Now take \(F\) finite with ranks \(0,\ldots,n\), \(n\ge1\).
An occurrence \(e\) between consecutive ranks \(i,i+1\)
is an element of \(D_F(\{i,i+1\})\), with its two restrictions
as endpoints. A cell of rank \(i\) lies in \(D_F(\{i\})\).
For a representative \(x\) of \(e\) put
\[
 w_i(e)=\frac{|L_i x\cap H_i x|}{|L_i x\cap H_{i+1}x|}.
\]
Here \(L_0=H_n=1\). These weights have the following
interpretation. Given a flag through rank \(i\) ending at
the lower endpoint of \(e\), \(w_i(e)\) counts its extensions
through \(i+1\) with this particular incidence.

\begin{proposition}[Two counts for a chain]\label{io:prop-chain-count}
For a compatible sequence of occurrences \(e_0,\ldots,e_{n-1}\)
the number of full flags is
\[
                   \prod_{i=0}^{n-1} w_i(e_i).
\]
For a chain of cell names \(c_0,\ldots,c_n\) alone it is
\begin{equation}\label{io:eq-cell-count}
 \prod_{i=0}^{n-1}
 \left(\sum_{e:\, c_i\to c_{i+1}}w_i(e)\right)
 =
 \frac{\displaystyle\prod_{i=0}^{n-1}
                       |H_i x\cap L_{i+1}x|}
      {\displaystyle\prod_{i=1}^{n-1}|H_i x\cap L_i x|},
\end{equation}
where \(x\) is any flag over the chain.
\end{proposition}
\begin{proof}\label{io:prop-chain-count:proof}
A flag through rank \(i\) is an \(H_i\)-orbit. For a fixed
occurrence represented by \(x\), begin with the prefix
\(H_i x\). An extension is an \(H_{i+1}\)-orbit in
\(H_i x\cap L_i H_{i+1}x\). Each such orbit meets \(L_i x\).
The part in \(L_i x\) has size \(|L_i x\cap H_{i+1}x|\),
since translation by \(L_i\) takes the part through \(x\)
to the part through any member of \(L_i x\). The parts lying
in the prescribed prefix have union
\(L_i x\cap H_i x\). This gives \(w_i(e)\), the one-sided
index in Theorem~\ref{io:thm-fillings} with \(A=[0,i]\) and
\(B=\{i,i+1\}\). Any other prefix ending at \(c_i\) is
obtained by a move in \(L_i\), which preserves \(e\) and
commutes with both upper groups. This proves independence
of the representative and of the incoming prefix.

Start at \(c_0\) and multiply the successive numbers of
extensions. The last prefix is a full flag. Summing
independently over occurrences gives the left side of
\eqref{io:eq-cell-count}. To count one of these sums directly,
allow all extensions to the cell \(c_{i+1}\). Replace
\(L_i H_{i+1}x\) by \(L_{i+1}H_{i+1}x\) in the preceding
argument. The number is
\[
             |H_i x\cap L_{i+1}x|\,/\,|H_{i+1}x\cap L_{i+1}x|.
\]
Multiplication gives the right side, since \(H_n=1\).
\end{proof}

For maniplexes this is the size of a chain-equivalence class
in the terminology of \citet[Theorems~4.2 and 4.6,
Corollaries~4.3 and 4.7, p.~15]{IVManiplexFaith}. They
count within each automorphism orbit using the chain
stabilizer. For a regular maniplex \eqref{io:eq-cell-count}
therefore computes the order of the intersection of the face
stabilizers. The formula uses only the colored moves and works
across different automorphism orbits as well.

\begin{example}[Six flags over two chains]\label{io:ex-six-flags}
Take the three switches
\[
 s_0=(01)(23)(45),\quad s_1=(02)(14)(35),\quad
 s_2=(01)(25)(34).
\]
This is a commuting-map in the sense of
\citet[Definition~2, p.~255]{Cardoze2006}. It allows
two colors to join the same pair. There is one vertex and
one face. The two edges have flag sets \(\{0,1\}\) and
\(\{2,3,4,5\}\). At either edge the two numerator factors
in \eqref{io:eq-cell-count} are both two. The denominator
is two at the first edge and one at the second. Thus the
two chains carry two and four flags respectively. At the
first edge even the two specified occurrences leave two
choices. At the second each of the four pairs of occurrences
has a unique filling.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\y/\n in {0/1/0,0/-1/1,4/1/2,4/-1/3,7/-1/4,7/1/5}
  \node[draw,circle,inner sep=2pt,minimum size=6mm] (v\n) at (\x,\y) {\(\n\)};
\draw[thick] (v0) to[bend right=45] node[left]{\(s_0\)} (v1);
\draw[thick,dashed] (v0) to[bend left=45] node[right]{\(s_2\)} (v1);
\draw[thick] (v2) -- node[left]{\(s_0\)} (v3);
\draw[thick] (v5) -- node[right]{\(s_0\)} (v4);
\draw[thick,dashed] (v2) -- node[below]{\(s_2\)} (v5);
\draw[thick,dashed] (v3) -- node[above]{\(s_2\)} (v4);
\draw[densely dotted,very thick] (v0) -- node[above]{\(s_1\)} (v2);
\draw[densely dotted,very thick] (v1) to[bend right=22] node[below]{\(s_1\)} (v4);
\draw[densely dotted,very thick] (v3) -- node[pos=.33,above left]{\(s_1\)} (v5);
\end{tikzpicture}
\caption{The two edges of Example~\ref{io:ex-six-flags} appear
when the dotted links are removed. A solid and a dashed pair
meet twice on the left. On the right each row meets each column
once. These intersections give the denominator in
\eqref{io:eq-cell-count}.}
\label{io:fig-six-flags}
\end{figure}

\paragraph{Three recovery tests.}
First, every chain of consecutive occurrences has one filling
exactly under \eqref{eq:flags-orthogonality}. Sufficiency
follows from \(w_i=1\). Conversely two distinct members of
\(L_i x\cap H_i x\) would agree on all occurrences through
rank \(i\) and on all those from rank \(i\) up.
This recovers the cell-chain test of \citet[Theorem~3,
p.~259]{Cardoze2006}.

Second, every full chain of cell names has one filling
exactly when
\[
                H_i x\cap L_{i+1}x=\{x\}
                       \qquad(0\le i<n,\ x\in F).
\]
Indeed a common flag agrees with \(x\) on ranks up to \(i\)
and from \(i+1\) on. Conversely use \eqref{io:eq-cell-count}.
In the rank-three square example of
Example~\ref{io:ex-dihedral-quotients}, orthogonality holds,
yet each of the two chains has four flags. There are two
choices of occurrence on either side of the edge.

Third, to recover \emph{every} rank pair, one must also test
nonconsecutive ranks. For \(i<j\) write
\(T=\langle s_k:i<k<j\rangle\). Under orthogonality,
the occurrences over two given cells represented together
by \(x\) correspond bijectively to the \(T\)-orbits in
\[
                         H_i x\cap L_j x .
\]
Indeed any representative \(y\) of such an occurrence is
\(a b x=c d x\), with \(a\in L_i,b\in H_i,c\in L_j,d\in H_j\).
Then \(a^{-1}d^{-1}y\) lies in the displayed intersection
and gives the same occurrence. If \(z,z'\) there have
\(z'=a t d z\), with \(t\in T\), then \(dz\in L_j z\)
and \(az\in H_i z\). Orthogonality at \(j,i\) respectively
fixes \(z\) under \(d,a\), leaving \(z'=tz\).

For maniplexes the equalities \(H_i x\cap L_j x=Tx\) for
all \(i<j\) are the weak path intersection property of
\citet[Definition~5.5 and Theorem~5.6, pp.~17--18]{ivGH}.
They imply orthogonality by the consecutive tests. Thus the
path condition amounts to orthogonality together with unique
occurrences over all incident pairs. To see the effect of
a gap between the ranks, compare the disconnected residue
over a vertex and a cuboctahedron in
Section~\ref{ivs:singleton} and the two-face criterion in
Proposition~\ref{ivp:twofaces}.
\subsection{The rotation seen on one section}
\label{io:sec-rotation-section}

Return to the polygon on scan~42 of \citet{GrothCote70}.
The regular case of Proposition~\ref{io:prop-halfturn} allows
at most a factor of two. When the flag action is transitive
with stabilizers, the factor can be any integer, even if the
two switches have no fixed points before or after passage to
the section. Here one must first measure the order on the
particular polygon upstairs.

Let \(A\) denote the internal group and \(B\) the discarded
exterior group, as in Proposition~\ref{io:prop-halfturn}.
By Lemma~\ref{io:lem-common-flags}, writing moves on the left,
the restriction from one internal orbit to its image is
\[
 Ax=A/P_A\longrightarrow A/K_A,\qquad
                   aP_A\longmapsto aK_A .
\]
It is a regular covering of sets with labeled moves.
The right action of \(K_A/P_A\) is free and
transitive on each fiber. Every automorphism over the base
that commutes with the moves is determined by the image of
\(x\), so these give all the covering transformations.
In particular the degree is \(|Ax\cap Bx|\). This is a
count of flags. The two subgroups of permutations can have
trivial intersection even when the degree exceeds one.

\begin{proposition}[The rotation subgroup of the covering]
\label{io:prop-rotation-subgroup}
Suppose \(A=\langle s,t\rangle\) with \(s,t\) involutions
without fixed flags on a finite orbit \(Ax\). Let \(m\)
denote the order of \(\rho=st\) on this orbit and
\(d=|Ax\cap Bx|\). The order on the quotient orbit is
\(m/d\) if neither induced switch has a fixed flag. If either
has a fixed flag the order is \(2m/d\).
\end{proposition}
\begin{proof}\label{io:prop-rotation-subgroup:proof}
Every word outside \(\langle\rho\rangle\) is conjugate to
\(s\) or \(t\), by the dihedral normal forms of
Theorem~\ref{io:thm-contour-classification}. Hence
\(P_A\subseteq\langle\rho\rangle\). Every subgroup of the
rotation group is normal in \(A\), since the two generators
invert \(\rho\). Thus \(P_A\) is the kernel on \(Ax\),
and the rotations there have order \(m\) as a group.

On \(A/K_A\) the rotations in the kernel are exactly
\(K_A\cap\langle\rho\rangle\), by the same normality.
Modulo \(P_A\) this subgroup has order \(d\) if \(K_A\)
contains only rotations, and \(d/2\) otherwise. The latter
case occurs precisely when some conjugate of \(s\) or \(t\)
belongs to \(K_A\), which is the fixed-flag test on \(A/K_A\).
\end{proof}

Under \eqref{eq:flags-orthogonality} the degree is one for
every interval. Indeed for endpoints \(i<j\) suppose
\(ax=lhx\), with \(a\) internal, \(l\in L_i\) and
\(h\in H_j\). Then \(lx=h^{-1}ax\in H_i x\), so \(lx=x\).
Now \(ax=hx\in L_j x\), so \(hx=x\) as well.
The one-sided argument just omits the empty exterior block.
Consequently all internal fixed-point tests and orders survive
on these orbits.

\begin{example}[An arbitrary division of the period]
\label{io:ex-period-division}
Choose \(k,d\ge2\), put \(m=kd\) and take
\[
 D=\langle r,a\mid r^m=a^2=1,\ ara=r^{-1}\rangle,
 \qquad F=D\times\{0,1\}^2.
\]
Use these five moves, with additions on the last two factors
modulo two.
\[
\begin{array}{c|c@{\qquad}c|c}
 & (g,u,v)\ \text{goes to} && (g,u,v)\ \text{goes to}\\ \hline
 s_0 &(ag,u,v)&s_3 &(ga,u+1,v)\\
 s_1 &(arg,u,v)&s_4 &(gar^k,u+1,v)\\
 s_2 &(g,u,v+1)&&
\end{array}
\]
Left and right multiplication commute. The first pair moves
transitively on \(D\), so the changes of the two bits give
transitivity on \(F\). A nonempty product on pairwise
nonadjacent ranks either changes a bit or is one of the first
two moves. In particular it has no fixed flag.

Retain rank two and take its lower section. The discarded
moves \(s_3,s_4\) can preserve \(u\) only in even words.
These give precisely right multiplication by
\(\langle r^k\rangle\). Thus the internal \(2m\)-cycle maps
to the flags on \(D/\langle r^k\rangle\), with degree \(d\).
Both switches still act freely, since no conjugate of a
reflection is a rotation. The period is \(k\).
When \(m\) is odd, even the intersection of the two move
groups as permutation groups is trivial. A common move would
be left multiplication by a central element of \(D\), whose
center is trivial in odd period.
For \(d>2\) this also proves that the original action of
the generated permutation group is not regular.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \i in {0,...,8}{
 \draw[thick] ({90-40*\i}:1.38) -- ({50-40*\i}:1.38);
 \fill ({90-40*\i}:1.38) circle (1.5pt);
 \node at ({90-40*\i}:1.78) {\(\i\)};
}
\draw[->,thick] (2.35,0) -- node[above]{\(i\mapsto i\bmod 3\)} (5.45,0);
\begin{scope}[xshift=8cm]
\draw[thick] (90:1.38) -- (-30:1.38) -- (-150:1.38) -- cycle;
\foreach \a in {90,-30,-150}{\fill (\a:1.38) circle (1.5pt);}
\node[above] at (90:1.45) {\(0,3,6\)};
\node[below] at (-30:1.5) {\(1,4,7\)};
\node[below] at (-150:1.5) {\(2,5,8\)};
\end{scope}
\end{tikzpicture}
\caption{One orbit of \(s_0s_1\) in
Example~\ref{io:ex-period-division} for \(k=d=3\).
The positions represent \(r^i\) at fixed bits. Each step
advances one place. Three circuits downstairs give one circuit
upstairs. The reflected orbit gives the other nine flags.}
\label{io:fig-period-division}
\end{figure}

\section{Contours, orientations, and cyclic torsors}

Start with the question on cote~75, scans~5--6
\citep{GrothCote75}. If each vertex lies on two edges and each edge
has two endpoints, how much of the graph is determined by the number
of vertices? One must first choose a connected component. Within it
even the infinite case is rigid. The slight surprise comes at the
other end of the scale. On two vertices the successor tells us where
to go but leaves open which edge to take.

A \emph{contour} consists of sets \(V,E,R\), an injection \(R\hookrightarrow V\times E\), and the two coordinate projections, each with two-element fibers. Its elements of \(R\) are incident vertex-edge pairs. A morphism consists of three commuting maps that are bijective on each of these fibers. A \emph{polygon} is a nonempty connected contour. The sets are allowed to be infinite. These definitions retain both edge objects of a digon.

\begin{theorem}[The two-involution description]\label{io:thm-contour-involutions}
Contours and their morphisms are equivalent to sets with two fixed-point-free involutions \(a,b\) satisfying \(ar\ne br\) for every \(r\), and equivariant maps. The vertex and edge sets are
\[
 V=R/\langle b\rangle,\qquad E=R/\langle a\rangle.
\]
Connected contours correspond to transitive sets for
\(D_\infty=\langle a,b\mid a^2=b^2=1\rangle\).
\end{theorem}
\sourcecredit{Grothendieck's contour and polygon analysis appears in cote~78, scans~55--62 \citep{GrothCote78}. Compare the classification in cote~75, scans~5--7 \citep{GrothCote75}, the second readings \citep[scans~5--7]{IVPro75Transport} and the treatments in \citet[claims~305--307, 403--405]{IVCote75Dossier} and \citet[ch.~9]{IVProSmall}. The quotient maps in this proof also account for the local-bijection condition on morphisms.}
\begin{proof}\label{io:thm-contour-involutions:proof}
In a contour let \(a\) change the endpoint of an edge and let \(b\) change the edge at a vertex. They are fixed-point-free involutions. Equality \(ar=br\) would give two distinct incident pairs with both coordinates equal, contrary to the injection. Conversely send \(r\) to its two displayed orbits. Two different elements with both orbits equal would satisfy \(r'=ar=br\), so this map is injective. Its two fibers have size two and give a contour. The maps from the original vertex and edge objects to their corresponding fibers are the inverse identifications. An equivariant map takes each pair \(\{r,ar\}\) and \(\{r,br\}\) bijectively to the corresponding pair, because the target involutions have no fixed point. Conversely a local bijection commutes with changing the other member of either pair. A path in the incidence subdivision is a word in \(a,b\); this proves the connectivity assertion and the equivalence on morphisms.
\end{proof}

\begin{theorem}[Classification and flag evaluation]\label{io:thm-contour-classification}
Every polygon is isomorphic to exactly one of the following models:
\[
 V=\{v_i:i\in C_n\},\quad E=\{e_i:i\in C_n\},\quad
 \partial e_i=\{v_i,v_{i+1}\},
\]
where \(C_n=\Z/n\Z\), \(2\le n<\infty\), or \(C_\infty=\Z\). Its flag set is a regular set for the dihedral group \(D_n\), of order \(2n\) when finite. Between two polygons of the same size, the image of one chosen flag determines an isomorphism uniquely and can be prescribed arbitrarily. In particular its automorphism group is dihedral, including \(D_2\simeq C_2\times C_2\).
\end{theorem}
\begin{proof}\label{io:thm-contour-classification:proof}
Put \(u=ba\). Reducing adjacent equal letters gives the normal forms \(u^k\) and \(u^k b\), \(k\in\Z\), in \(D_\infty\). They are distinct, as their actions by translations and reflections on \(\Z\) show. Every reflection is conjugate to \(a\) or \(b\). The stabilizer \(H\) of a point in a transitive contour action contains no reflection: a conjugate would fix another point under \(a\) or \(b\). Hence \(H\) is a subgroup of \(\langle u\rangle\simeq\Z\), and so is \(\langle u^n\rangle\) or the trivial subgroup. The case \(n=1\) would give \(ar=br\); thus \(n\ge2\), with the trivial subgroup denoted by \(n=\infty\). These subgroups are normal, so the flag action is the regular action of the quotient \(D_n\). Its vertex and edge orbits give the displayed model. Its cardinality, or its infinitude, fixes \(n\).

An equivariant map between regular actions of the same group is uniquely determined by one image and is bijective. The centralizer of the left regular action consists of the right multiplications; explicitly \(h\mapsto(g\mapsto gh^{-1})\) is a group isomorphism onto that centralizer. Theorem~\ref{io:thm-contour-involutions} identifies it with the contour automorphism group. In the displayed coordinates its elements are the rotations \(v_i\mapsto v_{i+c},e_i\mapsto e_{i+c}\) and the reflections
\[
 v_i\mapsto v_{c-i},\qquad e_i\mapsto e_{c-i-1}.
\]
For \(n=2\), a reflection may fix both vertices and exchange the two edge objects; it is still a nonidentity contour automorphism.
\end{proof}

\paragraph{Keeping the two changes distinct.}\label{io:contour-changes}%
Here are the conventions for following cote~78, scans~55--59
\citep{GrothCote78}. The set acted on is \(R\), written \(E\)
in part of scan~55. With composition from right to left,
\[
      a=\sigma_0,\quad b=\sigma_1=\sigma,\quad
      u=ba,\quad a=\sigma u=u^{-1}\sigma .
\]
In particular the elements of order two giving splittings on
scan~56 are those \emph{outside} the rotation group. The notation
\(n=\infty\) on scan~57 means the zero subgroup of \(\Z\).
At the flag \(r_i=(v_i,e_i)\), the two other flags to distinguish are
\[
         ar_i=(v_{i+1},e_i),\qquad br_i=(v_i,e_{i-1}).
\]
Thus \(ur_i=r_{i+1}\). The product \(u\sigma\) in the quotient
display on scan~58 equals \(\sigma u^{-1}\) and generally
differs from \(\sigma u\). Reversing \(u\) interchanges these
two products. The choice of quotient is a further matter.
To keep the vertex, divide by the change \(b\), and to keep the
edge, divide by \(a\), as on scan~55. The endpoint formula then
agrees with scan~58. See \citet[K78-04, P56--P58, S55--S58
and R58]{IVK78Forms}, \citet[reading of scans~55--65]{IVMarkedCorrections}
and \citet[items~2265--2267 and 2272--2275]{IVMarkedDossier}.

\paragraph{Maps between two polygons.}\label{io:contour-covering}%
The morphisms asked for on scans~107--108 can now be read
off from one flag \citep{GrothCote78,C5K78EightNotes}.
Write \(H_N=N\Z\) and \(H_\infty=0\) inside the rotations of
\(D_\infty\). A map from the polygon of size \(N\) to that of
size \(m\) exists precisely if \(H_N\subseteq H_m\).
For a prescribed image \(r'\) of the initial flag \(r\),
equivariance forces \(gr\mapsto gr'\). It is well defined
exactly under this inclusion, since every target flag has
stabilizer \(H_m\). The map is surjective, and its fibers are
the \(H_m/H_N\)-orbits. With both flags fixed, intermediate
polygons correspond to \(H_N\subseteq H_d\subseteq H_m\).
See \S\ref{rf:sec-period-incidence} for the point at which the
geometric realization selects \(m\), and
\citet[item~2340 and Problem~1025]{IVMarkedDossier}.

\begin{theorem}[Orientation doublets]\label{io:thm-contour-orientations}
An orientation is a subset \(R^+\subseteq R\) exchanged with its complement by both \(a\) and \(b\). A polygon has exactly two orientations, the two \(\langle ba\rangle\)-orbits. Write \(O\) for their doublet. The maps
\[
 R\longrightarrow O\times V,\qquad R\longrightarrow O\times E
\]
are bijections. On an arbitrary contour the orientation set is the product of the orientation sets of its components, including the one-element product for the empty contour.

Arbitrary oriented contours, with orientation-preserving contour morphisms, are equivalent to sets \(V\) with a fixed-point-free permutation \(f\), with maps \(\phi\) satisfying \(\phi f=f'\phi\). The inverse construction has one actual edge \(e_v\) for each \(v\in V\), with endpoints \(\{v,f(v)\}\) and origin \(v\). It retains two distinct edges on each two-cycle and includes all infinite orbits.

For a polygon, the oriented successor permutations of the vertices are inverse. They are distinct for \(3\le n\le\infty\); on a digon both are the transposition. There is a split exact sequence
\[
 1\longrightarrow\Aut^+(\Pi)\longrightarrow\Aut(\Pi)
 \longrightarrow\{\pm1\}\longrightarrow1,
\]
whose kernel is cyclic and regular on both vertices and edges. Every element outside the kernel is an involution and acts on it by inversion.
\end{theorem}
\begin{proof}\label{io:thm-contour-orientations:proof}
The alternating flag cycle, or alternating infinite line, has two parity classes. A subset exchanged by both involutions must contain exactly one of them, since its membership is forced along every path. Those are exactly the two rotation orbits. Above each vertex and each edge the two flags have opposite parity, proving both bijections. Choices on different components are independent.

Given an orientation and a vertex, choose its unique flag in that orientation and cross its edge. In the model the two resulting maps are \(i\mapsto i+1\) and \(i\mapsto i-1\). They coincide precisely for \(n=2\). The automorphism formulas in Theorem~\ref{io:thm-contour-classification} show that rotations preserve both parity classes, that reflections exchange them and square to the identity, and that a reflection conjugates a rotation to its inverse. Choosing any reflection splits the sequence. The same formulas prove regularity on vertices and edges.

For the arbitrary-contour equivalence, each orientation chooses exactly one outgoing and one incoming edge at every vertex. Crossing the outgoing edge defines \(f\); crossing the incoming edge backwards gives its inverse. The endpoints of an edge are distinct, so \(f\) has no fixed point. Conversely, from such an \(f\), use the edge objects \(e_v\) specified in the statement. The two edges at \(v\) are \(e_v\) and \(e_{f^{-1}(v)}\), and they are distinct because \(f^{-1}(v)\ne v\). Each edge has two distinct endpoints. The flags at the specified origins form an orientation, exchanged with its complement by both changes. The resulting successor is the original \(f\). In the other composite the edge map \(e_v\mapsto\text{the outgoing edge at }v\) and the identity on vertices give an incidence isomorphism preserving orientation.

A map \(\phi\) commuting with successors sends \(e_v\) to \(e_{\phi(v)}\). At an edge its two endpoints have distinct images because \(f'\) has no fixed point; at a vertex its incoming and outgoing edge objects have distinct images for the same reason. Thus it is a contour morphism and preserves orientation. Conversely such a morphism carries the unique outgoing edge to the unique outgoing edge, so its vertex map commutes with successors. The displayed assignments are inverse on these morphisms as well as on objects.
\end{proof}
\sourcecredit{Read the permutation description on cote~75, scan~7, with the origin condition on scan~8 and the explicit exclusion of fixed points on scan~9 \citep{GrothCote75}. A fixed point would require a loop. Compare \citet[claims~308, 405]{IVCote75Dossier}. The explicit edge objects above specify the two-cycle case and the functor on every morphism.}

\begin{theorem}[Cyclic torsors with all edge objects retained]\label{io:thm-contour-torsors}
For fixed \(3\le n\le\infty\), polygons are equivalent, on isomorphisms, to triples \((C,\{u,u^{-1}\},V)\), where \(C\) is cyclic of order \(n\), the displayed generators are distinct, and \(V\) is a \(C\)-torsor. The edges are \(\{v,uv\}\).

For the full range \(2\le n\le\infty\), use instead a doublet \(\Omega\), a map \(i:\Omega\to C\) to generators with \(i(-\omega)=i(\omega)^{-1}\), and the torsor \(V\). Define
\[
 E=(V\times\Omega)/\bigl((v,\omega)\sim(i(\omega)v,-\omega)\bigr),
 \qquad \partial[v,\omega]=\{v,i(\omega)v\}.
\]
This construction is inverse to taking \(C=\Aut^+(\Pi)\), the orientation doublet and its successor map, and the vertex torsor. Morphisms are a group isomorphism, a compatible doublet bijection and an equivariant vertex bijection. For fixed \(n\), the group \(C\) is the group associated to \(\Omega\) and the inversion action on \(\Z/n\Z\); use \(\Z\) for \(n=\infty\).
\end{theorem}
For descent of the two orientations in an affine realization
with \(n\) invertible see Proposition~\ref{rf:prop-graph-trace}.
There the second double cover orders the two eigendirections,
which need not be rational even on a split polygon.

\begin{proof}\label{io:thm-contour-torsors:proof}
For \(n\ge3\), each unordered pair \(\{v,uv\}\) has exactly its two displayed endpoints and determines one edge; the predecessor and successor edges at a vertex are distinct. Crossing their endpoints recovers the two successor maps and the original cyclic action. Thus \(C\to\Aut^+(\Pi)\), given by its action on vertices and edges, is an isomorphism, and the vertex torsor is unchanged. An isomorphism of polygons conjugates this cyclic group, carries the two successor maps to the two successor maps, and gives the required equivariant bijection. The reverse construction visibly preserves incidence. These are inverse functors.

For the doublet construction the displayed relation is an involution without fixed points on \(V\times\Omega\). The edge classes through \(v\) have representatives \((v,\omega)\), one for each \(\omega\), and are distinct even when \(n=2\). Indeed equality of these two classes would require \(i(\omega)v=v\), impossible in a torsor for a nontrivial cyclic group. Each class has the two stated distinct endpoints. The rotation generator makes the resulting contour connected. To identify its inverse, send \([v,\omega]\) to the outgoing edge at \(v\) in orientation \(\omega\). The other representative describes the same edge with its reverse orientation. Every edge has exactly those two representatives, giving a bijection that respects endpoints. The same formula proves compatibility with all the stated isomorphisms.

Explicitly the associated group is
\[
 C_\Omega=(\Omega\times C_n)/((\omega,k)\sim(-\omega,-k)),
\]
with addition performed after choosing the same first coordinate. The map \([\omega,k]\mapsto i(\omega)^k\) is well defined and is a group isomorphism to \(C\); replacing \(\omega\) by its opposite changes both signs. This proves the final identification without choosing an orientation globally.
\end{proof}

How intrinsic is the successor if the orientation is forgotten?
The two tests presented as equivalent on cote~75, scan~6 \citep{GrothCote75}, concern
the action on vertices and on edges. The square shows why
we must impose both together \citep[claims~306, 404]{IVCote75Dossier}.

\begin{proposition}[The two adjacency tests]\label{io:prop-contour-adjacency}
In a polygon with \(3\le n\le\infty\), the two successor automorphisms are precisely the automorphisms that send every vertex to a distinct adjacent vertex and every edge to a distinct edge meeting it. Either test by itself is insufficient.
\end{proposition}
\begin{proof}\label{io:prop-contour-adjacency:proof}
A rotation by \(c\) passes either test precisely when \(c=1\) or \(c=-1\), by the model's endpoint and edge-intersection lists. A reflection has a fixed vertex or a fixed edge. For finite odd \(n\), both equations \(2i=c\) and \(2i=c-1\) have solutions modulo \(n\). For even \(n\), or for \(\Z\), at least one has a solution by parity. Thus no reflection passes the conjunction. On the square the reflection \(r_c(v_i)=v_{c-i}\), \(r_c(e_i)=e_{c-i-1}\) passes only the vertex test for \(c=1,3\), and only the edge test for \(c=0,2\). These four substitutions prove both failures of the individual tests.
\end{proof}

\paragraph{Counting components from the permutation.}
\phantomsection\label{io:par-contour-orbits}
A permutation gives a \(\Z\)-set. In each orbit choose an origin
and follow the action of \(1\). Its stabilizer is \(j\Z\) for a
unique \(j\geq 0\), so the orbit is \(\Z/j\Z\), infinite for \(j=0\).
The multiplicities \(c_j\) of these orbits, possibly infinite, classify
the set with its permutation. Finiteness means \(c_0=0\) and finitely
many nonzero multiplicities, each finite. For contours require
\(c_1=0\). For a polygon require in addition
\[
                         \sum_{j\geq 0}c_j=1.
\]
There is a useful distinction here in reading cote~75, scan~9
\citep{GrothCote75,IVPro75Transport}. Having at most one nonzero
multiplicity controls the number of \emph{types} of orbit. Two disjoint
digons have only \(c_2=2\) nonzero. Transitivity on a nonempty set
requires that the one multiplicity be one
\citep[claims~309, 406--407]{IVCote75Dossier}.

On \(N\) letters, now allowing fixed points, relabeling is conjugation.
Its classes thus correspond to partitions \(\sum_{j=1}^N j c_j=N\).
Their sizes are
\[
                   \frac{N!}{\prod_{j=1}^N j^{c_j}c_j!}.
\]
Indeed a commuting relabeling freely permutes the cycles of each
length and chooses a starting point on each. Compare
\citet[Proposition~3.31, p.~82, and the table on p.~87]{Cameron2006}
and \citet[Proposition~4.30, p.~68]{MilneGroupTheory2025C5}.
For \(N=2,3,4,5\) this gives \(2,3,5,7\) classes respectively,
answering the question beside \(S_5\) on the sheet.

Conjugation inside the alternating group can separate a cycle
from its inverse. The groups \(A_2,A_3\) are abelian, with one and
three classes. To carry the calculation past the canceled entry
for \(A_4\), conjugate the three double transpositions by a
three-cycle. They form one orbit. A three-cycle itself has just
its three powers as centralizer in \(S_4\), all even. Its
\(A_4\)-class therefore has size four. The eight three-cycles
form two classes, exchanged by inversion since a transposition
reverses a three-cycle and every other reverser differs from it
by an even element.

For the effect of composing two such permutations turn to
\S\ref{io:sec-full-products}. First consider what remains on
forgetting the orientation.

The two lower bounds on size on cote~78, scans~56--60, come
from different requirements \citep{GrothCote78}.
Injectivity of the flag relation already excludes the monogon.
The next proposition accounts for the switch to \(n\ge3\)
on scan~60. For the distinction and the two orientations
see \citet[K78-04, P57--P60]{IVK78Forms} and
\citet[items~2266, 2268--2269 and Problem~1021]{IVMarkedDossier}.

\begin{proposition}[Joins and vertex-edge duality]\label{io:prop-contour-joins}
The vertex-edge poset of a contour has a join for every nonempty finite subset bounded above exactly when no component is a digon. Exchanging the vertex and edge sets defines a contour duality; on flags it exchanges \(a\) and \(b\). Every model polygon has an isomorphism to its dual, while a choice of such an isomorphism need not be part of its data.
\end{proposition}
\begin{proof}\label{io:prop-contour-joins:proof}
A bounded set containing an edge has that edge as its greatest member. A bounded set of vertices has at most two members. Two distinct vertices have a join exactly when they lie on a unique edge. In a connected degree-two contour a repeated endpoint pair exhausts both valencies and forms a digon component; otherwise the edge is unique. This proves the criterion. In the dual contour take \(e_i\) as vertices and \(v_i\) as edges, with \(v_i\) joining \(e_{i-1},e_i\). The maps \(v_i\mapsto e_i\) and \(e_i\mapsto v_{i+1}\) identify the original model with this dual. All incidence pairs are preserved, and interchanging twice returns the original data.
\end{proof}

\subsection{When can the edges be straight?}
\label{io:sec-straight-graph}

The interval in Grothendieck's construction has no preferred
direction. Drop the valency condition on the vertices, retain
two distinct endpoints \(\partial e\) on each edge, and put
\[
 I_e=\left\{s\in[0,1]^{\partial e}:
                   \sum_{x\in\partial e}s_x=1\right\}.
\]
In the disjoint sum of the discrete vertex set and these intervals,
glue the unit vector at \(x\) in each \(I_e\) to \(x\).
Give the result the quotient topology. Parallel edges keep distinct
interiors. Call the graph \emph{strict} if \(e\mapsto\partial e\)
is injective, so that one can use pairs of vertices as edges
\citep[cote~75, scans~4--5]{GrothCote75}.

Finite edge paths partition the vertices into classes. Attach
to each its intervals. Each resulting piece is open and closed,
since its inverse image is a sum of whole summands, and is path
connected by construction. Thus the connected components are
exactly the summands in the decomposition into connected graphs,
even at vertices of infinite valency. A single isolated vertex
contributes a point.

\begin{proposition}[Finite straight-edge realizations]\label{io:prop-graph-embedding}
A finite loopless multigraph admits a straight-edge embedding in
\(\R^3\) exactly when it is strict. An injection of a finite vertex
set \(S\) into a real affine space works for \emph{every} strict
graph on \(S\) exactly when, writing vertices for their images,
\begin{enumerate}
\item each segment \([x,y]\), \(x\ne y\), meets \(S\) only in \(x,y\),
\item \([x,y]\cap[z,w]=\varnothing\) for four distinct endpoints.
\end{enumerate}
For such a placement the embedding affine on each interval is unique.
\end{proposition}
\sourcecredit{Cote~75, scans~4--5 \citep{GrothCote75}, with
\citet[scans~4--5]{IVPro75Transport}, \citet[claims~304--305,
402]{IVCote75Dossier} and \citet[ch.~10]{IVProSmall}.
For the standard moment curve construction see
\citet[p.~1]{Wood3D2014}.}

\begin{proof}\label{io:prop-graph-embedding:proof}
Two parallel edges would fill the same segment. For necessity of
the two placement tests draw the complete graph. Conversely, send
\(s\in I_e\) to \(\sum s_x x\), the only affine extension. The first
test excludes three collinear vertices, since one of three would
lie between the others. Thus incident segments meet only at their
common endpoint. The tests exclude all remaining unintended
intersections. The continuous injection is an embedding by compactness.

Finally put \(p_i=(t_i,t_i^2,t_i^3)\) for distinct real \(t_i\).
For \(k=2,3,4\) use the first \(k\) columns of the rows \((1,p_i)\)
on any \(k\) vertices. The determinant \(\prod_{i<j}(t_j-t_i)\)
on the selected indices is nonzero. A meeting of two disjointly
indexed segments would give an affine dependence of four points.
This proves both tests for every finite size.
\end{proof}

Four coplanar vertices can pass both tests. Place one strictly
inside the triangle on the other three. Every opposite pair of
segments then consists of a side and a segment from the remaining
corner to the interior point. Thus affine independence of every
four is a convenience. Uniqueness also has a precise scope.
Reparametrizing an interval by \(t\mapsto t^2\) keeps the image
but loses affinity. And a graph with parallel edges can still be
embedded by broken lines. Subdivide each edge at its own new
vertex and apply the proposition to the resulting strict graph.

\paragraph{A crossing seen from above.}\phantomsection\label{io:par-graph-height}
Take \(t_i=i\) from \(0\) through \(4\) as in
\citet[ch.~10]{IVProSmall}. In lexicographic order the five
four-row determinants are \(12,48,72,48,12\). Yet in the
\(xy\)-projection the segments \(02\) and \(13\) cross at
\((3/2,3)\). The parameters measured from \(0\) and \(1\)
are \(3/4\) and \(1/4\). They give heights \(6\) and \(15/2\).

\begin{center}
\begin{tikzpicture}[font=\small]
\begin{scope}[x=1.48cm,y=.34cm]
\draw[->] (-.18,0)--(3.43,0) node[below] {\(x\)};
\draw[->] (0,-.55)--(0,10.4) node[left] {\(y\)};
\draw[thick] (0,0)--(2,4);
\draw[very thick,dashed] (1,1)--(3,9);
\foreach \x/\y/\a in {0/0/below left,1/1/below,2/4/right,3/9/above}
  \fill (\x,\y) circle (1.45pt) node[\a] {\(\x\)};
\draw (1.5,3) circle (2.3pt);
\draw[thin] (1.45,3.38)--(.91,6.45) node[above] {\((\frac32,3)\)};
\end{scope}
\begin{scope}[xshift=8.15cm,y=.89cm]
\draw[->] (0,-.42)--(0,3.66) node[right] {\(z\)};
\draw[thick] (-1.05,.5)--(.99,.5) node[right] {\(02\)};
\draw[very thick,dashed] (-1.05,2)--(.99,2) node[right] {\(13\)};
\fill (0,.5) circle (1.6pt) node[below left] {\(6\)};
\fill (0,2) circle (1.6pt) node[above left] {\(15/2\)};
\draw[<->] (.59,.57)--(.59,1.93) node[midway,right] {\(3/2\)};
\end{scope}
\end{tikzpicture}

\small The two projected chords and the vertical line above their
crossing. Only the two marked heights on that line belong to the chords.
\end{center}

Prescribing a \emph{plane} drawing is a different question.
For a finite simple plane graph F\'ary preserves the face incidences,
including the outside face, while moving the vertices
\citep[pp.~229--233]{Fary1948}. He triangulates, then in the
inductive step removes an interior vertex and fills the hole by
a fan. When the added diagonals are available, a point near the
apex on the inner side of its two boundary edges can see all sides, allowing the
vertex to be restored. An already present diagonal gives a
separating triangle through the removed vertex. One draws the two
parts separately and fits the inner triangle to the outer drawing
by an affine map. Projecting a spatial drawing supplies no such
control of the faces.

\section{Products of two successors}
\label{io:sec-full-products}

Take two oriented contours on the same \(n\) vertices. Apply the
second successor and then the first. Starting with a polygon and
its reverse we get the identity, so the product can have fixed
points. How much freedom is left if the first contour must be a
polygon? In fact one can obtain every permutation with just two
choices for the \emph{type} of the second contour.

\begin{theorem}[Two products in the natural action]
\label{io:thm-two-products}
Let \(n\geq4\). In \(S_n\) let \(C\) be the class of \(n\)-cycles
and \(D\) the class of type \((n-2,2)\). Then
\[
           C^2=A_n,\qquad CD=S_n\setminus A_n .
\]
For an odd permutation \(\pi\) with \(f\) fixed points, the number
of ordered pairs in \(C\times D\) giving \(\pi\) is
\begin{equation}\label{io:eq-two-products}
                  \frac{(n-3)!\,(n+f-2)}{1+\mathbf{1}_{n=4}} .
\end{equation}
\end{theorem}
\sourcecredit{Burness and Fusari
\citep[Theorem~3.8 and Remark~3.9, pp.~16--17]{IVBurnessFusari}
ask for these particular classes in the natural action. Kishnani
and Kundu \citep[Theorem~1.1 and \S2, pp.~2--5]{IVKishnaniKundu}
prove the covering by class products. The comparison with oriented
contours and the check at four letters come from
\citet[ch.~9, final subsection]{IVProSmall}.}

There are two routes to the odd half. Kishnani and Kundu use
the character formula for class products. An earlier count in
algebraic combinatorics already gives the answer for \(n>4\).
The \(\nu_2\) of F\'eray and Rattan
\citep[version~3, \S2.4, p.~5]{IVFerayRattan}
counts exactly these pairs, with \(m_1=f\). Their argument in
\S2.3 takes \(n>2a\), here \(a=2\). The reason to watch this
inequality is visible on the graph. Above four vertices the digon
is recognizable by its size. At four vertices the second contour
consists of \emph{two} digons.

Here \(\mathbf{1}_{n=4}\) equals one at four letters and zero
elsewhere. We count successor permutations, with the vertices
labeled as in Theorem~\ref{io:thm-contour-orientations}. No
ordering of the two edges of a digon is prescribed. For example,
the four-cycle \((1\ 2\ 3\ 4)\) has just one decomposition in
\(CD\), namely \((1\ 4\ 3\ 2)(1\ 3)(2\ 4)\).
The other double transpositions would make the first factor
fix a vertex. There are two ways to mark a component in the
second factor.

\begin{center}
\begin{tikzpicture}[font=\small]
\begin{scope}
\foreach \i/\x/\y in {1/0/1.9,2/1.9/1.9,3/1.9/0,4/0/0}
  \node[circle,draw,inner sep=2pt] (a\i) at (\x,\y) {\(\i\)};
\foreach \i/\j in {1/4,4/3,3/2,2/1}
  \draw[->,thick] (a\i)--(a\j);
\node at (.95,-.72) {First factor};
\end{scope}
\foreach \d/\topstyle/\botstyle/\k in {4.1/very thick/thin/13,8.2/thin/very thick/24}{
 \begin{scope}[xshift=\d cm]
 \foreach \i/\x/\y in {1/0/1.65,3/1.9/1.65,2/0/.25,4/1.9/.25}
   \node[circle,draw,inner sep=2pt] (b\i) at (\x,\y) {\(\i\)};
 \draw[->,\topstyle] (b1) to[bend left=30] (b3);
 \draw[->,\topstyle] (b3) to[bend left=30] (b1);
 \draw[->,\botstyle] (b2) to[bend left=30] (b4);
 \draw[->,\botstyle] (b4) to[bend left=30] (b2);
 \node at (.95,-.72) {Mark \(\k\)};
 \end{scope}
}
\end{tikzpicture}

\small Two markings of the same second factor. Following \(1\)
first to \(3\) and then to \(2\) gives the same answer in either case.
\end{center}

We give the count for a general second factor, so we can see
precisely when forgetting a mark changes the formula. We will
also need the count when both factors are full cycles.

\subsection{A determinant that detects a polygon}
\label{io:sub-full-filter}

Write \(U\subset\mathbb C^n\) for the space of vectors with
coordinate sum zero, and \(\chi_i(g)\) for the trace of \(g\)
on \(\bigwedge^i U\). With one factor for each cycle \(c\) of
\(g\), including fixed points, put
\begin{equation}\label{io:eq-full-filter}
 H_g(z)=\sum_{i=0}^{n-1}(-1)^i\chi_i(g)z^i
       =\det(1-zg\mid U)
       =\frac{\prod_c(1-z^{|c|})}{1-z}.
\end{equation}
The first equality with the determinant follows by expanding in
eigenvalues. A cycle of length \(j\) contributes the \(j\)-th
roots of unity, and passing to \(U\) removes one constant line.
At \(z=1\) the polynomial is \(n\) for a single cycle and zero
otherwise. Thus \(H_g(1)/n\) tests for a polygon. This is the
exterior power form of the hook calculation in
\citet[Lemmas~2.1--2.2, p.~257]{IVStanleyCycles} and
\citet[Lemmas~2.2--2.4, p.~4]{IVFerayRattan}. Compare also
\citet[Lemma~2.1, p.~9]{IVDesaiCycles}.

Here is why a conjugacy class sum acts by a scalar on each
exterior power. We give the subset argument of
\citet[Proposition~3.12, pp.~31--32]{IVFultonHarris}.
For \(1\leq i<n\), the trace on \(\bigwedge^i\mathbb C^n\)
sums the signs on invariant \(i\)-subsets. Average the square
of the trace over \(S_n\), grouping pairs \(B,B'\) of subsets
by the size of their intersection. On their common stabilizer
the signs on the intersection cancel. A set difference
of size at least two allows a transposition there, canceling
the whole sum. For \(|B\setminus B'|=0,1\) the sign product
is always one. Each case is a single orbit of pairs, contributing
one by orbit--stabilizer. The average is two.

For any of these real characters the average square is the
dimension of the commuting endomorphisms. Indeed averaging
conjugation projects onto them, and conjugation by \(g\)
has trace \(\chi(g)\chi(g^{-1})\). Now
\(\bigwedge^i\mathbb C^n=\bigwedge^i U\oplus\bigwedge^{i-1}U\).
The two projections already account for both dimensions, so
each summand has only scalars as commuting endomorphisms.
This includes the two extreme exterior powers of \(U\).

Let \(B\) now denote a conjugacy class and \(b\in B\).
To write \(\pi=xy\) with \(x\in C,\ y\in B\), sum the polygon
test on \(\pi y^{-1}\) over \(y\in B\). The sum of the \(y^{-1}\)
acts on the \(i\)-th exterior power by
\(|B|\chi_i(b)/\binom{n-1}{i}\), by centrality and trace,
since inverse permutations have the same cycle type. We get
\begin{equation}\label{io:eq-count-full}
 N_B(\pi)=\frac{|B|}{n}\sum_{i=0}^{n-1}
 \frac{(-1)^i\chi_i(b)\chi_i(\pi)}{\binom{n-1}{i}}.
\end{equation}
This derives the needed part of the class product identity
directly. Compare the convolution calculation in
\citet[eqs.~(2)--(5), p.~5]{IVBonaPittel} and
\citet[Theorem~2.1, p.~3]{IVKishnaniKundu}.

\paragraph{Two full cycles.}\phantomsection\label{io:par-boccara}
For \(B=C\) all coefficients of \(H_b\) are one.
Following the derivation of Boccara's integral
\citep{IVBoccaraCycles} in \citet[Lemma~2.2, p.~9]{IVDesaiCycles},
insert
\(\binom{n-1}{i}^{-1}=n\int_0^1 t^i(1-t)^{n-1-i}\,dt\),
by integration by parts. The sum inside the integral is
\((1-t)^{n-1}H_\pi(-t/(1-t))\). Hence
\begin{equation}\label{io:eq-boccara}
 N_C(\pi)=(n-1)!\int_0^1
             \prod_{c}\bigl((1-t)^{|c|}-(-t)^{|c|}\bigr)\,dt .
\end{equation}
For an even permutation the number of cycles of even length
is even. Only their factors change sign, all at \(1/2\).
The integrand is therefore nonnegative and strictly positive
near zero. An odd permutation cannot occur by parity.
This proves the first equality of Theorem~\ref{io:thm-two-products}.
Stanley \citep[pp.~255, 257, Theorem~3.1]{IVStanleyCycles}
gives the count for any number of full cycles and records the
attribution of the two-cycle existence result to Gleason. For odd \(n\) we still take the entire class in
\(S_n\). The centralizer of a full cycle then consists of its powers,
all even. Its class splits in two in \(A_n\). For counting with
these classes prescribed separately see
\citet[Theorem~3.2, pp.~39--40]{IVToutComplete}.

\paragraph{Constructing the two polygons.}\phantomsection\label{io:par-two-polygons}
For an actual pair one can avoid evaluating the integral.
Use Bertram's construction \citep{IVBertramCycles} as given in
\citet[\S3.1, pp.~5--7]{IVKishnaniKundu}. Here we need only
full cycles. An odd-length cycle \(w\) on \(2k+1\) letters is
the square of the full cycle \(w^{k+1}\) on those letters,
including a singleton. Pair the even-length cycles. On each pair
the next two rows give the factors, the second acting first.
\[
\begin{aligned}
 &(x_1\,\ldots\,x_{2r})(y_1\,\ldots\,y_{2s})\\
 &\quad=(y_{s+1}\,\ldots\,y_{2s}\,y_1\,x_2\,\ldots\,x_{r+1})\\
 &\qquad{}\cdot(x_{r+1}\,\ldots\,x_{2r}\,x_1\,y_1\,\ldots\,y_s).
\end{aligned}
\]
Indeed \(x_1\) goes through \(y_1\) to \(x_2\), and \(y_s\)
through \(x_{r+1}\) to \(y_{s+1}\). All other letters follow
their own row of consecutive suffixes, with \(2r,2s\) wrapping
to \(1\). This includes \(r=1\) or \(s=1\).

Write the factors as \(u,v\). They have equal lengths and their
supports together contain all letters of this pair. If \(a\)
occurs only in \(u\) and \(b\) only in \(v\), replace the factors by
\(u(a\,b),(a\,b)v\). This inserts \(b\) after \(a\) in the first
and \(a\) before \(b\) in the second, preserving the product.
Repeat until both are full on the piece. To join disjoint pieces
\(u_1v_1,u_2v_2\), let \(t\) transpose one letter of each.
Then \((u_1u_2t)(tv_1v_2)\) has the desired product, and each
factor is a single cycle since \(t\) joins its two cycles.
Repetition gives the required polygons.

\subsection{A distinguished component of prescribed length}
\label{io:sub-prescribed-length}

F\'eray and Rattan ask how little one has to know about \(\pi\)
to count its factorizations when the second factor has one long
cycle \citep[Theorem~1.1 and \S\S2.1--2.4, pp.~2--5]{IVFerayRattan}.
The answer involves only the sign and short cycles of \(\pi\).
Here is a version that works even as the prescribed cycle shrinks
to the size of one of the other components. For the calculation
we allow one-cycles. Only the cases without them in either factor
describe products of successors.

Fix a partition \(\rho\) of \(a\geq1\), put \(L=n-a\geq1\)
and write \(m_j(\rho)\) for the number of its parts of size \(j\).
Use the notation
\[
 z_\rho=\prod_j j^{m_j(\rho)}m_j(\rho)!,
 \qquad
 B_\rho(z)=\frac{\prod_{j\in\rho}(1-z^j)}{1-z}
             =\sum_{i=0}^{a-1}b_i z^i ,
\]
where the product uses each part with its multiplicity.
Let \(B\) be the class of type \((L)\cup\rho\). In a factorization counted
by \(N_B(\pi)\), choose one \(L\)-cycle of the second factor.
This marks the cycle as a whole, leaving its starting point free.

\begin{theorem}[Marked and unmarked counts]\label{io:thm-marked-count}
Let \(r=1+m_L(\rho)\), let \(\ell(\rho)\) be the number of parts
and put \(\epsilon=\operatorname{sgn}(\pi)\). Then
\begin{equation}\label{io:eq-marked-count}
\begin{aligned}
 r N_B(\pi)
    &=\frac{(1+(-1)^{\ell(\rho)}\epsilon)(L-1)!}{z_\rho}\\
    &\qquad{}\cdot\sum_{i=0}^{a-1} b_i\,i!\,\chi_i(\pi)
                                 \prod_{s=1}^{a-1-i}(L+s).
\end{aligned}
\end{equation}
After removing the parity factor and \((L-1)!\), the displayed
polynomial for the marked count uses only \(n\) and the numbers
of cycles of \(\pi\) of lengths less than \(a\). It gives the
unmarked count without adjustment whenever \(L\) is absent
from \(\rho\).
\end{theorem}

\begin{proof}
The class size from p.~\pageref{io:par-contour-orbits} is
\[
 |B|=\frac{n!}{L\,z_\rho\,r}.
\]
Indeed the multiplicity factorial for length \(L\) acquires the
factor \(r\). Pointing to one of these \(r\) cycles cancels it.
For \(b\in B\) the polynomial in \eqref{io:eq-full-filter} is
\((1-z^L)B_\rho(z)\). Inserting the two terms into
\eqref{io:eq-count-full} yields the sum
\[
 \sum_{i=0}^{a-1}b_i
 \left(\frac{\chi_i(\pi)}{\binom{n-1}{i}}-
       \frac{\chi_{L+i}(\pi)}{\binom{n-1}{L+i}}\right).
\]
This subtraction is valid even when the two ranges of indices
overlap. Reverse the order of the second sum. Its indices become
\(n-1-i\). Inverting \(z\) in \(B_\rho\) gives
\(b_{a-1-i}=(-1)^{\ell(\rho)-1}b_i\).
The exterior product pairing into \(\det U\) gives
\(\chi_{n-1-i}(\pi)=\epsilon\chi_i(\pi)\), since \(\pi^{-1}\)
is conjugate to \(\pi\). This supplies the parity factor.
Finally,
\[
 \frac{(n-1)!}{L\binom{n-1}{i}}
       =i!\,(L-1)!\prod_{s=1}^{a-1-i}(L+s).
\]
For \(i<a\), extracting the coefficient of \(z^i\) in
\eqref{io:eq-full-filter} uses only cycle lengths at most \(i\).
The binomial expansion of \((1-z^j)^{m_j(\pi)}\) gives polynomial
dependence on those multiplicities.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{io:thm-two-products}]
Take \(\rho=(2)\). Then \(z_\rho=2,\ B_\rho(z)=1+z\),
\(\chi_0=1\) and \(\chi_1=f-1\).
For odd \(\pi\) the sum is \(L+1+f-1=n+f-2\). The multiplicity
\(r\) is two when \(n=4\) and one otherwise, giving
\eqref{io:eq-two-products}. This number is positive.
For even \(\pi\) the parity factor vanishes. At four letters we
get two decompositions for each transposition and one for each
four-cycle, accounting for \(6\cdot2+6\cdot1=|C||D|\).
\end{proof}

\paragraph{Why the multiplicity cannot be absorbed into the polynomial.}
\phantomsection\label{io:par-repeat-obstruction}
The statement of \citet[Theorem~1.1, p.~2 of version~3]{IVFerayRattan}
ranges over \(a<n\). At the opening of their proof on p.~5 the
factor \(n!/(n(n-a)z_\rho)\) is used for \(n>2a\), so the part
\(n-a\) cannot repeat. In this range the count above agrees
with theirs. In fact the same polynomial works unaltered in
every degree in which that part occurs just once. At a repeated
part the factor on p.~5 counts the marked choices. All applications
in the range \(n>2a\) are unchanged.

To see that no single polynomial of the stated variables can
give the unmarked version for all \(n>a\), first look at a
four-cycle and \(\rho=(2)\). On full cycles of even length
\(n\geq6\) the count divided by \((n-3)!\) is \(n-2\).
A polynomial in \(n\) and \(f=0\) agreeing there must take the
value two at \(n=4\), where the actual quotient is one.

In fact every nonempty \(\rho\) exhibits this obstruction.
Fix \(n_0=a+L\) with \(L\) a part of \(\rho\). Choose \(b\)
of type \((L)\cup\rho\).
If \(b\) is even, \eqref{io:eq-boccara} writes \(b=x^{-1}\pi\)
with both \(x,\pi\) full cycles. If \(b\) is odd, use
\eqref{io:eq-marked-count} with the auxiliary partition \((1)\)
and target \(b\). Here \(n_0\geq3\), since a permutation with
at least two cycles on two letters is even. This gives
\(2(n_0-2)!\) ways to write \(b=x^{-1}\pi\) with \(x\) full
and \(\pi\) of type \((n_0-1,1)\), the count recalled in
\citet[Theorem~1.2, p.~2]{IVFerayRattan}. Thus in either case
\(N_B(\pi)>0\).

Now increase \(n_0\) by even increments, keeping the form
\((n)\) or \((n-1,1)\) of the target. Its sign and all cycle
counts below \(a\) stay fixed, since \(n_0-1\geq a\). For all
sufficiently large increments \(r=1\). Polynomial agreement
there forces agreement at \(n_0\) after removing the same
nonzero parity and factorial factors. But the marked count there
is \(r>1\) times a positive unmarked count. The distinction
between choosing a component and merely specifying its length
is therefore essential.
\section{The Euclidean plane of an unmarked polygon}
\label{io:sec-envelopes}

Given the abstract contour, can we recover the plane in which to draw
it, without first naming a vertex or a positive direction? Grothendieck
crosses out an unqualified uniqueness in the exercise on scan~15 of
\citet{GrothCote75}. The next clause prescribes the combinatorial
isomorphism. With that precision, the answer gives both a Euclidean
plane and the transport from one such plane to another.

\begin{proposition}[The regular realization]\label{io:prop-envelope}
Let \(P\) be a polygon of \(n\) sides, \(3\le n<\infty\).
It has a simple straight-edge realization in a Euclidean plane
with equal sides and equal interior angles. Between two such
realizations each isomorphism of contours extends to exactly one
similarity. There are \(2n\) of these similarities. For unit sides
they are isometries, and the circumradius is \(1/(2\sin(\pi/n))\).
\end{proposition}

\sourcecredit{See scans~15--16 and the proof request on
scan~18 of \citet{GrothCote75}. For the distinction between angles,
the exponential on scan~18 and the normalization, see
\citet[claims 315, 417--418]{IVCote75Dossier},
\citet[scan 18]{IVPro75Transport} and
\citet[the polygon example]{IVProFrames}.}

\begin{proof}\label{io:prop-envelope:proof}
In the complex plane let \(\zeta=\exp(2\pi i/n)\).
Join \(\zeta^j\) to \(\zeta^{j+1}\) for each \(j\) modulo \(n\).
The functional
\(z\mapsto\Re(z\exp(-(2j+1)\pi i/n))\)
takes its maximum on the vertices just at these two points.
Thus the segments are the successive sides of their convex hull.
Rotation gives the equalities. Here \(i\) is the imaginary unit
and \(j\) the vertex index.

Conversely, traverse a simple realization with the interior to
the left. The angle sum is \((n-2)\pi\), so each turn is
\(2\pi/n\). With \(u=v_1-v_0\), successive edge vectors are
\(\zeta^j u\). Hence
\[
 v_j=v_0+u\frac{1-\zeta^j}{1-\zeta}
     =c-\frac{u}{1-\zeta}\zeta^j,\qquad
 c=v_0+\frac{u}{1-\zeta}.
\]
The mean of the vertices is \(c\), and
\(\lvert v_j-c\rvert=\lvert u\rvert/(2\sin(\pi/n))\).
The reverse traversal uses \(\bar\zeta\). A prescribed contour
isomorphism chooses the initial directed edge and hence one of
these traversals. The formula gives the required similarity,
with conjugation for opposite orientations. Three consecutive
vertices are affinely independent, giving uniqueness. There are
\(2n\) choices for the directed edge by
Theorem~\ref{io:thm-contour-classification}.
\end{proof}

All three qualifications have a use. A nonsquare rhombus has
equal sides, and a nonsquare rectangle has equal angles. The
boundary of two regular hexagons joined along one edge has ten
equal sides and the smaller angle between the two rays is always
\(120^\circ\). At the ends of the common edge the interior angle
is \(240^\circ\). Finally the two segments of a digon would
coincide, as in Proposition~\ref{io:prop-graph-embedding}.

\subsection{The frames and the side on which the group acts}
\label{io:sec-markings}

Write \(P_n\) for the labeled model, \(D_n=\Aut(P_n)\) of order
\(2n\) and \(T=\operatorname{Isom}(P_n,P)\). Labelings form
a right torsor, with \(t g=t\circ g\). With \(D_n\) acting on
\(\C\) on the left by rotation and conjugation, the desired plane
with origin at the centroid is
\begin{equation}\label{io:eq-plane-twist}
 \operatorname{Env}(P)=T\times_{D_n}\C,\qquad
 t(j)\longmapsto
 \left[t,\frac{\zeta^j}{2\sin(\pi/n)}\right].
\end{equation}
The relation \([tg,z]=[t,gz]\) proves independence of the
labeling. Any one frame identifies the plane with \(\C\), and
the transition maps preserve the real vector operations and inner
product. This proves injectivity as well. Following the boundary
identifies the two orientations of \(P\) with the two orientations
of its plane. Postcomposition on \(T\) gives the isometry for a
specified isomorphism. For \(n=3\) one can see the plane in the
permutation representation itself. The map
\((a_0,a_1,a_2)\mapsto\sum_j a_j\zeta^j\) intertwines the actions
and has kernel the constant line, by taking imaginary and real
parts. Its restriction to the plane of sum zero is an isomorphism
of real representations. This splitting uses division by three
in the projection onto the constant line.

The formula implements the construction of
\citet[scans 18--20]{GrothCote75} and
\citet[scans 18--20]{IVPro75Transport}, with the change from unit
radius in \citet[the triangle example]{IVProFrames} to unit side.
It explains the different roles played by the two copies of a
group on its frames. Here are the details needed below.

\paragraph{Left homogeneous sets.}\phantomsection\label{io:par-left-frames}
For a nonempty transitive left \(G\)-set \(X\) and \(x\in X\),
put \(H=G_x\). The isomorphism \(G/H\to X\), \(gH\mapsto gx\),
is the orbit calculation of
\citet[Proposition 4.7, p.~60]{MilneGroupTheory2025C5}.
A map to \(G/K\) with \(x\mapsto nK\) must send \(gx\) to
\(gnK\). It exists precisely if \(n^{-1}Hn\subseteq K\), and
is invertible precisely for equality, by comparison of
stabilizers. Thus pointed transitive sets with pointed maps
give the subgroup poset up to equivalence. Forgetting the
point leaves conjugacy classes as isomorphism classes.
The kernel on \(X\) is \(\bigcap_{g\in G}gHg^{-1}\), whereas
\[
 \Aut_G(X)\simeq (N_G(H)/H)^{\mathrm{op}} .
\]
Indeed \(gH\mapsto gnH\) is right multiplication. On a left
torsor let \(u_x(g)\) take \(x\) to \(gx\). With ordinary
composition,
\[
 u_x(g)u_x(h)=u_x(hg),\qquad u_{sx}(g)=u_x(s^{-1}gs).
\]
Inversion converts this parametrization to a homomorphism.

This is the convention needed at the question mark on scan~3 of
\citet{GrothCote75}, compared with
\citet[scan 3]{IVPro75Transport} and
\citet[claims 303, 400--401]{IVCote75Dossier}.
It also explains (19)--(24) on scan~118 of
\citet{GrothCote70}. If a second transitive action on the frames
commutes with the first, the first stabilizer fixes every frame.
It is the kernel, hence normal, and the effective group acts
regularly. Its full commutant is already the image of the second
group since both that image and the commutant act transitively
and the latter acts freely. The positive parameter in (24),
read at one fixed frame for a left action, has the order of
multiplication just computed.

\paragraph{Recovering the frames.}\phantomsection\label{io:par-frame-kernel}
Let \(E\) be a left \(G\)-set, \(T\) a right \(G\)-torsor and
\(F=T\times_G E\). Each \(i_t:x\mapsto[t,x]\) is a bijection,
since every class has a unique expression with first coordinate
\(t\). We have \(i_{tg}=i_t\circ g\). The stabilizer of any
such bijection is exactly \(\ker(G\to\operatorname{Sym}(E))\).
Thus the orbit of frames recovers the torsor precisely for a
faithful action. For then, given a set \(F\) and an orbit
\(U\subset\operatorname{Bij}(E,F)\), evaluation
\([u,x]\mapsto u(x)\) identifies \(U\times_G E\) with \(F\)
and recovers that orbit. This is an equivalence on isomorphisms,
with bijections carrying one orbit to the other. In general the
orbit recovers the quotient of \(T\) by the kernel. Recall how
the vertices alone lose the interchange of the two digon edges.

Transport any invariant operations, including maps between several
sets, in the same frame throughout. Invariance makes the result
independent of that frame. For example, on a fixed set \(F\)
the three spaces of structures for vector, affine and projective
geometry over \(k\) are
\[
 \frac{\operatorname{Bij}(k^d,F)}{\GL_d(k)},\qquad
 \frac{\operatorname{Bij}(k^d,F)}{\operatorname{Aff}_d(k)},\qquad
 \frac{\operatorname{Bij}(\mathbb P^{d-1}(k),F)}{\PGL_d(k)}
 \quad(d\ge1).
\]
For projective geometry we prescribe projective linear changes
of chart over the fixed field. The model consists of nonzero
vectors modulo scalars. Each numerator must use the set being
marked. For example \(k^2\) over \(\F_2\) has four elements and
cannot mark a two-element set as an affine plane.
Equivalently an affine \(d\)-space on \(F\) has a regular
abelian translation subgroup of \(\operatorname{Sym}(F)\)
with a unital \(k\)-action making it a vector space of dimension
\(d\). Conversely use the unique translation taking one point
to another as their vector difference. These are the choices
behind scans~14 and~16--18 of \citet{GrothCote75}. See also
\citet[claims 316--318, 416 and 419]{IVCote75Dossier} and
\citet[scans 16--17]{IVPro75Transport}.

\subsection{What evaluation at one object recovers}
\label{io:sec-evaluate}

The same argument answers the converse question of scan~20.
Every functorial assignment of a real vector space to polygons
of fixed size, with isomorphisms as arrows, comes from a real
representation of \(D_n\). Indeed, for a small connected
groupoid \(\mathcal C\), an object \(e\) and \(\pi=\Aut_{\mathcal C}(e)\),
evaluation gives an equivalence
\[
 \operatorname{Fun}(\mathcal C,\mathcal D)
 \ \simeq\ \{\text{objects of }\mathcal D\text{ with a left }
                  \pi\text{-action and equivariant maps}\}.
\]
Choose \(t_x:e\to x\), with \(t_e=1\). Given an action, take its
object at each \(x\) and let \(b:x\to y\) act by
\(t_y^{-1}bt_x\). The middle factors cancel in a composite.
For functors \(L,M\), a map \(a:L(e)\to M(e)\) intertwining
the actions has just one natural extension,
\(a_x=M(t_x)\,a\,L(t_x)^{-1}\). Equivariance cancels every change
of \(t_x\). This proves the equivalence and the uniqueness
\emph{with prescribed identification at \(e\)}. Even the
identity functor on a one-object abelian group has all elements
of that group as natural automorphisms.

Taking \(\operatorname{Isom}(e,-)\) gives the equivalent
description of \(\mathcal C\) by right \(\pi\)-torsors. A map
of these torsors from \(x\) to \(y\) is postcomposition with
the image of \(t_x\) times \(t_x^{-1}\). Every torsor is
isomorphic to the one at \(e\). For vector spaces, evaluating
\(L(t)\) on \(v\) identifies
\(\operatorname{Isom}(e,x)\times_\pi L(e)\) with \(L(x)\).
This recovers \eqref{io:eq-plane-twist} and the full assignment
of scan~20. See
\citet[scans 17--20]{GrothCote75},
\citet[scans 19--20]{IVPro75Transport},
\citet[claims 319, 418 and 420]{IVCote75Dossier} and
\citet[the evaluation equivalence]{IVProFrames}.

\paragraph{Changing the group.}\phantomsection\label{io:par-extension}
For \(G\to G'\), a right \(G\)-set \(T\) and a left
\(G'\)-set \(F\), the maps
\[
 (T\times_G G')\times_{G'}F\ \rightleftarrows\ T\times_G F,
 \qquad [[t,h],x]\mapsto[t,hx],\quad [t,x]\mapsto[[t,1],x]
\]
respect both balancing relations and are inverse. The residual
action on \(T\times_G G'\) is on the right, and choosing \(t\)
identifies it with the regular \(G'\)-set when \(T\) is a torsor.
These choices of sides resolve the mixed directions on
scan~20 of \citet{GrothCote75} as in
\citet[scans 20--21]{IVPro75Transport}.

For an abelian group \(A\), extend \(X\times Y\) along addition
to get \(X\wedge Y\) for two \(A\)-torsors. The classes of pairs
satisfy \([x+a,y]=[x,y+a]\). Permutation and reassociation
of tuples give the symmetry and associativity with unit \(A\).
With the opposite translation on \(X^{-1}\), the rule
\([x,y]\mapsto x-y\) identifies \(X\wedge X^{-1}\) with \(A\).
Two inverses equipped with evaluations are uniquely isomorphic
respecting those evaluations. Fixing \(x\) identifies each inverse
with \(A\), and changing \(x\) translates both identifications
equally. This supplies the compatibility left open at the end of
the proposition on scan~21. See
\citet[claims 320--321, 421--422]{IVCote75Dossier},
\citet[the inverse torsor]{IVProFrames} and, for the operations
over a field with smooth algebraic groups and quasi-projective
varieties,
\citet[\S5.12.5, Examples 5.12.15--17, p.~155]{IVPoonenPoints}.

\paragraph{Locally chosen frames.}\phantomsection\label{io:par-form}
On scan~122 of \citet{GrothCote70} the model is a regular
polyhedron of prescribed type. For forms of an object \(X\)
over a site use the sheaf \(A=\underline{\operatorname{Aut}}(X)\)
in the geometry in question. In a stack in groupoids the sheaf
\(\underline{\operatorname{Isom}}(X,Y)\) for any locally
isomorphic \(Y\) is a right \(A\)-torsor. Conversely local
sections \(t_i\) of a torsor give \(t_j=t_i a_{ij}\).
The \(a_{ij}\) satisfy \(a_{ij}a_{jk}=a_{ik}\), so they glue
copies of \(X\) by effective descent. Changes of sections give
isomorphic gluings, and the local frame evaluation identifies
the two composites with the identity. The same local argument
on morphisms uses the sheaf condition for isomorphisms.
Compare Raynaud's neutral gerbe on the \'etale site
\citep[Expos\'e XIII, \S0.1, recomposed p.~260]{SGA1Galois1971C7},
\citet[\S21.4]{StacksTorsorsQuadraticC7} and
\citet[claims 7168 and 7209]{IVCote70Dossier}.
For a projective simplex the diagonal torus fixes all the
vertices, as Theorem~\ref{rf:thm-projective-simplex} shows.
Using the group of the contour or the face poset alone would
discard these automorphisms before descent even starts.
\section{Which splittings come from a point?}
\label{io:sec-affine-frames}

A reflection of a square may fix two vertices or none. Both
kinds split the quotient by rotations. Why does choosing an
origin find just one kind, and how can we recover the polygon
without choosing an origin at all? These are two uses of a
semidirect product in Grothendieck's notes. The first concerns a
choice of section (cote~75, scans~9--13), the second a decomposition
of a torsor (scans~23--24) \citep{GrothCote75}. We follow the
right actions in the exercise and the calculation of
\citet[ch.~8]{IVProFrames}. For a left action the order issue
is explained on p.~\pageref{io:par-left-frames}.

\subsection{The affine group of a right torsor}
\label{io:sub-affine-origin}

Let \(T\) be a right torsor under a group \(A\). Call a bijection
\(f:T\to T\) affine if for some \(\beta\in\Aut(A)\)
\[
                     f(xa)=f(x)\beta(a).
\]
The displacement from \(f(x)\) to \(f(xa)\) recovers \(\beta(a)\).
More generally an equivariant map determines the homomorphism
of acting groups whenever its domain is nonempty and the target
action is free. One only needs freeness at one image point.
The empty map distinguishes no homomorphisms, and the map from the
regular \(C_2\)-set to a point with trivial \(C_2\)-action is
compatible with both endomorphisms of \(C_2\)
\citep[claims~310, 409]{IVCote75Dossier}.

Write \(R_a(x)=xa\). The affine group is the normalizer of the
right translations among all bijections of \(T\). Indeed
\(fR_af^{-1}=R_{\beta(a)}\) expresses exactly the displayed
condition, and normalization gives an automorphism of \(A\)
since \(R_aR_b=R_{ba}\) reverses order on both sides. The kernel
of \(f\mapsto\beta\) is the centralizer \(\Aut_A(T)\).
Choose \(t\in T\). The formulas
\[
 i_t(b)(ta)=tba,\qquad q_t(\beta)(ta)=t\beta(a)
\]
identify the kernel with \(A\) and split the map to \(\Aut(A)\).
Indeed an equivariant bijection is determined by its value \(tb\)
at \(t\), and \(q_t\) is a homomorphism inducing the identity on
the quotient. Factoring \(f=i_t(b)q_t(\beta)\) yields the
\emph{holomorph} \(A\rtimes\Aut(A)\), with product
\[
              (b,\beta)(c,\gamma)=(b\beta(c),\beta\gamma).
\]
For noncommutative \(A\) the identification of the kernel depends
on \(t\). Even in the commutative case the splitting can change.
The lift of \(\beta\) fixing \(tc\) is unique, whence
\begin{equation}\label{io:eq-origin-change}
 q_{tc}(\beta)=i_t(c)q_t(\beta)i_t(c)^{-1}
             =i_t\bigl(c\beta(c)^{-1}\bigr)q_t(\beta).
\end{equation}
This is the change of origin on scan~11
\citep[compare claims~408--410]{IVCote75Dossier}.

For a vector space \(V\) over \(k\) keep only \(k\)-linear parts.
The inverse of \((v,L)\) is \((-L^{-1}v,L^{-1})\).
Preservation of \(Q(x-y)\) for all \(x,y\) amounts exactly to
\(L\in\mathrm O(Q)\), since \(v\) cancels and \(x-y\) ranges over
\(V\). Thus the group among affine maps is
\(V\rtimes\mathrm O(Q)\). This reads the displacement on scan~10
as a quadratic invariant. A general quadratic form need not
define a distance.

\paragraph{The point and the axis.}\phantomsection\label{io:par-axes}
In a cyclic torsor with \(A=\Z/n\Z\), \(n\geq3\), keep the two
linear parts \(1,-1\). In additive coordinates each lift of
\(-1\) is \(r_b(x)=b-x\). Every such lift squares to the identity,
so each gives a section. A vertex \(t\) selects \(r_{2t}\).
By \eqref{io:eq-origin-change}, conjugation by translation through
\(c\) sends \(r_b\) to \(r_{b+2c}\). The classes of sections
under translation are therefore indexed in these coordinates by
\(A/2A\).

For odd \(n\) every reflection has one fixed vertex. For \(n=2m\)
the solutions of \(2t=b\) are either absent or a pair \(t,t+m\).
The involution \(t\mapsto t+m\) is intrinsic, the unique translation
of order two. On the square \(r_0,r_2\) fix the pairs
\(\{0,2\},\{1,3\}\), while \(r_1,r_3\) exchange adjacent pairs
and fix the midpoints of opposite edges. This explains the two
failures in Proposition~\ref{io:prop-contour-adjacency}. Compare
cote~75, scans~11--12 \citep{GrothCote75,IVPro75Transport},
\citet[claims~312, 411]{IVCote75Dossier} and the involutions in
\citet[Theorem~3.1, p.~5]{KeithConradDihedralC5}.
For the digon inversion on \(C_2\) is the identity. Its sign must
be retained as a separate group element if it is to exchange edges.

\subsection{Changing the quotient of an extension}
\label{io:sub-pullback}

A section \(s\) of a group extension
\(1\to A\to B\overset{p}{\to}\Gamma\to1\) gives the unique
coordinates \(b=a s(\gamma)\), where \(\gamma=p(b)\).
Conjugation by \(s(\gamma)\) defines \(\alpha_\gamma\in\Aut(A)\).
Moving the next kernel element past \(s(\gamma)\) gives
\begin{equation}\label{io:eq-split-law}
 (a,\gamma)(b,\delta)
       =\bigl(a\alpha_\gamma(b),\gamma\delta\bigr).
\end{equation}
Conversely an action \(\alpha\) makes this law associative and
gives the section \(\gamma\mapsto(1,\gamma)\). Compare
\citet[Definition~3.8 and Example~3.9, pp.~46--47]{MilneGroupTheory2025C5}
and cote~75, scans~9, 12--13 \citep{GrothCote75}.

Here is the force of the parenthesis on fiber products on scan~12.
For maps \(p:B\to\Gamma,\ h:\Delta\to\Gamma\), the pairs
\((b,d)\) with \(p(b)=h(d)\) form \(B\times_\Gamma\Delta\).
A map into it is uniquely a pair of maps agreeing after composition
into \(\Gamma\). The fiber over \(d\) is a copy of the fiber of
\(p\) over \(h(d)\). Hence surjectivity and bijectivity of \(p\)
pass to the projection to \(\Delta\). For homomorphisms the pairs
form a subgroup, with the same universal property for homomorphisms.
The kernels of projection to \(\Delta\) and \(B\) are respectively
\(\ker p\) and \(\ker h\), inserted in their own factors.
When \(h\) is a subgroup inclusion the pullback is simply its
preimage under \(p\).

\begin{proposition}[Recognizing the pullback]\label{io:prop-pullback}
Suppose a morphism of short exact sequences has middle map
\(F:B'\to B\), map \(h:\Delta\to\Gamma\) between their
quotients and an isomorphism \(A'\to A\) on kernels. Then
\[
 B'\longrightarrow B\times_\Gamma\Delta,\qquad
 b'\longmapsto (F(b'),p'(b'))
\]
is an isomorphism, where \(p':B'\to\Delta\) is the given projection.
\end{proposition}
\begin{proof}
Given \((b,d)\), lift \(d\) to \(u\in B'\). The discrepancy
\(bF(u)^{-1}\) lies in \(A\). Its unique lift \(a'\in A'\)
makes \(a'u\) the desired element. Any two solutions differ by a
kernel element mapping to the identity and hence coincide.
\end{proof}

A splitting pulls back to \(d\mapsto(s(h(d)),d)\). Thus every
chosen split extension is a pullback of the holomorph along
\(\alpha:\Gamma\to\Aut(A)\). The pair
\(((a,\alpha_\gamma),\gamma)\) has exactly the multiplication
\eqref{io:eq-split-law}, even if \(\alpha\) has a kernel.
This last qualification matters for the digon. Splitting need
not descend. The map \(C_4\to C_2\) has no section since the
odd residues have order four. Pulling it back along itself gives
\(C_2\times C_4\) via \((e,b)\mapsto(2e+b,b)\), with the diagonal
as section in the fiber product \citep[ch.~8]{IVProFrames}.
Compare \citet[claims~313, 412--413]{IVCote75Dossier}.

\subsection{Recovering the flag torsor}
\label{io:sub-flag-twist}

The exercise on cote~75, scans~23--24 \citep{GrothCote75}
asks for the analogue of \eqref{io:eq-split-law} when no point
of the torsor has been chosen. One must allow the kernel group
to vary with the quotient torsor.

\begin{theorem}\label{io:thm-flag-twist}
Fix \(B=A\rtimes\Gamma\) with action \(\alpha\). Right \(B\)-torsors
are equivalent to pairs consisting of a right \(\Gamma\)-torsor
\(\Omega\) and a right torsor \(Q\) under the group
\[
 A_\Omega=(\Omega\times A)/\bigl((\omega\gamma,a)
                      \sim(\omega,\alpha_\gamma(a))\bigr).
\]
A morphism consists of an equivariant map of the first torsors
and a map of the second compatible with the induced group map.
\end{theorem}
\sourcecredit{See \citet[scans~23--24]{IVPro75Transport},
\citet[claims~323--324, 424--425]{IVCote75Dossier} and
\citet[ch.~8, last subsection]{IVProFrames}.}

\begin{proof}
In each class of \(A_\Omega\) there is one representative with
a prescribed first coordinate. Multiply using that coordinate.
The transition maps are automorphisms, so this is well defined.

From a right \(B\)-torsor \(P\) take the two orbit sets
\(\Omega=P/A\), \(Q=P/\Gamma\), using the chosen complement
\(\{(1,\gamma)\}\) in the second quotient. The first is a
\(\Gamma\)-torsor by normality and regularity. To act on \(q\)
by \([\omega,a]\), choose \(p\) representing \(q\) and mapping
to \(\omega\). There is exactly one, since moving along the
\(\Gamma\)-orbit runs through \(\Omega\) once. Put
\[
                   q\cdot[\omega,a]=[p(a,1)]_\Gamma .
\]
Changing \(\omega\) to \(\omega\gamma\) replaces \(p\) by
\(p(1,\gamma)\). The identity
\((1,\gamma)(a,1)=(\alpha_\gamma(a),1)(1,\gamma)\)
gives precisely the required change of representative. For fixed
\(\omega\) the fiber of \(P\to\Omega\) maps bijectively to \(Q\)
and is a right \(A\)-torsor. This proves the action and regularity.

Conversely put \(P=\Omega\times Q\) with
\[
        (\omega,q)(a,\gamma)
           =(\omega\gamma,q\cdot[\omega,a]).
\]
Applying \((b,\delta)\) next multiplies the second coordinate
by \([\omega\gamma,b]=[\omega,\alpha_\gamma(b)]\), giving
\eqref{io:eq-split-law}. Between two pairs, the first entries
determine a unique \(\gamma\) and the second a unique \(a\)
in the initial frame. This proves regularity again. Taking the
orbit sets recovers the given projections and the original action.
In the other direction \(p\mapsto([p]_A,[p]_\Gamma)\) is the
equivariant bijection proved above. An equivariant map descends
to both orbit sets and respects the action formula. Conversely
a compatible pair acts componentwise and respects the displayed
right action. These operations are inverse on maps.
\end{proof}

Take \(A=C_n\), \(\Gamma=\{\pm1\}\) acting by sign and let
\(\Omega\) be the orientations of a polygon. Its vertex set is
\(Q\), with \(v\cdot[\omega,k]\) the vertex reached after \(k\)
steps in direction \(\omega\). The pair \((\omega,v)\) selects
the outgoing flag at \(v\). With additive and multiplicative coordinates respectively,
\((1,1)\)
advances one step and \((0,-1)\) changes the edge at the same
vertex. Their product in that order crosses the current edge
and reverses the direction. Thus the construction recovers both
involutions of Theorem~\ref{io:thm-contour-involutions}, even
when \(n=2\). The two flags above a vertex then stay distinct
despite having the same next vertex. The same proof works with
\(C_\infty=\Z\).
\section{The five colors and the six points}
\label{io:sec-small-sets}

The table on cote~75, scans~13--14 \citep{GrothCote75}, gives
two projective groups on a line, one over four elements and one
over five. Where are the five letters in each case? Over four
elements they are points. Over five they are \emph{colors of
pairs} of points. This distinction lets us recognize which
projectivities preserve the icosahedral incidence of
\S\ref{rf:sec-five-matchings}.

Grothendieck's plan on cote~119, scans~160--161
\citep{GrothCote119}, connects small sets, orientation,
cross-ratio and the biicosahedron. We use \(\mathrm{PGL}_2(k)\)
for the group denoted by \(\mathrm{GP}(1,k)\) there. The 1
counts projective dimensions. For the scalar kernel and the
small projective groups see \citet[\S6.2, pp.~4--5]{IVCameronGroups}.
For the computations compare \citet[scan~14]{IVPro75Transport},
\citet[claims~314, 414--415]{IVCote75Dossier} and
\citet[ch.~4]{IVProSmall}.

\subsection{Which coordinates require a choice?}
\label{io:sub-small-affine}

A structure on a fixed set can be transported by a numbering.
It is independent of the numbering exactly when every permutation
is an automorphism. The upper part of cote~76, scan~46, asks how far this
works for two to five letters \citep{GrothCote76}.
For the list and the question about four oriented letters
compare \citep[U11]{IVK76145} and \citep[scan~46]{IVR76145}.
The counts at the foot of the same sheet are explained in
\S\ref{c76:manuscript-count-readings}.

For two letters the transposition acts as the
unique nonzero translation of the affine line over \(\mathbb F_2\).
On three letters the translations form \(A_3\) and a point
stabilizer acts by sign on them. Indeed the six affine maps
\(x\mapsto ax+b\), \(a\ne0\), over \(\mathbb F_3\) exhaust \(S_3\).
Equivalently, on adjoining a zero, make the sum of any two
distinct nonzero vectors the third. This is the addition table
of \(\mathbb F_2^2\), with all six permutations linear.
On the original three letters an orientation chooses one of
the two three-cycles as translation by \(1\), making the set
a torsor for the specified additive group \(\mathbb F_3\).
In the vector model over \(\mathbb F_2\) every nonzero vector already names a projective point and
every invertible matrix has determinant one.

On four letters the identity and the three double transpositions
form a regular normal Klein group. Its addition makes it a
two-dimensional vector space over \(\mathbb F_2\), so the four
letters form its affine plane. The four translations and the
six choices of linear part give the full \(S_4\). Another model
is the line \(\mathbb P^1(\mathbb F_3)\). In general, a projectivity
of a line is uniquely prescribed by the images of three distinct
points, which may be any ordered triple of distinct points.
Use representatives of the first two as a basis and rescale
them so that the third is their sum. Only common scaling
remains. Thus the group has order \((q+1)q(q-1)\) over
\(\mathbb F_q\), giving all \(24\) permutations for \(q=3\).

This last action need not lift to a matrix representation of
the same dimension. In \(\mathrm{GL}_2(\mathbb F_3)\) the matrix
\[
                  J=\begin{pmatrix}0&-1\\1&0\end{pmatrix}
\]
has projective order two. Both possible representatives \(J,-J\)
square to \(-I\). A section of the quotient by scalars would
have to send its class to an involution. This gives a concrete
obstruction for the sequence at the foot of the table.

\paragraph{The distinction detected by a cross-ratio.}
\phantomsection\label{io:par-four-ratio}
Specify the field \(\mathbb F_4=\mathbb F_2[\eta]\),
\(\eta^2+\eta+1=0\). Making the same four letters an affine
\emph{line} over this field requires a choice. On the translation
plane the action of \(\eta\) can be either three-cycle on the
nonzero vectors. Each has minimal polynomial \(X^2+X+1\), so
each gives a field action. Translations are even, and multiplication
by \(\eta\) is even. Hence the twelve affine transformations on
the line give \(A_4\). The two choices are the two classes of
numberings modulo even permutations, using \(0,1,\eta,\eta^2\)
as reference order. Frobenius \(z\mapsto z^2\) interchanges them.

Send the first three members of a quadruple to \(\infty,0,1\)
and write \(\lambda\) for the image of the fourth. In homogeneous
columns \(v_i\), writing \([ij]=\det(v_i,v_j)\), the normalizing
map gives
\[
     \lambda=\frac{[20][31]}{[21][30]},\qquad
     \lambda(0,1,\eta,\eta^2)
      =\frac{\eta(\eta^2-1)}{(\eta-1)\eta^2}=\eta .
\]
Interchanging consecutive entries from left to right acts by
\(1/\lambda,\ 1-\lambda,\ 1/\lambda\), respectively, by substitution.
All three operations exchange \(\eta\) and \(\eta^2\).
Thus the value recovers the parity of the numbering. Over
\(\mathbb F_3\) the only possible value is \(-1\), fixed by both
operations. The distinction disappears.

\subsection{Two actions on five letters}
\label{io:sub-five-actions}

On \(\mathbb P^1(\mathbb F_4)\) a nontrivial translation exchanges
two pairs, multiplication by \(\eta\) is a three-cycle, and
inversion exchanges \(0,\infty\) and \(\eta,\eta^2\).
These maps generate the projectivities. Indeed a fractional
linear map with nonconstant denominator is affine, followed by
inversion, followed by an affine map, as polynomial division shows.
Thus the group of order \(60\) is \(A_5\). Every matrix class has
a unique determinant-one representative because squaring permutes
the three nonzero scalars. Here the scalar obstruction disappears.

In a projective frame the two remaining points are the two field
generators. Specifically the ordering
\((\infty,0,1,\eta,\eta^2)\) assigns an orientation to the generator
\(\eta\), independent of the frame since all frame changes are even.
Frobenius exchanges the generators and reverses the orientation.
Allowing it gives \(S_5\). This explains why the margin of the plan
on scan~160 distinguishes the case in which the field has not been
specified.

\begin{proposition}[The pentad of the projective line]
\label{io:prop-five-colors}
On \(E=\mathbb P^1(\mathbb F_5)\) color each pair of finite points
by its midpoint and \(\{\infty,i\}\) by \(i\). The five color
classes are perfect matchings
\[
 M_i=\bigl\{\{\infty,i\},\{i+1,i-1\},\{i+2,i-2\}\bigr\}.
\]
The permutations of \(E\) preserving the set of matchings are
exactly \(\mathrm{PGL}_2(\mathbb F_5)\), acting on the matchings
as the full \(S_5\). The sign of this action is positive exactly
when the determinant of a representing matrix is a square.
\end{proposition}
\sourcecredit{The matching table of \citet[ch.~4]{IVProSmall}
has \(A,B,C,D,E\) in the order \(M_3,M_1,M_4,M_2,M_0\).
For a pentad in the six-point construction compare
\citet[\S1.4, p.~3 of the January 2008 text]{HowardMillsonSnowdenVakil2008OuterS6}
and Theorem~\ref{thm:kneser-pentad-incidence-duality}.}

\begin{proof}
Every pair has exactly one color. The maps \(z\mapsto z+1\)
and \(z\mapsto2z\) act on indices by the same formulas. Inversion
acts on indices by \((3\ 1)(4\ 2)\). Indeed it fixes \(M_0\),
takes \(M_3\) to \(M_1\) and \(M_4\) to \(M_2\). These maps generate
the projective group by the preceding division argument since
\(2\) generates the multiplicative group.

Let \(H\) be the stabilizer of the pentad in the symmetric
group on \(E\). The kernel \(K\) of its action on colors acts
freely on the six points. Fixing one point fixes its partner
in each color, hence all points. The \(K\)-orbits form an
\(H\)-invariant partition. Because \(H\) contains the doubly
transitive projective group, a part containing two points must
contain all six. If \(K\ne1\), it is therefore regular of order
six. Conjugation by a point stabilizer would be transitive on its
five nonidentity elements, by evaluating them at that point.
This is impossible since a group of order six contains elements
of orders two and three. Thus \(H\) embeds in \(S_5\). Its
projective subgroup already has order \(120\), proving equality.

For the three generators the signs are \(+,-,+\), and their
determinants \(1,2,-1\) have just those square characters.
Rescaling a matrix multiplies its determinant by a square.
This proves the assertion for every element.
\end{proof}

\paragraph{A test for an icosahedral symmetry.}
\phantomsection\label{io:par-ico-test}
Label the antipodal classes of \S\ref{rf:sec-five-matchings}
by \([O]=\infty,\ [P_i]=[Q_i]=i\). The three edge directions
\([OP_0],[P_2P_3],[P_1Q_4]\) on p.~\pageref{rf:par-trihedra}
give \(M_0\), and shifting the suffix gives \(M_i\).
Thus these colors are exactly the distinguished trihedra of
cote~86, scans~19--26 \citep{GrothCote86}. The action on them
was computed on p.~\pageref{rf:par-ico-even} using the links
and stabilizers, following \citep[Theorems~67.1--67.2,
pp.~344--346]{Hua2026}. Its image is \(A_5\) and its kernel
is antipodism together with the identity. Since the colors
determine a permutation of the six classes uniquely whenever
one exists, a projectivity comes from the icosahedron precisely
when its determinant is a square. For instance \(z\mapsto2z\)
respects the pentad yet sends the face \(\{\infty,0,1\}\)
to the nonface \(\{\infty,0,2\}\) of the antipodal quotient.
The link of \(\infty\) decides this immediately.
\section{When a permutation of the vertices lifts to the arrows}
\label{io:sec-arrows}

A symmetry of the digon can fix both vertices and exchange the
edges. Can one still detect it by following closed paths? For the
ordinary path groupoid one can. If twice round the digon is
declared trivial, the same symmetry acts trivially on every
closed path class. To see the distinction in general, we shall
keep the stabilizer inside a group extension.

The question comes from two diagrams on archive sheet~58,
scan~59 of \citet{GrothCote70}. The first starts with a group
\(G\) of automorphisms of a groupoid \(\mathcal C\), transitive
on its objects, and a choice of object \(e\). The second starts
with transitivity on the arcs of a connected graph. Both
mark the passage to the normalizer quotient on objects.
The transcription puts the centralizer of \(C\) beside
\(\Gamma^0\), while the kernel of conjugation on \(G\) in
the first diagram centralizes \(G\). In the lower sketch
a further kernel is struck out and a hook points toward
automorphisms of the loop group. The sketches on the following
sheet supply no relations on paths. See
\citet[scans 59--60]{IVK70Reading} and
\citet[claims 7074 and 7128]{IVCote70Dossier}.
We give a precise interpretation and test the hook under two
different hypotheses on the arrows.

\subsection{The stabilizer splitting}
\label{io:sec-stabilizer-splitting}

Use strict automorphisms throughout. Put
\[
 \Gamma=N_{\Aut(\mathcal C)}(G),\qquad
 \Gamma^0=C_{\Aut(\mathcal C)}(G),\qquad
 \Gamma^1=\{F\in\Gamma^0:F(e)=e\}.
\]
An \(F\) normalizing \(G\) has \(Fg=\alpha(g)F\) for the
automorphism \(\alpha\) of \(G\) induced by conjugation.
If \(F(e)=ne\), then \(F(ge)=\alpha(g)ne\). Thus the image of
\(e\) determines the object map once \(\alpha\) is fixed. In
particular \(\Gamma^1\) fixes all objects. For the centralizer
the object map is right multiplication as in
\S\ref{io:par-left-frames}.

To go further use the semidirect product groupoid of
\citet[\S2, pp.~10--12, Proposition 2.4]{IVBrownHiggins}
and \citet[\S11.4, pp.~425--427]{IVBrownGroupoids}.
Its group at \(e\) remembers paths from a translate of \(e\)
back to \(e\). Write
\[
 \pi=\Aut_{\mathcal C}(e),\quad H=G_e,\quad
 J=\{g\in G:ge\text{ is connected to }e\}.
\]
Here \(J\) is the stabilizer of the component of \(e\), so
\(H\le J\le G\), and \(J=G\) just when \(\mathcal C\) is
connected. With composition from right to left put
\[
 E=\{(a,g):g\in G,\ a:ge\to e\},\qquad
 (a,g)(b,k)=(a\circ g(b),gk).
\]
The product gives an extension with a distinguished splitting
over \(H\),
\begin{equation}\label{io:eq-extension}
 1\longrightarrow\pi\longrightarrow E
 \xrightarrow{q}J\longrightarrow1,\qquad
 q(a,g)=g,\qquad s(h)=(1_e,h).
\end{equation}
Indeed \(g(b)\) runs from \(gke\) to \(ge\), and the inverse of
\((a,g)\) is \((g^{-1}(a^{-1}),g^{-1})\). The image of \(q\)
is exactly \(J\). We keep \(s(H)\) in \(E\). Killing the
action arrows in forming the orbit groupoid would lose it.

\begin{theorem}[Lifting the object map]\label{io:thm-lift-arrows}
Fix \(\alpha\in\Aut(G)\) and \(n\in G\). Write
\(\lambda(g)=n^{-1}\alpha(g)n\).
There can be a lift \(F\in\Gamma\) inducing \(\alpha\) with
\(F(e)=ne\) only if \(\lambda(H)=H\) and \(\lambda(J)=J\).
Under these conditions the lifts correspond bijectively to
the automorphisms \(\phi\) of \(E\) satisfying
\begin{equation}\label{io:eq-marked-lift}
 q\phi=\lambda q,\qquad
 \phi(s(h))=s(\lambda(h))\quad (h\in H).
\end{equation}
Restriction to the loop group of the object-fixing centralizer
has kernel given by
\begin{equation}\label{io:eq-center-cocycles}
 \ker\bigl(\Gamma^1\to\Aut_H(\pi)\bigr)
 \simeq
 \{z:J\to Z(\pi): z(gk)=z(g)\,{}^gz(k),\ z|_H=1\}.
\end{equation}
Here \(J\) acts on the center by conjugation by any lift in \(E\).
\end{theorem}

\begin{proof}\label{io:thm-lift-arrows:proof}
The functor \(n^{-1}F\) fixes \(e\) and intertwines the action
with \(\lambda\). This gives both necessary stabilizer equalities
and the automorphism
\[
        \phi(a,g)=\bigl(n^{-1}F(a),\lambda(g)\bigr).
\]
The product in \(E\) uses exactly the intertwining identity,
and \(1_e\) goes to \(1_e\).

Conversely the object formula is bijective by the condition on
\(H\). To transport an arrow \(b:xe\to ye\), form
\[
 t_b=(y^{-1}(b),y^{-1}x)\in E,\qquad
 \phi(t_b)=(b',\lambda(y^{-1}x)).
\]
Set \(F(b)=\alpha(y)n(b')\), where the group element
\(\alpha(y)n\) acts on the arrow. Changing \(x,y\) to \(xh,yk\)
with \(h,k\in H\) replaces \(t_b\) by \(s(k)^{-1}t_b s(h)\).
By \eqref{io:eq-marked-lift} the new first coordinate after
applying \(\phi\) is \(\lambda(k)^{-1}(b')\). The new prefactor
is \(\alpha(y)n\lambda(k)\), so the arrow is unchanged. For
\(c:ye\to we\) one has \(t_{c\circ b}=t_c t_b\) with the same
middle representative. This proves functoriality. Translating
both representatives on the left by \(g\) leaves \(t_b\) fixed
and multiplies the prefactor by \(\alpha(g)\).
Each hom-set is identified with a fiber of \(q\), or is empty
on both sides by the condition on \(J\). Thus the functor is
invertible, and the two constructions undo each other. Replacing
\(n\) by \(nh\) replaces \(\phi\) by its postcomposition with
conjugation by \(s(h)^{-1}\).

Finally take \(\alpha=\id\), \(n=1\). The restriction commutes
with \(H\) by the condition on \(s\). If it fixes \(\pi\)
pointwise, then \(\phi(t)t^{-1}\in\pi\) centralizes \(\pi\),
since \(t\) and \(\phi(t)\) give the same conjugation there.
This element depends only on \(q(t)\), as is seen by replacing
\(t\) by \(ta\), \(a\in\pi\). Writing it as \(z(q(t))\),
multiplication and preservation of \(s\) give the two conditions
on \(z\). Conversely \(t\mapsto z(q(t))t\) is then a lift, with
inverse obtained by inverting the values of \(z\).
Composition corresponds to pointwise product.
\end{proof}

In particular the sequence
\[
 1\longrightarrow\Gamma^1\longrightarrow\Gamma^0
 \longrightarrow (N_G(H)/H)^{\mathrm{op}}
\]
has the indicated kernel. Its image consists of precisely the
cosets passing the lift test for \(\alpha=\id\). Even in a
connected groupoid that image can be proper. Notice also why
the target for loop restriction uses \(H\). An element of \(G\)
moving \(e\) carries loops to a different object.

\subsection{Testing a proposed action on loops}
\label{io:sec-lift-equations}

The extension problem without the distinguished splitting is
the one in Wells's automorphism sequence
\citep[pp.~189--191]{IVWellsExtensions}. Use the crossed product
proof of \citet[pp.~300--303, (6)--(7), (9), (11) and Theorem 2]{IVYangExtensions}.
It gives explicit equations in which to impose the splitting.
For the abelian case compare the relative extensions of
\citet[Definition 4.1 and Theorem 4.2, pp.~8, 13]{IVWilkesRelative}.
That classification allows conjugacy of a splitting by the
kernel. Here a specified functor must preserve the actual
splitting as in \eqref{io:eq-marked-lift}.

Choose \(u_g\in E\) above each \(g\in J\), with \(u_h=s(h)\)
on \(H\). Write \(A_g(a)=u_g a u_g^{-1}\) and
\(f(g,k)=u_g u_k u_{gk}^{-1}\in\pi\). For a proposed
\(\beta\in\Aut(\pi)\), the image of \(u_g\) must be of the form
\(b_g u_{\lambda(g)}\), where \(b_g\in\pi\). The full test is
\begin{align}
 \beta A_g\beta^{-1}
   &=\operatorname{Inn}(b_g) A_{\lambda(g)},\qquad b_h=1\quad(h\in H),
       \label{io:eq-lift-one}\\
 b_g A_{\lambda(g)}(b_k) f(\lambda(g),\lambda(k))
   &=\beta(f(g,k)) b_{gk}.\label{io:eq-lift-two}
\end{align}
Indeed the first equation transports conjugation and the second
transports multiplication of the chosen lifts. Together they
make the bijection
\(\Phi(a u_g)=\beta(a)b_g u_{\lambda(g)}\) a homomorphism
preserving \(s\). This proves sufficiency as well as necessity.

One can separate the two obstructions in practice. Solve
\eqref{io:eq-lift-one} first. Divide the left side of
\eqref{io:eq-lift-two} by the right side, multiplying by its
inverse on the right, and call the result \(d(g,k)\).
Both products induce the same conjugation of \(\pi\), by
\eqref{io:eq-lift-one} and \(A_gA_k=\operatorname{Inn}(f(g,k))A_{gk}\).
Thus \(d(g,k)\) is central, and
\(\Phi(t)\Phi(v)=d(g,k)\Phi(tv)\) for any \(t,v\) over \(g,k\).
Associativity gives
\[
 d(g,k)d(gk,l)={}^{\lambda(g)}d(k,l)\,d(g,kl).
\]
The remaining freedom is \(b_g\mapsto c_g b_g\) with
\(c_g\in Z(\pi)\), \(c_h=1\) for \(h\in H\).
It multiplies \(d(g,k)\) by
\(c_g\,{}^{\lambda(g)}c_k\,c_{gk}^{-1}\).
We must make \(d\) identically one with this restriction.
If we succeed, all the solutions differ by the kernel in
\eqref{io:eq-center-cocycles}, acting by composition.
The test is independent of the chosen \(u_g\), since it is
equivalent to \eqref{io:eq-marked-lift}.

For strict functors the kernel really consists of cocycles.
For instance a \(G\)-equivariant natural isomorphism from the
identity to a member of this kernel is determined by its
component \(a\in Z(\pi)^H\) at \(e\). Naturality at
\(b:ge\to e\) says \(F(b)=a b\,g(a)^{-1}\). Thus the associated
cocycle is \(z(g)=a\,{}^g(a^{-1})\). Conversely these components
at \(xe\), given by \(x(a)\), are well defined and natural by
the same equation. Passing to isomorphism classes would identify
these cocycles with the identity.

\begin{example}[A rotation that does not lift]\label{io:ex-no-rotation}
Use the connected groupoid with objects \(\Z/3\) and arrows
\((x,t,y):x\to y\) labeled by \(t\in\F_2\), with composition by
addition. In the description of \citet[\S3.1, Proposition 3.1,
pp.~7--9 of the revised text]{IVAlpWensley}, changing the paths
from a base vertex amounts in this example to
\[
 T_b(x,t,y)=(x,t+b_x+b_y,y).
\]
Vectors differing by a constant give the same action, so take
the unique vector of even sum in each class. These four vectors
form \(H\). Adjoin the rotation \(R:x\mapsto x+1\) preserving
labels. The group \(G=H\rtimes\langle R\rangle\) acts faithfully,
with stabilizer \(H\) at \(e=0\). Every rotation commutes with
the action on objects. Yet a commuting functor over \(R\)
would give a bijection of each two-element hom-set, necessarily
a translation in the labels. Commutation with \(T_b\) would force
\[
 b_x+b_y=b_{Rx}+b_{Ry}\quad\text{for all }b,x,y.
\]
For \(b=(1,1,0)\), \(x=0\), \(y=1\), the two sides are 0 and 1.

Here even the ordinary extension poses no obstacle. Write
\(g=T_{b_g}R^i\), with \(b_{gk}=b_g+R^i b_k\), where
\((R^i b)_x=b_{x-i}\). An isomorphism \(E\simeq\F_2\times G\)
is
\[
 (a,g)\longmapsto
     \bigl(\operatorname{label}(a)+(b_g)_{ge},g\bigr).
\]
In the product over \(gk\) the extra terms from \(g\) acting
on an arrow are \((b_g)_{gke}+(b_g)_{ge}\). The former cancels
against the same term in \((b_{gk})_{gke}\), proving the formula.
Now \(s(h)=((b_h)_e,h)\). Conjugation of the second factor by
\(R^{-1}\) lifts \(\lambda\) but moves this splitting. Any
adjustment would be a homomorphism \(G\to\F_2\). It vanishes on
\(R\) and is constant on the three nonzero elements of \(H\),
so it vanishes there too. This is precisely where the condition
on \(c|_H\) matters.
\end{example}

\subsection{Free paths and paths with a period}
\label{io:sec-free-paths}

To apply the lower diagram, take arcs with a fixed-point-free
reversal, and let \(G\) act transitively on them, preserving
sources and reversal. Assume every vertex is a source.
Write \(H_1\le H_0\) for the stabilizers of one arc and its
source. Then
\[
  G/H_1\longrightarrow G/H_0,\qquad
  gH_1\longmapsto gH_0,\qquad
  \overline{gH_1}=g\sigma H_1
\]
with \(\sigma\in N_G(H_1)\), \(\sigma^2\in H_1\) and
\(\sigma\notin H_1\). These conditions follow by applying
\S\ref{io:par-left-frames} to reversal. The target is
\(g\sigma H_0\). Loops are excluded exactly when
\(\sigma\notin H_0\). Walking from \(H_0\) allows precisely
changes of representative by \(H_0\) and steps by \(\sigma\).
Thus connectedness is equivalent to
\(\langle H_0,\sigma\rangle=G\).
In \eqref{ive:one-arc} the ordered endpoints suffice. Here
\([H_0\cap\sigma H_0\sigma^{-1}:H_1]\) counts arcs with those
same endpoints, by taking the fiber over the chosen pair.

\begin{proposition}[Detection by loops for free paths]
\label{io:prop-free-detection}
For a connected graph as above let \(\mathcal C\) consist of
edge paths between its vertices, modulo cancellation of an arc
against its reverse. Then a \(G\)-equivariant automorphism fixing
the vertices is determined by its restriction to the loops at
one vertex. No preservation of the generating arcs is assumed.
\end{proposition}

\begin{proof}\label{io:prop-free-detection:proof}
We may use the image of \(G\) on the graph. The loop group
is free on the edges outside a spanning tree
\citep[\S8.2, especially 8.2.3, pp.~329--330]{IVBrownGroupoids}.
Indeed, close each such edge by the tree paths to the base
vertex. Recording the successive nontree edges with direction
is inverse to this construction on reduced words.
In rank zero the kernel in \eqref{io:eq-center-cocycles} is
trivial. The same holds in rank at least two, since only powers
of a free generator commute with that generator, by reduction
of words, and two distinct generators have no common nontrivial
power.

In rank one the extra edge and the tree path joining its ends
give the unique circuit, allowing a loop or a digon. Transitivity
forces every edge to lie on that circuit. Thus the group acting
faithfully on the graph is finite. The outgoing arcs at the base
vertex can be interchanged by its stabilizer, so some \(h\in H_0\)
inverts the loop generator. On the subgroup preserving the
orientation a cocycle as in \eqref{io:eq-center-cocycles} is
a homomorphism from a finite group to \(\Z\) and therefore
zero. It vanishes on \(h\) as well, hence on the entire group.
\end{proof}

\begin{proposition}[How a path relation changes the answer]
\label{io:prop-path-period}
Take an \(n\)-gon, \(n\ge2\), with its full dihedral action,
and impose the relation that \(m\) turns are trivial, \(m\ge2\).
The kernel of restriction to loops at a vertex now has order
\(\gcd(n,m)\). The image consists of multipliers in
\((\Z/m)^\times\) congruent to \(1\) modulo \(\gcd(n,m)\).
\end{proposition}

\begin{proof}\label{io:prop-path-period:proof}
Choose an orientation and write the vertices modulo \(n\).
An arrow out of \(x\) has a signed length \(\ell\) modulo \(nm\)
and ends at \(x+\ell\). Indeed cancellation leaves steps of one
sign, the period is \(nm\), and composition adds lengths.
Rotation carries a positive step to the next positive step.
An equivariant functor fixing all objects must therefore multiply
lengths by one constant \(r=1+na\), \(a\in\Z/m\). Each such
rule commutes also with reflection, which negates length.
The loops have lengths \(nk\), so their multiplier is
\(r\bmod m\). This is a unit just when \(r\) is invertible
modulo \(nm\), since \(r\) is already prime to \(n\).
The congruence \(na\equiv r-1\bmod m\) has exactly
\(\gcd(n,m)\) solutions when solvable, with precisely the
stated criterion. Distinct \(a\)'s give different images of
the positive step.
\end{proof}

For the digon with \(m=2\), the two units \(1,3\bmod 4\) both
fix every loop. The second interchanges the edges. This is
the simplest instance in which keeping the generating arcs
distinct still leaves an undetected symmetry.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small]
 \foreach \x/\titletext in {0/{Free paths},6/{Two turns trivial}}{
  \begin{scope}[xshift=\x cm]
   \node at (0,1.43) {\titletext};
   \draw[->,thick] (-1.32,0) .. controls (-.94,1.17) and (.94,1.17) .. (1.32,0)
     node[pos=.5,above] {\(+1\)};
   \draw[->,thick] (-1.32,0) .. controls (-.94,-1.17) and (.94,-1.17) .. (1.32,0)
     node[pos=.5,below] {\(-1\)};
   \fill (-1.32,0) circle (1.8pt) node[left] {\(0\)};
   \fill (1.32,0) circle (1.8pt) node[right] {\(1\)};
  \end{scope}
 }
 \node at (0,-1.65) {\(+2\mapsto -2\) in \(2\Z\)};
 \node at (6,-1.65) {\(+2\equiv -2\pmod{4}\)};
\end{tikzpicture}
\caption{Two arrows with the same ends. Exchanging them reverses
the loop that goes out on the upper edge and back on the lower.
The arrows stay distinct on the right, while the loop agrees with
its inverse. Compare Propositions~\ref{io:prop-free-detection}
and~\ref{io:prop-path-period} for the effect of imposing a relation in the setting of
\citet[scan 59]{GrothCote70}.}
\label{io:fig-digon-paths}
\end{figure}

\section{Orientation fibers and bounded meets in rank three}

For this section let \(P=V\sqcup E\sqcup F_2\) be the three proper ranks of a finite incidence poset. Each edge has two distinct endpoints and two distinct incident faces; each incident vertex-face pair has exactly two intervening edges. Every vertex residue and every face contour is a nonempty connected polygon. Distinct faces are allowed to have the same vertex set. Write \(\mathcal F\) for the full triples \((v,e,f)\),
\[
 A^-=\{(v,e):v<e\},\quad A^+=\{(e,f):e<f\},\quad
 C=\{(v,f):v<f\}.
\]
Let \(O_V\to V\) and \(O_F\to F_2\) be the orientation doublets of the respective polygons. Let \(O_E=\mathcal F/\langle s_0s_2\rangle\to E\); its two elements over an edge are the parity classes in the square of its four flags.

\begin{proposition}[Seven orientation-fiber identifications]\label{io:prop-orientation-fibres}
Sending a flag to its indicated incidence data and orientation classes gives bijections
\[
\begin{aligned}
 \mathcal F&\simeq O_V\times_V A^-
 \simeq A^+\times_{F_2}O_F
 \simeq A^-\times_E A^+,\\
 \mathcal F&\simeq A^-\times_E O_E
 \simeq O_E\times_E A^+
 \simeq O_V\times_V C
 \simeq C\times_{F_2}O_F .
\end{aligned}
\]
These statements include digonal vertex or face residues.
\end{proposition}
\sourcecredit{Grothendieck writes these doublets and flag identifications in cote~87, scans~34--36 \citep{GrothCote87}. Retaining a doublet, including when its two successor permutations agree, is necessary for their full scope.}
\begin{proof}\label{io:prop-orientation-fibres:proof}
In a polygon, an orientation and either a vertex or an edge determine its unique flag, by Theorem~\ref{io:thm-contour-orientations}. Apply this inverse inside the vertex residue for the first and sixth maps, and inside the face contour for the second and seventh. The third map sends \((v,e,f)\) to \(((v,e),(e,f))\); the converse simply concatenates the two pairs. At a fixed edge the two endpoint choices and the two face choices form a four-element square. A parity class and an endpoint, or a parity class and a face, select one corner uniquely. These are the inverses for the fourth and fifth maps. Each inverse uses actual edge objects and so also works for digons.
\end{proof}

\begin{lemma}[The upper-bound set formula]\label{io:lem-meet-join}
In any poset, for a subset \(A\) and its set \(U(A)\) of upper bounds, \(\sup A\) exists exactly when \(\inf U(A)\) exists, and then they are equal. The empty-set cases use the usual greatest- and least-element conventions. Consequently existence of meets for all nonempty bounded-below subsets is equivalent to existence of joins for all nonempty bounded-above subsets. In a finite poset it is enough to check bounded pairs.
\end{lemma}
\begin{proof}\label{io:lem-meet-join:proof}
If \(s=\sup A\), it is the least member of \(U(A)\), hence its infimum. Conversely every \(a\in A\) is a lower bound of \(U(A)\). If \(m=\inf U(A)\), then \(a\le m\) for every \(a\), so \(m\in U(A)\) and is its least member. The same reasoning remains valid when a set is empty. For the bounded assertion take nonempty \(A\) bounded above; then \(U(A)\) is nonempty and bounded below by any \(a\in A\), so its meet supplies the join. Reverse the order for the converse. In a finite bounded-below subset successive pairwise meets are always defined, because an original lower bound remains a lower bound at every step; induction proves the meet of the whole subset. The dual argument gives joins.
\end{proof}

\begin{theorem}[The complete rank-three meet criterion]\label{io:thm-meet-criterion}
Under this section's rank-three hypotheses, every nonempty bounded-below subset has a meet exactly when the following three clauses hold:
\begin{enumerate}
\item Two distinct edges have at most one common endpoint.
\item A face containing both endpoints of an edge contains that edge.
\item Two distinct faces with at least two common vertices have exactly two common vertices, and an edge with those endpoints is incident to both faces.
\end{enumerate}
These clauses are also equivalent to existence of joins for all nonempty bounded-above subsets. They imply that an edge is the join of its endpoints and the meet of its two faces; a face is the join of its vertices and of its edges; a vertex is the meet of its incident edges and of its incident faces. Every vertex and face residue then has at least three edges.
\end{theorem}
\sourcecredit{The three incidence cases and their compression are in Grothendieck's cote~87, scans~36--37 \citep{GrothCote87}. The third full case is given here; Example~\ref{io:ex-torus} verifies why its shorter four-clause summary does not suffice.}
\begin{proof}\label{io:thm-meet-criterion:proof}
We check all pairs having a common lower bound. A pair containing a vertex has that vertex as its meet. The common lower bounds of two distinct edges are their common endpoints, so their meet exists precisely when there is at most one such endpoint. An edge and a face containing it have the edge as meet. For a nonincident edge-face pair, their lower bounds are the common vertices; the meet fails precisely when both endpoints of the edge lie in the face. These are the first two clauses.

For two distinct faces the common lower bounds consist of their common vertices and their common edges. One common vertex gives that vertex as meet. With at least two common vertices, the only possible meet is an edge: its two endpoints must be all the common vertices, and the edge must belong to both faces. The first clause makes that edge unique. This is precisely the third clause. Lemma~\ref{io:lem-meet-join} now proves all the existence assertions and their converse.

An edge is the least upper bound of its endpoints by the first two clauses, and the meet of its incident faces by the third. A digonal face would have two edges with the same endpoints. A digonal vertex residue would have two edges with the same two incident faces, contradicting their already proved meet description. Thus all these polygons have at least three edges. Distinct edges of a face have that face as their least upper bound when all edges of the face are considered: any smaller upper bound would itself be one edge and could not contain the others. Consequently the face is the join of its edges, and hence of their endpoints. Dually a vertex is the meet of its incident edges, since two of them have that vertex as their unique common endpoint. To check the last asserted meet explicitly, let \(m\) be the meet of all faces incident to a vertex \(v\); it exists because \(v\) is a common lower bound. For each edge through \(v\), its two faces occur in this family, so \(m\) is below their meet, which is that edge. Thus \(m\) is below the meet of all these edges, namely \(v\). The opposite inequality follows from the definition of \(m\), proving \(m=v\).
\end{proof}

\begin{corollary}[Vertex sets and face sets]\label{io:cor-vertex-embedding}
Under the meet criterion, \(x\mapsto V(x)=\{v:v\le x\}\) is an injective order-preserving and order-reflecting map into subsets of \(V\). For a nonempty bounded-below family its meet corresponds to intersection of vertex sets. Dually \(x\mapsto\{f:x\le f\}\) is injective and reverses order, and joins correspond to intersections of those face sets.
\end{corollary}
\begin{proof}\label{io:cor-vertex-embedding:proof}
Every \(x\) is the join of its vertices, including the one-element vertex case. Thus \(V(x)\subseteq V(y)\) implies \(x\le y\), and equality implies equality of elements. A vertex lies below a meet exactly when it lies below every member of the family, proving the intersection formula. Every element is also the meet of its incident faces, by the theorem and its edge and vertex clauses; the same argument with the order reversed proves the dual statements.
\end{proof}

\begin{example}[The four-clause torus control]\label{io:ex-torus}
The square tiling modulo
\[
 \Lambda=\langle(4,0),(2,2)\rangle\subset\Z^2
\]
has eight vertices, sixteen edges, eight faces and sixty-four flags. An edge is determined by its endpoints and by its incident faces; a face containing both endpoints contains the edge; the two faces of an edge have no further common vertex. Nevertheless two faces have two opposite common corners and no common edge, so their meet does not exist.

\leavevmode\phantomsection\label{io:ex-torus:proof}\emph{Verification.}
The quotient of vertex positions is explicitly
\[
 (x,y)\longmapsto(x-y\bmod4,\ y\bmod2).
\]
It has eight elements and kernel \(\Lambda\). Horizontal and vertical edges give sixteen edge objects; unit squares give eight faces. Their vertex and face residues are four-cycles, so there are sixty-four full flags. The four neighbor differences have images \((1,0),(-1,0),(-1,1),(1,1)\), all distinct. This proves uniqueness of an edge from its endpoints; the same argument on the dual translated square grid proves uniqueness from its incident faces. Diagonal differences have images \((0,1)\) and \((2,1)\), outside that neighbor list, so any edge with both endpoints in a square is one of its four sides. The square at \((0,0)\) has vertex images
\(\{(0,0),(1,0),(0,1),(3,1)\}\). Its positive horizontal neighbor intersects it in \(\{(1,0),(0,1)\}\), and its positive vertical neighbor intersects it in \(\{(3,1),(0,1)\}\); translation covers every edge and proves the fourth clause.

The square at \((1,1)\) has images
\(\{(0,1),(1,1),(0,0),(3,0)\}\). Its intersection with the first square is exactly \(\{(0,0),(0,1)\}\), representing \([(0,0)]=[(2,2)]\) and \([(1,1)]\). Their difference is diagonal and they have no connecting edge. They are two incomparable maximal lower bounds of the two faces.
\end{example}
\sourcecredit{ The proof above gives its actual quotient map and all four checked clauses.}

\begin{example}[Diamonds and a disconnected flag graph]\label{io:ex-two-triangles}
Take two disjoint triangle boundary vertex-edge posets, with six vertices and six edges in total, and adjoin one common bottom of rank \(-1\) and one common top of rank \(2\). No filled triangle is added. This is a lattice, every rank-two interval has two interior elements, and the proper full-flag graph has two disjoint six-cycles.

\emph{Verification.}\label{io:ex-two-triangles:proof}
Distinct vertices in one triangle join to their connecting edge; vertices in different triangles join to the top. Distinct edges in one triangle meet in their common vertex; edges in different triangles meet in the bottom. A nonincident vertex-edge pair has meet the bottom and join the top. Together with comparable pairs these are all cases and give a lattice. Every edge has two endpoints, and every vertex has two incident edges, proving the diamond clauses at both possible rank-two intervals. Each triangle has six incident vertex-edge pairs, with its alternating flag cycle. Changes cannot move from one triangle to the other, giving exactly the two stated components.
\end{example}

\section{Convex classes, closed faces, and interval polytopes}

The incidence arguments also apply to convex polytopes, but their face objects must be specified. We give the maps between the open convex classes and the closed faces, including both endpoints of the bounded face lattice. This establishes the rank and interval conventions directly.

\begin{proposition}[The open-segment equivalence]\label{io:prop-convex-classes}
For a nonempty convex subset \(C\) of a finite-dimensional real affine space, put \(x\sim y\) when \(x=y\), or when both points lie in one open line segment contained in \(C\). For \(x\in C\), put
\[
 F_x=\{y\in C:\text{there is }\varepsilon>0\text{ with }x+\varepsilon(x-y)\in C\}.
\]
A convex subset \(F\subseteq C\) is a face when an interior point of a segment in \(C\) belongs to \(F\) only if both endpoints belong to \(F\). Then \(F_x\) is the smallest face containing \(x\), and \(x\in\operatorname{relint}F_x\). The relation \(\sim\) is an equivalence relation with
\[
 [x]_{\sim}=\operatorname{relint}F_x.
\]
Thus every class is convex and open in its affine hull. The requirement that every open segment meeting a subset be contained in that subset does not by itself characterize one class.
\end{proposition}
\sourcecredit{Grothendieck uses open convex faces in cote~87, scans~28--30 \citep{GrothCote87}. Rockafellar proves the relative-interior partition in Theorem~18.2 and states this exact segment-equivalence relation immediately after its proof, p.~164 \citep{Rockafellar1970}. The explicit minimal-face formula is Proposition~4.1, p.~905, of Weis, who attributes it to Alfsen; Theorem~4.5, p.~907, gives its relative algebraic interior, which agrees here with relative interior \citep{Weis2025}. The elementary interval control below tests the separate one-sided formulation.}
\begin{proof}\label{io:prop-convex-classes:proof}
Reflexivity and symmetry are immediate. Suppose \(x\sim y\) and \(y\sim z\), with the coincident cases removed. Choose \(\alpha,\beta>0\) such that
\[
 A=x+\alpha(x-y)\in C,\qquad B=y+\beta(y-z)\in C.
\]
The convex combination with weight \((1+\beta)/(1+\alpha+\beta)\) on \(A\) is
\[
 x+\frac{\alpha\beta}{1+\alpha+\beta}(x-z)\in C.
\]
Interchanging the roles in the two comparisons gives a point beyond \(z\) away from \(x\). The segment between these two points contains both \(x\) and \(z\) in its relative interior, proving transitivity. Every point between two equivalent points lies in the same extended open segment and so in their class, proving convexity.

The defining condition for \(F_x\) is equivalent to \(x=ty+(1-t)z\) with \(z\in C\) and \(0<t<1\). For two such representations one can replace their coefficients by one common smaller positive \(t\): the new other endpoint is a convex combination of the old endpoint and \(y\). Taking convex combinations of the two resulting equations proves convexity of \(F_x\). If \(y\in F_x\) is an interior point of a segment from \(u\) to \(v\), substitute its positive convex combination of \(u,v\) into the equation for \(x\). The resulting coefficient of each of \(u,v\) lies strictly between zero and one; the remaining terms form a point of \(C\). Hence \(u,v\in F_x\), proving the face property. Every face containing \(x\) contains each \(y\in F_x\) by the defining segment. Thus \(F_x\) is the smallest such face.

Choose \(y_1,\ldots,y_k\in F_x\) such that the vectors \(y_i-x\) form a basis of the direction space of \(\operatorname{aff}F_x\). The extensions \(z_i=x+\varepsilon_i(x-y_i)\in C\) also belong to \(F_x\): the point \(x\in F_x\) lies in the open segment from \(y_i\) to \(z_i\), and \(F_x\) is a face. The convex hull of these points on both rays of each basis direction contains a relative neighborhood of \(x\). The zero-dimensional case is the singleton \(\{x\}\). Therefore \(x\in\operatorname{relint}F_x\).

If \(y\in\operatorname{relint}F_x\), minimality gives \(F_y\subseteq F_x\). A short extension from \(y\) away from \(x\) remains in \(F_x\), so \(x\in F_y\), and minimality gives the reverse inclusion. Conversely, points in one open segment satisfy \(y\in F_x\) and \(x\in F_y\), hence \(F_x=F_y\). If these minimal faces agree, both points lie in their relative interior; extending their connecting segment slightly beyond each endpoint proves \(x\sim y\). These statements establish \([x]_{\sim}=\operatorname{relint}F_x\). Since that relative interior contains a neighborhood of \(x\) in \(\operatorname{aff}F_x\), it has the same affine hull, proving the asserted relative openness.

Finally \(C=[0,1]\), taken as its own subset, satisfies the stated one-sided requirement, but its classes are \(\{0\},(0,1),\{1\}\). The class map distinguishes them explicitly.
\end{proof}

For the rest of this section let \(P\) be a nonempty compact polyhedron, described by finitely many closed affine halfspaces in its affine hull. A \emph{nonempty closed face} is the maximum set of an affine functional, with the constant function allowed, so \(P\) is a face. Adjoin \(\varnothing\) with dimension \(-1\) to obtain the full bounded face lattice.

\begin{theorem}[Open and closed face maps]\label{io:thm-convex-faces}
The classes of Proposition~\ref{io:prop-convex-classes} in \(P\) are exactly the relative interiors of its nonempty closed faces. Closure and relative interior are inverse bijections. For a class \(O\),
\[
 \overline O=P\cap\operatorname{aff}(O),\qquad
 O=\operatorname{relint}(\overline O).
\]
Give the classes the order of inclusion of closures; this identifies their poset with the poset of nonempty closed faces. Closed faces are exactly the nonempty closed convex subsets that are unions of classes. There are finitely many faces. Intersections are faces, with the empty face allowed, and the faces of a closed face are exactly the faces of \(P\) contained in it.
\end{theorem}
\begin{proof}\label{io:thm-convex-faces:proof}
Work in \(\operatorname{aff}(P)=\R^d\), and write
\[
 P=\{x:a_j(x)\le b_j, 1\le j\le m\},\qquad
 I(x)=\{j:a_j(x)=b_j\}.
\]
Here the \(a_j\) are linear. If an inequality is an equality at an interior point of a segment in \(P\), it is an equality along that entire segment. Hence equivalent points have equal active sets \(I(x)\). Conversely equal active sets allow short extensions of the line beyond both points: every inactive inequality stays strict for sufficiently short extensions, and there are only finitely many inequalities. Thus equality of active sets is exactly the equivalence relation.

Put \(F_x=\{y\in P:a_j(y)=b_j\text{ for all }j\in I(x)\}\). All other inequalities are strict near \(x\) in the affine space cut out by these equations. That affine space is therefore \(\operatorname{aff}(F_x)\), and \(x\) lies in its relative interior. The points with active set \(I(x)\) are exactly \(\operatorname{relint}(F_x)\). For each \(y\in F_x\), the points \((1-t)x+ty\), \(0\le t<1\), keep all inactive inequalities strict and approach \(y\). This proves the closure formula and density.

Adding the active functionals exposes \(F_x\), with the empty sum exposing \(P\). Conversely, let \(F\) maximize an affine functional and choose \(x\in\operatorname{relint}F\). Such a point exists: the barycenter of a simplex on an affine basis of points of any finite-dimensional convex set has a relative neighborhood in that set. For \(y\in F_x\), extend the segment from \(y\) through \(x\) inside \(F_x\). Maximality at \(x\) forces maximality at \(y\), so \(F_x\subseteq F\). For \(y\in F\), extend through \(x\) within \(F\); the active constraints at \(x\) force their equalities at \(y\), giving the reverse inclusion.

There are at most \(2^m\) possible active-equation intersections. A nonempty intersection of exposed faces is exposed by adding their maximizing functionals, so every intersection belongs to the full bounded face lattice. In a fixed face, restrict the original inequalities to its affine hull. The same active-equation description shows that its faces are exactly the ambient faces contained in it.

Finally let \(K\) be a nonempty closed convex union of classes and take \(x\in\operatorname{relint}K\). Saturation and closedness give \(F_x\subseteq K\). Extending from any \(y\in K\) through \(x\) inside \(K\) forces all constraints active at \(x\) to be equalities at \(y\), so \(K\subseteq F_x\). Thus \(K\) is a face. Faces plainly have the stated properties by their active constraints.
\end{proof}

\begin{proposition}[Vertices, facets, and the empty endpoint]\label{io:prop-convex-endpoints}
Every positive-dimensional face has a face of codimension one. A vertex has no nonempty lower face, and has \(\varnothing\) immediately below it in the bounded convention. The polyhedron \(P\) is the convex hull of its finitely many vertices.
\end{proposition}
\begin{proof}\label{io:prop-convex-endpoints:proof}
In the affine hull of a positive-dimensional face remove redundant inequalities from its description. Boundedness leaves an essential inequality. There is a point satisfying every other inequality but violating this one. Join it to an interior point of the face. At the first crossing of the essential supporting hyperplane, all other inequalities remain strict. The face there has dimension exactly one less. A point has no nonempty proper face, proving the zero-dimensional assertion.

Every point lies in the relative interior of its smallest face by Theorem~\ref{io:thm-convex-faces}. In positive dimension choose a line through that point in the affine hull of the face. Its intersection with the compact face is a segment whose endpoints lie in proper faces: otherwise one could extend farther. Express the point as a convex combination of the endpoints and induct on face dimension. This terminates at vertices. There are only finitely many faces, so the resulting vertex set is finite and its convex hull is exactly \(P\).
\end{proof}

\begin{theorem}[Polar duality with endpoints]\label{io:thm-polar}
Translate an interior point of \(P\) to the origin and identify its affine hull with \(\R^d\). The polar
\[
 P^\circ=\{y:\langle x,y\rangle\le1\text{ for all }x\in P\}
\]
is a compact full-dimensional polyhedron. For a nonempty proper face define
\[
 F^*=\{y\in P^\circ:\langle x,y\rangle=1\text{ for all }x\in F\}.
\]
Together with \(\varnothing^*=P^\circ\) and \(P^*=\varnothing\), this is an inclusion-reversing bijection of the full bounded face lattices. The same construction in \(P^\circ\) is its inverse, and
\[
 \dim F^*=d-1-\dim F
\]
holds also at the two endpoints.
\end{theorem}
\begin{proof}\label{io:thm-polar:proof}
By Proposition~\ref{io:prop-convex-endpoints}, the polar is given by the finitely many inequalities corresponding to vertices of \(P\). A ball of radius \(\epsilon\) in \(P\) bounds \(P^\circ\) inside the ball of radius \(1/\epsilon\); a ball of radius \(M\) containing \(P\) puts the ball of radius \(1/M\) in \(P^\circ\). The zero-dimensional case is the one-point vector space, where both endpoint assertions follow directly.

To prove \(P^{\circ\circ}=P\), take \(q\notin P\) and a nearest point \(z\in P\). Differentiating squared distance on segments from \(z\) to \(x\in P\) gives
\[
 \langle q-z,x\rangle\le\langle q-z,z\rangle.
\]
The right side is positive because \(0\) is interior and \(q-z\ne0\). Normalize this functional to have maximum one on \(P\). Its value on \(q\) is greater than one, so \(q\notin P^{\circ\circ}\). The reverse inclusion follows from the definition.

For a nonempty proper face \(F\), an exposing functional has positive maximum; normalize it to one. It is a point of \(F^*\). The average \(x\) of all vertices of \(F\) has positive coefficients on each. Since all their values on \(P^\circ\) are at most one, equality \(\langle x,y\rangle=1\) is equivalent to equality on every vertex of \(F\). Thus \(F^*\) is an exposed face of \(P^\circ\). Every \(z\in P\setminus F\) has value strictly less than one on the chosen exposing functional, which belongs to \(F^*\), so \(z\notin F^{**}\). This proves \(F^{**}=F\), and hence the inverse and the inclusion reversal.

If \(f=\dim F\), the affine span of \(F\) misses the origin, and its linear span has dimension \(f+1\). The equations defining \(F^*\) cut out an affine space of dimension \(d-f-1\). At the chosen exposing functional all inequalities at vertices outside \(F\) are strict. They remain strict in a relative neighborhood in that affine space, proving that \(F^*\) has exactly the asserted dimension. The endpoint dimensions give the same formula.
\end{proof}

\begin{theorem}[A face interval as a quotient-cone section]\label{io:thm-convex-interval}
For faces \(F\subsetneq G\), the interval \([F,G]\) in the full bounded face lattice is isomorphic to the full bounded face lattice of a polytope of dimension \(\dim G-\dim F-1\). For nonempty \(F\), choose \(x\in\operatorname{relint}F\), let
\[
 L=\operatorname{lin}(F-x),\quad C=\R_{\ge0}(G-x),\quad
 \pi:\operatorname{lin}(G-x)\longrightarrow\operatorname{lin}(G-x)/L.
\]
There is a linear functional \(\ell\) strictly positive on \(\pi(C)\setminus\{0\}\), and the required polytope is \(Q=\pi(C)\cap\{\ell=1\}\). Its exact interval map is
\[
 H\longmapsto\pi\bigl(\R_{\ge0}(H-x)\bigr)\cap\{\ell=1\}.
\]
It takes \(F\) to \(\varnothing\) and \(G\) to \(Q\). For \(F=\varnothing\), use \(Q=G\) and the identity face map. In particular every rank-difference-two interval has exactly two interior faces.
\end{theorem}
\begin{proof}\label{io:thm-convex-interval:proof}
Write the inequalities of \(G\) in its own affine hull, and let \(I\) be those active at \(x\). After translating by \(x\),
\[
 C=\{v:a_i(v)\le0\text{ for }i\in I\}.
\]
One inclusion follows by scaling points of \(G-x\). Conversely for such a \(v\), a sufficiently small positive multiple satisfies all inactive inequalities too, so \(x+tv\in G\). The common kernel of the active functionals is \(L\), by the affine-hull computation in Theorem~\ref{io:thm-convex-faces}. Consequently \(C\cap(-C)=L\), and \(\pi(C)\) is the closed pointed cone given by the descended inequalities. Set \(\ell=-\sum_{i\in I}a_i\) on the quotient. It is nonnegative on the cone, and equality forces all active values to vanish, hence the quotient vector to be zero.

The level-one section is bounded: otherwise normalize an unbounded sequence by its norm and take a unit limit in the closed cone; that limit would have \(\ell=0\), a contradiction. Thus it is a compact polyhedron. The cone spans the whole quotient and has interior there, so its section has dimension \(\dim G-\dim F-1\).

An exposing functional for a face \(H\) between \(F\) and \(G\), after subtracting its value at \(x\), is nonpositive on \(C\), vanishes on \(L\), and has zero cone exactly \(\R_{\ge0}(H-x)\). This proves that the displayed map gives a face of \(Q\). Conversely let a nonempty face of \(Q\) maximize \(\psi\), with maximum \(m\). The homogeneous functional \(\psi-m\ell\) is nonpositive on \(\pi(C)\) and vanishes precisely on the cone over that face. Pull it back and take its zero set on \(G-x\); translating gives a face \(H\) of \(G\) containing \(F\). Its cone is exactly that zero cone, since \(t(y-x)\) lies in the zero set for \(t>0\) exactly when \(y\in H\). These constructions are inverse and preserve inclusion. The zero cone corresponds to \(F\) and the empty section; the whole cone corresponds to \(G\). The empty lower endpoint is the identity case stated in the theorem. A rank difference of two gives a one-dimensional section, a closed segment with two vertices, proving the last assertion.
\end{proof}

\section{Lower spheres, links, and the topological correction}

Write \(\Delta(P)\) for the order complex of a finite poset: vertices are its elements and simplices are its nonempty chains. The empty complex has dimension \(-1\) and is denoted by \(S^{-1}\). A combinatorial manifold in this section has no boundary unless an interior face is explicitly specified.

\begin{theorem}[Ranks and the PL interval conclusion]\label{io:thm-lower-spheres}
Let \(P\) be finite and suppose every \(\Delta(P_{<y})\) is a PL sphere. Then
\[
 r(y)=1+\dim\Delta(P_{<y})
\]
is the intrinsic rank: every maximal chain ending at \(y\) has \(r(y)+1\) elements, and every cover raises the rank by one. For \(x<y\),
\[
 \Delta((x,y))\text{ is a PL sphere of dimension }r(y)-r(x)-2.
\]
The intrinsic-rank and cover assertions also hold when the lower complexes are finite triangulations of topological spheres.
\end{theorem}
\sourcecredit{Grothendieck's lower-sphere formulation and interval assertions are on cote~87, scans~38--39 \citep{GrothCote87}. The PL link argument gives the stated interval theorem. Bj\"orner discusses the interval and regular-CW conditions with their precise hypotheses in \citep[\S2, Definition~2.1 and Proposition~2.6]{Bjorner1984}.}
\begin{proof}\label{io:thm-lower-spheres:proof}
A PL sphere is pure. A maximal chain ending at \(y\) is obtained by adjoining \(y\) to a maximal simplex of \(\Delta(P_{<y})\), so its cardinality is \(r(y)+1\). If \(x\lessdot y\), any maximal chain ending at \(x\), followed by \(y\), is maximal ending at \(y\); this proves the cover increment. For arbitrary \(x<y\), choose such a maximal chain ending at \(x\) and regard it as a simplex \(C\) in \(\Delta(P_{<y})\). Its dimension is \(r(x)\). Maximality leaves no vertex insertable below or between its entries. Vertices insertable after its last entry and before \(y\) are exactly \((x,y)\). The identity on those vertices therefore identifies
\[
 \operatorname{lk}_{\Delta(P_{<y})}(C)=\Delta((x,y)).
\]
The PL invariance of vertex links, followed inductively by \(\operatorname{lk}(a,\operatorname{lk}(B,K))=\operatorname{lk}(A,K)\) for \(A=B\cup\{a\}\), proves that a simplex link in a PL sphere is a PL sphere; see \citep[Lemma~2.19, p.~21, and Exercises~2.21(1), p.~22, and~2.24(4), p.~24]{RourkeSanderson1972}. Its dimension is \((r(y)-1)-r(x)-1\), proving the formula. A finite triangulation of a topological sphere is also pure: the relative interior of a maximal simplex is an open subset of the realization, so invariance of dimension forces its dimension to be the manifold dimension \citep[Theorem~2.26 and proof, p.~126]{Hatcher2002}. The rank and cover argument then applies unchanged. The interval conclusion in the theorem uses the displayed PL link fact.
\end{proof}

\begin{proposition}[The face-poset link dimensions]\label{io:prop-link-dimensions}
Let \(K\) be a finite combinatorial \(d\)-manifold without boundary, and \(P\) its poset of nonempty faces. For a face \(\tau\) of dimension \(\delta\),
\[
 \Delta(P_{<\tau})\simeq_{\rm PL} S^{\delta-1},\qquad
 \Delta(P_{>\tau})\simeq_{\rm PL} S^{d-\delta-1}.
\]
For \(\tau\subsetneq\sigma\), the open interval has order complex a PL sphere of dimension \(\dim\sigma-\dim\tau-2\). The upper-link formula also holds for an interior face of a combinatorial manifold with boundary.
\end{proposition}
\begin{proof}\label{io:prop-link-dimensions:proof}
The lower poset is the nonempty proper face poset of the simplex \(\tau\), so its order complex is the barycentric subdivision of \(\partial\tau\). The explicit maps
\[
 P_{>\tau}\longrightarrow\mathcal F(\operatorname{lk}_K\tau),
 \quad\sigma\longmapsto\sigma\setminus\tau,
 \qquad \eta\longmapsto\eta\cup\tau
\]
are inverse order isomorphisms, where \(\mathcal F\) denotes nonempty faces. Their order-complex map, followed by the barycentric homeomorphism, identifies the upper complex with the link of \(\tau\). That link is a PL sphere of dimension \(d-\delta-1\) under the stated manifold hypotheses. In the interval \((\tau,\sigma)\), the same difference map gives the nonempty proper faces of the simplex on \(\sigma\setminus\tau\); its boundary dimension is \(\dim\sigma-\dim\tau-2\). Boundary faces in a manifold with boundary have ball links, which is why they are not included in the upper-sphere assertion.
\end{proof}

\subsection{A topological interval finding with explicit maps}

The next construction tests the unrestricted topological interval assertion and the lower-interval conclusion separately. It also separates both from the literal index error in the upper-link formula. Its topological input is Cannon's double-suspension theorem \citep[Theorem~1.5, p.~833; \S7, pp.~844--847]{Cannon1978}. Let \(H\) be a finite triangulation of the Poincar\'e homology three-sphere. Its fundamental group is the binary icosahedral group of order \(120\), as recalled in \citep[Supplement~10, pp.~854--857]{Cannon1978}.

\begin{theorem}[Topological lower spheres do not force spherical intervals]\label{io:thm-topological-control}
Let \(C\) be the boundary of a triangle, on vertices disjoint from those of \(H\), and put \(K=H*C\). Let \(P\) consist of the nonempty faces of \(K\), ordered by inclusion, and one new greatest element \(t\). No empty-face least element is adjoined. Then every strict principal lower order complex of \(P\) is a topological sphere. For any edge \(e\) of \(C\), however,
\[
 |\Delta((e,t))|\cong |\Delta(\mathcal F(H))|\cong |H|,
\]
In particular this interval has fundamental group of order \(120\) and is not a sphere.

Let \(Q\) instead adjoin two incomparable maxima \(t_+,t_-\) to \(\mathcal F(K)\). Then \(|\Delta(Q)|\cong S^6\), while both intervals \((e,t_\pm)\) have the same nonspherical order complex. Finally \(Z=\mathcal F(K)^{\rm op}\) has \(|\Delta(Z)|\cong S^5\), and its strict lower order complex at \(e\) is homeomorphic to \(H\).
\end{theorem}
\begin{proof}\label{io:thm-topological-control:proof}
First identify the geometric realization of a simplicial join with the topological join. A point of \(|H*C|\) has barycentric coordinates \(a_v\) on vertices of \(H\) and \(b_w\) on vertices of \(C\), with their sums adding to one. Put \(s=\sum_w b_w\). For \(0<s<1\), send it to
\[
 \left[\sum_v\frac{a_v}{1-s}v,
        \sum_w\frac{b_w}{s}w, s\right]\in |H|*|C|.
\]
At \(s=0\) or \(1\), the irrelevant coordinate is discarded by the join equivalence. The inverse multiplies the first barycentric coordinates by \(1-s\) and the second by \(s\). These continuous inverse maps identify \(|K|\) with \(|H|*S^1\), hence with the double suspension \(\Sigma^2|H|\). Cannon's theorem gives \(|K|\cong S^5\).

For a genuine nonempty face \(\sigma\) of \(K\), the elements strictly below it are its nonempty proper faces. Their order complex is the barycentric subdivision of its boundary, a sphere of dimension \(\dim\sigma-1\). The elements below \(t\) form \(\mathcal F(K)\), whose order complex is the barycentric subdivision of \(K\), thus a topological \(S^5\). This proves every required principal lower assertion; in particular the intrinsic ranks are \(r(\sigma)=\dim\sigma\) and \(r(t)=6\).

An edge \(e\) is a maximal face in \(C\). A face of \(K\) strictly containing \(e\) must therefore have the unique form \(A\cup e\) with \(A\) a nonempty face of \(H\). The maps
\[
 \Phi:(e,t)\longrightarrow\mathcal F(H),\quad
 \Phi(\sigma)=\sigma\setminus e,
 \qquad \Psi(A)=A\cup e
\]
are inverse order isomorphisms. Their order-complex maps, followed by the barycentric realization homeomorphism, give the asserted homeomorphism with \(|H|\). Its fundamental group has order \(120\). A three-sphere has trivial fundamental group, so this interval is not a sphere of its required dimension \(6-1-2=3\).

A chain in \(Q\) contains at most one of its two maxima. Consequently
\[
 \Delta(Q)=\Delta(\mathcal F(K))*\{t_+,t_-\},
\]
with the second factor the zero-sphere. Its realization is \(\Sigma S^5\cong S^6\). Each interval \((e,t_\pm)\) has exactly the preceding maps \(\Phi,\Psi\). This verifies the interval defect even when the whole order complex is a topological sphere.

Finally, we reverse each chain to obtain a simplicial isomorphism \(R_Z:\Delta(Z)\to\Delta(\mathcal F(K))\); its inverse reverses the chain again, and both geometric maps keep every vertex label and barycentric coefficient. Thus the ambient realization is \(S^5\). An element \(\sigma\) below \(e\) in \(Z\) is a face of \(K\) strictly containing \(e\). Since \(e\) is maximal in \(C\), we write it uniquely as \(\sigma=A\cup e\) with \(A\in\mathcal F(H)\). We obtain inverse order isomorphisms \(\Phi_Z:Z_{<e}\to\mathcal F(H)^{\mathrm{op}}\), \(\Phi_Z(\sigma)=\sigma\setminus e\), and \(\Psi_Z(A)=A\cup e\): indeed \(\sigma\leq_Z\tau\) is equivalent to \(\sigma\supseteq\tau\), hence to \(\sigma\setminus e\supseteq\tau\setminus e\), which is the order in \(\mathcal F(H)^{\mathrm{op}}\). We next reverse chains by \(R_H:\Delta(\mathcal F(H)^{\mathrm{op}})\to\Delta(\mathcal F(H))\), again with inverse given by reversing each chain. If \(B_H:|\Delta(\mathcal F(H))|\to|H|\) is the barycentric homeomorphism of Theorem~\ref{io:thm-realization}, then \(B_H\circ|R_H|\circ|\Delta\Phi_Z|\) identifies the strict lower realization with \(|H|\). Its inverse is \(|\Delta\Psi_Z|\circ|R_H|^{-1}\circ B_H^{-1}\), where \(B_H^{-1}\) is the sorted-coordinate inverse printed in that theorem. The difference and union maps cancel, chain reversal cancels itself, and the barycentric maps cancel, proving both inverse relations. No empty face has entered any of these posets; adjoining one would instead cone every lower complex containing it and would change the hypothesis being tested.
\end{proof}

\begin{example}[The triangular-circle index control]\label{io:ex-link-index}
Let \(Y\) be the nonempty face poset of a triangle boundary. Then \(|\Delta(Y)|\cong S^1\). Above a vertex there are exactly its two incident edges, incomparable to each other, so the upper order complex is \(S^0\). With \(d=1\) and \(\delta=0\), the formula \(d-\delta-2\) gives \(-1\), while Proposition~\ref{io:prop-link-dimensions} gives the correct dimension \(d-\delta-1=0\). This directly verifies the index correction separately from the higher-dimensional topological interval controls.
\end{example}

\section{Coxeter chambers and their full incidence flags}

Let \((W,S)\) be a Coxeter system with \(r=|S|<\infty\), \(r\ge1\), and \(W_T=\langle T\rangle\). A nonempty face of the Coxeter complex is a coset \(wW_T\), \(T\subsetneq S\), ordered by reverse inclusion and of dimension \(r-|T|-1\). The following source input fixes the precise parabolic maps: reduced-word support satisfies
\[
 W_T=\{w:S(w)\subseteq T\},\qquad W_T\cap W_U=W_{T\cap U}.
\]
Moreover \(wW_T\subseteq w'W_U\) exactly when \(w\in w'W_U\) and \(T\subseteq U\). These are Davis's Corollary~4.1.2 and Theorem~4.1.6, pp.~44--45 \citep{Davis2008}. Their support criterion also proves uniqueness of the type \(T\) of a face.

\begin{theorem}[All full Coxeter flags]\label{io:thm-coxeter-flags}
Full incidence flags are uniquely parametrized by
\[
 W\times\operatorname{Ord}(S),
\]
where \(\operatorname{Ord}(S)\) is the set of orderings \((s_1,\ldots,s_r)\). The rank-\(i\) face of the pair is
\[
 wW_{S\setminus\{s_1,\ldots,s_{i+1}\}}.
\]
For \(0\le i<r-1\), changing rank \(i\) exchanges \(s_{i+1}\) and \(s_{i+2}\). Changing rank \(r-1\) sends \(w\) to \(ws_r\), with the ordering fixed. Thus a finite \(W\) has \(|W|r!\) full incidence flags.
\end{theorem}
\sourcecredit{Grothendieck's construction with an ordering of the generating labels is in cote~88 \citep{GrothCote88}. The explicit coset map explains how those full incidence flags relate to the individual Coxeter chambers.}
\begin{proof}\label{io:thm-coxeter-flags:proof}
The largest-dimensional face is the singleton coset \(wW_\varnothing=\{w\}\); it determines \(w\). Every other face in the flag contains \(w\), hence is uniquely \(wW_T\). The types form a maximal chain of proper subsets of \(S\), successively omitting one new label. This is exactly an ordering of \(S\), and gives the displayed mutually inverse parametrizations.

For an internal rank, the two neighboring types differ by two labels. There are exactly two possible intervening types, obtained by choosing their order; this is the stated exchange of consecutive positions. At the last rank, the preceding face is \(wW_{\{s_r\}}=\{w,ws_r\}\). The two possible chambers are therefore \(w\) and \(ws_r\). Every earlier type still contains \(s_r\), so these earlier cosets are unchanged by the substitution. This proves the last change and the flag count, including the rank-one case.
\end{proof}

\begin{example}[Type \(A_2\)]\label{io:ex-coxeter-a2}
Take \(W=S_3\), \(s=(12)\), \(t=(23)\). There are six chambers and twelve full incidence flags, the pairs \((w,(s,t))\) and \((w,(t,s))\). The first change exchanges the two orders; the second multiplies \(w\) on the right by the final displayed generator. Their product has order six: its square multiplies \(w\) by \(st\) or \(ts\), of order three, while each odd step exchanges the ordering. Its two orbits have six flags each, and either individual change interchanges them. Indeed the group generated by the changes has no fixed flag for a nonidentity element: an even word is a power of the product, and an odd-length word changes the parity \(\operatorname{sgn}(w)\epsilon\), where \(\epsilon=1\) for \((s,t)\) and \(\epsilon=-1\) for \((t,s)\). Thus the two-color flag graph is a twelve-cycle, and the six chamber objects each have their two full flags.
\end{example}

\begin{proposition}[A torsor and its labeled generating tuple]\label{io:prop-generating-torsor}
Let \(R\) be a nonempty left \(W\)-torsor and \(\phi:R\times I\to W\) a conjugation-equivariant map whose labeled values generate \(W\). The fibers of
\(r\mapsto(\phi(r,i))_{i\in I}\) are \(Z(W)\)-torsors. An automorphism of the datum fixing \(I\) is a pair \((A,h)\), where \(A\in\Aut(W)\), \(h\) is an \(A\)-equivariant torsor bijection, and \(\phi(h(r),i)=A(\phi(r,i))\). All such automorphisms are precisely
\[
 w\longmapsto(\operatorname{Ad}_w,\ r\mapsto wr),
\]
and this map is a group isomorphism from \(W\).
\end{proposition}
\begin{proof}\label{io:prop-generating-torsor:proof}
For \(r'=wr\), equality of the labeled tuples means that \(w\) centralizes each labeled generator. It therefore means exactly \(w\in Z(W)\). The torsor action is free, proving the fiber assertion. Now choose \(r_0\) and write \(h(r_0)=wr_0\). Compatibility gives
\[
 A(\phi(r_0,i))=w\phi(r_0,i)w^{-1}
\]
for every \(i\). Generation implies \(A=\operatorname{Ad}_w\). Then \(h(gr_0)=wgr_0\), so \(h\) is left multiplication by \(w\). Conversely every displayed pair satisfies both identities, by conjugation equivariance. Composition matches multiplication in \(W\), and freeness on \(R\) makes the map injective even on central elements.
\end{proof}

\begin{proposition}[The exceptional adjacent order]\label{io:prop-exceptional-order}
Retain a nonempty \(W\)-torsor \(R\) and conjugation-equivariant \(\phi\), and let \(I\) be finite of size \(\ell\ge2\). Suppose every \(\phi(r,i)\) is an involution. On \(R\times\operatorname{Ord}(I)\), let \(s_0,\ldots,s_{\ell-2}\) exchange consecutive positions, and let
\[
 s_{\ell-1}(r,(i_1,\ldots,i_\ell))
   =(\phi(r,i_\ell)r,(i_1,\ldots,i_\ell)).
\]
These are involutions with distant commutations. Ordinary adjacent products \(s_is_{i+1}\), \(i\le\ell-3\), have order three, while
\[
 \operatorname{ord}(s_{\ell-2}s_{\ell-1})
   =2\operatorname{lcm}_{i\ne j}
          \operatorname{ord}(\phi(r,i)\phi(r,j)).
\]
The value is independent of \(r\), and infinite order is permitted. No Coxeter presentation is required for this calculation.
\end{proposition}
\sourcecredit{Grothendieck calculates this order in cote~88, scans~7--9. The proposition and Lemmas~53.1--53.4 are proved in \citep[\S53, pp.~266--267]{Hua2026}. The convention there assigns order zero to an infinite-order element. The bijection to our order values sends zero to \(\infty\) and fixes the positive integers. It carries a least common multiple containing a zero term to the infinite value, so the two displayed order formulas agree.}
\begin{proof}\label{io:prop-exceptional-order:proof}
Fix \(r_0\), put \(a_i=\phi(r_0,i)\), and write \(r=gr_0\). Equivariance turns the last change into \(g\mapsto ga_{i_\ell}\). It squares to the identity. Distant ordinary changes affect disjoint positions, and any change at distance at least two from the last leaves its final label fixed. These facts prove the involutions and distant commutations. Two ordinary adjacent swaps have the usual three-cycle on three distinct positions, so their order is three.

Put \(T=s_{\ell-2}s_{\ell-1}\), with the rightmost map applied first. On a tuple ending in \((i,j)\), its first application gives \((ga_j,\ldots,j,i)\), and its second gives \((ga_ja_i,\ldots,i,j)\). Hence \(T^{2k}\) fixes this point exactly when \((a_ja_i)^k=1\); an odd power cannot fix it because the last two distinct labels remain exchanged. The orbit length is therefore \(2\operatorname{ord}(a_ja_i)\). Every ordered pair of distinct labels occurs, and taking the least common multiple proves the formula. Replacing \(r_0\) conjugates every \(a_i\) simultaneously, so does not change these orders.
\end{proof}

The exact maps in this chapter recover the incidence objects, their flag residues and their face intervals at the stated hypotheses. The counterexamples identify the fibers or links at which the shorter assertions fail, while the reconstruction theorems retain the additional data needed for the inverse maps.
\section{Pencil arrangements and their line polygons}
\label{arr:sec-pencil-counts}

A line polygon is the subdivision of an individual projective line or
pseudoline by its arrangement vertices. We take finitely many distinct
one-sided embedded circles in the real projective plane, each pair
crossing at its unique common point. Unless otherwise stated they
are not all concurrent. Several circles may pass through a vertex. If a member
has two vertices, their complement in that circle consists of two
open arcs, so its line polygon is a bigon. More explicitly, choose a
parametrization \(\gamma:\mathbb R/\mathbb Z\to L\) and parameters
\(t_0<t_1<t_0+1\) of its two vertices. The two edges are the images of
\([t_0,t_1]\) and \([t_1,t_0+1]\), with their endpoints identified
as prescribed by \(\gamma\).

\sourcecredit{Cote~80, scan~23, folio~22, lists the pencil and
two-pencil families \(I_N,I_{pq},II_{pq}\). The two parenthetical
notes distinguish a nonunique bigonal line in \(I_N\) from a unique
one in \(I_{pq}\). The margin beside \(I_N\) gives \(N+1\)
vertices. We check the count by keeping track of the center
\citep[scan~23, folio~22]{GrothCote80}.}

\begin{proposition}[Vertices and bigonal line polygons]
\label{arr:prop-pencil-counts}
Let \(\mathcal A\) be an arrangement as above.
\begin{enumerate}
\item Suppose that its members are \(N-1\geq3\) pseudolines
\(A_i\) through a point \(P\), and one pseudoline \(C\) avoiding
\(P\). Put \(x_i=A_i\cap C\). Then its vertex set is the
disjoint union
\[
 V(\mathcal A)=\{P\}\sqcup\{x_i:1\leq i\leq N-1\}.
\]
It has \(N\) vertices and exactly \(N-1\) bigonal line polygons,
namely the \(A_i\).
\item Suppose that its members are a joining pseudoline \(C\),
\(p\geq2\) other pseudolines \(A_i\) through \(P\in C\), and
\(q\geq2\) other pseudolines \(B_j\) through \(Q\in C\), where
\(P\ne Q\). All \(p+q+1\) members are distinct. Put
\(x_{ij}=A_i\cap B_j\). The arrangement and the arrangement obtained
by deleting \(C\) have the same vertex set
\[
 V=\{P,Q\}\sqcup\{x_{ij}:1\leq i\leq p,\ 1\leq j\leq q\},
 \qquad |V|=pq+2.
\]
The joining pseudoline is the unique bigonal line polygon of the full
arrangement. The deletion has no bigonal line polygon.
\end{enumerate}
In the second assertion, the complete incidences are
\[
 \begin{aligned}
 V\cap A_i&=\{P\}\sqcup\{x_{ij}:1\leq j\leq q\},\\
 V\cap B_j&=\{Q\}\sqcup\{x_{ij}:1\leq i\leq p\},\\
 V\cap C&=\{P,Q\}.
 \end{aligned}
\]
The vertex bijection from \(\{P_*,Q_*\}\sqcup
(\{1,\ldots,p\}\times\{1,\ldots,q\})\) sends the two center
labels to \(P,Q\) and sends \((i,j)\) to \(x_{ij}\). Together
with the identity correspondence on the displayed line labels, it
identifies exactly the indicated incidence relations.
\end{proposition}

\begin{proof}
\label{arr:proof-pencil-counts}
In the first family, distinct pencil members meet only at \(P\).
Their intersections with \(C\) are different from \(P\), and two
of those intersections cannot coincide: that would give two pencil
members a second common point. Every pair of arrangement members is
either a pair of pencil members or a pencil member and \(C\).
This proves the displayed vertex set and exhausts its incidences.
Each \(A_i\) has the two vertices \(P,x_i\), while \(C\) has
the \(N-1\geq3\) distinct vertices \(x_i\). The incidence bijection
has vertex map \(*\mapsto P\), \(i\mapsto x_i\), and line map
\(i\mapsto A_i\), \(c\mapsto C\); the inverse reads those unique
labels. This gives both counts.

In the second family, the one-intersection rule gives
\(A_i\cap C=\{P\}\) and \(B_j\cap C=\{Q\}\).
Consequently \(A_i\) avoids \(Q\) and \(B_j\) avoids \(P\).
Every \(x_{ij}\) lies outside \(C\). Equality
\(x_{ij}=x_{i'j'}\) with \(i\ne i'\) would give two
\(A\)-members an intersection away from \(P\); hence \(i=i'\).
The same argument in the other pencil gives \(j=j'\).
The mixed intersections are therefore pairwise distinct.

Because \(p,q\geq2\), both centers are already vertices before
adjoining \(C\). Intersections of pairs of members are exactly the
two centers and the mixed points. Adjoining \(C\) contributes only
the centers, so it leaves the vertex set unchanged. The same pair
classification proves all three incidence formulas. Their inverse
vertex map sends each center to its center label and a mixed point to
its uniquely determined pair \((i,j)\), so incidence is preserved
in both directions. The numbers of vertices on the three sorts of
members are \(q+1,p+1,2\), respectively. Only the last equals two.
The circle subdivision described before the proposition supplies
the asserted line polygons.
\end{proof}

For ordinary real projective lines, the joining member is the usual
line \(PQ\). Indeed, representatives of the distinct points
\(P,Q\) are independent vectors, and their two-dimensional span
is the unique vector plane containing both. A different projective
line through \(P\) therefore avoids \(Q\). For pseudolines, the
proposition specifies the joining member as part of the one-intersection
arrangement, which proves this avoidance directly.

The formulas are realized for every stated parameter by straight lines.
For the first family take \(P=[1:0:0]\),
\(A_i:Y=iZ\) for \(1\leq i\leq N-1\), and \(C:X=0\).
Then \(x_i=[0:i:1]\). For the second take
\[
 P=[1:0:0],\quad Q=[0:1:0],\quad C:Z=0,
 \quad A_i:Y=iZ,\quad B_j:X=jZ.
\]
The mixed-vertex bijection is explicitly
\((i,j)\mapsto[j:i:1]\), whose inverse reads the second and first
affine coordinates. Direct substitution gives all the incidence
formulas of Proposition~\ref{arr:prop-pencil-counts}.

Thus in \(I_N\) the center and the \(N-1\) points of the
secant give \(N\) vertices. The extra unit in the margin
cannot count a further intersection. The distinction between
the two kinds of bigonal arrangements in the text is exact.

\section{Realized signs and the closure of a stratum}
\label{arr:sec-realized-signs}

Let \(V\) be a nonzero finite-dimensional real vector space, and let
\((\ell_i)_{i\in I}\) be a finite family of nonzero real linear forms.
Write \(S=(V\setminus\{0\})/\mathbb R_{>0}\) for the space of
positive rays. Thus we read \(V^*\) on scan~17 as the punctured
space, as required by the description there of the inverse
image of a cell. Choosing \(\ell_i\) labels the two open
half-spaces of its kernel. Replacing it by \(-\ell_i\)
exchanges these labels. A positive scalar does not change a sign, so the map
\[
 \sigma:S\longrightarrow E=\{0,+,-\}^{I},\qquad
 [x]\longmapsto\bigl(\operatorname{sign}\ell_i(x)\bigr)_{i\in I}
\]
is well defined. Put \(\Sigma=\sigma(S)\), and give \(E\) the
product order determined by \(0<+\) and \(0<-\), with \(+,-\)
incomparable. Thus \(\beta\leq\alpha\) means that each coordinate
of \(\beta\) is either zero or the corresponding coordinate of
\(\alpha\). For \(\alpha\in\Sigma\), write
\(S_\alpha=\sigma^{-1}(\alpha)\).

These are the sign map, the realized set, and the product order of
cote~80, scans~17--18, folios~16--17. The last paragraph of
scan~19, folio~18, asserts that \(\Sigma\) is an open
subset of \(E\) in the upper-set topology. The following proposition
gives an exact test for that assertion and retains the stratum-closure
formula stated on scan~18
\citep[scans~17--19, folios~16--18]{GrothCote80}.

\begin{proposition}[The local linear test for all sign extensions]
\label{arr:prop-sign-upper-set}
For each nonzero \(x\in V\), put
\(I(x)=\{i\in I:\ell_i(x)=0\}\). The realized set \(\Sigma\)
is an upper set in \(E\) exactly when the indexed family
\((\ell_i)_{i\in I(x)}\) is linearly independent for every
nonzero \(x\in V\).

For every realized sign vector \(\alpha\), the following formula
holds without a linear independence requirement:
\[
 \overline{S_\alpha}^{\,S}
   =\coprod_{\substack{\beta\in\Sigma\\\beta\leq\alpha}}S_\beta.
\]
Thus the order induced from \(E\) gives precisely the closure
incidences among the realized strata.
\end{proposition}

\begin{proof}
\label{arr:proof-sign-upper-set}
The active forms at \(x\) describe exactly the coordinates whose
signs can change under a small perturbation of \(x\). Their linear
relations give the complete obstruction to prescribing all those signs.

First suppose that these active forms are independent for every
nonzero \(x\). Fix \(\alpha=\sigma([x])\) and \(\beta\geq\alpha\).
The linear map
\[
 L_x:V\longrightarrow\mathbb R^{I(x)},\qquad
 v\longmapsto(\ell_i(v))_{i\in I(x)}
\]
is onto. Indeed, a proper image would admit a nonzero linear functional
vanishing on it, which would give a nonzero linear relation among
the active forms. Interpret the signs \(+,-,0\) of \(\beta\)
as the real numbers \(1,-1,0\), and choose \(v\) with
\(\ell_i(v)=\beta_i\) for \(i\in I(x)\). For sufficiently small
\(\varepsilon>0\), the vector \(x+\varepsilon v\) is nonzero,
and each originally nonzero coordinate \(\ell_i(x)\) keeps its
sign. The active coordinates have exactly the signs \(\beta_i\).
It follows that \(\sigma([x+\varepsilon v])=\beta\), proving
upward closure.

Conversely, suppose that a nonzero \(x\) has an active relation
\[
 \sum_{i\in I(x)}c_i\ell_i=0,
 \qquad(c_i)\ne0.
\]
Extend \(\alpha=\sigma([x])\) to \(\beta\geq\alpha\) by
putting \(\beta_i=\operatorname{sign}(c_i)\) at the active
indices, where a zero coefficient gives a zero sign, and retaining
the other coordinates. A representative \(y\) with signs
\(\beta\) would satisfy
\[
 \sum_{i\in I(x)}c_i\ell_i(y)>0:
\]
every nonzero summand is positive and at least one exists. This
contradicts the relation. Hence \(\beta\) is absent and
\(\Sigma\) is not upward closed. This proves both directions.

For the closure formula, one may identify positive rays with a unit
sphere using the explicit mutually inverse maps
\[
 [x]\longmapsto x/\|x\|,\qquad u\longmapsto[u].
\]
The first is well defined under positive rescaling and continuous by
the quotient topology; the second is the restriction of the quotient
map. The two displayed composites are the identity. On the unit sphere,
limits preserve an equality \(\ell_i=0\), and a strictly positive
or negative value can only acquire a zero value or keep its sign.
Every point of \(\overline{S_\alpha}\) consequently has a realized
sign vector \(\beta\leq\alpha\).

For the reverse inclusion, choose representatives \(y\ne0\) of a
point of \(S_\beta\), where \(\beta\leq\alpha\), and
\(x\ne0\) of a point of \(S_\alpha\). At a coordinate where
\(\beta_i\ne0\), the two values have the same sign; at a coordinate
where \(\beta_i=0\), the value on \(y+\varepsilon x\) is
\(\varepsilon\ell_i(x)\). Thus \(y+\varepsilon x\) has signs
\(\alpha\) for all sufficiently small positive \(\varepsilon\),
and it is nonzero. Its positive ray converges to \([y]\).
Every indicated stratum is therefore contained in the closure, as
required. The union is disjoint because different sign vectors have
disjoint fibers.
\end{proof}

\begin{example}[Three planes through a line and a fourth transverse plane]
\label{arr:ex-sign-extension-failure}
Take \(V=\mathbb R^3\), with coordinates \((x,y,z)\), and
\[
 \ell_1=x,\qquad \ell_2=y,\qquad \ell_3=x+y.
\]
The three distinct kernel planes share the \(z\)-axis. The nonzero
vector \((0,0,1)\) realizes \(\alpha=(0,0,0)\). The vector of
signs \(\beta=(+,+,-)\) satisfies \(\beta>\alpha\), but no
representative has those signs, since \(x>0\) and \(y>0\) give
\(x+y>0\). This disproves unrestricted upward closure. The active relation is
\(\ell_1+\ell_2-\ell_3=0\), which is precisely the obstruction
constructed in Proposition~\ref{arr:prop-sign-upper-set}.

It matters that the margin of scan~17 assumes
\(\bigcap_i\ker\ell_i=0\) from that point on. Call this
the \emph{essential} case. The three planes above do
not satisfy the assumption. Add the fourth plane
\(\ell_4=0\), with \(\ell_4(x,y,z)=z\). The common intersection is now the
origin, yet
\[
            (0,0,0,+)<(+,+,-,+)
\]
still has only its left member realized. The same
relation among the first three forms rules out the
right member. Thus the objection applies with the full
hypotheses of the manuscript.
\end{example}

\subsection{Which bounds exist in the realized order?}
\label{arr:sec-sign-bounds}

A denial of the existence of certain infima is crossed
out on scan~19. The surviving text asserts the existence
of bounds by appealing to upward closure. One can
dispense with this appeal. The operation needed is
composition of covectors \citep[(CV2), pp.~8--9]{rpRGZ7}.

\begin{proposition}\label{arr:prop-bounds}
In the essential case the strata on the sphere are
connected open cells. The closure of a union of strata
is indexed by the downward closure in \(\Sigma\) of
the original index set. Every nonempty family in
\(\Sigma\) bounded above in \(\Sigma\) has a least
upper bound there. Every nonempty family bounded below
in \(\Sigma\) has a greatest lower bound there.
\end{proposition}

\begin{proof}
For \(\alpha\in\Sigma\) take the closed cone specified
by the zero equations of \(\alpha\) and its weak sign
inequalities. The functional
\(h=\sum_{\alpha_i\ne0}\alpha_i\ell_i\), with signs
interpreted as \(1,-1\), is positive on this cone off
the origin. Otherwise every form would vanish there.
Its minimum on the part of the cone on the unit sphere
is therefore positive. Consequently \(h=1\) cuts out
a bounded convex polytope. Normalizing by \(h\) identifies
the ray stratum with its relative interior, since a
point satisfying all the strict inequalities exists.
This is an open ball in its dimension, as is seen by rescaling each radius from a relative
interior point to have length one. The distance to the
boundary varies continuously with direction, by the finite
set of linear inequalities. In dimension zero the stratum
is a single point.
For a union use Proposition~\ref{arr:prop-sign-upper-set}
and the finiteness of the set of signs.

If \(X,Y\) agree wherever both are nonzero, fill the
zeros of \(X\) with the entries of \(Y\). The result is
realized by \(x+\varepsilon y\) for representatives
\(x,y\) and sufficiently small \(\varepsilon>0\).
It is the least upper bound in the whole product.
Any family with a common upper bound agrees on overlaps,
so repeated filling proves the first assertion about
bounds. For the second, form the set of \emph{all}
common lower bounds in \(\Sigma\). It is nonempty
by hypothesis and bounded above by each member of the
original family. Its least upper bound is therefore
itself a common lower bound, necessarily the greatest.
\end{proof}

The greatest lower bound need not be the one computed
in the full product. In the four-plane example take
\[
 X=(+,-,+,+),\qquad Y=(-,+,+,+).
\]
They come from \((2,-1,1)\) and \((-1,2,1)\).
The coordinatewise meet \((0,0,+,+)\) would require
\(x=y=0\) and \(x+y>0\). The realized meet is
\((0,0,0,+)\). This distinction also explains why the
intersection upstairs in Theorem~\ref{arr:thm-two-centers}
uses the actual common lower signs. For opposite strata
there is no nonzero common lower or upper sign, so the
boundedness qualifications matter. For the empty family
there would have to be a least or a greatest element
of the whole poset. Neither exists in the essential
case.

\section{Five lines: exact projective parameters and cellular symmetries}
\label{arr:sec-five-lines}

Five real projective lines are in general position when they are
distinct and no three are concurrent. The row for five lines in
cote~80, scan~73, folio~72, discusses projective and
combinatorial standardness and the pentagon's automorphism group.
The word ``pas'' before ``standard proj.'' is crossed or overwritten
in the original image. We retain that diplomatic fact and give the
precise mathematical comparisons, including the maps between them
\citep[scan~73, folio~72]{GrothCote80}.

\begin{proposition}[The projective parameter space of five ordered lines]
\label{arr:prop-five-line-parameters}
The projective equivalence classes of ordered five-line arrangements
in general position are in bijection with
\[
 U=\{(u,v)\in\mathbb R^2:
       uv(u-1)(v-1)(u-v)\ne0\}.
\]
The arrangement corresponding to \((u,v)\) is
\[
 X=0,\qquad Y=0,\qquad Z=0,\qquad X+Y+Z=0,
 \qquad X+uY+vZ=0,
\]
in that order. Forgetting the order identifies the unlabelled
projective classes with the quotient of \(U\) by the action of
the \(120\) permutations of the labels. Every fiber of this
forgetful map has at most \(120\) points. In particular, there
are infinitely many unlabelled projective classes, while \(U\)
itself is an open two-dimensional parameter space.
\end{proposition}

\begin{proof}
\label{arr:proof-five-line-parameters}
Represent the five line equations by nonzero coefficient columns
\(a_1,\ldots,a_5\in\mathbb R^3\), so that the \(i\)-th
line has equation \(a_i^t x=0\). Put
\[
 A=(a_1\ a_2\ a_3),\qquad c=A^{-1}a_4,
 \qquad B=A\operatorname{diag}(c_1,c_2,c_3).
\]
No three concurrent means that every three coefficient columns
are independent. Hence \(A\) is invertible, and each \(c_i\)
is nonzero: a zero coordinate would put \(a_4\) in the span
of the other two columns. The mutually inverse projective maps
\[
 [x]\longmapsto[B^t x],\qquad [x']\longmapsto[B^{-t}x']
\]
change coefficient columns by \(a_i\mapsto B^{-1}a_i\).
The first three become nonzero multiples of the coordinate columns,
and the fourth becomes \((1,1,1)^t\). Write
\(B^{-1}a_5=(w_1,w_2,w_3)^t\). All \(w_i\) are nonzero,
and the fifth coefficient point is
\((1,u,v)^t\), where \(u=w_2/w_1\), \(v=w_3/w_1\).

The determinants for triples involving the fifth column are,
up to nonzero sign, \(1,u,v,u-1,v-1,u-v\). Thus the
general-position condition is exactly \((u,v)\in U\).
Conversely, those determinant calculations show that every point
of \(U\) gives a general-position arrangement.

The construction is independent of the chosen coefficient
representatives. Replacing \(a_i\) by \(r_i a_i\) changes
\(B\) to \(r_4B\), and changes the vector \((w_1,w_2,w_3)\)
by the common nonzero factor \(r_5/r_4\). It therefore leaves
\(u,v\) unchanged. A projective map fixing the first three
coefficient points is represented there by a diagonal matrix.
Fixing \((1,1,1)^t\) makes its three diagonal entries equal,
so it is the identity projective map. It then fixes the fifth
coefficient point exactly when both parameters are unchanged.
This proves uniqueness and both directions of the asserted
bijection.

For a permutation \(\pi\), reorder the coefficient columns by
\(a'_i=a_{\pi^{-1}(i)}\), and apply the same displayed matrix
construction. Its parameter pair defines a map \(R_\pi:U\to U\).
This is an explicit rational map: the formulas use an invertible
three-column matrix, its inverse, and division by the proved nonzero
coordinates. Uniqueness of the parameter pair gives
\(R_\pi R_\rho=R_{\pi\rho}\) and
\(R_{\pi^{-1}}R_\pi=\operatorname{id}\).
Two ordered arrangements give the same unlabelled projective
arrangement precisely when such a reordering makes them projectively
equivalent. The fibers are therefore the orbits of this action and
have at most \(120\) points. The set \(U\) is a nonempty open
subset of \(\mathbb R^2\), for instance containing \((2,3)\).
It is infinite, and a union of finitely many sets of at most
\(120\) points would be finite. There must consequently be
infinitely many unlabelled classes.
\end{proof}

The next proposition specifies the exact combinatorial comparison.
The cell-incidence poset records the vertices, open edges, and open
two-dimensional regions cut out by the lines, ordered by inclusion
in closures. Its automorphisms preserve this incidence relation.

\begin{proposition}[The common cell poset and its pentagonal symmetry]
\label{arr:prop-five-line-cells}
Every general-position arrangement of five real projective lines
has the same cell-incidence poset up to isomorphism. It has ten
vertices, twenty edges, and eleven two-dimensional cells: five
triangles, five quadrilaterals, and one pentagon. Its full incidence
automorphism group is the dihedral group of order ten.

The five dual coefficient points lie on a unique nonsingular real
conic. Label them by \(i\in\mathbb Z/5\mathbb Z\) in their
cyclic order on that conic. For \(d(i)=\epsilon i+k\), with
\(\epsilon\in\{1,-1\}\), the corresponding automorphism sends
the projective sign cell \(\{\alpha,-\alpha\}\) to
\(\{\beta,-\beta\}\), where
\[
 \beta_i=\alpha_{d^{-1}(i)}.
\]
These are all the incidence automorphisms. The homomorphism from
projective transformations preserving the arrangement to these
cellular automorphisms is injective.
\end{proposition}

\begin{proof}
\label{arr:proof-five-line-cells}
We first exhibit the conic, then describe its sign cells by the
cyclic order. This gives the incidence isomorphisms explicitly.

Use the dual coefficient points of the preceding proposition:
\[
 e_1,e_2,e_3,(1,1,1)^t,(1,u,v)^t.
\]
A quadratic form vanishing on the three coordinate points is
\(aXY+bXZ+cYZ\). Vanishing on the other two imposes
\[
 a+b+c=0,\qquad au+bv+cuv=0.
\]
The two rows are independent, since proportionality would give
\(u=v=uv\), contrary to \((u,v)\in U\).
Their one-dimensional solution space is generated by
\[
 a=v(1-u),\qquad b=u(v-1),\qquad c=u-v.
\]
Each coefficient is nonzero, and the determinant of the symmetric
matrix of this quadratic form is \(abc/4\ne0\).
This proves existence, uniqueness up to scalar, and nonsingularity
of the conic. It is a real conic with real points, as its five
displayed points show.

Here is an exact coordinate passage to a circle. The nonsingular
symmetric matrix has an orthonormal eigenbasis and both signs of
eigenvalues, since its quadratic form vanishes at a nonzero vector.
After multiplying the form by \(-1\) if needed and ordering that
basis, its signs are \((+,+,-)\). Multiplying each eigen-coordinate
by the square root of the absolute value of its eigenvalue gives
an invertible real matrix \(D\) with
\[
 q(a)=(Da)_1^2+(Da)_2^2-(Da)_3^2.
\]
The dual coordinate change is \([a]\mapsto[Da]\), and the
primal coordinate change is \([x]\mapsto[D^{-t}x]\).
Their inverses use \(D^{-1}\) and \(D^t\), respectively;
the identity \((Da)^t(D^{-t}x)=a^t x\) proves preservation
of point-line incidence. A nonzero vector on the transformed
conic has nonzero third coordinate. Dividing by that coordinate
therefore represents its projective point uniquely as
\[
 a_i=(\cos\theta_i,\sin\theta_i,1)^t.
\]
Thus the five distinct dual points form a cyclically ordered set
on a circle. To track the signs under this last choice, let \(z_i\)
be the third coordinate of \(Da_i^{\rm old}\). With
\(a_i^{\rm new}=Da_i^{\rm old}/z_i\) and \(x'=D^{-t}x\),
\[
 (a_i^{\rm new})^t x'=(a_i^{\rm old})^t x/z_i.
\]
The new sign is therefore the old sign multiplied by
\(\operatorname{sign}(z_i)\); the same multiplication is its
inverse. All subsequent signs use the displayed representatives
with third coordinate one.

For a primal vector \(x=(r\cos\phi,r\sin\phi,z)^t\), its
five line signs are the signs of
\[
 a_i^t x=r\cos(\theta_i-\phi)+z.
\]
The zero set of this affine function on the circle is empty,
one point of tangency, or the two endpoints of a chord. In the
two-point case its signs on the two open arcs are opposite.
Conversely, any two distinct chosen cut points on the circle
determine a chord and an affine linear functional vanishing on
it, with either choice of positive side. A single chosen cut
point is realized by a supporting tangent; the functions
\(1-\cos(\theta-\theta_i)\) and its negative give its two
sign choices when the point is \(a_i\).

This description proves that the set of sign vectors is determined
entirely by the cyclic order of the five points. Indeed, record
each cut point as a labeled point or as lying in a particular
open gap between consecutive labeled points. A bijection of
the two cyclically ordered five-point sets sends labeled cut
points to their counterparts and sends each open gap to the
corresponding open gap. Choose the new cut points there, and
use the chord or tangent just described. It realizes exactly
the coordinate-permuted sign vector. Reversing the bijection
gives the reverse inclusion of sign sets. Constant signs are
realized by \((0,0,1)^t\) and its negative in every case.

These sign vectors describe actual cells. For a nonzero sign
vector \(\alpha\), put
\(\lambda_\alpha(x)=\sum_{\alpha_i\ne0}\alpha_i a_i^t x\),
reading \(+,-\) as \(1,-1\). On its sign cone this functional
is positive. The maps
\[
 [x]\longmapsto x/\lambda_\alpha(x),\qquad y\longmapsto[y]
\]
identify the positive-ray stratum with the strict linear
inequalities of that sign in the affine hyperplane
\(\lambda_\alpha=1\); their composites are identities.
The closed cone with weak inequalities has no nonzero vector
on which every \(a_i^t x\) vanishes, since the first three
columns are independent. Hence \(\lambda_\alpha\) is positive
on that cone away from zero. Its minimum on the cone's unit-sphere
section is positive, proving that the affine closed section is
bounded. The section is a convex polytope, with relative interior
the indicated stratum. At most two line equations vanish at a
nonzero vector, and those equations are independent. Thus cells
with zero, one, or two zero signs have dimensions two, one, or
zero, respectively.

Passing from positive rays to projective points identifies the
two strata with signs \(\alpha\) and \(-\alpha\).
Each one maps homeomorphically to the projective cell: a nonzero
coordinate of \(\alpha\) selects its unique sign representative,
and the preceding affine section gives the continuous inverse.
Proposition~\ref{arr:prop-sign-upper-set} gives all closure
incidences by the order on realized sign vectors. Consequently
the coordinate permutation just constructed, with its inverse
permutation, is an isomorphism of the projective cell-incidence
posets. This proves their common combinatorial type.

There are \(\binom52=10\) vertices. Every line contains four
of them and is divided into four edges, so there are \(5\cdot4=20\)
edges. The sign vectors with no zero are the two constant vectors
and the vectors with exactly two changes of sign around the circle.
The latter are specified by two of the five gaps and a sign choice,
giving \(2\binom52=20\). After simultaneous sign reversal there
are eleven regions. Five have a one-point positive block up to
sign reversal, and five have a two-point consecutive positive
block up to sign reversal. The remaining region has all signs equal.

A boundary edge is obtained by replacing one nonzero sign by zero.
For a nonconstant sign pattern, that zero must be one of the
endpoints of its two sign blocks: the chord description proves
necessity, and a cut at that labeled point and a cut in the
other transition gap proves existence. There are three such
indices for a singleton block and four for a two-point block.
These give five triangles and five quadrilaterals. For the
constant pattern, the supporting tangent at each labeled
point gives one edge, so its cell is a pentagon. Its vertices
have zeros at consecutive pairs \(\{i,i+1\}\), because a
chord has all other labeled points on one side precisely when
its two labeled endpoints are consecutive. The pentagon's
edge labeled \(i\) therefore joins the vertices
\(\{i-1,i\}\) and \(\{i,i+1\}\).

Every incidence automorphism preserves this unique pentagon.
Its action on the pentagon boundary belongs to its dihedral
group. That restriction is faithful. To see this using only
incidences, suppose the pentagon boundary is fixed. Across its
edge labeled \(i\) lies the triangle whose minority sign is
at \(i\); the two regions follow by choosing the sign at that
edge's zero coordinate. That triangle is fixed, as are the two
endpoints of its pentagon edge, so its third vertex is fixed.
Its third vertex has zero indices \(\{i-1,i+1\}\), by the
chord description. These five pairs are exactly the nonadjacent
pairs, while the pentagon vertices supply all adjacent pairs.
Every arrangement vertex is therefore fixed. Two distinct
projective lines cannot contain the same two points, and each
line's four-vertex circle has at most one edge with any given
endpoint pair. All edges are fixed. The quadrilateral whose
minority block is \(\{i,i+1\}\) is the region across the
triangle's edge with zero at \(i+1\) and minority sign at
\(i\). These quadrilaterals are fixed as well. This exhausts
all cells and proves faithfulness.

Conversely, each cyclic permutation or reversal of the dual
five-point order preserves the chord and tangent description
of signs. The displayed coordinate action therefore realizes
every dihedral permutation on the entire incidence poset,
and its inverse is the action of \(d^{-1}\). Restriction
to the pentagon and this construction are inverse group maps.
The automorphism group is exactly dihedral of order ten.

Finally, a projective transformation preserving the arrangement
permutes its cells and respects all incidences, giving the
stated homomorphism. An element in its kernel fixes the line
cycles and hence all five coefficient points. The first four
are the projective frame used in
Proposition~\ref{arr:prop-five-line-parameters}; the uniqueness
argument there makes that projective transformation the identity.
This proves injectivity and specifies the exact relation between
the projective and cellular actions.
\end{proof}

The projective equivalence relation is therefore the finite-label
quotient of the explicit parameter space \(U\), while forgetting
the parameters and retaining cell incidence gives the single poset
just constructed. Its automorphism group is the pentagon's dihedral
group. These maps give the precise mathematical content of the five-line row; its overwritten word is left as written.

\paragraph{The arrangement comparisons in the literature.}
The first family in Proposition~\ref{arr:prop-pencil-counts} is the
near-pencil of Felsner and Goodman's glossary
\citep[author-preprint p.~14]{FelsnerGoodman2017C7}: its members are
exactly the same \(N-1\) curves through \(P\) and the one remaining
curve.  Their definition of an isomorphism of arrangements uses the
induced cell complexes, and their Figure~5.2.2 records the unique simple
type of five-line arrangements
\citep[pp.~2 and~5]{FelsnerGoodman2017C7}.
The explicit parameter and cell maps above compare these objects:
a projective transformation \([v]\mapsto[Av]\) sends each vertex,
open edge, and region to its image and preserves closure incidence.
The map taking a projective equivalence class to this cell-poset
isomorphism class is therefore well defined.  Proposition~
\ref{arr:prop-five-line-parameters} gives infinitely many classes in
its domain, and Proposition~\ref{arr:prop-five-line-cells} identifies
their common image and the exact incidence automorphisms.  The basic
one-type assertion is thus credited to the recorded human literature.

For the sign calculation, the linear map is
\[
 L:V\longrightarrow\mathbb R^I,\qquad
 x\longmapsto(\ell_i(x))_{i\in I}.
\]
With column vectors for \(x\), row \(i\) of the matrix
of \(L\) consists of the coefficients of \(\ell_i\), so the vectors \(\operatorname{sign}(Lx)\) are exactly
the realizable covectors in Richter-Gebert and Ziegler's convention
\citep[pp.~8--9 of the version with Chapter~7 numbering]{rpRGZ7}.
Their coordinate order is the order \(0<+\), \(0<-\) used here.
Writing \(N=\ker L\), the quotient map \(q:V\to V/N\) gives
\(L=\bar Lq\) with injective \(\bar L\): its inverse on
\(\operatorname{im}L\) sends \(Lx\) to \(x+N\), which is
well defined because equal images differ by an element of \(N\).
The covector set from all \(x\in V\) is
\(\mathcal L=\Sigma\cup\{0\}\).  When \(N=0\), only the zero
vector represents the zero covector, so
\(\Sigma=\mathcal L\setminus\{0\}\); when \(N\ne0\), a nonzero
element of \(N\) also represents it and \(\Sigma=\mathcal L\).
These maps specify how the covector convention relates to positive
rays. In the example of three planes the zero sign occurs on the
common axis. With the fourth plane added it disappears. The
closure and upward-realization assertions used here have their full
proofs in Proposition~\ref{arr:prop-sign-upper-set}.
\subsection{Source corrections}
\subsubsection*{Reading the arrangement leaves}
\label{arr:sf-arrangement-leaves}
Cote~80 moves from markings on scans~3--8 to the
sign order on scans~17--19, small subarrangements on
scans~21, 23, 25, 27 and~29 and reconstruction from the line polygons
on scans~32--55 and~61--71. For the marking counts and
the dual construction with five fixed points see
Sections~\ref{arr:sec-affine} and~\ref{arr:sec-sixth-point}.
The count on the drawing on scan~10 and its relation
to the non-Pappus arrangement require the crossing
data in Section~\ref{arr:sec-nine}.

The ordering lemma on folio~28 is on scan~29
\citep[scan~29]{GrothCote80}. The intervening leaves
(22, 24, 26, 28 and~30) are outside the arrangement argument.

\subsubsection*{Pencil counts and the two uses of a bigonal line}
\label{arr:sf-pencil-counts}
On cote~80, scan~23, folio~22, the parenthesis for \(I_N\)
says \emph{non unique}. The corresponding one for \(I_{pq}\)
says \emph{unique} \citep[scan~23]{GrothCote80}. Indeed
\(N-1\) lines are bigonal in the first family and just the
joining line in the second. It is the marginal vertex count
\(N+1\) beside \(I_N\) that requires correction to \(N\).
For \(I_{pq}\) the count \(pq+2\) stands.
Proposition~\ref{arr:prop-pencil-counts} and its proof on
p.~\pageref{arr:proof-pencil-counts} give the incidence bijections.

The explicit joining-member formulation and the incidence maps are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\begin{correction}[Upward closure of realized sign vectors]
\label{arr:sf-sign-upper-set}
Cote~80 defines the positive-ray sign map and its image on physical
scan~17, folio~16, then the product order and stratum-closure formula
on scan~18, folio~17. The final paragraph of physical
scan~19, folio~18, asserts that its image \(\Sigma\) is open in
the upper-set topology of the full sign product. The margin of scan~17
assumes the total intersection is zero. Use the four
planes \(x=0,y=0,x+y=0,z=0\) in \(\mathbb R^3\).
Their intersection is zero. The positive \(z\)-axis
realizes \((0,0,0,+)\), while \((+,+,-,+)\) is absent. Proposition~\ref{arr:prop-sign-upper-set}
gives the exact local independence criterion and proves the surviving
closure formula. Example~\ref{arr:ex-sign-extension-failure}
distinguishes the general and essential cases. Proposition~\ref{arr:prop-bounds}
recovers the bounded joins and meets asserted on scan~19.

The exact equivalence,
closure proof and verification on the original images are by
GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\end{correction}

\subsubsection*{The parameters of five lines and their common cell poset}
\label{arr:sf-five-lines}
In cote~80, scan~73, folio~72, the five-line row contains
an overwritten or crossed ``pas'' before ``standard proj.'', followed
by the combinatorial assertion and the pentagon's symmetry group.
The original image retains that ambiguous correction. Mathematically,
Proposition~\ref{arr:prop-five-line-parameters} gives an open
two-dimensional parameter space for ordered projective equivalence
classes and the explicit finite quotient on forgetting labels.
Proposition~\ref{arr:prop-five-line-cells} proves that all these
arrangements have the same cell-incidence poset and that its full
automorphism group is dihedral of order ten. The coefficient matrices,
sign-cell maps and group homomorphism prove each comparison directly.

The explicit parameter bijection and the conic and cell-incidence construction are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\section{Five lines with just one triple point}
\label{arr:sec-five-triple}

What has to occur among the lines of a large arrangement?
On cote~80 Grothendieck singles out three small configurations
\citep[scans~21, 23, 25, folios~20, 22, 24]{GrothCote80}.
Two are easily recognized by counting the concurrent
triples on five lines. The third is a reason for looking
at six lines as well.

Continue to work with a finite arrangement of pseudolines
in the real projective plane, each pair crossing once, with
no point common to the whole family. A \emph{simple}
arrangement has only double points. We call a point on
at least three lines a \emph{multiple point}. A \emph{bigonal}
line has just two vertices, as in
Proposition~\ref{arr:prop-pencil-counts}. A subarrangement
has the vertices determined by its own lines. In particular
a line can become bigonal on deletion of another line.
We use the following notation, writing \(\mathrm{II}'_{3,2}\)
as in \citep[pp.~1--2]{arrHuaBigon} for the case without
the joining line. The box on scan~25 has \(\mathrm I'_{32}\).

\[
\begin{array}{c|l|c}
 &\text{configuration}&\text{vertices}\\ \hline
 \mathrm{II}_4,\ \mathrm{II}_5 & \text{four or five simple lines}&6,\ 10\\
 \mathrm{II}'_{3,2}& \text{five lines with one concurrent triple}&8\\
 \mathrm{III}_6&\text{six lines joining four points in pairs}&7\\
 \mathrm{IV}_7&\text{four simple lines and their three diagonals}&9
\end{array}
\]

In the third row the four points form a complete quadrangle.
They are distinct and no joining line contains a third one.
In the last row a diagonal is a line of the arrangement
through two opposite vertices of the four lines. Opposite
means that the pairs of lines defining them are disjoint.
There are three such pairs.

Only incidences are specified here. The first row counts pairs. The second is the \(3\)-by-\(2\)
case of Proposition~\ref{arr:prop-pencil-counts}, without the
join. In the quadrangle the four given points are triple
points. The three pairs of opposite sides give three more
vertices, all distinct since two sides with a common endpoint
cannot meet again. In the last row each of the six old
vertices lies on just one diagonal. No other old vertex can
lie on that diagonal, since this would force two intersections
with an old line. The three diagonal intersections are
therefore new. Why are they distinct?

\paragraph{The obstruction on seven lines.}\label{arr:par-seven}
Concurrency of the three diagonals would give seven triple
points and no other vertices. In fact there is no projective
pseudoline arrangement with these incidences. In the case
without bigonal lines, let \(t_j\) count points on \(j\)
lines and \(p_i\) faces with \(i\) sides. Then Melchior's
count gives
\begin{equation}\label{arr:eq-melchior}
 \sum_{j\geq2}(3-j)t_j
      = 3+\sum_{i\geq3}(i-3)p_i
\end{equation}
\citep[Theorem~1.3, p.~2]{arrBokPok}.
Indeed the embedded graph has no loops or multiple edges.
No face immediately retraces an edge, since every valence
is at least four. Thus \(i\geq3\). The faces are disks, as
one sees by starting with three nonconcurrent lines and cutting
the disks along successive arcs of the remaining lines.
Now use \(V=\sum t_j\), \(E=\sum j t_j\), \(2E=\sum i p_i\)
and \(V-E+F=1\). Seven triple points accounting for all
pairs put three vertices on every line and make the left
side zero. This proves the obstruction and completes the
last row of the table. The three ordinary crossings
of \(\mathrm{IV}_7\) give the sharp example in
\citet[Theorem~3.6 and the remark following it, p.~621]{arrKellyRot}.
Their lower bound for a nonpencil of \(N\) pseudolines
is \(3N/7\) ordinary crossings. Their theorem supplies the starting crossing in \citep[Theorem~1 and Lemma~2,
pp.~2--3]{arrHuaBigon}.

\subsection{A test using a single multiple point}
\label{arr:sec-outsiders}

Grothendieck's boxed assertion is that an arrangement
without bigonal lines is \(\mathrm{II}_4\) or contains
\(\mathrm{II}_5,\mathrm{II}'_{3,2}\) or \(\mathrm{III}_6\).
The proof starts with four lines in general position and studies their diagonals
\citep[Lemmas~2--3 and Theorem~4, pp.~3--4]{arrHuaBigon}.
The enumeration in the same paper (Section~6, p.~6) records that, on nine
lines, every nonsimple example without bigonal lines contains
\(\mathrm{II}'_{3,2}\). The following argument explains
this last observation in all sizes.

\begin{theorem}\label{arr:thm-five-triple}
Among arrangements without bigonal lines, the ones that
contain no five lines with exactly one concurrent triple
are the simple arrangements and the complete quadrangle
\(\mathrm{III}_6\).
\end{theorem}

\begin{proof}
A simple arrangement certainly avoids the five-line
configuration. In the quadrangle, deleting a joining
line leaves the two triple points at the other two
vertices. So it too avoids the configuration.

Conversely, suppose the configuration is absent and take
a point \(P\) on at least three lines. Call the lines
missing \(P\) the outside lines. There must be at least
two of them. With only one we would have a pencil and a
secant and hence bigons.

Take two outside lines \(b,c\). At most one member of
the pencil through \(P\) contains \(b\cap c\). If three
members avoid \(b\cap c\), these three with \(b,c\)
give the forbidden five. Consequently \emph{every}
multiple point is triple, and the intersection of each
pair of outside lines lies on one of the three lines
through \(P\).

Color each pair by this last line. Two pairs sharing an
outside line have different colors. Otherwise their two
intersections on that line would coincide, putting the
three outside lines and a pencil line through one point.
Thus, if there are \(m\) outside lines, each has \(m-1\)
partners of different colors. In particular \(m\leq4\).

\Needspace{12\baselineskip}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \coordinate (a) at (0,0);
 \coordinate (b) at (2.8,0);
 \coordinate (c) at (1.4,1.96);
 \draw[thick,ivblue] (a)--node[below]{\(1\)} (b);
 \draw[thick,dashed] (a)--node[left]{\(2\)} (c);
 \draw[very thick,dotted,red!65!black] (c)--node[right]{\(3\)} (b);
 \foreach \p/\t/\d in {a/b_1/left,b/b_2/right,c/b_3/above}
   \fill (\p) circle(1.7pt) node[\d]{\(\t\)};
 \begin{scope}[xshift=6.9cm]
 \draw[thick,ivblue] (0,0)--node[below]{\(1\)} (2.8,0)
                      (0,1.96)--node[above]{\(1\)} (2.8,1.96);
 \draw[thick,dashed] (0,0)--node[left]{\(2\)} (0,1.96)
                      (2.8,0)--node[right]{\(2\)} (2.8,1.96);
 \draw[very thick,dotted,red!65!black] (0,0)--(2.8,1.96) (2.8,0)--(0,1.96);
 \node[fill=white,inner sep=1pt] at (.7,.49) {\(3\)};
 \node[fill=white,inner sep=1pt] at (2.1,.49) {\(3\)};
 \foreach \x/\y/\i/\d in {0/0/1/left,2.8/0/2/right,0/1.96/3/left,2.8/1.96/4/right}
    \fill (\x,\y) circle(1.7pt) node[\d]{\(b_{\i}\)};
 \end{scope}
\end{tikzpicture}
\end{center}
\noindent\emph{The pairs of outside lines.}
The vertices of these graphs stand for lines. An edge
labeled \(i\) puts the corresponding intersection on line
\(i\) through \(P\). The crossing of the dotted edges is
only in the drawing.

If \(m=2\), the line through \(P\) carrying the single
pair is bigonal. If \(m=4\), the six pairs give six
different triple points in addition to \(P\), exhausting
the pairs of all seven lines. This is the obstruction of
p.~\pageref{arr:par-seven}. Hence \(m=3\). The three outside
lines form a triangle and the three lines at \(P\) join it
to the three vertices of that triangle. This is exactly
\(\mathrm{III}_6\).
\end{proof}

The proof gives a way to find the five lines. Test at each
multiple point whether some pair outside it leaves three
members of the pencil unused. A successful test exhibits
the five, and any five of the required kind give such a
test at their triple point. In fact if \(d(P)\) counts the
members through \(P\), the exact number of five-line sets
with just one triple is
\begin{equation}\label{arr:eq-five-triple-count}
 \sum_{P:\,d(P)\geq3}\quad
 \sum_{\{b,c\}:\,P\notin b\cup c}
 \binom{d(P)-\delta(P,b\cap c)}{3}.
\end{equation}
Here \(\delta(P,Q)\) is one if a line of the arrangement
contains both points and zero otherwise. The unique triple
point of the chosen five specifies \(P\), and the other
two lines specify the inner summand. Thus there is no
division by a symmetry factor.

For instance \(\mathrm{IV}_7\) contains \emph{six} such
five-line sets. Each of its six triple points \(P\)
has four outside lines. Each of the other five triple
points lies on one of the three lines through \(P\) and
uses up a different pair of outside lines. This leaves
one pair out of six at each \(P\). One can see the six sets
directly. Keep all three diagonals and any two of the
four original lines. The crossing of the two original
lines is the sole triple point. In particular \(\mathrm{IV}_7\) cannot
figure in the avoidance list on scans~21 and~25.
\subsection{Which lines can be added next?}\label{arr:sec-additions}

Theorem~\ref{arr:thm-five-triple} implies Grothendieck's
boxed assertion. A simple arrangement without bigonal
lines has at least four lines and any five of its members
are simple. The same test gives the following corollary \citep[Corollary~7, p.~5]{arrHuaBigon}. For \(N\geq6\)
the arrangements avoiding all three of
\(\mathrm{II}_5,\mathrm{II}'_{3,2},\mathrm{III}_6\)
are exactly the near-pencils \(I_N\). Indeed, a bigonal
line groups all the others into two pencils at its
endpoints. Unless one group is a singleton, one has
size at least three and the other at least two. Taking
three from the first and two from the second gives
\(\mathrm{II}'_{3,2}\). In a near-pencil any five include
four concurrent lines, and a complete quadrangle would
require four distinct triple points.

This gives the exact list for \(N\geq5\) if one
excludes only \(\mathrm{II}_5,\mathrm{II}'_{3,2}\).
Alongside \(I_N\) there is the complete quadrangle and,
for \(N=5\), the type \(I_{2,2}\). Indeed without bigonal
lines the theorem applies directly. With a bigonal line
the only extra split at \(N=5\) is \(2+2\), giving two
triple points on the joining line.

For the ordering question on scan~29
\citep[folio~28]{GrothCote80}, distinguish two requirements.
A new line should meet the earlier ones in at least
three points. One might also wish to prescribe the four
initial lines. The following criterion includes the
freedom of choice at each stage.

\begin{proposition}\label{arr:prop-start}
Let the final arrangement have no bigonal line.
Fix four of its lines \(Q\) in general position.
If there is any line outside \(Q\), one can start with
\(Q\) and maintain the absence of bigonal lines at every
stage exactly when there is a nondiagonal outside \(Q\).
In that case take \emph{any} such line next. If it passes
through no vertex of \(Q\), every order of the rest works.
If it passes through one vertex, at most one remaining
line can be bigonal upon addition to those five. It can
be left to the end.
\end{proposition}

\begin{proof}
A line outside \(Q\) goes through at most two of its
vertices, and two are necessarily opposite. A diagonal
therefore meets \(Q\) in two points, any other line in
three or four. This is the distinction in
\citep[Lemma~3, p.~3]{arrHuaBigon}.

Two points cannot cover five simple lines, since each
point is on at most two of them. Hence a new line must
meet the five in at least three points. In the other
case the five have just one triple point \(P\).
Two points covering them must be \(P\) and the intersection
\(Q'\) of the other two lines. Only one remaining line
can contain both. A line with at least three intersections
retains them as the arrangement grows, and the possible
exception has at least three when inserted last by the
hypothesis on the final arrangement.
\end{proof}

This yields the two starts in the ordering theorem
\citep[Theorem~6, pp.~4--5]{arrHuaBigon}. In a simple
arrangement start at any four lines. From a copy of
\(\mathrm{II}'_{3,2}\) remove one member of its triple to
obtain four simple lines and put that member back first.
The remaining case of Theorem~\ref{arr:thm-five-triple}
starts with \(\mathrm{III}_6\). More generally, whenever
a complete quadrangle is present, one can start with it
and add the rest in any order. Two points on a new line
could cover its six sides only if both were triple points
of the quadrangle. Any two such points already have a
joining side.

The original four lines of \(\mathrm{IV}_7\) illustrate
why the start matters. Every possible fifth line is a
diagonal. Taking instead the four original lines and two
diagonals together gives a complete quadrangle, with the
four endpoints of the diagonals as its vertices.

The alternatives on scan~29 can overlap. Start with
five simple lines and draw a sixth through the crossing
of lines \(1,2\), avoiding the other nine crossings. One can
use straight lines since there are only finitely many
forbidden directions there. The first five give
\(\mathrm{II}_5\), and replacing the fifth by the sixth
gives \(\mathrm{II}'_{3,2}\). Nor can one always require
the later stages to consist of two pencils. Six simple
lines already need three points to cover them.

\paragraph{The hypothesis on folio~24.}\label{arr:par-hua-six}
The theorem preceding the boxed assertion on scan~25
excludes coverage by two vertices and excludes five simple
lines. These conditions alone do not force
\(\mathrm{III}_6\) or \(\mathrm{IV}_7\), even with the
lower bound \(N\geq5\). The French transcription marks
that bound as deleted. The published account reports that a reader found marks restoring it
\citep[p.~2]{arrHuaBigon}. The counterexample in
\citep[Example~8, pp.~5--6]{arrHuaBigon} has the sides
of \(A=(0,0),B=(1,0),C=(0,1)\) together with
\[
  a:\ y=2x,\qquad b:\ y=3x-3,\qquad c:\ y=5x+1 .
\]
Each of these three passes through its named vertex
alone among \(A,B,C\). Their pairwise intersections are
\((3,6),(-1/3,-2/3),(-2,-9)\) in the order \(ab,ac,bc\).
They are distinct and off the three sides. Thus the
only triples are at \(A,B,C\). Two vertices cover at
most five lines since any two triple points share a
side. Deleting any one line leaves at least one triple.
Yet the quadrangle would have four triples. The five
lines \(AB,CA,a,b,c\) have just one, at \(A\). With
the additional exclusion of this five-line type the
conclusion is precisely \(\mathrm{III}_6\), as observed after Example~8 \citep[p.~6]{arrHuaBigon}. Indeed the two-vertex hypothesis rules out
a bigonal line and also rules out four simple lines,
which two opposite vertices cover. Now apply
Theorem~\ref{arr:thm-five-triple}.

\section{How two closed cells meet in the projective plane}
\label{arr:sec-meets}

A line with two vertices already explains one failure of
the intersection property. Its two closed edges meet in
two separate points. There is a second way this can happen
even when every line has at least three vertices. In the
example of \citep[\S44, p.~217]{Hua2026}, take
\[
        x=0,\quad x=z,\quad x=2z,\qquad y=0,\quad y=z .
\]
The line at infinity is absent. Thus a chamber can
have two components in the affine chart \(z=1\). Take
the two chambers whose affine parts are
\[
\begin{array}{c|cc}
     & x>2 & x<0\\ \hline
 C   & y>1 & y<0\\
 C'  & y<0 & y>1 .
\end{array}
\]
Indeed in the order of the five forms
\(x,x-z,x-2z,y,y-z\) their signs up to global reversal
are \(+++++\) and \(+++--\). No finite point belongs
to both closures. At \(z=0\) the closures are given by
\(xy\geq0\) and \(xy\leq0\), respectively. Thus they
meet in exactly the two points \([1:0:0]\) and \([0:1:0]\).

This arrangement is \(\mathrm{II}'_{3,2}\). In particular
the two exclusions on scan~27, a bigonal line and the
simple arrangement of four lines, do not suffice. The
example also tests the last assertion of scan~25
\citep[folios~24, 26]{GrothCote80}. For the two-point criterion and this grid see \citep[\S44, p.~217]{Hua2026}. The Lean proof there works with covectors. The representation theorem of Folkman and Lawrence linking the models lies outside that formalization. We give the argument for the arrangement itself and identify both components when an intersection fails to be a cell.

\begin{theorem}\label{arr:thm-two-centers}
For a nonpencil arrangement of projective pseudolines the
following are equivalent.
\begin{enumerate}
\item No two points together meet every line.
\item The intersection of any two closed cells is empty
      or one closed cell.
\item The same holds for any two closed chambers.
\end{enumerate}
Every failure consists of two disjoint nonempty closed
cells. If the first condition fails, two arrangement
vertices suffice to meet every line.
\end{theorem}

\begin{proof}
Lift to the sphere. The inverse images of the lines are
circles invariant under the antipodal map. Each divides the
sphere into two disks exchanged by that map. Label their
sides \(+\) and \(-\), using zero on the circle. Different
circles meet in an antipodal pair and every further circle
either contains both points or separates them. Together
with the nonpencil assumption this gives an essential
pseudosphere arrangement. We use the face description
of Folkman and Lawrence and covector composition
\citep[pp.~6--9, 12, especially (CV2) and the topological
representation theorem]{rpRGZ7}.

Thus each spherical cell has a distinct nonzero sign
vector \(X\). Its closure consists of the cells with signs
\(Z\leq X\), where one may replace signs by zeros.
The composition \(X\circ Y\), obtained by filling zeros
of \(X\) from \(Y\), is again a covector. It follows
that two closed cells upstairs intersect in a closed cell
or the empty set. Indeed all their common lower vectors
agree wherever both are nonzero. Composing all of them
gives their greatest member. Zero alone means the empty
set. Projection embeds each such closure. Indeed a
nonzero vector and its negative cannot both be below
\(X\), so projection is injective on that compact set.

Write \(C_X\) for the spherical closure and \(\pi\)
for projection. Then
\begin{equation}\label{arr:eq-two-lifts}
 \pi(C_X)\cap\pi(C_Y)
  =\pi(C_X\cap C_Y)\ \sqcup\ \pi(C_X\cap C_{-Y}).
\end{equation}
The first term uses only coordinates where \(X,Y\)
agree and are nonzero, the second only those where they
are opposite and nonzero. These supports are disjoint
even after taking antipodes, which proves the displayed
disjointness. If both terms occur, choose one point in
each. At each coordinate at least one of the points has
sign zero, so the two points meet every line. We can
choose vertices since each nonempty closed cell contains
one.

Conversely, let \(U,V\) be the signs at chosen lifts of
two covering points. They have disjoint supports. Take
any chamber sign \(T\). The compositions
\[
 X=U\circ V\circ T,\qquad Y=U\circ(-V)\circ T
\]
are chamber signs. Now \(U\leq X,Y\) and \(V\leq X,-Y\).
Both terms in \eqref{arr:eq-two-lifts} occur, so even
two closed chambers can have disconnected intersection.
This proves all the claims.
\end{proof}

The pairs of covering vertices reproduce the families of
Section~\ref{arr:sec-pencil-counts}. If the join is
absent each pencil needs at least two members. With two
in each we get \(\mathrm{II}_4\). If the join is present
it is bigonal. With just one further line at one endpoint
we have a near-pencil.

\subsection{Two crossings on one more line}\label{arr:sec-consecutive}

The other proposition of scan~27 is more robust. Does
membership in an old closed chamber tell us that two
new vertices are adjacent? The issue is that a new
pseudoline can run through an old vertex without ever
entering many of the chambers incident to it.

\begin{proposition}\label{arr:prop-consecutive}
Adjoin a pseudoline \(D\) crossing each old line exactly
once. Let \(S\) be the set of crossings on \(D\) and
assume \(|S|\geq3\). A point of \(S\) can belong to
several old lines. Two distinct points of
\(S\) are consecutive on \(D\) if and only if an old
closed chamber contains both. That closed chamber is then
unique, and its intersection with \(D\) is precisely the
closed interval of adjacency.
\end{proposition}

\begin{proof}
On the lifted circle each old line has two antipodal zeros.
Each open interval between lifts of successive points of
\(S\) lies in one chamber, which proves existence for
neighbors.

Conversely lift a proposed closed chamber to one with
sign vector \(T\), and take lifts of the two points in
its closure. They are distinct and nonantipodal. Of the
two arcs joining them, take the shorter in a circular
parameter with antipodes half a turn apart. A zero in its
interior would give opposite nonzero endpoint signs in
that coordinate, since the other zero is half a turn
away. This contradicts containment in the chosen closure.
Hence the arc projects to an interval of adjacency.

There is only one such projective interval since
\(|S|\geq3\). On the lifted interval each coordinate
is nonzero at one or both ends, since a single old line
cannot meet \(D\) at both projective points. Thus those
two endpoint vectors together prescribe all the signs of
\(T\), giving uniqueness up to simultaneous antipodes.

To see that the closed chamber has no other point on
\(D\), start at an interior point of the lifted interval.
Along either direction for the next half turn, each sign
can change only once. The first marked point is therefore
the last point still in the closure, and the antipode of
the starting point has all signs reversed. This accounts
for the whole circle.
\end{proof}

When \(|S|=2\) the two projective intervals have the
same ends. For instance add a diagonal to four simple
lines. Its two open intervals lie in distinct projective
chambers, since at one endpoint exactly two of the four
signs change. The adjacency no longer specifies a chamber.

The same proof works if the old lines form a pencil.
The new line must miss its center. Upstairs the old chambers
are lunes between consecutive arcs from one pole to the
other. Their signs are distinct since any two such sectors
are separated by at least one of the circles. The common
poles, where all signs vanish, never occur on \(D\).

The proof explains why one can use this test even when the
old arrangement fails Theorem~\ref{arr:thm-two-centers}.
On the new circle the complementary interval can
compete only when there are two crossings. For the simultaneous prescription
of several old vertices on \(D\), see
Corollary~\ref{rp:cor-triples}.

\paragraph{Finite checks.}\label{arr:par-five-checks}
The program \path{code/verify_five_lines.py} compares
\eqref{arr:eq-five-triple-count} with direct enumeration
of five-element subsets. It uses all partitions of the
pairs of \(3\) through \(7\) labeled lines into the pair
sets at their vertices, omitting the single pencil.
There are respectively \(1,5,31,352,8389\) such partitions.
No realizability assumption enters the enumeration.
Among nonsimple cases with no bigonal line and
no five lines with just one triple, it gives \(30\) labeled quadrangles on six lines
and \(30\) systems of seven triples on seven lines.
Equation~\eqref{arr:eq-melchior} eliminates the latter.
For eight straight-line arrangements the program also
compares intersections of closed cells with the two
lifts and tests adjacency on \(151\) added lines by
sorting rational coordinates.
\section{Recovering the map from its line polygons}
\label{arr:sec-map}

Erase the faces of an arrangement. Keep each vertex, each
edge and the name of the line to which that edge belongs.
If a line has just two vertices, keep its two edges
distinct. Can one tell which turns at a vertex lead
along the boundary of a face?

There are two versions of the question on cote~80.
In the first, the faces cut out by every three
nonconcurrent lines are given. In the second one has
only the graph and its decomposition into lines
\citep[scans~38--41, 49--55, 61--71]{GrothCote80}.
For the two map theorems we compare \emph{existing} finite
nonpencil arrangements of projective pseudolines. Each
line is an embedded circle, and each pair crosses at
its unique meeting. We do not infer embeddedness just
from the even degrees of a map on scan~61. See also the
pseudoline convention of \citet[pp.~1--2 of the author's
file]{FelsnerGoodman2017C7}. A separate
uniqueness argument in Section~\ref{arr:sec-transversals}
works even before realization. For an existence test
on the polygons themselves go to Section~\ref{arr:sec-euler}.
An isomorphism of their graphs takes line polygons
to line polygons, allowing a permutation of the lines.
An isomorphism of maps specifies the images of flags,
including corners. It is induced by a homeomorphism,
as one sees on the subdivision with one triangle per flag.
The homeomorphism is far from unique inside a face.

\paragraph{A convention that affects the statement.}
\label{arr:par-immersed}
If one allows arbitrary cellular maps with loop edges,
the straight walks obtained by taking opposite germs
need not be embedded. In a disk meeting just one
projective line in a short arc, insert the loop below.
The walk goes straight through the new vertex twice.
Every intersection with \emph{other} lines is unchanged.

\Needspace{27mm}
\begin{center}
\begin{tikzpicture}[x=1.3cm,y=1cm]
\draw (-1.6,0)--(1.6,0);
\draw[->] (2,.45)--(2.7,.45);
\begin{scope}[xshift=6cm]
\draw (-1.6,0)--(-1,0)--(.55,.93)
  .. controls (1,1.8) and (-1,1.8) .. (-.55,.93)
  --(1,0)--(1.6,0);
\fill (0,.6) circle (1.7pt);
\end{scope}
\end{tikzpicture}

\small The two passages through the dot belong to the same walk.
\end{center}

Even starting with a single line gives a cellular map
with one vertex of degree four and just one straight walk.
To see cellularity, a closed regular neighborhood of the
graph has Euler characteristic \(1-2=-1\) and contains
a one-sided circle, obtained by bypassing the small loop.
It therefore has at most two boundary circles, by surface
classification \citep[Theorem~4.12, p.~17]{PutmanSurfaces}
applied after capping. Its closed complement has Euler
characteristic \(1-(-1)=2\). Each component has boundary
and Euler characteristic at most one, with equality only
for a disk. Thus there are two disks. The pairwise
intersection requirement here is vacuous. To make
it nonvacuous, add a second projective line missing the
modified disk. It meets the walk once and cuts a disk
face by a proper arc. This explains why we specify the
class of lines before using the consequences on scan~61.

\subsection{The four triangles among eight circuits}
\label{arr:sec-triangles}

Keep three nonconcurrent lines. Suppress the vertices
coming only from the omitted lines. Each of the three
remaining vertices is now joined to each other one by
two edges. We call the choice of one edge on each line
\emph{compatible} if the three together bound a face
of the three-line arrangement. These edges can be long
paths in the original graph.

\begin{lemma}\label{arr:lem-parity}
Four of the eight choices are compatible. Changing one
edge changes compatibility.
\end{lemma}

\begin{proof}
Cut along one line. The other two give crossing arcs
of a disk, whose ends alternate. Its four sectors are
triangles. Each gives a different choice, and every
choice of one half of each crossing arc occurs in just
one sector. The remaining side is then forced. Any of
the three lines can serve as the cut.
\end{proof}

This is the orientation of the projective octahedral graph
in formula~(16) of scan~38. Write \(A_i\) for the pair
of edges on line \(i\). In the product of the three
\(A_i\) identify choices differing in an even number
of places. The two classes form the contracted product
of the three two-element torsors. Naming the compatible
class trivializes this product. Either choice of class
is realized, since interchanging the edges of one line
transports one choice to the other. The graph alone
retains neither preference.

\paragraph{What passes to the projective octahedron.}
\label{arr:par-octahedron}
The octahedron explains why there are four compatible
choices and how to recover their lifts. Start with a set \(I\) of three indices
and a pair \(\Phi_i\) at each index, as in the manuscript
\citep[scans~32--39, formulas~(1)--(16)]{GrothCote80}.
Take one member of each of \(k\) distinct pairs. These
partial sections, ordered by extension, give the nonempty
proper faces of the octahedron, of dimension \(k-1\).
Indeed the pairs can be placed at the ends of the three
coordinate axes on the unit sphere. In reverse order
the same sections give the faces of the dual cube, of
dimension \(3-k\), by fixing \(k\) coordinates.
The counts for \(k=1,2,3\) are \(6,12,8\).
The antipode changes all the choices and leaves
\(3,6,4\) orbits respectively.

Write \(\otimes\) for the contracted product just
described. A pair tensored with itself is canonically
trivial, with equality as the distinguished class.
In the projective octahedron line \(i\) joins the
two vertices indexed by \(j,k\ne i\). Thus its vertex
pair, edge pair and pair of directions are
\[
 S_i=I\setminus\{i\},\qquad A_i=\Phi_j\otimes\Phi_k,
       \qquad \Omega_i=S_i\otimes A_i .
\]
An edge identifies the two pairs of lifts at its ends.
A direction chooses the starting vertex and the first
edge, up to changing both. Each \(\Phi_i\) occurs twice
in \(\bigotimes_i A_i\). Cancellation singles out exactly
the compatible class. Indeed three identifications can
come from a single choice of three lifts precisely when
their composite around the circuit is the identity.
In that case either initial lift gives a triangular face.

Let \(\operatorname{or}(I)\) be the pair of cyclic orders
of \(I\). It identifies with \(\bigotimes_i S_i\) by
taking the successor of each \(i\). Reversing the order
changes all three choices. The orientations of the
ordinary octahedron form the pair
\[
              \left(\bigotimes_i\Phi_i\right)
                    \otimes\operatorname{or}(I).
\]
In fact choosing positive ends and ordering the axes
gives an oriented frame. Reversing one axis or exchanging
two axes reverses its orientation. Fixing an orientation
therefore identifies \(\bigotimes_i\Phi_i\) with
\(\operatorname{or}(I)\), whence
\[
  \Omega_i\simeq\Phi_i\otimes\bigotimes_{\alpha\ne i} S_\alpha,
  \qquad
  \Phi_i\simeq\Omega_i\otimes\bigotimes_{\alpha\ne i} S_\alpha .
\]
The two constructions undo each other by cancellation.
Their total products agree, since each \(S_\alpha\)
also occurs twice. This recovers formulas~(9)--(15 bis)
from the line polygons and the choice of triangular
circuits.

Here is the force of the word \emph{oriented} in (5).
An ordinary octahedron has \(2^3\,3!=48\) symmetries.
Opposite vertices are intrinsic, and every signed
permutation preserves the partial sections. A symmetry
acting trivially downstairs fixes the three pairs and
changes their signs together, since it fixes the edge
pairs element by element. Thus the kernel consists of
the identity and the antipode. Of the \(48\) symmetries
of the doubled triangle as a graph, exactly \(24\)
preserve its compatible class, by parity. Each determines
the images of the four triangular faces. Consequently
every map isomorphism lifts in two ways. The antipode
reverses orientation, so exactly one lift preserves
specified orientations. The same proof by duality
works for the cube. This proves the equivalences in (5)
for isomorphisms, with the orientation upstairs and the
full map downstairs.

A numerical sketch on scan~12 gives \(2\cdot4!=48\)
beside the spherical drawing. Its interpretation as a symmetry count agrees with the suggestion
of Claude Opus~5.5 on sheet~11. The other two expressions
give \(5!/(2\cdot4!)=5/2\) and \(8\cdot3\cdot2/4=12\).
In particular the first quotient cannot by itself
be the cardinality of a finite set. The factors are
unexplained on that sheet.

\paragraph{Recovering all the turns.}
\begin{theorem}\label{arr:thm-oriented}
An isomorphism of the decomposed graphs extends to an
isomorphism of maps if and only if it preserves the
compatible class on each nonconcurrent triple. When
it exists the extension is unique. This includes a
pencil with one secant.
\end{theorem}

\begin{proof}
Necessity follows by restricting a map to three lines.
To prove sufficiency we recover, in turn, the rotation at
each vertex and the transport of a local orientation
along every edge. These are precisely the inputs to
the flag construction of Section~\ref{ivs:signed-rotations}
\citep[\S9.1, pp.~165--166, and \S9.2, pp.~167--168]{ivLiu}.

\emph{The rotation.}
At a vertex \(s\) on \(\nu\) lines, choose an oriented
line \(D\) missing \(s\). There is one since the arrangement
is not a pencil. Cut along \(D\). The \(\nu\) lines
give \(2\nu\) arcs from \(s\) to the boundary, disjoint
except at \(s\). All endpoints are distinct since any
two of these lines have already met at \(s\).
Their order around \(s\) is the order on the boundary.
Indeed two consecutive arcs together with the intervening
boundary interval cut off a sector containing no other arc.
Here we use only the lines through \(s\) and the cut.
The boundary direction lifting that of \(D\) picks one
of the two rotations.

For the separation of the disk by an arc, see the
Jordan--Schoenflies theorem \citep[p.~860]{rpCairns}.

The quotient order of the \(\nu\) lines is read off on
\(D\). A cycle on these lines has \(2^{\nu-1}\) lifts
that are cycles on the departures. Choose bijections
of successive two-point fibers. The composite must be
the interchange, so all but the last are free. The same
count holds when \(\nu=2\), with just one cycle on the
two lines and two on the four departures.

Here is how to recover the correct lift. For successive
lines \(i,j\), put \(t=i\cap D,\ u=j\cap D\). Take the
arc on \(D\) from \(t\) to \(u\) in its chosen direction.
Given the departure along \(i\), follow it from \(s\)
to \(t\). Of the two paths on \(j\) from \(s\) to \(u\),
use the one completing a compatible triple. In the cut
disk this gives exactly the next arc, since the boundary
interval from the chosen lift of \(t\) to the next lift
of \(u\) cuts out that sector. Thus the rule determines
all successors. It gives the actual order at \(s\) up
to reversal for \emph{every} transversal \(D\). Reversing
\(D\) inverts the rotation and a half turn interchanges
the departures on each line. These are the assertions
(A1)--(A3) of scans~44--47.

\emph{The transport.}
Let an edge \(e\) on \(L\) join \(s\) to \(s'\).
If some \(D\) misses both ends, it misses the whole
edge. The two rotations specified by the same direction
on \(D\) correspond by transport along \(e\), since that
edge lies inside the oriented cut disk. This proves
independence of \(D\) in (A4), scan~48.

There is also a rule requiring no common transversal.
Take a second line \(i\) at \(s\) and a second line \(j\)
at \(s'\). They are distinct. Neither contains the other
endpoint. With \(t=i\cap j\), choose either path on \(i\)
from \(s\) to \(t\) and complete it with \(e\) to a
compatible triangle on \(i,j,L\). At \(s\) this triangle
identifies a side of \(e\) by the germ on \(i\), and at
\(s'\) it identifies the same side by the germ on \(j\).
Only the cyclic orders restricted to these germs and
the two germs of \(L\) at each end are needed.

More explicitly, direct \(e\) from \(s\) to \(s'\).
If the germ of \(i\) follows the outgoing germ of \(e\)
in the rotation restricted to \(i,L\), the germ of \(j\)
must \emph{precede} the returning germ at \(s'\) in the
corresponding rotation restricted to \(j,L\). This picks
exactly one rotation at \(s'\). The reversal occurs because
the two germs of \(e\) point in opposite directions along
its boundary segment. The triangle is a disk in the
three-line arrangement. Its side along the interior of
\(e\) is therefore continuous, proving that this is the
actual transport, independent of all choices.

This last argument implements the margin of scan~49.
When the two other paths have already been assigned
transports, their composite along the detour agrees with
the transport along \(e\), since the boundary of the
triangle is contractible. This gives formula~(34) of
scan~50 where it applies, without requiring the detour
as a prior construction in a near-pencil.

The recovered rotations and transports determine the
flags and their switches. A graph isomorphism preserving
the triangle data respects these rules, hence extends.
At each vertex the image of the ordered germs determines
the image of either rotation, since the valence is at
least four. This also proves uniqueness.
\end{proof}

\paragraph{The Euler condition.}\label{arr:par-euler}
For abstract input, thickening the vertex disks and
edge bands and filling each boundary component gives
a closed surface. The graph is connected because the
line polygons meet in pairs. If \(F\) disks were added,
the surface is a projective plane exactly when
\[
                 F=E-V+1,
\]
by the classification of closed surfaces
\citep[Theorem~4.12, p.~17]{PutmanSurfaces}. This is
formula~(23) on scan~43. If the rotations pair the two
germs of each line at opposite places, the prescribed
polygons pass straight through each vertex, and any
two cross there whenever they meet. They are one-sided
in this projective plane, since a two-sided circle there
separates and cannot be crossed just once. The proof
above assumes existing arrangements. For the converse
starting from the polygons see
Theorem~\ref{arr:thm-realization} and
Corollary~\ref{arr:cor-euler}.

\subsection{Reading the triangles on an unmarked graph}
\label{arr:sec-auxiliary}

Assume now that there are no bigonal lines. Can one
read the compatible class without being told which
of the eight circuits bound disks? This is the step
from scan~40 to scan~55. We give first an argument with
the auxiliary lines drawn on scans~51--55. The argument in \citep{arrHuaMO} uses signs.

\begin{theorem}[Grothendieck's reconstruction statement]
\label{arr:thm-map}
For projective pseudoline arrangements in which each
line has at least three vertices, every isomorphism of
the graphs with their decompositions into line polygons
extends uniquely to an isomorphism of maps.
\end{theorem}

\begin{proof}
Fix three lines in triangle position. In the first
sentence of scan~51 the transcription says that the
lines are concurrent. The three distinct vertices used
immediately afterward, and the definition on scan~41,
require the opposite reading.

\emph{One more line missing the vertices.}
Suppose some fourth line misses all three vertices.
It cuts each of the three sides in one of the two arcs
on that side. The three selected arcs are incompatible.
Indeed the fourth line runs through three different
triangular chambers. At each crossing two consecutive
chambers differ, and there are only three intervals on
the line. A crossed arc therefore separates two of
these three chambers, and the three pairs have no common
member. By Lemma~\ref{arr:lem-parity} this one incompatible
choice determines the whole class. It gives the same
class for every such fourth line, as required in (A5).
The three \emph{other} arcs bound the unvisited chamber.

\emph{Three lines through the vertices.}
Suppose instead that every further line passes through
a vertex of the triangle. It passes through only one,
since a pair of vertices is already joined. At each
vertex there must be a further line, for otherwise the
opposite side would have only two vertices.

Name the vertices \(A,B,C\). Choose auxiliary lines
\(a,b,c\) through them respectively. Write \(\alpha\)
for the intersection of \(a\) with the side opposite
\(A\), and similarly \(\beta,\gamma\). Use just the six
lines for the following test. On the original triangle
select the arcs containing \(\alpha,\beta,\gamma\).
\begin{enumerate}
\item If \(a,b,c\) are concurrent, the selection is
      compatible.
\item Otherwise the four marked points on \(a\) are
      \(A,\alpha,a\cap b,a\cap c\), and likewise on
      the other two lines. If \(A\) and \(\alpha\)
      are opposite in that four-cycle the selection is
      incompatible. In this case the corresponding pairs
      on \(b,c\) are also opposite.
\item In the remaining case the selection is compatible.
      The point opposite each original vertex is
      a crossing with another auxiliary line. The choices
      of that other line form a directed three-cycle.
\end{enumerate}

To prove the test, consider the two arcs of \(a\) from
\(A\) to \(\alpha\). Their interiors run in the two
triangles incident to the selected arc of the opposite
side. Thus \(a\) visits a pair of triangles among four.
The same is true for \(b,c\). Two such pairs have exactly
one triangle in common, since any two selected sides
admit a unique completion. The two auxiliary lines
must cross in that common triangle.

If the three choices are incompatible, the three pairwise
common triangles are distinct. Hence \(a\cap b\) and
\(a\cap c\) lie on different arcs from \(A\) to \(\alpha\).
This gives the three opposite pairs of case~(II) on
scan~53. Otherwise all crossings occur inside a single
triangle, which also proves the assertion about concurrency.
For distinct crossings they now occur on the \emph{same}
arc from \(A\) to \(\alpha\), and likewise for the other
vertices.

\Needspace{14\baselineskip}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\coordinate (A) at (2,3);
\coordinate (B) at (0,0);
\coordinate (C) at (4,0);
\coordinate (a) at (3,0);
\coordinate (b) at (2.5,2.25);
\coordinate (c) at (0.5,0.75);
\draw[thick] (A)--(B)--(C)--cycle;
\draw[very thick,ivblue] (A)--(a);
\draw[thick,dashed] (B)--(b);
\draw[thick,densely dotted,red!65!black] (C)--(c);
\foreach \p/\u/\d in {A/A/above,B/B/left,C/C/right,a/\alpha/below,b/\beta/right,c/\gamma/left}
 \fill (\p) circle(1.6pt) node[\d]{\(\u\)};
\begin{scope}[xshift=6cm]
 \node[anchor=west] at (0,2.84) {Order from the vertex to the opposite side};
 \foreach \y/\p/\f/\g/\q in {2.1/A/ab/ac/\alpha,1.3/B/bc/ba/\beta,.5/C/ca/cb/\gamma}{
 \draw (0.4,\y)--(4.4,\y);
 \foreach \x/\t in {.4/\p,1.7/\f,3.1/\g,4.4/\q}
    \fill (\x,\y) circle(1.5pt) node[above=1pt]{\(\t\)};
 }
\end{scope}
\end{tikzpicture}
\end{center}
\noindent\emph{Case (I).} A drawing inside the common
triangular chamber. Here \(ab\) denotes \(a\cap b\).
The three unused arcs back to the vertices contain no
further crossings in this six-line arrangement.

For each auxiliary line draw an arrow to the line it
meets first on the way from its vertex to the opposite
side inside the common chamber. A pair of arrows cannot
point to one another. For example, the arc from \(C\)
to \(\gamma\) separates \(A\) from \(B\), so at least
one of \(a,b\) must meet it before reaching \(a\cap b\).
The arrows therefore run in a three-cycle. The second
crossings, opposite the initial vertices in the respective
four-cycles, give the reverse cycle. This proves case~(I)
of scan~53.

In each case the test has recovered the actual compatibility
of one selection. Its parity class gives the same answer
for \emph{every} choice of auxiliaries. This proves the
independence in (A6) for graphs coming from arrangements.
Theorem~\ref{arr:thm-oriented} now gives the extension.
\end{proof}

\paragraph{The exceptional six lines.}\label{arr:par-all-concurrent}
If \emph{every} auxiliary triple is concurrent, fix \(b,c\).
There can be only one \(a\), since it must contain both
\(A\) and \(b\cap c\). Cyclically all three are forced.
These six lines form the complete quadrangle on the
vertices \(A,B,C,b\cap c\). Every permutation of these
four points gives an automorphism of the decomposed graph.
Indeed it permutes the six joining lines and their opposite
pairs, and on each line there are only three vertices.
Conversely the four triple points determine all these data.
Thus the group of the map is \(\mathfrak S_4\), by the
theorem. The group for four simple lines is also
\(\mathfrak S_4\), now acting on the lines themselves.
Every abstract system of four line triangles with one
distinct crossing per pair has this same decomposed graph.
Four straight lines in general position realize it, proving
also the equivalence on scan~51.

\subsection{The rotation seen from a transversal}
\label{arr:sec-transversals}

There is a second way to recover the turns. On the last
sheets Grothendieck takes the directions on the lines
as the starting data \citep[scans~61--71]{GrothCote80}.
Two different questions arise. How does one compare
directions on two lines as seen from a vertex off both?
And how does one lift an order of lines to an order of
\emph{departures}? An answer to the first question
alone would still leave the second.

For both uniqueness arguments we can start with abstract
polygons. Each pair of polygons has exactly one common
vertex, each vertex belongs to at least two polygons,
and each polygon has at least three vertices. The
family is finite. We continue to call the polygons lines.
A direction on a line orders its vertices cyclically.
At a vertex \(s\) let \(I_s\) be the set of lines through
\(s\), and put \(\nu=|I_s|\). Each such line has two
departures from \(s\), one in either direction.

\paragraph{Comparing two directions.}\label{arr:par-comparison}
Write \(\Omega(D)\) for the two directions of \(D\).
For a realized arrangement either direction picks an
orientation of the disk cut open along \(D\), by the
induced direction on its boundary. Hence it gives a
local orientation at each \(s\) off \(D\). Equivalently,
in the orientation sphere the inverse image of the
one-sided circle \(D\) is one circle. Its two sides
project homeomorphically to the complement of \(D\).
The sphere has its tautological orientation, and the
two closed disks induce opposite directions on their
common boundary. These directions descend to \(D\).
This explains the two hemispheres of scan~61.

If \(D,E\) miss \(s\), equate the local orientations
to obtain a bijection
\[
           \varphi_{s;D,E}:\Omega(D)\longrightarrow\Omega(E).
\]
For distinct lines \(D,E\) the following rules use only
the polygons.

\begin{enumerate}
\item Comparisons at \(s\) compose through any third
line missing \(s\), with identity for comparison with
the same line.
\item On a third line \(M\), put \(x=M\cap D\) and
\(x'=M\cap E\). At two vertices of \(M\) away from
\(x,x'\), the comparisons agree exactly when the
vertices belong to the same component of
\(M\setminus\{x,x'\}\). When \(x=x'\) there is one
component.
\item Let \(t=D\cap E\). For any two lines \(i,j\)
through \(s\) missing \(t\), put \(u_k=k\cap D\) and
\(u'_k=k\cap E\) for \(k=i,j\). The direction
\(t,u_i,u_j\) corresponds to \(t,u'_i,u'_j\).
\end{enumerate}

We take the last rule from scans~62--63. The setup of
(c) on scan~65 breaks off before the conclusion.
For the second rule, follow a lift of \(M\) on the
sphere. Crossing just one of the two lifted circles
changes agreement to disagreement or conversely.
Crossing both at once leaves agreement unchanged.

For the third rule cut along \(D\). The line \(E\)
gives an arc between the two lifts of \(t\). On the
side away from \(s\), each line through \(s\) missing
\(t\) gives a segment from \(E\) to the outer boundary.
These segments are disjoint, since the lines have already
met at \(s\). Thus the order on this boundary interval
from one lift of \(t\) to the other is the order on
the arc of \(E\) traversed between the same ends.
Indeed a reversed pair would have alternating ends
in a disk. These are precisely the two directions
induced by the orientation near \(s\). Replacing the
far boundary interval by the arc of \(E\) leaves the
oriented boundary of the side containing \(s\).
In particular the rule applies to the whole ordered
list, even when other lines go through \(t\).

\begin{proposition}\label{arr:prop-comparison}
On the abstract polygons at most one system of
comparisons satisfies these rules. If it exists it
induces a two-element local system on the graph by
using the same direction of a common transversal
at the ends of each edge.
\end{proposition}

\begin{proof}
The last rule fixes the comparison unless just two
lines pass through \(s\), one of which, say \(L\),
contains \(t\). Indeed at most one line can contain
both \(s\) and \(t\). Let \(J\) be the other line and
put \(u=J\cap D,\ v=J\cap E\).

A line avoiding \(s,t,u,v\) allows comparison through it
by the last rule twice. For example its meeting with
\(D\) lies on neither \(L\) nor \(J\). Suppose there
is no such line. A third vertex of \(D\) supplies a
line \(B\) through that vertex other than \(D\).
It misses \(s,t,u\), so passes through \(v\).
Likewise a third vertex of \(E\) supplies a line \(A\)
through \(u\) missing \(s,t,v\).

If \(r=A\cap B\) is off \(L\), it is also off \(J\)
since \(u\ne v\). Compare through the chain
\(D,B,A,E\) at \(s\). Every consecutive pair meets
off \(L\) and \(J\), so every step is determined.
If \(r\) lies on \(L\), use the last rule at \(r\)
with \(A,B\) in place of \(i,j\). The second rule
on \(L\) transports this comparison back to \(s\),
since both cuts are at \(t\). This is where the
coincident cuts in scan~65 matter.

Form \(\Omega(s)\) from the disjoint union of the
\(\Omega(D)\) for lines missing \(s\), identifying
directions by the comparisons. The first rule makes
each such pair map bijectively to the quotient. For
an edge \(ss'\) on \(M\), take a third vertex of
\(M\) and any other line \(D\) through it. This line
misses both ends. Use
\[
                 \Omega(s)\ \longleftarrow\
                 \Omega(D)\ \longrightarrow\ \Omega(s').
\]
Two choices give the same transport by the second
rule, since their cuts miss the whole edge. Reversing
the edge inverts the transport. This is precisely
a local system on the graph.
\end{proof}

Thus in the absence of bigons the common transversal
on scan~66 follows from the hypotheses. In reading sheets~64--65 Claude Opus~5.5 takes
its existence as an extra assumption. In
a realization the local system is the restriction of
the orientation cover. On abstract input its transport
around each line also interchanges the two elements.
Choose three lines \(D,E,F\) cutting \(M\) in
distinct points \(x,y,z\) and forming a triangle.
Such a choice exists. Otherwise fixing \(D,E\)
forces every line at a third point, other than
\(M\), through \(D\cap E\). Now fix \(E,F\)
and then \(F,D\) to reach the same conclusion
for the remaining lines. This leaves only two
vertices on \(D\).

Go around \(M\) in the order \(x,y,z\), using
\(F,D,E\) in turn on the three arcs. At \(x\)
compare \(E,F\) by the last rule with \(M,D\)
through \(x\). The directions compared are
\[
        (E\cap F,y,E\cap D),\qquad(F\cap E,z,F\cap D).
\]
At \(y\) the same rule with \(M,E\) starts with
\((F\cap D,z,F\cap E)\), the reverse on \(F\).
The three such reversals give an interchange.
This argument includes triangles, where one cannot
put comparison vertices in both open arcs between
two cuts.

\paragraph{Which neighbors?}\label{arr:par-neighbors}
Choose a directed \(D\) missing \(s\). Mark on it
the points \(u_i=D\cap i\) for \(i\in I_s\).
These marks are distinct. A gap means the interval
from one mark to the next in the chosen direction.
Other vertices may lie inside it. In particular
the two marks when \(\nu=2\) give two different gaps.

Here a qualification in (d) on scan~69 is essential
to reading (e) on scan~70. The latter first says that
adjacency on \(D\) carries over to \(E\). This fails
on the full polygons. Take the five projective lines
whose affine parts are
\[
  D:\ y=0,\quad E:\ y=1,\quad i:\ x=0,\quad
  j:\ x=1,\quad K:\ 2x-5y+4=0 .
\]
The two points at infinity in question are
\(s=i\cap j\) and \(t=D\cap E\). All ten vertices
are distinct. On \(D\) the interval from \(0\) to \(1\)
is empty of other crossings. On \(E\) the crossing
at \(1/2\) separates them on one arc, and \(t\) on
the other.

\Needspace{43mm}
\begin{center}
\begin{tikzpicture}[x=2.15cm,y=1.6cm,font=\small]
\draw (-2.51,0)--(1.33,0) node[right] {\(D\)};
\draw (-2.51,1)--(1.33,1) node[right] {\(E\)};
\draw (0,-.32)--(0,1.3) node[above] {\(i\)};
\draw (1,-.32)--(1,1.3) node[above] {\(j\)};
\draw[thick] (-2.65,-.26)--(1.31,1.324) node[right] {\(K\)};
\foreach \x in {0,1} {
 \fill (\x,0) circle (1.45pt);
 \fill (\x,1) circle (1.45pt);}
\fill (-2,0) circle (1.7pt) node[below right] {\(-2\)};
\fill (.5,1) circle (1.7pt) node[above left] {\(1/2\)};
\node[below left] at (0,0) {\(0\)};
\node[below right] at (1,0) {\(1\)};
\end{tikzpicture}

\small
Only \(i,j\) go through \(s\). Their marks stay
consecutive among the marks, although \(K\) enters
the interval. The points \(s,t\) are outside the chart.
\end{center}

In the formula that follows, we read the lines marking
\(D\) as those through \(s\), as in (d). The surviving
text has \(D\) again in place of \(s\). Claude Opus~5.5 makes the same emendation in reading
part~(e) on sheet~69. We state the
precise version we use.

\paragraph{The lift.}\label{arr:par-lift}
Let \(\rho=\rho_{\vec D,s}\) be a cyclic permutation
of the \(2\nu\) departures. Write \(\iota\) for the
interchange of the two on each line. If \(E\ne D\)
also misses \(s\), put \(t=D\cap E\) as before.
When \(t\ne u_i\), the points \(s,u_i,u'_i\)
on \(i\) are distinct. Write \([s,u_i,u'_i]\)
for the departure along \(i\) that encounters them
in this order. Our two rules are
\begin{align}
  \rho [s,u_i,u'_i]&=[s,u_j,u'_j]
   &&\text{for }t\notin [u_i,u_j]_{\vec D},\label{arr:eq-gap}\\
  \rho^\nu&=\iota .\label{arr:eq-half}
\end{align}
Here \([u_i,u_j]_{\vec D}\) denotes the closed gap
on the directed line, including its two ends.
In \eqref{arr:eq-gap} the quantifier is over every
such \(E\) and every gap. The condition places the
three points on \(D\) in the order \(t,u_i,u_j\).
We may direct \(E\) in the order \(t,u'_i,u'_j\)
as in (e). This choice does not enter the formula.

\begin{theorem}\label{arr:thm-lift}
For abstract line polygons as above, at most one
permutation satisfies \eqref{arr:eq-gap} and
\eqref{arr:eq-half} at each \((\vec D,s)\).
If it exists, the underlying successor is the next
mark, and reversing \(D\) gives the inverse permutation.
For a projective pseudoline arrangement it exists and
is the rotation induced by \(\vec D\).
\end{theorem}

\begin{proof}
A gap for which some \(E\) is available has both
successors prescribed. Indeed \(\rho\) commutes with
its power \(\iota\), so the image of one departure
fixes that of the other.

At most one gap lacks such an \(E\). For \(\nu=2\)
take a third vertex of \(D\) and another line through
it. This vertex is unmarked, so that line misses \(s\)
and serves for one gap. For \(\nu\ge3\) at least one
line besides \(D\) misses \(s\), since otherwise each
line through \(s\) would have just two vertices. If
two gaps lacked a witness, every such line would meet
\(D\) in the intersection of those closed gaps. Their
only possible common point is a single mark \(u_i\).
Then every line meets \(i\) at \(s\) or at \(u_i\),
again impossible.

If one gap remains, bijectivity forces the last pair
to map onto the only unused pair. The composite of all
\(\nu\) bijections around the marks must be the
interchange, so the last bijection is forced as well.
This proves uniqueness and the successor assertion.
The inverse meets the rules for the reversed direction,
since each interval is then traversed backwards and
\(\iota^{-1}=\iota\).

For existence in a realization cut along \(D\) again.
On the boundary interval on the side of \(E\) containing
\(s\), each endpoint over a mark different from \(t\)
corresponds to a departure that reaches \(D\) before
\(E\). Indeed the other departure crosses \(E\) once
before reaching the far boundary. Each boundary interval
between the two lifts of \(t\) projects once around \(D\).
Thus if \(t\) is outside the closed gap, the two indicated
departures end consecutively on the near interval.
The order there gives their order around \(s\), proving
\eqref{arr:eq-gap}. The second circuit of \(D\) on
the whole boundary gives the opposite departure at
each mark, proving \eqref{arr:eq-half}.
\end{proof}

This proves the uniqueness assertion of scan~71 under
the reading of (e) specified above. The two rules also
give a finite test at a fixed pair. Check agreement
of all prescriptions for each gap, fill a missing
bijection as in the proof, and check the product if
all gaps were prescribed. A successful product makes
the permutation a single cycle, since one trip through
the marks switches sheets. Agreement up to reversal
between different transversals, and compatibility
along edges, are separate requirements for abstract
data. For a realization, the two rotations correspond
to the two elements of \(\Omega(s)\) by the oriented
disk construction. The edge rule of
Proposition~\ref{arr:prop-comparison} then agrees
with the transport in Theorem~\ref{arr:thm-oriented}.
The last condition on the local system is left
unfinished on scan~71. The next question is existence of
a map realizing all the polygons. For a test independent
of these lift calculations see Theorem~\ref{arr:thm-realization}.

\paragraph{Finite checks of the two rules.}
\label{arr:par-transversal-checks}
Of the \(8778\) labeled nonpencil incidence systems
on three through seven lines counted
on p.~\pageref{arr:par-five-checks}, \(8505\) have at least
three vertices on every line. For each of these,
\path{code/verify_transversals.py} tests which pairs
the third comparison rule determines directly, then
takes the transitive closure at each vertex. The
remaining \(360\) comparisons all follow by moving
to another vertex as in the proof of
Proposition~\ref{arr:prop-comparison}. On at most six
lines the program also tries every cyclic order on
each transversal separately. Of \(70224\) choices of
vertex, transversal and order, \(45204\) leave one gap
without a witness and the others leave none.
These tests concern uniqueness. To check a realized
rotation the program orders tangent vectors by exact
determinants. On eleven straight-line arrangements
all \(6804\) prescriptions in \eqref{arr:eq-gap} agree
with that order.

\subsection{Comparison by signs and the effect of exchanging two edges}
\label{arr:sec-map-signs}

The proof of Theorem~\ref{arr:thm-map} in
\citep{arrHuaMO}, found with Claude, compares two chirotopes.
For the separate discussion of the skeleton see
\citep[\S44, pp.~217--218]{Hua2026}. For the earlier
Goodman--Pollack theorem on local equivalence of circular
sequences for straight lines see
\citet[Theorem~5.2.2, p.~6 of the author's file]{FelsnerGoodman2017C7}.
For another comparison, in the simple affine case
\citet[Lemma~2, p.~216, Lemma~1 in the preprint]{arrEppstein},
following Bose, Everett and Wismath, recovers the planar
embedding by adding a vertex at infinity and tracing
opposite edges at four-valent crossings. Here the
input already specifies the line polygons and permits
multiple crossings.

We give the sign calculation on the orientation sphere.
This will also let us measure the ambiguity when some
line polygons are bigons.

Give every line \(i\) a direction and carry the directions
across a proposed graph isomorphism. Use the same names
in the two graphs. Upstairs orient the sphere. The lift
of each line is a directed circle. Its positive side is
its left side. The antipodal map preserves the direction
on the circle and exchanges its sides.

Where \(i\) crosses \(j\), write \(P_{ij}\) for the lift
at which \(i\) enters the positive side of \(j\). There
is exactly one such lift, and \(P_{ji}=-P_{ij}\), since
interchanging the two directed curves reverses the local
crossing sign. Put
\[
  \chi(i,j,k)=\text{sign of the side of \(k\) at \(P_{ij}\)}.
\]
Use zero for concurrence. On the circle of \(i\) the
positive side of \(k\) extends from \(P_{ik}\) to
\(-P_{ik}\) in the forward direction. Hence interchanging
\(j,k\) changes the sign, too. This is the alternating
sign of a triple, in one of the two overall conventions
for a chirotope \citep[pp.~10--12]{rpRGZ7}.

\begin{lemma}\label{arr:lem-reorientation}
On a nonconcurrent triple let
\(p(i,j,k)=\chi'(i,j,k)\chi(i,j,k)\).
Then \(p\) is symmetric. It is \(+1\) exactly when
the proposed isomorphism preserves the compatible class
on that triple. For each fixed \(i\) there are signs
\(d^i_j\), \(j\ne i\), such that
\begin{equation}\label{arr:eq-row-factors}
                     p(i,j,k)=d^i_j d^i_k .
\end{equation}
\end{lemma}

\begin{proof}
From \(i\cap j\) follow \(i\) forward to \(i\cap k\),
then \(k\) to \(k\cap j\), then \(j\) back to \(j\cap i\).
If \(\chi=+1\), the first arc lifted from \(P_{ij}\)
ends at \(-P_{ik}=P_{ki}\). If \(\chi=-1\), it ends
at \(P_{ik}=-P_{ki}\). Applying this rule cyclically,
the lifted circuit ends at \(\chi^3 P_{ij}\). A compatible
circuit lifts closed, and interchanging an arc on
one line changes the final sheet, since that line is
one-sided. Thus the sign records compatibility. Taking
the ratio in the two graphs and using alternation proves
the first two assertions.

Lift the directed isomorphism of the two polygons on
\(i\) to their connected double covers, choosing either
lift. It takes \(P_{ij}\) to \(d^i_j P'_{ij}\) for
some sign \(d^i_j\). The cyclic order of the lifts is
preserved. The test for \(\chi(i,j,k)=+1\) asks whether
\(P_{ij}\) lies on the open forward arc from \(P_{ik}\)
to \(-P_{ik}\). Replacing either point by its antipode
reverses that test. This gives \eqref{arr:eq-row-factors},
even if other crossings coincide with one of these two.
Changing the chosen lift negates every \(d^i_j\) on
the row, leaving the products unchanged.
\end{proof}

If directions in the target were chosen independently,
let \(s_i\) record their changes from the transported
directions. Reversing any one line of a triple reverses
its sign. Thus the comparison of the two independently
directed chirotopes on row \(i\) is by
\(s_i \varepsilon^i_j\varepsilon^i_k\), with
\(\varepsilon^i_j=d^i_j s_j\). For concurrent triples
both entries vanish. This gives the rank-two comparison
without making a general-position assumption.

\paragraph{Reduction to signs.}\label{arr:par-hua-signs}
For four lines in general position, multiply the three
values of \(p\) involving one fixed line. Every factor
on the right of \eqref{arr:eq-row-factors} occurs twice.
All four such products are therefore one. Dividing
any two shows that all four signs are equal, hence
positive. Thus \(p=1\) on every triangle admitting
a fourth line missing its vertices.

For a triangle \(i,j,k\) with no such fourth line and
no bigonal lines in the full arrangement, choose \(x,y,z\)
through \(j\cap k,i\cap k,i\cap j\) respectively, as in
the first proof. Then \(y\) misses the vertices of
\(i,j,x\). Indeed it meets \(i,j\) at neither of their
crossings with \(x\) and misses \(i\cap j\). Likewise
\(z\) misses the vertices of \(i,k,x\). Now
\[
 p(i,j,k)=p(i,j,x)p(i,k,x)=1
\]
by the factorization at \(i\). This proves the theorem
again. In the language of chirotopes it gives precisely
reorientation by the \(s_i\). The answer \citep{arrHuaMO} distinguishes the
formal checks of the sign argument from the topological
passage to maps. Here that passage follows from the
triangle criterion.

\begin{corollary}\label{arr:cor-bigons}
Suppose an isomorphism of decomposed graphs is given,
except that the matching of the two edges on every
bigonal line is left free. The numbers of completions
and of those extending to maps are as follows.
\[
\begin{array}{l|r|r}
    & \text{graph} & \text{map}\\ \hline
 \text{no bigonal line} &1&1\\
 I_{p,q}\quad(p,q\geq2)&2&1\\
 I_{r+1}\quad(r\geq3)&2^r&2\\
 \text{three nonconcurrent lines}&8&4
\end{array}
\]
\end{corollary}

\begin{proof}
The families exhaust the possibilities by grouping the
lines at the ends of a bigonal line. Each interchange
changes \(p\) exactly on the triples containing that
line, by Lemma~\ref{arr:lem-parity}.

For two pencils joined by \(L\), choose two lines from
each pencil other than \(L\). The four are in general
position. Thus \(p=1\) on all nonconcurrent triples
omitting \(L\). For a line \(a\) in one pencil and
\(b,b'\) in the other,
\[
   p(a,L,b)\,p(a,L,b')=p(a,b,b')=1.
\]
Interchanging the pencils gives independence of \(a\)
as well. The common sign is made positive in just one
of the two matchings on \(L\).

For a near-pencil with secant \(C\), every nonconcurrent
triple has the form \(C,i,j\), and its sign is
\(d^C_i d^C_j\). Interchange the two edges on \(i\)
whenever \(d^C_i=-1\). This corrects all signs. The only
further change preserving them exchanges the two edges
on every pencil line simultaneously. Finally for three
lines there is just one parity condition, leaving four
choices.
\end{proof}

For the near-pencil this identifies exactly what is lost.
An individual exchange is a graph symmetry fixing the
vertices and line labels. Only the simultaneous exchange
of all the pairs, besides the identity, preserves the map.

\paragraph{Finite checks.}\label{arr:par-map-checks}
For fourteen straight-line arrangements,
\path{code/verify_arrangement_maps.py} compares the sign
test with direct preservation of the chamber boundaries.
Of \(1439\) automorphisms of the decomposed graphs, \(199\)
preserve the maps. For example, with six pencil lines
and one secant the two counts are \(768\) and \(24\).
There are twelve symmetries of the six vertices in order
on the secant, with \(64\) and \(2\) matchings respectively.
The program also checks the drawing of case~(I) by
rational parameters and tests \(216\) triples of auxiliary
lines for a coordinate triangle. With equations
\(2y=rz,\ 2z=sx,\ 2x=ty\), where \(r,s,t\) independently
take the values \(\pm1,\pm2,\pm3\), there are \(108\)
opposite cases, \(104\) cyclic cases and four concurrences.
\subsection{The four-line test for projective realization}
\label{arr:sec-euler}

Can we recognize the graphs that come from an arrangement?
At the end of cote~80, scan~55, Grothendieck suggests
simplifying (A1)--(A6) and suspects that one can dispense
with the Euler count \citep[scans~41--55, especially
(23) on scan~43]{GrothCote80}. The comparison
between fourth lines will suffice, with a single exception.

Take a finite nonempty family of polygons. Each edge belongs
to just one polygon, every two polygons meet at exactly one
vertex, and every vertex lies on at least two polygons.
Each polygon has at least three vertices. Call the polygons
lines, without implying any embedding. On a triple in
triangle position call a fourth line a \emph{witness} if
it misses the three vertices. It selects one of the two arcs
on each side by cutting it in its interior.

\begin{quote}
\textbf{Four-line test.} For each triangle, the selections
made by any two witnesses differ on an even number of sides.
\end{quote}

This is (A5) on scan~52, with the orientation induced by
the simple four-line arrangement of scan~51. Each witness
declares its own selection incompatible. The test says that
the declarations give the same parity class. It makes no
demand on a triangle without a witness. The earlier use of
the name (A5) on scan~50 concerns a bigon, excluded here.

\begin{theorem}\label{arr:thm-realization}
The polygons admit a realization by projective pseudolines
with exactly the given crossings and cyclic orders if and
only if they pass the four-line test and the incidence
structure is not the Fano plane. In that case the realized
map is unique up to a unique isomorphism over the polygons.
\end{theorem}

In particular the answer about (23) is affirmative for the
rules of scans~44--55. The Fano plane will fail (A2) itself.
The conclusion concerns topological lines. The distinction
from straight lines is visible in
Proposition~\ref{arr:prop-nine}.

\paragraph{The four-line test and projective orientations.}
\label{arr:par-cross-ratio}
The parity in the test is a cross-ratio sign. The relevant
criterion is due to Gel'fand, Rybnikov and Stone
\citep[Corollary~2, p.~27, and (CR6), p.~19]{arrGRS}.
The duality in their convention matters here.

Take the polygons as the elements of a simple rank-three
matroid \(N\). Its rank-two flats are the pencils \(H_v\)
of polygons through the vertices \(v\). Indeed, each pair
belongs to just one pencil and there are nonconcurrent triples.
Thus a pair can be completed to a basis precisely by adjoining
a polygon outside its pencil. Apply the criterion to
\(M=N^*\). Its circuits are \(C_v=E\setminus H_v\), where
\(E\) is the set of polygons. In the dimension convention
of \citet[p.~2]{arrGRS},
\[
 \dim_M\biggl(\bigcup_{v\in S}C_v\biggr)
   =2-\operatorname{rk}_N\biggl(\bigcap_{v\in S}H_v\biggr).
\]
Thus a line in the criterion consists of the circuits
corresponding to vertices on one polygon.

On such a polygon assign sign \(-1\) to
\(\psi(C_a,C_b\mid C_c,C_d)\) when the two pairs separate
each other, and \(+1\) otherwise. The pairs are disjoint.
A repetition within a pair gives \(+1\). This verifies
conditions (1)--(3), since exactly one pairing of four
distinct points alternates. For (4), fix \(a,b\) distinct
and give the two intervening arcs opposite signs. The value
of \(\psi\) is then the product of the signs at \(c,d\),
so the cyclic product for three such points is \(+1\).

Now take the first three circuits in (CR6). Their vertices
are pairwise joined by polygons, with no polygon common to
all three. They are the corners of our triangle. The next
three circuits select a vertex in the interior of each
side arc on one common polygon, and the last three do the
same on a second polygon. These are precisely the two
witnesses, allowing the harmless case of a repeated witness.
Condition (5) multiplies the three separation signs to
give \(+1\). A common cut on one side contributes \(+1\).
In the notation of \citet[\S1.3, p.~9, and Theorem~2.5,
p.~12]{arrBLZ}, take \(J=\varnothing\) in (R4) for \(N\),
with \(e_1,e_2\) the witnesses and \(e_3,e_4,e_5\) the
sides. The four required bases in each factor express
exactly that the witnesses miss the corners.

The minor exclusion in the corollary has a simple meaning.
In \(N\) the dual Fano matroid has too high a rank, and
any Fano minor must be a restriction, since contracting
a nonloop lowers the rank. The two exclusions are interchanged
by duality. In the absence of a Fano restriction the
corollary therefore gives a reorientation class, which we
dualize back to \(N\). On each polygon the separation signs
recover the cyclic order up to reversal. Indeed, cutting at
any one vertex turns separation from that vertex into
betweenness on the remaining ones.

We give a direct proof below. It shows in particular why
a system properly containing a Fano configuration already
fails the test, and it identifies the face count asked for
on scan~55 (Corollary~\ref{arr:cor-euler}).

The necessity of the test follows from the unvisited
chamber in Theorem~\ref{arr:thm-map}. The obstruction on
p.~\pageref{arr:par-seven} excludes the Fano plane.
For sufficiency we work in the other direction from the
comparison by signs in Section~\ref{arr:sec-map-signs}.
In the treatment of the skeleton in
\citep[\S44, pp.~217--218]{Hua2026}, the Euler characteristic
is given in the map argument and the sign argument compares
chirotopes. Here we have to construct a chirotope. The key
is an identity on one line at a time. We first use it on
small configurations that we can draw, then prove it on
the given polygons, including at a pencil.

\paragraph{The sign on a row.}\label{arr:par-row}
Direct each line separately. Write \(ij=i\cap j\).
On a triangle whose compatibility is known, set
\(\chi(i,j,k)=+1\) if the three forward arcs
\[
           ij\xrightarrow{i}ik\xrightarrow{k}jk
                         \xrightarrow{j}ij
\]
are compatible, and \(-1\) otherwise. Use zero for
concurrences and repetitions. Interchanging two indices
reverses all three paths, so the sign is alternating.
For three distinct marks \(ij,ik,i\ell\) let
\(\epsilon_i(j,k,\ell)\) be \(+1\) if they occur in
that cyclic order on \(i\), and \(-1\) otherwise.
The identity we need is
\begin{equation}\label{arr:eq-row-order}
 \chi(i,j,k)\chi(i,k,\ell)\chi(i,\ell,j)
                  =\epsilon_i(j,k,\ell).
\end{equation}

It holds in any realization. Indeed take the lifts
\(P_{ij},P_{ik},P_{i\ell}\) of
Lemma~\ref{arr:lem-reorientation}. Changing any one to
its antipode in the three arc tests reverses two signs.
Thus for a positive cyclic order we may put the three
lifts in the indicated order in one open half of the
covering circle. The signs are then \(-,-,+\).
Interchanging two marks gives the other order.

It follows at once that \eqref{arr:eq-row-order} holds
when \(j,k,\ell\) are not concurrent. The three marks on
\(i\) are distinct, so the four lines are simple.
On suppressing other crossings each line has just three
vertices. We can match these polygons to four straight
lines, carrying along all directions. Each triple has
the remaining line as a witness, hence has the required
sign.

We will also use cancellation. On four distinct marks
of one row, any three of the four instances of
\eqref{arr:eq-row-order} imply the fourth. Indeed divide
each pair sign \(\chi(i,j,k)\) by the sign which is
\(-1\) when \(ij\) precedes \(ik\) after cutting the
row at an unmarked point, and \(+1\) otherwise.
The divisors satisfy the identity by inspection.
The ratios are symmetric, and each occurs twice in the
product of the four tests.

\paragraph{Triangles without witnesses.}\label{arr:par-six-model}
Let \(L_1,L_2,L_3\) be the sides of such a triangle, with
\(A_r\) opposite \(L_r\). Every further line passes through
exactly one vertex. At each \(A_r\) choose a further
line \(a_r\), possible since otherwise \(L_r\) would be
a bigon. Put \(\alpha_r=a_r\cap L_r\).
We claim that the six polygons with all other crossings
suppressed admit a straight model.

For concurrent auxiliaries this is the complete quadrangle.
Otherwise consider the triangle \(a_1,a_2,a_3\). All
three \(L_r\) are witnesses. Compared with the arcs
containing \(A_1,A_2,A_3\), the selection by \(L_r\)
replaces just the mark \(A_r\) by \(\alpha_r\).
Its arc changes precisely when these two marks are
opposite in the four-cycle on \(a_r\). Thus either
all three pairs are opposite or none is.

In the latter case write \(r\to s\) if \(a_r\cap a_s\)
is opposite \(A_r\) on \(a_r\). For distinct \(r,s,t\)
apply the test to \(L_r,a_r,a_s\) with witnesses
\(L_s,a_t\). Both meet \(L_r\) at \(A_t\).
On \(a_r\) they cut different arcs just when
\(A_r\) and \(a_r\cap a_t\) are opposite. On \(a_s\)
they cut different arcs just when \(\alpha_s\) and
\(a_s\cap a_t\) are opposite, equivalently when
\(A_s\) and \(a_s\cap a_r\) are opposite. Hence
\[
                         r\to t\quad\Longleftrightarrow\quad s\to r .
\]
This forces a directed three-cycle.

For explicit models take the coordinate sides
\(X_1=0,X_2=0,X_3=0\) and
\[
           a_r:\quad X_{r+1}=t X_{r+2}\qquad(r\bmod 3).
\]
On \(a_1\) the coordinates \(X_1/X_3\) of
\(A_1,\alpha_1,a_1\cap a_2,a_1\cap a_3\) are
\(\infty,0,1/t,t^2\). The middle of the three finite
values is opposite \(\infty\). Thus \(t=-1\) realizes
the three opposite pairs, \(t=2,1/2\) realize the two
cycles, and \(t=1\) gives concurrence. This specifies
all the polygons, since the base sides are triangles
and opposite pairs determine a four-cycle.

Use the model to assign the missing compatibility.
To see that two choices retaining \(a_1\) agree, use
\eqref{arr:eq-row-order} on \(L_1\) with
\(L_2,L_3,a_1\). Of the three signs, the two involving
\(a_1\) are already fixed by the test. Indeed
\(L_1,L_2,a_1\) have witness \(a_2\), and
\(L_1,L_3,a_1\) have witness \(a_3\).
The order of the three marks on \(L_1\) is fixed too.
This forces the remaining sign. The same argument works
with any one auxiliary retained, so we can change the
choices one at a time. This proves both the pattern and
the independence in (A6), even comparing a concurrent
choice with a nonconcurrent one. The signs agree with
the arc prescription by the chamber argument in
Section~\ref{arr:sec-auxiliary}.

\paragraph{Three lines through a point.}\label{arr:par-star-row}
It remains to prove \eqref{arr:eq-row-order} when
\(j,k,\ell\) meet at \(s\) off \(i\). Write
\(P=ij,\ Q=ik,\ R=i\ell\).
If some line \(h\ne i\) misses \(s,P,Q,R\), use the
three triples \((j,k,h)\), \((k,\ell,h)\), \((\ell,j,h)\)
on row \(i\). Each has already been treated by the
simple four-line argument. Cancel to obtain the result.

Suppose then that every line other than \(i\) missing
\(s\) cuts \(i\) at one of \(P,Q,R\). At least two of
these marks occur. For example, if all these
cuts were at \(P\), the only vertices of \(j\) would
be \(s\) and \(P\).
If exactly two occur, say \(P,Q\), the triangle
\(i,j,k\) has no witness. Use its six-line model with
\(\ell\) at \(s\) and any two of the indicated lines
at \(P,Q\). The row identity holds in that model,
with precisely the three assigned signs.

If all three marks occur and a fourth line \(m\)
passes through \(s\), use the triples \((j,k,m)\),
\((k,\ell,m)\), \((\ell,j,m)\). For the first triple a
line through \(R\) missing \(s\) provides the line
\(h\) of the first case. Use \(P,Q\) for the other
two and cancel once more.

\paragraph{The remaining seven lines.}\label{arr:par-fano-test}
Exactly three lines pass through \(s\). Choose \(x,y,z\)
through \(P,Q,R\), respectively, different from \(i\)
and missing \(s\). For a line \(d\) write
\[
 [A,B\,;\,C,D]_d =
 \begin{cases}
 -1&\text{if \(C,D\) lie on different arcs of \(d\) cut at \(A,B\),}\\
 +1&\text{otherwise.}
 \end{cases}
\]
Here \(A\ne B\), neither is \(C\) or \(D\), and \(C=D\)
is allowed.
A line in a slot denotes its intersection with \(d\).
Separation is symmetric in the two pairs for four
distinct points. Set
\[
 D_j=[s,P\,;\,y,z]_j,\qquad
 D_k=[s,Q\,;\,x,z]_k,\qquad
 D_\ell=[s,R\,;\,x,y]_\ell .
\]

Take \(P,Q,R\) in positive order by interchanging two
names if necessary. Take \(z\) as witness for \((i,j,k)\), \(x\) for
\((i,k,\ell)\) and \(y\) for \((i,\ell,j)\). In each forward circuit
the arc on \(i\) misses the witness mark. This one
change from the incompatible selection cancels its
minus sign. On \(j\) the two circuits use opposite
arcs between \(s\) and \(P\), so the product of their
two comparison signs is \(-D_j\). The same holds on
\(k,\ell\). Hence the left side of
\eqref{arr:eq-row-order} is \(-D_jD_kD_\ell\).

Suppose first that \(\ell,x,y\) are not concurrent.
Compare the witnesses \(y,z\) on \(j,\ell,x\), and
\(x,z\) on \(k,\ell,y\). Indeed \(y,z\) miss \(s,P,\ell\cap x\), and
\(x,z\) miss \(s,Q,\ell\cap y\). The four-line test gives
\begin{align*}
 D_j\,[s,x\,;\,y,R]_\ell\,[P,\ell\,;\,y,z]_x &=1,\\
 D_k\,[s,y\,;\,x,R]_\ell\,[Q,\ell\,;\,x,z]_y &=1.
\end{align*}
The last factors have product \(+1\). For concurrent
\(x,y,z\) each is \(+1\). Otherwise compare \(i,\ell\)
as witnesses on \(x,y,z\). They cut \(z\) at the same
point \(R\), and on \(x,y\) symmetry of separation
gives just the last factors above. On \(\ell\), exactly
one of the three pairings of its four marks separates.
Thus the two middle factors have product \(-D_\ell\).
Multiplying the equations gives \(D_jD_kD_\ell=-1\),
as required.

\Needspace{10\baselineskip}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \offset/\p/\q/\r/\lab in
 {0/x/R/y/{D_\ell},4.4/y/x/R/{[s,x\,;\,y,R]_\ell},8.8/x/y/R/{[s,y\,;\,x,R]_\ell}}{
\begin{scope}[xshift=\offset cm]
 \draw (0,0) circle (.91);
 \draw[ivblue,very thick] (0,.91)--(0,-.91);
 \draw[thick,dashed] (-.91,0)--(.91,0);
 \foreach \a/\u/\pos in {90/s/above,0/\p/right,270/\q/below,180/\r/left}
   \fill (\a:.91) circle (1.3pt) node[\pos]{\(\u\)};
 \node at (0,-1.7) {\(\lab=-1\)};
\end{scope}}
\end{tikzpicture}

\small The three possible orders on \(\ell\), up to reversal.
The chords join opposite marks. Below each circle is the
unique negative factor for that order.
\end{center}

We can permute the names. The only case left is that
\((\ell,x,y)\), \((j,y,z)\), \((k,z,x)\) are concurrent triples
for \emph{every} choice. Fixing \(y\) then fixes \(x\)
as the line through \(P\) and \(\ell\cap y\), which are
distinct. Cyclically all choices are unique. These seven
lines exhaust the system, with the following seven
vertices accounting for all pairs.

\Needspace{14\baselineskip}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\coordinate (s) at (0,{2.4*sqrt(3)});
\coordinate (P) at (-2.4,0);
\coordinate (Q) at (2.4,0);
\coordinate (T) at (-1.2,{1.2*sqrt(3)});
\coordinate (U) at (1.2,{1.2*sqrt(3)});
\coordinate (R) at (0,0);
\coordinate (W) at (0,{.8*sqrt(3)});
\draw[thick] (s)--node[above left,pos=.25]{\(j\)}(P)
 --node[below,pos=.26]{\(i\)}(Q)--node[above right,pos=.75]{\(k\)}(s);
\draw (s)--node[right,pos=.18]{\(\ell\)}(R)
      (P)--node[above left,pos=.23]{\(x\)}(U)
      (Q)--node[above right,pos=.23]{\(y\)}(T);
\draw[very thick,ivblue] (W) circle ({.8*sqrt(3)});
\node[ivblue] at (.36,2.95) {\(z\)};
\foreach \u/\pos in {s/above,P/below left,Q/below right,R/below,T/above left,U/above right}
 \fill (\u) circle(1.7pt) node[\pos,inner sep=2pt]{\(\u\)};
\fill (W) circle(1.7pt);
\node at (.31,1.94) {\(W\)};
\node[anchor=west] at (3.15,1.96){
\(\begin{array}{c|l@{\qquad}c|l}
s&j,k,\ell&T&j,y,z\\
P&i,j,x&U&k,z,x\\
Q&i,k,y&W&\ell,x,y\\
R&i,\ell,z&&
\end{array}\)};
\end{tikzpicture}

\small Incidences of the Fano plane. Only the seven dots
are vertices. The circle represents the line \(z\).
\end{center}

Every triangle here has exactly one witness. Indeed of
the other four lines, three go through the three vertices,
one at each. So (A5) holds. But now \(D_j=D_k=D_\ell=1\),
and the row product is \(-1\). In terms of (A2), scans~46--47,
the successor from \(j\) to \(k\) at \(s\), read on \(i\),
multiplies departure signs by \(-\chi(i,j,k)\). The minus
comes from taking the path on \(k\) \emph{out} of \(s\)
instead of into it in the forward circuit. Thus after
three steps the multiplier is \(+1\). The two departures
have failed to interchange.

\paragraph{From the row identity to a projective plane.}
\label{arr:proof-realization}
We finish the proof of Theorem~\ref{arr:thm-realization}.
We have an alternating sign \(\chi\) satisfying
\eqref{arr:eq-row-order} on every row. The passage to
an oriented matroid uses both axioms (CHI1) and (CHI2)
of \citet[\S7.2.3, p.~10]{rpRGZ7}. It is important here
that some entries can vanish.

The support consists of the ordered bases of a rank-three
matroid. Indeed, nonconcurrent triples exist, and to exchange
an element of such a triple keep its other two lines. Some
member of any second basis misses their meeting point, so
if the removed line was outside the second basis we have
the required exchange. Every pair of distinct lines belongs
to a basis since some line misses their intersection.

Fix \(i\). Give the marks on the cut row increasing real
coordinates \(t_j\), equal precisely at coincident marks
\(ij\). For two different marks set
\[
        d_{jk}=\chi(i,j,k)/\operatorname{sign}(t_j-t_k).
\]
Indices at a common mark form one part of a complete
multipartite graph. The edge signs \(d_{jk}\) are symmetric
with product \(+1\) on every triangle, by
\eqref{arr:eq-row-order}. Thus
\(d_{jk}=u_j u_k\) for vertex signs \(u_j\).
To see this, fix \(a\), put \(u_a=1\), and take
\(u_j=d_{aj}\) outside its part. Triangles with \(a\)
give the formula on all edges there. For another \(b\)
in the part of \(a\), the quantity \(d_{bj}u_j\) is
constant along each outside edge by the triangle with
\(b\). The outside graph is connected since at least
two parts remain. Take this constant as \(u_b\).
Compare the cut argument in
\citep[\S44, pp.~217--218]{Hua2026}.

Consequently \(\chi(i,j,k)\) is the sign of the determinant
of the columns \(u_j(t_j,1)^{\mathsf T}\),
\(u_k(t_k,1)^{\mathsf T}\), also for coincident marks.
Write \([ab]\) for the corresponding determinant.
Since
\[
                  [ab][cd]-[ac][bd]+[ad][bc]=0,
\]
the three signed terms are either all zero or include
both signs. This is (CHI2) with common index \(i\).
We have proved the chirotope axioms without seeking a
single system of vectors in three dimensions.

Apply the topological representation theorem of
\citet[Theorem~20, pp.~225--227, and the rank-three
discussion following its corollary]{arrFolkmanLawrence}.
We use the formulation with signed cells in
\citet[pp.~6--7, 9--12]{rpRGZ7}. Since every pair extends
to a basis there are no loops or parallel elements.
We obtain projective pseudolines with a choice of positive
side on each lifted circle in the sphere. The sign vectors
of the vertices upstairs are the cocircuits. They are
the rows
\[
                    \bigl(\chi(i,j,k)\bigr)_k,\qquad i\ne j.
\]
Here one takes the nonzero rows in the chirotope-to-cocircuit
formula on p.~11, as required by (CC0) on p.~9. A repeated
index \(i=j\) would give the zero vector. Every distinct
pair in our application gives a nonzero row. Its zero
coordinates name exactly the lines through \(ij\). Thus
incidences agree, including at a multiple vertex.

There are two more things to check. Orient the sphere and
direct the circles with positive side on the left. The
direction descends, since the antipodal map reverses
the sphere orientation and exchanges the two sides.
At the lift \(P_{ij}\) where \(i\) enters the positive
side of \(j\), the geometric signs are
\(\delta_{ij}\chi(i,j,k)\) for one sign \(\delta_{ij}\)
independent of \(k\). Indeed the row displayed above and
its negative describe the two lifts of this intersection.
By alternation of both sign functions the three pairs in
any basis have the same \(\delta\), in either order. For
fixed \(i\) the multipartite graph just used is connected,
so this sign is independent of \(j\). Symmetry makes it
global. If it is negative, reverse the sphere orientation
and all circle directions, keeping the positive sides.
This exchanges the two lifts selected at every crossing.

Now the signs agree. Their products in
\eqref{arr:eq-row-order} recover the directed order of
\emph{every} triple of distinct marks on \(i\), hence
the prescribed polygon. By Lemma~\ref{arr:lem-reorientation}
the forward circuits give exactly the assigned compatibility.
This proves existence, and Theorem~\ref{arr:thm-map}
gives uniqueness over the polygons.
\hfill\(\square\)

\begin{corollary}\label{arr:cor-euler}
For the polygons above, conditions (A1)--(A6) of
scans~44--55 give a map with \(V-E+F=1\).
\end{corollary}
\begin{proof}
Use (A5) of scan~52, (A6) with the complete quadrangle
of scans~54--55, and the successor prescription of
scans~46--47 for (A2). Condition (A2) excludes the
Fano plane. The theorem supplies a projective realization with
the prescribed triangles. The construction in
Theorem~\ref{arr:thm-oriented} now recovers its actual
rotations and transports. In particular every edge has
a common transversal at its ends, obtained from another
line through a third vertex of its polygon. Thus the
disks and bands in the Euler test on
p.~\pageref{arr:par-euler} give exactly this projective
map on filling the boundary circles. This also proves
the remaining independence conditions.
\end{proof}

\paragraph{Counting the small inputs.}\label{arr:par-euler-check}
The following check starts with abstract incidences and
traces faces without using the representation theorem.
Lines are labeled. At each line we identify orders related
by rotation or reversal.
\[
\begin{array}{r|r|r|r}
 \text{lines}&\text{polygon systems}&\text{pass (A5)}
                  &\text{pass also (A2) at triple points}\\ \hline
 4&1&1&1\\
 5&333&42&42\\
 6&4\,019\,304&3\,312&3\,312\\
 7&3\,671\,155\,342\,560&511\,320&511\,290
\end{array}
\]
To reproduce the table, list the vertices of multiplicity
at least three as subsets of the lines using each pair
at most once. Add a double vertex for each unused pair.
Exclude polygons of size below three. For each incidence
type use one labeling and weight by the number of distinct
labelings. A line with \(b\) vertices gives \((b-1)!/2\)
orders. The large first column of counts need never be
listed in full. As soon as the orders on a triangle are
given one can discard a partial choice failing (A5).

In \path{code/verify_euler_turns.py} each side records
which witnesses lie on a fixed arc. Complement its bits
if necessary to make the first bit zero. The three
lists must then sum to zero modulo two. This permits
lookup of the allowed third rows using the first two.
For each surviving input the program checks the auxiliary
choices and computes the successors. The thirty failures
in the last step are the labeled Fano planes. Indeed their
seven lines can be indexed by the nonzero elements of
\(\mathbb F_2^3\), with concurrent triples summing to
zero. A permutation preserving these triples extends by
zero to an additive bijection, giving
\(7!/(7\cdot6\cdot4)=30\) labelings. In all other
surviving cases the program checks the row products
and transport comparisons. It follows each directed
edge with each local orientation across the band and
takes the successor at the other end. This counts every
face twice, once in each direction, and gives \(F=E-V+1\)
throughout.

\paragraph{What changes for a bigon?}\label{arr:par-grid-test}
For existence the four-line test still suffices if some
line \(C\) has just two vertices \(P,Q\). In fact every
system of this kind passing the test has a straight
realization. Here we retain the pairwise incidence
assumptions of Theorem~\ref{arr:thm-realization} and allow
two-edge polygons. The freedom to match their edges is
described in Corollary~\ref{arr:cor-bigons}.

Write \(A_1,\ldots,A_p\) for the other lines through
\(P\), and \(B_1,\ldots,B_q\) for those through \(Q\).
These exhaust the lines and \(p,q\ge1\). Cut each \(A\)
at \(P\) to obtain a linear order of the \(B\)'s up to
reversal. The criterion is that all these orders agree,
and likewise with the roles interchanged.

Indeed, consider the triangle \(A_r,A_s,B_j\).
Any \(B_h,B_k\) with distinct indices different from \(j\)
are witnesses. They cut the same arc on \(B_j\), at \(Q\).
On \(A_r\) they cut different arcs precisely when \(B_j\)
is between \(B_h\) and \(B_k\) in the linear order.
The test gives the same answer on \(A_s\).
Betweenness determines the order up to reversal. Take
one of the two ends, characterized by never being between
two others, and compare each pair by its order from that
end. For one or two entries there is only one order up to
reversal anyway.

Thus we may draw the \(A\)'s as horizontal lines and the
\(B\)'s as verticals in the two common orders. Take \(C\)
as the line at infinity. Conversely this grid realizes the
polygons whenever the orders agree, and any realization
passes the test by the same four-line argument as before.
For fixed labeled pencils put \(b(n)=\max(1,n!/2)\).
Of the \(b(q)^p b(p)^q\) choices of vertex orders,
\(b(q)b(p)\) pass. For instance two pencils of four give
\(144\) out of \(429\,981\,696\). The check in
\path{code/verify_pencil_orders.py} treats the two families
of order comparisons independently for \(p+q\le8\).
\section{Six ways of distinguishing a line}
\label{arr:sec-affine}

A projective arrangement can lose a mark in two ways.
One can forget which line was marked, or erase the line
itself. The diagram on the first leaf of cote~80 calls
the two maps \(\beta\) and \(\beta'\)
\citep[scans~3--8, manuscript pp.~1--6]{GrothCote80}.
The distinction matters even for six simple lines.
We will obtain four classes after forgetting, just one
after erasing, and six before doing either.

\subsection{The fibers of the two maps}\label{arr:sec-forget}
For a fixed arrangement \(\Sigma\) of \(n+1\) lines the
fiber of \(\beta\) on isomorphism classes is
\[
                 \Sigma/\operatorname{Aut}(\Sigma).
\]
Indeed two choices of the marked line give isomorphic
objects exactly when a symmetry takes one line to the
other. For \(\beta'\) fix instead an arrangement of
\(n\) lines. The fiber consists of the ways of adding
a line, up to homeomorphisms carrying the old arrangement
to itself. This allows a permutation of the old lines.
Chapter~\ref{rp:chapter} also considers a finer question
in which the old lines have fixed names.

Both maps are onto, including on simple arrangements.
For \(\beta'\), draw the new line in a narrow Möbius
band about an old member \(L\). Take the central circle
as \(L\). Around each vertex on \(L\), the other branches
can be drawn as straight diameters of a small disk, by
matching their cyclic order. Continue the new line just
to one side of \(L\) across that disk. It meets each
of these branches once, in distinct points. Join these
short pieces along the bands between the disks. A single
change of side in one gap closes the curve, by the
half twist, and gives its one crossing with \(L\).
The resulting section of the band is one-sided and
misses every old vertex. This answers the question mark
on scan~3. The same construction works for a pencil.
If there is only one old line, choose the change of
side anywhere on it.

\subsection{The three kinds of marking}\label{arr:sec-pinning}
For the numerical examples take the stable chord systems
of scans~4--8, that is, simple arrangements. Otherwise
even four nonparallel straight lines in an affine chart
could all meet at one point, in addition to the simple
case. Let \(n\geq3\). Call the distinguished line
\(\Delta\). Cutting along it gives a disk with \(n\)
arcs, each pair crossing once. On its boundary are
\(2n\) endpoints in cyclic order. The two ends of each
arc separate those of every other arc, so exactly \(n-1\)
endpoints lie between them in either direction. They
are opposite. Conversely identify antipodes on the
boundary and retain the image circle as \(\Delta\).
A choice of parametrization gives the same map up to
isomorphism, since one can interpolate on the boundary
intervals and extend over the faces.

Write \(S\) for the labeled \(2n\)-gon of endpoints
and \(I_0\) for the quotient \(n\)-gon. Consider one
unlabeled type with the line \(\Delta\) distinguished.
Let \(N\) be the order of its group of map symmetries
preserving \(\Delta\) setwise. The numbers of distinct
markings up to isomorphism are
\begin{equation}\label{arr:eq-marking}
\begin{array}{l|c}
\text{marking} &\text{number}\\ \hline
 \text{all arcs named by an arbitrary set of \(n\) letters}&n!/N\\
 \text{arcs named in the prescribed polygonal order of \(I_0\)}&2n/N\\
 \text{boundary vertices named in the polygonal order of \(S\)}&4n/N .
\end{array}
\end{equation}
The polygonal order allows reversal. A symmetry fixing
the arc names fixes every line, hence every vertex and
edge since the arrangement is simple with at least four
lines. It is the identity by Theorem~\ref{arr:thm-map}.
Thus the action on each set of markings is free.
The three numerators count all bijections in the first
case and the two dihedral groups in the others. In
particular each fixed polygonal naming has just two
boundary lifts, exchanged by the half turn. The distinction
between the actions of these two dihedral groups is
needed in reading the example at the foot of scan~7.

\begin{theorem}\label{arr:thm-affine}
For simple arrangements with a distinguished line
\(\Delta\), the counts under the indicated conventions
are as follows.
\[
\begin{array}{c|r|r|r|r|r}
 n & \text{sweep words} & S\text{ fixed} & I_0\text{ fixed}
   & \Delta\text{ only} &\text{all }n+1\text{ lines unmarked}\\ \hline
 3&2&2&1&1&1\\
 4&16&8&4&1&1\\
 5&768&62&31&6&4
\end{array}
\]
Every boundary marking in this table has a straight-line
realization with slopes \(0,1,\ldots,n-1\).
\end{theorem}

For comparison, the first two columns of counts are
\(A_n,B_n\) in \citet[\S\S8--9, table after (9.1)]{arrKnuth},
and the last is \(E_{n+1}\). Knuth's \(D_n\) distinguishes
a complementary cell. The simple Euclidean and projective
counts in \citet[Table~5.6.1, p.~22]{FelsnerGoodman2017C7}
likewise give \(2,8,62\) on \(n\) wires and \(1,1,4\)
on \(n+1\) projective lines. We explain the intermediate
quotient and give a small enumeration independent of the
general wiring theorem
\citep[Theorem~5.1.4, p.~3]{FelsnerGoodman2017C7}.

\begin{proof}
Number the endpoints \(0,\ldots,2n-1\) in order.
On wire \(i\) read from \(i\) to \(i+n\) and record
the row \(R_i\) of the other wires in order of crossing.
The rows classify the pinned disks. Indeed they give
the edges on every wire. At a crossing the four germs
alternate, and the order of their four boundary endpoints
specifies the rotation since the four paths out to these
endpoints are disjoint except at the crossing. Thus we
can trace each face in the oriented disk and extend the
edge matching across the faces. Conversely the markings
force the directions in which each row is read.

\emph{Bounding the number of tables.}
For each \(i<j<k\), on each of the three wires look at
the order of the other two. Either all three orders are
increasing or all three are decreasing. To see this,
cut along \(i\). The starts of \(j,k\) lie on one side,
their ends on the other. If \(j\) meets \(i\) first,
the two initial arcs have nonalternating ends and
cannot cross just once. The crossing of \(j,k\) is
therefore after their crossings with \(i\). In the
opposite order it comes before both. This proves the
rule.

Choose one bit per triple. It specifies every pairwise
comparison on every row. Keep the table only if each
row is a total order. For an explicit count, give each
entry one point for each entry preceding it. A row is
a total order exactly when its scores are distinct.
Indeed the scores must then be \(0,\ldots,n-2\). Remove
the first entry, subtract one from all remaining scores
and induct.

For \(n=5\) fix the first row \(R_0\), which leaves
only the four bits on \(123,124,134,234\) to test.
Here are the numbers passing the score test on the
other four rows. Reversing all rows gives the other
half of the list.
\[
\begin{array}{c|rrrrrr}
 R_0&1234&1243&1324&1342&1423&1432\\ \hline
 \text{tables}&8&3&3&2&2&2\\[2pt]
 R_0&2134&2143&2314&2413&3124&3214\\ \hline
 \text{tables}&3&1&2&1&2&2
\end{array}
\]
Thus there are at most \(62\) tables. For four wires
the first rows \(123,132,213\) give \(2,1,1\), respectively,
and again one doubles. Three wires give the two values
of their only bit.

\emph{Realizations and boundary orbits.}
Take straight lines \(y=ix+b_i\), with \(b_0=b_1=0\),
in a chart with \(\Delta\) at infinity. Read each line
from left to right. Far to the left the lines run from
top to bottom in increasing order of slope. To get
\(R_i\) sort the other indices by the numbers
\[
                        \frac{b_i-b_j}{j-i}.
\]
An endpoint symmetry \(g(e)=a+\epsilon e\bmod 2n\)
sends wire \(i\) to \(g(i)\bmod n\). Replace each
entry \(j\) in its row by \(g(j)\bmod n\), and reverse
the resulting row if the representative of \(g(i)\)
is at least \(n\). This last step records the change
of starting end.

For \(n=3,4\) take the remaining intercepts to be
\((-1)\) and \((-1,-3)\), respectively. The rule gives
orbits of sizes \(2,8\) with stabilizers of orders \(6,2\).
For \(n=5\) the following is the complete calculation.
The column \(h\) gives the boundary orbit size and \(N\)
its stabilizer order. The letter tells which projective
type remains when the mark on \(\Delta\) is forgotten.
\begin{equation}\label{arr:eq-six-types}
\begin{array}{r|r|c|r|r|c}
 (b_2,b_3,b_4)&\text{one sweep}&R_0&h&N&\text{type}\\ \hline
 (-1,-3,-6)   &1213214321&1234&10&2&A\\
 (-1,-5,-8)   &1213243212&1234&20&1&B\\
 (-5,-16,-22) &1213432132&1234&10&2&C\\
 (-3,-5,-10)  &1232124321&1234&10&2&B\\
 (-7,-11,-18) &1232143213&1234&10&2&C\\
 (-11,-13,-26)&1321343213&1324& 2&10&D
\end{array}
\end{equation}
For each row of this display, applying the rule to
the twenty pairs \((a,\epsilon)\) gives \(h\) different
tables. Their lexicographically least tables are the
ones given by the intercepts themselves. They are
distinct and the sizes sum to \(62\), attaining the
upper bound.

There is a distinction between realizing a boundary
orbit and realizing every table with the slopes in the
specified order. Here is a reproducible check of the
latter. For each triple \(i<j<k\) compare the crossings
on \(i\) by the sign of
\[
        (k-j)b_i+(i-k)b_j+(j-i)b_k .
\]
This is the sign of the first abscissa minus the second.
For each choice of signs take the normals of these
forms on the three coordinates \(b_2,b_3,b_4\), padding
with zeros for fewer lines. Include the three coordinate
normals. Cross every two nonparallel normals. Retain
both directions of each resulting line, once each, as
primitive integer vectors. Sum those vectors satisfying
all the chosen \emph{weak} sign inequalities, then use
the first \(n-2\) entries as intercepts. Discard ties
on any wire. Sorting the crossings gives \(2,8,62\)
distinct tables respectively. Only the resulting strict
inequalities matter for this check.

\emph{Sweep words.}
A digit \(j\) in the display exchanges positions \(j,j+1\)
numbered from one, starting with the wires in increasing
order. It specifies a sweep of the crossing table.
For a given table start with no events used. At each step
take a pair for which each is next on the other's row.
Swap them, striking off both entries. They are adjacent
in the current order. Indeed on restriction to any
third wire the three events are forced into one of
the two possible orders of three swaps. At the proposed
event the third wire cannot be between the pair.
Their mutual crossing has not yet been used. Every
complete sweep ends with the order reversed. Counting
one at a finished table and otherwise summing over the
possible next pairs gives \(2,16,768\) sweeps in all.
A sweep determines its rows, and commutations of disjoint
swaps account for every ambiguity. To pass between two
sweeps of one table move the first event of the second
sweep to the front of the first. All events it passes
are disjoint from it, by their order on each wire.
Continue on the remaining events. This explains the
comparison with Knuth's reflection networks.

\emph{Forgetting the line.}
Give \(\Delta\) the label \(n\) and cyclic order
\((0,\ldots,n-1)\). On line \(i\) take \((n,R_i)\)
cyclically. A permutation of the \(n+1\) labels must
carry each cycle to the corresponding cycle up to
rotation and reversal. This test suffices by
Theorem~\ref{arr:thm-map}. Testing all \(6!\) permutations
in the last case gives
\[
\begin{array}{c|c|c|c}
\text{type}&|\operatorname{Aut}|&
 \text{sizes of the line orbits}&
 \text{orders of the line stabilizers}\\ \hline
 A&12&6&2\\
 B&4 &4,\ 2&1,\ 2\\
 C&6 &3,\ 3&2,\ 2\\
 D&60&6&10
\end{array}
\]
In particular the fiber sizes for \(\beta\) are
\(1,2,2,1\). With four or five projective lines there
is just one type, with transitive group of order \(24\)
or \(10\). The formula for the middle column of counts
follows by dividing the pinned counts by two as in
\eqref{arr:eq-marking}. All the finite steps are given
in \path{code/verify_affine_orders.py}.
\end{proof}

\subsection{Where can one put the sixth point?}
\label{arr:sec-sixth-point}

In the dual plane one can see all six rows
of~\eqref{arr:eq-six-types} at once. Fix five points
with no three collinear. Draw their ten joining lines.
The sixth point may move anywhere off these lines.
Dualizing, we are placing one new straight line
without moving any of the five old ones.

This is the construction of the \(31\) regions and six
orbits in \citet[\S2.2, p.~5, Fig.~3]{arrFZ}. It gives
a reading of two counts on cote~80
\citep[scans~57--59, sheets~56--58]{GrothCote80}.
The first drawing has five marked multiple points.
The ten joins are also visible in the redrawing
of sheet~56 by Claude Fable~5.2. The last
drawing lists six types. We will recover the counts
and identify the possible correspondences without
assuming an identification of individual strokes
across the two drawings.

Each of the five points is quadruple. The remaining
intersections are double, one for each of the three
pairings of each four-set. Indeed joins meeting away
from the five points must use disjoint pairs, and
three such pairs would take six points. Thus
\[
 V=5+15=20,\qquad E=4\cdot5+2\cdot15=50,\qquad
 F=1+E-V=31 .
\]
The five points lie on a nonsingular conic by the
proof of Proposition~\ref{arr:prop-five-line-cells}.
Move them on a circle, keeping their cyclic order,
to a regular pentagon. Distinct vertices of the
arrangement cannot merge on the way, by the same
disjoint-pair argument and the absence of collinear
triples. Neither the order of the crossings nor the
local rotations can change. One may therefore read
the map from the regular case.

\Needspace{128mm}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line join=round]
\foreach \i in {0,...,4} {
  \coordinate (P\i) at ({90+72*\i}:2.32);
  \coordinate (H\i) at ({126+72*\i}:1.03);
  \coordinate (X\i) at ({126+72*\i}:3.64);
  \coordinate (L\i) at ({72+72*\i}:5.45);
  \coordinate (R\i) at ({108+72*\i}:5.45);
}
\foreach \i in {0,...,4} {
  \pgfmathtruncatemacro{\j}{mod(\i+1,5)}
  \pgfmathtruncatemacro{\k}{mod(\i+4,5)}
  \fill[blue!9] (P\i)--(H\k)--(H\i)--cycle;
  \fill[orange!14] (P\i)--(P\j)--(H\i)--cycle;
  \fill[green!11!white] (P\i)--(X\i)--(P\j)--cycle;
  \fill[black!6] (L\i)--(P\i)--(R\i)--cycle;
  \fill[black!6] (R\i)--(X\i)--(L\j)--cycle;
}
\foreach \i in {0,...,4} {
  \pgfmathtruncatemacro{\j}{mod(\i+1,5)}
  \draw[densely dashed] (L\i)--(R\i)--(L\j);
  \draw (L\i)--(P\i)--(R\i)--(X\i)--(L\j);
  \draw (P\i)--(X\i)--(P\j);
  \draw (P\i)--(H\i)--(P\j) (H\i)--(H\j);
  \draw[thick] (P\i)--(P\j);
  \node at ({90+72*\i}:1.36) {\(3\)};
  \node at ({126+72*\i}:1.58) {\(4\)};
  \node at ({126+72*\i}:2.53) {\(1\)};
  \node at ({110+72*\i}:3.70) {\(2\)};
  \node at ({142+72*\i}:3.70) {\(2\)};
  \node at ({90+72*\i}:4.30) {\(5\)};
  \node at ({126+72*\i}:4.65) {\(5\)};
  \fill (P\i) circle (2.1pt);
  \fill (L\i) circle (1.4pt);
  \fill (R\i) circle (1.4pt);
}
\node at (0,0) {\(6\)};
\end{tikzpicture}

\small
The numbers refer to rows of~\eqref{arr:eq-six-types}.
The ten joins are drawn as polygonal paths.
Identify opposite points of the dashed boundary.
Two opposite pieces marked \(5\) make one quadrilateral.
The five large dots are the original points.
\end{center}

To draw the disk, start with the regular pentagon and
its diagonals. Extend the sides to make a triangle
outside each side. The two sides of each such triangle
continue past its apex toward infinity. So do the two
diagonals at each original vertex. A side is parallel
to exactly one diagonal. Their rays in a common direction meet
on the boundary of the disk, at the two
representatives of their common point at infinity.
This gives the cyclic order used in the diagram.
The dashed segments are cuts, never sides of a region.
One counts \(25\) triangles, five quadrilaterals and
one pentagon, just as on scan~57. The side sum is \(100\).

Rotation and reflection give the dihedral group of
order ten. Each number in the disk is one orbit.
To check that the numbers correspond to the earlier
rows, take
\[
 P_i=(1,i,i^2),\quad 0\le i<5,\qquad
 S_i(X)=\det(P_i,P_{i+1},X),\quad
 T_i(X)=\det(P_i,P_{i+2},X)
\]
with subscripts reduced modulo five. These points
occur in order on the conic. The ten signs determine
the region up to reversing all ten together, since
a fixed strict sign pattern cuts out a convex cone.
In the next table \(S^-,T^-\) list negative indices
for the displayed representative \(X\), a dot
denoting the empty set. The columns \(o,f\) give the
orbit size and number of sides. The last two columns
give the type after forgetting the mark and the number
of components of the adjacency graph defined below.
\begin{equation}\label{arr:eq-sixth-point}
\begin{array}{c|r|cc|rr|cc}
 \text{row}&X&S^-&T^-&o&f&\text{type}&c\\ \hline
 1&(1,2,14)&4&34&5&3&A&1\\
 2&(-5,-6,6)&34&34&10&3&B&2\\
 3&(5,6,14)&.&4&5&3&C&3\\
 4&(3,6,22)&.&34&5&3&B&2\\
 5&(-6,-6,10)&34&234&5&4&C&3\\
 6&(11,22,58)&.&.&1&5&D&6
\end{array}
\end{equation}

Here are short ways of checking the identifications.
A cyclic shift acts on both index lists by the same
shift. Under \(i\mapsto a-i\) the indices of \(S,T\)
go to \(a-i-1,a-i-2\), respectively, with a common
sign reversal. These operations give six disjoint
orbits of the indicated sizes. They exhaust the \(31\)
regions. For a side change just one sign. If the
changed pattern occurs, the segment joining two
representatives crosses only that wall, so this test
is exact. In row order the neighboring rows, with
repetition, are
\[
             224,\quad 155,\quad 446,\quad
             133,\quad 2222,\quad 33333 .
\]
For example, the three sign patterns reached
from row~4 are obtained by changing \(S_4,T_3,T_4\),
respectively. This recovers the labels in the disk
starting from the central region.

For the comparison with the marked arrangement, take
the six vectors \(P_0,\ldots,P_4,X\) as normals.
On the line with normal \(a\), sort the five directions
\(a\times b\) in its plane modulo a half turn. Compare
the resulting six cyclic orders with
\eqref{arr:eq-six-types}, keeping the last line marked.
The test for forgetting the line in the preceding proof
applies with permutations fixing the last label.
Here are the images of labels \(0,1,2,3,4\)
in the table of sweeps for the six rows respectively,
always with \(5\mapsto5\).
\[
            01234,\quad 23410,\quad 02143,\quad
            03214,\quad 21430,\quad 02413 .
\]
They give the required matches directly. The six marked
rows are distinct by the earlier count. The comparison is constant on each orbit because
the signs of all triples are preserved up to relabeling
and changes of lifts. Conversely the five old lines
allow only the dihedral permutations, by
Proposition~\ref{arr:prop-five-line-cells}. Thus each
marked type is realized even with the five old lines
fixed.

For a second check, follow \citet[\S1.1, p.~2,
Fig.~1]{arrFZ}. Join two of the six points in the
adjacency graph if one of the two arcs between them
misses every line joining two of the other four.
With lifts \(U,V\) of the pair, form the six signs of
\[
                 \det(A,B,U)\det(A,B,V)
\]
over pairs among the remaining four. They must all
agree. Indeed the arc of positive combinations is
clear exactly when every product is positive.
Changing \(V\) to \(-V\) tests the other arc.
In types \(A,B,C,D\) one gets a cycle of length six,
two paths on three vertices each, three disjoint
edges, and six isolated vertices. The numbers of
components give the cyclic, bicomponent, tricomponent
and icosahedral classes, respectively. This uses
simplicity alone. The extra exclusion of six points
on a conic in the definition of a typical configuration
would change the question.

In the notation of scan~59, the counts match
\(5_1\) with row~1, \(10_3,5_5\) with rows~2 and~4,
and \(1_6\) with row~6. The pair \(5_2,5_4\) belongs
to rows~3 and~5. The counts alone leave their individual
assignment undetermined. This comparison uses the
grouping of the six symbols under four names on the
sheet, with the reading of the final name uncertain.
It explains the second sum \(5+15+10+1\), in the order
\(A,B,C,D\). The determinant, graph and marking tests
are given in \path{code/verify_sixth_point.py}.

\subsection{Which symmetries are projective?}
\label{arr:sec-small-sym}

The arrangement on scan~61 is said to be realizable by
straight lines in the simple case through six lines.
The table on scan~73 says there is more than one type
from six on. Both statements hold
\citep[scans~61 and~73, folios~60 and~72]{GrothCote80}.
Theorem~\ref{arr:thm-affine} realizes the four types on
six lines. The triangle and smaller systems are immediate.
The stronger stretchability result for eight pseudolines
is due to \citet[p.~385]{arrGoodmanPollack}.

To see nonuniqueness for every \(m\geq6\), take the
line equations with coefficient rows
\((1,t,t^2)\) for \(m\) distinct real numbers \(t\).
Any six members have the same type. Indeed their
parameters in increasing order can be interpolated
linearly to any other increasing six, and no determinant
vanishes, by Vandermonde's formula. The orders of the
crossings cannot change without a coincidence. Now
start instead with a different six-line type and add
straight lines one by one avoiding existing vertices.
This second arrangement contains a six-line restriction
absent from the first.

Here are the small groups in the table. Use the real
projective stabilizer of the \emph{set} of lines, with
its usual topology. If the lines must be fixed separately
we say so. For the map group retain all the vertices,
edges, faces and their incidences with multiplicities.

\paragraph{Concurrent lines.}\label{arr:par-pencil-group}
One line is projectively standard. For \(m\geq2\) lines
through a point the map has one vertex with \(2m\) germs.
Its group is the dihedral group of this \(2m\)-gon,
of order \(4m\). The germs opposite in the polygon
belong to one line, and every edge is a one-sided loop.
Every dihedral permutation preserves these pairings and
the twists, so it extends. Conversely it is necessary
to preserve or reverse the cyclic order. This can also
be seen by cutting out a small disk at the vertex and
following the bands of the loops.

Place the center at \([0:0:1]\). A matrix fixing it has,
up to scalar, the unique form
\[
             \begin{pmatrix} B&0\\ u&1\end{pmatrix},
      \qquad B\in\mathrm{GL}_2(\mathbb R),\quad
                      u\in\mathbb R^{1\times2}.
\]
It preserves the pencil of \(m\) chosen lines precisely
when \([B]\) permutes the corresponding directions in
\(\mathbb{RP}^1\). The row \(u\) is free. For two lines
\(B\) is monomial in a basis adapted to their directions.
Its eight components give all symmetries of the square.
For \(m\geq3\), \([B]\) is determined by the images of
three directions. Each allowed \([B]\) gives two components
of matrices, differing by the sign of a lift \(B\).
The two actions on germs differ by the half turn.

For three directions every permutation occurs, so the
component group is the full group of the hexagon.
For four, send three directions to \(\infty,0,1\) and
the fourth to \(\lambda\). Permuting the four changes
the cross-ratio among
\[
 \lambda,\quad 1-\lambda,\quad 1/\lambda,\quad
 1/(1-\lambda),\quad (\lambda-1)/\lambda,\quad
 \lambda/(\lambda-1).
\]
Indeed the adjacent transpositions act by
\(1/\lambda,1-\lambda,1/\lambda\) in order, by
renormalizing the first three positions each time.
For real \(\lambda\ne0,1\) these six values are distinct
except at \(-1,1/2,2\). Indeed the only allowed fixed points of
\(1/\lambda,\ 1-\lambda,\ \lambda/(\lambda-1)\) are
\(-1,1/2,2\), respectively. A fixed point of an
order-three transformation would require \(\lambda^2-\lambda+1=0\).
Thus the stabilizer among the \(24\) permutations has
order \(4\) in general and \(8\) in the exceptional
orbit. The projective component group has order \(8\)
or \(16\), while the map group always has order \(16\).
In particular the four-line pencil has a continuous
projective parameter.

\paragraph{Triangles, frames and a secant.}\label{arr:par-frame-group}
For three lines in triangle position the projective
stabilizer is monomial modulo scalars. Its components
are the \(3!\) permutations with \(2^3/2\) sign choices.
They act faithfully on the four sign regions up to
simultaneous negation. Indeed a sign change fixing
the all-positive region is scalar in the sign group,
and a permutation fixing the three remaining regions
fixes their three exceptional coordinates. This gives
the full \(\mathfrak S_4\), also the group of the map
by Corollary~\ref{arr:cor-bigons}.

For three concurrent lines and a secant, put the secant
at \(z=0\) in the displayed matrix, forcing \(u=0\).
The center and the secant are distinguished by incidence.
The component count is still twelve. Their actions on
the six germs at the center are distinct. These are all
the map symmetries, by the near-pencil count of
Corollary~\ref{arr:cor-bigons}.

Four simple lines form a projective frame in the dual
plane. Normalizing the first three equations as coordinates
and the fourth as their sum shows that their
\emph{pointwise} stabilizer in the action on lines is
trivial. Every permutation of the four is projective.
Thus comparing the identity with \(\mathfrak S_4\)
in the four-line row on scan~73 requires attention to
labels. For five simple lines
Section~\ref{arr:sec-five-lines} gives the two parameters
and the order-ten map group.

\subsection{The nine curves and the three triangles at the cut}
\label{arr:sec-nine}

Counting the sides gives a quick check on the large
drawing near the beginning of cote~80. The three
entries on scan~10, sheet~9, are \(7,24,6\)
\citep[scans~10 and~14]{GrothCote80}. Their sum,
\(37\), is right for nine simple projective pseudolines.
Their weighted sum, \(3\cdot7+4\cdot24+5\cdot6=147\),
is odd. Every edge must be counted twice, even if it
occurs twice on the same boundary. Which regions
account for the discrepancy?
For the unrelated question on the intervening scan~11
see \S\ref{stf:sub}.

The count in \citep[\S44, pp.~215--216]{Hua2026}
identifies three triangles across the cut. For the crossing
and boundary orders see \texttt{seq} and \texttt{rim}
in \citep{arrHuaCount}. The redrawing of sheet~9 is by
Claude Fable~5.2, with rim arcs by Claude Opus~5.5. We give a strip
calculation of that count and an explicit comparison
with the simple non-Pappus arrangement. Both conclusions
are about the indicated reading of the drawing.
The crossing orders, especially at the crowded center,
are substantive input. Neither nine curves nor the
face counts specify them.

\paragraph{A strip with the same crossings.}
\label{arr:par-nine-strip}
Number the curves in the order
\[
  \Delta_A,\ \Delta_{A'},\ \Delta_B,\ \Delta_{B'},\
  \Delta_C,\ \Delta_{C'},\ D_A,\ D_B,\ D_C
\]
from \(0\) through \(8\). Start the nine wires in order
\(016457238\) from top to bottom. Exchange the wires
in positions \(j,j+1\) at digit \(j\), counting from
one, in the following word.
\begin{equation}\label{arr:eq-redrawn}
             132765434565\quad 768765432132\quad 543456543765
\end{equation}
For instance wire \(0\) encounters \(1,4,3,6,5,7,2,8\).
The wire orders and the boundary are readily checked
together. The lists of encounters, by rows, are
\[
\begin{array}{c|c@{\qquad}c|c@{\qquad}c|c}
0&14365728&3&27560841&6&43087125\\
1&08374625&4&60837125&7&30586412\\
2&30581647&5&30728164&8&05276341
\end{array}
\]
and the final order is the reverse of the initial order.
Going down the left edge and up the right therefore
reads the initial order twice. This gives the two lists of the Lean calculation, starting the boundary at the first end of \(0\).
The word can be obtained from the rows by taking
the first available neighboring pair, reading from
the top. Erase their mutual entries and exchange them.

\Needspace{65mm}
\begin{center}
\begin{tikzpicture}[x=.345cm,y=.48cm,font=\small,line cap=round]
\draw[densely dashed] (0,-.8) rectangle (36,8.8);
\draw[thin] (0,8)--(1,7)--(2,7)--(3,6)--(7,6)--(8,5)--(9,4)--(10,3)--(11,2)--(12,2)--(13,1)--(14,1)--(15,0)--(36,0);
\node[left] at (0,8) {\(0\)};
\node[right] at (36,0) {\(0\)};
\draw[thin] (0,7)--(1,8)--(21,8)--(22,7)--(23,7)--(24,6)--(26,6)--(27,5)--(28,4)--(29,3)--(30,2)--(33,2)--(34,1)--(36,1);
\node[left] at (0,7) {\(1\)};
\node[right] at (36,1) {\(1\)};
\draw[very thick,blue!60!black] (0,6)--(1,6)--(2,5)--(6,5)--(7,4)--(8,4)--(9,5)--(18,5)--(19,4)--(24,4)--(25,3)--(28,3)--(29,4)--(30,4)--(31,3)--(34,3)--(35,2)--(36,2);
\node[left] at (0,6) {\(6\)};
\node[right] at (36,2) {\(6\)};
\draw[thin] (0,5)--(1,5)--(2,6)--(3,7)--(20,7)--(21,6)--(22,6)--(23,5)--(25,5)--(26,4)--(27,4)--(28,5)--(31,5)--(32,4)--(35,4)--(36,3);
\node[left] at (0,5) {\(4\)};
\node[right] at (36,3) {\(4\)};
\draw[thin] (0,4)--(5,4)--(6,3)--(9,3)--(10,4)--(11,4)--(12,3)--(13,3)--(14,2)--(15,2)--(16,1)--(33,1)--(34,2)--(35,3)--(36,4);
\node[left] at (0,4) {\(5\)};
\node[right] at (36,4) {\(5\)};
\draw[very thick,blue!60!black] (0,3)--(4,3)--(5,2)--(10,2)--(11,3)--(12,4)--(17,4)--(18,3)--(24,3)--(25,4)--(26,5)--(27,6)--(32,6)--(33,5)--(36,5);
\node[left] at (0,3) {\(7\)};
\node[right] at (36,5) {\(7\)};
\draw[thin] (0,2)--(3,2)--(4,1)--(12,1)--(13,2)--(14,3)--(16,3)--(17,2)--(29,2)--(30,3)--(31,4)--(32,5)--(33,6)--(36,6);
\node[left] at (0,2) {\(2\)};
\node[right] at (36,6) {\(2\)};
\draw[thin] (0,1)--(3,1)--(4,2)--(5,3)--(6,4)--(7,5)--(8,6)--(19,6)--(20,5)--(22,5)--(23,6)--(24,7)--(36,7);
\node[left] at (0,1) {\(3\)};
\node[right] at (36,7) {\(3\)};
\draw[very thick,blue!60!black] (0,0)--(14,0)--(15,1)--(16,2)--(17,3)--(18,4)--(19,5)--(20,6)--(21,7)--(22,8)--(36,8);
\node[left] at (0,0) {\(8\)};
\node[right] at (36,8) {\(8\)};
\node at (18,8.43) {\(3\)};
\node at (18,-.43) {\(2\)};
\end{tikzpicture}

\small
The first sweep. The three heavy wires are
\(D_A,D_B,D_C\). The upper and lower pieces have
three and two wire sides. Their ends join to give
one triangle across the cut.
\end{center}

For a direct construction from the redrawing, join
consecutive listed points on each of its three curved
paths by segments and keep the six straight chords.
Inside the indicated circle this polygonal reading gives
the same lists. One can check it by solving
\(p+t(q-p)=p'+t'(q'-p')\) for each pair of segments,
keeping \(0\le t,t'\le1\) and testing the circle
inequality. Count a joint only once, testing alternation
of the four rays there. This uses the coordinates of the
redrawing. It does not settle a reading of the ink.

The order of the ends decides on which side each wire
enters every other one. Thus at a crossing the four
half-edges alternate in a specified order. Together
with the rows this gives the faces of the disk by
following successive turns to the left. In particular
the strip is a realization of these combinatorial
data. Glue matching ends in opposite parts of the
boundary to make the projective map.

\paragraph{Counting along the gaps.}\label{arr:par-nine-count}
At the left of the strip put a counter in every gap,
including the top and bottom gaps. Start the two outer
counters at one and each interior counter at two.
These count the wire sides of the region so far.
At a crossing in gap \(j\), close that region, restart
its counter at two, and add one to each neighboring
counter. In the gap that closes, the two sides already
counted meet. In either neighboring gap one wire side
ends and another begins. These are all the changes.

The first closure in each interior gap leaves a piece
at the left boundary. Subsequent closures give the
\(36-8=28\) interior faces. They have sizes \(3,4,5\)
with multiplicities \(7,18,3\) respectively. Here
are the remaining pieces paired across the cut. In
column zero take the top and bottom. In columns
\(1,\ldots,8\) take the gaps down the left and up
the right.
\[
\begin{array}{c|rrrrrrrrr}
 &0&1&2&3&4&5&6&7&8\\ \hline
 a&3&2&4&2&4&3&3&2&4\\
 b&2&4&3&3&2&4&2&4&3\\ \hline
 a+b-2&3&4&5&3&4&5&3&4&5
\end{array}
\]
At either end of the glued boundary interval two
wire segments become one edge. This accounts for
the subtraction of two. Adding three of each kind
gives
\[
          (f_3,f_4,f_5)=(10,21,6),\qquad
          \sum kf_k=144=2\cdot72 .
\]
Counting the three triangles that cross the boundary
as quadrilaterals would give the entries on the page
exactly. That is an arithmetic explanation, without
an inference about how the author did the count.
Keeping the boundary as part of the disk instead
gives \(13,24,9\), since each of the eighteen pieces
then gains a boundary side.

\paragraph{The non-Pappus comparison.}\label{arr:par-nine-match}
For the historical example of Ringel and its relation
to Pappus see \citet[p.~6, Fig.~7.2]{rpRGZ7} and
\citet[p.~96]{arrKnuth}. The comparison below is
with a particular crossing table. It needs no
classification of arrangements on nine lines.

Start a second sweep in the order \(xwpuryqvz\).
In the notation of \citet[\S\S7--8, (7.4) and
(8.2)]{arrKnuth} the word is
\begin{equation}\label{arr:eq-knuth}
               543236412325\quad 456763587674\quad 543236412325
\end{equation}
Under the substitution
\[
\begin{array}{c|ccccccccc}
 &0&1&2&3&4&5&6&7&8\\ \hline
 &u&r&w&q&v&p&z&x&y
\end{array}
\]
the rows from \eqref{arr:eq-redrawn} are the same
cyclic rows as those of \eqref{arr:eq-knuth}, up to
reversal. For example, the first row becomes
\(rvqzpxwy\), the reverse of the row \(ywxpzqvr\)
on \(u\). This comparison forgets where each row
was cut. It gives an isomorphism of decomposed graphs
and hence of maps by Theorem~\ref{arr:thm-map}.
The two words need not specify the same affine sweep.

\begin{proposition}\label{arr:prop-nine}
The projective arrangement specified by
\eqref{arr:eq-redrawn} cannot be realized by straight
lines.
\end{proposition}

\begin{proof}
We use the triples in Knuth's determinant obstruction
\citep[\S1, (1.4)--(1.5), and \S7]{arrKnuth}.
Knuth credits Bokowski, Richter and Sturmfels.
See \citet[Example~6.3, pp.~348--349]{arrBRS}.
That example treats the non-Pappus matroid, with
vanishing brackets. Here the crossings are simple.
We give the contradiction as a cycle of strict
inequalities.

Assume a straight realization of the second map.
Orient the strip with the usual plane orientation
and the wires to the right. Transport the choices
to the orientation sphere of the realization, as in
Section~\ref{arr:sec-map-signs}. Choose the lift of the
map preserving the orientation upstairs. Let \(i\)
also denote a normal vector pointing into the positive
hemisphere on the left of the directed line \(i\).
Write \([ijk]=\det(i,j,k)\).

For \(i,j,k\) in that order in the initial list, the
bracket is positive exactly when \(i\) crosses \(j\)
before \(k\). Indeed, \(i\) crosses \(j\) downwards
relative to \(j\), leaving its positive side. On the
sphere this crossing is in the direction \(i\times j\),
since the tangent on the first circle at \(P\) is
\(i\times P\) and its scalar product with \(j\) at
\(P=(i\times j)/\|i\times j\|\) is negative. The
crossing is on the positive side of \(k\) just when
\(i\) is still above \(k\). This proves the sign rule
and explains why an affine realization of the sweep
itself need not be assumed.

Using alternation for the other orders, the second
word gives the following positive brackets, written
without their outer delimiters.
\[
 \begin{array}{c|ccc}
 pqr & pqw & rpv & qru\\
     & pqx & qry & rpz\\
     & prx & qpy & rqz\\ \hline
     & pux & qvy & rwz\\
     & pvz & qwx & ruy\\
     & pwy & quz & rvx
 \end{array}
\]
Use \(p,q,r\) as positive coordinate basis. From
the first three rows we can rescale individual vectors
by positive scalars to obtain
\[
\begin{array}{lll}
  u=(1,a,b),& v=(c,1,d),& w=(e,f,1),\\
  x=(g,-1,X),& y=(Y,h,-1),& z=(-1,Z,k),
\end{array}
\qquad X,Y,Z>0 .
\]
Now the last three rows give
\[
  dZ<k<-b<aX,\qquad
  eX<g<-c<dY,\qquad
  aY<h<-f<eZ .
\]
For example \([pvz]=k-dZ,\ [quz]=-b-k\)
and \([pux]=aX+b\). Multiply the respective chains
by \(Y,Z,X\), all positive. The result is impossible,
since
\[
                    dYZ<aXY<eXZ<dYZ .
\]
\end{proof}

On scan~14 the lengths are compared by a much shorter
inequality. Even reading the first sign weakly gives
\(a\le 2-a'<b\), hence \(b>a\), independently of
the bound on \(b+b'\). Compare the reading of the overwritten signs on sheet~13
by Claude Opus~5.5.
This observation by itself does not prove a cyclic
contradiction. The variables in the proof above are
coordinates of normals. We do not identify them with
the lengths in the sketch.

The program \path{code/verify_nine_curves.py} performs
both sweeps, pairs the boundary pieces, compares the
cyclic orders and checks the bracket signs and their
coordinate expansions.
\subsection{An intervening leaf on Stein factorization}
\label{stf:sub}

Between the nine curves and the polyhedral drawings, scan~11
of cote~80 changes the subject. It asks when factoring a map
commutes with forming a fiber product. The question makes
sense without the arrangements. Readers following the
combinatorics can pass to the embedded graphs in
\S\ref{sge:sec-embedded-graphs}. For the Euler
characteristic start at \S\ref{eh:sec-homotopy-domain}.

\paragraph{Which way does the universal arrow go?}\label{stf:par-variance}
The opening presupposes a factorization
\(Z\xrightarrow{q}\widetilde Z\xrightarrow{r}X\) of \(f\).
Given a commutative square from \(g:Z'\to X'\) to \(f\),
write \(a:Z'\to Z\) and \(b:X'\to X\) for its sides.
If \(g\) is Stein in the sense that its second map
\(\widetilde Z'\to X'\) is invertible, the assertion is
that there is exactly one \(h\) such that
\[
  h:X'\longrightarrow\widetilde Z,\qquad
  hg=qa,\qquad rh=b .
\]
Thus, provided \(q\) too is Stein, the square from \(q\) to
\(f\) with sides \(1_Z,r\) is \emph{terminal} among such
squares. Indeed a morphism to it necessarily has sides
\(a,h\). Claude Opus~5.5 pointed out this direction in
reading sheet~10.
The leaf says initial, which would fit the opposite category.
Even for finite discrete spaces the distinction matters.
For a two-point space \(Z\) over a point the component quotient
\(q\) is \(1_Z\). A square from the identity of a singleton
selecting just one of these points can receive no morphism
from \(q\) over \(f\).

The mention of a category of spaces over \(X\) is struck
out. The last two suggestions may concern compactness of
\(f\) and local acyclicity of \(b\), with a doubtful zero
or letter \(\mathcal O\). Compare \citep[scan~11]{GrothCote80},
the reading by Claude Opus~5.5, the readings of GPT-6.2 Astra
\citep[11.06--07]{IVK80134} and the question isolated by
GPT-6 Astra in Pro mode \citep[D17-4005 and MP-D17-2002]{IVD80134}.
Neither the missing antecedent nor the intended acyclicity
test is settled by the leaf. The two comparisons below
follow the suggestions of Claude Opus~5.5 on that sheet.

\paragraph{Components of fibers.}\label{stf:par-components}
For a continuous map give the set of connected components
of its individual fibers the quotient topology from \(Z\).
This is the topological Stein factorization of
\citet[Definition~2.1, p.~2]{IVHir134}. The map \(q\) is
a quotient map with connected fibers. Such maps are
precisely the Stein maps for this construction, since the
second map must be bijective and carry the quotient topology.
For a Stein \(g\), each fiber maps by \(a\) to a connected
set in a single fiber of \(f\). Thus \(qa\) descends along
\(g\) to a continuous \(h\), unique by surjectivity.
The equation over \(X\) follows on composing with \(g\).

Now take \(Z'=Z\times_X X'\). Each fiber over \(x'\)
is homeomorphic to the fiber over \(b(x')\), so there is
a continuous bijection
\[
 \widetilde Z'\longrightarrow\widetilde Z\times_X X'.
\]
It is a homeomorphism precisely when the pullback of \(q\)
to the right hand side is a quotient map. In that case
both squares on the sheet are Cartesian, the upper one
by associativity of fiber products. For example this works
for a local homeomorphism \(b\), by restricting the quotient
map to inverse images of open subsets.

For compact Hausdorff spaces, the monotone--light
factorization is stable under pullback
\citep[\S7, especially Theorem~7.3, pp.~33--35]{IVCK134}.
Here is the argument needed also for a closed map \(f\)
of Hausdorff spaces with compact fibers and an arbitrary
continuous \(b\). We show that \(q\) is closed. Let \(C\)
be closed in \(Z\) and let the component of \(z\) in
\(K=f^{-1}(f(z))\) miss \(C\). In \(K\) there is a
clopen set containing \(z\) disjoint from \(C\).
Indeed the intersection of all clopen neighborhoods of
\(z\) is connected. If it were disconnected, separate its two compact
parts by disjoint open sets. By compactness a finite
intersection of the neighborhoods lies in their union.
Its part on the side of \(z\) is clopen in \(K\), a
contradiction. Thus the intersection is the component,
since every clopen neighborhood contains the component.
Compactness applied once more separates it from \(C\cap K\).

Enclose the two clopen parts of \(K\) in disjoint open
sets \(U,V\) of \(Z\), taking \(z\in U\) and \(U\cap C\)
empty. This uses separation of disjoint compact sets in
a Hausdorff space. Since \(f\) is closed, all fibers over
a neighborhood of \(f(z)\) lie in \(U\cup V\). Their
components meeting \(U\) miss \(C\). Thus \(z\) has a
neighborhood disjoint from \(q^{-1}q(C)\), as required.

The fibers of \(q\) are compact. A closed surjection
with compact fibers remains one after any base change.
Indeed if a closed subset of the pullback misses a given
fiber, cover the fiber by finitely many open rectangles
in the ambient product missing the subset. Intersect
their base neighborhoods. By closedness of the original
map we can shrink again so that the union of the other
factors contains every neighboring fiber. This proves
closedness after pullback and hence the quotient assertion.

\paragraph{Functions on fibers and on open sets.}\label{stf:par-schemes}
For schemes take \(f\) quasi-compact and quasi-separated.
Here \(\widetilde Z\) is the relative spectrum of
\(f_*\mathcal O_Z\), and the condition on \(g\) is
\(\mathcal O_{X'}\simeq g_*\mathcal O_{Z'}\) by the
natural map. The square with sides \(a,b\) induces
\[
 b^*f_*\mathcal O_Z\longrightarrow g_*\mathcal O_{Z'}
                   \simeq\mathcal O_{X'} .
\]
By the universal property of the relative spectrum this
is the required \(h\). Its composite with \(g\) determines
the algebra map, proving uniqueness. Also \(q\) satisfies
the same direct image condition. Locally on affine \(X\),
\(\widetilde Z=\operatorname{Spec}\Gamma(Z,\mathcal O_Z)\).
The map \(q\) is quasi-compact and quasi-separated by
factoring through its graph over \(X\), a closed immersion
since \(r\) is affine. Thus \(q_*\mathcal O_Z\) is
quasi-coherent and the assertion follows on global sections
\citep[Tags 01LC, 01LQ and 03GX, proof of Lemma~37.53.1]{Stacks}.

Now let \(g\) be the pullback of \(f\), without any
Stein condition on \(g\). If \(b\) is flat the first
arrow in the display is an isomorphism by flat base change.
Taking relative spectra proves the lower square Cartesian,
and again the upper square follows
\citep[Tags 02KH and 01LX]{Stacks}. The proper case with
geometrically connected fibers for \(q\) is treated in
\citep[Tag 03H2]{Stacks}. One cannot allow arbitrary
\(b\) for the general quasi-compact, quasi-separated
construction. Take the punctured affine plane over a
field included in the plane. Its functions are
\(k[x,y,1/x]\cap k[x,y,1/y]=k[x,y]\) in \(k(x,y)\).
The intermediate scheme is the plane. Over the origin
its pullback is a point, whereas the intermediate scheme
formed after that base change is empty.
\section{Homotopy domination and the domain of the Euler characteristic}
\label{eh:sec-homotopy-domain}

\paragraph{Abstract.}
For ordinary singular cohomology over a field, homotopy domination
gives explicit split maps in every degree. Finite total cohomology
therefore passes to the dominated space. A homotopy equivalence
gives inverse maps, equivalent membership in the domain of the
Euler characteristic, and equal Euler characteristics. We also
compute a two-point example that tests the possible
converse on scan~56.

Cote~93, scan~56, archive sheet~55, defines two domains
using respectively cohomology with compact supports and ordinary
singular cohomology. Its axiom~(d) concerns the latter domain,
\(\mathcal E_\chi\), and first states descent of finiteness under
homotopy domination. One reading of the following line has a
double implication outside and a single implication inside.
The left arrowhead of the outer sign has been gone over in
darker ink. Whether it was being added or canceled is unclear
\citep[reading question on scan~56]{IVKSeven122}.
Compare the transcription
\citep[scan~56, axiom (d)]{GrothCote93}.
The theorem below supplies the maps that give the implication
\[
 (X\simeq Y)\quad\Longrightarrow\quad
 (X\in\mathcal E_\chi\ \Longleftrightarrow\ Y\in\mathcal E_\chi).
 \tag{\(\dagger\)}\label{eh:eq-correct-arrows}
\]

\paragraph{Method and credit.}
We specify the singular-chain maps and the prism homotopy, then
split cohomology by the two maps exhibiting domination.
Grothendieck supplies the domains, domination assertion and
homotopy invariance of the Euler characteristic.

Fix a field \(k\). For a space \(X\), let \(C_n(X;k)\) be the
free \(k\)-vector space on continuous maps
\(\sigma:\Delta^n\to X\), with the usual alternating boundary
\(\partial\sigma=\sum_{j=0}^n(-1)^j\sigma\circ d_j\).
Here \(d_j:\Delta^{n-1}\to\Delta^n\) includes the face opposite
the \(j\)-th vertex. Set
\(C^n(X;k)=\operatorname{Hom}_k(C_n(X;k),k)\), with
\((\delta u)(c)=u(\partial c)\), and let \(H^n(X;k)\) be its
cohomology. The two occurrences of every codimension-two face
have opposite signs, so \(\partial^2=0\) and \(\delta^2=0\).

In the source's locally compact category, define
\[
 \begin{aligned}
 \mathcal E_\chi&=
 \left\{X:\dim_k\bigoplus_{n\geq0}H^n(X;k)<\infty\right\},\\
 \chi(X)&=\sum_{n\geq0}(-1)^n\dim_kH^n(X;k)
 \quad(X\in\mathcal E_\chi).
 \end{aligned}
\]
The direct-sum finiteness means that the groups have finite
dimensions and all but finitely many vanish, so the sum is defined.
A domination of \(X\) by \(Y\) consists of continuous maps
\(f:X\to Y\), \(g:Y\to X\), and a homotopy
\(gf\simeq\operatorname{id}_X\). A homotopy equivalence supplies
also \(fg\simeq\operatorname{id}_Y\). These definitions specify
the directions of all induced maps used below.

\begin{theorem}[The split maps of homotopy domination]
\label{eh:thm-homotopy-domain}
A domination \((f,g)\) of \(X\) by \(Y\) induces in every degree
\[
 f^*:H^n(Y;k)\longrightarrow H^n(X;k),\qquad
 g^*:H^n(X;k)\longrightarrow H^n(Y;k),\qquad
 f^*g^*=1.
\]
\leavevmode\phantomsection\label{eh:eq-splitting}There are inverse isomorphisms
\[
 \begin{aligned}
 \Phi_n:H^n(Y;k)&\longrightarrow H^n(X;k)\oplus\ker f^*,\\
 b&\longmapsto(f^*b,\ b-g^*f^*b),\\
 \Psi_n:H^n(X;k)\oplus\ker f^*&\longrightarrow H^n(Y;k),\\
 (a,z)&\longmapsto g^*a+z.
 \end{aligned}
\]
Consequently \(Y\in\mathcal E_\chi\) implies
\(X\in\mathcal E_\chi\). For a homotopy equivalence these same
maps \(f^*,g^*\) are inverse in every degree,
\eqref{eh:eq-correct-arrows} holds, and the two Euler
characteristics are equal on that domain.
\end{theorem}

\begin{proof}\leavevmode\phantomsection
\label{eh:thm-homotopy-domain:proof}
A continuous map \(h:X\to Y\) gives
\(h_\#:C_n(X;k)\to C_n(Y;k)\), \(\sigma\mapsto h\circ\sigma\).
It commutes with the face inclusions and hence with the boundary.
Its cochain pullback is
\[
 h^*:C^n(Y;k)\longrightarrow C^n(X;k),\qquad
 (h^*u)(\sigma)=u(h\circ\sigma).
\]
It commutes with \(\delta\), so passes to cohomology.
For composable maps, \((h_2h_1)^*=h_1^*h_2^*\), and
the identity map induces the identity on the complex.

Use the prism operator of \citet[Theorem~2.10]{Hatcher2002}.
Let \(H:X\times[0,1]\to Y\) be a homotopy from \(h_0\) to
\(h_1\). With vertices \(a_0,\ldots,a_n\) of \(\Delta^n\),
let \(p_i:\Delta^{n+1}\to\Delta^n\times[0,1]\) be the affine
map with successive vertex images
\[
 (a_0,0),\ldots,(a_i,0),(a_i,1),(a_{i+1},1),\ldots,(a_n,1)
 \qquad(0\leq i\leq n).
\]
For a singular simplex \(\sigma\), put
\[
 P_n(\sigma)=\sum_{i=0}^n(-1)^i
 H\circ(\sigma\times\operatorname{id}_{[0,1]})\circ p_i,
 \qquad P_{-1}=0.
\]
\leavevmode\phantomsection\label{eh:eq-prism-identity}Its boundary satisfies
\[
 \partial P_n+P_{n-1}\partial
       =(h_1)_\#-(h_0)_\#.
\]
To check the signs, a face omitting an \(a_j\) strictly before
the repeated vertex \(a_i\), or strictly after it, is the
corresponding prism of the face of \(\sigma\); its coefficient
is the negative of that in \(P_{n-1}\partial\).
Of the two faces obtained by omitting one copy of \(a_i\),
the one omitting the lower copy matches the preceding simplex
when \(i>0\). Its coefficient is \((-1)^{i+i}=1\), against
\((-1)^{i-1+i}=-1\) there. Omitting the upper copy gives
the same cancellation with the next simplex when \(i<n\). The unmatched top face is
\(h_1\sigma\) with coefficient \(+1\), and the unmatched bottom
face is \(h_0\sigma\) with coefficient \(-1\). These exhaust
all faces and prove the identity, also for \(n=0\).
Dualizing, define
\[
 K:C^n(Y;k)\longrightarrow C^{n-1}(X;k),\qquad
 (Ku)(c)=u(P_{n-1}c).
\]
The identity just checked gives
\(\delta K+K\delta=h_1^*-h_0^*\).
For a cocycle \(u\) its two pullbacks therefore differ by the
coboundary \(\delta Ku\), proving equality on cohomology.

Apply this to \(gf\simeq\operatorname{id}_X\).
Contravariance gives \(f^*g^*=(gf)^*=1\). In the formula for
\(\Phi_n\), the second component lies in \(\ker f^*\), since
\(f^*(b-g^*f^*b)=f^*b-f^*b=0\). The two composite calculations
are
\[
 \Psi_n\Phi_n(b)=g^*f^*b+b-g^*f^*b=b,
\]
and, for \(f^*z=0\),
\[
 \Phi_n\Psi_n(a,z)
  =\bigl(a,\ g^*a+z-g^*a\bigr)=(a,z).
\]
These are the claimed inverse maps. In particular \(g^*\)
is injective in each degree and respects the grading. Thus
\(\bigoplus_nH^n(X;k)\) injects as a direct summand of
\(\bigoplus_nH^n(Y;k)\). Finiteness of the latter implies
finiteness of the former, with no passage to an infinite
alternating sum.

For a homotopy equivalence the second homotopy gives
\(g^*f^*=(fg)^*=1\) as well. The degreewise maps are then
mutually inverse, so the direct-sum dimensions are simultaneously
finite and the finite degreewise dimension lists agree. Their
alternating sums consequently agree. This proves the theorem.
\end{proof}

\begin{proposition}[Testing the outer converse]
\label{eh:prop-arrow-counterexample}
Let \(X=\{a\}\) and \(Y=\{b,c\}\), with their discrete
topologies. Both belong to \(\mathcal E_\chi\), and
\[
 H^0(X;k)=k,\qquad H^0(Y;k)=k^2,
 \qquad H^n(X;k)=H^n(Y;k)=0\quad(n>0).
\]
Thus \(X\in\mathcal E_\chi\Rightarrow Y\in\mathcal E_\chi\)
holds, yet \(X\) and \(Y\) have different cohomology and hence
different homotopy types. The candidate reading
\[
 (X\simeq Y)\quad\Longleftrightarrow\quad
 (X\in\mathcal E_\chi\ \Longrightarrow\ Y\in\mathcal E_\chi)
\]
therefore fails. On these spaces \(\chi(X)=1\), \(\chi(Y)=2\),
and the domination of \(X\) by \(Y\) is the explicit projection
onto the first factor of the cohomology splitting.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{eh:prop-arrow-counterexample:proof}
Every singular simplex in a finite discrete space is constant,
because a simplex is connected. The chain complex of a point has
one basis vector in every degree, and its boundary coefficient is
\(\sum_{j=0}^n(-1)^j\): it is one for even \(n>0\) and zero
for odd \(n\). Dualizing gives cohomology \(k\) in degree zero
and zero in every positive degree. Two points give the direct sum
of two such complexes. This proves all cohomology computations.

Define \(f(a)=b\) and \(g(b)=g(c)=a\). Then \(gf=1_X\), and
\[
 f^*:k^2\to k,\quad(u,v)\mapsto u,
 \qquad g^*:k\to k^2,\quad u\mapsto(u,u).
\]
The splitting of Theorem~\ref{eh:thm-homotopy-domain} is here
\((u,v)\mapsto(u,(0,v-u))\), with inverse
\((a,(0,z))\mapsto(a,a+z)\).
There is no homotopy equivalence between the spaces: its induced
maps on \(H^0\) would be inverse maps between vector spaces of
dimensions one and two. Directly, a homotopy with target the
discrete space \(Y\) is constant in the interval variable, so
the constant map \(fg\) cannot be homotopic to \(1_Y\).
Every map from \(X\) to \(Y\) has only one image point, so the
same argument excludes every possible candidate equivalence.
\end{proof}

The theorem applies to ordinary singular cohomology, exactly the
\(\mathcal E_\chi\) appearing in axiom~(d). Its explicit maps
use pullback along arbitrary continuous maps and the stated
homotopies. The source's separate compact-support domain remains
denoted \(\mathcal E_{\chi_!}\); the support-forgetting and
compactification maps are computed in the following discussion.
The present source finding is on
p.~\pageref{eh:sf-homotopy-arrows}.
\subsection{Two readings of the implication}
\subsubsection*{Homotopy equivalence and Euler-domain membership}
\label{eh:sf-homotopy-arrows}
In cote~93, scan~56, archive sheet~55, axiom~(d), one
possible reading, with the darker stroke retained as a left
arrowhead, is
\[
 (X\sim X')\quad\Longleftrightarrow\quad
 (X\in\mathcal E_\chi\ \Longrightarrow\ X'\in\mathcal E_\chi).
\]
The preceding homotopy-domination assertion gives
\[
 (X\sim X')\quad\Longrightarrow\quad
 (X\in\mathcal E_\chi\ \Longleftrightarrow\ X'\in\mathcal E_\chi).
\]
Theorem~\ref{eh:thm-homotopy-domain} proves this corrected
formula, the domination statement and equality of the defined
Euler characteristics using explicit split cohomology maps and
their inverses. Proposition~\ref{eh:prop-arrow-counterexample}
rules out the outer converse using a point and a two-point
discrete space. This tests the meaning of the formula. The
direction of the pen correction remains uncertain.

The header of the same original page defines \(\mathcal E_\chi\)
using ordinary singular cohomology and displays the
compact-support domain separately \citep{GrothCote93}.
\section{Spheres, Euclidean spaces, and supports}
\label{eul:sec-spheres-supports}

Fix a field \(k\). We write \(H^q(X;k)\) for ordinary cohomology
and \(H_c^q(X;k)\) for cohomology with compact supports. When the
total vector space is finite dimensional, define
\[
 \chi(X)=\sum_q(-1)^q\dim_k H^q(X;k),\qquad
 \chi_c(X)=\sum_q(-1)^q\dim_k H_c^q(X;k).
\]
The notation \(\chi_c\) here is Grothendieck's \(\chi_!\).
Cote~93, scan~56, folio~55, defines the two finiteness
classes separately and states additivity with compact supports.
Scan~58, folio~57, computes spheres and Euclidean spaces
\citep[scans~56 and~58, folios~55 and~57]{GrothCote93}.

\begin{proposition}[The sphere recurrence and the support comparison]
\label{eul:prop-spheres-supports}
For every field \(k\) and every integer \(n\geq0\),
\[
 \chi(S^n)=\chi_c(S^n)=1+(-1)^n,
 \qquad \chi(\mathbb R^n)=1,
 \qquad \chi_c(\mathbb R^n)=(-1)^n.
\]
For \(n\geq1\), the sphere recurrence is
\[
 \chi(S^n)=2-\chi(S^{n-1}).
\]
Ordinary cohomology of \(\mathbb R^n\) is \(k\) in degree zero
and zero otherwise. Its compact-support cohomology is \(k\) in
degree \(n\) and zero otherwise. The canonical map
\[
 H_c^q(\mathbb R^n;k)\longrightarrow H^q(\mathbb R^n;k)
\]
is the identity for \(n=q=0\), under the point identifications,
and is zero in every degree for \(n>0\).
\end{proposition}

\begin{proof}
\label{eul:proof-spheres-supports}
We compute the two cochain theories and their comparison through
an explicit compactification.
Write \(S^n=\{(y,t):\|y\|^2+t^2=1\}\) and
\(N=(0,1)\). The maps
\[
 \begin{gathered}
 s:\mathbb R^n\longrightarrow S^n\setminus\{N\},\\
 s(x)=\left(\frac{2x}{1+\|x\|^2},
                 \frac{\|x\|^2-1}{1+\|x\|^2}\right),\qquad
 s^{-1}(y,t)=\frac{y}{1-t}
 \end{gathered}
\]
are continuous and mutually inverse, by substitution and
\(\|y\|^2=(1-t)(1+t)\). As \(\|x\|\) tends to infinity,
\(s(x)\) tends to \(N\). For \(n\geq1\), the extension
sending the added point at infinity to \(N\) is a continuous
bijection from the one-point compactification onto the sphere.
Its inverse is continuous because this is a map from a compact
space to a Hausdorff space. For \(n=0\), adjoining an isolated
point to the one-point space gives the corresponding two-point
space and the pair \((S^0,\{N\})\).

For \(n\geq1\), the sphere has the CW description consisting
of the zero-cell \(N\) and the open \(n\)-cell
\(S^n\setminus\{N\}\). One explicit characteristic map
is obtained on the open unit ball by composing
\(u\mapsto u/(1-\|u\|)\) with \(s\), and by sending
the boundary to \(N\). Its inverse on the open cell uses
\(s^{-1}\), followed by \(x\mapsto x/(1+\|x\|)\).
The cellular cochain complex has \(k\) in degrees zero and
\(n\), and zero differential. When \(n=1\), the differential
is zero because the two oriented endpoints of the one-cell
attach to the same point. For \(n>1\), there is no intervening
cell. For \(n=0\), the two points give \(H^0(S^0;k)=k^2\).
These computations yield \(\chi(S^n)=1+(-1)^n\).
Since the sphere is compact, allowing all supports or compact
supports gives the same cohomology and the same Euler characteristic.

The recurrence can also be read directly through the source's
hemisphere argument. Use the open cover
\(U=\{t>-1/2\}\), \(V=\{t<1/2\}\).
Stereographic coordinates from the opposite pole identify each
with an open ball, so both are contractible. The mutually
inverse maps
\[
 \begin{gathered}
 U\cap V\longleftrightarrow S^{n-1}\times(-1/2,1/2),\\
 (y,t)\longmapsto(y/\|y\|,t),\qquad
 (u,t)\longmapsto(\sqrt{1-t^2}\,u,t)
 \end{gathered}
\]
identify the intersection, which retracts to its equator by
\((u,t)\mapsto(u,(1-a)t)\), \(0\leq a\leq1\).
The Mayer--Vietoris sequence uses restriction to \(U,V\)
and the difference of the two restrictions to the overlap.
In a finite exact sequence the alternating dimensions sum
to zero, since the dimension of each term is the sum
of the ranks of the incoming and outgoing maps. Applying this to the cohomology sequence
gives \(\chi(S^n)=1+1-\chi(S^{n-1})\), with equality.
The starting value is \(\chi(S^0)=2\).

The maps \(\mathbb R^n\to\{0\}\) and
\(\{0\}\hookrightarrow\mathbb R^n\), together with the
homotopy \((x,a)\mapsto(1-a)x\), compute ordinary cohomology:
it is \(k\) in degree zero only.
For compact supports, use the definition
\[
 H_c^q(\mathbb R^n;k)
   =\varinjlim_K H^q(\mathbb R^n,\mathbb R^n\setminus K;k).
\]
Closed balls \(K\) form a cofinal family of compact subsets.
Under \(s\), the set
\(U_K=\{N\}\cup s(\mathbb R^n\setminus K)\) is a
contractible neighborhood of \(N\). Excision, removing
\(\{N\}\) from the pair \((S^n,U_K)\), gives
\[
 H^q(S^n,U_K;k)
   \simeq H^q(\mathbb R^n,\mathbb R^n\setminus K;k).
\]
Inclusion \(\{N\}\hookrightarrow U_K\) is a homotopy
equivalence. The maps of relative long exact sequences
therefore identify \(H^q(S^n,U_K;k)\) with
\(H^q(S^n,\{N\};k)\). These maps commute with the
inclusions of balls, giving the comparison
\[
 H_c^q(\mathbb R^n;k)\simeq H^q(S^n,\{N\};k).
\]
The relative cellular cochain complex has just the one
\(n\)-cell. Thus its cohomology is \(k\) in degree
\(n\) and zero otherwise. The same assertion for \(n=0\)
removes one of the sphere's two zero-cells.

The map forgetting supports is induced, before taking the
direct limit, by
\(H^q(\mathbb R^n,\mathbb R^n\setminus K;k)
\to H^q(\mathbb R^n;k)\).
For \(n>0\), the only nonzero source and target degrees
are different, so this map is zero in every degree. For
\(n=0\), the space is a point and both theories are its
ordinary cohomology, with the identity comparison. This
proves every displayed value and map.
\end{proof}

The transcription leaves a choice between equality and
inequality after the hemisphere expression on scan~58.
Reading that glyph as an inequality would give, already at
\(n=1\), the false assertion \(0\ne2-2\).
The recurrence proved above supplies the equality required
by the following induction. The later Euclidean-space line
uses subtraction of a closed point from a sphere, which is
the compact-support additivity of scan~56.
Its Euler characteristic is therefore \(\chi_c\), with
the value \((-1)^n\). For instance \(\mathbb R\) has
ordinary Euler characteristic \(1\) and compact-support
Euler characteristic \(-1\); the displayed support-forgetting
map specifies their cohomological relationship.

\section{Local coefficients in the Euler calculation}
\label{eul:sec-local-coefficients}

Cote~93, scan~60, folio~59, writes a compact-support Leray
sequence and an Euler multiplication formula for a locally trivial
bundle. Three symbols in its calculation require correction: the
finiteness conclusion concerns \(\mathcal E_{\chi_!}\), the fiber
sum has coefficient \((-1)^q\), and the local-system Euler sum
uses \(H_c^p\). The same page states a rank formula for every
local system over a space with finite constant-coefficient cohomology,
then proves it for a finite cellular filtration. That difference
in scope is substantive. We first give the finite-cell calculation,
then an explicit covering showing the failure of the unrestricted
finiteness assertion
\citep[scan~60, folio~59]{GrothCote93}.

\begin{proposition}[The finite cellular local-system formula]
\label{eul:prop-local-system-cells}
Let \(Y\) be a locally compact Hausdorff space with a finite closed
filtration whose successive differences are finite disjoint unions
of cells homeomorphic to Euclidean spaces. Let \(\mathcal L\) be
a local system of \(k\)-vector spaces of constant finite rank \(r\).
Then its total compact-support cohomology is finite dimensional and
\[
 \chi_c(Y;\mathcal L)
 =\sum_p(-1)^p\dim_k H_c^p(Y;\mathcal L)
 =r\sum_{\text{cells }C}(-1)^{\dim C}
 =r\chi_c(Y).
\]

For a locally trivial bundle \(f:X\to Y\) with fixed locally compact
Hausdorff fiber \(F\) of finite total compact-support cohomology, the
compact-support Leray calculation in this finite cellular base case is
\[
 \begin{aligned}
 \chi_c(X)
 &=\sum_{p,q}(-1)^{p+q}
       \dim_k H_c^p(Y;R^qf_!k_X)\\
 &=\chi_c(Y)\sum_q(-1)^q\dim_k H_c^q(F;k)
 =\chi_c(Y)\chi_c(F).
 \end{aligned}
\]
Here the spaces and sheaves are taken in the usual locally compact
Hausdorff setting for cohomology with proper supports; for locally
contractible CW spaces these are the ordinary compact-support
cohomology groups used above.
\end{proposition}

\begin{proof}
\label{eul:proof-local-system-cells}
On a cell \(C\simeq\mathbb R^d\), the local system is constant.
Explicitly, choose its fiber at the image of zero, and transport
along the image of each radial segment to a point of the cell.
Two paths with the same endpoints are homotopic there, so transport
has the same value; transport along the reversed path is its inverse.
These maps identify the restriction with the constant system
\(k^r\). Proposition~\ref{eul:prop-spheres-supports}, applied
to each of its \(r\) summands, gives \(H_c^d(C;\mathcal L)=k^r\)
and zero in the other degrees.

For a closed filtration step \(Y_{j-1}\subset Y_j\), the
open-closed long exact sequence has terms
\[
 \begin{aligned}
 \cdots&\to H_c^p(Y_j\setminus Y_{j-1};\mathcal L)
 \to H_c^p(Y_j;\mathcal L)\\
 &\to H_c^p(Y_{j-1};\mathcal L)
 \to H_c^{p+1}(Y_j\setminus Y_{j-1};\mathcal L)\to\cdots.
 \end{aligned}
\]
Starting from the empty space, this sequence proves finite total
dimension at every step. Alternating dimensions give additivity,
so each cell contributes \(r(-1)^d\). Taking the constant
rank-one system gives \(\chi_c(Y)\), proving the rank formula.

For the bundle, base change on a product chart
\citep[Theorem~4.5.4]{IVSchapira123} identifies the stalks of
\(R^qf_!k_X\) with \(H_c^q(F;k)\); transition homeomorphisms
induce its local-system transport. Thus these are finite-rank
local systems, with only finitely many nonzero degrees. The
compact-support Leray sequence is
\[
 E_2^{p,q}=H_c^p(Y;R^qf_!k_X)
   \quad\Longrightarrow\quad H_c^{p+q}(X;k).
\]
The rank formula just proved makes its total second page finite
dimensional. A differential on every page increases total degree
by one. Passing to its cohomology preserves the alternating total
dimension: each image removes two equal dimensions in consecutive
total degrees. The limiting page is the associated graded of a
finite filtration of the abutment, and dimensions add across that
filtration. Consequently the Euler characteristic of the abutment
equals the displayed sum over the second page. Applying the rank
formula with \(r=\dim_kH_c^q(F;k)\) and then summing in \(q\)
gives precisely the three equalities in the statement, with
\((-1)^q\) and compact supports throughout.
\end{proof}

\begin{example}[A two-sheeted cover over a cohomologically finite base]
\label{eul:ex-infinite-projective-ray}
Let \(Y\) be the ray \([0,\infty)\) with one copy of
\(\mathbb{RP}^2\) attached by a chosen basepoint at every positive
integer. Use coefficients \(k=\mathbb Q\). Then
\[
 H^q(Y;\mathbb Q)=
 \begin{cases}\mathbb Q,&q=0,\\0,&q\ne0,\end{cases}
 \qquad H_c^q(Y;\mathbb Q)=0\quad\text{for every }q.
\]
Let \(\mathcal L\) be the rank-one local system with monodromy
\(-1\) around the projective-plane generator at every attachment.
It satisfies
\[
 H_c^q(Y;\mathcal L)=
 \begin{cases}\displaystyle\bigoplus_{n\geq1}\mathbb Q,&q=1,2,\\
 0,&q\ne1,2.
 \end{cases}
\]
There is a locally trivial two-sheeted proper covering
\(f:X\to Y\), with fiber two points, for which
\[
 H_c^q(X;\mathbb Q)=
 \begin{cases}\displaystyle\bigoplus_{n\geq1}\mathbb Q,&q=1,2,\\
 0,&q\ne1,2.
 \end{cases}
\]
Thus the base and fiber have finite total ordinary and
compact-support cohomology, while the total space fails the
compact-support finiteness conclusion in the unrestricted
bundle assertion on scan~60.
\end{example}

\begin{proof}
\label{eul:proof-infinite-projective-ray}
Give the ray its vertices \(v_n\), \(n\geq0\), and edges
\(e_n\) from \(v_n\) to \(v_{n+1}\). At \(v_n\),
\(n\geq1\), attach the usual projective-plane one-cell
\(a_n\) and two-cell \(b_n\), whose attaching word is
\(a_n^2\). This is a locally finite, two-dimensional CW
space. Every point has a neighborhood in finitely many cells,
so it is locally compact. The function which equals the ray
coordinate and is constant with value \(n\) on its \(n\)-th
projective plane is continuous and proper: the inverse image
of a bounded closed interval lies in a finite union of compact
cells. In particular compact sets meet only finitely many cells.

Put \(A=\bigoplus_{n\geq0}\mathbb Q\) and
\(B=\bigoplus_{n\geq1}\mathbb Q\). The compact-support
cellular cochain complex with constant coefficients is
\[
 C_c^0=A,\qquad C_c^1=A\oplus B,\qquad C_c^2=B,
\]
with differentials
\[
 d^0 f=(Df,0),\qquad d^1(g,h)=2h,
 \qquad (Df)_n=f_{n+1}-f_n.
\]
The first formula is the oriented endpoint difference on a
ray edge; a loop has the same endpoint twice. The second
is the degree-two attaching map of its projective two-cell.
The operator \(D:A\to A\) has the explicit inverse
\[
 (D^{-1}g)_n=-\sum_{j\geq n}g_j.
\]
For a finitely supported \(g\), this is finitely supported,
and subtracting consecutive tail sums proves both inverse
identities. Multiplication by two is an isomorphism over
\(\mathbb Q\). The displayed complex is therefore exact
in every degree, proving \(H_c^*(Y;\mathbb Q)=0\).
Here is the finite relative model for this compact-support
calculation. Truncate the ray at \(N+1/2\), retaining the
first \(N\) planes, and call the resulting finite complex
\(K_N\). Its complement of the final endpoint is the open
set \(U_N\subset Y\) of height less than \(N+1/2\).
The pair consisting of \(K_N\) and that endpoint computes
\(H_c^*(U_N)\); a local system extends along the final
half-edge. Its relative cochain complex has ray vertices
\(0,\ldots,N\) and ray edges \(0,\ldots,N\), with
last coboundary coordinate \(-f_N\), since the endpoint
is relative. Extension by zero into the next such complex
adds zero on the new cells. The displayed differentials
commute with this map: the new vertex coordinate is zero,
so the old last edge still has value \(-f_N\), and the
new loop coordinate receives zero. The same check applies
to the twisted differential below. These are the cellular
models of extension by zero for compact supports. Every
compact subset lies in some \(U_N\); their direct limit
is exactly the finite-support complex displayed above.
Exactness of filtered direct limits of vector spaces then
identifies its cohomology with the support direct limit.

For ordinary cochains, replace each direct sum by the
corresponding product. The ray operator is onto: for any
sequence \(g\), put \(f_0=0\) and
\(f_n=\sum_{j=0}^{n-1}g_j\). Its kernel is the constant
sequences. The same loop and two-cell differentials then
give ordinary cohomology \(\mathbb Q\) in degree zero only.

For \(\mathcal L\), transport along the ray is the identity
and transport around \(a_n\) is \(-1\). This is consistent
with the attaching relation \(a_n^2=1\), so it defines a
local system. The cellular differential from that vertex to
its loop is \((-1)-1=-2\). The differential from its loop
to the two-cell is \(1+(-1)=0\): the two traversals of
the attaching loop have opposite transported coefficients.
The compact-support complex consequently has
\[
 d^0f=(Df,(-2f_n)_{n\geq1}),\qquad d^1=0.
\]
It has no degree-three term. Hence its degree-two cohomology
is the entire space \(B\). Injectivity of \(D\) gives
zero cohomology in degree zero. Write \(R:A\to B\) for
restriction to the positive indices and \(T=D^{-1}\).
The map
\[
 \pi:A\oplus B\longrightarrow B,\qquad
 \pi(g,h)=h+2RTg
\]
has kernel exactly \(\operatorname{im}d^0\): its kernel
condition says \((g,h)=(g,-2RTg)=d^0(Tg)\).
It is onto, and its induced degree-one quotient isomorphism
has inverse \(b\mapsto[(0,b)]\). The reverse composite
is the identity because
\((g,h)-(0,\pi(g,h))=d^0(Tg)\).
This proves the complete compact-support group table for
\(\mathcal L\), with its inverse maps.

Construct \(X\) from two copies of the ray, labeled \(+,-\).
For each positive integer \(n\), take the antipodal covering
\(S^2\to\mathbb{RP}^2\) and attach the two preimages of
the chosen basepoint to the two ray points labeled \(n\).
Map each ray by the identity and each sphere by this covering.
Away from the attaching points this is a two-sheeted covering.
At an attaching point, a small simply connected neighborhood
in the projective plane together with a small ray interval
has two disjoint lifts, each mapped homeomorphically to that
neighborhood. Thus the whole map is a locally trivial
two-sheeted cover. It is proper: the inverse image of a
compact subset lies in the two finite ray segments and the
finitely many compact spheres over a bounded height interval,
and is closed there.

The relation to the local system can be seen directly on
cochains. Each base cell has two lifts, hence two coefficient
slots. Along the ray their transport is the identity; around
\(a_n\) their transport interchanges the slots. The inverse
linear maps
\[
 (u,v)\longmapsto\left(\frac{u+v}{2},\frac{u-v}{2}\right),
 \qquad (a,b)\longmapsto(a+b,a-b)
\]
identify this transport with the direct sum of the trivial
representation and the sign representation. They commute
with the endpoint and attaching-word differentials, since
the transposition becomes \((a,b)\mapsto(a,-b)\).
Applied on every cell, they give inverse cochain maps
\[
 C_c^*(X;\mathbb Q)
   \simeq C_c^*(Y;\mathbb Q)\oplus C_c^*(Y;\mathcal L).
\]
They preserve finite support because the cover has two
sheets. Taking cohomology and using the computed two summands
gives \(B\) in degrees one and two and zero in every
other degree for \(X\).
The fiber has two points and \(H_c^0=\mathbb Q^2\).
This verifies all finiteness assertions and the failure
upstairs, with the exact comparison maps.
\end{proof}

The three notation corrections on scan~60 are necessary
inside the finite cellular computation. They do not establish
its unrestricted local-system finiteness claim. The source's
finite-filtration argument is valid in
Proposition~\ref{eul:prop-local-system-cells}, and
Example~\ref{eul:ex-infinite-projective-ray} gives the obstruction
to removing that scope.

\paragraph{The cellular methods in the literature.}
For the sources of the ray example see the note on
p.~\pageref{eul:sf-leray-local-systems}. For the ordinary
counterexample with finite totals see
Example~\ref{ecx:ex-telescope}.
The finite-cell Euler calculation uses the cycle-boundary rank argument
in Hatcher's Theorem~2.44 and proof
\citep[pp.~146--147]{Hatcher2002}.  For a local system on a finite CW complex the
cochain term is \(C^q=\bigoplus_{e\text{ a }q\text{-cell}}L_{x_e}\).
The same two exact sequences, with cycles \(Z^q\) and boundaries
\(B^q\), give
\[
 \dim C^q=\dim H^q+\dim B^q+\dim B^{q+1};
\]
their alternating sum gives the formula already proved above.
Hatcher's discussion of local coefficients and finite cellular
cochains supplies the corresponding human method references
\citep[pp.~334--335]{Hatcher2002}.  In our ray example, evaluation on
the chosen lifted cells sends a compact cellular cochain to its
finitely supported list of coefficient-fiber values; assigning those
values to the same cells is its inverse.  The boundary formulas above
then give the displayed compact cochain differentials.  The use of
relative pairs and extension by zero is specified in that calculation.
\subsection{Source correction}
\begin{correction}[The sphere recurrence and the Euclidean support symbol]
\label{eul:sf-spheres-supports}
Cote~93, scan~58, folio~57, computes the Euler
characteristic of a sphere by hemispheres. The glyph before
\(2-\chi(S^{n-1})\) contains an additional crossing stroke.
The required relation is equality, as the following induction
and Proposition~\ref{eul:prop-spheres-supports} prove. In
the later line for \(\mathbb R^n=S^n\setminus\{N\}\),
the symbol must be \(\chi_!\), written \(\chi_c\) here,
because the calculation uses the compact-support additivity
stated on scan~56, folio~55. The ordinary value is
\(1\), and the compact-support value is \((-1)^n\).
The proof gives both cohomology groups and their canonical
comparison map, including \(n=0\).

\end{correction}

\begin{correction}[Compact-support Leray and the scope of the rank formula]
\label{eul:sf-leray-local-systems}
Cote~93, scan~60, folio~59, uses a compact-support Leray
sequence. Its finiteness conclusion should read
\(X\in\mathcal E_{\chi_!}\), its fiber Euler sum requires
\((-1)^q\), and its local-system Euler sum requires
\(H_c^p(Y;\mathcal L)\).

There is also a mathematical restriction. The page states the
local-system rank formula under constant-coefficient finiteness
alone, then verifies it using a finite cellular filtration.
Proposition~\ref{eul:prop-local-system-cells} proves that
finite cellular case and the resulting Leray calculation.
Example~\ref{eul:ex-infinite-projective-ray} disproves the
unrestricted assertion: a ray with a projective plane at every
positive integer has zero compact-support cohomology over
\(\mathbb Q\), while its sign local system and associated
two-sheeted cover have \(\bigoplus_{n\geq1}\mathbb Q\)
in degree two. The explicit covering and cochain isomorphisms
are proved on p.~\pageref{eul:proof-infinite-projective-ray}.
This additional counterexample is by GPT-6 Astra (OpenAI),
ChatGPT Pro mode.
\end{correction}

\section{How much finiteness does an Euler formula need?}
\label{ecx:sec}

There are two distinct tests for a bundle with two sheets.
Is its Euler characteristic defined at all? If it is, must
it be twice that of its base? The ray in
Example~\ref{eul:ex-infinite-projective-ray} fails the first
test for compact supports. The telescope below fails the
second for ordinary cohomology. Both tests lead back to the
same question on scans~60 and~62 of cote~93. What happens to
Euler characteristic when we allow local coefficients?

Read scans~56, 58, 60, 62, 64 and~66 in that order
\citep[archive sheets~55--65, odd folios]{GrothCote93}.
The last two give a geometric answer to the finiteness
question. Readers interested chiefly in the difference between
the two Euler characteristics can go directly to
\S\ref{ecx:sub-end}. For the first five axioms and the scope
of uniqueness see \S\ref{ecx:sub-unique}.

\subsection{Excision and the choice of supports}
\label{ecx:sub-exact}

The margin on scan~56 specifies singular cohomology. A word
apparently referring to sheaves is struck out. This matters for
the two exact sequences invoked there. We give their hypotheses
first, following the reading of the axioms by Claude Opus~5.5
and the checks in \citet[EC01--EC14]{IVPro93} and
\citet[part~a, \S3]{IVSAfour116}.

\paragraph{Compact comparison and subtraction.}
On a compact space the whole space is a final support, proving
(a), including equivalence of the two finiteness conditions.
For a closed subspace \(Z\subset X\) and \(U=X\setminus Z\),
the exact sequence used in (b) has consecutive terms
\[
  H_c^i(U;k)\longrightarrow H_c^i(X;k)
    \longrightarrow H_c^i(Z;k)\longrightarrow H_c^{i+1}(U;k).
\]
In each degree the middle term is an extension of a subspace of
the term on its right by a quotient of the term on its left.
Thus finiteness of any two of the three graded spaces forces
finiteness of the third, including vanishing in high degrees.
It follows that \(\chi_c(X)=\chi_c(Z)+\chi_c(U)\).
The complement in the current transcription of scan~66(b)
agrees with scan~56. The alternative in the earlier notes
\citep[EC33]{IVPro93} would subtract a space from itself.

\paragraph{Closed covers.}\label{ecx:par-mv}
For \(X=A\cup B\) the corresponding part of (c) reads
\[
 H^i(X;k)\longrightarrow H^i(A;k)\oplus H^i(B;k)
       \longrightarrow H^i(A\cap B;k)\longrightarrow H^{i+1}(X;k).
\]
When Mayer--Vietoris applies, three finite totals imply the
fourth and
\(\chi(X)=\chi(A)+\chi(B)-\chi(A\cap B)\).
Grothendieck's bracketed strengthening follows from the same
subquotient argument. Knowing just the totals for \(X\) and
\(A\cap B\) already bounds the direct sum in the middle.
The covering condition on scan~56 disappears on scan~66.
It is indispensable. For \(X\) two points and \(A=B\) one
of them, the two sides are \(2\) and \(1\)
\citep[S66-c]{IVKEight123}. On the circle the same choice
of \(A,B\) gives \(0\) and \(1\) \citep[EC34]{IVPro93}.

For singular cohomology use, for example, subcomplexes or
a cover by interiors \citep[\S2.2, Theorem~2.20 and
Mayer--Vietoris]{Hatcher2002}. For the locally conical spaces
below one can also check both sequences by sheaves. Here are
the details of that comparison. On a locally compact Hausdorff
space the open and closed inclusions \(j,i\) give the sequence
\[
 0\longrightarrow j_!k_U\longrightarrow k_X
   \longrightarrow i_*k_Z\longrightarrow0 .
\]
For two closed sets covering \(X\), extension by zero of the
constant sheaves gives the exact sequence with terms
\(k_X,k_A\oplus k_B,k_{A\cap B}\), with restriction and
difference as maps. Both assertions can be checked on stalks.
Taking compactly supported cohomology in the first sequence
and ordinary cohomology in the second gives the desired
sequences for sheaves
\citep[\S3.2 and (4.3.2)]{IVSchapira123}.

On a locally contractible space ordinary cohomology with
constant coefficients agrees naturally with singular cohomology
\citep[theorem, p.~2]{IVSella123}. For compact supports apply
this comparison also to \(X\setminus K\) for compact \(K\).
The relative exact sequences give the comparison with supports
in \(K\), and the filtered union over \(K\) is exact over a
field. On a sheaf resolution this union is precisely the complex
of sections with compact support. Thus these arguments apply
when all the spaces in question are locally compact Hausdorff
and locally contractible. Closedness alone would not justify
singular excision on the initial, much larger domain.

\paragraph{Normalization.}
Axiom (d) is treated in \S\ref{eh:sec-homotopy-domain}.
Axiom (e) gives the point value \(1\). Subtracting a point
from itself gives zero for the empty space. A finite disjoint
sum belongs to either finiteness class exactly when each summand
does, and its number is their sum. The closed ball and
\([-\infty,\infty]^n\) both have value \(1\) for either
choice of supports. The appeal to compactness on scan~58
uses (a), although the line points to (b)
\citep[S58a]{IVKSeven122}. The filtration on the same sheet
works with closed successive stages, as in
Proposition~\ref{eul:prop-local-system-cells}. In particular
a stratum of \(f_i\) open \(i\)-cells contributes
\((-1)^i f_i\).

\subsection{Bundles, covers and the telescope}
\label{ecx:sub-bundles}

\paragraph{Ordinary coefficients.}\label{ecx:par-serre}
Scan~62 changes an upper index to a lower one. With a local
system \(L\) of finite rank \(b\), the dual of \(H_p(Y;L)\)
is \(H^p(Y;L^\vee)\). Dualizing the chain groups dualizes
transport, and taking vector-space duals is exact. There is
no assumption that \(L\) is self-dual. The sums on the sheet
are sums of dimensions \citep[EC19--EC22]{IVPro93}.

Suppose \(Y\) has the homotopy type of a finite CW complex.
Pull \(L\) back to this model. Choosing one lift of each cell
identifies the cellular chains with one fiber per cell. Changing
the lift changes the coordinates by transport. Thus the
alternating sum is \(b\chi(Y)\), however the differentials
depend on transport \citep[Theorem~2.44 and \S3.H]{Hatcher2002}.
For example, the circle with monodromy \(-1\) in characteristic
different from two has boundary \(-2\) between its two copies
of \(k\). Both homology groups vanish
\citep[P93-04]{IVDossier93}.

For a locally trivial bundle over such a base, take a fixed
fiber \(F\) with finite total homology over \(k\). The homology
Serre sequence, component by component, gives
\[
 E^2_{p,q}=H_p(Y;\mathcal H_q(F;k))\ \Longrightarrow\
 H_{p+q}(X;k).
\]
Here \(\mathcal H_q\) records transport around paths.
Over each base cell one takes the relative homology of a disk
times the fiber modulo its boundary times the fiber. Its shift
by the cell dimension gives the fiber group. The adjacent
boundary maps use the identifications on the attaching faces,
which explains the local coefficients in the next page
\citep[\S5.1, pp.~527--531 and ``Local Coefficients'', p.~537]{IVHSS123}.
The second page has finite total dimension. Its Euler sum is
\(\sum_q(-1)^q\dim H_q(F;k)\chi(Y)\). Each differential
cancels equal dimensions in consecutive total degrees. Hence
\(\chi(X)=\chi(Y)\chi(F)\), as in (g) under this hypothesis.

\paragraph{A second proof under the cover hypothesis.}
\label{ecx:par-cover}
Scan~60 replaces triangulability by a finite filtration.
Scan~62 proposes arbitrarily fine finite covers of a compact
base. The label at the first argument is uncertain, but that
argument survives on scan~60. Compare the discussion of the two labels on p.~61 by Claude Opus~5.5 with
\citet[EC18--EC20]{IVPro93}.

One suitable cover suffices. For ordinary cohomology take a
finite excisive cover trivializing \(L\), with finite total
cohomology on every intersection and a convergent cover
sequence. On every nonempty intersection \(V\) the contribution
is \(b\chi(V)\), with sign \((-1)^{s-1}\) for an intersection
of \(s\) members. Taking the same alternating sum for \(k\)
proves the formula. For compact supports take a finite open cover trivializing
\(L\), with finite total compact-support cohomology on each
intersection. Use the extension-by-zero complex on these
intersections.
It is exact after augmentation to \(L\), since at a point it
is the augmented simplicial chain complex on the cover members
containing that point, tensored with the fiber. The same
calculation uses \(\chi_c(V)\) throughout. For a finite closed trivializing cover of the compact
base, use the restriction complex. Its intersections are
compact and one needs their total cohomology to be finite. The two versions explain
why one needs to specify both supports and the type of cover
\citep[CL-SA03-1314 and P93-04]{IVDossier93}.

\paragraph{The compact-support sequence.}
\label{ecx:par-proper}
For locally compact Hausdorff spaces, composition of proper
direct images and base change give
\[
 R\Gamma_c(X;k)\simeq R\Gamma_c(Y;Rf_!k_X),\qquad
 (Rf_!k_X)_y\simeq R\Gamma_c(X_y;k).
\]
In a product chart, base change from \(F\to\{\mathrm{pt}\}\)
identifies the complex with the constant complex on that chart.
This proves the local-system assertion used in
Proposition~\ref{eul:prop-local-system-cells}, including the
effect of changing trivializations
\citep[(4.3.2), Theorem~4.5.4 and (4.5.5)]{IVSchapira123}.
The cohomology sheaves give the indicated Leray sequence.
For a global product they are constant, so finite total
compact-support cohomology of both factors suffices for (f)
in this setting. For ordinary cohomology, (f) follows directly
from the field K\"unneth formula in homology and duality.
For arbitrary spaces take CW approximations of both factors.
Their product is a weak homotopy equivalence since homotopy
groups and path components commute with products. Apply
\citet[Corollary~3B.7 and Propositions~4.13 and~4.21]{Hatcher2002}.
Finite total cohomology forces finite total homology,
and the signed dimension of the graded tensor product is
the product of the signed dimensions.

\begin{example}[Finite totals with the wrong product]
\label{ecx:ex-telescope}
Take the mapping telescope \(Y\) of
\(\mathbb{RP}^2\subset\mathbb{RP}^3\subset\cdots\)
and the telescope \(X\) of the corresponding sphere covers.
This example is due to GPT-6 Astra in ChatGPT Pro mode
\citep[EC21 and the telescope calculation]{IVPro93},
with the further check in \citet[part~a, \S3]{IVSAfour116}.
Each bounded portion of the height axis meets only finitely
many cylinders. These are locally compact CW complexes.
The antipodal involutions agree on the seams and act freely.
A point and its translate have disjoint neighborhoods, giving
an evenly covered neighborhood in the quotient \(Y\).

Any map from a sphere to \(X\) lands in a finite subtelescope,
which retracts onto its last sphere. Continuing to a sphere
of dimension greater than the dimension of the domain makes
the map null-homotopic. Thus \(X\) is connected and weakly
contractible, hence contractible by Whitehead's theorem
\citep[Theorem~4.5 and \S3.F]{Hatcher2002}.
The free cover is universal, so \(Y\) is a \(K(C_2,1)\). Over \(\mathbb Q\)
the half-sum and half-difference projections on cochains
upstairs split off the constant and sign systems downstairs.
They commute with the differential, so they split cohomology.
Only \(H^0(X;\mathbb Q)=\mathbb Q\) survives and the involution
acts trivially there. In the periodic resolution for the sign system the same acyclicity
is visible in the alternating maps \(g-1=-2\) and \(1+g=0\),
where \(g\) is the nonidentity element. Thus the sign system has Euler characteristic
zero despite its rank one. The covering has
\[
             \chi(X)=1,\qquad
             \chi(Y)\chi(\{\pm1\})=1\cdot2.
\]
This addresses the provisional formulation of scan~60.
The later geometric restriction makes a real difference.
Indeed \(Y\simeq\mathbb{RP}^\infty\) has nonzero homology
in every degree over \(\mathbb F_2\), as its cellular
boundaries are zero modulo two. It cannot have a finite
CW model.
\end{example}

Even rational finiteness and bounded dimension together do
not supply such a model. The telescope of the degree \(d\)
circle map, \(|d|\ge2\), has first integral homology
\(\varinjlim(\mathbb Z,\times d)=\mathbb Z[1/d]\), by sending
\(a\) at stage \(j\) to \(a/d^j\), starting with \(j=0\).
Every cycle and every bounding chain lies in a finite stage.
This proves the direct-limit assertion and gives rational
Betti numbers \(1,1,0,\ldots\), whereas the integral group
is not finitely generated \citep[P93-04]{IVDossier93}.

\subsection{The link at infinity}
\label{ecx:sub-end}

Here is the calculation boxed on scan~64. Picture the interior
of a compact surface with one boundary circle. Moving the end
inward leaves a compact surface with boundary. Forgetting the
boundary in a relative cohomology calculation changes the
Euler number by that of a circle, hence by zero. For an open
interval the corresponding boundary consists of two points,
and the change is \(2\). The formula treats both cases at once.

\paragraph{Which spaces?}\label{ecx:par-class}
Scan~62 starts the induction with the empty space in
\(\mathcal C_{-1}\), then describes compact spaces in
\(\mathcal C_n\) by cone neighborhoods at every point.
The link is written \(S\in\mathcal E_{n-1}\) in the current
transcription. The letters in the margin are also
\(\mathcal E\). We follow the explicit interpretation of pp.~61--65 by Claude Opus~5.5 and in
\citet[EC23--EC31]{IVPro93}. Take all compact members to be Hausdorff and require the links to lie in
\(\mathcal C_{n-1}\), and take the cone on the empty link
to be a point. Every point corresponds to the vertex in its
own chart. The index is bounded on each compact member.
For \(X\) locally compact Hausdorff, require the one-point
compactification \(\widehat X\) to be such a compact member.
For compact \(X\), adjoin an isolated point. This is the
reading of \(\mathcal E_\infty\) used in what follows.

There is already a useful check at index zero. A compact
discrete space is finite. An infinite discrete space has
infinitely many independent degree-zero classes and its
compactification fails local contractibility at infinity.
The marginal description by discrete spaces cannot be used
without the compactification condition.

\begin{proposition}[The compact core]\label{ecx:prop-core}
Under this interpretation \(X\) and \(\widehat X\) have the
homotopy type of finite polyhedra. If \(S\) is the link of
the added point \(\omega\), then
\begin{equation}\label{ecx:eq-defect}
 \chi_c(X)=\chi(\widehat X)-1,\qquad
 \chi(X)-\chi_c(X)=\chi(S).
\end{equation}
Both numbers are independent of the field.
\end{proposition}

\begin{proof}
We supply the details of the verification marked on scan~64,
following \citet[part~a, \S3]{IVSAfour116} and
\citet[CL-SA03-1252--1254 and MP-SA03-192]{IVDossier93}.

\emph{Finiteness.}
The compact members embed in finite-dimensional Euclidean
space. Indeed if a link embeds by \(u:S\to\mathbb R^m\),
then \((s,r)\mapsto(r,r u(s))\) embeds its closed cone.
The vertex has arbitrarily small conical neighborhoods, by
compactness of the link. Choose finitely many chart interiors
covering the compact space and a partition of unity
\((\lambda_i)\) subordinate to them. With \(u_i\) the chart
embeddings, the coordinates
\((\lambda_i,\lambda_i u_i)_i\), extended by zero off the
charts, separate points. Compactness makes the resulting map
an embedding. This proves the induction, including metrizability.
The small cones contract to their vertices.
By \citet[Proposition~2.9, p.~298]{IVGM123}, a finite-dimensional
locally compact, locally contractible separable metric space is
an absolute neighborhood retract. For a compact such retract,
\citet[Corollary~5.3, p.~13]{IVWest123} gives a compact
polyhedron up to homotopy. The compactness is essential in
this last use. In West's proof the compact Hilbert cube
manifold mapping to the retract has a product model with a
locally finite complex, which must then be finite.

\leavevmode\phantomsection\label{ecx:par-cut}\emph{Cutting off the cone.}
Take the radial coordinate \(0\le r\le1\) at \(\omega\),
shrinking the chart so its closed cone lies in a neighborhood
where the coordinates apply. Remove \(r<1/2\) and call the
remaining compact space \(K\). On the punctured cone the map
\[
             r\longmapsto (1-t)r+t\max\{r,1/2\},
             \qquad 0\le t\le1 ,
\]
fixes the outer collar and extends by the identity. It is a
strong deformation retraction of \(X\) onto \(K\).
In particular the conclusion here concerns ordinary cohomology.

At the cut, \(K\) has product charts of a link neighborhood
with a half interval. These are locally contractible, so the
same retract theorem applies to \(K\). One can also verify
the stronger membership assertion of the sheet. For a closed
cone \(C(L)\) with tip at radius zero, the product with
\([0,1]\) at the corner has a conical neighborhood obtained
by imposing \(r+t\le1\). Its section \(r+t=1\) is \(C(L)\).
Closed cones on compact members are themselves compact
members by induction. At the tip use the given link, at the
base use the half-interval construction with a smaller link,
and in between use the same construction with \(|t|\) in
place of \(t\). The section in the last case is two cones
joined along their bases, the suspension of the smaller link.
For clarity, include suspensions in the induction. At each
suspension tip use the original link and elsewhere use the
interior product chart just described. The induction begins
with a point for the cone and two points for the suspension
of the empty link. Thus cutting creates admissible charts.

\emph{Counting the end.}
If \(\omega\) is isolated, \(K=X\) and \(S=\varnothing\).
Otherwise write \(T\) for the closed half-cone. In
\(\widehat X=K\cup T\) the two pieces meet along \(S\).
Thicken both across the cut to get an open cover whose
intersection retracts onto \(S\). Mayer--Vietoris gives
\[
   \chi(\widehat X)=\chi(K)+1-\chi(S).
\]
Removing \(\omega\) gives the first equality
of~\eqref{ecx:eq-defect} by (b), and the retraction gives
the second. Equivalently, rescaling the open collar identifies
\(X\) with \(K\setminus S\). Thus \(H_c^*(X;k)\) is computed
by \(H^*(K,S;k)\), using the compact pair and excision along
the collar. All the ordinary Euler numbers just used are
finite alternating cell counts, proving field independence.
\end{proof}

For \(\mathbb R^n\), \(n>0\), the difference is
\(1-(-1)^n=\chi(S^{n-1})\). More generally the interior of a
compact manifold with collared boundary has the boundary for
its link at infinity, by collapsing the outer edge of the
collar. The ordinary and relative complexes of the compact
manifold give the same comparison. A homotopy equivalence
need not preserve compact supports, as the real line and a
point show. The two signs on scan~66(d) must be distinguished.
Homeomorphisms preserve the compact-support number, as do
proper homotopy equivalences.

\paragraph{The bundle question on scan~66.}
\label{ecx:par-extension}
Grothendieck retains a relative polyhedral base and asks whether
that restriction is needed. The ordinary formula now follows
from the finite model and \S\ref{ecx:par-serre}. For compact
supports one must still treat monodromy at infinity. Here is
the consequence of the compact-pair description above and
the local-system argument of \citet[EC17--EC20, EC37]{IVPro93}
and \citet[P93-04]{IVDossier93}.

Identify the base \(Y\) with \(K\setminus S\).
Any local system \(L\) on \(Y\) extends to \(K\). Indeed
push the boundary slightly inward in a collar, leaving the
rest fixed. Pulling \(L\) back by this map \(K\to Y\) gives
an extension \(\bar L\), since the composite on \(Y\) is
homotopic to the identity there. No extension across the
collapsed point \(\omega\) has been assumed.
For constant finite rank \(b\), the compact pair gives
\[
 \chi_c(Y;L)
    =\chi(K;\bar L)-\chi(S;\bar L|_S)
    =b\bigl(\chi(K)-\chi(S)\bigr)=b\chi_c(Y).
\]
Indeed use the open-closed sequence with \(\bar L\) on
\(K\). The ordinary comparisons on \(K,S\) with local
coefficients follow locally on trivializing opens from the
constant-coefficient comparison. Equivalently, take a finite
trivializing open cover of each compact space and compare
Mayer--Vietoris on its intersections. All those intersections
are locally contractible. The finite models give finite total
cohomology on \(K,S\) by the cellular argument, so exactness
also gives the required finiteness on \(Y\).

Apply this to \(L=R^q f_! k_X\) for a locally trivial bundle
\(f:X\to Y\) of locally compact Hausdorff spaces, with fixed
fiber of finite total compact-support cohomology. Only finitely
many \(q\) occur. The argument of
\S\ref{ecx:par-proper} gives
\(\chi_c(X)=\chi_c(Y)\chi_c(F)\) in sheaf cohomology,
hence also with singular compact supports for the locally
contractible spaces considered here. This settles the
restriction under the stated recursive interpretation.
The telescope and the ray do not test this assertion.

\subsection{What the first five axioms determine}
\label{ecx:sub-unique}

On scan~66 the main sentence asserts existence. The margin
asks about uniqueness on the full class. The reading of the uniqueness claim on p.~65 by Claude Opus~5.5 and the
transcription differ here. We follow the latter
\citep[S66-c and the questions on scan~66]{IVKEight123}.
The argument below gives the conditional conclusion of
\citet[EC36--EC41]{IVPro93} and \citet[part~a, \S3]{IVSAfour116}.

First consider the difference of a finite polyhedron and a
subpolyhedron. Subdivide so that the pair is simplicial.
On compact simplices (a), (d) and (e) give \(1\), and (b)
gives zero for the empty set. Subtract the boundary of each
simplex, working by increasing dimension. For an \(n\)-simplex
the proper faces have total
\[
       \sum_{j=0}^{n-1}(-1)^j\binom{n+1}{j+1}
           =1-(-1)^n.
\]
Thus (b) forces the value \((-1)^n\) on its interior.
The relative skeleta give the compact-support sum.
These differences are admissible. In the barycentric
subdivision, let \(h\) be the sum of the coordinates at
vertices outside the removed subpolyhedron. Near \(h=0\),
each point with \(0<h<1\) is uniquely the mixture of its
two normalized faces with weights \(1-h,h\). Varying the
weights gives a product with the compact polyhedral level
\(h=1/2\). Collapsing the removed subpolyhedron to infinity
caps this product by a cone. If the level is empty the added
point is isolated. For the
ordinary value pass to the barycentric subdivision and retain
the full subcomplex spanned by vertices outside the removed
subpolyhedron. On the complement, the sum of the retained
barycentric coordinates is positive. Set the other coordinates
to zero and normalize the retained ones by this sum. Straight
interpolation in each simplex is a deformation retraction.
This forces the ordinary value by (d).

Now apply the same argument to finite models of \(X\) and
\(\widehat X\) in Proposition~\ref{ecx:prop-core}. Finite
polyhedra are admissible by their local simplicial links.
Axiom (d) therefore forces both ordinary values. Compact
comparison and subtraction of the added point force
\(\chi_c(X)\). This proves uniqueness under the interpretation
of \S\ref{ecx:par-class}, without assuming a triangulation of
\(X\). If the link condition has a wider meaning, that further
question remains open here.

\paragraph{Triangulation and the finite model.}
\label{ecx:par-triang}
The low-dimensional margin on scan~62 starts with discrete
spaces, graphs and locally triangulable spaces. With finite
links the one-dimensional charts are finite stars. In a compact
member the points of valence other than two form a closed
discrete set and hence are finite. Cutting off disjoint small
stars leaves a compact one-manifold with boundary, a finite
union of circles and closed intervals. Cones on these finite
graphs give the local two-dimensional assertion. Passing
from local to global triangulations for arbitrary singular
links is a separate issue. The margin cancels a phrase about
the compact case in dimension three. Moise's theorem concerns
three-manifolds. We leave the general singular cases beyond
the argument above undecided.

The question in dimension four has a negative answer even
for manifolds. Freedman's compact \(E_8\) manifold has
ordinary Euclidean charts with spherical links. Casson's
obstruction rules out a triangulation. For the distinction
between a piecewise linear structure and a triangulation here
we rely on \citet[\S1, pp.~2--3]{IVMan123}, who reports
both results \citep[see also][EC25--EC26]{IVPro93}.
The finite homotopy model still gives a finite category.
Order the nonempty simplices of a finite simplicial model
by inclusion. Chains form its barycentric subdivision.
This observation gives no minimal number of arrows
\citep[C-SA04-71--72]{IVDossier93}.

\paragraph{The other faces of these sheets.}\label{ecx:par-sheets}
Scan~55 is a cover with a doubtful first symbol. The
subsequent text identifies the pair of Euler characteristics.
The list on scan~68 passes from orientations and embeddings
to homology, Euler characteristics and coverings, then from
the fundamental group to Galois theory, functions of a complex
variable and the Weil conjectures. The list supplies no argument
connecting these topics. For the projective differential on
scan~72 see \S\ref{pr:sec-two}. For the separate question on
scan~83 see \S\ref{lps:sec}.

A typescript runs in the opposite order, scans~67, 65, 63,
61, 59, 57, printed pages~5--10 with the middle pagination
partly inferred. It asks how teaching institutions should
organize research. The four aims are the preservation and
diffusion of knowledge, its increase, training through research
and the development of the region. The report goes on to
distinguish basic and supplementary funding and asks how to
evaluate results without assigning funds mechanically.
The table on scan~61 gives the following amounts in millions
of francs \citep[EC43--EC45]{IVPro93}.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\hline
 &1971&1972&1973&1974&1975&1976\\
\hline
Operating funds &190&206&223&249&257&275\\
Equipment &87&92&93&93&104&79\\
Total &277&298&316&342&361&354\\
\hline
\end{tabular}
\end{center}
The last column supports the inserted digit in \(354=275+79\).
The agreement slips on scan~61 and the differing readings of
an accent on scan~67 concern this typescript
\citep[T61-agreement and T67-accent]{IVKEight123}.
Neither its authorship nor the date of the handwritten
mathematics follows from the budget. The intervening cover
on scans~69--70 carries names and an address. The short
heading is uncertain. No identification is required for
the argument. For the separate typescript exercises on
scans~52 and~50 see \S\ref{ban:sub-res}.
The gaps at~71, 79 and~85 in this stretch correspond to leaves
listed as blank in the reading notes
\citep[opening census and EC42--EC46]{IVPro93}.
The archive folios and working labels on scans~47, 72, 76,
86 and~91 supply no continuous authorial pagination or date
\citep[SA03-1220 and SA04-264]{IVDossier93}.
\section{Embedded graphs and the genera of their complementary surfaces}
\label{sge:sec-embedded-graphs}

Cote~67 studies a compact one-dimensional complex \(K\) in an
oriented closed surface. Scan~7, folio~6, writes the
Euler identity for its complementary surfaces, then divides it
by two with an incorrect coefficient of \(\lambda-1\).
The same page's genus-one note asserts that all complementary
genera vanish. Both points are decided by the actual surface
decomposition
\citep[scans~3, 5 and~7, folios~2, 4 and~6]{GrothCote67}.

Let \(K\) be a nonempty connected finite graph embedded in a
closed connected oriented surface \(\Sigma_g\) of genus \(g\).
Choose a closed regular neighborhood \(N\) with its deformation
retraction onto \(K\), and let \(F_1,\ldots,F_m\) be the
compact connected components of
\(\Sigma_g\setminus\operatorname{int}N\). Write
\[
 \begin{gathered}
 \lambda=\dim_{\mathbb Q}H_1(K;\mathbb Q),\qquad
 h=g(N),\qquad g_j=g(F_j),\\
 \nu_j=|\pi_0(\partial F_j)|,\qquad b=\sum_j\nu_j.
 \end{gathered}
\]
The boundary circles of \(N\) are exactly these \(b\) circles.
Each \(\nu_j\) is positive: a component with no boundary
would be open and closed in the connected surface and disjoint
from the nonempty neighborhood \(N\).

These compact surfaces also describe the original open faces
of \(\Sigma_g\setminus K\). In a regular neighborhood,
\(N\setminus K\) is the union of the boundary collars
running towards the graph. Attaching each collar to its
boundary component of \(F_j\) identifies the components
with the open faces. For an explicit homeomorphism with
\(\operatorname{int}F_j\), take a collar coordinate
\(t\in[0,1]\) inside \(F_j\). Reparametrize the attached
outer collar by a coordinate \(r\in(-\infty,0]\), and
put \(r=t\) on the inner collar. On the combined collar
send \(r\) to \(\exp(r-1)\in(0,1]\), and use the
identity off the inner collar. The inverse there is
\(r=1+\log t\). The maps agree at the inner edge and
are inverse homeomorphisms. Thus the genus and the number
of ends of the open face are precisely \(g_j,\nu_j\).

\begin{proposition}[The Euler coefficient and the genus decomposition]
\label{sge:prop-graph-euler}
With these definitions,
\[
 2-2g=(1-\lambda)+\sum_{j=1}^m(2-2g_j-\nu_j),
\]
and therefore
\[
 g-1=\frac12\sum_{j=1}^m(2g_j-2+\nu_j)
               +\frac12(\lambda-1).
\]
The more refined identities are
\[
 \lambda=2h+b-1,
 \qquad
 g=h+\sum_{j=1}^m g_j+b-m
   =h+\sum_{j=1}^m g_j+\sum_{j=1}^m(\nu_j-1).
\]
\end{proposition}

\begin{proof}
\label{sge:proof-graph-euler}
For a connected graph with \(v\) vertices and \(e\) edges,
the cellular boundary map sends an oriented edge to its
terminal vertex minus its initial vertex. Its image is
the codimension-one subspace of vertex coefficients with
sum zero: paths in a spanning tree express every difference
of two vertices as a sum of edge boundaries. Hence its
rank is \(v-1\), and
\(\lambda=e-v+1\). Thus \(\chi(K)=1-\lambda\).
The inclusion \(K\hookrightarrow N\) and the chosen
retraction are inverse up to the regular-neighborhood
deformation, giving \(\chi(N)=\chi(K)\).

A compact connected oriented surface of genus \(a\)
with \(c\) boundary circles has Euler characteristic
\(2-2a-c\). Indeed, capping those circles by disks
gives the closed genus-\(a\) surface with one zero-cell,
\(2a\) one-cells and one two-cell; each cap adds one
to the Euler characteristic because its attaching circle
has Euler characteristic zero. In particular
\[
 \chi(N)=2-2h-b,\qquad
 \chi(F_j)=2-2g_j-\nu_j.
\]

The surface \(\Sigma_g\) is the union of \(N\) and
the \(F_j\), glued along their actual boundary circles.
Choose compatible finite cell structures on those circles
and on the surfaces. In counting the cells of the glued
surface, each common boundary cell is counted twice and
must be subtracted once. Each boundary circle has one
zero-cell and one one-cell, so its net contribution is
zero. This gives
\[
 \chi(\Sigma_g)=\chi(N)+\sum_j\chi(F_j).
\]
Substitution yields the first formula. Negating it and
dividing by two gives exactly the second formula, including
the coefficient \(1/2\) of \(\lambda-1\).
Equating \(1-\lambda\) with \(2-2h-b\) gives
\(\lambda=2h+b-1\). Substituting this in the first
identity and using \(\sum_j\nu_j=b\) gives the final
genus decomposition.
\end{proof}

\begin{proposition}[The torus criterion for planar complementary faces]
\label{sge:prop-torus-face-genus}
For an embedded connected finite graph \(K\) in a torus,
all the complementary genera \(g_j\) are zero exactly
when \(K\) is not contained in an embedded disk.
Equivalently, a genus-one complementary component exists
exactly when \(K\) is contained in a disk. In that case
the genus-one component is unique and has one boundary
circle, and all other complementary components are disks.
\end{proposition}

\begin{proof}
\label{sge:proof-torus-face-genus}
For the torus the preceding decomposition reads
\[
 1=h+\sum_jg_j+\sum_j(\nu_j-1).
\]
Every term on the right is a nonnegative integer. Suppose
some \(F_{j_0}\) has genus one. It is the only such
component; \(h=0\), and every \(\nu_j=1\).
All the other \(F_j\) therefore have genus zero and
one boundary circle and are disks. Glue these actual
disks to \(N\) along their boundary circles. The
resulting embedded compact surface \(D\) has genus
zero and the single boundary belonging to \(F_{j_0}\),
so it is a disk. The graph lies in its interior, since
it lay in the interior of \(N\). This constructs the
required disk as a subset of the given torus.

Conversely, suppose \(K\) lies in a disk. Enlarge that
disk slightly in a boundary collar if necessary so that
\(K\) lies in its interior, and choose \(N\) there.
The open-face homeomorphisms above show that the resulting
genera are independent of this smaller neighborhood choice.
Cap the outer disk by a second disk to form a sphere.
The genus decomposition for this sphere gives
\[
 0=h+\sum_jg_j+\sum_j(\nu_j-1).
\]
Thus \(N\) is planar and every complementary surface
in the sphere is a disk. The component containing the
second cap is a disk; removing that cap leaves an annulus
between \(\partial N\) and the original outer disk
boundary. Returning to the torus replaces the cap by
the torus with the outer disk removed, a genus-one
surface with one boundary. Adjoining the annulus to
its boundary leaves that same surface type. Explicitly,
an inner collar with parameter \([0,1]\), together with
the attached collar with parameter \([-1,0]\), maps
to the inner collar by \(t\mapsto(t+1)/2\), fixing
the inner edge; its inverse is \(t\mapsto2t-1\), and
both maps are the identity on the remaining core.
All other complementary disks are unaffected. The torus
therefore has exactly the asserted genus-one component.
This proves both directions and the additional conclusions.
\end{proof}

A concrete counterexample to the source's unrestricted
genus-one note is an interval in a small coordinate disk
of \(\mathbb R^2/\mathbb Z^2\). For example take
\[
 K=\{(t,0)\bmod\mathbb Z^2:|t|\leq1/8\}.
\]
The image of the ellipse
\(x^2/(1/4)^2+y^2/(1/8)^2\leq1\) is an embedded
disk neighborhood \(N\). The coordinate projection
to the interval, clamping \(x\) to \([-1/8,1/8]\)
and sending \(y\) to zero, is a retraction; the straight
homotopy between it and the identity stays in the convex
ellipse and fixes \(K\). The complement is a once-punctured
torus. Thus \(\lambda=0\), \(g_1=1\), and \(\nu_1=1\).
The corrected Euler formula gives \(g-1=1/2-1/2=0\).
Replacing its final coefficient by \(3/2\), as in the
intermediate line on scan~7, would instead give
\(1/2-3/2=-1\). Both corrections are therefore witnessed
on one explicit embedded graph.

For a disconnected graph the contribution \(1-\lambda\) becomes
\(c-\lambda\), where \(c\) is the number of components. See
Section~\ref{ivs:cutgraph} for the calculation and
Section~\ref{ivs:collars} for the extra analytic data at a seam.
\subsection{Source correction}
\begin{correction}[The graph Euler coefficient and a genus-one exception]
\label{sge:sf-euler-torus}
Cote~67, scan~7, folio~6, first gives the correct
Euler identity for a graph and its complementary surfaces.
After division by two, the coefficient of \(\lambda-1\)
must be \(1/2\). The intermediate line writes \(3/2\);
the later line for \(3g-3\) has that latter coefficient
correctly. Proposition~\ref{sge:prop-graph-euler} supplies
the exact identity from the glued surfaces and the
graph's cellular chain complex.

The genus-one note on the same scan says that complementary
genera are always zero. Proposition~\ref{sge:prop-torus-face-genus}
gives its exact range: all complementary genera are zero
precisely when the connected graph is not contained in a
disk. An interval in a small torus chart has a disk
neighborhood and a once-punctured torus complement, giving
a concrete counterexample. The proof constructs the disk
from any genus-one complementary component and proves the
reverse implication by the actual surface gluings.

\end{correction}

\chapter{Convolution chains and concentration}\label{ch:convolution}
\noindent\textit{Methods: positive levels, largest-value partial sums, returning convolution powers, orbit segments, and simultaneous compression.}

Convolution by a weighted two-point function is controlled by one overlap.
Theorem~\ref{thm:conv-two-point} gives its largest possible decreasing
profile on every group and classifies every equality case. The other
main question is whether reflected chains that attain every two-factor
peak also maximize all partial sums and products of several factors.
Theorem~\ref{thm:conv-chain-boundary} identifies the exact additional
generator comparison, and the complete four-element system in
Example~\ref{ex:conv-c4-table} tests the implication from the chain
axioms alone.

Finite labels impose a different constraint. Powers of a coset-complement
indicator return to one chain, so their highest levels must be comparable.
Theorem~\ref{thm:conv-cosets} gives the resulting parity condition and
the exact group element needed to lift it to a reflection homomorphism.
Theorem~\ref{thm:conv-symmetry} answers the symmetry question by an
explicit witness for every noncommuting pair.

The proofs establish six steps.
\begin{enumerate}
\item Positive level decompositions turn rearrangement equality into
comparability of actual level sets. A finite convex reduction extends
equimeasurable comparisons to all weak-majorization replacements.
\item Largest-value partial sums are subadditive, and they add exactly
for targets in a common decreasing order. Applying one permutation to
every summand of an input gives the full cone generator criterion.
\item A third indicator supported on inverse largest-value locations
recovers every partial sum. Cardinality completeness is used precisely
in this converse from three-factor peaks.
\item Coset-complement powers alternate between cosets and complements.
Equal labels force equal-sized levels to agree, while the reflection
map is supplied by an actual torsion lift in the specified coset.
\item Each occupied segment in an incomplete translation orbit contributes
one missing overlap. This counts every equality case in the weighted
two-point theorem.
\item Disjoint increasing paths prove the integer interval comparison;
Lev's prime-cycle theorem gives a second route. Subgroups obstruct the
composite systems. Huczynska--Rakhmonov--Yip compression supplies the
binary comparisons, with the label and kernel maps constructed explicitly.
\end{enumerate}

Grothendieck's cote~68, folios~14--16 and~18--21, poses the small-group,
chain, rearrangement and several-factor questions treated here
\citep{GrothCote68}. Lev's Theorem~1 is used for prime cyclic groups;
Huczynska--Rakhmonov--Yip's Theorem~1.3 and Proposition~4.6 supply the
binary set comparisons and common order. The common-order proof is
compared with Madiman--Wang--Woo's Lemma~6.9, and the final section gives
the explicit connection to Welch's rearrangement maps. McKay's cyclic-tuple
count supplies the finite-group greatest-common-divisor reformulation
of the two-point criterion \citep[p.~119]{ConvMcKay1959}. Each comparison
states its exact maps and domains.

Two papers under the same number answer different questions.
For concentration, equality and several factors use
\citep[Theorems~B and C]{ConvAI2026}. For the precise
hypotheses on the indexing group use
\citep[Theorem~A and Remark~3.2]{ConvCosets2026}.
The four-point example of
\citep[Example~8.4, p.~20, and introduction, p.~6]{ConvAI2026}
is worked out in Example~\ref{ex:conv-hua-four-point}.

\section{Rearrangement and ordered convolution}
For any set \(X\), let \(\mathcal P(X)\) denote its nonnegative real
functions of finite support. Write \(f^\downarrow\) for the decreasing
value list, including multiplicities and completed with zeros, and put
\[
 M_k(f)=\sum_{j=1}^k f_j^\downarrow,\qquad
 R(f,g)=\sum_{j\geq1}f_j^\downarrow g_j^\downarrow.
\]
We use weak majorization. Write \(f'\prec f\) when every \(k\geq1\) gives
\(M_k(f')\leq M_k(f)\), without imposing equality of total masses.
For a probability distribution \(M_k\) is the largest mass one can
collect on at most \(k\) points \citep{IVConvDec3}. We set \(M_0(f)=0\).

Write \(f'\sim f\) when the decreasing lists agree. This is the
\emph{rearrangement} (\emph{\'eparpillement}) of folio~18
\citep[scan~19]{GrothCote68}. The sheet writes \(A(f)\) for the list
and \(|f,g|\) for \(R(f,g)\). Equivalently, \(f\) and \(f'\) send
counting measure to the same measure on the line. Its atoms away
from zero record exactly the positive values with their multiplicities.
Indeed, one can match the positive supports value by value, complete
the matching to a permutation of their finite union, and fix every
other point. Thus \(f'=f\circ\sigma\) for some permutation \(\sigma\)
moving only finitely many points. Conversely every permutation gives
the same measure.

On a group \(G\), use
\[
 (f*g)(x)=\sum_y f(y)g(y^{-1}x),\qquad
 \check f(x)=f(x^{-1}),\qquad \delta_x=\mathbf1_{\{x\}}.
\]
The support of \(f*g\) lies in \((\operatorname{supp}f)
(\operatorname{supp}g)\), and summing first over \(x\) gives
\(\sum_x(f*g)(x)=(\sum_y f(y))(\sum_z g(z))\).
Until the final comparison with Welch all functions have finite support.

\begin{definition}[The two extremality properties]\label{def:conv-pairs}
An ordered pair \((f,g)\) is peak-extremal if
\begin{equation}\label{eq:conv-pretasse}
                    \|f*g\|_\infty=R(f,g).
\end{equation}
It is extremal if
\begin{equation}\label{eq:conv-tasse}
 f'\prec f,\quad g'\prec g\quad\Longrightarrow\quad
                         f'*g'\prec f*g.
\end{equation}
These are Grothendieck's \emph{pr\'etass\'e} and \emph{tass\'e}
conditions, respectively \citep[folios~19--20]{GrothCote68}.
The reading of the headings agrees with
\citep[scans~20--21]{IVK68146} and with the AI reading
of these folios by Claude Opus~5.5. We use the notation of
\citep[Definition~1.1, p.~2]{ConvAI2026}.
\end{definition}

\begin{lemma}[Rearrangement, equality, and dual tests]\label{lem:conv-rearrangement}
For any set \(X\) and \(f,g\in\mathcal P(X)\),
\[
 \langle f,g\rangle\le R(f,g),\qquad
 R(f,g)=\max_{F\sim f}\langle F,g\rangle,
 \quad \langle f,g\rangle=\sum_x f(x)g(x).
\]
Equality in the first inequality holds if and only if all nonempty positive superlevel sets of \(f\) and \(g\) jointly form a chain. Moreover
\begin{equation}\label{eq:conv-dual}
 f'\prec f\quad\Longleftrightarrow\quad
 R(f',h)\le R(f,h)\text{ for every }h\in\mathcal P(X).
\end{equation}
The relation \(\prec\) is a preorder, and \(f'\prec f\prec f'\) is equivalent to \(f'\sim f\). If \(f'\prec f\) and \(g'\prec g\), then \(R(f',g')\le R(f,g)\).
\end{lemma}

Grothendieck states the maximum, the equality criterion and the
dual tests on folios~18--19 \citep{GrothCote68}. For finite lists
the maximum is the upper bound in Hardy, Littlewood and P\'olya's
Theorem~368. Their Theorem~369 detects equality by a single interchange
\citep[\S10.2, pp.~261--262]{IVHLP1934}. If \(f(x)>f(y)\)
but \(g(x)<g(y)\), exchanging \(g(x)\) and \(g(y)\) gains
\((f(x)-f(y))(g(y)-g(x))>0\). Such a pair exists precisely when
two levels are incomparable. Take a point in each set difference
or, conversely, use the thresholds \(f(x)\) and \(g(y)\).
The proof by levels below follows their second argument
\citep[\S10.3, pp.~262--264]{IVHLP1934} and the finite-support
argument in the first of two studies
\citep[Part C, rearrangement and equality]{IVSymSA22}.
The connection between the equality case and the subsequent
chain question is noted in \citep[R21]{IVRead68148}.
See also \citep[Lemma~3.1, p.~7]{ConvAI2026}.

\begin{proof}\label{lem:conv-rearrangement:proof}
Let \(v_1>\cdots>v_r>0\) be the distinct positive values of \(f\)
and set \(v_{r+1}=0\). For \(A_i=\{f\geq v_i\}\), put
\(a_i=v_i-v_{i+1}\). At a point with value \(v_j\) the terms
from \(j\) through \(r\) telescope to \(v_j\). Hence
\[
 f=\sum_i a_i\mathbf1_{A_i},\qquad a_i>0.
\]
These sets and coefficients are forced in any expression by a
strictly increasing chain of nonempty sets with positive weights.
Each successive difference of sets supplies one of the values.
The zero function has the empty sum, also when \(X\) is empty.
Applying this to \(g=\sum_jb_j\mathbf1_{B_j}\) gives
\[
 \langle f,g\rangle
 =\sum_{i,j}a_i b_j|A_i\cap B_j|
 \leq\sum_{i,j}a_i b_j\min(|A_i|,|B_j|)=R(f,g).
\]
The final equality follows by putting both chains into the initial segments
of one ordered finite set. Equality in the inequality holds precisely when
every \(A_i\) and \(B_j\) are comparable: all coefficients are positive, and
\(|A\cap B|=\min(|A|,|B|)\) precisely when one of the sets contains the other.
This proves both the rearrangement bound and its complete equality criterion.
Order the union of the supports by decreasing \(g\), breaking ties
arbitrarily. Place the values of \(f\) in decreasing order there to
attain the maximum with \(g\) fixed. For an already nested pair,
ordering the successive differences of the joint chain gives a
common order. On a countably infinite set one can append an enumeration
of the remaining points, as suggested on folio~18. No enumeration
of an arbitrary \(X\) is needed.

Writing \(g_j^\downarrow-g_{j+1}^\downarrow\) for its successive nonnegative
differences gives
\[
 R(f,g)=\sum_{j\geq1}(g_j^\downarrow-g_{j+1}^\downarrow)M_j(f).
\]
Consequently \(f'\prec f\) is equivalent to
\(R(f',g)\leq R(f,g)\) for every nonnegative finite \(g\). For the converse it
suffices to use a set indicator of size \(k\) for each admissible \(k\); for
larger \(k\) on a finite underlying set both sides are their total masses. The same
identity proves monotonicity of \(R\) in either argument under \(\prec\).
Taking \(g'=g\) gives the converse of the two-variable test
on folio~19. The partial sums make \(\prec\) reflexive and
transitive. Mutual weak majorization is equality of the decreasing
lists, since their entries are the differences \(M_k-M_{k-1}\).
Thus equality against all finite indicators already detects \(\sim\).
\end{proof}

\paragraph{Which functions vary?}\label{conv:joint-reading}
In the last supremum on folio~18 the transcription leaves the
pairing unprimed, though both bounds vary
\citep[scan~19]{GrothCote68}. The reading notes record the same
distinction \citep[S2]{IVK68146}. The following line tests
\(\langle f',g'\rangle\), as in the reading
of folio~18 by Claude Opus~5.5.
For \(f'\sim f,\ g'\sim g\) the maximum of this pairing is
\(R(f,g)\), since varying either input alone suffices.
If \(f\sim g\), this maximum is \(\|f\|_2^2\) and is attained
exactly when \(f'=g'\), by expanding \(\|f'-g'\|_2^2\).
Even allowing \(f'\prec f\) with \(g\) fixed leaves the maximum
unchanged, since \(\langle f',g\rangle\le R(f',g)\le R(f,g)\).

For example, take \(f=(4,2,2,0)\), \(g=(1,3,3,0)\)
\citep[Lists of values and all concentration tests]{IVConvDec4}.
The fixed pairing is \(16\). The levels \(\{1\}\) and \(\{2,3\}\)
are incomparable. Interchanging the first and third entries of
\(g\) gives \((3,3,1,0)\), whose levels are nested with those of
\(f\). The gain is \(2\cdot2=4\), giving the maximum \(20\).

For finite real vectors Horn and Johnson characterize weak
majorization by \(x\le Sy\) for a doubly stochastic matrix \(S\)
\citep[Corollary~3.2.11, pp.~167--168]{ConvHornJohnson1991}.
For nonnegative vectors their Theorem~3.2.10 gives \(x=Qy\)
with \(Q\) doubly substochastic. Its entries are nonnegative and
each row and column sums to at most one. By Theorem~3.2.6 it is
a convex combination of partial permutation matrices
\citep[pp.~164--167]{ConvHornJohnson1991}.
Completing each partial permutation \(P_j\) to a permutation
\(\Pi_j\) gives the actual comparison
\[
 x=\sum_j\lambda_jP_jy\leq\sum_j\lambda_j\Pi_jy.
\]
The convolution conclusion is the positive-bilinear application of
that classical finite theorem. The proof below gives a direct
separation argument and the coordinate allocation for its downward
convex hull.

\begin{lemma}[Finite convex reduction]\label{lem:conv-convex}
For functions on any set \(X\), if \(f'\prec f\), there are finitely many \(f_j\sim f\) and numbers \(\alpha_j\ge0\) with \(\sum_j\alpha_j=1\) such that
\begin{equation}\label{eq:conv-convex}
                          f'\le\sum_j\alpha_j f_j
\end{equation}
pointwise. On a group, consequently a pair is extremal if its defining inequality holds for all equimeasurable pairs \(f'\sim f\), \(g'\sim g\).
On a finite underlying set, the nonnegative
functions weakly majorized by \(f\) are exactly the convex hull of all
nonnegative functions lying pointwise below a permutation of \(f\).
\end{lemma}

\begin{proof}\label{lem:conv-convex:proof}
Here is the finite convex reduction including unequal masses. Choose a finite
set of \(d\) coordinates containing the supports of \(f\) and \(f'\), and put their
vectors there equal to \(v\) and \(x\). Let \(P\) be the convex hull of all coordinate
permutations of \(v\), minus the nonnegative orthant. This set is closed: its
first summand is compact, and a convergent sequence in the sum admits a
subsequence with convergent first summands. If \(x\notin P\), choose a nearest
point \(y\in P\). Existence follows by restricting to a sufficiently large
closed ball. With \(c=x-y\), the derivative of squared distance along each
segment from \(y\) to \(z\in P\) gives \(c\cdot(z-y)\leq0\). Since
\(y-te_i\in P\) for every \(t\geq0\), all coordinates of \(c\) are nonnegative.
But rearrangement and the preceding summation identity give
\[
 c\cdot x\leq\sum_i c_i^\downarrow x_i^\downarrow
 \leq\sum_i c_i^\downarrow v_i^\downarrow
 =\max_{z\in P}c\cdot z\leq c\cdot y,
\]
contradicting \(c\cdot x-c\cdot y=\|x-y\|^2>0\). Thus
\[
 f'\leq\sum_j\lambda_j f_j,\qquad
 \lambda_j\geq0,\quad\sum_j\lambda_j=1,\quad f_j\sim f.
\]
The coordinate permutations extend to permutations of the underlying set by the identity
outside the chosen finite set. Each \(M_k\) is the maximum of the sums over
sets of size at most \(k\), hence is monotone and convex. Bilinearity and
positivity of convolution now show that, in the definition of an extremal
pair, testing equimeasurable replacements suffices: expand the two finite
convex combinations and apply convexity of each \(M_k\).

For the convex hull assertion, write \(x\leq w=\sum_j\lambda_jv_j\)
as above, with \(v_j\) permutations of \(v\). At a coordinate
where \(w_i>0\), set
\[
 (h_j)_i=(v_j)_i x_i/w_i;
\]
where \(w_i=0\), set every \((h_j)_i=0\). Then
\(0\leq h_j\leq v_j\) and \(x=\sum_j\lambda_jh_j\). Conversely,
each \(h_j\leq v_j\) satisfies \(M_k(h_j)\leq M_k(v)\);
convexity of \(M_k\) gives this inequality for every convex combination.
Thus the weak-majorization set is exactly the convex hull of the
nonnegative functions below a permutation of \(v\). This proves the full finite-universe description.
\end{proof}

\paragraph{Allowing a loss of mass.}\label{conv:boxes}
For equal masses, \(x\leq w\) forces equality. With unequal masses
one may have, for example,
\[
 (3/2,1/2)\leq\tfrac12(2,1)+\tfrac12(1,2)=(3/2,3/2).
\]
The direct argument for the boxes appears in the second study
of rearrangement \citep[Part C, convex reduction]{IVSymSA22}
and in the convolution paper
\citep[Lemma~3.2, pp.~7--8]{ConvAI2026}.
Take \(B\) to be the convex hull of all boxes \(0\le z\le \sigma v\).
It is compact, being the convex hull of their finitely many vertices.
On each box a functional \(c\) takes its maximum by setting
coordinates with negative coefficients to zero and the others
to their upper endpoints. Writing \(c_+\) for its positive part gives
\[
 \max_{z\in B} c\cdot z=R(c_+,v).
\]
If \(x\prec v\), then \(c\cdot x\le R(c_+,x)\le R(c_+,v)\)
for every \(c\), so the same nearest-point argument puts \(x\) in
\(B\). For the example and the box argument together see
\citep[Why permutation tests suffice for real replacements]{IVConvDec4}.
For finite checks of nesting, indicator tests and the box formula
see \mbox{\texttt{code/verify\_rearrangement.py}}.

Grothendieck gives the peak, rearrangement and self-pair criteria
on folio~19 and the indicator and three-factor tests on folio~20
\citep{GrothCote68}. The evaluation and inverse-support maps below
express those tests in the present ordered-convolution notation
\citep[Proposition~3.3, p.~8]{ConvAI2026}.

\begin{proposition}[Peak tests, self-pairs, and triple tests]\label{prop:conv-pair-tests}
For every \(f,g\in\mathcal P(G)\),
\begin{equation}\label{eq:conv-evaluation}
        (f*g)(s)=\langle f,\delta_s*\check g\rangle,
        \qquad \|f*g\|_\infty\le R(f,g).
\end{equation}
The pair is peak-extremal if and only if its norm dominates \(\|f'*g'\|_\infty\) for every \(f'\prec f\), \(g'\prec g\); it suffices to test equimeasurable factors at \(e\). Equivalently, for some \(s\), the nonempty positive levels of \(f\) and \(\delta_s*\check g\) jointly form a chain. A self-pair is peak-extremal exactly when, for some \(s\in G\),
\begin{equation}\label{eq:conv-self}
                   f=\delta_s*\check f=\check f*\delta_s.
\end{equation}
Every extremal pair is peak-extremal. Finally \((f,g)\) is extremal if and only if, for every \(h\in\mathcal P(G)\),
\begin{equation}\label{eq:conv-triple-test}
 \sup_{f'\prec f,\,g'\prec g,\,h'\prec h}(f'*g'*h')(e)
       \le R(f*g,h).
\end{equation}
In this last test one can instead require only indicator \(h\) and equimeasurable \(f',g',h'\).
\end{proposition}

\begin{proof}\label{prop:conv-pair-tests:proof}
Direct substitution gives
\[
 (f*g)(s)=\langle f,\delta_s*\check g\rangle\leq R(f,g).
\]
Thus the pair is peak-extremal precisely when for some \(s\) the positive
level chains of \(f\) and \(\delta_s*\check g\) are jointly a chain. If either
function vanishes this is interpreted directly; otherwise the finite support
ensures that a positive maximum is attained. Equimeasurable placements can
always attain \(R(f,g)\) at the identity, so extremality implies
peak-extremality. For \(g=f\), equality is equivalent to
\(f=\delta_s*\check f\), because both vectors have the same squared norm and
\[
 \|f-\delta_s*\check f\|_2^2
 =2\|f\|_2^2-2\langle f,\delta_s*\check f\rangle.
\]
Inverting \(f=\delta_s*\check f\) gives
\(\check f=f*\delta_{s^{-1}}\), hence \(f=\check f*\delta_s\).
Equivalently, two nested level sets at the same positive threshold
must coincide here. As Claude Opus~5.5 observed on folio~19,
the two sets are finite and have the same size. In the notation
\(\check f=\delta_t*f=f*\delta_t\) of the corollary, \(t=s^{-1}\).

For any \(u,h\), rearrangement of the last factor gives
\[
 \max_{h'\prec h}(u*h')(e)=
 \max_{h'\sim h}(u*h')(e)=
 \max_{h'\sim h}\|u*h'\|_\infty=R(u,h).
\]
Indeed, place \(\check h'\) in decreasing order along \(u\)
on a finite set containing the supports of \(u\) and \(h\).
The general upper bound follows from \eqref{eq:conv-evaluation} and \eqref{eq:conv-dual}.
It follows from duality that extremality of \((f,g)\) is equivalent to the
three-factor tests
\[
 (f'*g'*h')(e)\leq R(f*g,h)
 \quad(f'\prec f,\ g'\prec g,\ h'\prec h)
\]
for every \(h\). Conversely it suffices to test set indicators \(h\) and
equimeasurable \(f',g',h'\); taking the last factor on the inverse of a set
of \(k\) largest values gives the \(M_k\) inequalities, and the finite convex
reduction then gives arbitrary weak-majorization replacements.
For arbitrary weak replacements, the two inequalities
\(\|f'*g'\|_\infty\leq R(f',g')\leq R(f,g)\) prove the
universal peak bound when the original pair is peak-extremal.
Conversely, an equimeasurable placement attaining \(R(f,g)\) at the
identity forces that equality from the universal bound. This also
proves the stated sufficiency of testing equimeasurable factors at \(e\).
\end{proof}

\paragraph{Where the translation goes.}
\label{conv:pairing-reading}
The short insertion under (b) on folio~19 admits different
readings. The two marks beside \(\varepsilon_s\) are difficult
to distinguish \citep[scan~20]{GrothCote68},
\citep[R20]{IVRead68148}. Read the separator
after \(f\), as in \citep[scan~20, (b)]{IVK68146}, and one gets
the first of the following identities. Put it after the point
mass, as Claude Opus~5.5 reads folio~19,
and one gets the second.
\[
\begin{aligned}
 \langle f,\delta_s*\check g\rangle
   &=\sum_y f(y)g(y^{-1}s)=(f*g)(s),\\
 \langle f*\delta_s,\check g\rangle
   &=\sum_y f(y)g(s^{-1}y^{-1})=(g*f)(s^{-1}).
\end{aligned}
\]
For the last equality set \(x=s^{-1}y^{-1}\). In a commutative
group inversion of the argument leaves the supremum unchanged,
as noted by Claude Opus~5.5. In general even the two
suprema can differ, by Theorem~\ref{thm:conv-symmetry}.
The level sets in (d) identify the forward product unambiguously.
Indeed the bijection \(y\mapsto y^{-1}s\) takes the two functions
\(f,\delta_s*\check g\) to \(\check f*\delta_s,g\).
This explains the second chain in the margin without interchanging
the factors in the product.

\begin{example}[The missing first partial sum]\label{ex:conv-first-test}
If a list starts at index zero, does the first test use \(n=0\)
or \(n=1\)? The transcription of folio~18 allows a star or a
zero on \(\mathbb N\) \citep[scan~19]{GrothCote68}.
The reading by Claude Opus~5.5 and that in
\citep[scan~19, (c)]{IVK68146} favour the star. With \(n\ge1\)
the comparisons from index zero through \(n\) miss the peak
\citep[R10]{IVRead68148}, \citep[Example~3.4, p.~9]{ConvAI2026}.
\end{example}

\begin{proof}\label{ex:conv-first-test:proof}
For \(u=(2,0,\ldots)\) and \(v=(1,1,0,\ldots)\), every such sum
is two, yet \(M_1(u)=2>1=M_1(v)\). Including \(n=0\)
restores exactly this test. We count entries from one.
\end{proof}

\section{Chain cones, peaks, and generator comparisons}
On turning the sheet with the two families of cyclic intervals
one finds the general question. Which finite subsets can be
assigned to each element of a group over \(G\)? On folio~16
\citep[scan~17]{GrothCote68} Grothendieck asks for a group
homomorphism. He requires nested sets at each label, reflection
about its image and closure of products in the appropriate cone.
Two clauses carry the letter d. One prescribes translation by
elements of order dividing two via the kernel. The other asks
that two families can be nested together after translating one
of them. Compare \citep[scans~17 and 22]{IVK68146} and
\citep[Definition~1.1]{ConvCosets2026}.

We write \(\rho\) for the map. Its letter is uncertain.
The reading \(\eta\) in the formula for the kernel is plausible.
On folio~16 Claude Opus~5.5 tentatively reads a \(2\) above
the arrow and interprets the problem with \(G\) abelian
and the map onto. We specify these assumptions when needed
\citep[R05]{IVRead68148}. The labels range over
\(\widetilde G\), as in the margin. The bracket after the
last clause breaks off.

\paragraph{Families and their cones.}\label{conv:family-reading}
The upper inclusion on this sheet takes values in a \emph{family}.
In (c) on the turned sheet the target is its \emph{cone}.
The distinction in \citep[R04]{IVRead68148} is essential.
On \(C_5\), for example, the convolution square of the indicator
of \(\{-1,0,1\}\) takes the value three at zero. It cannot itself
be an indicator. We use the cone condition below.
There is also an alteration at the second input in (c).
One transcription reads \(\mathcal B\) after \(\mathcal A\).
Another reads \(\mathcal A\) over a possible \(\mathcal B\)
\citep[scan~17, clause (c)]{IVK68146}. For the mathematics we
use \(\mathcal A\) at the second label,
following the reading of folio~16 by Claude Opus~5.5.

We follow the terminology of
the convolution study \citep[Definition~1.2, p.~2]{ConvAI2026}.
In particular, its \emph{core system} retains alignment and reflection
but allows the kernel to be specified separately.

\begin{definition}[Chain gradings and core systems]\label{def:conv-system}
Let \(\widetilde G\) be a group. For each label \(a\in\widetilde G\),
let \(\mathcal A_a\) be a family of finite subsets of \(G\) linearly
ordered by inclusion, and let
\[
 \mathcal C_a=\left\{\sum_{A\in F}c_A\mathbf1_A:
 F\subseteq\mathcal A_a\text{ finite},\ c_A\ge0\right\}.
\]
Empty families and the zero function are allowed. A \emph{chain grading}
requires \(\mathcal C_a*\mathcal C_b\subseteq\mathcal C_{ab}\).
Equivalently, every product of two generating indicators lies in the
indicated output cone. This is a multiplicative labeling; it does not
assert a direct-sum decomposition of a vector space.

A \emph{core system} is a chain grading equipped with a group
homomorphism \(\rho:\widetilde G\to G\) such that
\[
 A=\rho(a)A^{-1}\quad(A\in\mathcal A_a),
\]
and with the alignment property that, for every \(a,b\), some \(t\in G\)
makes \(\mathcal A_a\cup t\mathcal A_b\) a chain. Write
\(S=\bigcup_a\mathcal C_a\). The system is \emph{cardinality complete}
if \(S\) contains the indicator of a set of every admissible positive
finite cardinality.
\end{definition}

For example, on any finite \(G\) take two labels \(C_2\), the trivial
reflection homomorphism, and \(\mathcal A_a=\{G\}\) at each label.
All axioms hold. The sum map from the direct sum of the two labeled
linear spans to functions on \(G\) has kernel containing
\((\mathbf1_G,-\mathbf1_G)\). This explicit map explains why a
chain grading by itself need not be a direct-sum decomposition.

\begin{definition}[Exact two-torsion data]\label{def:conv-exact-kernel}
Put \(T(G)=\{t\in G:t^2=e\}\). Exact two-torsion data consist of
the assertion that \(T(G)\) is a subgroup, a group isomorphism
\(i:T(G)\longrightarrow\ker\rho\), and the equations
\[
 \mathcal A_{i(t)a}=t\mathcal A_a\qquad(t\in T(G),\ a\in\widetilde G).
\]
Surjectivity of \(\rho\) is an additional property whenever stated.
\end{definition}

At the foot of folio~21 \citep[scan~22]{GrothCote68}
one finds \(0\to {}_2G\to G\xrightarrow{2}G\). For abelian \(G\),
the subgroup killed by doubling is exactly the kernel at the middle
\(G\). The diagram ends there without asserting surjectivity onto
the last \(G\). It does not identify this sequence with an arbitrary
label extension. Indeed the squaring map on a group is a homomorphism
only if the group is abelian, by cancellation in \((xy)^2=x^2y^2\).

On the same sheet Grothendieck asks for a point common to a collection
of levels. We take only nonempty levels at positive thresholds.
Allowing thresholds above the maximum to contribute an empty set would
preclude such a point even for one function
\citep[R17--R19]{IVRead68148}.

\begin{lemma}[Levels in a chain cone]\label{lem:conv-chain-levels}
Every nonempty superlevel set \(\{x:f(x)\ge t\}\) of
\(f\in\mathcal C_a\) at \(t>0\) belongs to \(\mathcal A_a\).
Consequently the nonempty positive superlevel sets of any
collection of functions in the same cone jointly form a
chain. Every nonempty chain of nonempty finite sets has
nonempty intersection.
\end{lemma}

\sourcecredit{For the cone assertion see
\citep[Lemma~3.5, p.~9]{ConvAI2026} and
\citep[Lemma~2.1, p.~3]{ConvCosets2026}.
For the intersection question see
\citep[folio~21, scan~22]{GrothCote68}.}
\begin{proof}\label{lem:conv-chain-levels:proof}
Discard empty sets and zero coefficients and collect equal
terms in a finite expression \(f=\sum_i c_i\mathbf1_{A_i}\).
If none remain, \(f=0\). Otherwise order the remaining sets
\(A_1\subsetneq\cdots\subsetneq A_m\) and put \(A_0=\varnothing\).
On \(A_j\setminus A_{j-1}\) the value is \(\sum_{i=j}^m c_i\).
These sums decrease strictly with \(j\), so every nonempty
positive superlevel set is one of the \(A_j\). In particular,
if \(\mathbf1_A\in\mathcal C_a\) and \(A\ne\varnothing\),
then \(A\in\mathcal A_a\). The exception matters since
\(\mathbf1_\varnothing=0\) belongs even to the cone of an
empty family.

Conversely, if every nonempty positive superlevel set of a
nonnegative finitely supported function lies in the family,
the function is in its cone. For distinct positive values
\(t_1<\cdots<t_s\), put \(t_0=0\) and sum
\((t_j-t_{j-1})\mathbf1_{\{f\ge t_j\}}\) over \(j\).
The sum telescopes at each point. This is also a finite
test for membership in any of the cones below.

Finally choose a set of least cardinality in the nonempty chain
of nonempty finite sets. Every other member contains it.
\end{proof}

\begin{lemma}[Summation with a common order]\label{lem:conv-common-order}
Let \(u_1,\ldots,u_r\) and \(v_1,\ldots,v_r\) lie in \(\mathcal P(G)\), and suppose \(u_j\prec v_j\) for every \(j\). If the positive levels of all \(v_j\) jointly form a chain, then, for \(c_j\ge0\),
\[
                         \sum_j c_j u_j\prec\sum_j c_j v_j.
\]
\end{lemma}

Madiman, Wang and Woo call targets with a common decreasing
order \emph{shape-compatible}. Their Lemma~6.9 gives the result for
two summands of pairwise equal mass
\citep[author version~4, p.~18]{ConvMWW2021}. We use the finite
sum version of \citep[Lemma~6.2, pp.~14--15]{ConvAI2026}.
One step in the preprint deserves care. To bound a sorted sum
one needs a comparison of partial sums. The individual coordinates
need not satisfy the analogous inequality. On \(C_3\)
take \(u_1=(1,0,0)\), \(u_2=(0,1,0)\), and both targets
\(v_1=v_2=(1,0,0)\). Each source is equimeasurable with its target,
and the targets have the same decreasing order. Nevertheless
\[
 (u_1+u_2)^\downarrow=(1,1,0),\qquad
 u_1^\downarrow+u_2^\downarrow=(2,0,0),
\]
so the second entries are \(1>0\). The partial sums, however,
are \(1,2,2\) and \(2,2,2\), in the required order.

\begin{proof}\label{lem:conv-common-order:proof}
Order the union of the supports of the \(v_j\) so that every
nonempty positive level is an initial segment. This is possible
because the levels form a finite chain. All \(v_j\) decrease in this order, so for \(c_j\geq0\),
\[
 M_k\Bigl(\sum_jc_jv_j\Bigr)=\sum_jc_jM_k(v_j).
\]
For any set of at most \(k\) coordinates, the sum of the source
values is at most the sum of the individual largest-value bounds.
Taking the maximum over such sets therefore gives
\[
 M_k\Bigl(\sum_jc_ju_j\Bigr)
 \leq\sum_jc_jM_k(u_j)
 \leq\sum_jc_jM_k(v_j)
 =M_k\Bigl(\sum_jc_jv_j\Bigr).
\]
This proves the stated weak-majorization conclusion without an
entrywise comparison of the decreasing source lists.
\end{proof}

Interchanging sources and targets in the preceding three-point
example gives the converse warning. With two unit weights and
incomparable targets the sum on the left has peak two, the sum on
the right peak one \citep[convolution chains, common output order]{IVConvDec4}.

\paragraph{Why the prime-cycle argument still works.}
\label{conv:prime-summation}
Consider the application to Theorem~3.4 in the same preprint
\citep[Theorem~3.3, \S5 and \S\S6.2--6.5, especially (6.2)--(6.3)]{ConvMWW2021}.
On a cycle of odd prime order, expand each probability mass function
by successive differences of its decreasing values. Group the
indicators of odd size together and those of even size together.
These are the two parts denoted by \(\triangle\) and \(\square\).
Within each part the levels stay nested. Discard zero terms in the
convolution expansion. One can normalize each nonzero part to have
mass one and restore its mass as a scalar afterwards.

Here is how the signs in that proof supply the hypothesis of
Lemma~\ref{lem:conv-common-order}. Write \(+\) for the order
\(0,1,-1,2,-2,\ldots\) and \(-\) for its negative. An odd initial
segment is the same in both orders. In each product, pair off the
even parts, giving opposite signs to the two members of a pair.
Give an unpaired even part the sign \(+\). Theorem~6.8 allows one
arbitrary factor, which can be this unpaired part or, if none is left,
\(\delta_0\). Propositions~6.7 and~6.10 give every resulting target
the order \(+\). The signs may depend on the summand.

The comparison for one summand uses Lev's prime-cycle inequality
\citep[Theorem~1]{ConvLev2001} on indicator levels. In Theorem~6.8
the final test indicator is supported on the negatives of the \(k\)
largest positions of the source. Its convolution with the source
at zero is \(M_k\) of the source. On the target side the negative
of the first \(k\) positions in the \(+\) order gives exactly
\(M_k\) of the target. Lemma~\ref{lem:conv-common-order} now adds
these comparisons, with equality of total masses. This justifies
the summation in the proof of Theorem~3.4. The distinction between
the prime-cycle input and the general summation argument is also
made in \citep[convolution chains, comparison with the literature]{IVConvDec4}.
For another group one still needs the individual comparisons.

\begin{proposition}[Closure and maximal peaks]\label{prop:conv-core}
For a core system, \(\mathcal C_a*\mathcal C_b\subseteq\mathcal C_{ab}\), and every \((f,g)\in\mathcal C_a\times\mathcal C_b\) is peak-extremal. For fixed \(a,b\), the nonempty levels of all nonzero generating products \(\mathbf1_A*\mathbf1_B\) jointly form a chain; when this collection is nonempty, its intersection is nonempty.
\end{proposition}

\sourcecredit{See \citep[Part C, both studies]{IVSymSA22} and
\citep[Proposition~6.1, p.~14]{ConvAI2026}.}
\begin{proof}\label{prop:conv-core:proof}
Let \(\widetilde G\) be the indexing group of a core, let \(\rho\) be its
reflection homomorphism, and write \(\mathcal C_a\) for its chain cones.
Convolution closure is part of the chain grading. If \(f\in\mathcal C_a\) and
\(g\in\mathcal C_b\), reflection of every generating set gives
\(g=\delta_{\rho(b)}*\check g\). Choose \(t\) from the alignment axiom, so
\(\mathcal A_a\cup t\mathcal A_b\) is a chain. At \(s=t\rho(b)\),
\[
 \delta_s*\check g=\delta_t*g.
\]
The rearrangement equality criterion therefore proves that every pair in
\(S^2\), where \(S=\bigcup_a\mathcal C_a\), is peak-extremal.

If \(A\in\mathcal A_a\) and \(B\in\mathcal A_b\), every positive level of
\(\mathbf1_A*\mathbf1_B\) belongs to \(\mathcal A_{ab}\). Thus all such
products, for these two labels, have jointly nested positive levels.
The common-level intersection assertion follows from Lemma~\ref{lem:conv-chain-levels}.
\end{proof}

\begin{proposition}[The cone generator criterion]\label{prop:conv-generator}
Let \(\mathcal U,\mathcal V\subseteq\mathcal P(G)\) be arbitrary
families, and write \(\operatorname{cone}(\mathcal U)\) and
\(\operatorname{cone}(\mathcal V)\) for their finite nonnegative
linear spans. Suppose the nonempty positive levels of all products
\(u*v\), with \(u\in\mathcal U\) and \(v\in\mathcal V\), jointly form
a chain. Then every pair in
\(\operatorname{cone}(\mathcal U)\times\operatorname{cone}(\mathcal V)\)
is extremal if and only if every generator pair \((u,v)\) is extremal.
In particular, for a core system all pairs in \(S\times S\) are
extremal if and only if all generating indicator pairs are extremal.
\end{proposition}

\sourcecredit{For the general criterion see
\citep[Proposition~6.3, p.~15]{ConvAI2026}.
For the nested indicators see \citep[Part C, second study]{IVSymSA22}
and \citep[Theorem~A and \S4]{IVConvEarlier}.}
\begin{proof}\label{prop:conv-generator:proof}
Let \(\mathcal U,\mathcal V\subseteq\mathcal P(G)\) be arbitrary
families, and suppose all positive levels of all \(u*v\) are jointly
nested. Assume every generator pair is extremal. Write
\[
 f=\sum_{i=1}^s a_i u_i,\qquad
 g=\sum_{j=1}^t b_j v_j,\qquad a_i,b_j\geq0.
\]
Every equimeasurable replacement of \(f\) is \(Pf\), where \(P\) is
a permutation of a finite set containing both supports, extended by the
identity on \(G\). In particular \(Pf=\sum_i a_i Pu_i\), with
\(Pu_i\sim u_i\) for every \(i\). Similarly \(Qg=\sum_jb_jQv_j\).
Generator extremality gives
\[
 (Pu_i)*(Qv_j)\prec u_i*v_j.
\]
The common-order lemma, applied with coefficients \(a_i b_j\), gives
\((Pf)*(Qg)\prec f*g\). Convex reduction gives all replacements
weakly majorized by \(f,g\). Conversely each generator lies in its cone,
so the cone assertion implies the generator assertion. This proves the
criterion without a nested-input or indicator assumption.

For a core, fix labels \(a,b\). Every generating product belongs to
\(\mathcal C_{ab}\), so its levels are jointly nested by the
chain-level lemma. Apply the general criterion to each such label pair.
\end{proof}

\begin{example}[The exact target-order hypothesis]\label{ex:conv-generator-order}
Nesting of input levels is unnecessary for the generator criterion,
but removing its common target order can destroy the cone conclusion.
\end{example}

\sourcecredit{For the constant factor and the four-point test see
\citep[convolution chains and accompanying notes on common order]{IVConvDec4}.}
\begin{proof}\label{ex:conv-generator-order:proof}
For a concrete control on input nesting, take any finite group with
distinct \(x,y\), put \(\mathcal U=\{\delta_x,\delta_y\}\) and
\(\mathcal V=\{J\}\), where \(J=\mathbf1_G\).
The two singleton supports are not comparable. Nevertheless each target
product is \(J\), and each generator pair is extremal because every
rearrangement of \(J\) is \(J\) and \(\delta_z*J=J\).
Thus the criterion applies. A genuine failure on removing the target
order uses \(C_4\) and
\(\mathcal U=\mathcal V=\{\delta_0,\delta_1\}\).
Every generator pair is a point-mass pair and is extremal. But the pair
\((\delta_0+\delta_1,\delta_0+\delta_1)\) is not extremal: its
square has profile \((2,1,1,0)\), while
\((\delta_0+\delta_2)^{*2}\) has profile \((2,2,0,0)\).
Here target products include \(\delta_0,\delta_1,\delta_2\), whose
nonempty levels are not jointly nested. This is the exact missing
hypothesis exhibited by the control.
\end{proof}

\paragraph{Which indicators does the argument need?}
\label{conv:K-reading}
On folio~20 the words \emph{condition \(K\)} stand beside (c),
near the requirement on cardinalities
\citep[scan~21, corollary]{GrothCote68}. To keep the two assertions
apart, we follow the two studies of 19 November
\citep[Part C]{IVSymSA22} in calling the peak inequality
\eqref{eq:conv-all-supremum} for all \(n\ge2\) condition \(K\).
Cardinality completeness is a separate hypothesis. Here and below,
for the inequalities on \(S\) take \(f_i\in S\) and
\(f'_i\in\mathcal P(G)\) with \(f'_i\prec f_i\). Products keep
the indicated order.

\begin{proposition}[Several factors and cardinality completeness]\label{prop:conv-many-factors}
For any convolution-stable \(S\subseteq\mathcal P(G)\), every pair in \(S\times S\) is extremal if and only if \eqref{eq:conv-all-majorization} holds for every \(n\ge2\). Either condition implies
\begin{equation}\label{eq:conv-all-supremum}
                 \|f'_1*\cdots*f'_n\|_\infty
                    \le\|f_1*\cdots*f_n\|_\infty.
\end{equation}
If \(S\) is cardinality complete, \eqref{eq:conv-all-supremum} for all \(n\ge2\) implies the pair condition; in fact its three-factor case is sufficient for this implication.
\end{proposition}

\sourcecredit{See \citep[R14]{IVRead68148},
\citep[Part C, first study, replacement for condition \(K\)]{IVSymSA22}
and \citep[Proposition~6.4, p.~15]{ConvAI2026}.}
\begin{proof}\label{prop:conv-many-factors:proof}
For any convolution-closed class \(S\), extremality of every pair is equivalent
to all ordered many-factor inequalities. Indeed, after \(n-1\) factors the
induction hypothesis gives \(u'\prec u\) with \(u\in S\); apply the pair
inequality to \((u,f_n)\). The converse is the case \(n=2\). The first partial
sum then gives all many-factor peak inequalities.
If \(S\) is cardinality-complete, all three-factor peak inequalities already
give every pair inequality. Given \(f,g\in S\) and an admissible \(k\), choose
\(h=\mathbf1_B\in S\) with \(|B|=k\). Place an equimeasurable \(h'\) on the
inverse of a set of \(k\) largest values of \(f'*g'\). Then
\[
 M_k(f'*g')=(f'*g'*h')(e)
 \leq\|f*g*h\|_\infty\leq R(f*g,h)=M_k(f*g).
\]
For a finite group, \(k\geq|G|\) reduces to the total mass. This proves the
claimed equivalences with their cardinality hypothesis exactly where used.
\end{proof}

\paragraph{The indicator clauses on the next sheet.}
\label{conv:de}
A trial formulation at the bottom of folio~20, struck through,
tests two functions against a third factor which is an indicator.
The proof just given explains why this suffices with every test
size available. Indeed one can even take equimeasurable replacements
of the first two factors and evaluate at \(e\), by
Proposition~\ref{prop:conv-pair-tests} and Lemma~\ref{lem:conv-convex}.

The clauses (d) and (e) on folio~21 restrict \emph{all}
factors to indicators \citep[scans~21--22]{GrothCote68},
as Claude Opus~5.5 also reads them.
Write \(S_0=\{A\ne\varnothing:\mathbf1_A\in S\}\), with \(A\)
finite. For \(A,B,C\in S_0\) put \(u=\mathbf1_A*\mathbf1_B\),
\(v=\mathbf1_C\). Use primes for indicators and products made
from arbitrary sets of the corresponding sizes. The two tests are
\[
 \textup{(d)}\quad u'\prec u,
 \qquad
 \textup{(e)}\quad \|u'*v'\|_\infty\le\|u*v\|_\infty .
\]
Each is required for every choice of its factors.

Suppose \(S\) is convolution closed and every pair in \(S^2\)
is peak-extremal, as suggested by the marginal condition. Then
(d) gives (e), since \(u\in S\) and
\[
 \|u'*v'\|_\infty\le R(u',v')\le R(u,v)=\|u*v\|_\infty.
\]
Only the last equality needs the peak hypothesis. Conversely, if
\(S\) is cardinality complete, (e) gives (d) without that hypothesis.
Choose \(C\) of size \(k\) and place \(C'\) on the inverses of \(k\)
largest positions of \(u'\). Then
\[
 M_k(u')=(u'*v')(e)\le\|u*v\|_\infty\le M_k(u).
\]
Thus for a cardinality-complete core either indicator test suffices
for all factors. Indeed the nonempty indicators in the union of
the cones are exactly the generators with nonempty support, by
Lemma~\ref{lem:conv-chain-levels}, and the zero indicator adds
no condition. Proposition~\ref{prop:conv-generator} does the rest.

\paragraph{Reflection and recovery of the levels.}
\label{conv:level-reading}
Grothendieck next passes to translates. We state translation
stability explicitly. For example, within a core containing a
singleton it forces commutativity
(Proposition~\ref{prop:conv-saturation}).
For (a) of folio~21, the mark indicating inversion is indistinct
both in \citep[scan~22]{IVK68146} and in the reading
by Claude Opus~5.5.
The self-pair in the margin gives the substantive reading
\(f=\delta_s*\check f\) by \eqref{eq:conv-self}, equivalently
\(\check f=\delta_{s^{-1}}*f\). Without inversion one could take
\(s=e\) for every \(f\).

The same note in the modern reading treats (b) as a requirement
on the levels. The argument of \citep[R15]{IVRead68148} shows
when one can deduce it. Retain the peak hypotheses in the margin
\emph{and} the available cardinalities from the previous page.

\begin{proposition}[When levels are themselves in the class]\label{prop:conv-level-closure}
Suppose \(S\subseteq\mathcal P(G)\) is stable under left translation, every pair in \(S\times S\) is peak-extremal, and \(S\) is cardinality complete. Then every nonempty positive level set of each \(f\in S\) has its indicator in \(S\). Convolution stability is not needed.
\end{proposition}

\sourcecredit{See \citep[Proposition~6.5, p.~16]{ConvAI2026}.}
\begin{proof}\label{prop:conv-level-closure:proof}
For \(f\in S\) and a nonempty positive level set \(A\) of size
\(k\), choose \(\mathbf1_B\in S\), \(|B|=k\). A peak of \((f,\mathbf1_B)\) makes
\(sB^{-1}\) a maximizing \(k\)-set for \(f\). Since \(A\) ends at a strict level
boundary, it is the unique such set, so \(A=sB^{-1}\). The self-pair
\((\mathbf1_B,\mathbf1_B)\) gives \(B=tB^{-1}\). Consequently
\(A=st^{-1}B\). Translation stability gives \(\mathbf1_A\in S\).
\end{proof}

\begin{example}[Strong inequalities without level closure]\label{ex:conv-no-coverage}
On \(C_3\), let \(J=\mathbf1_{C_3}\), \(q=\delta_0+J\), and
\[
                    S=\{\delta_s*q^{*n}:s\in C_3,\ n\ge0\},
                    \qquad q^{*0}=\delta_0.
\]
This class is stable under convolution and translations. Every pair is extremal, so all the inequalities of Proposition~\ref{prop:conv-many-factors} hold, yet it does not contain the indicator of the whole group, which is a positive level of \(q\).
\end{example}

\sourcecredit{The example is given in \citep[R16]{IVRead68148}
and \citep[Example~6.6, pp.~16--17]{ConvAI2026}.}
\begin{proof}\label{ex:conv-no-coverage:proof}
On \(C_3\), put \(J=\mathbf1_{C_3}\) and \(q=\delta_0+J\). Since \(J*J=3J\),
\[
 q^{*n}=\delta_0+\frac{4^n-1}{3}J\qquad(n\geq0).
\]
Indeed the coefficients \(c_n=(4^n-1)/3\) satisfy
\(c_m+c_n+3c_mc_n=c_{m+n}\). Translation adds the two shifts.
Every placement of a member's value list has
the same form, with its unique exceptional point moved. Products therefore
have the same decreasing profile as the original product, so every pair is
extremal by convex reduction. For \(n=0\) one gets singletons
and for \(n>0\) the maximum exceeds one. Thus \(J\) is absent
although \(\{q\ge1\}=C_3\).
\end{proof}

\paragraph{What remains after recovering each level.}
\label{conv:tilde}
On folio~21 Grothendieck forms \(\widetilde S\) from conditions
(a) and (b) \citep[scan~22]{GrothCote68}. A nonzero member
is precisely a finite sum \(f=\sum_i\alpha_i\mathbf1_{A_i}\)
with \(\alpha_i>0\), nested \(A_i\in S_0\), and
\(A_i=sA_i^{-1}\) for a single \(s\). In fact the successive
differences of the positive values give this expression, since
reflection preserves every level. Conversely the sum has that
reflection, and its nonempty levels are among the \(A_i\) by
Lemma~\ref{lem:conv-chain-levels}. The empty sum gives zero.

Take \(g=\sum_j\beta_j\mathbf1_{B_j}\) in the same way, with its
own reflection. For nonzero \(f,g\) the page considers
\[
 f*g=\sum_{i,j}\alpha_i\beta_j
        \bigl(\mathbf1_{A_i}*\mathbf1_{B_j}\bigr).
\]
With convolution closure and the hypotheses of
Proposition~\ref{prop:conv-level-closure}, each parenthesized
product belongs to \(S\) and its nonempty positive levels belong
to \(S_0\). Grothendieck now underlines \emph{suppose} twice.
The levels must be comparable \emph{across} the products
\citep[R17--R19]{IVRead68148}. Under this extra hypothesis,
their common intersection contains the smallest level set.
Moreover (d) gives extremality of \((f,g)\) by the generator
criterion applied to these particular two chains. For fixed
input labels \(a,b\) the output label \(ab\) ensures the common
order. We have used no assertion that arbitrary chains in
\(\widetilde S\) come with such labels.

\begin{theorem}[The extremality boundary for core systems]\label{thm:conv-chain-boundary}
For every core system, \(S=\bigcup_a\mathcal C_a\) is convolution
closed and every pair in \(S^2\) is peak-extremal. The following three
conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
\item every pair of generating indicators is extremal;
\item every pair in \(S^2\) is extremal;
\item for every \(n\ge2\), \(f_i\in S\), and \(f'_i\prec f_i\),
\begin{equation}\label{eq:conv-all-majorization}
             f'_1*\cdots*f'_n\prec f_1*\cdots*f_n.
\end{equation}
\end{enumerate}
If \(S\) is cardinality complete, these are also equivalent to the
three-factor peak inequalities
\[
 \|f'_1*f'_2*f'_3\|_\infty\le\|f_1*f_2*f_3\|_\infty
 \qquad(f_i\in S,\ f'_i\prec f_i).
\]
There is a cardinality-complete core system on \(C_4\), indexed by
\(C_8\), with surjective \(\rho\), exact two-torsion data, and \(G\) in
every generating family, for which both pair majorization and a
three-factor peak inequality fail.
\end{theorem}

\sourcecredit{See \citep[Theorem~C, pp.~4--5, and \S6]{ConvAI2026},
\citep[theorem on the boundary of the chain argument]{IVConvDec3}
and \citep[convolution chains, criterion for core systems]{IVConvDec4}.
The two studies \citep[Part C]{IVSymSA22} give the four-element
example and the second gives the reduction to generating indicators.}
\begin{proof}\label{thm:conv-chain-boundary:proof}
Closure and the peak assertion were proved in
Proposition~\ref{prop:conv-core}. The general generator
criterion gives equivalence of the first two assertions, and
Proposition~\ref{prop:conv-many-factors} gives the many-factor
and cardinality-complete three-factor assertions. Every extra axiom
and both failing comparisons in the stated \(C_4/C_8\) example are
verified in Example~\ref{ex:conv-c4-table} below.
\end{proof}

\section{Finite labels for coset complements}
\label{sec:conv-coset-complements}
There are two tests. The first takes place in \(N_G(K)/K\).
Convolution powers of the indicator return to the same label,
where their largest values must occur on nested sets. The
second test takes place in \(G\). A reflection at the generating
label has to lift a prescribed element of the quotient and still
satisfy the relation of the label group. On nine points the
first test can pass and the second fail.

\begin{theorem}[Coset gradings and torsion lifts]\label{thm:conv-cosets}
Let \(G\) be finite, let \(K<G\) be a proper subgroup, let \(v\in N_G(K)\),
and let \(r\ge1\) be an integer. Put \(q=vK\in N_G(K)/K\). Define the
condition
\begin{equation}\label{eq:conv-parity}
 \begin{cases}
 q^r=K,&r\text{ even},\\
 q^{2r}=K\text{ and }q^r\ne K,&r\text{ odd}.
 \end{cases}
\end{equation}
Then the following statements hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item In any chain grading, if \(\mathbf1_{G\setminus vK}\in\mathcal C_a\)
and \(a^r=e\), condition~\eqref{eq:conv-parity} is necessary.
\item A chain grading indexed by \(C_r\) with
\(\mathbf1_{G\setminus vK}\in\mathcal C_1\) exists if and only if
\eqref{eq:conv-parity} holds. It can be chosen to have at most
three nonempty generating sets in each family, to contain \(G\) in
every family, and to satisfy the alignment property.
\item A core system with these labels and this indicator exists if
and only if \eqref{eq:conv-parity} holds and
\begin{equation}\label{eq:conv-lift}
                    \text{some }h\in v^2K\text{ satisfies }h^r=e.
\end{equation}
For any such \(h\), the construction can use \(\rho(1)=h\) and the same
bounds on the generating families.
\end{enumerate}
Index two is included. When \(K=\{e\}\), the lift condition is automatic
and \(\rho(1)=v^2\) is possible. No cardinality-completeness or
prescribed-kernel assertion is part of the constructions.
\end{theorem}

\sourcecredit{See \citep[Theorem~A, p.~3]{ConvAI2026}
for labels of order \(r\), and
\citep[Theorem~A, p.~2, and Remark~3.2]{ConvCosets2026}
for the form used here. As observed there in connection
with the Lean formalization, one may take any positive
multiple of the order in~(i). See also \citep[lines~612--655, 1122--1139]{IVLeanCosets}.
The two constructions and the finite examples are developed
in \citep[Coset gradings and torsion lifts]{IVConvDec4}.}

\begin{proof}\label{thm:conv-cosets:proof}
Let \(G\) be finite of order \(N\), let \(K<G\) have order \(k\), let
\(v\in N_G(K)\), and put \(X_j=\mathbf1_{v^jK}\) and \(J=\mathbf1_G\).
Counting the possible factors in each coset gives
\[
 X_i*X_j=kX_{i+j},\qquad J*X_j=X_j*J=kJ,\qquad J*J=NJ.
\]
For \(F=J-X_1\), these identities give, for \(n\ge1\),
\[
 F^{*n}=c_nJ+(-1)^n k^{n-1}X_n,
 \qquad c_n=\frac{(N-k)^n-(-k)^n}{N}.
\]
Indeed \(c_1=1\). Multiplication by \(J-X_1\) sends the
coefficient of \(J\) to \((N-k)c_n+(-1)^nk^n=c_{n+1}\)
and multiplies the exceptional coefficient by \(-k\),
advancing the subscript of \(X_n\) by one. For even \(n\),
the maximum is attained on \(v^nK\), and for odd \(n\) on
\(G\setminus v^nK\). These assertions include \([G:K]=2\): in that case the
lower level is zero. Indeed, for even \(n\), \(c_n\geq0\), and for odd \(n\),
\(c_n-k^{n-1}=((N-k)^n-(N-k)k^{n-1})/N\geq0\).

Suppose \(F\in\mathcal C_a\) and \(a^r=e\). Closure puts
\(F^{*n}\) in \(\mathcal C_{a^n}\), so
Lemma~\ref{lem:conv-chain-levels} puts its set of maxima in
\(\mathcal A_{a^n}\). If \(r\) is even, the highest levels of \(F^{*2}\) and
\(F^{*(2+r)}\) belong to the same chain. They are cosets of equal size,
so they coincide. In \(N_G(K)/K\) this gives \(q^r=K\), where \(q=vK\).
If \(r\) is odd, compare the complements occurring at powers \(1\) and
\(1+2r\) to obtain \(q^{2r}=K\). At powers \(r\) and \(2r\), both labels are the
identity. If \(q^r=K\), their highest levels would be the disjoint nonempty
sets \(G\setminus K\) and \(K\), which are not comparable. Thus
\[
 q^r=K\quad(r\ {\rm even}),\qquad
 q^{2r}=K\ne q^r\quad(r\ {\rm odd}).
\]

Conversely, first let \(r\) be even and \(q^r=K\). At \(j\in C_r\) take the
family consisting of \(G\) and \(v^jK\) for even \(j\), or \(G\) and
\(G\setminus v^jK\) for odd \(j\). These are well-defined independent of the
representative. For odd \(r\), work modulo \(2r\). For each \(j\in C_r\) let
\(e_j\) be its unique even lift and \(o_j\) its unique odd lift. Take
\[
 \mathcal A_j=\{v^{e_j}K,\ G\setminus v^{o_j}K,\ G\}.
\]
The two cosets in this expression are distinct, because their exponents
differ by \(r\) and \(q^r\ne K\). Thus the first set is contained in the second.
Repetitions can be removed; there are at most three nonempty sets per label.

For either construction closure follows from the three identities
\[
 \begin{aligned}
 X_i*X_j&=kX_{i+j},\\
 X_i*(J-X_j)&=k(J-X_{i+j}),\\
 (J-X_i)*(J-X_j)&=(N-2k)J+kX_{i+j}.
 \end{aligned}
\]
The reversed mixed product has the same formula, since all powers of \(v\)
normalize \(K\). The coefficient \(N-2k\) is nonnegative because \(K\) is proper.
The parity of the resulting exponent is exactly the required one, and
products involving \(G\) are constant. Positive linear combinations preserve
closure.

For odd \(r\), multiplication by \(v^{e_i-e_j}\) maps both proper sets of the
\(j\)-family to the corresponding sets of the \(i\)-family, proving alignment.
For even \(r\), equal types can likewise be translated to coincide. For
different types, choose the translate of the excluded coset to be different
from the coset in the other family; such a coset exists because \(K<G\).
The smaller coset is then contained in that complement. This proves
alignment in all cases, including index two.

Now impose the reflection homomorphism on \(C_r\), writing \(h=\rho(1)\).
By Lemma~\ref{lem:conv-chain-levels} the nonempty set
\(G\setminus vK\) itself occurs at label \(1\).
Since \(x\mapsto hx^{-1}\) is a bijection, reflection of
that complement is equivalent to
\[
 vK=h(vK)^{-1}=hv^{-1}K,
\]
and hence to \(h\in v^2K\). Also \(h^r=e\) is necessary. Conversely, choose
any such \(h\). Then \(h\) normalizes \(K\) since \(v^2K\subseteq N_G(K)\).
Its image is \(hK=q^2\), and the assignment
\(j\mapsto h^j\) is a homomorphism on \(C_r\). Every coset used at label \(j\)
has exponent \(m\equiv j\pmod r\). As \(q^{2r}=K\),
\[
 h^j(v^mK)^{-1}=h^jv^{-m}K=v^mK.
\]
The same holds for its complement and for \(G\). Thus exactly these \(h\) give
reflection lifts, and all earlier family and alignment bounds remain valid.
For \(K=\{e\}\), take \(h=v^2\), since the quotient condition gives \(v^{2r}=e\).
\end{proof}

\begin{example}[A quotient condition without a lift]
\label{ex:conv-coset-lift}
In additive notation take \(G=C_9\), \(K=\{0,3,6\}\), \(v=1\), and
\(r=6\). Write \(K_j=j+K\). The even construction has the families
\[
 \begin{array}{c|cccccc}
 j&0&1&2&3&4&5\\ \hline
 T_j&K_0&G\setminus K_1&K_2&G\setminus K_0&K_1&G\setminus K_2
 \end{array}
\]
and adjoins \(G\) to each. In its product table, \(k=3\) and \(N-2k=3\),
so all coefficients are nonnegative. It is an aligned \(C_6\)-grading.
However, each \(h\in2+K=\{2,5,8\}\) satisfies \(6h=3\) in \(C_9\).
There is no reflection homomorphism with this grading group and
the specified complement. Quotient parity does not decide the lift.
\end{example}

\sourcecredit{\citep[Example~4.1, p.~11]{ConvAI2026}
and \citep[Example~2.2, p.~5]{ConvCosets2026}.}
\begin{proof}\label{ex:conv-coset-lift:proof}
Modulo \(K\) the class of \(1\) has order \(3\), dividing
the even return time \(6\). Thus the first test permits the
displayed grading. At label \(1\) the missing set is \(1+K\).
A reflection \(x\mapsto h-x\) preserves it precisely when
\(h-1+K=1+K\). But \(6(2+3j)=12+18j\equiv3\pmod9\).
This rules out a lift for \emph{any} grading with this
indicator at label \(1\).
\end{proof}

\paragraph{Why the normalizer suffices.}
\label{conv:normalizer-example}
For an example in a nonabelian group
\citep[example on four letters]{IVConvDec4}, take
\(G=S_4,\ K=\langle(12)\rangle,\ v=(34)\).
Conjugation by \((23)\) moves \(K\), but \(v\) commutes
with \(K\) and represents a nontrivial involution modulo
\(K\) in its normalizer. Take \(r=1\). A single chain
contains \(K,\ G\setminus vK,\ G\), in that order. Write
\(P,Q,J\) for the corresponding indicators. Then
\[
 P*P=2P,\qquad P*Q=Q*P=2Q,\qquad Q*Q=20J+2P .
\]
Inversion preserves each set, so the trivial homomorphism
works. The only positive cardinalities represented are
\(2,22,24\). This explains why the local test in the theorem
makes no promise of cardinality completeness.

\begin{corollary}[Odd-order groups and the indexing kernel]\label{thm:conv-c3}
Let \(G\) have odd finite order \(N\ge3\). A chain grading with a finite
odd-order indexing group contains no indicator of cardinality \(N-1\).
The same conclusion holds when its indexing group admits an injective
group homomorphism into \(G\). Consequently, a cardinality-complete
chain grading with finite indexing group and a homomorphism
\(\rho:\widetilde G\to G\) has \(|\ker\rho|\) even.

Without any finiteness assumption on \(\widetilde G\),
a cardinality-complete chain grading with such a homomorphism
admits no bijection \(T(G)\to\ker\rho\). In particular a
cardinality-complete core system on \(G\) cannot have exact
two-torsion data. For cyclic odd \(G\), a kernel of size two
is attainable.
\end{corollary}

\sourcecredit{For the obstruction see
\citep[Corollary~1.3, p.~4]{ConvAI2026} and
\citep[Corollary~3.1 and Remark~3.2, pp.~5--6]{ConvCosets2026}.
As noted in that remark, a bijection from \(T(G)\) to
\(\ker\rho\) suffices for the contradiction \citep[lines~1261--1285]{IVLeanCosets}.
The existence assertion for odd cycles uses
Corollary~\ref{cor:conv-odd-families} below.}
\begin{proof}\label{thm:conv-c3:proof}
If \(|G|\) is odd and at least three, a co-singleton indicator cannot have a
label of finite odd order. Apply the criterion with \(K=\{e\}\): the odd
case would produce an element \(v^r\) of order two in \(G\). Therefore no finite
odd indexing group, and no indexing group injecting into \(G\), can contain
such an indicator. For a finite indexing group with a cardinality-complete
chain grading equipped with \(\rho\), some label of a co-singleton must have even order. The indexing group
therefore has even order; since its image under \(\rho\) has odd order, its
kernel has even order.

For an arbitrary indexing group, \(T(G)=\{e\}\) since \(G\)
has odd order. A bijection would make \(\ker\rho\) a
singleton. Thus \(\rho\) would be injective, which we have
already excluded in the presence of a co-singleton. This
argument uses neither the compatibility with translation
nor any group structure on the proposed bijection.
The odd cyclic construction in Corollary~\ref{cor:conv-odd-families}
has a kernel of size two, so the lower bound is attained.
\end{proof}

\begin{example}[Returning powers on three elements]\label{ex:conv-c3-powers}
For \(F=\mathbf1_{C_3}-\delta_m\) with any \(m\in C_3\),
\(F^{*3}=3\mathbf1_{C_3}-\delta_0\) and
\(F^{*6}=21\mathbf1_{C_3}+\delta_0\). Thus this indicator has
no label of order dividing \(3\) in a chain grading.
\end{example}

\begin{proof}\label{ex:conv-c3-powers:proof}
For \(C_3\), put \(F=J-\delta_m\). Since \(3m=0\),
the coset-power formula gives
\[
 F^{*3}=3J-\delta_0,\qquad F^{*6}=21J+\delta_0.
\]
If \(F\) had a label of order dividing \(3\), both powers would have
the neutral label, while their highest positive levels would be
\(C_3\setminus\{0\}\) and \(\{0\}\). These disjoint nonempty
sets are not comparable. This proof from
\citep[Theorem~B, \S5]{IVConvEarlier} includes the
identity label.

There is another route from the square to the same obstruction
\citep[Proposition~C.36]{IVSa22C3}.
Since \(F^{*2}=J+\delta_{2m}\), the singleton \(\{2m\}\)
belongs to the chain at \(a^2\). Cubing its indicator gives
\(\delta_0\) at \(a^6=e\), already incompatible with the
maximum set of \(F^{*3}\).
\end{proof}

\paragraph{What a kernel of order two buys.}
\label{conv:complete-three}
Keep \(C_3\) as the ambient group but use \(C_6\) for the
labels \citep[example on three letters]{IVConvDec4}. Put
\(\rho(j)=2j\bmod3\). At each label take the indicated
proper set together with \(C_3\).
\[
\begin{array}{c|cccccc}
 j&0&1&2&3&4&5\\\hline
 T_j&\{0\}&\{0,2\}&\{2\}&\{1,2\}&\{1\}&\{0,1\}
\end{array}
\]
The even labels carry singletons and the odd ones carry
their complements, with indices reduced modulo three.
Reflection \(x\mapsto2j-x\) preserves \(T_j\).
Writing \(P_j=\delta_j\) on \(C_3\) and \(Q_j=J-P_j\)
gives
\[
 P_i*P_j=P_{i+j},\qquad P_i*Q_j=Q_i*P_j=Q_{i+j},
 \qquad Q_i*Q_j=J+P_{i+j}.
\]
Thus we have exactly the aligned even construction with
\(K=\{0\}\) and \(v=1\). All three positive sizes occur.
The two maxima from powers three and six are now at
different labels \(3\) and \(0\) in the kernel.

One can also see the obstruction by enumeration, as in
\citep[calculation for C.36]{IVSa22C3}. With labels in
\(C_3\) and \(\rho\) the identity, reflection at any label
fixes one point and exchanges the others. Of the four
invariant subsets, the singleton and its complement cannot
both occur. This leaves \(3\cdot2^2=12\) chain families,
allowing both the empty set and the empty family.
Of the \(12^3=1728\) triples, \(64\) pass the generator
product test using Lemma~\ref{lem:conv-chain-levels}. None
of those contains a two-element set. An injective label group can also
be trivial, a case included by adjoining two empty families.
The calculation and both examples with six labels can be
reproduced with \mbox{\texttt{code/verify\_coset\_chains.py}}.

\section{Two-point factors and complements}
On folio~14 Grothendieck writes down two ways of packing a set
against a two-element subgroup. Take a union of pairs interchanged
by its involution. For an odd number of points, add a singleton
\citep[scans~15--16]{GrothCote68}. The dotted sum in the second
line accords with disjoint union. The connective in the first
line and the parenthesis after the abbreviation for subgroup are
less secure \citep[observations on scan~15 and Q15]{IVK68147}.
The readings ``abelian'' and ``elementary'' both retain a question
mark. Neither will be an extra hypothesis \citep[R02]{IVRead68148}. We can ask two precise questions
without settling those readings. Which sets pack best for this
involution? Can another choice of the two points do better?

We use the all-partial-sums condition \eqref{eq:conv-tasse}
from folio~20 \citep[scan~21]{GrothCote68}. The value at the largest entry
alone will not decide the second question. For the unweighted
criterion see \citep[Theorem~D and \S8]{IVConvEarlier}.
The weighted statement and the description of all extremizing
placements are those of
\citep[Theorem~B, p.~4, and \S5, pp.~11--13]{ConvAI2026}.

\begin{theorem}[Two-point concentration and all equality cases]\label{thm:conv-two-point}
Let \(G\) have at least two elements, let \(m\ge1\) be a finite admissible
cardinality (\(m\le |G|\)), and let \(\alpha\ge\beta>0\). Define
\[
 D_G(m)=\begin{cases}
 m,&G\text{ has an element of prime order }p\text{ with }p\mid m,\\
 m-1,&\text{otherwise}.
 \end{cases}
\]
For \(|A|=m\) and \(b\ne c\), put \(d=cb^{-1}\) and \(r=|A\cap Ad|\).
Then the decreasing profile of
\(\mathbf1_A*(\alpha\delta_b+\beta\delta_c)\) is
\begin{equation}\label{eq:conv-weighted-profile}
 W_r=\bigl((\alpha+\beta)^{[r]},\alpha^{[m-r]},
                      \beta^{[m-r]},0,\ldots\bigr),
\end{equation}
where square-bracketed exponents denote repetitions. The pair is
extremal if and only if \(r=D_G(m)\). The profile \(W_{D_G(m)}\) is
attained and is a common majorization maximum over all rearrangements
of both input profiles and over all weak-majorization replacements.

Among placements of the two prescribed profiles, equality with
this maximum has the following description. Use the orbits of
\(x\mapsto xd\). If \(D_G(m)=m\), take a union of complete finite
orbits. If \(D_G(m)=m-1\), take any number of complete finite
orbits and one proper nonempty segment in a further orbit,
of total size \(m\). In the latter case an infinite-order \(d\)
requires \(A=\{x,xd,\ldots,xd^{m-1}\}\) for some \(x\).
For any finite \(A\), count each maximal consecutive run of occupied
points in an incomplete orbit once, reading a finite cycle cyclically.
Then
\begin{equation}\label{eq:conv-orbit-defect}
 m-|A\cap Ad|=
 \#\{x\in A:xd^{-1}\notin A\}
 =\text{number of such runs}.
\end{equation}
If \(G\) is finite of order \(N\), then \(D_G(m)=m\) exactly when
\(\gcd(m,N)>1\). At the boundary, \(m=0\) gives the zero
product and \(\beta=0\) makes every placement extremal.
\end{theorem}

A full orbit costs no overlap. On a partially filled orbit
each new run costs exactly one. Here are the two configurations
in \(C_7\) for translation by \(1\)
\citep[Sharp two-point concentration]{IVConvDec4}.
Read clockwise from \(0\) at the top. Black points belong to \(A\).
\begin{center}
\begin{tikzpicture}
\foreach \offset/\entries/\rr in {0/{0,1,2,3}/3,5/{0,1,4,5}/2}{
  \begin{scope}[xshift=\offset cm]
    \foreach \i in {0,...,6}{
      \pgfmathsetmacro{\ang}{90-360*\i/7}
      \node[draw,circle,inner sep=0pt,minimum size=5pt]
          (v\i) at (\ang:1.04) {};
      \node at (\ang:1.37) {\scriptsize\(\i\)};
    }
    \foreach \i in {0,...,6}{
      \pgfmathtruncatemacro{\jj}{mod(\i+1,7)}
      \draw[->,thin] (v\i)--(v\jj);
    }
    \foreach \i in \entries {\fill (v\i) circle (2.5pt);}
    \node at (0,0) {\(r=\rr\)};
  \end{scope}
}
\end{tikzpicture}
\end{center}

\begin{proof}\label{thm:conv-two-point:proof}
Let \(|A|=m\geq1\), \(b\ne c\), \(\alpha\geq\beta>0\), and \(d=cb^{-1}\).
The two summands in
\[
 \mathbf1_A*(\alpha\delta_b+\beta\delta_c)
 =\alpha\mathbf1_{Ab}+\beta\mathbf1_{Ac}
\]
overlap on \(r\) points since \((Ab\cap Ac)b^{-1}=A\cap A(cb^{-1})\).
Each difference has size \(m-r\). This gives
\eqref{eq:conv-weighted-profile}, of mass \(m(\alpha+\beta)\)
and support size \(2m-r\). With \(t_+=\max(t,0)\), its partial
sums are \citep[eqs.~(5.1)--(5.2)]{ConvAI2026}
\[
\begin{aligned}
 M_k(W_r)={}&(\alpha+\beta)\min(k,r)+\alpha\min((k-r)_+,m-r)\\
            &+\beta\min((k-m)_+,m-r).
\end{aligned}
\]
Changing \(r\) to \(r+1\) replaces a pair of entries \((\alpha,\beta)\) by
\((\alpha+\beta,0)\). The former is a convex combination of the latter and
its transposition, with coefficient \(\alpha/(\alpha+\beta)\). It follows
that \(W_r\prec W_{r+1}\), and the inequality is strict at the partial sum
\(k=r+1\), where the increase is \(\beta\).

The equality \(r=m\) means \(Ad=A\). Right multiplication by \(d\) then permutes
the finite set \(A\). Any occupied orbit is a full finite orbit of length
\(\ell=\operatorname{ord}(d)\geq2\), and \(\ell\mid m\). A prime divisor
\(p\) of \(\ell\) gives an element \(d^{\ell/p}\) of prime order \(p\mid m\).
Conversely, if \(G\) has an element of prime order \(p\mid m\), take \(m/p\)
distinct cosets of its cyclic subgroup; their union is invariant and has
size \(m\). There are sufficiently many cosets because \(m\leq|G|\).

In fact, hold \(d\ne e\) fixed. When its order is finite and
divides \(m\), the same construction with \(\langle d\rangle\)
attains \(m\). In every other case the maximum for this \(d\) is
\(m-1\). For infinite order take one segment of length \(m\).
For finite order \(\ell\nmid m\), write \(m=a\ell+s\),
\(1\le s<\ell\). There are at least \(a+1\) orbits since
\(a\ell<m\le |G|\). Take \(a\) whole orbits and \(s\)
consecutive points in one more. They contribute \(a\ell\)
and \(s-1\) respectively. Now let \(d\) vary. Every such step
occurs by choosing \(b=e,\ c=d\). Hence the maximum overlap is
\[
 D_G(m)=
 \begin{cases}
 m,&\text{\(G\) has an element of prime order dividing \(m\)},\\
 m-1,&\text{otherwise}.
 \end{cases}
\]
Equimeasurable replacements range over precisely the pairs just considered.
If \(r<D_G(m)\), a maximizing placement beats \(W_r\) at
\(k=r+1\) by exactly \(\beta\), however large the difference in
overlap. Conversely, for arbitrary weak replacements \(f',g'\),
Lemma~\ref{lem:conv-convex} gives finite convex combinations of
placements \(F_i,G_j\) dominating them pointwise. With the
respective weights \(\lambda_i,\mu_j\), positivity gives
\[
 M_k(f'*g')\le\sum_{i,j}\lambda_i\mu_j M_k(F_i*G_j)
             \le M_k(W_{D_G(m)}).
\]
Thus the same placement works for every \(k\).

For the complete equality description, decompose \(G\) into right \(d\)-orbits.
An infinite orbit is indexed by \(\mathbb Z\); an orbit of finite length
\(\ell\) is indexed by \(\mathbb Z/\ell\mathbb Z\). On an incomplete occupied
orbit, the finite occupied set splits into its maximal consecutive segments.
Only its first point lacks an occupied predecessor, so each segment
contributes its length minus one to \(|A\cap Ad|\). A complete
finite orbit contributes its whole length. Therefore
\[
 m-|A\cap Ad|
 =\#\{\text{occupied segments in incomplete right-\(d\) orbits}\}.
\]
Defect zero is exactly a union of full finite orbits. Defect one is exactly
a union of full finite orbits and one proper nonempty segment in one further
orbit. If \(d\) has infinite order there are no full finite orbits, so the
second case is exactly \(A=\{x,xd,\ldots,xd^{m-1}\}\). These descriptions
include all equality cases and require no assumptions on \(G\) beyond those
already stated.

For finite \(|G|=N\), the first case is equivalent to \(\gcd(m,N)>1\).
One direction follows from the coset partition by a prime-order subgroup.
For the converse use McKay's proof of Cauchy's theorem
\citep[p.~119]{ConvMcKay1959}. For a prime \(p\mid N\),
cyclically rotate the \(p\)-tuples with product \(e\). Moving
the first term to the end conjugates the product, so this acts
on the set of all \(N^{p-1}\) such tuples.
All nonfixed orbits have size \(p\); fixed tuples are \((g,\ldots,g)\) with
\(g^p=e\). Their count is divisible by \(p\) and includes the identity tuple,
so a nonidentity such \(g\) exists and has order \(p\).
For \(m=0\) the first factor and all its weak replacements vanish.
If \(\beta=0\), then \(\sum_x g'(x)\le\alpha\), whence
\[
 M_k(f'*g')\le\sum_x g'(x)M_k(f'*\delta_x)
              \le\alpha\min(k,m).
\]
A scaled translate of the indicator attains this bound. Coincident
locations reduce to this calculation with weight \(\alpha+\beta\).
\end{proof}

\paragraph{The order of multiplication.}
\label{conv:step}
Here and in the following examples we use the calculations of
\citep[Sharp two-point concentration]{IVConvDec4}.
Compose permutations from right to left in \(S_3\). Take
\(A=\{e,(13)\}\), \(b=(12)\) and \(c=(123)\). Then
\(cb^{-1}=(13)\) and \(Ab=Ac=\{b,c\}\). The product has two
entries \(\alpha+\beta\). Although \(b^{-1}c=(23)\) has the
same order, \(A(23)\) misses \(A\) entirely.

\paragraph{One peak, different partial sums.}
\label{conv:step-examples}
For \(m\ge2\) a single overlap suffices to attain the peak
\(\alpha+\beta\). On \(\mathbb Z\), with weights \(2,1\)
at \(0,1\), compare
\[
\begin{array}{c|c|c|c}
 A&r&W_r\text{ without zeros}& M_3\\\hline
 \{0,1,2,3\}&3&(3,3,3,2,1)&9\\
 \{0,1,3,4\}&2&(3,3,2,2,1,1)&8
\end{array}
\]
The first set is a progression, as every extremizer must be here.
In \(C_9\), with step \(3\), the set \(\{0,3,6\}\cup\{1\}\)
has the same maximal overlap three since \(\gcd(4,9)=1\).
It occupies two orbits, one of them full. Weights \(3,1\)
give \((4,4,4,3,1)\). Even in an infinite group one must test
the available torsion. In \(\mathbb Z\times C_2\) two consecutive
points along \((1,0)\) lose one overlap to the subgroup generated
by \((0,1)\).

\paragraph{A weak replacement.}
\label{conv:weak-example}
On \(C_4\), the profiles \((1,1)\) and \((3,1)\) placed on
the subgroup of order two give \((4,4,0,0)\). Replace them by
\(f'=(1,\tfrac12,\tfrac12,0)\) and \(g'=(2,1,1,0)\) in
the order \(0,1,2,3\). Each satisfies the required partial-sum
inequalities. The product in this order is
\((\tfrac52,2,\tfrac52,1)\), with largest-value sums
\(\tfrac52,5,7,8\). The theorem allows the larger supports,
and also the smaller masses obtained by scaling either replacement
down.

\begin{lemma}[Unweighted partial sums]\label{lem:conv-overlap-profile}
For \(|A|=m\), \(B=\{b,c\}\), \(b\ne c\), and
\(r=|A\cap A(cb^{-1})|\), one has
\[
 M_k(\mathbf1_A*\mathbf1_B)=\min(2k,k+r,2m).
\]
For fixed \(m\) these profiles increase strictly with \(r\),
with a strict inequality at \(k=r+1\) for every larger overlap.
The older criterion that a nonidentity finite element order divides
\(m\) is equivalent to the prime-order criterion in the theorem.
With \(D_G(0)=0\), for every admissible finite \(m\geq0\),
\[
 \max_{|A|=m,\ d\ne e}|A\cap Ad|=D_G(m);
\]
the maximum is attained even when \(G\) is infinite.
\end{lemma}

\begin{proof}\label{lem:conv-overlap-profile:proof}
For \(\alpha=\beta=1\), the weighted profile becomes \(r\) entries
equal to \(2\), then \(2m-2r\) entries equal to \(1\). Consequently
\[
 M_k(\mathbf1_A*\mathbf1_{\{b,c\}})
 =\min(2k,k+r,2m).
\]
Indeed the three successive ranges are \(k\leq r\),
\(r\leq k\leq2m-r\), and \(k\geq2m-r\).
The nonidentity finite-order condition is equivalent to
the prime-order condition: an element of order \(\ell\geq2\) with
\(\ell\mid m\) has a power of prime order \(p\mid m\), while an
element of prime order is already a nonidentity element of finite order.
The maximal-overlap assertion for \(m\geq1\), with its attaining
sets, was proved in the two-point theorem. For \(m=0\), the only
set is empty and every allowed displacement has overlap zero.
\end{proof}

\begin{corollary}[The involution examples and their ambient condition]
\label{cor:conv-involution}
Let \(u\in G\) have order two, put \(B=\{e,u\}\), and suppose \(E\) is
a finite set with \(Eu=E\). Then \((\mathbf1_E,\mathbf1_B)\) is extremal.
If \(x\notin E\) and \(A=E\cup\{x\}\), then \((\mathbf1_A,\mathbf1_B)\) is
peak-extremal, and it is extremal exactly when \(G\) has no element
of prime order dividing \(|A|\).
\end{corollary}

\begin{proof}\label{cor:conv-involution:proof}
As in \citep[Corollary~5.1 and Example~5.2, p.~13]{ConvAI2026},
every occupied \(u\)-orbit in \(E\) is full. Hence \(|E|\)
is even and \(|E\cap Eu|=|E|\), proving extremality, including
the zero product when \(E\) is empty. If \(x\notin E\), then \(xu\notin E\), since otherwise
\(x=(xu)u\in E\). Also \(xu\ne x\). Thus \(m=|A|=|E|+1\)
is odd, \(A\cap Au=E\), and the overlap is \(m-1\).
For this fixed involution the two constructions exhaust the
maximizers, since a proper nonempty segment of a two-cycle
is a singleton. The two-point theorem proves that this
pair is extremal exactly when no prime-order element has order dividing
\(m\). Its peak is \(\min(m,2)\): this is \(1\) when \(E\) is empty
and \(2\) otherwise, so it is always peak-extremal.
In an elementary abelian two-group every nonidentity element has order
two; because \(m\) is odd, this criterion is satisfied.
With positive weights the same overlap test applies. In the odd
case the list is
\(\bigl((\alpha+\beta)^{[m-1]},\alpha,\beta,0,\ldots\bigr)\).
It attains the peak also for \(m=1\), when that peak is \(\alpha\).
\end{proof}

\begin{example}[An odd involution set that loses to different torsion]
\label{ex:conv-odd-involution}
In \(C_6\), the pairs
\[
\begin{array}{c|c|c|c}
 A & B & \text{positive profile} & M_3\\\hline
 \{0,1,3\} &\{0,3\}&(2,2,1,1)&5\\
 \{0,2,4\} &\{0,2\}&(2,2,2)&6
\end{array}
\]
have the same peak. Only the second is extremal.
\end{example}

\begin{proof}\label{ex:conv-odd-involution:proof}
The first set adds \(1\) to the order-two subgroup and has
overlap two at step \(3\). The second is the subgroup generated by
its step \(2\). Their weighted profiles are \(W_2\) and \(W_3\),
so the third partial sums differ by exactly \(\beta\).
For weights \(3,1\) they are eleven and twelve.

Invariance under an involution is not necessary for an
extremal two-point pair: on \(\mathbb Z\), take
\(A=\{0,\ldots,m-1\}\), \(B=\{0,1\}\). This pair has overlap
\(m-1=D_{\mathbb Z}(m)\), while \(\mathbb Z\) has no nonidentity
involution. For \(m=1\) the same conclusion is immediate.
\end{proof}

There is a useful way to read a good placement backwards. In a
finite group, a test on the largest \(k\) entries after taking a
complement is a test on the largest \(N-k\) before taking it
\citep[Proposition~5.3 and (5.4), p.~13]{ConvAI2026}.

\begin{proposition}[Complement invariance for indicator pairs]
\label{prop:conv-complement-invariance}
Let \(G\) be finite and \(A,B\subseteq G\). The pair
\((\mathbf1_A,\mathbf1_B)\) is extremal if and only if
\((\mathbf1_{G\setminus A},\mathbf1_B)\) is extremal. The analogous
equivalence holds on complementing the second factor. In particular,
Theorem~\ref{thm:conv-two-point} with \(\alpha=\beta=1\)
also classifies pairs whose second set has size \(|G|-2\), by
complementing that set.
\end{proposition}

\begin{proof}\label{prop:conv-complement-invariance:proof}
Let \(|G|=N\), and let \(u,v\) have the same total mass \(M\)
and take values between \(0\) and \(c\). Set \(M_0=0\). Sorting the complement reverses
the order, so for \(0\leq k\leq N\),
\[
 M_k(cJ-u)=kc-M+M_{N-k}(u).
\]
It follows in both directions that \(u\prec v\) exactly when
\(cJ-u\prec cJ-v\). For indicator products of fixed input sizes,
mass is fixed. Moreover
\[
 \mathbf1_{G\setminus A}*\mathbf1_B
 =|B|J-\mathbf1_A*\mathbf1_B,\qquad
 \mathbf1_A*\mathbf1_{G\setminus B}
 =|A|J-\mathbf1_A*\mathbf1_B.
\]
Complementation bijects all possible placements of the corresponding
input profile; its inverse is complementation again. The displayed
partial-sum identity therefore transfers every equimeasurable comparison
in either direction. Apply Lemma~\ref{lem:conv-convex}
separately on each side. This order of argument matters. For unequal
masses, \((0,0)\prec(1,0)\) but subtracting from \((1,1)\)
gives lists of masses two and one respectively, so the comparison
fails \citep[Complements and noncommutative asymmetry]{IVConvDec4}.
Complementing twice allows both factors to be complemented, with
their order unchanged.
\end{proof}

\paragraph{Two missing points.}
\label{conv:cotwo}
For \(B=G\setminus\{b,c\}\) and \(m=|A|\ge2\), subtract
the unweighted two-point profile from \(mJ\) and reverse it
\citep[Large supports from small complements]{IVConvDec4}.
With \(r=|A\cap A(cb^{-1})|\) this gives
\[
 \bigl(m^{[N-2m+r]},(m-1)^{[2m-2r]},(m-2)^{[r]}\bigr).
\]
The first multiplicity is \(N-|Ab\cup Ac|\). The entries sum
to \(m(N-2)\), and extremality is again equivalent to
\(r=D_G(m)\). For \(m=0,1\) all placements give respectively
zero or a translate of \(\mathbf1_B\).
Complement the second column of Example~\ref{ex:conv-odd-involution}
in \(C_6\). The two lists become \((3,3,2,2,1,1)\) and
\((3,3,3,1,1,1)\). The gap of one at the third sum persists,
since \(6-3=3\).

\begin{corollary}[All co-singleton pairs]
\label{prop:conv-four-three}
For every finite group \(G\) and \(a,b\in G\), the pair
\((\mathbf1_{G\setminus\{a\}},\mathbf1_{G\setminus\{b\}})\) is extremal.
If \(N=|G|\ge2\), its profile consists of one entry \(N-1\) and
\(N-1\) entries \(N-2\).
\end{corollary}

\begin{proof}\label{prop:conv-four-three:proof}
For \(A=G\setminus\{a\}\), \(B=G\setminus\{b\}\), direct expansion
gives
\[
 (J-\delta_a)*(J-\delta_b)=(N-2)J+\delta_{ab}.
\]
For \(N\geq2\) every placement has the same profile:
one value \(N-1\) and \(N-1\) values \(N-2\), including zero values
when \(N=2\). Thus every such pair is extremal. For \(N=1\) both
factors vanish and the assertion remains true
\citep[Corollary~5.4, p.~13]{ConvAI2026}.
\end{proof}

\paragraph{Reading the two tables.}
\label{conv:four-table}
The reading of the lists on folios~14--15
\citep[scans~15--16]{GrothCote68} as decreasing convolution profiles follows
the interpretation and examples of Claude Opus~5.5.
For the cyclic calculation see \citep[R01]{IVRead68148}.
We follow the treatment for both groups of order four in
\citep[Convolution chains and concentration]{IVConvDec4}.
In either group of order four let \(V_1\) have order two,
\(x\notin V_1\) and \(u=x^2\). Write \(F=\mathbf1_{V_1}+\delta_x\).
Since \(xV_1=V_1x=G\setminus V_1\),
\[
 F*F=2\mathbf1_{V_1}+2\mathbf1_{xV_1}+\delta_u=2J+\delta_u,
 \qquad \mathbf1_{V_1}*F=J+\mathbf1_{V_1}.
\]
This gives the boxed \((3,2,2,2)\) and the shorter product
\((2,2,1,1)\). For the neighbouring list take instead
\(\{-1,0,1\}\) in \(\mathbb Z\). Its square has coefficients
\(1,2,3,2,1\) from \(-2\) to \(2\), hence profile
\((3,2,2,1,1)\). These are models for the calculations.
The sheets need not share one ambient group. For the four threes
and three ones at the head of folio~14 see
Example~\ref{ex:conv-eight-three-five}.

\section{Reversal and translations in noncommutative groups}

After defining peak extremality, Grothendieck asks whether it
is symmetric. He observes that it is in a commutative group and,
on the next sheet, gives a condition on the two functions
\citep[folios~19--20]{GrothCote68}. The qualification there matters
\citep[R07]{IVRead68148}, \citep[Q1]{IVK68146}.
For the group criterion see \citep[first study, C.2(c)]{IVSymSA22}
and \citep[Theorem~C and \S6]{IVConvEarlier}.
We include the assertion for reflected factors in its full
partial-sum form \citep[Theorem~8.1, pp.~18--19]{ConvAI2026}.

\begin{theorem}[The symmetry question]\label{thm:conv-symmetry}
For a group \(G\), the relation of being peak-extremal is symmetric on all of \(\mathcal P(G)\times\mathcal P(G)\) if and only if \(G\) is abelian. In \(S_3\) there is an ordered pair that is extremal but whose reversed pair is not even peak-extremal. For every group and all \(a,b\in G\), both pair conditions are preserved by
\[
            (f,g)\longmapsto(\check g,\check f),\qquad
            (f,g)\longmapsto(\delta_a*f,g*\delta_b).
\]
If \(f=\delta_r*\check f\) and \(g=\delta_s*\check g\) for some \(r,s\in G\), each pair condition for \((f,g)\) is equivalent to the same condition for \((g,f)\).
\end{theorem}

\begin{proof}\label{thm:conv-symmetry:proof}
Reflection reverses multiplication:
\[
 \check{(f*g)}=\check g*\check f.
\]
Indeed \(\sum_y f(y)g(y^{-1}x^{-1})\) becomes
\(\sum_z g(z^{-1})f(x^{-1}z)\) on putting \(z=xy\). Also
\[
 (\delta_a*f)*(g*\delta_b)=\delta_a*(f*g)*\delta_b.
\]
Reflection and left or right translations are bijections of \(G\), preserve
decreasing lists, and have explicit inverse transforms. Applying those
inverses to replacement functions proves equivalence in both
directions. For instance, for \(F\prec\check g,\ H\prec\check f\)
one applies the original bound to \(\check H,\check F\) and
inverts their product. A right translation of the first factor
can also be paired with the inverse left translation of the second,
since the two middle point masses then cancel.

If \(f=\delta_r*\check f\) and \(g=\delta_s*\check g\), reflecting the first
identity gives \(\check f=f*\delta_{r^{-1}}\). Starting with
\((\check g,\check f)\), outer translation by \(\delta_s\) on the left and
\(\delta_r\) on the right gives exactly \((g,f)\). Hence both pair properties
are symmetric for these factors. For the peak there is also a
direct reading of the note at the foot of folio~19. Since
\(\check g=\delta_{s^{-1}}*g\), the translates of \(\check g\)
on the left are precisely those of \(g\). Thus the level test
asks for joint nesting of the levels of \(f\) and some left
translate of \(g\). Translate the entire chain back and use the
same hypothesis on \(f\) to obtain the reversed test
\citep[second study, C.20]{IVSymSA22}.
For an abelian \(G\), convolution itself commutes, so both
properties are symmetric on all pairs.

Conversely, choose \(a,b\) with \(ab\ne ba\). Put
\[
 f=\delta_e+2\delta_a,\qquad
 g=\delta_b+2\delta_{a^{-1}b}.
\]
The two lists of weights are \((2,1)\). Expanding gives
\[
\begin{aligned}
 f*g&=5\delta_b+2\delta_{a^{-1}b}+2\delta_{ab},\\
 g*f&=\delta_b+2\delta_{ba}+2\delta_{a^{-1}b}+4\delta_{a^{-1}ba}.
\end{aligned}
\]
The peak in the first line is \(5=R(f,g)\). In the second,
the points carrying \(4\) and \(1\) are distinct since \(ab\ne ba\).
Neither can coincide
with a coefficient-\(2\) point unless \(a=e\). The two coefficient-\(2\) points
may coincide, but then their sum is only \(4\). Thus the reverse peak is
\(4<5\). This proves the claimed equivalence for all groups.

For the stronger example work in \(S_3\), composing from right
to left. Take \(a=(12)\) and \(b=(23)\), so \(ab=(123)\),
\(ba=(132)\) and \(aba=(13)\). Since \(a^2=e\),
\[
 f*g=5\delta_b+4\delta_{ab}.
\]
For all weak replacements the peak is at most five and the mass
is at most \(3\cdot3=9\). These are all the bounds required for
majorization by \((5,4,0,\ldots)\). The reverse has peak four.
The group criterion above concerns universal symmetry of
\emph{peak} extremality. The stronger failure just proved is
an example in \(S_3\).
\end{proof}

\begin{example}[An indicator witness in \(S_3\)]\label{ex:conv-s3-indicators}
Let \(H=\{e,(12)\}\) and \(s=(123)\) in \(S_3\). Then
\((\mathbf1_H,\mathbf1_{Hs})\) is extremal, while its reverse
fails the peak test \citep[R08]{IVRead68148},
\citep[second study, C.20]{IVSymSA22},
\citep[Example~8.2, p.~19]{ConvAI2026}.
\end{example}

\begin{proof}\label{ex:conv-s3-indicators:proof}
The forward product is \(2\mathbf1_{Hs}\), extremal by
Theorem~\ref{thm:conv-two-point}. The reverse counts the words
\(h_1sh_2\) with \(h_i\in H\). A coincidence would give
\((h'_1)^{-1}h_1=s h'_2h_2^{-1}s^{-1}\) in
\(H\cap sHs^{-1}=\{e\}\). Thus the four words
\((123),(13),(23),(132)\) are distinct. Their peak is one,
whereas the rearrangement pairing is two.
\end{proof}

\begin{example}[A translation on the wrong side]\label{ex:conv-wrong-translation}
For the weighted \(S_3\) pair in Theorem~\ref{thm:conv-symmetry},
translate \(g\) on the left by \(b^{-1}\) while keeping \(f\)
fixed. The resulting pair fails the peak test
\citep[Example~8.3, p.~19]{ConvAI2026}.
\end{example}

\begin{proof}\label{ex:conv-wrong-translation:proof}
Put \(c=b^{-1}ab=(13)\). Then
\[
 \delta_{b^{-1}}*g=\delta_e+2\delta_c,\qquad
 f*\delta_{b^{-1}}*g=\delta_e+2\delta_a+2\delta_c+4\delta_{ac}.
\]
Here \(ac=(132)\), so all four points are distinct. The pairing
remains five. The partial sums display the three failures together
\citep[Complements and noncommutative asymmetry]{IVConvDec4}.
\[
\begin{array}{c|c|rr}
 \text{pair}&\text{positive profile}& M_1&M_2\\\hline
 (f,g)&5,4&5&9\\
 (g,f)&4,2,2,1&4&6\\
 (\mathbf1_H,\mathbf1_{Hs})&2,2&2&4\\
 (\mathbf1_{Hs},\mathbf1_H)&1,1,1,1&1&2\\
 (f,\delta_{b^{-1}}*g)&4,2,2,1&4&6
\end{array}
\]
\end{proof}

\begin{example}[A four-point set and its reflection]
\label{ex:conv-hua-four-point}
Let \(A=\{0,1,3,4\}\subset\mathbb Z\). The pair
\((\mathbf1_A,\mathbf1_A)\) is peak-extremal but not extremal.
See \citep[Example~8.4, p.~20 and the discussion on p.~6]{ConvAI2026}.
The example comes from the AI reading by Claude Opus~5.5
of the implication from full to peak extremality on
Grothendieck's folio~20 \citep[scan~21]{GrothCote68}.
\end{example}
\begin{proof}\label{ex:conv-hua-four-point:proof}
Write \(f=\mathbf1_A\). For nonnegative functions \(u,v\) of finite support
with \(u\prec f\) and \(v\prec f\), the first decreasing partial sum gives
\(\|v\|_\infty\le1\), and the partial sum including the support of \(u\)
gives \(\|u\|_1\le4\). Thus for every \(x\in\mathbb Z\),
\[
 (u*v)(x)=\sum_{y\in\mathbb Z}u(y)v(x-y)
 \le \|u\|_1\|v\|_\infty\le4.
\]
The reflection \(y\mapsto4-y\) permutes \(A\), so \((f*f)(4)=4\).
Hence the pair attains the largest peak among all the indicated weak
majorization replacements.

Counting the ordered representations of each sum gives
\[
 \bigl((f*f)(j)\bigr)_{j=0}^{8}=(1,2,1,2,4,2,1,2,1).
\]
The set \(I=\{0,1,2,3\}\) has an equimeasurable indicator, and
\[
 \bigl((\mathbf1_I*\mathbf1_I)(j)\bigr)_{j=0}^{6}
 =(1,2,3,4,3,2,1).
\]
The two largest coefficients of \(f*f\) sum to \(4+2=6\), whereas those
of \(\mathbf1_I*\mathbf1_I\) sum to \(4+3=7\).
Consequently \(\mathbf1_I*\mathbf1_I\not\prec f*f\), which proves the
failure of extremality \citep[R13]{IVRead68148}.
\end{proof}

For the ordered pairings, the three comparisons in \(S_3\) and
these two integer squares, see
\mbox{\texttt{code/verify\_ordered\_pairings.py}}.

\section{Exact kernels and the scope of existence}
Which groups admit the data of folio~16? There are three separate
questions. A map with a specified kernel can exist even if very
few finite sets occur. Requiring all sizes concerns the families.
Requiring their cones together to be stable under translation
also constrains the group. Compare the passage to translates on
folio~21 \citep[scans~17 and 22]{GrothCote68}.

\begin{proposition}[Literal existence and the two-torsion condition]\label{prop:conv-sparse}
Every group has a core system with \(S\ne\{0\}\). A system with exact two-torsion data and \(S\ne\{0\}\) exists if and only if \(T(G)\) is a subgroup, equivalently if all elements of \(T(G)\) commute pairwise. In the positive direction \(\rho\) can be surjective. For finite \(G\), every family can additionally contain a nonempty set. If the kernel condition is omitted, the kernel can be any prescribed group. The same construction works with any chosen subgroup \(H\le G\)
of exponent dividing two in place of \(T(G)\).
Replacing \emph{all} empty families simultaneously by
\(\{\varnothing\}\) makes every family nonempty without changing
any cone or losing any of these properties.
\end{proposition}

\sourcecredit{See the two readings of the kernel condition in
\citep[Part C, both studies]{IVSymSA22} and the constructions in
\citep[\S5]{IVConvEarlier}, \citep[Proposition~7.1, p.~17]{ConvAI2026}.}
\begin{proof}\label{prop:conv-sparse:proof}
Let \(H\leq G\) have exponent dividing two. Use
\(\widetilde G=G\times H\), \(\rho(g,h)=g\), \(i(t)=(e,t)\). Such an \(H\) is
abelian, since \((xy)^{-1}=yx=xy\). At a label \((e,h)\) include the singleton
\(\{h\}\); at other labels include no singleton. If \(G\) is finite, include
\(G\) at every label; if it is infinite, use no additional sets. These
families are chains. Products of the singleton indicators match
\((e,h)(e,h')=(e,hh')\); products involving \(\mathbf1_G\) are constant.
Reflection holds for singletons since \(h^{-1}=h\), and for \(G\) trivially.
Any two singleton families can be aligned by a left translation, and the
other cases add only the full group or an empty family. Moreover
\(\mathcal A_{i(t)(g,h)}=t\mathcal A_{(g,h)}\) exactly. Thus \(\rho\) is
surjective with kernel identified with \(H\), and every family is nonempty
when \(G\) is finite.

The set \(T(G)=\{t:t^2=e\}\) is a subgroup exactly when all its elements
commute: closure implies \((tu)^2=e\) and therefore \(tu=ut\), while pairwise
commutation makes it closed under products. Taking \(H=T(G)\) proves
existence of exact two-torsion data precisely at this stated scope. For a core with no prescribed kernel take \(H=\{e\}\).
One may even omit \(G\) in the finite case, leaving just
\(\delta_e*\delta_e=\delta_e\) as a nonzero generator product.

More generally, any homomorphism will do for a zero system, by
using only the empty set at each label. To realize an arbitrary
kernel \(L\) with a \emph{nonzero} system, use \(G\times L\to G\)
and give each \((e,\ell)\) the singleton family \(\{\{e\}\}\).
Leave the other families empty. The same product lands at
\((e,\ell_1\ell_2)\). Reflection and alignment are immediate.
Again one can adjoin \(G\) throughout when \(G\) is finite.

Finally, an empty family and \(\{\varnothing\}\) both generate
\(\{0\}\). The empty set is comparable to every set and fixed
by translations and reflections. Where covariance is required,
empty families occur in entire orbits under the kernel action.
Making the replacement throughout these orbits preserves the
covariance equations as well.
\end{proof}

\paragraph{Commuting involutions need not be central.}
\label{conv:noncentral}
The example of \citep[convolution chains, noncentral involutions]{IVConvDec4}
makes the distinction visible. In \(G=A_4\) the nonidentity
elements are the eight three-cycles and
\[
 t_1=(12)(34),\qquad t_2=(13)(24),\qquad t_3=(14)(23).
\]
Thus \(T(G)=\{e,t_1,t_2,t_3\}\) is the Klein four group.
Conjugation by \((123)\) sends \(t_1\) to \(t_3\). Although
\(T(G)\) is not central in \(G\), the kernel
\(\{e\}\times T(G)\) is central in the label group \(G\times T(G)\).
At \((e,t)\) take \(\{\{t\},G\}\), elsewhere \(\{G\}\).
For example \(\delta_{t_1}*\delta_{t_2}=\delta_{t_3}\) has label
\((e,t_3)\), and translating \(\{t_2\}\) by \(t_1\) gives the
same singleton. Every family has a nonempty member, but the
only sizes are one and twelve.

\begin{example}[Two different exact extensions over \(C_2\)]\label{ex:conv-extensions}
Even cardinality completeness and a nonempty set in every family do not determine the index extension. On \(G=C_2\), one exact system has \(\widetilde G=C_4\), \(\rho(k)=k\pmod2\), \(i(t)=2t\), and
\begin{equation}\label{eq:conv-c2-families}
 \mathcal B_0=\{\{0\},G\},\quad
 \mathcal B_2=\{\{1\},G\},\quad
 \mathcal B_1=\mathcal B_3=\{G\}.
\end{equation}
Another has \(\widetilde G=C_2\times C_2\), \(\rho(g,t)=g\), \(i(t)=(0,t)\), and families \(\{\{t\},G\}\) at \((0,t)\) and \(\{G\}\) at \((1,t)\).
\end{example}

\sourcecredit{See \citep[Part C, first study, extension problem]{IVSymSA22}
and \citep[Example~7.2, pp.~17--18]{ConvAI2026}.}
\begin{proof}\label{ex:conv-extensions:proof}
In either case \(i\) maps \(C_2\) isomorphically onto the
kernel. The singleton \(\{x\}\) occurs at \(i(x)\), so its
reflection is \(0-x=x\). Adding \(i(t)\) shifts the singleton
by \(t\), and every family still contains \(G\). Two families
with singletons align by matching those singletons. A family
consisting of \(G\) alone already aligns with every other one.
The only products to check are
\[
 \delta_x*\delta_y=\delta_{x+y},\qquad
 \mathbf1_G*\mathbf1_A=\mathbf1_A*\mathbf1_G=|A|\mathbf1_G.
\]
The first has label \(i(x)+i(y)=i(x+y)\), and the second belongs
to every cone. Both sizes occur. Finally \(C_4\) has an element of
order four and \(C_2^2\) has none, so the two label groups cannot
be isomorphic.
\end{proof}

\begin{example}[A proper inclusion into the kernel]\label{ex:conv-proper-kernel}
An injection of \(T(G)\) into the kernel is weaker than exact two-torsion data, even with cardinality completeness and nonempty families. Pull back \eqref{eq:conv-c2-families} to labels \((k,u)\in C_4\times C_2\) by setting \(\mathcal A_{(k,u)}=\mathcal B_k\), and put
\[
                    \rho(k,u)=k\pmod2,\qquad i(t)=(2t,0).
\]
This gives covariance with a proper subgroup of the kernel.
\end{example}

\sourcecredit{See \citep[Example~7.3, p.~18]{ConvAI2026} and
\citep[Part C, second study, projection of labels]{IVSymSA22}.}
\begin{proof}\label{ex:conv-proper-kernel:proof}
Projection preserves the label sum, so the preceding product
calculation still applies. Reflection and alignment use only the
first coordinate. Adding \(i(t)\) replaces \(\mathcal B_k\)
by \(\mathcal B_{k+2t}=t+\mathcal B_k\), but
\((0,1)\in\ker\rho\) is not in the image. In fact the kernel
has four elements and the image has two.
\end{proof}

\begin{proposition}[Translation saturation forces commutativity]\label{prop:conv-saturation}
If a core system has \(S\) stable under all left translations and contains a singleton indicator, then \(G\) is abelian.
\end{proposition}

\sourcecredit{See \citep[Proposition~7.4, p.~18]{ConvAI2026}
and \citep[convolution, translation of singleton indicators]{IVConvDec3}.}
\begin{proof}\label{prop:conv-saturation:proof}
If a translation-stable core contains one singleton indicator, it contains
every \(\delta_x\). Choose labels \(a,b\) for \(\delta_x,\delta_y\).
The positive-level lemma places \(\{x\}\) and \(\{y\}\) in their families,
so reflection gives \(\rho(a)=x^2\) and \(\rho(b)=y^2\). Their product is
\(\delta_{xy}\in\mathcal C_{ab}\), whence
\((xy)^2=\rho(ab)=x^2y^2\). Cancellation gives \(xy=yx\) for every \(x,y\).
In particular, cardinality completeness supplies the needed singleton.
One cannot then impose translation stability on a nonabelian core
as a normalization. In the example on \(A_4\), translating
\(\delta_e\) by \((123)\) would already leave \(S\).
\end{proof}

\begin{remark}[Additional requirements tested by actual systems]\label{rem:conv-scope}
The sparse integer system need not represent every cardinality or put a
nonempty set in every family. Adding the empty set supplies nonempty
families without those stronger properties. The two explicit exact
extensions over \(C_2\) and the displayed pullback give the precise
nonuniqueness and kernel comparisons.
\end{remark}

\begin{proof}\label{rem:conv-scope:proof}
On \(\mathbb Z\) take the identity label map. At zero use just
\(\{0\}\) as a generator and elsewhere just the empty set.
Only the neutral cone has a nonzero member. By
Proposition~\ref{prop:conv-sparse} the system is exact. The only
positive size represented is one. Example~\ref{ex:conv-extensions}
supplies the two nonisomorphic groups even with every size present.
Example~\ref{ex:conv-proper-kernel} shows how an additional direct
factor can act trivially on the families.
\end{proof}

For the finite examples see \texttt{code/verify\_chain\_tests.py}
for the three- and four-point calculations, and
\texttt{code/verify\_label\_kernels.py} for the three systems over
\(C_2\) and the two choices of families over \(A_4\).

\section{Midpoints, prime cycles, and composite witnesses}

Why do two families occur on the same sheet? On the integer line
the centre of an interval can lie at a point or between two points.
An odd length gives the first kind of centre and an even length the
second. The sum of the endpoints records both the centre and this
distinction. On a circle of circumference \(N\) keep that sum modulo
\(2N\). Reducing it modulo \(N\) would remember the reflection and
lose the choice between two opposite centres.

This construction also separates questions left apart in
Remark~\ref{rem:conv-scope}. On the integers one can demand both
all sizes and a nonempty member at every label. On \(C_3\) the
same demands preclude exact kernel data by
Corollary~\ref{thm:conv-c3}. Neither a classification of minimal
index groups nor an existence theorem with every size for arbitrary
infinite groups follows from the sparse construction
\citep[Part C, second study, integer system and scope of classification]{IVSymSA22}.

\sourcecredit{For the interval systems see \citep[\S7]{IVConvEarlier},
\citep[the interval systems]{IVConvDec3}, and
\citep[Definition~9.1 and Proposition~9.2, pp.~20--21]{ConvAI2026}.
The examples and the two weighted comparisons below follow
\citep[intervals, midpoint parity and prime cycles]{IVConvDec4}.}

\begin{definition}[The interval systems]\label{def:conv-intervals}
For integers \(a\ge1\) and \(K\) with \(a\equiv K+1\pmod2\), define the integer interval
\[
       I(a,K)=\left[\frac{K-a+1}{2},\frac{K+a-1}{2}\right]\cap\mathbb Z.
\]
It has \(a\) elements and midpoint \(K/2\). For \(G=\mathbb Z\), take \(\widetilde G=\mathbb Z\), \(\rho=\mathrm{id}\), and let \(\mathcal A_K\) contain all \(I(a,K)\) of the indicated parity. Write \(S_{\mathbb Z}\) for the union of its cones.

For \(N\ge2\), let \(G=C_N\) and \(\widetilde G=C_{2N}\), with \(\rho\) reduction modulo \(N\). At a label \(k\), choose an integer representative \(K\) and let \(\mathcal A_k\) contain \(G\) and the images of all \(I(a,K)\) with \(1\le a<N\) and \(a\equiv K+1\pmod2\). Write \(S_N\) for the union of these cones. Changing \(K\) by \(2N\) translates the interval by \(N\), so its image is unchanged.
\end{definition}

\begin{proposition}[Closure and the doubled midpoint]\label{prop:conv-interval-system}
The systems of Definition~\ref{def:conv-intervals} satisfy the core axioms and cardinality completeness, and their classes are stable under translations. The integer system has exact two-torsion data with trivial kernel. The cyclic system has kernel \(\{0,N\}\); it has exact two-torsion data precisely when \(N\) is even, with \(i(N/2)=N\). Every cyclic family contains a nonempty set.
\end{proposition}

\begin{proof}\label{prop:conv-interval-system:proof}
At fixed \(K\) the intervals are nested and
\(I(a,K)=K-I(a,K)\). In particular the cone at zero consists
of the finitely supported nonnegative functions decreasing with
distance from zero. At label one the centre is \(1/2\), so the
two central values agree. Both descriptions follow by taking
successive differences on the nested intervals. For \(a\leq b\), direct counting gives
\[
 \mathbf1_{I(a,K)}*\mathbf1_{I(b,L)}
 =\sum_{j=1}^{a}\mathbf1_{I(a+b-2j+1,K+L)}.
\]
Translate the intervals to \([0,a-1]\) and \([0,b-1]\).
The allowed first coordinates for a sum \(x\) run from
\(\max(0,x-b+1)\) to \(\min(a-1,x)\). Their number,
\(\max(0,\min(x+1,a,b,a+b-1-x))\), counts exactly the indices
\(j\) for which \(j-1\leq x\leq a+b-j-1\), exactly the displayed sum.
Each resulting length has the required parity. This proves convolution
closure with an exact formula.

If two midpoint labels have the same parity, an integer translation aligns
their centers. If they have opposite parity, choose a translation putting
the centers one half-unit apart. Their interval lengths then have opposite
parity; the smaller length is at least one shorter than the larger, so the
smaller interval is contained in the larger. Thus alignment holds. Every
positive length occurs, and translating by \(t\) changes the label by \(2t\).
This proves cardinality completeness and translation stability. The
reflection map is the identity, with the trivial kernel and exact trivial
two-torsion.

On \(C_N\), \(N\geq2\), use labels \(C_{2N}\), reduction
\(\rho:C_{2N}\to C_N\), the reduced intervals of lengths \(a<N\) with the
same parity rule, and \(C_N\) at every label. Their defining lengths are
shorter than \(N\), so they are unambiguous as subsets; changing the label by
\(2N\) translates their lifts by \(N\). A complement has the exact form
\[
 C_N\setminus I(a,K)=I(N-a,K+N).
\]
If \(a+b\leq N+1\), periodize the preceding integer convolution formula;
all its interval lengths are at most \(N\), so each summand is an allowed
interval or the full group. If \(a+b>N+1\), write \(A^c,B^c\) for the two
complements and use
\[
 \mathbf1_A*\mathbf1_B=(a+b-N)\mathbf1_{C_N}
       +\mathbf1_{A^c}*\mathbf1_{B^c}.
\]
The complementary lengths sum to less than \(N-1\), and their midpoint labels
sum to \(K+L+2N\), the required label in \(C_{2N}\). Products involving the full
group are constant. This proves closure without an unstated wraparound
assumption. The alignment argument for integer lifts descends to these
subsets, with the full group comparable to everything. Completeness and
translation stability follow as before.

The cyclic kernel is \(\{0,N\}\). For even \(N\), the homomorphism
\(i:T(C_N)\to\ker\rho\) given by \(i(N/2)=N\) is an isomorphism, and
translation by \(N/2\) changes the midpoint label by \(N\), proving covariance.
For odd \(N\), \(T(C_N)\) is trivial while this kernel has order two, so these
displayed data cannot give the prescribed isomorphism. This is a comparison
of their explicit kernel and two-torsion groups, not an identification of
different indexing extensions.
\end{proof}

\paragraph{Two levels that meet across the cut.}\label{conv:wrap}
On the line, \([0,3]\) and \([-1,1]\) give \(1,2,3,3,2,1\)
starting at \(-1\). The three levels \([-1,4],[0,3],[1,2]\)
all have label three. On \(C_7\) take \([0,4]\) and \([0,3]\).
The contributions at zero and seven now meet. With \(J=\mathbf1_{C_7}\)
the product in residue order is
\[
 (2,2,3,4,4,3,2)
 =2J+\mathbf1_{[2,5]}+\mathbf1_{[3,4]}.
\]
Both proper levels have label seven. They come from the complements
of lengths two and three. The two constant levels explain why the
full group is allowed even at a label of the other parity.
Labels zero and seven give the same reflection on \(C_7\), yet their
proper sets have opposite parities. On \(C_6\), labels zero and six
have singletons \(\{0\}\) and \(\{3\}\), interchanged by translation
by three.

\begin{corollary}[The odd-cycle families on the manuscript leaf]\label{cor:conv-odd-families}
Let \(N=2m+1\), \(m\ge1\). In \(C_N\) put
\[
 \begin{aligned}
 E_i&=[-i,i]\ (0\le i\le m),\\
 F_j&=[m-j,m+1+j]\ (0\le j<m),\qquad F_m=C_N.
 \end{aligned}
\]
Here intervals mean images of the displayed integer intervals. If \(\mathcal E\) and \(\mathcal F\) are their positive indicator cones, then
\[
              \mathcal E*\mathcal E\subseteq\mathcal E,\qquad
              \mathcal E*\mathcal F\subseteq\mathcal F,\qquad
              \mathcal F*\mathcal F\subseteq\mathcal E.
\]
Their translates form a core system with index group \(C_N\times C_2\), map \(\rho(s,\epsilon)=2s\), and families \(s+\{E_i\}\) at \(\epsilon=0\) and \(s+\{F_j\}\) at \(\epsilon=1\). It is cardinality complete and has a two-element kernel, rather than the trivial group \(T(C_N)\).
\end{corollary}

\sourcecredit{Montpellier 68, folio~16 \citep[scan~17]{GrothCote68}.
For the reconstruction on an odd cycle compare the
interpretation of folio~16 by Claude Opus~5.5,
\citep[R03]{IVRead68148} and \citep[Corollary~9.3, p.~21]{ConvAI2026}.}

\paragraph{Reading the indices.}\label{conv:odd-reading}
The leaf gives the endpoints and the three products. The choice
of \(C_{2m+1}\) as ambient group is a reconstruction. The margin
reads \(E_1=\varepsilon\) in the current transcription and in the
one by Claude Opus~5.5, which also notes that
the convolution unit here is \(\mathbf1_{E_0}=\delta_0\).
The earlier reading leaves the subscript open between one and zero
\citep[R03]{IVRead68148}. Another reading leaves the last sign in
\(m+1+j\) uncertain \citep[scan~17]{IVK68146}. A minus there
would give sets of constant length two. The plus gives the increasing
even lengths. In the sums with superscript \(k\) and subscript \(h\)
we use a single running index. Nonnegativity is written for the
first two coefficient families. It follows for the mixed product
as well. The argument concerns sums of indicators in the appropriate
cone, as the following calculation makes explicit.

\begin{proof}\label{cor:conv-odd-families:proof}
For odd \(N=2m+1\), the elementary interval families in the manuscript are
obtained by an explicit indexing isomorphism, not a new assertion of
equality of indexing groups. Define
\[
 \chi:C_N\times C_2\longrightarrow C_{2N},\qquad
 \chi(s,\varepsilon)=2s+N\varepsilon.
\]
It is well-defined and injective: its parity determines \(\varepsilon\),
and then \(2s=0\) in \(C_{2N}\) determines \(s=0\) in \(C_N\). Its two groups have
the same finite order, so it is an isomorphism. The reflection map pulls
back to \(\rho(s,\varepsilon)=2s\). At \((0,0)\) its sets are
\(E_i=[-i,i]\), \(0\leq i\leq m\); at \((0,1)\) they are
\(F_j=[m-j,m+1+j]\), \(0\leq j<m\), together with \(F_m=C_N\).
Their centers are respectively \(0\) and \(N/2\), so the already proved
convolution formula gives \(EE\to E\), \(EF\to F\), and \(FF\to E\).
The other families are their translates by \(s\). Thus the sign on
the sheet selects a chain. If \(g\) denotes the reflection parameter,
the translating point is \(s=g/2\), since \(2\) is invertible modulo
\(N\). If the coordinate is the translating point itself, as in the formula with \(g\)
on folio~16 in the reading by Claude Opus~5.5, its reflection
parameter is \(2g\). The kernel is exactly
\(\{(0,0),(0,1)\}\), attaining the required even-kernel lower bound.
\end{proof}

For example on \(C_7\), writing the sets for their indicators, one gets
\[
 E_1*E_1=E_2+E_1+E_0,\qquad
 F_0*F_0=E_1+E_0,\qquad
 E_1*F_0=F_1+F_0.
\]
Indeed \(F_0=\{3,4\}\) has square supported on \(-1,0,1\)
with values \(1,2,1\). In general, the coefficient of a set is
the number of times it occurs among the successive integral levels,
including repetitions of the whole group.

\subsection{From a count of sums to the whole profile}

\begin{lemma}[Integer intervals and truncated representation counts]
\label{lem:conv-integer-paths}
Let \(A,B\subset\mathbb Z\) be finite nonempty sets, of cardinalities
\(a,b\), and let \(r=\mathbf1_A*\mathbf1_B\). For every integer
\(1\leq t\leq\min(a,b)\),
\[
 \sum_{x\in\mathbb Z}\min\{t,r(x)\}\geq t(a+b-t).
\]
Two integer intervals of those cardinalities attain equality.
Consequently, for any intervals \(I,J\) of cardinalities \(a,b\),
\[
 \mathbf1_A*\mathbf1_B\prec\mathbf1_I*\mathbf1_J.
\]
The conclusion also holds when either input set is empty.
\end{lemma}

The truncated count is the integer counterpart of the bound stated by
Lev as Theorem~D, with Pollard's attribution
\citep[Section~3, pp.~9--10]{ConvLev2001}. The direct argument here uses
the order on \(\mathbb Z\). The proof of
Proposition~\ref{prop:conv-midpoint-boundary} also gives the explicit
finite-support reduction to Lev's prime-cycle comparison.

\begin{proof}\label{lem:conv-integer-paths:proof}
List \(A=\{a_1<\cdots<a_a\}\) and
\(B=\{b_1<\cdots<b_b\}\), and form the \(a\)-by-\(b\) array
whose cell \((i,j)\) contains \(a_i+b_j\).
For each \(1\leq i\leq t\), select row \(i\), columns
\(1,\ldots,b-i+1\), followed by column \(b-i+1\), rows
\(i+1,\ldots,a\). These paths are disjoint: their horizontal pieces
lie in distinct rows, and every earlier vertical piece lies strictly
to the right of a later horizontal or vertical piece. The \(i\)-th
path contains \(a+b-2i+1\) cells. The displayed sums strictly increase
along each path, first as the column increases and then as the row
increases. Hence a given integer is represented at most \(t\) times
among the selected cells. Its number of selected representations is
also at most \(r(x)\), proving
\[
 \sum_x\min\{t,r(x)\}
 \geq\sum_{i=1}^t(a+b-2i+1)=t(a+b-t).
\]

For intervals, the level formula from
Proposition~\ref{prop:conv-interval-system} shows that the number of
coefficients at least \(i\) is \(a+b-2i+1\) for
\(1\leq i\leq\min(a,b)\). Summing its first \(t\) levels gives
equality. Write \(r_0\) for this interval convolution. For
\(t\geq\min(a,b)\), both truncated sums equal \(ab\), since every
coefficient is at most \(\min(a,b)\). The comparison holds also at
\(t=0\). Both truncated sums are affine between successive integers,
so it holds for every real \(t\geq0\).

For a nonnegative finite list \(w\) of total mass \(ab\),
\[
 \begin{aligned}
 \sum_x(w(x)-t)_+&=ab-\sum_x\min\{w(x),t\},\\
 M_k(w)&=\min_{t\geq0}\left(kt+\sum_x(w(x)-t)_+\right).
 \end{aligned}
\]
The second formula follows by placing \(t\) between the \(k\)-th and
\((k+1)\)-st decreasing values; it also covers trailing zeros.
The truncated comparison makes the parenthesized expression for
\(r\) at most the one for \(r_0\) at every \(t\). Taking minima
proves all the required partial-sum inequalities. An empty input
gives zero on both sides.
\end{proof}

The converse test costs just one maximization. For any nonnegative
list \(w\) of mass \(S\) put \(H_w(t)=\sum_x\min(w(x),t)\).
Then
\[
 S-H_w(t)=\max_{k\ge0}\{M_k(w)-kt\}.
\]
Take \(k\) to count the entries strictly above \(t\). Hence for lists
of equal mass, \(u\prec v\) if and only if \(H_u\ge H_v\).
See \citep[Lemma~3 and footnote~1, pp.~9--10]{ConvLev2001}.

\paragraph{Why the peak can miss the comparison.}\label{conv:lev-seven}
In Lev's example \citep[p.~5, immediately before Theorem~1]{ConvLev2001},
add \(\{0,2\}\) to \(\{1,2,6\}\) in \(C_7\).
The two rows of sums are \(1,2,6\) and \(3,4,1\).
Replace the two sets by \(\{0,1\}\) and \(\{-1,0,1\}\).
The rows now meet twice. The decreasing profiles are
\[
 (2,1,1,1,1,0,0)\quad\hbox{and}\quad(2,2,1,1,0,0,0).
\]
Both peaks are two. The two largest entries sum to three and four.
Clipping at one counts the distinct sums and gives five and four,
in the opposite order.

\paragraph{Pollard's bound on the cycle.}\label{conv:pollard}
The paths in the integer proof need a strict order on sums. On \(C_p\),
\(p\) prime, one can shorten the smaller set instead. For
\(p\ge a=|A|\ge b=|B|>0\), \(r=\mathbf1_A*\mathbf1_B\), the bound is
\[
 H_r(t)\ \ge\ t\min(p,a+b-t),\qquad 1\le t\le b,\quad t\in\mathbb Z .
\]
This is the two-set theorem of Pollard \citep{IVPollard74}.
We use the formulation and the \(e\)-transform identity in
\citep[Theorem~2, pp.~1--2, and Lemma~7, pp.~6--7]{IVNOSS07}.

Induct on \(b\). Equality holds if \(b=1\) or \(a=p\). Otherwise
some translate \(B'=B+e\) meets \(A\) in \(i\) points with \(0<i<b\).
Indeed, if every translate meeting \(A\) lay in \(A\), placing one
chosen point of \(B\) at each point of \(A\) would make \(A\)
invariant under any difference of two points of \(B\).
A nonzero such difference generates \(C_p\).
Translation preserves the list. Put \(I=A\cap B'\), \(U=A\cup B'\),
\(X=A\setminus I\), \(Y=B'\setminus I\). Expanding the indicators gives
\[
 \mathbf1_A*\mathbf1_{B'}=\mathbf1_U*\mathbf1_I+\mathbf1_X*\mathbf1_Y .
\]
If \(i\ge t\), keep the first product and apply induction to
\((U,I)\), whose sizes still sum to \(a+b\). If \(i<t\), the first
product is everywhere at most \(i\). We can keep it in full and
still count at least the second product clipped at \(t-i\).
Now \(a+b-t<a+b-i=|U|\le p\), so induction on \((X,Y)\) gives
\[
 H_r(t)\ge i(a+b-i)+(t-i)(a+b-i-t)=t(a+b-t).
\]

Intervals attain the bound. For interval inputs put
\(d=\max(0,a+b-p)\). The first \(d\) levels are full and the later
levels \(j\le b\) have sizes \(a+b-2j+1\), by the complement
calculation in Proposition~\ref{prop:conv-interval-system}.
Indeed the latter levels, for \(d>0\) and \(a<p\), have index \(j-d\)
in the complementary product. Summing to \(t\) gives \(pt\) for
\(t\le d\) and \(t(a+b-t)\) thereafter. Both clipped masses equal
\(ab\) from \(b\) on. Interpolate between integer heights and use the
preceding duality. This proves the interval comparison on \(C_p\).

\begin{proposition}[The prime and composite boundary for these systems]\label{prop:conv-midpoint-boundary}
Every pair in \(S_{\mathbb Z}\times S_{\mathbb Z}\) is extremal. For \(N\ge2\), every pair in \(S_N\times S_N\) is extremal if and only if \(N\) is prime. In each positive case all ordered several-factor majorization and supremum inequalities hold. For every composite \(N\), the specified system fails both a pair majorization test and a three-factor supremum test. The positive prime statement follows from \citet[Theorem~1]{ConvLev2001}.
\end{proposition}

\sourcecredit{See \citep[Proposition~9.4, pp.~21--22]{ConvAI2026}
and \citep[\S7]{IVConvEarlier}. Lev starts with Pollard's
several-set theorem \citep{IVPollard75}, stated as Theorem~D in
\citep[\S3, p.~9]{ConvLev2001}. The two-set argument above suffices
here. We recover the several-set assertion by iteration.}

\begin{proof}\label{prop:conv-midpoint-boundary:proof}
On \(C_p\) the preceding comparison handles all equal-size indicator
competitors. For \(p=2\) this also follows immediately since every
proper nonempty set is a singleton. Lemma~\ref{lem:conv-convex}
gives the comparison for arbitrary weak replacements of the indicators.
The products for fixed input labels all fall in one output cone,
so Proposition~\ref{prop:conv-generator} gives extremality throughout
the cyclic class. By Proposition~\ref{prop:conv-many-factors} this
includes products of any number of indicator factors. Translating
the individual intervals translates the answer by the sum of the shifts.
Multiplying all intervals by the same nonzero residue permutes the
output positions. Thus we get the profile assertion of
\citep[Theorem~1 and the remark, p.~5]{ConvLev2001} also for arithmetic
progressions of common nonzero difference.

For integer intervals, Lemma~\ref{lem:conv-integer-paths} already
gives the comparison by the direct order argument. There is also the
following proof through Lev's finite theorem. Any proposed
equimeasurable indicator replacements
\(A',B'\) have finite support. Choose an odd prime larger than every absolute
difference between distinct elements within each of \(A',B',A'+B'\) and the
corresponding interval supports and sumset. Reduction modulo that prime is
injective on all these finite sets. It is a homomorphism, so it preserves
the representation counts and their decreasing profiles exactly. Apply
Lev's finite inequality and pull those identical profiles back. This proves
the indicator inequality on \(\mathbb Z\); convex reduction and the core
generator result prove the full statement. This reduction uses no
unproved equivalence of the finite and integer ambient groups.

After shifting each competitor to have minimum zero one can take
\(p>\max(\operatorname{diam} A'+\operatorname{diam} B',\,|A'|+|B'|-2)\)
when both are nonempty. The two bounds control the sum ranges of
the competitors and of the intervals respectively.

For composite \(N\), choose a prime \(p\mid N\) with \(p<N\). Let \(A\) be an
interval of length \(p\) and \(B\) an interval of length two. Their overlap
under the adjacent difference is \(p-1\), so their profile is
\((2^{[p-1]},1,1,0,\ldots)\). But a subgroup \(H\) of order \(p\) and
\(B'=\{0,d\}\), with \(d\) a generator of \(H\), give the equimeasurable product
\(2\mathbf1_H\). The partial sum \(M_p\) increases from \(2p-1\) to \(2p\).
Choose any interval indicator \(h\) of size \(p\) in the core. Since the
original product lies in the core, its pair with \(h\) is peak-extremal and
the original three-factor peak is \(2p-1\). Replacing the first two sets as
above and the third by \(-H\) gives value \(2p\) at zero. This proves failure
of both the pair and the three-factor inequality for every composite \(N\).
In all the positive cases Proposition~\ref{prop:conv-many-factors}
supplies every ordered majorization and supremum inequality.
\end{proof}

\paragraph{Where to look for the largest sums.}\label{conv:lev-order}
Lev's second assertion specifies an order of the residues themselves.
Let \(p=2m+1\) be prime. Centre an odd interval at zero and an even
interval at either \(1/2\) or \(-1/2\). Write \(\delta\) for its
doubled midpoint, with \(\delta=0\) for the full group.
If the sum \(\Delta\) of these labels is zero or one, the product
is nonincreasing in the order
\[
 (+)\qquad 0,1,-1,2,-2,\ldots,m,-m .
\]
For \(\Delta=0,-1\) it is nonincreasing in the reflected order \((-)\).
Indeed the proper levels of the product have label \(\Delta\).
At label zero they are symmetric initial segments in both orders.
At label one they are \([-j,j+1]\), initial segments in \((+)\).
Negation handles label minus one. The restriction on \(\Delta\)
enters only in locating these segments.

One can see the same point in Lev's induction
\citep[\S3, pp.~10--11]{ConvLev2001}. Suppose \(\Delta=0,1\).
Choose a last interval \(B\) with label \(0\) or \(1\), let \(U\)
be the preceding product and take any \(k\)-set \(T\). Let \(T_0\)
be the first \(k\) positions in \((+)\). Set
\(V=\mathbf1_B*\mathbf1_{-T}\) and \(V_0=\mathbf1_B*\mathbf1_{-T_0}\).
The two-set bound gives \(V\prec V_0\). Thus
\[
 \sum_{t\in T}(U*\mathbf1_B)(t)
 =\sum_x U(x)V(-x)\le R(U,V)\le R(U,V_0).
\]
In the last inequality sum by parts against the decreasing values of
\(U\). If \(B\) has label zero, the preceding label sum is nonnegative
and the label of \(V_0\) nonpositive. If \(B\) has label one, these
signs reverse. In both cases the absolute values are at most one.
Starting from a single interval, induction on the preceding product
and the two-interval formula therefore put \(U(x)\) and \(V_0(-x)\)
in a common order. The last bound is attained by \(T_0\).
The case \(k=0\) is immediate.

\subsection{Two ways of arranging unequal weights}

\paragraph{The order of the two factors.}\label{conv:gabriel}
The distinction between the two orders already occurs on the
integer line. In the notation of \citet[\S1, pp.~32--34]{IVGabriel32}
a finite multiset is symmetric if its maximum has odd multiplicity
and each other value even multiplicity. For a nonnegative sequence
of this kind the two arrangements coincide. Write \(c^*\) for this
symmetric decreasing arrangement and \(a^+,a^-\) for the arrangements
of any finite nonnegative sequence in the two orders above.
Gabriel's Theorems~1 and~2 (pp.~34 and~38) give
\[
 (a*b*c_1*\cdots*c_l)(0)
 \le (a^+*b^-*c_1^{*}*\cdots*c_l^{*})(0)
\]
for symmetric multisets of values of the \(c_i\).
Here and below we extend finite lists by zero. The first two orders
can be interchanged by reflection. Forcing both to be \((+)\)
can lose a representation. For instance take \(a,b\) to be the
indicators of \([0,1]\) and \([-1,0]\) and take \(c_1=\delta_0\).
The value at zero falls from two to one.
See also \citep[Part C, first study, classical source]{IVSymSA22}.

Here is a deduction from the interval result. Expand all inputs by
positive levels. The ranks in the \(c_i\) expansions are odd, so
their arranged indicators have label zero. Those in the \(a\)
expansion have labels zero or one and those in \(b\) zero or minus
one. Each target product therefore has its maximum at zero.
Apply Proposition~\ref{prop:conv-midpoint-boundary} to each
indicator product and add the bounds. All levels of a given input
were arranged in the same order, so the sum is exactly the right
side. This is the role of symmetry in the passage from indicators
to weights.

\paragraph{Five residues.}\label{conv:weighted-five}
On a cycle of odd prime order consider instead the decomposition
in \citep[Definitions~3.1--3.2, Theorems~3.3--3.4 and the
two-input entropy corollary]{ConvMWW2021}.
Write \(f^\pm\) for the two arrangements. For a decreasing ordering
\(i_1,\ldots,i_p\) of the original positions put
\(A_r=\{i_1,\ldots,i_r\}\), \(d_r=f(i_r)-f(i_{r+1})\),
taking the last subtracted value to be zero. Split
\[
 f=f_\triangle+f_\square,\qquad
 f_\triangle=\sum_{r\ {\rm odd}}d_r\mathbf1_{A_r},
 \quad f_\square=\sum_{r\ {\rm even}}d_r\mathbf1_{A_r}.
\]
Each drop at odd rank must belong to the first piece and each
drop at even rank to the second. This proves uniqueness under
the common-order condition. A tie gives no contribution at the
cut. The \(\triangle\)-regular part has identical arrangements,
denoted by a star. The \(\square\)-regular part has paired positive
values, centred after arrangement at \(1/2\) or \(-1/2\).
Zero satisfies both descriptions.

With \hyperref[conv:prime-summation]{the common-order argument}
the comparison for two inputs reads
\[
 f*g\prec f^+*g_\triangle^* + f^-*g_\square^+ .
\]
Indeed the four products after splitting \(f\) have labels zero
for equal parities and one for unlike parities. Thus all have order
\((+)\). The two occurrences of \(f\) can use different arrangements.
Each term has the mass of its original counterpart, so normalization
to probabilities is optional.

Take \(g=f=(6,1,4,0,3)\), listed in residue order on \(C_5\).
Its drops are \(2,1,2,1,0\). The example in
\citep[weighted computation on five residues]{IVConvDec4} gives
\[
\begin{array}{c|rrrrr}
 x&0&1&2&3&4\\ \hline
 f^+&6&4&1&0&3\\
 f^-&6&3&0&1&4\\
 f_\triangle^*&4&2&0&0&2\\
 f_\square^+&2&2&1&0&1\\ \hline
 f*f&42&36&49&17&52\\
 f^+*f_\triangle^*+f^-*f_\square^+&62&52&25&17&40
\end{array}
\]
The third largest entry falls from \(42\) to \(40\).
The sums of the largest entries are
\[
 (52,101,143,179,196)\quad\hbox{and}\quad(62,114,154,179,196).
\]
In particular \(143\le154\), as needed for
Lemma~\ref{lem:conv-common-order}. Divide the last two rows
by \(14^2\) for probability masses.

\paragraph{Removing gaps on the line.}\label{conv:weighted-gap}
There is another comparison when the input weights are already in
a suitable order. For \(x_0<\cdots<x_{a-1}\) in \(\mathbb Z\) set
\[
 f=\sum_{i=0}^{a-1}b_i\delta_{x_i},\qquad
 f^\#=\sum_{i=0}^{a-1}b_i\delta_i,\qquad b_i>0.
\]
Keep the weights in this order. If for each input the list is
log-concave, \(b_i^2\ge b_{i-1}b_{i+1}\) at every interior index,
then
\[
 f_1*\cdots*f_q\prec f_1^\#*\cdots*f_q^\#.
\]
This is the finite case of \citet[Theorem~1.4 and
Proposition~4.3, pp.~14--15]{IVMWW19}, by normalization and rescaling.
For indicators it is their Corollary~1.5.

Give the \(i\)-th point of each ordered support rank \(i\), starting
at zero, and weight \(b_i\). Order tuples coordinatewise, add ranks
and multiply weights. The weight \(w_s\) of rank \(s\) is the
coefficient at \(s\) on the right. A fibre of the sum of the
original points is an antichain, since increasing one coordinate
without decreasing another increases the sum. Thus the left side
at any \(k\) positions is the weight of a union of \(k\) antichains
\citep[Lemmas~4.1--4.2]{IVMWW19}.

We give the weighted chain argument for the bound on this union.
It is the product argument of Harper and of Hsieh and Kleitman
in the special case needed here
\citep[Corollary~4.5.3 and Theorem~4.6.2]{IVEngel97},
\citep[Propositions~3.1--3.2 and Corollary~3.3]{IVMWW19}.
Construct a random increasing path meeting each rank once, with
probability of visiting a point at that rank proportional to its
weight. This is immediate on a single chain.

For the induction, combine two products with this property and
log-concave rank weights \(a_i,b_j\), taken as zero outside their
intervals. The new rank weights \(w_s=\sum_i a_i b_{s-i}\)
are log-concave too. Indeed the matrix \((a_{j-i})_{i,j\in\mathbb Z}\)
has nonnegative two-row, two-column minors in increasing index order.
The diagonal indices lie between the other two and have the same
sum, so this follows from decreasing successive ratios, with zero
entries handled by interval support. The same holds for \(b\).
Matrix multiplication gives the matrix for \(w\). Its minors of
order two are sums of products of the corresponding minors by
Cauchy--Binet, with only finitely many terms for fixed rows and
columns. Adjacent minors give \(w_s^2\ge w_{s-1}w_{s+1}\).

At rank \(s\) choose a first rank with distribution
\(P_s(i)=a_i b_{s-i}/w_s\). For \(i<j\), log-concavity of \(b\)
gives
\[
 P_s(i)P_{s+1}(j)\ge P_s(j)P_{s+1}(i).
\]
Summing across \(i\le h<j\) gives \(F_s(h)\ge F_{s+1}(h)\)
for the cumulative distributions. Exchanging the factors gives
the same ordering for the second ranks \(s-i\), hence
\(F_{s+1}(h)\ge F_s(h-1)\). With the same uniform draw in
\((0,1)\) at all ranks, take the first index where \(F_s\) reaches
the draw. It stays put or increases by one at the next rank.
The second index makes the complementary move. Now take two
independent paths in the factors, independent of the draw, and
visit the corresponding pair of points. Multiplying the conditional
probabilities by \(P_s(i)\) gives the product weight divided by
\(w_s\), as required.

A path meets the union of \(k\) antichains at most \(k\) times.
If \(\theta_s\) is the fraction of weight in the union at rank \(s\),
the expected number of visits is \(\sum_s\theta_s\le k\).
Since \(0\le\theta_s\le1\), the weight \(\sum_s w_s\theta_s\)
is bounded by the \(k\) largest rank weights added together.
This proves the comparison for each \(k\), with equal total masses.
The strict increase of a sum along the path is the step that would
fail on passing to arbitrary residues.

For example, take \(f=\delta_0+2\delta_3+\delta_7\) and
\(g=\delta_0+\delta_5\) \citep[gap removal with unequal weights]{IVConvDec4}.
The six sums \(0,5,3,8,7,12\) have weights \(1,1,2,2,1,1\).
Removing gaps gives coefficients \(1,3,3,1\) at \(0,1,2,3\).
Thus the successive sums on the two sides are
\((2,4,5,6,7,8)\) and \((3,6,7,8,8,8)\).

\subsection{The obstruction from a proper subgroup}

\begin{example}[The complete four-element system and both failures]\label{ex:conv-c4-table}
The midpoint system on \(C_4\), indexed by \(C_8\), is exactly the
family used in the earlier four-element counterexample. Its reflection
map is onto, its kernel is exactly the indicated two-torsion copy, all
singletons and cardinalities occur, and every family contains \(C_4\).
Nevertheless its interval square and cube lose to subgroup replacements.
\end{example}

\sourcecredit{See the four-element examples in
\citep[Part C, both studies]{IVSymSA22},
\citep[four-element calculation]{IVConvDec3}
and \citep[proof of Theorem~C, p.~16]{ConvAI2026}.}
\begin{proof}\label{ex:conv-c4-table:proof}
At \(N=4\), the midpoint system has, for \(a\in C_4\),
\[
 \mathcal A_{2a}=\{\{a\},\{a-1,a,a+1\},C_4\},\qquad
 \mathcal A_{2a+1}=\{\{a,a+1\},C_4\}.
\]
Indeed the proper admissible interval lengths are \(1,3\) at an even
label and \(2\) at an odd label. The reflections are \(x\mapsto 2a-x\) and
\(x\mapsto 2a+1-x\), respectively. To align labels \(k,\ell\),
translate the second family by
\(\lfloor k/2\rfloor-\lfloor\ell/2\rfloor\) modulo four.
After a common translation both lie in
\[
 \{0\}\subset\{0,1\}\subset\{-1,0,1\}\subset C_4.
\]
Put \(D=\delta_0\), \(U=\mathbf1_{\{-1,0,1\}}\),
\(V=\mathbf1_{\{0,1\}}\), \(J=\mathbf1_{C_4}\). The complete
generator table, before translations, is
\[
\begin{gathered}
 D*D=D,\qquad D*U=U,\qquad U*U=D+2J,\\
 D*V=V,\qquad U*V=V+J,\\
 V*V=\delta_1+\mathbf1_{\{0,1,2\}},\qquad
 J*\mathbf1_A=|A|J.
\end{gathered}
\]
These equalities follow by counting at the four coordinates. They place
every even/even, even/odd, odd/even, and odd/odd product in the labeled
output cone. Translation of both factors translates a product by the sum
of the translations. The kernel map \(2\mapsto4\) changes every
family by translation by \(2\); the reflection map is reduction modulo
\(4\). This verifies every stated additional axiom.

Compare \(V\) with the equimeasurable subgroup indicator
\(H=\mathbf1_{\{0,2\}}\). The table gives the first row below
and \(H*H=2H\) gives the second. The lists are in decreasing order.
\[
 \begin{array}{c|cc|cc}
     & (f*f)^\downarrow & M_2(f*f) &
       (f*f*f)^\downarrow & \|f*f*f\|_\infty\\ \hline
   V & (2,1,1,0)&3&(3,3,1,1)&3\\
   H & (2,2,0,0)&4&(4,4,0,0)&4
 \end{array}
\]
The peaks of the squares agree. The second partial sum detects the
loss, and the third factor converts it into a loss at the peak.
\end{proof}

The same example separates translation covariance from exactness
of the kernel \citep[Part C, second study, enlarged label group]{IVSymSA22}.
Pull the families back along \(C_8\times C_3\to C_8\), ignoring the
second coordinate. Projection respects products, so the same table
and alignment work. The embedding \(t\mapsto(2t,0)\) still prescribes
translation for \(t=0,2\), but the new kernel
\(\{0,4\}\times C_3\) has six elements. Compare
Example~\ref{ex:conv-proper-kernel}.

\begin{example}[The same-input composite-cycle comparison]\label{ex:conv-composite-cubes}
For every composite \(N\), let \(p\) be its least prime divisor,
\(f=\mathbf1_{\{0,\ldots,p-1\}}\), and \(h=\mathbf1_H\), where
\(H\leq C_N\) has order \(p\). Then
\[
 M_p(f*f)<p^2=M_p(h*h),\qquad
 \|f^{*3}\|_\infty<p^2=\|h^{*3}\|_\infty.
\]
Both comparisons use equimeasurable inputs.
\end{example}

\begin{proof}\label{ex:conv-composite-cubes:proof}
For a composite \(N\), let \(p\) be its least prime divisor.
Write \(N=pq\). Then \(q\geq p\), so \(N\geq p^2\);
for \(p=2\), \(3p-3=3<N\); for \(p\geq3\),
\(3p-3<p^2\leq N\). Hence neither the square nor the cube of
\(f=\mathbf1_{\{0,\ldots,p-1\}}\) wraps modulo \(N\).
The square has coefficients \(1,2,\ldots,p-1,p,p-1,\ldots,1\),
and only one coefficient equals \(p\). For the subgroup \(H\) of
order \(p\), \(h=\mathbf1_H\) has \(h*h=p\mathbf1_H\).
Thus \(M_p(f*f)<p^2=M_p(h*h)\). Already the second partial
sum distinguishes them,
\(M_2(f*f)=2p-1<2p=M_2(h*h)\)
\citep[Proposition~9.4, p.~22]{ConvAI2026}.
Each cubic coefficient of \(f\) counts ordered pairs \((x,y)\)
from \(\{0,\ldots,p-1\}^2\) for which the forced third entry
also lies in that interval. No coefficient counts all \(p^2\) pairs:
the pair sums \(0\) and \(2p-2\) would require a common sum \(s\)
satisfying both \(0\leq s\leq p-1\) and
\(2p-2\leq s\leq3p-3\), which are disjoint for \(p\geq2\).
Therefore \(\|f^{*3}\|_\infty<p^2=\|h^{*3}\|_\infty\).
This supplies the same-input witness, in
addition to the two-point composite witness of the preceding proof.
\end{proof}

On \(C_9\) take \(p=3\). The square of the interval has profile
\((3,2,2,1,1)\) up to zeros, and its cube has coefficients
\(1,3,6,7,6,3,1\) on its support. The subgroup gives three
threes and then three nines.

\paragraph{Fewer labels, the same obstruction.}\label{conv:odd-only}
The calculations for \(C_6\) and \(C_9\) in
\citep[second study, finite calculations for Part C]{IVSymSA22}
use a smaller system. Restrict the labels to \(2s\) in \(C_{2N}\),
parametrized by \(s\in C_N\). Keep all odd proper lengths and
the full group. Addition and alignment are inherited, and the map
\(s\mapsto 2s\) to \(C_N\) has kernel \(T(C_N)\), acting by
translation. It misses half the target for \(N=6\). Neither system
represents size two. In both, \(A=\{-1,0,1\}\) can be compared
with the subgroup of order three. The interval cube has peak seven
in both groups. On \(C_6\) only the two extreme coefficients merge,
giving value two at residue three. The subgroup cube has peak nine.
Thus exact kernel data alone do not rescue the peak comparison.
The general obstruction above concerns the specified interval
systems. The next construction uses a different family.

See \path{code/verify_midpoint_intervals.py} for finite examples,
the clipped counts and the weighted comparisons.

\section{Binary compression and the exact complete core}

\begin{corollary}[Elementary abelian two-groups]
\label{cor:conv-binary-core}
Let \(G=C_2^n\), \(n\ge0\), and order it by binary value after choosing a
basis. There is a cardinality-complete core system with surjective
reflection homomorphism, exact two-torsion data, and a nonempty member
in every family, whose class consists of the translates of
nonnegative functions decreasing in this order. Every pair in this
class is extremal. All ordered finite-factor majorization and
supremum inequalities of Proposition~\ref{prop:conv-many-factors}
hold for this class.
\end{corollary}

The set inequality and the common order are due to
Huczynska, Rakhmonov and Yip
\citep[Theorem~1.3, p.~2, \S3 and Proposition~4.6, p.~12]{ConvHRY2026}.
The choice of two label coordinates is the additional construction
in \citep[Corollary~9.5, p.~22]{ConvAI2026}.
See also \citep[complete binary core]{IVConvDec3} and
\citep[binary initial segments and exact kernel data]{IVConvDec4}.

\begin{proof}\label{cor:conv-binary-core:proof}
For \(n=0\) take the unique label and the whole one-point group.
The functions are scalars and convolution is multiplication.
For \(n\ge1\) order \(V=C_2^n\) by the values
\[
 \nu\Big(\sum_j\epsilon_j b_j\Big)=\sum_{j=0}^{n-1}2^j\epsilon_j
\]
in an ordered basis \(b_0,\ldots,b_{n-1}\).
Write \(x_t\) for the vector of value \(t\), and
\(L_a=\{x_0,\ldots,x_{a-1}\}\), with \(L_0=\varnothing\).
The indices are added without carries, so \(x_1+x_1=x_0\).
The subgroup flag and the intervening sets have the form
\[
 V_j=\langle b_0,\ldots,b_{j-1}\rangle=L_{2^j},\qquad
 L_{2^j+r}=V_j\sqcup(b_j+L_r)
 \quad(j<n,\ 0\le r\le2^j).
\]
Indeed the next digit is one and the lower digits range over the
first \(r\) possibilities. In dimension three this gives \(L_3\)
and \(L_5\) in Example~\ref{ex:conv-eight-three-five}, a realization
of the pattern on folio~14 \citep[scan~15]{GrothCote68}.
Changing the basis transports all the sets and counts by one linear
automorphism.

\paragraph{Compressing the test set.}\label{conv:binary-set}
Theorem~1.3 of \citet{ConvHRY2026} asserts, for \(k\ge2\) and sets of
any prescribed sizes,
\[
 \sum_{x\in B}(\mathbf1_{A_1}*\cdots*\mathbf1_{A_k})(x)
 \leq
 \sum_{x\in L_{|B|}}
      (\mathbf1_{L_{|A_1|}}*\cdots*\mathbf1_{L_{|A_k|}})(x).
\]
In characteristic two the left hand side counts tuples in
\(A_1,\ldots,A_k,B\) of sum zero. Write \(Z\) for such a count.
For \(v\ne0\) let \(H\) be the hyperplane on which the coordinate
corresponding to the highest set bit of \(v\) vanishes. Then
\(V=H\oplus\langle v\rangle\) and \(h\) precedes \(h+v\) for \(h\in H\).
For \(A[h]=\{\epsilon\in C_2:h+\epsilon v\in A\}\) we have
\[
 Z(A_1,\ldots,A_k,B)=
 \sum_{\substack{h_1,\ldots,h_{k+1}\in H\\\sum h_i=0}}
 Z(A_1[h_1],\ldots,A_k[h_k],B[h_{k+1}]).
\]
The two zero-sum conditions are independent by the direct sum.
In each fibre move a lone member to the lower point and leave
full and empty fibres alone. An empty fibre gives zero either way.
With a full fibre the other entries determine its contribution
uniquely. For singletons the count is at most one and becomes one.
This proves the inequality at each compression step
\citep[Lemmas~3.2--3.5]{ConvHRY2026}.

Keeping \(B\) fixed could lose the tuple. On \(C_2\) take
\(A_1=B=\{1\}\) and \(A_2=\{0\}\). Moving \(A_1\) alone reduces
the count from one to zero. Moving \(B\) too preserves it.
Each nontrivial simultaneous step strictly decreases the sum of
the binary values in all \(k+1\) sets. At termination every set is an initial
segment: a gap \(y<x\) would be changed by compression along \(x+y\).
The strict decrease of this integer is what makes the
compression argument finite.

For \(B\) a set of \(d\) largest values on the left,
the right hand side is at most \(M_d\) of the product there.
This proves majorization before we know which positions maximize
that sum. Both masses equal \(\prod_i|A_i|\).

\paragraph{One order for all sizes.}\label{conv:binary-order}
The same theorem proves that products of initial-segment indicators decrease
in binary order. Compare the test sets \(L_t\cup\{x_{t+1}\}\) and
\(L_{t+1}=L_t\cup\{x_t\}\) while keeping all input sets initial; cancelling
the common \(L_t\) contribution gives \(r(x_{t+1})\leq r(x_t)\). Hence these
products are nonnegative sums of initial-segment indicators, by their level
decomposition. If a factor is a final segment of size \(a\), it is
\(\omega+L_a\), where \(\omega=\sum_j b_j\) reverses every bit.
An odd number of these shifts reverses the output order, and
an even number preserves it \citep[Propositions~4.6--4.7]{ConvHRY2026}.

For arbitrary nonnegative inputs let \(R_{\rm bin}\) arrange
their values in decreasing binary order, largest at zero.
Expand each function with decreasing values \(c_0,\ldots,c_{q-1}\),
\(q=2^n\), as a sum of indicators of its \(m\) largest positions
with coefficients \(c_{m-1}-c_m\), \(1\le m\le q\), \(c_q=0\).
After arrangement those indicators become \(\mathbf1_{L_m}\).
Thus for every \(B\) of size \(d\),
\[
 \sum_{x\in B}(f_1*\cdots*f_k)(x)
 \le\sum_{x\in L_d}(R_{\rm bin}f_1*\cdots*R_{\rm bin}f_k)(x).
\]
The right side is \(M_d\) since all terms have the same order.
Equivalently apply \citep[Theorem~4.9, pp.~13--14]{ConvHRY2026}
to the \(k+1\) functions including \(\mathbf1_B\).
That theorem is stated at zero. The test indicator converts it to
the displayed sum.

\paragraph{The labels.}\label{conv:binary-labels}
Use the explicit label group \(\widetilde V=V\times V\), with
\(\rho(g,t)=g\) and \(i(u)=(0,u)\). At \((0,t)\) put all sets \(t+L_a\),
\(1\leq a\leq|V|\); at \((g,t)\) with \(g\ne0\) put only \(V\). The initial
families are chains and translate to one another; the other families
contain only the full group. Since every element is its own inverse,
reflection at the first kind of label is immediate; at the second kind it
holds for the full group. Initial-segment product monotonicity gives
closure at \((0,t)+(0,u)=(0,t+u)\), and any full-group factor gives a
constant allowed at the resulting label. This includes
\((g,t)+(g,s)=(0,t+s)\) with \(g\ne0\), since even the target
prefix family ends in \(V\). A singleton cannot be fixed under
\(x\mapsto g+x\) for \(g\ne0\). This explains why all the longer
chains are over zero. Repetition of the same family at distinct
labels is permitted. The map \(\rho\) is surjective,
\(i\) identifies all of \(T(V)=V\) with its kernel, and adding \(i(u)\) to a label
translates the family by \(u\). Every family is nonempty and every positive
cardinality occurs. The class \(S\) is exactly the translates of the
nonnegative functions decreasing in the chosen binary order.

The set inequality of Huczynska, Rakhmonov and Yip
\citep[Theorem~1.3]{ConvHRY2026} proves extremality of each initial-segment
indicator pair. Independent translations of the two factors preserve its
profile because \(V\) is abelian. Convex reduction and the core generator
argument therefore give all pair and all ordered many-factor inequalities
for this exact system, including weak-majorization replacements.
\end{proof}

\paragraph{Six steps on eight points.}\label{conv:binary-path}
Here are the compressions in \citep[binary initial segments]{IVConvDec4}.
The direction in each row takes the previous row to that one.
Let \(W\) be the sum of the indices in the three sets and
\(T=\sum_{x\in B}(\mathbf1_{A_1}*\mathbf1_{A_2})(x)\).
\[
\begin{array}{c|ccc|rr}
 \nu(v)&A_1&A_2&B&W&T\\ \hline
 -&\{1,2,7\}&\{0,4,6\}&\{3,5\}&28&2\\
 1&\{0,2,6\}&\{0,4,6\}&\{2,4\}&24&4\\
 2&\{0,2,4\}&\{0,4,6\}&\{0,4\}&20&5\\
 3&\{0,1,4\}&\{0,4,5\}&\{0,4\}&18&5\\
 4&\{0,1,4\}&\{0,1,4\}&\{0,4\}&14&5\\
 5&\{0,1,4\}&\{0,1,4\}&\{0,1\}&11&5\\
 6&\{0,1,2\}&\{0,1,2\}&\{0,1\}&7&5
\end{array}
\]
The first step moves \(1,7\) to \(0,6\) in the first factor
and \(3,5\) to \(2,4\) in the test. Each new test point has
two representations. The last three rows show why looking only
in basis directions would be insufficient.

\paragraph{All sixteen labels on four points.}\label{conv:binary-four}
For \(n=2\) the four families over zero are
\[
\begin{array}{c|llll}
 t&\multicolumn{4}{c}{\mathcal A_{(0,t)}}\\ \hline
 0&\{0\}&\{0,1\}&\{0,1,2\}&V\\
 1&\{1\}&\{0,1\}&\{0,1,3\}&V\\
 2&\{2\}&\{2,3\}&\{0,2,3\}&V\\
 3&\{3\}&\{2,3\}&\{1,2,3\}&V
\end{array}
\]
The other twelve have only \(V\). Write \(J=\mathbf1_V\).
At labels \((1,2),(1,3)\), the product \(2J*3J=24J\)
belongs to the second row, since the first coordinates cancel.
For a mixed product take \(f=(4,2,1,0)\), translate it by one
and convolve with \(2J\) at \((2,3)\). The result is \(14J\)
at \((2,2)\).

Now take \(g=(3,1,1,0)\). With the sets standing for indicators,
\(f=2L_1+L_2+L_3\), \(g=2L_1+L_3\), and
\[
 f*g=(15,10,7,3)=5L_1+3L_2+4L_3+3L_4 .
\]
Shifts by one and two give \((3,7,10,15)\) in the original order,
decreasing in the order of the last row. For comparison,
\(F=(4,1,2,0)\), \(G'=(3,1,0,1)\) give
\(F*G'=(13,9,7,6)\). Their partial sums are
\((13,22,29,35)\) against \((15,25,32,35)\) for \(f*g\)
\citep[all label types on the four-element group]{IVConvDec4}.
The steps and counts can be reproduced with
\path{code/verify_binary_order.py}.

\begin{example}[The three-by-five profile on \(C_2^3\)]
\label{ex:conv-eight-three-five}
The positive profile below is recorded on Grothendieck's folio~14
\citep{GrothCote68}. For the complement argument see
\citep[Example~5.5, p.~14]{ConvAI2026}. A second route is the
binary initial-segment comparison of
\citet[Theorem~1.3]{ConvHRY2026}.
Let \(G=C_2^3\), let \(H\) be a subgroup of order four, let
\(A\subset H\) have three elements, and let \(x\notin H\).
The pair \((\mathbf1_A,\mathbf1_{H\cup\{x\}})\) is extremal and has
decreasing profile
\[
                         (3,3,3,3,1,1,1,0).
\]
\end{example}

\begin{proof}\label{ex:conv-eight-three-five:proof}
First consider \(V=C_2^3\), a subgroup \(H\) of order four, a three-element
subset \(A\subset H\), and \(x\notin H\). Put \(B=H\cup\{x\}\). Choose a
basis of \(H\) and extend it by \(x\); the resulting linear isomorphism sends
\(H\) to \(L_4\) and \(x\) to the binary vector of value four. If the omitted
point of the image of \(A\) is \(u\), translating only that image by \(u+3\)
makes it \(L_3\), while the image of \(B\) is already \(L_5\). A group
isomorphism and this explicit independent translation preserve the
convolution profile and all replacement inequalities. Thus this pair is
extremal by the preceding binary theorem. Directly,
\[
 \mathbf1_A*\mathbf1_B=3\mathbf1_H+\mathbf1_{x+A},
\]
whose two supports are disjoint. In the notation suggested by
the diagram on folio~14, take \(V_1=\langle e_1\rangle\),
\(H=\langle e_1,e_2\rangle\), \(A=V_1\cup\{e_2\}\),
\(x=e_3\). The last summand is then
\(\mathbf1_{e_3+V_1}+\delta_{e_2+e_3}\), accounting separately
for two of the ones and the final one
\citep[Convolution chains and concentration]{IVConvDec4}.

Let \(V=C_2^3\). For arbitrary sets \(C,D\) of size \(3\), every
coefficient of \(\mathbf1_C*\mathbf1_D\) is at most \(3\).
There cannot be two distinct coefficients equal to \(3\): equality at
\(x\) means \(C=x+D\), and equality at a different \(y\) would
give \(D=(x+y)+D\). Translation by the nonzero vector \(x+y\)
partitions \(V\) into pairs, so an invariant set has even cardinality,
contrary to \(|D|=3\). Thus for \(k\ge1\)
\[
 M_k(\mathbf1_C*\mathbf1_D)\le\min(2k+1,9)
   = M_k(3,2,2,2,0,\ldots).
\]
For two triples in a common subgroup of order \(4\), the co-singleton
formula attains that profile. Complements transfer this extremality to
the corresponding three-by-five pairs.

For the particular \(A\subset H\), \(|H|=4\), \(|A|=3\), and
\(x\notin H\), set \(B=H\cup\{x\}\).
Its complement is a three-element subset of \(x+H\).
Translating it by \(x\) puts it in \(H\). In this abelian group,
translation of either factor translates the product; the inverse
translation transfers all competitors bijectively.
The preceding triple/triple comparison and complement invariance
therefore give a second proof of extremality. The profile is the one
already calculated above. The first proof gives the explicit basis
and translation maps to binary initial segments.
\end{proof}

The finite comparisons above, including the two orderings in
\(S_3\) and all pairs of sizes \(3,3\) and \(3,5\) in \(C_2^3\),
can be reproduced with \mbox{\texttt{code/verify\_two\_point.py}}.

\subsection{Comparison with Welch's three rearrangement maps}

The comparison suggested in \citep[\S1, p.~5]{ConvAI2026}
concerns an extremum at a prescribed point. For comparison with
\eqref{eq:conv-pretasse}, it matters whether all three factors must
use fixed representatives or the maximizing point may move.

Welch begins with bounded, integrable, nonnegative functions on a
locally compact topological group \(G\) with a fixed left Haar measure
\(\mu\). On printed p.~2 his notation \(L^{1+}\) denotes the full
nonnegative integrable class, which we write as \(L^1_+(G,\mu)\).
For the bounded class put
\[
 \mathcal B_+(G,\mu)=L^1_+(G,\mu)\cap L^\infty(G,\mu).
\]
Equimeasurability means equality of \(\mu\{x:f(x)>t\}\) for every
\(t>0\). Hypothesis~A on printed p.~3 asks for three maps
\[
 R_i:L^1_+(G,\mu)\longrightarrow L^1_+(G,\mu),\qquad i=1,2,3,
\]
which select one equimeasurable representative from each class and
satisfy
\[
 (f*g*h)(e)\leq(R_1f*R_2g*R_3h)(e).
\]
Equimeasurability preserves essential boundedness: a level above an
essential bound has measure zero for both functions. Thus each map
restricts to \(R_i|_{\mathcal B_+}:\mathcal B_+\to\mathcal B_+\).
Welch's footnote~4 on printed p.~3 permits \(+\infty\) for the
convolution of general nonnegative measurable functions. On the
bounded integrable class the triple value is finite, since
\[
 (f*g*h)(e)\leq\|f\|_1\|g\|_1\|h\|_\infty.
\]
Hypothesis~B takes the three maps identical
\citep[pp.~1--3, especially footnote~4]{ConvWelch1958}. On a finite
group with counting measure, the identity of function sets identifies
\(\mathcal B_+(G,\mu)=L^1_+(G,\mu)=\mathcal P(G)\), and the
integrals are exactly the finite sums used above. The following map
supplies the claimed instance.

\begin{remark}[Welch's rearrangement maps on this binary core]\label{rem:conv-welch}
Welch's Hypothesis B is realized on \(C_2^n\) by taking all three
equimeasurable representative maps to be the binary decreasing
rearrangement \cite[pp.~2--3]{ConvWelch1958}.
\end{remark}

\begin{proof}\label{rem:conv-welch:proof}
For the binary group \(V\), define \(R_{\rm bin}f\) by placing the
decreasing value list of \(f\) in binary order. This map is equimeasurable
and constant on equimeasurability classes. Apply the simultaneous
compression theorem to every triple of indicator levels and to the
testing set \(\{0\}=L_1\). Multiply by their nonnegative level
coefficients and sum. One obtains
\[
 (f*g*h)(0)\leq
 (R_{\rm bin}f*R_{\rm bin}g*R_{\rm bin}h)(0)
\]
for every nonnegative function on the finite group. Thus the three
maps all equal to \(R_{\rm bin}\) give an actual instance of Welch's
Hypothesis B. Equivalently, take three factors in
\citep[Theorem~4.9]{ConvHRY2026}.
\end{proof}

Welch's Theorem~1, printed p.~3 with proof on pp.~3--5, proves that
Hypothesis~A forces unimodularity. His Theorem~2, p.~6 with proof
through p.~9, replaces the selected indicator sets, modulo null sets,
by nested open representatives indexed by their finite measures. The
discrete comparison on pp.~9--10 uses actual translations and inversion
to obtain three identical rearrangement maps. His Theorem~3, pp.~10--11,
rules out Hypothesis~A when there are measurable subgroups \(M,N\)
with
\[
 0<\mu(M)<\mu(N)<\infty,\qquad
 \frac{\mu(N)}{\mu(M)}\notin\mathbb Z.
\]
The proof uses precisely this finite positive measure ratio; no
assertion for an infinite subgroup-measure ratio is needed here.
For finite groups, taking subgroups of two different prime orders
shows that the order of a nontrivial group must be a prime power.
Welch leaves that case open on p.~12 \citep[pp.~3--12]{ConvWelch1958}.

\paragraph{The finite consequence of the singleton test.}
\label{conv:welch-finite}
There is a further immediate consequence of the discrete argument
on pp.~7 and~9--10 of \citep{ConvWelch1958}. For a finite group the
unrestricted Hypotheses A and B above hold exactly for the elementary
abelian two-groups, including the trivial group. The positive direction
is Remark~\ref{rem:conv-welch}. For the converse it is enough to use
indicators and keep track of the sets of consecutive sizes.

Assume A. Write \(A_r,B_r,C_r\) for the sets selected by the three
maps at size \(r\). Equimeasurability ensures that the selected
functions are indicators. At size one write their points as \(a,b,c\).
They satisfy \(abc=e\), since a triple of singletons can attain one.
Replace the three sets at every size by
\[
 A_r a^{-1},\qquad aB_r c,\qquad c^{-1}C_r .
\]
This preserves the product of every ordered triple and makes all
three selected singletons equal to \(\{e\}\). Use the same letters
for the normalized sets.

Test sizes \(r,s,1\). The maximum count is \(\min(r,s)\), since it
counts the intersection of the first set with the inverse of the
second, and the smaller can be put inside the larger after inversion.
The chosen sets must attain it. Putting the singleton in each
position in turn and taking \(r=s\) gives
\[
 A_r=B_r^{-1},\qquad B_r=C_r^{-1},\qquad A_r=C_r^{-1}.
\]
Thus all three equal a single inverse-stable set \(D_r\).
For \(r<s\) the same test gives \(D_r\subset D_s\).
Each difference \(D_r\setminus D_{r-1}\), starting with
\(D_0=\varnothing\), is an inverse-stable singleton. Since
\(D_{|G|}=G\), every element is its own inverse. Now
\(xy=(xy)^{-1}=yx\), as required.

The unrestricted range of sizes is essential. On the integers Welch
restricts the third map to the parity condition in
\hyperref[conv:gabriel]{Gabriel's inequality}
\citep[p.~3]{ConvWelch1958}. For example the size-two indicator is
then unavailable in the third position.

\paragraph{Which classification remains?}\label{conv:compatibility}
The argument just given uses one representative per size in each
position, with the maximum always at the identity. A system of cones
permits several placements of the same size, with a product order
depending on its input labels. For instance on an odd prime cycle
the interval cones give all the comparisons of
Proposition~\ref{prop:conv-midpoint-boundary} even though the
singleton test rules out Welch's three unrestricted maps.

For the question in \citep[\S10, p.~23]{ConvAI2026}
and \citep[the compatibility problem]{IVConvDec3}, require all
cardinalities, stability under translations, exact kernel data and
extremality for all pairs. Proposition~\ref{prop:conv-saturation}
forces commutativity and Corollary~\ref{thm:conv-c3} excludes
nontrivial groups of odd order. Beyond the binary case the general
finite abelian question of even order is left open here. The cyclic
counterexamples exclude the displayed interval system. They do
not exhaust the possible assignments of families. An assignment has
to reconcile the two-point comparisons of
Theorem~\ref{thm:conv-two-point} across all sizes with the label
products and the kernel action. The local criterion in
Theorem~\ref{thm:conv-cosets} uses a representative in the normalizer
and supplies no such global choice. For infinite groups the
two-point result still applies to finite supports, whereas the
complement of a finite subgroup is then infinite.
\chapter{Elementary operations on product-one systems}\label{ch:profinite}
\noindent\textit{Methods: lifting generating tuples, finite characteristic quotients, commutator invariants, Fourier evaluation, and explicit cocycle conjugation.}

Elementary operations generate every automorphism of the discrete free
group on two generators. Their closed profinite group has continuum
index in the full automorphism group, although its action on
abelianization is surjective. Theorem~\ref{thm:prof-index} proves these
statements and separates two generating pairs in a group of order
\(256\). The mechanism combines a commutator invariant in that finite
group with finite generation at each prime and Roman'kov's theorem.
The finite group alone detects properness. The continuum estimate
comes from the action on a free pro-\(p\) quotient.

Theorem~\ref{thm:prof-A4} determines the complete elementary action on
the \(96\) tetrahedral generating pairs, as well as its actions on
the eight inner classes and four target-automorphism classes. Four
quotient maps identify their common group with an augmentation module
semidirect a two-dimensional vector space. An explicit conjugation
then gives the affine elementary group and its index \(9\) in the
full profinite image.

The proofs establish seven steps.
\begin{enumerate}
\item Short peripheral words produce Nielsen's generators. Reduction
modulo \(2\) identifies the normal power subgroup and gives the signed
\(S_3\) section, both discretely and after closure.
\item Generating tuples lift by the Gasch\"utz counting argument and
compactness. Thus the full free profinite automorphism group acts
transitively on epimorphisms to each finitely generated target.
\item At a fixed prime the elementary image is finitely generated,
whereas Roman'kov's full automorphism group is not. Infinite closed
coset spaces have continuum cardinality. Determinants give the other
continuum index.
\item Eight binary matrix coordinates give the finite witness.
Conjugation preserves \(e+dg\), and every odd power differs from a
sign by a central fourth power, so the two seed pairs remain separated.
\item The four tetrahedral quotient maps identify the common group
with \(I\rtimes\mathbb F_3^2\). Fourier evaluation specifies the
module isomorphism; complement cocycles give its full automorphism group.
\item A transvection cube is an explicit inner word. The level-three
kernel and Sah's cocycle method for the central matrix \(-I\)
then produce the affine splitting.
A second proof identifies the same subgroup as a commutator-orbit stabilizer.
\item Universal-property maps identify the three power factors and
their signed extension. A finite permutation quotient detects a
nontrivial relation, while reduction modulo \(2\) identifies their
exact images. Hatcher's graph-cover and spanning-tree method starts
the finite-cover proof of the center assertion.
\end{enumerate}

Grothendieck's questions and structural constructions occur in cote~85,
archive pages~82--93 \citep{GrothCote85}. Nielsen's generation and
rank-two inner-kernel results are used in Satoh's exposition;
Gasch\"utz lifting is used with Roquette's proof as presented by
Lubotzky. Roman'kov supplies the infinite-generation theorem.
Haran--Jarden--Pop and Mason give the exact coset-space and congruence
statements used below. Jones supplies the classical operation-group
and common-quotient comparisons; McCullough supplies the tetrahedral
Nielsen-transitivity comparison. Tamagawa gives the known center-free
conclusion. The finite-cover proof uses Hatcher's subgroup and free-basis
method; the first affine splitting proof uses Sah's cocycle method as
proved by Baker--Ribet. Each use has its precise locator beside the
corresponding argument.

The finite obstruction and the complete tetrahedral image are due to
GPT-6 Astra (OpenAI), ChatGPT Pro mode
\citep[\S\S4--5]{Operations2026,IVOpsFour}. The proofs
below retain the explicit maps, finite witnesses and exponent scopes
needed for Grothendieck's questions.

Let \(F_2=\langle x,y\rangle\) be the free discrete group of rank two,
let \(F=\widehat F_2\) be its profinite completion, and put
\(h_0=x,h_1=y,h_2=(xy)^{-1}\). Automorphisms are composed with
the rightmost map first. Homomorphisms and automorphisms of profinite
groups are continuous. A generating tuple of a profinite group means
a tuple whose closed generated subgroup is the whole group.

A finite Schwarz
system is a generating triple with product one. Its precise
identification with epimorphisms is proved below. Let \(E\) be
the closed subgroup of \(\operatorname{Aut}(F)\) generated by
the signed substitutions
\[
s_\sigma(h_i)=h_{\sigma(i)}^{\operatorname{sgn}(\sigma)}
\]
and the independent unit powers on each two-element peripheral
basis. For a two-element subset \(J\subset\{0,1,2\}\), the power
operation \(\rho^J((u_i)_{i\in J})\) sends \(h_i\) to
\(h_i^{u_i}\) for \(i\in J\); the missing image is determined
by \(h_0h_1h_2=1\). Each retained pair is a free basis, as
proved in Proposition~\ref{prop:prof-actions}. Let \(N\) be the
closed subgroup generated by these power operations. The topology
is the action on finite characteristic quotients. The discrete
groups \(E_0,N_0\leq\operatorname{Aut}(F_2)\) use the exponents
\(\pm1\), and \(T\) is the closure of their full discrete
automorphism image in \(\operatorname{Aut}(F)\).
The maps and kernels below specify every passage between the displayed groups.

In matrix calculations, \(E_{ij}\) denotes the matrix unit with its only nonzero entry, equal to \(1\), in position \((i,j)\). We use the commutator convention \([A,B]=A^{-1}B^{-1}AB\).

\begin{theorem}[The elementary indices]\label{thm:prof-index}

The group \(E\) contains \(\operatorname{Inn}(F)\), its
abelianized image is \(\operatorname{GL}_2(\widehat{\mathbb Z})\),
and
\[
T\subsetneq E\subsetneq\operatorname{Aut}(F),\qquad
[E:T]=[\operatorname{Aut}(F):E]
=[\operatorname{Out}(F):\overline E]=2^{\aleph_0}.
\]
Here \(\overline E\) is the outer image. Define the finite group
\[
H=\left\{\begin{pmatrix}
1&a&c&d&e\\0&1&a&f&g\\0&0&1&b&h\\0&0&0&1&b\\0&0&0&0&1
\end{pmatrix}:a,b,c,d,e,f,g,h\in\mathbb F_2\right\}
\]
and \(X=1+E_{12}+E_{23}\),
\(Y_t=1+E_{34}+E_{45}+tE_{25}\) for \(t=0,1\).
Then \(|H|=256\), \(\exp(H)=8\), and both
\((X,Y_0),(X,Y_1)\) generate. They lie in different elementary
orbits, even after simultaneous conjugation in \(H\), and in
one full profinite automorphism orbit.
\end{theorem}

\begin{theorem}[The complete tetrahedral images]\label{thm:prof-A4}

The group \(A_4\) has \(96\) ordered generating pairs,
\(8\) simultaneous inner classes, and \(4\) target-automorphism
classes. Each ordered product-one triple type
\((3,3,2),(3,2,3),(2,3,3),(3,3,3)\) occurs \(24\) times.
For \(W=\mathbb F_3^2\) and the augmentation ideal
\(I=\ker(\mathbb F_2[W]\to\mathbb F_2)\), the elementary
images on these three sets are, respectively,
\[
I\rtimes\operatorname{AGL}_2(\mathbb F_3),\qquad
\operatorname{GL}_2(\mathbb F_3),\qquad
\operatorname{PGL}_2(\mathbb F_3)\cong S_4,
\]
with orders \(110592,48,24\). The affine action on \(I\)
permutes the group-algebra basis indexed by \(W\); the other
two actions are the natural actions on nonzero vectors and lines.
The first image is generated faithfully on pairs by
\[
(A,B)\mapsto(A^{-1},B),\quad
(A,B)\mapsto(B^{-1},A^{-1}),\quad
(A,B)\mapsto(B,B^{-1}A^{-1}).
\]
These are also the discrete elementary images. The full profinite
image has order \(995328\), and the elementary image has index
\(9\) in it.
\end{theorem}

The proofs below give the explicit finite quotient and conjugation
isomorphism determining the first tetrahedral group. The counts
alone are not used to identify it.

\section{Discrete operations and continuum indices}

Nielsen's generation theorem and
\(\operatorname{IA}_2=\operatorname{Inn}(F_2)\) are used in the
form recalled by Satoh \citep[introduction and \S2.2, Theorem~2.1
and its generator table]{Satoh2012}. The subgroup computations give
explicit peripheral words for the required generators.

\let\BookIVsavedmargin\margin
\long\def\margin#1{\BookIVsavedmargin{\hspace*{-16pt}#1}}
\hispassage{profinite-generation}
\let\margin\BookIVsavedmargin
The power factors have their own image subgroup. The signed extension
adds a quotient of order \(6\); Theorem~\ref{thm:prof-index} then
computes the remaining index in the full profinite automorphism group.

\subsection{The discrete operations and the two split extensions}
\label{sec:prof-discrete}

\begin{proposition}[The two split extensions]\label{prop:prof-discrete}

One has \(E_0=\operatorname{Aut}(F_2)\),
\[
N_0=\ker\bigl(\operatorname{Aut}(F_2)\to
\operatorname{GL}_2(\mathbb F_2)\bigr),\qquad
E_0=N_0\rtimes S_3,\quad E=N\rtimes S_3.
\]
In particular \(\operatorname{Inn}(F)\subset N\).
\end{proposition}

\begin{proof}[Proof]\label{prop:prof-discrete:proof}
Let \(a\) invert \(x\) and fix \(y\), let
\(s=s_{(01)}\), and let \(c=s_{(012)}\). Thus
\[
a=(x^{-1},y),\qquad s=(y^{-1},x^{-1}),\qquad
c=(y,y^{-1}x^{-1}),
\]
where a pair records the two generator images. The map
\(r=as=(y^{-1},x)\) satisfies
\[
rc=(x,x^{-1}y).
\]
Both inversions and the ordinary swap are elementary: the latter
is the signed swap followed by inversion of both coordinates.
Together with \((rc)^{-1}=(x,xy)\), these are the Nielsen
generators. Consequently \(E_0=\operatorname{Aut}(F_2)\).

Signed permutations conjugate a power operation to the corresponding
power operation in the permuted two-element basis. This follows by
evaluating on that basis; inversion of both the input and output
does not change the unit exponent. Thus \(N_0\) is normal in
\(E_0\), and \(E_0=N_0S_3\). Every coordinate inversion
acts trivially on the abelianization modulo \(2\). The signed
permutation subgroup acts faithfully there by permuting the three
nonzero vectors \(\overline x,\overline y,\overline{x+y}\).
It therefore maps isomorphically to \(\operatorname{GL}_2(\mathbb F_2)\).
It follows directly that
\[
N_0=\ker\bigl(\operatorname{Aut}(F_2)\to
\operatorname{GL}_2(\mathbb F_2)\bigr),\qquad
E_0=N_0\rtimes S_3.
\]
In particular \(\operatorname{Inn}(F_2)\subset N_0\).

Every profinite unit is odd. The same calculation gives
\(N\subset\ker(E\to\operatorname{GL}_2(\mathbb F_2))\).
The set \(NS_3\) is closed, being the union of finitely many
cosets of the closed subgroup \(N\), and contains all elementary
generators. Hence \(E=NS_3\), with \(N\cap S_3=1\), and
\[
E=N\rtimes S_3.
\]
Conjugation depends continuously on the conjugating element in the
finite-quotient topology. Since \(F_2\) is dense in \(F\),
the inclusion of its inner automorphisms in \(N_0\subset N\)
therefore gives \(\operatorname{Inn}(F)\subset N\).
\end{proof}

\subsection{Lifting and cardinality}
\label{sec:prof-lifting}

Gasch\"utz's lifting lemma, Roquette's finite proof and the profinite
transitivity consequence are given by Lubotzky
\citep[\S7, Lemma~7.1 and Proposition~7.3, pp.~25--27]{Lubotzky2011}.
The coset-space statement is the perfect countably based quotient
argument of Haran--Jarden--Pop
\citep[Definition~1.4 and Lemma~1.5, author pp.~7--8]{HaranJardenPop2012}.

For a nonnegative integer \(d\), \(\widehat F_d\) is the free
profinite group on \(d\) generators, with \(\widehat F_0=1\).
A generating tuple of a profinite
group generates it topologically. The set \(\operatorname{Epi}(P,Q)\)
consists of continuous surjective homomorphisms.

\begin{lemma}[Gaschütz lifting and transitivity]\label{lem:prof-lifting}

A generating \(d\)-tuple in a profinite quotient lifts to a
generating \(d\)-tuple of its source whenever that source is
generated by at most \(d<\infty\) elements. Consequently
\(\operatorname{Aut}(\widehat F_d)\) acts transitively on
\(\operatorname{Epi}(\widehat F_d,G)\) for each profinite
group \(G\) generated by at most \(d\) elements.
\end{lemma}

\begin{lemma}[Infinite closed coset spaces]\label{lem:prof-cantor}

For countably based profinite \(K\) and closed \(L\leq K\),
an infinite coset space \(K/L\) has cardinality \(2^{\aleph_0}\).
\end{lemma}

\begin{proof}[Proof]\label{lem:prof-lifting:proof}\label{lem:prof-cantor:proof}
The finite lifting argument counts generating tuples.
For a formal treatment of this count see
\citep[\texttt{Lifting}, \texttt{count\_eq} and \texttt{gaschutz}]{HuaLean109}. Given an epimorphism \(q:P\to Q\)
of finite groups and a generating \(d\)-tuple \(t\) of
\(Q\), let \(f_B(t)\) count generating lifts of \(t\)
in a subgroup \(B\le P\). It is zero when \(q(B)\ne Q\).
Otherwise the total number of lifts in \(B^d\) is
\(|B\cap\ker q|^d\), and partitioning them by their generated
subgroup gives
\[
f_B(t)=|B\cap\ker q|^d-\sum_{A<B}f_A(t).
\]
Induction on \(|B|\) makes this independent of \(t\).
When \(P\) is generated by at most \(d\) elements it is
positive for the image of one generating tuple, hence positive
for every generating tuple of \(Q\). This proves the finite lemma.

Now let \(q:P\twoheadrightarrow Q\) be a continuous epimorphism
of profinite groups, with \(P\) topologically generated by at most
\(d\) elements. Fix a generating tuple \(t\in Q^d\). For each open
normal subgroup \(U\) of \(P\), require \(s\in P^d\) to generate
\(P/U\) modulo \(U\) and to satisfy \(q(s)=t\) modulo \(q(U)\).
These are closed conditions. They can be met together by applying
the finite lemma to \(P/U\twoheadrightarrow Q/q(U)\) and lifting
the resulting entries arbitrarily to \(P\). The conditions for an
intersection of finitely many \(U\)'s imply all their separate
conditions. Compactness gives a simultaneous solution. The subgroups
\(q(U)\) form a neighborhood basis of \(1\), since we can take
\(U=q^{-1}(V)\) for every open normal \(V\) of \(Q\).
Thus \(q(s)=t\) exactly, and \(s\) generates \(P\) topologically.

A surjective endomorphism of a finitely generated profinite group
is injective. To see this, there are only finitely many open normal
subgroups of each fixed index, because maps to a fixed finite group
are determined by finitely many generator images. Pullback under a
surjective endomorphism is injective on the finite set of open normal
subgroups of a fixed index, hence permutes it. If \(g\ne1\) lies in
the endomorphism kernel, choose an open normal subgroup \(U\)
excluding \(g\). Some iterated pullback of \(U\) equals \(U\);
the kernel element belongs to that pullback, a contradiction.

Given epimorphisms \(\pi_1,\pi_2:\widehat F_d\to Q\), lift
the tuple \((\pi_2(x_i))\) along \(\pi_1\) to a generating
tuple of \(\widehat F_d\). Its universal endomorphism is
surjective and thus invertible. It satisfies
\(\pi_1\alpha=\pi_2\), proving the required transitivity.

The automorphism group of a finitely generated profinite group is
profinite and countably based. Indeed intersections of the finitely
many open subgroups of bounded index give a countable characteristic
neighborhood basis. The automorphism actions on these finite
characteristic quotients identify the automorphism group with a
closed subgroup of a countable product of finite groups. Alternatively,
for the free group the image in \(F^d\) is exactly the closed
set of tuples generating every finite quotient. These descriptions
give the same action topology.

If \(K\) is countably based profinite and \(L\) is closed,
then \(K/L\) is compact metrizable. The finite sets \(K/LU\),
for \(U\) open normal in \(K\), separate its points since
\(\bigcap_U LU=L\). Their fibers give a clopen basis.
An isolated coset would make
\(L\) open and the quotient finite by compactness. Thus an infinite
quotient has no isolated points. Successively choose two disjoint
nonempty clopen subsets inside each previously chosen clopen subset,
with diameters tending to zero. The resulting nested binary choices
give an injection \(\{0,1\}^{\mathbb N}\to K/L\). A countable
base bounds its cardinality by \(2^{\aleph_0}\). Compare
\citep[\texttt{Cantor}, \texttt{mk\_quotient\_eq\_continuum}]{HuaLean109},
where the compact Hausdorff group need only be second countable.
Thus
\[
|K/L|=2^{\aleph_0}.
\]
\end{proof}

\subsection{The continuum indices and the full abelianized image}
\label{sec:prof-index}

The rank-two free pro-\(p\)
group is the maximal pro-\(p\) quotient of \(F\); the free metabelian
pro-\(p\) group is its quotient by the closed second derived subgroup.
The elementary closed images are the images of \(E\) in their
automorphism groups. Their outer images are the images after quotienting
by inner automorphisms.

\begin{corollary}[The pro-p images]\label{cor:prof-metabelian}

For every prime \(p\), the elementary closed images in the
automorphism groups of the rank-two free pro-\(p\) and free
metabelian pro-\(p\) groups have index \(2^{\aleph_0}\),
both in the full automorphism groups and in their outer groups.
\end{corollary}

\begin{proof}[Proof]\label{cor:prof-metabelian:proof}
We use the argument of
\citet[\S3, especially Remark~3.4]{Operations2026,IVOpsFour}.
Fix a prime \(p\). The maximal pro-\(p\) quotient \(F^{(p)}\)
is characteristic. The lifting result applied to the two epimorphisms
to that quotient shows that
\[
\operatorname{Aut}(F)\twoheadrightarrow
\operatorname{Aut}(F^{(p)})
\]
is onto. The elementary image \(E^{(p)}\) is generated topologically
by a finite signed permutation group and three copies of
\((\mathbb Z_p^\times)^2\). The unit group is topologically
finitely generated: for odd \(p\) it is a finite cyclic group
times \(1+p\mathbb Z_p\cong\mathbb Z_p\), and at \(p=2\)
it is \(\{\pm1\}\times(1+4\mathbb Z_2)\). Therefore
\(E^{(p)}\) is topologically finitely generated.

Roman'kov's Corollary~2
\citep[p.~154 of the Russian original, proof on p.~159]{Romankov1993}
states that
\(\operatorname{Aut}(F^{(p)})\) is not topologically finitely
generated. A finite-index closed subgroup of a profinite group is
open, and a finite generating set for it together with finitely
many coset representatives generates the whole group topologically.
Thus \(E^{(p)}\) has infinite index. Its closed coset space has
cardinality \(2^{\aleph_0}\), and surjectivity of the displayed
reduction gives at least that many cosets of \(E\) in
\(\operatorname{Aut}(F)\). The latter group has cardinality at
most \(2^{\aleph_0}\). Hence
\[
[\operatorname{Aut}(F):E]=2^{\aleph_0}.
\]
Because the inner subgroup is contained in \(E\), the quotient
map induces a bijection of this coset space with
\(\operatorname{Out}(F)/\overline E\), proving the outer index.

The same argument applies to the free metabelian pro-\(p\)
quotient, which is characteristic and receives every automorphism
by the same lifting lemma. Roman'kov's main theorem
\citep[p.~154 of the Russian original]{Romankov1993} supplies its
non-finite-generation statement. The elementary image still has
finitely many topological generators and contains its full inner
group. This proves both asserted indices for both pro-\(p\)
targets at every prime. For the metabelian comparison see also
the remark by Claude Opus 5.5 in
\citet[immediately before the section on discrete generation]{IVOpsTwo}.

The discrete swaps, inversions and Nielsen transvections give the
integer elementary matrices on abelianization. Row reduction by the
Euclidean algorithm gives every integral matrix of determinant
\(\pm1\) this way. See also
\citep[\texttt{Abelianization}, \texttt{det\_abMat} and
\texttt{exists\_mem\_E}\({}_0\)\texttt{\_abMat}]{HuaLean109}. It also
contains \(\operatorname{diag}(u,1)\) and
\(\operatorname{diag}(1,u)\) for every profinite unit \(u\).
Over \(\mathbb Z/n\), row additions reduce any invertible
two-by-two matrix to a diagonal one. For clarity, a primitive first
column \((a,c)^t\) admits a unit pivot \(a+vc\): at each
prime divisor of \(n\), choose \(v\) avoiding the one forbidden
residue when necessary, and combine the choices by the Chinese
remainder theorem. Elementary operations then clear the column and
row. Units modulo \(n\) lift to profinite units. Thus the image
is onto \(\operatorname{GL}_2(\mathbb Z/n)\) for every \(n\).
Its compactness makes the image closed, so it is all of
\(\operatorname{GL}_2(\widehat{\mathbb Z})\).

The subgroup \(T\) is contained in \(E\), by the discrete
result and closedness. Every element of \(T\) has abelianized
determinant in \(\{1,-1\}\), since these are the determinants
of discrete automorphisms and form a closed subset. The elementary
diagonal maps realize every unit determinant. Diagonals with
determinants distinct modulo \(\{\pm1\}\) give distinct
\(T\)-cosets. There are \(2^{\aleph_0}\) such units, and
the ambient cardinality gives the reverse bound. Therefore
\[
T\subsetneq E,\qquad [E:T]=2^{\aleph_0}.
\]
\end{proof}

\section{Universal power groups and explicit relations}
\label{sec:prof-relations}

\begin{proposition}[A genuine universal kernel word]\label{prop:prof-relation}

For \(\Gamma=\{\pm1\}\) or the abstract group
\(\widehat{\mathbb Z}^{\times}\), put
\(P_\Gamma^{\mathrm{abs}}=*_{|J|=2}\Gamma^J\). Let
\(N_\Gamma^{\mathrm{abs}}\) be the subgroup algebraically generated
by its power operations, and put
\(E_\Gamma^{\mathrm{abs}}=N_\Gamma^{\mathrm{abs}}\rtimes S_3\).
The natural maps
\[
P_\Gamma^{\mathrm{abs}}\twoheadrightarrow N_\Gamma^{\mathrm{abs}},
\qquad
P_\Gamma^{\mathrm{abs}}\rtimes S_3
\twoheadrightarrow E_\Gamma^{\mathrm{abs}}
\]
are surjective with nontrivial kernels. The continuous maps \(\mathcal P\twoheadrightarrow N\) and
\(\mathcal P\rtimes S_3\twoheadrightarrow E\) also have
nontrivial kernels. Here \(\mathcal P\) is the free profinite
product of the three two-coordinate profinite-unit groups.
No assertion determining the entire kernel is made.
\end{proposition}

\begin{proposition}[The six inversions]\label{prop:prof-six}

On \(F_2\) and on \(F\), each inversion is specified by a
two-element basis and the member to be inverted. In the fixed basis
\((x,y)\) the six substitutions are
\[
\begin{array}{c|c|c}
\{h_0,h_1\}&h_0&(x^{-1},y)\\
\{h_0,h_1\}&h_1&(x,y^{-1})\\
\{h_1,h_2\}&h_1&(xy^2,y^{-1})\\
\{h_1,h_2\}&h_2&(y^{-1}x^{-1}y^{-1},y)\\
\{h_0,h_2\}&h_0&(x^{-1},x^2y)\\
\{h_0,h_2\}&h_2&(x,x^{-1}y^{-1}x^{-1}).
\end{array}
\]
The six inversions form one free orbit under conjugation by the
signed \(S_3\). Two distinct inversions commute exactly when they
use the same basis. The three resulting unordered pairs form one
orbit, each with stabilizer of order two. For the first inversion
the transposition \((01)\) gives its commuting partner.
The proposed commutation for \((02)\) on sheet~93 of cote~85
fails even on \((\mathbb Z/3)^2\).
\end{proposition}

\sourcecredit{For the two transpositions see
\citet[scans~87, 90 and~94]{GrothCote85},
\citet[\S B.3, six involutions]{IVOpa85} and
\citet[Proposition~6.3, p.~14]{Operations2026}.
For the free group on \(x,y\), the Lean proof in
\citep[\texttt{Operations}, \texttt{commute\_R\_conjR\_iff}]{HuaLean109}
tests equality on both generators for each permutation. The commuting permutations are the identity and \((01)\).
The proof below also separates the other four cases in a
finite quotient.}

An exponent bound \(n\) is a positive integer. A group has
exponent dividing \(n\) when \(g^n=1\) for all its elements.

\begin{proposition}[The exact exponent criterion]\label{prop:prof-exponent}

On every finite group of exponent dividing \(n\), powers depend
only on the unit residue modulo \(n\). Discrete and profinite
elementary images agree for every such target exactly when
\(n\in\{1,2,3,4,6\}\). The quotient of \(F\) by the
closed normal subgroup generated by all \(g^n\), \(g\in F_2\),
is characteristic, has exponent dividing \(n\), and supports the
actions on all these finite targets.
\end{proposition}

\begin{remark}[The actual continuous target]\label{rem:prof-profinite-universal}

Reduction of profinite units modulo \(3\) retracts the abstract
universal group onto the corresponding sign-based abstract group.
For free profinite products its target is instead the free
profinite product of three copies of \(C_2^2\). The infinite
discrete free product cannot be a continuous image of a compact
group. The proof below supplies the actual reduction maps and the
finite obstruction, not an identification of their entire kernels.
\end{remark}

\begin{proof}[Proof]\label{prop:prof-relation:proof}\label{prop:prof-six:proof}\label{prop:prof-exponent:proof}\label{rem:prof-profinite-universal:proof}
We first compare a word in the power factors with the
substitution it induces. Then we test the inversions on the two
generators and pass to finite exponents.

Put \(z=h_2=(xy)^{-1}\), and let
\(a,b\) invert respectively \(x,y\)
in the basis \((x,y)\), and let \(c,d\) invert respectively
\(x,z\) in the basis \((x,z)\). Their substitutions are
\[
a=(x^{-1},y),\quad b=(x,y^{-1}),\quad
c=(x^{-1},x^2y),\quad d=(x,x^{-1}y^{-1}x^{-1}).
\]
They are involutions, with \(ab=ba\) and \(cd=dc\).
Direct substitution gives
\[
k=cdab=\operatorname{conj}_{x},\qquad
t=ac=(x,x^{-2}y).
\]
These commute: both fix \(x\), and both compositions send
\(y\) to \(x^{-1}yx^{-1}\). Consequently the word
\[
w=ktk^{-1}t^{-1}=(cd)\,b\,c\,(ab)\,d\,a
\]
acts trivially. In the abstract free product of the three power
groups this is an alternating word of six nonidentity syllables
from two different factors, so it is nonidentity.

There is a direct finite witness that also works for the free
profinite product. Reduce each unit modulo \(3\), identify
\((\mathbb Z/3)^\times\) with \(C_2\), and send
\[
a\mapsto(12),\quad b\mapsto(34),\quad
c\mapsto(13),\quad d\mapsto(24)
\]
in \(S_4\), sending the unused third factor to the identity.
The images commute within their designated factors, so the universal
property gives the required homomorphism, continuous in the profinite
case. Substitution sends \(w\) to \((13)(24)\ne1\).
Thus both the abstract power-group maps and the free profinite
power-group map have a nontrivial kernel. The word belongs to the
power subgroup, so the corresponding semidirect-product maps also
have a nontrivial kernel. Surjectivity onto the abstract generated
groups is definitional; in the profinite case the compact image is
closed and contains the generating factors, hence equals the stated
closed elementary group.

The reduction of units gives a retraction of the corresponding
abstract free products. In the profinite category the target is
the free profinite product of the three finite Klein four groups.
The abstract free product is infinite by its alternating normal
forms; a compact group cannot have it as a continuous discrete
image, since such an image would be compact and finite. This proves
the exact topological assertion without assigning an abstract
universal object the topology of a different construction.

\noindent\phantomsection\label{prof:step-inversions}%
\emph{The two transpositions.}
The two remaining inversions, in the basis \((y,z)\), are
\[
(xy^2,y^{-1}),\qquad(y^{-1}x^{-1}y^{-1},y).
\]
Together with the four substitutions above this gives all six.
The map
\(\sigma\mapsto(\{\sigma(0),\sigma(1)\},\sigma(0))\)
is a bijection from \(S_3\) to the six retained-basis and entry
slots. Covariance carries these slots to the corresponding six
inversions. Their distinct generator images therefore prove that
this conjugation orbit is free and transitive.
Only \(a\) and \(b\) commute with \(a\). For the first
remaining inversion, the two compositions on \(x\) are
\(x^{-1}y^2\) and \(y^{-2}x^{-1}\); for the second they
are \(y^{-1}xy^{-1}\) and \(yxy\). For \(c\), the two
compositions on \(y\) are \(x^{-2}y\) and \(x^2y\);
for \(d\), they are \(xy^{-1}x\) and
\(x^{-1}y^{-1}x^{-1}\). In each comparison the exponent of one generator differs by
\(4\) up to sign. Thus abelianization modulo \(3\) distinguishes
the two orders of composition in all four cases. Equivalently, if the columns of \(M=(m_{ij})\)
are the two exponent vectors, the off-diagonal entries of
\(\operatorname{diag}(-1,1)M-M\operatorname{diag}(-1,1)\)
are \(-2m_{12}\) and \(2m_{21}\). In each of the last four rows
of the table exactly one of \(m_{12},m_{21}\) is \(\pm2\)
\citep[commuting criterion]{IVPower85}.
The three commuting pairs are indexed by the retained bases \(J\). Their stabilizers
consist of the identity and the transposition exchanging the two
members of \(J\).

The fourth row is \(q=s_{(02)}as_{(02)}^{-1}\).
One can see the failure on the tetrahedron of scan~90 itself
\citep[\S B.3, proof of the six involution formulas]{IVOpa85}.
Let \(\pi(x)=(234)\), \(\pi(y)=(123)\), with the rightmost
permutation acting first. The cyclic subgroups of order three generated
by these elements meet trivially, so their product has nine elements.
By Lagrange's theorem the image of \(\pi\) is all of \(A_4\).
The two substitutions give
\[
  \pi(aq(x))=(14)(23),\qquad \pi(qa(x))=(243).
\]
The two resulting triples remain distinct even up to target
automorphisms, since the first entries have different orders.

\noindent\emph{The exponent bound.}
For exponent dividing \(n\), every power operation depends only
on its unit residue modulo \(n\). All units are \(\pm1\)
exactly for \(n\in\{1,2,3,4,6\}\): the elementary formula
\(\varphi(n)=\prod_{p^a\parallel n}p^{a-1}(p-1)\) has value
at most \(2\) exactly in these cases. Hence these values give
the same elementary actions for every such target. At every other
\(n\), use the target \((\mathbb Z/n)^2\). Its discrete
action has determinant \(\pm1\), whereas an elementary profinite
diagonal can have a unit determinant outside those two values.
The images therefore differ. For \(n=6\) in particular,
reduction to \((\mathbb Z/6)^\times\) followed by the identification
of its two residues with \(1,-1\) splits the inclusion of signs.
It is the same sign map as reduction modulo \(3\)
\citep[scans~88--89]{GrothCote85}.
Finally the closed normal subgroup
generated by \(g^n\), for \(g\in F_2\), is characteristic
in \(F\): continuity of the power map and density of \(F_2\)
make its quotient satisfy the identity on every element. Every
finite exponent-dividing-\(n\) target factors through it by its
universal property, and all automorphisms descend.
\end{proof}

\section{A finite obstruction of order two hundred and fifty-six}
\label{sec:prof-witness}

The question on sheet~87 of cote~85 is whether all profinite
automorphisms come from elementary operations
\citep[scan~88]{GrothCote85}. A finite group can detect a negative
answer if the elementary operations leave two generating pairs apart.
Lifting will put those same pairs together.

We follow \citet[\S B.3, finite obstruction]{IVOpa85},
\citet[Lemmas~4.1--4.3, pp.~7--9]{Operations2026} and
\citet[\S4, pp.~6--8]{IVOpsFour}. The formalization with Claude Code checks the order, generation and elementary separation
\citep[\texttt{Witness}, \texttt{card\_H},
\texttt{closure\_XH\_YH} and \texttt{not\_eqvGen\_XH\_YH}]{HuaLean109}.
Its reduction to two representatives will also give the exact
orbit sizes on page~\pageref{prof:step-reduction}.

\begin{lemma}[The matrix group and its commutators]\label{lem:prof-H}

The displayed set \(H\) is a group of order \(256\) and
exponent \(8\). The normal elementary abelian subgroup
\[
D=\{1+fE_{24}+dE_{14}+gE_{25}+eE_{15}\}
\]
has order \(16\) and quotient \(H/D\cong C_4^2\).
Every generating-pair commutator has form
\(K(d,g,e)=1+E_{24}+dE_{14}+gE_{25}+eE_{15}\).
Its conjugacy class is determined exactly by
\(\iota=e+dg\). All fourth powers in \(H\) are central.
\end{lemma}

\begin{lemma}[The two explicit generators]\label{lem:prof-seeds}

Both pairs \((X,Y_t)\), \(t=0,1\), generate \(H\),
and their commutator invariants are \(t\).
\end{lemma}

\begin{lemma}[The elementary invariant]\label{lem:prof-invariant}

The value \(\iota([A,B])\) of a generating pair of \(H\)
is preserved by every signed permutation and unit-power operation
in all three bases, by their closed generated group, and by
simultaneous target conjugation.
\end{lemma}

\begin{proof}[Proof]\label{lem:prof-H:proof}\label{lem:prof-seeds:proof}\label{lem:prof-invariant:proof}
Use the eight matrix coordinates of the statement. Multiplication
is addition in \(a,b\), with the other coordinates given by
\[
\begin{aligned}
c''&=c+c'+aa',&h''&=h+h'+bb',&f''&=f+f'+ab',\\
d''&=d+d'+af'+cb',&g''&=g+g'+ah'+fb',\\
e''&=e+e'+ag'+ch'+db'.
\end{aligned}
\]
All quantities are in \(\mathbb F_2\). These formulas show
closure; inverses exist inside the set by successive coordinate
solution, or by the finite geometric series for a strictly upper
triangular matrix. Thus \(|H|=2^8=256\).

The subgroup \(D\) in the statement has the four additive
coordinates \((f,d,g,e)\), so it is elementary abelian. The
map to the two coordinates \((a,c)\) and \((b,h)\), with
the respective carry laws \(c+c'+aa'\) and \(h+h'+bb'\),
has kernel \(D\) and identifies its image with \(C_4^2\).
This proves normality and the quotient assertion.

In characteristic \(2\), \((1+M)^4=1+M^4\), and the sole
possible entry of \(M^4\) is \(ab\) in position \((1,5)\).
It is central. All eighth powers are the identity; an element
with \(a=b=1\) has nontrivial fourth power. Thus the exponent
is exactly \(8\), and every fourth power is central.

We use \([A,B]=A^{-1}B^{-1}AB\). A commutator lies in \(D\),
and its \(f\)-coordinate is
\(a(A)b(B)+a(B)b(A)\). For a generating pair the two vectors
\((a(A),b(A))\), \((a(B),b(B))\) form a basis modulo
\(2\), so this coordinate is \(1\). Write its commutator
as \(K(d,g,e)\).

For \(Z\in D\), write only its additive coordinates \((f,d,g,e)\).
If \(M\in H\) has first coordinates \((a,b)\), comparison of
\(MZ=Z'M\) in the three positions \(14,25,15\) gives
\[
  Z'=MZM^{-1}
   =(f,\ d+af,\ g+bf,\ e+ag+bd+abf).
\]
For \(f=1\) the last coordinate plus the product of the middle
two is unchanged, since
\[
(e+ag+bd+ab)+(d+a)(g+b)=e+dg.
\]
Every \((a,b)\) is available in \(H\). It follows that
the two values of \(e+dg\) give precisely the two conjugacy
classes of these \(K\)'s: any desired new \(d,g\) determines
\(a,b\), and the invariant then fixes \(e\).

For the seed pair, direct multiplication gives
\[
[X,Y_t]=1+E_{24}+E_{14}+tE_{15},
\qquad\iota([X,Y_t])=t.
\]
The papers use \(ABA^{-1}B^{-1}=(AB)[A,B](AB)^{-1}\).
Their seed therefore has \(E_{25}\) in place of \(E_{14}\)
and the same value of \(\iota\).

Modulo \(D\) the images of \(X,Y_t\) are the standard generators
of \(C_4^2\), in coordinates \(a+2c,b+2h\).
Here and below identify \(Z\in D\) with \(Z-1\) when adding
matrix units. Given \(K=K(d,g,e)\) in the generated subgroup,
choose \(P,Q\) there with first coordinates \((1,0),(0,1)\).
The two conjugate differences are
\[
 U=PKP^{-1}+K=E_{14}+gE_{15},\qquad
 V=QKQ^{-1}+K=E_{25}+dE_{15}.
\]
The case \(f=0\) of the conjugation formula gives
\(QUQ^{-1}=E_{14}+(g+1)E_{15}\). Thus
\(QUQ^{-1}+U=E_{15}\). The four vectors \(K,U,V,E_{15}\)
span \(D\). Taking the seed commutator for \(K\) proves generation.

This argument also proves that an arbitrary pair generates \(H\)
exactly when its two \((a,b)\)-vectors form a basis. Indeed
that condition makes its image generate \(C_4^2\): if a subgroup
surjects modulo \(2\), the quotient satisfies \(Q=2Q\) and
then \(Q=4Q=0\). Its conjugating elements can realize both
coordinate directions and hence generate \(D\) by the same
commutator argument. Thus there are
\(6\cdot64^2=24576\) generating pairs.

Higman's observation, as stated by
\citet[\S7, before Example~7.2]{Jones2013}, allows target
automorphisms as well. Here we retain the finer distinction of
simultaneous conjugacy. The conjugacy class of a commutator, up to
inversion, is preserved
by all discrete Nielsen generators. For example,
\[
[A,AB]=[A,B],\qquad [B,A]=[A,B]^{-1},\qquad
[A^{-1},B]=A[A,B]^{-1}A^{-1}.
\]
Consequently \(\iota\) is invariant under every discrete
automorphism; the commutators here have order \(2\). Any odd
unit residue modulo \(8\) is \(\varepsilon+4q\) with
\(\varepsilon\in\{1,-1\}\). The power \(A^u\) therefore
differs from \(A^\varepsilon\) by a central fourth power.
Such factors do not alter a commutator. This proves invariance
under independent unit powers in \((x,y)\); conjugating by the
discrete basis-change automorphism proves it in each of the other
two bases as well. Signed permutations are already discrete.
Every epimorphism to \(H\) factors through the quotient by the
intersection of all open normal subgroups of index \(256\) in \(F\).
This intersection is characteristic and open. Hence the action on
these pairs is continuous and the invariant passes to \(E\). Simultaneous conjugation also
preserves it by the explicit class calculation. The seed values
differ, proving the elementary separation. The lifting theorem
places both epimorphisms in one \(\operatorname{Aut}(F)\)-orbit.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:prof-index}]\label{thm:prof-index:proof}
Proposition~\ref{prop:prof-discrete} gives inner containment.
The proof of Corollary~\ref{cor:prof-metabelian} gives all three
continuum indices, the strict inclusions and the full abelianized
image. Lemmas~\ref{lem:prof-H}--\ref{lem:prof-invariant} prove the
two separated generating pairs and their invariance under target
conjugation. Lemma~\ref{lem:prof-lifting} puts the same two
epimorphisms in a single full automorphism orbit. For their
finite characteristic quotient, see also
\citep[\texttt{Lifting}, \texttt{exists\_mulEquiv\_piXY}]{HuaLean109}.
There the common kernel is the intersection over epimorphisms to
\(H\). The profinite conclusion here uses the compactness argument
on page~\pageref{lem:prof-lifting:proof}.
\end{proof}

\section{The tetrahedral operation groups}
\subsection{Generating pairs and the common quotient}
\label{sec:prof-tetrahedral}

\hispassage{profinite-tetrahedral}
Grothendieck asks for the faithful groups of operations on three
sets of sizes \(96,8,4\) \citep[sheet~89, scan~90]{GrothCote85}.
He singles out inversion of the first generator. See the readings
of the drawings and the numerical question in
\citet[K85-07, scans~90--94]{IVSigns85} and
\citet[item~140]{IVDossier85}. To see what inversion does, take
\(A=(123)\), \(B=(124)\) and compose from right to left. Then
\[
 AB=(13)(24),\qquad A^{-1}B=(243).
\]
Inverting \(A\) and restoring product one changes the orders
from \((3,3,2)\) to \((3,3,3)\)
\citep[companion section on Schwarz systems]{IVTetra85}.

The map from a generating pair to its two multipliers gives the
eight inner classes; passing to the line of that vector gives the
four target-automorphism classes. The theorem determines the actual
permutation image on each of these three sets.

Jones records the four classes, attributing their count to Hall, and
constructs the common quotient by intersecting epimorphism kernels
\citep[first Example~3.3, p.~4; \S5, pp.~6--7]{Jones2013}.
McCullough proves tetrahedral Nielsen transitivity
\citep[Lemma~2.1 and proof, p.~4]{McCullough2005}.
For the generating permutations and three orders see
\citet[\S B.3, tetrahedral systems]{IVOpa85} and
\citet[Proposition~5.1, pp.~8--9]{IVOpsTwo}. For the module,
the splitting and the comparison with the full image we follow
\citet[\S5, pp.~9--13]{Operations2026} and
\citet[\S5, pp.~8--12]{IVOpsFour}.

The group \(A_4\) is the group of even permutations of four
letters. Its affine model is \((\mathbb F_4,+)\rtimes C_3\): choose
\(\zeta\in\mathbb F_4\) with \(\zeta^2+\zeta+1=0\), identify
\(C_3\) with \(\mathbb F_3\), and let \(r\) act by multiplication
by \(\zeta^r\). Thus
\((a,r)(b,s)=(a+\zeta^r b,r+s)\). The exact permutation map is
\((a,r)\mapsto[z\mapsto a+\zeta^r z]\). Inner classes of generating
pairs mean simultaneous conjugacy classes under \(A_4\); target
automorphism classes use simultaneous action by \(\operatorname{Aut}(A_4)\).

\begin{lemma}[The tetrahedral classes]\label{lem:prof-A4counts}

Write \(A_4=(\mathbb F_4,+)\rtimes C_3\). A pair
\(((a,r),(b,s))\) generates exactly when \((r,s)\ne0\)
and the two entries do not commute. Each nonzero quotient vector
has \(12\) generating lifts, forming one free inner orbit.
The eight inner classes are the nonzero vectors of
\(\mathbb F_3^2\), and the four target-automorphism classes
are their projective lines.
\end{lemma}

Put \(W=\mathbb F_3^2\) and
\(I=\ker(\mathbb F_2[W]\xrightarrow{\mathrm{augmentation}}\mathbb F_2)\).
The basis of the group algebra is \(\{[w]:w\in W\}\), and
\(v\in W\) acts by \([w]\mapsto[v+w]\). The general linear group
acts by \([w]\mapsto[g(w)]\); together these give the affine action.
Let \(K=\bigcap_{\pi\in\operatorname{Epi}(F,A_4)}\ker\pi\) and
\(Q=F/K\). The image \(L\) of \(\operatorname{Aut}(F_2)\) on this
characteristic quotient uses extension to \(F\) and then the induced
automorphism of \(Q\). The group \(M=\operatorname{Aut}_W(I)\)
consists of invertible \(\mathbb F_2\)-linear maps commuting with the
displayed \(W\)-action.

\begin{lemma}[The common tetrahedral quotient]\label{lem:prof-universal}

Let \(Q\) be the quotient of \(F\) by the intersection of
all epimorphism kernels onto \(A_4\). Then
\[
Q=I\rtimes W,\quad Q'=I,\quad |Q|=2304,\quad Z(Q)=1.
\]
The isomorphism \(Q'\cong I\) respects the
\(\mathbb F_2[W]\)-module structures.
\end{lemma}

\begin{proof}[Proof]\label{lem:prof-A4counts:proof}\label{lem:prof-universal:proof}
Realize \(A_4\) as \((\mathbb F_4,+)\rtimes C_3\), where
a generator of \(C_3\) multiplies by \(\zeta\in\mathbb F_4^\times\).
An ordered pair \(((a,r),(b,s))\) has quotient vector
\((r,s)\in\mathbb F_3^2\). If this vector is zero, the
pair lies in the abelian normal four-group. For a nonzero vector,
the two elements commute precisely when
\[
(1-\zeta^s)a+(\zeta^r-1)b=0.
\]
This is one nonzero \(\mathbb F_4\)-linear equation, with
four solutions in the sixteen possible lifts. Every remaining
lift generates: its nontrivial commutator, conjugated by the
surjective \(C_3\)-image, generates the irreducible normal
four-group. There are therefore twelve generating lifts of each
nonzero quotient vector, and \(96\) in total. Simultaneous
conjugation is free on generating pairs because \(A_4\) has
trivial center. Each such set of twelve lifts is one inner orbit.

The four-group is characteristic. Its automorphisms form
\(\operatorname{GL}_2(\mathbb F_2)\) of order \(6\);
their conjugation on the order-three action determines the induced
sign on \(C_3\). The image of a complement generator has four
possible normal translations. Hence \(|\operatorname{Aut}(A_4)|\le24\),
and conjugation by \(S_4\) realizes all \(24\). Indeed, a
permutation commuting with every translation of \(\mathbb F_4\)
is itself translation by its value at zero. If it also commutes
with multiplication by \(\zeta\), this value is zero. Frobenius
\(z\mapsto z^2\) interchanges \(\zeta\) and \(\zeta^2\), fixes
\(0,1\), and negates both exponents. Thus a full automorphism
class corresponds to a projective line.

\noindent\phantomsection\label{prof:step-types}%
In a generating triple no entry can be the identity, since the
others would then be mutual inverses. A nonidentity translation has
order two. Every element with nonzero multiplier exponent has order
three, by \(1+\zeta+\zeta^2=0\). The three exponents are
\(r,s,-r-s\) in that order. Thus the four lines give
\[
\begin{array}{c|c|c}
 \text{condition} & \text{representative }(r,s) & \text{ordered type}\\ \hline
 r+s=0 & (1,-1) & (3,3,2)\\
 s=0   & (1,0)  & (3,2,3)\\
 r=0   & (0,1)  & (2,3,3)\\
 r=s   & (1,1)  & (3,3,3)
\end{array}
\]
Each line gives two nonzero vectors with twelve lifts apiece.
This accounts for the \(72+24\) of the sheet
\citep[Lemma~5.1]{IVOpsFour}. It does not require assigning
unwritten labels to the tetrahedra on the later leaves.

\noindent\phantomsection\label{prof:step-common-quotient}%
Let \(Q\) be the quotient of \(F\) by the intersection of
the kernels of all epimorphisms onto \(A_4\). Two such
epimorphisms have the same kernel exactly when they differ by an
automorphism of \(A_4\). Choosing one representative of each
of the four classes embeds \(Q\) as the subgroup generated by
the two simultaneous generator images in \(A_4^4\). Set
\(W=\mathbb F_3^2\). The quotient of this subgroup in
\(C_3^4\) is the copy of \(W\) whose four coordinates are
representatives of its four nonzero character lines. Its action
on the ambient \(\mathbb F_4^4\) has four pairwise distinct
irreducible \(\mathbb F_2\)-constituents.

More explicitly, evaluation at the trivial character and one member
of each nontrivial Frobenius pair gives
\[
\mathbb F_2[W]\cong\mathbb F_2\times\mathbb F_4^4.
\]
To check injectivity, pass to \(\mathbb F_4\): all nine
character evaluations then vanish, and the finite Fourier inversion
formula, with \(9=1\) in that field, makes every coefficient
zero. The dimensions on both sides are \(9\), proving the
isomorphism. Its augmentation kernel \(I\) is therefore
\(\mathbb F_4^4\) as a \(\mathbb F_2[W]\)-module.

The simultaneous generator commutator is nonzero in all four
constituents, since each chosen pair generates \(A_4\).
Its \(\mathbb F_2[W]\)-span contains all four constituents.
Indeed, for each character \(\chi\) the sum
\(\sum_{w\in\ker\chi}[w]\) acts as \(3=1\) on its coordinate,
and as \(1+\zeta+\zeta^2=0\) on each other coordinate.
These projections isolate the four nonzero components, and
each generates its own irreducible summand
\citep[Lemma~5.2]{IVOpsFour}. The derived
subgroup of \(Q\) is therefore the whole \(I\). Since
\(Q\) contains \(I\) and projects to \(W\), its embedding
in \(\mathbb F_4^4\rtimes C_3^4\) gives precisely
\[
Q=I\rtimes W,\qquad |Q|=2^8\cdot9=2304.
\]
Indeed subtracting the normal coordinate from any lift gives the
pure quotient element, so no splitting theorem is required. There
are no invariant vectors in \(I\), and the characters separate
the elements of \(W\), so \(Z(Q)=1\).
\end{proof}

\subsection{The full automorphism group of the universal quotient}
\label{sec:prof-full-quotient}

\begin{corollary}[The full finite image]\label{cor:prof-fulltetra}

For \(M=\operatorname{Aut}_W(I)\cong\mathbb F_3^4\),
\[
\operatorname{Aut}(Q)=I\rtimes
\bigl(M\rtimes\operatorname{GL}_2(\mathbb F_3)\bigr).
\]
Every such automorphism lifts to \(F\), and its action on the
\(96\) epimorphisms is faithful. The full image therefore has
order \(995328\); its elementary subgroup has index \(9\).
\end{corollary}

\begin{proof}[Proof]\label{cor:prof-fulltetra:proof}
The derived group \(I\) is characteristic. Its \(W\)-linear
automorphism group is
\[
M=\operatorname{Aut}_W(I)\cong(\mathbb F_4^\times)^4
\cong\mathbb F_3^4
\]
as an additive group. The natural permutation action on the basis
of \(\mathbb F_2[W]\) gives a canonical lift of
\(\operatorname{GL}(W)\) to \(\operatorname{Aut}(Q)\).

Every complement to \(I\) in \(Q\) is conjugate by an
element of \(I\) to the displayed \(W\). One direct proof
uses a cocycle \(f:W\to I\) for its graph. Put
\(v=\sum_{t\in W}f(t)\). The cocycle equation gives, for
\(s\in W\),
\[
v=\sum_t f(s+t)=9f(s)+s v=f(s)+s v,
\]
and hence \(f(s)=v-sv\), exactly the conjugation by \(v\).
This conjugating element is unique since \(I^W=0\).

An arbitrary automorphism of \(Q\) first sends the chosen
complement to such a graph. After that unique inner adjustment,
compose with the inverse of the canonical lift of the action on \(W\). The remaining map
fixes \(W\) and is \(W\)-linear on \(I\), so belongs
to \(M\). This proves the explicit decomposition
\[
\operatorname{Aut}(Q)=I\rtimes
\bigl(M\rtimes\operatorname{GL}_2(\mathbb F_3)\bigr),
\qquad |\operatorname{Aut}(Q)|=2^8\cdot3^4\cdot48=995328.
\]
In this description \(\operatorname{Inn}(Q)=I\rtimes W\),
where \(W\hookrightarrow M\) acts through its four characters.

The defining kernel of \(Q\) is characteristic in \(F\),
since precomposition permutes all epimorphisms onto \(A_4\).
Every automorphism of \(Q\) lifts to \(F\) by the lifting
theorem. The action on the ninety-six epimorphisms is faithful
after passing to \(Q\): an automorphism acting trivially on
all of them is trivial in the product embedding. Therefore the
full profinite image has exactly the order just computed.
\end{proof}

\subsection{The elementary tetrahedral image and its splitting}
\label{sec:prof-elementary-quotient}

The reduction homomorphism reduces every matrix
entry modulo \(3\). An elementary transvection is the matrix
\(U=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\)
or its conjugate in \(\operatorname{GL}_2(\mathbb Z)\).

Mason states the special-linear identity
\(\Delta(3)=\Gamma(3)\), with its attribution to Wohlfahrt
\citep[\S3, pp.~5--6]{Mason2010}. For
\(J=\operatorname{diag}(-1,1)\), one has
\(JU^3J^{-1}=U^{-3}\), and a matrix congruent to the identity
modulo \(3\) has determinant \(1\). These maps transport the
identity to the general-linear statement below. Its finite quotient
proof is included in the subsequent argument.

\begin{lemma}[The level-three kernel]\label{lem:prof-level3}

The kernel of \(\operatorname{GL}_2(\mathbb Z)\to
\operatorname{GL}_2(\mathbb F_3)\) is the normal closure of
the cube of an elementary transvection.
\end{lemma}

\begin{lemma}[The inner kernel]\label{lem:prof-innerkernel}

Let \(L\) be the image of \(\operatorname{Aut}(F_2)\)
on \(Q\). Its action on \(W\) gives the exact sequence
\[
1\longrightarrow\operatorname{Inn}(Q)\longrightarrow L
\longrightarrow\operatorname{GL}_2(\mathbb F_3)
\longrightarrow1,
\qquad |L|=110592.
\]
\end{lemma}

\begin{lemma}[The explicit affine splitting]\label{lem:prof-splitting}

A conjugation inside \(\operatorname{Aut}(Q)\) identifies
\(L\) with \(I\rtimes\operatorname{AGL}_2(\mathbb F_3)\).
The action on \(I\) is induced by translation and linear
permutation of the basis indexed by \(W\).
\end{lemma}

The level-three coset bound and transvection-cube conjugation
identify the kernel. The final splitting uses Sah's central-element
identity as proved by Baker--Ribet
\citep[Appendix~A, Lemma~A.2, pp.~29--30]{BakerRibet2003}.
The action of \(-I\) on \(M/W\) and its explicit conjugation
are proved below.

\begin{proof}[Proof]\label{lem:prof-level3:proof}\label{lem:prof-innerkernel:proof}\label{lem:prof-splitting:proof}
Let \(L\) be the image of \(\operatorname{Aut}(F_2)\) in
\(\operatorname{Aut}(Q)\). Its action on \(W\) is the
full \(\operatorname{GL}_2(\mathbb F_3)\). Its kernel is
\(\operatorname{Inn}(Q)\), as we now verify.

First, the kernel of
\(\operatorname{GL}_2(\mathbb Z)\to\operatorname{GL}_2(\mathbb F_3)\)
is normally generated by the cube of an elementary transvection.
For the upper bound, the Euclidean algorithm on the first column
and then a row addition show that \(\operatorname{SL}_2(\mathbb Z)\)
is generated by
\(S=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\)
and \(U=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\).
Here \(S^2\) is central of order \(2\) and
\((SU)^3=S^2\). Imposing \(U^3=1\) and then quotienting
by \(S^2\) gives a quotient of
\(\langle a,b\mid a^2=b^3=(ab)^3=1\rangle\), via \(a\mapsto S\),
\(b\mapsto U\) in the quotient. To bound the order, the four
possible left cosets
\(\langle b\rangle,a\langle b\rangle,
ba\langle b\rangle,b^2a\langle b\rangle\)
form a set stable under left multiplication by \(a,b\), using
\(aba=b^{-1}ab^{-1}\) and its inverse. The presented group
has at most twelve elements. Thus the special-linear quotient has
order at most \(24\). Reduction to
\(\operatorname{SL}_2(\mathbb F_3)\), of order \(24\),
attains this bound. Adjoining determinant \(-1\) doubles both
orders to \(48\); the normal closure remains invariant because
that involution conjugates \(U\) to \(U^{-1}\). This proves
the general-linear kernel assertion.

By Nielsen's \(\operatorname{IA}_2=\operatorname{Inn}(F_2)\)
\citep[introduction, p.~2]{Satoh2012}, the kernel of the discrete action on \(W\) is generated by
inner automorphisms and conjugates of the cube of
\(\tau=(x,xy)\). We check the latter cube in \(Q\).
Put \(w=x^3\in I\). It is fixed by the quotient action
of \(x\). In each nontrivial character constituent where
\(w\) can be nonzero, the character of \(x\) is therefore
\(1\); the character of \(y\) is then nontrivial, because
their two images form a basis of \(W\). If \(t_y\) denotes
conjugation by \(y\) on \(I\), this proves
\[
(t_y+t_y^2)w=w.
\]
Set \(k=t_yw=yx^3y^{-1}\). It is fixed by \(x\), and
\((1-t_y)k=w\). Consequently conjugation by \(k\) fixes
\(x\) and sends \(y\) to \(x^3y\). This is precisely
\(\tau^3\). Every kernel generator therefore maps to an
inner automorphism. The paper uses the other Nielsen move
\((xy,y)\) and the word \(x^{-1}y^3x\)
\citep[Lemma~5.4]{IVOpsFour}. For this convention the check
on a generating pair \(A=(a,r), B=(b,s)\) is short.
If \(s\ne0\), then \(B^3=1\). Otherwise \(r\ne0\), and its
conjugating translation \(\zeta^{-r}b\) fixes \(B\) and changes
the translation part of \(A\) by
\((1+\zeta^r)\zeta^{-r}b=\zeta^r b\), giving \(AB^3\).
The same word thus works in all four projections.

Conversely the inner automorphisms of \(Q\)
come from words in \(x,y\). We have proved
\[
1\longrightarrow\operatorname{Inn}(Q)\longrightarrow L
\longrightarrow\operatorname{GL}_2(\mathbb F_3)
\longrightarrow1,
\qquad |L|=2304\cdot48=110592.
\]

We next identify the action in this extension. In the full automorphism decomposition,
\(L\) contains \(I\rtimes W\), and its image in
\((M/W)\rtimes\operatorname{GL}_2(\mathbb F_3)\) projects
bijectively to the second factor. It is consequently the graph of
a cocycle \(c:\operatorname{GL}_2(\mathbb F_3)\to M/W\).
The central element \(z=-I\) acts as \(-1\) on \(M\):
on each \(\mathbb F_4\) constituent it induces Frobenius,
which inverts its order-three unit group. It therefore acts as
\(-1\) on \(M/W\). The two cocycle expressions for
\(c(gz)=c(zg)\) give
\[
2c(g)=c(z)-g c(z).
\]
Multiplication by \(2\) is invertible on this
\(\mathbb F_3\)-space. Thus
\(c(g)=(1-g)q\), with \(q=c(z)/2\). Conjugating by a
lift of \(-q\) in \(M\) sends the graph to the zero graph,
since \(-q+c(g)+gq=0\). It fixes
the normal subgroup \(I\) setwise and commutes with \(W\).
The conjugated subgroup has the same order as the full inverse
image of \(W\rtimes\operatorname{GL}_2(\mathbb F_3)\),
so equals it. Hence there is an actual conjugation isomorphism
\[
L\cong I\rtimes
\bigl(W\rtimes\operatorname{GL}_2(\mathbb F_3)\bigr)
= I\rtimes\operatorname{AGL}_2(\mathbb F_3).
\]
The action on \(I\) is exactly translation and linear
permutation of the basis indexed by \(W\), by the group-algebra
construction. This establishes the required module action.

Finally \(A_4\) has exponent \(6\), whose unit residues
are precisely \(\pm1\). Thus the profinite elementary image
coincides with the discrete image \(L\). The three generators
in the statement are the images of \(a,s,c\), which generated
\(\operatorname{Aut}(F_2)\) at the start. On the eight inner
classes the image is the natural \(\operatorname{GL}_2(\mathbb F_3)\)
action. On its four lines the kernel consists of scalar matrices:
an element fixing both coordinate lines and the line of their sum
is scalar. The resulting faithful group has order \(48/2=24\)
inside \(S_4\), so it is all of \(S_4\). The full-image
index is \(995328/110592=9\). All clauses of the tetrahedral
statement now follow.
\end{proof}

\subsection{A second proof by the commutator orbit}
The elementary subgroup can also be found directly inside the full
automorphism group. This argument supplies a separate map to the
same affine action and does not use the level-three normal closure.

\begin{proof}[A second proof of the affine image]\label{thm:prof-A4:second-proof}
Choose the four character representatives
\[
\ell_1=(1,0),\quad\ell_2=(0,1),\quad
\ell_3=(1,1),\quad\ell_4=(1,-1)
\]
of \(W=\mathbb F_3^2\), and choose
\(\zeta\in\mathbb F_4\) with \(\zeta^2+\zeta+1=0\).
In \(\mathbb F_4^4\rtimes W\), where \(w\) acts on the
\(i\)-th coordinate by \(\zeta^{\ell_i(w)}\), take
\[
\xi=((0,1,0,0),(1,0)),\qquad
\eta=((1,0,1,1),(0,1)).
\]
The four coordinate maps give one generating pair from each
target-automorphism class. Hence they identify the common quotient
with this group, by the same kernel intersection as before. Direct
multiplication, with \(C_+(a,b)=aba^{-1}b^{-1}\), gives
\[
c=C_+(\xi,\eta)=((\zeta^2,\zeta^2,\zeta^2,\zeta^2),0).
\]
The Fourier map
\[
\Theta\left(\sum_{w\in W}a_w[w]\right)
=\left(\sum_{w\in W}a_w\zeta^{\ell_i(w)}\right)_{i=1}^4
\]
is a \(W\)-module isomorphism from \(I\) to
\(\mathbb F_4^4\): vanishing at these four characters gives
vanishing at their Frobenius conjugates, augmentation supplies the
trivial character, and Fourier inversion gives injectivity. Both
spaces have dimension \(8\) over \(\mathbb F_2\).
For
\(e=[0]+\sum_{w\in W}[w]\in I\), all four Fourier coordinates
are \(1\). Therefore the explicit module map
\(u\mapsto\Theta^{-1}(\zeta u)\) sends \(c\) to \(e\).

Write \(M=(\mathbb F_4^\times)^4\) in the full automorphism
decomposition. Its action on \(e\) is free, since each Fourier
coordinate of \(e\) is nonzero. The stabilizer in \(M\) of
\(We\) is exactly the embedded \(W\): an element preserving
that orbit sends \(e\) to \(we\) for a unique \(w\), and
then its componentwise scalars equal those of \(w\). The canonical
\(\operatorname{GL}(W)\) fixes \(e\) and permutes \(We\).
The additive inner subgroup \(I\) fixes every element of \(I\).
Thus the full stabilizer of \(We\) is precisely
\[
I\rtimes\bigl(W\rtimes\operatorname{GL}(W)\bigr).
\]
Every Nielsen generator preserves the commutator up to conjugacy
and inversion. Its image in \(I\) has order \(2\), so the
discrete elementary image preserves \(We\). It contains
\(\operatorname{Inn}(Q)=I\rtimes W\) and maps onto
\(\operatorname{GL}(W)\). For any element of the displayed
stabilizer, choose an elementary element with the same linear
component; their quotient belongs to \(I\rtimes W\) and is
elementary. This proves equality with the stabilizer. The map
\(u\mapsto\Theta^{-1}(\zeta u)\), extended identically on
\(W\), gives the stated conjugation to the augmentation-module
affine action. The two quotient maps to vectors and projective
lines are unchanged.
\end{proof}

\noindent\phantomsection\label{prof:step-extra}%
\emph{Where the other eight cosets occur.}
Follow the calculation in
\citet[commutator orbit and diagonal representatives]{IVTetra85}.
In the four field factors write diagonal scalars as powers of
\(\zeta\). The translations by \(W\) have exponent vectors
\((r,s,r+s,r-s)\). Subtracting such a vector clears the first
two entries uniquely. Hence the nine vectors
\((0,0,a,b)\), \(a,b\in\mathbb F_3\), give representatives
for the nine left cosets of the elementary image. Indeed the
diagonal subgroup meets the stabilizer of the commutator orbit in
exactly \(W\). This intersection is unaffected by the common
rescaling by \(\zeta\). No normality of that stabilizer is needed.

For example, multiply the third coordinate by \(\zeta\). This
commutes with \(W\), so extends to an automorphism of \(Q\)
fixing \(W\) pointwise. It fixes \(\xi\) and takes \(\eta\) to
\(((1,0,\zeta,1),(0,1))\). It changes only the third entry of the
commutator, from \(\zeta^2\) to \(1\). A conjugation fixing the first
two entries would force \(r=s=0\), so cannot do this. Yet every
multiplier vector, and hence every inner class, is fixed. The
distinction is visible only by following the actual pairs together.

\begin{proof}[Completion of Theorem~\ref{thm:prof-A4}]\label{thm:prof-A4:proof}
Lemma~\ref{lem:prof-A4counts} gives the counts and the four ordered
triple types. Lemmas~\ref{lem:prof-universal},
\ref{lem:prof-innerkernel} and~\ref{lem:prof-splitting} identify
the faithful elementary action, its order and its three generators.
The vector and line quotient maps give the two coarser actions.
Corollary~\ref{cor:prof-fulltetra} gives the full image of order
\(995328\), and division by \(110592\) gives the index \(9\).
Exponent~\(6\) makes the discrete and profinite elementary images
equal. The commutator argument on page~\pageref{thm:prof-A4:second-proof}
gives the same affine image by a second coordinate construction.
\end{proof}

\subsection{Which conjugacy classes determine a triple?}
\label{prof:exceptional}

Given the conjugacy class of each of \(a,b,c\), can we recover
the generating triple \(abc=1\) up to simultaneous conjugation?
Grothendieck asks this just below his table
\citep[scan~43, sheet~42]{GrothCote85}. Even a positive answer
leaves a second question. If the group acts on a projective line,
can a change of coordinates identify two different answers?

Work over \(\mathbb C\), with a fixed exceptional subgroup
\(H\subset\operatorname{PGL}_2\). The three equivalences on ordered
triples use \(H\), its normalizer in the projective group, and
\(\operatorname{Aut}(H)\), respectively. Indeed a projectivity
carrying one generating triple to another normalizes the group
they generate. For instance, the two inner classes of a single
tetrahedral type on page~\pageref{prof:step-types} become one
under projective conjugacy. The icosahedral case behaves differently.

\begin{center}
\begin{tabular}{lrrrr}
\toprule
\(H\)&Systems&Inner classes&Projective classes&Abstract classes\\
\midrule
\(A_4\)&96&8&4&4\\
\(S_4\)&216&9&9&9\\
\(A_5\)&2280&38&38&19\\
\bottomrule
\end{tabular}
\end{center}

Here every inner class is distinguished by its ordered list
of component classes. We give the arguments below. For the
abstract column see Hall's counts as reported by
\citet[first Example~3.3 and Example~4.3]{Jones2013}.
The projective column uses Grothendieck's convention
\citep[scans~45--47]{GrothCote85}. We follow the two finite
calculations in \citet[items~66, 78, 80--81]{IVDossier85} and
\citet[exceptional triples and the count on sheet~42]{IVClasses85}.

\paragraph{The normalizer.}\phantomsection\label{prof:normalizer-classes}%
The centralizers of all three groups are trivial
\citep[\S4, table of centralizers]{BeauvillePGL2010}.
For example a projectivity commuting with a rotation of order
three fixes its two eigenlines individually. Two such rotations
with distinct axes then force it to fix at least three points.
The normalizer therefore embeds in the finite automorphism group.
By the finite subgroup classification
\citep[\S\S1, 4]{BeauvillePGL2010}, the normalizers of
\(S_4\) and \(A_5\) are the groups themselves. Neither embeds in
a cyclic or dihedral group, and \(24\) does not divide \(60\).
For \(A_4\), the octahedral group realizes all \(24\)
automorphisms, as one sees by taking its normal tetrahedral
subgroup and using conjugacy of tetrahedral embeddings.

One can also recover the normalizing projectivities from
the four order-three subgroups, as on
p.~\pageref{og:quartic-pairs}. There we allow the conic to vary.
Here all the transformations act on one fixed complex line.

For clarity, \(\operatorname{Aut}(S_4)=S_4\) and
\(\operatorname{Aut}(A_5)=S_5\) here via conjugation.
Use the four Sylow three-subgroups of \(S_4\) and the five
Sylow two-subgroups of \(A_5\). They correspond to the four
and five letters, respectively. In \(A_5\) the double
transpositions fixing a given letter form, with the identity,
a four-group. The five such subgroups account for all Sylow
two-subgroups, since they are conjugate. In either case the
original action on the letters is faithful. An automorphism
fixing all these subgroups carries each element to one inducing
the very same permutation of them, so is the identity.
Conjugation by the full symmetric group attains the bound.
Since a generating pair has trivial pointwise stabilizer in
the automorphism group, the two changes of marking in the
table now follow.

\paragraph{The rotations of a flag.}\phantomsection\label{prof:flag-classes}%
In the flag calculation of \citet[scans~48--50]{GrothCote85}
let \(r_0,r_1,r_2\) be the reflections changing the vertex,
edge and face of a base flag of a regular orientable polyhedron.
Then
\[
  x=r_0r_1,\qquad y=r_1r_2,\qquad z=r_2r_0
\]
rotate about the face, vertex and edge, and their product is
one. They generate the rotations since every even word is a
product of pairs. For another flag carried from this one by
\(g\), its three rotations are the conjugates by \(g\).
The triples coincide precisely when \(g\) centralizes the
rotation group \citep[item~79]{IVDossier85}. Flag transitivity
and the fact that a symmetry fixing a flag fixes all adjacent
flags give uniqueness of \(g\). Changing the edge of the base
flag by \(r_1\) gives
\((x^{-1},y^{-1},yx)\), since \(r_0,r_2\) commute. Keeping
the first two entries fixes the third, even where the primes
in the formula on scan~50(d) are uncertain.

In the tetrahedral symmetry group \(S_4\), only the identity
centralizes \(A_4\). Thus \(24\) flags give the
\(24\) systems of type \((3,3,2)\). The four vertices give
one class of three-cycles and the four faces the inverse class.
This explains the passage from the cancelled formulation on
scan~46 to the disjoint union on scan~50(a). The six edges
map in opposite pairs to three \emph{involutions}. With the
identity these form the Klein subgroup of index three.
In the notation of scan~51(e), the two sets of twelve triples
of type \((3,3,3)\) use three vertex rotations or three face
rotations. The fourth case on scan~52 uses the latter
construction. In the proof of Lemma~\ref{lem:prof-A4counts}
the two sets correspond to the two nonzero vectors on \(r=s\).
This is also the tetrahedral example of a rotation not conjugate
to its inverse in the rotation group. All classes in \(A_5\)
are inverse-stable. For a three-cycle, reverse it by a transposition
and transpose the two remaining letters. For a five-cycle,
reverse the cyclic order by two transpositions
\citep[K85-04, remarks M1, M4--M5 and readings S1--S4]{IVClassNotes85}.

\paragraph{Why the opposite face occurs.}\phantomsection\label{prof:opposite-face}%
For the octahedron the full group is the product of the
rotation group \(S_4\) and the central antipodal group.
The centralizer test identifies exactly equal or antipodal
flags. Each pair has one direct flag. Thus the \(48\) flags
give \(24\) systems of type \((3,4,2)\).

There is a second family. Put the octahedron at the six signed
coordinate vectors and take the direct flag with vertex
\(s=e_1\), edge \(\{e_1,e_2\}\) and face
\(f=\{e_1,e_2,e_3\}\). Here \(r_0\) exchanges the first two
coordinates, \(r_1\) the last two, and \(r_2\) negates the
third. For \(t=e_2\) the positive quarter-turns at \(s,t\)
have columns
\[
 \rho_s=(e_1,e_3,-e_2),\qquad \rho_t=(-e_3,e_2,e_1).
\]
Their product is \((e_2,e_3,e_1)=r_0r_1=\rho_f\).
Thus the third entry must be \(\rho_f^{-1}=\rho_{f'}\) for the
antipodal face \(f'\). This is the prime in scan~54(c).
The same names for \(s,t,f\) require it also in the transforms
and on scan~55. The commutator subgroup in the margin of
scan~54 is \(A_4\), as in the main calculation
\citep[readings S5--S7]{IVClassNotes85}.

To finish the proof on scans~55, 57, 56 in that order, two
involutions would generate a dihedral group and two elements of
order three would lie in \(A_4\). Thus a generating triple
contains a four-cycle. If it has no three-cycle, parity forces
two four-cycles. They cannot belong to the same cyclic subgroup.
They therefore rotate about adjacent vertices, and the calculation
just made gives a three-cycle after all. This uses the exclusion
of \emph{two} involutions in step~2 on scan~57
\citep[reading S8]{IVClassNotes85}.
Conversely a four-cycle and a three-cycle generate, since
their subgroup has order divisible by \(12\) and cannot be
the unique index-two subgroup \(A_4\). For \(a=(1234)\)
the eight three-cycles fall into two orbits of four under
\(\langle a\rangle\), distinguished by the order of \(ab\).
Take \(b=(132)\) and \(b=(123)\) to obtain orders two and
four, respectively. There are \(6\cdot4=24\) systems of each
ordered type, one inner class. The six placements of \((4,3,2)\)
and the three of \((4,4,3)\) give \(144+72=216\).

Step~3 breaks off in mid-sentence after the preposition
on scan~57. The values of \(\rho,\rho'\)
follow at the head of scan~56. Likewise the cancelled
description of the three-cycles continues from scan~46 to
scan~48 across the remark on changes of marking.
Compare the reading by Claude Opus~5.5 of sheets~45--47
and 54--56 \citep{GrothCote85}
and \citet[items~81 and 83]{IVDossier85}.
These joins concern the text. They do not determine the
physical arrangement of the leaves.

\paragraph{Six more icosahedral classes.}\phantomsection
\label{prof:missing-335}%
In \(A_5\), take \(a=(123)\), \(b=(345)\). Then
\(ab=(12345)\). The subgroup has order divisible by \(15\).
Order \(15\) would give a normal Sylow five-subgroup, whose
normalizer in \(A_5\) has order ten. Order \(30\) would give
a quotient of order two, impossible since the three-cycles
generate. Thus \(a,b\) generate \(A_5\)
\citep[example on five letters]{IVClasses85}.

To see the normalizer and the two five-cycle classes together,
identify the five letters with \(\mathbb F_5\) so that
\(r=ab\) acts by translation by one. A permutation carrying
\(r\) to \(r^k\) by conjugation must satisfy \(g(i+1)=g(i)+k\),
so is affine. The translations are even. Of the multipliers,
\(1,-1\) are even and \(2,3\) are odd. Write \(5\) for the
class of \(r\) and \(5'\) for that of \(r^2\). For a chosen
icosahedral embedding the eigenvalue ratio of \(r\) is a
primitive fifth root \(\zeta\), up to inversion. The two
projective invariants \(\zeta+\zeta^{-1}\) and
\(\zeta^2+\zeta^{-2}\) are the two roots of \(t^2+t-1=0\).
Their order of assignment depends on the marking. For the
same calculation on the parameter scheme, including the
collision in characteristic five, see
Theorem~\ref{cp:golden} and p.~\pageref{cp:golden-outer}.

Cyclic permutation and reversed inversion
\((a,b,c)\mapsto(c^{-1},b^{-1},a^{-1})\) preserve the
product and generation. They induce the six changes of position
of scan~47. For our example, inversion preserves the class of
\(r\), so the pattern is \((3,3,5)\). Cyclic shifts put the five-cycle
in any of the three positions. Odd conjugation gives the
three further patterns with \(5'\). None occurs in the table
on sheet~42. The following list groups the component classes
by ordinary orders, allowing all distinct placements in each
row. The last column also forgets the distinction between
a pattern and its simultaneous exchange of \(5\) and \(5'\).
\begin{center}
\begin{tabular}{llrr}
\toprule
Orders&Patterns before permutation&Inner&Abstract\\
\midrule
\(2,3,5\)&\(235,\ 235'\)&12&6\\
\(2,5,5\)&\(255'\)&6&3\\
\(3,3,5\)&\(335,\ 335'\)&6&3\\
\(3,5,5\)&\(355,\ 355',\ 35'5'\)&12&6\\
\(5,5,5\)&\(555,\ 5'5'5'\)&2&1\\
\bottomrule
\end{tabular}
\end{center}

Here is a short check of exhaustiveness using the classical
classification. \citet[Example~4.3]{Jones2013} gives the
nineteen regular dessins by type, distinguishing in type
\((3,5,5)\) the conjugate and nonconjugate five-cycles.
For the geometric models see
\citet[\S5, Table~4 and pp.~12--13, and \S6, p.~18]{IVBredaJones01}.
Their Table~4 describes the nonorientable quotients. The
orientable double covers on p.~18 keep the types. For instance
the entry of type \((3,3,5)\) has Euler characteristic \(-4\)
downstairs, hence \(-8\) and genus five upstairs.

To recover the component classes, each abstract class splits
in two. Odd conjugation exchanges all its five-cycle labels
at once and fixes the other labels. In the first and third rows
this determines the split. For the other rows, it suffices to
exhibit one example of each required pattern, because the
abstract counts then leave no more classes. With \(r=(12345)\)
one may multiply it successively by the following choices of
\(b\), taking \(c=(rb)^{-1}\).
\begin{center}
\begin{tabular}{lll}
\toprule
\(b\)&\(rb\)&Classes of \((r,b,c)\)\\
\midrule
 \((24)(35)\)&\((12543)\)&\(5,2,5'\)\\
 \((235)\)&\((12453)\)&\(5,3,5\)\\
 \((345)\)&\((12354)\)&\(5,3,5'\)\\
 \((12453)\)&\((13254)\)&\(5,5,5\)\\
\bottomrule
\end{tabular}
\end{center}
For a five-cycle written starting at \(1\), the parity of the
list of its letters gives its class, since the centralizer of
\(r\) consists of its powers. Both classes are closed under
inversion. In each row \(b\) lies outside the normalizer of
\(\langle r\rangle\). In the first row an involution in the
normalizer would make \(rb\) an involution, and in the last
row the second five-cycle is not a power of \(r\). Thus the
subgroup has six Sylow five-subgroups by the Sylow congruence.
It has at least \(25\) elements, so must be all of \(A_5\)
by the exclusion of index two. Cyclic shifts and reversed
inversion permute the classes in every possible way, since
each class is inverse-stable. Odd conjugation then provides
the remaining patterns.
This proves uniqueness up to inner conjugacy from the
component classes. Numerical orders alone fail even up to
abstract automorphism in the fourth row.

\paragraph{The two totals.}\phantomsection\label{prof:table-weights}%
The written multiplicities on scan~43 add to \(4+9+32=45\)
\citep[K85-03, R43]{IVClassNotes85}. With the six classes
above, the projective count is \(4+9+38=51\). The coarser
icosahedral count halves \(38\) to \(19\). This keeps the
halving on scan~47 and changes the \(16\) in the earlier margin
\citep[items~66 and 78]{IVDossier85}.

On scans~67--69 the author chooses primitive roots and counts
lifts to pairs of pseudoreflections. This is a different table.
For the visible marks on scan~68, let each underlined entry
contribute twice and use the written weight
\(\varphi(\nu_0)\varphi(\nu_1)\) for each contribution.
The recount of \citet[K85-05, R1]{IVClassNotes85} gives
\[
\begin{array}{c|rrrr}
 &\text{entries}&\text{underlined}&\text{with doubling}&
 \text{weighted}\\ \hline
 A_4&4&2&6&16\\
 S_4&9&4&13&36\\
 A_5&16&8&24&128
\end{array}
\]
Thus the written \(25\) and \(44\) for the last family and
the total respectively differ by one from \(24\) and \(43\).
The weighted sum nevertheless gives the written \(180\).
The marks alone do not tell us how to supply a further case
\citep[scans~67--69]{GrothCote85}
\citep[item~104]{IVDossier85}.
For a projective element with two distinct eigenlines there
are two linear lifts fixing one of the lines pointwise, one
per line. Making these choices independently for the two
generators gives \(4\cdot51=204\) lifts up to simultaneous
conjugation, since a projectivity fixing a generating pair
is trivial. This last number is for the unrestricted choices
\citep[calculation on sheet~42]{IVClasses85}. It supplies
no count for an additional normalization of the eigenvalues.
We make that calculation in Section~\ref{prof:strict-lifts}.

\paragraph{The limit of the component test.}\phantomsection
\label{prof:symmetric-five}%
Grothendieck also suggests the dihedral groups and \(S_5\)
\citep[scan~43]{GrothCote85}. In a dihedral group of order
\(2n\), \(n\geq3\), a generating triple has two reflections
and a generating rotation. Put the rotation first by a cyclic
shift and write the first two entries as \(r^k,r^i s\), where
\(srs=r^{-1}\). Conjugating by \(s\) allows the choice of sign
of \(k\). Conjugation by \(r^j\) then adds \(2j\) to \(i\),
which realizes precisely the possible choices in the given
reflection class. The third entry follows.

In \(S_5\) take the pairs from \citet[item~295]{IVDossier85},
with letters numbered from one,
\[
 \big((345),(123)(45)\big),\qquad
 \big((345),(135)(24)\big).
\]
In each case the product is a four-cycle. The cube of the
second entry is its transposition. In the first case conjugating
\((45)\) by \((345)\) gives the transpositions on
\(\{3,4,5\}\) by iteration. The cycle \((123)\), obtained
by taking the fourth power of the second entry, connects
the other two letters. In the second case the conjugates of
\((24)\) by \((345)\) connect \(2\) with \(3,4,5\), and
\((135)\) connects \(1\) as well. In both cases the edge
transpositions of a connected graph generate the symmetric
group, since conjugation along a path gives its endpoint
transposition. Yet the support of the transposition meets
the support of \((345)\) in two letters in the first case
and in only one in the second. Simultaneous conjugation
preserves this number.

For a reproducible check, enumerate pairs in \(H^2\), discarding
the simultaneous conjugates of each pair as it is selected.
Starting at \(1\), close under left multiplication by the pair.
Finiteness makes this the generated subgroup. For every pair
generating \(H\), record the conjugacy classes of \(a,b,(ab)^{-1}\)
separately. For \(S_5\) there are \(33\) lists occurring once
and \(12\) occurring twice, hence \(57\) inner classes and
\(57\cdot120=6840\) pairs. The same computation for the three
rotation groups gives \(8,9,38\) lists, each occurring once.
The program \path{code/verify_schwarz_classes.py}
also checks the ordered five-cycle labels and the weights on
scan~68.

\subsection{Which subgroup does a pentagon determine?}
\label{prof:five-subgroups}

On five letters there are twelve pentagons and just six
cyclic subgroups of order five. Passing from one to the other
forgets which pairs are sides. This is the point at which the
geometric list of subgroups in \citet[scans~95--98]{GrothCote85}
meets the reconstruction of the icosahedron in
\citet[scans~21--22 and 27]{GrothCote86}.

Identify the letters with \(\mathbb F_5\) in the order
\(1,2,3,4,5\), starting with \(1\) at zero. Put
\[
 t=(12345),\qquad u=(25)(34),\qquad v=(2354).
\]
These act by translation by one and multiplication by \(-1\)
and \(2\), respectively. Reading \(t\) or \(t^{-1}\) gives the
same undirected pentagon. Reading \(t^2\) or \(t^{-2}\) gives
its star. Both have the symmetry group
\(\langle t,u\rangle\) of order ten. The stabilizer of the
\emph{pair} is the normalizer of \(\langle t\rangle\). We saw
on p.~\pageref{prof:missing-335} that it consists of all twenty
affine permutations \(x\mapsto ax+b\) with \(a\ne0\).
The odd permutation \(v\) exchanges the two pentagons.

Thus the two pentagons give opposite orientations of the
five-element set. Rotation and reversal preserve the parity of
a numbering around a pentagon, and the change of step by two
reverses it. Fix the orientation of the five colors of the
icosahedron as on p.~\pageref{rf:par-ico-even}. Each pair now
supplies exactly one compatible pentagon. This identifies the
six vertices in Section~\ref{pent:flags} with the six order-five
subgroups, equivariantly for \(A_5\)
\citep[scan~27 and calculation C2]{IVK86Reading}.
The subgroup alone still gives no preferred step.

\paragraph{Counting the subgroups.}\phantomsection
\label{prof:five-table}%
Follow the triangles, squares, points and pentagons of
\citet[scan~96]{GrothCote85}. A triangle is a three-set with its
complementary pair. A square is a four-set with a partition into
two diagonals. There are ten triangles, fifteen squares and five
points. Replacing the twelve pentagons by six pairs changes
\(2\cdot12\) in the sum on the sheet to \(3\cdot6\). The extra
row consists of their affine normalizers. This gives
\[
      6\cdot10+4\cdot15+3\cdot5+3\cdot6+3=156.
\]
The two totals on the sheet, \(162\) and \(160\) when the
endpoints are omitted, accordingly become \(156\) and \(154\).
The distinction is made in
\citet[K85-07, C96 and P96]{IVSigns85} and
\citet[items~135 and 143]{IVDossier85}. For the total see also
\citet[\S3.5.1, p.~84]{Cameron2006}, who uses conjugacy classes
of elements to find the normal subgroups.

Here are representatives, following the five-letter calculation
of \citet[subgroups of a five-element set]{IVClasses85}.
Write \(r=(1234)\) and use \(D_{2n}\) for the group of order
\(2n\), as in Theorem~\ref{thm:dihedral-subgroup-classification}.
The manuscript writes \(\mathbb D_n\) for this group.
The columns \(m,N\) give the number of copies of \(H\) and
the order of its normalizer in \(S_5\). The last column gives
the maximal proper subgroups of \emph{one} copy of \(H\) by row.
Thus \(3Q_4\) means three different square groups inside the
given point stabilizer. This column reconstructs the inclusions.
The sketches on scan~97 carry too few labels to fix them.

\begin{center}
\footnotesize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lllrrrl@{}}
\hline
Row & \(H\) & Generators & \(|H|\)&\(m\)&\(N\)&Maximal subgroups\\
\hline
\(T_1\)&\(C_2\)&\((45)\)&2&10&12&\(1\)\\
\(T_2\)&\(C_3\)&\((123)\)&3&10&12&\(1\)\\
\(T_3\)&\(C_6\)&\((123)(45)\)&6&10&12&\(T_1,T_2\)\\
\(T_4\)&\(S_3\)&\((123),(12)\)&6&10&12&\(3T_1,T_2\)\\
\(T_5\)&\(S_3\)&\((123),(12)(45)\)&6&10&12&\(3Q_1,T_2\)\\
\(T_6\)&\(S_3\times C_2\)&\((123),(12),(45)\)&12&10&12&\(3Q_3,T_3,T_4,T_5\)\\
\hline
\(Q_1\)&\(C_2\)&\((13)(24)\)&2&15&8&\(1\)\\
\(Q_2\)&\(C_4\)&\(r\)&4&15&8&\(Q_1\)\\
\(Q_3\)&\(C_2^2\)&\((13),(24)\)&4&15&8&\(2T_1,Q_1\)\\
\(Q_4\)&\(D_8\)&\(r,(13)\)&8&15&8&\(P_1,Q_2,Q_3\)\\
\hline
\(P_1\)&\(C_2^2\)&\((12)(34),(13)(24)\)&4&5&24&\(3Q_1\)\\
\(P_2\)&\(A_4\)&\((123),(124)\)&12&5&24&\(P_1,4T_2\)\\
\(P_3\)&\(S_4\)&\(r,(12)\)&24&5&24&\(P_2,3Q_4,4T_4\)\\
\hline
\(F_1\)&\(C_5\)&\(t\)&5&6&20&\(1\)\\
\(F_2\)&\(D_{10}\)&\(t,u\)&10&6&20&\(F_1,5Q_1\)\\
\(F_3\)&\(C_5\rtimes C_4\)&\(t,v\)&20&6&20&\(F_2,5Q_2\)\\
\hline
\(1\)&\(1\)&\(\varnothing\)&1&1&120&\(\varnothing\)\\
\(A\)&\(A_5\)&\((123),(345)\)&60&1&120&\(6F_2,5P_2,10T_5\)\\
\(S\)&\(S_5\)&\(t,(12)\)&120&1&120&\(A,6F_3,5P_3,10T_6\)\\
\hline
\end{tabular}
\end{center}

\paragraph{Why the list stops here.}\phantomsection
\label{prof:five-exhaust}%
First suppose a letter is fixed. On the other four letters
a single moving pair gives \(T_1\), and a moving triple gives
\(T_2\) or \(T_4\). Two orbits of size two give the diagonal
or the product in \(C_2\times C_2\), hence \(Q_1\) or \(Q_3\).
For a transitive action on four letters the order is a
multiple of four dividing \(24\). Order four gives a regular
action, cyclic or Klein, hence \(Q_2\) or \(P_1\). Order eight
gives a Sylow subgroup \(Q_4\). Index two forces \(P_2\)
since transpositions are conjugate and generate. This leaves
\(P_3\) and, for the trivial action, the identity subgroup.

Without a fixed letter the only intransitive partition is
\(3+2\). The projection onto the triple has image \(C_3\) or
\(S_3\). If its kernel contains the swap of the pair we get
the product, \(T_3\) or \(T_6\). Otherwise the action on the
pair is a quotient of that on the triple, necessarily the
sign, giving \(T_5\). Thus the two actions of \(S_3\) up to
conjugacy differ by an action on just two letters.

In the transitive case there are one or six Sylow
five-subgroups, by the congruence modulo five and the six
possibilities in \(S_5\). With one we are inside \(F_3\)
and contain \(F_1\). The cyclic quotient of order four gives
exactly \(F_1,F_2,F_3\). With six we contain all five-cycles.
They generate \(A_5\). Indeed \((12345)(12543)=(132)\)
with the right factor applied first. Taking conjugates gives every
three-cycle. This leaves \(A\) and \(S\).

The parameter can be recovered in each row. For \(T_1\) take
the support of the swap and for the other triangle rows
the support of a three-cycle. Each square row has a distinguished
double transposition giving the diagonals, central in \(Q_4\)
and unique in the other three square rows. Each point row has a
unique common fixed letter. In the \(F\) rows take the unique subgroup
of order five. Conversely the full stabilizer of each parameter
normalizes every row belonging to it, directly from the indicated
actions. This proves \(m\) and \(N=120/m\). The nine abelian
rows are \(T_1,T_2,T_3,Q_1,Q_2,Q_3,P_1,F_1,1\).

One can read the last column by testing containment among
these copies. For instance, a proper subgroup of \(F_3\)
containing a translation lies in \(F_2\). Otherwise it injects
into the multiplier group. A nonidentity generator has a unique
fixed point, so the subgroup lies in one of the five cyclic
point stabilizers of order four. For the entire column the
finite test is as follows. Form the conjugates of every row,
identify equal subsets, and inside each representative \(H\)
retain the proper subsets maximal under inclusion among the
subgroups listed. The program \path{code/verify_five_letters.py}
performs these comparisons. It also checks closure of the list
under adjoining one permutation to each representative. By
conjugation and induction on the number of generators this
last test alone suffices for exhaustion.

\paragraph{Centralizers and the smaller groups.}\phantomsection
\label{prof:five-centralizers}%
The marginal question on scan~96 concerns elements. For a
permutation with \(m_j\) cycles of length \(j\), a commuting
permutation permutes the cycles of each length and chooses an
initial point on each. Its centralizer therefore has order
\(\prod_j j^{m_j}m_j!\). In particular,
\[
\begin{array}{c|rrrrrrr}
 \text{type}&1^5&2\,1^3&2^2\,1&3\,1^2&3\,2&4\,1&5\\ \hline
 \text{centralizer order}&120&12&8&6&6&4&5\\
 \text{class size}&1&10&15&20&20&30&24 .
\end{array}
\]
For \(t\) this gives five translations. Normalizing the
subgroup it generates permits all four multipliers as well.

For the square in scan~98 take \(s=(13)\).
Since \(C_{S_4}(r)=\langle r\rangle\) and \(s\) inverts \(r\),
\[
 C_{S_4}(Q_4)=Z(Q_4)=\langle r^2\rangle,\qquad
 N_{S_4}(\langle r^2\rangle)=N_{S_4}(\langle r\rangle)=Q_4 .
\]
Both normalizers preserve the pair of diagonals. The two
elements of order four are \(r,r^{-1}\). The group \(P_1\)
of double transpositions and the identity has normalizer
\(P_3\) in \(S_5\) and is the unique normal subgroup of
index six in \(P_3\). Indeed the other groups of order four
there have three conjugates each. This identifies the group
required by the equations without deciding the doubtful
superscript on the sheet
\citep[K85-07, N98]{IVSigns85}. See also
\citet[item~144]{IVDossier85}.

Finally count subgroups up to conjugacy \emph{inside} each group.
The heading of scan~98 appears to give eighteen classes for
\(S_5\), with nine abelian. The table gives nineteen and nine.
For the smaller groups we obtain
\[
\begin{array}{c|rrrrrr}
 H&A_5&S_4&A_4&S_3&D_8&S_3\times C_2\\ \hline
 \text{classes of subgroups}&9&11&5&4&8&10 .
\end{array}
\]
In \(A_5\) take the even rows \(1,T_2,T_5,Q_1,P_1,P_2,F_1,F_2,A\).
None splits, since every one of their normalizers contains
an odd permutation. An odd conjugator can therefore be made
even. For \(S_4\) the fixed-letter argument gives eleven rows,
including the identity. In \(A_4\) only the identity, the
double transpositions, the cyclic subgroups of order three,
the normal Klein group and the whole group remain. The three
involutions are permuted transitively by a three-cycle and
the four order-three groups correspond to the four letters.
For \(S_3\) the four classes are immediate from the orders
\(1,2,3,6\). For the last two groups use
Corollary~\ref{cor:square-hexagon-subgroup-counts}.
In particular the square has two classes of reflections
and a central involution. Its eight classes replace the seven
on scan~98 \citep[K85-07, C98 and D98]{IVSigns85}.

\subsection{Which pairs of pseudoreflections give the finite groups?}
\label{prof:strict-lifts}

On the opening leaves of cote~85 Grothendieck asks for a list
of regular hyperpolygons. One part of the question can be put
in matrix terms. Given two finite-order projectivities, choose
one of the two fixed lines of each. Which choices give two
pseudoreflections generating a finite group, and how many
different pairs result? We follow the calculation on scans~58--74
and the treatment of the lifts in
\citet[study~078]{IVClasses85}. The distinction between
irreducible and primitive pairs matters already at order four
\citep[items~95--101]{IVDossier85}.

Work over \(\mathbb C\). Take ordered pairs up to simultaneous
linear conjugacy. Each strict pseudoreflection has a pointwise
fixed line and a second eigenline on which the eigenvalue
\(\lambda_i\) is a root of unity different from one. Its
order \(\nu_i\) is also its projective order, since any scalar
power fixes the first line pointwise. We count the pairs with
finite projective image preserving no divisor of degree two on
the projective line. This excludes both a common eigenline
(count it twice) and an invariant unordered pair of lines.
The classification on p.~\pageref{og:relative-normalizers}
\citep[Theorem~C]{IVFaberIrregular} now leaves three possibilities.
Indeed cyclic and dihedral actions preserve the rotation axis,
viewed as an unordered pair of points. The possible
groups are \(A_4,S_4,A_5\). Thus every strict pseudoreflection
in such a group of lifts has order \(2,3,4\) or \(5\)
\citep[scans~60--61]{GrothCote85}.

\paragraph{What a pair of lines records.}\phantomsection
\label{prof:strict-coupling}%
Write \(\tau_i=I+a_i a_i'\), with \(a_i\) a column and \(a_i'\)
a row. In the notation of scans~59 and~62 put
\[
 \mu_i=a_i'a_i=\lambda_i-1,\qquad P_i=\frac{a_i a_i'}{\mu_i},
 \qquad
 \zeta=\operatorname{tr}(P_0P_1).
\]
Thus \(P_i\) projects onto the second eigenline along the fixed
line. The two quantities that enter the nondegeneracy test are
\[
 \beta=(a_0'a_1)(a_1'a_0)=\mu_0\mu_1\zeta,\qquad
 \rho=\mu_0\mu_1-\beta.
\]
In particular \(\rho\) is the determinant of \((a_i'a_j)\).
If the second eigenlines coincide the pair is reducible.
Otherwise, in the basis \(a_0,a_1\),
\[
 \tau_0=\begin{pmatrix}\lambda_0&u\\0&1\end{pmatrix},\qquad
 \tau_1=\begin{pmatrix}1&0\\v&\lambda_1\end{pmatrix},\qquad
 uv=\beta.
\]
A common eigenline is now either one of the axes
(\(\beta=0\)) or the common kernel of the two rows
(\(\rho=0\)). When \(\beta\rho\ne0\), diagonal conjugation
can make \(u=1\), leaving \(v=\beta\). Hence for fixed
\(\lambda_0,\lambda_1\) the single number \(\zeta\)
distinguishes all the irreducible pairs.

For a finite group, averaging a positive Hermitian form makes
the \(P_i\) orthogonal projections. Consequently
\[
       \zeta=\frac{|\langle a_0,a_1\rangle|^2}
       {\|a_0\|^2\|a_1\|^2},\qquad 0<\zeta<1
\]
in the irreducible case. Conversely, for any real \(\zeta\)
in this interval take the orthogonal projections onto the
lines spanned by \((1,0)\) and
\((\sqrt\zeta,\sqrt{1-\zeta})\). The prescribed eigenvalues
then give a unitary realization. Finiteness will require a
further test.

\paragraph{When the two lines are permuted.}\phantomsection
\label{prof:strict-mixed}%
Suppose an irreducible pair preserves \(\{D,D'\}\). At least
one generator interchanges the lines. In coordinates on the
two lines such a matrix is antidiagonal, with characteristic
polynomial \(X^2-xy\) for off-diagonal entries \(x,y\).
Having eigenvalue one forces \(xy=1\), hence the matrix is
an involution. This proves the assertion on scan~60 if both
generators interchange the lines. If just one does, the other
is diagonal. These are precisely the two forms of monomial
reflections in \citet[\S2, pp.~276--277]{IVShephardTodd54}.

Indeed let \(D\) be the second eigenline of the diagonal
generator \(\tau_0\), so \(D'=\ker a_0'\). The condition
\(\tau_1D=D'\) gives \(\mu_0+\beta=0\), as on scan~59.
The return condition at the foot of the page reads
\(\tau_1^2 D\subset D\). Applying \(a_0'\) to \(\tau_1^2 a_0\)
and setting the result equal to zero on the next page would
put it in \(D'\) instead. In fact \(\tau_1^2 a_0=a_0\).
Thus the mixed case survives
\citep[scans~59--60]{GrothCote85}
\citep[item~96]{IVDossier85}.

For example, take the pair in \citet[study~078, monomial example]{IVClasses85},
\[
      \tau_0=\operatorname{diag}(i,1),\qquad
      \tau_1=\begin{pmatrix}0&1\\1&0\end{pmatrix}.
\]
It has \(\beta=\rho=1-i\) and \(\zeta=1/2\). The swap conjugates
\(\tau_0\) to \(\operatorname{diag}(1,i)\), so the group is
\(\mu_4^2\rtimes C_2\) of order \(32\). Its scalar subgroup
has order four and its projective image is dihedral of order
eight. The two eigenspaces of \(\tau_0\) are exchanged. This
is an irreducible imprimitive pair. More generally, scaling the
two axes makes any exchanging reflection the swap. Up to
ordering, a diagonal reflection together with this swap gives
the same construction with an arbitrary nontrivial root of
unity in place of \(i\).

\paragraph{Fixed lines and powers.}\phantomsection
\label{prof:strict-choices}%
Return to the three exceptional projective groups. The inverse
image of each in \(\mathrm{SL}_2(\mathbb C)\) is finite since
the kernel has order two. A lift fixing a chosen line pointwise
is obtained by dividing a determinant-one lift by the
eigenvalue on that line, a root of unity. The two added scalars
generate a finite group, so every such pair of lifts generates
a finite group.

There are two different operations on the data in the diagram
on scan~65 \citep[scans~63--69]{GrothCote85}.
Changing which line is fixed pointwise replaces
\[
 (\tau_i,\lambda_i,P_i)\ \longmapsto\
 (\lambda_i^{-1}\tau_i,\lambda_i^{-1},I-P_i).
\]
The projective pair stays fixed. One change sends \(\zeta\)
to \(1-\zeta\), two changes restore it. All four choices are
distinct up to linear conjugation by the centralizer calculation
on p.~\pageref{prof:normalizer-classes}. At order two the two
choices have the same eigenvalue \(-1\).

Taking powers keeps the projections. Indeed
\[
 \tau_i^j=I+(\lambda_i^j-1)P_i .
\]
For \(j\not\equiv0\pmod{\nu_i}\) the new coupling is still
\(\zeta\), although the projective product can change. The
congruence on scan~63 concerns the integer exponent. Requiring
\(j\) prime to \(\nu_i\) preserves the cyclic group too
\citep[item~100]{IVDossier85}. Consequently every pair can
be normalized uniquely by separate unit powers to
\(\lambda_i=\exp(2\pi i/\nu_i)\), with
\(\varphi(\nu_0)\varphi(\nu_1)\) pairs over the normalized one.
Their eigenvalues distinguish them. We retain the order of the
generators throughout.

\paragraph{Counting with the primitive eigenvalues fixed.}\phantomsection
\label{prof:strict-count}%
Put \(\kappa(g)=\operatorname{tr}(g)^2/\det(g)-2\), unchanged
by scalar multiplication or inversion. Mark the five-cycle
classes so that \(5\) has value \(\alpha=(\sqrt5-1)/2\)
and \(5'\) has value \(\alpha'=-1-\alpha\).
For a strict lift \(\kappa_i=\kappa(\tau_i)=
\lambda_i+\lambda_i^{-1}\). Thus the equation for
\(\lambda_i\) is \(X^2-\kappa_i X+1=0\). At \(\lambda_i=-1\)
one has \(\kappa_i=-2\). These identities determine the signs
in the diagram on scan~65 \citep[K85-05, S6]{IVClassNotes85}.
The inverted sketches below it leave the involutions
\(g,g',g''\) insufficiently specified to evaluate
\(gg',g'g''\) or \(gg'g''\) \citep[item~102]{IVDossier85}.

The projective list of Section~\ref{prof:exceptional} now gives
the count without guessing which quadratic roots are admissible.
In a normalized pair neither of the first two positions can carry
\(5'\). For each surviving projective class a noninvolutory
generator allows exactly one choice of fixed line, because its
two eigenvalue ratios are distinct. An involution allows both.
Two involutions would generate a dihedral group.

In the table \(abc\) specifies the classes of the two generators
and of their product, using orders and the prime just explained.
Read each string also with the first two positions reversed if
they differ. The columns count ordered projective classes after
normalization of the ratios, classes with an involutory generator,
linear pairs with normalized eigenvalues, and linear pairs with
arbitrary eigenvalues.
\begin{center}
\begin{tabular}{llrrrr}
\toprule
Group&Strings&Classes&Double&Normalized&All\\
\midrule
\(A_4\)&\(332,\ 323,\ 333\)&4&2&6&16\\
\(S_4\)&\(432,\ 324,\ 243,\ 443,\ 434\)&9&4&13&36\\
\(A_5\)&\(532,\ 325,\ 325',\ 253,\ 255'\)&20&8&28&152\\
 &\(553,\ 535,\ 535',\ 555\)\\
 &\(335,\ 335',\ 353\)\\
\midrule
Total&&33&14&47&204\\
\bottomrule
\end{tabular}
\end{center}
For example, the last line of strings contributes
\((3,3;5),(3,3;5'),(3,5;3),(5,3;3)\). These are the four
entries supplied by the six omissions on sheet~42. The other
two put \(5'\) on a generator. None of the four doubles,
and the weights are \(4,4,8,8\). Thus the visible \(43\)
on p.~\pageref{prof:table-weights} becomes \(47\) and its
weighted sum \(180\) becomes \(204\), independently agreeing
with \(4\cdot51\). The fourteen doubled entries describe an
ambiguity even with the product class specified. Forgetting
the prime introduces a different ambiguity.

\paragraph{Recovering the pair from a string.}\phantomsection
\label{prof:strict-equation}%
The issue on scans~62--66 is to compute \(\zeta\). The product
has trace \(\lambda_0+\lambda_1+\beta\) and determinant
\(\lambda_0\lambda_1\). If the barred index in the first
calculation on scan~62 is \(1\), rationalizing
\(c\mu_0/\overline{\mu}_1\) gives the coefficient
\(c/(2-\kappa_1)\) of \(\mu_0\mu_1\), since
\(|\lambda_1-1|^2=2-\kappa_1\)
\citep[K85-05, S2]{IVClassNotes85}. We can avoid that reading
by using the trace directly.

Write \(A=\pi/\nu_0,\ B=\pi/\nu_1\), and
\(\kappa=\kappa(\tau_0\tau_1)=2\cos(2C)\). Take
\(C=\pi/\nu\) for the unprimed product of order \(\nu\),
and \(C=2\pi/5\) for \(5'\). Dividing the trace by
\(e^{i(A+B)}\) gives
\[
 2\cos(A-B)-4\zeta\sin A\sin B .
\]
Its square is \(\kappa+2\). Hence the monic equation and its
two solutions are
\begin{align*}
 0&=\zeta^2-\frac{\cos(A-B)}{\sin A\sin B}\zeta+
       \frac{2\cos(2(A-B))-\kappa}{16\sin^2 A\sin^2 B},\\
 \zeta_\pm&=\frac{\cos(A-B)\pm\cos C}{2\sin A\sin B}.
\end{align*}
This also fixes the sign after \(\zeta^2\) in the evaluation
at one on scan~70. The roots are distinct precisely when
\(\kappa\ne-2\). If the product is an involution, use the
common value. If one generator is an involution, the roots
sum to one, and both occur by exchanging its fixed line.
They are distinct here, since an involutory product together
with that generator would again give a dihedral group
\citep[items~98--99, 108 and 110]{IVDossier85}.

This accounts for the two preliminary counts on scans~62--63.
There are \(4^2-1=15\) ordered input orders after omitting
\((2,2)\). Each supplies one candidate for \(\kappa=-2\)
and eight more for \(\kappa=-1,0,\alpha,\alpha'\)
\citep[K85-05, R4]{IVClassNotes85}. Of the first fifteen,
five survive, with inputs \(33,43,34,53,35\). Of the
\(8\cdot15=120\) others, exactly \(42\) survive. We give
the choice of sign for every remaining case.

\paragraph{The two comparisons with one.}\phantomsection
\label{prof:strict-angles}%
Scan~70 asks about \((\zeta_+-\zeta_-)^2\). It is
\((\kappa+2)/(4\sin^2 A\sin^2 B)\), only \(4/9\) for \(333\).
Scan~71 tests \(\zeta_+\) itself
\citep[K85-05, R2--R3]{IVClassNotes85}.
For noninvolutory generators,
\[
 \zeta_+\geq1\ \Longleftrightarrow\
 \cos(A+B)+\cos C\geq0\ \Longleftrightarrow\ A+B+C\leq\pi .
\]
Indeed \(A+B\leq2\pi/3\), so compare its cosine with
\(\cos(\pi-C)\). Similarly \(\zeta_->0\) amounts to
\(|A-B|<C\), automatic here since
\(|A-B|\leq2\pi/15<\pi/5\). For the ten strings with
no involution in any position, put \(s=\sqrt{6-3\alpha}\).
Interchanging the inputs leaves both answers unchanged.
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{llll}
\toprule
String&\(\zeta_-\)&\(\zeta_+\)&\((A+B+C)/\pi\)\\
\midrule
\(333\)&\(1/3\)&\(1\)&\(1\)\\
\(443\)&\(1/2\)&\(3/2\)&\(5/6\)\\
\(434\)&\((3-\sqrt3)/6\)&\((1+\sqrt3)/2\)&\(5/6\)\\
\(553\)&\((3+\alpha)/5\)&\(3(3+\alpha)/5\)&\(11/15\)\\
\(535\)&\((s-1-\alpha)/(2s)\)&\((s+3+3\alpha)/(2s)\)&\(11/15\)\\
\(535'\)&\((1-\alpha+s)/(2s)\)&\((1+3\alpha+s)/(2s)\)&\(14/15\)\\
\(555\)&\((2-\alpha)/5\)&\(2+\alpha\)&\(3/5\)\\
\midrule
\(335\)&\((1-\alpha)/3\)&\((3+\alpha)/3\)&\(13/15\)\\
\(335'\)&\((2-\alpha)/3\)&\((2+\alpha)/3\)&\(16/15\)\\
\(353\)&\((s+\alpha-1)/(2s)\)&\((s+\alpha+3)/(2s)\)&\(13/15\)\\
\bottomrule
\end{tabular}
\end{center}
The first seven are the calculations in
\citet[study~078, table of couplings]{IVClasses85}.
Each row has a finite realization by the projective list and
the determinant-one lift. In every row except \(335'\),
positivity therefore selects the smaller root.

\paragraph{The angles on the pentagon.}\phantomsection
\label{prof:strict-pentagon}%
For the cancelled calculation of \(553\) on scan~72, the
norms of \(2-\alpha,1-\alpha,3+2\alpha\) are respectively
\(5,1,-1\), by \(\alpha+\alpha'=\alpha\alpha'=-1\).
But \(1+e^{2\pi i/5}=2\cos(\pi/5)e^{i\pi/5}\) has squared
modulus \(2+\alpha\). Its real part divided by its modulus
is the cosine of \(\pi/5\). Use
\[
\begin{array}{c|cc}
 t&\cos t&\sin^2 t\\ \hline
 \pi/5&(1+\alpha)/2&(2-\alpha)/4\\
 2\pi/5&\alpha/2&(3+\alpha)/4
\end{array}
\]
and \(\cos(2\pi/3)=-1/2\). The two answers for \(553\)
are \(1/(2-\alpha)\) and \(3/(2-\alpha)\).
The negative radicand at the foot of the leaf disappears.
For \(555\) on scan~74 the stated equality uses the sine
from the second line. With the angle as written,
\(1+\cos(\pi/5)-2\sin^2(\pi/5)=\sqrt5/2\)
\citep[K85-06, scans~72--74 and R74.values]{IVSigns85}
\citep[items~112, 124--126]{IVDossier85}.

The two cases expressly left in doubt are \(535'\) and
\(355'\) \citep[scans~73--74]{GrothCote85}. For the first,
\(B-A=2\pi/15\), with the opposite sign for the second.
The cosine is the same. In both cases
\[
  \cos(A-B)=\frac{1+\alpha+s}{4},\qquad
  2\sin A\sin B=\frac{s}{2},\qquad \cos C=\frac\alpha2 .
\]
Only the last factor changes in passing from \(535\) to \(535'\).
For existence take \(r=(12345)\) and \(b=(123)\).
Then \(rb=(13245)=(23)r(23)\), so the five-cycles belong to
opposite classes. They give the required pair since \(r,b\)
generate \(A_5\) by the Sylow argument on
p.~\pageref{prof:missing-335}. Reversing the inputs preserves
the class of the product. This answers both questions on scan~74
\citep[item~113]{IVDossier85}.

\paragraph{Two positive roots, one finite group.}\phantomsection
\label{prof:strict-both}%
The omitted \(335'\) illustrates the use of the second test
on scan~63. Here is the observation of
\citet[study~078, separate calculation on positivity]{IVClasses85}.
For both generators take \(\lambda=e^{2\pi i/3}\). Then
\[
 \kappa(\tau_0\tau_1)=(2-3\zeta)^2-2,\qquad
 \kappa(\tau_0^2\tau_1)=(3\zeta-1)^2-2 .
\]
The second formula follows from the same projections with
\(\lambda_0\) replaced by \(\lambda^2\).
Both \((2\pm\alpha)/3\) lie strictly between zero and one,
and the first invariant is \(\alpha'\) for both.

At the smaller root the second invariant is \(-3\alpha\).
This value is strictly between \(-2\) and \(\alpha'\), since
\(1/2<\alpha<2/3\). It rules out all three exceptional groups.
Could the projective image be cyclic or dihedral? The projections
do not commute, since the two lines are neither identical nor
orthogonal. The matrices therefore do not commute even
projectively. Indeed conjugating \(\tau_0\) to a scalar multiple
of itself preserves its nonzero trace \(1+\lambda\), forcing
that scalar to be one. In a dihedral group elements of order
three lie in the cyclic rotation subgroup. This excludes the
remaining finite possibilities.

At the larger root the second invariant is \(\alpha\).
The proof of finiteness comes from the generating triple
\(335'\) on p.~\pageref{prof:missing-335}. Its normalized lift
exists and has to take one of the two values. We have excluded
the smaller, and the eigenline matrices on
p.~\pageref{prof:strict-coupling} give uniqueness for the larger.
Thus even for a pair of projective order-three generators with
product of order five, positivity alone leaves a genuine choice.

For an exact check, the program
\path{code/verify_strict_lifts.py} takes the generating pairs up
to the projective conjugacies of Section~\ref{prof:exceptional}.
For each surviving string it compares the product classes of all
nonidentity powers with the trace formula at each candidate root.
To reproduce the test, replace \(A,B\) in the phase of the trace
by \(iA,jB\), keeping \(\zeta\). The factor
\(4\zeta\sin A\sin B\) then acquires the two multipliers
\(\sin(iA)/\sin A,\sin(jB)/\sin B\). These are finite geometric
sums in the respective exponentials. All comparisons take place
in the field of \(120\)th roots of unity.

\paragraph{A common quotient for the maps.}\phantomsection
\label{prof:strict-map}%
The direction overleaf on scan~2 leads to a second question
on scan~3 \citep[K85-01, working list and maps]{IVClassNotes85}
\citep[items~2 and 22]{IVDossier85}. Take
\(L_2=\langle x,y,z\mid xyz=1\rangle\), free on \(x,y\).
An epimorphism to a finite group gives a regular map in the
three-colour convention by left multiplication on the group.
The ordered pair determines the third permutation. The action
is transitive, with right translations as its commuting regular
group. In particular any finite projective image gives such a
map. If the orders are \(m_i\) and the group has order \(d\),
each permutation has \(d/m_i\) cycles. The corresponding
connected cover of the sphere branched only over the three
marked values has
\(2-2g=d(\sum_i 1/m_i-1)\) by Riemann--Hurwitz.

For any specified finite family of these quotients \(q_j\),
the smallest marked quotient dominating them is
\[
             L_2\big/\bigcap_j\ker q_j .
\]
It is finite as the image of the diagonal map into the product.
The kernel of any common quotient mapping to all the given
ones compatibly lies in every \(\ker q_j\). This proves the
claimed minimality, as in \citet[\S5]{Jones2013} and the
tetrahedral construction on p.~\pageref{prof:step-common-quotient}.
An automorphism permuting the chosen kernels descends to it.
Thus one can impose stability under operations by adjoining
their translates when these form a finite family. For bounded
quotient orders this finiteness follows from finite generation.

The opening list also asks about ramification, the arithmetic
action, ordinary polygons and their permutations, and adds in
the margin the degeneracies through
\(D_\infty\times C_2\) in three positions and abelian images
\citep[scans~2--3]{GrothCote85}. For the three positions
and their common divisor test see \S\ref{cp:degeneration}.
These questions retain their own equivalences. The \(44\) on that leaf comes without an
enumeration. The \(47\) above count precisely the normalized
ordered linear pairs for the three exceptional projective
groups. Identifying the kernels, dividing by permutations, or
including the imprimitive pairs changes the counting problem.

\section{Product-one actions and exponent reductions}
\label{sec:prof-source-clauses}

Evaluation on a free basis gives the action on product-one triples.
The universal-property maps then describe the power factors and their
signed extension. Grothendieck gives the underlying action and
free-product constructions on archive pages~82--88 of cote~85
\citep{GrothCote85}.

\paragraph{The commutator convention.}
The commutator convention used above is \(C_-(A,B)=A^{-1}B^{-1}AB\),
whereas the earlier operations paper uses \(C_+(A,B)=ABA^{-1}B^{-1}\).
They are related by the exact identity
\[
C_+(A,B)=(AB)C_-(A,B)(AB)^{-1}.
\]
Consequently their \(H\)-conjugacy invariants \(e+dg\)
agree. For the seed pairs the two triples of coordinates are,
respectively, \((d,g,e)=(1,0,t)\) and \((0,1,t)\).
Conjugation by \(XY_t\), whose \((a,b)\)-coordinates are
\((1,1)\), sends the first to the second by the displayed
conjugation formula. This conjugation identifies the two invariant descriptions and their
seed coordinates. Both conventions therefore give the same orbit separation.

\paragraph{The discrete and profinite common quotients.}
Write \(K_0\) for the intersection of all epimorphism kernels
\(F_2\to A_4\), and \(K\) for the corresponding intersection
in \(F\). The restriction-extension bijection for finite targets
gives \(K_0=F_2\cap K\), interpreted as the inverse image under
the canonical completion map. Hence the induced map
\(F_2/K_0\to F/K\) is injective. The target embeds in the
finite product \(A_4^4\), so it is finite; the dense image of
\(F_2\) in that quotient is therefore surjective. This gives a
generator-preserving isomorphism of the two common quotients.

\paragraph{Which group acts?}\phantomsection\label{prof:source-action}
On sheet~82 (scan~83), Grothendieck starts with a group \(\Pi_0\)
on three letters with product one and writes \(\Omega_0\) for its
automorphism group. Several symbols in the Hom and outer automorphism
formulas on that sheet and the free basis formula on the next are
easy to confuse. We read the formulas by specifying the maps
\citep[scans~83--85]{GrothCote85}
\citep[scan~84, last display]{IVSigns85}
\citep[items 120, 122 and 133]{IVDossier85}.
The triple determines a homomorphism \emph{from} \(\Pi_0=F_2\).
It is this group that is free on any two peripheral letters.
Its automorphisms act on the right, and their outer classes act
on simultaneous conjugacy classes. The same distinction applies to
\(\widehat\Pi=F\) and its continuous automorphisms for finite targets.
The notation \(N\) here distinguishes the closed power subgroup
from \(E\), which also allows signed permutations.

\begin{proposition}[Product-one systems and the signed action]
\label{prop:prof-actions}
For a group \(G\), evaluation on \(x,y\) gives bijections
\[
 \begin{gathered}
 \operatorname{Hom}(F_2,G)\longrightarrow G^2
 \longrightarrow\{(a,b,c)\in G^3:abc=1\},\\
 \pi\longmapsto(\pi(x),\pi(y))
 \longmapsto(a,b,(ab)^{-1}).
 \end{gathered}
\]
They restrict to generating pairs and generating product-one triples.
For finite \(G\), restriction from continuous homomorphisms on
\(\widehat F_2\) is a bijection, also on epimorphisms. Precomposition
defines right automorphism actions on these sets. Inner automorphisms
act by simultaneous target conjugation; on epimorphisms their orbits
are exactly the simultaneous \(G\)-conjugacy orbits.

The signed substitutions \(s_\sigma\) define an embedded copy of
\(S_3\) in each of \(\operatorname{Aut}(F_2)\),
\(\operatorname{Aut}(\widehat F_2)\), and their outer groups.
Each pair of distinct peripheral generators is a basis. For every
such basis \(J\), the unit powers define an injective homomorphism
\[
 \rho^J:(\widehat{\mathbb Z}^{\times})^J
 \longrightarrow\operatorname{Aut}(\widehat F_2).
\]
For \(i\in J\), their covariance is exactly
\[
 s_\sigma\rho^J((u_i)_{i\in J})s_\sigma^{-1}
 =\rho^{\sigma J}((u_{\sigma^{-1}k})_{k\in\sigma J}).
\]
The corresponding assertion holds for the discrete signs. The
abstract groups generated by these operations, their outer images,
and the closed profinite groups each split as their power subgroup
semidirect the displayed \(S_3\).
\end{proposition}

\begin{proof}\label{prop:prof-actions:proof}
The inverse of the first bijection is the unique homomorphism
specified by the two generator images; the inverse of the second
forgets the forced third entry. The subgroup generated by the triple
equals that generated by its first two entries. A homomorphism into
a finite group has finite-index kernel, so its unique extension to
the profinite completion exists; restriction and extension are
inverse. A dense image in a finite group is the whole group, which
also proves the epimorphism assertion.

Define \(\pi\cdot\alpha=\pi\circ\alpha\). Associativity gives
\((\pi\cdot\alpha)\cdot\beta=\pi\cdot(\alpha\beta)\).
If \(c_g(t)=gtg^{-1}\), then
\(\pi\circ c_g=c_{\pi(g)}\circ\pi\). Surjectivity of
\(\pi\) realizes every target conjugator. For a general
homomorphism its inner orbit uses only \(\pi(F_2)\); nevertheless
the action descends to the quotient by all target conjugations,
since precomposition commutes with target conjugation. Thus the
outer action on that quotient is well-defined. It also descends
after quotienting by all target automorphisms. If a left permutation
representation is wanted, use
\(\alpha\mapsto[\pi\mapsto\pi\circ\alpha^{-1}]\).
Its image is the same permutation subgroup as the right action.

For every ordered pair of distinct indices, the missing peripheral
generator is solved from \(h_0h_1h_2=1\). Conversely \(x,y\)
are words in the retained pair; these two substitutions are inverse
by direct substitution into that relation. The pair is consequently
a free basis, in both the discrete and the profinite universal
property. Even permutations give cyclic rearrangements of the
product-one relation; odd permutations give the inverse of a cyclic
rearrangement in reversed order. All signed images therefore satisfy
the relation. Evaluation on each \(h_i\) gives
\(s_\sigma s_\tau=s_{\sigma\tau}\), hence the inverse is
\(s_{\sigma^{-1}}\). On the abelianization modulo \(2\),
the three peripheral generators are its three distinct nonzero
vectors. Their permutation is faithful. Since inner automorphisms
act trivially there, faithfulness persists in the outer group.

The homomorphism with generator images \(h_i^{u_i}\) has inverse
given by the exponents \(u_i^{-1}\) in the same basis. Composition
multiplies the respective exponents. Its abelianization is diagonal
in that basis, so identity forces every exponent to be \(1\).
This proves injectivity. Evaluation on \(h_{\sigma(i)}\)
proves the displayed covariance, because the two signed inversions
cancel around the unchanged exponent. In particular, conjugating the powers on a single
coordinate of one basis by the six signed permutations yields all
six coordinate groups, as suggested in the margin of scan~85
\citep{GrothCote85}. Power operations therefore generate a normal subgroup. Every unit is odd, so this subgroup
acts trivially modulo \(2\), while the signed \(S_3\) acts
faithfully. Generation and the trivial intersection give the asserted
semidirect decompositions for abstract groups and for outer images.
For closed groups the product with the finite \(S_3\) is a
finite union of closed cosets and hence already closed. This proves
the corresponding decomposition without replacing the abstract
generated subgroup by its closure.
\end{proof}

The free product calculation starts on scan~85 and continues on
scans~86--87 \citep{GrothCote85}. The point of the relation with
\((01)\) is that it pairs two independent coordinates of one basis.
Adding the relation with \((02)\) would destroy the action just
computed. For the presentation and its finite witness see
\citet[\S B.3, presentation theorem]{IVOpa85} and
\citet[Proposition~6.1 and Remark~6.2, pp.~13--14]{Operations2026}.

\begin{proposition}[The universal three-factor presentation]
\label{prop:prof-presentation}
For arbitrary abstract groups \(S,\gamma\), the projection
\(S*\gamma\to S\), equal to the identity on \(S\) and trivial
on \(\gamma\), is split and has kernel
\(\mathop{*}_{s\in S}s\gamma s^{-1}\), with the copies
indexed by \(S\) and their conjugation action specified by left
translation. Now let \(S=S_3\), and let \(\gamma\) be either \(\{\pm1\}\) or the abstract
group \(\widehat{\mathbb Z}^{\times}\), and let
\(\tau=(01)\in S_3\). In the free product
\(S_3*\gamma\), impose all relations
\[
 [u,\tau v\tau^{-1}]=1\qquad(u,v\in\gamma).
\]
The resulting group is canonically
\[
 \left(\mathop{*}_{J\subset\{0,1,2\},\ |J|=2}
       \gamma^J\right)\rtimes S_3.
\]
Here \(S_3\) permutes the basis labels and their entries. The
projection to \(S_3\) has as its kernel the indicated free product.
Before the commuting relations its kernel is the free product of
six copies of \(\gamma\), indexed by \(S_3\). Both assertions
hold for free profinite products and continuous maps when
\(\gamma=\widehat{\mathbb Z}^{\times}\) is profinite.
Mapping the entry labeled \((J,i)\) to the power on \(h_i\)
in the basis \(J\) gives the universal surjections onto the actual
elementary groups. Their kernels are nontrivial.
\end{proposition}

\begin{proof}\label{prop:prof-presentation:proof}
For the first assertion put \(K=*_{s\in S}\gamma_s\), with the left-translation
action of \(S\) on its factors. Define a homomorphism
\(K\rtimes S\to S*\gamma\) by
\(u_s\mapsto sus^{-1}\) and by the identity on \(S\).
The action relation is respected. Conversely the free-product
universal property sends \(S\) to its semidirect factor and
\(\gamma\) to \(\gamma_1\). Each composition is the
identity on the displayed generators. These are inverse
homomorphisms, and the map to \(S\) becomes the semidirect
projection with kernel \(K\).

Now take \(S=S_3\). The new relations and their conjugates state exactly that
\(\gamma_s\) commutes elementwise with \(\gamma_{s\tau}\)
for every \(s\). The six indices are partitioned into the three
pairs \(\{s,s\tau\}\). The universal group for two commuting
copies is their direct product: multiplication defines the map from
the direct product, and the coordinate embeddings define its inverse.
No relation joins different pairs. The universal properties thus
give the free product of these three direct products. The explicit
identification sends an index \(s\) to the slot
\[
 (J,i)=(\{s(0),s(1)\},s(0)).
\]
Right multiplication by \(\tau\) exchanges the two entries of
the same \(J\); left multiplication by \(S_3\) is precisely
the asserted permutation action. The same inverse maps are
continuous in the profinite universal properties. Their compositions
are the identity on all generating factors and therefore on their
closed generated groups. This proves the continuous assertion as well.

The action proposition makes every prescribed relation valid for
the power substitutions. In the abstract setting their images
generate the indicated abstract groups. In the profinite setting
the image is compact, hence closed, and contains all generating
factors, so its image is the indicated closed group. The nontrivial
kernel word and its finite \(S_4\) witness were proved in
Section~\ref{sec:prof-relations}. In particular the
continuous maps have the exact codomains
\(\mathcal P\twoheadrightarrow N\) and
\(\mathcal P\rtimes S_3\twoheadrightarrow E\), where
\(\mathcal P\) is the three-factor free profinite product.
The image of \(\mathcal P\) alone has index
\(6\) in \(E\). Every one of its generators fixes the
abelianization modulo \(2\), whereas \(s_{(01)}\) exchanges
the two standard vectors there. The target \((\mathbb Z/2)^2\)
therefore separates the two images. To obtain all of \(E\),
one must include the signed permutations.
\end{proof}

\paragraph{A relation of length four.}\phantomsection\label{prof:four-word}
A four-syllable relation gives a second finite witness.
Let \(a'\) invert \(h_2\) while fixing \(h_1\), and
let \(b'\) invert both \(h_0,h_1\). Their substitutions are
\[
a'=(y^{-1}x^{-1}y^{-1},y),\qquad b'=(x^{-1},y^{-1}).
\]
Here \(b'\) is a product of two coordinate inversions,
so the commuting criterion for single inversions does not exclude
this pair. Both compositions have images \((yxy,y^{-1})\), so
\(a'b'a'b'\) acts trivially. Its four alternating nonidentity
syllables belong to two distinct free-product factors. To verify
nontriviality also profinitely, send the \(h_2\)-coordinate of
the \(\{1,2\}\) factor, through its sign modulo \(3\), to
\((13)\), and the \(h_0\)-coordinate of the \(\{0,1\}\) factor to
\((12)(34)\); send all other coordinates to the identity.
The within-factor images commute, so these are well-defined
factor homomorphisms. Their two displayed images multiply to a
\(4\)-cycle. The relation word therefore maps to its square
\((13)(24)\ne1\). This proves the shorter relation and its finite detection. The
six-syllable relation above has its own displayed substitution and
finite quotient.

\begin{proposition}[All finite-exponent and forced-coordinate clauses]
\label{prop:prof-finite-exponents}
Let \(G\) be finite of exponent dividing \(n\).
In the elementary action on generating triples of \(G\), each
power factor acts through \(((\mathbb Z/n)^\times)^2\).
The full action is generated by these three images together with
the signed permutations. Equality with the discrete
elementary image for every such target holds exactly for
\[
n\in\{1,2,3,4,6\}.
\]
The finite groups
\(A_4,S_4,A_5,S_5\) have the following exponents and unit groups:
\[
\begin{array}{c|c|c}
 G&\exp(G)&(\mathbb Z/\exp(G))^\times\\\hline
 A_4&6&C_2\\
 S_4&12&C_2^2\\
 A_5&30&C_2\times C_4\\
 S_5&60&C_2^2\times C_4.
\end{array}
\]
The involution formulas and the commuting-pair assertion hold in
both free groups. For arbitrary unit exponents the third coordinate
is always forced by the product-one relation; in particular retaining
\((h_1,h_2)\) with powers \((u,v)\) gives
\[
 h_0\longmapsto h_2^{-v}h_1^{-u}.
\]
\end{proposition}

\begin{proof}\label{prop:prof-finite-exponents:proof}
On \(G\) a power depends only on its residue modulo \(n\).
The three resulting power maps need not commute across bases.
They give an action of the free product of the three finite unit
groups with two coordinates each, extended by the signed \(S_3\)
as in Proposition~\ref{prop:prof-presentation}
\citep[Proposition~6.4, p.~15]{Operations2026}. The
criterion and its counterexample \((\mathbb Z/n)^2\) were
proved in Section~\ref{sec:prof-relations}. To spell
out the small totient step, \(\varphi(n)\leq2\) forces every
prime divisor to satisfy \(p-1\leq2\), so only \(2,3\)
occur. Their powers satisfy \(a\leq2\) in \(2^a\) and
\(b\leq1\) in \(3^b\). The combination \(2^2\cdot3\)
has totient \(4\), and every other candidate gives exactly
\(1,2,3,4,6\). At \(n=1\) the unit group and the action
are trivial, as the statement requires.

An element's order in a symmetric group is the least common
multiple of its disjoint cycle lengths. In \(A_4\) the nonidentity
orders are \(2,3\); in \(S_4\) they are \(2,3,4\);
in \(A_5\) they are \(2,3,5\); and in \(S_5\) they
are \(2,3,4,5,6\). Their least common multiples give the
displayed exponents. The Chinese remainder isomorphisms give
\[
 U_6\cong U_3,\quad U_{12}\cong U_4\times U_3,\quad
 U_{30}\cong U_3\times U_5,\quad
 U_{60}\cong U_4\times U_3\times U_5,
\]
where \(U_r=(\mathbb Z/r)^\times\). Both \(U_3,U_4\)
are cyclic of order \(2\), and \(2\) generates \(U_5\)
with powers \(1,2,4,3\). This proves every group in the table
by its actual reduction maps.

The comparison on \((\mathbb Z/3)^2\) in the proof of
Proposition~\ref{prop:prof-six} (p.~\pageref{prof:step-inversions})
works in both free groups. For general exponents,
\(h_0'h_1^u h_2^v=1\) gives \(h_0'=(h_1^u h_2^v)^{-1}\).
Cyclically permuting the three entries gives the other two formulas.
\end{proof}

\paragraph{The last subscript on sheet 83.}\phantomsection
\label{prof:source-index}
In the middle row on scan~84 the last subscript looks like a second
\(2\) \citep[sheet~83]{GrothCote85}. The two readings are recorded
in \citet[scan~84, line~41]{IVSigns85} and
\citet[item 132]{IVDossier85}. The French and English transcriptions
consulted here both give \(\ell_2^{-v}\ell_1^{-u}\) after the change
of exponents to \(u,v\). The calculation decides the formula independently of that
reading \citep[after Proposition~6.3, p.~13]{IVOpsFour}.
Indeed, at \(u=v=1\) the repeated index would give
\(h_2^{-2}\), with vector \((2,2)\) in the abelianization.
The identity operation must give \(h_0\), with vector \((1,0)\).
Even reduction modulo \(3\) distinguishes these vectors.

\paragraph{Generation used in the level-three calculation.}
The order bound in the level-three proof requires only generation
and actual matrix relations, not completeness of a presentation.
For
\(S=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\)
and
\(U=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\),
left multiplication by powers of \(U\) adds multiples of the
second row to the first, and \(S\) exchanges the two rows with
one sign. The Euclidean algorithm reduces the primitive first
column of any matrix in \(\operatorname{SL}_2(\mathbb Z)\)
to \((1,0)^t\), using \(S^2=-I\) to remove a final sign.
The remaining determinant-one matrix is a power of \(U\).
Thus \(S,U\) generate. Direct multiplication verifies
\(S^4=1\), centrality of \(S^2\), and
\((SU)^3=S^2\). The quotient by the normal closure of
\(U^3\) is therefore a quotient of the finite abstract group
bounded by the coset calculation in the proof of
Lemma~\ref{lem:prof-level3} (p.~\pageref{lem:prof-level3:proof}).
Reduction onto the group of order \(24\) forces equality.
This gives the exact kernel argument using only the verified
relations and the displayed Euclidean generation.

\paragraph{Which six operations?}\phantomsection\label{prof:map-hypermap}%
For an ordinary map the two end changes of a flag commute.
Together they generate a Klein four-group in the universal flag
group \(C_2^2*C_2\). Permuting its three nonidentity elements
and fixing the middle change gives the six operations of
Jones and Thornton \citep[abstract]{IVJonesThornton1983}
\citep[\S3, pp.~47--48]{Jones1985}. For their action on faces
and Petrie circuits see page~\pageref{arith:par-petrie}.

In an oriented hypermap, the vertex and edge rotations instead
give the two free generators \(x,y\)
\citep[\S\S5--6, pp.~50--52]{Jones1985}.
For a regular action with abstract group \(G\), the choice of
an identification of the quotient with \(G\) gives a generating
pair. Conjugating both entries forgets the inner marking.
Forgetting the identification altogether leaves just the kernel
of \(F_2\twoheadrightarrow G\), since two epimorphisms with that
kernel induce two isomorphisms from the same quotient. The
discrete orbits on these kernels are the \(T_2\)-systems
\citep[\S7]{Jones2013}. The following reduction compares the
operation groups. It does not impose the map relation on an
arbitrary generating pair.

\begin{proposition}[The exact reduction between the classical operation groups]
\label{prop:prof-classical-reduction}
The homomorphism
\[
 \operatorname{Out}(F_2)=\operatorname{GL}_2(\mathbb Z)
 \longrightarrow\operatorname{GL}_2(\mathbb F_2)
 \longrightarrow S_3
\]
given by reduction and permutation of the three nonzero vectors is
surjective and split by the signed permutations. Its kernel is
infinite. This relates the oriented-hypermap operation group in
Jones, Section~6 \citep[pp.~51--52]{Jones1985}, to the map operation group in his Section~3 \citep[pp.~47--48]{Jones1985},
which he identifies with \(\operatorname{Aut}(C_2^2)\).
\end{proposition}

\begin{proof}\label{prop:prof-classical-reduction:proof}
Nielsen's abelianization and inner-kernel theorem gives the first
isomorphism. The mod-two calculation in the action proposition
gives the second isomorphism and the signed section. The matrices
\[
 \begin{pmatrix}1&2k\\0&1\end{pmatrix},\qquad k\in\mathbb Z,
\]
are pairwise distinct elements of its kernel. Finally an
automorphism of \(C_2^2\) is exactly an invertible linear
transformation of its \(\mathbb F_2\)-vector space, and it
permutes precisely those same three nonzero vectors. These explicit
maps prove the asserted relationship of the group descriptions.
\end{proof}

\paragraph{Losing the edge involution.}\phantomsection\label{prof:edge-order}%
The comparison with maps has two useful tests
\citep[\S B.3, corollary on map operations]{IVOpa85}.
Take \(A=(123)\) and \(B=(12)(34)\) in \(A_4\), composing
from right to left. The three conjugates of \(B\) by powers of
\(A\) exhaust the nonidentity elements of the normal four-group,
so \(A,B\) generate. Their ordered type is \((3,2,3)\).
The substitution \(y\mapsto xy\) fixing \(x\) takes this pair
to \((A,AB)\). Now \(AB=(134)\) and \(A^2B=(234)\).
Thus the new type is \((3,3,3)\). The edge rotation has lost
the relation \(y^2=1\) required for a map. This also explains
why the signed permutations alone cannot give every operation
on oriented hypermaps. They preserve the unordered type.

\paragraph{A unit power visible modulo five.}\phantomsection
\label{prof:five-operation}%
For \(G=(\mathbb Z/5)^2\) take the generating pair as the
columns of a matrix. There are \(24\cdot20=480\) bases. The
discrete orbit of the identity consists of the \(240\) matrices
of determinant \(1\) or \(-1\). Indeed, elementary row additions
generate \(\operatorname{SL}_2(\mathbb F_5)\) by elimination
and lift to integral ones. A single sign change gives the other
fiber, and the four determinant fibers have equal size.
Choose \(u\in\widehat{\mathbb Z}^{\times}\) with \(5\)-adic
component \(2\) and every other component \(1\). Raising just
the first basis element to \(u\) gives
\(\operatorname{diag}(2,1)\). This lies outside the discrete
orbit even after simultaneous conjugation, which here is trivial.
Forgetting the identification with \(G\) would erase the test,
since \(\operatorname{Aut}(G)\) is transitive on bases. The
order-\(256\) example of Theorem~\ref{thm:prof-index} detects the
further passage from elementary to arbitrary profinite operations.

\begin{remark}[Conventions in the tetrahedral actions]
\label{rem:prof-action-conventions}
In the identification of inner classes with \((r,s)\), treat this
pair as a row vector. If the columns of \(M\) record the
abelianized images of \(x,y\), precomposition sends the row to
\((r,s)M\). This is the natural right linear action. The left
permutation representation sends it to \((r,s)M^{-1}\), as
specified in the action proposition. Passage to its one-dimensional
span gives the projective action. Thus both convention choices
give the same actual permutation subgroups; the correspondence is
given by inversion of the acting automorphism, with no silent
change in the composition convention.
\end{remark}

\begin{proof}\label{rem:prof-action-conventions:proof}
For the quotient homomorphism \(q:F_2\to C_3\), the row of
\(q\circ\alpha\) is the row of \(q\) multiplied by the
column matrix of \(\alpha\). Replacing \(\alpha\) by
\(\alpha^{-1}\) gives the left action and its displayed inverse
matrix. Since inversion is a bijection on the acting group, these
formulas have the same set of permutations. Taking the span of each
nonzero row commutes with both formulas, proving the projective claim.
\end{proof}

\section{The center through finite graph covers}
\label{sec:prof-center}

The question mark above the first arrow in the lower row on
sheet~82 concerns the kernel of conjugation
\citep[scan~83]{GrothCote85}
\citep[K85-06, scan~83, line~32]{IVSigns85}
\citep[item~121]{IVDossier85}. In our notation the row is
\begin{equation*}
 1\longrightarrow F
 \xrightarrow{\ g\mapsto (a\mapsto gag^{-1})\ }
 \operatorname{Aut}(F)\longrightarrow
 \operatorname{Out}(F)\longrightarrow 1.
\end{equation*}
The kernel at \(F\) is \(Z(F)\). Injectivity of
\(F_2\to F\) would answer a different question.
The proof below detects a central element by passing from
each finite quotient to a larger one. For the subgroup of the
cover, its deck action and a free basis from a spanning tree see
\citet[Proposition~1.31, p.~61, Propositions~1.39--1.40,
pp.~71--72, and Proposition~1A.2, pp.~84--85]{Hatcher2002}.

\begin{lemma}[A faithful finite cover and the profinite center]\label{lem:prof-center}

For every finite epimorphism \(q:F_2\twoheadrightarrow G\),
with \(N=\ker q\), and every prime \(p\nmid|G|\), the
finite quotient \(P=F_2/[N,N]N^p\) has order
\(|G|p^{|G|+1}\). The conjugation action of \(G\) on
\(N/[N,N]N^p\) is faithful, so \(Z(P)\) maps trivially
to \(G\). Consequently \(Z(\widehat F_2)=1\), and the
canonical map \(\widehat F_2\to\operatorname{Inn}(\widehat F_2)\)
is injective.
\end{lemma}

\begin{proof}\label{lem:prof-center:proof}
Let \(F_2=\langle x,y\rangle\), let
\(q:F_2\twoheadrightarrow G\) be a finite quotient, and put
\(N=\ker q\). Choose a prime \(p\) not dividing \(|G|\).
Form the directed graph \(X\) with vertex set \(G\) and,
for every \(v\in G\), one edge labeled \(x\) from \(v\)
to \(vq(x)\), and one edge labeled \(y\) from \(v\)
to \(vq(y)\). We retain the two labeled edges even when their
endpoints coincide. Forgetting the vertex label gives a graph
cover of the two-petalled rose. It is connected because the two
images generate \(G\).

A based path at \(1\) has an edge-label word in \(x,y\)
and their inverses. It is closed exactly when that word lies in
\(N\); cancelling a traversed edge and its inverse is precisely
free reduction. This identifies \(\pi_1(X,1)\) with \(N\).
Contracting a spanning tree leaves a rose with
\[
2|G|-(|G|-1)=|G|+1
\]
loops. The fundamental loops belonging to its remaining edges
are therefore a free basis of \(N\), and reduction of their
integer winding coefficients modulo \(p\) identifies
\[
A=N/[N,N]N^p\cong H_1(X;\mathbb F_p)
  \cong\mathbb F_p^{\,|G|+1}.
\]
The subgroup \([N,N]N^p\) is characteristic in \(N\) and
hence normal in \(F_2\). Thus
\[
P=F_2/[N,N]N^p
\]
is a finite extension of \(G\) by \(A\), of order
\(|G|p^{|G|+1}\).

Left multiplication by \(G\) acts on the graph, preserving
edge labels. Its homology action is the conjugation action on
\(A\). More explicitly, choose a word \(t\) with
\(q(t)=g\). A based loop labeled \(n\in N\), translated
by \(g\), becomes a loop based at \(g\) with the same labels.
Transporting it to the base point along the path labeled \(t\)
gives the word \(tnt^{-1}\). A different path changes this
by conjugation inside \(N\), which is trivial on \(A\).
This gives the exact equality of the two actions.

The cellular chain sequence of the connected graph gives an
exact sequence of \(\mathbb F_p[G]\)-modules
\[
0\longrightarrow A\longrightarrow\mathbb F_p[G]^2
 \longrightarrow\mathbb F_p[G]
 \longrightarrow\mathbb F_p\longrightarrow0,
\]
where the last map is augmentation and \(G\) acts trivially
on the final one-dimensional space. Trace is additive on a
short exact sequence of invariant finite-dimensional spaces:
a basis adapted to the subspace makes each matrix block
triangular. Applying that observation twice gives
\[
\operatorname{tr}(g\mid A)
 =2\operatorname{tr}(g\mid\mathbb F_p[G])
  -\operatorname{tr}(g\mid\mathbb F_p[G])+1.
\]
For \(g\ne1\), its left multiplication has no fixed point
on the basis \(G\), so the trace on the regular module is
zero. Hence \(\operatorname{tr}(g\mid A)=1\). An identity
action on \(A\), however, would have trace \(|G|+1\),
which differs from \(1\) in \(\mathbb F_p\) because
\(p\nmid|G|\). No nonidentity element of \(G\) acts
trivially on \(A\). This proves faithfulness without a
semisimplicity assumption or a cancellation of module summands.

The conjugation action of any element of \(P\) on its normal
abelian subgroup \(A\) depends only on its image in \(G\).
If the element is central in \(P\), that action is the identity;
faithfulness therefore shows that its image in \(G\) is \(1\).

Finally let \(F=\widehat F_2\) and \(z\in Z(F)\). For
any continuous epimorphism \(\pi:F\twoheadrightarrow G\)
onto a finite group, its restriction to the dense subgroup
\(F_2\) is an epimorphism. Apply the construction above to
this restriction. The natural map \(F_2\to P\) extends
continuously to an epimorphism \(F\to P\); its composite
with \(P\to G\) is \(\pi\), since the two maps agree on
the dense subgroup. The image of \(z\) is central in \(P\),
so its image \(\pi(z)\) in \(G\) is trivial. All finite
continuous quotients separate points of a profinite group.
Consequently \(z=1\), proving
\[
Z(\widehat F_2)=1.
\]

\end{proof}

There is also a direct application of
\citet[Propositions~(1.1)(i) and (1.11), pp.~142, 146]{Tamagawa1997}.
Take the projective line minus three points over an algebraically
closed field of characteristic zero and take all finite groups
as the quotient class. The geometric fundamental group is then
the full profinite completion of \(\Pi_{0,3}\). It is nonabelian
(it maps onto \(S_3\)), and the class contains the cyclic group
of order \(\ell\) for every prime \(\ell\). These are the
hypotheses needed here for the center assertion. In characteristic
zero Tamagawa invokes Nakamura's Corollary~(1.3.4)
\citep[p.~146, reference {[Nakamura3]} on p.~193]{Tamagawa1997}.
The exact
identification for \((g,n)=(0,3)\) sends
\(\gamma_1\mapsto x\), \(\gamma_2\mapsto y\), and
\(\gamma_3\mapsto(xy)^{-1}\); its inverse sends \(x,y\)
to \(\gamma_1,\gamma_2\). These mutually inverse maps extend
to the profinite completions. The finite graph-cover calculation also gives the order of the
detecting extension and a faithful relation-module action.

\section{Finite certificates and remaining questions}

\begin{remark}[Exact finite orbits]\label{rem:prof-orbit-refinement}
The group \(H\) has \(24576\) ordered generating pairs. Its
discrete and profinite elementary actions have the same two
orbits, each of size \(12288\). They are the fibers of
\(\iota\). The affine
model of \(A_4\) gives the faithful elementary image orders
\(110592,48,24\) on pairs, inner classes and target-automorphism
classes, respectively. The common quotient has order \(2304\),
derived subgroup of order \(256\), and trivial center.
\end{remark}

\begin{proof}[Reduction and finite checks]\label{rem:prof-orbit-refinement:proof}
\phantomsection\label{prof:step-reduction}%
\emph{Reduction to two representatives.}
The count in \citet[Remark~4.4]{Operations2026,IVOpsFour}
comes from enumeration. For the discrete orbit criterion we use the reduction in
\citep[\texttt{Orbits}, \texttt{plan\_spec}, \texttt{conj\_region}
and \texttt{reach\_iff\_iota}]{HuaLean109}.

Write the two images in \(H/D\) as rows over \(\mathbb Z/4\).
The matrix is invertible modulo \(2\). Swap the rows if necessary
to put an odd entry first, and negate that row if the entry is
\(3\). Clear the first entry of the second row by addition.
The remaining pivot is again odd, so a sign and a row addition
finish the reduction. Each step lifts to a Nielsen move or its
iterate. In the coordinate order \(a,b,c,d,e,f,g,h\), the pair
now has the form
\[
 A=(1,0,0,d,e,f,g,0),\qquad B=(0,1,0,d',e',f',g',0).
\]
To conjugate it to \((X,Y_t)\), solve \(MA=XM\) and
\(MB=Y_tM\). The first equation fixes the \(b,f,g,h\)
coordinates of \(M\) once its \(a\) is known. The second gives
\(a=f'\) and determines \(c,d,t\). The central entry is free.
Setting it to zero gives
\[
\begin{aligned}
 M&=(f', f, f'+d', f'g'+e', 0, ff'+d, gf'+e, g),\\
 t&=g'+ff'+d .
\end{aligned}
\]
Since \(A,B\) generate \(H\), a word in them represents \(M\).
Conjugation by that word lifts to an inner automorphism of \(F_2\),
which belongs to \(E_0\). Thus every pair reaches a seed by discrete
moves. Lemma~\ref{lem:prof-invariant} forces its subscript to be
the original invariant and keeps the two seeds apart even under \(E\).

There are \(6\cdot 2^4=96\) ordered bases of \(C_4^2\), by lifting
the four entries of a basis matrix modulo \(2\). Above any fixed
basis, use the same sequence of Nielsen moves on all lifts.
This gives a bijection to the \(2^8\) displayed pairs above the
standard basis. Exactly half have either value of \(t\), since
\(g'\) occurs once and is free. Each orbit therefore has
\(96\cdot128=12288\) elements. For a direct interchange of the
fibers see \citep[\texttt{Orbits}, \texttt{flipFibre} and
\texttt{card\_generating\_iota}]{HuaLean109}.

\emph{Enumeration.}
Breadth-first closure from the two seeds under first inversion,
the signed swap and cyclic rotation gives disjoint lists of
\(12288\) pairs each. Together they exhaust the \(6\cdot64^2\)
generating pairs of Lemma~\ref{lem:prof-seeds}. Cubing the first
entry leaves each list invariant. Since \(-1,3\) generate the units
modulo \(8\), conjugating by signed permutations supplies all the
power operations in all three bases. The program
\texttt{code/verify\_matrix\_pairs.py} also checks every pair of
unit residues in each basis, the change of commutator convention
and the displayed conjugator. The calculation of the two orbits in
\citet[\S B.3]{IVOpa85} uses Nielsen moves and cubing. The matrix
verification program and the exposition of the reduction here are
by GPT-6.3 Astra (OpenAI), effort Ultra.

The tetrahedral calculation uses the affine model
\(A_4=(\mathbb F_4,+)\rtimes\langle\zeta\rangle\).
The explicit permutation map is
\[
(a,r)\longmapsto [z\longmapsto a+\zeta^r z].
\]
It is injective: evaluation at \(0\) gives \(a\), and evaluation
at \(1\) then gives \(\zeta^r\). Every nonzero translation is
a double transposition of the four field elements; multiplication
by \(\zeta\) is a three-cycle. The image therefore lies in the
even permutations, and its order \(12\) makes it that whole group.
This map transfers the coordinate pairs and all three operation
permutations to the even-permutation model.

Enumeration gives all \(96\) generating pairs, their eight inner
classes and four classes under all target automorphisms.
Schreier--Sims in SymPy computes the three permutation-group orders:
\[
110592,\qquad48,\qquad24.
\] Multiplication in their fourfold quotient
gives order \(2304\), derived order \(256\), and center order
\(1\). These agree with the displayed structural proofs. For a more detailed check, fix in turn the four pairs
\[
\bigl((0,1),(1,0)\bigr),\quad \bigl((0,1),(1,1)\bigr),\quad
\bigl((0,1),(1,2)\bigr),\quad \bigl((1,0),(0,1)\bigr).
\]
Their successive orbit sizes under the preceding stabilizers are
\(96,72,4,4\). The stabilizer orders are \(1152,16,4,1\)
\citep[Proposition~5.1]{IVOpsTwo}. For the full group, the first
stabilizer has order \(10368\). In fact the elementary group is
already transitive, and the full group has nine times its order.

The program \texttt{code/verify\_tetrahedral.py} by GPT-6.3 Astra
(OpenAI), effort Ultra, implements the comparison of
\citet[finite check]{IVTetra85}. Each epimorphism is a chosen
projection followed by a target automorphism. This gives
\(4\cdot24\) distinct maps. On these, adjoining the two independent
diagonals just described gives the same permutation group of order
\(995328\) as using the translations in \(I\), the four scalar
factors and the linear action on \(W\). In Fourier coordinates a
linear map \(g\) reads the coordinate at \(\ell_i\circ g\), squaring
its value if this character is the negative of the chosen one.
The program also checks the two Nielsen cubes and the ordered types
on page~\pageref{prof:step-types} for each generating pair.
\end{proof}

The program \texttt{code/verify\_peripheral.py} checks the six
substitutions, their conjugates, the fifteen unordered pairs, the
two orders of composition on the tetrahedron and the small exponent
table. The comparison of readings, stabilizer calculation and this
program are by GPT-6.3 Astra (OpenAI), effort Ultra.

\subsection*{Remaining kernel and geometric questions}
\phantomsection\label{prof:questions}
The question of scans~87--88 concerns both the image and the kernel
\citep{GrothCote85}. Proposition~\ref{prop:prof-discrete} and
Theorem~\ref{thm:prof-index} settle the image question.
The explicit relations prove nontriviality of the universal kernels
but do not determine those entire kernels. For complex
projective conjugacy see Section~\ref{prof:exceptional}.
Its count of \(38\) icosahedral classes concerns a different
action from the elementary permutations of the \(96\) actual
tetrahedral systems in Theorem~\ref{thm:prof-A4}. On sheet~92 the triple
\((\rho_f,\rho_s^{-1},\,?)\) has a unique completion
\(\rho_s\rho_f^{-1}\) in the third place. This follows by inverting
the ordered product. The adjacent empty brace for \(\tau[r]\)
presents a different problem. The sheet supplies no list of cases
and the product relation does not determine one. The completion
of the triple is a reconstruction. The case distinction remains
unresolved \citep[scans~92--94]{GrothCote85}
\citep[item 141]{IVDossier85}.
\section{Chern classes of finite regular representations}
\label{crg:sec-regular-representations}

The regular representation of a cyclic group splits into its
characters. Their first Chern classes determine the exact sign
of its highest nonzero Chern class. Restriction then detects
nonzero classes for every finite group whose order is divisible
by that prime. Cote~97, scan~5, folio~4, gives this
argument but drops the sign and, in its final restricted class,
the multiplicity of the representation
\citep[scan~5, folio~4]{GrothCote97}.

For a finite group \(G\), write \(r_G=\mathbb C[G]\)
for its complex left regular representation, and write
\(Nr_G\) for a direct sum of \(N\) copies. Chern classes
are those of the associated bundle over \(BG\), with
\(c_j\) in cohomological degree \(2j\).

\begin{proposition}[The sign and the multiplicity in regular Chern classes]
\label{crg:prop-regular-chern}
Let \(H=C_p=\langle t\rangle\), where \(p\) is prime,
and let \(\xi\) be the first Chern class of the character
\(t\mapsto\exp(2\pi i/p)\). Then
\[
 H^*(BH;\mathbb Z)=\mathbb Z[\xi]/(p\xi),
 \qquad \deg\xi=2,
 \qquad c(r_H)=1-\xi^{p-1}.
\]
For every \(N\geq1\),
\[
 c(Nr_H)=(1-\xi^{p-1})^N,
 \qquad
 c_{N(p-1)}(Nr_H)=(-1)^N\xi^{N(p-1)}\ne0.
\]
All \(c_j(Nr_H)\) with \(j>N(p-1)\) vanish.

Let now \(G\) be any finite group of order \(n\) divisible
by \(p\), let \(H\subset G\) have order \(p\), and put
\(n'=n/p\), \(M=Nn'\). Then restriction gives
\[
 \left.Nr_G\right|_H\simeq Mr_H,
 \qquad
 \operatorname{res}_H^G c_{M(p-1)}(Nr_G)
     =(-1)^M\xi^{M(p-1)}\ne0.
\]
Consequently
\[
 H^{2Nn'(p-1)}(BG;\mathbb Z)\otimes_{\mathbb Z}\mathbb Z_{(p)}
 \ne0\qquad(N\geq1).
\]
\end{proposition}

\begin{proof}
\label{crg:proof-regular-chern}
We specify the cyclic cohomology generator, the representation
isomorphisms, and the restriction map before multiplying the
Chern factors.

Put \(R=\mathbb Z[H]\) and
\(\mathcal N=1+t+\cdots+t^{p-1}\). The two-periodic free
resolution of the trivial \(R\)-module is
\[
 \cdots\xrightarrow{t-1}R\xrightarrow{\mathcal N}R
 \xrightarrow{t-1}R\xrightarrow{\mathcal N}R
 \xrightarrow{t-1}R\xrightarrow{\varepsilon}\mathbb Z\to0.
\]
Here \(\varepsilon\) sums the coefficients.
Multiplication by \(\mathcal N\) sends a group-ring element
to its coefficient sum times \(\mathcal N\). Its kernel
is therefore the augmentation ideal, which is the image of
\(t-1\): differences of consecutive coefficients express
every vector with coefficient sum zero. The kernel of
\(t-1\) consists of the equal-coefficient vectors, exactly
the multiples of \(\mathcal N\). This proves exactness.
Applying \(\operatorname{Hom}_R(-,\mathbb Z)\) gives
alternating differentials zero and multiplication by \(p\).
Thus \(H^0=\mathbb Z\), every positive even group is
\(\mathbb Z/p\mathbb Z\), and every odd group is zero.

The degree-two generator has a lift to this resolution
which is the identity from degree \(j+2\) to degree \(j\)
for every \(j\geq0\). It commutes with the differentials
because they have period two. Multiplication in the
resolution model is composition of these degree-shift lifts.
Its \(a\)-fold composite is the identity shift by \(2a\),
which represents the generator in degree \(2a\).
This verifies the powers and the ring multiplication, giving
the ring \(\mathbb Z[\xi]/(p\xi)\) once the Chern generator
is identified.

For that identification, lift the phase of the character
on \(t^i\), \(0\leq i<p\), to the real number \(i/p\).
The integer cocycle computing its first Chern class by the
exponential sequence is
\[
 a(t^i,t^j)=\left\lfloor\frac{i+j}{p}\right\rfloor.
\]
It is the difference of the two lifted phases and the lift
of their product. In the normalized bar resolution, the
map from the periodic resolution sends its degree-one
generator to \([t]\), and its degree-two generator to
\(\sum_{j=0}^{p-1}[t^j\mid t]\).
The boundary of this sum is \(\mathcal N[t]\): the terms
\(-[t^{j+1}]+[t^j]\) cancel, with the identity terms zero
in the normalized bar complex. Thus this is a comparison
map through degree two. Evaluating the cocycle on it gives
\[
 \sum_{j=0}^{p-1}\left\lfloor\frac{j+1}{p}\right\rfloor=1.
\]
The Chern class is therefore the degree-two generator used
above, and every positive power of it is nonzero.
The character \(t\mapsto\exp(2\pi i\lambda/p)\)
has first Chern class \(\lambda\xi\), since its phase
is the \(\lambda\)-fold sum of the first phase and the
exponential connecting map is additive.

Let \(\zeta=\exp(2\pi i/p)\), and let \(e_j\),
\(0\leq j<p\), be the regular basis, with
\(t e_j=e_{j+1}\), indices modulo \(p\). The inverse
Fourier transformations are
\[
 v_\lambda=\sum_{j=0}^{p-1}\zeta^{-\lambda j}e_j,
 \qquad
 e_j=\frac1p\sum_{\lambda=0}^{p-1}\zeta^{\lambda j}v_\lambda.
\]
The geometric sum \(\sum_\lambda\zeta^{\lambda(j-k)}\)
equals \(p\) for \(j=k\) and zero otherwise, proving
both inverse identities. Directly,
\(t v_\lambda=\zeta^\lambda v_\lambda\).
These maps therefore identify \(r_H\) with the direct
sum of all its characters. The total Chern class of that
sum of line bundles is
\[
 c(r_H)=\prod_{\lambda\in\mathbb F_p}(1+\lambda\xi).
\]

In \(\mathbb F_p[X]\), the product over nonzero
\(\lambda\) has as its roots every nonzero field element,
has degree \(p-1\), and has constant coefficient one.
It is consequently \(1-X^{p-1}\): both polynomials have
exactly those roots, and their constant coefficients fix
the scalar multiple. Since \(p\xi=0\), equality of the
positive-degree coefficients modulo \(p\) is equality
after substituting \(\xi\) in integral cohomology.
This proves \(c(r_H)=1-\xi^{p-1}\). In particular the
product of the nonzero residues is \(-1\), including
\(p=2\), where the two signs agree. Direct sums give
\(c(Nr_H)=c(r_H)^N\), whose highest term has the
stated index and coefficient. Its nonvanishing follows
from the cohomology calculation.

For the restriction, choose representatives \(g_a\) for
the left \(H\)-orbits \(Hg_a\) in \(G\). The map
\[
 \bigoplus_a\mathbb C[H]\longrightarrow\mathbb C[G],
 \qquad e_h\text{ in summand }a\longmapsto e_{hg_a}
\]
is \(H\)-equivariant and is bijective on the displayed
bases. Its inverse reads the unique expression \(hg_a\).
There are \(n'\) summands. Taking \(N\) copies gives
the representation isomorphism in the statement.

The cohomology restriction is pullback along
\(EG/H\to EG/G\), where a contractible free \(G\)-space
\(EG\) is also a free \(H\)-space. The associated bundle
for a \(G\)-representation \(V\) pulls back to the
bundle for its restriction. Explicitly, the comparison is
\[
 [e,v]_H\longmapsto([e]_H,[e,v]_G).
\]
To invert it, choose a representative \(e\) of the first
entry and express the second over \(e\); replacing \(e\)
by \(eh\) changes the vector by the corresponding
\(H\)-action and leaves \([e,v]_H\) unchanged.
These are continuous inverse fibrewise linear maps in
the usual local trivializations. Naturality of Chern
classes and the proved representation isomorphism now
give
\[
 \operatorname{res}_H^G c(Nr_G)
       =(1-\xi^{p-1})^{Nn'},
\]
and hence the nonzero coefficient asserted.

For completeness, a subgroup of order \(p\) exists
whenever \(p\mid |G|\). Let the cyclic group of order
\(p\) rotate the tuples
\((g_1,\ldots,g_p)\) with \(g_1\cdots g_p=1\).
Rotation preserves that equation, and there are
\(|G|^{p-1}\) tuples. Every orbit has size one or
\(p\); the fixed tuples are precisely \((g,\ldots,g)\)
with \(g^p=1\). Their number is divisible by \(p\)
and includes the identity tuple, so there is a nonidentity
such \(g\). It has order \(p\).

Finally, the target restricted class has order \(p\).
If the source class became zero on localizing at \(p\),
some integer prime to \(p\) would annihilate it. Its
restriction would then be annihilated by that same
integer, impossible for a nonzero element of
\(\mathbb Z/p\mathbb Z\). This proves the final
nonvanishing claim in its precise degree.
\end{proof}

The first sign is already visible for \(p=3\):
\(c_2(r_{C_3})=-\xi^2\), which differs from \(+\xi^2\).
The omitted multiplicity is also substantive. Taking
\(G=C_3\) and \(N=2\), the corrected class is
\(c_4(2r_G)=\xi^4\ne0\), whereas \(c_4(r_G)=0\)
because \(r_G\) has rank three. The manuscript's
nonvanishing argument remains valid with both the sign
and the representation multiplicity as displayed above.
\subsection{Source correction}
\begin{correction}[The cyclic regular representation: sign and multiplicity]
\label{crg:sf-regular-chern}
In cote~97, scan~5, folio~4, the cyclic-group calculation
replaces the product of nonzero residues by \(+1\), giving
\(c_{p-1}(r_{C_p})=\xi^{p-1}\). The correct product is
\(-1\), so the class is \(-\xi^{p-1}\), and the class of
\(N\) copies is \((-1)^N\xi^{N(p-1)}\).
The final restricted class must likewise be taken on
\(Nr_G\), whose restriction to a subgroup of order \(p\)
is \(N(|G|/p)r_{C_p}\). Proposition~\ref{crg:prop-regular-chern}
proves these formulas with the cyclic cohomology generator,
Fourier isomorphisms, restriction maps and nonvanishing
after localization at \(p\). The source's nonvanishing
conclusion survives these corrections.

\end{correction}

\section{Deligne's weights and Katz--Messing's algebraic projectors}
\label{fcp:sec-projectors}

The reused printed leaf in the manuscript recalls Deligne's proof of
the Weil conjectures and then discusses Grothendieck's standard
conjectures.  An exact mathematical connection between these two
subjects is supplied by Katz and Messing: Deligne's weights separate
the cohomological degrees and give algebraic Künneth projectors.
We give their polynomial construction and the inverse map from
cohomological operators to their kernels
\cite[Theorem~(1.6), pp.~276--277]{Deligne1974}
\cite[Theorem~2, pp.~76--77]{KatzMessing1974}.
The source discussion is in \S\ref{fcp:sf-recollection}.

Let \(X/\mathbb F_q\) be smooth, projective and geometrically
connected, of dimension \(d\), and let
\[
 H^i_\ell=H^i_{\mathrm{\acute et}}
       (X_{\overline{\mathbb F}_q},\mathbb Q_\ell),
       \qquad \ell\nmid q.
\]
Write \(F:X\to X\) for the \(q\)-power Frobenius morphism and
\(F_i=F^*|_{H^i_\ell}\).
The imported theorem of Deligne gives
\begin{equation}
 P_i(T)=\det(T-F_i)\in\mathbb Z[T],
 \qquad |\iota(\alpha)|=q^{i/2}
 \label{fcp:eq-weights}
\end{equation}
for every root \(\alpha\), every complex embedding \(\iota\), and
every \(i\); the polynomial is independent of \(\ell\).
We use the usual étale Künneth isomorphism, Poincaré duality and
Grothendieck's trace formula with these precise conventions.

\leavevmode\phantomsection\label{fcp:eq-action}%
For \(Z\in\mathrm{CH}^d(X\times X)_{\mathbb Q}\), our correspondence
action is
\[
 Z_*(a)=p_{2*}\bigl(p_1^*a\smile\operatorname{cl}_\ell(Z)\bigr).
\]
In particular \(R={}^{t}\Gamma_F\), the \emph{transpose} of the graph,
acts by \(F^*\).  This convention specifies which graph is used in
every polynomial below.

\begin{theorem}[Algebraic projectors from Deligne's weights]
\label{fcp:thm-projectors}
There are rational algebraic correspondences
\(\pi_i\in\mathrm{CH}^d(X\times X)_{\mathbb Q}\), defined over
\(\mathbb F_q\) and independent of \(\ell\), whose actions are
\[
 (\pi_i)_*|_{H^j_\ell}
   =\begin{cases}\operatorname{id}&j=i,\\0&j\ne i.\end{cases}
\]
Their classes modulo \(\ell\)-adic homological equivalence are
pairwise orthogonal idempotents with sum the diagonal.
Thus each cohomological Künneth component of the diagonal is
represented by an algebraic cycle.

They have the following explicit polynomial specification.
Let \(I=\{i:P_i\ne1\}\), \(P=\prod_{i\in I}P_i\) and
\(Q_i=P/P_i\).  Choose the extended-Euclidean solution
\[
 A_iQ_i+B_iP_i=1,\qquad A_i,B_i\in\mathbb Q[T],
\]
and put
\begin{equation}
 e_i=A_iQ_i,\qquad \pi_i=e_i(R).
 \label{fcp:eq-projector-polynomial}
\end{equation}
Set \(\pi_i=0\) for \(i\notin I\).
No semisimplicity of Frobenius is required.

The zeta function has the exact factorization
\begin{equation}
 Z(X,t)=\prod_{i=0}^{2d}\det(1-tF_i)^{(-1)^{i+1}}.
 \label{fcp:eq-zeta}
\end{equation}
There is no cancellation between factors from different degrees.
A reciprocal eigenvalue of multiplicity \(m\) in odd degree is a
zero of order \(m\), and one in even degree is a pole of order
\(m\); its absolute value is \(q^{-i/2}\).
\end{theorem}

\begin{proof}\leavevmode\phantomsection\label{fcp:proof-projectors}
Katz and Messing's argument uses the Chinese remainder theorem on
the degree-separated Frobenius spectra.  The essential point is to
apply Cayley--Hamilton to entire characteristic polynomials, which
also controls every possible nontrivial Jordan block.

By~\eqref{fcp:eq-weights}, two polynomials \(P_i,P_j\) with \(i\ne j\)
have no common root: such a root would have both absolute values
\(q^{i/2}\) and \(q^{j/2}\).  They are therefore coprime over
\(\mathbb Q\).  The Euclidean algorithm supplies the displayed
\(A_i,B_i\).  The polynomial \(e_i\) is congruent to \(1\) modulo
\(P_i\) and to \(0\) modulo every \(P_j\) for \(j\ne i\).
Cayley--Hamilton, \(P_j(F_j)=0\), now gives exactly the stated
actions.  A different Euclidean choice changes \(e_i\) by a multiple
of \(P\), which acts by zero in every degree.
Composition of the transposed graph correspondences realizes
composition of pullbacks: its \(n\)-th power is the transposed graph
of \(F^n\).  Explicitly, with \(\gamma(x)=(F(x),x)\), the projection
formula gives
\[
 R_*a=p_{2*}\gamma_*\gamma^*p_1^*a=F^*a.
\]
The composition formula
\(Z\circ W=p_{13*}(p_{12}^*W\cdot p_{23}^*Z)\)
acts by \(Z_*\circ W_*\), by applying the same projection formula
on the three factors.  For graphs its defining equations are
successively the two graph equations, so the resulting graph has
multiplicity one.  Thus every term of \(e_i(R)\) is a rational algebraic
cycle defined over \(\mathbb F_q\); the constant term multiplies
the diagonal.

We verify precisely how the equality of actions gives equality of
cohomological kernels.  Poincaré duality identifies
\(H^{2d-i}_\ell(d)\) with the linear dual of \(H^i_\ell\) by
\((a,b)\mapsto\int_X a\smile b\).
Choose a basis \(v_{i,a}\) for \(H^i_\ell\) and its dual basis
\(w_{i,a}\) in \(H^{2d-i}_\ell(d)\).
The Künneth isomorphism and this perfect pairing give inverse maps
\begin{equation}
\begin{aligned}
 H^{2d}_\ell(X\times X)(d)
   &\longrightarrow\bigoplus_i\operatorname{End}_{\mathbb Q_\ell}(H^i_\ell),
       &&z\longmapsto(z_*|_{H^i_\ell})_i,\\
 (T_i)_i&\longmapsto
       \sum_{i,a}p_1^*w_{i,a}\smile p_2^*T_i(v_{i,a}).
 \label{fcp:eq-kernel-inverse}
\end{aligned}
\end{equation}
Indeed, applying the second expression to \(v_{j,b}\) gives zero
unless \(i=j\), and then gives \(T_j(v_{j,b})\) by the defining
dual-basis identity.  Conversely the simple tensors
\(w_{i,a}\boxtimes v_{i,b}\) form a basis of the Künneth summand,
so this calculation proves the other composite is the identity.
It also proves independence of the bases.  The Tate twist in the
first factor makes the integral scalar-valued; the order of factors
shown in the formula fixes the cup-product sign.

The operators \((\pi_i)_*\) are orthogonal idempotents summing to
the identity.  The inverse~\eqref{fcp:eq-kernel-inverse} therefore
shows that their cohomology classes have these same properties
under correspondence composition and sum to the class of the
diagonal.  By definition of homological equivalence these are the
asserted identities in the quotient of the correspondence ring.
We have not asserted those identities in the rational Chow ring.

Finally let \(N_n=\#X(\mathbb F_{q^n})\).  A closed point of degree
\(a\) contributes \(a\) points to \(N_n\) exactly when \(a\mid n\).
Expanding the logarithm of the Euler product therefore gives
\[
 \log Z(X,t)=\sum_{n\ge1}\frac{N_n}{n}t^n.
\]
Grothendieck's trace formula says
\(N_n=\sum_i(-1)^i\operatorname{Tr}(F_i^n)\).
For any endomorphism \(T\) over a characteristic-zero field,
\[
 -\log\det(1-tT)
    =\sum_{n\ge1}\frac{\operatorname{Tr}(T^n)}n t^n.
\]
This identity is checked after upper triangularizing over an
algebraic closure: both sides are sums of the one-dimensional
identity for the diagonal entries, with their multiplicities.
It therefore uses no diagonalizability.  Substitution and
exponentiation prove~\eqref{fcp:eq-zeta} as an identity of formal
series with constant term one, and hence of rational functions.
Deligne's weights give the stated moduli of reciprocal roots.
The circles \(q^{-i/2}\) are distinct for distinct \(i\), so opposite
exponents in~\eqref{fcp:eq-zeta} cannot cancel a root.  Multiplicities
inside a single polynomial remain exactly its root multiplicities.
\end{proof}

\section{From complex multiplication to the signature of the intersection form}
\label{fcp:sec-abelian-positivity}

For abelian varieties the general question of the printed
leaf leads to two precise tests. Can intersection numbers detect the class
of a cycle in cohomology? Once we know which classes they
detect, how many positive and negative squares does the
intersection form have? The first answer and the sign on
each primitive space come from Milne. We shall recover the
individual summands, with their multiplicities, from the
numerical groups alone.

\paragraph{The input over the complex numbers.}
The rational Hodge conjecture for complex abelian varieties
with complex multiplication says that every rational class of
type \((r,r)\) on such a variety is a rational combination of
classes of algebraic cycles. The quantifier over \emph{all}
these varieties matters. Hazama's reduction to codimension
two uses auxiliary CM varieties
\citep[Theorems~7.13 and 8.3, pp.~650 and 655]{ivHazamaCM}.
OpenAI makes the passage by composing algebraic
correspondences \citep[Theorem~2.5, Proposition~2.6
and (2.6), pp.~8--10, and \S7, pp.~45--47]{ivOpenAICM}. A change
of two rows in a list of CM types uses four factors, two old
and two new. The middle factors of consecutive changes
contract against a polarization. Each contraction pairs
conjugate lines and is nonzero by the Hodge--Riemann relations.
Thus one needs a cycle for each four-factor relation, even
when the original class has high degree. In the surface
criterion each such cycle comes from four degree-one
classes with nonzero product. The common cover in
\S7 allows those four factors to be selected from a
single nonzero period
\citep[Corollaries~3.2 and 6.7 and (7.1)]{ivOpenAICM}.

We use Theorem~I of van Hoften and Sempliner
\citep[pp.~1, 4, 6--8, 12 and 19--22]{VanHoftenSempliner2026C7}.
They follow OpenAI's strategy and give a different argument
for the nonvanishing in their Theorem~4.0.2. Their
\S1.4 describes the role of ChatGPT Pro, including the
suggestion of Lemma~2.3.2 and work on the doubling argument.
The point of the nonvanishing is particularly concrete.
Four classes of degree one, pulled back to a common surface
after clearing denominators, have nonzero cup product.
By the projection formula the image cycle of the surface
pairs nontrivially with the prescribed tensor. The algebraic
projector onto its line and the transpose projector on the
complementary degree then give a perfect pairing on the
two projected spaces of algebraic classes. Since the latter
space contains a nonzero projection of the surface cycle,
the former fills the line
\citep[Theorem~2.3.4, pp.~7--8]{VanHoftenSempliner2026C7}.
This last use of numerical and homological equivalence is
over \(\mathbb C\), where Lieberman's theorem already applies.

\paragraph{What passes to other characteristics.}
Milne's implication is Theorem~3.3, pp.~8--9 of his
19 September text \citep{MilnePolarizations2002C7}.
The corresponding statement in the 14 August text is
Theorem~4.6, pp.~13--14. We use the part concerning
\(\ell\)-adic cohomology. For an abelian variety over any
algebraically closed field \(k\), and any prime
\(\ell\ne\operatorname{char} k\), numerical and
\(\ell\)-adic homological equivalence agree on rational
cycles, and the signed primitive intersection forms are
positive definite.

The two conclusions take different routes over the algebraic
closure of a finite field. For the first, the CM result
implies the Tate conjecture there
\citep[Theorem~7.1, author's pp.~25--28]{ivMilneTate99}.
For the second, Milne transports the polarization on CM
motives through reduction, using the lifting up to isogeny
of polarized abelian varieties to CM type
\citep[Theorems~2.1 and 3.3, with the addendum to 2.1]{MilnePolarizations2002C7}.
In the auxiliary Galois CM fields of the first argument
one includes a totally real subfield of degree greater
than two in which the residue prime is inert. This ensures
that the decomposition group has order at least three,
as Sjoerd de Vries observes in the author's corrections
to \citet[\S6, pp.~22--24 of the author's text]{ivMilneTate99}.
The addendum to the second argument explains faithfulness
on the invariant endomorphisms by differences of characters
with equal restriction.

Here is the step that allows one to detect a class by
intersection numbers. In Milne's notation \(M\) is the
group of the \emph{numerical} motives generated by abelian
varieties over \(\overline{\mathbf F}_p\). The image of
the Frobenius group \(P\) on each object is generated
as an algebraic group by a sufficiently divisible power
of Frobenius. The CM hypothesis gives a reduction functor
to numerical motives. The comparison with Lefschetz motives
and Milne's intersection theorem give
\(P\subset M\subset S\cap L=P\) inside the common ambient
group. Here \(S\) is the Serre group on the CM side and
\(L\) the Lefschetz group on the finite-field side
\citep[Theorem~6.1, Remark~7.2 and Proposition~7.3,
pp.~26--27 for the reduction]{ivMilneTate99}.

To act with \(M\) on cohomology one still has to pass
through the quotient by numerical equivalence
\citep[Proposition~7.4, pp.~27--28]{ivMilneTate99}.
Take a motive \(X\) in the same construction with
\(\mathbf Q_\ell\) coefficients and correspondences modulo
\(\ell\)-adic homological equivalence. Write \(Y\) for
its numerical image. The map on endomorphisms is onto,
since one can lift a correspondence and project on both
sides. Choose the indicated power of Frobenius. Its
characteristic polynomial \(f\) is unchanged in the
quotient, since the traces of all powers are unchanged.
These traces are computed by composing evaluation and
coevaluation with the endomorphism, using the same
commutativity convention in both categories.

Over a splitting field put \(r(f)=\sum_\lambda m_\lambda^2\),
where \(m_\lambda\) are the root multiplicities.
This is the dimension of the centralizer of a semisimple
operator with polynomial \(f\), by restriction to its
eigenspaces. On \(X\), endomorphisms act faithfully on
cohomology and commute with Frobenius, which acts
semisimply here. On \(Y\), after a field extension
admitting a fiber functor, the endomorphisms are exactly
the invariants for \(M=P\), hence the entire centralizer.
Consequently
\[
 r(f)=\dim\operatorname{End}(Y)
 \ \leq\ \dim\operatorname{End}(X)\ \leq\ r(f).
\]
Thus the quotient is faithful, by taking the off-diagonal
blocks of endomorphisms of direct sums. Apply this to
maps from the unit to \(h^{2r}(A)(r)\). We obtain equality
of the equivalences and can now identify the algebraic
span with the classes fixed by some Frobenius power.
Semisimplicity is used here for abelian varieties.
The projectors of Theorem~\ref{fcp:thm-projectors}
needed only the characteristic polynomials.

For a class fixed over a specified finite field, put the
cycles in one expression for it over a common extension
of degree \(n\). Push them down and divide by \(n\).
After base change this averages the \(n\) conjugates of
the class, all equal. This last step uses rational
\(\ell\)-adic coefficients
\citep[Corollary~8.3, pp.~49--50]{ivOpenAICM}.

Smooth specialization preserves the Lefschetz operator and
the pairings and is injective on the primitive cycle
classes in cohomology. Positivity therefore passes back.
The Lefschetz standard conjecture for abelian varieties
then gives the equality of equivalences over \(k\)
\citep[Theorem~3.3]{MilnePolarizations2002C7}.
See also \citet[\S\S3.6--3.11]{ivMilneHTS} for the
polarization argument and \citet[\S8, Corollaries~8.3--8.4, pp.~49--50]{ivOpenAICM}
for the two conclusions in numerical notation.

Let \(A/k\) be an abelian variety of dimension \(g\), and let \(L\)
denote the numerical class of an ample divisor.
For \(g>0\) a sufficiently divisible positive multiple \(mL\)
has a smooth hyperplane representative. For \(0\le 2s\le g\),
replacing \(L\) by \(mL\) multiplies the operator defining
primitivity by \(m^{g-2s+1}\) and the form on its kernel
by \(m^{g-2s}\). Thus the kernel and sign are unchanged
\citep[Corollary~8.4 and proof, p.~50]{ivOpenAICM}. Write
\[
 N^r(A)_{\mathbb Q}
    = Z^r(A)_{\mathbb Q}/\!\sim_{\mathrm{num}},
 \qquad
 \rho_r=\dim_{\mathbb Q}N^r(A)_{\mathbb Q},\qquad \rho_{-1}=0.
\]
Numerical equivalence means equality of all intersection numbers
against cycles of complementary codimension.  For \(0\le 2s\le g\),
put
\begin{equation}
 P^s=\ker\!\left(
       L^{g-2s+1}:N^s(A)_{\mathbb Q}
           \longrightarrow N^{g-s+1}(A)_{\mathbb Q}\right).
 \label{fcp:eq-primitive}
\end{equation}
The Lefschetz standard theorem for abelian varieties supplies an
algebraic inverse to every isomorphism
\[
 L^{g-2r}:N^r(A)_{\mathbb Q}
       \xrightarrow{\ \sim\ }N^{g-r}(A)_{\mathbb Q},
       \qquad 0\le 2r\le g.
\]
Here we use the established abelian theorem of Lieberman and
Kleiman, in the precise form recalled in
Milne~\cite[Introduction, author's version pp.~1--2, and
Proposition~3.1]{MilnePolarizations2002C7}.

\begin{theorem}[Canonical cycle comparisons and the intersection signature]
\label{fcp:thm-abelian-signature}
All the spaces \(N^r(A)_{\mathbb Q}\) are finite-dimensional.
The cycle class map induces an isomorphism
\begin{equation}
 c_\ell:N^r(A)_{\mathbb Q}
   \xrightarrow{\ \sim\ }
   \operatorname{cl}_\ell\bigl(Z^r(A)_{\mathbb Q}\bigr)
       \subset H^{2r}_{\mathrm{\acute et}}(A,\mathbb Q_\ell(r)),
 \qquad [z]_{\mathrm{num}}\longmapsto\operatorname{cl}_\ell(z).
 \label{fcp:eq-cycle-comparison}
\end{equation}
The target here is the \(\mathbb Q\)-linear image.  On the full
\(\mathbb Q_\ell\)-linear algebraic span
\(\mathcal A^r_\ell\), the exact scalar-extension comparison is
\begin{equation}
 \widehat c_\ell:
 N^r(A)_{\mathbb Q}\otimes_{\mathbb Q}\mathbb Q_\ell
       \xrightarrow{\ \sim\ }\mathcal A^r_\ell.
 \label{fcp:eq-cycle-scalar-extension}
\end{equation}

For \(0\le r\le g/2\), the map
\begin{equation}
 \bigoplus_{s=0}^rP^s\longrightarrow N^r(A)_{\mathbb Q},
 \qquad (u_s)_s\longmapsto\sum_{s=0}^rL^{r-s}u_s
 \label{fcp:eq-primitive-decomposition}
\end{equation}
is an isomorphism.  These summands are orthogonal for
\[
 B_r(x,y)=\deg(xyL^{g-2r}).
\]
The restriction to \(L^{r-s}P^s\) is \((-1)^s\) times a positive
definite form.  Consequently \(B_r\) is nondegenerate and its
signature is
\begin{equation}
 \left(
   \sum_{\substack{0\le s\le r\\s\ {\rm even}}}(\rho_s-\rho_{s-1}),
   \ \sum_{\substack{0\le s\le r\\s\ {\rm odd}}}(\rho_s-\rho_{s-1})
 \right).
 \label{fcp:eq-signature}
\end{equation}

For two allowed primes \(\ell,\ell'\), the rational algebraic
images have the canonical inverse comparisons
\[
 c_{\ell'}c_\ell^{-1},\qquad c_\ell c_{\ell'}^{-1}.
\]
They preserve cycle products, \(L\), the primitive subspaces,
intersection pairings and decomposition
\eqref{fcp:eq-primitive-decomposition}.
The statement specifies these rational maps; the
\(\mathbb Q_\ell\)-linear spans have the separate scalar-extension
identifications~\eqref{fcp:eq-cycle-scalar-extension}.
They also have canonical mutually inverse comparisons after
extension to the common ring
\(R_{\ell,\ell'}=\mathbb Q_\ell\otimes_{\mathbb Q}\mathbb Q_{\ell'}\),
using \(a\mapsto a\otimes1\) and \(b\mapsto1\otimes b\):
\[
 \mathcal A^r_\ell\otimes_{\mathbb Q_\ell}R_{\ell,\ell'}
   \ \xleftarrow{\ \sim\ }\
 N^r(A)_{\mathbb Q}\otimes_{\mathbb Q}R_{\ell,\ell'}
   \ \xrightarrow{\ \sim\ }\
 \mathcal A^r_{\ell'}\otimes_{\mathbb Q_{\ell'}}R_{\ell,\ell'}.
\]
\end{theorem}

\begin{proof}\leavevmode\phantomsection\label{fcp:proof-abelian-signature}
Milne's theorem supplies positivity and equality of the two cycle
equivalences once the CM-Hodge theorem is available.  The remaining
argument identifies each quotient and then splits off primitive
classes using actual inverse Lefschetz maps.  Orthogonality makes
the signature visible without choosing a diagonalization.

First, equality of numerical and homological equivalence says
exactly that the kernel of \(\operatorname{cl}_\ell\) on rational
cycles is the subspace of numerically trivial cycles.  Thus
\eqref{fcp:eq-cycle-comparison} is well-defined and injective; it is
surjective onto the indicated image by its definition.  Its inverse
is
\[
 \operatorname{cl}_\ell(z)\longmapsto[z]_{\mathrm{num}}.
\]
If two representatives have the same class, their difference is
homologically, hence numerically, zero.  This proves both
well-definedness of the inverse and the two inverse identities.

We give the finite-dimensionality argument, since injectivity as
\(\mathbb Q\)-vector spaces into an \(\ell\)-adic vector space alone
would not give it.  Let \(a_1,\ldots,a_m\) be independent numerical
classes in codimension \(r\).
The intersection functionals from complementary cycles span the
full dual of their finite-dimensional span.  Otherwise their
common annihilator in that span would contain a nonzero class,
contrary to the definition of numerical equivalence.
There are therefore rational complementary classes
\(b_1,\ldots,b_m\) such that
\[
 \deg(a_i b_j)=\delta_{ij}.
\]
If \(\sum_i\lambda_i c_\ell(a_i)=0\), with
\(\lambda_i\in\mathbb Q_\ell\), pairing with \(c_\ell(b_j)\)
gives \(\lambda_j=0\).
Hence \(m\le\dim_{\mathbb Q_\ell}H^{2r}_{\mathrm{\acute et}}
(A,\mathbb Q_\ell(r))\).
This bound on every independent set proves finite dimensionality.
Applying the same argument in complementary codimension shows
that the numerical intersection pairing is a perfect pairing of
finite-dimensional rational vector spaces.

Choose a rational basis \(a_1,\ldots,a_{\rho_r}\) and its numerical
dual basis \(b_1,\ldots,b_{\rho_r}\) in complementary codimension.
The preceding computation proves independence of their
\(\ell\)-adic classes over \(\mathbb Q_\ell\).
They span \(\mathcal A^r_\ell\), and the inverse of
\eqref{fcp:eq-cycle-scalar-extension} is explicitly
\begin{equation}
 v\longmapsto
    \sum_{j=1}^{\rho_r}a_j\otimes
      \int_A v\smile c_\ell(b_j).
 \label{fcp:eq-span-inverse}
\end{equation}
The dual-basis identities prove both composites directly.
They also prove that this inverse is independent of the chosen
bases: it is inverse to the intrinsically defined map
\(\widehat c_\ell\).

For the decomposition fix \(r\ge1\) with \(2r\le g\), and denote
the actual inverse Lefschetz map by
\[
 J_r=\bigl(L^{g-2r+2}:N^{r-1}(A)_{\mathbb Q}
           \xrightarrow{\sim}N^{g-r+1}(A)_{\mathbb Q}\bigr)^{-1}.
\]
For \(x\in N^r(A)_{\mathbb Q}\) put
\begin{equation}
 y=J_rL^{g-2r+1}x,\qquad
 p=x-Ly.
 \label{fcp:eq-primitive-inverse-step}
\end{equation}
Then \(L^{g-2r+1}p=0\), since the two terms become
\[
 L^{g-2r+1}x-L^{g-2r+2}J_rL^{g-2r+1}x.
\]
Thus \(p\in P^r\) and \(x=p+Ly\).
If \(p+Ly=0\) with \(p\in P^r\), applying \(L^{g-2r+1}\)
and the injectivity of \(L^{g-2r+2}\) gives \(y=0\), and then
\(p=0\).  In particular \(L\) is injective on
\(N^{r-1}(A)_{\mathbb Q}\).
We have obtained mutually inverse maps
\[
 P^r\oplus N^{r-1}(A)_{\mathbb Q}
   \ \longleftrightarrow\ N^r(A)_{\mathbb Q},
\]
\[
 \begin{aligned}
 (p,y)&\longmapsto p+Ly,\\
 x&\longmapsto
 (x-LJ_rL^{g-2r+1}x,\ J_rL^{g-2r+1}x).
 \end{aligned}
\]
Starting with \(x\), record the first coordinate as \(u_r\)
and apply the same inverse step to the second coordinate.
Iterating down to \(N^0=P^0\) gives the full inverse of
\eqref{fcp:eq-primitive-decomposition}.
The two inverse identities at each step prove the two inverse
identities for the iteration.  They also give
\(\dim_{\mathbb Q}P^s=\rho_s-\rho_{s-1}\).
Since the maps \(J_s\) are induced by algebraic correspondences,
every step is a map on the stated numerical cycle spaces.

For \(u\in P^s\), \(v\in P^t\) with \(s<t\), the cross term is
\[
 B_r(L^{r-s}u,L^{r-t}v)
     =\deg(uvL^{g-s-t})=0.
\]
Indeed \(g-s-t=(g-2t+1)+(t-s-1)\) with \(t-s-1\ge0\), and
the first indicated power of \(L\) annihilates \(v\).
For \(s=t\) the same calculation gives
\[
 B_r(L^{r-s}u,L^{r-s}v)
     =\deg(uvL^{g-2s}).
\]
Milne's positivity theorem applied as above says that
\((-1)^s\) times this last
form is positive definite on \(P^s\).
Its rational matrix remains positive definite over \(\mathbb R\):
a negative real value would give a negative rational value by
density, and a singular rational matrix has a rational kernel.
The orthogonal direct sum and the dimensions just computed now
give~\eqref{fcp:eq-signature}, including nondegeneracy.
For \(r=0\) the decomposition is the identity on \(N^0=P^0\);
this also treats \(g=0\).

Finally the formula \(c_{\ell'}c_\ell^{-1}
(\operatorname{cl}_\ell(z))=\operatorname{cl}_{\ell'}(z)\)
is independent of the representing cycle by the already proved
kernel equality.  Its stated inverse follows from the same
formula.  Products, degrees and multiplication by the fixed
ample class are compatible with cycle class maps, so these
comparisons preserve them.  They preserve primitive kernels as
well.  Since an inverse to a specified isomorphism is unique,
they also preserve each \(J_r\), and hence every term of the
explicit decomposition algorithm.
This proves all the comparison assertions.
For clarity, the last common-ring map sends
\(c_\ell(a_j)\otimes r\) to \(c_{\ell'}(a_j)\otimes r\);
its inverse reverses this prescription.
The dual-basis inverse~\eqref{fcp:eq-span-inverse}, followed by scalar
extension, proves both inverse identities and the balancing
relations.  The factorization through
\(N^r(A)_{\mathbb Q}\otimes R_{\ell,\ell'}\) proves independence of
the basis.  Thus this comparison also specifies all coefficient
maps.
\end{proof}
\subsection{Source readings and comparisons}
\subsubsection*{The recollection of Deligne's proof and its projector consequence}
\label{fcp:sf-recollection}
Scan~129 of cote~84 is a reused printed leaf, numbered
467 in the printed text and~128 in the archive footer.  Its
footnote~106\_1 is dated 3~October. We cannot assign a year
from that date alone. Grothendieck recalls that in 1970 he
expected Deligne soon to settle both the Weil conjectures
and the standard conjectures. He goes on
to distinguish his confidence in a conjecture from the
importance of its question for understanding cycles,
arithmetic cohomology and motives. He pairs that question
with resolution of singularities
(\S\ref{rsc:resolution-scope}).
See \citep[scan~129]{GrothCote84}, \citep[D06--08]{IVP84135},
\citep[typescript p.~467]{IVK84135} and
\citep[SA02-81--83, CL-SA02-048--050 and MP-SA02-19--20]{IVD80134}.
The word ``surprising'' has a particular history here.
In the account he quotes on p.~449 (scan~5), Grothendieck
interjects a question mark after the inference from
\(\ell\)-adic cohomology to finite fields, two exclamation marks
at the expression of surprise, and three question marks after
the reference to the remaining conjecture
\citep[scan~5]{GrothCote84}
\citep[reading of p.~449]{IVK84135}.
His interjections concern the historical account. They pose
no problem about the quadratic forms on the adjacent sheets.
For the order of the later leaves see
p.~\pageref{bwf:sf-typescript-order}.

The mathematical inputs here are Deligne's Theorem~(1.6) and
Katz--Messing's Theorem~2
\citep{Deligne1974,KatzMessing1974}.

Theorem~\ref{fcp:thm-projectors} proves the precise relation:
Deligne's weights separate the characteristic polynomials by
cohomological degree, and the Euclidean algorithm produces
rational algebraic projectors from powers of the transposed
Frobenius graph.  Its dual-basis formula is the inverse of the
map from cohomological kernels to operators.  The proof also
derives the exact zeta factorization, retaining all algebraic
multiplicities.  Deligne's weight theorem, the trace formula,
Poincar\'e duality and K\"unneth are the named human inputs;
the full calculation following those inputs is printed here.
The explicit conventions, inverse maps and verification are by
GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\subsubsection*{The abelian standard-conjecture conclusion}
\label{fcp:sf-standard-conjectures}
In retrospect Grothendieck also expresses doubts about
the standard conjectures on this leaf.
For abelian varieties the rational CM case of the Hodge
conjecture, Theorem~1.1 of OpenAI
\citep[proof completed on p.~47]{ivOpenAICM} and
Theorem~I of van Hoften and Sempliner following that work
\citep[p.~1]{VanHoftenSempliner2026C7},
supplies the premise of Milne's reduction
\citep[19 September 2001 text, Theorem~3.3]{MilnePolarizations2002C7}.
Section~\ref{fcp:sec-abelian-positivity} traces the two
implications, with the auxiliary field condition and the
polarization argument. Over any algebraically closed field
they give equality of numerical and \(\ell\)-adic homological
equivalence for rational cycles, for every prime different
from the characteristic, and signed primitive positivity.

Theorem~\ref{fcp:thm-abelian-signature} proves the ensuing quotient
maps, finite-dimensionality, dual-basis inverses, primitive
decomposition and full signature.  The coefficient conventions
are explicit: rational cycle images are compared over
\(\mathbb Q\), while each full algebraic span is the extension
of the same numerical space to \(\mathbb Q_\ell\).  The two
spans also have inverse comparisons after extension to
\(\mathbb Q_\ell\otimes_{\mathbb Q}\mathbb Q_{\ell'}\).
Every comparison preserves the stated products, Lefschetz maps,
primitive spaces and intersection forms.

Van Hoften and Sempliner describe their use of ChatGPT Pro in
\S1.4. The record for their second version identifies
ChatGPT~6.1 (OpenAI). Their argument for the nonzero cup
product is distinct from OpenAI's. The explicit
consequences proved here are by GPT-6 Astra (OpenAI), ChatGPT Pro
mode.  The formal statement concerns abelian varieties and does
not replace the source leaf's wider discussion by an assertion
about arbitrary varieties.

\chapter{Conformal caps, sewing domains, and collar response}
\label{ch:cs-working}

Canonical capping attaches a flat half-cylinder of matching circumference
to each geodesic boundary of a hyperbolic core, then fills its infinite
end by a marked point. The resulting pointed disk has a full conformal
shape, a derivative at its center, and higher projective-coordinate jets.
Sewing two such disks retains a tensor in the product of their tangent
lines. Grothendieck's questions ask how these data recover the core,
which tensors arise, and how the hyperbolic metric changes when a collar
is removed \cite[scans~16--21, 53--82]{GrothCote67}. The letter to
Lipman Bers of 15 April 1984, written in English, describes the
seminar with Yves Ladegaillerie. For an accessible transcription of
the letter see \citep[pp.~1--6]{IVBersCSG}.

Three proof mechanisms organize the chapter. An energy identity makes
the logarithmic-radius map the gradient of a strictly convex potential;
a uniform area defect then identifies its exact global image through
the support function of disjoint pointed disks. A Schwarzian equation
recovers the projective connection and all boundary lengths from
finitely many cap coefficients. Finally, elliptic boundary variation
controls the conformal factor after collar removal, including explicit
sign changes when the removed widths vary along a boundary.

The analytic argument proceeds in seven steps. At the fifth
there is a choice of route. For the arithmetic of the sewing
circle and its generalization to several boundary directions
read \S\S\ref{cs:node-circles}--\ref{cs:open-boundary}.
To continue the construction of surfaces go directly from
the cuts to \hyperref[cs:cut-banks]{folded slits}.
\begin{enumerate}
\item Reflection and doubling specify the boundary charts and the
canonical metric; the reciprocal circle quotient identifies the actual
tangent tensor retained by sewing.
\item The cap variation yields a positive energy pairing. The area
defect and the extremal disk problem determine the radius domain and
its limits on every active face.
\item The local Schwarzian equation turns finite cap jets into a
linear recovery system for the projective connection. On a three-marked
sphere it also gives the exact hypergeometric and gamma formulas.
\item Equal branch lengths give the precise geodesic sewing image.
Independent branch lengths are measured by their differences, producing
the displayed real vector fibers and their equivariant retraction.
\item Local plumbing, its normal tangent tensors, and the cubic
four-point calculation supply explicit comparisons of surfaces and
isotopic cuts that retain different sewing data.
\item Prime ends and a full folded quasisymmetric map give the slit
construction. Analytic, rectifiable and singular bank maps are tested
by their exact extension and removability properties.
\item The curvature equation and its boundary condition determine
the collar response. Constant widths and varying widths give the
separate metric inequalities and the explicit sign-changing example.
\end{enumerate}

The cap-and-length parametrization is Mondello's infinite-grafting
theorem; the disk extremum uses the Jenkins--Strebel theory presented
by Arbarello and Cornalba. F\i rat's hypergeometric formulas,
Hubbard--Koch's local plumbing coordinates, Wolpert's twist identity,
and the Brock--Margalit isometry theorem enter at the stated scopes.
The analytic welding and collar arguments use the cited results of
Bishop, Younsi, Rupflin and McMullen. Their exact hypotheses and
locators are given beside each use. The radius domain, the finite jet bounds and the example of isotopic
cuts are treated by GPT-6 Astra, Gemini 4 Neon and Claude Opus 5.5
in \citep[Theorems~A--C, pp.~3--4]{CSAIConformal2026}.

\section{Boundary charts, doubles, and tangent disks}
\hispassage{conformal-boundary-sheaves}
\label{cs:two-stalks}
On 11 January 1984 Grothendieck asks how much of a bordered
surface one can recover from its interior \cite[scans~54--56,
Theorem~1 and Lemma~1]{GrothCote67}. Keep the topology of the
surface, including its boundary, fixed. An interior structure then
admits at most one compatible analytic boundary atlas. Existence
is a separate issue. The distinction between the two sheaves on
scan~54 also survives this uniqueness. We follow the local argument
in \citep[notes S03--S05]{IVNotesShadows},
\citep[first study, Part~A.3]{IVCollarStudies} and
\citep[boundary germs]{IVWeldingStudy}. Claude Opus~5.5 also stresses the role of the fixed topology.

\begin{proposition}[Boundary reflection and the two sheaves]
\label{prop:cs-working-boundary-reflection}
Let \(U\) be a disk centered on the real line and let
\(U^+=U\cap\{\operatorname{Im}z\geq0\}\).
A continuous function on \(U^+\), holomorphic in its interior and real
on the real diameter, extends holomorphically by
\(F(\bar z)=\overline{F(z)}\). If the function is nonconstant and maps
the open upper side into the closed upper half-plane, the extension
has strictly positive derivative along the real diameter.
Thus an interior conformal isomorphism extending to a homeomorphism of
analytic bordered surfaces is an isomorphism of their boundary charts.
The restriction map from germs holomorphic across a boundary point to
continuous germs holomorphic on the interior side is injective
with proper image.
\end{proposition}
\begin{proof}
\label{prop:cs-working-boundary-reflection:proof}

The reflected formula is continuous. Integrals around triangles lying
on either side vanish by holomorphy; subdividing a triangle crossing
the diameter and approaching the diameter proves the same assertion
there. Morera's theorem supplies the extension. At a real point moved
to zero, subtract the real value and write
\(F(z)=a_nz^n+O(z^{n+1})\), with \(a_n\in\mathbb R\setminus\{0\}\).
The image of the upper half-neighborhood lies on the upper side, so
\(a_n\sin(n\theta)\geq0\) for every \(0<\theta<\pi\).
For \(n\geq2\), that sine takes both signs. Hence \(n=1\) and
\(a_1>0\); the holomorphic inverse-function theorem applies.
Applying this argument in the source and target boundary charts proves
the isomorphism assertion. The identity theorem gives injectivity of
the restriction map. The principal branch of \(\sqrt z\) on the upper
half-disk is continuous at zero and holomorphic inside. An extension
would satisfy \(F(z)^2=z\), first on the upper side and then on a full
neighborhood. Orders of vanishing would give \(2\operatorname{ord}_0F=1\),
which is impossible. This proves properness of the inclusion.
\end{proof}

For Schwarz reflection see \citep[Chapter~2, \S10, Theorem~37,
pp.~88--89]{IVBishopRMT} and compare
\citep[\S11.7, beginning on p.~198]{CSLangley}.
Lemma~1 retains holomorphy in the interior. In the shorter reminder
of reflection that follows, the corresponding word is struck through
\citep[scan~55]{GrothCote67}. Even a homeomorphism fixing every
real point can fail this test. The map \(x+iy\mapsto x+2iy\) in
Proposition~\ref{prop:cs-working-slit-series} has
\(\partial_{\bar z}F=-1/2\) on the upper side
\citep[S04]{IVNotesShadows}. Compare the observation on reflection by Claude Opus~5.5. For another missing hypothesis see
the margin discussed in \S\ref{cs:seam-functions}.

\begin{proposition}[The complex double and the descended metric]
\label{prop:cs-working-complex-double}
Let \(S\) be a connected compact oriented conformal surface with
analytic boundary, of genus \(g\) and with \(b>0\) boundary circles.
The surface obtained from \(S\) and its conjugate by identifying equal
boundary points is a compact Riemann surface \(DS\), with an
antiholomorphic involution \(\sigma\), quotient \(DS/\langle\sigma\rangle=S\),
and genus \(2g+b-1\). When \(\chi(S)<0\), its curvature-\(-1\)
uniformizing metric restricts to the canonical metric with geodesic
boundary on \(S\), of area \(-2\pi\chi(S)\).
The identity of the interior does not identify this metric with the
complete Poincare metric of \(\operatorname{int}S\): a transverse arc
reaches the boundary in finite length for the restricted metric, while
the Poincare metric puts that boundary at infinite distance.

For a pair of pants the double has genus two, the pant area is \(2\pi\),
and the double area is \(4\pi\). On the closed conformal disk the
geodesic-boundary spherical metrics are
\[
 \frac{4R^2|F_a'(z)|^2}{(1+|F_a(z)|^2)^2}|dz|^2,
 \qquad F_a(z)=\frac{z-a}{1-\bar a z},\quad R>0,\quad a\in\mathbb D.
\]
Their curvature is \(R^{-2}\). On the closed half-plane whose boundary
does not contain infinity, the complete flat metrics induced by its
affine double are \(c^2|dz|^2\), \(c>0\).
\end{proposition}
\begin{proof}
\label{prop:cs-working-complex-double:proof}

Use a boundary coordinate taking \(S\) to the upper half-plane, and
its conjugate on the second copy. They join to a holomorphic full-disk
coordinate. The preceding reflection proposition makes all transitions
holomorphic. The interchange of copies is conjugation in these charts,
so is the claimed involution and has precisely the boundary as its
fixed locus. Doubling a finite cell decomposition along boundary
circles gives \(\chi(DS)=2\chi(S)\); substituting
\(\chi(S)=2-2g-b\) gives the genus formula. Uniqueness of the
hyperbolic metric makes \(\sigma\) an isometry. Its fixed curves are
geodesics: the reflection reverses a normal vector and fixes tangent
vectors, forcing the normal acceleration of a fixed curve to vanish.
The restriction is the geodesic-boundary uniformization. Conversely,
such a metric reflects smoothly across its geodesics; uniqueness on the
double proves uniqueness on \(S\). Gauss--Bonnet gives the area.
The reflected metric is smooth and positive at the boundary, so any
short transverse coordinate segment has finite length. A sequence
approaching the boundary leaves every compact subset of the complete
interior hyperbolic surface; completeness and properness of its
Riemannian distance force its distance from a fixed interior point to
tend to infinity. Thus the two metrics are unequal under the stated
identity map, for the explicit distance reason claimed.

The double of a disk is a sphere. A round metric invariant under
boundary reflection makes the fixed circle a great circle; either side
is a hemisphere. A conformal map of the disk to that hemisphere,
followed by stereographic coordinates, is a disk automorphism. Every
such automorphism is a rotation times \(F_a\), and rotation leaves
the displayed spherical metric unchanged. This proves existence and
exhaustiveness of the parameters \(R,a\). Gauss--Bonnet excludes a
curvature-\(-1\) metric with geodesic boundary on the compact disk.
The affine double of the closed half-plane is \(\mathbb C\), with
reflection \(z\mapsto\bar z\). Complete flat conformal metrics on
this simply connected double are pulled back from the Euclidean plane
by entire conformal isomorphisms. Such isomorphisms are affine, giving
the single positive scale \(c\); reflection preserves these metrics.
\end{proof}

\subsection{Which data survive at a seam?}\label{cs:pointed-shadow}

In his letter to Bers, Grothendieck places a pointed disk in its
tangent plane. In the notes he asks when the resulting round disk,
the \emph{shadow}, determines the original domain
\citep[scans~18--19 and 62--64]{GrothCote67}. The distinction already
matters for a single circle. First keep the domain and vary the
center. Then fix the center and vary the domain.

\paragraph{The canonical map.}
Let \(D\) be an open conformal disk in a Riemann surface \(X\),
\(a\in D\), and \(f:(\mathbb D,0)\to(D,a)\) a biholomorphism.
Using \(T_0\mathbb D=\mathbb C\), put
\[
 \kappa_{D,a}(p)=df_0\bigl(f^{-1}(p)\bigr),\qquad
 o(D)=df_0(\mathbb D)\subset T_aX .
\]
This is the formula used by Claude Opus~5.5
in reading the letter to Bers. See also
\citep[N19]{IVNotesBers} and \citep[second study, A.1]{IVCollarStudies}.
The Schwarz lemma applied in both directions leaves only
\(f\mapsto f\circ R_\zeta\), \(R_\zeta(z)=\zeta z\), \(|\zeta|=1\)
\citep[p.~7]{IVMcMullen213b}. The factors \(\zeta\) and \(\zeta^{-1}\) cancel
in \(\kappa_{D,a}\), whose differential at \(a\) is the identity.
In an ambient coordinate \(z\) the radius is \(|(z\circ f)'(0)|\).
For \(D=\mathbb D\) take \(f(u)=(a+u)/(1+\bar a u)\). Thus
\[
 \kappa_{\mathbb D,a}(z)
  =(1-|a|^2)\frac{z-a}{1-\bar a z}\,\partial_z\big|_a .
\]
At \(a=1/2\) a circle of radius one gives a shadow of radius \(3/4\)
\citep[the pointed disk example]{IVCircleStudy}.
The concentric subdisk \(f(\lambda\mathbb D)\), \(0<\lambda\leq1\),
has shadow \(\lambda o(D)\), by precomposing \(f\) with dilation.
For the manuscript location of this scaling law see
\citep[Q1-07]{IVQShadow} and \citep[M08 and P07]{IVK67Welding}.

\paragraph{Recovering the center.}
For a Jordan boundary the map extends to the closed disks by
the boundary extension theorem, applied in bank charts as in
the \hyperref[cs:cut-banks]{cutting argument} \citep[Theorem~12.14]{IVBishopJordan}.
Its rim inherits the rotations of the tangent circle. Which
rotation structures arise this way? Scan~62 asks for compatibility
with the real projective structure. In the upper half-plane
the holomorphic group is \(\operatorname{PSL}_2(\mathbb R)\)
\citep[Theorem~1.4, p.~5]{IVMcMullen213b}. Allowing reflections
gives \(\operatorname{PGL}_2(\mathbb R)\), with a negative determinant
matrix acting by its fractional linear map on \(\bar z\).
The stabilizer of \(i\) is \(\operatorname{O}(2)/\{\pm I\}\).

Every compact subgroup fixes a center. Lift it to the matrices
of determinant \(\pm1\), a compact double cover, and average a
positive quadratic form over the lift. A change of basis turns the
invariant form into the Euclidean one. The subgroup then fixes
\(i\). A full point stabilizer fixes only that point, since in disk
coordinates it contains every rotation. This proves maximality
and recovers the point from any maximal compact subgroup.
With the boundary orientation fixed, its rotation subgroup acts
freely and transitively on the rim. Thus the compatible reduction
on scan~62 amounts to choosing the center. On the unpointed disk
no choice is invariant under all automorphisms. This is the disk
exception to the metric prescription on scan~65, noted both by Claude Opus~5.5 and in
\citep[S13 and S15]{IVNotesShadows}.

\paragraph{Circles and their duals.}\phantomsection\label{cs:circle-gauge}
Specify the arrows in the diagram on scan~53 by taking equivariant
maps of right \(S^1\)-torsors and unitary maps of Hermitian lines
\citep[M01 and P01]{IVK67Welding} \citep[S01]{IVNotesShadows}.
For a torsor \(C\) form the associated line
\[
 L=(C\times\mathbb C)/((c\zeta,z)\sim(c,\zeta z)),
 \qquad \|[c,z]\|=|z|.
\]
Choosing \(c\) gives a complex coordinate and changing \(c\)
rotates it. The unit circle is \(C\) by \(c\mapsto[c,1]\).
Every equivariant map extends uniquely by linearity, giving the
inverse to restriction. In the underlying oriented Euclidean
plane multiplication by \(i\) is the positive quarter-turn.
Changing the orientation conjugates the line. If one allows
antiunitary maps too, the group becomes
\(\operatorname{O}(2)=S^1\rtimes\{\pm1\}\), with the involution
acting by conjugation. A unit vector has a reflection stabilizer.
It is the set of orthonormal frames that is a torsor for this group
\citep[on circle actions]{IVCircleStudy}.

Reversing the circle action gives the dual line. Indeed, for a
Hermitian product linear in the first variable,
\(\bar v\mapsto (w\mapsto h(w,v))\) identifies \(\overline L\)
complex linearly with \(L^\vee\). On a complex line a choice of
closed centered round disk fixes the norm by declaring its rim
to be the unit circle. This is the \emph{gauge} on scan~53.
Dilation by positive scalars acts simply transitively on gauges.
A disk of radius \(r\) has polar of radius \(1/r\) in the dual basis,
as in the reading by Claude Opus~5.5 and
\citep[item~202]{IVTeachingSlits}.

\begin{proposition}[The reciprocal circle quotient]
\label{prop:cs-working-circle-tensor}
For two Hermitian complex lines \(L_1,L_2\), write \(S(L_i)\) for
their unit circles. Tensor multiplication induces an isomorphism
of circle torsors
\[
 (S(L_1)\times S(L_2))/\bigl((u,v)\sim(\zeta u,\zeta^{-1}v)\bigr)
       \longrightarrow S(L_1\otimes L_2),\qquad [u,v]\longmapsto u\otimes v.
\]
Multiplication by \(\rho>0\) identifies the product of this quotient
with \(\mathbb R_{>0}\) with \((L_1\otimes L_2)^\times\).
The inverse convention sends a nonzero tensor \(q\) to the unique
linear functional \(q^{-1}:L_1\otimes L_2\to\mathbb C\) satisfying
\(q^{-1}(q)=1\). In unit coordinates the corresponding toric bank
identification is \(zw=c\), \(|c|=1\).
\end{proposition}
\begin{proof}
\label{prop:cs-working-circle-tensor:proof}

Tensor multiplication is invariant under the displayed action. Given
a unit tensor, choose any \(u\in S(L_1)\); there is a unique
\(v\in S(L_2)\) with tensor \(u\otimes v\). A different choice of
\(u\) changes \(v\) by the reciprocal unit scalar, proving the
inverse and its continuity. For a nonzero tensor take
\(\rho=\|q\|\) and its unit direction. Evaluation on a nonzero
basis of the one-dimensional tensor line gives the unique dual
functional. Finally \(w=c\bar z=c/z\) on the unit circle reverses
its orientation and is the restriction of the pointed antiholomorphic
disk isomorphism \(z\mapsto c\bar z\). These formulas prove all
identifications and their dependence on the radial parameter.
\end{proof}

\paragraph{Can the shape be recovered?}
Grothendieck points out the loss of injectivity on scan~64.
The following example is due to \citep[S14]{IVNotesShadows},
also checked in \citep[item~116]{IVTeachingSlits}. Take \(r\)
small enough if working in a coordinate chart. For the special
disks obtained by infinite grafting the answer changes, as we
will see in Theorem~\ref{thm:cs-working-radius-domain}.

\begin{example}[A tangent shadow and varying domains]
\label{ex:cs-working-shadow}
For \(r>0\) and \(|\epsilon|<1/2\), the maps
\(f_\epsilon(z)=r(z+\epsilon z^2)\) are injective on \(\mathbb D\).
Their pointed image domains all have tangent shadow radius \(r\),
and distinct \(\epsilon\) give distinct embedded domains. Under a
change of ambient coordinate \(\tilde z=az+O(z^2)\), the shadow is
carried by the actual tangent map \(v\mapsto av\).
\end{example}
\begin{proof}
\label{ex:cs-working-shadow:proof}

For \(z\ne w\),
\[
 f_\epsilon(z)-f_\epsilon(w)
   =r(z-w)(1+\epsilon(z+w)),
\]
and the last factor cannot vanish because
\(|\epsilon(z+w)|<1\). The derivative at zero is the positive number
\(r\). A centered Riemann map with that derivative is unique; hence
equal pointed domains would give equal maps and equal quadratic
coefficients. The chain rule gives
\((\tilde z\circ f_\epsilon)'(0)=ar\), exactly the asserted tangent
map and no assertion about the higher jet.
\end{proof}

\begin{proposition}[The finite grafting parameterization]
\label{prop:cs-working-grafting-parameterization}
Let \(S\) be a compact connected oriented surface with \(n\geq1\)
labeled boundary components and \(2g-2+n>0\). Markings preserve
these labels and are taken in the usual boundary-to-puncture
Teichm\"uller convention. Let \(\mathcal T^{B,\geq0}(S)\)
denote its marked hyperbolic structures with each end either a
geodesic boundary or a cusp, with its boundary length equal to zero
in the latter case. Capping every positive boundary by its full
flat half-cylinder gives a mapping-class-equivariant homeomorphism
\[
 (\operatorname{cap},\ell):\mathcal T^{B,\geq0}(S)
       \longrightarrow\mathcal T_{g,n}\times[0,\infty)^n.
\]
Its restriction to each fixed boundary/cusp stratum is a
real-analytic diffeomorphism, in particular on the strictly
positive length stratum. Here capping retains the marked center
and the full embedded pointed disk; the map displayed above
records only the resulting marked surface and its length vector.
Writing this homeomorphism as \(\Psi\), the explicit formula
\[
 A_a=\Psi^{-1}\circ\bigl((X,\ell)\mapsto
                    (X,(a_i\ell_i)_i)\bigr)\circ\Psi,
       \qquad a\in[0,\infty)^n,
\]
defines an intrinsic continuous coordinatewise multiplicative monoid
action, equivariant under the mapping class action and relabelling.
The positive subgroup acts freely and transitively on the
all-positive part of each capping fiber. Its quotient on that
stratum and the monoid quotient on the whole space are both
\(\mathcal T_{g,n}\).
The maps \(A_{(1-t)\mathbf1}\), \(0\leq t\leq1\), give a
strong deformation retraction to the fully cuspidal stratum,
over the identity on the capped marked surface.
\end{proposition}
\begin{proof}
\label{prop:cs-working-grafting-parameterization:proof}

On a positive boundary, arclength \(s\in\mathbb R/\ell_i\mathbb Z\)
and cylinder height \(t\geq0\) give the actual conformal map
\[
 \zeta=\exp\!\left(\frac{2\pi i s-2\pi t}{\ell_i}\right)
       : (\mathbb R/\ell_i\mathbb Z)\times[0,\infty)
            \longrightarrow\overline{\mathbb D}\setminus\{0\}.
\]
Filling \(\zeta=0\) gives precisely the pointed cap, and changing
the arclength origin rotates its coordinate. Thus this operation
and Mondello's infinite grafting have the same marked conformal
surface, every individual length, and the same marking action;
at a cusp neither construction attaches a positive cylinder.
Mondello's Theorem~5.4 and its finite-stratum proof give the
homeomorphism and real-analytic inverses in these variables
\cite[Sections~2.1--2.2, pp.~639--640; Theorem~5.4 and proof,
pp.~659--664]{CSMondello}.

For completeness, the decorated notation in that theorem writes
a nonzero length vector as \(\ell=\rho p\), where
\(\rho=\sum_i\ell_i\) and \(p\) lies in the closed unit simplex.
The explicit maps \(\ell\mapsto(p,\rho)\) and
\((p,\rho)\mapsto\rho p\) identify its positive finite part
with the one used here. At \(\rho=0\), forgetting the direction
\(p\) identifies exactly the decorations of the same fully cuspidal
surface on both sides. The homeomorphism respects these fibers,
so it and its inverse descend continuously to the quotient.
This is the ordinary topology on nonnegative length vectors.
Positive and zero coordinates are fixed on each stratum; the
stated analytic restriction is exactly the corresponding finite
topological stratum of the cited theorem. Equivariance follows
from the identical marked-cylinder construction.
Finally multiplication of nonnegative vectors satisfies
\(a(b\ell)=(ab)\ell\) and \(\mathbf1\ell=\ell\);
conjugation by \(\Psi\) proves the monoid identities. On a
strictly positive vector \(a\ell=\ell\) forces every \(a_i=1\),
which proves freeness there. The displayed homotopy takes
\((X,\ell)\) to \((X,0)\) and fixes every point of the zero
section throughout.

For the quotients, two positive vectors over the same \(X\)
are related by their componentwise ratio. On the full space
take the equivalence relation generated by \(Y\sim A_aY\).
Multiplication never changes \(X\), and the zero multiplier
takes every vector over it to \((X,0)\), so the equivalence
classes are again the fibers. Both projections are open.
\end{proof}

\paragraph{Where uniqueness enters.}\phantomsection
\label{cs:fixed-length-rigidity}%
The cylinder coordinate explains how to pass from a core to
a puncture. Why can there be only one core with the prescribed
lengths? Here is the infinitesimal step of Mondello's argument,
in the form used in \citet[inverse infinite grafting]{IVCanonicalCaps}.
For the method with a finite grafting cylinder see
\citet[\S\S3.1--3.3]{IVScannellWolf}. The end conditions
for an infinite cylinder matter in this calculation.

Hold the lengths fixed and suppose the marked conformal surface
after grafting is stationary to first order. We use the harmonic
comparison of \citet[\S5.5, pp.~661--664]{CSMondello}, including
its regularity, linearization and estimates at the ends. On the
infinite flat cylinders the energy is reduced by subtracting
the identity density. Write \(H\) for the first variation of
the holomorphic energy density and \(V_i\) for the normal
component of the variation of the comparison map on cylinder
\(C_i\). Take \(y\) increasing from the core into the cylinder,
with the seam at zero. Then \(H\) is continuous and satisfies
\((\Delta+2K)H=0\) on each piece, where \(K=-1\) on the core
and \(K=0\) on the cylinders. Each \(V_i\) is harmonic.
The seam and cylinder relations are
\[
  (\partial_y H)_{0^-}-(\partial_y H)_{0^+}=2V_i,\qquad
  \partial_y V_i=H/2 .
\]
In the second relation a possible additive constant vanishes
by the integrability at the end on this fixed-length slice.

Set \(B=\sum_i\int_{\partial C_i}HV_i\,ds\). The cylinder
has outward normal \(-\partial_y\) at the seam. The core
has outward normal \(+\partial_y\). Truncating the ends and
using the decay in the comparison theorem gives
\[
\begin{aligned}
 \sum_i\int_{C_i}|\nabla V_i|^2\,dA
   &=-\sum_i\int_{\partial C_i} V_i\,\partial_y V_i\,ds=-B/2,\\
 \int (|\nabla H|^2-2KH^2)\,dA
   &=\sum_i\int_{\partial C_i}H\bigl(
       (\partial_y H)_{0^-}-(\partial_y H)_{0^+}\bigr)\,ds=2B .
\end{aligned}
\]
The second integral is over all pieces. These are the signs and
factors for the outward normals in the two integrations by parts.
Compare \citet[equations (1)--(2), pp.~663--664]{CSMondello}
with \citet[Remark~2.4, p.~7]{CSAIConformal2026}.
The second energy plus four times the first vanishes. Both are
nonnegative, and the core term contains \(2H^2\). Hence \(H=0\)
on the core and, by continuity and zero gradient, on the cylinders.
The jump relation now kills the normal displacement at the seams.
Mondello's comparison is isometric to first order on the core,
so its marked hyperbolic tangent vector vanishes.

At fixed lengths the source and target both have real dimension
\(6g-6+2n\). The injective differential gives a local
diffeomorphism. The properness and continuity arguments in
\citet[\S5.5 and Appendices C and D]{CSMondello} give properness
on this slice. Its nonempty image is open and closed, so the map
is a covering of pointed Teichm\"uller space. The latter is
contractible and the source is connected by length and twist
coordinates. Thus there is one sheet. When lengths vary,
\eqref{eq:cs-working-radius-cap-variation} has a constant term
that contributes to the energy in
Proposition~\ref{prop:cs-working-radius-energy}.

The length action answers a question from Grothendieck's
letter of 15 April 1984 to Lipman Bers. He asks for a retraction
independent of a decomposition into pairs of pants and proposes
multiplying the boundary lengths. He also specifies how to fill
a boundary by a cone, leaving a marked point in place of each
collapsed boundary
\citep[scans~16--18 and 65--68]{GrothCote67}. See also \citet[notes~16--18]{IVNotesBers}.
For the distinction between an abstract product and the
particular projection he wants, see
\citet[note~S18]{IVNotesShadows} and the comparison by Claude Opus~5.5 of the letter
to Bers with the later notes on filling the holes.

\paragraph{What is the quotient?}\phantomsection
\label{cs:cap-action}%
The vector of ones gives a section. Starting with any positive
vector \(\ell\) in the fiber of \(X\) one reaches each vector
\(\ell'\) of the closed fiber with a unique nonnegative
multiplier \(a_i=\ell'_i/\ell_i\). For fixed source and
target patterns of zero lengths the action is real analytic
by the stratum assertion of the proposition.

Starting instead with a zero coordinate, no multiplier
takes that coordinate back to a positive one. Thus the closed
fiber is a single equivalence class even though the forward
orbit of the zero vector consists of that vector alone.
Every continuous invariant map factors through the quotient
by restriction to the zero section. These are the two
quotients considered in the studies of the Bers letter
\citep[first study, Part~A.4, and second study, Part~A,
intrinsic multiplicative action]{IVCollarStudies}.

The quantity held fixed matters. We have kept \(X\) fixed
throughout. The proof does not identify this operation with
changing one boundary length while freezing the other coordinates
of a chosen pants decomposition. On scans~19--20 Grothendieck
himself reconsiders the suggested coordinate description
\citep[note~17]{IVNotesBers}. To see how the two questions
separate, start on the sphere marked at \(0,1,\infty\).
The capped surface is fixed automatically. Keeping the
circumference at \(0\) equal to \(2\pi\) still allows the
normalized quadratic coefficient there to change from
\(1/2\) to \(5/4\) (Example~\ref{ex:cs-working-cap-counterexample}).
The meridians of the symmetric round model give the limiting
sectors of Example~\ref{ex:cs-working-radius-orange}. Already
at lengths \((32,0,0)\) the first cap leaves its proposed
sector (Proposition~\ref{prop:cs-working-radius-orange-obstruction}).
Theorem~\ref{thm:cs-working-radius-domain} describes the
actual range of the radii. Independent scaling of the lengths
therefore gives no unrestricted dilation of the radii.
The final question about the metric after removal of a collar
on scan~21 is taken up in
Theorem~\ref{thm:cs-working-collar-nonorder}.

\section{Main statements and the exact radius domain}\label{sec:cs-working-radius-results}

For the energy identity and the area estimate we follow
\citep[\S\S2--3, pp.~4--11]{CSAIConformal2026}. The limit of the
pointed caps and the gluing map are treated there in
\S\S4--5, pp.~11--15.

Let $X$ be a connected compact Riemann surface of genus $g$, with
distinct labeled points $P=\{p_1,\ldots,p_n\}$, where
\[
                 \kappa=2g-2+n>0.
\]
Fix a nonzero tangent frame at every marked point. Equivalently, fix
a local coordinate $z_i$ with $z_i(p_i)=0$ and with prescribed first
derivative; only that derivative is used. If $D$ is a pointed embedded
disk at $p_i$, its conformal radius $R(D)$ is the positive derivative
of its normalized map $\D\longrightarrow D$ in this frame.

Choose a nonempty active set $I\subset\{1,\ldots,n\}$. Ends outside
$I$ remain cusps. Given $x=(x_i)_{i\in I}>0$, put
\begin{equation}\label{eq:cs-working-radius-variables}
             \lambda_i=\sqrt{x_i},\qquad \ell_i=2\pi\lambda_i.
\end{equation}
The infinite-grafting construction glues to each geodesic boundary a flat
cylinder of circumference $\ell_i$ and infinite length. Filling its infinite
end with one point gives the \emph{full canonical cap}; the whole cylinder
is used. For the prescribed $(X,P)$, Mondello's theorem determines exactly
one marked hyperbolic core for every positive length vector \cite[Theorem~5.4, p.~660]{CSMondello}.
Denote these cap domains, their radii, and their logarithms by
\[
 D_i(x),\qquad r_i(x)=R(D_i(x)),\qquad F_i(x)=\log r_i(x).
\]
In particular, no arbitrary truncation of a cylinder enters $r_i$.

For $a=(a_i)_{i\in I}\geq0$, define
\begin{equation}\label{eq:cs-working-radius-support}
 H(a)=\sup_{(\Omega_i)}\sum_{i\in I}a_i\log R(\Omega_i),
 \qquad H(0)=0,
\end{equation}
where the supremum runs over pairwise disjoint pointed embedded open
disks $\Omega_i\subset X$, each containing $p_i$ and no other marked
point. Set
\begin{equation}\label{eq:cs-working-radius-domain}
 K=\{y\in\R^I:a\cdot y<H(a)\text{ for every }0\ne a\geq0\}.
\end{equation}
\phantomsection\label{cs:radius-competitors}%
Weights equal to zero are allowed in this definition.

The distinction between two classes of disks will matter. For $H$ we
can use any system of disjoint pointed disks as above. Grothendieck's
\emph{admissibility} asks more \cite[scans~18, 65--66]{GrothCote67}.
On each nondegenerate boundary, rotation in a centered disk coordinate
must agree with normalized arclength translation for the canonical
metric of the complement, with the orientations matched as in capping.
The first action can be read from one disk. The second depends on the
other disks too. We shall enlarge several caps at once to estimate $H$.
This changes the complement, so the estimate alone says nothing about
admissibility of the enlarged system.

\noindent\phantomsection\label{cs:recognize-caps}%
\emph{Recognizing a canonical system.}
For a stable surface with disjoint closed disks bounded by analytic
Jordan curves, agreement of the two actions is also sufficient.
Allow any remaining marks to be cusps. Uniformize the complement
with geodesic boundary at the circles. Once one point on each
circle is fixed, agreement identifies the centered angular
parameter with arclength divided by the circumference, both
measured in turns. Thus the pointed disk map gives exactly the
boundary identification of the filled cylinder. Schwarz reflection
in analytic boundary charts extends the identification across the
seam. It identifies the two sewings conformally, and the cylinder
end fills in at the prescribed center. Conversely the arclength
construction makes the two actions agree. With rough boundaries
the extension step is a welding question.
See \citep[scans~65--66]{GrothCote67},
\citep[M09]{IVK67Welding}, \citep[S16--S17]{IVNotesShadows},
the reading by Claude Opus~5.5 and the criterion in
\citep[Study~026]{IVCanonicalCaps}.

\begin{theorem}[The exact radius domain]\label{thm:cs-working-radius-domain}
For every stable marked $(X,P)$, every nonempty active set $I$, and
every choice of tangent frames, $H$ is finite and continuous on the
closed nonnegative cone. For nonzero $a,b\geq0$,
$H(a+b)=H(a)+H(b)$ holds exactly when $a$ and $b$ lie on the same positive ray.
Thus $H$ is strictly convex on $\{a\geq0:\sum_i a_i=1\}$.
The set $K$ is nonempty, open, convex, and
closed under decreasing any coordinate. The map
\[
 F:(0,\infty)^I\longrightarrow K
\]
is a real-analytic diffeomorphism. Its Jacobian is symmetric positive
definite, so $F=\grad\Phi$ for a strictly convex real-analytic potential
$\Phi$, unique up to a constant. Moreover,
\begin{equation}\label{eq:cs-working-radius-defect-main}
              0<H(x)-x\cdot F(x)\leq\kappa.
\end{equation}
The domain $K$ is also exactly the set of logarithmic radius vectors
of systems of pairwise disjoint closed analytic disks avoiding the
other marked points. Thus each such vector has a unique canonical
cap system with those radii, although the original disks need not
be canonical. If $|I|\geq2$, $K$ is not a Cartesian product across any nontrivial partition of the active coordinates.
\end{theorem}

\sourcecredit{For the radius domain and the bound on the defect see \citep[Theorem~A, p.~3]{CSAIConformal2026}. The equality criterion and the obstruction to a product are in \citep[Proposition~4.3, pp.~13--14]{CSAIConformal2026}.}

In particular, each positive diagonal entry of the Jacobian gives strict
increase of the corresponding radius as its squared length increases with
the remaining lengths fixed. The theorem specifies no general sign for
off-diagonal entries and makes no assertion that equality of radii
determines equality of embedded disk domains.

For the next theorem, a \emph{Jenkins--Strebel disk system with weights
$a$} consists of one disk about each mark of positive weight. We
require these to be \emph{all} the components of the complement
of the critical graph of $Q_a$. Here $Q_a$ is holomorphic off the
marks, with double-pole coefficient $-a_i$ at each positive-weight
mark and at most simple poles at the remaining marks. The latter
lie on the graph. The closed horizontal trajectories in the $i$th
disk have circumference $2\pi\sqrt{a_i}$. We recall the existence and equality theorem in every stable type in
Section~\ref{sec:cs-working-radius-strebel}.

\begin{theorem}[Every large-length limit]\label{thm:cs-working-radius-limit}
Let $x^{(m)}\in(0,\infty)^I$ satisfy
\[
 T_m=\sum_i x_i^{(m)}\longrightarrow\infty,
 \qquad x^{(m)}/T_m\longrightarrow a\geq0,
 \qquad \sum_i a_i=1.
\]
For $J=\{i:a_i>0\}$, the domains $D_i(x^{(m)})$, $i\in J$,
converge in pointed conformal-kernel sense to the Jenkins--Strebel
disks of $Q_a$, their normalized maps converge locally uniformly,
and their radii converge to the corresponding positive radii $R_i(a)$. For $i\notin J$, $r_i(x^{(m)})\to0$, and every
normalized disk-map limit is the constant map $p_i$. Also
\[
 H(a)=\sum_{i\in J}a_i\log R_i(a),\qquad
 \lim_{t\to\infty}\frac{\Phi(x_0+ta)-\Phi(x_0)}t=H(a)
\]
for every $x_0>0$ and every $a\geq0$.
\end{theorem}

\sourcecredit{For the limiting disks and the vanishing radii see \citep[Theorem~4.1, p.~11]{CSAIConformal2026}.
The first study in \citep[Part~A.2]{IVCollarStudies} uses a
general scale $t_m\to\infty$. If $x^{(m)}/t_m\to p\geq0$ with
$p\ne0$, then $T_m/t_m\to\sum p_i$. Thus $a=p/\sum p_i$.
Scaling the differential by a positive constant changes the
circumferences together and leaves its disks fixed. Throughout
this limit the marked conformal surface is fixed.}

The convergence here uses the marked center in the definition of the
conformal kernel; it includes no claim about Hausdorff convergence of the
boundary sets. When the normalized lengths converge to $p$, the
associated weights are proportional to $p_i^2$. Using $p_i$ itself as
the weight would omit the squaring in the definition of the variables.

Here is the graph form of the result. Let $\Gamma$ be a connected
labeled graph with vertices $v$, internal edges $E$, and a set $L$
of active external legs. At $v$ fix a compact marked Riemann surface
$X_v$ with one marked point for every incident flag and any additional
cuspidal marks, and assume $\kappa_v=2g_v-2+n_v>0$.
Put $A=E\sqcup L\ne\varnothing$. A variable $x_e$ occurs at both
flags of edge $e$, including the two distinct flags of a loop; a
variable $x_l$ occurs once at its external leg. Write $B_vx$ for the
resulting vector of active squared lengths at $v$ and put
\begin{equation}\label{eq:cs-working-radius-graph-data}
 \begin{split}
 H_\Gamma(a)&=\sum_v H_v(B_va),\qquad
 G(x)=\sum_v B_v^{\mathsf T}F_v(B_vx),\\
 K_\Gamma&=\{y\in\R^A:a\cdot y<H_\Gamma(a)
                         \text{ for every }0\ne a\geq0\}.
 \end{split}
\end{equation}
Vertices without active flags contribute zero to these sums.
The $e$th component of $G$ is $\log r_h+\log r_{h'}$ for its two
flags; the $l$th component is the external $\log r_l$.
Normalize the cap coordinates $w_h,w_{h'}$ by their tangent frames.
The toric twist $c_e\in S^1$ glues their boundary circles by
$w_hw_{h'}=c_e$ and determines the nonzero tangent tensor
\begin{equation}\label{eq:cs-working-radius-tensor}
                     q_e=c_e r_hr_{h'}.
\end{equation}
The displayed scalar represents a tensor in
$T_{p_h}X_v\otimes T_{p_{h'}}X_{v'}$ in the chosen frames.

\begin{theorem}[The exact geodesic-gluing image]\label{thm:cs-working-radius-graph}
In this setting, $G:(0,\infty)^A\to K_\Gamma$ is a real-analytic
diffeomorphism with symmetric positive definite Jacobian. Equal-length
geodesic gluing, with toric twists, has precisely the image
\[
 \bigl\{(q_e,r_l):
       ((\log|q_e|)_{e\in E},(\log r_l)_{l\in L})\in K_\Gamma\bigr\},
\]
and every choice of edge phases occurs exactly once for each length
vector. This image is a proper open subset of the full nonzero
tensor and positive-radius fiber. Its inclusion in that fiber is
a homotopy equivalence, naturally under changes of tangent frames
and finite automorphisms of the labeled construction. The same
conclusions hold fiberwise as the marked normalizations vary.
The surgery map is proper to its image, but is not proper to the
unrestricted target fiber. For a fixed labeled fiber, both spaces
have fundamental group $\mathbb Z^E$.
\end{theorem}

\sourcecredit{For the diffeomorphism and the gluing image see \citep[Theorem~5.1, p.~15]{CSAIConformal2026}. For properness, the topology of the labeled fiber and prescribed disks
see \citep[Theorem~C, p.~6, and Section~6, pp.~26--27]{IVCollarPaper}.
The earlier component paper is \citep[Theorem~C and Section~6]{IVRadiusComponent}.}

The phase $c_e$ is obtained from a fully marked real Fenchel--Nielsen
twist by its integral-twist quotient. Accordingly, the construction above
takes that quotient in both spaces; alternatively one can use the lifted
phase variable in both. Equivariance preserves the homotopy equivalence
after the corresponding finite quotients and hence gives the induced
fundamental-group isomorphism. The displayed value $\mathbb Z^E$ applies to the
labeled fiber, without an assertion of that value for a finite quotient.

\paragraph{The precise classical inputs.}
Mondello's infinite-grafting theorem supplies the unique canonical core
and its finite-face analytic dependence
\cite[Theorem~5.4 and its proof, pp.~659--664]{CSMondello}.
Arbarello--Cornalba supply the weighted extremal disks and their equality
case, including zero weights
\cite[Definition~31, Theorem~33, Lemma~35 and Theorem~36, pp.~149--155]{CSArbarelloCornalba}.
The exact conversion of their reduced modulus to the radius is
\(\dot M_i=\log R_i/(2\pi)\), with circumference
\(L_i=2\pi\sqrt{a_i}\), so their weighted sum is
\(2\pi\sum_i a_i\log R_i\).
Mondello's Theorem~5.12, p.~666, gives the differential limit on a fixed
conformal surface. The proofs below obtain pointed-disk and radius
convergence from the uniform area defect and the extremal equality case.

\begin{remark}[Scope of the WKB argument]\label{rem:cs-working-radius-wkb-scope}
\label{rem:cs-working-radius-wkb-scope:proof}

Two steps of the arXiv v2 derivation in \citet[Sections~2.1--2.2, pp.~8--11]{CSFirat2023} require additional justification. In equation~(2.16), subtracting two Fuchsian equations is valid if they have the same nonzero solution; prescribed local monodromy conjugacy classes alone do not supply such a common solution. In equations~(2.18)--(2.19), double-pole dominance for each fixed $\lambda$ does not bound the accessory coefficients by $O(\lambda^2)$. Indeed, for any $n>2$ and constants $a,c>0$,
\[
 \frac{a\lambda^2}{|z|^2}>\frac{c\lambda^n}{|z|}
 \quad\text{whenever}\quad
 0<|z|<\frac{a}{c}\lambda^{2-n}.
\]
The neighborhood can shrink with $\lambda$. A uniform neighborhood, or a separate global estimate, is needed for that inference. These observations concern the displayed arguments. Existence and uniqueness of the canonical grafting, and its differential limit, follow from the cited theorems of Mondello; the pointed-cap limit below follows from the uniform area estimate and the Arbarello--Cornalba extremal theorem.
\end{remark}

For Grothendieck's proposed disks on the three-marked sphere
\citep[scans~18--21]{GrothCote67}, see
Proposition~\ref{prop:cs-working-radius-orange-obstruction}.

\subsection{Finite cap coordinates}

A coordinate germ includes its holomorphic Taylor coefficients; the germ of an unspecified open neighborhood does not.

\begin{theorem}[Finite cap data]\label{thm:cs-working-cap-finite-jets}
Let $(X;P)$ be a connected compact Riemann surface of genus $g$, with
$n\geq1$ distinct labeled marks and $\kappa=2g-2+n>0$.
Choose a local coordinate $z$ at one mark $p$.
For two canonical infinite graftings with length vectors
$\ell,\widetilde\ell\in[0,\infty)^n$, suppose the lengths at $p$ are
positive. If $w,\widetilde w$ are their pointed unit-cap coordinates, put
$h=w/w'(0)$ and $\widetilde h=\widetilde w/\widetilde w'(0)$, where the
derivatives use $z$. Set $N=6\kappa+1$. Then
\[
       h-\widetilde h=O(z^{N+1})
       \quad\Longrightarrow\quad \ell=\widetilde\ell.
\]
The associated projective connections, marked cores and every canonical
cap also coincide. If the two lengths at $p$ are known to be equal, the
sufficient bound improves to $N=2\kappa+1$.

In addition, the normalized $N$-jet of a single cap determines its
projective connection by a finite system of linear equations. Once that
system is solved, all boundary lengths are obtained from its double-pole
coefficients.
\end{theorem}

\sourcecredit{For the two jet bounds and the linear reconstruction see \citep[Theorem~B, p.~3]{CSAIConformal2026}.}

The bound is sufficient; its optimality is not asserted. Dividing by the
linear coefficient discards the conformal radius and any phase. Thus the
information in this theorem is different from the radius coordinates of
Theorem~\ref{thm:cs-working-radius-domain}. No estimate for recovery from noisy
coefficients is implicit in this exact assertion.

\subsection{A single separating cut}\label{sec:cs-working-cap-question}

Let \(S=S_{0,4}\) be an oriented sphere with four individually labeled punctures.
Fix a simple closed separating curve \(\alpha\), up to isotopy, which divides the punctures into two specified pairs.
Its geodesic representative for a complete finite-area hyperbolic metric has length \(\ell>0\).
Cutting along it gives two labeled hyperbolic pairs of pants with boundary lengths \((\ell,0,0)\); zero denotes a cusp.
The pair of pants with these lengths is unique up to the prescribed isometry conventions.
Length and twist coordinates, including cusp ends, are recalled by \citet[\S2.2, p.~640]{CSMondello}.

Attach to the geodesic boundary a semi-infinite flat cylinder of circumference \(\ell\), then fill its puncture.
This is the infinite grafting construction of \citet[\S5.4, pp.~659--660]{CSMondello}.
Equivalently, attach the unit disk by normalized hyperbolic arclength.
The resulting sphere has three distinguished points: the cap center and the two cusps.
Let \(z\) be its unique global coordinate taking these points, in their fixed order, to \(0,1,\infty\).
For a holomorphic cap coordinate \(w\), rotated so that its first derivative is positive, write
\begin{equation}\label{eq:cs-working-cap-radius-definition}
z=r(\ell)w+O(w^2),\qquad |w|=1\text{ on the seam},\qquad r(\ell)>0.
\end{equation}
Thus \(r\) is the derivative from the unit disk to the capped sphere.
This is a tangent-vector normalization.

On the two capped components write the coordinates as \(z_+,z_-\).
The node tensor is expressed as
\begin{equation}\label{eq:cs-working-cap-tensor-definition}
q\,\left.\frac{\partial}{\partial z_+}\right|_0
 \otimes\left.\frac{\partial}{\partial z_-}\right|_0,
\qquad q\in\C^\times.
\end{equation}
Choose the normalized twist angle \(\theta\in\R/2\pi\Z\) so that increasing it multiplies this coefficient by \(e^{i\theta}\).
The zero of this angle fixes only a choice of relative phase.
The unrestricted target in this labeled one-node problem is \(\C^\times\).

\subsubsection{The two main theorems}

On the right half-plane use the analytic logarithm of \(\Gamma\) that is real on the positive real axis.
Put
\begin{equation}\label{eq:cs-working-cap-gamma-phase}
\xi=\frac{\ell}{4\pi},\qquad
\phi(\xi)=\operatorname{Im}\!\left(
\log\Gamma(1+i\xi)-\log\Gamma\!\left(\tfrac12+i\xi\right)\right).
\end{equation}
There are two gamma quotients here, with different behavior
under passage to the principal argument. By
Lemma~\ref{lem:cs-working-cap-positive-phase},
\(0<\phi(\xi)<\pi/4\) for \(\xi>0\). Thus the principal argument
of the quotient in \eqref{eq:cs-working-cap-gamma-phase} gives
exactly this phase. The distinction matters for the
\hyperref[cs:unreduced-gamma]{unreduced coefficient} in the
developing map \citep[p.~5]{IVCapRecover}.

\begin{theorem}[Exact radius and exact tensor image]\label{thm:cs-working-cap-exact}
For the labeled geodesic capping construction just defined,
\begin{equation}\label{eq:cs-working-cap-main-radius}
r(\ell)=4\exp\!\left(\frac{\phi(\xi)-\pi/4}{\xi}\right),
\qquad \xi=\frac{\ell}{4\pi}.
\end{equation}
The function \(r:(0,\infty)\to(0,4)\) is a real-analytic diffeomorphism with \(r'(\ell)>0\).
Its endpoint behavior is
\begin{equation}\label{eq:cs-working-cap-main-endpoints}
r(\ell)=16\exp\!\left(-\frac{\pi^2}{\ell}+O(\ell^2)\right)
\quad(\ell\downarrow0),
\qquad
\lim_{\ell\to\infty}r(\ell)=4.
\end{equation}
The tensor coefficient is
\begin{equation}\label{eq:cs-working-cap-main-map}
Q(\ell,\theta)=r(\ell)^2e^{i\theta}.
\end{equation}
Consequently
\[
Q:(0,\infty)\times(\R/2\pi\Z)
 \longrightarrow\{q\in\C:0<|q|<16\}
\]
is a real-analytic diffeomorphism.
In the coordinates \((\ell,\theta)\) and \((\operatorname{Re}q,\operatorname{Im}q)\), its real Jacobian determinant is \(2r(\ell)^3r'(\ell)>0\).
Its composite with the inclusion into \(\C^\times\) induces an isomorphism of fundamental groups, taking a positive full twist to the positive generator.
\end{theorem}

The theorem determines both the possible tensors and their inverse length coordinate.
The radius sixteen is a strict boundary of the image, attained only as a limiting size.
For comparison, Koebe's quarter theorem gives the weaker bound \(|q|\le16\) for any two embedded caps omitting the two labeled punctures; Section~\ref{sec:cs-working-cap-bound} gives this consequence with its exact normalization.
The unrestricted target contains \(q=17\), which is already outside the image.

To formulate the complex-analytic assertion, let \(\T(S)\) have its natural Teichm\"uller complex structure and let \(D_\alpha\) denote the positive Dehn twist about \(\alpha\).
Define
\begin{equation}\label{eq:cs-working-cap-complex-domain}
\mathcal C=\T(S)/\langle D_\alpha\rangle.
\end{equation}
Fenchel--Nielsen coordinates upstairs are \((\ell,\tau)\in(0,\infty)\times\R\), with arclength twist \(\tau\), and
\begin{equation}\label{eq:cs-working-cap-twist-period}
D_\alpha(\ell,\tau)=(\ell,\tau+\ell),
\qquad \theta=\frac{2\pi\tau}{\ell}\pmod{2\pi}.
\end{equation}
The quotient is a complex manifold because the deck action is free and properly discontinuous.
Its underlying real cylinder is the domain in Theorem~\ref{thm:cs-working-cap-exact}.

For a holomorphic coordinate on this cylinder, use the
\hyperref[cs:period-two]{period of the branched double cover}.
A full turn of the twist adds $\ell$ to the arclength parameter
and adds two, up to orientation, to the elliptic period ratio.

\begin{theorem}[Failure of holomorphicity]\label{thm:cs-working-cap-nonholomorphic}
With the natural complex structure on \(\mathcal C\) in \eqref{eq:cs-working-cap-complex-domain}, the canonical tensor map
\[
Q:\mathcal C\longrightarrow\C^\times
\]
is not holomorphic. More generally, for every continuous strictly
monotone function $h:(0,\infty)\to(0,\infty)$, the radial coordinate
$h(\ell)e^{i\theta}$ is not holomorphic on $\mathcal C$.
In particular, although the canonical \(Q\) has invertible real
differential, it cannot realize a complex-algebraic \emph{\'etale}
map with these complex structures.
\end{theorem}

The complex structure in this statement is part of its hypothesis.
One can always transport the complex structure of the punctured disk by the real diffeomorphism in Theorem~\ref{thm:cs-working-cap-exact}; Theorem~\ref{thm:cs-working-cap-nonholomorphic} concerns the natural Teichm\"uller structure instead.
Both the exact image and this distinction occur already for one cut, so neither requires a simultaneous analysis of several nodes.

\subsubsection{Known results and the contribution here}

The capping operation and the tangent-tensor target come from \cite[scans~74--78]{GrothCote67}.
Koebe's theorem, in the normalization of \citet[\S\S7.1.2--7.1.4, pp.~142--143]{CSLangley}, supplies the general size obstruction.
Mondello's infinite grafting theorem is substantially broader than the one-pant construction used here: its map is a real-analytic diffeomorphism on the finite topological strata in its stated parameter spaces \citep[Theorem 5.4, p.~660]{CSMondello}.
It does not identify the single tangent coefficient \(q\), nor does a real-analytic conclusion imply holomorphicity.

The explicit uniformization is closely related to the hyperbolic three-string vertex of \citet{CSFirat2021}.
His equations (3.11), (3.13), (3.14a), (3.23) and (3.30)--(3.34), pp.~14--17 and 24--25, give the projective connection, hypergeometric solutions, connection coefficients and local mapping-radius construction for general boundary data.
The general radius is also explicitly printed by \citet[arXiv v2 equation (3.11), p.~11]{CSFiratTadpole}; its specialization \(R(\lambda,0,0)\), with \(\lambda=\ell/(2\pi)\), is the gamma expression used here.
The formula is compared below by an explicit identity of continuous logarithms.
We state the uniformization formulas as inputs, determine the continuous phase and its adjacent geodesic in the labeled cap convention, and prove strict monotonicity for all positive lengths.
This gives the exact tensor image and its inverse, followed by the independent obstruction to holomorphicity.

The argument from the cusp to the tensor follows
\citet[Theorem~A, \S\S4--6]{IVExactCapping}. See also
\citet[Theorem~B, p.~5, and \S\S7--9, pp.~15--20]{IVCapRecover}.
The key choice comes at the cusp. One must follow the angle
continuously all the way from the cap centre to identify the first
geodesic met on the return journey.

Theorems~\ref{thm:cs-working-radius-domain} and~\ref{thm:cs-working-radius-graph} determine, for every stable graph, the exact domain of the logarithmic radii and the exact image of geodesic gluing; Corollary~\ref{cor:cs-working-radius-small-graphs}, for a separating edge between two three-marked spheres, gives the same punctured disk of radius sixteen as Theorem~\ref{thm:cs-working-cap-exact}, without a formula for~\(r\). What this part adds is the explicit radius as a global coordinate, with its inverse, and Theorem~\ref{thm:cs-working-cap-nonholomorphic}.

For the complex-analytic conclusion, the crucial inputs are \citet[Lemma 4.1, p.~229]{CSWolpert}, identifying arclength twist as a Hamiltonian vector field, and \citet[Main Theorem; arXiv version p.~2]{CSBrockMargalit}, identifying all Weil--Petersson isometries.
The latter theorem explicitly includes the four-punctured sphere, a low-complexity case that must not be dropped from its scope.
These are known theorems, stated in the form used in Section~\ref{sec:cs-working-cap-nonholomorphic}; the argument here applies them to the normalized tensor coordinate.

\subsection{Independent branch lengths and isotopy}

\hispassage{cap-reciprocal-question}

In cote~67, scans~74--80, Grothendieck associates a nonzero
tangent tensor to a boundary pairing. In discussing the inverse
he asks whether the seam produced by sewing is geodesic and
whether changing the polar disks changes the sewn surface
\citep[scans~78--80]{GrothCote67}. These questions suggest a
further test. If we replace a seam by its geodesic representative
in the same isotopy class, do we recover the same tensor?
Local plumbing starts with chosen coordinate germs, whereas
canonical capping determines the germs from the entire bordered
component.

We first specify the finite-dimensional data. Let $\Gamma$ be a connected labeled stable graph, with internal edge set $E$ and active external leg set $L$. At each vertex $v$ fix a compact marked Riemann surface $X_v$. Its marked points are the incident flags and any additional cuspidal points; write their total number as $n_v$ and require $2g_v-2+n_v>0$. A loop has two distinct flags. Let $\mathcal H$ be the set of active flags, so $|\mathcal H|=2|E|+|L|$. Fix nonzero tangent frames at those points. Unless a statement concerns variation of the normalization, the $X_v$ and these frames remain fixed.

For a vector $s=(s_h)_{h\in\mathcal H}>0$, the hyperbolic boundary length at flag $h$ is
\begin{equation}\label{eq:cs-working-toric-length}
                  \ell_h=2\pi\sqrt{s_h}.
\end{equation}
Infinite grafting attaches a flat half-cylinder of that circumference to the geodesic boundary. Filling its infinite end gives a full pointed cap $D_h(s)\subset X_v$. Mondello's theorem gives the unique marked core for every positive length vector \cite[Theorem~5.4, p.~660]{CSMondello}. The adjective \emph{full} excludes arbitrarily shortened cylinders. Write $r_h(s)>0$ for the cap's conformal radius in the chosen frame and $w_h$ for its pointed unit-disk coordinate, with derivative $1/r_h$ at its center.

\begin{definition}[Toric boundary pairing]\label{def:cs-working-toric-pairing}
A pairing of the two boundary circles at an edge $e=\{h,h'\}$ is toric if, in their pointed disk coordinates, it has the form
\begin{equation}\label{eq:cs-working-toric-pairing}
                   w_hw_{h'}=c_e,\qquad c_e\in S^1.
\end{equation}
It is the boundary value of a pointed antiholomorphic disk isomorphism. Its tangent tensor is represented in the fixed frames by
\begin{equation}\label{eq:cs-working-toric-tensor}
                       q_e=c_e r_h(s)r_{h'}(s).
\end{equation}
The toric source consists of the length vector and the actual circle pairings, hence of $(s,c)\in(0,\infty)^{\mathcal H}\times(S^1)^E$.
\end{definition}

To check the scalar, let \(f_h\) and \(f_{h'}\) be the inverse
disk charts. The invariant expression is
\[
 q_e=c_e\,df_{h,0}(1)\otimes df_{h',0}(1).
\]
Replacing the parametrizations by \(f_h(\alpha\,\cdot)\) and
\(f_{h'}(\beta\,\cdot)\) for unit scalars changes the coefficient
to \(c_e/(\alpha\beta)\). The derivatives absorb both factors.
In the fixed frames the positive derivatives therefore give
\eqref{eq:cs-working-toric-tensor}
\citep[both studies, A.1]{IVCollarStudies}
\citep[Definition~1.2, p.~11]{IVCollarPaper}
\citep[(5.2), p.~15]{CSAIConformal2026}.
In the symmetric four-puncture example the modulus becomes
\(r(\ell)^2\) \citep[the four-puncture coordinate]{IVRibbonSewing}.

\paragraph{Recovering one radius from the other.}\phantomsection\label{cs:polar-radius}
For two tangent lines and \(q\ne0\) in their tensor product,
contraction gives an isomorphism \(L_1^\vee\to L_2\).
The inverse pairing \(\beta_q=q^{-1}\) takes the value one on
\(q\). In bases with \(q=b\,e_1\otimes e_2\) it sends
\((z_1e_1,z_2e_2)\) to \(z_1z_2/b\). Given the first closed
gauge disk \(B_1\), the second is forced by polarity
\citep[scans~53, 75 and 78]{GrothCote67},
as in the reading of the two disks by Claude Opus~5.5.
Indeed,
\[
 B_2=\{w\in L_2:|\beta_q(v,w)|\leq1\text{ for all }v\in B_1\}
     =\{z_2e_2: |z_2|\leq |b|/r_1\}.
\]
On the two rims the equation \(\beta_q(v,w)=1\) pairs each
\(v\) with exactly one \(w\). Thus \((q,B_1)\) recovers both
gauges and the pairing. With just the gauges fixed, the possible
tensors form a circle. With just the tensor fixed, the freedom
in the gauges is \((r_1,r_2)\mapsto(t r_1,r_2/t)\), \(t>0\).
For \(b=6e^{i\pi/3}\) both \((2,3)\) and \((4,3/2)\) work
\citep[example on reciprocal gauges]{IVCircleStudy}. This
calculation takes place in the tangent lines. To realize the
disks by full caps one must also impose the simultaneous radius
conditions below.

A real marked twist contains more information than a phase $c_e$. We use circle pairings, or equivalently divide full marked twists by integral twists on both sides. This convention is retained throughout.

For each component let
\[
 F_v(s|_v)=(\log r_h(s))_{h\text{ at }v}.
\]
The radius theorem (Theorems~\ref{thm:cs-working-radius-domain}--\ref{thm:cs-working-radius-graph}) identifies $F_v$ with the gradient of a strictly convex real-analytic potential $S_v$, with positive definite Hessian. Its image is the open convex downward domain
\begin{equation}\label{eq:cs-working-toric-component-domain}
 K_v=\{z:a\cdot z<H_v(a)\text{ for all }0\ne a\geq0\},
 \qquad
 H_v(a)=\sup_{(\Omega_h)}\sum_h a_h\log R(\Omega_h),
\end{equation}
where the $\Omega_h$ are disjoint pointed embedded disks avoiding the other marked points. We set $H_v(0)=0$ and allow zero weights. Components with no active flags contribute no variables.

Let $P:\R^{\mathcal H}\to\R^{E\sqcup L}$ add the two entries of an edge and retain each external entry. Put
\begin{equation}\label{eq:cs-working-toric-target}
 \begin{split}
 H_\Gamma(a)&=\sum_v H_v((P^{\mathsf T}a)|_v),\\
 V_{\rm rad}&=\{y:a\cdot y<H_\Gamma(a)\text{ for every }0\ne a\geq0\},\\
 V&=V_{\rm rad}\times(S^1)^E.
 \end{split}
\end{equation}
Here $y_e=\log|q_e|$ and $y_l=\log r_l$. The word \emph{radius} in this target records a number, not a complete embedded external disk.

Choose an orientation of each edge and let $D:\R^{\mathcal H}\to\R^E$ take the difference of its plus and minus entries. Thus
\begin{equation}\label{eq:cs-working-toric-difference}
                     d_e=s_{e,+}-s_{e,-}.
\end{equation}

\begin{theorem}[All toric fibers]\label{thm:cs-working-toric-fibers}
The map
\[
 (s,c)\longmapsto(PF(s),c,Ds),\qquad F=\prod_v F_v,
\]
is a real-analytic diffeomorphism
\begin{equation}\label{eq:cs-working-toric-product}
 (0,\infty)^{\mathcal H}\times(S^1)^E
       \ \simeq\ V\times\R^E.
\end{equation}
Its first two coordinates are exactly the tensor and external-radius map. In cap-logarithm coordinates each radial fiber is the nonempty relatively open convex set
\[
          \left(\prod_vK_v\right)\cap P^{-1}(y)
\]
of dimension $|E|$. In squared-length coordinates every signed difference vector $d\in\R^E$ occurs exactly once in each fiber.

The zero section $d=0$ is simultaneous equal-length geodesic sewing. Multiplication of $d$ by $1-u$, $0\leq u\leq1$, gives a fiber-preserving strong deformation retraction onto that section. These assertions vary real analytically in local marked normalization parameters. They commute with changes of edge orientations, graph relabellings and tangent frames. After a finite stabilizer quotient they describe a vector orbibundle; a coarse fiber need not be a vector space.
\end{theorem}

\sourcecredit{For the parameters on each fiber see \citep[Theorem~5.2, pp.~16--18]{CSAIConformal2026}.
See also \citep[first study, A.1, unequal paired lengths]{IVCollarStudies},
\citep[Theorem~A]{IVToricComponent} and
\citep[Theorem~G, p.~12, and Section~16, pp.~43--45]{IVCollarPaper}.}

The theorem compares two sources with the same numerical target. It does not say that unequal-length sewings in a fiber give the same uncut Riemann surface. The next two results show that this generally fails.

Take two copies of $\PP^1$, with coordinates $z,w$ and markings $0,1,\infty$ on each. At their zero markings choose holomorphic coordinate germs
\begin{equation}\label{eq:cs-working-toric-general-germs}
 g_i(z)=z+\tfrac12z^2+\beta_i z^3+O(z^4),\qquad i=1,2.
\end{equation}
Plumb by $g_1(z)g_2(w)=t$. On the resulting four-marked sphere normalize the first infinity to $\infty$, the first point $1$ to $1$, and the second infinity to $0$. Denote the coordinate of the second point $1$ by $\Lambda(t)$.

\begin{theorem}[The cubic sewing coefficient]\label{thm:cs-working-toric-cubic}
The normalized coordinate is holomorphic at $t=0$ and satisfies
\begin{equation}\label{eq:cs-working-toric-cubic-general}
 \Lambda(t)=t-\frac12t^2+
 \left[\frac9{16}-\frac54(\beta_1+\beta_2)+4\beta_1\beta_2\right]t^3
 +O(t^4).
\end{equation}
This is the Taylor expansion of the actual analytic plumbing family. No fourth or higher coefficient of either germ contributes to the displayed cubic coefficient.

For the canonical caps of two pairs of pants, each with one geodesic boundary of length $2\pi\lambda_i$ and two cusps, in the marked normalization $0,1,\infty$, the derivative-one coordinate at the cap has
\[
 \beta_i=\frac5{16}+\frac1{16(\lambda_i^2+4)}.
\]
Consequently the cubic coefficient in \eqref{eq:cs-working-toric-cubic-general} is
\begin{equation}\label{eq:cs-working-toric-cubic-cap}
            \frac{11}{64}
              +\frac1{64(\lambda_1^2+4)(\lambda_2^2+4)}.
\end{equation}
\end{theorem}

\sourcecredit{For the cubic term see \citep[Theorem~7.2, p.~22]{CSAIConformal2026}.}

\begin{theorem}[Failure of isotopy descent]\label{thm:cs-working-toric-isotopy}
There is a fixed labeled four-punctured Riemann sphere $X$ with an analytic separating circle $C$ for which the canonical pairing after cutting is toric. Let $C_{\rm geo}$ be its complete-hyperbolic geodesic representative. The circles are isotopic, and the canonical pairing for $C_{\rm geo}$ is also toric, but their nonzero tangent tensors differ after the two labeled capped normalizations are identified with the same two three-marked spheres. Thus the raw canonical tensor does not descend to the isotopy class of the cut, even within the torically compatible class.
\end{theorem}

\sourcecredit{For the two isotopic cuts see \citep[Theorem~C, p.~4]{CSAIConformal2026}.}

Theorem~\ref{thm:cs-working-toric-isotopy} concerns two cuts on one fixed surface. Distinct cut surfaces with a common tensor would not by themselves establish it.

\subsubsection*{Credit, known inputs, and scope}

The questions and geometric constructions are Grothendieck's. Scan~74 uses the canonical metric of each cut component. Scan~75 attaches a tensor to the pointed-cap antiisomorphism; its star means the deleted zero section. Scan~78 separately introduces the reciprocal conormal tensor. Scans~79--80 explicitly distinguish the seam from its geodesic representative and question the proposed independence from polar radii. We treat these as questions and tentative proposals, not as an established theorem attributed to their author. The dimension count below is derived independently of a doubtful digit in scan~77.

Infinite grafting and the parametrization of canonical cores are due to Mondello. The analytic radius domain, its energy identity and its graph image are those of the radius sections; the normalized cap coefficients are in Proposition~\ref{prop:cs-working-cap-coefficients}. We state exactly the inputs used in Section~\ref{sec:cs-working-toric-fibers}. The new fiber assertion here concerns arbitrary positive branch lengths, rather than the equal-length source of the radius theorem.

The analytic plumbing family and local deformation coordinates
are classical \cite[Section~8 and Theorems~9.11 and~10.1]{CSHubbardKoch}.
Grauert's constant-cohomology theorem and its correction justify the
analytic normalized meromorphic coordinate
\cite[Section~7, items~4--6, Satz~5, pp.~62--64]{CSGrauert}
\cite{CSGrauertCorrection}. Proposition~\ref{prop:cs-working-cutoff-independence}
proves the exact fixed-coordinate cutoff isomorphism. The cubic
calculation then checks what changes when the retained cap germs vary.

The quasisymmetric welding theorem and rectifiable-boundary regularity used later are established results. Our small boundary examples explain what those results do and do not say about scans~55--61 and~71--73. No unrestricted characterization of weldable homeomorphisms, and no recovery of an undefined historical regularity class, is asserted.

\subsection{Removing a nonuniform collar}

In cote~67, scan~21, Grothendieck asks for a useful comparison between the canonical hyperbolic metrics before and after deleting an open boundary collar, with a pair of pants as a particular example~\cite{GrothCote67}. The preceding leaf relates the question to a proposed description of pants by disks on the sphere. The collar question itself imposes no equidistance condition on the new boundary and asserts no monotonicity theorem.

Throughout, $(M,g)$ is a compact connected oriented smooth surface with nonempty geodesic boundary, Gaussian curvature $-1$ and Euler characteristic $\chi(M)<0$. Write its boundary components as $B_1,\ldots,B_b$, of lengths $L_1,\ldots,L_b$. In a disjoint inward Fermi collar of $B_i$, let $r\ge0$ be distance from the old boundary and $s\in\R/L_i\mathbb Z$ its original arclength coordinate. Then
\begin{equation}\label{eq:cs-working-collar-fermi}
                   g=dr^2+\cosh^2r\,ds^2.
\end{equation}
After deleting disjoint smooth open boundary collars without changing the diffeomorphism type, denote the remaining compact surface by $M'$. Bordered uniformization gives its unique conformally compatible hyperbolic metric with geodesic boundary, which we write
\[
                         g'=e^{2u}g|_{M'}.
\]
Thus $u>0$ at a point means that every nonzero tangent vector has greater length in $g'$ there; $u<0$ means the reverse.

The normal $n$ always points \emph{out of $M'$}. Our signed boundary curvature is the outward component of the acceleration of a unit tangent:
\begin{equation}\label{eq:cs-working-collar-convention}
                     k_g=g(\nabla_TT,n).
\end{equation}
Our Laplacian is $\Delta_g=\operatorname{div}_g\nabla$. These conventions matter: at a constant-width cut $r=d$, the normal is $-\partial_r$ and $k_g=\tanh d$.

\begin{theorem}[Shape response and failure of pointwise order]\label{thm:cs-working-collar-nonorder}
Let $(M,g)$ satisfy the hypotheses above. Choose smooth positive periodic functions $a_i(s)$, and for sufficiently small $\epsilon>0$ cut along
\[
                    r=\epsilon a_i(s),\qquad i=1,\ldots,b.
\]
Write $M_\epsilon$ for the remaining surface and $g'_\epsilon=e^{2u_\epsilon}g|_{M_\epsilon}$ for its geodesic-boundary hyperbolic metric. After any smooth family of identifications $F_\epsilon:M\to M_\epsilon$ with $F_0=\mathrm{id}$,
\begin{equation}\label{eq:cs-working-collar-shape-main}
 u_\epsilon\circ F_\epsilon=\epsilon h+O(\epsilon^2)
 \quad\text{in }C^2(M),\qquad
 (\Delta_g-2)h=0,\quad \partial_nh=a_i-a_i''\text{ on }B_i.
\end{equation}
The derivative $h$ is independent of the identifications; the primes mean differentiation in original boundary arclength.

For every sufficiently large integer $N$, take
\begin{equation}\label{eq:cs-working-collar-family}
 k=\frac{2\pi N}{L_1},\qquad
 a_1(s)=1+\frac12\cos(ks),\qquad a_i=1\quad(i>1).
\end{equation}
Then, for all sufficiently small positive $\epsilon$, the function $u_\epsilon$ is negative at the new first-boundary point with $s=\pi/k$ and positive somewhere else. The new boundaries are analytic, embedded, disjoint and strictly inward. For every fixed finite $m$ they can be made arbitrarily close to the original boundaries in $C^m$.
\end{theorem}

The theorem applies to every compact hyperbolic pair of pants and every compact one-holed torus, as well as every other surface in the stated class. It shows why an inclusion of bordered surfaces alone does not decide the pointwise order of their geodesic-boundary metrics. The boundary curvature enters the comparison through its normal derivative, and an oscillation of the cut changes that datum by its second arclength derivative.

The next result removes the unspecified frequency and perturbation threshold in one fixed example. A hyperbolic pair of pants is a sphere with three disks removed, equipped with a curvature $-1$ metric and geodesic boundary.

\begin{theorem}[A fixed analytic example]\label{thm:cs-working-collar-explicit}
Let $(M,g)$ be the hyperbolic pair of pants whose three boundary lengths are $2\pi$. On $B_1$, choose $s=0$ at the foot of the shortest perpendicular to $B_2$. Put
\begin{equation}\label{eq:cs-working-collar-fixed}
 N=10^4,\qquad \epsilon=10^{-14},\qquad
 a_1(s)=1+\tfrac12\cos(Ns),\qquad a_2=a_3=1.
\end{equation}
Delete the collars $0\le r<\epsilon a_i(s)$. They are analytic, embedded, disjoint and strictly inward. For the resulting geodesic-boundary hyperbolic metric $g'=e^{2u}g$, the point on the first new boundary with $s=\pi/N$ satisfies
\begin{equation}\label{eq:cs-working-collar-numeric-bound}
                         u<-2999\cdot10^{-14}<0.
\end{equation}
The same function is positive at another point of the remaining pair of pants.
\end{theorem}

\sourcecredit{For both theorems see \citep[Theorems~J and K,
pp.~14--15, proofs in Part~V, Sections~21--24, pp.~54--62]{IVCollarPaper}.
The distinction between constant and oscillating cuts is developed in
\citep[collar comparisons]{IVCollarStudies}.}

A constant cut has positive outward curvature. An oscillating cut of
the same mean depth need not have this sign. In the first variation the
second derivative multiplies the frequency component by $k^2$ in
absolute value. The Neumann problem damps it by only one power of $k$.
This is how an arbitrarily thin inward cut can shorten some tangent
vectors while increasing the total area of the retained surface.

For uniformization with prescribed constant boundary curvatures,
including zero, see \citet[Lemma~2.1, arXiv v1 p.~3]{CSRupflin}.
Her curvature has the opposite sign to \eqref{eq:cs-working-collar-convention}.
The disjoint collars come from the classical collar theorem
\cite[Theorem~2.18 and proof, pp.~22--24]{CSMcMullen}.
The comparison gives a boundary value problem and a first variation.
An explicit metric in the proposed disk parameters remains a separate
question.

\section*{Cap radii and geodesic gluing}
\section{Regularity and the energy identity}\label{sec:cs-working-radius-energy}

Regularity and the energy identity give the analytic radius coordinates.
Our sign convention is $\Delta=\operatorname{div}\grad$: integration by parts places a minus sign
before the Dirichlet integral. Denote by $M_x$ the hyperbolic core with
all its inactive cusp ends, and by $g_x$ the metric obtained by extending
the core metric across the active cylinders as a flat metric.
If $w_i:D_i(x)\to\D$ is the normalized cap coordinate, then
\begin{equation}\label{eq:cs-working-radius-flat}
                   g_x=x_i\left|\frac{dw_i}{w_i}\right|^2
                  \quad\hbox{on }D_i(x)\setminus\{p_i\}.
\end{equation}

\begin{lemma}[Analytic variation and seam regularity]\label{lem:cs-working-radius-regularity}
On each fixed active stratum, the cap coordinates, their radii, and
their analytic boundary curves vary real analytically with $x$,
locally in the parameter and on compact subsets of the corresponding
coordinate neighborhoods. The metric $g_x$ is $C^{1,1}$ across each
seam and smooth on each side. Its first parameter variations have
continuous traces there and smooth one-sided normal derivatives.
The same assertions apply with any fixed set of inactive cusps.
In local marked normalization coordinates and real-analytic nonzero
tangent frames, these quantities are jointly real analytic in the
normalization and the positive length parameters.
\end{lemma}

\sourcecredit{For a fixed marked surface see \citep[Lemma~2.1, pp.~5--6]{CSAIConformal2026}. For the inverse gluing map one also needs variation of that surface \citep[Theorem~5.1, p.~15]{CSAIConformal2026}. We give the joint argument below.}

\begin{proof}
\label{lem:cs-working-radius-regularity:proof}

We first express the analytic Teichm\"uller family in coordinate charts
on the fixed surface. The analytic
part of Mondello's theorem cited in Section~\ref{sec:cs-working-radius-results} supplies an analytic
family of marked hyperbolic cores on a finite positive-length
stratum. Choose spatially smooth representatives on one differentiable
core using local Fenchel--Nielsen polygons: their finitely many sides
and side isometries depend analytically on lengths and twists. Fixed
smooth cutoffs interpolate their coordinate identifications on a compact
truncation, and standard cusp coordinates identify the ends. The collar
adjustments below modify these representatives; the identity away from
the collars refers to this initial trivialization. Choose a conformal collar coordinate $\zeta=u+iy$ in which $u$ has period
$2\pi\lambda_i$. Place the seam at $y=0$ and the core on the side $y<0$. The
extension across the seam then has the expression
\begin{equation}\label{eq:cs-working-radius-seam-model}
 g_x=\begin{cases}\sec^2y\,|d\zeta|^2,&y\leq0,\\
                         |d\zeta|^2,&y\geq0.
       \end{cases}
 \qquad w_i=\exp\bigl((-y+iu)/\lambda_i\bigr).
\end{equation}
At zero, the two logarithmic densities have identical values and first
derivatives. Their second derivatives stay bounded separately on the two
sides, giving the claimed $C^{1,1}$ regularity.

When the length becomes $\lambda_i'=b\lambda_i$, transport the collar and its cylinder
using the scalings $u'=bu$ and $y'=by$. Relative to $|d\zeta|^2$, the pulled-back
core and cylinder densities are $b^2\sec^2(by)$ and $b^2$. Thus this transport
preserves the complex structure near the seam and on the whole cap, as
well as the cap coordinate displayed in \eqref{eq:cs-working-radius-seam-model}. To extend the transport
over the core, multiply the analytic coordinate displacements by fixed
smooth cutoff functions in larger collar charts. Outside those charts
retain the identity. At each inactive puncture use a conformal
identification in standard cusp coordinates. This constructs a
real-analytic family of spatially smooth complex structures on the same
differentiable punctured surface. Its Beltrami coefficient vanishes near
every seam and puncture. Shrinking the parameter neighborhood makes its
uniform norm less than one.

The parameter-dependent Beltrami theorem, in the spatially smooth
form of El Emam and Sagman
\cite[Theorem~A, p.~1, and \S2.3]{CSElEmamSagman}, now makes normalized uniformizing
maps analytic in the parameter in every finite local Sobolev norm.
If the coefficient norm is bounded by $k<1$, choose $p>2$ so that
$kN_p<1$, where $N_p$ is the Beurling-transform norm. The cited theorem
then applies in every required finite local Sobolev order, and Sobolev
embedding gives the needed smooth local dependence. The reflected
coefficient only needs to be bounded across the reflection circle;
spatial smoothness is used inside the covering disk. We apply its holomorphic dependence statement to a local complexification
of the real-analytic family. Lift the Beltrami coefficient to the reference
surface's disk universal cover, then reflect across its boundary circle
to obtain a coefficient on the sphere. The reflected family is
real analytic in $L^\infty$, so it has the local complexification required by
the theorem; the reflection operation itself need not be holomorphic in
the parameter. The normalized solution preserves the unit circle.
Deck invariance of the lifted coefficient implies that conjugation by this
solution sends the deck transformations to holomorphic disk automorphisms.
Their analytic dependence follows by choosing three distinct interior
points $z_j$: the automorphism corresponding to $\gamma$ is determined
by $f_x(z_j)\mapsto f_x(\gamma z_j)$, and all six points depend analytically on the parameter.
The fixed marked conformal class makes these uniformizing groups
conjugate. Normalize a conjugacy using three distinct attracting fixed
points of hyperbolic deck transformations. The fixed points depend
analytically because they are simple roots of their respective
M\"obius fixed-point equations. Descending the resulting normalized
uniformizations gives analytic conformal identifications with $(X,P)$.
Stability eliminates the remaining ambiguity: a conformal automorphism
isotopic to the identity is the identity.

Near a seam or marked point the Beltrami coefficient is zero.
The identifications there are holomorphic. At a filled puncture they
extend holomorphically and fix its label. Choose a fixed small circle
in that end whose image lies in a fixed target coordinate chart.
Parameter dependence on this circle is analytic, so Cauchy's coefficient
integrals give analytic dependence of every Taylor coefficient at the
filled point, in particular its nonzero derivative. Choose the phase of each cap coordinate so that its nonzero derivative
in the tangent frame is positive. Both this phase and the derivative's
modulus depend locally real analytically, giving the claimed dependence
of the coordinates, radii and boundary curves. Parameter differentiation
of the common first jets in \eqref{eq:cs-working-radius-seam-model} yields continuous first metric
variations with derivatives from either side. This argument requires no
agreement of the second derivatives across the seam.

For the joint assertion, carry a local marked-normalization parameter
through the same construction. Mondello's analytic inverse grafting
then gives analytic core representatives in both sets of parameters.
The normalized Beltrami solutions and their conjugated deck groups are
jointly analytic. Their quotients provide the usual local analytic
charts of the marked universal curve. In these charts the cap maps and
Cauchy coefficient integrals above depend jointly analytically; choosing
analytic nonzero tangent frames gives the stated joint radius functions.
The conjugacy to a single fixed group was used only when the
normalization parameter was fixed, and is not required for this family
assertion.
\end{proof}

Fix $x$ and a tangent vector $a\in\R^I$. In a fixed conformal
coordinate write $g_x=e^{2u_x}|dz|^2$ and set $h_a=\delta_a u_x$.
The difference of two log densities under a parameter variation
is scalar, so this defines a function on $X\setminus P$.
On cap $i$ put
\begin{equation}\label{eq:cs-working-radius-variation-functions}
 c_{i,a}=\frac{a_i}{2x_i},\qquad
 V_{i,a}=\lambda_i\operatorname{Re}(\delta_a\log w_i),\qquad
 y=-\lambda_i\log|w_i|.
\end{equation}
The derivative of $\log w_i$ is single valued and holomorphic
through $p_i$, because every varied $w_i$ has the same simple zero.
Thus $V_{i,a}$ is harmonic on the filled cap. Differentiating
\eqref{eq:cs-working-radius-flat} gives
\begin{equation}\label{eq:cs-working-radius-cap-variation}
 h_a=c_{i,a}-\partial_y V_{i,a},\qquad
 V_{i,a}(p_i)=-\lambda_i(DF(x)a)_i.
\end{equation}
The moving seam is $\log|w_i|=0$, so its displacement into the cap
has normal velocity $V_{i,a}$. With $ds=\lambda_i\,d\theta$ on the
seam $\Gamma_i$, the mean-value identity gives
\begin{equation}\label{eq:cs-working-radius-seam-mean}
 \int_{\Gamma_i}V_{i,a}\,ds=-2\pi x_i(DF(x)a)_i.
\end{equation}

\begin{lemma}[The transmission equations]\label{lem:cs-working-radius-transmission}
The first variation satisfies
\[
 (\Delta_{g_x}-2)h_a=0\quad\hbox{on }M_x,
 \qquad \Delta_{g_x}h_a=0\quad\hbox{on every flat cap}.
\]
Using the same unit normal $\partial_y$, directed from core to cap,
on both sides of a seam, its normal derivatives satisfy
\begin{equation}\label{eq:cs-working-radius-jump}
       \partial_yh_a|_{\mathrm{cap}}
       -\partial_yh_a|_{\mathrm{core}}=V_{i,a}.
\end{equation}
At active ends $h_a=c_{i,a}+O(e^{-y/\lambda_i})$ and
$V_{i,a}=V_{i,a}(p_i)+O(e^{-y/\lambda_i})$, with the same decay
for their nonconstant derivatives. At an inactive cusp, with
$Y=-\log|z|$, $h_a=O(Y^{-1})$ and its unit-normal derivative is
$O(Y^{-1})$. All Dirichlet integrals below are finite, as is
$\int_{M_x}h_a^2\,dA$; the end terms in their Green identities vanish.
\end{lemma}

\sourcecredit{For the seam and end conditions see \citep[Lemma~2.2, p.~6]{CSAIConformal2026}.}

\begin{proof}
\label{lem:cs-working-radius-transmission:proof}

The curvature equation is $\Delta_z u_x=e^{2u_x}$ on the core
and $\Delta_z u_x=0$ on a cap. Differentiation, justified by
Lemma~\ref{lem:cs-working-radius-regularity}, proves the interior equations.
At $y=0$, formula \eqref{eq:cs-working-radius-seam-model} gives second normal derivatives $1$ on
the core side and $0$ on the cap side. Differentiate the matching
first-derivative identity along the moving seam. Terms from varying the
normal cancel because the full first jets match. The remaining
displacement contributes $V_{i,a}$, proving \eqref{eq:cs-working-radius-jump}. In a fixed Euclidean
conformal chart the same computation introduces $e^u$ in the velocity
and $e^{-u}$ in the normal derivative, so their product leaves the identity
unchanged.

Expand $\delta_a\log w_i$ holomorphically at the cap center. Every nonconstant term
is a positive power of $w_i$, whose absolute value is $e^{-y/\lambda_i}$; this gives
the active-end estimates. For an inactive cusp write its varying
uniformizing coordinate as $q_s(z)=b_sz+O(z^2)$, so that
\[
 g_s=\frac{|dq_s|^2}{|q_s|^2(\log|q_s|)^2},\qquad b_s\ne0.
\]
Differentiating the logarithmic density gives $O(Y^{-1})+O(e^{-Y})$. Its derivative in
$Y$ is $O(Y^{-2})+O(e^{-Y})$, and the angular derivative is $O(e^{-Y})$. Comparison with
the cusp metric $(dY^2+d\theta^2)/Y^2$ now shows that both the Dirichlet integral and the
$L^2$ integral converge. The truncating circle has length $O(Y^{-1})$, while
the polarized Green term on it is $O(Y^{-3})+o(1)$. Thus the cusp contribution
vanishes in the limit. The exponential estimates give the same vanishing
on each active cylinder. These bounds also apply to the polarized
expressions for two distinct tangent vectors, establishing all the
stated convergence claims.
\end{proof}

\begin{proposition}[The positive energy identity]\label{prop:cs-working-radius-energy}
For $a,b\in\R^I$, define
\[
 \begin{split}
 \mathcal E(h_a,h_b)&=
   \int_{X\setminus P}\langle\nabla h_a,\nabla h_b\rangle_{g_x}\,dA
                   +2\int_{M_x}h_ah_b\,dA,\\
 \mathcal D(V_a,V_b)&=
   \sum_{i\in I}\int_{D_i(x)\setminus\{p_i\}}
        \langle\nabla V_{i,a},\nabla V_{i,b}\rangle_{g_x}\,dA.
 \end{split}
\]
Then
\begin{equation}\label{eq:cs-working-radius-energy}
             \pi b^{\mathsf T}DF(x)a
               =\mathcal E(h_a,h_b)+\mathcal D(V_a,V_b).
\end{equation}
Consequently $DF(x)$ is symmetric positive definite.
\end{proposition}

\sourcecredit{For the energy formula see \citep[Proposition~2.3, p.~7]{CSAIConformal2026}.}

\begin{proof}
\label{prop:cs-working-radius-energy:proof}

Truncate all ends, integrate the transmission equations separately
on the core and caps, and then let the truncation tend to infinity.
Lemma~\ref{lem:cs-working-radius-transmission} removes all end terms.
The outward normal of the core is $+\partial_y$, whereas the
outward normal of the cap at its seam is $-\partial_y$.
Equation~\eqref{eq:cs-working-radius-jump} therefore gives
\[
             \mathcal E(h_a,h_b)
                   =-\sum_i\int_{\Gamma_i} V_{i,a}h_b\,ds.
\]
The function $V_{i,b}$ is harmonic, and by
\eqref{eq:cs-working-radius-cap-variation} its outward normal derivative
at the seam is $h_b-c_{i,b}$. A second Green identity gives
\[
 \mathcal D(V_a,V_b)
  =\sum_i\int_{\Gamma_i}V_{i,a}(h_b-c_{i,b})\,ds
  =\sum_i\int_{\Gamma_i}V_{i,a}h_b\,ds
                      +\pi\sum_i b_i(DF(x)a)_i,
\]
where the last equality is \eqref{eq:cs-working-radius-seam-mean}.
Adding proves \eqref{eq:cs-working-radius-energy}.

The right-hand side is symmetric. With $b=a$ it is nonnegative.
If it is zero, the gradient of $h_a$ vanishes on every region,
and its square integral makes $h_a=0$ on the positive-area
hyperbolic core. Continuity at the seams gives $h_a=0$ on the caps.
Its limit there is $c_{i,a}$, so every $a_i=0$.
This proves strict positivity.
\end{proof}

\begin{corollary}[Log-density normalization of the energy identity]
\label{cor:cs-working-density-energy}
Write \(g_x=e^{2u_x}|dz|^2\), \(h_v=\delta_vu_x\), and
\(\psi_v=\delta_v\log(g_x)=2h_v\). Keep the harmonic cap function
\(V_{i,v}=\lambda_i\operatorname{Re}(\delta_v\log w_i)\).
Then the exact log-density version of the energy identity is
\[
 \begin{split}
 4\pi\,v^{\mathsf T}DF(x)w
 ={}&\int_{X\setminus P}
 \bigl(\langle\nabla\psi_v,\nabla\psi_w\rangle
                       +2\mathbf1_{M_x}\psi_v\psi_w\bigr)\,dA_{g_x}\\
 &+4\sum_i\int_{D_i(x)\setminus\{p_i\}}
                 \langle\nabla V_{i,v},\nabla V_{i,w}\rangle\,dA_{g_x}.
 \end{split}
\]
All integrals converge, and the right side is positive for
\(v=w\ne0\).
\end{corollary}
\begin{proof}
\label{cor:cs-working-density-energy:proof}

The coordinate-independent metric ratio satisfies
\(\log(g_{x+tv}/g_x)=2(u_{x+tv}-u_x)\), giving the exact map
\(\psi_v=2h_v\). Multiply Proposition~\ref{prop:cs-working-radius-energy}
by four and substitute this identity in its first quadratic form.
Its symmetry permits interchanging \(v,w\). The second form uses
the same \(V\), hence retains its factor four. The convergence and
strict positivity are those already proved in the transmission and
energy identities.
\end{proof}

\begin{corollary}[The potential and global injectivity]\label{cor:cs-working-radius-potential}
There is a real-analytic strictly convex function $\Phi$ on
$(0,\infty)^I$, unique up to a constant, with $\grad\Phi=F$.
The map $F$ is injective and is a real-analytic local diffeomorphism.
For a change of local coordinates
\(\widetilde z_i=a_i z_i+O(z_i^2)\), \(a_i\ne0\), put
\(b_i=\log|a_i|\). The exact transports are
\[
\begin{aligned}
 \widetilde r_i&=|a_i|r_i,\qquad
 \widetilde F=F+b,\\
 \widetilde H(c)&=H(c)+c\cdot b,\qquad
 \widetilde K=K+b,\\
 \widetilde\Phi(x)&=\Phi(x)+b\cdot x
\end{aligned}
\]
up to the additive constant allowed in the potential.
\end{corollary}

\sourcecredit{For the potential and injectivity see \citep[Corollary~2.5, p.~8]{CSAIConformal2026}. The change of frame follows by transforming the first derivative.}

\begin{proof}
\label{cor:cs-working-radius-potential:proof}

Proposition~\ref{prop:cs-working-radius-energy} makes the one-form
$\sum_i F_i\,dx_i$ closed. The positive orthant is convex, so its
path integral defines $\Phi$; its Hessian is $DF>0$.
For $x\ne x'$ the segment between them lies in that orthant and
\[
 (x'-x)\cdot(F(x')-F(x))
  =\int_0^1(x'-x)^{\mathsf T}
       DF(x+t(x'-x))(x'-x)\,dt>0.
\]
This proves injectivity. Analytic local inversion follows from
the nonzero determinant of $DF$ and
Lemma~\ref{lem:cs-working-radius-regularity}.

For each pointed disk map \(f_i\), the chain rule gives
\((\widetilde z_i\circ f_i)'(0)=a_i(z_i\circ f_i)'(0)\).
Taking absolute values and logarithms proves the first two transport
formulas. In the defining support supremum every summand acquires
the fixed term \(c_i b_i\); this gives \(\widetilde H\), and
substitution into its strict inequalities gives \(\widetilde K\).
Differentiating \(\Phi(x)+b\cdot x\) gives \(F+b\), proving the
potential formula. These translations preserve the Hessian and the
inverse parametrization on each active face.
\end{proof}

\section{Uniform bounds and the exact radius domain}\label{sec:cs-working-radius-image}

Uniform estimates at both ends of the length range supply the
compactness needed to pass from local inversion to the global radius
parametrization.

\begin{lemma}[The peripheral-cover radius bound]\label{lem:cs-working-radius-cover}
There are finite constants $C_i>0$, depending only on $(X,P)$ and
the tangent frames, such that every embedded pointed disk at
$p_i$ avoiding the other marks has radius at most $C_i$. Normalized maps of such disks form
a normal family in the peripheral cyclic cover. A sequence whose
radii stay bounded away from zero has a subsequence converging to an embedded
pointed disk, in pointed conformal-kernel sense. Limits of disjoint
disks have disjoint interiors.
\end{lemma}

\sourcecredit{For the compactness argument see \citep[Lemma~3.1, p.~8]{CSAIConformal2026}.}

\begin{proof}
\label{lem:cs-working-radius-cover:proof}

Use the complete hyperbolic metric of finite area on $X\setminus P$. A positive
peripheral loop about $p_i$ corresponds to a parabolic deck
transformation, whose cyclic quotient is conformally $\D^*$. The
projection $\pi_i:\D^*\to X\setminus P$ extends over the origin with value $p_i$. It has
nonzero derivative there, since its end at zero maps with degree one onto
a sufficiently small cusp neighborhood. Denote the derivative's modulus
in the given tangent frame by $C_i$.

For a pointed embedding $f:\D\to X$ avoiding the other marks,
choose the inverse of $\pi_i$ at the filled cusp and lift $f$ there.
The local lift continues over $\D^*$ because a small circle about zero
generates its fundamental group and the lift already closes on that
circle. This fixes the same end of the cover for every disk. The lift
$\widetilde f:\D\to\D$ fixes zero and is injective. Schwarz's lemma
therefore yields
\[
              R(f(\D))=C_i|\widetilde f'(0)|\leq C_i.
\]
The lifts form a normal family because their values remain in the unit
disk. A positive lower bound for the radii makes the derivative of
every subsequential limit nonzero. Without it even the maps
$u\mapsto f(\rho u)$, $\rho\downarrow0$, tend to a constant.
Write $f$ now for the projection of a nonconstant limit of lifts.
That limit is univalent by Hurwitz's theorem, and $\pi_i$ is locally
univalent even at the filled cusp. To check
injectivity after projection, assume two distinct points have the same
projected image. Disjoint small neighborhoods of these points give two
local inverse branches. Uniform convergence and the argument principle
then force the corresponding approximating images to overlap, which
contradicts their injectivity. Applying this reasoning to two members of
a disjoint disk system proves disjointness of the limiting interiors.
The covering projection omits every other marked point, so these limits
continue to omit them.

It remains to identify the kernel. Finitely many local inverse charts
cover any compact subset of the limiting image, and this compact set
therefore lies in all sufficiently late approximating images. Conversely,
take a connected open neighborhood of the center with that eventual
containment property for its compact subsets. Exhaust it by relatively
compact connected open sets containing the center. On each, all sufficiently
late inverses take values in $\D$. Montel's theorem and a diagonal choice
give a single limit on the neighborhood. Near the center it agrees with
the local inverse of $f$, so is nonconstant. By the maximum principle
its values are in $\D$. Composing with $f$ gives the identity near the
center and hence everywhere on the neighborhood. This proves the reverse
inclusion and pointed conformal-kernel convergence.
\end{proof}

\noindent\phantomsection\label{cs:radius-compact-alternative}%
\emph{Bounds on the compact surface.}
The first study in \citep[Part~A.2, cap limits]{IVCollarStudies}
also obtains compactness directly in each genus. On the sphere
put the center at $0$ and two omitted marks at $1,\infty$.
The quarter theorem bounds the derivative modulus by $4$
(Proposition~\ref{prop:cs-working-cap-koebe}).
On a flat torus of area $A$, fix a lift of the center and write
a lifted map as $h(u)=\sum_{k\geq0}a_ku^k$. Its projection is
injective, so by integration on concentric disks
\[
 \pi|a_1|^2\leq\pi\sum_{k\geq1}k|a_k|^2
       =\int_{\D}|h'|^2\,dA\leq A.
\]
In either plane coordinate the growth bound for a univalent map,
$|h(u)-h(0)|\leq |h'(0)|\,|u|/(1-|u|)^2$, gives local boundedness
\citep[Theorem~3.2.11, p.~42]{IVBeliaev}.
In genus at least two lift to the uniformizing disk with the center
fixed over $p_i$ and use Schwarz's lemma. The derivative has norm at
most $2$ for the Euclidean source and the curvature $-1$ metric
on the target, since the disk density at zero is $2$
\citep[second study, A.1]{IVCollarStudies}. Frame changes multiply the
radius bound by a fixed factor. In all three arguments it is the
positive lower bound that keeps the limit nonconstant. The same
local inverse argument then applies, with Hurwitz's theorem in a
chart at each omitted mark.

\begin{lemma}[Support continuity on zero-weight faces]\label{lem:cs-working-radius-support-continuity}
The function $H$ in \eqref{eq:cs-working-radius-support} is finite, convex,
positively homogeneous, and continuous on $[0,\infty)^I$.
The set $K$ in \eqref{eq:cs-working-radius-domain} is open, convex, and
closed under coordinatewise decrease.
\end{lemma}

\sourcecredit{For continuity on the faces of the cone see \citep[Lemma~3.2, p.~8]{CSAIConformal2026}.}

\begin{proof}
\label{lem:cs-working-radius-support-continuity:proof}

Set $U_i=\log C_i$ with the constants from Lemma~\ref{lem:cs-working-radius-cover}. A fixed collection of
small disjoint disks bounds $H(a)$ below by a finite number, whereas
$a\cdot U$ bounds it above. The supremum defining the support is a supremum
of linear functions, which proves convexity and positive homogeneity.
Continuity at a face of the cone follows by writing the complementary
cost as
\[
 \mathcal J(a)=a\cdot U-H(a)
    =\inf_{(\Omega_i)}\sum_i a_i\bigl(U_i-\log R(\Omega_i)\bigr).
\]
Consider $a^{(m)}\to a\geq0$. Given $\varepsilon>0$, for all sufficiently large $m$ one
has $a_i^{(m)}\geq(1-\varepsilon)a_i$ on every coordinate where $a_i>0$. All remaining costs are
nonnegative, and taking their infimum therefore gives $\mathcal J(a^{(m)})\geq(1-\varepsilon)\mathcal J(a)$.
For the opposite estimate, select a disk system whose cost at $a$
differs from the infimum by at most $\varepsilon$, using $\mathcal J(a)$ for that
infimum. The cost of this fixed system is continuous in the weights,
whence $\limsup_m \mathcal J(a^{(m)})\leq \mathcal J(a)+\varepsilon$. The same reasoning covers $a=0$, proving continuity of
$\mathcal J$ and hence of $H$.

Fix $y\in K$. The gap $H(a)-a\cdot y$ has a strictly positive minimum on the
compact simplex defined by $a\geq0$ and $\sum_i a_i=1$. A small perturbation of
$y$ preserves that positive gap and proves openness. Convex
combinations preserve each defining strict inequality. Decreasing a
coordinate also preserves each inequality because its coefficient is
nonnegative.
\end{proof}

\begin{lemma}[Collar enlargement and uniform collapse]\label{lem:cs-working-radius-collar}
For every finite $x>0$, the canonical caps can be enlarged
simultaneously to pairwise disjoint pointed disks avoiding the other
marks, with all radii strictly larger. More quantitatively,
\begin{equation}\label{eq:cs-working-radius-collar-bound}
 F_i(x)\leq U_i-
   \frac{\arctan(\operatorname{csch}(\pi\sqrt{x_i}))}{\sqrt{x_i}}.
\end{equation}
Consequently $F(x)\in K$, and $F_i(x)\to-\infty$ as $x_i\to0$,
uniformly in all other coordinates. The following smaller widths
give an explicit simultaneous enlargement:
\[
 Y(\lambda)=\arctan\!\left(\frac{1}{2\sinh(\pi\lambda)}\right),
 \qquad \eta_i=\frac{Y(\lambda_i)}{\lambda_i}.
\]
There are pairwise disjoint pointed disks with logarithmic radii
\(F_i(x)+\eta_i\). Consequently, for every \(0\ne a\geq0\),
\[
 H(a)-a\cdot F(x)\geq\sum_i a_i\eta_i>0,
 \qquad F_i(x)\leq H(e_i)-\eta_i.
\]
Here \(e_i\) is the \(i\)-th standard basis vector, and this last
estimate also gives uniform collapse as \(\lambda_i\downarrow0\).
\end{lemma}

\sourcecredit{See \citep[Lemma~3.3, p.~9]{CSAIConformal2026}.
The enlarged disks are competitors in \eqref{eq:cs-working-radius-support}.
The smaller widths used for the weighted bound are those of
\citep[Lemma~A.1, p.~668]{CSMondello}, applied in the second study in
\citep[simultaneous enlargement]{IVCollarStudies}.}

\begin{proof}
\label{lem:cs-working-radius-collar:proof}

Apply the two-sided collar theorem on the double of the hyperbolic core.
Restricting the resulting disjoint collars to one half gives inward
half-collars at all boundary geodesics, of width
\[
       w(\ell)=\operatorname{arcsinh}\bigl(1/\sinh(\ell/2)\bigr).
\]
The presence of cusp ends does not change this application. The displayed
normalization is the one in \cite[Theorem~2.18, pp.~22--24]{CSMcMullen}.
In normal distance $t$ and arclength $u$ the collar metric is
$dt^2+\cosh^2t\,du^2$. Its conformal height in the $y$ coordinate
of \eqref{eq:cs-working-radius-seam-model} is
\[
        \int_0^{w(\ell)}\frac{dt}{\cosh t}
                  =\arctan(\sinh w(\ell)).
\]
Adjoining this collar to the flat cap multiplies its conformal
radius by the exponential of this height divided by $\lambda_i$.
If necessary use widths just below $w(\ell_i)$ and take a limit.
The enlarged disks are disjoint and avoid all other marks.
For the explicit simultaneous choice, use the strictly smaller Fermi
width
\[
 d_i=\operatorname{arcsinh}\!\left(\frac{1}{2\sinh(\pi\lambda_i)}\right)
       <w(2\pi\lambda_i).
\]
Indeed the hyperbolic area on one side is
$\ell_i\int_0^{d_i}\cosh t\,dt=\ell_i/(2\sinh(\ell_i/2))$,
as in Mondello's lemma. Its conformal height is exactly
\(Y(\lambda_i)\), so the cap
logarithms become \(F_i+\eta_i\). Inserting this disk system into
the defining supremum of \(H(a)\) proves the displayed lower bound;
choosing \(a=e_i\) gives the coordinate bound. Since
\(Y(\lambda)\to\pi/2\) as \(\lambda\downarrow0\), it gives the
claimed uniform collapse.
Lemma~\ref{lem:cs-working-radius-cover} bounds their radii by $C_i$ and gives
\eqref{eq:cs-working-radius-collar-bound} after $\ell_i=2\pi\sqrt{x_i}$.

Every nonzero nonnegative weight sees a strict increase of the
weighted logarithmic radius, so $a\cdot F(x)<H(a)$.
As $x_i\to0$, the arctangent in the numerator tends to $\pi/2$.
The bound is independent of every other coordinate, proving the
uniform collapse assertion.
\end{proof}

\begin{lemma}[The full-width radius estimate]
\label{lem:cs-working-full-collar-bound}
Put \(B_i:=C_i\), where \(C_i\) are the radius constants of
Lemma~\ref{lem:cs-working-radius-cover}. Then
all canonical cap radii satisfy
\[
 r_i(x)\leq B_i\exp\!\left[
   -\frac{\arctan(\operatorname{csch}(\pi\sqrt{x_i}))}{\sqrt{x_i}}
 \right].
\]
This retains the full classical collar width; the smaller collars in
Lemma~\ref{lem:cs-working-radius-collar} additionally permit simultaneous strict
enlargement.
\end{lemma}
\begin{proof}
\label{lem:cs-working-full-collar-bound:proof}

Put \(\lambda=\sqrt{x_i}\) and \(\ell=2\pi\lambda\).
The classical collar has Fermi width
\(w=\operatorname{arsinh}(\operatorname{csch}(\ell/2))\).
For every \(0<d<w\), its isothermal transverse width is
\[
 y(d)=\int_0^d\operatorname{sech}r\,dr=\arctan(\sinh d).
\]
Joining this annulus to the cap enlarges its normalized disk coordinate
radius from one to \(e^{y(d)/\lambda}\). The resulting pointed disk
is embedded and omits all other marked points, so
\(r_i(x)e^{y(d)/\lambda}\leq B_i\). Letting \(d\uparrow w\)
gives the formula. The collar existence and width are the precise
classical input of \cite[Section~2.9, Theorem~2.18]{CSMcMullen}.
\end{proof}

\begin{proposition}[The uniform area defect]\label{prop:cs-working-radius-defect}
For all $x>0$,
\[
                        0<H(x)-x\cdot F(x)\leq\kappa.
\]
\end{proposition}

\sourcecredit{For the uniform defect bound see \citep[Proposition~3.4, p.~9]{CSAIConformal2026}.}

\begin{proof}
\label{prop:cs-working-radius-defect:proof}

Gauss--Bonnet gives core area $2\pi\kappa$. Every loop peripheral to $p_i$
has length at least $\ell_i$ in the grafted metric. Indeed, projection of
each flat cylinder onto its seam defines a retraction to the core that
does not increase length. There the boundary geodesic minimizes length
in its free homotopy class: in the double, lift the class to the axis of
its hyperbolic deck transformation.

Write an annulus of modulus $m$ as the cylinder $(\R/\mathbb Z)\times(0,m)$, and write its
metric as $\rho^2(d\theta^2+ds^2)$. A lower length bound $\ell$ for its horizontal loops
gives, by Cauchy--Schwarz,
\begin{equation}\label{eq:cs-working-radius-annulus-area}
 \area\geq\int_0^m\left(\int_0^1\rho\,d\theta\right)^2ds
                    \geq\ell^2m.
\end{equation}
The calculation also applies when the metric is piecewise smooth, as
the grafted metric is.

Now choose a competing disjoint system $(\Omega_i)$. For sufficiently small
$\varepsilon>0$, excise $|z_i|<\varepsilon$ at each active mark, taking the excised disk inside
both $\Omega_i$ and $D_i(x)$. The remaining competitor annuli lie in the
truncated grafted surface and are mutually disjoint; disjointness also
prevents a competitor from meeting a disk excised inside another
competitor. With $R_i=R(\Omega_i)$, their moduli satisfy
\[
          m_i(\varepsilon)
              =\frac1{2\pi}\log\frac{R_i}{\varepsilon}+o(1).
\]
This estimate needs no boundary regularity of the competitor. Its
normalized Riemann map sends the inner curve between two circles whose
radii are $(\varepsilon/R_i)(1+o(1))$, and monotonicity of modulus gives the displayed
asymptotic formula.

Integration of \eqref{eq:cs-working-radius-flat} gives the total truncated
area
\[
        2\pi\kappa+2\pi\sum_i x_i\log\frac{r_i(x)}\varepsilon
                             +o(1).
\]
Inactive cusps have finite area already included in the core.
Apply \eqref{eq:cs-working-radius-annulus-area} to all competitor annuli,
use $\ell_i^2=4\pi^2x_i$, and cancel the common logarithmic
divergences. The result is
\[
          \sum_i x_i\log R_i\leq x\cdot F(x)+\kappa.
\]
Take the supremum over all competing disks. Strict positivity
is Lemma~\ref{lem:cs-working-radius-collar}, applied to the nonzero weight $x$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cs-working-radius-domain}]
\label{thm:cs-working-radius-domain:proof}

The properties of $H$ and $K$ follow from
Lemmas~\ref{lem:cs-working-radius-support-continuity} and
\ref{lem:cs-working-radius-collar}; in particular $K$ contains $F(x)$ and
is nonempty. Corollary~\ref{cor:cs-working-radius-potential} gives the
potential, injectivity, and local analytic inversion.

For properness of $F$ into $K$, take a sequence for which $F(x^{(m)})$
remains in a compact subset of $K$. By Lemma~\ref{lem:cs-working-radius-collar}, each coordinate
$x_i^{(m)}$ is bounded away from zero. Were $T_m=\sum_i x_i^{(m)}$ unbounded, a subsequence
would satisfy $T_m\to\infty$, $x^{(m)}/T_m\to a\geq0$, $\sum_i a_i=1$ and $F(x^{(m)})\to y\in K$. Homogeneity and
Proposition~\ref{prop:cs-working-radius-defect} then yield
\[
 0<H(x^{(m)}/T_m)-(x^{(m)}/T_m)\cdot F(x^{(m)})
                         \leq\kappa/T_m.
\]
Passing to the limit using continuity of $H$ gives $H(a)=a\cdot y$, in
contradiction with $y\in K$. Thus these preimages stay in a compact subset
of the positive orthant. Local inversion makes the image of $F$ open,
and properness makes it closed in $K$. Since $K$ is nonempty and
convex, connectedness forces the image to equal $K$. Injectivity
identifies the local analytic inverses on their overlaps.
The quantitative bound is Proposition~\ref{prop:cs-working-radius-defect}.

A finite disjoint collection of closed analytic disks that avoids the
remaining marks admits a small simultaneous enlargement with the same
properties. This increases every nonzero nonnegative weighted radius
sum, putting the original logarithmic vector in $K$. For the converse,
canonical cap closures have analytic boundary circles, are mutually
disjoint, and omit the remaining marks. Surjectivity supplies such caps
for every vector in $K$; injectivity selects exactly one canonical
system for that vector.
\end{proof}

\begin{corollary}[Recession of the potential]\label{cor:cs-working-radius-recession}
For $x_0>0$ and $a\geq0$,
\[
 \lim_{t\to\infty}a\cdot F(x_0+ta)=H(a),\qquad
 \lim_{t\to\infty}\frac{\Phi(x_0+ta)-\Phi(x_0)}t=H(a).
\]
\end{corollary}

\sourcecredit{For both limits see \citep[Corollary~3.5, p.~11]{CSAIConformal2026}.}

\begin{proof}
\label{cor:cs-working-radius-recession:proof}

The assertion is immediate for $a=0$. Otherwise the support
inequality gives $a\cdot F(x_0+ta)<H(a)$. The defect estimate
and $F_i\leq U_i$ give the lower bound
\[
 a\cdot F(x_0+ta)
       \geq\frac{H(x_0+ta)-\kappa-x_0\cdot U}{t}.
\]
By homogeneity and continuity the right side tends to $H(a)$.
Integrating $d\Phi(x_0+ta)/dt=a\cdot F(x_0+ta)$ and taking
Ces\`aro means proves the second limit.
\end{proof}

\begin{corollary}[The union of all active faces]
\label{cor:cs-working-all-faces}
For every nonempty active subset \(I\subseteq P\), the positive
radius vector occurs exactly when
\[
 \prod_{i\in I}r_i^{a_i}<
       \prod_{a_i>0}R_i(a)^{a_i}
 \qquad(a_i\geq0,\ \sum_{i\in I}a_i=1).
\]
It determines a unique canonical cap system with all remaining ends
cuspidal. Set each cuspidal radius equal to zero. The union over
all active subsets is injectively parametrized by these full
nonnegative radius vectors; the zero vector is the unique all-cusp
system. For the empty subset every numerical space is a point.
\end{corollary}
\begin{proof}
\label{cor:cs-working-all-faces:proof}

For a nonempty subset, take logarithms and use the weighted
extremum \(H(a)=\sum a_i\log R_i(a)\). The displayed inequalities
are exactly those of Theorem~\ref{thm:cs-working-radius-domain}: any nonzero
weight is its coordinate sum times a unique simplex weight, and
the support function is homogeneous. That theorem proves existence
and uniqueness on this face. The positions of the positive entries
of a full nonnegative radius vector recover its active subset, so
distinct faces cannot produce the same vector. With no positive
length, complete finite-area uniformization of \(X\setminus P\)
supplies the unique all-cusp core; there is no cap parameter to
choose. This proves the last two assertions directly.
\end{proof}

\section{The weighted Jenkins--Strebel boundary}\label{sec:cs-working-radius-strebel}

The weighted extremal problem identifies the disks that occur in every
large-length limit. The argument also determines the behavior at marks
whose limiting weight vanishes.

\begin{proposition}[The classical weighted extremum]\label{prop:cs-working-radius-strebel-extremum}
For every $0\ne a\geq0$, there is a unique Jenkins--Strebel
differential $Q_a$ holomorphic off the marks, with double-pole
coefficient $-a_i$ at the positive-weight marks and at most simple
poles at the other marks, for which the complement of the critical
graph consists precisely of the disks $D_i(a)$ about the marks with
$a_i>0$. Their union is dense. Among disjoint pointed disks at those marks,
avoiding all the remaining marks, they uniquely maximize
$\sum_{a_i>0}a_i\log R_i$. Their maximum equals $H(a)$.
\end{proposition}

\sourcecredit{Compare \citep[Proposition~4.2, p.~12]{CSAIConformal2026}, where a double cover treats the three-punctured sphere. The disk condition in \citet[Theorem~33(ii), p.~150]{CSArbarelloCornalba} lets us treat all stable types together.}

\begin{proof}
\label{prop:cs-working-radius-strebel-extremum:proof}

Extend $a$ by zero at every inactive mark, put
$J=\{i:a_i>0\}$ and
$Y=P\setminus\{p_i:i\in J\}$, and regard the positive-weight
marks as distinguished points of $S=X\setminus Y$. Then
\[
 \chi\bigl(S\setminus\{p_i:i\in J\}\bigr)
       =\chi(X\setminus P)=-\kappa<0.
\]
Apply Arbarello--Cornalba's theorem
\cite[Theorem~33, p.~150]{CSArbarelloCornalba} with the positive
circumferences $L_i=2\pi\sqrt{a_i}$. It gives the unique
meromorphic Jenkins--Strebel differential whose characteristic
disk domains exhaust the complement of its critical graph and
whose double-pole coefficients are
$(L_i/(2\pi i))^2=-a_i$. Their meromorphic admissibility
convention \cite[Definition~31, p.~149]{CSArbarelloCornalba}
allows at most simple poles at the omitted points of $Y$;
their Theorem~36 (p.~155) explicitly records this zero-weight
interpretation. These hypotheses include the three-punctured
sphere without a separate covering argument.

For disjoint competitor disks at the positive-weight marks in
$S$, the weighted reduced-modulus inequality and its strict
equality case are
\cite[Lemma~35, p.~155]{CSArbarelloCornalba}. In the chosen tangent
frames the reduced modulus is
$\dot M_i=(2\pi)^{-1}\log R_i$
\cite[equation~(9), p.~123]{CSArbarelloCornalba}. Consequently
\[
 \sum_{i\in J}L_i^2\dot M_i
       =2\pi\sum_{i\in J}a_i\log R_i,
\]
so the cited inequality is exactly the asserted weighted
maximality after division by $2\pi$. Equality holds precisely
when every competitor is the corresponding characteristic disk.
The graph complement has empty interior.

Finally, the supremum defining $H(a)$ also requires disks at
zero-weight active marks. Shrink each positive-weight
characteristic disk in its unit-disk coordinate, so that its
closure is compact and avoids all the other marks. Insert
sufficiently small mutually disjoint disks at the zero-weight
active marks. As the shrink factors tend to one, the positive
weighted functional tends to its maximum; the additional disks
contribute zero. This proves that the positive-mark maximum
equals the full-system supremum $H(a)$.
\end{proof}

\begin{proposition}[Computing support radii from the Strebel differential]
\label{prop:cs-working-strebel-integral}
For the differential \(Q_a\) of
Proposition~\ref{prop:cs-working-radius-strebel-extremum}, and each \(a_i>0\),
choose a regular point \(b_i\) on the boundary of its characteristic
disk. With the branch
\(\sqrt{Q_a}\sim i\sqrt{a_i}\,dz_i/z_i\), the function
\[
 w_i(z)=\exp\!\left(-\frac{i}{\sqrt{a_i}}
                         \int_{b_i}^{z}\sqrt{Q_a}\right)
\]
is its centered unit-disk coordinate up to a unit scalar, and
\[
 \log R_i(a)=\lim_{z\to p_i}
 \left[\log|z_i(z)|-
  \operatorname{Re}\!\left(-\frac{i}{\sqrt{a_i}}
                         \int_{b_i}^{z}\sqrt{Q_a}\right)\right].
\]
Consequently \(H(a)=\sum_{a_i>0}a_i\log R_i(a)\) is determined
by this unique meromorphic differential and these integrals, with
zero-weight terms omitted and at most simple poles at inactive marks.
\end{proposition}
\begin{proof}
\label{prop:cs-working-strebel-integral:proof}

On the punctured characteristic disk the natural coordinate
\(\int\sqrt{Q_a}\) identifies the flat cylinder. A loop once
around its center has integral \(-2\pi\sqrt{a_i}\), so the
exponential is single-valued. A regular boundary trajectory has
real increments of this integral; the prefactor makes its real
part constant, and the basepoint sets that constant to zero.
Thus the boundary has \(|w_i|=1\), and the cylindrical end has
\(|w_i|\to0\). The local expansion at the center is
\(w_i=c_i z_i+O(z_i^2)\), with \(c_i\ne0\); it fills the
cylinder to a disk with degree one. Hence its conformal radius
is \(R_i=|c_i|^{-1}\), which is exactly the displayed limit.
The weighted extremal theorem then gives the stated formula for
\(H\), including the already proved zero-weight convention.
\end{proof}

\begin{proposition}[Strict coupling of cap radii]\label{prop:cs-working-radius-strict-support}
For nonzero nonnegative weight vectors $a,b$,
\[
 H(a+b)=H(a)+H(b)
 \quad\Longleftrightarrow\quad b=t a\text{ for some }t>0.
\]
Consequently the radius domain is not a product across any nontrivial
partition of its active coordinates.
\end{proposition}

\sourcecredit{For the equality criterion see \citep[Proposition~4.3, p.~13]{CSAIConformal2026}.}

\begin{proof}
\label{prop:cs-working-radius-strict-support:proof}

The inequality $H(a+b)\leq H(a)+H(b)$ follows from the definition as a
supremum of linear functions. Put $c=a+b$ and take the characteristic
disks of $Q_c$. Their positive-$a$ subfamily is a competitor
for the $a$-functional, and likewise for $b$. If equality holds, both
competitors attain their maxima. The equality clause in
Proposition~\ref{prop:cs-working-radius-strebel-extremum} identifies each disk with
positive $a_i$ with the corresponding disk of $Q_a$. Choose one such
index $i$ and use a pointed unit-disk coordinate $w$ on that common
disk. There the differentials are
\[
 Q_c=-c_i(dw/w)^2,\qquad Q_a=-a_i(dw/w)^2.
\]
Hence $Q_c=(c_i/a_i)Q_a$ on a nonempty open set and therefore globally.
Comparison of double-pole coefficients at every mark gives
$c=(c_i/a_i)a$. At zero-$a$ marks the differential $Q_a$ has at most a
simple pole, so this comparison also includes zero coordinates.
Thus $b=t a$, with $t>0$ because $b\ne0$. Conversely, positive
homogeneity of $H$ gives equality for proportional vectors.

For the product assertion, write $M_i=H(e_i)$, where $e_i$ is the $i$th
coordinate vector. The supremum of the $i$th coordinate on $K$ is $M_i$:
shrink its one-weight extremal disk and insert small closed analytic
disks at the other active marks, then use
the radius characterization established in Section~\ref{sec:cs-working-radius-image}. Suppose $K$ were a product across a
partition $I=I_1\sqcup I_2$ with both parts nonempty. Choose $i\in I_1$
and $j\in I_2$. Points in the two factors can make the respective
coordinates arbitrarily close to $M_i$ and $M_j$, simultaneously in
the product. But every $y\in K$ satisfies
$y_i+y_j<H(e_i+e_j)<M_i+M_j$. This contradiction proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cs-working-radius-limit}]
\label{thm:cs-working-radius-limit:proof}

Keep $U_i=\log C_i$ and $\mathcal J(a)=a\cdot U-H(a)$ from
Lemma~\ref{lem:cs-working-radius-support-continuity}. Put
$a^{(m)}=x^{(m)}/T_m$ and
$b_i^{(m)}=U_i-F_i(x^{(m)})\geq0$.
Proposition~\ref{prop:cs-working-radius-defect} gives
\begin{equation}\label{eq:cs-working-radius-asymptotic-cost}
 0<\sum_i a_i^{(m)}b_i^{(m)}-\mathcal J(a^{(m)})\leq\kappa/T_m.
\end{equation}
Since $\mathcal J$ is continuous, the total nonnegative cost is bounded. For
$i\in J=\{i:a_i>0\}$, the weight $a_i^{(m)}$ stays positive by a uniform amount, forcing
$b_i^{(m)}$ to remain bounded above. These radii therefore stay uniformly
away from zero. Applying Lemma~\ref{lem:cs-working-radius-cover}, extract disjoint embedded
pointed limit disks $D_i^*$ with radii $R_i^*>0$, none containing another
mark.

Discard the nonnegative contributions from indices outside $J$ in
\eqref{eq:cs-working-radius-asymptotic-cost}. The limit then satisfies
\[
       \sum_{i\in J}a_i(U_i-\log R_i^*)\leq \mathcal J(a),
       \qquad \sum_{i\in J}a_i\log R_i^*\geq H(a).
\]
As in Proposition~\ref{prop:cs-working-radius-strebel-extremum}, shrink the limiting disks and insert small
disks at the other active marks. Apply \eqref{eq:cs-working-radius-support}
to these disjoint systems and let the shrinkage tend to zero to get the reverse
inequality. The resulting equality, together with uniqueness in that
proposition, identifies the limits with $D_i(a)$. Any convergent
subsequence must give these same disks, so normality upgrades this to
convergence of the full sequence at all positive-weight marks.
Indeed a pointed Riemann map onto a given limit disk is unique
once its derivative in the chosen frame is positive. Thus the
normalized maps themselves converge locally uniformly.

If a radius at a zero-weight mark failed to vanish, select a subsequence
on which it stays bounded away from zero. Lemma~\ref{lem:cs-working-radius-cover} would then supply one
more nonempty open limit disk disjoint from the disks $D_i(a)$ for
$i\in J$. Their complement is the critical graph and has no interior,
which excludes such an additional disk. Thus every zero-weight radius
vanishes. A nonconstant limit of the normalized lifts would be univalent
and would have nonzero derivative at the center, contrary to that
vanishing radius. Hence only the constant map to the center can occur.

The formula for $H(a)$ is
Proposition~\ref{prop:cs-working-radius-strebel-extremum}, and the potential
limit is Corollary~\ref{cor:cs-working-radius-recession}. This proves every
assertion of the theorem.
\end{proof}

\section{Geodesic gluing along a stable graph}\label{sec:cs-working-radius-graph}

This section proves that the component radius theorem survives the
equal-length constraints imposed by a graph. Keep the notation
of \eqref{eq:cs-working-radius-graph-data}. On each vertex with active flags,
choose a potential from Corollary~\ref{cor:cs-working-radius-potential} and set
\[
                        \Psi_\Gamma(x)=\sum_v\Phi_v(B_vx).
\]
The columns of the combined incidence map $B=(B_v)_v$ have
disjoint supports. Counting entries gives
\[
 B^{\mathsf T}B=\operatorname{diag}(2I_E,I_L).
\]
In particular $B$ is injective. A loop has two distinct flags on
the same component, so its column also has squared norm two.
For the two versions of the range argument below see
\citep[both studies, A.1]{IVCollarStudies},
\citep[Chapter~7, geodesic graph sewing]{IVRibbonSewing}
and \citep[Study~029]{IVGraphStudy}.

\begin{proof}[Proof of Theorem~\ref{thm:cs-working-radius-graph}]
\label{thm:cs-working-radius-graph:proof}

The chain rule gives $\grad\Psi_\Gamma=G$ and
\begin{equation}\label{eq:cs-working-radius-graph-hessian}
               DG(x)=\sum_v B_v^{\mathsf T}DF_v(B_vx)B_v.
\end{equation}
For a nonzero vector $z$, at least one $B_vz$ is nonzero.
Theorem~\ref{thm:cs-working-radius-domain} therefore makes
$z^{\mathsf T}DG(x)z>0$. Thus $G$ is locally analytically
invertible and globally injective by the same segment integral
as in Corollary~\ref{cor:cs-working-radius-potential}.

The diagonal form of $B^{\mathsf T}B$ does not carry over to
$DG$. For instance let two three-marked spheres share two edges
and have one external leg each. In the order $(e_1,e_2,l_1,l_2)$
the maps send $x$ to $(x_1,x_2,x_3)$ and $(x_1,x_2,x_4)$.
Thus $(DG)_{12}$ receives the mixed entry from \emph{both}
components. For a loop with flags $h,h'$ on one component,
writing $M=DF_v(B_vx)$, the diagonal entry is
\[
 (DG)_{ee}=M_{hh}+2M_{hh'}+M_{h'h'}>0 .
\]
This is positivity on the vector with a one at each branch,
independent of the sign of the mixed term.

The function $H_\Gamma$ is continuous and homogeneous on the
closed nonnegative cone. Its strict support domain is open and
convex by the compact-simplex argument of
Lemma~\ref{lem:cs-working-radius-support-continuity}. For $0\ne a\geq0$,
some $B_va\ne0$; applying the strict component inequalities gives
\[
 a\cdot G(x)=\sum_v(B_va)\cdot F_v(B_vx)
                         <\sum_vH_v(B_va)=H_\Gamma(a).
\]
In particular $K_\Gamma$ is nonempty. Summing
Proposition~\ref{prop:cs-working-radius-defect} yields
\begin{equation}\label{eq:cs-working-radius-graph-defect}
       0<H_\Gamma(x)-x\cdot G(x)\leq\sum_v\kappa_v.
\end{equation}

Here $\sum_v\kappa_v=2g-2+n$, where $n$ counts all unpaired
marks, including cusps. Indeed $\sum_v n_v=2|E|+n$ and
$g=\sum_v g_v+|E|-|V(\Gamma)|+1$. The sum already accounts for
both branches of every edge.

Consider a sequence whose images $G(x^{(m)})$ remain in a compact subset of
$K_\Gamma$. For a leg, a coordinate $x_j^{(m)}$ tending to zero would force its output
to $-\infty$, by Lemma~\ref{lem:cs-working-radius-collar}. For an edge, both flag terms tend to
$-\infty$; their uniform upper bounds rule out compensation. Thus all
coordinates stay away from zero. If $T_m=\sum_jx_j^{(m)}$ were
unbounded, pass to a subsequence on which $T_m\to\infty$,
$a_m=x^{(m)}/T_m\to a$ in the unit simplex and
$G(x^{(m)})\to y\in K_\Gamma$. Homogeneity in
\eqref{eq:cs-working-radius-graph-defect} gives
\[
 0<H_\Gamma(a_m)-a_m\cdot G(x^{(m)})
   \leq (2g-2+n)/T_m.
\]
Even on a face, continuity gives $H_\Gamma(a)=a\cdot y$,
contrary to the strict inequality for the nonzero weight $a$.
It follows
that $G$ is proper as a map to $K_\Gamma$. Its image is nonempty, open
and closed in that connected domain, so it is all of $K_\Gamma$.

In the normalized cap coordinate, arclength on the seam is $\lambda_h|d\arg w_h|$.
When an edge's two branch lengths agree, the relation $w_hw_{h'}=c_e$ defines an
orientation-reversing isometry of their circles for each $c_e\in S^1$. The
induced tensor is \eqref{eq:cs-working-radius-tensor}, because the inverse cap coordinate has
derivative of modulus $r_h$. Conversely, the logarithm of the tensor
modulus recovers $G_e(x)$ and its phase recovers $c_e$. Applying the
analytic inverse of $G$ completes the bijective analytic
parametrization of the tensors and the external radii.

Lemma~\ref{lem:cs-working-radius-cover} bounds each flag radius. Consequently every output
logarithmic modulus and every external logarithmic radius is bounded
above, so the image cannot fill the unrestricted fiber. Choose $x_*=(1,\ldots,1)$
and let $y_*=G(x_*)$. In logarithmic modulus and phase variables, use
\begin{equation}\label{eq:cs-working-radius-fiber-retract}
                   (y,c)\longmapsto((1-t)y+ty_*,c)
                 \qquad(0\leq t\leq1)
\end{equation}
This deformation fixes the phase torus over $y_*$ and retracts the full
fiber onto it. Convexity of $K_\Gamma$ keeps the same deformation inside the
image when it starts there. The inclusion thus relates two spaces with
the same deformation retract, giving their homotopy equivalence.
Intrinsically, each tensor or radius is multiplied by the positive factor
that interpolates its logarithmic modulus toward the canonical modulus
at $x_*$. For instance, if $m_e$ is the product of the two radii
at lengths $2\pi$, the homotopy on tensors is
\[
             q_e\longmapsto (m_e/|q_e|)^t q_e .
\]
A tangent-frame change multiplies $m_e$ and $|q_e|$ by the same
factor. We have selected a circle in each line without choosing
a point of that circle. Therefore the interpolation is independent
of tangent frames and phase origins. Graph-label permutations fix
$x_*$, and naturality of the construction makes the deformation
equivariant. It consequently descends under the corresponding finite
group action on both spaces.

Allow the marked conformal components to vary. Lemma~\ref{lem:cs-working-radius-regularity} supplies
analytic dependence on their Teichm\"uller parameters. The full map
preserves those parameters and the phases, while its derivative in the
length variables is the invertible matrix \eqref{eq:cs-working-radius-graph-hessian}. It therefore gives a
local analytic diffeomorphism onto an open subbundle. The preferred
moduli associated to $x_*$ are continuous and natural in these
parameters, so \eqref{eq:cs-working-radius-fiber-retract} defines the homotopy equivalence both on fibers
and on total spaces. For a fixed labeled fiber the phase torus has
fundamental group $\mathbb Z^E$. One turn in the twist phase
at a single edge winds its tensor once and fixes all other
coordinates. Thus the induced map in these generators is the
identity. Keeping stabilizers, the equivariant homotopies also
give inverse homotopies on the classifying spaces of the action
groupoids. For an example where a stabilizer acts trivially on
a sewing circle see the \hyperref[cs:twist-orientation]{unordered
rims} below and \citep[Example~5.5]{IVYuChains}.

Properness to the image follows from the homeomorphism already proved.
For the unrestricted target, instead follow $x=t x_*$ with $t\to\infty$ while
holding the phases fixed. Every normalized flag weight at an active
vertex is positive, so Theorem~\ref{thm:cs-working-radius-limit} gives finite positive radius
limits at all these flags. The edge tensors and external radii thus
converge within the unrestricted fiber. Divide \eqref{eq:cs-working-radius-graph-defect} by $t$ to
obtain for their logarithmic limit
\[
                  H_\Gamma(x_*)=x_*\cdot y_\infty.
\]
This equality places the limit on the boundary of $K_\Gamma$, beyond its
strict inequalities. The images of this sequence together with its
limit form a compact set in the unrestricted fiber. Its inverse image
contains the unbounded sequence $t x_*$, which proves the asserted
failure of properness.
\end{proof}

\hispassage{cap-real-analytic-map}

\hispassage{cap-complex-morphism}

\hispassage{geodesic-image-question}

\hispassage{geodesic-topology-question}

\noindent\phantomsection\label{cs:gluing-tests}%
\emph{What the two tests detect.}
On scans~76--77 Grothendieck compares the moduli with and without
boundary disks over a fixed combinatorial type. On scans~81--82
he proposes computing the map on fundamental groups and the
tangent map \citep{GrothCote67}. See also the reading of the stable curve by Claude Opus~5.5,
\citep[S30--S34 and B12]{IVNotesShadows}
and \citep[scans~76--82]{IVK67Inverse}.
With $c$ cusps and $|L|$ positive external boundaries, the real
dimension on a marked chart is
\[
 \sum_v(6g_v-6+2n_v)+2|E|+|L|=6g-6+2c+3|L|.
\]
The two real coordinates per edge are the common length and
the twist phase. For $c=0$ this gives
$2(3g-3+|L|)+|L|$. It supports the reading $3$ in the first
complex exponent on scan~77, where the annotation also records
$6$ as a possible reading of the digit
\citep[scan~77, last paragraph]{IVK67Inverse}
\citep[Study~026]{IVCanonicalCaps}. With all ends cuspidal,
the count gives $3g-3+c$ complex parameters on the tensor side.

In local coordinates the map sends $(b,x,\theta)$ to
$(b,G_b(x),\theta)$, with $b$ the marked components. Its
differential is block triangular with diagonal $I,D_xG_b,I$.
So the real differential and the fundamental-group map are
both isomorphisms, even though a sequence can escape to infinity
over a convergent sequence of tensors. This explains the missing
global step for the numerical target. The two tests leave the
complex structure to be checked separately
(Theorem~\ref{thm:cs-working-cap-nonholomorphic}).

\noindent\phantomsection\label{cs:gluing-minimum}%
\emph{The variational inverse.}
For a prescribed $y\in K_\Gamma$, one may also minimize
$\Psi_\Gamma(x)-y\cdot x$ as in
\citep[first study, A.1, bordered and unbordered ranges]{IVCollarStudies}.
The recession slope in direction $a\geq0$ is
$H_\Gamma(a)-a\cdot y$ by
Corollary~\ref{cor:cs-working-radius-recession}, summed over
vertices. It is positive for $a\ne0$. At a finite boundary
minimum the inward diagonal derivative would tend to $-\infty$
by the collar bound. The sublevel and boundary arguments are
given in full in Proposition~\ref{prop:cs-working-toric-difference-slice}
below. For this application take $d=0$ and $P=B^{\mathsf T}$.
They use only the component estimates and the strict inequalities
for $y$. The unique critical point solves $G(x)=y$.

\begin{corollary}[Prescribed external disk domains]\label{cor:cs-working-radius-external-domains}
Fix nonzero edge tensors and full pointed analytic disk domains
at the active external legs of the fixed normalization. There
exists a geodesic gluing realizing these data if and only if
their logarithmic tensor moduli and disk radii lie in $K_\Gamma$
and, for the unique vector recovered by $G^{-1}$, each canonical
external cap equals the prescribed disk as an embedded domain.
When it exists, the length vector and toric twists are unique.
\end{corollary}

\begin{proof}
\label{cor:cs-working-radius-external-domains:proof}

For a gluing that realizes the prescribed disks, Theorem~\ref{thm:cs-working-radius-graph}
determines the lengths and phases from its tensor moduli and external
radii. The recovered cores then have exactly those disks as their
canonical external caps, proving necessity. Conversely, equality of the
recovered cap domains with the prescribed domains allows the recovered
cores to be glued with the recovered phases while keeping every
prescribed external disk. This proves sufficiency and uniqueness. The
criterion consequently retains equality of the embedded domains as
well as the numerical radius data.
\end{proof}

In particular, on a fixed active face the possible tuples of
external domains form the graph of the reconstructed caps over
the numerical image. In local frames their normalized embeddings
depend real analytically on the parameters by
Lemma~\ref{lem:cs-working-radius-regularity}. A prescribed cuspidal
end is removed from $L$ before forming the logarithms. Compare
\citep[Corollary~6.1, p.~27]{IVCollarPaper} and
\citep[first study, A.1, and second study, bordered radius test]{IVCollarStudies}.
Requiring the external subsystem alone to be admissible after
forgetting the node caps would impose a further condition, as
Corollary~\ref{cor:cs-working-forgetting-witness} shows.

\section{Sharp three-puncture examples}\label{sec:cs-working-radius-examples}

The three-puncture examples give explicit support bounds and an explicit
symmetric limiting configuration. Work on $X=\PP^1$, mark $0,1,\infty$, and choose the tangent coordinates $z,z-1,1/z$.
For weights $a_0,a_1,a_\infty$ the three examples come from one
formula \citep[first study, Part~A.2, explicit limits]{IVCollarStudies},
\[
 Q_a=-\frac{a_\infty z^2+(a_1-a_\infty-a_0)z+a_0}{z^2(z-1)^2}\,dz^2.
\]
Its double-pole coefficients in these coordinates are $-a_i$.
This determines the differential, since a difference with at most
three simple poles would be a section of a line bundle of degree
$-4+3=-1$. Zero weights can therefore leave simple poles.

\begin{example}[One positive weight]\label{ex:cs-working-radius-slit}
\label{ex:cs-working-radius-slit:proof}

For weight $1$ at $0$ and weight zero at $1,\infty$, the
Jenkins--Strebel differential and its characteristic domain are
\[
          Q=\frac{dz^2}{z^2(z-1)},\qquad
          D_0=\C\setminus[1,\infty).
\]
The map
\[
                        z=\frac{4u}{(1+u)^2}
\]
is a biholomorphism from $\D$ onto that slit plane. Indeed
$\sqrt{1-z}$ with value $1$ at zero maps the slit plane to the
right half-plane. The inverse disk coordinate is
$u=(1-\sqrt{1-z})/(1+\sqrt{1-z})$. Direct substitution gives $Q=-du^2/u^2$, and the
derivative at zero is $4$. The boundary slit joins the two
inactive marks and is the critical graph. Thus
Proposition~\ref{prop:cs-working-radius-strebel-extremum} gives $H(a)=a\log4$.
By Theorem~\ref{thm:cs-working-radius-domain}, the one-active-cap radius
takes exactly the values $0<r_0<4$, once each as its length increases from zero to infinity.
The same slit is reached with all three ends active if
$\ell_0\to\infty$ and $\ell_1/\ell_0,\ell_\infty/\ell_0\to0$.
Indeed the normalized squared lengths tend to $(1,0,0)$, so
Theorem~\ref{thm:cs-working-radius-limit} gives convergence of
the normalized map at $0$ to $4u/(1+u)^2$ even if the two
smaller lengths also diverge.
\end{example}

\begin{example}[Two equal positive weights]\label{ex:cs-working-radius-halfplanes}
\label{ex:cs-working-radius-halfplanes:proof}

For weights $(1,1,0)$ the differential is
\[
                       Q=-\frac{dz^2}{z^2(z-1)^2}.
\]
In either of the reciprocal coordinates $u=z/(1-z)$ and
$u=(1-z)/z$ the differential is $-du^2/u^2$.
The corresponding maximal pointed disk domains are
$\operatorname{Re}z<1/2$ and $\operatorname{Re}z>1/2$, respectively.
The separating line contains the marked point $\infty$.
The disk maps $z=u/(1+u)$ and $z=1/(1+u)$ parametrize the
two half-planes and have derivative modulus $1$ at the origin. Therefore
\[
                         H(1,1,0)=0.
\]
This is Lavrentiev's two-domain bound
\citep[Part~I, \S2, Theorem~3, pp.~169--173]{IVLavrentiev},
in the radius convention of
\citet[Theorem~1, (3), p.~594]{IVDenegaZabolotnyi}.
For disjoint simply connected plane domains about $a,b$ the product
is at most $|a-b|^2$ by translating and scaling. For finite canonical
caps with $0$ and $1$ active, Lemma~\ref{lem:cs-working-radius-collar}
enlarges both disks strictly while leaving them disjoint and omitting
$\infty$. Applying the bound to the larger disks gives $r_0r_1<1$
for the original pair. Each individual radius nevertheless
has range $(0,4)$ when its own length varies and the other positive
length is fixed: the lower limit follows from
Lemma~\ref{lem:cs-working-radius-collar}, the upper limit from
Theorem~\ref{thm:cs-working-radius-limit} and Example~\ref{ex:cs-working-radius-slit},
and strict increase from the diagonal entry of
Proposition~\ref{prop:cs-working-radius-energy}. The joint domain is thus
not a product of the individual ranges.
\end{example}

\noindent\phantomsection\label{cs:marked-sphere-metric}%
\emph{What the marks change.}
The affine maps $z\mapsto az+b$ scale the Euclidean metric by
$|a|^2$. Can the sphere have a smooth metric preserved up to scale
by every automorphism? Total area would force each scale to be one,
whereas $z\mapsto2z$ multiplies the metric at zero by four
\citep[scans~30--31 and 38]{GrothCote67}
\citep[N31]{IVNotesBers} \citep[early notes, P07]{IVStage67}.

For the question on scans~69--70 of \cite{GrothCote67} the marks
matter. On a sphere with three distinct marks, pull the standard
round metric back by each of the six coordinates taking the marks
to $0,1,\infty$ in some order. Average the six metrics and normalize
the area to one. Any isomorphism of marked triples permutes the
summands, so the metric is intrinsic to the triple
\citep[S22]{IVNotesShadows}. This argument gives neither constant
curvature nor a system of admissible disks. For a round metric
adapted to the same symmetry one can calculate directly.

\begin{example}[The round geometry of three marks]
\label{ex:cs-working-round-three}
On \(\mathbb P^1\) with marks \(0,1,\infty\), the metric
\[
 ds^2=\frac{3|dz|^2}{(|z|^2-\operatorname{Re}z+1)^2}
\]
is round of curvature one and invariant under all permutations of the
marks. They divide a great circle into three arcs of angle \(2\pi/3\).
The points \(e^{i\pi/3},e^{-i\pi/3}\) are antipodal. The circles
\(\operatorname{Re}z=1/2\), \(|z|=1\), and \(|z-1|=1\)
are great circles through these antipodal points and bound the proposed
three sectors. The finite-length obstruction and the limiting sector
radius are given in Proposition~\ref{prop:cs-working-radius-orange-obstruction}
and Example~\ref{ex:cs-working-radius-orange}.
\end{example}
\begin{proof}
\label{ex:cs-working-round-three:proof}

The coordinate \(\zeta=(2z-1)/\sqrt3\) pulls the unit-sphere metric
\(4|d\zeta|^2/(1+|\zeta|^2)^2\) back to the displayed expression.
Direct substitution in \(z\mapsto1-z\) and \(z\mapsto1/z\)
preserves it; these maps generate the six permutations. The real line
is a great circle in the \(\zeta\)-coordinate. Its three marked points
have \(\zeta=-1/\sqrt3,1/\sqrt3,\infty\), with equal spherical
separations \(2\pi/3\). The two stated complex points become
\(\zeta=\pm i\), which are antipodal under stereographic projection.
Each of the three circles passes through both points; a round circle
through an antipodal pair is a great circle, as its cutting plane must
contain the sphere's center. This proves the geometric description.
\end{proof}

\begin{example}[The symmetric orange limit]\label{ex:cs-working-radius-orange}
\label{ex:cs-working-radius-orange:proof}

For equal weights at all three marks,
\[
           Q=-\frac{z^2-z+1}{z^2(z-1)^2}\,dz^2.
\]
Its zeros are $\alpha=e^{i\pi/3}$ and $\beta=e^{-i\pi/3}$.
Three horizontal arcs join them: the segment on
$\operatorname{Re}z=1/2$, the left arc of $|z|=1$, and the
right arc of $|z-1|=1$. For the segment $z=1/2+it$,
\[
             Q(\partial_t,\partial_t)
                    =\frac{3/4-t^2}{(1/4+t^2)^2}>0
                 \quad(|t|<\sqrt3/2).
\]
For $z=e^{i\theta}$ on the left arc,
\[
             Q(\partial_\theta,\partial_\theta)
                    =\frac{1-2\cos\theta}{2(1-\cos\theta)}>0.
\]
The third assertion follows by $z\mapsto1-z$.
The three complementary regions are pointed disks, one at each
mark. On the punctured region containing $0$, choose a square root of
$Q$ with residue $i$. Exponentiating its integral gives $w=\exp(-i\int\sqrt Q)$.
This map is single valued and has a simple zero at $0$. Horizontality
of the bounding arcs makes its modulus constant along the connected
boundary; scale that constant to one. The maximum principle and argument
principle show that $w$ maps properly to $\D$ with degree one.
There are no further zeros or interior critical points, so it is a
conformal coordinate satisfying $Q=-dw^2/w^2$. Repeating the construction at
the other two poles identifies all three regions as the characteristic
disks in Proposition~\ref{prop:cs-working-radius-strebel-extremum}.

The disk at $0$ is
\[
                    D_0=\{|z|<1,\ \operatorname{Re}z<1/2\}.
\]
Its radius can be computed without integrating $\sqrt Q$.
Put
\[
 m(z)=\frac{z-\alpha}{z-\beta},\qquad
 v(z)=\bigl(e^{-i\pi/3}m(z)\bigr)^{3/2},\qquad
 U(z)=\frac{v(z)-i}{v(z)+i}.
\]
The two boundary circles through $\alpha,\beta$ become rays
bounding a sector of angle $2\pi/3$. On the branch whose argument
lies between $0$ and $2\pi/3$, the power maps that sector to
the upper half-plane and $v(0)=i$. Hence $U:D_0\to\D$ is a
pointed uniformizing map. Direct differentiation gives
\[
     \frac{m'(0)}{m(0)}=i\sqrt3,
     \qquad |U'(0)|=\frac{3\sqrt3}{4},
     \qquad R(D_0)=\frac4{3\sqrt3}.
\]
Permuting $0,1,\infty$ preserves the chosen derivative moduli,
so all three radii have this value. By
Theorem~\ref{thm:cs-working-radius-limit}, these orange domains are the
limits when all three lengths diverge with equal limiting ratios.

\smallskip
\noindent\phantomsection\label{cs:radius-goluzin}%
\emph{The three-domain inequality.}
The product $64/(81\sqrt3)$ also gives Goluzin's sharp constant.
In the plane formulation reported by
\citet[p.~594, after Theorem~1]{IVDenegaZabolotnyi}, the bound
for three disjoint simply connected domains about $a_1,a_2,a_3$ is
\[
 \prod_i R_i\leq\frac{64}{81\sqrt3}\prod_{i<j}|a_i-a_j|.
\]
To compare with our normalization, choose $d$ outside the three
open disks and send $z$ to $1/(z-d)$. Such a point exists by
connectedness and is different from all three marks. The derivative
moduli at $0,1,\infty$ are $|d|^{-2},|1-d|^{-2},1$. Their product
is exactly the product of the three pairwise distances between
$-1/d,1/(1-d),0$. Cancellation gives our bound. The three
sectors realize it. Simultaneous collar enlargement again gives
strict inequality for finite canonical caps.

\smallskip
\noindent\phantomsection\label{cs:radius-vertex}%
\emph{The same normalization in the cubic vertex.}
The sum of these three log radii is
$\log(64/(81\sqrt3))$, the value in
\citet[arXiv v2, (4.7), p.~26]{CSFirat2023}. To compare the
coordinates directly, use the doubled vertex of
\citet[(2.11), p.~11, and Section~3.1, p.~15]{IVRastelliZwiebach}.
At $0,\sqrt3,-\sqrt3$ their local maps have derivative moduli
$2/3,8/3,8/3$, respectively. The map $z\mapsto 2z/(z+\sqrt3)$ sends
these points to $0,1,\infty$. Its derivative moduli in the target
frames $z,z-1,1/z$ are $2/\sqrt3,1/(2\sqrt3),1/(2\sqrt3)$.
Each product is $4/(3\sqrt3)$. This comparison uses the three
explicit local maps and is independent of the accessory-parameter
estimates for more punctures.
\end{example}

\begin{proposition}[A finite-length obstruction]\label{prop:cs-working-radius-orange-obstruction}
On the three-marked sphere, take a geodesic boundary at $0$ of
length $32$ and cusps at $1,\infty$. Its full canonical cap is
not contained in the closure of the symmetric domain
$\{|z|<1,\operatorname{Re}z<1/2\}$.
\end{proposition}

\sourcecredit{Claude Opus~5.5 used extremal length to test the
orange-slice model for sufficiently large boundary length
in reading Grothendieck's letter to Bers
\citep[scans~19--20]{GrothCote67}.
For the explicit annulus and length $32$ see
\citep[note~23]{IVNotesBers} and both studies in
\citep[orange slices]{IVCollarStudies}. See also
\citet[the finite obstruction]{IVCanonicalCaps}. For the objection and the explicit example in the joint
paper see
\citep[p.~2 and Proposition~9.3, p.~29]{CSAIConformal2026}.}

\begin{proof}
\label{prop:cs-working-radius-orange-obstruction:proof}

Here is why this domain is the spherical cell of $0$ in the
proposed arrangement \cite[scans~19--20]{GrothCote67}.
Use the positive Hermitian form with diagonal entries $1$ and
off-diagonal entries $-1/2$ as in \citep[note~23]{IVNotesBers}.
It is preserved by the matrices for $1-z$ and $1/z$.
The vectors $(0,1),(1,1),(1,0)$ representing the marks have norm one.
Their pairwise absolute inner products are $1/2$, so the marks are
spaced by $2\pi/3$ on a great circle in the associated round metric.
The nearer a line is to a given mark, the larger its normalized
absolute inner product with that mark. For $(z,1)$ the three squared
overlaps, omitting a common denominator, are
$|1-z/2|^2, |(1+z)/2|^2, |z-1/2|^2$. Subtracting the second and third
from the first gives $\tfrac34(1-2\operatorname{Re}z)$ and $\tfrac34(1-|z|^2)$
respectively. This gives precisely the two bounding arcs.

Assume containment of the cap in the specified closed domain. Throughout
that domain one has $|z+1/2|^2\leq1+1/2+1/4=7/4<(4/3)^2$. Hence the annulus
\[
                     4/3<|z+1/2|<7/5
\]
lies in the core. The finite cusp $1$ is at distance $3/2$ from
its center. The concentric circles separate the whole cap from both
cusps and hence belong to the boundary class $\mathcal C$. In
logarithmic coordinates the annulus is a cylinder of circumference
$2\pi$ and height $b=\log(21/20)$. For any conformal density on the
core, let $l$ be the infimum of lengths in $\mathcal C$.
On almost every horizontal circle Cauchy--Schwarz gives
$l^2\le 2\pi\int_0^{2\pi}\rho^2\,d\theta$ in the cylinder coordinate.
Integrating in height bounds $bl^2$ by $2\pi$ times the area on the
annulus, hence by $2\pi$ times the total area. Taking the supremum gives
\[
                 \operatorname{Ext}(\mathcal C)
                         \leq\frac{2\pi}{\log(21/20)}.
\]
For the reverse estimate use the core's hyperbolic metric.
Gauss--Bonnet gives area $2\pi$ since the horocycle contributions
at the two cusps tend to zero. A lift of a representative joins
a point to its translate by a boundary element, whose translation
length is $32$. Thus the metric gives
\[
                 \operatorname{Ext}(\mathcal C)
                         \geq\frac{32^2}{2\pi}.
\]
These two bounds are incompatible, since
\[
 1024\log(21/20)>\frac{1024}{21}
                       >4(22/7)^2>4\pi^2.
\]
The strict estimate $\log(1+t)>t/(1+t)$ for $t>0$ follows by integrating $1/(1+s)$
over $[0,t]$. Thus the assumed containment is impossible.
\end{proof}

\begin{proof}[A second proof from the area defect]
For the one-cap pair of pants with length \(32\), put
\(x=(32/(2\pi))^2=256/\pi^2\); here \(\kappa=1\).
Proposition~\ref{prop:cs-working-radius-defect} and
Example~\ref{ex:cs-working-radius-slit} give
\[
 \log(4/r)\leq\frac1x,
 \qquad r\geq4\exp(-\pi^2/256)>2.
\]
Indeed, \(\pi<4\) gives \(\pi^2/256<1/16<\log2\).
The symmetric orange disk in the same coordinate has conformal
radius \(R=4/(3\sqrt3)<1\), by
Example~\ref{ex:cs-working-radius-orange}. An open cap contained in
its closure lies in its interior, since every boundary point of that
Jordan domain has exterior points in every neighborhood. Compose the
cap inclusion with the two normalized pointed Riemann maps. The result
is a holomorphic self-map of \(\mathbb D\) fixing zero, whose derivative
has modulus \(r/R\). Schwarz's lemma gives \(r\leq R\), contradicting
the displayed bounds.
\end{proof}

\begin{corollary}[Two sharp tensor fibers]\label{cor:cs-working-radius-small-graphs}
For the separating edge joining two three-marked spheres, each
with only its flag at $0$ active and its other marks at $1,\infty$,
the tensor image is exactly $0<|q|<16$. For the loop joining
$0$ to $1$ on one three-marked sphere with cusp at $\infty$,
the tensor image is exactly $0<|q|<1$. Every phase occurs, and
each modulus determines a unique common positive length.
\end{corollary}

\sourcecredit{For the two exact ranges see \citep[Corollary~9.5, p.~29]{CSAIConformal2026}
and \citep[Corollaries~7.5--7.6, pp.~29--30]{IVCollarPaper}.
Compare \citep[Study~029]{IVGraphStudy}.}

\begin{proof}
\label{cor:cs-working-radius-small-graphs:proof}

In the first graph, Example~\ref{ex:cs-working-radius-slit} gives
$H_\Gamma(a)=2a\log4=a\log16$.
In the second, Example~\ref{ex:cs-working-radius-halfplanes} gives
$H_\Gamma(a)=H(a,a,0)=0$.
Theorem~\ref{thm:cs-working-radius-graph} gives the stated intervals,
phase freedom, and uniqueness.
\end{proof}

\begin{corollary}[The small tensor image is not an algebraic curve]\label{cor:cs-working-radius-nonalgebraic}
Either one-dimensional tensor image in
Corollary~\ref{cor:cs-working-radius-small-graphs}, with its induced complex
structure, is not biholomorphic to the analytification of a
smooth connected complex algebraic curve of finite type.
\end{corollary}

\begin{proof}
\label{cor:cs-working-radius-nonalgebraic:proof}

The computed image is a punctured disk, so its fundamental group is
$\mathbb Z$. Compactifying a smooth connected complex algebraic curve of
finite type adds finitely many points to obtain a compact Riemann
surface \citep[Remark~33.43.9, Tag~0H1F]{CSStacks}. Since the
disk is punctured and noncompact there must be $m\ge1$ missing
points. In genus $g$ the punctured surface retracts onto a graph
of rank $2g+m-1$, so $2g+m=2$. This gives the sphere with two
punctures, biholomorphic to $\C^*$. In fact the compactification
already suffices. A bounded holomorphic function extends over
each missing point by removability and is then constant by the
maximum principle.
The coordinate on a punctured disk is bounded and
nonconstant. Pulling that coordinate through a proposed biholomorphism
would contradict the constancy statement, so no such biholomorphism
exists.
\end{proof}

\section*{Finite cap data}
\section{The projective structure of a capped core}
\label{sec:cs-working-cap-projective}

This section fixes the local normalization and proves the properties
of developing maps used in the rigidity argument. Put
$X^*=X\setminus\{p_1,\ldots,p_n\}$.
For a compact Riemann surface \(X\) and a finite marked set \(P\),
\(K_X\) denotes the holomorphic cotangent line bundle.
The notation \(K_X^m(kP)\) denotes meromorphic \(m\)-differentials
holomorphic away from \(P\), with poles of order at most \(k\)
at each marked point. We also use \(P\) for the sum of its marked
points when it occurs in this divisor notation.

\begin{definition}[Projective connection]\label{def:cs-working-cap-projective}
For a locally univalent meromorphic function $f$ in a coordinate $z$,
write
\[
 \Sch_z(f)=\frac{f'''}{f'}-\frac32\left(\frac{f''}{f'}\right)^2.
\]
A complex projective structure is an atlas of holomorphic local
coordinates in $\PP^1(\C)$ with M\"obius transition maps. Continuing
these coordinates gives a locally univalent meromorphic developing
map $f$ on the universal cover and a holonomy representation into
$\PSL_2(\C)$. Its projective connection has coefficient
$P(z)=\Sch_z(f)$; this is unchanged by a M\"obius transformation of
$f$ and obeys the Schwarzian coordinate-change rule.
\end{definition}
The Schwarzian and its differential-equation correspondence are
classical \cite[Section~4.2.3, p.~55]{CSLangley}.

\begin{lemma}[Local model at a capped end]\label{lem:cs-working-cap-local-model}
Infinite grafting extends the hyperbolic projective structure of
the core to $X^*$. Its holonomy is the original faithful hyperbolic
holonomy. On a lift of a positive cap with pointed uniformizing
coordinate $w:D_i\longrightarrow\D$, its developing map has the
form
\begin{equation}\label{eq:cs-working-cap-power}
                f=M\bigl(w^{ia}\bigr),\qquad
                a\in\R\setminus\{0\},\quad
                |a|=\frac{\ell_i}{2\pi},
\end{equation}
where $M$ is M\"obius. The projective connection extends
meromorphically over every $p_i$, with principal double-pole
coefficient
\begin{equation}\label{eq:cs-working-cap-residue}
             A_i=\frac12\left(1+\frac{\ell_i^2}{4\pi^2}\right).
\end{equation}
In a local coordinate $z$ at a positive end it satisfies
\begin{equation}\label{eq:cs-working-cap-connection}
        P(z)=\Sch_z(w)+A_i\left(\frac{w'}w\right)^2.
\end{equation}
At a cusp the coefficient in \eqref{eq:cs-working-cap-residue} is $1/2$.
\end{lemma}

\sourcecredit{For the local projective coordinate see \citep[Lemma~6.2, p.~18]{CSAIConformal2026}.}

\begin{proof}
\label{lem:cs-working-cap-local-model:proof}

Normalize a lift of the boundary geodesic to the imaginary axis in
the upper half-plane. Arclength along it is $t$ when the developing
coordinate is $ie^t$. A holomorphic collar coordinate is
$\zeta=t+is$, with the seam at $s=0$ and deck transformation
$\zeta\mapsto\zeta+\ell_i$. On one side of the seam the developing
map is $ie^\zeta$; changing the orientation convention changes
$\zeta$ to $-\zeta$ and has no effect on what follows.
On the attached flat cylinder $s>0$ the same expression is
holomorphic and has nonzero derivative. It therefore continues
the projective chart through the seam. Put
\[
                    w=\exp(2\pi i\zeta/\ell_i).
\]
This is the pointed unit-disk coordinate on the entire filled
cylinder, up to rotation. The expression $ie^\zeta$ becomes a
constant multiple of $w^{-i\ell_i/(2\pi)}$, proving
\eqref{eq:cs-working-cap-power}. Continuing the original charts makes their
transition maps the original hyperbolic M\"obius transformations,
so the holonomy is unchanged. It is faithful because the
hyperbolic core, completed by funnels at its geodesic boundaries,
is a quotient of the hyperbolic plane by its deck group.

Direct differentiation gives
\[
     \Sch_w(w^{ia})=\frac{1+a^2}{2w^2}.
\]
The Schwarzian chain rule gives \eqref{eq:cs-working-cap-connection}.
Since $w$ has a simple zero at $p_i$, its Schwarzian is holomorphic
there and $w'/w=z^{-1}+O(1)$ in a centered coordinate.
This proves \eqref{eq:cs-working-cap-residue}. At a cusp, the developing
coordinate is a constant multiple of $\log w$ plus a constant.
The identity $\Sch_w(\log w)=1/(2w^2)$ gives the same assertion
with $\ell_i=0$. No other singularities occur because every
projective chart on $X^*$ is locally univalent.
\end{proof}

\section{Finite cap rigidity}\label{sec:cs-working-cap-finite-jets}

The divisor calculation below recovers the global projective connection from one normalized jet.

\begin{lemma}[A sextic differential from a projective connection]
\label{lem:cs-working-cap-sextic}
Let $\mathcal P$ be a meromorphic projective connection on $X$, holomorphic
off $P$ with poles of order at most two at $P$, and let $Q=q(z)\,dz^2$ be
a nonzero meromorphic quadratic differential with the same pole bound.
For any constant $c$, the expressions
\[
 \mathcal R_c=
 \left(q^2\mathcal P-\frac12qq''+\frac58(q')^2-cq^3\right)dz^6
\]
define a global section of $K_X^6(6P)$. On a set where $Q$ is nonzero and
finite, its vanishing is equivalent to
\begin{equation}\label{eq:cs-working-cap-sextic-connection}
 \mathcal P=\frac{q''}{2q}-\frac{5(q')^2}{8q^2}+cq.
\end{equation}
\end{lemma}

\sourcecredit{For the sextic differential see \citep[Lemma~6.3, p.~19]{CSAIConformal2026}.}

\begin{proof}
\label{lem:cs-working-cap-sextic:proof}

Choose locally a primitive $u$ of a square root of $Q$. A different choice
replaces $u$ by $\pm u+b$, so its Schwarzian is unchanged. Direct
differentiation gives
\[
 \Sch(u)=\frac{q''}{2q}-\frac{5(q')^2}{8q^2}.
\]
The Schwarzian chain rule shows that this transforms as a projective
connection. Hence $\mathcal P-\Sch(u)-cQ$ is a quadratic differential,
and multiplication by $Q^2$ gives a sextic differential. The displayed
polynomial formula extends it across every zero of $Q$. At a marked
point, the four terms have pole orders at most six. It therefore belongs
to the asserted space of sections. Division by $q^2$ gives
\eqref{eq:cs-working-cap-sextic-connection}.
\end{proof}

\begin{lemma}[The stable divisor obstruction]\label{lem:cs-working-cap-divisor}
Suppose the double-pole coefficient of $\mathcal P$ at every mark is
at least $1/2$. If $\kappa>0$, no nonzero quadratic differential $Q$ with
poles of order at most two at $P$ satisfies
$\mathcal R_c=0$ for any constant $c$.
\end{lemma}

\sourcecredit{For the divisor argument see \citep[Lemma~6.4, p.~20]{CSAIConformal2026}.}

\begin{proof}
\label{lem:cs-working-cap-divisor:proof}

At a zero of $Q$ of order $m\geq1$, write $q=z^m v(z)$ with $v(0)\ne0$.
The double-pole coefficient of the first two terms on the right of
\eqref{eq:cs-working-cap-sextic-connection} is
\[
 \frac{m(m-1)}2-\frac{5m^2}8=-\frac{m(m+4)}8.
\]
The term $cq$ contributes no pole. This contradicts holomorphy at an
unmarked point, and contradicts the assumed coefficient at a mark.
Thus $Q$ has no zeros. At a simple pole, the same computation with
$m=-1$ gives $3/8$, while $cq$ has at most a simple pole. This is
incompatible with the marked double-pole coefficient. If $Q$ were
holomorphic and nonzero at a mark, the entire right side of
\eqref{eq:cs-working-cap-sextic-connection} would be holomorphic there, again
impossible. Consequently $Q$ has a double pole at each mark and no other
zeros or poles. Its divisor has degree $-2n$. Since a quadratic
differential has divisor degree $4g-4$, this forces
$4g-4=-2n$, or $\kappa=0$, a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cs-working-cap-finite-jets}]
\label{thm:cs-working-cap-finite-jets:proof}

Let $\mathcal P_1,\mathcal P_2$ be the two canonical projective
connections. The local projective model of
Lemma~\ref{lem:cs-working-cap-local-model} gives, at the distinguished mark,
\begin{equation}\label{eq:cs-working-cap-jet-model}
 \mathcal P_j=\Sch(h_j)+A_j\left(\frac{h_j'}{h_j}\right)^2,
 \qquad A_j=\frac12\left(1+\left(\frac{\ell_{j,p}}{2\pi}\right)^2\right).
\end{equation}
At each other mark its double-pole coefficient has the same form, with
the corresponding boundary length; a cusp has coefficient $1/2$.
Let $q_j=(h_j'/h_j)^2$. Because $h_j=z+O(z^2)$, the jet hypothesis gives
\begin{equation}\label{eq:cs-working-cap-jet-orders}
 \Sch(h_2)-\Sch(h_1)=O(z^{N-2}),\qquad
 q_2-q_1=O(z^{N-2}).
\end{equation}
For clarity, the first estimate follows by differentiating
$h_2-h_1=O(z^{N+1})$ three times in the formula for the Schwarzian.
For the second, $h_2/h_1=1+O(z^N)$, so
$h_2'/h_2-h_1'/h_1=O(z^{N-1})$; multiplying by the sum of the two
logarithmic derivatives gives the stated order.

If $A_1=A_2$, the difference $\mathcal P_2-\mathcal P_1$ is a section of
$K_X^2(2P)$ which, by \eqref{eq:cs-working-cap-jet-orders}, has a zero of order at
least $N$ at $p$ when expressed in a local frame of that twisted bundle.
Its degree is $2\kappa$. For $N>2\kappa$ it must vanish identically.

Suppose instead that $A_2\ne A_1$, and put
$Q=(\mathcal P_2-\mathcal P_1)/(A_2-A_1)$.
This is a nonzero global quadratic differential with the allowed poles.
In the coordinate at $p$ its coefficient is
$q=q_1+O(z^{N-2})$.
The Schwarzian chain rule applied to $\log h_1$ gives
\[
 \mathcal P_1=
 \frac{q_1''}{2q_1}-\frac{5(q_1')^2}{8q_1^2}
                  +(A_1-\tfrac12)q_1.
\]
Thus the sextic expression of Lemma~\ref{lem:cs-working-cap-sextic}, with
$\mathcal P=\mathcal P_1$ and $c=A_1-1/2$, vanishes when $q$ is replaced
by $q_1$. Since $q_1=O(z^{-2})$, $q_1'=O(z^{-3})$,
$q_1''=O(z^{-4})$ and $\mathcal P_1=O(z^{-2})$, substituting
$q-q_1=O(z^{N-2})$ in each of its four polynomial terms shows that
$\mathcal R_c=O(z^{N-6})\,dz^6$. As a section of $K_X^6(6P)$ it
therefore has a zero of order at least $N$ at $p$. That bundle has
degree $6\kappa$. Our choice $N=6\kappa+1$ forces
$\mathcal R_c=0$, contrary to Lemma~\ref{lem:cs-working-cap-divisor}.
The unequal-coefficient case is impossible. In the remaining case the
projective connections coincide. Their double-pole coefficients recover
every nonnegative length, and Mondello's uniqueness theorem then
recovers the marked core and its caps.

For the reconstruction assertion, fix a reference projective connection
$\mathcal P_0$ with at most double poles at $P$, for example that of the
complete cuspidal uniformization. All connections with these pole bounds
form the affine space
$\mathcal P_0+H^0(X,K_X^2(2P))$.
Choose any basis of the indicated finite-dimensional vector space.
The unknown connection $\mathcal P$ and the scalar $A$ are required to
satisfy
\begin{equation}\label{eq:cs-working-cap-linear-recovery}
 \mathcal P-\Sch(h)-A(h'/h)^2=O(z^{N-2}).
\end{equation}
The coefficients through $z^{N-3}$ in this equation are determined by
the given $N$-jet of $h$. They are linear equations in the basis
coefficients of $\mathcal P$ and in $A$. The canonical pair is a
solution. Compare any other solution to it. Equal values of $A$ give
the degree-$2\kappa$ argument above; unequal values give exactly the
same sextic obstruction, using only the canonical connection for the
coefficient inequalities. Thus no assumption that the competing
algebraic solution is canonical is necessary. The solution is unique.
If its double-pole coefficient at $p_i$ is $A_i$, the recovered length
is $2\pi\sqrt{2A_i-1}$, with the nonnegative square root.
\end{proof}

\begin{example}[The unstable projective model]\label{ex:cs-working-cap-unstable-jets}
\label{ex:cs-working-cap-unstable-jets:proof}

On the twice-punctured sphere, the projective connections
$\mathcal P_A=A\,dz^2/z^2$ have the same normalized logarithmic cap
coordinate $h=z$ for every $A>1/2$. Their peripheral lengths are
$2\pi\sqrt{2A-1}$ and vary with $A$. Here $\kappa=0$ and
$Q=dz^2/z^2$ has two double poles and no zeros, precisely the divisor
configuration excluded in Lemma~\ref{lem:cs-working-cap-divisor}. This is a projective
logarithmic model, not a canonical negative-curvature core on an unstable
surface.
\end{example}

\begin{corollary}[Rigidity of the scalar coordinate germ]
\label{cor:cs-working-cap-scalar-germ}
On a fixed stable marked surface, scalar-proportional canonical cap
coordinate germs at one positive end determine the entire length
vector. In particular, equality of one full pointed cap has this
consequence.
\end{corollary}

\begin{proof}
\label{cor:cs-working-cap-scalar-germ:proof}

Scalar-proportional coordinates have identical derivative-one germs,
so Theorem~\ref{thm:cs-working-cap-finite-jets} applies. Unit-disk coordinates for
the same pointed embedded cap differ by a rotation, which is such a
scalar multiplication.
\end{proof}

\begin{corollary}[Rigidity of one full cap]\label{thm:cs-working-cap-rigidity}
Let $(X;p_1,\ldots,p_n)$ be a compact marked Riemann surface of genus
$g$, with distinct labeled points, $n\geq1$, and $2g-2+n>0$.
Let $\ell,\widetilde\ell\in[0,\infty)^n$ be two length vectors for
its canonical infinite graftings. Suppose that, for some index $i$,
both $\ell_i$ and $\widetilde\ell_i$ are positive and
\[
             D_i(\ell)=D_i(\widetilde\ell)
\]
as pointed embedded open disks in $X$.
Then $\ell_j=\widetilde\ell_j$ for every $j$.
The associated complex projective structures on
$X\setminus\{p_1,\ldots,p_n\}$ coincide. Consequently the marked
hyperbolic cores and all their canonical caps coincide.
\end{corollary}
\begin{proof}
\label{thm:cs-working-cap-rigidity:proof}

The normalized coordinate germs of equal pointed cap domains agree. Apply Theorem~\ref{thm:cs-working-cap-finite-jets}.
\end{proof}

For the deduction from finite jets and its application to forgetting
an end see \citep[Corollaries~9.5--9.6, p.~33]{IVCollarPaper}.
There is also a short direct argument for a whole disk. The key
is that the developing map attains a value omitted on the
lifted cap \citep[Study~030]{IVBoundsStudies}.

\begin{lemma}[A simple zero or pole of the developing map]
\label{lem:cs-working-cap-zero-pole}
For a stable pointed surface with at least one positive canonical cap,
its continued projective developing map on the universal cover of the
punctured surface has a simple zero or a simple pole, after the
normalization in which that cap develops as \(w^{i\lambda}\),
\(\lambda>0\).
\end{lemma}
\begin{proof}
\label{lem:cs-working-cap-zero-pole:proof}

A component \(U\) over the punctured cap is its universal cover:
the peripheral loop has infinite order in the faithful hyperbolic
holonomy group. Writing \(\log w=x+iy\), with \(x<0\) and
\(y\in\mathbb R\), gives
\(w^{i\lambda}=e^{-\lambda y}e^{i\lambda x}\); hence its image on
\(U\) is all \(\mathbb C^\times\).
The holonomy is the faithful Fuchsian holonomy of the core, whose
fundamental group is free of rank \(2g+n-1\geq2\). It cannot
preserve the pair \(\{0,\infty\}\). Indeed, the subgroup fixing both
points consists of diagonal projective transformations and is abelian;
it has index at most two in the pair stabilizer. If the entire free
group preserved the pair, the squares of two free generators would
lie in this abelian subgroup and commute. Their commutator is a
nonempty reduced free word, a contradiction to faithfulness.
Choose holonomy \(h\) not preserving the pair and the corresponding
deck transformation \(\gamma\). Equivariance gives
\[
 f(\gamma U)=h(\mathbb C^\times)
     =\mathbb P^1\setminus\{h(0),h(\infty)\}.
\]
This set contains at least one of \(0,\infty\). The developing map
is locally univalent everywhere on the universal cover, so such a
zero or pole has order one.
\end{proof}

\noindent\phantomsection\label{cs:cap-residue-proof}%
\emph{Direct proof of Corollary~\ref{thm:cs-working-cap-rigidity}.}
On a common lift of the punctured disk choose the same $w$ in
\eqref{eq:cs-working-cap-power}. The rotation ambiguity is absorbed
by a constant factor. After separate projective changes we have
$f_j=w^{ia_j}$, $j=1,2$, with $a_j\ne0$. Thus
\[
       \frac{df_2}{f_2}=r\,\frac{df_1}{f_1},\qquad r=a_2/a_1 .
\]
This identity of meromorphic forms continues on the connected
universal cover of $X^*$ without any global choice of logarithm.
At the point supplied by Lemma~\ref{lem:cs-working-cap-zero-pole}
the residue on the right is $\pm r$. Local univalence leaves just
$0,1,-1$ on the left. Hence $r=\pm1$ and either $f_2/f_1$ or
$f_2f_1$ is constant. The maps differ by a M\"obius transformation.
Their common projective connection gives every nonnegative length
by \eqref{eq:cs-working-cap-residue}, including zero at each cusp.
Proposition~\ref{prop:cs-working-grafting-parameterization} then
recovers the core and its caps.

The second study in \citep[Part~A.2(a)]{IVCollarStudies} detects
the same restriction directly from holonomy. If the coefficients
at the common cap differed, dividing the difference of the
connections by that difference of coefficients would give a global
quadratic differential equal there to $(dw/w)^2$, by
\eqref{eq:cs-working-cap-connection}. Thus $(df_1/f_1)^2$ would
be deck invariant. Every holonomy transformation $M$ would satisfy
$(M'/M)^2=1/z^2$ on an open set and hence rationally. Since the rational functions form a field, there is a single
sign. Integration gives $M(z)=cz$ or $c/z$, contradicting the pair argument
above. With equal coefficients the connections agree on the cap
and hence everywhere.

\begin{corollary}[Forgetting a positive end]\label{cor:cs-working-cap-forgetting}
Fix a stable marked conformal surface. Suppose two labeled ends
$i\ne j$ have positive lengths. Replace the length at $j$ by zero,
allowing every other length to change arbitrarily. If the new
length at $i$ is positive, its new canonical cap cannot equal its
old canonical cap.
\end{corollary}

\begin{proof}
\label{cor:cs-working-cap-forgetting:proof}

Equality of those two cap domains would imply equality of all
lengths by Corollary~\ref{thm:cs-working-cap-rigidity}, contrary to the change
at $j$.
\end{proof}

\begin{corollary}[The five-length forgetting witness]
\label{cor:cs-working-forgetting-witness}
Glue two labeled hyperbolic pairs of pants, each with all three
boundary lengths \(2\pi\), along one boundary. On the resulting
four-holed sphere the four external geodesics and the separating
geodesic all have length \(2\pi\). Cut again on that separating
geodesic and cap all six resulting boundaries. On either capped
three-marked sphere, forget its node cap and interpret the node
center as a cusp. The two retained external pointed disks cannot
be an admissible canonical cap system for that cusp interpretation,
even when their new boundary lengths are allowed to vary.
\end{corollary}
\begin{proof}
\label{cor:cs-working-forgetting-witness:proof}

Geodesic sewing along an orientation-reversing arclength pairing
gives the four-holed sphere with the displayed five lengths;
cutting its glued geodesic recovers the two original pants.
Each capped component is the uniquely labeled sphere with
three marks. Its original three lengths are
\((2\pi,2\pi,2\pi)\). Admissibility after forgetting the node
would supply a canonical vector \((L_1,L_2,0)\) on that same
marked sphere, with \(L_1,L_2>0\) because the retained disks
are genuine positive caps. Equality of even the first retained
pointed cap forces equality of all three lengths by
Corollary~\ref{thm:cs-working-cap-rigidity}. The third entries \(2\pi\)
and \(0\) contradict this equality. The argument applies to
both capped components and to every sewing phase.
\end{proof}

\noindent\phantomsection\label{cs:cap-forget-coefficient}%
\emph{A test using only two coefficients.}
On either pair of pants place the forgotten end at $\infty$.
The first study in \citep[Part~A.1]{IVCollarStudies} gives a local
test. Before forgetting, the three coefficients $A_j$ in
\eqref{eq:cs-working-cap-residue} are all one. Thus $b=1/2$ at
both retained ends in the coordinates $z$ and $1-z$, by
\eqref{eq:cs-working-cap-b} below. If the two pointed disks survived
with a cusp at $\infty$, the unchanged values of $b$ would give
\[
 \frac{A'_0+A'_1-1/2}{2A'_0}=\frac12,\qquad
 \frac{A'_0+A'_1-1/2}{2A'_1}=\frac12 .
\]
They force $A'_1=A'_0=1/2$, although both boundaries have positive
length. Here two low-order measurements suffice. The preceding
corollary needs only one disk when its whole domain is known
\citep[second study, A.2(a)]{IVCollarStudies}.

The corollary bears on the target of a surgery operation in which
node caps are removed from the recorded data. If the node centers
are then interpreted as cusps of the complementary hyperbolic
surface, canonical external caps need not remain canonical.
This interpretation must be specified: the manuscript's proposed
target and its pointlike boundaries occur in cote~67, scans~75--81,
but replacing a forgotten positive cap by a cusp is an additional
precise convention \cite[cote~67, scans~75--81]{GrothCote67}.
Corollary~\ref{cor:cs-working-cap-forgetting} establishes the obstruction for
that convention. It makes no assertion about a target that instead
remembers the existence of compatible node caps.

Scan~66 of \cite{GrothCote67} also asks how admissibility relates
to geodesic disks for an intrinsic metric. For the reading of the
metric name and the distinction between the two questions see
\citep[M09, scan~66]{IVK67Welding}, \citep[S17]{IVNotesShadows}
and the reading by Claude Opus~5.5. The following test concerns
the Bergman metric of the \emph{filled} torus
\citep[Chapter~7, discussion of the torus]{IVRibbonSewing}
\citep[Proposition~9.7, pp.~33--34]{IVCollarPaper}.

\begin{proposition}[Bergman disks on a compact torus]\label{prop:cs-working-cap-bergman-torus}
Let $X=\mathbb C/\Lambda$ be a compact complex torus with a nonempty
finite marked set. No positive canonical cap is an embedded Euclidean
round disk centered at its mark in the affine coordinate of $X$.
In particular, no positive canonical cap is a geodesic ball of radius
smaller than the injectivity radius for the Bergman metric of the
compact filled torus $X$.
\end{proposition}

\begin{proof}
\label{prop:cs-working-cap-bergman-torus:proof}

The affine projective structure on $X$ has transition maps
$z\mapsto z+\lambda$, whose Schwarzians vanish. Consequently the
canonical grafting projective connection, expressed in the affine
coordinate on $\mathbb C$, has a meromorphic coefficient $P(z)$
that is $\Lambda$-periodic. If a positive cap of squared length
$x=(\ell/2\pi)^2$ were the projection of the embedded disk
$|z-z_0|<r$, its centered unit-disk coordinate would be
$w=e^{i\theta}(z-z_0)/r$. Lemma~\ref{lem:cs-working-cap-local-model} gives
\[
 P(z)=\Sch_z(w)+\frac{1+x}{2}\left(\frac{w'}w\right)^2
     =\frac{1+x}{2(z-z_0)^2}
\]
on that disk away from its center. The meromorphic identity theorem
extends this equality to $\mathbb C$. Its right-hand side is nonzero
and is not periodic under any nonzero translation, contradicting
the $\Lambda$-periodicity of $P$.

Finally, holomorphic one-forms on $X$ are constant multiples of $dz$.
The definition of the Bergman metric by an orthonormal basis of these
forms therefore makes it a positive constant multiple of $|dz|^2$.
Its balls below the injectivity radius are precisely the embedded
round disks just excluded.
\end{proof}

This answers the comparison question at cote~67, scan~66, for compact tori: the metric in that question is the Bergman metric of the compact filled surface, and its disks are geodesic balls about the marks \cite[scans~64--66]{GrothCote67}. The obstruction is to equality with a canonical cap; sufficiently small pairwise disjoint Bergman balls exist.

\section{A three-puncture calculation}
\label{sec:cs-working-cap-jets}

This section makes the failure of independence visible in one Taylor
coefficient. Normalize the capped sphere to have marked points
$0,1,\infty$, and put
$A_j=(1+(\ell_j/2\pi)^2)/2$ for $j=0,1,\infty$.
In the coordinate $z$ its projective connection is
\begin{equation}\label{eq:cs-working-cap-three-connection}
 P(z)=\frac{A_0}{z^2}+\frac{A_1}{(z-1)^2}
             +\frac{A_\infty-A_0-A_1}{z(z-1)}.
\end{equation}
For positive lengths this is F\i rat's formula
\cite[equation~(3.11), p.~14]{CSFirat2021}.
The same expression allows cusps. To justify this form directly,
Lemma~\ref{lem:cs-working-cap-local-model} gives the prescribed double-pole
coefficients. A rational projective connection on the sphere with
these poles is determined by them: the conditions at infinity
fix the simple-pole terms. The difference of two candidates would
be a quadratic differential with at most simple poles at three
points; its divisor would have degree at least $-3$, whereas a
quadratic differential on the sphere has degree $-4$, so it must
vanish. This argument also explains why there are no accessory
parameters in the three-puncture case.

For positive lengths the formula for $b$ below is already explicit in
\cite[equation~(1.3a), p.~4]{CSFirat2021}. The coefficient comparison also
gives $c$, and it allows zero lengths at the other ends.

\begin{proposition}[The first two normalized cap coefficients]
\label{prop:cs-working-cap-coefficients}
Suppose $\ell_0>0$. Write the pointed unit-disk coordinate on the
canonical cap at $0$ as
\[
        w(z)=\mu z(1+bz+cz^2+O(z^3)),\qquad\mu\ne0.
\]
Then
\begin{align}
 b&=\frac{A_0+A_1-A_\infty}{2A_0},
                      \label{eq:cs-working-cap-b}\\
 c&=\frac{A_0+2A_1-A_\infty+(A_0+6)b^2}{4A_0+6}.
                      \label{eq:cs-working-cap-c}
\end{align}
The numbers $b$ and $c$ depend only on the embedded pointed cap
in the fixed coordinate $z$; they do not depend on the rotational
choice of its uniformizer.
\end{proposition}

\sourcecredit{For the normalized coefficients see \citep[Proposition~7.1, p.~22]{CSAIConformal2026}.}

\begin{proof}
\label{prop:cs-working-cap-coefficients:proof}

Multiplication of $w$ by a nonzero constant leaves both its Schwarzian
and $w'/w$ unchanged. Indeed
\[
 \frac{w'}{w}=\frac1z+b+(2c-b^2)z+O(z^2),
 \qquad \Sch_z(w)=6(c-b^2)+O(z).
\]
Thus the constant term of $(w'/w)^2$ is $4c-b^2$. Expanding the expression in
\eqref{eq:cs-working-cap-connection} gives
\[
 \frac{A_0}{z^2}+\frac{2A_0b}{z}
       +(4A_0+6)c-(A_0+6)b^2+O(z).
\]
The corresponding expansion of \eqref{eq:cs-working-cap-three-connection} is
\[
 \frac{A_0}{z^2}
       +\frac{A_0+A_1-A_\infty}{z}
       +A_0+2A_1-A_\infty+O(z).
\]
Equating the simple-pole and constant coefficients proves
\eqref{eq:cs-working-cap-b} and \eqref{eq:cs-working-cap-c}. Rotating the uniformizer
changes $\mu$ only.
\end{proof}

For comparison with an embedded-disk parametrization, if
$r=\mu^{-1}$ the inverse series is
\[
     z(w)=rw-br^2w^2+(2b^2-c)r^3w^3+O(w^4).
\]
Its conformal radius in the coordinate $z$ is $|r|$. The coefficient
$b$ measures information that remains after the first derivative
has been divided out.

\begin{example}[A fixed circumference with a changing cap]
\label{ex:cs-working-cap-counterexample}
\label{ex:cs-working-cap-counterexample:proof}

For the length triples
\[
     (\ell_0,\ell_1,\ell_\infty)
         =(2\pi,2\pi,2\pi),\qquad(2\pi,4\pi,2\pi),
\]
Proposition~\ref{prop:cs-working-grafting-parameterization} realizes
both triples on the unique labeled three-marked sphere. In terms of
$\lambda_j=\ell_j/(2\pi)$, formula~\eqref{eq:cs-working-cap-b} reads
\[
             b-\tfrac12=\frac{\lambda_1^2-\lambda_\infty^2}{4A_0}.
\]
It gives $b=1/2$ and $b=5/4$, respectively. The circumference at $0$
is $2\pi$ in both cases. Their caps there differ, since the normalized
coefficient differs. Alternatively, equality of the caps would force
equality of \emph{all} lengths by
Corollary~\ref{thm:cs-working-cap-rigidity}. These are the two
arguments in \citep[first study, Part~A.2, and second study,
Part~A.2(a)]{IVCollarStudies}.

On cote~67, scans~67--68, Grothendieck puts a question mark beside
the proposed dependence of each disk on its own length alone
\citep[scan~68, manuscript p.~8]{GrothCote67}.
See also the interpretation by Claude Opus~5.5 and the separation
of the questions in \citep[notes S19--S21]{IVNotesShadows}.
The example answers this question negatively.
\end{example}

\begin{corollary}[No fixed concentric-disk model]
\label{cor:cs-working-cap-concentric}
There do not exist three fixed pointed embedded disks at
$0,1,\infty$ whose concentric subdisks, independently chosen,
give every canonical cap triple of hyperbolic pairs of pants on
the normalized three-marked sphere.
\end{corollary}

\begin{proof}
\label{cor:cs-working-cap-concentric:proof}

If $u$ uniformizes a fixed pointed disk, the centered subdisk
$|u|<\rho$ has unit-disk uniformizer $u/\rho$. Its coefficients
$b$ and $c$ after the linear coefficient has been divided out
are independent of $\rho$. At $0$ this contradicts the two values
of $b$ in Example~\ref{ex:cs-working-cap-counterexample}.
\end{proof}

In his letter of 15~April 1984 to Lipman Bers, Grothendieck places
$0,1,\infty$ on an equator and takes the three disks bounded by
half great circles between those points, joining the two poles.
He asks whether the admissible systems are exactly the triples of
concentric subdisks. He explicitly doubts that each length should
depend only on the corresponding contraction factor
\citep[scans~19--20]{GrothCote67}. See \citep[notes~20--22]{IVNotesBers}.
The proof above, from \citep[first study, Part~A.4]{IVCollarStudies},
allows each factor to depend on all three lengths. It excludes even
this possibility for every choice of fixed disks.

\smallskip
\noindent\phantomsection\label{cs:radius-fibre}%
\emph{What remains of the proposed parametrization.}
For a fixed oriented stable marked surface and fixed active ends,
the fiber of the capping map in
Proposition~\ref{prop:cs-working-grafting-parameterization} still
has independent positive length coordinates. Its logarithmic
lengths range over $\R^I$. Its logarithmic radii range precisely
over $K$ by Theorem~\ref{thm:cs-working-radius-domain}.
One recovers the full canonical disks from either set of data.
For instance from the radii one inverts $F$ on the log radii, takes the positive
square roots and multiplies by $2\pi$ to recover the lengths.
The marked core and its attached cylinders are then determined.
Conversely the full system exhibits the conformal complement, whose
hyperbolic metric with geodesic boundary gives the lengths back.

For the unrestricted tangent disks of scans~68--69, surjectivity
already fails by the quarter theorem, as observed by Claude Opus~5.5
and checked in \citep[note~S20]{IVNotesShadows}.
On the three-marked sphere a radius larger than four at $0$ alone
is impossible. Even below the individual suprema the radii must
obey joint inequalities, as in
Example~\ref{ex:cs-working-radius-halfplanes}.

\noindent\phantomsection\label{cs:radius-length-action}%
\emph{Two different range questions.}
A radius of $5$ at zero rules out the unrestricted range. It
leaves open the proposal in the letter to Bers, where each radius
has its own upper bound \citep[scan~19]{GrothCote67}
\citep[N20]{IVNotesBers}
\citep[early notes, P05, and late notes, P2--P3]{IVStage67}.
Take all three ends active. Each of $r_0,r_1$ separately ranges
over $(0,4)$, by the same one-weight limit with both other
lengths fixed and positive (Examples~\ref{ex:cs-working-radius-slit}
and~\ref{ex:cs-working-radius-halfplanes}). Yet $(r_0,r_1)=(2,2)$ fails the
inequality for $(1,1,0)$, whatever radius is given to the third
end. Hence even the product of the exact individual ranges is
too large.

The \hyperref[cs:cap-action]{length action} is nevertheless
free and transitive on each fixed active fiber. The real dimension increases from $6g-6+2n$ to
$6g-6+2n+|I|$ on adjoining the positive lengths. Multiplying
$\ell_i$ by $b_i>0$ acts on $y\in K$ by
\[
 y\longmapsto F\bigl((b_i^2(F^{-1}(y))_i)_{i\in I}\bigr),
 \qquad x_i=(\ell_i/2\pi)^2 .
\]
The region is bounded above in each coordinate, so translations
by $(\log b_i)_i$ cannot give this action
\citep[S21]{IVNotesShadows} \citep[Study~027]{IVBoundsStudies}.

\section*{One cut of a four-punctured sphere}
\section{Cap tensors and the general size obstruction}\label{sec:cs-working-cap-bound}

This section fixes the cap convention before computing its canonical value.

For the derivative and tensor conventions see
\citep[Definition~11.1 and Proposition~11.2, p.~36]{IVCollarPaper},
\citep[Chapter~7, four punctures]{IVRibbonSewing} and
\citep[Study~031]{IVBoundsStudies}. Compare the size obstruction
in \citep[discussion of the node tensor]{IVSurgeryNovember}.
Write \(\D=\{w\in\C:|w|<1\}\).

\begin{definition}[Cap derivative]\label{def:cs-working-cap-derivative}
A cap at the point \(z=0\) of a sphere with two other distinguished points \(1,\infty\) is an injective holomorphic map
\[
h:\D\longrightarrow\PP^1\setminus\{1,\infty\},\qquad h(0)=0.
\]
Its conformal radius in the coordinate \(z\) is \(|h'(0)|\).
Its derivative vector is \(h'(0)\partial/\partial z|_0\).
\end{definition}

\begin{proposition}[Koebe's obstruction in tangent normalization]\label{prop:cs-working-cap-koebe}
Every cap in Definition~\ref{def:cs-working-cap-derivative} has conformal radius at most four.
If two such caps determine a node tensor by a circle identification of unit phase, its coefficient in \eqref{eq:cs-working-cap-tensor-definition} satisfies \(|q|\le16\).
Thus the unrestricted nonzero-tensor target contains objects with no preimage under this cap construction, already for a nodal four-pointed rational curve.
\end{proposition}

\begin{proof}
\label{prop:cs-working-cap-koebe:proof}

The estimate uses the sharp constant in the quarter theorem.
Koebe's second auxiliary lemma gives a common disk for normalized
maps \citep[pp.~203--205]{IVKoebe1907}. For the coefficient argument
giving $1/4$ see \citep[Theorems~69 and 71 and Corollary~70, pp.~156--157]{IVBishopRMT},
\citep[Sections~7.1.2--7.1.4, pp.~142--143]{CSLangley},
\citep[Appendix, pp.~10--13]{IVSiuKoebe} and
\citep[first study, A.1]{IVCollarStudies}.

Write $f(z)=z+a_2z^2+\cdots$ for an injective holomorphic map of
$\D$ into $\C$. On $|w|>1$ put
\[
 G(w)=w\left(\frac{f(w^{-2})}{w^{-2}}\right)^{-1/2}
     =w+\sum_{n\ge1}b_n w^{-n},\qquad b_1=-a_2/2 .
\]
The root taking value one at zero exists since $f(z)/z$ has no
zeros on $\D$. Equality of two values of $G$ forces equality
of the squared arguments by injectivity of $f$. Oddness and
nonvanishing exclude opposite arguments. For $R>1$ the image of
$|w|=R$, traversed counterclockwise, therefore encloses area
\[
 \frac{1}{2i}\int_{|w|=R}\overline{G(w)}\,dG(w)
   =\pi\left(R^2-\sum_{n\ge1}n|b_n|^2 R^{-2n}\right)\ge0 .
\]
Here $G$ fixes infinity with leading coefficient one, and only
matching Fourier modes contribute. Keeping the first term and
letting $R$ decrease to one gives $|a_2|\le2$. If $f$ omits a
finite value $b$, the same argument for $bf/(b-f)$ gives
$|a_2+1/b|\le2$. Thus $|1/b|\le4$.
Univalence gives \(h'(0)\ne0\).
Apply that theorem to \(f=h/h'(0)\), which omits \(1/h'(0)\).
It follows that \(|1/h'(0)|\ge1/4\), or \(|h'(0)|\le4\).

For the two caps the tensor coefficient is the product of their derivative coefficients, multiplied by the unit phase of the circle identification.
Its absolute value is therefore at most \(4\cdot4=16\).
The stable nodal curve consisting of two labeled three-pointed spheres, joined at their points \(0\), together with the tensor coefficient \(q=17\), is an object of the unrestricted target.
It cannot arise from the cap construction.
\end{proof}

The proof of Proposition~\ref{prop:cs-working-cap-koebe} requires no boundary regularity of a general cap and permits equality.
The slit map $4u/(1+u)^2$ realizes equality in the single-disk
bound (Example~\ref{ex:cs-working-radius-slit}). A finite geodesic
cap extends injectively to a slightly larger disk, still omitting
the two marks. Applying the estimate after rescaling gives strict
inequality already here.

One can also recover the factor four from the two-domain inequality.
Let $s$ be the distance to the nearest boundary point $b$ of the
plane domain $h(\D)$, so $|b|=s$. The two branches of $\sqrt{b-z}$
map it onto disjoint domains centered at $\pm\sqrt b$. Each conformal radius
is $|h'(0)|/(2\sqrt s)$. Their product is at most $4s$ by
Example~\ref{ex:cs-working-radius-halfplanes}. Thus $|h'(0)|\le4s$
and $s\le1$. Taking reciprocals gives the inverse-map estimate in
\citep[Part~I, \S2, pp.~173--174]{IVLavrentiev}.

Grothendieck also expresses the gluing datum as the inverse, dual pairing \cite[scan~78]{GrothCote67}.
If the target coordinate is this dual coefficient \(p=q^{-1}\), the cap relation is \(|p|r_+r_-=1\).
Accordingly, Theorem~\ref{thm:cs-working-cap-exact} gives the image \(|p|>1/16\) in that convention.
For instance the excluded coefficient $q=17$ corresponds to
$p=1/17$.

\section{The developing map and the cap radius}\label{sec:cs-working-cap-developing}

We now determine the derivative of the canonical arclength cap, including the phase selecting its boundary geodesic.
Throughout this section put
\begin{equation}\label{eq:cs-working-cap-lambda}
\lambda=\frac{\ell}{2\pi}>0,\qquad a=\frac{1+i\lambda}{2}.
\end{equation}

\subsection{The three singularities}

\begin{proposition}[Three-end uniformization with two cusps]\label{prop:cs-working-cap-projective}
In the global coordinate with cap center \(0\) and cusps \(1,\infty\), the Schwarzian derivative of a developing map is
\begin{equation}\label{eq:cs-working-cap-projective}
T(z)=\frac{1+\lambda^2}{2z^2}
 +\frac{1}{2(z-1)^2}
 -\frac{1+\lambda^2}{2z(z-1)}.
\end{equation}
Two linearly independent solutions of \(y''+\tfrac12T(z)y=0\), with branches positive for the real powers on \(0<z<1\), are
\begin{equation}\label{eq:cs-working-cap-solutions}
\begin{split}
y_+(z)&=z^a(1-z)^{1/2}\,{}_2F_1(a,a;2a;z),\\
y_-(z)&=z^{\bar a}(1-z)^{1/2}\,{}_2F_1(\bar a,\bar a;2\bar a;z).
\end{split}
\end{equation}
Their ratio satisfies
\begin{equation}\label{eq:cs-working-cap-developing}
D(z)=\frac{y_+(z)}{y_-(z)}
=z^{i\lambda}
 \frac{{}_2F_1(a,a;2a;z)}{{}_2F_1(\bar a,\bar a;2\bar a;z)}.
\end{equation}
On the hyperbolic pair of pants, this ratio is a developing map into a half-plane whose boundary is a line through \(0\).
\end{proposition}

The positive-parameter formulas occur in
\citet[equations (3.11), (3.13) and (3.14a), pp.~14--17]{CSFirat2021}.
The following proof establishes the complete two-cusp statement directly.
\begin{proof}
\label{prop:cs-working-cap-projective:proof}

Lemma~\ref{lem:cs-working-cap-local-model} gives the double-pole
coefficient \((1+\lambda^2)/2\) at the capped end and the coefficient
\(1/2\) at each cusp. The developing projective connection is
meromorphic on the filled sphere. These three coefficients determine
it: the difference of two possibilities is a quadratic differential
with at most simple poles at \(0,1,\infty\), hence a section of a
line bundle of degree \(-4+3=-1\), and must vanish. Expanding at
infinity gives exactly the displayed coefficient \(T(z)\).

For either \(a=(1+i\lambda)/2\) or its conjugate, substitute
\(y=z^a(1-z)^{1/2}u\) into \(y''+\tfrac12Ty=0\).
After cancellation, the equation for \(u\) is
\[
 z(1-z)u''+[2a-(2a+1)z]u'-a^2u=0.
\]
Its normalized holomorphic solution at zero is
\({}_2F_1(a,a;2a;z)\), giving the two stated solutions.
There is no first-derivative term in the equation for \(y\), so
\(W=y_+y_-'-y_+'y_-\) is constant. Their leading terms yield
\[
 W=(\bar a-a)z^{a+\bar a-1}+O(z)=-i\lambda\ne0.
\]
Thus the solutions are independent. Direct differentiation of their
ratio gives \(\Sch(D)=T\). A hyperbolic developing map has the same
Schwarzian; the ratio-of-solutions description of that equation
therefore gives a single M\"obius transformation relating the two
maps on the universal cover.

The image of the hyperbolic half-plane under that M\"obius
transformation is a generalized disk, whose boundary is a generalized
circle. Continuing once around the capped end multiplies \(D\) by
\(c=e^{-2\pi\lambda}\), where \(0<c<1\), so this boundary circle
is invariant under \(z\mapsto cz\). Choose on it a point different
from \(0,\infty\). Its forward and backward iterates converge to
\(0\) and \(\infty\); both therefore lie on the closed generalized
circle. It is consequently a line through zero, and the developing
image lies in one of its two half-planes.
\end{proof}
The next argument specifies the half-plane and the geodesic belonging
to the canonical cap, thereby fixing the continuous logarithm used
in the radius formula.

\subsection{The continuous cusp phase}

Define
\begin{equation}\label{eq:cs-working-cap-cusp-phase}
g_\lambda=\frac{\Gamma(1+i\lambda)}{\Gamma((1+i\lambda)/2)^2},
\qquad
A(\lambda)=\operatorname{Im}\!\left(
\log\Gamma(1+i\lambda)-2\log\Gamma\!\left(\frac{1+i\lambda}{2}\right)
\right).
\end{equation}
All logarithms in this formula use the analytic branch fixed in Section~\ref{sec:cs-working-cap-question}.

\begin{lemma}[Lifted phase along the seam]\label{lem:cs-working-cap-phase}
On \(0<z<1\), neither \(y_+\) nor \(y_-\) vanishes.
The continuous argument \(\Theta(z)\) of \(D(z)\), normalized by
\(\Theta(z)-\lambda\log z\to0\) as \(z\downarrow0\), satisfies
\begin{equation}\label{eq:cs-working-cap-phase-derivative}
\Theta'(z)=\frac{\lambda}{|y_+(z)|^2}>0,
\qquad
\lim_{z\uparrow1}\Theta(z)=2A(\lambda).
\end{equation}
The limiting equality is an equality of real lifted arguments, not only an equality modulo \(2\pi\).
\end{lemma}

\begin{proof}
\label{lem:cs-working-cap-phase:proof}

The coefficients of the differential equation in Proposition~\ref{prop:cs-working-cap-projective} are real on this interval, and \(y_-\) is the complex conjugate of \(y_+\).
The equation has no first-derivative term, so the Wronskian is constant.
The expansions \(y_+(z)=z^a(1+O(z))\) and \(y_-(z)=z^{\bar a}(1+O(z))\) give
\[
y_+'y_- -y_+y_-'=i\lambda.
\]
If one solution vanished at a point of the interval, both would vanish there, contradicting this identity.
Dividing by \(|y_+|^2\) shows that the derivative of the argument of \(y_+\) is \(\lambda/(2|y_+|^2)\).
The argument of the quotient has twice that derivative, proving the first formula in \eqref{eq:cs-working-cap-phase-derivative}.

The zero-balanced hypergeometric limit is
\begin{equation}\label{eq:cs-working-cap-cusp-limit}
{}_2F_1(a,a;2a;z)
 \sim g_\lambda[-\log(1-z)]\qquad(z\uparrow1).
\end{equation}
This is \citet[equation 15.4.21]{CSDLMF}; the parameter condition holds because \(\operatorname{Re}a=1/2\).
It first gives the limiting phase modulo \(2\pi\).
To determine its lift, let the logarithm of the hypergeometric factor be the continuous logarithm along \([0,1)\) with value zero at \(z=0\).
It exists for every \(\lambda>0\) by nonvanishing, and for \(\lambda=0\) the same factor is strictly positive there.

\phantomsection\label{cs:uniform-phase}%
Here is why the phase cannot gain a turn as the length varies.
Write \(F={}_2F_1(a,a;2a;z)\), \(\delta=1-z\) and fix \(0\le\lambda\le M\).
In Euler's integral put \(u=1-t\). Since \(\Re a=1/2\), we obtain
\[
 \frac{F}{g_\lambda}=\int_0^1 (1-u)^{a-1}
 \left(1+\frac{\delta(1-u)}{u}\right)^{-a}\frac{du}{u}.
\]
Here the factor \(g_\lambda=\Gamma(2a)/\Gamma(a)^2\) accounts for
the normalization of the hypergeometric function
\citep[equation 15.6.1]{CSDLMF}. To make the uniformity argument of
\citet[cusp limit]{IVExactStudy} explicit, take \(0<\delta<1/2\).
On \(0<u<\delta\) the factor multiplying \(du/u\) has modulus
at most \(2\sqrt{u/\delta}\). On \(1/2<u<1\) it is bounded by
\((1-u)^{-1/2}\). Both contributions are bounded independently of
\(\delta\). On the intervening interval the same factor equals
\(1+O_M(u+\delta/u)\), by the bounded first derivatives of
\((1-u)^{a-1}\) and \((1+v)^{-a}\) for \(0\le u\le1/2\),
\(0\le v\le1\). The error integrates to \(O_M(1)\). Hence
\[
 \frac{F}{g_\lambda}=\log(1/\delta)+O_M(1).
\]

The nonvanishing function \(F\) has a continuous logarithm on the
whole rectangle \(0\le z<1\), \(0\le\lambda\le M\), fixed by its
value at \(z=0\). Near the cusp \(F/(g_\lambda\log(1/\delta))\)
lies uniformly in a small disk about one. Its small logarithm
tends uniformly to zero. Adding this logarithm to the analytic
logarithm of \(g_\lambda\) and the real \(\log\log(1/\delta)\)
therefore gives the chosen logarithm of \(F\) up to a single
constant in \(2\pi i\Z\). At \(\lambda=0\) all three terms are real,
so this constant vanishes. We may take \(M\) arbitrarily large.
The powers \(z^a\) contribute no limiting phase at \(z=1\), which proves the second equality in \eqref{eq:cs-working-cap-phase-derivative}.
\end{proof}

\subsection{Selecting the boundary adjacent to the cusp}

\begin{lemma}[The unit-circle seam]\label{lem:cs-working-cap-seam}
The geodesic boundary adjacent to the cusp at \(1\) has developing ray of lifted argument
\(2A(\lambda)-\pi/2\).
The canonical unit-disk coordinate, chosen to equal one at the foot of the perpendicular seam from that cusp, satisfies
\begin{equation}\label{eq:cs-working-cap-w-coordinate}
w=\exp\!\left(
\frac{\log D-i(2A(\lambda)-\pi/2)}{i\lambda}\right),
\end{equation}
with the logarithm determined by Lemma~\ref{lem:cs-working-cap-phase}.
In particular,
\begin{equation}\label{eq:cs-working-cap-phase-radius}
r(\ell)=\exp\!\left(\frac{2A(\lambda)-\pi/2}{\lambda}\right).
\end{equation}
\end{lemma}

\begin{proof}
\label{lem:cs-working-cap-seam:proof}

The pair of pants has the reflection fixing its perpendicular seams.
Reflection extends across the arclength cap, fixes its center and the two cusps, and hence is complex conjugation in the normalized coordinate \(z\).
Inside the cap the fixed set is a diameter, since the reflection
fixes the centre. Its positive half runs from \(0\) to a point
\(b\in(0,1)\) on the rim. Indeed the closed cap misses \(1,\infty\),
and the other half runs along the negative real axis. These are all
the real points of the cap. Thus \((b,1)\) stays in the hyperbolic
part. It is the perpendicular seam to the cusp at \(1\), since the
fixed line of the reflection is geodesic and the reflection
reverses the rim.
On that interval \(|D(z)|=1\), so its developing image lies on the unit circle.

The cusp has lifted argument \(2A\), and Lemma~\ref{lem:cs-working-cap-phase} shows that the interior points of the seam approaching it have smaller arguments.
The developing half-plane containing the adjacent hyperbolic core is therefore the half-plane with argument interval \((2A-\pi,2A)\).
The boundary monodromy is a real dilation after rotation of this half-plane; its fixed points are \(0,\infty\).
Its invariant hyperbolic geodesic is consequently the ray of argument \(2A-\pi/2\).
The unit-circle seam meets that ray perpendicularly.
Starting at the cusp, this is its first intersection with the axis inside the specified half-plane.
Continuing to another lifted occurrence would cross the boundary line, where the pulled-back hyperbolic metric is singular, and would no longer describe the same hyperbolic core.
This fixes the phase used in \eqref{eq:cs-working-cap-w-coordinate}.

The formula is single-valued on a collar of the closed geodesic: continuing once around it changes \(\log D\) by \(-2\pi\lambda\), which changes the exponent in \eqref{eq:cs-working-cap-w-coordinate} by \(2\pi i\).
On the axis, \(\operatorname{Im}\log D=2A-\pi/2\), so \(|w|=1\).
The change of its argument records arclength with factor \(\lambda\), and its value at the perpendicular foot is one because \(D\) has modulus one there.
Thus this collar coordinate is exactly the prescribed circle parametrization.
The two holomorphic coordinates on the collar agree on the rim
and hence agree near it. We may continue the formula along
\(0<z<b\) inside the cap. Neither solution vanishes on this interval,
so the logarithm continues there with precisely the lift of
Lemma~\ref{lem:cs-working-cap-phase}. This identifies the coordinate
whose derivative we compute at zero.

To make the choice of circle explicit in a second coordinate, put
\[
U=e^{-2iA}D,\qquad \rho=U^{1/(i\lambda)}.
\]
The corresponding half-plane is the lower half-plane, and direct pullback of its hyperbolic metric gives
\begin{equation}\label{eq:cs-working-cap-cylinder-metric}
ds^2=\frac{\lambda^2|d\rho|^2}
 {|\rho|^2\sin^2(\lambda\log|\rho|)}.
\end{equation}
The adjacent cusp boundary is \(|\rho|=1\); its adjacent geodesic is
\(|\rho|=e^{-\pi/(2\lambda)}\).
On this geodesic the metric is \(\lambda^2d(\arg\rho)^2\), so its circumference is \(2\pi\lambda\).
The cap relation is \(\rho=e^{-\pi/(2\lambda)}w\), agreeing with \eqref{eq:cs-working-cap-w-coordinate}.

Finally \eqref{eq:cs-working-cap-developing} has the local form \(D=z^{i\lambda}(1+O(z))\), with the logarithm of its hypergeometric quotient zero at \(z=0\).
It follows that
\[
w=e^{-(2A-\pi/2)/\lambda}z+O(z^2).
\]
The coefficient in \eqref{eq:cs-working-cap-radius-definition} is the inverse of this derivative, proving \eqref{eq:cs-working-cap-phase-radius}.
\end{proof}

\begin{proposition}[F\i rat's formula in the two-cusp normalization]\label{prop:cs-working-cap-gamma}
The specialization of \citet[arXiv v2 equation (3.11), p.~11]{CSFiratTadpole} to \(R(\lambda,0,0)\), with the geodesic branch fixed by Lemma~\ref{lem:cs-working-cap-seam}, is the radius \eqref{eq:cs-working-cap-main-radius} with the logarithm specified in \eqref{eq:cs-working-cap-gamma-phase}.
\end{proposition}

\begin{proof}
\label{prop:cs-working-cap-gamma:proof}

To compare the conventions explicitly, put \(\gamma(u)=\Gamma(u)/\Gamma(1-u)\).
The specialized expression in the cited equation is
\[
e^{-\pi/(2\lambda)}
\left[\frac{\Gamma(1-i\lambda)^2}{\Gamma(1+i\lambda)^2}
 \gamma\!\left(\frac{1+i\lambda}{2}\right)^4\right]^{i/(2\lambda)}.
\]
With the continuous gamma logarithms in \eqref{eq:cs-working-cap-cusp-phase}, the logarithm inside the brackets is \(-4iA(\lambda)\).
The expression is therefore exactly \eqref{eq:cs-working-cap-phase-radius}.
The branch in Lemma~\ref{lem:cs-working-cap-seam} identifies it with the canonical cap for every \(\lambda>0\).
Set \(\xi=\lambda/2\).
The duplication formula \citep[equation 5.5.5]{CSDLMF} gives
\[
g_\lambda=\frac{2^{2i\xi}}{\sqrt\pi}
 \frac{\Gamma(1+i\xi)}{\Gamma(1/2+i\xi)}.
\]
All arguments of \(\Gamma\) have positive real part.
Taking the continuous analytic logarithms, with agreement at \(\xi=0\), yields
\[
A(\lambda)=2\xi\log2+\phi(\xi).
\]
Substituting this equality and \(\lambda=2\xi\) into \eqref{eq:cs-working-cap-phase-radius} gives
\[
\log r(4\pi \xi)=\log4+\frac{\phi(\xi)-\pi/4}{\xi}.
\]
Exponentiating proves the formula, with no remaining phase choice.
\end{proof}

\noindent\phantomsection\label{cs:unreduced-gamma}%
\emph{Where a choice of argument changes the radius.}
In the notation of \eqref{eq:cs-working-cap-cusp-phase}, the
continuous argument of \(g_\lambda\) is
\(\lambda\log 2+\phi(\lambda/2)\). It is unbounded.
A change \(A\mapsto A+2\pi m\) in
\eqref{eq:cs-working-cap-phase-radius} multiplies \(r\) by
\(\exp(4\pi m/\lambda)\) \citep[p.~5]{IVCapRecover}.
For example, at \(\lambda=5\) this argument lies strictly between
\(\pi\) and \(3\pi\), so using the principal value for
\(g_\lambda\) would give \(e^{-4\pi/5}r\). In the general mapping
radius of \citet[Appendix~A, (A.8), p.~47]{IVFiratValdes}, the
multiplier is \(\exp(n\pi/\lambda)\) and the integer must be
adjusted at branch crossings to preserve continuity. Here the
change just computed has \(n=4m\).

\section{Strict monotonicity and both endpoints}\label{sec:cs-working-cap-monotonicity}

The range assertion requires a sign argument for the phase derivative, which we now give in full.
Write \(\psi=\Gamma'/\Gamma\).

\begin{lemma}[Positive phase derivative]\label{lem:cs-working-cap-positive-phase}
For \(\xi\ge0\),
\begin{equation}\label{eq:cs-working-cap-phase-integral}
\phi'(\xi)=\operatorname{Re}\!\left(\psi(1+i\xi)-\psi(1/2+i\xi)\right)
 =\int_0^\infty\frac{\cos(\xi t)}{e^{t/2}+1}\,dt.
\end{equation}
For every \(\xi>0\), one has
\begin{equation}\label{eq:cs-working-cap-positive-integral}
\phi'(\xi)=\frac1{\xi^2}\int_0^\infty
 \frac{e^{t/2}(e^{t/2}-1)}{4(e^{t/2}+1)^3}
 (1-\cos(\xi t))\,dt>0.
\end{equation}
Moreover \(\phi(0)=0\), \(\phi'(0)=2\log2\), and
\(\lim_{\xi\to\infty}\phi(\xi)=\pi/4\).
\end{lemma}

\begin{proof}
\label{lem:cs-working-cap-positive-phase:proof}

Differentiation of the analytic gamma logarithms gives the first expression in \eqref{eq:cs-working-cap-phase-integral}.
The integral representation of the digamma function in the right half-plane \citep[equation 5.9.16]{CSDLMF}, applied to the difference, gives
\[
\psi(1+i\xi)-\psi(1/2+i\xi)
=\int_0^\infty e^{-i\xi t}
 \frac{e^{-t/2}-e^{-t}}{1-e^{-t}}\,dt
=\int_0^\infty\frac{e^{-i\xi t}}{e^{t/2}+1}\,dt.
\]
This difference is integrable at zero and at infinity.
Taking its real part proves \eqref{eq:cs-working-cap-phase-integral}.

Put \(f(t)=(e^{t/2}+1)^{-1}\).
Its derivatives decay exponentially, and
\[
f''(t)=\frac{e^{t/2}(e^{t/2}-1)}{4(e^{t/2}+1)^3}>0
\quad(t>0).
\]
For \(\xi>0\), integration by parts first gives
\[
\int_0^\infty f(t)\cos(\xi t)\,dt
=-\frac1\xi\int_0^\infty f'(t)\sin(\xi t)\,dt.
\]
A second integration, keeping its endpoint term, gives
\[
\int_0^\infty f''(t)\cos(\xi t)\,dt
=-f'(0)+\xi\int_0^\infty f'(t)\sin(\xi t)\,dt.
\]
Since \(\int_0^\infty f''(t)\,dt=-f'(0)\), subtracting the last equality from this identity proves \eqref{eq:cs-working-cap-positive-integral}.
The integrand is nonnegative and is positive on an interval of positive length for every \(\xi>0\), proving strict positivity.

At zero, both gamma values are positive, so \(\phi(0)=0\).
The same integral gives
\[
\phi'(0)=\int_0^\infty\frac{dt}{e^{t/2}+1}
=2\int_0^\infty\frac{du}{e^u+1}=2\log2.
\]
Finally the logarithmic Stirling expansion, with the same analytic logarithms, gives
\begin{equation}\label{eq:cs-working-cap-stirling}
\log\Gamma(1+i\xi)-\log\Gamma(1/2+i\xi)
=\tfrac12\log(i\xi)+O(\xi^{-1})
\quad(\xi\to\infty).
\end{equation}
The expansion is valid in a fixed sector containing the positive imaginary ray \citep[equations 5.11.1 and 5.11.13]{CSDLMF}.
Taking imaginary parts proves the asserted limit \(\pi/4\).
\end{proof}

\begin{remark}[A second positivity argument]\label{rem:cs-working-cap-sine}
\label{rem:cs-working-cap-sine:proof}

The sign in Lemma~\ref{lem:cs-working-cap-positive-phase} also follows from a sine transform, which makes its strictness transparent without differentiating twice.
Since \(f'(t)=-\tfrac18\operatorname{sech}^2(t/4)\), the first integration by parts gives
\[
\phi'(\xi)=\frac1{8\xi}\int_0^\infty g(t)\sin(\xi t)\,dt,
\qquad g(t)=\operatorname{sech}^2(t/4).
\]
Pair a positive and the following negative half-period.
Their sum is
\[
\int_{2j\pi/\xi}^{(2j+1)\pi/\xi}
 \bigl(g(t)-g(t+\pi/\xi)\bigr)\sin(\xi t)\,dt>0.
\]
The kernel \(g\) is strictly decreasing for positive arguments, and the integrals form an absolutely convergent series because \(g\) decays exponentially.
This proves the same strict sign and gives an alternative to \eqref{eq:cs-working-cap-positive-integral}.
\end{remark}

\begin{proposition}[The radius is a global increasing coordinate]\label{prop:cs-working-cap-range}
The function defined by \eqref{eq:cs-working-cap-main-radius} is real analytic, has positive derivative everywhere, and is a diffeomorphism from \((0,\infty)\) to \((0,4)\).
Its endpoint expansions are exactly \eqref{eq:cs-working-cap-main-endpoints}.
\end{proposition}

\begin{proof}
\label{prop:cs-working-cap-range:proof}

Lemma~\ref{lem:cs-working-cap-positive-phase} gives
\(0<\phi(\xi)<\pi/4\) for every \(\xi>0\).
Consequently \eqref{eq:cs-working-cap-main-radius} is positive and less than four.
Differentiating its logarithm gives
\begin{equation}\label{eq:cs-working-cap-radius-derivative}
\frac{d}{d\xi}\log r(4\pi \xi)
=\frac{\xi\phi'(\xi)+\pi/4-\phi(\xi)}{\xi^2}>0.
\end{equation}
Both terms in the numerator are positive.
The gamma logarithms are analytic in a neighborhood of every argument under consideration; hence \(r\) is real analytic on \((0,\infty)\).

Complex conjugation of those logarithms shows that \(\phi\) is odd and real analytic near zero.
Using its derivative from Lemma~\ref{lem:cs-working-cap-positive-phase},
\[
\phi(\xi)=2\xi\log2+O(\xi^3).
\]
Substitution in the logarithm of \eqref{eq:cs-working-cap-main-radius} gives
\[
\log r(4\pi \xi)=\log16-\frac{\pi}{4\xi}+O(\xi^2).
\]
Since \(\xi=\ell/(4\pi)\), this is the small-length expansion in \eqref{eq:cs-working-cap-main-endpoints}, and in particular \(r(\ell)\to0\).
At the other endpoint, \(\phi(\xi)\to\pi/4\), so the exponent in \eqref{eq:cs-working-cap-main-radius} tends to zero and \(r(\ell)\to4\).
Continuity and strict monotonicity now give bijectivity onto \((0,4)\).
Equation~\eqref{eq:cs-working-cap-radius-derivative} makes the derivative nonzero, so the real-analytic inverse function theorem gives a real-analytic inverse everywhere.
\end{proof}

\section{The tensor image, differential and fundamental group}\label{sec:cs-working-cap-image}

We combine the one-pant calculation with the gluing parameter to complete Theorem~\ref{thm:cs-working-cap-exact}.

\begin{proof}[Proof of Theorem~\ref{thm:cs-working-cap-exact}]
\label{thm:cs-working-cap-exact:proof}

Proposition~\ref{prop:cs-working-cap-gamma} proves the radius formula, and Proposition~\ref{prop:cs-working-cap-range} proves its derivative, range and endpoints.
It remains to compute the tensor and its global consequences.

Both sides of the cut have the same radius because each is the unique labeled pair of pants of lengths \((\ell,0,0)\).
Rotate the two disk parameters so that
\(\left.dz_\pm/dw_\pm\right|_0=r(\ell)>0\) in the normalized sphere coordinates.
The identification of the two oriented boundary circles reverses boundary orientation and has relative unit phase \(e^{i\theta}\).
Equivalently, on the circles its coordinate relation is \(w_+w_-=e^{i\theta}\).
The induced tangent tensor is therefore the product of the two derivative vectors with this phase.
In the basis of \eqref{eq:cs-working-cap-tensor-definition} its coefficient is
\[
q=r(\ell)^2e^{i\theta},
\]
which proves \eqref{eq:cs-working-cap-main-map}.

Fenchel--Nielsen gluing gives one positive length and one arclength twist modulo \(\ell\), equivalently one angle modulo \(2\pi\).
Since \(r^2\) is a real-analytic diffeomorphism from \((0,\infty)\) to \((0,16)\), the inverse map on the punctured disk is
\begin{equation}\label{eq:cs-working-cap-inverse}
\ell=r^{-1}(\sqrt{|q|}),\qquad
\theta=\arg q\in\R/2\pi\Z.
\end{equation}
The angle is a circle-valued coordinate; no global real branch of \(\arg\) is being selected.
Formula~\eqref{eq:cs-working-cap-inverse} proves global bijectivity and the real-analytic inverse.

For the differential, write \(R(\ell)=r(\ell)^2\).
The Cartesian Jacobian of \((R\cos\theta,R\sin\theta)\) is
\[
\det\begin{pmatrix}
R'\cos\theta&-R\sin\theta\\
R'\sin\theta&R\cos\theta
\end{pmatrix}
=RR'=2r^3r'>0.
\]
In logarithmic polar coordinates the same differential is diagonal, with entries \(2r'/r\) and one.

The domain cylinder deformation retracts onto a circle of fixed length, and the loop \(\theta:0\to2\pi\) maps to the circle \(q=R(\ell)e^{i\theta}\) with winding number one.
The punctured disk and \(\C^\times\) both deformation retract onto \(|q|=1\), and the inclusion respects these retractions.
Thus the composite induces the stated isomorphism on fundamental groups, with the asserted generator convention.
\end{proof}

The two sizes \(r\) and \(r^2\) have different geometric roles.
The first is a single cap derivative, bounded by four in the sphere coordinate; the second is the norm of the node tensor, bounded by sixteen.
This distinction also explains the small-length scale:
\[
|q|=256\exp\!\left(-\frac{2\pi^2}{\ell}+O(\ell^2)\right)
\quad(\ell\downarrow0).
\]
The factor \(256\) is the square of the constant \(16\) in
\eqref{eq:cs-working-cap-main-endpoints}. The same \(16\) occurs for
a single cap in \citet[arXiv v2, (5.10), (5.13)--(5.14),
pp.~24--25]{CSFiratTadpole}. There the torus degenerates first.
In the comparison coordinate \(u=e^{2\pi iz}\) the derivative at
\(z=0\) has modulus \(2\pi\), so the quantity to compare with
\(r(\ell)\) is \(2\pi\) times the radius in the torus frame.
The parameter tending to zero in that degeneration is distinct
from our node tensor \(q\) \citep[comparison of frames]{IVExactStudy}.

\paragraph{Recovering a length.}\phantomsection\label{cs:radius-numbers}%
Figure~\ref{fig:cs-cap-radius} reads from left to right for sewing.
Read it backwards to recover a length. The following values from
\citet[numerical inverse]{IVExactStudy} are rounded evaluations of
\eqref{eq:cs-working-cap-main-radius}.
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
\(\lambda=\ell/(2\pi)\) & \(\xi\) & \(r(\ell)\) & \(|q|=r(\ell)^2\)\\
\midrule
\(1/4\)&\(1/8\)&\(0.02881936\)&\(0.00083056\)\\
\(1/2\)&\(1/4\)&\(0.60733821\)&\(0.36885970\)\\
\(1\)&\(1/2\)&\(2.29065967\)&\(5.24712172\)\\
\(2\)&\(1\)&\(3.50525616\)&\(12.28682074\)\\
\(4\)&\(2\)&\(3.87554744\)&\(15.01986799\)\\
\bottomrule
\end{tabular}
\end{center}
At \(\ell=2\pi\) we have \(\phi(1/2)\simeq0.5066709032\), so a
quarter turn from the positive ray gives \(q\simeq5.24712172i\).
For \(q=i\) the angle is the same, but now \(r=1\). The length lies
between \(\pi\) and \(2\pi\), at approximately \(3.8054618127\).
For any admissible \(q\), start at the limiting value zero and double
a positive trial length until \(r\) exceeds \(\sqrt{|q|}\). The
endpoint limit guarantees that this happens. Strict increase then
permits bisection. A certified numerical enclosure would also need
bounds on the evaluation errors in these comparisons.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,line cap=round,line join=round]
\definecolor{cscap}{RGB}{0,86,110}
\definecolor{csorbit}{RGB}{148,64,28}
\node[font=\small] at (3.15,5.63) {One cap};
\node[font=\small] at (10.45,5.63) {Paired caps};
\draw[->] (0,0)--(6.6,0) node[below] {\(\lambda\)};
\draw[->] (0,0)--(0,5.09) node[left] {\(r\)};
\draw[densely dashed] (0,4.6)--(6.27,4.6);
\foreach \k in {1,2,3,4}{\draw (0,1.15*\k)--(-0.09,1.15*\k) node[left]{\(\k\)};}
\foreach \k in {1,2,3,4,5}{\draw (1.24*\k,0)--(1.24*\k,-.09) node[below]{\(\k\)};}
\draw[cscap,line width=0.9pt] plot coordinates {
 (0.03100,0.000000)
 (0.06200,0.000000)
 (0.09300,0.000000)
 (0.12400,0.000003)
 (0.15500,0.000064)
 (0.18600,0.000514)
 (0.21700,0.002284)
 (0.24800,0.006977)
 (0.27900,0.016599)
 (0.31000,0.033142)
 (0.34100,0.058252)
 (0.37200,0.093036)
 (0.40300,0.138025)
 (0.43400,0.193224)
 (0.46500,0.258210)
 (0.49600,0.332245)
 (0.52700,0.414376)
 (0.55800,0.503533)
 (0.58900,0.598593)
 (0.62000,0.698439)
 (0.65100,0.801995)
 (0.68200,0.908254)
 (0.71300,1.016292)
 (0.74400,1.125280)
 (0.77500,1.234480)
 (0.80600,1.343250)
 (0.83700,1.451036)
 (0.86800,1.557371)
 (0.89900,1.661862)
 (0.93000,1.764187)
 (0.96100,1.864089)
 (0.99200,1.961364)
 (1.02300,2.055859)
 (1.05400,2.147465)
 (1.08500,2.236106)
 (1.11600,2.321742)
 (1.14700,2.404358)
 (1.17800,2.483963)
 (1.20900,2.560582)
 (1.24000,2.634259)
 (1.27100,2.705048)
 (1.30200,2.773016)
 (1.33300,2.838236)
 (1.36400,2.900787)
 (1.39500,2.960752)
 (1.42600,3.018219)
 (1.45700,3.073277)
 (1.48800,3.126014)
 (1.51900,3.176520)
 (1.55000,3.224886)
 (1.58100,3.271197)
 (1.61200,3.315541)
 (1.64300,3.358002)
 (1.67400,3.398663)
 (1.70500,3.437602)
 (1.73600,3.474897)
 (1.76700,3.510622)
 (1.79800,3.544850)
 (1.82900,3.577648)
 (1.86000,3.609084)
 (1.89100,3.639220)
 (1.92200,3.668117)
 (1.95300,3.695833)
 (1.98400,3.722424)
 (2.01500,3.747941)
 (2.04600,3.772436)
 (2.07700,3.795957)
 (2.10800,3.818548)
 (2.13900,3.840254)
 (2.17000,3.861116)
 (2.20100,3.881172)
 (2.23200,3.900461)
 (2.26300,3.919018)
 (2.29400,3.936876)
 (2.32500,3.954068)
 (2.35600,3.970624)
 (2.38700,3.986573)
 (2.41800,4.001942)
 (2.44900,4.016758)
 (2.48000,4.031045)
 (2.51100,4.044826)
 (2.54200,4.058124)
 (2.57300,4.070961)
 (2.60400,4.083355)
 (2.63500,4.095328)
 (2.66600,4.106896)
 (2.69700,4.118077)
 (2.72800,4.128887)
 (2.75900,4.139342)
 (2.79000,4.149458)
 (2.82100,4.159247)
 (2.85200,4.168724)
 (2.88300,4.177901)
 (2.91400,4.186791)
 (2.94500,4.195404)
 (2.97600,4.203753)
 (3.00700,4.211848)
 (3.03800,4.219698)
 (3.06900,4.227313)
 (3.10000,4.234703)
 (3.13100,4.241876)
 (3.16200,4.248840)
 (3.19300,4.255604)
 (3.22400,4.262174)
 (3.25500,4.268558)
 (3.28600,4.274764)
 (3.31700,4.280796)
 (3.34800,4.286663)
 (3.37900,4.292369)
 (3.41000,4.297920)
 (3.44100,4.303323)
 (3.47200,4.308582)
 (3.50300,4.313702)
 (3.53400,4.318689)
 (3.56500,4.323546)
 (3.59600,4.328278)
 (3.62700,4.332889)
 (3.65800,4.337384)
 (3.68900,4.341766)
 (3.72000,4.346040)
 (3.75100,4.350208)
 (3.78200,4.354274)
 (3.81300,4.358241)
 (3.84400,4.362113)
 (3.87500,4.365892)
 (3.90600,4.369582)
 (3.93700,4.373185)
 (3.96800,4.376704)
 (3.99900,4.380142)
 (4.03000,4.383501)
 (4.06100,4.386783)
 (4.09200,4.389991)
 (4.12300,4.393127)
 (4.15400,4.396193)
 (4.18500,4.399192)
 (4.21600,4.402124)
 (4.24700,4.404993)
 (4.27800,4.407800)
 (4.30900,4.410546)
 (4.34000,4.413234)
 (4.37100,4.415865)
 (4.40200,4.418441)
 (4.43300,4.420963)
 (4.46400,4.423433)
 (4.49500,4.425852)
 (4.52600,4.428221)
 (4.55700,4.430543)
 (4.58800,4.432817)
 (4.61900,4.435046)
 (4.65000,4.437231)
 (4.68100,4.439373)
 (4.71200,4.441472)
 (4.74300,4.443531)
 (4.77400,4.445549)
 (4.80500,4.447529)
 (4.83600,4.449471)
 (4.86700,4.451376)
 (4.89800,4.453246)
 (4.92900,4.455080)
 (4.96000,4.456880)
 (4.99100,4.458646)
 (5.02200,4.460380)
 (5.05300,4.462082)
 (5.08400,4.463754)
 (5.11500,4.465395)
 (5.14600,4.467007)
 (5.17700,4.468589)
 (5.20800,4.470144)
 (5.23900,4.471672)
 (5.27000,4.473172)
 (5.30100,4.474646)
 (5.33200,4.476095)
 (5.36300,4.477519)
 (5.39400,4.478918)
 (5.42500,4.480294)
 (5.45600,4.481646)
 (5.48700,4.482976)
 (5.51800,4.484283)
 (5.54900,4.485568)
 (5.58000,4.486832)
 (5.61100,4.488076)
 (5.64200,4.489299)
 (5.67300,4.490502)
 (5.70400,4.491685)
 (5.73500,4.492849)
 (5.76600,4.493995)
 (5.79700,4.495123)
 (5.82800,4.496232)
 (5.85900,4.497324)
 (5.89000,4.498399)
 (5.92100,4.499457)
 (5.95200,4.500499)
 (5.98300,4.501524)
 (6.01400,4.502534)
 (6.04500,4.503528)
 (6.07600,4.504508)
 (6.10700,4.505472)
 (6.13800,4.506422)
 (6.16900,4.507357)
 (6.20000,4.508279)
};
\draw[fill=white,cscap] (0,0) circle[radius=1.35pt];
\begin{scope}[shift={(10.45,2.29)}]
\draw[->,black!55] (-2.47,0)--(2.58,0) node[below,black]{\(\Re q\)};
\draw[->,black!55] (0,-2.36)--(0,2.64) node[right,black]{\(\Im q\)};
\draw[densely dashed] (0,0) circle[radius=2.24cm];
\node[anchor=south west] at (1.58,1.58) {\(16\)};
\draw[csorbit,line width=0.55pt] (0,0) circle[radius=0.0516404cm];
\draw[csorbit,line width=0.55pt] (0,0) circle[radius=0.7345970cm];
\draw[csorbit,line width=0.55pt] (0,0) circle[radius=1.7201549cm];
\draw[csorbit,line width=0.55pt] (0,0) circle[radius=2.1027815cm];
\draw[fill=white,line width=.3pt] (0,0) circle[radius=.55pt];
\end{scope}
\fill[csorbit] (0.62000,0.698439) circle[radius=1.5pt];
\fill[csorbit] (1.24000,2.634259) circle[radius=1.5pt];
\fill[csorbit] (2.48000,4.031045) circle[radius=1.5pt];
\fill[csorbit] (4.96000,4.456880) circle[radius=1.5pt];
\end{tikzpicture}
\caption[One cap radius and the circles of paired tensors]{%
Each marked height on the left gives a circle on the right
whose radius is the square of that height. From inside out,
\(\lambda=1/2,1,2,4\). The dashed limits and the origin are
excluded. The curve joins 200 evaluations of
\eqref{eq:cs-working-cap-main-radius}. For the range see
Theorem~\ref{thm:cs-working-cap-exact}. The two views follow
\citet[Chapter~7, four punctures]{IVRibbonSewing}.}
\label{fig:cs-cap-radius}
\end{figure}

\paragraph{When the two rims are unordered.}\phantomsection
\label{cs:twist-orientation}%
In \eqref{eq:cs-working-cap-twist-period} we have aligned
the two angular origins. At a fixed length \(L\) an actual
sewing remembers a point of a circle of circumference \(L\).
The marked real twist also records how many times we went
round that circle. A third convention, used for the limiting
seams in \S\ref{ivs:collars}, forgets even a half-turn.
Exchanging the two rims has a different effect.

For example, consider the sewing in the hyperbolic string
vertices of Costello and Zwiebach
\citep[\S4.1, Theorem~1]{IVCostelloZw}.
All geodesic boundaries have the same length
\(0<L\leq 2\operatorname{arcsinh}1\), and all essential
interior simple closed geodesics have length at least \(L\).
In this comparison take stable surfaces and allow disconnected
cut surfaces, each component of negative Euler characteristic.
An interior simple closed geodesic crossing the new seam has length \(l\) with
\(\sinh(l/2)\sinh(L/2)>1\) by the collar inequality,
so \(l>L\). The disjoint geodesics can be tested after
cutting. Conversely cutting at an interior geodesic of length
\(L\) gives two new rims of length \(L\) and the same lower
bound on the interior geodesics of the cut surface.

Here the boundary remembers a choice of one such geodesic.
Indeed all geodesics attaining the bound are disjoint, and
so their lengths are among the coordinates for a common pants
decomposition. Locally only these inequalities matter. On a
small enough neighborhood lengths are bounded below by
two thirds of their initial values. Of the finitely many
classes initially of length at most \(2L\), each with strict
inequality stays strict on shrinking once more. Thus at a
corner each equality supplies its own local face, before
the stabilizer acts
\citep[Lemma~4.1, Theorem~4.3 and Lemma~5.2]{IVYuChains}.

Orient both rims by the cut surface. For an orientation-reversing
isometry \(\varphi\) between them and an arclength rotation
\(R_s\) on the appropriate rim, one has
\[
             (R_s\varphi)^{-1}
                  =\varphi^{-1}R_{-s}=R_s\varphi^{-1}.
\]
Thus keeping the unordered pair and identifying \(\varphi\)
with its inverse preserves the direction of rotation. The
identifications still form a torsor for \(\mathbb R/L\mathbb Z\).
The twist about the cut generates the kernel of the cutting
map on its mapping class stabilizer. On choosing seam feet
one has \(s=\tau+\mathrm{const}\pmod L\) in the convention of
\citet[\S\S5.1--5.2 and Lemma~5.1]{IVYuChains}.

The sign in the boundary formula has another source. With
\(\Omega'\) the even-dimensional orientation form of the
other coordinates, contraction of
\(d\ell\wedge d\tau\wedge\Omega'\) by the outward normal
\(-\partial_\ell\) to \(\ell\geq L\) gives
\(-\Omega'\wedge d\tau\). The sewing orientation is the
base followed by the circle, \(\Omega'\wedge ds\).
They are opposite. For the one-holed torus the isometry of
the cut pants exchanging the two new cuffs also exchanges
the chosen feet of the seams to the third cuff. It acts
trivially on the sewing circle, as the inverse formula
shows. Its stabilizer contributes weight \(1/2\) on both
sides \citep[Theorem~5.3 and Example~5.5, pp.~17--18]{IVYuChains}.
No such division is made for the fixed labeled rims of
\eqref{eq:cs-working-cap-main-map}.

\section{Why the natural capping coordinate is not holomorphic}\label{sec:cs-working-cap-nonholomorphic}

After forgetting the disks, Grothendieck asks for a complex-algebraic
map and singles out the four-point test
\citep[scans~77--78 and 80--82]{GrothCote67}
\citep[S34]{IVNotesShadows}. Here we test the geodesic choice.
The argument for the canonical radius in
\citet[Theorem~B, \S7]{IVExactCapping} extends to any continuous
strictly monotone radius
\citep[Theorem~F, pp.~9 and 42--43]{IVCollarPaper}
\citep[Theorem~C, pp.~6 and 20--21]{IVCapRecover}.
The angle determines the obstruction. A rotation in the target prescribes a shear of the
marked twist. The shear preserves area. If it were also holomorphic,
it would preserve the entire metric.

We give the two geometric inputs first. Readers familiar with
length--twist duality and the isometry theorem may go directly to
the \hyperref[thm:cs-working-cap-nonholomorphic:proof]{rotation argument}.
The explanation follows \citet[Chapter~7, four punctures]{IVRibbonSewing}
and \citet[duality and metric boundary]{IVTwistStudy}.

\begin{proposition}[Known Weil--Petersson inputs]\label{prop:cs-working-cap-wp-inputs}
\label{prop:cs-working-cap-wp-inputs:proof}

Let \(t_\alpha=\partial/\partial\tau\) be the arclength twist vector field on the Teichm\"uller space of a complete finite-area hyperbolic surface, and let \(\omega_\WP\) be its Weil--Petersson K\"ahler form.
In Wolpert's normalization,
\begin{equation}\label{eq:cs-working-cap-wolpert}
\iota_{t_\alpha}\omega_\WP=-d\ell_\alpha.
\end{equation}
For \(S_{0,4}\), the natural map from the extended mapping class group onto the Weil--Petersson isometry group of \(\T(S_{0,4})\) is surjective and has kernel \((\Z/2\Z)^2\).
In particular, that isometry group is countable.
\end{proposition}

These are, respectively, \citet[Lemma 4.1, p.~229; finite-area setting in \S1, pp.~208--209]{CSWolpert} and \citet[Main Theorem; arXiv version p.~2]{CSBrockMargalit}.
The second statement allows puncture permutations. Even this larger
group supplies only countably many isometries of the marked space.

\paragraph{The sign and the factor of two.}\phantomsection\label{cs:twist-pairing}%
On \(X=\mathbb H/\Gamma\), \(z=x+iy\), pair a Beltrami differential
\(\mu\) with a quadratic differential \(\varphi\,dz^2\) by
\(\Re\int_X\mu\varphi\,dx\,dy\). For harmonic representatives
\[
 g_\WP(\mu,\nu)=2\Re\int_X\mu\overline\nu\,y^{-2}\,dx\,dy,
 \qquad \omega_\WP(u,v)=g_\WP(Ju,v).
\]
Thus the real metric dual of \(\nu\) is \(2y^{-2}\overline\nu\,dz^2\).
The inverse operation uses a \emph{positive} power of \(y\).
In \citet[p.~210, text before (1.2)]{CSWolpert}, read the harmonic
representative associated with \(\varphi\) as
\(y^2\overline\varphi\), in agreement with the projection in (1.2)
and Definition~2.1 on p.~215. Indeed \(w=az\), \(a>0\), divides
the coefficient of \(dz^2\) by \(a^2\) and leaves a Beltrami
coefficient unchanged. The power \(y^{-2}\) in that sentence would
multiply the latter by \(a^{-4}\). In general, for a real
M\"obius change with derivative \(j^{-2}\) and
\(\Im w=y/|j|^2\), the positive power gives
\(\overline j^2/j^2\), exactly the required factor
\citep[harmonic representative]{IVTwistStudy}.

Normalize the deck transformation of \(\alpha\) to \(z\mapsto e^\ell z\).
Let \(\Theta_\alpha\,dz^2\) be the relative Petersson series obtained
by summing the pullbacks of \((dz/z)^2\) over
\(\langle\alpha\rangle\backslash\Gamma\). In the length variation
one differentiates the logarithm of the cross-ratio
\((e^\ell t,t,0,\infty)\), for a real \(t\ne0\), with all four
points moving under the deformation. Summation over the group
gives Gardiner's formula in
\citet[Lemmas~1.1 and 1.3, Example~1 and (1.5), pp.~211--213]{CSWolpert}.
Together with the arclength twist of Definition~2.1 it gives
\[
 d\ell=\frac2\pi\Theta_\alpha\,dz^2,\qquad
 t_\alpha=\frac i\pi y^2\overline{\Theta_\alpha}.
\]
Indeed in the prototype (2.1) the log displacement between the
two sides is \(2\epsilon\int_0^\pi\phi=\epsilon\), fixing the
unit of twist. Multiplying \(t_\alpha\) by \(i\) gives \(Jt_\alpha\),
whose dual is \(-2\Theta_\alpha\,dz^2/\pi\). This is
\eqref{eq:cs-working-cap-wolpert}
\citep[Lemmas~2.3 and 4.1, pp.~216 and 229]{CSWolpert}.
A constant rescaling of the metric rescales the form and the
Hamiltonian together.

\paragraph{How the metric sees the Farey graph.}\phantomsection\label{cs:farey-countable}%
Here is the countability argument in the case at hand
\citep[arXiv v1, \S\S2--4]{CSBrockMargalit}.
An isometry and its inverse extend uniquely to the metric completion.
The new points for \(S_{0,4}\) correspond to pinching one curve.
They are indexed by slopes in \(\mathbb Q\cup\{\infty\}\).
No two distinct curve classes here have disjoint representatives.
What the metric recovers is elementary replacement, that is, intersection
number two. For reduced slopes \(p/q,r/s\) this means
\(|ps-qr|=1\).

We use three facts about the augmented space from
\citet[Theorems~13--14 and Corollary~19, pp.~31--32 and 36]{IVWolpertCompletion}.
It is \(\mathrm{CAT}(0)\), the open segment between distinct noded points
here lies in the smooth stratum, and the closed convex hull of all
the noded points is the whole completion. For the last fact the input
is the density of directions to maximally noded points
\citep{IVBrockSphere}, in the form of
\citet[Theorem~17 and Corollary~18, pp.~35--36]{IVWolpertCompletion}.
Indeed at an interior point \(P\) choose a segment to a noded point
\(A\), then one to \(B\) making angle at least \(\pi-\delta\) with
the first. For \(0<\delta<\pi/2\), on \(AB\) take \(D\) with
\(AD=AP\). In the Euclidean comparison triangle the angle at \(P\)
is at least \(\pi-\delta\), so \(AB>AP\) and the angle at \(A\)
is at most \(\delta\). Comparison gives
\(PD\le 2\,AP\sin(\delta/2)\). With \(A\) fixed we can take
\(\delta\) arbitrarily small.

In the half-plane picture reflection in the imaginary axis is an
isometry, so the axis is geodesic. Its modular translates form the
Farey tessellation, all edges of one finite length \(L\). These
triangles have three distinct sides meeting only at their ends.
For \(D\) on the opposite side \(BC\) of such a triangle,
\(AD>L/2\). Indeed one of \(BD,CD\) is at most \(L/2\), and equality
in the bound for \(AD\) would force both to equal \(L/2\). Uniqueness
of segments would then put \(AD\) in both \(AB\) and \(AC\).
For each vertex, the interior of the union of its incident closed
triangles contains a horoball based there. At \(\infty\), for example,
the boundary consists of semicircles over consecutive integers.
The geodesic between nonadjacent vertices must leave the first such
region and enter the last, since their interiors are disjoint.
Its open segment lies in the half-plane, so the first exit and last
entrance are on sides opposite the respective vertices. Each end
piece has length greater than \(L/2\). Thus distance \(L\) detects
precisely the edges \citep[Lemmas~3.1--3.2]{CSBrockMargalit}.

The image of one ordered triangle determines an automorphism of
the graph. If primitive vectors \(u,v\) form a unimodular basis,
the common neighbours are represented by \(u+v,u-v\). Fixing the
triangle therefore fixes the next one across any edge and hence
the entire connected tessellation. There are only countably many
possible images for \((0,\infty,1)\). An isometry fixing the
vertices fixes their segments pointwise and, by iteration and
closure, fixes the entire convex hull. This proves the required
countability. The classification also identifies the kernel, a
point to which we return \hyperref[cs:farey-kernel]{below}.

\begin{proof}[Proof of Theorem~\ref{thm:cs-working-cap-nonholomorphic}]
\label{thm:cs-working-cap-nonholomorphic:proof}

Let $h:(0,\infty)\to(0,\infty)$ be continuous and strictly monotone,
and suppose $Q_h(\ell,\theta)=h(\ell)e^{i\theta}$ were holomorphic.
Its image is an open annulus, allowing an inner radius zero or an
infinite outer radius. Its modulus determines \(\ell\), even for
decreasing \(h\), and its argument then gives \(\theta\).
An injective holomorphic map has local degree one everywhere, since
a higher degree would give several preimages of nearby regular values.
Thus it is a biholomorphism onto the annulus. We have used no derivative
of \(h\). The canonical tensor map is the case \(h=r^2\).

For \(s\in\R\), let \(R_s(q)=e^{is}q\).
Conjugating these rotations by \(Q_h\) gives biholomorphisms \(Q_h^{-1}R_sQ_h\) of \(\mathcal C\).
Their continuous lifts to \(\T(S)\), chosen to start at the identity for \(s=0\), have the explicit formula
\begin{equation}\label{eq:cs-working-cap-lifted-flow}
H_s(\ell,\tau)=\left(\ell,\tau+\frac{s\ell}{2\pi}\right).
\end{equation}
Indeed, the radial formula fixes \(\ell\) and adds \(s\) to the normalized angle.
Formula~\eqref{eq:cs-working-cap-twist-period} then gives \eqref{eq:cs-working-cap-lifted-flow}; continuity from \(s=0\) fixes the deck ambiguity.
If the zero-angle section is changed by a function of \(\ell\), the same formula still holds because \(\ell\) is fixed throughout this flow.
Each \(H_s\) is a global diffeomorphism, with inverse \(H_{-s}\), and commutes with the deck transformation.
Since the quotient projection is a holomorphic covering, a lift of the hypothesized biholomorphism is holomorphic in covering charts.
Thus every \(H_s\) is holomorphic.

The vector field generating \eqref{eq:cs-working-cap-lifted-flow} is
\[
V=\frac{\ell}{2\pi}\,t_\alpha.
\]
By \eqref{eq:cs-working-cap-wolpert},
\begin{equation}\label{eq:cs-working-cap-flow-hamiltonian}
\iota_V\omega_\WP
=-\frac{\ell}{2\pi}\,d\ell
=-d\!\left(\frac{\ell^2}{4\pi}\right).
\end{equation}
Because \(d\omega_\WP=0\), Cartan's identity gives
\[
\mathcal L_V\omega_\WP
=d(\iota_V\omega_\WP)+\iota_V(d\omega_\WP)=0.
\]
The explicit formula defines the flow for every real \(s\), regardless
of geodesic incompleteness. Since
\(\frac d{ds}H_s^*\omega_\WP=H_s^*\mathcal L_V\omega_\WP\),
the flow preserves \(\omega_\WP\).
Equivalently, in this real two-dimensional space Wolpert's formula gives \(\omega_\WP=d\ell\wedge d\tau\) in the chosen normalization, and
\[
H_s^*(d\ell\wedge d\tau)
=d\ell\wedge\left(d\tau+\frac{s}{2\pi}d\ell\right)
=d\ell\wedge d\tau.
\]

A holomorphic diffeomorphism preserves the complex structure.
If it also preserves the K\"ahler form, it preserves the metric
\(g_\WP(u,v)=\omega_\WP(u,Jv)\).
Consequently every \(H_s\) would be a Weil--Petersson isometry of \(\T(S_{0,4})\).
Proposition~\ref{prop:cs-working-cap-wp-inputs} makes this isometry group countable.
But the maps \(H_s\) are pairwise distinct for distinct real \(s\): at any point with \(\ell>0\), their real upstairs twist coordinates differ by \((s-s')\ell/(2\pi)\).
They therefore form an uncountable set of distinct isometries, a contradiction.
This proves nonholomorphicity.
\end{proof}

\paragraph{One turn downstairs.}\phantomsection\label{cs:twist-examples}%
At \((\ell,\tau)=(2\pi,0)\), formula~\eqref{eq:cs-working-cap-lifted-flow}
sends \(\tau\) to \(s\). At \(s=\pi/2\) one recovers the imaginary
coefficient in the \hyperref[cs:radius-numbers]{numerical example}.
At \(s=\pi\) the coefficient changes sign. At \(2\pi\) and \(4\pi\)
the coefficient has returned to its original value, while the
marking has changed by one and two Dehn twists, respectively.
The same discrepancy occurs for \(\ell\), \(1+\ell\) and
\(e^{-\ell}\) as radial factors. Their images are respectively
\(\C^\times\), \(|q|>1\) and \(0<|q|<1\). Whenever \(h\) is
differentiable the real Jacobian in \((\ell,\theta)\) is \(hh'\).
Positivity alone cannot imply complex linearity. Even on the plane
\(z\mapsto z+\epsilon\bar z\), with \(0<\epsilon<1\), has determinant
\(1-\epsilon^2>0\) and antiholomorphic derivative \(\epsilon\)
\citep[worked normalizations]{IVTwistStudy}.

\paragraph{The kernel and the unit of length.}\phantomsection\label{cs:farey-kernel}%
Two details of the comparison between \(S_{0,4}\) and \(S_{1,1}\)
are useful when transporting the preceding argument
\citep[arXiv v1, \S3, pp.~6 and 8]{CSBrockMargalit}
\citep[comparisons accompanying the metric argument]{IVTwistStudy}.
Both concern the conventions in that preprint. The isometry theorem
and its use above are unaffected.

For \(S_{0,4}\), take the quotient by the kernel of the action,
called the centre on p.~6. To see the distinction, represent the
sphere as the quotient of a torus by \(x\mapsto-x\), deleting the
four branch values. Translations by two-torsion descend and preserve
every slope. They induce the three double transpositions and the
identity, accounting for the whole kernel by the Main Theorem.
In coordinates \(0,1,\infty,a\) two of the involutions are
\(z\mapsto a/z\) and \(z\mapsto(z-a)/(z-1)\).
The kernel is normal. In the full group a relabelling \((13)\)
conjugates \((12)(34)\) to \((14)(23)\), so centrality would be
too strong.

The remark after Lemma~3.2 compares the two surfaces via the sphere
with a cusp and three points of order two. On the once-punctured
torus take the quotient by inversion. On the four-punctured sphere
use the four translations just described, descended from the torus.
In the latter case each nonidentity involution fixes two ordinary
points. Their pairs are disjoint and each pair forms one orbit,
while the punctures form a single orbit. Equivalently the two
quotients are identified by multiplication by two on the torus
before dividing by inversion. The covering degrees are \(2\) and
\(4\), as is also seen from the orbifold Euler characteristic
\(2-1-3/2=-1/2\).

Under these identifications the pullback of a harmonic Beltrami
differential is harmonic, by the local hyperbolic isometry in
orbifold charts. Its squared norm is the integral of twice its
squared modulus against hyperbolic area. That integral is multiplied
by the degree. Hence the factor \(2\) in the comparison applies to
the metric tensors. For lengths of corresponding paths, including
the Farey edges, the factor is \(\sqrt 2\). The correspondence
preserves the slopes since multiplication by two preserves directions.
The edge test above compares distances within a single surface type
and uses neither numerical ratio.

\paragraph{Beyond one cut.}\phantomsection\label{cs:farey-strata}%
For orientation, here is how the same test enters the general
proof of \citet[Theorem~2.1, Lemmas~4.1--4.2 and Main Theorem]{CSBrockMargalit}.
The number of simultaneous pinches runs up to \(m=3g-3+n\).
In the union of strata with at least \(k\) nodes, points with
exactly \(k\) nodes have compact neighbourhoods within their own
stratum. At a deeper point one can open a node while keeping the
other nodes. In every neighbourhood one can then take a fixed
small positive length and let its marked twist go to infinity.
This sequence has no convergent subsequence. Thus successive
restriction detects the levels intrinsically. Even if one starts
with a distance-preserving self-embedding of the interior, its
extension to the completion has closed image. A boundary point
cannot map into a compact interior neighbourhood, by pulling
that neighbourhood back within the closed image. It follows that
the interior map is proper. Its image is open by invariance of
domain and closed by properness, hence is the entire connected space.

At level \(m\) the points are pants decompositions. At level \(m-1\)
one component remains to be decomposed. It is a four-punctured
sphere or a once-punctured torus. Intrinsic distances agree with
ambient distances on each such stratum and extend to its closure
\citep[Theorem~2.2]{CSBrockMargalit}. The shortest pairs in the
boundary detect a replacement of minimal intersection two or one,
respectively. This recovers the pants graph, including in the
twice-punctured torus case where disjointness alone can lose the
distinction between separating and nonseparating curves.
Margalit's pants-graph theorem, as stated there in Theorem~2.1,
realizes the graph action by a mapping class. Convex hull then
determines the isometry. The kernel is of order two for
\(S_{1,1}, S_{1,2}, S_{2,0}\), the Klein four group for \(S_{0,4}\),
and trivial in the remaining positive-complexity cases. For
\(S_{0,3}\) the space is a point.

\section*{Toric sewing and isotopy}
\section{Canonical data and the global fibers}\label{sec:cs-working-toric-fibers}

On scans~78--80 of \cite{GrothCote67}, one tangent disk
grows as its polar disk shrinks. Grothendieck asks whether the
sewing is independent of that choice
\citep[S31--S33]{IVNotesShadows} \citep[scans~78--80]{IVK67Inverse}.
First keep the seams. Which reciprocal changes of radius can
be made \emph{simultaneously} by actual canonical caps?
In logarithmic radii they must stay inside the component domains.
The advantage of the signed differences in
\eqref{eq:cs-working-toric-difference} is that they can be
specified independently, without bounds
\citep[Study~033]{IVToricStudy}.

We use the following precise radius inputs. With
\[
 S(s)=\sum_v S_v(s|_v),\qquad K=\prod_v K_v,
\]
the map $F=\nabla S$ is an analytic diffeomorphism $(0,\infty)^{\mathcal H}\to K$ with positive definite Hessian. For every $s_0>0$ and $a\geq0$,
\begin{equation}\label{eq:cs-working-toric-recession-input}
 \lim_{t\to\infty}\frac{S(s_0+ta)-S(s_0)}t
                          =\sum_v H_v(a|_v).
\end{equation}
Every coordinate of $F$ is bounded above on the whole positive orthant. If $s_h\to0$, its own $F_h(s)\to-\infty$ uniformly in the other lengths. For the first assertion and the recession formula see
Theorem~\ref{thm:cs-working-radius-domain} and
Corollary~\ref{cor:cs-working-radius-recession}. For the uniform
bounds see Lemmas~\ref{lem:cs-working-radius-cover}
and~\ref{lem:cs-working-radius-collar}. The equal-branch map
\[
                 x\longmapsto PF(P^{\mathsf T}x)
\]
is a diffeomorphism onto $V_{\rm rad}$ by Theorem~\ref{thm:cs-working-radius-graph}. Canonical disks, their coordinates and radii vary jointly analytically with positive lengths and local marked normalization parameters (Lemma~\ref{lem:cs-working-radius-regularity} and Section~\ref{sec:cs-working-radius-graph}). These statements include directions with zero coordinates and loops in the graph.

\begin{lemma}[The common radial image]\label{lem:cs-working-toric-common-image}
One has $P(K)=V_{\rm rad}$. Every fiber $K\cap P^{-1}(y)$ is nonempty, relatively open and convex, of dimension $|E|$.
\end{lemma}
\sourcecredit{For the image under projection see \citep[Lemma~5.3, p.~16]{CSAIConformal2026}.}

\begin{proof}
\label{lem:cs-working-toric-common-image:proof}

For $z\in K$ and $0\ne a\geq0$, apply each component's strict support inequality to the nonzero blocks of $P^{\mathsf T}a$. At least one block is nonzero, and hence
\[
             a\cdot Pz<\sum_v H_v((P^{\mathsf T}a)|_v).
\]
Thus $P(K)\subseteq V_{\rm rad}$. Conversely the equal-branch inverse just stated supplies $x>0$ with $PF(P^{\mathsf T}x)=y$ for each $y\in V_{\rm rad}$. This proves equality. The matrix $P$ has rank $|E|+|L|$, because its row supports are disjoint. Intersecting its affine fiber with the open convex set $K$ gives the remaining assertions, with dimension $(2|E|+|L|)-(|E|+|L|)=|E|$.
\end{proof}

\begin{proposition}[The unique difference slice]\label{prop:cs-working-toric-difference-slice}
For every $y\in V_{\rm rad}$ and $d\in\R^E$ there is exactly one $s>0$ such that
\[
                        PF(s)=y,\qquad Ds=d.
\]
It depends real analytically on $(y,d)$ and on the marked normalization parameters.
\end{proposition}
\sourcecredit{For the slice at fixed differences see \citep[Proposition~5.4, p.~17]{CSAIConformal2026}.}

\begin{proof}
\label{prop:cs-working-toric-difference-slice:proof}

Here \(P^{\mathsf T}=B\), the map repeating a common
variable on the two flags. On one loop with an external leg, for
example, in the order \(+,-,l\) the matrices are
\[
 P=\begin{pmatrix}1&1&0\\0&0&1\end{pmatrix},
 \qquad D=\begin{pmatrix}1&-1&0\end{pmatrix}.
\]
In general \(PD^{\mathsf T}=0\), \(DD^{\mathsf T}=2I_E\) and
\(\ker D=\operatorname{im}P^{\mathsf T}\), since a vector in
that kernel has equal entries on every pair. Subtracting
\(\tfrac12D^{\mathsf T}d\) therefore gives the unique expression
for a positive vector with \(Ds=d\)
\[
 s=P^{\mathsf T}x+\tfrac12D^{\mathsf T}d,
 \qquad x_e>|d_e|/2,\quad x_l>0.
\]
Call this translated positive orthant $Q_d$. On it consider
\begin{equation}\label{eq:cs-working-toric-minimum}
 \Phi_{y,d}(x)=S(P^{\mathsf T}x+\tfrac12D^{\mathsf T}d)-y\cdot x.
\end{equation}
Its Hessian is $PD^2S P^{\mathsf T}$ and is positive definite, since $P^{\mathsf T}$ is injective. Formula~\eqref{eq:cs-working-toric-recession-input}, whose value is independent of the initial point, gives for every nonzero recession direction $a\geq0$
\begin{equation}\label{eq:cs-working-toric-positive-recession}
                  \Phi_{y,d}^{\infty}(a)=H_\Gamma(a)-y\cdot a>0.
\end{equation}
The fixed translation of the length slice changes only the initial point, not this limit.

Here is the compactness consequence without assuming uniform convergence in~\eqref{eq:cs-working-toric-recession-input}. Suppose an unbounded sequence $x_j$ lies in one sublevel set. Fix $x_0\in Q_d$ and pass to a subsequence with
\[
       (x_j-x_0)/\|x_j-x_0\|\longrightarrow a,\qquad a\geq0,\quad\|a\|=1.
\]
For a fixed $t>0$, interpolate on the segment from $x_0$ to $x_j$ with coefficient $t/\|x_j-x_0\|$. Convexity and continuity at the limiting interior point $x_0+ta$ give
\[
                    \Phi_{y,d}(x_0+ta)\leq\Phi_{y,d}(x_0).
\]
Its recession in direction $a$ would be nonpositive, contrary to~\eqref{eq:cs-working-toric-positive-recession}. Thus every sublevel set is bounded.

Extend $\Phi_{y,d}$ to the closed orthant by lower-semicontinuous convex closure. A supporting affine function at an interior point bounds it below and excludes a boundary value of minus infinity. A nonempty sublevel set has compact closure, so the infimum is attained. The minimum has finite value because some interior value is finite.

It cannot lie on the boundary. Indeed, from a boundary point $x_*$ move inward along $x_*+\epsilon\mathbf1$. At least one branch squared length tends to zero. Its logarithmic radius tends to minus infinity, while all other logarithmic radii are bounded above. Since $P^{\mathsf T}\mathbf1$ has all entries one,
\[
 \frac d{d\epsilon}\Phi_{y,d}(x_*+\epsilon\mathbf1)
   =\sum_{h\in\mathcal H} F_h(s(\epsilon))
                    -\sum_{j\in E\sqcup L}y_j\longrightarrow-\infty.
\]
Along this segment lower semicontinuity bounds the lower
limit from below by the value at \(x_*\). Convexity, using a
fixed interior point on the same segment, bounds the upper
limit from above by that value. Thus the limit equals the
boundary value. The function strictly decreases for all small
positive \(\epsilon\), contradicting minimality at \(x_*\). The minimizer is interior, and its critical equation is $PF(s)=y$. Strict convexity gives uniqueness.

Finally the derivative of the critical equation in $x$ is $PD^2S P^{\mathsf T}$, which is invertible. The analytic implicit function theorem gives local analytic inverses, jointly with normalization parameters. Uniqueness makes them one global inverse. Although $|d_e|$ conveniently describes the domain boundary, the equations at every positive solution are analytic in $d$; that absolute value causes no loss of analyticity.
\end{proof}

\noindent\phantomsection\label{cs:toric-linearization}%
\emph{A differential check.}
In the original variables the derivative is the square matrix
\(\binom{PJ}{D}\), where \(J=D^2S(s)\). A kernel vector lies
in \(\ker D\), hence is \(P^{\mathsf T}w\). The other equation
gives \(PJP^{\mathsf T}w=0\), so \(w=0\).
The minimization above explains why this local calculation
leads to a global inverse \citep[Study~033]{IVToricStudy}.

\begin{proof}[Proof of Theorem~\ref{thm:cs-working-toric-fibers}]
\label{thm:cs-working-toric-fibers:proof}

Proposition~\ref{prop:cs-working-toric-difference-slice} proves the bijection and analytic inverse for $s\mapsto(PF(s),Ds)$. Add the independent phase coordinates. Lemma~\ref{lem:cs-working-toric-common-image} proves the cap-logarithm fiber description. The condition $d=0$ is exactly equality of the paired lengths. At equal lengths the canonical circle coordinates are arclength coordinates with the same scale; their toric pairing is a hyperbolic boundary isometry. This is geodesic sewing. Conversely, if \emph{all} the seams
are geodesic in the sewn metric, its restriction to each cut
component is its unique complete hyperbolic metric with geodesic
boundary. Both copies of each seam have the same length.
The argument requires geodesicity at every cut bounding the
components being compared \citep[first study, A.1]{IVCollarStudies}.

An orientation change negates its difference coordinate, and a relabelling permutes those coordinates. Uniqueness of the critical point makes the inverse commute with both operations. More explicitly, change each local coordinate by a germ
with derivative \(a_h\ne0\) and put \(b_h=\log|a_h|\).
Then \(F\) changes to \(F+b\), \(y\) to \(y+Pb\), and the
potential \(S\) gains \(b\cdot s\) up to a constant.
In \eqref{eq:cs-working-toric-minimum} the terms linear in
\(x\) cancel, leaving \(\tfrac12 b\cdot D^{\mathsf T}d\)
up to a constant. This leaves the minimizer fixed.
The coefficient of \(q_e\) is multiplied by \(a_{h_+}a_{h_-}\)
and its phase by the unit part of this product. The tensor
itself is unchanged. Thus $(y,c,d)\mapsto(y,c,(1-u)d)$ is the stated equivariant strong deformation retraction. A finite stabilizer acts on $d$ through its signed edge permutation representation. The finite quotient is the associated vector orbibundle. For stabilizer \(A\) the coarse fiber is \(\R^E/A\).
For instance, on a three-marked sphere with a loop at \(0,1\)
and a cusp at infinity, allow the two branches to be interchanged.
The map \(z\mapsto1-z\) fixes the tensor since both derivatives
are \(-1\), but sends \(d\) to \(-d\). The coarse fiber is a
half-line \citep[Study~033, finite quotients]{IVToricStudy}.
\end{proof}

\begin{corollary}[Dimensions and prescribed external disks]\label{cor:cs-working-toric-dimensions-disks}
Suppose the graph has total genus $g$ and $n$ unpaired marked points, including its $|L|$ active external legs. On a local marked normalization chart the toric source has real dimension $6g-6+2n+|L|+|E|$, and its tensor-and-radius image has dimension $6g-6+2n+|L|$. For prescribed full external cap domains, the product of Theorem~\ref{thm:cs-working-toric-fibers} must be intersected with the equations requiring each reconstructed external cap to equal that domain. The numerical test alone need not enforce a prescribed shape.
For equal paired lengths the numerical data do determine the
canonical domains. See the \hyperref[cs:reconstruct-full-caps]{reconstruction}
after Proposition~\ref{prop:cs-working-toric-full-cap-equivalence}.
\end{corollary}
\begin{proof}
\label{cor:cs-working-toric-dimensions-disks:proof}

The normalization chart has real dimension
\[
 \sum_v(6g_v-6+2n_v)=6g-6+2n-2|E|.
\]
The source adds $2|E|+|L|$ positive lengths and $|E|$ phases. The target adds $|E|+|L|$ logarithmic moduli and $|E|$ phases. This gives the two dimensions and their difference $|E|$. The reconstructed $s(y,d)$ determines the entire external cap system, so its equality to prescribed domains is necessary and sufficient in addition to the numerical conditions. A conformal radius does not specify an embedded disk's higher coefficients.

\paragraph{The exact full-domain condition.}

Fix the local marked normalization chart $U$, a point $u\in U$,
and $e=|E|$. Write $V_u=V_{{\rm rad},u}\times(S^1)^e$ for the
tensor-and-radius image over this normalization.
Write the inverse of Theorem~\ref{thm:cs-working-toric-fibers} over $u$ as
\[
 (y,c,d)\longmapsto(s_u(y,d),c),\qquad
 y\in V_{{\rm rad},u},\ c\in(S^1)^e,\ d\in\mathbb R^e.
\]
The radius data determine $s$ after the difference vector $d$ is
also specified; the cap system is then reconstructed by the
finite grafting parameterization. Denote its external cap at a
label $k\in L$ by $D_k(u,s_u(y,d))$. For prescribed full pointed
domains $\Delta_k\subset X_{v(k)}(u)$, the exact permitted subset
of the product is
\begin{equation}\label{eq:cs-working-item68-review-fullcondition}
 \left\{(y,c,d)\in V_u\times\mathbb R^e:
 D_k(u,s_u(y,d))=\Delta_k\text{ for every }k\in L\right\}.
\end{equation}
Every retained point reconstructs the prescribed domains by its
defining equations. Conversely every source object with those
domains has one and only one $(y,c,d)$ under Theorem~\ref{thm:cs-working-toric-fibers} and satisfies
\eqref{eq:cs-working-item68-review-fullcondition}. This proves the exact necessity and
sufficiency of that intersection. On varying-normalization charts
the same equations are imposed in the identified local component
family, whenever prescribed domains are supplied there.

Taking conformal radii of \eqref{eq:cs-working-item68-review-fullcondition} gives the necessary
scalar equations $\exp(y_k)=R(\Delta_k)$. The following construction
shows, within an actual fixed numerical fiber of canonical cap
objects, that those scalar equations do not in general imply the
domain equations. When $L$ is empty, \eqref{eq:cs-working-item68-review-fullcondition} has no
equations; no extra condition is introduced in that case.

\paragraph{An explicit canonical example in one numerical fiber.}

Use one three-pointed sphere
\[
 X=\mathbb P^1,\qquad (p_0,p_1,p_\infty)=(0,1,\infty).
\]
The flag at $0$ is an active external leg. The flags at $1$ and
$\infty$ are the two individually labeled branches of one loop.
The connected stable graph has $g=1$, $n=1$, $e=|E|=1$ and $|L|=1$; its sole
component has genus zero and three marked points. Work on this
fixed marked normalization chart, before any flag-permutation
quotient. Use the tangent coordinates
\[
 z\text{ at }0,\qquad \zeta=z-1\text{ at }1,
 \qquad \eta=1/z\text{ at }\infty.
\]
Take the two positive circumference vectors $2\pi\lambda$ with
\[
 \lambda^-=(1,1,2),\qquad \lambda^+=(1,2,1)
\]
in the fixed label order $(0,1,\infty)$. Finite grafting gives their
actual canonical full caps $D_j^-$ and $D_j^+$ on this same
three-marked sphere. Equivalently these are the full flat caps of
the corresponding labeled hyperbolic pairs of pants. Every length
is strictly positive.

The M\"obius involution
\[
 \sigma(z)=\frac{z}{z-1},\qquad \sigma^2=\operatorname{id},
\]
fixes $0$ and interchanges $1$ and $\infty$. Relabelling the two
pants boundaries interchanges precisely their two lengths, so
the naturality and uniqueness of canonical capping give
\begin{equation}\label{eq:cs-working-item68-review-capperm}
 D_0^+=\sigma(D_0^-),\qquad
 D_\infty^+=\sigma(D_1^-),\qquad
 D_1^+=\sigma(D_\infty^-).
\end{equation}
All frame derivatives can be checked without a coordinate convention
left implicit:
\begin{align*}
 \sigma(z)&=-z-z^2+O(z^3) &&(z\longrightarrow0),\\
 (\eta\circ\sigma)(1+\zeta)
   &=\frac{\zeta}{1+\zeta}=\zeta+O(\zeta^2)
       &&(\zeta\longrightarrow0),\\
 (\zeta\circ\sigma)(1/\eta)
   &=\frac{\eta}{1-\eta}=\eta+O(\eta^2)
       &&(\eta\longrightarrow0).
\end{align*}
Thus its derivative at the external flag is $-1$, and each
cross-derivative between the internal tangent frames is $+1$.
Let $r_j^\pm$ be the cap radii in these frames. Equation
\eqref{eq:cs-working-item68-review-capperm} therefore gives
\[
 r_0^+=r_0^-,\qquad r_1^+=r_\infty^-,\qquad
 r_\infty^+=r_1^-.
\]
Choose the unit cap coordinates at each internal flag to have
positive derivative in its specified frame. The derivative $+1$
computations force the induced maps of the internal unit disks
to be the identity rotation. In detail,
\[
 u_\infty^+(\sigma(z))=u_1^-(z),\qquad
 u_1^+(\sigma(z))=u_\infty^-(z)
\]
on their respective cap domains. Set the loop pairing phase to
$c=1$ for both objects. The two internal factors are exchanged
without any phase multiplier, so both objects have exactly
\begin{equation}\label{eq:cs-working-item68-review-sameimage}
 q=r_1^-r_\infty^-
       \partial_\zeta|_1\otimes\partial_\eta|_\infty
   =r_1^+r_\infty^+
       \partial_\zeta|_1\otimes\partial_\eta|_\infty,
 \qquad r_{\rm ext}=r_0^-=r_0^+.
\end{equation}
These are two points of the same fixed-normalization tensor-and-radius
fiber, with phase exactly one. Orient the loop with plus flag $1$
and minus flag $\infty$. Their squared-length differences are
$d^-=1-4=-3$ and $d^+=4-1=3$, which are the exact fiber coordinates
of Theorem~\ref{thm:cs-working-toric-fibers}.

It remains to prove that the external full domains are different.
For the canonical cap at zero, put
\[
 h_0(z)=\frac{u_0(z)}{u'_0(0)}=z+bz^2+O(z^3).
\]
This normalization removes every nonzero scalar and phase. F{\i}rat, \emph{Hyperbolic three-string vertex},
arXiv:2102.03936v2 (18 August 2021), equation~(1.3a), printed p.~4,
gives the following normalized coefficient \cite[equation~(1.3a), p.~4; equations~(3.30)--(3.34), pp.~24--25]{CSFirat2021}. The full-cap and unit-boundary
identification is Section~3.4, equations~(3.30)--(3.33), printed p.~24;
the mapping-radius convention is equation~(3.34), printed p.~25. The
integer-dependent scalar in those formulas cancels from $u_0/u_0'(0)$.
In these conventions the coefficient is
\[
 b=\frac{1+\lambda_0^2+\lambda_1^2-\lambda_\infty^2}
          {2(1+\lambda_0^2)}
   =\frac{A_0+A_1-A_\infty}{2A_0},
 \qquad A_j=\frac{1+\lambda_j^2}{2}.
\]
For the two actual vectors above this is
\begin{equation}\label{eq:cs-working-item68-review-bothjets}
 h_0^-(z)=z-\frac14z^2+O(z^3),\qquad
 h_0^+(z)=z+\frac54z^2+O(z^3).
\end{equation}
The coordinate transformation agrees exactly with these two values:
the external derivative $-1$ gives
$u_0^+(\sigma(z))=-u_0^-(z)$, and hence
$h_0^+(z)=-h_0^-(\sigma(z))$. Its quadratic coefficient is
$1-(-1/4)=5/4$.

For a fixed full pointed disk, its map to the unit disk is unique
up to a unit rotation, by Schwarz's lemma applied to the transition
automorphism and its inverse. Dividing by the derivative removes
that rotation. Equal full domains would therefore force identical
$h_0$ germs. The two coefficients in \eqref{eq:cs-working-item68-review-bothjets} prove
$D_0^+\ne D_0^-$. Equivalently, invariance under $\sigma$ would
give $h_0(\sigma(z))=-h_0(z)$; comparison of the quadratic terms
forces $b=1/2$, contradicting $b=-1/4$ for the first object.

Finally prescribe the external full domain $\Delta_0=D_0^-$.
Both objects in \eqref{eq:cs-working-item68-review-sameimage} satisfy its scalar radius
condition. The first satisfies the full domain equation and the
second does not. This proves the required insufficiency using
actual canonical full caps in one numerical fiber, with explicit
frames, phase and squared-length coordinates. The argument concerns
the fixed individually labeled normalization, as required by the
local-chart statement of this corollary.

In fact the prescribed \(D_0^-\) singles out exactly one
point of this labeled fiber. Its pointed coordinate, divided by
its derivative, fixes the entire length vector on this one
component by Theorem~\ref{thm:cs-working-cap-finite-jets}.
Thus \(d=-3\), and the pairing is fixed by the tensor.
This last argument concerns a \emph{canonical} prescription.
A proposed arbitrary disk must still pass the domain test
\eqref{eq:cs-working-item68-review-fullcondition}.
\end{proof}

\begin{corollary}[Empty active data and tangent kernels]
\label{cor:cs-working-empty-and-kernel}
For a fixed stable normalization with no active edge or leg,
\(E=L=\varnothing\), the length space, support domain, phase space,
and numerical target are each a point; the numerical map is their
identity. For general \(E,L\), the full toric map of
Theorem~\ref{thm:cs-working-toric-fibers} has surjective derivative with kernel
dimension \(|E|\), and that derivative is an isomorphism exactly
when \(E=\varnothing\). It is a homotopy equivalence onto its exact
numerical image and induces the same fundamental group as the
unrestricted numerical target. On a fixed labeled normalization
this group is \(\mathbb Z^E\).
\end{corollary}
\begin{proof}
\label{cor:cs-working-empty-and-kernel:proof}

With no active coordinate, all relevant real vector spaces are
\(\mathbb R^0=\{0\}\), and the empty phase product is a point;
there is no nonzero support weight to test. This proves the first
case directly. Otherwise the explicit analytic product
diffeomorphism in Theorem~\ref{thm:cs-working-toric-fibers} writes the map as
\[
 (y,c,d)\longmapsto(y,c),
 \qquad y\in K_\Gamma,\ c\in(S^1)^E,\ d\in\mathbb R^E.
\]
Its derivative is the projection with kernel the \(d\)-space.
The homotopy \((y,c,d)\mapsto(y,c,(1-t)d)\) retracts its source
onto the equal-length section. The image and unrestricted target
retract onto the same phase torus by
\((y,c)\mapsto((1-t)y+ty_*,c)\), using convexity of
\(K_\Gamma\). These are explicit homotopies, and establish the
claimed maps on fundamental groups. When normalization parameters
vary the same constructions act over their identity map; finite
label quotients use the natural equivariance already proved in
Theorem~\ref{thm:cs-working-radius-graph}.
\end{proof}

\begin{theorem}[Local analytic plumbing at every stable curve]
\label{thm:cs-working-local-stable-plumbing}
Let \(Y\) be a stable connected complex nodal curve of arithmetic
genus \(g\), with \(n\) labeled smooth marks and \(e\) nodes.
Choose disjoint coordinate germs \(z_j,w_j\) on the two normalization
branches of every node. Locally deform the marked normalization by
parameters \(u\) of dimension \(3g-3+n-e\). For sufficiently small
\(t=(t_1,\ldots,t_e)\), replacing the node neighborhoods by
\(z_jw_j=t_j\) gives a proper flat analytic family. The combined
parameters \((u,t)\) form local analytic deformation coordinates
after quotienting the augmented marked space by the Dehn twists
around these nodes; finite automorphisms give the usual local
orbifold quotient. The normal line to the \(j\)-th node divisor is
canonically \(T_{p_j^+}\widetilde Y\otimes T_{p_j^-}\widetilde Y\).
\end{theorem}
The normal-line identification follows from the change of
plumbing variables in \citet[arXiv v1, Theorem~16 and its application,
pp.~27--29]{CSWolpertNodes}.
That branch-coordinate transition is combined with
Hubbard--Koch's local analytic family.
\begin{proof}
\label{thm:cs-working-local-stable-plumbing:proof}

The analytic-coordinate theorem is the classical local result of
Hubbard and Koch \cite[\S\S8--10, especially pp.~34--36]{CSHubbardKoch}.
Take local coordinates on the stratum of the pointed normalization
and extend the disjoint branch charts holomorphically over this
small base. In the family of their \S8 one must check both local
invertibility on each stratum and the degree around the boundary.
Here is why these are separate steps.

On a stratum the directions away from the nodes pair perfectly
with integrable quadratic differentials on the normalization in
the limit. Each opening annulus contributes a differential whose
pairing with the smoothing direction has a simple pole in \(t_j\).
After multiplication by \(t_j\) the matrix tends to a block
triangular matrix with invertible diagonal blocks
(Proposition~9.9, \S9.6 and Corollary~9.10).
This gives local invertibility along the stratum. To pass between
strata, the restricted map on a suitable neighborhood is proper
(Lemma~9.3). Open one node at a time. One circuit in \(t_j\)
induces one Dehn twist in its annulus, a generator of the transverse
fundamental group in the twist quotient. Hence the local covering
has degree one at each step (\S9.7). The resulting local
homeomorphisms of Theorem~9.11 give the analytic charts of
Theorem~10.1. The finite symmetries of the marked stable curve
remain when one forgets the marking.
For this application see also \cite[both studies, Part~A.1]{IVCollarStudies}
and \cite[on the local chart]{IVPlumbingStudy}.

At a node the analytic local ring is
\(A=\mathbb C\{z,w\}/(zw)\). Its cotangent complex is the
two-term complex
\(A\xrightarrow{(w,z)}A\,dz\oplus A\,dw\).
Applying \(\operatorname{Hom}_A(-,A)\) gives the local first-order
smoothing quotient \(A/(z,w)=\mathbb C\). A representative is
\(zw=a\epsilon\), \(\epsilon^2=0\).
For changed branch coordinates
\(z'=\alpha z+O(z^2)\), \(w'=\beta w+O(w^2)\), its class is
\(a'=\alpha\beta a\). Since
\(\partial_{z'}=\alpha^{-1}\partial_z\) and
\(\partial_{w'}=\beta^{-1}\partial_w\), the tensor
\[
 a'\partial_{z'}\otimes\partial_{w'}
              =a\partial_z\otimes\partial_w
\]
is invariant. Higher coordinate terms lie in the Jacobian ideal
\((z,w)\), which is precisely why they do not change this
first-order class.

There is a distinction between this quotient and a particular
lift to the deformation space
\citep[analytic cap transition]{IVSurgeryNovember}
\citep[on the normal line]{IVCircleStudy}.
For \(z'=F(z)\), \(w'=G(w)\), the logarithmic differential on
the first branch changes by
\[
 \frac{dF}{F}=\left(1+\frac{F''(0)}{2F'(0)}z+O(z^2)\right)
                \frac{dz}{z},
\]
and similarly on the second. In the pairing with quadratic
differentials these corrections describe infinitesimal motion
of the branch preimages on the normalization
\citep[pp.~27--29]{CSWolpertNodes}. Such motions lie along
the stratum where all the nodes persist. Modulo its tangent
space, if \(F(z)G(w)=\tau\) and \(zw=t\), then
\[
 \partial_\tau\equiv
 \frac{1}{F'(0)G'(0)}\,\partial_t .
\]
This is the inverse factor on basis vectors to the factor on
coefficients above. The conormal line is the product of the
two cotangent lines. For the effect of higher terms on the
actual sewn curve see the
\hyperref[cs:rational-sewing]{rational example}.

On a normalization component of genus \(g_v\), with \(n_v\)
marks including branches, stability gives
\(H^0(T(-P))=0\). Riemann--Roch gives
\(h^1(T(-P))=3g_v-3+n_v\). Summing and using
\(\sum n_v=2e+n\) and
\(g=\sum g_v+e-|V|+1\) yields
\[
 \sum_v(3g_v-3+n_v)=3g-3+n-e.
\]
The node quotients add one dimension each. There is no
obstruction in degree two. Indeed the local cotangent complex
has length one, the sheaf of local first-order deformations is
supported on the nodes, and coherent \(H^2\) on a curve vanishes.
Explicitly, write \(\nu:\widetilde Y\to Y\) for the normalization,
\(P\) for the marks and \(D\) for the marks and node preimages
on \(\widetilde Y\). A derivation at a node preserves both branch
ideals, hence lifts to vector fields vanishing at the two preimages.
Conversely such fields descend, since functions on the two branches
agree in value at the node. Thus the sheaf of infinitesimal
automorphisms fixing \(P\) is \(\nu_*T_{\widetilde Y}(-D)\).
Writing \(L_Y\) for the cotangent complex, local-to-global gives
\[
 0\longrightarrow H^1(\widetilde Y,T_{\widetilde Y}(-D))
 \longrightarrow \operatorname{Ext}^1_Y(L_Y,\mathcal O_Y(-P))
 \longrightarrow \bigoplus_j
 T_{p_j^+}\widetilde Y\otimes T_{p_j^-}\widetilde Y
 \longrightarrow 0 .
\]
This identifies the quotient by the component deformations
without choosing a splitting.
\end{proof}

\begin{proposition}[The marked dimension count]
\label{prop:cs-working-marked-dimensions}
Use orientation-preserving markings preserving the labeled
peripheral classes, with boundary points allowed to move during
isotopy. The positive-boundary Teichmuller space of stable type
\((g,n)\) has real dimension \(6g-6+3n\). For a connected stable
graph of total genus \(g\) with \(n\) legs, component moduli
together with one nonzero complex tangent tensor at each edge have
complex dimension \(3g-3+n\). Adding \(n\) positive real external
cap parameters gives real dimension \(6g-6+3n\). Finite graph
automorphism quotients preserve these dimensions.
An arbitrary homotopy equivalence is not automatically such a marking.
\end{proposition}
\begin{proof}
\label{prop:cs-working-marked-dimensions:proof}

Fenchel--Nielsen coordinates give a length and twist for each of
\(3g-3+n\) interior pants curves, and one positive length for
each external boundary. This is the exact coordinate statement in
\cite[Section~2.2, pp.~639--640]{CSMondello}; it uses precisely the marking
convention stated here. Hence the dimension is
\(2(3g-3+n)+n\). The normalization count proved in
Theorem~\ref{thm:cs-working-local-stable-plumbing} gives
\(\sum_v(3g_v-3+n_v)+|E|=3g-3+n\).
Independent positive external length parameters are supplied by
infinite grafting, so they add \(n\) real dimensions. A finite
quotient is locally finite-to-one and preserves these dimensions.

The letter to Bers speaks of a homotopy equivalence
\cite[scan~16]{GrothCote67}. In reading the letter, Claude Opus~5.5 makes the
peripheral and orientation conditions explicit. Here is the test
in \cite[notes~14--15]{IVNotesBers} and
\cite[first study, Part~A.1, dimension comparison]{IVCollarStudies}.
Let \(a,b\) generate the free
group of the three-punctured sphere, whose peripheral classes are
\(a,b,(ab)^{-1}\). The map \(a\mapsto ab,b\mapsto b\) is an
automorphism with inverse \(a\mapsto ab^{-1},b\mapsto b\), and
is realized by a homotopy equivalence of its graph deformation
retract and hence of the surface. It sends \((ab)^{-1}\) to
\((ab^2)^{-1}\). Its abelianization \(-(1,2)\) is not the
abelianization of any peripheral class, even with orientation
reversal allowed. Thus this homotopy equivalence fails the stated
peripheral condition, as claimed.
\end{proof}

\begin{proposition}[Bounded tensor image in every stable type]
\label{prop:cs-working-all-stable-bounds}
Fix a stable normalization and Hermitian norms on all its marked
tangent lines. At every branch \(h\), the radii of embedded disks centered
there and omitting the other marks on that component are bounded by a
finite constant \(B_h\).
Consequently every tensor obtained by toric cap sewing satisfies
\(\|q_e\|\leq B_hB_{h'}\) on the edge \(e=(h,h')\).
For each stable type with \(3g-3+n>0\), there is a stable nodal
normalization and a nonzero tensor assignment outside that image.
It can be chosen with one tensor of coordinate modulus \(17\),
while the corresponding cap-sewing bound is \(16\).
In the unbordered labeled type \((0,3)\) there is no interior
edge and the numerical statement reduces to a single object.
With active external boundaries the full-cap equivalence of
Proposition~\ref{prop:cs-working-toric-full-cap-equivalence} retains those
external domains as part of its objects and morphisms.
\end{proposition}
\begin{proof}
\label{prop:cs-working-all-stable-bounds:proof}

The uniform-cover argument of Lemma~\ref{lem:cs-working-radius-cover} applies
to every marked stable component and every embedded pointed disk
omitting its other marks, giving \(B_h<\infty\) in any chosen
tangent frame. Changing to a Hermitian norm multiplies the bound
by the norm of that frame. Tensor norms multiply, giving the edge
inequality for all toric pairings, without requiring equal lengths.

For explicit bounds by genus see
\hyperref[cs:radius-compact-alternative]{the compact-surface argument}.
Averaging the Hermitian metrics over the finite automorphism group
and taking the maximum over the edges gives an obstruction even
after passing to isomorphism classes
\citep[second study, A.1]{IVCollarStudies}.

One node suffices. For $g=0$ distribute the labels in sets of
sizes $2,n-2$ on two rational components. For $g\ge1$ identify
two additional distinct points on a smooth $n$-marked curve of
genus $g-1$. The normalization is stable since
$2(g-1)-2+(n+2)=2g-2+n>0$. This includes the self-node for
$(g,n)=(1,1)$. Choose the tensor norm larger than the bound just
obtained.

Choose a pants decomposition of a connected stable surface of type
\((g,n)\). Its dual stable graph has
\(2g-2+n\) trivalent vertices and
\(3g-3+n\) edges, with loops allowed. Replace each vertex by a
three-pointed sphere. At every flag choose the coordinate sending
that flag to zero and its other two marks to one and infinity.
The quarter theorem, proved in Proposition~\ref{prop:cs-working-cap-koebe},
bounds each pointed cap derivative by four. Thus each edge tensor
has coordinate modulus at most sixteen. Since at least one edge
exists, assigning modulus seventeen there and any nonzero tensors
at the others gives an explicit stable target outside the image.

Interchanging the other two flags replaces $z$ by $z/(z-1)$,
whose derivative at zero has modulus one. Graph symmetries
therefore preserve the chosen norms, even on a loop.

Suppose the target asks also for admissible external disks but
allows independent node tensors \citep[scans~75--78]{GrothCote67}.
At each vertex take a pair of pants with cusps at the node
branches and positive lengths at the external legs. Cap just
those boundaries. These external disks meet the requirement.
One can still assign norm $17$ at every node. No preimage exists,
even restricting the source to systems whose external disks
remain admissible after forgetting. This obstruction to
surjectivity is independent of the failure of admissibility in
Corollary~\ref{cor:cs-working-forgetting-witness}
\citep[first study, A.1]{IVCollarStudies}.
For \((0,3)\), the three labeled points rigidify the sphere and
there is no edge tensor. When external disks are retained,
removing them and recapping are inverse up to canonical
isomorphism by the \hyperref[cs:recognize-caps]{recognition
criterion}. Isomorphisms preserve the hyperbolic metric on the
complement and hence extend over the cylinders, uniquely by
analytic continuation.
\end{proof}

\section{Canonical cap germs and analytic plumbing}\label{sec:cs-working-toric-plumbing}

\paragraph{The four-holed sphere.}\phantomsection
\label{cs:two-pants-inverse}%
Grothendieck proposes to reverse the construction. At each node
choose a disk in the first tangent line and its
\hyperref[cs:polar-radius]{polar disk} in the second. The inverse pairing \(q^{-1}\) makes their radii satisfy
\(r_+r_-=|q|\). Could one realize the disks on the normalization,
remove their interiors and sew? On scans~78--80 he makes the
realization conditional and questions his argument for independence
under reciprocal scaling \citep{GrothCote67}.
We distinguish the two branches by \(+\) and \(-\). The first
factor in the pairing on scan~78 has an unprimed subscript where
the neighboring tensors suggest the first branch
\citep[scan~78]{IVK67Inverse}. On scan~79 a seam still needs
to be distinguished from its geodesic representative. On a
complete finite-area hyperbolic surface an essential nonperipheral
simple class has such a representative, which need not be the
circle just sewn.

Follow his proposed test on scans~80--82
\citep[notes S31--S34]{IVNotesShadows}.
Use two pairs of pants with labeled lengths
\((A,B,L)\) and \((C,D,L)\), all positive. Here \(L\) denotes
the common seam length. A marked gluing has an arclength twist
\(\tau\). Modulo a full Dehn twist, choose the origins to agree
with the normalized cap coordinates, so the phase is
\(c=\exp(2\pi i\tau/L)\). Write \(r_+\) and \(r_-\) for the
seam radii, with each center at zero and the remaining labels
at \(1,\infty\). The six real parameters give four external
cap radii and
\[
                 q=c\, r_+(A,B,L)\,r_-(C,D,L).
\]
Here we have chosen to measure the external disks by their
conformal radii. Keeping the four external hyperbolic lengths
would give a different list of data. Compare the interpretations of the two descriptions
by Claude Opus~5.5 and by
\citet[two pairs of pants]{IVCanonicalCaps}.

One can now answer two of the proposed tests in a precise
setting. Take the four logarithmic radii and \(\log|q|\).
In squared-length variables the \(5\times5\) derivative is
\eqref{eq:cs-working-radius-graph-hessian}, positive definite.
The phase is unchanged. Theorem~\ref{thm:cs-working-radius-graph}
gives an inverse on the exact image and a phase circle generating
the fundamental group. If the two seam lengths can instead vary
independently, Corollary~\ref{cor:cs-working-empty-and-kernel}
gives the same fundamental group and a one-dimensional kernel
of the differential. Thus the group calculation alone cannot
decide local invertibility.

These are real statements for a fixed labeled normalization
after the twist quotient. The manuscript also asks about groups
for general cutting types. Claude Opus~5.5 marks both the reading of \emph{\'etale}
and the join of scans~81--82 as uncertain. Even for
four cusps the invertible real differential in
\S\ref{sec:cs-working-cap-image} gives no holomorphic coordinate
in the natural complex structure
(Theorem~\ref{thm:cs-working-cap-nonholomorphic}).

\paragraph{Changing the cut inside fixed charts.}
For a pair of fixed coordinate disks one can move the two
cutoff circles reciprocally. We give the round-annulus case
of Scott Wolpert's argument recorded by
\citet[Appendix~III, \S\S14.1--14.4, pp.~574--576]{IVKraPlumbing}.
Section~14.5 there concerns specifically horocyclic coordinates.
Compare the treatment of polar pairs by Claude Opus~5.5.

\begin{proposition}[Fixed-coordinate cutoff independence]
\label{prop:cs-working-cutoff-independence}
For fixed holomorphic branch coordinates \(z,w\) and fixed nonzero
small \(t\), the relation \(zw=t\) gives the same sewn Riemann
surface for all permissible annular cutoffs inside these coordinate
neighborhoods. The isomorphism is the identity on the retained
component pieces and is \(z\mapsto(z,t/z)\) on the common annulus.
This assertion uses the same coordinate germs. With reselected
canonical cap germs, Theorem~\ref{thm:cs-working-toric-cubic} and
Theorem~\ref{thm:cs-working-toric-isotopy} give different surfaces or tensors at
the stated equal product or fixed isotopy data.
\end{proposition}
\begin{proof}
\label{prop:cs-working-cutoff-independence:proof}

For cutoffs \(r_z,r_w\) with \(|t|<r_zr_w\), the overlap is
\(\{|t|/r_w<|z|<r_z\}\), with transition \(w=t/z\).
Use the larger of the two outer radii on each branch. Their product
still exceeds \(|t|\), and the resulting presentation has a common
enlarged overlap with both original presentations. Each is an
open-cover refinement of the analytic node fiber \(zw=t\) attached
to the unchanged component charts. The component identity maps and
the displayed annulus map agree on every overlap and cover that same
fiber, hence descend to a holomorphic isomorphism.
Interchanging the choices gives its inverse. This proves the
specified cutoff independence. Indeed the enlarged annulus has
modulus \((2\pi)^{-1}\log(r_zr_w/|t|)\), and a circle
\(|z|=s\) in it is the very same seam as \(|w|=|t|/s\).
\end{proof}

\begin{example}[Two necks on one family]\label{cs:sipe-neck}
For \(p\geq3\), take two compact surfaces of genera \(1\) and
\(p-2\). Join them at two pairs of points in disjoint unit charts.
Earle and Sipe take a single parameter \(0<|t|<1\) and use
\[
           z_1w_1=t,\qquad z_2w_2=t^{2p-3}
\]
\cite[\S2, (2.1)--(2.2), pp.~80--82]{IVEarleSipe}.
The first neck connects the two surfaces and the second adds a
handle, giving genus \(p\). For either exponent \(b=1,2p-3\),
cutting at \(|z|=|w|=|t|^{b/2}\) gives their description by
circles \cite[\S6, (6.1)--(6.2), p.~88]{IVEarleSipe}.
Indeed, along this circle the argument of \(w\) is
\(b\arg t-\arg z\) modulo \(2\pi\). As \(t\) goes around the
origin once, the second gluing makes \(2p-3\) turns to the first
one's single turn. Recutting at any two radii with the same
product \(|t|^b\) inside the charts preserves the fiber
\cite[first study, Part~A.1, comparison with Earle and Sipe]{IVCollarStudies}.
\end{example}

If instead the first chart is replaced by \(Z=z+az^2\), the
equation \(Zw=t\) reads, in the old chart,
\[
                 w=t/z-at+O(tz).
\]
Its first-order normal tensor is unchanged. The displayed change
in the transition on its own does not distinguish the compact
surfaces, since other charts might absorb it. A global invariant
is needed. We use the normalized fourth point of the sphere in
Theorem~\ref{thm:cs-working-toric-cubic} and
Lemma~\ref{lem:cs-working-toric-different-surfaces}.
The latter allows unequal seam lengths. It leaves the uniqueness
on the equal-length section intact.

\begin{proposition}[The exact plumbing comparison]\label{prop:cs-working-toric-exact-plumbing}
Toric sewing with the full canonical caps retained is ordinary analytic plumbing with the coordinate germs of those caps. In derivative-one coordinates its plumbing parameter is the tensor coefficient $q_e$ in~\eqref{eq:cs-working-toric-tensor}. Changing only the overlapping annuli, while retaining these germs and the parameter, does not change the sewn surface.
\end{proposition}
\sourcecredit{For this comparison see
\citep[first study, Part~A.1, and second study, the plumbing
equation for the inverse]{IVCollarStudies} and
\citep[Proposition~7.3, p.~23]{CSAIConformal2026}.}

\begin{proof}
\label{prop:cs-working-toric-exact-plumbing:proof}

At one edge use the unit-disk coordinates $u,v$ of its two caps. Their analytic boundaries extend the coordinates to collars of $|u|=|v|=1$. On a sufficiently thin collar, sewing is the identification $v=c/u$. It is exactly a plumbing transition. The identity maps on the complementary component pieces and this transition identify the two constructions. For a loop, choose the extended cap neighborhoods disjoint on the same component; the same argument applies.

More generally put $x=au$, $y=bv$ with $a,b\ne0$. The equation is $xy=t$ with $t=abc$. If $z,w$ are reference coordinates at the centers, and $f=u^{-1}$, $g=v^{-1}$, its normal tensor is
\[
 t\,\partial_x\otimes\partial_y
   =abc\,\frac{f'(0)}a\frac{g'(0)}b\,
                         \partial_z\otimes\partial_w
   =c f'(0)g'(0)\,\partial_z\otimes\partial_w.
\]
Choose the coordinate phases so $f'(0)=r_h$ and $g'(0)=r_{h'}$. Then $x=r_hu$ and $y=r_{h'}v$ have derivative one, and $t=cr_hr_{h'}=q_e$. If the collar sizes change, extend $u$ on the opposite chart by $c/v$. These holomorphic functions agree on their overlaps and give inverse identifications of the quotients. Proposition~\ref{prop:cs-working-cutoff-independence} gives this exact fixed-germ isomorphism. Its hypotheses keep both germs fixed. In applying the inverse on
the equal-length section we first solve for the lengths using
Theorem~\ref{thm:cs-working-radius-graph}. These determine the
full cap maps by Proposition~\ref{prop:cs-working-grafting-parameterization}.
Thus the charts used for a second tensor may differ from the
first ones even in their quadratic terms
(Example~\ref{ex:cs-working-cap-counterexample}).
\end{proof}

\subsection{One neck in three coordinate systems}\label{cs:horocyclic}

A twist, a complex smoothing parameter and a geodesic length
describe different features of a neck. To pass between them one
must fix both the peripheral translation and the coordinates
at the two ends. We follow the comparisons in the two studies of
cote~67 \cite[Part~A.1 of each]{IVCollarStudies}.

\paragraph{From a translation to a product.}
Start with the paired horodisks of Earle and Marden
\cite[draft, \S4.1, pp.~39--42, \S4.5, p.~50, and
(4.8.1)--(4.8.2), p.~57]{IVEarleMarden}. With peripheral
translation by \(1\), let the disjoint punctured neighborhoods
be the quotients of \(\operatorname{Im}\zeta>h\) and
\(\operatorname{Im}\eta<-h\), where \(h>0\). Translate the lower
one by \(\zeta=\eta+\tau\), with \(Y=\operatorname{Im}\tau>2h\).
The coordinates tending to zero at the respective punctures give
\[
 z=e^{2\pi i\zeta},\qquad w=e^{-2\pi i\eta},\qquad
 zw=t=e^{2\pi i\tau}.
\]
Indeed \(|z|=e^{-2\pi\operatorname{Im}\zeta}\), while
\(|w|=e^{2\pi\operatorname{Im}\eta}\). This fixes the signs in
the passage from the half-planes on p.~50 to the disks on p.~57.
With \(\rho=e^{-2\pi h}\) one gets \(|t|<\rho^2=e^{-4\pi h}\).
The intersection \(h<\operatorname{Im}\zeta<Y-h\) gives the annulus
\[
       |t|/\rho<|z|<\rho,\qquad
       \frac1{2\pi}\log\frac{\rho^2}{|t|}=Y-2h
\]
where the second expression is its modulus. The identification on
the middle circles of radius \(\sqrt{|t|}\) sends
\(\theta\) to \(\arg t-\theta\), as follows directly from \(w=t/z\).
More generally, cutting at \(r_+r_-=|t|\) inside these charts gives
\(u=z/r_+\), \(v=w/r_-\) and \(uv=e^{i\arg t}\).
The tensor in Proposition~\ref{prop:cs-working-toric-exact-plumbing}
is unchanged.

\paragraph{Which marked germ?}\label{cs:em-marked}
In this normalization \(\tau\mapsto\tau+1\) accounts for a Dehn
twist. Hubbard and Koch compare the family with their marked chart
\cite[Theorem~10.1 and Appendix, pp.~41--42 for the comparison]{CSHubbardKoch}.
Locally vary the pointed normalization, keeping the node labels, and
open the nodes as above. The universal property gives a holomorphic
classifying map after taking the twist quotient. On the central
stratum it identifies the chosen normalization deformations.
Transversely, each product \(z_jw_j=t_j\) has exponent one. Thus on
the direct sum of the normal lines of
Theorem~\ref{thm:cs-working-local-stable-plumbing} the differential
is diagonal with nonzero entries. The differential on the whole
space is therefore invertible, even if a variation of \(t_j\) also
contributes a tangential component. The inverse function theorem
identifies the analytic germs, and the classifying property
identifies the families. For the distinction between such a local
product and the proposed embedding over a whole stratum see
\citet[p.~27, remark on Bers's conjecture]{IVMatsumotoCusp}.
The latter question is unnecessary here.

\paragraph{The sign at a loop.}\label{cs:kra-loop}
Kra uses a different scale. Fix an admissible graph giving a
maximal pants decomposition, with \(2g-2+n>0\) and \(d=3g-3+n>0\).
For a seam \(j\), cut along every other seam. The piece containing
\(j\) is a four-holed sphere or a one-holed torus. The torus occurs
when two boundaries of the same pair of pants were joined. Kra
calls this an elliptic end
\cite[\S5.3, pp.~531--532]{IVKraPlumbing}.
With his choices of order and coordinates, write \(\sigma_j\) for
the logarithmic parameter. A full twist adds \(2\) to \(\sigma_j\).
His equation~(7.2.1), p.~540, gives
\[
        t_j=\begin{cases}
           -e^{\pi i\sigma_j}&\text{at an elliptic end},\\
            e^{\pi i\sigma_j}&\text{otherwise}.
        \end{cases}
\]
The minus sign records half a turn. In the torus calculation
\cite[(6.3.3) and \S6.4]{IVKraPlumbing} the identifying map is
\(C(x)=\sigma_j+1/x\). Multiplying the two cusp coordinates gives
\[
              e^{\pi i C(x)}e^{\pi i(1-1/x)}
                  = e^{\pi i(\sigma_j+1)}.
\]
Thus the unsigned exponential used in the first study
\cite[Part~A.1, comparison with Kra]{IVCollarStudies} agrees with
Kra at a loop after a half-turn of one branch coordinate.
This changes neither the twist period nor any modulus.

Kra's Theorems~1 and~3
\cite[pp.~501--503 and \S10.4, pp.~566--567]{IVKraPlumbing}
give global holomorphic coordinates \(\sigma\) on marked
Teichm\"uller space onto their image. That image contains the
product of the half-planes \(\operatorname{Im}\sigma_j>2\).
Every point in it has \(\operatorname{Im}\sigma_j>1\) at a loop
and \(>1/2\) elsewhere. Exponentiating gives, for the plumbing
domain \(D\) with the nodal points included,
\[
      (\mathbb D_{e^{-2\pi}})^d\subseteq D
                          \subseteq(\mathbb D_{e^{-\pi/2}})^d,
       \qquad |t_j|<e^{-\pi}\ \text{at a loop},
\]
where \(\mathbb D_r\) is the disk of radius \(r\).
The inner polydisk allows gluing by horocycles. In the full
construction the cutting curves can be Jordan curves. The part
where all \(t_j\ne0\) is the quotient by the indicated twists.
A point of ordinary moduli generally has infinitely many preimages. This domain
depends on the chosen pants decomposition. Our inverse on the
equal-length section selects the caps by solving for their radii.

\paragraph{Recovering length.}\label{cs:length-model}
Set \(L=\log(1/|t|)>0\). On the entire model annulus
\(|t|<|z|<1\), put \(x=-\log|z|\) and lift the angle to
\(\theta\in\mathbb R\). The strip \(0<x<L\) maps to the upper
half-plane by \(\exp(\pi(\theta+ix)/L)\). Pulling back its
curvature \(-1\) metric gives the complete annulus metric
\cite[\S0.1, p.~417]{IVWolpertMetric}
\[
     ds_t=\frac{\pi}{L}\csc\!\left(\frac{\pi x}{L}\right)
                        \left|\frac{dz}{z}\right|.
\]
The midline maps to the imaginary axis. Integrating over one
period gives core length \(2\pi^2/L\). On compact subsets of
either punctured branch one recovers the cusp metric
\(|dz|/(|z|\,|\log|z||)\) or its \(w\)-analogue, since
\(a/\sin a\to1\) and \(-\log|w|=L-x\).

Which annulus gives the length \(\ell\) on the sewn surface?
Use the cyclic cover corresponding to the seam. Its core maps
isometrically onto the primitive geodesic. For a complete
hyperbolic annulus of modulus \(M\), the calculation just made
gives \(\ell=\pi/M\). In the setting of the strip inclusions
of Earle and Marden \cite[(4.1.1), p.~42, and
Proposition~4.5.1]{IVEarleMarden}, this cover lies between
the quotients of strips of widths \(Y-2h\) and \(Y+2h\) by
translation by one. Both inclusions preserve the core class.
Monotonicity of modulus thus gives
\[
  \frac{\pi}{Y+2h}\leq\ell\leq\frac{\pi}{Y-2h},
  \qquad \ell L\longrightarrow 2\pi^2
  \quad(Y\longrightarrow\infty,\ h\ \text{fixed}),
\]
since \(L=2\pi Y\). The embedded collar alone gives only the
upper bound on length.

For a compact stable curve with a single node, fix the normalization
and the two coordinate germs. In Wolpert's notation on p.~445
the normalized parameter is \(\widehat t=t/(F'(0)G'(0))\),
with \(F,G\) the branch coordinates expressed in cusp coordinates
after fixing their phases. Write \(\widehat L=\log(1/|\widehat t|)\).
Wolpert interpolates between the cusp and annular metrics and
corrects the curvature using the inverse of the Laplacian shifted
by \(2\) \cite[Expansion~4.2 and Example~4.3,
pp.~445--447]{IVWolpertMetric}. On the core collar the relative
metric error is \(O(\widehat L^{-3})\). Comparing minimizing
lengths there with those for the interpolated metric gives
\[
       \ell=\frac{2\pi^2}{\widehat L}+O(\widehat L^{-4})
            =\frac{2\pi^2}{L}+O(L^{-2}).
\]
The last loss of precision comes from the constant shift
\(\widehat L-L=\log|F'(0)G'(0)|\). Even a rescaling of one
coordinate can affect this order of the estimate.

For finite-area components with additional cusps, Obitsu and
Wolpert give the curvature correction in terms of Eisenstein
series \cite[v2, \S2 and Theorems~4 and~6, pp.~12--13,
16--19]{IVObitsuWolpert}. Their estimates keep a lower
injectivity-radius bound off the cusp regions of the normalization.
The branch charts are cusp coordinates for the varying hyperbolic
metrics. The resulting parameters on a local manifold cover are
real analytic, with holomorphic dependence on the smoothing
parameters for fixed normalization. Here \emph{grafting} refers
to interpolation of metrics. The caps earlier in this chapter
were formed by attaching flat half-infinite cylinders.

\subsection{Where a plumbing parameter ceases to be a coordinate}
\label{cs:hinich}

How far from the node does the chart of
Theorem~\ref{thm:cs-working-local-stable-plumbing} extend?
Hinich showed that even for two three-pointed spheres a family
can stay smooth while its map to the moduli of four labelled
points ramifies \cite[Corollary~1.1 and \S\S2.1--2.3]{IVHinich}.
The following two rational specializations occur in the studies
of cote~67 \cite[both studies, Part~A.1, and the second study's
cross-ratio calculation in Part~C]{IVCollarStudies}.
They use the same annular embedding, with different collar widths.

\begin{example}[A simple critical point]\label{cs:hinich-branch}
Put \(\phi(z)=(z-R)^2\) and take
\[
 R=\frac32,\qquad B=\frac34,\qquad C=10,\qquad
 A=\frac{C(R-B)(C-2R)}{C^2-2RC+RB}=\frac{420}{569}.
\]
Write \(a=\phi(A)=751689/1295044\), \(b=\phi(B)=9/16\) and
\(c=\phi(C)=289/4\). Take \(\epsilon=1/10\) or \(1/100\).
On one sphere with coordinate \(z\) keep \(A,B\) and use the
node coordinate \(x=(1-\epsilon)/z\) at infinity.
On the other keep \(c,\infty\) in coordinate \(w\) and take
\[
              w=\phi((1+\epsilon)y)
\]
as the disk parametrization at \(w=R^2\). Both unit disks are
embedded and miss the other marks. Indeed,
\(0<A<B<1-\epsilon\), and on \(|z|<1+\epsilon<R\)
two distinct points cannot sum to \(2R\). This excludes all
collisions of \(\phi\) there. The critical point \(R\) and both
preimages \(C,2R-C\) of \(c\) lie outside the closed disk.

Set \(t_0=(1-\epsilon)/(1+\epsilon)\). At \(xy=t_0\) the annulus
\(1-\epsilon<|z|<1+\epsilon\) maps by \(w=\phi(z)\) to the seam.
The bounded side with \(a,b\) receives the exterior disk centred
at \(z=\infty\). The side with \(c,\infty\) receives the interior
disk centred at \(z=0\). This specifies the attachments in
\cite[\S2.2, pp.~3--4]{IVHinich} for this choice of inside and
outside. Each disk fills the side missing from its component.

For any \(0<|t|<1\), put \(s=t/t_0\). On the first retained
piece, \(|z|<(1-\epsilon)/|t|\), use \(w_t=\phi(sz)\).
On the second use \(w_t=w\). They agree because \(xy=t\) gives
\((1+\epsilon)y=sz\). The first piece maps bijectively to
\(\phi(\{|z|<1+\epsilon\})\), the second to the complement of
\(\phi(\{|z|\le(1+\epsilon)|t|\})\). Their intersection is
exactly the identified annulus. Thus \(w_t\) is a global coordinate.
The four marks are \(\phi(sA),\phi(sB),c,\infty\), all distinct.

With this order of the labels use the moduli coordinate
\[
 L(t)=\frac{\phi(sA)-c}{\phi(sB)-c},\qquad
 K=L(t_0)=\frac{323680}{323761}.
\]
The critical point can be read off without solving for the inverse.
On subtracting \(K\), the numerator is a quadratic vanishing
at \(s=1\). Its derivative there is zero precisely when
\[
 A(A-R)(B-C)(B+C-2R)=B(B-R)(A-C)(A+C-2R).
\]
Cancel \(A-B\) after subtraction to obtain the displayed choice
of \(A\). Hence
\begin{equation}\label{cs:hinich-square}
 L(t)-K=\frac{(A^2-KB^2)(s-1)^2}{\phi(sB)-c}.
\end{equation}
Here \(A^2-KB^2\ne0\) and \(b\ne c\). The local degree at
\(t_0\) is exactly two. In the two normalizations,
\[
\begin{array}{c|c|c|c}
 \epsilon & t_0 & L'(0) & L''(t_0)\\ \hline
 1/10 & 9/11 & -99/159320 & 271040/371353867\\
 1/100 & 99/101 & -909/1752520 & 22850240/44933817907
\end{array}
\]
In each case \(L(0)=1\) is the nodal value. The nonzero derivative
there agrees with the local chart theorem.
\end{example}

\paragraph{The same vanishing in the cotangent space.}
Here is Hinich's residue test
\cite[\S\S2.1--2.3, equations (1)--(9)]{IVHinich},
with the rational data of \cite[the interior parameter]{IVPlumbingStudy}.
At \(t_0\) the cotangent space is spanned by
\(Q=dw^2/((w-a)(w-b)(w-c))\). Indeed, quadratic differentials
with at most simple poles at the four points form the sections
of a degree-zero line bundle on the sphere. Differentiating the
transition \(xy=t\) with one branch coordinate fixed gives,
up to the choice of direction on the overlap,
\((\dot t/t_0)z\partial_z\). Contract with \(Q\) and take the
contour integral around \(|z|=1\). Up to a nonzero factor the
Serre duality pairing for \(\dot t\ne0\) is
\[
 \int_{|z|=1}
 \frac{4z(z-R)^2\,dz}
 {\prod_{U\in\{A,B,C\}}(z-U)(z+U-2R)} .
\]
Only \(A,B\) are enclosed. Their residues are, respectively,
\(10360352/11840481\) and its negative. This proves vanishing
of the tangent map. The order of ramification follows separately
from \eqref{cs:hinich-square}. The disks in this example are
chosen freely. The calculation leaves open what can happen
under the additional restrictions on canonical caps.

\subsection{The fourth point as a function of the sewing parameter}
\label{cs:fourth-function}
We return to the marking order of
Theorem~\ref{thm:cs-working-toric-cubic}. There the two component
infinities survive and the fourth point tends to zero.

\begin{lemma}[The analytic normalized coordinate]\label{lem:cs-working-toric-analytic-coordinate}
For the two-sphere plumbing in Theorem~\ref{thm:cs-working-toric-cubic}, the normalized fourth coordinate $\Lambda(t)$ is holomorphic at the nodal parameter. If the inverse coordinate germs are embedded on disks of radii $R_1,R_2$, with the other marked points outside their closed disks, the family and $\Lambda$ are holomorphic for $|t|<R_1R_2$ after harmless reductions of these radii.
\end{lemma}
\sourcecredit{For holomorphic dependence at the node see \citep[Lemma~7.4, p.~23]{CSAIConformal2026}.}

\begin{proof}
\label{lem:cs-working-toric-analytic-coordinate:proof}

Write $\zeta=g_1(z)$ and $\eta=g_2(w)$. Join the unchanged component complements to the node chart
\[
           \zeta\eta=t,\qquad |\zeta|<R_1,\quad |\eta|<R_2.
\]
The collars glue holomorphically as in
\cite[\S8, pp.~27--28]{CSHubbardKoch}. On a noncentral fiber a circle
in the annulus separates two once-bordered spheres. Thus the fiber
is a sphere, with four distinct marked points. At zero we have the two
spheres joined at their zero points.

For properness take a compact set \(K\) of parameters and choose
\(0<r_i<R_i\) with \(r_1r_2>\max_{t\in K}|t|\).
On the first sphere keep the closed complement of \(|\zeta|<r_1\).
Throughout \(K\) its collar lies in the first component chart since
\(|t/\zeta|<r_2\) there. Do the same on the second sphere.
These two compact sets times \(K\), together with the closed part
of the node chart
\[
  |\zeta|\le r_1,\qquad |\eta|\le r_2,\qquad \zeta\eta\in K,
\]
cover the whole inverse image of \(K\).

The family is flat. Away from the node it is a product; at the node its ring is $\C\{\zeta,\eta\}$ with base coordinate $t=\zeta\eta$. It is torsion-free over the one-variable convergent-power-series ring, hence flat. Consider the line bundle $\mathcal L=\mathcal O(p_{1,\infty})$. On a smooth fiber it has degree one, with $h^0=2$ and $h^1=0$. On the central fiber its multidegree is $(1,0)$. The normalization sequence subtracts the two values at the node; its map from $H^0(\mathcal O(1))\oplus H^0(\mathcal O)$ to $\C$ is onto. It gives the same dimensions $h^0=2$, $h^1=0$.

The base disk is reduced, the invertible sheaf \(\mathcal L\) is
flat over it and the fiber dimensions are constant. Grauert's theorem
therefore gives a locally free direct image of rank two whose fiber
is the indicated space of sections
\cite[\S7, nos.~4--6, Satz~5, pp.~62--64]{CSGrauert}.
We use no general closedness assertion from Satz~2
\cite[p.~36, item~2]{CSGrauertCorrection}.
There are two holomorphic linear forms on this bundle. Take the
coefficient of \(z\) in the principal part at the first infinity,
in the unchanged coordinate \(z\), and evaluate at the second
infinity. Prescribe values \(1,0\), respectively, for the section
written as a meromorphic function \(Z_t\). At $t=0$ these give $Z_0=z$ on the first component and zero on the second. The conditions are independent there and nearby, so $Z_t$ depends holomorphically on $t$. On a smooth fiber it is a degree-one coordinate, and
\begin{equation}\label{eq:cs-working-toric-crossratio-coordinate}
                    \Lambda(t)=\frac{Z_t(p_{2,1})}{Z_t(p_{1,1})}.
\end{equation}
The denominator tends to one. At any smooth fiber a function
annihilated by both forms is constant and vanishes at the second
infinity. Thus the same two prescriptions determine the section
locally throughout the disk. Its simple pole gives a bijection of
spheres, so it takes the value zero only at the second infinity.
In particular the denominator never vanishes. The resulting cross-ratios agree on overlaps and are holomorphic on the full plumbing disk. This analytic argument supplies the meaning of the Taylor coefficients calculated next.
\end{proof}

\paragraph{Matching across the seam.}
For a separating node, Yamada computes successive variations of
the normalized fundamental bidifferential by matching the two
sides of a shrinking collar
\cite[Theorems~3--4, pp.~123--127]{IVYamada80}.
Hu and Norton correct the discrepancy of differentials across
several seams with Cauchy kernels. Their successive corrections
can each contribute to more than one Taylor degree
\cite[\S3, (3.3), (3.9), Theorem~3.3 and Remark~3.5,
pp.~18--22]{IVHuNorton}.
We use the same principle of matching local expansions
\cite[pp.~4 and~22]{CSAIConformal2026}. Here the unknown is a
function with a prescribed pole. The preceding lemma gives its
analytic dependence directly, and on a sphere the principal parts
and one value already determine a function. This is what makes the
following calculation finite at each order
\cite[on pole orders and the cubic coefficient]{IVPlumbingStudy}.

\begin{lemma}[Pole orders of the Taylor coefficients]\label{lem:cs-working-toric-pole-orders}
On the fixed component complements the normalized section has expansions
\begin{equation}\label{eq:cs-working-toric-laurent}
 \begin{split}
 Z_1(z,t)&=z+A_0(t)+\sum_{m\geq1}A_m(t)z^{-m},\\
 Z_2(w,t)&=\sum_{m\geq1}B_m(t)w^{-m},
 \end{split}
 \qquad A_m=O(t^{m+1}),\quad B_m=O(t^m).
\end{equation}
In particular, through degree three in $t$, only $A_1$ can affect the negative powers on the second component, and only $B_1,B_2,B_3$ can affect its value at $w=1$.
\end{lemma}
\sourcecredit{For the orders in the parameter see \citep[Lemma~7.5, p.~24]{CSAIConformal2026}.}

\begin{proof}
\label{lem:cs-working-toric-pole-orders:proof}

Near the total-space node, $Z$ is holomorphic in $(\zeta,\eta)$ and vanishes identically on the second central component $\zeta=0$. Its convergent expansion is therefore divisible by $\zeta$. A monomial $\zeta^i\eta^j$ has $i\geq1$. Substituting $\eta=t/\zeta$ gives $t^j\zeta^{i-j}$: a pole of order $m$ on the first component requires $j\geq m+1$. Substitution in the other direction gives $t^i\eta^{j-i}$, so a pole of order $m$ on the second requires $i\geq m$. Analytic changes from the node coordinates to $z,w$ preserve these pole bounds. Each Taylor coefficient extends meromorphically over its sphere with only the indicated node pole and the prescribed first-infinity pole. Its Laurent form is thus precisely~\eqref{eq:cs-working-toric-laurent}.

The bounds alone show that $B_m$, $m\geq4$, cannot enter the second evaluation through degree three. For the substitution of the first expansion into the second, the leading term of $A_m(t)z^{-m}$ is of order $t\,g_2(w)^m$. It is regular at $w=0$. To produce a negative power of $w$ requires at least $m+1$ additional powers of $t/g_2(w)$, and therefore order at least $t^{m+2}$. For $m\geq2$ that is beyond degree three. Such terms may affect regular matching terms at lower orders; they cannot be discarded for that different purpose. The argument concerns the actual analytic section of Lemma~\ref{lem:cs-working-toric-analytic-coordinate}, not an assumed convergence of an arbitrary formal sewing ansatz.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cs-working-toric-cubic}]
\label{thm:cs-working-toric-cubic:proof}

We calculate first with $g_i(z)=z+a_i z^2+b_i z^3+O(z^4)$ and set $h_i=g_i^{-1}$. Series inversion and multiplication give
\begin{align}
 h_i(\xi)&=\xi-a_i\xi^2+(2a_i^2-b_i)\xi^3+O(\xi^4),\notag\\
 h_i(\xi)^{-1}&=\xi^{-1}+a_i+(b_i-a_i^2)\xi+O(\xi^2),\notag\\
 h_i(\xi)^{-2}&=\xi^{-2}+2a_i\xi^{-1}+(2b_i-a_i^2)+O(\xi),\label{eq:cs-working-toric-inverse-jets}\\
 h_i(\xi)^{-3}&=\xi^{-3}+3a_i\xi^{-2}+3b_i\xi^{-1}+O(1).\notag
\end{align}
Match the two descriptions of the section by
\[
                  Z_1(h_1(\zeta),t)=Z_2(h_2(t/\zeta),t).
\]
One can read the coefficient of \(\zeta^i\eta^j\) in the
holomorphic function on the node chart in two ways. For \(i\ge1\)
and \(j\ge0\),
\begin{equation}\label{cs:node-coefficients}
 [t^j\zeta^{i-j}]Z_1(h_1(\zeta),t)
   =[t^i\eta^{j-i}]Z_2(h_2(\eta),t).
\end{equation}
Indeed, substitute \(t=\zeta\eta\) in the two Laurent expansions.
At fixed \(j\) on the left and fixed \(i\) on the right, the pole
bounds leave only finitely many terms. For example, \((1,0)\)
gives \([t]B_1=1\), so \((1,2)\) gives
\([t^2]A_1=[\eta]h_2(\eta)^{-1}=b_2-a_2^2\).
This term returns at \((3,2)\) multiplied by
\([\zeta]h_1(\zeta)^{-1}=b_1-a_1^2\).

Put $c=2a_1^2-b_1$. Collecting the terms with
\(1\le i\le3\), \(0\le j\le2\) by the difference \(i-j\) gives
\begin{align}
 B_3&=ct^3+O(t^4),\notag\\
 B_2+3a_2B_3&=-a_1t^2+O(t^4),\notag\\
 B_1+2a_2B_2+3b_2B_3
       &=t+t(b_1-a_1^2)A_1+O(t^4),\label{eq:cs-working-toric-matching}\\
 A_1&=(b_2-a_2^2)t^2+O(t^3),\notag\\
 A_0+a_1A_1&=a_2B_1+(2b_2-a_2^2)B_2+O(t^3).\notag
\end{align}
Lemma~\ref{lem:cs-working-toric-pole-orders} bounds all omitted terms. For example a term $B_m h_2(t/\zeta)^{-m}$ contributes to the coefficient of $\zeta$ only with a factor $B_m/t$; when $m\geq4$, multiplying that coefficient equation by $t$ leaves order at least four. The other equations have the corresponding pole bounds. Thus the displayed inverse jets, involving no fourth germ coefficient, suffice.

Solving these triangular equations yields
\begin{align}
 B_2&=-a_1t^2-3a_2ct^3+O(t^4),\notag\\
 B_1&=t+2a_1a_2t^2+
       \big[(6a_2^2-3b_2)c+(b_2-a_2^2)(b_1-a_1^2)\big]t^3+O(t^4),\notag\\
 A_0&=a_2t+a_1(4a_2^2-3b_2)t^2+O(t^3).\label{eq:cs-working-toric-matched-coefficients}
\end{align}
The marked-point evaluations are consequently
\begin{align}
 Z_2(1,t)&=t+(2a_1a_2-a_1)t^2\notag\\
 &\quad+\big[(6a_2^2-3b_2-3a_2+1)c
       +(b_2-a_2^2)(b_1-a_1^2)\big]t^3+O(t^4),\label{eq:cs-working-toric-numerator}\\
 Z_1(1,t)&=1+a_2t+
          [a_1(4a_2^2-3b_2)+b_2-a_2^2]t^2+O(t^3).\notag
\end{align}
Set $a_1=a_2=1/2$ and divide the first expression by the second as in~\eqref{eq:cs-working-toric-crossratio-coordinate}. The quadratic term is $-1/2$ and the cubic term is
\[
                       \frac9{16}-\frac54(b_1+b_2)+4b_1b_2,
\]
which proves~\eqref{eq:cs-working-toric-cubic-general}. The pole argument also proves its independence from all higher jets.

For completeness, the canonical coefficient follows directly from the cap coefficient formula of Proposition~\ref{prop:cs-working-cap-coefficients}. Put $A=(1+\lambda^2)/2$ at the positive boundary and $1/2$ at each cusp. The quadratic coefficient is $1/2$, and the cubic coefficient is
\[
 \frac{A+1/2+(A+6)/4}{4A+6}
       =\frac{5\lambda^2+21}{16(\lambda^2+4)}
       =\frac5{16}+\frac1{16(\lambda^2+4)}.
\]
Dividing the pointed disk coordinate by its derivative does not change these normalized coefficients. Substitute these two values into~\eqref{eq:cs-working-toric-cubic-general}. The terms linear in the fractions cancel, leaving~\eqref{eq:cs-working-toric-cubic-cap}.
\end{proof}

\begin{example}[A sewing one can solve exactly]\label{cs:rational-sewing}
Take \(g(z)=z/(1-z/2)\) on both sides. This is the rational
case of the calculation in \cite{IVPlumbingStudy}. In Erbin's
three-punctured sphere, write \(z_E=(2\beta-w_E)/(2\beta+w_E)\)
for the coordinate at the special puncture, with ordinary markings
\(0,\infty\). His application takes \(\beta\ge(1+\sqrt2)/2\)
\cite[p.~56, (4.12)--(4.14)]{IVErbin}.
The change \(z=1-z_E\) gives \(g(z)=w_E/\beta\), so his sewing
parameter \(q_E\) gives \(t=q_E/\beta^2\) here.

On the first sphere keep \(z\). On the second its continuation is
\[
  z=\frac{t(1/w-1/2)}{1+(t/2)(1/w-1/2)}.
\]
At \(w=\infty,1\) this gives \(-2t/(4-t)\) and \(2t/(4+t)\),
respectively. Subtract the former value and rescale to keep the
first \(1\) fixed. The resulting fourth coordinate is
\[
  \Lambda(t)=\frac{16t}{(4+t)^2}
      =t-\tfrac12t^2+\tfrac3{16}t^3+O(t^4).
\]
Thus our order of the four marks gives the reciprocal of Erbin's
\(Z(q_E)\). Equation~\eqref{eq:cs-working-toric-cubic-general}
indeed gives \(3/16\) with \(\beta_1=\beta_2=1/4\)
\cite[after Theorem~7.2, p.~22]{CSAIConformal2026}.
A canonical one-cap pant has \(\beta_i>5/16\), so this checks
the general calculation while leaving the canonical specialization
a separate step.
\end{example}

\section{Two isotopic cuts on a fixed surface}\label{sec:cs-working-toric-isotopy}

In this section lengths are given in units of \(2\pi\).
Write \(r_{\mathrm n}(\lambda)=r(2\pi\lambda)\) with \(r\)
as in \eqref{eq:cs-working-cap-main-radius}. Thus
\(r_{\mathrm n}(\lambda)\) is the conformal radius of the one-cap pant with boundary length $2\pi\lambda$ and two cusps, capped at $0$ in the normalization $0,1,\infty$. The one-variable radius theorem and its three-puncture extremal disk give an increasing real-analytic bijection
\begin{equation}\label{eq:cs-working-toric-radius-range}
                      r_{\mathrm n}:(0,\infty)\longrightarrow(0,4)
\end{equation}
(Theorem~\ref{thm:cs-working-radius-domain} and Example~\ref{ex:cs-working-radius-slit}). Its inverse is therefore defined at every radius used below. Each full canonical cap has analytic boundary and an embedded coordinate extension to a strictly larger disk, avoiding the other markings; this is the collar enlargement in Lemma~\ref{lem:cs-working-radius-collar}.

\begin{lemma}[A common tensor with different sewn surfaces]\label{lem:cs-working-toric-different-surfaces}
There are a balanced pair of one-cap pants and an unbalanced pair, with the same tensor coefficient $t_*$, whose labeled sewn four-punctured spheres are not isomorphic.
\end{lemma}
\sourcecredit{For the balanced and unbalanced pairs see \citep[Lemma~8.1, p.~26]{CSAIConformal2026}.}

\begin{proof}
\label{lem:cs-working-toric-different-surfaces:proof}

Put
\begin{equation}\label{eq:cs-working-toric-balanced-choice}
       \rho=r_{\mathrm n}(1)^2,\qquad b=r_{\mathrm n}^{-1}\!\left(\frac{r_{\mathrm n}(1)^2}{r_{\mathrm n}(2)}\right).
\end{equation}
Since $r_{\mathrm n}(2)>r_{\mathrm n}(1)>0$, one has $0<b<1$. The pairs $(1,1)$ and $(2,b)$ have the same radius product $\rho$. Let $\Lambda_0$ and $\Lambda_1$ denote their normalized four-point plumbing functions. Theorem~\ref{thm:cs-working-toric-cubic} gives their cubic coefficients
\[
 c_0=\frac{11}{64}+\frac1{64\cdot25}=\frac{69}{400},\qquad
 c_1=\frac{11}{64}+\frac1{64\cdot8(b^2+4)}
                          <\frac{11}{64}+\frac1{2048}.
\]
In particular
\begin{equation}\label{eq:cs-working-toric-coefficient-gap}
                            c_0-c_1>\frac7{51200}>0.
\end{equation}
Thus $\Lambda_0-\Lambda_1$ is not the zero holomorphic function.

For each pair, choose embedded coordinate disks strictly larger than its full caps, still avoiding the other marked points. Lemma~\ref{lem:cs-working-toric-analytic-coordinate} then supplies its plumbing family on a disk of parameter radius strictly greater than $\rho$. The difference is holomorphic on a common disk containing the circle $|t|=\rho$. It vanishes at only finitely many points of that circle. An infinite
set of zeros there would have an accumulation point inside the
common disk, contrary to the identity theorem. Choose $\zeta_*\in S^1$ with
\[
                 \Lambda_0(\rho\zeta_*)\ne\Lambda_1(\rho\zeta_*),
 \qquad t_*=\rho\zeta_*.
\]
An exact choice rule is to enumerate the dyadic roots of unity, in increasing denominator and a fixed order within each denominator, and take the first with this inequality. This specifies a phase by existence. It supplies neither a numerical
value nor a test for exact equality of the two analytic values.

At $|t|=\rho$ the plumbing equation identifies the two original full-cap boundary circles. Proposition~\ref{prop:cs-working-toric-exact-plumbing} identifies the resulting surface with the actual toric sewing of the two bordered cores. The two labeled sewn surfaces have different normalized fourth coordinates and hence are not isomorphic. They nevertheless have the same tensor $t_*$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cs-working-toric-isotopy}]
\label{thm:cs-working-toric-isotopy:proof}

Let $X$ be the unbalanced surface in Lemma~\ref{lem:cs-working-toric-different-surfaces}, and let $C$ be its seam. It is analytic by the extended plumbing collar and essential because each side contains two labeled punctures. Cutting along it recovers the two original bordered pants of lengths $4\pi$ and $2\pi b$. Their canonical caps recover the two normalized three-marked spheres, and their toric pairing recovers tensor $t_*$. This uses the actual cut and its complete cap data.

In the complete hyperbolic metric the free homotopy class of \(C\)
determines a hyperbolic deck transformation up to conjugacy and
orientation. Its axis projects to the unique closed geodesic
\(C_{\rm geo}\) in that class. To see simplicity, straighten the
lifts of \(C\). Disjoint lifts have no alternating endpoints at
infinity, so the resulting axes cannot cross. The simple curve
represents a primitive element, excluding a multiple traversal.
The two simple representatives are isotopic in the punctured
surface. After removal of bigons they can be taken disjoint and
then bound an annulus there. In particular no label changes sides
\cite[Version~5.0, Propositions~1.3, 1.4, 1.6 and~1.10, pp.~25--29 and 35--36]{CSFarbMargalit}.

Cutting along \(C_{\rm geo}\) gives two geodesic pants with the same positive boundary length $2\pi\lambda$. The seam gluing is an arclength isometry, hence a toric identification in their canonical pointed disk coordinates. The second cut therefore lies in the same torically compatible class.

Suppose its normalized raw tensor also equalled $t_*$. The two capped components are again the unique labeled three-pointed spheres, so the comparison of their tangent frames is unambiguous. The tensor norm would give
\[
                         r_{\mathrm n}(\lambda)^2=|t_*|=r_{\mathrm n}(1)^2.
\]
Strict monotonicity forces $\lambda=1$, and the tensor phase is $\zeta_*$. The two normalized pants and their pairing are then precisely the balanced data of Lemma~\ref{lem:cs-working-toric-different-surfaces}. Cutting and regluing would identify $X$ with that balanced labeled sphere, contradicting its different fourth coordinate.

The equal-length construction is indeed the geodesic one. In signed distance and arclength coordinates at a geodesic boundary the metric is
\[
                          du^2+\cosh^2u\,ds^2.
\]
The arclength pairing joins these metrics smoothly across $u=0$. The other ends are complete cusps. Uniqueness of complete hyperbolic uniformization identifies this metric with that of the sewn punctured surface. Thus the contradiction uses the complete-hyperbolic representative claimed in the theorem, and proves
\[
                  q(C_{\rm geo})\ne q(C)=t_*.
\]
\end{proof}

\begin{example}[A second choice of lengths]\label{cs:second-gap}
The first study of cote~67 gives another way to keep the phase
circle inside the analytic domain
\cite[first study, Part~A.1, four-point example]{IVCollarStudies}.
Take \(r_0=r_{\mathrm n}(1/2)/2\), \(R=r_0^2\), and set
\[
 \lambda_0=r_{\mathrm n}^{-1}(r_0),\qquad
 \lambda_2=r_{\mathrm n}^{-1}\bigl(R/r_{\mathrm n}(1)\bigr).
\]
Thus \(0<\lambda_2<\lambda_0<1/2\). The unequal pair
\(U=(1,\lambda_2)\) and the equal pair \(G=(\lambda_0,\lambda_0)\)
have radius product \(R\). Use half the available collar in
logarithmic radius (Lemma~\ref{lem:cs-working-radius-collar}).
With
\[
 a(\lambda)=r_{\mathrm n}(\lambda)
   \exp\!\left(\frac{\arctan(\operatorname{csch}(\pi\lambda))}
                        {2\lambda}\right)
\]
the common parameter disk has radius at least
\(\min\{a(1)a(\lambda_2),a(\lambda_0)^2\}>R\).
For \(h(x)=1/(x^2+4)\) we have
\[
 h(1)h(\lambda_2)<\frac1{20}<\frac{16}{289}<h(\lambda_0)^2.
\]
Hence \(\Delta(c)=\Lambda_U(Rc)-\Lambda_G(Rc)\) satisfies
\[
 [c^3]\Delta=\frac{R^3}{64}
   \bigl(h(1)h(\lambda_2)-h(\lambda_0)^2\bigr)
     <-\frac{31R^3}{369920}.
\]
All but finitely many unit phases work, including \(e^{i/N}\)
for the least positive \(N\) with \(\Delta(e^{i/N})\ne0\).
Indeed the sequence converges to the interior point \(1\).
On the sphere sewn from \(U\) at that phase, equality of the
seam and geodesic tensors would force the equal pair \(G\)
at the same phase, contrary to this choice.
\end{example}

\begin{example}[Noninjectivity on cut objects]\label{ex:cs-working-toric-same-product}
\label{ex:cs-working-toric-same-product:proof}

The ordered radius pairs $(1,1)$ and $(2,1/2)$ both occur by~\eqref{eq:cs-working-toric-radius-range}. With phase one, both give tensor one, while their individually labeled cap radii differ. They are distinct cut objects. This simpler example proves noninjectivity before forgetting the cuts, but makes no assertion that those two particular uncut spheres coincide. The fixed-surface conclusion requires the additional argument of Theorem~\ref{thm:cs-working-toric-isotopy}.
\end{example}

An isomorphism of the two cut objects would have to preserve the two individually
labeled sides and their canonical boundary lengths. Strict
monotonicity of \(r(\ell)\) distinguishes the two first
lengths. The seam in the first example is geodesic. In the
second its two lengths are unequal, so it cannot be geodesic
\citep[first study, A.1, toric noninjectivity]{IVCollarStudies}.

\paragraph{One fiber in two coordinates.}\label{cs:one-seam-differences}
Keep the two pairs of pants and fix \(q=\rho c\), where
\(0<\rho<16\) and \(|c|=1\). Write \(z=\log r_+\) and put
\(\sigma(R)=(r^{-1}(R)/(2\pi))^2\), where \(r^{-1}\)
takes a radius to its boundary length by
Theorem~\ref{thm:cs-working-cap-exact}. Then
\[
  \log(\rho/4)<z<\log4,\qquad
  d=\sigma(e^z)-\sigma(\rho e^{-z}).
\]
The bounded interval in \(z\) gives the whole real line in
\(d\). As \(z\) increases the first term increases and the
second decreases. At each endpoint one of the lengths tends
to infinity while the other tends to the length for radius
\(\rho/4\). The balanced point has both radii \(\sqrt\rho\).

For \(q=1\) the following values from
\citep[Study~033, one-seam example]{IVToricStudy} are rounded
to six decimals. They can be reproduced by solving
\(r(2\pi\sqrt{t+d})r(2\pi\sqrt t)=1\) for \(t>0\) at \(d\ge0\)
using \eqref{eq:cs-working-cap-main-radius}.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(d\) & \(\ell_+\) & \(\ell_-\) & \(r_+\) & \(r_-\)\\
\midrule
0 &  3.805462 & 3.805462 & 1.000000 & 1.000000\\
1 &  6.858923 & 2.750711 & 2.504470 & 0.399286\\
4 & 12.812907 & 2.501385 & 3.523876 & 0.283778\\
\bottomrule
\end{tabular}
\end{center}
Starting from the last row, the deformation reaches the middle
row at \(u=3/4\) and the first at \(u=1\). Reversing the
orientation exchanges the two lengths and the two radii.

One can see the adjustment of the mean already in the elementary
model of \citep[Study~033]{IVToricStudy}. Replace the hyperbolic
potential by
\(S=U_+s_++U_-s_--\log s_+-\log s_-\), with constant \(U_\pm\).
Its Hessian is positive diagonal, and its gradient ranges over
\((-\infty,U_+)\times(-\infty,U_-)\).
For \(a=U_++U_--y>0\) and \(s_\pm=x\pm d/2\), the equation
for the prescribed sum \(y\) becomes
\[
 \frac1{x+d/2}+\frac1{x-d/2}=a,\qquad
 x=\frac{1+\sqrt{1+a^2d^2/4}}{a}.
\]
Only this root exceeds \(|d|/2\). The mean is \(2/a\) at
balance and increases with \(|d|\).

\section{Which cutting data are retained?}\label{sec:cs-working-toric-data}

We distinguish the data needed for analytic sewing, toric sewing, and reconstruction from a geodesic cut.

\paragraph{Two tests on a cut.}\label{cs:stable-cut-data}
On scans~74--75 of \citep{GrothCote67}, one caps each cut
component, pairs the centers at a cut and retains the other centers
as markings. Identifying the paired centers gives nodes. At a
component of genus \(g_v\) count each branch and each remaining
mark once in \(n_v\). Stability requires \(2g_v-2+n_v>0\).
For instance, a cut bounding an unmarked disk would give a rational
component with just one branch. It also leaves no hyperbolic core
on that side. This explains the stable graph hypothesis in the reading
by Claude Opus~5.5 and in \citep[S28]{IVNotesShadows}
and \citep[item~226]{IVTeachingSlits}. The adjective following
\emph{propagation} is uncertain on scan~75. The earlier reference
to a normal propagator on scan~48 and the wording on scan~76
support the reading \emph{normal}
\citep[items~148 and 241]{IVTeachingSlits}. The displayed nonzero
tensor on scan~75 is explicit. Its interpretation as a normal
vector follows from Theorem~\ref{thm:cs-working-local-stable-plumbing}
\citep[S29]{IVNotesShadows}.

Even on a stable graph one must ask how the boundary circles are
identified. A geodesic cut gives equal lengths, and the two
arclength coordinates differ by \(t\mapsto c-t\). Such an analytic
sewing needs no converse theorem for rectifiable curves
\citep[first study, A.3, and second study, A]{IVCollarStudies}.
See Propositions~\ref{prop:cs-working-toric-full-cap-equivalence}
and~\ref{prop:cs-working-smooth-sewing}. Equal lengths alone leave
the following possibility.

\begin{proposition}[An analytic cut without a canonical toric pairing]\label{prop:cs-working-toric-nontoric-cut}
There is an analytic separating cut of a four-punctured sphere whose canonical cap coordinates do not define a pointed-cap antiisomorphism across the seam. Analyticity of the cut alone therefore does not define the raw tensor of Definition~\ref{def:cs-working-toric-pairing}.
More explicitly, for every \(0<\varepsilon<1\), two pants with a
boundary of length \(2\pi\) may be joined in their canonical arclength
coordinates by
\[
 h^-_\varepsilon(e^{it})=\exp\bigl(i(-t-\varepsilon\sin t)\bigr).
\]
The resulting cut is real analytic and its cap pairing is not toric.
\end{proposition}
\begin{proof}
\label{prop:cs-working-toric-nontoric-cut:proof}

The two signs occur in \citep[first study, A.1, and second study, A]{IVCollarStudies}.
For the first see also \citep[analytic separating circle]{IVSurgeryNovember}
and \citep[Proposition~19.1, pp.~50--51]{IVCollarPaper}.
Take two identical pairs of pants, each with two cusps and a geodesic
boundary of length \(2\pi\), and sew their canonical unit circles using
\[
                 h(e^{i\theta})=\exp i(-\theta+\tfrac12\sin\theta).
\]
Its angular derivative is $-1+\tfrac12\cos\theta<0$, so it is a real-analytic orientation-reversing diffeomorphism. It extends to
\[
                    H(w)=w^{-1}\exp((w-w^{-1})/4)
\]
on an annulus about the unit circle. The derivative is nonzero on that circle. Its one-to-one restriction and compactness imply injectivity on a sufficiently thin annulus: otherwise two distinct preimages approaching the circle would either contradict its injectivity there or local invertibility near one limit point. The negative angular derivative exchanges the collar sides, so this extension gives an analytic sewing chart.

Cutting the sewn seam recovers the two original conformal pants and therefore their original canonical caps. A pointed antiholomorphic unit-disk isomorphism has boundary form $w' = c/w$, with constant $c\in S^1$. In the present sewing the product $ww'$ is $\exp(i\sin\theta/2)$, which is not constant. Rotating either cap coordinate changes it by a constant factor and cannot remove that variation. Thus the seam is analytic but its canonical boundary pairing is not toric.

For the full negative-sign family, take
\[
 H^-_\varepsilon(w)=w^{-1}
   \exp\!\left[-\frac{\varepsilon}{2}(w-w^{-1})\right].
\]
Choose \(a>0\) with \(\varepsilon\cosh a<1\). On the convex strip
\(|\operatorname{Re}q|<a\), the function
\(F_\varepsilon(q)=q+\varepsilon\sinh q\) satisfies
\[
 \operatorname{Re}F'_\varepsilon(q)
   =1+\varepsilon\cosh(\operatorname{Re}q)\cos(\operatorname{Im}q)
   \geq1-\varepsilon\cosh a>0.
\]
For two distinct points of the strip, integrate \(F'_\varepsilon\)
along their joining segment; the resulting difference quotient has
positive real part, so it is nonzero. Thus \(F_\varepsilon\) is
injective. The identity
\(F_\varepsilon(q+2\pi i k)=F_\varepsilon(q)+2\pi i k\)
shows that \(H^-_\varepsilon(e^q)=e^{-F_\varepsilon(q)}\) descends
to an injective holomorphic map on \(e^{-a}<|w|<e^a\): equality of
the exponentials lifts to equality of \(F_\varepsilon\) after one
integral translation. Its angular derivative on the circle is
\(-1-\varepsilon\cos t<0\), and its logarithmic radial derivative
is negative there. It therefore exchanges the two collar sides.
This supplies an actual analytic sewing chart. On the circle,
\(wH^-_\varepsilon(w)=e^{-i\varepsilon\sin t}\) is nonconstant,
whereas a toric pairing has constant product.

For comparison with the displayed plus-sign example, let
\(R(w)=-w\) and
\(h^+_\varepsilon(e^{it})=e^{i(-t+\varepsilon\sin t)}\).
Direct substitution gives
\(R\circ h^+_\varepsilon\circ R^{-1}=h^-_\varepsilon\).
Thus the source and target rotations explicitly identify the two
sign conventions; the original example is \(h^+_{1/2}\).
\end{proof}

\paragraph{An analytic cap with a marked center.}\phantomsection\label{cs:analytic-cap}
Scans~62--63 ask for an equivalence between a surface with a
chosen compact boundary component carrying a toric structure
and a surface containing a pointed closed disk. The question
mark beside the rectifiability condition matters
\citep[S13]{IVNotesShadows} \citep[item~115]{IVTeachingSlits}.
Here is the analytic case considered by Claude Opus~5.5.
Take compact bordered Riemann surfaces, allowing empty remaining
boundary, and biholomorphisms preserving the specified data.
Give the chosen boundary a real analytic circle parametrization
reversing its induced orientation, up to rotation of the source.
On the other side require an embedded closed disk with analytic
Jordan boundary in the interior, and a marked point inside it.

Sew in the closed unit disk by the parametrization and mark
zero. Analytic extension in boundary charts identifies collars
on opposite sides of the rim, giving a complex atlas. A change
by rotation extends across the disk fixing zero. Conversely,
delete the open disk and use a centered Riemann map on its
closure. It extends across the rim by reflection and is unique
up to rotation. This recovers the original data both ways.
An isomorphism respecting the boundary structure extends over
the cap by the corresponding rotation. In the other direction
an isomorphism preserving the pointed disk restricts in centered
coordinates to a rotation. Uniqueness on the interior gives
inverse maps on arrows. For rougher boundaries one must specify
which parametrizations can be sewn and the precise uniqueness
required. See Theorem~\ref{cs:circle-welding}.

\paragraph{What a parametrization retains.}\label{cs:rigged-caps}
For comparison, Radnell and Schippers
\citep[Remark~5.8 and Theorem~5.9, p.~24]{IVRadnellSchippers}
pass between puncture coordinates with quasiconformal extensions
and quasisymmetric boundary parametrizations on rigged moduli
spaces. In a coordinate \(\phi\) at a puncture, remove the open
unit disk. The surface left over induces clockwise orientation
on its rim. Thus the parametrization there is \(J\circ\phi\)
with \(J(z)=1/z\). Sewing the parametrized disk back recovers
the coordinate. Their sewing maps on bordered Teichm\"uller and
rigged moduli spaces are holomorphic
\citep[Lemma~6.6, Theorem~6.7 and Corollary~6.8, pp.~36--37]{IVRadnellSchippers}.
Indeed, joining Beltrami coefficients on disjoint pieces is
bounded and complex linear, with the seam negligible. Local
holomorphic sections of the projections lift the data for this
operation and projection takes the answer back down. This argument
takes the parametrizations as input. Selecting canonical caps by
the hyperbolic metric is a further operation. For the metric
equivalence we retain even the embedded domains.

For this form of the inverse on scans~74--82 of
\cite{GrothCote67}, see \citep[both studies, A.1]{IVCollarStudies},
\citep[Chapter~7, geodesic cutting]{IVRibbonSewing} and
\citep[Proposition~19.2, pp.~50--51]{IVCollarPaper}.

\begin{proposition}[The full-cap geodesic equivalence]\label{prop:cs-working-toric-full-cap-equivalence}
For a fixed stable graph, with labeled active external flags allowed, the following groupoids are equivalent: complete finite-area hyperbolic surfaces, possibly with labeled geodesic boundary at the active external flags, equipped with an actual labeled disjoint interior geodesic multicurve of that graph type; and systems of canonically capped normalization components with their full caps at all active flags, equal lengths on paired flags, and toric pairings on those pairs. The external caps are left unpaired and their full embedded domains remain part of the component data. Morphisms preserve the labels, caps and pairings. The equivalence is cutting and canonical capping in one direction, and boundary sewing in the other.
\end{proposition}
\begin{proof}
\label{prop:cs-working-toric-full-cap-equivalence:proof}

A geodesic cut has two banks of the same length. Canonical capping retains the bordered cores as the complements of the full caps, and the original identification is an arclength isometry, hence toric. This defines the forward construction, including its morphisms.

Conversely remove the interiors of the retained full caps and join the equal-length boundaries by their toric pairings. In signed normal distance $r$ the two Fermi metrics become
$dr^2+\cosh^2(r)\,ds^2$ in a single arclength parameter $s$
modulo the common length. Indeed the pairing changes $s$ by
a reflection and a translation, and $\cosh$ is even. The unpaired active boundaries remain geodesic, and all noncompact ends are complete cusps. The sewn metric is complete as a metric on the surface including its boundary. It is the hyperbolic metric with geodesic boundary in its conformal class; uniqueness in the bordered case follows by doubling across that boundary and using uniqueness on the double. Its sewn seams are actual geodesics. Cutting them returns exactly the retained bordered components and their pairings. In the other direction, sewing after cutting returns the original metric and labeled geodesic multicurve. These identifications are canonical. A morphism restricts to the component complements and extends across their canonical caps; conversely compatible component morphisms glue along the retained pairings. The restrictions and extensions are inverse, giving full faithfulness as well as the inverse object constructions.
\end{proof}

\paragraph{Recovering the full caps from numerical data.}
\label{cs:reconstruct-full-caps}
On the geodesic locus one can record the same groupoid using
the marked normalization, the paired tangent tensors and the
external radii in the exact image
\citep[Proposition~11.2 and following discussion, pp.~23--24]{IVCapRecover}.
To see this, take
\[
   y_e=\log |q_e|,\qquad y_l=\log r_l,\qquad c_e=q_e/|q_e|
\]
in local frames. Every paired length agrees with its partner,
so Theorem~\ref{thm:cs-working-toric-fibers} gives the unique
\(s(y,0)\). The lengths \(2\pi\sqrt{s_h(y,0)}\) recover all
the canonical caps by Proposition~\ref{prop:cs-working-grafting-parameterization}.
In their normalized coordinates the pairing is \(w_hw_{h'}=c_e\).
These operations invert the passage to numerical data.

A label-preserving conformal isomorphism respecting the numerical
data carries the reconstructed caps and pairings to their
counterparts by uniqueness and frame equivariance. Conversely,
a morphism of the capped objects respects the numerical data.
Both operations keep the same maps on the marked components,
so they are inverse on morphisms as well.

If an external disk \(\Delta_l\) is prescribed independently,
one must still check \(D_l(s(y,0))=\Delta_l\). The disk recovered
from the data is canonical and a proposed disk of that radius
could be different. With unequal lengths allowed, even canonical
caps can differ at fixed numerical data
\eqref{eq:cs-working-item68-review-sameimage}.
Finally, choosing the geodesic representative of an isotopy
class first is a well-defined operation. Its tensor need not equal
that of a given compatible analytic representative, as
Theorem~\ref{thm:cs-working-toric-isotopy} shows.

\subsection{Which covering remembers a cut?}\label{cs:cut-cover}

The seam and its isotopy class give different moduli problems.
For the second, forget the particular circle and continue its
class along paths of four-pointed spheres. To find the covering
obtained in this way we need the stabilizer of one slope.
It matters which labels one fixes. The two rows on
Grothendieck's scan~51 of cote~67 are particularly
useful here. We read them with the presentations on scan~50
\citep[scans~50--51]{GrothCote67}, following
\citep[notes~54--60]{IVNotesBers} and the reading
by Claude Opus~5.5.

\hispassage{four-labels}

\paragraph{One label and four.}\phantomsection\label{cs:four-labels}%
Use orientation-preserving mapping classes and let $P$ denote
the subgroup fixing each puncture of $S_{0,4}$. Quotienting
$\R^2/\Z^2$ by $x\mapsto-x$ exhibits the sphere with its four
branch points. Label them by $V=(\Z/2)^2$ using half-periods.
By \citet[Version~5.0, Propositions~2.6--2.7,
pp.~58--60]{CSFarbMargalit}, an essential unoriented curve
corresponds to a primitive integral slope up to sign. It lifts
to two parallel curves. The lifts of a mapping class differ by
the deck involution, so the linear part takes values in
$\PSL_2(\Z)$. The kernel consists of translations by $V$ and
linear maps give a section. Thus the group is
$V\rtimes\PSL_2(\Z)$. On the labels the action is
$x\mapsto\bar M x+v$, where the bar denotes reduction modulo two.
The six invertible linear maps permute the three nonzero vectors
faithfully. All six lift, since the elementary shear and the
interchange of axes lift. The affine group therefore gives all
$24$ permutations of the labels. We obtain the two rows
\citep[first study, A.6, four punctures]{IVCollarStudies}
\[
\begin{array}{ccccccccc}
1&\longrightarrow&P&\longrightarrow&V\rtimes\PSL_2(\Z)&\longrightarrow&
 \mathfrak S_4&\longrightarrow&1\\
 &&\Vert&&\downarrow&&\downarrow\\
1&\longrightarrow&P&\longrightarrow&\PSL_2(\Z)&\longrightarrow&
 \mathfrak S_3&\longrightarrow&1.
\end{array}
\]
The right vertical arrow forgets translations. Equivalently it records
the permutation of the three partitions into two pairs. The
stabilizer of the label $0$ projects isomorphically to the lower
middle group. Fixing every label additionally forces
$\bar M=I$, so $P=\Gamma(2)/\{\pm I\}$.

\paragraph{Why the kernel is free.}\phantomsection\label{cs:push-label}%
The forgetful diagram lower on scan~51 needs the following
conventions \citep[N60]{IVNotesBers}. Mark a point $p$ on
$S=S_{g,n-1}$, with $2g-2+(n-1)>0$. The middle group fixes
$p$ and may permute the other punctures. Birman's exact sequence is
\[
 1\longrightarrow\pi_1(S,p)\longrightarrow
 \operatorname{Mod}(S,p)\longrightarrow
 \operatorname{Mod}(S)\longrightarrow1.
\]
See \citet[Theorem~4.6 and following remarks,
pp.~102--105]{CSFarbMargalit}. For the evaluation construction
in the closed-surface setting see \citet[Theorem~4.1 and
Corollary~4.1.1, pp.~151--152]{IVBirman1974}, as cited in
\citet[first study, A.6, Birman sequence]{IVCollarStudies}.
Evaluation at $p$ makes the homeomorphism group a fiber bundle
over $S$. Local sections move $p$ inside a coordinate disk.
The boundary map pushes the point around a loop. The preceding
map on fundamental groups has central image, since applying a
loop of homeomorphisms to a based loop sweeps out a square
whose boundary gives the commutator with the evaluation loop. The center of $\pi_1(S)$ is
trivial here. For a punctured surface this is the center of a
nonabelian free group. For a closed hyperbolic surface a central
deck transformation must preserve the ends of every hyperbolic
axis, hence is the identity. This proves injectivity. Exactness
at the other terms follows from the same bundle and connectedness
of $S$. For a surface with boundary use an interior point and fix
the boundary pointwise. Evaluation has the same local sections
over the interior, which is homotopy equivalent to the surface.
Its fundamental group is again free of rank at least two under
the negative Euler characteristic hypothesis. In the absence
of a boundary the argument also allows orientation reversal.
In either case it restricts to the pure groups, since a point
push fixes the other punctures \citep[second study, A.6,
point pushing]{IVCollarStudies}.

With three punctures on the sphere the pure group downstairs
is trivial \citep[Proposition~2.3, p.~52]{CSFarbMargalit}, so
$P\simeq\pi_1(S_{0,3})\simeq F_2$. On a closed torus translations
lift every loop and point pushing is trivial. Since the linear representatives fix the origin,
forgetting that point gives an isomorphism of the two torus
groups \citep[Theorem~2.5 and the following discussion]{CSFarbMargalit}.
On the twice-punctured
sphere both pure groups are trivial on adding one point, though
the fiber has fundamental group $\Z$. Compare the stable range
in the universal curve on cote~140-2, scan~188 \citep{IVLMModular}.

\noindent\phantomsection\label{cs:prime-mark}%
Thus $+!$ in the first identity on scan~51 is consistent with
the pure group. The next comparison carries $+{}^{\prime}$ in the
transcription. The earlier reading also allows an oblique stroke
\citep[051.04]{IVK67Groups}. The group fixing one label gives the
displayed projective modular group, as does quotienting the full
group by $V$. Reading both superscripts as pure would identify
a free group with a group containing torsion. Likewise the index
$(0,1)$ as transcribed is retained in the extract. The modular
calculation requires the once-marked torus $(1,1)$ of scan~50
as in \citep[N56]{IVNotesBers}, the reading by Claude Opus~5.5
and \citep[scan~51, R5]{IVK67Groups}. For Grothendieck's comparison
using the action on the thrice-punctured sphere, see cote~140-2,
scans~536--537, (7), and cote~140-3, scans~9--10, (15)--(17)
\citep{IVLMModular}. The primed group in (7) includes the
permutation action. The choice of paths there affects the
identification by inner automorphisms.

\begin{proposition}[A cut-class moduli component is not an algebraic curve]\label{prop:cs-working-toric-cut-class-moduli}
Give the moduli of individually labeled four-punctured spheres
with an unoriented essential cut isotopy class the complex structure
for which forgetting the cut is locally biholomorphic. Each connected
component is a punctured disk. It is not the analytification of
a smooth separated finite-type complex algebraic curve.
\end{proposition}
\begin{proof}
\label{prop:cs-working-toric-cut-class-moduli:proof}

Use the four-point calculation of
\citet[first study, A.1, algebraicity]{IVCollarStudies} and
\citet[Chapter~7, cut-class moduli]{IVRibbonSewing}.
The double cover branched over the four points has genus one by
Riemann--Hurwitz. Choose one ramification point as origin.
The other three are the nonzero points of order two. A marking
gives a homology basis up to simultaneous sign. The ambiguity
does not change the ratio $u\in\HH$ of the periods. Conversely
$\C/(\Z+u\Z)$ modulo inversion gives the marked sphere. For the
marked identification, the two lifts differ by inversion, and
the \hyperref[cs:four-labels]{pure action} on bases modulo sign
is faithful. Every compatible change of basis is realized by a
linear map. This gives the identification with $\HH$, using the
torus parametrization of \citet[Example~2.3, p.~12]{CSHubbardKoch}.
It is holomorphic in both directions. Locally put the branch
points at $0,1,\lambda,\infty$. Integrating $dx/y$ on transported
cycles of $y^2=x(x-1)(x-\lambda)$ gives holomorphic periods
with nonzero first period. Conversely, quotient the holomorphic
family of marked tori by inversion.

\noindent\phantomsection\label{cs:period-two}%
Choose a basis in which the lifted slope is $\pm(1,0)$.
A primitive first column preserving this line is $\pm(1,0)^t$.
The determinant and the labels now give precisely the stabilizer
\[
  \left\{\pm\begin{pmatrix}1&2k\\0&1\end{pmatrix}:k\in\Z\right\}
  \quad\text{modulo simultaneous sign}.
\]
A twist about the cut lifts to one twist on each of the two
parallel lifts. The resulting shear has step two. A shear of
step one would exchange two labels. Since an automorphism of
the sphere fixing all four points is trivial, the component is
exactly $\HH/\langle u\mapsto u+2\rangle$. This is
$\mathcal C$ of \eqref{eq:cs-working-cap-complex-domain}.
The function $e^{\pi i u}$ identifies it with the punctured
unit disk. Compare the period-one torus quotient of
\citet[Example~7.2, pp.~25--26]{CSHubbardKoch}.

A smooth separated finite-type curve over $\C$ has a smooth
projective compactification with finite complement
\citep[Remark~33.43.9, Tag~0H1F]{CSStacks}. The complement here
would have $k>0$ points by noncompactness. In genus $g$, cutting
the punctured surface into a polygon or eliminating one peripheral
generator gives a free fundamental group of rank $2g+k-1$.
It has to be infinite cyclic, hence $g=0$ and $k=2$. This gives
$\C^\times$, whose universal cover $\C$ cannot be biholomorphic
to $\HH$ by Liouville's theorem.
\end{proof}

In the corresponding one-node stratum the two labeled
three-pointed spheres are rigid and have trivial automorphism
groups. Their nonzero tangent tensors form $\C^\times$ after
frames are chosen. The preceding obstruction concerns the
complex structure of the source. It leaves open holomorphicity
of any particular map into this larger target. That question
for the radial map required
Theorem~\ref{thm:cs-working-cap-nonholomorphic}.

\paragraph{Slopes, partitions and orientations.}\phantomsection\label{cs:primitive-slope}%
For the quotient on scan~51 compare
\citet[N58--59]{IVNotesBers} and
\citet[first study, A.6, projective line and loops]{IVCollarStudies}.
A rational line has a primitive integral generator unique up to
sign. B\'ezout completes it to a unimodular basis. The spans of these columns are
exactly the rank-one direct summands of $\Z^2$, and the
stabilizer of the first one is
$B_\infty=\{\pm\left(\begin{smallmatrix}1&m\\0&1\end{smallmatrix}\right):
m\in\Z\}$. This gives the identifications of sets
\[
 \operatorname{SL}_2(\Z)/B_\infty\simeq
 \mathbf P^1(\Z)\simeq\mathbf P^1(\mathbb Q).
\]
Reduction modulo two gives one of the directions $(1,0),(0,1),(1,1)$.
Each has the indicated integral lift. Two primitive columns with
the same reduction admit completions agreeing modulo two, since
one can add the first column to the second. Thus the fibers
are precisely the pure orbits. For a horizontal lift the two
pairs of branch points are the two cosets of the horizontal
direction in $V$. Change of basis gives the same description
for every slope. This explains the three components, one for
each partition, and why the partition alone does not specify
a cut on a marked sphere.

With paths to the boundary chosen compatibly, write the two
pants relations as $\ell_0\ell_1 c=1$ and
$c'\ell_2\ell_3=1$. The induced orientations give $c'=c^{-1}$,
hence $\ell_0\ell_1\ell_2\ell_3=1$. To use the equality of
seam loops written on scan~51, orient both copies in the same
direction on the sewn circle and invert one occurrence in the
two relations. For the check in \citet[four-point comparison]{IVSections31},
keep the outside generators fixed. Imposing
$c'=c$ in both positively oriented relations would instead give
$c^2=1$ from the four-loop product. Already in the abelianization
$c$ is the negative of the sum of two independent peripheral
classes. The last three-loop relation begins with
$\ell'_\infty$ in the text used here. An earlier reading allows
$\ell'_0$ \citep[051.10]{IVK67Groups}. The orientation test uses
the identity of the common seam, independently of its name.

\subsection{The sign in the modular quotient}\label{cs:cut-sign}
Readers going directly to welding may pass to the
\hyperref[cs:cut-banks]{section on folded slits}. The unfinished
denominator on scan~51 concerns the sign lost on passing to
the projective action. We give one reconstruction, using
the reflections of scan~50, the signed generators in
\emph{La Longue Marche} and the calculation of
\citet[first study, A.6]{IVCollarStudies}. See
\citet[notes~55--57]{IVNotesBers} for the distinction between
the matrix check and the interpretation of the blank.

\hispassage{three-reflections}

\paragraph{Integral lifts.}\phantomsection\label{cs:integral-reflections}%
For the oriented and extended once-punctured torus groups take
the actions on homology. The former gives $\operatorname{SL}_2(\Z)$
\citep[Version~5.0, pp.~55--58]{CSFarbMargalit}, and a linear
reflection supplies the other determinant. Use the matrices
\[
 A=\begin{pmatrix}-1&0\\0&1\end{pmatrix},\qquad
 B=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 C=\begin{pmatrix}-1&1\\0&1\end{pmatrix}
\]
in the order $r_\infty,r_0,r_1$ of cote~140-4, scan~236,
(29) \citep{IVLMModular}. In the numbering of cote~67,
take $r_1=A,\ r_2=B,\ r_3=-ACA$ \citep[N55]{IVNotesBers}.
They are involutions with products
\[
 \sigma=r_1r_2=\begin{pmatrix}0&-1\\1&0\end{pmatrix},
 \qquad
 \rho=r_2r_3=\begin{pmatrix}0&-1\\1&1\end{pmatrix},
 \qquad \sigma^2=\rho^3=-I.
\]
To see that these give a presentation, $\sigma^{-1}\rho$ is
the elementary upper shear, so the two matrices generate by
the Euclidean algorithm. Their projective images generate the
free product $C_2*C_3$ \citep[Theorems~1.1 and C.1, pp.~1, 17--19]{KeithConradSL2ZC6}.
See also \citet[Remark~2.14]{MilneModularFunctions131C6} for
the presentation used in \citep[second study, A.6, matrix
presentations]{IVCollarStudies}.
In the abstract group with $\sigma^2=\rho^3$ and $\rho^6=1$,
the common power is central of order at most two. Killing it
gives just that free product, and its matrix image $-I$ has
order two. This proves the claimed presentation of the
determinant-one group. Adjoining $r_2$ with $r_2^2=1$ and
$r_2\sigma r_2=\sigma^{-1},\ r_2\rho r_2=\rho^{-1}$
gives the split extension by the determinant. Substituting
$r_1=\sigma r_2$, $r_3=r_2\rho$ gives precisely the
involution relations together with
$(r_1r_2)^2=(r_2r_3)^3$ and $(r_1r_2)^4=1$.
Equivalently the two dihedral groups of orders eight and
twelve are amalgamated over $\langle r_2,-I\rangle$,
as in the description by Claude Opus~5.5.

\paragraph{Counting the free generators again.}\phantomsection\label{cs:cut-tree}%
One can see the same rank two as in the
\hyperref[cs:push-label]{point-pushing argument} using just these
rotations \citep[second study, A.6, four punctures]{IVCollarStudies}.
In $G=C_2*C_3$, join $gC_2$ to $gC_3$ by an edge for every $g$.
Generation makes the graph connected and a reduced circuit would
give a nonempty alternating word equal to the identity. Thus it is
a tree. Reduction modulo two embeds the two factors, with images
a transposition and a three-cycle. Its kernel $P$ meets every
conjugate of either factor trivially, so acts freely on this tree.
The quotient has six edges, three vertices of one kind and two of
the other. Contracting a spanning tree leaves $6-5+1=2$ loops.
The deck group of the universal covering is therefore free on two
generators.

\paragraph{A possible denominator.}\phantomsection\label{cs:signed-denominator}%
Modulo four, the kernel of reduction modulo two consists
of $I+2X$ with $\operatorname{tr}X=0$ over $\mathbf F_2$.
The determinant formula gives this condition and multiplication
adds the $X$'s. The eight matrices split as a product of the
scalar signs with the group
\[
 W=\{I+2X:X\in\langle I+E_{12},I+E_{21}\rangle_{\mathbf F_2}\}.
\]
Indeed this plane misses $I$. Conjugation by the interchange
of the axes exchanges its generators. The upper shear fixes
the first and sends the second to their sum, so $W$ is normal.
In the notation of \citet[subsection on the subgroup of index
twelve]{IVMarche16}, the rotation there is $A\rho A$ and the
matrix $\sigma$ is unchanged. The two generators
$-\left(\begin{smallmatrix}1&-2\\0&1\end{smallmatrix}\right)$ and
$-\left(\begin{smallmatrix}1&0\\2&1\end{smallmatrix}\right)$ of
that calculation reduce to the generators of $W$. Compare
cote~140-4, scan~33, margin, and scan~66, (117)(a)--(b)
\citep{IVLMModular}. The minus signs select the complement.

Reduction of the integral group onto $\operatorname{SL}_2(\Z/4)$
is surjective. A unimodular column has a unit entry, so interchange
and shear operations clear the other entry. The remaining unit
is $\pm1$, handled by the central sign. Thus the group modulo
four has order $6\cdot8=48$. The inverse image $K$ of $W$ in
$\operatorname{SL}_2(\Z)$ complements the signs in $\Gamma(2)$
and maps isomorphically to $P$. The quotient by $K$ has order
twelve. In it the images $s,r$ of $\sigma,\rho$ satisfy
\[
 r^6=1,\qquad s^2=r^3,\qquad srs^{-1}=r^{-1}.
\]
For the last equality,
$\sigma\rho\sigma^{-1}\rho=\left(\begin{smallmatrix}-1&-2\\0&-1\end{smallmatrix}\right)$
reduces to the first generator of $W$.
The relations leave at most the twelve words $r^i s^j$ with
$0\le i<6$ and $0\le j<2$. The order calculation forces them
to be distinct. This gives the binary dihedral group of order
twelve. Quotienting by $r^3$ gives $\mathfrak S_3$.
Thus the line with an unfinished denominator admits an exact
sequence with kernel $F_2$ and this group of order twelve as
quotient. The ordinary reduction to $\mathfrak S_3$ has
$-I$ in its kernel. The other manuscript supplies a mathematical
model for the missing denominator. It cannot settle the reading
of the unfinished line.

\subsection{Which moves give a presentation?}\label{cs:three-presentations}

The reflections furnish only the third of the three pictures on
cote~67, scan~50. In the first picture Grothendieck cuts a
surface into pairs of pants. In the second he allows a larger
collection of pieces, their own automorphisms and paths from one
assembly to another \citep[scan~50]{GrothCote67}
\citep[N53--54]{IVNotesBers}. To see the difference, sew two
pairs of pants along one circle. Erasing that cut leaves one
sphere with four holes. If the pieces must have at most three
holes, one can instead \emph{replace} the cut. Erasure followed by
a new cut becomes a single change of association.

\paragraph{Paths of markings.}\phantomsection\label{cs:marking-paths}%
Use the conventions of \citet[Definition~2.1, Sections~3--5]{IVBakalovKirillov}.
The surface is compact and oriented, with one distinguished
point on each boundary circle. A marking includes cuts and
markings of the resulting genus-zero pieces. Thus even a fixed
system of circles can have many markings. In the large complex
one allows rotations $Z$, removal of a cut $F$, braiding $B$
and the genus-one change $S$, with the compatibility data of
the marked pieces. One may glue these moves into a larger
surface. Their Theorem~4.24 gives connectedness and simple
connectedness on attaching the relations of Sections~4.7
and~4.22. The proof projects to cut systems. It treats moves at
fixed cuts in the fibers, compares different lifts of an edge
and lifts each defining cycle to a contractible loop
\citep[Proposition~6.2 and Section~7]{IVBakalovKirillov}.

In the smaller complex the allowed genus-zero pieces have at
most three holes. Cylinders, disks and spheres are allowed as
well as pants. One keeps $F$ only where the result is allowed,
and adds the move $A$ on the four-holed sphere just described.
In the larger complex this path has the form $F_{c'}^{-1}F_c$
with the rightmost operation first. The same two connectivity
conclusions hold with the relations of Section~5
\citep[Theorem~5.1, pp.~17--19, Figure~20]{IVBakalovKirillov}. One subdivides the larger pieces. The relations
between subdivisions make the replacement of an edge by a path
independent of the choice up to homotopy.

The cut systems of \citet[Theorem~1.1, pp.~221--223]{IVHatcherThurston}
are different. On a closed oriented genus-$g$ surface they
consist of $g$ circles leaving a connected sphere with $2g$
holes. Replace one by a circle meeting it once and disjoint
from the others. Their complex is connected and simply
connected with the triangles, squares and pentagons of
types~I--III. For instance, in genus two the initial two
cuts leave a four-holed sphere. One more cut separates that
piece into pants.

\paragraph{Recovering the group.}\phantomsection\label{cs:action-paths}%
The edges and two-cells in each description present the
groupoid of paths between the corresponding markings or cut
systems. Indeed, paths can be taken along edges, and each
homotopy is generated by canceling inverse edges and using
the attaching loops. There is exactly one path class between
any two objects. Where, then, is the mapping class group?

Keep its action, as in \citet[Remark~4.3]{IVBakalovKirillov}
and \citet[both studies, A.6, presentations]{IVCollarStudies}.
At a marking $M$, take pairs $(g,[p])$ where $g$ is a mapping
class and $p$ runs from $M$ to $gM$. In the product
\[
 (g,[p])(h,[q])=(gh,[p*(gq)])
\]
the path on the right first follows $p$. Projection onto $g$
is a group isomorphism by existence and uniqueness of the path
class. In particular an element fixing $M$ can occur with the
constant path. A description by representatives of the orbits
must retain these stabilizers and their action on the moves.
For a connected marked surface in the sense above, a mapping
class preserving the marking and a specified boundary component
is trivial \citep[Theorem~3.7]{IVBakalovKirillov}.
Capping is a separate operation. For a boundary circle fixed
pointwise, capping by a disk with one marked point maps onto
the group fixing that point. The kernel is generated by the
twist around the circle \citep[Proposition~3.19, pp.~89--90]{CSFarbMargalit}.
An unmarked disk gives a different question.

\paragraph{How many reflections?}\phantomsection\label{cs:marked-reflections}%
For a closed orientable surface of genus $g\ge1$ with no
marks, \citet[Theorem~3.1, pp.~405--406]{IVStukow} gives
three orientation-reversing involutions generating the extended
mapping class group. In genus at least two he takes an
involution $e$ reversing both a rotation $m$ and the sense of
a twist $t$. Then $e,em,et$ are involutions and their products
recover $m,t$. These generate the orientation-preserving group
by the two-generator theorem of \citet[Section~3, Theorem~5
and its closed-surface consequence]{IVKorkmaz}. In genus one
we have the full \hyperref[cs:integral-reflections]{matrix presentation}.

For a finite set of marked points on a closed orientable
surface there is still a finite presentation on
orientation-reversing involutions, without this count
\citep[second study, A.6, reflection generators]{IVCollarStudies}.
Here are the details. For the pure group take finitely many
twists. To allow permutations add half twists on disks each
containing two marks \citep[Theorems~4.9, 4.11 and
Corollary~4.15]{CSFarbMargalit}. Each generator $x$ admits
its own reflection $a$ with $axa=x^{-1}$. For a twist, cut
along its circle. Model each component by a sphere with handles
placed symmetrically across a plane, with the new boundary
circles centered on the plane and all marks on the fixed arcs.
Match the two boundary circles by an orientation-reversing map
intertwining their reflections. This works also when both
circles belong to one component. The classification of surfaces
with marked points identifies the resulting pair of surface
and curve with the given one. Reflection preserves the curve
and reverses the sense of twisting. For a half twist place both
points on a diameter and extend reflection across that diameter
by a matching reflection of the complement. It reverses the
half rotation. Now $a$ and $xa$ are involutions with product
$(xa)a=x$.

To see completeness of the presentation argument, start with
finite presentability of the oriented group
\citep[Theorem~5.7, pp.~143--145]{CSFarbMargalit}. For the pure
group one can also use its finite index. Adjoin a reflection
$r$ fixing all marks, its square relation and its conjugation
relations on the old generators. These relations reduce every
word to $w$ or $wr$ with $w$ in the oriented generators.
Orientation distinguishes the two cases, so the relations
suffice. Adjoin symbols for the chosen involutions, equate them
to their words in this presentation, and express each old
generator by the corresponding product of two involutions.
Eliminating the old generators leaves a finite presentation.
The same substitutions work with Stukow's three generators in
the unmarked case \citep[first study, A.6, presentations]{IVCollarStudies}.
This existence argument gives no short list of relators.
A nonempty boundary fixed pointwise prevents this construction,
since reversing the orientation also reverses the induced
orientation of every invariant boundary circle.

The arithmetic question on scan~50 is stronger. One must
specify which base points accompany the markings and how
arithmetic acts on paths between them. The connectivity
theorems alone cannot specify those actions
\citep[claim~166, problem~117]{IVTeachingSlits}.

\subsection{Arithmetic of the moves}\label{cs:quilt-moves}

Move a fourth point from $0$ towards $1$ on a sphere with
$0,1,\infty$ distinguished. The open interval gives a path.
To speak of its Galois conjugate we must also say how the
fourth point leaves $0$ and arrives at $1$. Give the first
point the tangent $+1$ and the second the tangent $-1$ in the
coordinate $x$. Both choices are rational. Complex conjugation
fixes the path and reverses the positive circuits at its ends.
This one example separates three pieces of the answer to
Grothendieck's question on scan~50
\citep[N53]{IVNotesBers} \citep[second study, A.6, arithmetic
presentations]{IVCollarStudies}. We need paths, local rotations
and a choice of real structure.

\paragraph{The four-holed sphere and the one-holed torus.}%
\phantomsection\label{cs:quilt-fusing}%
Take the stack $\mathcal M_{g,n}$ of smooth curves with ordered
marks, $2g-2+n>0$. Use the geometric profinite fundamental
groupoid, with the integral tangential base points in
\citet[Sections 3--4, pp.~55--59]{IVIchiMoves} and
\citet[Theorems 2--3]{IVIchiNumber}. At a maximally degenerate
curve each node has a smoothing parameter. The choice includes
the directions in these parameters. A useful picture is a
\emph{quilt}. Seams divide each pair of pants into two hexagons,
with the two vertices on each cut matching across it
\citep[p.~22]{IVNSQuilts}. The picture specifies more than
the dual graph. Ichikawa's construction supplies the arithmetic
coordinates. For instance, on opening one edge between two
tripods it uses the cross-ratio $x$ on the resulting four-point
component. In the case of four distinct incident edges, the
other parameters at that component involve division of their smoothing
parameters by $x(1-x),x,1-x,1$, respectively, in the order
of his p.~56. Choose the signs there, with product $+1$
around each cycle. One varies $x$ keeping the adjusted
parameters fixed.

Write $G_{\mathbb Q}=\operatorname{Gal}(\overline{\mathbb Q}/\mathbb Q)$
and concatenate paths from left to right. We use the following
local action formulas as theorems of Ichikawa, in the form given
in his accounts just cited. For $\sigma\in G_{\mathbb Q}$ and the
interval path $p$ above, write
\[
 f_\sigma(\alpha,\beta)=\sigma(p)p^{-1},
\]
where $\alpha$ is the positive circuit at $0$ and $\beta$ the
one at $1$ transported back along $p$. These generate the
free profinite group on two generators. For the corresponding
fusing path $q$ of the whole curve,
\[
 \sigma(q)= f_\sigma(\delta_1,\delta_2)\,q .
\]
Here the two circuits induce the local Dehn twists
$\delta_1,\delta_2$ \citep[Theorem~3, p.~58]{IVIchiMoves}.
Thus it is the \emph{difference} of two paths with the same
ends that gives the word in twists. The formula includes
the choice of access to the second circuit.

A loop edge calls for the simple move $s$. In this case retain
a nonzero tangent at the mark of the elliptic curve. For the
path $r$ in that problem and the homomorphism $\iota$ of
\citet[Section 4.2, Theorem~4]{IVIchiMoves},
\[
 s=\iota(r),\qquad \sigma(s)=\iota(\sigma(r)).
\]
Already topologically, forgetting the tangent gives an
extension of $\mathrm{SL}_2(\mathbb Z)$ by an infinite cyclic
group. A turn of the tangent gives the boundary twist, central
because the boundary is fixed. Passing straight to the
\hyperref[cs:integral-reflections]{two integral matrices}
would discard this turn.

Write $\chi$ for the cyclotomic character, so that
$\sigma(\zeta_m)=\zeta_m^{\chi(\sigma)}$ on roots of unity.
The local twist $D$ goes to $D^{\chi(\sigma)}$. On an
$m$-th root of a smoothing parameter a positive circuit acts
by $\zeta_m$, which gives the formula at every level. For a
local positive half-turn $b$ with $b^2=D$ the rule of
\citet[Section 4.3]{IVIchiMoves} reads
\[
 \sigma(b)=D^{(\chi(\sigma)-1)/2} b .
\]
When it changes the tangential object, the square means two
successive positive half-turns. Indeed continuation from a
positive to a negative parameter uses $\zeta_{2m}$ on the
root, and the ratio after applying $\sigma$ is
$\zeta_m^{(\chi(\sigma)-1)/2}$. The exponent is integral in
$\widehat{\mathbb Z}$ because $\chi(\sigma)$ is a unit.
An exchange of labels must likewise retain its endpoints.
A half-turn need not be a loop in a pure group.

Ichikawa's generators (pp.~57--58) are the fusing and simple
moves and the local twists and half-twists. Thus the formulas
on them determine the action by composition and continuity.
They respect the relations because they describe the Galois
action on the paths themselves. This last assertion uses the
arithmetic realization. The
\hyperref[cs:action-paths]{topological argument with markings}
alone provides no such realization.

\paragraph{Changing the quilt.}\phantomsection\label{cs:quilt-change}%
Suppose $a$ joins rational tangential objects $x,y$.
Identify loops at $y$ with loops at $x$ by $u\mapsto aua^{-1}$.
The action at $y$ transported to $x$ then differs from the one
at $x$ by conjugation by $a\,\sigma(a)^{-1}$. Indeed this
conjugation takes $\sigma(a)\sigma(u)\sigma(a)^{-1}$ to
$a\sigma(u)a^{-1}$. We obtain the same outer action. There is
no reason for the correcting element to be independent of
$\sigma$.

One can also compute in the completed pure mapping class
groups. We give the rule of Nakamura and Schneps
\citep[Theorems 1.2--1.4, Propositions 8.1 and 9.1]{IVNSQuilts},
with the comparison in \citet{IVMarcheQuilts}.
Their subgroup $\mathrm I\!\Gamma$ of the profinite
Grothendieck--Teichm\"uller group $\widehat{\mathrm{GT}}$
is defined by two further relations, (III$'$) and (IV).
Write $F=(\lambda,f)$, with $\lambda$ the unit giving the
power on twists and $f$ in the closed commutator subgroup of
the free profinite group on two generators. The subgroup contains the
image of $G_{\mathbb Q}$
\citep[Definition~1.1 and Theorem~1.2]{IVNSQuilts}.
For $F=(\lambda,f)$ in this group use a quilt $Q$ and a chain of
elementary moves to a decomposition containing a given cut $e$.
Multiply the words of the successive moves, carrying the quilt
along at each step. Write $h$ for this product in the order of
their (7.3). The action at $Q$ takes the positive twist $D_e$ to
\[
 hD_e^\lambda h^{-1}.
\]
Proposition~8.1 removes dependence on the chain for this
conjugated twist. Proposition~9.1 checks that the assignment on
twists extends to an automorphism. In particular, if $e$ is
already present, one can take $h=1$.

To compare $Q$ with a second quilt $Q'$ at the end of the chain,
let $N_d$ count the signed half-turns needed to match the
transported seams to the new ones at the final circles $d$,
boundary circles included. In the convention of
\citet[(10.1)--(10.4), pp.~42--43]{IVNSQuilts}, the move
correction comes first, then the seam correction. Thus
\[
 \rho_{Q'}(F)=
 \operatorname{Inn}\!\left(
 \left(\prod_d D_d^{-N_d(\lambda-1)/2}\right)h^{-1}
 \right)\circ\rho_Q(F).
\]
The product over $d$ is insensitive to the ordering by
disjointness. The factors of $h$ need not commute.
On $G_{\mathbb Q}$ one has $\lambda=\chi(\sigma)$.
For a connected subsurface made up of pants of the decomposition,
use the induced quilt. The moves for its twists can be made
inside it. This proves compatibility on the image of the
homomorphism of completed groups, without assuming that
homomorphism injective. Filling boundary circles with marked
disks also respects the action, since the closed subgroup
generated by the corresponding boundary twists is the kernel
and each twist there goes to its $\lambda$-th power.
These statements use the boundary and marking conventions of
the cited theorems.

\paragraph{How large is the acting group?}\phantomsection\label{cs:quilt-domain}%
For this construction one can take every
$F\in\widehat{\mathrm{GT}}$. Indeed, Theorems~1 and~20 of
\citet[pp.~2, 8--11 and 17--18]{IVQuiltRelations}
give (IV) in the profinite three-strand braid group and
(III$'$) in the profinite mapping class group of the sphere
with five marks, allowing permutations. Thus
$\mathrm I\!\Gamma=\widehat{\mathrm{GT}}$ by the very definition.
For (IV) the passage back from the modular group to braids
matters. In the notation of Propositions~10--11 of that paper,
$u,v$ are consecutive braid generators. After comparison modulo
the full twist $(uv)^3$, a central power remains to be determined.
With $\rho=\rho_2(F)$ extending the Kummer cocycle of the roots
of two, their relation reads
\[
 f(u,v^4)=v^{8\rho} f(u^2,v^2)\,u^{4\rho}(uv)^{-6\rho}.
\]
Indeed, if the last factor is $(uv)^{3e}$, apply the character
of $\langle u,v^2\rangle$ sending $u$ to $1$ and $v^2$ to $0$.
It kills each value of $f$ and sends $(uv)^3=(uv^2)^2$ to $2$.
Thus $0=4\rho+2e$, which determines $e$ even in
$\widehat{\mathbb Z}$.
Corollary~21 of the same paper, pp.~18--19, applies the
action theorems of Nakamura and Schneps to this equality.
Both the change of quilt and the compatibility on the images
above hold for the full group.

Why does forgetting a point suffice in the five-point argument?
Label the marks cyclically and let $\tau_1,\tau_2,\tau_3$
exchange consecutive marks by half twists. Write $x_{ij}$ for
the twist about two adjacent marks and take $g$ as in
\citet[Theorem~1.1]{IVNSQuilts}, so that
$f(x,y)=g(y,x)^{-1}g(x,y)$. Relation (III$'$) is
\[
 f(\tau_1\tau_3,\tau_2^2)
 =g(x_{45},x_{51})f(x_{12},x_{23})f(x_{34},x_{45}).
\]
In the proof of Theorem~20 the two sides are pure and commute
with the half turn reversing the order of the first four marks.
For the right side, the inverse of its conjugate times the
original word is a cyclic permutation of the pentagon product.
Take the centralizer of that involution in the discrete group, and
write $N$ for its pure part. The centralizer theorem of
Boggi and Zalesskii
\citep[Theorem~A(iii) at $p=2$ and \S6.1]{IVBoggiZalesskii}
puts both sides in the closure of $N$, since the pure subgroup
is open in the completion. Here the unmarked sphere has trivial
mapping class group, so the marked group is among the groups
of their \S6.1. It is residually finite, good and of finite virtual
cohomological type. The pure subgroup is an
extension of a free group of rank two by one of rank three.

On the stabilizer of the fifth mark, forget it and divide by the normal
four-group on the other four. The four-group meets the pure
group trivially. A kernel element in $N$ would thus push the fifth
point around a loop fixed by the half turn. In the orbifold
group $C_2*C_2*\mathbb Z$ of the quotient of the four-punctured
sphere, the half turn generates one of the order-two factors
up to conjugacy. Its centralizer is that factor and meets the
loop group trivially. This proves injectivity on $N$.
The image of $N$ has finite index in the modular group. In the free
pure subgroup on $x=u^2$, $y=v^2$ it contains $x^2,y,xyx^{-1}$.
Indeed, writing $b=\tau_1\tau_3$, take the images of
$b^2,\tau_2^2,b\tau_2^2b^{-1}$. These three images generate
the kernel of parity in $x$ by rewriting with coset representatives
$1,x$. Hence every finite-index subgroup of $N$ is
cut out by a finite-index subgroup of the target. Since the
stabilizer itself has finite index, the map remains injective
on the closure of $N$. The half twists map to $u,v,u$ modulo
the center, so $x_{45}$ and $x_{51}$ die and both sides reduce
to $f(x,y)$
\citep[Theorem~20, steps 1--4]{IVQuiltRelations}.
This injectivity is specific to the centralizer argument.
The subsurface assertion above requires only equivariance.

The quilt argument alone does not answer the Galois question \citep[E.24]{IVExitFour}.
To apply the real-place test below to \emph{every} pair, we use the Ihara isomorphism in \texttt{constantterm/gln}
\citep[lines 241--243, 263--264]{IVFormal195}, compared with the challenge by Sutherland \citep{IVCheck195}.
It identifies $G_{\mathbb Q}$ with the full profinite group of pairs by its \emph{arithmetic action}. Indeed, for the three-punctured line the marked generators go to $x^{2m+1}$ and $f^{-1}y^{2m+1}f$. Thus $\lambda=2m+1$, and the outer class determines the pair.

\subsection{Which Galois elements preserve one real extension?}
\label{cs:real-place}

In the third picture on scan~50, a reflection reverses
orientation. What arithmetic meaning can such an operation
have on a complex moduli curve? Choose real coordinates and
adjoin complex conjugation. Even for four labels the choice
of a real place matters. The following test and the replacement
by a family are due to \citet[second study, A.6, real
involutions]{IVCollarStudies}.

Put $U=\mathcal M_{0,4}=\mathbb P^1_{\mathbb Q}
\setminus\{0,1,\infty\}$, with ordinary base point $2$.
Fix an embedding $\overline{\mathbb Q}\subset\mathbb C$,
write $c$ for its complex conjugation and take geometric
base points above $2$ throughout. Then
\[
 \Delta=\pi_1^{\text{\'et}}(U_{\overline{\mathbb Q}},2)
       \simeq\widehat F_2,\qquad
 \pi_1^{\text{\'et}}(U,2)=\Delta\rtimes G_{\mathbb Q}.
\]
Indeed $U$ is quasi-compact and geometrically connected.
The rational point splits the arithmetic exact sequence
\citep[IX, Theorem~6.1]{SGA1Galois1971C7}. For the first
identification use the characteristic-zero comparison for a
smooth proper curve with distinct points removed, here of
genus zero with three punctures. See M.~Raynaud
\citep[XII, Theorem~5.1 and XIII, Corollary~2.12 and proof,
pp.~251, 290--291 of the recomposed edition]{SGA1Galois1971C7}.
Extension of scalars to $\mathbb C$ preserves the geometric
group here. Analytification identifies the finite covers on the
two sides and carries conjugate covers to conjugate covers by
complex conjugation on the underlying spaces.

For $K=\overline{\mathbb Q}\cap\mathbb R$ this gives
\[
 H_c=\pi_1^{\text{\'et}}(U_K,2)
      =\Delta\rtimes\langle c\rangle.
\]
It is the profinite completion of the extended pure mapping
class group of the four-pointed sphere. In fact point pushing
identifies the oriented pure group with $\pi_1(U(\mathbb C),2)$
by the \hyperref[cs:push-label]{forgetful sequence}. Reflection
in the real circle fixes $0,1,\infty,2$ and splits the
orientation character. Conjugating a point push by this
reflection pushes along the reflected loop. This is precisely
the action in the comparison above. The oriented subgroup
inherits its full profinite topology, since taking the core
in the whole group of any subgroup of finite index in it still
gives finite index. The splitting therefore survives completion.

\begin{proposition}\label{prop:cs-real-extension}
Let $\rho:G_{\mathbb Q}\to\operatorname{Out}(\Delta)$ be the
natural outer action. For $\sigma\in G_{\mathbb Q}$, there
exists a continuous automorphism of $H_c$ preserving $\Delta$
and inducing $\rho(\sigma)$ on $\Delta$ if and only if
$\sigma\in\{1,c\}$.
\end{proposition}

\begin{proof}
First $\rho$ is faithful. We give the elliptic-curve argument
of \citet[E.4, end of proof]{IVExitFour} and
\citet[second study, A.6]{IVCollarStudies}. If $\sigma\ne1$,
choose $j\in\overline{\mathbb Q}$ moved by $\sigma$.
In particular $j\ne0,1728$. With $k=j/(j-1728)$ put
\[
 E:\quad y^2=x^3-3kx-2k.
\]
Its discriminant is $1728k^2(k-1)\ne0$ and its invariant is
$1728k/(k-1)=j$. Over a number field containing $j$,
Lemma~\ref{lem:arith-belyi-construction} with empty marked
divisor gives a finite map to the line branched only over
$0,1,\infty$ \citep[Section~4, Theorem~4]{ArithBelyi1980}
\citep[Theorem~3.3 and Lemmas~3.4--3.6]{ArithKock}.

Removing the three fibers gives a connected finite \'etale
cover of $U_{\overline{\mathbb Q}}$. Its isomorphism class
corresponds to a conjugacy class of open subgroups of $\Delta$,
since the choice of a sheet above $2$ only conjugates the
stabilizer. If $\rho(\sigma)=1$, this class is fixed. An
isomorphism with the conjugate cover extends to the smooth
projective curves by normalization of the projective line in
their function fields. It would give $E\simeq E^\sigma$,
contrary to $j\ne\sigma(j)$. Here faithfulness is needed
\emph{after} passage to outer automorphisms.

Now let $A$ be such an automorphism and $a=A|_\Delta$.
Write $r$ for conjugation by $c$ on $\Delta$. Since the
quotient has order two, $A(c)=dc$ for some $d\in\Delta$.
The condition $(dc)^2=1$ reads $d\,r(d)=1$, the cocycle
condition of \citet[E.19]{IVExitFour}. We do not have to
classify the possible $d$. Applying $A$ to $cuc^{-1}=r(u)$ gives
\[
 ara^{-1}=\operatorname{Inn}(d)\circ r .
\]
Thus $\rho(\sigma c\sigma^{-1})=\rho(c)$, and faithfulness
gives $\sigma c=c\sigma$. Hence $\sigma$ preserves $K$.
It preserves the order on $K$, since the positive elements
are precisely the nonzero squares. It fixes the rationals, so each element of $K$ and its image
have the same rational cut and must coincide. As
$\overline{\mathbb Q}=K(i)$, this leaves only $1$ and $c$.
Conversely the identity and conjugation by $c$ on $H_c$ work.
\end{proof}

\paragraph{Moving the real place.}\phantomsection\label{cs:real-transport}%
Take $\alpha=\sqrt[3]{2}$ real and $\zeta$ a primitive cube
root of unity. The splitting field $\mathbb Q(\alpha,\zeta)$
has degree six by Eisenstein and the nonreality of $\zeta$.
Thus its group on the ordered roots $\alpha,\alpha\zeta,
\alpha\zeta^2$ is $\mathfrak S_3$. Here $c$ gives $(23)$.
A lift $\sigma$ of $(123)$ carries it to $(13)$, so even this
finite quotient detects the change of real place
\citep[second study, A.6]{IVCollarStudies}.

For each conjugate $t$ of $c$ take
$H_t=\Delta\rtimes\langle t\rangle$. Conjugation by
$(1,\sigma)$ gives
\[
 H_t\xrightarrow{\ \sim\ }H_{\sigma t\sigma^{-1}} .
\]
These maps compose. Intrinsically $H_t$ is the preimage
of $\langle t\rangle$. Other lifts of $\sigma$ change the map
by inner conjugation in the target. Thus every pair acts on the family.
By Proposition~\ref{prop:cs-real-extension} only $1,c$ act on
$H_c$ preserving $\Delta$. Their pairs are $(1,1),(-1,1)$ for loops
about $0,1$ based at $1/2$, both inverted by reflection.
A path to $2$ transports this marking
up to inner automorphism.

\section{The arithmetic of the circle at a node}
\label{cs:node-circles}
Pinch a circle on a sphere with four labelled punctures, two on
each side. In the resulting curve the circle has become a point.
Yet on the surface used for sewing we can still travel around it.
The two descriptions give different fundamental groups. There
is an arithmetic distinction even between two surfaces on which
the groups have the \emph{same} rank. In the split example we
shall exhibit five such circles and prove that the Galois
criterion picks out exactly these five maximal classes.
A smooth four-punctured sphere over a number field has just four
with that property.

These are two questions from Grothendieck's sheets of 15 January,
\href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/III/67/\#s48}{scan~48}
and \href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/III/67/\#s49}{scan~49(b)}
of \cite{GrothCote67}. The links give the English text. See
\citep[N46--N50]{IVNotesBers} and
\citep[items~142--146, claims~152--156]{IVTeachingSlits}.
We follow the two treatments in \citep[Part~A.6]{IVCollarStudies}
and the comparisons in \citep{IVIIIANodes,IVIIIBNodes,IVSections31,IVVFifth}.
Here we can do the calculation using the two coordinates of the
sewing itself. The first step is to specify what is kept at the cut.

\subsection{Based paths and the two sides of the cut}
\label{cs:node-types}
Scan~48 compares a smooth punctured curve $X$ and a singular
stable curve $Y$ of the same type equipped with a normal
propagator $N$. At a node with preimages $p,q$ on the normalization
we take this to mean a nonzero vector in $T_p\otimes T_q$.
In local coordinates $z,w$ an expression
$c\,\partial_z\otimes\partial_w$ gives the leading term $zw=ct$
of a smoothing with parameter $t$. A change of coordinates with
derivatives $a,b$ multiplies the coefficient of $t$ by $ab$, as
required. See \citep[scans~75 and 78]{GrothCote67} and
\citep[item~148]{IVTeachingSlits}.

For a fixed phase, replace the node by the circle along which
we identify the boundary directions. The positive circuits of the
two punctured pieces run oppositely there, since $w=ct/z$.
A marking by a homeomorphism of the resulting punctured surfaces
induces an isomorphism of fundamental groups, also after
profinite completion. A choice of path to the target base point
makes it a based map. Two choices differ by an inner automorphism.
At a puncture one uses a direction of approach, or the corresponding
point of the boundary circle. This explains the two versions on
the sheet, with ordinary base points away from the node or with
both points at infinity. The converse, determination of a marking
by the outer isomorphism \citep[048.07]{IVK67Groups}, needs a specified equivalence on markings.
We use only the forward implication here.

\paragraph{How many classes?}
The margin singles out the ends but does not name both other
classes. The archive reads $\nu=0$ in the qualification on the
number of punctures. The second reading leaves the sign in doubt
\citep[048.15 and R6]{IVK67Groups}. The following interpretation
explains the count of \emph{kinds} for the equality reading
\citep[problem~113]{IVTeachingSlits}
\citep[Part~A.6, both studies]{IVCollarStudies}.

On a hyperbolic oriented surface of genus $g$ with $\nu$ labelled
punctures, a noncontractible simple closed curve can bound a
once-punctured disk, leave a connected surface on cutting, or
separate without cutting off such a disk. These are the peripheral,
nonseparating and remaining separating cases. The first disappears
when $\nu=0$, the second when $g=0$. Even the third can be empty,
as on a once-punctured torus. For unoriented curves and
orientation-preserving homeomorphisms fixing the labels, the
peripheral case specifies one puncture and all nonseparating
curves form a single orbit when they exist. In the last case
the complete data are
\[
  \{(g_1,S_1),(g_2,S_2)\},\qquad
  g_1+g_2=g,\quad S_1\sqcup S_2=\{1,\dots,\nu\},\quad
  2g_i+|S_i|\ge2.
\]
Indeed each piece has one boundary circle. The inequality
excludes a disk with at most one puncture. In the connected
case there are two boundary circles and genus $g-1$. Classification
of the cut surfaces gives the homeomorphisms, and a change on the
boundary collars matches their restrictions before gluing
\citep[Section~1.3, pp.~38--41]{CSFarbMargalit}.

Conjugacy of homomorphisms is much finer. Choose a generator
of $\widehat{\mathbb Z}(1)$, forgetting the Galois action for
the moment. On a once-punctured torus let $a,b$ be generators
meeting once. Twisting $a$ about $b$ gives simple representatives
of $ab^m$ up to conjugacy, with the twist direction chosen for
the positive sign. The vectors $(1,m)$ in the completed
abelianization are distinct. Projection on the first coordinate
splits each map from $\widehat{\mathbb Z}$, so these are even
embeddings. In every hyperbolic type a handle loop, or in genus
zero a peripheral loop, has primitive image in homology. Its
positive powers give infinitely many nonconjugate embeddings too,
by injectivity of multiplication by a positive integer on
$\widehat{\mathbb Z}$. Thus the possible topological division
cannot be read as a count of the conjugacy classes of all maps.

\subsection{Which group sees a fifth circle?}
\label{cs:node-ranks}
Let $k$ be a number field and let $G_k$ be its absolute Galois
group. Join two projective lines at $z=w=0$, with $1,\infty$
marked on each and all four labels distinct. The stabilizer of
the labels in the automorphism group of this curve is trivial.
On each component it fixes three points. Thus the tensors
$\partial_z\otimes\partial_w$ and $2\partial_z\otimes\partial_w$
give different enhanced curves. Their ordinary arithmetic
fundamental groups over $G_k$ coincide, since even the identity
of the underlying marked curves disregards that choice
\citep[first study, A.6, ordinary group]{IVCollarStudies}.

Write $\widehat F_r$ for the free profinite group on $r$ generators.
The three geometric groups in question are
\[
\begin{array}{lc}
 \text{ordinary nodal curve, all marks filled}&1\\
 \text{ordinary nodal curve, marks removed}&\widehat F_2\\
 \text{punctured smoothing}&\widehat F_3 .
\end{array}
\]
Indeed a finite cover unramified at the node identifies the two
fibres over its preimages by a bijection. This follows already
from the local ring of the node, the fibre product of the
two branch rings over the residue field after completion.
A finite \'etale cover there over an algebraically closed field
is a disjoint union of copies, matched one by one. Conversely,
given the bijection, identify the two sets of points accordingly,
taking pairs of functions with equal values at matched points.
The resulting algebra is finite, and the same completed local
description proves it is \'etale. With the marks filled the
two lines are simply connected. With them removed, the two
component groups are each $\widehat{\mathbb Z}$ and act independently
of one another on the common finite set. This gives their
profinite free product.

In the smoothing, count the node as a third puncture on each
piece and identify its two circuits by inversion. With paths
and the order of the four marks chosen compatibly, the relations
are $x_1x_2a=1$, $b x_3x_4=1$, $b=a^{-1}$. They leave the single
relation $x_1x_2x_3x_4=1$. Compare
\hyperref[cs:primitive-slope]{the two boundary orientations} and
\citep[second study, A.6, ordinary covers]{IVCollarStudies}.
Equivalently apply the comparison for complex curves and invariance
under algebraically closed extension in characteristic zero
\citep[Exp.~XII, Th\'eor\`eme~5.1 and Exp.~XIII, Corollaire~3.2(1),(2a)]{SGA1Galois1971C7}.
For curves the resolution needed there is normalization of the
reduction. Apply the comparison for torsors to the symmetric
group ordering the sheets, and that for sections to the sheaf of
maps between covers. This also applies to the geometric generic
fibre below, since the algebraic closure of $k((t))$ embeds in
$\mathbb C$ as a field, by cardinality and a choice of
transcendence basis.

\paragraph{The arithmetic condition.}
For a smooth geometrically connected curve $U/k$, put
$\Delta=\pi_1(U_{\bar k})$, $E=\pi_1(U)$, with geometric base
points understood. More generally use an exact sequence
\[
  1\longrightarrow\Delta\longrightarrow E
    \xrightarrow{p}G_k\longrightarrow 1.
\]
Let $A\subseteq\Delta$ be a closed procyclic subgroup.
Its geometric conjugacy class is fixed by $g$ precisely when
$g\in p(N_E(A))$. Indeed, if a lift carries $A$ to $dAd^{-1}$
for $d\in\Delta$, multiply the lift on the left by $d^{-1}$.
With $\chi$ the cyclotomic character, the condition of
\emph{essential cyclotomic normalization} in
\citep[Definition~29]{IVStixCusps} asks for a closed subgroup
$M\subseteq N_E(A)$ with $p(M)$ open such that
\[
      m a m^{-1}=a^{\chi(p(m))}
        \qquad(m\in M,\ a\in A).
\]
If a subgroup works, so does its closure by continuity. Stix calls
the normalization cyclotomic without qualification when the
whole normalizer works.

This formulation separates the size of the stabilizer from the
action of its lifts. The English archive has invariance in
question~(b), whereas Claude Opus~5.5 reads normalization.
The modifier remains uncertain in
\citep[049.06 and 049.08]{IVK67Groups}. We test both invariance of
the conjugacy class and the formula for the action, specifying
the subgroup each time. See also \citep[N50]{IVNotesBers} and
\citep[problem~115]{IVTeachingSlits}.

\begin{proposition}[The split four-point example]
\label{prop:cs-five-lines}
In the geometric group of the punctured smoothing $zw=t$,
with the arithmetic action from the coefficient field described
below, at least five distinct conjugacy classes of maximal
closed procyclic subgroups are essentially cyclotomically
normalized. All five have representatives normalized by lifts
over all of $G_k$. If maximality is omitted there are infinitely
many classes even among copies of $\widehat{\mathbb Z}$.
\end{proposition}

\begin{proof}
Over $K=k((t))$ use the coordinate $z$ with punctures
$0,t,1,\infty$. Blowing up $z=t=0$ separates the first two
sections. On the chart $zw=t$ their component has coordinate
$w=t/z$ and the two marks are $\infty,1$. On the other component
the marks are $z=1,\infty$. Take the inverse image in the
arithmetic fundamental group of the section $G_k\to G_K$
acting on coefficients and fixing compatible roots of $t$.
This gives the extension $E$ above, with $\Delta$ the geometric
group over $\overline K$. The choice gives the leading
coefficient one. For the version using a split log point and
arbitrary base splittings see \citep[Chapter~26]{IVIIIBNodes}
and \citep{IVVFifth}.

Here is the local field calculation of the fifth subgroup.
Over any field $F$ of characteristic zero one may take as
algebraic closure of $F((u))$ the union of
$F'((u^{1/n}))$ over finite $F'/F$ inside $\bar F$ and all $n$.
Indeed a finite extension is complete discretely valued. Its
residue extension lifts by Hensel's lemma, and the field is
the Laurent series field in a uniformizer over these lifted
coefficients, by successive approximation. Write $u$ as a
unit times the $e$th power of the uniformizer. After a further
finite residue extension the unit has an $e$th root by Hensel's
lemma. The resulting parameter is an $e$th root of $u$.
This proves the assertion and gives the coefficient sections.

Use the point of the punctured line supplied by the inclusions
\[
    K(z)\ \subset\ k((z))((t)),\qquad w=t/z .
\]
Act first on the coefficients in the $t$-expansions by the
inertia of $k((z))$, fixing every $t^{1/n}$. This gives a copy
of $T=\widehat{\mathbb Z}(1)=\varprojlim_n\mu_n$ in the Galois
group of the iterated field. It fixes $\overline K$, hence maps
into $\Delta$. The lifts of $G_k$ fixing all the roots of $z$
and $t$ normalize it through $\chi$. To compute its image, take
the characters on roots of the three units of the punctured line
\[
                    z,\qquad z-t,\qquad z-1.
\]
They identify the abelianization with $T^3$, since the three
finite peripheral loops have the identity matrix of orders.
For the indicated inertia, $z-t=z(1-t/z)$ has the same character
as $z$, since $1-t/z$ has compatible roots with constant term
one. The roots of $z-1$ lie in unramified coefficient extensions
of $k((z))$. Thus the map on $T$ has vector $(1,1,0)$ and is
injective. In the two sewing coordinates the characters on
$z,w$ are opposite.

At the four punctures apply the same one-variable calculation
using a local parameter over $K$ and lifting the coefficient
section. With additive notation the five vectors are now
\[
 e_1,\ e_2,\ e_3,\ -e_1-e_2-e_3,\ e_1+e_2 .
\]
Each gives a different line and admits an integral projection
onto $T$ carrying its generator to a generator. If a larger
closed procyclic group contained the given subgroup, its
projection would be onto $T$. A surjection from a procyclic
group to $\widehat{\mathbb Z}$ is an isomorphism, since its
composite with a generator map from $\widehat{\mathbb Z}$
is multiplication by a unit. Thus there is no larger group.
Conjugacy preserves the abelianized line.

Finally take any one of the peripheral groups $I$. Its
characteristic subgroups $mI$, for positive integers $m$, still
satisfy the stated action and are isomorphic to $T$. Their
images $mT e_1$ for the first puncture are pairwise distinct
by the valuations at all primes. This is the finite-index
obstruction of \citep[both studies, A.6]{IVCollarStudies}.
\end{proof}

\subsection{The upper bound on a smooth curve}
\label{cs:node-smooth}
The obstruction on scan~48 requires a bound on the other side.
Here is the form of Nakamura's argument we need. For the
element criterion on smooth affine curves over number fields
see \citep[Theorem~2.1.1 and Lemma~2.1.4, pp.~94--97]{IVNak94}.
For procyclic subgroups and the non-Tate hypothesis see
\citep[Proposition~16, Definitions~26 and~29, Theorem~30 and
Corollary~31]{IVStixCusps}. We give the descent step following
\citep{IVIIIANodes,IVIIIBNodes,IVVFifth}. It matters here that
the cyclotomic formula need only hold on a subgroup projecting
to an open group.

\begin{proposition}[Recognition of cusps]
\label{prop:cs-node-cusps}
Let $U/k$ be a smooth geometrically connected hyperbolic curve
over a field finitely generated over $\mathbb Q$. In its geometric
fundamental group the maximal nontrivial closed procyclic subgroups
with essential cyclotomic normalization are the inertia groups
of the punctures of the smooth completion. Their conjugacy
classes correspond to the individual geometric punctures.
\end{proposition}

\begin{proof}
After a finite extension a puncture and a local parameter are
rational. Roots of the parameter give the asserted normalization.
We use the local fact that an abelian subgroup meeting such an
inertia group nontrivially is contained in it
\citep[Proposition~16(1)--(3)]{IVStixCusps}. Here is the
separation argument. Two different prolongations of punctures
separate into different punctures on some connected finite cover,
since a prolongation is a compatible choice on the covers.
One can arrange at least three punctures there. For positive
genus take a further connected unramified cover of the completion
of degree at least three, for instance a cyclic cover from a
torsion line bundle of prime order at least three. In genus
zero hyperbolicity already suffices. The two inertia groups meet
the open group of this cover in the corresponding cusp groups.
Their images in its abelianization are independent copies of $T$,
by the single sum relation among the punctures. This also
proves injectivity on each local inertia group. Indeed the
parameter group on the cover maps onto an open subgroup of the
original parameter group, by multiplication by the ramification
index. Any nonzero kernel downstairs would meet that subgroup.
Thus the two cusp groups have
trivial intersection there. A nontrivial intersection downstairs
would still be nontrivial upstairs, since $T$ is torsion-free.
An element commuting with any nonidentity element of a cusp
group must therefore fix its prolongation. The geometric
stabilizer is inertia, since the residue field is algebraically
closed. This proves the fact, and also distinguishes the classes
of different punctures.

Suppose $A$ satisfies the condition via $M$ and lies in no cusp
group. The geometric group is torsion-free. Indeed, the
abelianization of every open subgroup is torsion-free by the
surface presentation for the corresponding finite cover.
A nontrivial element of finite order survives in a finite
quotient and then in the abelianization of the open inverse
image of the cyclic group it generates there. Choose a nonzero
primary factor $P$ of $A$, say $P\simeq\mathbb Z_\ell$.
It is characteristic in $A$.

The union $W$ of the cusp groups and $\{1\}$ is compact,
being obtained by conjugation from a finite list. It misses
the compact set $P\setminus\ell P$ by the local fact. Separate
their images in a finite quotient $\Delta/N$. We can take
$N$ characteristic, since a finitely generated profinite group
has only finitely many subgroups of a fixed finite index that
are open. Put $H=NP$. The cyclic $\ell$-group $H/N$ is
nontrivial and no element of $H\cap W$ maps to a generator.
Consequently
\[
           H\longrightarrow H/(N P^\ell)\simeq\mathbb Z/\ell
\]
is nonzero on $P$ and kills all cusp groups of this cover.
Here $P^\ell$ denotes the subgroup of $\ell$th powers.

The group $M$ normalizes $H$. Intersect $M$ with a sufficiently
small open subgroup of $E$ to get $M'$ with
$M'\cap\Delta\subseteq N$. Its image $G_L$ is open, since it
is closed of finite index in the open group $p(M)$.
The compact product $HM'$ is a subgroup, meets $\Delta$ in
$H$, and has image $G_L$. Hence it is open and gives a
geometrically connected finite \'etale cover of $U_L$.
Write $C/L$ for its smooth completion and $J$ for the Jacobian.
Filling the punctures kills precisely the closed normal subgroup
generated by their inertias, by normalization of the completion
in a finite cover. Thus the displayed character factors through
the geometric group of $C$. The composite
\[
      P\longrightarrow H\longrightarrow
      B=\pi_1(C_{\bar k})^{\mathrm{ab},\ell}
\]
is nonzero even modulo $\ell$, where the superscript means the
maximal abelian pro-$\ell$ quotient. It is $G_L$-equivariant
with $P$ acted on by $\chi$. In fact $M'$ gives the action,
and elements of $M'\cap H$ act trivially on $B$.

To see the contradiction directly, evaluate characters on this
map. Kummer theory gives
\[
 \operatorname{Hom}_{\rm cont}(B,\mathbb Z_\ell(1))
       =\varprojlim_r H^1(C_{\bar k},\mu_{\ell^r})
       =T_\ell J.
\]
Indeed the global units are divisible and torsion line bundles
have degree zero. The group $B$ is free of finite rank over
$\mathbb Z_\ell$ by the closed surface presentation. Since the image
of a generator of $P$ is nonzero modulo $\ell$, some coordinate
detects it. Restricting characters therefore gives a nonzero
equivariant map
\[
 T_\ell J\longrightarrow
 \operatorname{Hom}_{\rm cont}(P,\mathbb Z_\ell(1))
             \simeq\mathbb Z_\ell
\]
with trivial target action.

Spread $J$ to an abelian scheme over a nonempty normal integral
base of finite type over $\mathbb Z[1/\ell]$ with function field
$L$. Such a base is obtained by spreading out the proper smooth
group and shrinking to geometrically connected fibres. Its
$\ell$-power torsion is finite \'etale, and $G_L$ surjects
onto the fundamental group of the base by normality. The map
therefore intertwines Frobenius at a closed point of residue
cardinality $q$ with the identity. But arithmetic Frobenius on
the Tate module has all eigenvalues of complex absolute value
$\sqrt q$ \citep[Theorem~19.1(c), Lemmas~19.2--19.3 and
Remark~19.5(a)]{IVMilneAV22}. It has no such quotient. This
proves containment in cusp inertia and hence the proposition.
\end{proof}

The same weights give the usual non-Tate condition in Stix's
formulation. A map $\mathbb Z_\ell(1)\to T_\ell J$ would have
to send a Frobenius eigenvector of eigenvalue $q$ into a space
with eigenvalues of absolute value $\sqrt q$. This works for
any abelian variety and after every finite extension of $k$.
More generally, under the non-Tate condition at just one prime,
Stix's criterion uses a nontrivial part at that prime. His
Corollary~31 uses the whole normalizer. For essential normalization,
Theorem~30 applied to that primary part and Proposition~16(3)
give the same containment. For a nonidentity element the
criterion applies to the closure of its powers, since an action
on a generator extends by continuity. There is also a stronger
smooth number-field result for copies of $\widehat{\mathbb Z}$
using just openness of the normalizer image
\citep[proposition on the bare normalizer]{IVIIIANodes}.
Our proof assumes the action formula throughout.

\paragraph{The obstruction on scan 48.}
The smooth four-punctured sphere over a number field has exactly
four classes by Proposition~\ref{prop:cs-node-cusps}. The
smoothing with the coefficient action has at least five by
Proposition~\ref{prop:cs-five-lines}. Both assertions persist
on restriction to any finite extension. An outer equivariant
isomorphism would preserve the condition used to count them.
Indeed in these free profinite groups the centre is trivial,
so the extension is the pullback of
$\operatorname{Aut}(\Delta)\to\operatorname{Out}(\Delta)$
along the outer action. The map taking an element to its
conjugation action and its projection is injective by
centre-freeness and onto by adjusting any lift by an inner
automorphism. To see centre-freeness here, a central element
belongs to the stabilizer of each of two distinct peripheral
groups by the local fact in the proof, and their intersection
is trivial. Thus the geometric identification of the two
free groups cannot respect the arithmetic actions in this
example \citep[N47]{IVNotesBers} \citep{IVSections31,IVVFifth}.
This is a test of the assertion for one type of degeneration.

\subsection{A rational node with conjugate branches}
\label{cs:node-sign}
There is a second issue in the parenthesis on scan~49(b).
A node can be rational while neither branch is rational.
The normal tensor is symmetric under exchange of the two
factors. The oriented circle reverses. This gives a test
even when we take the full inertia subgroup.

\begin{proposition}[The character on the edge]
\label{prop:cs-node-character}
Use the geometric group of admissible covers of a stable
pointed curve in characteristic zero with its smoothing data.
On the stabilizer of a geometric node $e$ let
$\varepsilon_e$ be the sign of the permutation of its two
branches. The character on the geometric edge inertia is
$\chi\varepsilon_e$. At a marked point the character on its
stabilizer is $\chi$.
\end{proposition}

\begin{proof}
We use the description by normalized components with the two
branch groups at an edge identified by inverse characters
\citep[Definition~1.1, Remark~1.1.3 and Example~2.5]{IVCombGC}.
The vertex groups are those of the smooth components punctured
at marks and branches. The branch groups embed, and the geometric
normalizer of an edge group equals that group, by commensurable
terminality \citep[Proposition~1.2(ii), with the author's
May 2020 comments, item~3]{IVCombGC}. Here the set of primes
is all primes. In particular adjusting a lift to preserve a
representative of the edge class gives a well-defined action on
that group. Two adjusted lifts differ by an element of this
abelian normalizer.

Choose the branches over a splitting field. In the chart
$zw=ct$ fix a root of $ct$ and choose $n$th roots of $z,w$
with that product. Geometric inertia acts on them by
$(\zeta,\zeta^{-1})$. A residue automorphism raises the
roots of unity to its cyclotomic power. Interchanging the
branches interchanges the entries, giving a further inversion.
The same calculation works after a change of parameters.
The units have roots in the strictly henselian local ring
and changing a compatible root by a constant root of unity
does not change the geometric character. Passing to the
inverse limit gives
\[
  I_e=\{(a,-a):a\in T\},\qquad
  a\longmapsto\varepsilon_e(g)\chi(g)a.
\]
At a mark there is just the one parameter. Compare the split
calculation in \citep[Chapter~26, inertia at a node]{IVIIIBNodes}.
In the chart $zw=ct^m$ the equation on all three root
coordinates is $a+b=md$, where $d$ acts on roots of $t$.
Geometric inertia at the edge is the kernel $d=0$.
\end{proof}

\begin{example}[The pointed cubic]
\label{ex:cs-node-cubic}
Take the example of \citet[first study, A.6 supplement,
node character]{IVCollarStudies} over $\mathbb Q$,
\[
                 Y^2Z=X^2(X-Z),\qquad P=[0:1:0].
\]
The partial derivative with respect to $Z$ is one at $P$.
In the affine chart $Z=1$ the critical equations are $2y=0$
and $x(2-3x)=0$. At $(2/3,0)$ the value of
$y^2-x^3+x^2$ is $4/27$, so the origin is the only singularity.
Its tangent cone is $y^2+x^2=0$. The normalization is
\[
 [A:B]\longmapsto
 [B(A^2+B^2):A(A^2+B^2):B^3].
\]
There is no base point, and $a=A/B=y/x$ gives the rational
inverse, so the finite birational map from the smooth projective
line is the normalization. The mark is at infinity and the
branches are $a=i,-i$. Thus the pointed cubic is stable of
type $(1,1)$. The tensor
$\partial_a|_i\otimes\partial_a|_{-i}$ descends to $\mathbb Q$,
since conjugation interchanges the factors under the canonical
symmetry. Both the class of the edge and its normal frame are
rational. Complex conjugation has $\chi=-1$ and
$\varepsilon_e=-1$, and hence acts as $+1$ on $I_e$.
Over $\mathbb Q(i)$ the branch sign disappears.
\end{example}

The sign belongs to a circuit \emph{in} the fibre. A turn of
the smoothing parameter acts \emph{on} the fibre by a Dehn twist.
Exchange of $z$ and $w$ leaves their product fixed. In the
profinite description the twist coordinates are indexed by
nodes, and an automorphism permutes the nodes and acts on the
common coefficient module by the cyclotomic character.
This is the twist theorem of
\citet[Theorem~4.8(iv)--(v), pp.~81--82, and Theorem~5.7,
pp.~105--106]{IVHMtwists}, with the latter comparison for
the universal deformation. There is no extra branch sign on
that coordinate.

Thus the finite-index examples survive even the stronger
character requirement, while the cubic shows why fixing the
class alone does not impose that character on the entire
stabilizer. After a finite extension splitting the branches,
edge inertia does satisfy the formula without a sign.
On an individual punctured normalization component the smooth
criterion recognizes the punctures. Which two of these punctures
are paired, and with what normal tensor, are further questions.
This is where the reconstruction problem of scan~49(a)
goes beyond the subgroup test of scan~49(b).

\subsection{Which information recovers the normal vector?}
\label{cs:node-frame}
In the example of the two lines we could double the tensor
without changing the ordinary arithmetic fundamental group.
On the seam even the phase was unchanged. Nevertheless, with
a fixed base parameter, the two tensors give inequivalent
arithmetic actions on the group of the smoothing, when the
four punctures are labelled.

We give the precise interpretation of scan~49(a) for which
this holds. It is the one in \citep[first and second studies,
Part~A.6]{IVCollarStudies}. Compare the open question on the
sheet \citep[scan~49]{GrothCote67}, the distinction between an
object and its comparison functor in \citep[N49]{IVNotesBers}
and \citep[problem~114]{IVTeachingSlits}. We shall use three
facts separately. The action detects the edge groups. An
isomorphism respecting the action respects their incidence
with components. Finally, the discrepancy between two frames
on the same curve is measured by roots of their ratio.

\paragraph{The parameter which is fixed.}
Let $k$ be finitely generated over $\mathbb Q$. Consider a
geometrically connected stable pointed curve $(Y,D)$ over $k$
with a Galois-equivariant collection of nonzero vectors
\[
 N_e\in T_{p_e}\widetilde Y\otimes T_{q_e}\widetilde Y
\]
on the geometric normalization, one for each node $e$ and
its pair of preimages. We keep the generator $t$ of the standard
log point. In concrete terms its monoid is
$k^\times\times\mathbb N$, the element $t=(1,1)$ maps to zero
and $(u,0)$ maps to $u$. Its logarithmic Galois group
$G_s$ is $T\rtimes G_k$. Indeed an automorphism over the constants
acts on compatible formal roots of $t$ by a compatible system
of roots of unity. Acting on the constants and fixing those
formal roots gives the section $s_t$.

In branch parameters $x,y$ write
$N_e=c_e\,\partial_x\otimes\partial_y$. Give the curve the
smoothing chart $xy=c_e t$ at $e$, the marked divisor chart at
a mark, and the pullback of the base log structure elsewhere.
In the nodal chart the base generator is the product of the
two generators times $c_e^{-1}$. These are relations in the log
structure, even though $xy$ and $t$ both vanish as functions on
the special fibre.

For coordinate independence use a local chart of the moduli
stack of stable pointed curves, with boundary parameters $s_e$
for the nodes \citep[Section~0, Curves, and Lemma~5.4(i)]{IVHMtwists}.
The smoothing directions are independent. In deformation theory
the resolution of the differentials at $xy=0$ has relation
$y\,dx+x\,dy=0$, so its local first extension module is
$\mathcal O/(x,y)$ and its higher ones vanish. Infinitesimal
changes of the two parameters multiply the smoothing coordinate
to first order by the product of their linear coefficients.
This identifies the normal tangent line with the displayed
tensor line. The local-to-global obstruction to prescribing
the local directions vanishes in degree two on a curve, and
$H^1$ of the sheaf of local first extensions vanishes by
finite support. At smooth marked points one uses vector fields
vanishing at the marks, without introducing any new local
obstruction. This is the deformation calculation behind the
boundary chart.

On that chart send $s_e$ to $c_e t$. Replacing $s_e$ by
$u_e s_e$ for a unit multiplies $c_e$ by $u_e(Y)$, exactly
the transformation on coefficients of the vector. These
identifications compose on overlaps and commute with
permutations of nodes and branches. Hence the log maps descend
and pulling back the universal curve gives the indicated
charts. Each node has thickness one. No higher order choice
of a smoothing family enters this construction.

\paragraph{Which outer action?}
Use the admissible fundamental group of the stable log curve.
By \citet[Example~2.5 and Remark~2.5.1]{IVCombGC} it fits into
\[
   1\longrightarrow\Delta_N\longrightarrow\Pi_N
      \longrightarrow G_s\longrightarrow 1.
\]
Write $\rho_N:G_k\to\operatorname{Out}(\Delta_N)$ for the
action obtained by restriction along $s_t$. Only this action
will be given in the reconstruction assertion.

Here we recall the description of $\Delta_N$ so as to specify
exactly what the theorem uses. A vertex carries the geometric
fundamental group of one normalization component punctured
at its marks and at all the branches above nodes. An open
edge is a puncture from a mark. At a node identify the two
branch inertia groups by inversion. A choice of maximal tree
allows direct identifications along that tree, with a stable
letter conjugating the groups for each remaining edge. One
takes the profinite presentation, or equivalently the category
of finite sets with these actions and matchings. This is the
semi-graph of anabelioids of pointed stable curve type in
\citep[Definition~1.1 and Example~2.5]{IVCombGC}, with all
primes allowed. Over $\mathbb C$ the same finite sets describe
covers of the oriented surface with its circles sewn. Indeed,
on a circle the covering is specified by its permutation and
gluing requires inverse positive permutations. Apply the
complex comparison on each punctured component. Thus the group
is the completed surface group, with peripheral conjugacy
classes at the outside marks.

In the tangential description, adjoining all roots of the
boundary parameters removes their Kummer ramification. The
remaining covers on that chart are strict \'etale covers,
and the underlying nilpotent thickening at each finite root
level leaves the \'etale fibre functor unchanged. This is
the local comparison of \citet[Proposition~1 and Remark~1]{IVHMNTangent}.
Their Proposition~4 compares the analytic paths after profinite
completion. We use these comparisons on the scheme charts.
At phase zero of $t$ the local equation reads
$\arg x+\arg y=\arg c_e$, giving the boundary identification
used above. The action on the \emph{roots} will also detect
the scale.

\subsection{Recognizing the edges over the ground field}
\label{cs:node-all}
For an open subgroup $H\subseteq\Delta_N$, write $G_H$ for
the finite dual graph of the corresponding connected admissible
cover. A lift of an edge means a prolongation through the
geometric covers. Write $I_e$ for its geometric inertia.
Choose a prime $\ell$ and let $B_\ell$ be the sum of all the
edge images in $H^{\mathrm{ab}}_\ell$, including the marks.
Writing $C_v$ for the smooth completed components upstairs,
we have an exact sequence
\begin{equation}\label{eq:cs-after-inertia}
 0\longrightarrow\bigoplus_v H_1(C_v,\mathbb Z_\ell)
 \longrightarrow H^{\mathrm{ab}}_\ell/B_\ell
 \longrightarrow H_1(G_H,\mathbb Z_\ell)\longrightarrow0 .
\end{equation}
For a curve we mean geometric pro-$\ell$ abelianization.
After killing the edge groups, the vertex presentations become
those of the completed components. Abelianizing then leaves the
stable letters off the tree free. A change of paths conjugates
the vertex groups, so this sequence is independent of the tree.
See \citep[Remark~1.1.4 and Proposition~1.3]{IVCombGC} and
\citep[homology after killing the edge groups]{IVIIIANodes}.

The field of definition of the cover matters. In the pullback
extension $E$ over $G_k$ choose an open group $E_H$ meeting
$\Delta_N$ in $H$. Such a group exists. The normalizer of $H$
is open since there are finitely many open subgroups of its
index. Inside it choose an open normal subgroup $O$ with
$O\cap\Delta_N\subset H$ and take $HO$. After finite extension
fix the finite graph, its branches and the components. On
the complement of all special points of each base component
the log structure comes from the base. On extracting its roots,
the covers there are ordinary \'etale covers. Thus the
arithmetic vertex group over the chosen section is the usual
one for the punctured component. For a chosen lift of a vertex
upstairs, an element preserving its $H$-orbit can be multiplied
by an element of $H$ to fix the lift. The intersection of
$E_H$ with the resulting vertex stabilizer consequently
surjects onto the field group after the indicated extension,
with kernel the covering vertex group. This realizes its
punctured component as a finite \'etale cover over that field.
Filling its punctures is functorial.

It follows that at a common good reduction point of residue
cardinality $q$ the two outside terms of
\eqref{eq:cs-after-inertia} have arithmetic Frobenius
eigenvalues of absolute values $\sqrt q$ and $1$, respectively.
Indeed the Kummer dual of each curve term is its Jacobian
Tate module as in Proposition~\ref{prop:cs-node-cusps}.
Dualizing with values in $\mathbb Z_\ell(1)$ takes an
eigenvalue $\lambda$ to $q/\lambda$. On the right the finite
graph action has been killed. This argument applies just as
well to any other open $E_H$ with the same geometric kernel.

\begin{proposition}[The marked and nodal classes]
\label{prop:cs-all-edges}
For $\rho_N$, a nontrivial closed procyclic subgroup of
$\Delta_N$ is essentially cyclotomically normalized exactly
when it is contained in a lifted edge group. That group
is unique. With $r$ geometric marks and $s$ geometric nodes
there are precisely $r+s$ maximal classes.
\end{proposition}

\begin{proof}
We use the argument of \citet[logarithmic edge test]{IVIIIANodes}.
For the geometric separation and its formulation in terms
of all finite covers see \citet[Lemmas~1.5--1.6,
pp.~14--16]{IVHMNodal}. Distinct lifted edge groups have
trivial intersection. In using separation at a single prime
one first chooses a finite cover separating the lifts, then
a prime at which a putative common element survives. Take
a nonidentity element of the common pro-$\ell$ part and raise
it to a positive power to put it in the open group of that
cover. It remains nontrivial. In a finite quotient detecting
this power, take the inverse image of the cyclic group it
generates. This gives a further open subgroup in which that
power has nonzero image in an abelian $\ell$-quotient. In the maximal pro-$\ell$ group the intersection
would therefore be open in each of the two edge groups,
contrary to \citep[Proposition~1.2(i)]{IVCombGC} on that cover.

Consequently any procyclic group $A$ meeting a lifted edge
nontrivially stabilizes that lift by commutation, hence lies
in its edge group. The converse follows by passing to a field
splitting the branches and applying
Proposition~\ref{prop:cs-node-character}. Each closed subgroup
of the procyclic edge is characteristic.

If $A$ meets no edge nontrivially, repeat the compact separation
in Proposition~\ref{prop:cs-node-cusps}, with $W$ now the union
of $1$ and the conjugates of all the marked and nodal groups.
It is compact since there are finitely many edge orbits.
Again every open geometric group has torsion-free abelianization
by the surface presentation. With the same $P,N,H,M'$ as in
that proof the character of $H$ kills every edge upstairs,
since the groups upstairs are intersections with the lifted
edge groups. Thus $P$ has nonzero equivariant image in the
middle term of \eqref{eq:cs-after-inertia} for $E_H=HM'$.
The term is torsion-free by that sequence. An eigenvalue $q$
would have to occur, impossible on either side. Finally each
edge gives a single orbit of lifts, and distinct orbits cannot
give conjugate subgroups by separation.
\end{proof}

This sharpens the count to five in the split example.
The comparison with the punctured generic fibre used here is
the characteristic-zero specialization for a proper stable
marked log curve over the complete trait,
in the form of \citet[Theorem~1.12, p.~1442]{IVLepageCovers}.
Compare \citep[Theorem~1.4 and its proof, pp.~1115--1116]{IVKisinCovers}
for the prime-to-residue-characteristic argument and
\citep[Chapter~26, geometric covers at a node]{IVIIIBNodes}.
In this instance the marked blow-up has disjoint sections in
the smooth locus and a single chart $zw=t$. A cover of the
generic punctured fibre is tame along the boundary in residue
characteristic zero. Log purity therefore extends the cover as a
Kummer \'etale cover \citep[Theorem~7.6, pp.~305--306]{IVIllusieKummer}.
After extracting roots of the base,
normalization gives the inverse branch characters of the
admissible description. Conversely the Kummer \'etale covers
of the special log fibre lift through infinitesimal thickenings
and algebraize by properness \citep[Corollary~3.9, pp.~31--32]{IVHoshiLog}.
Passing to the limit over the
roots of $t$ gives the geometric comparison, equivariantly
for the section fixing the roots. In particular
Proposition~\ref{prop:cs-five-lines} does not leave any further
maximal classes in this case.

\subsection{From the edge groups to the components}
\label{cs:node-incidence}
The count alone does not distinguish an end from a seam.
To recover incidence we use the isomorphism criterion of
\citet[Corollary~2.7(ii)]{IVCombGC}. Here is the verification
of its arithmetic hypothesis, following
\citep[first and second studies, A.6]{IVCollarStudies}
and the argument comparing the two cyclotomic characters
in \citep[separating the two kinds of edge]{IVIIIANodes}.

\begin{lemma}
\label{lem:cs-graphic}
A continuous outer isomorphism of two such geometric groups
intertwining their $G_k$-actions induces an isomorphism of the
semi-graphs of anabelioids. In particular it respects the
punctured component groups, distinguishes marks from nodes
and identifies the two branches at each node.
\end{lemma}

\begin{proof}
The actions on the geometric groups are graphic by
\citep[Example~2.5]{IVCombGC}. This says the individual Galois
elements preserve the structure on their own side. We must
prove the same for an isomorphism \emph{between} the sides.
The geometric groups are centre-free
\citep[Remark~1.1.3]{IVCombGC}. The pullback description at
the end of the smooth argument thus identifies their extensions
over $G_k$. Proposition~\ref{prop:cs-all-edges} implies that if
one side has no edges the other has none either. Each then has
one vertex carrying its whole group and the claim is immediate.

Suppose there is an edge on each side. Fix $\ell$.
In \citet[Lemma~2.1]{IVCombGC} the intrinsic character at
$\ell$ is defined by the inverse action on degree-two
cohomology of a compactified characteristic cover with vertex
genera at least two. We check its agreement on an open subgroup
with the field character $\chi_\ell$. Take a nontrivial
pro-$\ell$ element of a lifted edge. As in the preceding proof,
a cyclic quotient of an open subgroup detects that element.
Its image in the torsion-free pro-$\ell$ abelianization is
therefore nonzero. On passing to a smaller characteristic open
subgroup a positive power survives, as is seen by mapping
back to that abelianization.

On this characteristic cover the image of the edge transforms
through $\chi_\ell$ after fixing the edge and its branches over
a finite extension. Conjugations by the covering group have no
effect on the homology. By \citep[Proposition~2.4(ii)]{IVCombGC}
the entire edge submodule transforms on an open subgroup through
the intrinsic character. Compare the two actions on the same
nonzero vector, restricting the arithmetic extension to the
intersection of these open subgroups. The projection of the
intersection is open in $G_k$, proving the needed agreement.
The field character has open image. Indeed the constant field
$F=k\cap\overline{\mathbb Q}$ is finite over $\mathbb Q$,
since the degrees of its finite subextensions are bounded by
the degree of $k$ over a purely transcendental subfield over
$\mathbb Q$ generated by a transcendence basis. The restriction
$G_k\to G_F$ is onto by regularity. Over $\mathbb Q$ the
cyclotomic character at $\ell$ is onto by the degrees of the
cyclotomic fields.

For every characteristic open subgroup use the filtration by
the images of edges and of vertices on pro-$\ell$ homology.
The vertex part modulo edges is the left term of
\eqref{eq:cs-after-inertia}. For graphical fullness,
\citep[Definition~2.3(i)--(iii)]{IVCombGC} asks that all its
associated weights lie strictly between zero and two.
Concretely, a weight $2a/b$ here requires a nonzero subquotient
on which, after open restriction, the action is scalar by a
character $\psi$ with $\psi^b=\chi_\ell^a$, $b>0$. This follows
by undoing the character twist on a nonzero quasi-trivial
piece in that definition and tensoring with $\mathbb Q_\ell$.
The action on the cover is initially one of the arithmetic
extension. Restrict as in \eqref{eq:cs-after-inertia} to an
open subgroup with that cover as geometric kernel, and if
necessary restrict further. Its geometric kernel acts trivially
on the cover's homology. At a good closed point Frobenius on
the indicated subquotient consequently has absolute value both
$q^{a/b}$ and $q^{1/2}$. The only possible weight is one.
This is the weight calculation of
\citep[Proposition~1.3 and proof]{IVCombGC} on the completed
components. Even if the vertex quotient vanishes, the condition
is satisfied.

We can now apply Corollary~2.7(ii) with both acting groups
$G_k$ and the identity on them. To recall how it recovers
incidence, the weight-zero quotient on the covers recovers
graph homology as the maximal torsion-free quotient with
trivial action on an open subgroup. Thus the vertex filtration
is intrinsic. The criterion on finite covers recovers the
vertex groups, with the cuspidal groups distinguished by the
cusp counts on covers
\citep[Proposition~2.4(ix), Theorem~1.6 and Corollary~2.7,
with the May 2020 comments, item~4]{IVCombGC}.
A lifted mark belongs to exactly one lifted vertex group
and a lifted node to exactly two
\citep[Proposition~1.5]{IVCombGC}. Counting lifts is essential
when the two branches lie on the same component downstairs.
\end{proof}

\paragraph{If one retains log inertia instead.}
A different input in \citep[second study, A.6, logarithmic
graphicity]{IVCollarStudies} is worth distinguishing. Over an
algebraically closed log point keep the base inertia action
itself and work with a nonempty set $\Sigma$ of invertible
primes. Assume the two pro-$\Sigma$ groups are identified
compatibly with the inertia actions and that the cusp groups
correspond. With cusps present, \citet[Corollary~4.2,
pp.~52--53]{IVHMNodal} gives graphicity. It applies more
generally to the nodally nondegenerate representations in
their Definition~2.4(iii). There the acting group is procyclic
of type $\widehat{\mathbb Z}^{\Sigma}$, the vertex inertia
images are open in it and at each lifted node the product of
the two incident vertex inertias injects into node inertia
with open image. In the geometric case these conditions follow
from their Remark~2.4.2. In coordinates $a+b=md$ the two
vertex lines have $a=0$ and $b=0$, and their span has index
$|\widehat{\mathbb Z}^{\Sigma}/m\widehat{\mathbb Z}^{\Sigma}|$.
Without cusps use \citep[Corollary~2.7(iii)]{IVCombGC}.
The $\ell$-part of the acting base inertia is infinite and is
carried to the corresponding part, for $\ell\in\Sigma$.
This route would not suffice in Lemma~\ref{lem:cs-graphic}.
The image of $s_t$ intersects the base inertia trivially.

\subsection{The Kummer class of a change of frame}
\label{cs:node-kummer}
Keep the same pointed curve and change the vector at each
node from $N_e$ to $N'_e$. Work over a finite extension $L$
of $k$ splitting the graph, marks and branches. Then
$\delta_e=N'_e/N_e$ lies in $L^\times$, independently of the
choice of branch coordinates. Choose compatible roots
$\delta_e^{1/n}$ and put
\[
  \kappa(\delta_e)(g)=
      \bigl(g(\delta_e^{1/n})/\delta_e^{1/n}\bigr)_n\in T.
\]
Write $D(u)$ for the multitwist with parameter
$u\in\prod_e T$, the product now over nodes alone.
Orient twists by inertia in the smoothing coordinates.

\begin{lemma}
\label{lem:cs-frame-change}
With the resulting identification of geometric groups, the
two outer actions on $G_L$ satisfy
\[
 \rho_{N'}(g)=D\bigl((\kappa(\delta_e)(g))_e\bigr)\rho_N(g).
\]
The parameter map $D$ is injective. Its image is the kernel
of restriction to the punctured component groups among graphic
automorphisms inducing the identity on the underlying graph,
including its branches. Restrictions here are outer.
\end{lemma}

\begin{proof}
For the kernel and injectivity we use
\citet[Definition~4.4, Proposition~4.5, Theorem~4.8(iv)--(v)]{IVHMtwists}.
In particular the kernel includes a factor for a self-node.
The condition on the graph is pointwise, as specified in the
January 2024 comments on Definition~2.6. A multitwist changes
the identifications along the edges while its restriction to
each component is inner. The theorem supplies both the
independence and the exhaustion of these changes.

For the comparison with roots we give the base change in
detail \citep[first study, A.6, normal tensors, and second
study, A.6, tangential comparison]{IVCollarStudies}. Over
the geometric moduli point the universal boundary chart has
one generator $s_e$ per node. Its inertia is $\prod_e T$,
by independent extraction of the roots of these generators.
Pulling back to the standard log point sends $s_e$ to $c_e t$.
This change of log point preserves the geometric group of
the curve by \citet[Theorem~1.15, pp.~1444--1445]{IVLepageCovers}.
Indeed the underlying geometric point is unchanged and the
universal curve on it is saturated. Away from special points
it is strict, at a mark it adds a free generator and at a
node it replaces one generator by the sum of two. For this
last assertion, after pushout to a fine saturated monoid $P$
with image $b$ of the generator, the resulting monoid embeds
in $P^{\rm gp}\oplus\mathbb Z$ as
\[
       \{(p,n):p\in P,\ p+nb\in P\}.
\]
The two new generators are $(0,1)$ and $(b,-1)$. Reducing
a sum by their relation leaves a nonnegative multiple of
one of them plus an element of $P$. This proves the description
and saturation, since the two membership conditions are
saturated.

On the geometric group the resulting universal inertia
homomorphism is the multitwist map itself, with the same
identification of the Tate modules at every node. This is
the part of the proof for which we need
\citet[Lemma~5.4 and Theorem~5.7]{IVHMtwists}.
To apply their local universal comparison take the complete
trait $\bar k[[t]]$ with its closed-point log structure.
The special pointed curve lifts with the prescribed smoothing
directions, by mapping the smooth deformation chart to this
trait with each node coordinate $c_e t$, retaining the other
parameters at the point. In a completed local ring this is
a continuous substitution and restriction to the local ring
gives the morphism to the chart. The residue field is
algebraically closed of characteristic zero, so all primes are
allowed. The theorem identifies the map from the \emph{whole}
universal inertia product before restriction to the trait.
The one-parameter family alone would give only the diagonal
on inertia.

Choose compatible roots of $c_e$ and use their products with
the chosen roots of $\delta_e$ for $c'_e$. On roots of $s_e$
the section fixing the roots of $t$ has multiplier
$g(c_e^{1/n})/c_e^{1/n}$. The quotient of the new multiplier by
the old one is exactly the $n$th coordinate of
$\kappa(\delta_e)(g)$. Functoriality of the outer action gives
the stated formula. Replacing the roots by another compatible
choice adds a coboundary and changes the identification by the
corresponding multitwist. Conjugation on the twist parameters
over $L$ is multiplication by $\chi(g)$, since the nodes are
fixed. Before splitting one must also permute the coordinates.
\end{proof}

\paragraph{Why all roots matter.}
For a field $L$ finitely generated over $\mathbb Q$ we have
\begin{equation}\label{eq:cs-frame-separation}
  L^\times\hookrightarrow H^1(G_L,T),
  \qquad a\longmapsto[\kappa(a)],\qquad T^{G_L}=0.
\end{equation}
Here cohomology uses continuous cocycles. If the class vanishes
then $a$ is an $n$th power in $L$ for every $n$. Indeed the
coboundary at level $n$ changes the chosen root by a root of
unity to one fixed by $G_L$. If $a$ is transcendental extend
it to a transcendence basis. The valuation at $a=0$ extends
to a discrete valuation on the finite extension $L$ of the
rational function field. Its positive integral value on $a$
would be divisible by all $n$, an impossibility. Equivalently,
on a normal projective model over the constant field the
divisor of $a$ vanishes. Normality makes $a$ and $a^{-1}$
regular, hence constant by properness.

The constant field is a number field, and all these roots
in $L$ are constants too. Finite valuations show that $a$
and the roots are units. Now one can use the unit theorem
\citep[Theorem~5.1, pp.~85--89]{rfMilneANT}, since the
intersection of all power subgroups in a finitely generated
abelian group is trivial. There is also the direct proof of
\citet[second study, A.6, Kummer faithfulness]{IVCollarStudies}.
The conjugate absolute values of the roots are bounded by
the maximum of one and those of $a$. The characteristic
polynomials over $\mathbb Q$ of multiplication by these units
have bounded integral coefficients in fixed degree. Thus a
root repeats for two distinct exponents. It follows that
$a$ is a root of unity. So too are all its roots, and their
orders divide the order of the finite group of roots of unity
in the constant field. Taking that order as exponent gives
$a=1$. Finally on each $\mathbb Z_\ell(1)$ an element acting
by a scalar different from one exists by openness of the
cyclotomic image. Torsion-freeness gives the vanishing of
invariants. Both arguments apply again after finite extension.

\subsection{Reconstruction over a fixed field}
\label{cs:node-reconstruction}
There is an earlier local model for this last step.
Over a finite field \citet[Section~6, Propositions~6.1 and
6.4]{IVMochOrder} recovers the order of a rational node
and the identification of two multiplicative torsors at it.
There the curve is stable, the normalization components have
genus at least two and each node joins different components.
The data include the map to the log group of the base and
the two specified inertia maps. The local calculation uses
roots in $xy=t^m$ to read off $m$, then compares the Kummer
characters on the two torsors by composition.

For a sub-$p$-adic base, \citet[Remark~2.8.1]{IVCombGC}
indicates the use of the smooth theorem on the vertices and
of the node calculation with all primes. See also item~5
of the May 2020 comments on applying Corollary~2.8 to
pro-$\ell$ quotients of open subgroups. Here we have used
Corollary~2.7(ii) directly. We know the thickness and are
given only the outer action along the specified section.
The following form of the argument is due to
\citet[first and second studies, A.6]{IVCollarStudies}.

\begin{theorem}[Recovery with the base parameter fixed]
\label{thm:cs-framed-isom}
Let $k$ be finitely generated over $\mathbb Q$. For two
geometrically connected stable pointed curves over $k$ with
nonzero normal vectors and the actions of
\S\ref{cs:node-frame}, the natural map
\[
 \operatorname{Isom}_k((Y,D,N),(Y',D',N'))
 \longrightarrow
 \operatorname{Isom}^{\mathrm{out}}_{G_k}
 ((\Delta_N,\rho_N),(\Delta_{N'},\rho_{N'}))
\]
is bijective. On the right take continuous isomorphisms
intertwining the outer actions, modulo inner automorphisms
of the geometric target. If labels are prescribed, require
the corresponding match of marks on the left and peripheral
conjugacy classes on the right.
\end{theorem}

\begin{proof}
Let $\alpha$ be a class on the right.
By Lemma~\ref{lem:cs-graphic} we know which component groups
correspond, which punctures are marks and which pairs of
punctures have to be identified. The correspondence commutes
with the action of $G_k$ by functoriality of the graphic
identification. Pass to a finite Galois extension $L/k$ fixing
all components, nodes, branches and marks on both sides.

\emph{The component maps.}
Choose a vertex group $U$. Its geometric normalizer is $U$
by \citep[Proposition~1.2(ii)]{IVCombGC}. Its normalizer in
the extension over $G_L$ maps onto $G_L$ since its conjugacy
class is fixed. The resulting outer action on $U$ is the
ordinary arithmetic action for the punctured normalization
component, as in the proof of \eqref{eq:cs-after-inertia}.
It is independent of the gluing parameters. The centre of
$U$ is trivial, so this extension is the pullback of
$\operatorname{Aut}(U)\to\operatorname{Out}(U)$. Thus the
restriction of $\alpha$ gives an isomorphism of the ordinary
arithmetic fundamental groups over $G_L$, up to inner
conjugation by the geometric group of the target component.
Changing the conjugation used to match two chosen vertex
groups has exactly that ambiguity by the normalizer assertion.

By stability these punctured curves are hyperbolic. For any
prime $p$ the field $L$ embeds in a finitely generated
extension of $\mathbb Q_p$. Send a transcendence basis to
indeterminates over $\mathbb Q_p$ and extend the embedding
through the finite algebraic extension. The images of its
generators lie in a finite extension of this rational
function field. Thus \citet[Theorem~A and
Definition~15.4(i)]{IVMochSmooth} applies. It identifies
dominant maps with open homomorphisms over $G_L$ modulo the
indicated conjugation. We use its full profinite assertion.
Theorem~16.5 there gives the geometrically pro-$p$ version,
and the remark following it obtains the profinite assertion
by applying that result also on finite covers.

Apply the theorem in both directions. The maps are inverse
by uniqueness applied to their composites. They extend
uniquely to the smooth proper curves, by the valuative
criterion at the missing points. Each filled point is
identified by its inertia class in the punctured component.
Indeed the distinct cusps have nonconjugate inertia groups
by the same separation used in
Proposition~\ref{prop:cs-all-edges} applied to this smooth
component. Gluing along the matched pairs therefore gives an
isomorphism $f:(Y,D)_L\to(Y',D')_L$. Locally this gluing just
takes the subring of pairs of functions on the branches
having equal values at the node. Conjugating any component
map by an element of $\operatorname{Gal}(L/k)$ gives the map
on the conjugate component, since it induces the prescribed
outer map there and that map has a unique geometric source.
Consequently $f$ descends to $k$.

\emph{The vectors and the given isomorphism.}
Transport $N'$ back by the differential of $f$. After this
identification $\alpha$ fixes all branches and is outerly
trivial on every vertex. Choose the root comparison of
Lemma~\ref{lem:cs-frame-change}. In these coordinates
$\alpha=D(u)$ for some $u\in\prod_e T$. For $g\in G_L$,
equivariance gives
\[
 D(u)\rho_N(g)
   =D\bigl(\kappa(\delta)(g)\bigr)\rho_N(g)D(u)
   =D\bigl(\kappa(\delta)(g)+\chi(g)u\bigr)\rho_N(g).
\]
Since $D$ is injective, each cocycle $\kappa(\delta_e)$ is
the coboundary of $-u_e$. By \eqref{eq:cs-frame-separation}
each $\delta_e=1$. Equality of the vectors after extension
already means that $f$ preserves the given vectors.

Now compare $\alpha$ directly with the isomorphism induced by
$f$. Their quotient is again a multitwist and is fixed by
$G_L$. Each coordinate lies in $T^{G_L}=0$, so $\alpha$ is
the very class induced by $f$. Conversely the construction
of the log curve with fixed parameter is functorial for
isomorphisms preserving the vectors. Two such isomorphisms
inducing the same class agree by uniqueness on the punctured
components. When there are no nodes the twist product is
trivial and the component argument suffices.
\end{proof}

\begin{example}[A change of scale on two lines]
\label{ex:cs-frame-ratio}
Return to the two labelled lines of \S\ref{cs:node-ranks}
over $\mathbb Q$. The three special points fix each
component rigidly. Write $N=q\,\partial_z\otimes\partial_w$.
In the free profinite group on $c,a,b$, the two vertex
groups are generated by $c,a$ and $c^{-1},b$, respectively.
Here $c$ runs around the joint and $a,b$ around one mark
on each side. A twist in one direction fixes the first group
and conjugates the second by $c$
\citep[second study, A.6, four marked points]{IVCollarStudies}.
The arithmetic actions with the labels fixed are isomorphic
exactly when $q=q'$. Already for $q=1$ and $q'=2$, the
quadratic character on $\sqrt 2$ detects the difference.
A coboundary in $T$ vanishes modulo two since $\mu_2$ is
rational. The surface, the phase and the list of five
maximal classes alone cannot make this distinction.
\end{example}

This answers the isomorphism question for the stated
interpretation of scan~49(a). The assumptions on the field,
the group and the choice of parameter enter at separate
steps of the proof. Counting all procyclic subgroups in
49(b) would still count powers. Neither assertion supplies
a comparison for arbitrary morphisms or a presentation of
a category of such objects.

\section{Which boundary does the open variety determine?}
\label{cs:open-boundary}
Take two copies of the sphere with three punctures. This
time form their product instead of sewing them. Write
\[
  C=\mathbb P^1_{\mathbb Q}\setminus\{0,1,\infty\},
       \qquad U=C\times C .
\]
There are six evident ways to approach the boundary, one
for each deleted value of each coordinate. Yet a seventh
boundary curve occurs as soon as we record the ratio of
the coordinates when both approach zero.

This is the example of \citet[both studies, A.6, question
49(c)]{IVCollarStudies}. It separates two issues in
Grothendieck's question on
\href{https://kokunoyumeto.github.io/grothendieck-montpellier-archive/en/III/67/\#s49}{scan~49(c)}
of \cite{GrothCote67}. He asks for an analogue of the
Deligne--Mumford compactification and asks what happens under
specialization. The three question marks belong to the sheet
\citep[scan~49]{IVK67Groups}. See also \citep[N51]{IVNotesBers},
the reading by Claude Opus~5.5 and
\citep[item~147, claim~157 and problem~116]{IVTeachingSlits}.
An earlier reason to look at the boundary occurs in
\citep[scans~402--403]{IVLMModular}. Conditions imposed by
successively forgetting points eventually become vacuous.
The sheet suggests bringing properties of the fundamental
group related to compactification into the comparison.

\subsection{Six boundary curves or seven}
\label{cs:open-blowup}
Even the interior in this example is determined by its
arithmetic fundamental group in the following precise sense.
For strongly hyperbolic Artin neighbourhoods $V,W$ over a
finitely generated extension $k$ of $\mathbb Q$,
\citet[Corollary~1.6, p.~819, and Section~6,
pp.~845--847]{IVSchmidtStix} give a bijection
\begin{equation}\label{eq:cs-artin-isom}
 \operatorname{Isom}_k(V,W)\ \xrightarrow{\ \sim\ }\
 \operatorname{Isom}_{G_k}(\pi_1(V),\pi_1(W))/
              \operatorname{Inn}_{\mathrm{geom}} .
\end{equation}
Here the groups are arithmetic \'etale fundamental groups,
the isomorphisms are continuous over the fixed augmentation,
and we divide by conjugation by the geometric subgroup of the
target. By Definition~6.1 there must be a tower of elementary
fibrations in hyperbolic curves down to $\operatorname{Spec} k$,
each stage admitting an embedding in a product of hyperbolic
curves. For $U\to C\to\operatorname{Spec}\mathbb Q$ the
completions at each stage are trivial projective lines with
three disjoint sections removed. The embeddings are identities.

The tower is used in their proof. The stages are of type
$K(\pi,1)$, so an isomorphism as on the right gives an
isomorphism of \'etale homotopy types over the base field.
Their retraction to geometric maps has trivial kernel on
automorphisms by Theorem~6.2. The induction there first
removes the action on the preceding stage, then applies
curve reconstruction over its function field. The tower need
not be marked in \eqref{eq:cs-artin-isom}.

\begin{proposition}
\label{prop:cs-two-boundaries}
The same $U$ admits two smooth projective compactifications
with reduced strict normal crossings boundaries that are
nonisomorphic as pairs even over $\overline{\mathbb Q}$.
Consequently the arithmetic group of the interior cannot
recover an arbitrary such choice up to isomorphism.
\end{proposition}

\begin{proof}
Start with $X=\mathbb P^1\times\mathbb P^1$ and the six
coordinate fibres $D$. Blow up $(0,0)$ and take the reduced
inverse image of $D$. The two charts have $y=xu$ and $x=yv$.
The reduced boundary has equations $xu=0$ and $yv=0$,
respectively. The exceptional line $F$ parametrizes the
slope $u$ with $v=1/u$ in the other chart. It meets the
strict transforms at two distinct points. This gives seven
geometrically irreducible components in place of six. An
isomorphism of pairs would have to match them. The blow-up
is the identity over $U$, so even the augmented groups are
unchanged.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,line cap=round]
\foreach \offset in {0,6}{
 \begin{scope}[xshift=\offset cm]
 \foreach \i/\a in {0/0,1/1,2/\infty}{
   \foreach \j in {0,1,2}{
    \ifnum\i=0
      \ifnum\j=0\else\draw[black!54] (0,-\i)--(3.1,-\j);\fi
    \else\draw[black!54] (0,-\i)--(3.1,-\j);\fi
   }
   \node[left] at (-.04,-\i) {$x=\a$};
   \node[right] at (3.14,-\i) {$y=\a$};
 }
 \draw[very thick] (0,0)--(3.1,0);
 \foreach \i in {0,1,2}{
    \fill (0,-\i) circle (2.1pt);
    \fill (3.1,-\i) circle (2.1pt);
 }
 \end{scope}
}
\draw[very thick,fill=white] (7.55,0) circle (3.2pt);
\node[above] at (7.55,.09) {$F$};
\node at (1.55,-2.53) {Six components};
\node at (7.55,-2.53) {Seven components};
\end{tikzpicture}
\caption{The two boundary graphs. A dot represents a curve,
a segment an intersection. Blowing up the top crossing
subdivides just the top edge. Crossings in the drawing
without dots carry no incidence.}
\label{fig:cs-six-seven}
\end{figure}

\subsection{The space of normal frames}
\label{cs:open-frames}
Suppose for the moment that a compactification has been
chosen. Let $U$ be smooth, geometrically connected, separated
and of finite type over a field $k$ of characteristic zero.
We may take $X$ smooth and proper over $k$, with $U$ dense
open and the reduced boundary $D=X\setminus U$ a strict
normal crossings divisor. Indeed apply
\citet[Theorem~1.1.15, p.~5, and Section~3.5.3, p.~25]{IVTemkinCompact}
with $Y_0=Y=U$ over $\operatorname{Spec} k$. The initial divisor
is empty. In the proof one takes a proper compactification
and principalizes its complement with modification supported
outside the regular open. The field is excellent and perfect,
so the resulting regular variety is smooth over it. This is
an existence assertion. The preceding example rules out
uniqueness under these conditions alone.

For a single divisor a nonzero normal vector fixes the linear
term of a transverse parameter. At a crossing we need one
such vector for every branch. Grothendieck writes down the
normal lines, their punctured product and descent in
\citep[scans~122--123, (186)--(192)]{IVGroth147}. Note a
distinction between the two bases in those formulas.
In (188) the base is written $D_d$, whereas the maps $s_i$
in (185) and the separate factors in (187) require the
cover $D_d^!$ ordering the $d$ branches. The product descends
together with its acting torus. See
\citep[R122-01 and R123-01]{IVRead147},
\citep[ordering the nodes]{IVVOrdering} and
\citep[projection of frames along a flag]{IVMarche15}.

Here is the algebraic construction on a stratum, following
\citep[first study, A.6, tangential compactification]{IVCollarStudies}.
With boundary branches indexed over a splitting field, put
\[
 S_J=\left(\bigcap_{j\in J}D_j\right)
           \setminus\bigcup_{i\notin J} D_i,\qquad
 T_J=\prod_{j\in J,\ S_J}
        \bigl(N_{D_j/X}|_{S_J}\bigr)^\times .
\]
The product is over the open stratum $S_J$ and each zero
section is removed. We use nonempty $J$ with nonempty stratum.
Rescaling the vectors acts simply transitively in each
geometric fibre. On changing order we move the $j$th vector
into its new slot by the induced map of normal lines.
These maps compose exactly, by the chain rule, and they
intertwine the permutations of the scalar factors. This
is the descent datum for the torsor and its torus.
It is effective, since both are affine over the stratum
and the corresponding algebras descend. Where the Galois
group permutes the strata use this construction on their
union over an orbit.

\begin{proposition}[Tangential restriction]
\label{prop:cs-frame-functor}
There is a natural functor on finite \'etale covers
\[
                 \operatorname{FEt}(U)
               \longrightarrow\operatorname{FEt}(T_J).
\]
Its fibre at a geometric frame is the tangential fibre functor
of that frame. It needs no choice of retraction onto $S_J$.
\end{proposition}

\begin{proof}
We use the log description of the tangential morphisms of
\citet[Section~2]{IVMatsumotoTangential} given by
\citet[Propositions~1--3 and Remark~1]{IVHMNTangent}.
Pull the divisorial log structure back from $X$ along
$T_J\to S_J\to X$. Let $v_j$ be the tautological vector.
For a local equation $x_j$ set $a_j=dx_j(v_j)$, a unit on
$T_J$. The classes $x_j/a_j$ in the pulled-back log
structure give a chart by $\mathbb N^J$. Indeed, if
$x'_j=u_j x_j$ then
\[
 dx'_j(v_j)=(u_j|_{S_J})\,dx_j(v_j)
\]
after pullback. The transition unit for the log element
$x'_j$ is precisely the same restricted unit. Thus the
normalized elements agree on overlaps. As ordinary functions
they would all be zero.

A finite cover of $U$ is tame along $D$ in characteristic
zero. By log purity \citep[Theorem~7.6]{IVIllusieKummer}
it gives a finite Kummer \'etale cover of the pair. Pull this
cover back to the chart just obtained and take compatible
roots of all its generators. In this step the chart map is
$\mathbb N^J\to\mathbb Q_{\geq 0}^J$, understood as the
limit of root constructions with increasing denominators.
Any one finite cover becomes strict \'etale after sufficient
root extraction, using saturated pullback. Indeed locally
one need only clear the finitely many denominators of its
Kummer chart. The underlying root schemes along the stratum
are nilpotent thickenings of $T_J$, locally obtained by
adjoining $z_j$ with $z_j^n=0$. Ordinary finite \'etale covers
are invariant under these thickenings. This produces the
claimed cover of $T_J$, compatibly with further extraction
and with maps of covers. It also proves the assertion on
fibres, by the normalized chart at the given frame.

The construction respects the descent maps above. For
successive transverse choices in a flag, taking the two
sets of roots in succession gives the same comparison up
to the canonical natural isomorphism of Proposition~3 of
\cite{IVHMNTangent}. In local ordered coordinates the two
sets of denominators can simply be cleared at the same
level.
\end{proof}

Keeping the frames together also keeps the torsors of paths
between the resulting fibre functors. Locally, a circuit in
one scalar factor acts on its roots by roots of unity.
The geometric fundamental group of a torus fibre is
$\widehat{\mathbb Z}(1)^J$, with cyclotomic action and
permutation of the factors. A change of origin is a translation
and induces the identity on this abelian geometric group, as
one sees by lifting it through each power map. This explains
the local comparison suggested by \citep[X02]{IVRead149}
for \citep[scan~136, (40) and margin]{IVGroth149}.
It makes no assertion of injectivity in a global group.
Even for a complex line bundle with the zero section removed,
the homotopy sequence has a map from $\pi_2$ of the base
to $\pi_1$ of the fibre. For instance the complement of the
zero section of $\mathcal O_{\mathbb P^1}(-1)$ is
$\mathbb C^2\setminus\{0\}$, which retracts to the simply
connected three-sphere.

\subsection{When the log canonical bundle is ample}
\label{cs:open-ample}
We return to the two compactifications in
Figure~\ref{fig:cs-six-seven}. On a smooth pointed curve the
inequality $2g-2+r>0$ says that the canonical bundle with the
$r$ points added is ample. The same positivity requirement in
higher dimension selects at most one smooth pair. The reason
is the independence of the log canonical ring, familiar from
the theory of open varieties
\citep[Section~1, pp.~3--4, for the case of log general type]{IVAmbroLog}.
Here we give the calculation used by
\citet[first study, A.6, log canonical polarization]{IVCollarStudies}.

\begin{theorem}
\label{thm:cs-ample-boundary}
Let $(X,D)$ and $(X',D')$ be smooth proper compactifications
as above with $\omega_X(D)$ and $\omega_{X'}(D')$ ample.
Every isomorphism of the interiors over $k$ extends uniquely
to an isomorphism of pairs. On any class of interiors for
which the map in \eqref{eq:cs-artin-isom} is bijective, the
augmented arithmetic groups therefore recover these pairs
and their diagrams of normal frames and tangential restrictions.
\end{theorem}

\begin{proof}
Identify the interiors by the given map. Regard
\[
    R(U)=\bigoplus_{m\geq0}
          H^0\bigl(X,\omega_X(D)^{\otimes m}\bigr)
\]
as a ring of rational pluricanonical forms on the common
function field. For its independence we need no positivity.
By weak factorization
\citep[Theorem~0.3.1(1)--(3),(6), pp.~2--3, and
Sections~5.9--5.10]{IVAKMW} the birational comparison over
$k$ factors into blow-ups and blow-downs in smooth centres
disjoint from $U$ and having normal crossings with the
boundary. This version applies over arbitrary fields of
characteristic zero. The intermediate spaces are proper
schemes here since each is projective over one of the
endpoints by part~(5).

Treat one connected centre of codimension $c$ contained
generically in $r$ boundary divisors. We may assume $c\geq2$
since blowing up an effective Cartier divisor changes nothing.
At its generic point choose parameters with the first $c$
cutting out the centre and the first $r$ defining the boundary
branches there. In particular $r\leq c$. Write $f:X_1\to X$
for the blow-up, $F$ for the exceptional divisor and $D_1$
for the reduced inverse image. In a blow-up chart with first
coordinate $x_1$ the Jacobian has factor $x_1^{c-1}$, and the
total transform of $D$ has multiplicity $r$ along $F$. Thus
\begin{equation}\label{eq:cs-open-discrepancy}
 K_{X_1}+D_1=f^*(K_X+D)+(c-r)F .
\end{equation}
The same formula applies component by component for disjoint
centres. For $a\geq0$ we have
$f_*\mathcal O_{X_1}(aF)=\mathcal O_X$. Indeed sections restrict
to regular functions off the centre and extend across it by
normality. Conversely every regular function pulls back to
such a section. The projection formula applied with
$a=m(c-r)$ identifies each graded piece as the same space of
rational forms. Hence it respects multiplication. This proves
independence for the whole factorization.

For an ample bundle on a proper variety the Proj of its
section ring recovers the variety. To see the identification
take a very ample power. Passing to the associated Veronese
does not change Proj. On each affine complement of a hyperplane
section, a regular function becomes a global section of a
power of the bundle after clearing its poles by a power of
the hyperplane equation. Thus the degree-zero localizations
give the original affine charts. Applied at both endpoints
this gives
\[
               X\simeq\operatorname{Proj}R(U)\simeq X'.
\]
Ratios of sections of equal degree give the original map on
function fields. The resulting isomorphism agrees with our
map throughout the interior by separatedness. It carries the
reduced complements to one another and is unique by density.
Taking differentials on the normals and pulling back covers
gives the last assertion by Proposition~\ref{prop:cs-frame-functor}.
\end{proof}

\begin{example}[Which of the two models survives?]
\label{ex:cs-segre-boundary}
For $C\times C$ the six curves have total bidegree $(3,3)$
and the canonical bundle has bidegree $(-2,-2)$. Thus
$\omega_X(D)=\mathcal O(1,1)$. At the crossing $c=r=2$,
so the log canonical bundle on the second model is the
pullback of this one. Its degree on $F$ is zero. In contrast,
blowing up a smooth boundary point adds $F$ in
\eqref{eq:cs-open-discrepancy}, since then $r=1$.

There is an independent surface proof in
\citep[second study, A.6, canonical model of the product]{IVCollarStudies}.
Resolve the birational map by point blow-ups off the interior.
The resulting proper birational morphism to the other smooth
surface factors into point blow-ups too
\citep[Lemmas~54.17.1--2, Tags 0C5R and 0C5S]{IVStacksSurface}.
Over the common open it is an isomorphism. Indeed the inverse
on the open is a section there with closed image by separatedness,
and this image contains the generic point. Thus every centre
lies in the boundary. Point blow-ups preserve normal crossings
on a smooth surface, and the two calculations just made exhaust
the cases, also after splitting a nonrational closed point.
This proves invariance in the surface case without invoking
higher-dimensional factorization.

We can read off the contraction directly. In homogeneous
coordinates on the two lines, put $z_{ij}=x_i y_j$ for
$i,j=0,1$. Pairing the factors in each monomial of bidegree
$(m,m)$ proves generation in degree one. The relation
$z_{00}z_{11}-z_{01}z_{10}=0$ suffices. Indeed the quotient
of the polynomial ring in the four variables by this one
quadric has degree-$m$ dimension
\[
      \binom{m+3}{3}-\binom{m+1}{3}=(m+1)^2 ,
\]
where the second term is zero for $m<2$. This equals the
dimension of the entire space of bidegree $(m,m)$. Hence the
graded surjection is an isomorphism. Its Proj is the Segre
quadric, the original $\mathbb P^1\times\mathbb P^1$. From
the blown-up surface the linear system contracts just $F$.
\end{example}

The two uses of reconstruction are now distinct. In
Theorem~\ref{thm:cs-framed-isom} a chosen vector affects the
arithmetic action. In Theorem~\ref{thm:cs-ample-boundary}
the pair determines the \emph{space} of nonzero vectors.
Nothing here singles out one of them, or guarantees that a
smooth compactification with ample log canonical bundle exists.

\subsection{Extending maps to a tower of curves}
\label{cs:poly-tower}
Return to the six curves of Proposition~\ref{prop:cs-two-boundaries}.
Suppose that every map from the interior of a smooth pair with
normal crossings boundary to $U$ had to extend to the chosen
compactification. Even the identity of $U$ rules out the seventh
curve. An extension from $\mathbb P^1\times\mathbb P^1$ to the
blow-up would have to send $(0,0)$ both to slope~$1$ and to
slope~$2$, by restriction to the arcs $(t,t)$ and $(t,2t)$.
The original surface passes this test for \emph{all} maps.
The reason is that it is a product of stable pointed curves.

The extension theorem is due to
\citet[Corollary~6.2, p.~28]{IVMochExt}.
Its source can be any \emph{toric pair} $(T,T^\circ)$ in the
sense of his Definition~1.2. Here $T$ is noetherian and the
divisorial log structure for $T^\circ\subset T$ is fine, saturated
and log regular, with trivial locus $T^\circ$. Thus $T$ is normal,
and $T^\circ$ is dense in every component. No torus action is
required. Smooth pairs with normal crossings boundary are examples.
At a point on $r$ local branches, cutting out their equations
gives a regular stratum of codimension $r$, the rank of the
characteristic group there.

Work over a field $k$ of characteristic zero. In a
\emph{hyperbolic polycurve}
\[
 U=U_d\longrightarrow U_{d-1}\longrightarrow\cdots
       \longrightarrow U_1\longrightarrow U_0=\operatorname{Spec}k
\]
each stage is a smooth proper family of geometrically connected
curves of genus $g$ with a finite \'etale divisor of degree $r$
removed, where $2g-2+r>0$. Both $g$ and $r$ can vary from stage to
stage, and $r$ can be zero. We follow
\citet[Definition~2.1, pp.~166--167]{IVHoshiPoly}.
Mochizuki allows the presentation of a stage \'etale locally
\citep[Definitions~4.4--4.6, pp.~19--21]{IVMochExt}.
Here the bases are smooth. Over normal bases the completion of a
stage is unique up to unique isomorphism fixing the open
\citep[Definition~2.2, p.~167]{IVHoshiPoly}. Hence the local
completions descend. Indeed their identifications satisfy the
cocycle condition, and the relative dualizing sheaf twisted by the
marked divisor descends with them. It is relatively ample, so one
can descend the graded algebra of its sections and take relative
Proj. The divisor descends without ordering its points.

A polystable compactification replaces the stages by proper stable
pointed curves, smooth over each preceding interior. The boundary
collects the marked sections and the inverse images of the earlier
boundaries. Nodal fibres over the boundary are allowed. The total
pair is toric \citep[Lemma~4.2 and Definition~4.5]{IVMochExt}.
In the local equation $xy=a$ at a node, one adjoins the two branch
generators to the base log structure with their sum equal to the
class of $a$. A marked smooth point contributes just one generator.

\begin{proposition}[The polystable case]
\label{prop:cs-poly-stable}
Suppose each stage has disjoint marked sections and a full level
structure on the Jacobian of the proper curve for some prime
$\ell\geq3$, possibly different at different stages. Then there is
a polystable compactification $(X,U)$. Whenever such a pair exists,
even without the level structures, every $k$-map $T^\circ\to U$
from the interior of a toric pair over $k$ extends uniquely to
$T\to X$. Consequently the pair is independent of the tower.
\end{proposition}

\begin{proof}
These are the saturation hypotheses of
\citet[Definitions~5.6, 7.2--7.3 and Corollary~7.4,
pp.~23, 25, 29--31]{IVMochExt} in characteristic zero.
The level structure trivializes the local system of $\ell$-torsion
of the Jacobian. Induct from the bottom. Once a stage has been
compactified, its toric pair supplies a base to which the
classifying map of the next pointed curve extends with values in
the stack of stable curves, by his Theorem~6.1(3). Pull back the
universal pointed curve.

For extension into an existing tower, use Corollary~6.2 of the
same paper, one stage at a time. A point of the smooth interior of
a fibre gives one more marked point. At each generic point of
the source boundary the local ring is a discrete valuation ring.
Properness of the pulled-back stable curve extends this point
there as a point of the universal curve. That curve over the stack
of stable pointed curves is the stack with one extra mark,
including the stable replacement when the point meets a mark
or a node. This verifies the codimension-one hypothesis of
Theorem~6.1(1)(i). Thus the map into the coarse moduli space with
the extra mark extends everywhere. Over the already extended
base the map from the stable curve to the corresponding coarse
fibre product is proper with finite fibres, since each pointed
stable curve has finite automorphism group. It is therefore finite.
The original lift extends by normality, as detailed below. Uniqueness follows
from density and separatedness. Apply extension to the identity
of the interior in both directions. The composites are identities,
and the resulting isomorphism preserves the divisorial log structures.
\end{proof}

For the three-punctured line $C$ of \S\ref{cs:open-boundary} the
Jacobian in question is zero. This proves the assertion about the
six curves and gives $(\mathbb P^1)^d$ for $C^d$ in every dimension.
There is no reason to include the ordering of a tower in the answer
to scan~49(c).

\subsection{Descending the compactification}
\label{cs:poly-coarse}
Level structures need not exist on the original base. The following
argument of \citet[second study, A.6, Theorems~6.10--6.11,
Definition~6.12 and Theorem~6.13]{IVCollarStudies} passes to a
cover and descends the \emph{scheme}. The distinction matters for
specialization.

\begin{theorem}[A normal compactification of a hyperbolic polycurve]
\label{thm:cs-poly-coarse}
Every hyperbolic polycurve $U$ over $k$ has a normal projective
compactification $Y$ with these two properties.
\begin{enumerate}
\item There is a finite surjection $Z\to Y$ from a normal integral
scheme, restricting over $U$ to a finite \'etale Galois cover
$W\to U$, with $(Z,W)$ a toric pair.
\item For every excellent noetherian toric pair $(T,T^\circ)$
over $k$, each map $T^\circ\to U$ over $k$ extends to $T\to Y$.
\end{enumerate}
Among normal proper compactifications the two properties characterize
$Y$ up to unique isomorphism over the given interior. Every map
between such interiors extends uniquely to their compactifications.
The last two assertions apply to any smooth geometrically connected
interiors for which such compactifications exist.
\end{theorem}

\begin{proof}
\emph{A lifting observation.}
Suppose $P\to B$ is finite and $T$ is normal and noetherian.
A lift to $P$ of a map $T\to B$, given over a dense open in every
component, extends uniquely. Locally take $B=\operatorname{Spec}A$,
$P=\operatorname{Spec}A'$ and an integral affine open
$\operatorname{Spec}R$ of $T$ above $B$. Each element of $A'$
has image in $\operatorname{Frac}R$ integral over $R$, hence in
$R$. The extensions agree by density. This applies even to
constant maps. It also extends any prescribed map from the open
to the spectrum of a finite extension of $k$.

\emph{Obtaining a tower with level.}
By \citet[Section~7, Remark~1, p.~31]{IVMochExt} there is a
connected finite \'etale cover $V\to U$ admitting such a tower
over a finite extension $k'/k$. Here is how the steps fit together.
On the base of the last family take a connected component of the
finite \'etale cover ordering the punctures and trivializing the
$\ell$-torsion. This new base is itself a hyperbolic polycurve over
its field of constants when it has positive dimension
\citep[Proposition~2.3, pp.~167--169]{IVHoshiPoly}.
Indeed for a cover of one stage, normalization of the proper curve
is smooth over the base with reduced inverse image of the punctures
\'etale there, by tame ramification along the sections \'etale
locally. Its Stein factor is finite \'etale over the base and
accounts for the connected components of the fibres. The
Riemann--Hurwitz formula multiplies $2g-2+r$ by the degree on
a connected fibre. Repeat down the tower. By induction the new base
can itself be covered by a tower with level. Pulling the last family
back to it preserves the chosen markings and level. In dimension
one the necessary change of base is simply a finite field extension.

\emph{From the cover to a group action.}
Compactify $V$ over $k'$ by Proposition~\ref{prop:cs-poly-stable}.
Call the result $X_V$. It is projective over $k$ by relative
ampleness at each stage and finiteness of $k'/k$.
Choose a connected finite \'etale Galois cover $W\to U$ dominating
$V$, by taking the normal core of the corresponding open subgroup.
Write $G=\operatorname{Gal}(W/U)$. Normalize $X_V$ in $k(W)$
to obtain $Z$. This is finite over $X_V$
\citep[\href{https://stacks.math.columbia.edu/tag/0335}{Tag~0335}]{Stacks},
so projective, and the inverse image of $V$ is $W$.
Kato's log purity theorem in
\citet[Theorem~3.3, pp.~16--17]{IVMochExt} makes $(Z,W)$
toric. The cover is tame at the generic points of the boundary
since their residue fields have characteristic zero.

A deck transformation $g$ of $W/U$ need not descend to $V$ or
preserve its field of constants. Compose $g$ with $W\to V$.
The resulting map to $\operatorname{Spec}k'$ gives $Z$ a
$k'$-structure by the lifting observation. With \emph{this}
structure extend $W\to V$ given by the composite to $Z\to X_V$.
Lift through $Z\to X_V$ using the specified lift $g$ on $W$.
The result is a $k$-endomorphism of $Z$. The group laws, including
the inverse law, hold because they hold on $W$.

\emph{The quotient.}
Set $Y=Z/G$. To see projectivity, tensor all translates of an
ample line bundle on $Z$. This gives a linearized ample bundle
whose section ring $R$ is finitely generated
\citep[\href{https://stacks.math.columbia.edu/tag/0B5T}{Tag~0B5T}]{Stacks}.
Every element satisfies its monic orbit polynomial. The coefficients
for a finite set of algebra generators generate a noetherian subring
over $k$ over which $R$ is finite. Its submodule $R^G$ is finite
over that subring too. Hence $\operatorname{Proj}(R^G)$ is projective
over $k$ (take a sufficiently divisible Veronese).

The affine charts explain the quotient map. At any finite orbit
choose a section of a very ample power avoiding all its points,
possible since $k$ is infinite. Multiply its translates. The resulting
invariant sections have no common zero, and localization at such a
section, followed by taking degree zero, commutes with invariants.
The charts therefore have the form
$\operatorname{Spec}B\to\operatorname{Spec}B^G$, finite and
surjective. They cover the target too, since $R$ is integral
over $R^G$ and primes over a point of Proj avoid the irrelevant
ideal. The invariant ring is normal by integral closure in its
fraction field. Fibres on geometric points are orbits. Indeed
invariants commute with field extension, and one separates two
distinct finite orbits by averaging a function equal to zero on
one and one on the other. Thus invariant maps descend. For each
affine target open its inverse image is saturated and open, so has
open image under the finite quotient by closedness of the complement.
Descent there is the invariant-ring assertion on affine charts.
In particular $W/G=U$ is open in $Y$ with inverse image $W$.

\emph{Testing a map to the interior.}
For $a:T^\circ\to U$ pull back $W\to U$ to a $G$-torsor
$T'^\circ\to T^\circ$. Normalize $T$ in this finite \'etale
algebra, keeping all components, to obtain $T'$. Excellence
ensures finiteness, and the action extends by normalization.
Then $T'/G=T$. Indeed over each generic point the invariants of
the torsor algebra are the ground field, and on every normal
affine the invariant integral closure is consequently the
original ring.

Again log purity gives a toric pair $(T',T'^\circ)$. Extend
$T'^\circ\to W\to V$ to $T'\to X_V$, first extending the
map to $\operatorname{Spec}k'$. Lift to $Z$ by the observation at
the start of the proof. Thus in the diagram
\[
\begin{array}{ccccc}
 T'^\circ &\longrightarrow& W &\subset& Z\\
 \downarrow &&\downarrow &&\downarrow\\
 T^\circ &\xrightarrow{\ a\ }& U &\subset& Y
\end{array}
\]
the map along the top has extended to $T'$. Its extension is
$G$-equivariant by density. The composite to $Y$ descends to
$T$ as required. In particular this argument never needs a
function field inclusion induced by $a$.

\emph{Uniqueness and maps.}
Given two pairs $(Y_i,U_i)$ satisfying the two properties, take
a covering pair $(Z_1,W_1)$ for the first. Finiteness and normality
identify $Z_1$ with the normalization of $Y_1$ in $k(W_1)$.
Thus the Galois action extends, and $Z_1/G_1=Y_1$ by the same
invariant-ring argument. Since $Z_1$ is of finite type over $k$,
it is excellent. For any $U_1\to U_2$, extend the composite
$W_1\to U_2$ to $Z_1\to Y_2$ by the second property. It is
invariant by density, so descends to $Y_1\to Y_2$. Uniqueness
follows by density and separatedness. Extension therefore respects
composition. Applying this twice to the same interior gives the
unique isomorphism. A polystable compactification already has
both properties, using its identity cover, so the construction
returns it.
\end{proof}

\paragraph{Comparing the covers themselves.}
\label{cs:poly-refinement}
One can also see independence before taking the final quotient
\citep[second study, Theorem~6.11]{IVCollarStudies}.
For two choices $V_i$ dominated by the same $W$, extend
$W\to V_2$ from the first normalization $Z_1$ to $X_{V_2}$
and lift to $Z_2$ by the same finite lifting argument. The
map restricts to the identity of $W$, hence is equivariant and
inverse to the map obtained by reversing the roles. When $W$
changes, pass to a common Galois refinement $W'$. For
$H=\operatorname{Gal}(W'/W)$, the integral closure in $k(W')$
has $H$-invariants exactly the integral closure in $k(W)$.
Thus $Z'/H=Z$ and the remaining quotient gives the same $Y$.

A quotient stack can remember more. Over an algebraically closed
field use $t=z^n$ above $C$, removing $0,\infty$ and all $n$th
roots of unity upstairs. The cover is \'etale on the interior.
Both compactified curves are projective lines, and the coarse
quotient is the $t$-line with its point at infinity. But at zero
the quotient stack has stabilizer $\mu_n$, which varies with $n$.
For general towers the theorem guarantees log regularity upstairs.
It gives no such assertion on the coarse boundary. In applying a
logarithmic specialization theorem one must still supply a model
satisfying its hypotheses.

\subsection{Recovering the pair from the arithmetic group}
\label{cs:poly-isom}
In the product $C^d$ any permutation of the coordinates is an
automorphism. It can change the first projection of the tower.
We should therefore ask for the isomorphism of pairs attached to
a \emph{given} group isomorphism without assuming that it matches
two towers. The extension problem is already solved. The arithmetic
problem is entirely on the interiors.

Let $k$ be sub-$p$-adic, that is, a subfield of a finitely generated
extension of $\mathbb Q_p$. Every finitely generated extension of
$\mathbb Q$ qualifies. Send a transcendence basis to independent
variables over $\mathbb Q_p$ and embed the remaining finite extension
in an algebraic closure. Adjoining the images gives a finite extension
of the rational function field. Write $\Pi_U=\pi_1(U)$ and
$\Delta_U=\ker(\Pi_U\to G_k)$.

\begin{theorem}[Isomorphisms of compactified pairs]
\label{thm:cs-poly-isom}
For hyperbolic polycurves $U,V$ over $k$, let $Y_U,Y_V$ be the
normal compactifications of Theorem~\ref{thm:cs-poly-coarse}. Then
\begin{equation}\label{eq:cs-poly-isom}
 \operatorname{Isom}_k((Y_U,U),(Y_V,V))
 \ \xrightarrow{\ \sim\ }\
 \operatorname{Isom}_{G_k}(\Pi_U,\Pi_V)/
             \operatorname{Inn}(\Delta_V).
\end{equation}
The general dimension assertion uses the preprint of
\citet[Theorem~3.11, pp.~14, 19]{IVCarlsonPoly}.
If either dimension is at most four, one can use
\citet[Theorem~B, pp.~156--157]{IVHoshiPoly} alone for the
interior. For strongly hyperbolic Artin neighbourhoods over fields
finitely generated over $\mathbb Q$, \eqref{eq:cs-artin-isom}
also suffices in every dimension.
\end{theorem}

\begin{proof}
Restriction gives a bijection from the left side to
$\operatorname{Isom}_k(U,V)$. Indeed extend both maps of an
inverse pair and use uniqueness on their composites. The cited
interior theorems identify this intermediate set with the right
side, in each case with conjugation by the geometric subgroup of
the target. For Carlson's convention see p.~5 of his preprint.

Here is the low-dimensional argument used in
\citet[second study, Corollary~6.14]{IVCollarStudies}.
In \citet[Claim~3.18.A, p.~203]{IVHoshiPoly} one inverts the
given isomorphism if necessary so that the smaller dimension is
on the target side. Theorem~3.8 and Corollaries~3.12, 3.15 and
3.16 there treat targets of dimensions one through four,
respectively. The source satisfies the large fundamental group
condition by Proposition~2.7. Over an algebraic closure a
nonconstant map from a normal variety has infinite image on
fundamental groups. The resulting quasi-finite dominant map
forces equality of dimensions. Realize the inverse isomorphism
in the same way. Injectivity for maps in Proposition~3.2(ii)
identifies the composites with the identities. This argument
retains the prescribed class throughout.
\end{proof}

\paragraph{How the dimension restriction is removed.}
\label{cs:poly-stage}
The key issue is whether the map to a stage of the target might
factor through a variety of too small a dimension. We follow the
argument of \citet[Sections~2.2 and 3, especially Proposition~3.15,
Corollary~3.16 and the proof on p.~19]{IVCarlsonPoly} for an
isomorphism. In this case one can keep the isomorphism separate
from the projection to the stage.

Choose a tower for $V$. Put $B=V_m$ for a stage of positive
dimension $m$. Let $\alpha:\Pi_U\to\Pi_V$ be the given
isomorphism. The maps of groups in
\[
  \Pi_{U^0}\longrightarrow\Pi_U
  \xrightarrow{\ \alpha\ }\Pi_V\longrightarrow\Pi_B
\]
are surjective for every nonempty open $U^0\subset U$, by
normality and geometric connectedness of the fibres. The test of
\citet[Definition~3.6 and Theorem~3.7, pp.~191--194]{IVHoshiPoly}
excludes a factorization of this composite through
$\Pi_{U^0}\to\Pi_D$ induced by a smooth surjection $U^0\to D$
with geometrically connected fibres and $D$ normal of dimension
less than $m$. Here $D$ is smooth by descent. Passing the test
at every stage of one tower is called poly-nondegeneracy.

Why does this test suffice? Hoshi constructs the map to the next
curve over a map already obtained to the preceding stage.
After taking the relative algebraic closure of the preceding
function field in the source field, the generic fibre must
have nontrivial image in the geometric curve group. Otherwise
shrinking to a smooth map with geometrically connected fibres
gives precisely the forbidden factorization. The nontrivial
image is finitely generated and normal in an open subgroup of
the geometric curve group, hence open by
\citep[Proposition~2.4(iv), pp.~169--170]{IVHoshiPoly}.
Mochizuki's curve theorem \citep[Theorem~A]{IVMochSmooth}
then applies over the generic field. The extension to the source
uses \citet[Lemmas~2.10, 3.4 and 3.5]{IVHoshiPoly}.
This is the induction in Claim~3.7.C. Applying the test also
to $\alpha^{-1}$ and using Proposition~3.2(ii) finishes the
argument as before.

\paragraph{Making a differential form available.}
\label{cs:poly-form}
A nonzero top logarithmic form on $B$ would be useful here, but
it need not exist on $B$ itself
\citep[Remark~2.21]{IVCarlsonPoly}. By Proposition~2.16 and
Corollary~2.20 of the same preprint we can arrange one on a
connected finite \'etale cover $B'\to B$, over its field of
constants. We recall the mechanism.

One may raise the genera of the proper curves in a tower to at
least two by finite \'etale covers of the opens. On a geometric
fibre of genus zero put three punctures at $0,1,\infty$ and
take $y^5=x(x-1)$. The three ramification indices are five,
giving genus two. In genus one, choose an origin, pull back by
multiplication by two and take a double cover branched at the
four points above one puncture. Their divisor has a square root
in the Picard group since it has even degree and multiplication
by two is surjective on the Jacobian. Riemann--Hurwitz gives
genus three. Additional punctures can simply be removed.

To impose these conditions simultaneously use
\citet[Propositions~2.3--2.4]{IVHoshiPoly}. Each geometric
fibre group embeds as a closed subgroup of the group of its
stage. Thus an open normal subgroup of the latter cuts the
fibre group inside the desired finite-index subgroup. Pull
these finitely many open subgroups back to $\Pi_B$ and
intersect. In the tower of the resulting cover each stage
maps onto the preceding one on fundamental groups. Hence the
image at each stage is contained in the chosen subgroup there,
and each new geometric fibre covers the selected fibre cover,
up to choice of component. Further finite covers cannot decrease
a genus already at least two. This explains the role of the
possibly enlarged field of constants.

For the positivity step take a smooth projective compactification
$P$ of the resulting tower over its completed first curve $A$,
with normal crossings boundary, as in
\citet[(2.15), pp.~9--10]{IVCarlsonPoly}. For the construction
stage by stage see \citet[Theorem~1 and Corollary~1.4]{IVSaitoPoly}.
The marked divisor and the torsion of the Jacobian of order
$N\geq3$ are tame at the boundary in characteristic zero.
These regular log smooth models can change by log blow-ups.
They need not be the quotient of Theorem~\ref{thm:cs-poly-coarse}.

Write $f:P\to A$ and $E=f_*\omega_{P/A}$. For a tower of length
one the assertion is the genus bound. Otherwise $E$ has positive
rank by induction on the geometric generic fibre of $f$, a
compactification of the remaining tower. It has nonnegative
degree by \citet[Theorems~(0.6) and (2.7), pp.~779--780,
785--786]{IVFujitaPoly}. Indeed $f$ has connected fibres by
Stein factorization and geometric connectedness of the generic
fibre. The projective data descend to a finitely generated field
over $\mathbb Q$, which embeds into $\mathbb C$, so the
semipositivity theorem for a compact K\"ahler manifold over a
curve applies. Flat field extension preserves the rank and degree.
Projection and Riemann--Roch give
\[
 h^0(P,\omega_P)=h^0(A,\omega_A\otimes E)
 \ \geq\ \deg E+(g(A)-1)\operatorname{rk}E>0.
\]
An ordinary top form supplies a logarithmic one. It survives on
a resolution of the boundary, and any two smooth proper models
can be compared on a common resolution.

\paragraph{The contradiction over a local field.}
\label{cs:poly-ht}
Assume the forbidden factorization exists. Pull $B'$ back
along $V\to B$ and through $\alpha$ to obtain corresponding
covers $V'$ and $U'$. Pull it back through $\Pi_D\to\Pi_B$
to obtain $D'$. The pullbacks to $U^0$ coincide, so we have
a dense open $U'^0\subset U'$ mapping smoothly onto $D'$.
All these covers are connected since the corresponding maps to
$\Pi_B$ are surjective. Their fields of constants agree with
that of $B'$ since the maps on arithmetic groups preserve the
augmentation. Work over this field. The restricted isomorphism
$\alpha':\Pi_{U'}\to\Pi_{V'}$ remains over its Galois group.

Suppose first that this field $L$ is a finite extension of
$\mathbb Q_p$. For a smooth variety $R/L$ with smooth proper
compactification $\overline R$ and simple normal crossings
boundary $D_R$, the top Hodge piece in degree $m$ is
\begin{equation}\label{eq:cs-poly-ht}
 \bigl(H^m_{\mathrm{\acute et}}(R_{\overline L},\mathbb Q_p)
       \otimes_{\mathbb Q_p}\mathbb C_p(m)\bigr)^{G_L}
 \simeq H^0(\overline R,\Omega^m_{\overline R/L}(\log D_R)).
\end{equation}
See \citet[Remark~1.2.6, p.~7]{IVBhattHT} and
\citet[Theorem~5.5, (5.7)--(5.9), pp.~49--50]{IVLLZHT}
with constant coefficients and no compact support.
The twist selects the summand of differential degree $m$.
Logarithmic poles matter here, since $m$ can be strictly smaller
than the dimension of $R$.

The geometric polycurves are \'etale $K(\pi,1)$ spaces
\citep[Proposition~2.13 and Remark~3.4]{IVCarlsonPoly}.
Thus $\alpha'$ induces an isomorphism on their geometric
cohomology, compatible with the Galois action. Follow the
nonzero form on $B'$ along
\[
 H^0(\overline{B'},\Omega^m(\log D_{B'}))
 \longrightarrow H^0(\overline{V'},\Omega^m(\log D_{V'}))
 \xrightarrow{\ (\alpha')^*\ }
 H^0(\overline{U'},\Omega^m(\log D_{U'})).
\]
The first arrow is injective by dominance in characteristic
zero, as is seen on rational differentials. After the second
arrow restriction to $U'^0$ is still injective by density.
For these geometric pullbacks take compatible compactifications
by resolving graphs. The second arrow uses
\eqref{eq:cs-poly-ht} and does not presume a geometric map.

Yet on cohomology the composite to $U'^0$ factors through
$H^m_{\mathrm{\acute et}}(D'_{\overline L},\mathbb Q_p)$.
Indeed one starts with group cohomology on $B'$, uses the
factorization through the geometric group of $D'$, and takes
the natural comparison map from group to \'etale cohomology
there. This needs no $K(\pi,1)$ assumption on $D'$ or $U'^0$.
Taking the twisted invariants in \eqref{eq:cs-poly-ht} now
gives zero, since there are no $m$-forms in dimension less
than $m$. This contradiction uses only injectivity on forms for
the projection of the tower.

\paragraph{The passage to a local field.}
\label{cs:poly-specialize}
For a general sub-$p$-adic field we explain the specialization
in \citet[Proposition~2.5, Lemma~2.10 and pp.~16--18]{IVCarlsonPoly}.
Embed the common constant field into a finitely generated
extension of $\mathbb Q_p$ and extend scalars there. On
fundamental groups this pulls the arithmetic exact sequences
back along the change of Galois group, since the geometric
groups are unchanged in characteristic zero. All the varieties
are geometrically connected over the common constant field.

Spread the varieties and geometric maps over a smooth integral
base of finite type over a $p$-adic local field with this
function field. Shrink the base to retain the towers, the dense
open, the smooth surjection with geometrically connected fibres,
and smooth proper compactifications with relative simple normal
crossings boundary. Keep a nonzero top logarithmic form on the
stage by spreading it out and shrinking once more. Choose a
closed point. Its residue field is a finite extension of the
local field. In positive base dimension one may take the
valuation of the generic point of the exceptional divisor of
the blow-up at the closed point and then specialize further
along a flag in that divisor. Equivalently cut down by a
regular flag through the point and specialize successively
along its discrete valuation rings. In the latter description
the last residue field is exactly that of the chosen point.

Here only the varieties and the geometric maps are spread out.
At each step pass to a henselian trait. After strict
henselization the specialization isomorphisms of geometric
fundamental groups follow from Lemma~2.10 above, with residue
characteristic zero. They respect the geometric maps and the
outer Galois actions. The generic actions over the henselian
field factor through the residue Galois group. Hence the outer
maps induced by $\alpha'$ and by $\Pi_{D'}\to\Pi_{B'}$ on
geometric groups specialize equivariantly. Both have open
image and both targets are slim, meaning that every open
subgroup has trivial centre
\citep[Proposition~2.4(iii)]{IVHoshiPoly}.

For clarity, let $\beta$ represent such a geometric map. For
each arithmetic source element $s$ choose a target lift $t$
of the same Galois element such that
$c_t\beta=\beta c_s$, where $c$ denotes conjugation.
Existence is outer equivariance. Two choices differ by an
element centralizing the open image, hence coincide. Indeed,
an element centralizing an open subgroup is central in the
open subgroup generated by it and that subgroup. The closed
graph of compatible pairs projects bijectively to the compact
source group, giving a continuous homomorphism
\citep[Proposition~2.5]{IVCarlsonPoly}. This also proves
uniqueness up to geometric conjugation. Thus the factorization
persists on the special fibre, as does the isomorphism, and
the local-field contradiction applies. This explains the
unrestricted dimensional assertion in \eqref{eq:cs-poly-isom}.

\paragraph{If a base is already specified.}
\label{cs:poly-family}
There is a different useful comparison when one wants to
recover just the map to the next curve. Let $S$ be connected
and normal of finite type over a sub-$p$-adic field, $X/S$
a hyperbolic curve and $R/S$ smooth, surjective and of finite
type, with $R$ connected and with geometrically connected
generic fibre. In their preprint
\citet[Theorem~A and Theorem~8.4]{IVHSSFamilies} identify
dominant $S$-maps $R\to X$ with homotopy classes of maps of
profinite \'etale homotopy types over the type of $S$ inducing
open maps on fundamental groups. Their proof compares maps on
the generic fibre using the curve theorem, extends morphisms
by Proposition~7.1 and uses Theorem~6.2 to control homotopies.
The base here is part of the input.

Their Remark~1.1(1) shows why surjectivity appears. Take
$S=\mathbb A^1_k$ and a hyperbolic open $C_0\subset S$.
Use $X=C_0\times S$ with the second projection and
$R=S\times C_0$ with base map given by the second projection
followed by inclusion. Interchanging factors gives an
equivalence of types over the type of $S$, since
$\mathbb A^1_k$ has the type of $\operatorname{Spec}k$ in
characteristic zero. A map over $S$ would have to be dominant
on the generic fibre to be dominant. But a map from the
affine line to $C_0$ is constant over an algebraic closure,
since a nonconstant polynomial cannot omit a finite value.
This relative result cannot simply be iterated with an
unspecified base. For the unmarked towers in
\eqref{eq:cs-poly-isom} it was precisely the test at each
stage that supplied the maps to the successive bases.

\subsection{Keeping all the compactifications}
\label{cs:all-models}
For a general interior we need not choose a single model. Keep both surfaces
of \S\ref{cs:open-blowup}, together with the map contracting
the seventh curve. Now do this for every modification at the
boundary. A reader interested in what can change on the
special fibre can go straight to
Example~\ref{ex:cs-vertical-blowup}.

The graph argument comes from the theory of relative
Riemann--Zariski spaces \citep[Section~2.1, p.~5]{IVTemkinRZ}.
There the system of modifications serves to form a limit of
spaces. Here, following \citet[first study, A.6, system of
models]{IVCollarStudies}, we keep the inverse system of schemes
itself and the maps to it from the common open. This also
lets us compare two degenerations over the \emph{same} base.

\begin{proposition}[Common refinements]
\label{prop:cs-all-models}
Let $k$ have characteristic zero. Consider either of the bases
\[
  S=\operatorname{Spec} k
  \qquad\text{or}\qquad
  S=\operatorname{Spec} k[[t]] .
\]
Let $U$ be smooth, geometrically connected, separated and of
finite type over the fraction field of the base. Take all
proper regular integral $S$-schemes $X$ equipped with a dense
open immersion $j_X\colon U\hookrightarrow X$ over $S$ such
that the reduced complement $D_X$ has strict normal crossings.
For the field these are smooth compactifications. In the
second case $D_X$ includes the reduced special fibre.

With $S$-maps inducing the identity on $U$, these models form
a nonempty cofiltered system, essentially small, with at most
one arrow between any two objects. Each arrow $f\colon X\to Y$
is proper and $f^{-1}(U)=U$. Requiring domination of any
finitely many fixed models gives the same marked pro-object.
An isomorphism of interiors extends uniquely to an isomorphism
of marked pro-objects over $S$.
\end{proposition}

\begin{proof}
The geometric components of the smooth variety $U$ are
disjoint, so it is geometrically integral. In either case
$U\to S$ is separated of finite type. In the second case the
generic point is the principal open where $t$ is invertible.
Both bases are excellent. Apply
\citet[Theorem~1.1.15, pp.~5, 25]{IVTemkinCompact} as in
\S\ref{cs:open-frames}, retaining the component containing $U$.
Finite affine presentations, gluing data and maps between them
form sets, so we may choose a small skeleton.

The closed graph of $f$ in $X\times_S Y$ gives properness
over $Y$. The closed equalizer of two such maps contains $U$,
hence is $X$ by density and reducedness. To see the preimage
assertion, put $W=f^{-1}(U)$. The copy of $U$ inside $W$ is
open and also closed, being the image of a section of the
separated map $W\to U$. The open $W$ in the integral scheme
$X$ is irreducible. Thus $W=U$.

Take the reduced closure $\Gamma$ of the common $U$ in
$X\times_S Y$. Over $U$ in the first factor it is just the
graph of $j_Y$, closed there by separatedness. Thus $\Gamma$
is integral and proper over $S$ and contains $U$ as an open.
All its singularities lie in the closed complement $Z$, taken
reduced. By \citet[Theorem~1.1.11, p.~4, and Section~2.1.9,
p.~9]{IVTemkinCompact}, principalization on this noetherian
quasi-excellent scheme of characteristic zero gives a regular
scheme by blow-ups supported over $Z$. The total transform of
$Z$ is strictly monomial, hence its reduced support has strict
normal crossings. The projections give the required common
refinement. Over a field, weak factorization
\citep[Theorem~0.3.1]{IVAKMW} also gives a zigzag with smooth
centres. We need no factorization of both projections into
such blow-ups.

Models dominating any finite list are cofinal. Those mapping
to any given model form a nonempty connected category, by the
same common refinement argument. For clarity, an arrow of
inverse systems in the pro-category is an element of
\[
  \varprojlim_j\;\varinjlim_i
       \operatorname{Hom}_S(X_i,Y_j).
\]
For each target one can therefore pass to a finer source.
Taking a cofinal subsystem or changing the skeleton preserves
the pro-object. Given $\varphi\colon U\to V$ over $S$, an
isomorphism, simply mark each target by $j_Y\circ\varphi$.
It is then itself a source model, with the identity as a
representative of the desired arrow to that target. Any two
representatives extending $\varphi$ agree after passing to
a common refinement, by the equalizer argument. This proves
compatibility and uniqueness. Applying the construction to
$\varphi^{-1}$ supplies the inverse.
\end{proof}

Consequently, wherever \eqref{eq:cs-artin-isom} is bijective,
reconstruction of the open recovers the marked system over the
field, including the boundary on each model and its spaces of
frames in Proposition~\ref{prop:cs-frame-functor}. The interior
and its maps are part of the assertion. An abstract order of
models would lose even the schemes on which to form the
normal bundles.

\subsection{Which covers specialize?}
\label{cs:strict-log-fibre}
Put $R=k[[t]]$, $F=k((t))$, with $\operatorname{char} k=0$.
On $S=\operatorname{Spec}R$ retain the equation of the closed
point as a log parameter. On $X$ retain all boundary
parameters, including the horizontal ones. In other words,
the log structure consists of the regular functions invertible
on the interior, with their map to the structure sheaf.
The closed fibre $X_0^{\log}$ carries the pullback of this log
structure. For example, where $t=xu$ and the boundary consists
of the two branches $x=0$ and $u=0$, the fibre has equation
$xu=0$ but remembers the map of monoids
\[
              \mathbb N\longrightarrow\mathbb N^2,
                    \qquad 1\longmapsto(1,1).
\]
This is what the word \emph{strict} in strict closed log
fibre specifies. Write $s^{\log}$ for the closed point of
$S$ with its induced log structure.

\begin{proposition}[Specialization over a fixed trait]
\label{prop:cs-model-covers}
For every model of Proposition~\ref{prop:cs-all-models} over
$R$, the restrictions
\begin{equation}\label{eq:cs-model-covers}
 \operatorname{FEt}(U)
   \xleftarrow{\ j_X^*\ }
 \operatorname{KEt}(X^{\log})
   \xrightarrow{\ i_X^*\ }
 \operatorname{KEt}(X_0^{\log})
\end{equation}
are equivalences. Here $\operatorname{KEt}$ denotes finite
Kummer \'etale covers and $i_X$ is the strict closed immersion.
In particular, for a refinement $f\colon X'\to X$,
\[
 f_0^*\colon\operatorname{KEt}(X_0^{\log})
       \longrightarrow\operatorname{KEt}((X'_0)^{\log})
\]
is an equivalence. Comparisons through different refinements
agree up to unique natural isomorphism compatible with the
specified identifications over $\operatorname{FEt}(U)$.
They respect pullback of covers from the base.
\end{proposition}

\begin{proof}
We give the two steps of the argument of
\citet[first study, A.6, logarithmic specialization and
compatibility across models]{IVCollarStudies}. Each model is
flat since its affine rings on nonempty opens are torsion-free
over the discrete valuation ring $R$. Locally $t$ is a unit
times a monomial in the vertical boundary parameters. Indeed
its divisor is supported there and the local rings are regular.
This gives the map to $S^{\log}$, allowing multiplicities.
Every arrow respects the log structures since its inverse
image of the interior is the interior.

The log structure of the model is fine and saturated and
the model is log regular. At a point on $r$ branches the
characteristic monoid is $\mathbb N^r$ and killing the $r$
parameters leaves a regular local ring of dimension smaller
by $r$. Log purity in the form of
\citet[Theorem~7.6, pp.~305--306]{IVIllusieKummer} and
\citet[Proposition~A.10, pp.~57--58]{IVHoshiLog} identifies
the image of $j_X^*$ with the covers tame along the boundary.
The test is on the normalization at the codimension-one
boundary points. Here every residue field has characteristic
zero, so every finite \'etale cover of $U$ passes the test.
Morphisms extend by normalization and respect the divisorial
log structures.

For $i_X^*$ use \citet[Corollary~3.9, pp.~31--32]{IVHoshiLog}.
It applies to a log regular fine saturated source proper over
a fine saturated log base whose underlying scheme is the
spectrum of a complete local ring. In the proof, connected
covers stay connected on restriction by Stein factorization
and completeness. A cover of the strict fibre lifts through
the infinitesimal thickenings by log \'etaleness. The local
Kummer charts over the log regular model give normal completed
local rings for the lift, and proper algebraization gives the
finite log cover. The regularity hypothesis is on the total
log scheme. We have imposed neither reducedness of the special
fibre nor semistability.

Pullback by $f$ commutes with the left restriction in
\eqref{eq:cs-model-covers} and induces the identity on the
common interior. Thus $f^*$ is an equivalence. Commuting
with the right restriction gives the assertion for $f_0^*$.
To see the precise uniqueness, choose quasi-inverses with
their comparison isomorphisms and put
\[
    E_X=j_X^*(i_X^*)^{-1}.
\]
A comparison $H$ from the fibre category of $X$ to that of
$Y$ comes with an identification $E_Y H\simeq E_X$. Given
two such comparisons, compose one identification with the
inverse of the other. Full faithfulness of $E_Y$ lifts this
composite uniquely, object by object, and gives naturality.
Uniqueness gives the cocycle condition for three comparisons.
Without the specified identifications one would have to
allow natural automorphisms. Both restriction squares also
commute with pullback from $S^{\log}$, giving the last claim.
\end{proof}

\paragraph{The sign of a change of parameter.}
\label{cs:parameter-sign}
Apply the same two equivalences to the base itself. The
Kummer \'etale group of $s^{\log}$ identifies with $G_F$.
Thus, with compatible fibre functors, we have
\[
     \pi_1^{\mathrm{k\acute et}}(X_0^{\log})
         \simeq \pi_1^{\mathrm{\acute et}}(U)
                    \quad\text{over }G_F .
\]
Changing paths over a fixed base point permits geometric
conjugation. These are arithmetic groups. To take a limit in
a specified normal direction, use the section
$\sigma_t\colon G_k\to G_F$ acting on coefficients and fixing
compatible roots of $t$, as in the proof of
Proposition~\ref{prop:cs-five-lines}. The arithmetic exact
sequence \citep[\href{https://stacks.math.columbia.edu/tag/0BTX}{Tag~0BTX}]{Stacks}
applies since $U$ is quasi-compact and separated with connected
geometric fibre. Pulling it back gives
\begin{equation}\label{eq:cs-trait-extension}
  1\to\pi_1^{\mathrm{\acute et}}(U_{\overline F})
  \to \pi_1^{\mathrm{k\acute et}}(X_0^{\log})
                      \times_{G_F,\sigma_t}G_k
  \to G_k\to 1 .
\end{equation}
All the models give the same extension in this sense.

For $t'=at$ with $a\in k^\times$ take
$(t')^{1/n}=a^{1/n}t^{1/n}$. Fixing the product forces
the multiplier on the second factor to be the inverse of
the multiplier on the first. Hence in $G_F$,
\[
   \sigma_{at}(g)=\kappa(a)(g)^{-1}\sigma_t(g).
\]
A factor in $1+tR$ has a unique $n$th root with constant
term one by Hensel's lemma and so contributes nothing.
Compare the positive sign in Lemma~\ref{lem:cs-frame-change}.
If $s_e=c_e t$ to first order, then $s_e=(c_e/a)t'$ to
first order. The vector on which $dt'$ takes value one is
$a^{-1}$ times the old vector. Thus the ratio of smoothing
vectors is $a^{-1}$ and the two formulas agree.

\begin{example}[Blowing up a point of the closed fibre]
\label{ex:cs-vertical-blowup}
Use the same $C$ as in \S\ref{cs:open-boundary}, over
$R=\mathbb Q[[t]]$. Start with
\[
  X=\mathbb P^1_R\times_R\mathbb P^1_R,\qquad
  U=C_F\times_F C_F .
\]
The six horizontal divisors and the special fibre form the
boundary. This time blow up only the closed point
$P\colon x=y=t=0$, leaving the whole generic fibre unchanged
\citep[first study, A.6, special fibre example]{IVCollarStudies}.
The chart calculation for $X'=\operatorname{Bl}_P X$ records
both the reduced boundary and the equation of the special
fibre near the exceptional plane.
\[
 \begin{array}{c|c|c|c}
 \text{chart}&\text{substitution}&\text{boundary}&
                   \text{special fibre}\\ \hline
 x & y=xv,\ t=xu & xvu=0 & xu=0\\
 y & x=ya,\ t=yb & yab=0 & yb=0\\
 t & x=tc,\ y=td & tcd=0 & t=0
 \end{array}
\]
In the first two charts the linear term in $t$ in the
relation eliminates $t$ in the completed local ring along
the exceptional divisor. Thus the vanishing factors in the
boundary column are part of a regular system of parameters.
The last chart is affine space over $R$. In particular both
vertical components have multiplicity one. The exceptional
plane parametrizes directions $[x:y:t]$ at $P$, and the
directions in the old fibre form its line $t=0$. Hence
\[
  X'_0=
    \operatorname{Bl}_{(0,0)}
        (\mathbb P^1_{\mathbb Q}\times\mathbb P^1_{\mathbb Q})
       \ \cup_{\mathbb P^1_{\mathbb Q}}\ \mathbb P^2_{\mathbb Q}.
\]
The number of geometric components has gone from one to two.
Yet the categories in Proposition~\ref{prop:cs-model-covers}
agree over the base, as do the extensions
\eqref{eq:cs-trait-extension} for the fixed $t$. Thus even
these data together do not select a special-fibre scheme.
The blow-up is already defined over $\mathbb Q[t]_{(t)}$.
The comparison of covers uses the completed trait, without
assuming an Isom theorem over $\mathbb Q((t))$.
\end{example}

\subsection{Specialization in residue characteristic \texorpdfstring{$p$}{p}}
\label{cs:tame-specialization}
Where did we use residue characteristic zero? In extending
\emph{every} finite \'etale cover across the boundary.
Already a constant field extension shows what can go wrong.

\begin{example}[A cover lost at the vertical divisor]
\label{ex:cs-wild-constant}
Over $\mathbb Z_2$ put the three sections $0,1,\infty$ and
the special fibre in the boundary of the projective line.
At a crossing its local equation is $2z=0$, with $z$ a
parameter at the section. The interior $U$ is the thrice
punctured line over $\mathbb Q_2$. Adjoining $\alpha$ with
$\alpha^2=2$ gives a connected finite \'etale cover of $U$
by Eisenstein's criterion, separability and geometric
connectedness \citep[first study, A.6, wild ramification]{IVCollarStudies}.

At the generic point of the vertical divisor the ring is
$A=\mathbb Z_2[z]_{(2)}$. The polynomial is still Eisenstein.
The ring $A[\alpha]$ is finite over $A$ and all its maximal
ideals contain $\alpha$. Its quotient by $(\alpha)$ is
$\mathbb F_2(z)$, so it is a one-dimensional local domain
with principal maximal ideal. Hence it is a discrete valuation
ring and gives the normalization. Its ramification index
is two. Log purity excludes the cover from
\eqref{eq:cs-model-covers} with this base.
\end{example}

\paragraph{The base in a test for tameness.}
Fix a complete discrete valuation ring $R$ with fraction
field $F$ of characteristic zero and residue field $k$ of
characteristic $p>0$. Keep $U/F$ smooth, geometrically
connected, separated and of finite type. View it as a scheme
over $S=\operatorname{Spec} R$. The change from
$\operatorname{Spec} F$ to $S$ matters even for the preceding
constant cover \citep[Remark~4.3]{IVKerzSchmidt}.

We use the following test from
\citet[first study, A.6, intrinsic tame category]{IVCollarStudies}.
Take any discrete valuation ring $A$ over $R$ with a map
$\operatorname{Spec}\operatorname{Frac}(A)\to U$ over $S$.
Require that the cover on this generic point extend to a
finite Kummer \'etale cover of the trait $\operatorname{Spec} A$
with the log structure of its closed point. The map $R\to A$
need not be local. In particular horizontal divisors are
allowed. The image of the generic point need not be generic
in $U$. Denote the full subcategory passing these tests by
$\operatorname{Tame}_R(U)$.

\begin{proposition}[A cover test independent of a model]
\label{prop:cs-trait-test}
This is a Galois category with the usual geometric fibre
functor, preserved by pullback along $F$-morphisms. Suppose
$X^{\log}$ is an integral log regular fine saturated scheme
proper over $S^{\log}$, with interior $U$. The following
conditions on a finite \'etale cover of $U$ are equivalent.
\begin{enumerate}
\item It belongs to $\operatorname{Tame}_R(U)$.
\item At every codimension-one point of $X\setminus U$ the
normalization is tame. At a point of positive residue
characteristic this requires separable residue extensions and
ramification indices prime to that characteristic.
\item It extends to a finite Kummer \'etale cover of $X^{\log}$.
\end{enumerate}
Consequently \eqref{eq:cs-model-covers} holds with
$\operatorname{Tame}_R(U)$ on the left. Two such strict
closed log fibres have equivalent categories over the base,
even without a common log regular refinement.
\end{proposition}

\begin{proof}
Write $K_A=\operatorname{Frac}(A)$ and $T_A=\operatorname{Spec} A$.
We first work without $X$. The log trait is log regular,
with chart given by a uniformizer. Generic restriction gives
a surjection
\[
  G_{K_A}\longrightarrow\pi_1^{\mathrm{k\acute et}}(T_A^{\log})
\]
by \citet[Theorems~A.1--A.2, pp.~61--65, and
Propositions~A.6, A.10]{IVHoshiLog}. Indeed a nonempty
connected finite Kummer \'etale cover is surjective, log
regular and therefore normal. Being connected and noetherian
it is integral, so its generic fibre stays connected.
Let $J_A$ be the kernel. A finite $G_{K_A}$-set extends
precisely when $J_A$ acts trivially.

For each test, a choice of path gives a map
$\alpha_A\colon G_{K_A}\to\pi_1(U)$ up to conjugation.
Let $N$ be the closed normal subgroup generated by all the
$\alpha_A(J_A)$. Equivalently intersect the open normal
subgroups containing every such image. These form a set,
regardless of the size of the family of traits. Thus the
covers passing the tests are precisely the finite continuous
sets for
\begin{equation}\label{eq:cs-tame-quotient}
                  \Pi_R^t(U)=\pi_1(U)/N .
\end{equation}
This proves the Galois assertion, including closure under
subobjects, quotients, finite sums and finite limits.
Composition of tests proves functoriality.

Given $X$, its local rings at codimension-one boundary points
are discrete valuation rings by normality, and their fraction
field is the function field of $U$. They are among the tests.
Hence (1) implies (2) by log purity on traits. Conditions
(2) and (3) are equivalent by the same theorem on $X$
\citep[Theorem~7.6]{IVIllusieKummer}. The normalization is
finite since $X$ is of finite type over the excellent ring $R$.
For (3) implies (1), properness extends each generic map to
$T_A\to X$. A local log section on $X$ is a regular function
invertible on $U$ \citep[proof of Proposition~A.10,
p.~58]{IVHoshiLog}. Its pullback is nonzero in $A$, hence is a
section of the divisorial log structure on $T_A$. This gives
a log morphism and the required extension by pullback.

Finally \citet[Corollary~3.9]{IVHoshiLog} applies as before.
The comparison and its uniqueness use the identifications
$E_X$ in the proof of Proposition~\ref{prop:cs-model-covers},
now with the common tame subcategory as target. Pullback by
an actual map of models realizes this comparison. The two
restriction equivalences themselves use only the proper log
regular source over the complete noetherian local log base,
with the boundary condition of (2) on its own interior.
\end{proof}

\paragraph{How many traits must one test?}
\label{cs:tame-divisors}
For the present $U/S$ it suffices to test prime divisors
of all normal compactifications over $S$. This connects the
logarithmic argument to the comparison of notions of tameness
by \citet[Theorem~4.4, pp.~12--13]{IVKerzSchmidt} and to the
stronger valuation theorem of
\citet[Theorem~8.11, pp.~32--33]{IVHubnerTemkin}. Here are
the hypotheses and the passage back to our test.

Work component by component on the cover. The base is an
excellent Dedekind scheme. Both schemes of the cover are
regular, separated and of finite type over it. In this setting
Kerz and Schmidt identify divisor tameness with curve tameness,
where dimension is measured over $S$. For example, a finite
extension of $F$ has spectrum of $S$-dimension one.
If there is a regular compactification with normal crossings
boundary, their theorem already allows testing that boundary
alone. The regular compactification is unnecessary for the
next step.

By the cited theorem of H\"ubner and Temkin, divisor tameness
gives tameness at all points of the relative adic space.
In particular, at every $x\in U$ it gives tame extensions
of valued residue fields for every valuation of $\kappa(x)$
over $S$. Their proof detects a nonempty wild locus on
smooth adic spaces by a divisorial point, using fibrations
in curves. Prime divisors on compactifications realize the
divisorial tests over the trait
\citep[Corollary~7.5 and Proposition~8.7]{IVHubnerTemkin}.

Now restrict the valuation of a test ring $A$ to
$\kappa(x)$, where $x$ is the image of its generic point.
If trivial, the map to $x$ extends over $A$ and we just pull
back a finite \'etale cover. Otherwise the value group is a
nonzero subgroup of $\mathbb Z$, so the restricted valuation
ring $B$ is a discrete valuation ring. The finite separable
extensions in the fibre over $x$ are tame there. Even for
this possibly nonexcellent $B$, normalization in such an
extension is finite. Indeed a field basis made of integral
elements, obtained by clearing denominators, spans a lattice whose trace
dual contains the integral closure. The pairing is
nondegenerate by separability and $B$ is noetherian
\citep[\href{https://stacks.math.columbia.edu/tag/0EXQ}{Tag~0EXQ},
Remark~15.114.6]{Stacks}. Log purity on $B$ gives a Kummer
\'etale extension, which pulls back along the log morphism
of traits from $A$. The converse follows by taking the
local rings of the prime divisors as tests.

This comparison gives some control of the boundary even
without resolution. For a fixed connected Galois cover passing
the tests, one can choose a compactification on which the
inertia at \emph{every} point of the normalization has order
invertible there \citep[Theorem~9.3 and
Corollary~9.4]{IVHubnerTemkin}. In their proof the bad loci
on successive normalizations are closed and map into one
another. A compatible family of bad centres would give wild
inertia in the limit. Indeed the inertia subgroups decrease
inside a finite group and their intersection is the inertia
at the limiting valuation. Compactness in the constructible
topologies then makes one of the bad loci empty.
The compactification may depend on the cover. This argument
supplies neither a log regular model for arbitrary $U$ nor
cofilteredness of such models in mixed characteristic.

\paragraph{The arithmetic extension.}
\label{cs:tame-arithmetic}
Apply the comparison to $S$ itself. Its Kummer \'etale group
is the tame quotient $G_F^t$ of $G_F$. Every test maps to
$S^{\log}$ as a log trait, even when the uniformizer becomes
a unit. Thus tame base covers pull back to covers passing
all the tests. A connected base cover stays connected over
$U$ by geometric connectedness. We obtain a surjection
$\Pi_R^t(U)\to G_F^t$. Write $\Delta_R^t$ for its kernel.

A uniformizer $\varpi$ gives the same recipe as in
\eqref{eq:cs-trait-extension}, now using roots of order prime
to $p$. In fact, for the maximal unramified extension
$F^{\mathrm{nr}}$ one has
\[
  F^t=\bigcup_{(m,p)=1} F^{\mathrm{nr}}(\varpi^{1/m}),
  \qquad
  G_F^t\simeq
     \left(\prod_{\ell\ne p}\mathbb Z_\ell(1)\right)\rtimes G_k .
\]
Over the strict henselization, a finite tame extension has
trivial residue extension and degree equal to its ramification
index $m$. Write $\varpi$ as a unit times the $m$th power
of a uniformizer upstairs. The residue field is separably
closed, so Hensel's lemma extracts an $m$th root of the unit.
The resulting root of $\varpi$ has degree $m$ by Eisenstein.
Conversely all these root extensions are tame. The same
lifting puts $\mu_m$ in $F^{\mathrm{nr}}$. This proves the
formulas, with the cyclotomic action, by extending the action
on $F^{\mathrm{nr}}$ to fix the chosen roots of $\varpi$
\citep[first study, A.6, tame specialization]{IVCollarStudies}.

Writing $\sigma_\varpi$ for the resulting section gives
\[
 1\to\Delta_R^t\to
       \Pi_R^t(U)\times_{G_F^t,\sigma_\varpi}G_k
          \to G_k\to 1 .
\]
For $u\in R^\times$ the change to $u\varpi$ multiplies the
section on the left by the inverse prime-to-$p$ Kummer
cocycle of $\bar u$. Lift compatible roots of $\bar u$
by Hensel's lemma and apply the product calculation of
\S\ref{cs:strict-log-fibre}. This extension exists before
one chooses a model. Its interpretation by a strict closed
log fibre uses such a model.

\paragraph{The geometric comparison.}
\label{cs:tame-geometric}
A different operation is to pass to the geometric generic
fibre and then retain the prime-to-$p$ part of its fundamental
group. We spell out the distinction used by
\citet[second study, A.6, higher-dimensional specialization]{IVCollarStudies}.
The order in question is that of the finite monodromy group.
The degree of a non-Galois cover alone is insufficient.

Let $X^{\log}$ be proper and log smooth over the complete
log trait, with fine saturated log structures and
geometrically connected generic fibre, and take $U$ to
be the trivial-log locus. Then
\begin{equation}\label{eq:cs-prime-specialization}
 \operatorname{FEt}(U_{\overline F})^{(p')}
 \simeq
 \operatorname{KEt}_{\mathrm{geom}}
          (X_0^{\log}/s^{\log})^{(p')}.
\end{equation}
This is the Galois-compatible comparison of
\citet[Theorem~1.4, p.~1103, and Corollary~1.16,
p.~1116]{IVKisinCovers}. See
\citet[Theorem~1.12, p.~1442]{IVLepageCovers} for the
formulation with any set of invertible primes. In residue
characteristic zero that formulation lets us keep all primes,
as in \S\ref{cs:node-circles}.

On the right one passes to the limit over finite Kummer
\'etale extensions of the log point, using fibre products in
fine saturated log schemes. A cover and a map of covers are
taken at a finite stage, with further base extension allowed.
At each stage purity extends prime-to-$p$ covers from the
interior. Proper lifting and algebraization compare them with
the closed log fibre. The further input is descent of the
geometric covers to tame extensions. For instance, for a
finite totally ramified Galois extension of $p$-power degree,
\citet[Lemma~1.14 and Proposition~1.15,
pp.~1113--1115]{IVKisinCovers} proves invariance of the
prime-to-$p$ cover category. In a strict local chart the
key calculation is that a $p$th power still generates the
same cyclic group modulo $m$th powers for $(m,p)=1$.
Thus adjoining a new uniformizer in a step of degree $p$
adds no required $m$th roots once one has the old roots
and can extract roots of units. Full faithfulness gives
gluing. We use Theorem~1.4 for the complete comparison.
It gives trivial action of wild inertia on the geometric
prime-to-$p$ group up to inner automorphisms. It does not
identify $\Delta_R^t$ with the unrestricted geometric group
or recover the lost constant cover of
Example~\ref{ex:cs-wild-constant}.

\subsection{Four punctures after reduction}
\label{cs:tame-frobenius}
Even knowing the entire arithmetic \'etale group of the
reduced curve would leave another question. Which
isomorphisms are we asking the group to see?

\begin{example}[A Frobenius twist over sixteen elements]
\label{ex:cs-four-reduction}
Take
\[
  k=\mathbb F_2[a]/(a^4+a+1),\qquad
  U_b=\mathbb P^1_k\setminus\{0,1,\infty,b\}.
\]
The curves $U_a$ and $U_{a^2}$ have isomorphic arithmetic
fundamental groups over $G_k$ but are not isomorphic over
$k$. Both occur by good reduction of four-pointed lines
over the same number field.
\end{example}

\begin{proof}
The operation on four punctures is pointed out by
\citet[p.~5, Frobenius]{IVStixAffine}. The finite field
and the lifts here come from
\citet[first study, A.6, Frobenius example]{IVCollarStudies}.
The quartic has no root in $\mathbb F_2$, and division by
the only irreducible quadratic $T^2+T+1$ leaves remainder
one. Hence $a$ has degree four.

The relative Frobenius $U_a\to U_{a^2}$ fixes the constants
on coordinate rings and sends the target coordinate $w$
to $z^2$. In particular $w-a^2$ pulls back to $(z-a)^2$.
The map is finite and surjective and remains injective on
geometric points after any base change, by the equation
$z^2=w$. It is a universal homeomorphism. Topological
invariance \citep[\href{https://stacks.math.columbia.edu/tag/0BQN}{Tag~0BQN}]{Stacks}
therefore gives an equivalence on finite \'etale covers.
It respects pullback from $k$, proving the group assertion.

Any isomorphism of the opens over $k$ extends across the
punctures by properness and regularity of the completed
curves, in both directions. A projective transformation can
send any three distinct points to $0,1,\infty$ in a prescribed
order. Permuting the four points then gives the six possible
cross-ratios, generated by inversion and $b\mapsto 1-b$.
For our two sets to agree up to projective transformation we
would need
\[
   a^2\in\left\{a,1-a,\frac1a,\frac1{1-a},
                         \frac{a}{a-1},\frac{a-1}{a}\right\}.
\]
Clearing the denominator in any one of these equalities gives
a nonzero polynomial over $\mathbb F_2$ of degree at most
three killing $a$. This also rules out an isomorphism after
extending scalars, with no labelling of the punctures.

For the lift, $a$ has order fifteen since $a^{15}=1$ and
neither $a^3$ nor $a^5=a^2+a$ is one. Sending a primitive
fifteenth root $\zeta$ to $a$ defines a prime over two of
$\mathbb Z[\zeta]$ with residue field $k$. Indeed the distinct
roots of $T^{15}-1$ in characteristic two separate the
cyclotomic factors. The ring localized there is an unramified
discrete valuation ring. Taking fourth sections $\zeta$ and
$\zeta^2$ gives two families with pairwise disjoint markings
in each. Their generic curves over $\mathbb Q(\zeta)$ are
hyperbolic and satisfy the Isom assertion by
\citet[Theorem~A]{IVMochSmooth}, as in the proof of
Theorem~\ref{thm:cs-framed-isom}.
\end{proof}

There is an isomorphism of the two curves \emph{as schemes}.
On coordinate rings send $w$ to $z$ and the constants by
the inverse of squaring. This sends $w-a^2$ to $z-a$.
Compare the exact distinction in
\citet[Theorems~(0.5)--(0.6), p.~138, Theorem~(4.3),
p.~164, and Remarks~(6.4), (7.3)(ii), pp.~183, 189]{Tamagawa1997}.
His finite-field conclusions for affine curves concern
scheme isomorphisms, with hyperbolicity required in the tame
version. For the fixed field, Stix inverts universal
homeomorphisms. In the isotrivial case his Theorem~3.3
\citep[p.~5, with the sketch on pp.~9--10]{IVStixAffine}
states injectivity with dense image for the resulting map
on isomorphisms to the tame group side. The two curves here
are already related by one relative Frobenius. Specializing
covers and preserving the characteristic-zero Isom assertion
over a fixed field are different questions.

\section{Normalized folded slits and smooth sewing}
\label{cs:cut-banks}
Cutting starts with the curve already in the surface. Its two
banks acquire analytic coordinates separately. To see this near
an interior point of a Jordan arc, choose a small topological disk
in a conformal coordinate in which the arc is a crosscut. One
can take the inverse image of a round disk under a topological
straightening. The two sides are Jordan domains. Their Riemann
maps extend homeomorphically to the boundary by Carath\'eodory's
theorem \citep[Theorem~12.14]{IVBishopJordan}. The transitions
between choices on a given bank are analytic by
Proposition~\ref{prop:cs-working-boundary-reflection}. The same
proof works in each sector of a finite embedded star with at least
two rays, trimming the sector by a crosscut. The identification
\emph{between} banks has no such transition argument
\citep[scans~56--58, Theorem~3, Lemma~2 and scholium]{GrothCote67}.
See \citep[S07--S09]{IVNotesShadows},
the reading by Claude Opus~5.5 and \citep[cutting]{IVWeldingStudy}.

With only one ray there is a fold. The model \(z\mapsto z^2\)
takes the open upper half-disk to a disk slit along the positive
radius, pairing \(t\) with \(-t\) on the diameter. Injectivity
on each bank is compatible with this double image. The tip is
a boundary value. The two formulae on scans 57 and 58,
\(f(0)=0\) and \(f(0)=x\), agree on translating the physical tip
\(x\) to zero. The following theorem treats the prime ends and
a precise converse. The broader question in the scholium about
the exact regularity detected by the two bank coordinates remains
separate.

\paragraph{Which point maps to the tip?}\label{cs:slit-marks}
On scans~70--73 Grothendieck asks whether the local surgery lemmas
can be replaced by a global disk problem \citep[Lemma~4]{GrothCote67}.
Part A starts from a slit. Part B starts from the correspondence
of its banks. The distinction matters even for uniqueness
\citep[S23--S26]{IVNotesShadows} \citep[items~221--224]{IVTeachingSlits}.

In A we take the attachment at an endpoint as a hypothesis,
following Claude Opus~5.5. Meeting the outer curve at just one
point would allow the broken line from \(i/2\) through \(1\) to
\(-i/2\) in the closed unit disk. Removing it from the open disk
gives the indicated union of boundaries, yet there are two interior
tips. For the single slit in the drawing, A assumes both curves
rectifiable. The forward uniformization needs neither length bound.
The marginal case with no slit is the Jordan boundary theorem
\citep[Theorem~16.7]{IVMilnorPrimeEnds}. It has no distinguished
pair of root prime ends.

In B, condition 2 on scan~73 reads \(f(0)=0\). An earlier
transcription left \(0\) and \(\omega\) as alternatives
\citep[S26]{IVNotesShadows}, and the second study in
\citep[Part~A, slit uniformization]{IVCollarStudies} took the latter
as a boundary mark. We follow the detailed reading
\citep[scan~73]{IVK67Inverse} for the numeral. The normalization
used in the mathematics below is \(f(1)=0\), as in the
reading by Claude Opus~5.5. Indeed \(0\) in the target is the
removed tip, whereas \(0\) in the source lies in the open disk.
The banks have the common source endpoint \(1\).

\begin{theorem}[Normalized slit uniformization and its quasisymmetric converse]
\label{thm:cs-working-folded-slit}
Let \(V\) be a Jordan domain and let \(I\subset\overline V\) be
a Jordan arc with one endpoint \(b\in\partial V\), its other endpoint
\(a\in V\), and all other points in \(V\). The prime-end closure of
\(V\setminus I\) is a closed disk. It has one prime end at the tip
\(a\), two at the root \(b\), and two banks over the interior of
\(I\). Prescribing their cyclic order, a Riemann map has a unique
normalization sending \(1,\zeta,\bar\zeta\),
\(\zeta=e^{2\pi i/3}\), to the tip and the two root prime ends.

Conversely, prescribe the two bank arcs from \(1\) to \(\zeta\)
and from \(1\) to \(\bar\zeta\), and an orientation-reversing
identification between them. Its extension by the inverse is a
decreasing involution \(H\) of their joined arc, fixing \(1\).
When \(H\) is quasisymmetric on that full arc, the identification
is realized by a disk minus a quasiconformal image of a radial slit.
The normalization with physical tip \(0\) and root \(1\) is unique.
Every quasiconformal slit-pair realization has this full-arc
quasisymmetry. Quasisymmetry on only one bank does not imply it, as
Example~\ref{ex:cs-working-toric-power-fold} demonstrates.
\end{theorem}
\begin{proof}
\label{thm:cs-working-folded-slit:proof}

Complete the attached Jordan arc to a crosscut of the Jordan disk
by continuing its free endpoint along a disjoint arc to a second
boundary point. To do so, straighten the arc in the plane by
Schoenflies for arcs. Prolong the segment beyond the free end up to
its first encounter with the transformed boundary and pull back.
The crosscut divides the disk into two Jordan
disks. The Jordan--Schoenflies theorem, applied with matching
boundary parametrizations on that crosscut, gives a homeomorphism
of the closed disk carrying the original attached arc to a radial
segment. Such a homeomorphism preserves null chains of crosscuts:
uniform continuity, and uniform continuity of its inverse, preserve
the condition that their diameters tend to zero. Thus it induces
the corresponding prime-end identification. In the radial model,
cutting the segment separates its two banks, joins them at one tip
prime end, and gives two root prime ends where they meet the outer
boundary. Its cut-open closure is a closed disk. The Riemann map
extends to the prime-end circle; the physical boundary map is
continuous because the Jordan boundary together with the slit is
locally connected
\citep[Theorems~15.9 and 16.6, pp.~15-5 and 16-2--16-4]{IVMilnorPrimeEnds}.
In a half-plane coordinate the unique real projectivity sending
a positive boundary triple to \(0,1,\infty\) preserves the upper
half-plane. Uniqueness follows also from the quadratic fixed-point
equation of a nonidentity fractional linear map. Hence the stated
normalization is possible and unique \citep[S24]{IVNotesShadows}.
Writing \(f_+,f_-\) for the two bank restrictions gives the
identification \(f_-^{-1}f_+\) in NB~2 on scan~72.

For prescribed folded data we follow the construction of
\citep[first study, A.3, and second study, A]{IVCollarStudies},
giving the extension estimates also at the ends. Use the boundary coordinate
\[
 \rho(t)=e^{2\pi it/3},\qquad -1\leq t\leq1.
\]
Its midpoint is the tip parameter \(1\), and its endpoints are
\(\bar\zeta,\zeta\). In the following real-coordinate argument,
write \(H\) for \(\rho^{-1}H\rho\). It is a decreasing
quasisymmetric involution with \(H(0)=0\) and
\(H(\pm1)=\mp1\). Define
\[
                         k(t)=\frac{t-H(t)}2.
\]
This is an increasing homeomorphism of \([-1,1]\), fixes zero
and the endpoints, and satisfies \(k\circ H=-k\). It is
quasisymmetric: on two adjacent intervals of equal length \(u\),
its image lengths are the averages of \(u\) and the respective
absolute image lengths under \(H\). A ratio in \([M^{-1},M]\)
remains in that interval after the same positive number has been
added to numerator and denominator.

We give the extension with its junction estimates. On the circle
\(\mathbb R/4\mathbb Z\), define the increasing lift
\[
 K(t)=
 \begin{cases}
 k(t),&-1\leq t\leq1,\\
 2-k(2-t),&1\leq t\leq3,
 \end{cases}
 \qquad K(t+4)=K(t)+4.
\]
All its junctions are full reflection junctions. After translating
a junction and subtracting its value, the map there is the odd
extension of an increasing \(M\)-quasisymmetric function \(g\)
on \([0,2]\), with \(g(0)=0\). Consider adjacent intervals of
length \(u\) centered at \(x\), crossing that junction, and
first take \(0\leq x<u\). Their image lengths are
\[
 L=g(u-x)+g(x),\qquad R=g(x+u)-g(x).
\]
Monotonicity and the adjacent-half comparison give
\[
 \frac{g(u)}{M+1}\leq g(u/2)\leq L\leq2g(u).
\]
When \(x\leq u/2\), the interval \([x,x+u]\) contains
\([u/2,u]\). When \(x\geq u/2\), it contains
\([u,3u/2]\). Comparing adjacent intervals of length \(u/2\)
therefore gives
\[
 R\geq\frac{g(u)}{M(M+1)}.
\]
For the upper estimate, compare \([u,u+x]\) with
\([u-x,u]\), and obtain \(R\leq(M+1)g(u)\).
Consequently both \(L/R\) and \(R/L\) are bounded by
\(2M(M+1)\). All the intervals used are in the domain whenever
the original comparison is; in particular, \(3u/2\leq x+u\)
in the case where that interval is used. Negative centers follow
by odd symmetry. For \(u<1/2\), the two original intervals
meet at most one junction. Away from a junction, the original or
reflected quasisymmetry applies. For \(1/2\leq u\leq2\),
continuity and strict increase give a positive minimum and finite
maximum for \(K(x+u)-K(x)\) as \(x\) ranges over one period;
compactness therefore supplies the remaining comparisons. This
proves quasisymmetry on the whole circle.

Return to the original circle by the explicit bi-Lipschitz angular
parametrization \(p:\mathbb R/4\mathbb Z\to S^1\) given by
\[
\begin{aligned}
 p(t)&=e^{2\pi it/3}\quad(-1\leq t\leq1),\\
 p(t)&=\exp\!\left(i\left[\frac{2\pi}{3}
                         +\frac\pi3(t-1)\right]\right)
                         \quad(1\leq t\leq3).
\end{aligned}
\]
Its endpoint values agree on the quotient. The circle map
\(pKp^{-1}\) extends \(\rho k\rho^{-1}\) on the joined
bank arc and fixes the three distinguished parameters.

The control of these junctions cannot be replaced by an arbitrary
linear attachment. Here is an explicit example satisfying the
full-fold hypothesis. Choose \(0<\delta<1/4\), set
\(t_0=1-\delta\), \(d=t_0^2+(1-t_0)^2\), and put
\[
 A(u)=\frac{(u-t_0)|u-t_0|+t_0^2}{d},\qquad 0\leq u\leq1.
\]
This increasing map fixes zero and one and is quasisymmetric.
Indeed, it is an affine rescaling of \(v\mapsto v|v|\).
On one side of zero that map has adjacent-interval ratios between
\(1/3\) and \(3\). For a comparison crossing zero, with
\(r=x/u\in[0,1]\), its ratio is
\[
 \frac{1+2r}{r^2+(1-r)^2},
\]
which is between one and six; negative centers give the reciprocal.
Define an interval homeomorphism
\[
 k_0(t)=t\quad(t\geq0),\qquad k_0(t)=-A(-t)\quad(t\leq0).
\]
Each half is quasisymmetric; near zero both halves together are
bi-Lipschitz since \(A'(0)=2t_0/d>0\). Large comparisons are
controlled by compactness, so \(k_0\) is quasisymmetric.
Its conjugate \(H_0=k_0^{-1}\circ(-\mathrm{id})\circ k_0\)
is the decreasing involution
\[
 H_0(t)=-A^{-1}(t)\quad(t\geq0),\qquad
 H_0(t)=A(-t)\quad(t\leq0).
\]
Its full quasisymmetry can also be checked directly. The inverse is
\[
 A^{-1}(y)=t_0+\operatorname{sgn}(dy-t_0^2)
                         \sqrt{|dy-t_0^2|}.
\]
For the signed-square-root map, same-side comparisons have ratios
between \(\sqrt2-1\) and one, or their reciprocals. A comparison
crossing zero has ratio
\[
 \frac{\sqrt{1+r}-\sqrt r}{\sqrt r+\sqrt{1-r}},
 \qquad 0\leq r\leq1.
\]
Its numerator is between \(\sqrt2-1\) and one and its
denominator between one and \(\sqrt2\), so the ratio is
between \(1-1/\sqrt2\) and one; negative centers give the
reciprocal. Thus a quasisymmetry constant four suffices for
\(A^{-1}\). Both halves of \(H_0\) are quasisymmetric.
They are jointly bi-Lipschitz near zero, since the two one-sided
derivative magnitudes there are \(2t_0/d\) and \(d/(2t_0)\).
Comparisons crossing zero at the remaining scales are controlled
by compactness. This proves full-interval quasisymmetry directly.

Thus \(k_0\) is itself the symmetrizer that equals \(t\) on
the positive half and \(-H_0(t)\) on the negative half.
Reflect it across \(-1\) to a complementary-arc piece of length
\(\delta\). Its reflected values are
\[
 E(-1-v)=-2+A(1-v),\qquad 0\leq v\leq\delta.
\]
At its new attachment point \(x_0=-1-\delta\),
\[
 E(x_0+\epsilon)-E(x_0)=\epsilon^2/d.
\]
An increasing affine segment attached on the other side with
slope \(m>0\) has increment
\(E(x_0)-E(x_0-\epsilon)=m\epsilon\). The ratio is
\(\epsilon/(md)\to0\), so this attachment is not
quasisymmetric. The reflected piece can be arbitrarily short.
This calculation is why the full reflected extension proved
above retains control at every junction.

Extend \(pKp^{-1}\) quasiconformally to a disk map \(B\).
The circle extension theorem is the classical input recalled in
\cite[Section~4, pp.~630--632]{CSBishop2007}. Let
\(I_0=[0,1]\), and take the Riemann map
\(f_0:\mathbb D\to\mathbb D\setminus I_0\) with the three
prime-end values fixed as above. The map
\(z\mapsto\overline{f_0(\bar z)}\) has the same ordered
normalization, so \(f_0(\bar z)=\overline{f_0(z)}\).
Its bank involution is therefore exactly conjugation on the joined
arc, or \(t\mapsto-t\) in the coordinate \(\rho\).
Consequently \(Q=f_0B\) is a quasiconformal map onto the radial
slit disk with precisely the prescribed bank fibers, because
\(kH=-k\).

On the radial slit disk take the Beltrami coefficient of
\(Q^{-1}\); its exact almost-everywhere expression is
\[
 \mu(Q(z))=-\mu_Q(z)\frac{Q_z(z)}{\overline{Q_z(z)}}.
\]
Extend it by zero on the straight slit and outside the disk.
Its essential supremum is less than one. Solve the measurable
Riemann mapping equation for a global quasiconformal map \(F\).
The inverse-coefficient composition formula gives
\((FQ)_{\bar z}=0\), so \(FQ\) is a conformal realization
in \(F(\mathbb D)\setminus F(I_0)\), with the same boundary
fibers. Choose the Riemann map \(\psi:F(\mathbb D)\to\mathbb D\)
with \(\psi(F(0))=0\) and \(\psi(F(1))=1\).
An interior-point disk automorphism followed by a rotation gives
this normalization uniquely.

We spell out the extension and removability facts needed at this
stage. Write \(j(z)=1/\bar z\) and
\(R=FjF^{-1}\), the quasireflection across
\(\partial F(\mathbb D)\). Extend \(\psi\) outside that
quasidisk by \(j\psi R\); the boundary values agree. To check
quasiconformal gluing, straighten the seam by a quasiconformal
chart. On either side of the resulting smooth arc the map has
a common finite distortion bound. On relatively compact pieces
its Dirichlet integral is bounded by a constant times the area
of its image, so the total integral is finite. The matching
continuous boundary traces cancel in integration by parts;
the joined map is in \(W^{1,2}\) and has the same
almost-everywhere distortion bound. This proves that the
extension is quasiconformal. The resulting slit is therefore
the image of the radial slit under the ambient quasiconformal
map \(\psi_{\rm ext}F\), and the physical tip and root are
zero and one.

The same gluing argument proves the local removability assertion
used for uniqueness. A homeomorphism conformal off a quasicircle,
composed with a quasiconformal chart straightening it, is
quasiconformal on both sides with a common bound. The preceding
Sobolev argument makes it quasiconformal across the smooth seam,
and composition back makes the original homeomorphism
quasiconformal. A quasicircle has area zero, by the null-set
property of quasiconformal maps. Its Beltrami coefficient is
therefore zero almost everywhere, so it is holomorphic across
the seam. A quasiarc is contained in a quasicircle, by extending
its straight model segment to a line and applying the same
ambient quasiconformal map. The same removability conclusion
holds for that quasiarc, including its interior endpoint.

For two normalized realizations of the prescribed bank data,
the two continuous closed-disk maps have the same boundary
equivalence relation. Passing through this common quotient
gives a homeomorphism between the physical closed disks; on
their slit complements it is the conformal comparison of the
two Riemann maps. The constructed source slit is a quasiarc,
so the proved removability makes the comparison a conformal
disk automorphism. It fixes zero and the boundary point one,
and hence is the identity. This proves normalized uniqueness.

Conversely, let a quasiconformal map \(A\) carry the radial
slit pair to a given pair, and let \(f\) be its normalized
slit Riemann map. The disk map \(f^{-1}Af_0\) is
quasiconformal and extends quasisymmetrically to the prime-end
circle. It conjugates the radial bank reflection to the full
bank involution. The corresponding disk conjugate of complex
conjugation is an orientation-reversing quasiconformal disk map;
its boundary map is quasisymmetric by the same circle extension
criterion. This proves full-fold necessity.

For comparison, Marshall and Rohde write \(g(0)=0\) with zero
\emph{in} their slit domain. Their tip is \(b=g(1)\). Their
criterion for an existing slit in the disk and Lind's half-plane
version in
\cite[preprint Lemma~2.2, pp.~5--6]{CSMarshallRohde} and
\cite[Lemma~6, p.~156]{CSLind} use both the one-bank
comparison and the endpoint comparison. For the latter, write
\(a(t)=-H(t)\) on the positive real half. Involutivity gives
\(H(-t)=a^{-1}(t)\). Full-fold comparison at zero bounds
\(a(t)/a^{-1}(t)\). If \(a(t)\geq t\), then
\(a^{-1}(t)\leq t\), giving \(a(t)\leq Mt\); the opposite
case gives \(a(t)\geq t/M\). Thus the tip comparison follows
from the full fold.

Conversely, in our angular coordinate suppose that \(a\) is
quasisymmetric and \(ct\leq a(t)\leq Ct\) for \(c,C>0\).
The inverse is quasisymmetric too and satisfies the reciprocal
bounds. Thus \(m|t|\leq |H(t)|\leq N|t|\) on both sides for
some \(0<m\leq N\). For adjacent intervals of length \(u\)
centered at \(0\leq x<u\), the image length of \([x-u,x]\)
lies between \(mu\) and \(Nu\), by adding the two parts at zero.
That of \([x,x+u]\) is at most \(2Nu\). It is at least \(mu/2\)
if \(x\leq mu/(2N)\), by subtraction. Otherwise compare with
\([0,x]\) and its neighbor \([x,2x]\subset[x,x+u]\). With
one-bank constant \(M\) the lower bound is \(mx/M\), hence at
least \(m^2u/(2NM)\). For negative centers interchange the banks.
This gives the full fold. Chordal and angular distances are
bi-Lipschitz equivalent on each of these fixed arcs. The construction
above gives existence for prescribed data satisfying these bounds.
\end{proof}

\begin{proposition}[Power-series encoding and the holomorphy requirement]
\label{prop:cs-working-slit-series}
Take \(V=\mathbb D\) with physical tip \(0\) and root \(1\).
The normalized slit maps of the forward assertion are encoded
bijectively by their Taylor coefficients \((a_m)_{m\geq0}\).
An exact analytic description of the encoding consists of convergence
of \(f(z)=\sum a_mz^m\) on \(\mathbb D\), univalence there,
uniform radial convergence to a continuous boundary function,
\(f(1)=0\), \(f(\zeta)=f(\bar\zeta)=1\), a continuous parametrization
of the outer circle inducing an orientation-preserving homeomorphism
from the quotient \(J_0/(\zeta\sim\bar\zeta)\), where \(J_0\)
is the complementary closed boundary arc, and two homeomorphic bank
parametrizations of one Jordan arc
from zero to one, with its interior in \(\mathbb D\).
These conditions determine \(f(\mathbb D)=\mathbb D\setminus I\).
For the quasiconformal subclass the full folded bank involution is
additionally quasisymmetric.

Every increasing homeomorphism of \([0,1]\) has a graph of length
at most two. Thus graph rectifiability alone supplies no additional
regularity restriction on such a map. A homeomorphism conformal off
a finite-length seam is conformal across it, but continuity on both
sides without interior holomorphy does not imply this conclusion.
\end{proposition}
\begin{proof}
\label{prop:cs-working-slit-series:proof}

In the scholium on scans~73--74 the four entries are the interval
map, the slit, the disk map and the series. Item (d) retains the
conditions on the disk map in (c) \citep[S27]{IVNotesShadows}.
Convergence and boundedness alone would admit \(z^2\).
To restrict the correspondence between (b), (c) and (d) to
rectifiable slits, require finite length of the common bank image.
The step back from (a) is discussed in
Section~\ref{sec:cs-working-toric-boundary}.

Taylor's theorem and uniqueness give the forward encoding. A
continuous extension to the closed disk has uniform radial
convergence by uniform continuity. Conversely the stipulated uniform
radial limit supplies precisely that continuous extension. The
maximum principle gives \(f(\mathbb D)\subset\mathbb D\).
No boundary image point can lie in the interior image: an inverse
branch at such a point would send a sequence of interior points
approaching the boundary to a sequence converging inside the disk,
contrary to injectivity and the prescribed boundary limit. Therefore
the slit is omitted. The image of the boundary traverses the outer
circle once, and traverses the slit once on each bank in opposite
directions. Its winding number about any point of
\(\mathbb D\setminus I\) is one. Uniform radial convergence permits
the argument principle on \(|z|=r\), for \(r\) sufficiently close
to one, and proves that every such point has a preimage. This proves
the exact image and the bijection. It does not impose the stronger,
unnecessary demand that Taylor partial sums converge uniformly on
the boundary.

For an increasing map, the polygonal length over any ordered
partition is at most the total horizontal plus total vertical
increments, namely two. For the removability statement, finite
one-dimensional Hausdorff measure is the classical conformal
removability hypothesis recalled in \cite[Section~1]{CSYounsi}; it applies to
the comparison homeomorphism, which is holomorphic off the seam.
Finally \(F(x+iy)=x+2iy=(3/2)z-(1/2)\bar z\) is a continuous
homeomorphism agreeing across the real line, but its
\(\bar z\)-derivative is \(-1/2\). It is nonconformal on both
open sides, proving why the interior hypothesis is indispensable.
\end{proof}

\subsection{Which functions cross a seam?}\label{cs:seam-functions}

In the proposed Theorem~4 of cote~67
\citep[scans~59--61]{GrothCote67}, one cuts a compact surface
along a graph \(K\) containing its boundary. Mark the vertices
\(S\), allowing circles with no marked point. On the cut surface
one records the separated corners and an involution pairing the
banks, leaving the exterior boundary free. The reverse construction
asks for a conformal structure on the quotient and proposes to
recognize its functions by continuity and holomorphy off \(K\).
Lemma~3 considers two half-disks joined along an interval, then
a single half-disk folded at an endpoint. There are three questions.
Does the sewing exist? Does the identity on the pieces determine
it uniquely? Does \emph{every} such continuous function extend
holomorphically through the interior seams?

An earlier reading of the 12 January margin on scan~61 left
open whether the function was meant to be analytic away from
the curve \citep[S12]{IVNotesShadows}. The later transcription
reads continuity both times. We retain that reading
\citep[M06 and R02]{IVK67Welding}. It alone allows
\(f(z)=\bar z\), with difference quotients \(1\) and \(-1\)
along the two axes. The holomorphy hypothesis below is the one
needed by the construction on scan~59. Compare the interpretation by Claude Opus~5.5 and the arguments in
\citep[S10--S12]{IVNotesShadows} and
\citep[first study, Part~A.3]{IVCollarStudies}.

\begin{proposition}[Rectifiable interior seams]\label{cs:rectifiable-functions}
In a plane domain let \(K\) be closed relative to the domain and
locally a finite union of rectifiable arcs and points. Every
continuous complex function holomorphic off \(K\) is holomorphic
throughout the domain.
\end{proposition}
\begin{proof}
\label{cs:rectifiable-functions:proof}
Work in a small closed rectangle in the domain, with a little room
to spare. Write \(L\) for the combined length of the local arcs
and \(N\) for the number of arcs and points. Divide the rectangle
into cells of side lengths between \(\delta/2\) and \(\delta\).
At most \(O(N+L/\delta)\) closed cells meet \(K\). Indeed, cut
each arc into lengths at most \(\delta\). Each resulting piece
fits in a disk of radius \(\delta\), meeting a bounded number
of cells, even if it runs along a grid line. All other cells have
zero boundary integral. On an exceptional cell subtract one value
of \(f\) before integrating. With \(\omega\) the modulus of
continuity on the rectangle, this bounds the integral by
\(4\delta\,\omega(\sqrt2\,\delta)\). Interior edges cancel.
The integral on the outer boundary is therefore zero in the limit.
The argument applies to every subrectangle. Integrating from a
fixed point along a horizontal and a vertical segment now gives
the same answer in either order. The resulting primitive has
continuous partials \(f\) and \(if\), hence is holomorphic with
derivative \(f\).
\end{proof}

This is the finite-arc case of the removability theorem of
Besicovitch. For the more general length hypothesis see
\citep[Theorem~3.5 and Corollary~3.6, pp.~232--233]{IVYounsiRemovable}.
Consequently, if a sewing has already been realized with such
seams in its conformal coordinates, the proposed rule recovers
the continuous functions holomorphic in the interior. On an
unpaired boundary this is still the larger sheaf of
Proposition~\ref{prop:cs-working-boundary-reflection}. Length
here is measured \emph{on the sewn surface}. As
Proposition~\ref{prop:cs-working-slit-series} shows, a test of
the length of the graph of a monotone boundary function would
accept every increasing homeomorphism of an interval.

\begin{theorem}[Sewing along circles]\label{cs:circle-welding}
Pair finitely many distinct analytic boundary circles of compact
bordered Riemann surfaces by orientation-reversing homeomorphisms.
There is a conformal sewing with locally quasiconformally
straightenable seams if and only if the pairings are quasisymmetric
in boundary coordinates. The sewing is unique under the identity
on the pieces. More generally, if one sewing has locally conformally
removable seams, the same uniqueness holds among all realizations.
\end{theorem}
\begin{proof}
\label{cs:circle-welding:proof}
We use the collar construction of
\citet[Theorems~2.40, 3.1, 3.5 and 3.7, pp.~12--15]{IVRadnellSchippers}.
See also \citep[\S2, pp.~140--141]{IVHamiltonWelding} and the two
treatments in \citep[first study, Part~A.3, and second study,
Part~A]{IVCollarStudies}. Choose disjoint annular collars with
one side outside the unit circle and the other inside. The
boundary orientations are opposite in these coordinates. Write
\(h\) for the resulting increasing circle map from the outside
rim to the inside rim. Here quasisymmetry means that the
lengths of the images of adjacent equal small angular intervals
have bounded ratio in both orders. In the converse direction
a local straightening is understood in a neighborhood of each
seam point on the sewn surface.

Extend \(h\) to a quasiconformal self-map \(H\) of the disk
by the boundary correspondence theorem
\citep[Theorem~1, p.~126]{IVBeurlingAhlfors}, in disk coordinates.
Solve the Beltrami equation on the sphere with the coefficient
of \(H\) in the disk and zero outside, obtaining \(F\).
Use \(F\) on the exterior collar and \(F\circ H^{-1}\) on the
interior collar. They are conformal there by equality of the
respective Beltrami coefficients, and at identified points
\[
  (F\circ H^{-1})(h(\xi))=F(\xi),\qquad |\xi|=1.
\]
Their images meet along \(F(S^1)\) and fill a neighborhood of it.
The resulting charts overlap the original interior charts
conformally and give the required sewing.

Conversely, straighten an open piece of seam quasiconformally.
From each analytic bank the passage to the straightened bank
is quasiconformal up to reflection across the line. Indeed the map from a half-neighborhood
is continuous up to the open interval and takes it to a straight
interval. Reflection gives a local quasiconformal homeomorphism
by the gluing argument in Theorem~\ref{thm:cs-working-folded-slit}.
Extend its Beltrami coefficient by zero off a small
symmetric disk. The normalized global solution commutes with
reflection, so its real trace is quasisymmetric by the boundary
theorem. The remaining change of coordinate is conformal on a
neighborhood of the point and preserves the line, hence locally
bi-Lipschitz. Thus the two boundary maps are locally
quasisymmetric. Composing one with the inverse of the other gives the
pairing. Compactness supplies a uniform bound for small intervals,
and for lengths bounded away from zero the bound follows from
compactness and injectivity. Finally, the comparison of two
sewings is a homeomorphism conformal off the seams. The local
removability argument in the proof of
Theorem~\ref{thm:cs-working-folded-slit} applies in the
straightenable case. Under the general removability hypothesis
this step is immediate. The comparison extends on free boundaries
by reflection and is unique by density of the interiors.
\end{proof}

For the construction by analytic approximation and compactness
see \citep[\S\S1 and 4, pp.~613--615 and 630--632]{CSBishop2007},
including the discussion of Pfluger. The book comparison in
\citep[first study, Parts~A.3 and C]{IVCollarStudies} points to
\citep[Chapter~II, Theorems~6.2--6.3, \S7.5 and Theorem~8.5]{IVLehtoVirtanen}
for boundary extension, sewing and the characterization of a
quasicircle. An arbitrary Jordan seam need not give a
quasisymmetric pairing. Close the two arcs \(y=\pm x^2\),
\(0\le x\le1\), by their vertical chord at \(1\). The points
\((t,\pm t^2)\) are \(2t^2\) apart, yet either connecting subarc
has diameter at least \(t\) for \(0<t<1/2\). This violates the
bounded turning condition for a quasicircle
\citep[\S2.2, pp.~59--60]{IVBishopPeres}. The two Riemann
maps of the complementary domains still exhibit a welding. If
their boundary pairing were quasisymmetric, the comparison with
the quasicircle realization would be M\"obius, a contradiction.

\paragraph{A unique sewing whose continuous functions need not extend.}
\label{cs:snowflake}
Take instead the von Koch snowflake \(\Gamma\). It is a quasicircle.
We use the example of
\citet[\S\S2.2 and 3.5, pp.~59--60 and 95--96]{IVBishopPeres}.
Compare \citep[proof of Theorem~2.12, \S3.2 and Corollary~5.4]{IVYounsiRemovable}.
Give each of the \(3\cdot4^n\) generation-\(n\) arcs equal mass
under the natural probability measure \(\mu\), dividing each
parent's mass equally among its children. The endpoints have
mass zero. Put \(s=\log4/\log3>1\). For initial side length one,
a ball of radius \(3^{-n-1}<r\le3^{-n}\) meets only a bounded
number of these arcs. Indeed they have diameter \(O(3^{-n})\)
by similarity, and their distinct initial vertices lie on a
triangular lattice of mesh \(3^{-n}\). Thus \(\mu(B(z,r))\le C r^s\).
The Cauchy transform
\[
       g(z)=\int_\Gamma\frac{d\mu(w)}{z-w}
\]
is continuous everywhere. The absolute integral within radius
\(r\) is bounded by a constant times
\(\sum_{k\ge0}(2^{-k}r)^{s-1}=O(r^{s-1})\), uniformly in \(z\).
Cutting off the kernel continuously near zero therefore gives
uniform approximation by continuous functions. Away from the
curve \(g\) is holomorphic, and \(g(z)=1/z+O(|z|^{-2})\) at
infinity. Holomorphy throughout the plane would force \(g=0\)
by Liouville's theorem. Hence the rule on scan~59 admits extra
functions even though the comparison \emph{homeomorphism}
extends conformally and the sewing is unique.

\begin{proposition}[Sewing a marked graph]\label{cs:star-welding}
For finitely many paired boundary arcs assume local quasisymmetry
and reversal of the boundary orientation on the open arcs. Allow
paired circles as above and unpaired boundary. Require the
topological quotient to be a Hausdorff oriented surface, with a
disk or half-disk neighborhood at each vertex. Assume each such
neighborhood maps homeomorphically to a straight star in the disk
or half-disk, preserving orientation, with uniformly bounded
quasiconformal distortion on the incident open sectors. Then
cutting and sewing are inverse equivalences on these marked data.
On the sewn side retain the graph with these local models and
locally straightenable open edges. On both sides retain labels,
the ordering of the incident banks and the free boundary.
Morphisms are conformal isomorphisms respecting all these data.
\end{proposition}
\begin{proof}
\label{cs:star-welding:proof}
We use the sector argument of \citep[first study, Part~A.3,
graph welding]{IVCollarStudies}. On an open arc use the local
form of the preceding construction. In straight boundary coordinates
one may restrict to a compact interval, extend the increasing map by
successive reflections in corresponding endpoints and use the
half-plane extension theorem. For short adjacent intervals crossing
a reflection point, the lengths compare by quasisymmetry on the
original side. Indeed the folded union lies in a one-sided interval
of length at most twice the common length, and each interval contains
a part of at least half its length on one side. Subdivision into
a bounded number of comparable intervals gives the bound.
Long intervals are controlled by periodicity of the increments
and compactness for intermediate lengths.

Transfer the complex structures of the open sectors to a straight
star. Their Beltrami coefficients have one bound below one. Set
the coefficient to zero on the rays and at the vertex, a null
set. At a boundary vertex extend by reflection, using the conjugate
coefficient at the reflected point. A normalized solution fixing
\(0,1,\infty\) respects reflection by uniqueness, after extending
by zero outside the disk. In either case the solution supplies
a chart conformal in the original sectors. On overlaps the chart
changes are conformal through the open edges by local removability.
An isolated vertex is then removable by continuity, after reflection
at a free boundary if necessary.

Cutting separates precisely the ordered sectors of these charts,
including the two banks of a fold. The identity on each open
piece extends to its marked boundary by the local model and is
analytic there by reflection. Conversely the identity after
recutting and sewing extends through the open edges and then the
vertices by the same removability argument. Compatible maps on
the cut pieces descend to the quotient by the pairing and extend
in the same way. Their restrictions recover them uniquely.
\end{proof}

\paragraph{Checking the vertex hypothesis.}
Suppose the corners can be straightened by bi-Lipschitz coordinates
to sectors of angles \(\alpha_j>0\), and the identified rays have
smooth changes of radial parameter with positive derivative up to
zero. Choose one parameter on each quotient ray. Let
\(s_{j,-}(r),s_{j,+}(r)\) be its two side functions for sector
\(j\), each increasing from zero, with derivatives bounded above
and away from zero. Set \(\Omega=2\pi\) in the interior and
\(\Omega=\pi\) at the boundary, and \(c=\Omega/\sum_j\alpha_j\).
Place consecutive sectors at starting angles \(\Theta_{j,0}\)
with widths \(c\alpha_j\). For \(u=\theta/\alpha_j\) use
\[
 \log R=c\big((1-u)\log s_{j,-}(r)+u\log s_{j,+}(r)\big),
 \qquad \Theta=\Theta_{j,0}+c\theta .
\]
The common exponent makes the two radii on a glued ray agree.
For fixed angle \(R\) increases from zero, giving the required
homeomorphism on shrinking the star. In logarithmic polar
coordinates the derivative, writing \(s_\pm=s_{j,\pm}\), is
\[
 c\begin{pmatrix}
 (1-u)rs'_{-}/s_{-}+u rs'_{+}/s_{+}
       &\alpha_j^{-1}\log(s_{+}/s_{-})\\
 0&1
 \end{pmatrix}.
\]
The ratios \(s_\pm/r\) stay between positive constants. Thus the
matrix and its inverse are uniformly bounded. Logarithmic polar
coordinates are conformal locally, so this gives the claimed
distortion bound. For one folded half-plane with
\(s_-(r)=s_+(r)=r\) and starting angle zero we recover \(c=2\) and \(z\mapsto z^2\).
This verifies a class of the marked sewings of scan~59. Recovering
the proposed sheaf still requires the separate function extension
test.

\begin{proposition}[Smooth and analytic boundary sewing]
\label{prop:cs-working-smooth-sewing}
An orientation-reversing smooth diffeomorphism between two analytic
boundary circles, with nowhere vanishing derivative, admits conformal
sewing and gives a removable quasicircle seam. The sewing is unique
up to conformal isomorphism preserving the pieces. For a real-analytic
diffeomorphism the seam is analytic.
\end{proposition}
\begin{proof}
\label{prop:cs-working-smooth-sewing:proof}

In angular coordinates the absolute derivative has a positive minimum
and finite maximum by compactness. Reversing the orientation on one
side gives a bi-Lipschitz circle homeomorphism, hence a
quasisymmetric one by the adjacent-interval definition. Its
quasiconformal extension, followed by measurable uniformization as
in Theorem~\ref{cs:circle-welding}, produces the sewing.
The resulting seam is
a quasicircle. Its removability makes the piecewise conformal
comparison of any two realizations conformal, proving uniqueness.
For analytic boundary data, the boundary map has a holomorphic
extension to an annulus. Its derivative is nonzero on the circle;
compactness and local injectivity imply injectivity on a sufficiently
thin annulus. Gluing by this extension gives analytic coordinates
across the seam and proves the final assertion.
\end{proof}

\section{Rectifiable slit welding and its limits}\label{sec:cs-working-toric-boundary}

In scans~58--61 Grothendieck proposes a cutting and welding category and revises its local analytic hypotheses. In scans~72--73 he proposes a converse construction of a rectifiable slit from a ``rectifiable'' interval homeomorphism. The manuscript does not define that adjective for the homeomorphism. Example~\ref{ex:cs-working-toric-cantor} rules out the interpretation
by graph length. It leaves open what stronger class was intended.

A Jordan slit in a disk has two prime-end copies of each interior point, its two \emph{banks}. A conformal uniformization parametrizes each open bank by an interval of its analytic source boundary. We use angular parameters and reverse one orientation so that both increase along the same physical subarc. The bank identification, or welding, matches parameters that have the same physical image. First work away from the tip and root. For the argument and
examples see \citep[Section~20, pp.~52--54]{IVCollarPaper},
\citep[section on welding]{IVRibbonSewing} and
\citep[local obstruction]{IVWeldingStudy}.

\begin{proposition}[The local absolute-continuity obstruction]\label{prop:cs-working-toric-slit-biAC}
If the slit has finite Euclidean length, its bank identification and its inverse are locally absolutely continuous in analytic boundary coordinates. This remains true after analytic changes of either coordinate.
\end{proposition}
\begin{proof}
\label{prop:cs-working-toric-slit-biAC:proof}

We give the localization, because the whole slit complement does not have Jordan boundary. Let $f$ be a bounded injective holomorphic bank chart on
\[
          r_0<|z|<1,\qquad \alpha<\arg z<\beta,
\]
with \(0\le r_0<1\) and \(0<\beta-\alpha<2\pi\).
Assume \(f\) extends continuously to the outer arc, mapping it
injectively onto a rectifiable bank arc disjoint from the interior
image. Fix $\alpha<a<b<\beta$ and $r_0<r_1<1$. The area formula gives
\[
 \int_\alpha^\beta\int_{r_1}^1|f'(re^{it})|^2r\,dr\,dt<\infty.
\]
By Fubini and Cauchy--Schwarz, the radial image has finite length for almost every $t$, since
\[
 \int_{r_1}^1|f'(re^{it})|\,dr
 \leq\left(\int_{r_1}^1|f'(re^{it})|^2r\,dr\right)^{1/2}
                                     \sqrt{\log(1/r_1)}.
\]
Choose such angles $u\in(\alpha,a)$ and $v\in(b,\beta)$. The image of the sector $W=\{r_1<|z|<1,\ u<\arg z<v\}$ is a rectifiable Jordan domain: its four sides are the bank subarc, the two finite radial images and a compact analytic inner image. They meet only at their prescribed endpoints, by the stated injectivity and disjointness.

Let $g:\D\to f(W)$ be a Riemann map. The map $g^{-1}\circ f$ takes the outer circular arc of $W$ to the unit circle. The Jordan boundary extension theorem and Schwarz reflection extend it across every compact interior subarc. Reflecting its inverse too shows that the extension has nonzero derivative. Thus on a neighborhood of $[a,b]$ its boundary parameter is an analytic diffeomorphism $A$, with
\[
                         g^{-1}(f(e^{it}))=e^{iA(t)}.
\]
For a rectifiable Jordan domain, boundary arclength in the Riemann parameter is absolutely continuous, with finite positive density $|g'(e^{i\theta})|$ almost everywhere. Indeed the length on \emph{each} closed subinterval of the arc
equals the integral of this density there
\cite[Theorem~1.1 and Corollary~3.1.1(2)--(4), pp.~1 and 7--9]{CSLiontouNestoridis}.
Taking one endpoint fixed gives absolute continuity. Compare
\citep[Section~5, p.~145]{IVHamiltonWelding} for the Jordan curve case. Compose its arclength coordinate with $A$. Since $A$ and its inverse are Lipschitz on compact subintervals, the bank arclength function $s(t)$ is absolutely continuous and has $s'(t)>0$ almost everywhere.

Its inverse is absolutely continuous as well. In fact, for an increasing absolutely continuous homeomorphism $s:[a,b]\to[c,d]$ with positive derivative almost everywhere, choose $\eta>0$ so that the set $\{s'<\eta\}$ has length less than $\epsilon/2$. If $J$ is a finite union of disjoint intervals in $[c,d]$, then its inverse union $I$ satisfies
\[
      |J|=\int_I s'(t)\,dt,\qquad
      |I|\leq\epsilon/2+\eta^{-1}|J|.
\]
For $|J|<\eta\epsilon/2$ this is the disjoint-interval criterion for absolute continuity of $s^{-1}$.

Apply this result to the two bank arclength coordinates $s_+,s_-$ on the same compact physical subarc. Their identification is $s_-^{-1}\circ s_+$, and its inverse is $s_+^{-1}\circ s_-$. Compositions of increasing absolutely continuous homeomorphisms are absolutely continuous: the first sends disjoint intervals of small total length to disjoint intervals of small total length, to which the second's criterion applies. This proves both conclusions. Analytic coordinate diffeomorphisms and their inverses preserve the same local property.
\end{proof}

\begin{corollary}[Including the endpoints]\label{cs:closed-bank-ac}
In the angular coordinates of Grothendieck's Lemma~4
\citep[scans~71--73]{GrothCote67}, the identification of the
two closed banks of a finite-length slit is absolutely continuous
in both directions.
\end{corollary}
\begin{proof}
\label{cs:closed-bank-ac:proof}
Write \(h\) for the increasing homeomorphism of closed parameter
intervals. Given \(\epsilon>0\), cut off two end intervals with
combined image length below \(\epsilon/2\), using continuity at
the endpoints. On the compact middle interval choose the
absolute-continuity bound for \(\epsilon/2\) by the proposition.
Split any disjoint family of intervals of total length below
that bound at the two cuts. Monotonicity bounds the sum of the
outer image lengths by the two tails. The middle pieces contribute
less than \(\epsilon/2\). Apply the same argument to \(h^{-1}\).
\end{proof}

Thus the reading of the forward assertion in B proposed
by Claude Opus~5.5 holds on the closed intervals.
For the endpoint question in \citep[local obstruction]{IVWeldingStudy},
the additional argument uses finite total variation and continuity
at both ends. It gives integrability of both derivatives, with
no uniform bound on them. Whether the regularity intended on
scan~72 suffices for the converse remains a separate question
\citep[problem~211]{IVTeachingSlits}.

\begin{example}[A rectifiable graph that cannot be a finite-length slit welding]\label{ex:cs-working-toric-cantor}
Let $C$ be the ternary Cantor staircase and put
\[
                         h(t)=\frac{t+C(t)}2,\qquad0\leq t\leq1.
\]
This is an increasing interval homeomorphism with a graph of length at most two, and its inverse is $2$-Lipschitz. It cannot be the bank identification of a finite-length Jordan slit in analytic bank coordinates, even after analytic changes of those coordinates.
\end{example}
\begin{proof}
\label{ex:cs-working-toric-cantor:proof}

Continuity, endpoint values and $h(t)-h(s)\geq(t-s)/2$ for $s<t$ give the homeomorphism and inverse bound. For any ordered partition, the graph's polygonal length is at most the sum of its horizontal and vertical increments, namely two. Since $C$ is constant on the complementary intervals of the measure-zero Cantor set, $h'=1/2$ almost everywhere. But
\[
 C(2/9)=1/4,\qquad C(1/3)=1/2,
\]
so on the compact interior interval $[2/9,1/3]$ one has
\[
 h(1/3)-h(2/9)=\frac{13}{72},\qquad
 \int_{2/9}^{1/3}h'(t)\,dt=\frac4{72}.
\]
Thus $h$ fails local absolute continuity in the interior, contradicting Proposition~\ref{prop:cs-working-toric-slit-biAC}. Analytic changes cannot eliminate this contradiction, because composing back with their local inverses preserves absolute continuity.
\end{proof}

The Cantor example tests absolute continuity
\citep[S25]{IVNotesShadows}. The next example from
\citep[second study, Part~A]{IVCollarStudies} passes that test.
Both \(t^2\) and \(\sqrt t=\int_0^t(2\sqrt s)^{-1}\,ds\) are
absolutely continuous up to the endpoints. The obstruction concerns
the different requirement in Theorem~\ref{thm:cs-working-folded-slit}.

\begin{example}[A different obstruction at the fold]\label{ex:cs-working-toric-power-fold}
The map $h(t)=t^2$ on $[0,1]$ is quasisymmetric, but its bank-exchanging involution
\[
 H(t)=\begin{cases}-t^2,&t\geq0,\\ \sqrt{-t},&t\leq0\end{cases}
\]
on $[-1,1]$ is not quasisymmetric. Therefore one-bank quasisymmetry is not the full-fold condition in the classical quasiconformal slit criterion.
\end{example}
\begin{proof}
\label{ex:cs-working-toric-power-fold:proof}

For adjacent intervals of length $\delta$ about $t\geq\delta$, the ratio of the $h$ increments is $(2t+\delta)/(2t-\delta)$, between one and three. At the common endpoint of the two banks, however, the two $H$ increments have lengths $\delta^2$ and $\sqrt\delta$, with unbounded ratio $\delta^{-3/2}$. The classical criterion imposes both the one-bank bound and comparability across the fold \cite[preprint Lemma~2.2, pp.~5--6]{CSMarshallRohde}, also stated in \cite[Lemma~6, p.~156]{CSLind}. The example excludes a quasiconformal slit-pair realization; it does not exclude every possible Jordan realization.
\end{proof}

\begin{proposition}[Rectifiable inputs need not have a rectifiable output]\label{prop:cs-working-toric-rectifiable-inputs}
There are two rectifiable Jordan input domains and an arclength-preserving boundary identification that has a conformal welding but has no rectifiable Jordan welded seam. Consequently arbitrary rectifiable inputs do not give a cutting and welding equivalence whose output seams must be rectifiable.
\end{proposition}
\begin{proof}
\label{prop:cs-working-toric-rectifiable-inputs:proof}

Bishop constructs such input domains and an identification with a positive-area welded curve \cite[unnumbered Theorem, pp.~61--62]{CSBishop1990}. If the same inputs had a rectifiable Jordan realization, that seam would be conformally removable. The comparison of the two realizations is a sphere homeomorphism conformal off the rectifiable seam, and hence M\"obius. A M\"obius map preserves zero spherical area, whereas the other seam has positive area. This is impossible. The removability and comparison statement is recalled precisely in \cite[\S1]{CSYounsi}. This deduction uses Bishop's known example, not a new construction. It does not use the invalid general inference that every non-M\"obius map conformal off a curve must send that curve to a different M\"obius class; Younsi explains that distinction and treats the positive-area case separately in Theorem~4.1.
\end{proof}

In Bishop's example the circle correspondence in Riemann
coordinates is itself absolutely continuous in both directions.
Indeed on each rectifiable Jordan boundary we can pass from
angle to arclength and back by the argument of
Proposition~\ref{prop:cs-working-toric-slit-biAC}. In arclength
the pairing is an isometry. This gives a limitation for a
\emph{closed} seam. A single slit requires two banks in the
boundary of the same cut disk, so this example alone does not
decide its converse problem.

Quasisymmetric circle identifications supply the classical controlled sewing class \cite[\S4, pp.~630--632]{CSBishop2007}; the resulting removable seam gives the corresponding uniqueness. Toric analytic pairings lie in that class. For a finite graph of seams Proposition~\ref{cs:star-welding} spells out the surface topology and vertex charts needed in that argument. The example in \S\ref{cs:seam-functions} explains why uniqueness alone does not identify the function sheaf. The elementary corrections on scans~55--61 likewise require holomorphy away from the seam: continuity on both sides alone says nothing of that kind. At a slit tip the normalized value is a boundary prime-end value; an interior point of a uniformizing disk cannot map to a removed tip. These qualifications preserve the valid analytic statements without promoting the notes' unfinished category to an unrestricted theorem.

\subsection{Which parameter measures the seam?}\label{cs:graph-welding}

The graph of the map in Example~\ref{ex:cs-working-toric-cantor}
has a stronger property than finite length. On any subinterval
its length is at most \(\Delta x+\Delta h\), hence at most
\(\sqrt 2\) times the chord. Yet horizontal displacement
misses some of the variation. Here are two ways to ask what
a conformal parameter detects, following
\citep[comparison of boundary regularity]{IVWeldingStudy}.
Readers interested in the hyperbolic metric can go directly
to Section~\ref{cs:collar-equation}.

\paragraph{A graph with its horizontal parameter.}
For a continuous real function \(u\) on the line put
\(F(x)=x+i u(x)\). Write \(G_\pm\) for the conformal maps
of the upper and lower half-planes onto the regions above and
below the graph, fixing infinity, and \(g_\pm\) for their
boundary values. In the terminology of Matsuzaki and Tao the
graph weldings are
\[
  \varphi_\pm=g_\pm^{-1}F,\qquad
  \varphi_\pm^{-1}=\operatorname{Re}g_\pm .
\]
The two-sided welding from the upper to the lower parameter is
\(\varphi_-\varphi_+^{-1}\). It forgets the horizontal coordinate.

Suppose the graph is locally rectifiable. Then each
\(\varphi_\pm^{-1}\) is locally absolutely continuous, and each
\(\varphi_\pm\) is locally absolutely continuous exactly when
\(u\) is. For the forward passage from \(u\) see
\citep[Theorem~3.7, pp.~11--12]{IVGraphJuly}. Both directions
and both half-planes are explicit in
\citep[Theorem~2.5 and Corollary~2.6, pp.~8--9]{IVGraphDecember}.

Indeed let \(\sigma\) measure signed arclength along \(F\) from
\(F(0)\), and let \(\tau_\pm\) measure it in the two conformal
parameters with the same origin. On compact intervals,
\(\tau_\pm\) and their inverses are absolutely continuous.
To see the localization on an unbounded graph, close a slightly
larger boundary arc by a rectifiable crosscut on the chosen side.
Short segments from interior points to nearest boundary points,
joined by an interior polygonal path with loops erased, suffice.
Reflection in the parameter interval reduces the assertion to
the rectifiable Jordan case of
Proposition~\ref{prop:cs-working-toric-slit-biAC}
\citep[Theorem~2.3 and Corollary~2.4, pp.~6--8]{IVGraphDecember}.
This also gives local absolute continuity of \(g_\pm\), since
arclength parametrization is Lipschitz. Now
\[
   \varphi_\pm=\tau_\pm^{-1}\sigma,\qquad
   \sigma(b)-\sigma(a)=\int_a^b\sqrt{1+u'(x)^2}\,dx
   \quad\text{if \(u\) is locally absolutely continuous}.
\]
Conversely, local absolute continuity of \(\varphi_\pm\) gives
that of \(F=g_\pm\varphi_\pm\), using monotonicity of the inner
map for the disjoint-interval test. Taking imaginary parts recovers
\(u\). For \(u(x)=x^2\) the speed is \(\sqrt{1+4x^2}\). For
the Cantor example extend \(h\) by the identity outside \([0,1]\)
and put \(u=h\). The chord estimate still holds everywhere by
monotonicity. Both graph weldings fail the test on
\([2/9,1/3]\), even though their inverses pass it.

\paragraph{A closed seam with just its welding.}\label{cs:chord-welding}
For a closed Jordan curve the \emph{chord-arc} bound compares the
length of the shorter of the two arcs with the distance between its
endpoints, uniformly in the endpoints. How could a correspondence
of angles detect that length? The following comparison explains the
test in Liu's preprint \citep[Theorem~1.1, pp.~2--3]{IVLiuChordArc}.
It concerns a closed quasicircle and will not be used to construct
slits or caps.

Let \(g\) map the disk conformally onto the bounded component
of the complement of a plane quasicircle \(\Gamma\), and \(f\)
the exterior disk onto the other component, fixing infinity.
Use the welding \(h=f^{-1}g\) on the circle. Assume it is
\emph{strongly quasisymmetric}. In angular length this means
\[
   \frac{|h(E)|}{|h(I)|}\le C
       \left(\frac{|E|}{|I|}\right)^\alpha
       \qquad(E\subset I,\ E\text{ measurable},\ I\text{ an arc})
\]
with fixed \(C,\alpha>0\). Equivalently, the angular map is
absolutely continuous and its derivative is an \(A_\infty\)
weight, meaning that its integral satisfies this estimate.
For integrable functions modulo constants put
\[
 v_I=|I|^{-1}\int_I v,\qquad
 \|v\|_{\mathrm{BMO}}=\sup_I |I|^{-1}\int_I|v-v_I|.
\]
On the space of finite norm the positive and negative Fourier
projections \(P_\pm\) are bounded. Write \(B_\pm\) for their
ranges. Thus \(B_+\) consists of the boundary traces of analytic
functions of bounded mean oscillation (\(\mathrm{BMOA}\)).
Composition \(C_h v=v\circ h\) is a bounded automorphism
\citep[pp.~2 and 4--5]{IVLiuChordArc}. For the line see
\citep{IVJonesBMO} and \citep[Theorem~3.5]{IVMatsuCauchy}.

Liu's criterion says that \(\Gamma\) is chord-arc precisely when
\(A_h=P_+ C_h|_{B_+}\) is a bounded isomorphism of \(B_+\).
The same holds for \(h^{-1}\). In this last direction even the
lower bound
\[
 \|A_{h^{-1}}\psi\|_{\mathrm{BMO}}\ge c\|\psi\|_{\mathrm{BMO}}
 \qquad(\psi\in B_+,\ c>0)
\]
suffices to recover the geometry.

\paragraph{How the projection enters.}
For a chord-arc curve the analytic input is the bounded Cauchy
jump decomposition of \(\mathrm{BMO}(\Gamma)\), defined with
arclength on connected arcs, into its interior and exterior
analytic trace spaces. We use its closed-curve formulation in
\citep[Theorem~3.3 and Proposition~3.4, p.~9]{IVLiuChordArc},
which invokes the Cauchy integral result of
\citep{IVLiuShenJump}. Compare the line setting of
\citep[Theorem~8.3 and Remark~8.2, pp.~25--26]{IVMatsuCauchy}.
In arclength coordinates the conformal parameters are strongly
quasisymmetric by Lavrentiev's theorem, so pullback by \(f\)
identifies the boundary space with circle \(\mathrm{BMO}\)
\citep[equations (16)--(24)]{IVLiuChordArc}. Since \(f=gh^{-1}\)
on the circle, the splitting becomes
\[
  \mathrm{BMO}=C_{h^{-1}}(B_+)\oplus B_- .
\]
Project onto \(B_+\) along \(B_-\). This identifies the first
summand with \(B_+\), giving precisely the isomorphism
\(A_{h^{-1}}\). Applying \(C_h\) and then complex conjugation
to the splitting interchanges the roles of the two trace spaces
and gives the corresponding splitting for \(h\)
\citep[Theorem~3.1 and Proposition~3.2]{IVLiuChordArc}.

\paragraph{How a projection bound measures length.}\label{cs:polygonal-jump}
For the converse follow \citep[Sections~4 and 5.1--5.2]{IVLiuChordArc}.
No arclength measure on \(\Gamma\) is available at the outset.
Partition a positively oriented proper subarc by successive distinct
points \(z_0,\ldots,z_N\), and set
\[
  \tau_j=\frac{z_{j+1}-z_j}{|z_{j+1}-z_j|},\qquad
  L(w)=\frac{1}{2\pi i}\sum_{j=0}^{N-1}\overline{\tau_j}
        \log\frac{w-z_{j+1}}{w-z_j}.
\]
Cut each logarithm along its own subarc and take value zero at
infinity. Its interior value minus its exterior value is \(2\pi i\)
on the open cut and zero elsewhere away from the endpoints.
Indeed continue from the right bank (exterior) to the left
bank (interior) around the terminal endpoint. Closing the path
by a short crossing back to the right gives winding number one
about the terminal endpoint and zero about the initial endpoint.
This can be seen in a topological straightening of the arc.
Away from both endpoints a local logarithm exists on an ordinary
disk. Its two continuations on the banks therefore differ by
a constant integral multiple of \(2\pi i\). No tangent
to the curve is needed.

Write \(L^\pm\) for the restrictions inside and outside.
Each quotient inside a logarithm is zero-free and univalent
in the conformal disk coordinate, using \(z\mapsto1/z\)
for the exterior. Thus the logarithms are in \(\mathrm{BMOA}\)
\citep[Theorem~11.3, p.~148]{IVGirelaBMO}. Girela credits
Baernstein and Cima and Schober for this membership and gives
a quantitative version in \citep{IVGirelaLog}. In particular
\(\psi=L^+\circ g\) belongs to \(B_+\) in boundary values,
and \(L^-\circ f\) belongs to \(B_-\). In the exterior parameter
the jump is a step function \(v\), equal to
\(\overline{\tau_j}\) on the corresponding intervals and zero
off them. Hence
\[
   \psi\circ h^{-1}-L^-\circ f=v,\qquad
   A_{h^{-1}}\psi=P_+v,\qquad
   \|\psi\|_{\mathrm{BMO}}\le 2\|P_+\|/c .
\]
The bound is independent of the partition. The conjugates
in \(L\) ensure that every numerator in the differentiated
sum is a length.
\[
   2\pi i(L^+)'(w)=\sum_j
    \frac{|z_{j+1}-z_j|}{(w-z_{j+1})(w-z_j)} .
\]

First fix \(w_0=g(\xi_0)\) inside. For an arc of diameter below
\(\operatorname{dist}(w_0,\Gamma)/20\), each factor \(w_0-z_j\)
differs from \(w_0-z_0\) by at most \(|w_0-z_0|/20\). Rotating the sum by the phase of \((w_0-z_0)^2\) gives
a real part bounded below by a fixed positive multiple of
\(V=\sum_j|z_{j+1}-z_j|\). The Bloch estimate
\((1-|\xi_0|^2)|\psi'(\xi_0)|\le C\|\psi\|_{\mathrm{BMO}}\)
bounds the other side since \(g'(\xi_0)\ne0\)
\citep[equation (11) and Theorem~4.3]{IVLiuChordArc}.
A finite subdivision into such arcs proves rectifiability.

For a small arc of diameter \(d\), Liu moves the observation
point. The quasidisk has an interior point \(w_*\) within
\(Ad\) of \(z_0\) and at distance \(\delta\ge c_0Ad\) from
the boundary. Here \(A\) is fixed large and \(Ad\) is within
the scales of \citep[Lemma~5.1]{IVLiuChordArc}. In fact, on a
uniform curve from a point within \(Ad/8\) of \(z_0\) to a
fixed deep interior point, take the first point at distance
\(Ad/2\) from \(z_0\). Both lengths along the curve from
there to its ends are at least \(3Ad/8\), giving the asserted
clearance by uniformity. On \(B=B(w_*,\epsilon\delta)\)
the factors now differ from \(w_*-z_0\) by at most
\((\epsilon+1/(c_0 A))|w_*-z_0|\). Choose this fraction below
\(1/20\). The same rotation estimate and \(|B|\asymp d^2\)
give
\[
   (V/d)^2\ \lesssim\ \int_B |(L^+)'|^2\,dA
      =\int_{g^{-1}B}|\psi'|^2\,dA
      \ \lesssim\ \|\psi\|_{\mathrm{BMO}}^2 .
\]
For the last inequality, the density of the hyperbolic metric
is at most twice the reciprocal boundary distance. Radial paths
in \(B\) therefore pull back inside a hyperbolic disk of radius
\(2\epsilon/(1-\epsilon)\). Move its center to zero by a disk
automorphism. For the resulting function with constant term
removed, the integral on the disk of fixed Euclidean radius
\(r<1\) is \(\pi\sum_{n\ge1}n|a_n|^2r^{2n}\). This is bounded
by a constant times \(\sum |a_n|^2\), uniformly controlled by
the automorphism characterization of \(\mathrm{BMOA}\)
\citep[equation (8), Lemmas~2.1, 5.2--5.3 and Theorem~5.4]{IVLiuChordArc}.

Taking the supremum gives length at most a constant times diameter.
Bounded turning of a quasicircle supplies one arc of diameter
at most a fixed multiple of the endpoint distance. For close
endpoints apply the estimate to that arc. The shorter arc can
only improve the length bound. For separated endpoints use the
total length \citep[Theorem~5.5]{IVLiuChordArc}. On the unit
circle with identity maps the projection on \(B_+\) is the
identity, and the length to chord ratio is
\(\theta/(2\sin(\theta/2))\le\pi/2\) for \(0<\theta\le\pi\).
The criterion controls a closed seam in the stated class. It
leaves the vertex and tip conditions in Grothendieck's proposed
category to be specified separately.

\section*{Removing a collar}
\section{The exact equation and the positive comparison}\label{cs:collar-equation}
We follow \citep[Sections~21--24]{IVCollarPaper}.
The two studies in \citep{IVCollarStudies} give the same Neumann
condition. In the second the signed curvature points into the remaining
surface, so the datum is its negative. Here it is $k_g$.

\begin{proposition}\label{prop:cs-working-collar-equation}
For every smooth collar cut $M'\subset M$ as above, the conformal factor is the unique smooth solution
\begin{equation}\label{eq:cs-working-collar-pde}
          \Delta_g u=e^{2u}-1\quad\text{on }M',\qquad
          \partial_nu=k_g\quad\text{on }\partial M'.
\end{equation}
Moreover,
\begin{equation}\label{eq:cs-working-collar-area-length}
 \int_{M'}e^{2u}\,dA_g=-2\pi\chi(M),\qquad
 L_{g'}(B)=\int_Be^u\,ds_g
\end{equation}
for each new boundary component $B$.
\end{proposition}
\begin{proof}
\label{prop:cs-working-collar-equation:proof}

Bordered uniformization gives the smooth metric $g'$~\cite[Lemma~2.1]{CSRupflin}. The Gaussian curvature formula is
\[
 K_{e^{2u}g}=e^{-2u}(-1-\Delta_g u).
\]
For the boundary formula, the conformal connection satisfies
\[
 \nabla'_XY=\nabla_XY+du(X)Y+du(Y)X-g(X,Y)\nabla u.
\]
Taking the normal component at a $g$-unit tangent and then normalizing the new tangent and normal gives
\[
                    k_{e^{2u}g}=e^{-u}(k_g-\partial_nu).
\]
The equations for curvature $-1$ and geodesic boundary are therefore exactly \eqref{eq:cs-working-collar-pde}. Conversely, any smooth solution defines such a metric. If $u_1,u_2$ are solutions, their difference $v$ satisfies
\[
 \Delta_gv=cv,\qquad\partial_nv=0,\qquad
 c=2\int_0^1e^{2((1-t)u_2+tu_1)}\,dt>0.
\]
Multiplying by $v$ and integrating gives
$-\int_{M'}|\nabla v|^2=\int_{M'}cv^2$, hence $v=0$.
Gauss--Bonnet for the new metric, with geodesic boundary and unchanged Euler characteristic, gives the area in \eqref{eq:cs-working-collar-area-length}. Conformal scaling of arclength gives its second formula.
\end{proof}

\begin{proposition}\label{prop:cs-working-collar-positive}
If $k_g\ge0$ on all of $\partial M'$ and $k_g>0$ somewhere, then $u>0$ throughout $M'$, including its boundary. In particular, for constant normal-width cuts with at least one positive width, every boundary corresponding to an old boundary of length $L_i$ and cut at width $d_i\ge0$ has
\begin{equation}\label{eq:cs-working-collar-length-bound}
                       L_{g'}(B_i')>L_i\cosh d_i.
\end{equation}
This includes an unchanged boundary, $d_i=0$, when a different boundary is cut.
\end{proposition}
\begin{proof}
\label{prop:cs-working-collar-positive:proof}

Put $u_- =\min(u,0)$. Green's formula and \eqref{eq:cs-working-collar-pde} give
\[
 \int_{M'}(e^{2u}-1)u_-\,dA_g
 =\int_{\partial M'}k_gu_-\,ds_g-\int_{M'}|\nabla u_-|^2\,dA_g\le0.
\]
The integrand on the left is positive wherever $u<0$, so $u\ge0$. Write
$(\Delta_g-c_u)u=0$, with $c_u=(e^{2u}-1)/u$ away from zero and $c_u=2$ at zero. This is a smooth positive coefficient. The boundary data exclude $u\equiv0$, and connectedness and the strong maximum principle give positivity in the interior. At a boundary zero the boundary-point lemma would give $\partial_nu<0$, contradicting $k_g\ge0$.

For a constant-width graph $r=d_i$ in \eqref{eq:cs-working-collar-fermi}, the unit tangent acceleration is $-\tanh d_i\,\partial_r$ and the outward normal is $-\partial_r$. Thus $k_g=\tanh d_i$. Its old-metric length is $L_i\cosh d_i$. Since $e^u>1$ at every boundary point, \eqref{eq:cs-working-collar-area-length} proves \eqref{eq:cs-working-collar-length-bound}.
\end{proof}

This is also the simplest instructive example: deleting a constant inward collar of width $d>0$ from a boundary of length $L$ first changes that curve's old-metric length to $L\cosh d$, and uniformization increases it further. The sign-changing example will use the same positive displacement with a small oscillation of its shape.

\section{The shape derivative}
We compute the boundary curvature before differentiating the moving-domain equation.

\begin{lemma}\label{lem:cs-working-collar-graph}
For a graph $r=f(s)$, with the remaining region on the side $r\ge f(s)$, put $c=\cosh f$ and $p=f'$. Its outward unit normal and curvature are
\begin{equation}\label{eq:cs-working-collar-graph}
 n=\frac{-c\partial_r+(p/c)\partial_s}{\sqrt{c^2+p^2}},\qquad
 k_g=\frac{\sinh f(c^2+2p^2)-c f''}{(c^2+p^2)^{3/2}}.
\end{equation}
Consequently, for every fixed smooth $a$,
\begin{equation}\label{eq:cs-working-collar-curvature-variation}
                k_g(\epsilon a)=\epsilon(a-a'')+O(\epsilon^3)
\end{equation}
in every fixed finite differentiability norm.
\end{lemma}
\begin{proof}
\label{lem:cs-working-collar-graph:proof}

The graph velocity is $p\partial_r+\partial_s$, of squared norm $c^2+p^2$, and the displayed vector is its outward unit normal. The nonzero connection coefficients needed here are
\[
 \Gamma^r_{ss}=-\sinh r\cosh r,\qquad
 \Gamma^s_{rs}=\Gamma^s_{sr}=\tanh r.
\]
The acceleration of the graph velocity is
$(f''-c\sinh f)\partial_r+2\tanh f\,p\partial_s$.
Its scalar product with $n$, divided by the squared speed, gives \eqref{eq:cs-working-collar-graph}. Substitution of $f=\epsilon a$ gives the linear term. The expression is odd in $\epsilon$, its denominator is even and nonzero near zero, and its coefficients depend smoothly on $a$ and its derivatives. This proves the stated cubic remainder in each fixed norm.
\end{proof}

\begin{proposition}\label{prop:cs-working-collar-variation}
The expansion and identification independence in \eqref{eq:cs-working-collar-shape-main} hold for every fixed collection of smooth functions $a_i>0$.
\end{proposition}
\begin{proof}
\label{prop:cs-working-collar-variation:proof}

Choose smooth diffeomorphisms $F_\epsilon:M\to M_\epsilon$ equal to the identity at zero; a boundary collar map $r\mapsto r+\epsilon\eta(r)a_i(s)$, with a cutoff equal to one near the boundary, provides such a choice for small $\epsilon$. Let
\[
                 g_\epsilon=F_\epsilon^*g,\qquad
                 U_\epsilon=u_\epsilon\circ F_\epsilon.
\]
Pulling \eqref{eq:cs-working-collar-pde} to the fixed $M$ gives
\[
 \Delta_{g_\epsilon}U_\epsilon=e^{2U_\epsilon}-1,\qquad
 \partial_{n_\epsilon}U_\epsilon=k_g(\epsilon a_i)\circ F_\epsilon.
\]
At $(\epsilon,U)=(0,0)$, the derivative in $U$ is
\begin{equation}\label{eq:cs-working-collar-linear-operator}
 v\longmapsto\bigl((\Delta_g-2)v,\partial_nv\bigr).
\end{equation}
It is an isomorphism from $C^{2,\alpha}(M)$ to
$C^{0,\alpha}(M)\times C^{1,\alpha}(\partial M)$ for $0<\alpha<1$. Indeed the form
\begin{equation}\label{eq:cs-working-collar-energy}
 \E(v,w)=\int_M\bigl(\langle\nabla v,\nabla w\rangle_g+2vw\bigr)\,dA_g
\end{equation}
is coercive on $H^1(M)$. The trace theorem and the Hilbert-space representation theorem give a unique weak solution for arbitrary interior and boundary data; this is also the zero-boundary-curvature case of Rupflin's linear estimate~\cite[Lemma~2.9(ii), (2.22), arXiv v1 pp.~7--8]{CSRupflin}. Elliptic boundary regularity gives the stated H\"older inverse. One can reduce to homogeneous Neumann data by a collar extension and use reflection across the old geodesic boundary for local estimates. The positive zeroth-order term removes the constant kernel, so there is no mean compatibility condition.

The implicit-function theorem now gives smooth dependence on $\epsilon$ and a $C^2$ Taylor expansion.
For the two-sided parameter interval in this argument use the smooth
double across each old geodesic, where $\cosh^2 r$ extends evenly. Differentiating the coefficients of either pulled-back operator contributes zero because $U_0=0$. Lemma~\ref{lem:cs-working-collar-graph} identifies the derivative of the boundary datum as $a_i-a_i''$, proving \eqref{eq:cs-working-collar-shape-main}. If another family of identifications is chosen, its transition is the identity plus $\epsilon$ times a vector field to first order. Its effect on the derivative is the derivative of the constant function $U_0=0$ along that field, which vanishes. Thus $h$ is independent of the choice.
\end{proof}

\section{Oscillating inward cuts on every surface}

\label{thm:cs-working-collar-nonorder:proof}
We prove Theorem~\ref{thm:cs-working-collar-nonorder} first by an explicit collar solution and then give an energy interpretation of the same sign change.

\subsection{An exact collar mode}
Set $t=\arctan(\sinh r)$. Since $dt/dr=\sech r$ and $\cosh r=\sec t$, the metric and linearized operator become
\begin{equation}\label{eq:cs-working-collar-conformal}
 g=\sec^2t\,(dt^2+ds^2),\qquad
 \Lop=\Delta_g-2=\cos^2t\,(\partial_t^2+\partial_s^2)-2.
\end{equation}
For $k>0$ define
\begin{equation}\label{eq:cs-working-collar-mode}
 \phi_k(t)=e^{-kt}(k-\tan t).
\end{equation}
Direct differentiation gives
\begin{equation}\label{eq:cs-working-collar-mode-identity}
 \phi_k''=(k^2+2\sec^2t)\phi_k,\qquad
 \phi_k(0)=k,\qquad\phi_k'(0)=-(k^2+1).
\end{equation}
Thus $\phi_k(t)\cos(ks)$ solves $\Lop w=0$ on the collar.

Choose a fixed smooth cutoff $\eta(t)$ supported in an embedded first-boundary collar and equal to one for $0\le t\le\delta$, where $\delta>0$ is fixed. Extend
\[
                  w_k=\tfrac12\eta(t)\phi_k(t)\cos(ks)
\]
by zero to $M$. It has outward derivative $\tfrac12(1+k^2)\cos(ks)$ on $B_1$ and zero on the other boundaries. The residual
\[
 E_k=\Lop w_k
 =\cos^2t\bigl(\tfrac12\eta''\phi_k+\eta'\phi_k'\bigr)\cos(ks)
\]
is supported where $t\ge\delta$. Since the collar and cutoff are fixed,
\begin{equation}\label{eq:cs-working-collar-mode-error}
                      \|E_k\|_\infty=O(k^2e^{-k\delta}).
\end{equation}
Let $v_k$ solve $\Lop v_k=-E_k$ with homogeneous Neumann data. Constants $\pm\|E_k\|_\infty/2$ are upper and lower comparison functions, so
\begin{equation}\label{eq:cs-working-collar-correction}
                   \|v_k\|_\infty\le\tfrac12\|E_k\|_\infty.
\end{equation}
For example, subtract the upper constant, multiply the differential inequality by its positive part and integrate; the Neumann boundary term is zero and the energy \eqref{eq:cs-working-collar-energy} is positive. The lower bound follows in the same way.

Let $h_0$ solve $\Lop h_0=0$ with $\partial_nh_0=1$ on every boundary. Then
\[
                           h=h_0+w_k+v_k
\]
is exactly the first variation for \eqref{eq:cs-working-collar-family}. At $t=0$, $s=\pi/k$,
\[
 h\le\|h_0\|_\infty-\frac{k}{2}+O(k^2e^{-k\delta})<0
\]
for all sufficiently large $N$. Fix such an $N$. Use the collar identification preserving $s$.
Proposition~\ref{prop:cs-working-collar-variation} gives a negative value of $u_\epsilon$ at the corresponding new boundary point for all sufficiently small $\epsilon>0$. The functions $a_i$ are analytic and at least $1/2$, so the cuts are strictly inward, analytic, embedded and disjoint for small $\epsilon$. Their defining graphs $\epsilon a_i$ tend to zero in every prescribed finite $C^m$ norm.

The cut removes positive old-metric area. Since both old and new metrics have geodesic boundary on surfaces of the same Euler characteristic,
\begin{equation}\label{eq:cs-working-collar-positive-somewhere}
 \int_{M_\epsilon}(e^{2u_\epsilon}-1)\,dA_g
 =\operatorname{Area}_g(M)-\operatorname{Area}_g(M_\epsilon)>0.
\end{equation}
Hence $u_\epsilon>0$ somewhere. Together with the shape derivative, this proves Theorem~\ref{thm:cs-working-collar-nonorder}. Continuity also gives interior regions of each sign.

\paragraph{Why the first approximation also works.}\label{cs:collar-approx}
On the pair of pants with lengths $2\pi$, the first study in
\citep[shape variation]{IVCollarStudies} works directly in normal
distance. For the oscillating datum $(1+N^2)\cos(Ns)$ it takes
\[
 b_N=(N+N^{-1})\eta(r)e^{-Nr}\cos(Ns)
\]
with a fixed cutoff equal to one near zero and supported in the collar.
The normal derivative is exact. Where $\eta=1$, the residual
$R_N=\Lop b_N$ is
$b_N(N^2\tanh^2r-N\tanh r-2)$.
On the transition interval it is exponentially small times a polynomial
in $N$. With $x=Nr$, $\tanh r\le r$ and
$\int_0^\infty (x^2+x+2)^2 e^{-2x}\,dx=23/4$, we obtain
$\|R_N\|_2=O(\sqrt N)$. Extend $R_N$ evenly to the double.
The solution of $\Lop e_N=-R_N$ there is even by uniqueness, so it
corrects $b_N$ without changing its boundary derivative. The energy
estimate and the integrated Bochner identity
\[
 \|\nabla^2 e_N\|_2^2=\|\Delta_g e_N\|_2^2+\|\nabla e_N\|_2^2
\]
on the closed surface of curvature $-1$ give
$\|e_N\|_{H^2}=O(\sqrt N)$, by approximation for $L^2$ data.
Sobolev embedding in dimension two gives the same bound in the
supremum norm. At $s=\pi/N$ the contribution of
$(b_N+e_N)/2$ on the boundary is therefore $-N/2+O(\sqrt N)$.
The exact mode above improves the error and works at any boundary length.

\subsection{A second proof from energy and Fourier coefficients}
\label{cs:collar-weak}
The energy proof in the second study of
\citep[analytic inward cuts]{IVCollarStudies} needs only weak convergence
of the traces. Here is a route that avoids differentiating
the solution. Use the same pullback as in the shape calculation.
The fixed function $P=h_0+1$ has $\Lop P=-2$ and $\partial_nP=1$.
For fixed large $A$ the functions $\pm A\epsilon P$ bound
$U_\epsilon$ above and below for small positive $\epsilon$.
Indeed the pulled-back linear operator gives $-2+O(\epsilon)$ on $P$,
its normal derivative is $1+O(\epsilon)$, the boundary datum is
$O(\epsilon)$ and the nonlinear remainder on either barrier is
$O(A^2\epsilon^2)$. Choose $A$ to dominate the boundary coefficient
first. The positive-part test for the difference then gives the bounds.
Thus the nonlinear remainder for $U_\epsilon$ is $O(\epsilon^2)$
uniformly. Test the pulled-back weak equation with $U_\epsilon$.
Uniform coercivity and the trace inequality give
$\|U_\epsilon\|_{H^1}=O(\epsilon)$. Divide by $\epsilon$ and subtract
the weak equation for $h$. The coefficients and measures differ from
their limits by $O(\epsilon)$, so
\[
 \bigl|\E(U_\epsilon/\epsilon-h,v)\bigr|
       \le C\epsilon\|v\|_{H^1(M)}.
\]
Testing with the difference gives $H^1$ convergence, hence $L^2$
convergence of the boundary traces.
The existence of a negative response also follows from a variational argument, which exhibits the source of the high-frequency amplification. Fix a first-boundary Fermi collar $0\le r\le R$, and let $z_k$ solve
\[
\begin{aligned}
 \Lop z_k&=0,\\
 \partial_nz_k&=(1+k^2)\cos(ks)\text{ on }B_1,\\
 \partial_nz_k&=0\text{ on the other boundaries}.
\end{aligned}
\]
Let $\psi$ solve the same interior equation with boundary datum $1$ on $B_1$ and zero elsewhere. The symmetry of \eqref{eq:cs-working-collar-energy} gives
\begin{align}
 (1+k^2)\int_{B_1}z_k\cos(ks)\,ds&=\E(z_k,z_k),\label{eq:cs-working-collar-fourier-energy}\\
 \int_{B_1}z_k\,ds&=(1+k^2)\int_{B_1}\psi\cos(ks)\,ds.\label{eq:cs-working-collar-fourier-mean}
\end{align}
The function $\psi$ is smooth. Put $K_3=\int_{B_1}|\psi'''|\,ds$. Three integrations by parts on the periodic boundary imply, for $k\ge1$,
\begin{equation}\label{eq:cs-working-collar-small-mean}
                  \left|\int_{B_1}z_k\,ds\right|\le\frac{2K_3}{k}.
\end{equation}

For a lower bound on the cosine coefficient, use the test function
\[
 v_k(r,s)=(1-r/R)e^{-kr}\cos(ks)\quad(0\le r\le R),
 \qquad v_k=0\text{ elsewhere}.
\]
Its zero extension is in $H^1(M)$ because its trace at $r=R$ is zero. Writing $\zeta=1-r/R$ and integrating in $s$ gives
\begin{align*}
 \E(v_k,v_k)=\frac{L_1}{2}\int_0^R e^{-2kr}
 \bigl\{\cosh r\,(\zeta'-k\zeta)^2
 +(k^2\sech r+2\cosh r)\zeta^2\bigr\}\,dr.
\end{align*}
If $k\ge\max(1,R^{-1})$, then $|\zeta'|\le k$, $0\le\zeta\le1$, and
\begin{equation}\label{eq:cs-working-collar-test-energy}
 \E(v_k,v_k)\le C_Rk,\qquad
 C_R=\frac{L_1(6\cosh R+1)}4.
\end{equation}
Indeed the expression in braces is at most
$(6\cosh R+1)k^2$, and $\int_0^R e^{-2kr}\,dr\le1/(2k)$.
The boundary trace of $v_k$ is $\cos(ks)$, so
$\E(z_k,v_k)=(1+k^2)L_1/2$.
Cauchy--Schwarz for $\E$ and \eqref{eq:cs-working-collar-fourier-energy} now yield
\begin{equation}\label{eq:cs-working-collar-large-coefficient}
 \int_{B_1}z_k\cos(ks)\,ds
 \ge\frac{(1+k^2)L_1^2}{4C_Rk}\ge c_Rk,
 \qquad c_R=\frac{L_1}{6\cosh R+1}>0.
\end{equation}

The solution $h_0$ used above is positive by the linear version of the negative-part and boundary maximum-principle argument in Proposition~\ref{prop:cs-working-collar-positive}. Let $M_0=\int_{B_1}h_0\,ds$. The response for \eqref{eq:cs-working-collar-family} is $h=h_0+z_k/2$, and \eqref{eq:cs-working-collar-small-mean}--\eqref{eq:cs-working-collar-large-coefficient} give
\[
 \int_{B_1}h(1-\cos(ks))\,ds
 \le2M_0+\frac{K_3}{k}-\frac{c_Rk}{2}<0
\]
Since the weight is nonnegative, the response is negative somewhere
on $B_1$. With $k$ fixed, trace convergence preserves this strict
integral inequality for $U_\epsilon/\epsilon$. Thus $u_\epsilon$
takes a negative boundary value. Positivity somewhere else follows from
\eqref{eq:cs-working-collar-positive-somewhere}. This proof also works
with any fixed amplitude $0<\alpha<1$ in place of $1/2$. The upper bound
becomes $2M_0+2\alpha K_3/k-\alpha c_R k$. Only the pointwise argument
locates a negative value at $s=\pi/k$.

\section{The completely fixed pair of pants}

\label{thm:cs-working-collar-explicit:proof}
We now prove Theorem~\ref{thm:cs-working-collar-explicit} by an upper comparison function for the exact nonlinear equation. All constants in this section are explicit.

\subsection{Disjoint collars and a cutoff}
Double the pair of pants across its geodesic boundaries. The collar theorem gives disjoint inward Fermi collars of width
\[
                         w=\arsinh\frac1{\sinh\pi}
\]
on the original pair of pants~\cite[Theorem~2.18 and proof]{CSMcMullen}. In the coordinate $t=\arctan(\sinh r)$, they contain $0\le t\le1/25$. To see the strict inclusion without a decimal estimate, use
\[
 \pi<\frac{10}{3},\quad e<3,\quad 3^{1/3}<\frac32
 \quad\Longrightarrow\quad \sinh\pi<\frac{81}{4}.
\]
Also $\sin x\le x$ and $\cos x\ge1-x$ give
\[
                 \tan(1/25)<\frac1{24}<\frac4{81}<\frac1{\sinh\pi}.
\]
All three cut curves lie in $t<1/50$, since
$t=\arctan(\sinh r)\le r\le3\epsilon/2$.

Set $d=1/50$. Choose the following explicit $C^2$ cutoff:
\begin{equation}\label{eq:cs-working-collar-cutoff}
 \eta(t)=
 \begin{cases}
 1,&0\le t\le d,\\
 1-10z^3+15z^4-6z^5,&d\le t\le2d,\quad z=(t-d)/d,\\
 0,&t\ge2d.
 \end{cases}
\end{equation}
For the polynomial in the middle interval,
\[
 \frac{d\eta}{dz}=-30z^2(1-z)^2,\qquad
 \frac{d^2\eta}{dz^2}=-60z(1-z)(1-2z).
\]
Its first two derivatives vanish at both joins, it decreases from $1$ to $0$, and
\begin{equation}\label{eq:cs-working-collar-cutoff-bounds}
 0\le\eta\le1,\qquad
 |\eta'|\le\frac{375}{4}<100,\qquad
 |\eta''|\le37500<40000.
\end{equation}
Only $C^2$ regularity is needed for comparison; the cut curves themselves are analytic.

\subsection{A global upper comparison function}
In each of the three disjoint collars define $q_i(t)=-t\eta(t)$ and extend it by zero outside that collar. Set
\[
 Q=q_1+q_2+q_3,\qquad
 H=\tfrac12\eta(t)\phi_N(t)\cos(Ns)
\]
with $H$ supported only in the first collar and $\phi_N$ as in \eqref{eq:cs-working-collar-mode}. On the remaining pair of pants put
\begin{equation}\label{eq:cs-working-collar-upper}
                         U=\epsilon(2000+2Q+H).
\end{equation}
This is a globally defined $C^2$ function.

At any point, at most one $q_i$ is nonzero. Since
$q_i''=-2\eta'-t\eta''$ and $|q_i|\le1/25$, equations
\eqref{eq:cs-working-collar-conformal} and \eqref{eq:cs-working-collar-cutoff-bounds} give
\begin{equation}\label{eq:cs-working-collar-q-bound}
             |\Lop q_i|\le200+\frac{40000}{25}+\frac2{25}
                           =\frac{45002}{25}.
\end{equation}
The exact identity \eqref{eq:cs-working-collar-mode-identity} cancels the uncut part of $\Lop H$, leaving
\[
 \Lop H=\cos^2t\bigl(\tfrac12\eta''\phi_N+\eta'\phi_N'\bigr)\cos(Ns).
\]
Its support has $1/50\le t\le1/25$. On this interval
$\tan t<1/24$, $\sec^2t<2$, and
\[
 0<\phi_N\le Ne^{-Nt},\qquad
 |\phi_N'|\le e^{-Nt}(N^2+N\tan t+\sec^2t)
             <e^{-Nt}(N^2+1000).
\]
Consequently,
\begin{align}
 |\Lop H|
 &<[20000N+100(N^2+1000)]e^{-200}\nonumber\\
 &<10^{11}e^{-200}<10^{-49}<1.\label{eq:cs-working-collar-H-bound}
\end{align}
The exponential estimate uses only $e>2$ and $2^{10}>10^3$.
Combining \eqref{eq:cs-working-collar-q-bound}--\eqref{eq:cs-working-collar-H-bound} gives
\begin{equation}\label{eq:cs-working-collar-bulk-margin}
 \frac{\Lop U}{\epsilon}
 \le-4000+2\frac{45002}{25}+1=-\frac{9971}{25}<0.
\end{equation}
Since $e^{2U}-1\ge2U$ for every real $U$, this proves the exact nonlinear inequality
\begin{equation}\label{eq:cs-working-collar-upper-interior}
                         \Delta_g U\le e^{2U}-1.
\end{equation}
It remains to verify the boundary derivative inequality.

\subsection{The new boundary and its error bounds}
Write a new boundary in the conformal coordinates as $t=\beta(s)$, with the remaining side $t\ge\beta(s)$. Its outward normal and curvature are
\begin{equation}\label{eq:cs-working-collar-conformal-boundary}
 n_g=\frac{\cos\beta}{\sqrt{1+(\beta')^2}}
           (\beta'\partial_s-\partial_t),\qquad
 k_g=\frac{\cos\beta}{\sqrt{1+(\beta')^2}}
       \left(\tan\beta-\frac{\beta''}{1+(\beta')^2}\right).
\end{equation}
For the curvature formula, the outward flat curvature of the graph is
$-\beta''/(1+(\beta')^2)^{3/2}$. The conformal exponent of the metric is
$-\log\cos t$, whose outward flat normal derivative is
$-\tan\beta/\sqrt{1+(\beta')^2}$. The boundary transformation formula from Proposition~\ref{prop:cs-working-collar-equation} gives \eqref{eq:cs-working-collar-conformal-boundary}.

Every cut lies where $\eta=1$. On the second and third boundaries,
$f=\epsilon$, $\beta=\arctan(\sinh\epsilon)$ is constant, $Q=-\beta$ and $H=0$. Hence
\[
                  \partial_nU=2\epsilon\cos\beta\ge\sin\beta=k_g,
\]
because $\sinh\epsilon<2\epsilon$ for $0<\epsilon\le1$.

On the first boundary put
\[
 a=1+\tfrac12\cos(Ns),\qquad f=\epsilon a,\qquad
 \beta=\arctan(\sinh f).
\]
Then
\begin{align*}
 0<f&\le\tfrac32\epsilon,& |f'|&\le\tfrac12\epsilon N,&
 |a''|&\le\tfrac12N^2,\\
 \beta'&=\sech f\,\epsilon a',&
 \beta''&=\sech f\,\epsilon a''-\sech f\tanh f\,\epsilon^2(a')^2.
\end{align*}
After dividing the positive factor
$\epsilon\cos\beta/\sqrt{1+(\beta')^2}$, the desired inequality
$\partial_nU\ge k_g$ is
\begin{equation}\label{eq:cs-working-collar-boundary-compare}
 2-\tfrac12\phi_N'(\beta)\cos(Ns)
   -\tfrac12N\beta'\phi_N(\beta)\sin(Ns)
 \ge\frac{\tan\beta-\beta''/(1+(\beta')^2)}{\epsilon}.
\end{equation}
We check it uniformly, including the tangential term in the normal derivative.

On the tiny interval occupied by the new boundary, $0<\phi_N\le N$ and
$\phi_N''\le N(N^2+4)$ by \eqref{eq:cs-working-collar-mode-identity}. The left side of
\eqref{eq:cs-working-collar-boundary-compare} differs from
$2+\tfrac12(N^2+1)\cos(Ns)$ by at most
\begin{align}
 E_{\mathrm{left}}
 &=\tfrac12N(N^2+4)\tfrac32\epsilon
   +\tfrac12N\left(\tfrac12\epsilon N\right)N\nonumber\\
 &=\frac{100000003}{10000000000}<\frac{11}{1000}.
 \label{eq:cs-working-collar-left-budget}
\end{align}
The first term controls $\phi_N'(\beta)-\phi_N'(0)$, using
$\beta\le f\le3\epsilon/2$; the second controls the tangential term.

The right side differs from
$a-a''=1+\tfrac12(N^2+1)\cos(Ns)$ by less than $10^{-12}$.
Here is a bound accounting for every term. Put
$f_*=3\epsilon/2$ and $p_*=\epsilon N/2$. For $0\le f\le1$ use
\[
 \sinh f-f\le f^3,\qquad
 1-\sech f\le f^2/2,\qquad
 |\tanh f|\le f,\qquad |\beta'|\le|f'|.
\]
The coefficient of $a''$ changes by at most
$1-\sech f/(1+(\beta')^2)\le f^2/2+(\beta')^2$.
The remaining derivative term in $\beta''$ is bounded by
$\epsilon(N^2/4)f_*$. Thus the total error is at most
\begin{align}
 E_{\mathrm{right}}
 &=\frac{f_*^3}{\epsilon}
   +\frac{N^2}{2}\left(\frac{f_*^2}{2}+p_*^2\right)
   +\epsilon\frac{N^2}{4}f_*\nonumber\\
 &=\frac{10000000750000027}{80000000000000000000000000000}
   <10^{-12}.\label{eq:cs-working-collar-right-budget}
\end{align}
These inequalities can also be checked directly: $1-\sech f\le f^2/2$ follows by integrating
$\sech f\tanh f\le f$, and the bound for $\sinh f-f$ follows from its power series on $[0,1]$.

The two leading expressions in \eqref{eq:cs-working-collar-boundary-compare} differ by $1$. Equations~\eqref{eq:cs-working-collar-left-budget}--\eqref{eq:cs-working-collar-right-budget} therefore leave a margin
\[
                     1-E_{\mathrm{left}}-E_{\mathrm{right}}>\frac{98}{100}.
\]
We have proved the strict first-boundary inequality, and hence
\begin{equation}\label{eq:cs-working-collar-upper-boundary}
                            \partial_nU\ge k_g
\end{equation}
on all boundary components.

\subsection{Comparison and the negative point}
Let $u$ be the exact uniformization factor and set $w=u-U$. Equations
\eqref{eq:cs-working-collar-pde}, \eqref{eq:cs-working-collar-upper-interior} and
\eqref{eq:cs-working-collar-upper-boundary} imply
\[
                 \Delta_gw\ge cw,\qquad \partial_nw\le0,
\]
where $c$ is the positive divided difference of the exponential,
\[
 c=2\int_0^1e^{2((1-t)U+tu)}\,dt>0.
\]
Multiplying the interior inequality by $w_+=\max(w,0)$ and integrating yields
\[
 \int_{M'}c w_+^2\,dA_g
 \le\int_{\partial M'}w_+\partial_nw\,ds_g
       -\int_{M'}|\nabla w_+|^2\,dA_g\le0.
\]
Thus $u\le U$ throughout the cut pair of pants. This comparison does not use a Taylor expansion of the unknown solution.

At $s=\pi/N$ the first graph has $f=\epsilon/2$ and
$\beta=\arctan(\sinh(\epsilon/2))\le\epsilon/2$. Here $Q=-\beta$ and
$\cos(Ns)=-1$, so
\[
 \frac{U}{\epsilon}
 =2000-2\beta-\tfrac12e^{-N\beta}(N-\tan\beta).
\]
Since $e^{-N\beta}\ge1-N\beta$ and
$\tan\beta=\sinh(\epsilon/2)<\epsilon$,
\[
 e^{-N\beta}(N-\tan\beta)
 \ge(1-N\epsilon/2)(N-\epsilon)
 \ge N-N^2\epsilon/2-\epsilon>N-2.
\]
It follows that
\[
                    u\le U<\epsilon\left(2000-\frac{N-2}{2}\right)
                              =-2999\epsilon.
\]
All graph widths are at least $\epsilon/2$ and lie inside the disjoint collars. They remove positive area and preserve the diffeomorphism type. Equation~\eqref{eq:cs-working-collar-positive-somewhere} then proves positivity on some open set. By continuity the negative
value also persists on a neighborhood.
This completes Theorem~\ref{thm:cs-working-collar-explicit}.

\paragraph{A second comparison for the same cut.}\label{cs:collar-earlier}
In the first study of \citep[fixed frequency and width]{IVCollarStudies}
the transition is on $[b,2b]$ with $b=1/100$ and the constant is $4000$.
Here is the estimate in the coordinates just used. With the same quintic
rescaled to this interval put
\[
 V/\epsilon=4000-2\sum_i\eta(t_i)\tan t_i+
      \tfrac12\eta(t_1)\phi_N(t_1)\cos(Ns).
\]
Each collar term extends by zero. The first two derivatives of the cutoff
are bounded by $15/(8b)<200$ and $10/(\sqrt3\,b^2)<60000$,
by maximizing the two displayed polynomials in the cutoff calculation.
Here $\tan t<1/40$ and $\sec^2 t<2$ on the supports.
Since $\Lop(\tan t)=0$ and the collars are disjoint, the nonoscillating
part has residual at most
$-8000+2(60000/40+800)=-3400$.
Twice the absolute residual of the oscillation is bounded by
\[
 e^{-100}\{60000(N+1/40)+400(N^2+N/40+2)\}<1.
\]
Thus $\Delta_g V\le e^{2V}-1$. At each cut, after the same division
as in \eqref{eq:cs-working-collar-boundary-compare}, $2$ on the left
becomes $2\sec^2\beta\ge2$ and all other terms are unchanged.
The boundary inequality follows, giving $u\le V$. At the point in
question $e^{-N\beta}>9/10$ and $\tan\beta<1$, hence
\[
 u/\epsilon\le4000-\tfrac9{20}(N-1)=-9991/20.
\]
The wider cutoff in \eqref{eq:cs-working-collar-upper} permits a
smaller constant and gives the stronger bound above.

\begin{theorem}[Componentwise comparison, including nonorientable surfaces]
\label{thm:cs-working-collar-components}
Let \((M,g)=\coprod_\alpha(M_\alpha,g_\alpha)\) be a compact
hyperbolic surface with geodesic boundary, allowing nonorientable
components. Remove pairwise disjoint smooth collars preserving the
topological type of each component, and let \(j:M'\hookrightarrow M\)
be the inclusion. The canonical geodesic-boundary metric on the
retained surface is uniquely
\(g'=e^{2u}j^*g\), where
\[
 \Delta_{j^*g}u=e^{2u}-1,
 \qquad \partial_nu=k_{j^*g}^{\mathrm{out}}.
\]
For constant normal widths \(d_i>0\), \(u|_{M'_\alpha}>0\)
on every component meeting a removed collar and
\(u|_{M'_\alpha}=0\) on every untouched component. On a new
boundary formerly of length \(L_i\),
\(L_i(g')>L_i\cosh d_i\); on a retained boundary in a changed
component its length also strictly increases. The integral identity is
\[
 \int_{M'}(e^{2u}-1)\,dA_{j^*g}
                =\operatorname{Area}_g(M\setminus M').
\]
More generally, on a component with
\(k^{\mathrm{out}}\geq0\), positive at some point, one has
\(u>0\) throughout. On every component and boundary circle,
\[
 \int_{M'_\alpha}e^{2u}\,dA_{j^*g}=-2\pi\chi(M_\alpha),
 \qquad L_{g'}(B)=\int_B e^u\,ds_{j^*g}.
\]
Thus two disjoint pants with collars removed only from one have
\(u=0\) on the second pant.
\end{theorem}
\begin{proof}
\label{thm:cs-working-collar-components:proof}

For an orientable connected component, double it across its boundary
to construct its unique geodesic-boundary hyperbolic metric in the
retained conformal class. For a nonorientable component take its
orientation cover \(p:\widehat M'\to M'\). The lifted conformal
structure has the preceding uniformization. Its deck transformation
preserves that conformal structure, possibly reversing orientation;
uniqueness makes it an isometry. The metric therefore descends
uniquely. With \(\widehat j\) the lifted inclusion, the exact relation
is \(p^*j^*g=\widehat j^*p_M^*g\), and
\(p^*g'=e^{2(u\circ p)}\widehat j^*p_M^*g\).
The local curvature formula and the boundary formula
\(k_{e^{2u}g}^{\mathrm{out}}=e^{-u}(k_g^{\mathrm{out}}-\partial_nu)\)
give the displayed equations on either cover and hence downstairs.

Subtracting two solutions and integrating by parts on each component
gives
\[
 -\int|\nabla v|^2=\int c(x)v^2,
 \qquad c(x)=\int_0^1 2e^{2((1-t)u_1+tu_2)}\,dt>0,
\]
so they agree. At a normal cut, Fermi coordinates give
\(k^{\mathrm{out}}=\tanh d_i>0\), and unchanged boundaries have
zero curvature. The maximum principle and boundary point lemma give
\(u\geq0\) on each component. On a component with a positive
boundary datum the zero solution is excluded, and their strong forms
give \(u>0\), also on its unchanged boundary circles. On an
untouched component zero solves the problem and uniqueness gives
\(u=0\). The Fermi length of a new boundary is \(L_i\cosh d_i\);
multiplying its line element by \(e^u>1\) proves the strict length
comparison. Gauss--Bonnet on the retained and original components
gives equal total hyperbolic areas because the topology is preserved;
subtracting \(\operatorname{Area}_{j^*g}(M')\) gives the integral.
These identities verify the two-pant example without changing any
surface convention in the older source.
\end{proof}

\begin{corollary}[Shape response on a nonorientable component]
\label{cor:cs-working-nonorientable-shape}
The exact shape derivative and the analytic sign-changing collar
conclusion of Theorem~\ref{thm:cs-working-collar-nonorder} also hold on every
compact connected nonorientable hyperbolic surface with nonempty
geodesic boundary. In particular, for boundary data
\(r=\epsilon a_i(s)\), the derivative is the unique solution
\[
 (\Delta_g-2)h=0,\qquad \partial_nh=a_i-a_i'',
\]
independent of the chosen smooth identifications. On any selected
boundary of length \(L\), the choice
\(a_1(s)=1+\tfrac12\cos(2\pi Ns/L)\), with \(a_i=1\)
elsewhere, gives both signs for every sufficiently large integer
\(N\) and then every sufficiently small positive \(\epsilon\).
The boundaries are analytic and converge in every fixed \(C^m\) norm.
\end{corollary}
\begin{proof}
\label{cor:cs-working-nonorientable-shape:proof}

Let \(p:\widehat M\to M\) be the orientation double and lift the
collar graphs by \(p\). The uniformized lifted metric is deck
invariant by uniqueness, so its logarithmic factor is
\(u_\epsilon\circ p\). The scalar curvature formula, the Fermi
graph formula, the Neumann derivative and the coercive bilinear form
\(\int(|\nabla h|^2+2h^2)\,dA\) commute with pullback by the
local isometry \(p\). Thus their invariant solution descends and
the implicit-function argument gives exactly the stated equation.
The additional derivative from changing the identification is the
Lie derivative of \(u_0=0\), hence vanishes.

For completeness, the high-frequency construction descends as an
actual construction, rather than as an assertion about arbitrary
lifted boundary data. The selected boundary lifts to two boundary
circles with disjoint Fermi collars. On both use the same lifted
arclength function \(\cos(ks)\), \(k=2\pi N/L\), and the same
cutoff solution from the proof of
Theorem~\ref{thm:cs-working-collar-nonorder}. The two local terms are exchanged
by the deck transformation and their sum is invariant. At the
selected negative crest their boundary value is \(-k/2\) plus
a bounded term, whereas their cutoff residual is bounded by the
sum of two exponentially decaying errors. The constant barrier in
that proof therefore controls the correction by a bound independent
of \(k\); uniqueness makes the correction invariant too. Taking
\(k\) large gives \(h<0\) at the crest. For this fixed frequency
the \(C^2\) expansion gives \(u_\epsilon<0\) for all sufficiently
small positive \(\epsilon\). The area identity in the preceding
theorem forces \(u_\epsilon>0\) somewhere. The graph functions are
positive and analytic, and all their derivatives are fixed after
\(N\) is chosen, so multiplication by \(\epsilon\to0\) proves
the asserted \(C^m\) convergence and preserves embedded disjoint
collars. These are the exact deck maps and invariant functions used
in the extension.
\end{proof}
\section{Peripheral markings and the punctured projective plane}
\label{pmc:sec-markings-covers}

A marking of a punctured oriented surface carries the orientation
and the peripheral conjugacy classes. A bare homotopy equivalence
does not supply this information. The three-punctured sphere gives
an exact test of the marking definition in the letter of 15 April
1984 to Lipman Bers, and the same cote contains a covering-space
statement whose orientation cover and universal cover can be
computed explicitly \citep[scans~16 and~28]{GrothCote67}.

\begin{proposition}[The peripheral marking group of three punctures]
\label{pmc:prop-peripheral-markings}
Put \(P=\mathbb P^1(\mathbb C)\setminus\{0,1,\infty\}\).
Choose positive peripheral loops \(a,b,c\), based by joining arcs,
so that
\[
 \pi_1(P)=F(a,b),\qquad c=(ab)^{-1}.
\]
Unbased homotopy classes of homotopy equivalences \(P\to P\)
are naturally \(\operatorname{Out}(F(a,b))\). The subgroup
preserving the unordered set of the three positive conjugacy
classes \([a],[b],[c]\) is exactly the image of the
orientation-preserving homeomorphisms of \(P\). Its permutation
action on those classes is an isomorphism with \(S_3\).
The subgroup fixing each class separately is trivial.

For every integer \(n\geq1\), the automorphism
\[
 \phi_n(a)=ab^n,\qquad \phi_n(b)=b
\]
is realized by a homotopy equivalence of \(P\). Their outer
classes are pairwise distinct, and none is induced by a
homeomorphism, even when orientation reversal and permutation
of the punctures are allowed. There are consequently infinitely
many bare markings modulo biholomorphisms of \(P\), whereas
the geometrically marked ordered three-punctured sphere has
one class.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{pmc:proof-peripheral-markings}
Choose an embedded figure eight whose two circles surround
\(0\) and \(1\). Its closed regular neighborhood is a pair
of pants, and its three complementary ends in \(P\) are
annular collars. Collapse each collar toward its boundary;
in coordinates \((u,t)\in S^1\times[0,\infty)\), this
homotopy is \((u,t)\mapsto(u,(1-s)t)\), \(0\leq s\leq1\).
Collapse the rectangular strips of the regular neighborhood
in their transverse interval direction and its vertex disk
onto the incident radial segments. This gives a deformation
retraction onto the figure eight. Reading oriented edge paths
there identifies its fundamental group with the reduced words
in \(a,b\), with the three boundary words \(a,b,(ab)^{-1}\).

A based map of this graph is specified up to based homotopy
by the two words traced by its circles. Reducing a subword
\(xx^{-1}\) is the homotopy that traverses and retracts the
corresponding edge segment. Thus an automorphism and its
inverse word maps compose to maps homotopic to the identity;
conversely a homotopy equivalence induces an automorphism.
For an unbased map, join the image of the vertex to the target
vertex by a path. Here is why the image can be moved along
this path, and exactly how the choice affects the two words.

\smallskip
\noindent\textit{Moving the base point.}\phantomsection
\label{pmc:par-moving-vertex}
Use the pasting construction sketched, then canceled, on
cote~70, scan~101 \citep{GrothCote70,IVK70Reading}.
Let \(F\) be a closed neighborhood of \(x\) in \(X\).
Suppose \(f:X\to Y\) is continuous and constant on \(F\)
with value \(c(0)\) for a path \(c:I\to Y\). Choose a continuous
\(\varphi:F\to I=[0,1]\) equal to one at \(x\) and zero on
\(\partial F\). Then
\[
 H(b,t)=
 \begin{cases}
 c(t\varphi(b)),&b\in F,\\
 f(b),&b\in X\setminus\operatorname{int}F
 \end{cases}
\]
is continuous by agreement on the closed overlap, starts
at \(f\), and moves \(x\) along \(c\). On the figure eight
first reparametrize both circles to make the map constant
on short initial and final segments, a homotopy fixing the
vertex by linear interpolation of parameters. Their union
is \(F\), and \(\varphi\) decreases linearly out each arm.

Read paths in order of traversal. For any homotopy with
vertex track \(c\), the boundary of the homotopy square of
a loop \(w\) gives \(f_0(w)c\simeq c f_1(w)\) relative
to endpoints, the change of base point of
\citet[Proposition~1.5, p.~28]{Hatcher2002}. Thus changing
the path conjugates the two based words simultaneously.
Conversely the construction realizes every simultaneous
conjugation by taking \(c\) to be the appropriate loop.
Based homotopy then identifies the maps with the same word
pair. This proves the claimed passage to outer automorphisms.

We compute the kernel of the permutation action without
requiring a classification of all free-group automorphisms.
Suppose that an automorphism fixes the three positive
conjugacy classes. After an inner conjugation it sends
\(a\) to \(a\) and \(b\) to \(wbw^{-1}\). Since it fixes
the class of \(c\), the word \(awb w^{-1}\) is conjugate
to \(ab\). Write the reduced word \(w\) as
\(a^s w_0 b^t\), stripping its initial power of \(a\)
and terminal power of \(b\). A nonempty \(w_0\) starts
with \(b^{\pm1}\) and ends with \(a^{\pm1}\). In that
case \(aw_0bw_0^{-1}\) is cyclically reduced of length
\(2+2|w_0|\). It is conjugate to \(awb w^{-1}\), but
cannot be conjugate to the cyclically reduced word \(ab\)
of length two: cyclic reduction followed by conjugation
only cyclically permutes a reduced cyclic word. Hence
\(w_0\) is empty. The automorphism is then conjugation
by \(a^s\). This proves that the kernel on outer classes
is trivial.

The holomorphic maps \(z\mapsto1-z\) and
\(z\mapsto1/z\) induce transpositions generating all
permutations of \(\{0,1,\infty\}\). A holomorphic local
coordinate preserves the orientation of a small circle,
so these maps preserve the positive peripheral classes.
They supply every element of \(S_3\). Every
orientation-preserving homeomorphism permutes the three
ends and carries a positively oriented small boundary
circle to the positive peripheral class of its image end.
It therefore lies in the computed subgroup. Conversely,
the corresponding Möbius map realizes every outer class
in that subgroup. This proves the asserted equality and
the isomorphism with \(S_3\).

The inverse of \(\phi_n\) is the word automorphism
\(a\mapsto ab^{-n},\ b\mapsto b\); the graph construction
above supplies the homotopy equivalences and the inverse
homotopies. On abelianization their matrices, in the
ordered basis \(a,b\), are
\[
 \begin{pmatrix}1&0\\ n&1\end{pmatrix}.
\]
Inner automorphisms act trivially on abelianization, so
these distinct matrices give distinct outer classes.
Any homeomorphism, with either orientation, must carry a
peripheral class to a peripheral class or its inverse:
this follows by following its end collars. The homology
classes of all such loops are
\[
 \{\pm(1,0),\ \pm(0,1),\ \pm(-1,-1)\}.
\]
But \(\phi_n(c)\) has homology class \((-1,-n-1)\),
which belongs to none of these six vectors for \(n\geq1\).
This excludes a homeomorphism realizing \(\phi_n\).

Biholomorphisms act through the six-element peripheral
subgroup on bare markings, so their orbits have at most
six elements. The infinite family of distinct outer
classes therefore remains infinite after this quotient.
For an ordered geometric marking each peripheral class
is fixed, and the kernel computation gives one homotopy
class. Finally every ordered triple \(([a_0],[b_0],[c_0])\)
of distinct points on \(\mathbb P^1\) is sent to
\((0,1,\infty)\) by
\[
 [v]\longmapsto
 [\det(v,a_0)\det(b_0,c_0):
   \det(v,c_0)\det(b_0,a_0)].
\]
The two displayed linear forms are independent; their
matrix has inverse given by its adjugate divided by its
nonzero determinant. This explicitly identifies the
ordered three-punctured curves themselves, and completes
the assertion about their geometric markings.
\end{proof}

The definition in the letter uses a homotopy equivalence
from an oriented reference surface with boundary to the
punctured curve. Orientation-preserving homeomorphism
markings, expressed on the punctured interiors, supply
the orientation and the positive peripheral classes.
The proposition proves the full peripheral converse for
the three-punctured sphere and already disproves the
unrestricted marking definition in that allowed case.

\begin{proposition}[The two covers of the punctured projective plane]
\label{pmc:prop-projective-plane-covers}
Let
\[
 j(z)=-\frac1{\overline z},\qquad
 M=\mathbb C^*/\langle j\rangle,
 \qquad A(w)=-\overline w+\pi i.
\]
The map \(j\) extends across \(0,\infty\), exchanging
them. Its quotient on \(\mathbb P^1(\mathbb C)\) is
\(\mathbb{RP}^2\), and \(M\) is that projective plane
with one point removed. The quotient
\(\mathbb C^*\to M\) is its orientation double cover.
Its universal cover and all its deck transformations are
\[
 q:\mathbb C\longrightarrow M,\qquad q(w)=[e^w],
 \qquad \operatorname{Deck}(q)=\langle A\rangle,
 \qquad A^2(w)=w+2\pi i.
\]
In particular,
\[
 \mathbb C/\langle A^2\rangle\xrightarrow{\ [w]\mapsto e^w\ }
 \mathbb C^*,\qquad
 \mathbb C/\langle A\rangle\xrightarrow{\ [w]\mapsto[e^w]\ }M
\]
are homeomorphisms. Under the deck-generator
identifications with \(\mathbb Z\), the induced map
\(\pi_1(\mathbb C^*)\to\pi_1(M)\) is multiplication
by two, and the orientation character is
\(A^n\mapsto(-1)^n\). The sphere
\(\mathbb P^1(\mathbb C)\to\mathbb{RP}^2\) is the
universal cover of the unpunctured projective plane.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{pmc:proof-projective-plane-covers}
The stereographic map
\[
 s(z)=\frac{(2\operatorname{Re}z,\,2\operatorname{Im}z,\,|z|^2-1)}
                    {1+|z|^2},\qquad s(\infty)=(0,0,1)
\]
is a homeomorphism \(\mathbb P^1(\mathbb C)\to S^2\),
with inverse \(z=(x+iy)/(1-t)\) away from the north pole.
Direct substitution gives \(s(jz)=-s(z)\). Therefore
\([z]_j\mapsto[s(z)]_{\mathbb R}\) identifies the quotient
with the space of real lines in \(\mathbb R^3\). Its
inverse chooses either unit vector on the line and applies
\(s^{-1}\); the two choices differ by \(j\). The removed
pair \(\{0,\infty\}\) maps to the one real line
\([0:0:1]\), proving the punctured identification.

The involution \(j\) has no fixed point, since a finite
nonzero fixed point would satisfy \(|z|^2=-1\), and
\(0,\infty\) are exchanged. It is antiholomorphic.
Small disjoint coordinate disks around \(z\) and \(jz\)
give the two covering sheets. Sending \(z\) to the
orientation on \(M\) obtained by pushing forward the
complex orientation at \(z\) identifies this cover with
the orientation cover. On each sheet the inverse chooses
the lift that induces the specified orientation; the two
lifts induce opposite orientations.

The identity \(e^{A(w)}=j(e^w)\) makes \(q\) invariant
under \(A\). More precisely,
\[
 A^{2k}(w)=w+2k\pi i,\qquad
 A^{2k+1}(w)=-\overline w+(2k+1)\pi i.
\]
Two points \(u,v\) have the same image under \(q\)
exactly when either \(e^u=e^v\), giving
\(u=v+2k\pi i\), or \(e^u=-1/\overline{e^v}\), giving
\(u=-\overline v+(2k+1)\pi i\). Thus the fibers are
exactly the \(A\)-orbits. Every nonidentity power of
\(A\) moves the imaginary coordinate by a nonzero
integer multiple of \(\pi\); compact sets meet only
finitely many of their translates. Small disks of
imaginary diameter less than \(\pi\) yield disjoint
local sheets. The resulting free action is properly
discontinuous, and its quotient is the displayed cover.
Local logarithms are the inverse charts of the exponential
quotient. Globally, \(z\mapsto[\log z]\) is independent
of the logarithm modulo \(2\pi i\); for \([z]_j\in M\)
the same construction is independent of the additional
choice of \(z\) modulo \(A\). These are the two claimed
inverse quotient maps.

The plane is simply connected by linear contraction.
Hence \(q\) is a universal cover. A deck transformation
is determined by its value at one point: equality there
propagates through every evenly covered disk and then
along paths. Each point of a fiber is the value of one
power of \(A\), so there are no other deck
transformations. The path \(w(t)=\pi it\) joins \(0\)
to \(A(0)\) and projects to a generator of \(\pi_1(M)\).
The unit circle in \(\mathbb C^*\) lifts to
\(w(t)=2\pi it\), whose endpoint is \(A^2(0)\).
This proves the multiplication-by-two assertion. The
even powers of \(A\) preserve complex orientation and
the odd powers reverse it, proving the character.

For completeness, \(\mathbb C^*\) retracts onto its
unit circle by \(z\mapsto z/|z|^s\), \(0\leq s\leq1\).
Its fundamental group is thus infinite cyclic, so this
double cover is not simply connected. The unpunctured
sphere is simply connected; its antipodal quotient is
therefore the universal cover of \(\mathbb{RP}^2\).
The inclusion of the punctured quotient into the full
quotient sends the generator above to the antipodal
deck transformation and induces reduction modulo two
on fundamental groups.
\end{proof}
\section{Invariant round metrics on a conformal sphere}
\label{ism:sec-invariant-metrics}

In the proposition on scan~37 of cote~67, the
group \(H\) is compact and may contain orientation-reversing
conformal maps. The existence and uniqueness assertions
about a normalized spherical metric concern the metrics
invariant under \(H\). The Hermitian matrix description
below supplies this missing qualification and proves the
fixed-point criterion \citep[scan~37, handwritten
folio~39, proposition~(a)--(c)]{GrothCote67}.

Write \(X=\mathbb P^1(\mathbb C)\) and let
\(\mathcal M\) be its conformally compatible round
metrics of curvature one. A matrix \(A\in\operatorname{GL}_2(\mathbb C)\)
acts by \(F_A([v])=[Av]\), and \(\kappa(z)=\overline z\).
Use the Hermitian matrices
\[
 \sigma_1=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 \sigma_2=\begin{pmatrix}0&-i\\i&0\end{pmatrix},\qquad
 \sigma_3=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]

\begin{proposition}[The complete set of invariant round metrics]
\label{ism:prop-invariant-round-metrics}
Let \(H\) be a compact subgroup of the holomorphic and
antiholomorphic automorphisms of \(X\). The set
\(\mathcal M_H\) of its invariant metrics in \(\mathcal M\)
is nonempty. Every metric of \(\mathcal M\) has the unique
description
\[
 g_Q=\frac{4\det Q\,|dz|^2}
              {\bigl((z,1)^*Q(z,1)\bigr)^2},
 \qquad Q=Q^*>0,\quad\det Q=1.
\]
Without the determinant condition, precisely the positive
scalar multiples of \(Q\) describe the same metric.
For representatives with \(|\det A|=1\), the exact
pullback formulas are
\[
 F_A^*g_Q=g_{A^*QA},\qquad
 (F_A\kappa)^*g_Q=g_{\overline{A^*QA}}.
\]

Choose an invariant matrix \(Q_0\) of determinant one,
put \(B=Q_0^{1/2}\), and conjugate \(H\) by \(F_B\).
Under the sphere map
\[
 \beta([v])_j=\frac{v^*\sigma_jv}{v^*v}
 \quad(1\leq j\leq3),
\]
this conjugated group acts by orthogonal matrices;
denote that faithful action by \(H'\) and put
\(V=(\mathbb R^3)^{H'}\). There is a bijection
\[
 V\longrightarrow\mathcal M_H,\qquad
 x\longmapsto F_B^*g_{Q_x},\qquad
 Q_x=\sqrt{1+\|x\|^2}\,I+\sum_{j=1}^3x_j\sigma_j.
\]
For a metric represented by \(Q\), its inverse is
\[
 x_j=\tfrac12\operatorname{tr}
       \bigl(B^{-*}QB^{-1}\sigma_j\bigr).
\]
The map \(\beta F_B\) identifies \(X^H\) with
\(S^2\cap V\). Consequently the invariant metric is
unique exactly when \(X^H\) is empty. For a nontrivial
\(H\) with a common fixed point there are precisely two
possibilities: \(\dim V=1\), giving two common fixed
points, or \(\dim V=2\), giving the group generated by
reflection in a great circle. For the trivial group
\(V=\mathbb R^3\).
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{ism:proof-invariant-round-metrics}
The standard metric
\(g_I=4|dz|^2/(1+|z|^2)^2\) extends over infinity.
Its curvature is one: for
\(u=\log 2-\log(1+|z|^2)\), the conformal curvature
formula \(-e^{-2u}\Delta u\) gives one. For a Möbius
map with matrix \(A=\left(\begin{smallmatrix}a&b\\c&d\end{smallmatrix}\right)\),
its derivative is \(\det A/(cz+d)^2\), and
\[
 (Az_0)^*Q(Az_0)
   =|cz+d|^2\,(F_A(z),1)^*Q(F_A(z),1),
 \qquad z_0=(z,1).
\]
Substitution proves the holomorphic pullback formula,
including the determinant factor for any representative
\(A\). Pullback by complex conjugation replaces \(Q\)
by \(\overline Q\); this proves the second formula.
Every positive Hermitian \(Q\) has a positive square
root \(B\), and \(Q=B^*B\). Hence \(g_Q=F_B^*g_I\)
is a compatible round metric. Positive scaling cancels
between the numerator and denominator. For matrices
of determinant one equality of metrics implies equality
of the positive quantities \((z,1)^*Q(z,1)\) for all
\(z\). Comparing their coefficients in
\(\operatorname{Re}z,\operatorname{Im}z,|z|^2,1\)
gives equality of the matrices. This proves injectivity
and the precise scaling relation.

We also explain why all compatible curvature-one metrics
occur, so the class being parametrized is exact. Let
\(g\) be such a metric on the sphere. An oriented
orthonormal frame at a point identifies a small geodesic
disk with a disk of the unit sphere: the transverse
Jacobi equation is \(J''+J=0\), with
\(J(0)=0,J'(0)=1\), so geodesic polar coordinates give
\(dr^2+\sin^2r\,d\theta^2\) on both disks. The local
isometry is explicitly the exponential map of the unit
sphere composed with the chosen tangent isometry and
the inverse exponential map for \(g\). Continue it
through successive normal disks. A local isometry is
determined by its value and differential at one point,
because it carries each short geodesic to the geodesic
with the corresponding initial vector. Thus two
continuations agree on overlaps. Subdividing a path
homotopy into small rectangles contained in these disks
shows that continuation is unchanged by path homotopy.
The sphere is simply connected, so this construction
gives a global local isometry \(F:(X,g)\to(S^2,g_I)\).
Its image is open and, by compactness, closed, hence is
all of \(S^2\). A proper local diffeomorphism is a
covering: take the finitely many inverse charts over a
point and shrink their common target to exclude the
compact complement of those charts. Since the target
sphere is simply connected and the domain connected,
the covering has one sheet. Thus \(F\) is a global
oriented isometry. Compatibility of the two metrics
with the complex structures makes \(F\) holomorphic.
A meromorphic function on the projective line is rational,
as subtracting its finitely many principal parts leaves
a constant holomorphic function; a bijective rational
map has degree one by counting a generic fiber. Therefore
\(F\) is Möbius and \(g=F^*g_I\), as required.

Every conformal automorphism is Möbius or is Möbius
followed by \(\kappa\): the first assertion follows
from the same rational-map argument, and composition
with \(\kappa\) turns an antiholomorphic map into a
holomorphic one. Choose each representing matrix with
\(|\det A|=1\). Its remaining scalar ambiguity is a
unit complex number and disappears in the two pullback
formulas. They therefore define a continuous real-linear
pullback action \(T_h\) on Hermitian matrices, preserving
positivity and determinant. The order is
\(T_{hg}=T_gT_h\), as for pullback of metrics. With
normalized Haar measure on the compact group, put
\[
 \overline Q=\int_H T_h(I)\,dh,
 \qquad Q_0=\frac{\overline Q}{\sqrt{\det\overline Q}}.
\]
For every nonzero vector \(v\), the continuous positive
function \(v^*T_h(I)v\) has positive integral, so
\(\overline Q>0\). Right invariance of Haar measure
gives \(T_g\overline Q=\int_H T_{hg}(I)\,dh=\overline Q\).
The determinant normalization preserves this equality.
Thus \(Q_0\) explicitly supplies an invariant metric.

Let \(B=Q_0^{1/2}\), with determinant one. Since
\(g_{Q_0}=F_B^*g_I\), conjugation
\(h\mapsto F_BhF_B^{-1}\) turns the action into one
preserving \(g_I\). In the holomorphic case its
determinant-normalized matrix \(U\) therefore satisfies
\(U^*U=I\), by the already proved uniqueness of the
matrix representative. The same holds for \(U\kappa\)
in the antiholomorphic case. Conversely these unitary
and antiunitary maps preserve \(g_I\).

The matrices \(I,\sigma_1,\sigma_2,\sigma_3\) are a
real basis of the Hermitian matrices, with
\(\operatorname{tr}(\sigma_j\sigma_k)=2\delta_{jk}\).
Direct multiplication gives
\[
 \det(tI+x\cdot\sigma)=t^2-\|x\|^2,
 \qquad (x\cdot\sigma)^2=\|x\|^2I.
\]
Its eigenvalues are \(t\pm\|x\|\), so the positive
determinant-one matrices are exactly \(Q_x\) in the
statement, with the displayed trace inverse. Unitary
conjugation \(Q\mapsto UQU^*\) preserves trace and
the trace inner product on traceless Hermitian matrices;
it therefore induces an orthogonal transformation
\(R_U\) of \(\mathbb R^3\). Complex conjugation
induces \(K=\operatorname{diag}(1,-1,1)\). For an
antiunitary map the corresponding orthogonal action
is \(R_UK\).

To identify this action on points, associate to a
projective vector the rank-one projector
\[
 P_v=\frac{vv^*}{v^*v}
     =\tfrac12\bigl(I+\beta([v])\cdot\sigma\bigr).
\]
The eigenvalue equations show \(\|\beta([v])\|=1\).
An explicit inverse at \(x_3\ne1\) is
\[
 x\longmapsto[x_1-ix_2:1-x_3];
\]
at \((0,0,1)\) the inverse is \([1:0]\).
These are continuous inverse sphere charts. The
identities \(P_{Uv}=UP_vU^*\) and
\(P_{U\overline v}=U\overline{P_v}U^*\) prove
equivariance of \(\beta\) with the actions just
computed. An orthogonal action that fixes every point
of this sphere fixes every projective point; hence its
conformal automorphism is the identity. The action is
faithful.

For a unitary action the pullback on \(Q_x\) is
\(U^*Q_xU=Q_{R_U^{-1}x}\). For an antiunitary action
it is \(\overline{U^*Q_xU}=Q_{KR_U^{-1}x}\), and
\(KR_U^{-1}=(R_UK)^{-1}\). Thus the fixed matrices
are exactly those with \(x\in V\). Returning by
\(F_B^*\) gives the asserted metric parametrization.
Its matrix form is \(Q=B^*Q_xB\), whose inverse is
\(Q_x=B^{-*}QB^{-1}\), giving the stated trace formula.
Equivariance of \(\beta F_B\) identifies the common
fixed points with the unit vectors of this same space
\(V\). The invariant metric is unique exactly when
\(V=0\), which is exactly the absence of such unit
vectors.

A one-dimensional \(V\) has two unit vectors. When
\(\dim V=2\), every element fixes that plane pointwise
and acts on its perpendicular line by \(+1\) or \(-1\).
Faithfulness and nontriviality force the group to consist
of the identity and the reflection in that plane. When
\(\dim V=3\), faithfulness forces the group to be
trivial. These alternatives prove all the fixed-point
and uniqueness statements.
\end{proof}

\begin{example}[The omitted invariance changes the uniqueness assertion]
\label{ism:ex-unrestricted-metric}
The group
\(H=\{z\mapsto z,\ z\mapsto-z,\ z\mapsto1/z,\ z\mapsto-1/z\}\)
is finite and preserves \(g_I\). The common fixed-point
set is empty: \(-z\) fixes \(0,\infty\), while
\(1/z\) fixes \(1,-1\). Its invariant round metric is
therefore unique by Proposition~\ref{ism:prop-invariant-round-metrics}.
For every \(r>0\), however, dilation \(z\mapsto rz\)
pulls \(g_I\) back to
\[
 g_r=\frac{4r^2|dz|^2}{(1+r^2|z|^2)^2}.
\]
Their values at \(z=0\) show that they are pairwise
distinct. Inversion pulls \(g_r\) back to \(g_{1/r}\),
by direct substitution, so within this family only
\(g_1\) is \(H\)-invariant. This explicitly verifies
both the failure of unrestricted uniqueness and the
surviving invariant uniqueness assertion.
\end{example}
\subsection{Source corrections}
\subsubsection*{Teichmüller markings and positive peripheral classes}
\label{pmc:sf-peripheral-markings}
The letter to Lipman Bers dated 15 April 1984, cote~67,
scan~16, typed page~1 and handwritten folio~15,
defines the rigidification by a homotopy equivalence between
the reference surface and the punctured curve. It allows
\(2g-2+\nu>0\) and gives the Teichmüller dimension
\(3g-3+\nu\). In the allowed case \((g,\nu)=(0,3)\),
Proposition~\ref{pmc:prop-peripheral-markings} proves that
the bare definition has infinitely many classes even for
the one three-punctured curve, while geometric ordered
markings have one class. The correction retains orientation
and the positive peripheral conjugacy classes. The exact
homeomorphism image and peripheral converse are proved
here for this three-punctured case.

Claude Opus~5.5 also gives this correction in its reading of cote~67. The complete free-word proof, infinite family,
projective coordinate maps and original-image comparison
here are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\subsubsection*{The orientation and universal covers of the punctured projective plane}
\label{pmc:sf-projective-plane-covers}
Cote~67, scan~28 (printed archive page~27;
handwritten folio~30), lists the real projective plane
and the real projective plane minus one point, and names
their respective holomorphic universal covers as
\(\mathbb P^1\) and \(\mathbb G_m\).
Proposition~\ref{pmc:prop-projective-plane-covers} gives
the precise replacement in the second case:
\(\mathbb C^*\to M\) is the orientation double cover,
and \(\mathbb C\to M\), \(w\mapsto[e^w]\), is the
universal cover, with the full deck group explicitly
computed. The sphere assertion in the first case holds.
The maps between the covers induce multiplication by
two and reduction modulo two on the stated fundamental
groups.

Claude Opus~5.5 also gives this correction in its reading of cote~67. The quotient inverses and the full deck calculation here are by GPT-6 Astra (OpenAI), ChatGPT
Pro mode.

\subsubsection*{The invariant qualification for a spherical metric}
\label{ism:sf-invariant-round-metrics}
The proposition in cote~67, scan~37 (printed
archive page~36; handwritten folio~39), starts with a
compact subgroup \(H\) of the conformal automorphism
group. Part~(a) states existence of a normalized
spherical Riemannian metric compatible with the conformal
structure. Part~(b) states uniqueness exactly when
\(X^H=\varnothing\). Both metric clauses require
invariance under \(H\). Proposition~\ref{ism:prop-invariant-round-metrics}
proves this corrected assertion, including antiholomorphic
elements, and identifies the entire metric space through
positive Hermitian forms. Its fixed-space calculation
also proves the alternatives in part~(c): two fixed
points, or the reflection group with its fixed circle.
Example~\ref{ism:ex-unrestricted-metric} gives a compact
group with no common fixed point and an explicit infinite
family of compatible round metrics, while its invariant
metric is unique.

The full Hermitian
parametrization, averaging, antiholomorphic transport and fixed-space proof here are by GPT-6 Astra (OpenAI), ChatGPT Pro mode.
\section{Open Riemann surfaces and their missing points}
\label{oc:sec-open-complements}

The complement in an ambient Riemann surface controls the exceptional
cases in Grothendieck's Corollary~3. We state its full connected-open
scope and identify each exceptional surface by its actual coordinate
and covering maps. The same proof treats infinite complements.

\begin{theorem}[The complete exceptional list for an open inclusion]
\label{oc:thm-open-complements}
Let \(X\subset X'\) be a nonempty connected open subset of a
connected Riemann surface. A surface is called hyperbolic when its
universal holomorphic covering has domain the unit disk.
Then \(X\) is hyperbolic except exactly in the following cases:
\[
 \begin{array}{c|c}
 X'&\text{condition}\\\hline
 \mathbb P^1(\mathbb C)&|X'\setminus X|\leq2\\
 \mathbb C&|X'\setminus X|\leq1\\
 \mathbb C^*&X=X'\\
 \text{compact Riemann surface of genus one}&X=X'.
 \end{array}
\]
In each listed case the universal cover is the sphere or the plane,
with the explicit inverse coordinate maps and covering maps supplied
below. For the source's inclusion \(X\subset X'\), the reversed
difference \(X\setminus X'\) is empty. The surface
\(X=\mathbb P^1\setminus\{0,1,\infty\}\) proves that replacing
the actual complement by this reversed difference changes the
assertion.
\end{theorem}
\sourcecredit{Grothendieck, cote~67 scan~45, archive footer~44,
handwritten lower-left number~47, Corollary~3
\citep{GrothCote67}. Claude Opus~5.5 also gives this correction in its reading of cote~67. The source finding is on p.~\pageref{oc:sf-complement-order}.}

\paragraph{Established analytic inputs and method.}
We use uniformization in its exact form: every simply connected
Riemann surface is biholomorphic to the sphere, plane or disk
\citep[Theorem~2.1, p.~55]{McMullen2025ComplexAnalysis}.
We use Picard's theorem in its entire-function form: a nonconstant
entire function omits at most one finite value
\citep[\S\S1--3, pp.~145--148]{Picard1880Entire}.
The original Picard proof uses a holomorphic lift to the upper
half-plane and boundedness; the modern exposition is also read at
\citet[pp.~130--132]{McMullen2025ComplexAnalysis}.
Uniformization and Picard's theorem are established inputs. We prove
all deductions, quotient descriptions and inverse maps needed for the
stated open-inclusion result.

\begin{proof}\leavevmode\phantomsection\label{oc:thm-open-complements:proof}
\paragraph{Surfaces with the other universal-cover domains.}
The universal-cover deck group acts freely by holomorphic automorphisms.
Every nonidentity automorphism of $\mathbb P^1$ has a fixed point: a
Möbius transformation's fixed-point equation is a polynomial equation
of degree at most two on the projective line and has a projective root
over $\mathbb C$.  Thus a surface covered universally by $\mathbb P^1$
is $\mathbb P^1$ itself.

Every automorphism of $\mathbb C$ is affine.  Indeed it is a proper
homeomorphism, so $|f(z)|\to\infty$ as $|z|\to\infty$; consequently
$\infty$ is a pole and the entire function is a polynomial.  An
injective polynomial has degree one, since a value outside its finite
critical-value set has as many distinct inverse images as its degree.
An affine map $az+b$ with $a\ne1$ has a fixed point.  Hence a free
deck group on $\mathbb C$ consists of translations by a discrete
additive subgroup $\Lambda\subset\mathbb C$.

Such a subgroup has rank zero, one, or two over $\mathbb Z$.
For completeness choose a shortest nonzero vector $v$ when the subgroup
is nonzero; existence follows from discreteness and finiteness of its
intersection with each compact disk.  Its subgroup on the real line
$\mathbb Rv$ is $\mathbb Zv$, by division with remainder and the
minimality of $|v|$.  For a subgroup not contained in that line, choose
the sign of a transverse vector to have positive perpendicular
coordinate and subtract integer multiples of $v$ to put its parallel
coordinate in a bounded interval.  Among vectors with perpendicular
coordinate bounded above by that of one chosen transverse vector,
the resulting bounded rectangle contains finitely many group elements.
Choose one, $w$, with smallest positive perpendicular coordinate.
Subtracting integer multiples of $w$ and then of $v$ from any group
element leaves perpendicular coordinate in the half-open interval from
zero to that of $w$.  Minimality forces it to be zero, and the remaining
vector is an integer multiple of $v$.  Thus
$\Lambda=\mathbb Zv+\mathbb Zw$, with $v,w$ real linearly independent.

The resulting quotient surfaces are
\begin{equation}
 \mathbb C,\qquad \mathbb C/\mathbb Za\cong\mathbb C^*,
 \qquad \mathbb C/(\mathbb Za+\mathbb Zb)
       \quad(a,b\text{ real linearly independent}).       \label{oc:eq-plane-quotients}
\end{equation}
For the middle isomorphism the map is
$[z]\mapsto\exp(2\pi iz/a)$; its inverse takes any logarithm and
multiplies it by $a/(2\pi i)$, giving a well-defined class modulo
$\mathbb Za$.  Logarithm branches prove it is biholomorphic.
For rank two, a closed fundamental parallelogram maps onto the quotient,
so it is compact, and its opposite-side identifications give a torus.

We also verify that every compact Riemann surface of genus one occurs
in the last case of \eqref{oc:eq-plane-quotients}.  Its fundamental group is $\mathbb Z^2$,
as computed from the torus square with boundary word $aba^{-1}b^{-1}$.
It cannot have universal cover $\mathbb P^1$, whose free deck group
was just shown to be trivial.  Nor can its universal cover be
$\mathbb D$.  To prove the latter assertion, use the upper half-plane
model of $\mathbb D$.  Its holomorphic automorphisms are the real
Möbius transformations: this follows from Schwarz's lemma after
moving a point to the disk origin.  A nonidentity automorphism without
an interior fixed point is conjugate either to $z\mapsto\lambda z$,
$\lambda>0$, $\lambda\ne1$, or to $z\mapsto z+t$, $t\in\mathbb R^*$.
These are the two real Jordan forms for a real determinant-one matrix
with boundary fixed points.  In the first case its commuting
automorphisms preserve both ordered fixed endpoints and are precisely
$z\mapsto cz$, $c>0$; interchanging the endpoints would conjugate the
map to its inverse.  In the second case a commuting map fixes the
unique boundary point at infinity, hence is $z\mapsto cz+d$, and
commutation gives $ct=t$, so $c=1$.  Each centralizer is an additive
real one-parameter group, using $\log c$ in the first case.
Every discrete subgroup of such a group is cyclic, by the smallest
positive-element argument.  A free properly discontinuous abelian deck
group on $\mathbb D$ is contained in the centralizer of any nonidentity
element and is discrete there, so it cannot be $\mathbb Z^2$.
Uniformization now forces the cover to be $\mathbb C$, with rank-two
translation group by compactness.  This establishes precisely the
genus-one case used below.

\paragraph{Constraining the ambient surface.}
Assume $X$ has universal cover $\mathbb P^1$ or $\mathbb C$.
The compact cases $X\cong\mathbb P^1$ and $X\cong\mathbb C/\Lambda$
with rank-two $\Lambda$ satisfy $X=X'$: their image is compact, hence
closed in the Hausdorff surface $X'$, and it is also nonempty and open.
Connectedness of $X'$ gives equality.

In the remaining cases the universal map $u:\mathbb C\to X$ is
nonconstant.  Compose it with the inclusion into $X'$.  If the universal
cover of $X'$ were $\mathbb D$, this composition would lift to a
holomorphic map $\mathbb C\to\mathbb D$, since $\mathbb C$ is simply
connected.  The lift would be constant by Liouville's theorem, forcing
the composition to be constant.  Thus $X'$ also has universal cover
$\mathbb P^1$ or $\mathbb C$, and the preceding classification lists
all its possibilities.

For $X'\cong\mathbb P^1$, three points in $X'\setminus X$ would
give three omitted values of the holomorphic map
$\mathbb C\xrightarrow{u}X\hookrightarrow\mathbb P^1$.
Send one of these points to infinity by a Möbius map.  The composition
is then entire and omits the other two finite values, contrary to
little Picard.  Therefore $|X'\setminus X|\le2$.
For $X'\cong\mathbb C$, the same argument directly gives
$|X'\setminus X|\le1$.
For $X'\cong\mathbb C^*$, a point of $X'\setminus X$, together with
the already omitted value zero, would give two omitted finite values
of the entire composition; hence $X=X'$.

Finally let $X'=\mathbb C/\Lambda$ be a compact genus-one surface.
Lift the composition $\mathbb C\to X'$ to an entire function
$g:\mathbb C\to\mathbb C$ through the lattice covering.  A missing
point $a\in X'\setminus X$ would make $g$ omit the whole fiber
$a_0+\Lambda$, which contains at least two distinct complex numbers.
Little Picard again forces $g$, and then the original composition, to
be constant.  Thus $X=X'$.  These arguments require only a choice of
two or three missing points, so they apply unchanged to arbitrary,
including infinite, complements.

\paragraph{All exceptional cases and their inverse coordinate maps.}
We now verify the converse list without a classification gap.
For an ambient sphere and no missing point, $X$ is the sphere and its
identity map is its universal cover.  With one missing finite point
$p$, $z\mapsto1/(z-p)$ identifies $X$ with $\mathbb C$, with inverse
$w\mapsto p+1/w$ interpreted projectively at zero; a missing point
at infinity uses the usual affine coordinate $z$.
With two distinct finite missing points $p,q$, the map
\begin{equation}
 z\longmapsto\frac{z-p}{z-q},\qquad
 w\longmapsto\frac{wq-p}{w-1}                            \label{oc:eq-two-puncture-maps}
\end{equation}
identifies their complement with $\mathbb C^*$, with the projective
values at $z=\infty$ and $w=1$ included.  When $q=\infty$ use
$z\mapsto z-p$, with inverse $w\mapsto w+p$; when $p=\infty$ use $z\mapsto1/(z-q)$, with inverse $w\mapsto q+1/w$.
For an ambient affine plane, the empty complement gives $\mathbb C$,
and complement $\{p\}$ gives $\mathbb C^*$ by $z\mapsto z-p$.
For the full ambient $\mathbb C^*$ the cover is
$\exp:\mathbb C\to\mathbb C^*$, with logarithm inverse branches and
deck group $2\pi i\mathbb Z$.  For a full genus-one ambient surface
the universal cover is the lattice quotient in \eqref{oc:eq-plane-quotients}, with inverse local
branches obtained on disks disjoint from their nonzero lattice
translates.

Accordingly the complete exceptional list is
\begin{equation}
 \begin{array}{c|c}
 X'&\text{allowed complement or equality}\\ \hline
 \mathbb P^1(\mathbb C)&|X'\setminus X|\le2\\
 \mathbb C&|X'\setminus X|\le1\\
 \mathbb C^*&X=X'\\
 \text{compact genus one}&X=X'.
 \end{array}                                             \label{oc:eq-exception-table}
\end{equation}
Every listed case has the explicitly supplied sphere or plane universal
cover; every other case has disk universal cover by uniformization and
the preceding exhaustion of the alternatives.

\paragraph{The reversed set difference.}
For the inclusion in the statement, $X\setminus X'$ is empty by the
definition of a subset.  Take
$X'=\mathbb P^1(\mathbb C)$ and
$X=X'\setminus\{0,1,\infty\}$.  The written quantity
$|X\setminus X'|$ is zero, whereas the actual complement has three
points.  The preceding Picard argument rules out sphere and plane
universal covers, so this $X$ is hyperbolic.  This gives an explicit
counterexample to using the reversed difference in the exceptional
test and supplies the corrected quantity together with its actual maps.

The set comparison also has its actual map. There is a unique map
\(\varnothing=X\setminus X'\longrightarrow X'\setminus X\).
It has an inverse exactly when \(X'\setminus X=\varnothing\):
for a nonempty target, a proposed inverse would have to assign an
image in the empty set to each of its points. In the displayed
three-puncture example the target has three points, and the preceding
covering argument proves the asserted hyperbolicity. This verifies
both the set-level correction and its mathematical effect.
\end{proof}
\subsection{Source corrections}
\subsubsection*{Grothendieck: the complement in the open-surface criterion}
\label{oc:sf-complement-order}
Cote~67, scan~45, archive footer~44, handwritten lower-left
number~47, starts Corollary~3 with the open inclusion \(X\subset X'\).
For the sphere, affine line and multiplicative line cases it writes
\[
 \operatorname{card}(X\setminus X')\leq2
 \quad\text{(respectively \(\leq1\), respectively \(=0\)).}
\]
The original image and enlarged corollary confirm that order. The
actual complement in the classification is \(X'\setminus X\).
Theorem~\ref{oc:thm-open-complements} proves the full statement and
its coordinate maps. The triple-punctured sphere gives the numerical
comparison \(0\) for the written difference and \(3\) for the actual
complement, together with a proof that this open surface is hyperbolic.
The unique empty-set map and its inverse criterion are given in the
same proof.

The source is scans~44--45, with the complete corollary on page~45
\citep{GrothCote67}. Claude Opus~5.5 also gives this correction in its reading of cote~67. The exact
uniformization and Picard inputs are specified with the theorem.
\chapter{Point searches by Belyi maps and finite plane models}
\label{ch:arithmetic}

\noindent\emph{Methods:} finite monodromy and saturated coefficient
equations; Belyi postcomposition; radical comparison and height
absorption; finite coefficient enumeration; integral normalization.

Rational points on smooth projective curves of genus at least two,
and integral points on presented smooth affine curves of positive
logarithmic canonical degree, admit complete finite searches with
explicit stopping bounds. The proofs complete Elkies's and Surroca's
Belyi reductions using the theorems of L.~Alp\"oge and an anonymous
collaborator, proved with Claude
\cite{ArithAlpoge2026,ArithAlpogeProofs,ArithElkies1991,ArithSurroca2004}.
The exact fixed-degree \(abc\) inequality gives a positive height
coefficient after the degree of the Belyi map is chosen as its
auxiliary parameter. Solving a quadratic inequality and enumerating
primitive minimal polynomials turns that coefficient into a
terminating point search. A second route uses the explicit
all-degree coordinate-height theorem on a finite plane presentation.

\paragraph{Where the bounds enter.}
The statements announced on 7 December 2026
\citep{ArithAlpoge2026} fix the definitions. In the
12 December proof release \citep{ArithAlpogeProofs} the
following project numbers refer to the original directories.
Each file is in \path{src/Statements}. The component of a
conjunction matters.
\begin{itemize}
\item Project 13, \texttt{Abc\allowbreak{}Inequality\allowbreak{}Fields\allowbreak{}Proved.\allowbreak{}lean},
line~24, proves \path{Statement}. Its middle conjunct,
\texttt{SharpInequalityFixedDegree}, gives the height bound with
the field degree and a separate integer parameter.
\item Project 03, \texttt{Uniform\allowbreak{}Mordell\allowbreak{}Count\allowbreak{}Sharp\allowbreak{}Proved\allowbreak{}C.\allowbreak{}lean},
line~36, proves \path{Count}. It bounds the size of the answer.
Termination follows from the height estimate and the finite
enumeration in Lemma~\ref{lem:arith-enumeration}.
\item Project 06, \texttt{Effective\allowbreak{}Mordell\allowbreak{}Sharp\allowbreak{}Proved\allowbreak{}B.\allowbreak{}lean},
line~21, proves \path{AllDegrees}. Its \path{Mordell} and \path{Siegel}
conjuncts bound coordinates in the projective-genus and integral cases respectively.
Project 11, \texttt{Mordell\allowbreak{}Plane\allowbreak{}Curves\allowbreak{}Proved.\allowbreak{}lean}, line~16,
gives the second projective-genus estimate, \path{mordell_height_max_le}.
\end{itemize}
Andrew Sutherland hosts the original archives and a readable
edition. He reports the checks of the readable edition with
Claude Code \citep[entries 1, 14, 26 and 38]{ArithSutherland}.
The comparisons below identify the heights, curves, points
and valuations of the statements with the geometric objects
to which we apply them.

Grothendieck's normalized rational-function leaves ask for equations,
algebraic coefficients and Galois transport. His \emph{Esquisse}
places the three-point-cover theorem in a combinatorial programme
\cite[scans~3, 5]{GrothCote81}
\cite[scan~18; typescript p.~15]{GrothCote119}.
The first part below makes that normalized spherical dictionary
effective. It then relates critical-point tests, clean maps, divisor
reconstruction and marked source coordinates by explicit morphisms.
The arithmetic part applies the same three-point maps to the actual
curve, its reduced divisors and its specified integral coordinates.

K\"ock's finite-set construction supplies the Belyi map carrying a
prescribed boundary. Elkies's divisor estimate, in Surroca's affine
form, gives the exact coefficient determined by that boundary.
Lal\'in's height--Mahler identity and its proof in Goel--Lunia--Ray
yield the integer stopping box. Grant's integral plane presentation
is refined by requiring a pole at every boundary point; the valuation
and Riemann--Roch comparisons below verify every predicate of the
coordinate-height input. De Jong's normalization method, in
Matsumoto's arithmetic-ring form, supplies the finite integral model
whose integral points are exactly the two-unit fibers.

The proof proceeds from the finite dictionary to the height methods,
then to the two point algorithms and their explicit covers. The
coefficient equations exclude collisions by an inverse variable.
Riemann--Hurwitz computes the degree of the reduced special fibers.
The resulting height absorption is followed by finite fibers and a
test in the original coordinates and prime set. The examples retain
their full ramification and field data: Pilgrim's cleaning map,
Jones's conjugate trees, the seven degree-twenty dessins
of Schneps and Tiwari \citep[Theorem~1.3]{IVSchnepsTiwari},
Vidunas's coefficient construction, and
Djounvouna's cyclic example with Rohde's exact local-monodromy
comparison. The neighboring prime-exponent calculation is attributed
to the unidentified hand on its two archive leaves.

The arguments below give
the maps, formulas and proofs used in this chapter.
For the distinction between the field of a pair and an action on
its sheets go directly to p.~\pageref{arith:sub-cyclotomic}.
The shift on p.~\pageref{arith:par-return-sheet} gives a small
example in which remembering one sheet changes the answer.

\paragraph{The manuscript leaves.}\label{par:arith-cote81-source-context}
The sheets in Grothendieck's Montpellier cote \(81\) carry separate
headings for spherical maps (archive p.~\(1\)), decompositions of
topological spaces (p.~\(13\)), and unmixed equivalence relations
(p.~\(40\)). The decomposition drafts bear the labels ``Version I''
and ``Version II'' at pp.~\(14\) and \(31\), respectively. The table
at p.~\(12\) assigns dates to six named groups of notes, without an
entry dating the spherical-map calculation. We therefore locate the
arithmetic sheets by cote and folio and assign them no date from that
table.
\cite[archive sheets~1, 12--14, 31, 37, 40]{GrothCote81}.

\section{The normalized spherical dictionary}
\label{sec:arith-spherical}
A Belyi map is a finite nonconstant morphism from a smooth
projective connected complex curve to \(\mathbb P^1\), with branch
values contained in \(\{0,1,\infty\}\). Its dessin is the embedded
bipartite graph \(f^{-1}([0,1])\); black and white vertices lie over
zero and one, and the orientation supplies the cyclic orders.
Its passport records the local indices in those three fibers.
Positive branch loops have product-one monodromy
\(\sigma_0\sigma_1\sigma_\infty=1\).
A normalized rational map fixes \(0,1,\infty\). Its coprime
presentation \(P/Q\) is scaled so that \(P(1)=Q(1)=1\), and then
\(\deg P>\deg Q\). A source isomorphism from \(f\) to \(g\)
is an automorphism \(\phi\) with \(g\circ\phi=f\); a three-point
marked isomorphism also fixes each of \(0,1,\infty\).
These are Guillot's cover and source-isomorphism conventions
\cite[\S2.2 and \S4]{ArithGuillot2014}.

\begin{proposition}[finite normalized spherical maps]
\label{prop:arith-normalized}
Let \(d\ge1\). The set \(\mathscr B_d\) of degree-\(d\) rational
maps of the sphere, unramified outside \(\{0,1,\infty\}\), and
satisfying \(f(0)=0,f(1)=1,f(\infty)=\infty\), is finite. It has at
most
\[
N_d=d^3(d!)^2
\]
elements. For each fixed \(f\in\mathscr B_d\), take its unique
coprime presentation \(f=P/Q\) with \(P(1)=Q(1)=1\). Every
coefficient is algebraic, and the individual coefficient field
\[
E_f=\mathbb Q(\text{coefficients of }P,\text{ coefficients of }Q)
\]
satisfies \([E_f:\mathbb Q]\le N_d\).
All the maps and an integer bound for all their coefficient heights
can be computed from \(d\). Coefficientwise automorphisms act through
\(\operatorname{Gal}(\overline{\mathbb Q}/\mathbb Q)\).
\end{proposition}

\sourcecredit{Guillot's finite-normalization argument
\cite[Lemmas~4.2, 4.4 and Proposition~4.5]{ArithGuillot2014}
answers the algebraicity assertion on the manuscript leaf
\cite[scan~5]{GrothCote81}. The direct coefficient
method and saturation comparison are Sijsling--Voight's
\cite[\S2, pp.~9--12]{ArithSijslingVoight2014}; the displayed count,
individual field bound and full equation system are the refinements
proved here.}

\begin{proof}
\label{prop:arith-normalized:proof}
Remove the three branch values and their inverse images. Choose a
base point in the remaining target and label the \(d\) points above
it. Lifting loops around \(0\) and \(1\) gives two permutations
\((\sigma_0,\sigma_1)\). A connected cover has transitive generated
action; changing the labeling conjugates both permutations. The
classification of covers identifies the punctured cover with its
permutation action. At a cycle of length \(e\), the missing point
is filled by the local map \(z\mapsto z^e\), so the completion is
determined too. Thus there are at most \((d!)^2\) isomorphism classes
of covers, before even imposing genus zero.

Fix one genus-zero cover. Any other rational function describing it
is obtained by precomposing with a M\"obius transformation. Such a
transformation is uniquely determined by the images of \(0,1,\infty\).
Normalization requires these images to lie in the fibers above
\(0,1,\infty\), respectively. There are at most \(d\) choices in
each fiber; the three chosen points are distinct because the target
values are distinct. Hence there are at most \(d^3\) normalized
fractions in this class, proving the stated bound.

Here is a finite algebraic algorithm that also proves algebraicity.
Enumerate \(0\le e<d\), ordered positive partitions
\[
d=\sum_i a_i=\sum_j b_j,
\qquad e=\sum_k c_k,
\qquad r_0+r_1+r_\infty=d+1,
\]
where the last partition and its length \(r_\infty\) are empty
when \(e=0\). Introduce root variables \(u_i,w_j,v_k\), nonzero
leading coefficients \(a,b\), and an inverse variable \(\eta\).
Put
\[
U(z)=\prod_i(z-u_i)^{a_i},\quad
W(z)=\prod_j(z-w_j)^{b_j},\quad
V(z)=\prod_k(z-v_k)^{c_k}.
\]
Impose the coefficient equations
\begin{equation}
aU-bV=aW,\quad bV(1)=1,\quad u_1=0,\quad w_1=1,
\quad \eta ab\!\prod_{\xi<\xi'}(\xi-\xi')=1,
\label{eq:arith-normalization-system}
\end{equation}
where the last product runs through all distinct pairs in the complete
list of root variables. All these equations have rational coefficients.
Their solution gives \(P=aU,Q=bV\), with no common zero,
\(\deg P=d>e=\deg Q\), and \(P(1)=Q(1)=1\). Its three fibers have
\(r_0+r_1+r_\infty+1=d+2\) distinct points, the last point being
\(\infty\). Their total ramification is
\[
(d-r_0)+(d-r_1)+(e-r_\infty)+(d-e-1)=2d-2.
\]
Riemann--Hurwitz for a degree-\(d\) map of the sphere says that this
is all the ramification. Therefore the map is in \(\mathscr B_d\).
Conversely every member of \(\mathscr B_d\) gives one of these
solutions after ordering its finite roots, with \(0\) and \(1\)
placed first in their respective lists. Every auxiliary variable has
only finitely many choices for a fixed map, and \(\eta\) is then
unique. Thus each polynomial system has a finite complex solution set.

A rational polynomial system with finitely many complex solutions
has zero-dimensional reduced coordinate algebra. Elimination, or
equivalently the multiplication matrices of this finite-dimensional
rational algebra, gives a nonzero rational polynomial annihilating
each coordinate. Hence the coordinates are algebraic. Gr\"obner
bases followed by exact factorization and algebraic root isolation
list every solution and discard repetitions of \(P/Q\). These
algorithms terminate because the systems and their solution sets are
finite. This is the finite-normalization argument of Guillot,
\S4, with the displayed equation system made explicit.

For each coefficient \(\alpha\), compute its primitive minimal
polynomial \(a_nX^n+\cdots+a_0\), with \(a_n>0\). The elementary
Cauchy bound
\(R=1+\max_{i<n}|a_i/a_n|\) bounds every conjugate in modulus.
Consequently
\[
h(\alpha)\le\frac{\log a_n}{n}+\log\max\{1,R\}.
\]
Taking a larger integer than the finitely many right sides produces
the promised coefficient-height bound.

The defining equations and the property of being a normalized cover
are stable under every automorphism of \(\mathbb C\). Once the
coefficients have been shown algebraic, this action is their usual
absolute Galois action. If \(F\) is the field they generate, its
distinct embeddings into \(\overline{\mathbb Q}\) give distinct
coefficient tuples: equality of tuples means equality on all the
generators. Each embedding extends to an automorphism of
\(\overline{\mathbb Q}\), so all these tuples belong to
\(\mathscr B_d\). Separability gives
\([F:\mathbb Q]\le\#\mathscr B_d\le N_d\).
\end{proof}

\begin{proposition}[roots and normalized coefficients]
\label{prop:arith-roots}
For a coprime pair \(P,Q\) with \(P(1)=Q(1)=1\), all finite zeros
and poles of \(P/Q\) are algebraic exactly when all coefficients of
\(P,Q\) are algebraic.
\end{proposition}

\sourcecredit{The roots-and-coefficients assertion is on
Grothendieck's scan~5 \cite{GrothCote81}, without
a proof on that leaf. The following short factorization argument
includes the fixed scalar normalization used by Guillot
\cite[\S4]{ArithGuillot2014}.}

\begin{proof}
\label{prop:arith-roots:proof}
Algebraic coefficients have algebraic roots. Conversely write
\[
P(z)=a\prod_i(z-u_i),\qquad Q(z)=b\prod_j(z-v_j),
\]
with multiplicities repeated in the lists. Neither list contains
\(1\). Normalization gives
\(a=\prod_i(1-u_i)^{-1}\) and
\(b=\prod_j(1-v_j)^{-1}\), with the empty product equal to one.
Thus algebraic roots give algebraic leading coefficients and, by
expansion of the products, algebraic coefficients throughout.
\end{proof}

\paragraph{What the divisor determines.}\label{arith:par-divisor}
Scan~5 stops in the middle of the sentence about the divisor
\citep[archive sheet~4]{GrothCote81}.
Here is the consequence for a fixed coordinate. Two rational
functions with the same divisor on the sphere differ by a nonzero
constant. Requiring \(f(1)=1\) determines the function. Imposing
\(P(1)=Q(1)=1\) fixes the remaining common scalar of the coprime
pair. Without the first requirement, \(z^d\) and \(c z^d\) for
transcendental \(c\) have the same divisor, although only the
first is defined over \(\overline{\mathbb Q}\) in these coordinates.
This is the interpretation of the unfinished line in
\citep[normalized maps]{IVMapsDec4}. The leaf itself gives no ending.

\begin{proposition}[the complete polynomial branch test]
\label{prop:arith-branch-test}
Let $f=P/Q$ be a nonconstant normalized rational map, where $P,Q$ are
coprime and $W=P'Q-PQ'$. The map is Belyi exactly when every finite
zero of $W$ belongs to the zero set of $PQ(P-Q)$. At a point with
$P=Q\ne0$, the equality $W=0$ is equivalent to $P'=Q'$. The equations
$W=0$ and $P'=Q'$ imply $(Q-P)P'=0$, and hence imply $P=Q$ when
$P'\ne0$. That last qualification cannot be deleted.
\end{proposition}

\sourcecredit{The derivative shortcut is on
Grothendieck's scan~3; the live quotient calculation is
on scan~6 \cite{GrothCote81}.
}

\begin{proof}
\label{prop:arith-branch-test:proof}
At a finite point which is not a pole, differentiation gives
\[
 f'=\frac{W}{Q^2}.
\]
Thus a ramification point outside the poles is a zero of $W$; if the
displayed zero-set condition holds, its value is $0$ or $1$. Every
pole has value $\infty$, and the point at infinity also maps to
$\infty$ because $\deg P>\deg Q$. These account for every possible
ramification point, proving sufficiency. Conversely, a finite zero of
$W$ with $Q\ne0$ is a ramification point and therefore, for a Belyi
map, has value $0$ or $1$. A zero with $Q=0$ already belongs to the
asserted zero set. This proves necessity, including repeated poles.

When $P=Q\ne0$, the numerator is $W=P(P'-Q')$, which proves the
first equivalence. Under $P'=Q'$, it instead becomes
$W=(Q-P)P'$. The normalized polynomial
\[
 P(z)=\frac{z^2+z}{2},\qquad Q(z)=1
\]
has $P'(-1/2)=Q'(-1/2)=W(-1/2)=0$, whereas
$P(-1/2)=-1/8$. This instance comes from Grothendieck's
margin calculation \citep[scan~3]{GrothCote81}.
For \(P(z)=az^2+bz\), \(a+b=1\), \(ab\ne0\), the critical
value is \(-b^2/(4a)\). Only \(b^2=-4a\) gives the value one.
The other choices test the proposed shortcut before imposing
the branch condition. They would already be excluded as Belyi maps.
\end{proof}

\paragraph{The cancelled algebra and the live quotient calculation.}
\label{par:arith-cote81-cancelled-context}
The cancelled sheet on scan~4 of cote~81 and the rotated,
cancelled layer on scan~6 use the symbols \(e_i,f_i,\eta,x_i\)
and an operator \(\delta\). These named fragments do not specify
the intended coefficient algebra, the degrees and basis conditions
of these symbols, or the full action of \(\delta\). Grothendieck's live
calculation on scan~6 concerns the ordinary second derivative
of \(P/Q\) \citep[scans~4 and 6, archive sheets~3 and~5]{GrothCote81}.
The distinction can be seen in the signs. In the cancelled layer,
the two lines for \(\delta(e_1 e_{d-2})\) and
\(\delta(f_1 e_{d-2})\) would follow by the graded product rule
if \(e_1,f_1\) are odd, \(\delta\) is odd,
\(\delta e_1=0,\ \delta f_1=1\) and
\(\delta e_{d-2}=e_{d-3}\). They give respectively
\(-e_1 e_{d-3}\) and \(e_{d-2}-f_1 e_{d-3}\).
These are conditional expansions. Even the last index range
breaks off \citep[discussion of scan~6]{IVMapsDec4}.

In the upright calculation put \(W=P'Q-PQ'\).
The numerator over \(Q^3\) must be \(W'Q-2WQ'\).
This fixes the power of \(Q\) after cancellation and the
coefficient of \(P'QQ'\) in Proposition~\ref{prop:arith-clean}.
The reading of an intermediate exponent and of the numeral
in the long numerator remains uncertain
\citep[scans~3--6]{IVRead81}.
The formula is valid in \(\mathbb C(z)\) for \(Q\ne0\)
and pointwise wherever \(Q(z)\ne0\).

\begin{proposition}[the ramification clause on the manuscript leaf]
\label{prop:arith-clean}
At a critical point \(z_0\) over \(1\), the condition
\(f''(z_0)\ne0\) is equivalent to ramification index two.
Normalization and the three branch values alone do not impose it.
The usual clean condition additionally requires every point of the
fiber over \(1\) to have index two, so it excludes unramified points
of that fiber as well.
\end{proposition}

\sourcecredit{The extra derivative condition occurs on
Grothendieck's scan~3 \cite{GrothCote81}. Pilgrim's
clean definition quantifies over the entire white fiber
\cite[p.~672]{ArithPilgrim2000}. }

\begin{proof}
\label{prop:arith-clean:proof}
In a local coordinate at \(z_0\), write
\(f(z)=1+a_e(z-z_0)^e+\cdots\), with \(a_e\ne0\).
Criticality means \(e\ge2\), and in characteristic zero
\(f''(z_0)\ne0\) holds exactly for \(e=2\).
For \(f(z)=1-(1-z)^3\), the required values at \(0,1,\infty\)
hold, the only finite critical point is \(1\), its value is \(1\),
and its local expansion has index three. The point at infinity also
has index three; the two contributions \(2+2=4\) account for
\(2\deg f-2\). Thus the extra condition introduced on the leaf
strengthens the three-value condition
\citep[cote~81, normalized maps]{IVD80134}. The identity map has no critical point, so the
critical-point clause is vacuous, whereas its point over \(1\) has
index one. This gives the exact extra clause needed for clean maps.

Differentiating \(P/Q\) twice gives the live quotient calculation
\[
f''=\frac{P''Q^2-PQ''Q-2P'QQ'+2P(Q')^2}{Q^3}.
\]
In particular, at a point with \(P=Q\ne0\) and \(P'=Q'\), this
reduces to \(f''=(P''-Q'')/Q\). It proves the corresponding second-derivative test.
\end{proof}

\begin{proposition}[weak ramification and the cleaning morphism]
\label{prop:arith-cleaning}
For a Belyi map, the assertion that every ramified point over $1$ has
index two is equivalent to $\sigma_1^2=1$. The map is clean exactly
when, in addition, $\sigma_1$ has no fixed point. For a normalized
rational presentation, cleanliness is equivalent to
\[
 P-Q=aH^2,\qquad a\ne0,\qquad H\text{ square-free}.
\]
The polynomials $3z^2-2z^3$ and $2z-z^2$ have respective passports
\[
 ((2,1),(2,1),(3)),\qquad ((1,1),(2),(2)).
\]
For every degree-$d$ Belyi map $f:C\longrightarrow\mathbb P^1$, the
composition $\beta=4f(1-f)$ is clean of degree $2d$, with $d$ white
points, all of index two. If $f\in K(z)$ is normalized and
$w\in f^{-1}(1/2)$, then $z\mapsto\beta(wz)$ is normalized over
$K(w)$, with $[K(w):K]\le d$. On dessins the composition inserts a
new white midpoint in every old edge and makes both old colors black.
Collapsing the new bivalent vertices produces an ordinary oriented map
with $d$ edges on the same surface.
\end{proposition}

\sourcecredit{Pilgrim gives the exact cleaning composition
\(q(z)=4z(1-z)\), \(q\circ f\), and the clean definition
\cite[p.~672]{ArithPilgrim2000}. The source normalization, field
bound, polynomial test and graph quotient are verified explicitly below.}

\begin{proof}
\label{prop:arith-cleaning:proof}
The cycles of $\sigma_1$ have lengths equal to the local indices over
$1$. An involution has only cycles of lengths one and two; exclusion
of its fixed points excludes exactly the unramified white points.
No pole is a zero of $P-Q$, by coprimality. Infinity is not in the
white fiber. Consequently the multiplicities of all roots of $P-Q$
are precisely the white indices. All are two exactly when the
displayed square decomposition has square-free $H$.

For the cubic, $3z^2-2z^3=z^2(3-2z)$ and
\[
 (3z^2-2z^3)-1=-(z-1)^2(2z+1).
\]
Its only finite critical points are $0,1$. Infinity is a pole of
order three, giving the first passport. In particular the white point
$-1/2$ is unramified. For the quadratic,
$2z-z^2=z(2-z)$ and $(2z-z^2)-1=-(z-1)^2$; the sole finite critical
point is $1$, and its pole at infinity has order two. This gives the
second passport.

The degree-two polynomial $L(t)=4t(1-t)$ has its finite critical
point at $t=1/2$, with $L(1/2)=1$, and its other critical point at
infinity. The images under $L$ of the branch values $0,1,\infty$ of
$f$ are $0,0,\infty$. A local composite has index equal to the product
of the two local indices, as follows by substituting the local power
series of one map into the other. Thus every branch value of $L\circ f$
is in $\{0,1,\infty\}$. Since $1/2$ is a regular value of $f$, its
fiber has $d$ distinct points, and each acquires index two under $L$.
The identity
\[
 1-4f(1-f)=(2f-1)^2
\]
shows that these are all white points. Multiplicativity of degrees
gives $\deg\beta=2d$.

For the asserted normalization, $w$ is finite and nonzero, since
$f(0)=0$ and $f(\infty)=\infty$. The source automorphism $z\mapsto wz$
sends $0,1,\infty$ to $0,w,\infty$, and these three points are sent
by $\beta$ to $0,1,\infty$. The equation $2P(w)-Q(w)=0$ has degree
$d=\deg P$, so the minimal polynomial of $w$ over $K$ has degree
at most $d$. This proves both the explicit coordinate map and its
field bound.

For $u\in[0,1]$, the equation $4t(1-t)=u$ has the two real solutions
$t=(1\pm\sqrt{1-u})/2$, both in $[0,1]$; these exhaust the solutions.
Hence $L^{-1}([0,1])=[0,1]$ and the new embedded graph has the same
underlying set $f^{-1}([0,1])$. Each old open edge maps bijectively to
$(0,1)$ under $f$ and has one new white point over $1/2$. Its two
halves are the two new edges. The old endpoints map under $L$ to
$0$, establishing the stated color change. The quotient which
identifies the two half-edges along each new bivalent white vertex
recovers one ordinary edge; its local cyclic orders come from the
unchanged oriented surface. There are exactly $d$ such edges.
\end{proof}

\begin{proposition}[logarithmic reconstruction]
\label{prop:arith-logarithmic}
Let the finite black points $b_i$, white points $w_j$, and poles $p_k$
of a normalized rational Belyi map $f=P/Q$ have multiplicities
$e_i,m_j,r_k$. Put $k_\infty=\deg P-\deg Q>0$. Then
\[
 A=\frac{f'}{f(f-1)}
   =\sum_j\frac{m_j}{z-w_j}-\sum_i\frac{e_i}{z-b_i},
 \qquad
 \frac1f=1-
 \frac{\prod_j(z-w_j)^{m_j}}{\prod_i(z-b_i)^{e_i}}.
\]
The finite zeros of $A$ are exactly the poles with $r_k\ge2$, and
their zero orders are $r_k-1$. Its zero order at infinity, as a
rational function in the coordinate $z$, is $k_\infty+1$.
For $f=2z-z^2$ the formulas give
\[
 A=-\frac2{z(z-1)(z-2)},\qquad
 \frac1f=1-\frac{(z-1)^2}{z(z-2)}.
\]
\end{proposition}

\sourcecredit{Guillot's Proposition~4.3 gives the
partial fractions and reconstruction
\cite[p.~354; arXiv v2 p.~44]{ArithGuillot2014}. The quotient
numerator is \(P'Q-PQ'\). The local orders below prove the formula with this sign.}

\begin{proof}
\label{prop:arith-logarithmic:proof}
The ratio $(f-1)/f=(P-Q)/P$ has zeros exactly at the white points
and poles exactly at the black points, with the indicated
multiplicities. It tends to one at infinity, since $f(\infty)=\infty$.
The leading coefficients of $P-Q$ and $P$ are equal, so its factorization
is precisely the quotient of monic products in the statement.
Subtracting this ratio from one proves the reconstruction formula.
Taking its logarithmic derivative, a rational identity, gives
\[
 \frac{d}{dz}\log\frac{f-1}{f}
 =\frac{f'}{f-1}-\frac{f'}f
 =\frac{f'}{f(f-1)},
\]
and differentiating the finite products proves the partial fractions.
No choice of a global logarithm is required: each logarithmic
derivative means the derivative divided by the corresponding
nonzero rational function.

At a black point with local coordinate $t=z-b_i$, write
$f=a t^{e_i}(1+O(t))$. Then $A=-e_i/t+O(1)$. At a white point,
$f=1+a t^{m_j}(1+O(t))$ gives $A=m_j/t+O(1)$. Both are simple poles
with nonzero residues. At a finite pole, write
$f=a t^{-r_k}(1+O(t))$. Direct division yields
\[
 A=-\frac{r_k}{a}t^{r_k-1}(1+O(t)).
\]
This has a zero of order $r_k-1$ exactly when $r_k\ge2$. At a finite
point with $f\notin\{0,1,\infty\}$, the Belyi property says that
$f'\ne0$, so $A$ has no zero there. Finally,
$f=a z^{k_\infty}(1+O(z^{-1}))$ gives
\[
 A=\frac{k_\infty}{a}z^{-k_\infty-1}(1+O(z^{-1})).
\]
This proves the assertion at infinity. Substitution of
$f=-z(z-2)$ and $f-1=-(z-1)^2$ gives the two quadratic formulas.
\end{proof}

The identity concerns the rational function \(A\) in the fixed
coordinate \(z\). Under \(u=1/z\),
\(A(z)\,dz=-A(1/u)u^{-2}\,du\); its associated differential
therefore has order \(k_\infty-1\) at infinity. This coordinate
change accounts for the two orders explicitly.

\section{Belyi divisors and absolute heights}

Throughout the curve and arithmetic statements, \(K\) is a
number field, \(C/K\) is a smooth projective geometrically connected
curve, and \(\beta:C\to\mathbb P^1_K\) is a finite nonconstant
morphism defined over \(K\), whose geometric branch locus is
contained in \(\{0,1,\infty\}\). Put \(d=\deg\beta\),
\(g=g(C)\), and
\(B=(\beta^{-1}\{0,1,\infty\})_{\rm red}\).
Geometric fiber cardinalities and reduced-divisor degrees are taken
after extension to \(\overline K\); equivalently, the degree of a
closed point over \(K\) includes its residue-field degree.
Arithmetic points mean \(C(K)\). For an affine presentation,
\(U\subset C\) is a nonempty smooth affine open, its boundary
\(D=C\setminus U\) is a nonempty reduced effective divisor, and
\(s=\deg D\). Its logarithmic canonical degree is
\[
 \gamma=\deg(K_C+D)=2g-2+s.
\]
The marked-map construction that follows produces the Belyi map
needed when \(D\) is prescribed. The reduced-fiber formula also
holds over an algebraically closed field of characteristic zero.

\begin{lemma}[Effective Belyi construction with marked points]
\label{lem:arith-belyi-construction}
Let \(C/K\) be smooth, projective and geometrically connected, and
let \(D\) be a reduced effective divisor defined over \(K\).
One can compute a Belyi map \(\beta:C\to\mathbb P^1_K\) with
\(D\subset\beta^{-1}\{0,1,\infty\}\).
\end{lemma}

\sourcecredit{Belyi's original construction is Theorem~4 of
\S4, printed p.~255 \cite{ArithBelyi1980}. K\"ock, Theorem~3.3 and
Lemmas~3.4--3.6 \cite{ArithKock}, supplies the finite-set construction.
Tracking the prescribed divisor from the first step gives the stated
marked form, also used in Surroca's boundary reduction
\cite[\S4]{ArithSurroca2004}.}

\begin{proof}
\label{lem:arith-belyi-construction:proof}
Choose a nonconstant function \(t\in K(C)\). For example, compute
Riemann--Roch spaces for successive positive multiples of an effective
hyperplane divisor until one has dimension at least two. This search
terminates by Riemann--Roch. Compute all finite branch values of \(t\)
and all finite values \(t(D)\), then include all their conjugates over
\(\mathbb Q\). Denote the resulting finite set by \(S\).

We spell out the induction in K\"ock, Lemmas 3.5--3.6, also used in
Elkies's finite-set version. For a finite conjugation-invariant set
\(S\subset\overline{\mathbb Q}\), the polynomial
\(p_1(z)=\prod_{s\in S}(z-s)\) is rational. It maps \(S\) to zero.
Its finite critical values are the images of the roots of \(p_1'\),
so form a conjugation-invariant set of size at most \(|S|-1\).
Inductively compose with a rational polynomial taking this smaller
set and its critical values into \(\mathbb Q\cup\{\infty\}\).
The base cases \(|S|\le1\) require only the identity. At each step
the chain rule gives
\[
\operatorname{Crit}(p_2\circ p_1)
=\operatorname{Crit}(p_2)\cup p_2(\operatorname{Crit}(p_1)).
\]
Here \(\operatorname{Crit}\) denotes critical values, and the equality
uses surjectivity of the nonconstant map \(p_1\). The composition
therefore sends the prescribed set and its branch values to a finite
rational set.

For a finite set \(T\subset\mathbb P^1(\mathbb Q)\) with more
than three elements, a rational M\"obius transformation places three
of them at \(0,1,\infty\); a permutation of those three values can
place a fourth at \(m/(m+n)\), with positive integers \(m,n\).
The polynomial
\[
q_1(z)=\frac{(m+n)^{m+n}}{m^m n^n}z^m(1-z)^n
\]
takes these four points to \(\{0,1,\infty\}\), and has no other
critical value: its derivative is a nonzero constant times
\(z^{m-1}(1-z)^{n-1}(m-(m+n)z)\).
The image of \(T\) has smaller cardinality. Induction on this
cardinality, ending with a rational M\"obius transformation, sends
both \(T\) and every intervening critical value to
\(\{0,1,\infty\}\). Composing with \(t\) gives \(\beta\).
All target transformations are rational, so \(\beta\) remains
defined over \(K\). Root computation, differentiation, composition
and the two strictly decreasing finite inductions are effective.
\end{proof}

\begin{proposition}[the geometric degree of the reduced fibers]
\label{prop:arith-genus}
For a Belyi map \(\beta:C\to\mathbb P^1\) of degree \(d\), with
\(C\) connected of genus \(g\), put
\(B=(\beta^{-1}\{0,1,\infty\})_{\rm red}\).
Then
\[
\deg B=c_0+c_1+c_\infty=d+2-2g,
\qquad g=1+\frac{d-c_0-c_1-c_\infty}{2},
\]
where \(c_i\) counts the cycles of local monodromy around \(i\).
\end{proposition}

\sourcecredit{This is the reduced-fiber computation in
Elkies's equation~(8) and the discussion following it
\cite[p.~102]{ArithElkies1991}, expressed
through Guillot's monodromy convention
\cite[\S2.2]{ArithGuillot2014}.}

\begin{proof}
\label{prop:arith-genus:proof}
The completion of a cycle of length \(e\) adds a single point with
local map \(z\mapsto z^e\); hence its ramification contribution is
\(e-1\). Each fiber has total multiplicity \(d\), so the three
fibers contribute \(3d-\deg B\). There is no other ramification.
Riemann--Hurwitz gives
\(2g-2=-2d+(3d-\deg B)\), which is the formula. A closed point
of degree \(a\) over \(K\) becomes \(a\) geometric points; thus
the geometric count equals the degree of the reduced divisor over
\(K\), including nonrational points.
\end{proof}

\subsection{Heights and the fixed-degree inequality}

Write \(r=[K:\mathbb Q]\),
\(\Delta_K=r^{-1}\log|\operatorname{disc}K|\), and
\(R_S=r^{-1}\sum_{\mathfrak p\in S}\log N\mathfrak p\), where
\(S\) is a finite set of finite primes of \(K\). The absolute
logarithmic height is
\[
\begin{aligned}
h(x)=\frac1r\Biggl(&
\sum_{\sigma:K\hookrightarrow\mathbb C}\log\max\{1,|\sigma x|\}\\
&+\sum_{\mathfrak p}\max\{0,-\operatorname{ord}_{\mathfrak p}x\}
\log N\mathfrak p\Biggr)\qquad(x\ne0).
\end{aligned}
\]
with \(h(0)=h(\infty)=0\). Complex embeddings are counted
individually. For \(x\ne0,1\), put
\[
\operatorname{rad}_K(x)=\frac1r
\sum_{\substack{\operatorname{ord}_{\mathfrak p}x\ne0\ \mathrm{or}\\
\operatorname{ord}_{\mathfrak p}(1-x)\ne0}}\log N\mathfrak p.
\]
The primes counted are exactly those at which the integral reduction
of \([x:1]\) is \(0,1\), or \(\infty\). Negative order gives
infinity, positive order gives zero, and order zero with positive
order of \(1-x\) gives one. The ultrametric inequality excludes
another possibility. Replacing \(x-1\) by \(1-x\) changes no order.

The fixed-degree theorem of L.~Alp\"oge and an anonymous collaborator \cite{ArithAlpoge2026,ArithAlpogeProofs} is used in the exact declaration
\texttt{Arithmetic.\allowbreak{}Fixed\allowbreak{}Degree.\allowbreak{}Sharp\allowbreak{}Inequality\allowbreak{}Fixed\allowbreak{}Degree}
of \texttt{Abc\allowbreak{}Inequality\allowbreak{}Fields.\allowbreak{}lean}:
\begin{equation}
\begin{gathered}
h(x)\le q_n\bigl(\operatorname{rad}_K(x)+\Delta_K\bigr)+C_{r,n},\\
q_n=\frac{n+2}{n+1},\qquad
C_{r,n}=2^{\,2^{((r+3)!)^{160}(n+2)^2}},\qquad n\ge0.
\end{gathered}
\label{eq:arith-abc}
\end{equation}
The input's multiplicative valuation differs from one exactly when
the additive order differs from zero. Its
\path{logHeight_1}/\path{finrank} is the absolute height above:
the weighted archimedean positive logarithms and the finite-place
positive logarithms are divided by \(r\). The precise source
identity is \texttt{logHeight\textsubscript{1}\_eq}, with
\texttt{total\allowbreak{}Weight\_\allowbreak{}eq\_\allowbreak{}finrank}, in the number-field height module
\cite[\texttt{NumberTheory/Height/NumberField.lean}]{ArithMathlibHeight}.

\paragraph{The coefficient of the radical.}
There is a useful comparison with OpenAI's theorem on moving
binary forms \citep[Theorem~B and \S1, Moving divisors]{ivOpenAIabc}.
For the squarefree form \(XY(X-Y)\) and the point \([x:1]\),
\(x\ne0,1\), the truncated counting function in that theorem
is exactly \(\operatorname{rad}_K(x)\) by the reduction test
above. The form has height zero. Taking the degree bound
to be \(r\) and the loss to be \(1/(n+2)\) gives
\[
 h(x)\le q_n\operatorname{rad}_K(x)
       +q_n C^{\rm OA}_{r,3,1/(n+2)}(1+\Delta_K).
\]
Here the three-index constant is OpenAI's. Thus the slope
agrees. Theorem~B makes no claim of effectivity for its error constant.
The explicit constant and discriminant term in
\eqref{eq:arith-abc} are what allow us to stop a search.

\begin{lemma}[Elkies's effective radical comparison in this normalization]
\label{lem:arith-elkies}
For a given \(K,C,\beta\), put \(d=\deg\beta\), \(m=\deg B\).
The effective construction of Elkies, printed pp.~102--105,
computes \(A,B_0\ge0\) such that
\[
\operatorname{rad}_K(\beta P)
\le\frac md h(\beta P)+A\sqrt{h(\beta P)}+B_0
\]
outside the three fibers. For a fixed affine presentation
\(U=C\setminus D\), with reduced \(D\subset B\), it also
computes \(S_0,A_D,B_D\), independent of \(S\supset S_0\), such
that its \(S\)-integral points satisfy
\[
\operatorname{rad}_K(\beta P)
\le\frac{\deg(B-D)}d h(\beta P)
+A_D\sqrt{h(\beta P)}+B_D+R_S.
\]
\end{lemma}

\sourcecredit{Elkies's Proposition and equations~(10)--(24),
including the integral-point paragraph
\cite[pp.~102--105]{ArithElkies1991}, give the effective comparison.
Surroca's Theorem~1 and \S4 make the affine-boundary reduction
explicit \cite{ArithSurroca2004}. The normalization below includes
the square-root coefficient and the reduced divisor's full degree.}

\begin{proof}
\label{lem:arith-elkies:proof}
We use the square-root error in Elkies's Proposition
\citep[p.~102, (10)--(11)]{ArithElkies1991}, where the
constant is effective. His weaker linear error on p.~105,
(24), also suffices for finiteness if its slope is chosen
small enough. We retain the former to obtain the displayed
quadratic bound. For the affine version compare
\citet[\S4, pp.~5--9]{ArithSurroca2004}.

Spread the curve, the finite map, the reduced fiber divisors and the
given affine presentation over \(\mathcal O_K\) with finitely many
primes inverted. A finite list \(S_0\) is computable by clearing
denominators in equations and in certificates for smoothness,
finiteness and equality of the indicated open subschemes. Outside
it, a prime counted by the radical meets the reduction of \(B\).
Each such prime has local intersection multiplicity at least one.
The sum of these multiplicities times \(\log N\mathfrak p\) is
bounded by the height of the reduced divisor, with an effective
constant for the bounded-below local terms at the remaining places.
This is equations (17)--(20) of the source, applied to all three
fibers. For integral points the reduction misses \(D\), so outside
\(S\) the contributing divisor is \(E=B-D\); each prime in
\(S\) contributes at most \(\log N\mathfrak p\), regardless of
its intersection multiplicity. This gives the separate term \(R_S\).

Let \(L=\beta^*(\infty)\), of degree \(d\), and let \(e=\deg E\).
The divisor \(dE-eL\) has degree zero. Height additivity and
functoriality, followed by the effective degree-zero estimate used
in Elkies's equations (21)--(23), give
\[
h_E(P)\le\frac ed h(\beta P)
+A_E\sqrt{h(\beta P)}+B_E.
\]
The constants depend on the fixed divisors and presentation. Using
\(E=B\) gives the first comparison; using \(E=B-D\) gives the
second. To obtain entirely numerical coordinate bounds without
extracting these constants, Theorem~\ref{thm:arith-siegel}
below uses the explicit plane theorem.

Elkies uses an unnormalized height \(\log H\), which on p.~100 he
explicitly changes from the three-coordinate ABC height to the naive
height of the ratio. The latter is exactly \(r h\) here. His
\(\log N\) is \(r\operatorname{rad}_K\). Dividing an error
\(a\sqrt{\log H}+b\) by \(r\) gives
\((a/\sqrt r)\sqrt h+b/r\). These are the renamed constants in
the statement. All \(O(1)\) changes made in the source height
comparison are included in \(B_0\) or \(B_D\).
\end{proof}

\section{Height absorption and finite rational-point searches}

\begin{lemma}[integer stopping bounds]
\label{lem:arith-enumeration}
For an integer \(T\ge0\), every \(x\in K\) with \(h(x)\le T\)
is a root in \(K\) of a primitive integer polynomial of degree
\(1\le e\le r\), positive leading coefficient, and all coefficient
absolute values at most \(M_{r,T}=2^r3^{rT}\). The resulting
candidate list, and every finite fiber above it for a presented
finite morphism of curves, are effectively enumerable.
\end{lemma}

\sourcecredit{The height identity is stated by
Lal\'in \cite[p.~3, after Proposition~4]{ArithLalin2006} and proved
by Goel--Lunia--Ray \cite[v2, pp.~3--4 and Proposition~2.17, p.~10]{ArithGoelLuniaRay2025}.
The coefficient box and the finite-fiber endpoint below give the
explicit stopping procedure.}

\begin{proof}
\label{lem:arith-enumeration:proof}
For the primitive minimal polynomial
\(a_e\prod_{j=1}^e(X-x_j)=\sum_{j=0}^e a_jX^j\), the product
formula and the nonarchimedean Gauss norm give
\[
a_e\prod_j\max\{1,|x_j|\}=\exp(eh(x)).
\]
This is the height--Mahler identity stated by Lal\'in after
Proposition~4 \cite[p.~3]{ArithLalin2006} and proved by
Goel--Lunia--Ray \cite[v2, pp.~3--4 and Proposition~2.17, p.~10]{ArithGoelLuniaRay2025}.
Its place normalization agrees exactly with ours. At a finite place
their absolute value is
\((N\mathfrak p)^{-\operatorname{ord}_{\mathfrak p}(x)/r}\);
the real and complex exponents are respectively \(1/r\) and \(2/r\).
Counting the two conjugate complex embeddings separately therefore
gives the same logarithm, so \(h(x)=\log H_{\rm source}(x)\).

For the denominator contribution, extend the \(p\)-adic absolute
value to a splitting field and use the multiplicative Gauss norm.
Primitivity gives, for every rational prime \(p\),
\[
1=\Bigl\|a_e\prod_j(X-x_j)\Bigr\|_p
 =|a_e|_p\prod_j\max\{1,|x_j|_p\}.
\]
The roots enumerate all conjugates; the corresponding local degrees
give exactly the finite-place contribution to \(e h(x)\).
Summing over \(p\) gives \(\log a_e\). Adding
\(\sum_j\log\max\{1,|x_j|\}\) proves the displayed identity.
For \(x=0\), the polynomial \(X\) gives the same identity directly.
The middle archimedean sum in the cited proof must contain
\(\log^+|x_j|\): for \(x=1/2\) and \(2X-1\), replacing
\(\log^+\) by \(\log\) would give zero instead of \(\log2\).
Each elementary-symmetric expression for \(a_j\) is bounded by
\(\binom ej\exp(eT)\). The inequalities \(\binom ej\le2^r\),
\(e\le r\), \(\exp(1)<3\), and \(T\ge0\) give
\(\binom ej\exp(eT)\le2^r3^{rT}\).

There are finitely many integer coefficient tuples in these boxes.
Factor every such polynomial over \(K\), collect its linear factors,
and remove repeated roots. Extra candidates are harmless; no exact
comparison with a transcendental height cutoff is needed. Given a
computable real upper bound, interval arithmetic finds a strictly
larger integer \(T\) in finitely many steps. A fiber of a finite
morphism is a finite \(K\)-scheme. Zero-dimensional elimination and
factorization give all of its \(K\)-points, including branch fibers
and singular images when present. Checking the original equations
removes all extraneous candidates.
\end{proof}

\paragraph{The curve and point objects in the uniform count.}
\label{par:arith-count-objects}
For the application of \texttt{Uniform\allowbreak{}Mordell\allowbreak{}Count\allowbreak{}Sharp.\allowbreak{}lean}, take
its \path{SmoothCurve} object to be the structure morphism
\(C\to\operatorname{Spec}K\). The required smoothness, properness
and geometric integrality hold for the curve fixed above. We identify
its differential-space definition of genus explicitly. At each
\(P\in C\), localization gives the map
\[
 \Omega^1_{\mathcal O_{C,P}/K}\longrightarrow
 \Omega^1_{K(C)/K},\qquad a\,db\longmapsto a\,db.
\]
The differential sheaf of a smooth curve is locally free of rank one,
as in Stacks Tag~02G2 \cite{ArithStacks}; thus this map is
injective. Its image is precisely the \(K\)-span
of the forms \(a\,db\) with \(a,b\in\mathcal O_{C,P}\), which is
the file's \path{formsOn} applied to its embedded local ring.
Intersecting these images over all \(P\) gives
\(H^0(C,\Omega^1_{C/K})\): a rational differential in every image
extends near every point, and the local extensions agree on overlaps
because they inject into the same rational differential space.
The reverse inclusion is restriction to the generic point.
Properness and geometric integrality give
\(H^0(C,\mathcal O_C)=K\) by Stacks Tag~04L2(4). Stacks
Tag~0C1A identifies the dimension of this differential space with
\(g(C)\) \cite[Lemma~53.8.4]{ArithStacks}. Thus the file's
\path{SmoothCurve.genus} is the genus used here. Its
\path{SmoothCurve.Point} consists of maps
\(\operatorname{Spec}K\to C\) whose composite with the structure
map is the identity; forgetting and restoring this commuting-triangle
condition are inverse maps to \(C(K)\). The numerical count therefore
has exactly the asserted curve, genus and point set.

\begin{theorem}[effective rational points through a Belyi map]
\label{thm:arith-mordell}
Let \(g(C)\ge2\), and use the preceding comparison constants. Put
\[
q=\frac{d+2}{d+1},\quad
G=1-q\frac md=\frac{(d+2)(2g-2)-d}{d(d+1)},\quad
V=q(B_0+\Delta_K)+C_{r,d}.
\]
Then \(G\ge(d+4)/(d(d+1))>0\), and every \(P\in C(K)\) obeys
\begin{equation}
h(\beta P)\le
\left(\frac{qA+\sqrt{q^2A^2+4GV}}{2G}\right)^2
\le\frac{q^2A^2}{G^2}+\frac{2V}{G}.
\label{eq:arith-mordell-bound}
\end{equation}
There is a terminating algorithm listing exactly \(C(K)\).
Moreover \(\#C(K)\le\operatorname{ack}(11,g+r+5)\).
\end{theorem}

\sourcecredit{The fixed-degree inequality of L.~Alp\"oge and an
anonymous collaborator \cite[AbcInequalityFields.lean]{ArithAlpoge2026,ArithAlpogeProofs}
completes Elkies's height estimate \cite[pp.~99--105]{ArithElkies1991}.
Lemma~\ref{lem:arith-enumeration} gives the stopping argument.
Only the final bound on the number of points uses
\texttt{Uniform\allowbreak{}Mordell\allowbreak{}Count\allowbreak{}Sharp.\allowbreak{}lean}, \path{Count}.
Poonen's historical discussion of exhaustive point computation is
\cite[\S7, author pp.~9--11]{ArithPoonen1996}.}

\begin{proof}
\label{thm:arith-mordell:proof}
Proposition~\ref{prop:arith-genus} gives \(m=d-(2g-2)\).
Substitution proves the formula for \(G\), and \(2g-2\ge2\)
gives its lower bound. At a point outside the three fibers, take
\(n=d\) in~\eqref{eq:arith-abc} and insert the radical
comparison. With \(t=\sqrt{h(\beta P)}\), the resulting inequality is
\(Gt^2-qAt-V\le0\). Its leading coefficient is positive and
\(V>0\), so its nonnegative solutions lie below its positive root.
This is the first bound. At that root,
\(Gt^2=qAt+V\), and
\(2qAt\le Gt^2+q^2A^2/G\) gives the second. Points above
\(0,1,\infty\) have projective height zero and satisfy the same
bound. The finite enumeration lemma and solving the finite
fibers provide termination; include the finite fiber over \(\infty\)
separately from the enumerated values in \(K\). Finally apply L.~Alp\"oge and an anonymous collaborator \cite{ArithAlpoge2026,ArithAlpogeProofs}, \texttt{Uniform\allowbreak{}Mordell\allowbreak{}Count\allowbreak{}Sharp.\allowbreak{}lean},
\path{Count}, to the actual
source curve \(C\). The points counted are \(C(K)\). The file's separate \texttt{Model}
conjunct is not used in this count.
\end{proof}

\section{Two-unit fibers and their integral model}

\begin{theorem}[S-unit fibers in every genus]
\label{thm:arith-s-unit}
Let \(\beta:C\to\mathbb P^1_K\) be a Belyi map and \(S\) a finite
set of finite primes. The set
\[
T_S(\beta)=\{P\in C(K):\beta(P),1-\beta(P)
\in\mathcal O_{K,S}^{\times}\}
\]
is effectively computable. For every \(n\ge0\), its points satisfy
\[
h(\beta P)\le q_n(R_S+\Delta_K)+C_{r,n}.
\]
\end{theorem}

\sourcecredit{The fixed-degree inequality of L.~Alp\"oge and an
anonymous collaborator \cite[AbcInequalityFields.lean]{ArithAlpoge2026,ArithAlpogeProofs}
gives the displayed bound. Bugeaud--Gy\H{o}ry's earlier explicit
unit-equation theorem is \cite[p.~68 and \S5, pp.~76--79]{ArithBugeaudGyory1996}.
To compare domains, take their equation coefficients equal to one,
their coefficient ceiling equal to \(e\), and their prime set equal
to \(S\cup S_\infty\). The present \(h\) is the logarithm of
their multiplicative height.}

\begin{proof}
\label{thm:arith-s-unit:proof}
Both units have order zero at every prime outside \(S\), so the
radical is at most \(R_S\). Apply~\eqref{eq:arith-abc}.
The target values are never \(0,1,\infty\). Choose an integer
height bound, enumerate targets by
Lemma~\ref{lem:arith-enumeration}, and solve the finite fibers.
For each candidate, factor the two principal fractional ideals of
\(\beta(P)\) and \(1-\beta(P)\). Retain it exactly when every
prime in their supports lies in \(S\). Ideal factorization and exact
arithmetic in a number field terminate. The height bound proves
exhaustiveness. This argument has no genus restriction.
\end{proof}

\begin{proposition}[an integral-closure model with exactly these points]
\label{prop:arith-integral-model}
Let \(R=\mathcal O_K[t,t^{-1},(1-t)^{-1}]\), embedded in \(K(C)\)
by \(t\mapsto\beta\), and let \(A\) be its integral closure in
\(K(C)\). It is a finite \(R\)-algebra. Its generic fiber is the
coordinate ring of
\(U=C\setminus\beta^{-1}\{0,1,\infty\}\), and for every finite
\(S\) there is a natural bijection
\[
\operatorname{Hom}_{\mathcal O_K\text{-alg}}(A,\mathcal O_{K,S})
\longleftrightarrow T_S(\beta).
\]
The rings and both maps are effectively computable from the presented
curve and morphism.
\end{proposition}

\sourcecredit{The finite-normalization inputs are
Stacks Tags~0334, 0335 and 0AVK \cite{ArithStacks}.
The algorithm is de Jong's method in Matsumoto's arithmetic-ring form
\cite[\S3, Remark~4 and Proposition~5, \S4, Proposition~7(1)]{ArithMatsumoto2000}.
The specified ring and the two inverse evaluation maps are proved below.}

\begin{proof}
\label{prop:arith-integral-model:proof}
The fraction field extension \(K(C)/K(t)\) has degree \(d\).
The ring \(\mathcal O_K\) is a characteristic-zero Dedekind ring,
hence Nagata; a finite-type algebra over it is Nagata. These exact
facts are Stacks Tags 0335 and 0334. Thus the integral closure of
\(R\) in this finite extension is a finite \(R\)-module; this is
also the specialization of relative normalization, Tag 0AVK, to
\(\operatorname{Spec}K(C)\to\operatorname{Spec}R\).
Normalization commutes with localization. Its generic fiber is
therefore the normalization of
\(K[t,t^{-1},(1-t)^{-1}]\) in \(K(C)\). The restriction of
\(\beta\) to \(U\) is finite, \(U\) is normal, and its function
field is \(K(C)\). The uniqueness of integral closure identifies
that normalization with \(U\), rather than merely producing a
birational comparison.

An algebra map \(A\to\mathcal O_{K,S}\) takes \(t\) and \(1-t\)
to units because their inverses lie in \(R\). Extending scalars to
\(K\) gives a point of \(U(K)\), and hence of \(T_S(\beta)\).
Conversely, a point \(P\in T_S(\beta)\) evaluates \(R\) in
\(\mathcal O_{K,S}\). Each \(a\in A\) satisfies a monic polynomial
over \(R\). Evaluation at \(P\), which is defined because
\(a\in\Gamma(U,\mathcal O_U)\), makes \(a(P)\in K\) integral
over \(\mathcal O_{K,S}\). That ring is integrally closed in \(K\),
so \(a(P)\in\mathcal O_{K,S}\). This is the inverse map.
Both constructions are evaluation, and thus are visibly inverse
and compatible with enlarging \(S\).

For effectivity, represent the finite function-field extension by
a primitive element and its polynomial. Multiplying the primitive
element by a common denominator of the polynomial coefficients gives
an element \(\theta\) integral over \(R\), still generating
\(K(C)\) over \(K(t)\). Thus \(B=R[\theta]\) is a finite integral
order with fraction field \(K(C)\). It has a finite presentation
over \(\mathbb Z\), is a domain of characteristic zero, and its
normalization is \(A\). At each stage the defining ideal in
\(\mathbb Z[X_1,\ldots,X_n]\) is prime and meets \(\mathbb Z\)
in zero. Thus Matsumoto's Proposition~5 applies.

For the current order \(B_i\) take the Jacobian minors of size
equal to the height of the defining ideal. They cut out a locus
containing the singular locus and generate a nonzero ideal. Take its
radical \(I_i\) by Remark~4 if proper. Replace \(B_i\) by
\[
B_{i+1}=(I_i:I_i)_{K(C)}
       =\{x\in K(C):xI_i\subset I_i\}.
\]
The arithmetic radical and idealizer computations in that section
give finite presentations and decide equality. Multiplication on
the faithful finite module \(I_i\) shows that \(B_{i+1}\) is
integral over \(B_i\), so it lies in \(A\). If \(B_i\ne A\),
choose an associated prime \(P\) of \(A/B_i\) and an element
\(x+B_i\) with annihilator \(P\). At such a prime \(B_i\) is
not normal, so \(I_i\subset P\). For \(y\in I_i\), one has
\(xy\in B_i\); a monic equation for \(x\) then gives
\((xy)^n\in I_i\) for some \(n\ge1\). Radicality yields
\(xy\in I_i\), and hence \(x\in B_{i+1}\setminus B_i\).
This is the idealizer criterion of Matsumoto, Proposition~7(1).
For a normal order, the same integrality observation gives equality.
The increasing chain is a chain of \(R\)-submodules of the finite
noetherian \(R\)-module \(A\), and therefore stops. Its first fixed
point is exactly \(A\), supplying a finite presentation and module
generators.
The point computation itself already terminates by
Theorem~\ref{thm:arith-s-unit}, so this model introduces no
new search for points without a stopping bound.
\end{proof}

\section{Affine boundary, plane coordinates and integral points}

\begin{proposition}[an explicit finite birational plane map]
\label{prop:arith-plane-map}
Let \(U/K\) be a smooth geometrically connected affine curve,
presented with coordinate generators \(z_1,\ldots,z_N\).
Let \(C\) be its smooth projective completion and
\(D=(C\setminus U)_{\rm red}\). One can compute integral linear
combinations \(x,y\) of these generators such that
\[
K(C)=K(x,y),\qquad \operatorname{supp}(x)_\infty=D.
\]
The map \(\nu:U\to V(G)\), \(P\mapsto(x(P),y(P))\), is finite
and birational for an effectively computable geometrically
irreducible \(G\in K[X,Y]\). Its geometric places at infinity are
exactly \(D\).
\end{proposition}

\sourcecredit{Grant uses Noether normalization and a primitive
element to obtain a birational plane map preserving \(S\)-integral
points \cite[Proposition~2, pp.~82--83]{ArithGrant1994}. Here we
choose the first coordinate by its poles and identify every
geometric branch at infinity via the finite normalization.}

\begin{proof}
\label{prop:arith-plane-map:proof}
The complement \(D\) is nonempty: otherwise \(U\) would be
proper, its regular functions would be constant, and its affine
coordinate ring could not have transcendence degree one.
Every generator has poles only in \(D\). At every geometric point
\(Q\) of \(D\), at least one generator has a pole. Work over
\(\overline K\). If all \(z_i\) belonged to
\(\mathcal O_{C_{\overline K},Q}\), their defining equations would
give a morphism
\(\operatorname{Spec}\mathcal O_{C_{\overline K},Q}\to U_{\overline K}\).
Its composite with \(U_{\overline K}\hookrightarrow C_{\overline K}\)
and the canonical local morphism to \(C_{\overline K}\) agree on
the generic point. The equalizer is closed by separatedness and
contains that dense point, so these morphisms agree everywhere.
Their closed-point images would give \(Q\in U_{\overline K}\), a
contradiction.

At each of the finitely many geometric points in \(D\), let the
largest pole order among the \(z_i\) be \(m>0\). A linear
combination loses that leading pole only if its integer coefficient
vector satisfies one nonzero linear equation over
\(\overline K\), obtained from the leading Laurent coefficients.
The union of these finitely many proper hyperplanes cannot contain
\(\mathbb Z^N\): a nonzero polynomial over an infinite
characteristic-zero field cannot vanish on the whole integer grid,
as follows by induction on the number of variables. Choose an
integer vector outside the union. Its combination \(x\) has poles
at exactly \(D\), so is nonconstant. Pole divisors can be computed
on the normalization of a projective closure, so integer vectors
can be tested in order until such an \(x\) is found.

The nonconstant map \(x:C\to\mathbb P^1\) is finite. Its inverse
image of \(\mathbb A^1\) is exactly \(U\), proving that
\(\Gamma(U,\mathcal O_U)\) is finite over \(K[x]\). The field
extension \(K(C)/K(x)\) is finite and separable. Its embeddings
into a normal closure are separated by the generators \(z_i\):
two distinct embeddings cannot agree on all of them. For each pair
of embeddings, equality on \(\sum b_i z_i\) is therefore another
proper linear condition on the integer coefficients \(b_i\).
Avoiding their finite union gives a primitive element \(y\),
with \(K(C)=K(x,y)\). Again an enumeration of integer vectors
terminates; minimal-polynomial degree, or linear algebra in the
finite extension, certifies that the required degree is reached.

The kernel of \(K[X,Y]\to K(C)\), \((X,Y)\mapsto(x,y)\), is a
height-one prime and hence is generated by an irreducible polynomial
\(G\). Elimination computes it. Since \(K(C)\) is the function
field of a geometrically integral curve and equals \(K(x,y)\),
the same kernel after scalar extension is prime; thus \(G\) is
geometrically irreducible. The normal ring
\(\Gamma(U,\mathcal O_U)\) is finite over \(K[x]\), and the same
finite module generators also generate it over the intermediate
ring \(K[x,y]\). Thus \(\nu\) is finite. Equality of fraction
fields makes it birational, and normality identifies \(U\) with
the normalization of \(V(G)\).

A geometric place where \(x\) or \(y\) has a pole lies in \(D\),
and every point of \(D\) is already a pole of \(x\). The two sets
are therefore equal. This proves the place count without assuming
that the projective plane closure is smooth. All chosen coefficients
are integers; original coordinates integral outside \(S\) give
\(x,y\in\mathcal O_{K,S}\). Function-field linear algebra gives
the inverse rational expressions for the \(z_i\), while solving
the finite algebra gives the entire fibers, including exceptional
ones where those rational expressions have denominators zero.
\end{proof}

\subsection{The exact geometric meaning of the input predicates}
\label{sec:arith-places}
Let \(\overline C=C\times_K\overline{\mathbb Q}\), using a fixed
embedding of \(K\), and let
\(\Omega=\overline{\mathbb Q}(\overline C)\). Each geometric
point \(P\) has a normalized discrete order \(\operatorname{ord}_P\).
In the ordered multiplicative integer group with zero used in
\texttt{Effective\allowbreak{}Mordell.\allowbreak{}lean} and \texttt{Effective\allowbreak{}Mordell\allowbreak{}Sharp.\allowbreak{}lean}, put
\[
v_P(0)=0,\qquad
v_P(f)=\operatorname{WithZero.exp}(-\operatorname{ord}_P(f))
\quad(f\ne0).
\]
Here \(\operatorname{WithZero.exp}\) writes an additive integer as
an element of that multiplicative group. Additivity of orders for a
product and the order inequality for a sum give exactly the valuation
axioms. Every nonzero constant has value one. If \(t\) is a
uniformizer, then \(v_P(t^{-n})=\operatorname{WithZero.exp}(n)\)
for every integer \(n\), and zero supplies the zero value. Thus the
valuation is surjective and belongs to the input's \path{Place} subtype.

Conversely, let \(v\) belong to that subtype and let
\(R_v=\{f:v(f)\le1\}\). Its constants have value one. Properness
gives a unique center on \(\overline C\). The center is closed,
since a generic center would put all of \(\Omega\) in \(R_v\)
and force a trivial valuation. The smooth local ring at that center
is a discrete valuation ring dominated by \(R_v\). For a
uniformizer \(t\), write
\(v(t)=\operatorname{WithZero.exp}(-e)\), with \(e>0\).
Every \(f\in\Omega^*\) is \(ut^n\), with \(u\) a unit of
that local ring. Both \(u\) and \(u^{-1}\) lie in \(R_v\),
so \(v(u)=1\). Every nonzero value therefore has exponent divisible
by \(e\); surjectivity forces \(e=1\). This proves \(v=v_P\),
and uniqueness of the center proves injectivity as well.

A finite-support integer function \(E\) on these places corresponds
to the divisor \(\sum_P E(v_P)P\) of the same degree. For \(f\ne0\),
\[
\begin{aligned}
v_P(f)\le\operatorname{WithZero.exp}(E(v_P))
&\ \Longleftrightarrow\ -\operatorname{ord}_P(f)\le E(v_P)\\
&\ \Longleftrightarrow\ \operatorname{ord}_P(f)+E(v_P)\ge0.
\end{aligned}
\]
Zero belongs to both sets. The set whose linear span occurs in
\path{Genus} is consequently the Riemann--Roch space \(L(E)\),
already a vector subspace. For \(\deg E\ge2g-1\), the complementary
canonical divisor has negative degree, so Riemann--Roch gives
\(\dim L(E)+g=\deg E+1\). The integer \(N=2g-1\) is thus the
required witness in that predicate.

Finally, \(1<v_P(f)\) means exactly that \(f\) has a pole at
\(P\); the zero function contributes no pole. The preceding plane
construction proves that the pole union of \(x,y\) is precisely
\(D\). Hence the input's \path{Type'} set
\(\{v:1<v(x)\text{ or }1<v(y)\}\) has cardinality \(s\).
These bijections give the actual \path{Place}, \path{Genus}, and
\path{Type'} objects in the theorems of L.~Alp\"oge and an anonymous
collaborator \cite{ArithAlpoge2026,ArithAlpogeProofs}.

\begin{theorem}[a completely numerical effective Siegel bound]
\label{thm:arith-siegel}
In the preceding proposition put \(g=g(C)\), \(s=\deg D\), and
assume \(2g-2+s>0\). Compute \(\delta=\deg G\) and a real
\(H\ge0\) bounding every coefficient height of \(G\). Every point
with all original coordinates in \(\mathcal O_{K,S}\) maps to a
pair with
\[
\max\{h(x),h(y)\}\le
\delta^{2^{420}}
\left(H+R_S+\Delta_K+(1+\log r)^{2^{55}}\right).
\]
All such points are exactly computable.
\end{theorem}

\sourcecredit{L.~Alp\"oge and an anonymous collaborator \cite{ArithAlpoge2026,ArithAlpogeProofs},
\texttt{Effective\allowbreak{}Mordell\allowbreak{}Sharp.\allowbreak{}lean},
\texttt{Arithmetic.\allowbreak{}Integral\allowbreak{}Points.\allowbreak{}All\allowbreak{}Degrees.\allowbreak{}Siegel}.
The preceding valuation and divisor maps identify its predicates
on the actual plane presentation.}

\begin{proof}
\label{thm:arith-siegel:proof}
We apply L.~Alp\"oge and an anonymous collaborator \cite{ArithAlpoge2026,ArithAlpogeProofs}, \texttt{Effective\allowbreak{}Mordell\allowbreak{}Sharp.\allowbreak{}lean},
\texttt{Arithmetic.\allowbreak{}Integral\allowbreak{}Points.\allowbreak{}All\allowbreak{}Degrees.\allowbreak{}Siegel}.
The source's \texttt{Type'} asks for an irreducible equation, a
one-variable function field generated by its two coordinates,
its genus, and the number of normalized geometric places where
one of the coordinates has a pole. The finite birational map just
constructed supplies the same function field, and its normalization
is \(C\). The valuation of a local parameter at a geometric point
identifies these places with the closed points after extending to
\(\overline{\mathbb Q}\); conversely properness supplies the
center of every such place, and smoothness makes its local ring a
discrete valuation ring. Riemann--Roch for \(C\) gives the eventual
dimension equality in the source's \texttt{Genus} predicate. The
pole set has cardinal \(s\), by the preceding proposition.

The hypotheses \(2g+s>2\), total degree at most \(\delta\), and
coefficient bound \(H\) therefore hold with these actual objects.
Integral input coordinates imply integral \(x,y\). Substitution
into the stated bound gives the displayed expression;
\(\texttt{fieldTerm}\) is precisely
\(\Delta_K+(1+\log r)^{2^{55}}\).

Choose a larger integer height bound and enumerate all pairs of
candidate coordinates. Test \(G(x,y)=0\), solve each finite
normalization fiber, and check the original equations and the
\(S\)-integrality of every original coordinate. Every wanted point
survives, every retained point has the required properties, and every
stage is finite. Retaining every branch above a singular plane
point prevents loss of points in that part of the normalization.
\end{proof}

\paragraph{Two projective-genus coordinate bounds.}
For \(g\ge2\), the same function-field and valuation identifications
give the\newline
\texttt{Arithmetic.\allowbreak{}Integral\allowbreak{}Points.\allowbreak{}All\allowbreak{}Degrees.\allowbreak{}Mordell} bound
in \texttt{Effective\allowbreak{}Mordell\allowbreak{}Sharp.\allowbreak{}lean}, due to L.~Alp\"oge and an
anonymous collaborator \cite{ArithAlpoge2026,ArithAlpogeProofs}:
\[
h(x),h(y)\le\delta^{2^{420}}
\left(H+\Delta_K+(1+\log r)^{2^{55}}\right).
\]
Their \texttt{Mordell\allowbreak{}Plane\allowbreak{}Curves.\allowbreak{}lean},
\texttt{Explicit\allowbreak{}Bounds.\allowbreak{}Curve\allowbreak{}Heights.\allowbreak{}mordell\_\allowbreak{}height\_\allowbreak{}max\_\allowbreak{}le}
\citep[project 11]{ArithAlpogeProofs}, gives the further bound
\[
\begin{aligned}
\max\{h(x),h(y)\}\le{}&
(15\delta r)^{2\cdot10^9r}
\bigl(1+H+\log|\operatorname{disc}K|\bigr)\\
&+(15\delta r)^{4\cdot10^{16}r}.
\end{aligned}
\]
Both formulas use the genus of the smooth projective normalization
and permit a singular plane equation. The separate
\path{SmoothPlane} theorem requires its smooth homogeneous equation
predicate; these displayed bounds retain the hypotheses and
exponents of the two stated theorems.

\begin{theorem}[the Belyi--abc integral-point bound]
\label{thm:arith-log-belyi}
For \(U=C\setminus D\) in the preceding theorem, compute a Belyi
map containing \(D\) in its three fibers. Put
\[
\begin{aligned}
\gamma&=2g-2+s,& m_0&=\deg(B-D)=d-\gamma,\\
q&=\frac{d+2}{d+1},&
G_D&=\frac{(d+2)\gamma-d}{d(d+1)}.
\end{aligned}
\]
Use the actual effective integral comparison constants
\(A_D,B_D,S_0\), replace \(S\) by \(S'=S\cup S_0\), and set
\(V_D=q(B_D+R_{S'}+\Delta_K)+C_{r,d}\).
Then \(G_D\ge2/(d(d+1))>0\), and every \(S\)-integral point has
\[
h(\beta P)\le
\left(\frac{qA_D+\sqrt{q^2A_D^2+4G_DV_D}}{2G_D}\right)^2.
\]
This supplies a second terminating enumeration of the integral points.
\end{theorem}

\sourcecredit{The fixed-degree inequality of L.~Alp\"oge and an
anonymous collaborator \cite[AbcInequalityFields.lean]{ArithAlpoge2026,ArithAlpogeProofs}
completes the reductions of Elkies
\cite[p.~105]{ArithElkies1991} and Surroca
\cite[Theorem~1 and \S4]{ArithSurroca2004}.}

\begin{proof}
\label{thm:arith-log-belyi:proof}
Proposition~\ref{prop:arith-genus} gives
\(\deg B=d+2-2g\). Subtracting \(\deg D=s\) gives
\(m_0=d-\gamma\). Since \(\gamma\) is a positive integer,
\((d+2)\gamma-d\ge2\), proving the lower bound for \(G_D\).
An \(S\)-integral point is also \(S'\)-integral. Outside the three
fibers, the integral radical comparison followed by
\eqref{eq:arith-abc} with \(n=d\) gives
\[
G_Dt^2-qA_Dt-V_D\le0,\qquad t=\sqrt{h(\beta P)}.
\]
Its positive root yields the bound. The three fibers are finite and
their target heights zero. Add them separately, enumerate all
bounded target values, solve the finite fibers, and retain the points
of the original affine presentation with the original
\(S\)-integrality. Enlarging \(S\) was used to obtain an exhaustive
upper bound; the final test is still the initially specified one.
\end{proof}

\begin{example}[the exact logarithmic range]
\label{ex:arith-log-boundary}
The inequality \(2g-2+s>0\) means \(s\ge3\) for \(g=0\),
\(s\ge1\) for \(g=1\), and holds for every \(s\ge0\) when
\(g\ge2\). This follows by substituting the integer values of
\(g\). For \(\mathbb P^1\setminus\{0,\infty\}\), it is zero.
The coordinate ring is \(\mathbb Q[t,t^{-1}]\), and each
\(t=2^j\), \(j\in\mathbb Z\), gives an integral point of its
standard model over \(\mathbb Z[1/2]\); their heights
\(|j|\log2\) are unbounded. Thus the positive coefficient used in
the preceding proof has an actual infinite-family boundary control.
\end{example}

\sourcecredit{The boundary range is the one used in
Surroca's Theorem~1 \cite{ArithSurroca2004} and in the preceding
coordinate-height theorem. The displayed model and evaluations give
the explicit equality-case control.}

\section{Exact fibers and coefficient transport}

The following examples compute complete fibers or exhibit the
exact maps between conjugate coefficient presentations. Each tests a
specific degree, marking or height coefficient from the preceding methods.

\begin{example}[the spherical cubic and the prime two]
\label{ex:arith-cubic}
The units of \(\mathbb Z[1/2]\) are \(\pm2^j\), \(j\in\mathbb Z\).
The ordered unit solutions of \(u+v=1\) are exactly
\[
(-1,2),\quad(2,-1),\quad(1/2,1/2).
\]
Indeed, write \(u=\epsilon2^a,v=\delta2^b\). If \(a<b\), the
sum \(2^a(\epsilon+\delta2^{b-a})\) has 2-adic order \(a\), so
\(a=0\). Then \(\epsilon+\delta2^b=1\); \(b>0\) forces
\(\epsilon=-1,\delta=1,b=1\). The case \(b<a\) is symmetric.
If \(a=b\), then \((\epsilon+\delta)2^a=1\), forcing both signs
positive and \(a=-1\).

For \(f(z)=1-(1-z)^3\), a rational point over a target \(u\) has
\((1-z)^3=1-u\). The three possible right sides are
\(2,-1,1/2\). Only \(-1\) is a rational cube: the 2-adic orders
of the other two are \(1\) and \(-1\), whereas a rational cube
has every prime order divisible by three. Thus the only rational
point in the S-unit fiber set is \(z=2\), with \(f(2)=2\).
The zero fiber has three distinct geometric points, the fiber over
one has the single point \(1\), and the pole fiber has the single
point \(\infty\). Hence \(m=5=d+2\), in agreement with genus zero.
\end{example}

\sourcecredit{The map is a counterexample to the assertion on Grothendieck's
scan~3 \cite[scan~3]{GrothCote81}.
The complete two-unit computation and finite lift here give an exact small instance of
Theorem~\ref{thm:arith-s-unit}.}

\begin{example}[Fermat sources]
\label{ex:arith-fermat}
For \(a\ge2\), the Fermat equation
\(X^a+Y^a=Z^a\) is smooth in characteristic zero: its three partial
derivatives vanish simultaneously only at the forbidden zero vector.
It is geometrically connected (equivalently its smooth plane curve
is geometrically irreducible); one direct verification is that
\(Y^a-(1-X^a)\) is Eisenstein in the local ring at any simple root
of \(1-X^a\), so is irreducible over \(\overline K(X)\).
For \(\beta=(X/Z)^a\), a generic fiber has \(a\) choices of
\(X/Z\) and \(a\) choices of \(Y/Z\), giving degree \(a^2\).
Away from the three values, the affine equations
\(x^a=t,y^a=1-t\) have nonzero partial derivatives in \(x,y\),
so define an unramified cover. Each distinguished fiber has \(a\)
distinct points. Therefore \(m=3a\), and
\[
g=1+\frac{a^2-3a}{2}=\frac{(a-1)(a-2)}2.
\]
For \(a=4\), \(d=16,m=12\) and
\(G=1-(18/17)(12/16)=7/34\). For \(a=3\),
\(d=m=9\) and \(G=1-11/10=-1/10\). This computes exactly why
the height absorption in Theorem~\ref{thm:arith-mordell} does not
apply to that genus-one source. The unit-fiber proof uses only
the radical support and applies to it without that height absorption.
\end{example}

\sourcecredit{The geometric calculation uses the
reduced-fiber identity in Proposition~\ref{prop:arith-genus}.
The height coefficient is that of L.~Alp\"oge and an anonymous collaborator \cite{ArithAlpoge2026,ArithAlpogeProofs}, \texttt{Abc\allowbreak{}Inequality\allowbreak{}Fields.\allowbreak{}lean},
in Elkies's reduction \cite{ArithElkies1991}.}

\begin{example}[a quartic with conjugate markings]
\label{ex:arith-quartic}
Let
\[
 b(t)=4t^3-3t^4,\qquad w=\frac{-1+\sqrt{-2}}3,
 \qquad f_w(z)=b(wz).
\]
Then $f_w$ is normalized, its coefficient field is
$\mathbb Q(\sqrt{-2})$, and its passport is
$((3,1),(2,1,1),(4))$. The conjugate maps $f_w,f_{\bar w}$ define
one unmarked dessin and two distinct three-point marked dessins.
The deck group of $b$ is trivial.
\end{example}

\sourcecredit{This worked marking comparison uses Guillot's
source-isomorphism convention \cite[\S2.2 and \S4]{ArithGuillot2014}.}

\begin{proof}
\label{ex:arith-quartic:proof}
We have $3w^2+2w+1=0$, hence
\[
 w^3=\frac{w+2}{9},\qquad w^4=\frac{4w-1}{27},\qquad
 f_w(z)=\frac{4(w+2)}9z^3+\frac{1-4w}{9}z^4.
\]
The last two coefficients sum to one. Thus $f_w(0)=0$,
$f_w(1)=1$, and $f_w(\infty)=\infty$. All coefficients are in
$\mathbb Q(w)$, and the coefficient of $z^3$ recovers $w$ by
$w=9[z^3]f_w/4-2$. Therefore the coefficient field is exactly
$\mathbb Q(w)=\mathbb Q(\sqrt{-2})$.

The factorizations and derivative
\[
 b=t^3(4-3t),\qquad
 b-1=-(t-1)^2(3t^2+2t+1),\qquad
 b'=12t^2(1-t)
\]
show that the only finite critical values are $0,1$, and give the
stated black and white indices. Infinity is the unique pole, of
order four. Precomposition with a source automorphism preserves all
these indices. A deck automorphism of $b$ fixes the unique black
point of index three, the unique white point of index two, and the
unique pole, namely $0,1,\infty$. An automorphism of $\mathbb P^1$
fixing these three points is the identity: writing it as
$(at+b)/(ct+d)$ first forces $b=c=0$, then $a=d$. This proves deck
rigidity.

Conjugation interchanges $w,\bar w$ and hence the two coefficient
tuples. The explicit source isomorphism
\[
 \phi(z)=\frac{w}{\bar w}z,
 \qquad f_{\bar w}\circ\phi=f_w
\]
identifies their unmarked Belyi maps and therefore their dessins.
A three-point marked isomorphism would fix $0,1,\infty$ and thus
would be the identity. The coefficients of $z^3$ are different, so
the maps are not equal and no such marked isomorphism exists.
\end{proof}

The exhibited source scaling sends the marked point one to
\(w/\bar w\ne1\), locating the exact obstruction to preserving
the marking within the unmarked isomorphism.

\begin{example}[Jones's unmarked conjugate pair]
\label{ex:arith-jones}
Put
\[
\begin{aligned}
 T_5(t)&=16t^5-20t^3+5t,&P_5(t)&=\frac{T_5(t)+1}{2},\\
 c_\pm&=\frac{1\pm\sqrt5}{4},&F_\pm(z)&=P_5(z^2+c_\pm).
\end{aligned}
\]
These degree-ten Belyi polynomials have coefficient field
$\mathbb Q(\sqrt5)$ and the same passport
\[
 ((4,2,2,1,1),(2,2,2,2,1,1),(10)).
\]
Their dessins have four arm-length multisets
$\{1,1,4,4\}$ and $\{2,2,3,3\}$ at the unique vertex of valency
four. They are nonisomorphic as unmarked dessins and are exchanged
by $\sqrt5\mapsto-\sqrt5$.
\end{example}

\sourcecredit{This is Jones's \(n=5\), \(k=1,3\)
specialization of \S8, Example~1 and Figure~15
\cite[pp.~25--27]{ArithJones1997}. The coefficient field, passport
and two arm multisets are computed explicitly.}

\begin{proof}
\label{ex:arith-jones:proof}
The elementary cosine recurrence gives
$T_5(\cos\theta)=\cos(5\theta)$. Its four finite critical points
are $c_k=\cos(k\pi/5)$, $1\le k\le4$, all simple as critical
points, and $P_5(c_k)=(1+(-1)^k)/2$. The two odd indices give
black points of index two, while $-1$ is the remaining simple black
point. The two even indices give white points of index two, while
$1$ is the remaining simple white point. These statements can also
be read from the degree-four derivative of $T_5$; there are no
remaining finite critical points.

Here $c_+=c_1$ and $c_-=c_3$. For either choice $c=c_k$, the map
$z\mapsto z^2+c$ is branched only at $0,\infty$, and $c$ is a black
point of $P_5$ of index two. Therefore its point $z=0$ has composite
index four. The other double black point has two preimages, each
of index two; the simple black point has two simple preimages.
Neither even critical point nor the simple white endpoint equals
$c$. Their two preimages give four white indices two and two white
indices one. Infinity has index ten. This proves the Belyi property
and the passport directly. Expanding
$P_5(t)=8t^5-10t^3+(5/2)t+1/2$ shows that the coefficient of $z^8$
in $F_\pm$ is $40c_\pm$. All other coefficients lie in
$\mathbb Q(c_\pm)$, and this coefficient recovers $c_\pm$, so the
coefficient field is exactly $\mathbb Q(\sqrt5)$.

For $u\in(0,1)$, the equation $P_5(t)=u$ has five distinct real
solutions in $(-1,1)$, one on each monotonic cosine interval between
the successive $c_k$, including the endpoints $c_0=1,c_5=-1$.
They exhaust the five roots of the polynomial equation. By closure,
$P_5^{-1}([0,1])=[-1,1]$, partitioned into a path with five edges.
Under $z^2+c$, the inverse image of this interval consists exactly
of the real and imaginary segments through zero: $z^2$ must be real,
and its admissible interval is $[-1-c,1-c]$. The two real arms
lift the $k$ edges from $c_k$ to $1$, and the two imaginary arms
lift the $5-k$ edges from $c_k$ to $-1$. Thus their lengths are
$k,k,5-k,5-k$. For $k=1$ and $k=3$ this gives the two asserted
multisets. Every vertex besides the center has valency at most two.
Any graph isomorphism must fix the unique valency-four vertex and
permute its arms, preserving their lengths. The unequal multisets
exclude such an isomorphism, even before the cyclic orders are
required to be preserved. Finally, conjugation sends $c_+$ to
$c_-$ and acts coefficientwise in the displayed polynomial, so it
exchanges the two dessins.
\end{proof}

\subsection{Galois conjugation and powers of the rotations}
\label{arith:sub-rotations}
A dessin supplies two permutations, one at the black vertices
and one at the white vertices. Given their cycle lengths,
can we see how a conjugation of coefficients will change
the pair? The distinction between a power at each vertex
and a single operation on the whole dessin matters even for
a polynomial over a quadratic field.

\paragraph{What a conjugation preserves.}\label{arith:par-inertia}
Take an algebraic Belyi pair \((X,f)\), keeping the target
coordinate fixed. Apply \(\sigma\in
\operatorname{Gal}(\overline{\mathbb Q}/\mathbb Q)\) to the
equations of the curve and the function together.
An isomorphism of pairs goes to an isomorphism of the conjugate
pairs. The normal closure goes to the normal closure, since
conjugation preserves composita and embeddings over the target.
It transports the deck group \(G\) and the subgroup \(H\) fixing
the intermediate field of \(X\). This gives an identification
of the two transitive permutation groups on the sheets.
The centralizer of the action on \(G/H\) consists of the
equivariant permutations. The image of \(H\) can be any
\(gH\) with \(g^{-1}Hg=H\) and determines the permutation.
Using inverse right multiplication gives the automorphism group
\(N_G(H)/H\). Thus this group too is preserved
\citep[Theorem~4.11 and Lemma~4.12]{ArithGuillot2014}.
We use left cosets, equivalent by inversion to Guillot's
right cosets with their right action.

For a positive inertia generator of order \(e\) on the normal
closure choose a local coordinate in which the map is
\(u\mapsto u^e\). Its multiplier \(\zeta_e\) becomes
\(\zeta_e^k\) if \(\sigma\) has cyclotomic residue \(k\)
modulo \(e\). To recover the positive generator in the
transported coordinates take the power \(k^{-1}\bmod e\).
Writing the action with \(\sigma^{-1}\) interchanges the two
exponents. Thus each branch cycle is determined up to conjugacy
by its own power rule. The three conjugating elements can differ
\citep[Proposition~4.10]{ArithGuillot2014}.
The passport survives, and so does the genus, since for degree
\(d\) we have
\(2-2g=c(\sigma_0)+c(\sigma_1)+c(\sigma_\infty)-d\),
where \(c\) counts cycles.

\paragraph{Where Wilson's operations apply.}
\label{arith:par-wilson}
For rotations of orders \(p,q\) let \(m=\operatorname{lcm}(p,q)\).
Wilson's \(H_j\) replaces both rotations by their \(j\)-th
powers for \(j\) a unit modulo \(m\). It preserves the cyclic
subgroups and can change the face lengths. In the regular
case, an equivariant identification of the underlying bipartite
graphs transports the stabilizers at both ends of a chosen edge.
The positive rotations there then determine all rotations by
transitivity on edges. The local calculation gives
\(j=k^{-1}\bmod m\) in the situation of
\citep[Theorem~1]{IVJSW}.

Jones, Streit and Wolfart
\citep[Theorems~2--3]{IVJSW} give the corresponding orbit
statements. In Theorem~2 the regular dessins have common type
\((p,q,r)\), they constitute one Wilson orbit, and the family
of Belyi pairs is Galois invariant. Under these hypotheses
they form a single Galois orbit with minimal field of definition
\[
 \mathbb Q(\zeta_m)^{\,\{j:H_j D\simeq D\}} .
\]
Indeed the theorem identifies conjugation within the family
by the inverse multiplier. All units occur, and inversion leaves
the stabilizer subgroup unchanged. In Theorem~3 the two
rotations may be powered separately, by indices \(i,j\).
The regular family again has common type and is Galois stable,
forms an orbit under the indicated two-parameter operations,
and its index set is closed under scalar units. The Galois
orbit through \((i,j)\) consists of the classes with indices
\((ki,kj)\). For its field one takes the subgroup fixing the
class of that particular pair. The separate branch conjugacies
alone would not identify such an orbit.

\paragraph{A common regular cover.}\label{arith:par-common-cover}
There is also a way to make invariance automatic.
Let \(F_2\) now denote a free group on two generators, and
let \(G\) be finite and generated by two elements.
Regular dessins with this group correspond to kernels
\(N_i\) of epimorphisms \(F_2\to G\), since two maps with the
same kernel differ by an automorphism of \(G\).
There are finitely many generating pairs. As in Jones
\citep[\S5]{Jones2013}, put
\[
 K(G)=\bigcap_{i=1}^{s}N_i,\qquad
 \overline G=F_2/K(G)\ \hookrightarrow\ G^s .
\]
The product map has kernel \(K(G)\) and surjects on each
factor. Every automorphism of \(F_2\) permutes these kernels.
The corresponding regular dessin \(U(G)\) dominates every
member and is the smallest such connected regular cover, since
a kernel lying in every \(N_i\) lies in their intersection.
Galois conjugation permutes the members and preserves this
property. Thus the field of moduli of \(U(G)\) is \(\mathbb Q\).

For descent mark a point over \(t=2\). The deck group of a
connected regular cover acts simply transitively on this
unramified fiber. There is a unique isomorphism from each
conjugate carrying the conjugate point to the chosen one.
Both ways of composing two such identifications agree by
uniqueness. Taking a finite Galois extension over which the
model and point are defined suffices, since any automorphism
fixing these data fixes the unique identifications as well.
The resulting Weil cocycle descends the pair. One can instead
mark a point over zero, as in \citep{IVMapsDec4}. Transitivity
still preserves the field of moduli. For uniqueness at a
ramified point one then uses a branch of the quotient by
the marked automorphism group. These branches form a torsor,
so adjusting each isomorphism to preserve one branch gives
the same cocycle argument
\citep[\S2.1, Proposition~3.2.3 and Theorem~3.2.4]{IVSVDescent}.

For \(G=C_n\) all maps factor through abelianization modulo
\(n\), and the two coordinate projections already separate
its elements. Thus \(K(G)=F_2'F_2^n\) and
\(\overline G=C_n^2\). The curve \(X^n+Y^n=1\) with
\(t=X^n\) gives the cover. Independent multiplication of
\(X,Y\) by roots of unity gives \(n^2\) automorphisms, the
degree of the map. The \(n\) points of index \(n\) over each
of the three values give
\(2g-2=-2n^2+3n(n-1)\).
For \(n=3\) this elliptic curve covers the four cyclic
dessins corresponding to the four lines of \(\mathbb F_3^2\)
\citep[Example~5.1]{Jones2013}.

For nonabelian simple \(G\) the displayed inclusion is onto.
Indeed a maximal proper normal subgroup \(M\) of a product
of such simple groups omits some factor \(G_j\) in the sense
that \(G_j\not\subseteq M\). Then
\([M,G_j]\subseteq M\cap G_j=1\). Since \(G_j\) has trivial
center, \(M\) lies in the product of the other factors and
equals it by maximality. Induct on \(s\). If the intersection
of the first \(s-1\) kernels lay in \(N_s\), then \(N_s\)
would induce such a maximal normal subgroup of \(G^{s-1}\),
repeating one kernel. Otherwise the intersection maps onto
the last simple factor by normality, giving the full product
\citep[Lemma~6.1 and Corollaries~6.2--6.3]{Jones2013}.

\subsection{Changing the surface with the group fixed}
\label{arith:sub-cubic-surfaces}

Where does the hypothesis of Galois conjugacy enter? The four
regular dessins with group \(C_3=\langle s\rangle\) give a way
to see it. Recall that any permutation commuting with the two
edge rotations is determined by the image of one edge, by
transitivity. Thus the automorphism group acts freely.
It acts transitively precisely when the stabilizer of an edge
in the monodromy group is normal, by the normalizer formula
on p.~\pageref{arith:par-inertia}. In this case monodromy acts by left translation
and automorphisms by inverse right translation
\citep[\S\S2--3]{Jones2013}.

The eight pairs other than \((1,1)\) generate \(C_3\). Simultaneous
inversion identifies them in pairs. Here are all four classes,
with cycle counts in the order \(0,1,\infty\), following
\citep[Examples~3.1 and~4.1]{Jones2013} and the explicit
representatives in \citep[regular dessins]{IVMapsDec4}.
\begin{center}
\begin{tabular}{@{}c c c l@{}}
\toprule
\phantomsection\label{arith:tab-cubic}Pair & Cycles & Genus & Map\\
\midrule
\((s,1)\)&\((1,3,1)\)&0& \(z^3\)\\
\((1,s)\)&\((3,1,1)\)&0& \(1-(1-z)^3\)\\
\((s,s^{-1})\)&\((1,1,3)\)&0& \(z^3/(3z^2-3z+1)\)\\
\((s,s)\)&\((1,1,1)\)&1& \(x\) on \(y^3=x(x-1)\)\\
\bottomrule
\end{tabular}
\end{center}
In the third row the numerator minus the denominator is
\((z-1)^3\). The two finite poles and the pole at infinity
are simple, so the two nontrivial cycles are inverse.
In the last row use the smooth projective model. The orders of
\(x(x-1)\) are \(1,1,-2\), all congruent to \(1\) modulo three.
Continuation of the cube root gives the same cycle at each
of the three points. The cycle formula gives \(2-2g\) by
subtracting three from the sum in the second column.

Now precompose by \(X\mapsto X,\ Y\mapsto XY\). This substitution
is invertible, with inverse \(Y\mapsto X^{-1}Y\) fixing \(X\).
It takes the first pair to the last. More generally the
automorphisms of the free group act by precomposition, and
inner automorphisms merely change the base edge
\citep[\S\S5--6]{Jones1985}
\citep[\S7]{Jones2013}. Here the monodromy group and the
automorphism group survive, but the sphere has become a torus.
Conjugation of the coefficients preserves the genus.

\paragraph{Changing the target.}
The six fractional linear maps permuting the three marked values
act on the same source surface. If \(\sigma\alpha\varphi=1\),
Guillot's choice of darts gives the following triples
\citep[Examples~2.6--2.7]{ArithGuillot2014}.
\[
 1/f:\quad(\varphi,\alpha,\alpha^{-1}\sigma\alpha),
 \qquad
 1-f:\quad(\alpha,\sigma,\alpha\varphi\alpha^{-1}).
\]
Indeed inversion interchanges zero and infinity, and the second
map interchanges zero and one. One must transport the darts too.
Both target maps exchange the two half-planes. Identifying the
new positive triangles with the old ones across a side gives the
indicated first two rotations, and the product relation then
forces the conjugate in the last position. Thus \(1/f\) dualizes
an ordinary map presented as a clean dessin. The exchange of
colors preserves cleanliness only when all the old black
valencies are two. A normalization by three marked points on
the source sphere may require a new choice of those points.

\paragraph{Changing the faces.}\label{arith:par-petrie}
There is another six-element group here. Use full flags of an
ordinary map, and let \(r_0,r_1,r_2\) change respectively the
vertex, edge and face. The two end involutions commute. In
Wilson's notation the dual \(D\) and Petrie operation \(P\) act by
\[
 D:(r_0,r_1,r_2)\mapsto(r_2,r_1,r_0),\qquad
 P:(r_0,r_1,r_2)\mapsto(r_0r_2,r_1,r_2).
\]
For \(P\) each crossing to the next vertex switches face as
well. Successive turns therefore alternate sides, making the
old Petrie circuits the new face boundaries. On the abstract
Klein four-group of the two ends these substitutions induce
distinct transpositions of the three nonidentity elements.
They extend by fixing \(r_1\) on the free product with \(C_2\).
This gives \(P^2=D^2=(DP)^3=1\) and six operations, though
some may yield isomorphic maps. Each preserves the generated
permutation group and hence its centralizer. Jones uses \(D\)
and the opposite operation \(DPD\), which fixes the faces
\citep[\S3, pp.~47--48]{Jones1985}.
Wilson's regularity means transitivity on all flags. Rotary
symmetry alone need not survive \(P\)
\citep[pp.~559--562, Fig.~5]{ivWilson79}.

For the cube choose the flag at \((1,1,1)\) with edge parallel
to axis one in the face normal to axis three. Its flags are
indexed simply transitively by signed coordinate permutations.
In these coordinates the three flag changes are right
multiplication by a sign change on axis one and the swaps
\((12),(23)\), respectively. After \(P\) the new face step
\(r_0r_2r_1\) cycles the axes and changes one sign. Its cube
is \(-I\), so its order is six. Each new face uses twelve
of the 48 flags. The vertices and edges are unchanged, giving
\(8-12+4=0\). The sign of the underlying coordinate permutation
takes the values \(+,-,-\) on the old generators, hence
\(-,-,-\) on the new ones. It colors the flags in two colors
with every adjacency reversing color, so the surface is
orientable and is a torus
\citep[Fig.~6, pp.~563--564]{ivWilson79}
\citep[cube calculation]{IVMapsDec4}.

Finally, Wilson's operation on holes allows a step \(j\) even
when it is not prime to the valency \(q\). In the cyclic order
at a vertex, adding \(j\) gives \(\gcd(j,q)\) orbits. For
\(q=6\) and \(j=2\) these are \((0\,2\,4)(1\,3\,5)\).
The link would be two disjoint circles, and the two cones
on them would share a single vertex. Splitting the vertex gives two vertices of
valency three. In general one separates all the sheets this
way. The result may be disconnected, and \(H_j\) in Wilson's
regular-map construction takes one connected component
\citep[p.~564]{ivWilson79}. This is the reason for distinguishing
it from the unit powers on p.~\pageref{arith:par-wilson}.

\subsection{Two tests with plane trees}
\label{arith:sub-tree-tests}
\paragraph{A quadratic orbit missed by simultaneous powers.}
\label{arith:par-shabat}
In the example of B\'etr\'ema and Zvonkin
\citep[pp.~53--54, Figure~8]{IVBZ}, the black vertices have
degrees \(3,2,2\). Put the triple zero at \(0\) and the
midpoint of the double zeros at \(1\). Before scaling, the
polynomial and its derivative are
\[
 F_a=x^3(x^2-2x+a)^2,\quad
 F_a'=x^2(x^2-2x+a)\,q,\quad q=7x^2-10x+3a .
\]
The two further critical points must have the same value.
Write \(F_a\equiv Ax+B\bmod q\). Starting with
\((u_0,v_0)=(0,1)\), the remainder of \(x^j\) is
\(u_jx+v_j\), where
\[
 u_{j+1}=10u_j/7+v_j,\qquad v_{j+1}=-3au_j/7.
\]
Combining rows \(7,6,5,4,3\) with coefficients
\(1,-4,4+2a,-4a,a^2\) gives
\begin{equation}\label{arith:eq-bz}
\begin{aligned}
 7^6 A&=-16(21a-25)(49a^2-476a+400),\\
 7^6 B&=-192a(7a-10)(28a-25).
\end{aligned}
\end{equation}
As observed by GPT-6 Astra in Pro mode
\citep[degree-seven calculation]{IVMapsDec4}, the constant
term uses \(192\) in place of the \(196\) printed in the
numerator on p.~54 of \citep{IVBZ}. For example \(a=2\)
gives \(7^6B=-47616\) by the recurrence, while \(196\)
would give \(-48608\). This affects the normalization of the
critical value. The equation \(A=0\) and the two trees are
unchanged.

The factor \(21a-25\) would give a repeated root of \(q\).
The remaining roots are \(a=(34\pm6\sqrt{21})/7\).
For these \(a\), \(B\ne0\), and the quadratic giving the
double zeros has distinct nonzero roots since \(a\ne0,1\).
Thus the two roots of \(q\) have common nonzero value \(B\),
and \(F_a/B\) has passport
\[
 (3,2,2),\qquad (2,2,1,1,1),\qquad (7).
\]
An isomorphism fixes the unique pole at infinity, hence is
affine. It preserves the triple zero and the midpoint, so is
the identity. The two parameters give distinct conjugate pairs
with exact field of moduli and definition \(\mathbb Q(\sqrt{21})\).

From the trivalent black vertex the three arms end at white
leaves. The lengths are odd with sum seven, giving
\((1,1,5)\) or \((1,3,3)\). The repetition makes each tree
isomorphic to its mirror. The rotations have orders six and
two. Each unit modulo \(42\) acts by the identity or by
simultaneous inversion, which gives the mirror.
Thus all these powers fix each class, whereas Galois conjugation
exchanges them \citep[\S3.1]{IVSchnepsTiwari}.
Even an abelian orbit can have this behavior.

\paragraph{An operation that fails to commute with conjugation.}
\label{arith:par-cubic-trees}
Jones's Example~7.7 \citep{Jones2013} uses a cubic orbit.
Here the black multiplicities \(3,2,1\) determine the points
\(0,1,a\) in order, with the pole at infinity.
Following \citep[cubic orbit]{IVMapsDec4}, put
\[
 G_a=x^3(x-1)^2(x-a),\quad G_a'=x^2(x-1)h,\quad
 h=6x^2-(5a+4)x+3a.
\]
For \(h\) the recurrence above becomes
\((u,v)\mapsto((5a+4)u/6+v,-au/2)\).
Combining powers \(6,5,4,3\) with coefficients
\(1,-(a+2),2a+1,-a\) gives the coefficient of \(x\)
in the remainder as
\[
 -\frac{(25a^2-32a+16)C(a)}{6^5},\qquad
 C(a)=25a^3-12a^2-24a-16 .
\]
The first factor is the discriminant of \(h\).
For \(C(a)=0\), reducing the constant term by
\(25a^3=12a^2+24a+16\) gives
\(c_a=-(a^2+52a-32)/1500\).
The cubic has no root modulo seven, hence is irreducible
over \(\mathbb Q\). In particular none of \(a,a-1,c_a\)
or the discriminant of \(h\) vanishes. Thus \(G_a/c_a\)
has passport \((3,2,1),(2,2,1,1),(6)\).
As before, the pole and the first two black points force the
affine change to be the identity. The three pairs are distinct.
The discriminant of \(C\) is \(-5038848\), so the Galois
group on the three pairs is \(S_3\).

There is one black leaf and there are two white leaves. Thus
one arm has even length, and the other two have odd lengths.
The possibilities are \((1,1,4)\) and the two cyclic orders
of \((1,2,3)\). Inversion of both rotations therefore fixes one
tree and interchanges the other two. This transposition does
not commute with a Galois three-cycle.

\paragraph{Checking the permutations and the regular closures.}
\label{arith:par-check-trees}
In either example take \(c=(1\,2\,\ldots\,d)\) as the face
permutation. For each four-element subset of the letters take
its three partitions into two pairs and let \(y\) be the
corresponding double transposition. The only possible black
permutation is \(x=c^{-1}y\). Keep it if its cycles have the
required lengths. Simultaneous relabeling with \(c\) fixed
means conjugacy by \(\langle c\rangle\). A product giving
one face already ensures transitivity.
\begin{center}
\begin{tabular}{crrrr}
\toprule
Degree & Trials & Retained & Classes & Group order\\
\midrule
7&105&14&2&2520\\
6&45&18&3&720\\
\bottomrule
\end{tabular}
\end{center}
For the last column start with the identity, appending \(xg,yg\)
for each new \(g\) until neither adds a permutation. This lists
the group, since each inverse is a positive power. In degree
six one representative per class is obtained by taking
\(x=c^{-1}y\) with
\[
 y\in\{(1\,2)(4\,6),\ (1\,2)(3\,5),\ (1\,2)(3\,6)\}.
\]
For degree seven, use \(y=(1\,3)(5\,7)\) or
\(y=(1\,3)(4\,7)\). To check a powered pair, label successively
along its face cycle starting at each possible letter and keep
the lexicographically least pair of image lists.
All \(14\cdot12\) tests give the same class as before powering.

In degree six each generated group is \(S_6\).
Passing to regular closures could identify two pairs only by
an automorphism of this group carrying the generators to the
corresponding generators. A black permutation of type \((3,2,1)\)
has cube a transposition. Any such automorphism would therefore
preserve the class of transpositions. It must be inner.
Indeed, a family of five pairwise noncommuting transpositions
is a star at one letter. Two intersecting edges already force
every further edge to contain their common letter or close a
triangle, and a triangle admits no fourth edge meeting all three.
The automorphism permutes the six stars, hence the six letters,
and each transposition is their pairwise intersection.
The three regular closures thus remain distinct.
They have type \((6,2,6)\) and
\[
 2-2g=720(1/6+1/2+1/6-1)=-120.
\]
They have genus \(61\). Both conjugation of coefficients and
simultaneous inversion pass to the regular closures, the former
by transport of fields and the latter by precomposition with
the free-group automorphism inverting both generators.
Thus the failure of commutation persists on regular dessins.
For a family in which one can compute a cyclotomic action
explicitly, we now keep track of the subgroup of the cover.

\subsection{Which field defines the pair, and which sheet moves?}
\label{arith:sub-cyclotomic}
The arm lengths in Example~\ref{ex:arith-jones} distinguish
two conjugate trees after one forgets the marking.
Now keep the isomorphism class fixed. Can a Galois element
still move the sheet used to describe the dessin?
The answer can be seen in degree twenty, even over the smallest
field of definition of the pair.

We use the Kummer--Humbert covers of Leila Schneps and Devendra
Tiwari \citep[Theorems~1.3 and~1.4]{IVSchnepsTiwari}. Their
account on p.~18 credits the initial question to Schneps and
describes the role of ChatGPT in the research, computations and
writing. We follow the comparison with the operations on triples
in \citep{IVMapsDec3} and the calculation with a shifted plane
in \citep{IVMapsDec4}. The target coordinate \(t\) remains fixed.
For the example alone take \(\ell=5\) throughout.

\paragraph{Recovering the pair from its subgroup.}
\label{arith:par-regular-cover}
For a prime \(\ell\ge5\), let
\(\zeta=\exp(2\pi i/\ell)\), \(K=\mathbb Q(\zeta)\). Work
over \(K(t)\) with
\[
 L=K(z,w_1,\ldots,w_{\ell-1}),\qquad
 t=z^\ell,\qquad
 w_i^2=\frac{z-\zeta^i}{z-1},\qquad w_0=1 .
\]
Valuations at \(\zeta^i\), \(1\le i<\ell\), distinguish the
square classes, even after extending the constants to
\(\overline{\mathbb Q}\). Their independence gives a geometrically
connected cover of degree \(2^{\ell-1}\) over the \(z\)-line.
Indeed, in an extension by independent square roots, their
square-free monomials span the distinct sign eigenspaces.
Any further square root of an element of the base already in
that extension would belong to one eigenspace and give a
dependence. This proves the degree by induction.

Let \(e_i\) change the sign of \(w_i\) for \(i\ne0\), and let
\(e_0=\sum_{i=1}^{\ell-1}e_i\). These are the inertia generators
at \(z=\zeta^i\). In a geometric local parameter a unit has a
square root, so a simple zero or pole contributes one sign.
At \(1\) every radicand has a pole and the signs change together.
There is no other branching over \(z\). Write
\[
 T=\mathbb F_2^\ell/\langle(1,\ldots,1)\rangle,\qquad
 \rho(z)=\zeta z,\quad \rho(w_i)=w_{i-1}/w_{\ell-1}.
\]
All indices are modulo \(\ell\). The formula respects the squares
and gives \(\rho^j(w_i)=w_{i-j}/w_{-j}\).
Thus \(\rho\) has order \(\ell\), with conjugation
\(S(e_i)=e_{i-1}\) on \(T\). The group
\(G=T\rtimes\langle\rho\rangle\) has order \([L:K(t)]\),
hence is the full group, also geometrically.
The map to \(t\) has type \((\ell,2,\ell)\).
Its source has genus \(1+2^{\ell-3}(\ell-4)\), by
Riemann--Hurwitz on the \(z\)-line with \(\ell\) inertia groups
of order two \citep[\S\S4.1 and 5.1]{IVSchnepsTiwari}.

Let \(D_H\) denote the pair given by \(L^H,t\) for a subgroup
\(0\ne H<T\) with trivial core, that is,
\(\bigcap_{j=0}^{\ell-1}S^jH=0\).
The compositum of the conjugate fields is the fixed field
of this intersection. Thus our regular cover is the normal
closure. An isomorphism of quotient pairs over
\(\overline{\mathbb Q}\) extends to their normal closure over
\(\overline{\mathbb Q}(t)\). Conversely a conjugating element
restricts to an isomorphism. As \(T\) is abelian, the
isomorphism class of \(D_H\) is exactly the shift orbit of \(H\).
Any nonidentity shift stabilizing \(H\) would generate all shifts,
contradicting the core condition. Hence \(N_G(H)=T\), and the
automorphism group of the pair is \(T/H\).

Put \(q=|T/H|\) and \(r=\#\{i:e_i\in H\}\). Of the \(\ell\)
inertias over \(z\), exactly \(\ell-r\) survive in the quotient.
Each contributes \(q/2\) to the ramification divisor of that
degree-\(q\) map. Over \(t=0,\infty\) the cyclic map contributes
index \(\ell\) at each of \(q\) points. We obtain
\begin{equation}\label{arith:eq-kummer-data}
 \begin{gathered}
 \deg D_H=\ell q,\qquad g(D_H)=1+\tfrac q4(\ell-r-4),\\
 \text{passport}=\bigl(\ell^q,\;2^{q(\ell-r)/2}1^{qr},\;\ell^q\bigr).
 \end{gathered}
\end{equation}
An exponent counts cycles. In particular every ramified white
point has index two, but the dessin is clean only for \(r=0\).
Compare Proposition~\ref{prop:arith-cleaning} and
\citep[\S5.2]{IVSchnepsTiwari}.

\paragraph{From a field of moduli to equations over it.}
\label{arith:par-kummer-descent}
For \(k\in(\mathbb Z/\ell)^\times\), the substitution
\(\kappa_k\) sending \(\zeta\) to \(\zeta^k\) and \(w_i\) to
\(w_{ki}\) fixes \(z\). It sends the signs by
\(\mu_k(e_i)=e_{ki}\) and conjugates \(\rho\) to \(\rho^k\).
In particular \(\mu_k S^j=S^{kj}\mu_k\), so the multipliers
act on the shift orbits. The pair is defined over \(K\).
Its field of moduli, the fixed field of the stabilizer of its
geometric class, and the orbit size are therefore
\[
 F=K^{A_H},\qquad
 A_H=\{k:\mu_k H\in\langle S\rangle H\},\qquad
 \#\operatorname{Orb}(D_H)=(\ell-1)/|A_H|.
\]

To get a model of the pair over \(F\) one still has to make
the isomorphisms compatible. For \(k\in A_H\) take the unique
\(b(k)\) such that \(S^{b(k)}\mu_k H=H\). Uniqueness uses the
trivial shift stabilizer, which would fail for the zero subgroup.
Applying two such returns in succession gives
\begin{equation}\label{arith:eq-kummer-cocycle}
 b(kh)=b(k)+k b(h)\pmod\ell,\qquad
 \delta_k=\rho^{b(k)}\kappa_k,\qquad \delta_k\delta_h=\delta_{kh}.
\end{equation}
Each \(\delta_k\) preserves \(L^H\) and fixes \(t\).
Let \(E\) be the field fixed in \(L^H\) by this action.
The group acts faithfully on \(K\) as \(\operatorname{Gal}(K/F)\).
The subgroup fixing \(EK\) is thus trivial, so
\(EK=L^H\) by Galois correspondence. Since
\([L^H:E]=|A_H|=[K:F]\), even \(E\otimes_F K\to L^H\)
is an isomorphism. Taking the smooth projective curve with
field \(E\) gives the required model with its function \(t\).
Every field of definition contains the field of moduli,
so the field just obtained is minimal
\citep[Lemma~5.1 and Theorem~1.4]{IVSchnepsTiwari}.

\paragraph{The sheet at infinity.}\label{arith:par-kummer-sheet}
Use the unit tangent in \(u=1/t\) at infinity.
With \(v=u^{1/\ell}\), choose the embedding \(j\) into
\(\overline{\mathbb Q}((v))\) given by
\[
 j(z)=v^{-1},\qquad
 j(w_i)=\left(\frac{1-\zeta^i v}{1-v}\right)^{1/2}
 \quad\text{with constant term one}.
\]
An arithmetic automorphism \(\sigma\) acts on coefficients
and fixes the formal powers. If \(\sigma(\zeta)=\zeta^k\),
uniqueness of the chosen square roots gives
\(\sigma j=j\kappa_k\). Label a sheet by the left coset \(gH\)
using \(jg|_{L^H}\). Write
\(\theta_k(g)=\kappa_k g\kappa_k^{-1}\).

First carry the sheet to the conjugate model. Precomposing
with \(\kappa_k^{-1}\) and acting on the values by \(\sigma\)
gives \(j\theta_k(g)\). The resulting map goes from \(G/H\)
to \(G/\mu_kH\). Next suppose \(k\in A_H\) and work on the
single descended model. On \(E\) one can insert
\(\delta_k^{-1}\), which acts there as the identity. Thus
\(\sigma jg|_E=j\theta_k(g)\rho^{-b(k)}|_E\).
Finally, one may wish to carry the image of the distinguished
sheet back to \(H\). The three maps of
\citep[\S\S4.5 and 5.3]{IVSchnepsTiwari} are
\begin{equation}\label{arith:eq-kummer-sheets}
\begin{aligned}
 \text{between models}\quad &gH\longmapsto
                \theta_k(g)\mu_k(H),\\
 \text{arithmetic on }E\quad &P_k(gH)=
                \theta_k(g)\rho^{-b(k)}H,\\
 \text{after repointing}\quad &Q_k(gH)=
                \rho^{b(k)}\theta_k(g)\rho^{-b(k)}H.
\end{aligned}
\end{equation}
The equality \(\rho^{b(k)}\mu_k(H)\rho^{-b(k)}=H\) makes the
second formula independent of the representative. Its right
shifts compose with exponent \(-kb(h)-b(k)=-b(kh)\).
The third action is conjugation by \(\delta_k\) on cosets.
Both are group actions, and in the third the additional left
multiplication returns the original base sheet.

\paragraph{A shift by two.}\label{arith:par-return-sheet}
Take \(\ell=5\) and \(H=\langle e_0,e_3\rangle\).
Multiplication by four sends \(H\) to
\(\langle e_0,e_2\rangle\), which \(S^2\) carries back to \(H\).
Here \(S\) subtracts one from a subscript.
Hence \(b(4)=2\), and
\[
 P_4(H)=\rho^3H,\qquad Q_4(H)=H .
\]
The two cosets differ since \(\rho^3\notin T\), and both
actions square to the identity since \(2+4\cdot2=0\bmod 5\).
The shift has left the pair in the first class of the table
below, defined over \(\mathbb Q(\sqrt5)\). Its effect is visible
on the sheet \citep[shifted representative]{IVMapsDec4}.

The tangent matters. Above \(t=2\) the quotient still maps
onto \(z^\ell=2\). The polynomial \(X^\ell-2\) is Eisenstein at
two and \([K:\mathbb Q]=\ell-1\). Hence some automorphism
fixing \(K\) moves a root and therefore moves a sheet.
The cyclotomic residue alone cannot give the same rule for
an arbitrary rational fiber \citep[\S4.5]{IVSchnepsTiwari}.

\subsection{The seven pairs of degree twenty}
\label{arith:sub-twenty}
For \(\ell=5\) the shift module has characteristic polynomial
\(\Phi_5\), since we divided the permutation module by its
constant line. It is irreducible over \(\mathbb F_2\) because
two has order four modulo five. Every two-plane therefore has
trivial core. The \(15\cdot14/(3\cdot2)=35\) planes fall into
seven classes under shift. The regular curve has genus five.
Each quotient has degree twenty, group of automorphisms
\(C_2^2\) over the target and genus \(2-r\).

Here are the representatives of
\citep[\S4.3]{IVSchnepsTiwari}. To see the action directly,
write \(ij\) for the sign \(e_i+e_j\), and likewise for three
indices. Each entry in the second column gives two generators.
The field in the last column is both the field of moduli and
the minimal field of definition.
\begin{center}
\begin{tabular}{cclccc}
\toprule
\(i\)&\(H_i\)&\(r\)&genus&\(\mu_2(H_i)\)&field\\
\midrule
1&\(1,4\)&2&0&\(H_2\)&\(\mathbb Q(\sqrt5)\)\\
2&\(2,3\)&2&0&\(H_1\)&\(\mathbb Q(\sqrt5)\)\\
3&\(12,34\)&1&1&\(H_4\)&\(\mathbb Q(\sqrt5)\)\\
4&\(13,24\)&1&1&\(H_3\)&\(\mathbb Q(\sqrt5)\)\\
5&\(23,14\)&1&1&\(H_5\)&\(\mathbb Q\)\\
6&\(23,124\)&0&2&\(H_7\)&\(\mathbb Q(\sqrt5)\)\\
7&\(123,14\)&0&2&\(H_6\)&\(\mathbb Q(\sqrt5)\)\\
\bottomrule
\end{tabular}
\end{center}
Indeed, for \(r=2\) the two inertia indices have cyclic
distance one or two. For \(r=1\) shift the unique inertia to
\(e_0\). The remaining four indices split into two pairs
in exactly three ways. For \(r=0\) each nonzero vector is a
pair of indices, using \(\sum e_i=0\). Two disjoint pairs
would sum to the missing inertia. Thus the three pairs are
the edges of a triangle, whose complementary pair again has
distance one or two. This distinguishes all seven classes.
Doubling the indices gives the fifth column.
Inversion preserves each displayed plane, so the stabilizer
is \(\{1,4\}\) except for the fifth, where it is the entire
multiplier group. All stabilizing multipliers have \(b(k)=0\)
in these representatives. In the example on
p.~\pageref{arith:par-return-sheet} the plane is \(S H_1\).

\paragraph{Recovering the full function fields.}
\label{arith:par-twenty-equations}
Put
\[
 a=\zeta+\zeta^{-1}=(\sqrt5-1)/2,\quad d=z-1,\quad
 \delta=\zeta-\zeta^{-1},\quad \delta^2=-(a+3),
\]
\[
 A=(z^2-az+1)/d^2,\qquad B=(z^2+(1+a)z+1)/d^2 .
\]
In each quadratic case use the monomials \(m,n\) below.
Each monomial has even intersection with each of the two
sets of indices generating its plane, so both characters annihilate
\(H_i\). Their distinct nonzero masks are independent, hence
span \(H_i^\perp\). Thus \(L^{H_i}=K(z,m,n)\).
Complex conjugation interchanges \(m,n\) and negates \(\delta\).
The invariants \(U=m+n,\ V=(m-n)/\delta\) recover
\(m,n=(U\pm\delta V)/2\) over \(K\).
With \(S_i=m^2+n^2,\ T_i=(m^2-n^2)/\delta\), we obtain
\begin{equation}\label{arith:eq-kummer-models}
 U^2-(a+3)V^2=2S_i,\qquad UV=T_i,\qquad t=z^5.
\end{equation}
\begin{center}
\small
\renewcommand{\arraystretch}{1.32}
\begin{tabular}{cccll}
\toprule
\(i\)&\(m\)&\(n\)&\(S_i\)&\(T_i\)\\
\midrule
1&\(w_2\)&\(w_3\)&\((2z+1+a)/d\)&\(-a/d\)\\
2&\(w_1\)&\(w_4\)&\((2z-a)/d\)&\(-1/d\)\\
3&\(w_1w_2\)&\(w_3w_4\)&\((2z^2+z-1-a)/d^2\)&\(-((1+a)z+a)/d^2\)\\
4&\(w_1w_3\)&\(w_2w_4\)&\((2z^2+z+a)/d^2\)&\(((a-1)z-1)/d^2\)\\
6&\(w_1w_2w_3\)&\(w_2w_3w_4\)&\(B(2z-a)/d\)&\(-B/d\)\\
7&\(w_1w_2w_4\)&\(w_1w_3w_4\)&\(A(2z+1+a)/d\)&\(-aA/d\)\\
\bottomrule
\end{tabular}
\end{center}
For instance \(\zeta^2+\zeta^3=-1-a\) and
\(\zeta^3-\zeta^2=-a\delta\) give the first row.
For the third and fourth, expand the products of the two
numerators, using \(\zeta^2-\zeta^3=a\delta\).
The last two rows multiply the second and first by
\(w_2^2w_3^2=B\) and \(w_1^2w_4^2=A\), respectively.
The inverse linear transformation takes the equations back
to the two independent square-root equations over \(K(z)\).
Their generic algebra is a field of degree four.
This proves that the smooth projective normalization recovers
the whole pair \citep[\S4.4]{IVSchnepsTiwari}.

For \(H_5\) the same character test gives \(m=w_2w_3\) and
\(n=w_1w_4\). Doubling exchanges \(m,n\) and negates
\(\sqrt5=1+2a\). Hence \(U=m+n,\ V=(m-n)/\sqrt5\)
descend to \(\mathbb Q\). Now \(B-A=\sqrt5\,z/d^2\)
and \(2(B+A)=4+10z/d^2\). The equations are
\[
 UV(z-1)^2=z,\qquad U^2+5V^2=4+10UV,\qquad t=z^5 .
\]
Again one recovers both monomials after extending constants.

\paragraph{Two-planes for the prime seven.}
\label{arith:par-kummer-seven}
The argument also explains what changes when the shift
module becomes reducible. Over \(\mathbb F_2\),
\(\Phi_7(X)=(X^3+X+1)(X^3+X^2+1)\), and neither cubic
has a root there. Every nonzero stable subspace has dimension
at least three. In particular every two-plane still has trivial
core. Its quotient has degree \(112\) and genus \(13-4r\).
There are \(63\cdot62/6=651\) planes and \(93\) shift classes.
Here is the calculation of
\citep[Lemma~5.2 and Proposition~5.3]{IVSchnepsTiwari}.
\begin{center}
\begin{tabular}{crcr}
\toprule
\(|A_H|\)&classes&field& Galois orbits\\
\midrule
6&2&\(\mathbb Q\)&2\\
3&4&\(\mathbb Q(\sqrt{-7})\)&2\\
2&33&\(\mathbb Q(\zeta_7+\zeta_7^{-1})\)&11\\
1&54&\(\mathbb Q(\zeta_7)\)&9\\
\bottomrule
\end{tabular}
\end{center}
To reproduce the table, encode \(e_i\) by bit \(i-1\)
for \(1\le i\le6\), and \(e_0\) by all six bits.
Addition is exclusive or. Apply each index substitution to the
set bits of a vector and add their images. For a triple \(C\)
let \(c(C)\) be the lexicographically least sorted triple
among its seven shifts. The following finite count uses a set
so that a change of basis or a shift contributes no second copy.
\begin{quote}
Start with the empty set \(\mathcal R\).
For \(1\le x<y\le63\) insert
\(c(\{x,y,x+y\})\) in \(\mathcal R\), adding as vectors.
For each \(C\in\mathcal R\) count the \(k=1,\ldots,6\)
with \(c(\mu_k C)=C\). Add one to the row of this count
and one to the bin indexed by \(\#(C\cap\{e_0,\ldots,e_6\})\).
\end{quote}
Every pair in the loop is a basis of a plane, whose three
nonzero vectors give exactly the triple used in the test.
The bins for \(r=2,1,0\) contain \(3,25,65\) classes,
respectively. Division in each row by \(6/|A_H|\) gives
the last column. The subgroup of order two is complex
conjugation. For order three the sum
\(\zeta_7+\zeta_7^2+\zeta_7^4\) and its conjugate have sum
\(-1\) and product \(2\), giving the quadratic field shown.

These operations require the covering, the subgroup and, for
the sheet formulas, a tangent and a labeling.
Schneps and Tiwari \citep[\S6]{IVSchnepsTiwari} distinguish
three further questions. Can a Galois involution be read as
a local operation on plane trees? Can the degree-eleven affine
example be realized by explicit equations with the proposed
arithmetic action? How can one compute the conjugating
correction in Ihara's action in a prescribed finite quotient?
The multiplier calculation alone settles none of these.

\section{Coefficient constructions and a cyclic arithmetic curve}

\begin{proposition}[the finite coefficient equation]
\label{prop:arith-vidunas}
Let $m\ge0$, let $p,q,r\in\mathbb Z$ satisfy
$pqr(p+q+mr)\ne0$, and let $\lambda\in\mathbb C\setminus\{0,1\}$.
Let $G$ have degree $m$, constant coefficient one, simple roots,
and no root at $1$ or $1/\lambda$. The identity
\[
 \Phi(x)=(1-x)^p(1-\lambda x)^qG(x)^r=1+O(x^{m+2})
\]
holds exactly when $G$ is the degree-$m$ truncation of
$(1-x)^{-p/r}(1-\lambda x)^{-q/r}$ and
\[
 \sum_{j=0}^{m+1}
 \frac{(p/r)_{m+1-j}(q/r)_j}{(m+1-j)!j!}\lambda^j=0.
\]
The rising product convention is $(a)_0=1$ and
$(a)_j=a(a+1)\cdots(a+j-1)$. Every such $\Phi$ is a Belyi map,
with index exactly $m+2$ at $x=0$ over $1$.
\end{proposition}

\sourcecredit{Vidunas's \S6, equations~(99)--(103)
and Lemma~4, supplies the finite coefficient mechanism
\cite[pp.~15--16]{ArithVidunas2025}. The polynomial case comes from
Adrianov's construction for trees of diameter four
\citep[\S3, Propositions~3.1, 3.5 and~3.8]{IVAdrianov07}.
The correspondence is given below.
The proof below covers the entire stated integer domain, including
\(m=0\) and equal exponents; it asserts no generic root count.}

\begin{proof}
\label{prop:arith-vidunas:proof}
In the ring $\mathbb C[[x]]$ every series with constant term one has
a unique $r$th root with constant term one, also for a negative
nonzero integer $r$. To see uniqueness and existence coefficient by
coefficient, the unknown coefficient of degree $j$ enters the $r$th
power with coefficient $r$, and all remaining terms depend on lower
coefficients. Since $r\ne0$, the recursion is uniquely solvable.
The same argument in $\mathbb C[[x]]/(x^{m+2})$ shows that the
asserted congruence is equivalent to
\[
 G\equiv(1-x)^{-p/r}(1-\lambda x)^{-q/r}\pmod{x^{m+2}}.
\]
Expanding the two binomial series and multiplying shows that the
coefficient of $x^k$ on the right is
\[
 h_k=\sum_{j=0}^{k}
      \frac{(p/r)_{k-j}(q/r)_j}{(k-j)!j!}\lambda^j.
\]
Because $G$ has degree $m$, the congruence says exactly that its
coefficients through degree $m$ are $h_0,\ldots,h_m$ and that
$h_{m+1}=0$. This proves both directions of the finite equation.

Write $g_m$ for the nonzero leading coefficient of $G$ and form
\begin{align*}
 N(x)&=(1-x)(1-\lambda x)G(x)\frac{\Phi'(x)}{\Phi(x)}\\
 &=-p(1-\lambda x)G(x)-q\lambda(1-x)G(x)
       +r(1-x)(1-\lambda x)G'(x).
\end{align*}
This is a polynomial of degree at most $m+1$, with leading
coefficient $\lambda g_m(p+q+mr)\ne0$. Its denominator in the
logarithmic derivative has constant term one. Since
$\Phi=1+O(x^{m+2})$, the polynomial $N$ is divisible by $x^{m+1}$.
Therefore
\[
 N(x)=\lambda g_m(p+q+mr)x^{m+1}.
\]
The coefficient on the right is nonzero, so division by the
denominator and termwise integration give
\[
 \Phi(x)=1+\frac{\lambda g_m(p+q+mr)}{m+2}x^{m+2}
                 +O(x^{m+3}).
\]
This proves the exact local index at zero.

Outside $x=0,1,1/\lambda$, the roots of $G$, and infinity, the
displayed formula for $N$ shows that $\Phi'$ never vanishes. Each
of $1,1/\lambda$ and the roots of $G$ is a zero or a pole of
$\Phi$, because their factors are distinct and $p,q,r$ are nonzero.
At infinity the order is $-(p+q+mr)$, which is also nonzero.
All these points therefore have value $0$ or $\infty$. Zero has
value one. These facts account for every critical point and prove
the Belyi assertion. The argument includes $m=0$ and equal
exponents; it does not require the additional exponent inequalities
used to separate families in Vidunas's section 6.
\end{proof}

\paragraph{From a plane tree to the same equation.}
\label{arith:par-adrianov}
In the polynomial case take positive \(p,q,r\). Place the
central vertex at zero with value one. It has valency
\(c=m+2\). The adjacent vertices over zero have valencies
\(q,p\) and \(m\) copies of \(r\). In Adrianov's notation
put \(l_1=q,\ l_2=p,\ k=r\) and \(x_1=\lambda,\ x_2=1\).
His two distinguished factors account for the roots at
\(1/\lambda,1\), and his \(Q\) is \(G\). His \(m\) counts
the distinguished factors, so it is two here. This is the
normalization of \citep[Proposition~3.1 and Example~3.4]{IVAdrianov07}
with the two finite marked values fixed. A tree can have
smaller diameter when too few neighbors have further edges.

Put \(N=c-1\), \(\alpha=p/r\), \(\beta=q/r\).
The left side of Adrianov's equation~(9) is \(N!h_N\).
For a terminating hypergeometric polynomial we use
\[
 {}_2F_1(a,b;d;z)=
 \sum_{j=0}^{L}\frac{(a)_j(b)_j}{(d)_j\,j!}z^j
 \quad\text{if }b=-L
\]
when the indicated denominators are nonzero. We may interchange
\(a,b\) and stop at the first termination. The identity
\[
 \frac{(\alpha)_{N-j}}{(N-j)!}
 =\frac{(\alpha)_N}{N!}
   \frac{(-N)_j}{(1-N-\alpha)_j}
\]
follows by reversing the last \(j\) factors. Consequently
\[
 N!h_N=(\alpha)_N\,
 {}_2F_1(\beta,-N;1-N-\alpha;\lambda),
\]
the equation of \citep[Proposition~3.5]{IVAdrianov07}.

For equal distinguished multiplicities, Adrianov treats
\(p=q\ne r\) in symmetric coordinates
\citep[Propositions~3.7--3.8]{IVAdrianov07}.
Indeed when \(1+\lambda\ne0\) put \(z=(1+\lambda)x\) and
\(\xi=\lambda/(1+\lambda)^2\). The series becomes
\((1-z+\xi z^2)^{-\alpha}\). In the term
\((\alpha)_{N-i}(z-\xi z^2)^{N-i}/(N-i)!\), choose
\(i\) quadratic factors. Summing gives
\[
 \begin{aligned}
 \frac{N!h_N}{(1+\lambda)^N(\alpha)_N}
   &=\sum_{i=0}^{\lfloor N/2\rfloor}
     \frac{(-1)^i N!\,\xi^i}
      {i!(N-2i)!(\alpha+N-i)_i}\\
   &={}_2F_1\left(-\frac N2,\frac{1-N}{2};
                     1-\alpha-N;4\xi\right).
 \end{aligned}
\]
The last step pairs consecutive factors of \(N!/(N-2i)!\).
If \(\lambda=-1\), use \((1-x^2)^{-\alpha}\) directly.
For positive \(\alpha\) its coefficient vanishes precisely
in odd degree.

For signed exponents the undivided sum in
Proposition~\ref{prop:arith-vidunas} matters. A rising product
used for normalization can vanish. For instance, if
\(p=-\ell_1 r,\ q=-\ell_2 r\) with positive \(\ell_i\)
and \(\ell_1+\ell_2\le m\), the entire series is a polynomial.
Its degree is too small if the inequality is strict. At equality
the forced \(G\) has both forbidden roots and the product is
constant. This recovers the exclusion in
\citep[Lemma~4]{ArithVidunas2025} and shows why \(h_N=0\)
alone does not suffice.

\begin{example}[the degree-thirty-two polynomial]
\label{ex:arith-vidunas32}
The polynomial
\[
 \Phi(x)=(1-5x)^2(1+x)^{20}(1-2x+9x^2)^5
\]
has derivative
\[
 \Phi'(x)=1440x^3(x+1)^{19}(5x-1)(9x^2-2x+1)^4
\]
and passport $((20,5,5,2),(4,1^{28}),(32))$. The explicit
normalizing source automorphism gives
\[
 \Phi((1-z)/5)=
 \frac{z^2(6-z)^{20}(9z^2-8z+24)^5}{5^{30}}.
\]
\end{example}

\sourcecredit{The polynomial is Vidunas's Example~4,
equation~(107) \cite[p.~16]{ArithVidunas2025}. }

\begin{proof}
\label{ex:arith-vidunas32:proof}
Differentiating the product and factoring gives the displayed
derivative. For a direct check without expanding a degree-thirty-two
polynomial, its logarithmic derivative is
\[
 \frac{\Phi'}\Phi=
 \frac{-10}{1-5x}+\frac{20}{1+x}
       +\frac{5(-2+18x)}{1-2x+9x^2}.
\]
Putting these terms over their common denominator gives numerator
$-1440x^3$; cancellation against the original product yields the
stated sign and factored derivative. The quadratic has discriminant
$-32$ and has neither $-1$ nor $1/5$ as a root. Thus the black
indices are $20,5,5,2$. At zero the value is one and the derivative
has exact order three, so the white index there is four. Every other
finite zero of the derivative is a black point. Consequently the
remaining twenty-eight roots of $\Phi-1$ are distinct and simple.
Infinity has index thirty-two. This proves the Belyi property and
all three partitions.

Under $x=(1-z)/5$, the three factors respectively become
$z$, $(6-z)/5$, and $(9z^2-8z+24)/25$. The displayed formula follows,
and it takes the values $0,1,\infty$ at $z=0,1,\infty$ respectively.
For comparison with the finite coefficient equation, putting $u=-x$
gives parameters $(m,p,q,r,\lambda)=(2,20,2,5,-5)$ and
$G(u)=1+2u+9u^2$. These satisfy its factor-separation and degree
requirements. Equivalently, the derivative calculation already
verifies $\Phi=1-360x^4+O(x^5)$ and hence the required congruence.
\end{proof}

As a second passport check, the ramification defects sum to
\((32-4)+(32-29)+(32-1)=62=2\cdot32-2\).

\begin{proposition}[the cyclic degree-five cover]
\label{prop:arith-cyclic-five}
Let $C/\mathbb Q$ be the smooth projective normalization of
$y^5=x(1-x)$ and let $\beta=x$. Then $\deg\beta=5$, $g(C)=2$,
and each distinguished fiber contains one geometric point of index
five. For positive branch loops with product one, the cycles are
\[
 \sigma_0=s,\qquad\sigma_1=s,\qquad\sigma_\infty=s^{-2}
\]
for a common generator $s$ of the geometric monodromy group $C_5$.
The deck transformations $y\mapsto\zeta_5 y$ are defined over
$\mathbb Q(\zeta_5)$. An inverse pair at $0,1$ under the same
product convention would give identity monodromy at infinity and
genus zero.
\end{proposition}

\sourcecredit{The cover is Djounvouna's Example~8.2
and Figure~5 \citep[pp.~21--22]{ArithDjounvouna2026v1}.
The distinction between the two pairs of cycles in the caption
comparison is due to GPT-6 Astra in Pro mode
\citep[cyclic example]{IVMapsDec4}.
Rohde's local exponents and character formula are related to it by
the explicit coordinate change following the proof
\cite[Remark~2.1.5, Lemma~2.1.7, Theorem~2.2.5]{ArithRohde2007}.
}

\begin{proof}
\label{prop:arith-cyclic-five:proof}
The polynomial $Y^5-x(1-x)$ is Eisenstein at the prime $x$ of
$\mathbb C[x]$, so it is irreducible over $\mathbb C(x)$ and defines
a geometrically integral curve and an extension of degree five.
The affine equation is smooth: simultaneous vanishing of
$5y^4$ and $2x-1$ would force $(x,y)=(1/2,0)$, which does not
satisfy it. Thus this affine curve is the corresponding open subset
of its smooth projective normalization.

At $x=0$, the unit $1-x$ has a holomorphic fifth root, and dividing
$y$ by it gives the local equation $Y^5=x$. At $x=1$, with
$t=1-x$, division by a fifth root of $1-t$ gives $Y^5=t$.
Both local equations have one point above the center and index
five. At infinity put $t=1/x$. The equation becomes
$y^5=-t^{-2}(1-t)$. Divide $y$ by a holomorphic fifth root of
$-(1-t)$ to obtain $Y^5=t^{-2}$. The local parameter
$s_0=tY^2$ then satisfies $s_0^5=t$ and $Y=s_0^{-2}$.
This gives one point above infinity, again of index five. Away
from these points $y\ne0$, and the equation is étale over the
$x$-line by its nonzero derivative $5y^4$ with respect to $y$.
This proves the full ramification assertion.

Over $\mathbb C(x)$ the five roots differ by multiplication by
$\zeta_5$. These transformations give all five automorphisms of
the extension, so the geometric deck group is cyclic of order five.
Analytic continuation of a fifth root of $x(1-x)$ around a positive
small loop at either zero or one multiplies it by $\zeta_5$,
because the corresponding zero of $x(1-x)$ has order one. Around
a positive loop in the coordinate $t=1/x$, its pole has order two,
and continuation multiplies the root by $\zeta_5^{-2}$. Labeling
the five sheets by powers of $\zeta_5$ gives exactly the stated
three cycles. The formulas $y\mapsto\zeta_5 y$ have coefficients
in $\mathbb Q(\zeta_5)$, which proves the claimed field of definition
for these transformations.

Riemann--Hurwitz gives
\[
 2g(C)-2=-2\cdot5+3(5-1)=2,
\]
so $g(C)=2$. For the inverse-pair control, product-one monodromy
would instead give $\sigma_\infty=1$. The cycle counts would be
$1,1,5$, and the Euler formula gives
$2-2g=1+1+5-5=2$. This gives genus zero for those branch data.
Thus with the product convention of equations~(3) and~(8)
in \citep{ArithDjounvouna2026v1}, the cycles at zero and one
in the caption of Figure~5 must agree. The indices in
equation~(24), the genus and the single face in the figure
are unchanged. Compare the last two rows of the cubic table
on p.~\pageref{arith:tab-cubic}.

The alternative data are realized by the actual rational map
\[
 q:\mathbb P^1_u\longrightarrow\mathbb P^1_x,
 \qquad q(u)=\frac{u^5}{u^5-1}.
\]
The zero at \(u=0\) has index five. With \(v=1/u\),
\(q-1=v^5/(1-v^5)\), so \(u=\infty\) is the single point
above one and has index five. The five roots of \(u^5=1\)
are simple poles. The deck action \(u\mapsto\zeta_5u\)
therefore gives the cycles \((s,s^{-1},1)\).
This constructs the genus-zero comparison with those branch data.

\end{proof}

\paragraph{Rohde's coordinate and character comparison.}
Rohde's Remark~2.1.5 and Lemma~2.1.7 give the finite and infinity
exponent rules \cite[p.~28]{ArithRohde2007}. His Theorem~2.2.5
states the character formula with infinity unbranched
\cite[pp.~30--31]{ArithRohde2007}. To put the present curve into
that exact domain, choose \(c\in\mathbb C\) with \(c^5=-2\) and set
\[
u=\frac1{x-2},\qquad Y=\frac{uy}{c},\qquad
x=2+\frac1u,\qquad y=\frac{cY}{u}.
\]
Substitution gives
\[
Y^5=u^3\left(u+\frac12\right)(u+1).
\]
The finite exponents \(3,1,1\) sum to five, so infinity is
unbranched. The old points \(x=\infty,0,1\) become
\(u=0,-1/2,-1\). The displayed transformations are inverse on
dense affine opens and identify the function fields. Properness
gives centers for the finitely many missing discrete valuations,
and smooth local rings identify their uniformizers; the maps
therefore extend inversely to the smooth projective normalizations.
The target change is M\"obius and preserves positive small loops.
Transferring the exponents back gives \((1,1,3)\), or
\((s,s,s^{-2})\), at the original three values.

The sheet and character descriptions are related by the explicit
Fourier basis. Write \(s e_r=e_{r+1}\), indices modulo five, and
\(\zeta=e^{2\pi i/5}\). Then
\[
v_j=\sum_{r=0}^4\zeta^{-jr}e_r,\qquad
s v_j=\zeta^j v_j.
\]
The inverse basis map is
\(e_r=\frac15\sum_{j=0}^4\zeta^{jr}v_j\), since
\(\sum_{j=0}^4\zeta^{j(r-k)}=5\) for \(r=k\) and zero
otherwise. Thus a local sheet permutation \(s^a\) acts on the
character line by \(\zeta^{ja}\), exactly as in Rohde's theorem.
With coordinates in the order \(0,\ldots,4\), Rohde's
display on p.~30 requires the imaginary unit in the exponents.
The resulting vector
\((\zeta^{4j},\zeta^{3j},\zeta^{2j},\zeta^j,1)\)
is \(\zeta^{-j}v_j\). With real exponentials all the entries
would be positive and the eigenvalue for \(j=1\) could not
be \(\zeta\). The character formula of Theorem~2.2.5
is unchanged.

For a number field \(K\), write
\(C_K=C\times_{\mathbb Q}\operatorname{Spec}K\). The universal
property of this fiber product identifies
\(\operatorname{Hom}_{\mathbb Q}(\operatorname{Spec}K,C)\) with
\(\operatorname{Hom}_K(\operatorname{Spec}K,C_K)\); the notation
\(C(K)\) denotes this set. The coordinate \(x\) and its finite map
base change along \(\mathbb Q\hookrightarrow K\). Smoothness and
the proved geometric connectedness give the common curve domain.

\begin{corollary}[finite arithmetic search]
\label{cor:arith-cyclic-five-arithmetic}
For every number field $K$ of degree $r$, the Belyi bound of Theorem~\ref{thm:arith-mordell}
applies to $C$ with $d=5$, $m=3$, and $G=3/10$. Every affine
$K$-point satisfies
\[
 \max\{h(x),h(y)\}\le
 5^{2^{420}}\left(\Delta_K+(1+\log r)^{2^{55}}\right),
 \qquad \Delta_K=\frac{\log|\operatorname{disc}K|}{r}.
\]
A finite search with this coordinate bound, followed by addition of
the single point above infinity, computes $C(K)$. Moreover
$\#C(K)\le\operatorname{ack}(11,r+7)$.
\end{corollary}

\sourcecredit{The geometry is the preceding
cyclic cover. The numerical bounds are due to L.~Alp\"oge and an anonymous collaborator \cite{ArithAlpoge2026,ArithAlpogeProofs}, \texttt{Effective\allowbreak{}Mordell\allowbreak{}Sharp.\allowbreak{}lean},
\texttt{Arithmetic.\allowbreak{}Integral\allowbreak{}Points.\allowbreak{}All\allowbreak{}Degrees.\allowbreak{}Mordell}, and
\texttt{Uniform\allowbreak{}Mordell\allowbreak{}Count\allowbreak{}Sharp.\allowbreak{}lean}, \path{Count}.}

\begin{proof}
\label{cor:arith-cyclic-five-arithmetic:proof}
The reduced three-fiber divisor has three geometric points, so
$m=3$. In the chapter's genus-at-least-two specialization the slope is
$q=(d+2)/(d+1)=7/6$, and therefore
$G=1-qm/d=1-7/10=3/10$. This checks the Belyi parameters without
changing either its radical normalization or its treatment of the
three exceptional fibers.

For the direct bound use L.~Alp\"oge and an anonymous collaborator \cite{ArithAlpoge2026,ArithAlpogeProofs}, \texttt{Effective\allowbreak{}Mordell\allowbreak{}Sharp.\allowbreak{}lean},
\texttt{Effective\allowbreak{}Mordell\allowbreak{}Sharp.\allowbreak{}statement}, specifically its
\texttt{Arithmetic.\allowbreak{}Integral\allowbreak{}Points.\allowbreak{}All\allowbreak{}Degrees.\allowbreak{}Mordell} conjunct.
The affine equation
\[
 F(X,Y)=Y^5-X+X^2
\]
has total degree five and all coefficients in $\{0,1,-1\}$,
of absolute logarithmic height zero. Its geometric irreducibility
and the genus-two smooth projective normalization have just been
proved. Thus the exact function-field genus predicate applies to this polynomial,
by the smooth-model and valuation comparisons in Section~\ref{sec:arith-places}.
Take $\delta=5$ and $H=0$ in that theorem. Its field term
is exactly $\Delta_K+(1+\log r)^{2^{55}}$, giving the displayed
bound for each coordinate.

Choose a computable integer upper bound for that real bound.
The chapter's bounded-minimal-polynomial enumeration supplies finitely
many algebraic numbers of degree at most $r$ containing all possible
$x$ and $y$. Test membership in the specified number field and the
equation $F(x,y)=0$ exactly. Since the affine equation is smooth,
these solutions are exactly the affine points of $C$; no singular
plane fibers require a further lift in this example. The unique
geometric point above infinity is rational over $\mathbb Q$: any
closed point of residue degree greater than one would split into
that many geometric points in characteristic zero, contradicting
uniqueness. Adding this point therefore completes $C(K)$.
Finally the sharp uniform count of L.~Alp\"oge and an anonymous collaborator \cite{ArithAlpoge2026,ArithAlpogeProofs}, \texttt{Uniform\allowbreak{}Mordell\allowbreak{}Count\allowbreak{}Sharp.\allowbreak{}lean},
\path{Count}, applied to the smooth
geometrically connected genus-two curve gives
$\operatorname{ack}(11,g+r+5)=\operatorname{ack}(11,r+7)$.
\end{proof}

\section{The prime-exponent calculation on the neighboring leaves}

For a rational prime \(p\) and a positive integer \(n\),
\(v_p(n)\) denotes the exponent of \(p\) in the prime factorization
of \(n\), so \(v_p(p)=1\). The following integer parameters are
local to this calculation.

\begin{proposition}[the prime-exponent calculation on cote 81]
\label{prop:arith-fermat-valuations}
Let \(a,b,c\) be positive pairwise coprime integers satisfying
\(a^q+b^q=c^q\), where \(q\) is prime. Put \(a'=c-b\) and
\(b'=c-a\). Then \(a',b'>0\),
\[
a'\mid a^q,\qquad b'\mid b^q,\qquad \gcd(a',b')=1.
\]
There are unique \(a_0,b_0\ge1\) and \(\zeta,\gamma\ge0\) with
\[
a'=q^\zeta a_0^q,\qquad b'=q^\gamma b_0^q,\qquad
q\nmid a_0b_0.
\]
They satisfy
\[
\begin{gathered}
a_0\mid a,\quad b_0\mid b,\quad
\gcd(a_0,a/a_0)=\gcd(b_0,b/b_0)=1,\\
\zeta\gamma=0,\qquad \gcd(a_0,b_0)=1.
\end{gathered}
\]
For \(p\mid b'\) and \(p\ne q\), one has
\(v_p(b')=qv_p(b)\). For odd \(q\mid b'\), one has
\(\gamma=qv_q(b)-1\), with the analogous statements for \(a'\).
\end{proposition}

\sourcecredit{The argument and its questioned
coprimality clauses occur in an unidentified other hand on physical
pages~7--8, archival pages~6--7 \cite{GrothCote81}.
The valuation identity is stated in Pongsriiam's Lemma~2(i)--(iv)
\cite[p.~3]{ArithPongsriiam2021}; that passage refers elsewhere for
its proof. The complete binomial proof follows here.}

\begin{proof}
\label{prop:arith-fermat-valuations:proof}
Positivity follows from \(c^q>a^q,b^q\). Set \(s=c-a=b'\).
The exact factorization
\[
b^q=c^q-a^q=sT,\qquad
T=q a^{q-1}+\sum_{j=2}^q\binom qj a^{q-j}s^{j-1}
\]
proves \(b'\mid b^q\); exchanging \(a,b\) proves
\(a'\mid a^q\). Their greatest common divisor is one because it
divides both \(a^q\) and \(b^q\).

If \(p\mid s\), then \(p\mid b\) and \(p\nmid a\). Reduction
modulo \(p\) gives \(T\equiv q a^{q-1}\pmod p\).
For \(p\ne q\), this is nonzero. Taking valuations of
\(b^q=sT\) gives \(v_p(s)=qv_p(b)\). In the prime factorization
of \(s\), all exponents away from \(q\) are therefore multiples
of \(q\). Define
\[
b_0=\prod_{\substack{p\mid s\\p\ne q}}p^{v_p(b)},\qquad
\gamma=v_q(s).
\]
This gives the asserted factorization, uniqueness, divisibility
and coprimality with the complementary factor of \(b\). The same
argument gives \(a_0,\zeta\). Since \(a'\) and \(b'\) are coprime,
they cannot both contain \(q\), and their factors \(a_0,b_0\) are
coprime.

For \(1\le j<q\), the integer \(\binom qj\) is divisible by
\(q\): the numerator \(q!\) has exactly one factor \(q\), while
\(j!(q-j)!\) has none. Now suppose \(q\ge3\) and \(q\mid s\).
The first term of \(T\) has \(q\)-adic valuation one. For
\(2\le j<q\), the coefficient and \(s^{j-1}\) each contribute
a factor \(q\); the final term \(s^{q-1}\) is divisible by
\(q^2\) as well. Thus \(v_q(T)=1\), proving
\(\gamma=qv_q(b)-1\). This is the indicated instance of the
valuation identity stated in Pongsriiam, Lemma~2(i).
The argument for \(p=2\ne q\) above is valid too; it agrees with
part~(iii) of that lemma.

For \((a,b,c,q)=(3,4,5,2)\), one has \(b'=2\) and
\(\gamma=1\), while \(qv_q(b)-1=3\). This preserves the odd-prime
scope of the final formula.
\end{proof}

\chapter{Grothendieck's section functors and constructible descent}\label{ch:section-functors}
\noindent\textit{Methods: quotient modules of mixed relations, open gluing of section functors, normally flat infinitesimal neighborhoods, finite coefficient algebras, Artinian lifting, and compact constructible topologies.}

A family of sections carries the equations of its target together with the compatibility imposed by its source. For a finite source algebra those equations become coefficient equations over the base. Its nilpotent directions contribute to dimensions and lifting obstructions, while its open and closed factors separate the independent choices of a section. For a proper flat source, normally flat infinitesimal neighborhoods detect first order deformations and provide scheme neighborhoods of the section functor. This chapter develops those constructions and the maps that control their behavior. The final sections apply the same attention to finite expressions to constructible descent and to bounded Laurent units.

There are concrete links to Chapter~\ref{ch:regular}. The center equation \(Ho=e_0\) is a slice of a module-represented functor. The split quadratic algebra \(R[z]/(z^2-z)\) and the characteristic-five algebra of Example~\ref{rf:ex-period-small-rings} give, respectively, two length-one factors and one length-two factor in the dimension formula. Restriction to the split quadratic subscheme identifies an entire nonseparated section functor by explicit inverse maps. These relations will be proved where they are used.

\Needspace{5\baselineskip}
\paragraph{Source and mathematical credit.}\leavevmode\par
\begingroup\emergencystretch=2em
The source assertions are Grothendieck's Montpellier manuscript, cote~91, at the exact scans~cited below \citep{GrothCote91}. Scan numbers refer to the one-based PDF index. A running manuscript number, where given on these pages, is usually one less. The letter dated 11 September 1967 on scan~31 credits Matsumura for the automorphism functor of a proper scheme over a field and Murre's talk for an unramified separated representability step. These are historical attributions; their proofs are not repeated here. The modern closed-diagonal input is the relative morphism-space theorem of the Stacks Project, with its graph-to-Hilbert proof. EGA's constructibility definitions are credited to Grothendieck, with Jean Dieudonn\'e's collaboration \citep[\(0_{\mathrm{III}}\), 9.1.1--12]{EGAIII1}.\par
\endgroup

We give the module, separation, dimension, counting, constructibility, gluing and lifting arguments with their explicit maps. For Chapter~\ref{ch:regular}'s formulas we credit Grothendieck's manuscript, the compilation and the affine paper \citep{GrothCote78,Hua2026,RegularFigures2026}.

All rings are commutative with identity. The zero ring and empty schemes are permitted. For \(f:T\to S\), write \(T_B=B\times_ST\) and
\[
\mathcal R_f(X)(B)=\Hom_T(T_B,X).
\]
Representability of a restriction of scalars is always an explicit premise or a conclusion proved in the stated scope. The full section-scheme assertion in Section~\ref{rs:sec-separation} is proved with a separated target and the original normally flat closed-subscheme hypotheses. Its counterexample when separatedness is omitted is retained alongside the complete repaired theorem.

How much of a map can one recover from its restriction?
For the geometric origin of the next diagram, see
\S\ref{rs:prescribe}. For the existence of a lift with prescribed
restriction, see Proposition~\ref{rs:generic-lift}.
For a different use of sections, to impose conditions on a
base, go directly to \S\ref{rs:sub-flat}. There the section,
when it exists, is unique. The question is which changes of
base make it exist.

\section{Mixed relations and quadratic parameter schemes}

Let \(A\) be a ring. Consider the commutative diagram with exact rows
\[
\begin{array}{ccccccccc}
L&\xrightarrow{i}&M&\xrightarrow{j}&N&\longrightarrow&0\\
\alpha\uparrow&&\beta\uparrow&&\gamma\uparrow\\
0\longrightarrow L'&\xrightarrow{i'}&M'&\xrightarrow{j'}&N'&\longrightarrow&0,
\end{array}
\]
and maps \(\sigma:L\to J\), \(\pi':M'\to L'\) with \(\pi'i'=\id_{L'}\). Assume the combined map
\[
\delta=(i,\beta):L\oplus M'\twoheadrightarrow M
\]
is surjective. Thus \(\beta i'=i\alpha\) and \(j\beta=\gamma j'\). The arrows \(\alpha,\beta,\gamma\) need not be isomorphisms.

\begin{theorem}[The module of all compatibility relations]\label{rs:thm-mixed-relations}
Put
\[
K=\ker\delta,\qquad
\rho(l,m')=\sigma(l)+\sigma\alpha\pi'(m'),\qquad
Q=J/\rho(K),
\]
and let \(q:J\to Q\) be the quotient. For every \(A\)-module \(G\), the map \(a\mapsto aq\) is a natural bijection
\[
\Hom_A(Q,G)\longrightarrow
\left\{\lambda:J\to G:\exists\mu:M\to G,\
\mu i=\lambda\sigma,\ \mu\beta=\lambda\sigma\alpha\pi'\right\}.
\]
For each such \(\lambda\), the compatible \(\mu\) is unique. The separate relation modules satisfy
\[
R_1+R_2\subseteq\rho(K),\qquad
R_1=\sigma(\ker i),\quad R_2=\sigma\alpha\pi'(\ker\beta),
\]
and the canonical quotient \(J/(R_1+R_2)\to Q\) has kernel \(\rho(K)/(R_1+R_2)\). Formation of \(Q\) from this fixed presentation commutes with arbitrary scalar extension. Over a Noetherian ring, finite input modules give a finite and finitely presented \(Q\).
\end{theorem}
\sourcecredit{Grothendieck, cote~91, scans~23--25, especially the combined-map margin on p.~25 \citep{GrothCote91}. The margin supplies \(\delta\) and \(\rho\). We construct the full quotient and its explicit natural maps from this module diagram. The \hyperref[rs:graph-module]{graph calculation} below supplies the geometric reduction.}
\paragraph{Method provenance.}
The joint cokernel, the two tests below and the case of surjective
\(\alpha\) are in the Pro reading \citep[A11--13 and linear argument review]{IVPro91}.
See also \citep[SA03, part 3(a), \S2]{IVSA91},
\citep[P91.1]{IVDossier91} and the comparison of the two kernels
in \citep[SA03-K91-01]{IVOpus91}.
\begin{proof}\label{rs:thm-mixed-relations:proof}
For \(a:Q\to G\), put \(\lambda=aq\). Given \(m\in M\), choose \((l,m')\) with \(\delta(l,m')=m\), and define
\[
\mu_a(m)=a q\rho(l,m').
\]
Two choices differ by an element of \(K\), whose image under \(q\rho\) is zero. This proves independence. Adding or scaling preimages proves linearity. The preimages \((l,0)\) and \((0,m')\) give the two required equations.

Conversely, those equations imply \(\lambda\rho=\mu\delta\), so \(\lambda\) kills \(\rho(K)\). It factors uniquely as \(aq\), where \(a([z])=\lambda(z)\). These operations are inverse. The value of \(\mu\delta\) is prescribed, and \(\delta\) is surjective, proving uniqueness of \(\mu\). Postcomposition by any \(G\to G'\) commutes with both formulas, proving naturality.

The inclusions \((\ker i,0)\subseteq K\) and \((0,\ker\beta)\subseteq K\) give \(R_1+R_2\subseteq\rho(K)\); the quotient and its displayed kernel follow. For a flat map \(A\to B\), tensoring
\[
0\longrightarrow K\longrightarrow L\oplus M'\xrightarrow{\delta}M\longrightarrow0
\]
identifies \(K\otimes_AB\) with \(\ker\delta_B\). Exactness also identifies \(\rho(K)\otimes_AB\) with \(\rho_B(\ker\delta_B)\). Therefore
\[
Q\otimes_AB\xrightarrow{\sim}J_B/\rho_B(\ker\delta_B),
\qquad [z]\otimes b\longmapsto[z\otimes b].
\]
For arbitrary \(A\to B\), use the presentation
\[
  J/\rho(K)\ \xrightarrow{\ \sim\ }\
  \operatorname{coker}\bigl(L\oplus M'
      \xrightarrow{(\delta,-\rho)}M\oplus J\bigr),
  \qquad [z]\longmapsto[(0,z)].
\]
Indeed, surjectivity of \(\delta\) eliminates the first coordinate
and the relations left on the second are exactly \(\rho(K)\).
Tensoring preserves the cokernel and the surjectivity of \(\delta\).
This also proves the formula over \(B\), even if the original
kernel no longer embeds after tensoring. Over Noetherian \(A\),
submodules and quotients of the finite input modules are finite,
and finite modules are finitely presented.
\end{proof}

\begin{example}[A relation invisible to the two separate kernels]\label{rs:ex-mixed-relations}
Over a field \(k\), take
\[
\begin{gathered}
L=M=J=k,\quad i=\sigma=\id,\quad N=0,\\
L'=0,\quad M'=N'=k,\quad i'=0,\quad j'=\id,
\end{gathered}
\]
and \(\alpha=\gamma=\pi'=0\), \(\beta=\id\). Every displayed diagram condition holds, but \(R_1=R_2=0\) and \(Q=0\). In the subclass where \(\alpha\) is surjective, the exact equality is instead \(\rho(K)=R_1+R_2\).
\end{example}
\sourcecredit{Control for the module formula on cote~91, scans~24--25 \citep{GrothCote91}; the surjective-\(\alpha\) computation records the precise scope in which the smaller quotient agrees. No realization of every abstract module diagram by the earlier deformation construction is asserted.}
\paragraph{Method provenance.}
We test the mixed relations identified in\linebreak Grothendieck's margin, scan~25 \citep{GrothCote91}. The surjective-\(\alpha\) computation proves the precise relation between the two quotients for the displayed module diagram.
\begin{proof}\label{rs:ex-mixed-relations:proof}
First, the cokernel of \(\rho\) alone, a possible reading
of the margin on scan~25, would lose the unknown \(\mu\).
Set all primed terms to zero and keep \(i=\sigma=\id_k\).
Then \(\rho=\delta=\id_k\) and any \(\lambda=\mu\) works,
although \(\operatorname{coker}\rho=0\).

In the displayed example the maps give \(\delta(l,m')=l+m'\), \(K=\{(a,-a):a\in k\}\), and \(\rho(l,m')=l\). Thus \(\rho(K)=k\), while both separate kernels vanish. For \(G=k\) and \(\lambda=\id\), the first compatibility equation forces \(\mu=\id\), and the second forces \(\mu=0\). This verifies failure of the smaller quotient in the complete module domain.

For the stated subclass, take \((l,m')\in K\) and choose \(a'\in L'\) with \(\alpha(a')=l\). Then
\[
\beta(i'a'+m')=i\alpha(a')+\beta(m')=0,\qquad
\rho(l,m')=\sigma\alpha\pi'(i'a'+m')\in R_2.
\]
The reverse inclusion follows from Theorem~\ref{rs:thm-mixed-relations}. This proves the asserted equality without assigning surjectivity to an arrow in the original diagram.
\end{proof}

\begin{proposition}[The center and realization functors of Chapter~\ref{ch:regular}]\label{rs:prop-quadratic-parameters}
Let \(R\) be the parameter ring of Proposition~\ref{rf:prop-ring-pinned}, let \(m\geq1\), and let \(H\) be the polar matrix of Proposition~\ref{rf:prop-ring-invariant-quadric}. Define
\[
J=Re_*\oplus\bigoplus_{j=0}^{m-1}Re_j,\qquad
r_i=\sum_{j=0}^{m-1}H_{ij}e_j-\delta_{i0}e_*,
\qquad Q=J/\sum_iRr_i.
\]
For every \(R\)-algebra \(B\), the maps
\[
\begin{gathered}
\{a\in\Hom_R(Q,B):a([e_*])=1\}
\longleftrightarrow\{o\in B^m:H_Bo=e_0\},\\
a\longmapsto(a([e_j]))_j
\end{gathered}
\]
are natural inverse maps to the center functor of Proposition~\ref{rf:prop-ring-quadric-loci}.

For a finite face poset \(\Phi\), the realization scheme \(U_\Phi\) of Proposition~\ref{rf:prop-ring-faithful-open} is also exactly a section functor. For every scheme \(B/\mathbf Z\), the inverse maps are
\[
\Hom_B(B,U_\Phi\times_{\mathbf Z}B)
\longleftrightarrow\Hom_{\mathbf Z}(B,U_\Phi),\quad
s\longmapsto\operatorname{pr}_{U_\Phi}s,\quad a\longmapsto(a,\id_B).
\]
Its diagonal is the closed subscheme obtained by equating the parameter generators in the two factors.
\end{proposition}
\sourcecredit{The explicit center and finite-incidence parameter schemes are those of Propositions~\ref{rf:prop-ring-pinned}, \ref{rf:prop-ring-faithful-open}, \ref{rf:prop-ring-invariant-quadric}, and \ref{rf:prop-ring-quadric-loci}, with the sources cited there for the manuscript, the compilation and the expanded paper. We give the quotient-module specialization and both section maps for these parameter schemes.}
\paragraph{Method provenance.}
This proof applies the preceding quotient construction to the center equations of Propositions~\ref{rf:prop-ring-invariant-quadric} and \ref{rf:prop-ring-quadric-loci}. The realization part follows the explicit parameter scheme of Proposition~\ref{rf:prop-ring-faithful-open}. Their human-source and earlier-paper credits remain attached to those precise formulas; the new comparison is the written pair of inverse maps.
\begin{proof}\label{rs:prop-quadratic-parameters:proof}
Apply Theorem~\ref{rs:thm-mixed-relations} with \(L=J\), \(M=J/\sum_iRr_i\), \(i\) the quotient, \(\sigma=\id\), \(N=0\), and every primed module zero. Then \(\delta=i\), \(\rho(l,0)=l\), and the resulting module is the displayed \(Q\). Given \(o\), define \(\lambda(e_*)=1\), \(\lambda(e_j)=o_j\). The equations \(H_Bo=e_0\) say exactly that \(\lambda(r_i)=0\), so \(\lambda\) factors uniquely through \(Q\). This is inverse to evaluation on the classes of the basis vectors, and both formulas commute with \(B\to B'\). The cited center proposition identifies these equations with the expansion of the invariant quadratic polynomial at its center.

The section maps in the statement are inverse by the two projections of a fiber product. For the diagonal, use the affine scheme \(X_\tau\) with generators \(\alpha_0,\ldots,\alpha_{m-2}\). Its diagonal is cut out by
\[
\alpha_j\otimes1-1\otimes\alpha_j=0\qquad(0\leq j\leq m-2).
\]
Pull this closed subscheme back to \(U_\Phi\times U_\Phi\). Equality of the maps to \(X_\tau\) is equality of their generator images. Since \(U_\Phi\to X_\tau\) is the composite of an open immersion into a closed subscheme and that closed immersion, it is a monomorphism; equality there is equality in \(U_\Phi\). This is its diagonal, including the empty generator list at \(m=1\). Finiteness of \(\Phi\) is retained throughout.
\end{proof}
 
\section{Constructing a section scheme by open gluing}

\begin{lemma}[Fibers and open factorization loci]\label{rs:lem-section-fibres-opens}
Composition with \(g:X\to Y\) gives \(\mathcal R_f(g)\). For an \(S\)-scheme \(B\) and \(a:T_B\to Y\), put \(Z=T_B\times_YX\). The fiber functor over \(a\) is naturally \(\mathcal R_{T_B/B}(Z)\).

For finite \(f\), an open \(U\subseteq X\), and \(a:T_B\to X\), the pullback of \(\mathcal R_f(U)\to\mathcal R_f(X)\) is represented by the open subscheme
\[
B_U=B\setminus q\bigl(T_B\setminus a^{-1}(U)\bigr),\qquad q:T_B\to B.
\]
This formula represents the factorization locus after every base change.
\end{lemma}
\sourcecredit{The fiber and open-locus constructions occur in Grothendieck's restriction-of-scalars discussion, cote~91, scans~40--42 and 50--53 \citep{GrothCote91}. The proof gives the exact natural maps and retains finiteness without local freeness for the open locus.}
\paragraph{Method provenance.}
We use fiber products and finite closed images to implement the restriction constructions in Grothendieck's scans~40--42 and 50--53 \citep{GrothCote91}. We prove the every-base-change assertion through the explicit fiber-emptiness condition.
\begin{proof}\label{rs:lem-section-fibres-opens:proof}
For a \(B\)-scheme \(B'\), a lift \(x:T_{B'}\to X\) with \(gx=a_{B'}\) gives the section \((\id_{T_{B'}},x)\) into \(Z_{B'}\); projection to \(X\) is its inverse. These formulas commute with \(B''\to B'\).

For the second assertion, put the reduced induced closed structure on \(C=T_B\setminus a^{-1}(U)\). Its map to \(B\) is finite and closed. A point \(b\) lies in \(B_U\) exactly when \(C_b\) is empty. The fiber \(C_b\) is a finite scheme over \(\kappa(b)\); its algebra becomes zero after a field extension exactly when it was zero, because that extension is faithfully flat. Therefore \(C\times_BB'\) is empty exactly when the image of \(B'\to B\) is contained in \(B_U\). This is exactly the condition that \(a_{B'}\) factor through \(U\), and such an open factorization is unique. It proves the universal property for every \(B'\).
\end{proof}

\begin{theorem}[Gluing the representing charts]\label{rs:thm-open-gluing}
Let \(f:T\to S\), let \(U_i\subseteq X\) be opens, and put \(F=\mathcal R_f(X)\), \(F_i=\mathcal R_f(U_i)\). Assume \(F_i\) is represented by \(H_i\), every \(F_i\to F\) is representable by open immersions, and every \(a\in F(B)\) belongs locally on a Zariski cover of \(B\) to some \(F_i\). The open fiber products give gluing data for the \(H_i\). The glued scheme \(H\) has an evaluation \(e:H\times_ST\to X\), and the exact natural bijection is
\[
\Hom_S(B,H)\xrightarrow{\sim}F(B),\qquad
h\longmapsto e\circ(h\times\id_T).
\]
\end{theorem}
\sourcecredit{Grothendieck's Proposition 2 bis, cote~91, scans~40--42, constructs \(H\) and this evaluation; the isolated word naming \(T\) in the representing sentence is tested by these maps \citep{GrothCote91}. The open representability method is classical \citep[Tag~01JJ]{Stacks}.}
\paragraph{Method provenance.}
We use the classical open-gluing method, whose complete general statement and proof are Stacks Tag~01JJ \citep{Stacks}; Grothendieck applies this method on scans~40--42 \citep{GrothCote91}. We give the overlap and universal-family maps and write both inverses explicitly.
\begin{proof}\label{rs:thm-open-gluing:proof}
The functor \(F\) is a Zariski sheaf because a cover of \(B\) pulls back to an open cover of \(T_B\), on which morphisms to \(X\) glue uniquely. Each \(F_i\to F\) is a monomorphism. The functor \(F_i\times_FF_j\) is the section functor for \(U_i\cap U_j\), and it has open representatives \(H_{ij}\subseteq H_i\) and \(H_{ji}\subseteq H_j\). Their canonical isomorphism \(\theta_{ij}\) represents the identity of this common functor. On triple intersections,
\[
\theta_{ij}^{-1}(H_{ji}\cap H_{jk})=H_{ij}\cap H_{ik},\qquad
\theta_{jk}\theta_{ij}=\theta_{ik}.
\]
Both assertions identify the same triple fiber product. Scheme gluing therefore gives \(H\), covered by the \(H_i\), with compatible structure maps to \(S\).

The identity of \(H_i\) represents \(e_i:H_i\times_ST\to U_i\to X\). Their agreement on each \(H_{ij}\times_ST\) is the defining equality in the fiber product, so they glue to \(e\).

For the inverse bijection, take \(a\in F(B)\) and a cover \(B=\bigcup B_\lambda\) on which it belongs to \(F_{i_\lambda}\). Let \(h_\lambda:B_\lambda\to H_{i_\lambda}\) be its unique representing map. On an overlap, the pair of maps factors through \(H_{i_\lambda i_\mu}\), since its two sections in \(X\) agree. Their maps to \(H\) coincide and glue uniquely to \(h:B\to H\). A common refinement proves independence of the cover. Evaluating \(h\) recovers \(a\) locally and hence globally. Starting with \(h\), its pullback of the chart cover of \(H\) recovers its own restrictions, so the inverse construction returns \(h\). Finally
\[
e\circ((h\circ q)\times\id_T)
=e\circ(h\times\id_T)\circ(q\times\id_T)
\]
for every \(q:B'\to B\); the inverse construction pulls back along the same cover. This proves naturality of both inverse maps.
\end{proof}

\begin{proposition}[The finite-field cover criterion]\label{rs:prop-finite-field-cover}
Let \(f:T\to S\) be finite, and suppose \(X/T\) is locally of finite type. Retain representability of every \(F_i=\mathcal R_f(U_i)\). Assume that, for every \(s\in S\), every finite field extension \(k'/\kappa(s)\), and every \(T\)-map \(T\times_S\Spec k'\to X\), the image is contained in some \(U_i\). Then all the open-cover hypotheses of Theorem~\ref{rs:thm-open-gluing} hold. Its proof uses only that each \(X_s\) is locally of finite type over \(\kappa(s)\); it needs neither local freeness of \(f\) nor additional local finite presentation of \(X/T\).
\end{proposition}
\sourcecredit{The finite-extension image condition is the geometric hypothesis surrounding Proposition 2 bis, cote~91, scans~40--42 \citep{GrothCote91}. The stated finite and locally finite type scope is established by the explicit coefficient argument below.}
\paragraph{Method provenance.}
We descend the finite coefficient data using Zariski's lemma, in Stacks Tag~00FS, Theorem~10.34.1(1) \citep{Stacks}; the source cover condition is on Grothendieck's scans~40--42 \citep{GrothCote91}. We retain all idempotent and algebra relations in the descent, which establishes the stated fiberwise finite-type scope.
\begin{proof}\label{rs:prop-finite-field-cover:proof}
Representable openness follows from Lemma~\ref{rs:lem-section-fibres-opens}. To prove that the resulting opens cover, fix \(s\), put \(k=\kappa(s)\), and write \(T_s=\Spec D\), with \(D\) a finite-dimensional \(k\)-algebra. Take any extension \(K/k\) and any \(T_s\)-map \(a_K:\Spec(D\otimes_kK)\to X_s\).

The Artinian algebra \(D_K\) has orthogonal idempotents \(e_1,\ldots,e_r\) summing to one whose factors are local. Each factor has one point, so its map factors through an affine neighborhood \(W_j=\Spec A_j\) of that point's image, with \(A_j\) finitely generated over \(k\). Fix a \(k\)-basis of \(D\). The coefficients of the \(e_j\) and of the images of finitely many algebra generators of the \(A_j\) lie in a finitely generated \(k\)-subalgebra \(C\subseteq K\). The map
\[
D\otimes_kC\longrightarrow D\otimes_kK
\]
is injective. Hence all the idempotent identities, every relation among the chosen generator images, and compatibility with the \(D\)-algebra structures already hold over \(C\). They give maps \(A_j\to e_j(D\otimes_kC)\), which glue on disjoint clopen pieces to
\[
a_C:T_s\times_k\Spec C\longrightarrow X_s.
\]
Its base change is \(a_K\). For \(D=0\), choose \(C=k\) and the unique empty-source map.

Let \(O_i\subseteq\Spec C\) be the open factorization loci supplied by the preceding lemma. Every closed point \(c\) has \(\kappa(c)/k\) finite, by Zariski's lemma, so the hypothesis puts \(c\) in some \(O_i\). A nonempty closed complement would contain a maximal ideal and hence a closed point. Thus the \(O_i\) cover \(\Spec C\). The point induced by \(C\to K\) lies in one, proving that \(a_K\) factors through that \(U_i\).

For \(a:T_B\to X\) and \(b\in B\), apply this result to \(K=\kappa(b)\) and its image \(s\). The fiber map lands in some \(U_i\), so \(b\) lies in its open factorization locus. Those opens cover \(B\). Empty fibers satisfy the same conclusion: their unique map has empty image, and the stated image condition provides an index. The proof used local finite type only on \(X_s\); finite \(T_s/k\) and locally finite type \(X/T\) supply exactly that property.
\end{proof}

\begin{example}[The finite-field test needs target finiteness]\label{rs:ex-field-test-finiteness}
For \(S=T=\Spec k\), \(f=\id\),
\[
X=\Spec k\sqcup\Spec k(t),\qquad U=\Spec k,
\]
every finite-field-valued point over \(k\) lands in \(U\). Both section functors are represented, but \(\mathcal R_f(U)\) does not cover \(\mathcal R_f(X)\).
\end{example}
\sourcecredit{We test deletion of the target finiteness in Proposition~\ref{rs:prop-finite-field-cover}, while retaining its finite-source hypothesis.}
\paragraph{Method provenance.}
We use the elementary obstruction to mapping \(k(t)\) into a finite extension and the field-algebra finiteness statement of Stacks Tag~00FS \citep{Stacks}. The actual identity-source representing maps identify the failed cover.
\begin{proof}\label{rs:ex-field-test-finiteness:proof}
A homomorphism \(k(t)\to L\) for finite \(L/k\) would send \(t\) to an algebraic element. A nonzero polynomial in \(t\) would then map to zero despite being invertible in \(k(t)\), an impossibility. Thus every \(\Spec L\to X\) lands in \(U\). The section functors for the identity source are \(X\) and \(U\) themselves. The identity point of the second summand on the test scheme \(\Spec k(t)\) cannot locally factor through the first: that test scheme has one point. Finally \(k(t)\) is not finitely generated as a \(k\)-algebra by Zariski's lemma, so the failed finiteness is explicit.
\end{proof}

\section{Separation and full section-scheme representability}\label{rs:sec-separation}

The assertion on scan~26 has a proper, flat, finitely presented \(X\to S\), a locally finitely presented \(P\to X\), and finitely many closed subschemes \(Z_i\subseteq X\), each flat and finitely presented over \(S\). Its additional conditions are that each \(\mathcal R_{Z_i/S}(P\times_XZ_i)\) be represented, that \(X\) be normally flat along each \(Z_i\), and that every associated point of each geometric fiber \(X_{\bar s}\) have closure meeting \(\bigcup_i(Z_i)_{\bar s}\). Normal flatness here means flatness over \(\mathcal O_{Z_i}\) of the associated graded algebra of the defining ideal. There is no assumption there that \(Z_i/S\) be finite. Write
\[
\mathcal H(B)=\Hom_{X_B}(X_B,P_B).
\]
The source concludes that \(\mathcal H\) is a separated scheme locally of finite presentation. The following counterexample tests separatedness with all the listed premises retained.

\begin{example}[The doubled origin as a section scheme]\label{rs:ex-nonseparated-sections}
Take \(S=X=Z_1=\Spec k\), and let \(P\) be obtained by gluing two affine lines by the identity off their origins. All the preceding premises hold and \(\mathcal H\) is represented by \(P\), which is not separated over \(k\).
\end{example}
\sourcecredit{The missing-separation issue is at cote~91, scan~26; the letter on p.~31 explicitly assumes a separated target \citep{GrothCote91}. The complete doubled-origin control retains the normal-flatness and associated-point premises.}
\paragraph{Method provenance.}
We use a doubled-origin construction. We verify every premise on Grothendieck's scan~26 and the exact diagonal pullback, against the separated-target wording of the letter on p.~31 \citep{GrothCote91}. 
\begin{proof}\label{rs:ex-nonseparated-sections:proof}
For every \(k\)-scheme \(B\), the inverse maps are \(a\mapsto(a,\id_B)\) and projection from a section \(B\to P\times_kB\) to \(P\). Hence \(\mathcal H\cong P\) naturally. The same \(P\) represents the restriction on \(Z_1\). The ideal of \(Z_1=X\) is zero, whose associated graded is \(\mathcal O_X\) in degree zero and is flat. The sole associated point lies in \(Z_1\), and the identity \(X\to S\) is proper, flat, and finitely presented. The two affine charts show that \(P\to X\) is locally finitely presented.

Let \(a_0,a_1:\mathbf A^1_k\to P\) be the chart maps. Pullback of \(\Delta_{P/k}\) along \((a_0,a_1)\) is \(\mathbf G_m\hookrightarrow\mathbf A^1_k\). Its image is dense and proper, so this is not a closed immersion. A closed diagonal would have a closed-immersion pullback. This proves the failure.
\end{proof}

\begin{proposition}[A closed diagonal for separated targets]\label{rs:prop-closed-diagonal}
Let \(X\to S\) be proper, flat, and finitely presented, and let \(P\to X\) be separated and locally finitely presented. The functor \(\mathcal H\) has a diagonal represented by closed immersions. This assertion does not presuppose scheme representability of \(\mathcal H\).
\end{proposition}
\sourcecredit{The separated-target repair follows the scope of the letter on cote~91, scan~31. Its precise modern input is the closed diagonal of the relative morphism space with proper flat finitely presented source and separated finitely presented target \citep[Tags~0DPL and 0DPM]{Stacks}. The graph-to-Hilbert theorem underlying that input remains credited classical input.}
\paragraph{Method provenance.}
This repair builds on the relative morphism-space theorem and its closed-diagonal proof, Stacks Tags~0DPL and 0DPM \citep{Stacks}. The proof explicitly transports the two given sections to a finite affine target neighborhood and pulls back that diagonal. Its use of the Hilbert-space argument remains credited to those published results.
\begin{proof}\label{rs:prop-closed-diagonal:proof}
Take an affine \(B\to S\) and two sections \(a,b:X_B\to P_B\). The source is quasi-compact, so the two images are contained in an open \(V\subseteq P_B\) that is a finite union of affine opens. The morphism \(P_B\to B\) is separated and locally finitely presented, by composition. Thus \(V\to B\) is quasi-compact, separated, and locally finitely presented, hence finitely presented.

The cited theorem applies to \(M=\operatorname{Mor}_B(X_B,V)\): it is an algebraic space and its diagonal is a closed immersion. The pair \((a,b)\) induces \(c:B\to M\times_BM\). Put
\[
E=B\times_{c,\,M\times_BM}M,
\]
using the diagonal of \(M\). Then \(E\) is a closed subscheme of \(B\). For every \(B'\to B\), factorization through \(E\) is exactly equality \(a_{B'}=b_{B'}\) in \(V\), hence in \(P\). This identifies \(E\) with the pullback of \(\Delta_{\mathcal H}\). On overlaps of affine test schemes the same intrinsic equality condition gives the same representing closed subscheme. They glue, proving the assertion for arbitrary tests.
\end{proof}

\subsection{Section schemes from normally flat closed subschemes}

\paragraph{Method and source provenance.}
We prove the separated version of Grothendieck's cote~91
statement on scan~26 (handwritten page 25). We use the
unramified-restriction approach discussed on scans~17--25 and in the
letter of 11 September 1967 on scan~31, together with the precisely
scoped published results listed below. We give the affine
graph-neighborhood construction and all restriction and tangent maps.

% Author: GPT-6 Astra (OpenAI), ChatGPT Pro mode.
%
%

\begin{theorem}[Section-scheme representability]\label{rs:thm-section-scheme}

Let \(S\) be a scheme. Fix a proper, flat, finitely presented morphism \(f:X\to S\), a separated morphism \(p:P\to X\) locally of finite presentation, and a finite collection of closed subschemes \(j_i:Z_i\hookrightarrow X\). Each composite \(Z_i\to S\) is flat and finitely presented. The collection is finite; the morphisms \(Z_i\to S\) can have positive-dimensional fibers.

For every \(S\)-scheme \(T\), put
\[
H(T)=\operatorname{Hom}_{X_T}(X_T,P_T),
\qquad
H_{i,0}(T)=\operatorname{Hom}_{X_T}(Z_{i,T},P_T).
\]
Here \(X_T=X\times_S T\), \(P_T=P\times_S T\), and the structure map from \(Z_{i,T}\) to \(X_T\) is the base change of \(j_i\). All pullbacks of sections in these functors are the ordinary base changes of the displayed morphisms.

The hypotheses are:

\begin{itemize}
\item Each \(H_{i,0}\) is represented by a scheme over \(S\).
\item For the ideal \(\mathcal I_i\subset\mathcal O_X\) defining \(Z_i\), the graded module
\[
  \operatorname{gr}_{\mathcal I_i}(\mathcal O_X)
  =\bigoplus_{a\geq0}\mathcal I_i^a/\mathcal I_i^{a+1}
  \]
  is flat over \(\mathcal O_{Z_i}\). This is the normal-flatness convention used here.
\item For every geometric point \(\bar s:\operatorname{Spec}k\to S\), with \(k\) algebraically closed, and every
  \(\xi\in\operatorname{Ass}(\mathcal O_{X_{\bar s}})\), there is an index \(i\) with
\[
  \overline{\{\xi\}}\cap |Z_{i,\bar s}|\ne\varnothing.
  \]

\end{itemize}
The functor \(H\) is represented by a scheme locally of finite presentation and separated over \(S\).

\end{theorem}

\paragraph{Published inputs and exact scopes.}

The original cote~91 scan, scan~26, handwritten page 25, is the source statement under investigation. scans~17–25 contain the preceding discussion of an unramified restriction morphism and its deformation calculations. scans~27–29 give subsequent corollaries. The typed letter on scan~31, dated 11 September 1967, refers to Murre's representability theorem for the unramified restriction morphism.

The present proof uses the following established results with these precise scopes.

\textbf{Module Hom theorem.} For a finitely presented morphism \(a:W\to T\) of algebraic spaces, a quasi-coherent \(\mathcal O_W\)-module \(\mathcal F\), and a finitely presented quasi-coherent \(\mathcal O_W\)-module \(\mathcal G\) that is flat over \(T\) and has support proper over \(T\), the functor
\[
B\longmapsto
\operatorname{Hom}_{\mathcal O_{W_B}}(\mathcal F_B,\mathcal G_B)
\]
is an algebraic space affine over \(T\). Finite presentation of \(\mathcal F\) also gives finite presentation over \(T\). We use the affine conclusion for arbitrary quasi-coherent \(\mathcal F\), with \(T\) a scheme and \(\mathcal G=\mathcal O_W\). Source: Stacks Project, Situation 99.3.1 and Proposition 99.3.10, tags \href{https://stacks.math.columbia.edu/tag/08JT}{08JT} and \href{https://stacks.math.columbia.edu/tag/08K6}{08K6}.

\textbf{Algebraicity of morphisms.} For algebraic spaces \(W\to T\) and \(Y\to T\), with \(W\to T\) proper, flat, and finitely presented, and \(Y\to T\) separated and finitely presented, the functor
\[
B\longmapsto\operatorname{Hom}_B(W_B,Y_B)
\]
is an algebraic space locally of finite presentation over \(T\). Source: Stacks Project, Proposition 99.12.3, tag \href{https://stacks.math.columbia.edu/tag/0D1C}{0D1C}. Its graph construction is described in Lemma 99.12.2, tag \href{https://stacks.math.columbia.edu/tag/0D1B}{0D1B}. The extension from finitely presented targets to the locally finitely presented target in this problem is proved below.

\textbf{Separated locally quasi-finite spaces.} A separated, locally quasi-finite morphism \(V\to Y\) of algebraic spaces, with \(Y\) a scheme, has \(V\) represented by a scheme. No quasi-compactness assumption on \(V\to Y\) is imposed. Source: Stacks Project, Proposition 67.50.2, tag \href{https://stacks.math.columbia.edu/tag/03XX}{03XX}.

\textbf{Unramified locus.} For a morphism \(V\to Y\) of algebraic spaces over \(T\), with \(V\to T\) locally of finite type, the unramified locus is an open subspace of \(V\); its formation commutes with arbitrary change of \(T\). Unramified morphisms are locally quasi-finite. Source: Stacks Project, Lemmas 67.38.10 and 67.38.7, tags \href{https://stacks.math.columbia.edu/tag/05W2}{05W2} and \href{https://stacks.math.columbia.edu/tag/03ZG}{03ZG}.

\textbf{Nilpotent affineness.} A scheme containing an affine closed subscheme defined by a nilpotent quasi-coherent ideal is affine. Source: EGA~I, Proposition~5.1.9 \citep{EGAI}. The proof uses the finite filtration by powers of the ideal and vanishing of higher cohomology on the affine closed subscheme. The same result is recorded in Stacks Project, tag \href{https://stacks.math.columbia.edu/tag/06AD}{06AD}.

\textbf{Finiteness on a proper fiber.} For a proper morphism to a locally noetherian scheme, the higher direct images of a coherent module are coherent. We use its degree-zero case over the field \(k\). Source: EGA~III, Theorem~3.2.1 \citep{EGAIII1}.

We use the normal-flatness definition of EGA~IV, Proposition~11.3.4 \citep{EGAIV3}. EGA~III, Corollary~7.7.8, includes a locally Noetherian base and a presentation of the first argument of Hom by two finite locally free modules \citep[7.7.8--9]{IVEGAIII2}. The full module Hom theorem above supplies the precise arbitrary-base result used here.

Murre's original Exposé~294 states its main criterion over a locally Noetherian base \citep[pp.~243, 246]{Murre294}. We invoke the listed algebraic-space theorems with their stated arbitrary-base scopes.

\begin{lemma}[Affine sections over a proper flat source]\label{rs:lem-proper-affine-sections}

Let \(W\to T\) be a proper, flat, finitely presented morphism of schemes, and let \(Q\to W\) be affine. The functor \(B\mapsto\operatorname{Hom}_{W_B}(W_B,Q_B)\) is represented by an affine \(T\)-scheme.

\end{lemma}

\paragraph{Method provenance.}
The method uses the affine module-Hom theorem in Stacks Situation~99.3.1 and Proposition~99.3.10, Tags~08JT and 08K6 \citep{Stacks}. The multiplication and unit defects are written as actual natural morphisms and cut out their zero fiber. The theorem is used for affineness with arbitrary quasi-coherent source modules, without importing an unstated finite-presentation conclusion.
\begin{proof}\label{rs:lem-proper-affine-sections:proof}

Fix a proper, flat, finitely presented morphism \(a:W\to T\), where \(T\) is a scheme. For a quasi-coherent \(\mathcal O_W\)-module \(\mathcal M\), write \(V_{\mathcal M}\) for the affine \(T\)-scheme supplied by the module Hom theorem:
\[
V_{\mathcal M}(B)=
\operatorname{Hom}_{\mathcal O_{W_B}}
  (\mathcal M_B,\mathcal O_{W_B}).
\]
The theorem applies because \(\mathcal O_W\) is finitely presented as its own module, is flat over \(T\), and has support \(W\), proper over \(T\).

Let \(Q=\operatorname{Spec}_W\mathcal A\) be any affine \(W\)-scheme, with \(\mathcal A\) a quasi-coherent commutative unital \(\mathcal O_W\)-algebra. An element of \(V_{\mathcal A}(B)\) is a linear map
\(\lambda:\mathcal A_B\to\mathcal O_{W_B}\).
Its multiplication defect and unit defect are
\[
\lambda\circ m_{\mathcal A}
-m_{\mathcal O}\circ(\lambda\otimes\lambda):
\mathcal A_B\otimes_{\mathcal O_{W_B}}\mathcal A_B
\longrightarrow\mathcal O_{W_B},
\]
\[
\lambda\circ e_{\mathcal A}
-\operatorname{id}_{\mathcal O_{W_B}}:
\mathcal O_{W_B}\longrightarrow\mathcal O_{W_B}.
\]
These expressions commute with every base change \(B'\to B\). Yoneda therefore gives a morphism of affine \(T\)-schemes
\[
d:V_{\mathcal A}\longrightarrow
V_{\mathcal A\otimes\mathcal A}\times_T V_{\mathcal O_W}.
\]
Let \(z:T\to V_{\mathcal A\otimes\mathcal A}\times_T V_{\mathcal O_W}\) denote the pair of zero maps. The fiber product
\[
R(Q/W/T)=
V_{\mathcal A}\times_{\,d,\,
V_{\mathcal A\otimes\mathcal A}\times_T V_{\mathcal O_W},\,z}T
\]
is affine over \(T\). Its \(B\)-points are exactly the unital algebra maps
\(\mathcal A_B\to\mathcal O_{W_B}\), which correspond by relative spectrum to the sections \(W_B\to Q_B\) over \(W_B\).

This constructs the natural bijection
\[
\operatorname{Hom}_T(B,R(Q/W/T))
\ \xrightarrow{\sim}\
\operatorname{Hom}_{W_B}(W_B,Q_B)
\]
for every \(T\)-scheme \(B\). The source \(W\to T\) has only the proper-flat-finite-presentation hypotheses. Its relative dimension is unrestricted.

\end{proof}

\begin{lemma}[Restriction across a nilpotent thickening]\label{rs:lem-nilpotent-section-restriction}

Let \(W_0\hookrightarrow W\) be a closed immersion defined by an ideal \(\mathcal J\) with \(\mathcal J^e=0\) for one positive integer \(e\), with \(W_0\to T\) and \(W\to T\) proper, flat, and finitely presented. Let \(Y\to W\) be separated. For each fixed section \(u_0\) on \(W_0\), the functor of sections on \(W\) restricting to \(u_0\) is represented by an affine \(T\)-scheme.

\end{lemma}

\paragraph{Method provenance.}
The graph-neighborhood construction was written before peer-proof comparison, using nilpotent affineness, EGA~I, Proposition~5.1.9 \citep{EGAI}, and the preceding module-Hom construction. The same affineness theorem is Stacks Tag~06AD \citep{Stacks}. The final restriction fiber is imposed explicitly; the graph neighborhood alone does not impose the prescribed section.
\begin{proof}\label{rs:lem-nilpotent-section-restriction:proof}

Fix a closed immersion \(j:W_0\hookrightarrow W\) with ideal \(\mathcal J\) and a positive integer \(e\) satisfying \(\mathcal J^e=0\). Both \(W_0\to T\) and \(W\to T\) are proper, flat, and finitely presented. Fix a separated morphism \(q:Y\to W\) and a section
\[
u_0:W_0\longrightarrow Y\times_W W_0.
\]
We construct the functor of lifts of this fixed section.

The composite \(i_0:W_0\to Y\) is a closed immersion: the section into \(Y\times_W W_0\) is closed because \(q\) is separated, and \(Y\times_W W_0\to Y\) is the base change of the closed immersion \(j\). Let \(\mathcal K\) be the ideal of \(i_0\), and put
\[
Q=V(\mathcal K^e)\subset Y.
\]
For each affine open \(U\subset W\), the scheme \(Q_U\) contains \((W_0)_U\) as a closed subscheme defined by a nilpotent ideal. The latter is affine because it is closed in \(U\). Nilpotent affineness proves that \(Q_U\) is affine. Thus the actual morphism \(Q\to W\) is affine.

Let \(B\to T\) be arbitrary, and let \(u:W_B\to Y_B\) restrict to \(u_{0,B}\). The pullback of \(\mathcal K\) under \(u\) has image in the ideal defining \((W_0)_B\) in \(W_B\). That ideal has \(e\)-th power zero. Consequently \(u\) annihilates \(\mathcal K^e\), giving a unique factorization through the closed immersion \(Q_B\hookrightarrow Y_B\).

Define the affine \(T\)-schemes
\[
A=R(Q/W/T),\qquad
D=R((Q\times_W W_0)/W_0/T).
\]
Restriction of sections gives a morphism \(\rho:A\to D\). The section \(u_0\), regarded as a section into \(Q\times_W W_0\), gives a morphism \(a_0:T\to D\). Then
\[
L(u_0)=A\times_{\rho,D,a_0}T
\]
is affine over \(T\), and the factorization above gives the natural bijection
\[
\operatorname{Hom}_T(B,L(u_0))
\ \xrightarrow{\sim}\
\left\{
u:W_B\to Y_B\ \text{over }W_B
\ \middle|\
u|_{(W_0)_B}=u_{0,B}
\right\}.
\]

The fiber condition in this construction is essential: a section into \(Q_B\) need not itself restrict to \(u_{0,B}\). The fiber product imposes precisely that restriction. This supplies an explicit affine representative for every base change of the restriction morphism of section functors.

\end{proof}

\begin{lemma}[The ambient section space]\label{rs:lem-section-algebraic-space}

Retain the morphisms \(X\to S\) and \(P\to X\) in Theorem~\ref{rs:thm-section-scheme}. For every proper, flat, finitely presented \(S\)-scheme \(W\) with a fixed map \(W\to X\), the functor \(T\mapsto\operatorname{Hom}_{X_T}(W_T,P_T)\) is a separated algebraic space locally of finite presentation over \(S\).

\end{lemma}

\paragraph{Method provenance.}
Algebraicity follows the published morphism-space construction, Stacks Tags~0D1C and 0D1B \citep{Stacks}, through the fiber over the prescribed structure map. The open-target extension and equalizer-ideal map are written out. Separatedness uses the affine module-Hom theorem, Tag~08K6, on the ideal map itself, retaining arbitrary base change.
\begin{proof}\label{rs:lem-section-algebraic-space:proof}

We first check algebraicity and local finite presentation of the section functor of \(P\to X\). The same construction will apply to each infinitesimal neighborhood used later.

The assertion is local on \(S\); work over an affine open of \(S\). The composite \(P\to S\) is separated and locally of finite presentation, since both properties hold for \(P\to X\) and \(X\to S\). Let \(P_\lambda\subset P\) range over finite unions of affine opens. These are quasi-compact opens, separated and locally of finite presentation over \(S\), hence finitely presented over \(S\).

The algebraicity theorem produces
\[
M_\lambda=\operatorname{Mor}_S(X,P_\lambda),
\qquad
N=\operatorname{Mor}_S(X,X)
\]
as algebraic spaces locally of finite presentation over \(S\). Composition with \(p|_{P_\lambda}\) gives the actual natural morphism
\[
c_\lambda:M_\lambda\longrightarrow N,\qquad
v\longmapsto p\circ v.
\]
The identity of \(X\) defines \(\iota:S\to N\). The fiber product
\[
H_\lambda=M_\lambda\times_{c_\lambda,N,\iota}S
\]
represents sections whose image lies in \(P_\lambda\).

The morphism \(c_\lambda\) is locally of finite presentation. This can be checked on étale affine charts: for finitely presented algebras \(A\) and \(B\) over a ring \(R\), an \(R\)-algebra map \(A\to B\) makes \(B\) a finitely presented \(A\)-algebra. A finite presentation of \(B\) over \(R\), together with the finitely many equations prescribing the images of generators of \(A\), gives that presentation. Hence \(H_\lambda\to S\) is locally of finite presentation.

For a section \(u:X_T\to P_T\), the complement of the locus on which \(u\) factors through \(P_{\lambda,T}\) is the image in \(T\) of the closed subset
\[
u^{-1}(P_T\setminus P_{\lambda,T})\subset X_T.
\]
Properness of \(X_T\to T\) makes this image closed, and the same fiber-emptiness condition holds after every base change. Thus \(H_\lambda\to H\) is represented by an open immersion. These open subfunctors cover \(H\): over affine \(T\), the image of the quasi-compact scheme \(X_T\) in \(P\) lies in a finite union of affine opens. The morphism functor is an fpqc sheaf by descent of morphisms. Gluing these algebraic spaces along their open intersections gives \(H\) as an algebraic space locally of finite presentation over \(S\).

For later use, replace \(X\) in the source by any proper, flat, finitely presented \(S\)-scheme \(W\) carrying a fixed map \(b:W\to X\). Replace the identity point \(\iota\) by the point of \(\operatorname{Mor}_S(W,X)\) defined by \(b\). The same fiber-product construction represents
\[
T\longmapsto\operatorname{Hom}_{X_T}(W_T,P_T)
\]
as an algebraic space locally of finite presentation over \(S\).

We now prove separatedness for this functor. For two \(X_T\)-morphisms \(u,v:W_T\to P_T\), their equalizer is the inverse image of the closed diagonal of \(P_T\to X_T\). Let \(\mathcal E\subset\mathcal O_{W_T}\) be its quasi-coherent ideal, and let
\[
\eta:\mathcal E\longrightarrow\mathcal O_{W_T}
\]
be the inclusion. On a base change \(B\to T\), the morphisms \(u_B\) and \(v_B\) agree precisely when the base-changed map \(\eta_B\) is zero. This statement concerns the map into \(\mathcal O_{W_B}\), so it remains valid without injectivity of \(\mathcal E_B\to\mathcal O_{W_B}\).

Apply the module Hom theorem to \(W_T\to T\), \(\mathcal E\), and \(\mathcal O_{W_T}\). The map \(\eta\) and the zero map are two sections of its affine representing \(T\)-scheme. Their equalizer is a closed subscheme of \(T\), because the diagonal of an affine morphism is closed. This closed subscheme represents the base change of the diagonal of the section functor. The diagonal is therefore a closed immersion. All these section algebraic spaces are separated over \(S\).

\end{proof}

\begin{lemma}[Normally flat neighborhoods and their section schemes]\label{rs:lem-normal-flat-neighborhoods}

Retain the hypotheses of Theorem~\ref{rs:thm-section-scheme}. For \(n\geq0\), put \(Z_{i,n}=V(\mathcal I_i^{n+1})\). Every \(Z_{i,n}\to S\) is proper, flat, and finitely presented, and its section functor \(H_{i,n}\) is affine over \(H_{i,0}\). Thus \(J_n=\prod_iH_{i,n}\) is a scheme locally of finite presentation and separated over \(S\). Restriction gives a separated, locally finitely presented morphism \(r_n:H\to J_n\).

\end{lemma}

\paragraph{Method provenance.}
\begingroup\emergencystretch=2em
This proof follows the graded filtration in Grothendieck's normal-flatness definition after EGA~IV, 11.3.4 \citep{EGAIV3}. Flatness over the base, finite presentation, and properness of the neighborhoods are checked separately. Their affine restriction maps are those constructed in Lemma~\ref{rs:lem-nilpotent-section-restriction}.\par
\endgroup
\begin{proof}\label{rs:lem-normal-flat-neighborhoods:proof}

For each index \(i\) and integer \(n\geq0\), let
\[
Z_{i,n}=V(\mathcal I_i^{n+1})\subset X.
\]
Thus \(Z_{i,0}=Z_i\).

The closed immersion \(Z_i\hookrightarrow X\) is finitely presented, because \(Z_i\to S\) and \(X\to S\) are finitely presented and the local algebra argument in the proof of Lemma~\ref{rs:lem-section-algebraic-space} applies. Hence \(\mathcal I_i\) is locally of finite type. Each power \(\mathcal I_i^{n+1}\) is locally of finite type, so \(Z_{i,n}\hookrightarrow X\), and therefore \(Z_{i,n}\to S\), are finitely presented. The latter morphism is proper because it is the composite of a closed immersion with \(X\to S\).

Normal flatness makes each module \(\mathcal I_i^a/\mathcal I_i^{a+1}\) flat over \(Z_i\). Since \(Z_i\to S\) is flat, each graded piece is flat over \(S\). The exact sequences
\[
0\longrightarrow \mathcal I_i^a/\mathcal I_i^{a+1}
\longrightarrow \mathcal O_X/\mathcal I_i^{a+1}
\longrightarrow \mathcal O_X/\mathcal I_i^a
\longrightarrow0
\qquad(a\geq1)
\]
and extension-closure of flat modules show inductively that every \(Z_{i,n}\to S\) is flat.

The closed immersion \(Z_i\hookrightarrow Z_{i,n}\) is defined by a nilpotent ideal whose \((n+1)\)-st power is zero. Let
\[
H_{i,n}(T)=\operatorname{Hom}_{X_T}(Z_{i,n,T},P_T).
\]
Lemma~\ref{rs:lem-section-algebraic-space} shows that \(H_{i,n}\) is a separated algebraic space locally of finite presentation over \(S\). The affine lifting construction, applied after any map \(T\to H_{i,0}\), shows that
\[
H_{i,n}\longrightarrow H_{i,0},\qquad
u\longmapsto u|_{Z_{i,T}},
\]
is represented by affine morphisms. Hypothesis gives \(H_{i,0}\) as a scheme. Consequently each \(H_{i,n}\) is a scheme.

Set
\[
J_n=\prod_i H_{i,n}.
\]
This finite fiber product over \(S\) is a separated scheme locally of finite presentation over \(S\). Restriction gives the natural morphism
\[
r_n:H\longrightarrow J_n,\qquad
u\longmapsto\bigl(u|_{Z_{i,n,T}}\bigr)_i.
\]
It is locally of finite presentation by the local-algebra argument already given. It is separated because its diagonal is the base change of the closed diagonal of \(H\to S\) along
\[
H\times_{J_n}H\longrightarrow H\times_S H.
\]

\end{proof}

\begin{lemma}[Finite detection of first order deformations]\label{rs:lem-finite-jet-tangent-detection}

At every geometric point \(h\) of \(H\), the differential of \(r_n\) is injective for some integer \(n\geq0\).

\end{lemma}

\paragraph{Method provenance.}
The finite-neighborhood detection method follows Grothendieck's unramified-restriction discussion, scans~17--26 \citep{GrothCote91}. Proper coherent-cohomology finiteness is EGA~III, Theorem~3.2.1, used only over a field \citep{EGAIII1}. The derivation map, Artin--Rees and Nakayama intersection argument, associated-point support test, and finite-dimensional stabilization are proved explicitly.
\begin{proof}\label{rs:lem-finite-jet-tangent-detection:proof}

Fix a geometric point \(h:\operatorname{Spec}k\to H\), lying over \(\bar s:\operatorname{Spec}k\to S\). Write \(W=X_{\bar s}\), and let \(u:W\to P_{\bar s}\) be the section represented by \(h\). Put
\[
\mathcal F=u^*\Omega_{P_{\bar s}/W}.
\]
The scheme \(W\) is proper and of finite type over \(k\), hence noetherian. The module \(\mathcal F\) is coherent, and so is
\(\mathcal Hom_{\mathcal O_W}(\mathcal F,\mathcal O_W)\).
Proper coherent-cohomology finiteness gives the finite-dimensional vector space
\[
V=\operatorname{Hom}_{\mathcal O_W}(\mathcal F,\mathcal O_W).
\]

Here is the exact tangent-space identification. A lift of \(u\) to a section over \(k[\epsilon]/(\epsilon^2)\) acts on local functions by
\[
a\longmapsto u^\#(a)+\epsilon D(a).
\]
The section condition makes \(D\) a derivation relative to \(\mathcal O_W\). The universal property of differentials identifies \(D\) with an \(\mathcal O_W\)-linear map \(\mathcal F\to\mathcal O_W\). Conversely, such a derivation gives the displayed algebra map, since the Leibniz identity and \(\epsilon^2=0\) give multiplicativity. These local constructions glue and commute with restriction. They give
\[
T_h(H_{\bar s})\simeq V.
\]

Write \(\mathcal I_{i,\bar s}=\mathcal I_i\mathcal O_W\). Base change of the defining quotient gives
\[
Z_{i,n,\bar s}=V(\mathcal I_{i,\bar s}^{n+1}).
\]
Under the tangent identification, the differential of \(r_n\) is the restriction map
\[
V\longrightarrow
\prod_i
\operatorname{Hom}_{\mathcal O_{Z_{i,n,\bar s}}}
\left(
\mathcal F|_{Z_{i,n,\bar s}},
\mathcal O_{Z_{i,n,\bar s}}
\right).
\]
Let \(K_n\subset V\) be its kernel. These kernels form a decreasing sequence of finite-dimensional subspaces.

Take \(\alpha\in\bigcap_{n\geq0}K_n\). For any point \(z\in Z_{i,\bar s}\), the image of the stalk map
\(\alpha_z:\mathcal F_z\to\mathcal O_{W,z}\)
lies in every power of the proper ideal \(\mathcal I_{i,\bar s,z}\). Krull intersection in the noetherian local ring \(\mathcal O_{W,z}\) gives
\[
\bigcap_{n\geq0}\mathcal I_{i,\bar s,z}^{n+1}=0.
\]
Thus \(\alpha_z=0\) at every point of the union of the \(Z_{i,\bar s}\).

For completeness, the local intersection assertion follows from Artin–Rees and Nakayama. The ideal \(M=\bigcap_{n\geq0}I^n\) is finite over the noetherian local ring \(A\). Artin–Rees for \(M\subset A\) supplies an integer \(c\) with
\[
I^{c+1}\cap M=I(I^c\cap M).
\]
Both intersections equal \(M\), so \(M=IM\). The ideal \(I\) lies in the maximal ideal, and Nakayama gives \(M=0\).

Let \(\mathcal G=\operatorname{im}\alpha\subset\mathcal O_W\). It is coherent. Any associated point of \(\mathcal G\) is an associated point of \(\mathcal O_W\): a local element of the submodule has the same annihilator when viewed in the ambient module. A nonzero coherent module on a noetherian scheme has an associated point: on an affine open carrying a nonzero section, choose a nonzero module element with maximal annihilator; noetherianity supplies such an annihilator, and the usual multiplication test shows it is prime. For such an associated point \(\xi\) of \(\mathcal G\), the closed support of \(\mathcal G\) contains \(\overline{\{\xi\}}\). The fixed associated-point hypothesis supplies a point
\[
z\in\overline{\{\xi\}}\cap |Z_{i,\bar s}|
\]
for some \(i\), whereas the preceding paragraph gives \(\mathcal G_z=0\). This contradicts membership in the support. Therefore \(\mathcal G=0\), so \(\alpha=0\). We have proved
\[
\bigcap_{n\geq0}K_n=0.
\]

A decreasing sequence of subspaces in a finite-dimensional vector space stabilizes. Its stable value is its intersection, so there is an integer \(n(h)\) with
\[
K_{n(h)}=0.
\]
The differential of \(r_{n(h)}\) is injective at \(h\).

\end{proof}

\paragraph{Method provenance.}
\begingroup\emergencystretch=2em
The proof builds on Grothendieck's unramified-restriction approach on scans~17--26 and the letter on p.~31 \citep{GrothCote91}. The final open-locus and scheme steps use Stacks Tags~05W2, 03ZG, and 03XX \citep{Stacks}. The preceding lemmas supply the exact affine and tangent constructions on arbitrary bases; Murre's historical locally Noetherian criterion is not used beyond its verified scope \citep[pp.~243, 246]{Murre294}.\par
\endgroup
\begin{proof}[Proof of Theorem~\ref{rs:thm-section-scheme}]\label{rs:thm-section-scheme:proof}

For every \(n\), let \(U_n\subset H\) be the unramified locus of \(r_n\). It is open by the unramified-locus theorem.

The tangent calculation puts \(h\) in \(U_{n(h)}\). More explicitly, on the geometric fiber, the relative tangent space of \(r_{n(h)}\) is the kernel just computed. Choose an étale scheme chart at \(h\). The corresponding relative cotangent space is dual to this tangent space and is zero. Relative differentials for a locally finitely presented morphism are of finite type, so Nakayama makes them zero in a neighborhood of the chart point. The morphism is unramified there. The unramified locus commutes with the geometric base change, so the original point \(h\) lies in \(U_{n(h)}\).

Every geometric point of \(H\) belongs to one of these opens. Hence
\[
H=\bigcup_{n\geq0}U_n.
\]
Each restriction \(U_n\to J_n\) is unramified, thus locally quasi-finite, and separated. Its target \(J_n\) is a scheme. The separated locally quasi-finite theorem gives \(U_n\) as a scheme. Their intersections are open subschemes, with the transition identifications supplied by their common inclusions in the sheaf \(H\). Ordinary gluing of schemes along these open intersections produces a scheme representing \(H\).

The locally finite presentation and closed-diagonal properties proved in Lemma~\ref{rs:lem-section-algebraic-space} persist under these open identifications. The representing scheme is therefore locally of finite presentation and separated over \(S\), as claimed.

\end{proof}

\begin{example}[Control of the nilpotent lifting fiber]\label{rs:ex-nilpotent-lift-fiber}
Let \(k\) be a field and set
\[
W=\operatorname{Spec}k[\epsilon]/(\epsilon^2),\qquad
W_0=\operatorname{Spec}k,\qquad
Y=\mathbb A^1_W,\qquad u_0=0.
\]
The graph ideal is \(\mathcal K=(\epsilon,x)\), and its second neighborhood is
\[
Q=\operatorname{Spec}k[\epsilon,x]/(\epsilon^2,\epsilon x,x^2).
\]
The lifting fiber is \(\mathbb A^1_k\), with the point \(b\in B\) on every
\(k\)-algebra \(B\) corresponding to \(x\mapsto b\epsilon\).

The explicit restriction fiber in the general construction also enforces
the prescribed section over bases carrying nilpotents. For the identity
thickening \(W_0=W=\operatorname{Spec}k\), take \(Y=\mathbb A^1_k\),
\(u_0=0\), and exponent \(e=2\). The graph neighborhood is
\(Q=\operatorname{Spec}k[x]/(x^2)\), and the actual lifting fiber is the
zero section \(\operatorname{Spec}k\).
\end{example}
\paragraph{Method provenance.}
We test the affine restriction construction of Lemma~\ref{rs:lem-nilpotent-section-restriction}, whose human inputs are EGA~I, Proposition~5.1.9 \citep{EGAI}, and Stacks Tag~08K6 \citep{Stacks}. We give both inverse functor calculations, including the identity-thickening control, for arbitrary test algebras.
\begin{proof}\label{rs:ex-nilpotent-lift-fiber:proof}
In the first calculation, an element of \(B[\epsilon]/(\epsilon^2)\)
has a unique expression \(a+b\epsilon\). A \(W_B\)-section of \(Q_B\)
sends \(x\) to such an element. The relation \(\epsilon x=0\) gives
\(a\epsilon=0\), hence \(a=0\), because the displayed algebra is a free
\(B\)-module with basis \(1,\epsilon\). Every \(b\in B\) gives a section,
and its restriction is zero. These mutually inverse assignments are
natural in \(B\), proving the affine-line representative and preserving
all nilpotent coefficients in \(B\).

In the second calculation, both affine restriction schemes \(A\) and \(D\)
are \(Q\), their restriction map is \(\rho=\operatorname{id}_Q\), and the
prescribed section is the point \(0:\operatorname{Spec}k\to Q\). Therefore
\[
A\times_{\rho,D,0}\operatorname{Spec}k
=\operatorname{Spec}k.
\]
For \(B=k[\delta]/(\delta^2)\), the algebra map \(x\mapsto\delta\)
defines a section into \(Q_B\). Its restriction along the identity
thickening is the same map, so it is excluded by the fiber over \(0\).
This gives an explicit check of the imposed restriction condition.
\end{proof}

\paragraph{Scope carried by the conclusion.}
The proof applies to finitely many closed subschemes \(Z_i\) whose morphisms
to \(S\) are flat and finitely presented; their relative dimensions are
unrestricted. The full module Hom theorem is used only for affineness when
its source module is arbitrary quasi-coherent. Local finite presentation
comes from the morphism-space theorem and the explicit open-target
construction. The separate counterexample to omitted separatedness and
the closed-diagonal repair retain their existing roles. Further
quasi-affineness and quasi-projectivity assertions in the source are
outside the present theorem's claim.

\subsection{Prescribing a map on a second scheme}\label{rs:prescribe}

Suppose we know \(u:X\to Y\) only through \(v=u\varphi\), for
some \(\varphi:Z\to X\). Does this determine \(u\) to first order?
If it does, when can we recover \(u\) itself from a generic value
and a value on a thickening of smaller order? Grothendieck
poses the two problems in succession \citep[scans 16--25]{GrothCote91}.
His letter to Anantharaman of 11 September 1967, scan~31,
returns to the first in connection with Matsumura's method for
automorphisms. The second has a short solution by taking a
difference modulo the integral coefficients.

\begin{proposition}[The open locus of unramified restriction]\label{rs:open-restriction}
Let \(X,Z\) be proper, flat and finitely presented over \(S\),
and let \(\varphi:Z\to X\) be an \(S\)-map. Let \(Y\) be separated
and locally of finite presentation over \(S\). Write \(H_W\)
for the functor of maps \(W\to Y\) after change of base. For
\(u\in H_X(T)\), set \(v=u\varphi_T\). The condition that
restriction be injective on first-order variations at every
geometric point of \(T\) defines an open subfunctor \(F\subset H_X\).
The map
\[
             F\longrightarrow H_Z
\]
is representable by separated unramified morphisms of schemes
locally of finite presentation. In particular, if \(H_Z\) is a
scheme then so is \(F\). If \(\varphi\) is surjective, it suffices
that \(Y/S\) be quasi-separated and locally of finite presentation.
\end{proposition}
\sourcecredit{For the separated case see the letter and
\citep[SA03, part 3(a), \S1]{IVSA91}. For the module and the
margins on scan~16 see \citep[N91-16--21 and NCTX-04--06]{IVPro91},
\citep[K91-01, scans 16--18]{IVK91} and
\citep[SA02-R91-05]{IVOpus91}. We give a sufficient interpretation
of the surjectivity margin. As Claude Opus~5.5 notes, its attachment is uncertain.}
\begin{proof}\label{rs:open-restriction:proof}
For \(p:X_T\to T\) put \(E=u^*\Omega^1_{Y_T/T}\). For a
quasi-coherent module \(G\) on \(T\) the variations are
\[
 D_u(G)=\Hom_{X_T}(E,p^*G).
\]
Indeed two lifts to a square-zero extension differ on functions
by a derivation, and adding any such derivation to a lift gives
another. Flatness identifies the ideal on the source with the
pullback of the ideal on the base. Restriction gives
\(D_u(G)\to D_v(G)\), using \(\varphi_T^*E=v^*\Omega^1_{Y_T/T}\).

Here is the module behind the test. The functor of module maps
\(E\to\mathcal O_{X_T}\) after base change is represented by an
affine \(T\)-scheme \(B\) of finite presentation. Indeed \(E\)
is finitely presented and the target module is finitely presented,
flat over \(T\) and properly supported
\citep[Theorem D]{IVHallCoefficients}
\citep[Tags 08K6 and 01V3]{Stacks}. For the zero section \(e\) set
\[
 M_u=e^*\Omega^1_{B/T}.
\]
A map to \(B\) from the split extension with algebra
\(\mathcal O_T\oplus G\), reducing to \(e\), is on the one hand
a map \(M_u\to G\). On the other hand, by adjunction along the
affine projection from the extended source to \(X_T\), it is a
map \(E\to\mathcal O_{X_T}\oplus p^*G\) with zero first component.
Thus \(D_u(G)=\Hom_T(M_u,G)\) naturally. Both the zero section
and relative differentials commute with base change. This gives
a finitely presented module on any base. Compare the locally
Noetherian calculation with a locally free presentation in
\citep[7.7.8--9]{IVEGAIII2} and the functorial approach in
\citep[Theorem C and Example 3.10]{IVHallCoefficients}.

Restriction therefore gives \(q:M_v\to M_u\).
On a field the tangent map is its dual. The desired open is
the complement of the support of \(\operatorname{coker}q\).
For a local presentation with \(m\) generators it is the union
of the opens of the \(m\)-rowed minors. In particular this test
commutes with arbitrary base change. On this open \(q\) is onto
and restriction is injective for \emph{every} \(G\).

For separated \(Y/S\) use the ambient spaces in
Lemma~\ref{rs:lem-section-algebraic-space}, taking the sections
of \(W\times_S Y\to W\) for \(W=X,Z\). For quasi-separated
\(Y/S\) use Hall and Rydh
\citep[Corollary 2.4(i) and Remark 2.5]{IVHallRydhHom}.
The proper sources have finite diagonal, and the target diagonal
is a quasi-compact, locally finite type monomorphism, hence
quasi-finite and separated. The Hom stacks are sheaves, so we
get algebraic spaces locally of finite presentation over \(S\)
in both cases. The map between them is locally of finite
presentation by the same chart argument as in the lemma.
The vanishing of the relative tangent space is precisely
unramifiedness here, by the cotangent test on those charts.

For separated \(Y/S\) the source space is separated over \(S\).
In the other case take two maps \(a,b:X_T\to Y_T\) agreeing on
\(Z_T\). Surjectivity persists after base change, so \(a,b\)
have the same underlying continuous map. Their equalizer in
\(X_T\) is closed. Indeed one can work locally around each
source point with both maps landing in the same affine open
of \(Y_T\) over an affine open of \(T\). The vanishing of the
equalizer ideal in \(\mathcal O_{X_T}\) thus cuts out a closed
subscheme of \(T\), by the module-map argument of the lemma.
This proves relative separatedness. Finally an unramified
morphism is locally quasi-finite. Separatedness now gives scheme
representability over every scheme mapping to \(H_Z\)
\citep[Tags 05W2, 05W0 and 0418]{Stacks}.
\end{proof}

Without surjectivity, take \(X=S=\mathbb A^1_k\),
\(Z=\varnothing\) and for \(Y\) the doubled line of
Example~\ref{rs:ex-nonseparated-sections}, now over \(S\) by the
identity on each chart. Restriction is the nonseparated map
\(Y\to S\) itself, unramified since it is locally an isomorphism.
Surjectivity in the proof controls where the two maps land.
For \(X=\operatorname{Spec}k[x]/(x^2)\), \(Z=X_{\rm red}\)
and \(Y=\mathbb A^1_k\), restriction forgets the coefficient of
\(x\), even though \(Z\to X\) is surjective. Thus the tangent
test still has work to do. In the language of sections suggested
on scan~16, one may take separated locally finitely presented
\(P/X,Q/Z\) with a map \(P\times_X Z\to Q\) over \(Z\).
Restrict a section and compose with this map. The same proof
uses its relative differential to compare the two modules of
variations. The ambient section spaces come from the same
lemma. The special case \(Q=P\times_X Z\) explains the
restriction maps used in Theorem~\ref{rs:thm-section-scheme}.

\begin{proposition}[A prescribed generic lift]\label{rs:generic-lift}
Let \(A\) be a ring with \(J^2=0\) for an ideal \(J\), put
\(A_0=A/J\), and suppose \(J\to J[1/t]\) is injective.
Write \(S=\operatorname{Spec}A\), use \(0\) for reduction modulo
\(J\), and use \(\eta\) for restriction to \(D(t)\).
Let \(X,Z\) be flat over \(S\), let \(Y\) be any \(S\)-scheme
and fix \(\varphi:Z\to X\). Suppose we are given
\[
 u_0:X_0\to Y_0,\qquad v:Z\to Y,\qquad
 u_\eta:X_\eta\to Y_\eta
\]
over the indicated bases, with \(u_0\varphi_0=v_0\),
\((u_\eta)_0=(u_0)_\eta\) and \(u_\eta\varphi_\eta=v_\eta\).
Put \(C=J[1/t]/J\). If
\[
                 D_{u_0}(C)\longrightarrow D_{v_0}(C)
\]
is injective, there is a unique \(u:X\to Y\) inducing both
specified values and satisfying \(u\varphi=v\).
\end{proposition}
\sourcecredit{Grothendieck's problem on scan~22 concerns the
last lifting argument on scans 18--21 \citep{GrothCote91}.
Compare \citep[A01--09]{IVPro91},
\citep[K91-02, scans 19--23]{IVK91} and
\citep[SA03-R91-01]{IVOpus91}. We use the differentials of \(Y_0\)
in both terms,
following the reading by Claude Opus~5.5, since \(v_0\)
has target \(Y_0\). The argument below dispenses with properness
and with the representing modules.}
\begin{proof}\label{rs:generic-lift:proof}
On an affine open of \(X\) with ring \(R\), choose a target
chart containing its image under \(u_0\), shrinking the source
open as needed. The same choice works on \(D(t)\) for \(u_\eta\),
since reduction by a square-zero ideal preserves the underlying
space. For a target function \(b\), choose \(a\in R\) lifting
\(u_0^\sharp(\bar b)\). Keep the residue
\[
       e(b)=[u_\eta^\sharp(b)-a]\quad\text{in}\quad
       (JR)[1/t]/JR=(R/JR)\otimes_{A_0}C .
\]
Flatness gives the displayed identification and the injection
\(JR\hookrightarrow (JR)[1/t]\). The residue is independent of
\(a\). It vanishes on base functions, and in a product the product
of the two differences vanishes. Hence it is a derivation along
\(u_0\), killing \(J\) times every target function. Independence
of choices and localization give a global element of \(D_{u_0}(C)\).

On \(Z\) use \(v^\sharp(b)\) for the integral representative.
The residue is then zero, so injectivity gives \(e=0\). Thus each
\(a\) can be corrected by a unique element of \(JR\) to have the
required localization. Uniqueness makes the corrected values
additive, multiplicative and compatible on overlaps. They give a
local map on stalks because they do so modulo the nilpotent ideal.
The same uniqueness on \(Z\) gives \(u\varphi=v\).
\end{proof}

\paragraph{Which one-dimensional bases work?}\label{rs:generic-coefficients}
For a one-dimensional irreducible Noetherian local base take a
parameter \(t\), so \(D(t)\) is the generic localization.
If the only associated point is generic, as in the margin of
scan~12, multiplication by \(t\) is injective on \(A\) and on
\(J\). It suffices that it be injective on \(J\). For example
\(A=k[t]_{(t)}[\epsilon]/(\epsilon^2)\), \(J=(\epsilon)\)
works \citep[A03]{IVPro91}. The exact sequence on scan~19
uses this regularity. Annihilation of \(J\) by the nilradical
alone allows the further relation \(t\epsilon=0\).

In this last ring take \(X=S\amalg S\), \(Z\) the first copy and
\(Y=S\amalg S_0\). Use the first inclusion for \(v\), and map
the two reduced copies to their respective components. The same
prescription works generically since \(J[1/t]=0\). All relative
differentials of \(Y/S\) vanish. Yet the second component would
require the identity of \(S\) to factor through \(S_0\), which
would kill \(\epsilon\). This exhibits the precise failure of
the coefficient injection.

\paragraph{Why properness returns for representability.}
Even vanishing of every tangent group cannot replace the
algebraicity input to Proposition~\ref{rs:open-restriction}.
Take \(S=\operatorname{Spec}k[t]_{(t)}\), \(X=D(t)\),
\(Z=\varnothing\) and \(Y=S\amalg S\). The two choices of
component give distinct maps on \(X\). They agree over every
\(S_n=V(t^n)\), \(n\geq1\), where the source is empty.
If a scheme represented the functor, the corresponding sections
would both land in an affine neighborhood of their common closed
value, since \(S\) is local. Their ring maps would agree modulo
every \(t^n\), hence agree. Thus even scheme representability
fails in this example. The local lifting question and the
representability theorem have different answers to the
properness question on scan~22.

\phantomsection\label{rs:graph-module}\paragraph{From a graph to the module diagram.}
We can now compare the two calculations on scans~19--25.
The extension on scan~23 must remember the thickening. We
describe it first without supposing any generic lift exists.
Take \(X,Z\) proper, flat and finitely presented over \(S\)
as in Proposition~\ref{rs:open-restriction}, \(Y/S\) separated
and locally of finite presentation, and \(A\) Noetherian with
\(J^2=0\). Retain \(u_0,\varphi,v\) with \(u_0\varphi_0=v_0\).
For \(P=X\times_S Y\) write \(\Gamma\subset P_0\) for the graph
of \(u_0\), \(I\) for its ideal in \(P_0\), and \(K\) for its
ideal in \(P\). Put \(H(G)=\mathcal O_\Gamma\otimes_{A_0}G\),
regarded as a sheaf on \(P_0\). There is a right exact sequence
on \(P_0\)
\[
 H(J)\xrightarrow{\iota} E=K/JK\longrightarrow I\longrightarrow0.
\]
Indeed multiplication gives \(J\otimes_A(\mathcal O_P/K)\to K/JK\)
with image \(J\mathcal O_P/JK\). This explains why the module
category in the calculation is that of \(P_0\), even though \(K\)
is defined upstairs. Compare Demazure's treatment of quotient
lifts \citep[III, Propositions 4.2--3]{IVDemazureGraph}.
We keep track of the first arrow, since flatness of \(Y\)
has not been assumed.

For a coefficient map \(\lambda:J\to G\), replace \(A\) by its
square-zero extension of \(A_0\) obtained by pushing out along
\(\lambda\). Explicitly, form \(A\oplus G\) with square-zero
second summand and divide by the pairs \((j,-\lambda j)\).
Lifts of \(u_0\) over this extension correspond to maps
\[
           r:E\to H(G),\qquad r\iota=H(\lambda).
\]
Evaluation along a lift gives \(r\), since a function in \(K\)
takes values in the new square-zero ideal. Conversely, locally
along the graph subtract from a function \(b\) on \(P\) a function
\(a\) from \(X\) lifting its value on \(\Gamma\). Send \(b\) to
the image of \(a\) plus \(r([b-a])\). The equation on \(\iota\)
makes this independent of \(a\), and \(r\) kills \(K^2\) by
linearity over \(\mathcal O_{P_0}\). This proves multiplicativity.
The construction fixes functions from \(X\), is local modulo the
nilpotents, and glues to a section after extension of scalars.
The same formulas apply upon localization.

Make the primed construction over \(Z\). Pullback of functions
along \(\varphi\times1\) sends \(K\) into \(K'\) and \(JK\)
into \(JK'\). To restrict \(r\), one can also use its evaluation
formula on \(Y\)-functions. Here is why restriction is defined
even for \emph{arbitrary} maps \(r:E\to H(G)\).
Near an affine pair of charts of \(X,Y\) with rings \(R,B\)
over \(A\), the map \(R\otimes_A B\to R/JR\) given by \(u_0\)
is onto. Tensor its kernel sequence over \(R\) with the ring
\(D\) of an affine chart of \(Z\) mapping to this chart of \(X\).
The only possible term on the left is
\(\operatorname{Tor}_1^R(D,R/JR)\), which vanishes. Indeed a
free resolution of \(A_0\) over \(A\) remains a resolution over
\(R\) by flatness, and its tensor with \(D\) has no positive
homology by flatness of \(D/A\). Thus \(K'\) is the pullback of
\(K\), and reduction gives the same assertion for \(E',E\).
This identifies the restriction map and shows it respects the
two arrows \(\iota,\iota'\).

Corepresent the functors of maps from \(H(J),E,I\) to \(H(G)\)
by \(L,M,N\), respectively. This is the zero-section argument
above on \(P_0\) with target \(\mathcal O_\Gamma\), flat and
properly supported over \(A_0\). We may restrict \(Y\) to a
quasi-compact open containing the image of \(u_0\). The modules
are then finitely presented. Here \(N=M_{u_0}\) by
\(I/I^2\simeq u_0^*\Omega^1_{Y_0/S_0}\)
\citep[Tag 0474]{Stacks}, since the graph is a section over \(X_0\).
The analogous \(N'\) is \(M_{v_0}\).
Applying Hom and using the universal property of a cokernel gives
\(L\xrightarrow{i} M\to N\to0\) and its primed counterpart.
The prescribed lift \(v\) gives a retraction of \(\iota'\),
hence a splitting \(\pi':M'\to L'\) of \(i'\).
The identity on \(H(J)\) gives \(\sigma:L\to J\).
The three restriction maps give exactly the upward arrows of
the diagram preceding Theorem~\ref{rs:thm-mixed-relations}.
In particular \(\gamma=q\), and if \(q\) is onto, so is
\((i,\beta)\) by exactness. To prescribe \(v\) after coefficient
change is precisely to require \(\mu\beta=\lambda\sigma\alpha\pi'\)
in addition to \(\mu i=\lambda\sigma\). Thus the joint cokernel
in that theorem represents the choices of coefficient map
admitting a compatible lift. This proves the reduction under
the hypotheses just given. The base-change assertion there
concerns the fixed module presentation.

\paragraph{The two obstruction comparisons.}\label{rs:residue-class}
Return to an injective \(J\hookrightarrow J_\eta=J[1/t]\)
and suppose \(q:V=M_{v_0}\twoheadrightarrow U=M_{u_0}\).
This is the direction used in the exact sequence on scan~20.
For the differing readings of scan~19 compare
\citep[A02]{IVPro91} and \citep[K91-02]{IVK91}.
Take a generic lift of \(u_0\), for the moment without requiring
agreement with \(v\). Its evaluation gives \(E\to H(J_\eta)\),
by localization and adjunction. The composite with \(\iota\)
is the inclusion of \(H(J)\) by flatness of \(X_0/A_0\).
Thus the row defining \(E\) is now short exact.
Reduction of the evaluation modulo \(H(J)\) induces
\(I\to H(C)\). Under the conormal identification this is
exactly \(e:U\to C\) of Proposition~\ref{rs:generic-lift},
as evaluation of \(b-a\) shows.

In particular \(E\) is the pullback of \(H(J_\eta)\to H(C)\)
along this map from \(I\). The canonical comparison is an
isomorphism on both ends of the short exact sequences.
Consequently the graph obstruction and the module obstruction
are the two connecting classes of the same residue. Indeed
the former is the class of \(E\), the latter is the class of
\[
  0\longrightarrow J\longrightarrow
     U\times_C J_\eta\longrightarrow U\longrightarrow0.
\]
Both vanish exactly when \(e\) lifts to \(U\to J_\eta\), since
\(\Hom_{P_0}(I,H(G))=\Hom_{A_0}(U,G)\).
This also recovers the finite denominator calculation on
scans~19--20. Finite generation of \(U\) puts the image of
\(e\) in \(t^{-n}J/J\simeq J/t^nJ\) for some \(n\geq1\).
Under this identification \(J\xrightarrow{t^n}J\to J/t^nJ\)
maps to \(J\to J_\eta\to C\) by the identity on the left and
division by \(t^n\) in the middle. Naturality of pullback gives
the same extension class. Coefficient changes act by pushout
on the extension, using the induced map of \(H\)'s for the
graph. Equivalently a splitting after pushout is a map \(r\)
with the prescribed value on the kernel, as above.

For the first comparison, take the generic lift \(u_\eta\varphi_\eta\)
of \(v_0\). Its residue is \(eq\) by restriction. The module
extension for \(v_0\) is therefore the pullback along \(q\).
For the second, fix the sign by taking the derivation
\[
 d=(u_\eta\varphi_\eta)^\sharp-v_\eta^\sharp
       \quad\text{in}\quad \Hom_{A_0}(V,J_\eta).
\]
Its reduction modulo \(J\) is \(eq\). Hence for \(K_q=\ker q\),
\(d|_{K_q}\) takes values in \(J\). Pushing out
\(0\to K_q\to V\to U\to0\) by \(d|_{K_q}\) gives the displayed
module extension. The comparison sends
\[
       [j,w]\longmapsto(qw,j+d(w)),
       \qquad [d(k),-k]=0\quad(k\in K_q).
\]
It induces the identity on kernel and quotient. Changing the
two lifts changes \(d\) by \(bq-a\), with \(b:U\to J_\eta\)
and \(a:V\to J\). Restriction to \(K_q\) kills \(bq\), and
a map vanishing on \(K_q\) factors through \(q\).
Thus the class measuring agreement of the chosen lifts, modulo
these changes, maps to precisely the class of \(d|_{K_q}\)
modulo restrictions from \(\Hom(V,J)\). For compatible lifts
\(d=0\), so the obstruction vanishes. For the prescribed values
themselves, \(eq=0\) already gives \(e=0\).

This separates existence from the calculation with groups.
Once a lift exists, translations identify the four sets on
scan~18 with the corresponding Hom groups. A pair
\(a:V\to J,\ b:U\to J_\eta\) agreeing in
\(\Hom(V,J_\eta)\) gives a unique \(U\to J\), because \(a\)
vanishes on \(K_q\) \citep[SA02, V04]{IVSA91}. The Lean argument in
\citep[lines 65--128]{IVHua91Lean} proves affine uniqueness and
this last calculation. Its final implication assumes the two
comparisons. For the distinction compare the reading by Claude Opus~5.5 and \citep[G05]{IVDossier91}.
The crossed-out generic argument on scan~22 would lose the
prescribed composite if one tested only the existence of an
unconstrained lift.

\subsection{Which changes of base admit a section?}\label{rs:sub-flat}

A section of a closed immersion \(Y\hookrightarrow X\)
exists precisely when its ideal vanishes. Thus in
\(\mathcal R_{X/S}(Y)\) a seemingly large space of maps
has become a single condition on the base. One example
will be the condition that conjugation carry a subgroup
into another. A second question on the same pages asks
when a family becomes flat. This one leads to the image
of a group homomorphism, even over a non-Noetherian base.

\paragraph{The two tests at a closed fiber.}\label{rs:flat-local}
Take \(S\) locally Noetherian and \(X\to S\) of finite
type. Murre, reporting Grothendieck's results
\citep[condition (F3), p.~244, and \S3(A,B), Theorems~2
and~3, pp.~253--255]{Murre294}, gives the following
criterion for each of the subfunctors of \(S\) below.
\begin{itemize}
\item For \(X\) flat over \(S\) and \(Y\subset X\) closed,
require \(Y_T=X_T\). The representing scheme sought is
closed in \(S\).
\item For a coherent module \(E\) on \(X\), require
\(E_T\) flat over \(T\), optionally also nonzero on
every fiber. The representing scheme sought is unramified
and locally of finite type over \(S\), necessarily a
monomorphism.
\end{itemize}
In either case representability in the indicated form is
equivalent to this test. For every complete Noetherian local
\(S\)-algebra \(A\), in the sense of a map
\(T=\operatorname{Spec}A\to S\), if the condition holds over all
\(A/\mathfrak m^n\), \(n\ge1\), it holds over \(A\).
Necessity already follows by taking an affine neighborhood of
the common closed point in the representing scheme and passing
to the limit of the ring maps. For sufficiency we use Murre's
theorems. This is the closed case of the section question on
scan~5. Its margin proposes a finite-type monomorphism.
The cancelled opening on scan~6 specifies a finitely presented
closed immersion but breaks off before any conclusion
\citep[scans~5--6]{GrothCote91}
\citep[N91-01--02]{IVPro91}.

For equality, at a point of the closed fiber the ideal lies in
every \(\mathfrak m^n\mathcal O_{X_T,x}\), hence vanishes
by Krull intersection. For flatness put \(M=(E_T)_x\).
An element of the kernel of \(\mathfrak m\otimes_A M\to M\)
dies in
\[
  (\mathfrak m/\mathfrak m^n)\otimes_{A/\mathfrak m^n}
                   (M/\mathfrak m^n M)
\]
by flatness at order \(n\). It therefore belongs to
\(\mathfrak m^{n-1}(\mathfrak m\otimes_A M)\) for every \(n\).
Here \(\mathfrak m\otimes_A M\) is finite over the Noetherian
local ring at \(x\). Krull intersection and the local criterion
for flatness give flatness at \(x\). Thus in either case the
condition holds on a neighborhood of the closed fiber, using
openness of flatness in the second case
\citep[Tags 00IP, 00MK and 0399]{Stacks}.
Conversely that neighborhood contains every infinitesimal
fiber. If nonvanishing is required, a nonzero closed fiber
suffices once flatness holds. At a point of its support the
flat stalk has nonzero reduction and is faithfully flat over
\(A\) \citep[Tag 00HP]{Stacks}.

Thus we can use an open neighborhood of the special fiber
in (L) on scan~8, whatever the reading of the abbreviated
qualification there. This distinguishes scans~8 and~12
\citep[scans~5--9 and 11--12]{GrothCote91}
\citep[N91-01--06 and N91-10--11]{IVPro91}
\citep[scans~8--12]{IVK91}. For \(X/S\) proper the image
of the bad locus is closed and misses the closed point,
so is empty. The generic fiber in the wording of (L) on
scan~12 cannot give this argument. As observed in
\citep[SA02-K91-01]{IVOpus91}, take the skyscraper of a
rational point of the closed fiber of
\(\mathbf P^1_{k[[t]]}\), even with \(k\) algebraically
closed. It vanishes near the generic fiber, has nonzero
special fiber and is killed by \(t\). Even the one-dimensional
test suggested in the margin, with a single associated point
and discrete valuation ring as reduction, includes this base.
We retain the word in the source and use the closed fiber
in the proof. The change from \(E\) to \(F\) on scan~11
is read here with \(E\) the module and \(F\) the functor.

Without properness the formal test has content. Over
\(A=k[[u,t]]\) take the disjoint union of \(\operatorname{Spec} A\)
and \(D(t)\), with modules \(\mathcal O\) and \(\mathcal O/(u)\),
respectively. Every infinitesimal fiber sees only the first
summand. The second fails flatness at \((u)\).
For arbitrary \(S\) a useful positive result is universal
flattening for \(X/S\) and \(E\) of finite presentation,
with \(E\) pure relative to \(S\), in particular when \(X/S\)
is proper \citep[Tags 05K3, 05UG and 05UH]{Stacks}.
It gives a finitely presented monomorphism representing
flatness. On this new base take the image of the support
to impose nonvanishing. It is locally constructible by
Chevalley's theorem, since the support is locally cut out
by the maximal minors in a finite presentation. It is stable
under generalization by the faithfully flat stalk argument,
so open \citep[Tags 054K and 0903]{Stacks}. This represents
the faithful variant as well. This construction prescribes
all base changes, with the module pulled back as it stands.

\paragraph{Which components can disappear?}\label{rs:condition-r}
On scan~9 Grothendieck asks that for every local \(T\to S\)
every open subgroup of \(G_T\) containing the whole closed
fiber equal \(G_T\). Here ``local'' describes the test scheme
\(T\). In this condition (R) the requirement of closedness on
scan~8 has been struck out
\citep[scans~8--9]{GrothCote91}
\citep[N91-04--06]{IVPro91}
\citep[review G02]{IVDossier91}.
An open subgroup over a field is closed, by translation
\citep[Tag 047S]{Stacks}. Thus connected fibers suffice,
since connected groups over fields stay connected after
extension \citep[proof of Tag 0B7Q]{Stacks}.
More generally let a family of finite \(S\)-schemes mapping
to \(G\) meet every component of every geometric fiber.
Each lies in the open subgroup after base change to \(T\),
since the complementary closed subset has closed image missing
the closed point. Over a geometric point the subgroup therefore
contains all components. Only the individual schemes need be finite.

For \(G\) of finite type over locally Noetherian \(S\), it
suffices to test discrete valuation rings. Here is the reduction
behind the margin. Suppose the test fails over a local ring.
Divide out by a prime over which the open subgroup misses
a point. We have a local domain \(A\), an open and closed
subgroup \(H\) strictly smaller than the generic fiber, and a quasi-compact open
\(W\) in \(G_A\) containing the closed fiber with
\(W_{\operatorname{Frac} A}\subset H\). Indeed, take finitely
many basic open sets inside the given subgroup covering the
closed fiber.

Work over an affine neighborhood of the image of the closed
point. Descend these data to a finitely generated subalgebra
\(A_0\subset A\) over that affine base, keeping \(H\) over
\(\operatorname{Frac} A_0\). To see the finite data, take the
basic opens defining \(W\) and the idempotents cutting out
\(H\) on finitely many affine charts of the generic fiber.
Their agreements, the subgroup conditions and the inclusion on
\(W\) descend after enlarging \(A_0\), by finite presentation
\citep[Tag 01ZM]{Stacks}. Proper containment is detected after
field extension. The fiber over the contraction of the closed
point is covered by the descended \(W\), again by field extension.
This contraction cannot be the generic point.

Join those two points of \(\operatorname{Spec}A_0\) by a discrete
valuation ring \citep[Tag 054F]{Stacks}. Over it the generic
subgroup together with the whole closed fiber is open, being the
union of the generic subgroup with the pullback of \(W\).
It is a subgroup, as factorization through an open is checked on
points, and is even closed since its complement is open in the
open generic fiber. It is still proper. One may extend the residue
field to its algebraic closure by a flat local extension keeping
the same generator of the maximal ideal \citep[Tag 03C3]{Stacks}
and complete. The graded ring for this principal ideal is a
polynomial ring in one variable over the new residue field by
flatness, unchanged by completion. Thus in the completion every
nonzero element is a power of the generator times a unit. This
gives a complete discrete valuation test with the same failure.

For contrast let \(A=k[t]_{(t)}\), \(K=k(t)\), and keep only
the generic point of the second copy in the constant group of
order two. The result is a flat, finitely presented group
\(\operatorname{Spec}(A\times K)\). The first copy contains
the closed fiber but misses the second. Moreover the saturation
of \(0\times A\) in the coordinate algebra is \(0\times K\),
which has no finite set of \(A\)-generators by the unbounded
denominators \citep[V03]{IVSA91}. This ties the example to
the finite-type qualification on cote~90, scan~10
\citep{IVGrothNinety}
\citep[N90-07]{IVPro91}. The second component misses a fiber,
so this example cannot disprove the proposed equivalence there.

\paragraph{From a subgroup to its transporter.}\label{rs:transport}
Let \(H\) be flat of finite type over a locally Noetherian
base \(B\), and satisfy (R). For a closed subgroup \(Y\)
the condition \(Y_T=H_T\) defines a closed subscheme of \(B\).
Indeed the formal test puts a neighborhood of the closed fiber
in \(Y_T\). The open subgroup generated by that neighborhood
lies in \(Y_T\) and equals \(H_T\) by (R). Here and below,
the subgroup generated by a symmetric open containing the unit
is the union of the images of its finite products. Multiplication
is a projection up to the change \((x,y)\mapsto(x,xy)\),
hence flat and open \citep[Tag 01UA]{Stacks}. The products
cover their open images faithfully flat locally, so factorization
through the subgroup descends. This proves the assertion by
Murre's Theorem~3.

Here we supply the ambient group in the unfinished phrase
on scan~9 and retain flatness from scan~5
\citep[SA02-K91-03]{IVOpus91}. To see why it matters, take
\(H=S\amalg V(t)\) over \(S=\operatorname{Spec}k[t]\), the
subgroup of the constant group of order two described in
\S\ref{rs:principal}. It satisfies (R) by finiteness. Its
unit subgroup is closed, yet equality with that subgroup
is represented by the open \(D(t)\), since precisely there
the second summand disappears.

For comparison, two of the steps on scans~5 and~7 can be seen
directly. Flatness of \(X/T\) preserves schematic density of a
quasi-compact open \(U\subset T\). On affine charts tensor the
injection into the product of the finitely many localizations
covering \(U\). Thus a closed \(Y\) containing \(X_U\) is
already \(X\). In the Artin ring test, tensor the injection into the finite
extension instead. For the generic
step on an irreducible Noetherian base, shrink to an affine
open and apply generic freeness on the reduction to each of
finitely many affine charts \citep[Tag 051S]{Stacks}.
Lift a basis on each chart.
The lifts generate over the base ring by nilpotence of its
nilradical. The kernel of the free presentation vanishes
modulo that ideal by flatness, hence vanishes. The coordinates
of generators of the ideal of \(Y\) in these free modules
must all vanish, a closed condition. This is the mechanism
of essential freeness
\citep[VI$_{\rm B}$, 6.2.1--6.2.3]{IVBertin91}.

For a locally closed subgroup \(Y\hookrightarrow H\) the
answer is locally closed. Choose an open \(W\) in which \(Y\)
is closed, and replace \(W\) by \(W\cap W^{-1}\). It contains
the unit. Write \(J\) for the open subgroup it generates.
The points \(b\) for which \(J_b=H_b\) form an open \(B'\).
Indeed the complement is locally constructible by Chevalley,
and the condition persists under generalization by applying
(R) over \(\operatorname{Spec}\mathcal O_{B,b}\).
On \(B'\) it suffices to impose \(Y_T=W_T\) inside \(W_T\),
since \(W_T\) generates. This closed-immersion problem on
\(W\) passes the formal test. Over a test ring the interior
of \(Y_T\) contains the part of the closed fiber in \(W_T\).
That part generates the whole closed fiber. The open subgroup
generated by this interior and its inverse therefore fills \(H_T\) by (R).
Outside \(B'\) equality is impossible even on fibers.

Apply this over \(B=G\), locally Noetherian, to
\(u:H\to G\) over \(S\), with \(H/S\) flat of finite type
satisfying (R). These hypotheses on \(H\) persist over \(B\).
For a variable \(g\) in \(G\) use the subgroups of \(H_B\)
given respectively by
\[
 gu(h)g^{-1}=u(h),\qquad gu(h)g^{-1}\in K .
\]
The first is an equalizer, hence locally closed, and closed
if \(G/S\) is separated \citep[Tag 01KM]{Stacks}.
The second is a pullback of a subgroup immersion \(K\to G\).
Thus the centralizer is a subscheme, closed in the separated
case, and the inclusion transporter is a subscheme, closed
when \(K\) is closed. For \(H,K\) both immersed, flat of
finite type and satisfying (R), equality of the conjugate of
\(H\) with \(K\) imposes also the reverse inclusion using
\(g^{-1}\). Intersect the two transporters. This gives a
finite-type immersion into the locally Noetherian \(G\),
closed for closed subgroups. Taking \(K=H\) gives the
normalizer. All inclusions here are scheme-theoretic.

This separates the two readings of the transporter on scan~10
by their functors, without deciding its superscript or the base
of the inserted finiteness clause
\citep[scans~9--10]{GrothCote91}
\citep[N91-07--09]{IVPro91}
\citep[scans~9--10]{IVK91}. The argument uses immersions.
The variant for an arbitrary finite-type subgroup monomorphism
still requires justification. For a different sufficient
hypothesis over an arbitrary base, use Bertin's construction
for essentially free sources
\citep[VI$_{\rm B}$, 6.2.3, 6.2.4(e) and the editors'
6.9(b,d)]{IVBertin91}. For flat, pure, finitely presented
sources the closed-subscheme test and its applications to
separated targets and closed subgroups are given by
Romagny \citep[A.3 and A.6--A.8]{IVRomagny91}.
Apply the closed test in each direction for equality.
A flat finitely presented group with connected fibers meets
this purity hypothesis. We use no identification of purity
with (R).

\paragraph{The group case of flattening.}\label{rs:flat-group}
For \(G\) of finite type over locally Noetherian \(S\)
satisfying (R), apply the flatness test to
\(E=\mathcal O_G\) as in Corollary~2 on scan~12.
We do not yet know that \(G_T\) is flat. Its open flat locus
\(U\) contains the closed fiber, hence the unit section since
\(T\) is local. Inversion preserves \(U\). The change of
coordinates \((x,y)\mapsto(x,xy)\) on \(U\times_T G_T\)
takes \(U\times_T U\) to an open flat over \(T\). The second
projection on this open is flat, since \(U/T\) is flat.
At each point its map on local rings is faithfully flat,
so flatness over \(T\) descends to the product point of
\(G_T\). Hence \(U\) is a subgroup. Condition (R) gives
\(U=G_T\), and the unit gives surjectivity. This verifies
the adic test for both versions.

\paragraph{The image detected by a kernel pair.}\label{rs:kernel-pair}
A morphism \(f:X\to S\) of finite presentation, with \(S\)
now arbitrary, admits a factorization
\[
          X\xrightarrow{q} Z\xrightarrow{i}S
\]
with \(q\) faithfully flat and \(i\) a monomorphism if and
only if either projection \(R=X\times_S X\to X\) is flat.
Both arrows in this factorization are of finite presentation.
The intermediate scheme is unique up to unique isomorphism
compatible with the arrows. Compare Grothendieck's Corollary~3
\citep[scans~12--13]{GrothCote91}
\citep[N91-12--13]{IVPro91}
and Murre's locally Noetherian finite-type version
\citep[\S3(A), Corollary~2, pp.~253--254]{Murre294}.
We give the finite-presentation argument directly.

\begin{proof}
For any factorization through a monomorphism,
\(X\times_Z X=R\) and \(X\simeq X\times_S Z\).
Thus \(q\) is a base change of \(f\), and the projection
is a base change of \(q\). Even flatness alone of \(q\)
gives necessity. For a faithfully flat \(q\) this identifies
\(Z\) with the sheaf quotient in either the fppf or the fpqc
topology, proving uniqueness.

Conversely, form the fppf sheaf image \(Z\) of \(f\).
It is a subfunctor of \(S\), and is the sheaf quotient
\(X/R\) since any two lifts over the same base are related.
The projections of this equivalence relation are flat and
finitely presented, so the quotient is an algebraic space
\citep[Theorem 80.10.1, Tag 04S6]{Stacks}. To compute \(q\)
over a scheme \(T\to Z\), take an fppf covering on which
the map lifts to \(X\). On each member the pullback of \(q\)
is a pullback of the projection of \(R\), which also has
a diagonal section. Thus \(q\) is faithfully flat of finite
presentation by descent \citep[Tags 02L0 and 02L2]{Stacks}.

Now \(i\) is locally of finite presentation, as one may
check fppf locally on its source using \(q\)
\citep[Tag 06EV]{Stacks}. A locally finite-type monomorphism
is separated and locally quasi-finite. Over a scheme this
makes \(Z\) a scheme \citep[Tags 0463 and 03XX]{Stacks}.
Finally \(i\) is quasi-compact since \(f\) is and \(q\)
is surjective. This proves finite presentation.
\end{proof}

In particular \(T\to S\) factors through \(Z\) exactly
when \(X_T\to T\) is faithfully flat. In one direction this
is base change of \(q\). In the other, \(X_T\) itself supplies
local lifts. Thus the fpqc covering annotation on scan~13
belongs with the singleton value of the functor. In the
formal test there, a flat open meeting the closed fiber
covers a local base by openness. After this cover the
projection of \(R\) gives flatness everywhere by descent.
This explains the last step of Murre's proof.
Effectivity of the relation here means \(R=X\times_Z X\).
The description of descent data by cartesian groupoids
\citep[Lemmas~6.15--6.16]{IVIA236}
on \href{https://hexagonmath.org/pdf/2612.03030v1\#page=328}{p.~316}
\citep[Tag 0APF]{Stacks} holds for any map and does not
by itself descend every scheme with such a datum.

The abbreviated qualifier on scan~12 matters
\citep[scans~12--13]{IVK91}
\citep[G03, CL-SA02-544]{IVDossier91}.
Over the affine line with coordinate \(t\), the map
\(D(t)\amalg V(t)\to\mathbf A^1\) is a finitely presented
monomorphism. Its self-pair is the diagonal, yet the source
is disconnected and the map is surjective, so it cannot be
an immersion. Its sheaf image is itself. Consequently one
cannot strengthen the conclusion to an immersion, even
allowing a merely flat first map. Such a map is open here
and can be restricted to its image in the intermediate scheme.

\paragraph{What a principal action supplies.}\label{rs:principal}
For a pseudo-torsor \(P\) under \(G/S\) the map
\[
 G\times_S P\longrightarrow P\times_S P,\qquad
                     (g,p)\longmapsto(gp,p)
\]
is an isomorphism. Take \(P,G\) finitely presented over \(S\).
The precise condition for the first conclusion on scan~14,
a base monomorphism over which \(P\) is faithfully flat, is
therefore flatness of \(G_P\to P\)
\citep[scan~14]{GrothCote91}
\citep[N91-14--15]{IVPro91}
\citep[G04, CL-SA02-630 and CL-SA03-052--053]{IVDossier91}.
Indeed that is exactly flatness of the second projection.
Over the resulting \(Z\), the same action isomorphism holds
and the fppf cover \(P\to Z\) trivializes the torsor by
its diagonal section. Flatness of \(G/S\) suffices.

The qualification concerns faithful flatness of the
\emph{structure map}. A trivial torsor in the sense of local
sections \citep[Tags 0498 and 049A]{Stacks} can already violate
it. Let a nonflat \(G\) act on \(P=G\) by translation. The
inverse map is \((q,p)\mapsto(qp^{-1},p)\), while the unit
splits any proposed \(Z\to S\). A split epimorphism that is
a monomorphism is invertible. This would require \(G/S\)
itself to be flat.

Three versions illustrate the defect. For the additive group
with coordinate ring \(\mathbf Z[x]/(2x,x^2)\), the primitive
coproduct respects the square relation because the cross term
is \(2x\otimes x\), and \(x\) is nonzero torsion. Over \(k[t]\)
one can instead impose just \(tx=0\) on a primitive \(x\),
again leaving nonzero torsion
\citep[V17, C13 and part 3(a), \S7]{IVSA91}.
Or take the subgroup \(S\amalg V(t)\) of the constant group
of order two over \(S=\operatorname{Spec}k[t]\), keeping
the second element only over the origin
\citep[SA02-K91-02]{IVOpus91}. Its second summand is killed
by \(t\) in the coordinate algebra. Yet for this same \(G\)
take \(P=D(t)\) with the trivial action. Both products in
the action map are \(D(t)\), and \(G_P=P\). Here \(Z=D(t)\)
works although \(G\) fails flatness elsewhere.

The second corollary on scan~14 already has the required
hypothesis. For a finitely presented homomorphism
\(u:G\to H\) with flat kernel \(N\) over \(S\),
the same change of variables gives
\(N\times_S G\simeq G\times_H G\).
Apply the result over \(H\). The image scheme represents
\(G/N\) as a sheaf in both topologies, with its group law
inherited from \(H\), since local images are closed under
multiplication and inversion. The finite presentation of
\(N/S\) follows by pullback along the unit. Compare the
application immediately after Corollary~2
\citep[p.~254]{Murre294}.

\section{Finite coefficient algebras and geometric fiber dimensions}

\begin{lemma}[Affine coefficient representation]\label{rs:lem-affine-coefficients}
Let \(A\) be a finite free \(R\)-algebra of rank \(\ell\), with basis \(e_1,\ldots,e_\ell\). For an affine \(A\)-scheme
\[
Z=\Spec A[x_j:j\in J]/(F_\lambda:\lambda\in\Lambda),
\]
the restriction of scalars is affine. Its coordinate ring is the polynomial ring in variables \(X_{qj}\), modulo all coefficients in the basis \(e_q\) of
\[
F_\lambda\left(\sum_qe_qX_{qj}\right).
\]
The bijection sends coordinates \(b_{qj}\) to \(x_j\mapsto\sum_qe_q\otimes b_{qj}\). In particular
\[
\mathcal R_{A/R}(\mathbf A^d_A)\cong\mathbf A^{\ell d}_R.
\]
Finite-presentation affine targets give finitely presented coefficient schemes.
\end{lemma}
\sourcecredit{The coefficient construction is the affine restriction-of-scalars method underlying cote~91, scans~40--42 and 53 \citep{GrothCote91}. The maps fix the nilpotent and arbitrary-test-ring scope used in the dimension and lifting arguments.}
\paragraph{Method provenance.}
\begingroup\emergencystretch=2em
This is the coefficient method underlying Grothendieck's affine restriction and local-coordinate arguments on scans~40--42 and 53 \citep{GrothCote91}. The present proof expands every relation in a fixed basis and gives both algebra-map directions, including arbitrary test rings. The method is credited as classical, while the displayed scope is proved in full.\par
\endgroup
\begin{proof}\label{rs:lem-affine-coefficients:proof}
For an \(R\)-algebra \(B\), an \(A\)-algebra map from the displayed target ring to \(A\otimes_RB\) is determined by the images of the \(x_j\). The basis gives unique coefficients \(b_{qj}\). Each relation holds exactly when all its basis coefficients vanish, giving precisely the proposed coordinate ring. Conversely any such coefficient list defines the homomorphism. These maps are inverse and commute with every \(B\to B'\). The representing identifications on affine tests glue on all schemes because both morphism functors are Zariski sheaves. With finitely many generators and relations, the number of coefficient variables and equations is finite. The affine-space formula is the case with no relations.
\end{proof}

\begin{theorem}[The length-weighted fiber formula]\label{rs:thm-weighted-dimensions}
Let \(f:T\to S\) be finite locally free of constant rank \(n\), let \(g:X\to Y\) be smooth, and suppose \(H_X,H_Y\) represent the restrictions of scalars. Let \(h:H_X\to H_Y\) be induced by composition with \(g\). For a geometric point \(\bar y:\Spec\Omega\to H_Y\), let \(y:T_\Omega\to Y\) be its section and put
\[
Z=T_\Omega\times_YX,\qquad
T_\Omega=\coprod_{i=1}^r\Spec A_i,\qquad
\ell_i=\dim_\Omega A_i,\qquad \sum_i\ell_i=n.
\]
Here \(A_i\) are local Artinian algebras with residue field \(\Omega\). Write \(Z_i=Z\times_{T_\Omega}\Spec A_i\), and let \(D_i(\bar y)\) be the dimensions of the irreducible components of its closed geometric fiber. The component-dimension set of \(H_{\bar y}\) is exactly
\[
\left\{\sum_{i=1}^r\ell_i d_i:
d_i\in D_i(\bar y)\text{ for every }i\right\}.
\]
An empty factor gives an empty set. At \(n=0\), the fiber is \(\Spec\Omega\) and the set is \(\{0\}\). In pure relative dimension \(d\), every nonempty fiber component has dimension \(nd\).
\end{theorem}
\sourcecredit{Grothendieck, cote~91, scans~42, 50, 52--53, including the pure-dimension statement and its local-coordinate proof \citep{GrothCote91}. The literal set formula on p.~52 and its reversal-only interpretation are tested below. Smooth coordinates and preservation of étaleness under finite locally free restriction are the exact inputs \citep[Tags~054L and 05YD]{Stacks}.}
\paragraph{Method provenance.}
We follow Grothendieck's smooth local-coordinate argument on scan~53 \citep{GrothCote91}, using the exact coordinate and étale-restriction theorems, Stacks Tags~054L and 05YD \citep{Stacks}. We retain every Artinian length, realize each component choice, and use the corrected nilpotent quotient arrow in applying that method.
\begin{proof}\label{rs:thm-weighted-dimensions:proof}
Lemma~\ref{rs:lem-section-fibres-opens} gives the actual isomorphism
\[
H_{\bar y}\cong\mathcal R_{T_\Omega/\Omega}(Z).
\]
Restriction to the disjoint open and closed factors has inverse gluing, so this functor is \(\prod_i\mathcal R_{A_i/\Omega}(Z_i)\). The decomposition and residue fields follow from the structure of a finite-dimensional algebra over the algebraically closed field \(\Omega\).

At a section \(x_i:\Spec A_i\to Z_i\), choose a smooth affine coordinate neighborhood \(U_i\) of its closed point and an étale map
\[
U_i\longrightarrow\mathbf A^{d_i}_{A_i}.
\]
The one-point source factors through \(U_i\). Its landing locus is open by Lemma~\ref{rs:lem-section-fibres-opens}, and its restriction is an affine coefficient scheme by Lemma~\ref{rs:lem-affine-coefficients}. Restricting the étale map is étale, with target \(\mathbf A^{\ell_i d_i}_\Omega\). To make its infinitesimal direction explicit, for a nilpotent ideal \(I\subseteq B\) the ring map is the surjection
\[
A_i\otimes_\Omega B\twoheadrightarrow
A_i\otimes_\Omega(B/I)
\cong(A_i\otimes_\Omega B)/(A_i\otimes_\Omega I).
\]
Exactness of tensoring over \(\Omega\) identifies the kernel, and its nilpotence follows from that of \(I\). On spectra this is the reversed closed immersion. The unique étale lift is exactly the required restricted lift. The cited étale-restriction theorem supplies the local finite presentation as well. Products of these coefficient charts give a smooth chart of dimension \(\sum_i\ell_i d_i\).

These charts cover all points of the represented fiber. Indeed, a point with residue field \(K\) gives sections on \(\Spec(A_i\otimes_\Omega K)\). Each of these algebras is local Artinian: its nilpotent maximal ideal has quotient \(K\). Choose \(U_i\) around the image of its unique point in \(Z_i\). Smooth coordinates exist around that point in \(Z_i\), and the section factors through the chosen open. The product coefficient chart therefore contains the original point of \(H_{\bar y}\). Thus the fiber scheme is smooth over \(\Omega\).

Every choice of components occurs. Choose an \(\Omega\)-point on each chosen component of the smooth closed fiber and an étale coordinate neighborhood as above. Lift its affine coordinates along \(\Omega\to A_i\). Formal étaleness lifts the selected point uniquely over the nilpotent closed immersion \(\Spec\Omega\hookrightarrow\Spec A_i\), giving a section. Its product has the stated dimension. Conversely every section has a chart of the stated dimension. A smooth scheme over a field is locally Noetherian and regular. Its irreducible components are locally disjoint, and the smooth dimension is constant on each of them. Every component has a closed point in a finite-type affine neighborhood. The two chart arguments therefore prove both inclusions in the displayed component-dimension set.

If one closed fiber is empty, no section can meet that factor, and both sets are empty. For the empty finite source the section functor is terminal and is represented by \(\Spec\Omega\); the empty product and empty sum give the stated endpoint. The pure-dimension formula follows from \(\sum_i\ell_i=n\). Aggregate dimension sets over a point of \(S\) are unions over the actual compatible sections \(y:T_\Omega\to Y\) occurring in \(H_Y\), not over unrelated target points.
\end{proof}

\begin{example}[Split and infinitesimal quadratic controls]\label{rs:ex-dimension-controls}
The split rank-one quadratic algebra of Chapter~\ref{ch:regular} has the exact isomorphisms
\[
R[z]/(z^2-z)\longleftrightarrow R\times R,\qquad
a+bz\longmapsto(a,a+b),\qquad
(u,v)\longmapsto u+(v-u)z.
\]
For \(T=\Spec k\sqcup\Spec k\), \(Y=T\), and \(X=\mathbf A^1_T\), the restricted schemes are \(H_Y=\Spec k\), \(H_X=\mathbf A^2_k\). Thus the source component dimensions are \(\{1\}\), the restricted ones \(\{2\}\), and the literal formula \(D=2D'\) fails. Putting \(\Spec k\sqcup\mathbf A^1_k\) over each component instead gives \(D=\{0,1\}\), \(D'=\{0,1,2\}\), so the reversed formula \(D'=2D\) also fails.

The algebra from Example~\ref{rf:ex-period-small-rings} has
\[
B_5\otimes\mathbf F_5
=\mathbf F_5[U]/((U-2)^2)
\xrightarrow{\sim}\mathbf F_5[\varepsilon]/(\varepsilon^2),
\qquad U\longmapsto2+\varepsilon,
\]
with inverse \(\varepsilon\mapsto U-2\). After extension to an algebraically closed field of characteristic five, its restricted affine line is again an affine plane, now from a single factor of length two.
\end{example}
\sourcecredit{The orientation and mixed-dimension controls test cote~91, scan~52. The split algebra is the rank-one invariant polynomial following Proposition~\ref{rf:prop-ring-quadric-loci}; the length-two algebra is precisely Example~\ref{rf:ex-period-small-rings}, with the same sources for the manuscript, the compilation and the expanded paper.}
\paragraph{Method provenance.}
We evaluate the split and mixed-component controls for the formula on scan~52 \citep{GrothCote91}. The quadratic algebra maps use exactly the parameter equations in Proposition~\ref{rf:prop-ring-quadric-loci} and Example~\ref{rf:ex-period-small-rings}, retaining those credits. We prove the stated relations over every test algebra by coefficient extraction.
\begin{proof}\label{rs:ex-dimension-controls:proof}
The two split-algebra maps preserve products because \(z^2=z\), and substitution proves that they are inverse. For every test algebra \(B\), sections of the affine line over the split source are pairs in \(B^2\), giving \(\mathbf A^2_k\). In coefficient coordinates \(a+bz\), the split values are \((a,a+b)\) and the inverse coefficients are \((u,v-u)\). For the second control the restriction is
\[
(\Spec k\sqcup\mathbf A^1_k)^2,
\]
whose four components have dimensions \(0,1,1,2\). This proves both asserted failures.

Modulo five, \(U^2+U-1=(U-2)^2\), so the displayed algebra maps are inverse. For any test algebra, the inverse maps \((a,b)\mapsto a+b\varepsilon\) and coefficient extraction identify the restricted affine line with an affine plane. Its one geometric source point has length two. Counting only its point, with no length weight, would give dimension one, whereas these exact coordinates give two.
\end{proof}

\section{Smooth lifting over finite fibers}

\begin{theorem}[Surjectivity after finite restriction]\label{rs:thm-smooth-surjectivity}
Let \(f:T\to S\) be finite and \(g:X\to Y\) smooth and surjective as a morphism of \(T\)-schemes. Suppose \(R_X,R_Y\) represent their restrictions of scalars. Then \(R_X\to R_Y\) is surjective. A point of \(R_Y\) has a lift after a finite extension of its residue field. No local freeness of \(f\) or nonemptiness of all its fibers is required.
\end{theorem}
\sourcecredit{Corollary~4 on cote~91, scan~55, inherits the lifting hypothesis of clause~(i) on scans~50--53 \citep{GrothCote91}. The source's term \emph{simple} is retained through that smooth lifting scope. The finite-source proof below uses the infinitesimal characterization of smoothness \citep[Tags~02H6 and 01V7]{Stacks}.}
\paragraph{Method provenance.}
We use the smooth infinitesimal lifting in\linebreak Grothendieck's scans~50--55 \citep{GrothCote91}; the precise modern inputs are Stacks Tags~02H6 and 01V7 \citep{Stacks}. We give the finite Artinian decomposition and finite-extension descent explicitly, with no added local-freeness hypothesis on the source.
\begin{proof}\label{rs:thm-smooth-surjectivity:proof}
Let \(y\in R_Y\), \(K=\kappa(y)\). Its representing section \(a:T_K\to Y\) pulls \(g\) back to a smooth surjective map \(P=X\times_YT_K\to T_K\). A section after a field extension \(K\to L\) gives a point of \(R_X(L)\) mapping to the base change of \(y\), by the inverse maps of Lemma~\ref{rs:lem-section-fibres-opens}.

Pass first to an algebraic closure \(\Omega/K\). The empty scheme \(T_\Omega\) has its unique section. Otherwise write \(T_\Omega=\coprod_j\Spec D_j\), where \(D_j\) are local Artinian \(\Omega\)-algebras, with residue fields \(\Omega\) and nilpotent maximal ideals \(\mathfrak m_j\). Each closed fiber of \(P_\Omega\to T_\Omega\) is a nonempty smooth scheme over \(\Omega\). A nonempty affine finite-type neighborhood has a closed point, and Zariski's lemma makes its residue field \(\Omega\). Choose that rational point.

Smoothness lifts it successively from \(D_j/\mathfrak m_j\) to \(D_j/\mathfrak m_j^r\) until \(\mathfrak m_j^r=0\). The step from exponent \(r\) to \(r+1\) has square-zero ideal \(\mathfrak m_j^r/\mathfrak m_j^{r+1}\). The smooth lifting property provides lifts locally on the test scheme; a local Artinian scheme has one point, so its neighborhood is the whole scheme. Equivalently, on a standard smooth affine chart the invertible Jacobian minor corrects the residual equations in that square-zero ideal; higher correction terms vanish. This produces a section over each \(\Spec D_j\). They glue over the disjoint components to a section over \(T_\Omega\).

The resulting \(\Omega\)-point of \(R_X\) lies over \(y\), proving surjectivity. For the finite-extension refinement, \(P\) is locally of finite type over \(K\), since it is smooth over the finite \(K\)-scheme \(T_K\). The finite-coefficient descent in the proof of Proposition~\ref{rs:prop-finite-field-cover} descends this section to a finitely generated \(K\)-subalgebra \(C\subseteq\Omega\), with its \(T_K\)-linearity. Its generators are algebraic over \(K\), so \(C\) is finite-dimensional and a domain, hence a field. Taking \(L=C\) proves the refinement.
\end{proof}

\begin{example}[A finite free surjection with empty restriction]\label{rs:ex-finite-free-lifting-failure}
For every field \(k\), put
\[
\begin{gathered}
S=\Spec k,\quad D=k[\varepsilon]/(\varepsilon^2),\quad T=Y=\Spec D,\\
C=D[z]/(z^2-\varepsilon),\quad X=\Spec C.
\end{gathered}
\]
Both \(f:T\to S\) and \(g:X\to Y\) are finite free of rank \(2\), and \(g\) is surjective. Their restriction schemes satisfy \(R_Y=S\) and \(R_X=\varnothing\). This failure of surjectivity of \(R_X\to R_Y\) occurs in every characteristic.
\end{example}
\sourcecredit{We connect this stronger deletion control to a reduced closed immersion by the explicit closed immersion below. In characteristic five, its source algebra is exactly the algebra of Example~\ref{rf:ex-period-small-rings} under \(U\mapsto2+\varepsilon\).}
\paragraph{Method provenance.}
We use the coefficient representation of Lemma~\ref{rs:lem-affine-coefficients} and the displayed integral polynomial identity. The actual closed immersion from the earlier reduced control identifies their relation. We calculate the finite-free control by direct coefficient elimination.
\begin{proof}\label{rs:ex-finite-free-lifting-failure:proof}
The bases \(1,\varepsilon\) and \(1,z\), the latter obtained by division by the monic polynomial \(z^2-\varepsilon\), prove the two finite free ranks. The sole point of \(\Spec D\) has nonzero fiber \(k[z]/(z^2)\), proving surjectivity.

For any commutative \(k\)-algebra \(A\), a \(T\)-map \(\Spec(A[\varepsilon]/\varepsilon^2)\to X\) is determined by \(z\mapsto a+b\varepsilon\). Its exact coefficient equations are
\[
a^2=0,\qquad 2ab=1.
\]
Their universal certificate in \(\mathbf Z[a,b]\) is
\[
1=4b^2a^2-(2ab-1)(2ab+1).
\]
Consequently their representing ring \(k[a,b]/(a^2,2ab-1)\) is zero. This uses no reducedness or division by \(2\). Every nonempty test scheme has a nonempty affine open and would give the impossible affine test map on that open. The empty test scheme has its unique map. Thus the whole scheme functor is represented by \(\varnothing\). Since \(Y=T\), its section functor is terminal over \(S\), so \(R_Y=S\).

The map \(\Spec k\to X\) given by \(z=\varepsilon=0\) is a closed immersion; its defining quotient is \(C/(z)=k\). Its composite to \(T\) is the reduced closed immersion used in the earlier control. Finally, the residue-field point \(z=0\) cannot lift along \(\Spec k\hookrightarrow\Spec D\), by the same coefficient calculation with \(A=k\). That immersion has square-zero ideal, and its one-point target admits no smaller covering neighborhood. This directly verifies failure of smooth infinitesimal lifting for \(g\).
\end{proof}

\section{Point evaluation and exact counting bounds}

The source's étale case allows \(T/S\) of finite type without requiring it finite: the amendment on scan~50 and its continuation on page~51 retain that domain. Its numerical discussion has finite upper bounds \(n\) for geometric fiber cardinalities of \(g\) and \(\nu\) for the number of connected components of a geometric fiber of \(T/S\). Finite type over an arbitrary non-quasi-compact base is not being used to assert the existence of those uniform finite maxima.

\begin{proposition}[Evaluation on connected components]\label{rs:prop-etale-count}
Let \(f:T\to S\) be of finite type, let \(g:X\to Y\) be étale and separated over \(T\), and suppose their restrictions are represented. For a geometric point \(\bar y:\Spec\Omega\to R_Y\), set \(Z=T_\Omega\times_YX\), using its section. Write \(T_\Omega=\coprod_{i=1}^cC_i\) for its connected components and choose an \(\Omega\)-point \(t_i\in C_i\). Evaluation is injective:
\[
\operatorname{ev}:(R_X)_{\bar y}(\Omega)\longrightarrow
\prod_{i=1}^cZ_{t_i}(\Omega),\qquad s\longmapsto(s(t_i))_i.
\]
Consequently, with \(n_i=\#Z_{t_i}(\Omega)\),
\[
\#(R_X)_{\bar y}(\Omega)\leq\prod_i n_i.
\]
The empty product is \(1\). Under finite bounds \(n_i\leq n\) and \(c\leq\nu\), the full-domain bound is
\[
\#(R_X)_{\bar y}(\Omega)\leq\max(1,n)^\nu.
\]
For \(n\geq1\) this equals \(n^\nu\). When \(T_\Omega\) is finite over \(\Omega\), the same evaluation map is injective without separatedness of \(g\).
\end{proposition}
\sourcecredit{Corollary~1 on cote~91, scans~51--52, uses point evaluation to obtain a bound \citep{GrothCote91}. The exact diagonal argument and residue-field requirement are classical \citep[Tag~024S, Proposition~41.6.3]{Stacks}. The zero-cardinality endpoint and finite-source subdomain are retained explicitly.}
\paragraph{Method provenance.}
The point-evaluation route is Grothendieck's argument on scans~51--52 \citep{GrothCote91}. The corrected method uses the open and closed equalizer of sections, including residue-field maps, in Stacks Tag~024S, Proposition~41.6.3 \citep{Stacks}. The proof separately verifies the empty-source bound and the finite-source case without separatedness.
\begin{proof}\label{rs:prop-etale-count:proof}
The first part of Lemma~\ref{rs:lem-section-fibres-opens}, which has no finite-source requirement, identifies the fiber with sections of \(Z\to T_\Omega\). The scheme \(T_\Omega\) is of finite type over a field, hence Noetherian with finitely many connected components, each open and closed. A nonempty affine finite-type neighborhood on each component has an \(\Omega\)-point by Zariski's lemma, so the choices \(t_i\) exist.

The equalizer of two sections is the pullback of \(\Delta_{Z/T_\Omega}\). This diagonal is open because the morphism is unramified and closed because it is separated. Equality of their \(\Omega\)-points at \(t_i\) includes equality of residue-field maps, so the equalizer contains \(t_i\). Its intersection with the connected scheme \(C_i\) is a nonempty open and closed subscheme and is therefore all of \(C_i\). This is equality of the morphisms, including their sheaf maps. Evaluation is injective and gives the product bound.

For \(c=0\), the source is empty and its section is unique. For \(c>0\) and \(n=0\), the product is zero. For \(n\geq1\), it is at most \(n^c\leq n^\nu\). These cases prove the uniform formula as stated.

Finally, over a finite \(\Omega\)-scheme each connected component has one point. Without separatedness the equalizer is still an open subscheme. Containing that point makes it the entire component, so the same proof of injectivity applies. The argument proves this assertion in its exact finite subdomain, independently of the nonfinite control below.
\end{proof}

\begin{example}[Two doubled points and a represented four-section functor]\label{rs:ex-doubled-points}
Let \(k\) be algebraically closed, \(S=\Spec k\), \(T=Y=\mathbf A^1_k\). Glue two copies \(X_0,X_1\) of \(T\) by the identity over \(W=T\setminus\{0,1\}\), and let \(g:X\to T\) be their chart map. Then \(g\) is étale and of finite type, its maximal geometric fiber cardinality is \(n=2\), and \(T\) is connected. Nevertheless
\[
\mathcal R_{T/k}(X)\cong\coprod_{a,b\in\{0,1\}}\Spec k,\qquad
\mathcal R_{T/k}(Y)=\Spec k.
\]
Restriction to \(T_0=V(t(t-1))\subseteq T\) gives an isomorphism
\[
\mathcal R_{T/k}(X)\xrightarrow{\sim}
\mathcal R_{T_0/k}(X\times_TT_0).
\]
Its right side is a restriction over the split quadratic algebra of Chapter~\ref{ch:regular}.
\end{example}
\sourcecredit{We test the actual numerical assertion of cote~91, scans~50--52, in its allowed nonfinite finite-type source domain. We strengthen the doubled-origin construction to a two-point version with arbitrary-test-scheme maps. For the finite restriction, we use the exact split quadratic algebra following Proposition~\ref{rf:prop-ring-quadric-loci}.}
\paragraph{Method provenance.}
A two-point strengthening of the doubled-origin construction, with a four-section calculation, tests the numerical bound itself in the nonfinite domain allowed on scans~50--51 \citep{GrothCote91}. We use the open-chart gluing maps of Theorem~\ref{rs:thm-open-gluing} and identify the finite restriction by the Chapter~\ref{ch:regular} quadratic algebra.
\begin{proof}\label{rs:ex-doubled-points:proof}
Each chart is an isomorphism onto \(T\), so \(g\) is étale. The two affine charts also prove finite type and quasi-compactness. Its fiber is a singleton away from \(0,1\) and has two points at each of them. Thus \(n=2\), while the connected-component bound for \(T\) is \(\nu=1\).

For any \(k\)-scheme \(B\), a section on \(T_B\) restricts at each \(j_B=\{j\}\times B\), \(j=0,1\), to a section of two disjoint copies of \(B\). This is a clopen two-part decomposition of \(B\) for each \(j\), hence a four-part decomposition
\[
B=\coprod_{a,b\in\{0,1\}}B_{ab}.
\]
Conversely, on \(B_{ab}\) choose chart \(a\) at \(0\) and chart \(b\) at \(1\). For \(a=b\), use that chart everywhere. For \(a\ne b\), use chart \(a\) on \(T_{B_{ab}}\setminus1_{B_{ab}}\) and chart \(b\) on \(T_{B_{ab}}\setminus0_{B_{ab}}\). Their intersection is \(W_{B_{ab}}\), where the chart maps have been identified, so they glue. Then glue over the disjoint pieces \(B_{ab}\).

These are inverse operations on arbitrary schemes. Indeed, on the first indicated open the branch data puts the image in chart \(a\): at \(0\) it selects that branch, and elsewhere the image is in the common chart overlap. Factorization through an open is determined by the image. A section whose image is in one chart is the inverse of that chart isomorphism, so its sheaf map is determined as well. The same applies to the second open and to the case \(a=b\). The construction commutes with every base change in \(B\). A four-part clopen decomposition is exactly a map to the displayed four-point scheme, proving representability and its naturality.

Both restrictions are of finite type, so the standing representability and finiteness conditions of the source hold. The fiber cardinality is four, whereas \(2^1=2\). All four sections agree away from \(0,1\), so evaluation at any such point also fails to be injective.

The maps in Example~\ref{rs:ex-dimension-controls}, with \(z\mapsto t\), give \(k[t]/(t^2-t)\cong k\times k\). Over \(T_0\), both branches persist and \(X\times_TT_0=T_0\sqcup T_0\). Its section functor records the same two independent clopen branch choices. Restriction retains those choices, and the gluing construction just given is its inverse. Thus the restriction map is an isomorphism of functors. The connected-component numbers of the two sources are one and two, respectively; the finite-source value \(2^2=4\) is exact.
\end{proof}

\begin{example}[The zero-cardinality endpoint]\label{rs:ex-zero-count}
Let \(S=S_1\sqcup S_2\), with \(S_i=\Spec k\), let \(T=Y=S_1\), and let \(X=\varnothing\). The map \(g:X\to Y\) is separated, étale, and of finite type. Its geometric fiber bound is \(n=0\), and the maximal number of connected components of a source fiber is \(\nu=1\). Yet the represented restriction map is \(S_2\hookrightarrow S\), whose fiber at \(S_2\) is a singleton.
\end{example}
\sourcecredit{We test the numerical assertion on cote~91, scans~51--52. This endpoint control verifies the need for the full-domain bound in Proposition~\ref{rs:prop-etale-count}, even after adding target separatedness.}
\paragraph{Method provenance.}
We test the endpoint of Grothendieck's counting expression on scans~51--52 \citep{GrothCote91}. We use the exact identity between an empty-source section and factorization through a complementary clopen base, retaining the source's numerical parameters without an added positivity hypothesis.
\begin{proof}\label{rs:ex-zero-count:proof}
The source map is a finite open and closed immersion, locally free of rank one on \(S_1\) and zero on \(S_2\). For a test scheme \(B\to S\), a section to \(X\) exists precisely when \(T_B\) is empty. This is equivalent to factorization of \(B\to S\) through \(S_2\), and then the section is unique. Thus \(R_X=S_2\), while the terminal target \(Y=T\) gives \(R_Y=S\). The singleton fiber has cardinality one and \(0^1=0\), proving failure of the unqualified expression.
\end{proof}

\section{Constructible descent and the size of a Boolean expression}

For a topological space \(Z\), an open \(U\) is retrocompact when \(U\cap V\) is quasi-compact for every quasi-compact open \(V\). Let \(\operatorname{Cons}(Z)\) be the Boolean algebra generated by retrocompact opens. Local constructibility means constructibility on an original open neighborhood of every point. The constructible topology \(Z^c\) is generated by retrocompact opens and their complements. These are the global and local conventions of EGA \(0_{\mathrm{III}}\), 9.1.1--12 \citep{EGAIII1}; they retain the finite Boolean-expression requirement in the global notion.

\begin{lemma}[Compact basis opens in the constructible topology]\label{rs:lem-constructible-topology}
Let \(Z\) be \(T_0\) with a basis of retrocompact opens compact in \(Z^c\). Then \(Z^c\) is Hausdorff. Every quasi-compact original open is retrocompact and compact clopen in \(Z^c\). For every original open \(W\), its intrinsic constructible topology is the subspace topology of \(Z^c\), and \(W\) inherits the same hypotheses. The clopen subsets of \(Z^c\) are exactly the locally constructible subsets. For quasi-compact \(Z\), they are exactly \(\operatorname{Cons}(Z)\).
\end{lemma}
\sourcecredit{The topological setting is the one surrounding the corollaries on cote~91, scans~108--110 \citep{GrothCote91}. The proof makes the compact-basis and local/global steps explicit; the constructibility conventions are those just cited from EGA.}
\paragraph{Method provenance.}
We use the global and local definitions in EGA~\(0_{\mathrm{III}}\), 9.1.1--12 \citep{EGAIII1}, for the source comparison in Grothendieck's scans~108--110 \citep{GrothCote91}. We give the compact-basis argument, restriction to arbitrary original opens, and the finite Boolean-expression step used by the descent theorem.
\begin{proof}\label{rs:lem-constructible-topology:proof}
Distinct points are separated in the \(T_0\) sense by an original open, hence by a basis member contained in it. That member and its complement are disjoint neighborhoods in \(Z^c\), proving Hausdorffness. Every original open is open in \(Z^c\), so a constructibly compact basis member is originally quasi-compact. A quasi-compact original open \(Q\) has a finite cover by such members. Their finite union is constructibly compact and retrocompact: its intersection with a quasi-compact open is a finite union of quasi-compact sets. Thus \(Q\) is also clopen in \(Z^c\).

A globally retrocompact open restricts to a relatively retrocompact open in \(W\), since a quasi-compact open of an open subspace is also a quasi-compact open of the whole space. Conversely, let \(R\) be retrocompact in \(W\), and take \(z\in W\setminus R\). Choose a specified basis member \(B\) with \(z\in B\subseteq W\). The intersection \(R\cap B\) is a quasi-compact original open, hence clopen in \(Z^c\). Thus \(B\setminus R\) is constructibly open. These sets cover \(W\setminus R\), while \(R\) is originally and hence constructibly open. All intrinsic generators on \(W\) are therefore subspace-clopen. This proves equality of the two topologies and inheritance of the hypotheses.

An originally quasi-compact \(Z\) has a finite cover by the compact basis members, hence \(Z^c\) is compact Hausdorff. Every constructible subset is clopen. Conversely, a clopen subset is compact, and its cover by basic finite Boolean expressions has a finite subcover, making it constructible.

A locally constructible subset and its complement are open in \(Z^c\), by the just-proved equality of subspace topologies on the local neighborhoods. Conversely a clopen subset intersects each compact basis member in a compact clopen set. The preceding compact argument makes that intersection constructible in the member. Such members cover \(Z\), proving the local characterization.
\end{proof}

\begin{theorem}[Constructibility under a surjection]\label{rs:thm-constructible-descent}
Let \(X,Y\) satisfy Lemma~\ref{rs:lem-constructible-topology}, and let \(f:X\to Y\) be continuous and surjective. Assume that for every pair of opens \(V\subseteq U\subseteq Y\), retrocompactness of \(V\) in \(U\) implies retrocompactness of \(f^{-1}(V)\) in \(f^{-1}(U)\). For quasi-compact \(X,Y\), every subset \(E\subseteq Y\) satisfies
\[
E\in\operatorname{Cons}(Y)
\quad\Longleftrightarrow\quad
f^{-1}(E)\in\operatorname{Cons}(X).
\]
For quasi-compact \(f\), without quasi-compactness of the two spaces, the exact equivalence is
\[
E\in\operatorname{LocCons}(Y)
\quad\Longleftrightarrow\quad
f^{-1}(E)\in\operatorname{LocCons}(X).
\]
\end{theorem}
\sourcecredit{Cote~91, scan~110, Corollary~3(iii), with the surrounding compact and local hypotheses stated explicitly \citep{GrothCote91}. Its internal reference to \emph{lemme 1} remains an editorial ambiguity; the two complete formulations here do not choose an unproved antecedent. The inverse-image argument is the subset \(E\).}
\paragraph{Method provenance.}
We send compact clopens through a continuous surjection into a Hausdorff space, then apply this calculation on quasi-compact basis opens, following the source discussion on scans~108--110 \citep{GrothCote91}. We retain the EGA global/local conventions \citep[\(0_{\mathrm{III}}\), 9.1.1--12]{EGAIII1}. The manuscript's ambiguous internal antecedent remains unresolved.
\begin{proof}\label{rs:thm-constructible-descent:proof}
Taking \(U=Y\), inverse image carries every retrocompact open of \(Y\) to one of \(X\). It therefore carries finite Boolean expressions to finite Boolean expressions and makes \(f^c:X^c\to Y^c\) continuous.

At the compact scope, suppose \(f^{-1}(E)\) is constructible. It and its complement are closed in compact \(X^c\), hence compact. Their images are closed in Hausdorff \(Y^c\). Surjectivity identifies the images as \(E\) and \(Y\setminus E\), so \(E\) is clopen and hence constructible by the preceding lemma. The other direction is the Boolean inverse-image calculation.

For the local forward direction, pull back a constructible expression for \(E\cap U\) on each original neighborhood \(U\). The full relative-retrocompactness hypothesis preserves its generators, so these expressions prove local constructibility on \(X\). For reflection, take a compact basis open \(V\subseteq Y\). It is originally quasi-compact, and quasi-compactness of \(f\) makes \(f^{-1}(V)\) quasi-compact. The restricted surjection inherits all the space and relative-retrocompactness hypotheses. A locally constructible inverse image becomes globally constructible on \(f^{-1}(V)\), by the lemma. The compact result gives \(E\cap V\in\operatorname{Cons}(V)\). These \(V\) cover \(Y\), proving local constructibility.
\end{proof}

\begin{example}[Unbounded alternation defeats global descent]\label{rs:ex-global-constructibility}
Let \(Y=\coprod_{m\geq1}C_m\), where \(C_m=\{0,\ldots,m\}\) has the topology of upper sets. Give the same set \(X\) the discrete topology, and let \(f:X\to Y\) be the identity on the underlying set. This map meets every hypothesis of the noncompact theorem, including quasi-compactness and relative-retrocompactness preservation. For
\[
E=\{(m,j):j\text{ is even}\},
\]
the set \(f^{-1}(E)\) is globally constructible, while \(E\) is locally constructible but not globally constructible.
\end{example}
\sourcecredit{We use the finite-chain construction to test the explicit noncompact global replacement of Theorem~\ref{rs:thm-constructible-descent}. The source's ambiguous antecedent remains unresolved.}
\paragraph{Method provenance.}
We test the noncompact global reading of the descent assertion on scan~110 \citep{GrothCote91}. We count the switches available to a finite list of open-set indicators in the finite-chain control.
\begin{proof}\label{rs:ex-global-constructibility:proof}
Every quasi-compact open in any open subspace meets only finitely many of the open components, so is finite. Thus every relative open is retrocompact. The tails
\[
V_{m,j}=\{(m,k):j\leq k\leq m\}
\]
are a finite-open basis for the \(T_0\) space \(Y\). Each singleton is \(V_{m,j}\setminus V_{m,j+1}\), with the final singleton a tail itself. Consequently both constructible topologies are discrete, and the specified finite basis opens are compact. The map \(f\) is continuous and surjective; inverse images of quasi-compact opens are finite, proving quasi-compactness. Its relative condition follows from the already proved relative-retrocompactness assertion.

The inverse image of \(E\) is an open retrocompact subset of discrete \(X\). On each open component of \(Y\), every subset is constructible, so \(E\) is locally constructible. Suppose \(E\) were a Boolean expression in \(r\) opens \(W_1,\ldots,W_r\). Along any ordered chain each membership indicator changes at most once, from zero to one. The vector of \(r\) indicators therefore changes on at most \(r\) edges, and any Boolean function of that vector changes on at most those edges. The indicator of \(E\) changes on all \(m\) edges of \(C_m\). Taking \(m=r+1\) gives the contradiction.
\end{proof}

\begin{example}[The literal inverse-image variable at compact scope]\label{rs:ex-literal-variable}
Let \(Z=\{\eta\}\sqcup\mathbf N\), with nonempty opens \(Z\setminus F\) for finite \(F\subseteq\mathbf N\), and let \(f=\id_Z\). This is a compact example satisfying the topological hypotheses and all relative-retrocompactness conditions. Its constructible Boolean algebra is exactly
\[
\operatorname{Cons}(Z)=
\{F\subseteq\mathbf N:F\text{ finite}\}
\ \cup\
\{Z\setminus F:F\subseteq\mathbf N,\ F\text{ finite}\}.
\]
For \(E=\mathbf N\), one has \(E\notin\operatorname{Cons}(Z)\) but \(f^{-1}(Z)=Z\in\operatorname{Cons}(Z)\).
\end{example}
\sourcecredit{We isolate the \(E\)/\(Y\) argument in cote~91, scan~110 \citep{GrothCote91}, without relying on a noncompact reading of its unresolved antecedent.}
\paragraph{Method provenance.}
We isolate the literal inverse-image variable on scan~110 \citep{GrothCote91} by a compact control. We compute the entire Boolean algebra and the identity map directly; the conclusion uses no choice of the unresolved internal-reference reading.
\begin{proof}\label{rs:ex-literal-variable:proof}
An open omitting one natural-number point separates that point from \(\eta\) and separates distinct natural numbers in the \(T_0\) sense. A cover contains a neighborhood of \(\eta\), leaving only finitely many points for a finite further subcover. The same proof applies to every nonempty open subspace and its nonempty opens, so all these relative opens are quasi-compact and retrocompact.

In the constructible topology each natural number is isolated and \(\eta\) has cofinite neighborhoods. Singleton neighborhoods separate natural numbers; \(\{n\}\) and \(Z\setminus\{n\}\) separate \(n\) and \(\eta\). The cover argument again proves compactness. Every original open is clopen there, hence compact. The displayed family is a Boolean algebra containing the original opens. Conversely every finite subset is a finite union of singleton complements of original opens. This proves the exact Boolean-algebra description, from which the two assertions for \(E\) follow. The identity map satisfies all the required morphism properties.
\end{proof}

\paragraph{The adjacent image assertion.}\label{rs:par-image-note-control}
The bracketed note after Corollary~1 on cote~91, scan~110, also says that \(f\) sends constructible parts to constructible parts \citep{GrothCote91}. The cofinite space \(Z=\{\eta\}\sqcup\mathbf N\) of Example~\ref{rs:ex-literal-variable} tests that assertion directly. Let \(P=\{\eta\}\) and let \(j:P\hookrightarrow Z\) be the inclusion. The example verifies the required \(T_0\) property and constructibly compact retrocompact basis for \(Z\); the one-point space \(P\) has the same properties. The inverse image of every original open is \(P\) or empty, so \(j\) is continuous, quasi-compact, and preserves every relative-retrocompactness condition. Its constructible-topology map is the closed embedding of \(\{\eta\}\); for every continuous \(h:Q\to Z^c\), the projection \((\eta,q)\mapsto q\) and its inverse \(q\mapsto(\eta,q)\) identify its base change with the inclusion of the closed set \(h^{-1}(\{\eta\})\). Its fibers are empty or one-point, so this map is proper. Yet \(P\) is constructible and \(j(P)=\{\eta\}\) is not, by the example's complete Boolean-algebra calculation. Theorem~\ref{rs:thm-constructible-descent} uses images of both complementary inverse images under a surjection, which are complementary closed sets. It does not use this adjacent image assertion.

\section{Bounded Laurent units and strict coefficient stages}

For \(n\geq0\), consider the functor on commutative rings
\[
G_n(A)=\{u\in A((t))^\times:u,u^{-1}\in t^{-n}A[[t]]\}.
\]
The two simultaneous coefficient bounds retain infinitesimal directions that are invisible on field-valued orders. The source defines the corresponding coefficient scheme on cote~91, scans~134--135. We use its displayed ring as the convention for this functor and retain that ring presentation in the calculations below. The discrepancy in the source's prose coefficient bound remains separate from this specified presentation.

\begin{proposition}[The coefficient ring and its order summands]\label{rs:prop-laurent-components}
The functor \(G_n\) is represented by
\[
R_n=\mathbf Z[a_j,b_j\ (j\geq-n)]\big/
\left(\sum_{p+q=r}a_pb_q-\delta_{r0}:r\geq-2n\right).
\]
For \(-n\leq i\leq n\), the opens \(G_n^i=D(a_i b_{-i})\) form a disjoint open-and-closed decomposition. A family lies in \(G_n^i\) exactly when all its residue-field specializations have order \(i\). On this universal summand the ideal \(J_i\) generated by \(a_j\) for \(j<i\) and \(b_j\) for \(j<-i\), within the displayed coefficient ranges, is nilpotent, and
\[
R_n[(a_i b_{-i})^{-1}]/J_i
\cong\mathbf Z[a_i,a_i^{-1},a_{i+1},a_{i+2},\ldots].
\]
In particular the universal order summand is connected.
\end{proposition}
\sourcecredit{The exact Laurent-unit coefficient functor and its order components are from cote~91, scans~134--135 \citep{GrothCote91}. The residue-field and nilpotent-ideal arguments spell out the scheme structure needed for the transition proof.}
\paragraph{Method provenance.}
The coefficient functor and its displayed presentation are Grothendieck's, scans~134--135 \citep{GrothCote91}. We calculate the components and nilpotent ideals from that presentation using residue-field orders and the explicit inverse-series recurrence. We prove connectedness for the universal summand.
\begin{proof}\label{rs:prop-laurent-components:proof}
For fixed \(r\), the convolution sum is finite because \(-n\leq p\leq r+n\). A homomorphism \(R_n\to A\) gives two series
\[
u=\sum_{j\geq-n}a_jt^j,\qquad v=\sum_{j\geq-n}b_jt^j
\]
with \(uv=1\). Conversely any element of \(G_n(A)\) and its unique inverse give those coefficients. These operations are inverse and natural, proving representation.

At any prime, pass to its residue field \(K\). The leading exponents of the two series are \(i,-i\), since leading exponents add in \(K((t))\) and \(uv=1\). Both lower bounds imply \(-n\leq i\leq n\). At that prime \(a_i b_{-i}=1\), while \(a_j b_{-j}=0\) for \(j\ne i\): either \(a_j\) or \(b_{-j}\) lies below its series' leading exponent. Thus the finitely many distinguished opens are disjoint and cover. Each has open complement. Its characteristic function, one on the open and zero on its complement, is a global idempotent, giving its canonical closed-subscheme structure as well. A ring-valued family factors through that open exactly when \(a_i b_{-i}\) is a unit, equivalently when every residue-field specialization has that order.

On the order-\(i\) localization, all the indicated lower coefficients vanish at every prime and are therefore nilpotent. There are finitely many of them. If generators \(x_\ell\) satisfy \(x_\ell^{N_\ell}=0\), every monomial of degree greater than \(\sum_\ell(N_\ell-1)\) vanishes, proving nilpotence of their ideal. Modulo it, write \(u=t^iA(t)\), \(v=t^{-i}B(t)\). The constant equation makes \(a_i\) invertible, and \(A(t)B(t)=1\) recursively determines all coefficients of \(B\) from \(a_i^{-1}\) and the higher coefficients of \(A\). This gives the displayed quotient and its inverse coefficient construction. The quotient is an integral domain, so its spectrum is irreducible; a nilpotent thickening has the same underlying space. This proves connectedness of the universal summand, without imposing connectedness after an arbitrary base change.
\end{proof}

\begin{theorem}[Every strict bounded stage is a proper closed subscheme]\label{rs:thm-strict-laurent}
For every scheme \(S\) and \(n'\geq n\geq|i|\), the coefficient transition
\[
G_{n,S}^i\longrightarrow G_{n',S}^i
\]
is a closed immersion. It is the identity when \(n'=n\). For nonempty \(S\) and \(n'>n\), it is not an isomorphism, in every characteristic and over arbitrary nonreduced bases.
\end{theorem}
\sourcecredit{Theorem~(iii) on cote~91, scan~135, includes the equality case in its written nonisomorphism range \citep{GrothCote91}. The exact identity at equality and the uniform strict-transition witness give the correction. }
\paragraph{Method provenance.}
The transition is the coefficient quotient in Grothendieck's construction, scans~134--135 \citep{GrothCote91}. We use the uniform nilpotent witness to prove strictness over each nonempty base. We verify the equality case by the actual identity homomorphism and retain the empty-base case.
\begin{proof}\label{rs:thm-strict-laurent:proof}
The homomorphism \(R_{n'}\to R_n\) sets \(a_j,b_j\) to zero for \(-n'\leq j<-n\), leaving all the other coefficients unchanged. After this quotient, equations with \(r<-2n\) become zero equations, and the remaining equations are exactly those of \(R_n\). Hence
\[
R_n\cong R_{n'}/(a_j,b_j:-n'\leq j<-n).
\]
This proves the closed immersion. The inverse image of the distinguished order-\(i\) open is the same distinguished open at level \(n\), so restriction and then base change preserve the closed immersion. At equal levels no coefficient is killed, and the homomorphism is the identity.

For \(n'>n\) and nonempty \(S\), choose \(s\in S\), let \(k=\kappa(s)\), and put \(A=k[\varepsilon]/(\varepsilon^2)\). The affine scheme \(\Spec A\) maps to \(S\) via \(\Spec k\). Set
\[
m=n-|i|+1,\qquad
u=t^i(1+\varepsilon t^{-m}),\qquad
v=t^{-i}(1-\varepsilon t^{-m}).
\]
Since \(m\geq1\), the coefficients \(a_i,b_{-i}\) are both one. Direct multiplication gives \(uv=1\), and the smallest exponent occurring in one of the two series is
\[
-|i|-m=-n-1.
\]
Its coefficient is \(-\varepsilon\) in \(v\) for \(i\geq0\), and \(\varepsilon\) in \(u\) for \(i\leq0\). These coefficients are nonzero also in characteristic two. Both series satisfy the level-\(n'\) bound, since \(n'\geq n+1\), but one violates the level-\(n\) bound. This is a point of \(G_{n',S}^i\) over the stated \(S\)-test scheme with no preimage in \(G_{n,S}^i\). An isomorphism would give a bijection on those points, proving strictness. For empty \(S\), both base-changed schemes are empty; this also accounts exactly for the nonempty-base qualification.
\end{proof}
\section{The two tensor obstructions to Hom base change}
\label{hb:sec-hom-base-change}

Grothendieck's Corollary~7 in cote~94 reduces a Hom comparison to the
zeroth cohomology of a two-term complex. Its source and target are
controlled by two different connecting maps in tensor homology. We
give both maps, their exact obstruction modules, and the coefficient
comparison needed to retain the module \(\Omega\) in that complex.

Let $A$ be a commutative ring, let
$L_1\xrightarrow{u}L_0\xrightarrow{\pi}P\to0$ be a finite presentation
with finite free $L_i$, and let $\Omega,M$ be $A$-modules.  Put
\[
\begin{aligned}
 K^0&=\operatorname{Hom}_A(L_0,\Omega),&
 K^1&=\operatorname{Hom}_A(L_1,\Omega),\\
 d(\varphi)&=\varphi u,& Z&=\ker d,\\
 B&=\operatorname{im}d,& H&=\operatorname{coker}d.
\end{aligned}
\]
The map $\operatorname{Hom}_A(P,\Omega)\to Z$, $f\mapsto f\pi$, is
bijective.  Its inverse factors a map vanishing on $u(L_1)$ through the
quotient $L_0/u(L_1)=P$; both maps are $A$-linear.

\begin{theorem}[The exact Hom comparison sequence]
\label{hb:thm-obstructions}
With the preceding notation, the map
\[
\begin{aligned}
 \theta:\operatorname{Hom}_A(P,\Omega)\otimes_A M
 &\longrightarrow\operatorname{Hom}_A(P,\Omega\otimes_A M),\\
 f\otimes m&\longmapsto[p\mapsto f(p)\otimes m]
\end{aligned}
\]
has the functorial exact sequence
\[
\begin{aligned}
 0&\longrightarrow A_0\longrightarrow
 \operatorname{Hom}_A(P,\Omega)\otimes_A M\\
 &\xrightarrow{\theta}\operatorname{Hom}_A(P,\Omega\otimes_A M)
 \longrightarrow A_1\longrightarrow0,
\end{aligned}
\]
where
\[
 \begin{split}
 A_0&=\operatorname{coker}\bigl(
 \operatorname{Tor}_1^A(M,K^0)\longrightarrow
 \operatorname{Tor}_1^A(M,B)\bigr),\\
 A_1&=\operatorname{coker}\bigl(
 \operatorname{Tor}_1^A(M,K^1)\longrightarrow
 \operatorname{Tor}_1^A(M,H)\bigr).
 \end{split}
\]
Thus the vanishings \(\operatorname{Tor}_1^A(M,B)=0\) and
\(\operatorname{Tor}_1^A(M,H)=0\) imply that \(\theta\) is an
isomorphism. For flat \(K^0,K^1\) these two vanishings are also
necessary. The coefficient module of \(K^i\) is \(\Omega\), with
\(K^i=L_i^\vee\otimes_A\Omega\) through the explicit evaluation
isomorphism~\eqref{hb:eq-evaluation}.

The written source criterion using
\(\operatorname{Tor}_1^A(M,Z^1(K))\), where \(Z^1(K)=K^1\),
can vanish together with \(\operatorname{Tor}_1^A(M,H)\) while
\(\theta\) has a nonzero kernel. The example
\(A=k[x,y]/(xy),P=A/(y),\Omega=A,M=A/(x)\) gives precisely
\(\theta:k\to0\), as computed below.
\end{theorem}
\sourcecredit{Grothendieck's Corollary~7 and its proof are in cote~94,
scans~9--10, archive sheets~8--9
\citep{GrothCote94}. The source finding is on
p.~\pageref{hb:sf-source-complex}.}

\begin{proof}\leavevmode\phantomsection\label{hb:thm-obstructions:proof}
\paragraph{Evaluation maps and the comparison.}

For a finite free module $L$ with basis $e_j$ and dual basis $e_j^*$,
the mutually inverse maps are
\begin{equation}
 \begin{aligned}
 L^*\otimes_A\Omega&\longrightarrow\operatorname{Hom}_A(L,\Omega),\\
 \alpha\otimes w&\longmapsto[v\mapsto\alpha(v)w],\\
 \operatorname{Hom}_A(L,\Omega)&\longrightarrow L^*\otimes_A\Omega,\\
 f&\longmapsto\sum_j e_j^*\otimes f(e_j).
 \end{aligned}                                               \label{hb:eq-evaluation}
\end{equation}
They are inverse by the basis expansion of $v$; since the first map is
defined by evaluation, the inverse is independent of the displayed basis.
Associating the tensor factors in \eqref{hb:eq-evaluation} gives the isomorphism
\begin{equation}
\begin{aligned}
 \eta_L:\operatorname{Hom}_A(L,\Omega)\otimes_A M
 &\longrightarrow\operatorname{Hom}_A(L,\Omega\otimes_A M),\\
 f\otimes m&\longmapsto[v\mapsto f(v)\otimes m].
\end{aligned}
\label{hb:eq-finite-free-base-change}
\end{equation}
Its inverse is the inverse of \eqref{hb:eq-evaluation} for $\Omega\otimes M$, followed by
tensor reassociation and \eqref{hb:eq-evaluation} for $\Omega$.  Naturality in $L$ makes
$(\eta_{L_0},\eta_{L_1})$ a cochain isomorphism.  Therefore
\[
 H^0(K\otimes_A M)=\operatorname{Hom}_A(P,\Omega\otimes_A M).
\]
The specified map is
\begin{equation}
\begin{aligned}
 \theta:Z\otimes_A M&\longrightarrow H^0(K\otimes_A M),\\
 f\otimes m&\longmapsto[p\mapsto f(p)\otimes m].
\end{aligned}
\label{hb:eq-theta}
\end{equation}
Here the representation of $Z$ as $\operatorname{Hom}(P,\Omega)$ uses
the preceding explicit factorization.  No flatness assertion about
$\Omega$ has been used.

\paragraph{The two obstruction modules.}
Apply the tensor long exact sequences to
\begin{equation}
\begin{aligned}
 0&\to Z\xrightarrow{i}K^0\xrightarrow{p}B\to0,\\
 0&\to B\xrightarrow{j}K^1\to H\to0.
\end{aligned}
\label{hb:eq-short-exact}
\end{equation}
Write all $\operatorname{Tor}$ groups as $\operatorname{Tor}^A(M,-)$.
The relevant portions are
\begin{equation}
\begin{aligned}
 \operatorname{Tor}_1(M,K^0)&\longrightarrow
 \operatorname{Tor}_1(M,B)\xrightarrow{\delta}Z\otimes M\\
 &\xrightarrow{i_M}K^0\otimes M\xrightarrow{p_M}B\otimes M\to0,\\[3pt]
 \operatorname{Tor}_1(M,K^1)&\longrightarrow
 \operatorname{Tor}_1(M,H)\xrightarrow{\epsilon}B\otimes M\\
 &\xrightarrow{j_M}K^1\otimes M.
\end{aligned}
\label{hb:eq-long-exact}
\end{equation}
Put
\[
\begin{aligned}
 A_0&=\operatorname{coker}\bigl(\operatorname{Tor}_1(M,K^0)
                      \to\operatorname{Tor}_1(M,B)\bigr),\\
 A_1&=\operatorname{coker}\bigl(\operatorname{Tor}_1(M,K^1)
                      \to\operatorname{Tor}_1(M,H)\bigr).
\end{aligned}
\]
Then $\delta$ identifies $A_0$ with $\ker i_M$, and $\epsilon$ identifies
$A_1$ with $\ker j_M$.  Since $p_M$ is onto, its restriction
$\ker(j_Mp_M)\to\ker j_M$ is onto and has kernel $\ker p_M$.
By \eqref{hb:eq-long-exact}, that kernel is $\operatorname{im}i_M$.  Thus \eqref{hb:eq-theta} fits in the
functorial exact sequence
\begin{equation}
\begin{aligned}
 0&\longrightarrow A_0\xrightarrow{\bar\delta} Z\otimes_A M
 \xrightarrow{\theta}H^0(K\otimes_A M)\\
 &\xrightarrow{\bar\epsilon^{-1}p_M}A_1\longrightarrow0.
\end{aligned}
\label{hb:eq-obstruction-sequence}
\end{equation}
The notation $\bar\epsilon^{-1}$ means the inverse of the induced
isomorphism $A_1\to\ker j_M$, not a choice of a lift into a Tor group.
The maps in \eqref{hb:eq-long-exact} are natural connecting maps: choose a free resolution
$Q_\bullet\to M$, tensor \eqref{hb:eq-short-exact} degreewise, lift a cycle to the middle
complex, and take its differential in the subcomplex.  Changing a lift
adds a boundary.  This construction proves the naturality used in \eqref{hb:eq-obstruction-sequence}
under coefficient maps, maps of $M$, and morphisms of the two short
exact sequences.

Vanishing of $\operatorname{Tor}_1(M,B)$ and $\operatorname{Tor}_1(M,H)$
therefore suffices for $\theta$ to be an isomorphism.  For flat $K^0,K^1$,
their first Tor groups vanish, so $A_0=\operatorname{Tor}_1(M,B)$ and
$A_1=\operatorname{Tor}_1(M,H)$.  Exactness of \eqref{hb:eq-obstruction-sequence} then proves that the
two vanishings are also necessary.  The finite freeness of $L_i$ gives
$K^i\cong\Omega^{\oplus\operatorname{rank}L_i}$ through \eqref{hb:eq-evaluation}; it gives
flat $K^i$ only with the corresponding flatness of $\Omega$ (or a zero
rank term).

\paragraph{An explicit omitted-boundary obstruction.}
Take $A=k[x,y]/(xy)$, $P=A/(y)$, $\Omega=A$, and $M=A/(x)=k[y]$.
Use the presentation with $u$ equal to multiplication by $y$.  Then
\[
 K=[A\xrightarrow{y}A],\quad Z=(x),\quad B=(y),\quad H=A/(y).
\]
The annihilator identities $\operatorname{Ann}(x)=(y)$ and
$\operatorname{Ann}(y)=(x)$ follow by writing an element of $A$ uniquely
as a constant plus an $x$-polynomial without constant term plus a
$y$-polynomial without constant term.  The maps
$A/(y)\to(x)$, $\bar a\mapsto ax$, and $A/(x)\to(y)$,
$\bar a\mapsto ay$, are consequently module isomorphisms.
The tensor comparison has source and target
\begin{equation}
\begin{aligned}
 Z\otimes_A M&=(x)/(x^2)\cong k,\\
 H^0(K\otimes_A M)&=\ker(y:k[y]\to k[y])=0.
\end{aligned}
\label{hb:eq-counterexample-map}
\end{equation}
It is the zero map $k\to0$: the inclusion $(x)\to A$ becomes zero
after tensoring with $A/(x)$.

A free resolution of $M$ is
\begin{equation}
 \cdots\xrightarrow{x}A\xrightarrow{y}A\xrightarrow{x}A
 \longrightarrow M\longrightarrow0,                    \label{hb:eq-periodic-resolution}
\end{equation}
with differentials in odd positive degrees equal to $x$ and those in
even positive degrees equal to $y$.  The annihilator identities verify
exactness, including the augmentation.  Tensoring \eqref{hb:eq-periodic-resolution} with
$H=k[x]$ gives odd differentials $x$ and even differentials zero, hence
\begin{equation}
\begin{aligned}
 \operatorname{Tor}_{2j+1}(M,H)&=0\quad(j\ge0),\\
 \operatorname{Tor}_{2j}(M,H)&=k\quad(j\ge1).
\end{aligned}
\label{hb:eq-Tor-H}
\end{equation}
Tensoring with $B\cong k[y]$ instead gives odd differentials zero and
even differentials $y$, hence
\begin{equation}
\begin{aligned}
 \operatorname{Tor}_{2j+1}(M,B)&=k\quad(j\ge0),\\
 \operatorname{Tor}_{2j}(M,B)&=0\quad(j\ge1).
\end{aligned}
\label{hb:eq-Tor-B}
\end{equation}
For the two-term complex, $Z^1(K)=K^1=A$, so
$\operatorname{Tor}_1(M,Z^1(K))=0$, and \eqref{hb:eq-Tor-H} gives
$\operatorname{Tor}_1(M,H)=0$.  Nevertheless \eqref{hb:eq-Tor-B} supplies the nonzero
left obstruction in \eqref{hb:eq-obstruction-sequence}, and \eqref{hb:eq-counterexample-map} verifies the failure of $\theta$
directly.  The preceding portion of the second long exact sequence in
\eqref{hb:eq-long-exact} also identifies $\operatorname{Tor}_2(M,H)=k$ with
$\operatorname{Tor}_1(M,B)=k$ in this example.

\paragraph{Changing the coefficient module.}
An $A$-linear coefficient map $v:\Omega\to P$ gives the cochain map
\begin{equation}
 K(\Omega)\longrightarrow K(P),\qquad
 f\longmapsto v\circ f                                   \label{hb:eq-coefficient-map}
\end{equation}
in each degree.  It commutes with $d$ since both composites send
$f$ to $vfu$.  The induced maps on kernels, cokernels, tensor products,
and Tor groups make \eqref{hb:eq-obstruction-sequence} commute.  The square for \eqref{hb:eq-theta} sends
$f\otimes m$ along either route to
$[p\mapsto v(f(p))\otimes m]$.  An isomorphism $v$ gives inverse
cochain maps by postcomposition with $v^{-1}$ and inverse maps on all
these objects.

For the concrete coefficient map $\mathbb Z\to\mathbb Z/2$, take
$A=\mathbb Z$, $P=\mathbb Z/2$, and $\Omega=\mathbb Z$ with the
presentation $\mathbb Z\xrightarrow{2}\mathbb Z\to P\to0$.
The two complexes and their map are
\begin{equation}
 [\mathbb Z\xrightarrow{2}\mathbb Z]
 \longrightarrow [\mathbb Z/2\xrightarrow{0}\mathbb Z/2], \label{hb:eq-coefficient-example}
\end{equation}
with reduction modulo two in both degrees.  The map on $H^0$ is
$0\to\mathbb Z/2$ and has cokernel $\mathbb Z/2$; the map on $H^1$
is the identity of $\mathbb Z/2$.  For $M=\mathbb Z/2$, the original
coefficient comparison is $0\to\mathbb Z/2$, whereas the coefficient
$P$ comparison is the identity $\mathbb Z/2\to\mathbb Z/2$ under
the multiplication identification $P\otimes M\cong\mathbb Z/2$.
Thus \eqref{hb:eq-coefficient-map}--\eqref{hb:eq-coefficient-example} give the exact morphism and its effect when comparing
these two coefficient choices.

\end{proof}
\subsection{Source correction}
\begin{correction}[the Hom coefficient and the boundary obstruction]
\label{hb:sf-source-complex}
Cote~94, scan~10, archive sheet~9, uses a finite free
presentation \(L_1\to L_0\to P\to0\) to compute
\(\operatorname{Hom}_A(P,\Omega)\). The original image writes
\(L_0^\vee\otimes P\to L_1^\vee\otimes P\) in the displayed
complex. The evaluation maps~\eqref{hb:eq-evaluation} identify the
complex computing that Hom group as
\(L_0^\vee\otimes\Omega\to L_1^\vee\otimes\Omega\).
For every coefficient map \(v:\Omega\to P\), postcomposition
supplies the exact cochain comparison~\eqref{hb:eq-coefficient-map}.
The reduction map \(\mathbb Z\to\mathbb Z/2\) in
\eqref{hb:eq-coefficient-example} computes its distinct kernel and
cokernel effects explicitly.

The same original image writes the sufficient criterion
\[
 \operatorname{Tor}_1^A(M,H^1(K))=
 \operatorname{Tor}_1^A(M,Z^1(K))=0.
\]
The two connecting maps instead give the obstruction sequence
\eqref{hb:eq-obstruction-sequence}; the sufficient replacement uses
\(B^1(K)=\operatorname{im}(K^0\to K^1)\) in the second vanishing.
The example in \eqref{hb:eq-counterexample-map} has both written
Tor groups zero but has \(\theta:k\to0\); its periodic resolution
calculates the omitted obstruction as \(k\).

The surrounding Corollary~7 on scan~9 takes \(P\) and
\(\Omega\) coherent; it does not assume \(\Omega\) free.
Accordingly \(K^1\cong\Omega^{\oplus\operatorname{rank}L_1}\)
by the proved evaluation isomorphism. The source is scans~8--10
\citep{GrothCote94}.
\end{correction}

\section{Generic Tor vanishing for regular quotients}
\label{gf:sec-generic-tor}

The nilradical filtration makes the generic regular-sequence argument
work over a nonreduced base. A positive-rank final nilpotent layer
relates regular sequences on that base to regular sequences on its
reduction; the graded Koszul complexes then give the Tor comparison
for every coherent coefficient module in the stated family.

\begin{theorem}[A dense open for all regular sequences]
\label{gf:thm-generic-tor}
Let \(A\) be Noetherian, let \(X\to\operatorname{Spec}A\) be of
finite type, and let \(\mathcal R\) be a coherent
\(\mathcal O_X\)-module. There is a dense open
\(U\subset\operatorname{Spec}A\) such that, for every
\(\mathfrak p\in U\), every finite \(A_{\mathfrak p}\)-regular
sequence \(f=(f_1,\ldots,f_r)\), and every \(i>0\),
\[
 \operatorname{Tor}^{A_{\mathfrak p}}_i
 \bigl(\mathcal R|_{X\times_A\operatorname{Spec}A_{\mathfrak p}},
       A_{\mathfrak p}/(f)\bigr)=0.
\]
These are sheaf vanishings, computed on affine charts. The exact
comparison with \(\operatorname{Tor}^A_i\) is given by the inverse
chain maps~\eqref{gf:eq-Tor-localization}. One dense open works for
every member of a specified finite family of coherent modules. The
empty sequence, zero coefficient module, empty scheme and empty base
are included. A sequence generating the unit ideal has the explicit
contracting homotopy given below.
\end{theorem}
\sourcecredit{Grothendieck's Lemma~16, cote~94 scan~20,
archive sheet~19, invokes the nilradical graded pieces, generic
flatness and the regular-sequence calculation of Lemma~6 on physical
page~9; the finite-type context is on scans~18--19
\citep{GrothCote94}.
The source finding is on p.~\pageref{gf:sf-source-coefficient}.}

\begin{proof}\leavevmode\phantomsection\label{gf:thm-generic-tor:proof}
\paragraph{An explicit generic-freeness argument.}
We use the following elementary form.  For a Noetherian domain $D$, a
finite-type $D$-algebra $C$, and a finite $C$-module $N$, some nonzero
$a\in D$ makes $N_a$ free as a $D_a$-module; its basis need not be finite.
To see this, write $C$ as a quotient of $D[t_1,\ldots,t_s]$ and present
$N$ as a quotient of $D[t]^r$ by a finitely generated submodule $Q$.
Over the fraction field $F$, choose a finite monic Groebner basis of
$Q_F\subset F[t]^r$ for a fixed module monomial order.  Such a finite
basis exists because the module of leading monomials is finitely
generated: in each of the $r$ components its exponent set is an upward
closed subset of $\mathbb N^s$ and hence has finitely many minimal elements. To verify that last assertion, an infinite sequence of nonnegative integers has an infinite nondecreasing subsequence, either by repeating one value infinitely often or by choosing successively larger values. Applying this to each of the finitely many coordinates proves that an infinite sequence in $\mathbb N^s$ has two distinct terms in componentwise increasing order. Thus an antichain is finite. The minimal elements form an antichain, and each element lies above a minimal one by descent of the sum of its coordinates.  Choose an element of $Q_F$ for each such generator and make
its leading coefficient one.

Clear the finitely many denominators in these basis elements and in
their representations by generators of $Q$.  Also clear the denominators
in the representations of the finitely many original generators of $Q$
by this Groebner basis.  After multiplying the finitely many nonzero
denominators to obtain $a$, this basis lies in $Q_a$, generates $Q_a$,
and remains monic.  Division by it uses only the inverted coefficients.
Every class in $D_a[t]^r/Q_a$ has a representative supported on the
standard monomials.  A nonzero $D_a$-linear combination of those monomials
cannot lie in $Q_a$, since its image over $F$ would contradict the
leading-monomial property of the chosen basis.  Thus their classes form
a $D_a$-basis.  This argument applies simultaneously to finitely many
modules by taking a product of the finitely many localization elements.

\paragraph{Reduction to a domain and filtration data.}
Let $J$ be the nilradical of $A$. It is finitely generated because $A$ is Noetherian. If its generators have nilpotence exponents $b_1,\ldots,b_v$, every product of more than $\sum(b_i-1)$ generators vanishes. Thus $J$ is nilpotent.  The reduced ring
$A/J$ has finitely many minimal primes.  For each such prime choose an
element outside it and inside every other minimal prime, by taking a
product of elements separating these primes.  The corresponding open
set meets that component and no other component, and its reduced ring
is a domain.  These open sets contain all generic points.  We work on
one of them and write
\[
 D=A/J\quad\hbox{with $D$ a domain},\qquad J^{e+1}=0,
\]
temporarily replacing $A$ by the indicated localization.

Choose a finite affine cover $X=\bigcup_{\alpha=1}^t V_\alpha$,
$V_\alpha=\operatorname{Spec}B_\alpha$, and write
$R_\alpha=\mathcal R(V_\alpha)$.  Each $B_\alpha$ is a finite-type
$A$-algebra and each $R_\alpha$ is finite over $B_\alpha$.  Apply the
preceding freeness argument simultaneously to
\begin{equation}
\begin{gathered}
 J^q/J^{q+1}\quad\text{as finite }D\text{-modules},\\
 J^qR_\alpha/J^{q+1}R_\alpha
 \quad\text{as finite }B_\alpha/JB_\alpha\text{-modules}.
\end{gathered}
\label{gf:eq-graded-data}
\end{equation}
There are finitely many of them.  Lift the resulting nonzero localization
element of $D$ to $A$.  On this smaller nonempty open set all the modules
in \eqref{gf:eq-graded-data} are free over $D$, and all their subsequent localizations are
flat over the corresponding localizations of $D$.
Among the nonzero powers of $J$, take the last one $J^a$.  It is a
nonzero finite free $D$-module of positive rank, because
$J^{a+1}=0$.  For $J=0$ we instead use $J^0=A=D$, with rank one.
After the preceding localization, a positive rank remains positive at
every point of this component.

\paragraph{Detection of regular sequences on the reduction.}
Fix a prime $\mathfrak p$ of this open subset, and localize all the
filtration data at $\mathfrak p$.  For readability suppress this
localization in the notation.  Let $f_1,\ldots,f_r$ be an $A$-regular
sequence, and let $\bar f_i$ be its image in $D$.
We prove inductively that $\bar f_1,\ldots,\bar f_r$ is $D$-regular
and that reduction by each prefix preserves the filtration with graded
pieces
\begin{equation}
 (J^q/J^{q+1})/(\bar f_1,\ldots,\bar f_j)(J^q/J^{q+1}).   \label{gf:eq-quotient-filtration}
\end{equation}
For $j=0$ this is the given filtration.  Multiplication by $f_1$ is
injective on $A$, hence on the included submodule
$J^a\cong D^d$, $d>0$.  It follows, by applying it to any one basis
vector, that multiplication by $\bar f_1$ is injective on $D$.
It is consequently injective on every free graded piece in \eqref{gf:eq-graded-data}.

Here is the exact filtration calculation needed for the induction.
In a short exact sequence $0\to U\to V\to W\to0$, injectivity of
multiplication by $f$ on $W$ proves
$U\cap fV=fU$: for $fv\in U$, its image satisfies $f\bar v=0$,
so $\bar v=0$ and $v\in U$.  Therefore
\begin{equation}
 0\to U/fU\to V/fV\to W/fW\to0                         \label{gf:eq-strict-quotient}
\end{equation}
is exact.  Apply \eqref{gf:eq-strict-quotient} successively to the filtration of $A$ to obtain
\eqref{gf:eq-quotient-filtration} for $j=1$, and in particular an injection
\[
 J^a/f_1J^a\cong(D/(\bar f_1))^d\hookrightarrow A/(f_1).
\]
At step $j$, the inductive injection of
$(D/(\bar f_1,\ldots,\bar f_{j-1}))^d$ into
$A/(f_1,\ldots,f_{j-1})$ and regularity of $f_j$ on the latter force
regularity of $\bar f_j$ on the former coefficient ring.  All the
graded pieces in \eqref{gf:eq-quotient-filtration} are free over that ring, so \eqref{gf:eq-strict-quotient} again gives \eqref{gf:eq-quotient-filtration}
and the required injection for the next step.  This proves the claim.
The quotient by the full image sequence is nonzero whenever the original
regular-sequence convention requires a proper ideal: a quotient of $A$
whose further quotient by its nilpotent ideal is zero is itself zero.

\paragraph{Koszul resolutions and the sheaf conclusion.}
Use the homological Koszul complex with free basis $e_1,\ldots,e_r$,
\begin{equation}
\begin{aligned}
 K_i^A(f)&=\bigwedge^i A^r,\\
 d(e_{j_1}\wedge\cdots\wedge e_{j_i})
 &=\sum_{k=1}^i(-1)^{k-1}f_{j_k}\\
 &\qquad{}\cdot e_{j_1}\wedge\cdots\widehat e_{j_k}\cdots\wedge e_{j_i}.
\end{aligned}
\label{gf:eq-koszul-differential}
\end{equation}
For a regular sequence this is a free resolution of $A/(f)$.  One
direct verification adjoins the last basis vector: the resulting
complex is the mapping cone, with the signs of \eqref{gf:eq-koszul-differential}, of multiplication
by $f_r$ on $K^A(f_1,\ldots,f_{r-1})$.  Its homology in positive
degrees vanishes by induction and injectivity of $f_r$ on the previous
degree-zero quotient; its degree-zero homology is $A/(f)$.

Filter $K^A(f)\otimes_A R_\alpha$ by the subcomplexes
$K^A(f)\otimes_A J^qR_\alpha$.  Since each Koszul term is free, the
quotient complex is identified term by term with
\begin{equation}
 K^D(\bar f)\otimes_D(J^qR_\alpha/J^{q+1}R_\alpha),       \label{gf:eq-graded-chain-map}
\end{equation}
by $e_I\otimes[r]\mapsto e_I\otimes[r]$.  This is a chain
isomorphism: multiplication by $f_i$ on a quotient piece equals
multiplication by $\bar f_i$, and the signs in \eqref{gf:eq-koszul-differential} are unchanged.
The ring map $A\to D$ and each localization map act on Koszul bases
by $e_I\mapsto e_I$, which gives the comparison maps used here.

The complex $K^D(\bar f)$ resolves $D/(\bar f)$ by the preceding
regular-sequence calculation.  The coefficient module in \eqref{gf:eq-graded-chain-map} is flat
over $D$, so \eqref{gf:eq-graded-chain-map} has zero positive homology.  The finite filtration also gives an explicit primitive for any positive-degree cycle $z$. Its class in the first nonzero quotient complex is a boundary because that quotient has zero positive homology. Lift a primitive $w$ to the same filtration level and replace $z$ by $z-dw$. This new cycle lies one level deeper. Repeating through the finite nilpotent filtration gives $z=d(w_0+\cdots+w_e)$. Hence $K^A(f)\otimes_A R_\alpha$ has zero positive homology. The lifting process proves the same exactness as the connecting maps of the successive homology sequences.  Restoring the suppressed localization,
\begin{equation}
 \operatorname{Tor}^{A_{\mathfrak p}}_i
 ((R_\alpha)_{\mathfrak p},A_{\mathfrak p}/(f))=0
 \qquad(i>0).                                             \label{gf:eq-tor-vanishing}
\end{equation}
Further localization in $B_\alpha$ preserves the exact complex, so
\eqref{gf:eq-tor-vanishing} holds at every point of the base-changed affine charts and hence
for the sheaf $\mathcal R|_{X\times\operatorname{Spec}A_{\mathfrak p}}$.
The union of the constructed open subsets, one for each reduced
irreducible component, contains every generic point.  It is the required
dense open $U\subset\operatorname{Spec}A$.

The source writes Tor with superscript $A$. Its relation to the local-ring formula is the following chain isomorphism. For any $A$-module $R$, an $A_{\mathfrak p}$-module $N$, and a free resolution $P_\bullet\to R$, flatness of localization makes $(P_\bullet)_{\mathfrak p}$ a free resolution of $R_{\mathfrak p}$. The maps
\begin{equation}\label{gf:eq-Tor-localization}
\begin{aligned}
 P_\bullet\otimes_A N&\longrightarrow
 (P_\bullet\otimes_A A_{\mathfrak p})\otimes_{A_{\mathfrak p}}N,\\
 v\otimes n&\longmapsto(v\otimes1)\otimes n,\\
 (v\otimes a/s)\otimes n&\longmapsto v\otimes(a/s)n
\end{aligned}
\end{equation}
are balanced inverse chain maps. They induce the natural isomorphism
\[
 \operatorname{Tor}^A_i(R,N)\cong
 \operatorname{Tor}^{A_{\mathfrak p}}_i(R_{\mathfrak p},N).
\]
Take $N=A_{\mathfrak p}/(f)$. Applied on the affine charts of $X$, these maps commute with restriction and prove the source's $A$-superscript version from \eqref{gf:eq-tor-vanishing}.

\paragraph{Degenerate cases and coefficient comparisons.}
For $r=0$, \eqref{gf:eq-koszul-differential} consists of $A$ in degree zero and has no positive
homology.  A sequence generating the unit ideal gives a contractible
Koszul complex: for $\sum a_if_i=1$, exterior multiplication by
$\sum a_ie_i$ is a contracting homotopy, since $dH+Hd=1$.
For $\mathcal R=0$ all tensor complexes are zero and the whole base
works.  For empty $X$ the sheaf assertion is vacuous; for empty base
$U=\varnothing$ is dense in that base.

For an explicit isomorphism $u:\mathcal R\to\mathcal F$, the maps
\begin{equation}
 \operatorname{id}_{K(f)}\otimes u,
 \qquad \operatorname{id}_{K(f)}\otimes u^{-1}             \label{gf:eq-coefficient-isomorphism}
\end{equation}
are inverse chain maps.  They induce inverse maps on every Tor sheaf
in \eqref{gf:eq-tor-vanishing}, and commute with the augmentation and localization.  Thus an
assertion using a different letter for the coefficient module is
transported exactly by \eqref{gf:eq-coefficient-isomorphism} when that letter denotes an isomorphic
module.  For finitely many given coherent modules, apply the construction
of \eqref{gf:eq-graded-data} to their finitely many graded pieces together; equivalently
intersect the resulting finitely many dense opens containing every
generic point.  This gives one $U$ for all of them.

\end{proof}

\begin{corollary}[Hom comparison after regular reduction]
\label{gf:cor-hom-regular-sequence}
Let \(S\) be a Noetherian scheme and let \(\mathcal P,\Omega\) be
coherent \(\mathcal O_S\)-modules. There is a dense open
\(U\subset S\) such that for every \(s\in U\) and every finite
\(\mathcal O_{S,s}\)-regular sequence \(f\), the evaluation map
\[
\begin{gathered}
 \operatorname{Hom}_{\mathcal O_{S,s}}(\mathcal P_s,\Omega_s)
 \otimes_{\mathcal O_{S,s}}\mathcal O_{S,s}/(f)\\
 \xrightarrow{\ \sim\ }
 \operatorname{Hom}_{\mathcal O_{S,s}}
 (\mathcal P_s,\Omega_s/(f)\Omega_s)
\end{gathered}
\]
is an isomorphism. It sends \(\varphi\otimes\bar a\) to
\([p\mapsto\overline{a\varphi(p)}]\).
\end{corollary}
\sourcecredit{This is the regular-quotient Hom assertion of
Grothendieck's Corollary~7, cote~94 scans~9--10
\citep{GrothCote94}, with its tensor argument supplied by
Theorem~\ref{hb:thm-obstructions}.}
\begin{proof}\leavevmode\phantomsection\label{gf:cor-hom-regular-sequence:proof}

Let $S$ be a Noetherian scheme and $\mathcal P,\Omega$ coherent modules.
On a finite affine cover, choose a finite free presentation of
$\mathcal P$.  It gives the two-term complex from Theorem~\ref{hb:thm-obstructions}, with coherent boundary module $B$ and
coherent cokernel $H$; coherence follows from Noetherianity and the
finite presentation.  Apply \eqref{gf:eq-tor-vanishing} simultaneously to $B$ and $H$ for
the identity morphism of that affine base.  On the resulting dense
open, for every point $s$ and every finite $\mathcal O_{S,s}$-regular
sequence $f$,
\[
 \operatorname{Tor}_1^{\mathcal O_{S,s}}(B_s,
                    \mathcal O_{S,s}/(f))=0,
 \qquad
 \operatorname{Tor}_1^{\mathcal O_{S,s}}(H_s,
                    \mathcal O_{S,s}/(f))=0.
\]
The exact obstruction sequence~\eqref{hb:eq-obstruction-sequence} now proves the isomorphism
\begin{equation}
\begin{gathered}
 \operatorname{Hom}_{\mathcal O_{S,s}}(\mathcal P_s,\Omega_s)
       \otimes_{\mathcal O_{S,s}}\mathcal O_{S,s}/(f)\\
 \xrightarrow{\ \sim\ }
 \operatorname{Hom}_{\mathcal O_{S,s}}
       (\mathcal P_s,\Omega_s/(f)\Omega_s).
\end{gathered}
\label{gf:eq-hom-regular-sequence}
\end{equation}
The map is explicitly
$\varphi\otimes\bar a\mapsto[p\mapsto\overline{a\varphi(p)}]$.
The identification $\Omega_s\otimes\mathcal O_{S,s}/(f)
\cong\Omega_s/(f)\Omega_s$ sends $w\otimes\bar a$ to
$\overline{aw}$ and has inverse $\bar w\mapsto w\otimes1$.
The stalk of the coherent sheaf $\mathcal Hom(\mathcal P,\Omega)$
is the Hom in \eqref{gf:eq-hom-regular-sequence}: the finite free presentation expresses it as a
kernel and localization preserves that kernel, or explicitly sends
$\varphi/a$ to $[p/b\mapsto\varphi(p)/(ab)]$.
Taking the union of the good opens inside the chosen affine cover
gives a dense open in $S$ on which \eqref{gf:eq-hom-regular-sequence} holds.  Each local comparison
is the same evaluation map, so these descriptions agree on overlaps.

For completeness the inverse is specified without a choice of tensor
representative. Regard a map $\mathcal P_s\to\Omega_s/(f)\Omega_s$
as an element $x\in\ker(d\otimes M)$ by the finite-free evaluation
isomorphisms~\eqref{hb:eq-finite-free-base-change}, where
$M=\mathcal O_{S,s}/(f)$. The right obstruction vanishes, so
$p_M(x)=0$ and exactness of the first tensor sequence supplies
$z\in Z\otimes M$ with $i_M(z)=x$. The left obstruction vanishes,
so this $z$ is unique. Send the original map to that $z$, identified
with $\operatorname{Hom}(\mathcal P_s,\Omega_s)\otimes M$.
Both compositions are identities by construction, and uniqueness
makes these inverse maps compatible with restrictions.
\end{proof}

\paragraph{A further reference for domain freeness.}
The domain generic-freeness result used in the proof is also
Lemma~10.118.1 of the Stacks Project
\citep[Lemma~10.118.1 and proof]{StacksGenericFreenessC7}.
The proof there uses a finite module filtration and Noether
normalization.  In our application the domain is the localized
reduced component of the base, and the modules are precisely the
nilradical graded pieces displayed above.  The quotient maps and the
Koszul comparison maps in our proof specify how that domain result
enters the assertion over the original base.
\subsection{Source correction}
\subsubsection*{Grothendieck: the quantified coefficient in the generic Tor lemma}
\label{gf:sf-source-coefficient}
Cote~94, scan~20, archive sheet~19, introduces a coherent
module \(R\) on \(X\) and then writes
\(\operatorname{Tor}_i^A(F,A_{\mathfrak p}/fA_{\mathfrak p})=0\)
in Lemma~16. The enlarged original image confirms \(R\) in the
binder and \(F\) in that display. The coherent coefficient in the
quantified assertion is \(R\).

Theorem~\ref{gf:thm-generic-tor} proves the assertion for the bound
module, including its nonreduced-base scope. Consistently renaming
the bound module \(R\) as \(F\) leaves the theorem unchanged.
For an explicit isomorphism \(u:\mathcal R\to\mathcal F\), the
inverse chain maps~\eqref{gf:eq-coefficient-isomorphism} transport
the Tor vanishings with all augmentations and restrictions. For
several specified coherent modules the theorem supplies a common
dense open. These are the exact coefficient comparisons; a fixed open for one module is not assigned to an unspecified second module. The superscripts \(A\) and \(A_{\mathfrak p}\) in
the two presentations are related by the inverse balanced maps
\eqref{gf:eq-Tor-localization}.

The source's proof uses the nilradical graded pieces and generic
flatness, with Lemma~6 and its Koszul argument on scan~9.
The source is scans~8--10 and~18--20
\citep{GrothCote94}. 
\chapter[Grothendieck's connections and Cartier forms]{Grothendieck's projective connections and Cartier's differential forms}
\label{ch:connections-cartier}
\noindent\textit{Methods: the Schwarzian chain rule and Hasse--Schmidt Taylor maps; Deligne's moderate-growth method and logarithmic lattices; Cartier's cohomology construction in the relative form of Katz; relative \(p\)-bases and finite-support colimits; homogeneous de Rham complexes along the diagonal, the exterior Pfaffian, \mbox{\'etale} coordinates, norm valuations, and descent of a divisor.}

A projective coordinate determines a differential equation, and a
change of that coordinate determines a quadratic differential. In
positive characteristic, the change from closed forms to their
cohomology classes makes the inverse Cartier map well defined.
Grothendieck's calculations in cote~93 then turn that map into a
perfect pairing whose determinant is a power of a differential line.
The coordinate changes will determine both the projective-connection
coefficients and the exact square root of that determinant. An
explicit smooth conic tests the corresponding assertion about a
square root of the differential line in characteristic two.

The comparison in \S\ref{pr:sec-flag} starts from the
pointed conic of \S\ref{cd:sec-point}. At order three it
explains why the ordinary coefficient loses information in
characteristics two and three. Section~\ref{pr:sec-kernel}
asks when equal coefficients give the same charts up to a
projectivity and applies the answer to pseudo-tameness.
Section~\ref{nj:sec-natural} asks the converse question.
What choice of comparison is possible in the first place?
A single cubic fixes it over every base.

Returning to complex curves, we ask what is left of a
differential when only the projective class of its integral
is known. The answer turns on a choice of infinity.
Figure~\ref{dc:fig-ladder} compares the local constructions,
and Theorem~\ref{dc:thm-fiber} gives the global criterion.
One nonzero period on the root cover forces uniqueness up
to scale. A choice of infinity is a horizontal section.
Theorem~\ref{rc:thm-contact} tests it where it meets the
marking. In characteristic two, the conics of
Figure~\ref{rc:fig-levels} distinguish the choice of a
section from the choice of a rational parameter realizing it.

On removing points from a complex algebraic curve, is the
equation of its universal covering still algebraic? The answer
is yes by Theorem~\ref{uc:thm-fixed}. It takes only one varying
puncture among four to see the obstruction to doing this
in families. Theorems~\ref{uc:thm-family}
and~\ref{uc:thm-independence} locate the obstruction and
measure the field needed for two classes of examples.

Over a general base even the integral of a one-form
requires care. Theorem~\ref{aj:thm-main} recovers
infinitesimal transport from the connection over the
rationals when the relative differentials are flat.
Example~\ref{aj:ex-artin} detects the failure in one
residue. A Picard--Fuchs equation evaluates such integrals
without a choice of origin. Proposition~\ref{pfj:prop-48}
and Theorem~\ref{pfj:thm-order} distinguish evaluating
on closed forms from extending the operator to all forms.
Two further questions take us beyond a formula for the
Schwarzian \citep[SA04-272 and 277]{IVDossier93}.
To obtain a period ratio one needs a family, a relative
form and cycles. The endpoint terms for moving paths
are computed in Proposition~\ref{rpe:prop-ends}. In
\S\ref{rpe:sub-legendre} the equation for closed cycles
determines the Schwarzian of the ratio. To ask about
\(p\)-curvature at almost all primes one needs a model
of a connection over a ring of finite type over
\(\mathbf Z\). Section~\ref{acr:sec} gives the closed-fiber
criterion for finite \'etale triviality and explains where
regular singularities enter the monodromy test.
A calculation over a reduced base
(Example~\ref{gml:ex-cross}) explains why the filtered
construction can work even when cohomology in degree
zero admits no connection. Figure~\ref{gml:fig-rows}
tests which torsors come from an absolute class.
Theorem~\ref{sqj:thm-main} identifies the
first variation computed by two different liftings.
For the comparison in higher order,
Figure~\ref{hwl:fig-point} shows exactly when functorial
transport must fail, even on a single thickened point.
Theorem~\ref{hwl:thm-log} exhibits the role of Cartier
in the Legendre equation. Moving all the points gives
the obstruction to solving the period equations with a prescribed
initial value (Theorem~\ref{wkz:thm-main}). The question of descent leads from Cartier's
calculation on closed forms to a test on vector fields.
On a tower of affine lines, two connections can agree on
every vector field and give different answers to descent.
Theorem~\ref{rct:thm-defect} measures the difference.
For the passage from a single residue to the action of
Frobenius on cohomology, start with \S\ref{ctr:sec}.
Section~\ref{cpv:sec} explains why the map on the tangent
space of the Picard scheme comes from Verschiebung.
For the distinction between absolute and twisted square roots
see \eqref{cpp:eq-theta}. For the two Frobenius maps on a
curve see \eqref{cdu:eq-cross}. The role of the diagonal
in comparing lifts is explained in \S\ref{isp:sec}. A
horizontal frame on an \'etale cover leads from there to the
fundamental group. For the information lost on passing to
geometric fibers see \eqref{hf:eq-as}. The arithmetic
questions lead to another distinction. Compare the
horizontal power in \eqref{acr:eq-power} with the point in
Counterexample~\ref{acr:ex-point}.
Over a finite field, Theorem~\ref{itc:thm-dimension}
relates logarithmic forms to rational torsion.
For a line bundle, \eqref{lco:eq-cocycle} separates the
questions of existence and flatness of a connection.
The further obstruction in \eqref{pco:eq-row} is additive.
See Proposition~\ref{pco:prop-curves} for what happens to
it on curves. The same description by line bundles
gives the obstruction to lifting a homomorphism of abelian
schemes in \eqref{abl:eq-obstruction}. For what a crystal
can see beyond the fibers of a group compare
Proposition~\ref{dpv:prop-split} and Counterexample~\ref{dpv:ce}.
For the finite groups of Problems~2 and~3 see
Proposition~\ref{dpf:prop-finite} and the filtration in
\eqref{dpf:eq-complex}. The example of unbounded denominators
on p.~\pageref{isl:ex-unbounded} explains the hypothesis in
the published account of restriction up to isogeny.
To test a given filtration use \eqref{fgi:eq-wa}.
For the existence of some filtration with given jumps
see \eqref{fgi:eq-polygon}.
For extension of maps from the generic point compare
\eqref{tgr:eq-group} with Counterexample~\ref{tgr:ce}
for crystals without Frobenius.
For the outline on scan~220,
\S\ref{gmp:sec} returns to the Legendre example and the
two filtrations on the complex of forms. The separate
question about loop spaces on scan~83 is taken up in
\S\ref{lps:sec}. For the reused typescripts on operators
and Banach algebras go directly to \S\ref{ban:sec}.
The Euler sheets interleaved with them are in
\S\S\ref{eh:sec-homotopy-domain}--\ref{ecx:sec}.
See p.~\pageref{ecx:par-sheets} for the order of the typescript
on university research.

Deligne's moderate-growth criterion and Katz's
cyclic differential-module criterion give the local analytic and
algebraic methods. Cartier's cohomology construction, with the
relative proof that Katz credits to Deligne, supplies the form-valued
pairing. EGA's smooth-coordinate argument and the Picard group of the
projective line complete the conic argument. Each change of coefficient
ring, affine reference connection, basis, or line bundle is given by
its actual map below.

\paragraph{Source and mathematical credit.}
The original loci are cote~93, scans~3--25, 32, 34, 36--54,
72--78, 80--84,
86--124, 126--140, 142--236
\citep{GrothCote93}. We give scan numbers throughout.
For instance, sheet~121 is scan~122. The source's
final exponential coefficient and its drawn Cartier matrix already
have their corrected values; the neighboring formulas and the
determinant normalization require the corrections proved below.
The printed algebra scope of Cartier's 1957 Theorem~1 is tested
against its complete stated basis definition in
Example~\ref{pc:ex-cartier-scope}; its field case is preserved.

The polynomial Hasse calculation, its corrected test and its
characteristic examples also appear in
\citep[\S50, pp.~246--248]{Hua2026}. The publication record
names Michel Hua as contributor and identifies Claude Code
with Opus~5.5 and Sonnet~5.5 (Anthropic) for the drafting.
The declaration on p.~430 credits Claude Opus~5.5 with
the formal proofs and their written exposition. 
We give the proofs and the ordered Pfaffian comparison in
\S\ref{cpp:sec}.

\paragraph{How to find the continuations.}\label{isp:par-heads}
For the nineteen pages of the formulary and the four
interleaved sheets on scans~3--25 see \S\ref{wfr:sec}.
The notes covering the forty-two scans from 3 to 46
omit 26 and 35. They include the orientation group on
27--31 and 33, both detached English pages on 32 and 34,
the Schwarzian calculation on 36, and the cover and
opening pages of the crystalline program from 37 on
\citep[SA03-601]{IVDossier93}.
The circled seven on scan~182 introduces the pairing for
curves. After a cancelled sheet on infinitesimal neighborhoods,
scan~188 opens a continuation on integrable connections and
stratifications \citep[scans~182, 187--188]{IVKFour109}.
Read the terminology on scan~189 with
\S\ref{rct:par-bases} and \S\ref{hf:sec}. The questions beginning on scan~194
have two marginal end marks, on scans~198 and~204. The
reading in \citep[scans~198, 204--205]{IVKFive112} assigns
them to an unidentified hand. On scan~205 a cover announces
variants of the relative Picard functor with connection.
The inscription below is uncertain. Compare
the reading by Claude Opus~5.5 and
\citep[SA03-1069--1070]{IVDossier93}.
The linguistic notes on scans~193--195 and 203
\citep[Slips]{IVKFive112}
\citep[D18-2049--2050]{IVDossier93}
concern elision, agreement, the missing conditional after
a cancellation and the closing brackets. In particular
the definition on scan~194 is read conditionally.
The quantifier on closed points and the qualification
on the de Rham sequence are retained.

\section{The two Schwarzian differences}
\label{pr:sec-two}

\begin{definition}[Projective-connection coefficients]
\label{pc:def-projective-coefficients}
For a locally univalent holomorphic function \(f\), put
\[
S(f,z)=\frac{f'''}{f'}-\frac32\left(\frac{f''}{f'}\right)^2,
\qquad G(z,f)=-2S(f,z)(dz)^2.
\]
A projective connection in Schwarzian coefficients is a collection
\(Q_z\) obeying
\[
Q_w=Q_z(z(w))(z'(w))^2+S(z,w).
\]
Meromorphic coefficients are allowed when stated. Relative to the
coordinate projective structure \(c_z\), Grothendieck's coefficient
is given by the affine rule
\(c-c_z=-2Q_z(dz)^2\).
\end{definition}
\sourcecredit{The Schwarzian transformation law is
\citet[\S2.1, p.~2, before~(1)]{ConnTakhtajan2015}. The affine factor
\(-2\) is the displayed operator and connection difference in
Grothendieck's calculation \citep[scan~36]{GrothCote93}.
For the final exponential term and the intermediate
factor of three compare \citep[SA03-R93-05 and K93-01]{IVOpus99}.}

\begin{lemma}[Coordinate and affine comparison]
\label{pc:lem-schwarzian}
The Schwarzian obeys
\[
S(u\circ v)=(S(u)\circ v)(v')^2+S(v)
\]
and vanishes on fractional linear maps. The difference of two
projective connections is a quadratic differential. The affine map
of Definition~\ref{pc:def-projective-coefficients} has linear part
multiplication by \(-2\) on these differences.
\end{lemma}
\begin{proof}\label{pc:lem-schwarzian:proof}
The method is logarithmic differentiation in the Schwarzian
transformation law of \citet[\S2.1, p.~2, before~(1)]{ConnTakhtajan2015};
the affine scalar is fixed by Grothendieck's connection difference
\citep[scan~36]{GrothCote93}.

For locally univalent maps, the Schwarzian chain rule is
\[
S(u\circ v)=(S(u)\circ v)(v')^2+S(v).
\]
To verify it, write \(A=u''/u'\). The logarithmic derivative of \((u\circ v)'\) is \((A\circ v)v'+v''/v'\). Differentiating and subtracting one half of its square yields the formula. Direct substitution gives zero Schwarzian for a fractional linear map. Consequently the coefficients of a projective connection obey
\[
Q_w=Q_z(z(w))(z'(w))^2+S(z,w).
\]
Subtracting two such laws proves that their difference is a quadratic differential. The source convention is the affine conversion
\[
c-c_z=-2Q_z(dz)^2,
\]
where \(c_z\) denotes the projective structure supplied by the coordinate \(z\). Its linear part on differences is multiplication by \(-2\). Indeed, the manuscript identifies \(c_f-c_t\) with \(G(t,f)\) \citep[scan~36]{GrothCote93}, and the definitions give precisely this factor. Thus both conventions and their translation spaces are related by an explicit affine isomorphism.
\end{proof}

\begin{proposition}[The exponential increment]
\label{pc:prop-exponential}
For every locally univalent holomorphic function \(f\),
\[
G(t,e^f)=G(t,f)+(df)^2.
\]
Consequently the source connection satisfies
\(c_{e^f}=c_f+(df)^2\).
\end{proposition}
\sourcecredit{Grothendieck's final equality has this value;
two intermediate lines have coefficient \(3\)
\citep[scan~36]{GrothCote93}. The complete derivative
calculation fixes the coefficient and the convention simultaneously.}
\begin{proof}\label{pc:prop-exponential:proof}
This is the instance \(u(z)=e^z\) of the Schwarzian chain
method just proved, applied to Grothendieck's displayed calculation
\citep[scan~36]{GrothCote93}.

Put \(h=e^f\). Differentiation gives
\[
h'=e^f f',\quad h''=e^f((f')^2+f''),\quad
h'''=e^f((f')^3+3f'f''+f''').
\]
Thus
\[
\frac{h'''}{h'}=(f')^2+3f''+\frac{f'''}{f'},\qquad
\left(\frac{h''}{h'}\right)^2=(f')^2+2f''+\left(\frac{f''}{f'}\right)^2.
\]
Multiplying these expressions by \(-2\) and \(3\), respectively, and adding leaves the original coefficient for \(f\) plus \((f')^2\). This proves the identity. At \(f(t)=t\), its left-hand increment is \(1\), so the coefficient \(3\) has an explicit counterexample. In the Schwarzian convention
\[
S(f,t)=\frac{f'''}{f'}-\frac32\left(\frac{f''}{f'}\right)^2,
\]
the exact conversion is \(G(t,f)=-2S(f,t)dt^2\). This scalar conversion will be retained in the next source comparison.
\end{proof}

\paragraph{When the difference descends.}\label{nj:par-margin}
For a developing map \(f\), equivariance relates two
distinct actions. Let \(\eta\) be a projectivity in the
source coordinate \(z\) and \(\gamma\) a projectivity on
the target. Then
\[
 G(z,\gamma\circ f)=G(z,f),\qquad
 G(z,f\circ\eta)=\eta^*G(z,f).
\]
The second equality uses \(S(\eta)=0\). If
\(f\circ\eta=\gamma\circ f\), the differential is invariant
and descends along a covering with this equivariance for
every deck transformation. Conversely, invariance for a
given \(\eta\) yields such a \(\gamma\) on a connected
domain by the Schwarzian comparison in
\S\ref{pr:sub-analytic}. For \(f=e^z\), translations in
\(z\) act by dilations on \(f\). The source dilation
\(z\mapsto2z\) instead pulls \((dz)^2\) back to \(4(dz)^2\).
This gives a precise reading of the calculation in the
margin, leaving the intended group there uncertain
\citep[scan~36]{GrothCote93}. See the developing map
argument of \citet[\S\S3.1--3.2, pp.~8--9]{IVDumas93} and
the application to this margin by GPT-6 Astra in Pro mode
\citep[P01--P03]{IVPro93a},
\citep[CL-SA03-640--641, MP-SA03-97 and P93-05]{IVDossier93}.
For the marked projective bundle in cote~159 see
\S\ref{wfr:par-develop}.

For two independent solutions of \(y''+q(z)y=0\) the ratio
\(f\) has \(G(z,f)=-4q(z)(dz)^2\) by
Theorem~\ref{pc:thm-fuchs}. To interpret this as a
Picard--Fuchs equation one would still have to exhibit a
family and identify the solutions with periods, or compare
the differential module to the corresponding Gauss--Manin
system \citep[P04]{IVPro93a}. The isolated formula on
scan~36 supplies no such family.
For the three-cusp coefficient, the Legendre periods
give the comparison in \eqref{rpe:eq-schwarz}.

\paragraph{A test for an equation of periods.}\label{sro:par-test}
Take the example \(f=e^z\) on the same sheet. Here
\(G(z,f)=(dz)^2\), and \(e^{z/2},e^{-z/2}\) solve
\(y''-y/4=0\). The equation makes sense over
\(\mathbf Z[1/2]\). This allows a test at every odd
prime without reducing either exponential
\citep[P05--P07]{IVPro93a}.
For the column \((y,y')^{\rm t}\) over \(\mathbf F_p(z)\),
put
\[
 D=\frac{d}{dz},\qquad \nabla_D=D-A,\qquad
 A=\begin{pmatrix}0&1\\1/4&0\end{pmatrix}.
\]
The derivation \(D^{[p]}=D^p\) kills \(z\), hence vanishes.
The matrix commutes with \(D\) and has distinct eigenvalues
\(\pm1/2\) in the prime field. Thus
\[
 \psi(D)=\nabla_D^p-\nabla_{D^{[p]}}=-A^p=-A .
\]
Even the commutator action on trace-free endomorphisms has
eigenvalues \(1,-1\) on the two off-diagonal lines in an
eigenbasis. Passing to the projective equation cannot
remove this obstruction.

Consequently this module cannot come from a Gauss--Manin
system to which Katz's global nilpotence theorem applies,
even as a subquotient with compatible reduction at almost
all primes \citep[Theorem~10.0]{ConnKatz1970}.
Nilpotence passes to subquotients. Cartier descent requires
the stronger condition \(\psi=0\)
\citep[\S\S5.0--5.1, 7.4--7.5]{ConnKatz1970}.
For an actual family see \S\ref{hwl:par-bound}.
There one can follow the map from the upper conjugate
graded piece into the lower one and see why its square
vanishes although the map survives
\citep[Theorem~3.2]{IVKatz104}.

\subsection{The integral formula in Hasse derivatives}

For a commutative ring \(R\), the Taylor expansion
\[
h(t+T)=\sum_{j\ge0}D_t^{[j]}h\,T^j
\]
defines the Hasse derivatives on \(R[t]\). It extends to
\(R[t,s(t)^{-1}]\), because \(s(t+T)\) has an invertible
constant term. Throughout the rational formulas below, all
displayed denominators are inverted in a common localization.
Put
\[
A_t(h)=-\frac{D_t^{[3]}h}{D_t^{[1]}h}
       +\left(\frac{D_t^{[2]}h}{D_t^{[1]}h}\right)^2,
\qquad
G_0(t;f,g)=\bigl(A_t(g)-A_t(f)\bigr)(dt)^2.
\]
The first Hasse derivatives in these expressions are units.
The order of the pair fixes the sign. We follow the
display on scan~73, \(c(g)-c(f)\). The margin of scan~72
uses \(c(f)-c(g)\).

\begin{theorem}[Integral chain rule and the scalar comparison]
\label{pc:thm-hasse}
For admissible rational expressions \(u\) and \(v\),
\[
A_t(u\circ v)=\bigl(A_z(u)\circ v\bigr)(D_t^{[1]}v)^2+A_t(v).
\]
Consequently \(G_0\) satisfies the additive cocycle law,
transforms as a quadratic differential under a change of parameter,
and is invariant under fractional linear postcomposition of either
entry. The same identities hold in an algebra with \mbox{\'etale}
coordinates, using the unique Taylor lifts in those coordinates.

The ordinary-derivative expression is related by the integral identity
\[
G(t;f,g)=12G_0(t;f,g),\qquad
G(t;f,g)=G(t,g)-G(t,f).
\]
The map on the corresponding additive torsors is multiplication by
\(12\) in local coordinates; its inverse exists over
\(\mathbf Z[1/6]\). In \(\mathbf Z[1/2,t,t^{-1}]\),
\[
G_0(t;t,t^2)=\frac{(dt)^2}{4t^2}.
\]
Similarly \(A_t(t^3)=2/(3t^2)\) when \(3t^2\) is invertible.
In characteristic two, \(A_t(t+t^2)=1\); in characteristic three,
\(A_t(t+t^3)=-1\). In both cases the corresponding ordinary
expression is the image under the zero scalar \(12\).
\end{theorem}
\sourcecredit{Grothendieck gives the integral formula, its ordered
difference and the scalar comparison on scans~72--74
\citep{GrothCote93}. The higher-derivation and \mbox{\'etale}
extension method is \citet[Lemma~1.7, Theorem~3.6 and Lemma~4.2,
pp.~5, 8--10]{ConnVojta2013}, using formal \mbox{\'etaleness} in
EGA~IV, 17.1.1 and 17.3.1, pp.~56--57 and~61
\citep{ConnEGAIV4}.
The AI-produced argument proves the polynomial
chain formula, scalar identity, corrected test and the two
characteristic examples \citep[\S50, Lemma~50.1 and the adjacent
statements, pp.~246--248]{Hua2026}. Compare also the Hasse calculations of
\citet[SC16--SC26 and checks C1--C3]{IVPro93} and
\citet[CL-SA03-1263--1266 and P93-05]{IVDossier93}.
The proof below supplies the localization and
\mbox{\'etale}-coordinate maps explicitly.}
\begin{proof}\label{pc:thm-hasse:proof}
The method is the Hasse--Schmidt Taylor homomorphism in
\citet[Lemma~1.7]{ConnVojta2013}. Comparing three coefficients
proves the chain identity over \(\mathbf Z\). Formal
\mbox{\'etaleness} transports that calculation to coordinate
algebras, and the difference formula provides the torsor maps.

Write \(u_i=(D_z^{[i]}u)(v(t))\) and
\(v_i=D_t^{[i]}v\). Substituting
\(v(t+T)-v(t)=v_1T+v_2T^2+v_3T^3+O(T^4)\) into the
Taylor expansion of \(u\) gives
\[
\begin{aligned}
D_t^{[1]}(u\circ v)&=u_1v_1,\\
D_t^{[2]}(u\circ v)&=u_1v_2+u_2v_1^2,\\
D_t^{[3]}(u\circ v)&=u_1v_3+2u_2v_1v_2+u_3v_1^3.
\end{aligned}
\]
These are identities of Taylor series of rational functions: all
inverted series have unit constant term. With
\(N(h)=(D^{[2]}h)^2-D^{[3]}hD^{[1]}h\), the resulting
identity before division is
\[
\begin{split}
&(u_1v_2+u_2v_1^2)^2
 -(u_1v_3+2u_2v_1v_2+u_3v_1^3)u_1v_1\\
&\hspace{12mm}=u_1^2(v_2^2-v_3v_1)+v_1^4(u_2^2-u_3u_1).
\end{split}
\]
The mixed terms cancel integrally. Division by
\((u_1v_1)^2\) proves the stated formula. Subtracting the
formulas for two functions proves coordinate covariance, with the
actual differential map \(dz\mapsto v_1dt\). The difference
definition gives
\[
G_0(t;f,h)=G_0(t;f,g)+G_0(t;g,h),\qquad
G_0(t;g,f)=-G_0(t;f,g).
\]

For \(m(z)=(az+b)/(cz+d)\), put \(\Delta=ad-bc\).
Work where \(\Delta\) and \(cz+d\) are units. Expanding
\((cz+d+cT)^{-1}\) gives
\[
D_z^{[j]}m=(-c)^{j-1}\Delta(cz+d)^{-j-1}\quad(j\ge1).
\]
The first three coefficients give \(A_z(m)=0\); the chain
identity then gives \(A_t(m\circ f)=A_t(f)\). This proves
fractional linear invariance in every characteristic.

\paragraph{The coordinate extension.}
Let \(B\) be formally \mbox{\'etale} over \(R[t]\).
For every \(n\), give \(B[T]/(T^{n+1})\) the
\(R[t]\)-algebra structure \(t\mapsto t+T\). Its reduction
to \(B\) has nilpotent kernel. Formal \mbox{\'etaleness}
therefore gives a unique lift of the identity,
\[
\tau_{t,n}:B\longrightarrow B[T]/(T^{n+1}).
\]
Uniqueness makes these maps compatible under truncation, so they
define \(\tau_t:B\to B[[T]]\). Its coefficients are the
coordinate Hasse derivatives. This is the lifting argument in
\citet[\S3, Lemmas~3.3--3.5 and Theorem~3.6]{ConnVojta2013}.
Localization preserves the construction, by inverting the image
of a unit series, or by \citet[Lemma~4.2]{ConnVojta2013}.

Now let \(s\) be a second \mbox{\'etale} coordinate on the
same algebra, and set
\(r(U)=\tau_s(t)-t\in UB[[U]]\). Substitution
\(T\mapsto r(U)\) in \(\tau_t\) and the map
\(\tau_s\) are two lifts of the identity from \(B\) to
\(B[U]/(U^{n+1})\) with the same \(R[t]\)-algebra
structure. They agree by uniqueness, for every \(n\). Thus
\[
\tau_s(b)=\sum_{j\ge0}D_t^{[j]}b\,r(U)^j
\qquad(b\in B).
\]
Comparison of the first three coefficients gives exactly the
three formulas already proved. The coefficient
\(r_1=D_s^{[1]}t\) is a unit: \(dt\) and \(ds\) are
bases of \(\Omega^1_{B/R}\) and \(dt=r_1ds\).
This differential-basis statement is also the degree-one part of
\citet[Theorem~3.6]{ConnVojta2013}. Consequently
\[
A_s(b)=A_t(b)r_1^2+A_s(t),\qquad
G_0(s;f,g)=G_0(t;f,g)
\]
as elements of \((\Omega^1_{B/R})^{\otimes2}\), the last
equality using \(dt=r_1ds\). The maps are compatible on
overlaps by the same uniqueness. They therefore define the
asserted quadratic differential on a cover by \mbox{\'etale}
coordinates.

\paragraph{The scalar and torsor maps.}
The integral Taylor identities
\(h'=D^{[1]}h\), \(h''=2D^{[2]}h\), and
\(h'''=6D^{[3]}h\) give
\[
-2\frac{h'''}{h'}+3\left(\frac{h''}{h'}\right)^2
=12A_t(h).
\]
For the coordinate lift, uniqueness applied over
\(B[T,U]/(T,U)^{n+1}\) identifies the composite Taylor lifts
with the substitution \(t\mapsto t+T+U\). Comparing the
coefficient of \(TU^j\) gives
\(D^{[1]}D^{[j]}=(j+1)D^{[j+1]}\), which proves the three
ordinary-derivative identities there as well. Thus multiplication by \(12\)
is the displayed map from \(G_0\) to \(G\). Over
\(\mathbf C\), its relation to the earlier connection
coefficient is
\[
Q_f=S(f,t)=-6A_t(f),\qquad
c_f-c_t=12A_t(f)(dt)^2=-2Q_f(dt)^2.
\]
This agrees with Definition~\ref{pc:def-projective-coefficients}.

Here is the scalar map on torsors mentioned on the source's
scan~74. On a coordinate cover, write
\(\gamma_{ij}=G_0(t;t_i,t_j)\), whose value is independent
of the auxiliary parameter \(t\). Glue local copies of the
quadratic-differential line by
\(a_j=a_i-\gamma_{ij}\) to obtain the additive torsor
\(\mathcal T_0\). The cocycle law is exactly the compatibility
on triple overlaps. Gluing by
\(b_j=b_i-12\gamma_{ij}\) gives \(\mathcal T_G\).
The local maps
\[
\mathcal T_0\longrightarrow\mathcal T_G,\qquad a_i\longmapsto12a_i
\]
agree on overlaps. They intertwine translation by \(\theta\)
with translation by \(12\theta\). To identify the scalar
pushout explicitly, write \(\mathcal M=(\Omega^1)^{\otimes2}\)
for the additive sheaf of quadratic differentials. Its contracted
product with \(\mathcal T_0\) along \(12:\mathcal M\to\mathcal M\)
is given locally by
\[
(a_i,\theta)\sim(a_i+\eta,\theta-12\eta).
\]
The map \([a_i,\theta]\mapsto12a_i+\theta\) is invariant
under this relation and has the explicit local inverse
\(b_i\mapsto[0,b_i]\): the composite on classes sends
\([a_i,\theta]\) to \([0,12a_i+\theta]=[a_i,\theta]\).
On an overlap, \(a_j=a_i-\gamma_{ij}\) sends its image to
\(b_j=b_i-12\gamma_{ij}\); the inverse classes also agree,
since \([0,b_j]_j=[\gamma_{ij},b_j]_i=[0,b_i]_i\).
These maps give an isomorphism from the contracted product to
\(\mathcal T_G\) over every stated coefficient ring. The original
map \(\mathcal T_0\to\mathcal T_G\) corresponds to
\(a_i\mapsto[a_i,0]\). Over \(\mathbf Z[1/6]\), its local
inverses \(b_i\mapsto b_i/12\) glue.

Finally, the first three Hasse coefficients of \(t^2\) are
\(2t,1,0\), and those of \(t\) are \(1,0,0\).
They give the asserted positive test value on its stated ring.
At \(t=1\) over \(\mathbf Q\), it is \(1/4\), whereas
the surviving \(1/(2t)\) on scan~73 gives \(1/2\).
A deleted denominator there admits more than one reading.
For \(t^3\) the coefficients \(3t^2,3t,1\) give the second test. Reversing the ordered
pair multiplies the corrected value by \(-1\), as the proved
antisymmetry says. In characteristic two, the first three
coefficients of \(t+t^2\) are \(1,1,0\); in characteristic
three, those of \(t+t^3\) are \(1,0,1\).
These yield \(A=1\) and \(A=-1\), respectively. Their
images under multiplication by \(12\) are zero, explicitly
exhibiting the loss under that scalar map.
\end{proof}

\section{A transverse section and its first derivative}
\label{pr:sec-flag}

How much of a projective connection can one recover by
differentiating a single line? Grothendieck starts with the
bracket of a pointed projective line and follows the derivative
through its flag \citep[scans~87--95 and~109]{GrothCote93}.
There are two steps. The first derivative into the normal line
tests transversality. The first derivative on the smallest
subbundle of the Lie algebra recovers an extension. A factor
of two separates them. A factor of three will intervene in
recovering the connection from a third jet.

Over a complex curve the first test is exactly the negative
simple root condition of a \(\mathrm{PGL}_2\)-oper. In the
definition of Beilinson and Drinfeld the Borel reduction selects
the line, the connection differentiates it and the resulting
map from the tangent line to the negative root space must
be invertible \citep[\S\S1.1--1.3, pp.~1--2]{IVOpers94}.
We work out this comparison over a base, including the two
small characteristics. Compare \citet[OP29--OP49]{IVPro93}
and the account of the bracket on pp.~85--94 by Claude Opus~5.5.

\subsection{Which derivative measures motion?}
\label{pr:sub-motion}

Let \(X/S\) be smooth, write \(\omega=\Omega^1_{X/S}\) for
now in any relative dimension, and give \(P/X\) a section
\(\sigma\). Use the extension of \S\ref{cd:sec-point}
\[
 0\longrightarrow D\longrightarrow V\longrightarrow
 \mathcal O_X\longrightarrow0,\qquad P=\mathbf P(V).
\]
In a frame \((\delta,v)\) with \(\delta\) generating \(D\)
and \(v\) lifting \(1\), describe a quotient by its kernel,
the line through \(\delta+zv\). Thus \(\sigma\) has \(z=0\).
The quotient coordinate \(\ell(\delta)/\ell(v)\) of
\eqref{cd:eq-aug} is \(-z\). We use the kernel convention
\(\delta\leftrightarrow dz|_0\) for the conormal line.
This specifies the sign of the derivative.

In this frame the reference connection on scan~89
differentiates the coefficients of the three classes
\(E_{12}, E_{11}, E_{21}\) in
\(\mathfrak g=\mathcal E nd(V)/\mathcal O_X\).
It preserves their bracket since the structure constants
are integers, and it is flat since \(d^2=0\). Its dependence
on the frame is essential. Even replacing \(\delta\) by
\(u\delta\) multiplies the first basis element by \(u\),
so its derivative in the old connection is
\(du\,E_{12}\). These local choices need not agree
\citep[OP29]{IVPro93} \citep[K93-09, U10]{IVK93}
\citep[C-SA04-245]{IVDossier93}.

A relative projective connection is locally \(d+A\) on lines,
with a matrix of relative one-forms modulo scalar matrices.
Indeed the infinitesimal action of the projective group on
the line identifies its Lie algebra with \(\mathfrak g\). A scalar
one-form changes the derivative of a vector by a multiple of
that vector. Subtract the lower right entry and put
\[
 A=\begin{pmatrix}a_1&a_2\\ a_0&0\end{pmatrix}.
\]
On a smooth relative curve every such connection is flat,
since its curvature takes values in \(\Omega^2_{X/S}=0\).
The condition that the derivative of \(\delta+zv\) belong
to its line is the Riccati equation
\begin{equation}
 dz=-a_0+za_1+z^2a_2 .
 \label{pr:eq-riccati}
\end{equation}
In particular the difference between the derivative of the
marked section and the horizontal derivative there is \(a_0\).
For a new frame \((u\delta,v+w\delta)\), set
\(M=\left(\begin{smallmatrix}u&w\\0&1\end{smallmatrix}\right)\).
The new coordinate is \(uz/(1-wz)\). Subtracting the scalar
part just specified from \(M^{-1}AM+M^{-1}dM\) gives
\begin{equation}
 \begin{aligned}
 \widetilde a_0&=u a_0,\\
 \widetilde a_1&=a_1+d\log u-2w a_0,\\
 u\widetilde a_2&=a_2+w a_1-w^2a_0+dw .
 \end{aligned}
 \label{pr:eq-change}
\end{equation}
Thus \(i(\delta)=a_0\) defines a map \(i:D\to\omega\).
On scan~92, nowhere stationary means that \(i\) embeds a
local direct summand. On a curve this is just \(i\) invertible.
We call the section transverse in this case. Dualizing gives
the tangent map of the oper condition.

\begin{proposition}[The two adjacent maps]
\label{pr:prop-adjacent}
In the filtration \(D\subset\mathfrak b\subset\mathfrak g\)
of \S\ref{cd:par-bracket}, the adjoint connection
\(\nabla=d+[A,-]\) sends \(D\) into \(\mathfrak b\otimes\omega\).
Its two maps on successive quotients are
\[
 D\xrightarrow{-2i}\omega,\qquad
 \mathcal O_X\xrightarrow{i}D^\vee\otimes\omega .
\]
The section is horizontal precisely when \(\mathfrak b\)
is preserved. Restriction to \(\mathfrak b\), with values
in the whole \(\mathfrak g\otimes\omega\), determines the
connection.
\end{proposition}
\begin{proof}
Use \(e,h,f\) for the classes of \(E_{12},E_{11},E_{21}\).
The derived line is generated by \(e\), corresponding to
\(\delta\). Recall that the wedge map from \(V\) sends
\(\delta\) to \(-e\), while it sends \(v\) to \(h\).
In this order the three columns of the commutator are
\[
 \begin{pmatrix}
 a_1&-a_2&0\\
 -2a_0&0&2a_2\\
 0&a_0&-a_1
 \end{pmatrix}.
\]
Leibniz terms die in each successive quotient. The first
two columns recover all three entries of \(A\). The second
column detects \(a_0\) even when \(2=0\).
\end{proof}

One can also pass to the operator
\[
 \mathfrak g/D\longrightarrow D^\vee\otimes\omega,\qquad
 rh+sf\longmapsto (ds+r a_0-s a_1)\delta^\vee .
\]
It is well defined since \(\nabla D\subset\mathfrak b\otimes\omega\).
On the smaller line the operator \(C_D=\nabla|_D\) sees
\(a_1\) and \(-2a_0\) only. This explains the different
information in the two restrictions on scans~90--91
\citep[OP35--OP42]{IVPro93}.

Here the category of connections matters. When \(2\) is
invertible, differentiating the identification of automorphisms
in Proposition~\ref{cd:prop-frames} identifies all bracket
derivations with inner derivations. Subtract the trivial
connection in a split frame to see that every Lie algebra
connection then comes from a projective one. In characteristic
two, on the affine line with coordinate \(x\), let
\(N(e)=f,\ N(h)=N(f)=0\). Since \([e,f]=0\) and both
root vectors have weight \(1\), \(N\) is a derivation.
The flat Lie connection \(d+N\,dx\) violates the first
inclusion of Proposition~\ref{pr:prop-adjacent}. Compare
\citet[claims~1307--1310]{IVDossier93}. Flatness alone
does not impose the flag condition.

\subsection{The extension fixed by a restricted connection}
\label{pr:sub-jets}

Write \(J^1 D=P^1_{X/S}(D)\) for ordinary first principal
parts with the linear structure from the first projection.
For \(j^1\) the universal first jet, the kernel of evaluation
is \(D\otimes\omega\), with
\(j^1(fv)-f j^1v=v\otimes df\)
\citep[Tags~0G3P and~09CN]{Stacks}. The symbol of \(C_D\) is the
inclusion \(D\otimes\omega\hookrightarrow\mathfrak b\otimes\omega\)
by the same formula.
\begin{proposition}[Which extension is multiplied by which scalar?]
\label{pr:prop-scalar}
The factorization \(C_D=\gamma j^1\) gives a morphism
of extensions with end maps \(1,-2i\). For a smooth relative
curve it is an isomorphism exactly when \(2\) and \(i\)
are invertible. Under these assumptions identify \(D\) with
\(\omega\) by \(i\). The extension \(\mathfrak b\) is the
pushout of \(J^1\omega\otimes\omega^{-1}\) by
\(-1/2\) on the kernel. The extension with its restricted
operator exists and is unique up to unique isomorphism.
\end{proposition}
\begin{proof}
The symbol determines \(\gamma\) on the kernel, and the
first column above determines its quotient. Locally the
determinant is the product of the two end entries. After the
identification and tensoring by \(\omega^{-1}\) the diagram is
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\node (a) at (0,0) {\(0\)};
\node (b) at (1.3,0) {\(\omega\)};
\node (c) at (4.4,0) {\(J^1\omega\otimes\omega^{-1}\)};
\node (d) at (7.5,0) {\(\mathcal O_X\)};
\node (e) at (8.9,0) {\(0\)};
\node (f) at (0,-1.45) {\(0\)};
\node (g) at (1.3,-1.45) {\(\omega\)};
\node (i) at (4.4,-1.45) {\(\mathfrak b\)};
\node (j) at (7.5,-1.45) {\(\mathcal O_X\)};
\node (k) at (8.9,-1.45) {\(0\)};
\foreach \s/\t in {a/b,b/c,c/d,d/e,f/g,g/i,i/j,j/k}
  \draw[->] (\s)--(\t);
\draw[->] (b)--node[left]{\(1\)}(g);
\draw[->] (c)--node[right]{\(\gamma\otimes1\)}(i);
\draw[->] (d)--node[right]{\(-2\)}(j);
\end{tikzpicture}
\end{center}
Multiplying the middle arrow by \(-1/2\) makes it the
identity on the quotient and gives the asserted pushout.
Conversely take this pushout, multiply its canonical map
by \(-2\), tensor by \(\omega\), and precompose with \(j^1\).
This gives the required symbol and quotient. The bracket
on the extension is forced by
\([b,b']=\pi(b)b'-\pi(b')b\) for the quotient map \(\pi\).
The factorization is functorial and \(j^1\) generates the
jet bundle over \(\mathcal O_X\). Thus the isomorphism is
forced, including its action on the operator.
\end{proof}

The direction of the arrows resolves a difficulty in
\citet[scans~93--95]{GrothCote93}. The identity in the
symbol calculation is on the kernel. The inverse arrow
starting at \(\mathfrak b\) has end entries \(1,-1/2\),
or \(-2,1\) after rescaling. Scan~94 draws the inverse
direction with the forward entries \(1,-2\) and
\(-1/2,1\). Compare the forward map on pp.~92--93 as read by Claude Opus~5.5, the reading in
\citet[A01--A04]{IVPro93b} and
\citet[claim D18-2019, problem MP-D18-400]{IVDossier93}.

Fix the pointed bundle. Differences of projective connections
are arbitrary sections of \(\mathfrak g\otimes\omega\).
Fixing \(i\) leaves \(\mathfrak b\otimes\omega\).
Fixing \(C_D\) as well leaves \(D\otimes\omega\), since
only \(a_2\) can change. Every prescribed pair with the
stated symbol and quotient is locally obtained by choosing
\(a_0,a_1\) and then \(a_2\) in a frame. Thus after the
transverse identification the last sheaf of choices is a
torsor under \(\omega^{\otimes2}\). The uncertain exponent
on scan~95 can be checked directly against the upper right
entry. A canonical restricted operator gives local lifts.
Gluing full connections is a separate question.

In Mochizuki's treatment of indigenous bundles the Hodge
filtration and its derivative play these roles. Compare
the adjoint filtration and the comparison using
\(2\) in \citet[Ch.~I, Theorems~1.7 and~1.9, pp.~36--39,
Definition~1.10, Theorem~1.11 and Proposition~1.12, pp.~39--40]{IVMoch94}.
That setting uses logarithmic curves with hypotheses on
the base and on \(2\), and at the markings imposes a
nilpotence condition in the indigenous case
\citep[Ch.~I, Definition~2.2, pp.~42--43]{IVMoch94}.
There the corresponding quadratic differentials can have
simple poles at the markings. Here the section is part of
the data, there are no markings, and the principal parts
above use ordinary powers of the diagonal ideal.

\section{Third jets, horizontal transport and projective charts}
\label{pr:sec-third}

Deligne associates a projective line to the second
neighborhood of the diagonal, then asks how far the attaching
map extends \citep[I, \S5, Lemma~5.2 and \S\S5.3--5.6 bis,
pp.~29--31]{ConnDeligne1970}. His Proposition~5.8 and
formula~(5.9.2), pp.~32--33, give the next jet and the
coefficient \(S/6\). We follow the same diagonal through
the ordinary Taylor coefficients of
Theorem~\ref{pc:thm-hasse}. This lets us keep track of the
integral meaning of each of the three operations suggested
on scans~109--111 and~133--135 of cote~93
\citep[E15--E18]{IVPro93b}.

Let \(X/S\) be a smooth curve. Along the diagonal let \(J\)
be its ideal, and use the first projection as structure map.
All the quotients below are taken on the corresponding
infinitesimal neighborhoods. Write \(s=x_2-x_1\) for the
difference of an \'{e}tale coordinate \(x\). In the extension
attached to the second neighborhood take
\[
 V=(J/J^3)\otimes\omega^{-1},\qquad
 \delta=s^2/dx,\qquad v=s/dx .
\]
Here and below division by \(dx\) denotes tensoring with the
dual generator. We have \(D=\omega\), by multiplication
on \(J/J^2\). If \(y\) is another parameter, write
\[
 \Delta y=us+b s^2+c s^3\bmod J^4,\qquad
 u=D_x^{[1]}y,\quad b=D_x^{[2]}y,\quad c=D_x^{[3]}y,\quad w=b/u .
\]
Then \(\delta_y=u\delta,\ v_y=v+w\delta\). Consequently
\(z_y=uz_x/(1-wz_x)\) on the pointed projective line.
In particular \(z_x=s\bmod J^3\) defines an identification
of second neighborhoods. This is the choice of sign in
\S\ref{pr:sub-motion}. Proposition~\ref{cd:prop-neighborhood}
makes the whole pointed bundle with this identification
canonical.

\begin{theorem}[Two steps in the scalar comparison]
\label{pr:thm-third}
On this bundle consider the connections of the form
\[
 a_0=dx,\qquad a_1=0,\qquad a_2=q_x\,dx .
\]
These prescriptions agree as a class of connections under
changes of parameter. If \(2\) is invertible, each projective
line with connection and transverse section is uniquely
isomorphic to one in this form. In every characteristic the
extensions of the second identification through order three,
the displayed connections and the ordinary Schwarzian torsor
are related by the maps of Figure~\ref{pr:fig-scalars}.
\end{theorem}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node[draw,rounded corners,align=center,inner sep=6pt] (a)
 at (0,0) {Third jet\\[3pt]\(z_x=s-r_xs^3\)};
\node[draw,rounded corners,align=center,inner sep=6pt] (b)
 at (4.4,0) {Connection\\[3pt]\(a_2=q_x\,dx\)};
\node[draw,rounded corners,align=center,inner sep=6pt] (c)
 at (8.8,0) {Ordinary torsor\\[3pt]\(b_x(dx)^2\)};
\draw[->] (a)--node[above]{\(\times3\)}(b);
\draw[->] (b)--node[above]{\(\times4\)}(c);
\node (d) at (0,-1.35) {\(r_x-A\)};
\node (e) at (4.4,-1.35) {\(q_x-3A\)};
\node (f) at (8.8,-1.35) {\(b_x-12A\)};
\foreach \s/\t in {a/d,b/e,c/f} \draw[->] (\s)--(\t);
\draw[->] (d)--node[above]{\(\times3\)}(e);
\draw[->] (e)--node[above]{\(\times4\)}(f);
\end{tikzpicture}
\caption{A change from \(x\) to \(y\). The lower row gives the
new coefficients multiplied by \((dy/dx)^2\), with
\(A=A_x(y)\). Only the first arrow collapses in characteristic
three, only the second in characteristic two. The calculations
are in Theorem~\ref{pr:thm-third}.}
\label{pr:fig-scalars}
\end{figure}

\begin{proof}
First suppose \(2\) is invertible. Given a transverse triple,
choose \(\delta\) so \(i(\delta)=dx\). By
\eqref{pr:eq-change} exactly one choice of \(v\) then kills
\(a_1\). On changing parameter, the upper triangular entry
needed to retain \(a_1=0\) is \(u'/(2u)=b/u\), where a
prime means \(d/dx\). These are precisely the changes of
frame of \(V\) above. This proves existence and uniqueness
of the isomorphism, with the normalization fixing all
automorphisms.

Now work integrally. We have \(u'=2b,\ b'=3c\), by the
iterative Taylor identity. Hence \(d\log u=2w\,dx\), even
when \(2\) is a zero divisor. The last line of
\eqref{pr:eq-change} gives
\begin{equation}
 q_y u^2=q_x+w'-w^2=q_x-3A_x(y).
 \label{pr:eq-q}
\end{equation}
For an extension \(z_x=s-r_xs^3\bmod J^4\), the two
expressions for \(z_y\) have cubic coefficients
\(u(w^2-r_x)\) and \(c-r_yu^3\). Thus
\[
 r_y u^2=r_x-A_x(y).
\]
This is exactly \(\mathcal T_0\) in
Theorem~\ref{pc:thm-hasse}, with \(a_x=r_x(dx)^2\).
Consequently \(q_x=3r_x\) and \(b_x=4q_x\) give the claimed
maps, and the composite is the earlier scalar map. As in that
theorem each target is the pushout of the preceding torsor.
\end{proof}

In characteristic three every third jet gives \(q_x=0\).
On the affine line the connection \(q_x=1\) therefore has
no third jet above it, while all \(r_x\) lie above \(0\).
In characteristic two the first map is an isomorphism on
the indicated fixed bundle with its second identification.
Dropping that identification changes the problem. Once
\(a_0=dx\), the entry \(a_1\) cannot be altered by moving
\(v\). Even for \(a_1=0\) the change \(v\mapsto v+w\delta\)
adds \(w'-w^2\) to \(q_x\). On the punctured line \(w=1/x\)
gives a nonidentity automorphism. This explains the qualification
on uniqueness. When \(12=0\) the coordinate origins in
\(\mathcal T_G\) agree. Sections of the resulting vector
bundle still differ by arbitrary quadratic differentials.

Over the complex numbers, \(b_x=-2Q_x\) and \(q_x=-Q_x/2\)
for corresponding structures. In a horizontal vector the
lower coordinate \(Y\) satisfies \(Y''=q_xY\) by eliminating
the upper coordinate. Thus the scalar operator is
\(\partial_x^2-q_x\). Adding a quadratic differential to
the constant term of that operator subtracts it from the
upper root entry. This is the sign in Beilinson and Drinfeld
\citep[\S2.7, p.~12 and \S\S3.1--3.3, pp.~16--17]{IVOpers94}.
For a determinant-trivial rank two lift the line \(L\) in the
flag has quotient \(L^{-1}\), so transversality gives
\(L^2\simeq\omega\). The adjoint Borel bundle constructed
here requires no choice of that square root.

\subsection{Which formal extensions are forced?}
\label{pr:sub-formal}

On scans~109 and~134 of cote~93 the passage from a finite jet to a formal
neighborhood requires a transport condition. Indeed adding
\(s^4\) preserves the third jet. In the formal completion fix
the second point and differentiate in the first. The resulting
derivation is \(\partial_x-\partial_s\), since \(x_2=x+s\).
Demand that the resulting point of the projective line be
horizontal in this direction \citep[claim D18-2042 and problem MP-D18-405]{IVDossier93}.
By \eqref{pr:eq-riccati} the condition is
\[
 (\partial_x-\partial_s)z=-1+q_x z^2 .
\]
For \(z=\sum_{n\ge1} c_n s^n\) we obtain \(c_1=1\) and
\begin{equation}
 (n+1)c_{n+1}=c_n'-q_x\sum_{\substack{i+j=n\\i,j\ge1}}c_i c_j
 \qquad(n\ge1).
 \label{pr:eq-recur}
\end{equation}
Hence \(c_2=0,\ 3c_3=-q_x\) over a \(\mathbf Q\)-scheme.
Every third extension gives a unique formal one with projective
horizontal transport there. Indeed the constant, linear and
quadratic terms of the transported vector field force
\(a_0=dx,\ a_1=0,\ a_2=-3c_3\,dx\). Conversely the recursion
with these entries gives an invertible formal coordinate,
and uniqueness glues the answers by \eqref{pr:eq-change}.
There is no assertion of algebraic convergence. Even formal
existence for a prescribed connection can fail in positive
characteristic. With \(q_x=1\) in characteristic five,
\(c_3=-1/3,\ c_4=0\), and the next equation reads
\(5c_5=2/3\).

This is a torsor calculation on \(X\). If a global section
exists, its translates are indexed by
\(H^0(X,\omega^{\otimes2})\). For a family \(p:X\to S\)
one must first establish existence locally on \(S\) to get
a torsor of relative global sections under
\(p_*(\omega^{\otimes2})\). Local existence in coordinates on
\(X\) alone proves no such statement.

\subsection{The analytic quotient}
\label{pr:sub-analytic}

On a complex curve the analytic problem has a further
solution. Prescribe \(b_x(dx)^2\), and choose any initial
value, nonzero first derivative and second derivative for
a chart \(F\) at one point. The equation
\[
 F'''=\frac32\,\frac{(F'')^2}{F'}-\frac12 b_xF'
\]
has a unique holomorphic germ by the local existence and
uniqueness theorem for holomorphic ordinary differential
equations. This is Deligne's normal coordinate argument
\citep[I, \S\S5.10--5.12, pp.~35--36]{ConnDeligne1970}.
Any two initial jets are related by a unique constant
projectivity by Proposition~\ref{cd:prop-neighborhood}.
The chain rule and uniqueness extend that equality to the
germs. Thus the map from charts modulo locally constant
projectivities to the ordinary torsor is an isomorphism of
analytic sheaves. In matrices it is the common scalar that
is immaterial. A diagonal matrix with distinct entries
acts nontrivially.

Equivalently, constant transition maps glue the trivial
flat bundles, with the charts as the values of a transverse
section. In the reverse direction, solving the linear system
for a horizontal frame makes the section a chart because
\(i\) is invertible. Overlaps of such frames differ by a
constant projectivity. This proves the equivalence in
\citet[scans~109--111 and~115--118]{GrothCote93} in the
analytic setting. Compare \citet[B14--B16 and C01--C05]{IVPro93b}
and \citet[claims D18-2026 and D18-2031]{IVDossier93}.

On a smooth projective complex curve the resulting connection
is algebraic. To see the precise use of properness, form the
algebraic rank two extension with local coordinates
\((q_x,t)\), glued by
\[
 (q_y u^2,t)=(q_x-3tA_x(y),t).
\]
A section of the torsor is a section of this bundle with
last component \(1\). Serre's comparison for global sections
and morphisms \citep[\S12, Theorems~1--2, p.~19]{IVSerre94}
algebraizes it and preserves the equality of the last
component. The canonical pointed bundle is already algebraic,
so this algebraizes the marked triple. No algebraicity of
individual developing charts follows.

\begin{example}[A unique global section and many local ones]
\label{pr:ex-line}
On a projective line over a base the usual projective charts
have \(A=0\) on overlaps. Their origins glue in all three
torsors, and are preserved by every base projectivity.
They therefore descend to a Brauer--Severi curve. There is
exactly one global section in each case since
\(\omega^{\otimes2}\) becomes \(\mathcal O(-4)\) on splitting,
with zero direct image. Compare \citet[claim D18-2028]{IVDossier93}.
On an affine chart one can still take \(q_x=1\), or analytically
compare \(x\) and \(\exp x\) using
Proposition~\ref{pc:prop-exponential}. The local sheaf is far
from terminal.

The analogous assertion for an ordinary relative connection
on the differential line of \(\mathbf P^1\) would require
the transition term \(d\log(-x^{-2})=-2\,dx/x\) to be a
difference of regular forms in the two charts. Neither
nonnegative powers of \(x\) times \(dx\) nor the terms
\(x^{-j}dx\) for \(j\ge2\) can supply that coefficient.
It must vanish on the base, and if \(2=0\) the zero forms
indeed glue.
\end{example}

\section{When do two charts have the same Schwarzian?}
\label{pr:sec-kernel}

On scan~121 of cote~93 Grothendieck puts a question in the
margin. If two \'{e}tale maps into a projective line have the
same connection, does one projectivity over the base take
one to the other? Analytic uniqueness gives a local answer
over \(\mathbf C\). The issue here is descent, even when
the base has nilpotents. Compare \citet[C07]{IVPro93b} and
\citet[claim D18-2033 and problem MP-D18-404]{IVDossier93}.

\begin{theorem}[Projectivities over a base defined over the rationals]
\label{pr:thm-descent}
Let \(S\) be a \(\mathbf Q\)-scheme and \(X/S\) a smooth
curve with nonempty geometrically connected fibers. Let
\(t,s:X\to C\) be \'{e}tale \(S\)-maps into the same
Brauer--Severi curve over \(S\). Then \(G(t,s)=0\) if and
only if \(s=g\circ t\) for a unique \(g\in\operatorname{Aut}_S(C)\).
\end{theorem}
\begin{proof}
Compute the difference in projective coordinates on \(C\)
after splitting the target. Changes of such coordinates
are constant along \(X/S\), and the invariance in
Theorem~\ref{pc:thm-hasse} gives descent of the difference.
It also proves the implication from \(g\).

Use \(t\) as local parameter and write
\(u=D_t^{[1]}s,\ w=D_t^{[2]}s/u\). In affine charts at the
source and target values the osculating projectivity is
\[
 m(Z)=s+\frac{u(Z-t)}{1-w(Z-t)}.
\]
It carries the value and first two jets of \(t\) to those
of \(s\). Uniqueness at order two gives a global \(X\)-point
of \(\operatorname{Aut}_S(C)\), the group scheme of relative
automorphisms. Differentiate with \(Z\) fixed. Using
\(u'=2uw\) gives
\[
 \partial_t m(Z)=
 \frac{u(w'-w^2)(Z-t)^2}{(1-w(Z-t))^2},
 \qquad w'-w^2=-3A_t(s).
\]
Thus \(G=0\) forces \(d_{X/S}m=0\). Indeed the infinitesimal
projective action is faithful, as can also be seen from
the three coefficients in \eqref{pr:eq-riccati}.

We give the descent step in detail. After splitting over the
base, take affine neighborhoods and coordinate functions \(h\)
of \(m\). If \(dh=0\), every positive Taylor coefficient of
\(h\) in the \'{e}tale parameter vanishes, since all factorials
are invertible. Hence the two pullbacks of \(h\) to
\(X\times_S X\) agree modulo every power of the diagonal
ideal. This uses the unique lifts to the thickenings, as
in Theorem~\ref{pc:thm-hasse}. Over a Noetherian base they
agree near each point of the diagonal by Krull intersection
in the local ring \citep[Tag~00IP]{Stacks}.

For a general base work in a standard \'{e}tale algebra
over \(R[t]\) with \(R\) a \(\mathbf Q\)-algebra. Its
presentation, the inverses exhibiting \'{e}taleness, the
finitely many functions \(h\) and the equalities \(h'=0\)
descend to a finitely generated \(\mathbf Q\)-subalgebra
of \(R\). Indeed implicit differentiation uses just the
inverse Jacobian, and clearing each equality in a localization
requires a finite polynomial identity. Apply the Noetherian
argument before base change and pull the neighborhoods back.
This local argument descends functions and their identities.
It requires no approximation of the connected fibers.

Let \(E\) be the largest open of \(X\times_S X\) on which
the two maps \(m\) agree. It contains the diagonal and is
symmetric. It is also transitive. In the triple product,
the intersection of the inverse images of \(E\) on pairs
\(12\) and \(23\) projects to an open on pair \(13\), by
smoothness. The two outer maps agree there since they
agree after the smooth surjection onto that open. Thus its
image lies in \(E\). On a geometric fiber all equivalence
classes are open and their complements are open. Connectedness
now gives the whole fiber. More explicitly, on the geometric
curve the classes of closed points are cut out by these
opens. Every nonempty open or closed subset contains a
closed point, so one class suffices and the complement of
\(E\) in the fiber product is empty. Therefore \(E=X\times_S X\).
The smooth surjection \(X\to S\) gives descent of \(m\)
to \(g\) by the sheaf property for morphisms
\citep[Tag~023Q]{Stacks}. Evaluation at \(Z=t\) gives \(s\).
Any possible \(g\) has the prescribed two-jet, proving uniqueness.
\end{proof}

Both qualifications have content. On a disjoint union one can
use different constant projectivities. Even for a connected
curve the analytic surjectivity in \S\ref{pr:sub-analytic}
need not hold in the algebraic \'{e}tale topology. On the
complex affine line try \(b_x=1\). If an \'{e}tale chart \(s\)
solved this on a nonempty \'{e}tale neighborhood, it would
do so in a finite extension of \(\mathbf C(x)\). At a place
above infinity let \(x\) have pole order \(e>0\). By a
constant projectivity arrange that \(s\) has pole order
\(m>0\). In a local uniformizer \(v\), differentiation
\(d/dx=(dx/dv)^{-1}d/dv\) raises valuation by at least
\(e\), with equality on \(s\). Thus \(s''/s'\) has valuation
at least \(e\), and \(s'''/s'\) at least \(2e\).
The ordinary coefficient cannot equal \(1\). The analytic
solution \(\exp x\) shows exactly which existence step is
lost.

\subsection{Which constants in characteristic \texorpdfstring{\(p\)}{p}?}
\label{pr:sub-constants}

For an \(\mathbf F_p\)-algebra \(A\) put
\[
 q=\begin{cases}
 p & p>3,\\
 4 & p=2,\\
 9 & p=3 .
 \end{cases}
\]
Here \(q\) is a power of \(p\), unrelated to the coefficient
\(q_x\). In \(A[T]\) the common kernel of the first three
positive Hasse derivatives is \(A[T^q]\). Indeed the first
derivative detects every exponent prime to \(p\). For \(p=2,3\)
the derivative of order \(p\) detects the next digit by
\((1+Z)^{pm}=(1+Z^p)^m\). All three derivatives kill
\(T^q\), and different exponents in any one derivative
give different monomials. The assertion holds over rings
with nilpotents. No condition on \(q\)-th roots of
coefficients in \(A\) appears. This is the marginal distinction
on scan~122 \citep[D04--D06]{IVPro93b}.

For \(\alpha\in A\) write
\(B=A[T]/(T^q-\alpha)\) and let \(t\) be the class of \(T\).
The Taylor map \(t\mapsto t+Z\bmod Z^4\) is well defined and
has the same common kernel \(A\) for its three coefficients
of positive degree. We use the divided expression of scans~73
and~123--124. The surviving order of the superscripts on
scan~122 would instead impose
\((D^{[3]}s)^2=D^{[1]}s\,D^{[2]}s\).
The next sheet's leading term calculation uses
\(D^{[1]}s\,D^{[3]}s=(D^{[2]}s)^2\).
They differ even on \(s=t/(1-2t)\) in
\(\mathbf F_5[t]/(t^5)\), whose first three coefficients
at zero are \(1,2,4\). We retain the distinction
\citep[claims D18-2034--2036]{IVDossier93}.

\begin{theorem}[The projectivity and its line of matrices]
\label{pr:thm-truncated}
Suppose \(s\in B\) and \(D^{[1]}s\) is a unit.
Then \(A_t(s)=0\) precisely when a unique
\(g\in\mathrm{PGL}_2(A)\) carries \(t\) to \(s\).
Here the group is evaluated as a group scheme. The module
\begin{equation}
 I=\{(a,b,c,d)\in A^4\mid (ct+d)s=at+b\}
 \label{pr:eq-matrices}
\end{equation}
is then an invertible module, and
\[
 I^{\otimes2}\simeq A,\qquad
 I\otimes_A B\simeq B,\qquad I^{\otimes q}\simeq A .
\]
The projectivity admits an invertible matrix over \(A\) exactly when \(I\)
is free. This holds whenever \(\operatorname{Pic}(A)[2]=0\),
and for all \(A\) when \(p\) is odd.
\end{theorem}
\sourcecredit{Grothendieck gives the reduction, the leading term
and the 2-torsion hypothesis in
\citet[scans~122--124]{GrothCote93}. For the theorem over
local rings and rings with trivial Picard group see
\citep[\S50, Lemma~50.2, Theorem~50.6 and the following statement,
pp.~248--250, 258--259]{Hua2026}. We follow the solution line
and the odd degree determinant argument of
\citet[D07--D11 and D14]{IVPro93b}.}
\begin{proof}
Adjoin \(\beta\) with \(\beta^q=\alpha\). This base change
\(A\to A'\) is faithfully flat, being free of positive rank,
and \(z=t-\beta\) now satisfies \(z^q=0\).
The constant, linear and quadratic coefficients of \(s\)
are \(s_0,u,b\), with \(u\) a unit. The projectivity
\[
 Z\longmapsto s_0+\frac{uZ}{1-(b/u)Z}
\]
and its inverse are defined at the required values, since
their denominators there are units modulo \(z\). Apply
the inverse to \(s\). By the chain rule the resulting
\(h\equiv z\bmod z^3\) has \(A_z(h)=0\). Conversely, any
projectivity gives zero by that rule.

If \(h-z\) starts with \(h_d z^d,\ 3\le d<q\), the
coefficient of \(z^{d-3}\) in
\((D^{[2]}h)^2-D^{[1]}h\,D^{[3]}h\)
is \(-\binom d3 h_d\). For \(p>3\) the binomial coefficient
is a unit since \(d<p\). For \(q=4\) it is \(1\). For
\(q=9\) the list is \(1,4,10,20,35,56\), all prime to
three. This excludes every first discrepancy, without
dividing by \(h_d\). Thus \(h=z\).

After the two changes of projective coordinates, the linear
identity in \eqref{pr:eq-matrices} reduces to
\(cz^2+(d-a)z-b=0\). Indeed the identity says that the
wedge of the image vector and the prescribed output vector
vanishes, so invertible frame changes carry even singular
solutions to solutions. Independence of \(1,z,z^2\) leaves
only scalar matrices. Undoing the changes, \(I\otimes_A A'\)
is the line spanned by an invertible matrix with unit
denominator. Formation of the kernel commutes with the
flat base change. Consequently \(I\) descends as an
invertible module locally a summand of \(A^4\)
\citep[Tag~058Q]{Stacks}, and its
local generators define the same projectivity on overlaps.
Uniqueness after adjoining \(\beta\) proves uniqueness over
\(A\) as well.

The determinant on local generators trivializes
\(I^{\otimes2}\), and evaluation of \(ct+d\) trivializes
\(I\otimes_A B\). Taking determinants over \(A\) of this last
isomorphism gives the exponent \(q\), since \(B\) is free
of rank \(q\). Equivalently a determinant and a denominator
give the two routes in Figure~\ref{pr:fig-line}. For odd
\(q\) their exponents are coprime. Finally any invertible
solution is a generator, as is seen on the scalar line
above. Any two differ by a single unit.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node (a) at (0,0) {\(M\in I\)};
\node (b) at (3.4,0.75) {\(\det M\)};
\node (c) at (3.4,-0.75) {\(ct+d\in B\)};
\node (d) at (7.7,0.75) {\(\lambda^2\det M\)};
\node (e) at (7.7,-0.75) {\(\lambda^q N_{B/A}(ct+d)\)};
\draw[->] (a)--(b);
\draw[->] (a)--(c);
\draw[->] (b)--node[above]{scale}(d);
\draw[->] (c)--node[below]{scale, then norm}(e);
\end{tikzpicture}
\caption{Change a local matrix generator by \(M\mapsto\lambda M\).
Both right-hand entries are units. For odd \(q\), divide the lower entry by the upper
one raised to \((q-1)/2\). This ratio has weight one.
Dividing the scaled matrix by it gives a global generator.
See Theorem~\ref{pr:thm-truncated}.}
\label{pr:fig-line}
\end{figure}

\begin{example}[A projectivity without a matrix]
\label{pr:ex-four}
In characteristic two the two exponents really can leave
an obstruction. On \(\mathbf P^3_{\mathbf F_2[\alpha]}\)
with coordinates \(a,b,c,d\) take the affine open
\[
 U=D_+(\Delta W),\qquad \Delta=ad-bc,\qquad W=d^4+\alpha c^4,
 \qquad A=\Gamma(U,\mathcal O_U).
\]
The projective matrix defines a projectivity over \(A\).
In \(B=A[t]/(t^4-\alpha)\) it gives
\(s=(at+b)/(ct+d)\) in local frames, since \((ct+d)^4=W\).
The ratios glue and \(D^{[1]}s=\Delta/(ct+d)^2\) is invertible.
In particular \(A_t(s)=0\).

A global invertible solution would pull back to the cone
\[
 \operatorname{Spec}\mathbf F_2[\alpha,a,b,c,d,1/(\Delta W)]
\]
as a unit multiple of the displayed matrix, by the scalar
uniqueness just proved. Its entries from \(A\) have degree
zero, so the multiplying unit would have degree \(-1\)
in the four matrix variables. But \(\Delta,W\) are
irreducible in the polynomial ring, being primitive linear
polynomials in \(a,\alpha\), respectively. Unique factorization
makes every unit on the cone a product of integral powers of
\(\Delta,W\), hence of even degree. This contradiction proves
the assertion. The distinct question whether a matrix can be
chosen of determinant one already has an obstruction over a
field of odd characteristic in Example~\ref{cd:ex-five}.
\end{example}

\paragraph{Back to the curve.}
\label{pr:par-frobenius}
For a smooth curve over an \(\mathbf F_p\)-scheme, take
the relative Frobenius of degree \(q\),
\(F:X\to X^{(q)}\). On an \'{e}tale coordinate chart \(t\)
its square with the corresponding map of affine lines
is Cartesian \citep[Tags~0EBS and~0FW2]{Stacks}. On affine
opens of the twist this is precisely \(A\to B\) above, with
\(\alpha\) the twisted coordinate. Thus the common constants
are the functions of the twist. For two \'{e}tale maps
\(t,s:X\to C\) into a Brauer--Severi curve, vanishing of the
divided difference is equivalent to
\[
 s=(F^*g)t,\qquad
 g\in\operatorname{Aut}_S(C)(X^{(q)}).
\]
Indeed split \(C\) \'{e}tale locally, take affine coordinates
near the two values and apply Theorem~\ref{pr:thm-truncated}.
The opens can be taken from the twist since \(F\) is a
universal homeomorphism. The unique answers glue, also
under changes of splitting, as those frame changes come
from the base. This explains the quotient by projectivities
on scan~122. The coefficient scheme has changed from \(S\)
to the Frobenius twist.

\subsection{The square of the Sugiyama--Yasuda differential}
\label{pr:sub-sy}

The distinction between the first and second Frobenius
levels has a use in ramification theory. Sugiyama and Yasuda
asked for a tame map to the line in characteristic two.
Their intermediate local condition, pseudo-tameness, allows
adding a fourth power to the pullback of a local parameter
at its value so as to obtain odd order
\citep[Definition~2.1 and Remark~2.5, pp.~3--4]{IVSY94}.
They constructed a class modulo squares that detects this
condition by regularity. Hoshi recognized the projective
invariance, orbit test and cocycle law of the Schwarzian in
this class \citep[Remark~7.1.1, p.~25]{IVHoshiF94}.
Kedlaya, Litt and Witaszek explain the division by two,
reduction and square root that recover the differential
\citep[Definition~4.2, Theorem~4.7 and Remark~4.9,
pp.~6--8]{IVKLW94}. Here is the calculation in the
normalization of cote~93.

Let \(K\) be the function field of a smooth projective
curve over an algebraically closed field \(k\) of
characteristic two, and \(s,t\) separating functions.
Since \(t\) is a separating parameter, \(K=K^4(t)\)
with basis \(1,t,t^2,t^3\) over \(K^4\), also by the
Frobenius chart above. Write
\[
 s=a_0^4+a_1^4t+a_2^4t^2+a_3^4t^3 .
\]
In this calculation the \(a_j\) are functions.
Sugiyama and Yasuda's class is represented by \(Lt\), where
\[
 L=\frac{a_1^2a_3^2+a_2^4}{a_1^4+a_3^4t^2},
 \qquad \operatorname{SY}(s,t)=d(Lt)=L\,dt .
\]
The last equality uses \(L\in K^2\). See
\citet[Definition~2.6 and Propositions~2.7--2.9,
pp.~4--6]{IVSY94} and \citet[Definition~3.4 and
Theorem~3.5, pp.~324--325]{IVHoshi94} for the passage to
locally exact differentials. In particular the target for
the differential is smaller than the space of all one-forms.

\begin{proposition}[A ramification test]
\label{pr:prop-sy}
In this setting
\[
 G_0(t;t,s)=\operatorname{SY}(s,t)^{\otimes2}.
\]
At a point where \(t\) is pseudo-tame, \(s\) is pseudo-tame
exactly when this quadratic differential is regular.
\end{proposition}
\begin{proof}
Write \(u=a_1^4+a_3^4t^2\). The three Hasse coefficients
of \(s\) are \(u,\ a_2^4+a_3^4t,\ a_3^4\).
The numerator of \(A_t(s)\) is
\[
 (a_2^4+a_3^4t)^2+a_3^4u=(a_2^4+a_1^2a_3^2)^2.
\]
Division by \(u^2\) gives the square. In characteristic
zero \(S/2=-3A\), so reducing its integral Hasse expression
modulo two gives precisely the displayed coefficient.

For the regularity test follow
\citet[Theorem~2.10, pp.~6--7]{IVSY94} and
\citet[Lemmas~5.2--5.3, p.~9]{IVKLW94}.
By fourth-power projectivities one can arrange that \(t\)
has order one and that \(s\) has order one or two, the
former exactly in the pseudo-tame case. Indeed first
use a constant projectivity taking the value to zero.
Then translate
away fourth-power terms up to the first exponent not
divisible by four in the local expansion, invert if that
exponent is \(3\bmod 4\), and scale by a fourth power.
The finite translation uses the perfect residue field and
powers of a rational uniformizer. These changes preserve
the difference by the chain rule, since fourth powers have
no Taylor terms in orders one through three. When both
functions are uniformizers the divided expression is regular.
For order two, \(D_t^{[1]}s\) vanishes at the point while
\(D_t^{[2]}s\) is a unit. The numerator is a unit and the
denominator vanishes.
\end{proof}

For example, at zero on the line \(s=t^2+t^3\) gives
\(G_0=(dt)^2/t^4\), whereas \(s=t^3=t^4/t\) gives zero.
The ordinary difference vanishes for both. Compare the
level-one vanishing in
\citet[Remark~6.4.2, p.~332]{IVHoshi94}.
The square root itself requires care in families. Over
\(k[\epsilon]/(\epsilon^2)\), \(s=t+\epsilon t^3\) has
unit derivative and \(A_t(s)=\epsilon\). No function on
this affine line has square \(\epsilon\). Thus the divided
formula still makes sense over a base on which the square
root description fails.

The calculations in Figures~\ref{pr:fig-scalars}
and~\ref{pr:fig-line}, the leading coefficients in
Theorem~\ref{pr:thm-truncated} and the two ramification
examples can be checked with \path{verify_projective.py}.

\section{Naturality determines the divided Schwarzian}
\label{nj:sec-natural}

Suppose that two procedures for comparing charts both give
quadratic differentials. Do they always give the same answer
once they agree on \(x\) and \(x-x^3\) at the origin?
For a rule on smooth curves compatible with arbitrary change
of base the answer is yes, even over \(\mathbf F_2\).
For a rule on a single Riemann surface one has to ask what
the comparison detects, and which differentials occur.

These are two of the distinctions in Grothendieck's three
formulations on sheets~71--73 \citep[scans~72--74]{GrothCote93}.
In I the curve is fixed. The surjectivity clause (e) is in the
margin. In II all complex curves occur, in III all relative
curves. The last margin raises a doubt about characteristic
\(p\) and mentions order at most three. Its connecting words
are uncertain. Compare the reading of manuscript pp.~71--73 by Claude Opus~5.5 and \citet[SC06, SC12, SC17, SC19 and
SC32--SC35]{IVPro93}. The list of open points in \citep[\S50, pp.~257--258]{Hua2026}
leaves uniqueness up to sign over \(\mathbb Z\) and the
positive-characteristic uniqueness question separate from
the rigidity of the zero set in Theorem~50.6 there.
The latter was our subject in \S\ref{pr:sec-kernel}.

Write \(C(f,g)\) for a section on the common domain of
two charts. In each setting it commutes with restriction.
The common requirements are
\begin{equation}\label{nj:eq-laws}
 C(f,g)+C(g,h)=C(f,h),\qquad C(f,M\circ g)=C(f,g)
\end{equation}
for a projectivity \(M\) constant along the source, wherever
the indicated charts are defined. These imply antisymmetry
and invariance in the first entry. Translations, changes of
scale and inversion suffice locally. Indeed, near a section
where the denominator is a unit we can translate source and
target of the fraction to write it as \(au/(1+bu)\) with
\(a\) invertible. Here \(u=0\) on the section. To keep even the intermediate
charts finite, choose a unit \(r\) with \(d=1-br\) invertible.
Then
\[
 \frac{u}{1+bu}=\frac{1}{d^2}
 \left(\frac{1}{u+r}+\frac b d\right)^{-1}-\frac r d .
\]
Over \(\mathbf C\) avoid at most two values. In the relative
case below, one can adjoin \(r\) as an indeterminate and
invert \(r(1-br)\). This is faithfully flat, since it is
flat with a nonempty open line over each residue field.
An equality of the resulting sections descends.

For complex charts varying naturally with their domains,
\(B(h)=C(x,h)\) in the coordinate \(x\) then satisfies
\[
 B(f\circ g)=g^*B(f)+B(g).
\]
Indeed insert the middle chart \(g\). This is the cocycle
characterization familiar on the real projective circle
\citep[\S1.2, (1.3)--(1.4), p.~1]{IVBO95}. In a complex
projective coordinate, varying \(h=x+\epsilon v\) to first
order gives
\[
 S(h,x)=\epsilon v''',\qquad
 A_x(h)=-\epsilon v'''/6\qquad(\epsilon^2=0).
\]
Multiplication by \(v'''\) is the local operator \(J_3\) of
Bouarroudj and Gargoubi on tensor densities
\citep[(6.2) and \S7.1, pp.~6--7]{IVBG95}. For example the
fields \(1,x,x^2\) lie in its kernel. The calculation identifies
the infinitesimal action in this coordinate. Division by six
already limits its use for III.

\subsection{An order bound from a change of scale}
\label{nj:sub-test}

Grothendieck asks for a differential operator. In III we can
deduce the order from naturality. The ingredient is the
weight of a Taylor coefficient. In the smooth theory compare
the homogeneous function theorem of Kol\'a\v r, Michor and
Slov\'ak \citep[\S24.1, p.~213]{IVKMS95} and the use of
homotheties on jets of forms by Navarro and Sancho
\citep[Lemmas~1.6 and 2.2, pp.~4--5 and~8]{IVNS95}.
In algebraic geometry Cliff uses conjugation by scalars on
polynomial coordinate changes to bound the order of matrix
coefficients of representations of the group of pointed
\'etale germs \citep[Theorem~5.2.1, Step~1, pp.~32--33]{IVCliff95}.
The coefficient of degree \(i\) has weight \(i-1\) for the
convention \(h(x)\mapsto a^{-1}h(ax)\).
Cliff works over an algebraically closed field of
characteristic zero. We give the argument for the actual
\'etale charts over a ring. The key is to retain the
infinitesimal neighborhood of \(a=0\).

Fix a scheme \(S_0\). Over every \(S\to S_0\) take smooth
relative curves and charts, that is, \'etale maps to
\(\mathbf A^1_S\) on open subcurves. We may use charts in
\(\mathbf P^1_S\) by working locally. Put
\(\omega=\Omega^1_{X/S}\).
Naturality means compatibility both with \'etale pullback
of the curve and with \emph{every} change of base \(S'\to S\).
In \eqref{nj:eq-laws} we take projectivities over \(S\).
Write \(G_0(f,g)\) for \(G_0(t;f,g)\) of
Theorem~\ref{pc:thm-hasse}.

\begin{theorem}[Relative characterization]\label{nj:thm-natural}
Every such natural rule with values in \(\omega^{\otimes2}\)
satisfying \eqref{nj:eq-laws} is
\[
 C(f,g)=c\,G_0(f,g),\qquad c\in\Gamma(S_0,\mathcal O_{S_0}).
\]
The coefficient of \((dx)^2\) in \(C(x,x-x^3)\) at zero is \(c\).
No bound on the order, regularity condition on a function of
jets or finiteness hypothesis on the base is needed.
\end{theorem}

\begin{proof}
It suffices to compute along arbitrary sections
\(\sigma:S\to X\). Indeed, after change of base from \(S\)
to \(X\) one can take the diagonal section in \(X\times_S X\).
Its evaluation recovers the original section of
\(\omega^{\otimes2}\), including nilpotent coefficients.

Work locally on \(S=\operatorname{Spec}R\) and put
\(t=f-f(\sigma)\). In a neighborhood of the section the
ideal of \(\sigma\) is generated by \(t\). To see this,
the section is open in the \'etale zero fiber of \(t\),
and \(t\) is a nonzerodivisor by flatness over the affine
line. Write
\[
 g=g_0+u t+v t^2+w t^3\bmod t^4,\qquad u\in R^\times .
\]
The projectivity matching the two-jet, as in
Proposition~\ref{cd:prop-neighborhood}, gives the chart
\[
 h=\frac{g-g_0}{u+(v/u)(g-g_0)}
   = t+t^3 b,\qquad
 b(\sigma)=w/u-(v/u)^2=-A_t(g)(\sigma).
\]
Thus we want the coefficient \(L(h)\) of \(C(t,h)\)
in \((dt)^2\) along \(\sigma\). Set \(b_0=b(\sigma)\).

First consider the universal cubic \(x+z x^3\) over
\(R[z]\) on the open where its derivative is a unit.
The coefficient at zero is a polynomial \(P(z)\in R[z]\),
since the section lies over \emph{all} of \(\operatorname{Spec}R[z]\).
For a variable unit \(a\), pull back by \(x\mapsto ax\)
and rescale each chart by \(a^{-1}\). This gives
\(P(a^2 z)=a^2 P(z)\) in \(R[z,a,a^{-1}]\).
Comparison of Laurent coefficients gives \(P(z)=-cz\),
where \(c=P(-1)\). This comparison works also over a finite
field. Naturality of the test with \(z=-1\) gives the
single global \(c\) on \(S_0\).

For the general chart introduce \(a\) over \(R\) and form
the pullback of \(t:X\to\mathbf A^1_S\) by \(t=ax\).
The resulting curve \(Y\) over \(R[a]\) is \'etale over
the \(x\)-line, with section \((\sigma,0)\). Use on it
the two charts
\begin{equation}\label{nj:eq-shrink}
 x,\qquad H=x+a^2x^3 b|_Y .
\end{equation}
Both are \'etale near the entire section. Its coefficient
for \(C(x,H)\) belongs to \(R[a]\). Where \(a\) is invertible,
\(H=h/a\) and this coefficient is \(a^2 L(h)\) by pullback
and projective invariance. The equality holds in \(R[a]\)
since multiplication by the indeterminate \(a\) is injective.

Now pass to \(R[a]/(a^3)\). As \(b-b_0\) is a multiple of
\(t=ax\), the chart \(H\) is \emph{equal} there to
\(x+a^2b_0 x^3\) near the section. We can evaluate the rule
on this polynomial on the line and pull back by the
\'etale coordinate \(x\). Hence
\[
 a^2 L(h)=P(a^2 b_0)=-c\,a^2 b_0\pmod {a^3}.
\]
The coefficient of \(a^2\) gives \(L(h)=-c b_0\).
This is precisely the asserted formula. The converse is
the integral chain rule of Theorem~\ref{pc:thm-hasse}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node[align=center] (p) at (0,0) {\(t,\ h=t+t^3 b\)\\[3pt]
 \(L(h)\)};
\node[align=center] (q) at (6.2,0) {\(x,\ H=x+a^2 x^3 b|_Y\)\\[3pt]
 \(a^2 L(h)\)};
\node[align=center] (r) at (6.2,-2.05) {\(x,\ x+a^2 b_0 x^3\)\\[3pt]
 \(-c\,a^2 b_0\)};
\node[align=center] (s) at (0,-2.05) {\(x,\ x\)\\[3pt]\(0\)};
\draw[->] (p)--node[above]{\(t=ax\)}node[below]{\small\eqref{nj:eq-shrink}}(q);
\draw[->] (q)--node[right]{\(\bmod\, a^3\)}(r);
\draw[->] (r)--node[above]{\(a=0\)}(s);
\end{tikzpicture}
\caption{Each pair of charts is shown above its coefficient
along the section. The bottom right pair remembers the
cubic term. Its reduction at bottom left loses it.
This is the use of arbitrary base change in
Theorem~\ref{nj:thm-natural}.}
\label{nj:fig-scale}
\end{figure}

In fact on charts normalized by \(h=t+O(t^2)\), the same
argument for an output of weight \(d\ge0\) works modulo
\(a^{d+1}\). Each term of degree \(i\) is multiplied by
\(a^{i-1}\), so the output at the section depends only on
the \((d+1)\)-jet. This explains the order three in the
margin without imposing it. Specializing just at \(a=0\)
would lose the answer (Figure~\ref{nj:fig-scale}).

\paragraph{Which normalization is forced?}\label{nj:par-units}
The rule is nonzero on every residue field exactly when
\(c\) is a unit. Thus the choices then differ by sign over
\(\mathbf Z\) and by \(\mathbf F_p^\times\) over \(\mathbf F_p\).
Testing only the characteristic-zero and complex conditions
allows \(2G_0\) over \(\mathbf Z\). Even an integral base
can have nonzero nonunits. On the dual numbers a nonzero
multiple by the nilpotent parameter disappears on the
only fiber. These distinctions apply also to the torsor of
scan~74. Multiplying its transition differences by \(c\)
is extension of the translation group along multiplication
by \(c\), an isomorphism of the acting lines exactly for
a unit. The ordinary comparison uses \(c=12\).
See \citet[CL-SA03-1267 and 1269, MP-SA03-196]{IVDossier93}.

For instance the answer rules out adding powers of the
invariant in characteristic \(p\). Taking the \(p\)-th
power gives a perfectly good additive difference with
values in \(\omega^{\otimes 2p}\). The two weights remain
different because \(a\) varies over the multiplicative
\emph{group scheme}. Its values in \(\mathbf F_p^\times\)
alone would fail to separate them.

\subsection{Which conditions are needed on one curve?}
\label{nj:sub-fixed}

Return to I. Let \(X\) be a connected Riemann surface.
How much of a differential invariant of a chart can be
chosen freely? In the field of rational differential
operators, Deutsch obtains all invariants under projective
postcomposition by taking rational expressions in the
Schwarzian and its derivatives
\citep[\S2, Proposition~6 and the preceding argument,
pp.~6--9]{IVDeutsch95}. In a coordinate \(x\), his
\(\phi_x=-h''/(2h')\) gives
\[
 \phi_x'+\phi_x^2=-S(h,x)/2=3A_x(h).
\]
Here the extra requirements are regularity on all pairs
of charts and separation of their germs. We will follow the
generators through these two restrictions.

In a parameter \(x\) assume that the coefficient of \(C(f,g)\)
is rational in some finite jets of the two functions, with
holomorphic coefficients. As on scan~72, assume the
denominator is never identically zero after substitution of
two locally nonconstant functions and the quotient can have
poles only at zeros of their first derivatives. In addition
to \eqref{nj:eq-laws} consider the two conditions
\begin{description}
\item[(d)] If \(C(f,g)=0\) and the two charts agree through
order two at one point, they coincide on the connected
neighborhood in question.
\item[(e)] For each fixed \(f\), every germ of a quadratic
differential occurs as \(C(f,g)\).
\end{description}
For the denominator argument it suffices to impose the
substitution conditions on locally univalent germs.

\begin{lemma}[The reduced denominator]\label{nj:lem-denom}
Locally the only denominators needed are powers of
\(f'\) and \(g'\).
\end{lemma}

\begin{proof}
Reduce the fraction \(P/Q\) in the polynomial ring in the jet
variables over the discrete valuation ring of holomorphic germs
at \(0\). This ring of polynomials is factorial. The reduced
denominator still cannot vanish identically on a pair of
charts. If the parameter divides \(Q\), the numerator is a
nonzero polynomial modulo the parameter. Prescribe jets at
zero where the numerator and both first derivatives are
nonzero, and realize them by polynomials in \(x\). This would
give a pole.

Suppose now that a primitive irreducible factor \(D\) of
\(Q\) depends on a jet variable \(y\) and divides neither
first derivative. Over the field of meromorphic germs with
the other variables adjoined, \(D\) and \(P f'g'\) are
coprime as polynomials in \(y\), by Gauss's lemma.
Their resultant and the leading coefficient of \(D\) are
nonzero. Specialize the other variables to complex constants
preserving both nonvanishings as germs. This is possible
since \(\mathbf C\) is infinite. At a nearby complex point
where both are nonzero, a root of \(D\) now prescribes a
jet where \(Q=0\) and \(P f'g'\ne0\). Polynomial charts
with these jets again give a pole. This leaves only the
two stated factors, up to a holomorphic unit.
\end{proof}

\begin{theorem}[One surface and varying surfaces]\label{nj:thm-fixed}
On \(X\), condition (d) forces
\[
 C(f,g)=\varphi\,G_0(f,g)
\]
for a holomorphic function \(\varphi\) not identically zero.
Conversely all these multiples satisfy (d), and (e) holds
precisely when \(\varphi\) has no zeros. If the rule is
given on all Riemann surfaces and commutes with local
biholomorphisms, already the rationality and substitution
hypotheses and \eqref{nj:eq-laws} force a constant multiple,
possibly zero.
\end{theorem}

\begin{proof}
In the chart \(x\) set \(q_h=S(h,x)\) and write
\(C(x,h)=B_x(h)(dx)^2\). The difference law recovers
\(C(f,g)\) by subtracting \(B_x(f)\) from \(B_x(g)\).
Use the moving frame replacement rule. An invariant has the
same value on a jet and on its representative in a chosen
cross section \citep[(2.13)--(2.14), pp.~6--7]{IVOlver95}.
Here the group fixes the independent variable. Compare
the normalization in the \(x\)-direction of Zadra and
Mansfield \citep[(4), (6)--(8), pp.~4--5]{IVZM95}, where
the real first derivative on the positive branch is
normalized to one. Over \(\mathbf C\), normalize the two-jet
of \(h\) at each point \(x_0\) by a constant projectivity,
obtaining
\[
 \xi+u_3\xi^3+\cdots+u_n\xi^n+O(\xi^{n+1}),\qquad \xi=x-x_0 .
\]
This normalization only evaluates the operator at the point.
One does not differentiate the normalizing projectivity.
Lemma~\ref{nj:lem-denom} makes the answer polynomial in
\(u_3,\ldots,u_n\) with holomorphic coefficients. Enlarge
\(n\) to at least three. In these coordinates
\[
 q_h^{(j)}(x_0)=(j+3)!\,u_{j+3}
       +\text{a polynomial in }u_3,\ldots,u_{j+2}
 \quad(0\le j\le n-3).
\]
Indeed only the derivative of order \(j+3\) in the first
term of \(S\) reaches the last coefficient. Thus
\[
 B_x(h)=F(x,q_h,q_h',\ldots,q_h^{(n-3)})
\]
with \(F\) polynomial in its last arguments and
\(F(x,0,\ldots,0)=0\).

For varying surfaces translations of disks identify all
coefficients of the polynomial in the \(u_i\). All such jets
occur on small disks, so equality of values is equality of
polynomials. Replacing \(h(\xi)\) by \(a^{-1}h(a\xi)\)
multiplies \(u_i\) by \(a^{i-1}\) and the answer by \(a^2\).
The only monomial of weight two is \(u_3=-A_x(h)(x_0)\).
This proves the assertion for II.

On a fixed surface we cannot invoke this scaling. Instead
(d) makes \(q\mapsto F(x,q,\ldots)\) injective on
holomorphic germs. In fact every \(q\) occurs, and two
chosen lifts can be given identical initial two-jets by
the normal coordinate construction of
\S\ref{pr:sub-analytic}. Equality of the outputs forces
the charts, and hence the two inputs \(q\), to agree.

If the highest effective derivative has order \(r>0\),
choose a point and jet where the partial derivative of
\(F\) in its last effective variable is nonzero. Realize
this jet by a polynomial \(q_*\) and fix the right hand side
\(F(x,q_*,\ldots,q_*^{(r)})\). By the analytic implicit
function theorem the equation for \(q\) takes the form
\[
 q^{(r)}=\Phi(x,q,\ldots,q^{(r-1)})
\]
near that jet. Every nearby initial \((r-1)\)-jet gives a
solution germ. Indeed, for the corresponding first order
system \(Y'=\Psi(x,Y)\), integration from the initial point
on a small closed disk sends a closed ball of holomorphic
functions continuous up to the boundary into itself. On a
smaller disk its Lipschitz constant is at most the radius
times a bound for \(\partial_Y\Psi\), hence less than one.
Changing the initial data contradicts injectivity.

There remains a polynomial in \(q\) alone. If its degree
is at least two at a point, take a value outside the finite
set of critical values of that polynomial. Two simple
preimages continue to distinct holomorphic germs giving
that same constant value. This too contradicts injectivity.
The zero constant term now gives \(B_x(h)=b(x)q_h\), with
\(b\) not identically zero. Since \(q_h=-6A_x(h)\),
\(\varphi=-6b\). The local factors agree on overlaps because
\(G_0\) attains every quadratic differential germ for fixed
first chart, again by \S\ref{pr:sub-analytic}.

Multiplication by a nonzero holomorphic germ is injective.
It is onto precisely for a unit. The same normal coordinate
argument and the identity theorem give both converses.
\end{proof}

Thus \(xG_0\) on a disk centered at zero separates charts as
in (d) but misses \((dx)^2\) at zero. This is why the place
of (e) on the manuscript page matters. Compare
\citet[claims CL-SA03-1257--1259, problem MP-SA03-195]{IVDossier93}.

\subsection{Recovering the target from its sections}
\label{nj:sub-target}

The first remark on scans~73--74 asks whether the line of
quadratic differentials itself is forced. For example, on a
complex curve \(C=(G_0,0)\) with target
\(\omega^{\otimes2}\oplus\mathcal O_X\) still satisfies (d),
as observed in \citet[SC27--SC29]{IVPro93}.
Even requiring the values to generate the target as a module
leaves room for
\[
 C(f,g)=j^1\bigl(G_0(f,g)\bigr)\in J^1(\omega^{\otimes2}).
\]
In a frame its values are \((q,q')\). The functions \(1,x\)
supply two module generators. No linear map on the original
line induces this operation, since \(x\) vanishes at zero
and its first jet does not. The section \((0,1)\) is missed
as a germ.

\begin{proposition}[Coherent analytic target]\label{nj:prop-target}
Replace the target in I by a coherent analytic sheaf
\(\mathcal F\). Require \eqref{nj:eq-laws}, (d) and (e) with
that target, and the same finite rational differential
condition in local frames wherever it is locally free.
There is a unique isomorphism
\(v:\omega^{\otimes2}\to\mathcal F\) with \(C=vG_0\).
For a natural family of such rules \(v\) is natural.
\end{proposition}

\begin{proof}
On the open set where \(\mathcal F\) is free locally, its
rank \(m\) is positive by (d). Suppose that order \(n\)
suffices in a frame on a disk and fix \(f\). The output
\(k\)-jet at a point depends rationally on the
\((n+k)\)-jet of \(g\) by Lemma~\ref{nj:lem-denom}.
Condition (e) makes this map onto all \(m(k+1)\) coefficients.
There are only \(n+k+1\) input coefficients. If \(m>1\),
for large \(k\) the outputs are algebraically dependent,
which precludes surjectivity. Thus \(m=1\).

Identify this line locally with the quadratic differentials
by any frame and apply Theorem~\ref{nj:thm-fixed}. To
exclude torsion at an exceptional point, realize any torsion
germ as \(C(f,g)\) by (e). On a small disk away from that
point \(G_0(f,g)=0\). There \(g=M\circ f\) for a constant
projectivity by the analytic chart comparison. The identity
extends across the point as an equality of maps into
\(\mathbf P^1\). Hence \(C(f,g)=0\) at the level of germs.
A finite torsion-free module over a discrete valuation ring
is free, so the line calculation applies everywhere.
Uniqueness, gluing and naturality follow from surjectivity
on germs of \(G_0(f,-)\).
\end{proof}

\subsection{Flat targets over the integers}
\label{nj:sub-relative}

For the relative question one must specify how the sheaf
varies. Use the pullback isomorphisms of a universal
\(\mathcal O\)-module in the sense of
\citet[Definition~6.0.1, p.~38]{IVCliff95}, here over
\(\mathbf Z\). Thus \(\mathcal F_{X/S}\) is quasi-coherent
with specified isomorphisms under arbitrary base change and
\'etale pullback, compatible with composition. Require finite
presentation. Suppose the rule satisfies \eqref{nj:eq-laws}
with these identifications and has a compatible complex
analytic realization as in Proposition~\ref{nj:prop-target}.
In particular the latter agrees with analytification on
algebraic charts. This puts (e) in the analytic category
of scan~73.

\begin{proposition}[The relative line]\label{nj:prop-flat}
If the targets are flat over the base, there is a natural
identification \(\mathcal F_{X/S}\simeq\omega^{\otimes2}\)
unique up to a common sign. In it the rule is an integral
multiple of \(G_0\). If it is nonzero on each residue
characteristic, there is a unique such identification
carrying it to \(G_0\).
\end{proposition}

\begin{proof}
Put \(M=0^*\mathcal F_{\mathbf A^1_{\mathbf Z}/\mathbf Z}\).
Translations give \(\mathcal F_{\mathbf A^1_S/S}\simeq
\mathcal O_{\mathbf A^1_S}\otimes_{\mathbf Z} M\).
Indeed translate the zero section by the universal point
over the line itself. The composition law for translations
makes the identification translation invariant. Hence \(M\)
is flat over \(\mathbf Z\), by faithful flatness of the line.
It is finitely presented, and its complex fiber has dimension
one by Proposition~\ref{nj:prop-target}. Choose a generator
of the resulting free rank one module. A chart \(t\) now
gives a frame \(e_t\).

The universal dilation \(t\mapsto at\) acts by a unit of
\(\mathbf Z[a,a^{-1}]\) taking value one at \(a=1\), hence
by \(a^d\) for some integer \(d\). On the complex line the
natural isomorphism of Proposition~\ref{nj:prop-target}
intertwines dilations at zero with their action on
\((dt)^2\). Thus \(d=2\).

It remains to check arbitrary changes of chart. Along a
section, center both charts by translation and divide the
second by its initial slope, obtaining \(h=t+t^2 b\).
The deformation of \eqref{nj:eq-shrink} now gives
\(H=x+a x^2 b|_Y\). The ratio \(e_H/e_x\) at the section
is in \(R[a]^\times\). For \(a\) invertible it is the
original ratio \(e_h/e_t\) there, since the two dilation
factors cancel. Hence it is constant in \(a\), and at
\(a=0\) it equals one. Restoring the slope and testing on
the diagonal gives
\[
 e_g=(D_t^{[1]}g)^2e_t .
\]
This proves that \(e_t\mapsto(dt)^2\) glues and is natural.
Such a map is determined by its value on the generator at
zero by the same translations and charts. The assertions
about the rule follow from Theorem~\ref{nj:thm-natural}.
\end{proof}

\begin{example}[An extra value in one characteristic]
\label{nj:ex-fiber}
Fix a prime \(p\). For \(i:X_p\hookrightarrow X\) the
fiber over \(p\) of the map to \(\operatorname{Spec}\mathbf Z\),
take
\[
 \mathcal F=\omega^{\otimes2}\oplus
     i_*i^*\omega^{\otimes 2p},\qquad
 C=\bigl(G_0,(G_0\bmod p)^{\otimes p}\bigr).
\]
The second summand is the quotient of a line by \(p\), so
this formation commutes with arbitrary pullback. Frobenius
gives additivity. The operation has order at most three,
is nonzero on every fiber and agrees with \(G_0\) over
\(\mathbf C\). Yet there is no natural linear factorization
through \(G_0\). At zero on the affine line over
\(\mathbf F_p[z]\) use \(x,x-zx^3\). A linear map would
send \(z\) to \(z^p\) in the second coordinate while
sending \(1\) to \(1\) for the chart \(x-x^3\).
Thus the analytic condition (e) alone cannot control a
summand supported in positive characteristic. This specifies
the scope of the relative assertion in the first remark
\citep[CL-SA03-1268 and MP-SA03-197]{IVDossier93}.
\end{example}

A separate question is which charts form an atlas when one
allows projectivities with coefficients on a Frobenius
twist. The exponents in \S\ref{pr:sub-constants} concern
that question. In particular it would take further
hypotheses to apply the general theory of
Frobenius--Ehresmann structures here. Wakabayashi works
with odd \(p\), an algebraically closed ground field and
locally noetherian schemes
\citep[\S\S1.2--1.3 and 1.7, pp.~3 and~10]{IVWaka95}.
Compare \citet[items SA04-231--237 and 267]{IVDossier93}.
The proof by dilation uses only the changes of chart on
the given smooth relative curve.

\section{The reduced equation and logarithmic singularities}
\label{pr:sec-log}

\begin{theorem}[The reduced equation and its regular-singular criterion]
\label{pc:thm-fuchs}
The ratio of two independent solutions of
\(y''+(Q/2)y=0\) has Schwarzian \(Q\), and every locally univalent
map arises locally in this way. For meromorphic \(Q\) near
\(q=0\), this reduced equation is regular singular exactly when
\(q^2Q\) is holomorphic. Here regular singularity means that the
meromorphic differential module admits a holomorphic lattice stable
under the logarithmic derivative.
\end{theorem}
\sourcecredit{The reduced equation is
\citet[\S2.1, equation~(2)]{ConnTakhtajan2015}. The local criterion
is the second-order instance of \citet[Theorem~11.9,
pp.~214--215]{ConnKatz1970}. The analytic proof below uses
\citet[II, Theorem~1.19, pp.~55--56]{ConnDeligne1970}; the final
valuation argument supplies a direct lattice proof in this order.}
\begin{proof}\label{pc:thm-fuchs:proof}
The ratio calculation identifies the scalar coefficient. A
logarithmic frame gives power growth; a monodromy eigenline then
reduces necessity to a meromorphic function. The final paragraph
records the algebraic pole obstruction in the same scope.

For two independent solutions of
\[
y''+\frac{Q}{2}y=0,
\]
the Wronskian is a nonzero constant. Their ratio \(f=y_1/y_2\) satisfies \(f'=W/y_2^2\), and hence
\[
\frac{f''}{f'}=-2\frac{y_2'}{y_2},\qquad
S(f)=-2\frac{y_2''}{y_2}=Q.
\]
Conversely, from a locally univalent \(f\), choose a local square root and put \(y_2=(f')^{-1/2}\), \(y_1=fy_2\). Differentiation proves the displayed equation. This identifies the projective connection with its reduced scalar equation on each local domain.

For sufficiency, the actual change of variables
\[
v=\binom{y}{q y'},\qquad
q\frac{dv}{dq}=
\begin{pmatrix}0&1\\-q^2Q/2&1\end{pmatrix}v
\]
gives a holomorphic lattice stable under the logarithmic derivative. The change from \((y,y')\) is meromorphically invertible on the punctured disc.

For necessity, choose such a lattice for a regular-singular module. In its frame the horizontal equation has the form \(qv'=A(q)v\) with \(A\) holomorphic. On a closed sector and for \(q=e^{-s+i\theta}\), its norm satisfies the usual integral estimate \(\|v(s)\|\le C e^{Ms}\), because \(A\) is bounded near the origin. A meromorphic change of frame multiplies this bound by a further power of \(|q|^{-1}\). Thus every scalar solution has at most power growth on that sector. This is the elementary direction of Deligne's moderate-growth argument \citep[II, Theorem~1.19, pp.~55--56]{ConnDeligne1970}.

Choose a nonzero eigenvector of the monodromy on the two-dimensional solution space. Its scalar solution \(y\) has monodromy multiplier \(\mu\ne0\). Choose \(\lambda\in\mathbf C\) with \(e^{2\pi i\lambda}=\mu\). The function \(h(q)=q^{-\lambda}y(q)\) is single valued on the punctured disc. The preceding bound, on a sector with one full angular turn, gives \(|h(q)|\le C|q|^{-N}\) for some integer \(N\). Therefore \(h\) extends meromorphically at the origin: \(q^Nh\) is bounded and has a removable singularity. Write \(h=q^m u(q)\), where \(u\) is holomorphic and \(u(0)\ne0\). Then
\[
\frac{y''}{y}
=\frac{(\lambda+m)(\lambda+m-1)}{q^2}
+\frac{2(\lambda+m)}q\frac{u'}u+\frac{u''}u.
\]
The equation gives \(Q=-2y''/y\), so \(q^2Q\) is holomorphic. This proves necessity and completes the criterion.

\paragraph{A logarithmic-lattice proof of necessity.}
The same pole obstruction has a valuation proof. Put
\(\mathcal O=\C\{q\}\), \(K=\operatorname{Frac}\mathcal O\),
\(\delta=q\partial_q\), and \(b=q^2Q/2\).
The cyclic differential module with basis \(v_1,v_2\) and
\(\nabla_{\partial_q}v_1=v_2\),
\(\nabla_{\partial_q}v_2=-(Q/2)v_1\)
has the scalar solutions as its horizontal functionals.
Duality preserves regular singularity: the dual of a logarithmically
stable lattice is stable, by differentiating its evaluation pairing.
In the basis \(w_1=v_1,w_2=qv_2\), the actual basis change is
\(\operatorname{diag}(1,q)\), and
\[
\nabla_\delta w_1=w_2,\qquad
\nabla_\delta w_2=w_2-bw_1.
\]
Write \(\operatorname{ord}_q(b)=-k<0\), and set
\[
\nu(fw_1+gw_2)=
\min\{\operatorname{ord}_qf,\operatorname{ord}_qg-k/2\},
\quad\operatorname{ord}_q0=+\infty.
\]
Decompose \(\nabla_\delta=A+D\), where
\[
\begin{aligned}
A(fw_1+gw_2)&=-bgw_1+fw_2,\\
D(fw_1+gw_2)&=\delta(f)w_1+(\delta(g)+g)w_2.
\end{aligned}
\]
The component valuations give
\(\nu(Au)=\nu(u)-k/2\) and \(\nu(Du)\ge\nu(u)\).
Their strict inequality prevents cancellation, so
\(\nu(\nabla_\delta^nu)=\nu(u)-nk/2\).
A finitely generated \(\mathcal O\)-lattice has a lower bound for
\(\nu\), obtained from any finite set of generators. A nonzero
vector in a stable lattice would violate that bound under iteration.
This proves necessity directly from the lattice definition.
\end{proof}

For an explicit irregular example, \(f(q)=e^{1/q}\) has \(S(f,q)=-1/(2q^4)\). Its reduced equation has solutions \(q e^{1/(2q)}\) and \(q e^{-1/(2q)}\). Direct substitution verifies them, and the first grows faster than every power along the positive real axis. The moderate-growth argument above therefore detects its irregularity.

\section{Affine charts, logarithmic derivatives and tensor powers}
\label{dc:sec-local}

If one knows the Schwarzian of an integral of a differential,
can one recover the differential? Already on a disk, \(dt\)
and \(d(1/t)\), away from \(0\), give the same answer.
On a compact surface, among holomorphic differentials of the
same positive degree the only ambiguity is a constant factor.
For meromorphic ones there is an exact test by periods
(\S\ref{dc:sec-holonomy}).

Grothendieck approaches this comparison by changing the group
that acts on the target \citep[scans~75--78, 80--82, 84]{GrothCote93}.
We first follow those changes. Write \(K=\Omega^1_X\) on a
Riemann surface \(X\), \(L^\times\) for the sheaf of frames of
a line bundle \(L\), and \(\mathcal E,\mathcal E^*\) for the
sheaves of locally univalent maps into \(\mathbf C,\mathbf C^*\).
All quotients below are sheaf quotients. The parameters of
the transformations are locally constant.

\subsection{Which differences measure the orbits?}
\label{dc:sub-orbit}

Translations give two answers on two domains. Local integration
identifies \(\mathcal O_X/\mathbf C\) with \(K\), by \(f\mapsto df\).
For a fixed \(f\), one can prescribe \(dg-df\) and one value
of \(g\) freely. For charts, prescribing \(-df\) would make
\(g\) constant. Here one has instead
\[
  \mathcal E/\mathbf C \simeq K^\times,\qquad
  A_1(f,g)=dg/df\in\mathcal O_X^\times.
\]
Every unit \(u\) occurs locally by integrating \(u\,df\). The
identity \(A_1(f,g)A_1(g,h)=A_1(f,h)\) describes change of
frame. This accounts for the change of operation between
scans~75 and~76 \citep[SC37--SC43]{IVPro93}
\citep[D18-2017 and P93-06]{IVDossier93}.

For homotheties, logarithmic differentiation gives
\(\mathcal O_X^\times/\mathbf C^*\simeq K\). Restricting to
\(\mathcal E^*\) gives \(K^\times\). Indeed, \(d\log g=\eta\)
has local solutions \(g=C\exp\int\eta\) with \(C\ne0\), and
\(g\) is a chart exactly where \(\eta\) is a frame. Thus
\begin{equation}\label{dc:eq-ratio}
 B(f,g)=\frac{d\log g}{d\log f}
       =\frac{dg}{df}\frac{f}{g},\qquad
 B(f,g)^2=\frac{A_1(f,g)^2}{(g/f)^2}.
\end{equation}
For \(f=t,\ g=t^2\) near \(t=2\), the first ratio is \(2\).
The multiplier \(g/f\) written on scan~77 gives \(2t^2\).
The ratios on scans~82 and~84 agree with \eqref{dc:eq-ratio}
\citep[SC53, SC97 and SC107--SC109]{IVPro93}. Each ratio,
including its square, obeys the multiplicative identity above.

\paragraph{The exceptional orbit.}\label{dc:par-vector}
What happens if the chart \(g\) may pass through zero?
On scan~77 Grothendieck tests the vector field \(V=g/dg\).
The zero field cannot occur, so for fixed \(f\) one cannot
prescribe \(g/dg-f/df\) arbitrarily. In fact there is an
exact local image. Off its zeros any field
\(V=\varphi(t)\partial_t\) works, by
\(g=C\exp\int dt/\varphi(t)\) as on scan~81. At a zero,
put \(t=0\). Necessarily \(\varphi(0)=0\) and
\(\varphi'(0)=1\), by expanding a chart through zero.
The derivative at a zero is intrinsic. Conversely this condition gives
\[
 \frac{dt}{\varphi(t)}=\frac{dt}{t}+dH,\qquad
 g=Ct e^H
\]
with \(H\) holomorphic. This is a chart near zero and realizes
the field. In both cases the freedom is one nonzero scalar,
fixed by one nonzero value, or by the derivative at a zero.
On a larger domain continuation around a loop multiplies the
solution by the exponential of the period of \(dt/\varphi\).
This explains the preference on scan~77 for a homogeneous target.
The exceptional orbit imposes a condition on the first derivative
of the field. The page proposes no general test for which
actions give a freely prescribable invariant
\citep[SC49--SC54, SC88]{IVPro93}
\citep[C-SA04-211 and MP-SA04-53]{IVDossier93}.

\paragraph{Inversion.}\label{dc:par-invert}
The holomorphic group automorphisms of \(\mathbf C^*\) are
the powers \(1\) and \(-1\). Lifting along the exponential
at \(0\) gives a holomorphic additive map, hence a linear map
preserving \(2\pi i\mathbf Z\) in both directions. Together
with multiplication by a constant they give the transformations
\(g\mapsto Cg^{\pm1}\) on scan~78. The quotient is
\[
 \mathcal E^*/(\mathbf C^*\rtimes\{\pm1\})
   \ \xrightarrow{\ \sim\ }\ (K^2)^\times,\qquad
 g\longmapsto(d\log g)^2.
\]
Take a local square root and integrate as above. Changing its
sign inverts \(g\). Equality of values alone leaves this
ambiguity, as \(e^t,e^{-t}\) at \(0\) show. Matching one
first jet removes it. Given \(f\), every unit occurs locally
as \(B(f,g)^2\) by this construction. These are the existence
and uniqueness qualifications for scan~84.

The different experiment \(h=f+1/f\) on scan~81 takes the
quotient by inversion on the target alone. It vanishes at
\(f=\pm i\) and ramifies at \(f=\pm1\). The inverse equation
is \(f^2-hf+1=0\). If \(h\) is itself a chart then the
two inverse charts exist near a point exactly when
\(h^2-4\ne0\) there. At a zero of the discriminant a
holomorphic root would force \(dh=0\). Thus being nowhere
zero is neither necessary nor sufficient. Even the constant
\(h=2\) forces \(f=1\), while the chart \(h=2+t\) at zero
has no holomorphic lift at all
\citep[SC87]{IVPro93} \citep[C-SA04-223]{IVDossier93}.

\subsection{The sign fixed by a horizontal frame}
\label{dc:sub-sign}

Let \(D_s\) denote the holomorphic connection making the frame
\(s\) of \(L\) horizontal. The Leibniz rule gives
\begin{equation}\label{dc:eq-sign}
 D_s(v)=s\,d(v/s),\qquad D_{us}-D_s=-d\log u .
\end{equation}
Given a connection, solving for a horizontal frame amounts to
integrating one holomorphic form and exponentiating its negative.
Consequently
\[
 L^\times/\mathbf C^*\simeq\operatorname{Conn}(L),\qquad
 \mathcal E/\operatorname{Aff}(\mathbf C)
       \simeq\operatorname{Conn}(K),\quad f\longmapsto D_{df}.
\]
The second statement follows by first dividing out translations.
The difference for \(f,g\) is
\[
 D_{dg}-D_{df}=-d\log A_1(f,g)
     =\left(\frac{f''}{f'}-\frac{g''}{g'}\right)dt .
\]
The positive logarithmic derivative on scans~76, 78 and~82
measures the reversed difference, or the forward difference
on the dual line. For \(g=e^t,\ f=t\) the horizontal condition
gives \(D_{dg}(dt)=-(dt)^2\). Compare the tangent convention
in \citet[Theorem~4.10, (4.3), pp.~15--16]{IVRak96} and the
chart construction of \citet[\S2, pp.~6--7]{IVNST96}.

The end of scan~76 names \(K\) before writing a logarithmic
derivative of a function. For \(\mathcal O_X\) there is the
distinguished frame \(1\), as in the reading of (b) on sheet~75 by Claude Opus~5.5. For \(K\) a
coordinate supplies only a local origin. Indeed, a choice
natural under local biholomorphisms would have constant
coefficient on a disk by translations, then coefficient zero
by dilations. But \(d(t+t^2)\) is not horizontal for \(D_{dt}\)
even near \(0\). See also \citet[SC44--SC48, SC55--SC59,
SC91 and C4]{IVPro93} and
\citet[CL-SA03-1270--1277, MP-SA03-198]{IVDossier93}.

What prevents the local origins of the connection torsor
from agreeing? In horizontal frames \(s_i\) for the respective
local origins, put \(s_j=g_{ij}s_i\). By \eqref{dc:eq-sign},
correcting \(D_{s_i}\) by \(\alpha_i\) gives a global connection
exactly when
\(\alpha_j-\alpha_i=d\log g_{ij}\).
This is also the first obstruction in the relative algebraic
calculation of \S\ref{lco:sub-fixed}. There a second obstruction
can intervene in dimensions above one. Passing from a fixed
line to isomorphism classes in families gives the Picard
question of \S\ref{lco:sub-sheaf}. For the vector extension
in the abelian case see Proposition~\ref{pco:prop-hull}.
These are the successive comparisons suggested by
\citet[SA04-274--275]{IVDossier93}.

\paragraph{Real charts.}\label{dc:par-real}
The regularity proviso on scan~75 matters. For real \(C^3\)
local diffeomorphisms the Schwarzian is continuous. Given a
continuous \(Q\), the reduced equation in
Theorem~\ref{pc:thm-fuchs} has independent \(C^2\) solutions
locally, by existence and uniqueness for a linear system.
Their ratio where the denominator is nonzero is \(C^3\)
since its derivative is \(W/y_2^2\). The same proof gives
smooth or real analytic charts in those categories.
A real exponential takes positive values, with a separate
choice of sign for a unit. Even powers of frames require
positive coefficients in real coordinates
\citep[SC36]{IVPro93} \citep[C-SA04-204]{IVDossier93}.

\subsection{Horizontal tensor powers and projective connections}
\label{tp:sec-tensor-projective}

We now apply the frame construction to \(K^n\). On scan~80
Grothendieck takes a root and integrates it. On scan~82
he makes a frame horizontal and writes down the nonlinear
map \(\gamma\). The two procedures give the same projective
connection, with the factor \(-2\) of
Definition~\ref{pc:def-projective-coefficients}.

\begin{theorem}[Tensor differentials, horizontal connections and their projective image]
\label{tp:thm-tensor-projective}
Let \(X\) be a Riemann surface, let \(K=\Omega_X^1\), and let
\(n\in\mathbb Z\setminus\{0\}\). Every nowhere-zero local section
\(\omega=f(dt)^n\) determines a unique holomorphic connection on \(K\)
whose induced connection on \(K^n\) makes \(\omega\) horizontal.
Writing \(\nabla(dt)=a_t(dt)^2\), this map and its projective image are
\[
\begin{aligned}
 \beta_n(\omega):\quad a_t&=-\frac1n\frac{f'}f,\\
 C_n(\omega)=\gamma\beta_n(\omega)
 &=c_{\mathrm{pr}}(t)\\
 &\quad+\left[-\frac2n\frac{f''}f+
       \frac{2n+1}{n^2}\left(\frac{f'}f\right)^2\right](dt)^2.
\end{aligned}
\]
The map \(\gamma\) has coefficient \(2a_t'+a_t^2\). Its transition
law is \(q_t=(s')^2q_s-2S(s;t)\), where
\(S(s;t)=s'''/s'-\tfrac32(s''/s')^2\).
The local inverse of \(\beta_n\), its fibers, and the coordinate
ambiguities are given by equations~\eqref{tp:eq-beta-inverse},
\eqref{tp:eq-fixed-section} and~\eqref{tp:eq-projective-fiber} below.

For \(\omega_m=f(dt)^m\) and \(\eta_n=g(dt)^n\), the difference
\(G_{m,n}(\omega_m,\eta_n)=C_n(\eta_n)-C_m(\omega_m)\) is the
quadratic differential of~\eqref{tp:eq-Gmn}. It satisfies the additive
cocycle identity~\eqref{tp:eq-cocycle} and is unchanged when either
argument is raised to a nonzero integer power and its degree is
multiplied by that integer. The coefficient
\(-2f''/f+3(f'/f)^2\) agrees with the displayed \(C_n\) coefficient
for every holomorphic unit \(f\) exactly at degree \(n=1\).
\end{theorem}
\sourcecredit{Grothendieck defines the connection attached to a differential,
then computes the tensor powers and their projective difference in
cote~93, scans~76--82 \citep{GrothCote93}.
Compare the reading of sheets~79 and~81 by Claude Opus~5.5,
\citet[SC60--SC67 and C5]{IVPro93} and
\citet[CL-SA03-1278--1281, MP-SA03-199]{IVDossier93}.
See also p.~\pageref{tp:sf-source-tensor}.}

\begin{proof}\leavevmode\phantomsection\label{tp:thm-tensor-projective:proof}
Let $X$ be a Riemann surface and let $K=\Omega_X^1$.  All local primitives
and roots below are taken on a connected coordinate disk small enough to
support a holomorphic logarithm of each specified unit.  For $n\in\mathbb
Z\setminus\{0\}$ we give $K^n$ the tensor-power connection, using the dual
connection for negative powers.

\paragraph{Connections and horizontal tensor powers.}
Write $\nabla(dt)=a_t(dt)^2$.  Under $s=s(t)$, put $h=s'(t)$ and
$u=h'/h$.  The Leibniz rule gives
\begin{equation}
\begin{gathered}
 \nabla(ds)=(h'+ha_t)(dt)^2=a_s(ds)^2,\\
 a_t=h\,a_s-u.
\end{gathered}
\label{tp:eq-connection-change}
\end{equation}
Here and below a coefficient with subscript $s$ is evaluated at $s(t)$
when it occurs in a $t$-formula.  For $\omega=f_t(dt)^n=f_s(ds)^n$,
\begin{equation}
\begin{aligned}
 f_t&=f_s h^n,\\
 \nabla^{(n)}\omega&=(f_t'+na_tf_t)(dt)^{n+1}.
\end{aligned}
\label{tp:eq-tensor-connection}
\end{equation}
The second identity holds for $n=-1$ by differentiating the pairing
$K\otimes K^{-1}\longrightarrow\mathcal O_X$ and then for every integer
by the tensor product rule.  Thus there is exactly one connection making
$\omega$ horizontal:
\begin{equation}
 \beta_n(\omega):\quad a_t=-\frac1n\frac{f_t'}{f_t}.        \label{tp:eq-beta}
\end{equation}
Logarithmic differentiation of $f_t=f_sh^n$ proves \eqref{tp:eq-connection-change} for \eqref{tp:eq-beta}, so this
construction is intrinsic.

Its local inverse is explicit.  Given $a_t$, choose a primitive $A$ of
$a_t$ and put
\begin{equation}
 f_t=C\exp(-nA),\qquad C\in\mathbb C^\times.               \label{tp:eq-beta-inverse}
\end{equation}
Equations \eqref{tp:eq-beta}--\eqref{tp:eq-beta-inverse} are inverse after quotienting the nonvanishing local
sections of $K^n$ by multiplication by nonzero locally constant functions.
Indeed, equality of the two connection coefficients is equivalent to
$(f_t/g_t)'=0$.  On a disconnected open set the multiplier may have a
different value on each connected component; local existence in \eqref{tp:eq-beta-inverse} makes
no assertion about a global primitive or global monodromy.

\paragraph{The projective coefficient.}
Define $\gamma(\nabla)$ in a coordinate by $q_t=2a_t'+a_t^2$.
Differentiating \eqref{tp:eq-connection-change} and using $hu=h'$ yields
\begin{equation}
 \begin{split}
 2a_t'+a_t^2
 &=2h'a_s+2h^2a_s'-2u'+h^2a_s^2-2hu a_s+u^2\\
 &=h^2(2a_s'+a_s^2)-2u'+u^2\\
 &=h^2q_s-2S(s;t),
 \end{split}                                               \label{tp:eq-gamma-change}
\end{equation}
where
\begin{equation}
 S(s;t)=\frac{s'''}{s'}-\frac32\left(\frac{s''}{s'}\right)^2
       =u'-\frac12u^2.                                    \label{tp:eq-schwarzian}
\end{equation}
For completeness these transition rules compose.  For another coordinate
$r=r(s)$, write $v=r''(s)/r'(s)$.  The logarithmic derivative of
$(r\circ s)'$ is $u+h v$.  Therefore
\begin{equation}
 \begin{split}
 S(r\circ s;t)
 &=u'+h'v+h^2v'-\tfrac12(u+hv)^2\\
 &=S(s;t)+h^2S(r;s),
 \end{split}                                               \label{tp:eq-chain}
\end{equation}
since $h'-uh=0$.  Identity \eqref{tp:eq-gamma-change}, together with \eqref{tp:eq-chain}, proves that $\gamma$
is an intrinsic map to projective connections with precisely the stated
normalization.

Substitution of \eqref{tp:eq-beta} into \eqref{tp:eq-gamma-change} gives, without a change of tensor degree,
\begin{equation}
\begin{aligned}
 C_n(f(dt)^n)&=c_{\mathrm{pr}}(t)+q_n(f)(dt)^2,\\
 q_n(f)&=-\frac2n\frac{f''}{f}
           +\frac{2n+1}{n^2}\left(\frac{f'}f\right)^2.
\end{aligned}
\label{tp:eq-Cn}
\end{equation}
Here $c_{\mathrm{pr}}(t)$ is the projective connection supplied by the coordinate $t$. Its coefficient is zero in that coordinate. The coefficient $q_t$ is related to Definition~\ref{pc:def-projective-coefficients} by the mutually inverse affine coordinate maps $q_t=-2Q_t$ and $Q_t=-q_t/2$. Substituting these into the two transition laws proves their compatibility. The difference map is proved explicitly below.

\paragraph{Coordinates and their exact ambiguity.}
Choose a unit $r$ with $r^n=f$ and a primitive $z$ with $z'=r$.
For negative $n$ we obtain $r$ by the same logarithm formula
$r=\exp((\log f)/n)$.  Since $r\ne0$, $z$ is a local coordinate, and
$\omega=(dz)^n$.  Direct substitution gives
\begin{equation}
 a_t=-\frac{z''}{z'},\qquad q_n(f)=-2S(z;t).                \label{tp:eq-adapted}
\end{equation}
For a fixed $\omega$, any other such coordinate $w$ has
$(w'/z')^n=1$.  The quotient is holomorphic with values in the finite set
of $|n|$-th roots of unity, hence is constant.  Integration gives exactly
\begin{equation}
 w=\zeta z+b,\qquad \zeta^n=1,\quad b\in\mathbb C.        \label{tp:eq-fixed-section}
\end{equation}
Conversely every transformation \eqref{tp:eq-fixed-section} preserves $(dz)^n$.  For a fixed
connection $\beta_n(\omega)$, the allowed horizontal sections are
$c\omega$.  Their adapted coordinates are exactly $w=az+b$ with
$a\ne0$: the corresponding section multiplier is $c=a^n$, and every
$c\ne0$ has such a root.  Thus the affine ambiguity follows from the
explicit maps \eqref{tp:eq-beta}, \eqref{tp:eq-beta-inverse}, and \eqref{tp:eq-fixed-section}, with the distinction between a fixed
section and its horizontal connection fully specified.

We can also identify the larger ambiguity after applying $\gamma$.
For local coordinates $z,w$, equality $S(z;t)=S(w;t)$ and \eqref{tp:eq-chain} are
equivalent to $S(w\circ z^{-1};z)=0$.  For $F=w\circ z^{-1}$ and
$v=F''/F'$, this is $v'=v^2/2$.  A zero of a nonzero holomorphic $v$ would have some finite order $j\geq1$; the orders of $v\prime$ and $v^2/2$ would then be $j-1$ and $2j$, contradicting their equality. Thus a zero gives $v=0$ identically on the connected disk by the identity theorem, and hence an affine $F$.  On a disk where $v\ne0$, integration of
$(1/v)'=-1/2$ gives $v=-2/(z+c)$; integrating $F''/F'=v$ then gives
$F=B+A/(z+c)$ with $A\ne0$.  These are precisely the local fractional
linear maps
\begin{equation}
 F(z)=\frac{az+b}{cz+d},\qquad ad-bc\ne0,                 \label{tp:eq-projective-fiber}
\end{equation}
on their regular domains.  Conversely differentiating \eqref{tp:eq-projective-fiber} gives
$S(F;z)=0$.  

\paragraph{Differences, cocycles, and powers.}
For $\omega_m=f(dt)^m$ and $\eta_n=g(dt)^n$ define
$G_{m,n}(\omega_m,\eta_n)=C_n(\eta_n)-C_m(\omega_m)$.
The inhomogeneous terms in \eqref{tp:eq-gamma-change} cancel, so its coefficients satisfy
$G_t=h^2G_s$, which is exactly the transition law for a section of
$K^2$.  Its coefficient is
\begin{equation}
\begin{aligned}
 &-\frac2n\frac{g''}{g}
 +\frac{2n+1}{n^2}\left(\frac{g'}g\right)^2\\
 &\qquad+\frac2m\frac{f''}{f}
 -\frac{2m+1}{m^2}\left(\frac{f'}f\right)^2.
\end{aligned}
\label{tp:eq-Gmn}
\end{equation}
For three nonvanishing tensor differentials $\omega_\ell,\omega_m,
\omega_n$, cancellation of their three projective coefficients proves
\begin{equation}
\begin{aligned}
 G_{\ell,n}(\omega_\ell,\omega_n)
 &=G_{\ell,m}(\omega_\ell,\omega_m)\\
 &\quad+G_{m,n}(\omega_m,\omega_n).
\end{aligned}
\label{tp:eq-cocycle}
\end{equation}
The diagonal is zero and reversal of the arguments changes the sign.
For every nonzero integer $k$,
\begin{equation}
\begin{aligned}
 -\frac1{kn}\frac{(f^k)'}{f^k}&=-\frac1n\frac{f'}f,\\
 \beta_{kn}(\omega_n^k)&=\beta_n(\omega_n),\\
 C_{kn}(\omega_n^k)&=C_n(\omega_n).
\end{aligned}
\label{tp:eq-powers}
\end{equation}
Consequently either argument of \eqref{tp:eq-Gmn} can independently be replaced by a
nonzero integer power, with its degree multiplied by that integer,
without changing the resulting quadratic differential.  All these
identities include negative powers of nonvanishing sections.

\paragraph{Universal exponent and separating examples.}
We determine all $n\ne0$ for which
\begin{equation}
 q_n(f)=-2\frac{f''}{f}+3\left(\frac{f'}f\right)^2         \label{tp:eq-universal-one}
\end{equation}
holds for every holomorphic unit $f$.  On a sufficiently small disk take
$f(t)=1+t^2$.  At $t=0$, \eqref{tp:eq-Cn} equals $-4/n$ and the right side of \eqref{tp:eq-universal-one}
equals $-4$, forcing $n=1$.  Equation \eqref{tp:eq-Cn} verifies \eqref{tp:eq-universal-one} for $n=1$.
Thus \eqref{tp:eq-universal-one} can be retained universally only at degree one; for arbitrary
degree the coefficients must be those of \eqref{tp:eq-Cn}.
Concrete checks record both derivative terms.  For $n=2$ and $f=1+t^2$
the values at zero are $-2$ and $-4$; for $n=2$ and $f=e^t$ they are
$1/4$ and $1$.  The test $f=e^t$ alone leaves $n=-1$ unresolved, but
$f=1+t$ gives at zero $q_{-1}(f)=-1$ and the expression in \eqref{tp:eq-universal-one} equal
to $3$.  Finally, when the two arguments of \eqref{tp:eq-Gmn} are $\omega_m=(dt)^m$
and $\eta_n=g(dt)^n$, its coefficient is exactly $q_n(g)$; interchanging
the arguments negates it.  This fixes both the variable placement and
the sign convention in the difference formula.

The variable placement in \eqref{tp:eq-Gmn} has an especially short
control. Take \(m=n=1\), \(f=e^t\), and \(g=1\). Then
\(C_1(fdt)-c_{\mathrm{pr}}(t)=(dt)^2\) and
\(C_1(gdt)-c_{\mathrm{pr}}(t)=0\), so \(G_{1,1}=-(dt)^2\).
Replacing the final \((f'/f)^2\) in \eqref{tp:eq-Gmn} by
\((g'/g)^2\) instead gives \(2(dt)^2\). This compares the two
written formulas on the same pair of sections.

The exclusion of degree zero has an exact explanation. The induced
connection on \(K^0=\mathcal O_X\) is \(d\), independently of the
connection on \(K\), since differentiating the evaluation pairing
cancels the two connection coefficients. A unit \(f\) is horizontal
exactly when \(df=0\). For a locally constant unit, the fiber of
connections making it horizontal is the whole connection torsor;
for a unit with \(df\ne0\) it is empty. Thus the formula defining
\(\beta_n\) and its uniqueness have exactly the stated nonzero-degree
scope. 
\end{proof}

\subsection{The variables on sheets 79 and 81}
\begin{correction}[The two variables and the degree-one specialization]
\label{tp:sf-source-tensor}
On scan~80, sheet~79, the coefficient subtracted in
\(C_n(\omega_n)-C_m(\omega_m)\) is the one for
\(\omega_m=f(dt)^m\). Its last square is written with
\(g'/g\). With this order of subtraction, \eqref{tp:eq-Gmn}
gives \(-(2m+1)(f'/f)^2/m^2\). The example \(m=n=1\),
\(f=e^t,\ g=1\) above distinguishes the two readings.

On scan~82, sheet~81, the sign in the individual
\(\beta_n\) expression is uncertain in one transcription.
The reading of the tensor formula by Claude Opus~5.5
reports a plus sign there. The arrow on the acting sheaves
and the subsequent substitution both give the minus sign
required by horizontality. The marginal
\(\gamma\beta_1(\omega_1)\) accounts for the third line,
\(-2f''/f+3(f'/f)^2\). This is exactly the specialization
\(n=1\) in \eqref{tp:eq-Cn}
\citep[scans~80 and~82]{GrothCote93}.
\end{correction}

\subsection{Two paths from an integral to a projective chart}
\label{dc:sub-diagram}

There are two ways to pass from a frame \(\eta=ds\) to a
projective chart. Use \(s\) itself, or exponentiate and use
\(e^s\). Going around the left square of
Figure~\ref{dc:fig-ladder} gives precisely the same frame.
Going around the right square changes the projective connection
by the square of that frame.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node (a) at (0,0) {\(\mathcal E\)};
\node (b) at (2.65,0) {\(K^\times\)};
\node (c) at (5.55,0) {\((K^2)^\times\)};
\node (d) at (9.3,0) {\(\operatorname{Conn}(K)\)};
\node (e) at (0,-1.95) {\(\mathcal E^*\)};
\node (f) at (2.65,-1.95) {\(K^\times\)};
\node (g) at (5.55,-1.95) {\((K^2)^\times\)};
\node (h) at (9.3,-1.95) {\(\operatorname{Proj}(X)\)};
\draw[->] (a)--node[above]{\(d\)}(b);
\draw[->] (e)--node[below]{\(d\log\)}(f);
\draw[->] (b)--node[above]{\(\eta\mapsto\eta^2\)}(c);
\draw[->] (f)--node[below]{\(\eta\mapsto\eta^2\)}(g);
\draw[->] (a)--node[left]{\(\exp\)}(e);
\draw[->] (b)--node[right]{\(\mathrm{id}\)}(f);
\draw[->] (c)--node[right]{\(\mathrm{id}\)}(g);
\draw[->] (c)--node[above]{\(\beta_2\)}(d);
\draw[->] (d)--node[right]{\(\gamma\)}(h);
\draw[->] (g)--node[below]{\(\delta\)}(h);
\end{tikzpicture}
\caption{Grothendieck's two rows on scan~82 at degree two.
Here \(\operatorname{Proj}(X)\) denotes the sheaf of projective
connections. Starting at \(\psi\) in the rightmost square,
the lower path minus the upper path is \(\psi\), by
Proposition~\ref{pc:prop-exponential}.}
\label{dc:fig-ladder}
\end{figure}

Indeed \(d\log(e^s)=ds\) and
\(\exp(\pm s+b)=e^b(e^s)^{\pm1}\). For
\(\psi=(ds)^2\) one has \(C_2(\psi)=c_s\), and hence
\begin{equation}\label{dc:eq-delta}
 \delta(\psi)=c_{e^s}=C_2(\psi)+\psi .
\end{equation}
The ambiguity \(\pm s+b\) disappears on passage to
projective charts. Every local multiplicative chart has
a local logarithm, so this computes the full bottom row.
In a coordinate \(t\), subtracting \(c_t\) and taking the
coefficient of \((dt)^2\) gives
\[
\begin{aligned}
 \delta(f(dt)^2)&:\quad
 f-\frac{f''}{f}+\frac54\left(\frac{f'}{f}\right)^2,\\
 \delta((fdt)^2)&:\quad
 f^2-2\frac{f''}{f}+3\left(\frac{f'}{f}\right)^2.
\end{aligned}
\]
The two occurrences of \(f\) describe different inputs.
For the first line the factor of \(f''/f\) follows by setting
\(n=2\) in \eqref{tp:eq-Cn}, resolving a doubtful reading
in the margin \citep[SC105--SC106]{IVPro93}.

\paragraph{Actions on the two rows.}\label{dc:par-action}
For any nonzero degree \(n\), replacing the square in the
top row by the \(n\)-th power divides \(\mathcal E\) by
translations and multiplication by \(\mu_{|n|}\), by
\eqref{tp:eq-fixed-section}. The image consists of frames.
The difference for \(f,g\) is \(A_n=A_1^n\). On the acting
sheaves the maps up to \(\operatorname{Conn}(K)\) are
\[
 \mathcal O_X^\times \xrightarrow{u\mapsto u^n}
 \mathcal O_X^\times \xrightarrow{u\mapsto -d\log u/n} K .
\]
This sign is also fixed by \eqref{dc:eq-sign}. The power
zero has kernel all of \(\mathbf C^*\) on the constant
multipliers, so the corresponding quotient by the affine
group makes sense. Taking \((df)^0=1\) itself loses all
the information. The second diagram on scan~82 makes the
frame restriction explicit. The position of the \(n=0\)
indication in the first is less clear. It cannot authorize
division by \(n\) in the formula above
\citep[SC92--SC93]{IVPro93} \citep[C-SA04-224]{IVDossier93}.

For the next arrow, write \(D(dt)=a(dt)^2\) and \(\eta=b\,dt\).
Subtracting the two coefficients \(2a'+a^2\) gives
\begin{equation}\label{dc:eq-variation}
 \gamma(D+\eta)-\gamma(D)
    =(2b'+2ab+b^2)(dt)^2=2D\eta+\eta^2.
\end{equation}
Thus a single homomorphism on the acting groups cannot
describe this change. Even the bottom arrow has, for a
constant multiplier \(u\ne0\),
\(\delta(u\psi)-\delta(\psi)=(u-1)\psi\), which depends
on \(\psi\). For any unit \(u\) the general formula adds
\(2D\xi+\xi^2\) to this last difference, where
\(D=\beta_2(\psi)\) and \(\xi=-d\log u/2\).
This gives a meaning to the unlabeled arrow on scan~82, with
its dependence on the starting point explicit. Compare the reading of sheets~77--81 by Claude Opus~5.5 and the two studies
by GPT-6 Astra
\citep[SC90--SC104, C5]{IVPro93}
\citep[CL-SA03-1290--1294]{IVDossier93}.

\paragraph{Comparing different powers.}\label{dc:par-scale}
The zero subscript in the inserted formula on scan~80
can mark a coordinate argument. Put \(C_0(s)=c_s\).
Then \(G_{m,0}(\omega_m,s)=G_{m,n}(\omega_m,(ds)^n)\) and
\[
 G_{0,0}(f,g)=c_g-c_f=-2S(g;f)(df)^2 .
\]
This last tensor factor is needed when \(f\) is the independent
variable in the first projective expression on scan~82.
The chain rule gives the next expression there in \(t\).
Translations, dilations by units and inversion preserve the
charts' projective classes where defined. In the relative
form of Theorem~\ref{pc:thm-hasse} the parameters may be
pulled back from the base.

Here is one precise interpretation of the common multiple
on scan~80. Work over \(\mathbf C\), and let \(m,n\ne0\),
\(r=m\alpha=n\beta\ne0\). A scalar multiple of a torsor
point denotes its image in the pushout by that scalar, as
in Theorem~\ref{pc:thm-hasse}. With the denominator \(12\)
in the two expanded lines, take \(c'_n=(n^2/12)C_n\).
Both \(\alpha^2 c'_m\) and \(\beta^2 c'_n\) then belong to
the pushout by \(r^2/12\). In the order of subtraction there,
\[
 \alpha^2c'_m(\omega_m)-\beta^2c'_n(\eta_n)
        =-\frac{r^2}{12}G_{m,n}(\omega_m,\eta_n)\in K^2 .
\]
One can subtract in any local origin since the two shifts
of origin cancel. The result belongs to the acting sheaf.
The denominator in the preliminary margin is struck through.
Omitting it throughout would multiply this answer by \(12\).
Neither calculation presumes an integral division by \(12\)
\citep[SC60--SC70]{IVPro93}.

\paragraph{The question at the foot of sheet 79.}\label{dc:par-power}
Equal differentials give translations over \(\mathbf C\).
For \(f,g\in\mathcal E^*\), suppose \(d\log f=c\,d\log g\)
with \(c\) constant. Choose a logarithm \(s\) of \(g\).
Then \(c\ne0\), \(f=C\exp(cs)\) locally, and
\begin{equation}\label{dc:eq-power}
 c_f-c_g=(c^2-1)(d\log g)^2 .
\end{equation}
Indeed \(s\) and \(cs\) are affinely related, so
\eqref{dc:eq-delta} computes both sides. A global branch
of the power defined by continuation exists precisely when
\(c\int d\log g\) lies in \(2\pi i\mathbf Z\) around every loop.
For example \(f=t^2,\ g=t\) away from zero give
\(c_f-c_g=3(dt/t)^2\)
\citep[SC73]{IVPro93} \citep[C-SA04-219 and MP-SA04-54]{IVDossier93}.
The projective classes coincide exactly for \(c=\pm1\).
Equality of the squared logarithmic forms forces one of
these signs on each connected domain.
For the unfinished product of differences on that sheet,
vanishing identically on a connected domain forces one factor
to vanish identically, by analytic continuation. The converse
test for equality of projective classes would fail already for
\(f=2t+1,\ g=t\) near \(1\). This only tests a possible use
of the product \citep[SC71--SC74]{IVPro93}. In characteristics
two and three even \(df=dg\) need not give equal \emph{divided}
coefficients, as \(t,t+t^p\) show in Theorem~\ref{pc:thm-hasse}.

\section{Recovering a differential from its projective connection}
\label{dc:sec-holonomy}

\subsection{The choice of infinity}
\label{dc:sub-infinity}

In the theory of Abelian differentials, Kokotov and Korotkin
use the Schwarzian of the integral of a form \(v\)
\citep[p.~44, before (2.11)]{IVKK96}. For \(n\)-differentials,
Korotkin, Sauvaget and Zograf use \(v\) on the cover on
which the root exists \citep[(3.10) and the discussion
following Theorem~3.5, p.~14]{IVKSZ96}. This gives exactly
\(Q\) in \eqref{tp:eq-adapted}, with \(q=-2Q\). Changing the
branch of the root multiplies \(v\) by a constant and leaves
\(Q\) alone. We ask how much information is lost by passing
from \(v^n\) to \(Q\).

At the affine stage there is a precise answer. A nonzero
meromorphic \(n\)-differential up to scale corresponds to
a meromorphic tangent connection with at most simple poles
and holonomy in \(\mu_n\)
\citep[Theorems~4.10 and~1.2, (4.3)--(4.7),
pp.~15--17]{IVRak96}. Indeed the dual of \(\beta_n\)
has local form \(d\log f/n\) for \(\omega=f(dt)^n\).
Conversely, a horizontal cotangent frame on a simply
connected region off the poles has single-valued \(n\)-th
power on continuation. At a pole with tangent residue \(r\)
it has the form \(t^r u(t)\,dt\), with \(u\) a holomorphic
unit, by integrating the regular part. The multiplier
condition gives \(nr\in\mathbf Z\). Two such horizontal
powers differ by a constant factor. The parallel form and
its integral are the two directions of the affine chart
construction in \citet[Theorem~2.6, proof,
pp.~12--13]{IVAff96}.

Projectivizing forgets which point of the target was infinity.
Faraco and Gupta use a global fixed point to put monodromy
into the affine group in their realization problem
\citep[pp.~552, 556 and 566]{IVFG96}.
Here the surface and the projective connection are both given.
Even if the monodromy fixes infinity, a developing map can
pass through it. The permission to have poles in the
differential is essential.

\begin{theorem}[Projective fibers of meromorphic differentials]
\label{dc:thm-fiber}
Let \(X\) be a connected compact Riemann surface, \(n\ge1\),
and \(c\) a meromorphic projective connection. Write
\(U=X\setminus\{\text{poles of }c\}\).
Fix a developing map \(F:\widetilde U\to\mathbf P^1\)
with holonomy group \(H\) for \(c|_U\).
A nonzero meromorphic \(n\)-differential \(\omega\) with
\(C_n(\omega)=c\) exists exactly when
\begin{enumerate}
\item the poles of \(c\) have order at most two, and
\item \(H\) fixes a point \(P\) such that, in an affine
coordinate with \(P\) at infinity, every element has
linear part in \(\mu_n\).
\end{enumerate}
Assume the pole bound in (1). For each point in (2) choose
a projectivity \(M_P\) sending it
to infinity. The rule
\begin{equation}\label{dc:eq-infinity}
 P\longmapsto [(d(M_P\circ F))^n]
\end{equation}
is a bijection from the qualifying points onto the fiber
modulo nonzero constant factors. A nonempty fiber consists of
one point, two points or a projective line.
\end{theorem}

\begin{proof}
A developing map is obtained by continuing a local solution
of \(S(F;t)=Q_t\), where \(c-c_t=-2Q_t(dt)^2\).
Use the reduced equation of Theorem~\ref{pc:thm-fuchs}
on each disk. Ratios on overlaps differ by constant
projectivities by \eqref{tp:eq-projective-fiber}. This
constructs \(F\) up to one projectivity and conjugates
\(H\) accordingly. See \citet[\S\S3.1--3.2,
pp.~8--9]{IVDumas93}.

Suppose first that \(\omega\) is given. By \eqref{tp:eq-Cn}
the only possible poles are at its divisor and they have
order at most two. Off the divisor integrate a root of
\(\omega\). Its continuations differ by
\(z\mapsto\zeta z+b\) with \(\zeta^n=1\), by
\eqref{tp:eq-fixed-section}. The resulting chart is a
projective transform of \(F\) there. Every loop in \(U\)
can be perturbed off the finitely many remaining divisor
points, so this gives the required fixed point for all
of \(H\).

Conversely, write \(z=M_P\circ F\). The affine transition
maps make \((dz)^n\) single valued on \(U\). At a point
where \(z=\infty\), \(1/z\) is a local coordinate, so this
differential has a pole of order \(2n\). Everywhere else
on \(U\) it is a frame.

At a puncture use a parameter \(t\), and write
\(z=y_1/y_2\) on a sector as in Theorem~\ref{pc:thm-fuchs}.
Since continuation around the puncture sends \(z\) to
\(az+b\), it sends \(y_2\) to a scalar multiple of itself.
This follows by taking the lower row of the monodromy
matrix in this basis. The pole bound gives moderate growth.
The eigenline argument in that theorem therefore gives
\(y_2=t^\lambda u(t)\) with \(u(0)\ne0\) holomorphic,
after absorbing an integral order into \(\lambda\).
Consequently
\begin{equation}\label{dc:eq-order}
 dz=W t^{-2\lambda}u(t)^{-2}\,dt,\qquad
 a=e^{-4\pi i\lambda},\qquad
 m=-2n\lambda\in\mathbf Z,
\end{equation}
where the last assertion uses \(a^n=1\).
Thus the differential extends with order \(m\). Formula
\eqref{tp:eq-adapted} gives \(C_n((dz)^n)=c\) by meromorphic
continuation.

Changing \(M_P\) with \(P\) fixed changes \(z\) affinely,
hence only scales the differential. Changing \(P\) replaces
\(z\) by \((Az+B)/(Cz+D)\) with \(C\ne0\).
The ratio of the two tensors is
\((AD-BC)^n/(Cz+D)^{2n}\), which is nonconstant.
The first construction recovered every tensor, proving
bijectivity.

Finally choose any qualifying infinity. The kernel of the
linear part on \(H\) consists of translations. A nonzero
translation fixes infinity alone. Otherwise \(H\) injects
into \(\mu_n\). A nontrivial such group is cyclic with a
second common fixed point, the finite fixed point of a
generator. Interchanging the two points inverts the
multipliers, so both qualify. If \(H=1\) every point qualifies.
\end{proof}

\subsection{What the orders and residues decide}
\label{dc:sub-poles}

For \(m=\operatorname{ord}_x\omega\) and \(r=m/n\),
\eqref{tp:eq-beta} gives \(a_t=-r/t+\text{holomorphic}\).
The coefficient \(q_t\) of \(c-c_t\) therefore satisfies
\begin{equation}\label{dc:eq-leading}
 [t^{-2}]q_t=r(r+2)=(1+r)^2-1 .
\end{equation}
If \(A=[t^{-2}]Q_t\), this says \(1-2A=(1+r)^2\).
It matches the exponent \(\pm2\pi i\sqrt{1-2A}\) of
\citet[Definition~2.14, (6), p.~4796]{IVProj96}.
The two possible orders \(m\) and \(-2n-m\) reflect the
choice of exponent. A common fixed point is a global
condition on that choice.

Here is the remaining local distinction. Write a root
as \(v=t^r u(t)\,dt\) with \(u\) a unit. If \(r\notin\mathbf Z\),
integrate its convergent series termwise. Every denominator
\(r+j+1\), \(j\ge0\), is nonzero and the primitive, up to a
constant, has multiplier \(e^{2\pi i r}\). For integral \(r\)
the only possible logarithm has coefficient
\(\operatorname{Res}_x v\). The translation around the
puncture is \(2\pi i\operatorname{Res}_x v\).
In particular \(m=-n\) forces a logarithm. When
\(m=-2n\), writing \(u=u_0+u_1t+\cdots\) gives
\[
 a_t=2/t-u'/u,\qquad [t^{-1}]q_t=-4u_1/u_0 .
\]
There is a simple pole precisely when the translation is
nonzero. Otherwise even that pole disappears. For example
\(v=t^{-2}dt\) and \(v=(t^{-2}+t^{-1})dt\) distinguish the
two cases. Compare the power and logarithmic forms in
\citet[\S4.1.1, pp.~4812--4813]{IVProj96}. For a pole with
\(r\) a negative integer the branch-independent number is
\((\operatorname{Res}_x v)^n\), the \(n\)-residue of
\citet[Proposition~3.1, pp.~17--18]{IVBC96}.

Local solvability everywhere need not give a global solution.
For genus \(g\ge2\), Gunning's obstruction to affine
holonomy already rules out every holomorphic projective
connection as a possible image. In the proof given by
Loray and Mar\'{\i}n P\'erez \citep[Theorem~1.1,
pp.~227--228]{IVLM96}, divide a nonzero holomorphic form
by \(dF\) in an affine target. The quotient transforms by
constant factors. Its logarithmic derivative descends and
has only positive residues at the zeros of the form and
the poles of \(F\), counted with multiplicity. Since the
form has zeros, this contradicts the residue theorem.
In our finite multiplier case one sees the obstruction
directly. Indeed
\eqref{dc:eq-leading} would allow only the orders \(0,-2n\),
whereas \(\deg K^n=n(2g-2)>0\). Each disk admits the
solution \((dF)^n\) after placing infinity away from the image
of a smaller disk.

\subsection{A period test on the root cover}
\label{dc:sub-period}

When a tensor \(\omega\) is given, one need not solve a
second-order equation to count the other tensors in its
fiber. Over the complement \(Y\) of its divisor, take the
cover of all \(n\)-th roots and choose one connected
component. Complete it at the punctures to obtain
\(\pi:\widehat X\to X\), with root \(v\) satisfying
\(v^n=\pi^*\omega\). Here and below a period means the
integral of \(v\) on a closed loop over \(Y\). This allows
small loops around punctures.

For the construction see \citet[\S2.1, (2.3) and
Proposition~2.4, pp.~9--10]{IVBC96}. Locally at an order
\(m\), making the substitution \(t=s^e\) for
\(e=n/\gcd(n,m)\) kills exactly the local root monodromy.
The pullback of a root is a unit times
\(s^{em/n+e-1}ds\), so it extends meromorphically. A
different component changes the root by a constant root of
unity under the corresponding isomorphism.

\begin{proposition}[Counting the fiber]\label{dc:prop-period}
A nonzero period gives a single class. If every period
vanishes, the fiber consists of two classes when
\(\deg\pi>1\), and is a projective line when \(\deg\pi=1\).
\end{proposition}
\begin{proof}
Use the integral of a chosen root as the affine coordinate.
A loop on \(Y\) gives a translation exactly when it returns
the chosen root to itself, hence exactly when it lifts to a
closed loop on the component. Its translation is that
period. Conversely every such period occurs. As in the
proof of Theorem~\ref{dc:thm-fiber}, removing extra points
from \(U\) does not change the image of monodromy. The
number of branches reached from one root is the order of
the linear image, namely \(\deg\pi\). Now apply the last
paragraph of that proof.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node (a) at (0,0) {\(\displaystyle v,\quad v^n=\pi^*\omega\)};
\node (b) at (-3.15,-1.55) {a translation \(z\mapsto z+b,\ b\ne0\)};
\node (c) at (2.8,-1.55) {\(v=dh\)};
\node (d) at (-3.15,-3.3) {\(\{\infty\}\)};
\node (e) at (1.05,-3.3) {\(\{0,\infty\}\)};
\node (f) at (4.65,-3.3) {\(\mathbf P^1\)};
\draw[->] (a)--node[above left]{some period \(b\ne0\)}(b);
\draw[->] (a)--node[above right]{all periods zero}(c);
\draw[->] (b)--node[right]{fixed points}(d);
\draw[->] (c)--node[left]{\(\deg\pi>1\)}(e);
\draw[->] (c)--node[right]{\(\deg\pi=1\)}(f);
\end{tikzpicture}
\caption{Choices of infinity in Proposition~\ref{dc:prop-period}.
In the middle case the origin of the primitive \(h\) is
chosen at the finite fixed point. Each point in the bottom
row gives one class by \eqref{dc:eq-infinity}.}
\label{dc:fig-period}
\end{figure}

Indeed vanishing periods give a single-valued primitive
on the punctured component. All residues vanish, so Laurent
integration extends it meromorphically across the punctures.
Conversely an exact meromorphic form has zero periods
\citep[\S8, p.~53]{IVCF96}. If \(\omega\) is holomorphic,
the order formula on the cover makes \(v\) holomorphic.
Its primitive would be a global holomorphic function on a
compact connected surface, hence constant. This contradicts
\(v\ne0\).

\begin{corollary}[Comparing holomorphic tensors]\label{dc:cor-hol}
For nonzero holomorphic tensors \(\omega_m,\eta_n\) of
positive degrees \(m,n\) on \(X\), put \(d=\gcd(m,n)\). Then
\[
 G_{m,n}(\omega_m,\eta_n)=0
 \quad\Longleftrightarrow\quad
 \omega_m^{n/d}=C\,\eta_n^{m/d}
 \quad\text{for some }C\in\mathbf C^* .
\]
\end{corollary}
\begin{proof}
Raise to the common degree \(mn/d\).
Equation~\eqref{tp:eq-powers} leaves the projective
connections unchanged. At that degree the preceding
argument gives uniqueness up to scale, and scaling leaves
\eqref{tp:eq-Cn} unchanged.
\end{proof}

\paragraph{All the alternatives on the sphere.}\label{dc:par-sphere}
Take the Euler equation \(t^2y''+Cy=0\) with
\(C=(1-a^2)/4\). For real \(a\ne0\) its powers have
exponents \((1\pm a)/2\). Their ratio \(z=t^a\) develops
the structure on \(\mathbf C^*\), with \(q_t=(a^2-1)/t^2\).
Compare \citet[Theorem~4.6, pp.~30--31]{IVGary96} for this
calculation and its logarithmic limit.
If \(na\notin\mathbf Z\), neither fixed point qualifies,
since the multipliers are \(e^{\pm 2\pi i a}\). If
\(na\in\mathbf Z\) and \(a\notin\mathbf Z\), the two
classes have representatives
\[
 t^{n(a-1)}(dt)^n,\qquad t^{n(-a-1)}(dt)^n .
\]
For \(a\in\mathbf Z\) the holonomy is trivial. In particular,
for \(a=1\) the fiber consists of \((dt)^n\) and
\((dt)^n/(t-b)^{2n}\), \(b\in\mathbf C\), up to constants.
Finally \(z=\log t\) gives \(q_t=-1/t^2\) and the unique
class \([(dt/t)^n]\). The examples with \(a=1\) also
give distinct holomorphic classes on any disk missing
\(b\) and infinity. This is where compactness entered
Corollary~\ref{dc:cor-hol}. Negative meromorphic degrees
reduce to positive ones by taking reciprocals in
\eqref{tp:eq-powers}.

\paragraph{Why a second period matters.}\label{dc:par-torus}
On the torus \(\mathbf C/(\mathbf Z+\tau\mathbf Z)\),
\(\operatorname{Im}\tau>0\), the holomorphic projective
coefficient in the flat coordinate \(x\) is constant by
compactness. Thus the developing map is \(x\) or
\(e^{ax}\) with \(a\ne0\), up to a projectivity.
This is the classification in
\citet[Examples~1.6--1.7, pp.~227--229]{IVLM96}.
In the exponential case the multipliers are \(e^a\) and
\(e^{a\tau}\). For \(\tau=2\pi i\) these are exactly
the two continuations of the Euler example after quotienting
by \(t\mapsto et\) and setting \(t=e^x\)
\citep[Proposition~4.10 and Theorem~4.11, pp.~33--34]{IVGary96}.
The two multipliers cannot both lie in \(\mu_n\), since
then \(na,na\tau\in2\pi i\mathbf Z\) and their ratio would
be real. Only the translation structure survives, with
the unique class \([(dx)^n]\).

\subsection{Which bundle accounts for the dimension on sheet 80?}
\label{dc:sub-split}

On a draft sheet among the calculations with charts,
Grothendieck writes down a matrix of differentials and the
numbers \(g+1,\ 3g-3,\ 4g-2\)
\citep[scan~81]{GrothCote93}. There is a reason to check
the splitting before using those numbers. With a first jet
extension as in \S\ref{pr:sub-jets} the same diagonal and
off-diagonal bundles can occur as graded pieces, and one
dimension is lost.

Work on a smooth connected projective complex curve of
genus \(g\ge2\). Put \(T=K^{-1}\). For the displayed
\(E=T\oplus\mathcal O_X\) we have
\[
 \operatorname{End}E=
 \begin{pmatrix}\mathcal O_X&T\\K&\mathcal O_X\end{pmatrix},
 \qquad
 (\operatorname{End} E)\otimes K=
 \begin{pmatrix} K&\mathcal O_X\\K^2&K\end{pmatrix}.
\]
Trace zero replaces the lower diagonal entry by the negative
of the upper one. Thus \(g+1\) sections in \(K\oplus\mathcal O_X\)
and \(3g-3\) in \(K^2\) give \(4g-2\). Here and below we use
Riemann--Roch and duality \citep[Tag~0B5B, Lemma~53.5.2]{Stacks},
with the complex comparison of \citet[\S12, Theorems~1--2,
p.~19]{IVSerre94}. This reading of the count is conditional,
as in \citet[SC82--SC86 and C11]{IVPro93}. It uses
\(\Omega^j=K^{\otimes j}\) in the matrix. The isolated
equality involving \(\Omega^1\) and a square on the same
sheet would need a separate convention.

\begin{proposition}[Effect of the extension]\label{dc:prop-extension}
For a nonsplit extension
\(0\to\mathcal O_X\to E\to T\to0\), including \(E=J^1T\),
one has
\[
 h^0(X,\operatorname{End}_0 E\otimes K)=4g-3 .
\]
\end{proposition}
\begin{proof}
Biswas, Dumitrescu and Gupta analyze the endomorphisms
of \(J^1Q\) in proving their Proposition~6.1
\citep[(17)--(19), p.~2312, and (38)--(39),
pp.~2319--2320]{IVBDG96}. There \(Q^2=T(S)\) has
\(\deg Q\ne0\). We need their subbundle argument for
a general nonsplit extension with the two factors above.

Every endomorphism preserves \(\mathcal O_X\) since
\(H^0(T)=0\). Its two diagonal entries are constants.
If distinct, subtracting the first scalar and dividing
by their difference gives an endomorphism killing the
subline and inducing the identity on the quotient.
It factors through a splitting. Thus the entries agree,
and trace zero forces both to vanish. What remains is
an arbitrary map \(T\to\mathcal O_X\), giving
\(h^0(\operatorname{End}_0 E)=g\). The trace pairing on
trace-free matrices is perfect over \(\mathbf C\).
Duality and Riemann--Roch applied to this rank three
bundle of degree zero give
\(h^0(\operatorname{End}_0 E\otimes K)=3g-3+g\).

Finally a splitting of \(J^1T\to T\), subtracted from the
first jet, would give a holomorphic connection on \(T\).
In a nonzero meromorphic frame its connection form has
residue equal to the order of the frame at each point.
The sum of residues is zero whereas the orders sum to
\(2-2g\). This excludes a splitting. The same calculation
applies to the first jet of any line of nonzero degree,
including \(K\) in Proposition~\ref{pr:prop-scalar},
after twisting the extension to identify its subline with
\(\mathcal O_X\).
\end{proof}

The count measures sections of an endomorphism bundle.
Fixing the restricted operator in \S\ref{pr:sub-jets}
leaves only the \(K^2\) term as differences of lifts.

\paragraph{The path construction on the same sheet.}
\label{dc:par-transport}
Given a left action of \(\pi_1(X,x)\) on a fiber \(A\),
let \(P(x,y)\) be the right torsor of path classes from
\(x\) to \(y\), acting by precomposition. Then
\[
 B_y=(P(x,y)\times A)/((c\lambda,\xi)\sim(c,\lambda\xi))
\]
has a trivialization by any choice of \(c\). On simply
connected disks one extends \(c\) by paths inside the disk.
The change between such choices is locally constant in
\(\pi_1(X,x)\). This constructs a bundle with real analytic
transition maps if \(A\) and the action are real analytic.
It gives no map to a second bundle without further data.

In particular the draft does not identify the needed
action on the hatted tangent object or finish the product
involving the conjugate cover. The comparison between
\(\Sigma(x)\) and \(\widehat T_X\), and the three downward
arrows out of \(U(x), B(x), V(x)\) toward \(D_X,\widehat T_X,D'_X\),
bear separate questions about real analyticity. None follows
from the block decomposition
\citep[C-SA04-221]{IVDossier93}. The scope of the diagonal
strokes on the page remains uncertain. Compare
the reading of sheet~80 by Claude Opus~5.5,
\citet[SC75--SC81 and SC89]{IVPro93} and
\citet[CL-SA03-1285--1289, MP-SA03-200--201]{IVDossier93}.

\section{Where horizontal sections meet the marking}
\label{rc:sec-sections}

A horizontal section chooses a point at infinity in every
projective fiber, compatibly with transport. What happens when
the moving point of the curve itself reaches that infinity?
One sees a pole in the affine connection, even if the projective
connection is regular. Grothendieck asks which poles are possible
and proposes testing the second jet at the intersection
\citep[scans~96--100 and~107]{GrothCote93}. We shall do this
on the intersection scheme itself, so the test works also when
a pole moves infinitesimally. Then we ask which connections
admit any horizontal section at all.

\subsection{The Miura transformation in the two charts}
\label{rc:sub-miura}

In the language of opers one keeps two reductions to a Borel
subgroup. For \(\mathrm{PGL}_2\) these are sections of a
projective line. The oper section \(\sigma\) is transverse to
the connection. The additional section \(\tau\) is horizontal.
Together they give a \emph{Miura oper}, generic where the two
points are distinct. There the two stabilizers intersect in
a torus. In frames adapted to the two flags the connection
preserves the second flag, and transversality normalizes the
opposite simple root entry. The remaining diagonal part
gives a torus connection. Conversely one adds the normalized
root entry to that connection. Forgetting the horizontal
flag gives the Miura transformation. See
\citet[\S2.4, Lemmas~2.5--2.7 and Proposition~2.8,
pp.~15--18]{IVFrenkel97}. For the relative logarithmic
version compare \citet[Definition~3.3.1 and Propositions~3.4.3
and~3.5.1, pp.~29--32]{IVMiura97}. For \(\mathrm{PGL}_2\)
the hypotheses there include characteristic zero and
\(p>2\) \citep[\S2.1, p.~15]{IVMiura97}. We work without
logarithmic points and impose no vanishing of \(p\)-curvature.

Use the bundle \(P=\mathbf P(V)\) and normalization of
Theorem~\ref{pr:thm-third} on a smooth relative curve \(X/S\).
Keep the second neighborhood identification in all characteristics.
Write \(x\) for an \'{e}tale parameter, a prime for \(d/dx\), and
\(\omega=\Omega^1_{X/S}\). Recall the two descriptions of a
kernel line
\[
  \delta+zv,\qquad r\delta+v,\qquad r=1/z .
\]
The marking is \(z=0\). By \eqref{pr:eq-riccati}, horizontality
for the normalized connection with entry \(q_x\,dx\) reads
\begin{equation}\label{rc:eq-two}
 z'=-1+q_xz^2,\qquad r'=r^2-q_x.
\end{equation}
Thus a section disjoint from \(\sigma\) determines the connection
uniquely. Indeed \(q_x=r^2-r'\) gives it locally. Uniqueness
glues these choices since the normalized class is intrinsic.
For the operator on a local scalar component this is precisely
\[
 \partial_x^2-q_x=(\partial_x-r)(\partial_x+r)
\]
as in \citet[\S2.5, (2.20) and the rank two example,
p.~19]{IVFrenkel97}. A solution of \(Y'=-rY\) has
\(Y''=q_xY\) and gives the horizontal vector \((-Y',Y)\).
One can use the line without being able to solve for such
a nonvanishing vector over the given base.

Here is another way to check the criterion on scan~96.
In a frame adapted to both sections, \(\tau\) has kernel
generated by \(v\). In the three columns of
Proposition~\ref{pr:prop-adjacent}, the image of \(f\) always
lies in the span of \(h,f\) with form coefficients. The image
of \(h\) lies there precisely when \(a_2=0\), the
condition on \(v\). The middle component of \(\nabla f\)
tests \(2a_2\) only. With the restricted operator on the
first line fixed, \(a_2\) is the one free entry.
This gives the uniqueness for a \emph{given} splitting
in \citet[A05]{IVPro93b}
\citep[D18-2020]{IVDossier93}. It neither provides a global
splitting nor makes the map from splittings injective.
On a punctured line \(r=0\) and \(r=-1/x\) both give \(q_x=0\).

\paragraph{The operator and its symbol.}\label{rc:par-symbol}
To read scans~97--101 assume now that \(2\) is invertible.
In \(W=J^1\omega\otimes\omega^{-1}\) use the frame
\(\delta_*=(dx)^2/dx,\ v_*=j^1(dx)/dx\), with the first
numerator in the symbol line. Under \(y=y(x)\) put
\(u=y'\), \(b=D_x^{[2]}y\), \(w=b/u\).
The changes are
\[
 \delta_{*,y}=u\delta_{*,x},\qquad
 v_{*,y}=v_{*,x}+2w\delta_{*,x}
\]
by \(u'=2b\). Thus \(\delta\mapsto2\delta_*,\ v\mapsto v_*\)
identifies \(V\) with \(W\). This is the kernel convention
of \S\ref{pr:sub-motion}. In the wedge description
\(\delta\) maps to \(-e\), accounting for the sign in
Proposition~\ref{pr:prop-scalar}.

A section now amounts to an invertible quotient
\(\gamma:J^1\omega\twoheadrightarrow L\) up to isomorphism,
or equivalently to an operator \(D=\gamma j^1\) whose values
generate \(L\). Indeed in a local frame of \(L\) write
\begin{equation}\label{rc:eq-symbol}
 D(f\,dx)=a f'+b_0 f,\qquad
 a=D(x\,dx)-xD(dx),\qquad b_0=D(dx).
\end{equation}
The values generate exactly
\((a,b_0)\) since \(j^1(dx)\) and
\(j^1(x\,dx)-xj^1(dx)\) form a basis
\citep[Tags~0G3P and~09CN]{Stacks}.
Scan~100 transcribes the last summand as a constant.
Linearity forces its multiplier \(f\), as in
the reading of pp.~97--99 by Claude Opus~5.5 and
\citet[A09]{IVPro93b}. This is a mathematical reading of
the formula.

The symbol \(\omega^2\to L\) has coefficient \(a\).
In the \(z\)-chart the kernel equation is \(2a+zb_0=0\).
At a zero of \(a\), \(b_0\) is a unit. Thus the symbol cuts
out the intersection \(Z\) with \(\sigma\), including its
scheme structure. Away from \(Z\) the symbol identifies
\(L\) with \(\omega^2\), and \(D\) becomes a connection with
coefficient \(\lambda=b_0/a\). In particular
\begin{equation}\label{rc:eq-factor}
 r=-\lambda/2,\qquad \mu=4q_x,\qquad
 2\lambda'+\lambda^2=\mu .
\end{equation}
Here \(\mu(dx)^2\) is the difference from the coordinate
origin in the ordinary torsor, so \(\mu=-2Q_x\) over
\(\mathbf C\).

For a general operator on a smooth integral curve over a
field, take the image of \(\gamma\) if the operator is nonzero.
It gives the smallest target submodule, invertible since the
local rings at closed points are discrete valuation rings.
The distinction from saturation in
\citet[D18-2022]{IVDossier93} matters. An image \(x\mathcal O\)
has saturation \(\mathcal O\) in \(\mathcal O\) at a
uniformizer \(x\), and the values need not generate that larger
module. Nonvanishing is required on each component
\citep[A07]{IVPro93b}. Even this construction of an image
line needs care in families. On the affine line over \(k[s]\),
\(a=s,\ b_0=x\) give the nonprincipal ideal \((s,x)\) at the origin.

\paragraph{Checking the factor of two.}\label{rc:par-two}
Scans~97, 99 and 103--104 try a derivative with coefficient
one or question the factor. The boxed formulas on
scans~105--106 and~114 give \eqref{rc:eq-factor}
\citep[A06, B02--B03, B12]{IVPro93b}.
For \(F_D(\eta)=2D\eta+\eta^2\), the difference in
\eqref{dc:eq-variation}, one has
\[
 F_{D+\xi}(\eta)-F_D(\eta)=2\xi\eta,\qquad
 F_D(\eta+\theta)=F_D(\eta)+F_{D+\eta}(\theta).
\]
In the second formula the last term is
\(2(D+\eta)\theta+\theta^2\), as required by the expansion
on scan~105. The first formula restores the two in the change
of reference on scan~107. This operation is polynomial on
first jets. It cannot be computed on values alone when \(2\)
is invertible, as \(0\) and \(x\,dx\) at zero show.
The product rule here is \(D(f\eta)=fD\eta+\eta\,df\),
as in the expansion on scan~106.
The separate marginal computation on scan~105 uses the matrix
\[
 R=\begin{pmatrix}0&a&0\\ b&0&a\\0&b&0\end{pmatrix},
 \qquad
 R^2=\begin{pmatrix}ab&0&a^2\\0&2ab&0\\b^2&0&ab\end{pmatrix},
 \qquad R^3=2abR,
\]
with \(a=\alpha_1,\ b=\alpha_{-1}\). Its entries follow by
multiplication in the indicated three summands.

For complex local parameters \(s,x\), the same distinction
appears in \citet[scans~102, 106 and~114]{GrothCote93}.
We read the numbered sheets in the order of scans
101, 103, 104, 105, 106, 102, following
the reading of pp.~101--107 by Claude Opus~5.5 and
\citet[item D18-2055]{IVDossier93}.
Since \(D_s(ds)=0\), one has
\[
 D_s-D_x=-d\log s',\qquad
 c_{D_s}-c_{D_x}
  =\left(-2\frac{s'''}{s'}+3\left(\frac{s''}{s'}\right)^2\right)(dx)^2 .
\]
Equality on the right gives a constant homography by
\S\ref{pr:sub-analytic}. Where \(s''\ne0\) one may also
integrate \(2s'''/s''=3s''/s'\), giving
\((s'')^2/(s')^3\) constant. Division would miss the affine
case \(s''=0\). Exactly the affine changes preserve \(D_x\).
Inversion adds \(2\,dx/x\) to \(D_x\) and preserves its
projective image
\citep[B01, B04]{IVPro93b}
\citep[D18-2021, 2025 and item SA04-266]{IVDossier93}.
For a new source coordinate \(\tau\), the same chain rule
reads \(G_x(s)=G_\tau(s)(\tau')^2+G_x(\tau)\), where
\(G_x(s)=-2S(s,x)\). The last summand in the change of
origin is needed on scan~114
\citep[B14]{IVPro93b}.

\subsection{A test on a moving divisor}
\label{rc:sub-contact}

At a complex point, the rank two case of
\citet[Lemma~2.10, (2.25), pp.~23--24]{IVFrenkel97}
tests regularity by the constant term at a simple pole. In
the triangular frame there the diagonal starts with
\(v=1/x+u_i(x)/2\) and its negative. Elimination gives the
potential \(v^2+v'\), so \(v=-r=\lambda/2\) in
\eqref{rc:eq-two}. The condition \(u_i(0)=0\) removes the
simple pole left after the double pole cancels. In our
notation a pole of order \(m>1\) over a field cannot work,
since \(2m>m+1\). For \(\lambda=e/x+k+O(x)\) the two
polar coefficients in \(2\lambda'+\lambda^2\) are
\(e(e-2)\) and \(2ek\). Thus in any field with \(2\)
invertible the condition at a genuine pole is exactly
\begin{equation}\label{rc:eq-pole}
 \lambda=2/x+O(x).
\end{equation}
See \citet[A10]{IVPro93b}
\citep[D18-2023 and P93-06]{IVDossier93}.

Here is why one should return to Grothendieck's proposed
contact element. In the example of
\citet[A14]{IVPro93b} over \(\mathbf Q[\epsilon]/(\epsilon^2)\),
\[
 \lambda=\frac{2}{x+\epsilon}
        =\frac2x-\frac{2\epsilon}{x^2},\qquad
 2\lambda'+\lambda^2=0 .
\]
The pole has moved. The right parameter is \(x+\epsilon\),
as one sees directly from \(z=-(x+\epsilon)\).

\begin{theorem}[Contact along the intersection]\label{rc:thm-contact}
Let \(\tau\) be a section of the fixed \(P\) above and
\(Z=\tau^{-1}(\sigma)\). The following conditions are equivalent
over an arbitrary base.
\begin{enumerate}
\item Some normalized regular projective connection makes
\(\tau\) horizontal.
\item Near \(Z\), in the \(z\)-chart,
\(1+z'\in(z^2)\).
\item The scheme \(Z\) is \'{e}tale over \(S\). On the second
neighborhood of its graph in \(Z\times_S X\), put
\(h=x_2-x_1\) and express \(\tau\) in the frame at the
\emph{second} point. Then
\begin{equation}\label{rc:eq-contact}
 z_x=-h+\beta_x h^2 \pmod {h^3},\qquad 2\beta_x=0 .
\end{equation}
\end{enumerate}
The connection is unique and its formation commutes with base
change. If \(2\) is invertible, the prescribed jet is the
one given by the reversed pair of points in the canonical
second neighborhood identification.
\end{theorem}

\begin{proof}
The first condition implies the second by \eqref{rc:eq-two}.
Under the second, \(dz=-dx\) along \(Z\), so \(z\) is itself
an \'{e}tale parameter near \(Z\). Indeed in a square-zero lifting
problem for \(z\), smoothness supplies a local lift over \(S\).
Adjust it by the unique derivation giving the required
change of \(z\), since \(dz\) is a basis. Apply the
infinitesimal criterion \citep[Tags~02H6 and~02HF]{Stacks}.
Thus \(Z/S\) is \'{e}tale by pullback of the zero section.
In particular \(z\) is a nonzerodivisor, also after any base
change, by flatness over the parameter line. The formulas
\[
 q_x=(1+z')/z^2\quad\text{near }Z,\qquad
 q_x=r^2-r'\quad\text{off }Z
\]
agree wherever both apply. In changed coordinates they give
\eqref{pr:eq-q} off \(Z\), hence everywhere by the same
nonzerodivisor property. This proves existence, uniqueness
and compatibility.

For \(Z/S\) \'{e}tale we can compute on the graph as stated.
Indeed projection to \(X\) identifies its infinitesimal
neighborhoods with those of \(Z\) in \(X\). The inverse
uses the unique lift of the map to \(Z\) through each nilpotent
thickening over \(S\) \citep[Tag~02HF]{Stacks}. Locally along
the graph the parameter is \(h\) by \'{e}taleness of \(x\).
Here \(z\) generates the graph ideal, since it cuts out \(Z\)
on \(X\) and the diagonal of \(Z/S\) is open. Thus
\((z^2)=(h^2)\) there. Differentiating with the first point
fixed, the condition on \(z'\) prescribes the linear coefficient
\(-1\) and kills twice the quadratic coefficient. This also
proves the converse.

For an explicit check, at the second point
\[
 z_y=\frac{u(x_2)z_x}{1-w(x_2)z_x},\qquad
 u(x_2)=u(x_1)+2b(x_1)h\bmod h^2 .
\]
Substitution yields \(z_y=-(y_2-y_1)+u(x_1)\beta_x h^2\)
modulo \(h^3\). In particular \(\beta_y u(x_1)=\beta_x\).
When \(\beta_x=0\) the formula is \(z_x=x_1-x_2\), as claimed.
\end{proof}

This proves the extension test of scan~99 under the smooth
relative curve hypothesis, including the density issue raised
in \citet[A08]{IVPro93b}. For clarity, if \(X\setminus Z\)
is dense in each fiber, the locally principal \(Z\) cuts out
a Cartier divisor there since the fibers are smooth curves.
Flatness and local finite presentation of \(X/S\) give a
relative effective Cartier divisor by
\citet[Tag~062Y, part~3]{Stacks}. If the connection computed
on this open extends, its horizontality equation holds on
\(X\) by schematic density. Conversely a horizontal section
meets the marking along a relative \'{e}tale divisor by the
theorem. The empty intersection is allowed.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=3.15cm,y=2.15cm]
\draw[->] (-1.25,0)--(1.33,0) node[right]{\(x\)};
\draw[->] (0,-1.23)--(0,1.27) node[above]{\(z\)};
\draw[thick,dashed] (-1.09,1.09)--(1.09,-1.09);
\draw[very thick,blue!65!black,domain=-1.1:1.1,samples=81]
 plot (\x,{-\x+0.5*\x*\x*\x});
\fill (0,0) circle(1.6pt);
\node[above right] at (.67,0) {\(\sigma\)};
\node[left] at (-1.04,.93) {\(z=-x\)};
\node[below] at (.56,-1.08) {\(z=-x+x^3/2\)};
\draw[->,blue!65!black] (.31,-1.03) to[bend left=12] (.55,-.48);
\end{tikzpicture}
\caption{A real slice of the kernel chart. Both horizontal
sections cross the marking with the same second jet at zero.
The dashed line gives \(q_x=0\). For the solid curve,
\((1+z')/z^2=(3/2)/(1-x^2/2)^2\).
The cubic coefficient already distinguishes them over
\(\mathbf R\). See Theorem~\ref{rc:thm-contact}.}
\label{rc:fig-cross}
\end{figure}

In characteristic two \(z=-x+c x^2\), with \(c\) constant,
solves the equation for \(q_x=0\). The quadratic term at
zero is arbitrary. This concerns the fixed bundle of
Theorem~\ref{pr:thm-third}. The comparison with \(W\) by
rescaling the symbol has ceased to be an isomorphism.

\paragraph{The more general first contact.}\label{rc:par-first}
The bracket across scans~99--100 asks also about an extension
of \emph{any} line \(M\) by \(M\otimes\omega\)
\citep[A15]{IVPro93b}. After twisting by \(M^{-1}\), take
a frame \(\delta=dx\) of the kernel and any lift \(v\) of
\(1\). Prescribing \(z=k h\bmod h^2\) for any specified
scalar \(k\) is intrinsic. Indeed \(v_y=v+w\delta\) is now
an arbitrary change of lift, and
\(z_y=uz/(1-wz)=k(y_2-y_1)\bmod h^2\).
Equivalently the normal bundle is canonically
\(\mathcal H om(M\otimes\omega,M)=T_{X/S}\) and the
prescription is \(k\) times the identity as displacement
from the marked section. Take a unit for transversality.
In the frame of \(W\), \eqref{rc:eq-contact} gives \(k=-1/2\)
when \(2\) is invertible. No transverse second jet is functorial
for all such extensions with this data alone. Even in a split
extension the shear \(v\mapsto v+w\delta\) at fixed \(x\)
changes the quadratic coefficient by \(wk^2\) in the new frame.

This intersection is different from branching of the oper.
The derivative of the marking here is invertible even on \(Z\).
In \citet[Definition~2.1(5), (2.12), pp.~5--6]{IVBranch97}
the successive second fundamental forms vanish on the
branch divisor itself. Compare also the two jets in
\citet[Lemma~2.5.3, (18)--(19), p.~19]{IVBillon97}.
There a projective frame agrees with a chart to second order
and differentiating the frame recovers the Schwarzian.
Here we prescribe the jet of the other section at a crossing.

\subsection{Lifting the chosen point at infinity}
\label{rc:sub-lift}

Return to \(2\) invertible. Let \(\mathcal T\) be the torsor
of projective frames, \(B\) the stabilizer of infinity and
\(B_u\) its translation subgroup. The three levels on
scans~111--114 are
\[
  \mathcal T\longrightarrow\mathcal T/B_u
        \longrightarrow\mathcal T/B=P .
\]
Over a chosen point, frames modulo translations specify a
nonzero tangent vector there, since the stabilizer acts
on the tangent line through its multiplicative quotient
with kernel \(B_u\). Equivalently they trivialize the
cotangent line. For \(N=\ker\gamma\) this line is
\(N\otimes L^{-1}\), by the tangent description
\(\mathcal H om(N,L)\) of the quotient space. Since
\(N\otimes L=\det J^1\omega=\omega^3\), such a trivialization
amounts to \(L^2\simeq\omega^3\)
\citep[B09--B10]{IVPro93b}
\citep[D18-2027]{IVDossier93}. This describes arbitrary
lifts. A horizontal lift must also respect the induced
connection.

For a horizontal \(\tau\), the symbol identifies
\(L=\omega^2(Z)\). Thus the line of vertical tangent
vectors along \(\tau\) is
\begin{equation}\label{rc:eq-tangent}
 N^\vee\otimes L=\omega(2Z).
\end{equation}
On the complement of \(Z\), a displacement \(r+\epsilon\alpha\)
in \eqref{rc:eq-two} gives
\[
 \alpha'=2r\alpha=-\lambda\alpha.
\]
Indeed \(r_y=(r_x-w)/u\), so the coefficient transforms
as that of \(\varphi=\alpha\,dx\). In the \(z\)-chart
the displacement is \(-z^2\alpha\). This verifies both
the factor \(2Z\) and regularity of the induced connection
there, since the displacement \(\zeta\) satisfies
\(\zeta'=2q_xz\zeta\).

On a complex disk disjoint from \(Z\) we therefore have
the following local horizontal lifts, where \(s\) denotes
the value of the marking in a flat affine coordinate with
\(\tau\) at infinity:
\begin{equation}\label{rc:eq-lifts}
 s\longmapsto (D_s,ds)\longmapsto D_s,\qquad
 s'=\alpha,\quad \alpha'=-\lambda\alpha,\quad
 2\lambda'+\lambda^2=\mu .
\end{equation}
In fact the coordinate makes \(ds\) parallel, and conversely
the primitive of a nonzero parallel frame has the prescribed
Schwarzian by \eqref{rc:eq-factor}. To check the identification with a tangent vector,
take the flat \(x\)-chart \(q_x=0\). The constant horizontal
point \(p\) has \(z=p-x\), so \(r=1/(p-x)\) and at infinity
\(dr=d(1/p)\) in the fiber. We use the positive derivative
in \(1/p\), giving \(dx\) when \(s=x\).
The solutions are \(\alpha=C\exp(-\int\lambda\,dx)\),
\(C\ne0\), and then \(s=\int\alpha\,dx+C_0\).
The minus sign in the exponent follows from the differential
equation and is explicit on scan~114 after varying on
scan~113 \citep[B11--B13]{IVPro93b}.
In characteristic zero the formal recursion for
\(r'=r^2-q_x\) fixes each successive coefficient from the
value alone. The complex analytic solution exists by the
linear equation with that initial line. This answers the
local uniqueness question on scan~97. Algebraicity requires
a separate argument.

Near a point of \(Z\), \eqref{rc:eq-pole} gives
\(\alpha=C x^{-2}(1+O(x^2))\). There is no residue, and
a primitive has a simple pole, hence is still a projective
coordinate. Globally, horizontal sections of \(P\) correspond
to common fixed points of the projective monodromy. Transport
a point of one fiber around all paths to see both necessity
and sufficiency \citep[B07--B08]{IVPro93b}. For the next
lift the linear holonomy at that point must also be trivial.
The last lift requires zero translation periods. These are
the two tests of \S\ref{dc:sub-period} in the case of a
one-form.

\begin{corollary}[Regular connections on compact complex curves]
\label{rc:cor-compact}
On a connected compact Riemann surface of genus \(g\ge2\)
there are no horizontal sections. In genus one all are
disjoint from the marking. In a translation coordinate there
are two for \(q_x\ne0\) and one for \(q_x=0\).
On the sphere there is a projective line of them, each
meeting the marking once.
\end{corollary}
\begin{proof}
A holomorphic line connection has degree zero. Divide the
covariant derivative of a nonzero meromorphic section by
that section. The residues are the orders and sum to zero.
Apply the argument of \citet[A13]{IVPro93b} to the extended
line \eqref{rc:eq-tangent}, obtaining
\(2g-2+2\deg Z=0\). On a torus, transitions are translations
so \(q_x\) and \(r\) are global holomorphic functions, hence
constant. Solve \(r^2=q_x\). On the sphere monodromy is
trivial and the degree calculation gives the intersection.
\end{proof}

\subsection{Changing the transverse section}
\label{rc:sub-automorphism}

Scan~101 asks which automorphisms take \(c\) to \(c+\varpi_2\).
The distinction in \citet[A11]{IVPro93b}
\citep[D18-2024, problem MP-D18-401]{IVDossier93} is essential.
Fix \(X/S\), take automorphisms over \(X\), keep \(2\)
invertible and allow the target to be any normalized connection
on \(P\). Thus the difference is a quadratic differential.

\begin{proposition}\label{rc:prop-move}
For a fixed normalized \(c\), the map \(g\mapsto g^{-1}\sigma\)
is a bijection from these automorphisms to sections transverse
to \(c\). Only the identity preserves the marking. If the
target connection is specified as well, keep just those
sections whose normalization gives that target.
\end{proposition}
\begin{proof}
A normalized connection makes the marking transverse.
Conversely apply the unique isomorphism of
Theorem~\ref{pr:thm-third} to the bundle with the chosen
transverse section in place of its marking. It carries that
section to \(\sigma\) and the connection to normalized form.
For \(\sigma\) itself this gives the identity.
\end{proof}

On a complex disk, any two such connections can be related
when the marking can move. Identify their horizontal
trivializations. On compact complex curves none of these
automorphisms changes the connection, for the following
reasons.

For \(g\ge2\) use the negative self-intersection argument
in the proof of Poincar\'e's theorem in
\citet[Theorem~1.4, (8), pp.~238--239]{IVLM96}.
If \(M\subset V\) is the kernel line of a transverse section,
then \(M^\vee\otimes(V/M)\simeq T_X\). Two distinct such
lines \(M_1,M_2\) would give by wedging a nonzero section of
\(\det V\otimes(M_1M_2)^{-1}\), of degree \(2-2g<0\).
Thus the automorphism is the identity. Compare the meromorphic
normal bundle in \citet[(21)--(22), p.~32]{IVSer97}
and the preservation of the kernel of a first jet bundle
for a stable degree zero input in
\citet[Lemma~2.9, (2.25)--(2.28), pp.~11--12]{IVJet97}.
The wedge argument needs no lift of \(g\) to a vector bundle
automorphism.

On the sphere the horizontal trivialization is global and
the normalized connection is unique since there are no
holomorphic quadratic differentials. On the torus the
translation frames give a trivialization. In either
trivialization every bundle automorphism is constant by
compactness and affineness of \(\mathrm{PGL}_2\). Thus all
projectivities work on the sphere. On the torus the trace
zero matrix of the connection is
\(\left(\begin{smallmatrix}0&q_x\\1&0\end{smallmatrix}\right)\).
Its determinant fixes \(q_x\) under conjugation. The
centralizer is the diagonal torus in an eigenbasis for
\(q_x\ne0\), and the additive group of unipotent classes
for \(q_x=0\), by the single Jordan block.

\section{Horizontal sections in positive characteristic}
\label{rc:sec-frobenius}

On a curve in characteristic \(p\), continuation of an
initial value no longer answers the question on scan~96.
The \(p\)-curvature detects possible invariant lines.
There is an extra distinction when \(p=2\). When the projective
\(p\)-curvature vanishes,
the horizontal sections come from a conic on the first Frobenius twist.
To obtain a separating function with prescribed divided
Schwarzian one must descend further. We shall identify the
second conic with that of Kedlaya, Litt and Witaszek and
give an example where the first has a section and the
second has none.

\subsection{The line test over the function field}
\label{rc:sub-matrix}

First let \(X\) be a smooth integral curve over a field \(k\)
of characteristic \(p>0\). Use an \'{e}tale coordinate \(x\)
on a nonempty open. Write
\[
 K=k(X),\qquad \partial=\partial_x,\qquad
 C=\ker\partial=kK^p,\qquad
 D=\partial+\begin{pmatrix}0&q_x\\1&0\end{pmatrix},
 \qquad M=D^p.
\]
Indeed \(1,x,\ldots,x^{p-1}\) form a basis over \(kK^p\),
by base change of relative Frobenius from the affine line
\citep[Tag~0EBS]{Stacks}. In particular \(\partial^p=0\),
so \(M\) is the \(p\)-curvature in this lift of the connection
\citep[(5.0.4)--(5.0.9), p.~190]{ConnKatz1970}.
Iterated Leibniz gives \(K\)-linearity. We seek the
\(D\)-stable lines, not necessarily vectors killed by \(D\).
Each such line over \(K\) extends uniquely to a section of
the projective bundle by properness over the local discrete
valuation rings. Horizontality extends since the derivative
modulo the line vanishes generically and has locally free
target. Thus the following test counts global sections of a
regular normalized connection, also on an open curve.

\begin{proposition}\label{rc:prop-p}
For odd \(p\) the set of horizontal sections is given by
\[
\begin{array}{c|l}
 \text{condition}&\text{sections}\\ \hline
 M=0&\mathbf P^1(C)\text{ in a horizontal basis}\\
 M\ne0,\ \det M=0&\ker M\\
 -\det M\text{ a nonzero square in }K&\text{the two eigenlines}\\
 -\det M\text{ a nonsquare in }K&\text{none}.
\end{array}
\]
For \(p=2\) no horizontal section exists if \(q_x'\ne0\).
If \(q_x'=0\), the sections are the \(C\)-points of
\begin{equation}\label{rc:eq-c1}
 \mathcal C_1:\qquad A^2+x^2 B^2+B H+q_x H^2=0
             \quad\text{in }[A:B:H].
\end{equation}
\end{proposition}
\begin{proof}
The operator \(M\) commutes with \(D\), so its matrix
derivative is a commutator with \(M\). Consequently trace
and determinant lie in \(C\), for the derivative of the
determinant is the trace against the adjugate. Moreover
\(\operatorname{tr}M=0\). Apply the \(p\)-fold Leibniz
rule to a wedge of two vectors. Only the two end terms
survive and the determinant connection is \(\partial\).

Every stable line is an eigenline. For odd \(p\) an eigenvalue
in \(K\) lies in \(C\) by differentiating its square if
nonzero. Thus its kernel space is stable by commutation.
The only scalar possibility is zero. In that case Cartier
descent gives a horizontal basis
\citep[Theorem~5.1, pp.~190--191]{ConnKatz1970}.
Here is a short field argument, after
\citet[Lemma~2.1, p.~369]{IVvdP96}. As a \(C\)-linear
operator on a space of dimension \(2p\), \(D\) has all
Jordan blocks of size at most \(p\). Thus there are two
\(C\)-independent horizontal vectors. They are \(K\)-independent
since a proportionality factor would have zero derivative.
In this basis a stable line has constant projective ratio.

For \(p=2\) direct multiplication gives
\[
 M=\begin{pmatrix}q_x&q_x'\\0&q_x\end{pmatrix}.
\]
If \(q_x'\ne0\), the only eigenline is the transverse marking.
Otherwise write \(r=A+xB\), with \(A,B\in C\).
The equation \(r'=r^2+q_x\) is exactly \eqref{rc:eq-c1}
for \(H=1\). There is no \(C\)-point with \(H=0\),
since that would give \(x\in C\).
\end{proof}

This last test has an interpretation in the factorization
of differential operators. Van der Put passes to the central
variable \(\partial^p\) and its simple algebra fibers
\citep[Lemmas~1.1--1.2 and Corollary~1.3,
pp.~228--229]{IVvdP95}. For a linear central factor,
\citet[Propositions~2.9 and~2.12, pp.~6--7]{IVPages97}
uses the equation \(f^{(p-1)}+f^p=a\) for the right factor
\(\partial-f\) of \(\partial^p-a\). In our characteristic
two scalar case this is exactly the equation for \(r\).
Here one can see the entire conic directly in the factorization
\((\partial-r)(\partial+r)\). A scalar \(M\) need not
give even one section. On \(\mathbf G_m\) over
\(\mathbf F_2\) take \(q_x=x^{-2}\) and put \(t=x^2\).
A solution would give
\[
 t A^2+(tB)^2+tB+1=0\quad\text{in }\mathbf F_2(t).
\]
At \(t=0\) a pole of \(tA^2\) has odd order and a pole of
\((tB)^2+tB\) has even order. Neither is possible.
Reduction then gives \(v^2+v+1=0\) in \(\mathbf F_2\).
Over \(\mathbf F_4\), \(r=v/x\) works for either root.

\subsection{The two conics on the Frobenius twists}
\label{rc:sub-conics}

Let \(X/S\) again be a smooth relative curve, now with
\(2=0\). Write \(X_i=X^{(i)}\) for the twist by \(i\)
iterations of Frobenius on the base, and
\[
 X=X_0\xrightarrow{F_0}X_1\xrightarrow{F_1}X_2
\]
for the relative Frobenius maps. On the common topological
space write \(R_i=\mathcal O_{X_i}\), viewed inside \(R_0\)
by pullback. Locally \(R_0\) is free over \(R_i\) on
\(1,x,\ldots,x^{2^i-1}\) by the \'{e}tale Frobenius square
above. Thus \(R_1=\ker\partial_x\), and \(R_2\) is cut out
inside \(R_1\) by \(\partial_{x^2}=D_x^{[2]}|_{R_1}\).
These descriptions use relative constants, which need
not be actual squares or fourth powers over the base.

For motivation, Cartier descent for an affine group recovers
the bundle on \(X_1\) from a flat bundle with zero
\(p\)-curvature. Wakabayashi takes the horizontal elements
of the coordinate algebra, descends the group coaction and
checks the torsor property by faithful flatness
\citep[Appendix, Proposition~7.7.3 and Corollary~7.8.2,
pp.~89--92]{IVWaka95}. Here the class of \(M\) modulo
scalars vanishes when \(q_x\in R_1\). We give equations
for the descended projective line and for its further
descent when \(q_x\in R_2\). They will keep track of the
additional choice of an affine coordinate.

\begin{theorem}[Two levels of descent]\label{rc:thm-two}
For a normalized connection in characteristic two,
a horizontal section requires \(q_x\in R_1\). Under this
condition the equations \eqref{rc:eq-c1} define a smooth
conic bundle \(\mathcal C_1\) over \(X_1\) with
\(F_0^*\mathcal C_1\simeq P\). Sections of \(\mathcal C_1\)
over \(X_1\) correspond exactly to horizontal sections of \(P\).

If \(q_x\in R_2\), the bundle \(\mathcal C_1\) is the pullback
by \(F_1\) of the following smooth conic bundle over \(X_2\):
\begin{equation}\label{rc:eq-c2}
 \mathcal C_2:\qquad
 v_1v_3+v_2^2+q_x(v_1^2+x^4 v_3^2)=0
               \quad\text{in }[v_1:v_2:v_3].
\end{equation}
A horizontal section comes from a section of \(\mathcal C_2\)
if and only if, off its intersection with the marking,
\begin{equation}\label{rc:eq-order}
                  D_x^{[2]}r=r r'.
\end{equation}
There it is given locally by a parameter \(s\) satisfying
\[
 r=\frac{D_x^{[2]}s}{D_x^{[1]}s},\qquad
 q_x=A_x(s).
\]
Such parameters for the same section differ exactly by
\(s\mapsto a s+b\) with \(a\in R_2^\times,\ b\in R_2\).
\end{theorem}

\begin{proof}
Off the marking \(q_x=r'+r^2\), so \(q_x'=0\) since
\(\partial_x^2=0\). The complement is schematically dense
by Theorem~\ref{rc:thm-contact}. For \(y\) another parameter,
write
\[
 y=y_0+y_1x+y_2x^2+y_3x^3,\quad y_i\in R_2,\qquad
 u=y_1+y_3x^2,\quad w=(y_2+y_3x)/u .
\]
Then \eqref{pr:eq-q} and the change of kernel frame give
\begin{equation}\label{rc:eq-shear}
 r_y=(r_x+w)/u,\qquad
 u^2q_y=q_x+w'+w^2=q_x+\frac{y_1y_3+y_2^2}{u^2}.
\end{equation}
Since \(u\in R_1^\times,\ u^2\in R_2^\times\), both
membership conditions on \(q_x\) are intrinsic.

\emph{The first descent.}
Change homogeneous coordinates in \eqref{rc:eq-c1} by
\[
 H_y=H_x,\qquad A_y+yB_y=(A_x+xB_x+wH_x)/u .
\]
This is an invertible linear change over \(R_1\) by using
the two bases of \(R_0\) over \(R_1\). Differentiating with
\(A,B,H\) held constant gives \(u^2B_y=B_x+w'H_x\).
Consequently the left side of the conic equation is divided
by \(u^2\). The changes compose by the frame law.
Smoothness follows on geometric fibers from the two
partials \(H,B\), which cannot vanish simultaneously on the
conic, or directly from the relative Jacobian criterion.

After pullback to \(X\) put \(J=A+xB\), so the equation
becomes \(J^2=H(B+q_x H)\). The isomorphism to \(P\) has
formulas
\[
 r=J/H\quad(H\ne0),\qquad
 z=J/(B+q_xH)\quad(B+q_xH\ne0).
\]
These are the two usual charts of the split conic.
For instance on the first, normalize \(H=1\) and take
\(B=r^2+q_x,\ A=r+xB\). The charts glue under changes of
\(x\) by \eqref{rc:eq-shear}. For a section pulled back
from \(X_1\), differentiating gives
\(r'=B/H=r^2+q_x\) and
\(z'=B/(B+q_xH)=1+q_xz^2\).
Conversely on \(H=1\) horizontality kills the derivatives
of \(B,A\). In the second chart set \(B+q_x H=1\). Then
\(H=z^2,\ B=1+q_xz^2,\ A=z+xB\) have zero derivative.
The resulting coordinates descend uniquely since
\(R_1=\ker\partial_x\).

\emph{The second descent.}
Use homogeneous coordinates of lines in \(R_0/R_2\) by
representing a vector modulo \(R_2\) as
\(s=v_1x+v_2x^2+v_3x^3\). On pullback to \(X_1\) put
\begin{equation}\label{rc:eq-linear}
     A=v_2,\qquad B=v_3,\qquad H=v_1+x^2v_3.
\end{equation}
This invertible linear substitution carries
\eqref{rc:eq-c1} to \eqref{rc:eq-c2}. To check gluing,
before normalizing projective coordinates we have
\(H=D_x^{[1]}s,\ J=D_x^{[2]}s,\ B=D_x^{[3]}s\)
for coefficients in \(R_2\). The Taylor chain rule gives
\(H_y=H_x/u,\ J_y=(J_x+wH_x)/u^2\).
These are the first changes above, multiplied by the common
factor \(1/u\). The identities are linear so they apply
also to the base-changed coordinate matrices. Equality of
the conics on overlaps follows by faithful flatness of
\(F_1\). One may equally check the scaling of the equations
directly. Smoothness follows as before, using the two
partials \(v_3,v_1\).

It remains to test descent of a given section.
With \(H=1\), its coordinates in the second plane are
\[
  \mathbf v=(1+x^2B,A,B),\qquad
  B=r',\quad A=r+xB .
\]
Put a dot for \(\partial_{x^2}\) on \(R_1\). A projective
point in this plane descends precisely when
\(\dot{\mathbf v}=m\mathbf v\) locally, by taking ratios
with a unit coordinate and using \(\ker\partial_{x^2}=R_2\).
The first and third entries force \(m=B\).
Thus the test is
\[
  \dot A=AB,\qquad \dot B=B^2 .
\]
Since \(D_x^{[2]}r=\dot A+x\dot B\), this is
\eqref{rc:eq-order}. At the omitted points use any unit
coordinate. The derivatives of the ratios vanish by density.
Indeed a function of \(R_1\) vanishing on this open pulls
back to zero by schematic density on \(X\), hence is zero.
Thus the criterion holds across the whole intersection.

Locally lift the descended projective coordinates to a
unimodular triple over \(R_2\). Off the marking \(H\)
is then a unit and \(s\) is an \'{e}tale parameter.
The equation of the conic says precisely
\[
 A_x(s)=\frac{(D_x^{[2]}s)^2+(D_x^{[1]}s)(D_x^{[3]}s)}
                   {(D_x^{[1]}s)^2}=q_x .
\]
Conversely this formula gives a section of the conic wherever
\(D_x^{[1]}s\) is a unit. The choices of generator and
representative of the line modulo \(R_2\) are exactly the
asserted affine changes. This proves all claims.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node (a) at (0,0) {\(\mathcal C_2\)};
\node (b) at (4.3,0) {\(\mathcal C_1\)};
\node (c) at (8.5,0) {\(P\)};
\node (d) at (0,-1.45) {\(X_2\)};
\node (e) at (4.3,-1.45) {\(X_1\)};
\node (f) at (8.5,-1.45) {\(X\)};
\draw[->] (c)--node[above]{\(\scriptstyle r=(A+xB)/H\)}(b);
\draw[->] (b)--node[above]{\(\scriptstyle H=v_1+x^2v_3\)}(a);
\foreach \s/\t in {a/d,b/e,c/f} \draw[->] (\s)--(\t);
\draw[->] (f)--node[below]{\(F_0\)}(e);
\draw[->] (e)--node[below]{\(F_1\)}(d);
\node[align=center] at (0,-2.8) {Coordinate modulo\\affine changes};
\node[align=center] at (4.3,-2.8) {Horizontal\\section};
\node[align=center] at (8.5,-2.8) {Point of the\\projective line};
\end{tikzpicture}
\caption{Both squares are cartesian for \(q_x\in R_2\).
The horizontal arrows are the projections, with the
identifications of the pullbacks written above them.
Read the sections from left to right. In the first column
the coordinate is taken off the marking, with changes over
\(R_2\). See \eqref{rc:eq-linear} and
Theorem~\ref{rc:thm-two}.}
\label{rc:fig-levels}
\end{figure}

For example, on the line with \(q_x=0\), \(z=x+x^2\)
is horizontal. Its quadratic term at zero is incompatible
with the second descent. Indeed on inverting \(z\),
\eqref{rc:eq-order} gives \(zD_x^{[2]}z=(z')^2+z'=0\),
whereas \(D_x^{[2]}z=1\). The obstruction is a condition
on the section, even when both conics split.

\subsection{Which data does a Sugiyama--Yasuda conic remember?}
\label{rc:sub-sy}

The level two pseudo-coordinate in
\citet[Theorem~7.1 and Remark~7.1.1, p.~25]{IVHoshiF94}
uses the projective orbit. To see the effect of keeping the
horizontal section as well, return to the question of
ramification in \S\ref{pr:sub-sy}.
Kedlaya, Litt and Witaszek seek a tame map to the projective
line. They first ask whether a collection of local symbols
is realized by a single pseudotame function. The local
symbols form a cochain whose differences on overlaps are
the symbols of the changes of parameter
\citep[Definitions~6.1--6.2 and Lemma~6.3, pp.~11--12]{IVKLW94}.
For each such cochain they put a conic inside the plane
of functions modulo the second Frobenius image
\citep[Definitions~6.4--6.5, pp.~12--13]{IVKLW94}.
We compare with this construction over a perfect field \(k\)
of characteristic two, on a smooth projective geometrically
integral curve. Put \(K=k(X)\). Inside \(K\) the two
function fields are \(K^2,K^4\).

\begin{proposition}\label{rc:prop-sy}
In \'{e}tale coordinates \(x\), write the local exact
differentials of the cochain as \(L_x\,dx\).
Squaring their coefficients gives precisely the normalized
connections with \(q_x\in R_2\). For each cochain its
Sugiyama--Yasuda conic is \(\mathcal C_2\) of
\eqref{rc:eq-c2}. Its sections correspond to the pseudotame
functions realizing these symbols modulo the affine changes
over \(K^4\). Forgetting the section and keeping only the
realized cochain corresponds to passing to full
\(\mathrm{PGL}_2(K^4)\)-orbits.
\end{proposition}
\begin{proof}
Locally exact means \(L_x\in R_1\), by differentiating
a function written in the basis \(1,x\), and conversely
taking \(L_x x\) as primitive. By \S\ref{pr:sub-sy},
the square of the change of symbol is \(A_x(y)(dx)^2\).
The calculation there is valid over a perfect field by
the same fourth-power expansion. Hence the cochain equation
squares to
\[
 q_x=L_x^2,\qquad q_x+u^2q_y=A_x(y),
\]
which is exactly \eqref{rc:eq-shear}. Conversely elements of
\(R_2\) are locally fourth powers on \(X\) since \(k\)
is perfect. Their unique square roots in \(R_1\) give the
cochain, as equality may be checked after squaring on a
reduced curve.

At the generic point write
\(s=f_0^4+f_1^4x+f_2^4x^2+f_3^4x^3\).
For a separating \(s\) the defining formula of
\citet[Definition~4.2, (4.2.1), p.~6]{IVKLW94} reads
\[
 \operatorname{SY}(s,x)
  =\left(\frac{f_1 f_3+f_2^2}{f_1^2+x f_3^2}\right)^2dx .
\]
Writing \(L_x=b^2\) gives the conic
\(f_1 f_3+f_2^2+b(f_1^2+x f_3^2)=0\).
Transport its coordinates and coefficients by the field
isomorphism \(K\to K^4,\ a\mapsto a^4\). With
\(v_i=f_i^4,\ q_x=b^4\) this gives exactly
\eqref{rc:eq-c2}. This transport identifies coordinates
on the twist. It does not impose a fourth power of the
equation in the same polynomial ring.
The plane basis and the change of basis are those of
\(R_0/R_2\) by construction. Thus the comparison also holds
on the parameter opens. See the discussion of the two
Frobenius levels in \citet[P13, item~11]{IVLitt97}.

A \(K^4\)-point of this conic always gives a separating
function. Indeed \(v_1+x^2v_3=0\) would force
\(v_1=v_3=0\), since \(x^2\notin K^4\), and then \(v_2=0\).
The symbol is regular in every parameter chart by the
cochain equation, so the function is pseudotame
\citep[Lemmas~5.2--5.3, p.~9]{IVKLW94}.
Equivalently apply Proposition~\ref{pr:prop-sy} after
extending the constant field to an algebraic closure, using
the base change criterion in \citet[pp.~8--9]{IVKLW94}.
A generic point extends uniquely to a section by properness
over the smooth curve \(X_2\).
Two representatives define the same point exactly when
their triples differ by one nonzero scalar in \(K^4\),
leaving the constant term arbitrary. This is precisely
affine equivalence. Finally equality of symbols is equivalent
to vanishing of the mutual symbol by the cocycle identity,
hence to projective equivalence by
\citet[Corollary~4.5 and Lemma~4.6, pp.~6--7]{IVKLW94}.
\end{proof}

This distinguishes the choices in
\citet[Lemma~6.6 and Theorem~7.1, pp.~13 and~15]{IVKLW94}.
The review collected by Daniel Litt records the translation
and scaling ambiguity, and item~12 of the accompanying
erratum proposes the full group \(\Gamma\)
\citep[P13, Refine comment~12, ChatGPT audit~12 and
erratum~12]{IVLitt97}. To retain the \emph{section} in the
diagram of Lemma~6.6 one uses the affine subgroup.
Already on the projective line, \(x\) and \(1/x=x^3/x^4\)
are in one projective orbit and have the same zero symbol
relative to \(x\). They give distinct points
\([1:0:0]\) and \([0:0:1]\) on the same generic conic.
Both choices are visible as soon as one specifies a point
at infinity. The existence argument in Lemma~6.6 needs only
a representative. Theorem~7.1(b) keeps the cochain, for which
the full projective orbit is the correct datum.

\paragraph{A horizontal section with no realizing coordinate.}
\label{rc:par-gap}
One can even separate the two existence questions on an open
curve. Take \(X=\mathbf G_m\) over \(\mathbf F_2\) and
\[
 q_x=1+x^{-4},\qquad r=1+x^{-2}.
\]
Then \(r'=r^2+q_x=0\), so we have a horizontal section.
Yet \(\mathcal C_2\) has no rational point.
Put \(t=x^4\). A hypothetical point over \(\mathbf F_2(t)\)
can be scaled to integral coordinates at \(t=0\), some
coordinate a unit. The equation becomes
\[
 t(v_1v_3+v_2^2)+(1+t)(v_1^2+t v_3^2)=0 .
\]
Reduction gives \(v_1\equiv0\), and division by \(t\)
then gives \(v_2\equiv v_3\) modulo \(t\). Hence \(v_3\)
is a unit. Normalize it to one and put \(v_1=te\).
Since \(v_2^2\equiv1\bmod t^2\), the next coefficient gives
\(e^2+e+1=0\) in \(\mathbf F_2\), impossible.
Over \(\mathbf F_4\), for either root \(e\),
\([te:1+te:1]\) works. This example tests descent of a
particular regular connection on an open curve. It makes
no assertion about failure of tame maps on a proper curve.

\section{Which projective connection uniformizes the curve?}
\label{uc:sec-domain}

On a curve the equation \(S(s,x)=Q_x\) always has local
solutions. Grothendieck asks for the equation whose solutions
come from the \emph{whole} universal cover. In particular,
does the coefficient remain algebraic on removing points?
What happens when the curve moves? These are two distinct
questions on the same sheet
\citep[scans~114--115]{GrothCote93}. We shall obtain an
algebraic connection for every fixed smooth complex algebraic
curve of finite type. For a family of punctured curves in the
hyperbolic range over a connected smooth complex base the
connection varies holomorphically precisely when the
isomorphism class is constant. The distinction can be seen
in one coefficient on an elliptic curve with one point removed.

\subsection{The domain in a projective line}
\label{uc:sub-homogeneous}

In the uniformization theorem of Koebe and Poincaré the
simply connected Riemann surfaces are the sphere, the plane
and the disk. In the noncompact case see
\citet[Theorem~1, p.~2 and proof, pp.~10--11]{IVAS98},
who construct an injection into the plane by a normal
limit of normalized maps on an exhaustion. In the compact
case the genus is zero and Riemann--Roch gives a function of
degree one. In all three cases every biholomorphism of the
model extends uniquely to a projectivity. For the disk this
is the Schwarz lemma after moving a point to the origin.
For the plane, an injective entire function is affine.

Grothendieck starts instead with an open subset of a projective
line on which its group of projectivities acts transitively
\citep[scan~126, sheet~125]{GrothCote93}. How much of the
theorem does this condition recover? The two extra examples
below occur in the dossier on this passage
\citep[D18-2037--2038, P93-08]{IVDossier93}. For the
abstract connected surfaces compare the list before
Theorem~2.2 in \citet[p.~806]{IVDW98}. Here the embedding
and the possibility of several components matter.

\begin{proposition}[Homogeneous open sets]\label{uc:prop-five}
Up to a projectivity, the nonempty examples in
\(\mathbf P^1(\mathbf C)\) are
\[
 \mathbf P^1,\quad \mathbf C,\quad \mathbf C^*,\quad
 \mathbb H,\quad
 \mathbf P^1(\mathbf C)\setminus\mathbf P^1(\mathbf R),
 \qquad \mathbb H=\{z:\operatorname{Im}z>0\}.
\]
Thus for the simply connected examples one obtains the
three uniformizing models, with \emph{round} disks.
\end{proposition}
\begin{proof}
The stabilizer of each component acts transitively on it.
A component covered by the sphere is the whole sphere.
A group acting freely by deck transformations on the plane
consists of translations, since \(az+b\) has a fixed point
if \(a\ne1\). The discrete translation group has rank zero,
one or two. The last case gives a compact torus, impossible
here. The other two give \(\mathbf C,\mathbf C^*\).
Their embeddings extend over the missing point or points.
An essential singularity would send every punctured
neighborhood into a set meeting the image of a disjoint
open disk, by Casorati--Weierstrass. The extension has degree
one by injectivity at a general value.

Suppose a component has disk cover with deck group \(\Gamma\).
If \(\Gamma\ne1\), the minimum of the hyperbolic distances
\(d(z,\gamma z)\), \(\gamma\ne1\), is attained and positive
by proper discontinuity and compactness of closed metric
balls. It is constant in \(z\), since the transitive group
lifts to isometries normalizing \(\Gamma\). Yet for each
\(\gamma\ne1\) the distance is a nonconstant real analytic
function. Indeed in half-plane coordinates
\[
 \cosh d(z,\gamma z)-1
 =\frac{|z-\gamma z|^2}
 {2\operatorname{Im}z\,\operatorname{Im}(\gamma z)},
\]
and one can take \(\gamma z=z+1\) up to inversion or
\(\gamma z=a z\) with \(a>1\). A countable union of closed
level sets with empty interior cannot cover the disk.
This proves \(\Gamma=1\).

Write \(f\) for the resulting embedding of the unit disk.
Each projectivity of its image lifts to a disk automorphism.
Since both transformations have zero Schwarzian, the
quadratic differential \(S(f,z)(dz)^2\) is invariant.
Consequently
\[
 |S(f,z)|(1-|z|^2)^2=\text{constant}.
\]
A positive constant would make \(\log|S(f,z)|\) both harmonic
and a constant minus \(2\log(1-|z|^2)\). Thus \(f\) is
projective, proving roundness.

The group preserving this component commutes with reflection
in the boundary circle, as is seen by taking the boundary
to the real line. It is therefore transitive on the opposite
disk as well. If the open set goes beyond the first component,
it contains the entire opposite disk, and no boundary point.
Conversely all five sets are homogeneous, using dilations on
\(\mathbf C^*\) and adjoining \(z\mapsto-z\) to the group
of the upper half-plane for the last example.
\end{proof}

\paragraph{Which real form?}\label{uc:par-real}
The full stabilizer of the circle is
\(\mathrm{PGL}_2(\mathbf R)\), by the images of three
points. The imaginary part transforms by
\((ad-bc)/|cz+d|^2\), so the stabilizer of one side is
\(\mathrm{PSL}_2(\mathbf R)\).
To the unordered pair of sides corresponds reflection,
the unique antiholomorphic involution fixing the circle
pointwise. Conversely an antiholomorphic involution with
a fixed point can be written, after moving the point to
infinity, as \(z\mapsto a\bar z+b\), with
\(|a|=1,\ a\bar b+b=0\). Translating by a fixed point
\(b/2\) and rotating gives ordinary conjugation.
This is the split descent in the comparison between
the line, its group and its Lie algebra on scan~127.
Proposition~\ref{cd:prop-frames} identifies the bracket
frames with projective frames over \(\mathbf C\).
One can also recover the line from its group as the
variety of point stabilizers, the Borel subgroups.
The descent \(z\mapsto-1/\bar z\) has no fixed point
and supplies no circle. Roundness requires no invariant
metric on the sphere under all projectivities. Dilations at
zero rule out such a Riemannian metric. Compare
the reading of pp.~125--126 by Claude Opus~5.5 and
\citep[E01--E05]{IVPro93b}.

\subsection{The bundle of universal covers}
\label{uc:sub-cover}

Retain the restriction to isomorphisms on scan~126.
Completing each simply connected surface by the appropriate
model now gives a functor, unique up to unique isomorphism
respecting the embedding. For instance, different disk
coordinates differ by a unique projectivity. The
restriction on morphisms matters already for the
exponential map of the plane.

Here is the construction of the Scholie and Theorem~2
\citep[scans~127--128]{GrothCote93}, in the quotient
coordinates of \citet[E06--E08]{IVPro93b}.
Let \(h:U\to X\) be the universal covering of a connected
Riemann surface, with deck group \(\Gamma\), and embed \(U\)
as one of the three simply connected models. Form
\begin{equation}\label{uc:eq-cover}
 \widetilde X=(U\times U)/\Gamma
 \ \subset\ P_X=(\mathbf P^1\times U)/\Gamma,\qquad
 p[u,v]=(h(u),h(v)),\quad \sigma(h(v))=[v,v].
\end{equation}
The action is diagonal. The base is the second factor.
Holding \(u\) fixed defines the flat connection, makes
\(p\) horizontal for the product connection on \(X\times X\)
and gives the diagonal section a nonzero vertical derivative.
Local inverses \(s\) of \(h\) give its coefficient
\(Q_x=S(s,x)\). All local solutions differ from these by
projectivities, by \S\ref{pr:sub-analytic}. A projectivity
can move the image domain, so allowing all solutions means
allowing all identifications of its projective completion.

To see uniqueness, identify two candidate covering fibers
over \(x\) by lifting their projections with the marked
points matched. This extends uniquely to a projectivity
by Proposition~\ref{uc:prop-five}. Locally along the
marking the identification is analytic, by the local formula \(p_{2,x}^{-1}p_{1,x}\) for
the two projections onto \(X\). In flat frames both projections are independent of
the base on a small product neighborhood. The projectivity
is therefore locally constant in these frames, since its
germ determines it. This proves uniqueness with the stated
covering and domain conditions
\citep[D18-2039, P93-08]{IVDossier93}.

Conversely, from the transverse section and connection alone
one obtains a germ. In a flat frame where the marking is
\(s(x)\), the first coordinate of \(p\) must be \(s^{-1}(u)\).
For the uniformizing connection this germ recovers the
whole domain by continuation into \(X\). Indeed no branch
of \(h\) on \(U\) extends across a boundary point as a map
to \(X\). Such an extension would map a small disk into
an evenly covered neighborhood. On the adjacent part of
\(U\) it would lift by one inverse branch of \(h\) to the
identity, forcing the boundary point to be in \(U\).
This explains the maximality assertion on scan~132.
Changing the target to a compactification would change
this test.

\subsection{The plane cover and its point at infinity}
\label{uc:sub-plane}

For the sphere the deck group is trivial since every
projectivity has a fixed point. The word ``continuous'' in
the parenthesis on scan~129 would allow the antipodal map.
Only holomorphic automorphisms occur here.

When \(U=\mathbf C\), the translation calculation in
Proposition~\ref{uc:prop-five} gives the additive line,
the multiplicative group and elliptic curves. No origin
is needed. The translation groups are intrinsic, since
a biholomorphism lifts to an affine map and conjugates
translations to translations. The coordinate \(u-v\) in
\eqref{uc:eq-cover} is a tangent vector at the base point.
For an invariant one-form \(\eta\ne0\) write \(w=\eta(V)\)
for its value on that vector. After a constant rescaling
of the plane coordinate, \(w=u-v\). Hence
\begin{equation}\label{uc:eq-plane}
 \widetilde X=T_X,\qquad \sigma=0,\qquad
 dw+\eta=0,\qquad \sigma'=\infty .
\end{equation}
Rescaling \(\eta\) rescales both terms. The horizontal
distribution is affine and moves the zero section. These
are the algebraic formulas sought on scans~129--132
\citep[E09--E11 and E19]{IVPro93b}.
For the first two curves they read
\[
\begin{array}{c|c|c|c|c}
 X&\eta & p_1(x,w)& Q_x &\mu(x)=-2Q_x\\ \hline
 \mathbf A^1 &dx & x+w &0 &0\\
 \mathbf G_m & dx/x & x\exp w & 1/(2x^2) & -1/x^2 .
\end{array}
\]
On the elliptic curve \(p_1\) is translation by the image
of \(w\) under the complex Lie exponential in this frame.

The section \(\sigma'\) can also be found without a plane
coordinate. It is the \emph{unique horizontal section
disjoint from the marking}. Indeed such a section corresponds
in a flat frame on the cover to a constant point outside
the image of \(v\mapsto v\). The only choice is infinity.
In particular among algebraic sections the same condition
singles out the section displayed in \eqref{uc:eq-plane}.
On \(\mathbf A^1\) every finite constant in the flat frame
also gives a horizontal section, meeting the marking once.
For \(\mathbf G_m\) any nonidentity deck translation fixes
only infinity, as on an elliptic curve.

Although \(x\exp w\) has algebraic Taylor coefficients and
an invertible linear term on \(\mathbf G_m\), an algebraic
map of the entire tangent fiber to \(\mathbf G_m\) is
constant, by the units of \(\mathbf C[w]\). The same holds
for a map to an elliptic curve, by extension to
\(\mathbf P^1\) and Riemann--Hurwitz. Thus the formal
isomorphism of \S\ref{pr:sub-formal} can be algebraic at
every finite order while the covering itself is transcendental.

\subsection{Invariant connections on a one-dimensional torsor}
\label{uc:sub-torsor}

The last two sheets of this discussion ask for the
algebraic construction over a base on which \(2\) is
invertible \citep[scans~139--140]{GrothCote93}. The text
moves between affine and projective connections. The
middle zero in its three entries specifies the projective
normalization. A choice of horizontal infinity is extra.
Compare the reading of pp.~138--139 by Claude Opus~5.5 and those in,
\citep[U3, P2 and Q4]{IVKOne98} and
\citep[CL-SA03-808--809 and problem MP-SA03-126]{IVDossier93}.
We can make the distinction on the base itself.

Let \(X\) be a torsor under a smooth group \(H/S\) of relative
dimension one. Let \(L\) on \(S\) be the descent of
\(\omega_{X/S}\) by translations. Use an invariant frame
\(\eta\) locally on \(S\). A projective connection here
means a transverse triple up to isomorphism as in
Theorem~\ref{pr:thm-third}. Invariance refers to the given
action, with the marked bundle carrying its natural action.

\begin{proposition}[The square on the base]\label{uc:prop-square}
There is a canonical invariant projective connection. Relative
to it the invariant projective connections are the sections
of \(L^{\otimes2}\). For the parameter \(a\eta^2\), the
scheme of invariant horizontal sections is given in \(L\) by
\[
  (r\eta)^2=a\eta^2 .
\]
Every such section is disjoint from the marking. Thus
forgetting the invariant affine reduction is the square map
in this normalization.
\end{proposition}
\begin{proof}
The frame \(\eta\) gives a canonical second-order displacement
\(z\) along the diagonal. Indeed for \(\eta=f(x)\,dx\) put
\[
 z=f(x)\Delta x+\tfrac12 f'(x)(\Delta x)^2
 \pmod {(\Delta x)^3}.
\]
It is the unique displacement vanishing at the diagonal whose
differential in the moving variable agrees with \(\eta\)
through degree one. This proves coordinate independence and
translation invariance. In the formal group of a local
trivialization it is the truncated logarithm. In fact if
the group law begins \(u+v+buv\), the change
\(u\mapsto u-bu^2/2\) makes it additive through degree two.
This accounts for the Campbell--Hausdorff splitting on the
sheet without dividing by any higher factorial.

By the second-jet identification in
\S\ref{pr:sec-third} we have an invariant frame for the
pointed projective line, with coordinate \(z\) on the
affine part. The factor \(f\) and shift \(f'/(2f)\)
in \eqref{pr:eq-change} make \(a_0=\eta,\ a_1=0\).
The remaining entry is \(a_2=a\eta\), with \(a\) from
\(S\) exactly for an invariant connection. Thus
\begin{equation}\label{uc:eq-invariant}
 d+\begin{pmatrix}0&a\\1&0\end{pmatrix}\eta,\qquad
 dz=(-1+az^2)\eta .
\end{equation}
For \(\eta\mapsto u\eta\), \(u\) a unit on \(S\), one has
\(z\mapsto uz\) and \(a\mapsto a/u^2\).
This gives both the asserted parameter and the splitting
description on scan~139. Indeed a splitting with image
the graph over \(L^{-1}\) in \(L\oplus L^{-1}\) is
specified by a map \(L^{-1}\to L\).

An invariant section is constant along the fibers in this
frame. At the marking \(z=0\) the right side is nonzero,
so an invariant horizontal section lies in the chart
\(r=1/z\). There \(dr=(r^2-a)\eta\), proving the claim
even on nonreduced bases.
\end{proof}

The value \(a=0\) gives \eqref{uc:eq-plane}. Locally on
the base its frames have an invariant reduction to
translations preserved by the connection. Conversely an
invariant reduction of this kind puts the matrix into the
Lie algebra of translations after a change of frame from
the base. Its trace-free representative has determinant
zero, forcing \(a=0\). Globally translations use the
line \(L^\vee\) of displacements. In a field of characteristic
different from two, \(a\ne0\) gives a torus reduction by the
unordered pair of eigenlines, split once \(\sqrt a\) is
adjoined. Over a general base this argument works for a
\emph{unit} \(a\). Over the zero locus the quadratic scheme
has a double point in each geometric fiber. Thus uniqueness
for \(a=0\) counts geometric points, and existence alone
does not distinguish the canonical member over an
algebraically closed field.

\paragraph{How much invariance is automatic?}\label{uc:par-flat}
On a proper smooth genus-one torsor with geometrically
connected fibers every projective connection is invariant.
Indeed global quadratic differentials descend from \(L^2\)
by \(f_*\mathcal O_X=\mathcal O_S\) for the structure map
\(f\). Over \(\mathbf C\), all horizontal sections are
then invariant as well. For \(a=0\) this was proved on
the plane cover. For \(a\ne0\), set \(b^2=a\).
In the coordinate \((r-b)/(r+b)\) transport acts by
multiplication by \(\exp(2b\int\eta)\). These multipliers
cannot be one on both generators of a lattice. Only the two
constant eigenlines survive. Over any algebraically closed
field of characteristic zero the same conclusion follows
by defining the curve, the data and the section over a
finitely generated subfield, embedding it in \(\mathbf C\)
and testing equality after this extension.

On nonproper groups even the transversality in the problem
allows other horizontal sections. Besides the example on
\(\mathbf A^1\), on \(\mathbf G_m\) with \(\eta=dx/x\)
take \(2b=n\), a nonzero integer. Then
\[
 \frac{r-b}{r+b}=C x^n,\qquad C\in\mathbf C^*,
\]
is an algebraic horizontal section in projective coordinates.
At \(C x^n=1\) it passes through the marking. Thus the
qualification about invariance in the count on scan~140
is essential.

\section{Cusp data and the affine space of connections}

\label{uc:sec-cusp}

Grothendieck's tentative pole criterion on scans~135--136
leads to a precise count. To interpret it one has to decide
what is fixed. Regular singularity of the reduced equation
allows a double pole by Theorem~\ref{pc:thm-fuchs}.
Takhtajan fixes its leading term
\citep[\S\S2.1--2.2, (1)--(3), pp.~2--3]{ConnTakhtajan2015}.
Then \emph{differences} have at most simple poles. This is the distinction drawn by Claude Opus~5.5 on pp.~134--137 and in,
\citep[SA03-R93-07--08 and K93-02]{IVOpus99} and
\citep[CL-SA03-802, MP-SA03-122]{IVDossier93}. We keep the
two affine spaces separate, since the connection obtained
by filling in the punctures need not be the one given by
uniformization.

\begin{proposition}[The cusp coefficient and fixed principal parts]
\label{pc:prop-cusp-space}
Let \(\widehat X\) be a compact connected complex curve of genus
\(g\), let \(D\) be a reduced divisor of degree \(\nu\), and put
\(X=\widehat X\setminus D\). On the hyperbolic range
\(2g-2+\nu>0\), the uniformizing projective connection has at
each puncture the expansions
\[
Q_q=\frac1{2q^2}+O(q^{-1}),\qquad
c-c_q=\bigl(-q^{-2}+O(q^{-1})\bigr)(dq)^2.
\]
These leading coefficients are independent of the local parameter.

For an actual meromorphic projective connection \(Q_*\) on
\(\widehat X\) with poles of order at most two on \(D\) and no
other poles, the connections with the same double-pole coefficients
are exactly
\[
Q_*+H^0(\widehat X,K_{\widehat X}^{\otimes2}(D)).
\]
The dimension of the translation space is
\[
\begin{cases}
3g-3+\nu,&g\ge2,\\
\nu,&g=1,\ \nu>0,\\
1,&g=1,\ \nu=0,\\
\max(0,\nu-3),&g=0.
\end{cases}
\]
\end{proposition}
\begin{proof}\label{pc:prop-cusp-space:proof}
Here is why the logarithmic coordinate used in this
calculation exists. A peripheral loop generates an infinite
cyclic subgroup of the surface group in the stated range.
Indeed, in the free presentation obtained by omitting one
peripheral generator, that generator is the inverse of the
product of the handle commutators and the remaining loops,
a nonempty reduced word. The peripheral deck transformation
is parabolic. Otherwise it would be hyperbolic, conjugate
to a dilation of \(\mathbb H\), whose cyclic quotient is a
round annulus of finite modulus by taking logarithms.
The punctured coordinate disk lifts to this quotient with
winding number of absolute value one. A holomorphic map of
a punctured disk into such an annulus extends across zero
with nonzero value, a contradiction.

The parabolic cyclic quotient is a punctured disk with
coordinate \(q=e^{2\pi i\tau}\), for \(\tau\) in the upper
half-plane. The lift extends by boundedness, now with a
simple zero by winding number. So \(q\) is a local parameter.
The local developing map is \(\tau=(2\pi i)^{-1}\log q\), and
\[
\frac{\tau''}{\tau'}=-\frac1q,\qquad
\frac{\tau'''}{\tau'}=\frac2{q^2},\qquad
S(\tau,q)=\frac1{2q^2}.
\]
Its reduced equation has independent solutions \(q^{1/2}\) and \(q^{1/2}\log q\), and Theorem~\ref{pc:thm-fuchs} makes it regular singular. The source coefficient is exactly
\[
c-c_q=-\frac{(dq)^2}{q^2}.
\]
For another parameter \(q=aw+O(w^2)\), \(a\ne0\), the coefficient of \(w^{-2}\) in \(Q(q)(q')^2\) is the same as the coefficient of \(q^{-2}\) in \(Q(q)\). The extra Schwarzian is holomorphic. Thus the leading coefficient is intrinsic. In any parameter the cusp expansions are \(Q=1/(2q^2)+O(q^{-1})\) and \(c-c_q=(-q^{-2}+O(q^{-1}))(dq)^2\).

Subtraction of \(Q_*\) is intrinsic by the chain rule.
The difference has at most simple poles exactly when the
double coefficients agree. Conversely adding any such
quadratic differential preserves the prescribed terms.
For \(g\ge2\) the dual obstruction space \(H^0(K^{-1}(-D))\)
vanishes by degree. For \(g=1\), \(K\) is trivial, and for
\(g=0\) the bundle \(K^2(D)\) has degree \(\nu-4\).
Riemann--Roch and duality now give the table
\citep[Tag~0BS6]{Stacks}. The condition \(D\ne0\) in
the genus-one calculation is explicit on scan~137.
\end{proof}

\subsection{The coefficient on an open algebraic curve}
\label{uc:sub-algebraic}

On scan~131 the letters a), b), c) denote respectively the
bundle, the connection and the transverse section.
Deligne's equivalence
\citep[II, Theorem~5.9, p.~97]{ConnDeligne1970} algebraizes
a holomorphic flat vector bundle as a regular algebraic one,
with full faithfulness for horizontal maps. It applies to
the bracket bundle by transporting the bracket as a
horizontal tensor. The Killing form remains nondegenerate
and its isotropic conic recovers the projective bundle
by Proposition~\ref{cd:prop-frames}. Indeed the
isotropic lines in the trace-free matrices are generated
by nilpotents of rank one. Their kernels are the points
of the projective line. A transverse section still needs an
argument. For instance, \(x\mapsto e^x\) in the trivial
flat projective line on \(\mathbf A^1\) is transverse and
is transcendental \citep[E12--E14]{IVPro93b}.

\begin{theorem}[Algebraicity over the complex numbers]
\label{uc:thm-fixed}
For a smooth connected algebraic curve \(X\) of finite type
over \(\mathbf C\), the uniformizing projective connection
is algebraic, including its marking. In every algebraic
étale parameter \(x\) on an open set the coefficient
\(\mu(x)=-2Q_x\) is regular there. On the smooth completion
the connection is regular singular at every omitted point.
\end{theorem}
\begin{proof}
Use the compactification argument of
\citet[B15 and B17]{IVPro93b}. On the completion \(C\)
choose a holomorphic projective connection, for example
its own uniformizing connection. This is algebraic. Indeed
the normalized bundle of Theorem~\ref{pr:thm-third} is
algebraic and giving a connection amounts to splitting
the sequence of its infinitesimal projective automorphisms
over vector fields. In a trivialization this means lifting
a vector field by adding a vertical projective vector field.
The transition maps are algebraic by
\eqref{pr:eq-change}, so the splitting algebraizes by
\citet[\S12, Theorems~1--2, p.~19]{IVSerre94}.

In the hyperbolic range the difference on \(X\) extends
to a holomorphic section of \(K_C^2(2D)\) by
Proposition~\ref{pc:prop-cusp-space}. This too is algebraic
by the same comparison on \(C\). In the remaining open
cases use \eqref{uc:eq-plane}. At infinity the additive
coefficient stays zero and the multiplicative coefficient
has the same double pole in \(1/x\). In each case the
regular singularity follows from the pole bound. Finally
the normalized construction with \(q_x=-Q_x/2\) retains
the algebraic section \(z=0\). Its restricted first-jet
operator is the one in Proposition~\ref{pr:prop-scalar}
\citep[scan~135]{GrothCote93}.
\end{proof}

\begin{proposition}[The two connections on the three-puncture sphere]
\label{pc:prop-three-punctures}
On \(\mathbf P^1\setminus\{0,1,\infty\}\), the uniformizing
coefficient is
\[
Q_{\mathrm{cusp}}(z)=\frac12\left(
\frac1{z^2}+\frac1{(z-1)^2}-\frac1{z(z-1)}\right).
\]
The unique projective connection with at most simple poles at these
three points, relative to the holomorphic coordinate structures, is
\(Q_{\mathrm{simple}}=0\). Translation by
\(Q_{\mathrm{cusp}}(z)(dz)^2\) is the exact affine bijection between
the two specified singleton spaces. Both coefficients are rational.
\end{proposition}
\begin{proof}\label{pc:prop-three-punctures:proof}
The leading coefficients at zero and one are \(1/2\). With \(w=1/z\), the Schwarzian of the coordinate change is zero, and
\[
Q_{\mathrm{cusp}}(1/w)w^{-4}
=\frac1{2w^2}\left(1+\frac1{(1-w)^2}-\frac1{1-w}\right),
\]
whose leading coefficient at zero is again \(1/2\). No other poles occur. The difference of two connections with these principal parts would be a section of \(\mathcal O(-1)\), hence zero. The uniformizing connection has these cusp data, so it equals the displayed rational coefficient.

The standard projective structure on \(\mathbf P^1\)
restricts to the member with at most simple poles considered
on scan~138. Its peripheral monodromy is trivial. The
uniformizing member has a logarithm at each cusp. This
separates the two readings of the example on scan~115,
compared by Claude Opus~5.5 on pp.~114 and~137 and in
\citep[B18]{IVPro93b}.
\end{proof}

\paragraph{The same uniqueness over a base.}\label{uc:par-relative}
Let \(C/S\) be a Brauer--Severi curve and \(D\) a
relative effective Cartier divisor finite étale of degree
\(\nu\le3\). On the split curve use the product with the
diagonal marking and trivial relative connection. Base
projectivities preserve this construction, so it descends.
In the class obtained by allowing differences in
\(\omega_{C/S}^2(D)\) it is unique universally. Indeed
locally after splitting and trivializing a line from the
base this line is \(\mathcal O(\nu-4)\), with zero direct
image after every base change. Equivalently one can split
\(D\) as well and work locally with each point a linear
factor. Use the integral normalized class of
Theorem~\ref{pr:thm-third} here. Identifying that class
with all transverse triples requires \(2\) invertible.
This proves the relative assertion for the simple-pole
condition, without any family of analytic coverings.

\subsection{Moving the marked points}
\label{uc:sub-marks}

The exact sequence on scans~136--138 answers two questions
at once. It gives the obstruction to assigning simple
coefficients independently and explains where the cotangent
space of moduli enters
\citep[U1--U2, Q1--Q3 and R1--R2]{IVKOne98}
\citep[CL-SA03-803--807, MP-SA03-123--125]{IVDossier93}.
Work again over \(\mathbf C\), with \(K=K_C\),
\(T=K^{-1}\). The conormal of the reduced divisor \(D\)
is \(K|_D\), so
\[
 0\longrightarrow K^2\longrightarrow K^2(D)
 \longrightarrow K|_D\longrightarrow0.
\]
At \(p\in D\) the last arrow sends a simple term
\(b(dx)^2/x\) to \(b\,dx|_p\). Duality identifies the
connecting map with the dual of evaluation of vector fields.
In fact the pairing is the sum of the residues of their
contractions with the prescribed parts. Writing
\(W=H^0(T)/H^0(T(-D))\), we get
\begin{equation}\label{uc:eq-eval}
 0\to H^0(K^2)\to H^0(K^2(D))\to
 \bigoplus_{p\in D}K_p\to W^\vee\to0 .
\end{equation}
For genus zero the vector fields are quadratic polynomials
in an affine coordinate times \(\partial_x\). Evaluation
has rank \(\min(\nu,3)\), by interpolation. For genus one
the fields are translations and the rank is
\(\min(\nu,1)\). These are the dimensions of the kernel of
\(H^1(K^2)\to H^1(K^2(D))\). In particular the isolated
zero near the genus-zero heading on scan~137 cannot apply to
the full space of vector fields there.

For \(2g-2+\nu>0\) the middle space \(H^0(K^2(D))\)
is canonically the cotangent space to the stack of smooth
pointed curves at the given object. Indeed over the dual
numbers a deformation is locally trivial with marked
sections fixed, using parameters at the marks. Changes of
trivialization differ from the identity by vector fields
vanishing at the marks. Gluing gives \(H^1(T(-D))\).
Duality gives the assertion. This argument also covers
three marks on the sphere and one on a torus. Compare
\citet[p.~1, \(2g+\nu>3\)]{IVKZ98} and
\citet[pp.~2, 21 and 31, Theorem~11 and Corollary~18]{CSWolpertNodes}.
Forgetting order preserves the description at the object
with its stabilizer action. It need not give the cotangent
of the coarse space. At a square torus with the origin
marked, rotation by \(i\) negates \((dx)^2\). Pullbacks
from the coarse space are invariant.

For the proposal to center the marks on a genus-one curve,
let \(E=\operatorname{Pic}^0 C\) and \(\nu>0\).
The possible centers \(o\) satisfy
\(\mathcal O_C(\nu o)\simeq\mathcal O_C(D)\).
After choosing a temporary origin this is a fiber of
\([\nu]:E\to E\), intrinsically a torsor under \(E[\nu]\).
It has degree \(\nu^2\), étale when \(\nu\) is invertible
\citep[Tags~0BFG and~0BFH]{Stacks}. A center gives the
zero-sum description on scan~137. To forget the center
one must allow translations by \(\nu\)-torsion. Even on
the family of divisors \(\{0,p\}\) on a fixed complex
elliptic curve there is no algebraic choice for all
\(p\ne0\). Such a choice would extend by properness to a
section of \([2]\), contradicting multiplicativity of degrees.

\subsection{One puncture on a torus, four on a sphere}
\label{uc:sub-elliptic}

Take the second example from scan~115. In contrast with
the three-punctured sphere, \eqref{uc:eq-eval} now leaves
one constant undetermined. This is the accessory parameter
of Lamé's equation studied by Keen, Rauch and Vasquez
\citep{IVKRV98}. See also the account of the accessory
parameter problem in \citet[pp.~1--2]{IVBogo98}. We use the common cover of
\citet[\S\S2.1--2.2, pp.~52--53]{IVKSWY98} to read the
constant from a simple coefficient on the sphere.

Write \(E=\mathbf C/\Lambda\), with coordinate \(x\) on
the plane. Set
\[
 t=\wp_\Lambda(x),\qquad (t')^2=F(t)=4t^3-g_2t-g_3,
 \qquad F(t)=4\prod_{j=1}^3(t-e_j).
\]
The three \(e_j\) are the values at nonzero half-periods.
For the group law see
\citet[Theorem~15.1, pp.~1--3]{IVSuth98}.
Write \(Q_E\) for the coefficient on \(E\setminus\{0\}\)
in the frame \(dx\), and \(Q_S\) for the coefficient in
the coordinate \(t\) of the punctured sphere \(S\) of
Figure~\ref{uc:fig-torus}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node (top) at (0,0) {\(E\setminus E[2]\)};
\node (left) at (-3.75,-1.7) {\(E\setminus\{0\}\)};
\node (right) at (3.75,-1.7)
 {\(S=\mathbf P^1\setminus\{e_1,e_2,e_3,\infty\}\)};
\draw[->] (top) --node[above left]{\([2]\)} node[below right]{\(4\)} (left);
\draw[->] (top) --node[above right]{\(\wp\)} node[below left]{\(2\)} (right);
\node at (-3.75,-2.46) {\(\tfrac12\wp+B\)};
\node at (3.75,-2.46) {\([ (t-e)^{-1}]Q_S=c_e\)};
\end{tikzpicture}
\caption{The two unramified covers of
\citet[\S2.1]{IVKSWY98}, with degrees beside the arrows.
The left map takes all four deleted points to zero. The
right map takes them to the four different branch values.
Comparing pullbacks gives \(B=e+F'(e)c_e/4\).}
\label{uc:fig-torus}
\end{figure}

\begin{proposition}[Conversion of the accessory parameter]
\label{uc:prop-torus}
For a unique complex number \(B\) one has
\begin{equation}\label{uc:eq-accessory}
 Q_E(x)=\tfrac12\wp_\Lambda(x)+B,\qquad
 Q_S(t)=\tfrac12\left(\frac{F'(t)}{F(t)}\right)^2
                  +\frac{4B-16t}{F(t)} .
\end{equation}
For any root \(e\) of \(F\), the simple coefficient
\(c_e\) determines the same \(B=e+F'(e)c_e/4\).
\end{proposition}
\begin{proof}
In the translation frame \(Q_E\) is elliptic with just
one pole modulo \(\Lambda\). Its double coefficient is
\(1/2\) by Proposition~\ref{pc:prop-cusp-space}, and the
residue of \(Q_E\,dx\) vanishes by the residue theorem.
Subtraction of \(\wp/2\) thus leaves a constant. In
particular the local equation is
\(Y''+(\wp/4+B/2)Y=0\).

Uniformization pulls back along a covering since the
composite with a universal cover is a universal cover.
Thus the two arrows give
\[
 2\wp(2x)+4B=Q_S(t)F(t)+S(t,x).
\]
The tangent at \((t,t')\) on the cubic has slope
\(F'/(2t')\). Comparing the sum of the three intersection
abscissas with the square of this slope divided by four,
and differentiating \((t')^2=F(t)\), gives
\[
 \wp(2x)=-2t+\frac{(F')^2}{16F},\qquad
 S(t,x)=\frac{F''}{2}-\frac{3(F')^2}{8F}.
\]
This proves \eqref{uc:eq-accessory}. At a root \(e\)
the first term of \(Q_S\) contributes \(F''(e)/(2F'(e))\)
to the simple coefficient. Since \(F''(e)=24e\), the
sum is \(4(B-e)/F'(e)\), as asserted.
\end{proof}

To compare parameters directly, put
\[
 d=e_1-e_2,\qquad z=(t-e_2)/d,\qquad
 \lambda=(e_3-e_2)/d .
\]
In \citet[Lemma~2.1, (2--3), p.~53]{IVKSWY98} the free
term is \(c(\lambda)/(z(z-1)(z-\lambda))\). The other
terms have no simple part at zero. Thus
\(d c_{e_2}=c(\lambda)/\lambda\), or
\begin{equation}\label{uc:eq-komori}
 B=e_2+d\,c(\lambda).
\end{equation}
The coordinate \(x\) is itself an integral, but
\(dx=dt/t'\) is algebraic on the cubic. So is the
translation connection of \eqref{uc:eq-plane}. Formula
\eqref{uc:eq-accessory} settles algebraicity on this curve
without computing the complex constant in advance.
For a square or a hexagonal lattice an automorphism
\(x\mapsto ux\) with \(u^2\ne1\) preserves the puncture.
As \(u^2\wp(ux)=\wp(x)\), invariance forces \(B=0\).

\section{Uniformization in families and fields of definition}
\label{uc:sec-family}

The last question of scan~115 is whether one can dispense
with the topology of \(\mathbf C\). A necessary distinction
is already visible on a constant compact family of genus
at least two. If \(Q_0\) is a projective connection on the
curve and \(\theta\ne0\) a holomorphic quadratic differential,
\(Q_0+e^s\theta\) is algebraic on every fiber over the
affine line but fails to be algebraic in \(s\). Evaluate
at any point where \(\theta\ne0\)
\citep[B16]{IVPro93b}. For uniformization the constant
family gives a constant answer. The obstruction comes
instead from the variation of the curve.

For closed surfaces of genus at least two this is part of
the relation between the Fuchsian section and the
Weil--Petersson form. Zograf and Takhtadzhyan differentiate
the Schwarzian of the covering in Schottky coordinates.
The antiholomorphic derivative eliminates the holomorphic
coordinate terms. The variation of the uniformizing map
pairs with the harmonic Beltrami differentials to give the
metric \citep[Theorem~2 and Remark~3, pp.~310--311]{IVZT98}.
In simultaneous uniformization the same distinction has a
geometric expression. Holding the second surface fixed
gives a holomorphic Bers section. Putting the conjugate of
the first there gives the Fuchsian section on a maximal
totally real diagonal \citep[\S2.2, pp.~1745--1746 and
\S6.1, pp.~1766--1767]{IVLou98}. See also the reading of the family question on p.~114 by Claude Opus~5.5 and that in \citep[F06]{IVPro93b}.

\subsection{Which families admit the uniformizing section?}
\label{uc:sub-isotrivial}

\begin{theorem}\label{uc:thm-family}
Let \(C\to S\) be a smooth proper family of geometrically
connected curves of genus \(g\) over a connected smooth
complex algebraic variety. Let \(D\) be a finite étale
divisor of degree \(\nu\), possibly empty, and put
\(X=C\setminus D\). Suppose \(2g-2+\nu>0\).
The following conditions are equivalent.
\begin{enumerate}
\item The fiberwise uniformizing connections on \(X\) are
given by an algebraic relative projective connection.
\item They are given by a holomorphic relative projective
connection.
\item All the complex pairs \((C_s,D_s)\) are isomorphic.
\end{enumerate}
No regularity over \(D\) in the family is assumed in the
second condition.
\end{theorem}
\begin{proof}
Only the two implications starting with the second and
third conditions require proof. We give a holonomy
argument that also works with punctures.

\emph{Constancy of the character.}
Locally on the analytic base choose a section of \(X\)
and a topological marking. A smooth trivialization of the
pair is obtained by lifting base directions on the proper
family, choosing the lifts tangent to \(D\) there, and
integrating along short radial segments. Use a holomorphic
coordinate near the section and prescribe the initial
two-jet of a developing chart. For each marked loop the
holonomy is holomorphic in the base. Indeed cover a
representative in one fiber by a finite chain of coordinate
disks. Solve the reduced equation in the relative disks
with holomorphic initial data, passing between disks at
local holomorphic sections of their overlaps. Successive
integration on smaller disks converges normally with
parameters, and matching a two-jet fixes the intervening
projectivity. Close loops representing the same marked
class give the same continuation.

For each loop the square of the trace of a determinant-one
lift is now holomorphic and real, since the representation
on each fiber is conjugate into \(\mathrm{PSL}_2(\mathbf R)\).
It is therefore constant. The same holds for traces of
consistent local lifts of any finite collection of words,
by continuity of the choice of sign.

\emph{Constancy up to conjugacy.}
Choose a hyperbolic element \(A\) and another element \(B\)
moving both fixed points off the fixed pair. To justify
the choice, the group is discrete, torsion-free and
nonabelian by the surface presentation. If all nonidentity
elements were parabolic, two with different fixed points
would give a hyperbolic product after taking high powers,
as one sees using upper and lower unipotent matrices.
If they shared a fixed point they would commute.
Two hyperbolic elements sharing just one fixed point
violate discreteness, since conjugating a triangular
matrix by powers of a diagonal one would give a convergent
sequence of distinct elements. The stabilizer of the pair
in a torsion-free real group consists of dilations.
Hence some conjugate of \(A\) has disjoint fixed pair,
and a sufficiently high power of it serves as \(B\).

Diagonalize \(A\) with ordered eigenvalues, then scale so
the upper right entry of \(B\) is one. The traces of
\(B,AB\) fix the two diagonal entries of \(B\), and its
determinant fixes the nonzero lower left entry.
Now \(1,A,B,AB\) span the matrix algebra, by their
diagonal and off-diagonal parts. The traces against these
four matrices recover each remaining generator by the
nondegenerate trace pairing. Thus the representation is
locally constant in these frames.

The image disk has boundary through the fixed points of
both \(A\) and \(B\), so its circle is determined. Its
side is determined by the continuously varying developed
base point. Each \(X_s\) is therefore the quotient of the
same disk by the same group. The resulting isomorphisms
extend to the pairs. Indeed they match the finitely many
ends, so the punctures are removable in target coordinates.
On compact curves the isomorphisms are algebraic by
GAGA. Connectedness gives the third condition.

\emph{Algebraic descent.}
Conversely, an isotrivial family of these pairs is locally
a product for the étale topology. Here are details to avoid
assuming the existence of a universal family on a coarse
space. Embed by \((\omega_{C/S}(D))^{\otimes3}\), of fiber degree
at least \(2g+1\). Its higher fiber cohomology vanishes,
so its sections form a vector bundle compatible with base
change \citep[Tags~0H2V and~0D4E]{Stacks}. In a local frame
record the spaces of equations of the curve and the divisor
in one sufficiently high degree. The ideal sheaves are flat
over the base. Relative Serre vanishing and generation give
a map to a product of Grassmannians and recover both schemes
from these equations.

All its closed values are in one projective linear orbit
by functoriality of the embedding. The orbit is locally
closed. Indeed it is constructible by Chevalley's theorem
\citep[Tag~054K]{Stacks}, hence contains a dense open in
its closure, and translates of this open cover the orbit.
The map factors through the reduced orbit since \(S\)
is reduced and of finite type over \(\mathbf C\). The
orbit map from the projective linear group is smooth,
by generic smoothness in characteristic zero and translation,
so has étale local sections
\citep[Tag~055U]{Stacks}. This gives the asserted local
products. Pull back the fixed algebraic connection of
Theorem~\ref{uc:thm-fixed}. On overlaps the two pullbacks
agree on every complex fiber by functoriality under
isomorphisms, hence agree on the reduced overlap. Descent
gives the first condition.
\end{proof}

The hyperbolicity assumption is necessary. A varying
family of elliptic curves has the algebraic relative
connection \(a=0\) of Proposition~\ref{uc:prop-square},
uniformizing on every fiber. Genus-one torsors give the
same example. A rational curve with at most two punctures
uses the sphere, additive or multiplicative model, after
an étale local choice of coordinates preserving the marked
set. The formulas descend by their invariance.

\subsection{How many constants does the equation require?}
\label{uc:sub-field}

Failure to vary holomorphically does not by itself compute
a field of definition. To do this in examples we use the
\emph{rank} of the antiholomorphic derivative. We work
over any fixed countable subfield \(k\subset\mathbf C\).
Here ``almost every'' refers to Lebesgue measure in the
specified complex parameters. Nothing in that quantifier
selects a curve defined over a number field.

Fix \(n=m+3\) points \(a_1,\ldots,a_m,0,1,\infty\)
on the sphere, all distinct. Write \(\mathbf a=(a_i)\)
and use \(p\) for the finite points among the \(n\).
There are two cases.
\begin{enumerate}
\item Remove the \(n\) points, with \(m\ge1\).
\item Take \(n=2g+2\), \(g\ge2\), and the smooth compact
double cover
\[
  Y_{\mathbf a}:\quad y^2=t(t-1)\prod_{i=1}^{2g-1}(t-a_i).
\]
Keep all its ramification points.
\end{enumerate}
In the first case take the uniformizing connection on
the punctured sphere. In the second descend the uniformizing
connection of \(Y_{\mathbf a}\) away from the branch points.
The descent is possible by invariance under the involution.
In the two cases respectively the coefficient on the sphere is
\begin{equation}\label{uc:eq-fields}
 Q(t)=\sum_p\left(\frac{A}{(t-p)^2}
                   +\frac{c_p}{t-p}\right),\qquad
 A=\tfrac12\quad\text{or}\quad A=\tfrac38 .
\end{equation}
For the second value, take \(t-p=u^2\). The coefficient
upstairs is even and holomorphic. Downstairs
\(S(\sqrt{t-p},t)=3/(8(t-p)^2)\) and the remaining term
has at most a simple pole. This also applies in \(1/t\)
at infinity. Thus no polynomial part occurs, and
\[
 \sum_p c_p=0,\qquad \sum_p p\,c_p=(2-n)A .
\]
These two equations determine \(c_0,c_1\) from
\(\mathbf c=(c_{a_1},\ldots,c_{a_m})\).

\begin{theorem}[Field of definition in two families]
\label{uc:thm-independence}
For almost every \(\mathbf a\) in either case the \(m\)
entries of \(\mathbf c\) are algebraically independent
over \(k(\mathbf a)\). On the displayed models the smallest
subfield of \(\mathbf C\) containing \(k(\mathbf a)\)
over which the uniformizing connection is defined is
\(k(\mathbf a,\mathbf c)\). In the compact case its
transcendence degree over \(k(\mathbf a)\) is therefore
\(2g-1\) for almost every branch configuration.
\end{theorem}
\begin{proof}
\emph{The analytic input.}
For punctures the formula of Zograf and Takhtadzhyan is
\begin{equation}\label{uc:eq-derivative}
 \frac{\partial c_{a_i}}{\partial\bar a_j}
 =\frac{1}{2\pi}
 \left\langle\partial_{a_i},\partial_{a_j}\right\rangle .
\end{equation}
Here the metric is Weil--Petersson
\citep[Theorem~2, (3.7)--(3.9) and Remark~10,
pp.~157--158]{IVZTp98}. Their variation of the inverse
covering gives a sum of simple terms. The Ahlfors
variation formula identifies it with the quadratic
differential dual to the deformation, giving the displayed
pairing. See also \citep[p.~1858, (II)]{IVTZcone98}.
For the four-point problem compare the numerical
expansions in \citet[\S5.2, pp.~14--16]{IVBogo98}.

For the compact example the hyperbolic metric descends
to a sphere with angles \(\pi\). Indeed, under \(t=u^2\) a
smooth positive conformal factor upstairs acquires the factor
\(1/(4|t|)\) downstairs. The cone metric is the one of
\citet[\S2, (2)--(3), pp.~1859--1860]{IVTZcone98} by
uniqueness. Its local isometry into
the disk is a branch of the developing map upstairs. If
the descended metric is \(e^\phi|dt|^2\), substituting
\(e^\phi=4|s'|^2/(1-|s|^2)^2\) gives
\(\phi_{tt}-\phi_t^2/2=S(s,t)\). Thus the \(c_p\) in
\eqref{uc:eq-fields} are exactly those of Takhtajan
and Zograf \citep[Lemma~1, (4)--(6), p.~1860]{IVTZcone98}.
Their orders here are \(\alpha_p=1/2\), in \((0,1)\)
with sum \(g+1>2\), counting infinity. Their
Theorem~2 gives \eqref{uc:eq-derivative} for the conical
metric on the configuration space
\citep[(17)--(22), pp.~1865--1866]{IVTZcone98}.
In that proof the normalized solution of a
\(\bar\partial\)-equation assumes the values
\(\delta_{ij}\) at the moving points. Its integral formula
makes the derivative matrix, up to \(2\pi\) and conventions
for conjugation, inverse to the Gram matrix of
\[
 -\frac1\pi\left(\frac1{t-a_i}+\frac{a_i-1}{t}
                      -\frac{a_i}{t-1}\right)
\]
with weight \(e^{-\phi}\). These functions are independent
by their respective poles. In both cases the entries
\(c_{a_i}\) are real analytic and
\(M=\partial\mathbf c/\partial\bar{\mathbf a}\)
is invertible. The cusp formula uses the separate puncture
theorem, since \(\alpha=1\) is outside the open interval
in the conical theorem.

\emph{From the derivative to the constants.}
The graph of \(\mathbf c\) has real dimension \(2m\)
in complex dimension \(2m\). If its tangent vectors above
\(v\) and \(iv\) were complex multiples by \(i\), then
\[
 0=d\mathbf c(iv)-i\,d\mathbf c(v)=-2iM\bar v .
\]
Thus it is maximal totally real, the same uniqueness
mechanism as for the diagonal in \citet[Propositions~6.4--6.5,
pp.~1766--1767]{IVLou98}. Concretely, complexify the real
and imaginary parameters locally in the real analytic
parametrization of this graph. Its real tangent basis
is a complex basis of the ambient space, so the
complexification is locally biholomorphic. A polynomial
vanishing on an open piece would vanish on a complex
open set by the identity theorem in each variable.

Each nonzero polynomial over \(k\) therefore cuts out a
real analytic zero set of measure zero on the graph in
the given parameters. For clarity, locally at a zero a real
or imaginary part has a nonzero finite order derivative.
Choose a real direction in which a derivative of this
order is nonzero and shrink so it stays nonzero. On each
parallel line the zeros are isolated, so Fubini gives
the assertion on this neighborhood. Take a countable
cover. There are only countably many polynomials to
exclude. Outside their union all \(2m\) coordinates
are algebraically independent over \(k\).

\emph{Recovery in the given model.}
The two relations at infinity and \eqref{uc:eq-fields}
give the connection over \(k(\mathbf a,\mathbf c)\),
using the Schwarzian pullback for the double cover.
Regularity upstairs can be checked after extension to
\(\mathbf C\). Conversely, on the punctured sphere the
\(c_{a_i}\) are read off by Laurent expansion. On the
double cover take the coefficient in the étale coordinate
\(t\) off the ramification. Over any field of definition
\(K\supset k(\mathbf a)\) it belongs to \(K(t,y)\).
Invariance under \(y\mapsto-y\) puts it in \(K(t)\).
The same expansions now put every \(c_{a_i}\) in \(K\).
This last argument applies at every configuration.
\end{proof}

\paragraph{Consequences for the original question.}
\label{uc:par-consequence}
Already for the once-punctured torus the undetermined
constant need not be algebraic over the field of the
equation. Choose \(d=1\), \(e_2=-(1+\lambda)/3\),
\(e_1=e_2+1,\ e_3=e_2+\lambda\). For the punctured
sphere with coordinates \(0,1,\lambda,\infty\) the two
relations at infinity give \(c_0=1+(\lambda-1)c_\lambda\).
By \eqref{uc:eq-komori},
\(B=e_2+\lambda c_0\). Thus for almost every \(\lambda\)
the constant \(B\) is transcendental over \(k(\lambda)\).
This is a statement about values in the given algebraic
frame. The square and hexagonal examples show why the
qualification about the parameters matters.

For the compact curves take \(k=\overline{\mathbf Q}\).
An automorphism of \(\mathbf C\) fixing \(k(\mathbf a)\)
can move \(c_{a_1}\) at any configuration satisfying the
independence conclusion. For example extend the independent
entries to a transcendence basis, translate the first by
one and extend to the algebraic closure. It fixes the
displayed curve and moves its uniformizing connection.
Consequently even a rule for individual characteristic-zero
fields compatible with field isomorphisms cannot recover
complex uniformization on every curve. This supplies a
field obstruction in addition to the family obstruction
in Theorem~\ref{uc:thm-family}
\citep[scans~115 and~131--132]{GrothCote93}
\citep[D18-2029--2030 and 2041, MP-D18-402--403]{IVDossier93}.

\section{When a closed form determines transport}
\label{aj:sec-forms}

On a punctured line, \(dt/t\) has no algebraic primitive.
Still, between two infinitely near points \(x,y\) there is
a perfectly good integral,
\[
 \log\frac{t_y}{t_x}
 =\sum_{j\geq1}\frac{(-1)^{j-1}}{j}
       \left(\frac{t_y-t_x}{t_x}\right)^j .
\]
Over the rationals this is a finite sum at each order. It adds
on going from \(x\) to \(y\) to \(z\). Can one integrate
\emph{every} closed form in this sense, uniquely, even with
variable coefficients? A choice of origin changes an
integral by the difference of the two values of a section.
Grothendieck therefore asks the question on an affine space
with no chosen origin \citep[scans~142--154, especially
(26$'$), (31) and the note following the corollary]{GrothCote93}.

The hypothesis in the corollary deserves attention. In the
Pisa letter Grothendieck had asked how far smoothness could
be relaxed in recovering a stratification from a connection
\citep[\S1.9, p.~5, scan~7]{IVPisa99}
\citep[cote~6, scan~7, items~3--4]{IVProSix99}.
Here he assumes flatness of the module of differentials.
We give the answer for his \emph{stratifying} site. Its
thickenings admit local retractions over the base.
Passing to all thickenings would require a further argument.

\begin{theorem}[Integration along the diagonal]\label{aj:thm-main}
Let \(S\to T\) be a morphism of schemes, \(S\) a
\(\mathbf Q\)-scheme and \(V=\Omega^1_{S/T}\) flat over
\(\mathcal O_S\). Let \(E\) be any quasi-coherent module.
\begin{enumerate}
\item Ordinary stratifications on \(E\) correspond by
restriction to first order to integrable relative connections
\(\nabla\) on \(E\). Their morphisms are the horizontal
linear maps. With this linear part fixed, the same assertions
hold for affine transports and connections on torsors under
the additive sheaf \(E\).
\item For the corresponding coefficient sheaf
\(E_{\mathrm{str}}\) on the stratifying site the natural map
\[
 H^i_{\mathrm{str}}(S/T,E_{\mathrm{str}})
  \longrightarrow
 \mathbb H^i(S,E\otimes\Omega^\bullet_{S/T},\nabla)
\]
is an isomorphism for every \(i\). In degree one it takes
an affine transport to its first-order connection.
\item On the trivial torsor, evaluation at the origin
identifies the integrals with closed \(E\)-valued one-forms.
More precisely, reduction to first order induces
\[
  (J^\infty E)^{+\natural}
   \ \xrightarrow{\ \sim\ }\
  \ker\big(E\otimes V\xrightarrow{\nabla}
                  E\otimes\textstyle\bigwedge^2 V\big).
\]
Here \(+\) means zero constant term and \(\natural\) means
horizontal for the \emph{quotient} stratification defined in
\eqref{aj:eq-project}.
\end{enumerate}
\end{theorem}

For smooth schemes the Taylor construction is classical.
See Grothendieck \citep[pp.~345--350, 357]{IVCrystals99},
Berthelot and Ogus \citep[Construction~2.14 and
Theorem~2.15, pp.~2.19--2.21]{IVBO99} and the proof for
arbitrary modules in Book~II.A \citep[Theorem~1.47,
p.~23]{IVIIA99}. The smooth interpretation of the corollary on pp.~147--153 by Claude Opus~5.5 gives this case.
Its caution about mere flatness can be resolved for ordinary
transport when all positive integers are units.
The question about flatness is singled out in
\citep[U3]{IVKTwo99}, \citep[SA03-R93-11]{IVOpus99}
and \citep[CL-SA03-820--821, MP-SA03-131]{IVDossier93}.
We shall use the homogeneous terms of the diagonal
\emph{without} choosing Taylor coordinates. The key is
Lemma~\ref{aj:lem-gr}. Neither \(S/T\) nor \(E\) has to be flat.
Example~\ref{aj:ex-flat} has nonprojective differentials.
Example~\ref{aj:ex-artin} shows how existence and uniqueness
can both fail when the differentials cease to be flat.

Characteristic zero of a ring alone would be insufficient.
On the line over \(\mathbf Z\), \(d+dt\) on the trivial
line bundle is integrable. A stratification would reduce
modulo every prime \(p\). There its Taylor operators \(D_i\),
defined by expanding a section transported back from \(t+h\)
in powers of \(h\), satisfy \(D_1D_i=(i+1)D_{i+1}\) by
composition in two increments. But \(D_1=\partial_t+1\)
has \(D_1^p=1\), whereas \(p!D_p=0\). This is
\citep[Counterexample~1.49, p.~23]{IVIIA99}.

\subsection{First order and the class of an affine connection}
\label{aj:sub-first}

We work over an arbitrary base until we divide by positive
integers in Lemma~\ref{aj:lem-gr}. Write \(\Omega^q=\bigwedge^qV\).
Locally on \(S/T\), with rings \(A\to B\), write \(I\) for the
diagonal ideal and put
\[
 J^nE=((B\otimes_A B)/I^{n+1})\otimes_{B,1} E.
\]
We use the same letter for a sheaf on an affine and its module.
The base vertex is \(0\), the coefficient vertex \(1\).
Thus \(df=f_1-f_0\bmod I^2\). The sequence
\[
 0\longrightarrow E\otimes V\longrightarrow
 J^1E\xrightarrow{\varepsilon}E\longrightarrow0
\]
is exact even before any flatness assumption. Evaluation
on the diagonal splits over vertex \(1\) before tensoring.
The resulting additive splitting \(j(e)=e_1\) satisfies
\(f_0j(e)=j(fe)-e\otimes df\). Hence a splitting
\(\delta\) linear over vertex \(0\) is precisely
\(j-\nabla\) for a connection \(\nabla\)
\citep[scan~142, (1)--(6)]{GrothCote93}
\citep[U4--U5]{IVKOne98}.

The extension
\[
 \nabla(e\otimes\omega)=(\nabla e)\wedge\omega+e\otimes d\omega
\]
respects moving a scalar across the tensor sign by Leibniz.
In its square the mixed terms cancel, leaving exterior
multiplication by the \(\mathcal O_S\)-linear curvature
\(e\mapsto\nabla^2e\). Suppose this vanishes. The resulting
complex \(K\) of abelian sheaves gives \(H^i_{\rm dR}(S/T,E)\)
by hypercohomology on \(S\), with spectral sequence and maps
\[
 \begin{gathered}
 H^q(S,E\otimes\Omega^p)\ \Longrightarrow\
 H^{p+q}_{\rm dR}(S/T,E),\\
 H^i(\Gamma(S,K))\longrightarrow H^i_{\rm dR}(S/T,E)
       \longrightarrow H^i(S,E).
 \end{gathered}
\]
The first line starts on page \(E_1\) with differential
induced by \(\nabla\). The arrows below come from the row
\(q=0\) and projection onto degree zero, respectively.
The first arrow is invertible for affine \(S\) by
quasi-coherent acyclicity \citep[Tag~01XB]{Stacks}.
In degree zero one gets the global horizontal sections.

For a commutative square from \(S'/T'\) to \(S/T\), pull
back \(e\), send \(df\) to the differential of its pullback
and extend by Leibniz over \(S'\). This gives the pullback on
complexes of abelian sheaves and hence on cohomology. It includes
the projection of forms for an intermediate base. It gives no
general assertion that cohomology commutes with extension of
scalars. Short exact sequences of horizontal maps give long
exact sequences whenever they remain exact on tensoring with
each \(\Omega^p\). This holds for flat \(V\), since a flat
module is a filtered colimit of finite free modules
\citep[Tag~058G]{Stacks} and exterior powers commute with
these colimits. This specifies the exactness used in
\citep[scans~143--144, (7)--(15)]{GrothCote93}
and \citep[CL-SA03-810--813, D18-2043]{IVDossier93}.

Here is a test with horizontal maps. Over \(A=\mathbf Q[s]\)
take \(B=\mathbf Q[t]\), \(s=t^2\). The sequence
\[
 0\longrightarrow B\xrightarrow{\ s\ } B
          \longrightarrow B/(s)\longrightarrow0
\]
is exact, with the relative differential on \(B\) and its
induced connection on the quotient since \(ds=0\).
Yet \(V=(B/tB)\,dt\), so the first map becomes zero
on one-forms. The assertion about termwise exactness
really needs a hypothesis. This is separate from commuting a
derived direct image with tensor product, the question
in (21) on scan~167 \citep{GrothCote93}.

\begin{lemma}[The two translations]\label{aj:lem-torsor}
For a complex \(K\) of abelian sheaves in nonnegative degrees
on a site, put \(B=K^0\), \(C=Z^1K\), \(d:B\to C\).
Then \(\mathbb H^1(K)\) classifies \(B\)-torsors \(P\)
with a map of sheaves
\[
 \alpha:P\longrightarrow C,\qquad
 \alpha(p+b)=\alpha(p)+db .
\]
Arrows are equivariant isomorphisms preserving the map.
Automorphisms are translations by \(\mathbb H^0(K)\).
\end{lemma}

\begin{proof}
These are the torsors bound by a two-term complex of
\citet[\S3.1, (3.1.1), pp.~20--21]{IVAld99}.
Indeed, for the pushout convention
\([p+b,c]=[p,db+c]\), a section is \([p,-\alpha(p)]\).
We check the sign and the cohomology without assuming any
acyclic covering. Good truncation to \([B\to C]\) preserves
degrees zero and one. Embed \(B\) by \(i\) in an injective \(L\)
and use the quasi-isomorphic complex
\[
 L\xrightarrow{x\mapsto[x,0]}
 D=(L\oplus C)/\{(ib,-db)\}.
\]
The inclusion of complexes has quotient the identity on
\(L/iB\). Thus degree one is \(\Gamma D\) modulo the image
of \(\Gamma L\).

Write a section of \(D\) locally as \([-x,\alpha]\).
Its presentations form a torsor by
\((x,\alpha)\mapsto(x+ib,\alpha+db)\).
Changing the section by \([u,0]\) translates \(x\) by \(-u\).
Conversely extend a given torsor to \(L\). This torsor is
trivial since \(H^1(L)=0\) \citep[Tag~03AJ]{Stacks}.
A trivialization supplies \(x(p+b)=x(p)+ib\), so
\([-x(p),\alpha(p)]\) descends and changing the trivialization
only changes its representative. These constructions are
inverse, addition being the contracted sum with addition
of the two forms. The automorphism assertion follows by
translation. Explicitly, with local origins \(p_i\) and
\(p_j=p_i+b_{ij}\), the class has components
\[
  (b_{ij},\alpha_i),\qquad \alpha_j-\alpha_i=db_{ij}.
\]
For total differential \(\check\delta+(-1)^p d\) in
\v Cech degree \(p\), subtracting the boundary of \(x_i\)
in the replacement gives exactly \([-x_i,\alpha_i]\).
\end{proof}

For the de Rham complex this says that \(H^1_{\rm dR}\)
classifies affine torsors with integrable connection
\citep[scans~145--148, (17)--(18)]{GrothCote93}
\citep[U6--U7]{IVKOne98}. Indeed, over a square-zero pair
\(x,y\), use \(j-\nabla\) to carry \(E_x\) to \(E_y\).
Carry \(p_x\) to \(p_y-\alpha(p)(x,y)\), evaluating
\(df\) by \(f_y-f_x\). This is independent of the chosen
origin precisely when
\[
 d_P(p+e)=d_P(p)+\nabla e,\qquad d_P=\alpha .
\]
The translation variable is in \(E\). Integrability adds
\(\nabla d_P(p)=0\).

Even if \(\nabla\) on \(E\) has curvature, the first
translation law alone defines ordinary affine connections.
These form a torsor under \(E\otimes V\) as a sheaf on
\(S\). A local origin permits any initial value, and
changing two choices by their difference eliminates that
origin. Thus such connections exist globally for affine
\(S\) and quasi-coherent \(E\).

For integrable \(\nabla\) one can decide existence in two steps
\citep[CL-SA03-814--816 and MP-SA03-127--128]{IVDossier93}.
For a given torsor the obstruction to a connection is the
pushout class \(H^1(\nabla)[P]\) in \(H^1(S,E\otimes V)\).
If it vanishes, choose a connection. Its curvature
\(\nabla d_P(p)\) is a global closed two-form independent
of the local origin. Its class modulo
\(\nabla\Gamma(S,E\otimes V)\) is independent of the
connection, since two choices differ by a global one-form.
This class vanishes precisely when one can make the
connection integrable. The integrable choices then differ
freely and transitively by global closed one-forms.

We shall use the equivalent description by a module
\begin{equation}\label{aj:eq-extension}
 0\longrightarrow E\longrightarrow \widetilde E
       \longrightarrow\mathcal O_S\longrightarrow0 .
\end{equation}
Adjoin to \(E\) a generator \(p_i\) above \(1\) on each
open set and glue using \(p_j=p_i+b_{ij}\).
The fiber over \(1\) is \(P\). Setting
\(\widetilde\nabla p_i=d_P(p_i)\) gives precisely the
connections inducing \(\nabla\) and the ordinary differential
on the ends. Its curvature on \(p_i\) is the two-form just
computed. The same construction by affine linearity works for
transport to any order.

\subsection{Which jets can be integrated?}\label{aj:sub-quot}

An ordinary stratification gives isomorphisms
\(T_{yx}:E_x\to E_y\) for two infinitesimally close
\(T\)-points on any test scheme, natural on tests, with
\(T_{xx}=1\) and \(T_{zy}T_{yx}=T_{zx}\).
Infinitesimally close means equal modulo a nilpotent ideal.
Equivalently, give compatible maps at all orders of the
diagonal with these identities along the small diagonal.
Use ordinary powers throughout. An affine stratification gives
maps \(T^P_{yx}\) with linear part \(T_{yx}\) and the same
two identities. At order one an arbitrary connection already
gives invertible maps. Reversal changes the sign of the
square-zero difference, so the two composites are the identity.

The section \(j(e)(x,y)=e_y\) of \(J^\infty E=(J^n E)_n\)
has a different meaning from
\(\delta(e)(x,y)=T_{yx}e_x\). To see it, vary the base vertex
\(x\), keeping the final vertex fixed. This is the canonical
stratification of the jets in
\citep[\S\S6.2--6.4, pp.~345--349]{IVCrystals99}.
It requires no connection on \(E\). In the pro-object
a change of base vertex of order \(r\) can be evaluated to
order \(n\) using an input of order \(n+r\). Indeed, for
the ideals \(H,L\) of two successive differences,
\((H+L)^{n+r+1}\subset H^{r+1}+L^{n+1}\).
If both orders vary, the relevant inclusions are
\begin{equation}\label{aj:eq-cofinal}
 (H+L)^{2n+1}\subset H^{n+1}+L^{n+1}
                   \subset (H+L)^{n+1}.
\end{equation}
One cannot replace \(2n\) here by \(n+r\) with \(r\)
fixed. In two independent successive increments \(u,v\)
on the line, \(u^nv^n\) survives separate truncation but
vanishes at total order \(n+r\) for \(n>r\).
This is the distinction between the two systems in
Book~II.A \citep[1.53--1.57, especially Theorem~1.54 and
Counterexample~1.56, pp.~26--29]{IVIIA99}.

The horizontal sections for this change of vertex are exactly
the \(j(e)\). In fact \(s(x,z)=s(y,z)\) forces
\(s(x,z)=s(z,z)\). The same holds for \(J^\infty P\),
obtained at each order by extending the translations of
\(P\) via the additive map \(j:E\to J^nE\).
In a local origin its sections are \(j(p)+s\).
The cocycle identity makes \(\delta\) a horizontal linear
map from the given stratification on \(E\) to this
canonical one.

This also gives the lemma proposed in the margin of scan~151.
Fix a horizontal linear map from \(J^\infty E\) to a
stratified pro-module \(N\) and a stratified torsor \(Q\)
under \(N\). Horizontal affine maps \(J^\infty P\to Q\)
with this linear part \(u\) correspond to maps
\(\lambda:P\to Q^\natural\) with
\(\lambda(p+e)=\lambda(p)+u(j(e))\).
Indeed the unique extension sends \(j(p)+s\) to
\(\lambda(p)+u(s)\). Changing the origin leaves this formula
unchanged. In that origin horizontality reduces to
horizontality of its two terms. Here a section of a
pro-object means a compatible system at all orders.

In particular, form the quotient of (25) on scan~150 by
taking the cokernels at the finite levels. The map
\(\varepsilon\) splits \(\delta\) additively. Hence
\begin{equation}\label{aj:eq-project}
 J^\infty E/\delta E\xrightarrow{\ \sim\ }
 (J^\infty E)^+=\ker\varepsilon,\qquad
 [s]\longmapsto s-\delta(\varepsilon s).
\end{equation}
Give the right side the stratification transported by this
map, as requested on scans~152 and~154. This matters already
on a line. The jet \(z-x\) vanishes at \(z=x\). Keeping
\(z\) fixed and changing the base to \(y\) leaves the value
\(y-x\) at \(z=y\). Thus the inclusion of positive jets into
all jets need not respect the stratifications.

\begin{proposition}\label{aj:prop-primitive}
An affine stratification on \(P\) is equivalent to a map
\(p\mapsto a_p\) to horizontal positive jets such that
\[
 a_{p+e}=a_p+j(e)-\delta(e).
\]
Its connection is the reduction of \(a_p\) to first order.
\end{proposition}
\begin{proof}
Put \(a_p(x,y)=p_y-T^P_{yx}p_x\) in \(E_y\). This gives
the stated translation rule. Horizontality modulo \(\delta E\)
says that \(a_p(x,z)-a_p(y,z)\) is a transported value
from \(y\), as a function of \(z\). Its value at \(z=y\)
must be \(a_p(x,y)\). Thus the condition is exactly
\begin{equation}\label{aj:eq-triangle}
 a_p(x,z)=a_p(y,z)+T_{zy}a_p(x,y).
\end{equation}
This holds by composition of transports. Conversely, prescribe
\(T^P_{yx}p_x=p_y-a_p(x,y)\) in a local origin, extending by
\(T_{yx}\) on differences. The translation rule makes the
choice immaterial, positivity gives the identity, and
\eqref{aj:eq-triangle} gives composition. At order one this
is the formula of \S\ref{aj:sub-first}.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \node (a) at (0,0) {\(p_z\)};
 \node (b) at (8,0) {\(T^P_{zy}p_y\)};
 \node (c) at (4,2.1) {\(T^P_{zx}p_x\)};
 \draw[->] (c)--node[above left]{\(a_p(x,z)\)}(a);
 \draw[->] (c)--node[above right]{\(T_{zy}a_p(x,y)\)}(b);
 \draw[->] (b)--node[below]{\(a_p(y,z)\)}(a);
\end{tikzpicture}
\caption{The three origins in the same affine fiber
\(P_z\). Each arrow is its endpoint minus its starting point.
The sum around the two sides gives \eqref{aj:eq-triangle}.
Compare Grothendieck's (26)--(31)
\citep[scans~151--152]{GrothCote93}.}
\label{aj:fig-triangle}
\end{figure}

The reading of the projection on p.~151 by Claude Opus~5.5 supplies the augmentation
explicitly in a note. In the transcription used here
\(\varepsilon\) is already visible in the formula after
(29$'$) \citep[scan~152]{GrothCote93}.
We read the torsor in the summary on scan~151 as \(P\)
and the map evaluated at its point in (32) as \(d_P\),
as in \citep[U1--U2, S1--S2]{IVKTwo99}. The two sides
of the triangle also explain why the quotient is needed
for (28) \citep[CL-SA03-818 and MP-SA03-130]{IVDossier93}.
All of these constructions commute with pullback of
transport data, by evaluating the same differences on
the new points.

\subsection{The map out of stratifying cohomology}
\label{aj:sub-site}

We identify the map in (24) and check the assertion left
for verification beside (32)
\citep[scans~149--150 and~153]{GrothCote93}
\citep[U8]{IVKOne98}
\citep[CL-SA03-817, 819, MP-SA03-129]{IVDossier93}.
An object of the ordinary stratifying site is an open
\(U\subset S\) with a nilpotent thickening \(U\hookrightarrow U'\)
over \(T\), locally admitting a lift \(U'\to S\) of
the inclusion. Cover by open sets of \(U'\).
Pull \(E\) back by such lifts. Two pullbacks are identified
by transport, and the triangle identity glues them to a
module on \(U'\). Its sections define \(E_{\mathrm{str}}\).
The same construction with \(P\) gives a torsor on this
site. Conversely a torsor on the site restricts to \(P\)
on \(S\). On a test with a lift the pullback of \(P\)
maps to the given torsor after extension of translations.
This is an isomorphism, as one sees in local origins.
Comparing two lifts on the universal pairs now recovers
the transports and comparing three proves composition.

For \(a\geq0\) let \(D^a_m\) be the order \(m\) neighborhood
of the small diagonal in \(S^{a+1}_T\), defined locally
where the diagonal is closed. Let \(C^a(E)\) be the inverse
limit on \(S\) of the sections on \(D^a_m\) with coefficient
pulled back at vertex zero. Write \(\partial\) for the
alternating sum of deletions, starting with sign \(+\).
Deletion of vertex zero transports the coefficient back
from vertex one to zero. For example
\[
  (\partial e)(x,y)=T_{xy}e_y-e_x .
\]
Then the cohomology of \(E_{\mathrm{str}}\) is the
hypercohomology on \(S\) of \(C^\bullet(E)\).

Here are the details of this last identification, following
Grothendieck \citep[\S\S4.2, 5.1, pp.~332--337]{IVCrystals99}
and Book~II.A \citep[Proposition~2.78 through Corollary~2.80,
pp.~74--76]{IVIIA99}. For the analogous derived limit in
the divided power setting compare
\citet[Construction~2.3 and Remark~2.5, pp.~2--3]{IVBDJ99}.
The sheaf \(h_S\) of lifts covers the final sheaf, and
\(h_S^{a+1}=\operatorname{colim}_m h_{D^a_m}\) since each nilpotent
ideal has a finite exponent. This description is local,
so it includes nonseparated \(S/T\).
Resolve \(E_{\mathrm{str}}\) by injectives \(L^\bullet\).
The complex of free abelian sheaves of the augmented nerve
is exact by the extra vertex supplied by a local lift.
Applying \(\operatorname{Hom}(-,L^b)\) therefore computes
site cohomology by the double complex of values on the nerve.

As sheaves on the opens of \(S\) these values are flabby.
Restriction to a smaller open of the nerve comes from a
monomorphism of free abelian sheaves. The same holds for
each finite test and for the inclusion of one order into
the next. Thus the finite-test complexes compute ordinary
Zariski cohomology on each thickening (restriction to its
opens is exact), and their transition maps are surjective
term by term. On an affine open over an affine in \(T\),
each finite test is affine. The coefficient is quasi-coherent
there and its sections also have surjective transitions.
Consequently the inverse limit complex on this open has
only degree-zero cohomology, the sections of \(C^a(E)\).
Indeed the limit is the kernel of one minus shift on
the product of the complexes. This difference is surjective
termwise and on the product of the degree-zero cohomology
groups by successive lifting. This proves the claimed
identification on a basis of opens, with flabby terms
for taking global sections.

The comparison on cochains is particularly short. For a
coefficient \(e\) at zero put
\begin{equation}\label{aj:eq-wedge}
 e(b_0\otimes\cdots\otimes b_a)\longmapsto
     b_0 e\otimes db_1\wedge\cdots\wedge db_a .
\end{equation}
This differentiates once in each of \(a\) variables before
restricting to the diagonal, so kills the \((a+1)\)-st
power of its ideal by the product rule. It therefore
acts on the inverse limit. Every deletion but the first
inserts a constant in a differentiated slot. For the first,
the linear term of \(T_{xy}e_y\) is \(\nabla e\), by
inversion of \(j-\nabla\) to first order. Differentiating
\(b_0 e\) there gives exactly the exterior connection.
This proves the cochain identity. It proves integrability
as well, by applying the identity twice to \(e\) and using
\(\partial^2=0\). There is no factorial in \eqref{aj:eq-wedge}.

For \(p\) a local origin, the one-cochain is
\[
 b_p(x,y)=T_{xy}a_p(x,y)=T^P_{xy}p_y-p_x\in E_x .
\]
Equation~\eqref{aj:eq-triangle} gives \(\partial b_p=0\).
On an overlap \(b_{p_j}-b_{p_i}=\partial b_{ij}\).
These are the components of the torsor class, since they
compare the local origins over the open covering and over
the two lifts, respectively. Their images by
\eqref{aj:eq-wedge} are \(b_{ij}\) and \(d_P(p_i)\).
Lemma~\ref{aj:lem-torsor} now proves the degree-one
compatibility including its sign, over every base.

\section{Flat differentials suffice in characteristic zero}
\label{aj:sec-flat}

The familiar proof by Taylor expansion starts with
independent coordinates. EGA~IV gives the graded
criterion for differential smoothness and proves the
locally free case in characteristic zero, allowing
infinitely many generators
\citep[16.10.1, 16.10.3 and Theorem~16.12.2,
pp.~51--52, 55--56]{ConnEGAIV4}.
The following argument retains the graded calculation
when \(V\) is only flat. One differentiates with values
in \(V\) itself. Taking scalar components could lose
all the information.

\begin{lemma}\label{aj:lem-gr}
Let \(A\to B\) be a ring map with \(B\) a
\(\mathbf Q\)-algebra and \(V=\Omega^1_{B/A}\) flat over \(B\).
Put \(R=B^{\otimes_A(a+1)}\), let \(I\) be the kernel of
multiplication to \(B\), and set \(W=V^{\oplus a}\).
The differences with vertex zero give isomorphisms
\[
  \operatorname{Sym}_B^n W \ \simeq\ I^n/I^{n+1}
       \quad(n\geq0).
\]
Every finite diagonal algebra \(R/I^{m+1}\) and each of
its graded pieces is flat over every vertex. Tensoring the
filtration over any one vertex with an arbitrary module
therefore tensors its graded pieces.
\end{lemma}
\begin{proof}
The displayed maps are surjective because the differences
generate \(I\). Take the derivative relative to vertex zero.
Its target \(\Omega^1_{R/B_0}\) is the sum of the pullbacks
of \(V\) at the other vertices, hence flat over \(R\).
For \(n\geq1\) differentiation induces
\[
 I^n/I^{n+1}\longrightarrow
 I^{n-1}\Omega^1_{R/B_0}/I^n\Omega^1_{R/B_0}
 \simeq (I^{n-1}/I^n)\otimes_B W .
\]
This is \(B\)-linear and sends the difference of two values
of \(f\), at vertex \(i\) and vertex zero, to \(df\) in
summand \(i\) in degree one. Assuming the result in degree
\(n-1\), follow the map by multiplication in
\(\operatorname{Sym} W\). On the proposed generators in
degree \(n\) the composite from \(\operatorname{Sym}^n W\)
is multiplication by \(n\), by the product rule. This proves
injectivity from degree zero upwards. The graded pieces are
flat by the filtered colimit argument used for exterior
powers. All vertex actions on them agree. The finite
filtrations give flatness by extensions, so their successive
short exact sequences remain exact after tensoring.
\end{proof}

\subsection{Horizontal extension from one vertex}
\label{aj:sub-extend}

Hold \(x\) fixed and let \(z\) vary near \(x\). Write
\(J^m(F)\) for jets in \(z\) with coefficient \(F\) at
\(z\), with negative orders zero. Give \(E\) an integrable
connection. For each \(n\geq0\) consider the complex
\begin{equation}\label{aj:eq-stair}
 J^n(E)\xrightarrow{\nabla_z}J^{n-1}(E\otimes V)
   \longrightarrow J^{n-2}(E\otimes\Omega^2)
   \longrightarrow\cdots .
\end{equation}
The loss of one order is essential. Differentiating a
product of \(m+1\) differences leaves at least \(m\).

\begin{lemma}\label{aj:lem-stair}
Under the hypotheses of Lemma~\ref{aj:lem-gr}, evaluation
at \(z=x\) identifies the kernel in degree zero of
\eqref{aj:eq-stair} with \(E\). All higher cohomology
vanishes. This holds also after tensoring over \(x\)
with a flat algebra \(C\).
\end{lemma}
\begin{proof}
Filter by order of vanishing plus form degree, keeping
weight at least \(w\). In form degree \(q\) use the
\(\max(w-q,0)\)-th power of the ideal of \(z=x\).
By Lemma~\ref{aj:lem-gr} the piece of weight \(w\),
\(0\leq w\leq n\), in degree \(q\leq w\) is
\[
 E\otimes_B\operatorname{Sym}^{w-q} V
      \otimes_B\textstyle\bigwedge^q V .
\]
In this piece the differential differentiates only the
symmetric factors. Differentiating a coefficient leaves
its order unchanged and raises the weight. Move one
symmetric factor in turn to the front of the wedge and
sum. This is the homogeneous polynomial de Rham
differential. Its contraction in the opposite direction
sends
\[
 s\otimes v_1\wedge\cdots\wedge v_q\ \longmapsto\
 \sum_{i=1}^q(-1)^{i-1}s v_i\otimes
 v_1\wedge\cdots\wedge\widehat v_i\wedge\cdots\wedge v_q .
\]
In the anticommutator the terms moving different factors
cancel in pairs. Returning the same factor contributes
\((w-q)+q=w\). For \(w>0\) divide by \(w\).
This contraction uses no basis and persists after tensoring
with \(E\). Weight zero is \(E\) in degree zero, with map
given by evaluation. The filtration is finite. Taking its
successive exact sequences proves the lemma, including
the assertion after flat extension.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{aj:thm-main}, transport]
The unique horizontal lift of \(e_x\) at order \(n\)
is linear in \(e_x\) over \(x\). These lifts agree on
restriction by uniqueness. Call their values \(T_{zx}e_x\).
At order one the horizontal lift is \(j(e)-\nabla e\),
since the derivative at \(z=x\) of the first term is
\(\nabla e\) and the derivative of a difference is the
corresponding differential.

To prove composition take for \(C\) the order \(m\) algebra
of the pair \(x,y\), flat over \(y\) by Lemma~\ref{aj:lem-gr}.
Expand about \(z=y\) to order \(n\). Both
\[
 T_{zy}(T_{yx}e_x)\qquad\text{and}\qquad T_{zx}e_x
\]
are horizontal in \(z\). For the second, first take order
\(m+n\) about \(x\) and then restrict. Indeed, the
derivative vanishes modulo order \(m+n\) in the ideal,
which maps into the \(n\)-th power at \(y\). Both take
the value \(T_{yx}e_x\) at \(z=y\). The lemma makes them
equal, and \eqref{aj:eq-cofinal} covers the full formal
triangle. Repetition of a vertex now gives invertibility.
Conversely, in the cocycle identity for any stratification
let the last point vary to first order about the penultimate
one. The identity says exactly that its lift is horizontal
for the induced connection. Uniqueness recovers the given
stratification. It also ensures gluing and compatibility
with horizontal maps, since applying such a map preserves
horizontal lifts. The converse follows by reduction.

Apply this result to \eqref{aj:eq-extension}, including
its injection and projection. The resulting transport
restricts above \(1\), proving the affine assertion on
the given torsor itself. On the trivial torsor \(d_P(0)\)
can be any closed one-form, since then
\(d_P(e)=d_P(0)+\nabla e\). By
Proposition~\ref{aj:prop-primitive}, \(a_0\) can be any
horizontal positive jet. Their bijection by reduction is
additive by \eqref{aj:eq-triangle} and commutes with
restriction, proving the sheaf assertion. In particular
the integral of \(\nabla e\) is \(j(e)-\delta(e)\).
\end{proof}

\subsection{The comparison in every degree}
\label{aj:sub-all}

Grothendieck's linearization introduces an extra variable
in which the de Rham differential acts
\citep[\S\S6.4--6.5, pp.~349--350]{IVCrystals99}.
We use the signed contraction and comparison of Book~II.A
\citep[Theorem~2.10, p.~35, Propositions~2.17--2.18 and
Theorem~2.19, pp.~42--44]{IVIIA99}. To go beyond the smooth
finite rank calculation there, the vertical argument below
uses the finite complexes \eqref{aj:eq-stair}. This avoids
commuting tensor products with infinite products, a point
illustrated in \citep[2.13--2.15, pp.~37--39]{IVIIA99}.

\begin{proof}[Proof of Theorem~\ref{aj:thm-main}, cohomology]
Form \(B^{a,q}\) on \(S\) using \(a+1\) vertices
\(x_0,\ldots,x_a\) and one further vertex \(z\). Take
sections of \(E\otimes\Omega^q\) at \(z\) on their formal
small diagonal, that is, the limit of the finite sections.
Use the alternating deletion of ordinary vertices and
\((-1)^a\nabla_z\). These give a first-quadrant double
complex with maps
\[
 C^\bullet(E)\xrightarrow{\ \iota\ }\operatorname{Tot} B
       \xleftarrow{\ \eta\ }E\otimes\Omega^\bullet .
\]
On the left, carry the coefficient from \(x_0\) to \(z\).
Horizontality and composition prove the cochain identities.
On the right use pullback in the variable \(z\).
Each augmented row contracts by setting \(x_a=z\)
with sign \((-1)^a\), including evaluation for \(a=0\).
The terms deleting an earlier vertex cancel and the last
deletion contributes the identity. Thus \(\eta\) is a
quasi-isomorphism.

For a column, first bound the ordinary vertices to order
\(m\) around \(x_0\). Their algebra \(C\) is flat over
\(x_0\). Taking the limit of \eqref{aj:eq-stair} over \(n\)
after tensoring with \(C\) gives the completed complex
in \(z\) at this fixed \(m\). Indeed in each degree \(q\)
the orders \(n-q\) are cofinal. Its cohomology on affines
is \(C\otimes_{B_0}E\) in degree zero only, by
Lemma~\ref{aj:lem-stair}. Here \(B_0\) denotes the ring
at \(x_0\). The inverse systems are surjective termwise,
and the degree-zero cohomology maps are identities under
evaluation. The product argument of \S\ref{aj:sub-site}
therefore applies.

Now take the limit over \(m\). Surjectivity on degree-zero
cohomology follows by tensoring the quotient maps.
For termwise surjectivity after completion in \(z\),
each finite term before tensoring with \(C\) is a jet
module \(J^k(F)\). The kernel of
\(C_{m+1}\to C_m\) tensored with \(J^k(F)\) is exactly
the kernel on those terms since \(C_m\) is flat. These
kernels have surjective transitions in \(k\), so lifts
can be made compatible by correcting each successive lift
in the kernel. Thus the product argument applies once more.
By \eqref{aj:eq-cofinal} this is completion along the
whole small diagonal. Evaluation at \(z=x_0\) identifies
the surviving term with \(C^a(E)\), with inverse \(\iota\).
These computations on affine opens prove that \(\iota\)
is a quasi-isomorphism.

It remains to identify the resulting map. On bidegree
\((a,q)\) send an elementary tensor with last factor
\(e\otimes\omega\) to
\[
 b_0 e\otimes db_1\wedge\cdots\wedge db_a\wedge\omega .
\]
This is well defined by the same finite-order argument
as in \eqref{aj:eq-wedge}. Horizontal deletion contributes
\(db_0\). Differentiating the last factor contributes
the remaining term with sign \((-1)^a\), as required
by moving past the first \(a\) differentials. Hence this
is a cochain map. Its composite with \(\eta\) is the
identity, and its composite with \(\iota\) is precisely
\eqref{aj:eq-wedge}, since transport from \(x_0\) to
\(z\) uses none of \(x_1,\ldots,x_a\).
Taking hypercohomology finishes the proof.
\end{proof}

\subsection{Two punctured lines}\label{aj:sub-tests}

\begin{example}[A differential module with too few linear functionals]
\label{aj:ex-flat}
Put \(R=\mathbf Q[u]\), \(M=R[1/u]\) and
\[
 B=(\operatorname{Sym}_R M)[t,t^{-1}],\qquad S=\operatorname{Spec}B .
\]
Over \(R\) the differential module is \(B\otimes_R(M\oplus R)\)
by the universal property. It is flat. At the point
\(u=0,\ M=0,\ t=1\) it cannot be projective. Pulling back
by the augmentation \(M=0,\ t=1\) to \(R_{(u)}\) would
make \(M_{(u)}\) a direct summand of a free module. This
nonzero module is divisible by every power of \(u\),
whereas the intersection of those powers in a free module
is zero. Even the dual of this summand is zero.

Give \(M\) and its differentials weight one. Contraction
with the grading derivation has anticommutator with \(d\)
equal to the weight, as one verifies on functions and
differentials and then by Leibniz. Thus only weight zero
contributes. On \(R[t,t^{-1}]\) use \(t\,\partial_t\) in
the same way. Theorem~\ref{aj:thm-main} gives for both
cohomologies with unit coefficients \(R\) in degree zero,
\(R\,dt/t\) in degree one and zero above. The integral of
the generator is the logarithm at the beginning of
\S\ref{aj:sec-forms}.
\end{example}

\begin{example}[An extra residue]\label{aj:ex-artin}
Let \(A\) be a local Artin \(\mathbf Q\)-algebra with
residue field \(\mathbf Q\). Put \(X=\operatorname{Spec}A[t,t^{-1}]\)
over \(\mathbf Q\), \(Y=X_{\rm red}\). For unit coefficients
the image of stratifying cohomology in
\[
 H^1_{\rm dR}(X/\mathbf Q)
  = H^1_{\rm dR}(A/\mathbf Q)
       \oplus H^0_{\rm dR}(A/\mathbf Q)\,dt/t
\]
is exactly \(\mathbf Q\,dt/t\). Indeed the grading derivation
in \(t\) contracts the nonzero Laurent weights and leaves
the displayed sum. Let \(i:Y\hookrightarrow X\) and let
\(r:X\to Y\) keep \(t\) fixed. The maps \(ir\) and
\(\mathrm{id}_X\) are infinitely near. Their transport
identifies every stratified additive torsor with
\(r^*i^*\) of itself. This identification respects
stratifications, since on an infinitesimal pair \(x,y\)
both paths from \(irx\) to \(y\) through \(x\) or \(iry\)
are transport between the same endpoints. Also \(ri=1\).
Thus the degree-one classes all come from \(Y\), where
Theorem~\ref{aj:thm-main} applies. The inclusion of the
rational line follows by pulling back the logarithm.

How large can the difference be even in a small example?
Mohan's answer to a question of jacob
\citep{IVMohan99} takes a nonhomogeneous potential and
passes to its Jacobian algebra, making its differential
zero. His mixed term is \(x^2y^2\). We use the different
potential and truncation in the reading of cote~5
\citep[scan~37, item~6]{IVProSix99} and Book~II.A
\citep[Counterexample~3.50, p.~111]{IVIIA99}. Put
\[
 f=x^5+y^5+x^3y^3,\quad g=f_x,\quad h=f_y,\qquad
 A=\mathbf Q[x,y]/\big(g,h,(x,y)^7\big).
\]
Here \(df=0\) and \(f=-x^3y^3/5\ne0\).
Indeed in degrees below seven the multiples of \(g,h\)
by the six monomials of degree at most two have twelve
distinct lowest terms, divisible by \(x^4\) or \(y^4\).
They span the relations. A basis is therefore
\(x^iy^j\), \(0\leq i,j\leq3\). Now use \(xg=yh=0\).

For clarity we compute the whole difference.
The coefficients of relations on \(dx\wedge dy\)
generate the ideal \((x^3,y^3,x^2y^2)\).
Indeed the mixed derivative gives \(9x^2y^2\), and the
pure derivatives give
\(20x^3+6xy^3,\ 20y^3+6x^3y\).
Their coefficient matrix on \(x^3,y^3\) has invertible determinant
in \(A\). The derivatives of the truncation relations add
nothing. Thus \(\dim\Omega^2=8\), and \(d:\Omega^1\to\Omega^2\)
is onto by integrating a polynomial coefficient in \(x\).

To count one-forms, start with the 32 basis vectors of
\(A\,dx\oplus A\,dy\). The relations
\[
 y^j dg,\ x^j dh\quad(0\leq j\leq2),\qquad
 x\,dg,\ y\,dh,\qquad d(x^4y^3),\ d(x^3y^4)
\]
are independent. In lowest degree the first six use the
distinct vectors \(x^3y^j\,dx,\ x^jy^3\,dy\).
The next two have matrix
\(\left(\begin{smallmatrix}-6&9\\9&-6\end{smallmatrix}\right)\)
on \(x^2y^3\,dx,\ x^3y^2\,dy\) after reducing \(x^4,y^4\).
The last two give the two top-degree vectors up to nonzero
scalars. Adjoin the gradients of the fourteen basis monomials
other than \(1,x^3y^3\). Their supports are disjoint from
each other and from these leading vectors. Comparison by
increasing degree therefore gives 24 independent vectors
in the initial 32-dimensional \(\mathbf Q\)-space.

To check that these count \emph{all} the relations, the
derivatives of the degree-seven monomials reduce to the last
two directions above. Products of \(dg,dh\) by monomials
of degree at least three lie in those same top directions.
Among quadratic multipliers of \(dg\), the multiplier
\(y^2\) is listed, while \(x^2,xy\) leave only top degree
since \(x^4\) has order at least five. Interchange \(x,y\)
for \(dh\). Hence the ten relations span. We obtain
\[
 \dim\Omega^1=22,\qquad \operatorname{rank}(d:A\to\Omega^1)=14,
 \qquad H^1_{\rm dR}(A/\mathbf Q)=0.
\]
The rank bound from above uses \(1,f\) in the kernel.
Here \(\Omega^1\) cannot be flat. Over the local Artin ring
it would then be free and its dimension would be a multiple
of sixteen.
The exact matrix computation in
\path{code/verify_affine_jets.py} uses all multiples of
all ten defining polynomials.

Thus the cokernel on \(X\) is precisely
\(\mathbf Q f\,dt/t\). The closed form \(f\,dt/t\)
cannot arise from any affine stratification. Even uniqueness
on a fixed torsor fails. The zero jet and the difference
\(f(z_1)-f(z_0)\) at a pair of vertices give different transports with
the same zero first-order term. The difference is nonzero
already on the pair \(ir,\mathrm{id}_X\). These transports
are isomorphic by translation, so this last observation
concerns structures before passing to classes.
\end{example}

\section{Picard--Fuchs operators and the section of Manin}
\label{pfj:sec-main}

Integrate a differential on a moving curve over a chain
with prescribed boundary. Changing the chain can add a
period. An equation satisfied by all the periods gives,
on the integral, a value independent of the chain.
This is Manin's starting point for divisors of degree
zero \citep[pp.~59--61, equation~(A), and pp.~65--66,
(5)--(7)]{IVManin102}. Grothendieck asks how much of
this construction can be made with no cycles, no
coordinates and no chosen primitives
\citep[scans~154--160, (33)--(48)]{GrothCote93}.

There are two ways to compute the value. One can give the
jet of the integral modulo the ambiguity, or give its
derivative and apply an operator of one order less.
We shall prove that the answers agree whenever the
second operator exists. Its existence is a separate
question. Even over the rationals, with flat relative
differentials, the two methods part company at order
three (Theorem~\ref{pfj:thm-order}). The map on
\emph{closed} forms that Grothendieck singles out on
scan~232 survives in every order.

\subsection{Which jets does the equation kill?}\label{pfj:sub-rho}
Keep the morphism \(S\to T\), for the moment in any
characteristic. Take a short exact sequence of
quasi-coherent modules
\begin{equation}\label{pfj:eq-short}
 0\longrightarrow E'\xrightarrow{u}E
   \xrightarrow{v}M\longrightarrow0
\end{equation}
and a stratification on \(E\). In the notes \(M=E''\).
The point of the last line of scan~154 is that \(E'\)
need have no stability under transport. A transported
section can therefore have nonzero projection even if
it starts in \(E'\).

Let \(J^n M\) denote principal parts with base point \(x\)
and coefficients at \(z\). Write \(j_n m=m_z\) for the
Taylor section. A relative differential operator
\(D:M\to F\) of order at most \(n\) has a unique linearization
\(\ell_D:J^n M\to F\) over the base point with
\(\ell_D j_n=D\). On affines this sends \(b\otimes m\)
to \(bD(m)\). Killing the \((n+1)\)-st power of the
diagonal ideal is precisely the vanishing of the
\((n+1)\)-fold commutators with functions. We use both
descriptions, including the addition of order bounds
under composition \citep[IV$_4$, 16.8.2--4 and 16.8.8--9,
pp.~40--44]{ConnEGAIV4}
\citep[Proposition~1.50, p.~23]{IVIIA99}.
For the first-order operator on the differential line
compare \citep[scan~91]{GrothCote93}
and \citep[HC13]{IVPro93}.

Following (39)--(41) and the formulation on scans
232--233, put
\begin{equation}\label{pfj:eq-rho}
 \rho_n=(J^n v)\delta_n:E\longrightarrow J^nM,\qquad
 \rho_n(e)(x,z)=v_zT_{zx}e_x,\qquad
 \Phi_n=\operatorname{coker}\rho_n .
\end{equation}
Here and below identities on infinitesimal points are
identities after arbitrary base change to the test scheme.
A \emph{Picard--Fuchs operator} for
\eqref{pfj:eq-short} satisfies \(\ell_D\rho_n=0\).
Thus the universal operator of this order is \(j_n\)
followed by projection to \(\Phi_n\). Every such \(D\)
corresponds to one linear map \(\bar\ell_D:\Phi_n\to F\).
The transition maps of the \(\Phi_n\) are surjective.
The assertion uses cokernels only. Compare the readings
of the universal problem in
\citep[D05--06]{IVPro102} and \citep[U7, P5]{IVKThirteen102}.

Testing \(D\) on the projections of actual horizontal
sections, as suggested by Claude Opus~5.5,
suffices if they generate \(E\) before projection.
Indeed \(\delta_n e=j_ne\) for such a section, and
\(\rho_n\) is linear over \(x\). In the Zariski topology
the supply of horizontal sections matters. On
\(\mathbf A^1_{\mathbf Q}\) the connection \(d+dt\)
on the trivial line has no nonzero rational horizontal
section. The logarithmic derivative of a rational function
tends to zero at infinity and cannot equal \(-1\).
With \(v=1\) the identity operator passes the test on
sections but already fails the test on \(\rho_0\).

\paragraph{Recovering transport.}
Scan~233 ends with a demand for integrability, without
listing the conditions \citep[MP-SA04-107]{IVDossier93}.
What does this require of the system \(\rho_\infty\)?
Write \(\rho_{xz}:E_x\to M_z\) for the formal family,
and require \(v_x=\rho_{xx}\) to be onto. Given transport,
the necessary and sufficient condition is
\begin{equation}\label{pfj:eq-integrable}
 \rho_{xz}=\rho_{yz}T_{yx}.
\end{equation}
Necessity is composition. Taking \(z=y\) proves
sufficiency. This also explains the induced stratification
on the quotient system. Changing \(x\) while keeping
\(z\) fixed carries the whole image to the whole image.
The changes of order here are those of
\eqref{aj:eq-cofinal}.

Even without given transport there is a useful recognition
test. Suppose some \(\rho_m\) is locally split injective.
For every infinitesimal pair \(x,y\), expand \(\rho_{xz}\)
as jets in \(z\) about \(y\). Require its image through
each order \(r\geq m\) to lie in the image of
\(\rho_r\) based at \(y\), after pullback to the pair.
If the pair has order \(a\), order \(a+r\) about \(x\)
suffices, by the binomial expansion of the diagonal
ideal. The retraction in order \(m\) then recovers a
unique \(T_{yx}\). Truncation forces the same factor at
every higher order. Uniqueness gives compatibility on
overlaps and under base change, the identity on the
diagonal and the cocycle on triples by applying
\eqref{pfj:eq-integrable} twice. Reversing the pair gives
the inverse. Without detection of all of \(E\), uniqueness
can fail. On a direct sum projecting to its first line,
the second line can carry either \(d\) or \(d+dt\)
without changing any of the \(\rho_n\).
For the question see \citep[Q5]{IVKThirteen102}.

\subsection{How the choice of lift disappears}\label{pfj:sub-affine}
Let \(P'\) be a torsor under \(E'\) and
\(P=P'\times^{E'}E\) its extension. Give \(P\) an affine
transport with the prescribed linear part. A local
section \(p\) of \(P'\), also viewed in \(P\), gives
the integral \(a_p(x,z)=p_z-T^P_{zx}p_x\) of
Proposition~\ref{aj:prop-primitive}. Thus
\begin{equation}\label{pfj:eq-translate}
 a_{p+e'}=a_p+j(u e')-\delta(u e'),\qquad
 v_z a_{p+e'}=v_z a_p-\rho_\infty(u e').
\end{equation}
Conversely, an assignment of positive horizontal jets
to the sections of \(P'\) satisfying the first formula
determines the affine transport. Extend the formula to
\(p+e\) for \(e\in E\) and use \eqref{aj:eq-triangle}.
This gives (35)--(36$'$) in the two descriptions of
\eqref{aj:eq-project}.

By the second formula the classes of \(v_z a_p\) give
a global section \(\varphi=(\varphi_n)\) of the quotient
system. It is horizontal there. In fact
\[
  v_z a_p(x,z)-v_z a_p(y,z)=\rho_{yz}\big(a_p(x,y)\big).
\]
Its value under the equation is the \emph{section of Manin}
\begin{equation}\label{pfj:eq-manin}
  \mu_D(P',T^P)=\bar\ell_D(\varphi_n)\in\Gamma(S,F).
\end{equation}
The reduction \(P'\) matters, even when \(P\) is known.
For the notation of (42) and the two references to (30)
on scans 158--159 we follow the sequence in (39)--(41)
\citep[U4--5, S3--4]{IVKTwo99}
\citep[SA03-R93-12]{IVOpus99}.

Two details of (37)--(38$'$) affect this argument.
First, \(J^n\) is right exact. Left exactness holds if
the neighborhood is flat over the coefficient vertex,
as in Lemma~\ref{aj:lem-gr}. At a single level it can
fail. For \(\mathbf Q[s]\to\mathbf Q[t]\), \(s\mapsto t^2\),
multiplication by \(t\) is injective, but on first jets
it kills the nonzero increment \(t_z-t_x\), since
\((t_z+t_x)(t_z-t_x)=(t_z-t_x)^2=0\). This test at one
level does not decide exactness as pro-objects.

Second, writing \(+\) for the kernel of augmentation,
we have an isomorphism
\begin{equation}\label{pfj:eq-positive}
 (J^n M)^+/\rho_n u(E')\ \xrightarrow{\ \sim\ }\ \Phi_n .
\end{equation}
Subtract \(\rho_n(e)\) for any local lift \(e\) of the
constant term. Two choices differ by \(u(E')\), and
\(\varepsilon\rho_n=v\). These same identities show
that in the universal equation of scan~158 the smaller
denominator \(\rho_n u(E')\) goes with the \emph{positive}
numerator. Keeping the full numerator there would retain a
quotient \(M\) even at order zero. We read the horizontal
condition in (38$'$) on the quotient. In general \(M\)
has no induced flat connection. Even with a separate
choice on \(M\), a horizontal class need not come from a
horizontal positive jet, as Example~\ref{pfj:ex-log}
will show.

\subsection{The same value from a connection}\label{pfj:sub-delta}
Suppose now that only an integrable connection on \(E\)
is given. Set \(E^q=E\otimes\Omega^q_{S/T}\), with
differential \(\nabla_q:E^q\to E^{q+1}\) and closed
forms \(Z^q(E)=\ker\nabla_q\). By Lemma~\ref{aj:lem-torsor}
an integrable affine connection on \(P\) amounts to a rule
\[
 p\longmapsto\alpha_p\in Z^1(E),\qquad
 \alpha_{p+e'}=\alpha_p+\nabla_0 u(e')
\]
on \(P'\). Indeed the rule extends by translation to
\(P\), and flatness is tested at any origin. For a relative
differential operator \(\Delta:E^1\to F\) of order at
most \(k\) with \(\Delta\nabla_0 u=0\) the sections
\(\Delta\alpha_p\) therefore glue to a section \(\nu_\Delta\).
Adding \(\Delta'\nabla_1\) changes no value. These are
(43)--(46) of \citep[scans~158--159]{GrothCote93}.

The linearization of any first-order operator \(A:L\to N\)
has a prolongation \(A_{[k]}:J^{k+1}L\to J^k N\).
It sends \(j_{k+1}(s)\) to \(j_k(As)\), since this last
operator has order at most \(k+1\). Thus the universal
target on scan~159, at finite order, is
\[
  \Psi_k=\operatorname{coker}
   \big(J^{k+1}E'\xrightarrow{(\nabla_0 u)_{[k]}}J^k E^1\big).
\]
Using the image of this linear map is essential. The
ordinary image of \(\nabla_0 u\) need not even be a module
over the functions on \(S\).

\begin{proposition}[The verification requested beside (48)]
\label{pfj:prop-48}
Suppose both connections come from the transports of
\S\ref{pfj:sub-affine}. Then \(Dv=\Delta\nabla_0\)
defines a Picard--Fuchs operator \(D\) of order at most
\(k+1\), and \(\nu_\Delta=\mu_D\).
\end{proposition}
\begin{proof}
The composite descends since it kills \(u(E')\).
Its order bound descends too, since every commutator
can be tested after the surjection \(v\).
On jets the prolongation of \(\nabla_0\) differentiates in
\(z\), with \(x\) fixed. This follows on \(j_{k+1}e\),
and these elements generate over \(x\). It kills
\(\delta_{k+1}e\) by the transport law in a further
first-order variable. Thus \(\ell_D\rho_{k+1}=0\).

In the linear extension \eqref{aj:eq-extension}, \(p\)
is a section above \(1\), with covariant derivative
\(\alpha_p\). Its difference \(j(p)-\delta(p)\)
lies in the kernel \(E\) at the coefficient vertex.
The extension splits locally as modules, so taking jets
preserves this kernel. Differentiating gives
\begin{equation}\label{pfj:eq-key}
 \nabla_z a_p(x,z)=j_k(\alpha_p)
 \quad\text{through order }k .
\end{equation}
Hence
\[
 \mu_D=\ell_D\big((J^{k+1}v)a_p\big)
       =\ell_\Delta(\nabla_z a_p)
       =\Delta\alpha_p=\nu_\Delta .
\]
This also fixes the sign in (48).
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \node (a) at (0,1.9) {\(J^{k+1}E\)};
 \node (b) at (4.65,1.9) {\(J^k E^1\)};
 \node (c) at (0,0) {\(\Phi_{k+1}\)};
 \node (d) at (4.65,0) {\(\Psi_k\)};
 \node (f) at (8,0) {\(F\)};
 \draw[->] (a)--node[above]{\(\nabla_z\)}(b);
 \draw[->] (a)--node[left]{\(J^{k+1}v\), then quotient}(c);
 \draw[->] (b)--node[right]{quotient}(d);
 \draw[->] (c)--node[above]{\(\iota\)}(d);
 \draw[->] (d)--node[above]{\(\bar\ell_\Delta\)}(f);
 \draw[->] (c) to[bend right=19] node[below]{\(\bar\ell_D\)}(f);
\end{tikzpicture}
\caption{The two evaluations in (48). The upper left entry
receives \(a_p\). The left route gives the class of \(v_z a_p\),
the right route the class of \(j_k\alpha_p\).
For a prescribed \(D\) one must extend \(\bar\ell_D\)
along \(\iota\). See Proposition~\ref{pfj:prop-48}
and \citep[scans~159--160]{GrothCote93}.}
\label{pfj:fig-48}
\end{figure}

Indeed \(J^{k+1}E\to\Phi_{k+1}\) divides out the sum of
the images of \(J^{k+1}u\) and \(\delta_{k+1}\).
The derivative of the first gives the relations in
\(\Psi_k\), and that of the second is zero. This defines
\(\iota\) in Figure~\ref{pfj:fig-48}. Whenever
\(\ker\nabla_z=\delta_{k+1}E\) in this degree,
\(\iota\) is injective. This is the first place where
the distinction between an injection and a split
injection will matter.

\begin{example}[A moving projection]\label{pfj:ex-log}
On the punctured rational line over \(\mathbf Q\) take
the trivial connection on two copies of \(\mathcal O\),
with \(v=(1,t)\) and \(u=(-t,1)^{\mathrm t}\).
Take the trivial \(E'\)-torsor with
\(\alpha_0=(0,dt/t)\) at its origin. Write \(x,z\)
for the values of \(t\) at the two ends of a jet.
Here
\[
  v_z a_0=z\log(z/x),\qquad
  \rho_\infty(f,g)=f(x)+zg(x).
\]
Writing primes for derivatives in \(t\), we have
\[
 Dm=m'',\qquad
 \Delta(h\,dt,k\,dt)=h'+t k'+2k,\qquad
 \mu_D=\nu_\Delta=1/t .
\]
In fact the second derivative in \(z\) gives \(1/z\)
before restriction to the diagonal, and
\((1/t)'t+2/t=1/t\).

Now give \(M=\mathcal O\) the trivial connection.
A horizontal positive jet for that connection is an
integral of a form \(g(t)\,dt\) by
Theorem~\ref{aj:thm-main}. Its \(z\)-derivative is \(g(z)\)
by \eqref{pfj:eq-key}. If its class were \(\varphi\),
its second derivative on the diagonal would give
\(g'=1/t\), impossible even locally in the Zariski
topology. A rational derivative has zero residue at zero.
Thus the order of the operations in (38$'$) has a
detectable effect.
\end{example}

\section{Extending an equation from closed forms}
\label{pfj:sec-order}

Grothendieck's lemma on scan~160 asks for both a
factorization through the connection and control of the
choice of factor. On scans 231--232 he writes the
corresponding complex with its order bounds
\citep{GrothCote93}. See also
\citep[CL-SA03-822--826, MP-SA03-132--134 and C-SA04-412--418]{IVDossier93},
\citep[U6, S5--6]{IVKTwo99},
\citep[U6, Q4]{IVKThirteen102},
the reading by Claude Opus~5.5 and
\citep[\S6, SA04-12--13]{IVOpus102}.
We first separate the question marked by a circle on
scan~232 from the assertion on scan~160.

\subsection{Evaluation without an extension}\label{pfj:sub-closed}
Write \(\operatorname{Diff}^n\) for relative operators
of order at most \(n\), zero for \(n<0\), and set
\[
 \operatorname{Diff}^n_+(E,F)=
   \{L\in\operatorname{Diff}^n(E,F):\ell_L\delta_n=0\}.
\]
Equivalently the representing module in scan~232 is
\(J^nE/\delta_n(E)\), the case \(v=1_E\) of
\eqref{pfj:eq-rho}. The subscript records Grothendieck's convention
\emph{à coefficients constants} on scan~231. For the
trivial line it means \(L(1)=0\), and \(t\,d/dt\)
qualifies. Compare \citep[D02--04]{IVPro102}.

\begin{proposition}\label{pfj:prop-circle}
Under the hypotheses of Theorem~\ref{aj:thm-main}, for
every \(n\geq0\) there is a canonical injection of sheaves
\[
 \operatorname{Diff}^n_+(E,F)
  \longrightarrow
 \mathcal H\!om_{\mathrm{add}}(Z^1(E),F),\qquad
 L\longmapsto\widetilde L .
\]
It satisfies \(\widetilde L\nabla_0=L\). Whenever
\(L=\Delta\nabla_0\) for a differential operator
\(\Delta\), one has \(\widetilde L=\Delta|_{Z^1(E)}\).
For \(L=Dv\) as in \eqref{pfj:eq-rho} its value on
\(\alpha_p\) is \(\mu_D\).
\end{proposition}
\begin{proof}
To a closed form \(\alpha\) associate its unique positive
horizontal integral \(a(\alpha)\) by
Theorem~\ref{aj:thm-main}. Apply \(\ell_L\) to its
\(n\)-jet. This is additive and commutes with restriction.
The integral of \(\nabla_0 e\) is \(j(e)-\delta(e)\),
so the answer on it is \(L(e)\), proving injectivity.
For any proposed factor use
\eqref{pfj:eq-key} at its own order on the trivial
torsor with connection form \(\alpha\). For \(Dv\)
the definition gives \eqref{pfj:eq-manin} directly.
\end{proof}

In particular the map on closed forms kills
\(\nabla_0 u(E')\) exactly when \(L\) kills \(u(E')\).
Such \(L\) descend to \(M\), with the same order bound.
The conditional argument of \citep[D04]{IVPro102}
and \citep[MP-SA04-106]{IVDossier93} uses the quotient
on scan~232. Two representatives differ by a composite
with \(\nabla_1\), so they agree on closed forms. If the
restriction vanishes, testing on \(\nabla_0 e\) gives
\(L(e)=0\) for every \(e\). Only this last test is
needed once one can integrate horizontally. In positive
characteristic the problem occurs even on a smooth line.
For \(E=\mathcal O\) the Hasse derivative
\(\partial_t^{[p]}\) kills \(1\), yet sends \(t^p\)
to \(1\) while \(d(t^p)=0\). Also \(t^{p-1}dt\) has
no formal primitive at zero. This addresses the marginal
question on scan~221 for ordinary principal parts.

\subsection{Which exactness is required?}\label{pfj:sub-exact}
For a smooth variety over a field of characteristic zero
and \(E=F=\mathcal O\), the complex on scan~231, part~2,
is familiar in the theory of \(\mathcal D\)-modules.
Locally an operator on \(q\)-forms is a row of operators
on functions. Precomposition by \(d\) is the alternating
sum of right multiplications by coordinate derivatives.
This is the Spencer differential
\citep[Definition~3.61 and Remarks~3.62--63, p.~24]{IVMustata102}.
With order plus \(q\) fixed as filtration bound, its
associated graded is the Koszul complex of the polynomial
variables given by their symbols. They form a regular
sequence \citep[Lecture~17, Example~17.6, pp.~86--87]{IVSchnell102}.
One can therefore lift a leading relation and subtract it,
descending in order. The augmentation of the resolution
is evaluation on \(1\). These uses of coordinates and
duals explain why passage to flat differentials deserves
a separate proof.

For comparison, take the pair \(U\xrightarrow{A}G
\xrightarrow{B}H\) of first-order operators in part~1
of scan~231, with \(BA=0\). The precise sense of formal
exactness is left open there \citep[D01]{IVPro102},
\citep[MP-SA04-105]{IVDossier93}.
On an affine scheme, exactness in the middle of
\[
 \operatorname{Diff}^i(H,P)\longrightarrow
 \operatorname{Diff}^{i+1}(G,P)\longrightarrow
 \operatorname{Diff}^{i+2}(U,P)
\]
for every quasi-coherent \(P\) is equivalent to a
split injection
\begin{equation}\label{pfj:eq-split}
 \operatorname{coker}\big(J^{i+2}U
   \xrightarrow{A_{[i+1]}}J^{i+1}G\big)
       \xrightarrow{\ B_{[i]}\ }J^iH .
\end{equation}
Indeed, every map from the cokernel must extend.
Taking it to be the identity gives the retraction.

The other sequence, for composition \emph{after} the
unknown operator, asks for exactness in the middle of
\[
 \operatorname{Diff}^i(P,U)\xrightarrow{A\circ -}
 \operatorname{Diff}^{i+1}(P,G)\xrightarrow{B\circ -}
 \operatorname{Diff}^{i+2}(P,H).
\]
Here the derivatives in \(A\) act on the coefficients
of the unknown operator too. On \(\mathbf A^1_{\mathbf Q}\) take
\[
  \mathcal O\xrightarrow{(d,0)}\Omega^1\oplus\mathcal O
  \xrightarrow{(0,j_1)}J^1\mathcal O .
\]
At every \(i\geq0\) the map in \eqref{pfj:eq-split}
is split injective. Differentiation onto jets of
one-forms is surjective by polynomial integration
in the increment. The map \(J^{i+1}\mathcal O\to
J^i(J^1\mathcal O)\) records the Taylor polynomial
through degree \(i\) and its derivative through degree
\(i\), recovering the last coefficient by division by
\(i+1\). Yet \(f\mapsto(f\,dt,0)\), killed by the
second operator, cannot equal \(f\mapsto(d(Cf),0)\)
for any differential operator \(C\).
A nonzero \(C=\sum_{j=0}^r c_j\partial_t^j\) with
\(c_r\ne0\) gives a term of order \(r+1\) with that
same coefficient.

One sufficient hypothesis for this other direction can
be stated just in terms of symbols. Filter the three
operator spaces out of \(P\) by order and write
\(\operatorname{gr}_r\) for the actual successive quotients.
If
\[
 \operatorname{gr}_{r-1}\operatorname{Diff}(P,U)\to
 \operatorname{gr}_r\operatorname{Diff}(P,G)\to
 \operatorname{gr}_{r+1}\operatorname{Diff}(P,H)
\]
is exact in the middle for \(0\le r\le i+1\), lift the
symbol of a solution of order \(r\) from the left and
subtract its composite with \(A\). Continue at order
\(r-1\). At \(r=0\) the left term is zero, so the
remainder vanishes. No lifting of arbitrary symmetric
tensors to operators has been presumed.

\subsection{The order bound}\label{pfj:sub-sharp}

\begin{theorem}\label{pfj:thm-order}
Let \(S\) be affine over \(\mathbf Q\), \(S\to T\)
a morphism, \(V=\Omega^1_{S/T}\) flat, and \(E\)
stratified. Let \(E,F\) be quasi-coherent. For
\(L:E^q\to F\) of order at most \(n\), impose
\[
 \ell_L\delta_n=0\quad(q=0),\qquad
 L\nabla_{q-1}=0\quad(q>0).
\]
If \(V\) is projective as a module on this affine, or
if \(n\le2\), there is a factorization
\begin{equation}\label{pfj:eq-factor}
 L=\Delta\nabla_q,\qquad
 \Delta\in\operatorname{Diff}^{n-1}(E^{q+1},F).
\end{equation}
For each \(q\ge0\) there is an example with flat \(V\),
\(E=\mathcal O\) with its trivial connection and \(L\)
of order three, in which no such \(\Delta\) exists
even as a linear map over the base ring.
\end{theorem}

For \(q=0\) apply this to \(Dv\). The factor then
automatically kills \(\nabla_0u\). For \(q=1\)
apply it to the difference of two factors. Thus in
the projective case the quotient of operators on
scan~232 is
\[
 \operatorname{Diff}^n_+(E,F)\simeq
 \frac{\operatorname{Diff}^{n-1}(E^1,F)}
 {\operatorname{Diff}^{n-2}(E^2,F)\circ\nabla_1}.
\]
For flat \(V\) this formula still holds through \(n=2\).
At \(n=3\) the map from the right to the left remains
injective, but surjectivity can fail. The failure for
\(q=1\) concerns differences of order three, hence
the denominator at \(n=4\).

\begin{proof}[Proof of the factorization]
In \eqref{aj:eq-stair} take total order \(n+q\) and
prefix \(E\) by means of \(\delta_{n+q}\).
Lemma~\ref{aj:lem-stair} gives an exact complex.
Write \(C^r=J^{n+q-r}E^r\) for its terms of degree
\(r\geq0\), ending at \(r=n+q\). The linearization
\(\ell_L\) kills the preceding image in \(C^q\).
For \(q>0\) this can be tested on Taylor sections,
which generate the preceding module over the base
point. Thus \(\ell_L\) gives a map on the image
of \(C^q\) in \(C^{q+1}\). The issue is precisely
extension to the latter module.

Transport from \(z\) back to \(x\) identifies the complex
with the one for the trivial line tensored over \(x\)
with \(E_x\). In fact \(T_{zx}\) is horizontal in \(z\),
so differentiation in these coordinates acts only on
the scalar forms. It suffices to split the scalar
complex. If \(V\) is projective, each scalar term is
projective by the filtration with quotients
\(\operatorname{Sym}^j V\otimes\bigwedge^r V\)
of Lemma~\ref{aj:lem-gr}. These modules are direct
summands of tensor powers in characteristic zero.
Split from the last term backwards. The argument
imposes no projectivity on \(E\) or \(F\).

When \(n=0\) the image is zero, and when \(n=1\)
it is the whole next module. For \(n=2\) it is
the kernel of \(J^1\Omega^{q+1}\to\Omega^{q+2}\)
in the scalar case. On the augmentation kernel
\(V\otimes\bigwedge^{q+1}V\) this last arrow is
exterior multiplication. It has a section on
\(\bigwedge^{q+2}V\) given, for \(h=q+2\), by
\[
 \omega_1\wedge\cdots\wedge\omega_h\longmapsto
 \frac1h\sum_{j=1}^h(-1)^{j-1}\omega_j\otimes
 \omega_1\wedge\cdots\wedge\widehat{\omega_j}\wedge
 \cdots\wedge\omega_h .
\]
The formula is alternating and needs no basis.
Tensor the splitting with \(E_x\) and extend the map
by zero on the complement. This proves
\eqref{pfj:eq-factor}.
\end{proof}

\subsection{An obstruction in order three}\label{pfj:sub-three}

Here is the mechanism. We arrange that a form \(\omega\)
is approximated to every \(s\)-adic order by exact forms.
An extension has to assign it a value compatible with
all these approximations. A quadratic jet already
distinguishes the possible values of exact forms from
the required value. Differentiating before taking that
jet costs one extra order.

\begin{proof}[Proof of the last assertion of Theorem~\ref{pfj:thm-order}]
Put \(p=q+1\), \(R=\mathbf Q[s]\), \(K=\mathbf Q(s)\),
\(H=\mathbf Q[[s]]\). Choose \(A_1,\ldots,A_p,C\in H\)
whose monomials of total degree at most three are
linearly independent over \(K\). For example take
\[
 \theta=\sum_{m\ge1}s^{m!},\qquad
 A_i=\theta^{5^{i-1}},\qquad C=\theta^{5^p}.
\]
Indeed \(\theta\) is transcendental over \(K\). A nonzero
polynomial \(P(s,X)\) over \(\mathbf Q\) vanishing on
it would, on the \(m\)-th partial sum, have order at
least \((m+1)!\) and degree at most
\(\deg_sP+m!\deg_XP\). Thus every sufficiently late
partial sum would be a root. Distinct monomials in
the required range give distinct powers by base five.

Write \(y=(y_1,\ldots,y_p)\) and set
\[
 Q(y)=\sum_i A_i y_i+C y_1^2
       =\sum_{j\ge0}s^j q_j(y),\qquad q_j\in\mathbf Q[y].
\]
Form the direct limit \(B\) of the polynomial algebras
\(R[y,x_j]\), \(j\ge0\), by the maps fixing \(y\) with
\[
 x_j\longmapsto s x_{j+1}+q_j(y),\qquad x=x_0 .
\]
Then \(\Omega^1_{B/R}\) is flat. It is the filtered
colimit of the free modules obtained by extending the
differentials at each stage to \(B\). The algebra \(B\)
itself is flat over \(R\). All the maps become
isomorphisms after inverting \(s\), and over \(K\)
we have exactly \(K[y,x]\).

Let \(\mathfrak a\) be the kernel of evaluation at
\(y=x_j=0\) for all \(j\). Using relative forms over
\(R\), put
\[
 W=\Omega^p/\mathfrak a^3\Omega^p,\qquad
 F=\operatorname{im}\big(\Omega^{p-1}
       \xrightarrow{d}\Omega^p\longrightarrow W\big)
       \quad\text{as an \(R\)-module}.
\]
Give \(F\) its \(B\)-action through \(B\to R\).
This choice of action is important. Define
\(L(\beta)=[d\beta]\in F\), with brackets denoting
reduction in \(W\). In a commutator with \(b\in B\)
one simply precomposes with multiplication by
\(b-b(0)\). Four such factors give zero after \(d\)
and reduction, so the order is at most three.
For \(p=1\) we have \(L(1)=0\), and for \(p>1\)
we have \(Ld=0\).

To test values in \(W\), substitute
\[
 x_j\longmapsto\sum_{k\ge j}s^{k-j}q_k(y)
 \quad\text{in }H[y]
\]
and take differentials over \(H\), so \(x\) becomes
\(Q\). With \(\tau=dy_1\wedge\cdots\wedge dy_p\),
this gives an \(R\)-linear map
\[
 \lambda:W\longrightarrow \big(H[y]/(y)^3\big)\tau .
\]
Indeed the augmentation ideal maps into \((y)\).
Writing \(\iota_i\) for contraction by the \(i\)-th
coordinate vector, we have
\(L(y_1^3\iota_1\tau)=[3y_1^2\tau]\), detected by
\(\lambda\). This is a triple commutator evaluated at
\(\iota_1\tau\), proving that the order is three.

Suppose an \(R\)-linear \(\Delta:\Omega^p\to F\)
satisfied \(\Delta d=L\). Put \(\omega=x\tau\).
Choose \(\beta\) with \(\Delta\omega=[d\beta]\)
by the definition of \(F\). For each \(N\),
\[
 \omega=\left(\sum_{j<N}s^j q_j(y)\right)\tau
          +s^N x_N\tau .
\]
The first term is exact by integration in \(y_1\)
over \(R\), so \(\Delta\) takes it to its own class.
Consequently
\(\lambda[\omega-d\beta]\) is divisible by every
\(s^N\) in the target of \(\lambda\), hence zero.
Only that target needs to be separated.

Work over \(K\) and write
\[
 \omega-d\beta=f(x,y)\tau+
   \sum_i g_i(x,y)\,dx\wedge\iota_i\tau .
\]
The coefficients are polynomials, since \(\beta\)
comes from a finite stage. The last vanishing says in
the fraction field of \(H\) that
\begin{equation}\label{pfj:eq-graph}
 f(Q,y)+\sum_i Q_{y_i}\,g_i(Q,y)=0
                      \pmod{(y)^3}.
\end{equation}
Only Taylor terms of degrees zero, one and two enter.
Their coefficients after substitution have total degree
at most three in the \(A_i,C\). Thus we may compare
coefficients in those letters as independent variables.

The constant term \(f_0+\sum A_i g_{i,0}\) kills all
constant coefficients. Write the linear parts as
\(f_1=h x+c^{\mathrm t}y,\ g_1=b x+My\).
Degree one in \eqref{pfj:eq-graph} gives
\[
 h A^{\mathrm t}y+c^{\mathrm t}y+
 (A^{\mathrm t}b)(A^{\mathrm t}y)+A^{\mathrm t}My=0.
\]
Thus \(c=b=0\) and \(M=-hI\). The corresponding form
is \(h(x\tau-dx\wedge\sum_i y_i\iota_i\tau)\).
On a linear graph it vanishes. On our quadratic graph
it contributes
\[
 h\left(Q-\sum_i y_i Q_{y_i}\right)\tau
     =-h C y_1^2\tau .
\]
The quadratic Taylor terms see only the linear graph
to this order, so none can cancel the coefficient of
\(C\). Hence \(h=0\). All first derivatives of the
coefficients therefore vanish at the origin, whereas
\(d(\omega-d\beta)=dx\wedge\tau\). This contradiction
finishes the proof.
\end{proof}

The obstruction persists at the point
\(\mathfrak m=(s,\mathfrak a)\).
Localize the argument there. The target becomes
\(F\otimes_R R_{(s)}\), since the action is by
augmentation. Any value in it still has a representative
\([d\beta]\), allowing a denominator from \(R\setminus(s)\)
in \(\beta\). The test with the polynomial approximations
uses only the original forms and extends to this target
because those denominators are units in \(H\). Thus the
same contradiction rules out even a local factorization
at \(\mathfrak m\).

The two places in the manuscript lemma can now be read
separately. For \(p=1\) take \(E'=0,\ M=E=\mathcal O\).
The operator has a canonical value on closed forms by
Proposition~\ref{pfj:prop-circle}, with no local operator
on all one-forms inducing it at \(\mathfrak m\).
For \(p=2\) take \(D=0\). Then \(0\) and \(L\) on
one-forms are two factors with that same composite.
They agree on all closed forms, but their difference
cannot come from an operator on two-forms. The small
cases of \eqref{pfj:eq-graph} and the sign in
Example~\ref{pfj:ex-log} can be checked in
\path{code/verify_picard_fuchs.py}.

\section{When periods detect the relative class}
\label{rpe:sec-test}

Which piece of a differential equation can one read off
from the integrals around closed paths? Grothendieck
asks this for a holomorphic submersion
\(f:X\to S\) of complex manifolds
\citep[scans~222--229, (1)--(15)]{GrothCote93}.
His test by periods is exact in degree one for connected
fibers. If a fiber splits, the obstruction can be read on
the space of components. Even a smooth affine surface
over the line exhibits it.

Take finitely many relatively closed holomorphic
one-forms \(\omega_i\) and linear holomorphic differential
operators \(D_i\) on the base. We ask that, locally over
every open set of \(S\),
\begin{equation}\label{rpe:eq-period}
 \sum_i D_i\int_{Z_s}\omega_{i,s}=0
\end{equation}
for all continuous families of piecewise smooth
one-cycles. For sections \(a,b\) lying in the same
component of each fiber, form
\begin{equation}\label{rpe:eq-path}
 \mu(a,b)=\sum_i D_i\int_{a(s)}^{b(s)}\omega_{i,s}.
\end{equation}
Use a common path for all \(i\). A change of path adds
the left side of \eqref{rpe:eq-period}. The result is
therefore single-valued under that condition, and
\(\mu(a,b)+\mu(b,c)=\mu(a,c)\) by concatenation.
A reference section converts the two-point expression
into a function of one section, up to addition of a
function on the base. See the reading by Claude Opus~5.5,
\citep[P03--04]{IVPro102} and
\citep[C-SA04-402--403]{IVDossier93}.

\subsection{The connection on local constants}\label{rpe:sub-gm}
Put \(\mathscr A=f^{-1}\mathcal O_S\). Its sections on
\(X\) are locally holomorphic functions of the base
variables alone. We shall use
\[
  \mathcal H=R^1 f_*\mathscr A
        \simeq\mathbb R^1 f_*\Omega^\bullet_{X/S}.
\]
Indeed on a product of coordinate balls the relative
de Rham complex resolves \(\mathscr A\) by radial
integration in the fiber with the base as parameter.
In particular
\begin{equation}\label{rpe:eq-stein}
 0\longrightarrow
 \frac{f_*Z\Omega^1_{X/S}}{d_{X/S}f_*\mathcal O_X}
 \longrightarrow\mathcal H
 \longrightarrow R^1 f_*\mathcal O_X
\end{equation}
is exact by the short exact sequence with middle term
\(\mathcal O_X\) and quotient \(Z\Omega^1_{X/S}\).
This explains the Stein qualification beside (6) on
scan~224 \citep[MP-SA04-102]{IVDossier93}. Here the
issue is acyclicity of holomorphic functions. The
component quotient of \S\ref{stf:sub} will enter a
different question, whether periods detect a class.
If small base open sets have Stein inverse images,
the last term vanishes by Cartan's Theorem~B
\citep[Expos\'e~19, pp.~14--15]{IVCartan103}.
For a smooth proper family of elliptic curves the
quotient supplies just the holomorphic differential line
inside the two-dimensional cohomology on each fiber.
One must check even preservation of that line by the
connection. We will see the failure for the Legendre
family in \S\ref{rpe:sub-legendre}.

Katz and Oda obtain the connection for smooth schemes
over a field from the filtration by base forms
\citep[pp.~202--205, (6)--(9), Theorem~1 and (13),
and pp.~206--210, Theorem~2]{IVKO103}. Compare the
analytic construction for Hodge bundles in
\citep[pp.~43--44, (3.59)--(3.60) and Theorem~3.12]{IVVoisin103}.
Here we can identify the map in degree one on the
submersion itself. There is no assumption of a vector
bundle of fixed rank.

Represent a class over \(U\subset S\) by an additive
\v Cech cocycle \(c_{jk}\) of \(\mathscr A\) on a
cover of \(X_U=f^{-1}U\). In degree one this is always
possible by taking local sections of the corresponding
torsor. The connection is represented by \(d_S c_{jk}\).
To see this, lift the cocycle to absolute forms modulo
forms containing at least two base differentials.
With \v Cech degree \(r\) take the total differential
\(\delta+(-1)^r d\). The connecting cocycle is
\(-d_S c_{jk}\) in degree \(r=1\). Factoring out one
base form on the left identifies the kernel complex with
the shifted relative complex, with factor \((-1)^r\)
on the \v Cech terms because of the shift. Thus the
result is \(+d_S c_{jk}\). The projection formula here
uses only a local basis of \(\Omega^1_S\).
Flatness and the Leibniz rule now follow on cocycles.
In particular \(D(\nabla)\) just acts on the functions
\(c_{jk}\) by \(D\). The general filtration argument is
in \S\ref{gml:sub-margin}. Here we have the compatibility
with the filtered construction without an interchange of
cohomology and restriction to a fiber.

For \(\omega_i\), take local primitives \(g_{ij}\)
on product charts \(U_j\) with \(d_{X/S}g_{ij}=\omega_i\).
The cocycle representing \([\omega_i]\) in this convention
is \(c_{i,jk}=g_{ij}-g_{ik}\), by subtracting the total
differential of the primitives. Consequently
\begin{equation}\label{rpe:eq-cocycle}
 \xi=\sum_i D_i(\nabla)[\omega_i]\quad\text{is represented by}\quad
 B_{jk}=\sum_i D_i c_{i,jk}.
\end{equation}
The differences are functions of \(s\) locally on the
overlap. There is no need to identify distinct components
of that overlap.

\paragraph{The path calculation.}
Subdivide a path in one fiber into pieces in the
\(U_j\). Pick a holomorphic section through each
subdivision point in the corresponding overlap and
join successive sections by straight segments in the
fiber coordinates, shrinking the base. For any continuous
family of paths the original subdivision still works
near its initial parameter. The intermediate values of
the primitives enter only through the \(c_{i,jk}\), so
these sections give the same integrals. This proves
holomorphy. Around a loop the sum of the \(c_{i,jk}\)
in order is the period. For a finite cycle use the same
vertex in all meeting edges or decompose it into loops.
It follows that the period of \(\xi\), computed by adding
the \(B_{jk}\) along the loop, is exactly the left side
of \eqref{rpe:eq-period}. Changing a cocycle by a
coboundary leaves the sum unchanged.
This proves the differentiation rule (15), admitted on
scan~228, in the setting of (1)--(7)
\citep[U2--U4, P2--P4]{IVKThirteen102},
\citep[P05--09]{IVPro102},
\citep[C-SA04-404--408 and MP-SA04-103]{IVDossier93}.
The argument works for any class of \(\mathcal H\)
represented locally over the base, by applying the
same subdivision to its cocycle.

\subsection{The obstruction on the space of components}
\label{rpe:sub-obstruction}

For comparison, Bonnet distinguishes polynomial
one-forms with zero periods on generic fibers from
relative polynomial differentials of functions
\citep[pp.~1--2, Definition~1.1, Proposition~1.2 and
Theorem~1.5]{IVBonnet103}. For a dominant polynomial
map from affine space the quotient is torsion over the
polynomial base. Le\'on and Sc\'ardua use continuation
along plaques with transverse sections to produce a
holomorphic primitive in their first integration lemma
\citep[Theorem~1.1, p.~6, proof p.~30]{IVLS103}.
They address polynomiality and singular fibers.
Our test is on \emph{all} fibers of a submersion,
with holomorphic coefficients. We apply continuation
to the differentiated cocycle itself.

Let \(C_U\) be the set of connected components of
the fibers over \(U\), with quotient map
\(p:X_U\to C_U\). It is locally a copy of the base.
Indeed the saturation of an open set by fiber components
is open. From a point in the saturation follow a path
in the fiber to the given open set. The subdivision above
works for all sufficiently close starting points, allowing
the first segment to vary. Thus \(p\) is open. The
image of a product chart with connected slices maps
homeomorphically to its base open set. This gives
\(C_U\) its sheaf \(\mathcal O_{C_U}\) of holomorphic
functions, even when it is non-Hausdorff. In particular
\(\mathscr A=p^{-1}\mathcal O_{C_U}\).

\begin{theorem}\label{rpe:thm-detect}
The classes of \(H^1(X_U,\mathscr A)\) whose periods
vanish for all local families of cycles are exactly the
image of the injection
\[
 p^*:H^1(C_U,\mathcal O_{C_U})\hookrightarrow
       H^1(X_U,\mathscr A).
\]
For a surjective holomorphic submersion with connected
fibers, \eqref{rpe:eq-period} is therefore equivalent
to \(\xi=0\) in \(\mathcal H\).
\end{theorem}
\begin{proof}
A torsor pulled back from \(C_U\) is constant along
each fiber component, so has zero periods. A global
section of the pullback is constant there in any
trivialization downstairs. It descends by using local
sections of \(p\), proving injectivity.

Conversely, take an \(\mathscr A\)-torsor with vanishing
periods. On a component chart pick a local transversal
and a germ of section along it, shrinking the chart so
that a single trivialization suffices there. Extend
the section over the full inverse image of the chart
by continuation in each connected slice of \(p\).
The ambiguity along a loop is the sum of the transition
functions, as a \emph{germ} on the base. Each loop
extends to a local family by subdivision, so the sum
vanishes as a germ. The continued sections are locally
sections of the torsor by the same finite chain of
charts around any given path. Differences on overlaps
are constant along each component and descend to
holomorphic functions on the component space. They glue
a torsor there whose pullback is the original one.

With connected fibers \(C_U=U\). A torsor on \(U\)
has local sections, so its class disappears on passing
to the sheaf on the base. Conversely a class locally
zero there has zero periods on each local family.
\end{proof}

\begin{example}[Two origins]\label{rpe:ex-two}
Take the Danielewski surface
\[
 X=\{(t,y,w):tw=y(y-1)\}\longrightarrow\mathbf C_t .
\]
This is the two-chart construction recalled by Dubouloz
\citep[introduction, p.~1, after Danielewski]{IVDF103},
with the roots normalized to \(0,1\).
Over a disk \(U\) about zero we have two charts
\[
 y=i+t u_i,\qquad w=(2i-1)u_i+t u_i^2,
 \qquad i=0,1.
\]
Each omits the other special line. The inverse coordinate
is \((y-i)/t\) off zero and \(w/(y+i-1)\) near the
retained line. Thus the projection is a submersion.
The total space over \(U\) is a closed submanifold of
\(U\times\mathbf C^2\), hence Stein. Every fiber
component is an affine line, so every period vanishes.

On the overlap \(u_0-u_1=1/t\). The one-forms
\(d_{X/U}u_i\) therefore give a single form \(\omega\),
but their primitives cannot be adjusted by holomorphic
functions on the two disks to agree. The difference
would have to be \(1/t\). In fact Theorem~\ref{rpe:thm-detect}
computes the entire group. The two disks of \(C_U\)
meet in \(U^*=U\setminus\{0\}\), so by Theorem~B
and the two-open-set exact sequence,
\[
 H^1(X_U,\mathscr A)=H^1(C_U,\mathcal O_{C_U})
   \simeq\mathcal O(U^*)/\mathcal O(U),\qquad
 [\omega]\longleftrightarrow[1/t].
\]
The connection differentiates this quotient. Thus
\(t[\omega]=0\), also clear from
\(t\omega=d_{X/U}y\), whereas
\(\nabla_{\partial_t}[\omega]\) corresponds to
\(-1/t^2\). The class persists on every smaller disk
about zero. This supplies the additional qualification
needed for the converse on scan~229, even with the
Stein hypothesis of scan~224.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
 \draw[thin] (-4,1.9)--(-.1,1.9);
 \draw[thin] (.1,1.9)--(4,1.9);
 \draw (0,1.9) circle (.1);
 \draw[thin] (-4,0)--(4,0);
 \draw[densely dotted] (0,2.33)--(0,2.03);
 \draw[densely dotted] (0,1.77)--(0,1.46);
 \fill (0,2.38) circle (1.8pt) node[above]{\(0_0\)};
 \fill (0,1.42) circle (1.8pt) node[below right]{\(0_1\)};
 \fill (0,0) circle (1.8pt) node[below]{\(0\)};
 \draw[->] (-2.9,1.8)--(-2.9,.09);
 \draw[->] (2.9,1.8)--(2.9,.09);
 \draw[->,dotted] (0,1.35)--(0,.1);
 \node at (4.6,1.9) {\(C_U\)};
 \node at (4.6,0) {\(U\)};
 \node at (-2.55,2.31) {\(u_0-u_1=1/t\)};
 \node at (2.45,2.31) {\(d_{X/U}u_0=d_{X/U}u_1\)};
\end{tikzpicture}
\caption{Component space in Example~\ref{rpe:ex-two},
shown along a real diameter. Only the origins are doubled.
The two points replace the open circle. Every nonzero parameter
has just one point upstairs, and every pair of
neighborhoods of the two origins intersects.}
\label{rpe:fig-two}
\end{figure}

\section{Moving endpoints and the Legendre periods}
\label{rpe:sec-endpoints}

Grothendieck ends scan~230 by asking for the two terms
left when the endpoints move
\citep[scans~226--230, (13)--(15)]{GrothCote93}
\citep[U5, Q3, R1]{IVKThirteen102}.
The issue is already visible for the product over a
line with sections \(0,t\). At \(t=0\) they would
require two horizontal lifts of the same tangent vector
at the same point \citep[P10--12]{IVPro102}.
Their vertical velocities in these coordinates are
\(0\) and \(1\), whereas the horizontal lift is unique.
There is no need to change the connection to fit the
sections.

\subsection{The formula in every order}\label{rpe:sub-jet}
Use the charts of \eqref{rpe:eq-cocycle}. When
\(\xi=0\), work over a base neighborhood on which
the class is zero. After refinement write
\(B_{jk}=b_j-b_k\) with \(b_j\in\mathscr A(U_j)\).
For a local section \(c\) in \(U_j\) put
\[
  \Theta(c)=\sum_i D_i(g_{ij}\circ c)-b_j\circ c .
\]
This is independent of \(j\). The path calculation gives
\(\mu(a,b)=\Theta(b)-\Theta(a)\). A change of the
trivialization \(b_j\) adds the same function at endpoints
in the same component. If one knows only
\eqref{rpe:eq-period}, the calculation works on each
component chart of Theorem~\ref{rpe:thm-detect}.

Suppose as on scan~224 that there is a flat holomorphic
horizontal distribution for \(f\) over the neighborhood
under consideration. In its product coordinates \((s,y)\)
let \(\bar D\) act with \(y\) fixed. Changes of flat
fiber coordinates are locally independent of \(s\), so
these lifts act on relative forms and commute with
\(d_{X/S}\). They give
\[
 h_j=\sum_i\bar D_i g_{ij},\qquad h_j-h_k=B_{jk},\qquad
 d_{X/S}h_j=\sum_i\bar D_i\omega_i .
\]
In particular \(\varphi=h_j-b_j\) is a global relative
primitive of the last form over this neighborhood.
Conversely such a primitive gives the \(b_j\).
This proves (8)--(10) and independence in cohomology.
For another flat lift, \(h'_j-h_j\) agrees on overlaps,
so the change of form is relatively exact. In first
order this is also Cartan's identity
\(\mathcal L_v\omega=d_{X/S}\iota_v\omega\)
for the difference \(v\) of two lifts.

\begin{proposition}\label{rpe:prop-ends}
With this primitive, the endpoint rule is
\begin{align}
 \mu(a,b)&=\varphi(b)-\varphi(a)+R(b)-R(a),
                                      \label{rpe:eq-ends}\\
 R(c)&=\sum_i\big(D_i(g_{ij}\circ c)
                         -(\bar D_i g_{ij})\circ c\big).
                                      \label{rpe:eq-diff}
\end{align}
The correction \(R\) uses only jets of the sections and
the forms. For one term, write \(\omega=\sum_j w_j\,dy_j\)
in flat fiber coordinates, write \(c(s)\) for its fiber
coordinates on the section and put
\(D=\sum_{|\alpha|\le r}d_\alpha(s)\partial_s^\alpha\).
At \(s\) set \(y_0=c(s)\) and \(v=c(s+h)-y_0\).
Its contribution is
\begin{equation}\label{rpe:eq-coeff}
 \sum_{|\alpha|\le r} d_\alpha(s)\,\alpha!\,[h^\alpha]
 \sum_{1\le|\beta|\le r}
     \frac{\partial_y^{\beta-e_j}w_j(s+h,y_0)}
          {\beta!}\,v^\beta ,
\end{equation}
where for each \(\beta\) one chooses any \(j\) with
\(\beta_j>0\). There is no sum over that choice.
\end{proposition}
\begin{proof}
Substitute \(b_j=h_j-\varphi\) in \(\Theta\).
To identify the two terms on scan~230
\citep[MP-SA04-104]{IVDossier93}, let \(c_0\) be
horizontal through \(c(s_0)\). In a single chart,
\[
 \left.\sum_i D_i\int_{c_0(s)}^{c(s)}\omega_{i,s}
 \right|_{s=s_0}=R(c)(s_0),
\]
since \(D_i(g_{ij}\circ c_0)(s_0)\) differentiates at
fixed fiber coordinates. Insert \(c=b\) with sign \(+\)
and \(c=a\) with sign \(-\).
In \eqref{rpe:eq-diff} adding a function of the base
to a primitive has no effect. Expand
\[
   g(s+h,y_0+v)-g(s+h,y_0)
\]
first in \(v\). Its constant term cancels, and \(v\)
has positive order in \(h\). For the other coefficients
\(\partial_y^\beta g=\partial_y^{\beta-e_j}w_j\) by
relative closedness and the primitive identity.
Extracting the coefficients for \(D\) proves
\eqref{rpe:eq-coeff}. In particular the \(r\)-jet of \(c\)
and the \((r-1)\)-jet of the form suffice for \(r\ge1\).
\end{proof}

The formula uses only differentiation and arithmetic
once the relative primitive \(\varphi\) is known. Its
two corrections vanish on horizontal sections, recovering
(14). This gives a difference of values, which need
not vanish. Take \(D=1,\ \omega=dy\) on a product
and horizontal endpoints \(0,1\). The value is \(1\)
although every period is zero
\citep[P07]{IVPro102}, \citep[C-SA04-406]{IVDossier93}.
It is the closed-cycle case of the passage after (14)
that gives the required vanishing.

For a base derivative \(\partial_s\), the correction
is the pairing of \(\omega\) with the vertical velocity
of the endpoint. More generally, if paths are moved by
a velocity field \(v\) projecting to the base derivative
and \(\widehat\omega\) is any absolute lift, differentiation
of the pullback along the path gives
\[
 \frac{d}{ds}\int_{C_s}\omega_s
  =\int_{C_s}\iota_v d\widehat\omega
      +\big[\iota_v\widehat\omega\big]_a^b .
\]
Indeed \(\mathcal L_v=d\iota_v+\iota_v d\), with the
first term integrated at the two ends. This works
piecewise with a common velocity at the joints. In
product coordinates the interior term uses
\(\partial_s\omega+\iota_{v_{\rm vert}}d_{X/S}\omega\)
for the lift having no base component.
For the relative-cohomology version, Li, Lian and Yau
use the pairing \(\int_\Gamma\alpha-\int_{\partial\Gamma}\beta\).
The boundary part of their derivative for \(\beta=0\)
is minus the contraction with \(\alpha\), giving the
same positive sign at \(b\)
\citep[pp.~3--4, (2.1)--(2.6), Proposition~2.2]{IVLLY103}.
Their argument uses the boundary of the swept chain
for a smooth family of projective pairs.

For the orbital arcs of Zhao and Tian,
\(y^2/2+F(x)=h\), use \(x\) as fiber coordinate
where \(y\ne0\). The form \(x^i y\,dx\) gives the
boundary term \(x_b^i y_b x_b'-x_a^i y_a x_a'\)
and interior integrand \(x^i\,dx/y\).
This recovers their \(J_i\) and its subtraction from
the derivative in \citep[Theorem~1.2, (5)--(6), p.~3
and (36)--(37), p.~12]{IVZT103} on these charts.
A velocity pairing on a base of dimension two need
not itself be closed. For \(\omega=s\,dy\) and
the section \(y=t\) it gives \(s\,dt\) with derivative
\(ds\wedge dt\). The argument at the foot of scan~230
is struck through
\citep[P13]{IVPro102}, \citep[C-SA04-409--411]{IVDossier93}.

\subsection{From periods to the torsor of splittings}
\label{rpe:sub-split}

Here is the precise relation with
\S\ref{pfj:sec-main}. Take a flat bundle \(H\) and
a subbundle \(W\) with local frame \(\omega_i\).
In the geometric application \(H\) is first de Rham
cohomology, \(W\) the holomorphic differential forms.
Let \(\widetilde H\) be a flat extension
\[
 0\longrightarrow\mathcal O\longrightarrow
 \widetilde H\xrightarrow{\pi}H\longrightarrow0
\]
with a prescribed linear lift of \(W\), sending
\(\omega_i\) to \(\widetilde\omega_i\).
The first arrow is horizontal. The setup in Bertrand's
account of the Manin map for abelian schemes arises
because the kernel has Hodge type \((0,0)\), and
\(\mathrm{Fil}^1\) thus selects the lift
\citep[\S2.3, pp.~1308--1310]{IVBertrand102}.
No horizontal lift of \(W\) is assumed.

Use \(E=H^\vee,\ M=W^\vee\) and restriction for \(v\).
Then \(P\) is the torsor of linear splittings of \(\pi\),
and \(P'\) the splittings with the prescribed restriction.
Their difference lies in \(E'=\operatorname{ann}(W)\).
For
\[
 D(m)=\sum_i D_i\langle m,\omega_i\rangle
\]
the Picard--Fuchs condition and the section of Manin are
respectively
\begin{equation}\label{rpe:eq-pair}
 \sum_i D_i(\nabla)\omega_i=0,\qquad
 \mu_D=\sum_i D_i(\widetilde\nabla)\widetilde\omega_i
                        \ \in\ker\pi=\mathcal O .
\end{equation}
Indeed, contracting \(v_z T_{zx}e_x\) with
\(\omega_i(z)\) pairs \(e_x\) with the transport of
\(\omega_i(z)\) back to \(x\). Differentiating the
latter at \(x\) evaluates the covariant derivatives,
as one sees in a flat frame. This proves the first
formula. For a splitting \(p\in P'\), evaluating
\(a_p\) at \(\omega_i(z)\) gives the difference
\[
 \widetilde\omega_i(z)-
 T^{\widetilde H}_{zx}\,p_x\big(T^H_{xz}\omega_i(z)\big).
\]
Transport back to \(x\), then apply the row of
operators. The second term becomes
\(p_x(\sum D_i(\nabla)\omega_i)=0\), proving the second
formula. The calculation also works algebraically in
characteristic zero on a smooth base by the finite
Taylor transports of Theorem~\ref{aj:thm-main}, with
successive derivatives given by \eqref{pfj:eq-key}
for linear sections. Thus the maps called \(\phi\)
and \(\phi_y\) in \citep[p.~1309]{IVBertrand102} give
the two sides of the calculation.

For a proper smooth family of connected complex curves
and disjoint sections \(a,b\), use first cohomology
relative to the two endpoints. The exact sequence of
the pair gives this extension, with kernel the functions
on the two points modulo constants. Identify the kernel
with scalars by \(\beta\mapsto\beta(a)-\beta(b)\)
in the pairing above. The lift of a holomorphic
one-form is \((\omega,0)\). It is well-defined on
the holomorphic differential subspace since a holomorphic
primitive on a compact connected curve is constant.
Horizontal cycles span the dual of the absolute
cohomology. Evaluating the second formula on a
transported path from \(a\) to \(b\) therefore gives
exactly \eqref{rpe:eq-path}, with the same sign.
This use of the pair does not require the two endpoints
to be horizontal for a chosen distribution on \(X\).

For another instance of this ambiguity, Jefferson and
Walcher evaluate a normal function from homologous
curves on a threefold against a holomorphic three-form
\citep[pp.~5--6, (1.6), (1.10)--(1.14)]{IVJW102}.
Changing the bounding three-chain adds a period.
The homogeneous operator kills it and the value is
additive in the boundary. The argument here recovers
that cancellation. It gives no reconstruction of
integral monodromy from the inhomogeneous term.

\subsection{The period ratio and the connection with three cusps}
\label{rpe:sub-legendre}

In the case of the Legendre family the operator responsible
for the ambiguity also determines which of the two
connections in Proposition~\ref{pc:prop-three-punctures}
occurs. Write
\[
  y^2=F(x)=x(x-1)(x-t),\qquad \omega=dx/y,\qquad
  a=t(1-t),\qquad L=\partial_t\,a\,\partial_t-\tfrac14 .
\]
Here \(t\ne0,1\), and \(\partial_t\) in the integrand
fixes \(x\). The smooth projective curve has its zero
at infinity. Richard Fuchs gives the fixed-limit and
closed-path equations with the opposite overall sign
\citep[p.~2, (1)--(2a)]{IVRF103}. Compare
\citep[pp.~75 and~78]{IVManin102}
and \citep[Theorem~1.1, (1.1)--(1.3)]{IVPVI102}.
In our convention
\begin{equation}\label{rpe:eq-L}
  L\omega=\tfrac12 d_{X/S}\frac{y}{(x-t)^2}.
\end{equation}
Compare the same primitive in Book~II.A
\citep[p.~47, after Proposition~2.24]{IVIIA99}
and the change of basis in \eqref{gml:eq-legendre}.
Indeed \(\partial_t(1/y)=1/(2y(x-t))\), and division
of the two sides by \(\omega\) gives
\[
 \frac{3a}{4(x-t)^2}+\frac{1-2t}{2(x-t)}-\frac14
     =\frac{F_x}{4(x-t)^2}-\frac{F}{(x-t)^3}.
\]
This is a meromorphic identity on the curve. A cycle
can be represented off the ramification points, using
fixed projected paths locally in \(t\), and the integral
of the exact differential is zero. Thus \(L\) kills
every period.

The cuts \(0\) to \(t\) and \(t\) to \(1\), followed
back on the other sheet, give independent solutions.
Compare the cycles in \citep[pp.~1--3]{IVDDH103}
and the half-period convention in
\citep[p.~3, (1.12)--(1.16)]{IVHM103}.
Indeed, for \(0<t<1\), the first integral up to a
constant factor is
\(\int_0^1 du/\sqrt{u(1-u)(1-tu)}\), by \(x=tu\).
It tends to \(\pi\) as \(t\) tends to zero.
The second has fixed phase, and its magnitude dominates
a positive multiple of \(\int_{2t}^{1/2} dx/x\).
Thus the ratio varies. The holomorphic differential
line is not horizontal, since otherwise both periods
would solve the same first-order equation.

Put \(p=a'/a\). Multiplying both solutions by a local
square root of \(a\) removes the first derivative
without changing the ratio \(w\). By
Theorem~\ref{pc:thm-fuchs},
\begin{equation}\label{rpe:eq-schwarz}
 S(t,w)=-\frac1{2a}-p'-\frac{p^2}{2}
        =\frac{1-t+t^2}{2t^2(1-t)^2}=Q_{\mathrm{cusp}}(t).
\end{equation}
Thus, up to a constant projectivity, the period ratio
is the developing map of the uniformizing connection.
Inverting the ratio changes the sign and introduces
the square of the derivative by the Schwarzian chain
rule. This is the modular lambda equation of
\citep[(1.12)]{IVHM103}. With the normalization of
scan~36 we get \(G=-2Q_{\mathrm{cusp}}(t)(dt)^2\).
This gives a specific geometric realization of that
calculation for this coefficient. Neither scan~36
nor the period sheets select this family
\citep[P04]{IVPro93a}, \citep[HC12]{IVPro93},
\citep[P14 and X01]{IVPro102}.

\subsection{The derivative at the upper limit}\label{rpe:sub-manin}
Let \(P=(X(t),Y(t))\) be a local point with \(Y\ne0\)
in the finite chart. Put
\(u=\int_\infty^P\omega\). Its period ambiguity
disappears on applying \(L\). The term at infinity
in \eqref{rpe:eq-L} is zero, and near infinity
\(x^{-1/2}\) gives a fixed parameter on a chosen sheet.
At the other end the first derivative contributes
\(X'/Y\). The second differentiation also acts on
the integral of \(\partial_t\omega\). Hence
\begin{equation}\label{rpe:eq-moving}
 \mu(P)=Lu=
 \frac{Y}{2(X-t)^2}
 +\left(\frac{aX'}{Y}\right)'
 +\frac{aX'}{Y}\frac{1}{2(X-t)} .
\end{equation}
The prime on the middle term is a total derivative.
The final factor is the logarithmic derivative of
\(1/y\) \emph{at fixed \(x\)}, evaluated at \(x=X\).
In particular, the choice of a moving endpoint and
the differentiation of an integrand are different
operations in \eqref{rpe:eq-coeff}.

This specifies the convention needed at the last
factor of the display for \(\mu_E\) in
\citep[\S1.1, p.~1302]{IVBertrand102}
and \citep[p.~2]{IVBertrandPre102}. With the coordinates
there, that factor is printed as \(\eta'/\eta\).
For a total derivative along the section one has instead
\[
 \frac{Y'}Y=\frac{X'}2
 \left(\frac1X+\frac1{X-1}+\frac1{X-t}\right)
                 -\frac1{2(X-t)} .
\]
A torsion section distinguishes the expressions.
Set \(t=r^2,\ X=r,\ Y=\mathrm i r(1-r)\),
where \(\mathrm i^2=-1\). The line of slope
\(\mathrm i(1-r)\) through \((0,0)\) meets the cubic
again twice at \(P\), since the equation reduces to
\(x(x-r)^2=0\). Thus \(2P=(0,0)\).
The elliptic logarithm is additive modulo periods,
so the answer must vanish. Formula~\eqref{rpe:eq-moving}
gives zero, whereas substitution of the total
\(Y'/Y\) for the final factor gives
\((1+r)(1-3r)/(4\mathrm i r^2(1-r))\).

For clarity, the translation to the sixth Painlev\'e
equation can be checked without any choice of logarithm.
Expanding \eqref{rpe:eq-moving} gives
\[
 \frac{a\mu}Y=\frac{a^2}{Y^2}
 \left\{X''-\frac{X'^2}2
 \left(\frac1X+\frac1{X-1}+\frac1{X-t}\right)
 +\left(\frac{a'}a+\frac1{X-t}\right)X'\right\}
 +\frac{a}{2(X-t)^2}.
\]
Equating the braces to \(Y^2/a^2\) times
\(\alpha+\beta t/X^2+\gamma(t-1)/(X-1)^2+
\delta t(t-1)/(X-t)^2\) is precisely (0.1) of
\citep{IVPVI102}. This yields the equation attributed
there to R.~Fuchs,
\begin{equation}\label{rpe:eq-pvi}
 a\mu=Y\left(\alpha+\frac{\beta t}{X^2}
       +\frac{\gamma(t-1)}{(X-1)^2}
       +\frac{(\delta-\tfrac12)t(t-1)}{(X-t)^2}\right),
\end{equation}
as in the first reformulation in
\citep[p.~1303]{IVBertrand102}.

There is one further sign when one packages these
terms by translations. For a root \(e\) of \(F\) the
chord through \((e,0)\) has slope \(Y/(X-e)\).
After removing the two known intersections, the
remaining abscissa is \(e+F_x(e)/(X-e)\). Reflection
then gives
\[
 y(P+(e,0))=-\frac{F_x(e)}{(X-e)^2}Y .
\]
With \(e_i\) the origin followed by the points above
\(0,1,t\), and \(\kappa=(\alpha,-\beta,\gamma,
\tfrac12-\delta)\), the right side of
\eqref{rpe:eq-pvi} is \(\sum_{i=0}^3\kappa_i y(P+e_i)\).
Thus for these fixed parameters the denominator in
the expression for \(\mu\) is \(t(1-t)\).
Using \(t(t-1)\) as in the definition of \(\psi_\kappa\)
on p.~1303 amounts to replacing \(\kappa\) by
\(-\kappa\). The finiteness argument in
\citep[Proposition~1.1, pp.~1303--1304]{IVBertrand102}
ranges over all parameters and uses the span of the
same four functions, unchanged by this convention.
We use no assertion about the full kernel of the Manin
map. The derivative, the torsion example, the translations
and \eqref{rpe:eq-schwarz} are checked by
\path{code/verify_relative_periods.py}.

\paragraph{The logarithmic differential on scan 221.}
\label{rpe:par-log}
One can also eliminate a period ambiguity by differentiating
a local logarithm before applying the operator
\citep[scan~221]{GrothCote93},
the reading by Claude Opus~5.5,
\citep[U1 and Q1]{IVKThirteen102}.
For a constant commutative complex Lie group, local
logarithms near the identity differ on continuation by
locally constant translations. One can translate any
fixed neighborhood to work at the identity.
Their differentials equal \(g^{-1}dg\), in the
left trivialization. For an operator killing constants,
the value on a logarithm is therefore the action on
the closed form as in Proposition~\ref{pfj:prop-circle},
or directly by ordinary local integration. In the
additive case this follows immediately by subtraction.

For a matrix group, differentiating the inverse gives
\(d(g^{-1}dg)=-(g^{-1}dg)\wedge(g^{-1}dg)\)
in the same left convention
\citep[pp.~1--3]{IVMaurer103}.
For example the upper right entry for
\(g=\left(\begin{smallmatrix}x&y\\0&1\end{smallmatrix}\right)\)
is \(dy/x\), with nonzero derivative
\(-dx\wedge dy/x^2\). Thus a condition killing the
bracket is needed for this particular closed-form
target \citep[P02]{IVPro102},
\citep[C-SA04-401]{IVDossier93}. The fragment does
not fix a general meaning of the subgroup \(E\) in
its opening quotient. To descend through any specified
subgroup one must also check that the composite
vanishes on it.

\section{Gauss--Manin over a base with torsion}
\label{gml:sec-base}

Which connection differentiated the Legendre periods in
\eqref{rpe:eq-L}? There are two ways to compute it. Lift a
vector field on the base to the curve, or lift a relative
form to an absolute one. The second prescription still
makes sense where vector fields do not detect all
differentials. What one can differentiate there may be
the complex, with no possible connection on its individual
cohomology modules. Even the affine line exhibits this
distinction (Example~\ref{gml:ex-cross}).

In his question about a Leray spectral sequence, Grothendieck
proposes to take cohomology on the base with the canonical
connections on the relative groups
\citep[p.~103, note~13]{IVGDR104}. Katz and Oda obtain
the connection from a filtration, compare with lifts of
derivations and prove the Leray formula for an affine base
\citep[Theorems~1--3, pp.~204, 209--211]{IVKO103}.
Their note on p.~212 credits Deligne with removing
affineness. Katz gives the construction with coefficients
\citep[(3.2.0)--(3.3.3), pp.~182--184]{ConnKatz1970}.
For a different extension, to a possibly singular total
space embedded in a smooth one, Hartshorne completes the
forms along the embedding and uses the composition of
direct images of modules with integrable connection
\citep[III, Theorem~4.1 and Proposition~4.2,
pp.~74--77]{IVHart104}.

Here the morphism \(X\to S\) stays smooth, and it is
\(S\to T\) that need not be smooth. This is the issue in
Grothendieck's calculation after Katz and Oda
\citep[scans~162--167, (1)--(22)]{GrothCote93}.
The preceding cover on scan~161 and the letterhead on
scan~155 supply no date for this calculation
\citep[SA03-817]{IVDossier93}. We follow the distinction
between the two complexes on scan~164 made in
\citep[M3--M4]{IVKTwo99}. Compare the interpretation by Claude Opus~5.5. For the two flatness conditions
we keep the qualification on scan~167
\citep[opening of the notes, scans~165--167]{IVKThree104}.
They do different jobs.

\subsection{Two tensor products to check}\label{gml:sub-two}

Let \(X\xrightarrow{f} S\xrightarrow{g} T\) be morphisms
of schemes, \(f\) smooth, quasi-compact and quasi-separated.
Let \(E\) be a quasi-coherent module on \(X\) with
integrable \(T\)-connection. Use Zariski sheaves and put
\[
 V^a=\Omega^a_{S/T},\qquad
 L=(\Omega^\bullet_{X/S}\otimes E,d_E),\qquad
 C=\mathbf Rf_*L,\qquad M^q=\mathcal H^q C.
\]
Write forms on the left. The relative differential of \(L\)
is linear over \(f^{-1}\mathcal O_S\). In general it is
only the \emph{terms} that are quasi-coherent
\(\mathcal O_X\)-modules. For instance \(d_{X/S}(x)=dx\)
on the affine line. Compute \(C\) over \(f^{-1}\mathcal O_S\)
and \(\mathcal O_S\). The complex
\(B=(\Omega^\bullet_{X/T}\otimes E,d_E)\) has the weaker
linearity over \((gf)^{-1}\mathcal O_T\).

Filter \(B\) by at least \(a\) factors from the base \(S\),
writing this filtration \(F^a\). Smooth coordinates for
\(f\) split the cotangent sequence locally, even for this
\(S/T\). Thus the filtration is locally split in each
degree before tensoring with \(E\). By Leibniz it is
preserved by \(d_E\), and
\begin{equation}\label{gml:eq-graded}
 \operatorname{gr}_F^a B
  \simeq (f^{-1}V^a\otimes_{f^{-1}\mathcal O_S} L)[-a].
\end{equation}
Indeed, for a lifted relative form with coefficients, wedge
a base form on its left. Differentiating the base form
adds a base factor. Differentiating the lift contributes
\((-1)^a\) times the relative differential, precisely the
shift sign. This proves the assertion independently of
the splitting. Exactness at the left of the cotangent
sequence alone would still leave the exterior powers to
check in the wider variant penciled in on scan~162.

\begin{proposition}[The two comparisons]\label{gml:prop-two}
For fixed \(a\), set
\[
 C_a=\mathbf Rf_*(f^{-1}V^a\otimes L),\qquad
 A^{a,q}=\mathcal H^q C_a.
\]
All \(A^{a,q}\) are quasi-coherent. The natural arrows are
\begin{equation}\label{gml:eq-two}
 V^a\otimes^{\mathbf L} C\longrightarrow C_a,\qquad
 V^a\otimes M^q\longrightarrow A^{a,q}.
\end{equation}
The first is an isomorphism if the positive Tor sheaves
of \(f^{-1}V^a\) with each term of \(L\) over
\(f^{-1}\mathcal O_S\) vanish. In particular it suffices
that \(E\) be flat over \(S\), or that \(V^a\) be flat.
Given the first isomorphism, the second is an isomorphism
for all \(q\) if
\(\operatorname{Tor}^{\mathcal O_S}_i(V^a,M^j)=0\)
for all \(i>0\) and all \(j\). In particular flatness of
\(V^1\) gives both comparisons in every degree.
\end{proposition}

\begin{proof}
These are the projection and cohomology questions in
(3), (8) and (21). See
\citep[CL-SA03-827--828, 833 and 835,
MP-SA03-135]{IVDossier93}. For terms flat over the base
the first map is the projection formula of
\citep[Tags~0FML and 0FMM]{Stacks}. We give the
argument also for the stated Tor hypothesis.

The first map uses the derived projection map followed by
passage to ordinary tensor upstairs. The second pairs a
local form with a relative class. Work over an affine open
of \(S\). The complex \(L\) there is bounded, since finitely
many smooth charts suffice. For an affine open in its
source take sections term by term. They compute the derived
sections by quasi-coherence of the terms. A free resolution
of \(V^a\) on the base, pulled back and tensored with any
one term, gives the corresponding tensor calculation on
this affine open. Its higher homology vanishes by the
Tor hypothesis and exactness of affine sections. Totalize
over the finitely many relative degrees. This proves the
first comparison on that open. The resulting maps commute
with restriction.

The same calculation gives quasi-coherence and bounded
cohomology on affines, by localization. All three assertions
pass through a two-open Mayer--Vietoris triangle since derived
tensor preserves triangles. For a finite union of affine
opens the intersection of the last with the preceding union
is quasi-compact by quasi-separatedness. It has a finite
cover by principal opens in the last affine, all of whose
intersections are affine. This proves the assertions first
on that intersection by its finite \v Cech complex, then
on the union by induction. Smoothness makes the relative
forms locally free and \(f\) flat. Thus flatness of \(E\)
on \(X\), as on scan~167, implies the sufficient flatness
over \(S\).

For the second comparison, tensor the finite cohomological
truncation tower of \(C\) locally with \(V^a\) in the derived
sense. Under the second Tor vanishing each piece still has
cohomology only in its original degree. The resulting
identification is the map in \eqref{gml:eq-two}, as one
sees on a cycle tensored with a lift of the form to a free
resolution. Compare the flat cohomology case
\citep[Tag~0FMN]{Stacks}. Finally, a flat module is a
filtered colimit of finite free ones by Lazard
\citep[I, Theorem~1.2, pp.~84--85]{IVLaz104}.
Exterior powers commute with these colimits. Apply this
on stalks to \(V^1\), as suggested on scan~165.
\end{proof}

\subsection{The compatibility in the margin}\label{gml:sub-margin}

Let \(K=\mathbf R f_*B\) with the induced filtration.
For a concrete model resolve each term by the canonical
flasque resolution on \(X\), push down, and totalize,
putting form degree first. This resolution uses iterated
products of stalks, exact even after taking sections on
an open set \citep[Tag~0FKS]{Stacks}. Thus the graded
pieces of \(K\) represent \(C_a[-a]\). For each \(a\)
the sequence of two successive pieces
\[
 0\longrightarrow\operatorname{gr}^{a+1}_F K
 \longrightarrow F^aK/F^{a+2}K
 \longrightarrow\operatorname{gr}^a_F K
 \longrightarrow0
\]
gives after shifting a boundary
\(C_a\to C_{a+1}\) in the derived category of
\(g^{-1}\mathcal O_T\)-modules. We take the sign of the
boundary that lifts a cycle and differentiates it. This
fixes the increasing index in (4)--(7) on scan~163,
where the readings differ \citep[S7]{IVKTwo99}.
Successive boundaries compose to zero. Indeed the
first factors through \(F^{a+1}/F^{a+3}\) with shift,
by using \(F^a/F^{a+3}\) for the lift.

Here is the check requested in the margin of scan~163
\citep[U7--U8]{IVKTwo99},
\citep[SA03-819 and CL-SA03-829--830]{IVDossier93}.
Write \(\partial\) for the resulting maps on \(A^{a,q}\).
For a local \(c\)-form \(\beta\) on \(S/T\) and a class
\(v\in A^{a,q}\),
\begin{equation}\label{gml:eq-margin}
 \partial(\beta v)=d\beta\,v+(-1)^c\beta\,\partial v.
\end{equation}
In fact, for the resolved differential \(D\) and left
multiplication \(m_\beta\) by the pullback,
\(D m_\beta-(-1)^c m_\beta D=m_{d\beta}\).
For the resolution differential this follows from
functoriality and its sign \((-1)^{\text{form degree}}\).
For forms it is the connection rule. Lift \(v\) locally
modulo two steps and use the same lift multiplied by
\(\beta\) on the left. This proves \eqref{gml:eq-margin}
with no flatness assumption. It is the coefficient version
of Katz and Oda's (8) \citep[p.~203]{IVKO103}.
The linearity over base functions in
\citep[SA03-R93-13]{IVOpus99} applies to the relative
differential. For \(\partial\), even \(f=1_S\) and
\(E=\mathcal O_S\) give \(\partial h=dh\).

Whenever the second maps of \eqref{gml:eq-two} identify
the row, \(\partial\) at \(a=0\) is a \(T\)-connection
\(\nabla\) on \(M^q\). Equation~\eqref{gml:eq-margin}
identifies all its extensions to forms. Now
\(\partial^2=0\) does say that the curvature is zero.
Without such identifications the filtered object and
its boundaries still make sense. The Leibniz operator
already fails \(\mathcal O_S\)-linearity in the identity
example with a polynomial variable. The filtration retains more information than
the list of arrows in the derived category, for instance
the lift through three steps just used. Compare the
interpretation by coherent complexes in Antieau
\citep[pp.~1--3 and Theorem~4.12, p.~16]{IVAnt104}.
His completed derived de Rham construction has derived
exterior powers of the cotangent complex. Here we retain
the ordinary forms of scans~162--167, even on a singular
base.

\begin{example}[A reduced base and no connection]\label{gml:ex-cross}
Let \(\ell\) be a prime, \(R=\mathbf Z_{(\ell)}\),
\(T=\operatorname{Spec}R\), and take
\[
 A=R[t,u]/(\ell t,ut),\qquad S=\operatorname{Spec}A,
 \qquad X=\mathbf A^1_S,\qquad E=\mathcal O_X .
\]
The two components meet at \(\mathfrak m=(\ell,t,u)\),
since the defining ideal is \((t)\cap(\ell,u)\).
The differentials \(dt,du\) have just the relations
\(\ell\,dt=0,\ u\,dt+t\,du=0\). In the relative complex
\(A[x]\to A[x]\,dx\), the class \(e=t x^\ell\) belongs
to \(M^0\). The coefficient of \(x^\ell\) in this kernel
ranges precisely over \(\operatorname{ann}(\ell)=(t)\).
Thus \(e\) survives modulo \(\mathfrak m M^0\), since
\(t\) survives modulo \(\mathfrak m(t)\).

Now \(ue=0\). Any connection on \(M^0\) would give
\(du\otimes e+u\nabla e=0\). Modulo \(\mathfrak m\)
this kills a nonzero simple tensor. In fact one can
see the missing value directly in the first differential
\[
 \partial e=x^\ell dt\quad\text{in } A^{1,0}.
\]
It is a relative cycle since \(\ell\,dt=0\). It is outside
the image of \(V^1\otimes M^0\), whose \(x^\ell\)-coefficient
lies in \(t V^1\). So even a trivial line on a smooth
affine family can pass the first comparison and fail the
second. The same coefficient test shows why evaluation
of relative classes at geometric fibers can lose information
about sections. For instance \(e\) vanishes in the fiber of
the relative complex at \(\mathfrak m\) but survives in the
fiber of its kernel.

One can also lose the first comparison. Keep this base,
take \(f=1_S\) and \(E=A/\ell A\) with the connection induced
by \(d\), possible since \(d\ell=0\).
Here \(C=E[0]\), and \(C_1\) is concentrated in degree
zero. But
\[
 \operatorname{Tor}^A_1(V^1,E)
   =\ker\bigl(V^1/tV^1\xrightarrow{\ \ell\ }V^1\bigr)
   \ni \overline{dt}\ne0
\]
by tensoring the inclusion \(\ell A\hookrightarrow A\).
\end{example}

\subsection{The same derivative by lifting vector fields}
\label{gml:sub-lift}

The reference after (7) on scan~163 is blank. Two
comparisons can be made without filling it by conjecture.
Grothendieck discusses Manin's extension of a derivation
to a separable function field, then smooth affine schemes
and the problem of gluing local lifts
\citep[\S3.3, pp.~324--326]{IVCrystals99}.
For the next step he compares two liftings across a
square-zero ideal \citep[\S3.4, pp.~326--329]{IVCrystals99}.
The margin and the blank are recorded separately in
\citep[remarks on scan~163]{IVKTwo99}. We begin with
derivations.

Work over an affine open of \(S\), with a \(T\)-derivation
\(v\). In the affine case choose a splitting of the
cotangent sequence. Use it both to lift relative forms
and to extend \(v\) to \(v_0\) on \(X\). Contract \(\partial\) with \(v\), using
\(C_1\to C\) from \(V^1\to\mathcal O_S\). On a relative
cycle \(w\) the result is the relative class of
\[
 \mathcal L^E_{v_0} w=
 (d_E\iota_{v_0}+\iota_{v_0}d_E)\widetilde w
                 \pmod{F^1}.
\]
Indeed \(\iota_{v_0}\widetilde w=0\) for the chosen lift.
The Lie derivative preserves the ideal of base forms,
so its reduction depends only on \(w\). Changing the
lift of \(v\) by a vertical \(h\) changes the operator
by \(d_E\iota_h+\iota_h d_E\) on \(L\). This proves
independence on cohomology and also permits \emph{any}
extension of \(v\).

For the gluing calculation suppose \(f\) separated
and take an ordered finite affine cover with such
splittings. Write \(v_i\) for the respective lifts.
Use \v Cech degree \(r\), relative form degree \(m\)
and total differential \(d_E+(-1)^m\delta\). This is
the convention of \S\ref{rpe:sub-gm} after multiplying
bidegree \((r,m)\) by \((-1)^{rm}\).
On a cochain \(w\) the two contributions are
\begin{equation}\label{gml:eq-lift}
 \begin{split}
 (r,m)&\quad \mathcal L^E_{v_{i_0}}w_{i_0\ldots i_r},\\
 (r+1,m-1)&\quad
 (-1)^m\iota_{v_{i_0}-v_{i_1}}w_{i_1\ldots i_{r+1}} .
 \end{split}
\end{equation}
For a total cycle lift each component by the splitting at
its first index. Contract its total differential with the
lift at the first index of the output. Only the first face
uses a different splitting, which gives the second line.
The total differential of a lifted cycle already lies in
\(F^1\), so the operation computes the connecting map.
For arbitrary cochains the operator commutes with the total
differential. In the commutator the change of Lie derivative
across the first face cancels the Cartan homotopy, and
the two-face terms cancel by
\((v_i-v_j)+(v_j-v_k)=v_i-v_k\).
Replacing \(v_i\) by \(v_i+h_i\) changes the operator by
the homotopy \(\iota_{h_{i_0}}\), including its first face.
This is Katz and Oda's Theorem~2
\citep[pp.~205--210]{IVKO103} with the coefficient
convention of \citep[(3.4.0)--(3.4.12), pp.~184--186]{ConnKatz1970}.
Contractions recover a form when \(V^1\) is finite locally
free. The proof of \eqref{gml:eq-margin} needed no such
duality.

\paragraph{What the comparison measures.}\label{gml:par-measure}
A lift in \eqref{gml:eq-lift} need not give a distinguished
connection on the family or on its cotangent bundle.
On scan~78 a coordinate \(z\) makes \(dz\) horizontal.
Replacing it by \(w\) changes that connection on the line
by \(-d\log(dw/dz)\), by differentiating \(dw=(dw/dz)dz\).
Here one has a space of choices. In \eqref{gml:eq-lift}
it is the action on cohomology that is distinguished.
The torsor of splittings in \S\ref{rpe:sub-split} uses
that action as input
\citep[scans~75--78 and 142--160]{GrothCote93},
\citep[SA04-269]{IVDossier93}.

For example, the first-order computation in Book~II.A
\citep[Propositions~2.24--2.25, pp.~46--48]{IVIIA99}
works over \(k(t)\), \({\rm char}(k)\ne2\), for the
smooth proper Legendre curve. In the notation of
\eqref{rpe:eq-L}, the lift fixing \(x\) gives
\(\nu=\omega/(2(x-t))\). Near the branch point \(x=t\)
the lift fixing \(y\) has derivative \(x(x-1)/F_x\)
on \(x\). Contracting their difference with \(\omega\)
in the order \(x\)-fixed minus \(y\)-fixed gives
\(-x(x-1)/(F_x y)\). With the \(x\)-fixed open first,
the sign \((-1)^1\) in \eqref{gml:eq-lift} therefore
gives \(+x(x-1)/(F_x y)\) on the overlap. Put \(\eta=x\omega\). Then
\[
 d_{X/S}\frac{y}{x-t}=
 \tfrac12\eta-\tfrac t2\omega+t(1-t)\nu .
\]
This primitive has only simple poles. At such a point the
extra principal parts \(z^{-1}\mapsto-z^{-2}dz\) cancel
as a two-term complex, so this reduction is valid on the
proper curve in characteristic three as well. In contrast
the primitive in \eqref{rpe:eq-L} has a pole of order three
at the branch point.

Solving for \(\nu\) gives the first column below.
The relation \(x\nu=\omega/2+t\nu\) gives the second.
For this step the polar term of \(\eta\) at infinity has
primitive \(2/z\), with \(z=y/x^2\), and its derivative
at fixed \(x\) is \(1/(z(x-t))\), regular there. Thus,
with \(\nabla_t=\nabla_{\partial_t}\),
\begin{equation}\label{gml:eq-legendre}
 \nabla_t(\omega,\eta)=(\omega,\eta)
 \begin{pmatrix}b&b\\ c&-b\end{pmatrix},\qquad
 b=\frac1{2(1-t)},\quad c=-\frac1{2t(1-t)} .
\end{equation}
In particular the differential line is not horizontal.
Changing basis to \((\omega,\nabla_t\omega)\) gives the
operator of \eqref{rpe:eq-L}. In characteristic three
the matrix in this latter basis is
\(\left(\begin{smallmatrix}0&-1/Q\\1&H/Q\end{smallmatrix}\right)\)
with \(Q=t(t-1),\ H=t+1\). If the matrix is \(A\), start at
\(M_0=1\) and form \(M_{j+1}=M_j'+AM_j\). As
\(\partial_t^3=0\) on the field, the \(3\)-curvature is
\[
 M_3=Q^{-2}\binom{1}{-H}\begin{pmatrix}H&1\end{pmatrix}.
\]
It is nonzero and square zero. An ordinary stratification
would make the third iterate zero by composition of Taylor
operators. This is the explicit test of Book~II.A for the
distinction raised by Grothendieck
\citep[\S3.5, p.~330]{IVCrystals99}.
Integrability by itself did not give such a stratification.

\paragraph{Which extension?}\label{gml:par-abelian}
The abelian-scheme continuation on scans~47--48 concerns
a crystal, its evaluation in terms of the Lie algebra of
the universal vector extension of the \emph{dual}, and a
lift of a Hodge subbundle
\citep[scans~47--48]{GrothCote93},
\citep[SA04-270]{IVDossier93}.
It helps to see exactly what a differential calculation
can recover. Let \(A/S\) be an abelian scheme with
\(S/T\) smooth and \(T\) a \(\mathbf Q\)-scheme. For
\(h:A^\natural\to S\) the universal vector extension
of \(A\), Fonseca and Matthes identify
\(H^1_{\rm dR}(A/S)\) with
\(h_*\Omega^1_{A^\natural/S}\)
\citep[Propositions~2.4, 2.7 and 3.5,
pp.~121--124 and 128]{IVFM104}.
Here one pulls back to the affine-space bundle
\(A^\natural\to A\). Polynomial integration in the extra
variables gives the cohomology comparison locally, and
their acyclicity and closedness results compute the classes
by global relative forms. Lift a form to a \(T\)-form
\(\sigma\omega\) with zero pullback by the identity. Then
\[
 \nabla\omega=d(\sigma\omega)\pmod{\text{two base factors}}
 \quad\text{in } V^1\otimes h_*\Omega^1_{A^\natural/S}.
\]
Indeed this is the boundary above for \(h\), with that
particular splitting. Evaluation at the identity gives
the \emph{dual} of the Lie algebra of \(A^\natural\).
To compare with the Lie algebra on scan~47 one still
needs the pairing with the extension of \(A^\vee\) and
the corresponding crystal in the divided-power setting.
The derivative alone neither specifies that comparison
nor supplies a horizontal Hodge subbundle.

\section{The torsor left by an absolute class}
\label{gml:sec-torsor}

Suppose an absolute class restricts to zero in relative
cohomology. Local primitives along the fibers need not
agree. Even if they agree as relative classes, their
variation on the base still matters. On scan~166
Grothendieck keeps track of \emph{both} effects by a
torsor with connection. The first example below has a
global origin for the torsor and no horizontal origin.
Changing the bundle in the example prevents that very
torsor from coming from any absolute class.

\subsection{Which filtration gives Leray?}\label{gml:sub-leray}

The rows \(A^{\bullet,q}\) with differential \(\partial\)
on \(S\) give a first-quadrant spectral sequence
\begin{equation}\label{gml:eq-leray}
 E_2^{p,q}=\mathbb H^p(S,A^{\bullet,q})
       \ \Longrightarrow\ H^{p+q}_{\rm dR}(X/T,E).
\end{equation}
In particular when \(V^1\) is flat this reads
\[
 E_2^{p,q}=H^p_{\rm dR}(S/T,M^q)
\]
with its Gauss--Manin coefficient. This proves (11)--(12$'$)
and (22) \citep[scans~164--167]{GrothCote93},
\citep[CL-SA03-831 and MP-SA03-138]{IVDossier93}.
The first formula still holds when both comparisons in
\eqref{gml:eq-two} need checking. Then it uses the actual
tensor upstairs in \eqref{gml:eq-graded}.

Here is Deligne's filtration in the form given by Katz
\citep[Proposition~3.3.1 and Remark~3.3.3,
pp.~183--184]{ConnKatz1970}. Form the double complex
\[
 P^{b,k}=\Gamma(S,G_S^b K^k),\qquad
 D=\delta_S+(-1)^b D_K,
\]
where \(G_S^\bullet\) is the same flasque resolution
now on \(S\). Use
\begin{equation}\label{gml:eq-count}
 L^p P^{b,k}=\Gamma(S,G_S^b F^{p-b}K^k).
\end{equation}
Here \(L^p\) denotes a filtration, distinct from the
relative complex \(L\). Thus a base differential and a
resolution step on the base each count one.
Filtering only by base differentials would already fail
the test \(f=1_S\), where the required row is the entire
de Rham complex of \(S/T\) with coefficients.

In column \(p\) the graded differential is
\((-1)^b D_K\) on the graded pieces for \(F\).
With \(a+b=p,\ k=a+q\), exactness of
\(\Gamma(S,G_S^b -)\) therefore gives
\[
 E_1^{p,q}=\bigoplus_{a+b=p}
       \Gamma(S,G_S^b A^{a,q}),\qquad
 d_1=\delta_S+(-1)^b\partial.
\]
Indeed the two changes of filtration degree one are
the resolution step and the connecting map computed
in \eqref{gml:eq-margin}. The sign in the latter
comes from the total differential. This gives
\eqref{gml:eq-leray}. The filtration in degree \(n\)
runs from \(0\) to \(n\), since \(a\le k\). Thus no
uniform bound on the number of base forms is needed for
convergence. Replacing \(\Gamma(S,-)\) by the direct
image for any map \(S\to R\) gives the sheaf version,
for the same reason. It commutes with restriction to
opens of \(R\). In particular for \(R=T\) the terms
are relative hypercohomology sheaves on \(T\).

\subsection{The first two columns}\label{gml:sub-edge}

For \(\xi\in H^n_{\rm dR}(X/T,E)\) the first edge
is restriction to a section of \(M^n\). It lies in
\[
 E_2^{0,n}=\ker\bigl(\Gamma(S,M^n)
            \xrightarrow{\partial}\Gamma(S,A^{1,n})\bigr).
\]
In fact the quotient by \(L^1\) projects to relative
forms in resolution degree zero on the base, and the
first differential imposes descent and the displayed
condition. In (14) on scan~165 the factor to use here
is \(\Omega^1_{S/T}\), as in (12), even where Claude Opus~5.5 transcribes \(X/S\).
Vanishing means zero in \(M^n\), a sheaf on the base.
For a quick distinction from testing the fibers, take
\(T=\operatorname{Spec}k\) in characteristic two,
\(S=X=\operatorname{Spec}(k[\epsilon]/(\epsilon^3))\)
and \(E=\mathcal O_X\). In degree zero
\(\epsilon^2\) is a nonzero horizontal function that
vanishes on every geometric fiber over \(S\).

If the edge vanishes and \(n\ge1\), the class belongs
to \(L^1 H^n\). It determines
\begin{equation}\label{gml:eq-edge}
 \eta(\xi)\in L^1H^n/L^2H^n=E_\infty^{1,n-1}
 \ \lhook\joinrel\longrightarrow\
 E_2^{1,n-1}=\mathbb H^1(S,A^{\bullet,n-1}).
\end{equation}
No differential from page two onward can enter column one.
Each passage to the next page takes a kernel there.
This is the reason for the injection in (15)
\citep[SA03-821 and CL-SA03-832]{IVDossier93},
\citep[P1--P2]{IVKThree104}.
It is also the precise restriction on the image. Every
survivor lifts by the definition of the filtration on
cohomology. The ambiguity is \(L^2H^n\).

To read \(\eta\) on cochains, represent \(\xi\) in
\(L^1\) and retain terms of weight one in
\eqref{gml:eq-count}, taking relative cohomology first.
The two possible pairs \((a,b)\) are \((0,1)\) and
\((1,0)\). With \(M=M^{n-1}\), this gives an additive
\(M\)-torsor \(P\) and a map
\[
 d_P:P\to Z^1(A^{\bullet,n-1}),\qquad
 d_P(x+m)=d_P(x)+\partial m
\]
by Lemma~\ref{aj:lem-torsor}. With local origins
\(x_j=x_i+b_{ij}\), the two terms are the change
\(b_{ij}\) and \(\alpha_i=d_P(x_i)\), with
\(\alpha_j-\alpha_i=\partial b_{ij}\). If \(V^1\)
is flat this is exactly an integrable affine connection.
Over a \(\mathbf Q\)-scheme under that flatness hypothesis,
Theorem~\ref{aj:thm-main} and
Proposition~\ref{aj:prop-primitive} convert it to (19)--(20)
on scan~166. In particular translation changes the positive
jet by \(j(m)-\delta m\). The flatness qualification in
that aside is explicit in the French text. We retain it
when using the characteristic-zero conclusion drawn by Claude Opus~5.5.

\subsection{The same row and two different images}
\label{gml:sub-twoimages}

Over a field of characteristic zero let
\(S=\mathbf P^1\times\mathbf G_m\), with coordinate
\(s\) on the second factor and \(\theta=ds/s\).
Take the standard charts of the first factor with
coordinates \(z,z^{-1}\). Above them glue two products
with \(\mathbf G_m\) by
\[
 w_1=z^j w_0,\qquad j=0\text{ or }1.
\]
Call the resulting map \(f_j:X_j\to S\). Both have
\(M^0=\mathcal O_S\) and \(M^1=\mathcal O_S e\) with
\(e=[d_{X_j/S}\log w_i]\) horizontal. Indeed the
relative derivative on the Laurent monomial of weight
\(m\) multiplies by \(m\) in the logarithmic basis.
Only weight zero survives. The two lifts of \(e\) by
\(d\log w_i\) are closed and differ by \(j\,dz/z\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[->,thin] (-.45,-.35)--(10.65,-.35) node[right] {\(p\)};
\draw[->,thin] (-.45,-.35)--(-.45,2.38) node[above] {\(q\)};
\foreach \p in {0,1,2,3}{
 \node at (3.15*\p,-.64) {\small\(\p\)};
}
\node at (-.76,0) {\small\(0\)};
\node at (-.76,1.88) {\small\(1\)};
\node (A) at (0,1.88) {\(e\)};
\node (B) at (3.15,1.88) {\(\theta e\)};
\node at (6.3,1.88) {\(\gamma e\)};
\node at (9.45,1.88) {\(\theta\gamma e\)};
\node at (0,0) {\(1\)};
\node at (3.15,0) {\(\theta\)};
\node (C) at (6.3,0) {\(\gamma\)};
\node (D) at (9.45,0) {\(\theta\gamma\)};
\draw[->,thick] (A) -- node[pos=.48,below left] {\(j\)} (C);
\draw[->,thick] (B) -- node[pos=.52,above right] {\(j\)} (D);
\end{tikzpicture}
\caption{The two rows of the Leray page for \(f_j\).
Here \(\gamma\) is the class of \(dz/z\) on the overlap
and \(\theta\gamma\) denotes the cochain
\(\theta\wedge dz/z\) there. The arrows give \(d_2\)
with the lifts used in \S\ref{gml:sub-twoimages}.
For \(j=1\) they are isomorphisms.}
\label{gml:fig-rows}
\end{figure}

For \(j=0\) take the absolute class
\(\xi=[\theta\wedge d\log w_0]\). Its edge is zero
and \(\eta(\xi)=\theta e\). The torsor is trivial as
a torsor and has connection form \(\theta e\) at zero.
It admits no global horizontal origin. Restriction to
a constant point of the projective line would give a
Laurent polynomial primitive of \(ds/s\).

For \(j=1\) try the same local lifts. Their total
differential is the overlap form
\(j\,\theta\wedge dz/z\), with weight two higher
than the original cochain, one from \(dz/z\) and one
from the overlap. This computes \(d_2(\theta e)\).
Likewise \(d_2(e)\) is represented by \(j\,dz/z\).
Here the two affine opens and their intersection are
acyclic for the terms of each row and their inverse
images are affine. Thus one can use their \v Cech
resolution with \(\delta+(-1)^b d\) in the calculation
of the pages from \(E_2\) on. To see the comparison,
resolve those cochains also by the flasque resolution
on \(S\), counting both resolution indices in \(b\).
For each row the augmentations from either side are
quasi-isomorphisms, by affine acyclicity in one direction
and flasqueness in the other.

Both indicated targets are nonzero. On the overlap,
taking the constant Laurent coefficient in the logarithmic
basis kills exact forms. For forms containing \(dz/z\)
it kills the corresponding coefficients of forms from
either chart, since their \(z\)-powers are strictly positive
or strictly negative. In fact integration of all nonconstant
monomials gives the displayed basis. On either affine
chart the cohomology is spanned by \(1,\theta\), on
the overlap by \(1,\theta,dz/z,\theta\wedge dz/z\),
and the difference map hits just the first two.
This proves Figure~\ref{gml:fig-rows}. The computation is
the first Chern class boundary for a punctured line
bundle \citep[Tags~0FLE, 0FUF and 0FUG]{Stacks},
here with the displayed convention for local generators.
For \(j=1\) no absolute class gives the prescribed
\(\theta e\), although the coefficient and the torsor
on \(S\) have stayed the same.

\subsection{The connection from a further base}\label{gml:sub-below}

The last lines of scan~167 ask about connections on the
spectral sequence itself. For the weight filtration of
a logarithmic complex Katz proves horizontality by
preserving the filtration on a \v Cech model and checking
the connection on each residue
\citep[Proposition~4.0.2, pp.~57--58]{IVKatz104}.
The Leray filtration here counts resolution degrees as
well. Its connection will appear one page later. The
calculation below gives a precise case of the compatibility
suggested in \citep[CL-SA03-834 and MP-SA03-139]{IVDossier93}.

\begin{theorem}\label{gml:thm-below}
Let \(X\xrightarrow{f} S\xrightarrow{g} T\to U\),
with \(f,g\) smooth, quasi-compact and quasi-separated,
and \(W=\Omega^1_{T/U}\) flat. Let \(E\) be quasi-coherent
with integrable \(U\)-connection. Then
\begin{equation}\label{gml:eq-below}
 E_2^{p,q}=\mathcal H^p_{\rm dR}(S/T,M^q)
 \ \Longrightarrow\ \mathcal H^{p+q}_{\rm dR}(X/T,E)
\end{equation}
has horizontal differentials from \(E_2\) on. The connection
on \(E_2\) is Gauss--Manin for \(g\) with the Gauss--Manin
coefficient \(M^q\) for \(f\). The filtration on the
abutment is horizontal for Gauss--Manin for \(gf\);
the induced connections on its quotients agree with
those on \(E_\infty\).
\end{theorem}

\begin{proof}
The sequence for \(\Omega^1_{S/U}\) is locally split
with factors \(g^*W\) and \(V^1\), hence that sheaf too
is flat. The three connections in the statement therefore
exist by \eqref{gml:eq-margin}. The projection from
\(U\)-forms to \(T\)-forms carries the connection on
\(M^q\) to the one already used, by functoriality of the
two successive graded pieces.

Compute \(P\) as in \eqref{gml:eq-count}, now with
\(g_*\) in place of global sections. Form \(\widetilde P\)
by using the \(U\)-complex on \(X\) modulo forms with
at least two factors from \(T/U\), and count forms
from \(S/U\) in its filtration. Also form \(P_W\) by
inserting the extra coefficient \((gf)^*W\) in the
\(T\)-complex, constant in the relative directions.
The cotangent sequences split locally in each degree.
Counting a \(T/U\)-form once among the \(S/U\)-forms gives
\begin{equation}\label{gml:eq-short}
 0\longrightarrow L^{p-1}P_W[-1]
 \xrightarrow{i} L^p\widetilde P
 \longrightarrow L^pP\longrightarrow0 .
\end{equation}
The map wedges the \(T/U\)-form on the left with sign
\((-1)^b\) for the outer resolution degree. Thus
\(D i=-iD\) on unshifted terms. The sequences are exact
also on associated graded objects, since the termwise
splittings give the asserted kernels before either
resolution is taken.

\emph{The first page.}
For a fixed \(q\), taking the first page still gives a
short exact sequence of rows. In fact before the outer
resolution the three terms in form degree \(a\) are
\[
 0\longrightarrow g^*W\otimes V^{a-1}\otimes M^q
 \longrightarrow
 \bigl(\Omega^a_{S/U}/J^2\bigr)\otimes M^q
 \longrightarrow V^a\otimes M^q\longrightarrow0,
\]
with the first term zero at \(a=0\). Here \(J^2\)
denotes the degree in question of the ideal of forms
with two factors from \(T/U\). All three form factors
are flat by the splitting on \(S\). Thus the displayed
sequence follows from Proposition~\ref{gml:prop-two},
whose argument applies to any flat base module.
The middle differential is the \(U\)-connection on \(M^q\)
extended to forms modulo \(J^2\), by the same lift
calculation as in \eqref{gml:eq-margin}. Applying
\(g_*G_S^b\) preserves the exact sequences. Consequently
the boundary on row cohomology is exactly the connection
for \(g\) with coefficient \(M^q\).

\emph{Where to move the factor \(W\).}
The natural map \(W\otimes P\to P_W\) gives
\[
 W\otimes E_r(P)\simeq E_r(P_W)\qquad(r\ge2)
\]
and the analogous isomorphism on cohomology, respecting
the filtration. Indeed on the second page this is the
flat projection formula for \(g\) on the rows just
described. The relative complex with coefficient
\(g^*W\otimes M^q\) has differential \(1\otimes d\)
on sections pulled from \(W\) times coefficient forms.
Flatness gives the later pages by taking cohomology,
and the finite filtration in each total degree gives the
filtered assertion. On the abutment the map is projection
for \(gf\), by its construction on sections. We have
made no interchange of tensor with an arbitrary product
of stalks. Such an interchange in the resolutions could
require more than flatness.

\emph{The higher differentials.}
Here is the sign and filtration check. Work on stalks.
For \(r\ge2\) represent a class by \(x\in L^pP\)
with \(y=Dx\in L^{p+r}P\). Lift \(x,y\) into the same
respective levels of \(\widetilde P\), requiring
\(D\widetilde x,D\widetilde y\) to be one level deeper
than their arguments. This is possible by surjectivity
on first pages. A lift of the graded cohomology class
gives a cycle modulo the next level. Adjust its projection
by the differential of a lifted graded primitive and
then correct in the next level to lift the given cochain
exactly. Write
\[
 D\widetilde x-\widetilde y=i(a),\qquad
 D\widetilde y=i(c).
\]
Then \(a\in L^pP_W,\ c\in L^{p+r}P_W\) and
\(Da=c\). Modulo the next step \(a\) gives the boundary
on row cohomology since \(r\ge2\); the same is true
of \(c\) for \(y\). Thus on page two \(d_2\) commutes
with the connection. Inductively, if the connection has
descended to page \(r\), the same representatives \(a,c\)
give its values there by passage from the second page,
and \(Da=c\) proves horizontality of \(d_r\).
Kernels and images inherit connections since \(W\)
is flat, and the induced curvature is zero since
\(\bigwedge^2W\) is flat. This justifies the induction.

For \(Dx=0\) choose \(\widetilde y=0\). The class of
\(a\) is then the boundary of the unfiltered sequence,
the connection for \(gf\). Its representative still lies
in \(L^p\) and gives the same value on the surviving
quotient. This proves both assertions at the abutment.
\end{proof}

For instance, take the two bundles in
Figure~\ref{gml:fig-rows} in product with a smooth
parameter curve. The forms and transition function are
defined over the ground field, so the four basis classes
in either row are horizontal. Replacing the representative
\(\theta e\) by \(h\theta e\) for a parameter function
\(h\) gives \(j\,dh\otimes\theta\gamma\) on either
route, including the sign fixed by the overlap.
This compatibility with differentiation is separate
from asserting that an arbitrary change of base commutes
with cohomology, as Example~\ref{gml:ex-cross} illustrates.
The matrix and the signs of the two resolutions can be
checked in \path{code/verify_filtered_leray.py}.

\section{How two liftings give the filtered derivative}
\label{sqj:sec-lifts}

Suppose the parameter \(t\) of the Legendre curve changes
to \(t+\epsilon\), with \(\epsilon^2=0\). Can one move a
cohomology class back to the original curve by moving the
curve itself? Locally, yes. A single isomorphism over the
whole curve would carry regular differentials to regular
differentials. Yet the derivative of \(\omega\) in
\eqref{gml:eq-legendre} has a nonzero component off that
line. What can be glued is a map of de Rham complexes in
the derived category. In the gluing, contraction on overlaps
accounts for the motion of the line.

In the Pisa letter Grothendieck places the connection on
the derived direct image and asks about its curvature and
the algebraic construction of Leray
\citep[\S2.1(b,c), pp.~17--18, scans~19--20]{IVPisa99}.
For the relation between these questions and the two
constructions see Illusie \citep[\S3.2(b), pp.~8--9]{IVIllPisa105}.
The last three sheets of cote~93 begin with two liftings and
end with a morphism in a derived category
\citep[scans~234--236, margins~233--235]{GrothCote93}.
They are distinct both from the operators on scans~231--233
and from the program on scans~37--46
\citep[T05]{IVPro102},
\citep[D18-2053, SA04-404--405]{IVDossier93}.
Grothendieck gives the construction, including transitivity
and the passage to direct images, in
\citep[\S3.4, pp.~326--329]{IVCrystals99}.
We will compare his arrow to the boundary of Katz and Oda
\citep[pp.~202--205]{IVKO103} on the complex itself.
In particular the comparison can be made in
Example~\ref{gml:ex-cross} where no connection exists
on one of the cohomology modules.

\subsection{The homotopy is part of the gluing}
\label{sqj:sub-roof}

On a ringed space with ring \(R\), take two complexes
\(K',K''\) of \(R\)-modules. Let \(P\) be a torsor
on that space under an abelian sheaf \(G\). A local
section \(p\) gives a chain map \(u(p):K'\to K''\).
Suppose given also an additive map \(k\) from \(G\) to
the sheaf of degree \(-1\) maps, with
\begin{equation}\label{sqj:eq-add}
 u(p+g)-u(p)=d'' k(g)+k(g)d' .
\end{equation}
All these maps respect restriction, and the operators on
the complexes are \(R\)-linear. Additivity here means
that the homotopy on a double change is the sum of those
on the two changes. A supply of unrelated local homotopies
would leave a compatibility on triples to be proved.

This is the additive reading of scans~234--236. The first
sheet uses the automorphism \(v(g)\) and its difference
from the identity. The next mixes an action and a sum.
Moreover, the restriction of \(\varphi^0\) along the
inclusion of \(G\) has source \(G\), whereas \(u\)
on the first sheet has source \(P\). Compare the two
readings of the labels and degrees in
\citep[U8--U9 and R2, R4--R5]{IVKThirteen102},
\citep[D08--D09]{IVPro102}. We take the degrees from
the square on scan~236 and the additive identity from
the published calculation on p.~328. See also
the reading by Claude Opus~5.5 and
\citep[\S6, SA04-K93-12]{IVOpus102}.

\begin{lemma}[Gluing with a specified homotopy]\label{sqj:lem-roof}
The data of \eqref{sqj:eq-add} give an arrow in
\(D(R)\) restricting to \(u(p)\) wherever \(p\) is
defined. If the \(u(p)\) are quasi-isomorphisms the
arrow is an isomorphism.
\end{lemma}

\begin{proof}
Use the extension of the constant sheaf \(\mathbf Z\)
associated with \(P\), as in
\citep[Tag~03AJ, proof]{Stacks}. Explicitly take
\[
 \overline G=(G\oplus\mathbf Z[P])/
      \langle [p+g]-[p]-g\rangle,\qquad
 \mathcal T_P=[G\xrightarrow{i}\overline G]
                         \quad\text{in degrees }-1,0,
\]
with free abelian sheaf in the numerator. The augmentation
\(e\) kills \(G\) and sends each \([p]\) to \(1\).
Where there is a section \(p\), it splits the augmentation
by \(1\mapsto[p]\). There \(\overline G=G\oplus\mathbf Z\)
by the defining relations. In particular \(i\) is injective
and the fiber over \(1\) is \(P\).

Use the direct construction of
\citep[D10--D11 and D14]{IVPro102}, comparing
\citep[P93-17 and MP-SA04-108]{IVDossier93}.
In the diagram
\begin{equation}\label{sqj:eq-roof}
 K' \ \xleftarrow[\sim]{e\otimes1}\
 \mathcal T_P\otimes_{\mathbf Z}K'
 \ \xrightarrow{\ U\ }\ K''
\end{equation}
let \(R\) act through \(K'\) in the middle. Define
\(U\) on \([p]\) by \(u(p)\), on \(i(g)\) by the
right side of \eqref{sqj:eq-add} and on \(g\) in
degree \(-1\) by \(k(g)\). The relation gives a
well-defined map. On \(g\otimes x\) the differential
in the middle gives \(i(g)\otimes x-g\otimes d'x\),
which proves the chain identity. Locally the left map
is projection off
\([G\xrightarrow{1}G]\otimes_{\mathbf Z}K'\),
contractible even without flatness. This proves it is
a quasi-isomorphism globally. Locally its inverse can be
taken to be \([p]\otimes-\). The assertions follow,
since isomorphism on cohomology sheaves is local.
\end{proof}

Theorem~50.5 in \citep[pp.~257--258]{Hua2026}
reports the Lean check for an ordinary abelian group
and a nonempty torsor. One can then choose a point
and compare choices by \(k\). The theorem expressly
leaves out the sheaf case without a global point and
the application to de Rham complexes.

Under adjunction, \eqref{sqj:eq-roof} gives a map
\(R\to\mathbf R\mathcal{H}\!om_R(K',K'')\), hence a
map on derived sections. For the internal Hom one may
replace \(K''\) by a \(K\)-injective complex
\citep[Tag~08J7]{Stacks}. The elementary mapping complex
on the sheet suffices for writing down \(U\).
The isomorphism used in the argument is
\(\mathcal T_P\simeq\mathbf Z\). A tilde also appears
in the box on scan~236. For \(K'=K''=R^2[0]\)
over a field, the derived internal Hom has rank four
in degree zero. A choice of one endomorphism gives a
map into this space, as required by the last lines
of the sheet \citep[D13]{IVPro102}.

\begin{example}[The same local maps, two global answers]
\label{sqj:ex-choice}
Take \(R=\mathbf Z\), \(K'=\mathbf Z[0]\),
\(K''=G[1]\) and \(u=0\), as in
\citep[D12]{IVPro102}.
With \(k=0\) the arrow is zero. With \(k=1_G\) it
is represented by projection from the two-term complex
to \(G[1]\), hence gives the extension class up to
the sign of the boundary. Concretely, on the two usual
charts of \(\mathbf P^1_k\), take the additive sheaf
\(G=\mathcal O(-2)\). In the frame on the \(x\)-chart
use the transition \(p_\infty-p_0=x^{-1}\) for the
torsor. This is nonzero modulo
\(k[x]+x^{-2}k[x^{-1}]\), so the extension has no
splitting. Indeed a splitting would give a point over
\(1\). This exhibits the ambiguity in
\(\operatorname{Hom}_{D(\mathbf Z)}(\mathbf Z,G[1])\)
even though the restrictions in question all vanish.
\end{example}

\subsection{Two liftings and their composites}\label{sqj:sub-geom}

Let \(Y_0\hookrightarrow Y\) be defined by a square-zero
ideal \(I\). Take two smooth liftings \(X',X''\) over \(Y\)
of \(f_0:X_0\to Y_0\), with identifications on reduction.
Use the common underlying spaces and put
\(R=f_0^{-1}\mathcal O_Y\), writing \(f_0\) also for the
continuous map. Take \(K',K''\) to be the relative de Rham
complexes of the liftings over \(Y\). It is \(R\) that
acts on these complexes \citep[Tag~0FKL]{Stacks}.

For clarity, sections of \(P\) will be isomorphisms of
\emph{rings} over the base, from \(\mathcal O_{X'}\)
to \(\mathcal O_{X''}\), reducing to the given identity.
Thus \(u(p)\) takes a function \(a\) to \(p(a)\) and
\(da\) to \(d p(a)\). This fixes the variance and
the sign in scan~234. The torsor statement is SGA~1,
III, Proposition~6.1 and Corollary~6.2
\citep[recomposed edition, pp.~64--65]{SGA1Galois1971C7}.
Here is the calculation.

By smoothness lift the identity locally in both directions.
An endomorphism lifting the identity is the sum of the
identity and a derivation into the ideal of the reduction.
Indeed the cross product of two differences is zero, and
the difference kills the ideal, which is generated by
base scalars times functions. The inverse subtracts that
derivation. Thus both composites are invertible, so the
local lifts are isomorphisms. Differences between
isomorphisms are exactly the additions from
\begin{equation}\label{sqj:eq-group}
 G=\mathcal{H}\!om_{\mathcal O_{X_0}}
  (\Omega^1_{X_0/Y_0}, f_0^*I).
\end{equation}
Flatness identifies \(I\mathcal O_{X''}\) with \(f_0^*I\).
All \(p\) give the same identification on the ideals,
and addition of a derivation gives another lift.
Compare the section calculation in
\citep[Tag~01UP]{Stacks} and
\citep[D07]{IVPro102}.

For \(g\in G\) contract a form with \(g\) and transport
the other factors along \(p\). For example,
\[
 k(g)(a\,db\wedge dc)
   =p(a)\bigl(g(\bar b)\,d p(c)-g(\bar c)\,d p(b)\bigr).
\]
Here bars denote reduction. This is interior product,
well defined by the derivation rule and alternation. Its
values lie in \(I K''\) and it kills \(I K'\). Even
the apparently necessary choice of \(p\) drops out,
since the difference of two transports has image in
\(I K''\). This last assertion uses \(d(I K'')\subset
I K''\), as \(I\) comes from \(Y\).
Now \(u(p+g)-u(p)\) is a derivation along \(u(p)\)
by the same square-zero argument. On functions and
their differentials it agrees with \(d k(g)+k(g)d\).
The latter satisfies the same product rule, giving
\eqref{sqj:eq-add} on every form. This is Cartan's
homotopy formula, over any base
\citep[pp.~325 and 328]{IVCrystals99},
\citep[D15]{IVPro102}. Cartier's isomorphism in
characteristic \(p\) has a different role
\citep[SA04-494]{IVDossier93}.

The margin of scan~234 permits another case. If the
liftings are already locally isomorphic compatibly with
reduction, one can drop smoothness for the construction
of this comparison. Use the actual ideal
\(I\mathcal O_{X''}\) in \eqref{sqj:eq-group}. Its
identifications are independent of \(p\) as above.
Use Hom itself unless passage to the tensor product with
the tangent sheaf is justified. For instance, for
\(Y=\operatorname{Spec} k[\epsilon]/(\epsilon^2)\)
and \(X'=X''=\mathbf A^1_k\) over the closed point
of \(Y\), the actual ideal is zero while \(f_0^*I\)
is a free line. There is only the identity over the
reduction.

\begin{proposition}[Transitive transport]\label{sqj:prop-transport}
For any three such liftings, writing \(\Psi_{ab}\)
for the comparison from \(a\) to \(b\),
\[
 \Psi_{aa}=1,\qquad
 \Psi_{bc}\Psi_{ab}=\Psi_{ac}.
\]
In particular these are isomorphisms. The same identities
hold after derived direct image to \(Y\).
\end{proposition}

\begin{proof}
The identity provides the section for the first formula.
For the second, abbreviate the two-term complex of the
corresponding torsor by \(\mathcal T_{ab}\). Use the map
\[
 \mathcal T_{bc}\otimes_{\mathbf Z}\mathcal T_{ab}
      \longrightarrow\mathcal T_{ac},
 \qquad [q]\otimes[p]\longmapsto[qp].
\]
In the two mixed degrees send \(g\otimes[p]\) and
\([q]\otimes g\) to \(g\), using the common group.
In degree \(-2\) take zero. These rules extend by
additivity. Indeed, changing \(q,p\) by \(h,g\) changes
\(qp\) by \(h+g\), as every transport induces the identity
on the common ideal. Thus \(i(h)\otimes i(g)\) maps
to zero, and the mixed maps use only the augmentation of
the degree-zero argument. This also proves the chain
identity, including on \(h\otimes g\).
The map preserves augmentation.

Tensor the displayed map with the first de Rham complex.
Evaluation on the two successive factors agrees exactly
with evaluation through the composite torsor. In mixed
degree this says that contraction commutes with transport
of the other factors. In degree \(-2\) it says that a
second contraction kills the first one's image. Augmenting
either factor is still a local homotopy equivalence. Thus
the single complex with both factors represents the
composite of the two diagrams \eqref{sqj:eq-roof} and
compares it with the third. This proves equality globally.
Apply derived direct image. Compare the transitivity
assertion in \citep[p.~329]{IVCrystals99} and the
first-order qualification in \citep[D16]{IVPro102}.
\end{proof}

\paragraph{What happens on dualizing.}\label{sqj:par-agt}
Abbes, Gros and Tsuji use affine functions on the
torsor of lifts to form their Higgs--Tate extension
\citep[\S1.3.1, pp.~14--15]{IVAGT105}. In their
scheme diagram take the map on reductions to be the
identity, \(X_0/Y_0\) smooth and \(I\) an invertible
\(\mathcal O_{Y_0}\)-module. Use the same convention
for the difference of two ring maps. We can make
the comparison on the \'etale site they use, since
the lifts already exist Zariski locally.

Write \(A=\mathcal O_{X_0}\). Tensor the extension
defining \(\overline G\) with \(A\) over \(\mathbf Z\),
then push out its kernel along \(A\otimes_{\mathbf Z}G
\to G\) by scalar multiplication. This gives
\[
 0\longrightarrow G\longrightarrow N
       \longrightarrow A\longrightarrow0.
\]
Exactness follows from the local splitting. An \(A\)-linear
functional on \(N\) is a function \(l\) on the points of
\(P\) such that \(l(p+g)-l(p)=\lambda(g)\) for a fixed
linear part \(\lambda\in G^\vee\). This follows directly
from the generating relation in Lemma~\ref{sqj:lem-roof}.
Thus the dual sequence, with constants on the left and
\(G^\vee=\Omega^1_{X_0/Y_0}\otimes f_0^*I^{-1}\)
on the right, is their (1.3.1.2) in this case.
Composing lifts pulls a function back to evaluation on
\(qp\), as in their (1.3.2.2)--(1.3.2.3).
In \eqref{sqj:eq-roof} the linear part takes values in
boundaries. Retaining a primitive for it is what permits
evaluation on \emph{complexes}. There is no need in that
argument to dualize \(G\) or make the ideal a line.

\subsection{The comparison with the boundary}\label{sqj:sub-compare}

Return to \(X\xrightarrow{f} S\xrightarrow{g} T\)
and \(E,L,B,V^1\) of \S\ref{gml:sub-two}. Let \(J\)
be any quasi-coherent \(\mathcal O_S\)-module. On the
split thickening \(S[J]\), with ring
\(\mathcal O_S\oplus J\) and \(J^2=0\), consider the
two retractions with ring maps
\[
 j_0(a)=a,\qquad j_1(a)=a+\phi(da),
 \qquad \phi:V^1\to J\quad\mathcal O_S\text{-linear}.
\]
Taking \(J=V^1,\ \phi=1\) gives the two projections
of the first neighborhood of the diagonal, locally on
the base. Let \(X_i\) be the two pullbacks and \(L_i\)
their relative de Rham complexes over \(S[J]\) with
the pulled-back relative connections. Write
\(\lambda_i:L\to L_i\) for the corresponding maps,
and abbreviate \(f^{-1}N\otimes_{f^{-1}\mathcal O_S} L\)
to \(N L\). There is an actual decomposition via \(j_0\),
\begin{equation}\label{sqj:eq-split}
 L_0=L\oplus JL .
\end{equation}
This holds termwise and for the differential, by base
change of relative forms with coefficients.

\begin{theorem}[First-order comparison]\label{sqj:thm-main}
Transport from \(X_1\) to \(X_0\), on complexes in the
ring direction above, extends to the given coefficients.
After restriction of scalars to \((gf)^{-1}\mathcal O_T\),
\begin{equation}\label{sqj:eq-answer}
 \Psi_{10}\lambda_1
    =\binom{1}{\phi_L\,\partial_X}
       :L\longrightarrow L\oplus JL
       \quad\text{in the derived category}.
\end{equation}
Here \(\phi_L:V^1L\to JL\) acts on the first factor
and \(\partial_X\) is the lift-and-differentiate boundary
of
\begin{equation}\label{sqj:eq-fil}
 0\longrightarrow (V^1L)[-1]\xrightarrow{i}B/F^2
       \xrightarrow{\pi}L\longrightarrow0.
\end{equation}
Consequently \(\mathbf Rf_*\) of the second component
for \(\phi=1\) is the arrow \(C\to C_1\) of
\S\ref{gml:sub-margin}. No flatness of \(J\) or \(E\)
is required for this identity.
\end{theorem}

\begin{proof}
A local \(p\) is determined by the rule
\[
 p(\lambda_1 x)=x+D_p x,\qquad
 D_p:\mathcal O_X\longrightarrow f^*J,\qquad
 D_p|_{\mathcal O_S}=\phi\,d ,
\]
where \(\lambda_i\) also denotes pullback of functions.
The Leibniz rule is equivalent to multiplicativity,
and the restriction on \(D_p\) is precisely the
balancing relation for the scalar extension via \(j_1\).
Thus \(D_p\) is a \(T\)-derivation extending a
prescribed derivation on the base. The difference
\(D_{p+v}-D_p=v\) is vertical.

On a section \(s\) of \(E\) use the rule
\begin{equation}\label{sqj:eq-coeff}
 u(p)(\lambda_1 s)=s+\iota_{D_p}\nabla_E s,
\end{equation}
and on relative forms use \(p\) and exterior products.
Leibniz makes \eqref{sqj:eq-coeff} semilinear over \(p\),
so it gives a map on the scalar extension. It is
invertible, since the inverse transport has correction
\(-D_p\) and a product of corrections vanishes. More
generally for two changes of retraction the corrections
add, even when neither retraction is \(j_0\). Indeed
using the target retraction as splitting, the restriction
of \(D_p\) to the base is the difference of the two ring
maps, source minus target. On composition all \(J\)-terms
are unchanged by the second transport.

Here is a simultaneous check of the differential,
the homotopy and the sign. Put \(B_1=B/F^2\).
Contraction followed by reduction modulo base forms gives
\[
 h_p:B_1^m\longrightarrow (JL)^{m-1},\qquad
 h_p(\beta\otimes s)=(\iota_{D_p}\beta\bmod F^1)\otimes s.
\]
Contraction removes at most one base form. On the
kernel in \eqref{sqj:eq-fil} this is simply \(\phi_L\),
since that base form is on the left. Write \(d\) for
the respective differentials. Hence \(d h_p+h_p d\)
kills the kernel, whose differential is \(-d\) after
removing the base form. Denote the induced map by
\(\ell_p:L\to JL\). It commutes with the differentials
by integrability.

In the splitting \eqref{sqj:eq-split}, the map
\(u(p)\lambda_1\) is exactly \((1,\ell_p)\). On a
coefficient this follows from \eqref{sqj:eq-coeff},
on a function the correction is \(D_p x\), and on its
differential the correction is \(d_{X/S}(D_p x)\)
with the \(J\)-factor held constant. For products,
the two cross terms from \(d\) and contraction cancel.
This proves the formula on generators and their products
and shows that \(u(p)\) is a chain map, by linearity
over the enlarged base. Moreover
\begin{equation}\label{sqj:eq-difference}
 h_{p+v}-h_p=\iota_v\pi,\qquad
 \ell_{p+v}-\ell_p=d\iota_v+\iota_v d.
\end{equation}
The homotopy on \(L_1\) is reduction to \(L\) followed
by \(\iota_v\) with values in \(JL\subset L_0\).
Thus \eqref{sqj:eq-add} holds. The proof of
Proposition~\ref{sqj:prop-transport} applies unchanged,
since these homotopies too kill the \(J\)-part.

It remains to identify the resulting global arrow. Its
first component in \eqref{sqj:eq-answer} is immediate
by augmentation. Its second is represented on the middle
complex of \eqref{sqj:eq-roof}, now with input \(L\),
by \(\alpha\) taking \([p]\) to \(\ell_p\) and \(v\)
in degree \(-1\) to \(\iota_v\). Agreement just on
opens with a section would leave the ambiguity of
Example~\ref{sqj:ex-choice}.

Use the cone \(D=\operatorname{Cone}(i)\) of the
inclusion in \eqref{sqj:eq-fil}. In degree \(m\) write
\[
 D^m=B_1^m\oplus(V^1 L)^m,\qquad
 d_D(b,a)=(db+i(a),d a).
\]
The second sign is positive because of the shift in
the kernel. The map \((b,a)\mapsto\pi b\) is a
quasi-isomorphism, with contractible kernel. In this
presentation the boundary is \((b,a)\mapsto -a\).
Indeed the lift \(b\) of a cycle satisfies
\(db=i(-a)\) on a cone cycle.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node (A) at (0,1.8) {\(\mathcal T_P\otimes D\)};
\node (B) at (-3.7,0) {\(\mathcal T_P\otimes L\)};
\node (C) at (3.7,0) {\(D\)};
\node (E) at (0,-1.8) {\(JL\)};
\draw[->] (A) -- node[above left] {\(\sim\)} (B);
\draw[->] (A) -- node[above right] {\(\sim\)} (C);
\draw[->] (B) -- node[below left] {\(\alpha\)} (E);
\draw[->] (C) -- node[below right] {\(-\phi_L\operatorname{pr}_2\)} (E);
\end{tikzpicture}
\caption{Two representatives of the first variation in
Theorem~\ref{sqj:thm-main}. The upper arrows apply
\(\pi\operatorname{pr}_1\) and the augmentation,
respectively. Both tensor products are over \(\mathbf Z\).
The homotopy between the routes contracts the absolute
form in the first component of the cone.}
\label{sqj:fig-cone}
\end{figure}

On \(\mathcal T_P\otimes_{\mathbf Z}D\) define the
degree \(-1\) map
\[
 h([p]\otimes(b,a))=h_p(b),\qquad
 h(v\otimes(b,a))=0\quad(v\in\mathcal T_P^{-1}).
\]
In degree zero of \(\mathcal T_P\) this extends by
\(h(i_P(v)\otimes(b,a))=\iota_v\pi b\), with \(i_P\)
the torsor inclusion, by \eqref{sqj:eq-difference}.
On the generators,
\[
 \begin{aligned}
 (dh+hd)([p]\otimes(b,a))&=\ell_p(\pi b)+\phi_L a,\\
 (dh+hd)(v\otimes(b,a))&=\iota_v\pi b .
 \end{aligned}
\]
These are exactly the left route minus the right route
in Figure~\ref{sqj:fig-cone}. The upper arrows are
quasi-isomorphisms by the local splitting of
\(\mathcal T_P\), and both identify their source with
\(L\) by the same map. This proves \eqref{sqj:eq-answer}.
The derived direct image of \eqref{sqj:eq-fil} gives
the stated boundary by \eqref{gml:eq-graded}.
\end{proof}

\paragraph{When this is a connection on the direct image.}
\label{sqj:par-when}
For \(E\) flat over \(S\), the derived pullbacks of
\(C\) along the two retractions are the direct images
of \(L_i\). Indeed, as a module via either retraction
the enlarged ring is \(\mathcal O_S\oplus J\).
The projection argument of Proposition~\ref{gml:prop-two}
works verbatim with \(J\) in place of \(V^a\). It
proves that the base-change map is an isomorphism after
restriction along \(j_i\), which detects isomorphisms.
One can also use its stated Tor condition for \(J\).
Thus the isomorphism of the two direct images does
compare derived pullbacks under these hypotheses.
Transitivity applies to any three retractions of the same
thickening. Changing \(J\) functorially carries the local
derivations, contraction, extension and both maps of
\eqref{sqj:eq-roof} to the corresponding data for the
new ideal. In particular \eqref{sqj:eq-answer} computes
every such first variation from the universal one.

For the cohomology modules there is still a second check,
as in \eqref{gml:eq-two}. Under both comparisons the
ordinary transport is
\(m\mapsto m+\phi(\nabla m)\) on pulled-back sections.
For the universal choice, the connection is integrable
whenever the comparisons identify the entire row, by
\eqref{gml:eq-margin}. This separates the existence and
curvature questions in the Pisa letter
\citep[cote~6, scan~19, item~5 and scan~20, item~1]{IVProSix99}.
For the affine line of Example~\ref{gml:ex-cross},
choose \(p\) fixing \(x\) under \(j_1(a)=a+da\).
The transported cycle \(t x^\ell\) becomes
\[
 t x^\ell+x^\ell dt .
\]
Here \(x^\ell dt\) lies outside the image of
\(V^1\otimes M^0\), even though the liftings are
globally isomorphic.

\begin{example}[A torsor with no global lift]\label{sqj:ex-no}
In the opposite direction take the proper Legendre curve
over \(S=\operatorname{Spec} k(t)\) of characteristic
different from two, and \(T=\operatorname{Spec} k\).
Take \(J=k(t)\epsilon\) and \(\phi(dt)=\epsilon\).
All scalar extensions on the base are flat. A global
point of \(P\) would give a single map of relative
complexes realizing \(\Psi_{10}\), preserving degree
of forms. It would take the regular differential on
the changed curve to a regular differential on the
constant lifting. This latter space is generated by
\(\omega\) over \(k(t)[\epsilon]/(\epsilon^2)\).
But by \eqref{sqj:eq-answer} and
\eqref{gml:eq-legendre} the transported class is
\[
 \omega+\epsilon\left(
  \frac{\omega}{2(1-t)}-\frac{\eta}{2t(1-t)}
                    \right).
\]
Its projection to \(H^1(\mathcal O)\) is nonzero.
Here \(\eta\) represents a second-kind class, as checked
in \citep[Proposition~2.24, pp.~46--47]{IVIIA99}.
Hence \(P\) has no global point. The component that
detects this is precisely the overlap term of
\eqref{gml:eq-lift}, the contraction of the
Kodaira--Spencer cocycle with \(\omega\)
\citep[(3.4.11)--(3.5.2.1), p.~186]{ConnKatz1970}.
\end{example}

The two examples separate existence of a lift, comparison
of complexes and comparison of cohomology modules.
The proof has used ordinary square-zero thickenings.
Higher ordinary neighborhoods and divided power
thickenings impose further, different conditions.
For a calculation of the homotopy with a coefficient
and a nonflat \(J\), see \mbox{\texttt{code/verify\_square\_zero.py}}.

\section{Frobenius and transport on the Legendre family}
\label{hwl:sec-family}

How small a base will detect the failure of functorial
transport? In his Pisa letter Grothendieck changes the
dimension bound in \S2.7 from one to zero, then argues by
variation around a point of Hasse invariant zero
\citep[scan~27, p.~25]{IVPisa99}.
His published argument uses the modular family and the square
of Frobenius \citep[\S3.5, p.~330]{IVCrystals99}.
Illusie explains the curve case
\citep[\S3.2.2, p.~10]{IVIllPisa105}.
On a single thickened point there is no second geometric
fiber with which to make the comparison.

We will see the square become nonzero in degree exactly \(p\)
in one local parameter. We will also construct the transport
suggested on the ordinary locus in \S2.8 of the letter.
Its first derivative differs from Gauss--Manin. In fact one
logarithmic differential describes the entire Gauss--Manin
connection modulo \(p\) on the smooth Legendre line, including
the supersingular points.

The example brings together the question at the Tate cusp,
the two small primes, and the differential equation on the
other end of the folder \citep[scans~4, 23 and 224]{GrothCote93}.
We distinguish the formulary from the separate handwritten
sheets \citep[E01]{IVPro93a}, \citep[D18-2002]{IVDossier93}.
For the cubic with a chosen differential, including the
singular fibers, see \S\ref{wfr:sub-cubic}. The changes of
frame and the integral ring are in \S\S\ref{wfr:sub-change}
and \ref{wfr:sub-ring}.
GPT-6 Astra proposed doing all three computations on one
integral family \citep[S19, X03--X04]{IVPro102},
\citep[SA04-493 and 495--496]{IVDossier93}.
We use the integral family of Katz
\citep[pp.~183--184]{IVExp106} and the derivative of
Book~II.A \citep[Propositions~2.24--2.25, pp.~46--48]{IVIIA99}.

\subsection{Which scalar is the Hasse invariant?}
\label{hwl:sub-scalar}

Let \(E/S\) be an elliptic curve in characteristic \(p\).
Write
\[
  L=H^0(E,\Omega^1_{E/S}),\qquad M=H^1_{\mathrm{dR}}(E/S),
  \qquad N=H^1(E,\mathcal O_E)
\]
for the sheaves on the base. A superscript \((p)\) means
pullback by absolute Frobenius on \(S\). Write
\(\pi:M\to N\) for the Hodge projection. Relative Frobenius
\(E\to E^{(p)}\) induces \(\Phi:M^{(p)}\to M\). In a
representative by forms on opens and functions on overlaps
it kills the forms and raises the functions to the \(p\)-th
power on generators. Thus
\[
 \Phi=\iota\pi^{(p)},\qquad
 \iota:N^{(p)}\longrightarrow M,\qquad
 \pi\iota:N^{(p)}\longrightarrow N .
\]
It is the last arrow whose scalar in the basis dual to a
differential \(\alpha\) is \(A(E,\alpha)\). Replacing \(\alpha\)
by \(a\alpha\) multiplies the scalar by \(a^{1-p}\).
Hence \(A(E,\alpha)\alpha^{\otimes(p-1)}\) is intrinsic.

The dual arrow is relative Cartier on \(L\), with target
\(L^{(p)}\). Thus \(C(\alpha)=A(E,\alpha)\alpha^{(p)}\)
\citep[\S2.0, pp.~97--98 and Lemma~3.6.1, p.~115]{IVMod106}.
Over a perfect field one can identify the result instead
with a form on \(E\) by taking \(p\)-th roots of the
coefficients. In that convention the scalar of Cartier
is \(A^{1/p}\). See Achter and Howe
\citep[\S\S2.2--3, pp.~5--6]{IVAH106} on the distinction
when iterating. We keep the twists throughout.

\paragraph{A common generator.}\label{hwl:par-charts}
Use the equation and differential of Deligne's formulary
after Tate \citep[scans~3, 5--9, \S1]{GrothCote93},
\[
 y^2+(a_1x+a_3)y=x^3+a_2x^2+a_4x+a_6,\qquad
 \alpha=\frac{dx}{2y+a_1x+a_3}.
\]
The two charts above \(x\) and \(1/x\) have function
bases \(1,y\) and \(1,y/x^2\) over the respective affine
lines. These charts give the smooth projective model.
Indeed at \(z=1/x=0\) the equation for \(w_0=y/x^2\)
begins with \(w_0^2+(a_1z+a_3z^2)w_0=z+\cdots\),
so \(w_0\) is a parameter. On the overlap all Laurent terms
except \(\xi=y/x\) are sums of functions from the charts.
Thus \(N\) has basis \([\xi]\), denoted simply by \(\xi\).
The residue of \(\xi\alpha\) at infinity is \(-1\), since
\(\alpha=-dw_0\) there to first order and
\(\xi\sim 1/w_0\). The possible sign of the dual generator
has no effect on \(A\).

The differential \(\alpha\) trivializes the relative
differentials and
\begin{equation}\label{hwl:eq-dxi}
 d_{E/S}\xi=(x-a_4/x-2a_6/x^2+a_3y/x^2)\alpha .
\end{equation}
The first term belongs to the first chart and the rest
to the second. In particular the map on first cohomology
induced by \(d_{E/S}\) is zero. This proves the Hodge
sequence \(0\to L\to M\to N\to0\) and its compatibility
with arbitrary base change, by a calculation that also
works integrally. For a curve in characteristic \(p\)
the conjugate sequence is
\begin{equation}\label{hwl:eq-conj}
 0\longrightarrow N^{(p)}\xrightarrow{\iota} M
 \xrightarrow{C} L^{(p)}\longrightarrow0 .
\end{equation}
Indeed, first taking cohomology sheaves of the de Rham
complex gives functions and one-forms on \(E^{(p)}\)
by relative Cartier
\citep[Theorem~7.2, pp.~200--202]{ConnKatz1970}.
There is no \(H^2\) of the functions to receive a differential.
On a pair of forms the two Cartier images agree because their
difference comes from an exact form. See also
Theorem~\ref{pc:thm-relative-cartier} below.

\paragraph{Two small primes.}
The short entry on scan~23, between the two parts of the
proof in the formulary, leaves a sign at \(3\)
\citep[scans~22--24]{GrothCote93},
\citep[E26]{IVPro93a}, \citep[SA03-R93-02]{IVOpus99}, \citep[SA03-627]{IVDossier93}.
To evaluate \(\pi\iota\), retain the coefficient of \(y/x\)
in \(y^p/x^p\). Write the equation \(y^2=f-\ell y\).
At \(2\) this gives \(-a_1=a_1\). At \(3\) use
\(y^3=(f+\ell^2)y-\ell f\). The coefficient is
\(a_2+a_1^2=b_2\), where \(b_2=a_1^2+4a_2\).
This gives the positive sign for the displayed \(\alpha\).
Here and below ordinary means that the Hasse section
is invertible. Over a field this is Serre's maximal
geometric \(p\)-torsion condition
\citep[p.~50]{IVSerre106}. Indeed the tangent map of
Verschiebung on the dual elliptic curve is \(\pi\iota\)
by the tangent description of the Picard functor
\citep[pp.~97 and 116--117]{IVMod106}.
Relative Frobenius is bijective on geometric points.
Its partner of degree \(p\) in the factorization of
multiplication by \(p\) is separable precisely when that
tangent map is nonzero.

\paragraph{At the cusp.}\label{hwl:par-cusp}
The answer to the question on scan~4 is yes
\citep[E05]{IVPro93a}, \citep[MP-SA03-92]{IVDossier93}.
The canonical differential on the Tate curve is \(du/u\).
In the formal parameter \(u-1\), its dual derivation
\(u\partial_u\) satisfies \((u\partial_u)^p=u\partial_u\).
Equivalently Cartier sends the logarithmic differential
to its twist, so the scalar is \(1\) throughout the
\(q\)-expansion \citep[\S2.0, pp.~97--98]{IVMod106}.

The same differential fixes a second sign. Put
\(S_j=\sum_{m\ge1} m^jq^m/(1-q^m)\). Use the Tate equation
\(y^2+xy=x^3+a_4x+a_6\), with
\(a_4=-5S_3,\ a_6=-(5S_3+7S_5)/12\)
\citep[\S3.4, p.~381]{IVHill106}. Its differential
\(dx/(2y+x)\) pulls back to \(du/u\)
\citep[author's version, Appendix~A.2, p.~35]{IVLau106}. Indeed on each
summand of the parametrization, with \(r=q^m u\),
\[
 r\partial_r\frac{r}{(1-r)^2}
 =\frac{2r^2}{(1-r)^3}+\frac{r}{(1-r)^2},
\]
and the constant terms cancel in \(2y+x\).
Now \(b_2=1,\ b_4=2a_4,\ b_6=4a_6\). Hence for the
convention of the formulary (scans~7--8)
\begin{equation}\label{hwl:eq-sign}
 \begin{split}
 c_4&=b_2^2-24b_4=1+240S_3,\\
 c_6&=-b_2^3+36b_2b_4-216b_6=-1+504S_5.
 \end{split}
\end{equation}
The series with constant term \(+1\) at weight six on
scan~4 is therefore \(-c_6\) in these coordinates.
Squaring loses this information. For example, putting
\(4b_8=b_2b_6-b_4^2\), expansion gives
\[
 c_4^3-c_6^2
 =1728\,(-b_2^2b_8-8b_4^3-27b_6^2+9b_2b_4b_6).
\]
The parenthesis defines \(\Delta\) integrally. One
must retain it before reducing at \(2,3\).
Compare \citep[E09]{IVPro93a}, \citep[SA03-R93-01]{IVOpus99}
and \citep[P93-01--02, CL-SA03-622]{IVDossier93}.

\subsection{The Serre derivative in the Tate basis}
\label{sro:sub-cusp}

The two series \(Q,R\) on the handwritten sheet give a
way to see a connection in the coefficients themselves.
Read them here in the normalization with constant term
one,
\[
 P=1-24S_1,\qquad Q=1+240S_3=c_4,\qquad
 R=1-504S_5=-c_6,\qquad \theta=q\,d/dq.
\]
Of \(P,Q,R\), only \(Q,R\) occur on scan~4.
The sign by \(504\)
is overwritten \citep[scan~4]{GrothCote93},
\citep[U2]{IVKTen132}. The choice above comes from
\eqref{hwl:eq-sign} and the normalization of \(E_6\).
The typescript on scans~11--16 deals with normal forms,
singular fibers and isomorphisms. Its formula for \(j\)
uses the same invariants. The series belong to the separate
sheet \citep[compare SA04-604]{IVDossier93}.

Following a suggestion of GPT-6 Astra in Pro mode
\citep[P08]{IVPro93a}, \citep[SA03-647]{IVDossier93},
we apply Katz's account of
Deligne's argument \citep[Appendix~A1.4]{IVMod106}.
Work first over \(\mathbf C\). Write \(c=2\pi i\)
and \(q=e^{c\tau}\). On the torus of periods \(\tau,1\)
use \(x=\wp(z),\ y=\wp'(z)\), and let
\[
 w=c\,dx/y,\qquad h=c^{-1}x\,dx/y
\]
be the classes which Katz calls \(\omega_{\rm can}\)
and \(\eta_{\rm can}\). Here \(h\) denotes a class of the
second kind. The following computation fixes the sign
needed when differentiating this class.

\paragraph{A horizontal class.}\label{sro:par-periods}
In the order \(\tau,1\) the periods are
\[
 w:\ (c\tau,c),\qquad
 h:\ (1+c\tau P/12,cP/12).
\]
Indeed the second period of \(x\,dx/y\) is
\(-\pi^2P/3=c^2P/12\), and its first period minus
\(\tau\) times its second is \(c\) by Legendre's relation
\citep[(A1.3.1)--(A1.3.9), pp.~165--166]{IVMod106}.
Thus \(v=h-Pw/12\) has periods \((1,0)\).
Differentiating periods along \(\theta=c^{-1}\partial_\tau\)
gives \(\nabla_\theta w=v\) and \(\nabla_\theta v=0\).
Solving for \(\nabla_\theta h\) gives
\begin{equation}\label{sro:eq-matrix}
 \nabla_\theta\binom{w}{h}
 =\begin{pmatrix}
    -P/12&1\\
    -(P^2-12\theta P)/144&P/12
   \end{pmatrix}\binom{w}{h}.
\end{equation}

The lower left entry carries a plus in (A1.3.16)
and (A1.4.6) of \citet[pp.~168 and 171]{IVMod106}.
The minus in \eqref{sro:eq-matrix} also follows directly
from the preceding (A1.3.15). Passing from \(dx/y,x\,dx/y\)
to \(w,h\) divides the lower left coefficient
\(\pi^2(P^2-12\theta P)/36\) by \(c^2=-4\pi^2\).
At \(q=0\) the residue now has trace and determinant zero,
as required by the first remark after (A1.4.6).
The other sign would give determinant \(-1/72\).
The second remark uses \(\nabla_\theta^2 w=0\), already
visible in the periods.

\paragraph{What happens to modular forms.}\label{sro:par-serre}
Over the moduli stack with \(6\) invertible the short
Weierstrass equation splits the de Rham bundle into the
line of invariant differentials and its dual. The first
is spanned here by \(w\), the second by \(h\).
Kodaira--Spencer sends \(w^2\) to \(dq/q\), since
\(\langle w,\nabla_\theta w\rangle=\langle w,h\rangle=1\)
\citep[(A1.2.6), (A1.3.17)--(A1.3.18)]{IVMod106}.
Let \(f\) be a holomorphic modular form of level one and
weight \(k=a-b\), with \(a,b\ge0\). Then \(fw^ah^b\)
represents the corresponding summand in the symmetric
power of degree \(a+b\). Its covariant derivative, with
\(dq/q\) suppressed, has three terms
\begin{equation}\label{sro:eq-three}
 afw^{a-1}h^{b+1}
 +\left(\theta f-\frac{kP}{12}f\right)w^ah^b
 -\frac{bf}{144}(P^2-12\theta P)w^{a+1}h^{b-1}.
\end{equation}
Omit a term with zero prefactor. The projections are
global and their expansions are regular at the cusp.
Counting the extra weight two of \(dq/q\), their
coefficients therefore have weights \(k,k+2,k+4\).
The changed sign affects only the last component in
(A1.4.2) \citep[p.~170]{IVMod106}.
The middle component still gives Serre's operator in
Katz's scaling, \(\partial_k f=12\theta f-kPf\).

Taking \(f=1,\ a=b=1\) shows that \(P^2-12\theta P\)
has weight four. Its constant term is one. At level one
the spaces of weights four, six and eight each have
dimension one \citep[Examples~4.13--4.14, p.~54]{MilneModularFunctions131C6}.
Comparison with \(Q,R,Q^2\) at the cusp now gives
\begin{equation}\label{sro:eq-ramanujan}
 12\theta P=P^2-Q,\qquad
 3\theta Q=PQ-R,\qquad 2\theta R=PR-Q^2.
\end{equation}
Indeed \(\partial_4 Q\) and \(\partial_6 R\) have constant
terms \(-4\) and \(-6\). The product rule applied to
\(1728\Delta=Q^3-R^2\) gives \(\theta\Delta=P\Delta\)
as in \citet[Corollaries~A1.4.3--A1.4.4]{IVMod106}.
These are identities of series to every order. The
connection matrix, with lower left entry \(-Q/144\),
is defined over \(\mathbf Z[1/6]((q))\) by the same
calculation after the injective scalar extension to
\(\mathbf C((q))\).

\paragraph{The quotient by the roots of unity.}\label{sro:par-frob}
Over \(\mathbf C((q))\) any horizontal \(Aw+Bv\)
satisfies \(\theta A=0,\ \theta B=-A\).
Thus \(A\) is constant and the constant term of the
second equation forces \(A=0\). The horizontal line
over the constants is exactly \(\mathbf C v\).
For a prime \(p\), the isogeny from \(\operatorname{Tate}(q)\)
to \(\operatorname{Tate}(q^p)\) induced by \(u\mapsto u^p\)
gives a pullback \(F\) acting on coefficients by
\(q\mapsto q^p\). Hence \(Fw=pw\) and functoriality gives
\(\nabla_\theta F=pF\nabla_\theta\). Applying this identity
to \(w\) gives \(pv=pFv\), so
\[
 Fv=v,\qquad Fh=h+\frac{pP(q^p)-P(q)}{12}\,w.
\]
This recovers Katz's formula
\citep[(A2.2.2)--(A2.2.5), pp.~176--177]{IVMod106}.
The cancellation takes place in characteristic zero.

\paragraph{Periods of a universal vector extension.}\label{sro:par-abelian}
The other suggestion in \citet[P08]{IVPro93a} starts with an
abelian scheme. Over a smooth base over a \(\mathbf Q\)-scheme
the differential forms on its universal vector extension
recover degree-one Gauss--Manin cohomology and its connection
\citep[Propositions~2.4, 2.7 and 3.5]{IVFM104}.
See \S\ref{gml:par-abelian} for the maps.

Over a smooth complex base the period argument is
particularly close to the computation of \(v\).
Choose a frame \(\omega_j\) with
\(\nabla\omega_j=\sum_i\mu_{ij}\otimes\omega_i\).
On the dual vector bundle put \(z_j(\ell)=\ell(\omega_j)\).
Translation by the periods \(b_j=\int_\gamma\omega_j\)
of a locally constant cycle preserves
\[
  dz_j-\sum_i z_i\mu_{ij},
  \qquad\text{since}\qquad db_j=\sum_i b_i\mu_{ij}.
\]
Thus these forms descend along the analytic exponential,
the quotient by the period lattice. Fonseca and Matthes
identify them with the normalized absolute lifts
\(\sigma\omega_j\)
\citep[(2.2), Remark~3.7, Proposition~3.8 and
Theorem~3.9, pp.~120 and 128--130]{IVFM104}.
Indeed the differences \(\alpha_j\) have only base
differentials. By the equation for the lifts and flatness,
\(d\alpha_j=\sum_i\mu_{ij}\wedge\alpha_i\).
The mixed terms force all coefficients to be constant along
each connected fiber. Pullback by the zero section then
makes them zero.

The exponential method on scan~46 concerns comparison of
lifts on a thickening \citep[scans~44--47]{GrothCote93}.
For the formal group correction see \S\ref{abl:par-quotient}.
It serves a different purpose from the analytic substitution
\(g=\exp f\) on scan~36 in Proposition~\ref{pc:prop-exponential}.

\subsection{The same class before and after reduction}
\label{hwl:sub-legendre}

Put \(Q=t(t-1)\) and work over \(\mathbf Z[1/2,t,1/Q]\)
with \(y^2=F=x(x-1)(x-t)\). Return to
\(\omega=dx/y,\ \eta=x\omega,\ \nu=\nabla_t\omega\)
of \eqref{gml:eq-legendre}. Multiplication by \(2\)
does not change the Hasse scalar in odd characteristic.
With the charts ordered as above and the overlap function
differentiating to the second form minus the first,
\eqref{hwl:eq-dxi} gives the representative
\[
  \eta=\bigl(x\omega,(t/x)\omega,-2\xi\bigr).
\]
In particular \(\omega,\eta\) are a basis over the integral
base. The matrix in \eqref{gml:eq-legendre} holds there
since it is regular there and agrees over the fraction
field. Its formation commutes with reduction by the
filtered construction, or directly by the two lifts used
in its calculation. Thus \(\omega,\nu\) are also a basis,
and
\begin{equation}\label{hwl:eq-basis}
 2Q\nu=\eta-t\omega,\qquad
 \pi\nu=-\xi/Q,\qquad
 \nabla_t(Q\nu)=-\omega/4 .
\end{equation}

Fix an odd prime. Put \(n=(p-1)/2\) and
\begin{equation}\label{hwl:eq-H}
 H=[x^{p-1}]F^n=(-1)^n\sum_{i=0}^n\binom ni^2 t^i .
\end{equation}
This is the polynomial on scan~4
\citep[E06]{IVPro93a}, \citep[SA03-607 and P93-02]{IVDossier93}.
It occurs in three ways.
\begin{enumerate}
\item Modulo the two affine charts,
\(\xi^p=yF^n/x^p\) retains just \(H\xi\).
The sign follows by taking the terms of total degree \(n\)
in \((x-1)^n(x-t)^n\).
\item On the open where \(y\) is invertible,
\(\omega=y^{-p}F^n dx\) and the form representing \(\nu\)
has the additional factor \(1/(2(x-t))\). Since
\(\partial_t F^n=F^n/(2(x-t))\) modulo \(p\),
Cartier retains respectively \(H\) and \(H'\) times
\(\omega^{(p)}\). Indeed \(3n<2p-1\), so only
\(x^{p-1}dx\) contributes. This computes the global
images in \eqref{hwl:eq-conj} by restriction.
\item With \(H=\sum h_i t^i\), one has
\((i+1)^2 h_{i+1}=(i+1/2)^2 h_i\), including termination
at \(i=n\). Thus
\(
 (QH')'=-H/4
\),
the same equation as \eqref{hwl:eq-basis}.
This is Igusa's observation as explained by Katz
\citep[pp.~183--184]{IVExp106}.
For the mechanism in higher degree see the
Igusa--Manin proposition \citep[(2.3.6.3), pp.~32--33]{IVKatz104}.
A horizontal class pairs with successive derivatives of a
differential to give successive derivatives of its period.
\end{enumerate}

For instance Cao, Elmi and Movasati compare a truncated
period with powers of the full period, testing the Legendre
identity through a finite order in the modular parameter
\citep[pp.~4--5]{IVCEM106}.
Here it follows to every order even before substitution.
Write
\[
 U(t)=\sum_{i\ge0}\binom{2i}{i}^2(t/16)^i ,
 \qquad
 H U^{p-1}=(-1)^n\quad\text{in }\mathbf F_p[[t]] .
\]
Indeed in \((1+X)^{2(ap+b)}\) extract \(X^{ap+b}\)
using \(1+X^p\), for \(0\le b<p\). If \(2b\ge p\)
the low digit \(2b-p\) is less than \(b\), giving zero.
Otherwise the two binomial coefficients separate.
Since \(16^p=16\) modulo \(p\), this gives
\(U=(-1)^n H U(t^p)\), as claimed. This argument concerns
only this period. It requires no general identification
of the two invariants of \citep{IVCEM106}.

\paragraph{Counting parameters and counting curves.}
\label{hwl:par-mass}
We have \(H(0)=(-1)^n\) and
\(H(1)=(-1)^n\binom{2n}{n}=1\) in the field.
A multiple root away from \(0,1\) would have multiplicity
\(2\le d\le n\). The leading term of \((QH')'\) there
has a nonzero factor \(d(d-1)\), which is impossible.
These are the \(n\) distinct supersingular parameters of
Auer and Top \citep[\S3, pp.~5--6]{IVAT106}.

One must change the count to read the last table on
scan~4 as a table of \(j\)-values. We give that
interpretation separately, following the question in
\citep[E07--E08]{IVPro93a} and the comparison in
\citep[SA03-R93-02]{IVOpus99}. See also \citep[SA03-608--609]{IVDossier93}.
The transcription labels the line by \(\lambda\) and leaves part of the numerator
undetermined. In particular \(\lambda=0\) itself is
excluded here.

Over an algebraic closure, fixing infinity and reordering
the three finite branch points gives
\[
 t,\quad 1-t,\quad 1/t,\quad 1-1/t,\quad 1/(1-t),\quad
 t/(t-1).
\]
These are the orbits for isomorphism as pointed curves.
Indeed the quotient by negation is the \(x\)-line, and
an affine change carrying one ordered triple to another
lifts after taking a square root of the cubic scaling.
The square root can matter over the ground field
\citep[p.~1]{IVAT106}. The formulas on scans~7--10 give
\[
 c_4=16(1-t+t^2),\quad \Delta=16Q^2,\quad
 j=256(1-t+t^2)^3/Q^2 .
\]
The two generators \(1-t,1/t\) preserve \(j\). The
alternative leading minus queried in
\citep[CL-SA03-620]{IVDossier93} would send \(t=2\)
to \(-2\) over \(\mathbf Q\), changing \(j\) from
\(1728\) to \(21952/9\).

For \(p\ge5\), all the orbits have size six except the
two roots of \(t^2-t+1=0\) and the triple
\(-1,2,1/2\), as one sees by fixing each nonidentity
transformation. They give \(j=0,1728\), respectively.
The first orbit is supersingular just when \(p\equiv2\bmod3\),
the second just when \(p\equiv3\bmod4\). Take the
coefficient of \(x^{p-1}\) in \((x^3+1)^n\) and
\((x^3-x)^n\) respectively. When the exponent occurs
its binomial coefficient is nonzero.
Thus for \(p=12a+r\) the number of further supersingular
\(j\)-values is \(a\) in all four cases.
\[
 \begin{array}{c|cccc}
 r&1&5&7&11\\ \hline
 \text{exceptional values}&\varnothing&0&1728&0,\ 1728\\
 \text{parameters used}&0&2&3&5
 \end{array}
\]
Each stabilizer on the \(t\)-line has two lifts for each
of its elements. Consequently
\(\sum_{[E]\ \mathrm{supersingular}}1/|\operatorname{Aut}(E)|
=n/12=(p-1)/24\), with automorphisms fixing the origin.

The degree on the same sheet has a direct check.
In characteristic different from \(2,3\) the pointed
smooth or nodal cubics are \(y^2=x^3+a x+b\) with
\((a,b)\ne(0,0)\), modulo scaling of weights \(4,6\).
Existence and uniqueness for a fixed differential follow
by completing the square and translating \(x\)
\citep[scan~9, (2.1)--(2.2)]{GrothCote93}. The excluded
origin represents the cuspidal cubic. On this compactified
moduli stack \(c_4=-48a\) is a section of the fourth
power of the Hodge line. Its unique zero is simple on
the chart and has stabilizer of order six. Counting
with reciprocal stabilizer gives degree \(1/24\) for the
line, accounting for the factor in the mass.

\subsection{One logarithmic differential on the whole line}
\label{hwl:sub-log}

Put \(R=\mathbf F_p[t,1/Q]\). The Hodge line and the image
of Frobenius meet at every zero of \(H\). Can we write
the connection without removing these points? We can use the principal parts of a
primitive to cancel the poles of a basis.

\begin{theorem}\label{hwl:thm-log}
For every odd prime, in the basis \((\omega,\nu)\)
over \(R\), write \(c=(H,H')\) for the row of \(C\)
relative to \(\omega^{(p)}\). Then
\begin{equation}\label{hwl:eq-v}
 v=\iota(\xi^{(p)})=Q(H'\omega-H\nu),\qquad
 \psi(\partial_t)=Q^{-p}v\,c ,
\end{equation}
where \(\psi(D)=\nabla_D^p-\nabla_{D^p}\).
There is a basis \((w,v)\) with
\[
  C(w)=\omega^{(p)},\qquad
  \nabla v=0,\qquad
  \nabla w=-v\,d\log((t-1)/t).
\]
In particular the image and the kernel of \(\psi(\partial_t)\)
are both the Frobenius line \(Rv\) on every fiber.
\end{theorem}

\begin{proof}
The overlap function \(\xi^p\) has zero absolute
differential. Its class \(v\) is therefore horizontal.
Since \(\pi v=H\xi\), we have \(v=a\omega-QH\nu\).
By \eqref{hwl:eq-basis} the \(\nu\)-coefficient of
\(\nabla_t v\) is \(a-QH'\), proving the first formula.
Over \(R[1/H]\) the derivative of \(\omega/H\) is now
\(-v\,dt/(QH^2)\).

Choose the unique polynomial \(B\) of degree \(<n\)
satisfying \(BQH'\equiv-1\pmod H\). Such a polynomial
exists by simplicity of the roots. We claim that
\begin{equation}\label{hwl:eq-primitive}
 \left(\frac B H\right)'=\frac1{QH^2}-\frac1Q .
\end{equation}
The right side is regular at \(0,1\) since
\(H(0)^2=H(1)^2=1\). At a root \(\lambda\) of \(H\)
the coefficient of the double pole on the left is
\(-B(\lambda)/H'(\lambda)\), exactly the required
\(1/(QH'^2)(\lambda)\). On the right the simple
coefficient is
\[
  -\left.\frac{Q'H'+QH''}{Q^2(H')^3}\right|_{\lambda}=0
\]
by the period equation. No derivative can have a simple
pole term. The difference is a polynomial vanishing at
infinity and is therefore zero.

Set
\[
 w=\frac{\omega+Bv}{H}
   =\frac{1+BQH'}{H}\omega-BQ\nu .
\]
This is regular even at \(H=0\). The determinant of
\((w,v)\) relative to \((\omega,\nu)\) is \(-Q\).
Since \(C(v)=0\), we obtain \(C(w)=\omega^{(p)}\).
Differentiating by \eqref{hwl:eq-primitive} gives
\(\nabla w=-v\,dt/Q\). All equalities extend by
freeness. Finally \(\partial_t^p=0\) as a derivation
and
\[
 \partial_t^{p-1}(1/Q)
 =\partial_t^{p-1}\bigl(1/(t-1)-1/t\bigr)=-1/Q^p ,
\]
using \((p-1)!=-1\) in the field. Thus the \(p\)-th
iterate sends \(w\) to \(Q^{-p}v\) and kills \(v\).
\end{proof}

The calculation also explains the logarithmic form in
Bouw and Wewers \citep[Example~4.5 and Lemma~4.6, pp.~11--12]{IVBW106}.
Normalize their Hasse polynomial to have constant term
one, \(u=(-1)^nH\), as in the hypergeometric solution
(the displayed sum in the cited version starts at \(1\)).
On \(z^n=u\) one has \(z^{p-1}=H^2\). Hence their
differential satisfies
\[
 z\,dt/Q=z^p\,dt/(QH^2)
        =z^p\,d\log((t-1)/t)+d(z^pB/H).
\]
In particular Cartier fixes this differential in the
absolute convention over a perfect field. The global
basis above removes the apparent poles on the base itself.

\paragraph{The sign and the bound.}\label{hwl:par-bound}
For a smooth proper family in characteristic \(p\),
with locally free Hodge groups and degeneration at \(E_1\),
Katz computes the map of conjugate graded pieces by
Frobenius pullback of Kodaira--Spencer
\citep[(2.3.2), p.~22, Theorem~3.2, p.~40 and
\S\S3.4--3.5]{IVKatz104}.
His local proof isolates in the \(p\)-fold iterate the
term with one change of chart in \eqref{gml:eq-lift}.
The term with no change cancels against the restricted
power. In degree one the sign can be checked directly.
The derivative modulo \(L\) sends \(\omega\) to
\(-\xi/Q\) along \(\partial_t\). The negative of its
Frobenius pullback, followed by \(\iota\), sends
\(\omega^{(p)}\) to \(v/Q^p\). Precomposing with \(C\)
recovers exactly \eqref{hwl:eq-v}. At \(p=3\) the
polynomial here is \(-(1+t)\), giving the same matrix
as in \eqref{gml:eq-legendre} and the calculation
following it.

For a proper smooth family over a smooth connected base
over a global affine variety, under the local freeness
assumptions of \citep[Theorem~10.0, pp.~209--210]{ConnKatz1970},
the bound for global nilpotence in degree \(i\) is the
number of nonzero Hodge groups in that degree.
The Legendre family realizes the bound two in degree one
at every odd prime. The geometric hypotheses are essential
to this invocation of the theorem
\citep[SA03-644--646 and C-SA04-463]{IVDossier93}.
One cannot apply it to an arbitrary scalar equation by
calling its solutions periods.

\subsection{How far the square of Frobenius travels}
\label{hwl:sub-point}

A stratification relative to \(k\) identifies the two
pullbacks to each ordinary infinitesimal neighborhood of
the diagonal of \(S/k\), with identity on the diagonal and
the cocycle on triples. Equivalently we can compare along
two \(k\)-maps into \(S\) that agree modulo a nilpotent
ideal. We ask for functoriality for elliptic curves and
compatibility with change of base. We do not prescribe
the first derivative.

\begin{theorem}\label{hwl:thm-point}
Let \(k\) be a field of characteristic \(p>0\). On finite
\(k\)-schemes with nilradical \(J\) satisfying \(J^p=0\),
one can stratify \(H^1_{\mathrm{dR}}\) of elliptic curves
in this way. For \(J^{p+1}=0\) this is already impossible
in general, even over \(K[s]/(s^{p+1})\) for a suitable
finite separable extension \(K/k\).
On the ordinary locus there is such a stratification
over arbitrary \(k\)-schemes.
\end{theorem}

\paragraph{The obstruction.}
Write \(\Phi^{[2]}=\Phi\Phi^{(p)}:M^{(p^2)}\to M\).
This is pullback by the composite of two relative
Frobenii, hence would be a morphism of stratified bundles.
For the Legendre curve it factors as
\begin{equation}\label{hwl:eq-square}
 M^{(p^2)}\xrightarrow{\pi^{(p^2)}}N^{(p^2)}
 \xrightarrow{(\pi\iota)^{(p)}}N^{(p)}
 \xrightarrow{\iota}M .
\end{equation}
The value on a lift of \(\xi^{(p^2)}\) is
\[
  H^p v=Q^p H^{p-1}\psi(\partial_t)(\omega).
\]
Thus a zero of the Hasse invariant kills the square
without killing the curvature. Take a root \(\lambda\)
over a finite separable extension \(K/k\), and set
\(t=\lambda+s\). Modulo \(s^{p+1}\) the value is
\(s^p H'(\lambda)^p v(\lambda)\ne0\).
The two endomorphisms \(s\mapsto0\) and \(s\mapsto s\)
of this base agree on its reduction. Transport on source
and target would identify the zero map with this nonzero
one, an impossibility. For \(p=3\) take \(\lambda=-1\).

At \(p=2\) take \(y^2+sxy+y=x^3\). The special fiber
is smooth, so the projective cubic is smooth over the
Artin ring. In the two charts
\(\xi^2=x-s\xi-y/x^2\). At \(s=0\) the overlap term
\(x-y/x^2\) is the difference of the functions
\(-y/x^2,-x\), in that order. Subtract their boundary
from the Frobenius class. Its form on the first chart
is \(dx=\alpha\). Thus \(\iota(\xi^{(2)})\) is nonzero
on the special fiber and the middle arrow in
\eqref{hwl:eq-square} multiplies by \(s^2\).
The contradiction occurs over \(k[s]/s^3\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node (A) at (-4,1.9) {\(M^{(p^2)}_0\otimes_K D\)};
\node (B) at (4,1.9) {\(M_0\otimes_K D\)};
\node (C) at (-4,0) {\(M^{(p^2)}_s\)};
\node (E) at (4,0) {\(M_s\)};
\draw[->] (A) -- node[above] {\(0\)} (B);
\draw[->] (A) -- node[left] {\(\sim\)} (C);
\draw[->] (B) -- node[right] {\(\sim\)} (E);
\draw[->] (C) -- node[above] {\(\Phi_s^{[2]}\)}
 node[below] {\(\operatorname{im}=s^p D v\ne0\)} (E);
\end{tikzpicture}
\caption{The impossible square in Theorem~\ref{hwl:thm-point}.
Here \(D=K[s]/(s^{p+1})\) and \(v=\iota(\xi^{(p)})\).
The subscripts distinguish the constant and varying
pullbacks. Reduction modulo \(s^p\) kills the lower
arrow. The comparison below explains why no obstruction
of this kind occurs at that order.}
\label{hwl:fig-point}
\end{figure}

\paragraph{The ordinary construction.}
We use the splitting and unit Frobenius argument of
GPT-6 Astra in Book~II.A
\citep[Theorem~4.162, Lemma~4.164 and Proposition~4.165,
pp.~248--251]{IVIIA99}. Here is the construction directly
from the two arrows of \eqref{hwl:eq-conj}.
If \(\pi\iota\) is invertible, then
\(M=L\oplus U_0\) with \(U_0=\operatorname{im}\iota\).
We have two isomorphisms
\[
 F_S^* U_0\xrightarrow{\Phi}U_0,\qquad
 F_S^*L\xrightarrow{(C|_L)^{-1}}L.
\]
Indeed \(\pi|_{U_0}\) and \(C|_L\) are both isomorphisms.
All these maps respect pullback.

Given an isomorphism \(F_S^*P\to P\), iterate it \(r\)
times and compare by way of \((F_S^r)^*P\). If the two
base maps agree modulo an ideal killed by taking \(p^r\)-th
powers, their composites with \(F_S^r\) agree. This gives
the identification. Taking a larger \(r\) has no effect,
and a common \(r\) gives the cocycle on triples. This
direct argument works on a singular base. For the general
construction by Frobenius descent on smooth schemes and
their lifts see Berthelot
\citep[Proposition~1.7 and \S1.10, pp.~8--10]{IVBth106}.

On the ordinary Legendre line the resulting derivative is
\[
  \nabla^\circ v=0,\qquad
  \nabla^\circ\omega=(dH/H)\omega .
\]
Indeed \(\Phi(v^{(p)})=H^p v\) and
\((C|_L)^{-1}(\omega^{(p)})=H^{-1}\omega\)
are horizontal for this transport. It preserves the
Hodge line. Its coefficient on that line has residue
one at every simple root of \(H\), so even its first
derivative cannot extend regularly on the given bundle.
For the distinct unit root subcrystal of the ordinary
\(p\)-adic family and the role of the dual connection
see \citep[\S\S1.5--1.6, p.~6]{IVVVD106}.

\paragraph{A comparison up to order \(p-1\).}
Let \(A\) be a \(k\)-algebra, \(I^p=0\), and let \(X,Y\)
be smooth separated curves over \(A\). For any map
\(f_0:X_0\to Y_0\) over \(A/I\), there is a canonical map
\begin{equation}\label{hwl:eq-small}
 f_0^\sharp:H^1_{\mathrm{dR}}(Y/A)\longrightarrow
              H^1_{\mathrm{dR}}(X/A)
\end{equation}
functorial in \(f_0\), agreeing with pullback whenever a
lift exists. Here subscripts denote reduction. This is
the range where \(I\) has the functorial divided powers
\(x^j/j!\) for \(j<p\) and zero thereafter. All cross
terms of degree at least \(p\) vanish. Compare the
crystalline computation using a smooth lifting
\citep[Tag~07MW]{Stacks}. We give the degree-one argument
to make the limit on the order explicit.

Choose local lifts \(h_i\) into prescribed affine charts
of \(Y\), possible by smoothness on refining the source.
For two local lifts \(h,k'\) of the same map, put
\[
 P(h,k')\beta=\int_{h^*x}^{k'^*x} b(x)\,dx
   =\sum_{j=1}^{p-1}
       \frac{h^*(\partial_x^{j-1}b)}{j!}
               (k'^*x-h^*x)^j,\qquad \beta=b(x)\,dx ,
\]
using an \'{e}tale parameter on \(Y\).
Here the integral denotes the indicated polynomial.
If \(p=2\) it is exactly the contraction used in
\S\ref{sqj:sec-lifts}.

For clarity, fix the first lift as origin and use the
increment \(T\). The truncated Taylor series of any
regular function in \(T\), through degree \(p-1\),
is its second pullback by formal \'{e}taleness.
The primitive with zero constant term is uniquely
determined through degree \(p-1\) by its derivative
through degree \(p-2\). The chain rule and this uniqueness
give independence of the parameter and compatibility with
maps of target curves, even if the new parameter pulls
back to a function with zero derivative. For additivity
take two successive increments \(T,U\) and discard
terms of total degree at least \(p\). The difference
between integration to \(T+U\) and integration to \(T\)
has zero constant term in \(U\) and the required
\(U\)-derivative, proving additivity. In particular
\(P(h,k')\,dg=k'^*g-h^*g\).
Finally
\[
 d_{X/A}P(h,k')\beta=k'^*\beta-h^*\beta .
\]
Indeed differentiating the sum, the terms with
\(d(k'^*x-h^*x)\) give the Taylor expansion of \(b\)
at the upper endpoint times that differential. Its last
missing term vanishes since the differential itself lies
in \(I\Omega^1_{X/A}\). The remaining terms give
\((k'^*b-h^*b)d(h^*x)\).

Represent a class of \(Y\) on the chosen cover by
\(\beta_i,g_{ij}\), where
\(dg_{ij}=\beta_j-\beta_i\), and use repeated indices
if necessary. On \(X\) take
\[
 h_i^*\beta_i,\qquad
 h_i^*g_{ij}+P(h_i,h_j)\beta_j .
\]
The two identities just proved give the required
differential and the triple overlap equality. Indeed,
on a triple the extra term on replacing \(h_i^*g_{jk}\)
by \(h_j^*g_{jk}\) is
\(P(h_i,h_j)(\beta_k-\beta_j)\).
Boundaries pull back to boundaries, and a change to
lifts \(k_i\) adds the boundary of
\(P(h_i,k_i)\beta_i\). Common refinements prove
independence. For composition, split the integral
between two composite lifts by first changing the
outer lift and then the inner one. Compatibility
with maps of targets and the identity on exact
forms give precisely the composite pullback.
This proves \eqref{hwl:eq-small}, including compatibility
with base change of its representatives. Taking \(f_0\)
to be an isomorphism shows that its comparison is invertible.

\paragraph{The supersingular reduction.}
It remains to construct the transport over each local
factor of a finite \(k\)-algebra \(A\) with radical
\(J\), \(J^p=0\), and supersingular special fiber.
We give details since the residue field need not be
separable over \(k\).

After finite \'{e}tale extension the special fiber is
isomorphic to a curve defined over a finite field.
For odd \(p\), split the separable cubic after completing
the square, then take the square root needed for Legendre
form. The parameter satisfies \eqref{hwl:eq-H} with
\(H=0\) and hence lies in a finite field.
At \(2\) one has \(a_1=0\), \(a_3\ne0\).
A translation of \(x\) removes the quadratic term.
The changes in \citep[scan~13, (5.3)--(5.4)]{GrothCote93}
then reduce the equation to \(y^2+y=x^3\).
Indeed scale by a cube root of \(a_3\) after killing the
remaining coefficients. For this solve successively
\(s^4+a_3s+a_4=0\) and
\(b^2+a_3 b+a_6+s^2a_4+s^6=0\).
These equations are separable. The finite separable
extensions lift to finite \'{e}tale covers of \(A\)
by lifting a monic defining polynomial with invertible
derivative. Finite-field constants lift uniquely by
the same argument applied to \(X^{p^r}-X\).

The reduction step matters on a nonreduced base.
In \(k[\epsilon]/(\epsilon^2)\), the curves
\[
 y^2+\epsilon xy+y=x^3\quad(p=2),\qquad
 y^2=x^3+\epsilon x^2-x\quad(p=3)
\]
are smooth, have \(c_4=0\) and have Hasse scalar
\(\epsilon\) in the indicated coordinates. The stronger
normalizations \(a_1=0\) and, after completing the square,
\(a_2=0\), respectively, would kill that scalar
\citep[SA03-613]{IVDossier93}.

Use \eqref{hwl:eq-small} to compare with the constant
lifting. A vector space pulled back from a finite field
has its tautological stratification, since the two maps
agree on the constants. This construction descends.
Indeed every homomorphism between two such constant
special fibers is itself defined over finite constants
after enlarging them. Over an algebraic closure, points
of order prime to \(p\) are dense and have coordinates
algebraic over the prime field. Their images also do
\citep[Theorem~6.1, pp.~1--2]{IVTors106}.
Thus every automorphism of the algebraic closure fixing
\(\overline{\mathbf F}_p\) fixes the morphism. The fixed
field is \(\overline{\mathbf F}_p\), since a transcendental
element may be included in a transcendence basis and
moved. Apply this to the coefficients of the two rational
functions, written in the basis \(1,y\) over the
\(x\)-line with reduced fractions and monic denominators.
Only finitely many constants are needed.

It follows that the comparisons for two choices differ
by a stratified isomorphism. They therefore give the
same transport on overlaps and descend by \'{e}tale
descent. Explicitly one may lift an \'{e}tale cover along
either of two infinitesimally close maps and use the
unique identification lifting the identity on the common
reduction. This also verifies the cocycle.
Functoriality of \eqref{hwl:eq-small} gives compatibility
with homomorphisms and change of the Artin base.
There is no nonzero homomorphism of special fibers
between the two types. An isogeny from an ordinary
curve would kill arbitrarily large groups of geometric
\(p\)-power torsion, and the dual excludes the reverse
direction. Thus the induced map on cohomology is zero in this case.
Allowing translations makes no difference. On degree
one the addition map pulls a class back to the sum
of its two pullbacks, by K\"unneth and restriction to
the axes. Here K\"unneth follows on the product affine
cover since the cohomology modules are free.
Translation therefore acts as the identity. This
finishes the proof of Theorem~\ref{hwl:thm-point}.

\paragraph{Returning to the letter.}
The transcription reads \(S_{\text{r\'eg}}\)
followed by ``r\'egulier'' and carries a second indication
of the bound zero in the margin
\citep[scan~27, items~2--5]{IVProSix99}.
The example has regular reduction. If regularity is
imposed on \(S\) itself, a zero-dimensional scheme of
finite type over a field is a finite disjoint union of
spectra of fields. The positive part of the theorem
then applies. This distinction needs no emendation
of the letter.

The surviving text of \S2.8 asks separately about
ordinary families in characteristic \(p\) and the extension
of the characteristic-zero transport
\citep[scans~28--30]{IVPisa99},
\citep[scan~29, items~1--5]{IVProSix99}.
The latter fails already on the Legendre line, even
without requiring Frobenius compatibility. After inverting
finitely many more primes, equality with
Gauss--Manin in characteristic zero would force equality
of first derivatives by torsion freeness. Reduction at
any remaining odd prime would give zero \(p\)-curvature because
the ordinary Taylor operators satisfy
\(D_1D_j=(j+1)D_{j+1}\) by the cocycle.
This contradicts Theorem~\ref{hwl:thm-log} even at
the generic point. The ordinary construction above
answers the question about transport on \(H^1\) in
equal characteristic. It does not construct Serre's
canonical lifting \citep[p.~50]{IVSerre106} or identify
the extensions of abelian schemes considered in the
canceled passage on scan~28.

The identities for the two charts, the logarithmic basis
and the orders at the supersingular fibers can be tested
with \mbox{\texttt{code/verify\_legendre.py}}.
\section{Moving branch points and the horizontal sections of the KZ connection}
\label{wkz:sec}

The polynomial \(H\) in \eqref{hwl:eq-H} is one component of
a more general calculation. When all the branch points move,
which initial vectors extend to solutions of the period equations?
Schechtman and Varchenko construct solutions by taking coefficients
of a polynomial in the integration variable
\citep[Theorem~1.2 and Examples~1.1--1.3, pp.~4--5]{IVSV107}.
For equal weights, Varchenko and Vologodsky use the conjugate
filtration of a cyclic cover to find all solutions on the
configuration space when the characteristic does not divide the
number of points \citep[Theorems~1.8 and~5.1, pp.~6, 38--39]{IVVV107}.

We shall compute the obstruction by translating just one factor
in the integral. This permits arbitrary nonzero weights in the
prime field. It also distinguishes three spaces which can give
different answers when the sum of the weights vanishes in the
field. On one of them a solution may have no horizontal lift
even locally. The scalar in the obstruction is fixed both by the
translation and by the Legendre calculation. The comparison with
the two residue pairings in \citep[\S4]{IVVV107} is given
in \S\ref{wkz:sub-sign}.

\subsection{Polynomial integrals and initial values}
\label{wkz:sub-initial}

Work over a field \(K\) of characteristic \(p>0\). Write \(S\)
for the open set of ordered distinct points \(z_1,\ldots,z_N\)
of the affine line, \(N\ge2\). Take the representatives
\(1\le a_i\le p-1\) and put
\[
 P(x)=\prod_i(x-z_i)^{a_i},\qquad M=\sum_i a_i,\qquad
 d=\lfloor M/p\rfloor,\qquad f_i=(x-z_i)^{-1}.
\]
Thus \(M\) is an integer. In matrices we use the images of the
\(a_i\) in \(K\). Put \(E=\mathcal O_S^N\), let \(\mathbf 1\)
be the column of ones and set
\[
 B(v,w)=\sum_i a_i v_iw_i,\qquad V=\ker B(\mathbf 1,-).
\]
Our convention for the Knizhnik--Zamolodchikov connection is
\begin{equation}\label{wkz:eq-D}
 D_k=\partial_{z_k}+\sum_{j\ne k}\frac{A_{kj}}{z_k-z_j},
 \qquad A_{kj}v=(v_j-v_k)(a_j e_k-a_k e_j),
\end{equation}
where \(e_i\) is the \(i\)-th coordinate vector.

For the system of Slinkin and Varchenko
\citep[(2.2)--(2.3), pp.~271--272]{IVSL107} take
\(a_i\equiv-\Lambda_i/q\bmod p\). Their primes satisfy
\(p>q\) and \(0<\Lambda_i<q\). In terms of the original
integral of \citep[(1.1)--(1.4), pp.~2--3]{IVSV107},
the scalar factor in the differences of the \(z_i\) has been
removed. Indeed its logarithmic derivative accounts for the
scalar terms \(m_i m_j/(2\kappa)\) there. This change of
trivialization is made where the differences are units and the
exponents make sense. The equations \eqref{wkz:eq-D} themselves
make sense also at \(p=2\). The moving points are the hyperplanes
of the one-variable example of Varchenko
\citep[(5.2), (5.5)--(5.7), pp.~14--15]{IVVA107}, with
\(x=-t_1\) in his integrands.

The connection kills \(\mathbf 1\) and preserves \(V\).
Disjoint residues commute. On any triple the sum of the three
residues is the column of ones times the row of weights minus
the sum of the weights times the identity, all on that triple.
It commutes with each of the three. These identities give
\([D_i,D_j]=0\) by partial fractions, since the cyclic sum of
\(1/((z_i-z_j)(z_i-z_k))\) is zero. Use a star for the
construction with \(a_i^*=p-a_i\), so
\(M^*=Np-M\), \(d^*=\lfloor M^*/p\rfloor\).
Each \(A_{kj}\) is self-adjoint for \(B\) and
\(A_{kj}^*=-A_{kj}\). Thus \(D^*\) is dual to \(D\) under \(B\)
on \(E\). On \(V\) this pairing has radical
\(\mathcal O_S\mathbf 1\) if \(p\mid M\), and is perfect otherwise.

Write the polynomial integrand as a column \(P f\). The
differential identity underlying the integral
\citep[(1.8), p.~4]{IVSV107} takes the form
\begin{equation}\label{wkz:eq-integral}
 B(\mathbf 1,P f)=P',\qquad
 D_k(P f)=-e_k\,\partial_x(P f_k).
\end{equation}
In row \(j\ne k\), the two terms cancel by
\(f_k-f_j=(z_k-z_j)f_k f_j\). In row \(k\) they are
\((1-a_k)P f_k^2\) and
\(-\sum_{j\ne k}a_jP f_k f_j\). Consequently
\begin{equation}\label{wkz:eq-Q}
 Q^\ell=[x^{\ell p-1}]P f,\quad 1\le\ell\le d,
 \qquad
 Y_k=[u^{p-1}](P f)(z_k+u)
     =\sum_{\ell=1}^d z_k^{p(\ell-1)}Q^\ell
\end{equation}
are horizontal sections of \(V\). The last equality follows
by expanding \(x^{bp+c}\) as
\((z_k^p+u^p)^b(z_k+u)^c\) for \(0\le c<p\).
Put \(Z_k=Y_k^*\) and \(C_k=\prod_{j\ne k}(z_k-z_j)\).

\begin{theorem}\label{wkz:thm-main}
On \(E\) the \(p\)-curvature in the \(k\)-th direction is
\begin{equation}\label{wkz:eq-operator}
 \psi_k(v)=D_k^p v=-C_k^{-p}\,Y_k B(Z_k,v).
\end{equation}
All products \(\psi_i\psi_j\) vanish. On \(V\) the rank of each
\(\psi_k\) is one if \(M\ge p\) and \(M^*>p\), and zero otherwise.

If \(M\ge p\), a basis of horizontal sections of \(V\) over
the common constants of the derivations is given by the \(Q^\ell\).
If \(M<p\), such a basis is given instead by the \(N-1\) columns
\begin{equation}\label{wkz:eq-J}
 J_j=\int_{z_N}^{z_j} P(x) f(x)\,dx,\qquad 1\le j<N,
\end{equation}
where the integral means evaluation of a polynomial primitive.
In each case the basis works on \(S\), over the function field,
and in the completed local ring at a \(K\)-point of \(S\).
It also freely generates all polynomial solutions over
\(K[z_1^p,\ldots,z_N^p]\).
\end{theorem}

For example, to decide if an initial value extends to a formal
solution one need only pair it with the \(Z_k\) if \(d>0\).
For \(d=0\) every vector of \(V\) extends. Specifying an initial
value leaves the higher coefficients in the \(p\)-th powers of
the local parameters free.

\paragraph{Independence on each fiber.}
Slinkin and Varchenko prove independence over the polynomial
constants by separating monomials modulo \(p\)
\citep[Theorems~2.3 and~3.2, pp.~273, 275--276]{IVSL107}.
To see independence on every fiber directly, suppose
\(\sum_\ell b_\ell Q^\ell=0\) on such a fiber. Take the polynomial
part at infinity
\[
 W(x)=\left[P(x)\sum_{\ell=1}^d b_\ell x^{-\ell p}\right]_{\ge0}.
\]
Dividing by \(x-z_i\) and taking the coefficient of \(x^{-1}\)
gives \(W(z_i)=0\) for all \(i\). Thus \(W'-(P'/P)W\) is a
polynomial. The full Laurent expression before truncation is
killed by this same operator, and the discarded tail contributes
only negative powers at infinity. The polynomial is therefore
zero. If \(W\ne0\), its multiplicity at each \(z_i\) is congruent
to \(a_i\) modulo \(p\), by the logarithmic derivative.
This would give \(\deg W\ge M\). Hence \(W=0\), and the leading
term from the first nonzero \(b_\ell\) rules out any relation.

If \(M<p\), the integrands in \eqref{wkz:eq-J} have degree
\(M-1<p-1\). Their primitives through degree \(M\) are unique
up to constants. The first identity of \eqref{wkz:eq-integral}
puts \(J_j\) in \(V\). In differentiating its \(i\)-th entry
with respect to \(z_k\) for \(i\ne k\), any moving endpoint is
a zero of \(P f_i\). Hence these rows are horizontal and the
weighted sum supplies row \(k\). If a row \(b\) kills all the
\(J_j\) on a fiber, the primitive of \(P\sum b_i f_i\) can be
chosen to vanish at every \(z_i\). It vanishes there to order at
least \(a_i\), since its derivative has order at least \(a_i-1\)
and its degree is less than \(p\). It is thus a scalar multiple
of \(P\). Differentiating gives \(b_i=c a_i\) with the same \(c\)
for every \(i\). This proves the basis assertion in this range.
The primitive is the polynomial version of the intervals in
\citep[(4.2), (4.5) and (7.1), pp.~8--9, 16]{IVAMP107}.

\subsection{Translation of one factor}
\label{wkz:sub-translate}

Fix \(k\). Write \(t=z_k,\ u=x-t,\ m=a_k,\ r=p-m\), and set
\[
 P=u^m A(u),\qquad P^*=u^r A^*(u),\qquad
 \alpha=A(0),\quad\alpha^*=A^*(0),\quad\alpha\alpha^*=C_k^p.
\]
We move \(t\) to \(t+s\) and denote by \(T\) the resulting
operator \(D_k\), with derivation \(\partial_s\). The factor
by which the integrand changes is \((1-s/u)^m\), apart from
the moving simple pole. For an arbitrary initial vector \(v\)
we will imitate integration by parts. The first power at which
it fails will determine the whole obstruction.

\paragraph{The exceptional coefficient.}
Work over the field of rational functions in the \(z_i\). Put
\(L=\partial_x+P'/P\). There is a unique linear functional
\(\lambda\) on the span of the \(f_i\) and \(u^{-2},\ldots,u^{-m}\)
satisfying
\[
 \lambda(f_i)=v_i,\qquad \lambda(Lu^{-j})=0\quad(1\le j<m).
\]
Indeed \(Lu^{-j}\) has at most simple poles away from \(t\),
vanishes at infinity and has leading coefficient \(m-j\) in
order \(-j-1\) at \(t\). In order \(j=m\) that coefficient
vanishes. Form
\[
 U_i(s)=\lambda\left(\frac{(1-s/u)^m}{x-z_i-\delta_{ik}s}\right).
\]
These are polynomials of degree at most \(m\), and \(U_k\) has
degree at most \(m-1\). They start at \(v_i\). Partial fractions
give \((TU)_i=0\) for \(i\ne k\), just as in
\eqref{wkz:eq-integral}. The weighted sum is
\[
 B(\mathbf 1,U)=\lambda\bigl(L(1-s/u)^m\bigr)
              = B(\mathbf 1,v)+c s^m,\qquad
 c=(-1)^m\lambda(Lu^{-m}).
\]
Since \(B(\mathbf 1,TU)=\partial_s B(\mathbf 1,U)\), we obtain
\(TU=c s^{m-1}e_k\).

To find \(c\), take the strictly negative part \(G\) at \(u=0\)
of \(\alpha/P\). Write
\[
 \frac{\alpha}{P}=u^{-m}\sum_{\nu\ge0}b_\nu u^\nu,\qquad
 \sum b_\nu u^\nu=\frac{\alpha}{A(u)}
       \equiv\frac{A^*(u)}{\alpha^*}\pmod {u^p}.
\]
The congruence uses \(A A^*=\prod_{j\ne k}(u+t-z_j)^p\).
The leading term of \(G\) is \(u^{-m}\), so
\(\lambda(LG)=\lambda(Lu^{-m})\). Since \(L(\alpha/P)=0\),
the only possible pole of \(LG\) at \(t\) is simple, with
coefficient \(-m b_m=-m Z_{k,k}/\alpha^*\), where
\(Z_{k,i}\) denotes component \(i\) of \(Z_k\). At \(z_i\ne t\)
the coefficient is \(a_i G(z_i-t)\), and
\[
 G(z_i-t)=\sum_{\nu=0}^{m-1}b_\nu(z_i-t)^{\nu-m}
      =-[u^{m-1}]\frac{\sum b_\nu u^\nu}{u+t-z_i}
      =-Z_{k,i}/\alpha^* .
\]
There is no polynomial part at infinity. This gives
\begin{equation}\label{wkz:eq-defect}
 TU=c s^{m-1}e_k,\qquad
 c=\frac{(-1)^{m+1}}{\alpha^*} B(Z_k,v).
\end{equation}

\paragraph{The dual calculation.}
The operator \(T^p\) is linear over the power series ring since
\(\partial_s^p=0\). Its value on \(U\) at zero is \(\psi_k(v)\).
Applying \(T^{p-1}\) to \eqref{wkz:eq-defect}, only the term
with \(m-1\) derivatives on \(s^{m-1}\) survives at zero. Thus
\[
 \psi_k(v)=\frac{(p-1)!}{r!}\,c\,(T^r e_k)(0).
\]
For \(T^*\) start at an arbitrary \(w\). Its corresponding
polynomial \(U^*\) satisfies
\[
 T^* U^*=c^* s^{r-1}e_k,\qquad
 c^*=\frac{(-1)^{r+2}}{\alpha} B(Y_k,w),
\]
where one additional minus sign comes from \(B^*=-B\).
Now \(B(e_k,U^*)=m U_k^*\) has degree less than \(r\).
Take its \(r\)-th derivative at zero, using duality. All intermediate
terms vanish by the displayed equation. This leaves
\[
 B((T^r e_k)(0),w)=-m(r-1)!\,c^*.
\]
Combining the two calculations gives the factor
\(-((p-1)!) (m/r)(-1)^{p+3}=-1\) in \(K\).
This proves \eqref{wkz:eq-operator} on the full bundle, including
in characteristic two. Its image is contained in the span of a
horizontal section, so every product of two such endomorphisms
vanishes.

\paragraph{What the integral detects.}
The auxiliary connection of Tarasov and Varchenko
\citep[(2.12)--(2.18), Theorem~2.5 and Corollary~2.6,
pp.~9--10]{IVTV107} gives a second interpretation of the
coefficient in \eqref{wkz:eq-Q}. On \(P\ne0\) take as auxiliary
connection \(P^{-1}dP\), meaning \(g\mapsto P^{-1}d(Pg)\),
and as weight function \(f\) with values in \(E\).
Dividing \eqref{wkz:eq-integral} by \(P\) gives their integral
identity with auxiliary term \(-e_k f_k\). The auxiliary
\(p\)-curvatures vanish by conjugation. Their operator in the
integration variable gives
\[
 L^{p-1} f=P^{-1}\partial_x^{p-1}(P f)
       =-P^{-1}\sum_\ell x^{p(\ell-1)}Q^\ell .
\]
The regular-point eigenvalue is zero. After multiplying by
\(-P\), evaluation at the excluded point \(x=z_k\) gives \(Y_k\).
Here one evaluates the polynomial extension. The eigenvector
statement at regular points alone would give neither the
functional \(B(Z_k,-)\) nor the scalar of the nilpotent operator.

\subsection{The hyperplane and its quotient}
\label{wkz:sub-ranks}

By independence in \S\ref{wkz:sub-initial} every \(Y_k\) is
nonzero if \(d>0\). They span the \(Q^\ell\) on every fiber,
by the Vandermonde matrix in \(z_k^p\). If \(p\mid M\), then
\(Q^d=\mathbf 1\) by monicity. If \(p\nmid M\), then
\(\mathbf 1\notin V\). It follows that \(Y_k\) is outside the
constant line exactly when \(M>p\). The same tests apply to \(Z_k\)
with \(M^*\). These facts give the three rank tests of
Figure~\ref{wkz:fig-ranks}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\node (E) at (0,0) {\(E\)};
\node (V) at (0,-1.05) {\(V\)};
\node (W) at (0,-2.14) {\(V/\mathcal O_S\mathbf 1\)};
\draw[->] (V) -- node[left] {\(\scriptstyle\text{inclusion}\)} (E);
\draw[->] (V) -- node[left] {\(\scriptstyle p\mid M\)} (W);
\node at (3.4,.74) {output survives};
\node at (7,.74) {functional survives};
\node at (3.4,0) {\(M\ge p\)};
\node at (7,0) {\(M^*\ge p\)};
\node at (3.4,-1.05) {\(M\ge p\)};
\node at (7,-1.05) {\(M^*>p\)};
\node at (3.4,-2.14) {\(M>p\)};
\node at (7,-2.14) {\(M^*>p\)};
\draw (1.55,.39)--(9.18,.39);
\draw (5.14,.9)--(5.14,-2.4);
\end{tikzpicture}
\caption{Each directional \(p\)-curvature has rank one exactly
when both tests in its row hold. Restriction kills a functional
represented by a constant column. Passage to the quotient kills
a constant output. See \eqref{wkz:eq-operator}.}
\label{wkz:fig-ranks}
\end{figure}

For \(d>0\) the common kernel in \(V\) is the annihilator of
the span of the \(Q^{*\ell}\) under \(B\). Thus it has dimension
\[
 N-1-d^*+\begin{cases}1&p\mid M,\\0&p\nmid M\end{cases}=d.
\]
It already contains the \(d\) independent \(Q^\ell\), so they
are a basis. This argument works in bundles since the ranks are
constant on the reduced base and the indicated minors generate
the unit ideal locally. It follows also that the two sets of
coefficient vectors are mutually orthogonal. For equal weights
this includes the unrestricted orthogonality in
\citep[Theorem~A.1, p.~42]{IVVV107}.

Every horizontal section lies in the common kernel. Writing it
in the basis just proved, or in the \(J_j\) if \(d=0\), shows
that its coefficients are killed by all \(\partial_{z_i}\).
On \(S\) these constants are \(K[z_i^p,(z_i-z_j)^{-p}]\),
over the function field they are \(K(z_i^p)\), and on the
formal neighborhood of \(b\) they are
\(K[[(z_i-b_i)^p]]\), with all indices understood.
Indeed one can group monomials by their exponents modulo \(p\)
and clear denominators by \(p\)-th powers.

For a polynomial solution even the denominators at collisions
disappear. Each \(Q^\ell\) has degree at most \(a_i<p\) in
each \(z_i\). Each \(J_j\) has total degree \(M<p\).
Our basis columns thus belong to the finite \(K\)-space of
vector polynomials with every exponent less than \(p\).
Choose \(K\)-linear coordinate functionals on this space
dual to the columns and extend them by \(K[z_i^p]\)-linearity
to all vector polynomials, using the same grouping of monomials.
After localization they recover the unique coefficients in
\(K(z_i^p)\). Applied before localization, they give polynomials
in the \(z_i^p\). This finishes the proof of
Theorem~\ref{wkz:thm-main}.

For \(p>N\), \(p>q\) and \(0<\Lambda_i<q\) with \(p,q\) prime,
Varchenko's ample case is \(d=N-1\). His determinant includes
the precise factors at collisions, and his proof of polynomial
generation subtracts leading terms
\citep[Theorems~7.2 and~8.3, pp.~16--19, 21]{IVAMP107}.
The argument above gives polynomial generation also at
intermediate ranks. Independence on the open set is important.
At \(p=5\) with weights \((3,3,1)\), \(Q^1\) vanishes when the
first two points coincide. Translating their common value to
zero leaves every integrand divisible by \(x^5\).
Nevertheless \(Q^1\) freely generates the polynomial solutions.

\paragraph{Which horizontal sections lift?}
Suppose \(p\mid M\) and put \(\bar V=V/\mathcal O_S\mathbf 1\).
When \(M>p\), none of the \(Y_k\) dies in \(\bar V\).
Hence the preimage of the common kernel on \(\bar V\) is
the common kernel on \(V\). The images of \(Q^1,\ldots,Q^{d-1}\)
are a horizontal basis of that kernel. Every horizontal section
lifts horizontally.

When \(M=p\), all the \(Y_k\) are \(\mathbf 1\).
The entire quotient has zero \(p\)-curvature. In fact
\(d^*=N-1\), so the images of \(Q^{*1},\ldots,Q^{*(N-2)}\)
give a horizontal frame for the dual of \(\bar V\) via \(B\).
The dual frame trivializes the quotient. Yet all horizontal
sections upstairs lie on the constant line. No nonzero horizontal
section downstairs lifts horizontally, even over the function field.

This is Cartier descent in a concrete form. On a smooth base
in characteristic \(p\), the integrable connections descending
by relative Frobenius with the canonical connection are exactly
those of zero \(p\)-curvature. In local coordinates \(s_i\) the
projection to horizontal sections in the proof is the product
of \(\sum_{j=0}^{p-1}(-s_i)^j D_i^j/j!\). Differentiating leaves
only a multiple of \(D_i^p\). Taylor expansion using these
projections recovers the module from its horizontal sections
\citep[Theorem~5.1 and Proposition~5.2, pp.~190--192]{ConnKatz1970}.
Already here the square-zero condition permits an extension
between two descending bundles which does not itself descend
with its connection.

\subsection{The sign from the Legendre curve}
\label{wkz:sub-sign}

Let \(z=(0,1,t)\), \(a_i=(p-1)/2\), \(p\) odd. Recall
\(Q=t(t-1)\) and the basis \((\omega,\nu)\) of
\eqref{hwl:eq-basis}. We compare on the line where only \(t\)
varies. For a functional \(\lambda\) on the de Rham module write
\(A=\lambda(\omega),\ B_0=\lambda(\nu)\). The column of periods is
\begin{equation}\label{wkz:eq-period}
 I(A,B_0)=(A+2(t-1)B_0,\ -A-2tB_0,\ 2B_0)^t .
\end{equation}
Over characteristic zero these are the values on the forms
\(\omega/(x-z_i)\). Indeed the sum of these forms is
\(-2\,d(1/y)\), their \(z_i\)-weighted sum is congruent to
\(-\omega\) by \(d(x/y)\), and the last represents \(2\nu\).
Compare \citep[Example~1.1, p.~4]{IVSV107} and
\citep[(4.21)--(4.22), p.~33]{IVVV107}.
The integral comparison of connections needs no restriction
argument on an open curve in characteristic \(p\). Taking the common weight \(-1/2\) before reduction, direct
substitution in \eqref{wkz:eq-D} gives
\[
 D_3 I(A,B_0)=I\left(A'-B_0,\,
             B_0'+\frac{A/4+Q' B_0}{Q}\right).
\]
Thus \eqref{wkz:eq-period} identifies the dual connection with
the one on \(V\) over \(\mathbf Z[1/2,t,1/Q]\), since \(2\)
is invertible and \(\nabla_t(Q\nu)=-\omega/4\).

The two columns for this direction have especially simple
expressions. We have \(Y_3=I(H,H')\). Indeed \(d=1\),
the last component is \(2H'\) by differentiating \(P\), and
\([x^{p-1}](xP)'=0\) gives the weighted sum
\(\sum_i z_iY_{3,i}=-H\). Also
\[
 Z_{3,2}-Z_{3,1}=2QH',\qquad
 Z_{3,3}-Z_{3,1}=QH+2tQH'.
\]
For these differences the two polynomials before extraction
are \((x-t)P\) and \(t(x-1)P\), of degree less than \(2p-1\).
Thus the coefficient in the translated variable equals the one
at \(x^{p-1}\), and \([x^{p-1}]xP=2QH'+tH\) by applying
Cartier to \(\eta\) in \eqref{hwl:eq-basis}.
In particular the ordinary dot product gives
\(Z_3^t I(A,B_0)=-2\lambda(v)\) for \(v\) in \eqref{hwl:eq-v}.
Taking the negative transpose of \(p\)-curvature under duality
therefore gives
\[
 \psi_3 I(A,B_0)=-Q^{-p}\lambda(v)I(H,H')
                =\frac{1}{2Q^p}\,Y_3 Z_3^t I(A,B_0).
\]
This derivation works at the zeros of \(H\) as well. The scalar
on the Hodge line in \S\ref{hwl:sub-scalar}, nilpotence on the
full module and the vanishing needed for descent are three
different tests, as distinguished in
\citep[SA03-645]{IVDossier93}. In the manuscript the scalar
occurs on scan~23, the Dieudonn\'e program on scans~38 and~46,
and the changes of projective coordinates on scans~36, 72--74
and~80--82 \citep[scans~23, 36, 38, 46, 72--74, 80--82]{GrothCote93}. The comparison through
the moving points is a modern one.

At \(p=3\) the image is the constant line, even at \(t=-1\)
where \(H=0\). For all three moving points put
\(\Delta_z=\prod_{i<j}(z_i-z_j)\).
Each residue on the one-dimensional quotient \(\bar V\)
is \(1\), since its trace on \(E\) is \(-2=1\) and the other
two successive quotients have residue zero. Thus the class of
\((1,-1,0)^t/\Delta_z\) is a nowhere zero horizontal section
with no horizontal lift. This also illustrates why one must
keep the full hyperplane when \(p\) divides \(N\).

\paragraph{Two residue normalizations.}
For equal weights \(h\) in the prime field write \(S_0\) for
the ordinary dot product. The equations and the definition of
\(p\)-curvature in \citep[(1.1)--(1.3), \S1.5.3 and \S3.1,
pp.~3, 7, 15]{IVVV107} give precisely our convention. Hence the
scalar multiplying \(Y_k S_0(Z_k,-)/C_k^p\) in their (5.14)
is to be taken as \(-h\) in place of \(h\).
One can locate the relative sign before reduction.

Use the cyclic cover of \citep[\S\S4.1--4.7, pp.~28--34]{IVVV107}
in characteristic zero. Take \((q,N)=1,\ 0<r<q\),
\(y^q=F(x)=\prod_i(x-z_i)\), \(h=-r/q\), and write
\[
 W_i^+=y^{-r}\frac{dx}{x-z_i},\qquad
 W_i^-=y^r\frac{dx}{x-z_i},\qquad
 \mu_j=x^{j-1}\frac{dx}{y^{q-r}}
 \quad(1\le j\le\lfloor N(q-r)/q\rfloor).
\]
Partial fractions of \(x^{j-1}/F(x)\) give, as differentials,
\begin{equation}\label{wkz:eq-residue}
 \mu_j=\sum_i\frac{z_i^{j-1}}{C_i} W_i^-,
 \qquad \sum_i\frac{z_i^{j-1}}{C_i}=0 .
\end{equation}
Thus a pairing of \(W_k^+\) with \(W_i^-\) equal to
\(b(\delta_{ki}-1/N)\) necessarily pairs \(W_k^+\) with
\(\mu_j\) to \(b z_k^{j-1}/C_k\). In (4.10) and (4.23)
the respective coefficients are \(-h^{-1}\) and \(h^{-1}\).
A simultaneous scaling cannot change their ratio.

For clarity, take the residue convention in the proof of
\citep[Theorem~4.7, p.~34]{IVVV107}, with the primitive of the
first form against the second. At the point above \(z_k\) the
primitive of \(W_k^+\) has polar part \(-q y^{-r}/r\).
Since \(x-z_k\) has order \(q\), the residue against \(\mu_j\)
on the curve is \(-q^2 z_k^{j-1}/(r C_k)\).
Dividing by the cover degree gives exactly (4.23). For the
pairing against \(W_i^-\) the finite contribution before this
division is \(-q^2\delta_{ki}/r\). At the single point at
infinity \(x\) has order \(-q\), \(y\) has order \(-N\),
and a primitive vanishing there has leading term
\(-q y^{-r}/(Nr)\). Its contribution is \(q^2/(Nr)\).
These local computations use the usual residue description
of the cup product. One subtracts local primitives to remove
the poles of each form. In the overlap product the terms can
be written with the primitive on the first factor since a
differential of a product has residue zero. Additive constants
have no effect since the forms have no residues.
Thus after division the common coefficient is \(h^{-1}\).

Equivalently keep the logarithmic pairing of
\citep[Corollary~2.4, p.~14, and (4.10), p.~31]{IVVV107}.
Then the pairing with \(\mu_j\) takes the opposite sign to
(4.23), as do (5.8) and (5.9) in that convention. In both
calculations one obtains the same endomorphism. The passage
from the paired formula to the operator in (5.11)--(5.14)
takes the opposite sign in all four formulas. Katz's minus
sign in (4.32), the ranks, images and kernels of
Theorem~1.13 and the solution spaces are unchanged.

\paragraph{A numerical check and an exterior power.}
For \(p=5,\ z=(0,1,2),\ h=2,\ k=3\), one has
\(Y_3=(4,0,1)^t,\ Z_3=(1,3,1)^t,\ C_3=2\).
Starting at the constant column \((1,-1,0)^t\), the first
five covariant derivatives evaluated at \(t=2\) are the columns
\[
 \begin{pmatrix}
 4&3&0&1&3\\
 2&2&3&0&0\\
 4&0&2&4&2
 \end{pmatrix}.
\]
Here differentiation precedes evaluation. The last column is
\(2Y_3\). A direct check in the truncated Taylor ring, including
unequal weights and examples with \(N>p\), is in
\texttt{code/verify\_weighted\_kz.py}.

For \(N=2g+1,\ g\ge1,\ p>N\), Belkale, Mukhin and Varchenko
use \(\kappa=2\), hence \(h=-1/2\)
\citep[\S\S6--8, especially Theorem~8.1]{IVBMV107}.
Their \(N^\ell,\bar N^\ell\) are respectively \(Q^\ell,Q^{*\ell}\)
for this choice, with \(d=d^*=g\).
In their notation the operator in (8.1) is consequently
\(+\widetilde C_a/(2D_a^p)\). Their normalization (8.2)
itself is unchanged. The action on an exterior power is a sum
over single slots, since the iterated Leibniz rule in degree
\(p\) kills the mixed terms. A scalar on the original operator
therefore multiplies the induced operator by that same scalar.
The simultaneous kernels in \S\S8--9, including restriction to
the primitive subspaces, are insensitive to the sign. In
Appendix~A the convention (A.3) agrees with the pairing divided
by the cover degree above. In (A.5)--(A.6) the output sum is
\(\sum_{\ell=1}^g z_a^{\ell-1}\nu_\ell\), with \(\nu_\ell\)
dual to \(\mu_\ell\) as in (A.2). With those indices, the
reduced map still gives (8.6) after the indicated Frobenius
substitution.

\section{Relative Frobenius and inverse Cartier}
\label{rct:sec}

What can we recover from the class of a closed form? In
\citep[\S3, pp.~426--427]{ConnCartier1957} Cartier recovers
differentials from their cohomology classes in a different set of
coordinates. His Theorem~2 then recognizes logarithmic derivatives.
Grothendieck asks for both constructions over a base, including
the case where relative Frobenius has a kernel on functions
\citep[scans~168--177]{GrothCote93}. We shall need to distinguish
a choice of representatives, an isomorphism on cohomology and
descent of a module. The first depends on coordinates. The second
can hold even where testing a connection on all vector fields
misses a nonzero obstruction to the third.

\subsection{Which forms can be chosen naturally?}
\label{rct:sub-natural}

All rings here are commutative with identity and are algebras
over \(\mathbf F_p\). For \(A\to B\) write
\(Z^*_{B/A}\) for the closed forms, \(d\Omega^{*-1}_{B/A}\)
for the exact forms and \(H^*_{\mathrm{dR}}(B/A)\) for their
quotient. On scan~170, before passing to the quotient,
Grothendieck checks the product rule for the proposed images
\(b^p,b^{p-1}db\) of \(b,db\). For the missing corner of sheet~169 Claude Opus~5.5 used
the pale IH\'ES copy (FG\_IL\_3\_2, view~2). That reading retains the target of closed
forms. The problem with additivity already arises on the intact
part \citep[P3, R2--R3]{IVKThree104}.

\begin{example}[Changing the origin]
\label{pc:ex-closed-target}
Let \(A=\mathbf F_p\), \(B=A[x]\). The prescriptions on scan~170
give different answers on \(d(x+1)=dx\). At \(p=2\) their
difference is \(dx\).
\end{example}
\begin{proof}\label{pc:ex-closed-target:proof}
The difference is \(((x+1)^{p-1}-x^{p-1})\,dx\). It is nonzero
in \(B\,dx\), and exact since the coefficient has degree
\(p-2\). This is the one-variable test of
\citep[SA03-824 and P93-10]{IVDossier93}, also computed in
\citep[SA03-R93-14]{IVOpus99}. Even allowing other representatives
cannot make the choice natural on polynomial rings. If \(dx\)
were sent to \(f(x)\,dx\), substitution of \(x+y\) and additivity
in \(\mathbf F_p[x,y]\) would give \(f(x+y)=f(x)=f(y)\) by comparing
the two coefficients. A constant gives the zero class, whereas
\(x^{p-1}dx\) has no polynomial primitive.
\end{proof}

In particular one cannot use this rule on forms to define
the integral change of projective coordinate in
Theorem~\ref{pc:thm-hasse}
\citep[SA04-271]{IVDossier93}. The class is another matter.

\begin{theorem}[Inverse Cartier and an arbitrary relative basis]
\label{pc:thm-relative-cartier}
For every \(A\to B\), put
\[
 B'=B^{(p)}=B\otimes_{A,F_A}A,\quad i(b)=b\otimes1,\quad
 F(b\otimes a)=b^p a,\quad \Lambda=F(B')=A[B^p].
\]
There is a unique graded \(B'\)-algebra map
\[
 C^{-1}_{B/A}:\Omega^*_{B'/A}\longrightarrow H^*_{\mathrm{dR}}(B/A),
 \qquad d i(b)\longmapsto [b^{p-1}db],
\]
where \(B'\) acts via \(F\). Equivalently, on \(\Omega^*_{B/A}\)
one has the graded-ring map \(\gamma\) with
\(\gamma(b)=[b^p]\), \(\gamma(db)=[b^{p-1}db]\).

A relative \(p\)-basis is a family \((x_i)_{i\in I}\) whose
monomials \(x^\alpha\), with \(0\le\alpha_i<p\) and finite
support, form a \(\Lambda\)-basis of \(B\). If such a family
exists, the induced map
\begin{equation}\label{rct:eq-inverse}
 E_\Lambda^*:=\Omega^*_{B'/A}\otimes_{B',F}\Lambda
 \xrightarrow{\ \sim\ } H^*_{\mathrm{dR}}(B/A)
\end{equation}
is an isomorphism. The map before tensoring is an isomorphism
exactly when \(F\) is injective.
\end{theorem}

The construction is Cartier's
\citep[\S\S2--3]{ConnCartier1957}. We use Deligne's
divided-binomial argument in Katz
\citep[Theorem~7.2, (7.2.10), pp.~200--202]{ConnKatz1970}.
For the coefficient ring and the arbitrary family on scans~169--171
see also \citep[Theorems~3.8--3.9, pp.~85--86]{IVIIA99}.

\begin{proof}\label{pc:thm-relative-cartier:proof}
The integral polynomial
\[
 P_p(X,Y)=\big((X+Y)^p-X^p-Y^p\big)/p
\]
satisfies
\(dP_p(x,y)=(x+y)^{p-1}d(x+y)-x^{p-1}dx-y^{p-1}dy\).
Consequently \(\delta(b)=[b^{p-1}db]\) is additive. It vanishes
on \(A\), and
\(\delta(xy)=x^p\delta(y)+y^p\delta(x)\).
This is an \(A\)-derivation for the action through \(b\mapsto b^p\).
It gives \(\gamma\) by the universal properties of differentials
and the exterior algebra. Even at \(p=2\) every image in degree one
has square zero, as one sees on representatives. Base change gives
\(\Omega^*_{B'/A}=\Omega^*_{B/A}\otimes_{B,i}B'\).
Thus \(\omega\otimes b'\mapsto\gamma(\omega)F(b')\) gives the
required map, already factored through \(E_\Lambda^*\).

Every \(A\)-derivation of \(B\) kills \(\Lambda\). Hence we can
compute the de Rham complex over \(\Lambda\). With a \(p\)-basis
we have the presentation
\[
 B=\Lambda[X_i:i\in I]/(X_i^p-x_i^p:i\in I),\qquad
 \Omega^1_{B/A}=\bigoplus_i B\,dx_i ,
\]
where \(x_i^p\) on the right of each relation is a coefficient.
For one variable the entire calculation is
\[
 x^j\longmapsto jx^{j-1}dx\quad(1\le j<p),\qquad
 1\longmapsto0,\qquad x^{p-1}dx\ \text{unpaired}.
\]
Each nonzero arrow splits by division by \(j\). In a finite
tensor product over \(\Lambda\), any summand containing one of
these pairs is contractible by the same division with the
tensor sign. What survives is the exterior algebra over
\(\Lambda\) on the classes of \(x_i^{p-1}dx_i\).

For an infinite family take the union of the complexes of
\(\Lambda[x_j:j\in J]\) \emph{over \(\Lambda\)}, for finite \(J\).
Over \(A\) one could differentiate a coefficient coming from
an omitted variable. Over \(\Lambda\) the inclusions on monomial
forms are injective, and every cycle and every primitive uses
finitely many variables. The same description of cohomology
follows. It matches the exterior basis on
\(\theta_i=d i(x_i)\otimes1\) of \(E_\Lambda^*\).
Degree zero now proves the final assertion.
\end{proof}

Write \(\widetilde C\) for the inverse in
\eqref{rct:eq-inverse}, also composed with the quotient from
cycles. The monomial representatives and their wedges split
the cycles as the direct sum of the boundaries and a copy of
\(E_\Lambda^*\). This proves the splitting on scan~171 with
the specified basis. The map back is independent of it. It is
the unique \(\Lambda\)-algebra map killing all \(d\eta\)
and sending \(b^{p-1}db\) to \(d i(b)\otimes1\), by the basis
calculation. Here \(\eta\) ranges over \emph{all} forms in the
kernel condition on scan~172. Restricting it to cycles would
give only \(\widetilde C(0)=0\).

Put \(\kappa(\omega)=\omega\otimes1\) under
\(E_\Lambda^*=\Omega^*_{B/A}\otimes_{B,F_B}\Lambda\).
Thus \(\kappa(b\omega)=b^p\kappa(\omega)\). For a unit \(v\),
\[
 \widetilde C(d\log v)
 = v^{-p}\big(d i(v)\otimes 1\big)=\kappa(d\log v).
\]
If the image of \(A\) is in \(B^p\), we can compute the
differentials over \(\mathbf F_p\). If moreover \(B\) is reduced,
Frobenius identifies \(B\) with \(\Lambda\), so the last rule
reads \(C(d\log v)=d\log v\) and \(C(b^p\omega)=bC(\omega)\)
in the absolute notation of scan~173.

\begin{example}[The role of the coefficient quotient]
\label{pc:ex-cartier-scope}
Under Cartier's assumptions \(k\subset K^p\) and a monomial
\(p\)-basis for the commutative \(k\)-algebra \(K\)
\citep[\S\S1, 3, Theorem~1, p.~426]{ConnCartier1957},
the untwisted \(\gamma\) is bijective precisely for reduced \(K\).
The field applications on pp.~427--428 satisfy this condition.
\end{example}
\begin{proof}\label{pc:ex-cartier-scope:proof}
In degree zero the map is \(K\to K^p\), so injectivity is
necessary. For reduced \(K\) we have just seen that it identifies
the coefficients of the two exterior bases. For
\(K=\mathbf F_2[\varepsilon]/(\varepsilon^2)\),
\(1,\varepsilon\) is a basis over \(K^2=\mathbf F_2\), yet
\(\gamma(\varepsilon)=0\). The quotient in
\eqref{rct:eq-inverse} kills the coefficient
\(i(\varepsilon)\) and retains the generator \(d i(\varepsilon)\),
which gives \([\varepsilon\,d\varepsilon]\) in \(H^1\).
\end{proof}

This same example tests the uncertain qualification on
scan~173. The structure map to the reduced point is of finite
presentation and universally open, even finite free. The twist
is still the double point
\citep[Counterexample~3.11, p.~87]{IVIIA99}.

\subsection{Local bases on the two schemes}
\label{rct:sub-global}

Write \(X'=X^{(p/S)}\) and \(F=F_{X/S}:X\to X'\). On an
affine chart every \(z\in B'\) satisfies \(z^p=i(F(z))\).
The kernel is therefore nil, and
\(\operatorname{Spec}B\to\operatorname{Spec}\Lambda\) is integral,
surjective and radicial since \(B^p\subset\Lambda\subset B\).
Thus the three spaces have the same topology
\citep[Lemma~33.36.6, Tag 0CCB]{Stacks}. Inverting \(b\in B\) amounts
to inverting \(b^p\) in \(\Lambda\). The complexes pushed to
\(X'\) have linear differential there and localize at these
elements. The formula for \(C^{-1}\) commutes with every square
of algebras by substitution, also when both base and total
space change. So \eqref{rct:eq-inverse} glues to a map to
\(\mathcal H^*(F_*\Omega^\bullet_{X/S})\), natural as on
scans~173--174. Its inverse is natural wherever defined.
No commutation of cohomology with nonflat base change is being
asserted.

Here are two ways to obtain the bases needed below.

\begin{lemma}\label{rct:lem-base}
If \(B\) is of finite type over \(\Lambda\), local freeness of
\(\Omega^1_{B/A}\) is equivalent to local existence of a
relative \(p\)-basis. The rank equals the size of that basis.
If \(X/S\) is smooth of pure relative dimension \(n\), then
\(\mathcal O_{X'}=\Lambda\) and \(F\) is finite locally free
of rank \(p^n\).
\end{lemma}
\begin{proof}
The first assertion is the differential criterion on scans
178 and~182. See Grothendieck and Dieudonn\'e
\citep[0\textsubscript{IV}, 21.1.5--7, 21.2.5, pp.~155--156, 158]{IVEGA108}
and \citep[Lemma~12.1, p.~392]{IVIIA99}. Here is the argument
without a Noetherian assumption. Choose a basis of exact
differentials \(dx_1,\ldots,dx_n\) by choosing among the
generators on a fiber and inverting a determinant locally.
Put \(C=\Lambda[x_1,\ldots,x_n]\). Then \(B/C\) is finite
and \(\Omega^1_{B/C}=0\). In \(B\otimes_C B\) the diagonal
ideal \(J\) is generated by finitely many differences with
\(p\)-th power zero. Hence \(J=J^2\) forces \(J=0\).
On any residue field of \(C\) the fiber algebra thus has
dimension equal to its square. It is generated as a vector
space by the unit, so \(C\to B\) is onto by Nakayama.
In a dependence among the bounded monomials apply the
coordinate derivations with a componentwise maximal multi-index
\(\alpha\) of the relation. Only the corresponding coefficient
times the unit \(\alpha!\) remains. This proves independence.
The converse follows from the presentation above. In particular
the rank \(p-1\) for \(B/\Lambda\) on scan~182 is over
\(\Lambda\). Already the quotient of \(k[x]\) by the subspace
\(k[x^p]\) has infinite dimension over \(k\).

For smooth \(X/S\) choose an open chart \'etale over
\(\mathbb A^n_S\). Its relative Frobenius square is cartesian,
because relative Frobenius of an \'etale map is an isomorphism
\citep[Tags 0EBS and 0FW2]{Stacks}. On affine space \(F\)
is substitution of the \(p\)-th powers, free on the bounded
monomials. The assertion follows by base change. This proves
the flatness needed on scan~178 even over a nonreduced base.
\end{proof}

\section{Cartier descent and logarithmic derivatives}
\label{rct:sec-descent}

The argument of Cartier for fields
\citep[Theorems~2--3, p.~427]{ConnCartier1957}
uses the algebra of all endomorphisms over the constants.
Seshadri proves a local logarithmic criterion by conjugating
that algebra \citep[\S2, Theorem~1, pp.~6-08--6-10]{IVSesh108}.
For smooth schemes the same matrix algebra occurs on the zero
section of the cotangent bundle
\citep[discussion after Theorem~2.1, p.~26]{IVOV108}.
For an infinite basis two finiteness arguments in this account
break down. Neither is needed to reconstruct the module.

\subsection{The power operation with arbitrarily many coordinates}
\label{rct:sub-power}

Work on a chart with a relative \(p\)-basis \((x_i)\). By a
connection on a \(B\)-module \(M\) we mean an \(A\)-linear map
\(\nabla:M\to M\otimes_B\Omega^1_{B/A}\) satisfying Leibniz.
Write \(\partial_i(x_j)=\delta_{ij}\), \(T_i=\nabla_{\partial_i}\).
The \(T_i\) commute precisely for flat connections, and
\(\partial_i^p=0\). For any section \(m\), only finitely many
\(T_i m\) are nonzero. This last assertion is part of using
actual one-forms.

\begin{theorem}\label{rct:thm-descent}
For a flat connection there is an intrinsic \(B\)-linear map
\begin{equation}\label{rct:eq-K}
 K_\nabla:M\longrightarrow M\otimes_B F_B^*\Omega^1_{B/A},
 \qquad m\longmapsto\sum_i T_i^p m\otimes (dx_i)^{[p]} ,
\end{equation}
where \(\alpha^{[p]}=1\otimes\alpha\) in the Frobenius pullback.
Its contraction against \(D\) by
\((db)^{[p]}\mapsto D(b)^p\) equals
\(\psi_\nabla(D)=\nabla_D^p-\nabla_{D^p}\).
It vanishes exactly when \(M\) comes from a \(\Lambda\)-module
with its canonical connection. More precisely, extension of
scalars and taking horizontal sections give inverse equivalences
\[
 \{\Lambda\text{-modules}\}
 \ \simeq\
 \{\text{flat connections over }B/A\text{ with }K_\nabla=0\}.
\]
\end{theorem}

For finite bases compare
\citep[Theorems~3.14 and~3.16--3.18, pp.~90--94]{IVIIA99}.
The question about rank in the margins of scan~175 returns
on scan~209. The tensor belongs in the Frobenius pullback
as on scans~215 and~217. It is the pullback of
\(E_\Lambda^1\) along \(\Lambda\to B\). The ordinary tensor
\((dx+dy)^{\otimes p}\) contains mixed words, so replacing
\([p]\) by that power would lose additivity.
Compare \citep[SA03-829--830, P93-10, P93-12]{IVDossier93}
and the comments of Claude Opus~5.5 on the question after item~3. For a finite
projective \(M\), \eqref{rct:eq-K} amounts to a section of
\(\operatorname{End}(M)\otimes F_B^*\Omega^1_{B/A}\).

\begin{proof}
Leibniz in degree \(p\) gives \(B\)-linearity of \(T_i^p\).
We prove the contraction formula at once for any pullback
\(h:B\to R\) of \(A\)-algebras, with \(D\) an \(A\)-derivation
of \(R\). On \(1\otimes m\) the pulled-back connection in the
direction \(D\) gives \(\sum_i D(hx_i)\otimes T_i m\).
Iterating \(p\) times gives one term for each partition of
\(\{1,\ldots,p\}\) into blocks \(U\) carrying indices \(i_U\),
\[
 \prod_U D^{|U|}(h x_{i_U})\ \otimes\
       \left(\prod_U T_{i_U}\right)m .
\]
Indeed a new letter either joins the block whose coefficient
is differentiated or starts a singleton. Commutation makes
the order immaterial and restricts every index to the finite
support on \(m\). The cyclic permutation of the letters cancels
all orbits of size \(p\). The only invariant partitions are
the single block and the singleton partition, the latter with
one common index. Thus
\begin{equation}\label{rct:eq-chain}
 \psi_{h^*\nabla}(D)(1\otimes m)
       =\sum_i D(hx_i)^p\otimes T_i^p m .
\end{equation}
The single block supplied exactly \(\nabla_{D^p}\) on the
pullback. For \(h=1\) this gives the formula and proves
independence of coordinates since the \(\partial_i\) detect
every coefficient. It proves functoriality into any other
chart with a basis by the same test. Compare the restricted
Lie calculation in \citep[Proposition~5.2, pp.~191--194]{ConnKatz1970}.

For descent let all \(T_i^p\) vanish. Katz's Taylor projector
\citep[Theorem~5.1, (5.1.2), p.~191]{ConnKatz1970} has a
sectionwise interpretation. Put
\[
 P_i=\sum_{j=0}^{p-1}(-x_i)^j T_i^j/j!,\qquad
 Pm=\prod_{i\in J}P_i m,\quad J\supset\{i:T_i m\ne0\}
 \quad(J\text{ finite}).
\]
Since \([T_i,x_j]=\delta_{ij}\), distinct factors commute,
\(T_iP_i=0\) by cancellation, and enlarging \(J\) makes
no difference. Taking a common \(J\) proves additivity.
The result is a \(\Lambda\)-linear projection onto
\(N=M^\nabla\). Now
\[
 m=\sum_{\alpha}\frac{x^\alpha}{\alpha!}P(T^\alpha m)
\]
over bounded multi-indices supported on \(J\). In one variable
the coefficient of \(x^r T^r\) on expanding is
\(\sum_{j=0}^r(-1)^j/(j!(r-j)!)\) for \(r<p\), and higher
powers vanish. Taking products proves the formula.
On \(x^\beta n\), \(n\in N\), the operator \(PT^\alpha\)
gives \(\alpha! n\) for \(\alpha=\beta\) and zero otherwise
by the same binomial cancellation. Thus multiplication
\(B\otimes_\Lambda N\to M\) is bijective and respects
connections. Conversely on \(B\otimes_\Lambda N\) with
connection \(d\otimes1\) the monomial expansion gives precisely
\(1\otimes N\) as horizontal sections. Both maps are natural.
\end{proof}

\paragraph{What remains finite.}\label{rct:par-operators}
The presentation on scan~175 holds for the algebra generated
over \(\Lambda\) by multiplication and the coordinate derivatives.
Order a word using \([\partial_i,x_j]=\delta_{ij}\), commutation
within each family, \(x_i^p\in\Lambda\) with its prescribed value,
and \(\partial_i^p=0\). The normal forms
\(\sum b_\alpha\partial^\alpha\) are independent. Evaluating
successively on \(x^\beta\) by total degree isolates
\(\beta! b_\beta\) after the lower terms. For finitely many
variables this triangular system realizes every
\(\Lambda\)-endomorphism, as in
\citep[pp.~6-08--6-09]{IVSesh108}.

Two examples from \citep[\S3.4.3, pp.~94--95]{IVIIA99}
explain the use of sections above. On a polynomial ring with
infinitely many variables any finite expression in the operators
commutes with multiplication by an unused variable. The projection
onto the coefficient of \(1\) does not. And on
\(\bigoplus_i B e_i\) with \(\nabla e_i=e_i\otimes dx_i\), the
\(T_j^p\) are the projections onto the individual summands.
Their family does not give a single element of the ordinary
tensor product of the endomorphism module with the direct sum of
the differential lines. It gives precisely a map of the form
\eqref{rct:eq-K}. This distinction is needed for the operator
claim in \citep[CL-SA03-851]{IVDossier93}.

\paragraph{Which base gives the trivialization?}\label{rct:par-bases}
The horizontal modules glue on the common space of
\S\ref{rct:sub-global}, since taking kernels commutes with
localization at constants. Descent on scans~176, 189 and~209
is to the scheme \(X_0=(X',\Lambda)\), and is an equivalence
for quasi-coherent modules on both sides. Over an imperfect
field \(k\), even \(B=k[t]\) has
\(\Lambda=k[t^p]\ne k^p[t^p]=B^p\).
For a finite locally free module, faithful flatness of \(B\)
over \(\Lambda\) descends finite projectivity
\citep[Proposition~10.83.3, Tag 058S]{Stacks}. Local bases
downstairs give horizontal frames upstairs. For smooth \(X/S\),
an \'etale local horizontal frame also suffices, by the
\'etale identification of differentials, \eqref{rct:eq-chain}
and faithful flatness.

In the language of scan~189, also used by Claude Opus~5.5, being locally pulled back from
\(S\) has a stronger meaning for general modules. On
\(k[t]\), \(M=k[t]/(t^p)\) with the ordinary differential
descends to \(k[t^p]/(t^p)\). On an \'etale neighborhood of
the origin \(t^p\) remains a nonzerodivisor, and this nonzero
module is killed by it. It cannot be the pullback of a vector
space on the point \citep[Proposition~3.35 and Counterexample~3.36,
pp.~105--106]{IVIIA99}. We shall return to this particular
module after a change of ring.

\subsection{Recognizing a logarithmic derivative}
\label{rct:sub-log}

A line bundle with a reference connection \(\nabla_0\) has all
connections \(\nabla_0+\omega\), with curvature changed by
\(d\omega\). In higher rank the change for an endomorphism-valued
one-form is \(d_{\nabla_0}\omega+\omega\wedge\omega\) by
squaring. This specifies the convention for the bracket on
scan~175. The graded commutator of \(\omega\) with itself is
\(2\omega\wedge\omega\), so use the wedge expression also in
characteristic two.

For a flat connection of any rank and a \emph{scalar} closed
one-form, the change in \(p\)-curvature is scalar. Cartier
\citep[Lemma~4, (35)--(36), p.~201]{IVCart58}
computes it for a field. In the notation of Seshadri's
expos\'e cited on scan~176
\citep[Propositions~3--4 and corollary, pp.~6-05--6-06]{IVSesh108},
the calculation for any \(D\) gives
\begin{equation}\label{rct:eq-line}
 \psi_{\nabla_0+\omega}(D)-\psi_{\nabla_0}(D)
  =\big(\omega(D)^p+D^{p-1}(\omega(D))-\omega(D^p)\big)
      \operatorname{id}.
\end{equation}
Indeed, for \(T=\nabla_{0,D}\) and \(c=\omega(D)\),
\([T,c]=D(c)\). In expanding \((T+c)^p\) on a section, each
position either acts on the section by \(T\), or belongs to
a block contributing \(D^{|U|-1}c\). This follows by the same
product rule as in \eqref{rct:eq-chain}, with the positions
acting on the section distinguished. Cyclic permutation leaves
\(T^p,c^p,D^{p-1}c\). Subtracting the two operators for \(D^p\)
gives the last term. For instance \(D=t\partial_t\) satisfies
\(D^p=D\), and for \(d\log t\) that term cancels the first.

In the basis \(\omega=\sum c_i\,dx_i\), closure gives
\(\partial_j c_i=\partial_i c_j\). Therefore
\(\partial_i^{p-1}c_i\) is killed by every \(\partial_j\).
It belongs to \(\Lambda\), and
\[
 \widetilde C\omega=-\sum_i \partial_i^{p-1}c_i\,\theta_i .
\]
Indeed the formula kills exact forms and gives \(\theta_j\)
on \(x_j^{p-1}dx_j\) since \((p-1)!=-1\).
Thus the change in \eqref{rct:eq-K} is the scalar
\(\kappa(\omega)-\widetilde C\omega\) extended to \(B\),
as in the margins of scan~175 and the calculation on
scans~215 and~217. It is additive. On multiplication of the
form by \(\lambda\in\Lambda\) its two terms scale by
\(\lambda^p\) and \(\lambda\), respectively.
This gives the map on trivial lines in (3.3) of scan~209.
On flat line bundles with connection its counterpart has
kernel \(P^{cip}\) in (3.1) of scan~208, with connection
understood up to isomorphism and the same sheafification as
there. After a change of base the test uses the new relative
differentials and Frobenius. In the smooth case the associated
sheaf of line bundles with zero \(K\) is therefore the relative
Picard sheaf of \(X'\), since the equivalence preserves tensor
products and carries lines from the base to lines from the base.
Compare the reading by Claude Opus~5.5 of item~3.

\begin{corollary}\label{rct:cor-log}
With local relative \(p\)-bases of arbitrary cardinality,
the Zariski sheaf \(\nu\) of closed one-forms satisfying
\(\widetilde C\omega=\kappa(\omega)\) fits into
\[
 1\longrightarrow\Lambda^\times\longrightarrow
 \mathcal O_X^\times\xrightarrow{d\log}\nu\longrightarrow0
\]
on the common space. The obstruction to a single global unit is
\begin{equation}\label{rct:eq-pic}
 \Gamma(X,\nu)/d\log\Gamma(X,\mathcal O_X^\times)
 \simeq \ker\big(\operatorname{Pic}(X_0)\to
                    \operatorname{Pic}(X)\big).
\end{equation}
\end{corollary}
\begin{proof}
The kernel follows from degree zero of \eqref{rct:eq-inverse}
and \(v^{-1}=v^{p-1}/v^p\) for units. For surjectivity,
\(d+\omega\) is flat with \(K=0\). By descent a local
horizontal generator \(u\) exists and
\(\omega=d\log(u^{-1})\). This is the inversion in
Cartier's proof \citep[Proposition~7, pp.~201--202]{IVCart58},
important for the plus sign on scan~177. The converse was
proved on units above. Taking cohomology gives
\eqref{rct:eq-pic}.
\end{proof}

Compare \citep[Corollary~3.22 and Theorem~3.28,
pp.~97, 100]{IVIIA99}. For smooth proper geometrically connected
\(X\) over a perfect field \(k\), the first arrow is identified
with taking \(p\)-th powers, and every global unit lies in
\(k^\times=k^{\times p}\). Thus \(\Gamma(X,\nu)\) gives precisely
\(\operatorname{Pic}(X)[p]\). The formula with the kernel keeps
track of what survives without these hypotheses.

\section{When vector fields miss the obstruction to descent}
\label{rct:sec-limit}

The margin of scan~173 proposes defining Cartier wherever the
cohomology comparison is invertible, even without local bases.
Does the test on vector fields on scan~175 then still suffice
for descent? We first give a class where one can transport
the \emph{map} \(K_\nabla\) itself. Then we compute exactly
what can disappear on evaluating it. The example uses only
successive prime-to-\(p\) roots of the coordinate on a line.

\subsection{Passing the power operation to a limit}
\label{rct:sub-limit}

For the cohomology question there is a standard answer for
filtered colimits of smooth algebras. See Kelly and Morrow
\citep[\S2, p.~3 of the authors' text]{IVKM108} over
\(\mathbf F_p\) and Bouis
\citep[Definition~2.5 and Examples~2.7(1)--(2), p.~6
of the author's text]{IVBouis108} over a general base.
The inverse Cartier map commutes with filtered colimits.
We need the corresponding argument with coefficients in a
module, where taking the dual of the differentials would
interrupt the passage to the limit.

\begin{theorem}\label{rct:thm-limit}
Let \(B\) be a filtered colimit of finitely presented
\(A\)-algebras \(B_\lambda\) each admitting relative \(p\)-bases
locally. Put \(\Lambda=A[B^p]\).
Then \eqref{rct:eq-inverse} is an isomorphism.
For a finitely presented \(B\)-module \(M\) with flat connection
there is a canonical map \(K_\nabla\) as in
\eqref{rct:eq-K}, compatible with pullbacks between such algebras.
Its evaluation on vector fields is \(\psi_\nabla\).
The equivalence of Theorem~\ref{rct:thm-descent} holds on
finitely presented modules with the condition \(K_\nabla=0\).
For a filtered colimit of smooth algebras \(\Lambda=B'\).
\end{theorem}

\begin{proof}\label{rct:proof-limit}
The images \(\Lambda_\lambda=A[B_\lambda^p]\) have colimit
\(\Lambda\) by exactness. Differentials, exterior powers,
Frobenius pullback and the two sides of \eqref{rct:eq-inverse}
commute with these colimits, by the generators and relations
for differentials and the same exactness. This proves the
cohomology assertion. The inclusions
\(\Lambda_\lambda\subset B_\lambda\) are flat by the local
bases, hence so is their colimit
\citep[Lemma~10.39.6, Tag 05UU]{Stacks}. Surjectivity on
spectra gives faithful flatness. In the smooth case injectivity
of \(F\) passes to the limit by Lemma~\ref{rct:lem-base}.

Choose a finite presentation for \(M\). Its matrix, the values
of the connection on its generators and the requirement that
the differentiated relations vanish all descend to a common
stage. Indeed each value is a finite sum of tensors, and
equality of two such expressions in the colimit holds at some
later stage. The curvature is linear, so its vanishing is
again finitely many equalities. This is the finite presentation
argument of \citep[Lemma~10.127.6, Tag 05N7]{Stacks}, applied
also to the differentials. Thus we obtain a flat model.
Maps, isomorphisms and horizontality of maps descend in
the same way.

Take \(K\) of the model and extend its values, using the
natural map to \(F_B^*\Omega^1_{B/A}\).
By \eqref{rct:eq-chain} the result agrees at any later stage.
In comparing two presentations of the algebra, any given stage
maps over \(B\) to some stage of the other system by finite
presentation. Comparing the module models there, after further
enlargement, proves independence. The same argument with a
map of limits proves compatibility with pullback.
Formula~\eqref{rct:eq-chain} applies even to a vector field on
the limit which does not come from a stage.

If \(K_\nabla=0\), its values on the finitely many generators
vanish at some stage. There Theorem~\ref{rct:thm-descent} gives
a module over \(\Lambda_\lambda\), finitely presented by
faithful flatness \citep[Lemma~10.83.2, Tag 03C4]{Stacks}.
Extend it to \(\Lambda\). Conversely, a finitely presented
\(\Lambda\)-module has a model over some \(\Lambda_\lambda\).
Its canonical pullback has \(K=0\) at every subsequent stage.
Taking the kernel of the connection commutes with the filtered
colimit, recovering the original module. This also proves full
faithfulness.
\end{proof}

\subsection{A torsion module on a tower of affine lines}
\label{rct:sub-tower}

Take any field \(k\) of characteristic \(p\), an integer
\(\ell>1\) prime to \(p\), and set
\[
 G=\mathbf Z[1/\ell],\quad x_n=t^{1/\ell^n},\qquad
 R=\bigcup_{n\ge0} k[x_n]_{(x_n)},\quad x_n=x_{n+1}^{\ell}.
\]
This is a valuation ring with value group \(G\). A nonzero
element is \(t^q\) times a unit for a unique \(q\ge0\), as
one sees in any sufficiently large member of the union.
Write \(\mathfrak m\) for the ideal of positive value. The ring
is a filtered colimit of smooth \(k\)-algebras by taking finite
localizations in the displayed system. Its ring of constants
is \(\Lambda=k[R^p]=\bigcup_n k[x_n^p]_{(x_n^p)}\).

Use \(e=d\log t\) in the fraction field. In the following
identifications \(e\) denotes a direction, and is not itself a
regular differential.
\begin{equation}\label{rct:eq-m}
 \Omega^1_{R/k}=\mathfrak m e,\quad
 d(t^q)=\bar q\,t^q e,\quad
 F_R^*\Omega^1_{R/k}=\mathfrak m e',\quad
 (a e)^{[p]}=a^p e'.
\end{equation}
Here \(\bar q\) denotes reduction in \(\mathbf F_p\).
Indeed \(dx_n=\ell^{-n}x_n e\). The free lines at the successive
stages embed in the fraction field and have this union.
For the Frobenius pullback take the same union with \(x_n^p\)
in place of \(x_n\). In particular
\(\mathfrak m^2=\mathfrak m\), so the nonzero differential
module has zero fiber at the origin. There is no local
\(p\)-basis there.

Every \(R\)-linear map \(\mathfrak m\to R\) is multiplication
by an element of \(R\). It is multiplication by a fraction
after localization, and a negative valuation is excluded by
the arbitrarily small positive values. Hence all \(k\)-derivations
are multiples of \(D\), where \(D(t^q)=\bar q\,t^q\).
We have \(D^p=D\), and \(\ker D=\Lambda\) by calculation at
each stage. Contraction of either line in \eqref{rct:eq-m}
with \(D\) is the inclusion of \(\mathfrak m\) in \(R\).

\begin{example}\label{rct:ex-tau}
Extend the module of \S\ref{rct:par-bases} to
\(M=R/(t^p)\). Compare \(d\) with
\[
 \nabla=d+t^{p-1}dt=d+t^p e .
\]
Both are flat, since \(\Omega^2_{R/k}=0\) by the union of
lines. The added coefficient belongs to
\(\mathfrak m/t^p\mathfrak m\). It is nonzero there, but
disappears on contraction with every vector field. This holds
also as a sheaf assertion, since \(M\) vanishes off the closed
point. On \(k[t]\), \eqref{rct:eq-line} gives the coefficient
\(t^{p(p-1)}-1\) of \((dt)^{[p]}\), which acts by \(-1\)
on the quotient. Thus \(K_\nabla(1)=-t^p e'\ne0\) on the
tower and \(\nabla\) does not descend. The unmodified \(d\)
still descends.
\end{example}

\begin{figure}[htbp]
\centering
\(\displaystyle
\begin{array}{c@{\qquad}c@{\quad}c@{\quad}c}
   & 0<q<p & q=p & q>p \\[2pt]
 \mathfrak m/t^p\mathfrak m & t^q e' & \boxed{t^p e'} & 0\\
 \text{evaluation at }D & \downarrow & \downarrow & \downarrow\\
 R/(t^p) & t^q & 0 & 0
\end{array}\)
\caption{The endpoint lost on evaluation. The exponents run
through \(G\). Multiplying \(t^p\) by \(\mathfrak m\) removes
only exponents strictly above \(p\). The missing endpoint
is the entire obstruction in Example~\ref{rct:ex-tau}.}
\label{rct:fig-endpoint}
\end{figure}

\subsection{The exact obstruction on the tower}
\label{rct:sub-defect}

On a smooth curve Osserman studies a related question for
vector bundles with a rational connection. In the logarithmic
case with zero \(p\)-curvature the kernel map admits a formal
diagonal form at each pole. Its exponents in \([0,p-1]\) determine
the eigenvalues of the residue
\citep[Corollaries~2.9--2.11, pp.~5--6]{IVOss108}.
Here we use ordinary K\"ahler differentials, allow torsion
and have no uniformizer. We shall diagonalize a presentation of
the module. One further linear map will account for all the
information lost in contracting the connection.

\begin{theorem}\label{rct:thm-defect}
Over the ring \(R\) of \S\ref{rct:sub-tower}, let \(M\) be
finitely presented with a connection such that
\(\psi_\nabla(D)=0\). Put
\[
 V=M/\mathfrak m M,\qquad
 W=\ker(M\otimes_R\mathfrak m\longrightarrow M)
     =\operatorname{Tor}_1^R(M,k).
\]
For \(v\in V\) choose a lift \(u\) killed by
\(L=\nabla_D\). The formula \(\nabla u=T(v)e\) defines a
canonical \(k\)-linear map \(T:V\to W\) for the chosen \(t\).
Then
\begin{equation}\label{rct:eq-defect}
 \begin{gathered}
 K_\nabla(m)=-T(\bar m)e',\\
 0\longrightarrow R\otimes_\Lambda M^\nabla
 \xrightarrow{\ \mathrm{mult}\ } M
 \xrightarrow{\ m\mapsto T(\bar m)\ }
 \operatorname{im} T\longrightarrow0 .
 \end{gathered}
\end{equation}
In particular the cokernel has dimension \(\operatorname{rank}_k T\)
over the residue field. Every vector field has zero
\(p\)-curvature, and \((K_\nabla\otimes1)K_\nabla=0\).

More explicitly, there are generators \(u_i\) giving
\begin{equation}\label{rct:eq-normal}
 M=\bigoplus_i (R/(t^{a_i}))u_i,\qquad
 \nabla u_i=\sum_{j:\,a_j<\infty}
           c_{ji}\,u_j\otimes t^{a_j} e ,
 \qquad c_{ji}\in k ,
\end{equation}
where \(a_i\in pG_{>0}\) or \(a_i=\infty\), with
\((t^\infty)=0\). Every such matrix occurs. Its entries are
the coordinates of \(T\) on the indicated generators and relations.
\end{theorem}

\begin{proof}\label{rct:proof-defect}
The equality defining \(W\) comes from tensoring
\(0\to\mathfrak m\to R\to k\to0\) with \(M\). In particular
\(\mathfrak m W=0\). The symbol \(we\) for \(w\in W\) uses the
isomorphism \(\mathfrak m\to\Omega^1\) in \eqref{rct:eq-m} on
the second tensor factor.

\emph{Lifting the generators.}
Since \(D^p=D\), the hypothesis gives \(L^p=L\).
The polynomial \(X^p-X\) splits with simple roots in
\(\mathbf F_p\). Thus \(L\) decomposes the \(k\)-space \(M\)
into eigenspaces, and \(1-L^{p-1}\) projects onto \(\ker L\).
Contraction takes values in \(\mathfrak m M\), so this
projection induces the identity on \(V\). Apply it to lifts
of a basis of \(V\). By Nakayama the resulting \(u_i\)
generate \(M\). On the free module mapping onto \(M\) by this
choice, \(L\) is induced by componentwise \(D\).

\emph{Making the relations diagonal.}
The kernel is finitely generated and stable under \(D\).
Replace a finite list of generators of the kernel by all their
eigencomponents, using the polynomial projectors for \(D\).
Each column of the relation matrix now consists of entries of
one weight, meaning a single eigenvalue. Choose a nonzero entry
of least value and move it to the upper left. It divides every
entry. The ratios used to clear its column have weight zero
by the quotient rule, hence belong to \(\Lambda\). These row
operations preserve the condition \(Lu_i=0\).
To clear its row use column operations over \(R\). Each
multiplier has weight the difference of the two column weights,
so each resulting column still has a single weight. Induction
and removal of unit factors give the direct sum in
\eqref{rct:eq-normal}. Minimality excludes unit relations.
The ordered list of exponents is intrinsic. The ideals of
minors of the presentation give the products of the successive
smallest powers, up to the number of nonzero diagonal entries
\citep[Lemma~15.8.2, Tag 07Z8]{Stacks}.

\emph{Differentiating a relation.}
Project the derivative of \(t^{a_i}u_i=0\) onto its own
summand. The term \(t^{a_i}\nabla u_i\) vanishes there, leaving
\(\bar a_i t^{a_i}=0\) in
\(\mathfrak m/t^{a_i}\mathfrak m\). The class of \(t^{a_i}\)
is nonzero, so \(a_i\in pG\). On this summand the kernel
of contraction is the \(k\)-line spanned by
\(w_i=u_i\otimes t^{a_i}\). A free summand contributes zero.
Since \(Lu_i=0\), this gives precisely the displayed connection
matrix. Conversely these formulas respect the relations because
\(d(t^{a_i})=0\) and \(\mathfrak m W=0\). Flatness is automatic,
and contraction with \(D\) gives the componentwise operator \(D\).

\emph{Independence and descent.}
Let \(N=\ker L\), \(\mathfrak n=\mathfrak m\cap\Lambda\).
Applying \(1-D^{p-1}\) to coefficients shows that the \(u_i\)
generate \(N\) over \(\Lambda\). For each finite exponent
\((t^{a_i})R\cap\Lambda=(t^{a_i})\Lambda\), by division by
the constant \(t^{a_i}\). Hence \(R\otimes_\Lambda N=M\) and
\(N/\mathfrak nN=V\). The restriction of \(\nabla\) to \(N\)
is \(\Lambda\)-linear with values in \(We\), so it factors
through \(V\). This proves independence of the lift. The
kernel in \(N\) is \(M^\nabla\). Tensor this kernel sequence
with the flat \(\Lambda\)-algebra \(R\) of
Theorem~\ref{rct:thm-limit}. Since \(\mathfrak n R=\mathfrak m\)
by the arbitrarily small positive values in \(pG\), tensoring
leaves \(\operatorname{im} T\) unchanged, giving the sequence
in \eqref{rct:eq-defect}.

\emph{Identifying the power operation.}
Choose \(n\) large enough that \(b_j=\ell^n a_j\) is a positive
multiple of \(p\) for every finite \(a_j\). With \(x=x_n\)
we have a model over \(k[x]\) with relations \(x^{b_j}u_j=0\)
and connection operator \(\partial_x+U\), where
\[
 U_{ji}=\ell^n c_{ji}x^{b_j-1}
 \quad(a_j<\infty),\qquad U_{ji}=0
 \quad(a_j=\infty).
\]
Indeed \(dx=\ell^{-n}x e\). In
\((\partial_x+U)^p u_i\) a term in row \(j\) involving at
least two factors of \(U\) starts with total exponent at least
\(b_j-1+p-1\) before differentiation. There are at most
\(p-2\) differentiations, so the term is zero modulo \(x^{b_j}\).
The only surviving word can be \(\partial_x^{p-1}U\), which
gives \(-\ell^n c_{ji}x^{b_j-p}\) in row \(j\). Multiplying by
\((dx)^{[p]}=\ell^{-n}x^p e'\) in the limit proves the first
formula of \eqref{rct:eq-defect}. Every contraction kills \(We'\),
as claimed. Finally
\(W\otimes_R\mathfrak m=W\otimes_k(\mathfrak m/\mathfrak m^2)=0\)
proves the assertion about the second iterate.
\end{proof}

\paragraph{Which matrices give the same connection?}
\label{rct:par-iso}
Order the exponents increasingly, with the free summands last,
and group equal exponents into blocks. For the same list, two
matrices \(C,C'\) give isomorphic connections precisely when
\begin{equation}\label{rct:eq-iso}
 C'P=QC ,
\end{equation}
where \(P\) on \(V\) is invertible block upper triangular,
\(Q\) on \(W\) is invertible block lower triangular, and the
diagonal blocks agree at every finite exponent.

Indeed a connection isomorphism preserves \(L\), hence has a
matrix \(B=(b_{ji})\) with entries in \(\Lambda\) by the
description of \(N\). From a torsion summand to a free summand
the entry is zero. Between finite exponents it must satisfy
\(v(b_{ji})\ge\max(0,a_j-a_i)\), with \(v(0)=\infty\).
On \(V\) we get the residues of \(B\). On \(W\), applying
\(B\otimes1\) to \(w_i\) gives instead the residues of
\(t^{a_i-a_j} b_{ji}\) in the finite rows. This proves the
triangularity and the common diagonal condition. Since the
entries are constants, compatibility with \(\nabla\) is
exactly \eqref{rct:eq-iso}.

Conversely lift the diagonal and upper blocks by the entries
of \(P\) in \(k\), and the strictly lower finite blocks by
\(t^{a_j-a_i}Q_{ji}\). These are constants and induce precisely
the two prescribed matrices. The resulting matrices on the free
generators and on the free relation modules reduce to \(P\)
and \(Q\), respectively. Both are invertible over the local
ring, so they give an isomorphism on the cokernels.

For a single finite exponent repeated \(r\) times the problem
is therefore ordinary similarity of \(r\times r\) matrices over
\(k\). Already on \(R/(t^p)\) each scalar gives a different
class and only zero descends. For two distinct finite exponents
the independent upper and lower operations matter. Over
\(\mathbf F_2\), for instance, there are six classes for
\((2,2)\) and seven for \((2,4)\). Indeed each nonidentity pair
fixes four matrices. In the first case these form the
two-dimensional centralizer of a nonscalar matrix (use a
cyclic vector). In the second, a single nontrivial operation
forces one row or column to vanish, and two give conjugate
nonidentity unipotents with a two-dimensional space of
intertwiners. Averaging the fixed point counts gives
\((16+5\cdot4)/6\) and \((16+3\cdot4)/4\).
These cases can also be checked before passing to the limit by enumerating the
module automorphisms over \(\mathbf F_2[t]\) and testing the
connection equation on the generators
(\path{code/verify_cartier_descent.py}). The computation uses
the particular polynomial models in the proof. The argument
with \(P\) and \(Q\) explains why the counts persist on the
tower.
\section{Why Cartier preserves a residue}
\label{ctr:sec}

Let \(x\) be a local parameter on a smooth curve in characteristic
\(p\). The ordinary trace of relative Frobenius on functions
vanishes. Yet the differential \(dx/x\) goes over to
\(dx'/x'\), with its residue intact. Which trace accounts for
this? On the last lines of scan~178 Grothendieck sets up two
finite schemes. The first display on the next sheet gives the
equality of their residues
\citep[scans~178--179, Theorem~3]{GrothCote93}.
The cover bears no date \citep[scan~168]{GrothCote93}.
Read across the two sheets as in \citep[P9]{IVKThree104}
and \citep[scan~179]{IVKFour109}.

The distinction between the two traces is made in
\citep[SA03-832, MP-SA03-145]{IVDossier93} and
\citep[SA03-R93-16]{IVOpus99}. For the full account, including
the applications to curves, see Book~II.A
\citep[Chapter~12, especially Theorem~12.2 and Proposition~12.3,
pp.~392--394]{IVIIA99}. We follow its normalization. Here it is
useful to see how the ordered equations recover the trace itself.

\subsection{The coefficient that survives}
\label{ctr:sub-coeff}

Let \(X/S\) be smooth of pure relative dimension \(n\) in
characteristic \(p\). Keep \(F:X\to X'\) and \(i\) of
\S\ref{rct:sub-global}. Write \(\omega=\Omega^n_{X/S}\) and
\(\omega'=\Omega^n_{X'/S}\). In ordered \'etale coordinates
\(x_1,\ldots,x_n\), put \(x'_j=i(x_j)\) and abbreviate the
ordered wedges by \(dx,dx'\). By Lemma~\ref{rct:lem-base}
we have a unique expansion
\[
 h=\sum_{0\leq\alpha_j<p} F^\sharp(b_\alpha)x^\alpha,
 \qquad b_\alpha\in\mathcal O_{X'}.
\]
Write \(\rho=(p-1,\ldots,p-1)\). Then
\begin{equation}\label{ctr:eq-top}
 \widetilde C(h\,dx)=b_\rho\,dx',
 \qquad
 F_*\omega\xrightarrow{\ \sim\ }
 \mathcal H\!om_{\mathcal O_{X'}}(F_*\mathcal O_X,\omega'),
 \quad \eta\longmapsto (a\mapsto\widetilde C(a\eta)).
\end{equation}
Indeed, a monomial with \(\alpha_j<p-1\) has a primitive
in \(x_j\), and \eqref{rct:eq-inverse} gives the remaining
coefficient. The pairing matches each \(x^\alpha\) with
\(x^{\rho-\alpha}\). A carry in any exponent leaves at most
\(p-2\) in that position. In contrast, multiplication by a
nonconstant basis monomial has zero diagonal, and multiplication
by a scalar has trace \(p^n\) times the scalar.

Perfection alone would leave the normalization undetermined.
For the trace on forms, the calculation of
\citep[Lemma~50.19.5, Tag 0FW2]{Stacks} settles it in all
dimensions. Lift the polynomial map \(x'_j\mapsto x_j^p\)
to \(\mathbf Z\). On the torus in characteristic zero,
\(dx_j=p^{-1}x_j^{1-p}dx'_j\). Trace over the \(p^n\)
choices of roots kills a Laurent monomial unless each exponent
is divisible by \(p\). Thus among the basis terms \(x^\alpha dx\)
only \(x^\rho dx\) survives and the factor \(p^{-n}\) cancels
the degree. This computes the integral map since the target
over \(\mathbf Z\) embeds into its restriction to that torus.
The trace commutes with base change, including reduction modulo
\(p\) and passage to the \'etale charts
\citep[\S50.19, Proposition~50.19.3 and Lemma~50.19.5]{Stacks}.
Compare Deligne and Illusie in dimension \(p\)
\citep[proof of Corollary~2.3, p.~255]{IVDI109}.

For the comparison with duality use the residue convention in
which the residue of \(dx\) against \(x_1,\ldots,x_n\) is \(1\).
Over a noetherian base present the polynomial map by
\(u_j=T_j^p-x'_j\) in \(A[x',T]\). In the trace formula of
Nayak and Sastry
\citep[Propositions~9.1.10 and 9.2.11(iii)--(iv),
pp.~48--50, 54--58]{IVNS109}, the order is
\[
 du_1\wedge\cdots\wedge du_n\wedge h\,dT
       =(-1)^{n+n^2}h\,dT\wedge dx'=h\,dT\wedge dx'.
\]
The functional for these monic equations takes the coefficient
of \(T^\rho\). Indeed the divided differences have determinant
\(\prod_j\sum_{a=0}^{p-1}T_j^{p-1-a}U_j^a\), where \(U\)
denotes the second copy of \(T\). Applying that functional in
\(T\) to the determinant times \(T^\alpha\) gives \(U^\alpha\),
the dual basis identity. The cited local formula uses completion
at the image point. There is only one point above it and equality
descends by faithful flatness. This proves that evaluation at
\(1\) in \eqref{ctr:eq-top} gives the duality trace with the stated
sign. The finite free dual and the displayed basis calculation
extend from the polynomial model over \(\mathbf F_p\) by arbitrary
base change and \'etale localization.

\subsection{An ordered system of poles}
\label{ctr:sub-poles}

Suppose \(f_1,\ldots,f_n\) cut out a finite \(S\)-scheme
\(Z\) in \(X\). Then \(Z/S\) is finite locally free. In a
standard smooth chart with \(r\) relations and \(n+r\)
variables we have altogether \(n+r\) equations with quasi-finite
zero scheme. Clear the denominators that are units in the chart.
The proof of \citep[Lemma~49.12.2, Tag 0BWD]{Stacks}
gives flatness and Koszul regularity. Resolving first by the
\(r\) smooth presentation equations gives Koszul regularity
of the remaining sequence on \(X\). The morphism is of finite
presentation, so finite flat here gives finite locally free.
In dimension zero the sequence is empty and the given finite
scheme is \'etale.

For such equations write \([\eta/(f_1,\ldots,f_n)]\) for the
restriction of the top form tensored with the dual of the ordered
conormal determinant. Its residue is evaluation at \(1\) in the
finite dual over \(S\)
\citep[\S49.5 and Proposition~49.13.2]{Stacks}.
An invertible change of equations acts on the denominator
generator by the inverse determinant. For arbitrary base rings
one can use the same identification by finite presentation.
For the local formula pass to a henselian local base. The
finite algebra then splits into local factors, each contained in any
chart around its closed point. Remove the other factors by
shrinking the chart to a principal open. Such checks detect
equality by faithful flatness. The chart, its equations and the
isomorphism of their zero scheme with a finite locally free
scheme descend to a finitely generated \(\mathbf F_p\)-subalgebra
\citep[\S32.10]{Stacks}. The equations for a finite projective algebra
use only an idempotent matrix, its multiplication and its unit.
Any two such descriptions, including a change of chart,
can be compared over a common model, where the cited
proposition gives the same identification. This argument also
applies to the comparison on overlaps of the henselian charts,
so the identifications descend by flat descent. Both determinants and finite projective duals
then commute with scalar extension.

Put \(f'_j=i(f_j)\), so \(Z'=V(f'_1,\ldots,f'_n)\) is
the base change of \(Z\) by \(F_S\). Its inverse image
\(W\) under \(F\) is finite locally free over \(S\) as well.
Grothendieck's formula is
\begin{equation}\label{ctr:eq-res}
 \operatorname{Res}_{Z'/S}
 \left[\frac{\widetilde C\eta}{f'_1,\ldots,f'_n}\right]
 =
 \operatorname{Res}_{W/S}
 \left[\frac{\eta}{f_1^p,\ldots,f_n^p}\right].
\end{equation}
Indeed \(F^\sharp f'_j=f_j^p\). Flat pullback carries the
ordered Koszul resolution to that of \(W\). Applying the trace
to the numerator therefore acts on the top term by
\eqref{ctr:eq-top} and leaves the ordered dual generator in
place. For finite locally free algebras \(A\to D\to B\)
of the two successive maps, the adjunction
\[
 \operatorname{Hom}_D(B,\operatorname{Hom}_A(D,A))
 \simeq\operatorname{Hom}_A(B,A),\qquad
 \phi\longmapsto (b\mapsto\phi(b)(1))
\]
now gives the same value at \(1\) on both sides.

Conversely, residues of this kind after base change determine
the map. Work in a separated coordinate chart \(U\) and take
\(U\) itself as base. Use \(f_j=x_j-a_j\), where \(a_j\) is
the coordinate on the base copy. The diagonal is an open and
closed part of their zero scheme by \'etaleness and separatedness,
so we can restrict to it. On the twist we are taking the residue
against \(x'_j-a_j^p\), hence evaluating the coefficient of
\(dx'\) along \(F:U\to U'\). This determines the coefficient
since \(F\) is faithfully flat. The residue on the right extracts
the coefficient of \(\prod_j(x_j-a_j)^{p-1}\), which is precisely
\(F^\sharp b_\rho\). Indeed, modulo the \(f_j^p\) every
\(F^\sharp b_\alpha\) is constant along this thickened section,
and only \(x^\rho\) contributes. This is the sense in which
the two descriptions in the manuscript are equivalent.

On the formal line the same rule, with \(m\) allowed to be
negative, gives
\[
 \widetilde C\left(\sum_m a_m x^m\,dx\right)
   =\sum_j a_{pj+p-1}(x')^j\,dx'.
\]
The term \(j=-1\) has \(m=-1\). The coefficients here are in
the base ring. Over a perfect field, undoing the twist takes
their \(p\)-th roots, so
\((\operatorname{res} C\varpi)^p=\operatorname{res}\varpi\)
in the absolute convention. The short line introducing
\(\varpi\) on scan~179 admits several readings
\citep[scan~179, line~15]{IVKFour109}. On sheet~178 the reading \(\varpi=\eta/f^p\) by Claude Opus~5.5
gives exactly \(\widetilde C(\varpi)=(\widetilde C\eta)/f'\).
For \(\eta=x^{p-1}dx\) and \(f=x\), the residue with denominator
\(f^p\) is \(1\), whereas with \(f\) it is zero.

\paragraph{The index in the first remark on scan~179.}
\label{ctr:par-lower}
The degree-\(j\) Gysin map is specified by
\[
 \Theta^j(\eta)\wedge\zeta
   =\widetilde C(\eta\wedge F^*\zeta),
 \qquad \zeta\in\Omega^{n-j}_{X'/S}.
\]
It vanishes for \(j<n\), since \(F^*\) kills forms of positive
degree and the wedge pairing is perfect. For \(j=n\) it equals
\(\widetilde C\). Thus the exception for pullback is degree
zero and the exception for Gysin is degree \(n\). Our transcription and that of Claude Opus~5.5 both give
\(j\ne0\) in the final comparison
\citep[scan~179, remark~1]{GrothCote93}. For the comparison with Cartier on
closed forms the range of disagreement is \(0\le j<n\), as in \citep[CL-SA03-1002]{IVDossier93}. Claude Opus~5.5 reads the same range.
Indeed Cartier reaches every \(j\)-form on \(X'\), even \(1\)
in degree zero.

\subsection{The trace without smoothness}
\label{ctr:sub-dual}

What survives if the top exterior power no longer describes
duality? Grothendieck asks for the map on the dualizing module
and singles out its compatibility with change of base by \(F_S\)
\citep[scan~179, remark~2]{GrothCote93}
\citep[MP-SA03-151]{IVDossier93}. There are two steps.

First let \(f:X\to S\) be separated of finite type over a
noetherian scheme of characteristic \(p\), and \(g:X'\to S\)
its twist. Relative Frobenius is finite, since monomials with
exponents less than \(p\) in any finite list of algebra generators
span over the image. Put \(K=f^!\mathcal O_S\),
\(K'=g^!\mathcal O_S\). Transitivity for \(f=gF\) gives
\(K\simeq F^!K'\). Under finite duality the trace becomes
\[
 F_*K\simeq R\mathcal H\!om_{X'}(F_*\mathcal O_X,K')
    \xrightarrow{\ \mathrm{ev}_1\ } K'
\]
in the derived category with quasi-coherent cohomology
\citep[Remark~48.11.5, Lemma~48.16.4 and \S48.19]{Stacks}.
For proper \(f\) this is the construction in Book~II.A
\citep[(12.8), p.~394]{IVIIA99}. The counit itself uses just the finite map \(F\). Since \(F_*\) is exact on quasi-coherent
modules, it gives for each \(n\)
\begin{equation}\label{ctr:eq-counit}
 T:F_*\mathcal H^{-n}K\longrightarrow\mathcal H^{-n}K'.
\end{equation}
This sheaf map makes sense locally for \(f\) locally of finite
type over locally noetherian \(S\). Use affine charts in source
and base. On open subcharts upper shriek restricts by ordinary
restriction, the finite derived Hom description localizes, and the
transitivity identifications satisfy the cocycle law
\citep[\S\S48.16--48.17]{Stacks}. The sheaves and their maps
therefore glue. No flatness of \(F\) enters this argument.

Second, write \(\pi:X'\to X\) for the projection. To read the
target as \(\pi^*\mathcal H^{-n}K\) one needs base change in
that degree. This holds if \(F_S\) is an isomorphism. It also
holds for a Cohen--Macaulay morphism of pure relative dimension
\(n\) between noetherian schemes, where the complexes are
concentrated in degree \(-n\). See Sastry
\citep[Theorems~2.2.1--2.2.2, pp.~6--7]{IVSas109} for the
comparison constructed on compactifiable neighborhoods.
For this case set \(\omega_f=\mathcal H^{-n}K\).
The last arrow on scan~179 has the following concrete reading
on \(X\).
\[
 \omega_f\longrightarrow F^*\pi^*\omega_f=F_X^*\omega_f,
 \qquad m\longmapsto 1\otimes T(m),
\]
where the base-change isomorphism is understood and \(F_X\)
is absolute Frobenius. It is linear over \(\Lambda\). In fact,
for \(\lambda=F^\sharp b\) one has
\(1\otimes T(\lambda m)=1\otimes bT(m)=\lambda\otimes T(m)\).

The last step can lose information. Take
\(B=\mathbf F_p[t]/(t^2)\) over \(\mathbf F_p\), with dual
basis \(\epsilon_0,\epsilon_1\) to \(1,t\) in
\(\omega_f=B^\vee\). On finite duals \(T\) is precomposition
with \(b\mapsto b^p\). It fixes \(\epsilon_0\) and kills
\(\epsilon_1\). Yet \(1\otimes\epsilon_0=1\otimes t\epsilon_1
=t^p\otimes\epsilon_1=0\). Thus the arrow on \(X\) is zero
although \eqref{ctr:eq-counit} is nonzero.

\subsection{Which map is transposed?}
\label{ctr:sub-push}

Return to \(f\) smooth of pure relative dimension \(n\) and
now proper, over a noetherian base as above. The distinction
on scans~180--181 is between base change for a complex and
base change for a single cohomology sheaf
\citep[displays \((*)\), \((**)\) and the qualifications on
scans~180--181]{GrothCote93}
\citep[MP-SA03-152]{IVDossier93}.
For a perfect complex \(E\) on \(X\) put \(E'=L\pi^*E\)
and \(E^{[p]}=LF_X^*E=F^*E'\). Even for a vector bundle,
the last operation means pullback. A bundle of rank two
still has rank two, whereas its \(p\)-fold tensor power has
rank \(2^p\).

Here are the two arrows of Book~II.A
\citep[(12.9) and Proposition~12.4, pp.~394--395]{IVIIA99},
with derived tensor products understood:
\begin{equation}\label{ctr:eq-trans}
\begin{aligned}
 LF_S^*Rf_*E \simeq Rg_*E'
      &\xrightarrow{\ u_E\ } Rf_* E^{[p]},\\
 Rf_*\bigl((E^{[p]})^\vee\otimes\omega[n]\bigr)
      &\xrightarrow{\ u_E^\vee\ }
 Rg_*\bigl((E')^\vee\otimes\omega'[n]\bigr).
\end{aligned}
\end{equation}
The first identification uses flatness of \(f\), even
when \(F_S\) fails to be flat. Indeed, apply \citep[Lemma~36.30.1]{Stacks}
with the flat coefficient \(\mathcal O_X\). It also gives
perfection of the direct images. The first arrow is induced by
\(E'\to E'\otimes F_*\mathcal O_X\), tensoring with the unit.
Under the projection formula the second is induced by
\(1\otimes\widetilde C\).

To see why, pair the coefficient dual with the coefficient,
then apply proper trace to the resulting top form shifted by
\(n\). This is the duality pairing
\citep[Remark~48.12.6 and Lemma~48.15.7]{Stacks}, with the
normalization of \S\ref{ctr:sub-coeff}. In this pairing the
dual of the unit evaluates a functional at \(1\), exactly the
map in \eqref{ctr:eq-top}. The trace of \(f=gF\) is the
trace of \(g\) after \(Rg_*\) of this finite trace, by composition
of adjunctions. This proves \eqref{ctr:eq-trans}.

For a vector bundle \(E\), suppose for instance that the
cohomology sheaves of \(Rf_*E\) and \(Rf_* E^{[p]}\) are
locally free. Locally a bounded complex of finite free modules
with free cohomology splits in the derived category by lifting
bases of the cohomology to cycles. Dualizing or pulling back
therefore gives the duals or pullbacks of the cohomology
sheaves in the corresponding degrees. For \(E=\mathcal O_X\)
the transpose of
\(F_S^*R^i f_*\mathcal O_X\to R^i f_*\mathcal O_X\)
is then
\[
 R^{n-i} f_*\omega
  \xrightarrow{\ R^{n-i}g_*(\widetilde C)\ }
 R^{n-i} g_*\omega'\simeq F_S^*R^{n-i} f_*\omega .
\]
Thus \(n-1\) on scan~181 fits the next case \(i=1\).
In the general line the shift forces \(n-i\) on both sides.
Grothendieck strikes out a simplifying local freeness assumption
on scan~180 but retains the reservations about base change on
scan~181. Without the splitting argument or another justification
one still has the two maps of complexes.
\section{Frobenius on the tangent space of the Picard scheme}
\label{cpv:sec}

How can Frobenius act nontrivially on \(H^1(X,\mathcal O_X)\)
if its differential is zero? Two schemes enter here. We pull
line bundles back by Frobenius on \(X\). On the Picard scheme
the resulting map goes in the direction of Verschiebung.

Grothendieck marks this identification for verification on
scan~181, admits it in the diagram there and asks again on
scan~210 how generally one can define the map
\citep[scans~181--182, 210]{GrothCote93}.
Compare the two readings
\citep[scans~181--182]{IVKFour109}
and \citep[MP-SA03-153]{IVDossier93}.
We follow the calculation over a field in
\citep[(12.11)--(12.12), p.~395]{IVIIA99},
separating the hypotheses needed in families.

\subsection{Pullback of line bundles}
\label{cpv:sub-pull}

Write \(P\) for the relative Picard sheaf of \(X/S\) on the
big fppf site in characteristic \(p\). Keep \(X'=X^{(p/S)}\)
and \(F=F_{X/S}\). The Picard sheaf of \(X'/S\) is
\(P'=P^{(p/S)}\) by base change. Indeed on a test scheme
\(T\to S\) the two fiber products defining the line bundles
are canonically the same, and the same holds after every
fppf cover of \(T\). Pullback gives \(w:P'\to P\).

Suppose \(P\) is represented by a smooth group scheme.
One can also work on the identity component if it is smooth,
is preserved by the pullback and commutes with the indicated
base change. Then
\begin{equation}\label{cpv:eq-V}
 w=V_P,\qquad w F_{P/S}=[p]_P,\qquad
 F_{P/S}w=[p]_{P'}.
\end{equation}
In fact a section represented locally by a line bundle on
\(X_T\) goes under \(F_{P/S}\) to its base change by \(F_T\).
Pulling this bundle back by \(F_{X_T/T}\) raises its transition
functions to their \(p\)th powers. This gives the middle
identity. Gabriel constructs \(V_P\) for a flat commutative
group scheme and proves \(V_P F_{P/S}=[p]_P\)
\citep[Expos\'e~VII\textsubscript{A}, \S\S4.2--4.3,
pp.~469--471]{IVGabriel110}. For smooth \(P\) its relative
Frobenius is faithfully flat and locally of finite presentation,
by the same local basis calculation as in
Lemma~\ref{rct:lem-base}. Thus we can cancel it on the right.
The last identity follows by the same cancellation since
\(F_{P/S}\) commutes with multiplication by \(p\).
This argument includes an abelian Picard scheme. If all we
have is a Picard sheaf, \(w\) still makes sense. The
cancellation argument alone gives no identification in the
absence of that covering property.

\subsection{The restricted power}
\label{cpv:sub-Lie}

Assume \(f\) proper and use the tangent identification
\(\operatorname{Lie}P=R^1 f_*\mathcal O_X\) compatibly
with the twist. For its hypotheses see
\citet[Theorem~5.11 and Remark~5.12, pp.~42--44]{IVKleiman110}
for the Picard scheme representing the \'etale sheaf.
In the relative case we assume this representation as well
as smoothness and the indicated base change.
A tangent class is given locally by transition functions
\(1+\varepsilon a_{ij}\), with \(\varepsilon^2=0\). Indeed
the units on the split thickening are the product of the
old units and the additive sheaf \(1+\varepsilon\mathcal O_X\).
Pullback by \(F\) fixes the parameter on the test base and
takes \(a_{ij}\otimes1\) to \(a_{ij}^p\). Thus
\begin{equation}\label{cpv:eq-Lie}
 dV_P:F_S^*R^1 f_*\mathcal O_X\longrightarrow R^1 f_*\mathcal O_X,
 \qquad 1\otimes[a_{ij}]\longmapsto[a_{ij}^p].
\end{equation}
Differentiating \(F_{P/S}\) itself would raise
\(\varepsilon\) to the \(p\)th power as well.

Here is why this is the linearization of the restricted
\(p\)-operation on the Lie algebra. In Gabriel's construction
\citep[Expos\'e~VII\textsubscript{A}, \S6.2,
pp.~483--484]{IVGabriel110}, multiply \(p\) copies of the
infinitesimal point using variables \(d_\nu\) with \(d_\nu^2=0\).
The symmetric subalgebra has basis \(1,\sigma_1,\ldots,\sigma_p\)
given by the elementary symmetric functions. The operation
retains only the constant term and the coefficient of
\(\sigma_p\), sending \(\sigma_p\) to \(\varepsilon\).
This is a ring map since
\(\sigma_i\sigma_{p-i}=\binom pi\sigma_p=0\) for \(0<i<p\).
For a commutative smooth group this is also the prescription
for applying \(V\) to the twisted point. In the symmetric
tensor description of \S4.2 the mixed orbits disappear,
while \(d\otimes\cdots\otimes d\) represents the twisted
coordinate. For line bundles this says exactly
\[
 \prod_{\nu=1}^p(1+d_\nu a_{ij})
 =1+\sum_{r=1}^p\sigma_r a_{ij}^r
 \longmapsto 1+\varepsilon a_{ij}^p .
\]
For \(f\) smooth and proper of pure relative dimension \(n\),
under the cohomology hypotheses of \S\ref{ctr:sub-push},
the transpose is therefore Cartier on \(R^{n-1}f_*\omega\)
with target \(R^{n-1}g_*\omega'\). For a curve this is the
operator on global differentials.

\subsection{Which kernel do the forms measure?}
\label{cpv:sub-kernel}

Let \(X/S\) be smooth, and return to the full Picard sheaf.
On a test scheme \(T\) write \(\nu_T\) for the sheaf of
Corollary~\ref{rct:cor-log} on \(X_T\).
Equations (3.4)--(3.6) on scan~210 then read
\begin{equation}\label{cpv:eq-kernel}
 P^{cip}_{X/S}\simeq P',\qquad
 \ker w\simeq
 \left(T\longmapsto
 \frac{\Gamma(X_T,\nu_T)}
 {d\log\Gamma(X_T,\mathcal O_{X_T}^{\times})}
 \right)_{\rm fppf}.
\end{equation}
Indeed, Cartier descent (Theorem~\ref{rct:thm-descent})
carries the operation of forgetting the connection to \(w\).
On each \(X_T\), \eqref{rct:eq-pic} computes the kernel on
ordinary Picard groups because the smooth case has
\((X_T)_0=(X_T)^{(p/T)}\). Sheafification preserves kernels
and makes line bundles pulled back from the test base locally
trivial. Thus the quotient is taken as a sheaf. A section
of it need only admit the displayed representative locally
on \(T\).

When \eqref{cpv:eq-V} applies to the full sheaf, \(F_{P/S}\) takes \(P[p]\)
to \(\ker V_P\) with kernel \(\ker F_{P/S}\). It is locally
onto, since any lift of a section killed by \(V_P\) is
killed by \([p]\). Thus one gets the identification with
\(P[p]\) proposed on scan~210 when Frobenius becomes
invertible, for instance on perfect test schemes.
The kernel lost before that step is visible already for
the group \(\mathbf G_m\). Here \(V\) is the identity
under the canonical identification of the twist
\citep[\S4.3.1(b), p.~471]{IVGabriel110},
whereas \(1+\varepsilon\) gives a nonidentity point of
\(\mu_p\) over the dual numbers.

\section{The Cartier pairing and its determinant line}
\label{cpp:sec}

Differentiation identifies the quotient of functions by those
with zero differential with the sheaf of locally exact one-forms. On a smooth projective curve,
\citet[\S4.1, p.~118]{IVRaynaud111} calls this bundle \(B\)
and identifies its Serre dual with itself by the pairing
below. His curve is over an algebraically closed field.
Grothendieck's calculation
\citep[scans~182--185]{GrothCote93} works already in the
one-variable algebra of \S\ref{rct:sub-global}.
For a parallel account including the polynomial change of
coordinate see \citep[\S12.4, pp.~396--398]{IVIIA99}.

Assume now that \(B/A\) has a one-element relative \(p\)-basis
\(x\). Put \(a=x^p\in\Lambda\), so
\(B=\Lambda[x]/(x^p-a)\), and write
\[
\mathcal Q=B/\Lambda,\qquad
L=\Omega^1_{B^{(p)}/A}\otimes_{B^{(p)}}\Lambda,
\qquad\eta=d(x\otimes1)\otimes1.
\]
Here \(\mathcal Q\) is the \(Q\) of scan~182. Its rank \(p-1\)
is over \(\Lambda\). For example on the affine line over
a field \(k\) the quotient \(k[x]/k[x^p]\) has that rank as
a module over \(k[x^p]\) and infinite dimension over \(k\).
For the differential criterion on that sheet, apply
Lemma~\ref{rct:lem-base} in rank one with its finite type hypothesis.
The inverse of Theorem~\ref{pc:thm-relative-cartier}, composed
with passage to cohomology, is
\[
\widetilde C:B\,dx\longrightarrow L,\qquad
\sum_{a=0}^{p-1}r_ax^a dx\longmapsto r_{p-1}\eta.
\]
It kills exact differentials.

\begin{proposition}[The perfect Cartier pairing]
\label{pc:prop-cartier-pairing}
The formula
\[
\phi(\bar f,\bar g)=\widetilde C(f\,dg)
\]
defines a perfect \(\Lambda\)-bilinear pairing
\(\mathcal Q\times\mathcal Q\to L\). It is alternating for
odd \(p\) and symmetric for \(p=2\). In the ordered basis
\(e_i=\overline{x^i}\), \(1\le i\le p-1\), its matrix is
\[
\phi(e_i,e_j)=M_{ij}\eta,\qquad
M_{ij}=\begin{cases}j,&i+j=p,\\0,&i+j\ne p.\end{cases}
\]
\end{proposition}
\sourcecredit{Grothendieck defines this pairing and draws this
matrix \citep[scans~182--183]{GrothCote93}.
On scan~183 the matrix selects \(i+j=p\), while the preceding
formula gives \(p-1\). For the exponent and the position of the zero in part~(c)
compare the reading of p.~182 by Claude Opus~5.5 and the notes in
\citep[S1--S2]{IVKFour109}. Compare
\citep[SA03-R93-17]{IVOpus99},
\citep[P93-11]{IVDossier93} and
\citep[Proposition~12.5, p.~396]{IVIIA99}.}
\begin{proof}\label{pc:prop-cartier-pairing:proof}
The method is Grothendieck's coefficient pairing
\citep[scans~182--183]{GrothCote93}, evaluated
through the relative Cartier isomorphism of
Theorem~\ref{pc:thm-relative-cartier}.

Changing \(g\) by an element of \(\Lambda\) leaves \(dg\)
unchanged. Adding \(r\in\Lambda\) to \(f\) adds
\(r\widetilde C(dg)=0\). Thus the pairing descends and is
\(\Lambda\)-bilinear. The last zero in part (c) on scan~183
belongs after application of Cartier. Indeed \(d(fg)\) can
be \(dx\), by taking \(f=1\) and \(g=x\), but
\(\widetilde C(f\,dg+g\,df)=\widetilde C(d(fg))=0\).
For odd \(p\), \(f\,df=d(f^2)/2\) gives alternation.

For the ordered basis \(e_i=\overline{x^i}\), \(1\le i\le p-1\),
\[
\phi(e_i,e_j)=\widetilde C(jx^{i+j-1}dx)
=\begin{cases}j\eta&i+j=p,\\0&i+j\ne p.\end{cases}
\]
The exponent lies from \(1\) to \(2p-3\); after using \(x^p=a\), its coefficient in degree \(p-1\) can be nonzero only at exponent \(p-1\). That gives precisely the displayed condition. The anti-diagonal entries are units. Its matrix is invertible, so the pairing identifies \(\mathcal Q\) with \(\mathcal Q^*\otimes L\). For \(p=2\) the matrix is \((1)\). The pairing is
symmetric and, over a nonzero ring, is not alternating.
\end{proof}

\begin{theorem}[The determinant and its canonical coordinate maps]
\label{pc:thm-pfaffian}
Let \(p=2m+1\) be odd, and put
\(e=e_1\wedge\cdots\wedge e_{2m}\).
The determinant pairing
\[
D_\phi:(\det\mathcal Q)^{\otimes2}\xrightarrow{\sim}L^{\otimes2m}
\]
has coefficient \(\Delta=(-1)^{m+1}\) on \(e\otimes e\).
The intrinsic Pfaffian map
\[
P_\phi:\det\mathcal Q\xrightarrow{\sim}L^{\otimes m}
\]
satisfies
\[
P_\phi(e)=c_p\eta^{\otimes m},\quad c_p=(-1)^m m!,
\qquad P_\phi^{\otimes2}=D_\phi.
\]
The source's rule \(\psi_0(e)=\eta^{\otimes m}\) is independent
of the chosen relative \(p\)-basis, with exact comparisons
\[
\psi_0=c_p^{-1}P_\phi,\qquad
\psi_0^{\otimes2}=\Delta^{-1}D_\phi.
\]
For \(p\equiv3\pmod4\), \(\psi_0\) is a square root of
\(D_\phi\). For \(p\equiv1\pmod4\), \(m!\psi_0=P_\phi\)
is a square root. In the first congruence class the two maps need
not agree: at \(p=3\), their ordered coefficients are \(1\)
and \(2\), respectively.
\end{theorem}
\sourcecredit{Grothendieck's equations (**) and (***) are on
scans~184--185 \citep{GrothCote93}. The exterior
Pfaffian and symplectic splitting are the standard method described
by \citet[final Pfaffian paragraphs]{ConnElkiesSymplectic}.
The observation by Claude Opus~5.5 gives the
reversal sign and raises the question of convention.
We use the determinant of the matrix with both bases in the
same order. Compare \citep[S3]{IVKFour109}. For the Pfaffian
normalization see \citep[SA03-R93-18]{IVOpus99} and
\citep[P93-11, CL-SA03-1011 and 1014, MP-SA03-156]{IVDossier93}. For the
ordered constant and connected fibers compare
\citep[Proposition~12.6 and \S12.4, pp.~397--398]{IVIIA99}.}
\begin{proof}\label{pc:thm-pfaffian:proof}
Compute the ordered anti-diagonal constants first. The exterior
Pfaffian and symplectic splitting described by
\citet[final Pfaffian paragraphs]{ConnElkiesSymplectic}
then give a basis-independent map, so its fixed prime-field
scalar identifies the source's coordinate rule. A final geometric
calculation checks the manuscript's proposed independence argument.

The anti-diagonal permutation has \(m(2m-1)\) inversions, so its sign is \((-1)^m\). The product of its entries is \(\prod_{j=1}^{p-1}j=-1\): each nonzero residue pairs with its inverse, apart from \(1\) and \(-1\). Therefore the determinant is \((-1)^m(-1)\), as claimed. One reading of the margin on scan~183 gives \(-1\). The reversal exponent
on scan~184 would instead give \(+1\) for the determinant.
The sign in the conclusion is uncertain in our transcription.
Claude Opus~5.5 reads \(+1\) on p.~183. Already \(p=3,5\) give
different answers, \(+1,-1\), respectively.

The ordered Pfaffian constant is
\[
c_p=\operatorname{Pf}(M)=(-1)^m m!.
\]
Only the matching \((1,2m),(2,2m-1),\ldots,(m,m+1)\) contributes. Its ordered word has \(m(m-1)\) inversions, an even number. Its product is \(\prod_{i=1}^m(p-i)=(-1)^m m!\). The relation
\[
(p-1)!=\prod_{i=1}^m i(p-i)=(-1)^m(m!)^2=-1
\]
then gives \(c_p^2=\Delta\).

For the line-valued form \(\phi\), let \(\omega\in\bigwedge^2\mathcal Q^*\otimes L\) be its associated two-form. Since \(m!\) is invertible, exterior multiplication defines
\[
P_\phi=\frac{\omega^m}{m!}:\det\mathcal Q\longrightarrow L^{\otimes m}.
\]
This map is independent of every basis. Locally trivialize \(L\) and work at a local ring. Invertibility
of the pairing matrix gives vectors \(e,f\) with \(\phi(e,f)=1\).
The explicit projection
\[
v\longmapsto v-\phi(v,f)e+\phi(v,e)f
\]
has image the common orthogonal complement of \(e,f\).
It splits off their nondegenerate plane. The complement is free
over the local ring and remains nondegenerate. Repetition gives an
ordered symplectic basis. There \(P_\phi\) and \(D_\phi\) both have coefficient \(1\), the latter on the square of the determinant generator. Thus \(P_\phi^{\otimes2}=D_\phi\), and \(P_\phi\) is an isomorphism. In the source basis its value is the computed \(c_p\eta^{\otimes m}\).

The coordinate rule on the manuscript leaf \citep[scan~185]{GrothCote93} is
\[
\psi_0(e)=\eta^{\otimes m}.
\]
It is exactly
\[
\psi_0=c_p^{-1}P_\phi,
\qquad \psi_0^{\otimes2}=\Delta^{-1}D_\phi.
\]
The first equality proves independence from the relative \(p\)-basis, because \(c_p\) is a fixed unit of the prime field. The second determines its square without any convention left implicit. For \(p\equiv3\pmod4\), \(\Delta=1\), so \(\psi_0\) is already a square root. For \(p\equiv1\pmod4\), \(\Delta=-1\) and \(m\) is even; hence \(m!\psi_0=P_\phi\) is a square root. The piecewise choice is therefore valid. Its exact relation to the ordered Pfaffian in the first congruence class is multiplication by \(c_p^{-1}\). At \(p=3\), the Pfaffian of the ordered matrix is \(2\), and \(\psi_0\) has coefficient \(1\); both square to the same determinant map.

\paragraph{The connected-fiber argument.}
The source also proposes independence through the connected geometric fibers of the scheme of relative \(p\)-bases. This can be checked directly. With one chosen basis \(x\), a candidate is \(y=\sum_{i=0}^{p-1}a_i x^i\). The condition that \(1,y,\ldots,y^{p-1}\) be a basis is the invertibility of its change-of-basis determinant. It therefore defines an open subscheme of \(\mathbf A^p_\Lambda\). Over an algebraically closed residue field, write \(u=x-\alpha\) with \(u^p=0\), and expand \(y=b_0+b_1u+\cdots+b_{p-1}u^{p-1}\). The basis condition is exactly \(b_1\ne0\): after subtracting \(b_0\), the powers have a triangular coefficient matrix with diagonal \(1,b_1,b_1^2,\ldots,b_1^{p-1}\). Thus every geometric fiber of that open scheme is \(\mathbf A^{p-1}\times\mathbf G_m\), and is connected.

Every coordinate rule \(\psi_y\) has square \(\Delta^{-1}D_\phi\), by the same determinant calculation. The ratio \(\psi_y/\psi_x\) consequently defines a morphism to \(\mu_2\). Each connected geometric fiber has constant image; the section \(y=x\) has ratio \(1\). The ratio equals \(1\) on every geometric point. This equality is scheme-theoretic as well: locally the ratio is a unit \(r\) satisfying \((r-1)(r+1)=0\), while \(r-1\) lies in every prime ideal and is nilpotent; then \(r+1=2+(r-1)\) is a unit, so \(r-1=0\). This verifies the connectedness route after the common square has been given its correct constant.
\end{proof}

\section{Smooth conics and square roots of the differential line}
\label{cpp:sec-conic}

\paragraph{Where the square root lives.}\label{cpp:par-twist}
Let \(X/S\) be a smooth relative curve in characteristic two.
The local calculation gives a line bundle and a canonical
isomorphism on \(X'=X^{(2/S)}\),
\begin{equation}\label{cpp:eq-theta}
 \mathcal Q=F_*\mathcal O_X/\mathcal O_{X'},\qquad
 \mathcal Q^{\otimes2}\xrightarrow{\ \sim\ }\Omega^1_{X'/S}.
\end{equation}
Indeed, in an \'etale coordinate \(x\), the class of \(x\)
generates the quotient, and its tensor square goes to \(dx'\)
by Proposition~\ref{pc:prop-cartier-pairing}. The construction
by \(d\) and Cartier glues these maps. For a smooth proper
geometrically connected curve of genus \(g\) over a field,
\(\deg\mathcal Q=g-1\). In fact for any \(p\),
\(\chi(\mathcal Q)=\chi(\mathcal O_X)-\chi(\mathcal O_{X'})=0\),
so Riemann--Roch gives \(\deg\mathcal Q=(p-1)(g-1)\)
\citep[SA03-R93-20]{IVOpus99}. Compare
\citet[\S4.1, p.~118]{IVRaynaud111} and
\citep[Proposition~12.7, p.~398]{IVIIA99}.

One must retain the perfectness qualification on scan~184
when reading the passage back to \(X\) as interpreted by Claude Opus~5.5. For perfect \(S\) the projection \(X'\to X\)
is an isomorphism over the automorphism \(F_S\).
Since it pulls \(\Omega^1_{X/S}\) back to \(\Omega^1_{X'/S}\),
we can transport the square root to \(X\). The marginal question mark suggests separating two questions.
Does every imperfect field of characteristic two admit a
smooth conic without rational points? Can such a conic
obstruct a square root on \(X\) itself? The first answer is
no, the second yes. The name following Serre and Tate on
scan~184 is uncertain, so we use the explicit example
of \citet[SA03-R93-19]{IVOpus99}.

\begin{proposition}[A separably closed imperfect field]
\label{pc:prop-separably-closed}
The field \(k=\mathbf F_2(t)^{\mathrm{sep}}\) is imperfect and
separably closed. Every nonempty smooth curve over \(k\) has a
\(k\)-rational point. Consequently a pointless smooth proper conic
does not exist over every imperfect field of characteristic two.
\end{proposition}
\sourcecredit{The field-wide existence claim is marked by a question
mark in Grothendieck's manuscript
\citep[scan~184]{GrothCote93}. Compare
\citep[Proposition~12.9, p.~399]{IVIIA99}.
The smooth-coordinate input is EGA~IV, 17.15.10(iii) and 17.16.3
\citep{ConnEGAIV4}; compare \citet[Tag 04QM,
Lemma~33.25.6]{Stacks}.}
\begin{proof}\label{pc:prop-separably-closed:proof}
Put \(k=\mathbf F_2(t)^{\mathrm{sep}}\). A square root of \(t\) has purely inseparable degree two over \(\mathbf F_2(t)\), since \(v_t(t)=1\). Thus it cannot belong to the separable closure. Thus \(k\) is imperfect and separably closed.

For a nonempty smooth curve over \(k\), choose an étale coordinate map from a nonempty open to \(\mathbf A^1_k\). Its image is nonempty and open. The field \(k\) is infinite, so that image contains a rational point. A closed point in the nonempty étale fiber has residue field finite separable over \(k\), hence equal to \(k\). This is the coordinate argument of EGA~IV, 17.15.10(iii); EGA~IV, 17.16.3 gives the related \mbox{\'etale} local section statement \citep{ConnEGAIV4}. Consequently the manuscript's universal field assertion has this explicit counterexample.
\end{proof}

\begin{theorem}[A pointless conic whose differential line has no square root]
\label{pc:thm-conic}
Let \(F=\mathbf F_2(t)\). The conic
\[
C:\ x^2+xy+y^2=t z^2 \qquad
\text{in }\mathbf P^2_F
\]
is smooth, proper and geometrically rational, with \(C(F)=\varnothing\).
There is no line bundle \(M\) on \(C\) with
\(M^{\otimes2}\simeq\Omega^1_{C/F}\).
For \(F'=\mathbf F_4(t)\) and \(\alpha^2+\alpha+1=0\),
the coordinates
\[
u=x+\alpha y,\qquad v=x+\alpha^2y
\]
give the splitting isomorphism
\[
\iota:\mathbf P^1_{F'}\xrightarrow{\sim}C_{F'},\qquad
[s:r]\longmapsto[u:v:z]=[ts^2:r^2:sr].
\]
Its line-bundle pullbacks are
\[
\iota^*\mathcal O_{C_{F'}}(1)=\mathcal O_{\mathbf P^1}(2),
\qquad
\iota^*(\Omega^1_{C/F}\otimes_FF')=\mathcal O_{\mathbf P^1}(-2),
\]
where \(\mathcal O_{C_{F'}}(1)\) is the plane hyperplane line.
\end{theorem}
\sourcecredit{For the distinction between the two field questions see
\citep[CL-SA03-1012--1013, MP-SA03-155]{IVDossier93}.
For the norm argument see
\citet[SA03-R93-19]{IVOpus99}.
The conic realizes the differential-line obstruction
proposed in cote~93 \citep[scan~184]{GrothCote93}.
The norm-valuation method is
\citet[Tag 02MJ, Lemma~10.121.8]{Stacks}; the differential-line
argument uses the Picard group of the projective line
\citep[Tag 0BXJ]{Stacks}. The general
characterization of a genus-zero curve by an odd-degree line bundle
is \citet[Tag 0C6U]{Stacks}; the argument below constructs the
contradictory degree-one divisor directly. The tentative reading Fr\"ohlich by Claude Opus~5.5 supplies no premise here.}
\begin{proof}\label{pc:thm-conic:proof}
The norm-valuation method
\citep[Tag 02MJ, Lemma~10.121.8]{Stacks} excludes a rational
point. The splitting map and the Picard calculation
\citep[Tag 0BXJ]{Stacks} turn a putative square root into a line of degree one;
its section descends a degree-one zero and contradicts that norm
calculation.

Let \(F=\mathbf F_2(t)\), and consider
\[
C:\quad x^2+xy+y^2=t z^2\subset\mathbf P^2_F.
\]
The nonzero partial derivatives of its equation are \(y\) and \(x\). They vanish together on the conic only with \(x=y=0\), which forces \(z=0\), an impossible projective point. This proves smoothness even after an algebraic extension. The splitting map below also proves nonemptiness and geometric integrality.

For a proposed \(F\)-point, the pair \((x,y)\) is nonzero. Put \(r=\min(v_t(x),v_t(y))\). Divide by \(t^r\) and reduce modulo \(t\). The resulting pair in \(\mathbf F_2^2\) is nonzero; on all three such pairs, \(X^2+XY+Y^2\) has value \(1\). Hence
\[
v_t(x^2+xy+y^2)=2r.
\]
In particular its value is nonzero, so \(z\ne0\). The equation then forces \(2r=1+2v_t(z)\), an equality of an even and an odd integer. This contradiction proves \(C(F)=\varnothing\).

The binary form is a norm. For \(F'=\mathbf F_4(t)\) and \(\alpha^2+\alpha+1=0\),
\[
N_{F'/F}(x+\alpha y)
=(x+\alpha y)(x+\alpha^2y)=x^2+xy+y^2.
\]
For the finite extension of discrete valuation rings
\(\mathbf F_2[t]_{(t)}\subset\mathbf F_4[t]_{(t)}\), the
residual degree is two. The norm-valuation formula
\citep[Tag 02MJ]{Stacks} reads
\(v_t(N_{F'/F}(b))=2v_t(b)\). The residue computation above
is a complete direct proof of this instance. The Frobenius twist has coefficient \(t^2\) on the right,
so \([t:0:1]\) is a rational point on it. Projection from
that point identifies the twist with \(\mathbf P^1_F\).
The line in \eqref{cpp:eq-theta} is therefore
\(\mathcal O(-1)\) there. This is the one-parameter counterpart
of the example over \(\mathbf F_2(s,t)\) in
\citep[Counterexample~12.8, pp.~398--399]{IVIIA99}.
There the norm comes from \(T^2+T+s\). Here \(T^2+T+1\)
already supplies a quadratic field extension of the residue
field.

\paragraph{Splitting and descent of a divisor.}

Set \(u=x+\alpha y\), \(v=x+\alpha^2y\). The inverse linear change is
\[
y=u+v,\qquad x=\alpha^2u+\alpha v,
\]
and the equation becomes \(uv=t z^2\). The morphism
\[
\iota:\mathbf P^1_{F'}\longrightarrow C_{F'},
\qquad[s:r]\longmapsto[u:v:z]=[t s^2:r^2:sr]
\]
is an isomorphism. Its displayed homogeneous coordinates never vanish simultaneously. On \(u\ne0\) and \(v\ne0\), respectively, the inverse maps are
\[
[u:v:z]\longmapsto[u:tz],\qquad
[u:v:z]\longmapsto[z:v].
\]
The charts cover because \(u=v=0\) forces \(z=0\), and the two projective pairs agree on their overlap by \(uv=tz^2\). The forward composites are exactly
\[
[tu^2:t^2z^2:utz]=tu[u:v:z],\qquad
[tz^2:v^2:zv]=v[u:v:z].
\]
The nonzero chart scalars are invertible. Conversely the two inverse composites return \([s:r]\) on the corresponding standard charts. Thus the curve is geometrically rational, with the actual splitting map specified.

The formula has homogeneous degree two and has no common zero, so
\[
\iota^*\mathcal O_{C_{F'}}(1)=\mathcal O_{\mathbf P^1}(2).
\]
For differentials, base change and the isomorphism give
\[
\iota^*(\Omega^1_{C/F}\otimes_FF')
=\Omega^1_{\mathbf P^1/F'}=\mathcal O_{\mathbf P^1}(-2).
\]
The last equality follows directly from \(d(1/s)=-s^{-2}ds\) on the two affine charts. In particular the plane hyperplane line and the degree-one line are related by the preceding pullback, without identifying their degrees.

Suppose a line bundle \(M\) on \(C\) has \(M^{\otimes2}\simeq\Omega^1_{C/F}\). The Picard group of \(\mathbf P^1_{F'}\) is \(\mathbf Z\), generated by \(\mathcal O(1)\): trivialize on the two affine charts, whose coordinate rings are principal ideal domains, and observe that every unit on their overlap is a constant times an integral power of the coordinate. Thus \(\iota^*M_{F'}=\mathcal O(-1)\). Its inverse \(N\) pulls back to \(\mathcal O(1)\).

Sections commute with the field extension here. A finite affine covering of the separated curve and its affine pairwise intersections computes global sections as a kernel between finite products. Tensoring with the flat field extension preserves that kernel. Hence
\[
H^0(C,N)\otimes_FF'\simeq H^0(C_{F'},N_{F'})
\simeq H^0(\mathbf P^1_{F'},\mathcal O(1)),
\]
which has dimension two. Choose a nonzero section over \(F\). The curve is geometrically integral, so this section has an effective zero divisor. After extension to \(F'\), its zero scheme is the single degree-one zero of a nonzero linear form on \(\mathbf P^1\). Formation of this zero scheme commutes with the extension. It is finite over \(F\), and its coordinate algebra has dimension one, since tensoring to \(F'\) has that dimension. A one-dimensional unital \(F\)-algebra is \(F\) itself. The zero scheme is therefore an \(F\)-rational point, contradicting \(C(F)=\varnothing\). This proves that \(\Omega^1_{C/F}\) has no square root.
\end{proof}

\section{Two filtrations on the cohomology of a curve}
\label{cdu:sec}

Why can Frobenius have rank one on the first de Rham cohomology
of an elliptic curve and vanish on \(H^1(\mathcal O)\)?
On scan~186 only the second map crosses a corner of the diagram.
For the field case see \citet[Definitions~5.3 and 5.6,
Propositions~5.4 and 5.7, pp.~120--124]{IVOda111}.
Over a perfect field his two operators on a smooth proper
curve are the semilinear versions of \(F_H,V_H\) below.
We follow Book~II.A \citep[Theorem~12.11 and
Proposition~12.12, pp.~401--403]{IVIIA99} for the family.

Let \(f:X\to S\) be smooth and proper with geometrically
connected curve fibers of genus \(g\) over a noetherian base
of characteristic \(p\). Write
\[
  W=f_*\omega_{X/S},\qquad V=R^1 f_*\mathcal O_X,\qquad
  H=\mathcal H^1(Rf_*\Omega^\bullet_{X/S}).
\]
Primes indicate pullback by \(F_S\). Thus \(V',W'\) refer
to the curve \(f':X'\to S\). Here is a reading of
\citep[scan~186]{GrothCote93}. We direct the vertical arrows
upwards, including the two faint ones above \(H\), by the
Hodge sequence. For the uncertainty about these strokes see
the reading of p.~185 by Claude Opus~5.5.

\begin{equation}\label{cdu:eq-cross}
\begin{tikzpicture}[baseline=(h.base),every node/.style={inner sep=2pt}]
  \node (h) at (0,0) {\(H\)};
  \node (a) at (-2.0,0) {\(V'\)};
  \node (b) at (2.0,0) {\(W'\)};
  \node (v) at (0,1.15) {\(V\)};
  \node (w) at (0,-1.15) {\(W\)};
  \node (l) at (-3.35,0) {\(0\)};
  \node (r) at (3.35,0) {\(0\)};
  \node (u) at (0,2.1) {\(0\)};
  \node (d) at (0,-2.1) {\(0\)};
  \draw[->] (l)--(a);
  \draw[->] (a)--node[below]{\(\alpha\)} (h);
  \draw[->] (h)--node[above]{\(\beta\)} (b);
  \draw[->] (b)--(r);
  \draw[->] (d)--(w);
  \draw[->] (w)--node[left]{\(\iota\)} (h);
  \draw[->] (h)--node[right]{\(q\)} (v);
  \draw[->] (v)--(u);
  \draw[->] (a)--node[above left]{\(F_V\)} (v);
  \draw[->] (w)--node[below right]{\(C_W\)} (b);
\end{tikzpicture}
\end{equation}

\paragraph{Exactness and the diagonals.}\label{cdu:par-cross}
Both sequences are exact. Indeed \(Rf_*\mathcal O_X\) splits
locally into \(\mathcal O_S\) and a perfect complex of Tor
amplitude \([1,1]\). The first summand comes from geometric
connectedness, the upper bound from the vanishing above
degree one on the fibers. Thus the second summand is
\(V[-1]\) for a vector bundle of rank \(g\). Duality gives
\(W=V^\vee\) and \(R^1f_*\omega_{X/S}=\mathcal O_S\).
These identifications commute with base change. Both
differentials on coherent cohomology vanish by
\citep[Lemmas~50.24.2--50.24.4, Tags 0G8H--0G8J]{Stacks}.
This gives the column and the trace on \(H^2_{\rm dR}\).
For the row apply Cartier to \(F_*\Omega^\bullet_{X/S}\).
The cohomology sheaves are \(\mathcal O_{X'}\) and
\(\omega_{X'/S}\) in degrees zero and one, and the possible
differential from \(W'\) lands in \(R^2 f'_*\mathcal O_{X'}=0\).

On an affine cover, write \(z=(b_{ij},\omega_i)\), with
\(\delta b=0\) and \(\omega_j-\omega_i=db_{ij}\).
Then \(qz=[b_{ij}]\), and \(\beta z\) is obtained by gluing
the forms \(\widetilde C\omega_i\), which agree since
\(\widetilde C d=0\). Moreover
\[
 \alpha[a_{ij}]=(F^*a_{ij},0),\qquad
 \iota w=(0,w),\qquad
 q\alpha=F_V,\qquad \beta\iota=C_W.
\]
Thus \(F_V\) is linearized Frobenius on coherent cohomology
and \(C_W\) is Cartier on regular forms.

\paragraph{The transposes.}\label{cdu:par-trans}
Write \(S_f\) for the Serre pairing with \(V\) first,
and \(\langle z,z_1\rangle\) for the trace of \(z\cup z_1\).
Use the total differential \(\delta+(-1)^r d\) in
\v Cech degree \(r\). Moving a form of degree \(s\) past a
cochain of degree \(r'\) contributes \((-1)^{sr'}\). Then
\begin{equation}\label{cdu:eq-sign}
 \langle z,\iota w\rangle=S_f(qz,w),\qquad
 \langle\alpha a,z\rangle=S_{f'}(a,\beta z).
\end{equation}
The first product is represented by \(b_{ij}w_j\) and reversing
the factors changes its sign. For the second, apply the map of
complexes \(F_*\Omega^\bullet_{X/S}\to\omega_{X'/S}[-1]\)
given by Cartier in degree one and zero in degree zero.
This kills the component in \v Cech degree two and sends
\(F^*a_{ij}\,\omega_j\) to \(a_{ij}\widetilde C\omega_j\).
It preserves the top trace by \S\ref{ctr:sub-push}.
This proves the second identity and specifies the order of the
arguments in the transpose on scan~186.

The pairing is perfect since \(W\) is isotropic and the two
off-diagonal blocks in any local splitting of the column
are perfect. Even in characteristic two it is alternating.
Here the base might have nilpotents, so it is worth seeing
the identity on the base itself
\citep[\S12.7.1, p.~402]{IVIIA99}. \'Etale locally choose two
disjoint sections by applying \citep[Tag 055U]{Stacks} to
\((X\times_S X)\smallsetminus\Delta\). Their divisors have
degree one on each fiber, hence are relatively ample
\citep[Tags 0B5X and 0D2S]{Stacks}. Locally on an affine base
their complements are two affines covering \(X\). Indeed a
high power embeds the curve with the corresponding power of
the defining section among the coordinates. On the overlap
the square is \(b\omega_2-\omega_1 b=b\,db\). Its trace is,
up to the order of the cover, its residue along one section
\citep[diagram (4.1.5), (5.1.1) and Proposition~5.3.1,
pp.~22, 24 and 26]{IVNS109}. In a parameter along that
section, \(b=\sum b_i t^i\) has finite principal part.
The residue is \(\sum_{i+j=0}j b_i b_j=0\) by pairing
opposite indices. The identity descends to \(S\).

\paragraph{Which rank varies?}\label{cdu:par-rank}
The identities \eqref{cdu:eq-sign} make \(\beta\) the
transpose of \(\alpha\) for \(z\mapsto\langle -,z\rangle\).
They also give \(S_f(F_Va,w)=S_{f'}(a,C_Ww)\).
Frobenius on the de Rham complex kills one-forms, so
the full operator and its adjoint are
\[
 F_H=\alpha q':H'\longrightarrow H,\qquad
 V_H=\iota'\beta:H\longrightarrow H'.
\]
It follows from the two exact sequences that
\(\ker F_H=\operatorname{im}V_H=\iota'W'\) and
\(\ker V_H=\operatorname{im}F_H=\operatorname{im}\alpha\).
In particular \(F_H\) always has rank \(g\). The rank of
\(F_V\) drops on a fiber precisely when
\(\operatorname{im}\alpha\) meets \(\iota W\) nontrivially.

This explains the cancelled list on scan~186
\citep[CL-SA03-1015--1016, MP-SA03-157]{IVDossier93}.
Over a field, given the transpose identity and
\(\beta\alpha=0\), we have
\(\ker\beta=(\operatorname{im}\alpha)^\perp\). Hence for
\(r=\operatorname{rank}\alpha=\operatorname{rank}\beta\)
the two nested spaces have dimensions \(r\) and \(2g-r\).
Equality of dimensions, exactness in the middle and the
Lagrangian condition are all equivalent to \(r=g\), as are
injectivity on the left and surjectivity on the right.
The search for a sufficient condition breaks off in the
cancelled text. No extra rank hypothesis is needed here.

Over a field the two presentations of the same quotient
\(\mathcal Q\) explain what the smaller rank measures. Take
cohomology of
\[
 0\to\mathcal O_{X'}\to F_*\mathcal O_X\to\mathcal Q\to0,
 \qquad
 0\to\mathcal Q\xrightarrow{d} F_*\omega_{X/S}
 \xrightarrow{\widetilde C}\omega_{X'/S}\to0 .
\]
The map on constants in the first sequence and that on top
cohomology in the second are isomorphisms, the latter by
trace transitivity. Thus
\begin{equation}\label{cdu:eq-corank}
 \ker F_V\simeq H^0(X',\mathcal Q)\simeq\ker C_W,\qquad
 \operatorname{coker}F_V\simeq H^1(X',\mathcal Q)
 \simeq\operatorname{coker}C_W .
\end{equation}
Proposition~\ref{pc:prop-cartier-pairing} and Serre duality
identify \(H^1(X',\mathcal Q)\) with the dual of \(H^0(X',\mathcal Q)\). This computes the corank of a single application
\citep[\S12.7.2, p.~403]{IVIIA99}. Iterated ranks require
keeping track of the subsequent images.

\paragraph{A differential that disappears.}\label{cdu:par-ell}
Take \(y^2+y=x^3\) over \(\mathbf F_2\)
\citep[Example~12.13, p.~404]{IVIIA99}. The affine curve
is smooth with local coordinate \(x\). Around the unique point
at infinity set \(u=X/Y,\ v=Z/Y\). Then \(v+v^2=u^3\),
so \(u\) is a local coordinate there and
\[
  dx=d(u/v)=\frac{v+u^3}{v^2}\,du=du.
\]
Thus \(dx\) generates the canonical line of this smooth
plane cubic. Cartier kills it. Hence \(F_V=0\) while
\(\operatorname{im}F_H=\iota W\) is a line. By
\eqref{cdu:eq-corank} the degree-zero line \(\mathcal Q\)
has a nonzero section and is trivial. For the other case
see the companion cubic \(y^2+xy=x^3+1\) in the same example.
Its regular differential \(dx/x\) is fixed by Cartier and
\(\mathcal Q\) is a nontrivial line of order two.

\subsection{Which forms pair in higher dimension?}
\label{cdu:sub-all}

On scan~185 Grothendieck asks for a generalization to higher
dimension. No particular determinant is specified
\citep[CL-SA03-1017, MP-SA03-157]{IVDossier93}. There is a
precise answer for the pairing. In dimension \(n\), exact
one-forms pair with exact \(n\)-forms. The coincidence of
the two bundles for a curve is special.

For the geometric pairing see the proof of
\citet[Lemma~1.1, pp.~193--194]{IVMS111}. They work on a
smooth projective variety over an algebraically closed field
and use the pairing in a criterion for ordinarity with trivial
cotangent bundle. We need only the duality step. The following
calculation with coefficients, including the rank and sign,
is from \citep[Proposition~12.10, pp.~399--401]{IVIIA99}.

Take \(A\to B\) as in Theorem~\ref{pc:thm-relative-cartier}, with a
relative \(p\)-basis \(x_1,\ldots,x_n\), \(n\ge1\).
Write \(B_{\rm ex}^i=d\Omega^{i-1}\), \(Z^i=\ker d^i\)
in the relative de Rham complex, where \(d^i\) denotes the
differential out of degree \(i\). For \(i+j=n+1\), \(i,j\ge1\),
the following is a perfect pairing with values in the Cartier
line \(L=\Omega^n_{B^{(p)}/A}\otimes_{B^{(p)}}\Lambda\),
\begin{equation}\label{cdu:eq-pair}
 B_{\rm ex}^i\times B_{\rm ex}^j\longrightarrow L,\qquad
 (d\alpha,d\beta)\longmapsto
 \widetilde C(\alpha\wedge d\beta)
 =(-1)^{ij}\widetilde C(\beta\wedge d\alpha).
\end{equation}
Indeed, applying \(\widetilde C\) to \(d(\alpha\wedge\beta)\)
gives zero. Moving \(d\alpha\) past \(\beta\) gives the displayed
sign. In particular the value is independent of the primitive.

To see perfection over \(\Lambda\), first pair the whole spaces
\(\Omega^{i-1},\Omega^j\) by wedge and top Cartier. This gives
a signed permutation matrix in the monomial bases, by
complementing the exponents to \(p-1\) and complementing
the wedge indices as in \eqref{ctr:eq-top}. Restrict the
second argument to \(B_{\rm ex}^j\). Every functional on that
module extends, since in these bases the differential matrices
are defined over \(\mathbf F_p\) and their kernels and images
split over that field. In the first argument the annihilator
is exactly \(Z^{i-1}\), since
\(\widetilde C(\alpha\wedge d\beta)=0\) for every \(\beta\)
forces \(d\alpha=0\) by the full pairing in degrees \(i,j-1\).
Taking the quotient gives \eqref{cdu:eq-pair}.

For \(b_i=\operatorname{rank}_\Lambda B_{\rm ex}^i\), the
dimension of the \(i\)-th term less the rank of its cohomology
gives \(b_i+b_{i+1}=(p^n-1)\binom ni\) by
Theorem~\ref{pc:thm-relative-cartier}. Hence \(b_0=0\) and
\(b_i=(p^n-1)\binom{n-1}{i-1}\) for \(1\le i\le n\).
On a smooth proper \(n\)-fold over a field the pairing glues
on \(X'\), since its operations are intrinsic. Serre duality gives
\[
 H^r(X',B_{\rm ex}^i)^\vee\simeq H^{n-r}(X',B_{\rm ex}^{n+1-i}).
\]
For \(n=1\) differentiation identifies \(\mathcal Q\) with
\(B_{\rm ex}^1\), and we recover the duality used in
\eqref{cdu:eq-corank}. In general a pairing between two
different bundles relates their determinants. It does not by
itself specify a square root of either one.

\section{Infinitesimal neighborhoods and the sheaf of lifts}
\label{isp:sec}

Given two maps which agree on a closed subscheme, how much
of the diagonal is needed to compare them? The answer depends
on how far the subscheme has been thickened. This is the reason
that all orders of principal parts occur together in the
stratifying site of \citet[\S\S4.2 and 5.1, pp.~332, 335--336]{IVCrystals99}.

\paragraph{Reading the three sheets.}\label{isp:par-text}
In \citep[scan~187]{GrothCote93} a square with upper edge
an immersion \(X\hookrightarrow Z\) leads to a proposed direct
limit over infinitesimal neighborhoods. The sheet is cancelled,
including the unfinished qualification about a retraction
\citep[scan~187]{IVKFour109}. Two further drafts,
on scans~216 and~218, treat products and a functor of lifts.
Compare the reading by Claude Opus~5.5 and
\citep[P8, Q4 and R2]{IVKSix112}. We compare the constructions
without assigning a chronology to the sheets. The oblique
margin on scan~216 lies outside the cancellation. So do the
last lines of scan~218. They give a useful starting case.

Use \(X\) for the fixed scheme called \(S\) on those last
two sheets. Work over a common base \(S\). A test consists of
\(i:T_0\hookrightarrow T\) and a map \(\varphi_0:T_0\to X\).
For \(X\xleftarrow{\psi_0}U_0\xrightarrow{j}U\) with \(j\) a
monomorphism, the cancelled condition on \(u:T\to U\) reads
\begin{equation}\label{isp:eq-pair}
    u i=j u_0,\qquad \psi_0u_0=\varphi_0 .
\end{equation}
Here \(u_0\) is unique if it exists. For the identity pair
\(X\leftarrow X\to X\) this is precisely the set of lifts
of \(\varphi_0\) to \(T\), as stated below the cancellation.
In the category of these pairs, with maps the commuting
squares over \(X\), the product has terms
\[
  U_0\times_X V_0\ \longrightarrow\ U\times_S V .
\]
Indeed two compatible choices of \(u_0,v_0\) give the left
map from \(T_0\) and two choices of \(u,v\) give the right
map from \(T\). The arrow is monic since both components on
the left are determined by their composites on the right.
The same argument computes fiber products term by term.
This calculation in the ambient category leaves a separate
question for any smaller site. Even the product of two
identity pairs has arrow the diagonal, which in general is
not a nilpotent thickening.

\paragraph{The order needed by one test.}\label{isp:par-order}
Suppose \(i\) is defined by an ideal \(I\) with \(I^{m+1}=0\).
If \(j\) is a closed immersion defined by \(J\), the first
equality of \eqref{isp:eq-pair} gives
\(u^{-1}J\cdot\mathcal O_T\subset I\). Thus \(u\) factors
uniquely through \(V(J^{m+1})\). For an immersion one can
first restrict to an open in which it is closed, since
\(T_0\) and \(T\) have the same points. This explains the
direction of the arrow on scan~187. The finite-order
conditions get weaker as \(m\) grows. If one knows only
local nilpotence with a bound on each member of an open cover,
the conclusion is local too.

\paragraph{All the lifts at once.}\label{isp:par-nerve}
For a precise site take \(T_0\) open in \(X\), \(i\) a
nilpotent closed immersion over \(S\), and require that
\(T_0\to X\) extend locally on \(T\). Cover by opens of \(T\).
No lift is part of the data. The sheaf \(h_X\) represented by
the identity pair therefore covers the terminal sheaf.
It need not be terminal. Take \(X=\mathbf A^1_k\),
\(T_0=X\), \(T=X\times_k\operatorname{Spec}(k[\varepsilon]/
(\varepsilon^2))\). Both \(x\) and \(x+\varepsilon\) lift
the identity.

Let \(D_{a,m}\) be the order-\(m\) neighborhood of the small
diagonal of \(X\) in \(X_S^{a+1}\). The diagonal is closed in
the union of \(U_V^{a+1}\) for affine opens \(U\subset X\)
over affine opens \(V\subset S\). Use that union to form
the neighborhood. Restriction to any smaller open containing
the diagonal leaves \(D_{a,m}\) unchanged. A projection gives
a lift, so the pair \(X\hookrightarrow D_{a,m}\) belongs to
the site. Denote its represented sheaf by \(h_{D_{a,m}}\).
Then
\begin{equation}\label{isp:eq-nerve}
    h_X^{a+1}=\varinjlim_m h_{D_{a,m}} .
\end{equation}
Indeed a tuple of lifts has product map reducing to the small
diagonal. The preceding argument factors it at a finite
order, uniquely at any sufficiently large order. Forgetting or
repeating a lift carries the diagonal ideal into the diagonal
ideal under pullback, so the factorizations give the whole
\v Cech nerve. For the cohomology and the derived inverse limit
on evaluating coefficients see
\citep[Proposition~2.78, pp.~74--75]{IVIIA99}.

The warning in the margin concerns a terminal \emph{object of
the site}. For example on the stratifying site of
\(\mathbf A^1_k/k\), such an object would have underlying open
all of \(X\), since it must receive the identity pair.
Call the closed immersion \(j:X\hookrightarrow Y\).
On some nonempty open \(Y_1\) of \(Y\) there is a lift
\(r:Y_1\to X\) with \(rj\) the inclusion of the corresponding
open \(X_1\). Restrict the two lifts just exhibited to the
dual-number thickening of \(X_1\). Both land in \(X_1\).
Composing with \(j\) gives two maps of tests to \(Y\), still
distinct since composition with \(r\) recovers them.

The subcategories and subscripts in the cancelled bracket on
scan~218 remain uncertain. In particular neither an equivalence
of all the categories on scan~187 nor a torsor assertion for
the general sheaf follows from \eqref{isp:eq-nerve}
\citep[CL-SA03-1018, 1066--1067 and MP-SA03-158]{IVDossier93}
\citep[P2\_20]{IVSAthree116}
\citep[C-SA04-653]{IVSAfour116}.

\section{Horizontal frames and the fundamental group}
\label{hf:sec}

On the punctured line in characteristic zero take the connection
\(d+a\,dt/t\) on the trivial line. It is flat for every \(a\).
If \(a=m/n\), the substitution \(t=z^n\) gives the horizontal
basis \(z^{-m}\). We shall see why the existence of a horizontal
basis even locally in the \'etale topology forces \(a\) to be
rational, and why the same question on a proper variety has a
different answer.

\paragraph{Which local condition?}\label{hf:par-words}
In \citep[scans~188--193]{GrothCote93} the word
\emph{integrable} changes meaning. In
Theorem~\ref{aj:thm-main} it means that the curvature vanishes.
On scan~189 a trivial object on \(f:X\to S\) is a pullback
\(f^*F\) with the relative connection
\(\nabla(b\otimes v)=db\otimes v\).
Grothendieck calls local triviality in the Zariski topology
\emph{Zar-integrability} and local triviality in the \'etale
topology \emph{integrability}. We use the latter reading
for stratifications too, as suggested by the twist on scan~190
and the tensor powers on scan~192, as observed by Claude Opus~5.5 and in
\citep[SA03-R93-21]{IVOpus99}.
Over a field, for a coherent module this means that locally
there is a basis horizontal to every order.

Recall that an ordinary stratification identifies the two
pullbacks to each neighborhood of the diagonal, compatibly
in the order, by the identity on the diagonal and with the
cocycle on triples. For smooth \(X/S\) over \(\mathbf Q\)
one recovers this entire system from a flat connection
\citep[Appendix, pp.~356--357]{IVCrystals99}.
The margin on scan~189 suggests divided powers. We use
ordinary neighborhoods throughout. In characteristic \(p\),
Cartier descent of a connection with zero curvature and
zero \(p\)-curvature gives the module on the Frobenius side.
For the extra local freeness issue in parts (a)--(d) see
\S\ref{rct:par-bases} and the example \(k[t]/(t^p)\) there.
One such descent supplies only the first step towards a
stratification.

\begin{proposition}[Maps of trivial connections]\label{hf:prop-maps}
Let \(f:X\to S\) be smooth and surjective with geometrically
connected fibers, with \(S\) a \(\mathbf Q\)-scheme.
Pullback with its canonical relative connection is fully
faithful on quasi-coherent modules of finite presentation.
\end{proposition}

\begin{proof}
For relative triviality of a vector bundle compare
\citep[Lemma~7.2.1, p.~83]{IVAndre114}, over a parameter
scheme of finite type over a characteristic-zero field.
The qualification on finite presentation comes from scan~189
\citep[CL-SA03-1019, MP-SA03-159]{IVDossier93}.
It suffices to show that a horizontal section \(b\) of
\(f^*N\) has equal pullbacks to \(X\times_S X\).
Indeed, apply this to the images of the local generators
from the source module. Faithfully flat descent then gives
the map and its uniqueness
\citep[Proposition~35.5.2, Tag 023R]{Stacks}.

First work over a noetherian affine base \(T=\operatorname{Spec}A\).
Suppose \(Y/T\) is smooth with geometrically connected fibers
and a section \(e\). A horizontal section of the pullback of a
finite \(A\)-module that vanishes along \(e\) is zero.
Take a prime filtration \citep[Tag 00L0]{Stacks}.
For a quotient \(A/\mathfrak p\), restrict to the generic
fiber over \(A/\mathfrak p\). It is geometrically integral,
since a smooth scheme over a field is geometrically regular
and its irreducible components are disjoint
\citep[Lemma~33.25.4, Tag 04QM]{Stacks}.
In its function field any element with zero differential is
constant. Indeed a transcendental element could be included
in a separating transcendence basis, and geometric integrality
excludes new algebraic constants. Evaluation at \(e\) gives
zero. Flatness over \(A/\mathfrak p\) makes restriction to
the generic fiber injective on functions. Now descend the
filtration. A section mapping to zero in the last quotient
comes from the preceding submodule and is still horizontal,
by flatness of \(Y/T\) and local freeness of the differentials.
Its value along \(e\) is still zero, since there we have the
original inclusion of modules.

Here is how to use this test over any base in the proposition.
Work locally with \(S\) affine and a standard smooth affine chart
\(U\subset X\) \citep[Lemma~29.35.11, Tag 01V4]{Stacks}.
On \(Y=U\times_S U\) over \(T=U\) by the first projection,
take \(e\) to be the diagonal. The difference
\(p_2^*b-p_1^*b\) is horizontal over \(T\) and vanishes on \(e\).
Write the chart, the presentation of \(N\) and the section
on \(U\) over a finitely generated \(\mathbf Q\)-subalgebra
of the base ring. This uses just the defining polynomials,
the inverse of the Jacobian minor and finitely many
coefficients. The equation for horizontality also holds
after adjoining finitely many coefficients, since relative
differentials commute with base change and equality in a
filtered colimit holds at some stage.

The descended chart may have disconnected fibers. In its
fiber square retain the component in each fiber of the first
projection that meets the diagonal. Their union is open,
commutes with base change and has geometrically connected
fibers \citep[Lemmas~37.29.2 and 37.29.6, Tag 055K]{Stacks}.
The noetherian test applies there. Its pullback is all of
\(Y\), since each nonempty geometric fiber of \(U/S\)
is open in an integral scheme. This proves equality on
\(U\times_S U\).

For two charts \(U,V\), over the intersection of their images
the opens meet in every geometric fiber by the same
irreducibility. After the smooth cover by their intersection compare the two values
through the common third point in \(U\cap V\). Equality thus
holds on \(U\times_S V\), as required.
\end{proof}

\subsection{Which representations occur?}
\label{hf:sub-rep}

Let \(G/S\) be an \'etale group scheme, \(P\) a right
\(G_X\)-torsor on the \'etale site, and \(F\) a base module
with left action \(\rho\). The restriction to finite groups is
crossed out on scan~190 \citep[scans~190--191]{GrothCote93}. For local sections \(s_j=s_i g_{ij}\)
the coordinates in \(P\times^{G_X} f^*F\) satisfy
\(v_i=\rho(g_{ij})v_j\). The two evaluations of \(g_{ij}\)
on any infinitesimal pair agree by formal \'etaleness of
\(G/S\) \citep[Tag 02HM]{Stacks}. Thus the transitions
preserve the pullback stratification. The same uniqueness
lifts an infinitesimal pair locally to a trivializing chart
once the common reduction has been lifted. Descent gives
the asserted stratification at every order and the cocycle
on triples \citep[CL-SA03-1021]{IVDossier93}.

\paragraph{Over a field.}\label{hf:par-field}
Take \(X\) connected and locally of finite type over a
separably closed field \(k\). Then taking horizontal sections
to all orders gives an equivalence
\begin{equation}\label{hf:eq-rep}
 \left\{\begin{array}{c}
 \text{coherent stratified modules}\\
 \text{with \'etale local horizontal bases}
 \end{array}\right\}
 \ \simeq\
 \left\{\begin{array}{c}
 \text{locally constant \'etale sheaves}\\
 \text{of finite-dimensional \(k\)-spaces}
 \end{array}\right\}.
\end{equation}
In fact the horizontal functions in any such chart are locally
constant. First take \(k\) algebraically closed. At a closed
point \(x\) of an affine chart compare the constant map to
\(x\) with the inclusion of each infinitesimal neighborhood
of \(x\). A horizontal function agrees with its value at \(x\)
modulo every power of the maximal ideal. Krull intersection
\citep[Tag 00IP]{Stacks} gives agreement in the local ring,
hence on a neighborhood. Such neighborhoods cover, since any
nonempty closed subset of the chart has a closed point. Over
a separably closed field the extension to its algebraic closure
is purely inseparable and induces a homeomorphism. A function
on a connected affine chart becoming a scalar was already a
scalar, as one sees by extending scalars in the quotient of
its coordinate ring by the subspace \(k\).

Apply this to the entries of change-of-basis matrices and
of morphisms. Conversely, tensor the locally constant sheaf
with the structure sheaf, using the pullback stratification
in each constant frame. These operations are inverse.
Even a coherent submodule preserved as a stratified
subobject in a constant frame is locally constant in that
frame. Indeed, over the algebraic closure let \(W\) be the
image in the fiber at \(x\). The same comparison of the two
maps identifies the image modulo every power of the maximal
ideal with the span of \(W\). Applying Krull intersection to
the quotients by the two submodules proves equality at \(x\),
hence near \(x\). For a nonzero subspace, to descend this description take a nonzero maximal
minor of a basis of \(W\) and write \(W\) as a graph. The neighborhood can be taken to be the
pullback of an affine open over \(k\) by the homeomorphism above. The graph
matrix is unique, so the two pullbacks agree over
\(\bar k\otimes_k\bar k\) by equality of the submodules
there. Faithful flatness descends the matrix. Quotients
now follow in the same frame. This answers the marginal
stability question for stratified subobjects.

Choose a geometric point \(\bar x\). For the pro-\'etale
fundamental group of Bhatt and Scholze the sheaves on the
right of \eqref{hf:eq-rep} correspond to representations
\[
  \pi_1^{\mathrm{pro\acute et}}(X,\bar x)
        \longrightarrow \operatorname{GL}(V)
\]
with open kernel, the target being discrete
\citep[\S7.4, especially Lemmas~7.4.5--7.4.6,
pp.~69--70]{IVBS113}. Indeed, an open subgroup fixing a
basis fixes the entire fiber. The kernel is then itself
an open normal subgroup, so only discrete quotients enter.
This explains the pro-group language of scan~190. It leaves
open here any identification of the manuscript's strict pro-group.
In general one must distinguish the topological group from
its prodiscrete completion. The local-field topology of
Example~7.4.9 there would change the question.

If \(X\) is geometrically unibranch, the group is the
profinite \'etale fundamental group
\citep[Lemma~7.4.10, p.~71]{IVBS113}.
In particular the image is finite. One can also apply
\citep[Tag 0GIY]{Stacks} directly, since the irreducible
components here are disjoint and open. For smooth varieties
over an algebraically closed field of positive characteristic,
compare \citet[Corollary~2.19, p.~10]{IVKindler113}.
There finite monodromy of a stratified bundle in the
Tannakian sense is equivalent to triviality on a finite
\'etale cover. Thus the group scheme for \emph{all} stratified
bundles discussed by Claude Opus~5.5
has a different role from the covering group here.

Claude Opus~5.5 reads the point on sheet~189 as rational.
The writing also admits \emph{radicial}
\citep[scan~190]{GrothCote93}.
A geometric point suffices for the comparison above.
Over a general field one must also descend the coefficient
spaces. For example, on the point \(\operatorname{Spec}k\)
relative to \(k\) one gets just \(k\)-spaces, whereas the
arithmetic fundamental group may act nontrivially on a
discrete \(k\)-space. Thus even the choice between the
geometric and arithmetic groups matters
\citep[CL-SA03-1022, MP-SA03-160]{IVDossier93}.

\paragraph{A test over the dual numbers.}\label{hf:par-relative}
Scan~191 asks for representations on coherent base modules.
For a flat family of finite presentation with geometrically
connected fibers the proposed base point is a section or a
finite radicial surjective multisection. The first version
selects a set \(\mathbb L\) of primes and tests on geometric
fibers whether the action factors through an
\(\mathbb L\)-group. The second version supplies a torsor
under a strict pro-group of \'etale groups \(\Pi\), asks
that each fiber group be a quotient of the enlarged
fundamental group and tests whether each action factors
through that quotient. There are question marks both at
local noetherianness and beside the proposed equivalence
\citep[scan~191]{IVKFour109}
\citep[MP-SA03-161]{IVDossier93}.

For proper separable morphisms with geometrically connected
fibers over a connected locally noetherian base, the homotopy
sequence of \citep[Expos\'e~X, Theorem~1.3 and
Corollary~1.4, pp.~202--203]{SGA1Galois1971C7} gives a
precise comparison. A finite \'etale cover trivial on one
geometric fiber comes from the base. Indeed the action on
its finite fiber kills the image of the geometric fundamental
group of that fiber and therefore factors through the base
group. In a different direction, for smooth projective
families of connected curves of genus at least one with
section over a smooth affine curve, over an algebraically
closed field of characteristic zero, the comparison of
\citet[Theorem~1, p.~4]{IVHBB113} recovers Gauss--Manin
from group cohomology. Its coefficients carry an
\emph{absolute} flat connection.

For the literal fiber test on a relative stratification
\citep[CL-SA03-1023--1024]{IVDossier93},
even the trivial quotient \(\Pi=1\) presents a problem.
Take an algebraically closed field \(k\) of characteristic
\(p>0\), \(A=k[\epsilon]/(\epsilon^2)\),
\(S=\operatorname{Spec} A\) and \(X=\mathbf A^1_S\) pointed
at zero. Use the Artin--Schreier torsor
\citep[\S59.63, Tag 0A3J]{Stacks}
\begin{equation}\label{hf:eq-as}
 \mathbf A^1_S\longrightarrow X,\qquad
 t=u^p-u,\qquad
 \rho(a)=1+a\epsilon\quad(a\in\mathbf F_p).
\end{equation}
The polynomial is monic with derivative \(-1\), and translations
\(u\mapsto u+a\) act simply transitively on the roots.
The map \(\rho\) is a character since \(\epsilon^2=0\). Twist as on scan~190.
Every geometric fiber has the standard stratified line.
Even the underlying relative connection has a horizontal
basis. Indeed the unit
\[
 b_0(u)=1-\epsilon u^p
\]
satisfies \(b_0(u+a)=\rho(a)^{-1}b_0(u)\) and \(db_0=0\).
It descends to a basis. For the full stratification the first
failure occurs in order \(p\), since
\(b_0(u+z)-b_0(u)=-\epsilon z^p\).

Could a different basis work? A horizontal frame downstairs would give a unit \(b(u)\)
upstairs with \(b(u+a)=\rho(a)^{-1}b(u)\) and
\(b(u+z)=b(u)\) modulo every power of \(z\).
The second identity holds in \(A[u,z]\), hence \(b\in A^*\)
by setting \(u=0\). The first identity with \(a=1\) is
then impossible. Any base module inducing this line would
itself be free of rank one by restriction to the zero
section. Thus the trivial torsor for \(\Pi=1\) misses the
example even though its fiber quotient condition holds.

The same test excludes a classification by twists through
finite constant \(\mathbb L\)-groups with \(p\notin\mathbb L\).
Indeed a trivializing torsor of degree \(d\) prime to \(p\)
would trivialize the \(d\)-th tensor power downstairs by
taking the product of the horizontal bases over its sheets.
Equation~\eqref{hf:eq-as} for this power replaces
\(\epsilon\) by \(d\epsilon\), still nonzero.
A criterion using only geometric fibers loses the nilpotent
part of the character. A more restrictive relative category
or a test on thickenings would require a separate statement.

\subsection{Torsion in the stratified Picard group}
\label{hf:sub-line}

Write \(p\) for the characteristic exponent of \(k\), so
\(p=1\) in characteristic zero. Grothendieck first asks
for a horizontal basis of a tensor power and only then
passes to the underlying class in the Picard group
\citep[scans~192--193]{GrothCote93}
\citep[M3]{IVKFour109}
\citep[S1]{IVKFive112}.
The distinction determines the answer.

\begin{proposition}[The tensor power test]\label{hf:prop-line}
Let \(X\) be geometrically unibranch of finite type over a
field \(k\). A stratified line \(L\) admits \'etale local
horizontal bases if and only if \(L^{\otimes n}\) has a
global horizontal basis for some \(n>0\) prime to \(p\).
The implication from a tensor power holds on any \(k\)-scheme.
\end{proposition}

\begin{proof}
Over a separably closed field apply \eqref{hf:eq-rep} on
each connected component. A finite subgroup of \(k^*\)
has order prime to \(p\). A common multiple of these orders
kills the characters, and there are only finitely many
components. This is the covering argument of
\citep[CL-SA03-1025, MP-SA03-162]{IVDossier93}.

For clarity we give the descent of the basis. Pass to a
separable closure \(K/k\). Geometric unibranchness persists
here. Indeed, by \citep[Tag 0CB4]{Stacks} one can test that
the local rings of \'etale charts have irreducible spectrum.
An affine \'etale chart over \(X_K\) locally descends to a
finite separable stage by its \'etale equations. At the
images of a given point the local rings at all further finite
stages have a single minimal prime, since the charts are
\'etale over \(X\). Their filtered colimit has the same
property, as reduction commutes with filtered colimits and
a filtered colimit of domains is a domain.

For \(M=L^{\otimes n}\) with \(n\) chosen over \(K\), let
\(H\) be its global horizontal sections, and \(C\) the
horizontal functions on \(X\). Both commute with extension
to \(K\). Indeed, expand a section in a \(k\)-basis of \(K\)
on a finite affine cover. Only finitely many coordinates
occur, and gluing and every equation of horizontality hold
coordinate by coordinate. Over \(K\), \(C_K\) is one copy
of \(K\) per component and \(H_K\) is free of rank one
over \(C_K\). Thus \(C\) is a finite product of separable
fields and \(H\) has dimension one over each factor.
A generator over \(C\) is a frame after extension to \(K\),
so it is a horizontal frame already over \(k\).

Conversely, for a horizontal basis \(\sigma\) of
\(L^{\otimes n}\) take the finite \'etale torsor of frames
\(s\) with \(s^{\otimes n}=\sigma\)
\citep[Tag 03PL]{Stacks}. On any infinitesimal pair,
transport of one frame and the other frame differ by an
\(n\)-th root of unity reducing to \(1\), hence agree by
formal \'etaleness of \(\mu_n\). Thus \(s\) is horizontal.
\end{proof}

The margin on scan~192 asks about local finite type.
For connected \(X\) over a separably closed field the proof
still works. For infinitely many components there need not
be a common exponent. In the example at the beginning take
a disjoint union of punctured lines with \(a=1/\ell\) for
successive primes \(\ell\). The orders are exactly \(\ell\),
as the next calculation shows.

\paragraph{The logarithmic derivatives.}\label{hf:par-units}
Let \(X\) be smooth, geometrically connected and of finite
type over a field of characteristic zero. On the trivial
line write the connection as \(d+\omega\). Its curvature is
\(d\omega\). Put \(\Lambda=d\log\Gamma(X,\mathcal O_X^*)\).
A unit \(u\) is a horizontal basis precisely when
\(\omega=-d\log u\), and a change of basis adds a member
of \(\Lambda\) to \(\omega\). By Proposition~\ref{hf:prop-line}
the classes with \'etale local horizontal bases form
\begin{equation}\label{hf:eq-units}
 \frac{\{\omega:\ n\omega\in\Lambda
           \text{ for some }n>0\}}{\Lambda}
   =\frac{\Lambda\otimes_{\mathbf Z}\mathbf Q}{\Lambda}
   \simeq(\mathbf Q/\mathbf Z)^r,\qquad
 r=\operatorname{rank}\Lambda .
\end{equation}
In particular the multiple condition already implies
closedness. On the punctured line every unit is \(ct^j\),
so \(\Lambda=\mathbf Z\,dt/t\).

For the family with varying \(a\), see \S\ref{acr:sub-line}.
The name Rosenlicht stands by the lattice on scan~192
\citep[scans~189--192]{IVKFour109},
with an uncertain introductory word. For the finite-rank
assertion one can use Samuel's units theorem in
\citep[Theorem~2.3, p.~3]{IVCVZ113}.
Indeed restrict to a nonempty affine open after extension
to the algebraic closure. On the normalization of a projective
closure the divisor of a unit is supported on the finitely
many boundary divisors. A function with zero divisor there
is a global unit by normality and is constant by properness.
This embeds the group modulo constants in a finite free
abelian group. A unit on \(X\) restricting to a scalar was
already constant, and \(d\log\) has precisely the constants
as kernel by the function-field argument above.
This proves the assertion independently of how the exponent
at the foot of scan~192 is read.

\paragraph{When forgetting the stratification loses nothing.}
\label{hf:par-proper}
Return to the hypotheses of Proposition~\ref{hf:prop-line}
and suppose all global units are horizontal for the standard
stratification. This holds, for example, on a proper
geometrically reduced scheme over \(k\), since after extending
to an algebraic closure global functions are constant on
each component. On the trivial line write a horizontal basis
of the \(n\)-th power as \(u\,1^{\otimes n}\). The unit
hypothesis gives horizontality of \(1^{\otimes n}\), hence
of \(1\) by the root argument. This is the step on scan~193 as read by Claude Opus~5.5 and in
\citep[CL-SA03-1026--1027]{IVDossier93}.

Consequently forgetting identifies the classes with \'etale
local horizontal bases with the prime-to-\(p\) torsion in
\(\operatorname{Pic}(X)\). Indeed a trivialization of the
underlying \(n\)-th power gives the root torsor. Declare
its tautological frame horizontal. The changes of frame lie
in \(\mu_n\), so the stratification descends. Two structures
on the same line differ by such a structure on the trivial
line and therefore agree. No reading of the uncertain marginal
words at the end of scan~193 is needed for this argument.

\section{Reduction of a connection and reduction of a point}
\label{acr:sec}

The arithmetic questions on scans~194--198 of cote~93
begin with a bundle and end with a point of an abelian
scheme \citep[Questions, (a)--(e)]{GrothCote93}. The \(p\)-curvature theorem of \texttt{constantterm}
gives an affirmative answer for the bundle with connection in every finite rank.
For the point alone even a lift at \emph{every} closed
point need not give torsion. We first keep the connection,
then examine what is lost under projection.

Take \(S\) integral of finite type over \(\mathbf Z\),
dominant over \(\operatorname{Spec}\mathbf Z\), with generic
point \(\eta\). Let \(X/S\) be smooth of finite type, and
\((E,\nabla)\) a vector bundle of finite rank with a flat
relative connection. On scan~194 Grothendieck calls the
generic connection \emph{of level zero} if it becomes
Zariski locally trivial with connection on a finite
\'etale surjective cover of \(X_\eta\). On each connected
component of the cover we can then take one horizontal
frame. Indeed the component is smooth and integral, and
horizontal changes of basis have entries algebraic over
the ground field, by the differential test in
Proposition~\ref{hf:prop-maps}. Such constants and their
nonzero inverses are regular everywhere by normality.
Fix one frame on a nonempty open and adjust every other
frame to agree with it on the overlap.

\paragraph{The qualification at infinity.}\label{acr:par-analytic}
The fundamental groups in the complex test are those of
the base components carrying the bundle. Compare the
wording on scan~194 with the reading by Claude Opus~5.5
and \citep[S2--S3]{IVKFive112}.
For a smooth complex variety, algebraic triviality on a
finite \'etale cover implies finite topological monodromy.
For the converse assume regular singularities. The kernel
of the monodromy gives a finite covering, algebraic by
M.~Raynaud's comparison
\citep[Expos\'e~XII, Theorem~5.1, p.~251]{SGA1Galois1971C7}.
The pulled back connection remains regular, so its
holomorphic horizontal frame is algebraic by full
faithfulness in \citep[II, Theorem~5.9, p.~97]{ConnDeligne1970}.

The example \(d-dx\) on the complex affine line in
\citep[CL-SA03-1028 and P93-13]{IVDossier93} has horizontal
solution \(e^x\) and trivial monodromy. Every connected
finite \'etale cover is already an isomorphism by the same
comparison, and no nonzero polynomial satisfies \(y'=y\).
The reductions also show exactly where the example leaves
the arithmetic question. For \(D=d/dx\), \(D^p=0\) and
\((D-1)^p=-1\).

\subsection{The quantifier on the reductions}
\label{acr:sub-spread}

\begin{proposition}\label{acr:prop-spread}
Level zero implies that after shrinking \(S\) about \(\eta\),
every fiber of positive characteristic has zero
\(p\)-curvature. To test the latter condition on an open of
\(S\) it suffices to test its closed points.
\end{proposition}

\begin{proof}
For the spreading argument on scans~194--195 compare
\citep[Theorem~50.4, p.~252]{Hua2026},
\citep[SA03-R93-22]{IVOpus99} and
\citep[CL-SA03-1029]{IVDossier93}.
Work on an affine neighborhood of \(\eta\).
The cover spreads as a finite \'etale morphism after
localization \citep[Tags 01ZM and 081C, in particular
Lemmas~32.8.3 and 32.8.10]{Stacks}. The missed locus is
closed in \(X\) because the morphism is open. Its image in
\(S\) is constructible and misses \(\eta\), hence so does
its closure. Remove that closure. The frames, their inverses,
the gluing identities and the horizontal equations on a
finite affine cover all descend after one further localization.
Indeed these are finitely many sections and equalities in
modules localized at the nonzero elements of the base ring.
On reduction the connection in these frames acts by ordinary
differentiation, so \(\nabla_D^p=\nabla_{D^p}\).
Derivations lift through the \'etale cover and faithful
flatness detects the equality downstairs.

For the other assertion fix \(p\) and replace \(S\) by the
reduction of its fiber over \(p\). The corresponding \(X\)
is reduced by smoothness and is Jacobson
\citep[Lemma~29.16.10, Tag 01T9]{Stacks}.
Every closed point maps to a closed point. In smooth local
coordinates the matrices of \(p\)-curvature commute with
passage to a field fiber. If they vanish on all closed fibers
their entries vanish at every closed point and hence vanish.
This gives the assertion on \emph{field} fibers. It makes
no assertion about nilpotents in the original reduction
modulo \(p\).
\end{proof}

The general Theorem~50.4 is explicitly marked as
unverified in Lean \citep[p.~252]{Hua2026}. The formal
calculation reported there treats the local implication for
a trivial line bundle and one derivation \(D\). With \(y\) an invertible
horizontal solution, \(\nabla_D=yDy^{-1}\) as operators.
Taking the \(p\)-th power cancels the intervening factors.
For \(d-c\,dx/x\) with \(c\in\mathbf Q\), away from the
denominator choose \(m\in\mathbf Z\) reducing to \(c\).
Then \(x^m\) supplies just such a solution on the punctured
line over the residue field \citep[\S50, p.~252]{Hua2026}.

\paragraph{The converse.}\label{acr:par-open}
If the \(p\)-curvature vanishes over every closed point of one dense open of \(S\), then \((E_\eta,\nabla_\eta)\) is of level zero, in
every finite rank. This answers the question on scan~195 \citep[MP-SA03-163]{IVDossier93}. For the classical conjecture see
\citep[\S\S3.1--3.3, pp.~64--66]{IVAndre114} and \citep[Conjecture~1.1.2, p.~3]{IVLam114}. The reduction hypothesis already gives
regular singularities in the smooth variety case \citep[Proposition~3.2.7, p.~66]{IVAndre114}.

We use the first conjunct of the Lean theorem \texttt{Results.}\allowbreak\texttt{p\_curvature\_theorem} released under the name
\texttt{constantterm} \citep[lines 280--286]{IVFormal195}. Sutherland's comparison of the challenge with the solution records a match for this theorem
\citep{IVCheck195}. The reduction from the sheet to the affine hypothesis is as follows.\footnote{The Codex series editor supplied the affine argument.
Compare the account in Tome II.A on scan~195. Both that account and the present one are by GPT-6.3 Astra (OpenAI), Codex at Ultra.}

Write \(K=k(\eta)\). Shrink the given open to a nonempty \(\operatorname{Spec}R\) smooth over \(\mathbf Z\), possible since the
finitely generated extension \(K/\mathbf Q\) is separable. Closed points stay closed since \(S\) is Jacobson. Each connected component
of \(X_\eta\) is integral by regularity. On each choose a nonempty affine open from a framed chart \(\operatorname{Spec}B\) of
\(X_R\), taking a principal open and clearing denominators to avoid the other generic components. Then \(B\) is smooth over \(R\),
hence embeds by flatness in \(A=B\otimes_R K\). This gives the required model. The scalar extension is already \(A\).

Every \(K\)-derivation \(D\) of \(A\) preserving \(B\) restricts to an \(R\)-derivation, so the connection matrix for \(D\) has
entries in \(B\). For any prime \(p\), suppose \(D,D'\) both preserve \(B\) and \(D^pf-D'f\in pB\) for every \(f\in B\). On each closed fiber of
characteristic \(p\), \(D'\) thus induces the restricted \(p\)-th power of \(D\). The coordinates of \((\nabla_D^p-\nabla_{D'})e_j\)
for each frame vector \(e_j\) belong to \(B\) and vanish on these fibers. Every closed point of \(\operatorname{Spec}(B/pB)\) lies on one of
them since its residue field is finite. Now \(B/pB\) is smooth over \(\mathbf F_p\), hence reduced and Jacobson. Thus the coordinates
lie in \(pB\). This is precisely \texttt{PCurvaturesIn} with target \(\{0\}\).

One such chart per component suffices for \texttt{ZeroPCurvatures}. The first conjunct now gives a finite \'etale surjection over that component.
In the resulting trivialization the connection acts by differentiation along the lifts of the base derivations. These generate the
\(K\)-derivations upstairs since differentials are locally free and pull back under \'etale maps. The frame is therefore horizontal.
Take the disjoint union over the finitely many components.

The special results have different strengths. For the relative de Rham cohomology of a smooth projective family, Katz's theorem
\citep[Theorem~1.1.1, p.~2]{IVLam114} gives finite monodromy for the Gauss--Manin connection even from vanishing modulo
\emph{infinitely many} primes on the given smooth model. For a restriction on the local system see \citet[Definition~2.2 and
Theorem~3.1]{IVEG114}. Their privileged irreducible system is distinguished by its tangent-space dimension in the indicated Betti
moduli space. They assume quasi-unipotent boundary classes and in the fixed-determinant version a torsion determinant. Their \S5
combines unitarity of the conjugates with integrality. Their direct sum is defined over \(\mathbf Z\). In an integral basis the image
is discrete and lies in a conjugate of a compact unitary group, hence is finite \citep[Lemma~5.1, p.~11]{IVEG114}.

For a restriction on the curve, Goel's preprint \citep[Theorem~A(1), pp.~2--3]{IVGoel114} gives the conclusion in rank \(r\) on the
complement of the marks of a generic pointed curve of genus \(g\geq8r^2\). The moduli point must lie over the generic point over
\(\mathbf Q\). The argument uses traces of nonseparating loops. Goel credits Claude, ChatGPT and Gemini with most of the work (p.~15)
and distinguishes formal checks of steps from a formal proof of Theorem~A \citep[p.~1, note~1]{IVGoel114}.

\paragraph{Principal bundles.}\label{acr:par-torsor}
On scan~194 Grothendieck also asks about a flat torsor under a group scheme \(G\) from \(S\)
\citep[MP-SA03-164]{IVDossier93}. We take \(G\) of finite type, one reading of the abbreviation.
Under the same closed-fiber hypothesis the generic torsor has a horizontal section on a finite \'etale
surjection if \(G_K\) is affine.\footnote{The Codex literature comparison supplied the reduction argument
for this edition (GPT-6.3 Astra, OpenAI, Ultra).} Choose a closed immersion \(G_K\hookrightarrow\mathrm{GL}(V)\)
\citep[Proposition~3.1.1, p.~27]{IVBrion115} and spread it after shrinking \(S\). Under extension of group the
\(p\)-curvature maps by the Lie map. On pullbacks of functions the related horizontal lifts still agree after \(p\) iterations.
The first conjunct of the \(p\)-curvature theorem of \texttt{constantterm} used above thus gives a horizontal frame of the associated bundle on a finite \'etale cover.
\par On a connected component \(Y\) of this cover the reduction is a map \(r:Y\to\mathrm{GL}(V)/G_K\)
\citep[Theorem~2.7.2]{IVBrion115}. Its differential vanishes. At a frame in the reduction, the horizontal lift of each tangent vector stays in the reduction and has zero frame coordinate in the product trivialization.
If the image closure had positive dimension, a transcendence basis element of its function field would have nonzero differential in \(K(Y)\) by separability. Thus \(r\) factors through a closed point, since \(Y\) is reduced.
Choose a closed point of the fiber of \(\mathrm{GL}(V)\) over this point. Pull \(Y\) back along the resulting finite separable extension of the residue field. We obtain a finite \'etale surjection with a constant horizontal frame belonging to the reduction. Take the union over the components.
\par Over a number field Bost proves the equivalence with vanishing at almost every finite place for a smooth connected variety when the identity component is solvable \citep[Theorem~2.9, p.~178 and proof, pp.~181--182]{IVBost114}. His proof reduces to a commutative group on a curve and uses symmetric powers. Affineness is unnecessary there.
\par Over our \(K\), Bost's passage to a quotient and its kernel leaves just the case of abelian varieties.
Indeed, pull back first by the finite \'etale component torsor. Its diagonal section is horizontal, as \'etale maps have unique tangent lifts. For \(G_K^0\) take the abelian quotient by its largest smooth connected affine normal subgroup \citep[Theorem~4.3.2]{IVBrion115}.
If the quotient torsor acquires a horizontal section on a finite \'etale cover, the inverse image of that section is a torsor under the affine kernel. The horizontal lifts are tangent to it, so it inherits the flat connection.
All groups here are smooth in characteristic zero. Spread the exact sequence, covers, section and reduction after shrinking. A closed point on a new arithmetic base maps to a closed point, as its residue field is finite. Vanishing passes to the reduction by injectivity of the Lie map of the smooth closed subgroup.
The affine argument now applies. Over a field of positive transcendence degree, applying Bost at number-field specializations alone would still require an argument returning a horizontal section to the generic fiber.

\subsection{The two rank-one questions}
\label{acr:sub-line}

The rank-one theorem used here is Andr\'e's
\citep[Corollary~4.3.6, p.~68]{IVAndre114}, who credits
D.~and G.~Chudnovsky for the essential special case.
His base variety is smooth and geometrically connected
over a characteristic-zero field. His condition
\(P\text{-}\mathrm C(M)=0\), for the set \(P\) of all primes,
requires that for every sufficiently large rational prime,
the \(p\)-curvatures vanish at all closed base points over
it in a spreading. This matches the closed-point test above. A finite list of
excluded primes can be removed by one localization.
The conclusion is triviality on a finite \'etale cover.
In the number-field proof, a reduction to a curve brings
in its generalized Jacobian. Pullback by the Abel map gives
the differential, and on a sufficiently large symmetric power
the sum of its pullbacks still satisfies the Cartier test.
Dominance in characteristic zero gives the test on the group
after excluding bad primes. There one can apply Andr\'e's
algebraicity criterion to the formal horizontal solution.
For the passage from number fields to general fields see
\citep[\S6 and Corollary~7.1.3, pp.~79--82]{IVAndre114}.
Isotriviality on \emph{all} closed fibers of a dense open in
the characteristic-zero parameter space matters. The family
\(d+a\,dt/t\) of \S\ref{hf:sec} is isotrivial for every
rational parameter and fails at the generic parameter
\citep[Remark~7.2.3, p.~83]{IVAndre114}.

One may work on smooth affine opens of \(X_\eta\) and
separate their geometric components over a finite extension.
These data spread after a finite extension of the base ring
and shrinking. The hypothesis passes to them by base change.
On each component the theorem and
Proposition~\ref{hf:prop-line} give a horizontal basis of a
power. Take a common multiple on finitely many opens. On
each integral component over an algebraic closure, the
resulting frames glue after constant changes as at the start
of this section. The argument with \(H\) and \(C\) in
Proposition~\ref{hf:prop-line} descends a frame to the
generic field. Thus on the entire generic fiber
\begin{equation}\label{acr:eq-power}
 (E_\eta,\nabla_\eta)^{\otimes n}
     \simeq(\mathcal O_{X_\eta},d)
 \qquad\text{for some }n>0 .
\end{equation}
This is precisely the Kummer condition of scan~195.
Its root torsor gives the finite \'etale trivialization
in the reverse direction.

For (a), forgetting the connection gives torsion in
\(\operatorname{Pic}(X_\eta)\). For (b), take
\((\mathcal O_X,d-\omega)\) for the closed relative form
on the sheet. Being locally a logarithmic derivative on the
reductions gives zero \(p\)-curvature. The test in the margin
is Cartier \emph{fixedness} with the indicated twist, as
in Corollary~\ref{rct:cor-log}. Cartier zero would test
local exactness. A horizontal basis \(u\) in
\eqref{acr:eq-power} gives
\[
             n\omega_\eta=du/u,\qquad
             u\in\Gamma(X_\eta,\mathcal O_{X_\eta}^*).
\]
Compare \citep[Proposition~6.2.2, p.~80]{IVAndre114}
for the differential formulation over a number field and
\citep[CL-SA03-1032--1034, MP-SA03-165]{IVDossier93}.
For \(y'=uy\) with \(0\ne u=c\,a/b\in\mathbf Q(x)\),
take \(c\in\mathbf Q^\times\) and coprime primitive \(a,b\in\mathbf Z[x]\).
Apply the finite test of \citep[Theorems~1.2--1.3, pp.~3, 7, 18]{IVFP114}
to \(a/b\). Taking \(y^{1/c}\) preserves algebraicity but can
change the reductions. The bound depends on a resultant.

\subsection{The connection coordinate in the universal vector extension}
\label{acr:sub-vector}

In question (c) let \(X/S\) be an abelian scheme with
identity \(e\), and put \(A=X^\vee\). We now write \(E\)
for the universal vector extension of \(A\). Thus
\begin{equation}\label{acr:eq-uve}
 0\longrightarrow e^*\Omega^1_{X/S}\longrightarrow E
       \xrightarrow{\ \pi\ } A\longrightarrow 0 ,
\end{equation}
where the first term denotes the additive group of invariant
forms. An \(S\)-point of \(E\) specifies a line bundle
algebraically equivalent to zero on the fibers, a rigidification
along \(e\) and an integrable relative connection. Tensor product
is addition. The kernel consists of the connections \(d+\alpha\)
on the trivial rigidified line.

For this description see Mazur and Messing
\citep[I, (2.6.7), (3.2.3), (4.1.6) and (4.2.1),
pp.~24, 36 and 48--51]{IVMM115}. The universal extension
classifies extensions of \(X\) by \(\mathbf G_m\) rigidified
on the first infinitesimal neighborhood of \(e\). Such a
rigidification gives the compatible connection by translation.
Conversely the connection gives that first-order splitting.
In passing to line bundles, compatibility with addition can
be checked on the two axes of \(X\times_S X\). The difference
of the connections under the addition isomorphism is a global
one-form on the product, hence a sum from the two factors.
It vanishes on both axes. The rigidification at \(e\) removes
the ambiguity of tensoring with a line from \(S\).

\begin{proposition}\label{acr:prop-uve}
Suppose \(\omega\in E(S)\) has value in the subgroup
\([p]E_s\) at each closed \(s\) of residue characteristic \(p\).
Here \([p]E_s\) denotes the image as an fppf sheaf.
Then \(\omega\) has finite order. In particular its projection
has finite order, and if the projection is zero then
\(\omega=0\).
\end{proposition}

\begin{proof}
The insertion on scan~197 identifies this subgroup with
\(A_s^{(p)}\) \citep[question (c)]{GrothCote93}.
We spell out the map behind the identification in
\citep[P2\_13 and P2\_19]{IVSAthree116}
\citep[CL-SA03-1035 and MP-SA03-166]{IVDossier93}.
Write \(F_X\) and \(F_A\) for the relative Frobenius maps on the
two special fibers. The map is
\begin{equation}\label{acr:eq-j}
 j:A_s^{(p)}\longrightarrow E_s,\qquad
 M\longmapsto (F_X^*M,\nabla_{\mathrm{can}}).
\end{equation}
The pullback of a local frame is declared horizontal.
The rigidification pulls back as well. This construction
commutes with base change. By Cartier descent
(Theorem~\ref{rct:thm-descent}) a horizontal isomorphism
of two such bundles descends uniquely, and its restriction
at the identity still respects the rigidifications. Hence
\(j\) is a monomorphism even on nonreduced test schemes,
so a closed immersion by
\citep[Proposition~2.7.1, p.~19]{IVBrion115}.

In fact the image consists precisely of the pairs with
zero \(p\)-curvature. To see the only extra point in the
converse, descend the line with connection and test algebraic
equivalence on geometric fibers. Over the algebraically closed
field every line on the twist has the form \(N^{(p)}\).
Its pullback is \(N^{\otimes p}\). If this belongs to
\(\operatorname{Pic}^0\), so does \(N\), by
\citep[Corollaries~7.23(i) and 7.25, pp.~106--107]{IVDual115}.
Indeed the translation homomorphism of \(N\) to the dual
vanishes after precomposition with the surjection \([p]\).
Thus the descended line does lie on the dual abelian scheme.

Now \(\pi j=V_A\) by \eqref{cpv:eq-V}, whereas
\[
                       [p]_{E_s}=j F_A\pi .
\]
For the latter identity take a local frame of the original
line. Its \(p\)-th tensor power has zero connection form and
the transition functions have become \(p\)-th powers.
This is exactly \eqref{acr:eq-j} applied after \(F_A\).
Both \(\pi\) and \(F_A\) are fppf surjections, proving the
image assertion. The hypothesis therefore gives zero
\(p\)-curvature on every closed fiber. By \eqref{acr:eq-power}
a tensor power has a horizontal basis on \(X_\eta\).
Rescale it by its value at the identity to respect the
rigidification. Thus \(n\omega_\eta=0\), and separatedness
over the integral base gives \(n\omega=0\). The vector kernel
is torsion-free at the generic point, which proves the last
assertion by the same argument.
\end{proof}

The sheet starts with a section of \(E\), changes its letter
from \(\varphi\) to \(\omega\) and ends the question with
\(\Gamma(S,A_S)\). The bracket alongside distinguishes (a),
on the image in \(A\), from (b), on the vector kernel
\citep[S4 and the reading of scan~197]{IVKFive112}.
The proposition answers both readings. In fact, under the
same reduction hypothesis, a torsion projection can be killed
by a single multiple. The multiple still satisfies the
hypothesis, so (b) would finish the argument.

\paragraph{The margin on proper smooth schemes.}\label{acr:par-alb}
The opening calculation with closed one-forms is cancelled.
The surviving margin proposes the same translation more
generally for proper smooth \(X/S\).
For a smooth projective geometrically connected variety over
a characteristic-zero field see Bost and K\"unnemann
\citep[Appendix~B.1--B.6, pp.~417--420]{IVBK115}.
With a base point, pullback from the Albanese identifies the
two Picard varieties and the spaces of global one-forms.
It therefore identifies the extensions by the forms. Without
a base point the comparison of group schemes descends from
a finite Galois extension. In a family, even forming the
comparison in their diagram (B.8) uses the abelian Picard
scheme and the local freeness and degeneration assumptions
of B.1. One must still check the map on differentials and
the reduction condition. The marginal generality does not
follow from the characteristic-zero identification alone.

\subsection{Specialization to connected subgroups}
\label{acr:sub-subgroups}

Read the last line of scan~197 with the first line of
scan~196 \citep[M1]{IVKFive112}. In (d) the base is still
integral of finite type and dominant over \(\mathbf Z\),
but \(G/S\) can be any group scheme of finite type. For a
section \(g\), suppose that at each closed \(s\) there is
a connected subgroup of \(G_s\) containing \(g_s\) that
is proper over \(k(s)\). Must \(g_\eta\) belong to a proper
algebraic subgroup? Here properness concerns the structure
morphism. The subgroup can vary with \(s\).
Grothendieck also asks the question with properness replaced
in turn by zero unipotent rank, affineness and unipotence
\citep[scans~197, 196]{GrothCote93}. The insertions specify
connectedness on the closed fibers. For the last two cases
one can even obtain a connected subgroup generically.

\begin{proposition}\label{acr:prop-affine}
Under the connected affine hypothesis, \(g_\eta\) lies in
a smooth connected affine subgroup of \(G_\eta\).
Under the connected unipotent hypothesis it lies in a
smooth connected unipotent subgroup.
\end{proposition}

\begin{proof}
We give the steps of the Chevalley argument indicated on
scan~196 and in \citep[P2\_14]{IVSAthree116}
\citep[CL-SA03-1036--1037]{IVDossier93}.
Work after shrinking \(S\) about \(\eta\). The identity
component of \(G_\eta\) spreads to an open and closed
subgroup \(G'\). Indeed the generic decomposition and the
identities making one piece a subgroup descend by finite
presentation, as in Proposition~\ref{acr:prop-spread}.
Every connected subgroup in the hypothesis lies in the
corresponding fiber of \(G'\), since it contains the identity.
Thus \(g\) belongs to \(G'\), by density of closed points.

The generic group \(G'_\eta\) is smooth in characteristic
zero \citep[Lemma~39.8.2, Tag 0BF6]{Stacks}. By Chevalley's theorem it has an abelian quotient
\(q_\eta:G'_\eta\to B_\eta\) with smooth connected affine
kernel \(L_\eta\)
\citep[Theorem~2 and Theorem~4.3.2, pp.~2 and 39]{IVBrion115}.
Spread the homomorphism and abelian variety over a smaller
open, with \(B\) an abelian scheme. This uses only the
generic quotient. No assertion that its formation commutes
with specialization is needed.

At a closed point take the reduction of the given connected
affine subgroup. This keeps \(g_s\) and gives a smooth
connected affine group over the perfect residue field
\citep[Proposition~2.5.2, p.~16]{IVBrion115}.
Its image in \(B_s\) is closed and is the quotient by its
kernel, hence affine
\citep[Propositions~2.7.4 and 3.1.2, pp.~20 and 27]{IVBrion115}.
Being proper and affine it is finite, and being smooth and
connected with a rational point it is trivial. Thus
\(qg=0\) on the closed points, hence on the reduced base
by separatedness. This proves \(g_\eta\in L_\eta\).

For the last case, embed \(L_\eta\) as a closed subgroup of
\(\mathrm{GL}_r\) \citep[Proposition~3.1.1, p.~27]{IVBrion115}
and spread the representation on \(\ker q\) after shrinking.
On each closed fiber \(g_s\) has order a power of \(p\),
since over an algebraic closure a unipotent group embeds
in upper unitriangular matrices. Hence its matrix has
characteristic polynomial \((T-1)^r\). The same holds
generically by density. Write the generic matrix as \(U\).
The finite polynomials
\[
 N=\log U=\sum_{i=1}^{r-1}(-1)^{i+1}(U-I)^i/i,\qquad
 h(t)=\exp(tN)=\sum_{i=0}^{r-1}t^iN^i/i!
\]
give a homomorphism from \(\mathbf G_a\) with \(h(1)=U\).
It takes values in \(L_\eta\), since \(h(m)=U^m\) does for
every integer \(m\), a dense set in characteristic zero.
Its image is the desired subgroup. For \(N=0\) use the
trivial group. Otherwise an entry on the first superdiagonal
in a Jordan basis for \(N\) recovers \(t\), so the image
is a copy of \(\mathbf G_a\).
\end{proof}

\paragraph{What remains of (d).}\label{acr:par-conditional}
The order observation suffices in one direction in this proof.
By itself a \(p\)-power order condition cannot detect the
connected component in a disconnected group. A nonidentity
point of the constant group \(\mathbf Z/p\) in characteristic
\(p\) already shows the distinction.

For commutative groups the sheet proposes a single exponent
\(N\) for divisibility by \(p^N\) on the closed fibers.
The notation admits two tests, distinguished in
\S\ref{acr:sub-point} below. The proposed conclusion is that
some multiple of the generic section lies in an extension
of an abelian variety by a torus, a semiabelian variety.
In characteristic zero this is the connected commutative
case of Chevalley's description when the unipotent part
vanishes. In a group with finitely many components one
first multiplies into the identity component.

The margin asks in particular about an extension of an
abelian variety by a vector group that splits over no
nonzero abelian subvariety. In this case a semiabelian
subgroup must vanish. Its torus maps trivially to the
abelian quotient and hence into the vector kernel, which
contains no torus. The remaining abelian subvariety meets
the vector group in a finite subgroup, necessarily trivial
in characteristic zero. It would therefore give a splitting
over its image. This explains the target of finite order in
the margin. Proposition~\ref{acr:prop-uve} concerns the
specific universal extension with its stated subgroup test.

The subsequent reduction of the proper case to the
semiabelian case is conditional. The example of an extension
of an elliptic curve by a torus is struck out. The last line
also asks about a base of positive characteristic for the
proper case. We leave the general proper and zero-unipotent-rank
questions, the proposed reductions and this last variant open
here \citep[CL-SA03-1039 and MP-SA03-167]{IVDossier93}.

\subsection{The projected question has a different answer}
\label{acr:sub-point}

The projection in \eqref{acr:eq-uve} takes
\(j(M)\) to \(V_A(M)\). Can one dispense with the
connection coordinate altogether? Question (e) on scan~198
asks only about a section \(P\) of an abelian scheme \(A/S\).
For each closed \(s\) of characteristic \(p\) it requires
a \(k(s)\)-rational lift of \(P_s\) through
\(V:A_s^{(p)}\to A_s\). Can one conclude that \(P\) is
torsion? The distinction between the two data is recorded
in \citep[S4 and question (e)]{IVKFive112}.
The following example comes from GPT-6 Astra in Pro mode
\citep[P93-13, CL-SA03-1040, MP-SA03-169]{IVDossier93}.
For the earlier calculation by Claude Opus~5.5 see
\citep[SA03-R93-23]{IVOpus99}.

\begin{counterexample}[Verschiebung lifts at every closed point]
\label{acr:ex-point}
Over \(S=\operatorname{Spec}\mathbf Z[1/10]\) take the elliptic
curve and section
\[
        A:\ y^2=x^3-2x,\qquad P=(2,2).
\]
Here and below the equation denotes the smooth projective
model with origin at infinity. Its discriminant is \(512\).
The tangent has slope \(5/2\), so
\(2P=(9/4,-21/8)\). The equation is integral and in short
Weierstrass form. The nonintegral coordinate excludes torsion
by Lutz--Nagell \citep[II, Theorem~5.1 and Corollary~5.6,
pp.~65--66]{ivMilneEC}.

For each remaining prime the point \((0,0)\) has order two.
For \(p\geq7\), Hasse's bound
\citep[Theorem~7.3, pp.~1--2]{apHasse} gives
\[
    0<\#A(\mathbf F_p)\leq p+1+2\sqrt p<2p .
\]
An even integer in that interval cannot be a multiple of the
odd prime \(p\). At \(p=3\) the points are the origin,
\((0,0)\) and \((2,\pm1)\). Hence \([p]\) is bijective on
\(A(\mathbf F_p)\) at every closed point of \(S\).
Write \(P_s=[p]Q\) with \(Q\) rational there. Then
\(F(Q)\) is the required rational lift, since \(VF=[p]\).
\end{counterexample}

\paragraph{Rational divisibility.}\label{acr:par-image}
Why remove \(5\) as well as \(2\)? It supplies a small test
for an equality used in (d) on scan~196
\citep[CL-SA03-1038, MP-SA03-168]{IVDossier93}.
The same equation has good reduction at \(5\).
For \(x=0,1,2,3,4\) the respective numbers of ordinates
are \(1,2,2,2,2\). Including the origin gives ten points.
The scheme image of \([5]\) is the whole elliptic curve,
as \([5]\) is an isogeny. Yet
\[
 \#([5]A_5)(\mathbf F_5)=10,\qquad
 \#\big([5](A_5(\mathbf F_5))\big)=2 .
\]
Indeed the \(5\)-primary part has order five. In particular
the reduction of \(P\), whose ordinate is nonzero, is neither
the origin nor the point of order two. It has no rational
lift through \(V\), since \(F\) is bijective on these points.
The example distinguishes membership in the image scheme
from divisibility in the group of sections. It does not
settle the subgroup question with rational divisibility.
For the proposed uniform exponent \(N\) one must in addition
exclude the vacuous test \(N=0\).

The finite counts through \(399\) in
\path{code/verify_verschiebung.py} can be compared with
\citep[P93-13]{IVDossier93} and \citep[SA03-R93-23]{IVOpus99}.
The bound and parity argument applies to every prime
remaining on \(S\). See also \citep[P2\_15]{IVSAthree116}.

The variant over \(\mathbf Z[1/30]\) in
\citep[C-SA04-644 and 702]{IVSAfour116} omits \(3\) as
well and uses both good reductions at \(3\) and \(5\)
to test torsion over \(\mathbf Q\). The prime-to-residue-characteristic
torsion injects under good reduction, since sections of
a finite \'etale group over a connected base agreeing at
one point agree everywhere. A torsion section extends over
each of these two local rings by properness. Thus reduction
at \(3\) bounds the prime-to-\(3\) part by divisibility into
\(4\), and reduction at \(5\) bounds the prime-to-\(5\)
part by divisibility into \(10\). The order could only
divide \(2\), excluded by the ordinate of \(P\).
The positive-characteristic continuation of (e) on scan~198
is cancelled before it specifies the covering.

\section{Iterated Cartier and rational torsion on a curve}
\label{itc:sec}

A nonzero logarithmic differential on a smooth proper curve
over a finite field detects a Frobenius eigenvalue reducing
to \(1\). How many independent differentials does it detect?
On scan~204 of cote~93 the word \emph{number} leaves room
for two readings. The eigenspace gives the answer. Counting
roots of a polynomial with their multiplicities can give
a larger number, even in genus two. We follow the two
calculations by GPT-6 Astra in Pro mode
\citep[P2\_16--17]{IVSAthree116}
\citep[C-SA04-645--648]{IVSAfour116}
and compare \citep[SA03-R93-24]{IVOpus99}. The distinction
between a fixed space and a generalized eigenspace is
already explicit in the note to the statement on sheet~203
in the reading by Claude Opus~5.5. For the manuscript questions and
the uncertain readings see \citep[S5--S7]{IVKFive112}
and \citep[scans~199--204]{GrothCote93}.

The Hasse derivatives of Theorem~\ref{pc:thm-hasse}
compute a local chain rule for the charts on scans~72--74.
They supply no action on the global space of forms.
This is the distinction raised in
\citep[HC08]{IVPro93} and \citep[SA04-273]{IVDossier93}.

\subsection{Which iterate is linear?}
\label{itc:sub-twist}

Let \(f:X\to S\) be smooth in characteristic \(p\). Write
\(X_i=X^{(p^i/S)}\), with structure map \(f_i\), and
\(W_i=f_{i*}\Omega^1_{X_i/S}\). Suppose the relative forms
in these direct images are closed and that the base change
maps \(W_0^{(p^i)}\to W_i\) are isomorphisms. Here a twist
of a module is pullback by a power of \(F_S\). On scan~199
the margin specifies closedness and the identification
of the ring of relative constants with the ring on the
twist. The latter holds here by Lemma~\ref{rct:lem-base}.
The reservation about base change is essential for writing
the maps in the form
\begin{equation}\label{itc:eq-twist}
 C_i=\widetilde C^{(p^i)}:W_i\longrightarrow W_{i+1},
 \qquad D_\nu=C_{\nu-1}\cdots C_1 C_0:W_0\longrightarrow W_\nu .
\end{equation}
All these arrows are linear. If
\(\widetilde Cw=w^{(p)}\), twisting the equality gives
\(D_\nu w=w^{(p^\nu)}\). For \(F_S^\nu=1\) this says
\(D_\nu w=w\). The sheet imposes the identity on the
\emph{sheaf} of units. This suffices, since in a local
ring any nonunit is the difference of the units \(1+a\)
and \(1\). An identity on global units alone would give
no such local argument.

For higher direct images, also proposed in the margin,
one can always apply \(R^j f_{i+1*}\) to Cartier on
the pushforward of \emph{closed} forms by the finite
relative Frobenius. Replacing closed forms on the source
by all forms requires a comparison in degree \(j\),
as does the identification with a twist. Equality of the
two ordinary direct images alone gives neither comparison.

The interrupted drafts on scans~200 and 202 are cancelled
\citep[SA03-1071]{IVDossier93}.
The diagram on scan~201 resolves the apparent repetition
of \(\nu\) in the adjacent wording
\citep[S5--S6 and the entry on scan~201]{IVKFive112}.
The composite \(X\to X_\nu\to X\), with the projection
as its second arrow, is the \(\nu\)-fold absolute Frobenius.
The first arrow is the composite of \(\nu\) relative
Frobenius maps. For relative curves its finite duality trace
is \(D_\nu\) on the direct images. Indeed the trace of each
step is Cartier by \eqref{ctr:eq-top}. Under the iterated
Hom adjunction a functional is evaluated at \(1\) at each
step, which is evaluation at \(1\) for the composite.

For smooth proper geometrically connected curves over a
perfect field the Gysin map on \(H^1_{\rm dR}\) is the
corresponding composite of the \(V_H\) in
\S\ref{cdu:par-rank}. At each step \(V_H=\iota'\beta\)
has image in the forms and restricts there to
\(\beta\iota=C_W\) followed by inclusion. This gives
\(D_\nu\) on forms and zero on the Hodge quotient
\(H^1(\mathcal O_X)\). The transpose on forms is pullback
on \(H^1(\mathcal O)\) by \eqref{cdu:eq-sign}.
In particular, over \(\mathbf F_{p^\nu}\) the characteristic
polynomial on de Rham cohomology is
\(T^g\det(TI-D_\nu)\), with \(g\) the genus.
This supplies the rightmost zero in the favorable case of
scan~203. In dimension \(n\), the Serre partner of
\(H^i(\Omega^1)\) would be \(H^{n-i}(\Omega^{n-1})\).
The trace argument above concerns top forms. For the
different behavior in lower degree see
\S\ref{ctr:par-lower}. Compare
\citep[CL-SA03-1041--1043 and MP-SA03-170]{IVDossier93}.

\subsection{Fixed forms and the zeta numerator}
\label{itc:sub-zeta}

Let \(k=\mathbf F_q\), \(q=p^\nu\), and let \(X/k\) be
a smooth proper geometrically connected curve with
Jacobian \(J\). Put \(W=H^0(X,\Omega^1_{X/k})\).
Write \(\sigma(a)=a^p\), \(\tau=\sigma^{-1}\).
Removing the twist from \(\widetilde C\) makes the
Cartier operator \(C\) on \(W\) \(\tau\)-linear.
Thus \(Cw=w\) is exactly \(\widetilde Cw=w^{(p)}\).
With column coordinates and \(C(v)=Bv^\tau\), we have
\begin{equation}\label{itc:eq-product}
 D_\nu=C^\nu,\qquad
 [D_\nu]=B B^\tau\cdots B^{\tau^{\nu-1}} .
\end{equation}
This is the convention in the corrected preprint of
Achter and Howe \citep[\S\S2.4--2.5, p.~6]{IVAH116}.
Over a nonprime field the factors need not agree.

\begin{theorem}\label{itc:thm-dimension}
The space of fixed forms and its \(k\)-span satisfy
\[
 J(k)[p]\simeq W^{C=1}\quad\text{over }\mathbf F_p,
 \qquad
 k\otimes_{\mathbf F_p} W^{C=1}\xrightarrow{\ \sim\ }
                \ker(D_\nu-I).
\]
Write \(Z(X,t)=L(t)/((1-t)(1-qt))\), with \(L(0)=1\).
Then
\begin{equation}\label{itc:eq-cong}
                    L(t)\bmod p=\det(I-tD_\nu).
\end{equation}
Thus a nonzero fixed form exists exactly when some
reciprocal root of \(L\) reduces to \(1\) at a chosen place
over \(p\). The dimension of the span is the geometric
multiplicity at \(1\). The order of vanishing at \(t=1\)
on the right counts that dimension precisely when the
generalized eigenspace there is already an eigenspace.
\end{theorem}

\begin{proof}
For the divisor argument see
\citep[P2\_17]{IVSAthree116}
and \citep[CL-SA03-1045]{IVDossier93}.
A rational divisor class of order dividing \(p\) gives a
line bundle on \(X\). To see the descent, represent the
class over a finite extension and choose an isomorphism
from its Frobenius conjugate, enlarging the extension as
needed. The composite around the cyclic group is a scalar
fixed by Frobenius, since the curve is proper and geometrically
connected. Rescale the isomorphism using surjectivity of the
finite-field norm to make this scalar \(1\) and descend.
A line bundle trivial after extending scalars is already
trivial here, since global sections commute with field
extension and a basis then trivializes the line.

Write the bundle as \(\mathcal O(D)\), with
\(pD=\operatorname{div}(u)\). The form \(du/u\) is regular,
since the factor of a uniformizer in \(u\) has exponent
divisible by \(p\). It is Cartier-fixed by
Corollary~\ref{rct:cor-log}, and changing the choices
multiplies \(u\) by a constant times a \(p\)-th power.
If \(du=0\) then \(u\) is a \(p\)-th power in \(k(X)\)
by perfectness and the degree-zero Cartier calculation.
Thus \(D\) is principal. Conversely, the same corollary
writes a fixed form locally as \(d\log u_i\) for units
\(u_i\). Take any one of these units as a rational function
\(u\). Each \(u/u_i\) has zero differential and is a
\(p\)-th power in the function field. Hence every valuation
of \(u\) is a multiple of \(p\), giving the inverse.

On \(U=\ker(C^\nu-I)\) the operator \(C\) gives a semilinear
action of the cyclic Galois group. For clarity, the vectors
\(\sum_{i=0}^{\nu-1} C^i(av)\) for \(a\in k\), \(v\in U\)
are fixed and span \(U\) over \(k\). A linear functional
annihilating them satisfies
\(\sum_i\tau^i(a)\ell(C^iv)=0\) for all \(a\).
The distinct powers of Frobenius are linearly independent
as functions, by the polynomial root bound in degree
less than \(q\). Thus \(\ell(v)=0\). In a basis of fixed
vectors the coordinates of fixed vectors are exactly \(\mathbf F_p\).

For the congruence, scan~203 names Katz without a title.
Use \citep[Expos\'e~XXII, Theorem~3.1, (3.1.1),
p.~410]{IVKatz116}. For proper \(X\) the zeta function
modulo \(p\) is the alternating product, with odd degrees
in the numerator, of the determinants of \(1-tF_X^{\nu*}\)
on coherent cohomology of \(\mathcal O_X\). In dimension
one the degree-zero factor contributes \(1/(1-t)\).
The degree-one determinant is the determinant in
\eqref{itc:eq-cong} by transposition. Compare
\citep[(2.3) and the note following it]{IVAH116}.
The variable here gives a polynomial with constant term one.

For this smooth projective curve the reciprocal roots
are the eigenvalues on degree-one \(\ell\)-adic cohomology
of the \(q\)-power Frobenius morphism, \(\ell\ne p\), and
also those of the corresponding linear crystalline Frobenius
\citep[Theorem~1]{KatzMessing1974}. Reduce these algebraic
integers in the residue field of a place above \(p\).
Each nonunit contributes a factor \(1\), and each unit
contributes a linear factor. Equation~\eqref{itc:eq-cong}
now gives the assertions about \(1\).
\end{proof}

The degree of \(L\bmod p\) counts the geometric \(p\)-rank
\(\dim_{\mathbf F_p}J(\bar k)[p]\).
Indeed \(W\) splits as the stable image of \(C\) and the
kernel of a sufficiently high power, by stabilization
of ranks. The first summand has dimension
\(\deg\det(I-tD_\nu)\). On it \(D_\nu\) is an invertible
matrix over a finite field, hence some power is the identity.
Over a finite extension of that degree the corresponding
Cartier iterate is that power after scalar extension.
The theorem there gives the full stable dimension, which
no larger extension can exceed. Every geometric torsion
point is defined over some finite extension. Descent back
to \(k\) takes the Frobenius-fixed points of this group
\citep[C-SA04-645--646, 648]{IVSAfour116}.

\subsection{Two genus-two calculations}
\label{itc:sub-two}

\begin{counterexample}[A nontrivial Jordan block over \(\mathbf F_3\)]
\label{itc:ex-three}
Use the smooth completion of
\[
           y^2=f(x)=x^5+x^4+x^2+1
\]
from \citep[P2\_17]{IVSAthree116} and
\citep[P93-12, CL-SA03-1044]{IVDossier93}.
It has genus two by the double cover of the line, branched
at infinity and at the five simple roots. Indeed
\((1-x^2-x^3)f-(x^4+x^2)f'=1\) in characteristic three.
In the basis \(x^{j-1}dx/y\), \(j=1,2\), the entry
\(B_{ij}\) is the coefficient of \(x^{3i-j}\) in \(f\).
To see this replace \(1/y\) by \(f/y^3\) and keep exponents
\(3i-1\) in \(x^{j-1}f\)
\citep[\S3.1, pp.~6--7]{IVAH116}. Hence
\[
    B=\begin{pmatrix}1&0\\1&1\end{pmatrix},
    \qquad W^{C=1}=\mathbf F_3\,x\,dx/y .
\]
There are two roots at \(1\) with multiplicity and only
one independent fixed form.
\end{counterexample}

\begin{counterexample}[Three poles over \(\overline{\mathbf F}_2\)]
\label{itc:ex-two}
The example of \citep[\S3.5, C-SA04-646--648]{IVSAfour116}
is a different curve. Over \(\mathbf F_2\) take the smooth
completion of
\[
 z^2+h z=x^5+x^3+x^2+1,\qquad h=x^2+x+1 .
\]
Writing \(z=h y\) gives \(y^2+y=x+1/h\), with simple
poles at the two roots of \(h\) and at infinity.
In particular the right side cannot have the form \(b^2+b\)
over the geometric function field of the line. The cover
is geometrically connected. Each pole is totally ramified
with different exponent two. Indeed if \(u\) is a uniformizer
at a pole, \(1/y\) satisfies the Eisenstein equation
\(v^2+a v+a=0\) with \(a=1/(x+1/h)\) of valuation one
in \(u\). Its derivative is \(a\), of valuation two upstairs.
Elsewhere the equation in \(y\) is \'etale.
Riemann--Hurwitz gives \(2g-2=-4+6=2\). The three poles
give geometric \(2\)-rank two
\citep[\S2.2, (2.2)--(2.3), pp.~5--6]{IVAS116}.
The rational \(2\)-torsion has dimension one, as the
following count shows.
\end{counterexample}

\paragraph{Counting independently.}\label{itc:par-counts}
For each curve count solutions of the original affine
equation and add one point over infinity. In characteristic
two each zero of \(h\) contributes one point with \(z=0\),
where the partial derivative in \(x\) is \(1\).
Write \(N_m=\#X(\mathbf F_{q^m})\) and
\(L(t)=\sum_{j=0}^4 a_j t^j\).
Comparing logarithmic derivatives of \(Z(X,t)\) gives
\[
 j a_j=\sum_{m=1}^j (N_m-1-q^m)\,a_{j-m}.
\]
The two computations in \path{code/verify_cartier_curves.py}
give
\[
\begin{array}{c|rrrr|l|r}
 q&N_1&N_2&N_3&N_4&L(t)&\#J(k)\\ \hline
 3&5&11&35&107&1+t+t^2+3t^3+9t^4&15\\
 2&3&7&9&31&1+t^2+4t^4&6
\end{array}
\]
One can read the last column directly from the first two
counts. There are \((N_1^2+N_2)/2\) effective divisors
of degree two over \(k\), counting pairs of rational points
with repetition and closed points of degree two.
By Riemann--Roch each degree-two class has one such divisor
except the canonical class, which has \(q+1\).
Translation by the canonical class identifies the set of
classes with \(J(k)\). Thus subtract \(q\). In each row
\(q=p\) divides the group order exactly once, yet
\(L(t)\equiv(1-t)^2\bmod p\).
For the comparison on scan~204 see
\citep[MP-SA03-171]{IVDossier93}. In the consolidated account
the reference beside the three Artin--Schreier poles in
C-SA04-646 belongs with the binary curve of
\citep[C-SA04-647]{IVSAfour116}. The odd characteristic
curve in CL-SA03-1044 has the same discrepancy by a
different calculation.

\section{When does a line bundle admit a flat connection?}
\label{lco:sec}

There are two successive questions. Can one choose connection
forms compatible with the transition functions? If so, can
one make their common curvature vanish? The first is a
problem in \(H^1(\Omega^1)\). The second involves a global
two-form and the differentials of global one-forms.

Read scans~206--208 with the diagram on scan~215
\citep[(1.1)--(2.6) and the two obstructions]{GrothCote93}.
The covers on scans~205 and 214 announce respectively the
relative Picard functors with connection and the first Chern
class in relation to Cartier. The reading of the short
inscription on the first as a name is uncertain
\citep[scan~205, S8--S9]{IVKFive112}
\citep[scans~207--208 and 214--215]{IVKSix112}.
For the comparison with the Picard variety see also
the interpretation by Claude Opus~5.5.

\subsection{The two obstructions on a fixed line bundle}
\label{lco:sub-fixed}

Let \(f:X\to S\) be smooth and separated. For the calculation
on a fixed line take \(S\) affine. Abbreviate
\(\Omega^i_{X/S}\) to \(\Omega^i\). Use the complex
\(K=\Omega^{\geq1}_{X/S}\) with \(\Omega^1\) in degree
\emph{one}. These are the terms starting in column one
of the diagram on scan~215. We first keep the actual line
bundle \(L\) on \(X\) fixed. Write \(e_j=g_{ij}e_i\)
in local bases. For \(\nabla e_i=e_i\otimes\alpha_i\)
the equations are
\begin{equation}\label{lco:eq-cocycle}
 \alpha_j-\alpha_i=d\log g_{ij},\qquad d\alpha_i=0,
\end{equation}
where the second equation imposes flatness.
Thus \(c(L)=[d\log g_{ij}]\in\mathbb H^2(X,K)\) is the
obstruction to a flat connection
\citep[I, (4.1.2), p.~46]{IVMM115}
\citep[Appendix~B, (B.3)--(B.5)]{IVBK115}
\citep[P2\_18]{IVSAthree116}.
Indeed the cocycle has bidegree \((1,1)\) and vanishes in
hypercohomology exactly when it is the total coboundary of
a cochain of bidegree \((0,1)\). An affine cover computes
this complex since the intersections are affine and the
terms quasi-coherent.

First solve the overlap equation. Its obstruction is
\(c^1_{\rm Hdg}(L)=[d\log g_{ij}]\in H^1(X,\Omega^1)\).
For any solution the forms \(d\alpha_i\) agree, since
\(d(d\log g_{ij})=0\). Denote the resulting closed two-form
by \(\rho\). Changing the solution adds a global one-form
\(\beta\) and changes \(\rho\) by \(d\beta\).
The remaining obstruction is precisely
\begin{equation}\label{lco:eq-curv}
 [\rho]\in
 \frac{\ker\bigl(\Gamma(X,\Omega^2)\xrightarrow{d}
                   \Gamma(X,\Omega^3)\bigr)}
      {d\Gamma(X,\Omega^1)} .
\end{equation}
If both vanish, the flat connections on the fixed line form
a torsor under global closed one-forms. Passing to isomorphism
classes further divides by logarithmic derivatives of global
units. In characteristic \(p\) a line \(M^{\otimes p}\) has
a canonical flat connection from \(M\), since the transition
functions in the power frames have zero differential.
Grothendieck's separate expectation for
\(\operatorname{Pic}^0\) carries a local qualification.
The transcription inserts \emph{local} after \(S\).
The manuscript note reads an abbreviation for
\emph{locally}. The assertion is marked for verification
\citep[Q3]{IVKSix112}. For the difference between a field
and a local ring see \S\ref{lco:sub-dual}.

\paragraph{The term in degree two.}\label{lco:par-filter}
In the spectral sequences on scan~215 write
\(E_1^{i,j}=H^j(X,\Omega^i)\) and use primes for \(K\).
The upper row gives
\[
 0\longrightarrow {E'}_2^{2,0}\longrightarrow
 \mathbb H^2(X,K)\longrightarrow {E'}_2^{1,1}
 \xrightarrow{d_2}{E'}_2^{3,0}.
\]
The term \({E'}_2^{2,0}\) is the target of
\eqref{lco:eq-curv}.
The term \({E'}_2^{1,1}\) is
\(\ker(H^1(\Omega^1)\to H^1(\Omega^2))\).
In the full complex one must also divide this kernel
by \(dH^1(\mathcal O_X)\). This is the denominator
in the lower right of the diagram
\citep[S5]{IVKSix112}. The lower row continues as
\begin{equation}\label{lco:eq-seven}
\begin{aligned}
 0&\longrightarrow E_2^{1,0}\longrightarrow H^1_{\rm dR}
   \longrightarrow E_2^{0,1}\xrightarrow{d_2}E_2^{2,0}\\
  &\longrightarrow F^1 H^2_{\rm dR}\longrightarrow
        E_2^{1,1}\xrightarrow{d_2} E_2^{3,0},\\
 F^1 H^2_{\rm dR}
   &=\ker(H^2_{\rm dR}\longrightarrow E_2^{0,2}).
\end{aligned}
\end{equation}
Indeed, for the filtration by form degree,
\(E_\infty^{0,2}\) embeds in \(E_2^{0,2}\), since there is
no incoming differential. Further,
\(F^2H^2_{\rm dR}=E_2^{2,0}/d_2 E_2^{0,1}\) and
\(F^1/F^2\) in degree two is
\(\ker(d_2:E_2^{1,1}\to E_2^{3,0})\), since no later
differential can touch either term. The same inspection
in degree one gives the first line. Deleting column zero
removes both the quotient at \((2,0)\) and the need to
restrict the middle term in the upper row.

The distinction affects the diagram even for smooth
proper \(X\) \citep[P2\_23]{IVSAthree116}
\citep[P93-15 and CL-SA03-1061]{IVDossier93}.
A double complex concentrated in bidegree \((0,2)\)
shows the formal issue. Geometrically, take a product
of two elliptic curves in characteristic zero.
The dimensions of \(H^0(\Omega^2)\),
\(H^2_{\rm dR}\) and \(H^1(\Omega^1)\) are \(1,6,4\).
Indeed the cotangent bundle is trivial of rank two and
\(h^1(\mathcal O)=2\). The de Rham dimensions of either
curve are \(1,2,1\), so the middle dimension is
\(1+4+1\) by K\"unneth
\citep[Lemma~50.8.2, Tag 0FM9]{Stacks}.
A map from the full middle space to a space of dimension
at most four has kernel of dimension at least two, too
large for the preceding term. The restriction in
\eqref{lco:eq-seven} leaves the two obstructions
in \eqref{lco:eq-cocycle} unchanged.

\subsection{The relative Picard functors}
\label{lco:sub-sheaf}

Return to an arbitrary base. The insertion at the top
of scan~206 prescribes sheafification. Write \(P^c\)
for the fppf sheaf associated to isomorphism classes
of line bundles on \(X_T\) with connection relative to
the test scheme \(T\), and \(P^{ci}\) for the corresponding
flat objects. Thus \emph{integrable} here means zero
curvature, with no trivializing cover required.
Write \(\mathcal U,\mathcal W^i,\mathcal Z^i\) for
relative global units, forms and closed forms, respectively.
In particular \(\mathcal Z^i=\ker(d:\mathcal W^i\to
\mathcal W^{i+1})\), as specified on scan~208.
Write \(\mathcal R^j(M)\) for the sheaf associated to
\(T\mapsto\mathbb H^j(X_T,M_{X_T/T})\).

Sheafifying the fixed-line calculation gives the two rows
\begin{equation}\label{lco:eq-rows}
\begin{aligned}
 0\longrightarrow\mathcal W^1/d\log\mathcal U
  &\longrightarrow P^c\longrightarrow\underline{\mathrm{Pic}}_{X/S}
              \longrightarrow\mathcal R^1(\Omega^1),\\
 0\longrightarrow\mathcal Z^1/d\log\mathcal U
  &\longrightarrow P^{ci}\longrightarrow\underline{\mathrm{Pic}}_{X/S}
              \longrightarrow\mathcal R^2(K).
\end{aligned}
\end{equation}
All quotients are sheaf quotients. The right arrows are
the two classes of \(d\log g_{ij}\) above. The first is
the obstruction to any connection, often called the
Atiyah class with this choice of sign. The second keeps
the curvature obstruction as well.
Tensor product adds the forms, so curvature gives
\[
 0\longrightarrow P^{ci}\longrightarrow P^c
          \xrightarrow{\ \rho\ }\mathcal Z^2 .
\]
There is no assertion of surjectivity on the right.
On scan~207 the number of the second obstruction row is
uncertain. Scan~209 refers back to (2.2)
\citep[S2]{IVKSix112}. For nonsmooth \(X/S\) the bracket
suggests using the crystalline augmentation ideal in degree
two. We leave the site and comparison in that proposal open
\citep[CL-SA03-1048]{IVDossier93}.

\paragraph{Above an abelian scheme.}\label{lco:par-abelian}
Assume \(f\) proper, flat and of finite presentation with
geometrically reduced fibers, still in the smooth setting
of the rows. Then \(d\log\mathcal U=0\). Indeed, after
any base change every global function comes from the
finite \'etale scheme in the Stein factorization
\citep[Lemma~58.15.1, Tag 0BUM]{Stacks} and has zero
relative differential. This explains the margin on scan~206.

Denote the abelian scheme there by \(B\) throughout, and
let \(u:B\to\underline{\mathrm{Pic}}_{X/S}\) be a
homomorphism. Suppose that \(\mathcal W^1\) is a vector
bundle and \(\mathcal R^1(\Omega^1)\) is represented by an
affine \(S\)-scheme. Then
\begin{equation}\label{lco:eq-B}
 0\longrightarrow\mathcal W^1\longrightarrow u^*P^c
       \longrightarrow B\longrightarrow0 .
\end{equation}
Indeed every map from \(B\) to an affine \(S\)-scheme
factors through \(S\), since \((B\to S)_*\mathcal O_B=
\mathcal O_S\) universally
\citep[Lemma~36.32.6, Tag 0E0L]{Stacks}.
Thus the composite obstruction homomorphism is zero.
The epimorphism is fppf local. The resulting torsor under
a vector bundle is representable by affine descent over
\(B\). The hypotheses on the sheaves hold, for example,
when the two direct images are finite locally free and
commute with arbitrary base change. Properness alone
has not been used to infer these properties.

Now suppose \(\mathcal W^1=\mathcal Z^1\) and
\(\mathcal W^2\) is represented by an affine \(S\)-scheme,
as for a vector bundle. The other formulation of
(2.5), corepresentability by a quasi-coherent module,
also suffices if it means the functor of linear maps
from that module to the structure sheaf. It is represented
by the relative spectrum of the symmetric algebra. The restriction of \(\rho\) to
the kernel in \eqref{lco:eq-B} is \(d\), hence zero.
The map to \(\mathcal W^2\) therefore factors through
\(B\), where it must again vanish. This proves
\begin{equation}\label{lco:eq-flat}
                  u^*P^c=u^*P^{ci}.
\end{equation}
It is the argument of (2.3)--(2.6) on scan~208
\citep[CL-SA03-1046--1050]{IVDossier93}.
Here \(u^*\) means inverse image by fiber product, also
when \(u\) is the inclusion of the identity component.
Both comparisons are functorial by pullback of connection
forms and compatible with the indicated base changes.
The uncertain symbols in the last note to (1.2) on scan~206
do not determine further maps.

For an actual line on \(X\) over an affine base, once its
class comes from \(B(S)\), the compatible connections
form a torsor under \(\mathcal W^1\). Indeed connections
obtained locally on representatives can be transferred
to this line after a further fppf cover, and global
automorphisms act trivially since \(d\log\mathcal U=0\).
The torsor has a section by vanishing of degree-one
cohomology of a quasi-coherent module on an affine
\citep[Proposition~35.9.3 and Lemma~30.2.2]{Stacks}.
Under \eqref{lco:eq-flat} it is a flat connection.
This gives the proposed vanishing on scan~215 under
the indicated hypotheses. The distinction between an
abelian scheme and the full identity component will be
essential in \S\ref{lco:sub-dual}.

\subsection{Pullback from the Albanese torsor}
\label{lco:sub-alb}

One can often bypass the representability questions about
the obstruction spaces. The essential point on scan~207
is that the map to the Albanese should preserve
\emph{both} ends of the extension
\citep[P1, S1]{IVKSix112}
\citep[P2\_19]{IVSAthree116}.
The sheet refers to (1.3), whereas the preceding extension
is numbered (1.2). In the last line we attach the direct
image \(f_*\) to forms on \(X\) and \(g^1_*\) to forms
on the torsor. This follows the earlier comparison on the
same sheet. The last subscript is doubtful.

\begin{proposition}\label{lco:prop-alb}
Let \(X/S\) be smooth and proper with geometrically
connected nonempty fibers. Suppose that
\(B=\underline{\mathrm{Pic}}^0_{X/S}\) is an abelian
scheme. Write \(A=B^\vee\). Let \(a:X\to A^1\) be a map
to a torsor under \(A\), with \(g^1:A^1\to S\) its
structure map. Assume pullback gives isomorphisms of sheaves
\[
 \underline{\mathrm{Pic}}^0_{A^1/S}\xrightarrow{\sim} B,
 \qquad
 \mathcal W^1_{A^1}\xrightarrow{\sim}\mathcal W^1_X .
\]
Then the inverse images of \(B\) in \(P^c\) and \(P^{ci}\)
coincide. With the indicated identification of the quotient
they give the universal vector extension of \(B\).
\end{proposition}

\begin{proof}
Choose an origin on the torsor fppf locally. For \(A\)
the description in \S\ref{acr:sub-vector} identifies the
extension of the dual by \(\operatorname{Lie}(A)^\vee\)
with the classes with flat connection over the dual
\citep[I, (4.1.6) and (4.2.1)]{IVMM115}. Every global
one-form is invariant, since translation trivializes the
cotangent bundle and functions come from the base. Such
forms are closed, by evaluating their exterior differential
on commuting invariant fields. Thus every connection over
the dual is flat, since it differs locally on the base
from a flat one by such a form.

Changing the origin translates \(A\). For a rigidified
line with connection over the dual the addition isomorphism
respects the connections, as in \S\ref{acr:sub-vector}.
Restricting to \(A\times\{b\}\) for a section \(b\)
identifies its translate with the original line tensored
by the pullback of its fiber at \(b\), with the canonical
relative connection on that factor. The latter class is
zero in the relative sheaf. The identification therefore
descends to \(A^1\), including the identification of the
kernel with invariant forms.

Now take a class of \(B\). Lift its counterpart on \(A^1\)
locally to a flat connection and pull back to \(X\).
Any connection above the given class differs from this
lift by a unique form on \(X\), by \eqref{lco:eq-rows}
and vanishing of logarithmic derivatives of global units.
That form itself comes from a unique invariant form on the
torsor. This proves surjectivity and flatness. A class
pulling back to zero already lies in the form kernel,
where pullback is injective. This proves the isomorphism
of extensions. Transport by the two isomorphisms preserves
the universal property.
\end{proof}

The second comparison can be tested on geometric fibers if
the direct images of one-forms are finite locally free and
commute with base change. Indeed its determinant is then
a unit locally, by the fiber test. For the characteristic-zero
projective case over a field see \S\ref{acr:par-alb}
and \citep[Appendix~B.5--B.6]{IVBK115}. The proposition
also explains the torsor example on scan~207 by taking
the identity map.

\paragraph{The curve calculation.}\label{lco:par-curve}
For a smooth proper geometrically connected curve over a
field use the Abel map into the degree-one Picard torsor.
Over an algebraic closure, subtract a base point \(P\) to
write it as \(x\mapsto[x-P]\) into the Jacobian \(J\).
For positive genus its pullback \(J^\vee\to J\) is an
isomorphism by Jacobian autoduality
\citep[III, Lemma~6.9, pp.~106--107]{IVMilne117}.
For the forms see \citep[III, Proposition~2.2, p.~92]{IVMilne117}.
Here is the differential in that comparison.

Identify the tangent space at zero of \(J\) with
\(H^1(X,\mathcal O_X)\) by the transition functions
\(1+\epsilon h_{ij}\), where \(\epsilon^2=0\).
At \(x\) take a parameter \(t\). Moving the point to
\(t=\epsilon v\) gives the principal part
\[
             \frac{t}{t-\epsilon v}=1+\epsilon\,v/t.
\]
Indeed this is the local generator for the difference
of the moving divisor and the original one, with generator
\(1\) off \(x\). In the principal-part convention for
Serre duality, a differential \(\omega=b(t)\,dt\) pairs
with the tangent class by
\(\operatorname{res}_x(v\omega/t)=v b(0)\).
This is evaluation at the moving tangent vector. Thus the
invariant form corresponding to \(\omega\) pulls back to
\(\omega\) at every point. In genus zero both comparisons
are between zero groups. The argument on geometric fibers
applies also to families with the stated Picard and
base-change hypotheses and fiberwise Abel map.

\subsection{The identity component over a field and over the dual numbers}
\label{lco:sub-dual}

Suppose \(S\) has characteristic \(p>0\). The expectation
on scan~215 holds for classes coming from an abelian
scheme over an affine base. It can fail for a line in
\(\underline{\mathrm{Pic}}^0\) even if the base is local
and the family is a constant smooth projective surface.
In fact each of the two equations in \eqref{lco:eq-cocycle}
can be the first to fail. We follow the comparison in
\citet[Book~II.A, Chapter~3, scans~215 and~217]{IVIIAPicard}
for the question in \citet[MP-SA03-176]{IVDossier93}.

\paragraph{Descent of vanishing.}\label{lco:par-power}
Let \(X/S\) be smooth, quasi-compact and separated over
an affine \(S\). Let \(L\) be an actual line bundle on \(X\).
If its relative Picard class is fppf locally divisible by
\(p\), then \(L\) admits a flat relative connection.

\begin{proof}
After refinement on the base, the root is represented by
a line bundle \(M\) and \(L\simeq M^{\otimes p}\) there.
Indeed equality in the associated sheaf gives equality
of classes locally, and a factor pulled back from the
base can itself be trivialized. Take a faithfully
flat affine cover \(\operatorname{Spec}R'\to S=\operatorname{Spec}R\)
by choosing a finite subcover of affine opens in the
covering schemes. Their images are open by flatness
and local finite presentation. On this cover the
obstruction \(c(L)\) vanishes by the power construction.
The complex for a finite affine cover of \(X\) in
\S\ref{lco:sub-fixed} base changes by tensoring with
\(R'\), which commutes with taking its cohomology.
Faithful flatness gives \(c(L)=0\) on \(X\).
No compatibility between the connections on the cover
has been assumed.
\end{proof}

Multiplication by \(p\) on an abelian scheme is finite
faithfully flat \citep[Proposition~20.7, p.~44]{IVMilneAV22}.
Consequently every class coming from such a scheme
satisfies this test, without the representability
hypotheses on forms used for \eqref{lco:eq-B}.
For a smooth projective connected variety \(X\) over an
algebraically closed field \(k\) of characteristic \(p\),
this covers all \(k\)-points of the identity component.
Indeed that component is projective
\citep[Proposition~5.3 and Theorem~5.4]{IVKleiman110}.
Its reduction is a subgroup, since the product of two
reduced varieties over \(k\) is reduced. Translation
then carries smoothness from a smooth point to every
closed point. The reduction is thus an abelian variety,
and every field-valued point factors through it.

\paragraph{Which differential detects the failure?}
\label{lco:par-edge}
Keep this \(X/k\) and put \(R=k[\epsilon]/(\epsilon^2)\).
For \(a=[a_{ij}]\in H^1(X,\mathcal O_X)\) take the line
\(L_a\) on \(X_R\) with transitions \(1+\epsilon a_{ij}\).
Its class lies in \(\underline{\mathrm{Pic}}^0_{X/k}(R)\)
because the identity component is open and the reduction
is trivial. A connection exists exactly when
\(d_1^{0,1}a=0\) in the Hodge to de Rham spectral sequence.
If so, a flat one exists exactly when \(d_2^{0,1}a=0\).

\begin{proof}
Write the connection forms as \(\alpha_i^0+\epsilon b_i\).
The constant terms glue and may be taken to be zero.
The other terms must satisfy \(b_j-b_i=d a_{ij}\).
The obstruction to this equation is \(d_1a\).
For a solution, the remaining obstruction is
\[
 d_2 a=[d b_i]\in E_2^{2,0}
       =\Gamma(X,Z^2)/d\Gamma(X,\Omega^1),
 \qquad Z^2=\ker(d:\Omega^2\to\Omega^3).
\]
Indeed the total differential of \(a_{ij}+b_i\) is
\(d b_i\) with convention \(\delta+(-1)^q d\) in
\v Cech degree \(q\). Its class vanishes precisely
when a global one-form can be subtracted from the
\(b_i\) to make them closed. In the full complex,
\(\epsilon\,d a_{ij}\) is already the coboundary
of \(-\epsilon a_{ij}\). Its full de Rham class
therefore detects neither failure.
\end{proof}

The two successive kernels give the image of the
edge map \(H^1_{\rm dR}(X/k)\to H^1(X,\mathcal O_X)\),
since there are no later differentials out of \((0,1)\).
This is the tangent map for forgetting the flat connection
in the pointed Picard functor
\citep[Lemma~4.12, p.~94]{IVOV108}.

\paragraph{Two surface tests.}\label{lco:par-surfaces}
For the first failure take the surface \(S_2\) of
\citet[Proposition~5.7]{IVChengHodge}. It has a class
\(a\) with \(d_1a\ne0\). For the second, combine
Proposition~3.3 and Theorem~5.3 there. The former gives
a class in bidegree \((0,1)\) with \(d_1a=0\) and
\(d_2a\ne0\) on a classifying stack. The latter preserves
the nonzero value on a smooth projective surface.
Here is the calculation of both differentials in
ordinary forms, following
\citet[the calculation over the dual numbers]{IVIIAPicard}.

For the first take \(\alpha_p\subset\mathbf G_a\).
On the quotient with coordinate \(A\), translation
by \(x\) acts by \(A\mapsto A+x^p\). This gives a
smooth presentation of \(B\alpha_p\). On the first
overlap the function \(x\) is an additive cocycle.
Its differential \(dx\) cannot be a difference of
pullbacks of a form in \(A\), since both pullbacks
have zero \(dx\)-component. This gives the nonzero
\(d_1\) \citep[Proposition~4.12 and Remark~4.14]{IVABMHodge}.

For the second use the group \(H\) with multiplication
\[
 (x,y,z)(x',y',z')=(x+x',y+y'+xz',z+z').
\]
Let \(G\) be its subgroup \(x^p=y^{p^2}=z^p=0\).
The left quotient \(Q=G\backslash H\) has coordinates
\(A=x^p,\ B=y^{p^2},\ C=z^p\). The map to these three
coordinates is finite free by the monomial basis.
Its fibers are the left orbits, as one checks by
multiplying the first triple by the inverse of the
second over any test algebra. The right action is
\[
 (A,B,C)(x,y,z)
   =(A+x^p,\ B+y^{p^2}+A^p z^{p^2},\ C+z^p).
\]
In each example the quotient stack by the smooth acting
group is the classifying stack of the stabilizer.
The nerve of the smooth cover thus computes the
filtered de Rham complex by ordinary forms on affine
schemes \citep[Theorem~2.5 and Construction~2.7]{IVABMHodge}
\citep[Remarks~2.2--2.3]{IVChengHodge}.

On \(Q\times H\) take \(a=y^p+A z^p\), and on \(Q\)
take \(b=C\,dA\). The cross term \(x^p(z')^p\) in the
product gives the cocycle identity for \(a\). On the
stabilizer at the origin it restricts to Cheng's \(y^p\).
With action minus projection as the first difference,
\[
              \delta b=z^p dA=d a,\qquad
              d b=dC\wedge dA .
\]
The three coordinate differentials on \(Q\) have equal
pullbacks. A global one-form must therefore have invariant
coefficients, hence constant coefficients by faithful
flatness of the orbit map \(H\to Q\). Thus every global
one-form is closed and \(dC\wedge dA\) survives in
\(E_2^{2,0}\).

For clarity, the approximation used in both tests is the
finite group scheme case of
\citet[Theorem~1.2, proof on p.~18]{IVABMHodge}.
For the relevant finite group scheme \(G\), take the
smooth projective quotient \(X\) of a complete intersection
in the free locus of a projective representation. In
dimension two the restriction from the ambient quotient
stack to \(X\) is an isomorphism on Hodge cohomology in
total degrees below two and injective in degree two
\citep[Propositions~5.3 and~5.10]{IVABMHodge}.
The ambient stack is a projective bundle over \(BG\).
Its first extra summand starts in bidegree \((1,1)\)
by Proposition~5.11 there. In particular \(X\) has
only constant functions and acquires no extra global
one-forms. The nonzero \(d_1\) survives by injection.
So does the nonzero \(d_2\), since no new differential
of a global one-form can kill it
\citep[Lemma~5.2 and Theorem~5.3]{IVChengHodge}.
The first \(L_a\) admits no connection. The second
admits connections, all with nonzero curvature. Faithfully
flat base change preserves each failure by the calculation
in \S\ref{lco:sub-fixed}. Thus passing to a cover of this
local base does not restore the proposed vanishing.

\section{The obstruction to zero \texorpdfstring{\(p\)}{p}-curvature}
\label{pco:sec}

Fix a line bundle which already admits a flat connection.
Can the line with a suitable connection be obtained by
Cartier descent?
Scan~217 of cote~93 takes a quotient to remove the choice
of connection. In the formulation of scan~209, the same
map computes two things. Its cokernel receives the
obstruction. Its kernel, after dividing by changes of
frame, describes how many descents one has.

We work in characteristic \(p\) with \(f:X\to S\) smooth,
\(X'=X^{(p/S)}\), \(F=F_{X/S}\) and \(f':X'\to S\).
For (3.1)--(3.6) see
\citep[scans~208--210, 215 and 217]{GrothCote93},
\citep[Q1--Q2, P2--P3 and R1]{IVKSix112} and
\citep[SA03-R93-25--26]{IVOpus99}.
We use the flat Picard sheaf \(P^{ci}\) of
\S\ref{lco:sub-sheaf}. Write \(P^{cip}\) for its subgroup
of zero \(p\)-curvature and \(\underline{\mathrm{Pic}}^{ci}\)
for its image on forgetting the connection.

\subsection{Two targets on the last sheet}
\label{pco:sub-target}

For a line, the tensor of Theorem~\ref{rct:thm-descent}
is a section of \(F^*\Omega^1_{X'/S}\). The superscript
\(\otimes p\) on scan~217 gives this bundle on a curve.
In relative dimension \(r>1\) the ordinary tensor power
has rank \(r^p\), whereas the pullback has rank \(r\).
The mixed terms of \((dx+dy)^{\otimes p}\) survive there
\citep[C-SA04-705]{IVSAfour116}. The \(p\)-th powers
\emph{in the symmetric algebra} do give the desired copy
of the pullback, as is seen on a basis.

There is a second distinction, even on a curve. Write
\(\mathcal H\) and \(\mathcal T\) for the sheaves of
relative global sections of \(\Omega^1_{X'/S}\) on \(X'\)
and of \(F^*\Omega^1_{X'/S}\) on \(X\), respectively.
The pullback \(F^*:\mathcal H\to\mathcal T\) is injective
by faithful flatness. This is pullback of a section of a
bundle, with no application of the differential of \(F\).
In a local frame write the flat connection as \(d+\omega\).
Then its \(p\)-curvature belongs to this smaller sheaf.
Indeed, writing \(\omega^{(p)}\) for the base-changed
form on the twist, \eqref{rct:eq-line} gives
\begin{equation}\label{pco:eq-gamma}
 \gamma(\omega)=\omega^{(p)}-\widetilde C\omega,\qquad
 \psi_{\nabla+\omega}-\psi_\nabla=F^*\gamma(\omega).
\end{equation}
In coordinates \(\omega^{(p)}\) uses the \(p\)-th powers
of the coefficients after pullback. The derivative of order
\(p-1\) on scan~215 acts on the scalar \(\omega(D)\).
This accounts for the Cartier term including its sign
\citep[P2\_21]{IVSAthree116}
\citep[CL-SA03-1063]{IVDossier93}.
On overlaps a change by \(d\log u\) gives zero difference
by Corollary~\ref{rct:cor-log}. The forms on the twist
therefore glue, since \(F\) is a homeomorphism on underlying
spaces. Denote the resulting map \(P^{ci}\to\mathcal H\)
by \(K\). Tensor product adds the forms, hence also their
images. The two summands of \(\gamma\) scale by \(\lambda^p\)
and \(\lambda\) for scalars from the test base.

\paragraph{Exactness at the underlying line.}\label{pco:par-row}
Use \(\mathcal U,\mathcal Z^1\) of \eqref{lco:eq-rows}.
The expression in brackets on scan~209 means cohomology in
the middle. In Grothendieck's notation this is the
\emph{Cartier sheaf}
\(\underline{\mathrm{Cart}}=\ker(\gamma:\mathcal Z^1
\to\mathcal H)/d\log\mathcal U\). With fppf sheaf images
one obtains
\begin{equation}\label{pco:eq-row}
 0\longrightarrow\underline{\mathrm{Cart}}\longrightarrow
 P^{cip}\longrightarrow\underline{\mathrm{Pic}}^{ci}
 \xrightarrow{\ \delta\ }\mathcal H/\gamma(\mathcal Z^1).
\end{equation}
Choose a flat lift locally and take the class of \(K\).
The change formula makes this independent of the lift and
gives descent on overlaps. If the class vanishes, locally
subtract a closed form with the prescribed image. The
resulting connection has zero \(p\)-curvature. Conversely
such a lift gives zero. For the kernel on the left, trivialize
the underlying line after localization on the base and use
\eqref{cpv:eq-kernel}. Thus the two descriptions in (3.2)
and (3.6) agree. For one given line and an actual flat lift
on \(X\) the identical proof with the quotient of global
groups tests existence on \(X\) itself. The sheaf quotient
tests local existence
\citep[P93-15, CL-SA03-1064]{IVDossier93}.

\begin{proposition}[The curve case]\label{pco:prop-curves}
Let \(X/k\) be a smooth proper geometrically connected curve
of genus \(g\) over a perfect field of characteristic \(p\).
The map \(\gamma:\mathcal Z^1\to\mathcal H\) is finite
locally free of rank \(p^g\) and fppf surjective. Thus the
last sheaf in \eqref{pco:eq-row} is zero. With the larger
target the cokernel of \(F^*\gamma\) is instead
\(\mathcal T/F^*\mathcal H\).
\end{proposition}

\begin{proof}
All one-forms are closed. Choose a basis and its twist.
Formation of these spaces commutes with extension to
any \(k\)-algebra by flat base change. As in
\citep[P2\_24]{IVSAthree116}, the equations over the
polynomial ring \(k[y_1,\ldots,y_g]\) of the target are
\[
           x_i^p=y_i+\sum_j m_{ij}x_j ,
\]
where \(M=(m_{ij})\) represents relative Cartier. Monomials
\(x^e\) with \(0\le e_i<p\) span by reduction of total
\(x\)-degree. For independence substitute
\(y_i=x_i^p-\sum_j m_{ij}x_j\).
The highest terms of the products \(y^a x^e\) have distinct
exponents \(pa+e\). At the greatest degree present they
cannot cancel. This proves freeness and hence faithful
flatness. The assertion for \(\mathcal T\) follows by
injectivity of pullback.
\end{proof}

There is no \'etaleness condition here. The differential is
\(-M\), which can vanish. On the smooth completion of
\(y^2=x^3-x\) over \(\mathbf F_3\) the coefficient of
\(x^2\) is zero, so Cartier kills \(dx/y\) by the same
calculation as in Counterexample~\ref{itc:ex-three}.
This is the supersingular case by
Theorem~\ref{itc:thm-dimension} and its stable image
calculation. Also the larger quotient can be nonzero.
For \(g\geq2\), the bundle \(F^*\Omega^1_{X'/k}\)
has degree \(p(2g-2)>2g-2\). Riemann--Roch gives
\(\dim\mathcal T=(2p-1)(g-1)\) as a vector group,
while \(\dim\mathcal H=g\).
This is why the target matters in reading the last
assertion on scan~217.

For a proper family, condition (a) there concerns cohomological
flatness in degree zero for the three bundles of forms in the
calculation. Condition (b) asks for flat image and cokernel
of the exterior differential on global one-forms, automatic
in relative dimension one. Condition (c) asks for flat kernel
of \(\gamma\). The proposed conclusion is a vector bundle
for the cokernel. A kernel of an additive polynomial may be a
flat group scheme without being a linear subbundle. The margin
on nonlinearity points to precisely this difficulty
\citep[P7]{IVKSix112}
\citep[C-SA04-652]{IVSAfour116}
\citep[MP-SA03-177]{IVDossier93}.

\paragraph{What flatness gives locally.}\label{pco:par-local}
For either target the fppf cokernel is a smooth affine
group, Zariski locally an additive group
\(\mathbf G_a^{m-n}\), under the following interpretation
of (a)--(c). Here \(n\) is the rank of the closed forms
and \(m\) that of the target. We give the elimination
of \citet[Book~II.A, Chapter~3, scan~217]{IVIIAPicard}.
We explain separately when the description comes with
a global vector bundle.

Take \(\mathcal W^1,\mathcal W^2,\mathcal T\) to be vector
bundles of sections compatible with arbitrary base change.
Thus \(\mathcal H=(\mathcal W^1)^{(p)}\), where the twist
is by Frobenius on \(S\). Flatness of the image and
cokernel of \(d:\mathcal W^1\to\mathcal W^2\) makes
\(Z=\mathcal Z^1\) a subbundle, also after base change.
Indeed the finitely presented flat cokernel is locally
free. The image is then a local direct summand, so the
surjection onto it also splits locally. Finally require
flatness of the group scheme \(\ker\gamma\) over \(S\).

\begin{proof}
Pullback \(\mathcal H\to\mathcal T\) is injective on
each fiber, so a maximal minor gives a local splitting.
Thus \(Z^{(p)}\) is a subbundle of either target.
Split it off locally and use a basis of \(Z\) and the
twisted basis in the first block. The map becomes
\[
       x\longmapsto (Y,V)=(x^{[p]}-Mx,Nx),
       \qquad x^{[p]}=(x_i^p)_i .
\]
The last rows absorb the sign of the Cartier term.
For \(N=0\) the monomial proof of
Proposition~\ref{pco:prop-curves} applies in every rank
over any ring of characteristic \(p\). In particular
the kernel of the square block has rank \(p^n\).
Compare Drinfeld's construction on linear functions in
\citet[\S5, especially Theorem~5.2(e)]{IVHartlSingh}.

The extra rows tell us some of the linear coordinates of
\(x\). Each one reveals another by the identity
\[
    (\ell x)^p-\ell^{[p]}Y=(\ell^{[p]}M)x .
\]
Fix a point \(s\) of \(S\). Over its residue field
start with a basis of the row space chosen among the
rows of \(N\). Process each chosen row \(\ell\) once.
Append \(\ell^{[p]}M\) when independent of the list so
far, processing appended rows in turn. The final span is
stable by semilinearity. Make those same products of rows
over the base. Invert a minor to complete the \(r\)
selected rows to a basis near \(s\), writing the resulting
coordinates as \((u,w)\). No discarded relation has to
lift from the residue field.

Use the corresponding twisted rows for \(Y\). The initial
\(u_i\) occur among the \(V\)-coordinates on the image.
For each successor, replace the target component
\(\ell^{[p]}Y\) belonging to its predecessor by the
\(p\)-th power of the already recovered coordinate minus
that component. This is a reversible additive change,
using a fresh component each time. It recovers the
successor on the image. Subtract the known terms in \(u\)
and \(u^{[p]}\) from the remaining components. The map
now reads
\[
       (u,w)\longmapsto (u,\ w^{[p]}-Pw,\ Dw).
\]
The middle block comes from the completing rows.
The last \(m-n\) rows come from unused rows of \(N\)
and from selected rows without successors. Both types
vanish on the \(w\)-space at \(s\) by the choice of span,
so \(D(s)=0\).

Put \(d=n-r\). The kernel algebra is the quotient of
the free rank \(p^d\) algebra defined by \(w^{[p]}=Pw\)
by the equations \(Dw=0\). As a module it is finitely
presented, since multiplication of these equations by
the basis monomials generates the relations. Flatness
makes the quotient locally free. Its fiber at \(s\)
still has dimension \(p^d\). Hence the quotient map
is an isomorphism near \(s\). The monomials \(w_j\)
belong to the basis, so \(D=0\) there, including on
nilpotents. The square block is finite faithfully flat.
Projection to the last block therefore gives the fppf
cokernel. The local representatives glue by uniqueness
and give the asserted smooth affine group.
\end{proof}

For example, on the image of
\((u,v)\mapsto(a,b,c)=(u^p-v,v^p,u)\) one reads off
\(v=c^p-a\). The quotient coordinate is
\(b-(c^p-a)^p\). This example illustrates the elimination
only. A realization by a family \(X/S\) is not assumed.

\paragraph{A global sufficient condition.}\label{pco:par-global}
If \(\widetilde C(Z)\subset Z^{(p)}\), one has globally
\[
 \operatorname{coker}\gamma=\mathcal H/Z^{(p)},\qquad
 \operatorname{coker}(F^*\gamma)=\mathcal T/F^*Z^{(p)} .
\]
Indeed \(N=0\) on each chart and the square block maps
onto \(Z^{(p)}\) as an fppf sheaf. Here the kernel is
automatically flat. Both quotients are vector bundles.
The inclusion holds, for example, if all global
one-forms are closed universally. In general the local
changes of coordinates above can involve \(p\)-th
powers. Whether one can always choose linear transition
maps under (a)--(c) alone remains open here.

\subsection{Which group has a vector hull?}
\label{pco:sub-hull}

Assume the hypotheses of Proposition~\ref{lco:prop-alb},
with formation of the Picard components compatible with
the twist. By \eqref{cpv:eq-kernel}, on the side of
\(P^{cip}\) one can just compare the identity components
of the Picard sheaves of the twists. The two comparisons
in (3.7) of scan~211 are therefore
\[
 P^{cip,0}_{X/S}\ \xleftarrow{\sim}\
 P^{cip,0}_{A^1/S}\ \simeq\
 P^{cip,0}_{A/S}\ \simeq\ B^{(p/S)} .
\]
Here the superscript \(0\) denotes the component on the
\emph{descended} side. For the torsor, changing an origin
acts trivially on the dual. On forgetting the connection
the map from the twist is \(V_B\) by \eqref{cpv:eq-V}.
The last remark on the sheet compares this finite-kernel
extension with \eqref{acr:eq-uve}. For the uncertainty
about the phrase introducing the comparison see
the reading by Claude Opus~5.5 and
\citep[P4--P5]{IVKSix112}.

\begin{proposition}\label{pco:prop-hull}
Let \(B\) be an abelian variety over a perfect field \(k\)
of characteristic \(p\). Put \(A=B^\vee\) and
\(\alpha_B=\ker V_B\). For any commutative affine group
scheme \(H\) of finite type over \(k\) with \(V_H=0\),
pushout of
\begin{equation}\label{pco:eq-finite}
    0\longrightarrow\alpha_B\longrightarrow B^{(p)}
       \xrightarrow{V_B}B\longrightarrow0
\end{equation}
gives a bijection from homomorphisms \(\alpha_B\to H\)
to isomorphism classes of commutative extensions of \(B\)
by \(H\) in group schemes, exact for the fppf topology.
Pushout by the vector hull of \(\alpha_B\) gives the
universal vector extension of \(B\).
\end{proposition}

\begin{proof}
We use the argument of GPT-6 Astra in Pro mode
\citep[part~b, supplementary proofs, C-SA04-707--708]{IVSAfour116}
\citep[P93-14]{IVDossier93}.
Verschiebung is natural for flat commutative group schemes
and vanishes on vector groups
\citep[\S\S4.3--4.3.2, pp.~471--472]{IVGabriel110}.
It vanishes on \(\alpha_B\) as well, since the restriction
of \(V_{B^{(p)}}=(V_B)^{(p)}\) to \(\alpha_B^{(p)}\) is
zero. Given \(0\to H\to G\to B\to0\), the map \(V_G\)
kills \(H^{(p)}\). Thus it factors through a lift
\(u:B^{(p)}\to G\) of \(V_B\). The lift is unique,
since any difference gives a homomorphism from a proper
geometrically connected abelian variety to an affine group
and hence is zero. Restrict \(u\) to obtain
\(h:\alpha_B\to H\). Then
\[
 (z,t)\longmapsto u(z)+t
\]
is locally onto and its kernel consists of
\((a,-h(a))\) for \(a\in\alpha_B\). This exhibits \(G\)
as the pushout. Conversely, for any \(h\) the pushout
sheaf is a torsor under \(H\) over \(B\), trivialized by
the isogeny \(V_B\). Affine descent represents it, and
its tautological lift restricts to \(h\).

Cartier duality identifies \(\beta=\alpha_B^D\) with
\(\ker F_A\)
\citep[Theorem~7.5 and Proposition~7.34, pp.~100, 111]{IVDual115}.
It is killed by Frobenius and has Lie algebra
\(\operatorname{Lie}(A)\), since the differential of
Frobenius is zero. Let \(I\) be the augmentation ideal
of \(R=\mathcal O(\beta)\). A map \(\alpha_B\to\mathbf G_a\)
is a primitive element of the dual Hopf algebra \(R^\vee\).
As a functional on \(R\) this is a derivation at the
augmentation. It vanishes on \(1\) and \(I^2\), and every
functional on \(I/I^2\) gives one. Thus
\[
 \operatorname{Hom}(\alpha_B,\mathbf G_a)
       =(I/I^2)^\vee=\operatorname{Lie}(A).
\]
Componentwise, maps to a vector group with underlying space
\(W\) are therefore linear maps
\(\operatorname{Lie}(A)^\vee\to W\).
Take the map to the vector group of
\(\operatorname{Lie}(A)^\vee\) corresponding to the identity.
This is the vector hull
\citep[I, Proposition~1.4, pp.~5--6]{IVMM115}.
The first assertion now gives the universal property for
vector extensions, with \emph{linear} changes of kernel.
\end{proof}

For example, over an algebraically closed field an ordinary
elliptic curve has \(\beta=\mu_p\) and
\(\alpha_B=\mathbf Z/p\mathbf Z\). Indeed
\(\ker F_A\) is connected and of order \(p\). The \(p\)
geometric points of \(B[p]\) go bijectively to those of
\(\alpha_B\) by Frobenius. The latter has order \(p\)
since \(V_B\) has degree \(p\), so is constant.
Cartier duality gives the other identification.
A homomorphism from the
constant group to \(\mathbf G_a\) can send \(1\) to any
scalar. A primitive in \(k[t]/(t^p-1)\) must be zero,
by comparing the coefficients of \(t^i\otimes t^i\)
for \(1\le i<p\) and then the constant term.
Thus enveloping the dual instead would change the answer.
Also, allowing all homomorphisms between vector groups
would admit \(x\mapsto x^p\). Even on the standard copy of
\(\mathbf Z/p\mathbf Z\) in \(\mathbf G_a\) its restriction
agrees with that of the identity. Uniqueness of the
factorization would fail.

\paragraph{Tangent spaces.}\label{pco:par-tan}
One can also recognize the vector extension for \(X\) in
Proposition~\ref{lco:prop-alb} over a field by linearizing
its two kinds of gluing data
\citep[C-SA04-649 and 651]{IVSAfour116}.
For definiteness work over an algebraically closed field and
rigidify at a point of \(X\). This removes the ambiguity
from the base, and the only automorphism respecting the
rigidification is the identity. Thus local representatives
with their rigidifications descend, by uniqueness of the
isomorphisms. At the trivial object write
\(g_{ij}=1+\epsilon h_{ij}\), \(\alpha_i=\epsilon b_i\).
The cocycle condition on \(h\) and
\[
             b_j-b_i=dh_{ij},\qquad db_i=0
\]
are the degree-one total cocycle equations for the
\emph{full} de Rham complex. Changes of frame give its
coboundaries. A constant can adjust the frame at the chosen
point without changing the coboundary. Conversely these
equations give the first-order deformation, whose underlying
line lies in the identity component since its reduction is
trivial. Thus the Lie algebra as a vector space is
\(H^1_{\rm dR}(X/k)\), and forgetting the connection gives
the map to \(H^1(X,\mathcal O_X)\) in \eqref{lco:eq-seven}
followed by inclusion of the kernel \(E_2^{0,1}\).

\subsection{Completion along the zero locus}
\label{pco:sub-nil}

The last two sheets of this argument, scans~212--213,
distinguish a flat connection whose \(p\)-curvature
\emph{vanishes} from one whose \(p\)-curvature vanishes
\emph{after reduction}. Keep \(p=0\) on the base for now.
Write \(\widehat{\mathcal H}\) for the kernel of restriction
to the reduced test scheme, so on \(T\) its elements are
the forms in \(\mathcal H(T)\) vanishing on \(T_{\rm red}\).
This condition is fppf local. Indeed, after a faithfully flat
cover the maps of reduced schemes are jointly surjective on
points, and a section of a vector bundle on a reduced scheme
is detected at all points. Here the bundle is the cotangent
bundle on \(X'_{T_{\rm red}}\), which is reduced by smoothness.
The same test works in \(\mathcal T\), by injectivity of
\(F^*\) after every base change.

On a line, locally the coefficients of the tensor are
scalars. They vanish after reduction precisely when they
are nilpotent. Indeed \(X_{T_{\rm red}}\) is reduced and
has the same underlying space as \(X_T\). For finitely many
coefficients the ideal they generate is then locally
nilpotent, with no global bound assumed on arbitrary \(T\).
Writing \(P^{cin}=K^{-1}(\widehat{\mathcal H})\), we obtain
\begin{equation}\label{pco:eq-nil}
\begin{aligned}
 0&\longrightarrow P^{cin}\longrightarrow P^{ci}
      \xrightarrow{\ K\bmod\widehat{\mathcal H}\ }
          \mathcal H/\widehat{\mathcal H},\\
 0&\longrightarrow P^{cip}\longrightarrow P^{cin}
      \xrightarrow{\ K\ }\widehat{\mathcal H}.
\end{aligned}
\end{equation}
This reads the initial \(P^{cip}\) in (4.1) as \(P^{cin}\),
as suggested by the preceding inverse image and by (4.2)
\citep[P6 and S3]{IVKSix112}.
There is no assertion of exactness at the last term of
either row.

\begin{example}\label{pco:ex-dual}
On \(\mathbf A^1\) over \(k[\epsilon]/(\epsilon^2)\),
with \(k=\mathbf F_p\), take
\(\nabla=d+\epsilon t^{p-1}dt\)
\citep[P2\_22]{IVSAthree116}.
It is flat, and for \(D=\partial_t\),
\[
 \psi_\nabla(D)=D^{p-1}(\epsilon t^{p-1})
              =(p-1)!\epsilon=-\epsilon
\]
by \eqref{rct:eq-line}. This is nonzero and square-zero,
so the two kernels differ. At \(p=2\), on the quotient
by \((t^2)\) the matrix of \(\nabla_D\) in the basis
\(1,t\) is
\(\left(\begin{smallmatrix}0&1\\\epsilon&0\end{smallmatrix}\right)\).
Its square is \(\epsilon I\)
\citep[C-SA04-706]{IVSAfour116}.
More generally the matrix example given by Claude Opus~5.5 on the free rank-two bundle
is recovered over \(k[t]\) by using the basis
\(\epsilon,1\) of the coefficient algebra. Multiplication
by \(\epsilon\) has just the upper right entry \(1\).
\end{example}

The calculation in \texttt{code/verify\_line\_curvature.py}
compares the two sides of the operator identity on every
basis vector modulo \(t^{3p}\) for \(p=2,3,5,7\), both
for this example and for \(d+(1+t+t^{p-1})\,dt\)
\citep[P2\_21--22]{IVSAthree116}. Differentiation preserves
the ideal since \(p\mid 3p\). The formula above holds on
the polynomial ring itself.

\paragraph{The kernel over the trivial class.}\label{pco:par-U}
Write \(U\) for the kernel of \(P^{cin}\to
\underline{\mathrm{Pic}}_{X/S}\) in (4.4). The letter in
(4.5) is less certain. By \eqref{lco:eq-rows}, \(U\)
is the inverse image of \(\widehat{\mathcal H}\) under
\(\gamma\) on \(\mathcal Z^1/d\log\mathcal U\). Thus
\begin{equation}\label{pco:eq-U}
 0\longrightarrow\underline{\mathrm{Cart}}
 \longrightarrow U\xrightarrow{\ \gamma\ }
 \widehat{\mathcal H}.
\end{equation}
The grammatical question about the word for this filtration
and the unmatched delimiter on scan~215 affect neither
the image here nor the filtration in \eqref{lco:eq-seven}
\citep[S4--S5]{IVKSix112}
\citep[D18-2052]{IVDossier93}.
If the map on descended Picard components to
\(B=\underline{\mathrm{Pic}}^0_{X/S}\) is an epimorphism,
(4.6) follows,
\[
 0\longrightarrow U\longrightarrow
 P^{cin}\times_{\underline{\mathrm{Pic}}_{X/S}}B
 \longrightarrow B\longrightarrow0.
\]
Indeed one can already lift locally with zero \(p\)-curvature.
In the abelian case the epimorphism is the isogeny \(V_B\).

\paragraph{Where to complete.}\label{pco:par-where}
Suppose \(P^{ci}\) is represented and its zero locus
\(P^{cip}\) is closed. A point over \(T\) belongs to
\(P^{cin}\) just when its restriction to \(T_{\rm red}\)
factors through this locus. This is completion along
the closed subset
\citep[Lemma~87.14.2 and Definition~87.14.3]{Stacks}.
For a finitely generated defining ideal, on affine charts
the pullback of each generator is nilpotent and thus some
power of the ideal vanishes. This gives the usual description
by infinitesimal neighborhoods.

In the universal extension \(E\) of Proposition~\ref{lco:prop-alb},
the descended component maps in by \(j\) of \eqref{acr:eq-j}
with \(A\) now the variety carrying the lines
and \(B\) its dual. On the abelian scheme
the zero locus over the dual is exactly \(j(B^{(p)})\),
as proved in Proposition~\ref{acr:prop-uve}. The same
holds in the comparison by \(a\). Indeed the pullback of
forms on the twist is an isomorphism by base change, and
\eqref{pco:eq-gamma} commutes with pullback, so the two
kernels agree. Thus (4.3) is the second row of
\eqref{pco:eq-nil} restricted to \(E\), with first term
\(B^{(p)}\). The completion in (4.6) retains this entire
abelian subvariety over a field. In positive dimension it
already differs on geometric points from completion at the
identity
\citep[R3]{IVKSix112}
\citep[C-SA04-650]{IVSAfour116}.
For an arbitrary \(X\) the inverse image of the identity
component under pullback of lines must be checked separately.
For instance a class outside it killed by \(p\) would pull
back from its twist to the trivial class.

\paragraph{The change of base assumption.}\label{pco:par-mixed}
Scan~211 allows \(p\) to be merely nilpotent. The deleted
passage on scan~212 considers local Noetherian hypotheses.
Even over \(\mathbf Z/p^2\mathbf Z\), raising to the
\(p\)-th power is not a ring endomorphism. It fixes \(1\)
but sends \(p\) to zero. Thus the preceding tensor and
the two rows cannot simply be carried over by their
characteristic-\(p\) formulas. Compare the crystalline
setting of \citep[Situation~60.5.1 and Proposition~60.17.4]{Stacks}.
There one uses a divided power base, a polynomial presentation
and its \(p\)-adically completed divided power envelope.
The connection on the complete module is integrable and
topologically quasi-nilpotent. In coordinates, for each
element only finitely many pairs of an index and a positive
power of its connection operator give values outside \(pM\),
where \(M\) is the module. This is a different criterion
with its own hypotheses. We leave the general mixed-base
interpretation of (4.1)--(4.6) open
\citep[MP-SA03-175]{IVDossier93}.

\section{Lifting an abelian scheme by moving its Hodge subspace}
\label{abl:sec}

What can move when an elliptic curve is lifted through a
square-zero ideal? There is a plane that one can identify
across the different lifts. Inside it, the line of invariant
differentials can move. For an abelian scheme of dimension
\(g\) one replaces the line by a \(g\)-plane. The main
point is to identify the ambient modules \emph{without}
requiring the identification to carry one such subspace
to the other.

Grothendieck takes up this problem on scans~44--48 of
cote~93, folios~43--47 \citep{GrothCote93}. Read the last
line of scan~46 straight into the first display of scan~47.
They give the second description of the plane. Compare the
Montr\'eal course \citep[V, \S\S4--5, pp.~115--120]{IVGbt125}
and the reading of pp.~43--47 by Claude Opus~5.5.
We follow the distinction in the notes of GPT-6 Astra
in Pro mode between the comparisons supplied by the
sheets and the proofs they announce
\citep[C25--C34]{IVPro93a}
\citep[BT01--BT15]{IVPro93}. Compare GPT-6.2 Astra's
reading \citep[scans~47--48]{IVKSeven122}.
One can read through \S\ref{abl:sub-deform} without
choosing a prime. For the passage to a \(p\)-divisible
group go to \S\ref{abl:sub-bt}.

\subsection{Which universal extension?}\label{abl:sub-hodge}

For an abelian scheme \(f:A\to S\) with zero section \(e\),
write \(A^\vee\) for the dual abelian scheme and
\(\omega_A=e^*\Omega^1_{A/S}=(\operatorname{Lie} A)^\vee\).
The Hodge sequence is
\begin{equation}\label{abl:eq-hodge}
 0\longrightarrow\omega_A\longrightarrow H(A)
 \longrightarrow\operatorname{Lie} A^\vee\longrightarrow0,
 \qquad H(A)=R^1 f_*\Omega^\bullet_{A/S}.
\end{equation}
All three terms are locally free and commute with base
change. Indeed the invariant forms give \(f_*\Omega^1_{A/S}\),
and a tangent vector of the dual is represented by
transition functions \(1+\epsilon a_{ij}\), \(\epsilon^2=0\),
so the right term is \(R^1f_*\mathcal O_A\).
Scan~45 and the printed sequence use \(\mathcal O_S\)
in this last expression. The degree-zero sheaf of the
relative complex is on \(A\). If a base sheaf is intended,
it must be pulled back. For exactness and base change see
Berthelot, Breen and Messing
\citep[2.5.2--2.5.3, pp.~99--103]{IVBBM125}
and compare \citep[CL-SA03-664--666]{IVDossier93}.

The universal vector extension of an abelian scheme \(B\)
has kernel \(\omega_{B^\vee}\), viewed as a vector group.
Consequently the extension we need is
\begin{equation}\label{abl:eq-extension}
      0\longrightarrow \omega_A\longrightarrow E(A^\vee)
        \longrightarrow A^\vee\longrightarrow0 .
\end{equation}
Take \(X=A\) in \S\ref{acr:sub-vector}. A point in the
tangent space at zero is given by the \(1+\epsilon a_{ij}\)
above together with connection forms \(\epsilon\eta_i\).
In frames related by \(s_j=(1+\epsilon a_{ij})s_i\),
\[
 \delta a=0,\qquad \eta_j-\eta_i=d a_{ij},
 \qquad d\eta_i=0 .
\]
Changing frames adds a coboundary. This identifies
\(\operatorname{Lie} E(A^\vee)\) with \(H(A)\).
Forgetting the forms gives exactly the last arrow of
\eqref{abl:eq-hodge}. See Mazur and Messing
\citep[I, (4.1.4)--(4.2.1), pp.~46--51]{IVMM115}.

\paragraph{The two stars on folio~46.}\label{abl:par-star}
The display at the join uses \(E(A^*)\) and the next
clause says \(E(A)\). The same switch occurs on
p.~118 of the course. The sequence itself decides which
one to take. For \(u:A\to B\), pullback carries \(H(B)\)
to \(H(A)\), and \(u^\vee:B^\vee\to A^\vee\) gives
exactly this direction on the Lie algebras. Thus at \(S\)
the two conventions are
\[
 \mathbb D^*(A)_S=H(A)=\operatorname{Lie}E(A^\vee),
 \qquad
 \mathbb D_*(A)_S=\operatorname{Lie}E(A)=H(A^\vee).
\]
Here \(\mathbb D_*(A)_S=H(A^\vee)\) by biduality.
In the typescript the subscript star in the second
convention is accompanied by an inserted dual on the
far right. The course prints a superscript star there
on the left and omits the final dual. Keeping an extra
linear dual on \(H(A^\vee)\) would reverse the arrows
again. Likewise the vector space in the subgroup
calculation is \(\mathfrak t_A^\vee=\omega_A\),
where \(\mathfrak t_A=\operatorname{Lie}A\), even where
the print drops the dual on \(\mathfrak t_A\).
See \citep[BT02, BT05--BT06]{IVPro93},
\citep[part~a, \S1]{IVSAfour116}
and \citep[C-SA04-12 and SA04-8]{IVDossier93}.

What duality \emph{does} give is a perfect pairing of
\(H(A)\) with \(H(A^\vee)\). The mixed K\"unneth
component of the first Chern class of the Poincar\'e
bundle gives a map \(H(A)^\vee\to H(A^\vee)\).
The class is in the first Hodge step, so its image in
the tensor product of the two Hodge quotients vanishes.
The two off-diagonal components are isomorphisms.
Indeed restriction in an infinitesimal direction of
one factor gives the corresponding tangent class in
the Picard scheme of the other by the defining property
of the Poincar\'e bundle. Interchanging the two factors
introduces the sign of interchanging two degree-one
classes. This proves perfection and makes the two
Hodge subbundles exact annihilators
\citep[5.1.1--5.1.6, pp.~205--210]{IVBBM125}.
This argument uses no polarization. See also
\citep[\S1, pp.~1379--1380]{IVCole125} for the distinction
between the Chern class and curvature descriptions.
With Frobenius one must retain the Tate factor. For
example, over a perfect field with Witt Frobenius
\(\sigma\), in the integral contravariant convention,
\(\langle Fx,Fy\rangle=p\,\sigma\langle x,y\rangle\)
\citep[Propositions~3.23--3.24, pp.~100--101]{IVOda111}.
Indeed the adjoint of \(F\) is \(V\) with the
Frobenius change of scalars, and \(VF=p\).
The underlying pairing on the sheet omits these operators.

\subsection{Identifying the ambient modules}\label{abl:sub-crys}

Use the absolute nilpotent crystalline site over
\(\mathbf Z\) of scan~44. On a test \(U\hookrightarrow T\)
the ideal \(I\) has locally nilpotent divided powers.
Here \(I^{[m]}\) is generated by products of divided
powers of total index at least \(m\), and locally
\(I^{[m]}=0\) for some \(m\)
\citep[III, (1.1)--(1.2), p.~77]{IVMess125}.
For clarity take \(U=S\), as one may after restriction.
On an affine \(T\) an abelian lift \(A_T\) exists.
Grothendieck refers to Mumford's \emph{Geometric Invariant
Theory}. Messing specifies the use of Proposition~6.15
in lifting subtraction and applying rigidity, after the
smooth scheme has been lifted
\citep[IV, (2.8.1), pp.~148--149]{IVMess125}.
See Illusie's account of Grothendieck's theorem
\citep[Appendix~1, A.1.1--A.1.2, p.~188]{IVIll125}
for the affine assertion. No polarization has to lift.

The manuscript's prescription is
\begin{equation}\label{abl:eq-eval}
 \mathbb D^*(A)=R^1 f_{\mathrm{cris}*}\mathcal O_{A_{\mathrm{cris}}},
 \qquad
 \mathbb D^*(A)_T\simeq H(A_T)
        \simeq\operatorname{Lie} E(A_T^\vee).
\end{equation}
The deletion of the word suggesting a canonical lift
on scan~44 matters. The comparison between two choices
must be canonical. It must compose for three choices
and commute with changes of the test.

Here one should distinguish two descent arguments
\citep[HC14]{IVPro93} and \citep[SA04-279]{IVDossier93}.
At first order the isomorphisms of two smooth lifts as
schemes may form a torsor without a global section.
The roof \eqref{sqj:eq-roof} uses the sheaf of these
isomorphisms and the additive homotopies on overlaps.
Proposition~\ref{sqj:prop-transport} checks composition
even in this case. This gives transport on de Rham
complexes. To compare the universal extensions as
\emph{groups} on a divided-power test we need the
multiplicative construction below.

\paragraph{The multiplicative construction.}\label{abl:par-primitive}
Here is how Mazur and Messing obtain all three properties
\citep[II, (1.1)--(1.6), pp.~62--66]{IVMM115}.
In the \(R^1 f_{\mathrm{cris}*}\mathbf G_m\) description
on scan~46 take the primitive part. On flat tests take
classes killed by \(m^*-p_1^*-p_2^*\), with \(m\)
addition and \(p_i\) the projections, and sheafify
locally on the base. Indeed on a smooth lift the
invertible crystals for this nilpotent site correspond
to line bundles with integrable relative connection.
Restriction along the nilpotent divided-power immersion
identifies the crystal categories with those for the
reduction relative to the same test. These identifications
preserve tensor product and the three pullbacks.
Primitivity, with the normalization at the identity,
recovers \eqref{abl:eq-extension} on the lift.

There really can be more classes before imposing that
condition. In characteristic \(p\) pull a degree-one
line bundle on the Frobenius twist of an elliptic curve
back by relative Frobenius. The transition functions
have zero relative differential. The zero connection
forms therefore fit together, but the degree is \(p\),
so the class lies outside the dual elliptic curve.
Compare \S\ref{lco:sub-sheaf} and
\citep[MP-SA03-110]{IVDossier93}.

A homomorphism on the reduction now acts by pullback
of crystalline extension classes even if it has no
lift. Composition and divided-power base change follow
from pullback. Applying this to the identity between
the two reductions gives the required isomorphism of
the \emph{groups}. It can move the vector kernel.
On passing to tangent spaces the split infinitesimal
units \(1+\epsilon a\) give the additive crystalline
class of \eqref{abl:eq-eval}. Thus the maps on these
Lie algebras are the crystalline cohomology maps,
including when the original homomorphism has no lift.
This proves the assertion about the ambient modules
and their base changes. The pairing above transports
with them. Indeed the Poincar\'e bundle on a lift of
the product lifts the bundle on the reduction, whose
crystalline first Chern class evaluates to its de Rham
first Chern class. In the connecting map on units the
divided-power logarithm on \(1+I\) is the finite sum
\(\sum_{n\ge1}(-1)^{n-1}(n-1)!\gamma_n(x)\) at \(1+x\).
On lifted transition functions the resulting de Rham
representative is \(d\log\) of the transitions. This
construction is functorial and the sum terminates here
without choosing a prime. Compare the crystalline
construction over a \(p\)-nilpotent base in
\citep[5.1.7--5.1.10, pp.~210--212]{IVBBM125}.

\subsection{How far the line moves}\label{abl:sub-deform}

\begin{theorem}[The deformation statement on folios~44--46]
\label{abl:thm-lift}
Let \(S\hookrightarrow T\) be a thickening with locally
nilpotent divided powers as above. Giving an abelian
scheme over \(T\) is equivalent to giving an abelian
scheme \(A/S\) and a locally direct summand
\[
           F\subset\mathbb D^*(A)_T
     \quad\text{lifting}\quad \omega_A\subset H(A).
\]
An arrow to \((B,F')\) is a homomorphism \(u:A\to B\)
such that \(\mathbb D^*(u)_T(F')\subset F\).
\end{theorem}

\begin{proof}
We spell out the first-order argument because the
site here has no preferred prime. It uses the affine
lifting theorem and the comparison of Mazur and Messing
above. For the exponential proof when a prime is locally
nilpotent see below. Compare the scope question in
\citep[CL-SA03-667--670, MP-SA03-107--108]{IVDossier93}.

First suppose \(T\) affine with square-zero ideal \(J\)
and with \(\gamma_n(J)=0\) for \(n\ge2\). Choose lifts
\(X,Y\) of \(A,B\). Lift \(u\) locally on \(X\) to maps
\(u_i:X_i\to Y\) by smoothness. The differences
\(u_j^*-u_i^*\) are derivations with values in
\(J\mathcal O_X\). By translation on \(B\) their
\v Cech class is
\begin{equation}\label{abl:eq-obstruction}
 c(u)\in H^1(A,\mathcal O_A)\otimes
              \operatorname{Lie} B\otimes J
   =\operatorname{Hom}(\omega_B,\operatorname{Lie}A^\vee)
       \otimes J ,
\end{equation}
where we use modules on the affine reduction. Tensoring
with an arbitrary \(J\) here is legitimate. A flat
\v Cech complex for \(\mathcal O_A\) has locally free
cohomology in every degree by
\citep[2.5.2]{IVBBM125}, so the higher Tor contributions
vanish. The same applies to products.

The class vanishes precisely when local maps can be
corrected to glue, by the derivation calculation of
\S\ref{sqj:sub-geom}. A global lift is unique after
requiring it to send zero to zero. Indeed two lifts
differ by a constant infinitesimal translation since
\(f_*\mathcal O_A=\mathcal O_S\). Subtracting the value
at zero gives the required normalization. Applying
uniqueness on \(X\times_T X\) shows that the normalized
lift is a homomorphism.

\emph{Where is the obstruction in the filtration?}
Transport \(H(Y)\) to \(H(X)\) by the crystalline map
induced by \(u\), then project to \(H(X)/\omega_X\).
On \(\omega_Y\) this composite reduces to zero and so
gives a map \(\omega_B\to J\otimes\operatorname{Lie}A^\vee\).
It is precisely \eqref{abl:eq-obstruction}. To see this,
represent an invariant form \(\eta\) on \(Y\) by the
trivial line with connection \(d+\epsilon\eta\).
On \(X_i\) use the lift \(u_i\). On overlaps the change
from the \(j\)-frame to the \(i\)-frame is
\[
  1+\epsilon\,\iota_{u_j^*-u_i^*}\bar\eta .
\]
Indeed the crystal identifies the two pullbacks by
first-order Taylor transport. Its linear term is the
connection applied to the difference of the maps.
All higher divided terms vanish by our choice of
divided powers on \(J\). Equivalently, on the first
infinitesimal diagonal the transport of a frame is
the frame plus its covariant differential evaluated
on the difference. Since \(d\eta=0\), its connection
forms differ by \(d\iota_{u_j^*-u_i^*}\bar\eta\), as
in \eqref{sqj:eq-add}. Forgetting the connection leaves
exactly the cocycle asserted, with our convention for
\(s_j/s_i\). This proves the morphism criterion.

\emph{Realizing every displacement.}
Fix one lift \(X\) of \(A\). All lifts of the summand
are graphs relative to a chosen complement of \(\omega_X\),
with displacement in
\[
      \operatorname{Hom}(\omega_A,\operatorname{Lie}A^\vee)
        \otimes J .
\]
The graph parametrization follows by projecting back
to \(\omega_X\), an isomorphism on reduction and hence
an isomorphism. The preceding calculation for the
identity shows that the displacement is the class
of the local identifications, in the indicated direction.
Every such class can be used to glue a second lift.
On an affine cover of \(A\) twist the gluing of \(X\)
by \(1+D_{ij}\), where the \(D_{ij}\) are a cocycle
of vertical derivations representing that class.
The products of corrections vanish. Reversing the
identifications changes the sign, so either direction
realizes all displacements.

Here one needs an \emph{abelian} lift. The glued scheme
is smooth and proper. Indeed it is locally a smooth
lift, its diagonal is an immersion and stays closed
topologically by reduction, and universal closedness
can also be checked after this nilpotent reduction.
Choose a lift of zero by smoothness over the affine
base. The obstruction to lifting addition vanishes
on both axes, where the identities lift. Restriction
to the axes is an isomorphism on \(H^1(\mathcal O)\)
by K\"unneth, hence the obstruction vanishes.
Normalize the lifted operation at the origin. Both
unit laws, commutativity and associativity follow by
uniqueness of pointed lifts on the respective products.
The shear \((x,y)\mapsto(x,x+y)\) is an isomorphism
since it is so on reduction and both schemes are flat
over the square-zero thickening. Indeed on structure
sheaves the map is an isomorphism on the quotient and
on the ideal obtained by tensoring the quotient with
\(J\). Its inverse at \((x,0)\) supplies negation.
This proves essential surjectivity in the first step.

Finally pass from \(\mathcal O_T/I^{[r]}\) to
\(\mathcal O_T/I^{[r+1]}\), starting at \(r=1\).
The kernel has square zero and its divided powers of
index at least two vanish since
\(\gamma_n(I^{[r]})\subset I^{[nr]}\). The comparisons
at successive steps agree with the original one by
restriction of the same crystalline extension classes
(\S\ref{abl:par-primitive}). Thus the argument iterates
locally in finitely many steps. On overlaps the identity
of the filtered data lifts uniquely. These lifts satisfy
the cocycle condition by uniqueness and glue the schemes
and the homomorphisms.
\end{proof}

The module of first-order displacements has coefficient
bundle of rank \(g^2\), with one free parameter when
\(g=1\) and \(J\) is a line. This answers the tangent
question connected to scan~18
\citep[C29]{IVPro93a}. Even a smooth one-parameter
deformation space does not specify the order of its
map to the \(j\)-line. A parameter on the marked space
and a parameter on the quotient by automorphisms need
not agree.

\paragraph{Recovering the quotient on scan~47.}\label{abl:par-quotient}
Given \(F\), the theorem supplies a lift \(X/T\). In
the canonically identified group
\(\underline E(A^\vee)_T=E(X^\vee)\) the vector
kernel \(L=\omega_X\) has Lie module \(F\) and
\[
          \underline E(A^\vee)_T/L=X^\vee .
\]
Thus one must dualize the quotient to get \(X\).
The subgroup so obtained is independent of the
representative \(X\) by uniqueness of the marked
isomorphism and compatibility with liftable maps.

To start instead with the subgroup, as Grothendieck
proposes, one needs the exponential step deferred on
the sheet. Suppose \(p\) is locally nilpotent on \(T\).
In Messing's construction linear equivalence allows a
linear change of coordinates lifting the given one and
an exponential correction in the formal group.
A local lift supplies the distinguished equivalence
class, independent of the lift by normalized transport.
In this class the differential determines the subgroup.
Indeed both the exponential corrections and the changes
of the lifted Lie summand are parametrized by linear
corrections into \(I\) times the Lie module, modulo
the changes of coordinates. Differentiating the
exponential gives that same parameter
\citep[III, (2.7.7), pp.~105--106, IV, (2.2), and
V, (1.7), p.~152]{IVMess125}. The quotient is
representable by the lifting argument in
\citep[V, (1.9)--(1.10), pp.~157--158]{IVMess125}.
There one first obtains local representability from
the representable reduction, then smoothness and finite
presentation by the vector torsor, separatedness from
the closed kernel and properness from the reduction.
This is the covariant proof applied to the dual.
For the distinction between the distinguished class
and all additive embeddings see also
\citep[5.41--5.45, pp.~329--331]{IVIIA125}.

\subsection{A rigidity argument over the rationals}
\label{abl:sub-rigid}

Which lifts are being compared? On scan~46 of cote~93
Grothendieck refers to an earlier letter to Tate. The closest
match is his letter from Pisa of May 1966
\citep[scans~2 and 23--27, \S\S2.4--2.6]{IVPisa99}.
Illusie identifies the letter by its opening and discusses
precisely the universal extension of \S2.6
\citep[pp.~1, 7 and 16--17]{IVIllPisa105}.

Section 2.4 starts the comparison with an abelian scheme \(A\) on an affine
\(S\) and a nilpotent thickening \(S\hookrightarrow T\),
then proposes gluing. Given an abelian lift \(B/T\), first
\(H^1_{\mathrm{dR}}(B/T)\), then the whole universal
extension \(G(B/T)\), our \(E(B)\), should be independent
of the choice of \(B\). The insertion on p.~23 strengthens
the comparison to uniqueness. We take the base \(T\) from
the continuation on p.~24 and require the comparison to
induce the identity on the common reduction
\citep[scans~23, items~2--3, 25, items~3--5 and
26, item~1]{IVProSix99}.

On p.~25 Grothendieck reports the characteristic-zero case
in~(a). The margin rejects the unrestricted assertion in~(b)
about infinitesimal automorphisms and questions the first-order
claim in~(c) \citep[scan~27, item~1]{IVProSix99}.
For the distinct obstruction to transport in \S2.7 see
\S\ref{hwl:sec-family}. The note on cote~93, scan~46 \citep{GrothCote93},
explicitly allows \emph{any} smooth group lift of \(E(A)\)
and a \emph{nil} ideal. These two steps require proof even
after comparing all the \(E(B)\). The following
argument completes the cohomological suggestion in
\citep[C31--C32]{IVPro93a}
\citep[SA03-679--680 and MP-SA03-109]{IVDossier93}.

\begin{proposition}\label{abl:prop-rigid}
Let \(S\) be a \(\mathbf Q\)-scheme and \(S\hookrightarrow T\)
a closed immersion defined by a nil ideal. A lift of
\(E(A)\) as a smooth group scheme, with fixed identification
on \(S\), exists and is unique up to unique marked
group isomorphism.
\end{proposition}

\begin{proof}
Work locally with \(T=\operatorname{Spec} R\), \(S\)
defined by \(I\). The integers invertible modulo \(I\)
are invertible on \(T\). Choose an abelian lift \(X\)
as in \S\ref{abl:sub-crys}, so \(E(X)\) gives existence.
For the extension of affine existence from nilpotent
to nil ideals, write \(R/I=\varinjlim R/J\) over
finitely generated \(J\subset I\). The abelian scheme
and its laws descend to one stage by finite presentation.
Smoothness and separatedness hold at a sufficiently
late stage, and the nil reduction detects universal
closedness and leaves the geometric fibers unchanged
\citep[Tags 01ZM and 081C, Lemmas 32.8.6 and 32.8.9]{Stacks}.
Now \(J\) is nilpotent. Compare
\citep[proof of 2.5.5, pp.~103--104]{IVBBM125}.

For \(q:E(X)^r\to T\), \(r=1,2\), one has
\(Rq_*\mathcal O=\mathcal O_T\) by Coleman
\citep[Corollary~2.7, p.~1385]{IVCole125}
applied to \(X^r\). Universal extensions commute
with products by additivity of the extension functor.
The same assertion holds on every reduction
\citep[Theorem~2.1, p.~120]{IVFM104}.
Consequently for any base module \(M\), the pullback
\(q^*M\) has global sections \(M\) and no higher
cohomology, by the flat \v Cech calculation used in
\eqref{abl:eq-obstruction}.

Let \(Y\) be any smooth group lift. Over a square-zero
step, a given pointed isomorphism from the reduction
of \(E(X)\) to that of \(Y\) lifts locally as a map
by smoothness. Differences are sections of the pullback
of the Lie module of the target tensored with the
square-zero ideal. Thus \(H^1=0\) gives a global map
and \(H^0=M\) gives uniqueness once we adjust the
value at zero. Apply the same uniqueness with \(r=2\)
to multiplication. The map is a homomorphism, and an
isomorphism by flatness as in the shear argument.
This proves the assertion for a nilpotent ideal by
iteration.

For a nil ideal the marked isomorphism and its inverse
descend to some \(R/J\) as above, together with the
identities they satisfy. Indeed \(Y\) is locally of
finite presentation, and quasi-compactness and
quasi-separatedness follow from those of its reduction,
since the underlying spaces, also of the products, are
unchanged. Apply the nilpotent case across \(J\).
Any two candidates agreeing on \(S\) agree already
over some \(R/J\) by the same limit lemma and hence
over \(R\). This uniqueness gives descent from the
affine opens.
\end{proof}

One cannot simply omit the rationality hypothesis.
For instance over \(k[t]/(t^{p+1})\) in characteristic
\(p\), Book~II.A compares two lifts of an ordinary
elliptic curve with parameters \(1\) and \(1+t\)
\citep[Proposition~5.44, pp.~330--331]{IVIIA125}.
The intrinsic image of \([p]\) on the universal
extension is the quotient of the elliptic curve by
\(\mu_p\). Its ordinary extension parameter becomes
\(1\) in one case and \(1+t^p\) in the other, so even
the unmarked groups differ. The ideal \((t)\) cannot
have divided powers, since \(p!\gamma_p(t)=t^p\ne0\).

\subsection{Passing to the \texorpdfstring{\(p\)}{p}-divisible group}
\label{abl:sub-bt}

A change of site intervenes between the remark at the
foot of scan~47 and the comparison on scan~48.
Now \(p\) is locally nilpotent on \(S\). Take the full
crystalline site of Berthelot with \(p\) locally
nilpotent on the tests, allowing divided powers without
the bound of \S\ref{abl:sub-crys}. Use the big crystalline
topos with the flat topology and denote the direct image
of a flat sheaf \(G\) by \(\underline G\). In the
convention of Berthelot, Breen and Messing one may take
base \(\operatorname{Spec}\mathbf Z_p\) with zero
divided-power ideal. Requiring compatibility with the
canonical divided powers on \(p\) gives a restriction
\citep[2.5.7 and 3.3.6, pp.~106 and 144]{IVBBM125}.

\paragraph{The two constructions.}\label{abl:par-ext}
For a Barsotti--Tate group \(G\) the contravariant
realization in this convention is
\[
  \mathbb D^*(G)=
  \mathcal{E}\!xt^1_{\mathrm{CRIS}}
      (\underline G,\mathcal O_{S/\Sigma}),
 \qquad \Sigma=\operatorname{Spec}\mathbf Z_p .
\]
This is internal Ext of abelian sheaves. A representative
is an additive torsor with the extension law, including
the compatibilities on products. For \(G\) these data
are taken compatibly on the finite levels. Forgetting
the law would give the wrong construction. When
\(\widetilde G\) lifts \(G_U\) on a test \(U\hookrightarrow T\),
\begin{equation}\label{abl:eq-btlie}
 \mathbb D^*(G)_T\simeq
             \operatorname{Lie} E(\widetilde G^D),
\end{equation}
where \(D\) denotes Cartier duality. Indeed the crystalline
extension law gives the connection on the lifted torsor.
Passing from multiplicative rigidified extensions to
their tangent spaces replaces the units by the additive
coefficients. The finite-level calculation stabilizes
locally when \(p^N=0\) on the base and the torsion
level is at least \(N\). See
\citep[II, (6.7)--(6.14), (7.12)--(7.14), (8.7)
and (9.1)--(9.3), pp.~77--94]{IVMM115}
and \citep[1.4.4--1.4.7 and 3.3.5]{IVBBM125}.
The transition maps give a locally free crystal of rank
\(\operatorname{ht}G\). On an affine test lift \(G[p]\)
by Illusie's Theorem~4.4(a), then lift \(G\) with this
truncation by~(f) \citep[pp.~171--172]{IVIll125}.
At \(S\) the sequence has ends \(\omega_G\)
and \(\operatorname{Lie}G^D\).
For the different domains of the entire extension,
its completion and its Lie algebra see
\citep[4.143--4.146, pp.~236--238]{IVIIA125}.

\paragraph{Why the torsion suffices.}\label{abl:par-torsion}
Take \(G=A[p^\infty]\), written \(A(\infty)\) on
scan~48. Its dual is \(A^\vee[p^\infty]\) by duality
for the kernels of multiplication. In the fppf quotient
\(Q=A/G\), multiplication by \(p\) is surjective by
local divisibility of \(A\), and injective since an
element whose multiple belongs to \(G\) already belongs
to \(G\). For coefficients killed by \(p^N\) this
forces every Ext from \(Q\) to vanish. The same scalar
acts invertibly in the first variable and by zero in
the second.

To carry the argument to the crystalline topos one needs
exactness after direct image. It holds here because the
kernel is a filtered union of the finite locally free
\(A[p^n]\) \citep[1.1.7 and 1.3.2, pp.~16--18 and
38]{IVBBM125}. Apply the scalar argument locally to
internal Ext. Thus, writing \(\mathcal O=\mathcal O_{S/\Sigma}\),
\begin{equation}\label{abl:eq-bt}
 R^1 f_{\mathrm{CRIS}*}\mathcal O_{A/\Sigma}
   \ \xleftarrow{\ \sim\ }\
  \mathcal{E}\!xt^1_{\mathrm{CRIS}}(\underline A,\mathcal O)
   \ \xrightarrow{\ \sim\ }\
  \mathbb D^*(G).
\end{equation}
The right arrow is restriction. The left one, forgetting
the extension law, is an isomorphism by
\citep[Theorem~2.5.6, p.~104]{IVBBM125}.
The proof uses the addition and projection maps on powers
of \(A\) and primitivity in degree one. Both arrows
respect base change. At the identity test they identify
the Hodge sequences by the corresponding calculation
with the crystalline ideal and its quotient
\citep[2.5.8 and 3.3.7, pp.~106--108 and 144--145]{IVBBM125}.
See also the earlier account
\citep[\S3, Proposition~2 and (3.1), p.~27]{IVBM125}
and the series comparison
\citep[Theorem~4.146, p.~238]{IVIIA125}.
For the tangent terms one can see the identification
directly. Over a region where \(p^N=0\), multiplication
by \(p^N\) kills all tangent vectors, so they already
factor through the finite kernel. Apply this also to
\(A^\vee\). On scan~48 Grothendieck explains that
postulating \eqref{abl:eq-bt} suggested what to look
for in the case of arbitrary \(G\).

\paragraph{What the brackets on scan~48 add.}\label{abl:par-group}
For the groups themselves there is a cartesian square
of fppf sheaves
\[
\begin{array}{ccc}
 E(G)&\longrightarrow&E(A)\\
 \big\downarrow&&\big\downarrow\\
 G&\lhook\joinrel\longrightarrow&A .
\end{array}
\]
Indeed restriction on extensions by any vector group
is an isomorphism by the same calculation with \(Q\).
Thus the pullback has the universal property with
\emph{linear} coefficient maps. Uniqueness with the
endpoints fixed also follows since a map from \(G\)
to a vector group is zero by divisibility. A local
section over \(A[p^n]\) is killed by \(p^{n+N}\)
when \(p^N=0\) on the base, and the converse inclusion
of torsion sheaves is immediate. Therefore
\[
            E(G)\simeq E(A)[p^\infty].
\]
The right side denotes the torsion subsheaf. Its vector
kernel already lies in bounded torsion locally, so for
positive dimension this is no Barsotti--Tate group.

The argument so far is on one base
\citep[BT14--BT15]{IVPro93}
\citep[P93-09, CL-SA03-1206]{IVDossier93}.
On tests with locally nilpotent divided powers Messing
checks that the maps of these squares commute with
normalized transport for different lifts. In the pushout
description the difference of the two composites on
the divisible factor lands in the kernel of reduction,
killed locally by a power of \(p\) on flat tests.
It therefore vanishes by divisibility. On the vector
factor the two maps have the prescribed exponential
normalization. Uniqueness with that normalization
gives the commuting square. This yields the asserted
identification of the torsion subcrystal in groups
\citep[V, Theorem~2.1, (2.1.1)--(2.1.4) and proof,
pp.~159--165]{IVMess125}. Its Lie comparison is an
isomorphism. For compatibility with the pullback on
cohomology see \citep[II, Lemma~13.1 and (13.5),
pp.~119--122]{IVMM115}. The full-site assertion in
\eqref{abl:eq-bt} concerns modules.

\paragraph{The passage to Serre--Tate.}\label{abl:par-st}
Let both \(p\) and the ideal of \(S\hookrightarrow T\)
be locally nilpotent on \(T\). Then an abelian scheme
over \(T\) amounts to a triple consisting of \(A/S\),
a Barsotti--Tate group over \(T\) and an identification
of its reduction with \(A[p^\infty]\). Arrows are
compatible pairs of homomorphisms.

Here is the argument indicated in the insertion on
scan~48. First take locally nilpotent divided powers.
Messing's filtration theorem for Barsotti--Tate groups
uses the groups locally liftable to this test. For
\(A[p^\infty]\) an affine lift of \(A\) supplies that
hypothesis. Apply the theorem to the dual in our
convention. The two deformation problems now ask
for the same direct summand, with the same condition
on every homomorphism, by the comparisons above.
This proves both existence and full faithfulness
\citep[V, (1.4)--(1.7), (1.10) and (2.3.6)]{IVMess125}.
For a general nilpotent ideal filter by ordinary powers.
Each successive kernel has square zero, hence admits
the divided powers zero in indices at least two.
Apply the equivalence at each step, using the given
lifted group restricted to that step. Uniqueness
for the gluing maps supplies descent
\citep[V, (2.3)--(2.3.5), pp.~166--170]{IVMess125}.
For the other proof by Drinfeld, which lifts a multiple
of the morphism and tests its kernel on finite torsion,
see Katz \citep[Theorem~1.2.1, pp.~143--146]{IVKat125}.
Compare \citep[Appendix~1, A.1.3]{IVIll125}
and \citep[5.32 and 5.39, pp.~322 and 328]{IVIIA125}.
The two deleted headings at the bottom of scan~48
concern passage to the limit and a functor to \(p\)-adic
sheaves. Neither is used in this finite induction.

\section{Can one recover a group from its Dieudonn\'e crystal?}
\label{dpv:sec}

A morphism can vanish on every geometric fiber and even on
every finite Witt thickening of the base, yet be nonzero on
a test with a nine-dimensional algebra over \(\mathbf F_p\). To see what this means for recovery, distinguish the two
questions Grothendieck asks on scan~39 of cote~93. Does every map of crystals between the
given objects come from a unique group map in the reverse
direction? Which objects occur at all?

The cover on scan~37 bears the number V. Compare the order of
the problems, the insertion on scan~42 and the change to abelian
schemes midway through scan~44 with Chapter~V of the Montr\'eal
course \citep[scans~37--44]{GrothCote93}
\citep[V, \S\S1--4, pp.~107--115]{IVGbt125}.
For English see Eric Peterson's translation of the course
\citep[Problems 5.1.2--5.1.3, Theorem 5.2.5 and \S5.3]{IVPet126}.
For the sheets compare the reading of pp.~36--43 by Claude Opus~5.5.
The parallel does not date the marginal additions
\citep[C01]{IVPro93a}. For the abelian part of the programme
see \S\ref{abl:sec}.

\subsection{Which data survive reduction?}\label{dpv:sub-red}

Let \(p\) be locally nilpotent on \(S\) and put \(X=V(p)\).
Use the full crystalline site, with divided powers compatible
with the canonical ones on \(p\mathbf Z_p\). Thus the tests
are divided-power thickenings \(U\hookrightarrow T\) of schemes
over the base, with \(p\) locally nilpotent on \(T\). We can use
the big site with flat, locally finitely presented coverings.
On \(X\) this is the base convention of the course. On each
affine test the structural map factors through some
\(\mathbf Z/p^n\), so completing \(\mathbf Z_{(p)}\)
at \(p\) changes nothing here
\citep[IV, \S4 and V, \S1]{IVGbt125}.
For the passage from the small site and for the distinction
from the convention of \S\ref{abl:sub-bt} see
\citep[\S3, pp.~8--9]{IVLau126} and
\citep[3.3.6]{IVBBM125}.

Restriction from \(S\) to \(X\) is an equivalence on finite
locally free crystals. To evaluate the inverse on
\(U\hookrightarrow T\), use \(U_0=V(p)\subset U\) and the
same \(T\). If the old ideal is \(J\), the new one is
\(J+p\mathcal O_T\). Compatibility supplies the divided powers
on the sum. A crystal on \(S\) identifies its two values by
the arrow with identity on \(T\). This construction commutes
with maps of tests and restricts to the identity over \(X\)
\citep[Remark 3.1]{IVLau126}. Thus for a Barsotti--Tate group
\(G/S\), base change identifies its unfiltered crystal with
the one obtained from \(G_X\) in this way.

Write \(M=\mathbb D^*(G_X)\) in the contravariant convention of
\S\ref{abl:sub-bt} and \(M^{(p)}=F_X^*M\), with \(F_X\)
absolute Frobenius. Applying the functor to relative Frobenius
and Verschiebung gives
\begin{equation}\label{dpv:eq-fv}
\begin{aligned}
 F&:M^{(p)}\longrightarrow M,&
 V&:M\longrightarrow M^{(p)},\\
 VF&=p\,\mathrm{id}_{M^{(p)}},&
 FV&=p\,\mathrm{id}_{M}.
\end{aligned}
\end{equation}
The two identity subscripts on scan~38 are interchanged.
The last functor there also needs the opposite category in its
source. The types of the maps give both readings, as on
p.~108 of the course \citep[C02--C04]{IVPro93a}.
For the construction and base change see
\citep[Theorem 2 and (2.2)--(2.4), pp.~23--24]{IVBM125}
and \citep[2.3.1--2.3.3, p.~21]{IVDJ126}.
An ordinary Dieudonn\'e crystal here means a finite locally
free crystal with the maps and relations \eqref{dpv:eq-fv}.
The adjective distinguishes the structure from a divided
Dieudonn\'e crystal. It imposes no Newton polygon condition.

\paragraph{The moving subspace.}\label{dpv:par-hodge}
On the identity test over \(S\) one has the functorial,
locally split sequence
\begin{equation}\label{dpv:eq-hodge}
 0\longrightarrow\omega_G
 \longrightarrow\mathbb D^*(G)_S
 \longrightarrow\operatorname{Lie}(G^D)\longrightarrow0.
\end{equation}
Here \(G^D\) is the Cartier dual and
\(\omega_G=(\operatorname{Lie}G)^\vee\) consists of invariant
differentials on the associated formal group
\citep[3.3.5--3.3.7]{IVBBM125}. With
\(t_H=\operatorname{Lie}H\) the last term is \(t_{G^D}\).
Scan~41 puts the star there but drops it on the left of the
following explanation \citep[C12--C13]{IVPro93a}. For
\(G=A[p^\infty]\) this is just \eqref{abl:eq-hodge}
by \eqref{abl:eq-bt}. Reduction fixes the ambient crystal
while the summand can move. This is where a
deformation parameter can enter.

\subsection{Why the two images are subbundles}
\label{dpv:sub-exact}

The insertion on scan~43 extends the assertion to \emph{every}
ordinary Dieudonn\'e crystal \(M\) on \(X\)
\citep[C17--C19]{IVPro93a}. Take a test \(U\hookrightarrow T\)
with \(p=0\) on \(T\). Write \(P=M_{U,T}\) and
\(Q=M^{(p)}_{U,T}\).

\begin{proposition}\label{dpv:prop-split}
The complex
\[
  \cdots\longrightarrow Q\xrightarrow{F}P
  \xrightarrow{V}Q\xrightarrow{F}P\longrightarrow\cdots
\]
is locally split exact. The two images therefore form finite
locally free subcrystals on the site relative to \(\mathbf F_p\).
\end{proposition}

\begin{proof}
Use first the cancellation in the proof of
\citep[Lemma 6.2, p.~27]{IVLauS126} over a perfect field \(k\).
Evaluate on the length-two Witt thickening of \(k\).
Both modules are free over \(W_2(k)\). If \(Fq=pz\), then
\(p(q-Vz)=0\), so \(q-Vz\in pQ\), with \(Q\) here denoting
the lifted module. Thus modulo \(p\) the kernel of \(F\) is
the image of \(V\). Interchanging the maps proves the other
equality. This gives the crossed kernel and image identities
of the lemma's statement, clarifying the repeated letters in
the proof in that version.

Every geometric point of \(T\) factors through \(U\), since
each element \(j\) of the divided-power ideal satisfies
\(j^p=p!\gamma_p(j)=0\). By the crystal isomorphisms the
fiber complex is the reduction just computed at that perfect
field. In particular at the point the ranks of \(F,V\) sum
to the common rank \(h\) of \(P,Q\).

Here is the local step over a possibly nonreduced \(T\).
Split an invertible minor of \(F\) of size its fiber rank
\(r\). In suitable bases \(F=\operatorname{diag}(1_r,D)\).
The two zero composites force \(V\) to have just its
complementary block \(E\). This block is invertible at the
point, hence on a neighborhood. Now \(DE=0\) gives \(D=0\)
there. This proves splitting, and shows that both images
commute with arbitrary pullback. Applying the transition
isomorphisms gives the subcrystals.
\end{proof}

The notes of GPT-6 Astra in Pro mode isolate two pitfalls
\citep[SA03-666--668]{IVDossier93}. Over a field of
characteristic \(p\) both operators could be zero on a line
if one imposed only the two zero composites. Even cancellation
on a lift need not give a subbundle. Over
\(\mathbf Z_p[x,y]/(xy-p)\) take multiplication by \(x,y\).
This ring is \(p\)-torsion free, as is seen by reducing
monomials to \(1,x^i,y^i\) for \(i>0\) and substituting
\(y=p/x\) in the Laurent ring. Modulo \(p\), each variable
generates the annihilator of the other. Yet at the origin
the nonzero ideal \((y)\) has nonzero annihilator, so is
not free. In fact both fiber maps vanish there. This rules
out the required crystalline origin by the Witt test above.

\subsection{Which kernel descends?}\label{dpv:sub-fil}

On a characteristic-\(p\) test, Frobenius of \(T\) factors
through a map \(\phi_{U/T}:T\to U\) by the same calculation
with \(j^p\). Consequently \(Q=\phi_{U/T}^*M_U\).
A locally direct summand \(L\subset M_X\) is admissible if
on \emph{every} such test
\begin{equation}\label{dpv:eq-ad}
 \phi_{U/T}^*(L|_U)=\ker(F:Q\to P)=\operatorname{im}(V:P\to Q).
\end{equation}
This is the meaning of the pullback across the page break
on scans~43--44 \citep[V, \S3, pp.~112--114]{IVGbt125}
\citep[(3.1), p.~9]{IVLau126}. The insertion on scan~44
calls the filtration canonical. The grammatical variants in
the description of the summand do not alter its local splitting
condition \citep[D18-2014]{IVDossier93}.
For a group, \(L=\omega_{G_X}\) works. Berthelot, Breen
and Messing compare the pullback of the Hodge sequence with
the sequence obtained from the finite Frobenius and
Verschiebung kernels of \(G_X[p]\). The image of the
pulled-back left term is precisely the image of \(V\)
\citep[4.3.9--4.3.10, pp.~198--200]{IVBBM125}.

\paragraph{Uniqueness.}\label{dpv:par-unique}
The question on scan~43 is whether this summand must be
remembered separately. On a reduced affine \(X\) the trivial
test suffices for uniqueness. Frobenius is injective on the
ring, so it detects the vanishing of the map from one
candidate to the quotient by another, by taking local matrices.
Apply this in both directions. The same test works for
preservation under a morphism since the morphism carries kernel
to kernel.

On \(R=k[t]/(t^2)\), \(k\) a perfect field of characteristic
\(p\), the two lines generated by \((1,0)\) and \((1,t)\)
become equal after ordinary Frobenius pullback
\citep[C20--C21]{IVPro93a}. Take instead the test
\(B=k[t]/(t^{2p})\twoheadrightarrow R\). The ideal \((t^2)\)
has \(p\)-th ideal power zero, so use \(z^i/i!\) for \(i<p\)
and zero above. The map \(R\to B\) induced by Frobenius
sends \(t\) to \(t^p\ne0\) and separates the lines.

Lau's argument for locally Noetherian local complete
intersections uses just this distinction
\citep[Lemma 3.2 and footnote 1, p.~10]{IVLau126}.
Complete at a point and write the resulting ring as
\(A/(f_1,\ldots,f_s)\) for a regular sequence in a power
series ring over a field. In \(A/(f_1^p,\ldots,f_s^p)\)
give each \(f_i\) divided \(p\)-th power zero, using flat
base change from the corresponding truncated polynomial
variables. This prescription on generators retains the mixed
divided powers of sums. The map out of the first quotient by
Frobenius is injective by faithful flatness of Frobenius on
\(A\). The matrix test now applies, and completion detects
vanishing. Thus forgetting the filtration is fully faithful
here too.

\paragraph{A line invisible to all the tests.}
The thickening that separated the lines over the dual numbers
suggests trying successively larger thickenings. The following
example explains why even taking all of them can fail.
It is the example of Book~II.A, Chapter~5
\citep{IVIIAFiltered143}, applied to the uniqueness assertion
at the top of scan~44. The manuscript first raises the
question for the Hodge filtration of a group, then asserts
uniqueness among all locally split summands satisfying
\eqref{dpv:eq-ad} \citep[scans~43--44]{GrothCote93}.
Compare the distinction in \citep[C20, C21 and C35]{IVPro93a}
and the comments of Claude Opus~5.5 on the proofs announced on folios~42--43.

\begin{counterexample}\label{dpv:ce-pullback}
For each prime \(p\) there is a finite local
\(\mathbf F_p\)-algebra \(R\) on which the constant crystal
of rank two with
\[
  F=\operatorname{diag}(p,1),\qquad V=\operatorname{diag}(1,p)
\]
in the standard bases of the source and target in
\eqref{dpv:eq-fv} has two distinct admissible filtrations.
In particular forgetting an admissible filtration can fail
to be full.
\end{counterexample}

\begin{proof}\leavevmode\phantomsection
\label{dpv:proof-pullback}
Use the ring of Neal Koblitz's exercise
\citep[\S3, Example~3.2(4)]{IVBO99}. Put \(u_i=x_i y_i\) and
\[
 R=\mathbf F_p[x_1,y_1,x_2,y_2,x_3,y_3]/
     (x_i^p,y_i^p\ (1\le i\le3),\ u_1+u_2+u_3).
\]
The six generators of its maximal ideal are nilpotent. The
obstruction to putting divided powers on that ideal is
\[
 a=\sum_{\substack{r+s+t=p\\0\le r,s,t<p}}
       \frac{u_1^r u_2^s u_3^t}{r!\,s!\,t!}.
\]
Indeed, in a divided power structure the \(p\)-th divided
power of each product would vanish by the scalar rule, so
the sum rule applied to the relation would give \(a=0\).
For this obstruction see
\citep[Lemma~4.1, Corollary~4.2 and Example~4.3]{IVLanger143}
and \citep[Propositions~3.3 and 3.6, six variables]{IVZdanowicz143}.
In the latter notation \(P_{f_6}=(p-1)!\,a\).

In fact \(a\ne0\). Give \(x_i,y_i\) opposite degrees in
\(\mathbf Z^3\), using the three standard basis vectors.
Before the last relation the degree-zero part has monomial
basis \(u_1^r u_2^s u_3^t\) for \(0\le r,s,t<p\).
The relation has degree zero, so its ideal meets this part
in the multiples by degree-zero elements. Eliminating \(u_3\)
therefore gives
\[
 R_{\mathbf 0}=\mathbf F_p[u_1,u_2]/(u_1^p,u_2^p),
\]
since \((-u_1-u_2)^p\) already vanishes.
To read the coefficient of \(u_1^{p-1}u_2\), as in
\citep{IVSasha143}, write the mixed sum first over \(\mathbf Q\)
as
\[
 \frac{(u_1+u_2+u_3)^p-u_1^p-u_2^p-u_3^p}{p!}.
\]
All its coefficients are \(p\)-integral by the mixed-sum
formula. Substitute \(u_3=-u_1-u_2\) before reducing modulo
\(p\). The coefficient is \(-(-1)^p/(p-1)!\), nonzero
also at two.

Consider now any characteristic-\(p\) crystalline test
\(U\hookrightarrow T\) over \(X=\operatorname{Spec}R\).
The divided powers are on the ideal \(J\) of this immersion.
The image of \(a\) under \(T\to U\to X\) uses the map
\(\phi_{U/T}\) of \eqref{dpv:eq-ad}. Locally lift the images
of \(x_i,y_i\) on \(U\) to \(X_i,Y_i\) on \(T\).
The elements \(X_i^p,Y_i^p\) lie in \(J\).
So does \(\sum_i X_iY_i\), whence
\[
 \sum_i X_i^pY_i^p=0,\qquad
 \gamma_p(X_i^pY_i^p)=X_i^{p^2}\gamma_p(Y_i^p)=0,
\]
because every element of \(J\) has zero \(p\)-th power.
Apply \(\gamma_p\) to the zero sum. The remaining mixed
terms give exactly \(a\) evaluated at \(X_i^p,Y_i^p\).
Thus the pullback of \(a\) vanishes on every test.

The displayed matrices define maps of the free crystals
and satisfy both relations integrally. On any such test
they reduce to complementary projections. Hence the two
direct summands of \(M_X=R^2\)
\[
 R e_1,\qquad R(e_1+a e_2)
\]
both pull back to \(\ker F=\operatorname{im}V\). They differ
over \(R\) and each has complement \(R e_2\). The identity
of the underlying crystal does not carry the first summand
into the second. It has no lift as a morphism between the
two filtered objects.
\end{proof}

The Hodge filtration of a group still satisfies
\eqref{dpv:eq-ad}. What fails in general is its characterization
by that equality alone. The argument does not realize both
filtrations by groups. It concerns a forgetful functor which
is faithful by definition. For the different question of
recovering a morphism of groups, see Counterexample~\ref{dpv:ce}
and the positive cases in \S\ref{dpv:sub-positive}.

\paragraph{Could another identification work?}
\label{dpv:filtered-isomorphism}
In fact even an automorphism cannot exchange these lines.
Here is the obstruction from Book~I.B
\citep[\S7.6.3]{IVIBFiltered}. The two matrix equations
at the identity thickening allow a shear. Indeed
\(AF=FA^{(p)}\) and \(VA=A^{(p)}V\) give
\[
 A=\begin{pmatrix}u&0\\ b&v\end{pmatrix},
 \qquad u^p=u,\quad v^p=v,\quad b^p=0 .
\]
For an automorphism \(u,v\in\mathbf F_p^\times\), since
\(R\) is local with nilpotent maximal ideal and residue field
\(\mathbf F_p\). Taking the first line to the second would
require \(b=ua\), which satisfies \(b^p=0\).

What excludes it is that \(b\) has to come from a global
section of the crystalline structure sheaf, even after
restricting to characteristic \(p\). Such an entry has
zero component of ordinary degree \(2p\) on \(R\).
To see this, write \(R=P/I\) as above, put \(f=\sum x_i y_i\)
and let \(\mathfrak m\) be the variable ideal of the polynomial
ring \(P\). Evaluate the section on \(D/J^{[p+1]}\to R\),
where \(D\) is the divided power envelope of \(I\) over
\(\mathbf F_p\), \(J\) its divided power ideal and
\(J^{[p+1]}\) generated by products of total divided power
index at least \(p+1\). This is a divided power ideal by
the sum and iteration rules. Write the value as a polynomial
\(h\in P\) plus terms containing a divided power of index
at least \(p\) of one of \(f,x_i^p,y_i^p\). The lower
operations are ordinary polynomials
\citep[Tags 07H8 and 07HC]{Stacks}. Thus \(h\) lifts \(b\).

Use \(B=P/\mathfrak m^{2p}\) and
\(N=\Omega^1_{P/\mathbf F_p}\otimes_P B\). The big site
allows the test \(B\oplus N\to B/IB\), with square-zero
summand \(N\). On \(IB\) take the usual divided powers below
\(p\) and zero thereafter, possible since \((IB)^p=0\).
Extend by
\(\gamma_n(z+w)=\gamma_n(z)+\gamma_{n-1}(z)w\)
for \(z\in IB,\ w\in N,\ n\ge1\)
\citep[proof of Tag 07HT]{Stacks}.
The formula is the divided power sum rule with all higher
powers on \(N\) zero. For the differential of a divided power
envelope see \citep[Tag 07HW, first proof]{Stacks}.
The maps \(g\mapsto(\bar g,0),(\bar g,dg)\) from \(P\)
extend to \(D\) and kill \(J^{[p+1]}\). Even a term linear
in \(N\) retains at least \(p\) factors in \(IB\) or a zero
divided power. Both induce the same map \(R\to B/IB\),
so the values of the section agree. Of the extra generators
only \(\gamma_p(f)\) can contribute to the difference,
by \(f^{p-1}df/(p-1)!\). Its coefficient degree is \(2p-1\).
Thus in that degree, before truncation,
\[
 d h_{2p}+\lambda f^{p-1}df=0
 \qquad(\lambda\in\mathbf F_p).
\]
The coefficient of \(x_1^{p-1}y_1^p\,dx_1\) is \(\lambda\),
since differentiation of \(x_1^p\) gives zero. Hence
\(d h_{2p}=0\). Every monomial of \(h_{2p}\) then has
exponents divisible by \(p\) and lies in \(I\).
This excludes \(ua\ne0\). For the resulting projective
family over tensor powers of \(R\) see
\citep[\S7.6.3]{IVIBFiltered}. Realization by groups remains
a separate question.

\paragraph{Perfect bases.}\label{dpv:par-perfect}
The supplement on scan~49(a) is particularly simple.
Over a perfect ring \(R\) evaluate on the Witt thickenings.
The result is a finite projective \(W(R)\)-module with
operators, by the equivalence in
\citep[IV, Proposition 4.6, p.~93]{IVGbt125}.
Modulo \(p\) the kernel in \eqref{dpv:eq-ad} is a direct summand
by Proposition~\ref{dpv:prop-split}. Invert Frobenius pullback
on \(R\) to obtain the unique \(L\).
For a test over \(X=\operatorname{Spec}R\) in characteristic
\(p\), compose \(T\to U\to X\) using \(\phi_{U/T}\) with
\(F_X^{-1}\). This extends \(U\to X\), giving a map to the
trivial test over \(X\). Pullback of the split kernel proves
\eqref{dpv:eq-ad} on that test too.

Every such crystal occurs. In the covariant convention
Lau's perfect-ring classification uses Verschiebung to
induce \(F\) and Frobenius to induce \(V\). Apply that
statement to the Cartier dual to recover our convention
\citep[Theorem 6.4, p.~28]{IVLauS126}
\citep[Lemma 3.3 and Theorem 7.6]{IVLau126}.
This explains why the filtration can be recovered in the
case singled out in the margin of scan~41. The earlier
margin on scan~39 concerns possible extra structure on
\emph{finite} groups. Nor is the condition here weak
admissibility for filtered isocrystals
\citep[BT18--BT19]{IVPro93}. Scan~54 invokes classification
over perfect rings in a proposed argument for extension from
the generic point. Full faithfulness of that restriction is
a further question.

\subsection{Two planes and a map invisible on Witt vectors}
\label{dpv:sub-planes}

Over a perfect field the classification recovers the group.
By base change this recovers each geometric fiber, which
motivates Problem~1. Now take
\begin{equation}\label{dpv:eq-planes}
 X=\operatorname{Spec}R,\qquad
 R=\mathbf F_p[a,b,c,d]/(ac,ad,bc,bd).
\end{equation}
The defining ideal is \((a,b)\cap(c,d)\), by inspection
of monomials. Thus \(X\) is reduced, the union of two planes
meeting at the origin.

\begin{counterexample}\label{dpv:ce}
On this \(X\) there is a nonzero morphism
\[
 \eta:\mathbb D^*(\mu_{p^\infty})\longrightarrow
           \mathbb D^*(\mathbf Q_p/\mathbf Z_p)
\]
killed by \(p\), preserving the Hodge filtrations, although
\(\operatorname{Hom}_X(\mathbf Q_p/\mathbf Z_p,\mu_{p^\infty})=0\).
\end{counterexample}

This is Theorem~A and Corollary~5.1 of GPT-6 Astra in Pro mode
and Claude Opus~5.5 \citep{IVRed126}. Berthelot and Ogus
had found a torsion class over the nonreduced base
\(\mathbf F_p[x,y]/(x,y)^2\) and used it on the group of an
ordinary elliptic curve \citep[Appendix, (A.2)--(A.4),
pp.~197--198]{IVBO126}. One can see both results in a single
calculation. We use the formula on individual tests of
Book~II.A \citep[Proposition 1.13 and \S4.30, pp.~275--279]{IVIIA125},
which avoids choosing an ambient smooth scheme.

\begin{proof}
Over \(\mathbf F_p\) both crystals are free of rank one
over the structural crystal. On the multiplicative group
relative Frobenius is multiplication by \(p\) and Verschiebung
is the identity. On the constant group the roles reverse.
Thus after base change the pairs \((F,V)\) are \((p,1)\)
and \((1,p)\) respectively, in bases from \(\mathbf F_p\)
\citep[(4.152)]{IVIIA125}. Multiplication by a crystalline
scalar \(e\) respects both operators precisely when
\(F_X^*e=pe\).

On any test with divided-power ideal \(J\), lift the four
coordinates locally to \(A,B,C,D\) on \(T\). The cross
products belong to \(J\), so put
\begin{equation}\label{dpv:eq-scalar}
 e=\gamma_p(AC)\gamma_p(BD)-\gamma_p(AD)\gamma_p(BC).
\end{equation}
Replacing \(A\) by \(A+i\), \(i\in J\), adds
\[
 \sum_{j=1}^p\gamma_j(i)\frac{A^{p-j}}{(p-j)!}
 \bigl(C^p\gamma_p(BD)-D^p\gamma_p(BC)\bigr)=0,
\]
since both terms inside the parentheses equal
\(\gamma_p(BCD)\). Interchanging the rows or columns of the
matrix of cross products, or transposing it, treats the other
lifts. Thus the local values glue and commute with maps of
tests. Multiplying either product in \eqref{dpv:eq-scalar}
by \(p!\) gives \(\gamma_p(ABCD)\), hence \(pe=0\).
For Frobenius use the \(p\)-th powers of the four lifts.
Since
\(\gamma_p(z^p)=(p!)^{p-1}\gamma_p(z)^p\) for \(z\in J\),
the result is \((p!)^{2p-2}\) times a difference of two
\(p\)-th powers whose bases differ by \(e\). Hence it is zero.

\paragraph{A test detecting the map.}\label{dpv:par-test}
Use the algebra
\[
 B_0=\mathbf F_p[x,y,u,v]/
 \bigl((x,y)^3,(x,y)(u,v),u^2,v^2\bigr),\qquad
 K=(x^2,xy,y^2,u,v).
\]
Its monomial basis consists of \(1,x,y\) and the six
monomials \(x^2,xy,y^2,u,v,uv\) of \(K\). For \(z\) with
coordinates \(\alpha,\beta,\chi,\delta,\epsilon,\zeta\)
in this last list take \(\gamma_n(z)\) to be the coefficient
of \(t^n\) in
\[
\begin{aligned}
 &(1+\alpha x^2t+\alpha^pu t^p)(1+\beta xy t)
 (1+\chi y^2t+\chi^pv t^p)\\
 &\qquad{}\cdot(1+\delta ut)(1+\epsilon vt)(1+\zeta uv t).
\end{aligned}
\]
Here are the checks of \citep[Lemma 2.1]{IVRed126}.
Each factor turns addition of its parameter into multiplication.
A scalar multiplies the first five coordinates by its residue.
All higher operations ignore the last coordinate and have
values in the span of \(uv\) except possibly at degree \(p\).
On \(uv\) a scalar acts by its residue. Its \(p\)-th power
acts on \(u,v\) by the \(p\)-th power of the residue since
the square of the maximal ideal kills both. This proves
homogeneity.
In particular at \(p=2\) the divided square includes
\(\delta\epsilon uv\).

For products of two positive operations on \(z\), only
the pairs \((1,1),(1,p),(p,p)\) and their reversals can
contribute. The required coefficients are \(2,1,2\)
modulo \(p\), by expanding \((1+t)^p=1+t^p\) and its
products with \(1+t\) and \(1+t^p\). This checks all splits
of the supported degrees \(2,p,p+1,2p\), including the
coincidence at two. For composition with both indices at
least two, the only possible nonzero iterate is
\(\gamma_2(\gamma_p(z))=\alpha^p\chi^puv=\gamma_{2p}(z)\).
Its coefficient \((2p)!/(2!(p!)^2)\) is \(1\bmod p\)
(\(3\) as an integer if \(p=2\)). For the reverse order at
odd \(p\), or a factorization \(mn=p+1\) with \(m,n>1\),
the coefficient \((mn)!/(m!(n!)^m)\) is divisible by \(p\).
These exhaust the indices. The powers are nilpotent since
\(K^3=0\) and the operations vanish above degree \(2p\).

Map \(R\to B_0/K\) by \(a,c\mapsto x\), \(b,d\mapsto y\).
With these lifts the value of \(e\) is \(uv\ne0\).
This is the Berthelot--Ogus test, here also at \(p=2\).
On the identity test of \(X\), \(e_X=0\),
so the map preserves even the filtration from the whole line
to zero. Every group homomorphism in the indicated direction
vanishes on each level because a \(p^n\)-th root of unity
in the reduced ring \(R\) equals \(1\).
\end{proof}

\paragraph{What the usual tests miss.}\label{dpv:par-witt}
On each \(W_n(R)\twoheadrightarrow R\) take the Teichm\"uller
lifts. Their cross products vanish by multiplicativity, so
\(\eta\) vanishes there for every \(n\)
\citep[IV, \S3.1, pp.~80--82]{IVGbt125}
\citep[Remark 5.2]{IVRed126}. The limit is a completed
evaluation. The ring \(W(R)\) itself has no \(p\)-torsion,
since Witt Frobenius is injective on a reduced ring and
Verschiebung is the shift. Adjoining any set of polynomial
variables preserves the example. Specializing them to zero
recovers the nonzero map, and the enlarged ring remains
reduced. Thus the obstruction occurs also on non-Noetherian
bases. It always disappears on inverting \(p\).

\subsection{Where reconstruction works}\label{dpv:sub-positive}

Here is how to use the answers to Problem~1. In each positive
case, read equivalence contravariantly. For the comparison in
the series see \citep[Theorems 4.213--4.214, pp.~286--288]{IVIIA125}.

\paragraph{A local \(p\)-basis.}\label{dpv:par-pbasis}
Suppose locally that the monomials with exponents less than
\(p\) in a family \(x_i\) give a basis over Frobenius, meaning
that \(R[T_i]/(T_i^p-x_i)\to R\) given by Frobenius on
coefficients and \(T_i\mapsto x_i\) is an isomorphism.
Then \emph{every} ordinary Dieudonn\'e crystal occurs and the
functor is fully faithful
\citep[Lemma 3.3 and Theorem 7.6, pp.~10--11 and 25--26]{IVLau126}.
For existence of the filtration, the kernel over the Frobenius
cover must descend. On the double overlap the differences
of the two copies of \(x_i\) are variables \(Y_i\) subject to
\(Y_i^p=0\). Replacing these relations by \(Y_i^{p^2}=0\)
gives the separating test of p.~\pageref{dpv:par-unique}
with \(Y_i^p\) as generators of the divided-power ideal.
Thus the two pulled-back filtrations agree. For reconstruction
Lau adjoins all iterated roots of the basis. The double and
triple overlaps are now semiperfect rings of a specified form
\citep[Lemma 7.7 and Corollary 6.13]{IVLau126}. Classification
there supplies the isomorphism on the double overlap and its
cocycle on the triple one. Faithfully flat descent gives
the group. This explains the extra work beyond perfect fibers.

\paragraph{Complete intersections.}\label{dpv:par-lci}
On an excellent scheme of characteristic \(p\) whose local
rings are complete intersections, de Jong and Messing prove
full faithfulness \citep[Theorem 4.6, p.~345]{IVDJM126}.
On a locally Noetherian local complete intersection with
finite Frobenius, the essential image is exactly the crystals
admitting \eqref{dpv:eq-ad}
\citep[Corollary 7.10 and Remark 1.12]{IVLau126}.
Indeed Lau classifies the filtered objects and the filtration
is unique and functorial by Lemma~3.2 there.
At the origin of \eqref{dpv:eq-planes} the four independent
quadratic monomials are minimal generators of the defining
ideal in the regular local presentation, of height only two.
This accounts for the complete-intersection hypothesis in
comparing the two results. For schemes of finite type over
any field of characteristic \(p\), full faithfulness up to
isogeny follows from \citep[Theorem 2.1, p.~337]{IVDJM126}.

\paragraph{The comparison with prisms.}\label{dpv:par-prism}
There is a useful broader case in Book~II.A, Theorem~4.213(i).
Suppose locally \(X=\operatorname{Spec}R\) with
\(L_{R/\mathbf Z_p}\) of Tor amplitude in \([-1,0]\).
Then both answers are affirmative with the image specified
by \eqref{dpv:eq-ad}. Here is the bridge between the two
uses of the word admissible.

Since \(pR=0\), the stated condition makes \(R\)
quasisyntomic. Adjoin compatible \(p\)-power roots of every
element. This is faithfully flat, by the monic presentations
at finite stages. It and its iterated tensor products over
\(R\) are semiperfect, since each factor is. They remain
quasisyntomic by transitivity for cotangent complexes, since
at finite stages adjoining roots is a complete intersection
and the amplitude bound passes to filtered colimits.
Thus these are quasiregular semiperfect rings. Call one
of them \(B\). The prismatic ring there is the \(p\)-torsion
free ring \(A_{\rm crys}(B)\), and the first Nygaard ideal
corresponds to the crystalline ideal
\citep[Lemmas 3.27 and 4.43, pp.~21 and 40]{IVALB126}.

On this ring a filtered crystal as above gives a window
\citep[Propositions 8.13--8.15]{IVLau126}. In particular
the inverse image of the filtration carries Frobenius divided
by \(p\). This division is unique by torsion freeness.
The same window with its linearized Frobenius gives precisely
an admissible prismatic Dieudonn\'e module, fully faithfully
\citep[Proposition 4.29, p.~31]{IVALB126}. The two
classifications compare on groups by the Frobenius-equivariant
isomorphism of Ansch\"utz and Le Bras
\citep[Theorems 4.44 and 4.74, pp.~40 and 61]{IVALB126}.
Here \(V\) is forced by \(F\), since \(VF=p\) makes \(F\)
injective and \(FV=p\) then determines \(V\). So even a map
of the ordinary crystals respects the filtrations on this
cover, by full faithfulness for windows. The group obtained
there descends by the same comparison on overlaps. One uses
faithfully flat descent for groups and descent under adjoining
roots for crystals \citep[Lemmas 7.5 and 8.6]{IVLau126}.
This also gives uniqueness of the filtration downstairs.

\paragraph{The force of the torsion example.}\label{dpv:par-bound}
Suppose Frobenius is finite and its kernel on functions is
locally a nilpotent ideal. Lau's Theorem~9.3
\citep[pp.~32--33]{IVLau126} classifies the groups by
\emph{divided} crystals. These remember the divided
Frobenius on the filtration module. In the presence of
\(p\)-torsion the equation \(p\Phi_1=\Phi\) alone can lose
that information. If the \(p\)-completed compatible
divided-power envelopes of polynomial presentations of the
affine rings are torsion free, the filtered classification
itself works \citep[Proposition 4.2 and Theorem 7.9]{IVLau126}.
For a reduced base one may then forget the filtration and
characterize the image by its existence.

Even without the torsion-free hypothesis, in characteristic
\(p\) under the two Frobenius hypotheses the map on group
homomorphisms to the reversed crystalline homomorphisms is
injective with cokernel killed by \(p\). Indeed the bound
holds already for maps commuting with \(F\) alone
\citep[Corollary 9.5, p.~33]{IVLau126}. The ring in
\eqref{dpv:eq-planes} has finite Frobenius by finite generation
over \(\mathbf F_p\), and zero Frobenius kernel. The bound
is attained there. Thus the failure in
Counterexample~\ref{dpv:ce} is one of fullness. Both crystals
in that example come from groups. It gives no decision on
the unrestricted essential-image question
\citep[C05--C07]{IVPro93a}
\citep[MP-SA03-98--99, 104--105]{IVDossier93}.

\section{Lifting the filtration and lifting the group}
\label{dpf:sec}

Here are two pitfalls in passing from Problem~1 to the
rest of the programme. A square-zero ideal can carry divided
powers which never die out. And a group killed by \(p\) can
be flat over \(\mathbf F_p\) as a sheaf without being the
first layer of a Barsotti--Tate group. Both distinctions
occur already over very small rings.

\subsection{The condition added on scan 42}\label{dpf:sub-three}

Let \(B\twoheadrightarrow R=B/I\) have divided powers on
\(I\), and assume \(p^N B=0\). Use the full crystal of
\S\ref{abl:sub-bt} with zero divided-power ideal on the
ground ring. This permits arbitrary divided powers on \(I\).
Write \(\mathbb D^*(H)_{B/R}\) for its evaluation on this
test. A lift of a group \(H/R\) gives a lift of the Hodge
summand in \eqref{dpv:eq-hodge}, by base change of the
crystal.

\begin{theorem}[Grothendieck--Messing]\label{dpf:thm-three}
Reduction with its Hodge summand identifies the category
of Barsotti--Tate groups over \(B\) with the category of pairs
\[
  \bigl(H/R,\ L\subset\mathbb D^*(H)_{B/R}\bigr),
  \qquad L\otimes_B R=\omega_H,
\]
where \(L\) is a direct summand, in each of the following
three settings.
\begin{enumerate}
\item Locally \(I^{[m]}=0\) for some \(m\), with all groups allowed.
\item On both sides restrict to groups with connected
geometric fibers.
\item On both sides restrict to groups whose Cartier duals
have connected geometric fibers.
\end{enumerate}
In the last two cases no bound on the divided powers is
required. A morphism of pairs with underlying homomorphism
\(f:H\to H'\) must satisfy
\(\mathbb D^*(f)_{B/R}(L')\subseteq L\).
\end{theorem}

For the three cases see \citep[V, \S2, p.~111]{IVGbt125}
and Lau \citep[Remark 2.6, p.~11]{IVLauS126}, applied to
Cartier duals. The reading of pp.~41--42 by Claude Opus~5.5 gives the first
case and flags a difficulty reading the margin. The
transcription records the longer insertion, with a doubt
on one group symbol \citep[scans~41--43]{GrothCote93}.
Compare \citep[C14--C15]{IVPro93a}
and \citep[CL-SA03-657--658]{IVDossier93}.
The course calls the two classes infinitesimal and
ind-unipotent. Each alternative restricts the whole
category on both sides. For fixed \(H\), an isomorphism
on reduction is part of the lifting problem. Over the
identity of \(H\) the morphism condition then forces
equality of the summands, since they lift the same
submodule across a nil ideal. Full faithfulness gives
uniqueness of the lifted isomorphism.

\paragraph{Why the other two cases work.}\label{dpf:par-log}
In the bounded case Messing lifts a distinguished vector
subgroup in the universal extension and takes the quotient
\citep[V, 1.1--1.10]{IVMess125}. On the affine test,
local liftability follows from \citep[Theorem 4.4(a),(f),
pp.~171--172]{IVIll125}. See p.~\pageref{abl:par-quotient}
for the corresponding subgroup calculation for abelian schemes.

In the unipotent case, the formal completion of the universal
extension is unipotent. In Lau's proof this means that the
augmentation ideal \(J\) of the coordinate ring \(C\) of its
Cartier dual is nil. Thus the series needed for the relative
exponential terminate \emph{on each input}. Indeed \(C\) is
flat, locally a filtered union of duals of finite free
coordinate quotients. The augmentation splits, so
\(IC\cap J=IJ\). Write \(z=\sum a_i b_i\) in \(IJ\) with
\(a_i\in I\), \(b_i\in J\), \(b_i^{e_i}=0\). Then
\[
 \gamma_n(z)=\sum_{\sum n_i=n}
       \prod_i \gamma_{n_i}(a_i)b_i^{n_i}=0
 \qquad\text{for } n>\sum_i(e_i-1).
\]
The same bound with a common list of coefficients works
for mixed products on any finite list of inputs.
The exponential \(\sum\gamma_n(z)\) and logarithm of
p.~\pageref{abl:par-primitive} are inverse by the integral
divided-power identities. Applying the identities to
comultiplication exchanges primitive elements in \(IJ\)
with group-like elements in \(1+IJ\). This supplies the
relative exponential for the formal group. Lau then uses
Messing's construction and the comparison of the two
crystals by Berthelot and Messing
\citep[3.2.11]{IVBMIII127}, as explained in
\citep[Remark 2.6]{IVLauS126}. For this finiteness argument
compare Book~II.A \citep[Theorem 5.32, pp.~322--324]{IVIIA125}.

\paragraph{Duality.}\label{dpf:par-dual}
The last heading on scan~44 is relevant here.
Crystalline Cartier duality identifies the module for
\(H^D\) with the linear dual for \(H\), carrying the Hodge
submodule to the annihilator of \(\omega_H\)
\citep[5.3.1--5.3.6, pp.~234--240]{IVBBM125}.
Indeed the quotient in \eqref{dpv:eq-hodge} dualizes to
\(\omega_{H^D}\). One makes the comparison on \(H[p^n]\)
with \(p^n\) killing the test ring. Compatibility with
increase of \(n\) gives the pairing on the entire crystal.
Taking annihilators of direct summands twice recovers
the original summands. This gives the connected case by
duality from the unipotent one.

For the operators, Cartier duality exchanges relative
Frobenius and Verschiebung. By functoriality, the pairing
of \(F x\) with \(y\) therefore equals that of \(x\) with
\(V y\) in the Frobenius pullback. Applying this to \(F y\)
gives \(p\) times the pulled-back pairing. Thus the target
with operators is the Tate line with \((F,V)=(p,1)\),
in the convention of Counterexample~\ref{dpv:ce}. For
\(H=A[p^\infty]\) this accounts for the factor in the
pairing on p.~\pageref{abl:par-star}. Compare the question
in \citep[C24]{IVPro93a}.

\subsection{A square-zero thickening at two}\label{dpf:sub-two}

Scan~43 proposes to apply the theorem with \(I=pB\).
For the canonical powers,
\(v_p(p^n/n!)=n-\sum_{i\ge1}\lfloor n/p^i\rfloor\).
For \(p>2\) this is at least \(n(p-2)/(p-1)\), so even
products of divided powers of sufficiently large total
index vanish. At \(p=2\) the valuation is one whenever
\(n\) is a power of two. In particular in \(\mathbf Z/4\)
the ideal \((2)\) has square zero but unbounded canonical
divided powers.

\begin{example}\label{dpf:ex-two}
The identity on the common special fiber can preserve the
lifted Hodge lines yet fail to lift to a homomorphism over \(\mathbf Z/4\).
Here is the specialization of Book~II.A
\citep[Lemma 4.152 and Proposition 5.38, pp.~243 and 327--328]{IVIIA125}.
For the general construction of Katz and Mazur see Howe
\citep[\S3.2 and Lemma 3.2.1]{IVHowe128}. For the choice
of units compare GPT-6 Astra in Pro mode
\citep[Proposition 2.5, pp.~47--48]{IVSA128}. Grothendieck
already singles out the split ordinary group in his warning
at two \citep[\S4, p.~434]{IVNice128}.
For \(q=1,-1\) take the Kummer extension \(T_q\) of
\(\mathbf Q_2/\mathbf Z_2\) by \(\mu_{2^\infty}\) over
\(\mathbf Z_2\). At \(m=2^n\), its components and addition are
\[
 \begin{aligned}
 &(i,x),\qquad 0\le i<m,\quad x^m=q^i,\\
 &(i,x)+(j,y)=(i+j-mc,xyq^{-c}),\qquad c=\lfloor(i+j)/m\rfloor .
 \end{aligned}
\]
Equivalently take pairs with any integral index modulo
\((i+m,qx)\sim(i,x)\). The transition is \((i,x)\mapsto(2i,x)\).
The displayed equations are monic with unit constant term.
Projection to the index gives the constant quotient with
kernel \(\mu_m\), and lifting under multiplication by two
amounts locally to adjoining a square root of a unit.

The reductions modulo two coincide. Squaring the second
coordinate gives \(T_{-1}\to T_1\) since it kills the carry
factor. On the common split reduction it acts by two on
the multiplicative factor and by one on the constant factor.
Evaluate at every \(\mathbf Z/2^n\) with canonical powers.
In the inverse limit the ambient module is
\(\mathbf Z_2 e_m\oplus\mathbf Z_2 e_e\), in multiplicative
and \'etale order. The split Hodge line is generated by
\(e_m\), so functoriality gives \(2e_m\in L_{-1}\).
The quotient by \(L_{-1}\) is free over \(\mathbf Z_2\)
(the compatible direct summands lift bases successively).
Hence \(e_m\in L_{-1}\), giving equality of the lines,
also after reduction modulo four.

If the identity lifted from \(T_1\) to \(T_{-1}\) modulo
four, the point \((1,1)\) of order two would go to a point
\((1,r)\) with \(r^2=-1\) and \(r\equiv1\bmod 2\).
Every odd square is \(1\bmod 4\). The earlier cancellation
by two used the torsion-free quotient over \(\mathbf Z_2\).
\end{example}

\paragraph{Keeping the identification on reduction.}
\label{dpf:ordinary-mark}
The obstruction can be read directly in the divided powers.
For the split ordinary group, Book~I.B
\citep[\S7.7, the logarithm in the crystal]{IVIBOrdinary}
computes the Hodge line in the Kummer convention of
\citep[Remark~3.2.6 and (3.3.1.3)]{IVHowe128}.
On an affine test as in \S\ref{dpf:sub-three}, for \(q\in1+I\)
and the standard identification on reduction it is
\[
 B\bigl(e_m-\ell_\gamma(q)e_e\bigr),\qquad
 \ell_\gamma(1+s)=\sum_{n\ge1}(-1)^{n-1}(n-1)!\gamma_n(s).
\]
Here \(e_m\) is the extension class obtained by pushing
the multiplicative sequence out by this logarithm
\citep[(3.2.7.3), (5.2.1.1)--(5.2.1.3)]{IVBBM125},
and \(e_e\) comes from \(\mathbf Z\to\mathbf Z[1/p]\)
by sending \(1\) to \(1\). Adjoining compatible roots
\(r_n^{p^n}=q\) splits the group by \((1,r_n)\)
in our order of coordinates, now with \(m=p^n\). In that
splitting the original
marking uses the inverse roots. Pullback of the multiplicative
extension along this change of marking sends the integer
generator to \(q^{-1}\) before applying the logarithm.
This gives the minus sign. The logarithm is a finite sum
since sufficiently large factorials vanish in \(B\).

For \(I^2=0\) the logarithm reduces to \(s-\gamma_p(s)\)
\citep[\S7.7, changing the divided powers]{IVIBOrdinary}.
In particular, on \(\mathbf Z/4\) only the first two
terms can contribute at \(s=2\). The canonical powers
give \(\gamma_2(2)=2\). The trivial higher powers give
\(\gamma_2(2)=0\), so the two lines now differ.
The rings and the failed lift of the prescribed identity
have stayed the same.

For a nonreduced \(R\) the identity is a genuine restriction.
A map from the constant to the multiplicative factor on
reduction is a compatible family \(\bar g_n\) of roots of
unity, with \(\bar g_0=1\). It may vanish on all geometric
fibers and still be nonzero. Lift the family by setting
\(g_n=\widetilde g_{n+N}^{\,p^N}\) for arbitrary unit lifts
of the terms. This works since the divided-power binomial
formula gives \((1+I)^{p^N}=1\). In particular
\(g_0\in1+I\) need not equal \(1\).
The shear with these off-diagonal entries and identity
on both factors lifts from \(T_q\) to \(T_r\) exactly
when \(g_0q=r\), by the root calculation in
\citep[\S7.7, maps of the special fiber]{IVIBOrdinary}.
Indeed the formula on pairs is
\((i,x)\mapsto(i,xg_n^i)\). Conversely a lift divided
by \(x\) on the component \(i=1\) descends to a unit
by invariance under \(\mu_{p^n}\). These units form the
unique compatible family lifting the \(\bar g_n\), since
restriction by \(N\) levels kills any differences.
Preservation of the lines asks only for
\(\ell_\gamma(g_0qr^{-1})=0\). For the prescribed
identity \(g_0=1\), which recovers the distinction above.

For example, take the increasing union of
\(\mathbf F_p[t_n]/(t_n^{2p^n})\) under \(t_n\mapsto t_{n+1}^p\),
and put \(I=(t_0)\), with trivial higher powers.
Each map is injective by the monomial basis.
The units \(g_n=1+t_n\) have the required compatibility.
Thus \(T_1\) and \(T_{1+t_0}\) are isomorphic by this shear,
although the identity on reduction does not lift between them
\citep[\S7.7, why the marking matters]{IVIBOrdinary}.

At the turn of scans~42--43 the proposed deduction from
Problem~1 is conditional. Given a group over \(B/pB\), one
can add a lift of the Hodge step on \(B\) whenever
Theorem~\ref{dpf:thm-three} applies to that pair. The
example explains the qualification at two. The next
sentence invokes the equivalence on \emph{unfiltered}
crystals for the general thickening. This equivalence
identifies ambient modules, leaving a separate assertion
about groups. Already in characteristic \(p\) the pair
\(B\to B/pB\) is the identity, whereas
\(k[\epsilon]/(\epsilon^2)\to k\) with trivial higher divided
powers is a genuine lifting problem. For a line in \(k^2\)
with basis vector \(e_1\) the lifts are the distinct lines
generated by \(e_1+a\epsilon e_2\), \(a\in k\). For general
thickenings we use the deformation theorem itself.

\subsection{Which finite groups occur in Problem 2?}\label{dpf:sub-finite}

Scan~40 asks for an anti-equivalence.
The sign between \(p\) and zero is missing in the transcription.
The printed Problem~2 specifies \(p>0\)
\citep[V, \S1, p.~109]{IVGbt125}
\citep[Problem 5.1.3]{IVPet126}.
We take the flatness underlined on the sheet in the
sense of fppf sheaves of \(\Lambda_n=\mathbf Z/p^n\)-modules.
This makes precise the question singled out in
\citep[C08--C11]{IVPro93a}
and \citep[CL-SA03-654--655, SA03-656--659]{IVDossier93}.
For the phrase about the usual conditions on \(F,V\)
we use the two product relations and semilinearity.

\begin{proposition}\label{dpf:prop-finite}
Over a perfect \(\mathbf F_p\)-algebra \(R\), the finite
locally free commutative groups flat over \(\Lambda_n\)
correspond contravariantly to finite projective \(W_n(R)\)-modules
with operators
\[
  F(ax)=\sigma(a)F(x),\qquad V(ax)=\sigma^{-1}(a)V(x),
  \qquad FV=VF=p ,
\]
where \(\sigma\) is Witt Frobenius. The inclusion \(H[p^i]\to H\)
corresponds to \(M\to M/p^i M\), for \(1\le i\le n\).
\end{proposition}

\begin{proof}
Start with the perfect-ring classification for \emph{all}
finite locally free commutative groups of \(p\)-power order.
Its modules are finitely presented over \(W(R)\), of projective
dimension at most one, killed by a power of \(p\), with the
displayed operators. See Lau
\citep[Definition 6.1 and Corollary 6.5, pp.~27--29]{IVLauS126},
applied to the Cartier dual. He credits Berthelot for perfect
valuation rings and Gabber for the general case. For exactness
in both directions use Ansch\"utz and Le Bras
\citep[Definition 5.1, Lemma 5.2 and Theorem 5.4, pp.~70--72]{IVALB126},
as in Book~II.A \citep[\S4.32, p.~287]{IVIIA125}.
Here \(R\) is perfectoid, \(A_{\inf}=W(R)\), and one can
take \(\xi=\sigma(\xi)=p\).

To compare the functors, locally write the group as the
kernel of an isogeny of \(p\)-divisible groups
\citep[Theorem 3.1.1]{IVBBM125}. Both constructions take the
cokernel of the corresponding map of modules. Here
\(R\) is quasiregular semiperfect with
\(A_{\rm crys}(R)=W(R)\). The crystalline comparison
\citep[Theorem 4.44]{IVALB126} gives the same \(F\), hence
the same \(V\) by inverting \(p\) before taking cokernels.
This description commutes with change of perfect base.
Indeed the injective map in the presentation stays
injective, since it admits a reverse map with both composites
a power of \(p\), and Witt vectors of the new base are
\(p\)-torsion free.

For a sheaf \(H\) killed by \(p^n\), flatness says exactly
\begin{equation}\label{dpf:eq-flat}
 \ker(p^i:H\to H)=p^{n-i}H \qquad(0\le i\le n).
\end{equation}
The right side is a sheaf image. Tensor the inclusion
\((p^i)\subseteq\Lambda_n\) with \(H\) to see necessity.
For sufficiency, any finite matrix of relations over the
constant ring is locally a matrix over \(\mathbf Z/p^n\).
Diagonalize it there. For each diagonal entry \(p^i\),
\eqref{dpf:eq-flat} says precisely that every relation
lifts locally from the kernel over the ring. This is the
finite relations criterion for flatness.

Suppose first that \eqref{dpf:eq-flat} holds. It persists on
every geometric fiber, since the local divisibility asserted
there uses fppf covers. Over an algebraically closed field \(k\)
the kernels and images are finite group schemes. Exactness
therefore gives the same equalities on the module over \(W_n(k)\).
Every nonzero elementary divisor must have length \(n\).
Indeed an entire shorter summand would be killed by \(p^{n-1}\)
without being divisible by \(p\). The rank of the resulting
free module is locally constant, since its length over \(W(k)\)
is \(\log_p\operatorname{rk}(\mathcal O_{H_k})\)
\citep[4.2.10, pp.~175--176]{IVBBM125}.

Locally lift a basis modulo \(p\) at a point. This gives
a surjection \(W_n(R)^h\to M\) near the point by finite
generation, since \(p\) is nilpotent. Here localization at
a Teichm\"uller lift of \(s\) gives \(W_n(R_s)\), by clearing
the finitely many Witt coordinate denominators. Shrink to
constant rank \(h\). On every geometric fiber the map is
an isomorphism. A vector in its kernel thus vanishes in
every \(W_n(k)^h\), hence vanishes coordinate by coordinate
since \(R\) is reduced. This proves local freeness.

Conversely a finite projective \(W_n(R)\)-module belongs
to the torsion category, by the length-one resolution of
\(W(R)/p^n\) and passage to a direct summand. Each
\(p^iM\simeq M/p^{n-i}M\) belongs as well. Thus the
factorizations of multiplication by \(p^i\) through these
images are factorizations by admissible epimorphisms and
monomorphisms. Exactness of the inverse anti-equivalence
transfers the kernel and image equalities to the fppf
sheaves, and takes \(M/p^iM\) to \(H[p^i]\).
\end{proof}

\paragraph{The first layer.}\label{dpf:par-one}
For \(n=1\) every group killed by \(p\) satisfies
\eqref{dpf:eq-flat}. For instance \(\alpha_p\) has zero
Frobenius, as does its Cartier dual. Both operators vanish
on its one-dimensional module. This rules out the crossed
kernel and image equalities required at the first level of
a Barsotti--Tate group. For \(n\ge2\) those equalities
modulo \(p\) and projectivity of the quotient by \(V\)
follow already from the second level, by the cancellation
in the proof of Proposition~\ref{dpv:prop-split} and
\citep[Lemma 6.2]{IVLauS126}. Thus at these higher levels
the modules are precisely Lau's truncated ones and give
truncated Barsotti--Tate groups
\citep[Theorem 6.4]{IVLauS126}. Merely asking for
\(p^n H=0\) would admit the constant group \(\mathbf Z/p\)
at level two, where \eqref{dpf:eq-flat} excludes it.

\paragraph{The implication on scan 40.}\label{dpf:par-limit}
Take a system with \(H_n=H_{n+1}[p^n]\) and its given
inclusions. Multiplication by \(p\) from \(H_{n+1}\) onto
\(H_n\) is fppf surjective by \eqref{dpf:eq-flat}. The ranks
are \(p^{nh}\) with \(h\) locally the height at level one.
These are the defining conditions on the layers of a
\(p\)-divisible group. In the other direction the transitions
of the modules are reduction, so their inverse limit is
finite projective over \(W(R)\). Indeed lift an idempotent
presenting \(M_1\) successively modulo \(p^n\). At each step
an isomorphism of its image with \(M_n\) lifts, by projectivity,
to a map of the two lifts. This map is invertible by reduction
modulo a nilpotent ideal. Completeness gives the limiting
idempotent. Operators and maps pass to the limit and reduce
back uniquely. On a given group the presentation by the
isogeny \(p^n\) identifies these modules with the reductions
of its own Witt module. This recovers the answer on
p.~\pageref{dpv:par-perfect}, including morphisms.
All the constructions localize and descend, so the argument
also applies on a perfect scheme.

\subsection{The derived filtration in Problems 2 and 3}\label{dpf:sub-derived}

Scan~39 circles the need for extra structures and suggests
a filtration in a derived category. In the margin the
author wonders whether the extra structure is superfluous
on a perfect base. The other margin, on scan~41, has a
less secure reading and concerns the Hodge formula for
Barsotti--Tate groups. The two simplifications in this
setting are different. On a perfect ring a presentation
of the finite group by an isogeny gives a two-term complex
with injective differential over \(W(R)\). Its cokernel
with operators suffices. For a Barsotti--Tate group the
filtration itself can be recovered by inverse Frobenius
pullback. Neither argument recovers a filtration on an
arbitrary thickening.

\paragraph{The complex.}\label{dpf:par-complex}
For a finite locally free commutative \(p\)-group \(H\)
over a ring \(R\) on which \(p\) is nilpotent, use the big
crystalline topos with the fppf topology. Write
\(\mathcal I\) for the crystalline ideal and \(\mathcal O\)
for its ambient ring sheaf. The construction of Berthelot,
Breen and Messing is the arrow
\begin{equation}\label{dpf:eq-complex}
 \tau_{\le1}R\mathcal{H}om(\underline H,\mathcal I)
 \longrightarrow
 \tau_{\le1}R\mathcal{H}om(\underline H,\mathcal O)=\Delta(H).
\end{equation}
Here \(R\mathcal{H}om\) is internal derived Hom of abelian
sheaves. The target is perfect of Tor amplitude in \([0,1]\).
Locally the isogeny presentation places the two contravariant
crystals in degrees zero and one. For example, the
presentation by \(p\) on a \(p\)-divisible group gives
\([D\xrightarrow{p}D]\) for its \(p\)-kernel. On a test of
characteristic \(p\), both terms survive in cohomology.
Keeping only the cokernel before pullback and then taking
ordinary tensor product would lose degree zero.

On the trivial thickening the arrow sits in the triangle
\[
  \operatorname{Lie}(H)^\vee[-1]\longrightarrow
  \Delta(H)(R)\longrightarrow \operatorname{Lie}(H^D)
  \longrightarrow \operatorname{Lie}(H)^\vee .
\]
Here Lie denotes the derived Lie complex, dual to the
cotangent complex at the unit
\citep[Definition 3.1.5 and Proposition 3.2.10]{IVBBM125}
\citep[Remark 8.1.3]{IVMM127}. In particular the left side
of \eqref{dpf:eq-complex} specifies a step of a filtration
by a \emph{map of complexes}. Its role is visible even
when an ordinary inclusion of vector bundles would give
the wrong degrees.

\paragraph{Which object classifies the group?}\label{dpf:par-gauge}
Madapusi and Mondal give an answer for a discrete
\(p\)-complete ring \(R\)
\citep[Theorem 7.1.1, pp.~30--34]{IVMM127}. Their functor
is covariant. It takes a perfect \(F\)-gauge \(\mathcal M\)
on the syntomification of \(R\) to a finite locally free
commutative group \(H\) of \(p\)-power order. The source
consists of perfect complexes there of Hodge--Tate weights
in \(\{0,1\}\) and Tor amplitude in \([-1,0]\) admitting
a \(\mathbf Z/p^n\)-module structure for some \(n\).
The functor is an exact equivalence compatible with base
change and fpqc descent. At a specified \(n\) the resulting
groups are killed by \(p^n\). The extra condition in
\eqref{dpf:eq-flat} has a different purpose.

Here is how the isogeny presentation enters again.
Pro-\'etale locally one resolves the gauge by an isogeny
of vector bundle gauges. For the associated \(p\)-divisible
groups the map at each finite level need not be surjective.
The syntomic construction uses the complexes of their
torsion layers. In the inverse limit it recovers the kernel
of the isogeny. Descent, representability and the comparison
on morphisms are essential steps in this argument
\citep[Theorem 6.2.1 and \S\S7.2--7.4]{IVMM127}.

The filtered crystalline realization of \(\mathcal M\)
is \eqref{dpf:eq-complex} for \(H^D\), shifted by \([1]\).
Thus at the trivial test its cofiber is
\(\operatorname{Lie}(H)[1]\)
\citep[Proposition 8.1.4]{IVMM127}.
Compare Book~II.A \citep[Theorem 4.187 and (4.148), p.~266]{IVIIA125}.
This exhibits the derived filtration contemplated on
scan~39. The classification uses the whole gauge. The
comparison alone gives no reconstruction from the arrow
of crystals.

\paragraph{Lifting the arrow.}\label{dpf:par-deform}
On scan~43 the author asks for a deformation theorem for
finite groups and says he has a candidate. The sheet does
not describe it \citep[C16]{IVPro93a}
\citep[MP-SA03-100--103]{IVDossier93}.
Here is the form given in
\citep[Remark 8.1.5, p.~35]{IVMM127}, where the authors
credit Faltings \citep[Theorem 17]{IVFalt127}.
For a nilpotent divided-power thickening
\(B\twoheadrightarrow R\) of \(p\)-nilpotent rings, lifts
of \(H\) form a groupoid equivalent to that of filtered
perfect complex structures on \(\Delta(H)(B)\) lifting
its Hodge filtration over \(R\). In both groupoids
one keeps the identification on reduction. A morphism
must respect that identification. The groupoid records
automorphisms which a list of isomorphism classes would
discard.

To see the variance, apply the covariant comparison to
\(H^D\). Cartier duality identifies lifts of \(H\) and
of \(H^D\), reversing arrows, which are invertible here.
Shifting both terms back recovers \eqref{dpf:eq-complex}
for \(H\). In the underlying lifting theorem for gauges
\citep[Theorem 4.1.1, p.~11]{IVMM127}, fixing the coefficient
level \(n\) entails filtered complexes over
\(B\otimes^{\mathbf L}_{\mathbf Z}\mathbf Z/p^n\)
and its reduction over \(R\). The statement for lifts in
the full finite group category is the one in Remark~8.1.5.
There is no assumption here that a chosen annihilator of
the special fiber kills every lift.

\section{How far can one clear denominators?}\label{isl:sec}

The sheets of cote~93 put two operations close together.
One assembles compatible objects modulo \(p^N\).
The other allows division of a map by a power of \(p\). Even when every local map has a denominator,
one exponent need not serve on all the open sets.

The margin of scan~44 \citep[scans~44, 48--49]{GrothCote93} lists passage to a complete ring,
isogenies and Tate's theorem, and duality. The first
heading recurs under cancellation at the end of scan~48
\citep[BT16--BT17]{IVPro93}.
For the pairing see p.~\pageref{dpf:par-dual}. The Tate
heading alone specifies no realization. On an algebraically
closed field of characteristic \(p\) the ordinary Tate module
of geometric points of \(\mu_{p^\infty}\) is zero, since
\(X^{p^n}-1=(X-1)^{p^n}\). Yet its identity map survives
inversion of \(p\), since the torsion layers have unbounded
exponent as group schemes
\citep[C22--C24]{IVPro93a}
\citep[CL-SA03-662--663]{IVDossier93}.
The Tate statement on scan~53 concerns restriction to
the generic point.

\subsection{Restriction across a nilpotent ideal}\label{isl:sub-restriction}

The change from isocrystals to isogroups in the heading of
scan~49(b) puts the groups first. The provisional definition
keeps the objects and replaces global morphisms by
\[
  \operatorname{Hom}(G,H)[1/p]
  =\operatorname{Hom}(G,H)\otimes_{\mathbf Z_p}\mathbf Q_p
  =\operatorname{Hom}(G,H)\otimes_{\mathbf Z}\mathbf Q .
\]
Indeed each \(p^n\)-torsion layer carries the action modulo
\(p^n\), so that all primes other than \(p\) act invertibly.
One can do the same for Dieudonn\'e crystals. For \(p\) locally nilpotent, the functor between
the categories named on that sheet reverses arrows, taking
\(p^{-r}f\) to \(p^{-r}\mathbb D^*(f)\) by additivity
\citep[BT20--BT22]{IVPro93}.

Here is the obstruction to descent in GPT-6 Astra's notes
\citep[BT20]{IVPro93}. Over a disjoint union of points
indexed by \(n\ge1\), take the constant \'etale group
\(\mathbf Q_p/\mathbf Z_p\). Its endomorphisms are
\(\prod_n\mathbf Z_p\). The compatible local maps \(p^{-n}\)
do not belong to \((\prod_n\mathbf Z_p)[1/p]\).
Thus even morphisms fail to form a sheaf for this
localization. Sheafifying them allows locally bounded
denominators.

\paragraph{Which power kills the ideal?}\label{isl:par-letter}
The same distinction affects the proposition on scan~49.
The earlier quasi-compactness assumption is struck out.
The transcription has a nilpotent immersion with ideal
\(J\) annihilated by a power of \(J\). The notes of
GPT-6.2 Astra record the same reading of both letters
\citep[scan~49, lines 26--27]{IVKSeven122}.
Compare the reading of pp.~48--53 by Claude Opus~5.5
and the discussion \citep[CL-SA03-1208--1209]{IVDossier93}.
In the published Nice account Grothendieck asserts the
equivalence with the ideal killed by a power of \(p\)
\citep[\S5, p.~434]{IVNice128}. We keep the two hypotheses
distinct.

\begin{proposition}\label{isl:prop-restriction}
Let \(S\hookrightarrow S'\) be given by \(J^{b+1}=0\)
and suppose \(p\) is locally nilpotent on \(S'\).
If \(p^a J=0\) for one exponent \(a\), restriction of
Barsotti--Tate groups is fully faithful after inverting
\(p\) on global morphisms. Every integral map over \(S\)
between the restrictions lifts uniquely after multiplication
by \(p^{ab}\). If \(S'\) is affine, restriction up to
isogeny is an equivalence.
\end{proposition}

\begin{proof}
First suppose \(J^2=pJ=0\). Given \(f:G_S\to H_S\)
and a point \(x\) of \(G\) over an affine test, reduce \(x\)
and lift its image under \(f\) to a point \(y\) of \(H\).
Use affine opens on which \(p\) is nilpotent.
The lift exists by formal smoothness of the \(p\)-divisible
group and the kernel of reduction is killed by \(p\)
\citep[Lemmas 3.2--3.3, pp.~2222--2223]{IVLau128}.
For the kernel one can work in a torsion layer and use the
tangent module with coefficients in the square-zero ideal.
Thus \(py\) is independent of the lift. The rule \(x\mapsto py\)
is functorial and additive, so defines a lift of \(pf\).
Any map reducing to zero is killed by \(p\) and must vanish
by surjectivity of multiplication by \(p\) on \(G\) as a
sheaf. This gives uniqueness and gluing. Compare Katz
\citep[Lemma 1.1.3, pp.~141--143]{IVKat125}
and Book~II.A \citep[Theorem 4.150, p.~242]{IVIIA125}.

For \(1\le r\le b\), refine the step from \(J^r\) to
\(J^{r+1}\) by the ideals
\(J^{r+1}+p^sJ^r\), \(0\le s\le a\).
Each successive quotient is killed by \(p\) and has
square zero. Iteration gives the bound and hence the
claim on rational morphisms. In the affine case \(p\)
is nilpotent by quasi-compactness. A group on the closed
subscheme lifts integrally by Grothendieck's lifting theorem
as given by Illusie
\citep[Theorem 4.4(a),(f), pp.~171--172]{IVIll125}.
This supplies essential surjectivity.
\end{proof}

When \(S'\) is quasi-compact the uniform bound on the ideal
is automatic. On a general base the proposition also proves
the local equivalence, hence the equivalence on associated
stacks. The step from local lifts to a single global group
in the original category requires its own argument. We do
not use global essential surjectivity for nonaffine \(S'\).

\begin{example}\label{isl:ex-unbounded}
One can test the effect of deleting the bound on \(p\)
using the same Kummer groups as in Example~\ref{dpf:ex-two}.
The construction of Katz and Mazur, described by Howe
\citep[\S3.2, Lemma 3.2.1]{IVHowe128}, works for any
prime, unit \(q\) and \(m=p^n\), with transition
\((i,x)\mapsto(pi,x)\).

Take the disjoint union of the thickenings
\[
 B_n=(\mathbf Z/p^n)[\epsilon]/(\epsilon^2)
      \longrightarrow B_n/(\epsilon),\qquad n\ge1.
\]
The ideal has square zero on the whole union. Consider
the constant group \(\mathbf Q_p/\mathbf Z_p\) as source
and \(T_{1+\epsilon}\) as target. Modulo \(\epsilon\)
take the section of the split extension. If this map
lifted after global localization, some \(p^d\) times
it would lift integrally. Indeed one can clear a single
denominator, and Hom groups have no \(p\)-torsion by
divisibility of the source.

On component \(n>d\), the generator at level \(p^n\)
would have to map to a point \((p^d,x)\) with
\[
 x\equiv1\bmod\epsilon,\qquad
 x^{p^n}=(1+\epsilon)^{p^d}=1+p^d\epsilon .
\]
The left side is \(1\) and the right side is different
from \(1\). Thus the repeated \(J\) alone does not give
fullness with the global Hom convention. The obstruction
disappears on each component, just as the bound in
Proposition~\ref{isl:prop-restriction} predicts.
\end{example}

\subsection{Groups and Hodge summands on a complete ring}
\label{isl:sub-complete}

For the complete ring in the margin of scan~44 there is a
precise statement in Grothendieck's outline for Nice
\citep[scans~113--115, especially V on 115]{IVNiceNotes128}.
In print, the last paragraph of \S5 on p.~434 starts with
the complete ring and p.~435 gives full faithfulness up to
isogeny \citep{IVNice128}. This supplies a comparison for
the continuation of scan~49. It also explains why Problem~4
can ask about filtrations in a Grassmannian even though
the provisional category first displayed has no filtration
in its name.

Write \(A=\varprojlim_N A_N\) with \(A_N=A/p^NA\) for
\(N\ge1\). There is no noetherian hypothesis here.
For a group \(G_1\) over \(A_1\), put
\[
 P_A(G_1)=\varprojlim_N \mathbb D^*(G_1)_{A_N/A_1}.
\]
Use the canonical divided powers
\(\gamma_m(pa)=(p^m/m!)a^m\) for \(m>0\). These make sense
even with torsion. The coefficient is in \(p\mathbf Z_p\).
Replacing \(a\) by \(a+c\) with \(pc=0\) changes the result
by zero. The divided-power identities descend from the
polynomial identities over \(\mathbf Z_p\).

A group \(G\) over \(A\) gives the pair
\begin{equation}\label{isl:eq-pair}
  \bigl(G_1,\ L_G\subseteq P_A(G_1)\bigr),\qquad
  L_G=\varprojlim_N\omega_{G_{A_N}} .
\end{equation}
In an integral pair the second entry is a direct summand
lifting \(\omega_{G_1}\). A map to the pair for \(H\)
is a map \(f_1:G_1\to H_1\) with
\(P_A(f_1)L_H\subseteq L_G\). The arrow on the groups
thus goes forward.

\paragraph{Effectivity.}\label{isl:par-effective}
The modules, inclusions, and locally free quotients at the
finite levels are compatible under base change. To see
what this gives, take any compatible finite projectives
\(P_N\) over \(A_N\). Lift a finite generating family of
\(P_1\) successively. These families generate by Nakayama.
The surjections \(A_N^r\to P_N\) have compatible sections.
Indeed one can correct any section at the next level by
a map into the kernel, since that kernel reduces onto the
previous one and the source of the correction is projective.
The limiting idempotent cuts out the required projective
over \(A\). Taking corners of matrices proves the assertion
on maps. Applied to the quotient of the Hodge inclusion,
the same argument splits the limiting sequence.

In fact reduction gives
\[
  \operatorname{BT}(A)\simeq\varprojlim_N
  \operatorname{BT}(A_N)
\]
with transition isomorphisms included. Write \(G_N\) for
the given group over \(A_N\). This is Lau
\citep[Lemmas 2.14--2.15, p.~2221]{IVLau128}.
The two indices have different roles. Fix \(r\) and
pass to the limit in \(N\) on the finite projective Hopf
algebras of \(G_N[p^r]\). Tensor products and all
structure maps lift by the matrix argument. For a required
faithfully flat multiplication map between layers, apply
the same argument over the coordinate ring of its target.
This ring is finite projective over \(A\), hence complete,
and the source is projective over it at each finite stage.
Faithfulness follows from positivity of the local ranks
modulo \(p\), since \(p\) lies in the Jacobson radical.
The kernel identifications follow by base change along
the identity section and comparison at every level.
One now has the entire system in \(r\), including its maps.
See GPT-6 Astra in Pro mode \citep[Lemma 2.3, p.~46]{IVSA128}
and Book~II.A \citep[Lemma 5.35, p.~324]{IVIIA125}.

\begin{theorem}\label{isl:thm-complete}
The functor \eqref{isl:eq-pair} is faithful. It is an
equivalence for odd \(p\) and when \(pA=0\). At \(p=2\)
the cokernel on Hom groups is killed by two, and fullness
on the entire category requires \(2A=0\).
At every prime the functor is fully faithful after
inverting \(p\).
\end{theorem}

The integral criterion and obstruction are from
\citep[Theorem 2.4 and Proposition 2.5, pp.~46--48]{IVSA128} and
\citep[Lemma 5.36, Theorem 5.37 and Proposition 5.38,
pp.~325--328]{IVIIA125}. We give the argument because
the power of two is needed at just one step.

\begin{proof}
Faithfulness follows by applying the square-zero step of
Proposition~\ref{isl:prop-restriction} to
\(A_j\to A_{j-1}\), \(j\ge2\), and using effectivity.
When \(pA=0\) the Hodge summand is prescribed. For
\(p>2\), apply Theorem~\ref{dpf:thm-three} directly to
\(A_N\to A_1\). The estimate on p.~\pageref{dpf:ex-two}
kills all monomials of divided-power weight at least
\(2N\). The lifts at consecutive levels have unique
transition isomorphisms over the given pair. Effectivity
gives both the group and the lift of any map of pairs.

At two start with a map \(f_1\) of integral pairs.
The square-zero argument lifts \(2f_1\) to a map \(f_2\)
of the given groups over \(A_2\). For \(N\ge2\) the
divided powers on \(4A_N\) have a bound since
\(v_2(4^m/m!)\ge m\). Why does \(f_2\) preserve the Hodge
summands evaluated at this new test? The identity on
\(A_N\) compares the tests with ideals \(4A_N\) and
\(2A_N\), since the former powers are restrictions of
the latter. The crystal isomorphism therefore identifies
the map induced by \(f_2\) with \(2P_A(f_1)\) modulo
\(2^N\). This preserves the summands by assumption.
Theorem~\ref{dpf:thm-three} for \(A_N\to A_2\) now gives
the required compatible maps. This proves the bound.

For necessity base change the example on
p.~\pageref{dpf:ex-two} from \(\mathbf Z_2\) to \(A\).
Equality of the Hodge summands persists. The prescribed
identity on reduction forces the image of the section of
order two into component one, since an idempotent in
\(2A\) vanishes. We would need \(r^2=-1\) with \(r=1+2b\).
Then \(2(1+2b+2b^2)=0\), with second factor a unit.
Thus \(2A=0\). The congruence matters even if \(A\)
already contains a square root of \(-1\).

Finally a quasi-homomorphism respecting the rational
summands can be multiplied by a power of \(p\) to obtain
a group homomorphism on the special fiber. Its filtration
defect is the composite
\[
 L_H\longrightarrow P_A(H_1)\longrightarrow
 P_A(G_1)\longrightarrow P_A(G_1)/L_G .
\]
This vanishes after localization. A further power kills
it on the finite set of generators of \(L_H\). We now
have an integral map of pairs. At most one further
factor of two gives a group map over \(A\).
\end{proof}

The theorem compares maps between pairs coming from
groups. It gives no general existence criterion for a
rational subspace in \(P_A(G_1)[1/p]\). In particular,
localizing morphisms retains the original objects.

\paragraph{The Pisa reference.}\label{isl:par-pisa}
Scan~49 refers to VII~10.8.2 in the Pisa notes and
scan~51 asks for a functor expressing that theorem on
the generic fiber. Neither occurrence gives its statement.
The link to complete rings and filtered modules in the
Nice text is explicit, down to the subsequent questions
about openness and Galois representations. This parallel
does not identify the internal number
\citep[BT23--BT25]{IVPro93}
\citep[C-SA04-20, SA04-29 and MP-SA04-15]{IVDossier93}.
We leave the reference unresolved. In particular we keep
it separate from the theorem ascribed to Tate on scan~53.

\paragraph{Where the cancelled question stops.}\label{isl:par-cut}
The end of scan~48 also strikes out a question asking
for a passage from filtered Frobenius crystals to
\(p\)-adic sheaves. On scan~51 the author cancels the
broader cohomology heading and a draft of Conjecture~7.
It specifies a complete discrete valuation ring of mixed
characteristic with perfect residue field, then breaks off
before naming the target of the functor
\citep[scans~48, 51]{GrothCote93}
\citep[C-SA04-16, SA04-49--50]{IVDossier93}.
The final remarks in Nice \citep[p.~435]{IVNice128}
do discuss higher cohomology, longer filtrations and
higher-dimensional bases. The surviving Problems~5 and~6
on scan~51 ask more specific questions about
representations and sheaves.

\section{Which filtrations come from groups?}\label{fgi:sec}

Fix the special fiber up to isogeny. Which subspaces can be
the Hodge subspace of a lift? On scans~49 and 51 of
cote~93 Grothendieck asks for the image, for a test by
valuations and, in the discrete valuation case, for a
Zariski open set in a Grassmannian. He already records
that some points are missed over Witt vectors with
algebraically closed residue field
\citep[Problem~4]{GrothCote93}. One can see how many
are missed on a single affine line. In
Example~\ref{fgi:ex-graph} they are precisely its
\(\mathbf Q_p\)-points.

The same test that decides membership over a discretely
valued field gives the domain for the functor of Problem~5.
On scan~53 Grothendieck asks how this functor relates
to Tate's theorem and how to reverse the construction.
Compare the reading of Tate's theorem by Claude Opus~5.5 and
the separation of the questions by GPT-6.2 Astra
\citep[scans~49, 51, 53]{IVKSeven122}.
For the family in Problem~6 see \S\ref{fgi:sub-relative}.

\subsection{The field test and the two functors}\label{fgi:sub-field}

Let \(A\) be a complete discrete valuation ring of mixed
characteristic \((0,p)\) with perfect residue field \(k\).
Write \(K_0=W(k)[1/p]\), \(K=\operatorname{Frac}A\)
(the \(L\) of the question), \(\sigma\) for Witt Frobenius
and \(G_K=\operatorname{Gal}(\overline K/K)\).
Thus \(K/K_0\) is finite totally ramified. For a
Barsotti--Tate group \(G/A\) put
\[
  T_pG=\varprojlim_r G[p^r](\overline K),\qquad
  V_pG=T_pG\otimes_{\mathbf Z_p}\mathbf Q_p .
\]
Keep the contravariant Dieudonn\'e convention of
\eqref{dpv:eq-hodge}. A filtered isocrystal here consists
of a finite-dimensional \(K_0\)-space \(D\) with invertible
\(\sigma\)-semilinear \(\varphi\) and a \(K\)-subspace
\(L\subseteq D_K=K\otimes_{K_0}D\). The filtration is
\(D_K\) in degree zero, \(L\) in degree one and zero
in degree two. For a \(\varphi\)-stable subspace \(E\)
write
\[
 t_H(E)=\dim_K(L\cap E_K),\qquad
 t_N(E)=v_p(\det B_E),\qquad v_p(p)=1,
\]
where \(\varphi|_E=B_E\sigma\) in a basis. A change of basis
has determinant contribution of valuation zero since
\(\sigma\) preserves the valuation.

\begin{theorem}\label{fgi:thm-field}
The filtered isocrystals of groups \(G/A\) up to isogeny
are exactly the weakly admissible ones, namely those with
\begin{equation}\label{fgi:eq-wa}
 t_H(D)=t_N(D),\qquad t_H(E)\le t_N(E)
 \quad\text{for every \(\varphi\)-stable \(E\subset D\)}.
\end{equation}
This functor is an anti-equivalence. The rational Tate
module gives an equivalence with crystalline representations
\(V\) of \(G_K\) for which \(D_{\rm cris}(V^\vee)\)
has graded pieces only in degrees zero and one.
\end{theorem}

Here is the dictionary, including the duals. Use Fontaine's
period rings with \(B_{\rm cris}\subset B_{\rm dR}\).
Write
\(D_{\rm cris}(U)=(B_{\rm cris}\otimes_{\mathbf Q_p}U)^{G_K}\).
Crystallinity means that its \(K_0\)-dimension is
\(\dim_{\mathbf Q_p}U\). Extend to \(K\) and use the filtration
from \(B_{\rm dR}\otimes U\). With this convention
\(\mathbf Q_p(1)\) has filtration jump \(-1\).
The two passages are
\begin{align}
 V &\longmapsto D_{\rm cris}(V^\vee),
       \label{fgi:eq-d}\\
 (D,L)&\longmapsto
  \left((B_{\rm cris}\otimes_{K_0}D)^{\varphi=1}
       \cap\operatorname{Fil}^0(B_{\rm dR}\otimes_K D_K)
  \right)^\vee .\label{fgi:eq-v}
\end{align}
Frobenius acts diagonally on the crystalline tensor product.
On the de Rham side use the tensor filtration, so
a vector in \(L\) is allowed a coefficient in
\(\operatorname{Fil}^{-1}B_{\rm dR}\). Both subspaces lie
in \(B_{\rm dR}\otimes_K D_K\).
The intersection carries the action on the period rings.
Test the dimension before taking the dual.
For example \(V_p\mu_{p^\infty}=\mathbf Q_p(1)\) gives a
line with Frobenius \(p\sigma\) and \(L=D_K\).

\begin{proof}
The proof combines three results. Colmez and Fontaine
\citep[\S4.1, Proposition 4.2, Theorem 4.3 and its corollary,
pp.~23--24]{IVCF129} give the two inverse constructions
before dualizing, in the semistable category. Set monodromy
equal to zero. The kernel of the period-ring monodromy
in \(B_{\rm st}\) is \(B_{\rm cris}\), giving precisely
the intersection in \eqref{fgi:eq-v}.
For positive rank the subobject inequalities alone are
equivalent to finite dimension of the intersection.
Under them, equality of the totals is equivalent to
attaining dimension \(\dim D\). Rank zero is immediate.

The force of the subobject condition can be seen in their
first proof \citep[Propositions 5.8 and 6.1, Corollary 6.3
and end of \S6.1, pp.~31--33]{IVCF129}.
One starts with an admissible filtration on the underlying
module. In the category of weakly admissible objects a
proper nonzero subobject with equality allows induction
on length, since admissibility passes to extensions.
In the simple case the strict inequalities on proper
subobjects leave room to move one step towards the
starting filtration. The two changed degrees go up and
down by one. The intermediate filtration is weakly
admissible and closer to the starting one. The period-ring
calculation in their Proposition~6.1 transfers admissibility
back across this last step.

For the comparison with groups the identification is
\begin{equation}\label{fgi:eq-comparison}
 D_{\rm cris}((V_pG)^\vee)
 \simeq \mathbb D^*(G_k)_{W(k)}[1/p],\qquad
 \operatorname{Fil}^1 D_K=\omega_G\otimes_A K .
\end{equation}
Here the subscript \(W(k)\) means evaluation through the
Witt thickenings. The two sides of the filtration comparison
live over \(K\). To see the identification of their ambient
spaces take a uniformizer \(\pi\) with Eisenstein polynomial
\(P\), and the \(p\)-adically completed divided-power
envelope \(S\) of \((P(u))\) in \(W(k)[u]\).
Evaluate the crystal of \(G_{A/p}\) on \(S\).
At \(u=0\) one recovers the Witt evaluation. At \(u=\pi\)
one gets \(P_A(G_{A/p})\) of \eqref{isl:eq-pair}.
In the rational comparison the module over \(S[1/p]\)
is \(S[1/p]\otimes_{K_0}D\) with Frobenius,
and the filtered part is the inverse image of the Hodge
subspace at \(u=\pi\). This explains why one can use
the reduced closed fiber in the first formula even for
ramified \(A\).
See Kisin \citep[(2.2.3)--(2.2.6), (A.1)--(A.2) and
(A.5)--(A.6)]{IVKisin129} and Kim
\citep[\S3.2, Proposition 4.2(1) and \S5.6]{IVKim129}
for the comparison, including the map of Faltings
as given in \citep[Theorem 5.6.2]{IVKim129}.
For its use on homomorphisms compare GPT-6 Astra in
Pro mode \citep[Proposition 2.6, pp.~48--49]{IVSA128}.

Conversely, for odd \(p\) and \(k\subseteq\overline{\mathbf F}_p\)
Breuil \citep[Theorem 5.3.2 and Corollary 5.3.3,
pp.~546--547]{IVBreuil129} already gives realization and
the anti-equivalence. In the generality here use Kisin
\citep[Proposition 2.2.2, Corollary 2.2.6 and Theorem 2.2.7,
pp.~25--27]{IVKisin129}. The two degrees correspond to
height at most one. On the finite free module over
\(W(k)[[u]]\) the cokernel of linearized Frobenius is
killed by \(P(u)\). Extension along Frobenius to \(S\)
gives the module from which one obtains the group,
up to isogeny at two. The first comparison of representations
is over \(K_\infty\), obtained by adjoining compatible
\(p\)-power roots of \(\pi\). Full faithfulness of restriction
on crystalline representations
\citep[Corollary 2.1.14, p.~24]{IVKisin129}
makes it a \(G_K\)-isomorphism. Finally Tate
\citep[\S4.2, Theorem 4, Corollary 1]{IVTate129}
identifies morphisms of groups with equivariant maps of
Tate lattices. Inverting \(p\) gives the rational assertion,
since one denominator suffices on a basis.
\end{proof}

\paragraph{Which lattices?}\label{fgi:par-lattice}
Scan~53 calls the Hodge--Tate condition necessary.
Tate's decomposition \citep[\S4.1, Theorem 3, Corollary 2,
p.~180]{IVTate129} gives the two weights. The converse in
Theorem~\ref{fgi:thm-field} requires crystallinity.
The uncertain correction on scan~53 concerns the base
of the filtration. On that sheet \(V\) denotes the ring
\(A\) and \(L\) denotes its field of fractions \(K\)
\citep[BT55--BT61]{IVPro93}. There is a second choice,
that of an integral lattice in the representation.

In fact every \(G_K\)-stable lattice in a representation
of the theorem occurs. Here is the lattice argument behind
the passage from rational to integral realization. Compare
Kim \citep[p.~11, discussion of Proposition 4.5]{IVKim129},
where the additional task is to prove stability under
the full Galois group. We assume this stability.
Choose \(G\) realizing the representation. After scaling
the given lattice \(\Lambda\) we have
\(T=T_pG\subseteq\Lambda\subseteq p^{-r}T\).
The subgroup
\[
  \Lambda/T\ \subseteq\ p^{-r}T/T
         =G[p^r](\overline K)
\]
descends to a subgroup over \(K\), by finite \'etale
descent. Its schematic closure \(C\) in \(G[p^r]\) is
finite flat. Indeed its algebra is the image of the
integral algebra in the generic quotient, hence torsion
free over the discrete valuation ring. The group laws
restrict by flatness of \(C\) and \(C\times_A C\).

Take the fppf quotient \(H=G/C\). To check its layers,
the inverse image of \(C\) by \(p^n\) is finite flat,
being the pullback of \(G[p^{n+r}]\to G[p^r]\).
Translations by \(C\) give a finite locally free
equivalence relation there. The quotient is affine by
\citep[Tag~03BM]{IVStack129} and represents \(H[p^n]\).
Its invariant algebra is again finite torsion free.
Over \(\overline K\) the quotient is
\((T\otimes\mathbf Q_p)/\Lambda\), so the layers have
the required ranks. Divisibility follows from that of
\(G\), and every section locally lies in a layer. Thus
\(H\) is a Barsotti--Tate group with \(T_pH=\Lambda\)
under the rational identification. Tate's theorem lifts
a specified equivariant isomorphism of lattices uniquely.
The rational representation alone specifies an isogeny
class.

\subsection{The position of the filtration}\label{fgi:sub-position}

\begin{example}\label{fgi:ex-line}
Let \(D=K_0 e_0\oplus K_0 e_1\) with
\(\varphi e_0=e_0\), \(\varphi e_1=p e_1\).
For \(L=K e_0\) the Hodge and Newton lists both consist
of zero and one. Yet on \(K_0 e_0\) we have
\(t_H=1>0=t_N\). This is the example of GPT-6 Astra
in Pro mode \citep[BT38--BT40 and BT54]{IVPro93}
and \citep[C-SA04-23]{IVDossier93}. By the rank-one
calculation \citep[Proposition 4.4(iii), p.~24]{IVCF129},
this line already contributes an infinite-dimensional
space to the intersection in \eqref{fgi:eq-v}.
Thus the formula still makes sense on the larger domain
suggested in Problem~5, but it can leave the category of
finite-dimensional representations. For \(L=K e_1\)
both summands satisfy equality and the split group works.
\end{example}

\paragraph{When the type alone is prescribed.}\label{fgi:par-polygon}
Above the rule on scan~53 a pencil calculation compares
partial sums of \(\lambda'_j\) and \(\lambda_j\), with
\(\le\) for the initial sums and equality of totals.
There is a Hodge annotation and what appears to be a
weighted sum \(\sum i h'_i\). GPT-6.2 Astra records a
leader towards the primed list
\citep[scan~53]{IVKSeven122}. The order, the other
list and some bounds are uncertain. We give the following
comparison in its own conventions
\citep[CL-SA03-1214 and SA03-1208]{IVDossier93}.

Let \(k\) be algebraically closed, take \(K=K_0\), and
arrange both the Newton slopes \(\nu_j\) and the desired
integral filtration jumps \(\mu_j\) in decreasing order,
with repetition. Fontaine and Rapoport
\citep[Theorem 1 and Lemmas 1.1--1.2, pp.~2, 4--5]{IVFR129}
show that \emph{some} weakly admissible filtration of
this type exists exactly when
\begin{equation}\label{fgi:eq-polygon}
 \sum_{j=1}^i \nu_j \ \le\ \sum_{j=1}^i \mu_j
 \quad(1\le i\le h=\dim D),\qquad
 \text{with equality for \(i=h\)} .
\end{equation}
For arbitrary jumps \(t_H\) is their sum, with the
induced filtration used on each subspace.

Indeed, at a break after the first \(i\) slopes the
remaining \(h-i\) slopes form a subisocrystal. Its Hodge
number is at least the sum of the \(h-i\) smallest jumps.
Apply weak admissibility and subtract from the equal
totals. Between breaks the Newton sum is linear and
the Hodge sum concave. Conversely choose \(s\) clearing
all slope denominators. The slope decomposition gives a
form over the unramified extension of \(\mathbf Q_p\) of
degree \(s\), on each slope \(\alpha\) by
\(\varphi^s x=p^{s\alpha}x\). Every subisocrystal
descends to this same field. In the rational open cell
of the flag variety choose coordinates in \(K_0\)
algebraically independent over that field, possible by
the infinite transcendence degree used in their Lemma~1.1.
This one flag is transverse to every such subspace, since
each exceptional incidence condition is proper and defined
over the smaller field. On a subobject of dimension \(a\)
the induced jumps are the \(a\) smallest \(\mu_j\).
Their sum is bounded by the sum of the \(a\) smallest
\(\nu_j\) by \eqref{fgi:eq-polygon}, hence by the Newton
number of that subobject.

\begin{example}\label{fgi:ex-graph}
Now fix the identification with the given isocrystal.
Take \(k=\overline{\mathbf F}_p\), \(K=K_0\),
\(D=D_0\oplus D_0\) and
\[
 D_0=K_0 e\oplus K_0 f,\qquad
 \varphi e=f,\quad\varphi f=pe,\qquad
 L_\lambda=\{(x,\lambda x):x\in D_0\}.
\]
The graph calculation is due to GPT-6 Astra in Pro
mode \citep[P93-09, CL-SA03-1211]{IVDossier93}, for odd
\(p\) using Breuil. Theorem~\ref{fgi:thm-field} lets us
use it also at two.

On the whole space \(t_H=t_N=2\). For any stable
\(E\) of dimension \(a\) take the exterior product \(w\)
of a basis. If \(\varphi w=cw\) on this exterior power,
then
\[
 c\sigma(c) w=\varphi^2 w=p^a\sigma^2(w).
\]
Use the minimum valuation of the coordinates in the
displayed basis. It is unchanged by \(\sigma^2\), so
\(2t_N(E)=2v_p(c)=a\). Thus every proper nonzero
subobject is a plane with Newton number one.
Its intersection with \(L_\lambda\) has dimension at
most one unless it equals \(L_\lambda\). This last plane
is stable precisely when \(\sigma(\lambda)=\lambda\),
that is, when \(\lambda\in\mathbf Q_p\), by the Witt
coordinates. Hence
\begin{equation}\label{fgi:eq-graph}
 L_\lambda\text{ occurs}\quad\Longleftrightarrow\quad
 \lambda\in K_0\setminus\mathbf Q_p .
\end{equation}
The graphs vary algebraically in the affine chart of
planes projecting isomorphically to the first factor.
A Zariski open realization locus would pull back to a
nonempty open in the affine line. Its complement could
contain only finitely many \(K_0\)-points. This answers
the openness question of Problem~4 in the negative.
\end{example}

\subsection{From a family to a local system}\label{fgi:sub-relative}

In Problem~6 on scan~51, \(A\) is again noetherian,
separated and complete for the \(p\)-adic topology.
The requested object lives on \(U=\operatorname{Spec}A[1/p]\).
A representation at each of a collection of field-valued
points gives no transition maps between them.
There are two useful settings in which the transitions
can be supplied.

\paragraph{With the group on the special fiber.}\label{fgi:par-family}
First use pairs \eqref{isl:eq-pair} up to isogeny in the
essential image, retaining \(G_1\) and a rational Hodge
summand. Choose a realization \(G/A\) with an identification
of its pair. The answer is
\begin{equation}\label{fgi:eq-local}
 \left(G[p^n]|_U,\ [p]\colon G[p^{n+1}]|_U
                   \longrightarrow G[p^n]|_U\right)_{n\ge1}
 \quad\text{with coefficients extended to \(\mathbf Q_p\)}.
\end{equation}
Indeed, on \(U\) the differential of \(p^n\) on the layer
it kills is both zero and invertible. Translation and
finite flatness give finite \'etaleness. On geometric
fibers the layers are the reductions of a finite free
Tate lattice. Thus the system is lisse. Every map of
realized pairs lifts uniquely up to isogeny by
Theorem~\ref{isl:thm-complete}, so acts on this rational
local system. For two choices the identity of the pair
lifts to the unique compatible isomorphism in the isogeny
category. On three choices uniqueness gives the cocycle
identity. This proves independence and functoriality.

Grothendieck asks to start further back, with an
admissible Dieudonn\'e isocrystal on \(A/p\) or on its
reduction. He cancels the reference to perfection
\citep[scan~51]{GrothCote93}. Wherever the special-fiber
crystal functor is fully faithful up to isogeny, maps
of such realized pairs can be used in the reverse
direction by contravariance. For example over a perfect
\(A/p\) one can recover the group up to isogeny as on
p.~\pageref{dpv:par-perfect}. The construction leaves
open here the valuative criterion for arbitrary \(A\)
and a passage from the reduced base in that generality
\citep[BT26--BT27 and BT41--BT42]{IVPro93}.
In particular the test for a fixed filtration in
\eqref{fgi:eq-wa} concerns a field.

\paragraph{On a period domain.}\label{fgi:par-hartl}
Hartl's short account puts \(t_H=\dim L-\dim D\)
\citep[p.~2, Theorems 3.3 and 3.5, Example 3.6]{IVHartlS129}.
Raising all jumps and slopes by one preserves the weak test.
We use the shifted convention \citep[(6.1), Proposition 6.3, Theorems 6.6, 6.8 and 7.3]{IVHartl129}.
Take \(\mathrm{GL}_h\) over \(\mathbf Q_p\), \(K_0=W(\overline{\mathbf F}_p)[1/p]\),
jumps in \(\{0,1\}\), Newton slopes in
\([0,1]\), and equal totals. In the Berkovich Grassmannian
there is an open admissible locus contained in the weakly
admissible locus, with the same points over finite
extensions of \(K_0\). The test for this smaller locus is
triviality of the modified Frobenius module over the
extended Robba ring \citep[(6.2), p.~20]{IVHartl129}.
It carries a rational local system with the crystalline
fibers of Theorem~6.8 of that paper. For the convention
of \eqref{fgi:eq-v} take the dual of the local system
attached to the filtered module by the covariant period
functor.

The period map has this open set as image. A point of
the source carries, modulo \(p\), a quasi-isogeny from the
framing group. Hartl uses covariant Dieudonn\'e theory
in this description. The group has dimension the
\emph{codimension} of the plane. On the double overlap
of the \'etale cover given by the period map, both
pullbacks have the same filtered isocrystal. In the
proof of Theorem~7.3(b), p.~30, Hartl uses de Jong's
full faithfulness in the rigid analytic setting to
lift this equality to a descent datum up to isogeny.
Taking rational Tate modules gives descent of \(V_pX\),
where \(X\) is the universal group. This is the analytic
counterpart of the uniqueness argument for \eqref{fgi:eq-local}.

The fiber formula on p.~31 needs a Tate twist with
the conventions of (2.4)--(2.5) and \eqref{fgi:eq-comparison}.
For a classical fiber \(X\) the module formed from the
Lie algebra of its universal extension, with Frobenius
induced by Verschiebung and first step \(\omega_{X^D}\)
as on pp.~26--27 of \citep{IVHartl129}, is our
contravariant module of \(X^D\).
Thus the intersection \emph{before} the dual in
\eqref{fgi:eq-v} gives
\[
 (V_p(X^D))^\vee=V_pX(-1),
\]
since the Cartier pairing takes values in \(\mathbf Q_p(1)\).
For \(X=\mathbf Q_p/\mathbf Z_p\) the plane is the
whole line and the intersection gives \(\mathbf Q_p(-1)\).
Thus twist the descended Tate system by \(-1\)
to obtain the covariant period realization, as in the
sign convention of Corollary~7.5, p.~32. This commutes with descent.

The qualification about points matters. In Hartl's
Example~6.7 \citep[pp.~25--26]{IVHartl129} a simple
isocrystal of rank five and slope \(2/5\) has no proper
nonzero subobject. Every two-plane therefore passes the
weak test. Yet some analytic points give a modified
module with summands of slopes \(-1/2\) and \(1/3\),
of ranks two and three. Hartl constructs a nonzero map
from the negative-slope summand into the ambient twisted
module and takes the plane spanned by its two specialized
columns. The map then factors through the modification,
which cannot be trivial. This distinction between two
analytic loci is separate from the failure of algebraic
openness on the line in \eqref{fgi:eq-graph}.

\section{Extending a homomorphism from the generic point}
\label{tgr:sec}

There are three questions on scans~53--54 of cote~93
\citep{GrothCote93}. Does a map of Barsotti--Tate groups
extend from the generic point? Can one prove extension
for locally free crystals? Would the version with
Frobenius suffice for groups? The answers are yes for
the groups on the normal bases in the question, no for
general locally free crystals, and yes for the proposed
use of Frobenius. The last two answers can be seen over
the very ring \(k[[t]]\) on scan~54.

Read these sheets after the supplements on scans~49
and~51, following the division of the eight sheets
in \citep[SA04-1, 3 and 280]{IVDossier93}. The cancelled exercises on scans~52 and~50
belong together in \S\ref{ban:sub-res}.
For the comparison of scans~47--48 with the Montr\'eal
programme see \S\ref{abl:sec}.
For the distinction between the questions see
GPT-6.2 Astra \citep[K93-07, scans 53--54]{IVKSeven122}
and GPT-6 Astra in Pro mode
\citep[BT55--BT69]{IVPro93}.
Claude Opus~5.5 points to the crystalline proof
of the group theorem by de Jong.

\subsection{From normal bases to one parameter}\label{tgr:sub-normal}

\begin{theorem}[Tate and de Jong]\label{tgr:thm-group}
For a noetherian normal integral scheme \(S\) with
generic point \(\eta\) and Barsotti--Tate groups \(G,H\)
over \(S\), restriction induces a bijection
\begin{equation}\label{tgr:eq-group}
 \operatorname{Hom}_S(G,H)
   \longrightarrow\operatorname{Hom}_\eta(G_\eta,H_\eta).
\end{equation}
\end{theorem}

Tate \citep[\S4.2, Theorem 4, pp.~180--183]{IVTate129}
proves this when the generic point has characteristic zero.
Grothendieck asks to remove that hypothesis. For the
answer see de Jong \citep[Theorem 1.1 and Corollary 1.2]{IVDJ130}
and his Berlin account \citep[Theorems 1 and 2, p.~261]{IVDJI130}.
The conclusion concerns maps between groups already
defined over \(S\). It does not assert good reduction.

\begin{proof}
Work on \(\operatorname{Spec}R\) with fraction field \(K\).
At level \(p^n\) the desired map on functions is between
finite projective \(R\)-modules. Its values are determined
over \(K\). To check integrality it suffices to check at
the primes of height one, by embedding the target module
as a summand of a free module and using normality
\(R=\bigcap_{\operatorname{ht}\mathfrak p=1}R_{\mathfrak p}\)
inside \(K\). The Hopf identities and compatibility in
\(n\) follow by torsion freeness. Uniqueness glues the
maps. For a discrete valuation ring one may similarly
pass to a dominating complete discrete valuation ring
\(R'\) with algebraically closed residue field, since
\(R'\cap K=R\) inside \(\operatorname{Frac}R'\)
\citep[p.~181]{IVTate129}.

Where \(p\) is invertible the levels are finite \'etale.
A generic section of the finite \'etale scheme of homomorphisms
at a given level extends by integral closedness.
This deals also with generic characteristic different
from zero and \(p\). We recall the two remaining
arguments, so one can see where the hypotheses enter.

\emph{Mixed characteristic.}
For groups over the resulting complete ring a map
which is an isomorphism generically is an isomorphism over the ring.
Indeed the generic representation determines the height
and, by Tate's Theorem~3, Corollary~1, the dimension.
Tate's discriminant formula
\citep[Proposition 2 and proof of Theorem 4]{IVTate129}
then gives the same nonzero discriminant ideal on
both sides at each level. The square of the determinant
of the inclusion of orders accounts for their ratio,
so the determinant is a unit.

For a general map take its graph on Tate lattices.
This is a Galois-stable direct summand as a
\(\mathbf Z_p\)-module in \(T_p(G\times H)\).
By Tate's Proposition~12 there is a group \(P\) mapping
to \(G\times H\) and inducing this lattice inclusion.
The subtlety is that simply taking the flat closure
level by level may destroy divisibility. Write \(E_n\)
for those closures. The successive quotients
\(E_{n+1}/E_n\) are related by multiplication by \(p\),
an isomorphism generically. On functions these maps
give increasing orders inside one finite separable
\(K\)-algebra. They stabilize since the integral
closure is finite over the complete discrete valuation
ring. Starting at a stable index \(j\), take
\(P_n=E_{n+j}/E_j\). Then \(p^n\) on \(P_{n+1}\) factors
through \(E_{n+1+j}/E_{n+j}\) by the isomorphism to
\(E_{j+1}/E_j\), followed by inclusion. Its kernel is
\(P_n\). The compatible maps to the product come from
multiplication by \(p^j\), identifying the generic layers
with the original graph. Thus the first projection is
generically an isomorphism and hence an isomorphism over
the ring. Compose its inverse with the second projection.

\emph{Equal characteristic \(p\).}
Write the complete ring as \(R=k[[t]]\), with \(k\)
algebraically closed and \(K=k((t))\). Each series
decomposes uniquely as
\(\sum_{i=0}^{p-1}t^i f_i(t)^p\), so \(t\) is a \(p\)-basis.
The crystalline input is
\begin{equation}\label{tgr:eq-dejong}
 \text{Restriction from \(R\) to \(K\) is fully faithful
 on nondegenerate \(F\)-crystals.}
\end{equation}
De Jong proves \eqref{tgr:eq-dejong} for any discrete
valuation ring of characteristic \(p\) admitting a
\(p\)-basis. We explain the input below.

Here is precisely how the suggestion at the end of
scan~54 works. Use the argument of Berthelot and Messing
\citep[\S1, Lemma 1, pp.~18--19]{IVBM125}.
The generic group map gives a map of the contravariant
crystals with Frobenius, hence a unique extension by
\eqref{tgr:eq-dejong}. It commutes also with \(V\).
Indeed after inverting \(p\) the relation \(V=pF^{-1}\)
forces this, and the modules evaluated on \(W(k)[[t]]\)
are \(p\)-torsion free. Here \(F\) denotes the linearization.

Pull the crystal map to \(R^{\rm perf}\). By perfect-ring
full faithfulness on p.~\pageref{dpv:par-perfect} it
comes from a group map there. Over \(K^{\rm perf}\)
it agrees with the prescribed generic group map by
faithfulness. Now
\[
 R^{\rm perf}\cap K=R\quad\text{in }K^{\rm perf},
\]
since every element on the left has a \(p\)-power in
\(R\) and \(R\) is normal. Apply this equality to the
entries on functions at each finite level, in bases over
\(R\). This gives the required map. The reduction to
one parameter was made on groups. We have used no
corresponding reduction for crystals. We leave the
question for nondegenerate \(F\)-crystals on general
normal bases open here.
\end{proof}

\subsection{The role of the two equations}\label{tgr:sub-frob}

For the last step of the proof it is useful to isolate
exactly what the crystalline theorem says. Over \(k[[t]]\)
use
\[
 \Omega=W(k)[[t]],\qquad
 \Gamma=\varprojlim_n(\Omega/p^n)[1/t],\qquad
 \sigma(t)=t^p
\]
with Witt Frobenius on coefficients. An element of
\(\Gamma\) has Laurent coefficients in \(W(k)\) tending
to zero \(p\)-adically towards the negative end.
Evaluation gives a finite free module with integrable,
topologically quasi-nilpotent connection and a horizontal
Frobenius map \(F:\sigma^*M\to M\) whose kernel and
cokernel are killed by a power of \(p\)
\citep[Proposition 2.2.2 and Remarks 2.2.4, pp.~19--20]{IVDJ126}
and \citep[\S\S1, 3--4]{IVDJI130}. Horizontality involves
the differential of the lift of Frobenius. Writing also
\(F\) for the semilinear operator and \(\theta\) for the
connection operator in the \(t\)-direction, it says
\(\theta F=pt^{p-1}F\theta\).

To test a map \(M_1\to M_2\) given over \(\Gamma\),
pair its values with \(M_2^\vee\). On this dual use
the inverse transpose of the linearized Frobenius
multiplied by \(p^\ell\) to clear its denominators.
The resulting functional
\(a:M_1\otimes_\Omega M_2^\vee\to\Gamma\) satisfies
\begin{equation}\label{tgr:eq-two}
 a(\theta m)=\frac{d}{dt}a(m),\qquad
 a(Fm)=p^\ell\sigma(a(m)).
\end{equation}
The first identity is the product rule for the dual
connection. In the second the two Frobenius matrices
cancel, leaving the power used on the dual. De Jong's
Theorem~9.1 gives \(a(M_1\otimes M_2^\vee)\subseteq\Omega\),
which is exactly the required integrality of every
matrix entry \citep[\S3 and pp.~23--24]{IVDJ130}.

To exclude negative powers, take the subring \(\Gamma_c\)
of \(\Gamma\) where \(v_p(b_{-n})\ge cn-C\) for the Laurent
coefficients, with some \(c>0\) and \(C\).
These series converge on an annulus of outer radius one.
Extend \(a\) to \(\Gamma_c\), with values in \(\Gamma\).
Its kernel is saturated and stable under both operators.
Proposition~6.4 of \citep{IVDJ130} descends it to \(\Omega\).
Exterior powers reduce to a line. Frobenius gives a horizontal
basis on the open disc in which the coordinate ratios are constant.
Normalize one original coordinate to one. The others
are then meromorphic on the disc with only finitely many
poles off the annulus. Clearing these by a primitive polynomial
gives integral power series without changing the line over \(\Gamma_c\).

Pass to the quotient by this kernel and suppose it is
nonzero. For the resulting injection over \(\Gamma_c\),
Corollary~8.2 gives a unique highest slope \(\ell\)
of multiplicity one, with corresponding line the
inverse image of \(\Gamma_c\). This line is stable
under the connection by \eqref{tgr:eq-two}. It too
descends by Proposition~6.4. Up to isogeny its generator
satisfies \(Fn=p^\ell n\) by Lemma~6.2. Hence \(a(n)\)
is fixed by \(\sigma\), so lies in \(\mathbf Z_p\).
Indeed only the constant exponent is divisible by all
powers of \(p\), and the fixed Witt coordinates are in
\(\mathbf F_p\). The entire line over \(\Omega\) therefore
maps into \(\Omega[1/p]\cap\Gamma=\Omega\).
Proposition~7.1 splits off the line up to isogeny.
The lower slopes of a complement force its image to
vanish by Corollary~5.7(iii). Injectivity rules out such
a complement, and saturation finishes the proof.
This is the argument of \citep[\S9]{IVDJ130}.
For the initial reduction from a discrete valuation ring
with a \(p\)-basis, \S3 uses the intersection of the two
lift rings inside the generic lift after base change. The connection
transports the Frobenius when the chosen lifts do not commute with it.

\paragraph{A qualification on kernels.}\label{tgr:par-erratum}
Extending a map does not guarantee that its sheaf
kernel is a Barsotti--Tate group whenever its generic
kernel is one. In de Jong's correction
\citep{IVDJE130} to Lemma~2.1(iii) and Definition~2.2
of \citep{IVDJ130}, Messing and Zink give the following
example. Start with a group \(G_0/k\) containing
\(i:\alpha_p\hookrightarrow G_0\) and put
\(G_1=G_0/i(\alpha_p)\). Over \(k[[t]]\) take the map
\[
 (G_0\times G_0)/\{(i(x),i(tx)):x\in\alpha_p\}
       \longrightarrow G_1
\]
induced by second projection. Generically each class in
the kernel has a unique representative with second
coordinate zero by division by \(t\) on \(\alpha_p\).
Thus the generic kernel is \(G_0\) after scalar extension.
At zero the quotient affects only the first coordinate.
The kernel becomes \(G_1\times\alpha_p\), on which
multiplication by \(p\) is no longer an epimorphism.
In the semistable reduction condition the indicated kernel
and cokernel must themselves be required to be
Barsotti--Tate groups. Neither \eqref{tgr:eq-group}
nor \eqref{tgr:eq-dejong} needs this further condition.

\subsection{What changes without Frobenius?}\label{tgr:sub-bare}

The question left unnumbered on scan~54 asks first for
all locally free crystals. GPT-6 Astra in Pro mode
\citep[BT64--BT67]{IVPro93} separates this case from
de Jong's theorem. See also \citep[CL-SA03-1217--1218]{IVDossier93}.
Use the formal connections suggested on the sheet.
Of de Jong's two equations
\citep[\S4, (2), p.~262]{IVDJI130}, keep only horizontality.
A section can then have infinitely many negative powers,
yet only finitely many modulo each \(p^n\).

\begin{counterexample}\label{tgr:ce}
Let \(k\) be an algebraic closure of \(\mathbf F_3\).
On \(S=\operatorname{Spec}k[[t]]\), restriction of finite
locally free crystals over \(\mathbf Z_3\) with its
canonical divided powers to \(\operatorname{Spec}k((t))\)
need not be full. This already happens for a map from
the unit crystal to one of rank four.
\end{counterexample}

\begin{proof}
Work first on the affine line over \(\mathbf F_3\)
and use the crystalline site over \(\mathbf Z_3\)
with canonical divided powers on \((3)\).
Put \(B=\varprojlim_n(\mathbf Z/3^n)[t]\).
For three coordinates at once use
\(R=\mathbf Z_3[\pi]/(\pi^3-3)\) in the basis
\(1,\pi,\pi^2\). This only abbreviates an integral
three by three matrix. On
\((R\otimes_{\mathbf Z_3}B)\oplus B\) use the connection
\begin{equation}\label{tgr:eq-connection}
 \nabla(u,z)=(u'-\pi t u+\pi^2z,\ z')\,dt .
\end{equation}
It is integrable in one variable. Modulo three the
connection operator \(D=\nabla_{\partial/\partial t}\)
on the displayed basis, with \(e_3\) for the last
summand, satisfies
\[
 De_0=-t e_1,\quad De_1=-t e_2,\quad
 De_2=0,\quad De_3=e_2.
\]
In the order \(e_2,e_1,e_0,e_3\) each initial segment
spans a stable submodule. On the successive quotients
\(D\) is just \(d/dt\), whose cube is zero. Thus
\(D^{12}\) takes the module into three times itself
and \(D^{12n}\) takes it into \(3^n\) times itself.
This is topological quasi-nilpotence.

This gives a crystal by the Taylor construction
\citep[Tags 07J7 and 07JH]{Stacks}. Indeed one evaluates
by lifting \(t\) locally. For lifts differing by \(\xi\)
the transition uses the iterated connection operators
times \(\xi^{[j]}\), a finite sum at each level.
In particular the crystal is locally free, and a
horizontal section gives compatible sections for every
lift. On the open set where \(t\) is invertible use
\begin{equation}\label{tgr:eq-tail}
 z=1,\qquad
 u=\sum_{j\ge0}a_j t^{-2j-1},\qquad
 a_j=(-1)^j\pi^{1-j}\prod_{i=1}^{j}(2i-1).
\end{equation}
Read the coefficient formula first in the fraction field
of \(R\). Among the first \(j\) odd numbers exactly
\(\lfloor(j+1)/3\rfloor\) are divisible by three,
and at least \(\lfloor j/9\rfloor\) by nine. Thus
\[
 v_\pi(a_j)\ \ge\
 1-j+3\lfloor(j+1)/3\rfloor+3\lfloor j/9\rfloor
 \ \ge\ 3\lfloor j/9\rfloor .
\]
All coefficients are integral and vanish eventually
modulo every \(3^n\). The lifts of \(t\) on this open
set are units. Consequently \eqref{tgr:eq-tail} is a
well-defined section on the completed Laurent polynomial
lift. The constant term in the first component of
\eqref{tgr:eq-connection} vanishes by \(a_0=\pi\).
All remaining terms cancel by
\(\pi a_{j+1}=-(2j+1)a_j\). Hence we have a map of
crystals on the open set.

Pull back along \(S\to\mathbf A^1_{\mathbf F_3}\).
An extension would give a section on the trivial test
\(S\hookrightarrow S\). In the coordinate of \(1\) its
restriction to the generic point already contains
\(-t^{-3}\) modulo three since \(a_1=-1\).
No other term has this exponent, and no element of
\(k[[t]]\) has such a term. This excludes the extension.
\end{proof}

The proof uses only the Taylor condition for crystals.
It imposes no convergence condition up to radius one.
For crystals the Frobenius equation in
\eqref{tgr:eq-two} cannot be dropped.

\section{How far can a derivative lower the Hodge filtration?}
\label{gmp:sec}

The heading on scan~219 of cote~93 is \emph{The canonical
Gauss--Manin connection}. The abbreviation before the
numeral \(2\) is uncertain. Neither this numeral nor
the difficult word after \emph{style} on the cover at
scan~214 establishes a date or pagination
\citep[SA03-1072]{IVDossier93}. Scan~220 opens with an
unfinished arrow involving the direct image of the complex
of forms. Neither the degree nor the target is secure.
The list that follows asks for compatibility as \(S,T,E\)
vary, for truncated de Rham complexes and transversality,
then for stratified variants in characteristic zero and
crystalline variants in arbitrary characteristic
\citep[scans~219--220]{GrothCote93}
\citep[outline and title sheets]{IVKSix112}
\citep[SA04-276 and CL-SA03-1068]{IVDossier93}.
Here is how to read that list in terms of the two
filtrations already used in this chapter.

\paragraph{One base factor.}\label{gmp:par-factor}
Resume the situation of \S\ref{gml:sub-two}, assuming in
addition that \(S/T\) is smooth. Thus \(L\) is the relative
de Rham complex with coefficients in \(E\), \(B\) the
complex over \(T\), and \(F\) counts factors pulled back
from \(S\). The sequence
\[
 0\longrightarrow (f^{-1}\Omega^1_{S/T}\otimes_{f^{-1}\mathcal O_S} L)[-1]
   \longrightarrow B/F^2\longrightarrow L\longrightarrow0
\]
uses the identification in \eqref{gml:eq-graded}, with the
base differential written first. The differential on the
left differentiates relatively, with the shift sign.
The boundary on applying \(\mathbf R f_*\) induces
\(\nabla:M^n\to\Omega^1_{S/T}\otimes M^n\)
by Proposition~\ref{gml:prop-two}. The sequence is natural
for horizontal coefficient maps. Pullback of forms respects
the sequence for a commutative diagram of towers. The
boundary therefore commutes with the resulting pullbacks,
using the maps on base differentials. An identification of
the new cohomology with the pullback of the old one requires
a base-change comparison. For a tower with a further base
see Theorem~\ref{gml:thm-below}.

\paragraph{One relative degree.}\label{gmp:par-cut}
The Hodge filtration \(F_H^iM^n\) is instead the image on
cohomology of the subcomplex \(L^{\geq i}\) obtained by
discarding the terms below \(i\), with the term in degree
\(i\) unchanged
\citep[Definition~50.7.1, for trivial coefficients]{Stacks}.
Cut the preceding short exact sequence at degree \(i\)
in all three columns. Its left term is now
\[
         (f^{-1}\Omega^1_{S/T}\otimes_{f^{-1}\mathcal O_S} L^{\geq i-1})[-1].
\]
The two boundaries commute with inclusion of the truncated
sequence into the full one. Since \(\Omega^1_{S/T}\)
is locally free, tensoring by it preserves images. Hence
\begin{equation}\label{gmp:eq-griff}
  \nabla F_H^i M^n\subset
      \Omega^1_{S/T}\otimes F_H^{i-1} M^n .
\end{equation}
This is Griffiths transversality
\citep[Theorem~3.5, (3.5.2), pp.~186--187]{ConnKatz1970}.
Containment requires no degeneration. The arrow from grade
\(i\) to grade \(i-1\) is linear by Leibniz, since the
derivative of a scalar contributes in \(F_H^i\).
In \eqref{gml:eq-lift} only contraction by the difference
of lifts lowers degree. This gives the Kodaira--Spencer
action \citep[(3.4.11)--(3.4.12)]{ConnKatz1970}.
Each grade is a subquotient of the corresponding Hodge term.
Degeneration at \(E_1\) identifies it with that whole term.
On the Legendre family the lower left entry in
\eqref{gml:eq-legendre} shows that the Hodge line itself
is not preserved. The sheet also names Deligne,
without specifying a separate statement
or identifying a filtration for it.

\paragraph{Which infinitesimal comparison?}\label{gmp:par-crys}
In smooth coordinates in characteristic zero over a field,
Taylor transport for a flat connection is defined to every
order. For coordinate differences \(h\) its coefficients
are the commuting iterated covariant derivatives divided
by the multi-index factorials. The Leibniz rule gives
compatibility with the Taylor expansion of functions and
the binomial identity gives the cocycle for two successive
increments. The first derivatives recover the connection.
The corresponding site and its iterated diagonals occur in
\S\ref{isp:sec}. In positive characteristic a functorial
ordinary stratification on de Rham cohomology already runs
into Grothendieck's elliptic example
\citep[\S3.5, p.~330]{IVCrystals99}.
The square in \eqref{hwl:eq-square} vanishes at a
supersingular point while remaining nonzero on a suitable
thickening. The two specializations in
Theorem~\ref{hwl:thm-point} show precisely how this
contradicts transport.

For a concrete crystalline comparison take a divided power
ring \((R,I,\gamma)\) with \(p\) nilpotent, a smooth
\(R\)-algebra \(P\) and a quotient \(C\) of \(P/IP\).
Complete the divided power envelope of
\(\ker(P\to C)\), compatible with \(\gamma\), \(p\)-adically.
A crystal in quasi-coherent modules on
\(\operatorname{Spec}C/\operatorname{Spec}R\) gives a
module with connection on this envelope as in
\S\ref{pco:par-mixed}. Its completed de Rham complex
using divided power differentials computes the crystalline
cohomology
\citep[Proposition~60.21.3 and Lemma~60.21.4]{Stacks}.
When \(C=P/IP\), smoothness gives flatness and the base
divided powers extend to \(IP\). The envelope is then
\(P\) itself and the relative differentials are the
ordinary ones \citep[Lemma~23.4.2 and Remark~60.24.11]{Stacks}.
This illustrates the crystalline item of
the list within the affine comparison theorem. The
unfinished arrow and the full range of compatibilities
on scan~220 remain unspecified
\citep[P2\_25]{IVSAthree116}
\citep[C-SA04-654]{IVSAfour116}.

\paragraph{Returning to periods.}\label{gmp:par-end}
The next physical scan, 221, begins in mid-argument with
a quotient by a subgroup of sections. For the reading
by logarithmic differentiation and its restriction on
the group see p.~\pageref{rpe:par-log} and
the reading by Claude Opus~5.5. For the marginal question on
characteristic zero see \S\ref{pfj:sub-closed}.
The analytic problem of varying endpoints begins in
\S\ref{rpe:sec-test}. It supplies an application of the
derivative, without having to reconstruct the missing arrow.

\section{An interlude on loop spaces and the first Postnikov class}
\label{lps:sec}

Between two sheets of formulas for charts there is a question
about loop spaces \citep[cote~93, scan~83, sheet~82]{GrothCote93}.
It can be read independently of the rest of the chapter.
The bottom diagram specifies \(X=\Omega Y\), the space of
based loops in \(Y\), although the first letter at the top
is doubtful. Put \(A=\pi_1X,\ B=\pi_2X\). The question mark
over the equality to zero follows the whole expression
\[
           k_1\in H^3(A;B).
\]
Does this class vanish? Does even the group vanish?
The reading of sheet~82 by Claude Opus~5.5 takes the first
question. For both readings compare
\citet[K93-09, U06 and Q83]{IVK93},
\citet[EC48--EC54]{IVPro93} and
\citet[CL-SA03-1284, MP-SA03-202]{IVDossier93}.

Work with based spaces of CW type and assume \(X\) connected.
A connected loop space is simple. Indeed the multiplication
makes the two products on based loops agree and commute.
Multiplying a based sphere by a moving point on a loop
transports it around that loop back to itself, so the action
on higher homotopy is trivial. Thus \(A\) is abelian and the
coefficients \(B\) are constant. The class \(k_1\), also
written \(k^3(X)\), is the map
\[
 K(A,1)\longrightarrow K(B,3)
\]
whose homotopy fiber is the second Postnikov section \(P_2X\).
It measures whether this stage splits as a product.
One delooping does not force the class to vanish.
Two suffice. No number of deloopings forces the group to vanish.

\paragraph{Reading the arrows upwards.}\label{lps:par-up}
Read \(K(A,2)\) in the middle diagram, as in the row above.
The arrow from \(S^1\wedge K(A,1)\) is evaluation,
adjoint to \(K(A,1)\simeq\Omega K(A,2)\).
Precompose with it and use the suspension isomorphism.
This gives the right-hand arrow in
\begin{equation}\label{lps:eq-susp}
 H^5(K(A,3);B)\xrightarrow{\ \sigma^*\ }
 H^4(K(A,2);B)\xrightarrow{\ \sigma^*\ }
 H^3(K(A,1);B).
\end{equation}
Equivalently one loops a representing map. Take \(Y\)
simply connected, passing to the universal cover if necessary.
Then \(P_3Y\) is the homotopy fiber of a map
\(k'_1:K(A,2)\to K(B,4)\). This gives a reading of
\(Y'\) above the middle arrow. Looping the fiber sequence
gives \(P_2X\) since the homotopy groups shift by one.
Hence \(k_1=\sigma^* k'_1\). The next row has the same
explanation if \(X\simeq\Omega^2 Z\), using the
\(2\)-connected cover of \(Z\). Each further compatible
delooping supplies another row of the indicated form
\(H^{5+r}(K(A,3+r);B)\), with \(r\) our notation.

The decisive theorem is that the \emph{composite} in
\eqref{lps:eq-susp} is zero for all abelian \(A,B\)
\citep[Lemma~7.4, Proposition~7.5 and Theorem~7.6,
pp.~48--49]{IVArlettaz121}. In Arlettaz's proof the
degree-five group is \(\operatorname{Hom}(A/2A,B)\).
The operation for the identity with target \(A/2A\)
is the second Steenrod square after reduction, and the
other operations follow by change of coefficients.
Twice desuspended it acts on degree one, where instability
kills it. This proves the double loop assertion of
\citet{IVArlettazFirst121}. For the algebraic proof see
\citet[Theorem~5.8]{IVBC121}.

Consequently, for a connected double loop space,
\[
 P_2X\simeq K(A,1)\times K(B,2),\qquad
 H_2(X;\mathbf Z)\simeq \bigwedge\nolimits^2 A\oplus B .
\]
Indeed \(X\to P_2X\) induces an isomorphism on \(H_2\).
Use the product formula, \(H_2(A;\mathbf Z)=\bigwedge^2 A\)
and Hurewicz on the second factor
\citep[Corollary~7.7]{IVArlettaz121}.
This says nothing about splitting the higher stages.

\paragraph{One delooping with a nonzero class.}\label{lps:par-one}
Write \(C_m=\mathbf Z/m\mathbf Z\).
The example in \citet[EC52]{IVPro93} is precisely the
construction of \citet{IVMuro121} in answer to a question
on homotopy \(2\)-types which are \(H\)-spaces.
We give both the realization and the cocycle calculation,
since the latter alone does not exhibit a delooping.
Compare \citet[part~a, C-SA04-83]{IVSAfour116}
and \citet[P93-19]{IVDossier93}.

Use the equivalence of \citet[(4.1)--(4.7), pp.~8--10]{IVBC121}.
A reduced quadratic module represents a simply connected
\(3\)-type. Its associated crossed module represents the
\(2\)-type of the loop space. In Muro's example the data are
\[
 M=\mathbf Z,\quad L=\mathbf Z\oplus C_4,\qquad
 \partial(m,b)=2m,\quad w(x,y)=(0,xy\bmod 4)
 \quad(x,y\in M).
\]
Here \(w\) is bilinear. The two groups are abelian,
\(\partial w=0\),
\(w(2m,x)+w(x,2m)=(0,4mx)=0\), and
\(w(2m,2n)=(0,4mn)=0\). These are the commutator
and compatibility conditions of (4.1). The action in
(4.2) is
\[
 (m,b)^x=(m,b)+w(2m,x)=(m,b+2mx).
\]
Thus \(\operatorname{coker}\partial=C_2\) acts trivially on
\(\ker\partial=C_4\).

Represent the elements of \(C_2\) by \(s(0)=0,\ s(1)=1\).
To compare the product of two representatives with the
representative of the product, choose \(t(x,y)\) with
\[
 \partial t(x,y)=s(x)+s(y)-s(x+y).
\]
Only \(t(1,1)=(1,0)\) need be nonzero. This is the sign of
the defect corresponding to Muro's chosen lift. With the
opposite sign displayed in the answer one takes \((-1,0)\)
instead. The final value in \(C_4\) is unchanged.

The two ways of combining three representatives give the
obstruction on the boundary of a tetrahedron. Combining the
first two requires transporting their comparison past the
third, hence the action in
\begin{equation}\label{lps:eq-cocycle}
 t(x,y)^{s(z)}+t(x+y,z)-t(x,y+z)-t(y,z).
\end{equation}
This is the crossed-module representative of \(k_1\)
\citep[final calculation]{IVMuro121}. Its boundary under
\(\partial\) cancels. Changing the lifts by a kernel-valued
cochain changes the expression by a coboundary.
At \((1,1,1)\) we get \((1,2)-(1,0)=(0,2)\).

For trivial coefficients \(B\), a normalized three-cochain
on \(C_2\) has just this one possible nonzero value \(b\).
Its differential on four ones is \(2b\), while every
coboundary of a normalized two-cochain
has value zero on three ones. Thus \(H^3(C_2;B)=B[2]\),
and \(2\in C_4\) gives a nonzero class.
For the other reading of the question take instead
\(X=K(C_2,1)\times K(C_2,2)\)
\citep[EC49]{IVPro93}. Raising both indices gives
arbitrarily many compatible deloopings. Its class vanishes
but \(H^3(C_2;C_2)=C_2\). The program
\path{verify_loop_class.py} checks both cochain calculations.

\paragraph{Can the splitting be chosen naturally?}\label{lps:par-natural}
This further question comes from \citet[EC54]{IVPro93}.
Already on finite wedges of three-spheres there is no natural
splitting of \(Z\mapsto P_2\Omega^2 Z\) in the pointed
homotopy category. By \citet[Lemma~1.3, (1.4),
Theorem~1.9 and \S7]{IVBC121}, the obstruction on these
wedges is the class of the following extension of functors
of the free abelian group \(A=H_3(Z;\mathbf Z)\),
\[
 0\longrightarrow A/2A \xrightarrow{\ \bar a\mapsto[a\otimes a]\ }
 \frac{A\otimes A}{\langle x\otimes y+y\otimes x\rangle}
 \longrightarrow \bigwedge\nolimits^2 A\longrightarrow 0 .
\]
The right term is free, so every individual sequence
splits. A natural retraction to the left term would send \([e_1\otimes e_2]\)
for \(A=\mathbf Z^2\) to zero by the two coordinate
projections. Folding the two generators onto \(1\in\mathbf Z\)
would then send \([1\otimes1]\) to zero, contradicting
the retraction property. This is where the choice in
the product description matters.

\section{Two fragments of analysis on reused sheets}
\label{ban:sec}

The two pairs of typescript pages in this section can be
read independently. The English pair ends in the middle of
an application to vector measures. The French exercises
concern Banach algebras and entire functions. In each pair
the second page in the argument precedes the first in the
archive. Neither pair supplies a step in the crystalline
arguments on the neighboring sheets.

\subsection{When does weak convergence of the operators suffice?}
\label{ban:sub-op}

Read page~5 on scan~34 before page~6 on scan~32
\citep[cote~93]{GrothCote93}. The text begins in part (iii)
of a theorem. Its starting hypotheses and the lemma it
invokes are missing. Here is the argument with its inputs
made explicit \citep[A01--A04]{IVPro93a}
\citep[CL-SA03-637--639 and P93-03]{IVDossier93}.

Let \(T\) be a semigroup of bounded operators on a Banach
space \(Y\). Suppose each orbit has compact closure
\(\mathcal O(y)\) in the weak topology. The weak operator
closure \(S\) of \(T\) is compact.
Indeed \(M=\sup_{t\in T}\|t\|<\infty\) by uniform boundedness.
In the product of the \(\mathcal O(y)\), pointwise weak limits
are linear and still bounded by \(M\), by testing against
linear functionals. Evaluation at \(y\) therefore gives
\(Sy=\mathcal O(y)\). Separate continuity of multiplication
makes \(S\) a semigroup.

The missing lemma is used to get a weak operator limit
\(\theta\) which is a zero of \(S\), that is,
\(s\theta=\theta s=\theta\) for all \(s\in S\).
Assume this conclusion. Then \(\theta^2=\theta\) and its
image consists of fixed vectors. Conversely any fixed
vector is fixed by \(\theta\) by passage to the limit.
The only fixed vector in \(\mathcal O(y)\) is
\(\theta y\), since a fixed \(sy\) equals
\(\theta sy=\theta y\). Thus the decomposition on page~5 is
\[
  Y=Y^T\oplus\ker\theta,\qquad
  \ker\theta=\{y:0\in\mathcal O(y)\}.
\]

The upgrade to norm convergence on each vector uses an
additional feature of the direction on \(T\). For any
finite list \(t_i\), the argument needs \(tt_i=t\) for
all \(i\) eventually. With this condition, choose a convex
combination \(v=\sum_i\alpha_i t_i y\) with
\(\|\theta y-v\|<\varepsilon/(M+1)\). Such a choice follows
by separation of a point from a closed convex set.
The equality sign inside the norm on page~6 must be read
as subtraction for this estimate. Now \(tv=ty\) eventually,
so \(\|\theta y-ty\|\le M\|\theta y-v\|<\varepsilon\).

The application names operators \(t_\pi\) indexed by
partitions and a space written \(\mathrm{sba}(\mathcal A,X)\).
It proposes a decomposition into countably additive and
purely finitely additive parts. The promised definition
and Proposition~1 on weak compactness are absent. The
identification of those two parts with the image and
kernel is therefore left open here. The title of
\citet{IVHuff122} makes that paper a possible source,
as suggested by \citet[A01]{IVPro93a}. The identification
of the typescript itself remains uncertain
\citep[MP-SA03-96]{IVDossier93}.

\subsection{Resolvents at a point and at infinity}
\label{ban:sub-res}

The cancelled exercises are on typescript pages 35 and~36,
numbers 393 and 395, on scans~52 and~50 respectively
\citep[cote~93]{GrothCote93}. Exercise 22(b) runs across
the break. For the published counterparts see
\citet[I, \S2, exercises~21--24, pp.~90--92]{IVBour122}.
The comparisons below with that printing follow
\citet[SA03-1209--1211, CL-SA03-1220--1239 and
MP-SA03-209]{IVDossier93}. They do not date the typescript.

In exercise~21 the family \(R\) on an open set in
\(\mathbf C\), with values in a complex Banach algebra,
satisfies the pseudo-resolvent identity
\[
 R(\lambda)-R(\mu)=(\mu-\lambda)R(\lambda)R(\mu).
\]
Interchanging the arguments gives commutativity of the
values. In the unitization put \(a=R(\mu)\).
Then \(R(\lambda)(1+(\lambda-\mu)a)=a\), so
\begin{equation}\label{ban:eq-series}
 R(\lambda)=\sum_{n\ge0}(\mu-\lambda)^n a^{n+1}
 \qquad\text{if }|\lambda-\mu|\,\|a\|<1 .
\end{equation}
The norm at the center is important. With \(R(\lambda)=1/\lambda\),
\(\mu=1\) and \(\lambda=3\), the test using \(\|R(\lambda)\|\)
in (a) gives \(2/3<1\), but the terms of the series are
\((-2)^n\) \citep[BT45--BT50]{IVPro93}. Translating the
variable gives the same test for \(1/(\lambda-1)\) with
center \(0\) and evaluation at \(-2\).
In particular \(R\) is holomorphic, with
\(R^{(n)}(\mu)=(-1)^n n!a^{n+1}\). Conversely, for any
\(a\), the expression \(a(1+(\lambda-\mu)a)^{-1}\)
satisfies the identity throughout its domain, by subtraction.
In a unital algebra, if one value \(a\) is invertible,
multiplication by \(a^{-1}\) in the identity gives
\(R(\lambda)=(\lambda 1-x)^{-1}\) everywhere on the given
open set, with \(x=\mu1-a^{-1}\). This also proves the
necessity of an invertible value on a nonempty domain.

What if no value is invertible? Suppose \(R\) is holomorphic
at infinity and write
\(R(\mu)=z+j/\mu+x/\mu^2+\cdots\).
Comparing the coefficients of \(\mu,1,\mu^{-1}\) for fixed
\(\lambda\) gives
\[
 R(\lambda)z=0,\qquad R(\lambda)-z=R(\lambda)j,\qquad
 R(\lambda)(\lambda j-x)=j .
\]
All these coefficients commute with every value by uniqueness
of the expansion, hence with each other. Expanding in \(\lambda\)
now gives \(z^2=zj=zx=0,\ j^2=j,\ jx=x\).
Thus the remaining part is an ordinary resolvent in the
corner with identity \(j\),
\[
 R(\lambda)=z+(\lambda j-x)^{-1}_{jAj}.
\]
For \(j=0\) this just means \(R=z\). Conversely, a
constant square-zero summand annihilating the corner on
both sides contributes nothing to the identity.

\subsection{The order of multiplication in factorization}
\label{ban:sub-factor}

Exercise~22 asks for Cohen factorization with control of
the second factor. Compare \citet{IVCohen122} and
\citet[Lemma~8.21, Theorem~8.22 and Corollary~8.24,
pp.~151--154]{IVMarcoux122}. We use the latter proof with
geometric weights. The convolution version of
\citet[Theorem~B, p.~146]{IVCH122} assumes a faithful
representation. Here only a bounded \emph{left} approximate
identity is needed.

Suppose that, for any finite list of elements of \(A\),
one can choose \(u\in A\) with \(\|u\|<C\), \(C>1\), making
\(uw-w\) arbitrarily small for all \(w\) on the list.
Take the unitization with the sum norm. For \(0\le\gamma\le1/(4C)\)
we have \(\|\gamma(u-1)\|<1/2\), so
\[
 v=(1+\gamma(u-1))^{-1},\qquad
 \|v\|\le 2,\qquad vw-w=\gamma v(w-uw).
\]
The target on scan~52 is \(vw-w\) in this notation.
The alternative \(vw-u\) in earlier readings fails even
for \(\gamma=0,\ u=1,\ w=0\) in the scalar algebra
\citep[K93-07, M52]{IVKSeven122} \citep[BT51--BT52]{IVPro93}.
The estimate uses the former reading.

Fix \(z\in A\), \(\delta>0\), set \(\gamma=1/(4C)\),
\(q=1-\gamma\), and start with \(x_0=1\).
We choose \(u_k\) so that
\begin{equation}\label{ban:eq-weights}
 x_n=q^n1+\sum_{k=1}^n\gamma q^{k-1}u_k,\qquad
 y_n=x_n^{-1}z,\qquad
 \|y_n-y_{n-1}\|<2^{-n}\delta \quad(n\ge1).
\end{equation}
The finite sum on scan~50 has \(q^k\). Setting every
\(u_k=1\) gives limit \(q\) instead of \(1\).
The exponent in \eqref{ban:eq-weights} agrees with the
infinite sum and the published exercise
\citep[BT28--BT29 and BT53]{IVPro93}
\citep[CL-SA03-1230--1231]{IVDossier93}.

For the induction put \(b=x_{n-1}\), \(\beta=q^{n-1}\).
Then \(b^{-1}=\beta^{-1}1+r\) with \(r\in A\), by passage
to the scalar quotient. For \(h=\gamma\beta(u-1)\),
\[
 b+h=(1+hb^{-1})b,\qquad
 hb^{-1}=\gamma(u-1)+\gamma\beta(ur-r).
\]
Choose \(u=u_n\) approximating on the left both \(r\)
and \(b^{-1}z\). The first condition gives
\(\|hb^{-1}\|<1/2\), since \(\gamma(C+1)<1/2\).
Hence \(b+h=x_n\) is invertible with
\(\|x_n^{-1}\|\le2\|b^{-1}\|\).
The second makes \(-x_n^{-1}hb^{-1}z=y_n-y_{n-1}\)
as small as required. This order of factors permits both
estimates from left approximation alone.

The geometric majorant gives \(x_n\to x\in A\), and the
summable errors give \(y_n\to y\) with \(\|y-z\|<\delta\).
Each \(y_n\) lies in \(\overline{Az}\), since \(z\) does.
Taking limits gives \(xy=z\) and \(y\in\overline{Az}\).

\subsection{Polynomial growth through the exceptional directions}
\label{ban:sub-entire}

Exercise~23 allows the estimate to degenerate on individual
rays. Let \(f(\zeta)=\sum_{n\ge0}a_n\zeta^n\) be entire with
values in a complex Banach space, and put
\(p(\theta)=\sum_{j=k}^m c_j e^{ij\theta}\), \(c_k\ne0\).
For \(N\ge0\), uniform convergence on each circle gives
\begin{equation}\label{ban:eq-fourier}
 \frac{1}{2\pi r^N}\int_0^{2\pi} p(\theta)f(re^{i\theta})
     e^{-i(k+N)\theta}\,d\theta
 =\sum_{j=k}^{\min(m,k+N)} c_j a_{N+k-j}r^{k-j}
 \longrightarrow c_k a_N .
\end{equation}
Without the normalization the limit acquires the factor
\(2\pi\) \citep[BT30--BT33]{IVPro93}.
If \(\sup_\theta |p(\theta)|\,\|f(re^{i\theta})\|=O(r^\alpha)\),
then \(a_N=0\) for \(N>\alpha\). With \(o(r^\alpha)\) we
also get zero for \(N=\alpha\) when \(\alpha\) is a
nonnegative integer. The supremum specifies the uniformity
needed here. A separate limit on each ray by itself does
not justify passage through this integral.

In (c) the transcription has the given quasinilpotent
\(x\) in the inverse. In a unital Banach algebra,
\(f(\lambda)=(1-\lambda x)^{-1}\) is entire, since
\(\lim\|x^j\|^{1/j}=0\), and its coefficients are \(x^j\).
For \(n>0\), taking \(p(\theta)=\cos^n\theta\) shows that the
uniform little-oh bound of order \(n\) forces \(x^n=0\).

\paragraph{The two sides of the circle.}\label{ban:par-pole}
Exercise~24(a) takes \(F(\zeta)\) entire in \(1/(\zeta-1)\).
Write \(a_n,b_n\) for the coefficients of its expansions in
\(\zeta\) inside the unit circle and in \(1/\zeta\) outside.
For \(\alpha>0\), the strict conclusion
\[
  \deg_{1/(\zeta-1)} F < \alpha+1
\]
holds if \(\|a_n\|,\|b_n\|=o(n^\alpha)\).
The transcription reads \(o\) twice. The marks on the sheet
are less clear. For the same reading in print see
\citet[CL-SA03-1237]{IVDossier93}.
With \(O(n)\), the function \((\zeta-1)^{-2}\) would have
degree two, with coefficients \(n+1\) inside and \(n-1\)
for \(n\ge2\) outside \citep[BT34--BT37]{IVPro93}.

Here is the argument. Write \(\rho=\min(|\zeta|,|\zeta|^{-1})\).
As \(\rho\uparrow1\) we have uniformly
\[
 \|F(\zeta)\|=o((1-\rho)^{-\alpha-1}).
\]
Indeed, split off finitely many terms and bound the tail by
\(\varepsilon\sum_{n\ge1}n^\alpha\rho^n\).
The sum is \(O((1-\rho)^{-\alpha-1})\) by comparison
with the integral of \((s+1)^\alpha e^{-(1-\rho)s}\)
on \(s\ge0\).

Put \(\zeta=(w-1/2)/(w+1/2)\),
\(w=Re^{i\theta}\), and \(a=|w+1/2|,\ b=|w-1/2|\).
Then \(1/(\zeta-1)=-w-1/2\), so the transformed function
\(Y(w)\) is entire. The identity \(a^2-b^2=2R\cos\theta\)
gives, off the imaginary axis and for \(R\ge1\),
\[
 \frac{1}{1-\rho}
  =\frac{\max(a,b)(a+b)}{2R|\cos\theta|}
  \le \frac{9R}{4|\cos\theta|}.
\]
The absolute value matters on the exterior side, where
\(\cos\theta<0\). Since \(\rho\to1\) uniformly as \(R\to\infty\),
for any integer \(m\ge\alpha+1\) we obtain
\[
 \sup_\theta|\cos^m\theta|\,\|Y(Re^{i\theta})\|
     =o(R^{\alpha+1}).
\]
On the imaginary axis the weight vanishes.
Apply \eqref{ban:eq-fourier} with that weight to get the
strict degree bound. Scan~50 breaks off at the instruction
to show something about \(Y\). The deduction gives a way
to finish the exercise without supplying the missing words
\citep[C-SA04-39, 41 and P93-03]{IVDossier93}.

\section{A pointed cubic and the local parameter on the moduli line}
\label{wfr:sec}

At an elliptic curve with extra automorphisms, how much of a
deformation does \(j\) see? Scan~18 of cote~93 gives orders
\(6\) and \(12\) in characteristics three and two. The geometric
automorphism groups on scan~19 have orders \(12\) and \(24\).
Inversion lifts to every deformation. Dividing out by
this involution gives the two orders on scan~18. We will
compute the quotient in \S\ref{wfr:sub-disc}, including
the action in the two wild cases. For the invariant
differential in \S\ref{hwl:sec-family} start with
\S\ref{wfr:sub-cubic}. For the integral ring and what
changes on reduction go to \S\ref{wfr:sub-ring}.

\paragraph{Reading the sheets.}\label{wfr:par-sheets}
The nineteen typed pages on scans~3, 5--17, 19--20,
22 and 24--25 are a copy of Deligne's formulary after
Tate \citep{IVDel68F133}. The IH\'ES catalogue dates
its copy to 1968. The Montpellier margin points to
\citet{IVDel75F133} and to the preceding article of
\citet{IVTate75F133}, especially pp.~33--39.
The rubric attributing corrections to Grothendieck
contains a question mark. It does not identify every
hand or date the copy \citep[scan~3]{GrothCote93},
the reading by Claude Opus~5.5, \citep[E01]{IVPro93a}.
Four handwritten leaves interrupt the typescript.
Scan~4 collects the formulas used in \S\ref{hwl:sec-family}.
Read the membership in spaces of sections there also for
\(c_6\) and \(\Delta\). Scan~18 poses the local question,
scan~21 starts a corollary, and scan~23 identifies the
small-prime Hasse invariants. The orientation papers
begin at scan~27, in \S\ref{ows:sec}.
Compare \citep[scans~3--16]{IVKTen132},
\citep[scans~17--31]{IVKEleven133} and
\citep[D18-2001, 2006, 2009, SA03-601--602]{IVDossier93}.

\subsection{From a section to a cubic}\label{wfr:sub-cubic}

Deligne's families \(p:E\to S\) are proper, flat and
finitely presented, with geometrically integral fibers of
arithmetic genus one and a section \(e\) in the smooth
locus. Thus a singular fiber is allowed. All isomorphisms
preserve \(e\). Two requests for references stand beside
the duality argument on scan~5 \citep[E02--E04]{IVPro93a},
\citep[MP-SA03-91, CL-SA03-601--603]{IVDossier93}.
Here is a proof which gets the embedding before invoking
relative duality.

\begin{proposition}[Deligne after Tate, \S1]\label{wfr:prop-cubic}
Put \(\omega=e^*\Omega^1_{E/S}\). For \(n>0\),
\(V_n=p_*\mathcal O_E(ne)\) is locally free
of rank \(n\) and commutes with arbitrary base change.
Moreover \(R^ip_*\mathcal O_E(ne)=0\) for \(i>0\).
The system \(V_3\) embeds \(E\) as a relative plane cubic.
The relative dualizing line is \(p^*\omega\), and
\(R^1p_*\mathcal O_E=\omega^\vee\).
\end{proposition}

\begin{proof}
The section is a relative Cartier divisor with conormal
\(\omega\). On a geometric fiber a nonconstant function
with at most a simple pole at \(e\) would give a finite
map of degree one to the normal curve \(\mathbf P^1\),
hence an isomorphism, contrary to the genus. The Euler
characteristic increases by one at each addition of \(e\).
Thus \(h^0(\mathcal O(e))=1\) and \(h^1(\mathcal O(e))=0\).
The exact sequences for successive poles now give the
fiber assertions.

Over any base the derived images are perfect and commute
with derived base change
\citep[Tag 0A1G, Lemma~36.30.1]{Stacks}.
Indeed take the perfect factor to be the indicated line
bundle and the flat factor to be \(\mathcal O_E\).
Locally split off unit entries of the differential in
a finite free representative at a point. Only degree
zero of rank \(n\) remains, by the fiber calculation.
The unit gives \(\mathcal O_S\simeq V_1\) and factors
through \(V_0\subset V_1\). The pole sequence first gives
\(R^1p_*\mathcal O_E\simeq\omega^{-1}\), then
\begin{equation}\label{wfr:eq-poles}
 0\longrightarrow V_{n-1}\longrightarrow V_n
 \longrightarrow\omega^{-n}\longrightarrow0
 \qquad(n\ge2).
\end{equation}
This explains the missing degree one in (1.1) of the
formulary, including over a nonreduced base.

Locally choose a frame \(\pi\) of \(\omega\) and functions
\(x,y\) with leading terms \(\pi^{-2},-\pi^{-3}\) in
\eqref{wfr:eq-poles}. In \(V_3\) the section \(1\) generates
away from \(e\), and \(y\) generates at \(e\).
In \(V_6\) the two sections \(y^2,x^3\) have equal leading
terms, while \(1,x,y,x^2,xy\) form a basis of \(V_5\).
Their unique relation with \(y^2-x^3\) gives
\begin{equation}\label{wfr:eq-long}
 F(x,y)=y^2+a_1xy+a_3y-x^3-a_2x^2-a_4x-a_6=0.
\end{equation}
The projective cubic \(C\) so obtained has one point at
infinity \([0:1:0]\), smooth with tangent meeting it
triply. This also proves geometric integrality, since
every component of positive degree meets the line at
infinity. The equation gives a flat family, as is seen
on the homogeneous ring by division by the term \(X^3\)
with unit coefficient, treating \(Y,Z\) as parameters.
Conversely any such equation defines a family as above.

On each geometric fiber the map \(E\to C\) is nonconstant
and finite. Its degree is one since the inverse image of
the hyperplane at infinity has degree three. Both curves
have arithmetic genus one
\citep[Tags 02LS and 0BYD]{Stacks}.
The cokernel of the inclusion of structure sheaves into
the finite direct image has length zero by Euler
characteristics. Thus the fiber map is an isomorphism.
Over \(S\) the map is proper with finite fibers, hence
finite. The cokernel again vanishes by Nakayama. The
kernel vanishes by the same argument using flatness of
the target module \(p'\!_*\mathcal O_E\) over \(S\),
where \(p':E\to C\) is the finite map. Here the kernel
is of finite type since the closed immersion is finitely
presented.

The fibers are now hypersurfaces, hence Gorenstein.
In cohomological indexing the relative dualizing complex
is \(\omega_{E/S}[1]\), with its line in degree \(-1\)
\citep[Tag 0E6N, Lemmas~109.19.1 and 109.19.3]{Stacks}.
Scan~5 is transcribed with \(R^1p^!\). The reason for
the positive index is unclear. By plane cubic adjunction
our line is trivial above each coordinate neighborhood
of the base. Evaluation along
\(e\) identifies its pushforward with \(\omega\), since
\(p_*\mathcal O_E=\mathcal O_S\). Evaluation on \(E\)
then gives \(p^*\omega\simeq\omega_{E/S}\). Thus the
pushforward commutes with base change, and the projection
formula gives \(R^1p_*\omega_{E/S}\simeq\mathcal O_S\).
\end{proof}

\paragraph{The sign at infinity.}\label{wfr:par-sign}
On the smooth part the adjunction generator is
\(dx/F_y=-dy/F_x\), using whichever denominator is
invertible. At infinity take \(z=-x/y,\ w=-1/y\).
Then \(x=z/w\), and the equation becomes
\[
 G=w-a_1zw-a_3w^2-z^3-a_2z^2w-a_4zw^2-a_6w^3=0.
\]
Since \(G_w(0,0)=1\), \(w=z^3+\cdots\).
The Jacobian determinant of \((x,y)\) with respect to \((z,w)\)
is \(w^{-3}\) and \(G=w^3 F\). Thus the same residue is
\(dz/G_w\), with value \(dz\) at \(e\), exactly \(\pi\)
by the chosen leading terms. This proves the differential
formula even in the small characteristics. At a singular
point the generator belongs to the dualizing line, and
the affine fractions alone need not make sense there.

\subsection{Changes of variables without division}\label{wfr:sub-change}
The filtration gives all changes of the three choices
\citep[(1.2)--(1.8)]{IVDel68F133},
\citep[scans~6--9]{GrothCote93}.
Write
\begin{equation}\label{wfr:eq-change}
 x=u^2X+r,\qquad y=u^3Y+su^2X+t,\qquad \pi'=u\pi,
 \qquad u\in\mathcal O_S^\times .
\end{equation}
Substitute and divide by \(u^6\). The coefficients are
\[
 \begin{aligned}
 ua'_1&=a_1+2s,&u^2a'_2&=a_2-sa_1+3r-s^2,\\
 u^3a'_3&=F_y(r,t),&u^4a'_4&=-F_x(r,t)-sF_y(r,t),\\
 u^6a'_6&=-F(r,t).
 \end{aligned}
\]
For the fourth entry one needs the coefficient of \(X\)
in the substitution, hence a derivative. The transcription
of (1.6) ends this line with \(F(r,t)\) in place of
\(F_x(r,t)\). The expanded numerator is
\(a_4-sa_3+2a_2r-(t+rs)a_1+3r^2-2st\), with ordinary
multiplication at the doubtful stroke after the parenthesis
\citep[E10]{IVPro93a}, \citep[scan~8]{IVKTen132},
\citep[CL-SA03-605 and P93-01]{IVDossier93}.
For an outer change \((U,R,H,K)\) and inner change
\((u,r,s,t)\), substitution gives
\begin{equation}\label{wfr:eq-compose}
 (Uu,\ R+U^2r,\ H+Us,\ K+U^3t+HU^2r).
\end{equation}
In particular the shear on scan~22 uses \(s'\) where
the transcription has \(t'\)
\citep[E23]{IVPro93a}, \citep[scan~22]{IVKEleven133}.

Here are the integral formulas needed to keep track of
translations. In the notation of the formulary put
\[
\begin{aligned}
 b_2&=a_1^2+4a_2,\qquad b_4=a_1a_3+2a_4,\qquad b_6=a_3^2+4a_6,\\
 b_8&=b_2a_6-a_1a_3a_4+a_2a_3^2-a_4^2,\qquad d_6=b_2b_4-18b_6 .
\end{aligned}
\]
Also put \(d_8=b_2^2 b_4-48b_4^2+18b_2b_6\). Then
\begin{equation}\label{wfr:eq-inv}
 \begin{aligned}
 c_4&=b_2^2-24b_4,\qquad
 c_6=-b_2^3+36b_2b_4-216b_6,\\
 \Delta&=-b_2^2 b_8-8b_4^3-27b_6^2+9b_2b_4b_6\\
 &=b_4^3-27b_6^2+b_8(36b_4-b_2^2).
 \end{aligned}
\end{equation}
The last equality uses \(4b_8=b_2b_6-b_4^2\).
Expansion gives \(12d_6=c_6+b_2c_4\),
\(-12d_8=c_4^2+b_2c_6\) and
\(1728\Delta=c_4^3-c_6^2\).

For \(B_i=u^i b'_i\) compare coefficients in
\((2y+a_1x+a_3)^2=4x^3+b_2 x^2+2b_4x+b_6\).
Together with the relation for \(b_8\) this gives
\[
\begin{aligned}
 B_2&=b_2+12r,& B_4&=b_4+rb_2+6r^2,\\
 B_6&=b_6+2rb_4+r^2b_2+4r^3,&
 B_8&=b_8+3rb_6+3r^2b_4+r^3b_2+3r^4.
\end{aligned}
\]
In particular the discriminants in \(r\) of \(B_4,B_6\)
are \(c_4,16\Delta\), respectively.
Substitution in \(c_4,c_6\) cancels every positive power
of \(r\). Thus \(u^i c'_i=c_i\),
\(u^{12}\Delta'=\Delta\), and the identities for \(12d_6\)
and \(-12d_8\) give
\[
  u^6d'_6=d_6+c_4 r,\qquad u^8d'_8=d_8-c_6 r.
\]
Any cancellation of a nonzero integer here takes place
in the universal polynomial ring over \(\mathbf Z\),
before specialization. In particular \(c_i\pi^{\otimes i}\)
and \(\Delta\pi^{\otimes12}\) are intrinsic sections
in every characteristic. Compare the calculations of
Claude Opus 5.5 \citep[SA03-R93-01]{IVOpus99} and
GPT-6 Astra in Pro mode \citep[P93-01]{IVDossier93}.

\subsection{Which models does a differential distinguish?}
\label{wfr:sub-models}

First suppose \(2\) invertible. Completing the square
leaves \(y^2=x^3+a_2x^2+a_4x+a_6\), and for fixed \(\pi\)
only translation in \(x\) remains. The discriminant of
the polynomial on the right is \(\Delta/16\). There
are two useful choices of origin
\citep[Propositions~2.5 and 3.5]{IVDel68F133},
\citep[scans~9--12]{GrothCote93}.

\begin{itemize}
\item If \(3\) is invertible, kill \(a_2\). Then
\(Y=2y,\ X=x\) give the Weierstrass equation
\[
  Y^2=4X^3-g_2X-g_3,\quad
  \pi=dX/Y,\quad g_2=-4a_4=c_4/12,\quad
  g_3=-4a_6=c_6/216 .
\]
Thus \(\Delta=g_2^3-27g_3^2\). Uniqueness glues these
local choices. The moduli scheme with differential is
the whole affine plane in \(g_2,g_3\) over
\(\mathbf Z[1/6]\). Invert \(\Delta\) for the smooth locus.
\item If \(c_4\) is invertible, use \(r=-d_6/c_4\)
to kill \(d_6=8(a_2a_4-9a_6)\). This choice works also
at three. The moduli scheme with differential now has
ring
\[
 \mathbf Z[1/2,a_2,a_4,a_6,(a_2^2-3a_4)^{-1}]
   /(a_2a_4-9a_6).
\]
Here \(c_4=16(a_2^2-3a_4)\), and substituting
\(a_2a_4=9a_6\) in \eqref{wfr:eq-inv} gives
\[
 -c_6=64(a_2^3-27a_6),\qquad
 \Delta=64(-a_2^3a_6-a_4^3+54a_6^2).
\]
In particular
\begin{equation}\label{wfr:eq-recover}
 a_2c_4=-c_6/4,\qquad
 a_4c_4^2=-36\Delta,\qquad a_6c_4^3=c_6\Delta .
\end{equation}
For the last identity one can multiply the first two
and cancel \(9\) before specializing. The universal
ring is torsion-free since \(a_2a_4-9a_6\) is primitive
and irreducible. The punctuation after \(d_6=0\) is
doubtful in one reading \citep[scan~11]{IVKTen132}.
The translation law settles the mathematical question
\citep[D18-2003--2007]{IVDossier93}.
\end{itemize}

\paragraph{Near characteristic two.}\label{wfr:par-two}
Suppose \(2\) nilpotent and \(c_4\) a unit. Then \(a_1\)
is a unit. Allow the frame to change. Taking \(s=0\)
and \(u=a_1\), solve \(F_y(r,t)=F_x(r,t)=0\).
Modulo two the first equation determines \(r\), then the
second determines \(t\), and the Jacobian determinant is
a unit. Successive lifting gives the form
\begin{equation}\label{wfr:eq-two}
 y^2+xy=x^3+a_2x^2+a_6,\qquad \pi=dx/(2y+x).
\end{equation}
Between two such equations the change of variables
requires \(u=1+2s,\ r=-2t,\ t(12t-4a_2-1)=0\).
Thus \(t=r=0\), and
\begin{equation}\label{wfr:eq-twoiso}
 u^2a'_2=a_2-s-s^2,\qquad u^6a'_6=a_6.
\end{equation}
The first equation confirms the exponent \(2\) of \(x\)
in (4.1) on scan~12. On scan~17 the transcription has
\(a_2x\) \citep[E22]{IVPro93a}.
In characteristic two \(c_4=c_6=1,\ \Delta=a_6\).
The involution \(y\mapsto y+x\) fixes \(dx/x\).
Thus even with \(a_6\) a unit a differential does not
rigidify the pointed curve \citep[E11]{IVPro93a}.

\paragraph{The exceptional models.}\label{wfr:par-exceptional}
In characteristic three the completed square has
\(c_4=a_2^2\). If \(a_2=0\), then
\[
 y^2=x^3+a_4x+a_6,\quad \Delta=-a_4^3,\quad
 u^4a'_4=a_4,\quad u^6a'_6=a_6+ra_4+r^3 .
\]
Here \(s=t=0\). In characteristic two \(c_4=a_1^4\).
If \(a_1=0\), translation kills \(a_2\), giving
\[
 y^2+a_3y=x^3+a_4x+a_6,\qquad \Delta=a_3^4 .
\]
Now \(r=s^2\), and
\[
 u^3a'_3=a_3,\quad
 u^4a'_4=a_4+sa_3+s^4,\quad
 u^6a'_6=a_6+s^2a_4+ta_3+s^6+t^2.
\]
Both models have \(c_4=c_6=0\).
The distinction on scan~13 between vanishing and
nilpotence is essential. On the dual numbers take
\(a_2=\epsilon\) at three, or \(a_1=\epsilon\) at two.
Even with \(c_4=0\), no permitted change preserving the
completed square at three can kill this \(a_2\), and
no change at two can kill this \(a_1\)
\citep[E12]{IVPro93a}. For the displayed formulas with
\(a_4^{-1}\) or \(a_3^{-1}\) on scan~13 use the smooth
locus of the parameter space.

\paragraph{Which fibers are singular?}\label{wfr:par-sing}
Over an algebraically closed field the fiber is smooth
if \(\Delta\ne0\), nodal if \(\Delta=0,\ c_4\ne0\),
and cuspidal if both vanish. These are the elliptic,
multiplicative and additive cases of
\citet[Proposition~6.1]{IVDel68F133}.
Away from two, test for a multiple root after completing
the square. With a double root translated to zero the
polynomial is \(x^2(x+a_2)\), so \(c_4=16a_2^2\) detects
the triple root. At two the singular case of
\eqref{wfr:eq-two} has two distinct tangent directions at
the origin. For \(a_1=a_3=0\) in the exceptional model
the singular point \((x_0,y_0)\) satisfies
\(x_0^2=a_4,\ y_0^2=a_6\). It is \((1,1)\) if
\(a_4=a_6=1\). Translation gives \(Y^2=X^3+x_0X^2\),
and adding \(\sqrt{x_0}X\) to \(Y\) gives the cusp
\citep[D18-2008]{IVDossier93}.
Thus on scan~14 it is the curve \(E\) whose smoothness
is tested. The models used on scans~14, 17 and 19--20
are (5.1)--(5.4) on scan~13. Formula (6.2) itself gives
\(j\) \citep[E27]{IVPro93a}.

\subsection{The isomorphism scheme and its two sheets}
\label{wfr:sub-isom}

Exclude additive fibers. Then
\[
                j=[c_4^3:\Delta]\colon S\longrightarrow\mathbf P^1
\]
is defined even at a node. Read \(F\) as \(E'\) in the
comparison on scans~15--16. Isomorphisms below preserve
the point and may change the differential.

\begin{proposition}[Deligne after Tate, Propositions 6.3 and 6.4]
\label{wfr:prop-isom}
The scheme \(\underline{\operatorname{Isom}}_S(E,E')\)
is finite and unramified. It is surjective if the two
maps \(j\) agree. In that case it is finite \'etale of
degree two wherever \(j\) avoids \(0,1728\), including
at infinity.
\end{proposition}
\begin{proof}
Locally the coefficient equations in \S\ref{wfr:sub-change}
represent the functor. They are intrinsic by the pole
filtration. Both \(u\) and its inverse are integral using
\(c_4\) or \(\Delta\) invertible on the appropriate side.
For \(r\) use the formula for \(B_6\) where \(2\) is
invertible and that for \(B_8\) where \(3\) is invertible.
The equations for \(a'_2,a'_6\) now make \(s,t\) integral.
This gives finiteness. Over a geometric point an
infinitesimal pointed automorphism of a smooth elliptic
curve is zero since a vector field vanishing at the origin
is zero. For a nodal cubic consider the normalization. A derivation of the completed node
\(k[[x,y]]/(xy)\) preserves both branch ideals and vanishes
on both branches at the node, by differentiating \(xy=0\).
Thus it lifts on the normalization to a vector field on
\(\mathbf P^1\) vanishing at the two branches and the marked point. It too is zero.
By translation by a given isomorphism this proves the
unramified assertion.

Now suppose \(j=j'\). First let \(2,c_4,c_6\) be units. In the
coordinates of Proposition~3.5 of the formulary
(the reference on scan~16 reads 3.6), put
\[
       \mu=\frac{c_4c'_6}{c_6c'_4}.
\]
Equality of \(j\) implies \((c'_6/c_6)^2=(c'_4/c_4)^3\),
so \(c'_4=\mu^2 c_4,\ c'_6=\mu^3c_6\) and
\(\Delta'=\mu^6\Delta\). By \eqref{wfr:eq-recover}
we get \(a'_{2i}=\mu^i a_{2i}\) for \(i=1,2,3\).
Thus the isomorphism scheme has equation
\(\lambda^2=\mu\), with \(\lambda=u^{-1}\).
Conversely the transformation of \(c_4,c_6\) forces
this equation. This proves the claim on this chart.

On the same locus where \(j\) avoids \(0,1728\), both
\(c_4\) and \(c_6\) are units. When \(2\) is nilpotent,
put both equations into the form \eqref{wfr:eq-two}
and use \eqref{wfr:eq-twoiso}.
The equation
\[
  (1+4a'_2)(s^2+s)=a_2-a'_2
\]
is quadratic with invertible leading coefficient and
derivative. After this change the second coefficients
agree. With \(a_2\) fixed, \(1/j=\Delta/c_4^3\)
is a function of \(a_6\) congruent to \(a_6\) modulo two,
with \(c_4=(1+4a_2)^2\) independent of \(a_6\).
The difference at two arguments is their difference
times a unit congruent to one modulo two. Hence equality
of \(j\) forces the remaining equation for \(a_6\).

These charts suffice even when two is neither zero nor
invertible. Work first over the finite type scheme of
pairs of coefficient tuples with equal \(j\) avoiding
\(0,1728\). The isomorphism algebra is finite. At a
point over two pass to the completed local ring. Modulo
every power of its maximal ideal the calculation gives a
free module of rank two. Lifts of a residue basis give
bases at every level by Nakayama, hence a basis over
the completion. Faithful flatness gives local freeness.
Pull back to the original base to conclude.

At the remaining geometric points with \(6\) invertible,
scale to \(y^2=x^3+1\) at \(j=0\) or \(y^2=x^3-x\) at
\(j=1728\). At three take \(a'_4=-1\) and solve the cubic
for \(r\) to kill \(a'_6\). Scan~17 asks for \(+1\), but
(6.7) on scan~19 has \(-1\). Over the algebraic closure
a scaling with \(u^4=-1\) interchanges them. At two scale
\(a_3\) to one, then solve the quartic for \(s\) and the
quadratic for \(t\) to get \(y^2+y=x^3\). This proves surjectivity.
\end{proof}

\paragraph{A twist.}\label{wfr:par-twist}
In characteristic two the equation becomes
\(s^2+s=a_2-a'_2\), an Artin--Schreier torsor under
the constant group of order two. For instance over
\(\mathbf F_2\) take \(a_6=a'_6=1,\ a_2=0,\ a'_2=1\).
Then \(j=j'=1\) but there is no rational isomorphism.
The two sheets separate over \(\mathbf F_4\).
See \citep[E21]{IVPro93a} and the twisting description
of \citet[VI, after Proposition~1.6]{IVDR133}.

The identity and inversion trivialize the automorphism
scheme on the two-sheeted locus. They are distinct in
each fiber, including at two. Its sections are locally
constant choices of sign. Two disjoint nonempty connected
bases together give four global choices, accounting for
the qualification in the margin at Proposition~6.9(I)
on scan~19 \citep[E20]{IVPro93a},
\citep[CL-SA03-615]{IVDossier93}. With \(6\) invertible
the full group embeds by the action on the differential
as the closed subgroup given by
\((u^4-1)c_4=(u^6-1)c_6=0\).
In particular on \(c_4=0\) one gets \(\mu_6\),
and on \(c_6=0\) one gets \(\mu_4\).

\subsection{The action on the deformation disc}\label{wfr:sub-disc}

We can now return to the box on scan~18. Use marked
deformations of a smooth pointed elliptic curve \(E_0\)
over a perfect field \(k\) of characteristic \(p>0\).
The marking identifies the special fiber with \(E_0\).
The ring of coefficients is \(W(k)\), and a test ring
is local Artinian over it with residue field \(k\).
By \citet[III, Theorem~1.2 and \S1.3]{IVDR133} this
deformation problem is represented formally by a disc.
They reduce in this case to deforming a curve with a
section, with one tangent dimension and no obstruction.
They identify the coarse line by \(j\) in VI, Theorem~1.1
and \S1.3. We spell out the local calculation to address
the question about the group
\citep[scan~18]{GrothCote93}, \citep[E13--E19]{IVPro93a},
\citep[MP-SA03-93, CL-SA03-623--626]{IVDossier93}.

\paragraph{The geometric groups.}\label{wfr:par-group}
At three on \(y^2=x^3-x\) we have
\(u^4=1,\ r^3=r,\ s=t=0\). Thus the group is
\(\mathbf F_3\rtimes\mu_4\), the action being
multiplication by \(u^2\). At two on \(y^2+y=x^3\)
we have
\[
 u^3=1,\qquad s\in\mathbf F_4,\qquad
 r=s^2,\qquad t^2+t=s^3 .
\]
This gives \(24\) elements, with image \(\mu_3\) on the
differential. In the kernel the square has \(s=0\)
and translation \(s^3\) in \(y\), by \eqref{wfr:eq-compose}.
Thus there is just one involution, \(y\mapsto y+1\),
and all six elements with \(s\ne0\) have order four.
Two lifts with distinct nonzero \(s\)'s have commutator
given by \(s_1s_2^2+s_2s_1^2=1\) in the \(y\)-coordinate.
They generate \(Q_8\). The scalings split off a group
of order three permuting the three pairs of elements of
order four cyclically. This gives
\(Q_8\rtimes C_3\), as suggested by the question in the
margin. Compare \citet[Proposition~6.9]{IVDel68F133}
and the checks in \citep[SA03-R93-02]{IVOpus99},
\citep[P93-01]{IVDossier93}.

\begin{proposition}[The completed coarse line]\label{wfr:prop-disc}
Choose a lift \(j_*\in W(k)\) of the invariant of \(E_0\).
In the marked deformation ring \(A\), the functions
invariant under all geometric changes of marking form
\[
                 W(k)[[j-j_*]] .
\]
Here invariance is tested after a finite separable
extension splitting the automorphisms. The geometric
kernel on the disc is exactly \(\{1,[-1]\}\), also
on its special fiber. The orders of the effective
groups at the exceptional points are \(3,2\) in the
tame cases \(j=0,1728\), and \(6,12\) at \(j=0\) in
characteristics three and two respectively.
\end{proposition}

\begin{proof}
After a finite separable extension we can work with the
models above. The action changes the marking and fixes
\(j\). First, inversion lifts on the entire family.
Conversely an element acting trivially identifies the
universal family with its remarking at every finite
order. These isomorphisms are unique by unramifiedness,
and hence give one over the complete ring by the finite
isomorphism scheme. The same argument applies modulo
\(p\). On either disc the generic invariant avoids the
exceptional values, as the computations below show.
An automorphism there is a sign. Separatedness and
integrality force the same sign on the whole disc.
This proves the kernel assertion, in the manner of
\citet[I, (8.2.1)]{IVDR133}.

For this generic-fiber argument one may use actual
families over the complete rings. The following equations
realize the formal discs, after enlarging the splitting
field if necessary.

Here are parameters in the four exceptional cases.
Start with the model in the second column over \(W(k)[[T]]\).
The last column is calculated after reduction modulo \(p\).
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
Special fiber & Deformation & Invariant in \(k[[T]]\)\\
\hline
\(p>3,\ j=0\) & \(y^2=x^3+Tx+1\) &
 \(j=1728\cdot4T^3/(4T^3+27)\)\\
\(p>3,\ j=1728\) & \(y^2=x^3-x+T\) &
 \(j-1728=1728\cdot27T^2/(4-27T^2)\)\\
\(p=3,\ j=0\) & \(y^2=x^3+Tx^2-x\) &
 \(j=T^6/(1+T^2)\)\\
\(p=2,\ j=0\) & \(y^2+Txy+y=x^3\) &
 \(j=T^{12}/(1+T^3)\)
\end{tabular}
\end{center}
The last two families are the examples of
\citet[E16]{IVPro93a}. To see that \(T\) is a parameter,
it suffices to check a nonzero first-order deformation.
In short form the missing coefficient at the special
fiber cannot be varied by scaling to first order.
At three, \(a_2\) cannot be varied by a translation
after completing the square. At two, \(a_1\) cannot be
varied by a shear. Thus the tangent map is nonzero
in every row. A map of these formal discs with nonzero
relative tangent map is an isomorphism by successive
inversion in the maximal ideal.

At a nonexceptional point, \(j-j_*\) itself is a
parameter. For example, where \(j\) and \(j-1728\)
are units the curve
\[
 y^2+xy=x^3-\frac{36}{j-1728}x-\frac1{j-1728}
\]
has \(c_4=j/(j-1728),\ c_6=-j/(j-1728)\) and
\(\Delta=j^2/(j-1728)^3\), by substitution
\citep[VI, (1.6.1)]{IVDR133}. It gives a section on
the formal disc after identifying its closed fiber
with \(E_0\), so the linear term of the invariant
cannot vanish.

Write \(J=j-j_*\), \(B=W(k)[[J]]\). If the order of
\(\bar J\) is \(d\), the map \(B\to A=W(k)[[T]]\)
is finite free of rank \(d\). Indeed modulo \(p\),
\(1,T,\ldots,T^{d-1}\) give a basis over \(k[[\bar J]]\)
by successive division by \(\bar J\), a unit times \(T^d\).
Lift the coefficients successively modulo powers of \(p\)
and use completeness. Independence follows by reduction
and cancellation of \(p\). This rank equals the order
of the effective group in each case. Its distinct
automorphisms therefore exhaust the field degree, and
the invariant fraction field is \(\operatorname{Frac}B\).
The ring \(B\) is regular and integrally closed, hence
\(A^{\operatorname{Aut}(E_0)}=B\) in the split case.
The same degree argument works over \(k[[\bar J]]\).
It requires no averaging over a wild group.

Finally choose the splitting extension \(k'/k\) finite
Galois, with the lift \(j_*\) still chosen over \(W(k)\).
Extension of Witt rings is finite \'etale here, and
the marked deformation disc extends by scalars.
Indeed the pulled-back family has the same one-dimensional
tangent isomorphism after scalar extension, by the pointed
deformation calculation in \citet[III, \S1.3]{IVDR133}.
On \(W(k')[[J]]\) the Galois action fixes \(J\) and acts
on the coefficients. Taking fixed coefficients gives
the stated ring.
\end{proof}

This is an invariant-ring statement. The quotient stack
retains automorphisms, and the group of \(k\)-rational
automorphisms alone can be smaller. For example, on
\(y^2=x^3+1\) over \(\mathbf F_5\) only the signs of
\(\mu_6\) are rational. Taking just those invariants
leaves the entire disc. Thus the orders in the table
on scan~18 have a consistent interpretation, although
the sheet does not specify which quotient was intended.
In the row at \(12^3\) it is \(j-1728\) that has order
two. There \(j\) is a unit.

\paragraph{The two divisibilities.}\label{wfr:par-val}
Over an equal-characteristic discrete valuation ring
with good reduction and \(j\ne0\), choose an integral
model with unit discriminant. Then
\[
 v(j)=6v(b_2)\quad(p=3),\qquad
 v(j)=12v(a_1)\quad(p=2).
\]
The two wild families in the table realize both lower
bounds for positive valuations.
Residue characteristic alone does not suffice.
The examples in \citet[E17]{IVPro93a} give
\[
\begin{array}{c|c|c|c}
  &\Delta&j&v_p(j)\\ \hline
 y^2=x^3+x+1\text{ over }\mathbf Z_3&-496&6912/31&3\\
 y^2+2xy+y=x^3\text{ over }\mathbf Z_2&-19&32768/19&15
\end{array}
\]
by \eqref{wfr:eq-inv}. The margin specifies the
characteristic, whereas the formal question also
involves \(W(k)\).

\subsection{Integral forms and the two small primes}
\label{wfr:sub-ring}

On scans~22 and 24--25 a form of weight \(n\) assigns
to every family a section of \(\omega^{\otimes n}\)
compatibly with base change. Here the families still
include singular cubics. Compare
\citet[Propositions~7.1 and 7.2]{IVDel68F133},
\citep[E24--E26]{IVPro93a} and
\citep[CL-SA03-617--618, D18-2010--2012]{IVDossier93}.
We give details of the extension across \(j=0\) and
of the integral divisibility step.

\begin{proposition}\label{wfr:prop-ring}
For these families the graded ring is
\[
 \mathbf Z[c_4,c_6,\Delta]/(c_4^3-c_6^2-1728\Delta),
 \qquad \deg(c_4,c_6,\Delta)=(4,6,12).
\]
Restricting to families without additive fibers gives the
same ring. For smooth families alone invert \(\Delta\).
In characteristics two and three the corresponding
rings before inversion are respectively
\(\mathbf F_2[a_1,\Delta]\) and
\(\mathbf F_3[b_2,\Delta]\), with generators of weights
\(1,12\) and \(2,12\).
\end{proposition}
\begin{proof}
Evaluate on the universal long equation over
\(R=\mathbf Z[a_1,a_2,a_3,a_4,a_6]\) with its frame.
One gets a polynomial invariant under the changes with
\(u=1\) and homogeneous of weight \(n\) for the indicated
indices. Conversely such a polynomial gives the law
by gluing, since \eqref{wfr:eq-change} lists all choices.
This is the assertion beside the marginal mark on scan~22.
The mark alone specifies no objection.

On the nonadditive locus this polynomial is initially a
regular function outside \(V(c_4,\Delta)\). The two
polynomials have no common prime factor. No rational
prime divides \(c_4\), and over \(\mathbf Q\) the
coefficient of \(a_6^2\) in \(\Delta\) is a nonzero
constant while \(c_4\) is independent of \(a_6\).
Hence the complement has codimension at least two.
Normality extends the function uniquely
\citep[Tag 031T]{Stacks}. The transformation identity
extends by density in the ring with the change parameters
adjoined. On the smooth locus alone one can clear a power
of \(\Delta\), which is already homogeneous and invariant
under all frame-preserving changes.

Work next over \(\mathbf F_2\). The section \(a_1\) is
invariant under the frame-preserving changes. Where it
is a unit, kill \(a_3,a_4\) as in \S\ref{wfr:par-two},
keeping the frame. The remaining shear replaces \(a_2\)
by \(a_2-sa_1-s^2\). An invariant polynomial in \(a_2\)
must be constant in that variable by looking at the top
power of \(s\). Here \(\Delta=a_1^6a_6\), so the ring
on this open is \(\mathbf F_2[a_1^{\pm1},\Delta]\).
If a numerator in \(a_1,\Delta\) vanishes modulo \(a_1\)
on the full atlas, specialize to \(y^2+a_3y=x^3\).
Then \(\Delta=a_3^4\) is transcendental over the ground
field, so the numerator is divisible by \(a_1\) already
in the two-generator ring. This removes every denominator.

Over \(\mathbf F_3\), \(b_2\) is invariant with the frame
fixed. Where it is invertible use \(d_6=0\), so
\(a_4=0,\ b_2=a_2,\ \Delta=-a_2^3a_6\).
This gives \(\mathbf F_3[b_2^{\pm1},\Delta]\) on the open.
At \(b_2=0\) specialize to \(y^2=x^3+a_4x\), where
\(\Delta=-a_4^3\). The same divisibility argument applies.
In both cases the free variable \(a_6\) on the open also
proves algebraic independence.

After inverting six, the short equation leaves just
\(c_4,c_6\) as independent coordinates with a given
frame. The proposed integral ring injects into \(R\),
since it is free on \(1,c_6\) over
\(\mathbf Z[c_4,\Delta]\) and injects after inverting six.
Its reduction modulo two maps \(c_4,c_6\) to \(a_1^4,a_1^6\),
and modulo three to \(b_2^2,-b_2^3\). In either case
monomials with exponent of \(c_6\) zero or one have
distinct images up to sign, by their exponents in the
two independent variables. Thus both reductions are
injective. If an integral law is written with denominator
a power of six, the numerator can therefore be divided
inside the proposed ring by each required factor of
two and three. This proves the integral assertion.
\end{proof}

On scan~23 the two low-weight generators are recognized
as Hasse invariants, with a sign left at three.
For the positive sign with the differential of
\S\ref{wfr:par-sign}, see the calculation immediately
after \eqref{hwl:eq-conj}. Neither generator lifts in its
weight from the displayed integral ring. Thus the two
special fibers of the ring of integral forms differ from
the rings of forms on the special fibers.

\paragraph{Where the corollary stops.}\label{wfr:par-cor}
On scan~21 a base flat over \(\mathbf Z\) is proposed,
with the alternative that two and three be non-zero-divisors.
The expression beginning with \(\Gamma(S,\mathcal O_S)\)
breaks off \citep[scan~21]{IVKEleven133},
\citep[MP-SA03-94]{IVDossier93}. Here is a consequence
for the laws just considered, independently of the missing
conclusion. In each fixed weight the same presentation
over \(\Gamma(S,\mathcal O_S)\) holds for all the pointed
cubics if multiplication by six is injective on
\(\mathcal O_S\). Indeed over any affine open first
invert six, where uniqueness of the short equation works
over every ring. The monomial independence used in the
divisibility argument remains true after tensoring over
\(\mathbf F_2\) or \(\mathbf F_3\) with any algebra in that
characteristic. Thus one can cancel each prime exactly
as above. Injectivity of multiplication by six ensures
that the equalities hold before localization. In the
fixed weight the monomial basis is finite, so its unique
coefficients glue on \(S\).

\subsection{Two comparisons with other notebooks}
\label{wfr:sub-notes}

\paragraph{The marking and the tangent frame.}\label{wfr:par-mark}
Cote~64 studies the functions with a single allowed
pole by their orders \citep[scans~102--109]{IVC64133}.
For the complex discussion compare the lattice
\(H\subset t_E\) on scan~131 and formulas (15), (17)--(22)
on scans~149--152. With a tangent vector as basis,
a positively oriented basis of periods is \((z_1,z_2)\)
with \(\tau=z_2/z_1\) in the upper half-plane.
The change \((z_1,z_2)\mapsto(dz_1+cz_2,bz_1+az_2)\)
for \(ad-bc=1\) gives the familiar fractional linear
action. After division by the first period the fiber
coordinate changes by \(z\mapsto z/(c\tau+d)\), modulo
translations by the new lattice. Multiplying the tangent
basis by \(\lambda\) divides both periods and the fiber
coordinate by \(\lambda\). This explains why one must
dualize the frame when comparing these sheets with
\eqref{wfr:eq-change}. The analytic marking chooses a
lattice basis. The marking in Proposition~\ref{wfr:prop-disc}
identifies a special fiber in characteristic \(p\).
The analytic passages give no wild ramification index
or Hasse section. For these use the table above and
\S\ref{hwl:sub-scalar}.

\paragraph{The developing map.}\label{wfr:par-develop}
Cote~159 describes the marked projective bundle and the
identification of infinitesimal neighborhoods on
scans~2 and 8--9. The first neighborhood identifies the
conormal of the section with the cotangent bundle.
On scan~18 the analytic datum is a flat projective line
bundle with a nowhere stationary section
\citep[scans~2, 8--9, 18--21]{IVC159133}.
On a simply connected cover choose a flat trivialization.
The section gives a map \(f\) with nonvanishing derivative
and \(f\circ\gamma=\rho(\gamma)\circ f\), using a left
deck action. Conversely the graph of any such map
descends to a transverse section in the flat bundle
defined by \(\rho\). This is the equivariance needed
in \S\ref{nj:par-margin}.

For two such charts \(f,g\) the difference in the scale
of scan~36 of cote~93 is
\[
 c_f-c_g=-2\bigl(S(f,z)-S(g,z)\bigr)(dz)^2.
\]
It descends by the chain rule, since the two copies of
the source Schwarzian cancel. Taking \(g=z\) locally
recovers \(G(z,f)\). In the scalar equation
\(y''+q(z)y=0\) the corresponding coefficient is
\(q(z)=S(f,z)/2\), by Theorem~\ref{pc:thm-fuchs}.
The calculation on scans~20--21 of cote~159 instead
changes a splitting of the Lie algebra bundle by a
one-form. Its factor two in the first component tests
preservation of the marked structure. It does not by
itself fix a Schwarzian normalization or an algebraic
family whose periods solve the equation.
These are the two comparisons proposed in
\citep[P09]{IVPro93a}, \citep[SA03-648]{IVDossier93}.
\chapter{Grothendieck's scalar transport from crystalline data}
\label{ch:scalar-transport}
\noindent\textbf{Methods.} We use the universal property of
the tensor product and compute the dual comparison in coordinates.
For the obstruction it suffices to ask what field can act
on a line. The ramified example uses the parity of a valuation.
See the Stacks Project, Lemmas~10.12.2, 10.12.7,
10.14.3 and 10.78.9 \citep{Stacks}, for the algebra,
and \citet[Lemma~3.3.2 and Example~3.3.3]{ScalarKedlaya2021}
for the Witt ring of a prime field.

On scan~23 of cote~161-5, \(K\) is a mixed-characteristic
local field with perfect residue field \(k\), and
\(L=\operatorname{Frac}W(k)\subset K\). Clause~(a) gives
an \(L\)-space \(T_{\mathrm{cr}}(M)\). On scan~24,
clause~(b) adds an \(F\)-isocrystal structure.
Clause~(c) puts a filtration on the expression transcribed as
\[
T_{\mathrm{DR}}(M)=T_{\mathrm{cr}}(M)\otimes_K L.
\]
Keep the letters of the opening diagram
\citep[scans~23--24, manuscript pp.~22--23]{GrothCote161-5}.
Then the scalar extension is \(T_{\mathrm{cr}}(M)\otimes_L K\).
We retain this earlier correction. The formulas on scans~25--27
suggest a possible exchange of the field names
\citep[B01 and B09]{IVPro102}. Whatever the intended convention,
the inclusion by itself gives no action of \(K\) on \(L\)
when the extension is proper.

\section{The complete scalar construction}

\begin{theorem}[Scalar, tensor and dual transport]\label{st:thm-transport}
For an inclusion of fields \(\iota:L\hookrightarrow K\), set
\[
E(V)=V\otimes_L K,\qquad
c(v\otimes a)=v\otimes ca
\]
for every \(L\)-vector space \(V\). This construction is exact and
faithful. It preserves dimensions and has the natural universal maps
\[
\operatorname{Hom}_K(E(V),U)
\simeq\operatorname{Hom}_L(V,\operatorname{Res}_{K/L}U),
\quad F\longmapsto[v\mapsto F(v\otimes1)].
\]
Its tensor and unit isomorphisms are
\[
\begin{split}
E(V)\otimes_K E(V')&\longrightarrow E(V\otimes_LV'),\\
(v\otimes a)\otimes(v'\otimes b)&\longmapsto(v\otimes v')\otimes ab,
\end{split}
\qquad
L\otimes_LK\longrightarrow K,\quad\ell\otimes a\longmapsto\iota(\ell)a.
\]
They respect associativity, symmetry and units. For finite-dimensional
\(V\), the dual isomorphism is
\[
\begin{split}
\beta_V:V_L^\vee\otimes_LK&\longrightarrow E(V)_K^\vee,\\
\beta_V(\varphi\otimes a)(v\otimes b)&=ab\,\iota(\varphi(v)).
\end{split}
\]
For arbitrary \(V\), this map is injective; under
\(E(V)_K^\vee\simeq\operatorname{Hom}_L(V,K)\), its image consists
exactly of the maps with finite-dimensional image over \(L\).
\end{theorem}
\sourcecredit{The universal maps are the field instance of the Stacks
Project, Lemma~10.14.3; their construction uses Lemma~10.12.2. The
change-of-ring tensor map uses the balanced associativity of
Lemma~10.12.7. Finite-rank dual transport is the field instance of
Lemma~10.78.9 \citep{Stacks}.}
\begin{proof}\label{st:thm-transport:proof}
We verify the universal tensor maps on generators, then use basis
coordinates for exactness and duality. We use the constructions in the
cited Stacks lemmas for the two-object tensor and coherence maps.

\paragraph{Scalars and universal maps.}
The relation defining the tensor product is
\[
(\ell v)\otimes a=v\otimes\iota(\ell)a.
\]
Multiplying \(a\) by \(c\in K\) preserves this relation, so the
stated action is well defined. An \(L\)-linear map \(A:V\to V'\)
extends by \(E(A)(v\otimes a)=A(v)\otimes a\). Balancing follows
from linearity. On pure tensors, which generate the product,
\(E(BA)=E(B)E(A)\) and \(E(\operatorname{id})=\operatorname{id}\).

For a \(K\)-space \(U\), the inverse to the displayed universal map
sends an \(L\)-linear \(h:V\to\operatorname{Res}_{K/L}U\) to
\[
\widetilde h(v\otimes a)=a h(v).
\]
It is balanced because \(a h(\ell v)=a\iota(\ell)h(v)\), and it is
\(K\)-linear. Evaluation at \(1\) recovers \(h\), while
\(aF(v\otimes1)=F(v\otimes a)\) recovers \(F\). Precomposing in
\(V\) or postcomposing in \(U\) commutes with these formulas, proving
naturality.

\paragraph{Coordinates, exactness and towers.}
For an \(L\)-basis \((e_i)_{i\in I}\), the mutually inverse maps are
\[
\bigoplus_iK\longrightarrow E(V),\quad(a_i)\longmapsto\sum_i e_i\otimes a_i,
\qquad
v\otimes a\longmapsto(\iota(v_i)a)_i,
\quad v=\sum_i v_i e_i.
\]
All sums have finite support. Thus \((e_i\otimes1)\) is a \(K\)-basis,
\(\dim_KE(V)=\dim_LV\), and \(j_V:v\mapsto v\otimes1\) is injective.
These coordinates send a matrix over \(L\) to the matrix obtained by
applying \(\iota\) to every entry.

Every short exact sequence of \(L\)-spaces splits: choose a basis of
the quotient, lift its elements, and combine them with a basis of
the kernel. The same displayed coordinates transport this direct
sum to a direct sum over \(K\), proving exactness. The identity
\(E(A)j_V=j_{V'}A\), together with the injection of \(j_{V'}\),
proves faithfulness.

For a field tower \(L\subset K\subset F\), the maps
\[
(V\otimes_LK)\otimes_KF\longrightarrow V\otimes_LF,
\quad(v\otimes a)\otimes b\longmapsto v\otimes ab,
\]
and \(v\otimes b\mapsto(v\otimes1)\otimes b\) are balanced and
inverse. The composite in the other order uses exactly
\((v\otimes a)\otimes b=(v\otimes1)\otimes ab\).

\paragraph{Two-object tensors and units.}
The theorem's tensor map is balanced in both \(L\)-variables and in
the outer \(K\)-variable: moving a scalar across any of these
relations gives the same product \(ab\). Its inverse is
\[
(v\otimes v')\otimes c\longmapsto
(v\otimes1)\otimes(v'\otimes c).
\]
It is balanced in \(v,v'\) by moving the corresponding element of
\(L\) into the outer \(K\)-scalar, and it is \(K\)-linear in \(c\).
One composite is immediate; the other is the identity by
\[
(v\otimes1)\otimes(v'\otimes ab)
=(v\otimes a)\otimes(v'\otimes b).
\]
On a triple tensor, both associations send the three coefficients
to their product \(abc\). The symmetry interchanges \(v,v'\) and
uses \(ab=ba\). The unit map has inverse \(a\mapsto1\otimes a\),
and both unit diagrams reduce to multiplication of the same scalar.
This proves all stated structure compatibilities.

\paragraph{Dual maps and their scope.}
The universal maps with \(U=K\) give
\[
E(V)_K^\vee\simeq\operatorname{Hom}_L(V,K),
\quad F\longmapsto[v\mapsto F(v\otimes1)],
\]
with inverse \(h\mapsto[v\otimes b\mapsto bh(v)]\). The formula
for \(\beta_V\) is balanced in each tensor variable and transports
the scalar-extended evaluation pairing to ordinary evaluation.

Write any tensor as \(\sum_{j=1}^r\varphi_j\otimes a_j\) with
\(a_1,\ldots,a_r\) independent over \(L\), by choosing a basis
of the finite span of its coefficients. A zero image under
\(\beta_V\) gives \(\sum_j a_j\iota(\varphi_j(v))=0\) for every
\(v\). Independence forces every \(\varphi_j=0\), proving
injectivity. The map \(V\to K\) represented by this tensor
takes values in \(\sum_jLa_j\). Conversely, a linear \(h:V\to K\)
with finite-dimensional image has coordinates
\(h(v)=\sum_j a_j\varphi_j(v)\) in a basis of that image. These
coordinates are \(L\)-linear, so \(h\) lies in the image of
\(\beta_V\).

For a finite basis \(e_1,\ldots,e_n\) of \(V\), the inverse is
\[
F\longmapsto\sum_{i=1}^n e_i^\vee\otimes F(e_i\otimes1).
\]
The forward composite evaluates on \(v\otimes b\) as
\(\sum_i b\iota(v_i)F(e_i\otimes1)=F(v\otimes b)\).
The other composite on \(\varphi\otimes a\) is
\(\sum_i e_i^\vee\otimes a\iota(\varphi(e_i))=\varphi\otimes a\).
The inverse is basis independent by uniqueness. For \(A:V\to V'\),
\[
\beta_V\circ(A^\vee\otimes1)=E(A)^\vee\circ\beta_{V'}
\]
because evaluation of both sides on \(\varphi\otimes a\) and
\(v\otimes b\) gives \(ab\iota(\varphi(Av))\). In finite bases
this is precisely the compatibility with transpose matrices.

The image description also proves surjectivity for arbitrary \(V\)
when \([K:L]\) is finite. For both \(V\) and \(K\) of infinite
\(L\)-dimension, choose independent sequences \((v_n)\), \((a_n)\),
extend \((v_n)\) to a basis of \(V\), and send \(v_n\) to \(a_n\)
and the remaining basis vectors to zero. This linear map has
infinite-dimensional image, giving the asserted exact scope of the
dual comparison without assigning an unstated rank to a realization.
\end{proof}

\section{The reversed action and the corrected field direction}

\begin{proposition}[The action obstruction and a ramified control]
\label{st:prop-reversed-action}
For every proper field extension \(L\subsetneq K\), the
one-dimensional \(L\)-space \(L\) admits no unital \(K\)-action
extending its usual \(L\)-action. A mixed-characteristic instance
with perfect residue field is
\[
k=\mathbf F_2,\qquad W(k)\simeq\mathbf Z_2,\qquad
L=\mathbf Q_2,\qquad K=\mathbf Q_2(\alpha),\quad\alpha^2=2.
\]
This field \(K\) is complete and discretely valued, its valuation
ring is \(\mathbf Z_2[\alpha]\), and its residue field is
\(\mathbf F_2\). The corrected unit extension is the proved
isomorphism \(L\otimes_L K\simeq K\).
\end{proposition}
\sourcecredit{The source prescribes \(L\subset K\) and the
\(L\)-space in clauses~(a)--(c)
\citep[scans~23--24]{GrothCote161-5}. The action
obstruction below is a direct endomorphism-algebra check of these
data. The Witt comparison uses the complete, torsion-free ring and
residue description in \citet[Lemma~3.3.2 and
Example~3.3.3]{ScalarKedlaya2021}; its actual isomorphism is written
in the proof.}
\begin{proof}\label{st:prop-reversed-action:proof}
We represent a proposed scalar action by endomorphisms of
its prescribed \(L\)-space, then test the quadratic relation by
valuation parity. We use the prime-field Witt lift in the cited
construction of Kedlaya.

A compatible action supplies a unital \(L\)-algebra homomorphism
\[
\rho:K\longrightarrow\operatorname{End}_L(L)
\xrightarrow{\sim}L.
\]
The second map sends an endomorphism to its value at \(1\); its
inverse sends \(b\) to multiplication by \(b\). Indeed, every
\(L\)-linear \(f\) satisfies \(f(\ell)=\ell f(1)\). The scalar
operators are \(L\)-linear because they commute with the given
\(L\)-action. Thus \(\rho\) is the identity on \(L\). A unital
map from a field is injective, since its kernel is an ideal and
cannot contain \(1\). For \(\alpha\in K\setminus L\), the
nonzero element \(\alpha-\rho(\alpha)\) maps to zero. This proves
the obstruction for every proper extension. For \(K=L\), both
written tensor expressions are identified with \(V\) by
\(v\otimes a\mapsto av\), with inverse \(v\mapsto v\otimes1\).

For completeness, the isomorphism \(W(\mathbf F_2)\simeq\mathbf Z_2\)
has an explicit scalar map. The cited Witt construction gives a
\(2\)-torsion-free, \(2\)-adically complete ring \(W\), with
\(W/2W=\mathbf F_2\). The unital map \(\mathbf Z\to W\),
\(n\mapsto n1_W\), induces
\(\mathbf Z/2^n\mathbf Z\to W/2^nW\). These maps are surjective:
successively reduce an element modulo \(2\), subtract its digit
in \(\{0,1\}\), divide by \(2\), and repeat. They are injective:
for \(0\le r<2^n\), a nonzero \(r=2^m u\) with \(u\) odd and
\(m<n\) cannot belong to \(2^nW\), since cancellation of \(2^m\)
would place the odd element \(u\) in \(2W\). The inverse limits
therefore give the ring isomorphism
\[
\mathbf Z_2\longrightarrow W,\quad
\sum_{m\ge0}2^m a_m\longmapsto\sum_{m\ge0}2^m a_m1_W,
\]
whose inverse reads the unique compatible residues modulo \(2^n\).
The map extends to the fraction fields. This specifies the
identification used in the example.

The polynomial \(X^2-2\) has no root in \(\mathbf Q_2\), since a
root \(b\) would give \(2v_2(b)=1\). Thus it is irreducible.
For \(a,b\in\mathbf Q_2\), not both zero, the norm is
\[
N(a+b\alpha)=a^2-2b^2,
\qquad
w(a+b\alpha)=v_2(N(a+b\alpha))
=\min\{2v_2(a),1+2v_2(b)\}.
\]
Use \(v_2(0)=+\infty\). When both terms occur, their
valuations have opposite parity, proving the minimum formula.
Multiplicativity of the norm gives \(w(xy)=w(x)+w(y)\).
The coefficient formula gives the nonarchimedean inequality,
and \(w(\alpha)=1\) gives the full value group. Hence
\(\mathcal O_K=\mathbf Z_2\oplus\mathbf Z_2\alpha\), and
\[
(\alpha)=2\mathbf Z_2\oplus\mathbf Z_2\alpha.
\]
Reduction \(a+b\alpha\mapsto a\bmod2\) identifies the residue
field with \(\mathbf F_2\). The same minimum formula identifies
Cauchy sequences with coefficientwise \(2\)-adic Cauchy sequences,
proving completeness. The residue field is perfect because its
Frobenius map is the identity.

A proposed compatible action of this \(K\) on \(L\) would make
\(\alpha\) multiplication by \(b\in\mathbf Q_2\), with \(b^2=2\),
contradicting the valuation calculation. Its corrected unit
extension has the mutually inverse maps
\(\ell\otimes a\mapsto\iota(\ell)a\) and \(a\mapsto1\otimes a\).

Restriction and subsequent extension also have an actual
comparison, which does not supply the missing action:
\[
\varepsilon_U:(\operatorname{Res}_{K/L}U)\otimes_LK\longrightarrow U,
\qquad u\otimes a\longmapsto au.
\]
This balanced \(K\)-linear map is surjective. For \(U=K\) in the
quadratic example, \(\alpha\otimes1-1\otimes\alpha\) has
coordinates \((-\alpha,1)\ne(0,0)\) in the \(K\)-basis
\((1\otimes1,\alpha\otimes1)\), and maps to zero. This proves
the precise relation between these scalar operations.
\end{proof}

The corrected field direction in clause~(c) is therefore
\[
T_{\mathrm{cr}}(M)\otimes_LK,
\]
with the \(K\)-action of Theorem~\ref{st:thm-transport}. A
filtration on that object consists of \(K\)-linear subspaces;
its associated graded, used in clause~(d), has the same field of
scalars. The tensor and finite-rank dual comparisons in the theorem
transport those operations exactly.

Scan~24 asks for a tensor functor respecting Frobenius, filtration,
graded comparison and internal Hom. Which objects generate its
domain? Scan~23 uses all Hodge--Tate representations of cyclotomic
exponents in \(\{0,1\}\) \citep[B03, B10--B11]{IVPro102}. For a Tate curve over
a finite extension of \(\mathbf Q_p\), Fontaine's \(D_{\mathrm{cris}}\) gives dimension
one in place of two. Other extensions remain open here. For this
example, the smaller category generated by Barsotti--Tate objects and
uniqueness of a comparison fixing them, see Book~II.A \citep[\S A.7, Proposition~A.4]{IVIIACategories38}.
\chapter{Grothendieck's cubic lines, sixes and root lattices}
\label{ch:cubic-lines-roots}
\noindent\textit{Methods: Grothendieck's Picard generators and intersection form; explicit graph and lattice maps; intersecting families of pairs; integral reflections and orbit stabilizers; coordinate levels, root and weight quotients, and the source's reflection and root-line tests.}

The twenty-seven vertices in Grothendieck's cote~69 have both a
finite-coordinate description and an intersection pairing. The seven
Picard generators on scans~42--43 provide a direct route
between them. We give that map and its inverse, classify the sixes,
and identify the complete graph automorphism group by its actual
integral action. The same coordinates determine the projection into
the root lattice, the linked-pair sums, and the stabilizer of an
unordered pair of opposite sixes.

The later pages ask when any two distinct vectors in a Weyl
orbit differ by a root. Testing reflections first leads to
the coroot test. We compare it with the ordinary root test,
keeping the nonzero domain of scan~96 and the full
space on scan~98. One extra orbit, that of zero, will account
for the difference between two of the counts.

\paragraph{Source credit.}
The human construction is Grothendieck's cote~69
\citep{GrothCote69}. The principal loci are scans~12--14,
21, 24, 42--60, 72, 74, 83, 96--99 and 106. The Picard-basis,
intersection, reflection and root-line methods are credited again at
their uses. The source already has the correct group order on p.~13
and the correct product \(72\cdot6!\) on p.~54. Its correct final
counts are retained while the local formulas are checked individually.

We give the Picard-basis
maps, the primed-domain extensions and the linked-pair formulas with
their explicit inverses and stated domains.

The overwritten first mixed clause on scan~14 remains a source
reading ambiguity. The graph evaluated here is specified completely
before its proof. On scan~57 the insertion specifying a subset
of the vectors of square \(-12\) is essential. The congruence in
Theorem~\ref{cl:thm-projection} identifies that subset.

\section{The geometric generators and the integral model}

Let \(k\) be algebraically closed, and let \(Y\) be the blow-up of
\(\mathbf P^2_k\) at six distinct points \(p_1,\ldots,p_6\).
Write \(H_Y\) for the pullback line class and \(E_{i,Y}\) for the
exceptional classes. We take the source's line-and-conic configuration:
the points have no three collinear and do not all lie on a conic. The strict
transforms of a joining line and of a conic through five of the points
then have the classes used below. The Picard calculation itself uses
only distinctness of the six centers.

Set
\[
\begin{gathered}
\mathcal L=\mathbf ZH\oplus\bigoplus_{i=1}^{6}\mathbf ZE_i,\\
H^2=1,\quad E_i^2=-1,\quad HE_i=E_iE_j=0\quad(i\ne j),\\
\lambda=3H-\sum_iE_i.
\end{gathered}
\]
The dot denotes this integral bilinear form. Define
\[
\begin{gathered}
a_i=E_i,\qquad b_i=2H-\sum_{j\ne i}E_j,\\
c_{ij}=H-E_i-E_j\quad(i<j),\qquad
\Delta=\{a_i,b_i,c_{ij}\}.
\end{gathered}
\]
For a two-element set \(J=\{i,j\}\), the subscript notation
\(c_J\) means \(c_{ij}\).
The graph \(\Gamma\) on \(\Delta\) joins distinct vectors with
product one. A \emph{six} is a six-element independent subset of
this graph. We use \(H\) for the source's plane pullback, written
\(\eta\) on scans~42 and 83; its cubic class is the present
\(\lambda\). We also compare the notation using \(\eta\) for
the cubic class. The corresponding assignments are explicitly
\(\eta_{\mathrm{source}}\mapsto H\) and
\(\eta_{\mathrm{root}}\mapsto\lambda\).

\begin{proposition}[The Picard basis and its coordinate inverse]
\label{cl:prop-picard}
The map
\[
F:\mathcal L\longrightarrow\operatorname{Pic}(Y),\qquad
F(H)=H_Y,
\quad F(E_i)=E_{i,Y},
\]
is an integral isometry. Its inverse is
\[
F^{-1}(\xi)=(\xi H_Y)H-\sum_i(\xi E_{i,Y})E_i.
\]
The map \(F\) takes \(c_{ij}\), \(b_i\) and \(\lambda\) to the joining-line,
five-point-conic and anticanonical classes, respectively.

Let \(U\) be the free abelian group on the vertices of \(\Gamma\),
with Gram entries \(-1\) on the diagonal, \(1\) on edges and
\(0\) on distinct nonedges. The map \([d]\mapsto d\) induces
an integral isometry
\[
\overline q:U/\operatorname{rad}(U)\xrightarrow{\sim}\mathcal L.
\]
Its inverse sends \(E_i\) to \([a_i]\) and \(H\) to
\([c_{12}]+[a_1]+[a_2]\).
\end{proposition}
\sourcecredit{Grothendieck's actual generators and strict-transform
formulas are on scan~42, displays (1)--(6); the intersection
matrix is on p.~43, display (10) \citep{GrothCote69}.
The graph quotient on scan~47 recovers the same generators.
For the range of coefficients and the varying summation index
in (3) compare \citep[K69-07, C6--C10 and S1--S3]{IVK69Pairs}
and the reading by Claude Opus~5.5.}
\begin{proof}\label{cl:prop-picard:proof}
The method follows the source's Picard generators and proves their
coordinate inverse. A nonzero rational section of a line bundle is
obtained by choosing a basis at the generic point. Its zero and pole
divisors represent that line bundle. Hence irreducible curves generate
the Picard group. Every irreducible curve other than an exceptional
curve is the strict transform of its plane image, since the blow-up
is an isomorphism away from the six centers.

A plane curve of degree \(d\) has the class of \(d\) lines: divide
its homogeneous equation by the \(d\)-th power of a line equation.
At a center of multiplicity \(m_i\), use the blow-up chart \(y=xt\).
The pulled-back equation has the form
\[
f(x,xt)=x^{m_i}g(x,t),\qquad g(0,t)\not\equiv0.
\]
The other chart \(x=sy\) gives the same order on the exceptional
curve. The strict-transform class is therefore
\(dH_Y-\sum_i m_iE_{i,Y}\). This proves generation by the seven
displayed classes and gives the asserted joining-line and conic
classes.

The five-point conics used in that assertion exist directly:
vanishing at five points imposes five homogeneous linear conditions
on the six coefficients of a quadratic equation. A nonzero solution
cannot be a product of two lines, since one of those lines would
contain three of the five points. It is smooth: a singular point
moved to \((0,0)\) leaves a local quadratic with no linear term;
over the algebraically closed field that binary quadratic factors,
and homogenizing gives two lines. Thus its multiplicity at each
of the five points is one. The no-six-on-a-conic assumption keeps
the remaining point off it. This proves precisely the class
\(2H_Y-\sum_{j\ne i}E_{j,Y}\) used for \(F(b_i)\).

Two plane lines meeting away from the centers give \(H_Y^2=1\),
and a line avoiding the centers gives \(H_YE_{i,Y}=0\).
Different exceptional curves are disjoint. On the two charts of a
single blow-up, \(y=tx\) and \(s=t^{-1}\). The normal-frame
transition of the exceptional curve is \(t^{-1}\); this is the
transition of \(\mathcal O_{\mathbf P^1}(-1)\). Its degree is
\(-1\), so \(E_{i,Y}^2=-1\). Pairing a proposed relation with
\(H_Y\) and each \(E_{i,Y}\) now makes all its coefficients zero.
The seven generators are an integral basis and have the stated Gram
matrix. Pairing its two explicit coordinate maps proves both
composites are identities and proves preservation of the form.

For the canonical class, take plane coordinates
\(x=X_1/X_0,y=X_2/X_0\) and
\(u=X_0/X_1=x^{-1},v=X_2/X_1=y/x\). Direct differentiation gives
\(du\wedge dv=-x^{-3}dx\wedge dy\). Exchanging the roles of the
homogeneous coordinates gives the third transition. These are the
transition functions of \(\mathcal O_{\mathbf P^2}(-3)\), with
constant signs absorbed in the local frames. For the blow-down \(\pi\),
the local pullback \(dx\wedge dy=x\,dx\wedge dt\) vanishes once
along the exceptional curve. Thus \(K_Y=\pi^*K_{\mathbf P^2}+\sum_i E_{i,Y}\),
so \(K_Y=-3H_Y+\sum_i E_{i,Y}\) and \(F(\lambda)=-K_Y\).

Direct multiplication in \(\mathcal L\) gives
\[
\begin{aligned}
a_i\sim b_j&\ \Longleftrightarrow\ i\ne j,&
a_i\sim c_{jk}&\ \Longleftrightarrow\ i\in\{j,k\},\\
b_i\sim c_{jk}&\ \Longleftrightarrow\ i\in\{j,k\},&
c_{ij}\sim c_{uv}&\ \Longleftrightarrow\ \{i,j\}\cap\{u,v\}=\varnothing.
\end{aligned}
\]
There are no edges between two distinct \(a\)'s or between two
distinct \(b\)'s. Every remaining distinct product is zero, and
each vector has square \(-1\). Consequently \(q:U\to\mathcal L\)
preserves the Gram forms. It is onto because the \(a_i\)'s give
the \(E_i\)'s and \(H=c_{12}+a_1+a_2\). Its kernel lies in
\(\operatorname{rad}(U)\). Conversely, a radical vector pairs
trivially after applying \(q\) with all of \(\mathcal L\), so
its image is zero by the nondegenerate diagonal form. Thus
\(\ker q=\operatorname{rad}(U)\). The prescribed inverse images
of the seven basis vectors prove the two composites in the quotient.
The composite \(F\overline q\) is the promised comparison to the
source's geometric lattice.
\end{proof}

\begin{lemma}[The twenty-seven vectors and the seventy-two roots]
\label{cl:lem-lattice-vectors}
The set \(\Delta\) is exactly
\[
\{d\in\mathcal L:d^2=-1,\ \lambda d=1\}.
\]
The root set in \(\lambda^\perp\cap\mathcal L\) is exactly
\[
\begin{split}
\mathcal R
&=\{r:\lambda r=0,\ r^2=-2\}\\
&=\{E_i-E_j:i\ne j\}
\cup\{\pm(H-E_i-E_j-E_k):i<j<k\}\\
&\quad\cup\{\pm(2H-\sum_iE_i)\}.
\end{split}
\]
It has \(72\) members. The vectors
\[
r_i=E_i-E_{i+1}\quad(1\le i\le5),\qquad
r_6=H-E_1-E_2-E_3
\]
form an integral basis of \(\lambda^\perp\cap\mathcal L\).
Their negative Gram matrix is the Cartan matrix with the five-node
chain and a sixth node attached to its middle node, the source's
\(E_6\) matrix.
\end{lemma}
\sourcecredit{The source's numerical lattice and root construction
is on scans~42--43 and 54--56, with the simple-root list and
diagram on p.~54 \citep{GrothCote69}. The argument below
supplies every integer-coordinate case; no unread faint proof passage
is used as a premise.}
\begin{proof}\label{cl:lem-lattice-vectors:proof}
The method uses the source intersection form, an integer square
bound, and explicit coordinate inversion. Write
\(d=aH-\sum_i b_iE_i\). The first two equations become
\(\sum b_i=3a-1\) and \(\sum b_i^2=a^2+1\). Cauchy's
inequality gives \(3a^2-6a-5\le0\), hence
\(a\in\{0,1,2\}\). At \(a=0\), exactly one coefficient is
\(-1\), giving an \(a_i\). At \(a=1\), the sum and square sum
are both two. Since \(b(b-1)\ge0\) for every integer \(b\), all
coefficients are zero or one and precisely two are one, giving a
\(c_{ij}\). At \(a=2\), the same argument gives five ones and
a \(b_i\). Every listed vector satisfies the equations.

For a root \(aH-\sum b_iE_i\), the equations are
\(\sum b_i=3a\) and \(\sum b_i^2=a^2+2\). They give
\(9a^2\le6(a^2+2)\), so \(|a|\le2\). At \(a=0\), one
coefficient is one and one is minus one. At \(a=1\), the integer
identity \(\sum b_i(b_i-1)=0\) gives three ones; at \(a=2\)
it gives six ones. Negation supplies the negative cases. These are
the displayed \(30+40+2=72\) roots.

For the basis assertion use coordinates \(v=aH+\sum b_iE_i\).
Orthogonality says \(3a+\sum b_i=0\). Put \(b_i'=b_i+a\)
for \(i\le3\) and \(b_i'=b_i\) for \(i>3\). Then
\[
v=ar_6+\sum_{j=1}^{5}\left(\sum_{i=1}^{j}b_i'\right)r_j.
\]
The inverse reads \(a\) from the \(H\)-coordinate and then the
five indicated prefix sums. This proves integral generation and
uniqueness. Each basis vector has square \(-2\); its only nonzero
off-diagonal products are \(r_ir_{i+1}=1\) for \(1\le i<5\)
and \(r_3r_6=1\), proving the matrix assertion.

The form is negative definite on this orthogonal space. Indeed,
\[
v^2=a^2-\sum b_i^2\le a^2-\frac{(\sum b_i)^2}{6}
=-\frac12a^2,
\]
and a nonzero vector with \(a=0\) has strictly negative square.
The identity map from this real space with the negative intersection
form to its positive form \(\langle x,y\rangle=-xy\) sends each
root to a vector of squared length two. Its reflection is
\(x-\langle x,r\rangle r=x+(xr)r\). This specifies the sign
comparison used by the root action.
\end{proof}

\subsection{Why the curves really are lines}
\label{cl:embedding69}

Grothendieck asks for a check of the incidence list on scan~42
and returns to transversality on scan~44
\citep{GrothCote69} \citep[K69-07, U5 and Q4--Q5]{IVK69Pairs}.
Intersection numbers tell us which curves meet. For the assertion
on scan~43 we must also show that cubics through the six centers
embed \(Y\). Compare the anticanonical map in
\citet[Theorem~8.3.2(iii), pp.~272--274]{IVDolgachevTopics}
and the complex case discussed in \citep[820]{IVPro69Gram}.
In degree three we can see separation directly from six pencils.
This works over the algebraically closed field \(k\) fixed above.

Write \(C_i\) for the plane conic through the five centers other
than \(p_i\), and \(B_i\) for its strict transform. It is unique
since two distinct such irreducible conics could meet in only
four points counted with multiplicity, by B\'ezout. Likewise
\(C_i,C_j\) for \(i\ne j\) meet simply at the four centers they
share and nowhere else. Thus the \(B_i\) are pairwise disjoint.
The six conditions on plane cubics are independent. Indeed
\(C_i\) times a line avoiding \(p_i\) misses just that condition.
The resulting space has dimension \(10-6=4\). It is the full
space of sections of \(\lambda\). A section away from the
exceptional curves extends as a plane cubic over the six missing
points by normality, and the blow-up charts in
Proposition~\ref{cl:prop-picard} impose exactly simple vanishing
or higher at each center.

Projection from \(p_i\) gives a morphism
\(\pi_i:Y\to\mathbf P^1\) whose pencil has class \(H-E_i\).
On \(E_i\) it records the direction, hence is an isomorphism
there. Multiplying the pencil by the equation of \(B_i\) gives
sections of \(\lambda\) because \(b_i+H-E_i=\lambda\).
Their ratio recovers \(\pi_i\) off \(B_i\). At every point
at least five of the six pencils are thus available, so the
complete system has no base point.

For points with different plane images, choose a center off
the joining line and with \(B_i\) through neither point. At
most two centers are on the line and at most two indices
are lost to the conics. Projection from the chosen center
separates the images. Points over the same center \(p_i\)
are separated by \(\pi_i\), since \(B_i\) misses \(E_i\).
The tangent check uses the same pencils.
\begin{itemize}
\item Off the exceptional locus, choose an available center
outside the line of the given tangent direction. Projection
has nonzero differential along that direction.
\item On \(E_i\), the pencil at \(p_i\) detects the tangent to
\(E_i\). For any vector transverse to \(E_i\) the differential
of the blow-down gives a nonzero vector in the direction
represented by the point of \(E_i\). Indeed in the chart
\((x,t)\mapsto(x,xt)\) its value at \((0,t)\) is
\((\dot x,t\dot x)\). At most one other center lies on the
line of this direction. Choose \(j\ne i\) off the line with
\(B_j\) missing the point, and use \(\pi_j\).
\end{itemize}
In each case a section in the pencil vanishing at the point
has nonzero derivative on the indicated vector. The separation
criterion for proper schemes over an algebraically closed field
\citep[\href{https://stacks.math.columbia.edu/tag/0E8S}{Tag 0E8S}]{Stacks}
therefore gives a closed immersion in \(\mathbf P^3\).
Its image is a smooth cubic by \(\lambda^2=3\). The complete
system is intrinsic since \(K_Y=-\lambda\), so the choice of
coordinates changes it only by projectivity. This also fixes
the mathematical sign and coefficient independently of the
retraced marginal formula on scan~43
\citep[K69-07, reading question at scan~43]{IVK69Pairs}. For another reading of this formula see the interpretation by Claude Opus~5.5.

Each of the twenty-seven curves has degree one in this
embedding. Conversely any line \(D\) on the image has
\(\lambda D=1\) and, by adjunction,
\(-2=D^2+K_YD=D^2-1\). Its class occurs in
Lemma~\ref{cl:lem-lattice-vectors}, and a distinct curve of
that class is impossible since their intersection would be
negative. For two distinct curves, product one means a single
intersection of local length one, hence a transverse meeting.
In the first incidence list on scan~42 the exceptional curve
over \(p_i\) meets the transform of \(p_jp_k\) exactly for
\(i\in\{j,k\}\). Equal pair labels denote the same curve.
Only distinct labels can give an edge.

\subsection{Which steps commute with change of coefficients?}
\label{cl:gram69}

On scans~44--50 Grothendieck changes the ground ring
\citep{GrothCote69}. There are two separate issues.
Is the form on the graph quotient perfect after any change
of coefficients? Can the second plane class be recovered
from the equations relating the two sets of six?
For the distinction see \citep[K69-07, C7--C10]{IVK69Pairs},
\citep[R69-03]{IVSA04Marks}, the reading by Claude Opus~5.5
and \citep[M69-09]{IVRead69Gram}.

\paragraph{The quotient.}
Let \(A\) be any nonzero commutative ring with identity.
Write \(\mathcal L_A=\mathcal L\otimes A\).
The inverse images of \(E_i,H\) in
Proposition~\ref{cl:prop-picard} split the surjection from
the free module on \(\Delta\) even before passing to the
quotient. The kernel commutes with arbitrary base change.
It remains exactly the radical, since the Gram form is pulled
back from the perfect diagonal form on \(\mathcal L_A\)
\citep[821]{IVPro69Gram}. The \(27\) vectors stay distinct.
Their supports on the six exceptional coordinates have sizes
one, five and two respectively, and distinguish them within
each family. In characteristic two even the diagonal entries
equal one, so the distinctness clause in the edge rule matters.

There is just one class pairing to one with every vertex.
The vertices generate and the pairing is perfect, and
\(\lambda\) has all the required pairings. Thus the exact
sequence of scans~49--50
\[
 0\longrightarrow Q_A\longrightarrow\mathcal L_A
 \xrightarrow{\ x\mapsto x\lambda\ }A\longrightarrow0,
 \qquad Q_A=(\mathcal L\cap\lambda^\perp)\otimes A,
\]
is intrinsic and commutes with any further base change.
To split the underlying sequence simply lift \(1\) to \(a_1\).
Lifting to a multiple of \(\lambda\) requires \(3\) invertible
since \(\lambda^2=3\). Over \(\mathbf F_3\) the nonzero class
\(\lambda\) itself belongs to \(Q_A\) and pairs to zero with
all of \(Q_A\). Perfection of the rank-seven pairing thus
has a different scope from nondegeneracy on its orthogonal
submodule \citep[822]{IVPro69Gram}.

\paragraph{The extra equation.}
In an arbitrary \(A\)-module take \(H,E_i,H',E'_i\).
Put \(Z=\sum E_i\), \(Z'=\sum E'_i\), \(\lambda=3H-Z\)
and \(\lambda'=3H'-Z'\). Begin with the two relations
on scan~44,
\[
 2(H+H')=Z+Z',\qquad E'_i-E_i=2H-Z.
\]
Thus \(Z'=12H-5Z\). Put \(t=H'-(5H-2Z)\).
By substitution the precise freedom left is
\[
 2t=0,\qquad \lambda'-\lambda=3t=t,\qquad
 (H'-E'_i-E'_j)-(H-E_i-E_j)=t.
\]
Indeed adding any element killed by two to \(5H-2Z\) gives
a permissible \(H'\). Even the module \(\mathbf Z/2\) with
all unprimed entries zero and \(H'=1\) exhibits the freedom.
This explains the additional equation
\(\lambda'=\lambda\) on scan~45. If multiplication by two
is injective it follows already. In general it sets \(t=0\),
equivalently by combining the doubled and tripled equations
for \(H'\) in the earlier reading \citep[M69-09]{IVRead69Gram}.

With that equation, the change
\(H\mapsto5H-2Z,\ E_i\mapsto E_i+2H-Z\) is the reflection
in \(2H-Z\) on the universal lattice. Its square is the
identity and it preserves the diagonal form by direct
expansion. Applying the integral change of generators to any
module therefore preserves the generated submodule, freeness
of the family and the specified Gram conditions. In the
lattice it exchanges the two sixes and fixes \(c_{ij}\).
Thus the pair class in the edge list on scan~47 is the same
in both descriptions. Finally \(Z+Z'=4\lambda\), the fifteen
unordered \(c_{ij}\) sum to \(5\lambda\), and all vertices
sum to \(9\lambda\). Counting ordered distinct pairs instead
would double the middle sum on scan~49.

\section{The coordinate graph, sixes and their automorphisms}

Choose labels of the source's two three-element sets. Write
\(i,\nu,j\in\mathbf F_3\), \(\pi\in\{0,1,2\}\), and
\(\epsilon\in\{+1,-1\}\). A choice of bijection of the first
set with \(\mathbf F_3\) carries its two cyclic orders to
\(i\mapsto i+1\) and \(i\mapsto i-1\); the labels of the
second set are used only for equality. The evaluated graph has
vertices \(A(i,\nu)\) and \(B(j,\pi,\epsilon)\), with the
following relation on distinct vertices:
\[
\begin{aligned}
A(i,\nu)\sim A(i',\nu')
&\ \Longleftrightarrow\ i=i'\text{ or }\nu=\nu',\\
A(i,\nu)\sim B(j,\pi,\epsilon)
&\ \Longleftrightarrow\ j=i+\epsilon\nu,\\
B(j,\pi,\epsilon)\sim B(j',\pi',\epsilon')
&\ \Longleftrightarrow\
\begin{cases}
j\ne j',\ \pi\ne\pi',&\epsilon=\epsilon',\\
\pi=\pi',&\epsilon\ne\epsilon'.
\end{cases}
\end{aligned}
\]
At \(\nu=0\) the transcription of scan~14 reads \(i=j\)
beside a deletion. We use that reading and test the alternative
\(i\ne j\) below.

\begin{theorem}[The complete coordinate map]
\label{cl:thm-coordinate-graph}
Put \(u_0=1,u_1=2,u_2=3\) and \(v_0=4,v_1=5,v_2=6\).
The map
\[
A(i,\nu)\longmapsto c_{u_{i+\nu},v_{i-\nu}}
\]
and the table
\[
\begin{array}{c|ccc}
&\pi=0&\pi=1&\pi=2\\\hline
B(j,\pi,+)&a_{u_j}&b_{u_j}&c_{\{u_0,u_1,u_2\}\setminus\{u_j\}}\\
B(j,\pi,-)&b_{v_j}&a_{v_j}&c_{\{v_0,v_1,v_2\}\setminus\{v_j\}}
\end{array}
\]
give a graph isomorphism to \(\Gamma\). Its inverse on a cross
pair \(c_{u_r,v_s}\) is \(i=(r+s)/2\),
\(\nu=(r-s)/2\); the other entries recover their sign, type
and omitted index from the table. The graph has \(27\) vertices,
degree \(10\), one common neighbor for adjacent vertices, and five
common neighbors for distinct nonadjacent vertices.
\end{theorem}
\sourcecredit{The source-coordinate construction is on physical
p.~14 \citep{GrothCote69}. The repaired test uses the two
\(\Pi\)-components in the \(B\)--\(B\) clause. The overwritten mixed clause
remains a source-reading ambiguity.}
\begin{proof}\label{cl:thm-coordinate-graph:proof}
The method is an explicit transport from the source coordinates to
Grothendieck's Picard classes. It checks every pair of vertex types.
The matrix sending \((i,\nu)\) to \((i+\nu,i-\nu)\) has
determinant \(-2=1\) in \(\mathbf F_3\). Its stated inverse
therefore gives the nine cross-pair vertices once. The second table
covers the other eighteen vectors once, by their types and omitted
indices. The entire map is a bijection with the displayed inverse.

For two distinct \(A\)-vertices, their cross pairs are disjoint
exactly when \(\Delta i+\Delta\nu\ne0\) and
\(\Delta i-\Delta\nu\ne0\). In \(\mathbf F_3\), each nonzero
square equals one; these inequalities hold precisely when exactly
one of \(\Delta i,\Delta\nu\) is zero. This is the first rule.
A plus \(B\)-vertex of any table type meets a cross pair precisely
when its \(u\)-index is \(j\), giving \(i+\nu=j\). The minus
row gives \(i-\nu=j\). Within one sign, the Picard products give
adjacency exactly when the omitted indices and type labels both
differ. Across signs, the exchanged \(a,b\) labels give adjacency
exactly when \(\pi=\pi'\); the two within-triple \(c\)-pairs
are disjoint and give its third case. Every relation is thus
transported in both directions.

Each \(a_i\) meets five \(b\)'s and five \(c\)'s.
Each \(b_i\) meets five \(a\)'s and five \(c\)'s. A \(c_{ij}\) has neighbors
\(a_i,a_j,b_i,b_j\) and the six \(c\)'s on the complementary
four indices. All degrees are ten. The adjacent-pair cases have
the following unique common neighbors:
\[
\begin{array}{c|c}
\{a_i,b_j\},\ i\ne j&c_{ij}\\
\{a_i,c_{ij}\}&b_j\\
\{b_i,c_{ij}\}&a_j\\
\{c_{ij},c_{uv}\},\ \{i,j\}\cap\{u,v\}=\varnothing
&c_{\{1,\ldots,6\}\setminus\{i,j,u,v\}}.
\end{array}
\]
For the nonadjacent cases, \(a_i,a_j\) have the four \(b_t\)'s
with \(t\notin\{i,j\}\) and \(c_{ij}\) in common; exchange
\(a,b\) for the second such case. The pair \(a_i,b_i\) has the
five \(c\)'s containing \(i\). For \(a_i,c_{st}\) with
\(i\notin\{s,t\}\), the common neighbors are \(b_s,b_t\)
and the three \(c_{iu}\)'s with \(u\notin\{i,s,t\}\);
again exchange \(a,b\) for the other case. Finally,
\(c_{ij},c_{ik}\) have \(a_i,b_i\) and the three \(c\)'s
on the indices outside \(\{i,j,k\}\). These exhaust the pair
types and prove the four parameters.

There is a direct control on the ambiguous first mixed clause.
Replacing \(j=i\) at \(\nu=0\) by \(j\ne i\), while keeping
the other displayed rules, gives each \(A(i,0)\) twelve
\(B\)-neighbors and four \(A\)-neighbors, hence degree sixteen.
A graph isomorphism restricts to a bijection between the neighbor
sets of a vertex and its image. This degree-sixteen alternative
therefore has no isomorphism to the degree-ten graph proved here.
The control evaluates that alternative; it does not resolve the
overwritten source strokes.
\end{proof}

\begin{theorem}[All sixes and the complete automorphism group]
\label{cl:thm-sixes-group}
The sixes of \(\Gamma\) are exactly
\[
\begin{array}{ll}
\mathrm{I}& A=\{a_1,\ldots,a_6\},\qquad B=\{b_1,\ldots,b_6\};\\[2pt]
\mathrm{IIa}&\{a_i:i\in I\}\cup\{c_{jk}:j,k\in I^c,\ j<k\},\quad |I|=3;\\[2pt]
\mathrm{IIb}&\{b_i:i\in I\}\cup\{c_{jk}:j,k\in I^c,\ j<k\},\quad |I|=3;\\[2pt]
\mathrm{III}&\{a_i,b_i\}\cup\{c_{jk}:k\notin\{i,j\}\},\quad i\ne j.
\end{array}
\]
There are \(72\) sixes, and every vertex lies in \(16\) of them.
For \(r\in\mathcal R\), put \(s_r(x)=x+(xr)r\). The restriction
maps identify the group generated by these reflections, the group of
integral isometries of \(\mathcal L\) fixing \(\lambda\), and
\(\operatorname{Aut}(\Gamma)\). Their common order is
\[
72\cdot6!=51840=2^7\cdot3^4\cdot5.
\]
The inverse from a graph automorphism \(g\) to its integral isometry
is determined by
\[
E_i\longmapsto g(a_i),\qquad
H\longmapsto\frac{\lambda+\sum_i g(a_i)}3.
\]
The reflection group is already generated by
\(s_{r_1},\ldots,s_{r_6}\) from
Lemma~\ref{cl:lem-lattice-vectors}.
\end{theorem}
\sourcecredit{Grothendieck defines the graph automorphism group on
scan~12 and obtains its order on scan~13. For the sixes through
a vertex see scan~21 and for the exponent on scan~24 see
Proposition~\ref{cl:prop-source-factorization}.
The source's Picard and reflection method reappears
on pp.~42--43 and 54--56 \citep{GrothCote69}.}
\begin{proof}\label{cl:thm-sixes-group:proof}
The method classifies pairwise intersecting index pairs and then uses
the source's integral reflections to realize the entire graph action.
The adjacency table checks directly that every displayed set is an
independent set of six vertices.

A pairwise intersecting family of two-element subsets is a star or
is contained in a triangle. To prove this, choose two members
\(\{x,y\}\) and \(\{x,z\}\). A member avoiding \(x\) must be
\(\{y,z\}\). Any additional member meeting all three either
contains \(x\) and repeats one of the first two, or avoids \(x\)
and repeats the third. Thus a family of at least four distinct pairs
has a common center.

If a six contains \(a_i\) and \(b_k\), then \(k=i\), and no other
\(a\) or \(b\) can occur. The four remaining \(c\)-pairs use
the other five indices and intersect pairwise. They form the
four-edge star with a center \(j\ne i\), giving
type~III. A six with \(q\) vectors of type \(a\) and no \(b\)
requires \(6-q\) pairwise intersecting pairs on the remaining
\(6-q\) indices. A star on \(m\) indices has at most \(m-1\)
edges, and a nonstar has at most the three edges of a triangle.
Consequently either \(q=6\), or \(q=3\) with the full triangle
on the complement. These are types~I and IIa. Exchanging \(a,b\)
gives IIb and the other type~I. A six containing only \(c\)'s
would require six pairwise intersecting pairs on six indices, which
the same bound excludes. The list is exhaustive.

Its cardinality is
\(2+2\binom63+6\cdot5=72\). A fixed \(a_i\) lies in the
all-\(a\) six, in the \(\binom52=10\) type-IIa sixes whose
three-element set contains \(i\), and in the five type-III sixes
with that first index. This gives \(16\), and the same count
holds for \(b_i\). A fixed \(c_{uv}\) lies in four type-IIa
sixes, four type-IIb sixes, and eight type-III sixes: the star center
is \(u\) or \(v\), and the omitted first index has four choices
outside that pair. The check \(72\cdot6=27\cdot16\) agrees.

Each \(s_r\) is an integral involution. Expanding its bilinear
product cancels the two cross terms with \(r^2=-2\), so it is an
isometry, and \(\lambda r=0\) makes it fix \(\lambda\).
Lemma~\ref{cl:lem-lattice-vectors} then shows that it permutes
\(\Delta\) and preserves its graph. Let \(W\) be the group
these reflections generate. The roots \(E_i-E_j\) act by index
transpositions, so \(W\) contains all index permutations.

For a triple \(T\), set \(r_T=H-\sum_{i\in T}E_i\).
Computing the product with \(r_T\) gives
\[
\begin{array}{c|c}
a_i, i\in T&c_{T\setminus\{i\}}\\
a_i, i\notin T&a_i\\
b_i, i\in T&b_i\\
b_i, i\notin T&c_{T^c\setminus\{i\}}\\
c_{ij},\ \{i,j\}\subset T&a_{T\setminus\{i,j\}}\\
c_{ij},\ \{i,j\}\subset T^c&b_{T^c\setminus\{i,j\}}\\
c_{ij},\ |\{i,j\}\cap T|=1&c_{ij}.
\end{array}
\]
In the singleton subscripts the sole element is understood. Also
\(r_0=2H-\sum_iE_i\) gives a reflection interchanging \(a_i,b_i\)
and fixing each \(c_{ij}\). It belongs to the subgroup generated
by the triple reflections, since
\[
s_{r_T}(r_{T^c})=r_T+r_{T^c}=r_0,
\qquad s_{r_0}=s_{r_T}s_{r_{T^c}}s_{r_T}.
\]
The conjugacy identity follows by substituting the reflection formula
and using preservation of the pairing. Adjacent index transpositions
are the first five simple reflections. Their permutations conjugate
the sixth one to every triple reflection. Together with the displayed
formula for \(r_0\), they therefore generate all root reflections.

The action is transitive on the sixes. Reflection in \(r_T\) takes
\(A\) to the type-IIa six with \(I=T^c\). For
\(T=\{1,2,3\}\), applying next the reflection at
\(r_{\{1,4,5\}}\) gives
\[
\{a_6,b_6,c_{12},c_{13},c_{14},c_{15}\}.
\]
Index permutations give every type-III six. The reflection at
\(r_0\) gives \(B\) and exchanges the two type-II families.
Every member of the exhaustive list is reached.

An automorphism stabilizing \(A\) permutes its six elements. Its
permutation map has trivial kernel: \(b_i\) is the unique other
vertex adjacent to exactly the five members of \(A\setminus\{a_i\}\),
and \(c_{ij}\) is the unique other vertex adjacent there precisely
to \(a_i,a_j\). Thus fixing \(A\) pointwise fixes all vertices.
Every index permutation is already in \(W\), so the stabilizer
is exactly \(\mathfrak S_6\) with this restriction and its index
permutation inverse.

Given \(g\in\operatorname{Aut}(\Gamma)\), a reflection word
takes \(A\) to \(g(A)\). Compose with an index permutation to
make its action agree with \(g\) on each \(a_i\). The kernel
calculation then makes the two automorphisms equal. Hence every
graph automorphism comes from \(W\). Restriction from integral
isometries fixing \(\lambda\) is injective, since the \(a_i\)'s
and \(c_{12}\) span \(\mathcal L\); it takes values in graph
automorphisms by the two-equation characterization of \(\Delta\).
The reflection action proves surjectivity. For the inverse, the
identity \(3H=\lambda+\sum_i a_i\) yields the stated formula.
The reflection-word existence proves its integrality, and the basis
values prove both composites. Finally orbit--stabilizer gives
\(72\cdot6!=51840=2^7 3^4 5\).
\end{proof}

\subsection{What has to be marked?}
\label{cl:axioms69}

Scan~47 defines the graph by isomorphism with the standard
one. Scan~59 of cote~69 \citep{GrothCote69} starts again
from a list of incidences. To recover the same graph from
that list one must include independence inside each marked
six \citep[828 and question~30]{IVPro69Gram} \citep[M69-11]{IVRead69Gram}. Compare the reading of this passage by Claude Opus~5.5.

Indeed take disjoint six-element sets \(I,I'\) matched by a
bijection \(i\mapsto i'\). Reading clause (b) as in its
bracketed explanation, a cross pair is joined exactly when
unmatched. The outside vertices are indexed bijectively by
pairs \(J\subset I\). Each sees just \(J\) and its mates
in the two sixes, and two outside vertices are joined exactly
for disjoint labels. None of these requirements controls a
pair within \(I\) or within \(I'\). Adding just \(a_1a_2\)
to the standard graph keeps all the requirements but produces
two vertices of degree eleven. With independence added, the
map \(i\mapsto a_i,\ i'\mapsto b_i,\ J\mapsto c_J\) after
numbering \(I\) exhausts all vertex and edge types. Thus
the construction by nonlinked differences on scans~50--51
applies to every graph with this completed description.
In the sixes on scan~60, clause (iii) takes the pairs
\emph{in} \(I\smallsetminus K\). Subtracting the set of all
pairs in \(I\) would leave no pairs at all
\citep[K69-02, S07--S09]{IVK69Pairs}.

This gives the equivalences on scans~48 and~60 explicitly.
An isomorphism carrying one marked six to another is
determined by the bijection on those six vertices. Each
mate is recovered by its five neighbors there, and each
remaining vertex by its two. Every bijection extends by
these rules, by Theorem~\ref{cl:thm-sixes-group}. Hence the
groupoid of graphs with a chosen six is equivalent to that of
six-element sets. Numbering the six gives a unique isomorphism
between any two such objects. On a given graph the numberings
of all sixes form a torsor by composition on the left by its
automorphisms and on the right by those of the standard graph.
For an unordered pair of opposite sixes the intrinsic sets are
the six matched pairs and the two sides. Their product indexes
the twelve marked vertices and two-subsets of the first set
index the remaining fifteen. Independent bijections on the two
sets extend uniquely. This proves the product description for
an unordered bibase. Ordering its sides removes precisely the
interchange of the two sides.

\begin{proposition}[Opposition, roots and the bibase stabilizer]
\label{cl:prop-bibases}
For a six \(S\), define
\[
S^*=\{d\in\Delta:\#\{s\in S:d\sim s\}=5\},\qquad
\alpha_S=\frac{2\lambda-\sum_{d\in S}d}{3}.
\]
The map \(S\mapsto\alpha_S\) is a bijection from the \(72\)
sixes to \(\mathcal R\). The set \(S^*\) is a disjoint six,
\((S^*)^*=S\), and \(\alpha_{S^*}=-\alpha_S\). The reflection
\(s_{\alpha_S}\) sends \(S\) to \(S^*\).

The \(36\) unordered pairs \(\{S,S^*\}\) are the bibases.
For the standard pair \(\{A,B\}\), the map
\[
(\mathbf Z/2\mathbf Z)\times\mathfrak S_6
\xrightarrow{\sim}\operatorname{Stab}_W\{A,B\},
\qquad (\epsilon,\sigma)\longmapsto s_{r_0}^{\epsilon}w_\sigma
\]
is an isomorphism. Its inverse records whether the two sixes were
exchanged and then the index permutation. Every bibase stabilizer
has order \(1440\).
\end{proposition}
\sourcecredit{See scans~21 and~72 \citep{GrothCote69}. On scan~72
the two sides and six matched pairs give \(\mathfrak S_2\times\mathfrak S_6\),
as the margin suggests. The transcription has \(\mathfrak S_2\) for the
second factor too \citep[K69-11]{IVSA04Marks}.}
\begin{proof}\label{cl:prop-bibases:proof}
The method is the source's opposition and reflection construction,
checked on the complete six list. For the five cases consisting of
the two type-I sixes, IIa, IIb and III, the formula for \(\alpha_S\)
gives respectively
\[
r_0,\quad -r_0,\quad H-\sum_{i\in I}E_i,
\quad -H+\sum_{i\in I^c}E_i,
\quad E_j-E_i.
\]
These are exactly the enumerated roots, each once. The formula is
equivariant for every isometry fixing \(\lambda\).

The adjacency table gives \(A^*=B\) and \(B^*=A\). The defining
neighbor count commutes with every graph automorphism. For \(S=wA\),
therefore, \(S^*=wB\), independently of the choice of \(w\).
It follows that \(S^*\) is a disjoint six and that opposition is
an involution. The reflection at \(r_0=\alpha_A\) exchanges
\(A,B\); conjugating by \(w\) gives
\(s_{\alpha_S}=ws_{r_0}w^{-1}\), which sends \(S\) to \(S^*\).
The root formula gives \(\alpha_{S^*}=-\alpha_S\). Equivalently,
each \(d\in S\) has its matched partner \(d+\alpha_S\); the
pairing table transported from \(A,B\) gives
\(d_i(d_j+\alpha_S)=1-\delta_{ij}\).

The opposition involution has no fixed six because its two members
are disjoint. The quotient map \(S\mapsto\{S,S^*\}\) has exactly
the two indicated preimages, proving the count \(36\). Index
permutations fix \(r_0\), so they commute with its reflection.
This proves that the displayed product map is a homomorphism.
An element with nonzero swap flag exchanges the two disjoint sixes;
an element with zero flag acts faithfully by its permutation of
\(A\). Hence the map is injective. Any stabilizer either preserves
\(A\), when it is an index permutation, or exchanges \(A,B\),
when composition with \(s_{r_0}\) is an index permutation. This
proves surjectivity and the stated inverse. Sending the nonzero
element of \(\mathbf Z/2\mathbf Z\) to the transposition of a
two-element set identifies that factor with \(\mathfrak S_2\).
The order is \(2\cdot6!=1440\). Conjugation by an element taking
\(A\) to a specified six supplies the same statement for every
bibase, including its forward and inverse stabilizer maps.
\end{proof}

\paragraph{Reading the two sixes from one difference.}
\label{cl:difference69}
Compare scans~50--54 \citep{GrothCote69}
with \citet[Lemma~9.1.1 and Proposition~9.1.3]{IVDolgachevTopics}
and \citep[823--824]{IVPro69Gram}. An efficient way to
read the lists is to start with \(r_0=2H-\sum E_i\).
Its intersections with \(a_i,b_i,c_{ij}\) are respectively
\(1,-1,0\). Transport by the reflections in
Theorem~\ref{cl:thm-sixes-group} and the preceding proposition
gives the rule for every \(r\). The two sixes are the vertices
with \(rd=1\) and \(rd=-1\), in that order. The reflection
adds \(r\) on the first six, subtracts it on the second and
fixes the remaining fifteen vertices. In particular any
presentation \(r=e-d\) by nonlinked vertices has \(rd=1\)
and is one of these six presentations. This answers the
exhaustion question on scan~52 by the reflection argument
on that sheet. The sign needed for \(x\mapsto x+(xr)r\)
is \(r^2=-2\), as on scan~50.

For example, for \(r=E_i-E_j\) with \(i\ne j\), the first
six is \(a_j,b_j,c_{ih}\) for \(h\notin\{i,j\}\).
The \(a_i\) in the corresponding list on scan~52 would be
joined to \(b_j\). As on scan~50, the paired six is
\(a_i,b_i,c_{jh}\). Across these lists, linkage requires
\emph{unequal} positions. The shared label on a pair of
matched vertices ranges from one to six
\citep[K69-02, U01--U03]{IVK69Pairs}
\citep[scans~50--53]{IVRead69Gram}.

\paragraph{The root basis and the normalization.}
\label{cl:simple69}
The expansions on scans~54--56 also show why this is a
simple system. Write \(r_{ij}=E_i-E_j\), allowing
\(r_{ii}=0\). For \(i<j\) this is
\(r_i+\cdots+r_{j-1}\), and for \(i<j<h\)
\[
 H-E_i-E_j-E_h=r_6+r_{1i}+r_{2j}+r_{3h}.
\]
The last summand is fixed by \(E_3-E_h\) even where its
first subscript is doubtful \citep[K69-02, S02]{IVK69Pairs}
\citep[K69-05]{IVSA04Marks}. The last positive root \(r_0\)
is the sum from complementary triples. Thus every root in the
list of Lemma~\ref{cl:lem-lattice-vectors} has coefficients
all nonnegative or all nonpositive.

Finally let \(b\) be an invariant integral symmetric form with
\(b(r_i,r_i)=-2\). Invariance under \(s_{r_i}\) gives
\[
 b(r_i,r_j)=b(-r_i,r_j+(r_ir_j)r_i)
           =-b(r_i,r_j)+2r_ir_j.
\]
We can cancel two over the integers. Hence the form is exactly
the intersection form, as claimed on scan~54
\citep[825]{IVPro69Gram}. This last argument concerns the
integral root lattice, while the rank-seven graph quotient
above was valid over every coefficient ring.

\begin{proposition}[The three positions and the source factorization]
\label{cl:prop-source-factorization}
For a fixed vertex \(d\), the numbers of sixes with
\(d\in S\), \(d\in S^*\), and \(d\notin S\cup S^*\) are
\(16,16,40\), respectively. The action on pairs \((d,S)\) with
\(d\notin S\cup S^*\) is transitive. The pair \((c_{12},A)\)
has stabilizer
\(\mathfrak S_{\{1,2\}}\times\mathfrak S_{\{3,4,5,6\}}\),
with its literal index action, so
\[
|W|=(27\cdot40)(2\cdot4!)=2^7\cdot3^4\cdot5.
\]
\end{proposition}
\sourcecredit{For the three positions see
\citep[scan~21]{GrothCote69}. The product on scan~24
gives the order on scan~13. Its last expression, transcribed as
\(27\cdot3^3\cdot5\), does not. Scan~29 gives the correct
factorization \citep[K69-04]{IVSA04Marks}.
For the corresponding question with a whole triangle marked
see \S\ref{trialitarian:positions}.}
\begin{proof}\label{cl:prop-source-factorization:proof}
The method follows the source's orbit count with the exact opposition
map. Theorem~\ref{cl:thm-sixes-group} gives the first count \(16\),
and the opposition bijection gives the second. The cases are disjoint
because a six and its opposite are disjoint, leaving
\(72-16-16=40\). For the standard six \(A\), the outside
vertices are precisely the fifteen \(c_{ij}\)'s. Its stabilizer
\(\mathfrak S_6\) acts transitively on them, and the subgroup
fixing \(c_{12}\) consists exactly of permutations preserving
\(\{1,2\}\) and its complement. Restriction to those two sets
is the displayed product isomorphism; its inverse takes the disjoint
union of the two permutations.

Transitivity on sixes, followed by this stabilizer action, proves
transitivity on the pairs. The coset map sends
\(w\operatorname{Stab}(c_{12},A)\) to \((wc_{12},wA)\).
Equality of images is exactly equality of cosets, proving both
well-definedness and injectivity; transitivity proves surjectivity.
Every vertex belongs to a six, so transitivity on sixes and their
permutation stabilizers also proves vertex transitivity. The number
of pairs is consequently \(27\cdot40=72\cdot15\). Multiplying
by the stabilizer order \(2\cdot4!\) gives the formula. Its
factorization has four factors of three because
\(27=3^3\), \(40=2^3\cdot5\), and \(2\cdot4!=2^4\cdot3\).
\end{proof}

\subsection{Which five skew lines admit a sixth?}
\label{cl:extensions69}
Four mutually skew lines on the surface determine a unique six.
Yet there are \emph{three} ways to add a fifth line. What happens
if we choose the line outside that six?

This is the branch in Grothendieck's diagram on scan~67
\citep[scans~60--62 and 67--72]{GrothCote69}.
Compare the double-sixes of
\citet[Theorem~9.1.3 and Proposition~9.1.4, pp.~476--477]{DolgachevCAGAuthorDraft}
and the maximal cliques of \citet{ivBrouwerSchlafli}. Brouwer
takes skew lines adjacent. Here adjacency means intersection,
so his cliques are our independent sets. We shall also use the
two descriptions of triples in
Theorems~\ref{thm:cubic-partition-groupoid}
and~\ref{thm:cubic-triad-hexagons}.

\begin{proposition}[The two choices of type at the fifth line]
\label{cl:fives69}
An independent set of five lines either extends uniquely to a
six or consists of all the common neighbors of a unique skew
pair. The latter sets, Grothendieck's half-stars, are maximal.
There are respectively \(432\) and \(216\) such sets. The
group \(W\) is transitive on each type, even with its five
members ordered.
\end{proposition}
\sourcecredit{For the extension counts and their relation to
ordinary hexagons see \citep[M69-12]{IVRead69Six},
\citep[829--830]{IVPro69Six}, \citep[R69-05]{IVSA04Marks},
\citep[K69-02, P08--P10 and K69-03, scans~68--72]{IVK69Pairs}
and the reading by Claude Opus~5.5.}
\begin{proof}\label{cl:fives69:proof}
First mark two skew lines \(x,y\), in order. There is a unique
six \(S\) in which \(x\) has mate \(y\) on the opposite side.
Indeed \(y-x\) is a root, and hence is \(\alpha_S\) for a
unique \(S\) by Proposition~\ref{cl:prop-bibases}. For
\(\alpha_S=r_0\) the vertices \(d\) with \(dr_0=1\)
are precisely the \(a_i\). Transporting this test to
\(\alpha_S\) gives \(x\in S\), since \(x(y-x)=1\).
Thus the pair may be taken to be \(a_6,b_6\). The ten other
lines skew to both are the \(c_{ij}\) on the first five
indices, permuted transitively by \(\mathfrak S_5\).

Now let \(T\) be an independent triple. By Theorem~\ref{thm:cubic-sixers-weyl-action}
it lies in exactly two sixes and we may take \(T=\{c_{12},c_{23},c_{31}\}\).
Write \(N_j(X)\) for the lines outside \(X\) meeting exactly \(j\) members
of \(X\). The lines skew to all three form the hexagon
\[
  N_0(T)=\{a_4,a_5,a_6\}\amalg\{b_4,b_5,b_6\}.
\]
Each of its alternating triples completes \(T\) to a six.
Each possible fourth line therefore selects just one of these
sixes. The two parts can be exchanged by \(s_{r_0}\), and
indices \(4,5,6\) can be permuted freely, all while fixing
\(T\) pointwise.

Number the selected six so the four chosen lines become
\(J=\{a_1,a_2,a_3,a_4\}\). The possibilities for the
fifth line are \(a_5,a_6,c_{56}\). Each of the first two
leaves just the other available. The third meets both and
leaves none. Moreover the lines meeting every member of
\(J\) are \(b_5,b_6\), the respective mates of \(a_5,a_6\).
Both meet \(c_{56}\). Conversely the common neighbors of
\(b_5,b_6\) are exactly \(J\cup\{c_{56}\}\). This proves the
bijection by taking common neighbors in either direction.
In the first pair model the half-star is
\(\{c_{i6}:1\le i\le5\}\).

The ordered four lines can always be carried to the indicated
ones by the action on numbered sixes. Interchanging indices
\(5,6\) exchanges the two extendible choices and fixes the
third. Thus both assertions of transitivity follow. In order,
the successive numbers of choices are
\[
  27,\quad16,\quad10,\quad6,\quad
  \underbrace{2}_{\text{extendible}}\ +\
  \underbrace{1}_{\text{maximal}} .
\]
They give \(27\cdot16\cdot10\cdot6=25920\) ordered fours.
Multiplication by two or one, then division by \(5!\), gives
the stated counts. A six admits no further line, as every
outside vertex meets two or five of its members.
\end{proof}

\paragraph{Which involution?}
\label{cl:markedthree69}
The hexagon \(N_0(T)\) lies in a unique double-six
(Proposition~\ref{prop:cubic-triad-double-six-core}). Its
two rows are different from the two sixes containing \(T\).
In the displayed model it is \(\{A,B\}\). Of its six
matched pairs, three are used by the hexagon. Write \(K'\)
for their indices and \(K\) for the other three. Then
\[
 T=\{c_{ij}:\{i,j\}\subset K,\ i\ne j\},\qquad
 N_3(T)=\{c_{45},c_{56},c_{46}\}
 \quad(K=\{1,2,3\}).
\]
Thus a double-six and a \emph{chosen} three-subset of its
matched pairs recover \(T\). This gives \(36\binom63=720\).
In the count on scan~69 the factor \(1/2\) forgets the
ordering of the two rows. Identifying \(K\) with \(K'\),
as suggested by Claude Opus~5.5, would give
the \(360\) unordered pairs of opposed triples instead.
On scan~70 the last subscript is transcribed as \(61\).
That pair shares an index with \(12\) and \(31\), so cannot
meet both lines. The third pair must be \(46\). On scan~69
the three primed labels are single indices in the model
\citep[K69-09--10]{IVSA04Marks}.

Swapping rows fixes all fifteen pair vertices. It commutes
with both groups of index permutations. In particular
\[
 \operatorname{Stab}_W(T)
   =\langle s_{r_0}\rangle\times\mathfrak S_K
                          \times\mathfrak S_{K'} .
\]
This is the direct product on scans~69--70. The factor exchange
proposed for this stabilizer in \citep[item~735, K69-03, entry~3]{IVPro69Six}
sends \(T\) to \(N_3(T)\). It preserves the \emph{pair} of opposed
triples, whereas the row swap fixes \(T\) pointwise. Ordering \(T\)
removes precisely the \(\mathfrak S_K\) factor.
All these actions are intrinsic. The rows and the two
distinguished sets of indices are recovered from \(T\), and
arbitrary bijections on these data extend uniquely by the
double-six description above.

Two other descriptions on scans~70--71 are now immediate.
The operation \(T\mapsto N_0(T)\) has inverse
\(H\mapsto N_0(H)\) on ordinary hexagons. For the other
hexagon \(N_2(T)\) the inverse counts \emph{four} neighbors
(Theorem~\ref{thm:cubic-ordinary-hexagon-inverse}).
Also \(T\) is exactly the intersection of its two sixes.
For a first six \(A\), the second meets it in three lines
precisely in type~IIa of Theorem~\ref{cl:thm-sixes-group}.
These are exactly the roots \(\alpha\) with \(r_0\alpha=-1\)
in the table of Proposition~\ref{cl:prop-bibases}. Thus
intersection identifies triples with unordered root pairs
at \(60^\circ\) in the positive metric.

\paragraph{Two disjoint sixes need not be opposite.}
\label{cl:angles69}
The question in the margin of scan~70 is answered on scan~90
\citep{GrothCote69}. Take the first six to be \(A\). Compare
the lists in Theorem~\ref{cl:thm-sixes-group} and
Proposition~\ref{cl:prop-bibases}. With \(\alpha=\alpha_S\),
one obtains the whole table at once
\citep[831]{IVPro69Weights} \citep[K69-04, P3 and R3]{IVK69Pairs}
\citep[scans~90--93]{IVRead69Weights}
\citep[scan~90]{IVSA04Marks}.
\[
 \begin{array}{c|rrrrr}
 S&A&\mathrm{IIa}&\mathrm{III}&\mathrm{IIb}&B\\ \hline
 |A\cap S|&6&3&1&0&0\\
 r_0\alpha&-2&-1&0&1&2\\
 \text{angle}&0&60^\circ&90^\circ&120^\circ&180^\circ\\
 \text{number}&1&20&30&20&1
 \end{array}
\]
Indeed the cosine is \(-r_0\alpha/2\), using the positive
metric. Among the \(21\) sixes disjoint from \(A\), only
\(B\) has every member meeting five members of \(A\).
For a different first six, transport the table by \(W\).
Thus the \(72\) diagonal entries stand apart. Unordered
distinct pairs number \(720,1080,720,36\) in order of
increasing angle. The six roots of an \(A_2\) plane have
six unordered pairs at \(60^\circ\). Every such pair spans
one of these planes, giving the \(120\) planes of
Theorem~\ref{thm:cubic-grids-root-planes}. Its formula
\eqref{eq:cubic-grid-plane-maps} finds the corresponding
grid by taking the nine lines perpendicular to the plane.
Compare the complementary graph convention in \citep{ivBrouwerSchlafli} with the reading of the leaf by Claude Opus~5.5.

For arbitrary labels the products on scan~64 follow from
\(E_iE_j=-\delta_{ij}\). For triples \(T,U\) of indices
write \(r_T=H-\sum_{i\in T}E_i\). Then
\[
 \begin{aligned}
 r_{ij}r_{pq}&=-\delta_{ip}+\delta_{iq}+\delta_{jp}-\delta_{jq},\\
 r_{ij}r_T&=[i\in T]-[j\in T],\qquad r_T r_U=1-|T\cap U|,\\
 r_0r_{ij}&=0,\qquad r_0r_T=-1.
 \end{aligned}
\]
Brackets take values zero and one. For just one common
index the negative sign in the first line requires equality
in the same position. The formula includes the diagonal as
well \citep[K69-02, S14--S15]{IVK69Pairs}
\citep[K69-08]{IVSA04Marks}.

\paragraph{Reading the table of stabilizers.}
\label{cl:table69}
Here \(G\) preserves the chosen set and \(G_0\) fixes its
members individually. The last columns list orbit lengths
on all \(27\) lines, with superscripts for multiplicities.
The signs \(+\) and \(-\) distinguish extendible fives and
half-stars respectively.
\[
\begin{array}{c|r|rr|ll}
 n&\text{sets}&|G|&|G_0|&G&G_0\\ \hline
 1&27&1920&1920&1,10,16&1,10,16\\
 2&216&240&120&2,5,10,10&1^2,5^3,10\\
 3&720&72&12&3,3,6,6,9&1^3,2^3,3^4,6\\
 4&1080&48&2&1,2,2,4,4,6,8&1^{15},2^6\\
 5^+&432&120&1&1^2,5^3,10&1^{27}\\
 5^-&216&240&2&2,5,10,10&1^{15},2^6\\
 6&72&720&1&6,6,15&1^{27}
\end{array}
\]
To see the first row, the five pairs through a vertex and
the parity class of sections in Lemma~\ref{ivl:parity}
admit all even bit changes and all five-index permutations
after a section is chosen. Adjacency of two sections means
distance four. These \(16\cdot120\) symmetries exhaust the
stabilizer by its order. For two lines use \(a_6,b_6\).
Permute the first five indices and allow the row swap for
the unordered pair. A half-star has the same stabilizer,
but fixing its five members leaves only the row swap.

For three lines separate the two rows over \(K,K'\) and
the pairs within \(K\), within \(K'\) and across the two.
With \(K\) fixed pointwise the row vertices above it form
three orbits of size two. The cross pairs form three orbits
of size three and the pairs in \(K'\) a fourth. For four
or more lines in a six, its uniqueness reduces the action to
permutations of the chosen and remaining indices separately.
For four lines, for instance, the pairs within, outside and
across the chosen indices number \(6,1,8\). The two rows
each split as \(4+2\). These same models give the groupoids
of marked graphs on scans~61--62 and~68--72 by allowing
bijections of the indicated finite sets, with the parity
torsor retained for a single vertex.

This accounts for several cramped entries on scan~62
\citep[K69-02, S11--S13 and M06]{IVK69Pairs}
\citep[830]{IVPro69Six}
\citep[R69-15]{IVSA04Marks}. Compare the reading of scan~62 by Claude Opus~5.5.
The ordered triple has three two-element orbits. The
ordered four count requires division by \(4!\) to give
\(1080\). The half-star takes the count and orbits of an
\emph{unordered} skew pair, even where the count looks
like \(15\) and the orbit list is that of an ordered pair.
Similarly, on scan~68 it is the six that has the full
\(\mathfrak S_6\) of label permutations
\citep[K69-03, S1 and S3]{IVK69Pairs}.
The final filled rows of scan~62 change the object. A
\emph{triade} there is a partition into three grids.
Theorem~\ref{thm:cubic-partition-groupoid} gives \(40\)
partitions, \(240\) ordered partitions and \(120\) marked
grids. Their vertex orbits are respectively \(27\),
\(9+9+9\) and \(9+18\), by permutations within and between
the three coordinate sets.

\section{The root projection and the exact sum identities}

\begin{theorem}[The image, pairing and root differences]
\label{cl:thm-projection}
The map
\[
i:\Delta\longrightarrow\lambda^\perp\cap\mathcal L,
\qquad i(d)=3d-\lambda
\]
is a bijection onto
\[
\Delta'=\{x\in\mathcal L:\lambda x=0,\ x^2=-12,
                                      \ x+\lambda\in3\mathcal L\},
\]
with inverse \(x\mapsto(x+\lambda)/3\). For \(d,d'\in\Delta\),
\[
i(d)i(d')=9dd'-3.
\]
Thus distinct linked vertices have projected product \(6\), and
distinct nonlinked vertices have projected product \(-3\). The
complete root-difference formula is
\[
3\mathcal R
=\{x'-x:x,x'\in\Delta',\ xx'=-3\}.
\]
Linked differences have square \(-36\), while differences in this
display have square \(-18\).
\end{theorem}
\sourcecredit{The actual map and the correct expansion
\(9dd'-3\) occur on scan~57; its two linked-value uses of
\(9\) require \(6\). The unrestricted difference formula on
p.~58 requires the displayed domain
\citep{GrothCote69}. The image here is bound to the named
twenty-seven classes and its proved congruence, without importing an
unresolved surrounding source-domain claim.}
\begin{proof}\label{cl:thm-projection:proof}
The method is the source's integral projection and the coordinate
enumeration already proved. Since \(\lambda^2=3\),
\(\lambda d=1\) and \(d^2=-1\), direct expansion gives
\(\lambda i(d)=0\), \(i(d)^2=-12\), and the asserted pairing
formula. The image satisfies the congruence. Conversely, for a vector
in the displayed target, put \(d=(x+\lambda)/3\). The congruence
gives integrality, while
\[
\lambda d=1,\qquad d^2=\frac{-12+3}{9}=-1.
\]
Lemma~\ref{cl:lem-lattice-vectors} puts \(d\) in \(\Delta\).
The two formulas are inverse. Their pairing calculation gives the
linked and nonlinked values, including the control
\(i(a_1)i(b_2)=6\).

For a distinct nonlinked pair, the vector \(d'-d\) is orthogonal
to \(\lambda\) and has square \(-2\). Every root is obtained,
as the following examples covering all root types show:
\[
E_i-E_j=a_i-a_j,\qquad
H-E_i-E_j-E_k=c_{ij}-a_k,\qquad
2H-\sum_iE_i=b_i-a_i.
\]
The indices in the middle formula are distinct; reverse the pairs
for negative roots. The adjacency table makes every such pair
nonlinked. The identity
\(i(d')-i(d)=3(d'-d)\) proves both inclusions in the stated set
equality. A linked pair has \((d'-d)^2=-4\), and its projected
difference has square \(-36\). The nonlinked value is \(-18\).
The diagonal difference is zero. These controls specify exactly why
neither linked pairs nor diagonal pairs belong to the displayed
root-difference domain.

The congruence condition also has a direct control. The vector
\[
z=2(E_1-E_2)+(E_3-E_4)+(E_5-E_6)
\]
has \(\lambda z=0\) and \(z^2=-12\). Its \(E_2\)-coefficient
in \(z+\lambda\) is \(-3\), but its \(E_1\)-coefficient is
\(1\), so \(z+\lambda\notin3\mathcal L\). It is outside
\(\Delta'\) by the actual inverse formula. This evaluates the
unrestricted norm set and explains the restriction to a subset
inserted on scan~57.
\end{proof}

\begin{corollary}[The five linked pairs and their common sum]
\label{cl:cor-linked-pairs}
The ten neighbors of each \(a\in\Delta\) form five linked pairs
\(\{d,e\}\), and every such pair satisfies
\[
d+e=\lambda-a,
\qquad i(d)+i(e)=-i(a).
\]
For \(a=b_i\), these pairs are \(\{a_j,c_{ij}\}\), \(j\ne i\),
and their common sum is
\[
a_j+c_{ij}=H-E_i=\lambda-b_i.
\]
It has square zero and product two with \(\lambda\).
\end{corollary}
\sourcecredit{The linked-pair display on scan~83 has the
right side \(\eta-\zeta_j\) where the fixed index requires
\(\eta-\zeta_i\) \citep{GrothCote69}. Here the source
\(\eta\) is carried to \(H\), and \(\zeta_i,\zeta_i'\) are
carried to \(a_i,b_i\). }
\begin{proof}\label{cl:cor-linked-pairs:proof}
The method is addition in the source Picard basis, checked by the
intersection homomorphism. For \(a=b_i\), its neighbors are exactly
\(a_j,c_{ij}\), \(j\ne i\). Within them,
\(a_jc_{ik}=\delta_{jk}\), while distinct \(a\)'s have product
zero and \(c_{ij}c_{ik}=0\) for \(j\ne k\). These are exactly
the five disjoint linked pairs, and
\(E_j+(H-E_i-E_j)=H-E_i=\lambda-b_i\).

For \(a=a_i\), the neighbors are \(c_{ij},b_j\), \(j\ne i\),
with linked pairs \(\{c_{ij},b_j\}\). Their sum is
\(\lambda-a_i\). For \(a=c_{ij}\), put
\(J=\{1,\ldots,6\}\setminus\{i,j\}\). Its neighbors are
\(a_i,a_j,b_i,b_j\) and the six \(c_{rs}\) on pairs in \(J\).
The linked pairs are \(\{a_i,b_j\}\), \(\{a_j,b_i\}\), and
the three pairs \(\{c_{rs},c_{uv}\}\) whose index pairs partition
\(J\). Every sum is
\(2H-\sum_{r\in J}E_r=\lambda-c_{ij}\). The adjacency table
checks that no other pair of those neighbors is linked.

Projection now gives
\(i(d)+i(e)=3(d+e)-2\lambda=\lambda-3a=-i(a)\).
Conversely this projected identity gives
\(3(d+e+a-\lambda)=0\), and the free abelian group
\(\mathcal L\) has no element of order three; hence it gives the
original sum. For the source index control with \(j\ne i\), the
actual sum has \((H-E_i)E_i=1\), whereas
\((H-E_j)E_i=0\). The homomorphism \(v\mapsto vE_i\) therefore
separates the printed value from the actual sum. Finally
\((H-E_i)^2=0\) and \(\lambda(H-E_i)=2\), as asserted.
\end{proof}

\subsection{Which twenty-seven does the root system remember?}
\label{cl:minuscule69}

Suppose the cubic surface and its marking have been forgotten.
Can one recover the lines from the roots alone? This is
Grothendieck's question at the turn of scans~57--58 in cote~69
\citep{GrothCote69}. The root system gives two sets of
twenty-seven. To select one, choose a nonzero class of the
weight lattice modulo the root lattice
\citep[826--827 and question~29]{IVPro69Weights}
\citep[M69-10]{IVRead69Weights}.
For the minuscule interpretation compare
the reading by Claude Opus~5.5 with
\citet[Definition~30.1, Proposition~30.16 and
\S30.4, pp.~158, 163--164]{IVEtingofMIT}.

Here is the construction, including the scale. Put
\(Q=\lambda^\perp\cap\mathcal L\) with the positive form
\(\langle x,y\rangle=-xy\), and \(P=Q^\vee\) inside its rational
span. The matrix of Lemma~\ref{cl:lem-lattice-vectors} has
determinant three. Indeed eliminating the two arms of length
two and the arm of length one gives
\(3\cdot3\cdot2(2-2/3-2/3-1/2)=3\).
For \(d\in\Delta\), put \(v_d=d-\lambda/3\).
Pairing with \(Q\) shows \(v_d\in P\). Its class is nonzero
since the coefficient of each \(E_i\) is nonintegral.
All \(v_d\) have that class since their differences lie in \(Q\).

Conversely any \(v\) in the class of \(v_{a_1}\) gives
\(d=v+\lambda/3\in\mathcal L\) with \(\lambda d=1\).
In the diagonal coordinates of \(\mathcal L\) one has
\(d^2\equiv\lambda d\pmod2\). Hence
\[
 d^2=\tfrac13-\langle v,v\rangle\leq\tfrac13,\qquad
 d^2\text{ odd},\qquad \langle v,v\rangle\geq\tfrac43.
\]
Equality is equivalent to \(d\in\Delta\) by the same lemma.
So we may take the shortest vectors in the chosen class.
Two distinct ones are linked precisely when
\(\langle v,v'\rangle=-2/3\). Negating gives the other class.
Multiplication by three recovers the normalization of
Theorem~\ref{cl:thm-projection}, with linked intersection
product \(6\) and nonlinked product \(-3\)
\citep[K69-06--07 and R69-14]{IVSA04Marks}.

Minimality forces \(|\langle v,r\rangle|\leq1\) for every
root \(r\), by comparison with \(v\pm r\). This is the minuscule
test since roots here have length squared two. The two dominant
representatives are \(v_{b_1}\) and \(-v_{a_6}\). Their pairings
with the six simple roots are the first and fifth unit rows
respectively. This is the long-end choice on scan~57.
Each class of shortest vectors is one Weyl orbit. Reflection
in \(d'-d\) interchanges nonlinked vertices, and any linked
pair has a common nonneighbor since each vertex has only ten
neighbors. Every root reflection acts trivially on \(P/Q\),
whereas \(-1\) exchanges the two nonzero classes. A root
automorphism fixing a class acts on its graph, hence agrees
there with a Weyl element by Theorem~\ref{cl:thm-sixes-group}.
The differences span \(Q\), so the two actions agree everywhere.
Thus \(\operatorname{Aut}(\mathcal R)=W(E_6)\times\{1,-1\}\).
The extra generator on scan~58 must carry the minus sign.

\paragraph{How to read the weight table.}
\label{cl:coordinates69}
The distinction between the two orbits is particularly
useful on scans~91--93 \citep{GrothCote69}. Changing the
six to its mate translates each of its six lines by the
\emph{same root}. Negating the projected points would take
us out of the orbit altogether.

First fix the coordinates on scans~54--56 and~63--64.
The sum \(3(r_1+r_2+r_3)+2r_4+r_5\) on the working sheet
gives \(3E_1-E_4-E_5-E_6\), since \(2r_4=2E_4-2E_5\)
and \(r_5=E_5-E_6\). The coefficient beside the latter
difference on scan~63 is uncertain
\citep[K69-02, M05]{IVK69Pairs}. For the change from
\(r_{123}\) to \(r_{456}\) we need
\(E_1+E_2+E_3-E_4-E_5-E_6\). The excess in the working
sum is \(2r_1+r_2\). Thus in simple-root coordinates
\[
 r_{456}=(1,2,3,2,1,1),\qquad
 r_0=r_{123}+r_{456}=(1,2,3,2,1,2).
\]
The second vector has height eleven. The coefficient three of
\(r_3\) in the first gives the index three in
Proposition~\ref{prop:cubic-root-basis-index-three}.
Compare \citep[K69-02, S16--S17]{IVK69Pairs},
\citep[item~736]{IVPro69Weights} and the reading by Claude Opus~5.5.

Extend the tilde linearly by
\(\widetilde x=3x-(\lambda x)\lambda\). This agrees with
\(i\) on line classes and gives
\(\widetilde H=3H-3\lambda=-3r_0\).
The table uses \emph{negative} coordinates
\(u_j=-\widetilde a_j\), \(u'_j=-\widetilde b_j\).
All its entries follow by subtraction in \(\mathcal L\)
\citep[832]{IVPro69Weights}
\citep[R69-16 and K69-13]{IVSA04Marks}.
\[
 \begin{aligned}
 u_1&=r_0+r_6-2r_1-r_2,&
 u_{j+1}&=u_j+3r_j\quad(1\le j<6),\\
 u'_j&=u_j-3r_0,&
 -\widetilde c_{jk}&=3r_0-u_j-u_k\quad(j<k).
 \end{aligned}
\]
For the first equality expand \(\lambda-3E_1\).
The second uses \(a_j-a_{j+1}=r_j\), the third
\(b_j-a_j=r_0\) and the last \(c_{jk}=H-a_j-a_k\).
In particular these formulas supply all twenty-seven rows.
\[
 \begin{array}{c|rrrrrr|rrrrrr}
 &\multicolumn{6}{c|}{u_j}&\multicolumn{6}{c}{u'_j}\\
 j&r_1&r_2&r_3&r_4&r_5&r_6&r_1&r_2&r_3&r_4&r_5&r_6\\\hline
 1&-1&1&3&2&1&3&-4&-5&-6&-4&-2&-3\\
 2&2&1&3&2&1&3&-1&-5&-6&-4&-2&-3\\
 3&2&4&3&2&1&3&-1&-2&-6&-4&-2&-3\\
 4&2&4&6&2&1&3&-1&-2&-3&-4&-2&-3\\
 5&2&4&6&5&1&3&-1&-2&-3&-1&-2&-3\\
 6&2&4&6&5&4&3&-1&-2&-3&-1&1&-3
 \end{array}
\]
Only column \(j\) changes from \(u_j\) to \(u_{j+1}\).
Thus the second entry of \(u_6\) is \(4\), where scan~91 is
transcribed as \(9\) \citep[reading flag on scan~91]{IVRead69Weights}.
The third entry of \(u_5\) must be \(6\), where scan~93 appears to give \(5\) \citep[K69-04, reading question at scan~93]{IVK69Pairs}.
The interpretation by Claude Opus~5.5 gives these
unprimed values and the correct rule for priming. To see the
extent of the sign discrepancy on the leaf, start with the
corrected \(u_j\) and \emph{add} \(3r_0\). This reproduces
the first four primed rows there. In column five the last
two would then be \(4,7\), where the leaf reads \(7,10\).
Subtraction gives \(-2,1\), as above.

\paragraph{The cancelled calculation on scan~92.}
\label{cl:center69}
The following check separates two symmetries appearing on
the sheet \citep[scan~92]{IVRead69Weights}. Compare the reading of this sheet by Claude Opus~5.5. Work first over \(\mathbb Q\).
Write \(Z=\sum E_i\). For \(x=aH+bZ+E_i\), the equation
\(\lambda x=1\) gives \(a=-2b\). Then \(x^2+1=-2b(b+1)\),
giving \(a_i,b_i\). For \(x=aH+bZ-E_i-E_j\) with \(i\ne j\)
we have \(a=1-2b\) and \(x^2+1=-2b^2\), giving \(c_{ij}\).
The opposite signs in the two expressions are obtained by
\[
                         x\longmapsto 2\lambda/3-x .
\]
This preserves the two rational equations and is negation
about \(\lambda/3\). It sends every integral solution to a
nonintegral one. The list of integral solutions is exhaustive
by Lemma~\ref{cl:lem-lattice-vectors}, independently of the
cancelled calculation. In contrast, the rule
\(r_j\mapsto-r_{6-j}\) for \(j\le5\),
\(r_6\mapsto r_{456}\), simply reverses the order of the
six \(E_i\) and fixes \(H\). It belongs to \(W\).
This also settles the sign test on scan~93. No Weyl element
can carry \(\widetilde d\) to \(-\widetilde d\) for a line
\(d\), since it would send \(d\) to \(2\lambda/3-d\).

\paragraph{Counting sums and differences.}
On scan~83 \citep{GrothCote69}, the sum of all \(c_{ij}\)
is \(15H-5\sum E_i=5\lambda\), since each \(E_i\) occurs
five times. The two counts on that sheet also have short checks
\citep[836]{IVPro69Weights} \citep[K69-15]{IVSA04Marks}. Compare the reading of these counts by Claude Opus~5.5. The \(27\cdot16\) ordered nonlinked
differences give all \(72\) roots equally often. Indeed the
roots form one orbit. Permutations and negation within each
root pair reduce the list in Lemma~\ref{cl:lem-lattice-vectors}
to three types. Reflection of \(E_1-E_4\) in \(H-E_1-E_2-E_3\)
gives \(H-E_2-E_3-E_4\), and reflecting \(H-E_1-E_2-E_3\)
in \(H-E_4-E_5-E_6\) gives \(2H-\sum E_i\).
Each root thus occurs six times. For a linked difference
\(d-e\), pairing with the vertices gives \(-2\) at \(d\),
\(2\) at \(e\) and absolute value at most one elsewhere.
These \(270\) differences are distinct and have square \(-4\).
This gives \(342\) nonzero differences.

For sums of distinct vertices, linked pairs give \(27\) sums
of square zero by Corollary~\ref{cl:cor-linked-pairs}.
A nonlinked sum has square \(-2\) and pairs negatively with
exactly its two summands. These give another \(27\cdot16/2=216\)
sums, hence \(243\) in all. At the top of the sheet take
\(d-e=f-g\ne0\) with \((d,e)\ne(f,g)\). Then
\(d+g=f+e\). The two unordered pairs are distinct, since
equality would give either the same ordered pair or zero
difference. Neither sum can be a double. Its square would
then be \(-4\), forcing the other sum to be a double too,
and \(2d=2f\) would give \(d=f\). Uniqueness for nonlinked
sums now shows that both pairs are linked. The count of
\(243\) excludes doubles.

\section{The six triangles of a bitriangle}

In the grid on the nine vertices \(A(i,\nu)\), sharing a
coordinate means adjacency. In Theorem~\ref{cg:thm-bitriangle-group}
the same grid also appears in coordinates where both entries
must differ. We use the first convention of scan~74 here.

\begin{theorem}[The grid and its unordered partition]
\label{cl:thm-bitriangle}
For three-element sets \(I,J\), the graph on \(I\times J\)
has exactly six triangles:
\[
R_i=\{(i,j):j\in J\}\quad(i\in I),\qquad
C_j=\{(i,j):i\in I\}\quad(j\in J).
\]
Their disjointness graph recovers the unordered partition into the
three rows and the three columns. Conversely, an unordered partition
\(P=\{T_0,T_1\}\) of a six-element set \(T\), with
\(|T_0|=|T_1|=3\), recovers this graph as
\[
\begin{gathered}
V_P=\{E\subset T:\#(E\cap T_0)=\#(E\cap T_1)=1\},\\
E\sim E'\ \Longleftrightarrow\ E\ne E',\ E\cap E'\ne\varnothing.
\end{gathered}
\]
The constructions are inverse through
\[
(i,j)\longmapsto\{R_i,C_j\},\qquad
\{R_i,C_j\}\longmapsto\text{the sole point of }R_i\cap C_j.
\]
They identify the graph automorphism group with the permutations of
\(T\) preserving \(P\). After labeling the two parts, this group is
\((\mathfrak S_3\times\mathfrak S_3)\rtimes\mathfrak S_2\),
where the second factor exchanges the two first factors. Its order
is \(72\).
\end{theorem}
\sourcecredit{The source's nine-point bitriangle and its two triples
of triangles are on scans~12, 14 and 74
\citep{GrothCote69}. Scan~74 counts six triangles. A later numeral
looks like \(3\), the size of one family. The partition determines
the total. The theorem concerns the grid itself and does not assume
that its symmetries extend to the ambient graph.}
\begin{proof}\label{cl:thm-bitriangle:proof}
The method follows the source's row-and-column partition and supplies
the incidence inverses. A triangle containing two points with the
same first coordinate and different second coordinates must have its
third point on that row: a different first coordinate would force
its second coordinate to equal two different values. The same
argument applies with the coordinates exchanged. Thus every triangle
is one of the three rows or three columns. Rows are pairwise
disjoint, columns are pairwise disjoint, and every row meets every
column in exactly one point. Their disjointness graph is the disjoint
union of two complete graphs on three vertices. Its two connected
components recover the unordered partition intrinsically.

For the converse, a vertex of \(V_P\) is the unordered cross-part
pair \(\{t_0,t_1\}\). The map to \((t_0,t_1)\) after labeling
the parts is a bijection, with inverse taking that unordered pair.
Intersection of two such pairs is exactly equality of one coordinate.
For \(t\in T\), the three cross-part pairs containing \(t\)
form a triangle \(Q_t\). The preceding classification shows these
are all the triangles; their common element recovers \(t\).
The two stated point maps are inverse and preserve adjacency and
the two recovered partition parts. The disjoint union of those
parts maps bijectively to \(T\), so its cardinal is
\(3+3=6\). Each part consists of three mutually disjoint
triangles.

A graph automorphism permutes triangles and preserves their
disjointness, giving a homomorphism to the partition-preserving
permutations. It is injective because every vertex is the unique
intersection of a cross-part pair of triangles. A permutation of
\(T\) preserving its partition acts on \(V_P\) by
\(E\mapsto g(E)\), providing the inverse homomorphism.

Choose labels of the two parts, let \(D(\sigma,\tau)\) act on
them separately, and let \(s\) exchange them while preserving
those labels. Every such permutation has a unique expression
\(D(\sigma,\tau)s^\epsilon\). Its group law is
\[
(\sigma,\tau,\epsilon)(\sigma',\tau',\epsilon')
=\bigl((\sigma,\tau)\operatorname{swap}^{\epsilon}
                  (\sigma',\tau'),\epsilon+\epsilon'\bigr),
\]
because \(sD(\sigma,\tau)s^{-1}=D(\tau,\sigma)\).
On the grid the corresponding maps are
\((i,j)\mapsto(\sigma(i),\tau(j))\) for \(\epsilon=0\)
and \((i,j)\mapsto(\sigma(j),\tau(i))\) for \(\epsilon=1\),
using the chosen labels for the swap. Reading the partition swap
and its two restrictions gives the inverse. The order is
\(2(3!)^2=72\).
\end{proof}

\subsection{The fifty-six weights and the quartic on a loose sheet}
\label{cl:quartic69}
Scan~106 of cote~69 has two lists of seven coordinates and
two skew arrays of order seven, \(7+7+21+21=56\)
\citep{GrothCote69,IVSA04Marks}
\citep[M69-19]{IVRead69Weights}.
For \(E_7\) the \(126\) roots and the rank seven give Lie
algebra dimension \(133\), and the nontrivial minuscule
representation has dimension \(56\)
\citep[\S\S23.5 and 30.4, pp.~125 and~164]{IVEtingofMIT}.
The counts agree \citep[854]{IVPro69Weights}.
The comparison suggested by Claude Opus~5.5 raises
two further questions. How do the twenty-seven lines enter?
How closely does the formula on the sheet match the invariant?

\paragraph{The weights.}
For an eight-dimensional space \(U\) in characteristic zero,
use the \(56\)-dimensional model
\(\bigwedge^2 U\oplus\bigwedge^2 U^\vee\) \citep[Appendix~D.3, p.~26]{IVCerchiaiGeemen}
\citep[(2.1)--(2.2)]{IVKalloshOrtin}.
Restrict to the diagonal torus of \(\operatorname{SL}(U)\).
Writing \({\bf 1}=\sum_{i=1}^8 e_i\), the weights are
\[
 \pm w_{ij},\qquad w_{ij}=e_i+e_j-\tfrac14{\bf 1},
 \qquad 1\leq i<j\leq8.
\]
Subtraction of the mean represents each character in the
hyperplane of coordinate sum zero. The roots are the \(56\)
differences \(e_i-e_j\), \(i\ne j\), from the special linear
algebra and the \(70\) weights
\(\sum_{i\in I}e_i-\tfrac12{\bf 1}\), \(|I|=4\), of the
off-diagonal four-form operators. The roots perpendicular to
a minuscule weight form \(E_6\)
\citep[pp.~26--27]{IVCerchiaiGeemen}.

Take \(u=w_{78}\). The weights with inner product \(1/2\)
against \(u\) are precisely
\[
 \begin{array}{c|ccc}
 d&a_i&b_i&c_{ij}\\ \hline
 w(d)&w_{i7}&w_{i8}&-w_{ij}
 \end{array}
 \qquad(1\le i,j\le6,\ i<j\text{ for }c_{ij}).
\]
Indeed \(w_I\cdot w_J=|I\cap J|-1/2\) for two-element sets.
The rest are their negatives and \(\pm u\).
Since \(u^2=3/2\), the projection to \(u^\perp\) is
\(w(d)-u/3\). The same intersection rule gives
\[
 (3w(d)-u)\cdot(3w(e)-u)
   =\begin{cases}
     12&d=e,\\
     -6&d,e\text{ linked},\\
     3&d,e\text{ distinct and nonlinked}.
    \end{cases}
\]
For instance, \(w_{i7}\) and \(w_{j8}\) have disjoint
supports before subtracting the mean exactly when \(i\ne j\).
This is precisely the negative of the Gram matrix in
Theorem~\ref{cl:thm-projection}. The two spans are therefore
isometric with the positive conventions, since a linear
relation is detected by the squared norm of the combination.
The \(72\) nonlinked differences before scaling exhaust the
perpendicular roots. For two positive weights with a common
index the difference is \(e_i-e_j\), and the same holds up
to sign for two negative weights. For opposite signs and
disjoint index pairs the difference has the four-set form.
There are only \(30+2+2\binom63=72\) perpendicular roots,
by counting within the two index blocks and choosing one
of \(7,8\) in a four-set. This locates the cubic configuration
independently of the quartic.

\paragraph{A comparison with fixed coefficients.}
Use the real split convention of Kallosh and Kol
\citep[(24), p.~7]{IVKalloshKol}. For skew matrices \(X,Y\)
of dual types, the Cartan quartic in this convention is
\[
 J(X,Y)=\operatorname{tr}(XYXY)
 -\tfrac14\bigl(\operatorname{tr}(XY)\bigr)^2
 +4\bigl(\operatorname{Pf}X+\operatorname{Pf}Y\bigr).
\]
Here \(\operatorname{Pf}\) has coefficient \(1\) on the matching
\(12,34,56,78\). Thus the signed permutation sum is \(2^4 4!\)
times the Pfaffian, accounting for the coefficient \(1/96\)
in (24). Equation~(4.2) of \citet{IVDuffFerrara} uses the
overall negative. In \citet[(2.13)--(2.15)]{IVKalloshOrtin}
we use the alternating contraction in (2.15). Summing over ordered
indices gives \(16\operatorname{Pf}\) after division by \(4!\), so
the factor \(1/4\) gives \(4\operatorname{Pf}\). With this summation it is \(\operatorname{Pf}\) itself whose square is the determinant.

A direct check of the convention is useful. The trace and
volume contractions are invariant under \(\operatorname{SL}(U)\).
For the remaining infinitesimal test use
\citep[(2.16)]{IVKalloshOrtin}. For each increasing four-set
\(I\), let \(I'\) be the increasing complement and
\(\epsilon\) the sign of their concatenation. For \(i<j\)
in \(I\) let \(k<l\) be the two remaining indices in \(I\).
Replace \(X_{ij}\) by
\(\operatorname{sgn}_I(ijkl)Y_{kl}\), with sign relative
to the increasing order of \(I\). On \(I'\) replace
\(Y_{ij}\) by \(\epsilon\operatorname{sgn}_{I'}(ijkl)X_{kl}\).
The other entries have zero variation. This uses half the
operator obtained by summing both orders of \(k,l\).
For reproducibility, expand each trace over ordered indices
and each Pfaffian over matchings, ordering pairs by their
first indices and giving the flattened list its permutation
sign. Reduce skew entries to increasing pairs and collect.
For each of the \(1\,036\) nonzero monomials of \(J\), replace
one factor at a time, retaining multiplicities. For each of
the \(70\) operators the \(888\) contributions group into
\(408\) monomials, all with coefficient zero. This checks
the cited formula in these coordinates.

\paragraph{Testing the sheet.}
The last index of the first contraction is uncertain
both to Claude Opus~5.5 and in
\citep[843 and question~41]{IVPro69Weights}. The summation
index read as \(k\) and a subscript resembling \(h\) do
not settle the intended contraction. There is a test
independent of this ambiguity. Put
\[
 X=\begin{pmatrix}A&v\\-v^t&0\end{pmatrix},\qquad
 Y=\begin{pmatrix}B&w\\-w^t&0\end{pmatrix},
 \qquad s=w^tv,\quad t=\operatorname{tr}(AB).
\]
Take \(A,B\) to be the \(x,y\) arrays and \(w,v\) the \(x,y\)
columns respectively, so the two last families on the sheet
combine one column entry with three entries of the opposite
array. Every displayed term has degree four. If all even
permutations of seven letters are used once, these last sums
give \(24(\operatorname{Pf}X+\operatorname{Pf}Y)\).
Indeed after choosing the index paired with eight, the three
other pairs admit \(3!\,2^3\) arrangements, half even, with
the skew signs supplying the matching sign.

If the repeated last subscript of the first term runs over
the third summation index, that contraction would give
\(\sum_{i,j,h} w_i v_j A_{ih} B_{jh}=-w^t ABv\).
For comparison, ordinary block multiplication gives
\[
 \begin{aligned}
 \operatorname{tr}(XY)&=t-2s,\\
 \operatorname{tr}(XYXY)&=\operatorname{tr}(ABAB)
          -4w^tABv+2s^2 .
 \end{aligned}
\]
Thus the trace contribution contains a pure column term
\(s^2\). The visible families on the sheet all vanish with
\(A=B=0\). Conversely, with both columns zero, the four-index
term there, summed over all ordered indices, gives
\(-\tfrac14\operatorname{tr}(ABAB)\) by reversing the last
skew pair. At \(A_{12}=B_{12}=1\) with all other independent
entries zero this gives \(-1/2\). The even permutation
\((2\,8\,3)\) carries both entries to position \(18\).
The visible terms now give zero, whereas \(J\) gives \(1\)
in both cases. In particular these terms, read as above,
fail the permutation test regardless of the disputed
subscript in the first contraction.

The adjacent differential expression is a one-form. Summing
over ordered skew pairs counts each independent pair twice.
Its exterior derivative introduces a further common factor
of two. For comparison the alternating pairing in
\citep[(2.11)--(2.12)]{IVKalloshOrtin} counts every independent
pair once, including those involving eight, up to the order
of the arguments. There is also a relative sign. In our
block assignment the column part of
\(\sum_{i<j}(X_{ij}\,dY_{ij}-Y_{ij}\,dX_{ij})\)
is \(v^t\,dw-w^t\,dv\), whereas the sheet gives
\(w^t\,dv-v^t\,dw\) with the array part in the same order.
Thus the block assignment suggested by the last quartic
terms does not identify the two pairings up to one scalar.
These comparisons leave the intended
normalization, the isolated numbers \(8,12\) and any missing
terms open. They do not assign a completed polynomial or an
integral model to the sheet.

\section{The pairing and displacement definitions}

Let \(R\) be one of the finite root systems below and \(E\)
its real span, equipped with a positive definite inner product.
For the cubic the sign changes on passing to the orthogonal
complement of \(\lambda\). We use \(\langle x,y\rangle=-xy\)
there, as in Lemma~\ref{cl:lem-lattice-vectors}. Define
\[
\alpha^\vee=\frac{2\alpha}{(\alpha,\alpha)},\qquad
s_\alpha(x)=x-(x,\alpha^\vee)\alpha,\qquad
W=\langle s_\alpha:\alpha\in R\rangle.
\]
For each of our root lists,
\(R\cap\mathbf R\alpha=\{\alpha,-\alpha\}\).

\begin{definition}[The two pairing tests and the displacement tests]
\label{cl:def-pairing-sets}
Put
\[
\begin{split}
\mathscr S_{\mathrm{rt}}(R)
 &=\{x\in E\setminus\{0\}:(x,\alpha)\in\{-1,0,1\}
                                      \text{ for all }\alpha\in R\},\\
\mathscr S_{\mathrm{co}}(R)
 &=\{x\in E\setminus\{0\}:(x,\alpha^\vee)\in\{-1,0,1\}
                                      \text{ for all }\alpha\in R\},\\
\mathscr S_0(R)
 &=\{x\in E\setminus\{0\}:wx-x\in R
                              \text{ for all }w\in W\text{ with }wx\ne x\}.
\end{split}
\]
The literal all-space primed domains are
\[
\begin{split}
\mathscr P(R)&=\{x\in E:(x,\alpha^\vee)\in\{-1,0,1\}
                              \text{ for all }\alpha\in R\setminus\mathbf Rx\},\\
\mathscr T(R)&=\{x\in E:wx-x\in R
                       \text{ for all }w\in W\text{ with }w(\mathbf Rx)\ne\mathbf Rx\}.
\end{split}
\]
Write \(\mathscr P^\times=\mathscr P\setminus\{0\}\) and
\(\mathscr T^\times=\mathscr T\setminus\{0\}\).
\end{definition}
\sourcecredit{On scan~96 the first two sets exclude zero.
Claude Opus~5.5 reads the factor \(2/(\alpha,\alpha)\)
as struck out and restores it in the reflection argument.
The transcription leaves the cancellation uncertain.
Either way the factor is one on that sheet, where
\((\alpha,\alpha)=2\). The primed sets on scan~98 use
\(x\in E\), but the union on scans~98--99 starts with
the earlier nonzero set \citep{GrothCote69,IVRead69Weights}.
We give both domains explicitly.}

\begin{lemma}[The reflection inclusions and the extra zero orbit]
\label{cl:lem-reflection-tests}
For the specified reduced root lists,
\[
\mathscr S_0(R)\subseteq\mathscr S_{\mathrm{co}}(R),
\qquad
\mathscr T^\times(R)\subseteq\mathscr P^\times(R).
\]
There is an exact root-line decomposition
\[
\mathscr P^\times(R)=\mathscr S_{\mathrm{co}}(R)\cup
\left\{t\alpha:
\begin{array}{l}
\alpha\in R,\ t>0,\\
(t\alpha,\beta^\vee)\in\{-1,0,1\}\\
       \text{ for every }\beta\in R\setminus\{\alpha,-\alpha\}
\end{array}\right\}.
\]
The maps
\[
\mathscr P^\times(R)\amalg\{*\}\longrightarrow\mathscr P(R),
\qquad x\longmapsto x,\quad *\longmapsto0,
\]
and the analogous maps for \(\mathscr T\), are equivariant
bijections with the fixed action on \(*\). They induce bijections
between the corresponding nonzero orbit set with one added element
and the all-space orbit set.
\end{lemma}
\sourcecredit{The reflection inclusion on scan~96 and the
root-line argument on p.~98 supply the human methods
\citep{GrothCote69}. The latter page's displayed positive
reflection difference is checked and corrected within the proof.}
\begin{proof}\label{cl:lem-reflection-tests:proof}
This follows the source's reflection mechanism with its coefficient
and domains kept explicit. For \(x\in\mathscr S_0\), apply its
definition to \(s_\alpha\). The difference is
\[
s_\alpha x-x=-(x,\alpha^\vee)\alpha.
\]
It is zero or a root. Since the only roots on that line are
\(\alpha,-\alpha\), the coefficient belongs to
\(\{-1,0,1\}\), proving the first inclusion.

An orthogonal map preserving the line of a nonzero vector sends it
to itself or its negative. For a reflection the first case means
\((x,\alpha)=0\), while the second is equivalent to
\(2x=(x,\alpha^\vee)\alpha\), hence to
\(x\in\mathbf R\alpha\). For \(x\in\mathscr T^\times\)
and a root outside \(\mathbf Rx\), the reflection therefore
either has zero coefficient or is a tested non-line-preserving map.
Its nonzero difference must be a root, giving coefficient one or
minus one. This proves the second inclusion.

A nonzero vector on no root line is tested against every root, so
its \(\mathscr P\)-membership is exactly its
\(\mathscr S_{\mathrm{co}}\)-membership. Every other nonzero
vector is \(t\alpha\) with \(t>0\), after choosing the sign of
\(\alpha\). Its omitted root tests are precisely
\(\{\alpha,-\alpha\}\). This gives both inclusions in the
root-line decomposition.

Zero belongs to \(\mathscr P\) because all its pairings vanish.
It belongs to \(\mathscr T\) because every group element preserves
its zero line, leaving no tested element. The inverse of each stated
bijection sends zero to \(*\) and any other vector to itself.
These maps are equivariant and therefore give the stated inverse
orbit maps. In particular the extra zero orbit cannot be discarded
when using the literal all-space definition.

The sign can be checked even on a vector satisfying the
displacement condition. In the \(A_2\) coordinates used
below, take
\[
x=(2/3,-1/3,-1/3),\qquad\alpha=e_1-e_2.
\]
Every coordinate permutation that changes this vector differs from
it by a root, so \(x\in\mathscr S_0\). Directly,
\((x,\alpha)=1\), \((\alpha,\alpha)=2\), and
\(s_\alpha x-x=-\alpha\). Thus the positive sign on
scan~98 gives \(x-s_\alpha x\). For \(s_\alpha x-x\)
we use the minus sign on scan~96
\citep[K69-04, S3]{IVK69Pairs}.
Negation preserves the root list and the set of permitted
coefficients \(\{-1,0,1\}\), so both membership tests
are unchanged.
\end{proof}

\paragraph{The four tests on the cubic configuration.}
\label{cl:tests69}
Apply the questions on scans~96 and~98--99 of cote~69
\citep{GrothCote69} to the earlier \(E_6\), following the comparison by Claude Opus~5.5. The distinction
between a pairing and a displacement matters even here.
With \(R=\mathcal R\) and the positive form of
\S\ref{cl:minuscule69}, we have
\[
 \begin{aligned}
 \mathscr S_{\mathrm{rt}}(R)=\mathscr S_{\mathrm{co}}(R)
    &=\{\pm v_d:d\in\Delta\},\qquad \mathscr S_0(R)=\varnothing,\\
 \mathscr P^\times(R)&=\mathscr S_{\mathrm{co}}(R)\amalg R,
       \qquad \mathscr T^\times(R)=\varnothing .
 \end{aligned}
\]
Indeed, all roots have squared length two. The \(54\) indicated
weights pass both pairing tests by minimality. Conversely,
move any vector passing the tests to a dominant one. To see
that this is possible, maximize its pairing with the sum of
the basis dual to the simple roots over its finite orbit.
A negative simple pairing would allow an increase by reflection.
Each simple pairing is now zero or one, and their weighted sum
against the coefficients of the root on scan~56,
\[
 2H-\sum E_i=r_1+2r_2+3r_3+2r_4+r_5+2r_6,
\]
is at most one. Since the vector is nonzero, its simple
pairings give exactly the first or fifth unit row. These are
the two representatives already found.

On any root line the positive multiple in
Lemma~\ref{cl:lem-reflection-tests} must have coefficient
one. Indeed, by root transitivity we can take the root to
be \(r_1\) and test against \(r_2\). Every root passes
the tests off its own line by integrality and strict
Cauchy--Schwarz. This proves the assertion about \(\mathscr P^\times\).
For a weight, move to a linked vertex in the same orbit.
For a root, move to a perpendicular root, as from \(r_1\)
to \(r_3\). In both cases the line changes and the difference
has squared length four. Neither displacement test can allow
such a move. Thus the two orbits that recover the lines are
visible in the pairing test and disappear in the displacement
test.

\subsection{The two unprimed pairing classifications}

Put \(n=r+1\), where \(r\geq1\), and set
\[
E_A=\{x\in\mathbf R^n:\textstyle\sum_i x_i=0\},\qquad
R_A=\{e_i-e_j:i\ne j\}.
\]
Write \(W_A=W(R_A)\) for its reflection group.
The form is the restriction of the usual dot product. For a nonempty
proper subset \(J\subset\{1,\ldots,n\}\), write
\[
\omega_J=\sum_{j\in J}e_j-\frac{|J|}{n}\sum_{i=1}^n e_i.
\]

\begin{theorem}[The \(A_r\) pairing sets and the weight quotient]
\label{cl:thm-A-pairings}
The two pairing sets coincide and have the exact description
\[
\mathscr S_{\mathrm{rt}}(R_A)
=\mathscr S_{\mathrm{co}}(R_A)
=\{\omega_J:\varnothing\ne J\subsetneq\{1,\ldots,n\}\}
=:\mathscr S_A.
\]
The map \(J\mapsto\omega_J\) is a bijection. The Weyl group is the
coordinate-permutation group \(\mathfrak S_n\); its orbits in
\(\mathscr S_A\) are indexed by \(q=|J|=1,\ldots,n-1\).
In particular there are \(r\) nonzero orbits and \(r+1\) orbits
after adjoining zero. Moreover
\[
\mathscr S_0(R_A)=
\{\omega_J:|J|=1\ \text{or}\ |J|=n-1\}.
\]
This set has one orbit for \(r=1\), and two for \(r\geq2\).

Define the weight and root lattices by
\[
P_A=\{x\in E_A:x_i-x_j\in\mathbf Z\text{ for every }i,j\},
\qquad
Q_A=\{z\in\mathbf Z^n:\textstyle\sum_i z_i=0\}.
\]
The homomorphism
\[
\theta:P_A\longrightarrow\mathbf Z/n\mathbf Z,\qquad
\theta(x)=-nx_1\bmod n
\]
has kernel \(Q_A\) and induces an isomorphism
\[
P_A/Q_A\xrightarrow{\;\sim\;}\mathbf Z/n\mathbf Z,\qquad
x+Q_A\longmapsto\theta(x).
\]
Its inverse sends \(k\bmod n\) to \(k\omega_{\{1\}}+Q_A\).
Under this map \(\omega_J+Q_A\) corresponds to \(|J|\bmod n\).
\end{theorem}
\sourcecredit{We follow the two blocks on scans~96--97
of \citep{GrothCote69}. For the lattice comparison see
\citet[Proposition~30.16, p.~163]{IVEtingofMIT}. We give both maps explicitly.}
\begin{proof}\label{cl:thm-A-pairings:proof}
The method reads the permitted coordinate differences and then
constructs the lattice quotient explicitly. Every root has square
two, so \(\alpha^\vee=\alpha\); the identity on \(E_A\) identifies
the two tests. Their conditions say
\(x_i-x_j\in\{-1,0,1\}\). A nonzero vector with zero coordinate
sum has two levels, \(m\) and \(m+1\). Its upper-level set \(J\)
is nonempty and proper, and
\(nm+|J|=0\). Thus \(x=\omega_J\). Conversely every displayed
\(\omega_J\) has the required differences. The inverse of the
set map is
\[
x\longmapsto\{i:x_i=\max_j x_j\}.
\]

The reflection in \(e_i-e_j\) exchanges coordinates \(i,j\).
These transpositions generate all coordinate permutations. A
coordinate permutation fixing \(E_A\) pointwise fixes every
\(e_i-e_j\), hence is the identity. This proves the claimed group
identification, including injectivity. Its orbits on subsets are
exactly their cardinalities, by a bijection of a subset and its
complement onto the two corresponding target sets.

The reflection lemma puts \(\mathscr S_0\) inside \(\mathscr S_A\).
For \(J,K\) of the same size,
\[
\omega_K-\omega_J
=\sum_{k\in K\setminus J}e_k-\sum_{j\in J\setminus K}e_j.
\]
The nonzero difference is a root exactly when
\(|K\setminus J|=|J\setminus K|=1\). For a singleton or its
complement, every changed subset satisfies this condition. For
\(2\leq |J|\leq n-2\), replace two members of \(J\) with two
members of its complement. The resulting difference has two
positive and two negative entries, so it is absent from the root
list. This proves the formula for \(\mathscr S_0\) and its orbit
counts, including the coinciding endpoint for \(n=2\).

For \(x\in P_A\), the identity
\(nx_1=\sum_i(x_1-x_i)\) shows \(nx_1\in\mathbf Z\).
Replacing coordinate \(1\) by any other coordinate changes this
integer by a multiple of \(n\), proving the coordinate independence
of \(\theta\). Its kernel consists of vectors with \(x_1\in
\mathbf Z\); the integral differences then give every coordinate
integral. This is exactly \(Q_A\). The root lattice assertion is
also explicit:
\[
z=\sum_{i=1}^{n-1}z_i(e_i-e_n)\qquad(z\in Q_A).
\]
Since \(\theta(\omega_{\{1\}})=1\), the homomorphism is onto.
Its displayed inverse has both composites equal to the identity:
\(\theta(k\omega_{\{1\}})=k\bmod n\), and
\(x-\theta(x)\omega_{\{1\}}\) lies in its kernel for any integer
representative of \(\theta(x)\). Finally the coordinate formula
for \(\omega_J\) gives \(\theta(\omega_J)=|J|\bmod n\).
\end{proof}

For \(r\geq2\) the endpoints give \(\pm(-r,1,\ldots,1)/(r+1)\), up to permutation. The two tuples as transcribed on scan~97 sum to \(r-1\) and \(1-r\), respectively \citep[K69-04, S1--S2]{IVK69Pairs} \citep[item~744]{IVPro69Weights}. Negation exchanges the two orbits.\par For the second model put
\[
\begin{gathered}
E_B=\mathbf R^r,\qquad
R_B=\{\pm e_i\}\cup\{\pm e_i\pm e_j:i<j\},\\
C_r=\left\{\frac12\sum_{i=1}^r\epsilon_i e_i:
                    \epsilon_i\in\{1,-1\}\right\}.
\end{gathered}
\]
Write \(W_B=W(R_B)\).

\begin{theorem}[The \(B_r\) pairings, coroot transport and form]
\label{cl:thm-B-pairings}
For \(r\geq1\) with the usual dot product,
\[
\mathscr S_{\mathrm{rt}}(R_B)=\{\pm e_i\},\qquad
\mathscr S_{\mathrm{co}}(R_B)=C_r.
\]
The Weyl group is the signed-permutation group. Each displayed
set is one orbit, with \(2r\) and \(2^r\) elements respectively;
adjoining zero gives two orbits in either case. The displacement
set is
\[
\mathscr S_0(R_B)=
\begin{cases}
C_r,&r=1,2,\\
\varnothing,&r\geq3.
\end{cases}
\]
Its intersection with \(\mathscr S_{\mathrm{rt}}(R_B)\) is empty
in every rank.

Set
\[
R_C=\{\pm2e_i\}\cup\{\pm e_i\pm e_j:i<j\}.
\]
The map \(\alpha\mapsto\alpha^\vee\) is a bijection \(R_B\to R_C\)
with inverse \(\beta\mapsto\beta^\vee\). On their common space,
\[
\mathscr S_{\mathrm{co}}(R_B)=\mathscr S_{\mathrm{rt}}(R_C),
\qquad
\mathscr S_{\mathrm{co}}(R_C)=\mathscr S_{\mathrm{rt}}(R_B);
\]
both are identity maps on the indicated subsets.
Every positive definite symmetric \(W_B\)-invariant bilinear form is
\((x,y)_c=c\,x\cdot y\) for a unique \(c>0\). For this form,
\[
x\longmapsto cx:
\mathscr S_{\mathrm{rt},c}(R_B)
   \xrightarrow{\;\sim\;}\mathscr S_{\mathrm{rt},1}(R_B),
\qquad y\longmapsto y/c,
\]
are inverse equivariant maps. The identity on \(E_B\)
preserves the coroot test, reflections and displacements.
The roots \(\pm e_i\) have square \(c\). The other roots,
present for \(r\geq2\), have square \(2c\).
\end{theorem}
\sourcecredit{Compare scans~96--97 of \citep{GrothCote69}.
For short roots scan~97 gives \(x_i=0,\pm2\).
Testing \(e_i\) itself gives \(0,\pm1\), while testing
\(2e_i\), its coroot, gives \(0,\pm\tfrac12\)
\citep[K69-14 and R69-17]{IVSA04Marks} \citep[claim~838]{IVPro69Weights}.
With \(0,\pm2\) and \(r\geq2\) every sum and difference \(x_i\pm x_j\) is even. To pass the long-root tests they must all vanish, leaving only zero.}
\begin{proof}\label{cl:thm-B-pairings:proof}
The short-root tests in \(\mathscr S_{\mathrm{rt}}\) give
\(x_i\in\{0,1,-1\}\). Two nonzero coordinates would pair to
two with the long root whose signs match those coordinates.
Exactly one coordinate is therefore nonzero. Each resulting
\(\pm e_i\) passes every test.

For the coroot tests the short-root coroots are \(\pm2e_i\),
so \(x_i\in\{0,\frac12,-\frac12\}\). In rank at least two,
one nonzero coordinate and one zero coordinate would give
a forbidden pairing \(\frac12\) or \(-\frac12\) with a long
root. Thus every coordinate is a nonzero half. The long-root
pairings of these vectors are \(0,1,-1\), proving the converse.
For \(r=1\) the sole short-root test gives the same answer directly.
The cube parametrization has inverse \(x\mapsto(2x_i)_i\).

Reflection in \(e_i\) changes the sign of coordinate \(i\);
reflection in \(e_i-e_j\) exchanges two coordinates. They generate
all signed permutations. The exact parametrization is
\[
(\epsilon,\sigma)\longmapsto D_\epsilon P_\sigma,\qquad
(D_\epsilon P_\sigma)e_j=\epsilon_{\sigma(j)}e_{\sigma(j)}.
\]
The inverse reads the unique nonzero coordinate and its sign in
each image of \(e_j\). With
\((\eta\circ\sigma^{-1})_i=\eta_{\sigma^{-1}(i)}\), composition is
\[
(\epsilon,\sigma)(\eta,\tau)
  =\bigl(\epsilon(\eta\circ\sigma^{-1}),\,\sigma\tau\bigr).
\]
Reflection in \(e_i+e_j\) sends \(e_i\) to \(-e_j\),
\(e_j\) to \(-e_i\), and fixes the other basis vectors.
Together with the short-root and difference-root formulas this
checks every root reflection, including the identical action of a
negative root. They are all signed permutations, so the displayed
group is precisely the Weyl group. The stated actions are transitive by changing
the signs and, for the unit vectors, the coordinate position.

The reflection lemma puts \(\mathscr S_0\) inside \(C_r\).
The difference between two cube vertices has entries in
\(\{0,1,-1\}\), with support equal to the changed signs.
In ranks one and two every nonzero such difference is a listed
root. In rank at least three, change exactly three signs: the
difference has support three and is absent from \(R_B\).
For a unit vector, changing its sign instead gives \(\pm2e_i\),
also absent from \(R_B\); this separately checks the last
intersection assertion.

Taking coroots sends a short root \(\pm e_i\) to \(\pm2e_i\),
and fixes each long root. A second application returns the
original root, proving the inverse formula and both set-test
identifications. Direct substitution also gives
\(s_{\alpha^\vee}=s_\alpha\).

Write a \(W_B\)-invariant form as a symmetric Gram matrix.
Changing only the sign of coordinate \(i\) changes the sign of
each entry off the diagonal in row \(i\), so those entries
vanish. Coordinate transpositions make all diagonal entries
equal to \(c\), which is positive by positive definiteness.
This proves the complete form assertion. A root-test coefficient
is \(c\,x\cdot\alpha=(cx)\cdot\alpha\), giving the two stated
inverse scalar maps. The coroot for this form is
\(\alpha^{\vee,c}=2\alpha/(c\,\alpha\cdot\alpha)\), and
\[
(x,\alpha^{\vee,c})_c
       =2(x\cdot\alpha)/(\alpha\cdot\alpha).
\]
Both the coroot test and the reflection formula are consequently
identical on \(E_B\). The displacement definition uses that same
group action and the same root list, so its identity map also
preserves membership. Only the ordinary root pairing acquires the factor \(c\).
\end{proof}

\subsection{The primed domains, their zero orbit and their quotient map}

\begin{theorem}[The primed \(A_r\) sets and their exact orbit maps]
\label{cl:thm-primed-A}
For \(r\geq2\),
\[
\mathscr P^\times(R_A)=\mathscr S_A\amalg R_A.
\]
There are \(r+1\) nonzero orbits, represented by
\(\omega_{\{1,\ldots,q\}}\), \(1\leq q\leq r\), and \(e_1-e_2\).
The literal all-space set \(\mathscr P(R_A)\) has \(r+2\) orbits.
Its displacement subset has the description
\[
\mathscr T^\times(R_A)=
\begin{cases}
\mathscr S_A,&r=3,\\
\mathscr S_0(R_A),&r\geq2,\ r\ne3.
\end{cases}
\]
Thus its nonzero orbit counts are three for \(r=3\) and two for
the other ranks \(r\geq2\). The all-space set \(\mathscr T\) has
one further zero orbit.

The map
\[
f:\mathscr P^\times(R_A)\longrightarrow\mathscr S_A\amalg\{0\},
\qquad
f(x)=
\begin{cases}
x,&x\in\mathscr S_A,\\
0,&x\in R_A,
\end{cases}
\]
is equivariant, has singleton fibers over nonzero vectors and fiber
\(R_A\) over zero, and induces a bijection of orbit sets. Its orbit
inverse is the identity on the nonzero orbits and sends the zero
orbit to the orbit of \(e_1-e_2\). The two orbit sets are also in
bijection with \(P_A/Q_A\), by the maps
\[
[x]_{W_A}\longmapsto x+Q_A,\qquad
[y]_{W_A}\longmapsto y+Q_A.
\]
These maps commute with the map induced by \(f\); their inverse
takes \(q\bmod n\), \(1\leq q<n\), to the orbit of
\(\omega_{\{1,\ldots,q\}}\), and takes zero to the root orbit
or the zero orbit, respectively.

For \(r=1\),
\[
\mathscr P^\times(R_A)=\mathscr T^\times(R_A)=E_A\setminus\{0\}.
\]
Writing \(x=t(e_1-e_2)\), their orbit set is parametrized by
\(|t|>0\), with inverse \(a\mapsto[a(e_1-e_2)]\).
Their all-space orbit sets have the additional zero orbit.
\end{theorem}
\sourcecredit{The first display on scan~99 has a disputed
subscript \citep{GrothCote69,IVK69Pairs}. We distinguish
the two tests by their definitions on scan~98. In type \(A_r\)
the count \(r+2\) on scan~99 agrees with inclusion of zero. Starting
with the punctured set gives \(r+1\)
\citep[K69-14]{IVSA04Marks} \citep[claim~839]{IVPro69Weights}.
The orbit map below explains where the zero class goes.}
\begin{proof}\label{cl:thm-primed-A:proof}
We use the source's root-line decomposition and test each remaining
permutation directly. For \(r\geq2\), a root-line vector can be
written \(t(e_i-e_j)\), \(t>0\). Choose \(k\) different from
\(i,j\). The test with \(e_i-e_k\), a nonparallel root, gives
\(t\in\{-1,0,1\}\), hence \(t=1\). Every root passes all its
nonparallel tests: the inner products of two nonparallel \(A_r\)
roots are \(0,1,-1\). No root belongs to \(\mathscr S_A\),
since its self-pairing is two. The reflection lemma therefore
proves the disjoint-union formula. Coordinate permutations act
transitively on ordered pairs of distinct indices, so the added
root set is exactly one orbit.

A root \(\alpha=e_i-e_j\) fails the \(\mathscr T\) test. A
coordinate permutation sends it to \(e_j-e_k\), whose line differs
from that of \(\alpha\), and the difference
\(-e_i+2e_j-e_k\) is absent from \(R_A\).
For \(\omega_J\), its orbit consists of \(\omega_K\) with
\(|K|=|J|=q\). These vectors have the same norm. They span
the same line exactly when they are equal or negative. Equality
means \(K=J\); negation means \(n=2q\) and \(K=J^c\), by
their two coordinate levels. Every tested difference is thus the
displayed difference from Theorem~\ref{cl:thm-A-pairings}, with
these two cases excluded.

For \(q=1\) or \(q=n-1\), every tested difference is a root.
For \(n=4,q=2\), a two-element set other than \(J,J^c\)
exchanges exactly one element, so it too passes every test.
For any other interior size \(2\leq q\leq n-2\), exchange
two elements of \(J\) with two from its complement to form \(K\).
This vector changes two positive and two negative entries. It
can equal \(-\omega_J\) only when \(K=J^c\), which would force
\(n=2q=4\), the case just handled. Thus it is a tested nonroot
difference. This proves all displacement formulas and counts.

The formula for \(f\) is well defined by the disjoint union.
Both pieces are invariant, and zero is fixed, proving
equivariance. Its fibers are exactly those stated. The root
fiber is a single orbit; each other fiber is a point. The given
inverse on orbit sets consequently has both composites equal
to the identity. Every root belongs to \(Q_A\), while
\(\theta(\omega_J)=|J|\bmod n\). The quotient theorem gives
distinct nonzero classes for the \(r\) nonzero size-orbits and
zero for all roots. This proves the claimed orbit-to-quotient
bijections, their explicit inverses, and the commuting equality
\[
f(x)+Q_A=x+Q_A.
\]
It is this fiber calculation that relates the two sets; no
pointwise bijection between a root fiber and a singleton is used.
The literal all-space \(\mathscr P\) also contains the separate
fixed vector zero, which supplies its additional orbit.

In rank one every nonzero vector lies on the sole root line.
The \(\mathscr P\) tests therefore have no eligible root.
Every Weyl element preserves that line, so the \(\mathscr T\)
tests likewise have no eligible element. The two-element Weyl
group sends \(t\) to \(t\) or \(-t\), proving the last maps.
\end{proof}

\begin{theorem}[The primed \(B_r\) sets in every rank]
\label{cl:thm-primed-B}
For \(r\geq2\),
\[
\mathscr P^\times(R_B)=C_r\amalg\{\pm e_i:1\leq i\leq r\}.
\]
This set has two Weyl orbits, and \(\mathscr P(R_B)\) has three.
Moreover
\[
\mathscr T^\times(R_B)=
\begin{cases}
C_r\amalg\{\pm e_i\},&r=2,3,\\
\{\pm e_i\},&r\geq4.
\end{cases}
\]
Its nonzero orbit counts are two for \(r=2,3\) and one for
\(r\geq4\); adjoining zero adds exactly one.
For \(r=1\),
\[
\mathscr P^\times(R_B)=\mathscr T^\times(R_B)
                      =\mathbf R e_1\setminus\{0\},
\]
with orbit maps \([te_1]\mapsto|t|>0\) and inverse
\(a\mapsto[ae_1]\).
\end{theorem}
\sourcecredit{On scan~98 the test on a root line leads to
a proposed restriction to systems with one root length
\citep{GrothCote69}. Type \(B_2\) already gives a
counterexample. Both lengths supply solutions, at different
scales \citep[claim~839]{IVPro69Weights}. We test the
displacements separately.}
\begin{proof}\label{cl:thm-primed-B:proof}
The root-line lemma starts from \(C_r\). On a short-root line
write \(x=te_i\), \(t>0\). The nonparallel long root
\(e_i+e_j\) tests \(t\), forcing \(t=1\). Each resulting unit
vector passes all eligible coroot tests: short roots outside its
line pair to zero, and long roots pair to \(0,1,-1\).

On a long-root line use the signed-permutation action to write
\(x=t(e_i+e_j)\), \(t>0\). The short-root coroot \(2e_i\)
forces \(2t=1\). In rank two this vector is already in \(C_2\).
In rank at least three, testing it against \(e_i+e_k\) with
three distinct indices gives \(t=\frac12\), which is forbidden.
These cases exhaust the root lines. The two displayed pieces
are disjoint because a cube vector has every coordinate of
absolute value one half, whereas a unit vector has one coordinate
of absolute value one. Their two transitive actions were proved
above.

For a unit vector, any group image on a different line is
\(\pm e_j\) with \(j\ne i\); subtracting the original unit
vector gives a long root. Thus all unit vectors belong to
\(\mathscr T^\times\). The orbit of a cube vertex is the whole
cube. A cube image lies on the original line exactly when no
sign or every sign changes, because equal norms leave only the
two scalar factors \(1,-1\). A tested image therefore changes
between one and \(r-1\) signs. Its difference is a root precisely
when its support has one or two elements. For ranks two and
three every tested image meets this requirement. In rank at
least four, changing exactly three signs gives a tested image
with a nonroot difference. This proves the two cases.

Rank one again has a single line and no eligible root or group
element in either primed test. Its Weyl group changes the sign,
so the stated absolute-value maps are inverse. In every rank
the explicit disjoint-union maps of
Lemma~\ref{cl:lem-reflection-tests} account for the zero orbit.

There is a useful check on the emptiness claims in
\citep[R69-17]{IVSA04Marks}. The move \(e_i\mapsto-e_i\)
has difference \(-2e_i\). In type \(C\) this is a root,
as is every difference \(\pm e_j-e_i\) for \(j\ne i\).
Thus the unit vectors pass even the strict displacement
test for \(R_C\). Lemma~\ref{cl:lem-reflection-tests} leaves no other candidates. In type \(B\) the same move rules them out.
The cube passes the strict test for \(R_B\) in ranks one
and two. In rank three it passes only the line variant,
since changing three signs then takes a vertex to its
negative \citep[claim~838]{IVPro69Weights}.
\end{proof}

\chapter{Grothendieck's polyhedral coordinates and reflection coefficients}
\label{ch:polyhedral-reflections}
\noindent\textit{Methods: Grothendieck's affine generators, quadratic coefficient ring and flag maps; exact matrix columns and inverse translations; an explicit positive Gram form and Euclidean isometry; the polar-form reflection calculation, successive-line normalization and ordered rotation conjugacy.}

Start with the twelve vertices of the icosahedron in
\S\ref{rf:sec-ico-evaluation}. Which coordinates follow from
the generators alone? Two disputed entries can be checked
by tracing the images of one vertex. A subtler ambiguity
arises for the centers of the faces. Conjugation of the
scale and inversion of the scale give opposite answers for
an individual vector, yet they take the whole family to the
same set.

We next read off a fixed hyperplane from a matrix and
determine which face a flag generator moves. Finally we
return to pairs of reflections. In this calculation
the letters \(\alpha,\beta\) acquire new meanings. The
polar ratio \(\beta\) and the trace \(\alpha\) of the
product on the two-dimensional span are related by
\[
 \alpha=\beta-2,\qquad \beta=\alpha+2.
\]
A pair of reflections of product order three tests the angle formula.

\paragraph{Sources.}
Grothendieck gives the constructions in
\citep{GrothCote70,GrothCote72}. For cote~70 see scans~16--19,
54--56, 75--77, 88, 90, 92--93, 100 and~119--120.
For cote~72 see scans~33--34, 36 and~45. On these leaves
the printed folio is one less than the scan number.

Claude Opus~5.5 flagged readings in the point
table, norm, summation limits, flag conditions and reflection
formula \citep[K70-02--05 and K72-02]{IVSA04Marks}. We check
the readings against the individual sheets and derive the
formulas in the indicated coordinates.

We specify a positive Gram form for the coordinate tetrahedron,
check all six edges, and give the Euclidean transport and its
inverse. These explicit maps preserve the fixed-slot conclusion.
We describe the visible mathematical scope of the source's
overwritten norm line and altered reflection display without
inferring their chronology or authorial intention.

\paragraph{Proof route.}
\begin{enumerate}
\item The monic quadratic relation gives the integral basis
\((1,\alpha)\). Direct substitution in the four affine generators
proves their inverse identities and the two corrected point words.
\item Multiplication by \(\lambda=2\alpha-1\) has the displayed
integral matrix of determinant \(-1\). Its exact inverse scalar,
the quadratic-field isomorphism and the center-displacement maps
transport that computation to the field norm and the homotheties.
\item The columns of the coordinate matrix determine both changed
slots and the endpoint of their common tail. Insertion and deletion
give the fixed hyperplane, while translation and shear factorizations
give the two explicit extra-coordinate controls.
\item Projection of an adjacent flag determines its fixed vertex
and edge and its moved face. The positive Gram form and the
Euclidean isometry verify the regular tetrahedral instance.
\item Expanding the quadratic form gives two involutive reflection
matrices. Their product has determinant \(1\) and trace
\(\alpha=\beta-2\); the diagonal basis change realizes the
source's unit normalization.
\item The orthonormal-frame map conjugates that product to its
ordered rotation. The positive binary form and its involutive
sign change give the order-three control, which evaluates the
literal source chain and the translated product factors.
\end{enumerate}

\section{The coefficient ring and the affine point maps}

Set
\[
 R=\mathbb Z[u]/(u^2+u-1),\qquad
 \alpha=u\bmod(u^2+u-1),\qquad \beta=-1-\alpha.
\]
The source writes \(\alpha'\) for \(\beta\). These definitions give
\[
 \alpha+\beta=-1,\qquad \alpha\beta=-1,\qquad
 \alpha^2=1-\alpha,\qquad \beta^2=1-\beta.
\]
On scan~90 Grothendieck writes the two quadratic identities in the form \((1+\alpha)\alpha=(1+\beta)\beta=1\) \cite[scan~90]{GrothCote70}. Division by the monic polynomial gives the unique expression \(m+n\alpha\), with \(m,n\in\mathbb Z\), since a nonzero multiple has degree at least two. Thus \(R\) is free over \(\mathbb Z\) with basis \((1,\alpha)\). Substituting the other root defines \(c:R\to R\), \(\alpha\mapsto\beta\), with \(c^2=1\) since \(-1-\beta=\alpha\).

Let \(V=R^3\), with origin \(s_0=(0,0,0)\) and points
\[
 s_1=(1,0,0),\qquad s_2=(0,1,0),\qquad s_3=(0,0,1).
\]
On scan~75 (folio~74) the affine maps are
\begin{align*}
 \sigma_0(x,y,z)&=(1-x-y-z,y,z),\\
 \sigma_1(x,y,z)&=(y+\beta z,x-\beta z,z),\\
 \sigma_2(x,y,z)&=(x,z,y),\\
 a(x,y,z)&=(\beta-x,1-\beta-y,1-\beta-z).
\end{align*}
The last map is the source's antipodal map. In homogeneous coordinates \((x,y,z,1)\), their matrices are respectively
\[
 M_0=\begin{pmatrix}-1&-1&-1&1\\0&1&0&0\\0&0&1&0\\0&0&0&1\end{pmatrix},\qquad
 M_1=\begin{pmatrix}0&1&\beta&0\\1&0&-\beta&0\\0&0&1&0\\0&0&0&1\end{pmatrix},
\]
\[
 M_2=\begin{pmatrix}1&0&0&0\\0&0&1&0\\0&1&0&0\\0&0&0&1\end{pmatrix},\qquad
 M_a=\begin{pmatrix}-1&0&0&\beta\\0&-1&0&1-\beta\\0&0&-1&1-\beta\\0&0&0&1\end{pmatrix}.
\]

\begin{lemma}[Exact inverse maps]\label{pr:lem-affine-inverses}
Each of \(\sigma_0,\sigma_1,\sigma_2,a\) is an affine automorphism of \(V\) whose inverse is itself. These maps and inverse identities are preserved by every base change from \(R\).
\end{lemma}
\sourcecredit{The affine formulas are Grothendieck's, scan~75 \cite[scan~75]{GrothCote70}. We follow those formulas by direct substitution.}
\begin{proof}\label{pr:lem-affine-inverses:proof}
For \(\sigma_0\), the first coordinate of the square is
\[
 1-(1-x-y-z)-y-z=x,
\]
and the other two coordinates are unchanged. For \(\sigma_1\), the first two coordinates of the square are
\[
 (x-\beta z)+\beta z=x,\qquad
 (y+\beta z)-\beta z=y,
\]
and the third is \(z\). The map \(\sigma_2\) exchanges the last two coordinates twice. Finally the three coordinates of \(a^2\) are
\[
 \beta-(\beta-x)=x,\quad
 1-\beta-(1-\beta-y)=y,\quad
 1-\beta-(1-\beta-z)=z.
\]
These identities have coefficients in \(R\). Applying any ring homomorphism \(R\to A\) to their coefficients gives the same inverse identities on \(A^3\).
\end{proof}

\begin{proposition}[The two corrected point values]\label{pr:prop-points}
The exact affine words
\[
 p=\sigma_1(s_3),\qquad d=\sigma_0\sigma_1(s_3),\qquad q=a(d)
\]
have values
\[
 p=(\beta,-\beta,1),\qquad d=(0,-\beta,1),\qquad q=(\beta,1,-\beta).
\]
In the notation of scan~75, \(p=s'_3\). On scans~76 and~88, \(d=s''_3\), so \(q=a(s''_3)\). In the earlier table these are \(X_4,X_5,Y_5\), respectively. We also have \(q=\sigma_2(p)\).

With \(2\) as the disputed last digit of \(s'_3\) and \(1-2\beta\) as the middle entry of \(a(s''_3)\), the discrepancies are
\[
 (\beta,-\beta,2)-p=(0,0,1),\qquad
 (\beta,1-2\beta,-\beta)-q=(0,-2\beta,0).
\]
Both differences are nonzero over \(R\) and over either real quadratic embedding used for the icosahedron.
\end{proposition}
\sourcecredit{See Grothendieck's formulas \cite[scans~75--76, 88, 92--93 and~100]{GrothCote70}.
Compare \citep[K70-02]{IVSA04Marks}, the variant in \citep[K70-05]{IVK70Reading} and the second entry in \citep[item~7068]{IVCote70Dossier}.}
\begin{proof}\label{pr:prop-points:proof}
The origin is fixed by \(\sigma_1\), so the first three entries of column three of \(M_1\) give
\[
 \sigma_1(0,0,1)=(\beta,-\beta,1).
\]
Applying \(\sigma_0\) gives
\[
 \sigma_0(\beta,-\beta,1)
 =\bigl(1-\beta+\beta-1,-\beta,1\bigr)
 =(0,-\beta,1).
\]
Applying \(a\) to the last vector gives
\[
 a(0,-\beta,1)
 =\bigl(\beta,1-\beta+\beta,1-\beta-1\bigr)
 =(\beta,1,-\beta).
\]
The map \(\sigma_2\) sends \((\beta,-\beta,1)\) to the same vector, establishing the further exact word relation on \(s_3\).

Since the generators are involutions, \(\sigma_1(p)=s_3\), \(\sigma_0(d)=p\) and \(a(q)=d\). On the other hand,
\[
 a(\beta,1-2\beta,-\beta)=(0,\beta,1),
\]
whereas \(d=(0,-\beta,1)\). As \(\alpha\beta=-1\), the difference \(2\beta\) vanishes in a nonzero \(R\)-algebra exactly when \(2=0\). The first discrepancy has a unit coordinate and survives every such specialization. In particular both discrepancies survive the two real embeddings.

In characteristic two, (17) on scan~92 gives translation by \((\beta,\alpha,\alpha)\), since \(1-\beta=2+\alpha\). The two final entries in the sentence following (17) are \(1,1\). For the geometric consequence see the discussion on p.~\pageref{rf:par-ico-translation} and \citep[claim~7153]{IVCote70Dossier}.
\end{proof}

\section{Norm, conjugation, and inverse homotheties}

\begin{proposition}[The negative norm and the exact reciprocal]\label{pr:prop-norm}
For \(\lambda=2\alpha-1\), one has
\[
 c(\lambda)=2\beta-1=-3-2\alpha,\qquad
 \lambda^{-1}=2\alpha+3=-c(\lambda),
\]
and
\[
 \lambda c(\lambda)=-1,\qquad
 \lambda\lambda^{-1}=1.
\]
The norm of \(\lambda\), defined as the determinant of multiplication by \(\lambda\) on the free \(\mathbb Z\)-module \(R\), is \(-1\). This is also the field norm in \(\mathbb Q(\sqrt5)\).

For homotheties with fixed center \(o\), writing
\[
 H_r(v)=o+r(v-o),
\]
the exact maps satisfy
\[
 H_\lambda^{-1}=H_{2\alpha+3},\qquad
 H_{c(\lambda)}=H_{-1}\circ H_{\lambda^{-1}},\qquad
 H_\lambda\circ H_{c(\lambda)}=H_{-1}.
\]
Thus a scale called \(\lambda'\) satisfying \(\lambda\lambda'=1\) is exactly \(\lambda^{-1}\); the source's algebraic conjugate scale is its negative.
\end{proposition}
\sourcecredit{Compare scans~77 and~90 \cite[scans~77, 90]{GrothCote70} and the correction in \citep[K70-03]{IVSA04Marks}. The matrix below distinguishes the conjugate from the reciprocal.}
\begin{proof}\label{pr:prop-norm:proof}
Using the sum and product of the roots,
\begin{align*}
 (2\alpha-1)(2\beta-1)
 &=4\alpha\beta-2(\alpha+\beta)+1\\
 &=-4+2+1=-1.
\end{align*}
Since \(\beta=-1-\alpha\), its second factor is \(-3-2\alpha\). Negating that factor gives \(2\alpha+3\), whose product with \(\lambda\) is \(1\). This proves the claimed inverse directly, without dividing by an unverified element.

The images of the basis elements under multiplication by \(\lambda\) are
\[
 \lambda\cdot1=-1+2\alpha,\qquad
 \lambda\cdot\alpha=2\alpha^2-\alpha=2-3\alpha.
\]
The matrix is
\[
 \begin{pmatrix}-1&2\\2&-3\end{pmatrix},
\]
whose determinant is \(3-4=-1\). The polynomial \(u^2+u-1\) is irreducible over
\(\mathbb Q\), because its only possible integral rational roots
are \(1\) and \(-1\), neither of which is a root. Thus
\[
 K=\mathbb Q[u]/(u^2+u-1)
\]
is a field. Write \(\alpha_K\) for the class of \(u\). The map
\[
 R\longrightarrow K,\qquad m+n\alpha\longmapsto m+n\alpha_K
\]
is injective: the two displayed bases are respectively independent
over \(\mathbb Z\) and \(\mathbb Q\). The induced map
\[
 \operatorname{Frac}(R)\longrightarrow K,\qquad
 \frac{a}{b}\longmapsto\frac{a(\alpha_K)}{b(\alpha_K)}
\]
is defined because a nonzero denominator in \(R\) has nonzero image.
Its inverse sends \(x+y\alpha_K\), for \(x,y\in\mathbb Q\), to
\(x+y\alpha\) in \(\operatorname{Frac}(R)\). Common integer
denominators define that expression, and the relation
\(\alpha^2=1-\alpha\) proves multiplicativity. Both composites
fix \(\mathbb Q\) and the displayed generator, hence every element.

The precise comparison with the radical field is
\[
 F:K\longrightarrow\mathbb Q(\sqrt5),\qquad
 F(\alpha_K)=\frac{\sqrt5-1}{2},
 \qquad
 F^{-1}(\sqrt5)=2\alpha_K+1.
\]
Indeed,
\[
 \left(\frac{\sqrt5-1}{2}\right)^2+
 \frac{\sqrt5-1}{2}-1=0,\qquad
 (2\alpha_K+1)^2=4(1-\alpha_K)+4\alpha_K+1=5.
\]
These equations make both homomorphisms well-defined. Their
composites fix the respective generators, since
\[
 \frac{(2\alpha_K+1)-1}{2}=\alpha_K,\qquad
 2\frac{\sqrt5-1}{2}+1=\sqrt5,
\]
and they fix every rational scalar. Thus they are mutual inverses.

Multiplication by \(\lambda_K=2\alpha_K-1\) on \(K\) has the
same matrix as the displayed multiplication on \(R\), now in the
\(\mathbb Q\)-basis \((1,\alpha_K)\). The isomorphism \(F\)
satisfies
\[
 F\circ m_{\lambda_K}=m_{F(\lambda_K)}\circ F,\qquad
 F(\lambda_K)=\sqrt5-2.
\]
In the transported basis
\((1,(\sqrt5-1)/2)\), the multiplication matrix is therefore
again \(\left(\begin{smallmatrix}-1&2\\2&-3\end{smallmatrix}\right)\).
The determinant definition of the field norm gives
\(N_{\mathbb Q(\sqrt5)/\mathbb Q}(\sqrt5-2)=-1\), exactly the
integral norm under the stated isomorphisms.

Finally, direct substitution yields
\[
 H_r(H_s(v))=o+r\bigl(o+s(v-o)-o\bigr)=o+rs(v-o)=H_{rs}(v).
\]
The unit identity gives the inverse formula, and the negative-conjugate identity gives both further compositions. Over the source's real coordinate space, \(H_{-1}\) is the antipodal map about \(o\), and differs from the identity on every point distinct from \(o\): equality would give \(2(v-o)=0\), which implies \(v=o\) over \(\mathbb R\). This locates the sign error in the actual affine maps.
\end{proof}

\section{The endpoint of the coordinate tail}

Take \(n\geq1\), \(1\leq i\leq n\), \(B=\mathbb Z[c]\), and \(E=B^{n+1}\) with basis \(e_1,\ldots,e_{n+1}\). The parameter on scan~18 is \(c=1+\alpha_i\). Scan~16 considers \(1\leq i\leq n-1\). We include the terminal transposition \(i=n\) by allowing the sum to be empty. We start with the following columns.
\[
 L(e_j)=e_j\quad(j<i),\qquad
 L(e_i)=e_{i+1},\qquad L(e_{i+1})=e_i,
\]
\[
 L(e_j)=e_j-ce_i+ce_{i+1}\quad(j>i+1).
\]
These columns define a unique \(B\)-linear map. Empty sums in what follows are zero.

\begin{proposition}[Exact coordinate map and homogeneous control]\label{pr:prop-tail}
Put
\[
 T_i(x)=\sum_{j=i+2}^{n+1}x_j.
\]
The specified matrix has coordinate formula
\[
 L(x_1,\ldots,x_{n+1})
 =\bigl(x_1,\ldots,x_{i-1},
 x_{i+1}-cT_i(x),\ x_i+cT_i(x),
 x_{i+2},\ldots,x_{n+1}\bigr).
\]
It is an involution, preserves the sum of all coordinates, and fixes the hyperplane
\[
 x_i-x_{i+1}+cT_i(x)=0.
\]
The tail in this formula ends at \(n+1\). If a new homogeneous coordinate \(u\) is appended and wrongly included in the tail, the resulting map on the chart \(u=1\) is exactly
\[
 \widetilde L(x)=L(x)+c(-e_i+e_{i+1}).
\]
Its relation to the specified matrix is the explicit conjugacy
\[
 \widetilde L=t_{-ce_i}\circ L\circ t_{ce_i},\qquad t_v(x)=x+v.
\]
It therefore has a different specified origin and basis action; for example at \(c=1\), \(\widetilde L(0)=-e_i+e_{i+1}\ne0=L(0)\).
\end{proposition}
\sourcecredit{We use Grothendieck's columns \cite[scans~16--19]{GrothCote70}. For the endpoint compare \citep[K70-04]{IVSA04Marks} and the calculation on p.~\pageref{rf:par-tail}. For the hypotheses leading to this matrix over a general base, see \citep[claim~7122]{IVCote70Dossier}. Here the columns are given.}
\begin{proof}\label{pr:prop-tail:proof}
For \(x=\sum_jx_je_j\), linearity gives \(L(x)=\sum_jx_jL(e_j)\). The coefficient of \(e_i\) is
\[
 x_{i+1}-c\sum_{j=i+2}^{n+1}x_j,
\]
and that of \(e_{i+1}\) is
\[
 x_i+c\sum_{j=i+2}^{n+1}x_j.
\]
Every other coefficient is unchanged. This proves the displayed formula and its endpoint directly from the complete column list.

The tail coordinates are unchanged by \(L\), so \(T_i(Lx)=T_i(x)\). Applying \(L\) twice gives in position \(i\)
\[
 (x_i+cT_i(x))-cT_i(x)=x_i,
\]
and in position \(i+1\)
\[
 (x_{i+1}-cT_i(x))+cT_i(x)=x_{i+1}.
\]
The remaining coordinates are unchanged twice. The sum of the two changed coordinates is \(x_i+x_{i+1}\), which proves the sum identity. Requiring the first changed coordinate to equal \(x_i\) gives the displayed hyperplane equation; the second equality is its negative, so there is no further fixed-point condition. For an explicit coordinate isomorphism, set
\(J_i=\{1,\ldots,n+1\}\setminus\{i\}\), and write
\[
 H_i=\{x\in E:x_i-x_{i+1}+cT_i(x)=0\}.
\]
Define \(\iota_i:B^{J_i}\longrightarrow H_i\) by retaining
the coordinates \(x_j=t_j\) for \(j\ne i\) and inserting
\[
 x_i=t_{i+1}-c\sum_{j=i+2}^{n+1}t_j.
\]
Substitution gives
\[
 x_i-x_{i+1}+cT_i(x)
 =t_{i+1}-c\sum_{j=i+2}^{n+1}t_j-t_{i+1}
   +c\sum_{j=i+2}^{n+1}t_j=0,
\]
so the stated codomain is correct. The inverse
\(\pi_i:H_i\longrightarrow B^{J_i}\) deletes coordinate \(i\).
The composite \(\pi_i\iota_i\) retains every \(t_j\), hence is
the identity. For \(x\in H_i\), the defining equation gives
\(x_i=x_{i+1}-cT_i(x)\), so reinserting that coordinate proves
\(\iota_i\pi_i(x)=x\). These are inverse \(B\)-linear maps,
and \(\lvert J_i\rvert=n\); no division by \(2\) is used.

To compare the extra-coordinate formula, define
\[
 j:E\longrightarrow E\oplus B,\quad j(x)=(x,1),\qquad
 p:E\oplus B\longrightarrow E,\quad p(x,u)=x,
\]
and
\[
 \widehat L(x,u)=\bigl(L(x)+cu(-e_i+e_{i+1}),u\bigr).
\]
The incorrect inclusion of \(x_{n+2}=u\) is exactly this last formula. Thus \(p\widehat L j=\widetilde L\), while the homogeneous matrix of the specified linear map is \((x,u)\mapsto(Lx,u)\), whose corresponding chart map is \(L\). The difference of the two chart maps is the displayed constant vector.

Since \(L(ce_i)=ce_{i+1}\),
\[
 t_{-ce_i}L t_{ce_i}(x)
 =L(x)+ce_{i+1}-ce_i=\widetilde L(x).
\]
This establishes their exact relationship. Specializing \(c\mapsto1\) in the coefficient ring gives the stated nonzero discrepancy at the origin over \(\mathbb Z\), because distinct basis vectors are linearly independent. At the endpoint \(i=n\), the correct sum is empty and \(L\) is the adjacent transposition of the last two coordinates; the same calculation still applies. Every displayed identity specializes under a ring homomorphism from \(B\), including in characteristic two.
\end{proof}

\begin{proposition}[The literal asymmetric tail control]\label{pr:prop-asymmetric-tail}
Retain \(E=\mathbb Z[c]^{n+1}\), \(L\), and \(T_i\) from Proposition~\ref{pr:prop-tail}. On \(E\oplus\mathbb Z[c]\), write the extra coordinate as \(u\) and define
\[
 D(x,u)=\bigl(L(x)+cu e_{i+1},u\bigr).
\]
Thus only the second changed component uses the extended tail \(T_i(x)+u\); the first uses \(T_i(x)\). This is the exact extended-domain control for the asymmetry in the printed formula. It is an automorphism with
\[
 D^{-1}(x,u)=\bigl(L(x)-cu e_i,u\bigr),\qquad
 D^2(x,u)=\bigl(x+cu(e_i+e_{i+1}),u\bigr).
\]
At \(c=1\) and \((x,u)=(0,1)\), its square differs from the identity. Both the second changed component and the printed fixed-hyperplane equation must therefore return to the tail ending at \(n+1\) for the specified involution.
\end{proposition}
\sourcecredit{On scan~19 the transcription ends the first sum at \(n+1\), the second and the fixed equation at \(n+2\) \cite[scan~19]{GrothCote70}. The last two digits have also been read as \(n+1\) \citep[K70-02]{IVK70Reading}. We test the asymmetric reading here. Proposition~\ref{pr:prop-tail} treats a simultaneous extension of the two sums.}
\begin{proof}\label{pr:prop-asymmetric-tail:proof}
The two changed coordinates of \(D\) are
\[
 x_{i+1}-cT_i(x),\qquad x_i+cT_i(x)+cu.
\]
Both \(T_i\) and \(u\) are unchanged. Applying the same formulas again gives
\[
 x_i+cT_i(x)+cu-cT_i(x)=x_i+cu
\]
and
\[
 x_{i+1}-cT_i(x)+cT_i(x)+cu=x_{i+1}+cu,
\]
proving the square formula. The specialization at \((0,1)\) with \(c=1\) adds the nonzero basis vector sum \(e_i+e_{i+1}\) over \(\mathbb Z\), so the square is not the identity.

For the inverse, define the shear
\[
 S(x,u)=(x+cu e_{i+1},u),\qquad
 S^{-1}(x,u)=(x-cu e_{i+1},u).
\]
Direct composition gives \(D=S\circ(L\oplus1)\). Because \(L^{-1}=L\) and \(L(e_{i+1})=e_i\), its inverse is
\[
 (L\oplus1)S^{-1}(x,u)=(L(x)-cu e_i,u).
\]
Both composites of this formula with \(D\) are the identity by the displayed factorization and inverse maps. The corrected fixed hyperplane is already proved in Proposition~\ref{pr:prop-tail}; using the same actual tail in both components restores that result and the involution identity.
\end{proof}

\section{The flag generator and the moved face}

Start with the flag \(r_0=(s_0,a_0,f_0)\) of the regular combinatorial map on scans~54--55. Its members are a vertex, an edge and a face. Scan~55 has \(\sigma_1(a_0)=a_0\) in the last position of its middle row, alongside the change of edge. We use \(\sigma_1(f_0)=f_0\) there, as on scan~56. The three adjacent flags are
\[
 \sigma_0(r_0)=(s_1,a_0,f_0),\qquad
 \sigma_1(r_0)=(s_0,a_1,f_0),\qquad
 \sigma_2(r_0)=(s_0,a_0,f_1).
\]
Here \(f_1\ne f_0\) by adjacency. For an equivariant map to geometric flags, the fixed entries descend to fixed entries by projection, as on scan~56 \citep[claim~7126]{IVCote70Dossier}. Distinct faces need not have distinct images under an arbitrary map. To infer movement in the realization one must distinguish the two images, as in (31)--(32) on scan~120.

\begin{proposition}[The exact third-generator condition]\label{pr:prop-flag}
For the third generator on the combinatorial flags, or on their images when the adjacent faces remain distinct, one has
\[
 \sigma_2(s_0)=s_0,\qquad \sigma_2(a_0)=a_0,
\]
while \(\sigma_2(f_0)=f_1\ne f_0\). In the affine frame used for the polyhedral coordinates, this action is realized by
\[
 \sigma_2(x,y,z)=(x,z,y),
\]
which fixes the vertex \((0,0,0)\) and the edge with endpoints \((0,0,0)\), \((1,0,0)\), and carries the face plane \(z=0\) onto the distinct face plane \(y=0\).
\end{proposition}
\sourcecredit{See the flag action, the affine formulas and (29)--(32) in \cite[scans~54--56, 75, 119--120]{GrothCote70}. Compare the correction by Claude Opus~5.5 \citep[K70-05]{IVSA04Marks}. We check the distinction of the planes in a frame and give an explicit regular tetrahedron.}
\begin{proof}\label{pr:prop-flag:proof}
Apply the three coordinate projections from the flag set to vertices, edges, and faces to the equality
\[
 \sigma_2(r_0)=(s_0,a_0,f_1).
\]
The vertex projection gives \(\sigma_2(s_0)=s_0\); the edge projection gives \(\sigma_2(a_0)=a_0\); and the face projection gives \(\sigma_2(f_0)=f_1\). The two flags differ in their face entry by the defining adjacent-flag operation, hence \(f_1\ne f_0\).

The affine realization verifies that this difference is preserved by the given frame. Write \(e_1=s_1-s_0\), \(e_2=s_2-s_0\), \(e_3=s_3-s_0\). The chosen frame makes these three vectors a basis. The stated affine map fixes \(s_0\) and \(s_1\), and exchanges \(s_2\) and \(s_3\). It carries
\[
 P_0=s_0+\operatorname{span}(e_1,e_2)
 \quad\hbox{onto}\quad
 P_1=s_0+\operatorname{span}(e_1,e_3).
\]
The inverse is the same map. The plane \(P_0\) contains \(s_2\), whereas \(P_1\) does not, since membership would express \(e_2\) as a linear combination of \(e_1,e_3\), contradicting the basis property. Consequently the source face in \(P_0\), which contains \(s_0,s_1,s_2\), cannot be fixed: its image lies in \(P_1\).

For a fully concrete regular control, equip the coordinate space \(\mathbb R^3\) with the inner product having Gram matrix
\[
 G=\begin{pmatrix}1&\tfrac12&\tfrac12\\
 \tfrac12&1&\tfrac12\\
 \tfrac12&\tfrac12&1\end{pmatrix}.
\]
Its quadratic form is
\[
 q(x,y,z)=\tfrac12\bigl(x^2+y^2+z^2+(x+y+z)^2\bigr),
\]
which is strictly positive on every nonzero real vector. For the six edges of the tetrahedron with vertices \(0,e_1,e_2,e_3\), one has
\[
 q(e_1)=q(e_2)=q(e_3)=1,
\]
\[
 q(e_1-e_2)=q(e_1-e_3)=q(e_2-e_3)=1+1-2\cdot\tfrac12=1.
\]
The tetrahedron is therefore regular for this specified metric. The linear map \(P(x,y,z)=(x,z,y)\) satisfies \(P^tGP=G\): its permutation leaves both the diagonal entries and all off-diagonal entries unchanged. It is an involutive isometry fixing \(0,e_1\) and exchanging \(e_2,e_3\).

An explicit transport to the ordinary Euclidean dot product is
\[
 T=\begin{pmatrix}
 1&\tfrac12&\tfrac12\\
 0&\tfrac{\sqrt3}{2}&\tfrac1{2\sqrt3}\\
 0&0&\sqrt{\tfrac23}
 \end{pmatrix},\qquad T^tT=G.
\]
Its inverse is the map
\[
 T^{-1}(X,Y,Z)=
 \left(X-\frac{Y}{\sqrt3}-\frac{Z}{\sqrt6},
 \frac{2Y}{\sqrt3}-\frac{Z}{\sqrt6},
 \sqrt{\frac32}\,Z\right).
\]
Multiplying the displayed triangular matrices checks both inverse composites. Thus \(T\) sends the coordinate tetrahedron isometrically to the Euclidean tetrahedron with vertices \(0,Te_1,Te_2,Te_3\), with all six edges of length one. The transported generator is
\[
 TPT^{-1}=\begin{pmatrix}
 1&0&0\\
 0&\tfrac13&\tfrac{2\sqrt2}{3}\\
 0&\tfrac{2\sqrt2}{3}&-\tfrac13
 \end{pmatrix}.
\]
It is orthogonal and its square is the identity, either by multiplying this matrix or by using \(P^tGP=G\) and \(P^2=1\) in the displayed conjugacy.

The coordinate map \(P\) preserves the edge \([0,e_1]\), sends the face \(\operatorname{conv}(0,e_1,e_2)\) to \(\operatorname{conv}(0,e_1,e_3)\), and those faces differ because \(e_2\) is absent from the latter plane. The invertible map \(T\) carries these same incidence statements to the Euclidean regular tetrahedron. Thus the proposed face-fixing formula fails in an explicit regular polyhedron with the exact source flag convention and a fully specified metric.
\end{proof}

\section{Quadratic ratios and ordered reflection products}

\begin{proposition}[Quadratic ratio and reflection trace]
\label{pr:prop-reflection-ratio}
Let \(A\) be a commutative ring and \(M\) a free \(A\)-module
with ordered basis \((u,v)\). Let \(q:M\to A\) be a quadratic
form, so \(q(rx)=r^2q(x)\) and its polar form
\[
B(x,y)=q(x+y)-q(x)-q(y)
\]
is bilinear.  Write \(a=q(u)\), \(b=q(v)\), and \(c=B(u,v)\), with
\(a,b\in A^\times\).  The maps
\[
s_u(x)=x-a^{-1}B(x,u)u,\qquad
s_v(x)=x-b^{-1}B(x,v)v
\]
are involutive isometries.  Their ordered product \(R=s_us_v\) has
determinant \(1\) and trace
\[
\alpha=\operatorname{tr}(R)=\beta-2,\qquad
\beta=\frac{c^2}{ab}.
\]
These statements hold in every characteristic.  The parameter
translation \(\beta\longmapsto\beta-2\) has inverse
\(\alpha\longmapsto\alpha+2\), and commutes with every homomorphism of
commutative rings.

On the unit domain \(\beta\in A^\times\), an invertible diagonal change
of the ordered basis gives
\[
q(u)=P,\qquad q(v')=Pt,\qquad B(u,v')=-Pt,
\qquad P=a,\quad t=\beta.
\]
Consequently, in Grothendieck's successive-line convention
\[
P_i=\prod_{j<i}\beta_j,\qquad
q(a_i)=P_i,\quad q(a_{i+1})=P_i\beta_i,\quad
B(a_i,a_{i+1})=-P_i\beta_i,
\]
where the factors are units and the two successive vectors
form a basis of their span, the ratio is \(\beta_i\) and
the trace on this span is \(\alpha_i=\beta_i-2\).
\end{proposition}

\sourcecredit{See Grothendieck's unit hypothesis on scan~33
and the successive values at the top of scan~34
\cite[scans~33--34]{GrothCote72}. In the real Coxeter convention
of \citet[Definition~3.1, (3.2)--(3.3), p.~15]{DGKLMReflectionConventionC7},
the off-diagonal entries for the two normals are \(c/a,c/b\).
Their product is our \(\beta\). The calculation below needs
neither the Coxeter sign conditions nor a restriction on the
characteristic. The trace is taken on this plane.}
\begin{proof}
\label{pr:prop-reflection-ratio:proof}
Symmetry of \(B\) follows from commutativity of addition.  Homogeneity
and the definition of \(B\) give
\[
B(u,u)=q(2u)-2q(u)=2a,\qquad B(v,v)=2b.
\]
For \(x,y\in A\), bilinearity and homogeneity therefore give the exact
coordinate expression
\[
q(xu+yv)=ax^2+cxy+by^2.
\]

Put \(t=a^{-1}B(x,u)\).  Then
\[
q(s_u(x))=q(x-tu)=q(x)-tB(x,u)+t^2a=q(x).
\]
Moreover,
\[
B(s_u(x),u)=B(x,u)-a^{-1}B(x,u)\,2a=-B(x,u).
\]
Substituting this equality in the definition of \(s_u\) yields
\(s_u(s_u(x))=x\).  These calculations prove both isometry and the
explicit inverse \(s_u^{-1}=s_u\).  Replacing \(u,a\) by \(v,b\)
proves \(s_v^{-1}=s_v\) and the corresponding isometry identity.
No division by \(2\) has occurred; the equations retain their stated
meaning in characteristic \(2\).

Let
\[
\Phi:A^2\longrightarrow M,\qquad \Phi(x,y)=xu+yv.
\]
Its inverse sends a vector to its unique pair of coefficients in the
ordered basis \((u,v)\).  Thus
\(\Phi^{-1}\Phi(x,y)=(x,y)\) and
\(\Phi\Phi^{-1}(z)=z\).  Direct substitution gives
\[
U=\Phi^{-1}s_u\Phi=
\begin{pmatrix}-1&-c/a\\0&1\end{pmatrix},\qquad
V=\Phi^{-1}s_v\Phi=
\begin{pmatrix}1&0\\-c/b&-1\end{pmatrix},
\]
and hence
\[
\Phi^{-1}R\Phi=UV=
\begin{pmatrix}
\beta-1&c/a\\
-c/b&-1
\end{pmatrix}.
\]
Its inverse is the explicitly reversed product
\[
VU=
\begin{pmatrix}
-1&-c/a\\
c/b&\beta-1
\end{pmatrix}.
\]
Indeed,
\((UV)(VU)=U(V^2)U=I\) and
\((VU)(UV)=V(U^2)V=I\).
The determinant of \(UV\) is
\(-(\beta-1)+c^2/(ab)=1\), and its trace is
\(\beta-2\), as asserted.

For completeness, this trace is independent of the chosen basis.
For matrices over a commutative ring,
\[
\operatorname{tr}(XY)=\sum_{i,j}X_{ij}Y_{ji}
=\sum_{j,i}Y_{ji}X_{ij}=\operatorname{tr}(YX).
\]
Thus \(\operatorname{tr}(D^{-1}(UV)D)=\operatorname{tr}(UV)\)
for every invertible change-of-basis matrix \(D\).

The parameter maps
\[
F_A(t)=t-2,\qquad G_A(z)=z+2
\]
satisfy \(G_AF_A(t)=t\) and \(F_AG_A(z)=z\).  For a ring map
\(\rho:A\longrightarrow A'\), the identity \(\rho(2)=2\) gives
\(\rho F_A=F_{A'}\rho\) and \(\rho G_A=G_{A'}\rho\).
Equivalently, the polynomial-ring maps
\[
\mathbb Z[\alpha]\longrightarrow\mathbb Z[\beta],
\quad \alpha\longmapsto\beta-2,
\qquad
\mathbb Z[\beta]\longrightarrow\mathbb Z[\alpha],
\quad \beta\longmapsto\alpha+2
\]
have both composites equal to the identity.

We next give the exact change to the source normalization.  When
\(\beta\) is a unit, \(c^2=ab\beta\) is a unit, and
\[
c^{-1}=c\,(ab\beta)^{-1}
\]
is an inverse of \(c\).  Set
\[
r=-c/b,\qquad v'=rv,\qquad
D=\begin{pmatrix}1&0\\0&r\end{pmatrix},\qquad
D^{-1}=\begin{pmatrix}1&0\\0&-b/c\end{pmatrix}.
\]
Both products \(D^{-1}D\) and \(DD^{-1}\) are \(I\).  The new
coefficient map is \(\Phi'=\Phi D\), with inverse
\((\Phi')^{-1}=D^{-1}\Phi^{-1}\); both composites are the identity.
The new norm and polar values are
\[
q(v')=r^2b=\frac{c^2}{b}=a\beta,\qquad
B(u,v')=rc=-\frac{c^2}{b}=-a\beta.
\]
For every unit \(r\), since \(b=q(v)\) is a unit, we have
\[
s_{rv}(x)
=x-\frac{B(x,rv)}{q(rv)}rv
=x-\frac{rB(x,v)}{r^2b}rv=s_v(x).
\]
The normalized basis therefore describes the same two reflection
maps.  Its product matrix is the conjugate
\[
D^{-1}(UV)D=
\begin{pmatrix}
\beta-1&-\beta\\1&-1
\end{pmatrix}.
\]
Writing \(P=a\) and \(t=\beta\) gives precisely
\(a=P\), \(b'=Pt\), and \(c'=-Pt\).  Conversely, from these
three displayed values one obtains
\[
\frac{(c')^2}{ab'}
=\frac{P^2t^2}{P^2t}=t,\qquad
\operatorname{tr}(R)=t-2.
\]
This proves the normalization and its return calculation.

For the successive-line values in the statement, substituting
\(P=P_i\) and \(t=\beta_i\) gives the claimed ratio and trace
without changing any parameter.  If a finite product of the
\(\beta_j\) is a unit, each factor is a unit: an explicit inverse of
\(\beta_j\) is the product of all the other factors multiplied by
the inverse of the whole product.  Thus either a list of unit factors
or an explicitly invertible finite product supplies the inverses
used here.  The formulas do not infer an unstated unit condition from
the faint prose of the manuscript.
\end{proof}

\begin{proposition}[The Euclidean angle and a product of order three]
\label{pr:prop-euclidean-control}
Let \(E\) be a real Euclidean plane, put
\(q(x)=\langle x,x\rangle\), and let \(u,v\) be nonzero vectors.
For the associated quadratic reflections,
\[
\beta=\frac{B(u,v)^2}{q(u)q(v)}=4\cos^2\theta,\qquad
\operatorname{tr}(s_us_v)=\alpha
=\beta-2=2\cos(2\theta),
\]
where \(\theta\in[0,\pi]\) is the angle between \(u\) and \(v\).
For nonparallel normals there is an explicit orthonormal frame in
which the ordered product has matrix
\[
\begin{pmatrix}
\cos(2\theta)&\sin(2\theta)\\
-\sin(2\theta)&\cos(2\theta)
\end{pmatrix};
\]
reversing the product gives its inverse.  Parallel nonzero normals
give the identity product and the same ratio and trace formulas.

The positive definite form
\[
q_+(x,y)=x^2+xy+y^2
\]
gives a product of exact order \(3\) with
\(\beta=1\) and \(\alpha=-1\).  Its involutive basis change
\((x,y)\longmapsto(x,-y)\) gives the source-normalized form
\[
q_-(x,y)=x^2-xy+y^2,
\]
with \(a=b=1\), \(c=-1\), and angle \(2\pi/3\), preserving
the ratio, trace, and order.  On this control,
\[
\beta=\alpha+2=1,\qquad
2(2\cos^2\theta+1)=3,\qquad
4\cos(2\theta)=-2,
\]
whereas a sign change alone gives
\[
2(2\cos^2\theta-1)=-1=\alpha.
\]
Consequently the corrected source convention is
\[
\beta_i=\frac{B(a_i,a_{i+1})^2}{q(a_i)q(a_{i+1})}
=4\cos^2\theta_i,\qquad
\alpha_i=\beta_i-2
=2(2\cos^2\theta_i-1)=2\cos(2\theta_i).
\]
\end{proposition}

\sourcecredit{Compare scans~34, 36 and~45 of
\cite{GrothCote72}. Scan~34 gives the consistent convention.
For the conflict on scan~36 see \citep[K72-02]{IVSA04Marks}
and \citep[K72-03, S36]{IVK72Chain}. At \(\theta=0\) the last
two expressions there give \(6\) and \(4\). The comparison by
GPT-6 Astra Pro (OpenAI), dossier item~915 and claim~1112,
also tests \(\theta=\pi/3\). We follow this case through the
change of basis, since changing a single sign still leaves
an incorrect identification of the parameters.}
\begin{proof}
\label{pr:prop-euclidean-control:proof}
For the Euclidean quadratic form, expansion gives
\[
B(x,y)=2\langle x,y\rangle,\qquad
s_u(x)=x-\frac{2\langle x,u\rangle}{\langle u,u\rangle}u.
\]
For every nonzero real \(r\), direct cancellation gives
\(s_{ru}=s_u\).  Therefore replacing each normal by its unit
representative preserves both reflection maps.  It also preserves
the ratio, since the numerator and denominator are multiplied by
the same factor \(r^2s^2\) when the two normals are multiplied by
\(r\) and \(s\).

Suppose first that the normals are nonparallel.  Put
\[
\begin{aligned}
&e=\frac{u}{\|u\|},\qquad w=\frac{v}{\|v\|},\\
&d=\langle e,w\rangle,\qquad
h=\sqrt{1-d^2}>0,\qquad
k=\frac{w-de}{h}.
\end{aligned}
\]
Then \(\langle e,k\rangle=0\), \(\|k\|=1\), and
\(w=de+hk\).  The map
\[
O:\mathbb R^2\longrightarrow E,\qquad O(x,y)=xe+yk
\]
has inverse
\[
O^{-1}(z)=(\langle z,e\rangle,\langle z,k\rangle).
\]
The orthonormality identities prove both
\(O^{-1}O=I_{\mathbb R^2}\) and \(OO^{-1}=I_E\), and prove
\(\langle OX,OY\rangle=X^{\mathsf T}Y\).
Thus this is an explicit Euclidean isometry, with
\(O^{-1}e=(1,0)\), \(O^{-1}w=(d,h)\).
There is a unique \(\theta\in(0,\pi)\) with
\(d=\cos\theta\) and \(h=\sin\theta\).

The coefficient map for the ordered normal basis \((e,w)\) is
\(\Phi_e=OP_\theta\), where
\[
P_\theta=
\begin{pmatrix}1&d\\0&h\end{pmatrix},\qquad
P_\theta^{-1}=
\begin{pmatrix}1&-d/h\\0&1/h\end{pmatrix}.
\]
Multiplication gives \(P_\theta^{-1}P_\theta=I\) and
\(P_\theta P_\theta^{-1}=I\).  Hence
\(\Phi_e^{-1}=P_\theta^{-1}O^{-1}\), again with both inverse
composites verified.  In this normal basis, the preceding proposition
has \(a=b=1\), \(c=2d\), and
\[
R_e=
\begin{pmatrix}4d^2-1&2d\\-2d&-1\end{pmatrix}.
\]
The product in the orthonormal frame is exactly
\[
O^{-1}(s_us_v)O=P_\theta R_eP_\theta^{-1}
=
\begin{pmatrix}2d^2-1&2dh\\-2dh&2d^2-1\end{pmatrix}.
\]
Using \(d^2+h^2=1\), \(2d^2-1=\cos(2\theta)\), and
\(2dh=\sin(2\theta)\) gives the displayed ordered rotation.
Its transpose is its inverse, as follows by multiplying the two
matrices and using
\((2d^2-1)^2+(2dh)^2=1\).
The reversed reflection product is also its inverse because
\((s_us_v)(s_vs_u)=s_u(s_v^2)s_u=I\) and the reverse
composite is \(I\).  Finally,
\[
\beta=(2d)^2=4\cos^2\theta,\qquad
\alpha=4\cos^2\theta-2=2\cos(2\theta).
\]

For parallel nonzero normals, write \(v=ru\) with \(r\ne0\).
The previously verified cancellation gives \(s_v=s_u\), so
\(s_us_v=I_E\) and its trace is \(2\).  Also
\[
\beta=
\frac{4r^2\langle u,u\rangle^2}
{\langle u,u\rangle\,r^2\langle u,u\rangle}=4.
\]
The angle is \(0\) for \(r>0\) and \(\pi\) for \(r<0\), so the
same trigonometric identities give \(\alpha=2\).
This argument uses no inverse of a singular normal-basis matrix.

We now verify the finite control with all its metric and basis maps.
The identity
\[
q_+(x,y)=\left(x+\frac y2\right)^2+\frac{3y^2}{4}
\]
proves positive definiteness.  More explicitly,
\[
T=
\begin{pmatrix}1&1/2\\0&\sqrt3/2\end{pmatrix},\qquad
T^{-1}=
\begin{pmatrix}1&-1/\sqrt3\\0&2/\sqrt3\end{pmatrix}
\]
satisfy \(T^{-1}T=TT^{-1}=I\) and
\[
T^{\mathsf T}T=
\begin{pmatrix}1&1/2\\1/2&1\end{pmatrix}.
\]
Consequently \(q_+(z)=\|Tz\|^2\).  The two standard basis
vectors \(u=(1,0)\), \(v=(0,1)\) map to
\((1,0)\) and \((1/2,\sqrt3/2)\), respectively, proving that
their Euclidean angle is \(\pi/3\) under this isometry.  The
polar pairing is \(c=1\) and both norms are \(1\).  Thus
\[
U_+=\begin{pmatrix}-1&-1\\0&1\end{pmatrix},\qquad
V_+=\begin{pmatrix}1&0\\-1&-1\end{pmatrix},\qquad
R_+=U_+V_+=\begin{pmatrix}0&1\\-1&-1\end{pmatrix}.
\]
Direct multiplication gives
\[
R_+^2=\begin{pmatrix}-1&-1\\1&0\end{pmatrix},\qquad
R_+^3=I.
\]
Since \(R_+\ne I\), its order is exactly \(3\); its determinant
is \(1\), trace is \(-1\), and quadratic ratio is \(1\).

To pass to the source normalization, set
\[
J=\begin{pmatrix}1&0\\0&-1\end{pmatrix}.
\]
Both inverse composites are \(J^{-1}J=JJ^{-1}=J^2=I\).
The map \(J:(\mathbb R^2,q_-)\longrightarrow
(\mathbb R^2,q_+)\) is an isometry because
\[
q_+(J(x,y))=x^2-xy+y^2=q_-(x,y).
\]
Equivalently, this is the ordered-basis replacement
\((u,v)\longmapsto(u,-v)\) in the \(q_+\)-plane.  Both descriptions
have the same explicit inverse \(J\).  The new norms and polar
value are \(a=b=1\), \(c=-1\), precisely the preceding
source normalization with \(P=t=1\).  The reflection in \(-v\)
equals the reflection in \(v\), and the new product matrix is
\[
R_-=J^{-1}R_+J=JR_+J
=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}.
\]
The return identity \(JR_-J=R_+\) and \(R_-^3=I\) follow
by the displayed inverse composites.  The Euclidean realization
of \(q_-\) is \(TJ\), with inverse \(JT^{-1}\); their two
composites are \(I\).  Its two standard basis vectors map to
\((1,0)\) and \((-1/2,-\sqrt3/2)\), whose angle in
\([0,\pi]\) is \(2\pi/3\).  Therefore
\[
\cos^2(2\pi/3)=\frac14,\qquad
\cos(4\pi/3)=-\frac12.
\]
The squared cosine, ratio, and trace agree with those of the
\(\pi/3\) control, as the explicit conjugacy already proved.

One can first test the lower source display with its own literal
ratio label.  Denote that label by \(\alpha_{\mathrm{raw}}\).
Its first equation gives \(\alpha_{\mathrm{raw}}=1\) on this
control, so its next expression
\(\alpha_{\mathrm{raw}}+2\) is \(3\), whereas its final
expression \(4\cos(2\theta)\) is \(-2\).  Thus the literal
chain already fails before any relabelling.  The exact passage to
the corrected convention is
\[
\beta=\alpha_{\mathrm{raw}},\qquad
\alpha=\alpha_{\mathrm{raw}}-2;
\]
the inverse recovers
\(\alpha_{\mathrm{raw}}=\beta=\alpha+2\).

Substituting these exact values in the corrected parameter convention gives
\[
\begin{aligned}
\beta&=\alpha+2=1,\\
2(2\cos^2\theta+1)&=2\left(\frac12+1\right)=3,\\
4\cos(2\theta)&=4\left(-\frac12\right)=-2.
\end{aligned}
\]
Replacing only the plus sign in the parenthesis gives
\[
2(2\cos^2\theta-1)
=2\left(\frac12-1\right)=-1=\alpha,
\]
which still does not equal \(\beta=1\).  Thus that isolated sign
change does not repair the chain.  The ratio must be labeled
\(\beta\), the trace must be labeled \(\alpha=\beta-2\), and
the double-angle coefficient must be \(2\), exactly as on
Grothendieck's scan~34.

Finally, the finite product identity
\[
\prod_{j\in I}\beta_j=\prod_{j\in I}(\alpha_j+2)
\]
follows factor by factor from the explicitly invertible parameter
translation.  Hence the successive factors \(\alpha_j+2\) on
scan~45 retain their mathematical values after this repair.
They cannot be replaced by \(\alpha_j\) under the same translation:
already the one-factor control gives \(1\) on the first side
and \(-1\) for that replacement.
\end{proof}

\section{The source formulas and their dependent uses}

In the row for \(s'_3\) on scan~76 the transcription gives
\(1\) as last coordinate. The enlarged detail favors \(2\),
one of the two readings in \citep[K70-05]{IVK70Reading}.
Proposition~\ref{pr:prop-points} forces \(1\) independently.
So do the entry on scan~88 and the adjacent image
\(a(s'_3)=(0,1,-\beta)\) on scan~76.
For \(a(s''_3)\) the middle coordinate \(1\) agrees with
the uncanceled entry in (18) on scan~93 and with the
substitution in the quadric on scan~100.

The overwritten final unit in the norm line on scan~77
does not supply a chronology of ink layers. The proposed positive
norm is refuted by Proposition~\ref{pr:prop-norm}; the negative
identity is already present on scan~90. Every use of the
conjugate as an inverse homothety must use the proved intervening
antipodal map. To compare point sets about the fixed center \(o\), use the
displacement map
\[
 C_o(v)=v-o,\qquad C_o^{-1}(w)=o+w.
\]
The two composites give \(o+(v-o)=v\) and \((o+w)-o=w\).
Moreover,
\[
 C_oH_{-1}C_o^{-1}(w)
 =C_o\bigl(o-((o+w)-o)\bigr)=C_o(o-w)=-w.
\]
Let \(X\) be a set of displacement vectors satisfying \(-X=X\).
Negation restricts to a bijection \(X\to X\), and its inverse is
itself because \(-(-w)=w\). The restriction
\(C_o:o+X\longrightarrow X\) and its inverse transport this
bijection to \(H_{-1}:o+X\longrightarrow o+X\).
Over \(\mathcal O[1/2]\) apply this to the face sums in
\eqref{rf:eq-ico-families}, with \(t=\alpha\) and \(t'=\beta\).
Each opposite triangle contributes the negative sum, so
\(\Phi'=\lambda\Phi\) implies \(c(\lambda)\Phi'=-\Phi=\Phi\) \citep[item~7069 and claim~7140]{IVCote70Dossier}.

The tuple on scan~19 ends at \(x_{n+1}\), which is also
the endpoint of the first sum. The column calculation in
Proposition~\ref{pr:prop-tail} forces that endpoint for
the second sum and the fixed equation. Extending both sums
by a new homogeneous coordinate gives a conjugate map on
the unit chart. Extending the second alone changes even the
square of the map over \(\mathbb Z[c]\), as shown in
Proposition~\ref{pr:prop-asymmetric-tail}.
The formulas agree again on setting the extra coordinate
equal to zero.

On scan~119, (29) appears to repeat the fixed edge and face
for the third generator. In the last equality the argument
has also been read as \(s_0\) \citep[K70-08]{IVK70Reading}
\citep[item~7221]{IVCote70Dossier}. A vertex cannot map to
a face. The face-fixing reading conflicts with (31)--(32)
on scan~120. Proposition~\ref{pr:prop-flag} gives the two
fixed entries and checks the change of face. The separate
question of recovering the stabilizers from these local
moves is treated in \S\ref{rf:sec-poly-residues}.

\paragraph{The reflection convention and its products.}
The unit hypotheses in Proposition~\ref{pr:prop-reflection-ratio}
are explicit. The corresponding change of basis and its inverse are
proved on that unit domain; no additional unit condition is inferred
from the faint source prose. The finite control in
Proposition~\ref{pr:prop-euclidean-control} first evaluates the
literal ratio label of scan~36 and only then applies the
invertible coefficient translation. It verifies both the incorrect
chain and the insufficiency of an isolated sign replacement.
Scan~34 already gives the ratio and the double-angle formula.
The factors on scan~45 are those in \eqref{rf:eq-ring-invariant-quadric}, with \(b_j=\beta_j\) and \(c_i=\prod_{j<i} b_j\). Thus
\[
 \beta_j=\alpha_j+2,\qquad
 \prod_{j\in I}\beta_j=\prod_{j\in I}(\alpha_j+2)
\]
for every finite index set \(I\). Replacing the factors
by the traces themselves fails already for the one-factor
example above. The polynomial formula on scan~45 still
makes sense if a factor ceases to be a unit. The recovery
of the ratio by division requires the two norms to be
invertible, as in Proposition~\ref{pr:prop-reflection-ratio}.
\chapter{Grothendieck's marked frames, dual vertices and invariant subspaces}
\label{ch:marked-frames-invariants}
\section*{Methods and source route}
The first construction follows Grothendieck's lift-and-pin argument:
projective transformations are lifted with their marked centers, and
successive image lines propagate a chosen first vector to a full basis
\cite[scans~14--17 and~95]{GrothCote72}.
The arbitrary-base local linearity argument uses the relative Picard
method recorded in EGA~II, Remark~4.2.7, with the precise modern
cohomology and descent inputs stated below
\cite[Remark~4.2.7]{EGAII}
\cite[Tags 0BXJ, 01XS, 0B91, 0B9S and 023Q]{Stacks}.
For the affine coordinates see scans~92--94, and for
invariant flags see scans~80--81. The dual-vertex calculation follows the
pairing, continuants and centering maps on scans~57--59
and the odd-numbered scans from~61 to~71. Scan~78 already
gives the correct primal translation
\cite[scans~57--59, 61, 63, 65, 67, 69, 71, 78, 80--81 and 92--94]{GrothCote72}.

For invariant spaces see the field classification in
Section~\ref{sec:ivs-invariants} and its source comparison there.
For the two directions of the transvection graph see
\hyperref[mf:par-propagation]{the endpoint examples}.
Theorems~\ref{mf:thm-fixed-scheme} and~\ref{mf:thm-flags-scheme}
give the equations of the invariant subspaces and complete flags.
The scalar continuant identity is an endpoint-minor specialization of
the Desnanot--Jacobi identity; its exact determinants are compared
below \cite[Section~4, equation~(30)]{BehrendDiFrancescoZinnJustin2013}.

What changes when the arrows are arbitrary isomorphisms of
\(S\)-schemes? Theorem~\ref{npl:thm-strings} used projective linear
arrows. We identify the two descriptions by recovering the linear
representatives from the geometry of the bundle. This will let us
compare the marked centers, the invariant flags and the dual
vertices without a choice of projective coordinates.

\section{Marked projective and vector data}
\label{mf:setup-groupoids}
Put \(N=n+1\), and use the abstract group \[
\Gamma_n=
\left\langle t_0,\ldots,t_n\;\middle|\;
t_it_j=t_jt_i\quad\text{for }|i-j|\geq2
\right\rangle .
\] There are no involution relations in this group. The source adds such relations later when it enters its quadratic-form discussion.

For a finite locally free module \(E\), write \[
\mathbf P_{\mathrm{lin}}(E)=
\operatorname{Proj}_S\operatorname{Sym}(E^\vee).
\] We use the source's line convention \(\check{\mathbb P}(E)\). Its relation to the quotient convention of EGA is explicit. On a base change \(T\to S\), a line subbundle \(M\hookrightarrow E_T\) is locally a direct summand, so dualizing gives a surjection \(E_T^\vee\twoheadrightarrow M^\vee\) onto an invertible module. Conversely, dualizing an invertible quotient of \(E_T^\vee\) gives a line subbundle of \(E_T^{\vee\vee}=E_T\). The natural bidual evaluation maps identify both composites with the original inclusion or quotient. These maps commute with base change, since all the modules in these split exact sequences are locally free. Thus EGA's sheaf in the quotient convention is \(E^\vee\).

A line subbundle \(L\subset E\) means a locally free rank-one submodule with locally free quotient. A vector pseudoreflection associated with \(L\) is an automorphism \(\sigma\) with \[
(\sigma-1)E\subset L.
\] It is \textbf{strict} when the map \(E\to L\) induced by \(\sigma-1\) is surjective. Locally, after choosing a generator \(a\) of \(L\), it has the form \[
\sigma=1+a\phi,\qquad
\phi:E\longrightarrow\mathcal O_S,\qquad
1+\phi(a)\in\mathcal O_S^\times.
\] Here \(a\phi\) denotes \(v\mapsto a\phi(v)\). The determinant is \(1+\phi(a)\), and, when this is a unit, the inverse is \[
(1+a\phi)^{-1}
=1-\frac{a\phi}{1+\phi(a)};
\] multiplication verifies the formula using \((a\phi)^2=\phi(a)a\phi\). Strictness says that \(\phi\) is surjective. Its axis is then the hyperplane subbundle \(\ker\phi\). A nonstrict first pseudoreflection is allowed; its marked line remains part of the data.

We spell out the associated-center condition projectively. On a chart \(C=\mathbf P_{\mathrm{lin}}(E)\), with \(h=\mathbf P_{\mathrm{lin}}(L)\), a projective transformation \(\tau\) is associated with \(h\) when it preserves \(h\) and preserves the projection from \(h\): \[
\pi_h:C\setminus h\longrightarrow
\mathbf P_{\mathrm{lin}}(E/L),
\qquad
\pi_h\circ\tau=\pi_h.
\] The equality is an equality of morphisms, and is preserved under base change. The lifting lemma below identifies this condition exactly with the preceding vector condition after a unique scalar normalization. A projective pseudoreflection is a transformation admitting such an associated center locally on the base. It is strict when it is nonidentity on every geometric fiber. In the strict case and projective dimension at least two, its center and axis are intrinsic, by the proof below.

The condition is independent of the vector chart: a linear isomorphism \(F:E\to E'\) with \(F(L)=L'\) induces \(\overline F:E/L\to E'/L'\), and \[
\pi_{h'}\circ\mathbf P_{\mathrm{lin}}(F)
=\mathbf P_{\mathrm{lin}}(\overline F)\circ\pi_h.
\] Thus conjugation by the projective transition transports the stated equality of projection morphisms.

Projective bundles may be taken to be \(S\)-schemes fppf locally isomorphic to \(\mathbf P^n_S\). This includes the usual projectivizations of vector bundles. The proof constructs a global trivialization for the particular objects occurring here. Projective morphisms in the groupoids are actual \(S\)-scheme isomorphisms.

\subsection{The vector groupoid}\label{mf:setup-vector-groupoid}

An object of \(\mathsf V_n(S)\) consists of:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  A locally free module \(E\) of rank \(N\).
\item
  Automorphisms \(\sigma_0,\ldots,\sigma_n\) defining an action of \(\Gamma_n\).
\item
  A section \(a_0\) giving a line subbundle \(L_0=\mathcal O_Sa_0\).
\item
  The containment \((\sigma_0-1)E\subset L_0\).
\item
  For \(1\leq i\leq n\), strict pseudoreflections \(\sigma_i\), with image lines \(L_i=(\sigma_i-1)E\).
\item
  The direct-sum equality and successive isomorphisms \[
  E=\bigoplus_{i=0}^nL_i,\qquad
  d_i=(\sigma_{i+1}-1)|_{L_i}:L_i\xrightarrow{\sim}L_{i+1}
  \quad(0\leq i<n).
  \]
\end{enumerate}

The final isomorphism condition is exactly the source's fiberwise nonincidence with the next axis: a map between line bundles is invertible precisely when its value is nonzero at every geometric point.

A morphism \[
F:(E,\sigma_*,a_0)\longrightarrow(E',\sigma'_*,a'_0)
\] is an \(\mathcal O_S\)-linear isomorphism satisfying \[
F\sigma_i=\sigma'_iF\quad(0\leq i\leq n),
\qquad F(a_0)=a'_0.
\]

\subsection{The projective groupoid}\label{mf:setup-projective-groupoid}

For \(n\geq2\), an object of \(\mathsf P_n(S)\) is a triple \[
(C,\tau_*,h_0)
\] where \(C\) is a projective bundle of dimension \(n\), the \(\tau_i\) define an action of \(\Gamma_n\), and \(h_0\) is a section, with the following conditions:

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  The transformation \(\tau_0\) is associated with \(h_0\), without a strictness requirement.
\item
  Each \(\tau_i\), for \(1\leq i\leq n\), is a strict pseudoreflection. Denote its intrinsic center and axis by \(h_i\) and \(H_i\).
\item
  The sections \(h_0,\ldots,h_n\) are independent in every geometric fiber.
\item
  The incidence condition \[
  h_i\notin H_{i+1}
  \quad(0\leq i<n)
  \] holds on every geometric fiber.
\end{enumerate}

A morphism \(f:(C,\tau_*,h_0)\to(C',\tau'_*,h'_0)\) is an \(S\)-scheme isomorphism satisfying \[
f\tau_i=\tau'_if\quad(0\leq i\leq n),
\qquad f\circ h_0=h'_0.
\] Uniqueness of the strict centers implies that it carries every \(h_i\) to \(h'_i\); no additional marking has been inserted.

The functor under examination is \[
\mathcal P:\mathsf V_n(S)\longrightarrow\mathsf P_n(S),
\quad
(E,\sigma_*,a_0)\longmapsto
\bigl(\mathbf P_{\mathrm{lin}}(E),\mathbf P_{\mathrm{lin}}(\sigma_*),
\mathbf P_{\mathrm{lin}}(\mathcal O_Sa_0)\bigr),
\] and on morphisms it is \(F\mapsto\mathbf P_{\mathrm{lin}}(F)\).

\begin{lemma}[local linear representatives over an arbitrary scheme]\label{mf:lem-lift-1}
Let \(S\) be any scheme and \(N\geq2\). Every \(S\)-isomorphism between projective bundles of dimension \(N-1\) has, locally on a common projective chart and then locally on the base, an invertible linear representative. Two representatives between the same vector bundles that induce the same projective isomorphism differ locally by multiplication by a unit.
\end{lemma}
\paragraph{Source and method credit.}
Grothendieck outlines the relative Picard argument over a locally
Noetherian connected base in EGA~II
\citep[Remark~4.2.7, p.~75]{EGAII}.
For the passage to an arbitrary base we use cohomology and base
change \citep[Tags 0BXJ, 01XS, 0B91 and 0B9S]{Stacks}.
\begin{proof}\leavevmode\phantomsection\label{mf:lem-lift-1:proof}
First consider \(g:\mathbf P^{N-1}_S\to\mathbf P^{N-1}_S\), and put \(\pi:\mathbf P^{N-1}_S\to S\). Over every field \(k\), the Picard group of positive-dimensional projective space is generated freely by \(\mathcal O(1)\). This is the field case of Stacks Tag 0BXJ. The pullback by an automorphism acts invertibly on this group. Since it preserves a nonzero globally generated invertible sheaf, it sends \(\mathcal O(1)\) to \(\mathcal O(1)\): the other possible generator \(\mathcal O(-1)\) has no global sections, by the projective-space cohomology calculation.

Consequently \[
\mathcal M=g^*\mathcal O(1)\otimes\mathcal O(-1)
\] restricts to the trivial line bundle on every geometric fiber. Its fiber cohomology is one-dimensional in degree zero and zero in every other degree.

Here is the complete scope of the cohomology input used to pass from fibers to the arbitrary base. For a proper morphism of finite presentation \(f:X\to S\) and a finitely presented \(\mathcal O_X\)-module \(\mathcal F\) flat over \(S\), Stacks Tag 0B91 says that \(Rf_*\mathcal F\) is perfect and commutes with arbitrary derived base change. Tag 0B9S says that the locus on which this complex is a locally free module of specified finite rank in a specified single degree is represented by an open subscheme, including its universal base-change property.

Apply these statements to \(\pi\) and \(\mathcal M\). The morphism \(\pi\) is proper, flat, and finitely presented; the invertible module \(\mathcal M\) is finitely presented and flat over \(S\). Every geometric point belongs to the open rank-one, degree-zero locus. That open is therefore all of \(S\). Thus \[
R\pi_*\mathcal M=K[0]
\] for an invertible module \(K\), with base change. The evaluation morphism \[
\pi^*K\longrightarrow\mathcal M
\] is an isomorphism on every geometric fiber. Between line bundles, this implies that its local coefficient is a unit at every point; it is therefore an isomorphism.

After trivializing \(K\) on the base, we obtain an isomorphism \[
g^*\mathcal O(1)\xrightarrow{\sim}\mathcal O(1).
\] Pullback of sections, followed by this isomorphism, gives an invertible map on the free module of linear homogeneous coordinates. Its dual is an invertible linear map \(G:\mathcal O_S^N\to\mathcal O_S^N\). On each standard affine chart, the coordinate ratios for \(g\) are the ratios of the corresponding pulled-back linear coordinates. These are exactly the coordinate ratios for \(\mathbf P_{\mathrm{lin}}(G)\). Hence \[
g=\mathbf P_{\mathrm{lin}}(G).
\] The same argument after trivializing the two vector bundles proves the assertion between different charts.

Finally suppose an invertible matrix \(A\) induces the identity on projective space. Preservation of each coordinate line gives \[
A(e_j)=c_je_j
\] with every \(c_j\) a unit. Preservation of the line generated by \(e_i+e_j\) then gives \(c_i=c_j\). Hence \(A=c\,1\). This argument is valid over a ring, including rings with nilpotents. Apply it to the quotient of two representatives. This proves the lemma.
\end{proof}

\begin{lemma}[normalization at a marked center]\label{mf:lem-lift-2}
Let \(E\) have rank \(N\geq2\), and let \(L\subset E\) be a line subbundle. A projective transformation associated with \(\mathbf P_{\mathrm{lin}}(L)\) has a unique linear lift \(\sigma\) satisfying \[
(\sigma-1)E\subset L.
\] This lift is compatible with every change of base and with conjugation by vector-bundle isomorphisms carrying the marked line to the marked line. Strictness of the projective transformation is equivalent to surjectivity of \(\sigma-1:E\to L\).
\end{lemma}
\paragraph{Source and method credit.}
On scan~17 the first center is given. It picks out a lift even on fibers where the first transformation is the identity. The proof never has to recover the first center from the transformation alone
\cite[scan~17]{GrothCote72}.
\begin{proof}\leavevmode\phantomsection\label{mf:lem-lift-2:proof}
By Lemma~\ref{mf:lem-lift-1}, locally choose an invertible representative \(G\). Since the marked section is preserved, \(G(L)=L\), so \(G\) induces an invertible map \(\overline G\) on \(E/L\). The equality of the two projections from the marked center implies \[
\mathbf P_{\mathrm{lin}}(\overline G)=1.
\] For example, after choosing a local complement to \(L\), restrict this equality to the projectivization of that complement. The scalar conclusion of Lemma~\ref{mf:lem-lift-1}, also valid tautologically when \(E/L\) has rank one, gives \[
\overline G=c\,1
\] for a unit \(c\). Set \(\sigma=c^{-1}G\). It induces the identity on \(E/L\), which is precisely the desired containment.

If two such lifts induce the same projective map, their quotient is scalar, say \(u\,1\). Their induced quotient maps on the nonzero locally free module \(E/L\) are both the identity, so \(u=1\). The local normalized lifts consequently glue, and the same uniqueness proves the base-change and conjugation assertions.

Locally write \(\sigma=1+a\phi\). On a geometric fiber, this induces the identity on projective space precisely when \(\sigma\) is scalar. Since \(\sigma\) acts identically on the quotient by \(a\), that scalar must be one. Thus projective nonidentity on that fiber is equivalent to \(\phi\) being nonzero on that fiber. Fiberwise nonvanishing of a homomorphism to a line bundle is equivalent to its surjectivity. This proves the strictness assertion.
\end{proof}

\begin{lemma}[uniqueness without a marked center in vector rank at least three]\label{mf:lem-lift-3}
Let \(N\geq3\). A strict projective pseudoreflection has a unique associated center, a unique normalized strict vector lift on any fixed vector chart, and an intrinsic axis. These conclusions hold over an arbitrary scheme, including a nonreduced scheme.
\end{lemma}
\paragraph{Source and method credit.}
Compare the strict case on scan~95 and the rank condition on scan~17 \citep[scans~17 and~95]{GrothCote72}. For the distinction between local uniqueness and descent see the earlier analysis
\citep[item~934, claim~1131]{PriorProjectiveLiftsC7}. The theorem uses this strict case for the unmarked centers and Lemma~\ref{mf:lem-lift-2} for the first center.
\begin{proof}\leavevmode\phantomsection\label{mf:lem-lift-3:proof}
Existence follows from Lemma~\ref{mf:lem-lift-2}, uniqueness from
Theorem~\ref{thm:npl-normalization}. Here is another way to see
why nilpotents do not introduce a scalar. Over a local ring let
\(I+b\psi=c(I+e_1\phi)\) be two strict lifts. Modulo the maximal
ideal, restrict the difference from \(I\) to \(\ker\phi\).
If \(c\ne1\) in the residue field its rank there is at least two,
so \(c\) reduces to one. The two image lines thus agree in the
residue field and we may normalize \(b_1=1\). Choose \(j\) with
\(\psi_j\) a unit and \(i>1\) different from \(j\). In the row
\(b_i\psi=(c-1)e_i^*\), column \(j\) gives \(b_i=0\) and column
\(i\) gives \(c=1\). The image and kernel now agree locally, hence
globally, and are preserved by conjugation.
\end{proof}

\begin{lemma}[projective distant commutation gives actual commutation]\label{mf:lem-lift-4}
Let \(E\) have rank \(N\geq3\), and let \(L_i,L_j\) be two summands in a direct-sum decomposition into line bundles. Suppose \[
(\sigma_i-1)E\subset L_i,\qquad
(\sigma_j-1)E\subset L_j,
\] and their projective maps commute. Then \[
\sigma_i\sigma_j=\sigma_j\sigma_i.
\]
\end{lemma}
\paragraph{Source and method credit.}
This proves the exact commutation assertion used, but not expanded, on scan~17. No relation in the universal group has been discarded or replaced by projective commutation alone.
\cite[scan~17]{GrothCote72}.
\begin{proof}\leavevmode\phantomsection\label{mf:lem-lift-4:proof}
Locally, Lemma~\ref{mf:lem-lift-1} supplies a unit \(c\) with \[
\sigma_i\sigma_j=c\,\sigma_j\sigma_i.
\] Both automorphisms preserve \(L_i+L_j\). Both act identically on \[
Q=E/(L_i+L_j),
\] which is locally free of rank \(N-2\geq1\). The displayed equality on \(Q\) gives \(1_Q=c\,1_Q\). A nonzero free module detects this scalar equality, so \(c=1\). The local equalities glue.
\end{proof}

\begin{theorem}[Projectivization with scheme isomorphisms]
\label{mf:thm-projectivization}
For \(n\ge2\) the functor
\(\mathcal P:\mathsf V_n(S)\longrightarrow\mathsf P_n(S)\)
is an equivalence compatible with arbitrary base change. The
parameters of both groupoids are \eqref{npl:eq-parameters}.
\end{theorem}
\begin{proof}\leavevmode\phantomsection\label{mf:thm-projectivization:proof}
Lemma~\ref{mf:lem-lift-1} makes the transitions, actions and arrows
projective linear locally on the base. Lemma~\ref{mf:lem-lift-2}
identifies preservation of projection from a marked center with
the quotient normalization, in both directions. The remaining
centers and axes are intrinsic by Lemma~\ref{mf:lem-lift-3},
and Lemma~\ref{mf:lem-lift-4} lifts the group relations.
Thus these are exactly the groupoids of
Theorem~\ref{npl:thm-strings}, with \(E,\sigma_i\) here standing
for \(V,g_i\) there.

Explicitly the inverse sends \(P=(C,\tau_*,h_0)\) to the free
module with first basis vector \(e_0\) and matrices \(M_i\)
from \eqref{npl:eq-rows}. Its projective chart
\(\Theta_P:\mathbf P^{N-1}_S\to C\) sends the standard basis lines
to the centers, using the propagated vectors
\(a_{i+1}=(\sigma_{i+1}-I)a_i\) as columns. On overlaps the columns
change by one scalar, so the charts and their inverses descend
\citep[Tag 023Q]{Stacks}. For any arrow \(f:P\to P'\), a local
linear representative carries those columns to one common multiple
of the target columns. Hence \(M_i=M'_i\) for each \(i\) and
\(f=\Theta_{P'}\Theta_P^{-1}\). The inverse functor sends \(f\)
to the identity between standard coordinate models.

For a vector object \(V\), write \(b_V(e_i)=a_i\). Then
\(M_i=b_V^{-1}\sigma_i b_V\) and
\(\Theta_{\mathcal P(V)}=\mathbf P_{\mathrm{lin}}(b_V)\).
Thus \(b_V,\Theta_P\) are the two natural isomorphisms.
On Hom sets the lift of \(f:\mathcal P(V)\to\mathcal P(V')\)
is \(b_{V'}b_V^{-1}\). It projects to \(f\), and any pinned linear
arrow has this value by the recursion. All formulas commute with
pullback. This proves the equivalence proposed by Grothendieck
\citep[scans~15--17]{GrothCote72}, including the case of a nonstrict
first generator.
\end{proof}

\begin{proposition}[The dimension-one failure with an exact missing morphism]\label{mf:prop-projective-line}
Let \(\mathsf V_1(\mathbb Q)\) have the vector data and morphisms of
the preceding definition with rank two.  Let \(\mathsf P_1^\exists(\mathbb Q)\)
have the same projective triples, with only the first center marked,
and with suitable later strict centers and axes required to exist and
to satisfy independence and successive nonincidence.
For \(E=\mathbb Qe_0\oplus\mathbb Qe_1\), \(a_0=e_0+e_1\),
\(\sigma_0=I\) and \(\sigma_1=\operatorname{diag}(1,-1)\),
the projective automorphism induced by
\(J=\begin{pmatrix}0&1\\1&0\end{pmatrix}\)
is an automorphism of the projective triple and has no lift to
an automorphism of the pinned vector object.  Thus this
projectivization functor is not full.
\end{proposition}
\paragraph{Source and method credit.}
Scan~17 affirms the equivalence for \(n\geq2\) yet its parenthesis excludes \(n=2\). The proposal to read \(n=1\) there
\citep[K72-01, S5]{IVK72Chain} \citep[K72-01]{IVSA04Marks} agrees with the margins on scans~5 and~76 and the rank bound on scan~95
\citep[scans~5, 17, 76 and~95]{GrothCote72}. We keep the recorded numeral distinct from this interpretation.
The preceding theorem includes the plane. On the line, forgetting the second center admits an extra arrow.
\begin{proof}\leavevmode\phantomsection\label{mf:prop-projective-line:proof}
The lines are complementary since
\((\sigma_1-I)a_0=-2e_1\). The interchange \(J\) fixes \(a_0\)
and satisfies \(J\sigma_1=-\sigma_1J\), so its projectivization
commutes with both projective generators. It exchanges the two
possible centers \([e_1]\) and \([e_0]\) of the second generator
and also exchanges their axes
(Proposition~\ref{npl:prop-two}). Every linear representative
is \(cJ\) and fixing \(a_0\) forces \(c=1\). Since \(J\) itself
does not commute with \(\sigma_1\), this automorphism has no
preimage.
\end{proof}

\begin{proposition}[A nonzero distant pairing]\label{mf:prop-far-incidence}
On \(E=\mathbb Q^3\), with basis \(e_0,e_1,e_2\), pin \(a_0=e_0\)
and put
\[
\sigma_0=I,\qquad
\sigma_1=I+e_1e_0^*,\qquad
\sigma_2=I+e_2(e_0^*+e_1^*).
\]
These data form an object of \(\mathsf V_2(\mathbb Q)\).
The axis of the last strict generator is
\(H_2=\ker(e_0^*+e_1^*)\), and \(a_0\notin H_2\).
Consequently the surviving groupoid conditions do not imply
the cancelled far-incidence condition.
\end{proposition}
\paragraph{Source and method credit.}
Scan~14 deletes the distant incidence. We test it against
the remaining conditions and the coordinate assertion
on scan~16.  It retains the full lift-and-pin theorem
\cite[scans~14--17]{GrothCote72}.
\begin{proof}\leavevmode\phantomsection\label{mf:prop-far-incidence:proof}
The two later differences square to zero and take \(e_0\) to
\(e_1\) and \(e_1\) to \(e_2\), respectively. Thus their images
are the stipulated summands, their inverses as transformations
are obtained by subtracting the differences from \(I\), and both
successive pairings are one. The sole distant pair commutes since
\(\sigma_0=I\). Yet \(e_0^*+e_1^*\) takes value one on \(a_0\).
This is \(r_2=1\) in \eqref{npl:eq-parameters}. It preserves
the projectivization equivalence and lies outside the image
of the full-basis model. For the corresponding obstruction
in an involutive family over \(\mathbb Z/4\) see
p.~\pageref{npl:par-edge}.
\end{proof}

\begin{proposition}[Two nonstrict lifts over a nonreduced base]\label{mf:prop-nonstrict-control}
Let \(A=\mathbb Q[x,y]/(x^2,y^2)\), \(E=A^3\),
\(a=e_1\), \(b=e_1+xe_2+ye_3\),
\(\phi=(-xy,y,x)\) and \(\psi=(0,y,x)\).
The automorphisms
\(\sigma=I+a\phi\) and \(\sigma'=I+b\psi\) are distinct,
satisfy \(\sigma'=(1+xy)\sigma\), and have the same projectivization.
They are nonstrict associated-center pseudoreflections, all of whose
geometric fibers are the identity.  On the marked quotient \(E/Aa\),
\(\sigma\) acts identically and \(\sigma'\) acts by \(1+xy\).
\end{proposition}
\paragraph{Source and method credit.}
The lifting lemma on scan~95
\citep[scan~95]{GrothCote72} raises a separate question when
strictness fails. Here each lift has an associated center in
the sense defined above. They use different centers, so
uniqueness for one marked center is unaffected.
\begin{proof}\leavevmode\phantomsection\label{mf:prop-nonstrict-control:proof}
Neither image difference is surjective onto its indicated line,
since all entries lie in \((x,y)\). Both \(Aa\) and \(Ab\) are line subbundles. Define \[
\sigma=1+a\phi=
\begin{pmatrix}1-xy&y&x\\0&1&0\\0&0&1\end{pmatrix},
\] \[
\sigma'=1+b\psi=
\begin{pmatrix}1&y&x\\0&1+xy&0\\0&0&1+xy\end{pmatrix}.
\] Their diagonal entries are units, and a direct multiplication gives \[
\sigma'=(1+xy)\sigma.
\] The two automorphisms are distinct because \(xy\ne0\) in \(A\), but their projectivizations are equal. Both are nonstrict associated-center pseudoreflections in the explicitly defined sense, and all their geometric fibers are the identity. With the marked line \(Aa\), only \(\sigma\) is normalized to act as the identity on \(E/Aa\); the quotient action of \(\sigma'\) is multiplication by \(1+xy\).

This example uses the associated-center definition above.
It explains the role of strictness in Lemma~\ref{mf:lem-lift-3}
and of the chosen line in Lemma~\ref{mf:lem-lift-2}.
\end{proof}

\section{Affine coordinates and invariant subspace flags}
Grothendieck's coordinate method on scan~92 and his invariant
flag theorem on scan~80 supply the constructions used here.
The lower matrix on scan~94 already gives the coefficient we need.
On scan~81 the transcription has \(2(n+1)\) in parentheses. A second reading allows \(2(n+2)\)
\citep[K72-05, scan~81, L06-2--3]{IVK72Chain}. The proposed corrections to the count and the range
\citep[K72-07]{IVSA04Marks} raise separate questions. We count the labels and test both readings
of the lower bound \citep[scans~80--81 and 92--94]{GrothCote72}.
\paragraph{Exact source-coordinate transport.}
\label{mf:source-coordinate-transport}
Use the ring \(R\), free module \(E\), ordered basis \(s_j\), and dual basis \(\varepsilon_j\) of Proposition~\ref{mf:prop-coordinate}. Write \(\mathcal E_{\mathrm{src}}\) for the source's vector envelope and
\(s_j^{\mathrm{src}}\) for its displayed basis. The linear map
\[
 T:\mathcal E_{\mathrm{src}}\longrightarrow E,\qquad
 T(s_j^{\mathrm{src}})=s_j
\]
has inverse \(T^{-1}(s_j)=s_j^{\mathrm{src}}\); the two composites fix
every basis vector. The dual map \(T^*\) sends \(\varepsilon_j\) to
the source's \(s_j^{\prime}\), since both evaluate to the same
Kronecker delta on every source basis vector. Its inverse is
\((T^{-1})^*\), and evaluation on each basis vector verifies both
composites. Thus \(T(a_i^{\mathrm{src}})=a_i\) and
\((T^{-1})^*(a_i^{\prime,\mathrm{src}})=f_i\).
The source's tensor convention sends \(g\otimes b\) to the map
\(x\mapsto g(x)b\). Consequently
\[
 T\tau_i^{\mathrm{src}}T^{-1}=I+a_if_i=\tau_i.
\]
Conjugation has inverse \(h\mapsto T^{-1}hT\). When the \(\lambda_i\) are units,
it identifies the generated groups. In either case it transports invariant submodules
by \(W\mapsto T(W)\), with inverse \(W\mapsto T^{-1}(W)\).
For the centers and flags, now fix the field-valued setup
\(k,E,f_i\) of Theorem~\ref{mf:thm-flags}.
Under this map the source's centers and hyperplanes are
\(h_i=\mathbb P(ka_i)\) and \(H_i=\mathbb P(\ker f_i)\), while
\(C=\mathbb P(V)\) and \(\{c\}=\mathbb P(L)\).
The two flags in the theorem and diagram on scan~80 become
\[
 Z_i^{\sharp}=\mathbb P(A_{i+1}),\qquad
 Z_i^{\prime}=\mathbb P(F_i)\qquad(-1\leq i\leq n).
\]
These identifications follow by transporting each displayed span and
kernel through \(T\) and its inverse. They do not rely on the overwritten
labels in the separate preliminary note on that page.

\subsection{The coefficient in the difference basis}

\begin{proposition}[The exact coefficient and all coordinate maps]
\label{mf:prop-coordinate}
Let \(R\) be a nonzero commutative ring with identity and let \(n\geq1\).
Let \(E\) be the free \(R\)-module with ordered basis
\(s_0,\ldots,s_{n+1}\), dual basis
\(\varepsilon_0,\ldots,\varepsilon_{n+1}\), and augmentation
\(\pi(s_j)=1\). Put
\[
 a_{-1}=s_0,\qquad a_i=s_{i+1}-s_i\quad(0\leq i\leq n).
\]
For parameters \(\lambda_0,\ldots,\lambda_n\in R\) and
\(\alpha_0,\ldots,\alpha_{n-1}\in R\), define
\[
 f_i=\varepsilon_i+\lambda_i\varepsilon_{i+1}
       +(1+\alpha_i)\sum_{j=i+2}^{n+1}\varepsilon_j
       \quad(0\leq i<n),\qquad
 f_n=\varepsilon_n+\lambda_n\varepsilon_{n+1}.
\]
Then the displayed \(a\)-family is a basis, with the mutually inverse
coordinate transformations
\[
 y_{-1}=\sum_{k=0}^{n+1}x_k,\qquad
 y_i=\sum_{k=i+1}^{n+1}x_k\quad(0\leq i\leq n),
\]
\[
 x_0=y_{-1}-y_0,\quad
 x_k=y_{k-1}-y_k\quad(1\leq k\leq n),\quad
 x_{n+1}=y_n.
\]
The coefficient in question is
\[
 \boxed{f_i(a_{i+1})=1+\alpha_i-\lambda_i}\qquad(0\leq i<n).
\]
Thus the underbrace on scan~94 needs the extra \(1\) already
present in the pairing matrix on that sheet. In the notation of
\eqref{pin:eq-frame-comparison} the boxed value is \(\beta_i\).
The endomorphism
\(\tau_i=I+a_i f_i\) is invertible exactly when \(\lambda_i\) is a unit,
and then
\[
 \tau_i^{-1}=I-\lambda_i^{-1}a_i f_i.
\]
It preserves \(\pi\), sends \(s_i\) to \(s_{i+1}\), and commutes with
\(\tau_j\) whenever \(\lvert i-j\rvert>1\).
For the reflection specialization \(\lambda_i=-1\), the exact parameter
change to the reverse adjacent coefficient is
\[
 \beta_i=2+\alpha_i,\qquad \alpha_i=\beta_i-2.
\]
All these identities hold in every characteristic.
\end{proposition}

\paragraph{Source and method credit.}
Grothendieck, cote~72, scan~92, gives the affine frame, the
rank-one operators, the difference vectors, and the common tail in the
dual coefficients. The proof here supplies both coordinate inverses,
the unit argument behind his rescaling, and a finite rational control.
On scan~92 the last parameter can be read as \(\mu_i\) or
\(\alpha_i\). Scan~94 fixes the convention \(1+\alpha_i\)
\citep[scans~92 and~94]{GrothCote72}. For the discrepancy between the underbrace and the matrix see
\citep[K72-06, S6 and R2]{IVK72Chain} and \citep[K72-06]{IVSA04Marks}.
The calculation determines the coefficient without reconstructing the cancelled term.

\begin{proof}\leavevmode\phantomsection\label{mf:prop-coordinate:proof}
Repeatedly using \(s_{i+1}=s_i+a_i\) gives
\[
 s_k=a_{-1}+\sum_{j=0}^{k-1}a_j\qquad(0\leq k\leq n+1),
\]
where the sum is empty at \(k=0\). Substitution into
\(\sum_kx_ks_k\) gives the asserted \(y\)-coordinates. Conversely,
the differences of successive tail sums give each \(x_k\), including
the two endpoint formulas. Starting with \(x\), this recovers every
coordinate. Starting with \(y\), the sum of the displayed \(x\)'s
telescopes to \(y_{-1}\), and each tail sum telescopes to \(y_i\).
These are both inverse composites, so the \(a\)-family is a basis.
If \(\eta_{-1},\eta_0,\ldots,\eta_n\) is its dual basis, the exact
dual transformations are
\[
 \eta_{-1}=\sum_{k=0}^{n+1}\varepsilon_k,\qquad
 \eta_i=\sum_{k=i+1}^{n+1}\varepsilon_k,
\]
\[
 \varepsilon_0=\eta_{-1}-\eta_0,\quad
 \varepsilon_k=\eta_{k-1}-\eta_k\ (1\leq k\leq n),\quad
 \varepsilon_{n+1}=\eta_n.
\]
Their two composites are the same telescoping identities on the dual
module. Thus no unproved identification of two dual bases is used.

Here is the rescaling map implicit in the source coordinates. Suppose
an operator is initially written \(I+b_i g_i\), with
\(b_i\in E\), \(g_i\in E^*\), and sends \(s_i\) to \(s_{i+1}\).
Set \(u_i=g_i(s_i)\). Then
\[
 u_i b_i=s_{i+1}-s_i,
 \qquad u_i\varepsilon_{i+1}(b_i)=1.
\]
Commutativity of \(R\) proves that \(u_i\) is a unit, with the explicit
inverse \(\varepsilon_{i+1}(b_i)\). Define
\[
 a_i=u_i b_i,\qquad f_i=u_i^{-1}g_i.
\]
The rank-one operator is unchanged, and \(f_i(s_i)=1\).
With the chosen \(u_i\), the inverse rescaling is
\(b_i=u_i^{-1}a_i\), \(g_i=u_i f_i\); both composites are the identity.
The unit needed for this operation is consequently proved from the
frame equation rather than imposed as an extra assumption.

For completeness, the functional coordinates are also recovered exactly
from the source's defining incidence equations. The conditions
\(f_i(s_j)=0\) for \(j<i\) and \(f_i(s_i)=1\) leave the coefficients
at \(s_{i+1},\ldots,s_{n+1}\). The equations
\(f_i(a_j)=0\) for \(j>i+1\) say
\(f_i(s_{j+1})=f_i(s_j)\), so all coefficients from \(s_{i+2}\)
onward are equal. Set
\[
 \lambda_i=f_i(s_{i+1}),\qquad
 \alpha_i=f_i(s_{i+2})-1\quad(i<n).
\]
These formulas recover exactly the stated functional; conversely the
stated functional satisfies all those equations and recovers precisely
the original parameters. At \(i=n\) there is no tail parameter.

Evaluation on the difference vectors gives the complete band of
coefficients:
\[
 f_j(a_i)=
 \begin{cases}
  1,&i=j-1,\\
  \lambda_j-1,&i=j,\\
  1+\alpha_j-\lambda_j,&i=j+1\leq n,\\
  0,&\text{all other cases},
 \end{cases}
 \qquad -1\leq i\leq n,\quad0\leq j\leq n.
\]
In the first case \(i=-1,j=0\), the vector is \(s_0\) and the value
is again \(1\). The coefficient under review is the third case:
\(f_i(s_{i+2})-f_i(s_{i+1})=(1+\alpha_i)-\lambda_i\).
Its difference from the displayed underbrace is \(1_R\ne0\).

Put \(N_i=a_i f_i\). The middle coefficient proves
\(N_i^2=(\lambda_i-1)N_i\). When \(\lambda_i\) is a unit, both
products
\[
 (I+N_i)(I-\lambda_i^{-1}N_i),\qquad
 (I-\lambda_i^{-1}N_i)(I+N_i)
\]
equal \(I\), since the coefficient of \(N_i\) is
\(1-\lambda_i^{-1}-\lambda_i^{-1}(\lambda_i-1)=0\).
For necessity, in the \(a\)-basis all rows of \(I+N_i\) other than
the \(a_i\)-row are the corresponding rows of the identity, and its
\(a_i\)-diagonal coefficient is \(\lambda_i\). Expansion along the
other rows gives \(\det(\tau_i)=\lambda_i\). The determinant of an
invertible matrix is a unit, proving the converse. Also
\(\pi(a_i)=0\) proves \(\pi\tau_i=\pi\), and
\(f_i(s_i)=1\) proves \(\tau_i(s_i)=s_{i+1}\).
For \(\lvert i-j\rvert>1\), the displayed band gives
\(f_i(a_j)=f_j(a_i)=0\), hence \(N_iN_j=N_jN_i=0\) and
\(\tau_i\tau_j=\tau_j\tau_i\).

At \(\lambda_i=-1\), the diagonal coefficient is \(-2\) and the
reverse adjacent coefficient is \(2+\alpha_i\). The map
\((\alpha_i)_i\mapsto(\alpha_i+2)_i\) and its inverse
\((\beta_i)_i\mapsto(\beta_i-2)_i\) have identity composites by
addition in \(R\). Under this exact parameter map the whole band of
pairings agrees with the reflection convention. The calculation never
divides by \(2\).

An explicit finite control is obtained over \(\mathbb Q\) with
\(n=1\), \(\lambda_0=\lambda_1=-1\), and \(\alpha_0=-1\).
Then
\[
 f_0=\varepsilon_0-\varepsilon_1,\qquad
 f_1=\varepsilon_1-\varepsilon_2,
\]
and \(\tau_0\) exchanges \(s_0,s_1\) while fixing \(s_2\), whereas
\(\tau_1\) exchanges \(s_1,s_2\) while fixing \(s_0\).
Each is its own inverse. Their group is exactly the six permutation
matrices on this basis: the two adjacent transpositions generate all
six, and every word remains such a permutation. In this example
\[
 f_0(a_1)=f_0(s_2-s_1)=1,
 \qquad\alpha_0-\lambda_0=0.
\]
The three \(s_j\) form the affine frame in \(\pi=1\).
Thus the unit in the coefficient matters even in a finite
reflection group.
\end{proof}

\subsection{Two flags and their invariant members}
\label{mf:sec-two-flags}

A list of invariant subspaces leaves two questions. Does a
coincidence give a single reduced point? Can one choose an
invariant subspace in every dimension so that they form a flag?
We first put the field calculation of
Section~\ref{sec:ivs-invariants} into the marked coordinates.
We then answer both questions by equations over the base ring.

In the notation of the proposition put \(\mu_i=\lambda_i-1\) and \(\beta_i=1+\alpha_i-\lambda_i\) for \(i<n\), with \(\mu_n=\lambda_n-1\).
Thus \(f_i=\varphi_i\) and \(\pi\) extracts the \(a_{-1}\)-coordinate.
Each \(\tau_i=I+a_i f_i\) preserves \(\pi\). In the basis
\(a_{-1},a_0,\ldots,a_n\), \(f_i\) has consecutive entries
\(1,\mu_i,\beta_i\) starting at \(i-1\), and zeros elsewhere.
The last row stops at \(\mu_n\). We put \(\beta_{-1}=\beta_n=0\).
The entries \(1+\mu_i\) are units and \(n\ge1\).
The marked points \(s_{i+1}=\tau_i s_i=\sum_{j=-1}^i a_j\)
form with \(s_0\) an affine frame in \(\pi=1\), since
\(f_i(s_i)=1\) and their successive differences are the basis
vectors of \(V=\ker\pi\).

\begin{theorem}[Two parametrizations over a field]\label{mf:thm-flags}
Over a field, put \(A_m=\langle a_m,\ldots,a_n\rangle\),
\(F_m=\bigcap_{j=0}^m\ker f_j=K_m\), and \(L=F_n\).
Include \(A_{n+1}=0\) and \(F_{-1}=E\). Among these
\(2(n+2)\) labeled members the invariant ones are
\[
  0,\ E,\ L,\ V,\qquad A_{i+1},F_i\quad
      (0\le i<n,\ \beta_i=0).
\]
They exhaust the invariant subspaces. Only \(A_m=F_m\)
can repeat, precisely when \(\beta_{m-1}=\mu_m=\beta_m=0\).
For \(z\) vanishing edges among \(\beta_0,\ldots,\beta_{n-1}\)
and \(d\) such coincidences, there are \(4+2z-d\) distinct
members, also after projectivizing and counting the empty space.
\end{theorem}

\begin{proof}\leavevmode\phantomsection\label{mf:thm-flags:proof}
Adjoin \(f_{n+1}\) extracting the \(a_n\)-coordinate.
The evaluation map
\[
 \Phi(x)=(f_0(x),\ldots,f_n(x),f_{n+1}(x))^t
\]
has upper unitriangular matrix \(I+N\). Its inverse \(\Psi\)
has matrix \(\sum_{h=0}^{n+1}(-N)^h\), since \(N^{n+2}=0\).
Thus \(F_m=\Psi\langle e_{m+1},\ldots,e_{n+1}\rangle\)
and the common fixed line is \(L=k\Psi(e_{n+1})\).
This identifies the second parametrization with the backward
recurrence in \eqref{eq:ivs-kernel-recurrence}. Both maps
work over rings.

Over a field Theorems~\ref{thm:ivs-classification}
and~\ref{thm:ivs-counts} now apply, with \(d=c\).
The list is Grothendieck's \citep[scans~80--83]{GrothCote72}.
Hua proves this list \citep[Theorem~68.2, p.~347]{Hua2026} and explicitly omits the counts from the scope of his proof \citep[p.~349]{Hua2026}.
A projective linear space recovers its vector subspace by taking the union
of the represented lines and adjoining zero. This inverts
\(W\mapsto\mathbb P(W)\), including at \(W=0\), and
commutes with every \(\tau_i\).
\end{proof}

\begin{proposition}[The two endpoint tests]\label{mf:prop-four}
For \(n\ge2\) the only invariant projective linear subspaces are
\(\varnothing,\mathbb P(E),\mathbb P(L),\mathbb P(V)\) if
and only if every edge is nonzero. When \(n=1\) there is one
further case, \(\beta_0=\mu_0=\mu_1=0\), possible for
reflections precisely in characteristic two.

For \(n=2\) over \(\mathbb F_2\), either single zero edge
gives a fifth space even though the endpoint implications of
corollary~(c) on scan~81 hold.
\end{proposition}

\begin{proof}\leavevmode\phantomsection\label{mf:prop-four:proof}
The criterion follows from Theorem~\ref{thm:ivs-counts}.
In the last lines of corollary~(c) Grothendieck tests nonvanishing
for \(0<i<n-1\), together with
\[
 (\beta_0=0\Rightarrow\mu_0=0),\qquad
 (\beta_{n-1}=0\Rightarrow\mu_n=0).
\]
The lower endpoint in the earlier formula could also read
\(0\le i<n-1\) \citep[scan~81]{GrothCote72}. The later characteristic-two line has the strict inequality.
We give both actions to show what each reading detects.

Take \(n=2\) over \(\mathbb F_2\), so all \(\mu_i=-2=0\).
The three operators add \(f_i(x)a_i\), with
\[
 f_0=x_{-1}+\beta_0x_1,\qquad f_1=x_0+\beta_1x_2,
 \qquad f_2=x_1 .
\]
They are nonidentity involutions, since \(f_i(a_i)=0\) and
\(f_i(a_{i-1})=1\). The extreme pair commutes since both
cross-pairings vanish. The group is finite in
\(\operatorname{GL}_4(\mathbb F_2)\). The frame obtained above
has difference columns from \(s_0\) equal to
\((1,0,0)^t,(1,1,0)^t,(1,1,1)^t\).
Its inverse takes \((u,v,w)\) to \((u+v,v+w,w)\).

In each row of the table \(j\) parametrizes the additional plane
in coordinates \((-1,0,1,2)\). The inverse \(p\) reads two
of those coordinates. Write
\(U=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)\)
and \(D=\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)\).
\[
\begin{array}{c|c|c|c|c}
 (\beta_0,\beta_1)& L& j(r,s)&p(x)&(p\tau_i j)_{i=0}^2\\ \hline
 (0,1)& k(a_0+a_2)&(0,0,r,s)&(x_1,x_2)&(I,U,D)\\
 (1,0)& ka_2&(r,0,r,s)&(x_{-1},x_2)&(I,I,D)
\end{array}
\]
Indeed, setting all three \(f_i=0\) gives the indicated lines.
The first plane is \(A_1\) and the second \(F_1\), given by
\(x_0=0,\ x_1=x_{-1}\). In either row \(pj=I\) and \(jp\)
is the identity on the plane. Substitution gives
\(\tau_i j=j(p\tau_i j)\) with the matrices in the last column.
Both \(U\) and \(D\) square to \(I\).

The extra projective line has dimension one, missing among
\(-1,3,0,2\). Both rows have \(z=d=1\), giving exactly five
spaces. Both satisfy the endpoint implications and the empty
interior test. The second also has \(\beta_0\ne0\), as required
by the other reading. The sufficient condition in the first
sentence of (c), all edges nonzero, works in every characteristic.
\end{proof}

\paragraph{Which way does a transvection propagate?}
\label{mf:par-propagation}
For these two actions \(t_i=\tau_i=I+a_i\otimes f_i\)
are transvections on \(E\). If a stable space contains \(a_i\),
it contains \(a_j\) whenever \(f_j(a_i)\ne0\), since
\((t_j-I)a_i=f_j(a_i)a_j\). This is the propagation in
Garonzi, Halasi and Somlai
\citep[pp.~6--8, Theorem~3.1 and proof]{GaronziHalasiSomlai2022}.
Their arrow runs from \(i\) to \(j\). In Eberhard's convention
\citep[pp.~7--8, Proposition~3.2 and proof]{Eberhard2024}
the arrow \(i\to j\) requires
\[
 (t_i-I)(t_j-I)=f_i(a_j)\,a_i\otimes f_j\ne0 .
\]
Thus the identity on vertices identifies one graph with the
opposite of the other. In Eberhard's graph the arrows are
\(1\to0,2\to1\), with the first reversed arrow also present
if \(\beta_0=1\) and the second if \(\beta_1=1\).
The span of the images of \(t_i-I\) is the proper hyperplane
\(V\), so the spanning hypothesis for irreducibility on \(E\)
already fails.

\subsection{The scheme of invariant subspaces}
\label{mf:sec-fixed-scheme}

Return to the same basis over a commutative ring \(R\).
For \(0\le i\le n\), let \(X_i\) parametrize invariant
subbundles \(W\) of rank \(n+1-i\) in \(E\). Thus over
each \(R\)-algebra we require \(W\) to be locally a direct
summand. The vanishing of the maps from the tautological
subbundle to the quotient induced by \(\tau_j-I\) defines a
closed subscheme of the Grassmannian. The inverse formula
in Theorem~\ref{thm:ivs-classification} also gives stability
under \(\tau_j^{-1}\).

One can use a quiver with two copies of \(E\), an identity
arrow and one arrow \(\tau_j-I\) for each \(j\), all from the
first copy to the second. In equal ranks the identity arrow
forces the two subbundles to agree, as one sees on fibers and
then by the determinant. This realizes \(X_i\) as a quiver
Grassmannian. Such a scheme can be nonreduced even for the
two-arrow quiver, as in the dual-number example of Cerulli
Irelli, Feigin and Reineke
\citep[Remark~2.1, p.~170]{mfQuiver}. Here the two edges
next to \(i\) determine the entire scheme.

\begin{theorem}[Invariant summands in a fixed rank]\label{mf:thm-fixed-scheme}
Put \(l=\beta_{i-1}\), \(h=\beta_i\), and \(\mu=\mu_i\),
using the zero endpoint convention. Then
\begin{equation}\label{mf:eq-fixed-scheme}
 X_i\simeq\operatorname{Spec}
 R[x]\big/\big((x,l)(x+\mu,h)\big).
\end{equation}
The denominator is the product of two ideals. In particular
\(X_i\) is finite over \(R\). The formula commutes with arbitrary
base change. Over a field an isolated candidate is a reduced
point if it occurs only once, and a double point if it occurs
twice. The union over all ranks, including zero and \(E\) as
separate components, has length \(4+2z\).
\end{theorem}

\begin{proof}\leavevmode\phantomsection\label{mf:proof-fixed-scheme}
Work over any \(R\)-algebra \(S\). Projection onto the tail
\(A_i\) induces an isomorphism \(W\to A_i\). Indeed, over
every residue field \(W\) is \(A_i\) or \(F_i\), and projection
is invertible on both by the recurrence. The determinant is
therefore locally a unit. This puts the whole scheme in one
Grassmannian chart, including the infinitesimal points.

The classes of \(a_{-1},\ldots,a_{i-1}\) form a basis modulo
\(W\). For \(j<i\), invariance forces \(f_j(W)=0\), since
\(\bar a_j\) is a basis element. For \(j>i\), evaluate \(f_j\)
on the lift of \(a_{j-1}\) in the graph. The result is one,
since the correction involves only indices below \(i\). Thus
\(a_j\in W\). We have proved
\begin{equation}\label{mf:eq-graph}
 W=Sw_i(x)\oplus A_{i+1},\qquad
 w_i(x)=a_i+\sum_{p=-1}^{i-1}u_p a_p,\qquad
 u_i=1,\quad u_{i-1}=x .
\end{equation}
For \(j=i-1,\ldots,0\), use \(u_{j-1}=-\mu_j u_j-\beta_j u_{j+1}\).
These equations precisely impose the earlier kernels.
The coordinates of \(\bar a_i\) generate \((x,l)\).
Indeed, up to sign they begin in reverse order with \(x\) and
\(-\mu_{i-1}x-l\), and the rest follow by the recurrence.
For \(i=0\) only \(x\) occurs and \(l=0\).
The values of \(f_i\) on \(W\) generate \((x+\mu,h)\).
Thus \(f_i(W)\bar a_i=0\) is exactly the product equation.
Conversely it makes the graph invariant, since we have imposed
all other equations. Extracting \(x\) and forming the graph
are inverse operations over every \(S\).

The product contains \(x(x+\mu)\), so \(1,x\) span the
coordinate algebra. Over a field, \(l\ne0\) rules out the
first factor as a source of points, while \(h\ne0\) rules out
the second. If both vanish, the equation is \(x(x+\mu)=0\).
The values \(0,-\mu\) give \(A_i,F_i\), respectively.
When \(\mu=0\)
they form \(\operatorname{Spec} k[x]/(x^2)\). Counting
lengths therefore counts the entries before removing repetitions.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \draw[->,thin] (-2.35,0)--(2.6,0) node[right] {\(\mu\)};
 \draw[->,thin] (0,-1.7)--(0,1.88) node[above] {\(x\)};
 \draw[very thick,blue!55!black] (-2.15,0)--(2.15,0)
   node[pos=.83,above] {\(x=0\)};
 \draw[very thick,red!65!black] (-1.6,1.6)--(1.6,-1.6)
   node[pos=.27,left=3pt] {\(x=-\mu\)};
 \draw[densely dashed] (1,-1.58)--(1,.77) node[above] {\(\mu=1\)};
 \fill (1,0) circle(2pt) (1,-1) circle(2pt) (0,0) circle(2pt);
 \draw[->] (-.83,-.86) node[left] {\(\mu=0\)}--(-.06,-.06);
 \begin{scope}[shift={(4.7,0)}]
  \node[anchor=west] at (-1.25,1.38) {Fiber algebra};
  \draw (-.74,.35) circle(4.5pt);
  \fill (-.74,.35) circle(1.8pt);
  \node[anchor=west] at (-.3,.35) {\(k[x]/(x^2)\)};
  \fill (-.94,-.77) circle(2pt) (-.54,-.77) circle(2pt);
  \node[anchor=west] at (-.3,-.77) {\(k\times k\)};
  \node[anchor=west] at (1.7,.35) {\(\mu=0\)};
  \node[anchor=west] at (1.7,-.77) {\(\mu=1\)};
 \end{scope}
\end{tikzpicture}
\caption{The section \(l=h=0\) of \eqref{mf:eq-fixed-scheme}
in the \((\mu,x)\)-plane. The real drawing uses the polynomial
equation before removing \(\mu=-1\). The two indicated fibers
are on the unit locus over a field of characteristic different
from two. The ring around the central point on the right
indicates length two.}
\label{mf:fig-double-point}
\end{figure}

For example, at a coincidence take \(x=\epsilon\) over
\(k[\epsilon]/(\epsilon^2)\). This gives a deformation distinct
from the constant subspace, even though its reduction is the only
possibility. It cannot lift with these same parameters to
\(k[\epsilon]/(\epsilon^3)\), since every lift of \(\epsilon\)
has square \(\epsilon^2\). The tangent direction is intrinsic.
A first-order graph gives a map \(W\to E/W\), and stability says
exactly that it intertwines each induced pair of operators,
by comparing the coefficients of \(\epsilon\). This is the
tangent description of \citep[Lemma~2.3, p.~171]{mfQuiver}
in our two-copy presentation. The calculation proves it here
in any characteristic.

\paragraph{The image in the parameter space.}
\label{mf:par-image}
Over the universal ring
\(\mathbb Z[\mu_j,\beta_k,(1+\mu_j)^{-1}]\) with independent
parameters and the indicated index ranges, the two ideals in
\eqref{mf:eq-fixed-scheme} have product equal to intersection.
Before localization, replace \(\mu_i\) by the variable \(x+\mu_i\),
keeping \(x\). The ideals are generated by disjoint sets of
variables, omitting a missing edge. A monomial in both is
divisible by a generator from each. Thus the universal scheme
is the reduced union of two sections over the respective loci
\(l=0\) and \(h=0\). Figure~\ref{mf:fig-double-point} shows
why one must retain the product on specialization.

Over an arbitrary \(R\) the ideal of the scheme-theoretic image
of \(X_i\) in \(\operatorname{Spec}R\) is
\begin{equation}\label{mf:eq-image}
                 (lh)+\mu\big((l)\cap(h)\big).
\end{equation}
Indeed, modulo \(x(x+\mu)\) the remaining ideal is spanned
as an \(R\)-module by \(l(x+\mu),hx,lh\).
Multiplication by \(x\) takes these to \(0,-\mu hx,l(hx)\).
Since \(1,x\) are a basis before imposing these three relations,
a linear combination with coefficients \(a,b,c\) is constant
exactly when \(al=-bh\). Its value is then \(\mu al+clh\),
which proves the formula in both directions. Universally the
ideal is \((lh)\). At an interior vertex take
\(R=\mathbb Q[\epsilon]/(\epsilon^2)\), \(l=h=\epsilon\) and
\(\mu=1\). The pulled-back ideal is zero, whereas the actual
image ideal is \((\epsilon)\).

\subsection{Which invariant subspaces form a complete flag?}
\label{mf:sec-full-flags}

A complete invariant flag is a chain \(W_0\supset\cdots\supset W_n\)
of the ranks just studied. Over a field its existence is equivalent
to simultaneous triangularizability. Here each generator must
fix every member of the flag. In the marked flag of a realization,
\(\tau_i\) is allowed to move the member indexed by \(i\).

\begin{theorem}[Complete invariant flags]\label{mf:thm-flags-scheme}
The scheme of complete invariant flags is affine with equations
\begin{equation}\label{mf:eq-flags-scheme}
 \begin{aligned}
 x_i(x_i+\mu_i)&=0 &&(0\le i\le n),\\
 \beta_i+(x_i+\mu_i)x_{i+1}&=0 &&(0\le i<n).
 \end{aligned}
\end{equation}
Over a field, such a flag exists precisely when the nonzero
edges form a matching and each of them satisfies
\(\beta_i=\mu_i\mu_{i+1}\).
With the \(\mu_i\) fixed over any base ring and the edges
free to vary, the scheme-theoretic image in edge space has ideal
\begin{equation}\label{mf:eq-flag-image}
 \big(\,\beta_i(\beta_i-\mu_i\mu_{i+1}),\
                \beta_{i-1}\beta_i\,\big)
\end{equation}
with all indices for which the displayed edges exist.
\end{theorem}

\begin{proof}\leavevmode\phantomsection\label{mf:proof-flags-scheme}
Use the graph generators \(w_i(x_i)\) of \eqref{mf:eq-graph}.
For \(w_{i+1}(x_{i+1})\) to lie in \(W_i\), subtract
\(a_{i+1}+x_{i+1}w_i(x_i)\). The difference is supported
below \(i\) and satisfies \(f_j=0\) for \(j<i\). Thus it is
zero exactly when its \(a_{i-1}\)-coordinate vanishes, by
back substitution. This coordinate is
\(-\mu_i x_{i+1}-\beta_i-x_ix_{i+1}\).
All later basis vectors already belong to \(W_i\).
This gives the second line of \eqref{mf:eq-flags-scheme}.
It makes \(\beta_{i-1}\) a multiple of \(x_i\) and \(\beta_i\)
a multiple of \(x_i+\mu_i\), including the zero endpoint
conventions. The product in \eqref{mf:eq-fixed-scheme} therefore
reduces to the first line. This proves the equations over every
base ring.

Eliminate the \(\beta_i\) universally. Over
\(B=\mathbb Z[\mu_0,\ldots,\mu_n,(1+\mu_j)^{-1}:0\le j\le n]\)
the resulting algebra is free of rank \(2^{n+1}\), by monic
division in the separate variables \(x_i\). In it
\[
  \beta_i^2=(x_i+\mu_i)^2x_{i+1}^2
   =-\mu_i\mu_{i+1}(x_i+\mu_i)x_{i+1}
   =\mu_i\mu_{i+1}\beta_i,\qquad
  \beta_{i-1}\beta_i=0.
\]
To see that these give the whole kernel on \(B[\beta_0,\ldots,\beta_{n-1}]\),
reduce each monomial to a scalar multiple of a squarefree
monomial \(\beta_M=\prod_{i\in M}\beta_i\) supported on a
matching \(M\), or to zero. Substituting for the \(\beta_i\)
in \eqref{mf:eq-flags-scheme}, the unique term of highest
\(x\)-degree of \(\beta_M\) is
\[
  (-1)^{|M|}\prod_{i\in M}x_ix_{i+1}.
\]
It is already squarefree. Its support recovers \(M\), since the
leftmost covered vertex must pair to its right, and deleting this
pair repeats the argument. In a relation, comparison first at
the greatest matching size and then downwards gives zero for
every coefficient. This proof survives every change of the
coefficient ring \(B\), including specialization of the \(\mu_i\).
It gives no general assertion about imposing extra equations on
the edges.

Over a field, \eqref{mf:eq-flag-image} forces the stated
conditions. Conversely take \(x_j=-\mu_j\) at right endpoints
of the nonzero edges and \(x_j=0\) elsewhere. This gives
\(\beta_i=\mu_i\mu_{i+1}\) on the matching and zero off it.
For reflection multipliers see Proposition~\ref{awc:prop-flag-ann}
for the effect on the polar determinant.
\end{proof}

\begin{example}[One flag of Fibonacci length]\label{mf:ex-fibonacci}
When all shifts and edges vanish over \(k\), every rank has just
one invariant subspace. The unique complete flag has algebra
\[
   k[x_0,\ldots,x_n]/(x_i^2,\ x_ix_{i+1}).
\]
Its monomial basis is indexed by subsets of \(\{0,\ldots,n\}\)
without consecutive indices. On \(m\) vertices their count \(b_m\)
has \(b_0=1,\ b_1=2\) and \(b_m=b_{m-1}+b_{m-2}\), according
as the last vertex is omitted or chosen. Thus the length is
\(\operatorname{Fib}_{n+3}\) for the Fibonacci numbers \(\operatorname{Fib}_0=0,\operatorname{Fib}_1=1\).
In degree \(p\) the dimension is \(\binom{n+2-p}{p}\).
Indeed identify \(x_i\) with edge \(i+1\) of the path on
\(n+2\) vertices in Theorem~\ref{awc:thm-matching-parity}.
There is one more vertex here than in the calculation for
the image algebra, where the variables are edges \(\beta_i\).
For \(n=2\) the five spaces in Theorem~\ref{thm:ivs-counts}
give a single flag. The three intermediate ranks each give
a double point. Of the eight basis monomials of their product,
incidence leaves just \(1,x_0,x_1,x_2,x_0x_2\).
\end{example}

\paragraph{Exact source-comparison outcomes.}
\label{mf:source-outcomes}
On original scan~94 (footer~93), the boxed functional and the
lower matrix already give the coefficient
\(1+\alpha_i-\lambda_i\). The local adjacent-product underbrace reads
\(\alpha_i-\lambda_i\). Multiplying the two rank-one operators gives
\[
 \tau_i\tau_{i+1}
 =I+a_if_i+a_{i+1}f_{i+1}
 +(1+\alpha_i-\lambda_i)a_if_{i+1},
\]
because \((a_if_i)(a_{i+1}f_{i+1})
=f_i(a_{i+1})a_if_{i+1}\). This is the exact propagation of the
coefficient repair to the product formula; the product identity itself
requires no unit condition. On the unit domain
\(\lambda_i,\lambda_{i+1}\in R^\times\), its inverse is
\(\tau_{i+1}^{-1}\tau_i^{-1}\), with both products reducing to the
identity by the already proved generator inverses. The pairing matrix
on the source page therefore needs no change at that entry.

The count of all labels, \(2(n+2)\), and the count of distinct
invariant spaces, \(4+2z-d\), answer different questions on
scans~80--81. With every edge nonzero all labels are distinct
and just four members are invariant. Thus \(2(n+2)\) counts the whole diagram.
Neither lower bound in the proposed converse works, by
Proposition~\ref{mf:prop-four}. The argument does not decide which numeral was written.
For the continuation of part~(d) on scan~83 see
\hyperref[ivs:par-prefix]{the calculation inside \(V\)}.

\section{The center hyperplane and the marked projective action}
\label{mf:setup-bridge}

\begin{proposition}[The complete coordinate and marked-center transport]
\label{mf:prop-center-hyperplane}
Let \(A\) be a commutative ring with identity and let \(n\geq2\).
Let \(\mu_0,\ldots,\mu_n,\beta_0,\ldots,\beta_{n-1}\in A\),
with every \(\lambda_i=1+\mu_i\) a unit.
On the free module
\[
E=Aa_{-1}\oplus Aa_0\oplus\cdots\oplus Aa_n
\]
define \(f_i:E\to A\), for \(0\leq i\leq n\), by
\[
 f_i(a_{-1})=\delta_{i0},\qquad
 f_i(a_j)=
 \begin{cases}
  1,&j=i-1,\\
  \mu_i,&j=i,\\
  \beta_i,&j=i+1\leq n,\\
  0,&\text{otherwise}
 \end{cases}
 \quad(0\leq j\leq n).
\]
Put \(\tau_i=I+a_if_i\), let
\(\pi:E\to A\) take the coefficient of \(a_{-1}\),
and set \(V=\ker\pi=\bigoplus_{j=0}^nAa_j\).
The restrictions \(\rho_i=\tau_i|_V\), with the pin \(a_0\),
form an object of \(\mathsf V_n(\operatorname{Spec}A)\).
Its projectivization is the marked object of
\(\mathsf P_n(\operatorname{Spec}A)\) with centers
\(h_i=\mathbf P_{\mathrm{lin}}(Aa_i)\), with \(h_0\) marked,
and later axes
\[
 H_i=\mathbf P_{\mathrm{lin}}(\ker(f_i|_V))
 \quad(1\leq i\leq n).
\]
The center hyperplane has vector rank \(n+1\) and projective
dimension \(n\); its ambient module \(E\) has rank \(n+2\).

The affine hyperplane \(H=\pi^{-1}(1)\) and the total vector bundle of \(V\)
are related by the mutually inverse maps
\[
 C:V\longrightarrow H,\quad v\longmapsto a_{-1}+v,
 \qquad C^{-1}(x)=x-a_{-1}.
\]
For all \(i\), their exact action transport is
\[
 C^{-1}\tau_i C(v)=\rho_i(v)+\delta_{i0}a_i.
\]
Writing \(s_0=a_{-1}\) and
\(s_j=a_{-1}+\sum_{r<j}a_r\) for \(1\leq j\leq n+1\),
where the sum starts at \(r=0\),
the coordinate parameters of Proposition~\ref{mf:prop-coordinate}
are related by
\[
 \lambda_i=1+\mu_i,\qquad
 \alpha_i=\beta_i+\mu_i\quad(0\leq i<n);
 \qquad
 \mu_i=\lambda_i-1,\qquad
 \beta_i=1+\alpha_i-\lambda_i.
\]
These assignments are mutually inverse and identify the complete
functionals \(f_i\), not only their named coefficients.
On the reflection locus \(\lambda_i=-1\), they give
\(\mu_i=-2\), \(\alpha_i=\beta_i-2\), and
\[
 f_i(x)=\langle x,a'_i\rangle
\]
for the perfect pairing in \(\S\)\ref{mf:setup-pairing}.
\end{proposition}

\paragraph{Source and method credit.}
The pin and its projective image occur on scans~14--17,
the ambient space and its hyperplane on scans~80 and~92--94,
and the pairing on scans~57--59, 61, 63 and~65
\citep[scans~14--17, 57--59, 61, 63, 65, 80 and 92--94]{GrothCote72}.
The construction goes from the ambient frame to its directions.
In the reverse direction a distant pairing can obstruct extension,
as in Proposition~\ref{mf:prop-far-incidence}.

\begin{proof}\leavevmode\phantomsection\label{mf:prop-center-hyperplane:proof}
Put \(N_i=a_if_i\).  Since \(f_i(a_i)=\mu_i\), the identity
\(N_i^2=\mu_iN_i\) gives both inverse products
\[
 (I+N_i)(I-\lambda_i^{-1}N_i)
 =(I-\lambda_i^{-1}N_i)(I+N_i)
 =I.
\]
The coefficient of \(a_{-1}\) is unchanged, so both \(\tau_i\)
and its inverse preserve \(V\) and \(H\).
For \(|i-j|\geq2\), the displayed band gives
\(f_i(a_j)=f_j(a_i)=0\), hence \(N_iN_j=N_jN_i=0\).
It follows by multiplying \(I+N_i\) and \(I+N_j\) that
\(\tau_i\tau_j=\tau_j\tau_i\).  Restriction gives every defining
relation of \(\Gamma_n\) on \(V\).

Let \(j:V\hookrightarrow E\) be the inclusion and let
\(p:E\to V\) delete the coefficient of \(a_{-1}\).
The formulas
\[
 pj=I_V,\qquad jp(x)=x-\pi(x)a_{-1},
 \qquad \tau_i j=j\rho_i
\]
verify the restriction map and its coordinates explicitly.
Each \((\rho_i-I)V\) lies in \(Aa_i\).
For \(1\leq i\leq n\),
\[
 (\rho_i-I)a_{i-1}=a_i.
\]
Thus its image equals the direct-summand line \(Aa_i\) and is
surjective onto that line, even over a nonreduced ring.
The first line \(Aa_0\) is marked by the section \(a_0\);
the first generator requires only its verified containment.
The direct-sum map
\[
 \bigoplus_{i=0}^n Aa_i\longrightarrow V,\quad
 (x_i a_i)_i\longmapsto\sum_i x_i a_i
\]
has inverse taking the unique coefficients.
Each successive map sends \(x a_i\) to \(x a_{i+1}\) and has
inverse \(x a_{i+1}\mapsto x a_i\).  These are precisely all
the object conditions of \(\mathsf V_n\).

For \(i\geq1\), the functional \(f_i|_V\) has the section
\(u\mapsto u a_{i-1}\); consequently its kernel is a direct summand
of rank \(n\).  The decomposition maps are
\[
 V\longrightarrow\ker(f_i|_V)\oplus A,\quad
 v\longmapsto\bigl(v-f_i(v)a_{i-1},f_i(v)\bigr),
\]
and \((w,u)\mapsto w+u a_{i-1}\).  Substitution and
\(f_i(a_{i-1})=1\) verify both composites.
The center sections \(h_i\) are independent because the \(a_i\)
are a basis of \(V\).  Moreover
\(f_{i+1}(a_i)=1\) gives every required nonincidence
\(h_i\notin H_{i+1}\) on every geometric fiber.
Lemmas~\ref{mf:lem-lift-2} and~\ref{mf:lem-lift-3} identify
exactly these centers and axes in the projective action; in particular
each later generator is strict.  Projectivization of the inclusion
identifies \(\mathbf P_{\mathrm{lin}}(V)\) with the hyperplane
\(\pi=0\) in \(\mathbf P_{\mathrm{lin}}(E)\): on points over any
base change, a line mapped into that hyperplane is a line in
\(\ker\pi=V\), and the reverse map is inclusion.  A local complement
to the line in \(E\) restricts to a complement in \(V\), since the
quotient \(E/V\) is free and the resulting quotient sequence splits
locally.  Thus both assignments preserve line subbundles and are
inverse.  Their functorial equality gives the stated projective map.

For the affine comparison, every \(x\in H\) has a unique expression
\(a_{-1}+v\), and
\[
 C^{-1}C(v)=v,\qquad CC^{-1}(x)=x.
\]
These equalities hold functorially after every \(A\)-algebra base
change and so are equalities of affine-scheme morphisms.
Linearity of \(f_i\) and \(f_i(a_{-1})=\delta_{i0}\) now give
\[
 \tau_i(a_{-1}+v)
 =a_{-1}+v+a_i\bigl(\delta_{i0}+f_i(v)\bigr)
 =C\bigl(\rho_i(v)+\delta_{i0}a_i\bigr),
\]
which proves the claimed conjugation formula.

The vectors \(s_0,\ldots,s_{n+1}\) are a basis: their inverse
coordinate transformation is \(a_{-1}=s_0\) and
\(a_i=s_{i+1}-s_i\).  The two substitutions fix every
\(a_i\) and every \(s_j\), by telescoping.  Evaluation gives
\[
 f_i(s_j)=
 \begin{cases}
 0,&j<i,\\
 1,&j=i,\\
 1+\mu_i,&j=i+1,\\
 1+\mu_i+\beta_i,&j\geq i+2,
 \end{cases}
 \quad(i<n),
\]
and \(f_n(s_j)=0\) for \(j<n\), \(f_n(s_n)=1\),
\(f_n(s_{n+1})=1+\mu_n\).
These are exactly the coefficients
\(\varepsilon_i+\lambda_i\varepsilon_{i+1}
 +(1+\alpha_i)\sum_{j\geq i+2}\varepsilon_j\)
in Proposition~\ref{mf:prop-coordinate}, with its final-index
formula for \(i=n\).
Substituting the displayed parameter formulas in both directions
recovers each \(\lambda_i,\alpha_i,\mu_i,\beta_i\).
More explicitly, they define inverse homomorphisms between
\[
 \mathbb Z[\lambda_0^{\pm1},\ldots,\lambda_n^{\pm1},
                 \alpha_0,\ldots,\alpha_{n-1}]
\]
and
\[
 \mathbb Z[\mu_0,\ldots,\mu_n,\beta_0,\ldots,\beta_{n-1},
                 (1+\mu_0)^{-1},\ldots,(1+\mu_n)^{-1}],
\]
with \(\lambda_i^{-1}\mapsto(1+\mu_i)^{-1}\);
the reverse map sends each \((1+\mu_i)^{-1}\) to
\(\lambda_i^{-1}\).  Their composites fix all generators.

Finally \(\lambda_i=-1\) yields \(\mu_i=-2\).
In the pairing of \(\S\)\ref{mf:setup-pairing}, evaluation of
\(\langle -,a'_i\rangle\) on \(a_{-1},a_0,\ldots,a_n\)
gives respectively \(\delta_{i0}\), the lower neighbor value \(1\),
the diagonal value \(-2\), the upper neighbor value \(\beta_i\),
and zero elsewhere.  The identity on the common ordered basis of
\(E\), with itself as inverse, therefore transports \(f_i\)
to that pairing functional.  The perfect-pairing map
\(E'\to E^*\), with matrix \(C\) and inverse \(C^{-1}\)
there, gives the actual dual isomorphism.  These evaluations
complete the reflection specialization in every characteristic.
\end{proof}

\section{Perfect duality and the centered vertices}
\paragraph{Two conventions for the dual basis.}
\label{mf:setup-pairing}
For the comparison with the centered vertices keep the notation
of scans~57--59, 61, 63, 65, 67, 69 and~71 \citep{GrothCote72}. Let \(A\) be a commutative
ring and \(n\ge1\). In Section~\ref{pdm:sec-dual-polar-maps}
over \(R=A\), make the following identifications.
\[
\begin{array}{c|ccccccccccc}
 \text{Here}&E'&a'_j&C&p_i&\beta&\Pi&\Pi'&w&h&\ell&\lambda\\\hline
 \text{There}&F&b_j&P&q_i&b&u&u'&v&h&\pi&\pi'
\end{array}
\]
Thus \(\beta=\prod_{j=0}^{n-1}\beta_j,\ p_i=\prod_{j<i}\beta_j\)
and \(r_i=\prod_{j=i}^{n-1}\beta_j\). The pairing matrix
\(C\) has entry \(\langle a_i,a'_j\rangle\) in position
\((i+1,j)\), with diagonal \(1\), first subdiagonal \(-2\)
and second subdiagonal \(\beta_j\). Here \(b_j\) denotes the
vector \emph{in \(E\)} dual to \(a'_j\), the \(j\)-th column of
\(C^{-\mathsf T}\), so \(\Pi=b_{n+1},\ w=b_n\).
In the other direction \(\Pi',h\) represent the coefficient
functionals of \(a_{-1},a_0\).

Let \(K_{i,j}=L_{j-i+1}(\beta_i,\ldots,\beta_{j-1})\) for \(j\ge i\),
and \(K_{i,i-1}=1\). Use the transposed tridiagonal matrix with
upper diagonal \(-1\) and lower diagonal \(-\beta_k\). Then
\[
 \rho=K_{0,n},\quad \sigma=K_{1,n},\quad
 \sigma'=K_{0,n-1},\quad \gamma=K_{1,n-1}.
\]
Negating the whole matrix gives determinant
\((-1)^{j-i+1}K_{i,j}\). Its two endpoint recursions before
negation are those of Theorem~\ref{awc:thm-weighted-continuants}.

\begin{lemma}[Dual basis, continuants, and the polynomial operator]
\label{mf:lem-dual-continuant}
With the preceding definitions,
\[
\Pi=\sum_{i=-1}^{n}K_{i+1,n}a_i,\qquad
w=\sum_{i=-1}^{n-1}K_{i+1,n-1}a_i,
\]
\[
\Pi'=\sum_{j=0}^{n+1}K_{0,j-1}a'_j,\qquad
h=\sum_{j=1}^{n+1}K_{1,j-1}a'_j.
\]
In particular,
\[
[a_{-1}]\Pi=\rho,\quad [a_0]\Pi=\sigma,\quad
[a_{-1}]w=\sigma',\quad [a_0]w=\gamma,
\]
\[
[a_n]\Pi=1,\quad [a_{n-1}]\Pi=2,\quad
[a_n]w=0,\quad [a_{n-1}]w=1.
\]
Here \([a_j]x\) means the unique coefficient of \(a_j\) in \(x\).
Define the maps
\[
\Psi:E\longrightarrow E',\qquad
\Psi(a_{-1})=-h,\quad \Psi(a_i)=-p_i a'_i,
\]
\[
\Psi':E'\longrightarrow E,\qquad
\Psi'(a'_{n+1})=-w,\quad \Psi'(a'_i)=-r_i a_i
\quad(0\leq i\leq n).
\]
Then
\[
\Psi(\Pi)=-\sigma\Pi',\qquad
\Psi'(\Pi')=-\sigma'\Pi,
\]
\[
\Psi'\Psi=\beta I_E+\gamma\,\Pi\otimes\ell,\qquad
\Psi\Psi'=\beta I_{E'}+\gamma\,\Pi'\otimes\lambda,
\quad \lambda(y')=\langle\Pi,y'\rangle,
\]
and
\[
\sigma\sigma'=\beta+\gamma\rho.
\]
The everywhere-defined polynomial map
\[
\Theta:E'\longrightarrow E,\qquad
\Theta(y')=\sigma\Psi'(y')+\gamma\lambda(y')\Pi
\]
satisfies
\[
\Theta\Psi=\beta\sigma I_E,\qquad
\Psi\Theta=\beta\sigma I_{E'},\qquad
\Theta(\Pi')=-\beta\Pi.
\]
No unit assumption on \(\sigma\), \(\sigma'\), or \(2\) is needed.
\end{lemma}

\begin{proof}\leavevmode\phantomsection
\label{mf:lem-dual-continuant:proof}
Read the columns of \(C^{-\mathsf T}\) and \(C^{-1}\) using
Theorem~\ref{pdm:thm-dual-bases}. For instance the coefficient
of \(a_i\) in \(\Pi\) is
\((C^{-1})_{n+1,i+1}=K_{i+1,n}\).
The other three columns follow by using row \(n\) of \(C^{-1}\)
and columns \(0,1\) of \(C^{-1}\). The dictionary above now
identifies all the map identities with those of
Theorem~\ref{pdm:thm-composition}.

One can also derive the scalar identity from the pairing alone.
Both \(C\Psi\) and \(C^{\mathsf T}\Psi'\) are symmetric, by
\(p_{i+1}=p_i\beta_i\), \(r_i=\beta_i r_{i+1}\) and the two
endpoint columns. Hence \(\Psi\Pi\) annihilates each \(a_i\)
for \(i\ge0\), and its value at \(a_{-1}\) is
\(-\langle\Pi,h\rangle=-\sigma\). Likewise
\(\Psi'\Pi'=-\sigma'\Pi\). Since \(p_ir_i=\beta\), the difference
\(D=\Psi'\Psi-\beta I_E\) vanishes on the directions.
Its adjoint \(\Psi\Psi'-\beta I_{E'}\) kills \(a'_0,\ldots,a'_n\),
so \(D(a_{-1})\) is a multiple of \(\Pi\). Its last coefficient
is \(r_n[a'_n]h=\gamma\), as \(w\) has zero last coefficient.
Thus \(D=\gamma\Pi\otimes\ell\). Pairing either side against
\(y'\) gives the adjoint \(\gamma\Pi'\otimes\lambda\), since
\(\langle\Pi,y'\rangle=\lambda(y')\).
Apply the composite to \(\Pi\) and compare last coefficients
to obtain \(\sigma\sigma'=\beta+\gamma\rho\), with no division.
\end{proof}

\paragraph{Exact endpoint-minor specialization.}\label{mf:par-endpoints}
Let \(T\) be the \((n+1)\)-square matrix indexed by \(0,\ldots,n\),
with diagonal \(2\), upper diagonal \(-1\), and lower diagonal
\(-\beta_0,\ldots,-\beta_{n-1}\), exactly as in the continuant setup
of Lemma~\ref{mf:lem-dual-continuant}.  The scalar correspondence is
the identity on its coefficient ring.  Under endpoint deletion,
\[
 \det T=\rho,\quad
 \det T^{\{0\}}_{\{0\}}=\sigma,\quad
 \det T^{\{n\}}_{\{n\}}=\sigma',\quad
 \det T^{\{0,n\}}_{\{0,n\}}=\gamma.
\]
The cross minor deleting row \(0\) and column \(n\) is upper
triangular with diagonal \(-\beta_0,\ldots,-\beta_{n-1}\), and the
other cross minor is lower triangular with every diagonal entry
\(-1\).  Their determinants are respectively
\((-1)^n\beta\) and \((-1)^n\), where
\(\beta=\prod_{i=0}^{n-1}\beta_i\).
The Desnanot--Jacobi identity in the form given by Behrend,
Di Francesco and Zinn-Justin
\citep[\S4, (30), p.~8 and the historical account on p.~9]{BehrendDiFrancescoZinnJustin2013}
therefore becomes
\[
 \rho\gamma=\sigma\sigma'-\beta,
 \qquad\text{hence}\qquad
 \sigma\sigma'=\beta+\gamma\rho.
\]
For \(n=1\), the common inner minor is empty and has determinant
\(1\), agreeing with the chapter convention.  No scalar is divided
out in this specialization.

\begin{proposition}[The centered coefficient and its full index scope]
\label{mf:prop-centered-coefficient}
Retain the preceding data and take \(\beta,\rho\in A^\times\).
For \(0\leq i\leq n+1\), put
\[
s'_i=a'_{n+1}+\sum_{j=i}^n a'_j,\qquad
t_i=\Theta(s'_i),\qquad c=\rho^{-1}\Pi,\qquad
z_i=-\beta^{-1}t_i-c.
\]
The sum is empty for \(i=n+1\).
The point \(c\) is the unique common fixed point in
\(H=\{x\in E:\ell(x)=1\}\) for the reflections
\[
\tau_j(x)=x+\langle x,a'_j\rangle a_j
\quad(0\leq j\leq n).
\]
The map \(H\to V=\ker\ell\), \(x\mapsto x-c\), has inverse
\(v\mapsto v+c\), and each \(z_i\) belongs to \(V\).
The complete formula is
\[
z_i=
\frac{\sigma}{\beta\rho}(\rho w-\sigma'\Pi)
+\frac{\sigma}{\beta}\sum_{j=i}^n r_j a_j.
\]
In particular, the common base term has \(a_{n-1}\)-coefficient
\[
C_{\mathrm{base}}
=\frac{\sigma(\rho-2\sigma')}{\beta\rho}.
\]
The fully collected coefficient in \(z_i\) is
\[
[a_{n-1}]z_i=
\begin{cases}
C_{\mathrm{base}}+\sigma\beta_{n-1}/\beta,&0\leq i\leq n-1,\\
C_{\mathrm{base}},&i=n,n+1.
\end{cases}
\]
The proposed historical coefficient
\[
C_{\mathrm{old}}=-\frac{\sigma(2\sigma'+\rho)}{\beta\rho}
\]
satisfies
\[
C_{\mathrm{base}}-C_{\mathrm{old}}=\frac{2\sigma}{\beta}.
\]
It therefore agrees on precisely the subdomain \(2\sigma=0\),
and it is not a universal identity on the stated unit domain.
\end{proposition}

\paragraph{Source and method credit.}
Grothendieck's scan~65 defines the terminal dual vector,
its expansion and the subsequent tail, and explicitly permits
\(\beta\) to be a unit without requiring \(\sigma\) to be a unit
\cite[scan~65]{GrothCote72}.
For the correction to the common coefficient see
\citep[K72-04]{IVSA04Marks}. We keep the tail separate to determine exactly
which indices change that coefficient. The example below specializes
the \(n=1\) formulas on scan~69 \citep[scan~69]{GrothCote72}.
Proposition~\ref{mf:prop-source-centering-transports} identifies the
centered vector through the source's actual affine map and proves
the dependent centering identities.

\begin{proof}\leavevmode\phantomsection
\label{mf:prop-centered-coefficient:proof}
Since the \(a_j\) are basis vectors, being fixed is
equivalent to \(\langle x,a'_j\rangle=0\) for \(0\le j\le n\).
The common fixed module is \(A\Pi\), whose unique point of
height one is \(c\). Each reflection preserves the form
\(q=Q_E\) of \eqref{pdm:eq-forms-e} since
\(B_q(x,a_j)=-p_j\langle x,a'_j\rangle\) and \(q(a_j)=p_j\).
All \(p_j\) are units here.

With \(w,\Pi\) as in Lemma~\ref{mf:lem-dual-continuant},
\[
 t_i=-\sigma w+\gamma\Pi-\sigma\sum_{j=i}^n r_j a_j .
\]
Its height is \(-\beta\) by condensation. The inverse of
\(x\mapsto x-c\) adds \(c\). Applying the affine map
\eqref{csp:eq-affine-inverses} with parameter \(-\beta\)
gives the formula for \(z_i\), since
\(\gamma/\beta+1/\rho=\sigma\sigma'/(\beta\rho)\).
Now \([a_{n-1}]w=1\) and \([a_{n-1}]\Pi=2\). The suffix
contains \(r_{n-1}=\beta_{n-1}\) just when \(i\le n-1\).
Subtracting \(C_{\mathrm{old}}\) from the common term gives
\(2\sigma/\beta\). The comparison is with the terminal term
on scan~71. See p.~\pageref{csp:sf-centered-coordinates} for
the two readings of the intermediate fraction.

For a finite group example take \(\beta_0=1,\ n=1\)
over \(\mathbb Q\), as in \eqref{csp:eq-rational-witness}.
Here \(\Pi=(3,2,1)\), \(w=(2,1,0)\), and \(t_2=(-1,0,1)\).
Writing just the \(V\)-coordinates gives
\[
 z_2=(-2/3,-4/3),\quad z_1=(-2/3,2/3),\quad
 z_0=(4/3,2/3).
\]
Thus the common coefficient is \(-2/3\), compared with
\(C_{\mathrm{old}}=-14/3\), and only \(z_0\) acquires the
additional \(2\). These are the three poles in the real model of
Figure~\ref{csp:fig-facets}.

On \(V\), the coordinate map
\((x,y)\mapsto xa_0+ya_1\), with inverse given by its two
coefficients, identifies the quadratic form with
\[
q_V(x,y)=x^2-xy+y^2.
\]
The two reflection matrices in this basis are
\[
U=\begin{pmatrix}-1&1\\0&1\end{pmatrix},\qquad
W=\begin{pmatrix}1&0\\1&-1\end{pmatrix},
\]
with \(U^2=W^2=I\) and
\[
UW=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},\qquad
(UW)^2=\begin{pmatrix}-1&1\\-1&0\end{pmatrix},\qquad
(UW)^3=I.
\]
The product has exact order \(3\).  Every word reduces to
\((UW)^k\) or \(U(UW)^k\), for \(0\leq k<3\), since
\(U(UW)U=(UW)^{-1}\).  The first three are distinct, the last
three are distinct, and the two triples have determinants \(1\)
and \(-1\), respectively.  Thus the coefficient distinction occurs
even for a group of order six.
\end{proof}

\begin{proposition}[The source centering maps and their dependent formulas]
\label{mf:prop-source-centering-transports}
On the domain \(\beta,\rho\in A^\times\) of
Proposition~\ref{mf:prop-centered-coefficient}, set
\(\Delta_0=A\Pi\) and \(H_\lambda=\{x:\ell(x)=\lambda\}\).
The linear map
\[
V\oplus A\longrightarrow E,\qquad (v,u)\longmapsto v+u\Pi
\]
has inverse
\[
x\longmapsto
\left(x-\frac{\ell(x)}{\rho}\Pi,\frac{\ell(x)}{\rho}\right).
\]
For a unit \(\lambda\) (here a scalar), the map at the head
of scan~71 is the isomorphism
\[
p_\lambda:H_\lambda\longrightarrow V,\qquad
x\longmapsto\lambda^{-1}x-c,
\]
with inverse \(v\longmapsto\lambda(v+c)\).
In particular, its source vector
\(\widetilde t_i=p_{-\beta}(t_i)\) is exactly the reconstructed
vector \(z_i\).

For \(0\le i\le n+1\) put
\[
s_i=a_{-1}+\sum_{j=0}^{i-1}a_j,\qquad
\widetilde s_i=p_1(s_i),\qquad
S_i=\sum_{j=i}^n r_ja_j.
\]
Then the two family identities are
\[
\widetilde s_i=\widetilde s_0+\sum_{j=0}^{i-1}a_j,\qquad
\widetilde t_i=\widetilde t_{n+1}+\frac{\sigma}{\beta}S_i.
\]
Their undivided consequence is
\[
-\rho\beta\bigl(\widetilde t_i-\widetilde t_{n+1}\bigr)
=-\rho\sigma S_i.
\]
Over the explicitly further localized ring \(A[\sigma^{-1}]\),
this becomes
\[
-\frac{\rho\beta}{\sigma}\widetilde t_i
=-\frac{\rho\beta}{\sigma}\widetilde t_{n+1}-\rho S_i.
\]
The displayed source alternatives
\[
\widetilde s_0-\rho^{-1}\sum_{j<i}a_j
\quad\text{and}\quad
-\frac{\rho\beta}{\sigma}\widetilde t_{n+1}+\rho\beta S_i
\]
are not general identities for these maps.  The first has actual
value minus displayed value
\[
\frac{\rho+1}{\rho}\sum_{j<i}a_j;
\]
the second has actual value minus displayed value
\[
-\rho(\beta+1)S_i.
\]
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{mf:prop-source-centering-transports:proof}
Since \(\ell(\Pi)=\rho\) and \(\ell(V)=0\), subtracting
\(\ell(x)\Pi/\rho\) removes exactly the second summand.
The inverse on \(H_\lambda\) now follows from
\eqref{csp:eq-affine-inverses}, the map at the head of
scan~71 \citep[scans~65, 71 and~78]{GrothCote72}.
This identifies the \(z_i\) with the actual translates of
the source, using \(\lambda=-\beta\). Translation preserves
differences. Before centering the successive differences are
\(a_j\) for the primal points and \(-\sigma r_j a_j\)
for \(t_j-t_{j+1}\). Dividing the latter by \(-\beta\) and
summing gives both identities. Multiplication by \(-\rho\beta\)
gives the undivided one. After inverting \(\sigma\) we may
divide by it. Subtraction gives the displayed discrepancies.
Scan~78 already has the positive primal increment.

In the triangle above the discrepancies at \(i=1\) are
\((4/3)a_0\) and \(-6a_1\). For the second, the centered
difference is \(2a_1\), so scaling gives \(-3a_1\)
where the alternative gives \(3a_1\).

For a different phenomenon take \((\beta_0,\beta_1)=(1,4)\)
over \(\mathbb Q\). Then
\[
 \beta=4,\quad \rho=-2,\quad \sigma=0,\quad
 \sigma'=3,\quad\gamma=2,\qquad
 \Pi=(-2,0,2,1),\quad w=(3,2,1,0).
\]
All \(t_i=2\Pi\) and all \(z_i=0\). Yet
\(\rho w-\sigma'\Pi=(0,-4,-8,-3)\).
This is the numerator of \(d_3\) in
Theorem~\ref{csp:thm-two-frames}. It survives when the map
\(d_i\mapsto \sigma d_i\) has lost every direction.
\end{proof}
\chapter{Seven independent cup products in Grothendieck's Kummer family}
\label{ch:kummer-products}

Grothendieck lists four Kummer classes and asks whether their ten products are independent \citep[scans~111--113]{GrothCote72}. The class of two completes the four to a basis. The map from the ten formal monomials to cohomology has rank seven. Three square relations generate its kernel.

We compute first cohomology through units and line bundles, then give the torsor eigenspace inverse. We calculate cup products on a fourth-root cover, establish the comparison with sheaf cohomology, and determine the exact kernel of the ten-product map using seven real specializations. We also give the inverse coordinate maps for the source's orthogonal basis and compute its displayed cohomological polynomials.

\sourcecredit{The parameter scheme, the two successive choices of Kummer classes, and the ten-product question are Grothendieck's \cite[scans~111--113]{GrothCote72}. We use the Kummer and torsor descriptions in the Stacks Project \cite[Tags 03PL, 040Q, 03AJ]{Stacks}. The field square identity and the sign method have precise antecedents in Milnor \cite[Lemma~1.2, proof of Theorem~1.4, and Lemma~6.1]{Milnor1970Quadratic}; we give their comparison maps below. Colliot-Th\'el\`ene and Parimala state the real-field cup-product calculation used in our real detector \cite[Section 1.2, p.~84, paragraph before Theorem 1.2.4]{ColliotTheleneParimala1990}.}

\section{The exact parameter scheme and coordinate maps}
Set
\[
\rho=4-\beta_0-\beta_1,\qquad
R=\mathbb Z[\beta_0,\beta_1,(2\beta_0\beta_1\rho)^{-1}],
\qquad S_0=\operatorname{Spec}R.
\]
Every cohomology group in this chapter is étale cohomology. Since \(2\) is invertible, identify the constant sheaf \(\mathbb F_2=\mathbb Z/2\) with \(\mu_2\) by
\[
a\longmapsto(-1)^a.
\]
For a unit \(u\), let
\[
\partial(u)\in H^1_{\mathrm{et}}(S_0,\mathbb F_2)
\]
be the class of the double cover \(t^2=u\), with the involution \(t\mapsto-t\). Define
\[
\varepsilon=\partial(-1),\qquad
\xi=\partial(2),\qquad
\eta_0=\partial(\beta_0),\qquad
\eta_1=\partial(\beta_1),\qquad
\eta_2=\partial(\rho).
\]

The line-bundle construction below uses the following polynomial coordinates on the same displayed parameter scheme. Every passage between the two coordinate descriptions is supplied by the next lemma.
The parameter scheme in the source formula is
\[
 S_0=\operatorname{Spec}A,\qquad
 A=\mathbb Z[x,y]_{2xy(4-x-y)},\qquad d=4-x-y.
\]
The source coordinates are transported by
\(\beta_0\mapsto x,\ \beta_1\mapsto y\), with inverse
\(x\mapsto\beta_0,\ y\mapsto\beta_1\). Both polynomial-ring
composites fix the two generators and every integer, and the same
maps take the displayed inverted element to its counterpart.
They therefore induce inverse maps of the localized rings.
The source's alternate parameters satisfy
\(\alpha_0=x-2,\ \alpha_1=y-2\), with inverse
\(x=\alpha_0+2,\ y=\alpha_1+2\). In particular
\(-\alpha_0-\alpha_1=d\), as used in its definition of the third
class. We use
\[
 \varepsilon=\partial(-1),\qquad \xi=\partial(2),\qquad
 \eta_0=\partial(x),\quad \eta_1=\partial(y),\quad
 \eta_2=\partial(d).
\]
Here \(\partial\) is the Kummer class of a unit in étale
cohomology, with the coefficient identification proved below.

\begin{lemma}[Exact coordinate and torsor maps]
\label{km:lem-coordinate-maps}
Let
\[
 R=\mathbb Z[\beta_0,\beta_1]_{2\beta_0\beta_1\rho},\quad
 \rho=4-\beta_0-\beta_1,\qquad
 A=\mathbb Z[x,y]_{2xyd},\quad d=4-x-y,
\]
and
\[
 B=\mathbb Z[1/2][X^{\pm1},Y^{\pm1},Z^{\pm1}]/(X+Y+Z-4).
\]
There are inverse homomorphisms \(\psi:R\to A\) and \(\chi:A\to R\) sending \((\beta_0,\beta_1)\) to \((x,y)\) and back, and inverse homomorphisms \(\Phi:B\to R\), \(\Psi:R\to B\) sending \((X,Y,Z)\) to \((\beta_0,\beta_1,\rho)\) and back. They induce the corresponding inverse scheme maps. For each \(u\in R^\times\), the induced base-change isomorphism is
\[
A\otimes_R R[t]/(t^2-u)\longrightarrow A[t]/(t^2-\psi(u)),
\qquad a\otimes1\longmapsto a,\quad1\otimes t\longmapsto t.
\]
Its inverse sends \(a\) to \(a\otimes1\) and \(t\) to \(1\otimes t\), and both maps respect the sign involutions.
\end{lemma}
\sourcecredit{The two parameter presentations and the coefficient classes come from Grothendieck's formulas \cite[scans~111--112]{GrothCote72}. We give inverse ring maps and the resulting base-change maps of quadratic torsors.}
\begin{proof}\leavevmode\phantomsection
\label{km:lem-coordinate-maps:proof}
Introduce
\[
B=\mathbb Z[1/2][X^{\pm1},Y^{\pm1},Z^{\pm1}]/(X+Y+Z-4).
\]
There are mutually inverse homomorphisms
\[
\Phi:B\longrightarrow R,\qquad
X\mapsto\beta_0,\quad Y\mapsto\beta_1,\quad Z\mapsto\rho,
\]
and
\[
\Psi:R\longrightarrow B,\qquad
\beta_0\mapsto X,\quad\beta_1\mapsto Y,\quad
(2\beta_0\beta_1\rho)^{-1}\mapsto(2XYZ)^{-1}.
\]
The first map respects the equation because
\[
\beta_0+\beta_1+\rho=4.
\]
The second is defined by the universal property of localization, and sends \(\rho\) to \(4-X-Y=Z\). These identities show that both composites fix all generators. Thus
\[
S_0\xrightarrow{\sim}
V(X+Y+Z-4)\subset
\operatorname{Spec}\mathbb Z[1/2][X^{\pm1},Y^{\pm1},Z^{\pm1}]
\]
is the exact scheme map being used. Every calculation below takes place in its coordinate ring \(R\); no ambient torus cohomology calculation is substituted.

Scan~111 (folio~110) gives two successive lists. We use the second. The first requires the smaller open
\[
j:\operatorname{Spec}R[(4-\beta_1)^{-1}]\longrightarrow S_0,
\]
the earlier first class is \(j^*\eta_2\), the earlier third class is \(j^*\eta_1\), and its middle class is \(\partial(4-\beta_1)\). This records the actual restriction map and avoids transferring a basis assertion across the additional localization without proof.

Write the two coefficient rings as
\[
R=\mathbb Z[\beta_0,\beta_1]_{2\beta_0\beta_1\rho},
\qquad \rho=4-\beta_0-\beta_1,
\]
and
\[
A=\mathbb Z[x,y]_{2xy d},\qquad d=4-x-y.
\]
The maps
\[
\psi:R\longrightarrow A,
\quad \beta_0\longmapsto x,\quad\beta_1\longmapsto y,
\quad (2\beta_0\beta_1\rho)^{-1}\longmapsto(2xyd)^{-1},
\]
and
\[
\chi:A\longrightarrow R,
\quad x\longmapsto\beta_0,\quad y\longmapsto\beta_1,
\quad (2xyd)^{-1}\longmapsto(2\beta_0\beta_1\rho)^{-1}
\]
are well-defined localized-ring homomorphisms. They send \(\rho\) to \(d\) and \(d\) to \(\rho\). Their two composites fix the integers, the two polynomial generators and the inverted generator. They are inverse isomorphisms.

For every \(u\in R^\times\), the induced map of torsor algebras is
\[
A\otimes_R R[t]/(t^2-u)
\longrightarrow A[t]/(t^2-\psi(u)),
\qquad a\otimes t\longmapsto at,
\]
where the formula on a general simple tensor is multiplication by the image of its polynomial factor. Its inverse sends the coefficient \(a\) to \(a\otimes1\) and \(t\) to \(1\otimes t\). Both composites fix the algebra generators. It is equivariant for the sign involution. Hence the pullback along \(\operatorname{Spec}(\psi)\) carries each source-coordinate Kummer class to the identically named polynomial-coordinate class. The inverse pullback follows from \(\chi\).
The open immersion in the first part is induced by the localization homomorphism \(R\to R[(4-\beta_1)^{-1}]\), \(a\mapsto a/1\). Its effect on every displayed Kummer class is obtained by the same quadratic-torsor base-change map. This proves the claimed coordinate and class transport.
\end{proof}

\section{Units, line bundles and cup squares}

\begin{lemma}[Units and invertible modules of the parameter ring]
\label{km:lem-units-picard}
Every unit of \(A\) has one and only one expression
\[
 (-1)^e2^a x^b y^c d^f,
 \qquad e\in\{0,1\},\quad a,b,c,f\in\mathbb Z.
\]
Thus this formula defines a group isomorphism
\[
 (\mathbb Z/2)\oplus\mathbb Z^4\longrightarrow A^\times.
\]
Every invertible \(A\)-module is free of rank one. In particular
\(\operatorname{Pic}(S_0)=0\).
\end{lemma}
\sourcecredit{The ring is Grothendieck's parameter ring \cite[scan~112]{GrothCote72}. The algebraic inputs are polynomial factorization and the triviality of the Picard group of a unique factorization domain \cite[Tags 0BC1 and 0BCH]{Stacks}. We give the four valuations, their inverse, and a maximal-ideal proof with an explicit module trivialization.}
\begin{proof}\leavevmode\phantomsection\label{km:lem-units-picard:proof}
We first recall the factorial calculation used here. If \(D\) is
a unique factorization domain, the product of two primitive
polynomials in \(D[t]\) is primitive: reduction modulo each prime
element gives the product of two nonzero polynomials over the
domain \(D/(p)\), so no prime divides every product coefficient.
Clearing denominators from factorization over
\(\operatorname{Frac}(D)[t]\), and removing the contents, gives
factorization into primitive polynomials over \(D\). The same
content argument shows that two such factorizations differ only
by units and order, since their factorizations over the field do.
The content itself has its unique factorization in \(D\).
Thus \(D[t]\) is factorial. Applying this twice to the integers
proves that \(B_0=\mathbb Z[x,y]\) is factorial. A polynomial unit
has degree zero in each variable and is therefore \(1\) or
\(-1\).

The elements \(2,x,y,d\) are pairwise nonassociate primes in
\(B_0\). The first three assertions follow from the domain quotients
\(\mathbb F_2[x,y]\), \(\mathbb Z[y]\), and
\(\mathbb Z[x]\). For the fourth, evaluation
\[
 B_0/(d)\longrightarrow\mathbb Z[y],\qquad
 \overline x\longmapsto4-y,\quad\overline y\longmapsto y
\]
has inverse \(y\mapsto\overline y\); substitution verifies both
composites because \(\overline x=4-\overline y\). The quotient
is a domain. Pairwise nonassociation follows from the degrees and
coefficients of these four displayed polynomials.

Write \(F=2xyd\). The localization \(A=B_0[F^{-1}]\) is factorial:
factor a numerator in \(B_0\); the primes dividing \(F\) become
units and the other prime factors retain their factorization and
uniqueness. If \(h/F^m\) is a unit, an inverse \(k/F^n\) gives
\(hk=F^{m+n}\). Unique factorization forces every prime factor
of \(h\) to be associate to one of \(2,x,y,d\). Conversely each of these
four primes is invertible, since its reciprocal is the product of
the other three divided by \(F\). This proves existence of the
claimed unit expression. Comparing the valuations at those four
primes and then the remaining integer sign proves uniqueness.
The inverse group map extracts those four valuations and the sign;
inserting and extracting the displayed expression have both
composites equal to the identity.

Let \(L\) be an invertible \(A\)-module and let
\(K=\operatorname{Frac}(A)\). Choose an isomorphism
\(L\otimes_A K\simeq K\). Its restriction embeds \(L\) as a
finitely generated fractional ideal \(I\): the kernel is zero
because a projective module is a direct summand of a free module
and is torsion-free over a domain. Multiplying by one common
nonzero denominator makes \(I\) an ideal in \(A\). Take a
greatest common divisor \(g\) of finitely many generators and put
\(J=g^{-1}I\subset A\). Its generators have greatest common
divisor \(1\). The ideal \(J\) is still locally principal,
because it is isomorphic to the invertible module \(L\).

Suppose \(J\) were proper, and choose a maximal ideal
\(\mathfrak m\) containing it. Write
\(J_{\mathfrak m}=aA_{\mathfrak m}\). The generator \(a\)
is a nonunit in the factorial local domain \(A_{\mathfrak m}\).
Writing \(a=r/s\) with \(s\notin\mathfrak m\), some prime
factor \(p\) of \(r\) belongs to \(\mathfrak m\). It follows
that every element of \(J\) belongs to \(pA_{\mathfrak m}\).
For \(j\in J\), this says that \(tj\in pA\) for some
\(t\notin\mathfrak m\). Since \(p\in\mathfrak m\), the
prime \(p\) does not divide \(t\), and hence divides \(j\).
This contradicts the greatest common divisor \(1\). Therefore
\(J=A\) and \(I=gA\), with the earlier denominator absorbed
into a nonzero fractional generator.

The actual trivialization sends the embedded element of \(I\)
to its coefficient after division by that fractional generator.
Its inverse multiplies an element of \(A\) by the generator and
then applies the inverse of the chosen embedding of \(L\).
The two composites are the identity. Thus every such \(L\) is
free and its Picard class is zero.
\end{proof}

\begin{proposition}[The complete first cohomology basis]
\label{km:prop-h1}
The map
\[
 \mathbb F_2^5\longrightarrow H^1_{\mathrm{et}}(S_0,\mathbb Z/2),
 \quad(e,a,b,c,f)\longmapsto
 e\varepsilon+a\xi+b\eta_0+c\eta_1+f\eta_2
\]
is an isomorphism. Consequently the four classes listed on the
source's scan~112 span a proper subspace, and the missing
class \(\xi=\partial(2)\) completes them to a basis.
\end{proposition}
\sourcecredit{For the root cover and the line bundle with trivialized square see \citep[Tags 03PL and 040Q]{Stacks}. For the missing class on scan~112 \citep{GrothCote72} compare the valuation test \citep[K72-07, R2UNIT]{IVK72Chain} and the full basis \citep[item~947, claim~1145]{PriorProjectiveLiftsC7}.}
\begin{proof}\leavevmode\phantomsection\label{km:prop-h1:proof}
On a scheme where \(2\) is invertible, the map
\[
 \mathbb Z/2\longrightarrow\mu_2,\qquad e\longmapsto(-1)^e
\]
is an isomorphism of étale sheaves of groups. Its inverse sends
a root \(z^2=1\) to the locally constant bit determined by the
idempotent \((1-z)/2\). That element is idempotent because
\((1-z)^2/4=(1-z)/2\); its two clopen pieces have \(z=1\)
and \(z=-1\), respectively. Both composites give the original
bit or root, and multiplication of roots adds the bits.

The Kummer exact sequence gives
\[
 0\longrightarrow A^\times/(A^\times)^2
 \xrightarrow{\partial}H^1_{\mathrm{et}}(S_0,\mu_2)
 \longrightarrow\operatorname{Pic}(S_0)[2]\longrightarrow0.
\]
The last group is zero by the preceding lemma. One can give the
inverse map explicitly using the line-bundle description. A class
is a pair \((L,\phi:L^{\otimes2}\simeq A)\). Choose a generator
\(e\) of \(L\), and put \(u=\phi(e^{\otimes2})\in A^\times\).
Replacing \(e\) by \(ve\) replaces \(u\) by \(v^2u\), so
the square class is independent of that choice. Conversely a unit
\(u\) gives \((A,\phi(1\otimes1)=u)\).
The isomorphism \(A\to L\) carrying \(1\) to \(e\) identifies
the returned pair with the original pair. In the other direction
the chosen generator \(1\) returns the same square class. The
corresponding square-root torsor has the explicit map
\(r\mapsto e/r\) to sections \(s\) with \(\phi(s^2)=1\),
with inverse \(s=ve\mapsto v^{-1}\), since \(uv^2=1\).

By the unit lemma, the square-class map is exactly reduction of
the four integer exponents modulo \(2\), together with the sign
bit. Its inverse inserts those five bits in
\((-1)^e2^a x^b y^c d^f\). Different integer representatives
alter the unit by the square of a unit. Extracting the parities
after inserting them is the identity; inserting parities after
extracting exponents returns the same square class. This proves
the asserted cohomology isomorphism. The missing class has parity
vector \((0,1,0,0,0)\), while each of the four listed classes has
second coordinate zero. Its nonmembership in their span follows
from this explicit inverse, not from a comparison of names.
\end{proof}

\begin{lemma}[A cup-square identity with an explicit Čech boundary]
\label{km:lem-cup-square}
For every scheme \(S\) on which \(2\) is invertible and every
unit \(u\in\Gamma(S,\mathcal O_S)^\times\), the Kummer classes
satisfy
\[
 \partial(u)\mathbin\cup\partial(u)
 =\partial(-1)\mathbin\cup\partial(u)
 \quad\hbox{in }H^2_{\mathrm{et}}(S,\mathbb Z/2).
\]
\end{lemma}
\sourcecredit{For fields, the square identity is the image of Milnor\textquotesingle s symbol identity under the Bass--Tate homomorphism \cite[Lemmas~1.2 and~6.1]{Milnor1970Quadratic}. The natural comparison from Čech cohomology to sheaf cohomology and its compatibility with cup products are given in the Stacks Project \cite[Lemmas 21.10.3--4, Tag 03AV; Lemma 21.33.1, Tag 0FPK]{Stacks}. We realize the cup-square identity by the displayed fourth-root cover and an explicit one-cochain.}
\begin{proof}\leavevmode\phantomsection\label{km:lem-cup-square:proof}
Consider the relative spectrum
\[
 T=\operatorname{Spec}_S
 \bigl(\mathcal O_S[i,t]/(i^2+1,t^4-u)\bigr).
\]
It is a finite locally free cover of rank \(8\), and is
surjective because each nonzero geometric fiber has eight points.
The derivatives \(2i\) and \(4t^3\) are units, so the cover is
étale. Here \(i\) and \(t\) are units by their equations.

On the double overlap, subscript the two pullbacks by \(0,1\).
There are unique locally constant functions
\(e_{01}\in\mathbb Z/2\) and \(n_{01}\in\mathbb Z/4\)
such that
\[
 i_1=(-1)^{e_{01}}i_0,\qquad t_1=i_0^{n_{01}}t_0.
\]
For the first, the inverse bit is the idempotent
\((1-i_1/i_0)/2\). For the second, the four roots
\(1,i_0,-1,-i_0\) have pairwise unit differences. This follows
from the invertibility of \(2,i_0\) and
\((1-i_0)(1+i_0)=2\). If \(z=t_1/t_0\), the inverse to
\(n\mapsto i_0^n\) is supplied by the four idempotents
\[
 E_n(z)=\prod_{\substack{0\leq m\leq3\\m\ne n}}
 \frac{z-i_0^m}{i_0^n-i_0^m},\qquad 0\leq n\leq3.
\]
They are the Lagrange idempotents in the algebra with
\(z^4=1\): their sum is \(1\), their products are zero for
distinct indices, and \(zE_n=i_0^nE_n\). These identities follow
by evaluating at the four roots, or by division by the monic
polynomial \(z^4-1\). Thus they give the asserted unique clopen
decomposition and its inverse formula.

On the triple overlap, multiplying the displayed ratios gives
\[
 e_{02}=e_{01}+e_{12}\pmod2,\qquad
 n_{02}=n_{01}+(-1)^{e_{01}}n_{12}\pmod4.
\]
Put \(x_{01}=n_{01}\bmod2\). Then \(x\) is a Čech
one-cocycle, and
\((t_1^2)/(t_0^2)=(-1)^{x_{01}}\). Hence \(x\) represents
\(\partial(u)\), while \(e\) represents \(\partial(-1)\).

Choose the integer representative of \(n_{01}\) in
\(\{0,1,2,3\}\), and write it uniquely as
\[
 n_{01}=x_{01}+2k_{01},\qquad x_{01},k_{01}\in\{0,1\}.
\]
Both functions are locally constant. The elementary bit identity
\(x_{01}+x_{12}-x_{02}=2x_{01}x_{12}\) and the preceding
congruence imply
\[
 k_{02}=k_{01}+k_{12}+x_{01}x_{12}+e_{01}x_{12}\pmod2.
\]
Indeed, modulo \(4\), multiplying \(n_{12}\) by
\((-1)^{e_{01}}\) subtracts \(2e_{01}x_{12}\); after
separating the low bit, division of this congruence by \(2\)
gives the displayed equality modulo \(2\).

For the additive constant coefficient sheaf, the Čech coboundary
of this one-cochain is therefore
\[
 (\mathrm dk)_{012}=k_{12}+k_{02}+k_{01}
 =x_{01}x_{12}+e_{01}x_{12}
 =(x\cup x+e\cup x)_{012}.
\]
The cup formula here is the front-back cochain product, so the
written equality is an equality of two-cochains on the actual
triple overlap. It proves zero for their sum in Čech cohomology.
The natural Čech-to-sheaf-cohomology map preserves boundaries
and these cup classes, giving the claimed equality in étale
cohomology. No assertion identifying all of Čech degree two with
étale degree two is needed: the specified boundary already maps
to zero under that natural map.
\end{proof}

\begin{corollary}[Three explicit relations among the ten products]
\label{km:cor-ten-products}
On \(S_0\), the ten products in the source satisfy
\[
 \eta_j^2=\varepsilon\eta_j\qquad(0\leq j\leq2).
\]
Their linear span in \(H^2_{\mathrm{et}}(S_0,\mathbb Z/2)\)
has dimension at most \(7\).
\end{corollary}
\sourcecredit{Grothendieck asks about the ten products \citep[scans~112--113]{GrothCote72}. The three dependencies occur in \citep[item~948, claim~1146]{PriorProjectiveLiftsC7}. Theorem~\ref{km:thm-seven-products-independent} supplies the matching lower bound.}
\begin{proof}\leavevmode\phantomsection\label{km:cor-ten-products:proof}
Apply the cup-square lemma to the units \(x,y,d\). To keep
track of the precise linear algebra, order the ten displayed
products as
\[
 (\varepsilon^2,\eta_0^2,\eta_1^2,\eta_2^2,
 \varepsilon\eta_0,\varepsilon\eta_1,\varepsilon\eta_2,
 \eta_0\eta_1,\eta_1\eta_2,\eta_2\eta_0).
\]
Let \(V=\mathbb F_2^{10}\) with basis \(E_0,\ldots,E_9\),
and send each basis vector to the correspondingly ordered product.
The kernel contains
\[
 r_0=E_1+E_4,\qquad r_1=E_2+E_5,\qquad r_2=E_3+E_6.
\]
These three vectors are independent by their coefficients at
\(E_1,E_2,E_3\). More explicitly, define
\[
 Q:V\longrightarrow\mathbb F_2^7,
 \quad Q(a_0,\ldots,a_9)
 =(a_0,a_1+a_4,a_2+a_5,a_3+a_6,a_7,a_8,a_9).
\]
Its kernel is precisely their span: the equation \(Q(a)=0\)
sets \(a_0,a_7,a_8,a_9\) to zero and gives
\(a_4=a_1,\ a_5=a_2,\ a_6=a_3\). The section
\[
 I(z_0,\ldots,z_6)=(z_0,0,0,0,z_1,z_2,z_3,z_4,z_5,z_6)
\]
satisfies \(QI=1\), and
\(a-IQ(a)=a_1r_0+a_2r_1+a_3r_2\). Thus the induced maps
between \(V/\langle r_0,r_1,r_2\rangle\) and
\(\mathbb F_2^7\) have both composites equal to the identity.
The product map factors through this explicit quotient and its
image has dimension at most \(7\). This proves the claimed
upper bound and refutes independence of the ten products. The seven spanning products will be shown to be independent in Theorem~\ref{km:thm-seven-products-independent}.
\end{proof}

\section{Torsor eigenspaces and the sheaf resolution}
We now use the source-coordinate ring \(R\). The inverse ring maps of Lemma~\ref{km:lem-coordinate-maps} identify its scheme with the line-bundle construction\textquotesingle s \(\operatorname{Spec}A\). For this derivation, \(S_0=\operatorname{Spec}R\), with the source classes restated here. Every class transport is induced by the quadratic-torsor algebra isomorphism already proved.
Set
\[
\rho=4-\beta_0-\beta_1,\qquad
R=\mathbb Z[\beta_0,\beta_1,(2\beta_0\beta_1\rho)^{-1}],
\qquad S_0=\operatorname{Spec}R.
\]
Every cohomology group in this chapter is étale cohomology. Since \(2\) is invertible, identify the constant sheaf \(\mathbb F_2=\mathbb Z/2\) with \(\mu_2\) by
\[
a\longmapsto(-1)^a.
\]
For a unit \(u\), let
\[
\partial(u)\in H^1_{\mathrm{et}}(S_0,\mathbb F_2)
\]
be the class of the double cover \(t^2=u\), with the involution \(t\mapsto-t\). Define
\[
\varepsilon=\partial(-1),\qquad
\xi=\partial(2),\qquad
\eta_0=\partial(\beta_0),\qquad
\eta_1=\partial(\beta_1),\qquad
\eta_2=\partial(\rho).
\]

\begin{lemma}[Units and the fractional-ideal Picard inverse]
\label{km:lem-units-expanded}
The unit group is
\[
R^\times
=\left\{
(-1)^a2^b\beta_0^c\beta_1^d\rho^e
\;\middle|\;
a\in\{0,1\},\ b,c,d,e\in\mathbb Z
\right\},
\]
with a unique expression of this form. Moreover,
\[
\operatorname{Pic}(S_0)=0.
\]
\end{lemma}
\sourcecredit{We use polynomial unique factorization and the Picard theorem for a factorial ring \cite[Tags 0BC1 and 0BCH]{Stacks}. The following fractional-ideal proof supplies the inverse module map on Grothendieck's localization \cite[scan~112]{GrothCote72}.}
\begin{proof}\leavevmode\phantomsection
\label{km:lem-units-expanded:proof}
The ring \(A_0=\mathbb Z[\beta_0,\beta_1]\) is a unique factorization domain by Gauss's lemma, applied twice to the unique factorization domain \(\mathbb Z\). The Gauss argument uses that the product of primitive polynomials is primitive, checked modulo each prime, and transfers factorization from the fraction field; it applies to these polynomial rings without any field assumption on their coefficient ring.

The four elements
\[
2,\quad\beta_0,\quad\beta_1,\quad\rho
\]
are prime and pairwise nonassociate in \(A_0\). For the last element, the explicit quotient map
\[
A_0/(\rho)\xrightarrow{\sim}\mathbb Z[\beta_0],
\qquad
\beta_1\mapsto4-\beta_0
\]
proves primality. The other three quotients are respectively
\[
\mathbb F_2[\beta_0,\beta_1],\quad
\mathbb Z[\beta_1],\quad
\mathbb Z[\beta_0],
\]
all domains. The polynomial coefficients show that none of the four elements is a unit multiple of another.

Localizing at their product makes each of them invertible. Conversely, if an element of this localization is a unit, write it and its inverse with denominators powers of \(2\beta_0\beta_1\rho\). Multiplying shows that every prime factor of its numerator is associate to one of the four primes. Unique factorization now gives the asserted expression and its uniqueness, since the only units of \(A_0\) are \(1\) and \(-1\).

The localization \(R\) is itself a unique factorization domain. Here is a complete rank-one-module argument for its Picard group. Let \(L\) be an invertible \(R\)-module, and let \(K=\operatorname{Frac}(R)\). Choose a \(K\)-linear isomorphism
\[
L\otimes_RK\xrightarrow{\sim}K.
\]
Its image identifies \(L\) with a finitely generated invertible fractional ideal \(I\subset K\). The dual module identifies with
\[
I^{-1}=\{x\in K:xI\subset R\},
\]
and the evaluation pairing gives \(II^{-1}=R\).

Choose a representative \(p\) of each associate class of primes of \(R\). Set
\[
m_p=\min_{1\leq j\leq s}v_p(a_j),
\]
where the \(a_j\) are nonzero generators of \(I\). Only primes in their numerators or denominators can contribute. Put
\[
d=\prod_p p^{m_p}\in K^\times,\qquad J=d^{-1}I.
\]
Every element of \(J\) has nonnegative valuation at every prime, so \(J\subset R\), by factorization of a fraction in a unique factorization domain. Also \(v_p(J)=0\) for every prime. If \(x\in J^{-1}\) had negative valuation at a prime \(p\), a generator of \(J\) with valuation zero at \(p\) would make \(xJ\not\subset R\). Hence \(J^{-1}\subset R\). Because \(J\) is invertible,
\[
R=JJ^{-1}\subset J\subset R.
\]
Thus \(J=R\), \(I=dR\), and \(L\cong R\). This proves the Picard assertion.
\end{proof}

\begin{lemma}[The complete torsor eigenspace inverse]
\label{km:lem-torsor-inverse}
The map
\[
R^\times/(R^\times)^2
\xrightarrow{\sim}
H^1_{\mathrm{et}}(S_0,\mathbb F_2),
\qquad
[u]\longmapsto\partial(u)
\]
is an isomorphism.
\end{lemma}
\sourcecredit{The Kummer exact sequence and the torsor interpretation of first cohomology are the standard inputs \cite[Lemma 59.28.1, Tag 03PL; Lemma 21.4.3, Tag 03AJ]{Stacks}. We write the eigenspace projectors, algebra inverse, change-of-generator map, and contracted-product law on the present scheme.}
\begin{proof}\leavevmode\phantomsection
\label{km:lem-torsor-inverse:proof}
For every unit \(u\), the algebra
\[
R[t]/(t^2-u)
\]
is finite free of rank two and étale: \(t\) and \(2\) are units, so its derivative \(2t\) is invertible. It defines a torsor under \(\mu_2=\mathbb F_2\).

If \(v=a^2u\), the homomorphism
\[
R[t_v]/(t_v^2-v)\longrightarrow R[t_u]/(t_u^2-u),
\qquad t_v\longmapsto a\,t_u
\]
is an equivariant isomorphism, with inverse \(t_u\mapsto a^{-1}t_v\). Conversely, any equivariant isomorphism must map the anti-invariant summand \(Rt_v\) isomorphically to \(Rt_u\), so it has this form for a unit \(a\). Thus the square-class map is injective.

For surjectivity, a torsor for the finite étale group \(\mu_2\) is a finite étale degree-two cover, obtained by descending the trivial rank-two algebra along an étale trivializing cover. Write its algebra as \(C\), with involution \(\iota\). Since \(2\) is invertible, the idempotent projectors
\[
\frac{1+\iota}{2},\qquad \frac{1-\iota}{2}
\]
give
\[
C=R\oplus L,
\qquad
L=\{c\in C:\iota(c)=-c\}.
\]
The module \(L\) is invertible, and multiplication gives an isomorphism
\[
L\otimes_RL\xrightarrow{\sim}R.
\]
These assertions can be checked on the trivializing cover, where the algebra is \(R\times R\) and the anti-invariant line is generated by \((1,-1)\).

Lemma~\ref{km:lem-units-expanded} gives \(L=Rt\). Then \(t^2=u\) for a unit \(u\), and
\[
R[T]/(T^2-u)\longrightarrow C,\qquad T\longmapsto t
\]
is an isomorphism of algebras with involution. Replacing the generator \(t\) by \(at\) changes \(u\) by \(a^2\), so the inverse assignment to the square class of \(u\) is well defined.

The group law is also explicit. The contracted product of the torsors for \(u\) and \(v\) is the torsor for \(uv\): on the product algebra, the invariant generator for the diagonal involution is \(t_us_v\), whose square is \(uv\). Hence
\[
\partial(uv)=\partial(u)+\partial(v).
\]
The canonical correspondence between abelian torsors and first cohomology identifies this group law with the cohomology group law. Thus both maps are inverse group isomorphisms.
\end{proof}

\begin{theorem}[Unit-parity coordinates for first cohomology]
\label{km:thm-parity-basis}
The five classes
\[
\varepsilon,\quad\xi,\quad\eta_0,\quad\eta_1,\quad\eta_2
\]
are a basis of \(H^1_{\mathrm{et}}(S_0,\mathbb F_2)\).
\end{theorem}
\sourcecredit{Grothendieck gives four classes \citep[scan~112]{GrothCote72}. If \(\phi(e^{\otimes2})=u\), the coordinate \(t\) of a unit vector \(te\) satisfies \(t^2=u^{-1}\). This anti-invariant generator gives the same square class as \(u\).}
\begin{proof}\leavevmode\phantomsection
\label{km:thm-parity-basis:proof}
By Lemma~\ref{km:lem-units-expanded},
\[
R^\times/(R^\times)^2
\cong(\mathbb Z/2)^5
\]
through the sign and the parities of the four exponents. Combining this isomorphism with Lemma~\ref{km:lem-torsor-inverse} gives the displayed basis.

The inverse map is completely concrete. Recover the unit square class of a torsor as in Lemma~\ref{km:lem-torsor-inverse}; write
\[
u=(-1)^a2^b\beta_0^c\beta_1^d\rho^e.
\]
Send its class to
\[
(a,\ b\bmod2,\ c\bmod2,\ d\bmod2,\ e\bmod2).
\]
Changing \(u\) by a square changes every integer exponent by an even number and does not change the sign. Unique factorization makes the inverse independent of all choices. Its composites with the basis map are identities. In particular \(\xi\) is outside the span of the other four classes.
\end{proof}

\begin{lemma}[The dihedral cover and its complete cup comparison]
\label{km:lem-square-expanded}
For every scheme \(S\) on which \(2\) is invertible, and every global unit \(u\), put
\[
a=\partial(u),\qquad e=\partial(-1)
\quad\text{in }H^1_{\mathrm{et}}(S,\mathbb F_2).
\]
Then
\[
a\cup a=e\cup a.
\]
\end{lemma}
\sourcecredit{The field antecedent is Milnor\textquotesingle s square identity and the Bass--Tate homomorphism \cite[Lemmas~1.2 and~6.1]{Milnor1970Quadratic}. The sheaf-cohomology comparison and product compatibility are the Stacks Project's Čech and derived-product constructions \cite[Lemmas 21.10.3--4, Tag 03AV; Lemma 21.33.1, Tag 0FPK]{Stacks}. We give the dihedral torsor, its group law, the root maps, the one-cochain, and the local contraction used here.}
\begin{proof}\leavevmode\phantomsection
\label{km:lem-square-expanded:proof}
Use the finite étale cover
\[
p:T=\underline{\operatorname{Spec}}_S
\bigl(\mathcal O_S[r,z]/(r^4-u,\ z^2+1)\bigr)
\longrightarrow S.
\]
It is locally free of rank eight. The variables \(r,z\) are units, and the derivatives \(4r^3,2z\) are units, so it is étale and surjective.

Let
\[
G=(\mathbb Z/4)\rtimes(\mathbb Z/2)
\]
with multiplication
\[
(A,E)(B,F)=\bigl(A+(-1)^E B,\ E+F\bigr).
\]
Addition in the first component is modulo four and in the second modulo two. For \(g=(A,E)\), define an automorphism of the cover algebra by
\[
\gamma_g(r)=z^A r,\qquad
\gamma_g(z)=(-1)^E z.
\]
A direct substitution gives
\[
\gamma_g\gamma_h=\gamma_{gh}.
\]
On \(T\), these algebra automorphisms give the right action
\[
t\cdot g=\operatorname{Spec}(\gamma_g)(t).
\]

The cover is a \(G\)-torsor. Indeed, after pulling it back to \(T\), the second root of \(-1\) is either \(z\) or \(-z\), and the second fourth root of \(u\) is one of
\[
r,\quad zr,\quad-r,\quad-zr.
\]
All differences needed for this splitting are units. In particular
\[
(z-1)(z+1)=-2,
\]
and \(2,r,z\) are units. The Chinese remainder theorem therefore gives the exact algebra isomorphism
\[
B\otimes_A B\xrightarrow{\sim}\prod_{g\in G}B,
\qquad
b_1\otimes b_2\longmapsto
\bigl(b_1\gamma_g(b_2)\bigr)_{g\in G}
\]
on each affine chart \(S=\operatorname{Spec}A\), \(T=\operatorname{Spec}B\). Equivalently,
\[
T\times G\xrightarrow{\sim}T\times_ST,
\qquad
(t,g)\longmapsto(t,t\cdot g).
\]
The two descriptions are compatible on overlaps and give the global torsor isomorphism. Consequently a triple in the Čech nerve can be written
\[
(t,\ t\cdot g,\ t\cdot gh).
\]

\paragraph{The two classes and the coboundary.}

Choose the representative \(A(g)\in\{0,1,2,3\}\) of the first component of \(g\). Define three functions on \(G\):
\[
\alpha(g)=A(g)\bmod2,\qquad
\epsilon(g)=E(g),\qquad
b(g)=\frac{A(g)-\alpha(g)}2\bmod2.
\]
The homomorphisms \(\alpha\) and \(\epsilon\) give locally constant Čech one-cocycles with coefficients in \(\mathbb F_2\).

There are maps of covers
\[
T\longrightarrow
\underline{\operatorname{Spec}}_S\mathcal O_S[t]/(t^2-u),
\qquad
T\longrightarrow
\underline{\operatorname{Spec}}_S\mathcal O_S[s]/(s^2+1),
\]
whose coordinate-algebra homomorphisms send \(t\) to \(r^2\) and \(s\) to \(z\), respectively. These maps show exactly which classes the cocycles represent. Along the second point \(t\cdot g\), the chosen root \(r^2\) changes by \((-1)^{\alpha(g)}\), and the chosen root \(z\) changes by \((-1)^{\epsilon(g)}\). Thus \(\alpha\) represents \(a\) and \(\epsilon\) represents \(e\).

The group law gives the congruence
\[
A(gh)\equiv A(g)+(-1)^{\epsilon(g)}A(h)\pmod4.
\]
Substitute
\[
A(g)=\alpha(g)+2b(g),
\]
and use the equality of integer representatives
\[
\alpha(g)+\alpha(h)
=\alpha(gh)+2\alpha(g)\alpha(h).
\]
After dividing the resulting even congruence by two, one obtains in \(\mathbb F_2\)
\[
b(h)-b(gh)+b(g)
=\alpha(g)\alpha(h)+\epsilon(g)\alpha(h).
\]
The left side is the Čech coboundary \(db(g,h)\). The right side is the sum of the standard cup cochains
\[
(\alpha\cup\alpha)(g,h)
=\alpha(g)\alpha(h),
\qquad
(\epsilon\cup\alpha)(g,h)
=\epsilon(g)\alpha(h).
\]
Hence
\[
\alpha\cup\alpha+\epsilon\cup\alpha=db.
\]

For precision, the cohomology comparison used here is the canonical map
\[
\check H^q(T/S,\mathbb F_2)
\longrightarrow H^q_{\mathrm{et}}(S,\mathbb F_2)
\]
for this single covering. Stacks Lemma 21.10.3 constructs it through the Čech double complex of an injective resolution, and Lemma 21.10.4 identifies the degree-one classes with the indicated torsor cocycles. Here is the product compatibility in this application. Let \(p_m:T^{m+1}_S\to S\), and form the sheaf Čech complex
\[
\mathcal C^m=p_{m,*}\mathbb F_2
\]
on the small étale site, with its alternating face differential. Its augmentation from \(\mathbb F_2\) is a quasi-isomorphism: locally on the cover one can insert a chosen section as the first vertex, giving the usual contracting homotopy of the augmented complex. The Alexander–Whitney multiplication takes the first \(p+1\) vertices and the last \(q+1\) vertices to define
\[
\mathcal C^p\otimes\mathcal C^q\longrightarrow\mathcal C^{p+q}.
\]
This product satisfies the cochain rule and respects the augmentation. The global sections of the complex are the Čech cochains. Use the morphism from the étale topos with coefficients \(\mathbb F_2\) to the point with the same coefficients. The sheaves are flat over \(\mathbb F_2\), as one sees on stalks. The ordinary tensor product here computes the derived one. Apply Stacks Lemma~21.33.1 and compose with the displayed multiplication. Since the augmentation is multiplicative, the canonical map
\[
H^*(\Gamma(S,\mathcal C^\bullet))
\longrightarrow H^*_{\mathrm{et}}(S,\mathbb F_2)
\]
preserves these products. In degree one by degree one, its formula is exactly multiplication of the first edge by the second edge. Thus the two cup cochains displayed above map to the two stated étale cup products.

Only functoriality and compatibility of that comparison are used. No assertion that this cover computes all degree-two étale cohomology is needed: the actual Čech coboundary already maps to zero. This proves
\[
a^2+ea=0,
\]
which is the claimed identity.
\end{proof}

\begin{theorem}[The ten-product map and its exact quotient factorization]
\label{km:thm-product-factorization}
Let
\[
H^2=H^2_{\mathrm{et}}(S_0,\mathbb F_2).
\]
Define the linear map \(c:\mathbb F_2^{10}\to H^2\) by sending its ordered standard basis to
\[
\varepsilon^2,\quad
\eta_0^2,\quad\eta_1^2,\quad\eta_2^2,\quad
\varepsilon\eta_0,\quad\varepsilon\eta_1,\quad
\varepsilon\eta_2,\quad
\eta_0\eta_1,\quad\eta_1\eta_2,\quad\eta_2\eta_0.
\]
Then
\[
\dim_{\mathbb F_2}\operatorname{im}(c)\leq7.
\]
\end{theorem}
\sourcecredit{The product tuple is Grothendieck's \cite[scans~112--113]{GrothCote72}. The preceding cochain identity gives the factorization below. Its seven-dimensional target is identified with the cohomological image by Theorem~\ref{km:thm-seven-products-independent}.}
\begin{proof}\leavevmode\phantomsection
\label{km:thm-product-factorization:proof}
Apply Lemma~\ref{km:lem-square-expanded} to the three units \(\beta_0,\beta_1,\rho\). It gives
\[
\eta_0^2=\varepsilon\eta_0,\qquad
\eta_1^2=\varepsilon\eta_1,\qquad
\eta_2^2=\varepsilon\eta_2.
\]

Define
\[
q:\mathbb F_2^{10}\longrightarrow\mathbb F_2^7
\]
by
\[
q(z_0,\ldots,z_9)
=(z_0,\ z_1+z_4,\ z_2+z_5,\ z_3+z_6,\ z_7,\ z_8,\ z_9).
\]
Define \(r:\mathbb F_2^7\to H^2\) by the ordered images
\[
\varepsilon^2,\quad
\varepsilon\eta_0,\quad\varepsilon\eta_1,\quad
\varepsilon\eta_2,\quad
\eta_0\eta_1,\quad\eta_1\eta_2,\quad\eta_2\eta_0.
\]
The three proved identities give the exact equality of maps
\[
c=r\circ q.
\]

There is a right inverse
\[
\iota:\mathbb F_2^7\longrightarrow\mathbb F_2^{10},
\qquad
\iota(a_0,\ldots,a_6)
=(a_0,0,0,0,a_1,a_2,a_3,a_4,a_5,a_6),
\]
and direct substitution gives \(q\iota=1\). If \(e_0,\ldots,e_9\) is the standard basis of the source, then
\[
\ker(q)=
\langle e_1+e_4,\ e_2+e_5,\ e_3+e_6\rangle.
\]
These vectors are independent because their coordinates at \(e_1,e_2,e_3\) detect their three coefficients separately. The formula for \(q\) also proves that they generate its entire kernel. Thus
\[
\ker(q)\subset\ker(c),\qquad
\operatorname{im}(c)=\operatorname{im}(r),
\]
and the dimension bound follows. This proves a definite dependence among the ten stated products without claiming that these are all possible relations in the target.
\end{proof}

\section{Real specializations detect the seven products}

Set
\[
 A=\mathbb Z[x,y,(2xy(4-x-y))^{-1}],\qquad d=4-x-y,\qquad X=\operatorname{Spec}A.
\]
Use the coefficient identification
\[
 \mu _2\xrightarrow{\ \sim\ }\underline{\mathbb F}_2,\qquad
 z\longmapsto (1-z)/2.
\]
On an arbitrary étale algebra this formula is read as an idempotent, hence as a locally constant bit; its inverse sends a bit represented by an idempotent \(b\) to \(1-2b\). Thus the identification also applies to disconnected objects and commutes with every base change used below. Write
\[
 \varepsilon=\partial(-1),\qquad
 \eta_0=\partial(x),\qquad
 \eta_1=\partial(y),\qquad
 \eta_2=\partial(d).
\]

\begin{lemma}[The real cup detector]\label{km:lem-real-cup-detector}
For \(e=\partial_{\mathbb R}(-1)\), the map
\[
 \mathbb F _2\longrightarrow
 H^2_{\mathrm{\acute et}}(\operatorname{Spec}\mathbb R,\mathbb F _2),
 \qquad a\longmapsto a e^2
\]
is an isomorphism. For every nonzero real number \(u\),
\[
 \partial_{\mathbb R}(u)=
 \begin{cases}0,&u>0,\\ e,&u<0.\end{cases}
\]
\end{lemma}

\sourcecredit{Colliot-Th\'el\`ene and Parimala state the real-closed-field computation, with the nonzero class given by the repeated cup product of \(-1\) \cite[Section 1.2, p.~84, paragraph before Theorem 1.2.4; notation on pp.~83--84]{ColliotTheleneParimala1990}. We use its specialization to \(\mathbb R\) in degree two and the exact Kummer square-class identification for the sign rule. The equivalence between étale sheaves over a field and discrete Galois modules, and its cohomology comparison, are supplied by \cite[Theorem 59.56.3, Tag 03QT; Lemma 59.59.2, Tag 03QU]{Stacks}. We give both inverse functors over \(\mathbb R\), the normalized bar resolution, and the cup-product formula explicitly.}
\begin{proof}\leavevmode\phantomsection\label{km:lem-real-cup-detector:proof}
Put \(G=\{1,s\}\), where \(s\) is complex conjugation. The fundamental theorem of algebra gives the separable algebraic closure \(\mathbb C\) of \(\mathbb R\), and \(G\) is its Galois group. Here is the exact sheaf comparison used in the computation. An étale \(\mathbb R\)-scheme is a disjoint union of copies of \(\operatorname{Spec}\mathbb R\) and \(\operatorname{Spec}\mathbb C\). For such a scheme \(U\), put
\[
 T(U)=\operatorname{Hom}_{\mathbb R}(\operatorname{Spec}\mathbb C,U).
\]
The group acts by precomposition. For a \(G\)-set \(M\), define
\[
 {\cal F}_M(U)=\operatorname{Map}_G(T(U),M).
\]
On a real component this gives \(M^G\); on a complex component, evaluation at the identity embedding identifies an equivariant map \(G\to M\) with its value in \(M\), and the inverse sends \(m\) to the map \(g\mapsto gm\). For a disjoint union, both constructions take the corresponding product. A covering family is surjective on the geometric points \(T(U)\). Equivariant maps therefore glue uniquely, proving the sheaf property. Conversely, for a sheaf \({\cal F}\), sections over a complex component give \({\cal F}_{\overline{s}}\), and sections over a real component are its \(G\)-invariants by the sheaf equalizer for the cover \(\operatorname{Spec}\mathbb C\to\operatorname{Spec}\mathbb R\). These evaluation and descent maps are inverse on the two component types and hence on their disjoint unions. They are natural for morphisms of the components. This proves the stated inverse functors in this real case; it is the real specialization of the stalk equivalence \cite[Theorem 59.56.3, Tag 03QT]{Stacks}.

For abelian groups and \(\mathbb F _2\)-modules, the same maps preserve addition and scalar multiplication. Stalks preserve exact sequences and tensor products; the inverse equivalence also preserves exact sequences. Global sections correspond, by the explicit real-component map, to \(G\)-invariants. Applying these inverse exact functors to injective resolutions gives the cohomology comparison \cite[Lemma 59.59.2, Tag 03QU]{Stacks}. The coefficient multiplication is carried to multiplication in the trivial \(G\)-module \(\mathbb F _2\). Consequently its cup product is the cup product computed by the bar resolution. In explicit inhomogeneous cochains, the degree-one multiplication has the formula
\[
 (a\smile b)(g,h)=a(g)b(h).
\]
This formula is also the front-face/back-face multiplication on the nerve of the cover \(\operatorname{Spec}\mathbb C\to\operatorname{Spec}\mathbb R\): its component labels are the successive elements \(g,h\). Thus the comparison used here preserves the particular cup product being computed.

For completeness, the normalized bar complex for \(G\) over \(\mathbb F _2\) has one free \(\mathbb F _2[G]\)-generator
\[
 [s|\cdots|s]
\]
in each positive degree. Multiplication of two adjacent entries gives \(s^2=1\), a degenerate bar, so its middle boundary terms vanish. The first and last terms give multiplication by \(1+s\). The augmented complex is therefore
\[
 \cdots\xrightarrow{\,1+s\,}\mathbb F _2[G]
 \xrightarrow{\,1+s\,}\mathbb F _2[G]
 \xrightarrow{\mathrm{aug}}\mathbb F _2\longrightarrow0.
\]
For \(a+bs\in\mathbb F _2[G]\),
\[
 (1+s)(a+bs)=(a+b)(1+s).
\]
The kernel and image of multiplication by \(1+s\) are both the one-dimensional span of \(1+s\), and the augmentation kernel is the same span. This proves exactness directly. Applying \(\operatorname{Hom}_{\mathbb F _2[G]}(-,\mathbb F _2)\) gives one copy of \(\mathbb F _2\) in every degree and zero differential. The torsor
\[
 \operatorname{Spec}\mathbb R[t]/(t^2+1)
\]
has character \(e(s)=1\), because conjugation sends \(i\) to \(-i\). Its cup square evaluates to \(1\) on \([s|s]\), so it is the nonzero generator in degree two.

The complete two-cochain quotient gives an explicit inverse for the asserted degree-two isomorphism. For full inhomogeneous cochains with trivial coefficients,
\[
\begin{aligned}
 (\delta f)(g,h)&=f(h)+f(gh)+f(g),\\
 (\delta z)(g,h,k)&=z(h,k)+z(gh,k)+z(g,hk)+z(g,h).
\end{aligned}
\]
A two-cocycle has, in rows and columns \((1,s)\), the matrix
\[
 \begin{pmatrix}A&A\\A&B\end{pmatrix}.
\]
The equations with \(g=1\) make the first row constant, and those with \(k=1\) make the first column constant with the same value. Substitution in the eight triples verifies that the displayed matrix gives every cocycle. The coboundary of a one-cochain is the constant matrix of value \(f(1)\). Therefore
\[
 \theta:H^2(G,\mathbb F_2)\longrightarrow\mathbb F_2,
 \qquad [z]\longmapsto z(s,s)+z(1,1)
\]
is well defined. Put \(\chi(1)=0\), \(\chi(s)=1\). Its inverse is
\[
 r\longmapsto[r(\chi\smile\chi)].
\]
Indeed, \(\theta([r\chi\smile\chi])=r\), while subtracting
\((A+B)(\chi\smile\chi)\) from the displayed cocycle leaves the
constant coboundary \(A\). These are both inverse composites. The
character of the Kummer torsor of \(-1\) is \(\chi\), so the inverse
sends \(r\) to \(re^2\), as asserted.

Finally let \(u>0\), and choose the positive real \(b\) with \(b^2=u\). The torsor algebra has the explicit trivialization
\[
 \mathbb R[t]/(t^2-u)\longrightarrow\mathbb R\oplus\mathbb R,
 \qquad t\longmapsto(b,-b),
\]
whose inverse is
\[
 (v,w)\longmapsto \frac{v+w}{2}+\frac{v-w}{2b}t.
\]
Both composites are the identity, and the involution \(t\mapsto-t\) becomes exchange of the factors. Hence its class is zero. For \(u<0\), choose \(b>0\) with \(b^2=-u\). The map
\[
 \mathbb R[t]/(t^2-u)\longrightarrow\mathbb C,\qquad t\longmapsto bi
\]
has inverse \(i\mapsto t/b\), and intertwines the two involutions. Its class is \(e\). This proves all assertions.
\end{proof}

\begin{theorem}[Independence detected by seven real points]\label{km:thm-seven-products-independent}
The ordered seven classes
\[
 {\cal B}=
 \bigl(\varepsilon^2,\,
 \varepsilon\eta_0,\,
 \varepsilon\eta_1,\,
 \varepsilon\eta_2,\,
 \eta_0\eta_1,\,
 \eta_1\eta_2,\,
 \eta_2\eta_0\bigr)
\]
are linearly independent in \(H^2_{\mathrm{\acute et}}(X,\mathbb F _2)\).
Let \(W\) denote their span. The seven pullbacks defined below identify \(W\) with \(\mathbb F _2^7\), with the displayed inverse.
\end{theorem}

\sourcecredit{Grothendieck supplies the parameter scheme and products \cite[scans~111--113]{GrothCote72}. Milnor\textquotesingle s proof of Theorem~1.4 uses products of negative-sign indicators \cite[p.~320]{Milnor1970Quadratic}. We realize seven such evaluations by the displayed scheme morphisms and give their inverse matrix.}
\begin{proof}\leavevmode\phantomsection\label{km:thm-seven-products-independent:proof}
Use the following ordered evaluations. In the first column, a bit \(1\) records a negative value; the coordinates are the signs of \(x,y,d\), respectively.
\[
\begin{array}{c|rrr}
\text{signs}&x&y&d\\ \hline
000&1&1&2\\
100&-1&1&4\\
010&1&-1&4\\
001&3&3&-2\\
110&-1&-1&6\\
101&-1&6&-1\\
011&6&-1&-1
\end{array}
\]
For each row \((a,b,c)\), its entries satisfy \(a+b+c=4\) and \(2abc\ne0\). The evaluation on the polynomial ring extends uniquely to the ring homomorphism
\[
 \phi_{a,b}:A\longrightarrow\mathbb R,\qquad
 \frac{P(x,y)}{(2xyd)^m}\longmapsto
 \frac{P(a,b)}{(2abc)^m}.
\]
It sends the inverted generator to \((2abc)^{-1}\), so the localization relation is preserved. It therefore gives an actual morphism
\[
 p_{a,b}:\operatorname{Spec}\mathbb R\longrightarrow X.
\]
Base change of the Kummer torsor sends the equation \(t^2=u\) to \(t^2=\phi_{a,b}(u)\). The explicit torsor maps of the lemma show that, at the point with signs \((h_0,h_1,h_2)\),
\[
 p_{a,b}^*(\varepsilon)=e,\qquad
 p_{a,b}^*(\eta_i)=h_i e.
\]
Pullback preserves the coefficient multiplication and the cup product. Define
\[
 R:W\longrightarrow\mathbb F _2^7
\]
by these seven pullbacks followed, in every component, by the inverse of the lemma's isomorphism \(a\mapsto ae^2\). This definition uses the fixed ordering in the table.

Let
\[
 F:\mathbb F _2^7\longrightarrow W
\]
send the standard basis to the ordered tuple \({\cal B}\). For a coefficient vector \((a_0,\ldots,a_6)\), put
\[
 (v_0,\ldots,v_6)=R(F(a_0,\ldots,a_6)).
\]
The seven evaluations give exactly
\[
\begin{aligned}
v_0&=a_0,\\
v_1&=a_0+a_1,\\
v_2&=a_0+a_2,\\
v_3&=a_0+a_3,\\
v_4&=a_0+a_1+a_2+a_4,\\
v_5&=a_0+a_1+a_3+a_6,\\
v_6&=a_0+a_2+a_3+a_5.
\end{aligned}
\]
Define \(L:\mathbb F _2^7\to\mathbb F _2^7\) by
\[
\begin{aligned}
a_0&=v_0,\\
a_1&=v_1+v_0,\\
a_2&=v_2+v_0,\\
a_3&=v_3+v_0,\\
a_4&=v_4+v_1+v_2+v_0,\\
a_5&=v_6+v_2+v_3+v_0,\\
a_6&=v_5+v_1+v_3+v_0.
\end{aligned}
\]
Substitution in the preceding seven equations gives \(L(R(F(a)))=a\): every unwanted coefficient occurs twice. In the other direction, the first four coordinates of \(R(F(L(v)))\) are \(v_0,v_1,v_2,v_3\), and the last three reduce respectively to
\[
\begin{aligned}
 v_0+(v_1+v_0)+(v_2+v_0)
 +(v_4+v_1+v_2+v_0)&=v_4,\\
 v_0+(v_1+v_0)+(v_3+v_0)
 +(v_5+v_1+v_3+v_0)&=v_5,\\
 v_0+(v_2+v_0)+(v_3+v_0)
 +(v_6+v_2+v_3+v_0)&=v_6.
\end{aligned}
\]
Thus \(L\) is the two-sided inverse of \(R\circ F\). In particular \(F\) is injective. It is onto \(W\) by the definition of the span, so \({\cal B}\) is a basis of \(W\), and
\[
 R^{-1}=F\circ L,\qquad \dim_{\mathbb F _2}W=7.
\]
This proves the result using the actual scheme morphisms and their induced cohomology maps.
\end{proof}

\begin{corollary}[The exact kernel of the ten-product map]\label{km:cor-ten-products-exact-kernel}
Order the ten products as
\[
 \varepsilon^2,\ \eta_0^2,\ \eta_1^2,\ \eta_2^2,\
 \varepsilon\eta_0,\ \varepsilon\eta_1,\ \varepsilon\eta_2,\
 \eta_0\eta_1,\ \eta_1\eta_2,\ \eta_2\eta_0.
\]
For the map
\[
 c:\mathbb F _2^{10}\longrightarrow H^2_{\mathrm{\acute et}}(X,\mathbb F _2)
\]
defined by this ordered tuple, the image is \(W\), and
\[
 \ker c=
 \langle e_1+e_4,\ e_2+e_5,\ e_3+e_6\rangle_{\mathbb F _2}.
\]
Here \(e_0,\ldots,e_9\) are the standard basis vectors of the displayed domain.
\end{corollary}

\sourcecredit{Grothendieck's question concerns these ten products \cite[scans~112--113]{GrothCote72}. We combine the three proved square relations with the seven real evaluations of Theorem~\ref{km:thm-seven-products-independent}. Their sign method has its human antecedent in Milnor \cite[p.~320, proof of Theorem~1.4]{Milnor1970Quadratic}, and their real-field detector is credited in Lemma~\ref{km:lem-real-cup-detector}. The coefficient quotient and its section give the exact kernel and quotient inverse.}
\begin{proof}\leavevmode\phantomsection\label{km:cor-ten-products-exact-kernel:proof}
The previously proved cup-square relation of this chapter gives
\[
 \eta_i^2=\varepsilon\eta_i\qquad (i=0,1,2).
\]
Lemma~\ref{km:lem-square-expanded} gives these identities by an explicit cochain on the fourth-root cover. Therefore the actual maps satisfy
\[
 c=F\circ Q,
\]
where
\[
 Q(a_0,\ldots,a_9)=
 (a_0,a_1+a_4,a_2+a_5,a_3+a_6,a_7,a_8,a_9).
\]
The section
\[
 \sigma(b_0,\ldots,b_6)=
 (b_0,0,0,0,b_1,b_2,b_3,b_4,b_5,b_6)
\]
satisfies \(Q\sigma=\mathrm{id}\). The preceding theorem proves that \(F\) is injective. Hence \(c(a)=0\) is equivalent, through the proved factorization, to the equations
\[
 a_0=a_7=a_8=a_9=0,\qquad
 a_4=a_1,\quad a_5=a_2,\quad a_6=a_3.
\]
Their solution is exactly
\[
 a=a_1(e_1+e_4)+a_2(e_2+e_5)+a_3(e_3+e_6).
\]
The three displayed generators are independent, as their coordinates in positions \(1,2,3\) show. Surjectivity of \(Q\) and the definition of \(F\) give \(\operatorname{im}c=W\). All kernel and image claims follow.
\end{proof}

\section{The two source polynomials}

\begin{corollary}[The two degree-two polynomials on scan~112]
\label{km:cor-source-polynomials}
On the source scheme, with the five classes defined above, put
\[
 s=\eta_0+\eta_1+\eta_2,\qquad
 p=\eta_0\eta_1+\eta_1\eta_2+\eta_2\eta_0.
\]
Then the two displayed source polynomials satisfy
\[
 s^2+p=\varepsilon s+p,\qquad
 (\varepsilon+s)^2+p=\varepsilon^2+\varepsilon s+p.
\]
These are identities in \(H^2_{\mathrm{et}}(S_0,\mathbb F_2)\).
\end{corollary}
\sourcecredit{The two expressions are Grothendieck's displayed degree-two polynomials \cite[scan~112]{GrothCote72}. We compute them from the cup-square identity and the explicit cup-commutation boundary.}
\begin{proof}\leavevmode\phantomsection
\label{km:cor-source-polynomials:proof}
For the source's displayed polynomials, put
\[
s=\eta_0+\eta_1+\eta_2,\qquad
p=\eta_0\eta_1+\eta_1\eta_2+\eta_2\eta_0.
\]
The relevant degree-one cup products commute. For completeness, on their common product double-root cover, an \(\mathbb F_2^2\)-torsor, with one-cocycles \(\alpha,\beta\), the one-cochain \(g\mapsto\alpha(g)\beta(g)\) has coboundary
\[
(g,h)\longmapsto
\alpha(g)\beta(h)+\beta(g)\alpha(h).
\]
The same Čech comparison therefore identifies the two opposite cup products. The proved square identities now give the polynomial equalities
\[
s^2+p=\varepsilon s+p,
\]
and
\[
(\varepsilon+s)^2+p=\varepsilon^2+\varepsilon s+p.
\]
These are the polynomials on scan~112 (folio~111). The calculation concerns their values in cohomology. The geometric interpretation of the two vanishing conditions is treated separately in Chapter~\ref{ch:quadratic-characteristic-classes}.
\end{proof}

\section{The source orthogonal basis on the exact parameter ring}

\begin{proposition}[The source quadratic transport and its coefficient classes]
\label{km:prop-source-quadratic-transport}
Let
\[
 A=\mathbb Z[x,y]_{2xyd},\qquad d=4-x-y,
 \qquad M=Aa_0\oplus Aa_1\oplus Aa_2,
\]
and define the quadratic form, in the stated ordered basis, by
\[
 q(v_0a_0+v_1a_1+v_2a_2)
 =v_0^2+xv_1^2+xyv_2^2-xv_0v_1-xyv_1v_2.
\]
Put \(u=xa_0+2a_1+a_2\). The coefficient map
\[
 L:A^3\longrightarrow M,\qquad
 L(r,s,t)=ra_0+su+ta_2
\]
is an isomorphism. Its inverse, on a vector with coefficients
\((v_0,v_1,v_2)\), is
\[
 L^{-1}(v_0a_0+v_1a_1+v_2a_2)
 =\left(v_0-\frac{xv_1}{2},\frac{v_1}{2},v_2-\frac{v_1}{2}\right).
\]
It carries the form to
\[
 q\bigl(L(r,s,t)\bigr)=r^2+xd\,s^2+xy\,t^2.
\]
For the Kummer classes
\(\eta_0=\partial(x)\), \(\eta_1=\partial(y)\),
\(\eta_2=\partial(d)\), one has
\[
 \partial(xd)=\eta_0+\eta_2,\qquad
 \partial(xy)=\eta_0+\eta_1.
\]
Consequently the polynomial associated to this fixed diagonal basis,
defined as the product of one plus each diagonal coefficient's
Kummer class, is exactly
\[
 (1+\partial(1))(1+\partial(xd))(1+\partial(xy))
 =1+(\eta_1+\eta_2)
   +(\eta_0^2+\eta_0\eta_1+\eta_1\eta_2+\eta_2\eta_0).
\]
This assertion defines and computes that fixed-basis polynomial.
\end{proposition}

\sourcecredit{Grothendieck gives the orthogonal vector \(u=\beta_0a_0+2a_1+a_2\), its norm and the second list of classes \citep[scan~111]{GrothCote72}. For the pairing see \citep[scans~57 and~59]{GrothCote72}. Compare Theorem~\ref{thm:ternary-orthogonal-basis} and \citep[item~945, claim~1143]{PriorProjectiveLiftsC7}. Here we trace this diagonalization back to Lemma~\ref{mf:lem-dual-continuant}.}

\begin{proof}\leavevmode\phantomsection
\label{km:prop-source-quadratic-transport:proof}
First we give the precise coefficient and basis map to the preceding
chapter's construction. Use independent universal parameters
\(B_0,B_1\). Its continuants at \(n=2\) are
\[
 K_{0,0}=K_{1,1}=K_{2,2}=2,\qquad
 K_{0,1}=4-B_0,\qquad K_{1,2}=4-B_1,
\]
and the defining determinant recurrence gives
\[
 K_{0,2}=2(4-B_1)-2B_0=2(4-B_0-B_1).
\]
Thus its coefficient ring on the stated product-and-continuant unit
domain is
\[
 A_{\mathrm{cont}}=\mathbb Z[B_0,B_1,
                  (B_0B_1K_{0,2})^{-1}].
\]
Define homomorphisms
\[
 \varphi:A_{\mathrm{cont}}\longrightarrow A,\qquad
 B_0\longmapsto x,\quad B_1\longmapsto y,\quad
 (B_0B_1K_{0,2})^{-1}\longmapsto(2xyd)^{-1},
\]
and
\[
 \varphi^{-1}:A\longrightarrow A_{\mathrm{cont}},\qquad
 x\longmapsto B_0,\quad y\longmapsto B_1,\quad
 (2xyd)^{-1}\longmapsto(B_0B_1K_{0,2})^{-1}.
\]
The displayed expression for the continuant makes both localized-ring
maps well-defined. Their composites fix the integers, the two polynomial
generators and the inverted generator. They are inverse isomorphisms.
In particular the preceding chapter's continuant parameter becomes
\(\rho_{\mathrm{cont}}=2d\), while its other parameters become
\[
 \beta=xy,\qquad\sigma=4-y,\qquad\sigma'=4-x,
 \qquad\gamma=2.
\]
No inverse of \(4-x\) or \(4-y\) is introduced. The required product
and continuant are units because \(2xyd\) is a unit. The source
parameter in the present chapter is \(d\); its relation to the
preceding continuant is the explicit equality \(\rho_{\mathrm{cont}}=2d\).

After this scalar extension, take the preceding ordered bases
\((a_{-1},a_0,a_1,a_2)\) and \((a'_0,a'_1,a'_2,a'_3)\).
The basis identifications send the four standard coordinate vectors to
these four named vectors, with inverses extracting their coefficients.
The pairing matrix is exactly
\[
 C=\begin{pmatrix}
 1&0&0&0\\
 -2&1&0&0\\
 x&-2&1&0\\
 0&y&-2&1
 \end{pmatrix}.
\]
Writing \(C=I+N\), strict lower triangularity gives \(N^4=0\), and
\(I-N+N^2-N^3\) is its two-sided inverse by multiplication.
This is the actual specialized pairing, with its source and target
bases fixed.

The polynomial operator of Lemma~\ref{mf:lem-dual-continuant}
restricts to
\[
 \Psi(a_0)=-a'_0,\qquad
 \Psi(a_1)=-x a'_1,\qquad
 \Psi(a_2)=-xy a'_2.
\]
Let \(V=\ker\ell=Aa_0\oplus Aa_1\oplus Aa_2\), where \(\ell\)
extracts the coefficient of \(a_{-1}\). The map
\[
 \iota:A^3\longrightarrow V,\qquad
 \iota(v_0,v_1,v_2)=v_0a_0+v_1a_1+v_2a_2
\]
has inverse given by the three unique coefficients. Its two composites
are identities. Identify \(V\) with the stated module \(M\) by the
basis map fixing each \(a_j\), \(0\leq j\leq2\), whose inverse
fixes the same basis. For vectors in this submodule, the bilinear form
\(B(v,w)=\langle w,\Psi(v)\rangle\) has Gram matrix
\[
 H=\begin{pmatrix}
 2&-x&0\\
 -x&2x&-xy\\
 0&-xy&2xy
 \end{pmatrix}.
\]
For example, the adjacent entries are
\(\langle a_1,-a'_0\rangle=-x\) and
\(\langle a_2,-x a'_1\rangle=-xy\); the other entries follow
from the displayed matrix \(C\). Since \(2\) is invertible,
\[
 \tfrac12 v^{\mathsf T}Hv
 =v_0^2+xv_1^2+xyv_2^2-xv_0v_1-xyv_1v_2=q(\iota(v)).
\]
This gives the exact quadratic restriction through the basis map and
the operator \(\Psi\).

The coefficient map of the proposed orthogonal basis is
\[
 T(r,s,t)=(r+xs,2s,s+t).
\]
Define
\[
 W(v_0,v_1,v_2)
 =\left(v_0-\frac{xv_1}{2},\frac{v_1}{2},v_2-\frac{v_1}{2}\right).
\]
Then
\[
 WT(r,s,t)=(r+xs-xs,s,s+t-s)=(r,s,t),
\]
and
\[
 TW(v_0,v_1,v_2)
 =\left(v_0-\frac{xv_1}{2}+\frac{xv_1}{2},
         v_1,\frac{v_1}{2}+v_2-\frac{v_1}{2}\right)
 =(v_0,v_1,v_2).
\]
Consequently \(L=\iota T\) has inverse \(W\iota^{-1}\), and
both composites are identities. Its basis vectors are exactly
\(a_0,u,a_2\).

The full quadratic expansion is
\[
\begin{aligned}
 q(\iota T(r,s,t))
 &=(r+xs)^2+x(2s)^2+xy(s+t)^2\\
 &\qquad-x(r+xs)(2s)-xy(2s)(s+t)\\
 &=r^2+2xrs+x^2s^2+4xs^2+xys^2+2xyst+xyt^2\\
 &\qquad-2xrs-2x^2s^2-2xys^2-2xyst\\
 &=r^2+(4x-x^2-xy)s^2+xyt^2\\
 &=r^2+xd\,s^2+xy\,t^2.
\end{aligned}
\]
Equivalently, the polar matrix satisfies
\(T^{\mathsf T}HT=\operatorname{diag}(2,2xd,2xy)\).
Thus the indicated three vectors are pairwise orthogonal and have
norms \(1,xd,xy\), respectively. These are units in the stated
coefficient ring.

For the coefficient classes, the product of the quadratic torsors for
\(x\) and \(d\) has algebra
\(A[r,s]/(r^2-x,s^2-d)\), with basis \(1,r,s,rs\).
The diagonal sign involution fixes precisely the summand
\(A\oplus A(rs)\), since \(2\) is invertible. The map
\[
 A[z]/(z^2-xd)\longrightarrow A\oplus A(rs),\qquad z\longmapsto rs
\]
is an algebra isomorphism: its inverse fixes \(A\) and sends
\(rs\) to \(z\). Both composites fix the displayed bases. This
is the contracted-product torsor map, so
\(\partial(xd)=\partial(x)+\partial(d)=\eta_0+\eta_2\).
Replacing \(d\) by \(y\) gives the same complete construction
and the identity \(\partial(xy)=\eta_0+\eta_1\).
The torsor of \(1\) has its section \(1\), so \(\partial(1)=0\).

Finally, the previously proved cup-commutation coboundary allows
expansion of the defined fixed-basis polynomial:
\[
\begin{gathered}
(1+\partial(1))(1+\partial(xd))(1+\partial(xy))\\
 =(1+\eta_0+\eta_2)(1+\eta_0+\eta_1)\\
 =1+(\eta_1+\eta_2)
   +(\eta_0^2+\eta_0\eta_1+\eta_1\eta_2+\eta_2\eta_0).
\end{gathered}
\]
Its degree-two coefficient also equals
\(\varepsilon\eta_0+\eta_0\eta_1+\eta_1\eta_2+\eta_2\eta_0\)
by the proved square relation. This is a fixed-basis cohomological
polynomial calculation; no invariance under arbitrary quadratic
isometry or identification with a Brauer class is asserted.
\end{proof}

\section{The field symbol and real sign maps}
\label{km:par-milnor-comparison}

For a field \(F\) of characteristic different from two, let
\[
 k_2(F)=\bigl(F^\times\otimes_{\mathbb Z}F^\times\bigr)
 /\langle 2z,\ u\otimes(1-u):u\ne0,1\rangle,
\]
and write \(\{u,v\}\) for a symbol. Milnor\textquotesingle s identity and
the Bass--Tate homomorphism recorded by Milnor give
\cite[Lemmas~1.2 and~6.1]{Milnor1970Quadratic}
\[
 \{u,u\}=\{u,-1\},\qquad
 h_F(\{u,v\})=\partial(u)\mathbin{\smile}\partial(v).
\]
Here \(h_F\) has étale target. More precisely, if \(h_F^{\mathrm{Gal}}\)
is the displayed Galois-cohomology homomorphism in Milnor, then
\[
 h_F=\kappa_F^{-1}\circ h_F^{\mathrm{Gal}},\qquad
 \kappa_F:H^2_{\mathrm{et}}(F,\mathbb F_2)
 \xrightarrow{\sim}H^2(G_F,\mathbb F_2).
\]
The comparison \(\kappa_F\) is induced by the stalk functor; its inverse
is induced by \(M\mapsto[U\mapsto\operatorname{Hom}_{G_F}(U(F^{\mathrm{sep}}),M)]\)
\cite[Theorem 59.56.3, Tag 03QT; Lemmas 59.59.1--2, Tags 04JQ, 03QU]{Stacks}.
These functors carry the quadratic torsor to its root character and preserve
coefficient multiplication. Applying \(h_F\) therefore yields the field
square identity in this chapter.

Over \(\mathbb R\), put \(s(u)=0\) for positive \(u\) and \(s(u)=1\)
for negative \(u\). The map
\[
 \sigma:k_2(\mathbb R)\longrightarrow\mathbb F_2,
 \qquad \{u,v\}\longmapsto s(u)s(v)
\]
respects the defining relation: \(u\) and \(1-u\) cannot both be negative.
Every positive real number is a square, so bilinearity gives
\[
 \{u,v\}=s(u)s(v)\{-1,-1\}.
\]
Consequently \(\sigma^{-1}(a)=a\{-1,-1\}\); substitution proves both
composites are identities. This is the degree-two sign map used in
Milnor\textquotesingle s proof of Theorem~1.4.

Let \(\theta:H^2_{\mathrm{et}}(\mathbb R,\mathbb F_2)\to\mathbb F_2\)
be the explicit inverse in Lemma~\ref{km:lem-real-cup-detector}. The
computed Kummer cocycles give
\[
 \theta h_{\mathbb R}(\{u,v\})=s(u)s(v)=\sigma(\{u,v\}).
\]
Thus \(h_{\mathbb R}^{-1}(z)=\theta(z)\{-1,-1\}\), with both composites
verified by the preceding formulas. At each of our seven points, the
ring map \(\phi_{a,b}\) and quadratic-torsor base change give
\[
 p_{a,b}^*\bigl(\partial(u)\smile\partial(v)\bigr)
 =h_{\mathbb R}\bigl(\{\phi_{a,b}(u),\phi_{a,b}(v)\}\bigr).
\]
The seven-coordinate detector is therefore the product of these
explicit sign maps after pullback.

\section{Exact comparison of the two derivations}
Here \(\delta(u)\) and \(\partial(u)\) denote the class of the same quadratic torsor \(t^2=u\) with its sign action. The identifying torsor map and its inverse fix the coefficient ring and \(t\); hence the induced classes are equal.

\begin{proposition}[Exact maps between the two cover and quotient constructions]
\label{km:prop-construction-comparison}
Let \(R,A\) and \(\psi,\chi\) be the explicitly defined localized rings and inverse homomorphisms of Lemma~\ref{km:lem-coordinate-maps}. The induced inverse pullbacks carry the ordered Kummer basis
\[
\bigl(\delta(-1),\delta(2),\delta(\beta_0),\delta(\beta_1),\delta(\rho)\bigr)
\]
to \(\bigl(\delta(-1),\delta(2),\delta(x),\delta(y),\delta(d)\bigr)\) and back.
For every scheme with \(2\) invertible and every unit \(u\), the two finite covers with equations
\[
z^2=-1,\quad r^4=u,
\qquad\text{and}\qquad
i^2=-1,\quad t^4=u
\]
are identified by \(z\leftrightarrow i\), \(r\leftrightarrow t\). On their double overlaps the same locally constant pair \((n,e)\in(\mathbb Z/4)\rtimes(\mathbb Z/2)\) records the ratios
\[
t_1=i_0^nt_0,\qquad i_1=(-1)^e i_0.
\]
Under this identification the cochains \(n\bmod2\), \(e\), and \(\lfloor n/2\rfloor\bmod2\) agree with the three cochains in the torsor construction, including their displayed coboundary. The two ten-product quotient maps and their sections are intertwined by the identity on the ordered coefficient spaces.
\end{proposition}
\sourcecredit{Both constructions use the Kummer and Čech framework \cite[Tags 03PL, 040Q, 03AV, 0FPK]{Stacks}. We compare their ring maps, torsors, overlap coordinates, cochains, quotient maps, and sections explicitly.}
\begin{proof}\leavevmode\phantomsection
\label{km:prop-construction-comparison:proof}
Write the expanded coefficient ring and the first coefficient ring as
\[
R=\mathbb Z[\beta_0,\beta_1]_{2\beta_0\beta_1\rho},
\qquad \rho=4-\beta_0-\beta_1,
\]
and
\[
A=\mathbb Z[x,y]_{2xy d},\qquad d=4-x-y.
\]
The maps
\[
\psi:R\longrightarrow A,
\quad \beta_0\longmapsto x,\quad\beta_1\longmapsto y,
\quad (2\beta_0\beta_1\rho)^{-1}\longmapsto(2xyd)^{-1},
\]
and
\[
\chi:A\longrightarrow R,
\quad x\longmapsto\beta_0,\quad y\longmapsto\beta_1,
\quad (2xyd)^{-1}\longmapsto(2\beta_0\beta_1\rho)^{-1}
\]
are well-defined localized-ring homomorphisms. They send \(\rho\) to \(d\) and \(d\) to \(\rho\). Their two composites fix the integers, the two polynomial generators and the inverted generator. They are inverse isomorphisms.

For every \(u\in R^\times\), the induced map of torsor algebras is
\[
A\otimes_R R[t]/(t^2-u)
\longrightarrow A[t]/(t^2-\psi(u)),
\qquad a\otimes t\longmapsto at,
\]
where the formula on a general simple tensor is multiplication by the image of its polynomial factor. Its inverse sends the coefficient \(a\) to \(a\otimes1\) and \(t\) to \(1\otimes t\). Both composites fix the algebra generators. It is equivariant for the sign involution. Hence the pullback along \(\operatorname{Spec}(\psi)\) carries each expanded Kummer class to the identically named first-construction class. The inverse pullback follows from \(\chi\).

The two unit-group calculations yield the same parity map under these isomorphisms. The common ordered basis is
\[
\delta(-1),\quad\delta(2),\quad
\delta(\beta_0),\quad\delta(\beta_1),\quad\delta(\rho),
\]
transported to \(\delta(-1),\delta(2),\delta(x),\delta(y),\delta(d)\). The five-dimensional vector-space description has explicit inverse exponent extraction in both proofs.

The Picard arguments give two explicit trivializations. The torsor construction scales an invertible fractional ideal so that every prime valuation has minimum zero, proves its inverse fractional ideal is integral, and uses the evaluation identity to conclude it is the unit ideal. The line-bundle construction scales by a greatest common divisor, localizes at a maximal ideal containing a proposed proper ideal, and derives a common prime divisor of all generators. Both arguments provide the required free rank-one module; the line-bundle construction also writes the scalar trivialization and inverse explicitly. Each proof applies to the displayed factorial localization.

The line-bundle construction's pair \((L,\phi:L^{\otimes2}\simeq A)\) and the torsor construction agree concretely. After choosing a generator \(e\) with \(\phi(e^{\otimes2})=u\), the pair torsor consists of sections \(s\) with \(\phi(s^{\otimes2})=1\). Its isomorphism with the square-root torsor is
\[
r\longmapsto e/r,\qquad ve\longmapsto v^{-1}.
\]
The equations \(r^2=u\) and \(uv^2=1\) prove these formulas are defined, and substitution proves both composites. Changing the generator multiplies \(u\) by a square, exactly as in the expanded inverse square-class assignment. Thus the two first-cohomology inverses return the same class.

\paragraph{The two covers and their cochains.}

For an arbitrary base scheme with \(2\) invertible and a unit \(u\), the expanded cover uses coordinates \((z,r)\), with equations \(z^2=-1\) and \(r^4=u\). The first cover uses \((i,t)\), with equations \(i^2=-1\) and \(t^4=u\). Their coordinate-algebra homomorphisms
\[
z\longmapsto i,\quad r\longmapsto t,
\qquad
i\longmapsto z,\quad t\longmapsto r
\]
are inverse over the base, by their action on the generators. After the preceding coefficient transport these give the same comparison over the exact parameter scheme as well.

The expanded dihedral group is
\[
G=(\mathbb Z/4)\rtimes(\mathbb Z/2),\qquad
(n,e)(m,f)=(n+(-1)^e m,e+f).
\]
Its displayed algebra action has
\[
\gamma_{(n,e)}(r)=z^n r,\qquad
\gamma_{(n,e)}(z)=(-1)^e z.
\]
The expanded Chinese-remainder map identifies the second point of the overlap with this action on the first. After renaming the coordinates, that is precisely the first overlap decomposition
\[
t_1=i_0^{n_{01}}t_0,\qquad
i_1=(-1)^{e_{01}}i_0.
\]
The line-bundle construction's four Lagrange idempotents give the inverse selection of \(n_{01}\); the bit idempotent gives \(e_{01}\). The expanded Chinese-remainder inverse gives these same idempotents because both are the unique inverse to evaluation at the four pairwise separated roots and the two signs.

On a triple overlap, the second edge acts on the first edge's endpoint. Both constructions therefore give
\[
n_{02}=n_{01}+(-1)^{e_{01}}n_{12},\qquad
e_{02}=e_{01}+e_{12},
\]
in the respective finite cyclic groups. The forward map from overlap points to successive group indices has the inverse obtained by starting at the first point and applying the two indicated right actions. The torsor identities prove both composites. This supplies the explicit correspondence of the two overlap descriptions.

The expanded cochains and the first cochains correspond term by term:
\[
\alpha(n,e)=n\bmod2=x_{01},\qquad
\epsilon(n,e)=e=e_{01},\qquad
b(n,e)=\lfloor n/2\rfloor=k_{01}.
\]
Their boundary is the same equality on the actual triple overlap,
\[
\mathrm db=\alpha\cup\alpha+\epsilon\cup\alpha
\quad\longleftrightarrow\quad
\mathrm dk=x\cup x+e\cup x.
\]
The first finite calculation enumerates \(n,m,e\), while the expanded group calculation also retains \(f\). The displayed expression is independent of \(f\). The map forgetting \(f\) therefore carries the expanded pair table to the line-bundle construction's thirty-two-case table. Explicitly,
\[
\pi(n,e,m,f)=(n,m,e),\qquad
s_b(n,m,e)=(n,e,m,b)\quad(b\in\{0,1\}).
\]
The composites satisfy \(\pi s_b=\mathrm{id}\) and
\(s_b\pi(n,e,m,f)=(n,e,m,b)\). Each first-construction case therefore has the two displayed lifts, and the boundary value is unchanged on both. This is an exact finite verification supplement; the arbitrary-scheme construction and cohomology passage are supplied by the written proofs.

The cohomology comparison uses the natural Čech-to-sheaf map and the cup-product compatibility, not an assertion that the chosen cover computes every class in degree two. The torsor construction supplies the local contracting map for its augmented sheaf Čech complex and the front-back cup product. The line-bundle construction invokes the same natural comparison at the cited complete scope and exhibits the boundary on the triple overlap. The boundary maps to zero under the natural comparison in both arguments.

\paragraph{The ten-product quotient and the remaining scope.}

Both proofs use the same ordering
\[
(\varepsilon^2,\eta_0^2,\eta_1^2,\eta_2^2,
\varepsilon\eta_0,\varepsilon\eta_1,\varepsilon\eta_2,
\eta_0\eta_1,\eta_1\eta_2,\eta_2\eta_0).
\]
The expanded quotient map and the first quotient map are literally
\[
(a_0,\ldots,a_9)\longmapsto
(a_0,a_1+a_4,a_2+a_5,a_3+a_6,a_7,a_8,a_9).
\]
Their section inserts three zeros in the square positions. The kernel is the span of the three displayed square-versus-mixed-product relations. The identity map on the ten-dimensional coordinate space and the identity on the seven-dimensional coordinate space intertwine the two quotient maps and both sections. The parameter-scheme isomorphism carries the corresponding cohomology product maps into one another because it carries the Kummer classes and their cup products as established above.

Consequently the two constructions give the same factorization of the ten-product map through \(\mathbb F_2^7\). The real-specialization maps in Theorem~\ref{km:thm-seven-products-independent} identify that space with the cohomological image. Corollary~\ref{km:cor-ten-products-exact-kernel} therefore gives the full kernel of this product map. The two polynomial substitutions and the earlier-to-later label restriction are carried by the explicit coefficient maps above.
\end{proof}

\section{The resulting source calculation}
The unit-parity isomorphism gives the complete five-class basis of first cohomology on the exact parameter scheme. The ten-product map has a seven-dimensional image and the three-dimensional kernel of Corollary~\ref{km:cor-ten-products-exact-kernel}. Its image has the explicit basis and inverse real-specialization coordinates of Theorem~\ref{km:thm-seven-products-independent}.

For the two conic comparisons on scan~112, see Theorems~\ref{thm:even-clifford-conic-obstruction} and~\ref{thm:integral-split-clifford-conic}. The distinction between a projectivized bundle and a specified constant conic matters over a scheme. For the universal symmetric form on scan~113 see Theorem~\ref{thm:universal-symmetric-form}. These are separate questions from the polynomial calculation here \citep[scans~112--113]{GrothCote72}.
\chapter{Grothendieck's cubic graph: hexagons, paths and Dolgachev's Steiner stabilizers}
\label{chap:cubic-graph-paths}
\chaptermark{Grothendieck's cubic graph}

We study the finite graphs in Grothendieck's cote~74 by explicit coordinates.
We first count triads, hexagons, and bitriangles and identify the subgroup
generated by the triangle involutions. We then classify the independent
sixes, reconstruct the graph from any one of them, and determine the
unique six attached to an induced three-vertex path. These constructions
give complete maps between paths, bibases with two marked opposition
pairs, cubes, and pairs of finite sets of cardinalities two and four.
We then transport the root action already proved in
Chapter~\ref{ch:cubic-lines-roots} to the source's quadratic-space
model. Its anisotropic planes recover the classical nine-line
configurations, and its Steiner complexes recover the partitions
into three bitriangles. The explicit actions determine both
stabilizers and the coset map in Dolgachev's comparison.

\sourcecredit{Alexander Grothendieck, Montpellier manuscript, cote~74
\citep[scans~47--54, 61--67, 116--120 and 133--134]{GrothCote74}. The definitions and
partial-section model occur on scans~47--54; the four triad
types and the two hexagon constructions on pages~61--66; markings and
counts on pages~67 and~116--120; and the cube and path descriptions on
pages~133--134. The archive and manuscript footer numbers on these
pages are one less than the physical PDF numbers. We retain that
distinction in the locators below. \citep{GrothCote74}.}

\section{The partial-section graph and its local geometry}

Let \(I,J,K\) be disjoint sets of three elements. We write \(I_iJ_j\)
for the unordered pair \(\{I_i,J_j\}\), with analogous notation for
the other two pairs of parts. Let \(S\) consist of all such pairs,
and write \(p(v)\) for the two supporting parts of \(v\in S\).
The graph \(\Gamma\) has vertex set \(S\) and adjacency
\[
 v\sim w\quad\Longleftrightarrow\quad
 \begin{cases}
 v\cap w=\varnothing,&p(v)=p(w),\\
 v\cap w\ne\varnothing,&p(v)\ne p(w),
 \end{cases}
 \qquad v\ne w.
\]
This is the source's partial-section model: a pair selects one point
from each of two fibers. After choosing bijections of those fibers
with \(I,J,K\), the vertex map takes a partial section to its two
labeled endpoints. Its inverse applies the inverse fiber bijections
to those endpoints. Both composites fix each point, and the two
displayed incidence rules are carried to themselves.

For a vertex \(v\), let \(N(v)\) be its set of neighbors. An
independent triple will be called a \emph{triad}; a triangle is a
three-vertex complete subgraph. A \emph{bitriangle} is the graph on
the product of two three-element sets, with adjacency when both
coordinates differ. An image or subgraph in this chapter always
carries the induced graph structure. A marking is an embedding of
the specified fixed graph, so its vertex labels are part of the data.

\begin{lemma}[Neighborhoods and common neighbors]
\label{cg:lem-local-geometry}
The graph \(\Gamma\) has twenty-seven vertices. Each vertex has ten
neighbors, and the graph induced on those neighbors consists of five
disjoint edges. Adjacent vertices have exactly one common neighbor;
distinct nonadjacent vertices have exactly five.
\end{lemma}
\sourcecredit{Grothendieck's partial-section coordinates and incidence
rule are on cote~74, scans~52--53. The following calculation
gives the local counts directly in those coordinates. \citep{GrothCote74}.}
\begin{proof}\leavevmode\phantomsection
\label{cg:lem-local-geometry:proof}
Permuting the three parts and independently permuting their elements
preserves supporting parts and endpoint intersection. These
permutations act transitively on vertices and have their ordinary
inverse permutations. It therefore suffices to inspect \(I_0J_0\).
Its neighbors are
\[
 \{I_iJ_j:i,j\in\{1,2\}\}
 \ \amalg\ \{I_0K_k:0\leq k\leq2\}
 \ \amalg\ \{J_0K_k:0\leq k\leq2\}.
\]
The only edges among them are
\[
 \{I_1J_1,I_2J_2\},\qquad
 \{I_1J_2,I_2J_1\},\qquad
 \{I_0K_k,J_0K_k\}\quad(0\leq k\leq2).
\]
This proves the degree and the five-edge neighborhood. For an edge
\(v\sim w\), its common neighbors are the neighbors of \(w\)
inside \(N(v)\), so there is exactly one.

The same endpoint permutations reduce a distinct nonadjacent pair
to one of two cases. Equal supporting parts give
\(I_0J_0,I_0J_1\). Their common neighbors are
\[
 I_1J_2,\ I_2J_2,\ I_0K_0,\ I_0K_1,\ I_0K_2.
\]
Different supporting parts give \(I_0J_0,I_1K_0\). Their common
neighbors are
\[
 I_1J_1,\ I_1J_2,\ I_0K_1,\ I_0K_2,\ J_0K_0.
\]
The two cases exhaust the support and intersection possibilities.
Each displayed list is obtained by testing the three possible
supporting-part pairs, so no additional common neighbor occurs.
\end{proof}

\section{Triads, hexagons, and their completions}

\begin{theorem}[Hexagons, their markings, and the nine-point completions]
\label{cg:thm-hexagons}
Let \(I,J,K\) be disjoint sets of three elements, and let \(S\) be
the set of unordered pairs of elements from different sets among
\(I,J,K\). Thus \(\lvert S\rvert=27\). For \(v\in S\), let
\(p(v)\) be its two-element set of supporting parts. Define a simple
graph \(\Gamma\) on \(S\) by
\[
 v\sim w\quad\Longleftrightarrow\quad
 \begin{cases}
 v\cap w=\varnothing,&p(v)=p(w),\\
 v\cap w\ne\varnothing,&p(v)\ne p(w),
 \end{cases}
 \qquad v\ne w.
\]
A triad is an independent three-element subset. A bitriad is an
unordered pair of disjoint independent three-element subsets such
that each vertex is adjacent to exactly two vertices of the other
subset. A hexagon is an induced subgraph isomorphic to the cycle
\(C_6\); a pinned hexagon is an induced embedding
\(\varphi:C_6\hookrightarrow\Gamma\).

There are exactly \(720\) triads and \(720\) hexagons. The map
from a bitriad to its union is a bijection onto the hexagons, with
inverse their unique unordered bipartition. For every subset \(A\subseteq S\), define
\[
 L(A)=\{v\in S\setminus A: v\not\sim a\text{ for every }a\in A\}.
\]
The maps \(A\mapsto L(A)\) from triads to hexagons and
\(Y\mapsto L(Y)\) from hexagons to triads are mutually inverse.
There are exactly
\[
 \boxed{8640=2^6\,3^3\,5}
\]
pinned hexagons, and exactly
\[
 \boxed{720=2^4\,3^2\,5}
\]
unmarked hexagons or bitriads.

For a triad \(A\), put
\[
 P_2(A)=\{v\in S\setminus A:
       \lvert\{a\in A:v\sim a\}\rvert=2\},\qquad
 X(A)=A\cup P_2(A).
\]
Put \(\Omega(A)=\{v\notin A:|N(v)\cap A|=3\}\). This is an
involution on triads, and the two hexagon maps satisfy
\[
 P_2=L\circ\Omega,\qquad L=P_2\circ\Omega.
\]
The inverse of \(P_2\) is
\[
 J(Y)=\Omega(L(Y))=\{v\notin Y:|N(v)\cap Y|=4\}.
\]
Then \(X(A)\) is the unique induced bitriangle containing \(A\),
where a bitriangle means the graph on a product of two three-element
sets with adjacency when both coordinates differ. There are exactly
\(120\) such nine-vertex induced subgraphs.
\end{theorem}
\sourcecredit{Grothendieck, cote~74, scans~47--54 and~61--66,
gives the partial-section model, the four triad types, and the
triad, hexagon, and bitriangle constructions. Page~67 displays the
two hexagon counts. Here we use the marking of cote~69,
scan~87 \citep{GrothCote69}. Scan~118 of cote~74 treats the
four graph types in Theorem~\ref{thm:trialitarian-incidence-extension-tables}.
The convention of labeling a fixed model extends to the hexagon
as a separate choice.
We give the representative maps, all inverses, and the counting
arguments on the displayed graph. \citep{GrothCote74}.}
\begin{proof}\leavevmode\phantomsection\label{cg:thm-hexagons:proof}
Choose labels \(I_0,I_1,I_2\), \(J_0,J_1,J_2\), and
\(K_0,K_1,K_2\) for the three parts. The notation \(I_iJ_j\), for
example, denotes the unordered pair \(\{I_i,J_j\}\).
The coordinate map from \(I\times J\) onto its component of \(S\)
sends \((I_i,J_j)\) to that pair; its inverse takes the unique
endpoint in each indicated part. Both composites fix both endpoints.
The analogous maps give the three components of \(S\). Under these
maps the source's same-component and different-component adjacency
rules are exactly the two rules in the statement.

Permuting the three parts and independently permuting their three
elements preserves both supporting-part equality and endpoint
intersection. These maps are therefore graph automorphisms. More
explicitly, write the point set as \(\{0,1,2\}\times\{0,1,2\}\),
where the first coordinate specifies the part. For a permutation
\(\pi\) of the parts and permutations \(\sigma_a\) within the parts,
the map is
\[
 h_{\pi,\sigma}(a,u)=(\pi(a),\sigma_a(u)),\qquad
 h_{\pi,\sigma}\{x,y\}=\{h_{\pi,\sigma}x,h_{\pi,\sigma}y\}.
\]
Composition satisfies
\[
 h_{\pi,\sigma}h_{\rho,\tau}
 =h_{\pi\rho,\omega},\qquad
 \omega_a=\sigma_{\rho(a)}\tau_a,
\]
and the inverse has part permutation \(\pi^{-1}\) and within-part
permutation \(\sigma_{\pi^{-1}(a)}^{-1}\). Evaluation on a point
verifies both inverse composites, and hence both inverse composites
on pairs. This is the action used in the reductions that follow.

Every independent triple has one of four types. If its three vertices
belong to one component, the corresponding three pairs must share
one endpoint: two nonadjacent pairs already share an endpoint, and
a third pair meeting both must share that endpoint, since its two
endpoints belong to the same fixed two parts. Such triples are the
three rows and three columns in each of the three components, giving
\(3\cdot6=18\) triples.

If exactly two vertices lie in one component, those two share an
endpoint. There are three choices of component and
\(3\binom32+3\binom32=18\) choices of the unordered pair in it.
Suppose the pair is \(I_0J_0,I_0J_1\). A third vertex in the
\(I,K\)-component must have its \(I\)-endpoint different from
\(I_0\), giving \(2\cdot3=6\) choices. A third vertex in the
\(J,K\)-component must use \(J_2\), giving \(3\) choices.
This gives two types of sizes \(3\cdot18\cdot6=324\) and
\(3\cdot18\cdot3=162\). There is no overcount: the component
containing two vertices is uniquely determined.

If there is one vertex in each component, write them
\(I_iJ_j,J_{j'}K_k,K_{k'}I_{i'}\). Independence says exactly
\(i\ne i'\), \(j\ne j'\), and \(k\ne k'\). There are
\(3^3\cdot2^3=216\) triples. Their components distinguish their
vertices, so this also counts unordered triples without repetition.
The total is
\[
 18+324+162+216=720.
\]
The explicit automorphisms above are transitive within each of these
four types: first send the involved parts to the displayed parts,
then send each used single label or ordered pair of distinct labels
to the prescribed labels. Complete each such bijection with the
remaining unused labels. Its inverse is the displayed inverse of
\(h_{\pi,\sigma}\). Thus the following four representatives exhaust
all triads under verified graph maps:
\[
 \begin{aligned}
 A_1&=\{I_0J_0,I_0J_1,I_0J_2\},\\
 A_2&=\{I_0J_0,I_0J_1,I_1K_0\},\\
 A_3&=\{I_0J_0,I_0J_1,J_2K_0\},\\
 A_4&=\{I_0J_0,I_1K_1,J_1K_0\}.
 \end{aligned}
\]

Here is the complete finite incidence calculation needed for these
representatives. The entry in column \(r\) is the number
\(\nu_r(v)=\lvert\{a\in A_r:v\sim a\}\rvert\). Vertices actually
in \(A_r\) are excluded when forming \(L(A_r)\) or \(P_2(A_r)\).
Every entry follows by testing the two endpoint rules in the statement;
the table includes all \(27\) possibilities.
\[
\begin{array}{c|rrrr}
 v&\nu_1(v)&\nu_2(v)&\nu_3(v)&\nu_4(v)\\
\hline
I_0J_0&0&0&0&0\\
I_0J_1&0&0&0&1\\
I_0J_2&0&0&1&0\\
I_0K_0&3&2&3&3\\
I_0K_1&3&3&2&1\\
I_0K_2&3&3&2&2\\
I_1J_0&2&2&1&1\\
I_1J_1&2&2&1&3\\
I_1J_2&2&3&3&2\\
I_1K_0&0&0&1&1\\
I_1K_1&0&0&0&0\\
I_1K_2&0&0&0&0\\
I_2J_0&2&1&1&0\\
I_2J_1&2&1&1&2\\
I_2J_2&2&2&3&1\\
I_2K_0&0&0&1&2\\
I_2K_1&0&1&0&0\\
I_2K_2&0&1&0&1\\
J_0K_0&1&2&1&1\\
J_0K_1&1&1&2&3\\
J_0K_2&1&1&2&2\\
J_1K_0&1&2&1&0\\
J_1K_1&1&1&2&1\\
J_1K_2&1&1&2&0\\
J_2K_0&1&1&0&0\\
J_2K_1&1&0&0&2\\
J_2K_2&1&0&0&1\\
\end{array}
\]
In each case there are six outside vertices with value zero, nine
with value one, six with value two, and three with value three.
The value-two vertices together with the triad form the following
grids; row and column coordinates run through \(\{0,1,2\}\):
\[
 X(A_1)=
 \begin{pmatrix}
 I_0J_0&I_0J_1&I_0J_2\\
 I_1J_0&I_1J_1&I_1J_2\\
 I_2J_0&I_2J_1&I_2J_2
 \end{pmatrix},\qquad
 X(A_2)=
 \begin{pmatrix}
 I_0J_0&I_0J_1&I_1K_0\\
 I_1J_0&I_1J_1&I_0K_0\\
 J_1K_0&J_0K_0&I_2J_2
 \end{pmatrix},
\]
\[
 X(A_3)=
 \begin{pmatrix}
 I_0J_0&I_0J_1&J_2K_0\\
 J_1K_2&J_0K_2&I_0K_1\\
 J_1K_1&J_0K_1&I_0K_2
 \end{pmatrix},\qquad
 X(A_4)=
 \begin{pmatrix}
 I_0J_0&J_1K_0&I_1K_1\\
 J_2K_1&I_0K_2&I_2J_1\\
 I_2K_0&I_1J_2&J_0K_2
 \end{pmatrix}.
\]
Each displayed map from the nine grid positions to vertices is
bijective because its entries are distinct. Its inverse takes a
listed vertex to its unique row and column. For each of the four
maps, substitution in the endpoint rule gives the same adjacency
matrix in row-major order:
\[
 \begin{pmatrix}
 0&0&0&0&1&1&0&1&1\\
 0&0&0&1&0&1&1&0&1\\
 0&0&0&1&1&0&1&1&0\\
 0&1&1&0&0&0&0&1&1\\
 1&0&1&0&0&0&1&0&1\\
 1&1&0&0&0&0&1&1&0\\
 0&1&1&0&1&1&0&0&0\\
 1&0&1&1&0&1&0&0&0\\
 1&1&0&1&1&0&0&0&0
 \end{pmatrix}.
\]
Its entries are precisely \(1\) when both position coordinates
differ. These displayed bijections and inverses are consequently
graph isomorphisms onto the four bitriangles. The first row in each
is \(A_r\), and the other two rows form \(P_2(A_r)\).

The induced graph on those two other rows is a six-cycle: it is
the graph between two triples in which exactly the three same-column
pairs are missing. Its only independent triples are its two
bipartition classes. For an explicit verification of this last
assertion, an independent triple using vertices from both rows
would have to contain two vertices in one row. A vertex in the
other row is nonadjacent to only one of those two, which is
impossible. Thus an independent triple is one entire row.
Each of these two triples forms a bitriad with \(A_r\), because its
same-column pairing is exactly the missing-edge matching.
No other triad can form a bitriad with \(A_r\), since each of its
vertices would have to belong to \(P_2(A_r)\).

The verified automorphism action transports this conclusion to
every triad. Hence each of the \(720\) triads has exactly two
partners forming a bitriad. A pair of triads forming a bitriad has the graph
\(K_{3,3}\) with one perfect matching deleted. Starting at either
side and following its two available neighbors shows that this
is a connected cycle of length six. Conversely a six-cycle has
a unique unordered bipartition: fixing a vertex, successive
neighbors must alternate colors around the connected cycle.
Each class has size three, and each vertex has exactly one
nonneighbor in the opposite class. The union and bipartition
constructions therefore have both identity composites. Each
hexagon is counted twice by a triad and its chosen partner,
and so there are \(720\cdot2/2=720\) hexagons.

We now identify the two hexagon maps and prove their inverses. Put
\[
 \Omega(A)=\{v\notin A:|N(v)\cap A|=3\}.
\]
The incidence table proves that this set has three elements. Two
of its elements cannot be adjacent: they would have the three
elements of \(A\) as common neighbors, whereas an adjacent pair
has exactly one common neighbor by Lemma~\ref{cg:lem-local-geometry}.
Thus \(\Omega(A)\) is a triad. Every element of \(A\) is adjacent
to all three elements of \(\Omega(A)\), so
\(A\subseteq\Omega(\Omega(A))\). Both sides have cardinality
three, proving
\[
 \Omega^2(A)=A.
\]
For the four displayed representatives its values are, respectively,
\[
\begin{split}
 &\{I_0K_0,I_0K_1,I_0K_2\},\qquad
 \{I_0K_1,I_0K_2,I_1J_2\},\\
 &\{I_0K_0,I_1J_2,I_2J_2\},\qquad
 \{I_0K_0,I_1J_1,J_0K_1\}.
\end{split}
\]
These lists also fix the coordinate convention for the opposition map.

A vertex \(v\in P_2(A)\) cannot be adjacent to an element
\(b\in\Omega(A)\). Its two neighbors \(a_1,a_2\in A\) would
give the two edges \(a_1b,a_2b\) inside \(N(v)\), contradicting
the five disjoint edges in that neighborhood. Thus
\(P_2(A)\subseteq L(\Omega(A))\). Each side has six elements by
the table, and consequently
\[
 P_2(A)=L(\Omega(A)),\qquad L(A)=P_2(\Omega(A)).
\]
In particular \(L(A)\) is a hexagon.

Write \(H=P_2(A)\), the last two rows of its displayed bitriangle.
Every element of \(A\) has four neighbors in \(H\). An edge of
\(H\) has its two endpoints in different columns, so its unique
common neighbor is the element of \(A\) in the remaining column.
An outside vertex with at least four neighbors in \(H\) must be
adjacent to the endpoints of an edge of \(H\): an independent
subset of a six-cycle has at most three elements. It must therefore
be that edge's unique common neighbor in \(A\). This proves the
exact recovery formula
\[
 J(H):=\{v\notin H:|N(v)\cap H|=4\}=A.
\]
It also proves that an outside vertex has at most four neighbors
in \(H\). The map \(P_2\) is injective by this formula. Its domain
and codomain each have cardinality \(720\), so it is a bijection
onto all hexagons, with inverse \(J\).

For completeness we prove the common-nonneighbor inverse by incidence
counts. Let \(n_r\) count vertices outside \(H\) having exactly
\(r\) neighbors in \(H\). The preceding argument gives \(n_4=3\)
and \(n_r=0\) for \(r>4\), while
\(\Omega(A)\subseteq L(H)\) gives \(n_0\geq3\). There are
twenty-one outside vertices, and the number of edges from \(H\)
to its complement is \(6\cdot10-2\cdot6=48\). To count a
pair of vertices of \(H\) and a common neighbor outside \(H\),
there are six adjacent pairs with one common neighbor, six pairs
at cyclic distance two with five common neighbors of which one
is in \(H\), and three opposite pairs with five common neighbors
of which none is in \(H\). Hence
\[
 \sum_{r=0}^4 n_r=21,\qquad
 \sum_{r=0}^4 r n_r=48,\qquad
 \sum_{r=0}^4\binom r2 n_r=6+6\cdot4+3\cdot5=45.
\]
After inserting \(n_4=3\), these equations give
\[
 n_0=9-n_3,\qquad n_1=3n_3-18,\qquad n_2=27-3n_3.
\]
The inequalities \(n_1\geq0\) and \(n_0\geq3\) force
\(n_3=6\). Thus
\[
 (n_0,n_1,n_2,n_3,n_4)=(3,0,9,6,3),\qquad
 L(P_2(A))=\Omega(A).
\]
Together with \(\Omega^2=\mathrm{id}\), the displayed formulas
prove both composites of the common-nonneighbor map:
\[
 L(L(A))=L(P_2(\Omega(A)))=A,
\]
and, writing an arbitrary hexagon uniquely as \(H=P_2(A)\),
\[
 L(L(H))=L(\Omega(A))=P_2(A)=H.
\]
They also identify the other inverse without changing its domain:
\[
 J(H)=\Omega(L(H)),\qquad
 J(P_2(A))=A,\qquad P_2(J(H))=H.
\]

The proof of uniqueness of the nine-point completion is also
explicit. In a bitriangle, an independent triple is one row or
one column: two nonadjacent vertices share one coordinate, and
a third nonadjacent to both must share that same coordinate.
Every one of the six remaining vertices has exactly two neighbors
in that triple. Therefore any induced bitriangle containing a
triad \(A\) lies in \(A\cup P_2(A)\). The latter set has nine
vertices and has already been proved to be a bitriangle, so the
two sets agree. Each bitriangle has exactly six independent
triples, its three rows and three columns. The maps
\(A\mapsto X(A)\) and \(X\mapsto\{\text{the six triads in }X\}\)
give fibers of size six and show that the number of bitriangles
is \(720/6=120\). Each of the fiber elements is recovered as its
original three-element subset, so no additional quotient of
labeled or oriented structures is being used.

Finally write the fixed cycle as \(C_6=\mathbb Z/6\mathbb Z\),
with adjacency at difference \(\pm1\). Its automorphisms are
exactly
\[
 d_{a,\epsilon}(j)=a+\epsilon j,
 \qquad a\in\mathbb Z/6\mathbb Z,\quad\epsilon\in\{1,-1\}.
\]
The image of \(0\) determines \(a\); the image of its neighbor
\(1\) determines \(\epsilon\); after that, at each step the next
vertex is the unique neighbor other than the preceding vertex.
Thus these are all automorphisms, with no repetitions. Their
composition is
\(d_{a,\epsilon}d_{b,\delta}=d_{a+\epsilon b,\epsilon\delta}\),
and their inverse is \(d_{-\epsilon a,\epsilon}\); substitution
verifies both composites.
For a hexagon \(Y\), choose any isomorphism \(\varphi:C_6\to Y\).
The map \(d\mapsto\varphi d\) from \(\operatorname{Aut}(C_6)\)
onto the embeddings with image \(Y\) has inverse
\(\psi\mapsto\varphi^{-1}\psi\), with both identity composites.
Thus each of the \(720\) hexagons has exactly \(12\) markings,
giving \(8640\). The arithmetic factorizations follow from
\(64\cdot27\cdot5=8640\) and \(16\cdot9\cdot5=720\).
Compare \citep[reading K74-01]{IVSA04Marks}.
The two products on scan~67 give \(17280\) and \(960\).
The first allows a further binary mark. Its meaning there is
uncertain, as explained in the
\hyperref[hexagon:pinning]{comparison with the pointed, oriented cycle}.
\end{proof}

\paragraph{The inverse predicate on source page~65.}
The opening inverse description on scan~65 uses the condition
of having at least one neighbor in the hexagon, before asserting a
four-neighbor count. The displayed incidence count proves that the
correct inverse predicate is exactly four neighbors. It also supplies
a concrete test of the literal wording. Take
\[
 A=\{I_0J_0,I_0J_1,I_0J_2\},\qquad
 H=P_2(A)=\{I_iJ_j:i=1,2, 0\leq j\leq2\}.
\]
The outside vertex \(J_0K_0\) has exactly the two neighbors
\(I_1J_0,I_2J_0\) in \(H\), and is absent from \(A\).
The predicate ``at least one'' selects \(9+6+3=18\) outside
vertices; the predicate ``exactly four'' selects precisely the
three vertices of \(A\). The relation between the two hexagon
maps printed later on the same source page is exactly the proved
identity \(P_2=L\circ\Omega\).

\section{The triangle-generated bitriangle subgroup}

\begin{theorem}[The triangle-generated bitriangle subgroup]
\label{cg:thm-bitriangle-group}
Let \(B\) be the graph on \(\mathbb F_3^2\) with
\[
 (x,y)\sim(x',y')\quad\Longleftrightarrow\quad
 x\ne x'\text{ and }y\ne y'.
\]
For a triangle \(t\), define \(\sigma_t\) to fix its three points
and, for each point \(a\in t\), exchange the two exterior points
whose unique neighbor in \(t\) is \(a\). Let
\(G=\operatorname{Aut}(B)\) and
\(G^{\circ}=\langle\sigma_t:t\text{ a triangle}\rangle\).
These exchanges are well-defined graph automorphisms and
\[
 G^{\circ}\simeq\mathfrak S_3\times\mathfrak S_3,
 \qquad\lvert G^{\circ}\rvert=36,
 \qquad[G:G^{\circ}]=2,\qquad\lvert G\rvert=72.
\]
The following exact coordinate transport identifies the stated
embedded subgroup. Let \(R\) be the graph on \(\mathbb F_3^2\)
in which distinct points are adjacent when one coordinate agrees.
Then
\[
 T(x,y)=(x+y,x-y),\qquad T^{-1}(u,v)=(2u+2v,2u-2v)
\]
is a graph isomorphism from \(B\) to \(R\), and conjugation by
\(T\) sends \(G^{\circ}\) to all maps
\((u,v)\mapsto(p(u),q(v))\), with
\(p,q\in\mathfrak S(\mathbb F_3)\).

Moreover \(\iota(x,y)=(-x,y)\) is an involutive graph
automorphism of \(B\), outside \(G^{\circ}\), whose fixed set is
the independent triple \(\{0\}\times\mathbb F_3\). In particular
it is not any triangle involution \(\sigma_t\), despite having
exactly three fixed points. The group \(G^{\circ}\) cannot be
isomorphic to \(\mathfrak S_3\times\mathfrak S_5\).
\end{theorem}
\sourcecredit{Grothendieck defines the triangle involutions on cote~74,
scan~107 and records the exceptional bitriangle subgroup on
scan~108. On scan~116 the second subscript has been read
as \(5\) \citep[K74-03]{IVSA04Marks}. The alternative \(3\)
is recorded in \citep[K74-06, scan~116]{IVK74Orbits}.
The proof settles the group independently of the reading. The
product coordinates come from pages~49 and~52. We specify the exact
embedded subgroup by conjugation and give both inverse maps. \citep{GrothCote74}.}
\begin{proof}\leavevmode\phantomsection\label{cg:thm-bitriangle-group:proof}
All coordinate arithmetic in this proof is in \(\mathbb F_3\).
The matrix of \(T\) squares to \(2I\), and \(2\cdot2=1\),
so both \(T(2T)\) and \((2T)T\) are the identity.
For a difference \((a,b)\) with both coordinates nonzero,
\(b=a\) or \(b=-a\), because the only nonzero field elements
are \(1,-1\). Exactly one of \(a+b,a-b\) is then zero.
Conversely, if a nonzero difference \((u,v)\) has exactly one
zero coordinate, \(T^{-1}(u,v)\) has both coordinates nonzero.
This proves adjacency preservation in both directions. For any
three-element source factors, first choose explicit bijections
to \(\mathbb F_3\) and use their product before \(T\); the inverse
uses the inverse bijections after \(2T\). Both composites follow
coordinate by coordinate. Thus the product description in the
source is transported by an actual isomorphism.

The graph \(R\) is connected to the product graph of
Theorem~\ref{cl:thm-bitriangle} by the coordinate map
\(\jmath_R(u,v)=(u,v)\), with the identical coordinate
inverse. Both adjacency rules say that one coordinate agrees
at distinct points, so these are graph maps in both directions.
That theorem and its proof classify all triangles as the three
rows and the three columns, recover their unordered partition
from disjointness, and recover every vertex as the unique
intersection of a row and a column. Transport by \(\jmath_R\)
therefore shows that an automorphism of \(R\) either preserves
these two families or exchanges them. We give the resulting
formulas to locate the triangle-generated subgroup under \(T\).

An automorphism preserving both families induces permutations
\(p\) of the rows and \(q\) of the columns. Their unique
intersection point shows that its action is exactly
\((u,v)\mapsto(p(u),q(v))\). An automorphism interchanging the
families has exactly the form
\((u,v)\mapsto(p(v),q(u))\). Conversely all these maps and their
inverses preserve adjacency. Write them as
\[
 \Phi(p,q,0)(u,v)=(p(u),q(v)),\qquad
 \Phi(p,q,1)(u,v)=(p(v),q(u)).
\]
Extraction of the two family permutations and the family-swap
indicator is an inverse to \(\Phi\): the intersection argument
recovers every vertex image, and applying it to a displayed
\(\Phi\) recovers \(p,q\) and the indicator. Thus both composites
are the identity. Composition is explicitly
\[
 \Phi(p,q,\epsilon)\Phi(r,s,\delta)=
 \begin{cases}
 \Phi(pr,qs,\epsilon+\delta),&\epsilon=0,\\
 \Phi(ps,qr,\epsilon+\delta),&\epsilon=1,
 \end{cases}
\]
where indicators are added modulo two. The inverse is
\(\Phi(p^{-1},q^{-1},0)\) in the first case and
\(\Phi(q^{-1},p^{-1},1)\) in the second. Substitution in the
composition formula verifies each inverse in both orders.
This proves the full group description and
\(\lvert\operatorname{Aut}(R)\rvert=6\cdot6\cdot2=72\).

Conjugation \(g\mapsto TgT^{-1}\) is a homomorphism from
\(\operatorname{Aut}(B)\) to \(\operatorname{Aut}(R)\), since
the middle \(T^{-1}T\) cancels in a product. Its inverse is
\(h\mapsto T^{-1}hT\), and both composites cancel in the same
way. It transports triangles, their unique exterior neighbors
and their two-point fibers, so it transports the source's
definition of \(\sigma_t\) exactly.

For the row \(t=\{r\}\times\mathbb F_3\) of \(R\), an exterior
point \((u,v)\), with \(u\ne r\), has the unique neighbor
\((r,v)\) in the row. The two exterior points in that fiber
have the two row coordinates other than \(r\), and they are
adjacent to each other. The prescribed involution is therefore
\[
 (u,v)\longmapsto(\tau_r(u),v),
\]
where \(\tau_r\) is the transposition fixing \(r\). For a column
it is analogously \((u,v)\mapsto(u,\tau_r(v))\).
These maps are automorphisms, are involutions, and have exactly
the given triangle as fixed set. The three possible \(\tau_r\)
are all transpositions of a three-element set. They generate its
whole symmetric group: the identity and the three transpositions
are present, and the two three-cycles are products of two
different transpositions. The row involutions and column
involutions therefore generate exactly all
\(\Phi(p,q,0)\).

The required isomorphism is now completely specified:
\[
 G^{\circ}\longrightarrow\mathfrak S_3\times\mathfrak S_3,
 \qquad g\longmapsto(p,q)\text{ extracted from }TgT^{-1};
\]
its inverse is
\[
 (p,q)\longmapsto T^{-1}\Phi(p,q,0)T.
\]
The preceding extraction and conjugacy computations prove both
identity composites and the homomorphism law. The family-swap
indicator gives a surjective homomorphism from the full group
to \(\mathbb Z/2\mathbb Z\), with this subgroup as kernel;
\(\Phi(\mathrm{id},\mathrm{id},1)\) supplies a section.
Thus the subgroup has order \(36\) and index two.

For the additional finite control, \(\iota(x,y)=(-x,y)\)
preserves the two coordinate inequalities defining \(B\) and
has square the identity. Its fixed points satisfy \(2x=0\),
hence \(x=0\), with arbitrary \(y\). They are pairwise
nonadjacent because their first coordinate agrees. The fixed set of every \(\sigma_t\) has just been proved to be
its triangle \(t\), so \(\iota\) is not any such involution.
The exact transported action is
\[
 T\iota T^{-1}(u,v)=(-v,-u),
\]
which swaps the row and column families and is therefore
outside the indicated kernel. This computes its position in the full group. Finally
\(\lvert\mathfrak S_3\times\mathfrak S_5\rvert=6\cdot120=720\),
whereas the proved subgroup has order \(36\). A group
isomorphism is a bijection of underlying finite sets, so such
an isomorphism is impossible.
\end{proof}

\paragraph{The involution claim on source page~107.}
Proposition~b on scan~107 describes the triangle involutions
as all involutive automorphisms having exactly three fixed points.
The map \(\iota(x,y)=(-x,y)\) in the preceding theorem tests that
assertion in the bitriangle model. Its fixed set is precisely
\(\{0\}\times\mathbb F_3\), an independent triple, whereas each
triangle involution has its triangle as fixed set. The exact
transport
\[
 T\iota T^{-1}(u,v)=(-v,-u)
\]
places it in the family-exchanging coset, outside the triangle-generated
subgroup. These calculations give the counterexample to the stated
three-fixed-point characterization.

\section{Three models and the markings of bitriangles}

\begin{proposition}[Bitriangle images and markings]
\label{cg:prop-bitriangle-counts}
Let \(B\) be the bitriangle of Theorem~\ref{cg:thm-bitriangle-group}.
For a six-element set \(U\), let \(K(U)\) have the two-element
subsets of \(U\) as vertices, with adjacency exactly when the
subsets are disjoint. Set
\[
 T_0=B,\qquad T_1=K(U),\qquad T_2=\Gamma,\qquad
 (c_0,c_1,c_2)=(1,2,4).
\]
If \(b_\gamma\) counts induced images of \(B\) in \(T_\gamma\),
and \(b'_\gamma\) counts embeddings of the fixed graph \(B\), then
\[
 b_\gamma=\frac{b'_\gamma}{72}
 =\frac{c_\gamma^2(c_\gamma+1)(2c_\gamma+1)}6,\qquad
 b'_\gamma=12c_\gamma^2(c_\gamma+1)(2c_\gamma+1)
 \quad(\gamma=0,1,2).
\]
The two lists of counts are respectively
\[
 (b_0,b_1,b_2)=(1,10,120),\qquad
 (b'_0,b'_1,b'_2)=(72,720,8640).
\]
For \(K(U)\), the bijection from unordered partitions
\(U=P\amalg Q\), with \(|P|=|Q|=3\), to bitriangle images
is the set of cross pairs \(\{\{p,q\}:p\in P,q\in Q\}\).
Its inverse recovers the bipartition of that connected graph on \(U\).
\end{proposition}
\sourcecredit{Grothendieck, cote~74, scan~60 gives the
two-subset model and the \(3+3\) partition construction. Page~118
describes markings and their automorphism-group fibers. The three
parameters appear on page~124; the formulas under comparison are
on pages~116 and~120. \citep{GrothCote74}.}
\begin{proof}\leavevmode\phantomsection
\label{cg:prop-bitriangle-counts:proof}
Theorem~\ref{cg:thm-bitriangle-group} proves that
\(|\operatorname{Aut}(B)|=72\), including its maps and their
inverses. For a fixed image \(X\) and an isomorphism
\(\varphi:B\to X\), the fiber of the map forgetting the marking
is parametrized by
\[
 g\longmapsto\varphi g,\qquad
 \psi\longmapsto\varphi^{-1}\psi.
\]
The composites are the identity because
\(\varphi^{-1}\varphi=\mathrm{id}_B\) and
\(\varphi\varphi^{-1}=\mathrm{id}_X\). Each fiber therefore has
seventy-two elements. There is one nine-vertex image in \(B\) itself.

An independent triple in \(K(U)\) consists of three pairwise
intersecting distinct two-subsets. Choose its first two as
\(\{a,x\},\{a,y\}\), where \(a,x,y\) are distinct. A third
pair containing \(a\) gives a three-edge star. A third pair
avoiding \(a\) must equal \(\{x,y\}\), giving the three edges
of a triangle on \(\{a,x,y\}\). These exhaust the possibilities.

Take an independent row \(A\) in an induced bitriangle in \(K(U)\).
All six other vertices of that bitriangle have exactly two neighbors
in \(A\). If \(A\) is the three-edge triangle on \(\{a,x,y\}\),
a pair outside \(A\) contained in the complementary three points
has three neighbors in \(A\), and a pair meeting \(\{a,x,y\}\)
in one point has one. There is no two-neighbor vertex. Thus \(A\)
must be a star, which we write
\[
 A=\{\{a,x\},\{a,y\},\{a,z\}\},\qquad
 U=\{a,x,y,z,e,f\}.
\]
A pair containing \(a\) has no neighbors in \(A\). A pair on two
of \(x,y,z\) has one, and \(\{e,f\}\) has three. Precisely the
six pairs \(\{t,u\}\), with \(t\in\{x,y,z\}\) and
\(u\in\{e,f\}\), have two. Hence the image is exactly the cross
pairs for
\[
 U=\{a,e,f\}\amalg\{x,y,z\}.
\]
Conversely, any partition \(U=P\amalg Q\) into triples gives a
bitriangle by
\[
 P\times Q\longrightarrow K(U),\qquad (p,q)\longmapsto\{p,q\}.
\]
The inverse reads the unique endpoint in \(P\) and the unique
endpoint in \(Q\); disjointness of image pairs is precisely
inequality of both coordinates. Regard the image pairs as edges
of a graph on \(U\). That graph is \(K_{3,3}\), which is connected.
Its bipartition is recovered up to interchange by choosing a
starting vertex and propagating alternating classes along edges.
Therefore taking cross pairs and recovering the unordered
bipartition are inverse in both orders. There are
\(\binom63/2=10\) partitions.

For \(\Gamma\), Theorem~\ref{cg:thm-hexagons} proves that the
completion \(A\mapsto A\cup P_2(A)\) has fibers consisting of
the six independent triples in its image. The count is
\(720/6=120\). Multiplication by the marking-fiber size gives
\(72,720,8640\). Substitution of \(c=1,2,4\) into the displayed
polynomials gives exactly these three lists, proving every asserted
formula on its stated domain.
\end{proof}

\paragraph{The two formulas on source page~120.}
Compare \citep[K74-04 and R74-09]{IVSA04Marks} and
\citep[K74-06, S1]{IVK74Orbits}.
The upper, marked expression on scan~120 is
\(12c^2(1+c)(1+2c)\). The lower, unmarked expression omits the
prime in its division by \(72\) and includes the additional factor
\(c-1\). The proved forgetting-marking map gives precisely
\(b=b'/72\). The additional factor gives \(0,10,360\) at
\(c=1,2,4\), whereas the explicit images above give \(1,10,120\).
The formula on scan~116 already agrees with
\(c^2(1+c)(1+2c)/6\). The cubic entry in the lower table on
scan~120 is \(120=2^3\cdot3\cdot5\).
For the overwritten entries of the summary on scan~121, see
\hyperref[sf:trialitarian-incidence-table-repairs]{the numerical comparison}.

\section{An exact transport to the six-index symbol graph}

Let \(U=\{1,2,3,4,5,6\}\). We write \(\Delta(U)\), or simply
\(\Delta\), for the graph with vertices
\[
 \{a_i,b_i:i\in U\}\amalg
 \{c_{ij}:\{i,j\}\subset U,\ i\ne j\},\qquad c_{ij}=c_{ji}.
\]
Its complete adjacency table for distinct vertices is
\[
\begin{array}{c|c}
 \text{pair}&\text{adjacency condition}\\ \hline
 a_i,a_j\ \text{or}\ b_i,b_j&\text{never}\\
 a_i,b_j&i\ne j\\
 a_i,c_{jk}\ \text{or}\ b_i,c_{jk}&i\in\{j,k\}\\
 c_{ij},c_{kl}&\{i,j\}\cap\{k,l\}=\varnothing .
\end{array}
\]
The same definition makes sense for any six-element index set,
without choosing an order.

\begin{lemma}[The two twenty-seven-vertex models]
\label{cg:lem-cubic-model-map}
For \(j,k\in\{0,1,2\}\), define
\[
\begin{aligned}
 \Phi(a_{j+1})&=I_0J_j,&
 \Phi(b_{j+1})&=I_1J_j,\\
 \Phi(a_{j+4})&=I_1K_j,&
 \Phi(b_{j+4})&=I_0K_j,\\
 \Phi(c_{j+1,k+4})&=J_jK_k.
\end{aligned}
\]
For \(\{p,q,r\}=\{1,2,3\}\) and
\(\{p',q',r'\}=\{4,5,6\}\), put
\[
 \Phi(c_{pq})=I_2J_{r-1},\qquad
 \Phi(c_{p'q'})=I_2K_{r'-4}.
\]
Then \(\Phi:\Delta\to\Gamma\) is a graph isomorphism. Its
inverse reads the supporting parts, the \(I\)-label when
present, and the complementary indices in the displayed table.
It induces the group isomorphism
\[
 g\longmapsto\Phi g\Phi^{-1},\qquad
 h\longmapsto\Phi^{-1}h\Phi
\]
between the automorphism groups.
\end{lemma}
\sourcecredit{Grothendieck's partial-section incidence rule is on
cote~74, scans~52--53. The following explicit map connects
it to the \(a_i,b_i,c_{ij}\) incidence notation used in the classical
twenty-seven-line configuration. Its relation to the nine-line
arrays of Elsenhans--Jahnel is proved below. \citep{GrothCote74}.}
\begin{proof}\leavevmode\phantomsection
\label{cg:lem-cubic-model-map:proof}
The four lists of \(a\)- and \(b\)-images exhaust the vertices
with \(I\)-label zero or one in the \(I,J\) and \(I,K\)
components. The two complementary-index lists exhaust their
vertices with \(I\)-label two. The mixed \(c\)'s exhaust the
\(J,K\) component. These are disjoint cases, each with a unique
displayed preimage. Thus the stated inverse has both identity
composites.

Partition \(U\) into its two displayed halves. Two \(a\)'s in
one half share their \(I\)-endpoint in a single component; in
opposite halves they lie in different components with no common
endpoint. Both cases give nonadjacency. The same argument applies
to two \(b\)'s. An \(a,b\) pair in one half has different
\(I\)-labels in the same component, so it is adjacent exactly
when its other labels differ. An \(a,b\) pair in opposite
halves shares its \(I\)-endpoint in different components and
is always adjacent. These are exactly the cases \(i\ne j\).

For an \(a\) or \(b\) and a within-half \(c\) in the same
half, their \(I\)-labels differ in one component. Their other
labels differ exactly when the \(a\)- or \(b\)-index belongs
to the \(c\)-pair. In the opposite half the two images are
in different components with no common endpoint. For a mixed
\(c\), the only possible common endpoint is the prescribed
\(J\)- or \(K\)-endpoint. Its equality is again exactly membership
of the index in the pair.

Two within-half \(c\)'s in the same half have intersecting
index pairs and images sharing \(I_2\) in one component; they
are nonadjacent. In opposite halves their index pairs are
disjoint and their images share \(I_2\) in different components;
they are adjacent. For a within-half and a mixed pair, disjoint
index pairs mean that the mixed index is the complementary
index in that half. This is precisely equality of their possible
common \(J\)- or \(K\)-endpoint. Finally two mixed \(c\)'s are
in the \(J,K\) component, where disjoint endpoints mean disjoint
index pairs. This checks every entry of the adjacency table in
both directions.

Conjugation respects composition by cancellation of
\(\Phi^{-1}\Phi\). Its proposed inverse cancels
\(\Phi\Phi^{-1}\), proving both composites and the group law.
\end{proof}

\section{The classical nine-line arrays}

We compare the preceding bitriangles with the classical
nine-line configurations by explicit maps. Elsenhans--Jahnel
give the two families of tritangent triples in Fact~2.6 and
Notation~2.7, use the same coordinates in Proposition~2.8, and
list the three forms below in the proof of Fact~2.9. Their
rows and columns represent the two conjugate triads of
tritangent planes. The following comparison specifies both the
vertex map and its inverse.

\begin{proposition}[Nine-line arrays and the two triangle partitions]
\label{cg:prop-classical-nine-line}
In the symbol graph \(\Delta\), the following arrays give all
one hundred and twenty induced bitriangle images:
\[
\begin{pmatrix}
 a_i&b_j&c_{ij}\\
 b_k&c_{jk}&a_j\\
 c_{ik}&a_k&b_i
\end{pmatrix},\qquad
\begin{pmatrix}
 c_{il}&c_{jm}&c_{kn}\\
 c_{jn}&c_{kl}&c_{im}\\
 c_{km}&c_{in}&c_{jl}
\end{pmatrix},\qquad
\begin{pmatrix}
 a_i&b_j&c_{ij}\\
 b_k&a_l&c_{kl}\\
 c_{ik}&c_{jl}&c_{mn}
\end{pmatrix}.
\]
The first array uses three distinct indices \(i,j,k\). In the
second and third arrays, \(i,j,k,l,m,n\) are the six distinct
indices. The numbers of distinct images in the three families
are \(20,10,90\).

Let \(h:\mathbb F_3^2\to\Delta\) take a position in one of these
arrays to its entry, with the position graph \(R\) of
Theorem~\ref{cg:thm-bitriangle-group}. Then
\[
 f=\Phi h T:B\longrightarrow\Gamma,\qquad
 f^{-1}=T^{-1}h^{-1}\Phi^{-1}
\]
are inverse graph maps between \(B\) and its image, where
\[
 T(x,y)=(x+y,x-y),\qquad
 T^{-1}(u,v)=(2u+2v,2u-2v).
\]
The six triangles in each image have exactly two partitions
of its nine vertices into triangles. They are the rows and
columns of the array, and each triangle in either family
meets every triangle in the other in one vertex. Sending the
image to this unordered pair of families has inverse taking
their union. Under the displayed maps these are precisely the
two conjugate triads in the classical arrays.
\end{proposition}
\sourcecredit{Andreas-Stephan Elsenhans and J\"org Jahnel,
\emph{Cubic surfaces with a Galois invariant pair of Steiner
trihedra}, author manuscript,
\url{https://wwwuser.gwdguser.de/~jjahnel/Arbeiten/trie7c.pdf},
Section~2: Definitions~2.3 and Fact~2.6 with its proof on
scans~2--3, Notation~2.7 and Proposition~2.8 with its
proof on pages~3--4, and the proof of Fact~2.9 on page~5.
The three displayed array forms and their counts are given
there. The maps below connect them to the partial-section
model and supply the full invertible incidence comparison. \citep{ElsenhansJahnel2011Steiner}.}
\begin{proof}\leavevmode\phantomsection
\label{cg:prop-classical-nine-line:proof}
We first make the incidence convention precise. In the free lattice
with basis \(h_0,e_1,\ldots,e_6\), put
\[
 h_0^2=1,\quad e_i^2=-1,\quad h_0e_i=0,\quad
 e_ie_j=0\ (i\ne j),
\]
and represent the symbols by
\[
 a_i=e_i,\qquad
 b_i=2h_0-\sum_{k\ne i}e_k,\qquad
 c_{ij}=h_0-e_i-e_j.
\]
The coefficient of \(h_0\) separates these three types. For a
class of coefficient zero, its positive \(e\)-coefficient
recovers \(i\); for coefficient one, its two negative
\(e\)-coefficients recover \(\{i,j\}\); for coefficient two,
its unique zero \(e\)-coefficient recovers \(i\). These are
inverse maps between the twenty-seven classes and symbols.
For distinct symbols the products are
\[
\begin{aligned}
 a_i a_j&=b_i b_j=0,&
 a_i b_j&=\begin{cases}0&i=j,\\1&i\ne j,\end{cases}\\
 a_i c_{jk}&=b_i c_{jk}=\mathbf1_{i\in\{j,k\}},&
 c_{ij}c_{kl}&=1-|\{i,j\}\cap\{k,l\}|.
\end{aligned}
\]
Thus product one is exactly adjacency in \(\Delta\). The
tritangent triples used in the arrays also have the same
explicit class: every graph triangle is either
\(\{a_i,b_j,c_{ij}\}\) with \(i\ne j\), or
\(\{c_{ij},c_{kl},c_{mn}\}\) for a partition into three
pairs, and its sum is
\[
 H=3h_0-\sum_{i=1}^6e_i.
\]
To see that this is the complete triangle list, a triangle
contains at most one \(a\) and one \(b\). Two \(c\)'s meeting
a fixed \(a_i\) or \(b_i\) both contain \(i\) and cannot be
adjacent. Hence a triangle containing an \(a\) or \(b\)
has the first displayed form; a triangle containing only
\(c\)'s is a partition into three disjoint pairs. There are
\(6\cdot5+15=45\) such triples. This calculation fixes the
incidence and triple conventions of the Schläfli symbols
used in the comparison.

We next check the array maps. In the first array, a vertex
\(a_s\) meets the two \(b\)'s with different indices and
the two \(c\)'s containing \(s\). A \(b_s\) has the
corresponding four neighbors. A \(c_{st}\) meets exactly
\(a_s,a_t,b_s,b_t\), since the three \(c\)-pairs in this
array all intersect. Reading their displayed positions
shows in every case the other two positions of its row
and the other two of its column, and no others. Thus this
array has the adjacency rule of \(R\).

For the second array, write
\((p_0,p_1,p_2)=(i,j,k)\) and
\((q_0,q_1,q_2)=(l,m,n)\). Its position formula is
\[
 h(r,s)=c_{p_{r+s},q_{s-r}}
 \qquad(r,s\in\mathbb F_3).
\]
The inverse sends \(c_{p_x,q_y}\) to
\[
 (r,s)=(2(x-y),2(x+y)).
\]
The products and sums are in \(\mathbb F_3\); substitution
gives both identity composites. Adjacency of two cross
pairs means that both of their \(p\)- and \(q\)-indices
differ. The coordinate transformation
\((r,s)\mapsto(r+s,s-r)\) takes a nonzero difference with
one zero coordinate to a difference with both coordinates
nonzero, and its displayed inverse reverses this property.
This proves the rule of \(R\) for the second array.

In the third array, each \(a\) or \(b\) has the two
opposite-letter vertices and the two incident cross-pairs
as its neighbors. These are precisely its row and column
neighbors. A cross-pair \(c_{st}\), with
\(s\in\{i,l\}\) and \(t\in\{j,k\}\), meets the two
letter vertices \(a_s,b_t\), the cross-pair on the other
two indices, and \(c_{mn}\). The vertex \(c_{mn}\)
meets all four cross-pairs and no letter vertex. Their
positions give exactly the other four positions in the
same row or column. These cases exhaust all nine entries.
Each array has distinct entries, so taking the unique
position of a listed entry is an inverse to its array map.

For the first family, its image determines the three
\(a\)-indices, and every three-element subset occurs.
There are \(\binom63=20\) images. For the second,
the image is all cross-pairs of a \(3+3\) partition;
the inverse and count \(10\) were proved in
Proposition~\ref{cg:prop-bitriangle-counts}. For the third,
the two \(a\)-indices and two \(b\)-indices are disjoint;
they recover the ordered pair of two-element sets
\((\{i,l\},\{j,k\})\), and the remaining pair recovers
\(\{m,n\}\). Conversely these data give exactly the
displayed image. Its count is
\(\binom62\binom42=90\). The three families have,
respectively, \(3,0,2\) vertices of type \(a\), so their
images are disjoint. They give \(20+10+90=120\)
bitriangle images. Lemma~\ref{cg:lem-cubic-model-map}
and Theorem~\ref{cg:thm-hexagons} prove that there are
exactly \(120\) such images in total, so the list is exhaustive.

Theorem~\ref{cg:thm-bitriangle-group} proves that \(T\)
and \(T^{-1}\) are inverse graph maps \(B\leftrightarrow R\).
The array maps and \(\Phi\) have just been proved invertible
on their images. Cancelling adjacent inverse factors
therefore proves both composites of \(f\) and \(f^{-1}\).
In \(B\), the triangle families are
\[
 \{(x,y):x+y=u\}\quad(u\in\mathbb F_3),\qquad
 \{(x,y):x-y=v\}\quad(v\in\mathbb F_3).
\]
Their images under \(T\) are exactly the rows and columns
of \(R\). All triangles of \(R\) are rows or columns,
as proved in Theorem~\ref{cg:thm-bitriangle-group}.
Different rows are disjoint; different columns are
disjoint; every row meets every column once. Hence a
partition into three disjoint triangles is exactly the
row family or exactly the column family.

The conjugate-triple rule can also be recovered without
choosing position labels. A triangle meeting each of the
three row triangles in one vertex lies entirely in their
union. It is consequently one of the six triangles just
listed, and must be a column. Each column has this
property, so the three conjugates are exactly the column
family. Applying the same rule to the column family
recovers the rows. The pair of conjugate families
therefore determines its nine vertices by union, and
those vertices recover exactly that unordered pair.
These are both inverse composites. Bijections of position
labels and graph isomorphisms preserve intersections, so
the construction is independent of the chosen array
coordinates and commutes with every graph isomorphism.
This proves the claimed correspondence for the precise
classical configurations displayed by the cited source.
\end{proof}

\paragraph{Transport from the lattice calculation.}
We use subscripts for the notation in this comparison. Let
\(\Lambda_{13}\) be the lattice denoted by \(\mathcal L\) in
Chapter~\ref{ch:cubic-lines-roots}, with basis
\(H_{13},E_{1,13},\ldots,E_{6,13}\) and cubic class
\(\lambda_{13}=3H_{13}-\sum_iE_{i,13}\). Put
\[
\begin{gathered}
 \Lambda=\mathbb Zh\oplus\bigoplus_i\mathbb Ze_i,\\
 h^2=1,\quad e_i^2=-1,\quad he_i=e_ie_j=0\ (i\ne j),\\
 H=3h-\sum_i e_i.
\end{gathered}
\]
The two homomorphisms
\[
\begin{aligned}
 F:\Lambda_{13}&\longrightarrow\Lambda,&
 F\left(dH_{13}+\sum_i t_iE_{i,13}\right)&=dh+\sum_i t_ie_i,\\
 F^{-1}:\Lambda&\longrightarrow\Lambda_{13},&
 F^{-1}\left(dh+\sum_i t_ie_i\right)&=dH_{13}+\sum_i t_iE_{i,13}
\end{aligned}
\]
have identity composites on their seven basis vectors, hence on
the lattices. Their common coordinate product is
\(dd'-\sum_i t_it_i'\), so \(F\) is an integral isometry and
\(F(\lambda_{13})=H\). It takes the twenty-seven classes
\(a_i^{13},b_i^{13},c_{ij}^{13}\) respectively to
\[
 j(a_i)=e_i,\qquad j(b_i)=2h-\sum_{k\ne i}e_k,
 \qquad j(c_{ij})=h-e_i-e_j.
\]
The inverse of \(j\) is given by the coefficient of \(h\).
For coefficient zero, the unique positive \(e_i\)-coefficient
recovers \(a_i\). For coefficient one, the two negative
\(e\)-coefficients recover \(c_{ij}\). For coefficient two,
the unique zero \(e_i\)-coefficient recovers \(b_i\).
These three cases exhaust the image of \(j\), and substitution
in its three formulas proves both inverse composites.

Let \(\Gamma_{13}\) denote the graph on the twenty-seven lattice
classes in that chapter. We obtain the exact graph maps
\[
 f:\Gamma_{13}\longrightarrow\Delta,\quad f=j^{-1}F,
 \qquad f^{-1}=F^{-1}j.
\]
Their composites are identities on every displayed class and
symbol. Product one defines adjacency in \(\Gamma_{13}\);
the isometry and the complete product table above show that
this is exactly adjacency in \(\Delta\). Thus \(f\) and
\(f^{-1}\) preserve both edges and nonedges. They take each
letter or pair subscript to that same subscript. The local
\(h_0\)-notation in the preceding proof is connected to this
one by the isometry \(h_0\mapsto h,e_i\mapsto e_i\), with
inverse \(h\mapsto h_0,e_i\mapsto e_i\); both again preserve
the displayed coordinate product.

Conjugation has the exact group maps
\[
 g\longmapsto fgf^{-1},\qquad u\longmapsto f^{-1}uf,
 \qquad w\longmapsto FwF^{-1},\qquad z\longmapsto F^{-1}zF.
\]
Cancellation proves their two inverse composites and their
homomorphism laws. For every root \(r\) and lattice vector \(v\),
\[
 F\bigl(v+(v,r)r\bigr)=Fv+(Fv,Fr)Fr.
\]
Thus lattice conjugation takes the reflection at \(r\) to the
reflection at \(Fr\), and the graph conjugation gives its
restriction to symbols. These formulas will transport the
proved classification and group action, while the constructions
\(\Phi\) and \(\rho_S\) retain their explicit graph inverses.
The underlying intersection and reflection method is
Grothendieck's, cote~69, scans~42--43 and~54--56
\citep{GrothCote69}.

\section{Independent sixes and intrinsic reconstruction}

\begin{lemma}[The complete list of independent sixes]
\label{cg:lem-sixes}
The independent six-element subsets of \(\Delta(U)\) are exactly
\[
\begin{split}
 A_U&=\{a_i:i\in U\},\qquad B_U=\{b_i:i\in U\},\\
 A(T)&=\{a_i:i\in T\}\cup
       \{c_{jk}:\{j,k\}\subset U\setminus T\},\qquad |T|=3,\\
 B(T)&=\{b_i:i\in T\}\cup
       \{c_{jk}:\{j,k\}\subset U\setminus T\},\qquad |T|=3,\\
 M(i,j)&=\{a_i,b_i\}\cup
       \{c_{jk}:k\in U\setminus\{i,j\}\},\qquad i\ne j.
\end{split}
\]
There are \(2+20+20+30=72\) such subsets.
\end{lemma}
\sourcecredit{Grothendieck's sixes, bibases, and opposition data
underlie cote~74, scans~47--48 and~134.
Dolgachev's Theorem~9.1.3, UCSD author draft, physical
pages~488--489, printed pages~476--477, lists the thirty-six
double-sixes; their seventy-two rows give exactly the sixes
displayed here. The intersecting-pair classification has been
proved in Theorem~\ref{cl:thm-sixes-group}, following the Picard
and reflection method of cote~69, scans~42--43 and~54--56.
We transport that complete proof by the explicit map \(f\).
\citep{GrothCote74,GrothCote69,DolgachevCAGAuthorDraft}.}
\begin{proof}\leavevmode\phantomsection
\label{cg:lem-sixes:proof}
The graph map \(f\) sends a six-element independent subset of
\(\Gamma_{13}\) to one of \(\Delta\), since it is a bijection
preserving all nonedges. Its inverse sends such a subset back
by \(S\mapsto f^{-1}(S)\). The two subset maps have identity
composites because the vertex maps do. We may therefore apply
the complete analytic classification in
Theorem~\ref{cl:thm-sixes-group} and its proof through this
specified bijection.

The two type-I sixes there become \(A_U,B_U\). The type-IIa
six with index set \(T\) becomes \(A(T)\), and type-IIb
becomes \(B(T)\), because \(f\) preserves each symbol and its
subscript. The type-III six with distinguished indices \(i,j\)
becomes exactly \(M(i,j)\). These identifications have inverse
the same assignments under \(f^{-1}\). Thus the displayed list
is exhaustive and has no repeated member: a repetition would
pull back to a repetition in the classified list. Its four
family sizes are \(2,\binom63,\binom63,6\cdot5\), giving
\(2+20+20+30=72\), as asserted.
\end{proof}

\begin{proposition}[Six transitivity and graph reconstruction]
\label{cg:prop-six-reconstruction}
For a three-element subset \(T\subset U\), put \(D=U\setminus T\).
The following exchanges, with all other vertices fixed, define an
involutive graph automorphism:
\[
 w_T:\quad
 a_i\longleftrightarrow c_{T\setminus\{i\}}\ (i\in T),
 \qquad
 b_j\longleftrightarrow c_{D\setminus\{j\}}\ (j\in D).
\]
Here \(c_{\{r,s\}}\) denotes \(c_{rs}\).
The index permutations, these \(w_T\), and the exchange
\(\beta(a_i)=b_i,\ \beta(b_i)=a_i,\ \beta(c_{ij})=c_{ij}\)
act transitively on the seventy-two independent sixes.

For any such six \(S\), the set
\[
 S^*=\{v\notin S:|N(v)\cap S|=5\}
\]
has six elements. For each \(s\in S\), exactly one of them
has \(S\setminus\{s\}\) as its neighbors in \(S\).
The remaining fifteen vertices are in bijection with
\(\binom S2\), by their two neighbors in \(S\).
These rules define the graph isomorphism
\[
\begin{gathered}
 \rho_S:\Delta(S)\longrightarrow\Delta:\\
\begin{aligned}
 a_s&\longmapsto s,\\
 b_s&\longmapsto\text{the vertex missing \(s\) in \(S\)},\\
 c_{\{s,t\}}&\longmapsto\text{the vertex with neighbors \(\{s,t\}\) in \(S\)}.
\end{aligned}
\end{gathered}
\]
Its inverse classifies a vertex by these same neighbor sets.
The construction commutes with every graph isomorphism.
The stabilizer of \(A_U\) consists exactly of index permutations,
and
\[
 |\operatorname{Aut}(\Delta)|=72\cdot6!=51840.
\]
\end{proposition}
\sourcecredit{The six, opposite-six, and paired-bibase structure
used by Grothendieck is explicit on cote~74, scans~47--48
and~134. The reflection exchanges and transitivity are transported
from Theorem~\ref{cl:thm-sixes-group} and its full proof; the
intrinsic reconstruction below writes out the inverse map
\(\rho_S\) and its naturality. \citep{GrothCote74,GrothCote69}.}
\begin{proof}\leavevmode\phantomsection
\label{cg:prop-six-reconstruction:proof}
Under the proved lattice and graph transports, put
\[
 r_T^{13}=H_{13}-\sum_{i\in T}E_{i,13},\qquad
 r_0^{13}=2H_{13}-\sum_iE_{i,13}.
\]
The reflection table in Theorem~\ref{cl:thm-sixes-group}
and its proof gives
\[
 w_T=f\,s_{r_T^{13}}|_{\Gamma_{13}}\,f^{-1},\qquad
 \beta=f\,s_{r_0^{13}}|_{\Gamma_{13}}\,f^{-1}.
\]
For example the products with \(r_T^{13}\), in the order
\(a_i^{13},b_i^{13},c_{ij}^{13}\), are
\[
 \mathbf1_{i\in T},-\mathbf1_{i\notin T},
 1-|\{i,j\}\cap T|.
\]
Inserting these in the reflection
formula gives exactly the displayed exchanges and fixes
every remaining symbol. The inverse conjugations and the
involutivity of a root reflection prove that both maps are
involutive graph automorphisms. Index permutations are the
transported reflections at \(E_{i,13}-E_{j,13}\) and their
products, with the ordinary inverse index permutations.

The same theorem proves transitivity on the classified
seventy-two sixes using precisely index permutations, triple
reflections, and the reflection at \(r_0^{13}\). Applying
\(f\) to its orbit map and \(f^{-1}\) to its inverse
therefore proves the stated transitivity with the three
specified kinds of maps. We now construct the intrinsic
inverse needed for the path arguments.

For \(S=A_U\), the adjacency table gives \(S^*=B_U\).
The unique vertex of \(B_U\) missing \(a_i\) is \(b_i\).
Every remaining vertex is \(c_{ij}\), with exactly the two
neighbors \(a_i,a_j\) in \(A_U\). All twenty-seven vertices
are accounted for. Choose one of the proved automorphisms
taking \(A_U\) to an arbitrary six \(S\). It transports
these counts, uniqueness statements, and all entries of the
adjacency table to \(S\). Thus the displayed \(\rho_S\)
exists and is a graph isomorphism. Its descriptions depend
only on \(S\) and adjacency, so they also prove independence
of the chosen transporting automorphism.

Explicitly, the inverse takes a vertex in \(S\) to its
\(a\)-symbol, a vertex in \(S^*\) to the \(b\)-symbol
indexed by its unique missing neighbor in \(S\), and every
other vertex to the \(c\)-symbol indexed by its two
neighbors in \(S\). Each forward definition has exactly
this classification, proving both composites on all three
parts of the vertex set. If \(f\) is a graph isomorphism
taking \(S\) to \(S'\), it preserves these three neighbor
descriptions, so
\[
 f\rho_S=\rho_{S'}\Delta(f|_S).
\]
This is the asserted naturality, on every vertex and hence
on every morphism.

Restriction to \(A_U\) and extension on symbol subscripts
are inverse maps between its stabilizer and
\(\operatorname{Sym}(U)\): the five-neighbor and two-neighbor
descriptions just proved force every \(b\)- and \(c\)-image
from the images of the \(a\)'s. This is also the stabilizer
map of Theorem~\ref{cl:thm-sixes-group} transported by \(f\).
The group maps \(g\mapsto fgf^{-1}\) and
\(u\mapsto f^{-1}uf\) prove equality of the complete finite
group orders, so that theorem gives
\(\lvert\operatorname{Aut}(\Delta)\rvert=72\cdot6!=51840\).
\end{proof}

\section{A path determines a unique independent six}

Let \(A_3\) denote the path on vertices \(1,2,3\) with edges
\(\{1,2\}\) and \(\{2,3\}\). We write an unmarked induced
path as \(P=(d;\{x,z\})\), where \(d\) is its middle vertex
and \(x,z\) are its nonadjacent endpoints.

\begin{theorem}[Paths, sixes, and two finite sets]
\label{cg:thm-path-six-equivalence}
Let \(\mathcal P\) be the set of induced three-vertex paths
in \(\Delta\), and let
\[
 \mathcal Q=\{(d,S): S\text{ is an independent six},
                    \ d\notin S\cup S^*\}.
\]
Then
\[
 F:\mathcal Q\longrightarrow\mathcal P,\qquad
 (d,S)\longmapsto(d;S\cap N(d))
\]
is an equivariant bijection. Its inverse associates to
\((d;\{x,z\})\) the unique six \(S(P)\) containing \(x,z\)
and having exactly two neighbors of \(d\). Both sets have
cardinality \(1080\).

The stabilizer of \(P\) is carried by restriction to \(S(P)\)
isomorphically to
\[
 \operatorname{Sym}(\{x,z\})\times
 \operatorname{Sym}(S(P)\setminus\{x,z\}).
\]
Its order is \(2\cdot4!=48\). More generally, the groupoid
of graphs isomorphic to \(\Delta\), equipped with an induced
\(A_3\)-path and isomorphisms preserving that path, is equivalent
to the product of the groupoids of two-element sets and
four-element sets. The functor sends a path to
\[
 (E(P),R(P))=(\{x,z\},S(P)\setminus\{x,z\}),
\]
and the inverse constructs the symbol graph on the tagged
disjoint union of those two sets.
\end{theorem}
\sourcecredit{Grothendieck, cote~74, scan~134 gives
the \(A_3\)-path and the two-set/four-set description, together
with its bibase formulation. The following proof gives the
unique-six construction and all functorial inverse maps; the
precise transport to the source's bibase is proved next
\citep{GrothCote74}. Compare Theorem~\ref{thm:cubic-three-path-double-six}.}
\begin{proof}\leavevmode\phantomsection
\label{cg:thm-path-six-equivalence:proof}
Proposition~\ref{cg:prop-six-reconstruction} proves that a
vertex outside \(S\cup S^*\) has precisely two neighbors
in \(S\). Those neighbors are nonadjacent because \(S\)
is independent. Thus \(F\) is well defined. It commutes
with graph automorphisms because its formula uses only
adjacency and the intrinsic neighbor description of \(S^*\).
There are \(72\cdot15=1080\) elements of \(\mathcal Q\).
This set is transitive under the automorphism group:
first carry \(S\) to \(A_U\) by a proved six-transitivity
map, and then carry the resulting \(c_{ij}\) to \(c_{12}\)
by an index permutation.

Consider
\[
 P_0=(c_{12};\{a_1,a_2\}).
\]
The complete six list shows that the sixes containing
\(a_1,a_2\) are \(A_U\) and the four \(A(\{1,2,k\})\),
where \(k\in\{3,4,5,6\}\). In the latter six, \(c_{12}\)
is adjacent to \(a_1,a_2\) and all three complementary
\(c\)-pairs, but not to \(a_k\). It has five neighbors,
so is in the opposite six and cannot occur in \(\mathcal Q\).
In \(A_U\), it has exactly the two neighbors \(a_1,a_2\).
Hence the fiber of \(F\) over \(P_0\) is the singleton
\(\{(c_{12},A_U)\}\).

Suppose two elements of \(\mathcal Q\) have the same image.
Carry the first to \((c_{12},A_U)\) by the transitive
action. Equivariance carries the second to the fiber over
\(P_0\), which is the singleton just proved. Applying the
inverse automorphism shows that the original two elements
were equal. This proves injectivity.

By Lemma~\ref{cg:lem-local-geometry} and the map \(\Phi\),
each middle vertex has ten neighbors inducing five disjoint
edges. There are exactly
\[
 \binom{10}{2}-5=40
\]
unordered nonadjacent pairs among those neighbors. A path
has a unique middle vertex, so
\(|\mathcal P|=27\cdot40=1080\). The injective map \(F\)
between two finite sets of this size is therefore surjective.
Both inverse composites now follow from the unique-six
description: the center and its two neighbors are recovered
by \(F\), and the unique six is recovered by \(F^{-1}\).
This also proves transitivity on paths.

For an explicit coordinate inverse, the following table
lists \(S(P)\). All displayed indices are distinct unless
an equality is explicitly shown. The \(a,b\) interchange
\(\beta\) supplies the exchanged-letter rows as well.
\[
\begin{array}{c|c|c}
 \text{endpoints}&\text{middle}&S(P)\\ \hline
 a_i,a_j&c_{ij}&A_U\\
 a_i,a_j&b_k,\ k\notin\{i,j\}&A(\{i,j,k\})\\
 a_i,b_i&c_{ij}&M(i,j)\\
 a_i,c_{jk}&b_j&M(i,k)\\
 a_i,c_{jk}&b_k&M(i,j)\\
 a_i,c_{jk}&c_{i\ell},\ \ell\notin\{i,j,k\}
     &A(U\setminus\{j,k,\ell\})\\
 c_{ij},c_{ik}&a_i&A(U\setminus\{i,j,k\})\\
 c_{ij},c_{ik}&b_i&B(U\setminus\{i,j,k\})\\
 c_{ij},c_{ik}&c_{\ell m},\ \{\ell,m,n\}=U\setminus\{i,j,k\}
     &M(n,i)
\end{array}
\]
These are all nonadjacent endpoint types in the symbol
table. Their common-neighbor lists are respectively
\[
\begin{split}
 N(a_i)\cap N(a_j)&=\{c_{ij}\}\cup\{b_k:k\notin\{i,j\}\},\\
 N(a_i)\cap N(b_i)&=\{c_{ij}:j\ne i\},\\
 N(a_i)\cap N(c_{jk})&=\{b_j,b_k\}
       \cup\{c_{i\ell}:\ell\notin\{i,j,k\}\},\\
 N(c_{ij})\cap N(c_{ik})&=\{a_i,b_i\}
       \cup\{c_{\ell m}:\{\ell,m\}\subset U\setminus\{i,j,k\}\}.
\end{split}
\]
Each equality follows by considering the \(a\), \(b\),
and \(c\) types in the complete adjacency table.
The candidate sixes all belong to Lemma~\ref{cg:lem-sixes}.
For the second row, \(b_k\) meets exactly \(a_i,a_j\)
in \(A(\{i,j,k\})\). For the third, \(c_{ij}\) meets
exactly \(a_i,b_i\) in \(M(i,j)\). In the fourth and
fifth rows, \(b_j\) or \(b_k\) meets exactly the displayed
\(a_i\) and \(c_{jk}\). In the sixth, \(c_{i\ell}\)
meets \(a_i\) and the single complementary pair \(c_{jk}\),
and no other vertex of the candidate. In the seventh and
eighth, the middle meets precisely the two \(c\)-pairs
containing \(i\). In the last, \(c_{\ell m}\) meets
\(c_{ij},c_{ik}\), misses the other two star edges
\(c_{i\ell},c_{im}\), and misses \(a_n,b_n\).
The first row is the defining neighbor rule for \(A_U\).
Thus every table entry has exactly the required two
neighbors, and the proved uniqueness identifies it with
\(S(P)\). This is an explicit inverse with a complete
case justification.

An isomorphism \(A_3\to P\) must send \(2\) to the unique
middle vertex and send \(1,3\) bijectively to the endpoint
set. Both choices preserve all edges and nonedges.
Consequently each path image has exactly two markings.

For the stabilizer at \(P_0\), equivariance and uniqueness
identify it, as a subgroup of the same graph action, with
the stabilizer of \((c_{12},A_U)\). The latter consists
exactly of index permutations preserving \(\{1,2\}\),
by Proposition~\ref{cg:prop-six-reconstruction}.
Restriction to \(\{1,2\}\) and its complement has inverse
disjoint union followed by the action on all subscripts.
Both composites and the group law hold on the two disjoint
index sets and therefore on all symbols. This is the
displayed product of symmetric groups. For a general
path, use \(\rho_{S(P)}\): an arbitrary permutation of
the two endpoints and an arbitrary permutation of the
other four six elements act on all \(a,b,c\) symbols
and then on the graph through \(\rho_{S(P)}\).
The middle vertex is preserved by its unique two-neighbor
description. Restriction back to the six is the inverse.
Thus the order is \(48\), and the orbit index is also
\(51840/48=1080\).

We finish by specifying the groupoid equivalence. On
objects, the forward functor is the displayed
\((E(P),R(P))\). On morphisms, a graph isomorphism
preserving a path restricts to the two sets, because it
preserves the unique-six construction. Conversely take
sets \(E,R\) of sizes two and four and form the disjoint
index set
\[
 U_{E,R}=(\{0\}\times E)\amalg(\{1\}\times R).
\]
Construct \(\Delta(U_{E,R})\), with endpoints
\(\{a_{(0,e)}:e\in E\}\) and middle
\(c_{\{(0,e):e\in E\}}\). A pair of bijections acts on
the tagged indices and then on every symbol. The
adjacency table proves that this is a graph isomorphism,
and composition and identities hold on indices and hence
on all vertices.

Applying the forward functor to this constructed graph
recovers the two sets of \(a\)-vertices. The comparisons
\[
 a_{(0,e)}\longmapsto e,\qquad
 a_{(1,r)}\longmapsto r
\]
are inverse to their indicated inclusions with tags.
They commute with every pair of bijections.
For the other composite, the tags distinguish the
disjoint subsets \(E(P),R(P)\) of \(S(P)\). Forgetting
tags gives a bijection \(U_{E(P),R(P)}\to S(P)\),
with inverse restoring the tag determined by membership.
Extend this bijection to the symbol graph and then
apply \(\rho_{S(P)}\). Its inverse is the three-part
neighbor classification of
Proposition~\ref{cg:prop-six-reconstruction}, followed
by the membership tags. Both composites fix every
vertex. The middle goes to \(d\), because \(d\) is the
unique vertex with neighbors \(E(P)\) in \(S(P)\).
All descriptions use membership and adjacency, so
they commute with every graph isomorphism.
The two compatibility identities for these natural
comparisons hold on the six index elements; reconstruction
then makes them hold on every \(a,b,c\) symbol. This
proves the equivalence on objects and all morphisms.
\end{proof}

\section{The source's bibase and its two marked pairs}

For an independent six \(S\), we call \(D=S\cup S^*\) its
\emph{bibase}. In the coordinates supplied by \(\rho_S\),
its two rows are \(\{a_s:s\in S\}\) and
\(\{b_s:s\in S\}\). They are independent, and the only
missing cross-edges are \(a_sb_s\). In particular
\((S^*)^*=S\). We denote the six missing pairs by
\[
 I(D)=\{\{a_s,b_s\}:s\in S\},
\]
interpreting their vertices through \(\rho_S\). This
definition is intrinsic: the graph on \(D\) is connected
and bipartite, so its two classes are determined up to
interchange, and each vertex has exactly one nonneighbor
in the opposite class.

\begin{proposition}[Bibases, paths, and the recovered six]
\label{cg:prop-bibase-path}
For an induced path \(P=(d;\{x,z\})\), put
\[
\begin{split}
 S_x&=\{x\}\cup(N(z)\setminus N(x)),\\
 S_z&=\{z\}\cup(N(x)\setminus N(z)),\\
 D(P)&=S_x\cup S_z
     =\{x,z\}\cup\bigl(N(x)\mathbin{\triangle}N(z)\bigr).
\end{split}
\]
Then \(S_x,S_z\) are opposite independent sixes. The two
sets
\[
 i(P)=\{x,z\},\qquad
 j(P)=(N(d)\cap D(P))\setminus i(P)
\]
are distinct elements of \(I(D(P))\).

For \(r\ne s\) in \(I(D)\), there is a unique vertex
\(c_D(r,s)\notin D\) with
\[
 N(c_D(r,s))\cap D=r\cup s.
\]
The two maps
\[
 P\longmapsto(D(P),i(P),j(P)),\qquad
 (D,i,j)\longmapsto(c_D(i,j);i)
\]
are inverse equivariant bijections. There are thirty-six
bibases and \(36\cdot6\cdot5=1080\) such triples.
The six of Theorem~\ref{cg:thm-path-six-equivalence} is
\[
 S(P)=i(P)\cup
 \{c_{D(P)}(j(P),k):
                 k\in I(D(P))\setminus\{i(P),j(P)\}\}.
\]
Thus the source's two-set/four-set data
\[
 \bigl(i(P),I(D(P))\setminus\{i(P),j(P)\}\bigr)
\]
map to the path-six data by the identity on the first
set and \(k\mapsto c_{D(P)}(j(P),k)\) on the second.
The inverse on the second set is
\[
 v\longmapsto (N(v)\cap D(P))\setminus j(P).
\]
\end{proposition}
\sourcecredit{Grothendieck, cote~74, scan~134
describes the displayed \(A_3\)-path by a bibase, one
opposition pair for its endpoints, and a distinct second
opposition pair determining its middle. Scans~47--48
provide the bibase and opposition notation. The formulas
below recover those data from the path and relate them
to the unique six with both inverse composites. \citep{GrothCote74}.}
\begin{proof}\leavevmode\phantomsection
\label{cg:prop-bibase-path:proof}
In the standard bibase \(D_0=A_U\cup B_U\), the two
independent rows form \(K_{6,6}\) with the six matched
edges deleted. This graph is connected: vertices in
one row have a common neighbor in the other, and each
vertex has five cross-neighbors. Its unique unordered
bipartition is recovered by the parity of the distance
from a starting vertex. Its missing pairs are
\[
 r_t=\{a_t,b_t\},\qquad t\in U.
\]
The vertices outside \(D_0\) are precisely \(c_{st}\),
and
\[
 N(c_{st})\cap D_0=r_s\cup r_t.
\]
This proves existence and uniqueness of \(c_D(r,s)\)
for \(D_0\), with inverse reading its two neighbor
pairs. The maps \(\rho_S\) transport these statements
to every bibase. A bibase can arise from exactly its
two independent rows: any partition of its vertices
into two independent sixes is a bipartition of this
connected graph and hence is the same unordered
bipartition. Since \(S^*\ne S\) and
\((S^*)^*=S\), the seventy-two sixes give exactly
thirty-six bibases.

We give an explicit change from the standard path
\(P_0=(c_{12};\{a_1,a_2\})\) to the source's standard
opposition-pair path
\[
 P_1=(c_{12};\{a_1,b_1\}).
\]
Let \(R_0=\{3,4,5,6\}\). Define \(g\) by
\[
\begin{split}
 &g(a_1)=a_1,\qquad g(b_2)=b_2,\qquad g(c_{12})=c_{12},\\
 &a_2\longleftrightarrow b_1,\qquad
   a_k\longleftrightarrow c_{2k},\qquad
   b_k\longleftrightarrow c_{1k}\quad(k\in R_0),\\
 &c_{kl}\longleftrightarrow c_{mn}
       \quad(\{k,l,m,n\}=R_0).
\end{split}
\]
The last line exchanges complementary pairs in \(R_0\).
These disjoint exchanges exhaust the twenty-seven vertices,
so \(g^2=\mathrm{id}\). Its graph property follows
from the already proved automorphisms by the exact formula
\[
 g=w_{\{2,3,4\}}\,w_{\{2,5,6\}}\,
       \widehat{(3\ 4)(5\ 6)},
\]
where the rightmost index permutation acts first.
For clarity, that composite fixes \(a_1,b_2,c_{12}\),
takes \(a_2\) to \(b_1\) and \(b_1\) to \(a_2\);
for \(k=3,4\) the first exchange of \(a_k\) occurs
in \(w_{\{2,3,4\}}\), and for \(k=5,6\) in
\(w_{\{2,5,6\}}\), giving \(c_{2k}\) in both cases.
The corresponding \(b_k\) give \(c_{1k}\).
In the reverse direction, for \(k=3,4\), the initial
permutation sends \(c_{2k}\) to the pair using the
other index in \(\{3,4\}\); the first \(w\) fixes
this mixed pair and the second sends it to \(a_k\).
For \(k=5,6\), the first \(w\) sends the permuted
\(c_{2k}\) to \(a_k\), which the second fixes.
For \(c_{1k}\) with \(k=3,4\), the first \(w\)
gives \(b_k\) and the second fixes it; for
\(k=5,6\), the first fixes the mixed pair and
the second gives \(b_k\). Thus the eight reverse
exchanges have also been checked.
The initial permutation fixes \(c_{34}\) and \(c_{56}\).
The two \(w\)'s give the distinct intermediate vertices
\[
 c_{34}\xrightarrow{w_{\{2,5,6\}}}b_1
       \xrightarrow{w_{\{2,3,4\}}}c_{56},\qquad
 c_{56}\xrightarrow{w_{\{2,5,6\}}}a_2
       \xrightarrow{w_{\{2,3,4\}}}c_{34}.
\]
The four remaining pairs are carried by the initial
permutation to their complements and are then mixed
for both \(w\)'s, so are fixed by them. This proves
the displayed composite on every vertex type.
Thus \(g\) is an involutive graph automorphism with
\[
 g(P_0)=P_1,\qquad g(A_U)=M(1,2).
\]

For \(P_1\), the full neighbor lists give
\[
\begin{split}
 N(b_1)\setminus N(a_1)&=\{a_t:t\ne1\},\\
 N(a_1)\setminus N(b_1)&=\{b_t:t\ne1\}.
\end{split}
\]
Consequently \(S_{a_1}=A_U\), \(S_{b_1}=B_U\),
\(D(P_1)=D_0\), \(i(P_1)=r_1\), and
\(j(P_1)=r_2\). The source's middle is
\(c_{D_0}(r_1,r_2)=c_{12}\). The unique recovered
six is
\[
 M(1,2)=r_1\cup\{c_{2k}:k\in U\setminus\{1,2\}\},
\]
either by the explicit \(g\) or by the inverse table
in Theorem~\ref{cg:thm-path-six-equivalence}.
This proves every stated formula for \(P_1\).

The path action is transitive, by that theorem.
For an entirely specified transport, first use
\(\rho_{S(P)}\) and a bijection \(U\to S(P)\)
which sends \(\{1,2\}\) to the endpoint set.
It gives an automorphism carrying \(P_0\) to \(P\).
Compose it with \(g\) to carry \(P_1\) to \(P\).
All formulas defining \(S_x,S_z,D,i,j\), and
\(c_D(r,s)\) use adjacency, membership, and unique
neighbor sets. Therefore this transport proves the
formulas for every path, and their intrinsic definitions
make them independent of the chosen bijection.

Conversely, take a bibase \(D\) and distinct opposition
pairs \(i,j\). Choose either of its independent rows
and label its six elements so that the pairs \(i,j\)
receive labels \(1,2\). Reconstruction carries
\((D_0,r_1,r_2)\) to \((D,i,j)\). It carries
\(P_1\) to \((c_D(i,j);i)\), and the previous
calculation recovers exactly \(D,i,j\).
This proves one inverse composite. Starting with a
path, its middle has the four neighbors \(i(P)\cup
j(P)\) in its reconstructed bibase; uniqueness of
\(c_D(i,j)\) recovers that middle and its endpoint
pair, proving the other composite. Every graph
isomorphism preserves all these descriptions, so the
bijection is equivariant. The count is
\(36\cdot6\cdot5=1080\).

Finally the formula for \(S(P)\) has already been
proved in standard coordinates and transported to all
paths. It gives the stated bijection of four-element
sets. For \(v=c_D(j,k)\), its defining neighbor set
is \(j\cup k\); the distinct opposition pairs are
disjoint, so deleting \(j\) recovers \(k\). Conversely
the unique outside vertex with those four neighbors
is \(c_D(j,k)\), so applying the forward map after
the inverse recovers \(v\). The identity on \(i\)
and this pair of inverse four-set maps commute with
every graph isomorphism by their neighbor definitions.
They are therefore the exact natural comparison between
the source's data and the two-set/four-set functor of
Theorem~\ref{cg:thm-path-six-equivalence}.
\end{proof}

\section{Cubes and the same two finite sets}

\begin{proposition}[Cube coordinates, groups, and groupoids]
\label{cg:prop-cube-transport}
Let \(Q\) be the graph on \(\mathbb F_2^3\) with adjacency
at Hamming distance one. Put
\[
 \mathbf1=(1,1,1),\qquad [v]=\{v,v+\mathbf1\},\qquad
 E=\mathbb F_2,\qquad
 R=\{[v]:v\in\mathbb F_2^3\}.
\]
Then
\[
 \Theta:Q\longrightarrow E\times R,\qquad
 v\longmapsto(v_1+v_2+v_3,[v])
\]
is a graph isomorphism when the product has adjacency
exactly when both coordinates differ. Its inverse
chooses the unique member of the indicated antipodal
pair with the indicated parity. Restriction to parity
classes and antipodal pairs gives the exact group
isomorphism
\[
 \operatorname{Aut}(Q)\simeq
 \operatorname{Sym}(E)\times\operatorname{Sym}(R).
\]
The affine description of the same group is
\[
 \operatorname{Aut}(Q)=
 \{g_{a,\pi}:v\mapsto a+P_\pi v:
                a\in\mathbb F_2^3,\ \pi\in\mathfrak S_3\},
\]
where \(P_\pi e_i=e_{\pi(i)}\), with composition and inverse
\[
 g_{a,\pi}g_{b,\tau}=g_{a+P_\pi b,\pi\tau},\qquad
 g_{a,\pi}^{-1}=g_{P_{\pi^{-1}}a,\pi^{-1}}.
\]
The map between these descriptions sends parity
\(e\) to \(e+\sum_i a_i\), and \([v]\) to
\([a+P_\pi v]\). Its inverse constructs the vertex
map by \(\Theta^{-1}\), reads its value at zero,
and then reads the three coordinate directions.

The cube groupoid is equivalent to the product of the
groupoids of two-element and four-element sets. It is
also equivalent to the groupoid of six-element sets
partitioned into three unordered pairs. Composing the
first equivalence with
Theorem~\ref{cg:thm-path-six-equivalence} gives an
equivalence between cubes and cubic graphs equipped
with an induced \(A_3\)-path.
\end{proposition}
\sourcecredit{Grothendieck, cote~74, scan~133
displays the cube, the two-set/four-set description,
the partition into three pairs, and the two group
descriptions. scan~134 continues with the
\(A_3\)-path comparison. The following maps give all
inverse constructions and morphisms. \citep{GrothCote74}.}
\begin{proof}\leavevmode\phantomsection
\label{cg:prop-cube-transport:proof}
Adding \(\mathbf1\) changes parity, because its
coordinate sum is one in \(\mathbb F_2\). Thus each
antipodal pair has one element of each parity, proving
the stated inverse of \(\Theta\) and both identity
composites. A difference of odd weight has weight one
or three. Weight three occurs exactly for antipodal
vertices. Hence the two coordinates of \(\Theta\)
both differ exactly when the original difference has
weight one. This proves the graph isomorphism.

The cube is connected by changing the nonzero coordinates
of a difference one at a time. Its graph distance is
Hamming distance: an edge changes only one coordinate,
so no shorter path can change all differing coordinates,
and changing each of them once gives a path of that
length. Each vertex consequently has a unique antipode
at distance three. The two parity classes are the
intrinsic bipartition, recovered up to interchange
by parity of distance from a vertex. Every graph
automorphism therefore permutes these two classes
and the four antipodal pairs. Conversely any pair
of permutations acts coordinatewise on \(E\times R\)
and preserves its adjacency rule. Conjugating by
\(\Theta\) gives a graph automorphism. Extraction
of the two intrinsic permutations is inverse to
that construction on every vertex and on both
sets, and composition is coordinatewise. This
proves the product group description and its order
\(2\cdot4!=48\).

Each \(g_{a,\pi}\) preserves Hamming distances.
Substitution gives the stated composition formula.
Applying the displayed proposed inverse in either
order gives
\[
 P_{\pi^{-1}}a+P_{\pi^{-1}}(a+P_\pi v)=v,
 \qquad
 a+P_\pi(P_{\pi^{-1}}a+P_{\pi^{-1}}v)=v,
\]
using characteristic two. To recover \(a,\pi\) from
an arbitrary automorphism \(f\), put \(a=f(0)\).
The three neighbors of \(a\) are \(a+e_j\), so
the images of \(e_1,e_2,e_3\) determine a unique
permutation by \(f(e_i)=a+e_{\pi(i)}\).
After composing with \(g_{a,\pi}^{-1}\), the
resulting automorphism fixes zero and the three
basis vectors. For \(i\ne j\), the common neighbors
of \(e_i,e_j\) are exactly zero and \(e_i+e_j\);
this is seen by a single coordinate change from
each vector. Thus all three weight-two vertices
are fixed. The unique vertex at distance three
from zero is \(\mathbf1\), which is also fixed.
The map is the identity on all eight vertices.
This proves completeness and uniqueness of the
affine description.

Its action on parity is
\[
 \sum_i(a+P_\pi v)_i=\sum_i a_i+\sum_i v_i,
\]
and it takes an antipodal pair to
\([a+P_\pi v]\), since \(P_\pi\mathbf1=\mathbf1\).
Conversely, construct an automorphism from the two
intrinsic permutations through \(\Theta\), and
recover \(a,\pi\) by the preceding rule. Completeness
and uniqueness prove both composites of this group
comparison. Its homomorphism law follows either
from the displayed affine composition or by
cancelling the \(\Theta\) factors in conjugation.

For the first groupoid equivalence, send an arbitrary
cube to the set of its two bipartition classes and
the set of its four antipodal pairs. An isomorphism
acts on these two intrinsic sets. The inverse functor
takes any sets \(E,R\) of sizes two and four to the
graph on \(E\times R\) with adjacency when both
coordinates differ; bijections of the two sets act
coordinatewise. Bijections with the displayed
standard sets and \(\Theta^{-1}\) prove that this
graph is a cube. Its two classes are
\(\{e\}\times R\), and its antipodal pairs are
\(E\times\{r\}\), so projection gives the natural
comparison back to \((E,R)\). For a cube \(Q'\),
the vertex comparison sends \(v\) to its class
and its antipodal pair. These have the unique
intersection \(\{v\}\), providing the inverse.
Both composites fix each datum, and both comparisons
commute with isomorphisms because they use distance
and incidence. Their compatibility identities hold
on each coordinate and hence on each vertex.

For the second equivalence, consider the six induced
four-cycles of a cube. They are exactly the coordinate
faces
\[
 F_{i,b}=\{v:v_i=b\},\qquad
 i\in\{1,2,3\},\ b\in\mathbb F_2.
\]
Indeed a closed four-edge path changes each coordinate
an even number of times. In a simple four-cycle,
two consecutive changes cannot use the same coordinate,
since that would immediately return to the preceding
vertex. Hence the sequence of changed coordinates
is \(i,j,i,j\), with \(i\ne j\). The third coordinate
is fixed, giving a coordinate face. Conversely each
such face is an induced four-cycle by the adjacency
rule. The face \(F_{i,b}\) is disjoint from exactly
the face \(F_{i,b+1}\); faces of different coordinates
meet in two vertices. Thus disjointness intrinsically
partitions the six faces into three pairs.

Send a cube isomorphism to its permutation of these
faces. It preserves their disjoint pairs. In the
opposite direction, let \(\mathcal F\) be a
six-element set partitioned into three pairs.
Form the graph whose vertices are subsets choosing
one element from each pair, with adjacency when
exactly one choice differs. A bijection of
partitioned sets acts on the choices. Labeling
the three pairs by coordinates and their elements
by zero and one gives an isomorphism with \(Q\),
with inverse reading the three choices.

For a cube, the comparison to this choice graph
takes a vertex to its three containing faces,
one from each opposite pair. Their intersection
is the original vertex, which is the inverse
construction. For a partitioned set, the six
faces of its choice graph are obtained by fixing
one of its six possible elements in its pair.
The fixed element recovers each face uniquely,
and disjoint faces recover the original pairs.
These maps are inverse on the six elements and
on all eight choices. Membership of a vertex in
a face is preserved by every isomorphism, so
both comparisons are natural and satisfy their
compatibility identities. This proves the
second equivalence with all its morphisms.

Finally the two functors from path-equipped cubic
graphs and cubes to the same pair \((E,R)\) have
their explicit inverse functors. To send a path
to a cube, take the graph on \(E(P)\times R(P)\)
with the product adjacency rule. To send a cube
to a path-equipped graph, take the symbol graph
on the tagged union of its bipartition-class set
and antipodal-pair set, with the path specified
in Theorem~\ref{cg:thm-path-six-equivalence}.
The inverse comparisons just proved and the
neighbor reconstruction of that theorem give
both composites on every vertex and every
isomorphism. This is the asserted equivalence.
\end{proof}

\paragraph{The path label on source page~134.}
The relevant source block begins with an \(A_3\)-path,
displays its middle and opposition-pair endpoints,
and gives its bibase data. The later line in that
block repeats \(A_2\) before the two-set/four-set
description. The explicit equivalence above gives
\(A_3\) for that line. Its count and stabilizer
can be checked against the source's earlier
edge block. There are \(27\cdot10/2=135\)
unmarked edges. Each has a unique common neighbor,
so
\[
 \{x,z\}\longmapsto
 (\{x,z,t\},t),\qquad N(x)\cap N(z)=\{t\},
\]
has inverse deleting the marked vertex of a
triangle. This proves the edge/pointed-triangle
comparison in both directions. Every edge
extends to an induced path: at either endpoint
chosen as middle, eight of its other neighbors
are nonadjacent to the remaining endpoint.
Path transitivity, together with the endpoint
exchange in its stabilizer, makes the edge
action transitive. Its stabilizer therefore
has order \(51840/135=384\). The \(A_3\)-path
action instead has \(1080\) images and stabilizer
order \(48\), as proved with its exact
two-set/four-set maps. These computations
identify the local source-label correction.

\section{The root lattice and the exact reflection action}

We use the lattice and the twenty-seven classes already displayed
in Proposition~\ref{cg:prop-classical-nine-line}:
\[
\begin{gathered}
 \Lambda=\mathbb Zh\oplus\bigoplus_{i=1}^6\mathbb Ze_i,\\
 h^2=1,\quad e_i^2=-1,\quad h e_i=e_i e_j=0\ (i\ne j),\\
 H=3h-\sum_i e_i.
\end{gathered}
\]
The set of classes is denoted by \(\mathcal L\). Its symbol
map is the bijection proved there, so we use the same letters
\(a_i,b_i,c_{ij}\) for the corresponding classes. Put
\[
\begin{gathered}
 L=H^\perp,\qquad
 \mathcal R=\{r\in L:r^2=-2\},\\
 s_r(v)=v+(v,r)r,\qquad
 W=\langle s_r:r\in\mathcal R\rangle.
\end{gathered}
\]

\begin{proposition}[The root lattice and the full graph action]
\label{cg:prop-root-action}
The lattice \(L\) has the basis
\[
\begin{aligned}
 \alpha_1&=e_1-e_2,& \alpha_2&=e_2-e_3,\\
 \alpha_3&=e_3-e_4,& \alpha_4&=e_4-e_5,\\
 \alpha_5&=e_5-e_6,& \alpha_6&=h-e_1-e_2-e_3.
\end{aligned}
\]
Its Gram matrix is the negative \(E_6\) matrix. Its roots are
exactly
\[
 \{\pm(e_i-e_j):i<j\}\ \amalg\
 \left\{\pm\left(h-\sum_{i\in T}e_i\right):|T|=3\right\}
 \ \amalg\ \left\{\pm\left(2h-\sum_i e_i\right)\right\}.
\]
Restriction to the twenty-seven classes, followed by the symbol
map, is an isomorphism
\[
 \eta:W\longrightarrow\operatorname{Aut}(\Delta).
\]
Together with \(\Phi\), this gives a specified isomorphism
from the Weyl reflection group of \(E_6\) to
\(\operatorname{Aut}(\Gamma)\).
\end{proposition}
\sourcecredit{Igor Dolgachev, \emph{Classical Algebraic Geometry},
UCSD author draft, Section~9.1.1, scans~487--491,
printed pages~475--479. Equations~(9.2)--(9.4) on physical
page~488 give exactly these twenty-seven vectors in the basis
\(e_0,e_1,\ldots,e_6\), with \(e_0\mapsto h\).
The complete root and reflection calculation is already proved in
Lemma~\ref{cl:lem-lattice-vectors} and
Theorem~\ref{cl:thm-sixes-group}, following Grothendieck's
cote~69. We give the explicit lattice and graph transports so
that the stabilizers compared below act on the same objects. \citep{GrothCote69,DolgachevCAGAuthorDraft}.}
\begin{proof}\leavevmode\phantomsection
\label{cg:prop-root-action:proof}
The isometry \(F\) sends
\(\lambda_{13}^{\perp}\cap\Lambda_{13}\) onto \(L\),
with inverse its restriction of \(F^{-1}\). Indeed
\((Fv,H)=(v,\lambda_{13})\), so both implications follow
from the same equality. It preserves squares. Consequently
Lemma~\ref{cl:lem-lattice-vectors}, with its complete
integer-coordinate proof, transports to the displayed basis,
root list, and Gram matrix: each basis vector and each of the
\(72\) roots has exactly the stated image under \(F\).
The coordinate inverse there is transported by \(F^{-1}\),
so this is an integral basis identification. The same proof
shows that \(L\) is negative definite. Its displayed Gram
matrix has even diagonal, hence \(L\) is even.

Write \(W_{13}\) for the reflection group in that chapter.
The formula \(Fs_rF^{-1}=s_{Fr}\), proved in the transport
paragraph, gives inverse group maps
\[
 W_{13}\longrightarrow W,\quad w\longmapsto FwF^{-1},
 \qquad W\longrightarrow W_{13},\quad z\longmapsto F^{-1}zF.
\]
Every root occurs on both sides under the root bijection,
so these maps carry the generating reflections onto one
another. Theorem~\ref{cl:thm-sixes-group} proves that
restriction identifies \(W_{13}\) with
\(\operatorname{Aut}(\Gamma_{13})\). Composing that
isomorphism with \(f\)-conjugation gives exactly \(\eta\),
since \(f=j^{-1}F\) on the twenty-seven classes. This proves
both injectivity and surjectivity without another group-order
or six-transitivity argument.

For use below, the products of \(r_T=h-\sum_{i\in T}e_i\)
with the three class types are explicitly
\[
 (a_i,r_T)=\mathbf1_{i\in T},\qquad
 (b_i,r_T)=-\mathbf1_{i\notin T},\qquad
 (c_{ij},r_T)=1-|\{i,j\}\cap T|.
\]
Thus its restriction is the displayed \(w_T\). The products
with \(r_0=2h-\sum_i e_i\) are \(1,-1,0\), respectively,
so its restriction is \(\beta\). These also follow term by
term from the reflection table in the cited theorem.

The inverse is particularly concrete. Given
\(g\in\operatorname{Aut}(\Delta)\), let \(\widetilde g_{13}\)
be the unique lattice lift of \(f^{-1}gf\) given there.
Then
\[
 \eta^{-1}(g)=F\widetilde g_{13}F^{-1}.
\]
It restricts to \(g\) because the adjacent \(F,f,j\) maps
cancel. Conversely this prescription applied to \(\eta(w)\)
returns \(w\), by uniqueness of the lift in that theorem.
On the basis it reads
\[
 \eta^{-1}(g)(e_i)=j(g(a_i)),\qquad
 \eta^{-1}(g)(h)
   =j(g(c_{12}))+j(g(a_1))+j(g(a_2)).
\]
The second formula is the transported identity
\(H_{13}=c_{12}^{13}+a_1^{13}+a_2^{13}\).
It agrees with the earlier lift formula
\((H+\sum_i j(g(a_i)))/3\), since the same lift fixes
\(H\) and carries \(3h=H+\sum_i a_i\) to that equality.
Integrality is supplied by the existing lattice lift; both
expressions specify the same basis image. Finally the graph
maps
\[
 w\longmapsto\Phi\eta(w)\Phi^{-1},\qquad
 u\longmapsto\eta^{-1}(\Phi^{-1}u\Phi)
\]
are inverse homomorphisms by cancellation. They give the
claimed action on the partial-section graph \(\Gamma\).
\end{proof}

\paragraph{A reflection label in the source.}
In the proof of Theorem~9.1.9 on draft scan~492
(printed page~480), Dolgachev names \(\alpha_{123}\) while
giving \(a_1\mapsto c_{34},b_2\mapsto c_{56},c_{12}\mapsto c_{12}\)
\citep{DolgachevCAGAuthorDraft}. With the conventions of
equations~(9.2)--(9.4), the products with
\(r_{134}=h-e_1-e_3-e_4\) are \(1,-1,0\), so
\[
 s_{r_{134}}(a_1)=c_{34},\qquad
 s_{r_{134}}(b_2)=c_{56},\qquad
 s_{r_{134}}(c_{12})=c_{12}.
\]
The root actually named there gives instead
\[
 s_{r_{123}}(a_1)=c_{23},\qquad
 s_{r_{123}}(b_2)=b_2,\qquad
 s_{r_{123}}(c_{12})=a_3.
\]
Each displayed reflection is its own inverse, by the formula
\(s_r(v)=v+(v,r)r\) and \(r^2=-2\). Replacing the label by
\(\alpha_{134}\) therefore gives exactly the source's three
claimed images. The first image also determines that root pair:
\(c_{34}-a_1=r_{134}\), and a root reflection giving it has
root \(r_{134}\) or its negative.

\section{Double-sixes, anisotropic planes, and omitted nine-sets}

For a root pair \([r]=\{r,-r\}\), put
\[
 D([r])=\{\ell\in\mathcal L:|(\ell,r)|=1\}.
\]
We write
\[
\begin{gathered}
 D_0=A_U\cup B_U,\qquad
 D_{ij}=M(i,j)\cup M(j,i),\\
 D_T=A(T)\cup B(U\setminus T)\quad(|T|=3).
\end{gathered}
\]
These are the double-sixes in the source's symbol convention.
Let
\[
 V=L/2L,\qquad q(\bar v)=\frac{(v,v)}2\pmod2,\qquad
 B(\bar v,\bar w)=(v,w)\pmod2.
\]
An \emph{anisotropic plane} below means a two-dimensional
subspace \(\Pi\subset V\) with \(q=1\) on all three
nonzero vectors. Its three root-pair classes specify an
azygetic triad of double-sixes.

\begin{proposition}[The root-pair and omitted-set correspondences]
\label{cg:prop-azygetic-transport}
The map \([r]\mapsto D([r])\) is a bijection from
the thirty-six root pairs to the thirty-six double-sixes.
For either independent row \(S\) of a double-six, its
inverse is the root pair of
\[
 r_S=\frac{2H-\sum_{\ell\in S}\ell}{3}.
\]
Reduction modulo \(2L\) gives a bijection from root
pairs to the thirty-six vectors with \(q=1\).

For an anisotropic plane \(\Pi\), define
\[
 X(\Pi)=\mathcal L\setminus
        \bigcup_{\bar r\in\Pi\setminus\{0\}}D([r]).
\]
This is a bijection from the \(120\) anisotropic planes
to the \(120\) bitriangle images. Its inverse associates
to an image \(X\) the plane whose three nonzero vectors
are the root classes of the three double-sixes disjoint
from \(X\). These maps commute with the \(W\)-action,
which is transitive on both sets.
\end{proposition}
\sourcecredit{Dolgachev, UCSD author draft, Theorem~9.1.3
on scans~488--489 gives the double-sixes and
their associated roots. scan~490, equations
(9.7) and the definition following them, gives the
quadratic space and azygetic-plane interpretation.
scan~493 gives the omitted-set correspondence
and its three symbol arrays. We prove all inverse maps
and specify the complementary-index correction below. \citep{DolgachevCAGAuthorDraft}.}
\begin{proof}\leavevmode\phantomsection
\label{cg:prop-azygetic-transport:proof}
For \(r_0=2h-\sum_i e_i\), the nonzero class products
are \(1\) on the \(a_i\)'s and \(-1\) on the \(b_i\)'s;
all \(c\)'s have product zero. Hence \(D([r_0])=D_0\).
For \(r=e_i-e_j\), the nonzero products occur exactly
on \(a_i,b_i,a_j,b_j\) and on the eight \(c\)-pairs
containing exactly one of \(i,j\). This is \(D_{ij}\).
For \(r_T=h-\sum_{i\in T}e_i\), the product formulas
in Proposition~\ref{cg:prop-root-action} give exactly
\[
 D([r_T])=A(T)\cup B(U\setminus T)=D_T.
\]
The two signs of each product divide these sets into
their two independent rows. The complete six list shows
that these are all thirty-six double-sixes: one from
\(A_U,B_U\), fifteen from \(M(i,j),M(j,i)\), and twenty
from \(A(T),B(U\setminus T)\).

Proposition~\ref{cl:prop-bibases} and its proof give the
bijection from sixes to roots by
\(\alpha_{S_{13}}=(2\lambda_{13}-\sum_{\ell\in S_{13}}\ell)/3\),
and carry opposite sixes to opposite roots. The map \(f\)
preserves neighbor counts, so it carries the opposite of
\(S_{13}\) exactly to the opposite of \(f(S_{13})\),
with the inverse statement given by \(f^{-1}\). Applying
\(F\) to that formula therefore gives the present integral
root \(r_S\). In our labels its values are
\[
 r_{A_U}=r_0,\qquad r_{A(T)}=r_T,\qquad
 r_{M(i,j)}=e_j-e_i,
\]
with the negative values on the opposite rows. The preceding
product calculation identifies their row unions with
\(D_0,D_T,D_{ij}\), respectively. Thus taking either row of
\(D([r])\) returns \([r]\), and taking \(D([r_S])\) returns
the original double-six. These are both inverse composites;
the sign ambiguity is exactly the exchange of its two rows.

The evenness of \(L\) makes \(q\) integral. Replacing
\(v\) by \(v+2w\) changes \(v^2/2\) by
\(2(v,w)+2w^2\), so the formula is well defined.
Its polarization is exactly \(B\). Every root has
\(q=1\), and opposite roots have the same class.
Distinct root pairs have distinct classes. Indeed,
for \(r\ne\pm s\), negative-definite Cauchy--Schwarz
gives \((r,s)\in\{-1,0,1\}\). Then
\[
 (r-s)^2=-4-2(r,s)\in\{-6,-4,-2\}.
\]
If \(r-s\in2L\), its square would be a multiple of
eight, since \(L\) is even. This is impossible.

To count the \(q=1\) vectors explicitly, fix
\(P=\{1,2,3\}\), \(Q=\{4,5,6\}\) and write bars
for reduction modulo \(2L\). The three planes
\[
\begin{split}
 \Pi_0&=\langle\bar r_0,\bar r_P\rangle,\\
 \Pi_P&=\langle\overline{e_1-e_2},\overline{e_2-e_3}\rangle,\\
 \Pi_Q&=\langle\overline{e_4-e_5},\overline{e_5-e_6}\rangle
\end{split}
\]
are pairwise orthogonal. In each, the two displayed
generators have \(q=1\) and pairing one, so all three
nonzero vectors have \(q=1\). Their restricted
bilinear form is nondegenerate. Their orthogonal
sum is therefore direct and has dimension six;
it equals \(V\), whose dimension is six by the
explicit lattice basis. A vector in this sum has
\(q=1\) exactly when either one or three of its
components are nonzero. The count is
\[
 3\cdot3+3^3=36.
\]
There are already thirty-six distinct root-pair
classes with \(q=1\), so they exhaust those vectors.
The inverse is the unique root pair in the complete
root list with the prescribed class. The proved
injectivity and exhaustion give both composites.

The maps just proved are equivariant: a lattice
isometry preserves products, fixes \(H\), sends
root pairs to root pairs, and acts on reduction
modulo \(2L\). For completeness, their plane
interpretation has the source's exact incidence
meaning. The double-six \(D_0\) meets \(D_{ij}\)
in four letter vertices and \(D_T\) in the six
letter vertices indexed by \(T\) on one row and
its complement on the other. The corresponding
root products are even and odd, respectively.
Transitivity on double-sixes follows from the
proved six transitivity and the root-pair bijection.
Transporting this calculation proves that two
double-sixes meet in six vertices exactly when
their root classes have pairing one. The three
nonzero vectors of an anisotropic plane have this
pairing pairwise. Conversely an ordered pair of
such vectors spans an anisotropic plane because
\(q(u+v)=1+1+1=1\). This is exactly the plane
construction of the source's azygetic triad.

The \(W\)-action on anisotropic planes is transitive.
Take an ordered pair of nonzero vectors in one
such plane. Carry the first root pair to \([r_0]\)
by double-six transitivity. The second root pair
must then have odd product with \(r_0\). The
complete root list shows that it is \([r_T]\)
for a three-element subset \(T\): the \(e_i-e_j\)
products are zero and the \(r_0\) product is even.
An index permutation carries \(T\) to \(P\).
The plane is therefore carried to \(\Pi_0\).
There are thirty-six choices for the first
nonzero vector, twenty choices for the second
with pairing one, and six ordered distinct
pairs in each anisotropic plane. Hence their
number is \(36\cdot20/6=120\).

The three nonzero vectors of \(\Pi_0\) correspond
to \(D_0,D_P,D_Q\), since \(r_0=r_P+r_Q\).
Their union consists of all twelve letter
vertices and the six \(c\)-pairs internal to
\(P\) or \(Q\). Thus
\[
 X(\Pi_0)=\{c_{ij}:i\in P,\ j\in Q\}=:X_0,
\]
which is a bitriangle by its cross-pair coordinates.
Transitivity and equivariance show that \(X(\Pi)\)
is a bitriangle for every plane.

Exactly three double-sixes avoid \(X_0\).
The set \(D_0\) does. In \(D_T\), the three
pairs internal to \(T\) avoid cross-pairs only
when \(T=P\) or \(T=Q\); those two choices do
avoid all of \(X_0\). Every \(D_{ij}\) contains
a cross-pair: when \(i,j\) lie in one part,
one may choose its other endpoint in the other
part; when they lie in different parts, choose
an endpoint in the part of \(i\) other than
\(i\), paired with \(j\). The displayed
\(D_{ij}\) list contains that pair in either
case. Consequently the three are precisely
\(D_0,D_P,D_Q\).

A plane with \(X(\Pi)=X_0\) has all three of
its double-sixes disjoint from \(X_0\), so its
three classes are precisely those of \(\Pi_0\).
It is \(\Pi_0\). Transitivity transports this
singleton-fiber argument to every image.
Thus \(X\) is injective. Its domain and the set
of bitriangle images both have cardinality
\(120\), the latter by
Theorem~\ref{cg:thm-hexagons} and \(\Phi\).
It is a bijection. The same three-disjoint-
double-six description supplies its inverse,
with both composites already proved at \(\Pi_0\)
and transported equivariantly to every object.
\end{proof}

\paragraph{Two quadratic-space conventions on source page~490.}
After equation~(9.8), the source calculates a zero quadratic
value for the sum of two syzygetic classes, but then assigns
every nonzero vector of their span to a double-six
\citep{DolgachevCAGAuthorDraft}. We can test that membership
claim through the proved bijection. Set
\[
 u=\overline{2h-\sum_i e_i},\qquad v=\overline{e_1-e_2}.
\]
Both have \(q=1\); they are distinct by the root-pair
injection, and their pairing is \(1-1=0\). Hence
\(u+v\ne0\) and \(q(u+v)=1+1+0=0\). The map
\[
 \mathbb F_2^2\longrightarrow\langle u,v\rangle,
 \qquad(\alpha,\beta)\longmapsto\alpha u+\beta v
\]
is an isomorphism, with inverse the unique coefficient pair:
a nontrivial relation would make one vector zero or identify
the two. Its three nonzero vectors have quadratic values
\(1,1,0\). The last one has no double-six preimage under the
proved \(q=1\) correspondence, which corrects that source
membership assertion.

The next sentence describes the span of three distinct
pairwise orthogonal \(q=1\) classes as an isotropic plane.
Their vector and projective dimensions can be stated exactly.
For such \(u,v,w\), a dependence involving one or two vectors
would contradict their nonzero distinctness. The remaining
possibility \(u+v+w=0\) would give
\(q(w)=q(u+v)=0\), also a contradiction. Thus
\[
 \mathbb F_2^3\xrightarrow{\sim}\langle u,v,w\rangle,
 \qquad(\alpha,\beta,\gamma)
       \longmapsto\alpha u+\beta v+\gamma w
\]
has inverse reading the unique coefficients, and on this
three-dimensional vector space
\(B=0\) and \(q(\alpha u+\beta v+\gamma w)=\alpha+\beta+\gamma\).
Its projectivization is a projective plane: the exact map
\[
 [\alpha:\beta:\gamma]\longmapsto
 \mathbb F_2(\alpha u+\beta v+\gamma w)
\]
identifies \(\mathbb P^2(\mathbb F_2)\) with that
projectivization, with inverse reading the nonzero coefficient
triple. Since \(\mathbb F_2\) has only one nonzero scalar,
both have seven points. This specifies both dimension
conventions and the vanishing alternating pairing; the
quadratic form itself is the displayed nonzero linear form.

\paragraph{The three explicit omission maps.}
The type-I nine-sets have the form
\[
 X_{\mathrm I}(T)=\{a_i,b_i:i\in T\}
                   \cup\{c_{ij}:\{i,j\}\subset T\}.
\]
For \(T=\{i,j,k\}\), the union
\(D_{ij}\cup D_{ik}\cup D_{jk}\) contains all six
letter vertices indexed by \(T\) and all twelve
\(c\)-pairs having at least one endpoint in \(T\).
Its complement is therefore
\[
 X_{\mathrm I}(U\setminus T).
\]
It follows that the type-I nine-set on
\(T=\{i,j,k\}\) corresponds to
\[
 \{D_{lm},D_{ln},D_{mn}\},
 \qquad U\setminus T=\{l,m,n\}.
\]
The first explicit arrow on source physical
page~493 instead prints \(D_{ij},D_{ik},D_{jk}\).
The source's own double-six lists on page~488
give the complementary nine-set just calculated;
the arrow requires the complementary indices.
For example, the omitted set of
\(\{D_{12},D_{13},D_{23}\}\) is
\[
 \{a_4,a_5,a_6,b_4,b_5,b_6,c_{45},c_{46},c_{56}\}.
\]

The other two arrow types agree with the
same omission rule. A type-II cross-pair
set for \(T\amalg(U\setminus T)\) corresponds
to \(\{D_0,D_T,D_{U\setminus T}\}\), as
proved in the standard calculation and carried
by index permutations. For six distinct
indices \(i,j,k,l,m,n\), the type-III image
\[
 \{a_i,a_l,b_j,b_k,c_{ij},c_{ik},c_{jl},c_{kl},c_{mn}\}
\]
corresponds to
\(\{D_{mn},D_{\{j,k,m\}},D_{\{j,k,n\}}\}\).
Indeed the union of those three double-sixes
has the eight letter vertices complementary
to \(a_i,a_l,b_j,b_k\). Its \(c\)-vertices
are the eight pairs joining \(\{m,n\}\)
to \(\{i,j,k,l\}\), together with
\(c_{il},c_{jk}\). Taking the complement
gives exactly the displayed five \(c\)'s.
The associated root classes form a plane
because
\[
 r_{\{j,k,m\}}-r_{\{j,k,n\}}=e_n-e_m.
\]
Their mutual pairings are odd, so it is
the required anisotropic plane. These
formulas specify all three source array
families and their actual inverse omission
maps.

\section{Steiner complexes and partitions into three bitriangles}

A Steiner complex in the source's quadratic-space definition is
an unordered set of three pairwise orthogonal anisotropic planes
in \(V\). We write \(\mathscr C\) for these complexes and
\(\mathscr P\) for the unordered partitions of \(\mathcal L\)
into three induced bitriangle images.

\begin{proposition}[The complete Steiner-complex correspondence]
\label{cg:prop-steiner-partitions}
The maps
\[
\begin{aligned}
 \{\Pi_1,\Pi_2,\Pi_3\}&\longmapsto
       \{X(\Pi_1),X(\Pi_2),X(\Pi_3)\},\\
 \{X_1,X_2,X_3\}&\longmapsto
       \{\Pi(X_1),\Pi(X_2),\Pi(X_3)\}
\end{aligned}
\]
are inverse \(W\)-equivariant bijections
\(\mathscr C\leftrightarrow\mathscr P\).
Every plane lies in a unique complex, and every bitriangle
image lies in a unique such partition. Both sets have forty
elements, and \(W\) acts transitively on them.
\end{proposition}
\sourcecredit{Dolgachev, UCSD author draft, scan~490
defines a Steiner complex by orthogonal planes. Physical
page~491 lists its two types and proves the transitivity
statement in Theorem~9.1.6. scan~493 describes
its partition into three conjugate nine-line pairs.
Elsenhans--Jahnel, Section~2, Fact~2.9 and its proof,
gives the unique complementary nine-line sets. The
argument below proves the exact inverse correspondence
in the displayed root and graph coordinates. \citep{DolgachevCAGAuthorDraft}.}
\begin{proof}\leavevmode\phantomsection
\label{cg:prop-steiner-partitions:proof}
Use the orthogonal decomposition
\[
 V=\Pi_0\perp\Pi_P\perp\Pi_Q
\]
constructed in Proposition~\ref{cg:prop-azygetic-transport}.
The orthogonal complement of \(\Pi_0\) is
\(\Pi_P\perp\Pi_Q\). Its \(q=1\) vectors are
exactly the three nonzero vectors of \(\Pi_P\)
and the three of \(\Pi_Q\): a vector with both
components nonzero has \(q=1+1=0\).
An anisotropic plane in this complement cannot
contain a nonzero vector from each of these
two sets, because their sum has \(q=0\).
It must therefore be \(\Pi_P\) or \(\Pi_Q\).
Thus the unique complex containing \(\Pi_0\)
is
\[
 \mathcal C_0=\{\Pi_0,\Pi_P,\Pi_Q\}.
\]
Transitivity on planes and equivariance give
existence and uniqueness for every plane.
Each complex has three planes, so there are
\(120/3=40\), and their action is transitive.

The explicit omission maps give
\[
 X(\Pi_0)=X_{\mathrm{II}}(P),\qquad
 X(\Pi_P)=X_{\mathrm I}(Q),\qquad
 X(\Pi_Q)=X_{\mathrm I}(P).
\]
These three nine-sets are disjoint and exhaust
all twenty-seven vertices. Therefore the
forward map sends \(\mathcal C_0\) to a
partition; equivariance and transitivity
prove that it does so for every complex.

We also verify that these are the only
bitriangles disjoint from \(X_0=X_{\mathrm{II}}(P)\).
Use the complete three-family list of
Proposition~\ref{cg:prop-classical-nine-line}.
A type-I set on a triple \(T\) avoids \(X_0\)
exactly when no pair internal to \(T\)
crosses \(P,Q\), hence exactly when \(T=P\)
or \(T=Q\). A type-II set contains nine
\(c\)-vertices, but only six \(c\)-vertices
lie outside \(X_0\), so it cannot avoid
\(X_0\). A type-III set contains all four
pairs between its two disjoint two-element
letter-index sets \(A,B\). If none of these
four pairs crosses \(P,Q\), each element
of \(A\) lies in the same part as every
element of \(B\). Thus all four distinct
indices in \(A\cup B\) would lie in one
three-element part, which is impossible.
The only two disjoint images are consequently
\(X_{\mathrm I}(P)\) and \(X_{\mathrm I}(Q)\).

Any partition containing \(X_0\) must use
exactly those two other images and is the
partition already obtained from \(\mathcal C_0\).
Transitivity on images proves the corresponding
uniqueness for any \(X\). Hence every partition
comes from the unique complex containing
\(\Pi(X)\). The componentwise inverse
maps \(\Pi\leftrightarrow X(\Pi)\) prove
both composites of the displayed maps.
They commute with \(W\), so the partition
action is transitive and has forty elements.
\end{proof}

\section{The nine-point partition recovered from the graph}

Let \(\mathscr E_{(3,3,3)}\) be the groupoid of nine-element
sets partitioned into three three-element blocks, with
bijections preserving the unordered block partition.
The partial-section construction sends such a set to
its twenty-seven-vertex graph, together with the three
components indexed by unordered pairs of blocks.

\begin{proposition}[The source's partition-coordinate functor]
\label{cg:prop-partition-coordinates}
The partial-section construction is an equivalence
between \(\mathscr E_{(3,3,3)}\) and the groupoid of
cubic graphs equipped with a partition into three
bitriangles. Its inverse recovers the three point
blocks from the connected components of the
bipartite graphs of cross-adjacency between
each pair of bitriangles.

For a fixed partition into \(B_{IJ},B_{IK},B_{JK}\),
every graph automorphism preserving the partition
is induced by a unique permutation of the nine
points preserving their three-block partition.
Its group has order
\[
 3!(3!)^3=1296.
\]
For a distinguished bitriangle, the corresponding
category is equivalently the product of the
groupoids of three-element sets and six-element
sets partitioned into two triples. The three-set
is also the source's three-orbit set of the
triangle-generated group on the eighteen
vertices outside the distinguished bitriangle.
\end{proposition}
\sourcecredit{Grothendieck, cote~74, physical
pages~51--53. Page~51 defines the three-set by
the triangle-generated group's outside orbits.
Page~52 gives the coordinate bijections and
incidence rules. Paragraph~12 on physical
page~53 states the partition-coordinate
equivalence and the order \(3^4\,2^4=1296\);
its final paragraph gives the marked-bitriangle
category. We specify the recovery functor
and compare its three-set with those source
orbits. \citep{GrothCote74}.}
\begin{proof}\leavevmode\phantomsection
\label{cg:prop-partition-coordinates:proof}
The forward graph and all induced point-bijection
maps are the partial-section construction already
defined. A point bijection has its ordinary
inverse, and applying it to unordered pairs
preserves both endpoint intersection and
support equality. It is therefore a graph
isomorphism preserving the three components.
Identity and composition hold on each endpoint.

First consider the standard partition
\(\mathcal P_0=\{B_{IJ},B_{IK},B_{JK}\}\).
Retain only the cross-edges between
\(B_{IJ}\) and \(B_{IK}\). They satisfy
\[
 I_iJ_j\sim I_{i'}K_k\quad\Longleftrightarrow\quad i=i'.
\]
Consequently this bipartite graph has exactly
three connected components
\[
 \{I_iJ_j:j=0,1,2\}\cup
 \{I_iK_k:k=0,1,2\}\qquad(i=0,1,2),
\]
each a complete \(K_{3,3}\). They recover
the three points of \(I\). The other two
pairs of bitriangles recover \(J\) and \(K\)
by the same explicit formula with the part
names permuted.

For an arbitrary partition \(\mathcal P\),
form the cross-edge bipartite graph for each
unordered pair \(\{C,D\}\subset\mathcal P\).
Its three connected components form a
three-element set \(\widehat I_{C,D}\);
we retain the tag \(\{C,D\}\), so the
three recovered point blocks are disjoint
as abstract sets. This construction is
valid for every partition: the preceding
proposition and \(\Phi\) carry any
partition to the standard one, and graph
isomorphisms preserve cross-edges and
their connected components.

A vertex \(v\in C\), with the other
bitriangles denoted by \(D,E\), lies in
a unique cross-component for \(\{C,D\}\)
and one for \(\{C,E\}\). Send it to
that pair of recovered points. In standard
coordinates this sends \(I_iJ_j\) to
the recovered \(I_i,J_j\), and has the
analogous formulas on the other components.
Its inverse takes the two recovered
components and intersects their portions
in their common bitriangle. The two
portions are a row and a column of that
bitriangle and have exactly one common
vertex. Thus both composites are the
identity in standard coordinates and,
by the intrinsic definitions, for every
partition. The adjacency rule is exactly
the already proved partial-section rule.

A graph isomorphism preserving partitions
takes each cross-component to the
corresponding cross-component. It
therefore induces a bijection of the
recovered points preserving their blocks.
The vertex comparison just defined
commutes with this bijection. In the
other composite, a point \(p\) of an
initial partitioned set is recovered as
the cross-component consisting of its
six incident partial sections. Its
inverse is their common endpoint \(p\);
the intersection is a singleton because
the other endpoints range over two
disjoint triples. Both constructions
commute with point bijections. These
are the natural inverse comparisons
on objects and all morphisms. Their
compatibility identities hold on
each point and hence on each pair.
This proves the equivalence.

For a fixed three-block point set,
a partition-preserving permutation is
uniquely specified by a block permutation
\(\pi\in\mathfrak S_3\) and three
within-block bijections \(\sigma_a\).
The formula and its inverse are
\[
 h_{\pi,\sigma}(a,u)=(\pi(a),\sigma_a(u)),\qquad
 h_{\pi,\sigma}^{-1}(a,u)
 =\bigl(\pi^{-1}(a),\sigma_{\pi^{-1}(a)}^{-1}(u)\bigr).
\]
The multiplication is
\[
 h_{\pi,\sigma}h_{\rho,\tau}=h_{\pi\rho,\omega},
 \qquad \omega_a=\sigma_{\rho(a)}\tau_a.
\]
Thus the group is the specified semidirect
product of three symmetric groups by
the block-permuting symmetric group.
The recovery functor proves that these
are all partition-preserving graph
automorphisms, with no kernel, giving
the order \(3!(3!)^3=1296\).

A distinguished bitriangle determines
its unique three-part partition.
For \(B_{IJ}\), the recovered block
not used in its vertices is \(K\),
and the other two blocks give \(I\amalg J\)
with its partition into two triples.
Conversely these two finite-set data
construct \(\Gamma(I,J,K)\) and mark
\(B_{IJ}\). The inverse comparisons
just proved preserve the marked
component, so they prove the asserted
marked-bitriangle equivalence on all
morphisms. The six points of \(I\amalg J\)
also identify with the six independent
triads in \(B_{IJ}\): take the vertices
having that fixed endpoint. The inverse
recovers the unique common endpoint.
Their two families are the original
two point blocks.

We verify the other source datum, the
three-orbit set, rather than identifying
it by cardinality alone. Every triangle
of \(B_{IJ}\) has the form
\[
 t_p=\{I_iJ_{p(i)}:i=0,1,2\}
\]
for a bijection \(p:I\to J\). The
following permutation of the nine
points fixes \(K\) pointwise and
exchanges \(I,J\):
\[
 I_i\longmapsto J_{p(i)},\qquad
 J_j\longmapsto I_{p^{-1}(j)}.
\]
Its induced graph automorphism fixes
\(t_p\), and sends
\[
\begin{split}
 I_iJ_j&\longmapsto I_{p^{-1}(j)}J_{p(i)},\\
 I_iK_k&\longmapsto J_{p(i)}K_k,\\
 J_jK_k&\longmapsto I_{p^{-1}(j)}K_k.
\end{split}
\]
This is the source's triangle
involution on the full graph. To
verify that definition, an outside
vertex has at most one neighbor in
\(t_p\), since two vertices of a
triangle have their third as unique
common neighbor. There are exactly
\(3(10-2)=24\) edges from the
triangle to the twenty-four outside
vertices, so every outside vertex
has exactly one such neighbor.
Inside that neighbor's five-edge
neighborhood, deleting the edge
formed by the other two triangle
vertices leaves four two-point
pairs. The source involution
exchanges those pairs. In each
of the three displayed formulas,
an outside vertex and its image
are adjacent and have the same
neighbor in \(t_p\). They are
therefore precisely the unique
matched pair in that neighborhood.
This proves equality with the
source involution on every vertex.

These six involutions preserve each
set
\[
 O_k=\{I_iK_k:i=0,1,2\}
       \cup\{J_jK_k:j=0,1,2\}.
\]
They act transitively on it: varying
\(p\) sends any \(I_iK_k\) to any
\(J_jK_k\), and composing two such
maps reaches every \(I\)-vertex.
Thus their three outside orbits
are exactly the \(O_k\). The map
\(K_k\mapsto O_k\) has inverse
taking the common endpoint of
the six partial sections. It is
the same three-set recovered from
the cross-components of \(B_{IK}\)
and \(B_{JK}\). This also proves
naturality of its comparison with
the source's orbit construction.
\end{proof}

\begin{corollary}[The stabilizer action, normalizer, and quotient claim]
\label{cg:cor-stabilizer-normality}
Let \(X\) be a bitriangle image and \(\mathcal P_X\)
its unique partition. Put
\[
 K=\operatorname{Stab}_W(\mathcal P_X),\qquad
 H_X=\operatorname{Stab}_W(X).
\]
Then \(H_X\subset K\), \(|K|=1296\),
\(|H_X|=432\), and \([K:H_X]=3\).
The action of \(K\) on the three partition
members has image \(\mathfrak S_3\) and
kernel of order \(216\). It admits a
group-homomorphic section. The subgroup
\(H_X\) is the inverse image of a point
stabilizer \(\mathfrak S_2\) and is
not normal in \(K\). Moreover
\[
 N_W(H_X)=H_X.
\]
Under \(\Psi(w)=\Phi\eta(w)\Phi^{-1}\), put
\(H_X^\Gamma=\Psi(H_X)\). Then
\[
 N_{\operatorname{Aut}(\Gamma)}(H_X^\Gamma)=H_X^\Gamma.
\]
The only subgroup of \(W\) in which \(H_X\) is normal
is \(H_X\) itself.
\end{corollary}
\sourcecredit{Grothendieck, cote~74, physical
page~53 gives the partition-coordinate
stabilizer. Dolgachev, UCSD author draft,
Theorem~9.1.6 on scan~491 gives
the orders \(432\) and \(1296\).
Theorem~9.1.11 on scan~494,
printed page~482, describes the
containing Steiner-complex stabilizer
and calls its quotient by the
conjugate-pair stabilizer cyclic
of order three. The following
calculation checks that quotient
claim through the exact preceding
correspondences \citep{GrothCote74,DolgachevCAGAuthorDraft}.
The same quotient assertion occurs in the published
Theorem~9.1.11, page~432 \citep{Dolgachev2012}.}
\begin{proof}\leavevmode\phantomsection
\label{cg:cor-stabilizer-normality:proof}
The unique partition containing \(X\)
makes \(H_X\) a subgroup of \(K\).
Transport to
\(\mathcal P_0=\{B_{IJ},B_{IK},B_{JK}\}\)
using \(\eta,\Phi\) and the proved
transitivity. The full coordinate
description gives \(|K|=1296\).
Fixing \(B_{IJ}\) allows either
permutation of \(I,J\), fixes \(K\)
as a block, and permits arbitrary
bijections within all three blocks.
Thus
\[
 |H_{IJ}|=2(3!)^3=432.
\]
The block action is the full
\(\mathfrak S_3\), with the
pointwise-block subgroup of order
\((3!)^3=216\) as kernel.
Keeping the three numerical
within-block labels fixed gives
a section from block permutations
to the coordinate group. The
action on the three supporting
part pairs is another faithful
three-point \(\mathfrak S_3\)
action, and the same section
supplies its splitting.

For an explicit normality test,
let \(\tau\) exchange \(I,J\)
and fix \(K\), preserving the
within-part labels. Let \(\sigma\)
cycle \(I\to J\to K\to I\),
again preserving those labels.
Both are the verified coordinate
automorphisms of the full graph
and belong to \(K\).
The element \(\tau\) fixes
\(B_{IJ}\), so \(\tau\in H_{IJ}\).
Its conjugate
\(\sigma\tau\sigma^{-1}\)
exchanges \(J,K\) and fixes
\(I\); it sends \(B_{IJ}\)
to \(B_{IK}\). Therefore it
does not belong to \(H_{IJ}\).
This proves nonnormality within
the exact containing stabilizer.
The exact inverse map to the Weyl group is
\[
 u\longmapsto\eta^{-1}(\Phi^{-1}u\Phi),
 \qquad u\in\operatorname{Aut}(\Gamma).
\]
It sends the two graph elements to
\[
 \widetilde\tau=\eta^{-1}(\Phi^{-1}\tau\Phi),\qquad
 \widetilde\sigma=\eta^{-1}(\Phi^{-1}\sigma\Phi).
\]
Its inverse is \(w\mapsto\Phi\eta(w)\Phi^{-1}\), with
both composites proved in Proposition~\ref{cg:prop-root-action}.
The homomorphism law therefore gives the precise equation
\[
 \widetilde\sigma\widetilde\tau\widetilde\sigma^{-1}
 =\eta^{-1}\bigl(\Phi^{-1}(\sigma\tau\sigma^{-1})\Phi\bigr).
\]
Thus the same failed conjugation lies in the source's actual
Weyl action through the displayed maps on their full domains.

We now determine the full normalizer. Write
\(G_\Gamma=\operatorname{Aut}(\Gamma)\) and first use
the standard image \(B_{IJ}\). Its graph stabilizer
\(H_{IJ}^\Gamma\) contains the actual coordinate action
\[
 A=\operatorname{Sym}(I)\times\operatorname{Sym}(J)
       \times\operatorname{Sym}(K).
\]
The action sends a partial section to the pair of its endpoint
images; its inverse uses the inverse permutation on each block.
It preserves both defining adjacency predicates. Its three
vertex orbits are exactly \(B_{IJ},B_{IK},B_{JK}\): each
support is preserved, and arbitrary endpoints on a fixed support
can be carried to arbitrary target endpoints by the two independent
block permutations. Each orbit has nine elements.

The already displayed exchange \(\tau\in H_{IJ}^\Gamma\)
preserves \(B_{IJ}\) and exchanges \(B_{IK},B_{JK}\).
Every \(H_{IJ}^\Gamma\)-invariant nine-element vertex subset
is a union of \(A\)-orbits, hence one of those three blocks.
Invariance under \(\tau\) excludes the latter two, so the
unique such subset is \(B_{IJ}\).

For \(g\in N_{G_\Gamma}(H_{IJ}^\Gamma)\) and
\(h\in H_{IJ}^\Gamma\), the conjugation identity gives
\[
 h(gB_{IJ})=g\bigl((g^{-1}hg)B_{IJ}\bigr)=gB_{IJ}.
\]
Thus \(gB_{IJ}\) is an invariant nine-element set, and the
proved uniqueness makes it \(B_{IJ}\). This puts \(g\) in
\(H_{IJ}^\Gamma\). Conversely every member of that subgroup
normalizes it: closure gives one conjugation inclusion and
the inverse member gives the reverse inclusion. Therefore
\(N_{G_\Gamma}(H_{IJ}^\Gamma)=H_{IJ}^\Gamma\).

The same graph transport used above carries this equality to
every image. Explicitly, an automorphism \(t\) taking one
image to another gives the inverse subgroup maps
\(h\mapsto tht^{-1}\) and \(h'\mapsto t^{-1}h't\).
Substitution in the equation defining a normalizer shows that
these maps also restrict to inverse maps between the normalizers:
\[
 N_{G_\Gamma}(tH_{IJ}^\Gamma t^{-1})
    =tN_{G_\Gamma}(H_{IJ}^\Gamma)t^{-1}.
\]
Their two composites and homomorphism laws follow by cancellation.
This proves the asserted graph equality for \(H_X^\Gamma\).

Finally \(\Psi\) and its inverse from
Proposition~\ref{cg:prop-root-action} satisfy
\[
 \Psi(wH_Xw^{-1})
   =\Psi(w)H_X^\Gamma\Psi(w)^{-1}.
\]
Their restrictions therefore give inverse group maps between
the two normalizers, and between their stabilizer subgroups.
The graph equality transports to \(N_W(H_X)=H_X\).
Every element of a subgroup in which \(H_X\) is normal
belongs, by that defining conjugation equality, to this
normalizer. Such a subgroup is consequently contained in
\(H_X\), and it already contains \(H_X\); it equals \(H_X\).
This excludes a quotient-group interpretation for every
strict overgroup of the source's actual conjugate-pair stabilizer.

The corresponding three-element
object is the coset set, with
the exact equivariant map
\[
 K/H_X\longrightarrow\mathcal P_X,\qquad
 gH_X\longmapsto gX.
\]
Equal cosets give equal images.
Equal images mean that the two
representatives differ by an
element fixing \(X\), so give
equal cosets. The transitive
three-point coordinate action
proves surjectivity. Its inverse
chooses any element carrying
\(X\) to the indicated image
and takes its coset; the preceding
equivalence makes that independent
of the choice. Both composites
are the identity.

The maps from conjugate pairs
to bitriangles and from Steiner
complexes to partitions have
already been proved equivariant
and invertible. Hence they
identify the source stabilizers
with exactly \(H_X\subset K\).
The index is three, but
nonnormality excludes the asserted
quotient group \(K/H_X\) of
order three. The proved replacement
is its three-point coset action,
whose permutation image is
\(\mathfrak S_3\), with the
explicit kernel and section above.
\end{proof}
\chapter{Incidence, manifold links, and flag varieties}
\label{ch:cote76-incidence-links}

We study the incidence, realization, counting, and orientation questions
in Grothendieck's cote~76. We keep the rank of each face and the degree
of each endpoint map visible, and we give inverse maps for every
realization and recovery used below.

\begin{itemize}
\item We ask which parent face, incidence axiom, and endpoint maps
define an elementary flag change and its recovered vertex relation.
Propositions~\ref{c76:prop-parent-face} and
\ref{c76:prop-first-flag-change} identify the rank-two interval and the
two-vertex involution. Lemma~\ref{c76:lem-triangle-endpoints} and
Proposition~\ref{c76:prop-endpoint-order} prove the degree-sensitive
endpoint identities and the sufficient triangle-filling criterion.
The maps in Section~\ref{c76:ordered-recovery-maps} apply the ordered-face
equivalence already proved in Theorem~\ref{io:thm-ordered-simplices}.

\item We ask which strict intervals determine manifold neighborhoods.
Theorems~\ref{c76:vertex-link} and
\ref{c76:strict-interval-pl-criterion} identify the vertex link with the
join of the strict lower and upper order complexes and prove the exact
closed PL manifold criterion. Proposition~\ref{c76:prop-lower-spheres-not-sufficient}
gives a \(128\)-element poset satisfying every specified incidence axiom
and every fixed-partial-flag connectivity requirement, with spherical
lower complexes and a nonmanifold apex. Theorem~\ref{c76:regular-cell-reconstruction}
gives the regular-CW reconstruction with its characteristic maps.
Proposition~\ref{c76:interval-homology-necessity} proves the necessary
integral homology conditions. Proposition~\ref{c76:prop-lower-spheres-not-necessary}
uses the Poincare sphere and Cannon's double-suspension theorem to give
a topological five-sphere with a nonspherical rank-four lower complex,
while satisfying every specified incidence and fixed-face flag axiom.
We give the explicit comparisons with
Theorems~\ref{io:thm-realization}, \ref{io:thm-lower-spheres}, and
\ref{io:thm-topological-control}.

\item We ask how the flag polynomial, its reciprocal, and the finite
group counts are related. For a split semisimple root datum,
Proposition~\ref{c76:prop-split-flag-counts} proves
\[
\begin{aligned}
P_{G_{\mathbf C}/B_{\mathbf C}}(T)
&=\sum_{w\in W}T^{2\ell(w)}
=\frac{\prod_i(1-T^{2d_i})}{(1-T^2)^r},\\
\#G(\mathbf F_q)&=q^N\prod_i(q^{d_i}-1).
\end{aligned}
\]
The proof uses explicit Bruhat coordinates, the finite Weyl
length--degree identity, and the cohomology filtration maps.
Proposition~\ref{c76:prop-four-matrix-groups} supplies the four matrix-group
orders and the homomorphism from \(\operatorname{SL}_2\) to
\(\operatorname{PGL}_2\), including its kernel and determinant-square image.

\item We ask how the face poset determines the two orientation parts
of the flag graph. Proposition~\ref{c76:prop-flag-orientations} identifies
them with the two determinant-line rays and proves that exactly the
non-top rank changes exchange the parts.
Proposition~\ref{c76:prop-poset-orientation-natural} constructs the
piecewise-linear map attached to every face-poset isomorphism, its
inverse, and its induced orientation map. We retain the explicit
zero-dimensional convention and prove naturality under composition.

\item For the passage from a flag to an oriented manifold
see \S\ref{ows:sec}. The sign of a linear map becomes
the local degree in a chart. Theorem~\ref{ows:thm-unique}
explains how the rule at a cut fixes the signs in all
dimensions.
\end{itemize}

\sourcecredit{We credit Grothendieck's mathematical questions and
manuscript constructions at their individual physical-page and printed-folio
locators below \citep{GrothCote76}. We preserve the stated uncertainty
of the overwritten parent subscript and the no-loop marginal subscript.
The PL link results are due to Rourke and Sanderson, the regular-CW characterization to Bj\"orner, and the double-suspension input to Edwards and Cannon. The split-group, reflection-invariant, and cohomological inputs are credited in their proofs.}

\section{Face intervals and endpoint conventions}

We first specify the intervals that define an elementary change of a flag.
For a finite ranked poset \(P\), we write
\[
 P_r=\{x\in P:\operatorname{rk}(x)=r\},\qquad
 F(x)=P_{<x},\qquad F(x)_r=P_{<x}\cap P_r.
\]
We use ranks \(0,\ldots,n\), and every strict inequality increases rank.
For comparable elements \(a<x\) of ranks \(r-2\) and \(r\), respectively,
the intermediate faces form the actual open interval
\[
 I(a,x)=\{y\in P:a<y<x\}.
\]
The rank condition makes every element of this interval have rank \(r-1\).

\begin{proposition}[The parent face in a rank-two interval]
\label{c76:prop-parent-face}
For \(r\geq2\), the maps
\[
 I(a,x)\longleftrightarrow
 \{y\in F(x)_{r-1}:a<y\},\qquad y\longmapsto y
\]
are inverse. For every \(z\in P_1\), we have \(F(z)_{r-1}=\varnothing\).
In the nonempty face poset of a triangle, the interval from a vertex to
the triangle has exactly two elements, whereas the latter expression
remains empty for every rank-one parent.
\end{proposition}
\sourcecredit{We compare the incidence clause of Axiom~2 in
Grothendieck's cote~76, scan~4, archive sheet~3
\citep{GrothCote76}. The second parent subscript is overwritten in the facsimile. The reading remains uncertain; the displayed interval calculation determines the parent required by the axiom.
}
\begin{proof}\leavevmode\phantomsection\label{c76:prop-parent-face:proof}
For \(y\in I(a,x)\), strict rank increase gives
\(r-2<\operatorname{rk}(y)<r\), hence
\(\operatorname{rk}(y)=r-1\). Thus \(y\) belongs to the set on the
right. Conversely, membership on the right includes \(a<y<x\).
Both maps preserve the element itself, so both composites are the identity.
An element strictly below a rank-one element has rank zero.
Since \(r-1\geq1\), no such element belongs to \(P_{r-1}\).

For the explicit control, take the nonempty subsets of
\(\{0,1,2\}\), ordered by inclusion, and give a subset \(S\)
rank \(|S|-1\). Set \(a=\{0\}\) and \(x=\{0,1,2\}\).
The intermediate subsets are exactly \(\{0,1\}\) and \(\{0,2\}\).
For \(z=\{0,1\}\), the strict lower elements are \(\{0\}\) and
\(\{1\}\), both of rank zero. The same calculation applies to
each edge. The unique map from the empty set to the two-element
interval has no inverse, since its image contains neither interval
element. This gives a direct test of the two written parent indices.
\end{proof}

\begin{proposition}[The axiom defining the first flag change]
\label{c76:prop-first-flag-change}
Suppose that every element of \(P_1\) has exactly two rank-zero
predecessors. For a maximal flag
\(d=(x_0<x_1<\cdots<x_n)\), with \(n\geq1\), let \(x'_0\)
be the unique rank-zero predecessor of \(x_1\) other than \(x_0\).
Then
\[
 \sigma_0(d)=(x'_0<x_1<\cdots<x_n)
\]
is a fixed-point-free involution. Its inverse is the same operation.
The rank-two interval axiom alone permits a rank-one face with
three vertices and does not determine this unique replacement.
\end{proposition}
\sourcecredit{The two-vertex assertion is Axiom~3 on cote~76,
scan~4, archive sheet~3. The subsequent definition of
\(\sigma_0\) visibly cites Axiom~2 on that same page
\citep{GrothCote76}. We use Axiom~3.}
\begin{proof}\leavevmode\phantomsection\label{c76:prop-first-flag-change:proof}
The two predecessors of \(x_1\) are exactly \(x_0,x'_0\).
Transitivity gives \(x'_0<x_j\) for all \(j\geq1\), so the
replacement is a flag. Applying the same rule to \(x'_0\)
returns \(x_0\). The two flags differ at rank zero, proving
both the inverse identity and the absence of a fixed flag.

For the control, use three rank-zero elements \(a,b,c\) and
one rank-one element \(e\), with exactly the strict relations
\(a<e,b<e,c<e\). Every element extends to a maximal flag of
ranks zero and one, and both adjacent incidence projections are
surjective. There are no elements of rank two and no intervals
whose endpoints have rank difference two, so the rank-two
interval axiom holds. The flag \((a<e)\) has the two alternative
rank-zero completions \((b<e)\) and \((c<e)\). Neither is
selected by that axiom. Equivalently, a fixed-point-free involution
on these three flags would partition them into two-element orbits,
whose union has even cardinality, contradicting their cardinality
three. Thus the two-vertex axiom supplies precisely the missing
replacement rule.
\end{proof}

\subsection{The two endpoints and the long edge}

We now use the category \(\Delta_{\mathrm{inj}}\) of nonempty
finite totally ordered sets and strictly increasing maps. We take
\([m]=\{0,\ldots,m\}\). A semisimplicial set is a functor
\(D:\Delta_{\mathrm{inj}}^{\mathrm{op}}\to\mathrm{Set}\).
We compare the degreewise data on the standard
objects \([m]\). For any nonempty finite totally ordered set \(A\),
let \(e_A:[|A|-1]\to A\) be its unique increasing bijection.
Its inverse sends \(a\in A\) to the number of elements strictly
below \(a\). The maps \(D(e_A)\) and \(D(e_A^{-1})\) are inverse
by functoriality. Conversely, degreewise data extend to arbitrary
ordered sets by setting \(D(A)=D_{|A|-1}\) and using the pullback
along \(e_B^{-1}ue_A\) for an increasing map \(u:A\to B\).
Composition follows by cancellation of \(e_Be_B^{-1}\), and the
preceding inverse maps identify this extension with the original
functor. We use these specified maps whenever arbitrary finite
ordered objects replace the standard representatives.

For \(m\geq1\) and \(0\leq i\leq m\), let
\(\iota_i^{(m)}:[m-1]\hookrightarrow[m]\) omit \(i\), and put
\(d_i^{(m)}=D(\iota_i^{(m)})\). We retain the
degree when two conventions have to be compared. The endpoint
maps of an edge are
\[
 \epsilon_0=d_1^{(1)},\qquad \epsilon_1=d_0^{(1)}.
\]
Thus \(\epsilon_0\) reads the first vertex and \(\epsilon_1\)
reads the second vertex. For a triangle \(u\in D_2\), the
first, last and long edges are respectively
\[
 a=d_2^{(2)}u,\qquad b=d_0^{(2)}u,\qquad h=d_1^{(2)}u.
\]

We compare these names with the local displays of cote~76,
scans~23--25, archive sheets~22--24
\citep{GrothCote76}. The text on scan~24 calls
\(\delta_0\) the first endpoint and \(\delta_1\) the second.
Its triangle calculation on scan~23 uses
\(\delta_2u=a\), \(\delta_0u=b\) and \(\delta_1u=h\).
The complete translation at the degrees used there is
\[
 \begin{array}{c|cc}
 \text{degree }1&\delta_0^{(1)}=d_1^{(1)}&
                         \delta_1^{(1)}=d_0^{(1)}\\[2pt]
 \text{degree }2&\delta_i^{(2)}=d_i^{(2)}\quad(0\leq i\leq2).
 \end{array}
\]
Its inverse interchanges the two degree-one names and leaves the
three degree-two names fixed. The two substitutions therefore
compose to the identity on every named map. In particular we
do not apply an unqualified index reversal to a composite.

\begin{lemma}[Endpoint identities for a triangle]
\label{c76:lem-triangle-endpoints}
With the preceding conventions, we have
\[
 \epsilon_1d_2^{(2)}=\epsilon_0d_0^{(2)},\qquad
 \epsilon_0d_1^{(2)}=\epsilon_0d_2^{(2)},\qquad
 \epsilon_1d_1^{(2)}=\epsilon_1d_0^{(2)}.
\]
Consequently \((a,b)\) is a composable pair of edges, and
\(h\) has the first endpoint of \(a\) and the last endpoint
of \(b\).
\end{lemma}
\sourcecredit{We write the exact degree-sensitive endpoint
calculation in Grothendieck's transitivity proof, cote~76,
scan~23, archive sheet~22 \citep{GrothCote76}.}
\begin{proof}\leavevmode\phantomsection\label{c76:lem-triangle-endpoints:proof}
For \(m\geq2\) and \(0\leq i<j\leq m\), the two strictly
increasing maps from \([m-2]\) to \([m]\) whose images omit
\(i,j\) are equal:
\[
 \iota_j^{(m)}\iota_i^{(m-1)}
 =\iota_i^{(m)}\iota_{j-1}^{(m-1)}.
\] Applying the contravariant functor gives
\[
 d_i^{(m-1)}d_j^{(m)}=d_{j-1}^{(m-1)}d_i^{(m)}.
\]
In degree two the three required instances are
\[
 d_0^{(1)}d_2^{(2)}=d_1^{(1)}d_0^{(2)},\qquad
 d_1^{(1)}d_2^{(2)}=d_1^{(1)}d_1^{(2)},\qquad
 d_0^{(1)}d_1^{(2)}=d_0^{(1)}d_0^{(2)}.
\]
Substituting the two endpoint definitions proves the displayed
identities. Equivalently, for the three vertex injections
\(v_j:[0]\hookrightarrow[2]\), each side reads exactly the
same element \(D(v_j)(u)\). The explicit translation just
given carries the last two identities to the two composites
written with \(\delta_0,\delta_1,\delta_2\) in the manuscript;
its inverse recovers these degree-tagged identities.
\end{proof}

\begin{proposition}[The recovered order and its endpoint test]
\label{c76:prop-endpoint-order}
Suppose that each simplex has distinct vertices. Define a
relation on \(D_0\) by
\[
 x\prec y\quad\Longleftrightarrow\quad
 \exists e\in D_1:\epsilon_0(e)=x,\quad\epsilon_1(e)=y.
\]
Assume that the map
\[
 D_2\longrightarrow
 D_1\mathbin{\times}_{\epsilon_1,D_0,\epsilon_0}D_1,
 \qquad u\longmapsto(d_2^{(2)}u,d_0^{(2)}u)
\]
is surjective, so every composable pair has a triangle filling.
Then \(\prec\) is a strict partial order, and its reflexive
closure is a partial order. The long edge supplies the transitivity
witness. The loop obstruction is
\(\epsilon_0(e)=\epsilon_1(e)\); replacing its second
endpoint by \(\epsilon_0(e)\) makes it hold for every edge
at its first vertex and does not test a loop.
\end{proposition}
\sourcecredit{We follow the transitivity and no-loop arguments
on cote~76, scan~23, and the recovery formula on
scan~25 \citep{GrothCote76}. The transitivity
criterion and triangle-boundary control also appear in
\citep[Theorem~57.5, p.~288]{Hua2026}, with the AI proof credited there. The recovery formula on
scan~25 visibly writes \(\delta_0\) at both endpoint positions. The second
subscript in the no-loop marginal note on scan~23
remains uncertain; the endpoint criterion is the one proved here. }
\begin{proof}\leavevmode\phantomsection\label{c76:prop-endpoint-order:proof}
Distinct vertices of an edge give
\(\epsilon_0(e)\ne\epsilon_1(e)\), proving irreflexivity.
Given \(x\prec y\prec z\), choose the two witnessing edges
\(a,b\). They are a composable pair. A filling \(u\) has
\(d_2^{(2)}u=a\) and \(d_0^{(2)}u=b\). By
Lemma~\ref{c76:lem-triangle-endpoints}, its long edge
\(d_1^{(2)}u\) has endpoints \(x,z\). Hence \(x\prec z\).
Transitivity and irreflexivity prohibit simultaneous
\(x\prec y\) and \(y\prec x\), since their composite
would give \(x\prec x\). Adding equality therefore gives
a reflexive, transitive, antisymmetric relation.

For the endpoint test, take one edge with vertices \(0,1\).
The actual map from its two vertex positions is
\[
 \{0,1\}\longrightarrow D_0,\qquad
 0\longmapsto0,\quad1\longmapsto1.
\]
Its inverse on its image is the same label map.
The repeated-first-endpoint map instead sends both positions
to \(0\). It has no inverse on the two positions, since
the two distinct inputs have the same image. The equation
\(\epsilon_0(e)=\epsilon_0(e)=0\) holds, while
\(\epsilon_0(e)=\epsilon_1(e)\) fails. This directly
tests both the endpoint extraction and the no-loop criterion.

We also specify the scope of triangle filling. Use the
semisimplicial set with vertices \(0,1,2\), edges
\((0,1),(1,2),(0,2)\), their displayed endpoints, and no
higher simplices. Its relation is exactly the transitive
strict order \(0\prec1\prec2\). The composable pair
\(((0,1),(1,2))\) has no triangle preimage because
\(D_2=\varnothing\). Thus, on this particular semisimplicial set, transitivity of
the edge relation holds and triangle filling fails. To specify
the comparison maps, let \(E\) denote this example and let
\(N\) be the strict-chain semisimplicial set of
\(0<1<2\). The map \(E\to N\) is the identity in degrees
zero and one and the unique map from the empty set in each
higher degree. It commutes with every face map. It has no
inverse because \(N_2\) has one element and \(E_2\) is empty.
The two edge relations are nevertheless exactly the same,
with the identity map and its inverse on their three vertices.
Hence forgetting the higher simplices sends both examples to
the same transitive relation. We retain filling as the
sufficient condition used by the manuscript's proof and do
not replace its separately stated transitivity condition by
an equivalence with filling.
\end{proof}

\subsection{The degree-sensitive recovery maps}
\label{c76:ordered-recovery-maps}

We apply Theorem~\ref{io:thm-ordered-simplices} and
Proposition~\ref{io:prop-global-orders} to the endpoint convention just
proved. The transitive-edge criterion and the triangle-boundary control
also occur in \citep[Theorem~57.5, p.~288]{Hua2026}.
We use the AI proof credited there.
We record the exact object maps needed for the comparison with cote~76,
scans~21--25, archive sheets~20--24 \citep{GrothCote76}.

For a finite Boolean incidence poset \(Q\), let \(V(q)\) be the actual
minimal elements of \(Q_{\leq q}\). In that principal ideal the inverse
face-subset maps of Theorem~\ref{io:thm-ordered-simplices} are
\[
 p\longmapsto V(p),\qquad
 S\longmapsto p(q,S),\qquad
 p(q,V(p))=p,\quad V(p(q,S))=S.
\]
Here \(S\) is nonempty and contained in \(V(q)\); uniqueness is inside
\(Q_{\leq q}\). Give the minimal elements the strict partial order of
Proposition~\ref{io:prop-global-orders}, total on every \(V(q)\), with
comparable pairs exactly those occurring in an actual edge. Its ordered
simplex construction has
\[
 D_m=\{q:|V(q)|=m+1\},\qquad
 u^*(q)=p\bigl(q,\{v_{u(0)},\ldots,v_{u(j)}\}\bigr)
\]
for \(V(q)=\{v_0<\cdots<v_m\}\) and
\(u:[j]\hookrightarrow[m]\). Each actual edge gives its ordered
endpoint pair. Conversely a comparable pair lies in an edge by the
stated pair condition. Thus the recovered relation equals the original
relation on each pair of vertices.

Starting from a semisimplicial set \(D\) with distinct vertices in
each simplex and transitive edge relation, its actual face poset is the disjoint union
\[
 Q_D=\coprod_{m\geq0}\{m\}\times D_m,
 \qquad
 (j,a)\leq(m,b)\ \Longleftrightarrow\
 \exists u:[j]\hookrightarrow[m],\ D(u)b=a.
\]
Distinct vertices make the face injection unique for fixed source and
target simplex labels: its image is the vertex subset of that face.
For \(b\in D_m\) and \(\varnothing\ne S\subseteq[m]\), put
\(j=|S|-1\) and let \(\iota_S:[j]\hookrightarrow[m]\) be the unique
increasing map with image \(S\). The inverse Boolean-face maps are
\[
 S\longmapsto(|S|-1,D(\iota_S)b),\qquad
 (j,D(\iota_S)b)\longmapsto S.
\]
We retain the degree in the label even when the underlying sets
\(D_j,D_m\) share some names. For the reconstructed semisimplicial
set \(D'\), the comparison and inverse are
\[
 g_m:D_m\longrightarrow D'_m,\quad a\longmapsto(m,a),
 \qquad g_m^{-1}(m,a)=a.
\]
For every increasing injection \(u:[j]\hookrightarrow[m]\),
\[
 D'(u)g_m(a)=(j,D(u)a)=g_jD(u)(a).
\]
This identity proves compatibility with each face operation in both
directions. Starting instead from \(Q\), the inverse order maps are
\[
 q\longmapsto(|V(q)|-1,q),\qquad (|V(q)|-1,q)\longmapsto q.
\]
The face-subset formula proves that they preserve and reflect order.
For arbitrary finite ordered objects, the increasing enumerations
\(e_A\) and their inverses defined above give the corresponding
inverse comparisons. These formulas implement the existing equivalence
with the degree and endpoint names used on the manuscript pages.

\section{Strict intervals, regular cells, and manifold neighborhoods}\label{c76:topology-section}
We work with a nonempty finite poset \(P\), a rank function with values \(0,\ldots,n\), and maximal chains containing one element of each rank. We use \(n\geq0\). The stipulated predecessor and successor axioms ensure that each element extends in both directions to such a maximal chain. For \(x\) of rank \(r\), we write
\[
 L_x=\Delta(P_{<x}),\qquad U_x=\Delta(P_{>x}),\qquad K=\Delta P.
\]
We regard every simplicial complex as containing the empty simplex. The complex with no vertices and only the empty simplex has empty realization and serves as \(S^{-1}\) in joins. A chain of \(k+1\) elements is a \(k\)-simplex. The dimensions of \(L_x\) and \(U_x\) are respectively \(r-1\) and \(n-r-1\), including the empty cases. We use augmented homology, with \(\widetilde H_{-1}(\varnothing;\mathbf Z)=\mathbf Z\).

We use the PL structure determined by a finite simplicial complex when we call its realization a PL manifold. A closed manifold means a compact manifold without boundary; we do not require connectedness. We define a PL \(d\)-sphere as a polyhedron PL homeomorphic to the boundary of the \((d+1)\)-dimensional crosspolytope, with the preceding convention in dimension \(-1\).

We use the following incidence and flag axioms when discussing the manuscript's proposed criterion. We state them in full. A maximal flag is a chain \((x_0<\cdots<x_n)\) with \(\operatorname{rk}(x_i)=i\). An elementary change replaces exactly one entry by a different element of the same rank and keeps a maximal flag.
\begin{enumerate}
\item Every element of positive rank has a predecessor of the preceding rank.
\item Every element of rank below \(n\) has a successor of the following rank.
\item For \(a<b\) with \(\operatorname{rk}(b)=\operatorname{rk}(a)+2\), the strict interval \((a,b)\) has exactly two elements.
\item Every rank-one element has exactly two rank-zero predecessors.
\item For \(n\geq1\), every rank-\((n-1)\) element has exactly two rank-\(n\) successors.
\item For each fixed element \(x\), the graph of maximal flags containing \(x\), joined by elementary changes at ranks other than \(\operatorname{rk}(x)\), is connected.
\end{enumerate}
We assume throughout that every cover raises rank by one. The bottom and top two-incidence axioms are vacuous in dimension zero. We call the last requirement the fixed-face flag axiom. In Proposition~\ref{c76:prop-lower-spheres-not-sufficient}, we also verify the stronger requirement for every fixed partial flag: all its entries remain fixed along the connecting path. We do not assume that strengthening when proving a consequence of the stated fixed-face axiom.

The manuscript defines realization by chains on scan~\(005\), archive sheet~\(4\), and proposes its manifold criterion on scan~\(007\), archive sheet~\(6\). The single-face orbit condition and the separate partial-flag question occur on scan~\(004\), archive sheet~\(3\). We retain these exact scopes in the results below. \cite[scans~4, 5, and 7; archive sheets~3, 4, and 6]{GrothCote76}

We use the realization, interval-link, and double-suspension results of
Theorems~\ref{io:thm-realization}, \ref{io:thm-lower-spheres}, and
\ref{io:thm-topological-control}, with their classical source credits.
Here we give the strict lower-and-upper criterion and check the manuscript's
complete incidence and fixed-face flag requirements in the two displayed
constructions. We give the exact maps to the Chapter~\ref{ch:incidence-order}
constructions where they enter below.

\section{The link formula, including every coordinate map}
\begin{theorem}\label{c76:vertex-link}
For every \(x\in P\), we have the exact simplicial isomorphism
\[
 \operatorname{lk}_K\{x\}\ \xrightarrow{\ \phi_x\ }\ L_x*U_x,
 \qquad C\longmapsto(C\cap P_{<x},\,C\cap P_{>x}).
\]
Its inverse takes \((A,B)\) to \(A\cup B\). On vertices both maps preserve the poset label.
\end{theorem}
\sourcecredit{We use the simplicial join, simplex-link, and join-of-maps definitions in Rourke and Sanderson, Exercises~2.22(2)--(5), p.~23 \citep{RourkeSanderson1972}. Splitting a chain at its vertex applies those definitions to an order complex; the proof supplies the coordinate inverse. The maximal-chain interval map in Theorem~\ref{io:thm-lower-spheres} is the restriction described after Theorem~\ref{c76:strict-interval-pl-criterion}.}
\begin{proof}\leavevmode\phantomsection\label{c76:vertex-link:proof}
We first check the definitions. A simplex of the left side is a chain \(C\), not containing \(x\), for which \(C\cup\{x\}\) is a chain. Every element of \(C\) is therefore comparable with \(x\), and its strict inequality places it in exactly one of the two indicated subsets. Both subsets are chains. Conversely, for chains \(A\subset P_{<x}\) and \(B\subset P_{>x}\), every \(a\in A\) and \(b\in B\) satisfy \(a<x<b\). Thus \(A\cup\{x\}\cup B\) is a chain. The two displayed operations compose to the identity, including empty chains, and commute with passage to faces.

We realize a finite complex on a vertex set \(V\) as the vectors
\[
 (\lambda_v)_{v\in V}\in\mathbf R^V,
 \qquad \lambda_v\geq0,\quad\sum_v\lambda_v=1,
 \quad\operatorname{supp}(\lambda)\text{ a simplex}.
\]
For nonempty \(|L_x|\) and \(|U_x|\), we write their topological join as the quotient of
\( |L_x|\times|U_x|\times[0,1]\), with the upper coordinate forgotten at \(t=0\) and the lower coordinate forgotten at \(t=1\). The map to the link realization is
\[
 J_x([a,b,t])_y=
 \begin{cases}
 (1-t)a_y,&y<x,\\
 tb_y,&y>x.
 \end{cases}
\]
The inverse is determined by
\[
 t=\sum_{y>x}\lambda_y,\qquad
 a_y=\frac{\lambda_y}{1-t}\quad(t<1),\qquad
 b_y=\frac{\lambda_y}{t}\quad(t>0).
\]
At the two endpoints the omitted coordinate is exactly the coordinate forgotten by the quotient. These formulas prove both composites equal the identity. The forward map is continuous and affine on each join simplex. The inverse is continuous on the quotient because the forward continuous bijection has compact source and Hausdorff target. On each closed join simplex we also obtain a PL inverse by the identical vertex correspondence and its affine inverse.

When \(L_x\) has no vertices, the join convention gives \(L_x*U_x=U_x\); the coordinate map and inverse are the identity on the upper coordinates. We use the analogous identity when \(U_x\) is empty. When both are empty, both realizations are empty and both maps are the unique empty map.
\end{proof}

\section{A proved PL criterion in strict intervals}
We first state the classical local PL fact used in both directions and give its chart and normal-section maps explicitly.

\begin{lemma}[PL links and charts]\label{c76:pl-link-chart-lemma}
For a finite pure \(d\)-complex \(C\), the following assertions hold.
\begin{enumerate}
\item We obtain a PL chart at every point when every vertex link is a PL \((d-1)\)-sphere.
\item In a PL \(d\)-manifold without boundary, the link of each \(k\)-simplex in any compatible finite triangulation is a PL \((d-k-1)\)-sphere.
\end{enumerate}
\end{lemma}
\sourcecredit{We use the PL link theorem already invoked in Theorem~\ref{io:thm-lower-spheres}. Rourke and Sanderson prove PL invariance of vertex links by pseudo-radial subdivision in Lemma~2.19, p.~21; their Exercises~2.21(1), p.~22, and~2.24(4), p.~24, give the vertex-chart criterion and simplex-link conclusion. Their convention on p.~7 specifies PL maps and homeomorphisms throughout these assertions \citep{RourkeSanderson1972}. The following cone and affine-section formulas make that method explicit in our coordinates.}
\begin{proof}\leavevmode\phantomsection\label{c76:pl-link-chart-lemma:proof}
For \(d>0\), a point of the open star of a vertex \(v\) has the unique form
\[
 (1-t)v+t z,\qquad 0\leq t<1,\quad z\in|\operatorname{lk}_Cv|,
\]
with \(z\) forgotten at \(t=0\). We choose a PL homeomorphism
\(h:|\operatorname{lk}_Cv|\longrightarrow\partial\Diamond^d\), where
\(\Diamond^d=\{u\in\mathbf R^d:\|u\|_1\leq1\}\).
We define the chart by
\[
 (1-t)v+t z\longmapsto t h(z).
\]
Its inverse sends \(u\ne0\) to
\[
 (1-\|u\|_1)v+\|u\|_1h^{-1}\left(\frac{u}{\|u\|_1}\right)
\]
and sends \(0\) to \(v\). Coning a triangulation on which \(h\) and \(h^{-1}\) are affine proves that these maps are PL; the formulas prove their inverse relations. Their image is the open subset \(\operatorname{int}\Diamond^d\) of \(\mathbf R^d\). The open stars cover \(|C|\). For \(d=0\), the same assertion is the chart from a one-point open star to \(\mathbf R^0\).

For the second assertion, we choose a point \(p\) in the relative interior of the given simplex \(\sigma\) and a PL chart near \(p\). We subdivide the triangulation in that chart so the chart is affine on every simplex. We choose \(p\) in the interior of a \(k\)-simplex of this subdivision contained in \(\operatorname{int}\sigma\). Its image lies in a \(k\)-dimensional affine plane \(E\). We translate the image of \(p\) to zero.

We describe the normal sections in coordinates. Before subdivision, the tangent cone to each coface \(\sigma\cup\tau\), modulo the vector space parallel to \(\sigma\), is the cone generated by the classes of
\(e_w-p\), \(w\in\tau\). Its section at sum of the coefficients of these generators equal to one is precisely the simplex \(\tau\). The sections of these cones glue by their common faces to \(|\operatorname{lk}_C\sigma|\). Subdivision refines these cones and subdivides their sections. Because the chart is affine on each subdivided cone, it induces invertible linear maps on these normal cones, with compatible restrictions on their faces. In the target, quotienting by the vector space parallel to \(E\) gives a complete polyhedral fan in \(\mathbf R^{d-k}\): completeness follows from the fact that the chart image contains an open neighborhood of zero. Intersections of its cones are their common faces because the original triangulation has that property and the chart is injective.

We take a common finite subdivision of that fan and the cones over the faces of \(\partial\Diamond^{d-k}\), and triangulate every cone coherently. On each ray of the resulting simplicial fan, we let \(a_i\) be its intersection with the normal section coming from the link and \(b_i\) its intersection with \(\partial\Diamond^{d-k}\). On each section simplex we use
\[
 \sum_i s_i a_i\longmapsto\sum_i s_i b_i,
 \qquad s_i\geq0,\quad\sum_i s_i=1.
\]
The inverse uses the same coefficients and sends \(\sum_i s_i b_i\) to \(\sum_i s_i a_i\). The maps agree on common faces, so they give inverse PL homeomorphisms. This proves the claimed PL sphere. We use the empty normal section when \(k=d\).
\end{proof}

\begin{theorem}\label{c76:strict-interval-pl-criterion}
Under the stated finite purity and rank hypotheses, the following three conditions are equivalent:
\begin{align*}
\textup{(a)}\quad&|\Delta P|\text{ is a closed PL }n\text{-manifold};\\
\textup{(b)}\quad&L_x*U_x\text{ is a PL }(n-1)\text{-sphere for every }x;\\
\textup{(c)}\quad&L_x\text{ is a PL }(\operatorname{rk}(x)-1)\text{-sphere and }\\
&U_x\text{ is a PL }(n-\operatorname{rk}(x)-1)\text{-sphere for every }x.
\end{align*}
We require no incidence or flag axiom beyond the purity and rank hypotheses for these equivalences.
\end{theorem}
\sourcecredit{We assemble this criterion from the preceding chain maps and the classical PL link theorem. The join-of-spheres rule and the recovery of sphere factors from a PL sphere join are also stated by Rourke and Sanderson in Proposition~2.23, pp.~23--24, and Exercise~2.24(5), p.~24 \citep{RourkeSanderson1972}. We prove the factor maps below by taking the link of an actual maximal simplex.}
\begin{proof}\leavevmode\phantomsection\label{c76:strict-interval-pl-criterion:proof}
We obtain \(\textup{(a)}\Rightarrow\textup{(b)}\) from the simplex-link assertion of Lemma~\ref{c76:pl-link-chart-lemma} at the vertex \(x\) and the exact map of Theorem~\ref{c76:vertex-link}. We obtain \(\textup{(b)}\Rightarrow\textup{(a)}\) from the chart assertion of the lemma. Finiteness gives compactness, and the exhibited charts have no boundary.

We prove \(\textup{(b)}\Rightarrow\textup{(c)}\) by identifying actual links in the join. We choose a maximal simplex \(\beta\) of \(U_x\). On simplices we have
\[
 \operatorname{lk}_{L_x*U_x}\beta=L_x*\operatorname{lk}_{U_x}\beta=L_x.
\]
Indeed, a simplex on the left has a lower part in \(L_x\) and an upper part disjoint from \(\beta\) that can be adjoined to \(\beta\). Maximality forces that upper part to be empty. Thus the displayed isomorphism and inverse are the identity on the lower vertices, including barycentric coordinates. Purity gives \(\dim\beta=n-r-1\), so Lemma~\ref{c76:pl-link-chart-lemma} gives a PL \((r-1)\)-sphere. When \(U_x\) is empty, the join already equals \(L_x\). We interchange the factors and choose a maximal simplex of \(L_x\) to obtain the asserted sphere for \(U_x\), with the analogous empty case.

For \(\textup{(c)}\Rightarrow\textup{(b)}\), we choose PL homeomorphisms to \(\partial\Diamond^r\) and \(\partial\Diamond^{n-r}\). Their join is PL: on subdivisions it sends every join simplex affinely by its vertex values, and the inverse is the join of the two inverse maps. The simplicial identity
\[
 \partial\Diamond^r*\partial\Diamond^{n-r}
 =\partial\Diamond^n
\]
uses the vertex sets \(\{\pm e_1,\ldots,\pm e_r\}\) and
\(\{\pm e_{r+1},\ldots,\pm e_n\}\). A simplex on either side consists of vertices containing no opposite pair; this proves the identity and its inverse on simplices and their barycentric coordinates. We include \(r=0\) and \(r=n\) by the empty-complex convention.
\end{proof}

We recover the interval identification in Theorem~\ref{io:thm-lower-spheres}
as follows. For its finite poset and \(x<y\), let \(C\) be a maximal chain
ending at \(x\). A simplex in
\(\operatorname{lk}_{\Delta(P_{<y})}C\) consists exactly of a chain in
\((x,y)\): maximality of \(C\) excludes an insertion below or between its
entries. The map and inverse preserve these remaining vertex labels and
their barycentric coordinates; adjoining \(C\) and removing \(C\) give
the corresponding inverse maps on cofaces. Thus the PL sphere link has
dimension \((r(y)-1)-r(x)-1=r(y)-r(x)-2\), exactly as in that theorem.

\subsection{Low ranks under the specified incidence axioms}
We have \(L_x=\varnothing\) at rank zero. At rank one, the stipulated two predecessors give a complex of two points, hence a PL zero-sphere. At rank two, \(L_x\) is a graph: each rank-one vertex has two rank-zero neighbors, and each rank-zero vertex has two rank-one neighbors by the rank-two interval axiom. Every vertex therefore has degree two.

We prove that this graph is connected from the stated fixed-face flag axiom, without replacing that axiom by a fixed-partial-flag axiom. Every lower maximal chain extends to a maximal flag containing \(x\). A path of such flags projects to a sequence of lower chains; a change at an upper rank leaves the lower chain fixed, and a lower change moves across a common endpoint. Thus the lower flag graph is connected, and the degree-two graph itself is connected. We obtain a finite cycle. We map its cyclically ordered vertices and edges affinely to a polygonal circle in the same cyclic order; the affine inverses on corresponding edges give the inverse PL homeomorphism. Consequently \(L_x\) is a PL one-sphere.

For \(n=0\), we obtain a finite zero-manifold. For \(n=1\), every vertex of \(\Delta P\) has degree two, so we obtain a union of polygonal circles. For \(n=2\), the preceding argument treats top-rank lower intervals. We apply the reversed argument at each rank-zero element: the rank-two intervals and the two top successors of every rank-one element make its upper graph degree two, and its own fixed-face flag graph makes it connected. At rank one, the link is the join of two zero-spheres. Theorem~\ref{c76:strict-interval-pl-criterion} therefore gives a closed PL two-manifold. These statements also specify the vacuous low-rank cases of the proposed high-lower-sphere condition.

\section{Spherical lower intervals do not ensure manifold neighborhoods}
\label{c76:suspension-surface-counterexample}

The lower interval at a face describes its boundary. To see the
space transverse to the face we also need the upper interval.
Consider the suspension of the seven-vertex torus from
\eqref{tri:eq-cyclic-tori}. At either pole the lower interval is
empty, exactly as it is at an ordinary vertex. The upper interval
remembers the whole torus.

Grothendieck's proposed criterion on scan~7 lists both \(2'\)
and \(3'\). The optional axiom on scan~4 requiring two top
extensions bears an uncertain primed numeral
\citep[cote~76, scans~3--5 and~7]{GrothCote76}. We specify below
the incidence and connectivity conditions being tested. We draw
no inference about an additional unstated axiom.

\begin{proposition}[Spherical lower intervals do not suffice for manifold neighborhoods]
\label{c76:prop-lower-spheres-not-sufficient}
There exists a finite pure graded poset \(P_0\) of ranks \(0,1,2,3\),
with rank sizes \((9,35,56,28)\), satisfying all the following conditions:
\begin{enumerate}
\item Every cover raises rank by one. Every positive-rank element has
an immediate predecessor, and every element below rank three has an
immediate successor.
\item Every strict interval whose endpoint ranks differ by two has
exactly two elements.
\item Every rank-one element has exactly two rank-zero predecessors,
and every rank-two element has exactly two rank-three successors.
\item For each fixed face, its maximal flags are connected by elementary
changes of one unfixed rank. The same connectivity holds for each fixed
partial flag, including the empty partial flag.
\item For every \(x\in P_0\), the strict lower order complex
\(\Delta((P_0)_{<x})\) is a PL sphere of dimension
\(\operatorname{rk}(x)-1\), with the empty-complex convention at rank zero.
\end{enumerate}
Nevertheless, \(|\Delta P_0|\) is not a topological three-manifold.
At a specified rank-zero vertex \(v\), its local group satisfies
\[
 H_2(|\Delta P_0|,|\Delta P_0|\setminus\{v\};\mathbf F_2)
 \cong\mathbf F_2^2.
\]
\end{proposition}
\sourcecredit{Compare the suspension in Lemma~\ref{lem:flags-suspension}.
For the barycentric realization see Theorem~\ref{io:thm-realization}
and \citet[Proposition~3.1, p.~11]{Bjorner1984}. For the local
homology test see \citet[proof of Theorem~2.26 and discussion,
p.~126]{Hatcher2002}. For the torus see \citet[Example~1, p.~4]{ivDU}.}
\begin{proof}\leavevmode\phantomsection\label{c76:prop-lower-spheres-not-sufficient:proof}

We use the vertex set \(\mathbf Z/7\mathbf Z\) and the fourteen triangles
\[
 A_i=\{i,i+1,i+3\},\qquad B_i=\{i,i+2,i+3\},\qquad i\in\mathbf Z/7\mathbf Z.
\]
We let \(T\) consist of all their subsets. For an explicit sorted list of facets, we have
\[
 013,\ 015,\ 023,\ 026,\ 045,\ 046,\ 124,\ 126,\ 134,\ 156,\ 235,\ 245,\ 346,\ 356.
\]
Here a string denotes its set of digits. We add two vertices \(a=7\), \(b=8\), and let \(K_0\) have the twenty-eight tetrahedral facets
\[
 A_i\cup\{a\},\ B_i\cup\{a\},\ A_i\cup\{b\},\ B_i\cup\{b\}.
\]
We define \(P_0\) to be the nonempty face poset of \(K_0\), ordered by inclusion, with \(\operatorname{rk}(\sigma)=|\sigma|-1\). The rank sizes are
\[
 (9,35,56,28),\qquad |P_0|=128.
\]

\paragraph{Incidences and residues.}
By Proposition~\ref{tri:torus-faces} every base edge belongs to two
triangles and the link at zero is \((1,3,2,6,4,5)\). The dual graph
is connected even using just the paths \(A_i,B_i,A_{i+2}\).
Successive triangles share first \(\{i,i+3\}\), then
\(\{i+2,i+3\}\), and addition by two generates the index group.

Every face extends to a tetrahedron. A cover adds one vertex, an
edge has its two endpoints, and an interval of rank difference two
has the two choices of which vertex to add first. A triangle in the
base extends by either pole. A triangle containing a pole extends
by either of the two triangles on its base edge. This accounts for
all the incidence conditions.

For a base face \(\tau\), the graph of triangles containing \(\tau\), joined across edges containing \(\tau\), is connected. We use the full dual graph for \(\tau=\varnothing\), the six-cycle link for a vertex, the two incident triangles for an edge, and the single triangle for a triangle. For a face containing an apex, the corresponding tetrahedral residue is this graph. For a nonempty base face \(\tau\), its tetrahedral residue consists of two copies of this connected graph; for every triangle \(t\) containing \(\tau\), the tetrahedra \(t\cup\{a\}\) and \(t\cup\{b\}\) share the triangular ridge \(t\), which also contains \(\tau\). These edges join the two copies. The same proof with \(\tau=\varnothing\) gives global tetrahedral dual connectivity.

Order the vertices of a tetrahedron \(\tau\) by their successive
appearance in a maximal flag. Swapping the entries in positions
\(j,j+1\) changes just the prefix of size \(j\).

We now fix a partial flag \(\sigma_1\subset\cdots\subset\sigma_k\). Within a containing tetrahedron, its compatible vertex orders consist of consecutive blocks
\[
 \sigma_1,\quad\sigma_2\setminus\sigma_1,\quad\ldots,\quad
 \sigma_k\setminus\sigma_{k-1},\quad\tau\setminus\sigma_k.
\]
Adjacent swaps within each block connect all those orders while preserving the partial flag. We move between containing tetrahedra along the connected residue of \(\sigma_k\). At a shared ridge containing \(\sigma_k\), we first arrange its three vertices as the initial three entries, using the allowed within-block swaps. We then change only the top-rank element to the adjacent tetrahedron. We repeat along the residue path. A fixed tetrahedron requires only the within-block argument; the empty partial flag uses the global dual graph. This proves every required connectivity assertion through actual elementary flag changes.

\paragraph{The lower intervals.}
For every face \(\sigma\) of \(K_0\), the strict lower interval is the poset of nonempty proper subsets of \(\sigma\). Its order complex maps to the boundary of the geometric simplex \(\sigma\) by
\[
 H_\sigma\left(\sum_F\lambda_F e_F\right)
 =\sum_F\lambda_F b(F),\qquad
 b(F)=\frac1{|F|}\sum_{v\in F}e_v.
\]
We give the inverse, also for the full face-poset map
\(H:|\Delta P_0|\longrightarrow|K_0|\).
For \(z\in|K_0|\), let its distinct positive vertex coordinates be
\(c_1>\cdots>c_k>0\), set \(c_{k+1}=0\), and put
\[
 F_j=\{v:z_v\geq c_j\},\qquad
 \lambda_j=|F_j|(c_j-c_{j+1}).
\]
We define
\[
 H^{-1}(z)=\sum_{j=1}^k\lambda_j e_{F_j}.
\]
The \(F_j\) form a strict chain, and
\[
 \sum_j\lambda_j=\sum_vz_v=1,\qquad
 \sum_{j:v\in F_j}\frac{\lambda_j}{|F_j|}=z_v.
\]
These identities prove one composite is the identity. For a point with positive coordinates on a strict chain of faces, its successive coordinate levels recover exactly that chain and those coefficients, proving the other composite. We obtain continuity and the PL property by using the finitely many regions determined by the order of the vertex coordinates; the formulas are affine there. We restrict the formulas to proper faces to obtain \(H_\sigma\) and its inverse. Thus \(L_\sigma\) is a PL sphere of dimension \(|\sigma|-2=\operatorname{rk}(\sigma)-1\), with all rank-zero and rank-one conventions already included. In particular, the proposed condition at every rank at least three holds.

\paragraph{Local homology at a pole.}
We compute the first homology of the base using \(\mathbf F_2\). The one-skeleton is the complete graph on seven vertices. The image of its edge boundary map is the six-dimensional even-coordinate-sum subspace of \(\mathbf F_2^7\), generated by \(e_0+e_i\), \(1\leq i\leq6\). Thus \(\operatorname{rank}\partial_1=6\).

For a two-chain \(c=\sum_t c_t t\), the coefficient of an edge in \(\partial_2c\) is the sum of the coefficients of its two incident triangles. Consequently \(c\) is a cycle exactly when the coefficients agree across all dual edges. Dual connectivity makes all fourteen coefficients equal, so \(\dim\ker\partial_2=1\) and \(\operatorname{rank}\partial_2=13\). We conclude
\[
 \dim_{\mathbf F_2}H_1(T;\mathbf F_2)=21-6-13=2,
 \qquad (b_0,b_1,b_2)=(1,2,1).
\]

The open star of the apex \(a\) is the open cone on \(|T|\). The explicit map sends
\[
 (z,t)\longmapsto(1-t)e_a+t z,
 \qquad 0\leq t<1,
\]
with \(z\) forgotten at \(t=0\); its inverse reads \(t=1-\lambda_a\) and \(z_v=\lambda_v/t\) for \(t>0\). The cone contracts by \(t\mapsto(1-s)t\), and its punctured version retracts to \(t=1/2\) by
\(t\mapsto(1-s)t+s/2\). The relative-homology exact sequence therefore gives
\[
 H_i(|K_0|,|K_0|\setminus\{a\};\mathbf F_2)
 \cong\widetilde H_{i-1}(T;\mathbf F_2).
\]
Here excision restricts the pair to the displayed open star. At chain level, the inverse of the connecting map sends a cycle \(z\) in a cone section to its cone \(a*z\), considered as a relative chain; the identity
\(\partial(a*z)=z-a*(\partial z)\) proves both inverse relations on homology. We obtain in degree two
\[
 H_2(|K_0|,|K_0|\setminus\{a\};\mathbf F_2)\cong\mathbf F_2^2.
\]
At a point of a topological three-manifold, a chart and excision reduce this group to
\(H_2(\mathbf R^3,\mathbf R^3\setminus\{0\};\mathbf F_2)=0\): radial retraction of the punctured ball to \(S^2\) and the same exact sequence compute it. A homeomorphism of neighborhoods induces inverse maps on these relative groups, so the two computed groups obstruct such a chart. The explicit homeomorphism \(H\) sends the order-complex vertex \(v=e_{\{a\}}\) to the apex \(a\), so its inverse transfers the computed local group and obstruction to \(|\Delta P_0|\) at that specified vertex. Thus all lower intervals have the required spheres and every partial flag has connected completions, yet the upper link at the pole obstructs a manifold chart.

\end{proof}

\subsection{Three explicit control constructions}
We can verify the effects of three modifications directly. Removing the tetrahedron \(\{0,1,3,7\}\) leaves all four of its triangular faces present, because each originally belongs to one further tetrahedron. Each of those four faces then has one top successor; every other triangular face retains two. This modification fails precisely those four top-incidence counts.

Suspending two disjoint copies of \(T\) retains the predecessor, successor, rank-two interval, and two-bottom and two-top incidence counts. The flags containing either apex split into two components indexed by the chosen base component. Every elementary change preserves that component, and each component is connected by the earlier argument. Thus each apex fixed-face flag graph has exactly two components.

Finally, the boundary of a tetrahedron has \((f_0,f_1,f_2)=(4,6,4)\), connected one-skeleton, and connected triangle dual graph. The same boundary-map computation gives ranks \(3\) and \(3\), hence Betti numbers \((1,0,1)\) over \(\mathbf F_2\). Suspending that boundary gives a sphere control whose apex local group in degree two vanishes.

\section{What the full lower-sphere condition reconstructs}\label{c76:regular-cell-reconstruction-section}
We give the finite reconstruction with its explicit maps. It realizes the correspondence of Bj\"orner's Proposition~3.1. His convention adjoins a least element \(\hat0\): passing from our \(P\) to \(P^+=\{\hat0\}\sqcup P\) changes the rank of \(x\) from \(\operatorname{rk}_P(x)\) to \(r_{P^+}(x)=\operatorname{rk}_P(x)+1\), and the identity on the original labels gives inverse isomorphisms \(P_{<x}\leftrightarrow(\hat0,x)_{P^+}\). Thus his sphere dimension \(r_{P^+}(x)-2\) equals our \(\operatorname{rk}_P(x)-1\). \cite[Definition 2.1, p.~8; Proposition 3.1, p.~11]{Bjorner1984}

For a finite Boolean poset \(D\), we recover the cells of
Theorem~\ref{io:thm-realization} by its barycentric homeomorphism
\(B_D:|\Delta D|\to|D|\). In the cells \(e_d\) defined below, the
coefficient of the maximal carrier label \(d\) is positive. Its
barycenter gives a positive coordinate at every vertex of \(d\), so
\(B_D(e_d)\) is contained in the open simplex of \(d\). Conversely, the
sorted-coordinate inverse in that theorem has coefficient
\(|V_d|\min_{v\in V_d}t_v>0\) at \(d\) for a point of that open simplex;
its other labels are proper actual faces of \(d\). These formulas prove
that the two cell decompositions correspond cell by cell, with inverse
\(B_D^{-1}\), and give the same closure-incidence map \(d\leftrightarrow e_d\).

\begin{theorem}\label{c76:regular-cell-reconstruction}
For a finite ranked poset satisfying
\[
 |\Delta(P_{<x})|\cong S^{\operatorname{rk}(x)-1}\qquad\text{for every }x,
\]
we construct on \(|\Delta P|\) a finite regular CW decomposition, with one open cell of dimension \(\operatorname{rk}(x)\) for each \(x\), and with face poset exactly \(P\). We give the object and incidence maps, their inverse maps, and the induced maps of isomorphisms below.
\end{theorem}
\sourcecredit{We apply Bj\"orner's CW-poset characterization, Definition~2.1, p.~8, and Proposition~3.1 with its proof, p.~11 \citep{Bjorner1984}. The rank shift and the Boolean specialization above identify its conventions with ours and with Theorem~\ref{io:thm-realization}. We give characteristic maps, inverse maps, and the transport of incidence isomorphisms explicitly.}
\begin{proof}\leavevmode\phantomsection\label{c76:regular-cell-reconstruction:proof}
We define
\[
 \overline e_x=|\Delta(P_{\leq x})|,
 \qquad e_x=\overline e_x\setminus|\Delta(P_{<x})|.
\]
A point belongs to \(e_x\) exactly when the largest vertex in its carrier chain is \(x\). This partitions \(|\Delta P|\). For positive rank we have
\[
 \overline e_x=\{(1-t)e_x^{\mathrm{vert}}+t z:
 0\leq t\leq1,\ z\in|L_x|\},
\]
with the usual cone collapse at \(t=0\); we use \(e_x^{\mathrm{vert}}\) for the barycentric coordinate vector of the vertex labeled \(x\).

For \(r=\operatorname{rk}(x)>0\), we choose a homeomorphism
\(h_x:S^{r-1}\longrightarrow|L_x|\) supplied by the assumed sphere condition. We define a characteristic map by
\[
\begin{aligned}
 \chi_x&:D^r\longrightarrow\overline e_x,\\
 \chi_x(tu)&=(1-t)e_x^{\mathrm{vert}}+t h_x(u)
 \quad(0<t\leq1),\\
 \chi_x(0)&=e_x^{\mathrm{vert}}.
\end{aligned}
\]
For a point \(q\) of the cone, the inverse reads
\[
 t=1-q_x,\qquad
 u=h_x^{-1}\left((q_y/t)_{y<x}\right)\quad(t>0),
 \qquad\chi_x^{-1}(q)=tu,
\]
with inverse value zero at \(t=0\). The formulas establish the inverse relations; continuity at the cone point follows from the factor \(t\), and compactness supplies a second direct proof of homeomorphism. We use the unique point map from \(D^0\) at rank zero. We have
\[
 \chi_x(\operatorname{int}D^r)=e_x,
 \qquad\chi_x(S^{r-1})=\bigcup_{y<x}e_y,
 \qquad\overline e_x=\bigcup_{y\leq x}e_y.
\]
Thus each closure is an embedded ball and each attaching boundary is a union of lower cells. The finite filtration by ranks gives a CW structure: at each rank the displayed characteristic maps attach precisely those balls along their boundaries; the quotient map onto the corresponding subcomplex is a continuous bijection from a compact space to a Hausdorff space, hence a homeomorphism. Finiteness gives the weak topology and closure finiteness.

We send \(x\) to the cell \(e_x\). We recover \(x\) from that cell by the maximal label in any carrier chain of its points. We have
\[
 e_y\subseteq\overline e_x\quad\Longleftrightarrow\quad y\leq x,
\]
because the forward implication includes the vertex labeled \(y\) in the order complex of \(P_{\leq x}\), while the reverse implication follows directly from the union formula. These maps are inverse order isomorphisms.
\end{proof}

\subsection{The reverse construction and its maps}
We specify our CW convention: we use finite regular CW complexes whose closed cells and cell boundaries are unions of cells. Given such a complex \(X\), we let \(F(X)\) be its poset of nonempty open cells, ordered by inclusion in closures. We construct a homeomorphism
\[
 B_X:|\Delta F(X)|\longrightarrow X
\]
inductively over dimensions. For a zero-cell we use its point. Suppose we have already defined \(B_X\) on all cells of dimension below \(r\). For an \(r\)-cell \(c\), regularity provides a characteristic homeomorphism \(\psi_c:D^r\to\overline c\). On the lower order complex, the previously defined map is a homeomorphism onto \(\partial\overline c\), because its finitely many lower cell closures have already been matched consistently. We map the cone over that lower complex by
\[
 (1-t)e_c+t z\longmapsto
 \psi_c\left(t\,\psi_c^{-1}(B_X(z))\right),
 \qquad 0<t\leq1,
\]
and map its apex to \(\psi_c(0)\). The inverse at a point \(w=\psi_c(tu)\), with \(0<t\leq1\), is
\[
 (1-t)e_c+t\left(B_X|_{|\Delta F(X)_{<c}|}\right)^{-1}(\psi_c(u)),
\]
and the apex inverse is \(e_c\). The formulas agree with the already constructed boundary map at \(t=1\). We thereby obtain a homeomorphism on each closure, and the finite gluing gives inverse homeomorphisms globally. In particular, every lower order complex is mapped homeomorphically to the corresponding cell boundary sphere.

We make the morphism statement precise. An order isomorphism \(f:P\to Q\) induces
\[
 |\Delta f|\left(\sum_x\lambda_xe_x\right)
 =\sum_x\lambda_xe_{f(x)}.
\]
Its inverse uses \(f^{-1}\), and it carries \(e_x\) to \(e_{f(x)}\). For finite regular CW complexes with the chosen maps \(B_X,B_Y\), a face-poset isomorphism \(\alpha:F(X)\to F(Y)\) induces the cellular homeomorphism
\[
 B_Y\circ|\Delta\alpha|\circ B_X^{-1}:X\longrightarrow Y,
\]
with inverse
\[
 B_X\circ|\Delta\alpha^{-1}|\circ B_Y^{-1}.
\]
We recover \(\alpha\) by the image of each open cell. These formulas specify exactly the object and incidence-isomorphism correspondence proved here. The reconstruction supplies cellwise closed balls; the counterexample of Section~\ref{c76:suspension-surface-counterexample} proves directly that the specified incidence axioms do not turn those cellwise conclusions into the required manifold charts.

\section{Necessity in the topological category: exact proved scope}\label{c76:topological-necessity-section}
\subsection{Integral homology spheres are necessary}
\begin{lemma}\label{c76:simplex-local-homology}
For a point \(p\) in the relative interior of a \(k\)-simplex \(\sigma\) of a finite complex \(C\), we have
\[
 H_i(|C|,|C|\setminus\{p\};\mathbf Z)
 \cong\widetilde H_{i-k-1}(\operatorname{lk}_C\sigma;\mathbf Z).
\]
\end{lemma}
\sourcecredit{We use excision in Hatcher's Theorem~2.20, p.~119, and the local-homology construction explained after Theorem~2.26, p.~126 \citep{Hatcher2002}. We obtain the displayed simplex-link formula by the stellar-subdivision maps and the explicit augmented-chain contraction below.}
\begin{proof}\leavevmode\phantomsection\label{c76:simplex-local-homology:proof}
We subdivide each simplex containing \(\sigma\) by inserting \(p\) in \(\sigma\). The map from the subdivided realization to the original realization sends the new vertex to \(p\), every old vertex to itself, and extends affinely on each subdivided simplex. Its inverse is obtained by the unique carrier in the subdivision and its barycentric coordinates; the intersections of the subdivided simplices are their common faces, so the affine inverses agree there. The link of the inserted vertex is exactly
\[
 \partial\sigma*\operatorname{lk}_C\sigma.
\]
On simplices, the map splits a simplex into its vertices in a proper face of \(\sigma\) and its vertices outside \(\sigma\); its inverse takes their union. The geometric maps are the join-coordinate maps already proved in Theorem~\ref{c76:vertex-link}.

Excision to the open star of \(p\), followed by the cone computation in Section~\ref{c76:suspension-surface-counterexample}, identifies the local group with
\(\widetilde H_{i-1}(\partial\sigma*\operatorname{lk}_C\sigma;\mathbf Z)\).
We verify the shift at chain level. With the vertices of the first factor ordered before those of the second, concatenation gives an isomorphism of augmented chain groups
\[
 \widetilde C_j(A*B)
 =\bigoplus_{u+v+1=j}\widetilde C_u(A)\otimes\widetilde C_v(B),
\]
whose inverse splits the ordered vertices between the two factors. The boundary formula is
\[
 \partial(\alpha*\beta)
 =(\partial\alpha)*\beta+(-1)^{u+1}\alpha*(\partial\beta).
\]
For \(A=\partial\sigma\), we give the chain contraction explicitly. We order \(\sigma=[v_0,\ldots,v_k]\), write \(\tau_0=[v_1,\ldots,v_k]\), and let \(z=\partial\sigma\). For \(k\geq1\), we send \(1\in\mathbf Z\), placed in degree \(k-1\), to \(z\), and project a top-degree chain onto the coefficient of \(\tau_0\). We define \(h(\tau)=v_0*\tau\) when \(v_0\notin\tau\) and \(\tau\ne\tau_0\), and define \(h(\tau)=0\) otherwise. This includes \(h(\varnothing)=[v_0]\) in augmented degree minus one. The cone boundary identity gives \(\partial h+h\partial=\mathrm{id}-\iota\pi\); on \(\tau_0\), the identity reads \(h\partial\tau_0=\tau_0-z\). We also have \(\pi\iota=\mathrm{id}\). For \(k=0\), the augmented chain complex of the empty boundary already is \(\mathbf Z\) in degree minus one. Tensoring these explicit inverse chain-homotopy maps and the contraction with the identity on the second factor leaves exactly the degree shift by \(k\). We obtain
\(\widetilde H_j(\partial\sigma*B)=\widetilde H_{j-k}(B)\).
For \(k=0\), the boundary is empty and the shift is zero. Combining the two calculations proves the formula.
\end{proof}

\begin{proposition}\label{c76:interval-homology-necessity}
When \(|\Delta P|\) is a topological \(n\)-manifold without boundary, every strict lower interval has the integral homology of the sphere in its rank dimension, and every strict upper interval has the corresponding integral homology:
\[
 \widetilde H_j(L_x;\mathbf Z)=
 \begin{cases}\mathbf Z,&j=\operatorname{rk}(x)-1,\\0,&j\ne\operatorname{rk}(x)-1,\end{cases}
 \qquad
 \widetilde H_j(U_x;\mathbf Z)=
 \begin{cases}\mathbf Z,&j=n-\operatorname{rk}(x)-1,\\0,&j\ne n-\operatorname{rk}(x)-1.\end{cases}
\]
\end{proposition}
\sourcecredit{We combine the preceding simplex-link formula with the local homology of a Euclidean chart computed in Hatcher's proof of Theorem~2.26, p.~126 \citep{Hatcher2002}. The remaining step is the exact maximal-chain interval identification, the same method used in Theorem~\ref{io:thm-lower-spheres}.}
\begin{proof}\leavevmode\phantomsection\label{c76:interval-homology-necessity:proof}
We choose a chain \(x=x_r<x_{r+1}<\cdots<x_n\) meeting every rank above \(x\). It is a simplex \(\sigma\) of dimension \(n-r\). Its link is exactly \(L_x\). Indeed, no vertex can lie between two consecutive elements of this chain or above \(x_n\); every additional comparable vertex must lie strictly below \(x\), and every lower chain can be adjoined. The maps and inverse preserve lower vertex labels and coordinates.

At an interior point of \(\sigma\), Lemma~\ref{c76:simplex-local-homology} gives the local groups as
\(\widetilde H_{i-(n-r)-1}(L_x;\mathbf Z)\). A manifold chart computes its local group as \(\mathbf Z\) in degree \(n\) and zero elsewhere: the punctured Euclidean ball retracts radially to \(S^{n-1}\), and the cone exact sequence gives the result. Setting \(i=n\) and all other degrees proves the lower formula. We choose a full chain ending at \(x\) and reverse the same argument for \(U_x\). We include the empty intervals through the augmented homology convention.
\end{proof}

Under the specified incidence and fixed-face flag axioms, we have already proved the actual lower-sphere condition in ranks zero, one, and two, without a manifold assumption. Our general necessity conclusion in the remaining ranks is the integral homology assertion just proved. We now exhibit a theorem-backed failure of the actual topological-sphere assertion.

\subsection{A finite-poset necessity example using the double-suspension theorem}
We use the Poincare-sphere and double-suspension inputs of Theorem~\ref{io:thm-topological-control}, with the following exact source scopes. We take a finite combinatorial triangulation \(H\) of the Poincare homology three-sphere: its integral homology is \(\mathbf Z\) in degrees zero and three and zero in degrees one and two, and its fundamental group is the binary icosahedral group of order \(120\). Cannon describes the Poincare sphere and that fundamental group in Supplement~10, printed pages~854--856. \cite[Supplement 10, pp.~854--856]{Cannon1978}

We then use Cannon's Theorem~1.5, printed page~833: the double suspension of a homology sphere is a topological sphere. We need its instance \(\Sigma^2H\cong S^5\). Edwards's manuscript states the Double Suspension Theorem on printed page~v and credits Cannon with this remaining five-dimensional case. These human results supply the existence of \(H\), its classical properties, and the final sphere homeomorphism. We construct all intervening order-complex and join maps explicitly below. \cite[Theorem 1.5, p.~833; Section 7, pp.~844--847]{Cannon1978} \cite[Introduction, p.~v]{Edwards2006}

We record the human proof route supplying that last homeomorphism.
Cannon studies the suspension circle in \(E=S^1*H\). Section~7.1
uses thickened, compactified gropes to obtain a null sequence of
crumpled cubes. Section~7.2 replaces them by balls with the same
boundaries. Section~7.3 proves that the replacement space \(E'\)
is a manifold with sphere homotopy type and applies the
high-dimensional Poincare theorem. Section~7.4 shrinks the
collar-arc decomposition to obtain \(E'\cong E\).
These human arguments supply the sphere homeomorphism used below;
our intervening poset and join maps have their own explicit inverses.
\cite[Sections 7.1--7.4, pp.~844--847]{Cannon1978}

\begin{proposition}[A topological sphere with a nonspherical strict lower interval]
\label{c76:prop-lower-spheres-not-necessary}
Using the Poincare homology three-sphere and the cited double-suspension
theorem, we obtain a finite pure graded poset \(P_H\) of ranks
\(0,1,2,3,4,5\) with the following properties:
\begin{enumerate}
\item Every cover raises rank by one. Every positive-rank element has
an immediate predecessor, and every element below rank five has an
immediate successor.
\item Every strict interval whose endpoint ranks differ by two has
exactly two elements.
\item Every rank-one element has exactly two rank-zero predecessors,
and every rank-four element has exactly two rank-five successors.
\item For each fixed face, its maximal flags are connected under
elementary changes of one unfixed rank.
\item The realization \(|\Delta P_H|\) is homeomorphic to \(S^5\).
\item For either of two specified rank-four elements \(u_+,u_-\),
the strict lower realization is the Poincare homology three-sphere.
Its fundamental group has order \(120\), so it is not homeomorphic
to \(S^3\).
\end{enumerate}
More precisely, for a finite combinatorial triangulation \(H\) of
that homology sphere and its nonempty face poset \(Q\), we take
\[
 P_H=Q\oplus\{u_+,u_-\}\oplus\{v_+,v_-\},
\]
where each displayed two-element set has no internal strict order,
every earlier summand lies below every later summand, the elements
of \(Q\) have their simplex dimensions as ranks, and the final two
summands have ranks four and five.
\end{proposition}
\sourcecredit{We use the double-suspension conclusion already applied in Theorem~\ref{io:thm-topological-control}, credited there to Cannon's Theorem~1.5, p.~833, and \S7, pp.~844--847 \citep{Cannon1978}. Here we verify every specified incidence and fixed-face flag axiom for \(P_H\). After the proof we give explicit realization maps to the Chapter~\ref{ch:incidence-order} construction and inverse maps on the distinguished lower complexes.}
\begin{proof}\leavevmode\phantomsection\label{c76:prop-lower-spheres-not-necessary:proof}
We fix such a finite triangulation \(H\). We let \(Q\) be its nonempty face poset of ranks zero through three. We add two incomparable rank-four elements \(u_+,u_-\), each above every element of \(Q\), and two incomparable rank-five elements \(v_+,v_-\), each above both \(u\)-elements. We call the resulting finite poset \(P_H\). On simplices we have the exact identification
\[
 \Delta P_H=\Delta Q*\{u_+,u_-\}*\{v_+,v_-\},
\]
because a chain consists of a chain in \(Q\), at most one \(u\)-element, and at most one \(v\)-element. Splitting a chain into these three parts and taking their union are inverse maps. The barycentric maps use the mass in each of the three vertex sets; normalization on each positive-mass set and omission of zero-mass factors give the inverse. The face-barycenter map and the sorted-coordinate inverse from Section~\ref{c76:suspension-surface-counterexample} give inverse PL maps from \(|\Delta Q|\) to \(|H|\). We write the resulting explicit homeomorphism as \(J:|\Delta P_H|\to\Sigma^2|H|\), with inverse given by the same mass variables and the sorted-coordinate inverse in the \(H\)-factor. Cannon's theorem supplies a homeomorphism \(h:\Sigma^2|H|\to S^5\). The composite \(h\circ J\) has inverse \(J^{-1}\circ h^{-1}\). We have constructed \(J\) and \(J^{-1}\); the existence of \(h\) and \(h^{-1}\) is the human-theorem step, for which we give no coordinate formula.

For either \(u\)-element, the strict lower interval is exactly \(Q\), so its order complex is homeomorphic to \(|H|\) by the explicit map. Its fundamental group has order \(120\), whereas \(S^3\) has trivial fundamental group. A homeomorphism would induce mutually inverse homomorphisms on fundamental groups, which the differing orders prohibit. Thus the rank-four lower interval fails the topological three-sphere condition.

We check that the specified incidence axioms hold in this example as well. Covers inside \(Q\) add one simplex vertex, covers from \(Q\) to a \(u\)-element come from tetrahedra, and covers above the \(u\)-elements go to the \(v\)-elements. All covers therefore raise rank by one, and predecessor and successor requirements hold. Rank-two intervals inside \(Q\) are Boolean intervals of length two. An interval from a base triangle to a \(u\)-element has exactly the two tetrahedra incident to that triangle in the closed combinatorial three-manifold \(H\). An interval from a base tetrahedron to a \(v\)-element has exactly \(u_+,u_-\) as intermediate elements. These exhaust all rank-two possibilities. Rank-one elements have two vertex predecessors, and every rank-four element has exactly the two rank-five successors.

A maximal flag is a maximal flag of \(Q\) followed by a choice of \(u\) and a choice of \(v\). We can change either of these last two choices by an elementary move while preserving the other. The fixed-face flag graph in \(Q\) is connected. We justify this familiar fact directly from the triangulated manifold. For a fixed triangular face, the two incident tetrahedra are adjacent across that very face. For a fixed tetrahedron, the residue has one tetrahedron. For a fixed edge or vertex, the containing tetrahedra have facet-adjacency graph equal to the dual graph of its positive-dimensional spherical link. We connect interiors of facets by a path in that sphere and perturb finitely many path segments in simplex charts to avoid all faces of codimension at least two; the remaining crossings occur through codimension-one faces and give a dual path. The existence of such perturbations follows because a finite union of proper affine subspaces has empty interior in a Euclidean chart. The same path argument gives the global dual connectivity of the connected manifold \(H\). Within each tetrahedron, adjacent vertex swaps connect compatible flags, and crossing a shared triangular ridge changes only the top element, exactly as in Section~\ref{c76:suspension-surface-counterexample}. Therefore the fixed-face flag graph in \(P_H\) is connected, whether the fixed face is in \(Q\), is one of the \(u\)-elements, or is one of the \(v\)-elements.

We have therefore obtained a finite poset satisfying every specified incidence and fixed-face flag axiom whose order-complex realization is a topological five-sphere, while its rank-four lower realization has nontrivial fundamental group. The high-rank lower-sphere condition is consequently not necessary in the topological category.

We record the exact lower intervals of the construction. For a face \(\sigma\) of \(H\), the lower interval consists of its nonempty proper subfaces and realizes a sphere. For \(u_\epsilon\), the lower interval is \(Q\) and realizes \(H\). For \(v_\eta\), the lower interval is \(Q\oplus\{u_+,u_-\}\) and realizes \(\Sigma H\). Each identification uses the identity on the underlying face labels, chain splitting and union, and the join mass formulas already proved. We make no claim to a vertex-facet enumeration of \(H\) or to a new proof of the double-suspension theorem.
\end{proof}

\subsection[\texorpdfstring{Exact comparison with the earlier\protect\linebreak[4] topological construction}{Exact comparison with the earlier topological construction}]{Exact comparison with the earlier topological construction}
We identify the realizations used here and in
Theorem~\ref{io:thm-topological-control}. Put
\(U=\{u_+,u_-\}\), \(V=\{v_+,v_-\}\), and \(S=U*V\); its cyclic
vertex order is \((u_+,v_+,u_-,v_-)\). Let \(C\) be the triangle boundary
from that theorem, with cyclic order \((c_0,c_1,c_2)\), and put
\(Z=\mathcal F(H*C)^{\mathrm{op}}\). For a cycle with ordered vertices
\(w_0,\ldots,w_{m-1}\), we define
\[
 \gamma_m\bigl((i+t)/m\bmod\mathbf Z\bigr)
 =(1-t)w_i+t w_{i+1},\qquad 0\leq t\leq1,
\]
with indices modulo \(m\). On an edge interior the inverse reads its
edge index \(i\) and barycentric parameter \(t\); at vertices the two
endpoint readings agree modulo \(\mathbf Z\). Thus
\(\eta=\gamma_3\gamma_4^{-1}:|S|\to|C|\) has inverse
\(\gamma_4\gamma_3^{-1}\). Subdivision at the parameters
\(j/12\) makes both maps affine on every edge piece.

We let \(A_H:|\Delta P_H|\to|H|*|S|\) be the chain-splitting,
face-barycenter, and mass-coordinate map from the proof above. We let
\(R_Z:|\Delta Z|\to|\Delta\mathcal F(H*C)|\) reverse the order in each
chain, preserving its vertex labels and coefficients; reversing again
is its inverse. We write \(B_{H*C}\) for the barycentric homeomorphism
of Theorem~\ref{io:thm-realization} and \(M_C:|H*C|\to|H|*|C|\)
for the mass-coordinate map of Theorem~\ref{io:thm-topological-control}.
Then \(A_Z=M_C B_{H*C}R_Z\) has the inverse
\(R_Z^{-1}B_{H*C}^{-1}M_C^{-1}\), and the precise ambient comparison is
\[
 \Phi=A_Z^{-1}(\mathrm{id}_{|H|}*\eta)A_H,
 \qquad
 \Phi^{-1}=A_H^{-1}(\mathrm{id}_{|H|}*\eta^{-1})A_Z.
\]
Every factor has the inverse just specified. The two compositions
cancel factor by factor. The sphere conclusion for either realization
uses the same cited double-suspension theorem.

We also give the direct comparison of the distinguished lower
complexes. For an edge \(e\) of \(C\), each element of \(Z_{<e}\) is
uniquely \(A\cup e\) with \(A\in\mathcal F(H)\). Difference and union
give inverse order isomorphisms
\[
 Z_{<e}\longleftrightarrow\mathcal F(H)^{\mathrm{op}},
 \qquad \sigma\longmapsto\sigma\setminus e,
 \qquad A\longmapsto A\cup e.
\]
Indeed, \(\sigma\leq_Z\tau\) means \(\sigma\supseteq\tau\), which
is exactly the reversed inclusion of their differences. Reversing
chains next gives a simplicial isomorphism to
\(\Delta\mathcal F(H)=\Delta((P_H)_{<u_+})\). Its geometric map keeps
the coefficient of each label \(\sigma\) as the coefficient of
\(\sigma\setminus e\); the inverse replaces each label \(A\) by
\(A\cup e\) and reverses the chain again. These lower-complex maps
exhibit the same Poincare-sphere obstruction. The verification in
Proposition~\ref{c76:prop-lower-spheres-not-necessary} adds the full
listed incidence and fixed-face flag scope to that obstruction.

\section{Split flag varieties and finite-field counts}
\label{c76:section-split-counts}
There are \(21\) incident point--line pairs in the projective
plane over \(\mathbf F_2\). Which expression on sheet~45 counts
them, and why should it also give cohomology over \(\mathbf C\)?
The same affine charts answer both questions. Readers interested
first in the manuscript can turn to
\S\ref{c76:manuscript-count-readings}. For what happens when
one keeps the Weyl group action, see \S\ref{c76:flag-characters}.

\begin{proposition}[The split flag polynomial and group orders]
\label{c76:prop-split-flag-counts}
We fix a split connected semisimple root datum of rank \(r\), with \(N\) positive roots and characteristic-zero Weyl invariant degrees \(d_1,\ldots,d_r\). For its split complex and finite-field fibers and a compatible split Borel \(B\), we obtain
\[
P_{G_{\mathbf C}/B_{\mathbf C}}(T)=\sum_{w\in W}T^{2\ell(w)}
=\frac{\prod_i(1-T^{2d_i})}{(1-T^2)^r},
\]
\[
\begin{aligned}
\#(G/B)(\mathbf F_q)&=\sum_{w\in W}q^{\ell(w)},\\
\#B(\mathbf F_q)&=q^N(q-1)^r,\\
\#G(\mathbf F_q)&=q^N\prod_i(q^{d_i}-1),
\end{aligned}
\]
\[
\dim B=N+r,\qquad\dim(G/B)=N.
\]
We use cohomological degree in the Poincare polynomial. The displayed reciprocal satisfies
\[
\frac{(1-T^2)^r}{\prod_i(1-T^{2d_i})}=P_{G_{\mathbf C}/B_{\mathbf C}}(T)^{-1}.
\]
The formulas hold for the specified split semisimple root datum itself, including its central-isogeny form.
\end{proposition}
\sourcecredit{ The split root-group, Bruhat, reflection-invariant, and cohomological inputs are credited in the proof.}
\Needspace{6\baselineskip}
\begin{proof}\leavevmode\phantomsection\label{c76:prop-split-flag-counts:proof}
\paragraph{Structural theorems and their scope}\label{c76:a-step-01}
We use the following structural and cohomological results with their specified scopes.

\paragraph{Split root structure and Bruhat geometry.}\label{c76:a-step-02}
For a reduced semisimple root datum, we use the existence of its split smooth semisimple group scheme \(\mathcal G\) over \(\mathbf Z\), with split maximal torus \(\mathcal T\), chosen positive roots, split Borel \(\mathcal B\), and pinned root subgroup coordinates. A pinned split connected semisimple group over a field with this root datum is obtained by base change from this model. We use this statement for the given split group and its split Borel after choosing a contained split maximal torus and a pinning. We use the Existence and Isomorphism Theorems in the form proved by Conrad. \cite[Theorems 6.1.16(2) and 6.1.17, pp.~196--197]{Conrad2014Reductive}

For every field \(k\), write \(G=\mathcal G_k\), \(T_0=\mathcal T_k\), and \(B=\mathcal B_k\). Let \(\Phi^+\) be the positive roots, \(r=\operatorname{rank}T_0\), and \(N=\#\Phi^+\). We use the following precise parts of split root structure: \(T_0\simeq\mathbf G_m^r\); \(B=T_0U\); each root subgroup has a chosen isomorphism \(x_\alpha:\mathbf G_a\to U_\alpha\); and multiplication in a fixed order of the positive root groups gives an isomorphism of varieties \(\mathbf A^N\to U\). For a closed subset of positive roots, the same statement applies to its generated unipotent subgroup. We choose an integral cocharacter \(\lambda\in X_*(T_0)\) with \(\langle\alpha,\lambda\rangle>0\) for every \(\alpha\in\Phi^+\), and write \(\operatorname{ht}(\alpha)=\langle\alpha,\lambda\rangle\). To obtain it, we take a rational point of the positive chamber in \(X_*(T_0)\otimes_{\mathbf Z}\mathbf Q\) and multiply by a positive integer clearing its coordinates in an integral cocharacter basis. Such a rational point exists explicitly: the simple roots form a basis of \(X^*(T_0)\otimes_{\mathbf Z}\mathbf Q\), and the sum of their dual basis elements has pairing \(1\) with each simple root and positive pairing with every positive root. Thus the height filtration used below is exactly the filtration by the integral cocharacter in Proposition~5.1.16 of Conrad: \(U_{\ge h}\) is generated by the \(U_\alpha\) with \(\langle\alpha,\lambda\rangle\ge h\), and its successive quotients are the direct products of the root groups with that value. Additivity of the pairing and the root-commutator formulas show that root commutators increase height. These product and filtration statements are supplied by the split root-group theorems. \cite[Theorem 5.1.13, p.~143, and Proposition 5.1.16, p.~147]{Conrad2014Reductive}

We use the Bruhat decomposition and its coordinate form. For \(w\in W\), choose a representative \(\dot w\in N_G(T_0)(k)\), put
\[
\Phi_w=\{\alpha\in\Phi^+:w^{-1}\alpha\in\Phi^-\},\qquad
U_w=\prod_{\alpha\in\Phi_w}U_\alpha,
\]
and write \(\ell(w)=\#\Phi_w\). The Bruhat theorem gives the disjoint decomposition and unique factorization
\[
G=\coprod_{w\in W}B\dot wB,\qquad
U_w\times B\longrightarrow B\dot wB,\quad(u,b)\longmapsto u\dot w b,
\]
where each displayed multiplication map is an isomorphism of varieties. The quotient \(X=G/B\) is smooth and projective, and
\[
C_w=U_w\dot wB/B\simeq\mathbf A^{\ell(w)}
\]
is a locally closed stratum defined over \(k\). We use the existence of a unique longest element \(w_0\) with \(\ell(w_0)=N\), and that \(C_{w_0}\) is open. We use the geometric Bruhat statement over an algebraically closed field and the split root groups over the base field. \cite[Theorem 1.4.12, p.~38]{Conrad2014Reductive} For finite-field rational points, uniqueness also gives a direct descent: the \(q\)-power Frobenius fixes \(g\) and \(\dot w\), so it fixes each factor in \(g=u\dot wb\), and hence fixes every root coordinate and \(b\). The unique factorization over \(\overline{\mathbf F}_q\) therefore has its coordinates in \(\mathbf F_q\). For the classical Chevalley-group version see
Steinberg's Theorems \(4\) and \(4^{\prime}\)
\citep[pp.~33--35]{Steinberg1967Chevalley}.
There the unipotent coordinate is on the right. Inversion
exchanges \(B\dot wB\) with \(B\dot w^{-1}B\) and moves it
to the left.

\paragraph{Finite Weyl length--degree identity.}\label{c76:a-step-03}
By Chevalley\textquotesingle s invariant theorem, on the characteristic-zero reflection representation of a finite Weyl group \(W\), the invariant polynomial algebra is a polynomial algebra on homogeneous generators of degrees \(d_1,\ldots,d_r\). \citep[Theorem (A), p.~778]{Chevalley1955Invariants} We use the Weyl-group length--degree identity in the exact form proved in Steinberg\textquotesingle s Theorem~26, whose proof credits Solomon. \cite[\S9, Theorems 24 and 26, pp.~130--131, and the proof of Theorem~26, pp.~139--144]{Steinberg1967Chevalley}
\begin{equation}
\label{c76:a-ld}
\sum_{w\in W}t^{\ell(w)}
=\prod_{i=1}^{r}(1+t+\cdots+t^{d_i-1})
=\prod_{i=1}^{r}\frac{1-t^{d_i}}{1-t}.
\end{equation}
The representation here is the span of the roots over a field of characteristic zero, and \(\ell\) is length for the simple reflections determined by the chosen positive roots. We use \eqref{c76:a-ld} for finite Weyl groups, including products of their irreducible factors. The degrees in the formulas below have exactly this meaning; the degrees used below belong to that characteristic-zero invariant algebra.

\paragraph{Compactly supported cohomology.}\label{c76:a-step-04}
We use singular cohomology with rational coefficients and compact-support cohomology in its relative direct-limit form
\[
H_c^j(Y;\mathbf Q)=\varinjlim_{D\subseteq Y\ \mathrm{compact}}
H^j(Y,Y\setminus D;\mathbf Q).
\]
For compact \(Y\), the terminal compact subset \(D=Y\) gives \(H_c^j(Y;\mathbf Q)=H^j(Y;\mathbf Q)\). For Euclidean space we use the cofinal closed balls and their relative groups, as in Hatcher\textquotesingle s Example~3.34; this gives \(\mathbf Q\) in the Euclidean dimension and zero in every other degree. \cite[p.~244 and Example 3.34]{Hatcher2002}

We also specify the compactification comparison used below. Under stereographic compactification \(\mathbf R^d\cup\{\infty\}=S^d\), \(d>0\), the complement of a closed ball, together with \(\infty\), is a contractible open spherical cap. Excision of \(\infty\) identifies the relative groups of the sphere and this cap with those of \(\mathbf R^d\) and the complement of the ball. Inclusion of the distinguished point into the cap induces the isomorphism from these relative sphere groups to \(H^j(S^d,\{\infty\};\mathbf Q)=\widetilde H^j(S^d;\mathbf Q)\). The maps are compatible as the ball grows; their inverse maps therefore give the inverse comparison in the direct limit. This proves \(H_c^j(\mathbf R^d;\mathbf Q)\simeq\widetilde H^j((\mathbf R^d)^+;\mathbf Q)\) by the displayed maps. For \(d=0\), the two sides are the cohomology of a point and the reduced cohomology of the two-point compactification, with the same generator. The relative sequence, induced maps, and excision used here are the singular-cohomology constructions in Hatcher. \cite[\S3.1, pp.~200--201]{Hatcher2002}

For a finite disjoint union of these Euclidean spaces, component restrictions and the sum of extensions by zero give inverse direct-sum maps. Its compactification maps to the wedge of the component compactifications by sending each finite point to its own component and the added point to the common basepoint. The inverse uses the same componentwise rule and sends the common basepoint to the added point; compactness and the quotient topology give continuity. We thus obtain the corresponding reduced-cohomology comparison, with inverse induced by the inverse homeomorphism. We use this comparison only for these strata. For the compact Schubert filtration, we construct compatible triangulations and explicit neighborhood deformation retractions below, and then obtain its exact sequence from the relative sequence of the resulting good pairs.

\paragraph{The common base model and the concrete root coordinates}\label{c76:a-step-05}
We compare the complex and finite-field fibers through the two ring homomorphisms
\[
\mathbf Z\longrightarrow\mathbf C,\quad m\longmapsto m\cdot1,
\qquad
\mathbf Z\longrightarrow\mathbf F_q,\quad m\longmapsto(m\bmod p)\cdot1,
\]
where \(p=\operatorname{char}\mathbf F_q\). Thus our notation \(G_{\mathbf C}\) and \(G_{\mathbf F_q}\) denotes the fibers of the shared split integral root-datum model. The same choice of roots, Weyl group, lengths, and characteristic-zero degrees indexes their cells. Every finite-field formula for this group concerns the split fiber over \(\mathbf F_q\); this specifies the actual base and group scope of the calculation.

Choose a basis \(\chi_1,\ldots,\chi_r\) of the character lattice of the split torus, and its dual cocharacter basis \(\lambda_1,\ldots,\lambda_r\). The torus coordinates and inverse are
\[
t\longmapsto(\chi_1(t),\ldots,\chi_r(t)),\qquad
(a_1,\ldots,a_r)\longmapsto\prod_{i=1}^r\lambda_i(a_i).
\]
The pairing \(\langle\chi_j,\lambda_i\rangle=\delta_{ij}\) makes the first composite \((a_i)\mapsto(a_i)\). The other composite has the same value under every character as \(t\); characters of the chosen split torus separate its points, as is also seen from its Laurent-polynomial coordinate algebra. We obtain the other identity composite.

Order the positive roots by increasing height, with a fixed order inside each height. The forward root-coordinate map is
\begin{equation}
\label{c76:a-1}
(a_\alpha)_{\alpha\in\Phi^+}\longmapsto
\prod_{\alpha\in\Phi^+}x_\alpha(a_\alpha).
\end{equation}
We spell out its inverse algorithm using the height quotients in the structural input. Put \(u_1=u\). At height \(h\), project \(u_h\in U_{\ge h}\) to
\[
U_{\ge h}/U_{\ge h+1}
=\prod_{\operatorname{ht}\alpha=h}U_\alpha.
\]
Read its coordinates \(a_\alpha\) by the root isomorphisms \(x_\alpha^{-1}\), and set
\begin{equation}
\label{c76:a-2}
u_{h+1}=\left(\prod_{\operatorname{ht}\alpha=h}x_\alpha(a_\alpha)\right)^{-1}u_h.
\end{equation}
The projection of this element to the displayed quotient is the identity, so it lies in \(U_{\ge h+1}\). After the largest root height we reach the identity element. Multiplying the defining equations reconstructs \(u\) by \eqref{c76:a-1}. Starting with \eqref{c76:a-1}, projection to each successive height quotient recovers exactly its coordinates, so the reverse composite also gives the original coordinate tuple. The same procedure, restricted to the closed root set \(\Phi_w\), gives mutually inverse coordinates for \(U_w\). Closure follows directly: a sum of two positive roots in \(\Phi_w\) has negative image under \(w^{-1}\), whenever that sum is a root.

The semidirect-product coordinates on \(B\) and their inverse are
\begin{equation}
\label{c76:a-3}
T_0\times U\longrightarrow B,\quad(t,u)\longmapsto tu,
\qquad
b\longmapsto\bigl(\pi(b),\pi(b)^{-1}b\bigr),
\end{equation}
where \(\pi:B\to T_0\) is the homomorphism projecting the split semidirect product onto its torus factor. Substitution gives both composites. Combining \eqref{c76:a-1}--\eqref{c76:a-3} gives explicit mutually inverse variety coordinates
\begin{equation}
\label{c76:a-4}
B\longleftrightarrow\mathbf G_m^r\times\mathbf A^N.
\end{equation}

\paragraph{Cell charts and the rational-point coset maps}\label{c76:a-step-06}
For \(w\in W\), we write
\begin{equation}
\label{c76:a-5}
u_w(a)=\prod_{\alpha\in\Phi_w}x_\alpha(a_\alpha),\qquad
\psi_w:\mathbf A^{\ell(w)}\longrightarrow C_w,
\quad a\longmapsto u_w(a)\dot wB.
\end{equation}
The inverse sends \(gB\in C_w\) to the root coordinates of the unique \(u\in U_w\) in the Bruhat factorization \(g=u\dot wb\). Replacing \(g\) by \(gb'\), \(b'\in B\), changes the second factor to \(bb'\) and leaves \(u\) fixed, so the inverse is well defined. The extraction procedure \eqref{c76:a-2} recovers \(a\) from \(u_w(a)\); reconstructing \(u\dot wB\) recovers \(gB\). These prove both composites of \eqref{c76:a-5} and its inverse. The maps are defined over the base field because all root coordinates and chosen representatives are defined there.

For any field \(k\) in this split setting, we define
\begin{equation}
\label{c76:a-6}
f:G(k)/B(k)\longrightarrow(G/B)(k),\qquad gB(k)\longmapsto gB.
\end{equation}
Right multiplication by \(B(k)\) fixes the image. For \(x\in(G/B)(k)\), the disjoint cells give a unique \(w\) with \(x\in C_w(k)\), and its inverse chart gives \(a=\psi_w^{-1}(x)\in k^{\ell(w)}\). We define the section and the inverse coset map
\begin{equation}
\label{c76:a-7}
s(x)=u_w(a)\dot w\in G(k),\qquad
j(x)=s(x)B(k).
\end{equation}
We have \(fj(x)=u_w(a)\dot wB=x\). Given \(g\in G(k)\), its unique Bruhat factorization is defined over \(k\), so \(g=u_w(a)\dot wb\) with \(b\in B(k)\). Therefore
\[
jf(gB(k))=u_w(a)\dot wB(k)=gB(k).
\]
We have proved the inverse maps between the finite-group cosets and the rational points without leaving any rational-point surjectivity implicit. They are equivariant under left multiplication by \(G(k)\), since \(f(hgB(k))=h(gB)\) and the inverse is uniquely determined.

\paragraph{Dimensions and finite-field cardinalities}\label{c76:a-step-07}
The coordinates \eqref{c76:a-4} give
\begin{equation}
\label{c76:a-8}
\dim B=r+N,\qquad \#B(\mathbf F_q)=(q-1)^r q^N.
\end{equation}
The charts \eqref{c76:a-5} give a finite union of cells of dimensions \(\ell(w)\le N\), with an open cell of dimension \(N\). Consequently
\begin{equation}
\label{c76:a-9}
\dim(G/B)=N,\qquad
\#(G/B)(\mathbf F_q)=\sum_{w\in W}q^{\ell(w)}.
\end{equation}
Each coset of \(B(\mathbf F_q)\) in \(G(\mathbf F_q)\) has cardinality \(\#B(\mathbf F_q)\), by the mutually inverse maps \(b\mapsto gb\) and \(h\mapsto g^{-1}h\) for fixed \(g\). Applying \eqref{c76:a-6}--\eqref{c76:a-9}, followed by \eqref{c76:a-ld}, gives
\begin{equation}
\label{c76:a-10}
\boxed{\#(G/B)(\mathbf F_q)
=\prod_{i=1}^r(1+q+\cdots+q^{d_i-1})
=\frac{\prod_{i=1}^r(q^{d_i}-1)}{(q-1)^r}}
\end{equation}
and
\begin{equation}
\label{c76:a-11}
\boxed{\#G(\mathbf F_q)=q^N\prod_{i=1}^r(q^{d_i}-1)},\qquad
\boxed{\#B(\mathbf F_q)=q^N(q-1)^r}.
\end{equation}
We also recover \(\dim G=2N+r\) from the open Bruhat stratum \(U_{w_0}\dot w_0B\simeq\mathbf A^N\times B\). Our derivation applies to each split semisimple root datum, including its specified central-isogeny form, because the stated root and Bruhat coordinates apply to that datum itself.

\paragraph{Which quotient is being counted?}
\label{c76:quotient-order}
In the notation of \citep[\S9, Theorem~25 and Lemma~54]{Steinberg1967Chevalley}
one distinguishes the universal finite Chevalley group and
its quotient by the center. For the latter one divides by the
order of that center, as in the comparison by GPT-6 Astra
\citep[D17-633 and D17-670]{IVD80134}. Taking the points of
the adjoint algebraic group is a different operation. A rational
point of the quotient need not lift to a rational point of the
covering group. Already for \(\mathrm{SL}_2\) at odd \(q\),
the quotient of the finite group by its center has half the
order of \(\mathrm{PGL}_2(\mathbf F_q)\). The determinant
square class gives exactly the obstruction, by
Proposition~\ref{c76:prop-four-matrix-groups} below.
Thus there is no center divisor in \eqref{c76:a-11}.

\paragraph{The cohomology calculation with its actual comparison maps}\label{c76:a-step-08}
We take \(X=(G_{\mathbf C}/B_{\mathbf C})(\mathbf C)\) with its usual complex topology, and define the Poincare polynomial by cohomological degree:
\begin{equation}
\label{c76:a-12}
P_X(T)=\sum_{j\ge0}\dim_{\mathbf Q}H^j(X;\mathbf Q)T^j.
\end{equation}
Let \(a_m=\#\{w:\ell(w)=m\}\) and set
\[
X_m=\coprod_{\ell(w)\le m}C_w(\mathbf C),\qquad
X_{-1}=\varnothing,\qquad U_m=X_m\setminus X_{m-1}.
\]
We verify closedness directly from the finite orbit decomposition. Each cell \(C_w\) is a locally closed irreducible \(B\)-orbit and is open in its closure. Its closure is \(B\)-stable, so its boundary is a union of cells. Each boundary cell has smaller dimension: a proper closed subset of an irreducible variety has smaller dimension, since every chain of irreducible closed subsets inside it extends by the containing variety. Consequently the closure of a cell of dimension at most \(m\) is a union of cells of dimension at most \(m\). The finite union of these closures is exactly \(X_m\), so \(X_m\) is closed in the projective variety \(X\), hence compact. We have
\begin{equation}
\label{c76:a-13}
U_m=\coprod_{\ell(w)=m}C_w(\mathbf C)
\longleftrightarrow\coprod_{\ell(w)=m}\mathbf C^m
\end{equation}
through the maps \(\psi_w\) and their proved inverses. On each component, the real-coordinate map
\[
(z_1,\ldots,z_m)\longmapsto
(\operatorname{Re}z_1,\operatorname{Im}z_1,\ldots,\operatorname{Re}z_m,\operatorname{Im}z_m)
\]
has inverse \((x_1,y_1,\ldots,x_m,y_m)\mapsto(x_1+iy_1,\ldots,x_m+iy_m)\). For \(d=2m\), the one-point compactification map is
\begin{equation}
\label{c76:a-14}
\sigma:\mathbf R^d\cup\{\infty\}\longrightarrow S^d,
\quad x\longmapsto\left(\frac{2x}{1+\|x\|^2},\frac{\|x\|^2-1}{1+\|x\|^2}\right),
\quad\infty\longmapsto(0,1).
\end{equation}
Its inverse sends \((v,t)\ne(0,1)\) to \(v/(1-t)\) and \((0,1)\) to \(\infty\). We check \(1-t=2/(1+\|x\|^2)\) in the forward formula, giving \(v/(1-t)=x\). Conversely, on the sphere,
\[
\left\|\frac v{1-t}\right\|^2=\frac{1-t^2}{(1-t)^2}=\frac{1+t}{1-t},
\]
which reconstructs both \(v\) and \(t\) on substitution. The formulas and their limiting values at infinity prove continuity. For \(d=0\), the same rule sends the unique finite point to the south point of \(S^0\) and \(\infty\) to its north point. We have therefore supplied inverse homeomorphisms in every dimension used here.

Pullback by each of these homeomorphisms and pullback by its inverse are inverse cohomology maps by functoriality. The finite direct-sum maps for \eqref{c76:a-13} are restrictions to the components, with inverse the sum of extensions by zero. The identity composites follow by restricting each extension to every component. Applying the sphere calculation in the declared topological input yields
\begin{equation}
\label{c76:a-15}
H_c^j(U_m;\mathbf Q)=
\begin{cases}
\mathbf Q^{a_m},&j=2m,\\
0,&j\ne2m.
\end{cases}
\end{equation}

\paragraph{Compatible triangulation and the good pairs.}\label{c76:a-method-good-pair}
We supply the neighborhood retractions needed for the relative singular cohomology sequence. We take a closed projective embedding \(\iota:X\longrightarrow\mathbf{CP}^{s}\), using projectivity of the Borel quotient. \cite[Theorem 1.1.8, p.~9]{Conrad2014Reductive} We realize projective space inside the real vector space of Hermitian matrices by
\[
\rho:\mathbf{CP}^{s}\longrightarrow\operatorname{Herm}_{s+1},
\qquad [z]\longmapsto\frac{zz^*}{z^*z}.
\]
Its image consists exactly of the matrices \(P\) with \(P^*=P\), \(P^2=P\), and \(\operatorname{tr}P=1\). Such a matrix is the orthogonal projection onto a complex line. Its inverse image under \(\rho\) is that line: on the chart \(P_{jj}>0\) we take the projective class of the nonzero column \(P_{*j}\). The columns give the same line, and the affine coordinates are \(z_i/z_j=P_{ij}/P_{jj}\). Substitution into the projection formula gives \(\rho([P_{*j}])=P\); starting with \([z]\), the column is a nonzero scalar multiple of \(z\). These prove the two identity composites and continuity of both maps on the stated charts.

Put \(E_m=\rho\iota(X_m)\) and \(E=\rho\iota(X)\). Each is compact and semialgebraic. To see the latter assertion from its equations, take homogeneous polynomial equations for the projective algebraic subset \(\iota(X_m)\). On \(P_{jj}>0\), their real and imaginary parts, evaluated on the column \(P_{*j}\), are real polynomial equations in the matrix entries. The finite union over \(j\), together with the projection equations above, describes precisely \(E_m\). The same description applies to \(E\). Thus the finite family \(E_0,\ldots,E_N=E\) satisfies the bounded semialgebraic hypotheses of \L{}ojasiewicz\textquotesingle s compatible triangulation theorem. \cite[\S3, Theorem 3 and property (c), pp.~463--464]{Lojasiewicz1964Triangulation}

That theorem gives a finite simplicial complex \(K\) and a semialgebraic homeomorphism \(\tau:|K|\longrightarrow\bigcup_{m=0}^N\overline E_m=E\), with every open simplex carried wholly into or wholly outside each \(E_m\). Since \(E_m\) is closed, all faces of a simplex carried into \(E_m\) are carried into it too. We therefore obtain subcomplexes \(K_m\subseteq K\), with \(K_{-1}=\varnothing\), and the actual mutually inverse pair maps
\[
h=\iota^{-1}\rho^{-1}\tau:|K|\longrightarrow X,
\qquad h^{-1}=\tau^{-1}\rho\iota,
\qquad h(|K_m|)=X_m.
\]
Each composite cancels the three displayed inverse pairs. We use these same maps on every filtration term.

We write \(B:|\operatorname{sd}K|\longrightarrow|K|\) for the face-barycenter map of Theorem~\ref{io:thm-realization}:
\[
B\!\left(\sum_F\lambda_Fe_F\right)
=\sum_F\lambda_F\frac{1}{|F|}\sum_{v\in F}e_v.
\]
For a point with distinct positive coordinates \(c_1>\cdots>c_k>0\), we put \(c_{k+1}=0\), \(F_j=\{v:z_v\ge c_j\}\), and
\[
B^{-1}(z)=\sum_{j=1}^k|F_j|(c_j-c_{j+1})e_{F_j}.
\]
The coordinate identities proved in Section~\ref{c76:suspension-surface-counterexample} give both inverse composites and show that these maps restrict to every \(|\operatorname{sd}K_m|\leftrightarrow|K_m|\). We therefore use
\[
h_{\mathrm{sd}}=h\circ B,\qquad
h_{\mathrm{sd}}^{-1}=B^{-1}\circ h^{-1}
\]
on the subdivided realization and its filtration terms.

After one barycentric subdivision, \(L_{m-1}=\operatorname{sd}K_{m-1}\) is a full subcomplex of \(L_m=\operatorname{sd}K_m\): the vertices of a simplex are a chain of faces, and a chain all of whose faces belong to \(K_{m-1}\) is itself a simplex of \(\operatorname{sd}K_{m-1}\). We adjoin an isolated vertex \(v_\infty\) and write
\[
M_m=L_m\amalg\{v_\infty\},\qquad
A_m=L_{m-1}\amalg\{v_\infty\}.
\]
For the barycentric coordinate functions \(t_v\) on \(|M_m|\), define
\[
a(x)=\sum_{v\in A_m}t_v(x),\qquad
V_m=\{x:a(x)>0\},\qquad
r_m(x)=\sum_{v\in A_m}\frac{t_v(x)}{a(x)}v.
\]
The set \(V_m\) is an open neighborhood of \(|A_m|\). Fullness places \(r_m(x)\) in the face of the carrier simplex spanned by its vertices in \(A_m\), hence in \(|A_m|\). The formula
\[
R_m(x,u)=(1-u)x+u r_m(x),\qquad 0\le u\le1,
\]
is continuous, stays in that carrier simplex, and satisfies
\(a(R_m(x,u))=(1-u)a(x)+u>0\). It fixes \(|A_m|\), starts at the identity, and ends at \(r_m\). We have an explicit strong deformation retraction of \(V_m\) onto \(|A_m|\). This is the finite simplicial instance of the subcomplex-neighborhood construction recorded by Hatcher. \cite[Proposition A.5, p.~523]{Hatcher2002}

Extending \(h_{\mathrm{sd}}\) by \(h_{\mathrm{sd}}^+(v_\infty)=\infty\) and extending its displayed inverse in the same way, we transport the neighborhood and homotopy by
\[
h_{\mathrm{sd}}^+(V_m),\qquad
(y,u)\longmapsto h_{\mathrm{sd}}^+R_m((h_{\mathrm{sd}}^+)^{-1}y,u).
\]
These are a neighborhood of \(X_{m-1}^+\) in \(X_m^+\) and its strong deformation retraction onto \(X_{m-1}^+\). The formulas include \(m=0\), where the preceding term is the isolated basepoint. We have established the good-pair hypothesis needed for the quotient map to induce the relative-cohomology isomorphism. \cite[\S3.1, Exercise 8(b), p.~205]{Hatcher2002}

For completeness, we describe the maps from the strata to the filtration. In the pointed compact spaces, the quotient that collapses \(X_{m-1}\) together with the added basepoint to one point has the explicit homeomorphism
\begin{equation}
\label{c76:a-16}
X_m^+/X_{m-1}^+\longrightarrow U_m^+,
\quad[x]\longmapsto x\ (x\in U_m),\qquad
[X_{m-1}^+]\longmapsto\infty.
\end{equation}
The inverse sends \(x\in U_m\) to \([x]\) and \(\infty\) to the collapsed class. Its composites are identities. Continuity follows from the quotient definition and the compact-Hausdorff topology; a neighborhood of the added point in \(U_m^+\) is the complement of a compact subset of \(U_m\), exactly the required quotient neighborhood. Write \(\beta_m\) for this homeomorphism and \(q_m:X_m^+\longrightarrow X_m^+/X_{m-1}^+\) for the quotient map. The good-pair construction above and the quotient-cohomology comparison give the isomorphism
\[
\kappa_m=q_m^*\beta_m^*:
\widetilde H^j(U_m^+;\mathbf Q)
\longrightarrow H^j(X_m^+,X_{m-1}^+;\mathbf Q),
\qquad
\kappa_m^{-1}=(\beta_m^{-1})^*(q_m^*)^{-1}.
\]
The inverse identities follow from \(\beta_m^{-1}\beta_m=1\), \(\beta_m\beta_m^{-1}=1\), and the bijectivity of \(q_m^*\) for this good pair. \cite[\S3.1, Exercise 8(b), p.~205]{Hatcher2002} We compose \(\kappa_m\) with the compactification comparison already specified for \(U_m\). The map from relative to reduced cohomology then gives \(j_{m,!}:H_c^j(U_m)\longrightarrow\widetilde H^j(X_m^+)=H^j(X_m)\); equivalently it is pullback along the collapse \(\beta_m q_m\). Restriction gives \(i_m^*:H^j(X_m)\longrightarrow H^j(X_{m-1})\). The reduced relative cohomology sequence of \((X_m^+,X_{m-1}^+)\), whose second space always contains the added basepoint, now gives the exact sequence \cite[\S3.1, p.~200]{Hatcher2002}
\begin{equation}
\label{c76:a-17}
\cdots\longrightarrow H_c^j(U_m)
\xrightarrow{j_{m,!}}H^j(X_m)
\xrightarrow{i_m^*}H^j(X_{m-1})
\longrightarrow H_c^{j+1}(U_m)\longrightarrow\cdots.
\end{equation}

Starting from \(X_{-1}=\varnothing\), we induct on \(m\). The induction states that odd cohomology vanishes, cohomology above \(2m\) vanishes, and \(\dim H^{2h}(X_m)=a_h\) for \(0\le h\le m\). In degrees below \(2m-1\), both neighboring compact-support groups in \eqref{c76:a-17} vanish, so restriction is an isomorphism. In degree \(2m-1\), its preceding group and its target both vanish, so that odd group is zero. In degree \(2m\), the neighboring groups \(H^{2m-1}(X_{m-1})\) and \(H^{2m}(X_{m-1})\) vanish, so \(j_{m,!}\) is an isomorphism from \(\mathbf Q^{a_m}\). All higher groups vanish by the same sequence. This proves the induction and therefore
\begin{equation}
\label{c76:a-18}
\boxed{P_X(T)=\sum_{w\in W}T^{2\ell(w)}}.
\end{equation}

We can specify the inverse maps behind the cohomology vector-space coordinates in this argument. Choose the usual sphere generator for each component in \eqref{c76:a-14}, and let \(A_m:\mathbf Q^{a_m}\to H_c^{2m}(U_m)\) be the sum of their transported generators. Its inverse reads the component coefficients through the inverse homeomorphisms and the sphere cohomology generators. For \(m<k\le N\), restriction in degree \(2m\) is an isomorphism. Given \(v\in\mathbf Q^{a_m}\), first form \(j_{m,!}A_m(v)\in H^{2m}(X_m)\), and at each successive stage take the unique class restricting to the previously obtained class. This finite, uniquely specified lifting formula gives a map \(E_m:\mathbf Q^{a_m}\to H^{2m}(X)\). In reverse, restrict a class to \(X_m\), take its unique preimage under \(j_{m,!}\), and apply \(A_m^{-1}\). At the initial stage the two operations cancel because \(j_{m,!}\) is bijective; at every later stage they cancel because restriction is bijective. Thus both composites are identities. This supplies the explicit cohomology comparison and its inverse used to read the coefficients in \eqref{c76:a-18}.

\paragraph{Resolving the two rational expressions by multiplication}\label{c76:a-step-09}
Substituting \(t=T^2\) into \eqref{c76:a-ld} and using \eqref{c76:a-18}, we obtain
\begin{equation}
\label{c76:a-19}
\boxed{P_X(T)=\prod_{i=1}^r(1+T^2+\cdots+T^{2(d_i-1)})
=\frac{\prod_{i=1}^r(1-T^{2d_i})}{(1-T^2)^r}}.
\end{equation}
The identity follows factor by factor from the exact polynomial multiplication
\[
(1-T^2)(1+T^2+\cdots+T^{2(d_i-1)})=1-T^{2d_i}.
\]
For the other displayed rational expression we put
\[
R(T)=\frac{(1-T^2)^r}{\prod_{i=1}^r(1-T^{2d_i})}.
\]
Multiplying the two explicit expressions gives
\begin{equation}
\label{c76:a-20}
R(T)P_X(T)=1,\qquad R(T)=P_X(T)^{-1}
\end{equation}
in the rational-function field and in the formal power-series ring at \(T=0\). We thereby determine the direction by an actual inverse formula.

For positive rank we can also read a coefficient that records the difference. There are no nonzero invariant linear forms on the root span: invariance under the simple reflection in \(\alpha_i\) forces the value on \(\alpha_i\) to vanish, and the simple roots span. Thus every \(d_i\ge2\), and \eqref{c76:a-19}--\eqref{c76:a-20} give
\[
P_X(T)=1+rT^2+O(T^4),\qquad R(T)=1-rT^2+O(T^4).
\]
This compares their coefficients in the precise cohomological convention \eqref{c76:a-12}. For rank zero the empty products and the sole length-zero cell give \(P_X=R=1\). Finally, the largest length is \(N\), so comparing degrees in \eqref{c76:a-19} gives \(\sum_i(d_i-1)=N\); substituting \(T=1\) in its polynomial form gives \(P_X(1)=\prod_i d_i=\#W\).

\paragraph{The classical compact-group formula.}\label{c76:a-step-10}
We can also record the scope of Borel\textquotesingle s calculation: for a compact connected Lie group \(K\) with maximal torus \(S\), Proposition~26.1 gives the real-cohomology Poincare polynomial of \(K/S\), with the factors arising from invariant degrees in the numerator. Proposition~27.2 gives the correspondence between these degrees and the Weyl invariant generators. \cite[pp.~190 and 194]{Borel1953Cohomologie} Our calculation of the complex flag polynomial above uses the explicit cell maps and cohomology maps already constructed.
\paragraph{Rank-one control from matrices and lines}\label{c76:a-step-11}
For \(G=\operatorname{SL}_2\), let \(B\) be its upper triangular subgroup. We define
\[
G(k)/B(k)\longrightarrow\mathbf P^1(k),\qquad gB(k)\longmapsto gke_1.
\]
For \(L=ke_1\), we use the representative \(I_2\). For \(L=k(t,1)^{\mathsf t}\), we use
\[
g_t=\begin{pmatrix}1&t\\0&1\end{pmatrix}
\begin{pmatrix}0&-1\\1&0\end{pmatrix}
=\begin{pmatrix}t&-1\\1&0\end{pmatrix}.
\]
The inverse sends the indicated line to the indicated coset. The forward composite recovers the first-column line. For the reverse composite, \(g_L^{-1}g\) preserves \(ke_1\), so its lower left entry vanishes; determinant \(1\) puts it in \(B(k)\). We have the two cells \(\{ke_1\}\) and \(\{k(t,1):t\in k\}\), with inverse coordinate \((x,y)\mapsto x/y\) on \(y\ne0\).

Here \(r=N=1\). The Weyl reflection acts by \(x\mapsto-x\), and its invariant polynomials are precisely the polynomials in \(x^2\), so \(d_1=2\). We directly obtain
\[
P_X(T)=1+T^2,\quad R(T)=\frac1{1+T^2},\quad
\#X(\mathbf F_q)=q+1,
\]
\[
\begin{aligned}
\#B(\mathbf F_q)&=q(q-1),\\
\#\operatorname{SL}_2(\mathbf F_q)&=q(q-1)(q+1),\\
\dim B&=2,\quad\dim X=1.
\end{aligned}
\]
The direct matrix calculation in Section~\ref{c76:matrix-groups} supplies finite controls at \(q=2,3,4,5\), including the exact homomorphism to \(\operatorname{PGL}_2\).

\paragraph{Type-\(A_2\) control from complete flags in three dimensions}\label{c76:a-step-12}
For \(G=\operatorname{SL}_3(k)\), we use the upper triangular subgroup \(B\). A complete flag consists of \(L<P<k^3\), with dimensions \(1,2,3\). We define
\begin{equation}
\label{c76:a-21}
gB(k)\longmapsto\bigl(\operatorname{span}(g e_1),
\operatorname{span}(g e_1,g e_2)\bigr).
\end{equation}
For its inverse, choose \(v_1\in L\setminus\{0\}\), \(v_2\in P\setminus L\), and \(v_3\in k^3\setminus P\), and set \(a=\det(v_1,v_2,v_3)\). We send the flag to the coset of the matrix with columns \(v_1,v_2,a^{-1}v_3\). Its determinant is \(1\), and its first two column spans recover the flag. Two such adapted determinant-one bases differ by an upper triangular determinant-one matrix, because each successive column lies in the prescribed nested span. Their cosets \(gB(k)\) are therefore equal, proving independence of choices. For the other composite, the columns of \(g\) themselves are an adapted determinant-one basis, so the constructed coset is \(gB(k)\). We have proved both composites of \eqref{c76:a-21} and its inverse.

We count lines by the free scalar action on nonzero vectors, giving \(q^2+q+1\) lines in \(\mathbf F_q^3\). For a fixed line \(L\), let \(\pi:k^3\to k^3/L\) be the quotient map. The plane-to-line maps are
\[
\begin{aligned}
\{P:L<P<k^3,\ \dim P=2\}&\longleftrightarrow\mathbf P(k^3/L),\\
P&\longmapsto\pi(P),\qquad M\longmapsto\pi^{-1}(M).
\end{aligned}
\]
We have \(\pi^{-1}\pi(P)=P\) because \(L\subset P\), and \(\pi\pi^{-1}(M)=M\) because \(\pi\) is surjective. A basis of the two-dimensional quotient identifies its lines with \(\mathbf P^1(k)\), using the explicit line coordinates already proved. Thus
\[
\#X(\mathbf F_q)=(q^2+q+1)(q+1)=1+2q+2q^2+q^3.
\]
The Weyl group is \(S_3\); listing the six permutations by their inversion counts gives lengths \(0,1,1,2,2,3\). Its reflection representation is \(x_1+x_2+x_3=0\), and its invariant degrees are \(2,3\). We can verify the latter directly: any invariant polynomial on that plane extends to a symmetric polynomial on \(\mathbf C^3\) by composing with
\[
(x_1,x_2,x_3)\longmapsto(x_1,x_2,x_3)-\frac{x_1+x_2+x_3}{3}(1,1,1).
\]
The elementary symmetric elimination algorithm expresses a symmetric polynomial in \(e_1,e_2,e_3\): for a leading monomial with exponents \(a\ge b\ge c\), subtract its coefficient times \(e_1^{a-b}e_2^{b-c}e_3^c\), which has that leading monomial, and continue through the finitely many monomials of bounded degree. On the plane \(e_1=0\), this leaves a polynomial in \(e_2,e_3\). These two are algebraically independent, because for every \((a,b)\in\mathbf C^2\), the roots of \(z^3+az-b\) have sum \(0\), second elementary symmetric function \(a\), and third elementary symmetric function \(b\). Their degrees are \(2\) and \(3\), as asserted.

We therefore obtain the explicit controls
\[
\begin{aligned}
P_X(T)&=(1+T^2)(1+T^2+T^4)=1+2T^2+2T^4+T^6,\\
R(T)&=\frac1{1+2T^2+2T^4+T^6},
\end{aligned}
\]
\[
r=2,\quad N=3,\quad\dim B=5,\quad\dim X=3,
\]
\[
\#B(\mathbf F_q)=q^3(q-1)^2,\qquad
\#\operatorname{SL}_3(\mathbf F_q)=q^3(q^2-1)(q^3-1).
\]
We enumerate all lines, all planes, all incidence flags, and all determinant-one matrices over \(\mathbf F_2\) and \(\mathbf F_3\), verify the coset inverse on every matrix, and obtain
\[
\begin{array}{c|rrr}
q&\#X(\mathbf F_q)&\#B(\mathbf F_q)&\#\operatorname{SL}_3(\mathbf F_q)\\\hline
2&21&8&168\\
3&52&108&5616
\end{array}
\]
We also construct every type-\(A_2\) root-cell chart from elementary matrices and signed permutation representatives, verify its inverse on every point, and check that the six cells form a disjoint cover with sizes \(q^{\ell(w)}\). These finite checks also verify the length polynomials and the product with the reciprocal formal series. The calculation uses precisely the split fibers and the characteristic-zero Weyl degrees specified above.

\end{proof}
\subsection{Four matrix groups and the maps between them}
\label{c76:matrix-groups}
\begin{proposition}[The four orders and the projective homomorphism]
\label{c76:prop-four-matrix-groups}
For the finite field \(k=\mathbf F_q\), we obtain
\[
\begin{aligned}
\#\operatorname{SL}_1(k)&=1,\\
\#\operatorname{SL}_2(k)&=q(q-1)(q+1),\\
\#\operatorname{GL}_2(k)&=q(q-1)^2(q+1),\\
\#\operatorname{PGL}_2(k)&=q(q-1)(q+1).
\end{aligned}
\]
We identify each upper-triangular coset space with the lines of \(k^2\) by explicit inverse maps. The homomorphism \(\varphi:\operatorname{SL}_2(k)\to\operatorname{PGL}_2(k)\), \(S\mapsto[S]\), has kernel \(\{tI_2:t^2=1\}\) and image consisting of determinant-square classes. Its kernel has cardinality \(\gcd(2,q-1)\); for even \(q\) we construct an inverse homomorphism explicitly.
\end{proposition}
\sourcecredit{ We give the determinant and scalar-orbit maps, their inverse maps, and the precise projective homomorphism below.}
\begin{proof}\leavevmode\phantomsection\label{c76:prop-four-matrix-groups:proof}
We write \(k=\mathbf F_q\), where \(q\) is a prime power, and we define
\[
\begin{aligned}
\operatorname{SL}_1(k)&=\{a\in k^\times:a=1\},\\
\operatorname{GL}_2(k)&=\{A\in M_2(k):\det A\ne0\},\\
\operatorname{SL}_2(k)&=\{A\in M_2(k):\det A=1\},
\end{aligned}
\]
\[
Z=\{tI_2:t\in k^\times\},\qquad
\operatorname{PGL}_2(k)=\operatorname{GL}_2(k)/Z.
\]
For this finite-field calculation we use the displayed quotient as the definition of the last group.

\paragraph{Direct counts and determinant fibers}\label{c76:b-step-01}
We obtain \(\#\operatorname{SL}_1(k)=1\) directly. We choose the first column \(v\) of an invertible matrix in \(q^2-1\) ways. Its span has \(q\) elements, so we choose the second column outside that span in \(q^2-q\) ways. Every such ordered pair gives exactly one matrix, and its two columns recover the pair. Thus
\[
\#\operatorname{GL}_2(k)=(q^2-1)(q^2-q)=q(q-1)^2(q+1).
\]
For \(a\in k^\times\), we put \(D_a=\operatorname{diag}(a,1)\). We have mutually inverse maps
\[
\Phi:\operatorname{SL}_2(k)\times k^\times\longrightarrow\operatorname{GL}_2(k),
\quad (S,a)\longmapsto D_aS,
\]
\[
\Psi:\operatorname{GL}_2(k)\longrightarrow\operatorname{SL}_2(k)\times k^\times,
\quad A\longmapsto\bigl(D_{\det A}^{-1}A,\det A\bigr).
\]
We check \(\det(D_aS)=a\), \(\det(D_{\det A}^{-1}A)=1\),
\[
\Psi\Phi(S,a)=(D_a^{-1}D_aS,a)=(S,a),\qquad
\Phi\Psi(A)=D_{\det A}D_{\det A}^{-1}A=A.
\]
For each fixed \(a\), the maps \(S\mapsto D_aS\) and \(A\mapsto D_a^{-1}A\) restrict to mutually inverse bijections between \(\operatorname{SL}_2(k)\) and \(\det^{-1}(a)\). Consequently
\[
\#\operatorname{SL}_2(k)=q(q-1)(q+1).
\]
The scalar action on \(\operatorname{GL}_2(k)\) is free: from \(tA=A\) we obtain \(tI_2=I_2\) by multiplying by \(A^{-1}\). Each orbit therefore has \(q-1\) elements, with the explicit bijection \(t\mapsto tA\). Hence
\[
\#\operatorname{PGL}_2(k)=q(q-1)(q+1).
\]
For the finite checks we encode each scalar orbit by its unique matrix whose first nonzero entry, in row order, is \(1\). Explicitly, with \(a_j\) that first entry, we use \(A\mapsto a_j^{-1}A\). Scalar multiplication preserves its position and changes it to \(ta_j\), so \((ta_j)^{-1}tA=a_j^{-1}A\). The inverse sends this representative to its scalar orbit. These two maps have identity composites on representatives and orbits.

\paragraph{The exact coset-to-line maps}\label{c76:b-step-02}
We write \(\mathcal L(k)\) for the set of one-dimensional subspaces of \(k^2\), and set
\[
L_t=k(1,t)^{\mathsf t}\quad(t\in k),\qquad L_\infty=k(0,1)^{\mathsf t}.
\]
A nonzero vector \((x,y)^{\mathsf t}\) spans \(L_{y/x}\) when \(x\ne0\), and spans \(L_\infty\) when \(x=0\). Distinct parameters give distinct lines by comparing their first coordinates and then their second coordinates. Thus this displayed parametrization and this displayed parameter-extraction map are inverse, and \(\#\mathcal L(k)=q+1\).

We let \(B_{\mathrm{GL}}\) be the invertible upper triangular matrices and \(B_{\mathrm{SL}}=B_{\mathrm{GL}}\cap\operatorname{SL}_2(k)\). For either \(H=\operatorname{GL}_2(k)\) or \(H=\operatorname{SL}_2(k)\), with the corresponding \(B_H\), we define
\[
f_H:H/B_H\longrightarrow\mathcal L(k),\qquad gB_H\longmapsto gke_1.
\]
Every element of \(B_H\) preserves \(ke_1\), so this formula is well defined. We use representatives
\[
A_t=\begin{pmatrix}1&0\\t&1\end{pmatrix},\qquad
A_\infty=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
They have determinant \(1\) and first-column spans \(L_t,L_\infty\). We define
\[
j_H(L_t)=A_tB_H,\qquad j_H(L_\infty)=A_\infty B_H.
\]
We directly obtain \(f_Hj_H(L)=L\). For \(L=gke_1\), the first column of \(A_L^{-1}g\) lies in \(ke_1\), so its lower left entry vanishes. It is invertible, and it has determinant \(1\) for \(H=\operatorname{SL}_2(k)\). Hence \(A_L^{-1}g\in B_H\), and
\[
j_Hf_H(gB_H)=A_LB_H=gB_H.
\]
These maps are equivariant for left multiplication on cosets and the natural action on lines, since \(f_H(hgB_H)=h(gke_1)\).

We put \(\overline B=B_{\mathrm{GL}}/Z\subset\operatorname{PGL}_2(k)\). We define
\[
f_{\mathrm P}:\operatorname{PGL}_2(k)/\overline B\longrightarrow\mathcal L(k),
\quad [g]\overline B\longmapsto gke_1,
\]
\[
j_{\mathrm P}(L)=[A_L]\overline B.
\]
Scalar multiplication fixes every line, so the first map is well defined. The same calculation \(A_L^{-1}g\in B_{\mathrm{GL}}\) proves both composites are identities. We also obtain the explicit orders
\[
\#B_{\mathrm{GL}}=q(q-1)^2,\qquad
\#B_{\mathrm{SL}}=q(q-1),\qquad
\#\overline B=q(q-1),
\]
by counting the two diagonal entries and upper right entry, imposing their product \(1\) in the second case, and dividing free scalar orbits in the third case.

\paragraph{The actual map between the two equal-order groups}\label{c76:b-step-03}
We define the homomorphism
\[
\varphi:\operatorname{SL}_2(k)\longrightarrow\operatorname{PGL}_2(k),\qquad S\longmapsto[S].
\]
We compute its kernel exactly:
\[
\ker\varphi=\{tI_2:t\in k^\times,\ t^2=1\}.
\]
In characteristic \(2\), the polynomial \(t^2-1=(t-1)^2\) has only the root \(1\). In odd characteristic its roots are the distinct elements \(1,-1\). Thus the kernel has size \(d=\gcd(2,q-1)\).

We define the determinant square-class homomorphism
\[
\delta:\operatorname{PGL}_2(k)\longrightarrow k^\times/(k^\times)^2,
\qquad [A]\longmapsto\det A\,(k^\times)^2.
\]
It is well defined because \(\det(tA)=t^2\det A\), and it is surjective because \(\delta([D_a])\) is the class of \(a\). We have
\[
\operatorname{im}\varphi=\ker\delta.
\]
Indeed, determinant \(1\) gives the trivial square class; conversely, from \(\det A=s^2\) we obtain \(s^{-1}A\in\operatorname{SL}_2(k)\) and \([s^{-1}A]=[A]\). The squaring map on \(k^\times\) has every nonempty fiber of size \(d\), by multiplying any one solution by the \(d\) roots of \(t^2=1\). Thus \(\#(k^\times/(k^\times)^2)=d\) and
\[
\#\operatorname{im}\varphi=\frac{q(q-1)(q+1)}{d}.
\]
We obtain mutually inverse maps
\[
\begin{aligned}
\operatorname{SL}_2(k)/\ker\varphi&\longleftrightarrow\ker\delta,\\
S\ker\varphi&\longmapsto[S],\\
[A]&\longmapsto(s^{-1}A)\ker\varphi\quad(\det A=s^2).
\end{aligned}
\]
Changing \(s\) to another square root multiplies \(s^{-1}A\) by an element of \(\ker\varphi\). Changing \(A\) to \(tA\) permits the square root \(ts\), which gives the same matrix. These observations prove well-definedness, and substitution proves the two composites are identities.

For even \(q\), squaring is injective on the finite field and hence bijective. We write \(s(A)\) for the unique root of \(s(A)^2=\det A\). The map
\[
\theta:\operatorname{PGL}_2(k)\longrightarrow\operatorname{SL}_2(k),\qquad
[A]\longmapsto s(A)^{-1}A
\]
is well defined because \(s(tA)=t s(A)\). We have \(\theta\varphi(S)=S\) and \(\varphi\theta([A])=[A]\). Also \(s(AB)=s(A)s(B)\), since the squares agree and the square root is unique, so \(\theta\) is a homomorphism. For odd \(q\), the displayed homomorphism \(\varphi\) instead has kernel \(\{I_2,-I_2\}\) and image of index \(2\), exactly as calculated above.

\paragraph{Definition-based finite controls}\label{c76:b-step-04}
We enumerate all matrix entries over the prime fields \(\mathbf F_2,\mathbf F_3,\mathbf F_5\) and over \(\mathbf F_4=\mathbf F_2[u]/(u^2+u+1)\). We use field addition and multiplication to construct all scalar orbits, determinant fibers, upper triangular subgroups, and cosets \(gB_H\), and we substitute every element of the finite domains into the displayed inverse maps. We obtain
\[
\begin{array}{c|rrrr|r|rr}
q&\#\operatorname{SL}_1&\#\operatorname{SL}_2&\#\operatorname{GL}_2&\#\operatorname{PGL}_2&q(q-1)(q+1)&\#\ker\varphi&\#\operatorname{im}\varphi\\\hline
2&1&6&6&6&6&1&6\\
3&1&24&48&24&24&2&12\\
4&1&60&180&60&60&1&60\\
5&1&120&480&120&120&2&60
\end{array}
\]
The formula \(q(q-1)(q+1)\) agrees with both \(\operatorname{SL}_2\) and \(\operatorname{PGL}_2\) throughout these controls. For \(\operatorname{GL}_2\) its ratio to the actual count is \(1/(q-1)\), with equality at \(q=2\). For \(\operatorname{SL}_1\) the actual count is \(1\), while \(q(q-1)(q+1)\ge6\). These conclusions use the explicit counting maps and the displayed homomorphism, kernel, and image.

\end{proof}
\subsection{Reading the count formulas on the manuscript leaf}
\label{c76:manuscript-count-readings}
We retain the expression displayed on printed leaf \(45\), scan~\(46\), in the form
\[
R(T)=\frac{(1-T^2)^r}{\prod_i(1-T^{2d_i})}.
\]
The exact multiplication \(R(T)P_X(T)=1\), proved above, identifies its relation to the cohomological polynomial. In rank one we obtain the explicit pair \(P_X(T)=1+T^2\) and \(R(T)=1/(1+T^2)\). The point-count line on the same leaf is recovered by \(\#X(\mathbf F_q)=P_X(\sqrt q)\), with the polynomial evaluation understood as \(T^{2j}\mapsto q^j\). This evaluation is the ring homomorphism \(\mathbf Z[T^2]\to\mathbf Z\) sending \(T^2\) to \(q\); it needs no choice of a square root in the finite field. \cite[printed p.~45, scan~46]{GrothCote76}

The same leaf has a table with the values \(6,24,60,120\) for \(\operatorname{SL}_2(\mathbf F_q)\) at \(q=2,3,4,5\), and the last special linear group count reads \(q(q-1)(q+1)\).
The transcription leaves the argument of \(\operatorname{SL}\)
uncertain between \(n\) and \(1\). The count itself can be
identified independently of that reading. The maps of
Proposition~\ref{c76:prop-four-matrix-groups} give
\[
\begin{aligned}
\#\operatorname{SL}_1(\mathbf F_q)&=1,\\
\#\operatorname{SL}_2(\mathbf F_q)&=q(q-1)(q+1),\\
\#\operatorname{PGL}_2(\mathbf F_q)&=q(q-1)(q+1).
\end{aligned}
\]
In dimension one the only determinant-one scalar is \(1\). The column count
and determinant fibers give the second formula. Among positive
matrix sizes \(n\) in \(\operatorname{SL}_n\) only \(n=2\) gives this
order. For \(n>2\) the upper left block embeds \(\operatorname{SL}_2\)
as a proper subgroup, since the elementary matrix \(I+E_{13}\)
lies outside its image. The third follows from the free scalar action on \(\operatorname{GL}_2\). The homomorphism \(S\mapsto[S]\), with its computed kernel and determinant-square image, supplies the precise relation between the two equal-order groups. \cite[printed p.~45, lower table and final count lines]{GrothCote76}

We leave the manuscript's final symbol \(B\) in the chain \(N=\#\Phi^+=\dim(G/B)=\dim B\) as written. For our calculation we name the subgroup \(B_{\mathrm{Bor}}\), the quotient \(\mathcal F=G/B_{\mathrm{Bor}}\), and the quotient map \(g\mapsto gB_{\mathrm{Bor}}\). Its cell and coset inverses were constructed above, and they give the unambiguous formulas
\[
\dim\mathcal F=N,\qquad \dim B_{\mathrm{Bor}}=N+r.
\]
These are the dimensions of the explicitly named objects used in our argument; we assign no additional referent to the manuscript's final \(B\).

\paragraph{Three checks on the notation.}\label{c76:gloss-orders}
Read the count beside the small sets at the top of the sheet
(\S\ref{io:sec-small-sets}). In the notation of
\citep[scan~46]{GrothCote76}, \(\mathrm{GP}(m)\) acts on
projective \(m\)-space. Thus the example with \(r=2,\ N=3\)
and degrees \(2,3\) concerns complete flags in the projective plane. The marginal
name Chevalley describes the groups. It singles out no
particular theorem or publication. Compare the readings in
\citep[U11--12, L06--07 and R01--02]{IVK76145} and the
discussion in \citep[D17-627, D17-633 and D17-670]{IVD80134}.

First, the brace with \(1+q+\cdots+q^{d-1}\) belongs to the
whole fraction \((q^d-1)/(q-1)\). The placement over the
numerator alone in the reading in D17-670 would lose the
denominator. For \(q=2\) the two geometric sums give
\(3\cdot7=21\). The expression marked \(1:P_{G/B}(\sqrt q)\)
gives \(1/21\). In the line for \(\mathrm{SL}_3\), distinguish
the size \(b=q^3(q-1)^2\) of each coset from the order
\(b\sum_i b_{2i}q^i\) of the group. Taking the entire latter
expression as the weight of each cell would insert the flag count
twice, giving \(168\cdot21\) in place of \(168\)
when \(q=2\).

Second, earlier readings of the final special linear group
include \(1\) \citep[SA04-K76-07]{IVR76145} and a choice
between \(1\) and \(2\) \citep[reading 046.22]{IVK76145}.
Claude Opus~5.5 reads \(2\) on folio~46. The sign in the
right column has two joined strokes compatible with \(n\).
The count settles which group fits the table, but the
handwriting leaves room for doubt.

Finally, an affine transformation \(x\mapsto Ax+v\) is
determined by the image of zero and the differences between
the images of the basis vectors and that image. Hence its
group has order \(q^m\#\mathrm{GL}_m(\mathbf F_q)\).
The remaining rows and the products beneath the table read
\[
\begin{array}{c|rrrr}
q&2&3&4&5\\\hline
\#\mathrm{GL}_1&1&2&3&4\\
\#\mathrm{Aff}(1)&2&6&12&20\\
\#\mathrm{Aff}(2)&24&432&2880&12000 .
\end{array}
\]

\paragraph{Two spaces above the flag variety.}
\label{c76:torus-fiber}
The sheet places \(G/T_0\simeq G/B\) beside a diagram of
classifying spaces. Over \(\mathbf C\) the first comparison
is a homotopy equivalence, as observed in
\citep[D17-670]{IVD80134}. Indeed the dimensions are \(2N\)
and \(N\), so for \(N>0\) the spaces cannot be isomorphic
as varieties. Here is a proof of the topological assertion
using the same coordinates as the count.

Put \(H_h=T_0 U_{\ge h}\) for the height filtration above
\citep[Proposition~5.1.16]{Conrad2014Reductive}. These groups
start with \(B\) and end with \(T_0\). Each map
\(G/H_{h+1}\to G/H_h\) has affine space fibers. In fact
\(u\mapsto uH_{h+1}\) identifies \(U_{\ge h}/U_{\ge h+1}\)
with the fiber at the identity coset. The torus acts linearly
by root characters and \(U_{\ge h}\) acts by translations.
Local sections of \(G\to G/H_h\) exist in the smooth topology
by exponentiating a complement to the Lie algebra of \(H_h\)
and translating the resulting local chart. Their transition maps
therefore act by affine transformations on the fiber. A partition
of unity on the base manifold gives a global section by affine
averaging of local sections of the affine bundle. Straight-line
contraction to it in each fiber is well defined in every chart.
Composing these homotopy equivalences gives the assertion.

In the compact form, let \(K\) be compact connected with
maximal torus \(S\) and the given Weyl data. The free contractible
space \(EK\) gives the bundle
\(K/S\longrightarrow EK/S\longrightarrow EK/K\).
Its last two terms model \(BS\) and \(BK\), respectively.
Borel's calculation gives polynomial generators in degrees
\(2d_i\) for the real cohomology of \(BK\), and \(r\)
generators of degree two for \(BS\)
\citep[Propositions~26.1, 27.1--2, pp.~190, 194]{Borel1953Cohomologie}.
In the cohomology spectral sequence the coefficients are
constant since \(\pi_1(BK)=\pi_0(K)=0\), and both base and
fiber have only even cohomology by the same calculation.
Every differential changes total degree by one and hence
vanishes. Taking dimensions, finite in each degree, gives
\[
 P_{BK}(T)P_{K/S}(T)=P_{BS}(T),\qquad
 P_{K/S}(T)=
 \frac{\prod_i(1-T^{2d_i})}{(1-T^2)^r}.
\]
Thus the classifying-space diagram itself determines the
direction of the quotient.

\subsection{What the flag polynomial forgets}
\label{c76:flag-characters}
How many copies of a particular representation occur in the
tensor product of two cohomology groups? The numbers of cells can give
its dimension while missing even
the direction of a comparison of multiplicities.

For example, the complex complete flag variety in dimension
\(n\) can be written as \(U(n)/S\) with \(S\) the diagonal
torus. Successive orthogonal complements in a flag give the
ordered orthogonal lines, and partial sums recover the flag.
The normalizer permutes the lines on the right, with quotient
\(S_n\). Pullback permutes their first Chern classes. By the
presentation recalled in Gui \citep[(1.3), (2.1)--(2.4)]{IVGui22},
these classes identify \(H^{2j}\) over \(\mathbf C\) with
degree \(j\) in the coinvariant algebra \(R\), the polynomial
algebra modulo the positive-degree symmetric polynomials.
The degree-one symmetric relation removes the fixed line.
Gui asks whether \(R_j\otimes R_j\) contains
\(R_{j+1}\otimes R_{j-1}\) as a representation
\citep[Conjecture~1]{IVGui22}.

\paragraph{From dimensions to characters.}
For a Weyl group \(W\) acting in its complexified reflection
representation \(V\), take the analogous quotient of
\(\operatorname{Sym}(V^*)\) by the ideal generated by all
positive-degree invariants. Write \(c_j(w)\) for the trace
on \(R_j\). Then
\begin{equation}\label{c76:eq-traces}
 \sum_j c_j(w)z^j=
 \frac{\prod_i(1-z^{d_i})}{\det(1-zw\mid V)}.
\end{equation}
This is the calculation of \citep[\S6, (6.1)]{IVGuiVtwo}.
Indeed, lift the quotient to a graded linear subspace by a
section averaged over \(W\). Multiplication by invariants
on these lifts gives a surjection from
\(\operatorname{Sym}(V^*)^W\otimes R\) onto
\(\operatorname{Sym}(V^*)\). After subtracting a lift, the
remainder is a sum of positive-degree invariants times
polynomials of lower degree, so induction applies. The
Hilbert series agree by Chevalley's Theorems A and B
\citep[pp.~778--779]{Chevalley1955Invariants}, proving
injectivity in each degree. The invariants have trivial
action. Diagonalizing \(w\) and summing the monomial traces
gives the reciprocal determinant for the symmetric algebra,
since the invariant inner product identifies \(V^*\) with
\(V\). This proves \eqref{c76:eq-traces}. At \(w=1\) and
\(z=T^2\) we recover precisely \eqref{c76:a-19}.

For \(S_3\) the determinants on the identity, a transposition
and a three-cycle are \((1-z)^2,\ 1-z^2,\ 1+z+z^2\).
With degrees \(2,3\) the traces of both \(R_1\) and \(R_2\)
are therefore \((2,0,-1)\). Squaring these entries and
subtracting the same row gives \((2,0,2)\). Thus
\[
 [R_1\otimes R_1]-[R_2\otimes R_0]
 =[\mathbf 1]+[\operatorname{sgn}].
\]
Compare \citep[Example~2.4]{IVGuiVone}.

\paragraph{A multiplicity lost in type \texorpdfstring{\(F_4\)}{F4}.}
\label{c76:f4}
The analogous assertion for all Weyl groups meets a specific
obstruction in \citep[Proposition~6.1, pp.~10--11]{IVGuiVtwo}.
Here are the data to reproduce it. In the simple root basis
take the four reflections with matrices obtained from the
identity by subtracting row \(i\) of the Cartan matrix from
row \(i\), one reflection for each \(i\), where
\[
 C=\begin{pmatrix}
 2&-1&0&0\\-1&2&-1&0\\0&-2&2&-1\\0&0&-1&2
 \end{pmatrix}.
\]
Starting at the identity, multiply each new matrix on the
left by each of the four reflections until no new matrix
appears. This gives \(1152\) matrices. For each, compute
\(D(z)=\det(1-zw)\) by summing the principal minors of order
\(i\) with sign \((-1)^i\) for its coefficient \(D_i\).
Starting with \(h_0=1\), use
\(h_j=-\sum_{i=1}^{\min(j,4)}D_i h_{j-i}\) through \(j=12\).
Thus \(h_j\) is the symmetric power trace. Averaging the
\(h_j\) gives the dimensions of invariants. Through degree
\(12\) the average series agrees with
\(\prod_{d\in\{2,6,8,12\}}(1-z^d)^{-1}\), which determines all four
degrees by successively taking out the lowest nonconstant
term's generator factor.

Put \(\eta=h_2-1\), the character after removing the invariant
quadratic form, and extract the \(c_j\) by multiplying
\(1/D(z)\) by the four numerator factors in
\eqref{c76:eq-traces}. The sums over these matrices are
\[
 \sum_w\eta^2=1152,\qquad
 \sum_w\eta c_9^2=117504,\qquad
 \sum_w\eta c_{10}c_8=118656.
\]
All traces are real. We have \(\eta(1)=10-1=9\). Division by \(1152\)
shows that \(\eta\) is irreducible and has multiplicities
\(102\) and \(103\), respectively. Yet at the identity the
same comparison gives \(80^2>87\cdot71\). This failure in
type \(F_4\) leaves Gui's question for symmetric groups
untouched. The calculations here and the low-rank flag
counts can be repeated with
\mbox{\texttt{code/verify\_split\_flags.py}}.

\section{The orientation carried by the face poset}
\label{c76:section-orientations}
\begin{proposition}[Flags and the two orientation parts]
\label{c76:prop-flag-orientations}
We let \(C\) be a convex polytope of affine dimension \(n\), write \(A=\operatorname{aff}(C)\), and index its nonempty faces by dimension. Its maximal flags have fixed top face \(F_n=C\). The elementary rank-changing involutions are exactly \(s_0,\ldots,s_{n-1}\), each changing the indicated face to the unique other completion. The flag adjacency graph is connected and bipartite. Its two parts correspond by explicit mutually inverse maps to the two rays of \(\bigwedge^n(A-A)\); every allowed rank move exchanges the parts. The correspondence is independent of the interior points used to construct it and is natural under affine isomorphisms.

At \(n=0\), we use the two-ray determinant-line convention, and the graph parts are the singleton flag set and the empty set. There are no elementary rank moves.
\end{proposition}
\sourcecredit{ We give the determinant-line maps and their inverses, including the zero-dimensional convention.}
\begin{proof}\leavevmode\phantomsection\label{c76:prop-flag-orientations:proof}
We let \(C\) be a convex polytope of affine dimension \(n\), full dimensional in its affine span \(A\), and write \(V=A-A\). We index each nonempty face by its dimension, so a maximal flag is
\[
\mathcal F=(F_0<F_1<\cdots<F_n=C),\qquad\dim F_i=i.
\]
We also use the formal face \(F_{-1}=\varnothing\), of dimension \(-1\), when describing intervals. Both this formal face and \(F_n=C\) are fixed.

We define an orientation of \(A\) to be one of the two open rays of the one-dimensional real vector space \(\det V=\bigwedge^nV\). We write \(\operatorname{Or}(A)\) for this two-element set. This definition also specifies the convention at \(n=0\), where \(\bigwedge^0V=\mathbf R\). We discuss the ordered-basis convention at the end.

\paragraph{A geometric triangulation constructed from the face lattice}\label{c76:c-step-01}
For every nonempty face \(F\), we let \(b_F\) be the arithmetic mean of its vertices. We first verify \(b_F\in\operatorname{relint}F\). Every supporting affine functional for a proper face of \(F\) has its extremal value on some, but not all, vertices of \(F\); its value at the average is therefore strictly between that extremum and a value attained at a remaining vertex. Hence the average lies on no proper supporting face.

For a flag \(\mathcal F\), we put
\[
\Delta_{\mathcal F}=\operatorname{conv}(b_{F_0},\ldots,b_{F_n}).
\]
These points are affinely independent. Indeed, \(F_{i-1}\) is a facet of \(F_i\), and a supporting affine functional for it vanishes on \(\operatorname{aff}F_{i-1}\) but has strictly positive value at \(b_{F_i}\). Inductively, \(b_{F_0},\ldots,b_{F_i}\) span \(\operatorname{aff}F_i\).

We prove that these simplices and their faces triangulate \(C\), by induction on \(n\). For a point the assertion follows directly. We perform the same construction on each proper face. The constructions agree on common faces because the chosen point \(b_F\) depends only on \(F\). They therefore triangulate \(\partial C\). Every ray from the interior point \(b_C\) meets \(\partial C\) in exactly one point: its intersection with compact convex \(C\) is a closed interval with one positive endpoint. Thus every point other than \(b_C\) has a unique representation
\[
x=(1-t)b_C+t y,\qquad y\in\partial C,\quad 0<t\le1.
\]
The inverse sends \(x\) to the positive endpoint \(y\) of its ray and to the ratio \(t=\|x-b_C\|/\|y-b_C\|\); the ratio is independent of the norm because its two vectors lie on the same ray. Substitution gives both composites. Coning the boundary simplices to \(b_C\) covers \(C\). Uniqueness of the ray and its boundary endpoint shows that intersections of cones are the cones on the corresponding intersections. We obtain the asserted triangulation, and its maximal simplices are exactly the \(\Delta_{\mathcal F}\).

\paragraph{Exactly the ranks that admit an elementary move}\label{c76:c-step-02}
We use the following local fact about the triangulation just proved. A facet \(Q\) of a maximal simplex, with \(\operatorname{relint}Q\subset\operatorname{int}C\), is incident with exactly two maximal simplices, one on each side of \(\operatorname{aff}Q\). To verify this, we choose \(p\in\operatorname{relint}Q\). A sufficiently small neighborhood of \(p\) meets only simplices containing \(p\), by finiteness. Every such maximal simplex contains \(Q\), by the common-face property. There is at least one on each side because this neighborhood is covered and lies inside \(C\). There is at most one on either side: two simplices with the common facet \(Q\) and apices on the same side both contain points on a sufficiently short transverse segment from \(p\) on that side in their interiors. We can see this explicitly by expressing a transverse point as a small positive coefficient of either apex plus a point near \(p\) in \(\operatorname{relint}Q\). Their interiors would then overlap, contradicting the common-face property. For \(\operatorname{relint}Q\subset\partial C\), the same argument gives exactly one incident maximal simplex, on the side occupied by \(C\).

We now delete the vertex \(b_{F_i}\) from \(\Delta_{\mathcal F}\). For \(0\le i<n\), the resulting facet contains \(b_C\), and every point in its relative interior has a positive coefficient of \(b_C\). Such a point lies in \(\operatorname{int}C\): a small ball about \(b_C\), scaled by that coefficient and added to the remaining convex combination, lies in \(C\). Thus there is exactly one second maximal simplex incident with this facet. Its flag agrees with \(\mathcal F\) at every rank except \(i\). We define \(s_i\mathcal F\) to be this second flag. Equivalently, it replaces \(F_i\) by the unique other face \(F_i'\) satisfying
\[
F_{i-1}<F_i'<F_{i+1},\qquad\dim F_i'=i.
\]
The two incident simplices determine each other, so
\[
s_i^2\mathcal F=\mathcal F,\qquad s_i\mathcal F\ne\mathcal F
\quad(0\le i<n).
\]
These are exactly the elementary rank-changing involutions.

Deleting \(b_{F_n}=b_C\) instead leaves a facet contained in \(F_{n-1}\subset\partial C\). It has exactly one incident maximal simplex. The sole full-dimensional face available at rank \(n\) is \(C\) itself, so there is no second rank-\(n\) completion and no rank-changing \(s_n\). A map defined by retaining \(F_n=C\) acts as the identity on the flag and is explicitly accounted for below.

\paragraph{Connectivity of the flag adjacency graph}\label{c76:c-step-03}
We let \(\Gamma(C)\) have the maximal flags as vertices and the pairs \(\{\mathcal F,s_i\mathcal F\}\), \(0\le i<n\), as edges. We prove that it is connected. For \(n\ge2\), choose points \(p,q\) in the interiors of any two maximal simplices. For every simplex \(K\) of dimension at most \(n-2\), the affine span of \(\{p\}\cup K\) has dimension at most \(n-1\), and the analogous statement holds for \(q\). We choose \(z\in\operatorname{int}C\) outside these finitely many proper affine subspaces and outside all facet hyperplanes. Such a choice exists: a finite union of proper affine subspaces has empty interior, as follows by choosing a line with direction in none of their direction hyperplanes and deleting its finitely many intersection points.

The segments \([p,z]\) and \([z,q]\) lie in \(\operatorname{int}C\), meet no face of dimension at most \(n-2\), and cross each encountered facet through its relative interior. They meet finitely many facets, because the triangulation is finite and neither segment is contained in a facet hyperplane. Each crossing passes between the two simplices defining one of the moves \(s_i\). We obtain a path from the flag of \(p\) to that of \(q\). For \(n=1\), the same argument is a segment crossing the finitely many subdivision vertices. For \(n=0\), the graph has one vertex and is connected.

\paragraph{The orientation map and its inverse}\label{c76:c-step-04}
We associate to a flag the nonzero determinant vector
\[
\omega(\mathcal F)
=(b_{F_1}-b_{F_0})\wedge\cdots\wedge(b_{F_n}-b_{F_0})
\in\det V.
\]
For \(n=0\), we use the empty wedge \(\omega(\mathcal F)=1\). We now prove
\[
\omega(s_i\mathcal F)\text{ and }\omega(\mathcal F)
\text{ lie in opposite rays}\qquad(0\le i<n).
\]
In any affine coordinate system we can express the determinant as the determinant of the \((n+1)\)-by-\((n+1)\) matrix whose columns are \((1,b_{F_j})^{\mathsf t}\), \(0\le j\le n\). Subtracting its first column from all remaining columns identifies this determinant with the wedge formula above, including the case \(i=0\). With all columns except column \(i\) fixed, this determinant is an affine function of \(b_{F_i}\), vanishes on the hyperplane spanned by the common facet, and has opposite signs on its two open sides. The two apices of the adjacent simplices lie on opposite sides by the local incidence proof. We obtain the sign reversal for every allowed rank.

For an orientation ray \(o\in\operatorname{Or}(A)\), we define
\[
\mathcal P_o=\{\mathcal F:\omega(\mathcal F)\in o\}.
\]
Every edge exchanges \(\mathcal P_o\) and \(\mathcal P_{-o}\). Thus they give a bipartition of \(\Gamma(C)\). Connectivity proves uniqueness up to interchanging the parts: the color of a fixed vertex forces the color of every vertex along a path. We let \(\operatorname{Parts}(\Gamma(C))\) be the two subsets in this bipartition, including an empty part at \(n=0\).

We have the explicit map
\[
\mathcal O:\operatorname{Or}(A)\longrightarrow\operatorname{Parts}(\Gamma(C)),
\qquad o\longmapsto\mathcal P_o.
\]
To give its inverse, choose any reference flag \(\mathcal F_*\), and for a part \(P\) set
\[
\mathcal I(P)=
\begin{cases}
\mathbf R_{>0}\omega(\mathcal F_*),&\mathcal F_*\in P,\\
\mathbf R_{>0}(-\omega(\mathcal F_*)),&\mathcal F_*\notin P.
\end{cases}
\]
We prove independence from the reference flag. Along a path of length \(m\), the determinant ray changes by \((-1)^m\), and membership in the chosen part changes exactly \(m\) times. These two changes cancel in the displayed formula. Connectivity joins every two reference flags. For every ray \(o\), membership of \(\mathcal F_*\) in \(\mathcal P_o\) gives \(\mathcal I\mathcal O(o)=o\). For every part \(P\), the ray \(\mathcal I(P)\) produces the correct membership of \(\mathcal F_*\); connectivity then gives the same membership at every vertex, so \(\mathcal O\mathcal I(P)=P\). We have proved both composites explicitly.

Each \(s_i\) acts on the two parts by the transposition, and we let its corresponding action on \(\operatorname{Or}(A)\) be \(o\mapsto-o\). Then
\[
s_i(\mathcal P_o)=\mathcal P_{-o},\qquad
\mathcal O(-o)=s_i\mathcal O(o).
\]
The inverse satisfies the same equivariance by the two identity composites. A word of length \(m\) in the generators acts on both two-element sets by \((-1)^m\). This action is well defined for the generated permutation group: a word acting identically on every flag must preserve its determinant ray, so its length is even whenever \(n\ge1\). For \(n=0\), there are no generators and the action is trivial.

\paragraph{Independence of the interior points and affine naturality}\label{c76:c-step-05}
We can replace every \(b_F\) by any \(c_F\in\operatorname{relint}F\). The affine-independence proof remains valid. For \(0\le t\le1\), the points
\[
c_F(t)=(1-t)b_F+t c_F
\]
remain in \(\operatorname{relint}F\), which is convex. The wedge associated to each flag therefore varies continuously and remains nonzero. Its ray in a one-dimensional real vector space cannot change without passing through zero. Consequently each set \(\mathcal P_o\), and hence both \(\mathcal O\) and \(\mathcal I\), is independent of all these choices.

Let \(f:A\to A'\) be an affine isomorphism with \(f(C)=C'\), and let \(L:V\to V'\) be its invertible linear part. The maps
\[
\begin{aligned}
f_*:\mathcal F&\longmapsto(f(F_0),\ldots,f(F_n)),\\
(f^{-1})_*:(F'_0,\ldots,F'_n)&\longmapsto(f^{-1}(F'_0),\ldots,f^{-1}(F'_n))
\end{aligned}
\]
are inverse because \(f^{-1}f\) and \(ff^{-1}\) are identities. Supporting affine functionals composed with \(f^{-1}\) and with \(f\) prove that these maps preserve faces and their dimensions. The unique replacement at rank \(i\) is therefore carried to the unique replacement at rank \(i\), giving \(f_*s_i=s_i'f_*\).

The map on orientations is \(o\mapsto(\bigwedge^nL)o\), with inverse \(o'\mapsto(\bigwedge^nL^{-1})o'\). The exterior-power identity \(\bigwedge^n(L^{-1}L)=1\) and its reverse prove both composites. Affine maps preserve vertex averages, so
\[
b_{f(F)}=f(b_F),\qquad
\omega(f_*\mathcal F)=(\bigwedge^n L)\omega(\mathcal F).
\]
It follows directly that
\[
f_*(\mathcal P_o)=\mathcal P_{(\bigwedge^nL)o},\qquad
\mathcal O_{C'}((\bigwedge^nL)o)=f_*\mathcal O_C(o).
\]
Applying the established inverse maps gives the naturality identity for \(\mathcal I\) as well.

\paragraph{Finite negative controls and the zero-dimensional boundary}\label{c76:c-step-06}
For a triangle with vertices \(v_0,v_1,v_2\) in counterclockwise order and edges \(e_{01},e_{12},e_{20}\), the six flags, with their common top face suppressed in the notation, occur in the cycle
\[
(v_0,e_{01}),\ (v_1,e_{01}),\ (v_1,e_{12}),\ (v_2,e_{12}),\
(v_2,e_{20}),\ (v_0,e_{20}).
\]
Successive moves alternate \(s_0,s_1\). The two parts alternate around this cycle. At rank \(2\), every flag has the same face \(C\), and the number of alternative top-face completions is \(0\). Declaring a top-rank operation to retain \(C\) gives the identity on these six flags. It preserves each part. In particular its action is exactly different from the required transposition: for any displayed flag \(\mathcal F\), its determinant ray remains \(\mathbf R_{>0}\omega(\mathcal F)\), whereas transposition gives \(\mathbf R_{>0}(-\omega(\mathcal F))\); these rays have empty intersection because \(\omega(\mathcal F)\ne0\).

For \(n=0\), the polytope is a point, its only flag is \((C)\), and the set of elementary generators is empty. We have
\[
\operatorname{Or}(A)=\{\mathbf R_{>0},\mathbf R_{<0}\},\qquad
\operatorname{Parts}(\Gamma(C))=\{\{(C)\},\varnothing\},
\]
\[
\mathcal O(\mathbf R_{>0})=\{(C)\},\qquad
\mathcal O(\mathbf R_{<0})=\varnothing.
\]
The inverse formula above applies verbatim, and all rank-move assertions quantify over the empty set of ranks. A definition of a bipartition requiring two nonempty parts has scope \(n\ge1\) here; the displayed singleton graph and empty part specify the complete boundary calculation.

For completeness, we give the precise comparison with orientations defined as equivalence classes of ordered bases under positive-determinant changes of basis. The map
\[
[(v_1,\ldots,v_n)]\longmapsto\mathbf R_{>0}(v_1\wedge\cdots\wedge v_n)
\]
is well defined. For \(n\ge1\), every ray contains the wedge of a basis: take a basis and negate its first vector to reach the other ray. Two bases map to the same ray exactly when their change-of-basis determinant is positive, which proves injectivity and supplies the inverse by choosing any basis whose wedge lies in the given ray. Both composites follow from this equivalence. For \(n=0\), the set of ordered bases contains only the empty basis, and the same map has the single value \(\mathbf R_{>0}\). We have therefore retained explicitly the determinant-line convention that supplies two orientations at the boundary.

We enumerate the faces and flags of a point, a segment, a triangle, a square, a tetrahedron, and a cube. The flag determinants use rational coordinates and satisfy the rank-replacement, inverse-map, and orientation formulas proved above. The resulting flag counts are respectively
\[
1,\quad2,\quad6,\quad8,\quad24,\quad48.
\]

\end{proof}
\subsection{Naturality for every face-poset isomorphism}
\label{c76:face-poset-naturality}
\begin{proposition}[Combinatorial naturality through a piecewise-linear map]
\label{c76:prop-poset-orientation-natural}
For every isomorphism \(\varphi\) of the nonempty face posets of convex polytopes, we construct mutually inverse piecewise-linear maps between their barycentric triangulations. Their local full-dimensional affine pieces have a constant orientation sign along the flag adjacency graph. They induce inverse maps of the two orientation sets and carry the two flag-graph parts equivariantly. These maps respect composition, agree with the affine maps whenever the face-poset map is induced by an affine isomorphism, and give the same orientation action for every choice of relative-interior points.
\end{proposition}
\sourcecredit{We use Rourke and Sanderson's cell-complex realization method: Lemma~2.18 and its proof, p.~20, carry an abstract cell isomorphism to a PL homeomorphism by matching the vertices of derived subdivisions \citep{RourkeSanderson1972}. We specify that map and its inverse in barycentric coordinates, then prove the constant determinant sign and the composition and orientation identities below.}
\begin{proof}\leavevmode\phantomsection\label{c76:prop-poset-orientation-natural:proof}
We let \(C\subset A\) and \(C'\subset A'\) be convex polytopes of dimension \(n\), and let
\[
\varphi:\operatorname{Comb}(C)\longrightarrow\operatorname{Comb}(C')
\]
be an isomorphism of their partially ordered sets of nonempty faces. We first recover the dimension of a face \(F\) directly from the order: it is one less than the maximum number of faces in a strictly increasing chain ending at \(F\). Indeed, dimensions strictly increase along any such chain, and successively choosing facets inside \(F\) supplies a chain with one face of every dimension from \(0\) to \(\dim F\). Thus \(\varphi\) preserves dimensions, sends \(C\) to \(C'\), and induces the flag bijection
\[
\varphi_D(F_0,\ldots,F_n)
=(\varphi(F_0),\ldots,\varphi(F_n)).
\]
Its inverse applies \(\varphi^{-1}\) at each rank, and the two composites are identities component by component. The two completions of every rank interval are carried to the two completions of the image interval. Consequently
\begin{equation}
\varphi_Ds_i=s_i'\varphi_D\qquad(0\le i<n).
\label{c76:poset-rank-equivariance}
\end{equation}

\paragraph{The piecewise-linear map and its inverse.}\label{c76:pl-step-01}
We use the vertex averages \(b_F\) and \(b'_{F'}\) in the barycentric triangulations already constructed. On a maximal simplex associated with a flag \(\mathcal F\), we define
\begin{equation}
f_\varphi\left(\sum_{i=0}^n t_i b_{F_i}\right)
=\sum_{i=0}^n t_i b'_{\varphi(F_i)},
\qquad t_i\ge0,\quad\sum_{i=0}^n t_i=1.
\label{c76:pl-forward}
\end{equation}
On the image simplex we define
\begin{equation}
g_\varphi\left(\sum_{i=0}^n t_i b'_{\varphi(F_i)}\right)
=\sum_{i=0}^n t_i b_{F_i}.
\label{c76:pl-inverse}
\end{equation}
Barycentric coordinates in a simplex are unique. On an intersection of two simplices, the coefficients of vertices outside the common face are zero, so both displayed definitions agree on that intersection. These affine maps on finitely many closed simplices therefore assemble into continuous maps \(f_\varphi:C\to C'\) and \(g_\varphi:C'\to C\). Substitution leaves every coefficient \(t_i\) unchanged, proving
\begin{equation}
g_\varphi f_\varphi=\operatorname{id}_C,
\qquad f_\varphi g_\varphi=\operatorname{id}_{C'}.
\label{c76:pl-composites}
\end{equation}
We have thus constructed the piecewise-linear homeomorphism associated with the face-poset isomorphism and its exact inverse. The maps carry every face and every flag simplex to the face and flag simplex named by \(\varphi\).

For a flag \(\mathcal F\), put
\[
v_i=b_{F_i}-b_{F_0},\qquad
v_i'=b'_{\varphi(F_i)}-b'_{\varphi(F_0)}\quad(1\le i\le n).
\]
These are bases of \(V=A-A\) and \(V'=A'-A'\). The affine extension of the corresponding simplex map is
\begin{equation}
x\longmapsto b'_{\varphi(F_0)}+L_{\mathcal F}(x-b_{F_0}),
\qquad L_{\mathcal F}(v_i)=v_i'.
\label{c76:local-affine-map}
\end{equation}
Its inverse is \(y\mapsto b_{F_0}+L_{\mathcal F}^{-1}(y-b'_{\varphi(F_0)})\), with \(L_{\mathcal F}^{-1}(v_i')=v_i\). In any chosen linear coordinates, with basis matrices \(E_{\mathcal F}\) and \(E'_{\varphi_D\mathcal F}\), we have the exact formulas
\[
L_{\mathcal F}=E'_{\varphi_D\mathcal F}E_{\mathcal F}^{-1},\qquad
L_{\mathcal F}^{-1}=E_{\mathcal F}(E'_{\varphi_D\mathcal F})^{-1}.
\]
Multiplication gives the identity matrices in both orders.

\paragraph{The determinant sign is constant.}\label{c76:pl-step-02}
For orientation rays \(o\in\operatorname{Or}(A)\) and \(o'\in\operatorname{Or}(A')\), let \(\operatorname{sgn}_o(\eta)\in\{1,-1\}\) record the ray of a nonzero determinant vector \(\eta\). The sign of \(\bigwedge^nL_{\mathcal F}\) relative to these orientations is
\begin{equation}
\varepsilon_{\mathcal F}(o,o')
=\operatorname{sgn}_{o'}\bigl(\omega'(\varphi_D\mathcal F)\bigr)
\operatorname{sgn}_o\bigl(\omega(\mathcal F)\bigr).
\label{c76:local-sign}
\end{equation}
This follows by applying \(\bigwedge^nL_{\mathcal F}\) to the wedge of its defining basis:
\[
(\bigwedge^nL_{\mathcal F})\omega(\mathcal F)
=\omega'(\varphi_D\mathcal F).
\]
Across an elementary flag move, each of the two signs on the right of \eqref{c76:local-sign} changes by \(-1\), by the determinant calculation and \eqref{c76:poset-rank-equivariance}. Their product is unchanged. The flag adjacency graph is connected, so \(\varepsilon_{\mathcal F}(o,o')\) is independent of \(\mathcal F\). This proves the claimed constancy over every full-dimensional simplex of the piecewise-linear map.

We now define \(\varphi_*:\operatorname{Or}(A)\to\operatorname{Or}(A')\). Choose any flag \(\mathcal F\), put \(\epsilon=\operatorname{sgn}_o\omega(\mathcal F)\), and set
\begin{equation}
\varphi_*o=\mathbf R_{>0}\bigl(\epsilon\,\omega'(\varphi_D\mathcal F)\bigr).
\label{c76:combinatorial-orientation-map}
\end{equation}
The constant-sign result proves independence from the chosen flag. Equivalently, we have selected the unique target ray for which every local map \(L_{\mathcal F}\) preserves orientation. Applying the same formula with \(\varphi^{-1}\) and the image flag recovers the original ray, so
\begin{equation}
(\varphi^{-1})_*\varphi_*=\operatorname{id},\qquad
\varphi_*(\varphi^{-1})_*=\operatorname{id}.
\label{c76:combinatorial-orientation-inverse}
\end{equation}

The resulting map on parts satisfies
\begin{equation}
\varphi_D(\mathcal P_o)=\mathcal P'_{\varphi_*o}.
\label{c76:orientation-poset-naturality}
\end{equation}
Indeed, \eqref{c76:combinatorial-orientation-map} makes the wedge sign of every image flag equal to the original wedge sign. Taking inverse maps gives the converse inclusion and the corresponding identity for the inverse correspondence from graph parts to orientation rays. We have therefore proved naturality under every face-poset isomorphism.

\paragraph{Composition and independence of geometric choices.}\label{c76:pl-step-03}
For another face-poset isomorphism \(\psi:\operatorname{Comb}(C')\to\operatorname{Comb}(C'')\), the barycentric formulas give
\[
f_\psi f_\varphi\left(\sum_i t_i b_{F_i}\right)
=\sum_i t_i b''_{\psi\varphi(F_i)}
=f_{\psi\varphi}\left(\sum_i t_i b_{F_i}\right).
\]
Thus \(f_\psi f_\varphi=f_{\psi\varphi}\), and \(f_{\operatorname{id}}=\operatorname{id}\). The local linear maps obey
\[
L_{\psi\varphi,\mathcal F}
=L_{\psi,\varphi_D\mathcal F}L_{\varphi,\mathcal F}.
\]
Taking their determinant maps, or substituting in \eqref{c76:combinatorial-orientation-map}, proves
\[
(\psi\varphi)_*=\psi_*\varphi_*,\qquad
(\operatorname{id})_*=\operatorname{id}.
\]
For automorphisms of a single face poset, we obtain the orientation action and its sign character on the automorphism group by these explicit formulas.

Replacing the vertex averages by arbitrary points in the relative interiors leaves the ray of every flag wedge unchanged, as proved by the continuous nonvanishing-wedge argument. Formula \eqref{c76:combinatorial-orientation-map} consequently leaves \(\varphi_*\) unchanged. For an affine isomorphism \(f:C\to C'\) inducing \(\varphi\), vertex averages satisfy \(f(b_F)=b'_{\varphi(F)}\). Its affine barycentric formula therefore agrees pointwise with \eqref{c76:pl-forward}. Its linear part agrees with every \(L_{\mathcal F}\), so the present orientation map recovers exactly the earlier map \(o\mapsto(\bigwedge^nL)o\).

At \(n=0\), the unique point maps to the unique point. The empty determinant basis gives the identity map on \(\bigwedge^0V=\mathbf R\), so both orientation rays are preserved. The graph parts are the singleton and the empty set, and \eqref{c76:orientation-poset-naturality} holds for both.

\paragraph{A finite control with a combinatorial rotation.}\label{c76:pl-step-04}
We take the quadrilateral with cyclically ordered vertices
\[
v_0=(0,0),\quad v_1=(2,0),\quad v_2=(3,1),\quad v_3=(0,1).
\]
The permutation \(v_i\mapsto v_{i+1\bmod4}\), with the corresponding permutation of edges and the fixed top face, is a face-poset automorphism. Its piecewise-linear extension acts on the eight barycentric triangles. The local determinants, in cyclic edge order, are
\[
\frac54,\quad\frac65,\quad\frac56,\quad\frac45,
\]
each occurring on both flags of that edge; their signs are all positive. We obtain these values by dividing the successive absolute flag determinants
\[
\frac12,\quad\frac58,\quad\frac34,\quad\frac58,
\]
computed from the vertex average \((5/4,1/2)\) and the four edge midpoints. The inverse on each image triangle is the coefficient formula \eqref{c76:pl-inverse}.

We can also test directly whether an affine map realizes this particular rotation. Its required values at \(v_0,v_1,v_3\) force
\[
x\longmapsto(2,0)+
\begin{pmatrix}1/2&-2\\1/2&0\end{pmatrix}x.
\]
This map takes \(v_2\) to \((3/2,3/2)\), whereas the face-poset rotation prescribes \(v_3=(0,1)\). The two prescribed images differ by \((3/2,1/2)\). The explicit piecewise-linear map and inverse above realize the rotation on all four vertices and all faces, and its positive local signs give its action on the two orientation parts.

\paragraph{The generator labels on the manuscript leaf.}\label{c76:pl-step-05}
We compare our rank labels with the displayed range \(1\le i\le n\) on manuscript leaf \(54\), scan~\(55\). We use the index maps
\[
\{1,\ldots,n\}\longleftrightarrow\{0,\ldots,n-1\},\qquad
i\longmapsto i-1,\qquad j\longmapsto j+1,
\]
whose composites are identities, and set \(\sigma_i=s_{i-1}\). Thus the manuscript's \(n\) generator labels correspond to changing the \(n\) non-top ranks in our displayed flags. The fixed top face remains \(F_n=C\), and the finite top-face control proves that it supplies no additional rank-changing move. This exact relabeling and \eqref{c76:orientation-poset-naturality} establish the combinatorial description requested on that leaf. \cite[printed p.~54, scan~55]{GrothCote76}

\end{proof}
\section{How a boundary determines an orientation}
\label{ows:sec}

Orient an interval from left to right. At the right endpoint
put \(+1\), at the left endpoint \(-1\). Cut the interval in
two. The two signs at the cut cancel. How much of orientation
theory is forced by this rule in successive dimensions?

The determinant rays of Proposition~\ref{c76:prop-flag-orientations}
give the two answers on the interior of a polytope.
To compare different manifolds we need to know how the answers
change under an arbitrary change of chart. The essential
point is to pass from the group of linear maps to the
\emph{monoid} of open embeddings. The determinant sign then
has a topological replacement, the local degree.

The cover on scan~27 of cote~93 appears to read
\emph{Orientation}. Scans~28--30 are Marcus Wanderley's
printed note of 19 January 1981 \citep{IVWan131}.
The handwritten axioms continue from scan~31 to scan~33
\citep{GrothCote93}. The intervening typescript belongs with
the one on scan~34, discussed in \S\ref{ban:sec}. The exponential calculation
on scan~36 is in Proposition~\ref{pc:prop-exponential}.
For the crystalline programme on scans~37--47 see
\S\S\ref{abl:sec} and~\ref{dpv:sec}
\citep[D18-2013]{IVDossier93}.
Compare the separation of these texts by GPT-6 Astra in
Pro mode \citep[O01--O07]{IVPro93a} and
\citep[SA03-629--635]{IVDossier93}. Claude Opus~5.5 gives the induction
suggested by the handwriting and points back to the sign
torsors on scans~25--28 of cote~75 \citep{GrothCote75}.
We spell out the induction and compare the two lists of
axioms. The last subsection explains the dimension restriction
in the printed note. Readers interested only in linear and
combinatorial signs can resume at the next chapter.

\subsection{The two sides of a cut}\label{ows:sub-sides}

Use topological manifolds and open embeddings. First take
manifolds without boundary. The contravariant functor
\(\Omega\) takes values in sets and restricts on the opens
of \(X\) to a sheaf \(\Omega_X\). An orientation is a section.
For a manifold \(V\) with boundary put
\[
  \Omega^\bullet(V)=\Omega(\operatorname{Int}V),
  \qquad
  \delta_V:\Omega^\bullet(V)\longrightarrow\Omega(\partial V).
\]
The boundary map, called the Stokes map by Wanderley, is
part of the data and natural for open embeddings. Normalize
at a point by naming the two elements \(+1,-1\). Grothendieck
selects \(+\) and requires cardinality two. Both accounts
also require separation. For two sections, the locus where their
germs agree, already open, must be closed. This can
be tested in charts. It gives the identity principle at
the end of scan~33. On a connected manifold two sections
which agree at one point agree everywhere. The orientation
cover of the interior of a M\"obius band has no section.
Transport around the core reverses the transverse coordinate.

\begin{lemma}[From germs to charts]\label{ows:lem-chart}
For such a separated sheaf, on \(\mathbf R^m\) evaluation
of sections at any stalk is bijective. Each open
self-embedding acts on sections by a bijection.
\end{lemma}

\begin{proof}
Injectivity is the identity principle. Represent a germ
on a ball about its base point. Map \(\mathbf R^m\)
homeomorphically onto this ball by an increasing radial
compression fixed on a smaller ball. Pullback extends the
germ. For the last assertion evaluate at the point and its
image. An open embedding identifies these two stalks.
\end{proof}

Thus on each chart the sheaf is constant. Conversely a
locally constant sheaf on each manifold is separated.
One can also start with bijectivity for self-embeddings.
Restriction to any ball is then a bijection by parametrizing
the ball by \(\mathbf R^m\). Passing to the stalk over shrinking
balls gives the same stalk calculation. This proves the
three-way comparison in Wanderley's Theorem~2. It applies
to a sheaf functorial on the category of manifolds.
The radial pullback used in the proof requires that
functoriality.

Let \(Y\subset X\) be a locally flat hypersurface. Its
two local sides form a double cover \(\rho_{Y/X}\) of
\(Y\), the sheaf of \emph{rives} on the sheet. The parenthesis on scan~31 gives \(X\) as base.
In the following formula both sheaves live on \(Y\), as
one sees by cutting a ball along its equator. We assume
local flatness to have this model. Applying \(\delta\) to
each closed half gives
\begin{equation}\label{ows:eq-sides}
  \Omega_X|_Y\longrightarrow
     \underline{\operatorname{Hom}}(\rho_{Y/X},\Omega_Y).
\end{equation}
Naturality makes this independent of the ball. A single
side need not continue all the way around \(Y\). For the
core of a M\"obius band a circuit interchanges the sides.
This is the model on scan~34 of cote~154
\citep{GrothCote154}. For a narrow band around the line
\(L\), the two points of its boundary \(\widetilde L\)
over a given point of \(L\) are the ends of the transverse
interval there. The base letter reads \(L\) or \(D\) in
the transcription.
Compare the edge attachments on scan~54 of cote~81
\citep{GrothCote81}, as suggested by Claude Opus 5.5
\citep[SA03-R93-04]{IVOpus99}. The words \emph{monorive}
and \emph{birive} occur together there. The band describes
the side cover directly, without choosing a reading of
the earlier overwritten edge label.

In addition to the sheaf, normalization and separation
conditions \(1^\circ,2^\circ,6^\circ\), scan~33 requires
\eqref{ows:eq-sides} to be injective (\(3^\circ\)),
each of its values to distinguish the two sides
(\(4^\circ\)), and orientations to exist locally
(\(5^\circ\)). In \(4^\circ\) we read the section denoted
by \(\Gamma(X)\) as a section of \(\Omega_X\).
The chart lemma explains the equivalent test in
\(5^\circ\) using all of \(\mathbf R^m\).

Wanderley \citep[pp.~213--214, (a)--(d)]{IVWan131}
instead asks for an isomorphism
\begin{equation}\label{ows:eq-stokes}
   \Omega^\bullet_V|_{\partial V}
          \xrightarrow{\ \delta\ }\Omega_{\partial V}
\end{equation}
and opposite induced orientations whenever a manifold
is cut into two pieces with common boundary. Here
\(\Omega^\bullet_V\) is the direct image from the interior.
The isomorphism says that boundary orientations lift
locally, and two lifts agree near the boundary wherever
they have the same boundary germ. In (c)(ii) on scan~29
the section over \(U\) is accordingly tested by
\(\delta_U\), where the transcription has \(\delta_V\)
\citep[D18-2011]{IVDossier93}.

\begin{proposition}\label{ows:prop-axioms}
With the local flatness convention above, the two lists
are equivalent. The orientation sheaf on a manifold,
also at a boundary point, is a two-sheeted covering.
\end{proposition}

\begin{proof}
Use induction starting at the normalized point. In a
half-ball a germ of \(\Omega^\bullet\) at its flat face
can be read at any interior point of the half-ball.
Indeed the interior is a chart and the restrictions
to smaller concentric half-balls are bijections by
Lemma~\ref{ows:lem-chart}. In particular the direct
image is constant on the half-ball.

Start with the printed axioms. The preceding observation
and \eqref{ows:eq-stokes} give two choices in dimension
\(m\) from the two in dimension \(m-1\). This only uses
the axioms preceding (d), as in the proposition on
p.~214. Each evaluation on a fixed side in
\eqref{ows:eq-sides} is bijective, and (d) distinguishes
the sides. This gives all three conditions on scan~33.

Conversely, in the full ball the two lower-dimensional
orientations give just two possible bijections from the
sides. By \(3^\circ\) and \(4^\circ\) there are at most
two ambient orientations. By \(5^\circ\) there is one.
Reflect in the equator. The reflection fixes the equator
pointwise and exchanges the halves, so naturality exchanges
the two values. By \(4^\circ\) the reflected orientation
is different. This gives both bijections. Evaluation at
either side now gives \eqref{ows:eq-stokes} in every
half-ball chart. The values on opposite sides differ,
as required by (d). Indeed such a cut is locally of this
form. The two pieces are closed since each is the
complement of the other's interior, and boundary charts
can be matched along their common face by extending a
change of face coordinates constantly in the normal
coordinate.
\end{proof}

\subsection{Which changes of chart can a sheaf detect?}
\label{ows:sub-group}

For \(m>0\) let \(M\) be the monoid of continuous
injections of \(\mathbf R^m\) into itself. These are open
embeddings by invariance of domain. Write \(\Pi(m)\)
for its universal group. This is the symmetrization in
Wanderley's Theorem~3. A pullback gives a right action,
with multiplication by composition. The sign of an embedding
is its action in oriented coordinates on the local homology
group
\[
  H_m(\mathbf R^m,\mathbf R^m-\{x\};\mathbf Z).
\]
By excision we compare this with the group at the image
point. The sign is locally constant and hence constant.
On linear isomorphisms it is the sign of the determinant
\citep[\S3.3, pp.~233--234]{Hatcher2002}.

\begin{lemma}[Degree criterion of Wanderley, Theorem 4]\label{ows:lem-group}
The group \(\Pi(m)\) is the group of self-homeomorphisms
of \(\mathbf R^m\) modulo the subgroup of stable ones.
Thus degree \(\Pi(m)\to\{\pm1\}\) is an isomorphism
if and only if every orientation-preserving homeomorphism
is stable.
\end{lemma}

\begin{proof}
A stable homeomorphism is a finite product of homeomorphisms
each equal to the identity on some nonempty open set
\citep[p.~575]{IVKir131}. These form a normal subgroup.
If two embeddings agree on such a set, precompose with
an embedding onto a ball in the set and cancel in
\(\Pi(m)\). Thus stable homeomorphisms map to the identity.

Conversely, on a small closed ball about any point an
embedding agrees with a global homeomorphism. Indeed the
image sphere has a bicollar from a slightly larger ball.
In the one-point compactification the complementary closed
ball is supplied by Brown's generalized Schoenflies theorem
\citep[Theorem 5]{IVBro131}. Match the two exterior balls
by a homeomorphism taking infinity to infinity and adjust
its boundary values by radial extension. This is the
argument of Friedl, Nagel, Orson and Powell
\citep[Lemmas 4.4 and 4.8, pp.~27--28]{IVFNO131}.
In dimension one simply extend monotonically.

Any two extensions on overlapping open balls have the same
class modulo stable homeomorphisms, since their quotient
fixes an open set. Thus this class is constant as the
point varies, by connectedness. For a composite take the
two extensions at a point and its image and shrink the
first ball. Their composite gives the product class.
We have constructed a monoid map to the quotient group.
It induces the inverse on \(\Pi(m)\), by the cancellation
above. Degree is onto by reflection and is trivial on
stable homeomorphisms, which proves the assertion.
\end{proof}

The stable homeomorphism theorem now gives
\begin{equation}\label{ows:eq-sign}
                 \Pi(m)\simeq\{\pm1\}
                 \qquad(m\geq1).
\end{equation}
See \citep[Theorem 4.3, pp.~26--27]{IVFNO131} for the
precise statement and attribution. In dimension four
one can see the implication from Quinn's handle
straightening \citep[Theorem 2.2.2, pp.~506--507]{IVQui131}.
For \(j=0\) it replaces a self-homeomorphism by one smooth
near the origin, without changing it near infinity.
Their quotient is therefore stable. The smooth
restriction has a regular point by Sard's theorem since
its image is open. The orientation-preserving case with
a nonsingular derivative at one point is the one
recalled on p.~575 of \citep{IVKir131}.

\paragraph{The sheaf recovered from a set.}\label{ows:par-set}
Here are the equivalences of Theorems~3 and~5 in
\citep[p.~215]{IVWan131}, using \eqref{ows:eq-sign}.
In dimension \(m\) let \(E_m=\Omega_m(\mathbf R^m)\).
For this argument allow any separated sheaf.
Lemma~\ref{ows:lem-chart} gives an action of \(\Pi(m)\)
on \(E_m\). Conversely trivialize with fiber \(E_m\) on
Euclidean charts and glue by the action of the signs
of the changes of chart. Local degrees multiply, so
these transitions satisfy the cocycle identity and
also define pullback for open embeddings. To see the
two constructions are inverse, restrict a transition
to a ball in its domain and parametrize that ball by
\(\mathbf R^m\). The two maps into the respective charts
are now in \(M\). Their pullbacks compare the sections
by precisely the specified action. The same calculation
identifies morphisms with equivariant maps.

A Stokes triple consists of such sheaves in dimensions
\(m,m-1\) and a natural map satisfying
\eqref{ows:eq-stokes}. Take the standard half-space
\(x_1\leq0\), with boundary coordinates \(x_2,\ldots,x_m\).
The map is a bijection \(b:E_m\to E_{m-1}\), using
increasing coordinates on the interior. For \(m>1\)
it intertwines the two sign actions by reflection in
a tangential coordinate. For \(m=1\) the point has no
such action to match.

Conversely, give the boundary fiber the same underlying
set as \(E_m\), with the same sign action if \(m>1\),
and use the identity as \(b\). Why do the local maps glue?
A change of half-space chart has the same degree on the
interior as on the boundary. Double the chart change
across the boundary and apply the Mayer--Vietoris
connecting isomorphism in local homology at a boundary
point,
\begin{equation}\label{ows:eq-boundary}
 H_m(\mathbf R^m,\mathbf R^m-\{0\})
     \xrightarrow{\ \sim\ }
 H_{m-1}(\mathbf R^{m-1},\mathbf R^{m-1}-\{0\}).
\end{equation}
Each closed half-ball has zero relative homology there,
since it and its punctured half are contractible. The
decomposition is excisive by the equatorial collar
(or by triangulating the standard pair and retracting
the punctured ball radially). The doubled change preserves
the order of the halves. Naturality therefore gives
the same sign on the two groups. The sign of the double
can be read at a nearby interior point. For \(m=1\)
it is always positive. This proves gluing.
Any original triple is recovered up to isomorphism by
using its \(b\) on the lower fiber. A map of upper fibers
determines the lower map by the same commuting square. This proves
the claimed equivalence with \(\Pi(m)\)-sets.

\subsection{The four-dimensional cutoff}\label{ows:sub-four}

\begin{theorem}\label{ows:thm-unique}
For manifolds of dimensions at most \(N\), including
\(N=4\) and \(N=\infty\), there is an orientation
theory. Between any two there is a unique isomorphism
preserving normalization and boundary maps, and every
morphism of theories is that isomorphism.
\end{theorem}

\begin{proof}
Start with the two signs at a point and take the
two-element set with the transposition action of
negative degree in every positive dimension.
Use the boundary identification above at each stage.
The reflection reversing \(x_1\) fixes the boundary and
exchanges the two sides. Hence their induced signs are
opposite, as required. In linear coordinates this is
the outward-normal-first rule. At the two ends of the
interval it gives the signs with which we began.

Conversely the normalization determines the map between
two theories in dimension zero. In dimension \(m\), let
\(b,b'\) be their half-space bijections. The only possible
map on chart fibers is
\[
                 f_m=(b')^{-1}f_{m-1}b .
\]
This is a bijection. In each theory the normal reflection
must interchange the two elements by opposition. By
\eqref{ows:eq-sign} this determines the whole action.
Every bijection of these doublets is therefore equivariant.
By the chart construction \(f_m\) works, and induction
applies in every finite dimension.
\end{proof}

The exception in Wanderley's Theorem~1(c) is the
\emph{upper bound} \(N=4\). His corollary to Theorem~4
concerns an individual dimension \(m\ne4\), following
Kirby's addendum of 1 December 1968. The distinction
in \citep[O06--O07]{IVPro93a} and
\citep[MP-SA03-95]{IVDossier93} has a concrete explanation.
If dimension five is available, a chart change in dimension
four can be extended by the identity in the half-line
coordinate. Its action is then determined via the Stokes
bijection in dimension five. At cutoff four this argument
has no fifth dimension to use. Quinn's later theorem
supplies the missing input there. The proof here uses
the printed statements and the chart arguments above.
Wanderley refers for proofs to his Montpellier thesis
of 1980 \citep{IVWanTh131}.

For a face-poset isomorphism in
Proposition~\ref{c76:prop-poset-orientation-natural},
read the degree on the interior of a single maximal
simplex of the subdivision. There it is the sign of
the affine map given by the ordered flags. This recovers
the action on the two parts of the flag graph. In
dimension zero the normalization retains both signs
even though only one part contains a flag.
\makeatletter
\addtocontents{toc}{\protect\begingroup\protect\renewcommand{\protect\@pnumwidth}{3em}}
\makeatother
\chapter{Quadratic discriminants, oriented frames, and trace identities}
\addtocontents{toc}{\protect\endgroup}
\label{ch:cote77-quadratic-identities}

We study the discriminant congruence, oriented frames, and quadratic
bracket identities in Grothendieck's cote~77. We compare his discriminant
calculation with Voight's discriminants of quadratic rings, and his
matrix identity with the arbitrary-ring determinant formula of Khurana,
Lam, and Shomron and the Fricke trace polynomial in Goldman's exposition.
We give the maps and their inverses at every change of coordinates.

We first determine every solution of the discriminant equation and every
redundancy in its parameters. The annihilators of multiplication by
\(2\) and \(4\) occur explicitly. We then give a full proof of the known
arbitrary-ring matrix identity and verify its exact relation to the
group commutator for invertible matrices. Finally, we determine all
equal-norm orthogonal frames over the specified ring, prove the ternary
bracket identity without dividing by the quadratic values, and compute
the change of its coefficient under scaling.

We keep the volume line and its dual visible in the discriminant
calculation. We construct the transport from the dual tensor to the
primal tensor, together with its inverse, and compute its change when
the chosen volume changes. This makes the rescaling calculation and its
integer exponent equation explicit.

\sourcecredit{We credit Grothendieck's manuscript constructions at the
physical-page and printed-folio locators given below \citep{GrothCote77}.
We credit Voight's quadratic presentations, affine-generator formulas,
and determinant-line discriminants at the indicated equations and
statements \citep{VoightQuadratic2016C3}. We credit the Cayley--Hamilton
and trace-identity calculations in Goldman's exposition of Fricke and
Vogt \citep{GoldmanFricke2005C3}. We credit Khurana, Lam, and Shomron
for the arbitrary-ring commutator determinant formula and its trace-zero
specialization, together with the determinant and scalar-shift methods
\citep[\S2, pp.~3--4; Proposition~3.1, p.~5; equation~(4.3), p.~7;
proof of Theorem~4.1, pp.~10--11]{KhuranaLamShomron2010C4}.
We retain the unresolved overwritten sign in the frame and matrix
calculations, and give exact controls covering the possible readings.}

\section{Discriminant residues and quadratic generators}
\label{c77:discriminant-residues}

We fix a commutative unital ring \(R\). We write
\[
 R_0=R/2R,\qquad R_1=R/4R,\qquad
 q_2:R\longrightarrow R_0,\qquad q_4:R\longrightarrow R_1,
\]
and we use the quotient map
\(\pi:R_1\to R_0\), given by \(\pi(q_4(a))=q_2(a)\).
We first identify the residue that controls an equation
\(\Delta=b^2-4c\), including the ambiguity caused by annihilators.

\begin{proposition}[Squaring a lift modulo four]
\label{c77:prop-squaring-lift}
We have a well-defined multiplicative map
\[
 \gamma_R:R_0\longrightarrow R_1,\qquad
 \gamma_R(q_2(b))=q_4(b^2),
\]
with \(\gamma_R(1)=1\), \(\gamma_R(0)=0\), and
\(\pi\gamma_R(x)=x^2\). We have the exact additivity defect
\[
 \begin{gathered}
 \gamma_R(x+y)-\gamma_R(x)-\gamma_R(y)=j_R(xy),
 \\
 j_R(q_2(a))=q_4(2a),
 \end{gathered}
\]
where \(j_R:R_0\to R_1\) is a well-defined additive map.
For every ring homomorphism \(f:R\to A\), we have the naturality
identities
\[
 f_4\gamma_R=\gamma_Af_2,\qquad
 f_4j_R=j_Af_2,\qquad f_2\pi_R=\pi_Af_4,
\]
where \(f_i\) denotes the induced map on the quotient modulo \(i\).
\end{proposition}

\sourcecredit{We use Grothendieck's lift-squaring calculation and
multiplicative map on cote~77, scan~59, archive sheet~58,
part~c), and the lift calculation and lemma on scan~74,
archive sheet~73 \citep{GrothCote77}. We identify the same multiplicative map
with Voight's equation~(2.10), p.~12 of the author version dated
17 January 2021 \citep{VoightQuadratic2016C3}. We give the naturality
and additive-defect calculations explicitly.}

\begin{proof}\leavevmode\phantomsection\label{c77:prop-squaring-lift:proof}
For two lifts \(b\) and \(b+2s\) of the same element of \(R_0\), we
compute
\[
 (b+2s)^2-b^2=4(bs+s^2).
\]
We therefore obtain the same residue modulo \(4R\). For
\(x=q_2(a)\) and \(y=q_2(b)\), we have
\[
 \gamma_R(xy)=q_4(a^2b^2)=\gamma_R(x)\gamma_R(y),\qquad
 \pi\gamma_R(x)=q_2(a^2)=x^2.
\]
We obtain the values at zero and one by taking those lifts. Since
\(2R_0=0\), squaring on \(R_0\) satisfies
\((x+y)^2=x^2+y^2\), so the reduction is its Frobenius endomorphism.

We have \(2(a+2s)-2a=4s\), proving that \(j_R\) is well-defined.
We obtain its additivity from \(2(a+b)=2a+2b\), and we compute
\[
 \gamma_R(x+y)-\gamma_R(x)-\gamma_R(y)
 =q_4\bigl((a+b)^2-a^2-b^2\bigr)
 =q_4(2ab)=j_R(xy).
\]

For a ring homomorphism \(f:R\to A\), we define
\[
 f_i(a+iR)=f(a)+iA\qquad(i\in\{2,4\}).
\]
We obtain well-definedness from \(f(ia)=if(a)\). We then compute
\[
 f_4\gamma_R(q_2(a))
 =q_4^A(f(a^2))=q_4^A(f(a)^2)
 =\gamma_Af_2(q_2(a)).
\]
The evaluations of \(f_4j_R\) and \(j_Af_2\) are both
\(q_4^A(2f(a))\), and the evaluations of \(f_2\pi_R\) and
\(\pi_Af_4\) are both \(q_2^A(f(a))\). We have proved all three
naturality identities. These computations use preservation of addition
and multiplication and also apply without a unit-preservation
requirement on \(f\).
\end{proof}

\begin{theorem}[The complete discriminant fiber]
\label{c77:thm-discriminant-fiber}
For \(\Delta\in R\) and \(b_0\in R_0\), we set
\[
 \mathcal S(\Delta,b_0)
 =\{(b,c)\in R^2:q_2(b)=b_0,\ b^2-4c=\Delta\}.
\]
We have
\[
 \mathcal S(\Delta,b_0)\ne\varnothing
 \quad\Longleftrightarrow\quad
 \gamma_R(b_0)=q_4(\Delta).
\]
For every chosen \((b,c)\in\mathcal S(\Delta,b_0)\), we obtain all
solutions by
\[
 \begin{gathered}
 \Phi(r,z)=(b+2r,c+br+r^2+z),\\
 r\in R,\qquad z\in K:=\operatorname{Ann}_R(4).
 \end{gathered}
\]
Writing \(H=\operatorname{Ann}_R(2)\), we have the exact fiber relation
\[
 \begin{gathered}
 \Phi(r,z)=\Phi(s,w)
 \\
 \Longleftrightarrow\quad
 \exists h\in H:\ s=r+h,\quad w=z-bh-h^2.
 \end{gathered}
\]
Consequently, the action
\((r,z)\cdot h=(r+h,z-bh-h^2)\) gives a bijection
\[
 (R\times K)/H\xrightarrow{\ \sim\ }\mathcal S(\Delta,b_0).
\]
We obtain its inverse by choosing \(r\) with \(2r=b'-b\) and taking
the orbit of \((r,c'-c-br-r^2)\) for a solution \((b',c')\).

For reduced \(R_0\), we have at most one square root of
\(q_2(\Delta)\), and we have the exact criterion
\[
 \{\Delta\in R:\exists b,c\in R,\ \Delta=b^2-4c\}
 =q_4^{-1}\bigl(\gamma_R(R_0)\bigr).
\]
We test the unique possible square-root residue \(b_0\) by
\(\gamma_R(b_0)=q_4(\Delta)\). Over \(\Z\), the zero condition
\(\gamma_\Z(b_0)=0\) rejects the solution \((b,c)=(1,0)\) for
\(\Delta=1\), and accepts the residue \(b_0=0\) for \(\Delta=2\),
for which no solution exists.
\end{theorem}

\sourcecredit{We use the congruence \(D_1=\gamma(b_0)\) in
Grothendieck's cote~77, scan~59, archive sheet~58, part~c),
together with the lift expansion on scan~74, archive sheet~73
\citep{GrothCote77}. The latter page writes the zero condition.
We compare the corrected
condition with Voight's Definition~2.11 and equation~(2.12), p.~12,
and the integer discriminants in Example~2.17, p.~13
\citep{VoightQuadratic2016C3}. We give all annihilator parameters and
their equivalence relation below.}

\begin{proof}\leavevmode\phantomsection\label{c77:thm-discriminant-fiber:proof}
From a solution \((b,c)\), we obtain
\[
 q_4(\Delta)=q_4(b^2-4c)=q_4(b^2)=\gamma_R(b_0).
\]
Conversely, we take a lift \(b\) of \(b_0\) and use the equality of
residues to obtain \(b^2-\Delta\in4R\). Since
\(4R=\{4a:a\in R\}\), we can choose \(c\in R\) with
\(4c=b^2-\Delta\). This gives a solution. We have used a preimage
under multiplication by \(4\), with no division by \(4\).

We now fix a solution \((b,c)\). For \(r\in R\) and \(z\in K\), we
compute
\[
 q_2(b+2r)=b_0,
\]
\[
 (b+2r)^2-4(c+br+r^2+z)=b^2-4c-4z=\Delta.
\]
Thus \(\Phi\) takes values in the required solution set. For any
solution \((b',c')\), we have \(b'-b\in2R\). We choose \(r\) with
\(2r=b'-b\) and set \(z=c'-c-br-r^2\). We obtain
\[
 4z=4c'-4c-4br-4r^2
 =(b')^2-b^2-4br-4r^2=0.
\]
We therefore have \(z\in K\) and \(\Phi(r,z)=(b',c')\), proving
surjectivity.

From \(\Phi(r,z)=\Phi(s,w)\), equality of the first coordinates gives
\(h=s-r\in H\). Equality of the second coordinates gives
\[
 w=z-bh-2rh-h^2=z-bh-h^2,
\]
where we use \(2rh=r(2h)=0\). Conversely, for \(h\in H\) and
\((s,w)=(r+h,z-bh-h^2)\), we have \(2s=2r\) and
\[
 bs+s^2+w=b(r+h)+(r+h)^2+z-bh-h^2=br+r^2+z.
\]
We also have \(2bh=2h^2=0\), so \(w\in K\). We have proved both
directions of the exact fiber relation.

For \(h,k\in H\), we have \(2hk=0\), and hence
\[
 \bigl((r,z)\cdot h\bigr)\cdot k
 =(r+h+k,z-b(h+k)-h^2-k^2)
 =(r,z)\cdot(h+k).
\]
The zero element acts identically, proving the action law. The proved
fiber relation identifies its orbits with the fibers of \(\Phi\).
For the stated inverse, two choices of \(r\) differ by an element
\(h\in H\), and the corresponding values of \(z\) differ by
\(-bh-h^2\). Thus the orbit is independent of that choice. Substitution
in \(\Phi\) gives the original solution; starting with a parameter
orbit and using its representative gives the original orbit. We have
proved both inverse identities.

We now take \(R_0\) to be reduced. For \(x^2=y^2\) in \(R_0\), we
have
\[
 (x-y)^2=x^2-2xy+y^2=x^2+y^2=0,
\]
so reducedness gives \(x=y\). We have proved the square-root
uniqueness. For each \(\Delta\), the already proved existence
criterion gives
\[
 \begin{aligned}
 \{q_2(b):\exists c,\ \Delta=b^2-4c\}
 &=\{x\in R_0:\gamma_R(x)=q_4(\Delta)\}\\
 &\subseteq\{x\in R_0:x^2=q_2(\Delta)\}.
 \end{aligned}
\]
We obtain the inclusion by applying \(\pi\). We obtain the displayed
representability locus by allowing \(b_0\) to range over \(R_0\).
An empty square-root set therefore gives no representation, and its
unique possible element must satisfy precisely the stated congruence.

Finally, over \(\Z\), we have
\[
 \gamma_\Z(0)=0,\qquad\gamma_\Z(1)=1
 \quad\text{in }\Z/4\Z.
\]
We have \(1=1^2-4\cdot0\), but \(\gamma_\Z(1)\ne0\). For
\(\Delta=2\), we have the unique square-root residue \(b_0=0\) and
\(\gamma_\Z(b_0)=0\ne q_4(2)\). A representation of \(2\) would
force \(b=2a\), giving \(2=4(a^2-c)\), contrary to reduction modulo
\(4\). These computations prove both asserted failures of the zero
condition.
\end{proof}

\begin{proposition}[Quadratic algebras and affine generators]
\label{c77:prop-quadratic-generators}
For \(b,c\in R\), we set
\[
 \begin{gathered}
 S=R[T]/(T^2-bT+c),\qquad t=T\bmod(T^2-bT+c),\\
 \Delta=b^2-4c.
 \end{gathered}
\]
We have the ordered \(R\)-basis \((1,t)\), the involution
\(\sigma(t)=b-t\), and the trace pairing with Gram matrix
\[
 B=\begin{pmatrix}2&b\\b&b^2-2c\end{pmatrix},\qquad \det B=\Delta.
\]
We write
\[
 \mathcal B_1(S)=
 \{(1,t'):(1,t')\text{ is an ordered }R\text{-basis of }S\}.
\]
We have a bijection
\[
 R^\times\times R\longrightarrow\mathcal B_1(S),
 \qquad (u,r)\longmapsto(1,ut+r).
\]
For \(t'=ut+r\), we obtain
\[
 \begin{gathered}
 b'=ub+2r,\qquad c'=u^2c+ubr+r^2,\\
 (t')^2-b't'+c'=0,\qquad \Delta'=u^2\Delta.
 \end{gathered}
\]
We recover the affine pair from the unique coefficients
\(t'=r+ut\). We have the exact inverse change
\[
 \begin{gathered}
 t=u^{-1}(t'-r),\qquad b=u^{-1}(b'-2r),
 \\
 c=u^{-2}(c'-b'r+r^2),\qquad \Delta=u^{-2}\Delta'.
 \end{gathered}
\]
\end{proposition}

\sourcecredit{We use the quadratic-presentation and affine-generator
calculations in Voight's equations~(3.4) and~(3.5), p.~15, together
with the involution description on p.~14 and the discriminant in
Lemma~3.7 and equation~(3.9), p.~15 \citep{VoightQuadratic2016C3}.
We give the parameter bijection between his affine convention and
ours, and we identify his determinant-line form with the determinant
of our trace pairing.
Voight's p.~15 basis-change sentence declares \(a\in R\), while its
map and equation~(3.5) use \(r\). The parameter maps
\((u,a)\mapsto(u,r=a)\) and \((u,r)\mapsto(u,a=r)\) are inverse:
their composites fix both coordinates. They carry \(u(x+a)\) to
\(u(x+r)\), and carry the coefficient pair
\(\bigl(u(t+2a),u^2(n+ta+a^2)\bigr)\) to equation~(3.5).
We record this local parameter-label correction.
}

\begin{proof}[Proof of the coordinate comparisons]\leavevmode\phantomsection\label{c77:prop-quadratic-generators:proof}
We use the free quadratic presentation in Voight's equation~(3.4),
the standard involution and trace--norm description on p.~14, and
the discriminant in Lemma~3.7 and equation~(3.9), p.~15
\citep{VoightQuadratic2016C3}. In our notation, these give the basis
\((1,t)\), the involution \(\sigma(t)=b-t\), and
\[
 \operatorname{Tr}_{S/R}(x+yt)=2x+by,\qquad
 \operatorname{N}_{S/R}(x+yt)=x^2+bxy+cy^2.
\]
We give the inverse coordinate maps and compare the two discriminant
forms explicitly.

We have the coefficient maps
\[
 \begin{gathered}
 \theta:R^2\longrightarrow S,\qquad (x,y)\longmapsto x+yt,\\
 \theta^{-1}:S\longrightarrow R^2,\qquad x+yt\longmapsto(x,y).
 \end{gathered}
\]
The cited basis property makes the coefficients unique, so both
composites are the identity. We put \(p(T)=T^2-bT+c\).

We write Voight's affine generator as \(x'=u(x+\rho)\). We identify
\(x=t\) and his trace and norm parameters with \((b,c)\). The maps
\[
 (u,\rho)\longmapsto(u,r=u\rho),\qquad
 (u,r)\longmapsto(u,\rho=u^{-1}r)
\]
are inverse: their composites multiply the second coordinate by
\(u^{-1}u\) and \(uu^{-1}\), respectively. His equation~(3.5) gives
\[
 u(b+2\rho)=ub+2r=b',\qquad
 u^2(c+b\rho+\rho^2)=u^2c+ubr+r^2=c'.
\]
Thus we obtain precisely the coefficients in the statement.

For the basis change, we have the exact inverse matrices
\[
 P=\begin{pmatrix}1&r\\0&u\end{pmatrix},\qquad
 P^{-1}=\begin{pmatrix}1&-ru^{-1}\\0&u^{-1}\end{pmatrix},
\]
whose products are \(I_2\). Their coordinate formulas are
\[
 \begin{gathered}
 a+dt'=(a+rd)+(ud)t,\\
 x+yt=(x-ru^{-1}y)+(u^{-1}y)t'.
 \end{gathered}
\]
Conversely, we take a basis \((1,z)\), write \(z=r+ut\) by
\(\theta^{-1}\), and express \(t=a+dz\) in that basis. Comparison of
the \((1,t)\)-coefficients gives \(du=1\) and \(a+dr=0\).
Commutativity gives \(ud=1\), so \(u\) is a unit,
\(d=u^{-1}\), and \(a=-u^{-1}r\). We have proved both directions
of the ordered-basis correspondence and its inverse.

For the inverse coefficient change, we compute
\[
 \begin{gathered}
 b'-2r=ub,\\
 c'-b'r+r^2=u^2c+ubr+r^2-(ub+2r)r+r^2=u^2c.
 \end{gathered}
\]
These identities give the stated formulas for \(b\) and \(c\).
We also compute
\[
 (b')^2-4c'=(ub+2r)^2-4(u^2c+ubr+r^2)=u^2\Delta,
\]
which gives both discriminant formulas because \(u\) is a unit.

We supply the algebra maps attached to these coordinates. For
\(S'=R[U]/(U^2-b'U+c')\), with generator \(\tau\), we use
\[
 \begin{gathered}
 S'\longrightarrow S,\qquad\tau\longmapsto ut+r,\\
 S\longrightarrow S',\qquad t\longmapsto u^{-1}(\tau-r).
 \end{gathered}
\]
We prove well-definedness by the two polynomial identities
\[
 (uT+r)^2-b'(uT+r)+c'=u^2p(T),
\]
\[
 p\bigl(u^{-1}(U-r)\bigr)=u^{-2}(U^2-b'U+c').
\]
We evaluate the composites on the two generators and on every scalar
and obtain their identity values. The coefficient maps then give
both inverse identities on all elements. We also obtain
\(\sigma(t')=u(b-t)+r=b'-t'\).

We now compare the determinant forms. Using the cited trace formula
and \(t^2=bt-c\), we have
\[
 \operatorname{Tr}_{S/R}(1)=2,\qquad
 \operatorname{Tr}_{S/R}(t)=b,\qquad
 \operatorname{Tr}_{S/R}(t^2)=b^2-2c.
\]
Thus the Gram matrix of the trace pairing in \((1,t)\) is
\[
 B=\begin{pmatrix}2&b\\b&b^2-2c\end{pmatrix},\qquad
 \det B=2(b^2-2c)-b^2=\Delta.
\]
We put \(e=1\wedge t\). We have inverse coordinate maps
\[
 \begin{gathered}
 R\longrightarrow\bigwedge_R^2S,\qquad a\longmapsto ae,\\
 (x_1+y_1t)\wedge(x_2+y_2t)\longmapsto x_1y_2-y_1x_2.
 \end{gathered}
\]
We verify the second map by its alternating bilinear formula, and
both inverse identities by expanding each wedge in the basis
\((1,t)\). On the tensor square, the inverse maps are
\[
 a\longmapsto a(e\otimes e),\qquad
 (\lambda e)\otimes(\mu e)\longmapsto\lambda\mu.
\]
For \(v_i=x_i+y_it\), direct expansion gives
\[
 \begin{gathered}
 v_1\sigma(v_2)-\sigma(v_1)v_2
 =(x_1y_2-y_1x_2)(b-2t),\\
 (b-2t)^2=b^2-4bt+4t^2=b^2-4c.
 \end{gathered}
\]
Voight's form in Lemma~3.7, equation~(3.8), therefore sends
\((\lambda e)\otimes(\mu e)\) to \(\lambda\mu\Delta\).

For the determinant form of the trace pairing, we write \(C_v,C_w\)
for the coefficient matrices of two ordered pairs in \((1,t)\).
We have
\[
 \bigl(\operatorname{Tr}_{S/R}(v_iw_j)\bigr)_{i,j=1}^2
 =C_v^{\mathsf T}BC_w,
\]
whose determinant is \(\det(C_v)\det(C_w)\Delta\). This expression
is bilinear in the two wedge coefficients, so it defines a form on
\((\bigwedge_R^2S)^{\otimes2}\), sending
\((\lambda e)\otimes(\mu e)\) to \(\lambda\mu\Delta\).
The inverse tensor coordinates prove equality with Voight's form on
every element. Finally, \(1\wedge t'=u(1\wedge t)\), so both forms
evaluate to \(u^2\Delta\) in the affine basis.
\end{proof}

\section{Central shifts and commutator invariants}

\begin{proposition}[Scalar shifts and exact trace coordinates]
\label{c77:prop-central-shift}
We fix a commutative unital ring \(R\). For \(U\in M_2(R)\) and \(s\in R\),
we have
\[
 \det(U-sI)=\det(U)-s\operatorname{tr}(U)+s^2.
\]
We write
\[
 \mathfrak{sl}_2(R)=\{A\in M_2(R):\operatorname{tr}(A)=0\}.
\]
Over a ring supplied with \(h\in R\) satisfying \(2h=1\), we have the inverse
\(R\)-linear maps
\[
 U\longmapsto\bigl(U-h\operatorname{tr}(U)I,\ h\operatorname{tr}(U)\bigr),
 \qquad (A,s)\longmapsto A+sI
\]
between \(M_2(R)\) and \(\mathfrak{sl}_2(R)\times R\). We obtain
\[
 \det\bigl(U-h\operatorname{tr}(U)I\bigr)
 =\det(U)-h^2\bigl(\operatorname{tr}(U)\bigr)^2.
\]

For two matrices, we write
\[
 \iota(U,V)=(x,y,z,a,b)
 =\bigl(\operatorname{tr}(U),\operatorname{tr}(V),
        \operatorname{tr}(UV),\det(U),\det(V)\bigr).
\]
We define
\begin{align*}
 \Psi_{r,s}(U,V)&=(U+rI,V+sI),\\
 \Phi_{r,s}(x,y,z,a,b)
 &=\bigl(x+2r,y+2s,z+sx+ry+2rs,\\
 &\qquad a+rx+r^2,b+sy+s^2\bigr).
\end{align*}
We have
\[
 \iota\circ\Psi_{r,s}=\Phi_{r,s}\circ\iota,\qquad
 \Psi_{r,s}^{-1}=\Psi_{-r,-s},\qquad
 \Phi_{r,s}^{-1}=\Phi_{-r,-s}.
\]
\end{proposition}
\sourcecredit{We credit the central-shift method and its displayed trace
expansion to the manuscript, scan~117, archive sheet~116,
the active central-shift lines and equations (2)--(3)
\citep[scan~117, archive sheet~116]{GrothCote77}.
We also credit the determinant-shift formula and scalar-centering method
in Khurana, Lam, and Shomron's proof of Theorem~4.1
\citep[p.~10]{KhuranaLamShomron2010C4}.
For their displayed determinant formula we use
\((X,t,\delta,\lambda)=(U,\operatorname{tr}(U),\det(U),s)\);
the inverse renaming sends \((U,x,a,s)\) to \((X,t,\delta,\lambda)\).
Their ordinary-trace centering is \(X_0=X-\frac12tI\).
Over our ring with \(2h=1\), the inverse linear maps displayed in the
proposition give precisely this centering with \(\frac12=h\).
We prove the precise maps and both inverse
compositions here.}
\begin{proof}\leavevmode\phantomsection
\label{c77:prop-central-shift:proof}
We write \(U=\left(\begin{smallmatrix}p&q\\r&t\end{smallmatrix}\right)\)
and compute
\[
 \det(U-sI)=(p-s)(t-s)-qr
 =pt-qr-s(p+t)+s^2.
\]
We take \(2h=1\), put \(x=\operatorname{tr}(U)\), and obtain
\(\operatorname{tr}(U-hxI)=x-2hx=0\). We compute the composites
\begin{align*}
 (U-hxI)+hxI&=U,\\
 \bigl(A+sI-h\operatorname{tr}(A+sI)I,
        h\operatorname{tr}(A+sI)\bigr)
 &=\bigl(A+sI-2hsI,2hs\bigr)=(A,s).
\end{align*}
We use \(2h^2=h\) in the scalar determinant formula to obtain
\[
 \det(U-hxI)=\det(U)-hx^2+h^2x^2=\det(U)-h^2x^2.
\]

We compute the two shifted traces and determinants directly. We also obtain
\[
 \operatorname{tr}((U+rI)(V+sI))=z+sx+ry+2rs,
\]
which proves the intertwining identity. We obtain the inverse of \(\Psi\)
by adding the opposite scalars. For the inverse of \(\Phi\), we denote the
image tuple by \((x',y',z',a',b')\) and compute
\begin{align*}
 x'-2r&=x,\\
 y'-2s&=y,\\
 z'-sx'-ry'+2rs
 &=z+sx+ry+2rs-s(x+2r)\\
 &\qquad-r(y+2s)+2rs=z,\\
 a'-rx'+r^2&=a+rx+r^2-r(x+2r)+r^2=a,\\
 b'-sy'+s^2&=b+sy+s^2-s(y+2s)+s^2=b.
\end{align*}
We obtain the other composite by replacing \((r,s)\) with \((-r,-s)\).
\end{proof}

\begin{theorem}[Universal commutator invariants and the Fricke bridge]
\label{c77:thm-commutator-invariants}
We fix a commutative unital ring \(R\) and matrices \(U,V\in M_2(R)\). We set
\[
 \begin{gathered}
 x=\operatorname{tr}(U),\quad y=\operatorname{tr}(V),\quad
 z=\operatorname{tr}(UV),\\
 a=\det(U),\quad b=\det(V),\quad C=UV-VU.
 \end{gathered}
\]
We have the universal identity
\begin{equation}
 \det(C)+z^2-xyz-4ab+ay^2+bx^2=0.
 \label{c77:eq-five-invariants}
\end{equation}
For \(A,B\in\mathfrak{sl}_2(R)\), we obtain
\begin{equation}
 \det(AB-BA)+(\operatorname{tr}(AB))^2-4\det(A)\det(B)=0.
 \label{c77:eq-trace-zero}
\end{equation}
We include rings of characteristic two and rings with torsion in both
identities.

We now take \(U,V\in\operatorname{GL}_2(R)\), put \(W=VU\), and define
\(K=UVU^{-1}V^{-1}\). We have the exact bridge and its inverse
\[
 C=(K-I)W,\qquad K=I+CW^{-1}.
\]
More precisely, we have mutually inverse affine maps on \(M_2(R)\),
\[
 X\longmapsto I+XW^{-1},\qquad Y\longmapsto(Y-I)W.
\]
We obtain
\begin{align}
 \det(C)&=ab\bigl(2-\operatorname{tr}(K)\bigr),\label{c77:eq-det-bridge}\\
 ab\operatorname{tr}(K)&=z^2-xyz+ay^2+bx^2-2ab.
 \label{c77:eq-general-group-trace}
\end{align}
For \(U,V\in\operatorname{SL}_2(R)\), we therefore have
\[
 \operatorname{tr}(K)=\kappa(x,y,z)
 :=x^2+y^2+z^2-xyz-2,
 \qquad \det(C)=2-\kappa(x,y,z).
\]
\end{theorem}
\sourcecredit{We credit the trace-zero starting identity to the manuscript,
scans~116--117, archive sheets~115--116
\citep[scans~116--117, archive sheets~115--116]{GrothCote77}.
We credit the full arbitrary-commutative-ring identity to the displayed
formula of Khurana, Lam, and Shomron
\citep[equation~(4.3), p.~7]{KhuranaLamShomron2010C4},
and its trace-zero specialization to their Proposition~3.1, p.~5.
Their Lemma~2.4 and Proposition~2.6, p.~4, give the subtraction
polarization and commutator determinant method used here.
We specify the formula comparison. We use the polynomial-ring maps
\[
 \begin{gathered}
 \rho:\mathbb Z[t,t',w,\delta,\delta']\longrightarrow
       \mathbb Z[x,y,z,a,b],\\
 (t,t',w,\delta,\delta')\longmapsto(x,y,z,a,b),\\
 \rho^{-1}:(x,y,z,a,b)\longmapsto(t,t',w,\delta,\delta').
 \end{gathered}
\]
Both maps preserve finite sums and products of monomials, and each
composite fixes every integer and every generator; hence the composites
fix every polynomial. They carry the source polynomial by the equality
\[
 \rho\bigl(4\delta\delta'-w^2-\delta(t')^2-\delta't^2+wtt'\bigr)
 =4ab-z^2-ay^2-bx^2+xyz.
\]
For a matrix pair we set \(S=R\) and use the identity map
\((X,Y)=(U,V)\), with its identity inverse. The source evaluation
\((t,t',w,\delta,\delta')=(\operatorname{tr}X,\operatorname{tr}Y,
\operatorname{tr}(XY),\det X,\det Y)\) then equals our evaluation
\((x,y,z,a,b)\) after \(\rho\). Thus their formula gives exactly
\eqref{c77:eq-five-invariants}; setting both traces to zero gives
\eqref{c77:eq-trace-zero}. The polynomial-ring inverses are renamings
of formal variables; the matrix-pair inverse is the identity on the pair.
We retain the full entrywise proof, the affine maps relating \(C\) and
\(K\), and their determinant and trace consequences below as the
explicit comparison in this compound theorem. The universal and
trace-zero polynomial components have the source credit just given.
We credit the Cayley--Hamilton and trace-identity method, together with the
determinant-one group-commutator trace polynomial, to the displayed human
calculations \citep[p.~3, \S1.2, equation (2); p.~5, equation (8)]{GoldmanFricke2005C3}.
On p.~5, following \(\ell(u_1)+\ell(u_2)=l\), the second
shorter-length inequality prints \(u_l\), with the length \(l\)
as subscript. The second factor in that decomposition is \(u_2\).
For the two nonempty factors used there, \(\ell(u_i)\geq1\), so
\(\ell(u_1)\leq l-1\) and \(\ell(u_2)\leq l-1\).
The involution interchanging the two factor indices fixes their
length sum and is its own inverse.
Thus the second shorter-length inequality is \(\ell(u_2)<l\).
The following trace-polynomial evaluation repeats
\(\operatorname{tr}(\eta)\) in the third coordinate. We write
\(E(f)=f(\operatorname{tr}(U),\operatorname{tr}(V),
\operatorname{tr}(UV))\). The printed substitution is \(E\circ\pi\),
where the polynomial endomorphism \(\pi\) fixes \(x,y\) and sends
\(z\) to \(y\); the corrected substitution is \(E\).
For \(U=\operatorname{diag}(2,1/2)\) and
\(V=\operatorname{diag}(3,1/3)\), the word \(YX\) has trace
polynomial \(z\), with \(E(z)=37/6\) and
\((E\circ\pi)(z)=10/3\). This gives a counterexample to the printed
evaluation and identifies its correction. We retain equation~(8),
whose displayed \(z\)-coordinate agrees with the corrected evaluation.
We also credit the determinant polarization, Cayley--Hamilton identities,
and determinant-one commutator calculation of Ghosh, Meiri, and Sarnak, cited by arXiv v2 pages
\citep[App.~A, Notation~A.1 and Lemma~A.2, p.~42;
Proposition~A.3 and Remark~A.4, p.~43]{GhoshMeiriSarnak2021C3}.
On the same page, Remark~A.5 writes its last matrix coefficient as
\(\delta Y^{-1}\), then names that coefficient \(\gamma\) in the
concluding list. The polynomial-ring renaming
\(\mathbb Z[\alpha,\beta,\gamma]\to\mathbb Z[\alpha,\beta,\delta]\),
fixing \(\alpha,\beta\) and sending \(\gamma\) to \(\delta\), has
the inverse fixing \(\alpha,\beta\) and sending \(\delta\) to \(\gamma\).
Each composite fixes all generators. Proposition~A.3 gives the
coefficient of \(Y^{-1}\) as \(\operatorname{tr}(Y)\), so the
concluding equality in the display's letters is
\(\delta=\operatorname{tr}(Y)\). We record this local symbol correction.
We make the transports explicit. We take the integral domain
\(\mathcal A=\mathbb Z[p_{ij},q_{ij}:1\leq i,j\leq2]\).
For \(P,Q\in M_2(R)\), we use
\[
 \varepsilon_{P,Q}:\mathcal A\longrightarrow R,
 \qquad p_{ij}\longmapsto P_{ij},\quad q_{ij}\longmapsto Q_{ij}.
\]
We evaluate finite sums of monomials; distributivity proves that
\(\varepsilon_{P,Q}\) preserves \(1\), addition, and multiplication.
We thereby transport the entry identities of their Lemma~A.2 to \(R\).
We use the involution
\[
 \sigma_R(P,Q)=(P,-Q),\qquad
 \sigma_R^{-1}=\sigma_R,\qquad \sigma_R^2(P,Q)=(P,Q).
\]
Since \(\det(-Q)=\det Q\) and
\(\operatorname{adj}(-Q)=-\operatorname{adj}(Q)\), their additive
polarization gives
\[
 \det(P-Q)=\det P+\det Q-
 \operatorname{tr}\bigl(P\operatorname{adj}(Q)\bigr).
\]
We insert \(\operatorname{adj}(Q)=\operatorname{tr}(Q)I-Q\) to obtain
the subtraction polarization used below.
On \(\operatorname{SL}_2(D)^2\), for their integral domain \(D\),
we use the map \((U,V)\mapsto(X,Y)=(U,V)\) with inverse
\((X,Y)\mapsto(U,V)=(X,Y)\). It carries their variables to
\((x_1,x_2,x_3,W(X,Y))=(x,y,z,K)\).
Taking the trace of their equation~(A.0.1), and using
\(\operatorname{tr}(V^{-1})=y\), gives
\[
 \operatorname{tr}(K)=z^2+(x-yz)x+y^2-2=\kappa(x,y,z).
\]
We credit this algebraic computation throughout the determinant-one
component of the proof.
We give the universal-ring proof and verify the exact bridge in full.}
\begin{proof}\leavevmode\phantomsection
\label{c77:thm-commutator-invariants:proof}
We first establish the identities used in the proof. We take
\[
 P=\begin{pmatrix}p&q\\r&s\end{pmatrix},\qquad
 Q=\begin{pmatrix}u&v\\w&t\end{pmatrix}.
\]
We compute
\begin{align*}
 \operatorname{tr}(PQ)&=pu+qw+rv+st=\operatorname{tr}(QP),\\
 \det(PQ)&=(pu+qw)(rv+st)-(pv+qt)(ru+sw)\\
 &=(ps-qr)(ut-vw)=\det(P)\det(Q),\\
 \det(P-Q)&=ps-qr+ut-vw-pt-us+qw+vr\\
 &=\det(P)+\det(Q)-\operatorname{tr}(P)\operatorname{tr}(Q)
   +\operatorname{tr}(PQ).
\end{align*}
We also multiply
\[
 P\bigl(\operatorname{tr}(P)I-P\bigr)
 =\begin{pmatrix}p&q\\r&s\end{pmatrix}
  \begin{pmatrix}s&-q\\-r&p\end{pmatrix}
 =(ps-qr)I,
\]
and thus prove
\[
 P^2-\operatorname{tr}(P)P+\det(P)I=0.
\]
We apply determinant polarization to \(UV\) and \(VU\). We obtain
\begin{align*}
 \det(C)&=2ab-z^2+\operatorname{tr}(UV^2U)\\
 &=2ab-z^2+\operatorname{tr}(U^2V^2).
\end{align*}
We use \(U^2=xU-aI\) and \(V^2=yV-bI\) to compute
\begin{align*}
 U^2V^2&=xyUV-xbU-ayV+abI,\\
 \operatorname{tr}(U^2V^2)&=xyz-bx^2-ay^2+2ab.
\end{align*}
We substitute to prove \eqref{c77:eq-five-invariants}. We put \(x=y=0\)
to prove \eqref{c77:eq-trace-zero}. We have used no division or cancellation
of a nonunit scalar.

We make characteristic two explicit. We write
\[
 A=\begin{pmatrix}\alpha&p\\q&-\alpha\end{pmatrix},\qquad
 B=\begin{pmatrix}\beta&r\\s&-\beta\end{pmatrix}.
\]
Over a ring with \(2=0\), we compute
\[
 AB-BA=(ps+qr)I,\qquad \operatorname{tr}(AB)=ps+qr.
\]
We obtain
\[
 \det(AB-BA)+(\operatorname{tr}(AB))^2
 =2(ps+qr)^2=0=4\det(A)\det(B).
\]

We now work with the specified invertible matrices. We compute
\[
 (K-I)VU=UVU^{-1}V^{-1}VU-VU=UV-VU=C.
\]
We multiply on the right by \((VU)^{-1}\) to obtain the displayed inverse.
For arbitrary \(X,Y\in M_2(R)\), we verify both affine composites:
\[
 \bigl((I+XW^{-1})-I\bigr)W=X,
 \qquad I+((Y-I)W)W^{-1}=Y.
\]
We have \(\det(K)=1\), since multiplicativity gives
\(\det(U^{-1})=a^{-1}\) and \(\det(V^{-1})=b^{-1}\). We use the scalar
determinant formula to obtain
\[
 \det(C)=\det(K-I)\det(VU)
 =ab\bigl(\det K-\operatorname{tr}(K)+1\bigr)
 =ab\bigl(2-\operatorname{tr}(K)\bigr).
\]
We combine this equality with \eqref{c77:eq-five-invariants} to prove
\eqref{c77:eq-general-group-trace}.

We also verify the exact trace computation connecting the human method to
the same polynomial. We multiply the two Cayley--Hamilton identities by the
respective inverses and obtain
\[
 aU^{-1}=xI-U,\qquad bV^{-1}=yI-V.
\]
We then compute
\begin{align*}
 ab\operatorname{tr}(K)
 &=\operatorname{tr}\bigl(UV(xI-U)(yI-V)\bigr)\\
 &=xyz-x\operatorname{tr}(UV^2)-y\operatorname{tr}(UVU)
   +\operatorname{tr}((UV)^2)\\
 &=xyz-x(yz-bx)-y(xz-ay)+(z^2-2ab)\\
 &=z^2-xyz+ay^2+bx^2-2ab.
\end{align*}
We justify the penultimate line by the Cayley--Hamilton identities for
\(V\), \(U\), and \(UV\), followed by cyclicity of trace. We take
\(a=b=1\) to obtain the stated Fricke polynomial and determinant formula.
\end{proof}

\begin{proposition}[Exact sign controls for the manuscript and human display]
\label{c77:prop-matrix-sign-controls}
We use the invariants of Theorem~\ref{c77:thm-commutator-invariants} and define
\begin{align*}
 F_{--}&=\det(C)+z^2-xyz-4ab-ay^2-bx^2,\\
 F_{+-}&=\det(C)+z^2-xyz-4ab+ay^2-bx^2.
\end{align*}
We have the exact residuals
\[
 F_{--}=-2ay^2-2bx^2,\qquad F_{+-}=-2bx^2.
\]
Over \(\mathbb Z\), we obtain \(F_{--}=-16\) and \(F_{+-}=-8\) at
\(U=V=I\). We obtain \(F_{--}=F_{+-}=8\) at
\[
 U=I,\qquad V=\operatorname{diag}(1,-1).
\]
We thereby have a control independent of the unresolved first boxed sign
on the manuscript's scan~117, archive sheet~116.

For \(u=\alpha+sI\) with \(\operatorname{tr}(\alpha)=0\), we have
\[
 \det(\alpha)=\det(u)-s^2.
\]
We obtain the integer values \(0\) and \(2\) for the two sides of the
manuscript's displayed plus-square equation
\(\det(\alpha)=s^2+\det(u)\) at \(u=I,\alpha=0,s=1\).

For \(U,V\in\operatorname{SL}_2(R)\), we put
\(L=UV-VU\), \(K=UVU^{-1}V^{-1}\), and
\(\lambda_K(t)=\det(tI-K)\). We have
\[
 \det(L)=\det(K-I)=\lambda_K(1)=2-\operatorname{tr}(K).
\]
We obtain the integer value \(-1\) for this determinant at
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 V=\begin{pmatrix}1&0\\1&1\end{pmatrix},
\]
while we obtain \(1\) from the displayed expression
\(-2+\operatorname{tr}(K)\) on page 7 of the human calculation.
\end{proposition}
\sourcecredit{We credit the manuscript for the displayed computation being
checked, scan~117, archive sheet~116, equation (3) and the final
box \citep[scan~117, archive sheet~116]{GrothCote77}.
We credit Goldman's displayed Lemma 4 calculation for the comparison using
\(L\), \(K\), and \(\lambda_K\) \citep[p.~7, Lemma~4]{GoldmanFricke2005C3}.
We retain the unresolved first handwritten sign and verify both readings
by exact controls.}
\begin{proof}\leavevmode\phantomsection
\label{c77:prop-matrix-sign-controls:proof}
We subtract the corresponding terms from
\eqref{c77:eq-five-invariants} to obtain the two residual formulas. We take
\(U=V=I\), so that \((x,y,z,a,b,\det C)=(2,2,2,1,1,0)\), and compute
\[
 F_{--}=0+4-8-4-4-4=-16,
 \qquad F_{+-}=0+4-8-4+4-4=-8.
\]
We next take \(U=I\) and \(V=\operatorname{diag}(1,-1)\). We obtain
\((x,y,z,a,b,\det C)=(2,0,0,1,-1,0)\). We encode the unresolved first sign
by \(\sigma\in\{-1,1\}\) and compute both candidate boxes at once:
\[
 \det(C)+z^2-xyz-4ab+\sigma ay^2-bx^2
 =0+0-0+4+\sigma\cdot0+4=8.
\]

We use \(\operatorname{tr}(u)=2s\) in
Proposition~\ref{c77:prop-central-shift} to compute
\[
 \det(\alpha)=\det(u-sI)
 =\det(u)-s\operatorname{tr}(u)+s^2
 =\det(u)-s^2.
\]
We take \(u=I,\alpha=0,s=1\) and obtain
\(\det\alpha=0\) and \(s^2+\det u=2\). Over a ring with a specified
\(h\) satisfying \(2h=1\), we can follow the manuscript's exact centering
map with \(\alpha=U-hxI\), \(\beta=V-hyI\). We obtain
\[
 \begin{gathered}
 [\alpha,\beta]=\alpha\beta-\beta\alpha=C,\quad
 \operatorname{tr}(\alpha\beta)=z-hxy,\\
 \det\alpha=a-h^2x^2,\quad \det\beta=b-h^2y^2.
 \end{gathered}
\]
We substitute these into \eqref{c77:eq-trace-zero} and expand:
\begin{align*}
 0&=\det C+(z-hxy)^2-4(a-h^2x^2)(b-h^2y^2)\\
  &=\det C+z^2-xyz-4ab+ay^2+bx^2.
\end{align*}
We use \(2h=1\), \(4h^2=1\), and \(4h^4=h^2\) in the last equality,
thereby proving the exact relation of the two squared-trace signs to the
central determinant shift.

We finally use the bridge in Theorem~\ref{c77:thm-commutator-invariants}.
Since \(\det(VU)=1\), we have \(\det(L)=\det(K-I)\). We compute
\[
 \det(K-I)=\det(-(I-K))=(-1)^2\det(I-K)
 =\lambda_K(1)=2-\operatorname{tr}(K).
\]
We thus correct the sign at the displayed equality
\(\det(K-I)=-\lambda_K(1)\) in the human calculation. For the specified
integer matrices, we compute
\[
 L=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 K=\begin{pmatrix}3&-1\\1&0\end{pmatrix},
 \qquad \det L=-1,
\]
while \(-2+\operatorname{tr}(K)=1\). We relate the two scalar expressions
by the involution \(d\mapsto-d\), whose inverse is the same map. We therefore
preserve the displayed nonvanishing test while correcting its determinant
value.
\end{proof}

\subsection{Two further sign repairs in the trace calculations}
\label{c77:goldman-later-signs}

We record two further printed signs in Goldman's exposition
\citep[Lemma~5 proof, p.~9; equation~(11) and its proof, p.~11]{GoldmanFricke2005C3}.
We use the source's matrices \(\xi,\eta,\zeta\in\operatorname{SL}_2(\mathbb C)\).
The displayed checks below concern these local formulas.

Put \(x=\operatorname{tr}(\xi)\), \(y=\operatorname{tr}(\eta)\),
and \(z=\operatorname{tr}(\xi\eta)\). The p.~9 expansion prints
\[
 \eta\xi=(z-xy)I+y\xi-x\eta-\xi\eta.
\]
The coefficient of \(\eta\) is \(+x\). Indeed, subtracting the
Cayley--Hamilton identities of \(\xi\) and \(\eta\) from the identity
of \(\xi+\eta\) gives
\[
 \xi\eta+\eta\xi-y\xi-x\eta
 +\bigl(\det(\xi+\eta)-2\bigr)I=0.
\]
The determinant polarization proved above gives
\(\det(\xi+\eta)=2+xy-z\). Hence
\[
 \eta\xi=(z-xy)I+y\xi+x\eta-\xi\eta.
\]
For \(\xi=\eta=I\), the printed right side is \(-3I\),
whereas \(\eta\xi=I\). On the coefficient coordinates of
\((I,\xi,\eta,\xi\eta)\), the map
\[
 (c_0,c_1,c_2,c_3)\longmapsto(c_0,c_1,-c_2,c_3)
\]
is its own inverse and carries the printed coefficient list to the
corrected list. The correction restores the displayed product's
membership in the span of the same four matrices used there.

For a word \(A\), write \(f_A=\operatorname{tr}(A)\) at the
matrix triple. Equation~(11), also printed at the top of p.~11, uses
\(+f_Xf_Yf_Z\). Its corrected form is
\[
 \begin{split}
 f_{XYZ}+f_{XZY}={}&f_{XY}f_Z+f_{YZ}f_X+f_{ZX}f_Y\\
 &-f_Xf_Yf_Z.
 \end{split}
\]
To verify it, apply the preceding polarization to \(\eta,\zeta\),
multiply on the left by \(\xi\), and take the trace. The terms are
\[
 \begin{split}
 \operatorname{tr}(\xi\eta\zeta)+\operatorname{tr}(\xi\zeta\eta)
 ={}&\operatorname{tr}(\zeta)\operatorname{tr}(\xi\eta)
 +\operatorname{tr}(\eta)\operatorname{tr}(\xi\zeta)\\
 &+\operatorname{tr}(\xi)\operatorname{tr}(\eta\zeta)\\
 &-\operatorname{tr}(\xi)\operatorname{tr}(\eta)
     \operatorname{tr}(\zeta).
 \end{split}
\]
For \(\xi=\eta=\zeta=I\), the left side is \(4\), the printed
right side is \(20\), and the corrected right side is \(4\).
On the coefficient vectors of the four displayed monomials, the
involution \((d_1,d_2,d_3,d_4)\mapsto(d_1,d_2,d_3,-d_4)\)
carries \((1,1,1,1)\) to \((1,1,1,-1)\) and back.
The last display of the source's proof already has this minus sign.
Both repairs have the algebraic checks displayed here.

\section{Equal-length frames and oriented quadratic brackets}
\label{c77:frames-and-rescaling}

We work over a commutative unital ring \(R\) in which \(2\) is
invertible. We use the polar form
\[
 \phi(v,w)=q(v+w)-q(v)-q(w).
\]
We compare the frame calculation and rescaling formulas in
Grothendieck's cote~77 by keeping the coefficient changes and the
determinant-line maps explicit. We write division by a unit for
multiplication by its inverse.

\subsection{The two frame conventions}

\begin{proposition}[Equal-length orthogonal frames]
\label{c77:prop-equal-norm-frames}
We use \(F=Rx\oplus Ry\) with
\[
 q(sx+ty)=u(s^2+t^2),\qquad u\in R^\times,
\]
and an ordered basis
\[
 x'=ax+by,\qquad y'=cx+dy,
 \qquad q(x')=q(y')=u'\in R^\times,
 \qquad \phi(x',y')=0.
\]
We obtain a unit \(n=a^2+b^2=u^{-1}u'\) and the unique unit
\[
 \lambda=(ad-bc)n^{-1},\qquad
 (c,d)=\lambda(-b,a),\qquad \lambda^2=1.
\]
We have the inverse basis formulas
\[
 x=\frac{a}{n}x'-\frac{\lambda b}{n}y',\qquad
 y=\frac{b}{n}x'+\frac{\lambda a}{n}y',
\]
and
\[
 x'\wedge y'=\lambda n\,x\wedge y,
 \qquad
 \frac{x'\wedge y'}{u'}=\frac{x\wedge y}{u}
 \quad\Longleftrightarrow\quad \lambda=1.
\]
Conversely, we obtain exactly these bases from the parameters
\(a,b\in R\), \(a^2+b^2\in R^\times\), and \(\lambda^2=1\)
by setting \((c,d)=\lambda(-b,a)\).
\end{proposition}
\sourcecredit{We credit Grothendieck's frame calculation and
normalized-area argument in cote~77, scans~96--97,
archive sheets~95--96 \citep{GrothCote77}. We retain the reading
uncertainty of the visibly retouched sign in the first equation on
scan~96. We prove both coefficient conventions through an
explicit involution below. }
\begin{proof}\leavevmode\phantomsection\label{c77:prop-equal-norm-frames:proof}
We calculate
\[
 \phi(sx+ty,rx+vy)=2u(sr+tv).
\]
The frame hypotheses give
\[
 n=u^{-1}u'\in R^\times,\qquad
 c^2+d^2=n,\qquad ac+bd=0.
\]
We also obtain \(\Delta=ad-bc\in R^\times\) by taking determinants
of the basis matrix and its inverse.

We use the exact coordinate isomorphism
\[
 D_{a,b}(r,s)=(ar-bs,br+as),
\]
whose inverse is
\[
 D_{a,b}^{-1}(c,d)
   =\left(\frac{ac+bd}{n},\frac{-bc+ad}{n}\right).
\]
We verify both inverse identities through
\[
 \begin{pmatrix}a&-b\\b&a\end{pmatrix}
 \begin{pmatrix}a&b\\-b&a\end{pmatrix}
 =
 \begin{pmatrix}a&b\\-b&a\end{pmatrix}
 \begin{pmatrix}a&-b\\b&a\end{pmatrix}
 =nI_2.
\]
We therefore obtain
\[
 (c,d)=\frac{ac+bd}{n}(a,b)
          +\frac{ad-bc}{n}(-b,a)
       =\lambda(-b,a),\qquad \lambda=\Delta n^{-1}.
\]
We obtain a unit \(\lambda\), and we calculate
\[
 n=c^2+d^2=\lambda^2n,
 \qquad \lambda^2=1.
\]
We prove uniqueness by applying the second coordinate of
\(D_{a,b}^{-1}\) to \((c,d)\).

We record the complete basis inverse:
\[
 M=\begin{pmatrix}a&-\lambda b\\b&\lambda a\end{pmatrix},
 \qquad
 M^{-1}=\frac1n
       \begin{pmatrix}a&b\\-\lambda b&\lambda a\end{pmatrix}.
\]
We multiply these two matrices in both orders and use
\(a^2+b^2=n\), \(\lambda^2=1\), obtaining the identity matrix.
We thereby obtain the stated inverse formulas and, for all \(s,t\in R\),
\[
 sx+ty=\frac{as+bt}{n}x'
             +\frac{\lambda(-bs+at)}{n}y'.
\]
We have used only the inverse of \(n\) and the specified unit scalars.

We prove the converse by substituting \(c=-\lambda b\),
\(d=\lambda a\). We obtain \(\lambda^{-1}=\lambda\),
\(\det M=\lambda n\in R^\times\), \(ac+bd=0\), and
\(c^2+d^2=n\). The displayed inverse proves that these parameters
produce a basis with precisely the required quadratic values.

We compute
\[
 x'\wedge y'=(ad-bc)x\wedge y=\lambda n\,x\wedge y,
 \qquad
 u'^{-1}x'\wedge y'=\lambda u^{-1}x\wedge y.
\]
We apply the inverse of the free-line isomorphism
\[
 R\longrightarrow\Lambda^2F,
 \qquad r\longmapsto r\,u^{-1}x\wedge y.
\]
We obtain the stated equivalence with \(\lambda=1\).

We finally give the exact change to the other written convention.
We set \(\widehat b=-b\), so that
\[
 x'=ax-\widehat b y,\qquad y'=cx+dy.
\]
The coefficient map
\[
 (a,b,c,d)\longmapsto(a,-b,c,d)
\]
is its own inverse. Under this map our formulas become
\[
 ac-\widehat b d=0,\qquad
 (c,d)=\lambda(\widehat b,a),\qquad
 ad+\widehat b c=\lambda(a^2+\widehat b^2).
\]
We retain the same normalized-area factor \(\lambda\). These equations
give the complete relation between the two possible first-frame signs
without requiring a decision about the retouched handwriting.
\end{proof}

\begin{proposition}[The quadratic-unit action]
\label{c77:prop-quadratic-unit-action}
We keep the quadratic module \(F\) of
Proposition~\ref{c77:prop-equal-norm-frames}. We put
\[
 S=R[i]=R[T]/(T^2+1),\qquad
 N(A+iB)=A^2+B^2.
\]
We let \(\mathcal T\) consist of those \(R\)-linear automorphisms
whose image of \((x,y)\) is an equal-length orthogonal frame whose
common quadratic value lies in \(R^\times\), with normalized area \(u^{-1}x\wedge y\).
We have the group isomorphism
\[
 S^\times\longrightarrow\mathcal T,\qquad
 \alpha=A+iB\longmapsto T_\alpha,
\]
\[
 T_\alpha(x)=Ax-By,\qquad T_\alpha(y)=Bx+Ay.
\]
We have
\[
 \alpha\in S^\times\quad\Longleftrightarrow\quad N(\alpha)\in R^\times,
 \qquad
 \alpha^{-1}=N(\alpha)^{-1}(A-iB),
\]
\[
 T_\alpha T_\beta=T_{\alpha\beta},\qquad
 T_\alpha^{-1}=T_{\alpha^{-1}},\qquad
 q(T_\alpha v)=N(\alpha)q(v).
\]
For \(Tx=ax+by\) in \(\mathcal T\), we obtain the inverse group map
\(T\mapsto a-ib\).
\end{proposition}
\sourcecredit{We credit Grothendieck's quadratic algebra, its norm-unit
condition, and its action on \(x+iy\), in cote~77, scans~92--95,
archive sheets~91--94, especially equations~(13), (17)--(20), and the
invariance computation following~(22) \citep{GrothCote77}. We give
the unit inverse, both group-map inverses, and the coefficient
transport explicitly.}
\begin{proof}\leavevmode\phantomsection\label{c77:prop-quadratic-unit-action:proof}
We specialize Proposition~\ref{c77:prop-quadratic-generators} to
\(b=0,c=1\). We identify its generator with \(i\) by the algebra
maps \(t\mapsto i\) and \(i\mapsto t\), both fixing \(R\).
The relation \(T^2+1=0\) makes both maps well-defined, and their
composites fix the generator and every scalar. The cited basis
property therefore gives the identity on every element. We obtain
unique coordinates \(A+iB\), the involution
\(\overline{A+iB}=A-iB\), and norm \(A^2+B^2\).

We keep the explicit unit inverse and the group comparison visible.
For \(\alpha=A+iB\), \(\beta=C+iD\), we compute
\[
 \alpha\beta=(AC-BD)+i(AD+BC),\qquad
 \alpha\overline\alpha=N(\alpha).
\]
The involution and commutativity give
\[
 N(\alpha\beta)=\alpha\beta\overline\alpha\overline\beta
                 =N(\alpha)N(\beta).
\]
For a unit \(\alpha\) with inverse \(\beta\), this equality gives
\(N(\alpha)N(\beta)=1\). Conversely, a unit norm gives the
explicit two-sided inverse \(N(\alpha)^{-1}\overline\alpha\).

We calculate on arbitrary coordinates
\[
 T_\alpha(sx+ty)=(As+Bt)x+(-Bs+At)y,
\]
and hence
\[
 q(T_\alpha(sx+ty))=(A^2+B^2)u(s^2+t^2).
\]
We obtain the required equal lengths, orthogonality, and exterior
product
\[
 T_\alpha x\wedge T_\alpha y=N(\alpha)x\wedge y.
\]
For \(\beta=C+iD\), we compute
\begin{align*}
 (T_\alpha T_\beta)(x)&=(AC-BD)x-(AD+BC)y,\\
 (T_\alpha T_\beta)(y)&=(AD+BC)x+(AC-BD)y.
\end{align*}
We obtain \(T_\alpha T_\beta=T_{\alpha\beta}\),
\(T_1=\operatorname{id}\), and
\(T_\alpha^{-1}=T_{\alpha^{-1}}\). In the image basis
\(x'=Ax-By\), \(y'=Bx+Ay\), we have exactly
\[
 x=\frac{Ax'+By'}{N(\alpha)},\qquad
 y=\frac{-Bx'+Ay'}{N(\alpha)}.
\]

We now use Proposition~\ref{c77:prop-equal-norm-frames}. For
\(T\in\mathcal T\) with \(Tx=ax+by\), \(Ty=cx+dy\), its
normalized-area condition gives \(c=-b\), \(d=a\).
We obtain \(T=T_{a-ib}\), and the norm criterion gives
\(a-ib\in S^\times\). Comparing the two basis coefficients proves
both inverse identities for the group maps. This also proves that
\(\mathcal T\) is closed under composition and inversion.

We explicitly transport the formulas to
\[
 P_{a,b}(x,y)=(ax+by,-bx+ay).
\]
The mutually inverse parameter maps are
\((a,b)\mapsto a-ib\) and \(A+iB\mapsto(A,-B)\). We obtain
\[
 P_{a,b}P_{r,s}=P_{ar-bs,as+br},\qquad
 P_{a,b}^{-1}=P_{a/n,-b/n},\qquad n=a^2+b^2.
\]
We have thus proved the signs in both conventions by exact maps and
their inverse formulas.
\end{proof}

\subsection{The oriented bracket and its determinant tensor}

\begin{proposition}[The oriented ternary bracket]
\label{c77:prop-oriented-ternary-bracket}
We use \(E=R^3\), its ordered basis \((e_1,e_2,e_3)\),
\(\omega=e_1\wedge e_2\wedge e_3\in\Lambda^3E\), and a symmetric
matrix \(G\) satisfying \(4\det G=-1\). We put
\[
 q(v)=v^{\mathsf t}Gv,\qquad\phi(v,w)=2v^{\mathsf t}Gw.
\]
We have a unique bracket determined by
\[
 \phi([x,y],z)\omega=2x\wedge y\wedge z.
\]
We obtain an alternating bilinear Lie bracket and the identity
\[
 q([x,y])=-4q(x)q(y)+\phi(x,y)^2.
\]
For the split form \(q(a,b,c)=a^2+bc\), we have the exact isomorphism
\[
 \Psi:R^3\longrightarrow\mathfrak{sl}_2(R),\qquad
 (a,b,c)\longmapsto\begin{pmatrix}a&b\\c&-a\end{pmatrix},
\]
with inverse \(X\mapsto(X_{11},X_{12},X_{21})\). Under this map we
have \(q(X)=-\det X\), \(\phi(X,Y)=\operatorname{tr}(XY)\), the
matrix commutator as bracket, and volume \(h\wedge e\wedge f\), where
\[
 h=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad
 e=\begin{pmatrix}0&1\\0&0\end{pmatrix},\quad
 f=\begin{pmatrix}0&0\\1&0\end{pmatrix}.
\]
\end{proposition}
\sourcecredit{We credit Grothendieck's trace-zero model and wedge
normalization in cote~77, scans~90--91, archive sheets~89--90,
equations~(3)--(9), and his polynomial bracket identity on physical
p.~94, archive sheet~93, equation~(21bis)
\citep{GrothCote77}. We prove the identity by an adjugate polynomial
valid for every ring specified above.}
\begin{proof}\leavevmode\phantomsection\label{c77:prop-oriented-ternary-bracket:proof}
We obtain
\[
 \det G=-\frac14\in R^\times,\qquad
 G^{-1}=-4\operatorname{adj}(G).
\]
For coordinate columns \(x,y\), we put
\[
 p_{12}=x_1y_2-x_2y_1,\quad
 p_{13}=x_1y_3-x_3y_1,\quad
 p_{23}=x_2y_3-x_3y_2,
\]
\[
 c(x,y)=(p_{23},-p_{13},p_{12})^{\mathsf t}.
\]
The determinant expansion gives
\[
 x\wedge y\wedge z=c(x,y)^{\mathsf t}z\,\omega.
\]
We use \(\flat_\phi:E\to E^\vee\),
\(v\mapsto\phi(v,-)\), whose coordinate matrix is \(2G\).
We give its exact inverse on a functional with coefficient column
\(\ell\) as \(\ell\mapsto\tfrac12G^{-1}\ell\). Applying this
inverse to the functional with column \(2c(x,y)\), we obtain
\[
 [x,y]=G^{-1}c(x,y).
\]
We verify both uniqueness and the wedge identity through
\[
 \phi([x,y],z)=2c(x,y)^{\mathsf t}z.
\]
The three minors give alternation and bilinearity.

We prove the required polynomial identity in coordinates. We write
\[
 G=\begin{pmatrix}r&s&t\\s&u&v\\t&v&w\end{pmatrix},\qquad
 \operatorname{adj}(G)=
 \begin{pmatrix}
 uw-v^2&tv-sw&sv-tu\\
 tv-sw&rw-t^2&st-rv\\
 sv-tu&st-rv&ru-s^2
 \end{pmatrix}.
\]
We expand and collect the unequal index pairs to obtain
\begin{align*}
 &(x^{\mathsf t}Gx)(y^{\mathsf t}Gy)-(x^{\mathsf t}Gy)^2\\
 &=(ru-s^2)p_{12}^2+(rw-t^2)p_{13}^2+(uw-v^2)p_{23}^2\\
 &\quad+2(rv-st)p_{12}p_{13}
       +2(sv-tu)p_{12}p_{23}
       +2(sw-tv)p_{13}p_{23}.
\end{align*}
We obtain each coefficient by expanding
\((\sum g_{ij}x_ix_j)(\sum g_{kl}y_ky_l)\) and subtracting
\((\sum g_{ij}x_iy_j)^2\): equal index pairs cancel, and the two
orders of each unequal pair produce the displayed minors and factors
of \(2\). We independently multiply
\(c(x,y)^{\mathsf t}\operatorname{adj}(G)c(x,y)\) with
\(c=(p_{23},-p_{13},p_{12})^{\mathsf t}\). We obtain the same six
terms. We have therefore proved the integer polynomial identity
\[
 c(x,y)^{\mathsf t}\operatorname{adj}(G)c(x,y)
       =q(x)q(y)-(x^{\mathsf t}Gy)^2.
\]
We evaluate this identity in \(R\) and use symmetry of \(G^{-1}\):
\begin{align*}
 q([x,y])
   &=c(x,y)^{\mathsf t}G^{-1}c(x,y)\\
   &=-4\bigl(q(x)q(y)-(x^{\mathsf t}Gy)^2\bigr)\\
   &=-4q(x)q(y)+\phi(x,y)^2.
\end{align*}
We have used no inverse of a quadratic value or vector coordinate.

We also prove the Jacobi identity directly. We put
\(H=G^{-1}=(h_{ij})\), which is symmetric. We have
\([e_2,e_3]=He_1\), \([e_3,e_1]=He_2\),
\([e_1,e_2]=He_3\), and hence
\[
 \sum_{\mathrm{cyc}}[e_1,[e_2,e_3]]
  =\sum_{i,j}h_{ji}[e_i,e_j]
  =\sum_{i<j}(h_{ji}-h_{ij})[e_i,e_j]=0.
\]
We extend from this basis triple by trilinearity and alternation of
the Jacobi expression.

We verify the split-model assertions explicitly. The trace-zero
equation gives \(X_{22}=-X_{11}\), proving both inverse identities
for \(\Psi\). We obtain
\[
 G_0=\begin{pmatrix}1&0&0\\0&0&1/2\\0&1/2&0\end{pmatrix},\qquad
 G_0^{-1}=\begin{pmatrix}1&0&0\\0&0&2\\0&2&0\end{pmatrix},
 \qquad 4\det G_0=-1.
\]
For \(X=\Psi(a,b,c)\), \(Y=\Psi(p,r,s)\), we calculate
\[
 X^2=(a^2+bc)I_2,\qquad
 -\det X=a^2+bc=\tfrac12\operatorname{tr}(X^2),
\]
\[
 \operatorname{tr}(XY)=2ap+bs+cr=\phi(X,Y),
\]
\[
 XY-YX=
 \begin{pmatrix}
 bs-cr&2(ar-bp)\\
 2(cp-as)&cr-bs
 \end{pmatrix}.
\]
We obtain exactly the coordinate vector
\[
 G_0^{-1}c((a,b,c),(p,r,s))
   =(bs-cr,2(ar-bp),2(cp-as))^{\mathsf t}.
\]
Thus \(\Psi\) and its displayed inverse transport the brackets in
both directions. The mutually inverse exterior maps
\(\Lambda^3\Psi\) and \(\Lambda^3\Psi^{-1}\) carry \(\omega\)
to \(h\wedge e\wedge f\) and back. We check the normalization:
\[
 [h,e]=2e,\qquad[h,f]=-2f,\qquad[e,f]=h,
\]
\[
 \phi([h,e],f)=\phi([e,f],h)=\phi([f,h],e)=2.
\]
For every third coordinate vector the same formulas give twice its
determinant with the first two vectors, proving the full wedge
identity. We also obtain directly
\begin{align*}
 q([X,Y])
  &=(bs-cr)^2+4(ar-bp)(cp-as)\\
  &=-4(a^2+bc)(p^2+rs)+(2ap+bs+cr)^2,
\end{align*}
which confirms the split-model signs and factors.
\end{proof}

\begin{proposition}[Exact rescaling and determinant-line transport]
\label{c77:prop-exact-rescaling}
We use the data of Proposition~\ref{c77:prop-oriented-ternary-bracket}
and put \(L=\Lambda^3E\). We define
\(\omega^\vee\in L^\vee\) by \(\omega^\vee(\omega)=1\), and define
the intrinsic discriminant tensor by
\[
 \boldsymbol\delta(q)(v_1\wedge v_2\wedge v_3,
                      w_1\wedge w_2\wedge w_3)
       =4\det\bigl(\tfrac12\phi(v_i,w_j)\bigr).
\]
We regard this tensor as an element of \((L^\vee)^{\otimes2}\).
For a generator \(\nu\) of \(L\), we put
\[
 \delta_\nu(q)=\boldsymbol\delta(q)(\nu,\nu),\qquad
 j_\nu(\theta)=\theta(\nu)\nu,
 \qquad J_\nu=j_\nu\otimes j_\nu.
\]
For \(\lambda,\mu\in R^\times\), we set
\[
 q_\lambda=\lambda q,\qquad \phi_\lambda=\lambda\phi,
 \qquad\omega_\mu=\mu\omega,
\]
and define the rescaled bracket by the same wedge identity. We obtain
\[
 [x,y]_{\lambda,\mu}=(\lambda\mu)^{-1}[x,y],
\]
\[
 q_\lambda([x,y]_{\lambda,\mu})
  =-4\lambda^{-3}\mu^{-2}
       \left(q_\lambda(x)q_\lambda(y)
                    -\frac{\phi_\lambda(x,y)^2}{4}\right).
\]
We have the intrinsic and scalar-coordinate laws
\[
 \boldsymbol\delta(q_\lambda)
  =-\lambda^3(\omega^\vee)^{\otimes2}
  =-\lambda^3\mu^2(\omega_\mu^\vee)^{\otimes2},
\]
\[
 \delta_\omega(q_\lambda)=-\lambda^3,
 \qquad\delta_{\omega_\mu}(q_\lambda)=-\lambda^3\mu^2.
\]
We have the exact fixed-volume and moving-volume transports
\[
 J_\omega\boldsymbol\delta(q_\lambda)
   =-\lambda^3\omega^{\otimes2}
   =-\lambda^3\mu^{-2}\omega_\mu^{\otimes2},
\]
\[
 J_{\omega_\mu}=\mu^4J_\omega,
 \qquad
 J_{\omega_\mu}\boldsymbol\delta(q_\lambda)
   =-\lambda^3\mu^2\omega_\mu^{\otimes2}.
\]
\end{proposition}
\sourcecredit{We credit Grothendieck's wedge normalization in cote~77,
scans~90--91, archive sheets~89--90, and the rescaling calculation
on scan~101, archive sheet~100 \citep{GrothCote77}. The
tensor exponent in the determinant notation at scan~90 is uncertain.
We specify the intrinsic tensor and both volume-dependent transports
explicitly. We interpret the displayed primal-square expression on
scan~101 through the fixed map \(J_\omega\) proved here.}
\begin{proof}\leavevmode\phantomsection\label{c77:prop-exact-rescaling:proof}
We substitute the scalar definitions into the wedge equation:
\[
 \phi_\lambda([x,y]_{\lambda,\mu},z)\omega_\mu
  =\lambda\mu\,\phi([x,y]_{\lambda,\mu},z)\omega.
\]
The exact inverse of \(\flat_\phi\) from the preceding proof gives
the unique bracket \((\lambda\mu)^{-1}[x,y]\). We verify it by
substitution. We recover the original quadratic and polar forms by
multiplication by \(\lambda^{-1}\), the original volume by
\(\mu^{-1}\), and the original bracket by \(\lambda\mu\).
These operations are inverse in both orders.
We calculate
\begin{align*}
 q_\lambda([x,y]_{\lambda,\mu})
  &=\lambda^{-1}\mu^{-2}q([x,y])\\
  &=-4\lambda^{-1}\mu^{-2}
       \left(q(x)q(y)-\frac{\phi(x,y)^2}{4}\right)\\
  &=-4\lambda^{-3}\mu^{-2}
       \left(q_\lambda(x)q_\lambda(y)
                      -\frac{\phi_\lambda(x,y)^2}{4}\right).
\end{align*}

We next give all determinant-line maps and their inverses. For any
generator \(\nu\) of \(L\), we define \(\nu^\vee\) by
\(\nu^\vee(\nu)=1\). We have exact inverse coefficient maps
\[
 R\longleftrightarrow L,
 \qquad r\longmapsto r\nu,\quad
 \ell\longmapsto\nu^\vee(\ell),
\]
\[
 R\longleftrightarrow L^\vee,
 \qquad r\longmapsto r\nu^\vee,\quad
 \theta\longmapsto\theta(\nu).
\]
We also use the exterior-dual map
\[
 \chi:\Lambda^3(E^\vee)\longrightarrow L^\vee,
\]
\[
 \chi(\ell_1\wedge\ell_2\wedge\ell_3)
       (v_1\wedge v_2\wedge v_3)=\det(\ell_i(v_j)).
\]
For the dual basis \((e^1,e^2,e^3)\), its inverse is
\[
 \chi^{-1}(\theta)=\theta(\omega)e^1\wedge e^2\wedge e^3.
\]
We verify both compositions by evaluating on the basis generator.

The determinant defining \(\boldsymbol\delta(q)\) is alternating
and multilinear in each triple. We therefore obtain a bilinear map
\(L\times L\to R\). We identify such maps with
\((L^\vee)^{\otimes2}\) through
\[
 \theta\otimes\eta\longmapsto
       ((\ell,m)\longmapsto\theta(\ell)\eta(m)).
\]
For a bilinear map \(H\), the inverse sends it to
\(H(\nu,\nu)(\nu^\vee)^{\otimes2}\). We check the two compositions
by writing \(\ell=r\nu\), \(m=s\nu\).
We obtain the exact evaluation isomorphism
\[
 \mathcal E_\nu:(L^\vee)^{\otimes2}\longrightarrow R,
 \qquad D\longmapsto D(\nu,\nu),
\]
\[
 \mathcal E_\nu^{-1}(r)=r(\nu^\vee)^{\otimes2}.
\]
We calculate
\[
 \delta_\omega(q)=4\det G=-1,
 \qquad\boldsymbol\delta(q)=-(\omega^\vee)^{\otimes2}.
\]
Scaling the bilinear form by \(\lambda\) scales its three-by-three
determinant by \(\lambda^3\). We also obtain
\[
 \omega_\mu^\vee=\mu^{-1}\omega^\vee,
 \qquad\omega^\vee=\mu\omega_\mu^\vee.
\]
We thereby prove the two displayed intrinsic tensor expressions and
both scalar-coordinate laws. We can check the latter scalar by the
basis \((\mu e_1,e_2,e_3)\), whose volume is \(\omega_\mu\).
Its change-of-basis matrix and inverse are
\(P=\operatorname{diag}(\mu,1,1)\) and
\(P^{-1}=\operatorname{diag}(\mu^{-1},1,1)\). Its Gram matrix is
\(P^{\mathsf t}(\lambda G)P\), and we obtain
\[
 4\det\bigl(P^{\mathsf t}(\lambda G)P\bigr)
     =-\lambda^3\mu^2.
\]

We give the precise inverse of the transport in the assertion:
\[
 j_\nu:L^\vee\longrightarrow L,
 \quad\theta\longmapsto\theta(\nu)\nu,
\]
\[
 j_\nu^{-1}:L\longrightarrow L^\vee,
 \quad\ell\longmapsto\nu^\vee(\ell)\nu^\vee.
\]
The coefficient maps above prove both inverse identities. We obtain
\(J_\nu^{-1}=j_\nu^{-1}\otimes j_\nu^{-1}\).
For primal-square coefficient extraction we use
\[
 \mathcal P_\nu:L^{\otimes2}\longrightarrow R,
 \quad\ell\otimes m\longmapsto\nu^\vee(\ell)\nu^\vee(m),
\]
\[
 \mathcal P_\nu^{-1}(r)=r\nu^{\otimes2}.
\]
We consequently have the exact identity
\(J_\nu=\mathcal P_\nu^{-1}\mathcal E_\nu\).
Applying \(J_\omega\) to the intrinsic tensor gives
\[
 J_\omega\boldsymbol\delta(q_\lambda)
     =-\lambda^3\omega^{\otimes2}
     =-\lambda^3\mu^{-2}\omega_\mu^{\otimes2}.
\]
We compute directly on every \(\theta\in L^\vee\):
\[
 j_{\omega_\mu}(\theta)
  =\theta(\mu\omega)\mu\omega
  =\mu^2j_\omega(\theta).
\]
Tensoring gives \(J_{\omega_\mu}=\mu^4J_\omega\), and we obtain
the stated moving-volume expression. We have thus exhibited the map
from the intrinsic dual tensor to each primal expression, its inverse,
and the exact factor relating the two transports.
\end{proof}

\begin{corollary}[The power-of-two normalization]
\label{c77:cor-power-two-scaling}
We work over \(\mathbb Z[1/2]\) and set
\(\lambda=-2^\alpha\), \(\mu=2^\beta\), with
\(\alpha,\beta\in\mathbb Z\). We obtain
\[
 -4\lambda^{-3}\mu^{-2}=2^{2-3\alpha-2\beta}.
\]
The coefficient equals \(1\) exactly for
\[
 3\alpha+2\beta=2,
 \qquad
 (\alpha,\beta)=(2t,1-3t),\quad t\in\mathbb Z.
\]
For \((\lambda,\mu)=(-1,2)\), we write primes and obtain
\[
 q'=-q,\qquad\phi'=-\phi,\qquad\omega'=2\omega,
 \qquad[x,y]'=-\tfrac12[x,y],
\]
\[
 q'([x,y]')=q'(x)q'(y)-\tfrac14\phi'(x,y)^2.
\]
We have the separately typed determinant expressions
\[
 \boldsymbol\delta(q')=4(\omega'^\vee)^{\otimes2},\qquad
 J_\omega\boldsymbol\delta(q')=\tfrac14\omega'^{\otimes2},
\]
\[
 J_{\omega'}\boldsymbol\delta(q')=4\omega'^{\otimes2}.
\]
For the choice \((\lambda,\mu)=(-1,\tfrac12)\), we instead obtain
bracket factor \(-2\) and quadratic coefficient \(16\).
\end{corollary}
\sourcecredit{We credit Grothendieck's normalization problem in cote~77,
scan~101, archive sheet~100 \citep{GrothCote77}. That page has the target \(\lambda^{-3}\mu^{-2}=-1/4\), followed by
\(-2^{-(3\alpha+2\beta)}=-2^2\), the equation
\(3\alpha+2\beta=-2\), and the choice \(\mu=1/2\).
We give the determinant expressions
through the exact maps of Proposition~\ref{c77:prop-exact-rescaling}.}
\begin{proof}\leavevmode\phantomsection\label{c77:cor-power-two-scaling:proof}
We substitute the two powers into the coefficient:
\[
 -4(-2^\alpha)^{-3}(2^\beta)^{-2}
       =2^{2-3\alpha-2\beta}.
\]
We use the injective realization of \(\mathbb Z[1/2]\) in
\(\mathbb Q\), sending the localization class of \((a,2^k)\) to
\(a/2^k\), with inverse on its image given by that same localization
class. For an integer \(m>0\), we have \(2^m\geq2\).
For \(m<0\), multiplying \(2^m=1\) by \(2^{-m}\) would give the
excluded positive-power equality. We conclude that \(2^m=1\) holds
exactly for \(m=0\). We therefore obtain precisely
\(3\alpha+2\beta=2\).

We reduce this equation modulo \(2\) and obtain an even \(\alpha\).
We write \(\alpha=2t\) and obtain \(\beta=1-3t\).
The parameter map \(t\mapsto(2t,1-3t)\) has inverse
\((\alpha,\beta)\mapsto\alpha/2\) on this solution set.
Substitution proves both inverse identities.

For \((\lambda,\mu)=(-1,2)\), we calculate
\[
 (\lambda\mu)^{-1}=-\tfrac12,\qquad
 -4\lambda^{-3}\mu^{-2}=1.
\]
Proposition~\ref{c77:prop-exact-rescaling} gives every asserted bracket
and quadratic formula. Its intrinsic tensor law gives
\[
 \boldsymbol\delta(q')=(\omega^\vee)^{\otimes2}
                         =4(\omega'^\vee)^{\otimes2}.
\]
Its two transport laws give
\[
 J_\omega\boldsymbol\delta(q')=\omega^{\otimes2}
                              =\tfrac14\omega'^{\otimes2},
\]
\[
 J_{\omega'}\boldsymbol\delta(q')=4\omega'^{\otimes2},
 \qquad J_{\omega'}=16J_\omega.
\]
We have thus located the coefficient \(1/4\) in the image under the
fixed original-volume map.

We evaluate the older choice directly. We write
\(q_o=-q\), \(\phi_o=-\phi\), and \(\omega_o=\omega/2\).
We obtain
\[
 [x,y]_o=-2[x,y],\qquad
 -4(-1)^{-3}(1/2)^{-2}=16,
\]
\[
 q_o([x,y]_o)
    =16\left(q_o(x)q_o(y)-\frac{\phi_o(x,y)^2}{4}\right).
\]
For completeness we evaluate its determinant expressions as well:
\[
 \boldsymbol\delta(q_o)=\tfrac14(\omega_o^\vee)^{\otimes2},
 \qquad J_\omega\boldsymbol\delta(q_o)=4\omega_o^{\otimes2},
\]
\[
 J_{\omega_o}\boldsymbol\delta(q_o)=\tfrac14\omega_o^{\otimes2}.
\]
We verify the coefficient directly on the split-model pair \((e,f)\).
We have \(q(e)=q(f)=0\), \(\phi(e,f)=1\), and \([e,f]=h\).
The old scaling gives
\[
 q_o([e,f]_o)=q_o(-2h)=-4,
 \qquad q_o(e)q_o(f)-\tfrac14\phi_o(e,f)^2=-\tfrac14.
\]
We obtain their ratio \(16\); their difference for coefficient \(1\)
is \(-15/4\ne0\) in \(\mathbb Z[1/2]\). This evaluates the old
choice and proves the claimed coefficient with an explicit pair.
\end{proof}

\clearpage

\makeatletter
\addtocontents{toc}{\protect\begingroup\protect\renewcommand{\protect\@pnumwidth}{3em}}
\makeatother
\chapter{Isotropic flags and orthogonal stabilizers}
\addtocontents{toc}{\protect\endgroup}
\makeatletter
\addtocontents{toc}{\protect\renewcommand{\protect\l@subsection}{\protect\@dottedtocline{2}{3.8em}{4.2em}}\protect\renewcommand{\protect\@pnumwidth}{3em}\protect\renewcommand{\protect\@tocrmarg}{4em}}
\makeatother
\label{ch:isotropic-flags-stabilizers}

We determine the stabilizer of an isotropic flag by matrices over an
arbitrary commutative ring. The matrix entries give an affine-space
description of its kernel, its group law, and an explicit map to a chart
of the isotropic flag scheme. We then calculate the dimensions of the
ordinary geometric fibers and the rank of the residual quadratic bundle.
The latter calculation supplies the missing unit in the odd-rank formula
on cote~77, scan~155, archive sheet~154.

\sourcecredit{Grothendieck gives the isotropic-filtration construction,
the successive quotient actions, and the affine-base description on
cote~77, scans~149--153, archive sheets~148--152; his dimension
calculation continues on scan~154, and the odd-rank determinant
and residual-line argument occupies scans~154--156
\citep{GrothCote77}. We give complete coordinate maps for those
constructions. For the half-discriminant and the
known special orthogonal smoothness theorem we use the exact statements
of Conrad cited below \citep{Conrad2014Reductive}.}

\section{The coefficient map and the full stabilizer}
\label{c20:split-stabilizer}

Let \(R\) be a commutative unital ring. Put
\[
 F=R^d,\qquad Q=R^\rho,\qquad
 E=F\oplus Q\oplus F^\vee,
 \qquad q(x,z,y)=x^{\mathsf T}y+q_Q(z).
\]
Here \(q_Q\) is a quadratic polynomial, with polar form
\[
 b_Q(z,z')=q_Q(z+z')-q_Q(z)-q_Q(z')
          =z^{\mathsf T}Jz'.
\]
We fix the displayed bases and the coefficient line. All equations of
quadratic forms below are polynomial identities, and therefore hold
after every base change. We impose no invertibility assumption on
\(2\) or on \(J\) in this section.

\begin{lemma}[Quadratic coefficient coordinates]
\label{c20:quadratic-coefficients}
For \(T\in\operatorname{Mat}_{\rho\times d}(R)\), with columns
\(T_i\), define the upper triangular matrix \(Q_T\) by
\[
 (Q_T)_{ii}=q_Q(T_i),\qquad
 (Q_T)_{ij}=b_Q(T_i,T_j)\quad(i<j),\qquad
 (Q_T)_{ij}=0\quad(i>j).
\]
Then
\[
 y^{\mathsf T}Q_Ty=q_Q(Ty),\qquad
 Q_T+Q_T^{\mathsf T}=T^{\mathsf T}JT.
\]
Let \(\operatorname{Alt}_d\) denote matrices \(H\) satisfying
\(H_{ii}=0\) and \(H_{ij}+H_{ji}=0\). The polynomial maps
\[
 \begin{split}
 \{(T,C):y^{\mathsf T}Cy+q_Q(Ty)=0\}
   &\longrightarrow\operatorname{Mat}_{\rho\times d}
                         \times\operatorname{Alt}_d,\\
 (T,C)&\longmapsto(T,C+Q_T),
 \end{split}
\]
and
\[
 (T,H)\longmapsto(T,H-Q_T)
\]
are mutually inverse morphisms of \(R\)-schemes.
\end{lemma}

\sourcecredit{This is the explicit coordinate change for the quadratic
zero locus in Grothendieck's Corollary~6, cote~77, scan~153,
archive sheet~152 \citep{GrothCote77}.}

\sourcecredit{For \(d>0\), Deligne describes isotropic complements in
\cite[Expos\'e XII, \S1.4 and \S1.6, pp.~65--67]{Deligne1973Quadriques}.
Choosing one identifies them with the space of alternating forms.
For \(d=0\) the sole complement is zero. Over the universal base put
\[
 V=F\oplus F^\vee,\qquad
 q'(x,y)=x^{\mathsf T}y+q_Q(Ty).
\]
Its polar matrix and inverse are
\[
 \begin{pmatrix}0&I\\I&T^{\mathsf T}JT\end{pmatrix},\qquad
 \begin{pmatrix}-T^{\mathsf T}JT&I\\I&0\end{pmatrix}.
\]
Thus it satisfies the source's nonsingularity hypothesis. Take
\(W=F\), \(W'_1=F^\vee\), and \(u_C(y)=Cy\).
Deligne's form \(B(x,y)=\Phi(x,u_C(y))\) is
\(x^{\mathsf T}Cy\), and his isotropy equation is precisely
\(y^{\mathsf T}Cy=-q_Q(Ty)\). The chosen isotropic complement
\(u_0(y)=-Q_Ty\) changes the coefficient to
\(H=C+Q_T\); its inverse is \(C=H-Q_T\).
Reading matrix entries gives the inverse to \(C\mapsto u_C\),
so these substitutions identify the entire affine parametrization.
The explicit coefficient section in the lemma realizes this human
statement in the coordinates used here.}

\sourcecredit{Knus states the triangular coefficient matrix and its
quotient by alternating matrices in \cite[Chapter~1, pp.~2--3]{Knus1988CampinasC5},
over fields. His triangular matrix \(\alpha\) for \(q_Q\circ T\)
is \(Q_T\). In his relation \(\rho=\rho'+\gamma\), with
\(\gamma\) alternating, put \(\rho'=\alpha\). Then
\(\rho=-C\), \(\gamma=-H\), with inverse \(C=-\rho\),
\(H=-\gamma\). The coefficient proof below
extends this construction to
arbitrary rings and proves the displayed scheme morphisms.}

\begin{proof}\leavevmode\phantomsection\label{c20:quadratic-coefficients:proof}
Expanding the quadratic polynomial gives
\[
 q_Q\Bigl(\sum_i y_iT_i\Bigr)
 =\sum_i y_i^2q_Q(T_i)+\sum_{i<j}y_iy_jb_Q(T_i,T_j).
\]
This proves the first identity. The diagonal entries of the second
identity are \(2q_Q(T_i)=b_Q(T_i,T_i)\), and its off-diagonal entries
are the corresponding polar pairings. Comparing the coefficients of
\(y^{\mathsf T}Hy\) shows that it vanishes precisely when \(H\)
has zero diagonal and opposite transposed off-diagonal entries.
Thus \(H=C+Q_T\) converts the stated equation into
\(H\in\operatorname{Alt}_d\). Adding and subtracting \(Q_T\)
give both identity composites. The formulas use only ring operations,
so they commute with every change of coefficient ring.
\end{proof}

\begin{theorem}[All-ring stabilizer and group operations]
\label{c20:stabilizer-factorization}
The stabilizer \(P_F\) of \(F\) in \(\mathrm O(q)\) has the unique
factorization
\[
 g=L(A,D)u(T,H),
\]
where
\[
 L(A,D)=\begin{pmatrix}A&0&0\\0&D&0\\0&0&A^{-\mathsf T}\end{pmatrix},
 \qquad
 u(T,H)=\begin{pmatrix}
 I&-T^{\mathsf T}J&H-Q_T\\
 0&I&T\\0&0&I
 \end{pmatrix},
\]
\[
 A\in\operatorname{GL}_d,\quad D\in\mathrm O(q_Q),\quad
 T\in\operatorname{Mat}_{\rho\times d},\quad
 H\in\operatorname{Alt}_d.
\]
These are scheme coordinates over \(R\). In the subgroup with
\(A=D=I\), set
\[
 c(T,T')=Q_{T+T'}-Q_T-Q_{T'}-T^{\mathsf T}JT'.
\]
Then
\begin{align*}
 u(T,H)u(T',H')
   &=u(T+T',H+H'+c(T,T')),\\
 u(T,H)^{-1}
   &=u(-T,-H+Q_T-Q_T^{\mathsf T}),\\
 [u(T,H),u(T',H')]
   &=u(0,T'^{\mathsf T}JT-T^{\mathsf T}JT').
\end{align*}
Conjugation by \(L(A,D)\) sends \((T,H)\) to
\[
 \theta_{A,D}(T,H)=
 \bigl(DTA^{\mathsf T},
 AHA^{\mathsf T}+Q_{DTA^{\mathsf T}}-AQ_TA^{\mathsf T}\bigr).
\]
Writing \(l=L(A,D)\) and \(u=u(T,H)\), the full multiplication
and inverse, in the chosen factor order, are
\[
 (l,u)(l',u')=(ll',\theta_{l'^{-1}}(u)u'),\qquad
 (l,u)^{-1}=(l^{-1},\theta_l(u^{-1})).
\]
\end{theorem}

\sourcecredit{We make explicit the stabilizer and quotient actions of
cote~77, scans~150--153 \citep{GrothCote77}.}

\sourcecredit{The maximal hyperbolic case over arbitrary rings is
also explicit in Bhargava, Kane, Lenstra, Poonen and Rains,
\cite[proof of Lemma~4.3, p.~15 of the author version]{BKLP_Rains2015C5}.
Their \(W,W'\) are our \(F,F^\vee\) when \(\rho=0\).
The kernel map \(\beta:W'\to W\) is our \(H\), with matrix
\(\left(\begin{smallmatrix}I&H\\0&I\end{smallmatrix}\right)\);
reading the upper-right block is its inverse. For a full stabilizer
matrix \(\left(\begin{smallmatrix}A&C\\0&A^{-\mathsf T}\end{smallmatrix}\right)\),
the comparison is \(H=A^{-1}C\), with inverse \(C=AH\).
This gives the exact common case; the formulas below retain the
residual quadratic summand and its additional mixed coordinates.}

\begin{proof}\leavevmode\phantomsection\label{c20:stabilizer-factorization:proof}
For \(u=u(T,H)\), expansion gives
\[
 \begin{split}
 q(u(x,z,y))
 &=x^{\mathsf T}y-z^{\mathsf T}JTy
   +y^{\mathsf T}(H-Q_T)^{\mathsf T}y\\
 &\hspace{1em}+q_Q(z)+q_Q(Ty)+z^{\mathsf T}JTy
 =q(x,z,y).
 \end{split}
\]
The coefficient lemma gives the cancellation. The matrix is upper
block unitriangular and hence invertible. Direct substitution also
gives \(q\circ L(A,D)=q\).

Conversely, an isometry preserving \(F\) preserves
\(F^\perp=F\oplus Q\). The pairing between \(F\) and
\(E/F^\perp\) forces the lower right block, so it has the form
\[
 g=\begin{pmatrix}A&B&C\\0&D&T_a\\0&0&A^{-\mathsf T}\end{pmatrix}.
\]
All three diagonal blocks are invertible. The terms supported on
\(Q\), and then the mixed terms in \(z,y\), give
\[
 D\in\mathrm O(q_Q),\qquad B=-AT_a^{\mathsf T}JD.
\]
Define
\[
 T=D^{-1}T_a,\qquad H=A^{-1}C+Q_T.
\]
Since \(D^{\mathsf T}JD=J\), we have
\(T_a^{\mathsf T}JD=T^{\mathsf T}J\). The remaining quadratic
terms say \(y^{\mathsf T}Hy=0\), and hence \(H\) is alternating.
These formulas reconstruct \(g=L(A,D)u(T,H)\). Reading the blocks
and applying the two displayed extraction formulas is inverse to
multiplication. Both maps are regular on the indicated general linear
groups and are natural in every \(R\)-algebra.

Matrix multiplication gives the stated upper unipotent law. To check
its target, the diagonal of \(c(T,T')\) is zero, while its
\((i,j)\)-entry for \(i<j\) is \(b_Q(T'_i,T_j)\); the
\((j,i)\)-entry is its negative. Substitution of \(-T\) in the
product gives the inverse. The product in the two orders differs by
the central term
\(T'^{\mathsf T}JT-T^{\mathsf T}JT'\), giving the commutator.
Conjugating the three blocks gives \(\theta_{A,D}\). Its correction
is alternating because its quadratic polynomial is
\[
 q_Q(DTA^{\mathsf T}y)-q_Q(TA^{\mathsf T}y)=0.
\]
Finally, \(lu\,l'u'=ll'(l'^{-1}ul')u'\) and
\((lu)^{-1}=l^{-1}(lu^{-1}l^{-1})\), proving the full group formulas.
\end{proof}

For \(\rho=0\) over a field, Conrad gives the stabilizer
matrices (writing \(S\) for his \(T\))
\[
 \begin{pmatrix}M&MS\\0&M^{-\mathsf T}\end{pmatrix},
 \qquad \ell^{\mathsf T}S\ell=0,
\]
in the proof of Corollary~3.4, p.~9 of
\citep{ConradStandardParabolicsC5}. The exact coordinate map to our
formula is \((M,S)\mapsto(A=M,H=S)\), with inverse
\((A,H)\mapsto(M=A,S=H)\); equivalently an extracted upper right
block \(C\) gives \(S=A^{-1}C\), with inverse \(C=AS\).
His Lemma~3.6, p.~10, uses the same inverse-dual lift
\(A\mapsto\operatorname{diag}(A,I,A^{-\mathsf T})\). These
primary formulas supply the indicated maximal hyperbolic and diagonal
lift cases. The preceding all-ring proof gives the full residual
blocks and their quadratic correction.

\section{The flag kernel and its geometric chart}
\label{c20:flag-kernel-section}

Fix positive integers \(d_1,\ldots,d_s\) with
\(\sum_i d_i=d\). Decompose \(F=\bigoplus_iR^{d_i}\), and let
\(D=(F_1\subset\cdots\subset F_s=F)\) be the successive sums
of these blocks. The empty flag, with \(d=0\), is allowed as well.

\begin{proposition}[The complete kernel of the quotient actions]
\label{c20:flag-kernel}
The stabilizer \(P_D\) has a split surjective homomorphism
\[
 \pi:P_D\longrightarrow
 M_D:=\prod_{i=1}^s\operatorname{GL}_{d_i}\times\mathrm O(q_Q).
\]
In the preceding factorization, \(A\) is upper block triangular and
\(\pi(g)=((A_{ii})_i,D)\). The section \(s_D\) uses the block
diagonal matrix \(A\) in \(L(A,D)\). The kernel \(U_D\) has
the independent coordinates
\[
 A\text{ upper block unitriangular},\qquad
 T\in\operatorname{Mat}_{\rho\times d},\qquad
 H\in\operatorname{Alt}_d.
\]
Consequently its underlying scheme is affine space of dimension
\[
 \begin{split}
 u_D&=\sum_{i<j}d_id_j+d\rho+\frac{d(d-1)}2\\
    &=d^2+d\rho-\sum_i\frac{d_i(d_i+1)}2.
 \end{split}
\]
It is smooth with geometrically connected fibers. In every geometric
fiber it embeds, after the specified basis permutation, in the group
of upper unitriangular matrices. The product maps
\[
 U_D\times M_D\longrightarrow P_D,\quad(u,m)\longmapsto u s_D(m),
\]
and
\[
 g\longmapsto\bigl(g s_D(\pi(g))^{-1},\pi(g)\bigr)
\]
are inverse scheme isomorphisms.
\end{proposition}

\sourcecredit{The quotient factors and affine-base kernel description
are Grothendieck's Corollaries~4--6 and dimension calculation on cote~77,
scans~151--153 \citep{GrothCote77}. }

\begin{proof}\leavevmode\phantomsection\label{c20:flag-kernel:proof}
The matrix \(g\) preserves \(D\) precisely when its action \(A\)
on \(F\) preserves each initial block sum. Thus \(A\) is upper
block triangular. The diagonal-block projection is multiplicative,
and the action on \(F^\perp/F=Q\) is \(D\). The displayed
section is a homomorphic right inverse. The kernel of \(\pi\) imposes
exactly \(A_{ii}=I\) and \(D=I\), leaving the listed free entries.
For \(A=I+N\), we have \(N^s=0\) and
\(A^{-1}=\sum_{j=0}^{s-1}(-N)^j\). Thus the factorization and its
inverse are polynomial on the kernel. Counting the free entries gives
the first formula for \(u_D\). The identities
\[
 d^2=\sum_i d_i^2+2\sum_{i<j}d_id_j,
 \qquad d=\sum_i d_i
\]
give the second. These halves are integer rank expressions.

Order the basis by the blocks of \(F\), then the basis of \(Q\),
then the individual dual coordinates in reverse order. Conjugation by
this permutation sends the matrix of every element of \(U_D\) to an
upper unitriangular matrix: \(A\) becomes upper unitriangular and
\(A^{-\mathsf T}\) becomes upper unitriangular in the reversed
dual order. This is a faithful matrix representation with the inverse
basis permutation specified. Smoothness and geometric connectedness
follow from the affine-space coordinates. Multiplying the two stated
product maps in either order gives the identity, because
\(\pi(s_D(m))=m\).
\end{proof}

\begin{theorem}[An isotropic flag chart and its kernel coordinates]
\label{c20:flag-chart}
Consider the open chart of flags whose largest member projects
isomorphically to \(F\), and whose projected internal flag belongs
to the lower block unitriangular chart of the flag scheme of \(F\).
It has unique coordinates
\[
 L\text{ lower block unitriangular},\qquad
 Z\in\operatorname{Mat}_{\rho\times d},\qquad
 K\in\operatorname{Alt}_d.
\]
Its successive members are the images, for \(x\in F_i\), of
\[
 x\longmapsto\bigl(Lx,ZLx,(K-Q_Z)Lx\bigr).
\]
This chart is affine space of dimension \(u_D\). Let
\(w(x,z,y)=(y,z,x)\). The action of \(wU_Dw\) on the standard
flag identifies \(U_D\) with this chart by the explicit maps
\[
 L=A^{-\mathsf T},\qquad Z=TA^{\mathsf T},\qquad
 K=A(H-Q_T)A^{\mathsf T}+Q_Z,
\]
with inverse
\[
 A=L^{-\mathsf T},\qquad T=ZL,\qquad
 H=L^{\mathsf T}(K-Q_Z)L+Q_{ZL}.
\]
\end{theorem}

\sourcecredit{We give the chart behind the isotropic-flag dimensions
on cote~77, scans~153--154 \citep{GrothCote77}. }

\sourcecredit{Bhargava, Kane, Lenstra, Poonen and Rains give the
alternating-graph criterion over every ring in
\cite[Lemma~4.1(a)--(b), p.~14 of the author version]{BKLP_Rains2015C5}.
For a single maximal isotropic subspace and \(\rho=0\), our
chart has \(L=I\), no \(Z\)-coordinate, and graph
\(x\mapsto(x,Kx)\). Their map \(\varphi:X\to X'\) is
therefore \(x\mapsto Kx\), under \(X=F\), \(X'=F^\vee\).
Its inverse comparison reads the matrix \(K\) from \(\varphi\).
The two coefficient maps compose to the identity, and the same polar
evaluation \(x^{\mathsf T}Kx\) tests isotropy. The theorem just stated
includes internal flags and a residual quadratic summand.}

\begin{proof}\leavevmode\phantomsection\label{c20:flag-chart:proof}
The inverse of the projection of the largest member to \(F\) writes
it uniquely as the graph
\(x\mapsto(x,Zx,Yx)\). Its isotropy equation is
\(x^{\mathsf T}Yx+q_Q(Zx)=0\), so the coefficient lemma gives
exactly \(Y=K-Q_Z\). In the projected internal flag, projection
of its \(i\)-th member to the first \(d_1+\cdots+d_i\)
coordinates is invertible. Successively choose its new block columns
with identity diagonal block and zero blocks above it, eliminating
the earlier columns. This recovers a unique lower block
unitriangular \(L\). Conversely those columns recover the original
successive submodules. Block elimination uses the inverses of exactly
the minors defining this open chart, so the extraction is a regular
map on that chart. Its independent entries number
\(\sum_{i<j}d_id_j\). Together with \(Z,K\), this proves the
affine-space assertion and gives both inverse chart maps.

The isometry \(w\) interchanges the first and third summands. For
\(g=L(A,I)u(T,H)\), the first block columns of \(wgw\) are
\[
 \begin{pmatrix}A^{-\mathsf T}\\T\\A(H-Q_T)\end{pmatrix}.
\]
Comparing them with the graph columns gives the three forward
formulas. The matrix \(K\) is alternating: its quadratic polynomial
is \(-q_Q(TA^{\mathsf T}x)+q_Q(Zx)=0\).
In the inverse direction the displayed expression for \(H\) is
alternating by the same coefficient calculation. Substituting
\(L=A^{-\mathsf T}\), \(Z=TA^{\mathsf T}\), and then
\(T=ZL\), gives both identity composites entry by entry. These
are polynomial maps because both block unitriangular inverses are
finite nilpotent sums.
\end{proof}

\section{The residual quadratic bundle and geometric dimensions}
\label{c20:rank-dimension-section}

We call a quadratic bundle of positive rank \(N\) regular here when
its form is nonzero on each geometric fiber and its projective zero
locus is a smooth hypersurface of dimension \(N-2\), with the empty
zero locus understood in rank one. This is the ordinary
nondegeneracy convention in \citep[Appendix~C.1, p.~302]{Conrad2014Reductive}.
In rank zero we allow the zero bundle as a residual summand. We keep
the value line fixed; on an affine open carrying a trivialization we
write its values in \(R\).

\begin{proposition}[Hyperbolic splitting with quotient maps]
\label{c20:residual-rank}
Let \(E\) carry a regular quadratic form over a scheme \(S\),
and let \(F\subset E\)
be a locally direct summand of rank \(d\) with \(q|_F=0\).
For the fixed value line \(\mathcal L\), the polar pairing gives
a surjection
\[
 \lambda:E\longrightarrow F^\vee\otimes\mathcal L,\qquad
 \lambda(v)(f)=b(v,f),
\]
with kernel \(F^\perp\). The induced quadratic bundle
\(Q=F^\perp/F\) has rank
\[
 \rho=N-2d.
\]
On an affine open on which the value line is trivial, there is an
isometry
\[
 F\oplus Q\oplus F^\vee\longrightarrow E
\]
for the form \(\langle f,y\rangle+q_Q(z)\), with explicit
inverse as given below. The residual form is regular in positive
rank.
\end{proposition}

\sourcecredit{For the pairing, quotient and isotropic splitting see
Grothendieck, cote~77, scans~147--149. Scan~155 uses the rank
calculation for a residual line \citep{GrothCote77}.}

\begin{proof}\leavevmode\phantomsection\label{c20:residual-rank:proof}
On a geometric fiber, failure of surjectivity of \(\lambda\)
would give a nonzero \(f\in F\) with \(b(E,f)=0\). Since
\(q(f)=0\), its projective point lies on the quadric. The identity
\[
 q(f+\epsilon v)=q(f)+\epsilon b(f,v),\qquad\epsilon^2=0,
\]
then gives the full ambient projective tangent space at that point,
contradicting the smooth hypersurface condition. Surjectivity on
fibers proves surjectivity of the bundle map. Its locally free target
gives a local splitting, and its kernel is exactly \(F^\perp\).

On the stated affine open choose
\(\tau:\mathcal L\xrightarrow{\sim}\mathcal O\). The inverse
transports of the target and the form are
\[
 1\otimes\tau:F^\vee\otimes\mathcal L\longrightarrow F^\vee,
 \quad 1\otimes\tau^{-1},\qquad
 q\longmapsto\tau\circ q,\quad q_\tau\longmapsto\tau^{-1}\circ q_\tau.
\]
Their two composites are the identity. In the remaining local formulas
we write \(q\) and \(\lambda\) for \(\tau\circ q\) and
\((1\otimes\tau)\lambda\). Put \(G=F^\vee\), and choose a
section \(t:G\to E\) of this transported \(\lambda\). The coefficient map
\[
 \operatorname{Hom}(G,F)\longrightarrow\operatorname{Quad}(G),
 \qquad B\longmapsto\bigl(y\longmapsto\langle By,y\rangle\bigr)
\]
is surjective: in a local basis the diagonal and upper triangular
entries lift all quadratic coefficients. Its target is a finite
projective module, so it has an \(R\)-linear section \(s\).
Set \(\sigma=t-s(q\circ t)\), viewing the second term in \(F\).
Then \(\lambda\sigma=1\) and
\[
 q(\sigma y)=q(ty)-\langle s(q\circ t)y,y\rangle=0.
\]
Thus \(H_0=F\oplus\sigma G\) is hyperbolic.

For \(v\in E\), define \(a(v)\in F\) by
\(\langle a(v),y\rangle=b(v,\sigma y)\), and put
\[
 p(v)=a(v)+\sigma\lambda(v),\qquad r(v)=v-p(v).
\]
Pairing with \(F\) and \(\sigma G\) gives
\(r(v)\in H_0^\perp\), \(p|_{H_0}=1\), and
\(p|_{H_0^\perp}=0\). Therefore
\[
 (f,z,y)\longmapsto f+z+\sigma y,
 \qquad
 v\longmapsto\bigl(a(v),r(v),\lambda(v)\bigr)
\]
are inverse isometries between \(F\oplus H_0^\perp\oplus G\)
and \(E\). On \(F^\perp\) the quotient is identified by
\[
 [v]\longmapsto v-a(v),\qquad z\longmapsto[z]
 \quad(z\in H_0^\perp).
\]
The first map is well-defined because \(a(f)=f\), and the two
composites are the identity. Both preserve the induced quadratic
forms. Hence \(Q\simeq H_0^\perp\) and its rank is \(N-2d\).

On a geometric fiber a singular projective zero of the residual form
would be a nonzero \(z\) with \(q_Q(z)=0\) and
\(b_Q(z,-)=0\). The same vector in \(E\) would be a singular
zero there, which is impossible. A zero residual form in positive
rank would provide such a vector. The derivative criterion therefore
gives regularity of the residual form, including its nonzero value
in rank one.
\end{proof}

The affine-base vector-bundle version of the coefficient lemma is
equally explicit. For finite projective modules, choose a section
\(s\) of the preceding coefficient map. The zero locus with
coordinates \((T,C)\) and equation
\(\langle Cy,y\rangle+q_Q(Ty)=0\) is carried to the vector
bundle of \((T,H)\), with \(H\) alternating, by
\[
 (T,C)\longmapsto(T,C+s(q_Q\circ T)),\qquad
 (T,H)\longmapsto(T,H-s(q_Q\circ T)).
\]
For sections \(s,s'\), the transition is
\(H'=H+(s'-s)(q_Q\circ T)\), and reversing the difference
gives its inverse. Each successive vector-bundle quotient in a flag
splits over an affine base. The other coordinates are the maps
between its chosen quotient summands. These observations give the
noncanonical vector-bundle scheme description in Grothendieck's
affine-base statement, with the quadratic transition and the group
law specified.

\begin{theorem}[Dimensions of ordinary geometric fibers]
\label{c20:dimensions}
For a regular quadratic space of dimension \(N=2d+\rho\), with
an isotropic flag of increments \(d_1,\ldots,d_s\), the geometric
dimensions are
\begin{align*}
 \dim\mathrm O(q)&=\frac{N(N-1)}2,\\
 \dim U_D&=d^2+d\rho-\sum_i\frac{d_i(d_i+1)}2,\\
 \dim P_D&=d^2+d\rho+\frac{\rho(\rho-1)}2
                          +\sum_i\frac{d_i(d_i-1)}2,\\
 \dim\Delta_D(q)&=d(d+\rho-1)-\sum_i\frac{d_i(d_i-1)}2
                 =u_D.
\end{align*}
Here \(\Delta_D(q)\) is the scheme of isotropic flags of the
specified ranks. Its geometric fibers have affine open charts of
the form in Theorem~\ref{c20:flag-chart} at every geometric point.
\end{theorem}

\sourcecredit{These are the dimensions calculated on cote~77,
scans~153--154 \citep{GrothCote77}. }

\begin{proof}\leavevmode\phantomsection\label{c20:dimensions:proof}
Work over an algebraically closed field. Every quadratic polynomial
in at least two variables has a nonzero isotropic vector: on a plane
its homogeneous binary restriction is zero or factors into linear
forms. Regularity gives a polar companion \(f'\) to an isotropic
vector \(e\), scaled so that \(b(e,f')=1\). Then
\(f=f'-q(f')e\) satisfies \(q(f)=0\) and \(b(e,f)=1\).
The splitting just proved can be repeated. It gives the standard
form of rank \(2m+\varepsilon\), with
\(\varepsilon\in\{0,1\}\). The last line has form \(az^2\)
with \(a\ne0\). Choosing \(c\) with \(c^2=a\), the maps
\(z\mapsto cz\) and \(z\mapsto c^{-1}z\) identify it with
\(z^2\). This step is on the algebraically closed field.

In the standard model put \(d=m\), \(\rho=\varepsilon\), and
define \(u^-(T,H)=wu(T,H)w\). On the open locus in
\(\mathrm O(q)\) where the upper left \(m\times m\) block is
invertible, write the first block columns as
\((A,B,C)^{\mathsf T}\). Their isotropy gives
\[
 T_-=BA^{-1},\qquad H_-=CA^{-1}+Q_{T_-}\in\operatorname{Alt}_m.
\]
Multiplication by \(u^-(T_-,H_-)^{-1}\) takes those columns to
\((A,0,0)^{\mathsf T}\). The remaining isometry stabilizes
\(F\), so its unique factorization proves the open-chart
isomorphism
\[
 U^-\times\operatorname{GL}_m\times\mathrm O_\varepsilon\times U
 \longrightarrow\mathrm O(q),
 \qquad (u^-,A,D,u)\longmapsto u^-L(A,D)u.
\]
The preceding extraction and Theorem~\ref{c20:stabilizer-factorization}
give its inverse. Here \(\mathrm O_0=1\), while
\(\mathrm O_1=\mu_2\), with coordinate algebra
\(k[t]/(t^2-1)\). Thus this chart has dimension
\[
 2\left(m\varepsilon+\frac{m(m-1)}2\right)+m^2
 =\frac{N(N-1)}2.
\]
Translates of this identity neighborhood cover the group: they
contain every closed point, and a nonempty closed complement in a
finite type scheme over an algebraically closed field would contain
a closed point. Each chart has the displayed pure dimension. This
argument includes the nonreduced \(\mu_2\) in characteristic two.

The product decomposition of \(P_D\) gives
\(\dim P_D=u_D+\sum_i d_i^2+\rho(\rho-1)/2\), which expands
to the stated expression. At each geometric isotropic flag, choose
a basis adapted to it and apply the hyperbolic splitting. This gives
the graph chart of Theorem~\ref{c20:flag-chart} centered at that
flag, with inverse projection and block elimination already proved.
Its dimension is \(u_D\). All geometric points have these charts,
so the flag scheme has that pure dimension. Finally
\[
 d(d+\rho-1)-\sum_i\frac{d_i(d_i-1)}2
 =d^2+d\rho-\sum_i\frac{d_i(d_i+1)}2
\]
because \(\sum_i d_i=d\). This also verifies directly that the
flag dimension equals \(\dim\mathrm O(q)-\dim P_D\).
\end{proof}

On scan~153 extra half factors appear deleted or retouched; the reading is uncertain, and the calculation does not depend on it. For \(s=1,d_1=2,\rho=0\), the coordinate
maps give \(\dim U_D=1\), \(\dim\operatorname{GL}_2=4\), and
\(\dim P_D=5\). An uncancelled extra factor \(1/2\) before the
last sum in the stabilizer expression gives \(9/2\); an
uncancelled extra factor before the subtraction in the kernel
expression gives \(5/2\). These evaluate the possible uncancelled
expressions; they do not decide the order of the manuscript's
strokes or assign those expressions to its retained text.

\section{Odd rank, determinants, and the residual line}
\label{c20:odd-rank-section}

\begin{lemma}[Odd-rank determinant values]
\label{c20:odd-determinant}
For a regular quadratic bundle of odd rank, every isometry satisfies
\((\det g)^2=1\) after every base change.
\end{lemma}

\sourcecredit{We use Conrad's account of the half-discriminant,
credited there to independent discoveries by Grothendieck and
M.~Kneser, and its change-of-basis proof: Proposition~C.1.4 and the proof of
Theorem~C.1.5, pp.~304--307 \citep{Conrad2014Reductive}, and give
the universal polynomial calculation explicitly.}

\begin{proof}\leavevmode\phantomsection\label{c20:odd-determinant:proof}
Work locally with bases of the bundle and its value line. For the
universal quadratic polynomial in odd rank \(N\), the determinant
of its polar matrix \(J_q\) is divisible by \(2\) in the
integer coefficient ring. Indeed its reduction modulo \(2\) is
alternating of odd size. In the determinant expansion, each
permutation and its inverse give the same monomial. The unpaired
permutations are involutions and have a fixed point in odd size,
so their diagonal factors vanish. This proves divisibility. Define
the polynomial \(\Delta_{1/2}(q)=\det(J_q)/2\) over that
universal integer ring.

The identity \(J_{q\circ g}=g^{\mathsf T}J_qg\), first over
the torsion-free universal ring with \(\det g\) inverted, gives
\[
 \Delta_{1/2}(q\circ g)=(\det g)^2\Delta_{1/2}(q).
\]
It then specializes to every ring. The value
\(\Delta_{1/2}(q)\) is a unit for a regular form. To check this
on geometric fibers, in characteristic different from two the
polar form is perfect. In characteristic two its radical has
dimension one: an alternating form has even rank, and a radical
of dimension at least two has a nonzero isotropic vector over the
algebraically closed field, which regularity forbids. On a
complement \(W\) to the radical, the polar form is perfect. With
radical coordinate \(z\), write \(q=az^2+q_W\), \(a\ne0\).
The universal block determinant gives
\(\Delta_{1/2}(q)=a\det J_{q_W}\ne0\) in this basis. The
change-of-basis identity preserves nonvanishing. Thus the
half-discriminant is in no maximal ideal on a trivializing affine
open and is a unit. For an isometry, cancelling this unit in the
displayed transformation formula gives \((\det g)^2=1\).
These local scalar identities glue.
\end{proof}

\begin{proposition}[Scalar factors and odd special flag stabilizers]
\label{c20:odd-scalar-quotients}
For a regular quadratic bundle of odd rank \(N\), define
\(\mathrm{SO}(q)=\ker(\det:\mathrm O(q)\to\mathbb G_m)\).
There are inverse group-scheme isomorphisms
\[
 \mu_2\times\mathrm{SO}(q)\longrightarrow\mathrm O(q),
 \quad(\lambda,h)\longmapsto\lambda h,
\]
\[
 g\longmapsto\bigl(\det g,(\det g)^{-1}g\bigr).
\]
In the split flag model of Proposition~\ref{c20:flag-kernel},
we have \(\det g=\det D\). With
\(P_D^+=P_D\cap\mathrm{SO}(q)\), the split quotient sequence is
\[
 1\longrightarrow U_D\longrightarrow P_D^+
 \longrightarrow\prod_i\operatorname{GL}_{d_i}
                   \times\mathrm{SO}(q_Q)\longrightarrow1,
\]
and the same scalar maps give \(P_D\simeq\mu_2\times P_D^+\).
On fppf quotient sheaves, the inverse maps are
\[
 \mathrm O(q)/P_D\longrightarrow\mathrm{SO}(q)/P_D^+,
 \qquad gP_D\longmapsto(\det g)^{-1}gP_D^+,
\]
\[
 hP_D^+\longmapsto hP_D.
\]
\end{proposition}

\sourcecredit{The scalar and determinant comparison is in
cote~77, scans~154--155 \citep{GrothCote77}; the known
central-product statement is also Remark~C.2.12, p.~318 of
\citep{Conrad2014Reductive}. }

\begin{proof}\leavevmode\phantomsection\label{c20:odd-scalar-quotients:proof}
For \(\lambda^2=1\), multiplication by \(\lambda\) preserves
\(q\), and its determinant is \(\lambda^N=\lambda\), since
\(N\) is odd. The determinant lemma shows that the proposed
inverse has its first coordinate in \(\mu_2\); its second
coordinate preserves \(q\) and has determinant
\((\det g)^{-N}\det g=1\). Both composites are the identity.
Scalar matrices are central, so these are homomorphisms.

The stabilizer matrix has determinant
\(\det A\det D\det A^{-\mathsf T}=\det D\). Taking the
determinant-one locus therefore imposes precisely
\(D\in\mathrm{SO}(q_Q)\), leaving the same kernel and the
same block diagonal section. The residual rank has the same parity
as \(N\), so the odd determinant definition applies to \(Q\).
Every scalar preserves every flag, giving the scalar product for
\(P_D\) by the same inverse formulas.

For representatives, replacing \(g\) by \(gp\), \(p\in P_D\),
replaces \((\det g)^{-1}g\) by its product with
\((\det p)^{-1}p\in P_D^+\). Thus the first quotient map is
well-defined. The other follows from inclusion. Their composites
fix the special cosets and send \(gP_D\) to
\((\det g)^{-1}gP_D=gP_D\), because the scalar lies in
\(P_D\). These maps and identities are natural on every base
algebra and consequently descend to the stated fppf sheaves.
\end{proof}

\begin{corollary}[The rank in the residual-line argument]
\label{c20:odd-rank-correction}
For an isotropic summand of rank \(n\) with regular residual
quotient of rank one, the ambient rank is \(N=2n+1\). Locally
write the residual form as \(q_Q(t)=at^2\), \(a\) a unit. Its
orthogonal group is \(\mu_2\), its determinant is its scalar
coordinate, and its determinant-one subgroup is the identity group.
For the single-step split flag model, \(P_D^+\) is therefore the split
extension of \(\operatorname{GL}_n\) by the explicitly described
\(U_D\).
\end{corollary}

\sourcecredit{
On cote~77, scan~155, archive sheet~154 \citep{GrothCote77},
the insertion is transcribed as odd rank with \(N=2n\).
The proof uses an isotropic summand of rank \(n\) and a residual
line. These force \(N=2n+1\), independently of the precise
reading of the insertion.}

\begin{proof}\leavevmode\phantomsection\label{c20:odd-rank-correction:proof}
Proposition~\ref{c20:residual-rank} gives \(1=N-2n\). On the
residual line every linear automorphism is multiplication by a unit
\(t\); preserving \(at^2\) means \(at^2=a\), hence
\(t^2=1\). The maps from scalar \(t\) to multiplication by
\(t\), and from that automorphism back to its scalar coordinate,
are inverse. Its determinant is \(t\), so determinant one imposes
\(t=1\). The preceding split sequence gives the last assertion.
For comparison, in the even hyperbolic model of rank \(2n\) we
have \(F^\perp=F\); the quotient is the zero module, by the
inverse maps between \(F/F\) and zero. These explicit quotient
calculations account for the unit required in the odd rank.
\end{proof}

With the rank \(2n+1\), the manuscript's ambient smoothness and
connected-fiber statement is the known theorem for
\(\mathrm{SO}(q)\) in Conrad, Definition~C.2.10 and
Theorem~C.2.11, pp.~317--318 \citep{Conrad2014Reductive}.
The residual-rank calculation above supplies the exact line and
stabilizer terms used there; the cited theorem supplies the full
ambient assertion. Throughout our general-base coordinate arguments
the coefficient line is fixed, and the algebraically closed
square-root map used in the dimension proof has exactly that stated
field scope.

\chapter{Grothendieck's real regular polygons and the order-two parameter}
\label{c78:real-polygon-section}

\noindent\textbf{Methods.} Finite cyclic-group averaging, affine-frame reconstruction, and explicit transport of quotient parameters.\par

We retain the polygonal structure in Grothendieck's affine definition.
A polygon in a real affine plane \(E\) consists of a finite vertex set
\(S\) and a two-element set \(\omega=\{u,u^{-1}\}\) of inverse cyclic
permutations of \(S\). Thus \(n=|S|\geq3\). A combinatorial
automorphism is a permutation \(h\) satisfying
\(h\omega h^{-1}=\omega\). The polygon is regular when every such
permutation has a unique affine automorphism extension and the
extensions of the powers of \(u\) have determinant one. An affine
isomorphism carries both the vertex set and the cyclic-permutation
pair to those of the target polygon.

We prove the real classification with its coordinate maps, and then
give the exact transport to the affine parameter already used in
Definition~\ref{rf:def-period-functor}. The order-two point is excluded
by the stated definition.

\sourcecredit{Grothendieck gives the definition on cote~78,
scans~3--5, archive sheets~2--4; the real models and
classification assertions are on scan~7, archive sheet~6.
Scan~8, archive sheet~7, gives the torsion-group parameter and
the four-vertex coefficient \citep{GrothCote78}. }

\begin{theorem}[Affine classification over the real field]
\label{c78:real-affine-classification}
Let \(\mathscr T\subset\mathbb C^\times\) be the group of all roots
of unity, and let \(\mathscr R_{\mathbb R}\) denote the real regular
polygons up to affine isomorphism. For \(\zeta\in\mathscr T\setminus\{1,-1\}\) of exact order
\(n\), the real affine plane \(\mathbb C\), with
\[
 S_\zeta=\{\zeta^i:i\in\mathbb Z/n\mathbb Z\},\qquad
 u_\zeta(\zeta^i)=\zeta^{i+1},\qquad
 \omega_\zeta=\{u_\zeta,u_\zeta^{-1}\},
\]
is a regular polygon \(P_\zeta\). Every real regular polygon is
affinely isomorphic to such a polygon. The map
\[
 \begin{aligned}
 \bigl(\mathscr T\setminus\{1,-1\}\bigr)/
       (\zeta\sim\zeta^{-1})&\longrightarrow\mathscr R_{\mathbb R},\\
 [\zeta]&\longmapsto[P_\zeta],
 \end{aligned}
\]
is a bijection. Its inverse sends a polygon to the orbit of either
root of
\[
 X^2-\operatorname{tr}(A)X+1,
\]
where \(A\) is the linear part of an extending cyclic permutation,
after translating the origin to the vertex centroid.

The trace map \([\zeta]\mapsto\alpha=\zeta+\zeta^{-1}\) identifies
the same classes with
\[
 \left\{2\cos(2\pi m/n):
 n\geq3,\quad 1\leq m<n,\quad \gcd(m,n)=1\right\}.
\]
Its inverse sends \(\alpha\) to the inversion orbit of either root
of \(X^2-\alpha X+1\).
\end{theorem}

\sourcecredit{These are the model and the two classification
assertions stated on cote~78, scan~7
\citep{GrothCote78}. We prove them by explicit affine extensions,
centering, an invariant positive definite form, and matrix
conjugation. The invariant form uses the finite-group averaging
argument recorded by Milne \cite[Lemmas~7.6--7.7, p.~104]{MilneGroupTheory2025C5}.
For the cyclic group generated by \(A\), the bijection
\(j\bmod n\mapsto A^j\), with inverse the unique exponent
modulo \(n\), identifies his sum \(\overline\phi\) with the
form \(h\) in the proof.}

\begin{proof}\leavevmode\phantomsection
\label{c78:real-affine-classification:proof}
Fix a vertex \(s_0\) and one cyclic permutation \(u\), and write
\(s_i=u^i(s_0)\). Every combinatorial automorphism has the unique
form
\[
 h_{a,\varepsilon}(s_i)=s_{a+\varepsilon i},
 \qquad
 a\in\mathbb Z/n\mathbb Z,\quad\varepsilon\in\{1,-1\}.
\]
Indeed \(huh^{-1}=u^\varepsilon\) and \(h(s_0)=s_a\) force this
formula, and every displayed permutation has the required
conjugation property. The sign is unique because \(u\ne u^{-1}\).

For the proposed model, \(|\zeta|=1\) and
\(\operatorname{Im}\zeta\ne0\). Its first three vertices span the
plane, since
\[
 \begin{split}
 \det_{\mathbb R}(\zeta-1,\zeta^2-1)
 &=\operatorname{Im}\bigl(\overline{\zeta-1}(\zeta^2-1)\bigr)\\
 &=|\zeta-1|^2\operatorname{Im}\zeta\ne0.
 \end{split}
\]
The extensions of the combinatorial automorphisms are
\[
 H_{a,+}(z)=\zeta^a z,\qquad
 H_{a,-}(z)=\zeta^a\overline z.
\]
Their inverses are respectively \(z\mapsto\zeta^{-a}z\) and
\(z\mapsto\zeta^a\overline z\). They induce the required vertex
permutations because \(\overline\zeta=\zeta^{-1}\). Affine
spanning proves uniqueness. Multiplication by \(x+iy\) has real
matrix
\[
 \begin{pmatrix}x&-y\\y&x\end{pmatrix}
\]
of determinant \(x^2+y^2\), so all the rotation extensions are
unimodular.

Now take an arbitrary regular polygon \(P=(S,\omega)\). Its
vertices span the plane. To prove this from uniqueness, suppose
that they lie on a line \(L\). Choose \(p\in L\), a nonzero
direction vector \(v\) of \(L\), and an independent vector \(w\).
The coordinate map
\[
 c(x,y)=p+xv+yw
\]
has inverse given by the unique coefficients in the basis
\((v,w)\). The maps
\[
 c\circ\bigl((x,y)\mapsto(x+y,y)\bigr)\circ c^{-1}
 \quad\text{and}\quad\mathrm{id}
\]
are distinct affine automorphisms fixing \(S\), a contradiction.
The first has inverse obtained by replacing \(x+y\) with \(x-y\);
it also has determinant one.

Let \(U\) extend a chosen \(u\in\omega\). The vertex centroid
\[
 c_0=\frac1n\sum_{i=0}^{n-1}s_i
\]
is fixed by every extending vertex permutation, because affine
maps preserve affine combinations. On \(V=E-c_0\), put
\[
 A(v)=U(c_0+v)-c_0.
\]
Translation \(v\mapsto c_0+v\) and subtraction \(s\mapsto s-c_0\)
are inverse coordinate maps. The linear map \(A\) has determinant
one and exact order \(n\). Uniqueness gives \(U^n=1\), while any
smaller identity power would contradict the full cycle on the
vertices.

Choose a positive definite inner product \(h_0\) on \(V\), and set
\[
 h(v,w)=\sum_{j=0}^{n-1}h_0(A^jv,A^jw).
\]
It is positive definite, and shifting the summation index gives
\(h(Av,Aw)=h(v,w)\). Put
\[
 v_0=s_0-c_0,\qquad r=\sqrt{h(v_0,v_0)},\qquad
 e_1=v_0/r,\qquad a=h(e_1,Ae_1).
\]
Here \(v_0\ne0\), since otherwise its full vertex orbit would be
the centroid. We have \(|a|<1\). Equality in the orthogonal
projection inequality would give \(Ae_1=ae_1\) with \(a=\pm1\).
The perpendicular line would be invariant with the same eigenvalue,
by determinant one, giving \(A=aI\), of order at most two.

Define
\[
 b=\sqrt{1-a^2}>0,\qquad e_2=\frac{Ae_1-ae_1}{b}.
\]
This is an orthonormal basis. Its first matrix column for \(A\)
is \((a,b)\). Orthogonality makes the second column one of
\(\pm(-b,a)\); determinant one selects the plus sign. Hence
\[
 [A]_{(e_1,e_2)}
 =\begin{pmatrix}a&-b\\b&a\end{pmatrix}.
\]
Set \(\zeta=a+ib\). The maps
\[
 \Phi\bigl(c_0+r(xe_1+ye_2)\bigr)=x+iy,\qquad
 \Phi^{-1}(x+iy)=c_0+r(xe_1+ye_2)
\]
are inverse affine isomorphisms and satisfy
\[
 \Phi U\Phi^{-1}(z)=\zeta z,\qquad
 \Phi(s_0)=1,\qquad\Phi(s_i)=\zeta^i.
\]
Exact order of \(A\) gives exact order \(n\) of \(\zeta\).
Thus these maps give the required isomorphism with \(P_\zeta\).

For well-definedness and injectivity, the centroids of the models
vanish by
\[
 \sum_{i=0}^{n-1}\zeta^i=\frac{\zeta^n-1}{\zeta-1}=0.
\]
An affine isomorphism \(f:P_\zeta\to P_\eta\) is consequently
real linear, and preservation of the cyclic-permutation pair gives
\[
 f\circ(z\mapsto\zeta z)\circ f^{-1}
 =(z\mapsto\eta^\varepsilon z)
 \qquad(\varepsilon\in\{1,-1\}).
\]
Taking real traces yields
\(\zeta+\zeta^{-1}=\eta+\eta^{-1}\). Factoring
\[
 X^2-(\zeta+\zeta^{-1})X+1
 =(X-\zeta)(X-\zeta^{-1})
\]
gives \(\eta=\zeta\) or \(\eta=\zeta^{-1}\). Conversely the
identity gives an isomorphism in the first case, and complex
conjugation, with inverse itself, gives one in the second.

The matrix of \(A\) has trace \(\zeta+\zeta^{-1}\), which is
invariant under a coordinate change. Replacing the cyclic
permutation by its inverse replaces \(A\) by \(A^{-1}\), with the
same trace in dimension two and determinant one. Thus the
root-orbit construction is independent of every auxiliary choice.
The two composites on isomorphism classes are the identity by
the displayed polynomial roots and the maps \(\Phi,\Phi^{-1}\).
The same quadratic factorization proves the asserted trace
parameterization and its stated inverse.
\end{proof}

\begin{proposition}[Transport to the affine rotation parameter]
\label{c78:real-period-coordinate}
Fix \(n\geq3\). Let \(\mathcal P_n(\mathbb R)\) be the set of
parameters \(\alpha\in\mathbb R\) for which
\[
 u_\alpha(x,y)=(1-y+\alpha x,x)
\]
satisfies \(u_\alpha^n=\mathrm{id}\) and has exact order \(n\)
after every homomorphism to an algebraically closed field, as in
Definition~\ref{rf:def-period-functor}. Then
\[
 [\zeta]\longmapsto\alpha=\zeta+\zeta^{-1}
\]
is a bijection from inversion orbits of primitive \(n\)-th roots
onto \(\mathcal P_n(\mathbb R)\), and hence identifies this set
with the real affine-isomorphism classes of regular
\(n\)-polygons.

For \(\zeta=a+ib\), the explicit affine comparison is
\[
 \Psi_\zeta(x,y)
 =1+(\zeta-1)x+(\zeta^{-1}-1)y.
\]
Writing its target as \(X+iY\), its inverse is
\[
 x=\frac12\left(\frac{X-1}{a-1}+\frac{Y}{b}\right),\qquad
 y=\frac12\left(\frac{X-1}{a-1}-\frac{Y}{b}\right).
\]
It conjugates \(u_\alpha\) to multiplication by \(\zeta\), sends
the frame \((0,0),(1,0),(0,1)\) to \(1,\zeta,\zeta^{-1}\),
and conjugates \((x,y)\mapsto(y,x)\) to complex conjugation.
\end{proposition}

\sourcecredit{The root model and trace parameter are on cote~78,
scans~7--8. The affine rotation and the swap are already
Grothendieck's equation~(26), scan~87, archive sheet~86.
On scan~113, archive sheet~112, his proof of
\(\mathrm{b}\Rightarrow\mathrm{a}\) derives closure from the return
of one vertex by fixing the same three-point affine frame. Scan~115, archive sheet~114,
states the faithful primitive-root and trace criterion over
fields whose characteristic does not divide \(n\), which includes
\(\mathbb R\) \citep{GrothCote78}. We use the parameter of
Definition~\ref{rf:def-period-functor} and give the explicit
real affine transport between these human source constructions.}

\begin{proof}\leavevmode\phantomsection
\label{c78:real-period-coordinate:proof}
For a primitive root of order at least three, \(b\ne0\) and
\(a\ne1\). The real coordinates of the proposed map are
\[
 X=1+(a-1)(x+y),\qquad Y=b(x-y).
\]
Solving these equations gives the displayed inverse and proves
both identity composites. With \(\alpha=\zeta+\zeta^{-1}\),
direct expansion gives
\[
 \begin{split}
 \Psi_\zeta(u_\alpha(x,y))
 &=1+(\zeta-1)(1-y+\alpha x)+(\zeta^{-1}-1)x\\
 &=\zeta+\zeta(\zeta-1)x+\zeta(\zeta^{-1}-1)y\\
 &=\zeta\Psi_\zeta(x,y).
 \end{split}
\]
The values at the three frame points follow by substitution.
The swap \(\sigma(x,y)=(y,x)\), with inverse itself, satisfies
\[
 \sigma u_\alpha\sigma=u_\alpha^{-1},\qquad
 u_\alpha^{-1}(x,y)=(y,1+\alpha y-x),
\]
and
\[
 \Psi_\zeta\sigma
 =\bigl(z\mapsto\overline z\bigr)\Psi_\zeta.
\]
Thus the rotation and reflection, as well as the marked frame,
are transported by the stated inverse affine maps.

Exact affine order over \(\mathbb R\) implies exact order after
every homomorphism from \(\mathbb R\) to a field: such a
homomorphism is injective, so a nonzero coefficient of each
proper power minus the identity remains nonzero. The closure
identity is preserved. Therefore the constructed parameter
belongs to \(\mathcal P_n(\mathbb R)\).

Conversely, take \(\alpha\in\mathcal P_n(\mathbb R)\). The
orbit of \((0,0)\) under \(u_\alpha\) has exact length \(n\).
A power fixing that point commutes with the rotation and hence
fixes its images \((1,0)\) and \((0,1)\) under the rotation and
its inverse. Fixing this affine frame makes that power the
identity. The orbit spans the plane; the displayed swap supplies
the reflection extensions. These and the rotation realize all
the combinatorial automorphisms, with uniqueness by spanning.
The linear part of the rotation has determinant one and trace
\(\alpha\). The classification theorem therefore yields a
primitive root \(\zeta\) with \(\zeta+\zeta^{-1}=\alpha\).
Its inversion orbit is unique by the same quadratic equation.
This proves both inverse maps on the parameter sets.
\end{proof}

\begin{corollary}[The corrected additive parameter set]
\label{c78:real-order-two-correction}
The source's root-of-unity construction gives a bijection
\[
 \left((\mathbb Q/\mathbb Z)/\{\pm1\}\right)
 \setminus\{[0],[1/2+\mathbb Z]\}
 \longrightarrow\mathscr R_{\mathbb R},
\]
by sending the negation orbit of \(t+\mathbb Z\) to
\(P_{\exp(2\pi it)}\). Its inverse is the inverse root orbit in
Theorem~\ref{c78:real-affine-classification}, transported through
the inverse of the exponential map on \(\mathbb Q/\mathbb Z\).
The class of \(1/2+\mathbb Z\) must be excluded in addition to
the identity class removed in the manuscript.
\end{corollary}

\sourcecredit{The retained parameter display on cote~78,
scan~8, archive sheet~7, removes only the identity class.
Scan~3 requires two distinct inverse cyclic permutations
\citep{GrothCote78}. See also \citet[SA04-K78-01]{IVMarkedCorrections}.}

\begin{proof}\leavevmode\phantomsection
\label{c78:real-order-two-correction:proof}
The maps
\[
 t+\mathbb Z\longmapsto e^{2\pi it},\qquad
 \zeta=e^{i\theta}\longmapsto\frac{\theta}{2\pi}+\mathbb Z
\]
are inverse group isomorphisms between \(\mathbb Q/\mathbb Z\)
and \(\mathscr T\). The second value is rational modulo integers
because \(\zeta^n=1\) gives \(n\theta\in2\pi\mathbb Z\);
changing \(\theta\) by \(2\pi k\) changes the fraction by an
integer. The exponential addition law gives the homomorphism
identity, and the two displayed compositions are the identity.

These maps interchange additive negation and multiplicative
inversion, and send \(0\) to \(1\) and \(1/2+\mathbb Z\) to
\(-1\). Both excluded points form singleton negation orbits.
The map from the quotient of their complement to the
complement of their quotient classes sends \(\{t,-t\}\) to
the same orbit \([t]\); its inverse takes that same retained
orbit in the restricted set. Thus the classification theorem
gives exactly the displayed domain and its inverse.

For \(\zeta=-1\), the construction gives
\[
 S_{-1}=\{1,-1\},\qquad
 u_{-1}=u_{-1}^{-1}.
\]
The proposed pair has only one element. Moreover the identity
and the determinant-one shear
\[
 x+iy\longmapsto(x+y)+iy,\qquad
 x+iy\longmapsto(x-y)+iy
\]
in the forward and inverse directions are different affine
automorphisms fixing both vertices. Unique extension fails.
The order-one class similarly gives one vertex and a
one-element cyclic-permutation pair. These exact failure
controls determine the two exclusions for the specified
construction.
\end{proof}

For the neighbouring coefficient on scan~8, the admitted
models give
\[
 \frac{\zeta^{i+3}-\zeta^i}{\zeta^{i+2}-\zeta^{i+1}}
 =\frac{\zeta^3-1}{\zeta^2-\zeta}
 =1+\zeta+\zeta^{-1}.
\]
The denominator is nonzero. Thus the four-vertex coefficient
is \(r=1+\alpha\), with inverse \(\alpha=r-1\).
An affine isomorphism transports differences by its invertible
linear part, so the vector identity
\[
 s_{i+3}-s_i=r(s_{i+2}-s_{i+1})
\]
is preserved in both directions. It also covers \(n=3\),
where the numerator and \(r\) are zero
\citep{GrothCote78}.

\chapter[Stellar powers and quadratic equations]{Grothendieck's stellar powers and quadratic equations of regular polygons}
\label{c22:stellar-quadratic-section}

The proofs use cyclic torsor coordinates and Bezout identities for stellar
powers, monomial eigenvectors and the dihedral reflection relation for
quadratic weights, and Fourier--Lagrange interpolation for vertex evaluation.

\section{Stellar powers and quadratic weights}
\label{sec:stellar-powers-and-weights}

A combinatorial polygon is a set \(S\) with a two-element set
\(\omega=\{u,u^{-1}\}\) of inverse permutations acting transitively
on \(S\). We retain the infinite polygons admitted in Grothendieck's
discussion. For an integer \(r\), the stellar operation is
\[
 \psi_r(\omega)=\{u^r,u^{-r}\}.
\]
For the geometric effect of a change of step, including the
locus where a new step gives an isomorphic affine polygon, see
\S\ref{rf:sec-cyclic-forms}. Here we first determine exactly
when this is again a polygon structure.
We then compute the degree-at-most-two polynomial representations
in the manuscript's split coordinates, including the small orders
where weights coincide.

\sourcecredit{Grothendieck introduces the infinite scope on
cote~78, scans~30--33, and gives the power operation and
Proposition~6 on scans~34--35, archive sheets~33--34
\citep{GrothCote78}.}

\begin{proposition}[Admissible powers and their automorphism transport]
\label{c22:stellar-powers}
For a combinatorial polygon \((S,\omega)\), the stellar operation
\(\psi_r(\omega)\) is a polygon structure exactly in the following
cases:
\[
 \begin{array}{c|c}
 |S|=n<\infty&\gcd(n,r)=1\\
 |S|=\infty&r=1\text{ or }r=-1.
 \end{array}
\]
Here every finite polygon has \(n\geq3\). For admissible powers,
\(\psi_r\psi_t=\psi_{rt}\), and
\[
 \begin{array}{c|c}
 |S|=n<\infty&
 \psi_r(\omega)=\psi_{r'}(\omega)
 \Longleftrightarrow r'\equiv\pm r\pmod n\\
 |S|=\infty&
 \psi_r(\omega)=\psi_{r'}(\omega)
 \Longleftrightarrow r'=\pm r.
 \end{array}
\]

Choose \(s_0\in S\), and put \(A=\mathbb Z/n\mathbb Z\) in the
finite case and \(A=\mathbb Z\) in the infinite case. The maps
\[
 c:A\longrightarrow S,\qquad j\longmapsto u^j(s_0),
\]
and the unique inverse exponent class identify the automorphism
group with
\[
 A\rtimes\{1,-1\},\qquad
 (a,\varepsilon)(b,\delta)
 =(a+\varepsilon b,\varepsilon\delta),
\]
acting by \(c(j)\mapsto c(a+\varepsilon j)\).
The original and the powered polygon have the same subgroup of
permutations of \(S\). If \(s\) is the inverse of \(r\) in the
corresponding integer ring, their orbit-coordinate group
comparison is
\[
 (a,\varepsilon)\longmapsto(sa,\varepsilon),
 \qquad
 (b,\varepsilon)\longmapsto(rb,\varepsilon)
\]
in the two directions. For every fixed vertex embedding in an
affine plane, the property that all these permutations have unique
affine extensions is equivalent for the two structures. Among
embeddings with this property, determinant one for the extending
rotation is preserved in both directions.
\end{proposition}

\sourcecredit{For the finite criterion, composition and equality up to
sign see scans~34--36. The automorphism comparison is (27)
on scan~37 \citep{GrothCote78}. For the infinite generators and
the finite order formula \(n/\gcd(n,r)\) see the University
of Houston course note
\emph{Synopsis of cyclic groups}, pp.~1--2
\citep{UHCyclicGroupsC5}. The map \(c\) in the proposition and its
inverse carry those cyclic-group statements exactly to the
transitivity statements here.}

\begin{proof}\leavevmode\phantomsection
\label{c22:stellar-powers:proof}
The subgroup
\[
 H=\{j\in\mathbb Z:u^j(s_0)=s_0\}
\]
is \(n\mathbb Z\) for a positive integer \(n\), or zero. Indeed,
for a nonzero subgroup its least positive element divides every
element by division with remainder. Transitivity makes
\[
 \mathbb Z/H\longrightarrow S,\qquad [j]\longmapsto u^j(s_0)
\]
surjective; two exponents have the same image exactly when their
difference belongs to \(H\). This proves the claimed inverse
coordinate map. Orders one and two would give \(u=u^{-1}\), so
the finite order is at least three.

In these coordinates \(u^r\) is translation by \([r]\), and its
orbit through \([a]\) is \([a]+rA\). For finite \(A\), put
\(d=\gcd(n,r)\). Bezout integers \(s,t\) with \(sr+tn=d\)
show that the image \(rA\) is exactly the multiples of \(d\)
modulo \(n\): divisibility gives one inclusion, and
\([d\ell]=[r(s\ell)]\) gives the other. Thus transitivity is
equivalent to \(d=1\). Multiplication by such an \(s\) is the
inverse of multiplication by \(r\); the new permutation still
has order \(n\), so its inverse is distinct. There are exactly
\(d\) orbits for a nonunit, parametrized by reduction modulo
\(d\).

For \(A=\mathbb Z\), the equality \(r\mathbb Z=\mathbb Z\)
gives \(1=rj\) for an integer \(j\), hence \(r=\pm1\).
Both signs have inverse multiplication by the same sign. A
nonzero other \(r\) gives the residue-class orbits modulo
\(|r|\); the zero power fixes every vertex. This proves the
complete criterion within the admitted infinite scope.

The power identity \((u^t)^r=u^{tr}\) proves composition.
Equality of the two-element pairs says that \(u^{r'}\) equals
\(u^r\) or \(u^{-r}\). The exponent coordinate gives exactly
the displayed congruence, or equality of integers, and each of
those relations conversely gives equality of the pairs.

A permutation \(g\) preserving \(\omega\) has a unique sign
\(\varepsilon\) with \(gug^{-1}=u^\varepsilon\), because the
two inverse generators are distinct. Write \(g(s_0)=c(a)\).
Commutation with powers then gives
\[
 g(c(j))=c(a+\varepsilon j).
\]
Conversely every displayed permutation has the required
conjugation property. Its inverse is
\(c(j)\mapsto c(-\varepsilon a+\varepsilon j)\).
Composition proves the stated group law, while \(g\mapsto
(c^{-1}(g(s_0)),\varepsilon)\) is the inverse group-coordinate
map.

For an admissible power the new orbit map is
\[
 c_r(j)=c(rj),\qquad c_r^{-1}(c(j))=sj.
\]
Substitution gives the two asserted maps on the group
coordinates. A permutation preserving \(u\) up to inversion
preserves \(u^r\) up to inversion; conversely use
\(u=(u^r)^s\). This proves equality of the permutation
subgroups by the identity map in both directions.

The two vertex embeddings therefore have exactly the same
permutations to extend to the affine plane. Every unique
extension is the same affine map for both structures. Powers of
the extension of \(u\) extend the corresponding vertex powers;
uniqueness makes the inverse power identities identities of
affine maps as well. Their linear determinants consequently
satisfy the same power identities. Determinant one is preserved
in both directions. The identity on the ambient plane identifies
the unchanged vertex embeddings; the cyclic pairs themselves
agree precisely in the cases already calculated above.
\end{proof}

\subsection{Polynomial weights in the split model}
\label{c22:split-weights}

Let \(k\) be a field and let \(\zeta\in k^\times\) have exact
order \(n\geq3\). Write
\[
 U(x,y)=(\zeta x,\zeta^{-1}y),\qquad
 \Sigma(x,y)=(y,x),\qquad
 v_i=(\zeta^i,\zeta^{-i}).
\]
The inverses are \(U^{-1}(x,y)=(\zeta^{-1}x,\zeta y)\) and
\(\Sigma\) itself. These are the manuscript's model matrices
and vertices. On the polynomial coordinate ring set
\[
 TF=F\circ U,\qquad SF=F\circ\Sigma.
\]
This specifies the action convention. A nonzero polynomial is a
relative invariant for the generated group when the line it
spans is stable under every group element.

\begin{proposition}[Quadratic cyclic weights and dihedral stable lines]
\label{c22:quadratic-weights}
The degree-at-most-two space \(V=k[x,y]_{\leq2}\), in the ordered
basis \((1,x,y,x^2,xy,y^2)\), has diagonal operator
\[
 [T]=\operatorname{diag}
 (1,\zeta,\zeta^{-1},\zeta^2,1,\zeta^{-2}).
\]
For \(n\geq5\), its eigenspaces are
\[
 \begin{array}{c|ccccc}
 \text{weight}&1&\zeta&\zeta^{-1}&\zeta^2&\zeta^{-2}\\
 \text{space}&k\{1,xy\}&kx&ky&kx^2&ky^2.
 \end{array}
\]
At the two smaller orders they are
\[
 \begin{array}{c|c|c}
 n&\text{weight}&\text{space}\\\hline
 3&1&k\{1,xy\}\\
 3&\zeta&k\{x,y^2\}\\
 3&\zeta^{-1}&k\{y,x^2\}\\\hline
 4&1&k\{1,xy\}\\
 4&\zeta&kx\\
 4&\zeta^{-1}&ky\\
 4&-1&k\{x^2,y^2\}.
 \end{array}
\]
Each displayed sum of eigenspaces is the whole space and is
direct. Its inverse coordinates are the indicated monomial
coefficients.

The nonzero relative invariants for the full group generated by
\(U,\Sigma\) are exactly
\[
 \begin{array}{c|l}
 n=3\text{ or }n\geq5&a+bxy\ne0,\\
 n=4&a+bxy\ne0,\quad
 c(x^2+y^2),\quad c(x^2-y^2),\quad c\in k^\times.
 \end{array}
\]
In the order-four quadratic block, the two full-group stable
lines correspond exactly to coefficient pairs \((c,c)\) and
\((c,-c)\), with inverse the first coefficient.
\end{proposition}

\sourcecredit{The complete monomial residue rule is already
stated by Grothendieck on cote~78, scan~72, printed
folio~71; the following two pages specialize it to degree at
most two \citep{GrothCote78}. Dunkl explicitly gives the two
relative-invariant representations over \(\mathbb C\), with
the order-four case obtained by setting \(s=2\)
\cite[Section~4, pp.~11--12]{Dunkl2007DihedralC5}.
The coefficient proof below establishes the stated field scope.}

\begin{proof}\leavevmode\phantomsection
\label{c22:quadratic-weights:proof}
For every pair of nonnegative integers,
\[
 T(x^iy^j)=\zeta^{i-j}x^iy^j,
 \qquad S(x^iy^j)=x^jy^i.
\]
The coefficient map
\[
 \begin{split}
 k^6&\longrightarrow V,\\
 (a_0,a_1,a_{-1},a_2,a_{xy},a_{-2})
 &\longmapsto
 a_0+a_1x+a_{-1}y+a_2x^2+a_{xy}xy+a_{-2}y^2
 \end{split}
\]
has inverse extraction of the six monomial coefficients. It
conjugates \(T\) to the displayed diagonal. In the equation
\(TF=\lambda F\), each coefficient whose diagonal entry
differs from \(\lambda\) must vanish. This proves both the
eigenspaces and the inverse coordinate descriptions.

For \(n\geq5\), the five integers from \(-2\) to \(2\) are
pairwise distinct modulo \(n\). At order three the coincidences
are \(-2\equiv1\) and \(2\equiv-1\); at order four the only
additional coincidence is \(2\equiv-2\). In the latter case
\(\zeta^2\ne1\) and
\((\zeta^2-1)(\zeta^2+1)=0\), so \(\zeta^2=-1\) in the
field, and its characteristic is different from two. These
observations give exactly the three tables.

A nonzero line is stable under the full group precisely when
\(TF=\lambda F\) and \(SF=\mu F\) for nonzero scalars.
These two equations suffice for every word in the generators
and their inverses. Direct substitution gives
\(STS=T^{-1}\) and \(S^2=1\), whence
\(\lambda^2=\mu^2=1\). Among the listed weights, a nontrivial
weight equal to its inverse would force \(n\) to divide two or
four. Thus at order three and at orders at least five only
\(k\{1,xy\}\) remains; \(S\) fixes that space pointwise.

At order four the additional space is \(k\{x^2,y^2\}\).
The equation for the swap is
\[
 S(ax^2+by^2)=\mu(ax^2+by^2)
 \quad\Longleftrightarrow\quad
 b=\mu a,\quad a=\mu b.
\]
A nonzero solution has \(a\ne0\), and then \(\mu^2=1\).
Since the characteristic is not two, \(\mu=1\) or \(-1\),
giving exactly the two stated coefficient maps and their
inverses. No combination with a nonzero component of cyclic
weight one can be a cyclic eigenvector of weight minus one,
as the coefficient equations already show. The list is
therefore exhaustive.
\end{proof}

The complex coordinate comparison with Dunkl is explicit.
His coordinates \(z=x_1+i x_2\), \(\bar z=x_1-i x_2\)
give the polynomial-ring isomorphism
\[
 \mathbb C[x,y]\longrightarrow\mathbb C[x_1,x_2],\qquad
 x\longmapsto x_1+i x_2,\quad y\longmapsto x_1-i x_2,
\]
with inverse
\[
 x_1\longmapsto\frac{x+y}{2},\qquad
 x_2\longmapsto\frac{x-y}{2i}.
\]
Addition and subtraction prove both identity composites.
For \(\zeta=i\), substitution transports \(U\) to
\((x_1,x_2)\mapsto(-x_2,x_1)\) and \(\Sigma\) to
\((x_1,x_2)\mapsto(x_1,-x_2)\). The two stable lines become
those spanned by \(2(x_1^2-x_2^2)\) and \(4i x_1x_2\), with
inverse scalars \(1/2\) and \(1/(4i)\). These same inverse
identities hold over
\(\mathbb Z[1/2,\iota]/(\iota^2+1)\); the homomorphism
\(\iota\mapsto\zeta\) gives the coordinate comparison over
each field in the order-four case. The direct coefficient
proof supplies the full classification there.

\paragraph{Stable lines over a varying base.}\label{c22:stable-over-base}%
Grothendieck treats order three on some fibers and asks what
happens at order four \cite[cote~77, scans~8--11 and~18]{GrothCote77}.
Work over a ring \(R\) with \(\zeta\) and \(\zeta^2-1\) units.
For the trace parameter \(\alpha=\zeta+\zeta^{-1}\), this is the
split chart over the open where \(\alpha^2-4\) is invertible.
Indeed one can adjoin a root of \(T^2-\alpha T+1\) by a finite
faithfully flat étale extension there. Homogenize with \(z\) fixed.

Locally, a stable line which is a direct summand has a generator
\(F\) with a unit coefficient. As above, \(T^2F=F\), since the
swap inverts \(T\) and the two act on the line by scalars.
The coefficients of \(xz,yz\) therefore vanish, and those of
\(x^2,y^2\) are killed by \(\zeta^4-1\). This removes the
order-three coincidence even over a thickening. If the coefficient
of \(z^2\) or \(xy\) is a unit, then \(TF=F\) and the two squares
also disappear by the unit hypothesis. Otherwise one of the
squares has a unit coefficient locally, so \(\zeta^4=1\)
\emph{on that neighborhood}. Thus \(\zeta^2=-1\), \(2\) is a
unit, and \(TF=-F\). Only the two squares remain. The swap gives
the lines \(x^2+y^2\) and \(x^2-y^2\), locally, since the two
signs are separated by a unit. The open sets for the fixed pencil
and the exceptional lines are disjoint and cover the base.
In particular an exceptional line on a square fiber can extend
only where \(\alpha=0\) identically.

In the split coordinates the sum of squares alternates between
\(2\) and \(-2\) on the square, and the difference vanishes.
To read the other coordinates on scan~10 put
\[
        x=\tfrac12\big((X+Y)+\zeta(Y-X)\big),\qquad
        y=\tfrac12\big((X+Y)-\zeta(Y-X)\big).
\]
The determinant is a unit. The vertices in order are
\((1,1),(-1,1),(-1,-1),(1,-1)\) in \((X,Y)\), and
\[
       x^2+y^2=2XY,\qquad x^2-y^2=-\zeta(X^2-Y^2).
\]
Both exceptional ternary quadrics are singular at \([0:0:1]\).
For the fixed pencil \(az^2+bxy\) the ordinary determinant of
the polar matrix on scan~11 is \(-2ab^2\), with divided
determinant \(-ab^2\). The latter is obtained before specialization.
The minus signs leave the unit test unchanged. Equivalently, on
each geometric fiber smoothness requires \(a,b\ne0\), by the
equation and its three derivatives, even in characteristic two.
Passing through \(v_0\) imposes \(a+b=0\).
Thus the only smooth stable conic through the vertices on this
chart is \(z^2=xy\). Uniqueness also gives descent along the
splitting cover, by equality on its double overlap.

For comparison with (2)--(3) on scan~8, on the dual representation
the mixed summands are \(\check D_1\otimes\check D_0\) and
\(\check D_2\otimes\check D_0\), of weights
\(\zeta^{-1},\zeta\). Pullback by \(U\) as used here reverses
these exponents. This determines the last term even where the
index or exponent in the transcription is uncertain.
See \citet[K77-01, A5, B1--B2, S4--S5 and M2]{IVMarkedReadings},
\citet[R77-03 and K77-01]{IVMarkedCorrections} and
\citet[items~2005--2007 and 2016--2017]{IVMarkedDossier}.
For the calculation without a splitting or discriminant hypothesis
see \S\ref{c23:relative-forms}.

\subsection{Vertex evaluation and circumscribed conics}
\label{c22:vertex-evaluation}

\paragraph{Interpolation methods.}
The Fourier and Lagrange maps used below are the classical interpolation
constructions recorded in Temme's account
\cite[Sections~3.3(i), equations~(3.3.1)--(3.3.2), and~3.11(v),
equations~(3.11.37)--(3.11.40)]{TemmeDLMFMethodsC5}.
For the complex root \(\zeta=e^{2\pi i/n}\), his Fourier data
\((a_d,f_j)\) are our coefficient and value coordinates, so the two
displayed matrices agree entry by entry. His Lagrange nodes are
\(z_j=\zeta^j\), with degree parameter \(n-1\); the node polynomial
is exactly the product in the proof. The proof below establishes both
inverse composites over every field in the stated split model.

An affine conic means here the closed subscheme of
\(\mathbb A_k^2\) defined by a nonzero polynomial of total
degree two. Its equations are identified up to multiplication
by a nonzero scalar. The conic is invariant when every element
of the specified group preserves its principal ideal.

\begin{proposition}[The complete quadratic evaluation kernels]
\label{c22:circumscribed-conics}
For the split model just defined, the evaluation map
\[
 \operatorname{ev}:k[x,y]_{\leq2}
 \longrightarrow k^{\mathbb Z/n\mathbb Z},\qquad
 F\longmapsto\bigl(F(\zeta^i,\zeta^{-i})\bigr)_i
\]
has the following kernels and inverse coefficient coordinates:
\[
 \begin{array}{c|l|c}
 n&\ker(\operatorname{ev})&\text{inverse coordinates}\\\hline
 n\geq5&k(xy-1)&a_{xy}\\
 4&k(xy-1)\oplus k(x^2-y^2)&(a_{xy},a_2)\\
 3&k(xy-1)\oplus k(x-y^2)\oplus k(y-x^2)
 &(a_{xy},a_1,a_{-1}).
 \end{array}
\]
The coefficients refer to the ordered six-coordinate expression
in Proposition~\ref{c22:quadratic-weights}. In particular the
kernel dimensions are respectively one, two and three.

The full-dihedral invariant conics through all the vertices
are exactly \(xy-1=0\) for \(n=3\) and \(n\geq5\), and
exactly \(xy-1=0\) and \(x^2-y^2=0\) for \(n=4\).
For \(n\geq5\), \(xy-1=0\) is also the unique conic
through the vertices without an invariance requirement.
\end{proposition}

\sourcecredit{Grothendieck states the large-order unique
circumscribed conic on scans~73--74 and the two
order-four invariant circumscribed conics at the end of
scan~74 \citep{GrothCote78}. We give all three
evaluation kernels with their exact coefficient inverses.}

\begin{proof}\leavevmode\phantomsection
\label{c22:circumscribed-conics:proof}
The integer \(n\) is invertible in \(k\). Otherwise the
positive characteristic \(p\) would divide \(n=pm\), and
\[
 (\zeta^m-1)^p=\zeta^n-1=0
\]
would force \(\zeta^m=1\) in the field, contrary to exact
order. The maps
\[
 \begin{split}
 \mathcal F((c_d)_d)_i&=\sum_{d=0}^{n-1}c_d\zeta^{di},\\
 \mathcal F^{-1}((z_i)_i)_d
 &=\frac1n\sum_{i=0}^{n-1}z_i\zeta^{-di}
 \end{split}
\]
are mutual inverses on \(k^{\mathbb Z/n\mathbb Z}\).
Indeed \(\sum_i\zeta^{(d-e)i}\) is \(n\) when
\(d=e\) modulo \(n\); otherwise multiplication by the
nonzero scalar \(\zeta^{d-e}-1\) gives a telescoping
sum equal to zero. Substitution proves both matrix products
are the identity.

For the six-coordinate polynomial, evaluation is
\[
 F(v_i)=(a_0+a_{xy})+a_1\zeta^i+a_{-1}\zeta^{-i}
       +a_2\zeta^{2i}+a_{-2}\zeta^{-2i}.
\]
It is the Fourier map applied to the coefficients obtained by
grouping equal exponents modulo \(n\). At large order all
five exponents are distinct, so the kernel conditions are
\[
 a_0+a_{xy}=0,\qquad
 a_1=a_{-1}=a_2=a_{-2}=0.
\]
At order four they are
\[
 a_0+a_{xy}=0,\qquad a_1=a_{-1}=0,\qquad a_2+a_{-2}=0.
\]
At order three they are
\[
 a_0+a_{xy}=0,\qquad a_1+a_{-2}=0,\qquad a_{-1}+a_2=0.
\]
Solving gives the three displayed polynomial expressions.
Extracting the indicated monomial coefficients is inverse to
each expression, proving both the kernels and their dimensions.

There is an exact interpolation comparison. The map
\(t\mapsto(t,t^{-1})\) from the multiplicative line to
\(xy=1\) has inverse \((x,y)\mapsto x\), because
\(y=x^{-1}\) on that curve. The associated ring maps
\[
 k[x,y]/(xy-1)\rightleftarrows k[t,t^{-1}],
 \qquad [x]\longleftrightarrow t,\quad
 [y]\longleftrightarrow t^{-1}
\]
are inverse on their generators. On the vertices, evaluation
identifies \(k[t]/(t^n-1)\) with \(k^n\). Its inverse is
\[
 (z_i)_i\longmapsto
 \left[\sum_{i=0}^{n-1}z_i
 \prod_{j\ne i}\frac{t-\zeta^j}{\zeta^i-\zeta^j}\right].
\]
The denominators are nonzero. Evaluation of the product is
one at its own root and zero at the other roots; a polynomial
of degree less than \(n\) with all these roots is zero by
successive division by its linear factors. These statements
prove both inverse composites. The product for index \(i\)
equals \(n^{-1}\sum_{d=0}^{n-1}\zeta^{-id}t^d\) in the
quotient, because both degree-less-than-\(n\) representatives
have the same values. This identifies the interpolation and
Fourier inverses exactly.

Finally, equality of two nonzero principal ideals
\((F)=(G)\) in \(k[x,y]\) gives \(F=AG\) and \(G=BF\),
hence \(AB=1\) in this integral domain. Total degree shows
that the units \(A,B\) are nonzero constants. Conversely
constant scalar multiples generate the same ideal. Thus
invariance of a conic is exactly stability of its polynomial
line under the displayed pullbacks.

Intersect the kernels with the relative-invariant list of
Proposition~\ref{c22:quadratic-weights}. At order three and
at orders at least five, \(a+bxy\) vanishes on the vertices
exactly when \(a+b=0\), giving the line \(k(xy-1)\).
At order four the line \(k(x^2-y^2)\) also vanishes, whereas
\(x^2+y^2\) has value \(2\ne0\) at \((1,1)\).
A mixture with nonzero coefficients of \(xy-1\) and
\(x^2-y^2\) has two different cyclic weights, so it is
not a relative invariant by the coefficient calculation.
This proves the complete invariant list. The one-dimensional
kernel for \(n\geq5\) proves uniqueness without an invariance
requirement as well.
\end{proof}

\subsection{The local manuscript readings}
\label{c22:local-source-readings}

The infinite cases in Proposition~\ref{c22:stellar-powers}
complete the domain already admitted in the manuscript:
scan~35 itself uses \(\mathbb Z_\infty=\mathbb Z\).
The exponent coordinate and its inverse show that both
\(r=1\) and \(r=-1\) act transitively there.

On scan~73 the initial six-weight table already reads
\(1,\allowbreak \zeta,\allowbreak \zeta^{-1},\allowbreak \zeta^2,\allowbreak 1,\allowbreak \zeta^{-2}\).
The later square line also supports \(\zeta^2\) for \(x^2\).
We therefore retain the mathematical weight without endorsing
the inherited index's additional allegation of a first-square
error. The second square has weight \(\zeta^{-2}\), as shown
by the exact calculation
\[
 T(ay^2)-\zeta^{-1}ay^2
 =a\zeta^{-2}(1-\zeta)y^2.
\]
For nonzero \(a\) this coefficient is nonzero.

For order three, the complete last weight space is
\(ky\oplus kx^2\). The overwritten source term on physical
p.~74 has earlier readings involving \(ay^2\) and \(ax^2\).
The first produces residual
\(a(\zeta-\zeta^{-1})y^2\) for the asserted weight;
the second produces only multiples of \(x^2\) and omits the
independent monomial \(y\). Thus the complete two-parameter
family is exactly \(ay+bx^2\), with inverse extraction of
the two coefficients. This conclusion retains the recorded
uncertainty about the overwritten stroke.

In the order-four paragraph, the whole cyclic pencil
\(k\{x^2,y^2\}\) is stable under the reflection, which acts
on coefficients by \((a,b)\mapsto(b,a)\). Its individual
full-group stable lines are exactly those with \(b=a\) or
\(b=-a\). The revised source wording admits uncertainty
about whether the intended assertion concerns the pencil or
its individual members. The exact coefficient map supplies both the
stable-pencil statement and its two individual stable lines.
The two invariant circumscribed conics named at the foot of
the source page are preserved by the complete evaluation
calculation above.

For the distinct readings of these entries see
\citet[K78-05, S06--S09 and R04]{IVK78Forms},
\citet[K78-03]{IVMarkedCorrections} and
\citet[items~2291--2293]{IVMarkedDossier}.

\subsection{The rotation weights over any ring}
\label{c22:weights-arbitrary}

There is a way to keep the weight table even when the residue
characteristic divides \(n\). On cote~78, scans~66--68, Grothendieck
indicates the group scheme \(\mu_n\) together with the swap,
and on scan~72 he gives generators for a single weight
\citep{GrothCote78}. For the complex invariant algebra compare
\citet[Section~2, p.~2]{DomokosDihedral2022C5}.
The general principle is the grading for a diagonalizable group
\citep[Expos\'e~I, 4.7.2--4.7.3 and the following remark]{IVSGA3Weight}.
Here one can see all the modules directly.

Let \(A\) be any commutative ring, \(n\ge1\). Under
\((x,y)\mapsto (tx,t^{-1}y)\) with \(t^n=1\), a monomial
\(x^iy^j\) acquires the factor \(t^{i-j}\).
Since \(1,t,\ldots,t^{n-1}\) form a basis over \(A\) in
\(A[t]/(t^n-1)\), the space of weight \(d\) consists exactly of
the sums with \(i-j\equiv d\bmod n\). Put
\(U=x^n,\ V=y^n,\ W=xy\). Weight zero is
\[
                 B=A[U,V,W]/(UV-W^n).
\]
Indeed cancellation of pairs \(UV\) leaves powers of \(W\) times
\(1,U^j,V^j\) for \(j>0\), with distinct monomial images.
For \(0<d<n\) the full presentation over \(B\) has generators
\(X_d=x^d,\ Y_d=y^{n-d}\) and relations
\[
        VX_d=W^dY_d,\qquad UY_d=W^{n-d}X_d.
\]
To see completeness, reduce first in \(B\), then use the displayed
relations. What remains is spanned over \(A[W]\) by
\(U^jX_d,V^jY_d\), \(j\ge0\). Their exponent differences
\(nj+d\) and \(-n(j+1)+d\) occur once each and exhaust the
residue class. This proves independence and generation.

The swap interchanges \(U,V\). The fixed module inside \(B\)
has basis over \(A[W]\)
\[
                     1,\qquad U^j+V^j\quad(j\ge1).
\]
To complete the list over \(A\) on scan~67, include every
diagonal monomial \(W^a\), \(a\ge0\).
With \(S=U+V\) the sums have initial values \(2,S\) and satisfy
\(P_{j+2}=SP_{j+1}-W^nP_j\). As \(P_j\) is monic of degree
\(j\) in \(S\) for \(j>0\), triangular change of basis gives
\[
             A[x,y]^{\mu_n\rtimes(\Z/2\Z)}=A[W,S]
\]
freely as a polynomial algebra, also in characteristic two.
All these bases persist under arbitrary change of ring.
Compare \citet[K78-05, P02, S04 and U10]{IVK78Forms} and
\citet[items~2281 and 2286]{IVMarkedDossier}.

Testing a single element can give a larger answer. Over
\(A=\mathbf F_2[e]/(e^2)\) the unit \(1+e\) has order two.
The polynomial \(e(x+y)\) is fixed by that rotation and the swap,
yet has schematic weight one modulo two. For a chosen root of
unity of exact order \(n\) in every residue field, all
\(\zeta^j-1\) with \(n\nmid j\) are units, so coefficient comparison
recovers the schematic answer. For a unit of infinite order in
every residue field, the same argument leaves only \(A[xy]\).

\begingroup
\NewCommandCopy{\cTwentyTwoOriginalProof}{\proof}
\renewcommand{\proof}[1][\proofname]{\cTwentyTwoOriginalProof[#1]\leavevmode}
\section{Two corrections to the Brion--Kraft--Schwarz dihedral example}
\label{c22:source-findings}

\paragraph{Source version and exact scope.}
The author draft of Brion, Kraft and Schwarz,
\emph{Luna's Slice Theorem and Applications}, defines its order-\(2n\)
dihedral group in Example~2.20, pp.~18--19.  Example~2.22, p.~20,
assigns the generators \(x^n,y^n,xy\), the surface \(UV=W^n\), and the
triple-valued quotient map to that full group, then describes its
restriction away from the reflection lines as a principal cover for
the full group \cite[Examples~2.20 and 2.22, pp.~18--20]{BrionKraftSchwarzLunaSliceC5}.
The following repair is restricted to that complex representation and
\(n\geq3\).  It retains the surface and triple map as the quotient by
the rotation subgroup and gives the intervening map
\(q(U,V,W)=(U+V,W)\).  The separate reflection-conjugacy qualification
is stated after the quotient proof.  The version cited has 52~pages and a received date of 21~April~2025.

The source's real matrices are
\[
\rho_0=\begin{pmatrix}\cos\theta&\sin\theta\\-\sin\theta&\cos\theta\end{pmatrix},
\qquad
\sigma_0=\begin{pmatrix}1&0\\0&-1\end{pmatrix},
\qquad \theta=2\pi/n.
\]
For \(\zeta=e^{2\pi i/n}\), the mutually inverse coordinate maps are
\[
C(x,y)=(x+y,i(x-y)),\qquad
C^{-1}(X,Y)=((X-iY)/2,(X+iY)/2).
\]
Direct substitution gives both identity composites and
\[
C\operatorname{diag}(\zeta,\zeta^{-1})=\rho_0C,\qquad
C\begin{pmatrix}0&1\\1&0\end{pmatrix}=\sigma_0C.
\]
Thus the polynomial calculation below is a computation in exactly the
printed representation.  Its coordinate swap takes \(x^n\) to \(y^n\);
coefficient extraction proves these are distinct polynomials.
The points \((1,2)\) and \((2,1)\) lie in one swap orbit and have
different first two coordinates under the printed triple map.
Both lie off the reflection lines: their coordinate ratios have
absolute value \(1/2\) and \(2\), whereas every \(\zeta^j\) has
absolute value one.

\paragraph{Human results and methods.}
Grothendieck's manuscript already gives the full invariant generators
on scans~66--67 \cite[scans~66--67]{GrothCote78}.
Domokos also states algebraic independence and generation in the
identical complex matrices \cite[Section~2, opening paragraph,
p.~2]{DomokosDihedral2022C5}.  Set his \(\omega=\zeta\); the identity
map on \(x,y\), with itself as inverse, intertwines both generators.
His named invariants \((p,q)\) become \((s,w)\), and the reverse
coordinate substitution is \(s\mapsto p,\ w\mapsto q\).

For even rotation order \(n=2m\), Dunkl's complex-coordinate
representation and relative-invariant models supply the human
precedent \cite[introduction, p.~1; opening of Section~4,
pp.~11--12]{Dunkl2007DihedralC5}.  In his complexified real-coordinate
algebra, \(z=\xi_1+i\xi_2\) and \(\bar z=\xi_1-i\xi_2\).
The mutually inverse coordinate-ring maps are
\[
\begin{aligned}
\mathbb C[\xi_1,\xi_2]&\longrightarrow\mathbb C[x,y],
&\xi_1&\longmapsto(x+y)/2,&
\xi_2&\longmapsto(x-y)/(2i),\\
\mathbb C[x,y]&\longrightarrow\mathbb C[\xi_1,\xi_2],
&x&\longmapsto\xi_1+i\xi_2,&
y&\longmapsto\xi_1-i\xi_2.
\end{aligned}
\]
Substitution gives both identity composites.  With his parameter
\(s=m\), his rotation scalar is
\(e^{\pi i/m}=\zeta\); the maps intertwine that rotation and the
coordinate swap.  They carry his three one-dimensional models
\(\mathbb C(z^{2m}-\bar z^{2m})\) and
\(\mathbb C(z^m\pm\bar z^m)\) to
\(\mathbb C d\) and \(\mathbb C(x^m\pm y^m)\).
The complete modules over the invariant algebra, including the
odd-order case, are proved below at their stated scopes.
The proof below supplies the complete monomial inverses, both quotient
maps, all character spaces, and the local and global torsor inverses
needed for this particular source repair.  Its interpolation
coefficients are the Fourier and Lagrange coefficients recorded by
Temme \cite[Sections~3.3(i) and 3.11(v), equations
(3.3.1)--(3.3.2) and (3.11.37)--(3.11.40)]{TemmeDLMFMethodsC5};
its decomposition by pairwise comaximal factors is the Chinese
remainder argument of the Stacks Project
\cite[Lemma~10.15.4, Tag~00DT]{StacksCRT00DTC5}.
These method credits were identified after the present calculation.
They assert precedent, not a reconstruction of how the calculation
was first found.

\begin{proposition}[Grothendieck's coordinates and the Brion--Kraft--Schwarz quotient]
\label{c22:sf-bks-quotient:argument}
Let \(n\geq3\), \(\zeta=e^{2\pi i/n}\), \(B=\mathbb C[x,y]\), and
\[
\rho(x,y)=(\zeta x,\zeta^{-1}y),\qquad
\sigma(x,y)=(y,x),\qquad
N=\langle\rho\rangle,\quad G=\langle\rho,\sigma\rangle.
\]
Put \(u=x^n\), \(v=y^n\), \(w=xy\), \(s=u+v\), and \(d=u-v\).
There are explicit coordinate-ring isomorphisms
\[
B^N\simeq R=\mathbb C[U,V,W]/(UV-W^n),\qquad
B^G=A=\mathbb C[s,w]\simeq\mathbb C[S,W],
\]
given respectively by \((U,V,W)\mapsto(u,v,w)\) and
\((S,W)\mapsto(s,w)\).  The finite quotient maps have the exact
factorization
\[
\begin{aligned}
\pi_N(x,y)&=(x^n,y^n,xy),\\
q(U,V,W)&=(U+V,W),\\
\pi_G(x,y)&=(x^n+y^n,xy)=q\bigl(\pi_N(x,y)\bigr).
\end{aligned}
\]
The presentation
\[
R\simeq A[U]/(U^2-sU+w^n),\qquad V=s-U,
\]
identifies \(q\) as finite free of degree two.  Its involution swaps
\(U,V\), and the complex-point fibers of \(\pi_N\) and \(\pi_G\)
are exactly the respective group orbits.

Write \(B_{\epsilon,\eta}\) for the polynomials with eigenvalues
\(\epsilon,\eta\) under \(\rho^*,\sigma^*\).  The nonzero character
spaces are, for odd \(n\),
\[
B_{1,1}=A,\qquad B_{1,-1}=dA,
\]
and, for even \(n=2m\),
\[
\begin{aligned}
B_{1,1}&=A,&B_{1,-1}&=dA,\\
B_{-1,1}&=(x^m+y^m)A,&
B_{-1,-1}&=(x^m-y^m)A.
\end{aligned}
\]
Multiplication by each displayed generator has the coefficient
inverse proved below.  With the character grading, their sum has
the presentations
\[
\begin{cases}
\mathbb C[S,W,D]/(D^2-S^2+4W^n),&n\ \text{odd},\\
\mathbb C[A_0,B_0,W]/(A_0B_0-W^m),&n=2m,
\end{cases}
\]
where \(D\mapsto d\), \(A_0\mapsto x^m\), and \(B_0\mapsto y^m\).
In even order the homogeneous combinations are \(A_0\pm B_0\).
The sum is \(B^{[G,G]}\), with \([G,G]=\langle\rho^2\rangle\).

Let \(\delta=s^2-4w^n=d^2\), and set
\[
B^\circ=B[d^{-1}],\qquad
R^\circ=R[(U-V)^{-1}],\qquad A^\circ=A[\delta^{-1}].
\]
The free locus is
\[
\operatorname{Spec}B^\circ
=\mathbb A^2_{\mathbb C}\setminus
\bigcup_{j\in\mathbb Z/n\mathbb Z}\{x=\zeta^j y\}.
\]
Over this locus the cyclic map is a finite étale \(N\)-torsor of
degree \(n\), \(q\) is finite étale of degree two, and the composite
is the \(G\)-torsor of degree \(2n\) over
\(\operatorname{Spec}A^\circ\).
In particular, the canonical algebra map
\[
B^\circ\otimes_{A^\circ}B^\circ\longrightarrow
\prod_{g\in G}B^\circ,\qquad
a\otimes b\longmapsto(a\,g^*b)_{g\in G}
\]
has the complete inverse given below on the two covering opens and
glued on their overlap.
\end{proposition}
\Needspace{6\baselineskip}
\begin{proof}
\label{c22:sf-bks-quotient:proof}
\paragraph{Invariant rings and the intermediate map.}
Put \(B=\mathbb C[x,y]\), and use the point maps
\[
\rho(x,y)=(\zeta x,\zeta^{-1}y),\qquad
\sigma(x,y)=(y,x).
\]
Let \(N=\langle\rho\rangle\) and \(G=\langle\rho,\sigma\rangle\). The identities \(\rho^n=1\), \(\sigma^2=1\), and \(\sigma\rho\sigma=\rho^{-1}\) hold by substitution. Every word reduces to \(\rho^a\) or \(\rho^a\sigma\), \(0\leq a<n\). The diagonal matrices \(\rho^a\) are pairwise distinct; the anti-diagonal matrices \(\rho^a\sigma\) are pairwise distinct and differ from every diagonal matrix. Therefore these are exactly \(2n\) group elements. Their inverses are \(\rho^{-a}\) and \(\rho^a\sigma\), respectively. This fixes the group definition throughout the proof.

Write \(u=x^n,\ v=y^n,\ w=xy\). A monomial \(x^iy^j\) is fixed by \(\rho^*\) exactly when \(i-j\) is a multiple of \(n\). Coefficient comparison in the monomial basis proves that an invariant polynomial is a sum of such monomials. For \(i\geq j\), each is \(w^j u^{(i-j)/n}\); for \(j>i\), each is \(w^i v^{(j-i)/n}\). Therefore the ring map
\[
\eta:R=\mathbb C[U,V,W]/(UV-W^n)\longrightarrow B^N,\qquad
(U,V,W)\longmapsto(u,v,w)
\]
is surjective.

Every class in \(R\) has a normal form
\[
a_0(W)+\sum_{r\geq1}a_r(W)U^r+\sum_{r\geq1}b_r(W)V^r,
\]
with finitely many nonzero coefficient polynomials: repeatedly replace any product \(UV\) by \(W^n\). The image of each monomial in this normal form has a different exponent pair in \(x,y\), including the diagonal exponent pairs from \(a_0\). Thus a zero image has every coefficient zero. This proves injectivity and uniqueness of normal form. The inverse \(\eta^{-1}\) is explicit: group the monomials of an invariant polynomial according to whether \(i=j,\ i>j,\ i<j\), and apply the three expressions above. Both inverse composites follow from those monomial formulas.

The reflection induces the involution
\(\tau(U,V,W)=(V,U,W)\) of \(R\), with itself as inverse. A normal form is \(\tau\)-invariant exactly when \(a_r=b_r\) for every \(r\). Set
\(s=u+v=x^n+y^n\). Define polynomials \(P_r(S,T)\) by
\[
P_0=2,\qquad P_1=S,\qquad P_r=SP_{r-1}-TP_{r-2}\quad(r\geq2).
\]
The elementary identity
\(u^r+v^r=(u+v)(u^{r-1}+v^{r-1})-uv(u^{r-2}+v^{r-2})\)
proves \(u^r+v^r=P_r(s,w^n)\) by induction. Hence every full-group invariant belongs to \(\mathbb C[s,w]\), and these two generators are themselves invariant.

The map \(\mathbb C[S,W]\to B\), \(S\mapsto s,\ W\mapsto w\), is injective. To see this without an unstated independence claim, embed \(B\) in \(\mathbb C[x,x^{-1},w]\) by \(y\mapsto w/x\). This is injective because distinct monomials \(x^iy^j\) go to distinct Laurent monomials \(x^{i-j}w^j\). There \(s=x^n+w^n x^{-n}\). For a nonzero polynomial
\(F(S,W)=\sum_{j=0}^d f_j(W)S^j\), \(f_d\ne0\), the coefficient of the highest \(x\)-exponent \(nd\) in \(F(s,w)\) is \(f_d(w)\ne0\). It cannot be canceled by the terms of lower \(S\)-degree. Thus
\[
B^G=\mathbb C[s,w]\simeq\mathbb C[S,W].
\]
The explicit inverse takes a full invariant to its unique cyclic normal form, replaces each \(u^r+v^r\) by \(P_r(S,W^n)\), and retains the coefficient polynomials in \(W\). The forward substitution and the normal-form uniqueness prove both inverse identities.

The quotient maps and their comparison are now explicit:
\[
\pi_N:\mathbb A^2\to Y=\operatorname{Spec}R,\quad
(x,y)\mapsto(x^n,y^n,xy);
\]
\[
q:Y\to\mathbb A^2,\quad(U,V,W)\mapsto(U+V,W);
\]
\[
\pi_G=q\circ\pi_N:\mathbb A^2\to\mathbb A^2,\quad
(x,y)\mapsto(x^n+y^n,xy).
\]
The exact intermediate-ring presentation is
\[
R\simeq \mathbb C[S,W][U]/(U^2-SU+W^n).
\]
One map sends \(S\) to \(U+V\), \(W\) to \(W\), and the displayed \(U\) to \(U\). Its inverse sends \(V\) to \(S-U\). The relation becomes \(U(S-U)=W^n\), and direct substitution verifies both composites. In particular, \(q\) is finite free of degree two on coordinate rings, with its swap involution explicitly given above.

The map \(\pi_N\) is finite, since \(x,y\) are integral over its image by the monic equations \(x^n=u\), \(y^n=v\). Finitely many integral generators give a finite module: powers below their monic degrees span, by repeated reduction. The same argument applies to \(\pi_G\), since each of \(x,y\) satisfies
\(T^{2n}-sT^n+w^n=0\).

For complex points, the fibers of \(\pi_N\) are exactly \(N\)-orbits. When \(u\ne0\), choose a root \(x\) of \(x^n=u\) and put \(y=w/x\); all choices are \(\zeta^j x\), with inverse scaling of \(y\). When \(v\ne0\) the symmetric construction applies. When \(u=v=0\), the relation gives \(w=0\) and the only point is the origin. These constructions also show surjectivity onto \(Y\). The map \(q\) forgets the ordering of the two roots \(U,V\) of \(T^2-sT+w^n\). Over \(\mathbb C\) those roots exist, and swapping their order is \(\tau\). Combining this with the preceding explicit fiber description shows that the fibers of \(\pi_G\) are exactly the \(G\)-orbits. This is the concrete quotient comparison used in the correction.

\paragraph{All relative-invariant spaces.}
For signs or scalars \(\epsilon,\delta\), define
\[
B_{\epsilon,\delta}=\{f\in B:\rho^*f=\epsilon f,\ \sigma^*f=\delta f\}.
\]
A nonzero full-group semi-invariant has \(\epsilon^n=1\), \(\epsilon^2=1\), and \(\delta^2=1\), by the group relations. Conversely those assignments to the generators define a character, because the explicit normal forms and their multiplication satisfy the same relations. Put \(A=\mathbb C[s,w]\) and \(d=u-v=x^n-y^n\).

For odd \(n\), every character of \(G\) restricts trivially to \(N\), so
\[
B_{1,1}=A,\qquad B_{1,-1}=dA.
\]
The first equality was proved above. For the second, anti-invariance of the cyclic normal form gives \(a_0=0,\ b_r=-a_r\). Define
\(Q_1=1,\ Q_2=S,\ Q_r=SQ_{r-1}-TQ_{r-2}\).
Induction using the same two-variable identity gives
\(u^r-v^r=(u-v)Q_r(s,w^n)\).
This proves every anti-invariant is \(d\) times an element of \(A\). Multiplication by \(d\) is injective because \(B\) is a domain and \(d\ne0\). Its inverse on this subspace is the explicit normal-form procedure using the \(Q_r\).

The direct sum of all character spaces, with its usual multiplication, is the relative-invariant graded ring. For odd \(n\) it has the exact presentation
\[
A\oplus dA\simeq
\mathbb C[S,W,D]/(D^2-S^2+4W^n)\simeq R.
\]
The maps are \(S\mapsto u+v,\ D\mapsto u-v,\ W\mapsto w\), with inverse
\(U=(S+D)/2,\ V=(S-D)/2\).
They preserve the relations and compose to the identity. Distinct character spaces form a direct sum: applying the reflection to a zero sum of its plus and minus parts and subtracting, with \(2\) invertible, kills each part separately.

For even \(n=2m\), put \(a=x^m,\ b=y^m,\ f_+=a+b,\ f_-=a-b\). Then
\[
B_{1,1}=A,\quad B_{1,-1}=dA,\quad
B_{-1,1}=f_+A,\quad B_{-1,-1}=f_-A.
\]
To prove the last two equalities, a rotation-\(-1\) monomial has exponent difference congruent to \(m\) modulo \(2m\). Reflection plus or minus pairs it with the reversed monomial. Consequently every such relative invariant is a sum of terms
\[
w^j\bigl(x^{m+kn}\mathbin{\pm}y^{m+kn}\bigr),\qquad j,k\geq0.
\]
For \(k=0\) the bracket is \(f_\pm\). For \(k=1\) it is
\(f_+(s-w^m)\) in the plus case and \(f_-(s+w^m)\) in the minus case. For all \(k\geq2\), the brackets satisfy the recurrence with coefficients \(s\) and \(-w^n\), because \(x^{m+kn}=a^{2k+1}\), \(y^{m+kn}=b^{2k+1}\), \(a^2+b^2=s\), and \(a^2b^2=w^n\). Define
\[
T_0^\pm=1,\quad T_1^+=s-w^m,\quad T_1^-=s+w^m,\quad
T_k^\pm=sT_{k-1}^\pm-w^nT_{k-2}^\pm.
\]
Then each bracket equals \(f_\pm T_k^\pm\). This gives an explicit inverse to multiplication by \(f_\pm\) on the indicated eigenspace through its monomial-pair decomposition; injectivity follows from the domain property.

The four distinct characters give a direct sum. This can be seen concretely by the two commuting involutions on the character span, or by applying the four projections
\((1\pm\rho^*)(1\pm\sigma^*)/4\) on that span, where \(\rho^*\) has eigenvalues \(1,-1\). Their coefficients and the action on each character block verify the inverse projections.

The products are explicit:
\[
f_+^2=s+2w^m,\quad f_-^2=s-2w^m,\quad
f_+f_-=d,\quad d^2=s^2-4w^n,
\]
\[
df_+=f_-(s+2w^m),\qquad df_-=f_+(s-2w^m).
\]
The complete relative-invariant graded ring is
\[
\mathbb C[A_0,B_0,W]/(A_0B_0-W^m)
\longrightarrow B,\quad (A_0,B_0,W)\longmapsto(a,b,w).
\]
It maps onto the sum of the four spaces: \(a=(f_++f_-)/2\), \(b=(f_+-f_-)/2\), while all four spaces are generated over \(A\) by the displayed products. Injectivity and an explicit inverse follow from the same three-part monomial normal form as in the preceding invariant-ring calculation, now with exponent modulus \(m\). Thus this is a proved ring isomorphism.

For an additional exact group interpretation, the commutator subgroup is \(\langle\rho^2\rangle\). The commutator \(\rho\sigma\rho^{-1}\sigma\) equals \(\rho^2\), so that subgroup lies in the commutator subgroup. The quotient by \(\langle\rho^2\rangle\) is abelian, since rotation becomes equal to its inverse and hence commutes with the reflection. This gives the reverse inclusion. For odd \(n\), \(\langle\rho^2\rangle=N\), with inverse exponent to two given by Bézout. For even \(n=2m\), it has order \(m\) and the cyclic invariant ring just proved is \(\mathbb C[x^m,y^m,xy]\). The identity embeddings into \(B\) identify both presented character rings with \(B^{\langle\rho^2\rangle}\), and the monomial normal-form maps give their inverses.

\paragraph{The free locus and the complete torsor inverse.}
The relations \(\rho^n=1\), \(\sigma^2=1\), and
\(\sigma\rho\sigma=\rho^{-1}\) follow by substitution and reduce every
word to \(\rho^a\) or \(\rho^a\sigma\), \(0\leq a<n\).
These \(2n\) matrices are distinct: the diagonal matrices have
distinct first entries, the anti-diagonal matrices have distinct
upper-right entries, and a diagonal matrix differs from an
anti-diagonal one.  A reflection here means a nonidentity linear
map fixing a line pointwise.  The anti-diagonal map \(\rho^j\sigma\)
has eigenvectors \((\zeta^j,1)\) and \((-\zeta^j,1)\), with
eigenvalues \(1\) and \(-1\).  Their column determinant is
\(2\zeta^j\ne0\), so they form a basis and its fixed space is a line.
For a nonidentity diagonal normal form \(\rho^a\), both
\(\zeta^a-1\) and \(\zeta^{-a}-1\) are nonzero, so the fixed space
is zero.  The identity has \(\operatorname{rank}(g-I)=0\), whereas
each displayed reflection has \(\operatorname{rank}(g-I)=1\).
Thus the reflections are exactly \(\rho^j\sigma\),
\(j\in\mathbb Z/n\mathbb Z\). Its fixed-point equations are \(x=\zeta^j y\), \(y=\zeta^{-j}x\), equivalently the single line
\(L_j=\{x=\zeta^j y\}\).
Conjugation by \(\rho^a\) sends the reflection index \(j\) to \(j+2a\), and conjugation by \(\sigma\) sends \(j\) to \(-j\). These identities follow by multiplying the explicit matrices. For odd \(n\), multiplication by two is a bijection of \(\mathbb Z/n\mathbb Z\), so all reflections are conjugate. For even \(n\), parity is preserved by both operations, and any two indices of the same parity differ by \(2a\); thus there are precisely two reflection conjugacy classes, represented by \(\sigma\) and \(\rho\sigma\). The formula for every fixed line survives in both cases. The source's single-conjugacy-class wording needs this parity qualification.

Let
\[
\Delta=\bigcup_jL_j=V(d),\qquad d=x^n-y^n,\qquad
\delta=s^2-4w^n=d^2.
\]
The product factorization \(\prod_j(x-\zeta^j y)=x^n-y^n\) proves the equality of closed subsets. Each nonidentity rotation fixes only the origin: both eigenvalues differ from one, so its two fixed-coordinate equations force \(x=y=0\). The origin lies in \(\Delta\). The explicit fixed-line computation shows that no reflection fixes a point outside \(\Delta\). Hence \(G\) acts freely on
\(X^\circ=\operatorname{Spec}B^\circ\), where \(B^\circ=B[d^{-1}]\).

The corrected base and intermediate rings are
\[
A^\circ=\mathbb C[s,w,\delta^{-1}],\qquad
R^\circ=R[(U-V)^{-1}].
\]
The preimage of \(\operatorname{Spec}A^\circ\) is exactly \(X^\circ\), because \(\delta\) pulls back to \(d^2\); a square is a unit exactly when its base is a unit, with inverse \(d(d^2)^{-1}\). The presentation in the preceding invariant-ring calculation gives
\[
R^\circ\simeq A^\circ[U]/(U^2-sU+w^n).
\]
Its derivative is \(2U-s=U-V\), whose square is the unit \(\delta\). Thus it is a finite étale rank-two algebra: the monic quadratic gives the free basis \(1,U\), and the invertible derivative gives the zero relative-differential module and the standard monic étale presentation. The deck involution is the already-defined swap \(\tau\).

For the cyclic stage, the open sets \(D(U)\) and \(D(V)\) cover \(\operatorname{Spec}R^\circ\), since their ideal contains the unit \(U-V\). On \(D(U)\), one has the explicit isomorphism
\[
B^\circ_U\simeq R^\circ_U[X]/(X^n-U).
\]
The forward map takes \(X\) to \(x\). Its inverse takes \(x\) to \(X\) and \(y\) to \(W/X\); \(X\) is a unit because \(X^n=U\) is a unit. The relation \(Y^n=V\) follows from \(W^n=UV\), and the inverted difference is \(U-V\). All generator composites are the identity. The derivative \(nX^{n-1}\) is a unit over \(\mathbb C\), so this is finite étale of rank \(n\). On \(D(V)\) the analogous map adjoins an \(n\)-th root \(Y\) of \(V\), with \(x=W/Y\). This proves the cyclic stage is finite étale of rank \(n\), and their composition has rank \(2n\).

The actual principal-cover assertion is verified by an explicit inverse to the canonical map, not only by its degree and the pointwise free action. Put
\[
\Phi:B^\circ\otimes_{A^\circ}B^\circ\longrightarrow
\prod_{g\in G}B^\circ,\qquad
a\otimes b\longmapsto(a\,g^*b)_{g\in G}.
\]
In the tensor product, write \(x,y\) for the first-factor coordinates and \(X,Y\) for the second-factor coordinates, and \(u=x^n,\ v=y^n,\ w=xy\). The relations are
\(X^n+Y^n=u+v\) and \(XY=w\).
Therefore \(X^n\) satisfies \((X^n-u)(X^n-v)=0\), because \(X^nY^n=w^n=uv\).

Define the global orthogonal idempotents
\[
e_{\rm p}=\frac{X^n-v}{u-v},\qquad
e_{\rm s}=\frac{u-X^n}{u-v}.
\]
Their sum is one. Their product is zero by the quadratic relation just written; hence each squares to itself. On the first branch \(X^n=u\), \(Y^n=v\); on the second branch \(X^n=v\), \(Y^n=u\). This is the exact two-stage splitting that corresponds to whether the ordered roots are preserved or swapped.

On the first-factor open set \(D(u)\), the element \(x\) is a unit. In the first branch, \(X^n=x^n\), and the factors \(X-\zeta^j x\) have pairwise unit differences \(x(\zeta^i-\zeta^j)\). In the second branch the corresponding unit variable is \(Y\), with \(Y^n=x^n\). The complete CRT idempotents, indexed by the actual group normal forms, are
\[
e_{\rho^j}=\frac{e_{\rm p}}{n}
\sum_{k=0}^{n-1}\zeta^{-jk}(X/x)^k,
\]
\[
e_{\rho^j\sigma}=\frac{e_{\rm s}}{n}
\sum_{k=0}^{n-1}\zeta^{jk}(Y/x)^k.
\]
To verify their values, at the component \(g=\rho^\ell\) one has
\((X,Y)=(\zeta^\ell x,\zeta^{-\ell}y)\), so \(e_{\rm p}=1\), \(e_{\rm s}=0\), and the first finite geometric sum is \(\delta_{j\ell}\). At the component \(g=\rho^\ell\sigma\), one has
\((X,Y)=(\zeta^\ell y,\zeta^{-\ell}x)\), so \(e_{\rm p}=0\), \(e_{\rm s}=1\), and the second sum is \(\delta_{j\ell}\). The finite geometric sum is \(n\) for exponent difference zero modulo \(n\), and zero otherwise: multiplication by \(\zeta^e-1\ne0\) telescopes it to zero. This proves each displayed value directly.

These values also prove the needed ring decomposition directly. In the first idempotent branch, \(X\) is a unit and \(Y=w/X\), so the entire branch ring is the monic algebra in \(X\) with relation \(X^n-u\). In the second branch \(Y\) is a unit and \(X=w/Y\), giving the monic algebra in \(Y\) with relation \(Y^n-u\). The pairwise coprime linear factors give the CRT inverse; the displayed Fourier sums are its explicit Lagrange idempotents. Thus on \(D(u)\),
\[
(b_g)_{g\in G}\longmapsto
\sum_{g\in G}(b_g\otimes1)e_g
\]
is an inverse to \(\Phi\) in both directions.

On the other first-factor open set \(D(v)\), the analogous explicit idempotents are
\[
\widetilde e_{\rho^j}=\frac{e_{\rm p}}n
\sum_{k=0}^{n-1}\zeta^{jk}(Y/y)^k,\qquad
\widetilde e_{\rho^j\sigma}=\frac{e_{\rm s}}n
\sum_{k=0}^{n-1}\zeta^{-jk}(X/y)^k.
\]
The same evaluation and factorization argument proves the inverse there. The two inverses agree on the overlap because both are inverses of the same explicitly defined map \(\Phi\); composing one with \(\Phi\) and the other proves their equality. Since \(D(u),D(v)\) cover, the inverses glue. This establishes the full global algebra isomorphism \(\Phi\), and therefore the corrected \(G\)-torsor
\[
X^\circ\longrightarrow
\operatorname{Spec}\mathbb C[s,w,(s^2-4w^n)^{-1}].
\]

For the cyclic map on the same open set, the analogous canonical map indexed only by \(\rho^j\) is an isomorphism by the \(X^n-U\) or \(Y^n-V\) CRT calculation above. Its degree is \(n\), and its base is \(R^\circ\). The exact map from that intermediate base to the full quotient is the rank-two \(q\). These proved maps retain the source's surface as the cyclic intermediate quotient and replace the misidentified full-group quotient and principal-bundle base by their correct versions.
\end{proof}

\paragraph{Exact transport of the interpolation method.}
In the preceding cyclic branch on \(D(u)\), the maps
\[
\mathbb C[t]/(t^n-1)\otimes_{\mathbb C} B^\circ_u
\longrightarrow B^\circ_u[X]/(X^n-u),
\qquad t\longmapsto X/x,
\]
and \(X\mapsto xt\) are inverse \(B^\circ_u\)-algebra maps.
The relation is preserved because \(x^n=u\), and substitution on
the generators proves both composites.  The second branch uses
\(t\mapsto Y/x\) and \(Y\mapsto xt\); the opens over \(D(v)\) use
the identical formulas with \(y\) as the invertible coordinate.
Thus the source interpolation at the complex nodes \(\zeta^j\)
is transported to the four displayed local algebras by actual
inverse generator maps.

For these nodes, the source Lagrange polynomial and the displayed
Fourier polynomial are equal:
\[
\prod_{\ell\ne j}\frac{t-\zeta^\ell}{\zeta^j-\zeta^\ell}
=\frac1n\sum_{k=0}^{n-1}\zeta^{-jk}t^k.
\]
Both have degree less than \(n\) and values \(\delta_{ij}\) at all
\(\zeta^i\); their difference is zero by division by the \(n\)
distinct linear factors.  The conjugate coefficients in Temme's
complex Fourier inverse are precisely \(\zeta^{-jk}\), since
\(\zeta=e^{2\pi i/n}\).  Multiplication by the first-stage
idempotents \(e_{\rm p},e_{\rm s}\), and the sign changes forced
by the actual group normal forms, gives exactly the torsor
idempotents above.  For the Chinese remainder comparison, the
ideals \((X-\zeta^j x)\) have pairwise unit differences, so the
Stacks lemma applies to exactly those ideals and its inverse
\(\sum_j a_jb_j\) is the displayed sum with the Fourier idempotents.

The entire quotient, character-module and torsor package here is
a coordinate repair of the cited example.  The human sources cited cover its invariant algebra, relative models, interpolation and Chinese remainder components.

\subsection{Conrad's reflection classes qualify the dihedral example}
\label{c22:source-reflection-section}

Example~2.22 also describes all reflections as conjugates of the
chosen reflection \cite[Example~2.22, p.~20]{BrionKraftSchwarzLunaSliceC5}.
Keith Conrad proves the parity distinction in \emph{Dihedral Groups}
\cite[Theorem~4.1, pp.~7--9]{KeithConradDihedralC5}.
For the commutator subgroup in both parities see
his Appendix~A
\cite[Theorem~A.1 and Remark~A.2, p.~9]{KeithConradDihedralC5}.

Conrad lists the \(2n\) distinct elements of \(D_n\) in
Theorem~2.6, p.~4. They are \(r^j s^\epsilon\) with
\(j\in\mathbb Z/n\mathbb Z\) and \(\epsilon\in\{0,1\}\).
His Theorem~3.1, p.~5, gives \(srs=r^{-1}\).
The mutually inverse maps
\[
r^j s^\epsilon\longmapsto\rho^j\sigma^\epsilon,\qquad
\rho^j\sigma^\epsilon\longmapsto r^j s^\epsilon
\]
preserve multiplication: on both sides its exponent coordinates
are
\[
(j,\epsilon)(k,\eta)
=\bigl(j+(-1)^\epsilon k,\ \epsilon+\eta\bmod2\bigr).
\]
Uniqueness of the two sets of normal forms proves well-definedness
and both inverse identities.  Consequently they transport
conjugation and its classes, not merely the group orders.

\paragraph{A local exponent correction in the cited proof.}
\label{c22:sf-conrad-commutator-exponent:argument}
The actual printed p.~9 of Conrad's notes, Theorem~A.1, Case~2,
contains \(r^{i+1}\) in the penultimate expression.  Its preceding
expression and the relation \(sr^a=r^{-a}s\) give the full corrected
calculation
\[
\begin{aligned}
[r^i,r^js]
 &=r^i(r^js)r^{-i}(r^js)\\
 &=r^{i+j}s r^{j-i}s\\
 &=r^{i+j}r^{-(j-i)}ss=r^{2i}.
\end{aligned}
\]
The printed \(r^{i+1}\) fails at \(i=j=0\): it gives \(r\), while
\([1,s]=1\) and \(r\ne1\) for \(n\geq3\).  Replacing that exponent
by \(i+j\) repairs the line and preserves Theorem~A.1 and its
commutator-subgroup conclusion.  The proof above establishes that
conclusion directly as well.  This note concerns that one
intermediate exponent.

\begin{proposition}[Conrad's reflection classes in the Brion--Kraft--Schwarz example]
\label{c22:sf-bks-reflections:argument}
Let \(n\geq3\), \(\zeta=e^{2\pi i/n}\), and let
\(G\) be generated on \(\mathbb C^2\) by
\(\rho(x,y)=(\zeta x,\zeta^{-1}y)\) and \(\sigma(x,y)=(y,x)\).
The reflections are exactly \(\rho^j\sigma\),
\(j\in\mathbb Z/n\mathbb Z\), with fixed line
\[
L_j=\{x=\zeta^j y\}.
\]
Conjugation by \(\rho^a\) sends \(j\) to \(j+2a\), and
conjugation by \(\sigma\) sends \(j\) to \(-j\).
For odd \(n\) all these reflections form one conjugacy class.
For even \(n\) they form exactly the two classes indexed by even
and odd \(j\), represented by \(\sigma\) and \(\rho\sigma\).
The complete fixed-line list remains valid for both parities.
\end{proposition}

\begin{proof}
\label{c22:sf-bks-reflections:proof}
Among nonidentity elements,
precisely the anti-diagonal ones
fix a line pointwise.
Indeed, \(\rho^j\sigma\) fixes
\((x,y)\) exactly when
\(x=\zeta^jy\), whereas
a nonidentity rotation fixes
only the origin.
From the multiplication law above,
conjugation by \(\rho^a\) adds
\(2a\) to \(j\), and
conjugation by \(\sigma\)
negates \(j\).
The orbit of \(j\) is therefore
its coset modulo \(2(\mathbb Z/n\mathbb Z)\),
since \(-j=j-2j\).
This gives a single class for odd \(n\)
and the two parity classes
for even \(n\).

\end{proof}

This is the reflection portion of Conrad's human theorem under the
proved normal-form isomorphism.  In particular, the even case
requires two classes in the cited example.  At \(n=4\), the
conjugates of \(\sigma\) have indices \(0,2\), whereas
\(\rho\sigma\) has index \(1\); the displayed conjugation formulas
prove the failure of the parity-free reading.  The correction
retains all the printed reflection axes and makes no assertion
about any other example or the general slice theorem.
\endgroup
\chapter[Grothendieck's conics and Godsil's theorem]{Grothendieck's orbits have a unique conic beyond four vertices by Godsil's theorem}
\label{c23:affine-conic-chapter}

Grothendieck's regular affine orbit has a unique circumscribed conic exactly
when it contains at least five vertices.  In his canonical parameter this
means \(\alpha\notin\{0,-1\}\), over every field.  The triangle has parameter
\(-1\), and the square has parameter \(0\).  This corrects the exceptional
value \(1\) in the marginal note on cote~78, scan~98.  The proof
also computes the polynomial kernel over every commutative ring, including
its torsion at exceptional parameters.  Godsil's five-point theorem gives
the corresponding field result through an explicit four-point arc and a
pencil of conics.  The Vandermonde formula gives the determinant in split
coordinates, and the affine change of coordinates supplies its exact
additional discriminant factors.  Every comparison below includes its
inverse, so the repeated-root cases retain their direct affine calculation.

The methods are coefficient extraction in Grothendieck's canonical affine
coordinates, the pencil construction in Godsil's Lemma~5.4.3, and
Vandermonde's determinant formula in the accounts of Lynn and of Roy,
Olver, Askey, Wong, and Reinhardt
\citep[scans~90--100]{GrothCote78}
\citep[printed p.~53]{GodsilFiniteGeometryC5}
\citep{LynnVandermondeC5,RoyEtAlDLMFDeterminantsC5}.

\sourcecredit{The manuscript already asserts the invariant quadratic on
scans~97--98 and conic uniqueness on scans~68, 74, and 98
\citep{GrothCote78}. Compare also the two coordinate systems
in \citet[scans~12--14 and 19]{GrothCote77}.}

\section{Five vertices determine the full quadratic kernel}
\label{c23:kernel-section}

Let \(R\) be a commutative ring and let \(\alpha\in R\).  Define
\[
 u_\alpha(x,y)=(1+\alpha x-y,x),\qquad
 s(x,y)=(y,x),\qquad t(x,y)=(1+\alpha y-x,y).
\]
The inverse is \(u_\alpha^{-1}(x,y)=(y,1+\alpha y-x)\).
Direct substitution gives \(s^2=t^2=1\), \(u_\alpha=ts\), and
\(u_\alpha^{-1}=s u_\alpha s\).  Put
\[
\begin{gathered}
 p_i=u_\alpha^i(0,0),\quad
 S_\alpha=\{p_i:i\in\mathbb Z\},\quad
 \\
 V_R=R[x,y]_{\le2},\quad
 f_\alpha=x^2-x+y^2-y-\alpha xy.
\end{gathered}
\]
Evaluation on the actual orbit defines
\[
 \operatorname{ev}_\alpha:V_R\longrightarrow R^{S_\alpha},
 \qquad F\longmapsto(P\longmapsto F(P)),
 \qquad K_R=\ker(\operatorname{ev}_\alpha).
\]
Here \(R^{S_\alpha}\) is the module of all functions on that set.  The
five marked vertices are
\[
 p_0=(0,0),\quad p_1=(1,0),\quad p_{-1}=(0,1),\quad
 p_2=(1+\alpha,1),\quad p_{-2}=(1,1+\alpha).
\]

\begin{proposition}[Grothendieck's invariant quadratic and the integral five-vertex kernel]
\label{c23:quadratic-kernel}
The common fixed submodule of \(V_R\) under \(s\) and \(t\) is
\[
 V_R^{\langle s,t\rangle}=R\cdot1\oplus R\cdot f_\alpha.
\]
The map \((h,a)\mapsto h+af_\alpha\) has inverse
\(F\mapsto([1]F,[x^2]F)\).  The polynomial \(f_\alpha\) vanishes
on \(S_\alpha\), and its homogeneous part
\(g_\alpha=x^2+y^2-\alpha xy\) satisfies
\(g_\alpha(p_i-p_{i-1})=1\) for every integer \(i\).

Vanishing at the five marked vertices is equivalent to vanishing on the
whole orbit.  More precisely, the mutually inverse coordinate maps
\[
 (a,b,c)\longmapsto a(x^2-x)+bxy+c(y^2-y),\qquad
 F\longmapsto([x^2]F,[xy]F,[y^2]F)
\]
identify \(K_R\) with
\[
 \left\{(a,b,c)\in R^3:
 (\alpha+1)(\alpha a+b)=0,\quad
 (\alpha+1)(b+\alpha c)=0\right\}.
\]
All formulas hold over the stated ring without division by a parameter.
\end{proposition}

\sourcecredit{The first assertion and the edge normalization are stated
by Grothendieck on scans~97--98; the coefficient step for the
second generating involution is left unexpanded there
\citep{GrothCote78}.  }

\begin{proof}
\label{c23:quadratic-kernel:proof}
The following coefficient identity is valid over every commutative ring
\(R\), for \(\alpha\in R\).  Start with
\[
 F=ax^2+bxy+cy^2+dx+ey+h.
\]
Pullback by \(s\) acts on its coefficient tuple by the involution
\[
 (a,b,c,d,e,h)\longmapsto(c,b,a,e,d,h).
\]
This map is its own inverse.  Its fixed tuples satisfy exactly
\(c=a\) and \(e=d\), hence
\[
 F=a(x^2+y^2)+bxy+d(x+y)+h.
\]
For this polynomial, direct expansion gives
\begin{align*}
 F\circ t-F={}&(a+d)-2(a+d)x+(2a\alpha+b+d\alpha)y\\
 &+(a\alpha^2+b\alpha)y^2-2(a\alpha+b)xy.
\end{align*}
The constant coefficient gives \(d=-a\).  Substitution in the coefficient
of \(y\) gives \(b=-a\alpha\).  Every other coefficient then vanishes.
Conversely these two relations make the displayed difference zero.
Therefore the exact mutually inverse coordinate maps for the common
fixed polynomials are
\[
 R^2\longrightarrow V_R^{\langle s,t\rangle},\quad
 (h,a)\longmapsto h+a f_\alpha,
 \qquad
 F\longmapsto([1]F,[x^2]F).
\]
Here \([m]F\) denotes the coefficient of the monomial \(m\).
No division by \(2\), \(\alpha\), or another parameter was used.
Since \(u_\alpha=ts\), the polynomial \(f_\alpha\) is invariant under
\(u_\alpha\).  Its value at \(p_0\) is zero, so it vanishes on all
\(S_\alpha\), including negative powers, using the explicit inverse.

For completeness, write
\(A_\alpha=\left(\begin{smallmatrix}\alpha&-1\\1&0\end{smallmatrix}\right)\)
for the linear part of \(u_\alpha\) and
\(g_\alpha(x,y)=x^2+y^2-\alpha xy\).  Expanding
\(g_\alpha(\alpha x-y,x)\) gives \(g_\alpha(x,y)\).
Moreover
\(p_i-p_{i-1}=A_\alpha^{i-1}(1,0)\), by taking successive differences in
the affine recurrence, and the same identity for negative indices uses
the inverse of \(A_\alpha\), whose determinant is \(1\).
Consequently \(g_\alpha(p_i-p_{i-1})=1\) for every integer \(i\).
This explicitly verifies the edge normalization written on physical
page \(98\).

For
\(F=ax^2+bxy+cy^2+dx+ey+f\), vanishing at \(p_0,p_1,p_{-1}\)
is exactly \(f=0,d=-a,e=-c\).  Thus the mutually inverse maps
between this kernel and \(R^3\) are
\[
 (a,b,c)\longmapsto a(x^2-x)+bxy+c(y^2-y),\qquad
 F\longmapsto ([x^2]F,[xy]F,[y^2]F).
\]
Both composites are the identity by coefficient extraction.  The
other two evaluations are
\[
 F(p_2)=(\alpha+1)(\alpha a+b),\qquad
 F(p_{-2})=(\alpha+1)(b+\alpha c).
\]
Consequently their common kernel is identified, by those same
inverse coefficient maps, with
\[
 K_R=\{(a,b,c)\in R^3:
 (\alpha+1)(\alpha a+b)=0,
 \ (\alpha+1)(b+\alpha c)=0\}.
\]
These are universal identities; no division or field change has
been used.

In fact these five conditions are exactly vanishing on the whole
integer orbit.  Write
\[
 t=\alpha a+b,\qquad h=c-a,
 \qquad E=(\alpha+1)t,\qquad H=\alpha(\alpha+1)h.
\]
The displayed conditions are equivalent to \(E=H=0\), since the
second evaluation is \(E+H\).  Direct expansion gives
\[
 \begin{split}
 F\circ u_\alpha={}&(\alpha t+c)(x^2-x)
              +(-\alpha a-t)xy+a(y^2-y)+Ex.
 \end{split}
\]
For \((a,b,c)\in K_R\) the last term is zero.  Its new triple is
\[
 (a',b',c')=(\alpha t+c,-\alpha a-t,a),
 \quad t'=(\alpha^2-1)t+\alpha h,
 \quad h'=-h-\alpha t.
\]
Hence
\[
 E'=(\alpha^2-1)E+H=0,
 \qquad H'=-H-\alpha^2E=0.
\]
This proves closure under pullback by \(u_\alpha\).  Pullback by \(s\)
sends \((a,b,c)\) to \((c,b,a)\) and exchanges the two displayed
evaluation conditions, so it also preserves the kernel.  The
identity \(u_\alpha^{-1}=s u_\alpha s\) proves closure under the inverse pullback.
Therefore every positive or negative iterate of the pullback of a
kernel polynomial still vanishes at \(p_0\).  This is precisely
\(F(p_j)=0\) for all integers \(j\).  Conversely, vanishing on the
whole orbit includes the five marked values.  We have proved both
directions over the stated arbitrary ring.
\end{proof}

\paragraph{The five substitutions on cote~77.}\label{c23:five-substitutions}%
The order \(0,1,-1,2,-2\) of scan~19 puts the first three
vertices at the origin and the coordinate vectors. Thus for
the linear terms \(ux+vy\) of that sheet one has
\(u=-a,\ v=-c\). At the final two vertices the mixed term
contributes \(b(1+\alpha)\) each time. This gives the two
factors in Proposition~\ref{c23:quadratic-kernel}, with the
last evaluation at \(s_{-2}\). In \(R\) one may cancel \(1+\alpha\)
if multiplication by it is injective. Excluding triangles on every
fiber requires this factor to be a unit. No splitting is needed.
The margin normalizes the homogeneous part on differences. Already
at the first edge \(g_\alpha(1,0)=1\) and \(f_\alpha(1,0)=0\).
Compare \citet[scans~14 and~19]{GrothCote77},
\citet[K77-02, S19a--b and R4]{IVMarkedReadings},
\citet[scan~19]{IVMarkedCorrections} and
\citet[items~2023, 2030--2031 and 2035]{IVMarkedDossier}.

\paragraph{When does uniqueness survive a change of ring?}
\label{c23:kernel-change}
Write \(\operatorname{Ann}(s)=\{\lambda\in R:\lambda s=0\}\).
In coordinates \(a,t=b+\alpha a,h=c-a\) the last two evaluations
are \((1+\alpha)t\) and \((1+\alpha)t+\alpha(1+\alpha)h\).
Thus the answer of Proposition~\ref{c23:quadratic-kernel} takes the form
\begin{equation}\label{c23:eq-kernel-change}
 K_R=R f_\alpha
 \oplus \operatorname{Ann}(1+\alpha)\,xy
 \oplus \operatorname{Ann}\bigl(\alpha(1+\alpha)\bigr)(y^2-y).
\end{equation}
The three summands are independent by their coefficients of
\(x^2,xy,y^2\), in that order. The kernel consists of multiples of
\(f_\alpha\) precisely when multiplication by \(\alpha(1+\alpha)\)
is injective. For this to hold after \emph{every} change of ring,
the product must be a unit. Indeed a nonunit becomes zero in some
residue field. On the unit open, a multiple whose equation is
nonzero on every geometric fiber has a unit as its scalar, by the
same residue-field test applied to its coefficient of \(x^2\).

Take \(\alpha=2\) over \(\Z\). The extra summands vanish.
Over \(\Z/8\Z\) the equations
\[
             f_2=0,\qquad f_2+4(y^2-y)=0
\]
both contain the orbit. They even agree as tests on every pair
of residues, since \(y^2-y\) is always even. Yet they define
different closed subschemes. Division by \(f_2\), monic of degree
two in \(x\), leaves the nonzero remainder \(4(y^2-y)\) in
the second polynomial. Thus taking the kernel after changing
the base can give more equations than extending the original kernel.
For the invariant equation and its side intersections over the
same base see \eqref{rf:eq-side-conic}.

\subsection{Which forms on translations extend to the plane?}
\label{c23:relative-forms}

On cote~77, scan~18, Grothendieck passes from equations on the
plane to forms on its space of translations. After the split
calculation he leaves \(\alpha=2,-2\) and a varying \(\alpha\)
for further study \citep{GrothCote77}. This distinction matters
already for a square. See \citet[K77-02, U18, P18 and Q18]{IVMarkedReadings}
and \citet[item~2022 and Problem~1005]{IVMarkedDossier}.
We give both calculations in the coordinates of
Proposition~\ref{c23:quadratic-kernel}. On translations \(s\)
is still the swap, while \(t\) becomes
\[
                        t_0(x,y)=(\alpha y-x,y).
\]
On the plane the constant \(1\) in \(t(x,y)\) changes the answer.

\paragraph{The metric of the square.}\label{c23:metric-square}%
Which metric does flag transitivity recover on cote~78,
scan~53 \citep{GrothCote78}? The fixed binary forms are
\begin{equation}\label{c23:eq-fixed-binary}
       a g_\alpha+rxy,\qquad 2r=\alpha r=0 .
\end{equation}
Only those with \(r=0\) are the degree-two part of a fixed
polynomial of degree at most two on the plane.
Indeed in the edge basis of Theorem~\ref{qrd:thm-invariant-forms}
take \(a_0=(1,0)\), \(a_1=(-1,1)\). The reflections in order
are \(t_0,s\), with \(\beta_0=2+\alpha\). Substituting
\(x=z_0-z_1,\ y=z_1\) gives the coefficients there with
\(c=a,\ d=-r\). Now apply Theorem~\ref{awc:thm-ambient-invariants}
or take the top degree in Proposition~\ref{c23:quadratic-kernel}.

For \(\alpha=0\) over \(\mathbf F_2\) the orbit, in order, is
\((0,0),(1,0),(1,1),(0,1)\). Rotation and reversal act
transitively on the eight flags. Every symmetry preserving this
cycle induces one of these eight permutations, and its affine
map is determined by the vertices. Yet \(xy\) and
\(x^2+y^2+xy\) are independent invariant forms with the
\emph{same nonsingular polar form}. Even the two forms
\(x^2+y^2\) and \(x^2+y^2+xy\) agree on every edge vector,
taking value one. Their polar forms differ. It is the
extension to a fixed equation through the vertices, with edge
value one for its quadratic part, that selects \(f_\alpha\).
This separates the possible meanings of metric in
\citet[K78-04, P53]{IVK78Forms} and
\citet[item~2264 and Problem~1020]{IVMarkedDossier}.

\begin{proposition}[Relative quadratic forms in the two representations]
\label{c23:relative-coefficients}
Let \(R\) be any commutative ring, \(\alpha\in R\), and
\(\epsilon^2=\delta^2=1\) in \(R\). Prescribe the multipliers
\(\epsilon,\delta\) for the swap and the other reflection,
respectively. Write \(E=1-\epsilon,\ D=1-\delta\).

\smallskip
\noindent\emph{Translations.}
All solutions of \(q\circ s=\epsilon q,\ q\circ t_0=\delta q\)
among homogeneous binary quadratics are given uniquely by
\begin{equation}\label{c23:eq-relative-binary}
 \begin{aligned}
 q&=ax^2+bxy+\epsilon ay^2,\qquad r=b+\alpha a,\\
 Da&=Eb=0,\qquad (1+\delta)r=\alpha r=0.
 \end{aligned}
\end{equation}

\noindent\emph{Plane.}
All solutions of \(F\circ s=\epsilon F,\ F\circ t=\delta F\)
in \(V_R\) are given uniquely by
\begin{equation}\label{c23:eq-relative-affine}
 \begin{aligned}
 F={}&a\big(x^2-x+\epsilon(y^2-y)-\alpha xy\big)\\
     &+h\big(1-D(x+y)+(\alpha+2)Dxy\big),\\
 Da={}&Eh=0,\qquad \alpha Ea=\alpha(\alpha+2)Dh=0 .
 \end{aligned}
\end{equation}
Thus a binary solution extends with these multipliers precisely
when \(\alpha Ea=0\) and
\(r=(\alpha+2)Dh\) for some \(h\) killed by \(E\).
For a stable line which is a direct summand, take these formulas
locally, with \((a,b)=R\) or \((a,h)=R\), respectively, and
identify generators differing by a unit.
\end{proposition}

\begin{proof}\leavevmode\phantomsection
\label{c23:relative-proof}
The swap determines the coefficient of \(y^2\) and gives
\(Eb=0\). Comparing \(x^2,xy,y^2\) under \(t_0\) gives successively
\[
       Da=0,\qquad 2\alpha a+(1+\delta)b=0,\qquad
       \alpha(\alpha a+b)+\epsilon Da=0.
\]
Use \((1+\delta)a=2a\) to obtain the binary assertion.

Write \(F=q+dx+ey+h\). The swap further gives
\(e=\epsilon d,\ Eh=0\). The constant and \(x\) terms under \(t\)
give \(d=-a-Dh\) and \((1+\delta)d=-2a\), the latter automatic
since \((1+\delta)D=0\). The \(y\) term gives
\[
                2\alpha a+b+\alpha d+De=0.
\]
Here \(De=-2Dh\), since \(Da=0,\ Eh=0,\ D^2=2D\).
Consequently \(r=(\alpha+2)Dh\). In the binary conditions
\(Eb=0\) now reduces to \(\alpha Ea=0\), and
\((1+\delta)r=0\) holds automatically. These reversible comparisons
give the second formula and the extension test. In each formula
all coefficients lie in the ideal generated by the indicated
two, which themselves occur as coefficients. This proves the
line assertion, since each involution acts on a stable line by
a scalar squaring to one. Rescaling the generator leaves both
multipliers unchanged.
\end{proof}

\paragraph{Reading the exceptional fibers.}\label{c23:exceptional-readings}%
Over a field, for \(\alpha\ne0\) equation~\eqref{c23:eq-relative-binary}
forces \(r=0\), and a nonzero solution forces both multipliers
to be one. At \(\alpha=2,-2\) in odd characteristic or
characteristic zero this gives \((x-y)^2,(x+y)^2\), respectively.
On the plane there is one further line at \(-2\), generated
by \(1-2(x+y)\), with multipliers \(1,-1\). Its homogenization
to degree two contains the line at infinity. At \(2\) the
fixed pencil exhausts the answer in these characteristics.

At zero with \(2\) invertible in the field the binary lines
are generated by \(x^2+y^2,x^2-y^2,xy\). The last two extend
by \(x^2-x-y^2+y\) and \((1-2x)(1-2y)/4\), respectively.
Indeed a nonzero \(a\) forces \(\delta=1,\ b=0\), while a nonzero
\(b\) forces \(\epsilon=1,\ \delta=-1\). This is the square of
\S\ref{c22:stable-over-base} in the vertex chart. In characteristic
two the two exceptional parameters coincide at zero and the only
field multipliers are one. Formula~\eqref{c23:eq-fixed-binary}
then gives the two-dimensional space above.

The coefficient equations work after every base change. The
module of solutions need not commute with reduction. For example
at \(\alpha=2\) the line of \(xy\) over \(\mathbf F_2\) has no
stable binary lift over \(\Z/4\Z\), even allowing both multipliers
to vary. Such a lift would have \(b\) odd and \(a\) even, hence
\(r\) a unit, contrary to \(2r=0\). Conversely over \(\Z/4\Z\)
one must allow \(\epsilon=-1\) even though its residue is one.
With \(\delta=1\), \(x^2-2xy-y^2\) is such a form, and
\eqref{c23:eq-relative-affine} extends it with \(h=0\).

\section{The triangle, the square, and the unique conic}
\label{c23:field-conic-section}

For a field \(k\), a circumscribed conic means the closed affine subscheme
with equation a nonzero \(F\in K_k\), or its homogeneous projective
equation.  Equations differing by a scalar in \(k^\times\) define the
same conic.  The exact converse and the homogenization maps are proved
below.

\begin{theorem}[Grothendieck's conic criterion and Godsil's five-point theorem]
\label{c23:unique-conic}
For every field \(k\) and every \(\alpha\in k\), the complete quadratic
evaluation kernel is
\[
 K_k=
 \begin{cases}
 k f_\alpha,&\alpha\notin\{0,-1\},\\[2pt]
 k(x^2-x)\oplus k(y^2-y),&\alpha=0,\\[2pt]
 k(x^2-x)\oplus kxy\oplus k(y^2-y),&\alpha=-1.
 \end{cases}
\]
The inverse coordinates are the indicated square and mixed coefficients.
The three corresponding spaces of conic equations up to scalar are
\(\mathbb P^0(k)\), \(\mathbb P^1(k)\), and \(\mathbb P^2(k)\).
The orbit has respectively at least five, exactly four, and exactly three
distinct vertices.  Thus the orbit has a unique circumscribed conic
exactly for \(\alpha\notin\{0,-1\}\), equivalently exactly when
\(|S_\alpha|\ge5\), allowing an infinite orbit.

The five-by-five evaluation matrix with rows
\((p_0,p_1,p_{-1},p_2,p_{-2})\) and columns \((1,x,y,x^2,xy)\)
has determinant
\[
 D_{\mathrm{aff}}(\alpha)=\alpha(\alpha+1)^2.
\]
For \(\alpha\notin\{0,-1\}\), the four projective vertices
\([p_1:1],[p_{-1}:1],[p_2:1],[p_{-2}:1]\) form a \(4\)-arc.
In Godsil's pencil construction their two opposite-line quadratics may
be chosen as
\[
 P=(X+Y-Z)(X+Y-(\alpha+2)Z),\qquad Q=(X-Z)(Y-Z).
\]
The conic through the fifth point \([0:0:1]\) is exactly
\[
 P-(\alpha+2)Q
 =X^2+Y^2-\alpha XY-XZ-YZ=H(f_\alpha).
\]
The maps between the affine and homogeneous equations are
\(H(F)=Z^2F(X/Z,Y/Z)\) and \(G\mapsto G(x,y,1)\), in both directions.
\end{theorem}

\sourcecredit{Grothendieck states the large-orbit uniqueness on physical
pp.~68, 74, and 98.  Godsil's Lemma~5.4.3, printed p.~53, states the
whole five-point uniqueness theorem for a set containing a \(4\)-arc;
his field convention is explicit on printed pp.~47 and 52, and the
arc definition is on printed p.~22
\citep{GrothCote78,GodsilFiniteGeometryC5}.  The pencil below is
exactly his construction with the displayed four points and homogeneous
equations.  The full integral kernel in the preceding proposition also
gives all exceptional coefficients directly.}

\begin{proof}
\label{c23:unique-conic:proof}
Vanishing at \(p_0,p_1,p_{-1}\) is equivalent to the unique expression
\[
 F=a(x^2-x)+bxy+c(y^2-y).
\]
Indeed evaluation at \((0,0)\) gives the constant coefficient zero;
evaluation at \((1,0)\) and \((0,1)\) gives the linear coefficients
\(-a\) and \(-c\).  The inverse coordinate map extracts
\(([x^2]F,[xy]F,[y^2]F)=(a,b,c)\).
The next two evaluations are
\[
 F(p_2)=(\alpha+1)(\alpha a+b),\qquad
 F(p_{-2})=(\alpha+1)(b+\alpha c).
\]
Thus the complete answer is
\[
 K_k=
 \begin{cases}
 k f_\alpha,&\alpha\notin\{0,-1\},\\[2pt]
 k(x^2-x)\oplus k(y^2-y),&\alpha=0,\\[2pt]
 k(x^2-x)\oplus kxy\oplus k(y^2-y),&\alpha=-1.
 \end{cases}
\]
For the first branch, both \(\alpha\) and \(\alpha+1\) are nonzero field
elements.  The two equations give \(b=-\alpha a\) and \(c=a\).
The result from the five points is therefore already \(k f_\alpha\),
and the preceding invariant-polynomial calculation proves that every such polynomial vanishes on the entire
orbit.  The coordinate isomorphism is \(a\mapsto af_\alpha\), with
inverse \(F\mapsto[x^2]F\).

For \(\alpha=0\), direct iteration gives exactly the four distinct
points
\[
 (0,0),\ (1,0),\ (1,1),\ (0,1)
\]
and returns to \((0,0)\).  The fourth evaluation forces \(b=0\).
The displayed two polynomials vanish on all four points.  Their
coordinate map has inverse \(F\mapsto([x^2]F,[y^2]F)\).
For \(\alpha=-1\), direct iteration gives exactly the three distinct
points
\[
 (0,0),\ (1,0),\ (0,1)
\]
and returns to \((0,0)\).  The three displayed polynomials vanish on
these points, and the inverse coordinate map is
\(F\mapsto([x^2]F,[xy]F,[y^2]F)\).
This proves every inclusion and every inverse in all three branches.

For \(\alpha\notin\{0,-1\}\), write \(A=\alpha+1\), so
\(A\ne0,1\).  The first three marked points are the affine frame.
The point \((A,1)\) differs from \((0,0)\) and \((1,0)\) in its
second coordinate, and from \((0,1)\) in its first coordinate.
The point \((1,A)\) differs from \((0,0)\) and \((0,1)\) in its
first coordinate, and from \((1,0)\) in its second coordinate.
The two last points differ because \(A\ne1\).  Thus all five are
distinct.  The exact exceptional orbit lists already prove the reverse
cardinality assertions.  This establishes the stated equivalence with
at least five vertices without using a formula for the order of the
rotation.

Every nonzero member of \(K_k\) has degree exactly \(2\): its
coefficients of \(x^2,xy,y^2\) cannot all vanish in any of the displayed
independent bases.  The embedded affine conic defined by such an \(F\)
is \(\operatorname{Spec}(k[x,y]/(F))\).  Two such conics have the same
defining ideal exactly when their polynomials differ by a nonzero scalar.
In detail, \(G=\lambda F\) with \(\lambda\in k^\times\) gives identical
ideals and the identity map on the quotient in both directions.  Conversely
\((F)=(G)\) gives \(F=AG\), \(G=BF\) for polynomials \(A,B\).
Since \(k[x,y]\) is a domain and \(F\ne0\), this implies \(AB=1\).
The total-degree equality for products then makes \(A\) and \(B\)
nonzero constants, giving the asserted scalar and its inverse.

The homogenization map
\[
 H:V_k\longrightarrow k[X,Y,Z]_2,\qquad
 H(F)=Z^2F(X/Z,Y/Z)
\]
is a linear isomorphism, with inverse \(G\mapsto G(x,y,1)\).
Its formula means monomial homogenization, so no localization is needed
to define it.  It sends the affine vertex \((a,b)\) to evaluation at
\([a:b:1]\).  Scalar-equivalent equations give the same projective
conic; equal projective conics restrict to equal affine conics on
\(Z\ne0\), and the previous paragraph gives scalar equivalence.
Consequently the projective conic statement has the same parameter
spaces \(\mathbb P(K_k)\), with the displayed maps in both directions.

In particular there is exactly one conic through the whole vertex set
precisely for \(\alpha\notin\{0,-1\}\). Neither \(2\) nor \(-2\)
needs a separate exclusion. Uniqueness allows a reducible conic.
For instance, over \(\mathbb Q\) at \(\alpha=-2\) we get
\(f_{-2}=(x+y)(x+y-1)\).
The extra factors in the split determinant below record where
the change of coordinates fails.

Order the five rows by \((p_0,p_1,p_{-1},p_2,p_{-2})\), and use the five
columns \((1,x,y,x^2,xy)\).  Their evaluation determinant is
\[
 D_{\mathrm{aff}}(\alpha)=\alpha(\alpha+1)^2.
\]
Here is a direct determinant calculation.  Replace the fourth column
by \(x^2-x\).  The first three rows in the first three columns have
determinant \(1\); subtraction of their multiples from the last two
rows leaves in the last two columns the matrix
\[
 \begin{pmatrix}
 \alpha(\alpha+1)&\alpha+1\\
 0&\alpha+1
 \end{pmatrix}.
\]
This gives the formula with its stated row and column signs.  The
polynomial \(f_\alpha\) is always in the six-column evaluation kernel,
so this nonzero five-column minor gives the full rank \(5\) in exactly
the first branch above.  The exceptional cases were calculated directly,
so no converse is inferred only from the vanishing of one minor.

For the comparison with Godsil, append a third coordinate \(1\) to
each affine point.  In the order
\((p_1,p_{-1},p_2,p_{-2})\), the four three-point determinants are
\[
 -(\alpha+1),\quad -(\alpha+1),\quad
 \alpha(\alpha+1),\quad \alpha(\alpha+1).
\]
They are nonzero in the first branch.  Hence no three of these four
projective points lie on a line, exactly the \(4\)-arc condition.
The map \((x,y)\mapsto[x:y:1]\) has inverse
\([X:Y:Z]\mapsto(X/Z,Y/Z)\) on \(Z\ne0\).

The lines through the first and second points, and the third and fourth
points, have equations \(X+Y-Z=0\) and
\(X+Y-(\alpha+2)Z=0\).  The other two opposite lines are
\(X-Z=0\) and \(Y-Z=0\).  These give exactly \(P\) and \(Q\).
They have no common line: a common line would contain three points of
the arc.  Their common zeros are exactly the four indicated points:
intersect each of the two lines in \(P\) with each of the two lines
in \(Q\); each pair has the already named point and, as distinct
projective lines, has no second point.  The latter assertion follows
by taking the kernel of their two independent linear equations in
\(k^3\), which has dimension \(1\).

The entire vector space of homogeneous quadratics vanishing on the
four points is the pencil \(kP\oplus kQ\).  To verify this without a
dimension assumption, write a general equation as
\[
 AX^2+BXY+CY^2+DXZ+EYZ+FZ^2.
\]
The first two points give \(D=-A-F\), \(E=-C-F\).  The other
two give
\((\alpha+1)(\alpha A+B-F)=0\) and
\((\alpha+1)(B+\alpha C-F)=0\).
Thus \(C=A\) and \(F=\alpha A+B\).  The exact pencil coordinates
are
\[
 (\lambda,\mu)\longmapsto\lambda P+\mu Q,
 \qquad
 G\longmapsto([X^2]G,[XY]G-2[X^2]G).
\]
Substitution gives both inverse composites and every remaining
coefficient.  At the fifth point, \(P(0,0,1)=\alpha+2\) and
\(Q(0,0,1)=1\).  The zero-value condition is therefore
\(\mu=-(\alpha+2)\lambda\).  Expanding the resulting polynomial
gives exactly \(\lambda H(f_\alpha)\).  This is the explicit
transport of Godsil's whole uniqueness statement, including the
parameter \(\alpha=-2\) whenever it belongs to the first branch.
\end{proof}

\section{Vandermonde's formula and the affine determinant}
\label{c23:determinant-section}

\begin{proposition}[Lynn's Vandermonde formula gives the determinant in Grothendieck's coordinates]
\label{c23:determinant-transport}
In \(\mathbb Z[z,z^{-1}]\), put \(\alpha=z+z^{-1}\), and order
the columns of \(E(z)=(z^{id})\) by
\(d=-2,-1,0,1,2\), with rows \(i=0,1,2,3,4\).  Then
\[
 \det E(z)=\alpha(\alpha+1)^2(\alpha-2)^5(\alpha+2)^2.
\]
For a field \(K\), an element \(\zeta\in K^\times\) different
from \(1,-1\), and \(\alpha=\zeta+\zeta^{-1}\), put
\[
 a=\zeta-1,\quad b=\zeta^{-1}-1,\quad
 \delta=a^2-b^2=(\zeta-\zeta^{-1})(\alpha-2).
\]
The affine isomorphism
\[
 \Phi(x,y)=(1+ax+by,1+bx+ay)=(X,Y)
\]
has inverse
\[
 x=\frac{a(X-1)-b(Y-1)}{\delta},\qquad
 y=\frac{-b(X-1)+a(Y-1)}{\delta}.
\]
It carries \(p_i\) to \((\zeta^i,\zeta^{-i})\), intertwines
\(u_\alpha\) with \((X,Y)\mapsto(\zeta X,\zeta^{-1}Y)\),
and satisfies
\[
 (XY-1)\circ\Phi=(2-\alpha)f_\alpha.
\]
Its induced polynomial-quotient map has determinant
\((\alpha-2)^5(\alpha+2)^2\) in the bases
\((Y^2,Y,1,X,X^2)\) modulo \(XY-1\) and
\((1,x,y,x^2,xy)\) modulo \(f_\alpha\).  In particular
\[
 \det E(\zeta)=D_{\mathrm{aff}}(\alpha)
 (\alpha-2)^5(\alpha+2)^2.
\]
\end{proposition}

\sourcecredit{Lynn states and proves the Vandermonde product formula
over every commutative ring by an elementary column argument.
DLMF~1.3.13 records the same product formula in the account by
Roy, Olver, Askey, Wong, and Reinhardt
\citep{LynnVandermondeC5,RoyEtAlDLMFDeterminantsC5}.
Grothendieck states the ordinary-case change to the split orbit on
scans~90--91 and 95 \citep{GrothCote78}. The determinant
itself and the question about its zeros occur on
\citet[scans~12--13]{GrothCote77}. Compare the calculations
in \citet[K77-01, B3 and M3]{IVMarkedReadings},
\citet[calculation R77-02]{IVMarkedCorrections} and
\citet[item~2008, problem~1003]{IVMarkedDossier}.}

\begin{proof}
\label{c23:determinant-transport:proof}
Work first in the integral domain \(\mathbb Z[z,z^{-1}]\), put
\(\alpha=z+z^{-1}\), and define the matrix
\[
 E(z)=(z^{id})_{0\le i\le4,\ -2\le d\le2}.
\]
The columns are ordered by increasing \(d\).  These are evaluations
of \((Y^2,Y,1,X,X^2)\) on \((z^i,z^{-i})\).
Factoring \(z^{-2i}\) from row \(i\) yields
\[
 \det E(z)=z^{-20}\prod_{0\le i<j\le4}(z^j-z^i).
\]
For an explicit proof of the product identity, let
\(V_m(T_0,\ldots,T_{m-1})=\det(T_i^j)_{0\le i,j<m}\).
Regard it as a polynomial of degree at most \(m-1\) in \(T_{m-1}\)
over the integral domain \(\mathbb Z[T_0,\ldots,T_{m-2}]\).
It vanishes at each \(T_i\), because two rows then coincide.
The factor theorem gives divisibility by \(T_{m-1}-T_0\).
After removal of this factor, evaluation at \(T_1\) gives zero because
\(T_1-T_0\) is nonzero in the domain, and division continues in this
way through all previous nodes.  The leading coefficient is
\(V_{m-1}\), by expansion using the last row's last entry.
The degree bound gives
\(V_m=V_{m-1}\prod_{i<m-1}(T_{m-1}-T_i)\), starting with
\(V_1=1\).  This proves the claimed product and sign, then specialization
\(T_i=z^i\) gives the displayed determinant.

Factoring \(z^i\) from each difference contributes the exponent
\(\sum_{i=0}^3i(4-i)=10\).  Grouping the differences by \(j-i\) gives
\begin{align*}
 \det E(z)
 &=z^{-10}\prod_{d=1}^4(z^d-1)^{5-d}\\
 &=z^{-10}(z-1)^{10}(z+1)^4(z^2+z+1)^2(z^2+1)\\
 &=\alpha(\alpha+1)^2(\alpha-2)^5(\alpha+2)^2.
\end{align*}
The last equality follows term by term from
\[
 \alpha=\frac{z^2+1}{z},\quad
 \alpha+1=\frac{z^2+z+1}{z},\quad
 \alpha-2=\frac{(z-1)^2}{z},\quad
 \alpha+2=\frac{(z+1)^2}{z}.
\]
All these are Laurent polynomial identities with integer coefficients,
so every field specialization is obtained by its explicit evaluation
homomorphism \(\mathbb Z[z,z^{-1}]\to K\), \(z\mapsto\zeta\in K^\times\).

Let \(K\) be a field with \(\zeta\in K^\times\) and
\(\zeta\notin\{1,-1\}\), and put
\(\alpha=\zeta+\zeta^{-1}\).  Set
\[
 a=\zeta-1,\quad b=\zeta^{-1}-1,\quad
 M=\begin{pmatrix}a&b\\b&a\end{pmatrix},\quad
 \delta=a^2-b^2=(\zeta-\zeta^{-1})(\alpha-2).
\]
Both factors are nonzero.  Indeed \(\zeta-\zeta^{-1}=0\) gives
\((\zeta-1)(\zeta+1)=0\), and
\(\alpha-2=(\zeta-1)^2/\zeta\).  Define
\[
 \Phi(x,y)=(X,Y)=(1+ax+by,1+bx+ay).
\]
Its exact inverse is
\[
 x=\frac{a(X-1)-b(Y-1)}{\delta},\qquad
 y=\frac{-b(X-1)+a(Y-1)}{\delta}.
\]
The two products of \(M\) with
\(\left(\begin{smallmatrix}a&-b\\-b&a\end{smallmatrix}\right)\)
equal \(\delta I\), proving both inverse identities including translation.
The equalities
\[
 a\alpha+b=\zeta a,\quad -a=\zeta b,\quad
 b\alpha+a=\zeta^{-1}b,\quad -b=\zeta^{-1}a
\]
give by substitution
\[
 \Phi\circ u_\alpha=\big((X,Y)\mapsto(\zeta X,\zeta^{-1}Y)\big)\circ\Phi,
 \qquad
 \Phi\circ s=\big((X,Y)\mapsto(Y,X)\big)\circ\Phi.
\]
In particular \(\Phi(p_i)=(\zeta^i,\zeta^{-i})\) for all integers \(i\).
This proves the group-action and vertex comparisons directly, with
\(\Phi^{-1}\) as inverse throughout.

The coefficient identities
\[
 ab=2-\alpha,\quad a+b=\alpha-2,\quad
 a^2+b^2=\alpha(\alpha-2)
\]
give the polynomial identity
\[
 (XY-1)\circ\Phi=(2-\alpha)f_\alpha.
\]
The scalar \(2-\alpha\) is a unit.  Pullback by \(\Phi\) and by
\(\Phi^{-1}\) are inverse linear maps on polynomials of degree at most
\(2\), and the displayed identity shows that they induce inverse maps
\[
 K[X,Y]_{\le2}/K(XY-1)
 \ \longleftrightarrow\ 
 K[x,y]_{\le2}/Kf_\alpha.
\]
Evaluation on the corresponding ordered vertices commutes with these
maps because \(\Phi(p_i)=(\zeta^i,\zeta^{-i})\).

Here is the determinant of this quotient coordinate change, with its
sign fixed.  On the six-dimensional space, use the standard ordered
bases \((1,X,Y,X^2,XY,Y^2)\) and \((1,x,y,x^2,xy,y^2)\).
The degree filtration gives diagonal blocks \(1\), \(M\), and
\[
 \begin{pmatrix}
 a^2&ab&b^2\\
 2ab&a^2+b^2&2ab\\
 b^2&ab&a^2
 \end{pmatrix}.
\]
Expansion of the last determinant gives
\((a^2-b^2)^3=\delta^3\), so the full pullback determinant is
\(\delta^4\).  Replace the source basis by
\((Y^2,Y,1,X,X^2,XY-1)\).  Its change-of-basis determinant is \(-1\):
the order \((6,3,1,2,4,5)\) has seven inversions, and the subtraction
of \(1\) in the last vector does not alter it.  Replace the target
basis by \((1,x,y,x^2,xy,f_\alpha)\); its determinant is \(1\).
The full pullback in these bases therefore has determinant \(-\delta^4\).
Its last column is \((0,0,0,0,0,2-\alpha)^{\mathsf T}\).
Thus the determinant on the five-dimensional quotients is exactly
\[
 -\frac{\delta^4}{2-\alpha}
 =\frac{\delta^4}{\alpha-2}
 =(\alpha-2)^5(\alpha+2)^2,
\]
where
\(\delta^2=(\alpha-2)^3(\alpha+2)\).

The canonical five-point rows are indexed by
\((0,1,-1,2,-2)\).  Reordering them to \((-2,-1,0,1,2)\)
uses the zero-based permutation \((4,2,0,1,3)\), with six inversions
and hence sign \(+1\).  Shifting all indices by \(2\) to
\((0,1,2,3,4)\) multiplies the Laurent column of exponent \(d\)
by \(\zeta^{2d}\).  The product of these five factors is \(1\),
since the exponents sum to zero.  The evaluation diagrams and both
explicit permutations therefore give
\[
 \det E(\zeta)=D_{\mathrm{aff}}(\alpha)
 (\alpha-2)^5(\alpha+2)^2.
\]
This is the exact relation between the two displayed determinants.
The extra factors are computed from the actual inverse-coordinate map;
the full affine kernel calculation in Theorem~\ref{c23:unique-conic} already covers the
parameter values where that particular split comparison is unavailable.

An ordinary nonsplit field is handled by an equally explicit comparison.
For \(\alpha^2\ne4\), adjoining a root of
\(T^2-\alpha T+1\) gives a field extension \(k\hookrightarrow K\)
containing distinct inverse roots.  The coefficient map
\(k[x,y]_{\le2}\hookrightarrow K[x,y]_{\le2}\) is injective.
For an element \(F\) over \(k\) lying in \(Kf_\alpha\), its multiplier
is \([x^2]F\in k\); hence the inverse coefficient map returns it to
\(kf_\alpha\).  No map from the complex numbers to an arbitrary field
is used.  This descent is a comparison with the directly proved kernel,
which did not require a splitting field.
\end{proof}

\paragraph{The order of the columns on scan~13.}
\label{c23:original-order}%
Omit the repeated column of ones as on the sheet. Shifting
the row indices \(0,1,-1,2,-2\) up by two multiplies the
columns by \(z^{2d}\), whose product is one. The resulting
row order \(2,3,1,4,0\) and the exponent order
\(2,-2,1,-1,0\) each have six inversions. Hence the minor
\(\Delta(z)\) there is exactly the determinant in
Proposition~\ref{c23:determinant-transport}, including its sign.
The last product on the sheet is
\[
  (z^2+1)(z^2-1)^2(1+z+z^2)
      =z^4\alpha(\alpha^2-4)(\alpha+1).
\]
The extra unit \(z^4\) leaves the open set unchanged
\citep[K77-01, S6]{IVMarkedReadings}
\citep[item~2018]{IVMarkedDossier}.
Thus in the split coordinates of
\citet[scans~68 and 73--74]{GrothCote78}, the condition
of at least five vertices suffices even for uniqueness among
all conics, as requested in the margin
\citep[K78-05, P03 and Q02]{IVK78Forms}. For affine
coordinates at a repeated direction, use
\eqref{c23:eq-kernel-change} instead. The change to split
coordinates itself loses rank there.

\section{The source corrections and their exact scope}
\label{c23:source-findings}

\subsection{The symmetric linear term in Grothendieck's calculation}
\label{c23:sf-groth-symmetric-linear-term}

On cote~78, scan~97, archive sheet~96, the source writes
\(a=c\) and \(u=v\), then displays the linear term \(u(x-y)\)
\citep{GrothCote78}.  The coefficient involution in
Proposition~\ref{c23:quadratic-kernel} proves that the term is
\(u(x+y)\).  Over \(\mathbb Q\), pullback of \(x-y\) under
\(s\) changes it by \(-2x+2y\), which is a nonzero polynomial.
In characteristic \(2\) the two displayed signs agree.  The
source's final boxed polynomial \(f_\alpha\) is unchanged and
its full invariant classification is proved above.  

\subsection{The exceptional parameter in Grothendieck's conic margin}
\label{c23:sf-groth-conic-exception}

The sideways margin on scan~98, archive sheet~97, gives
\(\alpha\ne0,1\) before asserting uniqueness
\citep{GrothCote78}.  Over \(\mathbb Q\), the value
\(\alpha=-1\) satisfies that literal condition but gives the three
vertices \((0,0),(1,0),(0,1)\).  The two equations \(x^2-x\)
and \(y^2-y\) vanish on them and are not scalar multiples, as
their square coefficients show.  The principal-ideal comparison
in the proof of Theorem~\ref{c23:unique-conic} proves that they
define different conics.

At \(\alpha=1\) over \(\mathbb Q\), the orbit is
\[
 (0,0),(1,0),(2,1),(2,2),(1,2),(0,1),
\]
then returns to its first point.  Its six points are distinct,
and \(D_{\mathrm{aff}}(1)=4\ne0\).  Its unique conic is
\(f_1=0\).  Thus the corrected parameter condition is exactly
\(\alpha\ne0,-1\).  Theorem~\ref{c23:unique-conic} also proves
the margin's intended equivalence with at least five vertices.
No additional exclusion of \(\pm2\) is required for this affine
statement.  The factor comparison in
Proposition~\ref{c23:determinant-transport} gives the precise
relation to the ordinary split coordinates.
For the sign and the scope of the split calculation see
\citet[scan~98]{Cote78ConicCorrections2026},
\citet[P4]{Cote78InvariantPriorNotes2026} and
\citet[item~2008]{IVMarkedDossier}.

\subsection{The generated ideal and the ideal of pointwise zeros in Godsil}
\label{c23:sf-godsil-generated-ideal:argument}

The parenthetical sentence in Godsil's \S5.1, printed p.~47,
identifies an ideal generated by defining equations with the ideal
of all polynomials vanishing on their point set
\citep{GodsilFiniteGeometryC5}.  The exact comparison for an ideal
\(I\subset k[x_1,\ldots,x_n]\) is the natural surjection
\[
 k[x_1,\ldots,x_n]/I\longrightarrow
 k[x_1,\ldots,x_n]/I(V(I)),\qquad [F]\longmapsto[F],
\]
whose kernel is \(I(V(I))/I\).  The inclusion \(I\subset I(V(I))\)
follows by evaluating every generator and its polynomial multiples
on a common zero, so this map is well defined and surjective.
Its kernel follows directly from the definition of the target
zero class.

For \(k=\mathbb Q\) and \(I=(x^2)\), the point set is \(\{0\}\).
Evaluation at zero has kernel \((x)\), by separating the constant
coefficient of a polynomial.  The map is therefore
\[
 \mathbb Q[x]/(x^2)\longrightarrow\mathbb Q[x]/(x)
 \simeq\mathbb Q,
\]
and its kernel is the nonzero line generated by \([x]\).
That class is nonzero because no polynomial times \(x^2\) equals
\(x\), by total degree.  Inclusion of constants is a section;
the composite in the opposite order sends \(a+b[x]\) to \(a\),
so it kills \([x]\).  The conic calculations here retain their
polynomial equations and principal ideals, with the explicit scalar
comparison already proved.  Godsil's five-point theorem is used
through the pencil and its coefficient maps, whose two line unions
have precisely the four common points verified above.

\subsection{The last-row index in Lynn's Vandermonde proof}
\label{c23:sf-lynn-last-row-index:argument}

In the two induction matrices in Lynn's online proof, the second
entry of the last row is written \(a_n\), while that row's last
entries use \(a_{n+1}\) \citep{LynnVandermondeC5}.
The row is evaluated at \(a_{n+1}\), so the second entry must be
\(a_{n+1}\).  This repairs the displayed step without changing the
statement.  For example, at \(n=3\) and nodes \(0,1,2,3\), the
literal last row starts \((1,2,9,27)\).  The monic polynomial
\(T(T-1)(T-2)=T^3-3T^2+2T\) sends its last column, by the proposed
column operation, to \(27-3\cdot9+2\cdot2=4\), whereas its value
at the last node is \(6\).  With the corrected row
\((1,3,9,27)\), the same operation gives \(6\).

For the full all-ring repair, write
\(f(T)=T^n+\sum_{j=0}^{n-1}c_jT^j\).
Let \(C_j\) be the column of powers \(j\). Adding
\(\sum_{j=0}^{n-1} c_j C_j\) to the last column
amounts to right multiplication by a unit upper triangular matrix.
Its inverse subtracts those same column multiples, and both
composites fix every column.  The corrected last column is
\((f(a_1),\ldots,f(a_{n+1}))^{\mathsf T}\).
For \(f(T)=\prod_{i=1}^{n}(T-a_i)\), the first \(n\) entries
vanish and the last is \(\prod_{i=1}^{n}(a_{n+1}-a_i)\).
Expansion in that column and induction prove the stated
Vandermonde formula over every commutative ring.  The Laurent
specialization used above is the ring homomorphism taking the
five nodes to \(1,z,z^2,z^3,z^4\), with the explicit invertible
row multipliers already given in the proof.
\chapter{Graphs, incidence, and cartographic sets}\label{ivch:graphs}
There are three roads from \(u\) to \(v\). Leave \(u\) along the top one.
At \(v\) take the next road in the cyclic order. How many journeys does
it take to get back to the starting direction?

Label the departures at \(u\) by \(a,b,c\) and their reverses at \(v\) by
\(A,B,C\). Read the rotations clockwise. In the drawing on the left they
are \((a\,b\,c)\) and \((A\,C\,B)\). The return takes two steps.
Reverse the rotation at \(v\) alone. The very same rule now takes us
through all six directed edges.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,
 every node/.style={font=\small},ed/.style={line width=1.2pt}]
\begin{scope}[shift={(0,0)}]
\path[fill=ivpale] (-1.71,0)..controls(-.72,1.9)and(.72,1.9)..(1.71,0)--cycle;
\path[fill=ivcoral!8] (-1.71,0)..controls(-.72,-1.9)and(.72,-1.9)..(1.71,0)--cycle;
\draw[ed,ivblue] (-1.71,0)..controls(-.72,1.9)and(.72,1.9)..(1.71,0);
\draw[ed,ivgreen] (-1.71,0)--(1.71,0);
\draw[ed,ivcoral] (-1.71,0)..controls(-.72,-1.9)and(.72,-1.9)..(1.71,0);
\foreach \x/\y/\s/\co in {-1.35/.87/a/ivblue,1.35/.87/A/ivblue,-.98/.19/b/ivgreen,.98/.19/B/ivgreen,-1.35/-.87/c/ivcoral,1.35/-.87/C/ivcoral}
 \node[text=\co] at (\x,\y) {$\s$};
\fill (-1.71,0) circle(2.2pt) node[left=3pt] {$u$};
\draw[fill=white,line width=.9pt] (1.71,0) circle(2.2pt) node[right=3pt] {$v$};
\node at (0,.72) {$ (b\,A)$};
\node at (0,-.72) {$ (c\,B)$};
\node at (0,1.7) {$ (a\,C)$};
\node[font=\sffamily\small] at (0,-2.14) {Three disks on a sphere};
\end{scope}
\begin{scope}[xshift=6.6cm]
\foreach \i in {0,...,5}{\coordinate (P\i) at ({150-60*\i}:1.61);}
\fill[ivpale] (P0)--(P1)--(P2)--(P3)--(P4)--(P5)--cycle;
\foreach \i/\j/\s/\co in {0/1/a/ivblue,1/2/B/ivgreen,2/3/c/ivcoral,3/4/A/ivblue,4/5/b/ivgreen,5/0/C/ivcoral}{
  \draw[ed,\co] (P\i)--(P\j);
  \node[text=\co] at ({120-60*\i}:1.68) {$\s$};
}
\foreach \i/\j in {0/1,2/3,4/5,4/3,0/5,2/1}
 \draw[-latex,line width=1.1pt,shorten >=15pt,shorten <=14pt] (P\i)--(P\j);
\foreach \i in {0,2,4}\fill (P\i) circle(2.2pt);
\foreach \i in {1,3,5}\draw[fill=white,line width=.9pt] (P\i) circle(2.2pt);
\node at (0,0) {$(a\,B\,c\,A\,b\,C)$};
\node[font=\sffamily\small] at (0,-2.14) {One disk on a torus};
\end{scope}
\end{tikzpicture}
\end{center}
\ivcaption{The polygon on the right is a cut-open face. Glue equally
colored sides with the arrows aligned. Its solid corners become \(u\)
and its hollow corners become \(v\). The two maps have the same vertices,
edges and endpoints.}
The difference between the maps lies in what one records at an
incidence. On the right each edge borders the same face twice. A list
of the faces meeting that edge would have just one entry.

Chapter~\ref{ch:flags} counts the two occurrences separately.
This is the point of taking the normalized boundary of a cell
before making the identifications
\citep[cote~76, scans~36--38]{GrothCote76}.
Grothendieck also starts at the other end, with actual points,
lines and planes. He asks whether changing one member of a flag
at a time recovers all incidences
\citep[cote~70, scans~115--119, especially (16) and (26)]{GrothCote70}.
The two procedures can give different vertex sets.

We will see this happen on a torus tiled by hexagons. Its flags
distinguish two vertices where the affine geometry sees one. The
requirement that the hexagons be plane sections forces a quadratic
equation. With the symmetries specified below it singles out the fields
of characteristic five and seven. A different restriction appears
on the twenty-seven lines of a cubic surface. Their graph has
many symmetries, but at most twenty-seven can preserve the rotations
of a map on an oriented surface (Theorem~\ref{ivt:lines}).

\ivleaf
\section{Tracing a face}\label{ivs:trace}

A \emph{dart} is an end of an edge, viewed as a departure from its
vertex. A loop has two darts at the same vertex. We use finite graphs
without isolated vertices, allowing loops and parallel edges. Write
\(D\) for the dart set, \(\alpha\) for the fixed-point-free involution
pairing the two darts of each edge, and \(\sigma\) for the permutation
whose cycles give the rotations at the vertices. Permutations act on
the left. In a product the right factor acts first.

The \emph{face permutation} is \(\phi=\sigma\alpha\). In the opening
example \(\alpha=(a\,A)(b\,B)(c\,C)\). Write \(\ivcyc(\tau)\) for the
number of cycles of a permutation \(\tau\), counting fixed points.

\Needspace{6\baselineskip}
\begin{proposition}[The rotation principle]\label{ivp:rot}
The data \((D,\alpha,\sigma)\) give an oriented cellular map on a closed
surface. Its connected components are the orbits of
\(\langle\alpha,\sigma\rangle\), and its numbers of vertices, edges
and faces are
\[
 V=\ivcyc(\sigma),\qquad E=|D|/2,\qquad F=\ivcyc(\sigma\alpha).
\]
The map is unique up to orientation-preserving homeomorphism respecting
the dart labels. If there are \(k\) connected components, their genera
sum to \(k-(V-E+F)/2\).
\end{proposition}
This is the orientable Heffter--Edmonds principle
\citep[\S9.1, Procedure~9.1.1 and Theorem~9.1.2, pp.~165--166]{ivLiu}. We use the piecewise-linear
category. A cellular map is an embedded graph whose complementary
regions are open disks. Its polygonal boundaries may revisit vertices
and edges.

\begin{proof}\label{ivp:rot:proof}
Put a small oriented disk at each vertex and mark one short interval
per dart on its rim, in cyclic order. Attach a band for each pair,
extending the orientations. Crossing a band takes us to the opposite
end. Following the rim to the next band applies \(\sigma\). Hence
the boundary circles read precisely the cycles of \(\phi\). Cap each
circle by a disk. The cores of the bands and the radial segments to
the disk centers form the graph. The collar of each cap extends its
open interior up to the graph, giving one open face.

Moving along the graph uses exactly rotations and edge reversals.
Conversely a small regular neighborhood of a cellular embedding
consists of these disks and bands. Their labeled intervals prescribe
compatible homeomorphisms on the pieces, and a boundary homeomorphism
extends radially across a disk. Thus the caps introduce no further
choices up to homeomorphism. The genus formula follows by adding the
Euler characteristics of the components.
\end{proof}

\ivleaf
\section{Flags and the places where they meet}\label{ivs:flags}

Put a point on every edge and one inside every face. Join the center
of each face to the vertices and edge points on its boundary
\emph{before} gluing the polygon. Each little triangle records a
vertex, an edge and a face, together with the particular way they meet.
In the notation of Chapter~\ref{ch:flags} this is a full flag,
an element of \(E_2(X)\). Color its three corners by ranks
\(0,1,2\), respectively. Let \(s_i\) take the triangle across the
side opposite rank \(i\). There are four flags at an edge even if
the edge is a loop or borders just one face.

Here is a dictionary between flags and darts. Take
\(\Omega=D\times\{+1,-1\}\), choosing the positive side at each
departure to be the one traced by \(\phi\). Then
\begin{align*}
 s_0(d,\epsilon)&=(\alpha d,-\epsilon),&
 s_2(d,\epsilon)&=(d,-\epsilon),\\
 s_1(d,\epsilon)&=(\sigma^{-\epsilon}d,-\epsilon).
\end{align*}
Indeed \(s_0\) changes the endpoint while following the same side of
the band, and \(s_2\) changes sides at a fixed end. At a positive
departure the other edge of the corner is the preceding edge in the
rotation. This gives \(s_1\). On positive flags \(s_1s_0\) walks
round a face, \(s_1s_2\) turns at a vertex and \(s_2s_0\) reverses
an edge. On an oriented dessin without boundary, the triangles of either color correspond to darts
\citep[arXiv v2, Proposition~1.18 and Lemma~1.20, pp.~17--18]{ArithGuillot2014}.
Guillot composes on the right \citep[Remark~1.15, p.~16]{ArithGuillot2014}.
We apply the rightmost switch first. For an introduction see also \citet{ivGuillot}.

All three switches are involutions and \(s_0s_2=s_2s_0\). Thus the group
\[
 \Gamma=\langle s_0,s_1,s_2\mid
 s_0^2=s_1^2=s_2^2=(s_0s_2)^2=1\rangle
\]
acts on \(\Omega\). This is \(G_2\) of Chapter~\ref{ch:flags},
with \(s_i=\sigma_i\). A general \(\Gamma\)-set may have fixed
points. We retain the term \emph{finite cartographic set} for
a finite action in which each of the three switches is fixed-point-free.

\Needspace{6\baselineskip}
\begin{proposition}[Recovering the darts]\label{ivp:orient-darts}
A nonempty finite cartographic set \(\Omega\) is the flag set of
a cellular map on a closed orientable surface if and only if
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(s_0x\ne s_2x\) for every \(x\in\Omega\),
\item the graph joining \(x\) to \(s_ix\) for each \(i\) is bipartite.
\end{enumerate}
Choose a sign on each part of each connected component, with
opposite signs at the two ends of every adjacency. For the resulting
orientation, the positive flags form the dart set \(D\), with
\[
  \alpha=(s_2s_0)|_D,\qquad
  \sigma=(s_1s_2)|_D,\qquad
  \phi=(s_1s_0)|_D .
\]
Changing all signs in one component reverses the cyclic orders
there and preserves the pairing of the darts.
\end{proposition}

\begin{proof}\label{ivp:orient-darts:proof}
For a map, the four flags at an edge give (i), and an orientation
gives (ii). Indeed, order the corners of each small triangle by
rank. On the common side of two triangles the orders induce the
same direction, since both omit the same rank. Their signs relative
to the surface orientation must therefore be opposite.

Conversely, (i) is precisely \eqref{eq:flags-four}. The chamber
surface is closed and the normalized edges are intervals.
The signs in (ii) orient its triangles coherently. Every orbit
of \(s_2\) has exactly one positive flag, so the positive flags
index the ends of the normalized edges. Since \(s_0\) commutes
with \(s_2\), their product is an involution, and (i) excludes
a fixed point. Moreover
\((s_1s_2)(s_2s_0)=s_1s_0\).

To check that the construction recovers the given action, send
\((d,+1)\) to \(d\) and \((d,-1)\) to \(s_2d\).
This bijection intertwines \(s_2\) by definition and \(s_0\)
by commutation. For \(s_1\) use
\(s_1d=s_2\sigma^{-1}d\) and \(s_1s_2d=\sigma d\).
Thus the rotation construction of Proposition~\ref{ivp:rot}
has exactly the original flags with all three switches.
On changing signs, identify the two choices of \(D\) by \(s_2\).
Conjugation by \(s_2\) fixes \(s_2s_0\) and inverts \(s_1s_2\).
\end{proof}

\paragraph{Two small tests.}\phantomsection\label{iv:small-tests}
In Example~\ref{ex:flags-two-darts} the graph of switches is bipartite,
but the proposed edge has only one normalized end. The other failure
already occurs on four flags. Take
\[
 s_0=(1\,2)(3\,4),\qquad s_2=(1\,4)(2\,3),\qquad
 s_1=(1\,3)(2\,4).
\]
The square of \(s_0,s_2\) is intact. Adding \(s_1\) gives the complete
graph on four vertices, which contains a triangle. The map has one
vertex, one loop and one face, since any two switches act transitively.
The face goes twice around the loop in the same direction.
Indeed the two flags at the same end of the edge are interchanged
by \(s_2=s_1s_0\), one step of the boundary walk.
Attaching a disk by this double traversal gives the projective plane.
By contrast, the three roads on the torus pass both tests. There the
loss occurs only if we replace a flag by the names of its three cells.

\subsection{Transporting a local orientation}\label{ivs:signed-rotations}

What replaces the positive darts if the surface is nonorientable?
Keep the two possible local orientations separately at every
vertex. This gives the description of Grothendieck on
cote~154 \citep[scans~31--34]{GrothCote154}. For the usual
description by twists of edge bands, compare
\citet[\S9.1, pp.~165--166, and \S9.2, pp.~167--168]{ivLiu}.

At \(s\) take a two-element set \(O_s\) whose involution is
written \(\omega\mapsto-\omega\). An orientation
\(\omega\in O_s\) specifies a cyclic permutation \(\rho_\omega\)
of the departures there, with \(\rho_{-\omega}=\rho_\omega^{-1}\).
Keep both orientations even in valence one or two, where
these permutations coincide. For a dart \(a:s\to t\), write
\(-a=\alpha a\) and give a bijection
\(\varphi_a:O_s\to O_t\), inverse to \(\varphi_{-a}\).
The flags are the pairs \((a,\omega)\) with \(\omega\in O_s\).
On scan~32 the switches read
\begin{equation}\label{ive:signed-switches}
\begin{aligned}
 s_0(a,\omega)&=(-a,-\varphi_a\omega),\\
 s_1(a,\omega)&=(\rho_\omega a,-\omega),\\
 s_2(a,\omega)&=(a,-\omega).
\end{aligned}
\end{equation}
For constant transport the convention above is recovered
by taking \(\rho_+=\sigma^{-1}\). In particular the direction
of the local cycle must be specified when comparing formulas.

To see the minus sign in \(s_0\), mark the two ends of the
attaching interval of a band by the two orientations of the
vertex disk. Corresponding disk orientations under transport
induce \emph{opposite} boundary directions at the attachment
\citep[scan~31]{GrothCote154}. Thus following the same side
of the band switches the end relative to the transported
orientation. Going to the other interval at a corner gives
\(s_1\), and exchanging the two ends of one interval gives
\(s_2\). This constructs the graph with bands. Capping its
boundary circles gives the surface. Conversely cutting a
regular neighborhood back into disks and bands recovers
the transports.

In particular \(s_2s_1\) rotates by \(\rho_\omega\) at a
vertex, and the face step is
\begin{equation}\label{ive:signed-face}
 s_1s_0(a,\omega)
  =(\rho_{\varphi_a\omega}^{-1}(-a),\varphi_a\omega).
\end{equation}
Each face gives two cycles, one in each direction, exchanged
with reversal by \(s_0\). Their lengths count boundary
occurrences even when a face uses an edge twice. Following a
face step by a vertex step gives \(s_2s_0\), reversal with the orientation transported.

Choosing a positive orientation at each vertex turns the
transports into signs. A change at one vertex reverses its
rotation and changes the sign once per incident end, hence
twice for a loop. The surface is orientable exactly when
every closed walk has positive product. Indeed an orientation
of the disks extends across the bands precisely for compatible
choices. Choose one sign at a root and transport it along
paths to see that positive return suffices. The resulting
orientations extend over the caps.

\paragraph{Two loops at one vertex.}\label{ivx:twisted-loops}
Take \(\rho_+=(a\,b\,A\,B)\), with \(A=-a,\ B=-b\).
There are four departures, hence eight flags. Denote the two
flags over \(a\) by \(a^+,a^-\), and similarly for the other
darts. A change of transport can change even the number of
faces. Here is one cycle per face of \eqref{ive:signed-face}.
\[
\begin{array}{c|l|c|l}
 (\varphi_a,\varphi_b)&\text{cycles up to reversal}&\chi&
             \text{surface}\\ \hline
 (+,+)&(a^+\, b^+\, A^+\, B^+) &0&\text{torus}\\
 (-,+)&(a^+\, B^-\, A^-\, B^+)&0&\text{Klein bottle}\\
 (-,-)&(a^+\, B^-),\ (a^-\, b^+)&1&\text{projective plane}
\end{array}
\]
For instance, in the second row, crossing \(a\) reverses
the orientation, so the step from \(a^+\) takes the successor
of \(A\) in \(\rho_+\), namely \(B\). In the third row the
two remaining directed cycles are \((b^-\,A^+)\) and
\((A^-\,B^+)\). The Euler characteristic is the number of
faces minus one. The surface names now follow from
orientability and the classification of closed surfaces
\citep[Theorem~4.12, p.~17]{PutmanSurfaces}.

\paragraph{Returning to flags of a given type.}
For nonempty \(H\subseteq\{0,1,2\}\) put
\(\Gamma_H=\langle s_i:i\notin H\rangle\).
Grothendieck's universal flags of type \(H\) are the left cosets
\(g\Gamma_H\) \citep[cote~70, scan~115, (1)--(7)]{GrothCote70}.
If \(H\subseteq K\), restriction sends \(g\Gamma_K\) to
\(g\Gamma_H\). This is well defined by subgroup inclusion. Ordering by
restriction gives a partial order on the disjoint union. Composing
restrictions proves transitivity, and comparable flags of equal type
are equal. In a map, moving by \(\Gamma_H\) keeps the corners of
ranks in \(H\) fixed. The converse needs care.

\ivleaf
\section{When a vertex splits}\label{ivs:residue}

Let \(P\) be a finite partially ordered set of vertices, edges and
faces, of ranks \(0,1,2\). The ranks strictly increase along strict
comparisons. Assume every nonempty chain extends to a full flag
\(x<e<f\). Each edge has two endpoints and two incident faces.
For every incident vertex and face exactly two edges lie between them.
These are the incidence conditions we take from
\citet[cote~70, scans~116--117, (11), (17)]{GrothCote70}.
Here they concern a single finite poset. The requirement that
the incidences persist under change of base enters in
Section~\ref{ivs:base}.

The flags are now actual triples. Changing one entry while holding
the other two fixed gives a unique new flag. The endpoint and face
choices at an edge are independent, so the switches give a
\(\Gamma\)-action on the full flags \(\Omega(P)\).
For a vertex \(x\) let \(L_x\) be the bipartite graph of edges and faces
through \(x\), joined by incidence. For a face \(f\), let \(L_f\) be
the graph of vertices and edges in \(f\). Write \(b(t)\) for the
number of components of \(L_t\).

\Needspace{6\baselineskip}
\begin{proposition}[Splitting the links]\label{ivp:split}
For each nonempty type \(H\), restriction induces a surjection
\[
 \Gamma_H\backslash\Omega(P)\longrightarrow
 \{\text{chains of type }H\text{ in }P\}.
\]
It is bijective except possibly for single vertices and single faces.
Over either such object \(t\) the fiber has size \(b(t)\).
The triangles of full flags, glued by the switches, give closed
surfaces. Their Euler characteristic in total is
\[
 \sum_x b(x)-\#\{\text{edges}\}+\sum_f b(f).
\]
\end{proposition}

\begin{proof}\label{ivp:split:proof}
By Theorem~\ref{io:thm-residues}, we need to count the components
of the graph of completions of each chain. For two retained
ranks there is just one possible switch, connecting the two extensions.
For a retained edge the four extensions form a square. At a vertex the
extensions are the edges of \(L_x\). They are connected by allowed
switches exactly when they lie on the same component. The same proof
applies at a face. Each link graph is 2-regular by the assumptions.

The triangle gluing has two triangles at each side. Above \(t\) each
link circle gives one separate corner with a disk neighborhood.
The edge points have square links. This proves the surface assertion
without an orientability assumption. The split vertices and edge
points form the subdivided graph. Each split face has a circular
boundary in that graph and supplies a disk. Counting cells gives
the formula.
\end{proof}

For example, the face sets of Proposition~\ref{tri:prop-split}
all have eight vertices, twenty-four edges and sixteen triangles.
At a singular vertex \(x\), \(L_x\) is the subdivision of two
disjoint triangles, so \(b(x)=2\). The formula gives one extra
unit of Euler characteristic per such vertex.

\paragraph{Which side acts?}\phantomsection\label{iv:two-actions}
Suppose now that the switches act transitively, and that a group
\(G\) of rank-preserving automorphisms is also transitive on full
flags. A geometric group acts faithfully here if the selected
points span the affine space. This is the situation of
\citet[cote~70, scan~118, (18)--(26)]{GrothCote70}.
Fix a flag \(r\). The stabilizer \(N\) of \(r\) in \(\Gamma\)
fixes every flag, since every flag is \(gr\) with \(g\in G\)
and the two actions commute. Thus \(N\) is the kernel and
\(\Gamma/N\) acts regularly. In the other direction a permutation
of the flags commuting with the switches is determined by its
value on \(r\). Some \(g\in G\) takes that value. Consequently
\(G\) is the whole centralizer, acts regularly and contains every
rank-preserving automorphism of \(P\).

With both actions on the left, the assignment \(w\mapsto g_w\)
defined by \(g_wr=wr\) reverses products. Indeed
\(uvr=u g_vr=g_vur=g_vg_ur\). Write
\(\varphi(w)=g_{w^{-1}}\) for the resulting homomorphism.
On the label \(h\) of a flag \(hr\), a switch word \(w\)
acts by \(h\mapsto h\varphi(w)^{-1}\). Thus the orbit of \(wr\)
under the forgotten switches corresponds to the left coset
\(\varphi(w)^{-1}\varphi(\Gamma_H)\). Equivalently, the maps in
Proposition~\ref{rf:prop-poly-residue} are
\[
 N\backslash\Gamma/\Gamma_H
 \ \xrightarrow{\ \sim\ }\ G/\varphi(\Gamma_H)
 \ \longrightarrow\ G/\operatorname{Stab}_G(r|_H),
 \qquad Nu\Gamma_H\longmapsto
     \varphi(u)\varphi(\Gamma_H)\longmapsto\varphi(u)r|_H .
\]
Here the final value denotes the corresponding partial flag.
Thus the flag \(wr\) is represented on the left by \(u=w^{-1}\).
Even with regularity on full flags, the last arrow in (26) can have
nontrivial fibers.

\paragraph{Reading the two orders on the sheets.}\phantomsection\label{iv:read-orders}
In \citet[cote~70, scans~115--119]{GrothCote70} the stars on
\(\Phi\) and \(\Psi\) occasionally leave it unclear which set is
meant. Formulas (5)--(7) order flags by restriction. The three
minimal types are the individual figures. Thus the dimension
function in (8) must include the value \(1\) for edges, even
though only \(0,2\) are apparent in its target. Formula (9)
orders the figures themselves by rank and common incidence.
The common upper bound there must be a flag containing both figures,
since a minimal object could never contain two distinct ones.
In (11a) we count the ends of \(a\).

The distinction recurs on the next sheets. The source of (15)
is the set of full flags, denoted by \(\mathrm{Rep}(P)\). It is
this set that one divides by \(\Gamma_H\) in (16) and in the
margin on scan~118. It is also the torsor in (21) and the set
identified with \(\Gamma/N\) after (26) on choosing \(r\).
The union of the three ranks in (12) need not even have the
right size. A tetrahedron has fourteen individual figures and
twenty-four full flags.

\ivleaf
\ivleaf
\section{Can one recover all partial flags?}\label{ivs:para}

If we retain a vertex, an edge and a solid, how many ways are
there to insert a face between the edge and the solid? In a
tetrahedron one can forget the vertex without changing the answer.
Grothendieck asks what happens when the flags themselves are the
primitive objects. One can still forget entries, but a flag may
carry information invisible in its individual entries.
The test on cote~76, scan~14, is strikingly small. If the prescribed maps
forgetting a single entry of an initial interval have degree two,
must the map
\[
                        D_{123}\longrightarrow D_{13}
\]
also have degree two? Here degree two means exactly two preimages
of every target flag. We answer both this question and the ensuing
reconstruction question in a precise set-theoretic setting.

Use nonempty subsets of \(I_n=\{0,\ldots,n\}\) as types. For each
type \(S\) let \(D_S\) be a set, with maps \(D_T\to D_S\) whenever
\(S\subseteq T\). Identities and compositions are required. Write
\(I_i=\{0,\ldots,i\}\) and \(R_i=D_{I_i}\). Assume
\begin{align}
 R_i&\longrightarrow D_S\quad\text{is onto for }\max S=i,
                                      \label{ive:ponto}\\
 R_i&\longrightarrow D_{I_i\setminus\{j\}}
       \quad\text{has degree two for }0\le j<i .
                                      \label{ive:pthin}
\end{align}
The terminology on the sheet matters here
\citep[cote~76, scans~12 and~14, archive sheets 11 and 13]{GrothCote76}.
For a \emph{paracarte} the first line asks for surjectivity on
restriction to a final segment. The condition on equidimensional
strata, used in~\eqref{ive:ponto}, asks for it on \emph{every}
restriction retaining the maximum. Indeed, the map in~\eqref{ive:ponto}
factors through any intermediate type with that maximum. A third
possible requirement, that all restrictions within \(I_n\) be onto,
amounts now to requiring the successive truncations
\(R_i\to R_{i-1}\) to be onto as well. To see sufficiency, lift a flag
first to its initial interval and then up the successive intervals
before restricting to the desired larger type.

In the special case the inserted range reads \(0\le j<i\).
The small examples on the left and the generators listed below
the question also omit deletion of the last rank. We take this
reading in~\eqref{ive:pthin} and indicate what happens if one also
requires degree two for deletion of the last rank. Condition
\eqref{ive:pthin} gives a fixed-point-free involution \(s_{ij}\)
on \(R_i\) by exchanging the two lifts. Also retain the successive
restrictions \(p_{i,i-1}:R_i\to R_{i-1}\), writing \(p_{ik}\)
for their composite down to \(k\), and \(p_{ii}=1\).

\paragraph{Two systems with identical initial data.}
Start with four binary coordinates \(0,1,2,3\). Take
\(D_S=\{0,1\}^S\), with the ordinary projections, except that
\(D_3\) is a singleton. All arrows into that singleton are the
unique possible maps. In the second system make one more change.
Replace \(D_{13}\) by the bit at rank \(1\), forgetting the bit at
rank \(3\) whenever restricting to this type. The arrows from it to
\(D_1,D_3\) are the identity and the constant map.

\ivleaf
All composites agree. Indeed once rank \(3\) has been forgotten
at type \(13\), no further restriction can see that bit. Every
restriction in either system is onto. Neither changed type is an
initial interval or an initial interval with one rank omitted.
Thus all initial single deletions, even of the last rank whenever
the target is nonempty, have degree two. In both systems the
\(R_i\), the coordinate switches, the successive projections and
even all the singleton sets agree.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \x/\q in {0/0,6/1}{
\begin{scope}[xshift=\x cm]
\foreach \a in {0,1}{
 \begin{scope}[shift={({2.55*\a},0)}]
 \ifnum\q=1
   \draw[fill=ivpale,draw=ivblue,rounded corners=3pt] (-.98,-1.15) rectangle (1.3,.58);
 \fi
 \foreach \b in {0,1}{
  \ifnum\q=0
   \draw[fill=ivpale,draw=ivblue,rounded corners=3pt] (-.98,{-.88*\b-.27}) rectangle (1.3,{-.88*\b+.39});
  \fi
  \foreach \c in {0,1}{
   \fill[ivcoral] ({-.79+1.11*\c},{.04-.88*\b}) circle (1.65pt);
   \node[anchor=west,inner sep=0pt] at ({-.64+1.11*\c},{.04-.88*\b}){\(\a\c\b\)};}
 }
 \end{scope}}
\end{scope}}
\end{tikzpicture}
\end{center}
\ivcaption{The eight flags of type \(123\). Each dot is labeled
by the bits at \(1,2,3\), in order. On the left the four boxes are
the fibers over type \(13\). On the right each pair of boxes has
merged.}
In the first system the question on the sheet has answer two. In
the second it has answer four. Even commutation of all the initial
switches leaves room for this distinction. If the empty type is
included, give it one element. Then even \(R_0\to D_\varnothing\)
has degree two in both examples.

\section{The range of possible reconstructions}\label{ivs:range}

We can give both extremes of the ambiguity for arbitrary initial
data. Assume \(R_i,p_{ik},s_{ij}\) are given as above, with the
involutions fixed-point-free and the \(p\)'s composable. The exact
compatibility tests for \(k<i\) are
\begin{align}
 p_{ik}(s_{ij}x)&=p_{ik}(x) && (k<j<i),\label{ive:pfirst}\\
 p_{ik}(s_{ij}x)&\in\{p_{ik}(x),s_{kj}p_{ik}(x)\} && (j<k).
                                                   \label{ive:psecond}
\end{align}
There is no test here for \(j=k\). Indeed the rank \(k\) is absent
in the deletion and present in \(I_k\). Necessity follows by
restricting the two lifts once more, to \(I_k\) in the first
case and to \(I_k\setminus\{j\}\) in the second.

\ivleaf
For a type \(S\) with maximum \(i\), let \(L_S\) be the equivalence
relation on \(R_i\) generated by
\[
                    x\sim s_{ij}x \qquad(j\in I_i\setminus S).
\]
These are the components obtained by changing forgotten entries.
Define a second relation \(U_S\) by the following tests on \(x,y\).
For every \(I_k\subseteq S\), require \(p_{ik}x=p_{ik}y\).
For every \(I_k\setminus\{j\}\subseteq S\), with \(j<k\), require
\(p_{ik}x,p_{ik}y\) to be in the same \(s_{kj}\)-pair.
A pair passing every applicable test is in \(U_S\).

\Needspace{6\baselineskip}
\begin{theorem}[Reconstruction from initial flags]\label{ivt:initial}
Conditions~\eqref{ive:pfirst}--\eqref{ive:psecond} are sufficient
for a system satisfying~\eqref{ive:ponto}--\eqref{ive:pthin}
with the given initial data. The systems up to isomorphism fixing
those data correspond exactly to families of equivalence relations
\(E_S\) on \(R_{\max S}\) satisfying
\[
 L_S\subseteq E_S\subseteq U_S,\qquad
 x\,E_T\,y\ \Longrightarrow\
 p_{ik}x\,E_S\,p_{ik}y
 \quad(S\subseteq T,\ i=\max T,\ k=\max S).
\]
The two extreme families \(L\) and \(U\) both occur. Thus unrestricted
reconstruction is unique exactly when \(L_S=U_S\) for every \(S\).
\end{theorem}

\begin{proof}\label{ivt:initial:proof}
For existing sets take the fibers of \(R_i\to D_S\) as \(E_S\).
A forgotten switch preserves the image, and each prescribed test
factors through it. Compatibility follows by composition.
Conversely take \(D_S=R_i/E_S\) and use the maps induced by
\(p_{ik}\). These are well defined by compatibility and have the
required compositions. For an initial interval the upper test
forces equality. For a single deletion below its maximum the upper
test forces membership in one switch pair, and the lower relation
includes that entire pair. Thus the specified data are recovered.
The projection to every quotient is onto. By surjectivity, for fixed
initial flags every isomorphism has to respect precisely these fibers.

For the lower family take one omitted generator \(s_{ij}\) at \(T\).
If \(k=i\) it is still omitted at \(S\). If \(k<i\), we cannot
have \(j=k\) since \(k\in S\). The compatibility tests send its pair
to equal elements or to an allowed pair at \(S\). This proves
compatibility for the generated relations.

\ivleaf
In particular all tests defining \(U_S\) are constant on
\(L_S\)-classes, by applying this last observation to the prescribed
subtypes of \(S\). Hence \(L_S\subseteq U_S\). The upper family is
itself compatible because each test on a subtype of \(S\), after
projection, is already a test on the same subtype of \(T\). This
proves existence and the two extremal assertions.
\end{proof}

The two stronger versions mentioned above impose conditions on the
given \(p_{i,i-1}\) alone. For degree two on deletion of the last
rank this follows immediately from \(I_i\setminus\{i\}=I_{i-1}\)
when \(i>0\). Neither version changes the interval of choices for
the other types once the prescribed maps pass the extra tests.

The lower family has an intrinsic interpretation. One recovers a
given system by the switch orbits precisely when the lifts of each
partial flag are connected by changes of forgotten entries. This
is a condition on the actual fibers. For comparison, in a maniplex
the component intersection property asks for the intersection of
the face subgraphs of each chain to be connected
\citep[Definition~4.1, p.~9]{ivGH}. A chain specifies all its faces.
Here even the flags over a single list of faces may be distinct.

\begin{proposition}[When the initial data force a degree]\label{ivp:forced-degree}
Suppose the compatibility tests hold. Fix nonempty \(S\subsetneq T\)
and a positive integer \(d\). Every reconstruction has degree \(d\)
on \(D_T\to D_S\) if and only if the lower family has this degree and
\[
                  L_T=U_T,\qquad L_S=U_S .
\]
\end{proposition}
\begin{proof}\label{ivp:forced-degree:proof}
In the indicated case both quotients and their map are fixed.
Conversely, we can use \(U\) at all subtypes of \(S\), including
\(S\), and \(L\) everywhere else. Indeed a restriction crossing
between the two families goes from \(L\) to \(U\) and remains
well defined. Compared with the lower family, this leaves \(D_T\)
alone. Merging even two target flags would put at least \(2d\)
elements in a fiber. Thus \(L_S=U_S\). Now pass to the upper
family. The target stays fixed, so identifying two source flags
would shrink one of the finite fibers. This gives \(L_T=U_T\).
\end{proof}

\paragraph{When is the degree two?}
In the example on the sheet put \(a=s_{30}\) and \(b=s_{32}\).
The flags of type \(123\) are the \(a\)-pairs in \(R_3\).
For the lower family the flags of type \(13\) are the connected
components for the two switches \(a,b\). Each contains as many
preimages as it contains \(a\)-pairs. Thus the degree is two
exactly when each component has four elements. This happens
exactly when
\[
                  ab=ba,\qquad ax\ne bx\quad(x\in R_3).
\]
Indeed two perfect matchings on four points with connected union
give a square. Conversely the two conditions make
\(x,ax,bx,abx\) distinct and closed under the switches.
For any other family, sum the numbers of \(a\)-pairs over all
components identified in one flag of type \(13\). Under the square
condition degree two therefore means that no two such squares
have been merged.

For the question on scan~14 we can read off \emph{all} the permitted
mergers. The only test defining \(U_{13}\) comes from type \(1\).
Components of the two matchings can be grouped arbitrarily within
each fiber of
\[
 R_3\xrightarrow{p_{31}} R_1
      \longrightarrow R_1/\langle s_{10}\rangle=D_1.
\]
Indeed, take the resulting relation at \(13\), the upper family
on its proper subtypes and the lower family elsewhere. The same
restriction argument proves compatibility. In particular every
reconstruction has degree two exactly when each nonempty fiber of
the display is a single square. In the binary example each such
fiber contains two squares. Merging just one pair of squares gives
a single system with fiber sizes \(4,2,2\).

\paragraph{Why chains behave better.}
In an incidence geometry a flag is specified by its pairwise
incident entries, and thinness counts completions of flags
missing just one type \citep[\S2.1, p.~3]{ivPT26}.
For a poset with incidence given by comparability, one can do
the relevant count using transitivity alone once the
initial deletions and extension property are known.
Suppose instead the \(D_S\) are exactly the chains of types \(S\)
in a ranked poset and~\eqref{ive:ponto} holds. Given a chain of
type \(13\), choose a rank-zero element below its first entry.
Insertion of a rank-two element between its entries is independent
of that choice, by transitivity of the order. Such insertions are
in bijection with the full chains over the chosen flag of type
\(013\). Condition~\eqref{ive:pthin} counts two. The same choice
below the lowest entry need not be possible in an arbitrary
system of restrictions independently of the face inserted.

\paragraph{Why normalized cells behave better.}
Insisting that a flag be a chain of cell names would lose the two
ends of a loop. The chamber construction of
Lemma~\ref{lem:flags-chambers} keeps them apart. There is a useful
test for the missing-rank question in that construction.

Let \(F\) be a cartographic set as in~\eqref{eq:flags-quotients}.
For every nonempty type \(S\) put
\[
 D_S=F/\langle\sigma_h:h\notin S\rangle,\qquad
 R_i=F_i=F/\langle\sigma_h:h>i\rangle .
\]
These are the numbered simplices of the generalized map of
\citet[Definitions~6 and~8, pp.~6--7, and \S2.4, p.~8]{Alayrangues2008}.
In their notation \(D=F\), \(\alpha_h=\sigma_h\), and
the condition that a distant product of involutions square to
one says precisely that the two commute. We also exclude fixed
points for each generator.
The two sets of omitted generators below and above \(i=\max S\)
commute with each other. Thus \(D_S\) is the quotient of \(F_i\)
by the missing switches below \(i\). In the language of
Theorem~\ref{ivt:initial}, this is the lower family whenever those
internal switches act freely one at a time. Freeness on \(F\)
alone does not ensure this. In Example~\ref{ex:flags-two-darts}
the switches \(\sigma_0\) and \(\sigma_2\) agree on \(F\),
so \(\sigma_0\) fixes every class modulo \(\sigma_2\).

\begin{proposition}[Inserting a rank between its neighbors]\label{ivp:interior}
Suppose the switches \(\sigma_h\), \(h<i\), are fixed-point-free on
every \(F_i\). Take \(j<n\), with \(j\notin S\), \(j+1\in S\),
and \(j-1\in S\) if \(j>0\). The restriction
\[
                 D_{S\cup\{j\}}\longrightarrow D_S
\]
has degree two for every such \(S\) if and only if
\begin{equation}\label{ive:separate}
 \sigma_j y\notin\langle \sigma_h:h<j-1\rangle y
                  \qquad(y\in F_{j+1}).
\end{equation}
This is automatic for \(j=0\). For \(j>0\) it suffices that
the map \(F_{j+1}\to F_{j-1}\) be injective on each orbit of
\(\langle\sigma_0,\ldots,\sigma_{j-2}\rangle\).
In particular this holds for the normalized flags of
Theorem~\ref{thm:flags-recognition}.
\end{proposition}
\begin{proof}\label{ivp:interior:proof}
The switch \(\sigma_j\) commutes with every switch forgotten in
\(D_{S\cup\{j\}}\). Its orbits there are precisely the fibers in
question. Suppose it fixes the class of \(x\in F\). The forgotten
switches split into two commuting groups, so
\[
       \sigma_j x=u v x,\qquad
       u\in\langle\sigma_h:h<j-1\rangle,\quad
       v\in\langle\sigma_h:h>j+1\rangle .
\]
Project to \(y\in F_{j+1}\). Then \(\sigma_j y=u y\), contrary
to~\eqref{ive:separate}. Conversely, if this equality occurs, take
\(S=\{j-1,j+1\}\cap I_n\). The source is then exactly
\(F_{j+1}/\langle\sigma_h:h<j-1\rangle\), so the class of \(y\)
is fixed and its fiber has size one.

For \(j=0\) the word \(u\) is empty. Otherwise the equality
\(\sigma_j y=u y\) gives \(y\) and \(u y\) the same image in
\(F_{j-1}\), since \(\sigma_j\) disappears there. Injectivity
on the lower orbit gives \(y=u y\). Either way
\(\sigma_j y=y\), a contradiction.

For normalized cells the internal changes are free by
Proposition~\ref{prop:flags-cascade}. For \(j>0\) use the two
successive projections
\[
        F_{j+1}\longrightarrow F_j\longrightarrow F_{j-1}.
\]
Condition~\textup{(R)} of Theorem~\ref{thm:flags-recognition},
applied at consecutive levels in~\eqref{eq:flags-boundary},
makes the first projection injective on each \(L_j\)-orbit and
the second on each \(L_{j-1}\)-orbit. The first carries the
\(L_{j-1}\)-orbit of \(y\) into an \(L_{j-1}\)-orbit by
equivariance. This proves the required injectivity. Using only
\(q_{j+1,O,j-1}\) would miss a step, since its domain has already
been divided by \(\langle\sigma_j\rangle\).
\end{proof}

Here is a collapse that none of the individual switches detects.
Let \(F=\mathbf F_2^4\) and let the five switches be translations,
in order, by
\[
                e_0,\quad e_1,\quad e_2,\quad e_0+e_1,\quad e_3
\]
in the indicated coordinate basis. In \(F_i\) we divide out the
span of the vectors with switch index greater than \(i\).
None of the earlier individual vectors, of index less than \(i\),
lies in that span. In particular at \(i=2\) the images of
\(e_0,e_1\) coincide but are nonzero. All the initial degree tests
hold. Yet \(D_{234}\) already forgets \(e_0\) and \(e_1\), hence
also their sum. The map \(D_{234}\to D_{24}\) is bijective.
It is the projection \(F_3\to F_2\) that identifies two elements
of a lower orbit, differing by \(e_0+e_1\).

The neighbor hypothesis also has content. In the face poset of
a solid tetrahedron the flag consisting of a vertex and the solid
admits three insertions of an edge. Once a face through the vertex
is specified, there are two. The adjacent ranks localize the
choice, and the two projections keep its occurrences distinct.
\ivleaf
\section{A torus whose vertices occur in pairs}\label{ivs:torus}

Start with the triangular lattice \(\Lambda=\ivZ^2\), with basis
\(a=(1,0)\), \(b=(0,1)\). Its unit directions in cyclic order are
\[
 (d_0,d_1,d_2,d_3,d_4,d_5)=(a,b,b-a,-a,-b,a-b).
\]
Use indices modulo six and write \(\ivD=\{d_0,\dots,d_5\}\).
Choose a finite-index period lattice \(L\subseteq\Lambda\) such
that no nonzero period is a sum of at most three unit steps.
This allows skew periods as well as \(L=m\Lambda\) for \(m\ge4\).
Write \(T=\Lambda/L\) and \(n=|T|\).

The incidence structure \(P_L\) has a vertex for each \(x\in T\), an
edge for each unordered pair \(\{x,x+d_i\}\), and a face for each
\(c\in T\). The vertices of face \(c\) are \(c+\ivD\). An edge
belongs to that face precisely when both its ends do.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,line join=round,every node/.style={font=\small}]
\begin{scope}[xshift=-.24cm]
\foreach \i in {0,1,...,5}{\coordinate (h\i) at ({60*\i}:1.49);}
\draw[fill=ivpale,draw=ivblue,line width=1.1pt] (h0)--(h1)--(h2)--(h3)--(h4)--(h5)--cycle;
\foreach \i in {0,1,...,5}{
\draw[densely dotted,ivblue] (0,0)--(h\i);
\fill[ivblue] (h\i) circle(1.8pt);
\node at ({60*\i}:1.88) {$d_{\i}$};
}
\fill[white] (0,0) circle(.23);
\node at (0,0) {$c$};
\end{scope}
\foreach \offset/\col/\first/\second/\third/\eone/\etwo/\ethree in
{4.35/ivblue/0/2/4/1/3/5,7.56/ivcoral/1/3/5/2/4/0}{
\begin{scope}[shift={(\offset,0)}]
\draw[\col,line width=1.1pt] (90:1.26)--(150:1.26)--(210:1.26)--(270:1.26)--(330:1.26)--(30:1.26)--cycle;
\foreach \an/\lab in {90/\first,210/\second,330/\third}{
\fill[\col] (\an:1.26) circle(2.4pt);
\node[inner sep=0pt] at (\an:.81) {$f_{\lab}$};}
\foreach \an/\lab in {150/\eone,270/\etwo,30/\ethree}{
\node[draw=\col,fill=white,inner sep=1.9pt,line width=.9pt] at (\an:1.26) {};
\node[inner sep=0pt] at (\an:.81) {$e_{\lab}$};}
\end{scope}}
\end{tikzpicture}
\end{center}
\ivcaption{Left, the face at \(c\) in the triangular lattice.
The label \(d_i\) abbreviates \(c+d_i\). Right, the two parts of
the link at \(x\). Squares are edges \(e_i=\{x,x+d_i\}\), dots are faces
\(f_j\) with center \(x+d_j\).}

Which edges lie in a face? Two members of \(\ivD\) differ by a member
of \(\ivD\) precisely when consecutive. One can subtract \(d_0\)
from the other five and rotate by the integral map
\((u,v)\mapsto(-v,u+v)\). No two directions coincide and no new adjacency appears modulo
\(L\), since either event would give a nonzero period of at most
three steps. Hence the boundary
of each face is a hexagon. The edge from \(x\) to \(x+d_i\) lies on
the faces centered at \(x+d_{i-1}\) and \(x+d_{i+1}\). Thus every
incident point and face have two intervening edges, as required.

In \(L_x\) the edge of direction \(i\) joins the two face nodes of
indices \(i-1,i+1\) if we suppress the edge node. We get two triangles,
one on even and one on odd indices. Before suppression these are two
six-cycles. Every geometric vertex splits in two. Every face stays whole.
The surface has
\[
 \widehat V=2n,\qquad E=3n,\qquad F=n.
\]
We have found Euler characteristic zero. We still have to determine
the surface and the action on its flags.

\ivleaf
\Needspace{6\baselineskip}
\begin{proposition}[The surface of the flags]\label{ivp:torus}
Put \(\lambda(u,v)=u+2v\bmod 3\) and \(L_0=\ker\lambda\).
The flags of \(P_L\) form one tiled torus if \(L\not\subseteq L_0\)
and three tiled tori otherwise. Each torus has periods \(L\cap L_0\).
\end{proposition}

\begin{proof}\label{ivp:torus:proof}
Draw the basis vectors at an angle of \(60^\circ\). Give each lattice
point its color \(\lambda\). Each elementary triangle has all
three colors. For one fixed color erase the spokes around every
point of that color, uniting its six triangles into a hexagon.
Do this separately for all three choices, keeping the three planes
disjoint. A center in the lattice now indexes a face in exactly one
plane.

Translate by \(\ell\in L\) and at the same time send plane \(j\)
to plane \(j+\lambda(\ell)\). In the quotient the centers correspond
bijectively to \(T\). Each hexagon has six distinct vertex labels,
so its flags map bijectively to the flags in that face. The two
centers on opposite sides of an edge have the same color, and
are exactly the two centers computed above. All switches therefore
agree. The plane orbits give the asserted components, with stabilizer
\(L\cap L_0\) acting by translations. Compare the period construction
of regular toroidal maps in \citet[\S2, pp.~1241--1243]{ivMW}.
\end{proof}

The margin of \citet[cote~70, scan~116]{GrothCote70} asks
whether finiteness is essential. For example, take \(L=0\) in
the construction above. All neighborhoods are still finite. The
triangular graph is connected, but the flags form three separate
hexagonal tilings of the plane. Translations permute these tilings
transitively. Thus connectedness of the graph of vertices alone
does not give the transitivity of switches in (19).
This example also separates the two finiteness questions in the
\emph{Esquisse} \citep[\S4, pp.~20--22]{GrothendieckEsquisse1997}.
Each face still has six sides. It is the number of faces that
has become infinite.

\paragraph{A second triangulation.}
Even when the flags split into three components, an automorphism
preserving ranks is determined by one flag. The graph on \(T\)
has a six-cycle as the induced graph on each neighborhood. A face
is the neighborhood of its center, and the center is recoverable.
Indeed if two vertices have the same neighborhood, take a common
neighbor. In its six-cycle the two vertices would have identical
neighbors. No two distinct vertices of a six-cycle do.
For the general role of connected contours see
Proposition~\ref{tri:prop-contours}. The recovery of centers
from signed determinant neighborhoods has a different exception
in Proposition~\ref{ivp:ring-stars}.

A flag \((x,\{x,y\},c)\) therefore determines an ordered triangle
\((x,y,c)\) of the triangular graph. Fixing this triangle fixes
the other triangle on each of its edges, since each edge has two
common neighbors. Propagation reaches every triangle by projecting
paths of adjacent triangles in the plane. Thus the action on flags
is free. For \(L=m\Lambda\) it is regular. Translations and the twelve
symmetries of the six directions already move one ordered triangle
to every other.

\ivleaf
\section{Which of these tori admit the affine incidences?}\label{ivs:classification}

For \(P_L\) a \emph{realization} in affine space over a field \(k\)
means distinct labeled points, distinct affine lines and distinct
affine planes for the three ranks. Containment must agree with the
given order in both directions, including containment of a point in
a plane. The points must affinely span the ambient space.
We require the affine symmetries preserving the three families to act
transitively on full flags.

\Needspace{6\baselineskip}
\begin{theorem}[Affine realization of the paired vertices]\label{ivt:field}
Let \(L\) be any finite-index period lattice with no nonzero period
of at most three steps. A flag-transitive realization of \(P_L\)
over \(k\) exists precisely when
\[
       L=p\Lambda,\qquad p=\operatorname{char} k\in\{5,7\}.
\]
It has dimension three and is unique up to a label-preserving affine
isomorphism. With the prime field embedded in \(k\), its points are
\begin{equation}\label{ive:model}
             P(u,v)=(u,v,u^2+uv+v^2),\qquad (u,v)\in\ivF_p^2 .
\end{equation}
The edge lines are the joins of the prescribed pairs. The face at
\(c\) lies in the plane \(w=B(c,z)+1-N(c)\), where \(z=(u,v)\),
\(N(z)=u^2+uv+v^2\) and \(B(c,z)=N(c+z)-N(c)-N(z)\).
\end{theorem}

The \(25\)-point configuration of Theorem~\ref{rf:thm-poly-five}
is exactly the case \(p=5\). In the coordinates
\((u,v,w)=(x-y,y-z,x+y+z)\) of Lemma~\ref{rf:lem-poly-five-group}
its base flag has vertex \(P(0)\), edge from \(P(0)\) to \(P(a)\)
and face of center label \(b\), since \(z=0\) becomes \(w=u+2v\).
Here \(z\) in the change of coordinates denotes the old third
coordinate. See \citet[Theorem A and \S4]{EarlierPolyhedra2026}
for the quadratic coordinates and the two components at each vertex.
We ask the converse question. Could a different placement of the
points make other periods work? The rigidity comes from pairs of
neighboring faces. Their two common vertices force their centers
to have the same displacement from the points carrying the centers'
labels. This determines all second differences.

There is a distinction between the two occurrences of \(c\) here.
\(P(c)\) is a selected vertex, outside its namesake plane. The
center of the hexagon in that plane is a different point. This
distinction is the reason a three-dimensional realization of a
two-dimensional drawing is possible.

\paragraph{The local problem.}
Every combinatorial automorphism is realized. Match its effect on a
flag by an affine symmetry and use the freeness just proved.
An affine map fixing all vertices is the identity by spanning.
In particular the translations of \(T\) are realized.
The stabilizer of a face is transitive on its twelve boundary flags.
Its action preserves the boundary six-cycle, so it induces the whole
dihedral group on the plane of the face.

\ivleaf
\Needspace{6\baselineskip}
\begin{lemma}[Six points in a plane]\label{ivl:six}
For any face of a flag-transitive realization of \(P_L\), put
\(Q_i=P(x+d_i)\) in its plane. There is a point \(C_x\) such that
\begin{equation}\label{ive:center}
 Q_{i-1}+Q_{i+1}=Q_i+C_x,\qquad
 Q_i+Q_{i+3}=2C_x
\end{equation}
for every \(i\). Sums of points here and below are written in any
affine coordinates. The coefficients on the two sides have equal sum.
\end{lemma}

\begin{proof}\label{ivl:six:proof}
Write \(R\) for the rotation \(Q_i\mapsto Q_{i+1}\) and \(M\) for
its linear part on the plane. Three consecutive vertices are
noncollinear since the two selected lines through the middle one
are distinct. Hence \(R\) has order six. A reflection conjugates it
to its inverse, so \(M\) is similar to \(M^{-1}\) and has determinant
\(1\) or \(-1\).

First suppose \(\det M=1\). If \(1\) is an eigenvalue, both
eigenvalues are one. The homogeneous matrix of \(R\) is then
unipotent. In characteristic zero the separability of \(t^6-1\) would
make this matrix diagonalizable and hence the identity. In positive characteristic its order is a power of that
characteristic by the binomial formula. Neither allows order six.

Thus \(R\) has a fixed point, obtained by inverting \(I-M\), and
\(M\) has order six. Distinct eigenvalues are reciprocal primitive
sixth roots, with sum one. A repeated eigenvalue must be \(-1\).
The only way its nontrivial Jordan block has order six is in
characteristic three, where \(-2=1\). In either case
\(M^2-M+I=0\). Apply this to successive differences of the \(Q_i\).
It says that \(Q_{i-1}+Q_{i+1}-Q_i\) is independent of \(i\).
The first identity then gives the second by one more step.

There is a genuine exception for an isolated hexagon.
If \(\det M=-1\ne1\), similarity to the inverse forces trace zero,
so \(M^2=I\). Now \(R^2\) is a translation of order three. The
characteristic is three, and each alternating triple sums to zero.
For instance the orbit of \((0,0)\) under
\((u,v)\mapsto(u+1,-v+1)\) over \(\ivF_3\) consists of two
alternating rows of three points. Reflection \((u,v)\mapsto(-u,v)\)
reverses this cycle.

\ivleaf
All faces are conjugate by translations of the labels. If this
exception occurred once, the alternating sums would vanish at every
center. On vector-valued functions on \(T\) let \(A,B',C\) translate
the argument by \(a,b-a,-b\), respectively. They commute and
\(AB'C=I\). The two sums say
\[
 (A+B'+C)P=0,\qquad (AB'+B'C+CA)P=0.
\]
The second equation uses the three inverse translations.
Expanding the product \((t-A)(t-B')(t-C)\) at \(t=A\) and applying
it to \(P\) gives \(A^3P=P\). This identifies the labels \(0\)
and \(3a\), contrary to the period assumption.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ivt:field}]\label{ivt:field:proof}
Write \(h_x=C_x-P(x)\). The centers \(x\) and \(x+d_i\) have two
common neighbors \(x+d_{i-1}\), \(x+d_{i+1}\). At the second
center the same two neighbors flank the direction \(-d_i\).
Computing their sum in the two hexagons gives
\[
 P(x+d_i)+C_x=P(x)+C_{x+d_i}.
\]
Thus \(h_x\) is a constant vector \(h\) since \(a,b\) generate \(T\).

Lift the labels periodically to \(\ivZ^2\). For a step \(e\) write
\(\Delta_e P(x)=P(x+e)-P(x)\).
The opposite pairs in~\eqref{ive:center} yield
\(\Delta_a^2P=\Delta_b^2P=2h\).
In the face at \(x+a\) the neighbors \(x,x+a+b\) flank \(x+b\),
so
\[
 P(x)+P(x+a+b)=P(x+b)+P(x+a)+h.
\]
Consequently \(\Delta_a\Delta_bP=h\). The corresponding three
differences of \(N\) are \(2,2,1\). After subtracting \(Nh\)
the first differences in both directions are constant. Summing
them, including along negative steps, gives
\begin{equation}\label{ive:forced}
       P(u,v)=P(0)+uU+vV+N(u,v)h .
\end{equation}
The points span a space of dimension at most three. It cannot
have dimension two since there are distinct planes. Hence \(U,V,h\)
form a basis. The period group of this function is exactly \(L\) by
distinctness of the labeled points. The coefficients of \(U,V\)
force both coordinates of a period to vanish in \(k\). Conversely
such a vector preserves the entire formula. Finite index rules out
characteristic zero and in characteristic \(p\) this gives \(L=p\Lambda\).
The period assumption excludes \(2\) and \(3\).

\ivleaf
We now work in the coordinates of~\eqref{ive:model} with
\(p\ge5\). All six prescribed vertices of face \(c\) lie on the
plane in the theorem, by expansion of \(N(z-c)=1\). Three consecutive
ones have noncollinear projections. Thus the plane is forced.
The exact incidence requirement is
\begin{equation}\label{ive:circle}
          \{z\in\ivF_p^2:N(z)=1\}=\ivD.
\end{equation}
Only the prime-field points are selected, even when \(k\) is larger.

The left side has \(p-1\) elements if \(-3\) is a square in
\(\ivF_p\), and \(p+1\) otherwise. Indeed, the \(p+1\) lines through
\((1,0)\) have one residual intersection each with the projective
conic \(u^2+uv+v^2=t^2\). Substituting a line into the quadratic
leaves a linear factor after the known root is removed. The tangent
gives the point itself and every other point determines its line.
There is no line component since the quadratic form has nonzero
determinant. The points at infinity correspond to the roots of
\(X^2+X+1\), hence number two or zero. This proves the count.
It is six only for \(p=5,7\), and both work since \(-3\) is a
nonsquare modulo five and a square modulo seven.

Conversely, in these two cases distinct planes have distinct
linear parts because \(B\) has determinant three. A line through
\(P(z)\) and \(P(z+d_i)\) meets the quadratic graph only at its
endpoints. Indeed the parameter \(t\) of an intersection satisfies
\(t^2-t=0\), since \(N(d_i)=1\). Hence the lines are distinct
and their incidences with the planes are determined by their
endpoints. The points span since the second difference along \(a\)
is twice the vertical unit vector and the projections span the plane.

The argument for a selected line used only \(N(d_i)=1\).
This matters at seven, where \(N\) has isotropic directions
and the argument for arbitrary lines in
Lemma~\ref{rf:lem-poly-five-incidence} would fail.

The dihedral symmetries of \(\ivD\) preserve \(N\). This follows by
substitution for the rotation \((u,v)\mapsto(-v,u+v)\) and reflection
\((u,v)\mapsto(v,u)\). Each symmetry \(z\mapsto Az+c\) of the
labeled tiling generated by these maps and translations lifts as in
\eqref{rf:eq-poly-isometry-lift} to
\[
       (z,w)\longmapsto
       (Az+c,\ w+B(c,Az)+N(c)).
\]
It carries the prescribed points, lines and planes to their images,
so the ordered-triangle argument gives transitivity. The basis in
\eqref{ive:forced} proves uniqueness.
\end{proof}

\ivleaf
\section{What survives a change of base}\label{ivs:base}
At period seven the configuration has \(49\) vertices, \(147\)
edges and \(49\) planes. Its \(588\) flags recover a torus with
\(98\) vertices. At period eleven we can see exactly what
one misses by testing only full flags.

\paragraph{An incidence with no flag above it.}\phantomsection\label{iv:eleven}
On cote~70, scan~119, Grothendieck takes the three orbits of the
members of one flag. On scan~120 he calls (17) automatic. The displayed
condition (33) there concerns a point, a line and a plane already
forming a chain. It asks for a single group element carrying the
initial flag to that chain. Condition (17) on scan~117 also asks
for a line between each incident point and plane
\citep[cote~70, scans~116--120, (11), (15)--(17), (32)--(34)]{GrothCote70}.
Even when every full flag is in the orbit, such a line can be missing.

Keep the points, selected lines and planes of \eqref{ive:model}
over \(\ivF_p\) for any prime \(p\ge5\), and take \emph{all}
containments between them. The test \(t^2-t=0\) still gives exactly
two selected points on a selected line. To find the planes through
that line we may translate and rotate its projected endpoints to
\(0,a\). A center \(c=(u,v)\) must satisfy
\[
 N(c)=1,\qquad B(c,a)=2u+v=1.
\]
Substitution gives \(3(v^2-1)=0\), hence \(c=b\) or \(a-b\).
The selected point--line and line--plane incidences are therefore
unchanged. All full flags are the original ordered triangles and
form a single orbit under the lifted translations and dihedral
symmetries. In particular (33) holds.

\begin{center}
\begin{minipage}{.95\linewidth}
\centering
\begin{tikzpicture}[x=0.63cm,y=0.63cm,every node/.style={font=\small}]
% Project (u,v) to (u+v/2,sqrt(3)v/2), using centered residues.
\draw[ivblue,line width=1.1pt,fill=ivpale]
(0:1) -- (60:1) -- (120:1) -- (180:1) -- (240:1) -- (300:1) -- cycle;
\foreach \angle/\anchorpos/\pair in {
0/west/{1,0},60/south west/{0,1},120/south east/{-1,1},
180/east/{-1,0},240/north east/{0,-1},300/north west/{1,-1}}
{\fill[ivblue] (\angle:1) circle(2.1pt)
 node[anchor=\anchorpos,text=black,inner sep=2pt] {$(\pair)$};}
\foreach \x/\y/\anchorpos/\pair in {
3/1.73205/west/{2,2},0/3.46410/south/{-2,4},-3/1.73205/east/{-4,2},
-3/-1.73205/east/{-2,-2},0/-3.46410/north/{2,-4},3/-1.73205/west/{4,-2}}
{\draw[ivcoral,thick] (\x,\y) circle(2.5pt)
 node[anchor=\anchorpos,text=black,inner sep=5pt] {$(\pair)$};}
\end{tikzpicture}
\ivcaption{The twelve selected points of \(w=1\) at \(p=11\),
projected to their lattice labels in centered representatives.
The six solid points have integral norm \(1\), the hollow points
norm \(12\). The segments show the endpoint pairs of all selected
lines contained in this plane.}
\end{minipage}
\end{center}

For \(p=11\), \(P(2,2)\) lies on the plane \(w=1\) since
\(N(2,2)=12\equiv1\). Yet every selected line in this plane joins
two consecutive members of \(\ivD\) in projection, by the calculation
of the two centers. Neither endpoint can be \((2,2)\). More generally,
each of the \(p^2\) planes has as many unextendible point--plane
pairs as there are solutions of \eqref{ive:circle} beyond the six
directions. The count in Theorem~\ref{ivt:field} shows that the
extension condition holds precisely at five and seven. At those
two primes the issue in (26) is different. Every incident pair
extends, but a single vertex still has two components of completions.

\Needspace{6\baselineskip}
\begin{corollary}[Rigidity over a ring]\label{ivc:ring}
Let \(R\ne0\) be commutative with identity. Use points of \(\ivA^3_R\)
given by sections, and lines and planes given by affine translates
of direct summands of ranks one and two. Require the indicated
inclusions over \(R\), exactly the labeled incidence and spanning
on every geometric fiber, and global affine symmetries acting
transitively on the labeled flags. For \(L\) as in Theorem~\ref{ivt:field},
these data exist exactly for \(L=p\Lambda\), \(p\in\{5,7\}\)
and \(p1_R=0\).
Up to a unique label-preserving affine isomorphism they are obtained
by base change from~\eqref{ive:model}.
\end{corollary}

\begin{proof}\label{ivc:ring:proof}
The global symmetries specialize transitively, so the field theorem
gives \(L=p\Lambda\) with \(p=5\) or \(7\). The lattice fixes \(p\)
in every residue field.
This alone would allow a nonzero nilpotent \(p1_R\).

Three consecutive points frame each plane. Indeed the two
differences are a basis on every fiber, so their map from \(R^2\)
to the direction summand is invertible locally at every maximal ideal,
hence invertible. Lift a rotation of the face by flag transitivity
and regularity of the combinatorial action. Its linear part \(M\) on
the plane satisfies \(M^6=I\) since the sixth power fixes that frame.
On each residue field \(M^2-M+I=0\), and \(t^6-1\) has no repeated
root. Thus the complementary factor
\((M-I)(M+I)(M^2+M+I)\) is invertible on every fiber, hence over
\(R\). Cancellation gives \(M^2-M+I=0\) over \(R\) itself.

The argument from~\eqref{ive:center} to~\eqref{ive:forced} uses only
addition and subtraction. The three columns \(U,V,h\) form a basis
on every fiber, hence over \(R\). Periodicity now gives \(p1_R=0\).
Endpoint pairs and the consecutive triples frame their respective
subspaces, proving uniqueness. Conversely the prime-field model
base changes to any such \(R\). A failed incidence over the prime
field has a nonzero scalar witness, which stays a unit over \(R\).
The displayed symmetries base change as well.
\end{proof}

\ivleaf
\section{The normal subgroup of the switches}\label{ivs:kernel}

After the question about partial flags Grothendieck asks for the
normal subgroup \(N\) and the associated homogeneous map
\citep[cote~70, scans~118--119, (19)--(20), (26)--(28)]{GrothCote70}.
In the two characteristics above we can exhibit generators for
\(N\) as a normal subgroup. The calculation works for every
\(L=m\Lambda\) with \(m\ge4\) prime to three, without requiring an
affine realization. These maps have genus one, so even connectedness
of the full flag graph and transitivity of the geometric symmetries
in the two realized cases do not single out the five spherical maps.
The broader question in the \emph{Esquisse}
\citep[\S4, p.~23]{GrothendieckEsquisse1997} asks which regular
maps can be realized over finite fields. Our affine calculation
fixes the paired vertices, the edges and the hexagonal faces in
advance. The period calculation below depends only on these
incidences and makes sense even when that affine model fails.

Fix the flag \(\Phi=(0,\{0,a\},b)\), writing a face by its center.
The group \(G=T\rtimes D_6\), where \(D_6\) has order twelve, acts
regularly on the flags. Let \(g_i\) take \(\Phi\) to \(s_i\Phi\).
We can read its values on the three vertices of the ordered triangle
directly.
\[
 \begin{array}{c|ccc}
       &0&a&b\\ \hline
 g_0&a&0&b\\
 g_1&0&b-a&b\\
 g_2&0&a&a-b
 \end{array}
\]
For \(g_0\) the endpoints change places. For \(g_1\) the other edge
at zero in the face of center \(b\) has endpoint \(b-a\).
For \(g_2\) the new face has center \(a-b\). Each row specifies an
affine reflection, as one sees by checking the six directions.
In particular \(g_0g_2\) is the half-turn \(z\mapsto a-z\).

Here we use (14)
and (31) of \citet[cote~70, scans~117 and~120]{GrothCote70}
to interpret the doubtful last equality of (29) on scan~119.
The face switch fixes the vertex and edge and moves the face.
Likewise in (32b) it is the very edge \(\gamma a_0\) in the
hypothesis that must be one of the two indicated edges. This
test presupposes a chain. The \hyperref[iv:eleven]{example over
\(\mathbf F_{11}\)} explains why extension in (17) is a separate
requirement.

\Needspace{6\baselineskip}
\begin{proposition}\label{ivp:kernel}
In \(\Gamma\) write
\[
  u=s_0s_1,\qquad v=s_1s_2,\qquad t=(uv)u^3.
\]
For these maps \(N\) is the normal closure in \(\Gamma\) of
\[
                            u^6,\quad v^3,\quad t^m .
\]
The full flag set is a regular \(\Gamma/N\)-set, with
\(\Gamma/N\cong T\rtimes D_6\).
\end{proposition}

\begin{proof}\label{ivp:kernel:proof}
Sending \(s_i\) to \(g_i\) defines a homomorphism
\(\varphi:\Gamma\to G\) by the reflection and half-turn relations.
By \hyperref[iv:two-actions]{the two commuting actions},
the word \(w\) acts on the label \(h\) of the flag \(h\Phi\)
by \(h\mapsto h\varphi(w)^{-1}\).

\ivleaf
The image of \(u\) is rotation through \(60^\circ\) about \(b\),
and that of \(v\) rotation through \(120^\circ\) about
zero. Indeed the linear part of the first takes \(a,b\) to \(b,b-a\),
and the second takes \(a,b\) to \(b-a,-a\).
Thus the image of \(t\) is translation by \(a-2b\), the product
of the two half-turns about \(a/2\) and \(b\) in the plane before
reduction. Its conjugate by \(u\) translates by \(2a-b\).
These vectors have determinant three. They generate \(T\) since
\(m\) is prime to three. The linear parts of the rotation and a
reflection generate \(D_6\). This proves surjectivity and shows
that the three displayed words are in the kernel.

Factor out their normal closure and work in the resulting group.
Even words are generated by \(u,v\), since every successive pair of
letters can be written using these two. Set \(t_j=u^jtu^{-j}\)
with indices modulo six. Then
\[
     uv=tu^3,\qquad v=t_{-1}u^2 .
\]
The relation \((uv)^2=1\) gives \(t_3=t_0^{-1}\). The relation
\(v^3=1\) gives \(t_{-1}t_1t_3=1\). Conjugating these identities
by powers of \(u\) yields
\[
           t_{j+3}=t_j^{-1},\qquad t_jt_{j+2}=t_{j+1}.
\]
In particular \(t_0t_2=t_1\) and \(t_1t_0^{-1}=t_2\).
So \(t_0,t_2\) commute and generate all the \(t_j\).
Both have order dividing \(m\), and their subgroup is normalized by
\(u\). Every even word is consequently a product of an element of
this subgroup and a power of \(u\). There are at most \(6m^2\)
even words in the quotient and at most \(12m^2\) elements in all.
The image \(G\) already has this size. Hence we have found the entire
kernel, and the formula for the action on \(h\) proves regularity.
\end{proof}

There is an instructive contrast between two ways of dividing the
flag set. The normal subgroup calculation recovers every full flag
by a group element without ambiguity. On forgetting the edge and
the face at a fixed point there are still two orbits, by
Proposition~\ref{ivp:split}. Passing from a flag to one of its
entries is exactly where the extra identification occurs.
\ivleaf
\section{Vertex-transitive maps on the twenty-seven lines}\label{ivs:lines}

How many symmetries can a drawing on a surface keep? For the graph
of the lines on a smooth complex cubic surface this is a fairly severe
test. Its \(27\) vertices have \(51\,840\) graph symmetries
(see \ivlinesref). At a vertex there are ten neighbors,
paired off by the five triangles through it. A cyclic order of those
ten neighbors has to contend with the five pairs.

We join two lines when they meet. This is the complement of the
Schl\"afli graph, also the point graph of the generalized quadrangle
of order \((2,4)\) \citep[p.~1136]{ivSaniga}. The word \emph{cubic}
concerns the surface \citep[cote~69, scan~3]{GrothCote69}. The graph has valency ten.
We take a map to be a cellular embedding in a connected closed
oriented surface, up to homeomorphism preserving orientation.
The vertices carry no labels for this equivalence. Symmetries are
the induced permutations of darts. Call a map \emph{reversible} if
it admits an orientation-reversing symmetry.

\Needspace{6\baselineskip}
\begin{theorem}[Symmetry and enumeration]\label{ivt:lines}
For any such map on the graph of the twenty-seven lines the group
of orientation-preserving symmetries has order at most \(27\).
Equality holds precisely for maps transitive on vertices, even if
transitivity is initially required only of the full symmetry group.
In that case the orientation-preserving group acts regularly on
vertices. The counts by its exponent are as follows.
\begin{center}\small
\begin{tabular}{@{}rrrr@{}}
\toprule
Exponent & Oriented maps & Reversible & Forgetting orientation\\
\midrule
3 & \(7\,560\) & \(104\) & \(3\,832\)\\
9 & \(60\,480\) & \(192\) & \(30\,336\)\\
\midrule
Total & \(68\,040\) & \(296\) & \(34\,168\)\\
\bottomrule
\end{tabular}
\end{center}
The full symmetry bound is \(54\), and it is attained.
\end{theorem}

The two point-regular groups are known. They occur in
\citet[Theorem 1.1 and examples following its proof]{ivBG}.
We give an elementary construction of both groups so that the action
on cyclic orders, including reversal, can be seen explicitly.
The choice of a line from which to start will disappear when we
count the maps.

\ivleaf
\section{What the five pairs forbid}\label{ivs:pairs}

Use just the conditions on cote~69, scan~3. The graph is simple,
has \(27\) vertices of valency ten, and each adjacent pair has a
unique common neighbor. Each neighborhood is therefore five
disjoint edges. For any triangle, every outside vertex has exactly
one neighbor on it. It cannot have two, and the triangle sends
\(3\cdot8=24\) edges to the \(24\) outside vertices.

This last count has a converse worth keeping
\citep[cote~69, scan~17]{GrothCote69}. In any nonempty finite
simple graph regular of positive degree \(\nu\) with the same
common-neighbor condition on edges, the neighborhoods are perfect
matchings. Thus \(\nu\) is even. A triangle exists, and the
\(3(\nu-2)\) edges leaving it have distinct outside endpoints.
There are at least \(3(\nu-1)\) vertices. Equality holds if and
only if every outside point sees the triangle, for one triangle
or equivalently for every triangle.

Fix a vertex \(u\). Label the two vertices of each of its neighbor
pairs by zero and one, independently. A vertex \(v\) outside the
closed neighborhood of \(u\) sees exactly one member of each pair,
by the triangle property. Record its choices as a five-bit word.
This is the case \(q=4\) of
Theorem~\ref{thm:trialitarian-binary-coordinate-kernels}.
Grothendieck describes the parity class on
cote~69, scans~18--19 \citep{GrothCote69}. Compare also
\citet[Theorem~7.3, pp.~91--92]{Cameron2015}.
For the application to cyclic orders we need the adjacency rule
as well. Both follow by walking from one word to its neighbors.

In reading scan~18 we exclude \(u\) itself from the domain
of the word map. On scan~19 agreement at the triangle \(t\)
through \(u\) amounts to equality of the singletons
\(t\cap E(x)\) and \(t\cap E(y)\), where \(E\) denotes the
neighbor set. Equality of the differences \(t-E(x),t-E(y)\)
written there is equivalent, though each difference also
contains \(u\).

\Needspace{6\baselineskip}
\begin{lemma}\label{ivl:parity}
The sixteen words are distinct and consist of all words of one
parity. Two of their vertices are adjacent exactly when their words
agree in a single position. Every involution fixing \(u\) fixes
some neighbor of \(u\).
\end{lemma}

\begin{proof}\label{ivl:parity:proof}
For each of the five selected neighbors \(a\) of \(u\), the edge
\(va\) has a third vertex \(v_a\) in its triangle. This vertex is
outside the closed neighborhood of \(u\), since within it the only
neighbors of \(a\) are \(u\) and its mate. The words of \(v\) and
\(v_a\) agree at \(a\) and nowhere else, by uniqueness of the common
neighbor of \(v,v_a\). Thus every word present brings with it the
five words obtained by changing all but one bit. These operations
generate all even bit changes, since composing two different ones
changes just their two exceptional bits. We have already accounted
for sixteen vertices. The five \(v_a\) exhaust the remaining neighbors
of \(v\), proving the adjacency rule.

An automorphism fixing \(u\) acts faithfully on the five pairs with
their individual members, by distinctness of the words. It permutes
the pairs and exchanges members in an even number of them, since
it preserves word parity. For an involution, two pairs exchanged
with each other contribute an even number of member exchanges.
The number of fixed pairs is odd. Swapping the members in every
fixed pair is therefore impossible.
\end{proof}

\Needspace{6\baselineskip}
\begin{proposition}\label{ivp:fivepairs}
The three conditions of cote~69, scan~3, characterize the
intersection graph of the lines. Its vertex stabilizer acts as
\(2^4\rtimes S_5\) on the five pairs. With respect to the
intersection form the integral lattice perpendicular to \(K\)
and a line is the negative \(D_5\) lattice.
\end{proposition}

\begin{proof}
Choose an outside word as origin by labeling the five members
it selects zero. The words then form the even subspace of
\(\ivF_2^5\), with its translations acting simply transitively.
The lemma gives the entire graph, since the word itself gives all
incidences with the five pairs. Thus any two pointed graphs
satisfying the conditions are isomorphic. For existence take the
line classes of Theorem~\ref{thm:cubic-partial-section-model}.
Every permutation of the pairs and every even set of flips
extends, by the same operation on words. These are all the
possibilities by the lemma. Forgetting the origin leaves the
sixteen words as a torsor.

One can now drop a coordinate without losing information. Restore
it as the sum of the other four. A difference of weight \(w\)
in four places lifts to weight \(w+(w\bmod 2)\). Thus adjacency
in the shortened model means weight three or four, as on
cote~69, scan~87. This is the degree-five convention for the
Clebsch graph. The quotient by the all-one vector in five
coordinates gives the same model by taking the even representative
(Theorem~\ref{thm:cubic-pointed-clebsch-squares}).

Here is the integral calculation behind Grothendieck's question
on scan~24. In~\eqref{eq:cubic-line-classes} use \(u=Q_6\).
The five pairs are \(E_i,L_{i6}\) for \(1\le i\le5\). They have
the same sum
\[
  \theta=-K-u=h-e_6.
\]
Center each pair at \(\theta/2\). Its two members become
\(\pm\varepsilon_i\), where
\[
  \varepsilon_i=e_i-\tfrac12\theta,\qquad
  \varepsilon_i\cdot\varepsilon_j=-\delta_{ij}.
\]
Both \(u\) and \(K\) are perpendicular to these five vectors.
They span the common perpendicular over \(\mathbb Q\) by dimension.
Since the first five exceptional coefficients of
\(\sum m_i\varepsilon_i\) are precisely the \(m_i\), integrality
requires \(m_i\in\mathbb Z\). The coefficients of \(e_6\) and
\(h\) then give the one further condition \(\sum m_i\equiv0\bmod 2\).
Thus the single centered members live in the half-lattice.
The differences of members from distinct pairs give exactly the
forty roots \(\pm\varepsilon_i\pm\varepsilon_j\), \(i<j\), as
is also seen by setting \(\sum m_i^2=2\). They generate the
even-sum lattice, since differences move every coefficient to
one place and a sum and a difference give twice a basis vector.
Their reflections exchange two coordinates with equal signs or
with both signs reversed. They preserve \(K,u\) and the integral
line classes, and realize the full group just found.
\end{proof}

For the stabilizer of one line in \(W(E_6)\) compare
\citet[Theorem~9.5.2(i) and the identification on pp.~490--491,
also Proposition~8.6.7, pp.~402--403]{Dolgachev2012}.
It is the finite reflection group \(W(D_5)\) of order \(1\,920\).
For its three orbits see
\citet[\S1.5, pp.~2--3]{ivColomboGeemenD5}, who fix \(E_6\)
in the notation of~\eqref{eq:cubic-line-classes}. Exchanging
the two sixers sends this line to our \(Q_6\).
For the centered pairs see \citet[cote~69, scans~19--24]{GrothCote69}. The uniqueness of the strongly regular
graph with these parameters, phrased for its complement, is due
to Seidel as recorded by \citet{ivBrouwerSchlafli}. Here the number
of common neighbors of a nonadjacent pair, five, follows already
from the choice of one member in each pair.

\ivleaf
\begin{proof}[Symmetry bound]\label{ivt:lines:proof}
Let \(H\) be the orientation-preserving group. It acts freely on
darts. A fixed dart forces its entire vertex rotation to be fixed,
and crossing and rotating reaches every dart. The graph is connected
by the preceding description. Thus \(|H|\) divides \(270\).

An involution would fix a vertex since there are \(27\) of them.
The lemma would give a fixed dart. Hence \(|H|\) is odd, by pairing
each nonidentity element with its inverse. Each vertex stabilizer
is a subgroup of a cyclic group of order ten, since it commutes with
the local rotation and acts faithfully on the neighbors.
Its order is therefore one or five.

Suppose five divides \(|H|\). The number of Sylow five-subgroups
divides \(27\) and is one modulo five, so it is one. A generator
of this normal subgroup fixes a vertex, since \(27\) is not
divisible by five. At this vertex it cycles the five pairs, since
the kernel on pairs is a group of exponent two and the action on
members is faithful. It has no fixed neighbor. Among the sixteen
words there is just one fixed word. Indeed a choice at the first
pair forces all the others by transport around the cycle and returns
consistently after five steps. The two possible choices give
complementary words, of opposite parity.

Thus the normal subgroup fixes exactly two vertices. The odd
group \(H\) permutes that pair trivially, so \(|H|\le5\). Otherwise
\(|H|\) divides \(27\), and the vertex stabilizers are trivial.
Equality now means vertex transitivity. If the full symmetry group
acts transitively, the orbits of its normal subgroup \(H\) are
either one orbit or two equal orbits. The latter is impossible on
\(27\) vertices. Finally the full group has index at most two over
\(H\), proving the bound of \(54\).
\end{proof}

In particular this graph admits no orientably regular map, since
that would require transitivity on all \(270\) darts. There is a
sharp difference between regularity on vertices and regularity
on darts. The next step is to find every group which can be regular
on vertices and then choose the rotation at one vertex freely.

\ivleaf
\section{Three grids and two regular actions}\label{ivs:threegrids}

Write \(\ivF_3\) for the field of three elements. A vertex specifies
two of three coordinates in \(\ivF_3\). Call the missing index its
type \(i\in\ivZ/3\), and mark the missing coordinate by a star.
Two vertices of the same type are adjacent if both specified
coordinates differ. Two of different types are adjacent if the
shared coordinate agrees. This is the partial-section model of
\ivlinesref, with the three alphabets each labeled by \(\ivF_3\).

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \k/\title in {0/{(*,a,b)},1/{(a,*,b)},2/{(a,b,*)}}{
\begin{scope}[shift={({4*\k},0)}]
\node at (.69,.69){\(\title\)};
\foreach \a in {0,1,2}{
 \foreach \b in {0,1,2}{
 \pgfmathsetmacro{\xx}{.69*\b}\pgfmathsetmacro{\yy}{-.69*\a}
 \fill[ivblue!30] (\xx,\yy) circle(2.3pt);
 \ifnum\k=0
  \ifnum\a>0 \ifnum\b>0
   \fill[ivcoral] (\xx,\yy) circle(3.2pt);
  \fi\fi
 \else
  \ifnum\b=0\node[fill=ivgreen,inner sep=2.9pt] at (\xx,\yy){};\fi
 \fi
 }}
 \ifnum\k=0
 \node[circle,draw=ivblue,fill=white,inner sep=2pt] at (0,0){\(o\)};
 \fi
\end{scope}}
\end{tikzpicture}
\end{center}
\ivcaption{The ten neighbors of \(o=(*,0,0)\). In each array the
row and column coordinates, in that order, are the two specified
entries read from left to right. Values run from zero to two.
The four entries marked in the first array have both entries
nonzero. Each of the other arrays has three neighbors. Equal
symbols indicate the two kinds of adjacency to \(o\).}

To check the model intrinsically, each vertex has \(4+3+3\)
neighbors. An adjacent pair of the same type has just the remaining
coordinate pair different from both, and no common neighbor of
another type. For different types the common neighbor must be of
the third type, with both its entries forced. This follows since
a neighbor of either old type would have to preserve and change
the shared coordinate at once. Thus the model satisfies the
hypotheses of Lemma~\ref{ivl:parity}, which determine the graph up
to relabelling one pair to fix the parity.

Let \(\rho\) increase the indices cyclically, sending index \(0\)
to \(1\), and let \(V=\ivF_3^3\) act by adding the specified
coordinates of a vector. Together they act faithfully. Write
\((v,r)\) for translation by \(v\) after \(\rho^r\). Thus
\[
             (v,r)(w,s)=(v+\rho^r w,r+s).
\]
Their group has order \(81\). It is a Sylow three-subgroup of the
graph group. Indeed the stabilizer bound from the five pairs is
\(2^4\cdot5!\), by the faithful even action in the lemma. This
means the stabilizer order divides that number. The displayed
translations and rotation are vertex-transitive, so the three-part
of the full order is at most \(27\cdot3\).

\ivleaf
\Needspace{6\baselineskip}
\begin{lemma}\label{ivl:regular27}
Up to conjugacy in the graph group the regular groups are
\[
   P_t=\{(v,r):v_0+v_1+v_2=tr\},\qquad t=0,1.
\]
Their exponents are three and nine, respectively.
\end{lemma}
\begin{proof}\label{ivl:regular27:proof}
Conjugate a regular group into the Sylow group just found. Its
projection to the rotations must be onto by transitivity on the
types. Its intersection with \(V\) is therefore an invariant plane.
The quotient of \(V\) by this plane has dimension one, and \(\rho\)
acts trivially on it since \(\ivF_3^\times\) has order two.
The plane must contain all differences \(\rho v-v\), which span
the plane of coordinate sum zero. Thus equality holds.

The sum on a lift of \(\rho\) is some \(t\), and multiplication
gives the indicated equation. For each value of \(r\), two
coordinates of \(v\) can be specified freely. The third is forced,
so each target of the base vertex \(o\) is reached exactly once.
Negating all entries interchanges \(t=1,-1\). For \(r\ne0\),
\[
                (v,r)^3=(tr(1,1,1),0).
\]
This proves the exponent claims and separates the two groups.
\end{proof}

Identify the vertices with the elements of \(P_t\) by \(g\mapsto go\).
Write \(S_t\) for the ten elements taking \(o\) to a neighbor.
It is closed under inversion. With the convention just fixed its
membership test is
\begin{equation}\label{ive:s27}
\begin{array}{c|ccc}
r&0&1&2\\ \hline
\text{condition}& v_1v_2\ne0 & v_2=0 & v_1=0 .
\end{array}
\end{equation}
Every cyclic order on \(S_t\) gives a map by translating the order
on the left to every other vertex. The resulting map has \(P_t\)
as its entire orientation-preserving group, by the bound. Conversely
every vertex-transitive map arises this way. An isomorphism must
conjugate the two orientation-preserving groups. After translation
we may require it to fix \(o\), so on \(P_t\) it is a group
automorphism carrying \(S_t\) to itself. Conversely each such
automorphism identifies the indicated orders. It remains to compute
\[
              A_t=\{f\in\ivAut(P_t):f(S_t)=S_t\}.
\]

\ivleaf
\section{Counting the rotations}\label{ivs:rotcount}

\paragraph{Exponent three.}
Write \(a=v_1-v_2\), \(z=v_0+ra\), and \(q=(a,r)^t\).
Since \(v_0+v_1+v_2=0\), the inverse coordinate change is
\(v_0=z-ra,\ v_1=v_0-a,\ v_2=v_0+a\).
The multiplication becomes
\[
           (q,z)(q',z')=(q+q',z+z'+\det(q,q')).
\]
Indeed cyclic permutation of a zero-sum triple preserves \(a\),
and \((\rho^r v')_0=v'_0+ra'\). Expanding the last coordinate
now gives \(ar'-ra'\). Substitution into~\eqref{ive:s27} gives
\[
       S_0=\{(0,\pm1)\}\ \cup\
                 \{(q,0):q\in\ivF_3^2,\ q\ne0\}.
\]
The two central elements in this set are the entire nontrivial
center, by the nondegeneracy of the determinant pairing.

An element of \(A_0\) acts by a matrix \(M\in\ivGL_2(\ivF_3)\)
on the quotient by the center. It must take \((q,0)\) to \((Mq,0)\)
since that is the only allowed lift for \(q\ne0\). The commutator
of \((q,0),(q',0)\) has last coordinate \(2\det(q,q')\), so the
action on the center is multiplication by \(\det M\). Conversely
each such formula defines an automorphism. Hence
\[
                 |A_0|=(9-1)(9-3)=48 .
\]
An involution is diagonalizable with eigenvalues among \(1,-1\).
The scalar \(-I\) fixes just the two central neighbors.
Each of the \(4\cdot3=12\) choices of distinct ordered eigenlines
for \(1,-1\) gives one more involution, fixing just the two
noncentral neighbors on the first line. Thus all thirteen
involutions fix precisely two members of \(S_0\).

\paragraph{Exponent nine.}
Inside \(P_1\) the plane \(V_0\) of zero-sum translations consists
of the identity and the elements of order three. Its intersection
with the center is the constant translations, since
\(\rho v=v\) exactly for constant triples. Elements projecting to
a nonidentity rotation fail to commute with some element of
\(V_0\). Hence the center has order three. Among \(S_1\) there are
two central elements, two noncentral elements of order three, and
six of order nine.

\ivleaf
Choose a noncentral neighbor \(b\) of order three and one \(a\)
of order nine. They generate \(P_1\), since \(b,a^3\) span
\(V_0\) and \(a\) projects to a generator. For any automorphism
there are at most eighteen choices for the image of \(a\) and six
for the image of \(b\). In fact a sharper bound follows from the
commutator. With \([a,b]=aba^{-1}b^{-1}\), we have
\[
          [a,b]=a^{3e}\qquad(e=1\ \text{or}\ -1).
\]
Indeed \(\rho^r-I\) takes the plane of zero sum onto the constant
line for \(r\ne0\), with just that line as kernel. Fixing an image
\(a'\) of \(a\), the equation
\([a',b']=(a')^{3e}\) leaves three possible \(b'\) in the plane,
a coset of the center. At most one of the two opposite noncentral
neighbors of order three belongs to this coset, since passing to
the negative reverses the commutator. Therefore \(|A_1|\le6\).

For equality, translate coordinate zero by one in the original
three grids. This permutation fixes \(o\) and normalizes \(P_1\)
since conjugation adds a zero-sum difference to \(v\).
Also interchange indices \(1,2\) and simultaneously negate all
entries. This fixes \(o\), sends \(\rho\) to \(\rho^{-1}\), and
preserves the equation of \(P_1\). These operations have orders
three and two, the latter inverting the former. Their action is
faithful since \(P_1\) is regular and they fix \(o\). This gives
\(A_1\) of order six. Its three involutions are conjugate. The
one displayed fixes exactly the two neighbors of type zero whose
entries are opposite, and exchanges the two other types.

\paragraph{Forgetting the starting vertex.}
There are \(9!\) cyclic orders at \(o\). Each \(A_t\) acts freely
on these orders. A stabilizer would enlarge the orientation-preserving
group beyond \(27\). Dividing by \(48\) and \(6\) gives the first
column of counts in Theorem~\ref{ivt:lines}. A reversal fixing \(o\)
squares to an order-preserving automorphism fixing \(o\), hence
to the identity. Two such reversals would likewise have trivial
product. We need only count orders reversed by a given involution.

\ivleaf
Start at one designated fixed neighbor. The other fixed neighbor
must be opposite it. Put one element from each of the four exchanged
pairs on the intervening semicircle, in any order. The second
semicircle is forced. Hence each involution reverses \(2^4\,4!=384\)
orders. The numbers of reversible oriented maps are
\[
          \frac{13\cdot384}{48}=104,\qquad
          \frac{3\cdot384}{6}=192 .
\]
They attain the full bound \(54\). All other oriented maps are
paired with their distinct mirror images. This completes the proof
of Theorem~\ref{ivt:lines}.

\section{Genus from ten letters}\label{ivs:genus27}

Let \(R\) be one of the rotations of \(S_t\). The face walk takes
\[
              (g,a)\longmapsto(ga,R(a^{-1})).
\]
For a cycle \(C=(a_1,\ldots,a_l)\) of the ten-letter permutation
\(a\mapsto R(a^{-1})\), put \(o_C=\operatorname{ord}(a_1\cdots a_l)\).
A different starting letter conjugates the product. After \(l\)
steps we have multiplied the vertex on the right by this product.
Thus the cycle gives \(27/o_C\) faces, each of degree \(l o_C\).
There are \(135\) edges, so
\begin{equation}\label{ive:g27}
         F=\sum_C 27/o_C,\qquad g=55-F/2.
\end{equation}

\Needspace{6\baselineskip}
\begin{proposition}\label{ivp:g27}
Every vertex-transitive oriented map of the twenty-seven lines
has genus at least \(19\). Its genus is at most \(46\) for exponent
three and \(52\) for exponent nine. All four endpoints occur.
\end{proposition}

\begin{proof}\label{ivp:g27:proof}
The inversion permutation of \(S_t\) consists of five transpositions.
Each changes the cycle count of \(R\) by one in absolute value.
Thus the number \(c\) of cycles is two, four or six. Every summand
of \(F\) is at least nine for exponent three, at least three for
exponent nine. This gives both upper bounds on genus.

Write \(h\) for the number of cycles with product one. Each has
length at least three. A loop is impossible, and an immediate
reversal would require a fixed point of \(R\). So
\[
               F\le9c+18h,\qquad c+2h\le10.
\]

\ivleaf
At most one of the product-one cycles can have length three.
Indeed, for each inverse pair of neighbors of order three, the
cosets of its cyclic group give nine distinct triangles. If one is
facial, its face walk has constant letter, since the triangle has
edges \(g,ga,ga^2,g\) with \(a^3=1\), in one of the two directions.
These triangles cannot arise from a three-letter cycle.
The inverse pairs of order three account for \(45\) triangles in
the first group and \(18\) in the second. There are just \(135/3=45\)
triangles altogether. A triangle can be facial on at most one side,
since two neighbors at a vertex of valency ten cannot each be the
successor of the other. Each product-one three-letter cycle would
use \(27\) of the remaining triangles. This proves the assertion.

If \(c=6\), two product-one cycles would both have to be triangles.
If \(c=4\), three would all have to be triangles. Thus \(F\le72\)
in both cases. For \(c=2\), \(F\le54\) already. This proves the
lower bound on genus. Explicit extremal rotations follow below.
\end{proof}

The counts by genus give a finer view of the two groups.
In each column headed \(R\) we count the reversible classes among
the oriented classes immediately to its left.
\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
&\multicolumn{2}{c}{Exponent three}&\multicolumn{2}{c}{Exponent nine}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-5}
Genus & Oriented & \(R\) & Oriented & \(R\)\\
\midrule
19&8&0&2&0\\
25&0&0&12&0\\
28&484&8&235&1\\
31&0&0&24&0\\
34&0&0&1\,110&0\\
37&3\,392&38&2\,856&16\\
40&0&0&1\,200&0\\
43&0&0&12\,486&0\\
46&3\,676&58&17\,211&31\\
49&0&0&5\,040&32\\
52&0&0&20\,304&112\\
\bottomrule
\end{tabular}
\end{center}

\ivleaf
\paragraph{Four witnesses.}
Number \(S_t\) from \(1\) to \(10\) by lexicographic order of
\((r,v_0,v_1,v_2)\) in~\eqref{ive:s27}, using \(0<1<2\).
Here \(d^k\) in the last column means \(k\) faces of degree \(d\).
\begin{center}\small
\begin{tabular}{@{}rrll@{}}
\toprule
\(t\)&\(g\)& Rotation & Face degrees\\
\midrule
0&19&\((1\,2\,3\,4\,5\,7\,10\,8\,9\,6)\)&\(3^{36}\,4^{27}\,6^9\)\\
0&46&\((1\,2\,3\,5\,4\,6\,7\,8\,9\,10)\)&\(3^9\,27^9\)\\
1&19&\((1\,2\,3\,8\,5\,9\,6\,10\,7\,4)\)&\(3^{36}\,4^{27}\,6^9\)\\
1&52&\((1\,3\,2\,4\,5\,6\,7\,8\,9\,10)\)&\(45^6\)\\
\bottomrule
\end{tabular}
\end{center}
For example, when \(t=1\) the inverse pairs are \((1,2),(3,4),(5,10),(6,8),(7,9)\),
in the indicated numbering.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\foreach \x/\seq in {0/{1,2,3,8,5,9,6,10,7,4},5.7/{1,3,2,4,5,6,7,8,9,10}}{
\begin{scope}[xshift=\x cm]
\draw[ivblue,fill=ivpale] (0,0) circle(1.33);
\foreach \i [count=\n from 0] in \seq{
 \coordinate (D\i) at ({90-36*\n}:1.33);
 \node at ({90-36*\n}:1.67){\(\i\)};}
\foreach \a/\b/\col in {1/2/ivcoral,3/4/ivcoral,5/10/ivblue,6/8/ivblue,7/9/ivblue}{
 \draw[white,line width=3pt] (D\a)--(D\b);
 \draw[\col,line width=1.1pt] (D\a)--(D\b);
 \fill[\col] (D\a) circle(1.8pt) (D\b) circle(1.8pt);}
\end{scope}}
\end{tikzpicture}
\end{center}
\ivcaption{The last two rotations. Follow a chord to the inverse
and take one step clockwise. On the right each resulting five-cycle
has product of order nine. On the left the cycle through letter
\(2\) is a singleton of order three.}

\paragraph{Reproducing the genus table.}
Fix the first letter to be \(1\) and run through the permutations
of \(2,\ldots,10\). For each order form the successor array \(R\).
Starting at an unvisited \(a\), set \(u=1_{P_t}\) and repeat
\[
      \text{mark }a,\qquad u\gets ua,\qquad a\gets R(a^{-1})
\]
until a marked letter is reached. Add \(27/\operatorname{ord}(u)\)
to \(F\) and continue with the least unmarked letter until none
remain. Enter one count at \(55-F/2\). Enter a second count for
reversal if some involution \(f\) of \(A_t\) satisfies
\(fR=R^{-1}f\) on the ten letters. Divide both counts by \(|A_t|\).
The free action and~\eqref{ive:g27} prove this finite enumeration
rule. The two programs implement it and, independently,
partition the orders into orbits and trace all \(270\) darts of one
representative of each orbit.
\ivleaf
\section{Which pentagons are faces?}\label{ivs:planes}

A list of polyhedra in cote~69, scan~78, gives \(432\) beside
a dodecahedron with a twist. The figure on scan~82 has only ten
vertices after identifications. Where can the twelve pentagons
of a dodecahedron have gone?
See \citet[cote~69, scans~78, 80 and~82]{GrothCote69}.

The discussion of sheets 77 and 81 \citep[\S48, pp.~236--237]{Hua2026} identifies the Petersen graph, explains the indices in the drawing
and verifies the two possible systems of six faces. It reports a computer count of the \(216\) induced Petersen subgraphs and suggests proving it by transitivity. The check of the two face systems is separate from this count. GPT-6 Astra in ChatGPT Pro mode
\citep[claims~833--834]{IVPro69Polytopes} also gives the description
by common non-neighbors and the induced
subgraph counts used below. We will recover the graph, its place in
the cubic surface and its choice of faces from a single pentagon.
Here we allow nonorientable surfaces and keep the vertices of the
ambient graph distinct when counting copies.

Write \(C\) for the graph on the lines and \(W=\ivAut(C)\). In
what follows a copy means an induced subgraph, counted by its
vertex set. Faces, when specified, are part of the data. A pair
graph on \(n\) letters has the two-element subsets as vertices,
two adjacent when disjoint. We use \(ij\) for \(\{i,j\}\).
The pair graph on five letters is the Petersen graph.

\Needspace{6\baselineskip}
\begin{theorem}\label{ivt:planes}
The \(216\) nonadjacent pairs in \(C\) correspond bijectively
to its Petersen graphs. Take the common non-neighbors, excluding
the pair itself. Each graph carries just two systems of simple
pentagonal faces covering each edge twice. Both give the real
projective plane. The group \(W\) is transitive on the \(432\)
resulting maps. Every induced pentagon of \(C\) occurs as a face exactly once.
\end{theorem}

\begin{proof}[The pairs]\label{ivt:planes:proof}
Mark \(u\) and a non-neighbor \(y\). Choose the five labels of
Lemma~\ref{ivl:parity} so that \(y=00000\). The ten other words
nonadjacent to \(y\) have weight two. Their adjacency rule is
disjointness of supports. Call this graph \(P\).

\ivleaf
Which vertices miss the whole of \(P\)? A neighbor of \(u\) sees
the two-subsets containing a specified letter or those avoiding it.
A word of weight four sees the two-subsets containing its missing
letter. Each vertex of \(P\) has neighbors in \(P\). This leaves
just \(u,y\). Consequently the \(27\cdot16/2=216\) pairs already
give that many distinct copies.

Conversely, fix a vertex \(v\) of any Petersen graph. Its three
neighbors in the graph are independent. There are at most
\(\binom53 2^3=80\) choices for them at \(v\). In the word model
based at \(v\), assign the three choices bit zero in the first
three positions. Use a spare position to make the parity even.
Each remaining vertex of the copy sees exactly one of the three
choices, since nonadjacent vertices in a Petersen graph have just
one common neighbor. Its first three bits are a permutation of
\(011\), its last two bits \(00\) or \(11\). These six possibilities
are all needed. Hence there are at most \(27\cdot80/10=216\) copies.

All word models with the same parity are isomorphic by matching
their labels. This proves transitivity on ordered nonadjacent
pairs. Their stabilizer acts as the full symmetric group on five
letters, faithfully because the labels determine the whole graph.
\end{proof}
\Needspace{16\baselineskip}

\begin{center}
\begin{tikzpicture}[line cap=round,line join=round]
\foreach \i/\a/\b in {0/12/35,1/34/25,2/15/24,3/23/14,4/45/13}{
  \coordinate (P\i) at ({90-72*\i}:2.04);
  \coordinate (Q\i) at ({90-72*\i}:.97);
}
\foreach \i in {0,...,4} \draw[ivblue!65,thick] (P\i)--(Q\i);
\draw[ivblue!65,thick] (Q0)--(Q2)--(Q4)--(Q1)--(Q3)--cycle;
\draw[ivgreen,line width=1.5pt] (P2)--(P3)--(P4)--(P0);
\draw[ivcoral,line width=1.35pt,densely dashed] (P2)--(Q2)--(Q0)--(P0);
\draw[ivblue,line width=1.7pt] (P0)--(P1)--(P2);
\foreach \i/\a/\b in {0/12/35,1/34/25,2/15/24,3/23/14,4/45/13}{
  \node[fill=white,inner sep=1.6pt] at (P\i) {\(\a\)};
  \node[fill=white,inner sep=1.4pt] at (Q\i) {\small\(\b\)};
}
\begin{scope}[xshift=5.8cm]
\foreach \i in {1,...,5} \coordinate (R\i) at ({126-72*\i}:1.38);
\draw[ivblue,very thick] (R1)--(R2)--(R3)--(R4)--(R5)--cycle;
\foreach \i in {1,...,5} \node[fill=white,inner sep=2pt] at (R\i) {\(\i\)};
\node[ivblue] at (0,-1.95) {\small cycle of letters};
\end{scope}
\end{tikzpicture}
\end{center}
\ivcaption{The outer face candidate \(12,34,15,23,45\) follows
disjoint pairs. The five pairs themselves form the cycle
\(1,2,3,4,5\) on the letters. The other pentagon through
\(12,34,15\) is obtained by interchanging \(3\) and \(4\).
The dashed path replaces the lower part of the outer cycle.}

\ivleaf
\begin{proof}[The faces]\label{ivt:planes:faces:proof}
Each simple cycle of length five in \(P\) gives five pairs. No
letter occurs more than twice, since successive pairs are disjoint.
All five letters therefore occur twice. The pairs form a simple
two-regular graph on five letters, necessarily a cycle. Conversely
the edges of such a cycle, read in steps of two, give the pentagon
in \(P\). Thus there are \(5!/10=12\) pentagons.

Number the letters. For a cyclic order \(i_1,\ldots,i_5\)
take the sign of the permutation \(j\mapsto i_j\).
Rotation and reversal of the list are even, so the sign is
well defined. Exchanging two letters pairs the six orders of
one sign with the six of the other.

In a map each of the three turns at a trivalent vertex must occur
once. Indeed the three turn counts have pairwise sums two by
the edge condition. Through a given turn there are exactly two
pentagons. To see this, count \(12\cdot5\) turns among the
\(10\cdot3\) possibilities, which are equivalent under letter
permutations. Swapping the letters of the middle pair fixes the
turn and exchanges the two signs. Thus either sign gives a system,
with a circle as link at each vertex. The graph joining pentagons
that share a turn is connected. From any cycle of letters we may
swap any two consecutive letters by using their pair as the middle
vertex. Such swaps connect all orders. Choosing one face therefore
forces all six. Gluing disks gives a connected closed surface of
Euler characteristic \(10-15+6=1\), hence a projective plane.
An odd permutation exchanges the systems.

Finally each letter occurs twice and is absent three times.
Thus every vertex outside \(P\) except \(u,y\) sees the pentagon.
So does every vertex of \(P\), since a pair of letters can meet
at most four of its five pairs. The pentagon alone therefore
recovers \(\{u,y\}\). It remains to
check that these \(216\cdot12\) pentagons exhaust the induced five-cycles of \(C\).
At a vertex there are \(40\) unordered choices of nonadjacent
neighbors. In a fixed order of these two neighbors, the next
two vertices on the long way round are words with leading bits
\(01\) and \(10\), after relabelling. The first has four choices.
The second differs in two of the remaining three positions,
giving three choices. The count is \(27\cdot40\cdot4\cdot3/5
=2\,592\), as required.
\end{proof}

\ivleaf
\section{Two meanings of a sign}\label{ivs:signplane}

The parity that selects the faces uses a numbering of five
letters. How much choice did the numbering introduce? There is
a way to compare all \(216\) decisions at once. Let \(A\) be the
adjacency matrix of \(C\), \(J\) the all-ones matrix, and \(L\)
the real \(-5\) eigenspace of \(A\). Let \(g\) preserve the unordered
pair \(\{u,y\}\). Write \(\epsilon(g)=-1\) if it exchanges the two
face systems of \(P\), \(+1\) otherwise. Similarly let \(\delta(g)\)
measure exchange of \(u,y\).

\Needspace{6\baselineskip}
\begin{proposition}\label{ivp:signplane}
For every such \(g\),
\[
                  \epsilon(g)=\delta(g)\det(g|_L).
\]
Thus a single orientation of the six-dimensional space \(L\)
allows an ordering of a pair and a choice of faces to be compared
consistently under all orientation-preserving symmetries of \(L\).
\end{proposition}

\begin{proof}\label{ivp:signplane:proof}
Two distinct non-neighbors have five common neighbors, by the word
model. Counting walks gives \(A^2=5I-4A+5J\).
Away from constants the eigenvalues are \(1,-5\), with
multiplicities \(20,6\) by the trace. Orthogonal projection to \(L\)
is \(E=(I-A+J/3)/6\). Write \(p_x=Ee_x\) for the projection
of the coordinate vector at \(x\). The nonzero vector \(p_u-p_y\)
is perpendicular to the span \(U\) of the ten \(p_x\) for \(x\in P\).

The Gram matrix on these ten vectors is
\((I-A_P+J/3)/6\). The Petersen adjacency matrix satisfies
\(A_P^2=2I-A_P+J\) by counting common neighbors.
Its eigenvalues are \(3,1,-2\) of multiplicities \(1,5,4\).
The Gram matrix therefore has rank five. We have found the line
and its whole orthogonal complement in \(L\).

\ivleaf
On that line the action has sign \(\delta(g)\). On \(U\) it is
determined by the permutation of \(P\). The five stars of pairs
through a letter are its only independent four-sets. In fact, a
family of pairwise intersecting pairs with no common letter fits
inside a triangle of letters. Thus every permutation of \(P\)
preserving adjacency comes from the five letters.

A transposition of letters has determinant \(-1\) on \(U\).
Here is a direct check. In the ten-dimensional permutation space take the five
incidence vectors of the stars. Their sum is twice the constant vector. They are
independent since \(a_i+a_j=0\) for all \(i\ne j\) implies
all \(a_i=0\) over the reals. The adjacency operator sends a star
vector \(s_i\) to \(2(\mathbf 1-s_i)\). Their span is exactly
the sum of the constant and \(-2\) eigenspaces. Projection of the
ten coordinate vectors to \(U\) therefore identifies this span
equivariantly with \(U\). Permuting letters just permutes its basis.
The determinant on \(U\) is the letter sign, already identified
with \(\epsilon(g)\). Multiplication proves the formula.
\end{proof}

There is even a convention for matching the choices. Order the
letters along the cycle of any face, say \(i_1,\ldots,i_5\).
For \(s_i\) supported on the pairs of \(P\), put
\(q_i=\sum_{x\in P}(s_i)_x p_x\). Use the ordered basis
\[
           (p_u-p_y,\ q_{i_1},\ldots,q_{i_5}).
\]
Changing the face within the same system leaves its orientation
alone. Changing systems or reversing the marked pair reverses it.
This construction uses just the incidence matrix of the lines.

\medskip
One more count will help distinguish the hexagons below. At a
vertex of \(C\) choose two nonadjacent neighbors in \(40\) ways.
For a square there are four words seeing both. For an induced
hexagon, start as in the pentagon count with outer words beginning
\(01,10\). They must be nonadjacent, so their last three bits
agree. The intervening word must start with \(11\) to miss both
marked neighbors and must flip all three remaining bits to meet
both outer words. Thus there are \(27\cdot40\cdot4/4=1\,080\)
squares and \(27\cdot40\cdot4/6=720\) induced hexagons,
in agreement with \ivhexref.

\ivleaf
\section{Six letters and a twisted strip}\label{ivs:strip33}

Draw a hexagon and join each vertex to its opposite. Now every
alternate vertex is joined to all three on the other side. The
graph is \(K_{3,3}\). This time the hexagon has chords. Can it
still bound a face?

Grothendieck raises a doubt about closing a M\"obius band on
cote~69, scan~78. Scan~80 associates an antiprism with two triples
and a bijection. The following specifies the attaching maps in
one interpretation of these data. It requires a hexagonal disk
and three quadrilateral disks with simple boundary walks. We
will see exactly which extra condition on a face would rule it out.

\begin{center}
\begin{tikzpicture}[line cap=round,line join=round]
\foreach \i in {0,1,2}{
 \fill[ivpale] (1.38*\i,0) rectangle ({1.38*(\i+1)},1.38);
}
\draw[ivgreen,line width=1.3pt] (0,0)--(4.14,0) (0,1.38)--(4.14,1.38);
\foreach \i/\a/\b in {0/a/d,1/b/e,2/c/f,3/d/a}{
 \draw[ivcoral,very thick] (1.38*\i,0)--(1.38*\i,1.38);
 \fill[ivblue] (1.38*\i,0) circle (1.6pt) (1.38*\i,1.38) circle (1.6pt);
 \node[above] at (1.38*\i,1.38) {\(\a\)};
 \node[below] at (1.38*\i,0) {\(\b\)};
}
\draw[->,ivcoral,thick] (-.23,1.32)--(-.23,.06);
\draw[->,ivcoral,thick] (4.37,.06)--(4.37,1.32);
\draw[->,ivblue,thick] (4.96,.69)--(5.77,.69);
\begin{scope}[xshift=7.85cm,yshift=.69cm]
\foreach \i/\a in {0/a,1/b,2/c,3/d,4/e,5/f}{
 \coordinate (P\i) at ({120-60*\i}:1.38);
 \node at ({120-60*\i}:1.68) {\(\a\)};
}
\draw[ivgreen,line width=1.3pt] (P0)--(P1)--(P2)--(P3)--(P4)--(P5)--cycle;
\foreach \i/\j in {0/3,1/4,2/5}{
 \draw[ivcoral,very thick] (P\i)--(P\j);
 \fill[ivblue] (P\i) circle (1.7pt) (P\j) circle (1.7pt);
}
\end{scope}
\end{tikzpicture}
\end{center}
\ivcaption{Identify the vertical ends of the rectangle by matching
equal letters. There are three squares around a M\"obius band.
The top followed by the bottom runs once round its boundary.
On the right the boundary is drawn as a hexagon. The three
interior strokes represent the three seams. Their crossings in
the drawing have no incidence meaning.}

\Needspace{6\baselineskip}
\begin{proposition}\label{ivp:cap}
In \(C\) there are \(360\) copies of \(K_{3,3}\). On each, every
perfect matching gives exactly one such projective-plane map
whose hexagon avoids the matching. All \(2\,160\) maps occur
this way.
\end{proposition}

\begin{proof}\label{ivp:cap:proof}
An independent triple has exactly three common neighbors.
Use the pairs through the first vertex to label the words.
Take the second vertex as the zero word. The third has weight two.
The three zero positions give the common neighbors. They
are independent, as an adjacent pair has a unique common
neighbor. Applying the same construction again recovers the
first triple. There are \(216\cdot10/3=720\) triples, giving
\(360\) copies.

\ivleaf
Removing a matching leaves a six-cycle. The matching edges
are its diameters. Glue a square along each pair of diameters
and the two boundary edges between them, as in the strip.
Conversely a square has to contain two boundary edges or more
since the matching edges are disjoint. The three squares
have just six boundary-edge occurrences between them, so each
has exactly two and uses two diameters. Each diameter must
occur twice. This forces the three pairs, hence the squares.
The strip has one boundary circle. Capping it gives a projective
plane. Each matching has been recovered from the unique hexagon.
\end{proof}

The hexagon meets each square along two separate edges. Thus
the construction fails the axiom that two faces may intersect
only in a single common cell, even though each closed disk is
embedded. Requiring the boundary graph of each face to be
induced would also exclude this map. These distinctions matter
for the caution on scan~78.

Here is the six-letter description. Recall from \ivpairref\
that \(C\) contains \(36\) pair graphs on six letters. They are
the complements of the double-sixes. We call each such fifteen-point
graph an \emph{envelope}. Permutations of its six letters give all
its automorphisms, and each extends to \(C\) in two ways.

Split the six letters into two triples. The three pairs within
one triple and the three pairs within the other make a \(K_{3,3}\).
The third vertices of its nine edges in their unique triangles are
exactly the nine cross pairs. Thus the six vertices force their
whole envelope. Since \(36\cdot10=360\), every copy occurs
once. A matching between the sides is a matching of letters,
by matching the omitted letter of each pair. The stabilizer of the
support has order \(2(3!)^2\cdot2=144\), as on scan~80. Specifying
the matching reduces the order to \(24\).

Place the letters on a circle, up to rotation and reversal.
The two triples alternate and matched letters lie opposite.
Conversely deleting the matching from the complete bipartite graph
on the \emph{letters} gives the circle. Equivalently replace each
letter on the circle by the pair of the other two letters on
its side to read the actual hexagonal face in \(C\). In each
envelope there are \(6!/12=60\) maps.

\ivleaf
\section{Swapping neighbors on a six-cycle}\label{ivs:cubemove}

Start with a cube and shrink one edge to a point. Call the resulting
graph \(Q\). It has a vertex of valency four where two triangles
meet. The two vertices outside those triangles form an edge. A
copy in \(C\) will count a change from one projective-plane map
to another. In particular it need not come from shrinking an edge
of a specified cube in \(C\).

\Needspace{6\baselineskip}
\begin{theorem}\label{ivt:cubemove}
The induced copies of \(Q\) in \(C\) are in natural bijection
with the edges of the following graph. Its vertices are the
\(2\,160\) maps of Proposition~\ref{ivp:cap}. Two maps are adjacent
if they have the same envelope and one circular order of its
letters is obtained from the other by interchanging two consecutive
letters. There are \(36\) connected components of \(60\) vertices
and \(180\) edges each. The bijection commutes with every symmetry
of \(C\).
\end{theorem}

\begin{center}
\begin{tikzpicture}[line cap=round,line join=round]
\foreach \x/\a/\b in {-4.1/6/2,4.1/2/6}{
\begin{scope}[xshift=\x cm]
\foreach \i/\j in {0/1,1/\a,2/\b,3/4,4/3,5/5}{
  \coordinate (P\i) at ({150-60*\i}:1.15);
  \node at ({150-60*\i}:1.49) {\(\j\)};
}
\draw[ivblue,thick] (P1)--(P0)--(P5)--(P4)--(P3)--(P2);
\draw[ivcoral,line width=1.6pt] (P1)--(P2);
\draw[ivgreen,thick] (P0)--(P3);
\draw[ivblue!75,densely dashed,thick] (P1)--(P4) (P2)--(P5);
\foreach \i in {0,...,5} \fill[ivblue] (P\i) circle (1.45pt);
\end{scope}}
\coordinate (C14) at (0,0);
\coordinate (C23) at (-.85,.98); \coordinate (C56) at (.85,.98);
\coordinate (C36) at (-.85,-.98); \coordinate (C25) at (.85,-.98);
\coordinate (C45) at (-1.68,0); \coordinate (C13) at (1.68,0);
\draw[ivgreen,very thick] (C23)--(C14)--(C56)--cycle
  (C36)--(C14)--(C25)--cycle;
\draw[ivblue,thick] (C23)--(C45)--(C36) (C56)--(C13)--(C25);
\draw[ivcoral,thick] (C45) .. controls (-2.28,-2.36) and (2.28,-2.36) .. (C13);
\foreach \i in {14,23,56,36,25,45,13}
 \node[fill=white,inner sep=1.6pt] at (C\i) {\(\i\)};
\end{tikzpicture}
\end{center}
\ivcaption{Interchange \(6\) and \(2\). The three diameters on
the left are \(14,25,36\) and on the right \(14,23,56\).
Their union gives the two triangles through \(14\) in the center.
The vertices \(13,45\) are common to the two bipartite supports.
The seven labels on the middle graph are pairs of letters.}

For a map let \(B\) denote the six vertices of its \(K_{3,3}\)
and \(D\) the third vertices of its matching edges. In letters
\(D\) is the three opposite pairs. Given a move with end data
\((B,D)\), \((B',D')\), take
\begin{equation}\label{ive:qswap}
                   (D\cup D')\ \cup\ (B\cap B').
\end{equation}

\ivleaf
\begin{proof}\label{ivt:cubemove:proof}
Relabel the letters into the order \(1,6,2,4,3,5\) with the
swap at \(6,2\). The alternating triples change from \(123,456\)
to \(136,245\). The two supports intersect in \(13,45\). Together
with the diameters they give
\[
             14,\quad 23,56,\quad 25,36,\quad 13,45.
\]
Disjointness gives precisely the edges drawn. This proves that
\eqref{ive:qswap} always gives \(Q\).

From these seven vertices take the third vertex of each edge in
\(C\), and repeat. In the first round we gain \(12,16,24,26,46\),
in the next \(15,34,35\). This forces the whole envelope, since
a pair graph on six letters already contains the third vertex of
every edge in it.

The vertex of valency four is \(14\). The two triangles through it
recover the unordered pair \(D,D'\). The two remaining vertices
are \(13\) and \(45\). For each of \(D,D'\) we must split the
letters into triples so that \(13,45\) are internal pairs and the
three diameters are cross pairs. For \(D=\{14,25,36\}\),
\(1,3\) lie together, opposite \(4,5\). The partner of \(5\)
must be with \(1\), that of \(3\) with \(4\). The other diameter
set forces the second split in the same way. Split and diameters
recover the circle. This proves injectivity even for unordered
moves.

The six swaps give six different neighbors. Indeed the only
split that can result from exchanging a letter from each side
determines the exchanged pair by comparing triples with two
letters in common. Successive adjacent swaps generate all linear
orders, hence also all circular orders. Thus each envelope accounts
for one component of \(60\cdot6/2=180\) edges. The construction
uses only graph operations, and a change of the six labels changes
none of the data.

\ivleaf
It remains to show that all contracted cubes occur. Count them
from the vertex \(v\) of valency four. Choose two of its five
neighbor pairs. The two remaining vertices are words. They must
be adjacent and give opposite answers in both chosen positions,
so that each member of each pair sees one of the two words.
Choose one word arbitrarily, then flip the two chosen positions
and two of the three left over. Conversely this always gives
exactly \(Q\). There are
\[
         27\binom52\frac{16\cdot3}{2}=6\,480=36\cdot180
\]
copies. This proves surjectivity.
\end{proof}

This count can settle a question of arithmetic without settling
a question of handwriting. The two products in the transcription
of cote~69, scan~78, evaluate to
\[
 45\cdot8\cdot16\cdot3=17\,280,\qquad
                  2^4\cdot3^4\cdot5=6\,480.
\]
The second agrees with the graph count. The number \(2\,160\)
counts the maps at the ends of the moves. The distinction between
a move and a map accounts geometrically for a factor of three.
There is no need to assign this distinction to the manuscript.

\medskip
\noindent\textbf{The uncontracted cube.}
At a vertex choose three independent neighbors in \(80\) ways.
Give them the first three zero labels as in the Petersen argument.
The three vertices at distance two in the cube must have exactly
one \(1\) among their first three bits, in the three different
positions. Their tails are \(01\) or \(10\). They must be mutually
nonadjacent, so all three tails agree. The opposite vertex begins
with \(111\) and must have the other tail to meet all three. This
gives \(27\cdot80\cdot2/8=540\) cubes.

There are therefore equally many cubes with a marked edge and
contracted cubes. The equality \(540\cdot12=6\,480\) by itself
supplies no contraction inside \(C\). In fact the two ends of a
cube edge have a unique common neighbor in \(C\). Replacing
both ends by that neighbor would lose all four incident edges
to the rest of the cube, by the triangle property.

\ivleaf
\subsection{How many cubes belong to one point?}\label{ivs:cube-center}

There are two ways to mark a cube by a point of the cubic
graph. The factor \(27\) in \(27\cdot10\cdot2\) on cote~69,
scan~78, has a useful interpretation by way of the centered
squares on cote~74, scans~135--136
\citep{GrothCote69,GrothCote74}.

\Needspace{6\baselineskip}
\begin{corollary}\label{ivc:cube-center}
Every induced cube has a unique outside point adjacent to none of
its vertices. It lies in a unique fifteen-point envelope, which
contains this center. For each point there are \(20\) cubes
centered there and \(160\) having it as a vertex.
Its ambient stabilizer has order \(96\) and acts on it
through all \(48\) cube symmetries.
\end{corollary}

\begin{proof}
A square has just one outside point missing it
(Proposition~\ref{prop:cubic-square-envelopes}).
Two incident faces of the cube sharing an edge form an induced
bicarré, so have the same center by
Theorem~\ref{thm:cubic-bicarre-envelope}. The face adjacency
graph is connected. Thus one point misses the whole cube, and
any single face determines that point.

In the notation of Theorem~\ref{thm:cubic-pointed-clebsch-squares},
take the sixteen non-neighbors of the center as a torsor under
\(\ivF_2^5/\langle\boldsymbol1\rangle\). Passage to the unique
even representative sends a coordinate generator to a change
of the other four bits, exactly as in Lemma~\ref{ivl:parity}.
Opposite edges of each square have the same direction. Hence a
cube consists of a coset of the span of three distinct generators.
Conversely each such coset is an induced cube, since the sole
relation uses all five generators. There are \(\binom53\cdot2\)
choices. A ladder already determines its cube. Indeed its two
squares have a common edge, and their other two directions
are distinct since a vertex has only one neighbor in each
direction. The three directions and one vertex determine the
coset. Conversely the two faces at any edge of a cube give
such a ladder, with that edge as its unique middle rung.
Thus each cube contributes twelve ladders, accounting for
\(540\cdot12=6480\).

Formula~\eqref{eq:cubic-pointed-kneser-envelope} gives
an envelope containing the coset and its center. Any envelope
containing the cube contains a bicarré in it, which forces uniqueness.
Counting now gives \(27\cdot20=540\) cubes and, by transitivity,
\(540\cdot8/27=160\) through one vertex.

Fix a cube \(C=t+W_J\) as in
\eqref{eq:cubic-pointed-kneser-envelope}. Every automorphism
preserving \(C\) fixes its unique center. With \(t\) as
origin, such a map has translation in \(W_J\) and permutes
the five directions preserving \(J\). Conversely each such
choice works by Theorem~\ref{thm:cubic-pointed-clebsch-squares}.
Thus
\[
 \operatorname{Aut}(S,C)\cong
 (W_J\rtimes\mathfrak S(J))\times\mathfrak S(I\setminus J).
\]
The first factor acts as the full cube group by
Theorem~\ref{thm:abstract-cube-intrinsic-groupoids}.
The second exchanges the two unused directions and fixes
the entire envelope pointwise. Completing triangles from
the cube generates the envelope
(p.~\pageref{cb:closure}), so its automorphism over a
given cube symmetry is unique. The ladder of
Theorem~\ref{thm:cubic-bicarre-envelope} has the same
pointwise kernel.
\end{proof}

The distinction between prescribed and induced edges becomes
particularly sharp here. Four consecutive rungs of an induced
prism of length at least five would give an induced
\(P_4\square K_2\), excluded in
Proposition~\ref{prop:cubic-induced-ladder-prism-exclusion}.
One can see the contradiction directly from the third points
on scan~136. Complete the first two rungs to triangles by
\(a,b\), respectively. These points are outside the triangle-free
ladder. Both endpoints of the last rung miss
the first two rungs, so both see \(a\) and \(b\). Uniqueness
forces \(a=b\). But the common neighbors of a first-rung
endpoint and \(a\) would then include its mate and the adjacent
second-rung endpoint. The obstruction uses the missing edges.

\ivleaf
\section{What three stacked triangles specify}\label{ivs:prisms}

The double prism on cote~69, scan~78, is drawn with three triangular
levels. It matters whether we prescribe the edges, the levels or
just their union. Here are the counts, using the same incidence
rule throughout.

There are \(27\cdot5/3=45\) triangles in \(C\). A triangle meets
\(1+3\cdot4=13\) triangles including itself. Two disjoint ones
are joined by a perfect matching, by the triangle property.
They induce a triangular prism. This gives
\(45\cdot32/2=720\) prisms.

\Needspace{6\baselineskip}
\begin{proposition}\label{ivp:prisms}
Three disjoint triangular levels with the matching edges between
consecutive levels give \(15\,840\) subgraphs of type
\(K_3\square P_3\) in \(C\), where \(P_3\) is the three-vertex
path. None is induced. If each column is required to close into
a triangle, the number falls to \(720\), on \(120\) vertex sets.
\end{proposition}

\begin{proof}\label{ivp:prisms:proof}
For two disjoint levels there are exactly three triangles meeting
both, one for each matched edge. A third disjoint level therefore
has \(45-13-13+3=22\) choices. Use the first two as the unordered
ends. The middle is distinguished, and all edges of the subgraph
are now forced. Conversely its triangles recover the levels.
The end matching always gives additional edges of \(C\).

To close each column, the middle vertices must be the third points
on the end matching. Denote the ends by \(a_i,b_i\), matched at
equal indices, and the third points by \(c_i\). For \(j\ne i\)
the point \(c_i\) misses \(a_j,b_j\) since it sees \(a_i,b_i\).
It must therefore see \(c_j\). The three points are distinct by
the same triangle property. They form the middle triangle. The
nine vertices induce the three-by-three grid, with two choices
of direction and three choices of middle level per vertex set.
\end{proof}

\ivleaf
\subsection{Following a column back to its starting level}
\label{ivs:prism-orbits}

The entry \(45\cdot8\) beside the double prism in
\citet[cote~69, scan~78]{GrothCote69} is half the count with
three closed columns. Can the two choices to be identified be
recovered from the geometry? First walk along the three matchings,
including the omitted one between the ends. The permutation on
the starting level records exactly which columns close.

\Needspace{12\baselineskip}
\begin{center}
\begin{tikzpicture}[x=0.87cm,y=0.60cm,font=\small]
\foreach \offset/\p/\q/\r/\fix in {0/1/2/3/3,4.7/2/1/3/1,9.4/2/3/1/0}{
  \begin{scope}[xshift=\offset cm]
    \foreach \x/\lab in {0/A,1/T,2/B,3/A}
      \node at (\x,3.65) {\(\lab\)};
    \foreach \i in {1,2,3}{
      \draw[thick] (0,\i)--(2,\i);
      \node[left] at (0,\i) {\(\i\)};
      \node[right] at (3,\i) {\(\i\)};
    }
    \foreach \i/\j in {1/\p,2/\q,3/\r}
      \draw[densely dashed,thick,preaction={draw=white,line width=3pt}]
        (2,\i)--(3,\j);
    \foreach \i in {1,2,3}
      \foreach \x in {0,1,2,3} \fill (\x,\i) circle (1.45pt);
    \node at (1.5,0.2) {\(\fix\) fixed};
  \end{scope}}
\end{tikzpicture}
\end{center}
\ivcaption{The two solid matchings label the middle \(T\) and
the far end \(B\) from \(A\). Read the dashed matching in the
ambient graph to return to the same \(A\). Edges within the three
levels are suppressed. Crossings carry no vertices.}

\Needspace{11\baselineskip}
\begin{theorem}\label{ivt:prism-orbits}
For the stacks of Proposition~\ref{ivp:prisms}, the following
are the orbits under \(W\). A stack remembers the selected edges.
A support remembers just the nine vertices.
\[
\begin{array}{c|r|r|r|r}
 \text{closed columns}&
 \text{middles per end pair}&\text{stacks}&\text{supports}&
 |\mathrm{Stab}(\text{stack})|\\ \hline
 3&1&720&120&72\\
 1&9&6\,480&2\,160&8\\
 0&12&8\,640&2\,880&6
\end{array}
\]
There is no \(W\)-invariant pairing of the \(720\) stacks in
the first row.
\end{theorem}

\begin{proof}
For fixed ends \(A,B\), let \(D\) be the triangle of third
points \(c_i\) constructed above. A column closes precisely when
its middle point lies on \(D\). Of the five triangles through
\(c_i\), omit \(D\) and the column through \(c_i\). The other
three miss both ends, since the only neighbors of \(c_i\) on
the ends are already used by the column. This gives nine choices
meeting \(D\) once. A triangle meeting it twice is \(D\) itself.
There remain twelve choices.

In the induced graph any triangle other than a level meets all
three levels. It is a closed column, by the matching property.
Consequently a second partition into triangles would have to
use three such columns. In the last two rows the levels are
therefore recoverable and there are three choices of middle.
In the first row the grid admits both partitions. This proves
the counts, including the distinction between the three kinds
of support.

To see transitivity, put the grid \(A\cup B\cup D\) in the product
\(X\times Y\) of the partial-section model of
\S\ref{ivs:threegrids}, writing \(Z\) for the third alphabet.
We can do this by the grid transitivity proved in
Theorem~\ref{thm:cubic-grids-root-planes}. In level and column
coordinates adjacency on the grid means agreement in one coordinate.
The change \((i,j)\mapsto(i+j,i-j)\) over \(\ivF_3\) turns this
into the product convention of differing in both.

We use the three factors of
Proposition~\ref{prop:cubic-triangular-prism-markings} explicitly.
The six triangles in \(X\times Y\) are the graphs of bijections.
Use \(D\) to identify \(X\) with \(Y\). The two derangements,
the opposite three-cycles, now give exactly \(A,B\). Thus every
pair has the same form. In particular its stabilizer has order
\(51\,840/720=72\). We can see all of it. Relabel \(X,Y\)
simultaneously, relabel \(Z\) freely and exchange the two
identified alphabets \(X,Y\). These commuting factors give
\(S_3\times S_3\times S_2\), already of the required order.
The exchange inverts the bijections. Conjugation by an odd
permutation of the shared labels also interchanges the ends.
Hence the subgroup preserving each end has the two free \(S_3\)
factors, with exchange prescribed by the first parity. The
subgroup fixing the six points individually is \(S_Z\). Compare
the markings in \citet[cote~69, scans~10--14]{GrothCote69}
and \citet[cote~74, scan~135]{GrothCote74}.

A middle meeting \(D\) just once is
\(\{(i,i),(i,z),(z,i)\}\), in the respective products
\(X\times Y,Y\times Z,Z\times X\). The nine choices are conjugate.
A triangle missing the grid lies entirely in one of the other
two products, since a vertex in one product cannot see two
adjacent vertices in a second. Relabeling \(Z\) and exchanging
\(X,Y\) give all twelve. This proves the orbit assertions.

Finally, a partner of the closed stack would have to be fixed
by its stabilizer. In particular the partner's unordered pair of
ends would be invariant under a three-cycle on \(Z\). This
element must fix each end setwise. Its orbits off \(X\times Y\)
are independent triples, so both ends lie in \(X\times Y\).
On its six bijections the diagonal \(S_3\) acts by conjugation
with orbit sizes \(1,2,3\). The only invariant two-element set
is the original pair of ends, which forces the original closed
stack.
\end{proof}

Thus even forgetting data equivariantly cannot turn the closed
stacks into a transitive set of \(360\) objects. The fibers would
be pairs. The \(360\) bipartite supports in
Proposition~\ref{ivp:cap} have their own construction. The drawing alone
does not determine the faces of the double prism \citep[claim~835]{IVPro69Polytopes}.

There is also a simple test with faces. On the selected edges
of \(K_3\square P_3\), require distinct simple triangular or
quadrilateral boundary cycles, with each edge used twice. An
end edge belongs only to its end triangle and the square directly
beside it. Indeed a four-cycle must change level twice and
use one edge on each of two successive levels. The six end
edges therefore force the two caps and all six squares. They
already cover each edge twice, leaving no place for the middle
triangle. Attaching disks along these cycles gives the boundary
of a triangular prism subdivided halfway up its sides, a sphere.
This face convention singles out no further choice of stack.
\ivleaf
\subsection{Recovering the two three-element sets}\label{ivs:prism-pinning}

The proof also explains a more economical notation on cote~69.
Grothendieck calls the choice of labels an \emph{épinglage}.
With the ends ordered, two sets of three letters suffice, without
a choice of cyclic order \citep[cote~69, scans~10--14 and~27]{GrothCote69}.
Which letters can one read off the picture?

Take \(I=A\), the first end. Give the levels \(A,B,D\)
the indices \(0,1,2\), respectively. Use the matching through
\(i\in I\) to label one point in each level. The second set
\(\Pi\) comes from outside their grid \(G\). Between the two
partner grids of \(G\), keep only edges joining one to the
other. Take \(\Pi\) to be the set of connected components.
Indeed the two grids are \(Y\times Z\) and \(Z\times X\).
Each \(z\in Z\) gives one component, the complete bipartite
graph between \(Y\times\{z\}\) and \(\{z\}\times X\).
This also describes the second three-set in
Proposition~\ref{prop:cubic-triangular-prism-markings}.

Let \(\omega(I)\) be the two cyclic orders on \(I\), regarded
as successor permutations. The vertex set is
\[
  (I\times\ivF_3)\ \sqcup\ (I\times\Pi\times\omega(I)).
\]
Within the first part, distinct points are joined when they agree
in one coordinate. The mixed adjacency is
\[
   (i,\nu)\sim(j,\pi,\rho)\quad\Longleftrightarrow\quad
          j=\rho^\nu(i).
\]
In particular an outside point determines \(j\) by its neighbor
on the first end and then determines \(\rho\) by its neighbor on
the second. The last display of incidence rules on scan~14 has
unbound indices. For two distinct outside points the rule, with
all indices specified, is
\[
 (j,\pi,\rho)\sim(j',\pi',\rho')
 \quad\Longleftrightarrow\quad
 \begin{cases}
    j\ne j'\ \text{and}\ \pi\ne\pi',&\rho=\rho',\\
    \pi=\pi',&\rho\ne\rho'.
 \end{cases}
\]

To verify this reconstruction, temporarily choose a cycle \(s\)
on \(I\). Use \(X=Y=I,\ Z=\Pi\) as labeled copies. In \(X\times Y\)
write the point \((i,\nu)\) as
\[
                   (s^\nu i,s^{-\nu}i).
\]
For equal indices \(\nu\) both entries change when \(i\) changes.
For unequal indices and \(i\ne i'\), exactly one entry agrees.
The two remaining products realize the outside points by
\[
 (j,\pi,s)\longmapsto(\pi,j)\in Z\times X,\qquad
 (j,\pi,s^{-1})\longmapsto(j,\pi)\in Y\times Z .
\]
These formulas give the claimed incidences by
Theorem~\ref{thm:cubic-partial-section-model}. They can always be
used on the original grid. Identify both alphabets along \(A\)
and take \(s\) to be the cycle whose graph is \(B\), since for
\(\nu=1\) the second entry is the image of the first under \(s\).
Reversing the temporary cycle interchanges the alphabets.

Every pair of bijections on \(I,\Pi\) transports these formulas,
acting on the cycles by conjugation. Conversely every isomorphism
preserving the ordered ends induces these bijections and is
determined by them, since the labels were recovered by incidence.
This gives the equivalence on isomorphisms as well as objects.
It accounts for \(1\,440\) ordered pairs of ends and
\(1\,440\cdot 3!=8\,640\) embeddings of a fixed triangular prism.
The latter leave just the six permutations of \(\Pi\) free.
In the notation of scan~27 one can use a two-dimensional binary
space in place of \(\Pi\). Adjoin a zero and declare the sum of
two distinct nonzero letters to be the third. This is the addition
table of \(\ivF_2^2\) in any labeling of its nonzero vectors.
\ivleaf
\subsection{Where a count of 360 does arise}\label{ivs:prism-supports}

There is a relation between the two drawings if we use the
\emph{second} row of the table. Watch the two middle points that
have left the grid. They are joined, and record a common letter.

\Needspace{6\baselineskip}
\begin{proposition}\label{ivp:prism-projection}
The stacks with one closed column map naturally onto the
\(360\) induced \(K_{3,3}\)'s. The fiber over such a graph
consists of the eighteen flags \(p\in D\) in a canonically
determined grid, with \(D\) a triangle. Each stack in the fiber meets the
bipartite graph in just one edge.
\end{proposition}

\begin{proof}
First describe an induced \(K_{3,3}\) by its two independent
triples. Each triple determines a unique grid
by Theorem~\ref{thm:cubic-grids-root-planes}. In product
coordinates put the first triple in a row of \(Y\times Z\),
say \(Y\times\{z\}\), exchanging the alphabets if necessary.
Its common neighbors are exactly \(\{z\}\times X\). Thus each
bipartite support is a component of the kind just used to
construct \(\Pi\). The two grids are disjoint partners. The remaining grid
\(G=X\times Y\) is intrinsic, even if the two sides are exchanged.

Now start with a stack with one closed column. Its ends determine
\(G\), and the missing triangle \(D\) in \(G\) meets the middle
level in a single point \(p=(x,y)\). The other two middle
points are \((y,z),(z,x)\) for some \(z\). In each partner grid take the
neighbors of the endpoint in the other partner grid. We obtain
\[
          Y\times\{z\}\qquad\text{and}\qquad\{z\}\times X .
\]
These are precisely the two sides of the required graph.
The construction uses only incidence.

Conversely, given that graph and \(p\in D\subset G\), the ends
are the two triangles in \(G\setminus D\). Each side of the
bipartite graph has exactly one neighbor of \(p\), respectively
\((y,z)\) and \((z,x)\). They complete \(p\) to the required
middle level. The two constructions undo each other. In
particular \(360\cdot6\cdot3=6\,480\).
\end{proof}

This accounts for a factor of eighteen by a specified operation
on a stack. We find no instruction to perform it in the notes
on cote~69, scans~78 and~80.
\ivleaf
\section{Can all the single faces be right?}\label{ivs:singleton}

Take a cube, and identify two opposite corners. No square in it
has lost a corner. If we keep the whole cube and the new vertex
fixed, however, there are two ways to start a flag. Can we pass
from one to the other without moving the two things we fixed?

On cote~76, scan~4, Grothendieck replaces \emph{Proposition} by
\emph{Axiom~4} for single faces and asks whether all types follow.
The range beside the orbit map appears to stop one rank short
of the top. We test even the stronger assumption at every rank.
The left column also mentions Axiom~4 in the lower posets
\citep[cote~76, scans~3--5]{GrothCote76}.

Use ranks \(0,\ldots,d\). Throughout, every chain extends to a
full flag and a flag missing just one rank has exactly two
extensions. This includes the two choices at each end. Join
full flags differing at just one rank. For a chain \(T\), its
\emph{residue} is the graph of full flags containing \(T\),
with changes allowed only off \(T\). The orbit map to chains of
the given type is bijective precisely when every such residue
is connected. Indeed the allowed switches give exactly the paths
in the residue, as in \ivresref.

\Needspace{6\baselineskip}
\begin{proposition}\label{ivp:twofaces}
Suppose every one-face residue is connected. All nonempty
chain residues are connected if and only if every two-face
residue is connected. Equivalently, impose the one-face condition
also inside every strict lower poset \(P_{<b}\), at every rank
present there. With the one-face condition only in \(P\), the
implication holds for \(d\le2\) and fails for every \(d\ge3\).
\end{proposition}

The failure is known in the language of colored flag graphs.
In the three-torus of Garza-Vargas and Hubard
\citep[pp.~11--12, Fig.~7]{ivGH} a vertex and an incident
cuboctahedron give two disjoint eight-cycles. Their Lemma~4.2
(pp.~10--11) relates connected intersections to strong flag
connectivity under the faithfulness hypothesis. Leemans and
Toledo \citep[Theorem~1.1, p.~2]{ivLT} give infinitely many
regular, faithful, thin examples failing polytopality in every
rank at least four, counting the number of ranks. We will count
the components for \emph{every} partial flag in a cubical lattice
quotient.

\ivleaf
\begin{proof}[The interval test]\label{ivp:twofaces:proof}
Consider the graph of full completions within each open gap of
a chain \(a_1<\cdots<a_m\), including the intervals below the
first and above the last. A gap with no ranks has one empty
completion. The residue is the Cartesian product of these graphs.
An arbitrary choice in each gap concatenates to a flag and a
single change acts in just one factor. The product is connected
exactly when each factor is.

The one-face tests give all the outside factors. Testing \(a<b\)
asks in addition for connectivity of the middle factor \((a,b)\).
The test at \(a\) in \(P_{<b}\) asks for that same factor and
the factor below \(a\). This proves both equivalences. When
\(d\le2\) every middle gap has at most one rank. With one rank
the two completions are adjacent. The examples below prove
the last assertion.
\end{proof}

\begin{center}
\begin{tikzpicture}[line cap=round,line join=round]
\begin{scope}[xshift=-1.05cm,yshift=-1.12cm]
\coordinate (A) at (0,0);
\coordinate (B) at (1.62,0);
\coordinate (C) at (2.34,.68);
\coordinate (D) at (.72,.68);
\coordinate (E) at (0,1.62);
\coordinate (F) at (1.62,1.62);
\coordinate (G) at (2.34,2.3);
\coordinate (H) at (.72,2.3);
\draw[ivblue!65,thick,dashed] (D)--(C) (D)--(H);
\draw[ivblue!65,thick] (B)--(C) (B)--(F) (E)--(F) (E)--(H);
\draw[ivgreen,line width=1.3pt] (B)--(A)--(E);
\draw[ivgreen,line width=1.3pt,dashed] (A)--(D);
\draw[ivcoral,line width=1.3pt] (F)--(G)--(C) (H)--(G);
\fill[ivgreen] (A) circle (2.3pt) node[below] {\small \(000\)};
\fill[ivcoral] (G) circle (2.3pt) node[above] {\small \(111\)};
\end{scope}
\foreach \x/\col in {4.0/ivgreen,7.85/ivcoral}{
\begin{scope}[xshift=\x cm]
\foreach \i in {0,...,5} \coordinate (P\i) at ({90-60*\i}:1.38);
\draw[\col,line width=1.1pt] (P0)--(P1)--(P2)--(P3)--(P4)--(P5)--cycle;
\foreach \i/\q in {0/123,1/213,2/231,3/321,4/312,5/132}
 \node[fill=white,inner sep=1.3pt,text=\col] at (P\i) {\small \(\q\)};
\end{scope}}
\end{tikzpicture}
\end{center}
\ivcaption{Two corners of the same cube represent the same
vertex. Each color gives six completions of the chain consisting
of that vertex and the cube. On the right each node is a permutation
of the three directions. Neighbors exchange consecutive entries.
The two hexagons are separate components.}

An outside factor of a one-face residue could itself involve many
ranks. This explains why the full one-face condition is substantial
and still leaves an interior gap untested. Notice also that the
empty flag has been kept out of the proposition. Its residue asks
for connectivity of the entire flag graph.

\ivleaf
\section{Counting the components of a residue}\label{ivs:cubical}

Let \(L\subseteq\ivZ^d\) be a lattice of finite index and set
\(A=\ivZ^d/L\). Use \(e_i\) for the coordinate vectors and also
their images in \(A\). A face of the unit cubical tiling is
specified by its lower corner and its set of directions. In the
translation quotient write it as
\[
             F(a,I),\qquad a\in A,\quad I\subseteq\{1,\ldots,d\},
                  \qquad \operatorname{rank}F(a,I)=|I|.
\]
For \(S\) a set of directions put
\[
   b_S(t)=\#\left\{E\subseteq S:\ \sum_{i\in E}e_i=t
                                          \text{ in } A\right\}.
\]
Order the faces by inclusion of some lifts. Explicitly
\begin{equation}\label{ive:ordercube}
    F(a,I)\le F(b,J)
       \quad\Longleftrightarrow\quad
      I\subseteq J,\qquad b_{J\setminus I}(a-b)>0 .
\end{equation}
The selected subset specifies which coordinates are at the high
end of the larger face. Composing inclusions concatenates choices
on disjoint sets of directions. This proves transitivity. Equality
of ranks in a comparison forces equality, and successive lifting
shows that every chain extends.

\Needspace{6\baselineskip}
\begin{theorem}\label{ivt:cubical}
For \(d\ge2\) the two-extension condition holds exactly when
\(L\) contains no nonzero vector with entries in \(\{0,\pm1\}\)
and support of size at most two. Under this hypothesis the
number of components of the residue of any chain
\(F(a_1,I_1)<\cdots<F(a_m,I_m)\), \(m\ge1\), is
\begin{equation}\label{ive:resproduct}
                  \prod_{j=1}^{m-1}
            b_{I_{j+1}\setminus I_j}(a_j-a_{j+1}).
\end{equation}
In particular the one-face condition always holds. All residues
are connected precisely when the only lattice vector with
entries in \(\{0,\pm1\}\) is zero.
\end{theorem}

\ivleaf
\begin{proof}\label{ivt:cubical:proof}
If \(e_i=0\) in \(A\), an edge has only one endpoint.
Otherwise all edge endpoints are distinct within their edge,
and a face of rank \(d-1\) has two different incident cubes.
For a gap of two directions \(i,j\) the four sums
\(0,e_i,e_j,e_i+e_j\) are distinct precisely when there is
also no relation \(e_i=\pm e_j\). With a unique sum there are
two intermediate faces, one per order of the directions. If two
sums agree, the choices differ in both bits. For each of the
two orders they then give different intermediate faces, since
the relevant coordinate vector is nonzero. This gives at least
four extensions. Such a gap can be taken between a corner and
a square, proving necessity as well as sufficiency.

Now fix the bottom face of the chain by choosing an actual lift
to \(\ivZ^d\). Every full flag through that face has a unique lift
with this choice. Indeed each jump of one rank determines a
direction and a unique low or high endpoint, by \(e_i\ne0\).
A single change in the quotient lifts to a single change upstairs.
At an internal rank this follows from uniqueness of the two-bit
sum, and at an end from the two distinct choices there.

Along one of the gaps the upper lift, given the lower one, has
\(b_{I_{j+1}\setminus I_j}(a_j-a_{j+1})\) possible positions.
They give different components since a lifted move fixes all
retained faces. All choices in successive gaps can be made
independently. For fixed lifts the completions in each middle gap
are just the different orders of adding its directions. Adjacent
interchanges connect them. Below the first face and above the
last, one has an order and a sign per free direction. Interchanges
move any desired direction to the free end, where its sign can
be changed. Thus each choice gives a single component.

Finally two different subsets have the same sum exactly when
their difference gives a nonzero lattice vector of the indicated
kind. A collision on any subset of the directions already gives
one among all directions, hence between a vertex and a cube.
The full graph is connected, being an image of the flag graph
of the whole tiling. The latter is connected inside each cube,
and adjacent cubes are joined through their common facet.
\end{proof}

\ivleaf
\section{Binary codes in the gaps of a flag}\label{ivs:codes}

Take a binary linear code \(C\subseteq\ivF_2^d\) with no nonzero
word of weight one or two. Use the period lattice
\[
              L_C=\{u\in\ivZ^d:u\bmod2\in C\}.
\]
For \(S\) a set of positions let \(C[S]\) be the subspace of
words supported in \(S\). Its dimension is that of the code
shortened to \(S\).

\Needspace{6\baselineskip}
\begin{corollary}\label{ivc:short}
For a retained chain as in Theorem~\ref{ivt:cubical} the number
of components is
\[
             2^{\,\sum_{j=1}^{m-1}\dim C[I_{j+1}\setminus I_j]} .
\]
The least difference of ranks at which a two-face test fails
is the minimum distance of the code, with infinity for the zero
code. At a fixed vertex the component counts in its intervals
with all incident faces recover the code up to permutation of
the coordinate directions.
\end{corollary}

\begin{proof}\label{ivc:short:proof}
The subsets of \(S\) giving a prescribed attainable sum form
one coset of the kernel of \(\ivF_2^S\to\ivF_2^d/C\), namely
\(C[S]\). This proves the formula and the minimum-distance
assertion.

To recognize the directions at the vertex, pair the incident
edges with the same other endpoint. There are exactly two in
each pair since \(2e_i=0\) and there are no relations of weight
one or two. For a face through the vertex, the directions of its
incident edges there are exactly its set \(S\). Every \(S\)
occurs, for example by taking the vertex as lower corner. Thus
the data give \(2^{\dim C[S]}\) for every \(S\).
Subtract from this value the number of words with each proper
support \(T\subsetneq S\), working upwards from the empty set.
What remains is the number of words of support exactly \(S\).
A binary word is specified by its support.
\end{proof}

\ivleaf
\noindent\textbf{The smallest dimension.}
For \(C=\{000,111\}\), the face counts are \(4,12,12,4\).
Each vertex starts \(2^3\cdot3!=48\) full flags. A vertex of
a chosen cube occurs at two opposite corners. They give the
two components of six flags each in the picture. The singleton
test inside the lower poset of that cube fails at the vertex,
although the vertex passes the test in the whole poset. For
\(C=\langle(1,\ldots,1)\rangle\) in any dimension \(d\ge3\),
every pair test with gap less than \(d\) passes and every
incident vertex--cube test fails. The obstruction can therefore
be placed at an arbitrarily large gap.

\medskip
\noindent\textbf{What is a map between these objects?}
The proposed full faithfulness on cote~76, scan~5, needs a
choice of morphisms. Call a rank-preserving order map a
\emph{flag covering} here if the two flags completing any one
missing rank have different images. No surjectivity is assumed.

\Needspace{6\baselineskip}
\begin{proposition}\label{ivp:fullflag}
For posets with the two-extension and one-face conditions,
flag coverings correspond bijectively to maps on full flags
commuting with every switch.
\end{proposition}

\begin{proof}\label{ivp:fullflag:proof}
A flag covering has to carry the alternative completion to the
alternative completion, so it commutes with the switches.
Conversely an equivariant map sends all flags through an
\(i\)-face to flags through one \(i\)-face. Indeed all the source
flags in question can be joined without changing rank \(i\).
This gives a well-defined map on faces. Comparable faces share
a flag, so the map preserves order. Its effect on full flags
is the given one, and commutation forces the two images at a
missing rank to be distinct. Every face occurs in a flag,
proving uniqueness.
\end{proof}

For unrestricted rank-preserving maps the assertion fails.
Sending every face to the element of its rank in one fixed flag
preserves order and collapses both completions. No assumption
about two-face residues can repair this choice of morphisms.

There is a different question if the flags come without their
types. Under the one-face condition no face belongs to two
components of the full flag graph. Nor can faces in different
components be comparable, since comparable faces share a flag.
Thus one applies Theorem~\ref{io:thm-flag-orders} separately on
each component. Even on a connected component, erasing the
types can leave more choices than one order and its opposite.

\ivleaf
\section{Recognizing the flag sets}\label{ivs:essentialflag}

One can also answer the essential-image question on scan~5
for the same axioms. Start with a nonempty set \(X\) carrying
involutions \(s_0,\ldots,s_d\), where \(s_i,s_j\) commute
for \(|i-j|>1\). Write \(V_i(x)\) for the orbit of \(x\) under
all generators except \(s_i\). Orbits of different types are
kept distinct even when equal as sets.

\Needspace{6\baselineskip}
\begin{proposition}\label{ivp:essential}
The set \(X\) with these switches is a full flag set for the
posets of Proposition~\ref{ivp:fullflag} exactly when, for all
\(x,i\),
\[
 \begin{split}
  V_i(x)&\ne V_i(s_i x),\\
  \bigcap_{j\ne i}V_j(x)&=\{x,s_i x\}.
 \end{split}
\]
For \(d=0\) the intersection over no types means \(X\).
\end{proposition}

In the connected case compare the distinction between faithfulness
and thinness in \citet[Definition~2.3 and the following paragraph,
p.~3]{ivLT}. The first test separates the two candidates at rank
\(i\). Together the tests force all the face orbits through \(x\)
to meet in \(x\) alone. For disconnected sets the tests are
imposed on the actual \(X\), including the empty intersection
convention above.

\begin{proof}\label{ivp:essential:proof}
Necessity follows because agreement on all the other ranks gives
a panel with just two flags. Conversely take the tagged orbits as
faces and order two of different ranks by increasing rank when
they intersect. To prove transitivity, suppose two flags \(x,y\)
share their \(j\)-orbit. A word from \(x\) to \(y\) avoiding
\(s_j\) can be rearranged to make the changes above \(j\)
first and those below \(j\) last. At the intermediate flag all
ranks through \(j\) agree with \(x\), all ranks from \(j\) agree
with \(y\). In particular faces meeting the same middle face
from below and above meet each other. This gives a partial order.

To extend a representative of the first part of a chain, use its
last rank for \(j\) and choose \(y\) in the intersection of that
face and the next. The splice keeps the faces already prescribed
and adds the new one. This is the ordered overlap of
Theorem~\ref{io:thm-overlap}. Thus every chain is realized by a member
of \(X\). Two members giving the same full flag coincide by the
two tests together. The second test now gives exactly the two
completions at rank \(i\), with switch \(s_i\). Finally all flags
through a given face are connected by the generators defining
its orbit. This is the one-face condition.
\end{proof}

\ivleaf
\section{Maps between cubical quotients}\label{ivs:cubemaps}

For toroids the normalizer of the lattice describes the geometric
symmetries \citep[\S2.2, pp.~6--7]{ivCM}. Here the corners may
coincide. A map commuting with switches need only carry source
periods into target periods. This accounts for noninvertible
maps as well.

\Needspace{6\baselineskip}
\begin{theorem}\label{ivt:cubemap}
Let \(d\ge2\) and let \(L,L'\subseteq\ivZ^d\) satisfy the hypothesis on short
vectors in Theorem~\ref{ivt:cubical}. The flag coverings from
the quotient for \(L\) to that for \(L'\) are exactly the maps
induced by
\[
             x\longmapsto Bx+t,\qquad
       B\text{ a signed permutation matrix},\quad
            BL\subseteq L',\qquad t\in\ivZ^d/L'.
\]
The parameters are unique. For the binary quotients an isomorphism
exists precisely when the two codes differ by a coordinate
permutation.
\end{theorem}

\begin{proof}\label{ivt:cubemap:proof}
In the whole tiling a flag consists of its vertex, the signed
directions of its incident cube there, and the order in which
these directions are added. An integral translation and a signed
permutation carry any given flag to any other in exactly one way.
A flag in the quotient lifts uniquely once its vertex lift is
specified, as proved in Theorem~\ref{ivt:cubical}.

Choose a lift of the image of the standard flag at zero. There is
a unique affine symmetry of the tiling realizing this choice.
Its composition with projection to the target agrees with the
proposed flag map pulled back to the tiling. Indeed both commute
with the switches and they agree on the standard flag, hence on
the connected flag graph. Translating that flag by any \(u\in L\)
must leave its image fixed in the target. On vertices this says
\(Bu\in L'\). Changing the chosen lift merely translates by \(L'\).

Conversely this inclusion makes the affine symmetry descend,
and its map on flags commutes with all switches. An inverse
exists precisely when \(BL=L'\), by applying the description
to both maps. Modulo two the signs disappear, so for \(L_C\)
the condition is precisely permutation equivalence of codes.
\end{proof}

\Needspace{10\baselineskip}
\begin{corollary}[Forgetting the ranks of the cubical flags]\label{ivc:cubedual}
Under the hypotheses of Theorem~\ref{ivt:cubemap}, an isomorphism
of the posets of nonempty flags, ordered just by inclusion, comes
either from one of the affine isomorphisms in that theorem or
from one followed by the following order reversal of the target.
Write \(e_S=\sum_{i\in S}e_i\) and take complements in
\(\{1,\ldots,d\}\). The reversal is
\[
           \delta F(a,I)= F(a-e_{I^c},I^c).
\]
Thus even the untyped flag poset determines the binary code up
to a permutation of coordinates.
\end{corollary}
\begin{proof}\label{ivc:cubedual:proof}
Record the ordered list of signed directions at the vertex
of a full flag. This list survives translations, and the lift
with specified vertex is unique. An interior switch transposes
two consecutive entries. The first switch reverses the first
direction and moves the vertex along it. The last switch reverses
the last direction. Two such transpositions sharing a position
fail to commute, as does a sign change with the neighboring
transposition. Hence the graph of
Theorem~\ref{io:thm-flag-orders} is one path. The whole flag
graph is connected by Theorem~\ref{ivt:cubical}, even if some
of its residues are disconnected. The only possible rank orders
are therefore the given order and its reverse.

Geometrically, take the dual cube at the same center, then
translate the dual tiling back by half a unit in every negative
coordinate direction. To check the formula directly, if
\(I\subseteq J\) and \(a-b=e_E\) for \(E\subseteq J\setminus I\),
then
\[
 (b-e_{J^c})-(a-e_{I^c})
             = e_{(J\setminus I)\setminus E}.
\]
This reverses~\eqref{ive:ordercube}. Applying \(\delta\) twice
translates by \(-e_{\{1,\ldots,d\}}\), so the reversal is
invertible, though it need not be an involution. Composing a
rank-reversing isomorphism with \(\delta^{-1}\) on the target
now reduces it to Theorem~\ref{ivt:cubemap}.
\end{proof}

In the example \(C=\{000,111\}\), each of the sixteen incident
vertex--cube pairs gives two components of six flags each.
Nevertheless the untyped flags determine the order up to reversal.
There are two distinct losses of information here. Erasing rank
labels leaves a choice of direction along the path. Recording
only the vertex and cube forgets which of the two opposite
corners was used.
\chapter{Maps on surfaces and conformal geometry}\label{ivch:surfaces}
Cut each of two edges across the middle. Join the four loose ends
in a new pairing, keeping their places at the vertices. What happens
to the faces? A walk that used to take several thousand steps may
now close almost immediately. Yet the calculation needs at most
four letters.

The question comes from Grothendieck's drawings
\citep[cote~81, scan~54, archive sheet~53]{GrothCote81}. There is a second question hidden in it. Can the two
faces one sees after the operation belong to different surfaces?
Take two trees and choose an edge in each. Cutting gives four trees.
Pairing the ends across the two cuts gives two trees again.
There will be two faces, one on each of two spheres.

\section{Following the cut ends}\label{ivs:return}

Keep the dart convention of Section~\ref{ivs:trace}. With the opposite
choice of rotation one writes \(\sigma^{-1}\alpha\) for the face walk,
as in \citet[Definition~1, pp.~7--8]{ivRibbon}. We keep \(\phi=\sigma\alpha\).
Select a union \(S\) of pairs of \(\alpha\) and let \(\beta\) be a
new fixed-point-free involution on \(S\). It may retain some of the
old pairs. Write
\[
  t=(\alpha|_S)\beta,\qquad
  \ell(s)=\min\{j>0:\phi^j(s)\in S\},\qquad r(s)=\phi^{\ell(s)}(s).
\]
Thus \(r\) reads each old face with unmarked letters erased.
The length \(\ell(s)\) counts the steps along a face from \(s\)
up to and including the arrival at its successor in \(S\).

\Needspace{6\baselineskip}
\begin{theorem}[Reconnecting any number of edges]\label{ivt:reconnect}
The faces avoiding \(S\) are unchanged. The other new faces are the
cycles \(C\) of \(rt\), of degrees
\[
                  \deg C=\sum_{s\in C}\ell(t(s)).
\]
To count the new connected components, delete the selected edges,
keeping all vertices. Make one vertex for each remaining component.
For each pair of \(\beta\), join the vertices that carry its two
ends. Let \(k'\) be the number of components of this last graph.
If \(k,g,F\) denote the old component count, sum of genera and face
count, the new totals satisfy
\begin{equation}\label{ive:surgery}
  F'=F-\ivcyc(r)+\ivcyc(rt),\qquad
  g'=g+k'-k+\tfrac12\bigl(\ivcyc(r)-\ivcyc(rt)\bigr).
\end{equation}
\end{theorem}

\ivleaf
\begin{proof}\label{ivt:reconnect:proof}
Extend \(t\) by the identity. The new involution is \(\alpha t\),
so the new walk is \(\phi t\). On leaving \(s\) it takes the old
step out of \(t(s)\). It then follows the old walk until the first
return to \(S\). Thus the successor is \(r(t(s))\), and the walk has
used \(\ell(t(s))\) steps. All the intervening strings of unmarked
letters are used once since \(t\) permutes \(S\). This proves the
degree and face formulas, including the case of adjacent marks.

Contracting a connected piece to a vertex preserves the component
count. This proves the rule for \(k'\), even if some vertices lose
all their edges at the deletion step. Reconnection changes neither
\(V\) nor \(E\). Subtracting the two Euler formulas of
Proposition~\ref{ivp:rot} gives~\eqref{ive:surgery}.
\end{proof}

\paragraph{Why the order of the letters matters.}
Consider a single vertex with four departures \(1,2,3,4\) in that
order. Make two loops. There are three possible pairings. They are
shown as chords of the vertex disk, with each end staying in its
prescribed place. The chords indicate the pairings of bands outside
the disk.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small},line cap=round]
\foreach \x/\p/\q/\r in {0/2/3/4,4/3/2/4,8/4/2/3}{
 \begin{scope}[xshift=\x cm]
 \draw[fill=ivpale,draw=ivblue] (0,0) circle (.94);
 \foreach \i in {1,...,4}{
    \coordinate (p\i) at ({225-90*\i}:.94);
    \node at ({225-90*\i}:1.27){\(\i\)};}
 \draw[ivblue,line width=1.5pt] (p1)--(p\p);
 \draw[white,line width=4pt] (p\q)--(p\r);
 \draw[ivcoral,line width=1.5pt] (p\q)--(p\r);
 \foreach \i in {1,...,4}{\fill[ivblue] (p\i) circle(1.8pt);}
 \end{scope}}
\node at (0,-1.45){\((1\,3)(2)(4)\)};
\node at (4,-1.45){\((1\,4\,3\,2)\)};
\node at (8,-1.45){\((1)(2\,4)(3)\)};
\end{tikzpicture}
\end{center}
\ivcaption{The cycles below each disk are the face walks
\(\sigma\alpha\), including the one-letter cycles. The crossing
in the middle picture records alternating ends on the rim.
The graph on the surface has no crossing.}
The two arrangements on the outside give three faces and hence
a sphere. The alternating arrangement gives one face and hence
a torus. Thus rejoining two edges of one map can create a handle
even when all endpoints coincide.

Here is how to perform successive operations with only the marked
letters in hand. For a smaller set of marks \(T\subset S\), erase
\(S\setminus T\) from the current return cycles, adding the successive
lengths along the path between retained marks. Indeed, the first
visit to \(T\) is the first among the successive visits to \(S\)
that lies in \(T\). Record separately the faces that lose their last
mark. Operations on disjoint sets of ends commute because
their changes to the involution have disjoint supports. For a step
by step calculation the return cycles and lengths must still be
updated after the first operation.

\ivleaf
\section{One face or two at an edge?}\label{ivs:rives}
Call an edge \emph{birive} when its darts belong to two face cycles,
and \emph{monorive} when they belong to one. Both have a band with
two long sides. The distinction concerns where the two sides lead.

Start with two connected maps on disjoint dart sets and pick one
edge of each, with pairs \((a,A)\), \((b,B)\). Replace them by
\((a,b)\), \((A,B)\). Then
\[
          t=(a\,B)(A\,b).
\]
The following computation and the example of the two trees are due
to GPT-6 Astra (OpenAI, ChatGPT Pro mode, unpublished study of
cote~81, November 2026, \S B.5). We derive the counts directly
since the signs in the manuscript are difficult to read.

\begin{center}\small
\begin{tabular}{@{}lllc@{}}
\toprule
Old types & Old return \(r\) & New return \(rt\) & \(F'-F\)\\
\midrule
Both birive & \(1\) & \((a\,B)(A\,b)\) & \(-2\)\\
First alone monorive & \((a\,A)\) & \((a\,B\,A\,b)\) & \(-2\)\\
Both monorive & \((a\,A)(b\,B)\) & \((a\,b)(A\,B)\) & \(0\)\\
\bottomrule
\end{tabular}
\end{center}
For example, in the last row the first new edge has both darts
in the first cycle, the second both in the second. In the middle
row both new edges flank the same single face. In the first row
each new edge separates the same two faces.

Write \(g_1,g_2\) for the input genera. A bridge is monorive.
Indeed, a closed walk crossing the bridge must cross back, and the
face walk containing one dart has only one possible return dart.
If one of the chosen edges is not a bridge, its map stays connected
on deletion. Both ends from the other map are joined to that component,
so \(k'=1\). If both edges are bridges, each breaks its graph
in two, giving \(k'=2\) after reconnection.

Consequently the first two rows have genus \(g_1+g_2\). The last
has total genus \(g_1+g_2-1\) for a connected output and \(g_1+g_2\)
for a disconnected one. A monorive edge need not be a bridge.
Every edge of the torus in the opening of Chapter~\ref{ivch:graphs}
is a counterexample. Cutting one of them and the sole edge of a
one-edge tree gives a connected sphere. Here the loss of one
handle is real.

\ivleaf
\section{Cutting along a graph}\label{ivs:cutgraph}

We extend the Euler calculation of \ivcutgraphref\ to disconnected
graphs. The complementary regions may have handles of their own. In a connected closed oriented
piecewise-linear surface \(M\) of genus \(g\) embed a nonempty finite
graph \(K\). Allow isolated vertices. Thicken the graph to a small
regular neighborhood \(N\) made of vertex disks and edge strips.
Write \(Y_1,\ldots,Y_m\) for the components of
\(M\setminus\operatorname{int}N\). Use \(g_i\) for their genera and
\(b_i\) for their numbers of boundary circles.

Let \(c\) be the number of components of \(K\). A spanning forest
has \(V-c\) edges, so \(\lambda=E-V+c\) counts the remaining edges,
the independent cycles. Then
\begin{equation}\label{ive:cutgraph}
    2-2g=c-\lambda+\sum_{i=1}^m (2-2g_i-b_i).
\end{equation}
Indeed, each disk contributes one to \(\chi(N)\) and each strip
subtracts one, since the strip is a disk meeting the previous pieces
in two disjoint intervals. Gluing on the \(Y_i\) identifies circles,
of Euler characteristic zero. Count cells in subdivisions agreeing
on these circles to get the formula. When \(K\) is connected this
recovers the term \(1-\lambda\) on cote~67, scan~7, with \(\lambda\)
interpreted as the cycle rank. For the coefficient in the intermediate
line on that sheet, see Proposition~\ref{sge:prop-graph-euler}.
Multiplying the genus formula by three gives
\[
 3(g-1)=\sum_i \bigl(3(g_i-1)+\tfrac32 b_i\bigr)
                         +\tfrac32(\lambda-c).
\]
This is an Euler identity. A dimension count for a space of surfaces
would require specifying the markings and the equivalences between them.

\paragraph{Two circles on a torus.}
A meridian has an annular neighborhood and leaves another annulus.
A circle bounding a small disk has the same neighborhood but leaves
a disk and a once-punctured torus. Here we take out an open disk at
the puncture, retaining a boundary circle. In both cases \(c=\lambda=1\).
The complementary contributions in~\eqref{ive:cutgraph} are \(0\)
in the first case and \(1-1\) in the second. Even the cyclic orders
on the graph agree. Proposition~\ref{ivp:rot} needed the disk condition.

How much of a neighborhood do we need to remember? We can ask
this before giving the surface its angles or lengths. A point on a
cut has several possible approaches. The following construction
records which approaches can still be separated.

\ivleaf
\section{How far can a cut be shrunk?}\label{ivs:shrinking}

In cote~71, scan~6, item~6, Grothendieck asks for a precise condition
under which the closed set supporting a gluing can be made smaller.
The local pieces occur on scans~6 and~8, and complementary open sets
on scans~10 and~12 \citep[cote~71, scans~6, 8, 10 and~12]{GrothCote71}. We use the first quotient of
\ivcutref. For the comparison we allow the new boundary to meet a
cut. This is where the topology of the answer becomes visible.

Let \(K\) be closed in a space \(X\). On \(K\) choose a family of
pairwise disjoint relatively open sets \(U_i\), indexed by a set
\(I\), and put
\[
 A_i=\overline{U_i},\quad U_i'=K\setminus A_i,\quad
 C_i=A_i\setminus U_i,\quad S=K\setminus\bigcup_iU_i.
\]
Assume the opens are \emph{regular}, meaning
\(\operatorname{int}_K A_i=U_i\). Equivalently
\(C_i\subseteq\overline{U_i'}\), by taking complements in \(K\).
The closedness of \(K\) lets us take closures of its subsets in \(X\).
The sets \(C_i\) lie in \(S\) since \(U_j\) is relatively open and
disjoint from \(U_i\) when \(j\ne i\).

Put \(W=X\setminus K\). Give each \(X_i=W\cup A_i\) the subspace
topology. Form the sum of \(W\) and these pieces, identifying each
copy of \(W\) with the first by the identity. Write the resulting
quotient and projection as
\[
 Z_K=\Bigl(W\amalg\coprod_{i\in I}X_i\Bigr)/{\sim}
           \ \xrightarrow{\ p_K\ }\ X .
\]
Compare the adjunction space construction in
\citet[\S1.2, pp.~6--7]{ivDieck}. We keep the summand \(W\) even
for an empty family. The projection is continuous by the quotient
property. Each piece is an open chart in \(Z_K\). Indeed, saturating
an open subset of one piece adds to each other piece just its
intersection with \(W\), open there. The fiber over \(x\in K\)
has one point for each \(i\) with \(x\in A_i\), possibly none.

For a closed \(L\subseteq K\) repeat the construction with
\[
 W^*=X\setminus L,\qquad U_i^*=L\cap U_i,\qquad
 A_i^*=\overline{U_i^*}\ \subseteq L\cap A_i.
\]
Write \(p_L:Z_L\to X\) for this projection. No regularity of the
restricted opens is assumed. The distinction between closing after
restriction and restricting after closure will matter.

\ivleaf
\Needspace{6\baselineskip}
\begin{lemma}[Where the cut can be detected]\label{ivl:seen}
The largest open subset of \(X\) over which \(p_K\) is a
homeomorphism is \(X\setminus S\). If \(X\) is Hausdorff, \(Z_K\)
is Hausdorff precisely when no point of \(\partial_X K\) has more
than one lift. This second assertion also holds without regularity.
\end{lemma}

\begin{proof}\label{ivl:seen:proof}
Over \(W\) the projection is a homeomorphism. If \(x\in U_i\),
take an open neighborhood \(O\) in \(X\) with \(O\cap K\subseteq U_i\).
There are no other lifts there since \(U_i\) misses every \(A_j\)
for \(j\ne i\). The inverse takes \(O\) into the chart \(X_i\) by
inclusion. Conversely, if the projection is a homeomorphism over
a neighborhood of \(x\in K\), its inverse takes \(x\) into a chart
\(X_i\). By openness of the chart a smaller neighborhood lies in
\(W\cup A_i\), so \(x\in\operatorname{int}_K A_i=U_i\).

Distinct projections can be separated in a Hausdorff base.
Distinct lifts of an interior point of \(K\) are separated by their
charts over \(\operatorname{int}_X K\). At a boundary point any two
neighborhoods in the respective charts contain the points of \(W\)
sufficiently near that point, and hence intersect.
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[Shrinking criterion]\label{ivt:shrink}
There exists a homeomorphism \(Z_K\to Z_L\) commuting with the
projections to \(X\) if and only if all three conditions hold.
Write \(D=K\setminus L\) for the part discarded.
\begin{align}
  &S\subseteq L, \label{ive:sa}\\
  &A_i\cap L=A_i^* &&(i\in I),\label{ive:sb}\\
  &(A_i\cap L)\cap\overline{D\setminus A_i}=\varnothing
       &&(i\in I).\label{ive:sc}
\end{align}
When it exists the homeomorphism over \(X\) is unique. It preserves
every label over \(L\), and the restricted opens are regular in \(L\)
with complementary opens \(L\cap U_i'\).
\end{theorem}

Each line has a local meaning. Remove only points over which the
projection was trivial. Keep each side dense up to its old edge in
\(L\). Finally, near a retained lift on side \(i\), any discarded
point of \(K\) must belong to that same side.

\ivleaf
\begin{proof}\label{ivt:shrink:proof}
Suppose \(H\) is a homeomorphism over \(X\). Over \(W^*\) the new
projection is a homeomorphism. The lemma gives~\eqref{ive:sa}.

Fix \(x\in A_i\cap L\). The image under \(H\) of the open chart
\(X_i\) contains the image of the lift labeled \(i\). Take a new
chart containing that image. In this chart, which is a subspace
of \(X\) containing \(W^*\), the image of \(X_i\) contains a relative
neighborhood of \(x\). Consequently for some open neighborhood
\(O\) of \(x\) in \(X\) we have
\[
                    O\cap W^*\subseteq W\cup A_i.
\]
This is~\eqref{ive:sc}, since \(W^*=W\cup D\).

If there is just one old lift of \(x\), then the new one must have
the same label by \(A_j^*\subseteq A_j\). Hence \(x\in A_i^*\).
If there are at least two old lifts, take another label \(j\).
Intersect the two neighborhoods just found for \(i\) and \(j\).
Every discarded point there would belong to \(A_i\cap A_j\).
This intersection lies in \(S\), which is retained by~\eqref{ive:sa}.
Thus \(x\) lies in the relative interior of \(L\) in \(K\). As
\(x\in\overline{U_i}\), it belongs to \(\overline{U_i\cap L}\).
This proves~\eqref{ive:sb}, without counting infinite fibers by
subtraction.

Conversely, on the old chart \(X_i\) use the inclusion
\[
                    W\cup A_i\longrightarrow W^*\cup A_i^*
\]
given by~\eqref{ive:sb}. Use the inclusion on \(W\) as well.
These maps agree on overlaps and give a continuous map of quotients.
It is bijective over \(L\) by~\eqref{ive:sb} and over \(W^*\) by
\eqref{ive:sa} and the lemma.

The inverse is already continuous over \(W^*\). At a point
\(x\in A_i^*\), use~\eqref{ive:sc} to choose a neighborhood \(O\)
in \(X\) with \(O\cap D\subseteq A_i\). On the new chart restricted
to \(O\), the inverse is the ordinary inclusion into \(W\cup A_i\)
in the old chart. In particular every discarded point there has
its unique old lift in that chart. This proves continuity everywhere.

For uniqueness, suppose a homeomorphism over \(X\) takes the lift
of \(x\in A_i\cap L\) to a chart with label \(j\). On some relative
neighborhood of \(x\) in the old chart \(X_i\) the image stays in
that new chart. By~\eqref{ive:sb} this neighborhood meets \(L\cap U_i\).
Over such a point only label \(i\) is possible. Thus \(j=i\), even
if the lifts of \(x\) cannot be separated. The fibers over \(W^*\)
are singletons.

Finally, \eqref{ive:sb} identifies the complement of \(A_i^*\) in
\(L\) with \(L\cap U_i'\). Each \(x\in C_i\cap L\) belongs to
\(\overline{U_i'}\), and by~\eqref{ive:sc} it has a neighborhood
missing \(D\cap U_i'\). Hence \(x\in\overline{L\cap U_i'}\),
which proves regularity.
\end{proof}

The proof separates two failures of invariance. A side can lose a
limit point when restricted. Even if every lift survives, the enlarged
common open set may now approach two lifts that were separated before.
For the reading of scan~6 in which \emph{both} complementary opens
are restricted, the last assertion of the theorem is essential.
Restricting the second open and forming the complement of the new
closure give the same answer after every successful shrinking.

\paragraph{Successive restrictions.}\label{ivs:successive}
If \(L\) works, so does every closed \(M\) with \(L\subseteq M\subseteq K\).
Indeed, \eqref{ive:sa} and~\eqref{ive:sc} persist, since points of
\(M\setminus L\) lie in open sides and a point of \(U_i\) has a
relative neighborhood in \(A_i\). For~\eqref{ive:sb} the points of
\(A_i\cap L\) are already limits of \(U_i\cap L\), and any additional
points of \(A_i\cap M\) belong to \(U_i\). By uniqueness
\(Z_K\to Z_M\to Z_L\) is the same comparison as \(Z_K\to Z_L\).
The same reasoning applies to restriction over any open subset of
\(X\), since closure commutes with open restriction.

\ivleaf
\section{The boundary condition in the manuscript}\label{ivs:boundary}

Suppose now that both boundaries are covered, in the sense that
\begin{equation}\label{ive:bc}
        \partial_X K\cup\partial_X L\subseteq\bigcup_iU_i.
\end{equation}
This includes the requirement on the new boundary since
\(\partial_X L\subseteq L\). It already implies
\(C_i\cap\partial_XK=\varnothing\), the issue raised at the foot of
cote~71, scan~6.

\Needspace{6\baselineskip}
\begin{corollary}\label{ivc:covered}
Under~\eqref{ive:bc} the quotients are homeomorphic over \(X\) exactly
when \(S\subseteq\operatorname{int}_X L\). This is also the criterion
for the two closed-piece quotients of \ivcutref\ whenever the restricted
opens are regular. If the \(U_i\) form a finite family with dense union in \(K\), one
can replace \(S\) here by \(\bigcup_i C_i\).
\end{corollary}
\begin{proof}\label{ivc:covered:proof}
Condition~\eqref{ive:sa} implies the interior condition because
\(\partial_X L\) misses \(S\). Conversely, at points of \(S\) an
entire neighborhood lies in \(L\). There all closures agree locally.
At \(x\in U_i\cap L\) the point itself lies in \(U_i^*\) and a relative
neighborhood in \(K\) lies in \(A_i\). These observations give
\eqref{ive:sb} and~\eqref{ive:sc}. Apply Theorem~\ref{ivt:shrink} and the two quotient
identifications in~\eqref{cgl:eq-comparison}. In the finite dense
case \(K=\bigcup_i A_i\), so \(S=\bigcup_i C_i\).
\end{proof}

\Needspace{6\baselineskip}
\begin{theorem}[Shrinking in a connected space]\label{ivt:ambient}
Assume~\eqref{ive:bc}, \(X\) connected and \(L\ne\varnothing\).
Suppose at least one of the following holds.
\begin{itemize}
\item \(X\) is locally connected.
\item Finitely many \(U_i\) cover \(\partial_X K\cup\partial_X L\),
as happens for compact boundaries.
\item Each point of \(X\) lies in a compact connected subset meeting
\(L\), as happens in a path connected space.
\end{itemize}
Then the following are equivalent.
\begin{enumerate}
\item The quotients are homeomorphic over \(X\).
\item \(C_i\subseteq L\) for every \(i\).
\item \(C_i\subseteq\overline{L\cap U_i}\cap\overline{L\cap U_i'}\)
for every \(i\).
\end{enumerate}
\end{theorem}

\ivleaf
\begin{proof}\label{ivt:ambient:proof}
The corollary gives the third assertion from the first. The third
implies the second by closedness. Suppose all \(C_i\) are in \(L\).
In \(D=K\setminus L\) each \(D\cap U_i\) is now both open and
closed. Moreover
\[
           \partial_XD\subseteq\partial_XK\cup\partial_XL.
\]
We must rule out \(D\cap S\).

In the locally connected case \(D\cap S\) is closed in \(X\).
Indeed \(S\) is closed and \(\partial_XD\) misses \(S\). It is also
open. Any point of this intersection lies in the interior of \(D\).
Choose a connected open neighborhood there. It misses every \(U_i\)
since it meets the complement of each clopen \(D\cap U_i\).
Thus the neighborhood lies entirely in \(S\).

In the finite cover case take a finite set \(J\) of indices covering
the two boundaries. The set
\[
                  B=D\setminus\bigcup_{j\in J}U_j
\]
is clopen in \(D\) and contains \(D\cap S\). Its closure in \(X\)
lies in \(K\) and misses the relatively open union on the right,
hence misses \(\partial_XD\). It follows that \(B\) is closed in
\(X\) and, being relatively open in \(D\) and inside its interior,
also open in \(X\).

In either case the clopen set misses the nonempty set \(L\), hence
is empty. Under the third hypothesis take \(x\in D\cap S\) and a
compact connected set \(T\) containing \(x\) and meeting \(L\).
Choose \(J\) to cover just
\(T\cap(\partial_X K\cup\partial_X L)\), compact as a closed subset
of \(T\). The preceding argument makes \(T\cap B\) clopen in \(T\).
Indeed its closure there still misses \(T\cap\partial_XD\). It
contains \(x\) but misses \(T\cap L\), a contradiction. Thus in
all three cases \(S\subseteq L\) and the corollary applies.
\end{proof}

Thus on a connected surface the two-sided closure condition suggested
on the sheet suffices, even with arbitrarily many sides. Only the
ambient space needs to be connected. The argument allows a
disconnected \(K\).

\paragraph{An invisible component.}
Take \(X=\mathbb R\amalg\{v\}\), where \(v\) is isolated,
\(K=[-1,1]\amalg\{v\}\) and \(L=[-1/2,1/2]\).
Choose \(U_1=[-1,0)\), \(U_2=(0,1]\). Both boundaries are covered
and both edges \(C_i=\{0\}\) satisfy the two-sided closure condition.
Yet \(v\) has no lift before shrinking and one afterwards. This explains
why the full criterion keeps track of the part of \(S\) which lies
on no edge.

\paragraph{Connectedness alone.}\label{ivs:comb}
A connected example shows how such points can escape detection
even without an isolated component. In the plane take
\[
 X=([0,1]\times\{0\})\ \cup\
   \bigcup_{n\ge1}(\{1/n\}\times[0,2])\
     \cup\ (\{0\}\times(1,2]).
\]
The base and all teeth at \(1/n\) form a connected dense subspace.
Let \(K\) be the part of \(X\) at height at least one, and let \(L\)
be its whole tooth at \(1\). Take the other teeth of \(K\) at
\(1/n\) as individual opens. Split \(L\) into the two relative
opens below and above its midpoint \(m\). All these opens are
regular in \(K\). The boundaries of \(K\) and \(L\) consist,
respectively, of all points \((1/n,1)\) and the point \((1,1)\).
Both are covered. The only nonempty edges are the two copies of
\(\{m\}\), and both sides still approach \(m\) in \(L\). Yet the
limit segment at zero, part of \(S\), acquires a lift at every point.
\begin{center}
\begin{tikzpicture}[x=8cm,y=1.35cm,font=\small,line cap=round]
\draw[gray,dashed] (-.055,1) -- (1.055,1);
\draw[thick] (0,0) -- (1,0);
\foreach \n in {1,...,28} {
 \draw[thin] ({1/\n},0) -- ({1/\n},1);
 \draw[ivblue,thick] ({1/\n},1) -- ({1/\n},2);
 \fill[ivblue] ({1/\n},1) circle (1.35pt);
}
\draw[ivcoral,very thick] (0,1) -- (0,2);
\draw[ivcoral,fill=white,thick] (0,1) circle (2pt);
\draw[ivgreen,very thick] (1,1) -- (1,2);
\fill[ivgreen] (1,1) circle (1.9pt);
\fill (1,1.5) circle (1.9pt) node[right] {\(m\)};
\node[above,ivgreen] at (1,2) {\(L\)};
\node[above,ivcoral] at (0,2) {\(S\setminus L\)};
\node[right] at (1.05,1) {\(y=1\)};
\node[below] at (0,0) {\(0\)};
\node[below] at (1,0) {\(1\)};
\node[below] at (.5,0) {\(1/2\)};
\node[below] at ({1/3},0) {\(1/3\)};
\end{tikzpicture}
\end{center}
\ivcaption{The portion at or above the dashed line is \(K\). Of this part only the green segment is retained.
The open circle is missing from \(X\). The teeth at \(1/n\) continue
to accumulate on the red segment.}

\ivleaf
\section{Why counting the lifts can fail}\label{ivs:counting}

Return to \(X=\mathbb R\) and \(K=[-1,1]\) with the same two opens.
Retain the closed set
\[
      L=\{0\}\cup\{-1/n,1/n:n=1,2,\ldots\}.
\]
Both sides still accumulate at zero. Each projection has two lifts at
zero and one everywhere else. But the new common open set approaches
zero. Any neighborhood of either lift contains all sufficiently small
points of this open set.
\begin{center}
\begin{tikzpicture}[x=4.08cm,y=1cm, every node/.style={font=\small},line cap=round]
\foreach \y/\lo/\hi/\suffix in {2.32/1.94/2.70/{},0/-.38/.38/{^*}}{
 \foreach \x in {-1.18,-1.1,1.1,1.18}
  \draw[ivgreen,dotted] (\x,\lo)--(\x,\hi);
 \foreach \v in {\lo,\hi}{
  \draw[ivgreen,line width=1.3pt] (-1.24,\v)--(-1,\v) (1,\v)--(1.24,\v);
  \foreach \x in {-1,1}{\draw[ivgreen,fill=white] (\x,\v) circle(1.8pt);}
 }
 \node[anchor=east,text=ivblue] at (-1.29,\hi){\(X_1\suffix\)};
 \node[anchor=east,text=ivcoral] at (-1.29,\lo){\(X_2\suffix\)};
}
\draw[ivblue,line width=1.6pt] (-1,2.7)--(0,2.7);
\draw[ivcoral,line width=1.6pt] (0,1.94)--(1,1.94);
\foreach \x in {-1,0}{\fill[ivblue] (\x,2.7) circle(2.2pt);}
\foreach \x in {0,1}{\fill[ivcoral] (\x,1.94) circle(2.2pt);}
\foreach \x in {-.92,-.80,-.69,-.59,-.41,-.29,.29,.41,.59,.69,.80,.92}
 \draw[ivgreen,dotted] (\x,-.38)--(\x,.38);
\foreach \v in {-.38,.38}{
 \draw[ivgreen,line width=1.3pt] (-1,\v)--(-.194,\v) (.194,\v)--(1,\v);
 \foreach \x in {-.13,.13}{\node at (\x,\v){\(\cdots\)};}
}
\foreach \n in {1,2,...,5}{
 \pgfmathsetmacro{\p}{1/\n}
 \fill[ivblue] (-\p,.38) circle(2.2pt);
 \draw[ivgreen,fill=white] (-\p,-.38) circle(1.8pt);
 \fill[ivcoral] (\p,-.38) circle(2.2pt);
 \draw[ivgreen,fill=white] (\p,.38) circle(1.8pt);}
\fill[ivblue] (0,.38) circle(2.2pt);
\fill[ivcoral] (0,-.38) circle(2.2pt);
\foreach \x/\lab in {-1/-1,0/0,1/1}{
 \node at (\x,1.48){\(\lab\)};
 \node at (\x,-.81){\(\lab\)};}
\foreach \x/\lab in {-.5/{-1/2},.5/{1/2}}{\node at (\x,-.81){\(\lab\)};}
\end{tikzpicture}
\end{center}
\ivcaption{The two rows of each diagram picture the charts, with the horizontal
coordinate projecting to \(X\). Blue or red points belong to just
one chart. The green parts of the two rows are identified vertically.
The lower diagram shows the restricted charts \(X_i^*=W^*\cup A_i^*\), the first few retained pairs and the
two origins. The sequence continues to zero on each side.}
Originally the lifts were separated by the two half-intervals over
\((-1/2,1/2)\). Now they cannot be separated. This is precisely
the failure of~\eqref{ive:sc} and of boundary coverage at zero.

To make~\eqref{ive:sb} fail alone, keep \(K=[-1,1]\) but take
only the open \([-1,0)\) and put \(L=[0,1]\). We have \(S=L\),
and every discarded point belongs to the old closure. The retained
open is empty. The old lift of zero has disappeared.

This last \(L\) is even the intersection of two successful restrictions.
Adjoin to it the points \(-1/n\) for even \(n\) in one case and for
odd \(n\) in the other. Each sequence supplies the missing lift, and
\eqref{ive:sc} holds because all discarded points lie on the same side.
In contrast, with the boundary cover~\eqref{ive:bc}, any finite
intersection of successful restrictions still works. Each one contains
a neighborhood of \(S\), and its intersection with the others does too.
The new boundary lies in the union of the previous boundaries.

\Needspace{8\baselineskip}
\paragraph{When touching the boundary does no harm.}
Take \(X=\mathbb R^2\), \(K=[-1,1]^2\) and cut \(K\) into the
opens with first coordinate negative and positive. Retain the strip
\mbox{\(L=K\cap\{|x_1|\le1/2\}\)}. The whole dividing segment lies in
\(\operatorname{int}_K L\). Both endpoints are on \(\partial_X L\),
yet every retained edge point has a neighborhood in \(K\) missing
\(D\). The other retained points lie in one of the opens, so all
three conditions of Theorem~\ref{ivt:shrink} hold. Neither quotient
is Hausdorff. The two lifts of each endpoint were already inseparable.

\section{Reading a tree from its cuts}\label{ivs:cut-tree}

An edge of a tree gives two sets of vertices. Record them in pairs,
ordered by inclusion, and forget the tree. Can one put it back?
On cote~81 Grothendieck approaches this problem from both ends.
He decomposes a space by separators, then constructs decompositions
by putting sets on the vertices \emph{and edges} of a tree
\citep[scans~15--30, 32--40]{GrothCote81}. The edge sets account
for the overlap of the two closed sides. Keeping them separate
will make the two constructions inverse.

Claude Opus~5.5 (Anthropic), at effort max, pointed out the
problem with the converse on scan~33 and the principal filters
on scan~40, and proposed the index and equality readings on
scans~34 and~36. The identities below fix the mathematical
content without settling the doubtful marks in the manuscript.

\subsection{Which order do the sides carry?}

A binary decomposition consists of two distinct nonempty subsets
\(A,A'\) covering \(X\). They are closed in the topological version.
Write \(E=A\cap A'\) for the equator. The decomposition is
\emph{proper} if both sides are proper subsets of \(X\). This is
required on scan~26 and explicitly relaxed on scan~32. If \(E\)
is empty the decomposition separates \(X\) into clopen sets. If both
sides are connected, their union is connected exactly when \(E\)
is nonempty. For proper closed sides in a connected space each
open side \(A\setminus E=X\setminus A'\) has closure meeting \(E\),
since otherwise it would be clopen.

Compare two distinct decompositions \(A,A'\) and \(B,B'\). We
require that one can name the sides so that \(A\cap B=\varnothing\).
The terms on scans~26, 33 and~35 vary. We use \emph{nonparallel}
for this condition, keeping the requirement of distinct decompositions.
It implies \(A\subseteq B'\) and \(B\subseteq A'\). Even both strict
inclusions together do not imply disjointness, despite the proposed
equivalence on scan~33, (10)--(11 bis). On \([0,3]\) take
\[
 A=[1,2],\quad A'=[0,1]\cup[2,3],\quad
 B=[2,3],\quad B'=[0,2].
\]
The two chosen sides meet at \(2\). This example concerns the
specified pair of sides.

When \(A\cap B=\varnothing\), the middle \(M=A'\cap B'\) gives
\begin{equation}\label{ive:three-pieces}
 \begin{gathered}
  B'=A\cup M,\qquad A'=M\cup B,\qquad X=A'\cup B',\\
  A\cap M=E_A,\qquad M\cap B=E_B,\qquad E_A\cap E_B=\varnothing,
 \end{gathered}
\end{equation}
where \(E_A=A\cap A'\), \(E_B=B\cap B'\).
Each union follows by intersecting with the other cover, or by
taking complements. These are also gluings of closed sets by
finite closed pasting. This specifies the second equator and
the middle term independently of the conflicting indices in
(13)--(15) on scan~34. The disjointness in the margin must
use \(E_B\cap A=\varnothing\), since \(E_B\subseteq A'\). If \(M\) were empty, the two decompositions
would both be the partition into \(A,B\). Thus all the other three
intersections are nonempty and the disjoint pair is unique.

Three mutually exclusive coincidences can occur among the four sides.
\[
 \begin{aligned}
 A=B'&\iff M=E_A, & B=A'&\iff M=E_B,\\
 A'=B'&\iff M=X. &&
 \end{aligned}
\]
Indeed \(A=B'\) means \(M\subseteq A\) and forces \(E_B=\varnothing\).
This is the equality case of (20) on scan~36, which resolves the
sign needed in the preceding implication. The symmetric argument
handles \(B=A'\). The last equivalence follows from \(A'\cup B'=X\).
If all four sides are different and proper, the two cross-inclusions
are the only strict inclusions. This is the stronger form of the test
on scan~37, including the inserted properness requirement. For instance \(A'\subseteq B'\)
would force \(B'=X\).

Keep the labels even for coincident subsets. Write \(h^*\) for the
other label of the same pair and \(A_h\) for the corresponding subset.
For a finite family of pairwise nonparallel decompositions use
Grothendieck's rule (26) on scan~39,
\begin{equation}\label{ive:side-order}
 h<k\quad\Longleftrightarrow\quad
 \{h,h^*\}\ne\{k,k^*\}\quad\text{and}\quad A_h\cap A_{k^*}=\varnothing .
\end{equation}
It implies \(A_h\subseteq A_k\). Thus \(h<k<l\) gives
\(A_h\cap A_{l^*}=\varnothing\). Here \(l=h\) would give two
disjoint choices for the same two pairs and \(l=h^*\) would force
\(A_h\) empty. This proves transitivity. The order embeds by
\(h\mapsto A_h\) exactly when all sides are proper and the subsets
for distinct labels are different, by the inclusion test above.
Even with just one pair, a side equal to \(X\) spoils the embedding.

\subsection{Orientations of the cuts}

Call the abstract ordered model of scan~39 a \emph{maquette}.
The reading of the noun varies. In \citep[\S60, pp.~307--309]{Hua2026}
it is a \emph{quartette}. We use the two requirements in (28).
A finite poset \(C\) has a fixed-point-free order-reversing involution
\(h\mapsto h^*\), and for all \(h,k\) exactly one of \(h,h^*\)
is comparable to \(k\), allowing equality. Thus \(h,h^*\) are
incomparable. On distinct pairs exactly one of
\[
 h<k,\quad h<k^*,\quad h^*<k,\quad h^*<k^*
\]
holds. For~\eqref{ive:side-order} this is the unique disjoint choice
just proved. We retain order reversal as a hypothesis. As the remark in \citep[p.~307]{Hua2026} observes, the two relations \(h<k,\ h^*<k^*\) alone on four labels
satisfy the comparison test but fail order reversal. The same remark reads (28b) as canceled. The French transcription
of scan~39 retains the separate implication in (b) after a deleted
continuation of (a). The concluding note also describes an
antiautomorphism. The distinction matters for reconstructing a tree.

Adjoining least and greatest elements exchanged by the involution
gives a finite nested poc set. Here nestedness means that a comparison
exists between any two pairs, and only the least element can be
below its own complement. Conversely these conditions give the
maquette after deleting the two extrema, since two comparisons in
the list would put a nontrivial element below its complement.
For Dunwoody's tree construction see
\citet[Theorem~2.4, p.~6]{ivDunwoodyTrees} and the formulation
of his 1979 result by \citet[Theorem~9.1, p.~71]{ivRollerPoc}.
We give the finite argument, following also the study of cote~81
by GPT-6 Astra (OpenAI, ChatGPT Pro mode, November 2026, \S B.5).
The choice at each pair below is exhaustive.

\begin{theorem}[The tree and the locations of points]\label{ivt:side-tree}
Every maquette is the set of vertex halfspaces of the edges of a
finite tree, ordered by inclusion with involution given by complement.
The tree is unique up to a unique isomorphism respecting the labels.
For the order~\eqref{ive:side-order} there is a unique set map
\[
                    X\longrightarrow V(T)\amalg E(T)
\]
giving the following rule. For a side of edge \(e\), take all points
assigned to the corresponding component of \(T-e\), including points
on its internal edges, and add the points assigned to \(e\) itself.
The result is \(A_h\). The points on \(e\) form its equator.
\end{theorem}

\begin{proof}\label{ivt:side-tree:proof}
Take as vertices the upward closed selections of exactly one label
from each pair. A partial selection closed upwards and containing
no pair extends to a vertex. Indeed, if neither \(h\) nor \(h^*\)
has been selected, add everything above or equal to \(h\).
Two new opposite choices would imply \(h\le h^*\). A conflict
with an old choice would put \(h^*\) in the old selection.
In particular both choices occur for every pair.

Join vertices differing on one pair. To pass from \(U\) to \(V\),
flip a minimal \(h\) in \(U\setminus V\). It is minimal in \(U\)
since a smaller element in \(V\) would force \(h\in V\).
Everything strictly above \(h^*\) is already chosen, since otherwise
its complement would be below \(h\) in \(U\). Thus the flip works
and decreases \(|U\setminus V|\) by one. This proves connectivity.

There is exactly one edge per pair. A path between the two choices
must use such an edge, and every other choice at its ends is forced.
For example \(h<k\) or \(h^*<k\) forces \(k\) at both ends.
A cycle would have to flip some pair twice, impossible on a simple
cycle. The empty maquette gives one vertex. For each \(h\) the
vertices selecting \(h\) form one component on removing its edge,
by the same path construction. If \(h\nleq k\), the upward closure
of \(h,k^*\) is consistent, since a conflict would give \(h\le k\).
Extending it exhibits a vertex in the first halfspace outside the
second. Thus the order is recovered exactly.

In a realizing tree orient every edge toward the selected halfspace.
There is a sink by finiteness. Two sinks would force disjoint choices
on the end edges of their joining path, contrary to upward closure.
Every edge points toward the unique sink, since otherwise its far
component would contain another sink. The vertices are therefore
recovered with all their labels, and adjacency is precisely one flip.

Now take \(x\in X\). Off the equators its memberships form a vertex.
On an equator it selects both sides of that pair and a single side
of every other pair, by~\eqref{ive:three-pieces}. The latter choices
are exactly the common choices at the ends of the corresponding edge,
by inclusion. Conversely these memberships are precisely the two
kinds of assignments in the statement. This proves existence and
uniqueness. No continuity into a discrete tree is asserted. Conversely all the abstract models arise from proper
decompositions with distinct sides by taking the vertex set of the
tree with its discrete topology and its ordinary edge bipartitions.
\end{proof}

All bounded intervals \([h,k]\) are chains, even using just the
comparison axiom \citep[\S60, p.~308, proposition after
Counterexample~60.1]{Hua2026}. Indeed, if incomparable \(u,v\)
lay between \(h,k\), then \(u^*\le v\) or \(v\le u^*\).
In the first case \(u,u^*\) are both comparable with \(k\), in the
second with \(h\). But the principal filters on scan~40 need not
be chains. At a tripod with leaves \(a,b,c\), both complements of
\(\{b\},\{c\}\) lie above \(\{a\}\) and are incomparable. This is
the configuration of Counterexample~60.1 \citep[p.~308]{Hua2026}. Three branches at any vertex suffice.
On a path the two directions give two chains, so \emph{all} principal
filters and ideals are chains exactly for paths, including the
one-vertex tree.

\paragraph{Which pieces can be empty?}\label{ivs:empty-locations}
Start in the opposite direction with a finite tree, disjoint vertex
pieces \(U_v\) and edge pieces \(E_e\), taking \(X\) to be their union.
Use the rule of Theorem~\ref{ivt:side-tree}. This is the subdivision
on scans~28--30, with \(E_e\) expressly included in both sides. All
cuts are proper exactly when each vertex of degree one has a nonempty
piece. Necessity follows by cutting its incident edge, and sufficiency
because either component of a cut contains such a vertex. Assume this
condition. Then the tests at vertices \(v\) of degree two, with
incident edges \(e,f\), are
\[
\begin{array}{ll}
 \text{distinct decompositions}&
 U_v\ne\varnothing\ \text{or}\ E_e\cup E_f\ne\varnothing,\\
 \text{four different sides for each pair}&
 U_v\ne\varnothing\ \text{or both } E_e,E_f\ne\varnothing .
\end{array}
\]
Indeed the outward sides of two edges are disjoint. Their middle
consists of the two edge pieces and everything between them, including
the branches off the path. Coincident decompositions mean empty middle.
For distinct decompositions a repeated side means the middle consists
of just one of the end pieces. Any intervening branch contains a leaf
and prevents both failures. On an unbranched path an empty middle
violates the first test at the first interior vertex, and a middle
confined to one end piece violates the second test at the other end.
Conversely apply the same description to the two incident edges of
a bivalent vertex to detect each failure. This gives the two different
conditions marked with stars on scans~29 and~30.

For comparison, Buneman's split equivalence theorem, as stated by
\citet[Theorem~2.1, p.~3]{ivHendriksenKapust}, concerns compatible
\emph{bipartitions} of a finite label set including all trivial splits,
with the phylogenetic tree convention excluding unlabeled bivalent
vertices. Here we retain equators and even empty vertex pieces.

\subsection{Which regions touch a separator?}\label{ivs:sign-atoms}

Now go back to Version~I \citep[scans~15--25]{GrothCote81}.
Let \(X\ne\varnothing\) and let \(E_i\), \(i\in I\), be a finite
family of nonempty closed sets. Suppose \(X\setminus E_i\) has exactly
two connected components \(\Sigma_i^+,\Sigma_i^-\). Each contains
in its closure at least one point of \(E_i\), and each \(E_j\)
with \(j\ne i\) is contained in a single component of
\(X\setminus E_i\). A \emph{sign atom} is a nonempty intersection
of one open side per separator. Both sides are indeed open, since
each is the complement of the other closed component in the open
subspace \(X\setminus E_i\).

The closed side is
\(\widehat\Sigma_i^\pm=\Sigma_i^\pm\cup E_i\).
A hat need not denote closure. For two separators choose the signs
so that \(E_1\subset\Sigma_2^-\) and \(E_2\subset\Sigma_1^-\).
Since the open set \(\Sigma_2^-\) meets
\(\overline{\Sigma_1^+}\) at \(E_1\), it meets \(\Sigma_1^+\).
The connected set \(\Sigma_1^+\) avoids \(E_2\), so lies entirely
in \(\Sigma_2^-\). With the symmetric assertion this gives
\(\widehat\Sigma_1^+\cap\widehat\Sigma_2^+=\varnothing\).
The open middle \(P=\Sigma_1^-\cap\Sigma_2^-\) agrees with
\(\Sigma_1^-\) near \(E_1\) and with \(\Sigma_2^-\) near \(E_2\).
Consequently it is nonempty and
\[
 \overline P=P\amalg
  (\overline{\Sigma_1^-}\cap E_1)\amalg
  (\overline{\Sigma_2^-}\cap E_2).
\]
There are no other limits since the positive sides are open.
Under the stronger hypothesis of scan~17 both equators occur in full.
The two decompositions are distinct, since they have disjoint
nonempty equators.

\begin{proposition}[The tree of sign atoms]\label{ivp:sign-atoms}
The graph with sign atoms as vertices and the separators as edges,
with incidence given by \(\overline V\cap E_i\ne\varnothing\),
is the tree of Theorem~\ref{ivt:side-tree}. It has \(|I|+1\)
vertices. For an atom \(V\), let \(J\) be its incident edges and
choose \(\Sigma_i^-\) to contain \(V\) for \(i\in J\). Then
\begin{equation}\label{ive:atom}
 V=X\setminus\coprod_{i\in J}\widehat\Sigma_i^+,\qquad
 \overline V\cap E_i=\overline{\Sigma_i^-}\cap E_i
       \quad(i\in J).
\end{equation}
This expression by disjoint outward closed sides is unique.
\end{proposition}

\begin{proof}\label{ivp:sign-atoms:proof}
For edge \(i\), intersect all the other open sides containing
\(E_i\). The intersection is an open neighborhood of \(E_i\).
The common choices at the two ends of the edge are precisely
these sides. Thus, on this neighborhood, the points assigned to
one endpoint are exactly the points of the corresponding open side
of \(i\). Both endpoint pieces are nonempty by contact, with the
stated closure formula. No other vertex piece meets this neighborhood.
Every vertex is accounted for, with the single atom \(X\) for the
empty family. The nonempty vertex pieces are exactly the sign atoms.

The branches out of a vertex partition the rest of the tree, each
with its first edge included. Pulling back gives~\eqref{ive:atom}.
In any such disjoint presentation, near a listed equator all other
removed sides are absent by closedness and finiteness. Contact forces
that equator to meet \(\overline V\). An unlisted equator lies in
the removed union and misses the listed equators, hence lies in the
union of the removed open sides. In fact it lies in just one, by
the pairwise hypothesis. Thus the listed indices are exactly \(J\),
and \(V\) determines the signs.
\end{proof}

This also explains the induction on scans~17--20. The common
refinement retains each equator as a whole. Introducing one more
separator splits only the old atom containing it, into the two
nonempty endpoint pieces. In the tree this reverses contraction of
one edge. On scan~25 the unfinished test \(E_\alpha\subset
\Sigma_\alpha^-\) cannot hold. Even \(E_\alpha\subset\Sigma_i^-\)
finds too many edges. Cut the line at \(-2,-1,0\), with \(i\)
the cut at zero. Both earlier cuts lie on the left, while
\((-1,0)\) touches only the nearer one and zero. Among cuts on
that side, take the first in each direction from the endpoint
of \(i\), equivalently those for which no third edge separates
the two cuts.

\begin{center}
\begin{tikzpicture}[font=\small,line cap=round]
\draw[ivblue,thick] (-1.6,0)--(4.6,0);
\draw[ivgreen,line width=2pt] (1.5,0)--(3,0);
\foreach \x/\v in {0/-2,1.5/-1,3/0}{
  \fill[ivcoral] (\x,0) circle (2pt) node[above] {\(\v\)};
}
\foreach \x in {-.75,.75,2.25,3.75} {
  \draw[gray,dotted] (\x,-.12)--(\x,-.68);
  \fill[ivblue] (\x,-.8) circle (2.1pt);
}
\draw[ivblue] (-.75,-.8)--(3.75,-.8);
\foreach \x in {0,1.5,3} \fill[ivcoral] (\x,-.8) circle (1.5pt);
\node[below] at (2.25,-.87) {\(V\)};
\begin{scope}[shift={(7.2,-.4)}]
\draw[ivblue,thick] (0,0) circle (1cm);
\foreach \a in {40,220}
  \draw[ivgreen,line width=2pt] (\a:1) arc (\a:\a+100:1);
\foreach \a in {40,320}
  \fill[ivcoral] (\a:1) circle (2pt);
\foreach \a in {140,220}
  \fill[ivcoral] (\a:1) circle (2pt);
\node[right] at (1,0) {\(E_2\)};
\node[left] at (-1,0) {\(E_1\)};
\end{scope}
\end{tikzpicture}
\end{center}
\ivcaption{On the left the green interval gives one vertex of the
tree below it. On the right each pair of red points on the same side
of the circle is a separator. The two green arcs have identical signs.
Together they form one atom, although they are disconnected. The
statement counts atoms even when they differ from the connected
components of the complement.}

\section{How many interval families give one partition?}\label{ivs:cores}

The tree of cuts need not remember a circular order. The four arms
of a star admit three unoriented circular orders, permuted transitively
by its automorphism group. Now give the order and retain just the
points on the boundary of a disk. We shall meet a second tree. It
measures exactly the ambiguity in recovering the cuts from their
visible ends.

On scans~42--53 of cote~81 Grothendieck takes a finite set \(S\)
of \(N\ge3\) points with a cyclic order up to reversal
\citep[scans~42--53]{GrothCote81}. We use \emph{segment} for a
nonempty proper interval in this order. Choosing a direction gives
\(N(N-1)\) segments by first point and length. Complements are
segments. Inside a proper subset the maximal segments are the runs
of consecutive points, which partition the subset. Cutting the cycle
at an omitted point reduces this assertion to the linear case.
By complementation the runs outside a nonempty proper subset
correspond to the minimal segments containing it.

\paragraph{The noncrossing test.}\label{ivs:noncrossing}
Two disjoint nonempty sets \(A,B\) are noncrossing if no two
points of each occur alternately around the circle
\citep[\S1, trans.\ p.~1]{ivKreweras}.
Equivalently \(B\) lies in a single run of \(S\setminus A\).
Indeed if it meets two runs, both arcs between two such points meet
\(A\), giving the forbidden alternation. Conversely such an alternation
puts the two points in different runs. The condition is symmetric.
There is even a \emph{least} pair of disjoint segments containing
\(A,B\). For \(A\) take the complement of the run outside \(A\)
containing \(B\), and similarly for \(B\). Any segment containing
\(A\) and missing \(B\) must contain this first segment by taking
complements. The complementary run is itself a segment containing
\(B\) and missing \(A\). It therefore contains the least segment
for \(B\), proving disjointness.

For points in strictly convex position in the prescribed order the
test is disjointness of convex hulls. A line through the two boundary
gaps separating the segments strictly separates the hulls, while
alternating points give two crossing chords. Mere containment in a
convex disk would not suffice. The hull of a triangle can contain
a fourth point, whose singleton block cannot alternate with anything.
A \emph{noncrossing partition} passes the test on each pair of blocks.

\subsection{The choice of a root}

Take a family \(\mathcal A\) of segments such that intersecting
members are nested, and every proper submember misses the endpoints
of its container. Its \emph{cores} and \emph{residue} are
\[
 A^\circ=A\setminus\bigcup_{\substack{B\in\mathcal A\\B\subsetneq A}}B,
 \qquad R=S\setminus\bigcup_{A\in\mathcal A}A .
\]
Each core retains the endpoints of its segment. Each point in the
union belongs to a unique smallest member and hence to exactly one
core. Two cores are noncrossing, since one lies in a segment missing
the other. The same holds for a core and the residue. Thus the
cores and the nonempty residue give a noncrossing partition \(P\).

The converse is more delicate. On scan~48 Grothendieck gives an
example contradicting the uniqueness proposed on the preceding page.
Number the points \(0,1,\ldots,5\) cyclically and take
\[
             P=\bigl\{\{1,2\},\{4,5\},\{0,3\}\bigr\}.
\]
Take the first two blocks as segments. One can add either
\(\{0,1,2,3\}\) or \(\{3,4,5,0\}\). In both cases the additional
core is \(\{0,3\}\) and \(R=\varnothing\).
See also \citep[\S60, p.~309]{Hua2026}. A smaller example, from
the reading of the same sheet by GPT-6 Astra (ChatGPT Pro mode),
has cores \(\{0,2\},\{1\},\{3\}\). The two choices are the
three-point segments from \(0\) to \(2\) in the two directions.
We give a classification that includes the possibilities with residue.

Use the bicolored dual tree of \(P\), in the form of
\citet[\S3, trans.\ pp.~3--4]{ivKreweras} and
\citet[\S2.1, p.~567]{ivKortchemskiMarzouk}. Draw each block
as a small closed disk joined by disjoint narrow strips to its
boundary points, with the whole figure a disk. These disks can be
chosen disjoint by convex separation. Put a black vertex in each,
and a white vertex in each remaining region. Join a black vertex to
the white region across each arc of its boundary between consecutive
points of the block. For a singleton use the one arc returning to
that point.

Here are two useful facts about this picture. The graph is a tree.
Inserting a disk with \(k\) contacts in one region replaces the
corresponding white vertex by a black center with \(k\) white
neighbors. Indeed the \(k\) arcs between contacts cut off the \(k\)
new regions, each a disk, and each former incident arc stays in
exactly one. Starting with one region proves the assertion and gives
\(N\) edges. Secondly, deleting a black vertex \(B\) leaves one
branch for each gap between successive points of \(B\). The other
black vertices in a branch are exactly the blocks in that open gap,
by separation in the disk. In particular a gap containing no point
of \(S\) gives a white leaf, and conversely. Let \(T_P\) denote
the tree after deleting all white leaves. For one block it is a
single black vertex.

\begin{theorem}[The fiber of the core construction]\label{ivt:core-fiber}
The segment families giving \(P\) correspond bijectively to the
vertices of \(T_P\). A black root is the residue block. A white
root gives empty residue. Thus if \(d\) successive pairs around
the circle change block, the number of families is
\[
                              1+d .
\]
Under the additional condition \((\sigma_3)\) of scan~47, that
the residue is not a segment, omit precisely the black roots
whose blocks are segments.
\end{theorem}

\begin{proof}\label{ivt:core-fiber:proof}
Choose a root. At each black vertex \(B\) other than the root take
the edge toward it. Remove from \(S\) the corresponding open gap
of \(B\). The remainder \(A_B\) is a proper segment with endpoints
in \(B\), since the gap contains points of other blocks. Equivalently
\(A_B\) is the union of the black blocks in the subtree at \(B\),
including \(B\) itself. These sets are nested or disjoint. A strict
descendant misses \(B\), hence both endpoints. Deleting the proper
submembers leaves exactly \(B\), and the root gives the stated residue.

Conversely, for each core \(B\) its segment must omit one whole
nonempty gap of \(B\), since it contains \(B\) and both endpoints
are in \(B\). Mark the corresponding edge out of \(B\). Call the
component beyond that edge, away from \(B\), its forward subtree.
If \(R\ne\varnothing\), every omitted gap contains \(R\), so all
marks point toward the black vertex \(R\).

Suppose \(R=\varnothing\). Two forward subtrees must meet.
Otherwise both marked edges point away from the path between the
two black vertices, so each segment contains the other's core.
This contradicts disjointness or strict nesting with the smaller
member deleted from the larger core. Pairwise intersecting subtrees
of a finite tree have a common vertex. To see it, fix any temporary
root and in each subtree take its nearest vertex to that root.
Choose the deepest of these vertices, say \(v\). For each other
subtree the path from the temporary root to a point of intersection
with the chosen subtree passes through both nearest vertices, the
other one first or equal. Thus it contains \(v\) in that other
subtree. No black vertex is common, since each excludes itself.
There is just one common white vertex, since the path between two
white vertices includes a black one. This is the required root
and recovers every segment.

The full tree has \(N+1\) vertices. Its white leaves correspond to
the \(N-d\) gaps between consecutive points of the same block.
Subtracting gives the count.
\end{proof}

\begin{center}
\begin{tikzpicture}[font=\small,line cap=round]
\draw[gray] (0,0) circle (1.36cm);
\foreach \i in {0,...,5}{
 \coordinate (x\i) at ({90+60*\i}:1.36);
 \node at ({90+60*\i}:1.64) {\(\i\)};
}
\foreach \i/\j in {1/2,0/3,4/5} {
 \draw[ivblue!22,line width=5.8pt] (x\i)--(x\j);
 \draw[ivblue,thick] (x\i)--(x\j);
}
\foreach \i in {0,...,5} \fill[ivblue] (x\i) circle (1.8pt);
\node[ivcoral] at (-.58,0) {\(w_1\)};
\node[ivcoral] at (.58,0) {\(w_2\)};
\begin{scope}[shift={(2.95,0)}]
 \draw[thick] (0,0)--(5.6,0);
 \foreach \a/\b in {0/{1,2},2.8/{0,3},5.6/{4,5}} {
  \fill[ivblue] (\a,0) circle (3.3pt);
  \node[above,ivblue] at (\a,.18) {\(\{\b\}\)};
 }
 \foreach \a/\i in {1.4/1,4.2/2} {
  \draw[ivcoral,thick,fill=white] (\a,0) circle (3.3pt);
  \node[below,ivcoral] at (\a,-.13) {\(w_\i\)};
 }
 \node at (2.8,-1.16) {\(T_P\)};
\end{scope}
\end{tikzpicture}
\end{center}
\ivcaption{The hexagon of scan~48. The middle black vertex is
\(B=\{0,3\}\). Rooting at \(w_1\) omits the gap through \(1,2\)
from \(A_B\), while \(w_2\) omits the gap through \(4,5\).
Rooting at \(B\) leaves it as residue. The two outer black roots
give the remaining possibilities, both excluded by \((\sigma_3)\).}

\paragraph{The line instead of the circle.}\label{ivs:linear-cores}
On scans~52--53 the underlying set is a finite linearly ordered
interval. The whole interval is allowed, and its endpoints must be
covered. Alternation is unchanged on joining the ends. Each core
now forces its hull from its first point to its last. The hulls of
different blocks are disjoint or nested, since a partial overlap
would alternate. A strictly smaller hull misses \emph{every} point
of the larger block, again by alternation with an endpoint of the
larger hull. Thus taking all hulls gives the prescribed cores.
The other possibilities are exactly the omissions of one maximal
hull containing neither endpoint of the line. Indeed, the omitted
block must be the residue. If its hull were inside another hull,
its points would still be covered. Conversely deleting such a
maximal hull leaves exactly its block uncovered, since all its
proper subhulls remain. The count on a line is therefore one plus
the number of these eligible maximal hulls.

\paragraph{Counts on labeled sets.}\label{ivs:core-counts}
Write \(C_n\) for the number of noncrossing partitions in a fixed
order and \(C(z)=\sum_{n\ge0}C_nz^n\). The block of the first
point, of size \(j\), leaves \(j\) independent intervals including
the final tail. Thus \(C=1+\sum_{j\ge1}(zC)^j=1+zC^2\), the
Catalan recursion. On the circle the number of families is
\[
                        (N+1)C_N-NC_{N-1}.
\]
Indeed for a prescribed consecutive pair, contracting the pair
counts exactly \(C_{N-1}\) partitions in which it stays together.
Sum Theorem~\ref{ivt:core-fiber} over the partitions.
For \((\sigma_3)\) subtract \(N\sum_{j=1}^{N-1} C_j\), since a
specified residue segment leaves a freely partitioned complement.

On the line a maximal hull with its contents contributes
\(\sum_{j\ge1}z^j C^{j-1}=zC\), since its two ends are in one block
and there is no tail. With \(t\) maximal hulls there are
\(\max(t-2,0)\) eligible omissions. The generating function including
the empty order is therefore
\[
        C+\sum_{t\ge3}(t-2)(zC)^t=C+z^3 C^5 .
\]
This gives \(2,6,19,62\) families for lengths two through five.

\subsection{Lifting the successive ears}\label{ivs:ears}

There is a way to select one family without choosing a first point
or an orientation. The idea is Grothendieck's successive removal of
\emph{onglets}, or ears, on scans~49--51. The subscripts at the foot
of scan~51 cannot all hold literally. A nonempty subset of \(S_2\)
cannot contribute to a union \(T_2\) if \(S_2=S\setminus T_2\).
Here is a precise recursion, distinguishing the set before each
deletion from the set after it.

Call a segment saturated if it is a union of blocks. An ear is a
block which is itself a segment. These are precisely the minimal
saturated segments. To see this, order any saturated segment linearly
and take a block of least first-to-last span inside it. If there is a
point of another block inside that span, its block must lie entirely
in the span by noncrossing, contradicting minimality. Thus every
saturated segment contains an ear. In a partition with at least two
blocks take a run outside any one block. It is saturated by the
noncrossing test, and so is its complementary segment. There are
therefore at least two ears. For the manuscript argument see
\citet[scans~49--50]{GrothCote81}. The least-span proof here
follows the study by GPT-6 Astra (ChatGPT Pro mode, \S B.5).

\begin{proposition}[A choice preserved by all polygon isomorphisms]
\label{ivp:lift-ears}
Remove all current ears at once, repeating while at least two blocks
remain. For each ear \(B\) take the segment of the \emph{original}
circle from its first point to its last along the run in the current
circle. For a singleton take just that point. These segments form a
family with the prescribed cores and satisfy \((\sigma_3)\).
Any final single block is the residue.
\end{proposition}

\begin{proof}\label{ivp:lift-ears:proof}
An ear in the current circle has an unambiguous lift. Include the
old points between consecutive points of the run and exclude the
complementary arc, which contains a point of another current block.
Lifts in one round are disjoint. A previous lift contains no current
point. Being a segment, it lies in one gap of the current circle.
It is therefore either swallowed whole by a new lift or missed
entirely, and cannot contain one of its endpoints. This proves the
nesting and endpoint conditions by induction. The old points included
in the lift are exactly the points in its proper submembers. The
new core is hence \(B\).

After any round with points left, the remaining set is saturated
and cannot be a single run in the circle just used. Such a run
would have contained an ear in that round. In particular at least
two points remain. With exactly two they form one block, since
singletons would already have been removed. More generally, if
the process stops with one block and there was a preceding round,
that block is not a segment even in the preceding circle. Hence
it cannot be one in the original circle. An initial single block
is the whole circle and is not a segment either.

In fact no remaining block lies in a single remaining run of the
preceding circle. Otherwise the span of that block in the run
would be saturated by noncrossing and would contain an ear.
Consequently every next lift passes through at least one whole
run of newly deleted points. All choices use only cyclic adjacency
and block membership, so they commute with reversal and relabeling.
\end{proof}

\paragraph{A reduction to pairs.}\label{ivs:reduction-pairs}
Scan~45 calls for a functorial passage to pairs on an even number
\(N'\le N\) of points. It gives no rule for singletons or for the
target at small cardinalities. Here is one solution on the groupoid
of polygons with noncrossing partitions and their isomorphisms,
allowing also the empty set and a single pair as outputs. For each
lift with two distinct endpoints keep those endpoints as a pair.
If the residue has exactly two points keep that pair as well.
Forget all other points and use the induced unoriented cyclic order.
This gives a noncrossing perfect matching on the retained subset.
Indeed every chosen pair is in a different original block. The
construction commutes with isomorphisms by
Proposition~\ref{ivp:lift-ears}, and their restrictions preserve
composition. It fixes every partition already into pairs.

This is a reduction with loss of information. On a single block
of size \(N\ge3\), any invariant nonempty subset would be the entire
circle by rotation. In a rotation-invariant matching each point
must be paired at the same displacement, necessarily a half-turn.
For even \(N\ge4\) the resulting diameters cross. Thus no such rule
using a subset can always give a nonempty output. The dense partition
of \citet[\S3, trans.\ pp.~3--4]{ivKreweras} interleaves a second
copy of the vertex set to construct a complementary partition.
It uses \(2N\) positions and answers a different question.

\section{How does a polygon come back?}\label{ivs:polygon-transport}

Cross from a face of a square tiling to the next square. The two
vertices on the common side tell us where to put all four labels.
At the end of a circuit the labels may have moved. If the circuit
merely goes around one vertex, can they have moved even then?

Grothendieck asks for transport on polygons attached to relative
positions of a pseudoline \citep[scans~48, 56, 61--64, 86--87,
93--94]{GrothCote154}. There are two polygons to keep apart.
The sides along which we glue disks record available moves. The
polygon we carry records the strands met by the moving line.
Their sizes may differ. We first give the test for any polygon
and then, in Chapter~\ref{rp:chapter}, compute the group for
a specified rule on the strands.

\subsection{The circuit about a vertex}\label{ivs:polygon-circuit}

Attach to each vertex \(v\) of a connected graph a polygon \(P_v\)
of \(2n\) vertices, \(n\ge2\). For each directed edge \(e:v\to w\)
give an isomorphism \(\tau_e:P_v\to P_w\), with inverse
\(\tau_{\bar e}\). A prescribed correspondence between the two
ends of a side and the two ends of another determines just one
such isomorphism. Continue round the polygon, always taking the
neighbor different from the one just used. This is the polygon
case of the flips in \citet[Definition~2.1 and Example~2.3,
pp.~4--5]{ivZivGroupoids} when two faces share a side. We allow
separate occurrences of a side in the same face. For the simplicial
antecedent, perspectivities across a ridge and their products, see
\citet[\S2, p.~3]{ivJoswigProjectivities}.

If the faces share a longer chain of consecutive sides and the
identifications agree on the chain, continuation from any one side
gives the same polygon map throughout it. This is the constancy
along a large edge in the construction of scan~48. There the
red and black subdivisions together give \(4n\) places. The
argument uses only equal sizes and adjacency.

Path transport multiplies these maps, with the first step on the
right. Opposite traversals cancel. If disks are attached to the graph,
transport gives a local system on the resulting complex exactly when
every attaching circuit acts as the identity. Indeed the kernel
on fundamental groups is normally generated by these circuits,
joined to a common base point by paths
\citep[Proposition~1.26(a), p.~50]{Hatcher2002}. Equivalently one
can label a fiber at one corner of each attaching disk and continue
around it. The labels extend over the disk precisely when they
come back unchanged.

\begin{proposition}[The side rule]\label{ivp:side-rule}
Tile a closed surface by \(2n\)-gons with sides paired. In the dual
graph use the isomorphism of polygons extending each actual side
identification. The transport descends to the surface if and only
if every vertex has even valence, with occurrences counted.
\end{proposition}
\begin{proof}
A circuit in the link of a vertex carries that corner to itself.
Mark the incident side by which we arrived in the initial polygon.
At each corner we leave by the other side. Crossing preserves that
side, which becomes the incoming one at the next corner. Thus
the original mark ends on the incoming side for even valence and
on the outgoing side for odd valence. In the first case the product
is the identity, in the second the reflection fixing the corner.
These links are the attaching circuits of the dual disks.
\end{proof}

For example, the three square faces at a vertex of a cube give a
nontrivial return on a contractible path. The same proof works with
odd-sided polygons of a common size. The parity arguments below
use the even number of sides.

\subsection{Which circuits give the full group?}\label{ivs:polygon-image}

Write \(r(t)=t+1\), \(q(t)=-t\) on \(\mathbb Z/(2n)\). The group
\(G=\langle r,q\rangle\) has order \(4n\). Number all polygons
by transport on a spanning tree. Each remaining directed edge now
gives a based circuit, going out and returning along the tree.
List its transformation once, in either direction. For a finite
graph one can read the entire image from this short list.

\begin{proposition}[The rotation step]\label{ivp:rotation-step}
Let the translations in the list have increments \(a_i\), and the
reflections have the form \(r^{b_j}q\). Put
\[
 d=\gcd\bigl(2n,\ (a_i)_i,\ (b_j-b_1)_{j>1}\bigr),
\]
omitting absent entries. The rotations in the image are
\(\langle r^d\rangle\). If a reflection occurs, the other coset
is \(\langle r^d\rangle r^{b_1}q\). Hence the full group occurs
exactly when \(d=1\) and a reflection occurs.
\end{proposition}
\begin{proof}
Inserting each tree path and its inverse expresses every loop
as a word in the list. The product of two reflections gives the
difference of their offsets. Conversely every listed reflection
is a translation by such a difference followed by \(r^{b_1}q\),
which inverts translations by conjugation. This proves both
inclusions. Attaching disks of trivial return leaves the image
unchanged.
\end{proof}

In the convention of scan~56 write the successive reflection
offsets as \(\ell_i\), so that the \(i\)-th step is
\(s_i(t)=\ell_i-t\). Induction, negating the previous value
and adding the new offset, gives
\begin{equation}\label{ive:reflection-word}
 s_{p-1}\cdots s_0(t)=(-1)^p
 \left(t-\sum_{i=0}^{p-1}(-1)^i\ell_i\right).
\end{equation}
For consecutive vertices \(s,t\) on one of \(n\) old pseudolines
let \(\mu_s,\mu_t\) be their multiplicities. The proposed pair of
lengths for \(s\) and the edge \(a=st\) gives
\[
 \ell_s=n-\mu_s,\qquad
 \ell_a=n-1-(\mu_s-1)-(\mu_t-1),\qquad
 \ell_s-\ell_a=\mu_t-1.
\]
Every other line meets the chosen line once. The sum of the
differences in one turn is \(n-1\), also for multiple crossings.
A circuit with exactly these successive pairs acts by
\(r^{-(n-1)}=r^{n+1}\). The inverse circuit gives \(r^{n-1}\),
so the direction matters when comparing scans~56 and~64.
The order is \(2n\) for even \(n\) and \(n\) for odd \(n\),
by taking the gcd with \(2n\). The square always has order \(n\).
For odd \(n\) a single reflection added to this rotation still
gives only half the group. One needs an odd translation or a
second reflection whose offset has the opposite parity. The
existence of the circuit with the stipulated factors needs a
geometric argument.

The short calculation on scan~73 uses arbitrary involutions
\(s_i\). For \(\rho_i=s_{i-1}s_i\) one has
\(\rho_i\rho_{i+1}=s_{i-1}s_{i+1}\), but
\(\rho_i^2=1\) requires \(s_{i-1}s_i=s_i s_{i-1}\), by inversion.
Already \(q,rq\) on a square have product of order four. With \(N=4n\) formal
generators and just the neighboring commutations one gets the
presentation
\[
  \langle s_i\ (i\in\mathbb Z/N)\mid s_i^2=1,\
                        (s_i s_{i+1})^2=1\rangle .
\]
This group is infinite. Keep two nonneighboring generators as
reflections \(t\mapsto-t\), \(t\mapsto1-t\) of the real line
and send the others to the identity. The image contains a
nonzero translation. In particular any action of this presentation
on a finite flag set has further relations.

\subsection{Three comparisons of orientation}\label{ivs:polygon-signs}

Let \(\chi_s,\chi_a\) record the permutations of the two alternating
classes of vertices and of edges, respectively. Label the edge
\(\{t,t+1\}\) by \(t\). Under \(t\mapsto\varepsilon t+k\) its
label goes to \(t+k\) for a rotation and \(k-1-t\) for a reflection.
Thus, writing \(\chi_*\) for the action on polygon orientations,
\[
  \chi_s=(-1)^k,\qquad \chi_a=\varepsilon(-1)^k,\qquad
  \chi_*=\chi_s\chi_a=\varepsilon .
\]
In particular \(r\) changes both colors and \(q\) changes the edge
color alone. All homomorphisms from \(G\) to \(\{\pm1\}\) kill
\(r^2\), and the two color signs already separate the four cosets
of \(\langle r^2\rangle\). Even equality of all the signs on two
paths can hide a rotation. For example, when \(n=3\) the proper
subgroup \(\langle r^3,q\rangle\) realizes all four sign pairs.
Once the image contains \(r^2\), however, the two signs do determine
its index.

Compare the two orientations of each polygon with the two local
orientations of the surface at its face. Let \(w(e)\) modulo two
measure whether the two transitions disagree. For the actual side
rule \(w(e)=1\), since a continuous orientation induces opposite
directions on a common side. For a composite transition the
discrepancies add. On loops \(c\) one obtains
\begin{equation}\label{ive:surface-parity}
 \chi_{\rm surface}(c)=\chi_*(c)\chi_c(c),\qquad
 \chi_c(c)=(-1)^{\sum_{e\in c} w(e)} .
\end{equation}
Here the subscript \(c\) of \(\chi_c\) stands for the combinatorial
character. This character is trivial exactly when the weights are
differences of a function on faces modulo two. For necessity sum
from a fixed face along any path. Sufficiency follows by telescoping.
For instance, take as function the number of old vertices on the
moving line. It changes by one at an ordinary contact or its
resolution, and stays unchanged in a sweep preserving the contacts.
Counting such a sweep as two operations (scan~63) or with weight
zero (scan~86) gives the same parity. The comparison with surface
orientations must still be established for the chosen gluing.

In Grothendieck's notation on scans~61--64, \(\chi_X\) acts on
the orientations of the moving line, \(\chi_{\mathcal X}\) on
those of the parameter surface. The box on scan~63 has been read
with subscript \(o\) and with \(a\). The concluding equations
explicitly use \(\chi_X\) for our \(\chi_*\) in
\eqref{ive:surface-parity}. The two color calculations distinguish it
from the edge sign. The comparison on scan~62 has polygon and
line transports equal and the surface transport equal to them
for an even number of elementary operations. Its last inference
breaks off. Formula~\eqref{ive:surface-parity} gives exactly the
extra comparison one must check. We leave the
isolated subscript undecided.

\begin{example}[A periodic row]\label{ivx:periodic-row}
Take the torus \(\mathbb R^2/(3\mathbb Z\times\mathbb Z)\)
with three unit squares. Number each counterclockwise from zero
at the lower left. Crossing to the right identifies \(1,2\)
with \(0,3\), giving \(r q\). Crossing upwards identifies \(3,2\)
with \(0,1\), giving \(r^3q\). These commute and generate a
group of order four. A horizontal tour returns by \((rq)^3=rq\),
a reflection. It changes both polygon orientation and the parity
sign, and preserves surface orientation. There are three vertices,
six edges and three faces. Even valence explains descent, while
the three squares do not supply the alternating lengths of
\eqref{ive:reflection-word}.
\end{example}
\section{Pairing two arcs and pairing their opposites}\label{ivs:paired-arcs}

Even a tree with four ends does not determine the order in which
the ends appear on the boundary of a thickening. All permutations
of the arms of a four-arm star are automorphisms. They permute
the three cyclic orders up to reversal transitively. One needs an
embedding or extra data, as in Section~\ref{ivs:cores}. And even
on a fixed polygon rotations preserve no proper nonempty set of
vertices. Specifying critical points, their antipodes or their
weights is further work. The rules on cote~154, scans~48--55,
put restrictions on such choices. The interval decompositions on
cote~81 do not supply them.

\subsection{The eight local choices}\label{ivs:eight-choices}

Give each of two disks a pair of antipodal boundary arcs, \(a,a'\)
and \(b,b'\). Choose one arc in each pair and identify their ends,
in either order. These are combinatorial choices, or equivalently
interval homeomorphisms up to isotopy fixing the prescribed ends.
There are \(2\cdot2\cdot2=8\) choices. Applying both half-turns
has no fixed choice and leaves four orbits. Take \(b\) as
representative in the second disk. If one imposes the further
symmetry rule allowing only \((a,b),(a',b')\), there are four
choices in two orbits. This is the restriction in the stable
trial on scan~72, where the second excluded pair is written in
the opposite order. The counts concern one joint. Simultaneous
changes of coordinates on disks with several joints act on all of
them at once.

\begin{proposition}[Compatibility of the local choices]\label{ivp:joint-choices}
Fix the disks and all incidences of joints, with a distinguished
pair of antipodal arcs for every incidence. Orient each disk for
recording the two possible endpoint orders. Compare two systems
of choices under independent half-turns of the disks, preserving
the names of the joints. They are equivalent precisely when
the endpoint order of every pairing is unchanged and on each
disk either all its chosen arcs switch to their mates or none do.
For every disk with an incidence the comparing half-turn or
identity is then unique.
\end{proposition}
\begin{proof}
A half-turn preserves boundary sense and acts freely on each pair.
If the stated conditions hold, turn just the disks on which all
choices change. The maps of intervals now agree on their ends,
hence agree for linear representatives. They induce the comparison
on the quotient. For three systems the switch indicators add
modulo two, proving compatibility under composition. A disk without
incidences retains its free choice of coordinate change.
\end{proof}

For instance, on a chain of three disks switch both choices at
the first joint only. Each joint separately is in its original
local orbit, but the two prescriptions on the middle disk disagree.
Extra markings impose a further test. The antipodes need not
preserve an embedded curve, as scan~65 already warns.

For prescribed maps \(f_i:\Delta_i\to X\), a gluing
\(h:I_1\to I_2\) gives a map on the quotient precisely when
\[
                 f_1|_{I_1}=f_2|_{I_2}\circ h .
\]
This follows from the quotient topology. Equality of the images
as sets does not suffice. If the maps give collar charts along
an embedded open interval, opposite banks give a local embedding,
and the same bank gives a fold. The check is local away from
the ends. On the very same square \([-1,1]^2\) divided by the
coordinate axes, the three maps
\[
        (x,y),\qquad (x,|y|),\qquad (|x|,|y|)
\]
are injective on each open quadrant. An interior point of the
positive quadrant has one, two or four preimages, respectively.
In particular the inverse image of a prescribed graph in \(X\)
requires knowledge of the map.

This explains the two questions in the list on scans~65--71
\citep[see also scans~46, 72--78]{GrothCote154}. Which bank is
chosen, and which way is the interval identified? With the
identification of type \(A\), the facing arc \(a'\) gives the
immersion trial \(A_1\). For \(A_2\) one brings the transported
arc \(a\) to the same bank by adjusting the disks. The trial then
gives a fold. In both, continuous orientation across the seam
gives the opposite of parallel transport in the chosen coordinates.
Reversing the interval identification gives the \(B\) trials.
It reverses that orientation comparison and loses the stated
agreement of the target maps. Grothendieck revisits the circuits
of these trials on scans~71, 74--75 and~77--78. The tests near
an exceptional position and the problem of following an arbitrary
circuit are distinct. In particular his later trial with two
directed sweeps retains both arrows between neighboring positions.
Collapsing them to one changes the question.

\paragraph{How far the trials go.}\label{ivs:trials}
On scan~67 the geometric meaning of the holes left by the gluing
is still in doubt. Scan~68 distinguishes the mistake about
orientation from the mistake about which arc represents a
generalization. In the description on scan~69 the facing marker
pulls the moving line and the opposite one pushes it. Scan~70
objects to iterating \(B_2\) and recalls a doubt about \(B_1\).
Part of the ensuing argument is canceled. The qualified test
on scan~71 favors \(A_1,A_2\) and a third scheme with uncertain
subscript, apparently \(B_1\), near a supersingular position.
The general circuits of \(A_1\) remain unexplained. No permutation
of all the corners is supplied by that test.

In the stable construction of scans~72--75 only specialization
arcs are initially available. The map in the immersion trial
gives an inverse image of the old graph, with a proposed enlargement
at the critical points. Its margin questions even the exceptional
circuits. The opposite gluing restores a special circuit in the
text, leaving general circuits open. The alternative \(n\)-gon
uses arcs on the line itself. Lifting them adds their antipodes.
The direction convention begun on scan~76 continues on scan~77
with the reverse arrow, cyclic order and orientation transfer.
Changing the reverse arrow to pair opposite banks can keep the
quotient circuit while changing immersion to fold. The change
of orientation transfer proposed there is a separate choice.

For any specified full side pairing there is a finite test.
Give each side occurrence two ends. Join ends across a corner and
also join them across the paired side according to its endpoint
map. Each end has one neighbor of each kind, counted with
multiplicity. Each alternating cycle is exactly one vertex link,
since crossing a corner traces its sector and crossing the seam
continues to the next sector. This proves the surface condition
there and reads off the circuit with its repeated face occurrences.
To compare with a proposed covering, first check agreement on
each side and then count the turns of each link over the
corresponding link downstairs. Neither the list of face names
alone nor a single successful circuit supplies these tests.

\subsection{Where is the double cover branched?}\label{ivs:antipodal-branch}

The antipode \(A(t)=t+n\) commutes with every isomorphism of
\(2n\)-gons, since \(-n=n\) modulo \(2n\). Gluing along both
opposite arcs suggests passing to the \(n\)-gons downstairs
\citep[scans~75--78]{GrothCote154}. In the connected double
cover of a Möbius band the two copies of a defining rectangle
join to an annulus. The trivial cover gives two Möbius bands.
This local comparison leaves open what happens when all the
disks are glued. Here is a test for the branch locus.

\begin{proposition}[Fixed cells]\label{ivp:fixed-cells}
Glue finitely many even polygons in side pairs by linear
identifications to obtain a closed surface \(Y\). Suppose the
half-turns take paired sides to paired sides with the same
identifications, and no open edge is fixed pointwise by the
induced involution. Let \(f\) be the number of faces, \(v_0\)
the number of fixed vertices and \(e_0\) the number of invariant
edges, counted in the quotient cell structure on \(Y\).
Then \(Z=Y/\langle A\rangle\) is a closed surface. The map
\(Y\to Z\) is a double covering branched simply at the images
of the \(f\) centers, \(v_0\) vertices and \(e_0\) midpoints, and
\[
                \chi(Y)=2\chi(Z)-f-v_0-e_0 .
\]
In particular only centers branch exactly when the action is
free on the one-skeleton.
\end{proposition}
\begin{proof}
Use regular polygons coned from their centers. Compatibility
makes the half-turns a single piecewise linear involution. Its
fixed points in open cells are precisely the listed points.
At any such point take a small invariant link circle, subdividing
at the midpoints first. No point of the link can be fixed, since
a fixed ray would give a whole segment of fixed points. A free
involution on a circle exchanges the two arcs between any point
and its mate. Parametrizing one and copying to the other gives
the half-turn. Coning proves the local model \(z\mapsto z^2\)
up to homeomorphism. Away from the fixed points the free action
gives a covering. A cell decomposition downstairs with all branch
values as vertices counts everything twice upstairs except these
vertices, giving the formula.
\end{proof}

On the one-square torus, \((x,y)\mapsto(-x,-y)\) fixes the four
classes with both coordinates in \(\{0,1/2\}\). The vertex and
two edge midpoints contribute as much to the ramification count
as three more centers would. The quotient has Euler characteristic
two. If an edge is fixed pointwise, its interior instead has a
mirror neighborhood downstairs. Indeed a half-turn exchanges
the two incident side occurrences, so it exchanges the two half
disks along that edge.

\ivleaf
\section{From a triangle to a conformal coordinate}\label{ivs:equil}

Restore the metric. In an oriented map all of whose faces have
three sides, make each face a unit equilateral triangle. Along a
shared edge identify sides by the isometry respecting the ends and
reversing the induced boundary orientations. Use separate occurrences
throughout. With a single face incident twice, the prescription
still uses two distinct sides of its polygon.

At a vertex with \(q\) corners the angle is \(q\pi/3\). Take polar
coordinates about the vertex, with angle read modulo \(q\pi/3\).
A coordinate taking the vertex to zero is
\begin{equation}\label{ive:cone}
       z=r^{6/q}\exp(6\mathrm i\theta/q).
\end{equation}
This maps a small cone neighborhood homeomorphically to a disk.
Each sector away from the tip uses a branch of the holomorphic
power \(w^{6/q}\) of the developed plane coordinate \(w\). Across a
side we unfold the two triangles into one plane. All oriented
unfoldings differ by direct Euclidean isometries, so these charts
give a complex structure, independent of the starting ray.
Compare \citet[\S3, pp.~470--471]{ivUS}. If several link circles
had been identified at the tip, one disk would be needed for each.
This is the analytic reason to do the splitting in
Proposition~\ref{ivp:split} first.

Since \(3F=2E=\sum_v q_v\), the angles satisfy
\[
           \sum_v(6-q_v)=6(V-E+F)=12(1-g)
\]
for a connected map. At \(q=6\) the flat coordinate extends.
At \(q=12\) the cone has angle \(4\pi\), and the flat coordinate
is \(w=z^2\). Its differential \(2z\,dz\) has a simple zero.

\paragraph{The two affine examples.}
Draw a spoke to every corner from the center of each hexagon
of Proposition~\ref{ivp:torus}. In complex coordinates put
\[
    \zeta=e^{\pi\mathrm i/3},\qquad \Lambda=\ivZ[\zeta],
    \qquad a=1,\quad b=\zeta.
\]
Then \(N(u,v)=|u+v\zeta|^2\) and \(L_0=(1+\zeta)\Lambda\).
Indeed multiplication by \(1+\zeta\) sends the basis to
\(1+\zeta,2\zeta-1\), in the color kernel and of determinant three.
For \(p=5,7\) the periods are \(pL_0\) since \(p\) is prime to three.
The tori have different numbers of triangles, yet division by
\(p(1+\zeta)\) gives the same conformal torus \(\mathbb C/\Lambda\).
This concerns the complex structure of the flags. The two affine
incidence problems still live in different characteristics.

\ivleaf
\section{The triangles of a modular map}\label{ivs:modular}

On cote~79, scans~26--28, (62)--(69), Grothendieck counts triangles
and gives three rotations \citep[cote~79, scans~26--28]{GrothCote79}. In our convention
\[
 \rho_0=\sigma,\qquad \rho_1=\alpha,\qquad
 \rho_\infty=(\alpha\sigma)^{-1}.
\]
Thus \(\rho_\infty\rho_1\rho_0=1\). Conjugating \(\rho_\infty\)
by \(\alpha\) gives \(\phi^{-1}\), which explains why
\(\rho_\infty^3=1\) detects triangular faces if fixed darts are
excluded. Write the group of the two independent moves as
\[
              \Pi=\langle x,r\mid x^2=(xr)^3=1\rangle .
\]
This is the free product of the cyclic groups generated by \(x\)
and \(xr\), of orders two and three.

For \(n\ge3\) put \(G_n=\operatorname{SL}_2(\ivZ/n)/\{I,-I\}\).
Only simultaneous sign is removed, also for composite \(n\).
The following matrices, reduced modulo \(n\), define a homomorphism
\(\pi_n:\Pi\to G_n\).
\[
      x\longmapsto\begin{pmatrix}0&1\\-1&0\end{pmatrix},
      \qquad
      r\longmapsto\begin{pmatrix}1&-1\\0&1\end{pmatrix}.
\]
Use the elements of \(G_n\) as darts with \(\alpha,\sigma\)
given by left multiplication by the displayed images of \(x,r\).
Call the oriented equilateral surface \(M_n\).

The map \(\pi_n\) is onto. Powers of the second matrix give the upper
elementary matrices, and conjugation by the first gives the lower
ones. Over the local ring \(\ivZ/p^e\) a primitive first column has
a unit entry. Interchange the rows with a sign if necessary, clear
the lower entry, then clear the upper right entry by row addition.
The remaining diagonal matrix is elementary-generated since
\[
 \begin{pmatrix}1&t\\0&1\end{pmatrix}
 \begin{pmatrix}1&0\\-t^{-1}&1\end{pmatrix}
 \begin{pmatrix}1&t\\0&1\end{pmatrix}
       =\begin{pmatrix}t&0\\0&t^{-1}\end{pmatrix}
        \begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\]
At \(t=1\) this also gives the signed row interchange.
The Chinese remainder theorem lets us apply an elementary move
in just one local factor. This proves surjectivity and hence
connectedness.

\ivleaf
Write \(N_n=|G_n|\). A primitive first column modulo \(p^e\) can be
chosen in \(p^{2e}-p^{2e-2}\) ways. The determinant equation for the
second column has \(p^e\) solutions since one coefficient is a unit.
The sign action is free for \(n\ge3\). Thus
\begin{equation}\label{ive:level}
 N_n=\frac{n^3}{2}\prod_{p\mid n}(1-p^{-2}),\qquad
 (V,E,F)=\left(\frac{N_n}{n},\frac{N_n}{2},\frac{N_n}{3}\right).
\end{equation}
Indeed, the projective orders of \(r,x,xr\) are respectively
\(n,2,3\) by multiplication. In particular
\[
       g(M_n)=1+\frac{N_n}{2}\left(\frac16-\frac1n\right).
\]
This proves the three cases in (66) of the manuscript in our range.
The distinction between counting triangles of a single type
and counting after taking the union is illustrated in
Appendix~\ref{app:finite-sign-quotients},
p.~\pageref{bt:small-levels}.
The spherical levels are \(3,4,5\), the torus occurs at six, and
the genus exceeds one thereafter.

\paragraph{What a closed walk remembers.}
Take one dart in the plane from \(0\) to \(1\) and move it by
direct isometries. Define
\begin{equation}\label{ive:aff}
   \eta:\Pi\longrightarrow\Lambda\rtimes\langle\zeta\rangle,\qquad
   \eta(x)z=1-z,\qquad \eta(r)z=\zeta z .
\end{equation}
The relations hold since \(1-\zeta z\) has order three. The image
contains translation by \(1\), from \(xr^3\), and by \(\zeta\)
by conjugation. It is the entire group. If \(\Pi'\) denotes the
commutator subgroup, the rotation character has kernel \(\Pi'\).
Indeed the abelianization is cyclic of order six and \(r\) maps
to a generator. Hence \(\eta(\Pi')\) consists of all translations
by \(\Lambda\).

For a word \(w\) labeling the dart \(\pi_n(w)\), its developed
position is \(\eta(w)^{-1}(0\to1)\). Left multiplication by \(r\)
now moves to the next clockwise departure at that vertex. Left
multiplication by \(x\) reverses the dart. Both assertions follow
by applying the inverse maps in the initial dart frame. Consequently
a closed word \(w\in H_n=\ker\pi_n\) changes the frame by
\(\eta(w)^{-1}\). The inverse makes no difference to the subgroup
of possible changes.

\ivleaf
\section{Absolute periods at every level}\label{ivs:periods}

A dart frame can be based just inside its triangle. Away from the
vertices, every path returning to this frame's location can be
followed through successive triangles. Within a triangle and across
an edge the moves are a face turn and a reversal, hence words in
\(r,x\). Conversely, these moves are realized by small paths turning
about a vertex or passing across the middle of an edge. More
explicitly, subdivide by the edge midpoints and face centers.
The complement of the vertices retracts onto the graph of face
centers joined through edge midpoints, by pushing radially out
of each punctured vertex star. Each incidence with a midpoint
is one dart of the corresponding face walk. This gives all the
closed words needed for the frame calculation.

A \emph{translation surface} has plane coordinates off finitely many
points with translations as changes of coordinate, and cone angles
that are positive integer multiples of \(2\pi\) at the omitted points.
The differentials \(dw\) agree and extend by~\eqref{ive:cone}.
The \emph{absolute periods} are their integrals along closed paths.
They are exactly the translations of developed frames. Paths can
avoid the finite set since small circles around zeros have integral
zero.

To remove rotations, keep track of the direction to which the
initial frame has been transported. On the punctured surface this
gives the connected cover associated with the kernel of rotational
holonomy. Fill its punctures, obtaining \(\widehat M_n\). See also
\citet[\S2.1.5]{ivFilip}. In dart notation the cover uses
\(\Pi/(H_n\cap\Pi')\). In fact a closed word lifts to a closed
word there precisely when its rotation is trivial.

\Needspace{6\baselineskip}
\begin{theorem}[Period lattice of the modular triangles]\label{ivt:period}
Put \(s=\gcd(n,6)\), \(d=6/s\) and
\[
     J_n=(1+\zeta)^{[\,2\mid n\,]}\,2^{[\,3\mid n\,]}\Lambda ,
     \qquad h=[\Lambda:J_n].
\]
The exponents in brackets are one for a true assertion and zero
otherwise. The holonomy cover has degree \(d\), totally ramified
over each vertex when \(d>1\), and the absolute periods of its unit
triangles are exactly \(J_n\). Integration gives a regular map
\[
 \widehat M_n\longrightarrow\mathbb C/J_n
 \quad\text{of degree }\frac{N_n}{s h}
 \quad\text{with deck group }G_n''=[G_n',G_n'].
\]
It is locally a translation off the vertices. At each vertex its
local degree is \(n/s\).
\end{theorem}

\ivleaf
\begin{proof}\label{ivt:period:proof}
We first measure the rotations. The image of \(H_n\) in
\(\Pi/\Pi'\) contains the class of \(r^n\). The quotient by this
image is \(G_n/G_n'\), cyclic of order dividing \(s\).
If \(2\mid n\), reduction modulo two gives \(S_3\) and its sign
quotient. If \(3\mid n\), projective reduction modulo three gives
\(A_4\) and its cyclic quotient of order three. To see the two small
groups, act on the three or four lines in the respective vector
plane. Fixing every line forces a scalar by using the basis lines
and their sum. Over \(\ivF_2\) the image has order six. Over
\(\ivF_3\) the image has order twelve and is even since the
generators act as a double transposition and a three-cycle. The
commutators in \(S_3\) generate \(A_3\). Those in \(A_4\) generate
its four-group, since the quotient is cyclic and conjugation cycles
the three nonidentity elements of the four-group.

Thus \(|G_n/G_n'|=s\). The rotations of \(H_n\) have order \(d\)
as a group, already generated by the circuit \(r^n\) about one
vertex. This gives both the covering degree and the full local
ramification. There are \(nd\) sectors at a lifted vertex, so the
flat coordinate is the \((n/s)\)-th power of a local coordinate.

Let \(J\subseteq\Lambda\) denote the translation vectors of
\(\eta(H_n\cap\Pi')\). These are the periods by the frame
calculation. Normality makes \(J\) invariant under multiplication by
\(\zeta\). The surjection
\[
     G_n'=\pi_n(\Pi')\longrightarrow\Lambda/J,\qquad
     \pi_n(w)\longmapsto\eta(w)\pmod J\quad(w\in\Pi')
\]
is well defined. Here we write a translation as its vector.
Conjugation by \(\pi_n(r)\) on the source acts by multiplication
by \(\zeta\) on the target.

Take the product of the groups \(\operatorname{SL}_2(\ivZ/p^e)\)
over the exact prime powers in \(n\), before factoring out simultaneous
sign. The product maps onto \(G_n\), hence the product of its
commutator subgroups maps onto \(G_n'\). The image of the
\(p^e\)-factor's commutator subgroup in \(\Lambda/J\) is killed by
\(\zeta^{p^e}-1\). Indeed \(r^{p^e}\) is the identity in this factor
and commutes with it in the entire product.

\ivleaf
For \(p\ge5\), the exponent \(p^e\) is \(1\) or \(-1\) modulo six,
so the annihilator is a unit. For \(p=2\) the annihilator is a unit
times \(1+\zeta\), since \(\zeta^2-1=(\zeta-1)(1+\zeta)\)
and \(\zeta-1\) is a unit. For \(p=3\) it is \(-2\).
Consequently \(J_n\subseteq J\).

For equality we need to see the small quotients in the actual
translations. The action of \(\Pi\) on \(\ivF_3\)
obtained by reducing~\eqref{ive:aff} modulo \(1+\zeta\) has generators
\(u\mapsto1-u\) and \(u\mapsto-u\). These are distinct transpositions,
just like the two generators on the three projective points modulo
two. A relabelling identifies the actions. Hence \(H_n\cap\Pi'\)
has translations zero modulo \(1+\zeta\) if \(2\mid n\).

Likewise \(\Lambda/2\Lambda\) is the field of four elements,
as \(t^2-t+1\) is irreducible modulo two. Here \(x\) acts by
translation by \(1\) and \(r\) cycles the three nonzero field
elements. This action is equivalent to the one on the four projective
points modulo three. Match the fixed point of \(r\), then its image
under \(x\), then the two successors under \(r\). The remaining
pair for \(x\) is forced because it is a double transposition.
Thus if \(3\mid n\) all periods are in \(2\Lambda\).
The ideals of indices three and four are coprime, so \(J=J_n\).

Development modulo \(J_n\) now gives a map to the torus. It extends
at the vertices by the power formula and has degree
\(N_n d/(6h)\) by area, since a unit lattice parallelogram has the
area of two triangles. For regularity take the intermediate subgroup
\(P=\eta^{-1}(J_n)\subseteq\Pi'\), with \(J_n\) viewed as translations.
The darts of the torus are exactly \(\Pi/P\), since a direct
symmetry of the plane tiling is determined by one dart. Right
multiplication by inverses in \(P/(H_n\cap\Pi')\) acts freely and transitively
on a dart fiber and commutes with the moves. This group identifies
with the kernel of \(G_n'\to\Lambda/J_n\). It contains \(G_n''\).
To prove equality it remains to calculate the abelianization
of \(G_n'\).

\ivleaf
The abelianization of \(\Pi'\) is generated by two elements. Here
is a direct proof. Take the bipartite graph with one edge for each
\(w\in\Pi\), whose ends are the cosets \(w\langle x\rangle\) and
\(w\langle xr\rangle\). It is connected by generation, and a
nonbacktracking circuit would give a nonempty reduced alternating
word equal to one, impossible in the free product. Thus it is a tree.
The left action of \(\Pi'\) is free on vertices since neither cyclic
factor loses order on abelianization. Its quotient graph has six
edges and \(3+2\) vertices. Collapsing a spanning tree leaves two
circuits. Equivalently, paths from a fixed vertex to its translates
identify \(\Pi'\) with the free group on these two circuits.

It follows that \(\Pi'/\Pi''\to\Lambda\) induced by \(\eta\) is a
surjection between free abelian groups of rank two and hence an
isomorphism. The image of \(H_n\cap\Pi'\) in this abelianization is
\(J_n\). Thus
\[
             G_n'/G_n''\ \cong\
             \Pi'/\bigl((H_n\cap\Pi')\Pi''\bigr)
             \ \cong\ \Lambda/J_n .
\]
This identifies the deck group claimed in the theorem.
\end{proof}

The commutator calculation in \ivmodref\ uses the same tree.
For its isogeny interpretation compare
\citet[Lemmas 3.5--3.6 and \S\S3.2.1--3.2.2]{BabeiFioriFranc2023}. The period
calculation specifies the lattice in the units of the triangles.
Increasing the exponent of an already present prime never changes
that lattice.

\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
\(n\)&\(N_n\)&\(g(M_n)\)&\(d\)&\(h\)& Torus degree & Local degree\\
\midrule
3&12&0&2&4&1&1\\
4&24&0&3&3&4&2\\
5&60&0&6&1&60&5\\
6&72&1&1&12&1&1\\
7&168&3&6&1&168&7\\
12&576&25&1&12&8&2\\
\bottomrule
\end{tabular}
\end{center}
For example, the holonomy cover of the tetrahedron at level three
is a torus tiled by eight triangles. At level twelve no holonomy
cover is needed, and all forty-eight vertices are simple zeros of
the differential. We will locate their twelve images on the torus.

\ivleaf
\section{Three double covers of one torus}\label{ivs:eight}

At levels six and twelve the period lattice is the same,
\[
           J=2(1+\zeta)\Lambda,\qquad E=\mathbb C/J .
\]
Theorem~\ref{ivt:period} identifies \(M_6\) with \(E\).
Development of a dart followed by reduction modulo \(J\) simply
forgets the level twelve marking down to level six. Indeed the
homomorphism to plane isometries modulo \(J\) factors through \(G_6\)
by the theorem, and both groups have order \(72\).
The twelve vertices of \(E\) are the classes of \(\Lambda/J\).
Separate them into the three colors
\[
 B_i=b_i+E[2],\qquad (b_0,b_1,b_2)=(0,-2,2)\pmod J,\qquad
 E[2]=(1+\zeta)\Lambda/J .
\]
These are the colors \(\lambda=0,1,2\) of
Proposition~\ref{ivp:torus}.

\begin{center}
\begin{tikzpicture}[x=1.19cm,y=1.19cm,line cap=round,every node/.style={font=\small}]
\begin{scope}[x={(1.19cm,0cm)},y={(.595cm,1.03057cm)}]
\clip (0,0)--(6,0)--(8,2)--(2,2)--cycle;
\fill[ivpale] (0,0)--(6,0)--(8,2)--(2,2)--cycle;
\foreach \x in {0,...,10}{
 \draw[ivblue!50,thin] (\x,0)--(\x,2) (\x,0)--({\x-2},2);}
\draw[ivblue!50,thin] (0,1)--(8,1);
\end{scope}
\begin{scope}[x={(1.19cm,0cm)},y={(.595cm,1.03057cm)}]
\draw[ivblue,line width=1pt] (0,0)--(6,0)--(8,2)--(2,2)--cycle;
\foreach \j in {0,1,2}{
 \foreach \i in {0,...,6}{
 \pgfmathtruncatemacro{\shadeid}{mod(\i,3)}
 \ifcase\shadeid
   \fill[ivblue] ({\i+\j},\j) circle(3pt);
 \or
   \node[fill=ivcoral,inner sep=2.65pt] at ({\i+\j},\j){};
 \or
   \begin{scope}[shift={({\i+\j},\j)}]
    \draw[fill=white,draw=ivgreen,line width=1.3pt] (0,0) circle(3.1pt);
   \end{scope}
 \fi
 }}
\node[below=4pt] at (0,0){\(0\)};
\node[below=4pt] at (6,0){\(6\)};
\node[above=4pt] at (2,2){\(2+2\zeta\)};
\node[above=4pt] at (8,2){\(8+2\zeta\)};
\end{scope}
\foreach \x/\lab/\colour in {3/0/ivblue,4/1/ivcoral,5/2/ivgreen}{
 \node[text=\colour,below=4pt] at (\x,0){\(B_{\lab}\)};}
\end{tikzpicture}
\end{center}
\ivcaption{One set of representatives for \(\Lambda/J\).
The horizontal period is \(6\) and the other period is \(2+2\zeta\).
The top and right edges repeat the bottom and left edges.
Each color occurs four times on the torus.}

A small positive circuit about any of these twelve points has
order two on the eight sheets above a nearby point. Which of the
eight sheets get interchanged? A circuit about a second point will
give exactly the same permutation if and only if the two points
have the same color.

\Needspace{6\baselineskip}
\begin{proposition}[The three inertia elements]\label{ivp:inertia}
The deck group of \(M_{12}\to E\) is a vector space of dimension
three over \(\ivF_2\). The three distinct permutations obtained
by going around the branch points form a basis, one for each \(B_i\).
Thus the cover is a fiber product of three double covers, each
branched at just the four points of its own color.
\end{proposition}

\ivleaf
\begin{proof}\label{ivp:inertia:proof}
Each element of the kernel of \(G_{12}\to G_6\) has a unique choice
of sign making it \(I+6A\) modulo twelve. Here \(A\) has entries in
\(\ivF_2\). The determinant condition says \(\operatorname{tr}A=0\),
and multiplication adds matrices. This gives three coordinates.
A circuit about zero has class \(r^6\), giving the first of
\[
  \begin{pmatrix}0&1\\0&0\end{pmatrix},\qquad
  \begin{pmatrix}0&0\\1&0\end{pmatrix},\qquad
  \begin{pmatrix}1&1\\1&1\end{pmatrix}.
\]
Conjugation acts through the reduction modulo two of the conjugating
matrix. The three displayed matrices are the nonzero square-zero
matrices, one for each possible kernel line in \(\ivF_2^2\).
They form a basis of the trace-zero space.

To locate the conjugates, a vertex represented by the dart \(g\)
has local circuit obtained by transporting the one at the identity.
On lifting, its effect at that dart is right multiplication by
\(g^{-1}r^6g\), using any lift of \(g\) to \(G_{12}\). Choices differ
by the abelian kernel, hence give the same answer. The kernel line
is \(g^{-1}\) applied to the line fixed by \(r\) modulo two.
The three-point action in the proof of Theorem~\ref{ivt:period}
identifies this line with zero in \(\Lambda/(1+\zeta)\Lambda\).
Thus the transported line is exactly the color of the initial
vertex of the developed dart.

Project the group onto each basis coordinate in turn. The quotient
by its kernel gives a double cover branched just at that color.
Over the complement of the branch set the simultaneous projections
are bijective on a fiber, since the three coordinates determine a
group element. Near a branch point only one factor ramifies, by
the local map \(z\mapsto z^2\). Thus the isomorphism extends over
the branch points.
\end{proof}

There is an ambiguity left. Four branch points on a torus do not
determine a double cover. The signs along the two periods can vary.
Here a rotation inherited from the triangles determines both signs.
It also explains the particular three square roots in
\citet[\S\S2.5 and 7.1]{ivChen}, whose equations we recover below.

\ivleaf
\section{The square roots and their signs}\label{ivs:roots}

Define an elliptic function on \(E\) by
\[
             F(z)=\sum_{\omega\in J}\frac{1}{(z-\omega)^3}.
\]
The sum converges absolutely and locally uniformly away from \(J\),
since the number of lattice points at distances between \(j\) and
\(j+1\) is \(O(j)\), by packing disjoint small disks. It is periodic
and odd by reindexing. There is one pole of order three modulo \(J\).
Oddness gives a zero at each of the three nonzero half-periods.
There are exactly three zeros with multiplicity, by integrating
\(F'/F\) round a translated period parallelogram avoiding its zeros
and poles. Opposite sides cancel. Thus the three zeros are simple.

\Needspace{6\baselineskip}
\begin{theorem}[The level twelve equations]\label{ivt:roots}
Over \(E\) the surface \(M_{12}\) is the smooth completion of
\begin{equation}\label{ive:sqrt}
           y_i^2=F(z-b_i)\qquad (i=0,1,2).
\end{equation}
The three signs are independent. Changing just the \(i\)-th sign
is the circuit about any point of \(B_i\).
\end{theorem}
\begin{proof}\label{ivt:roots:proof}
A square root branches at a zero or pole of odd order. In a local
coordinate \(u\), extract the square root of the nonvanishing
holomorphic factor and remove an even power of \(u\). The remaining
equation is \(v^2=u\) at each such point. Hence each equation
gives a connected double cover branched at \(B_i\).

The rotation \(R:z\mapsto\zeta^2z\) fixes the three \(b_i\) modulo
\(J\), since \(2(\zeta^2-1)\in J\). It preserves each equation by
reindexing the sum, using \((\zeta^2)^3=1\). It also preserves
each of the double covers of Proposition~\ref{ivp:inertia}.
Indeed right multiplication by \(r^{-2}\) lifts \(R\) on the dart
labels. It acts trivially by conjugation on the kernel since \(r^2\)
reduces to the identity modulo two.

Two \(R\)-invariant double covers branched at \(B_i\) have monodromy
characters on \(E\setminus B_i\) with values in \(\ivF_2\).
Their difference vanishes on all puncture circuits and so factors
through the fundamental group \(J\) of the filled torus. This
character is \(R\)-invariant. But \(\zeta^2-1\) acts invertibly
on \(J/2J\), since its determinant is three. The character is zero.
\ivleaf
Matching a point of one fiber and continuing along paths therefore
identifies the two covers off the branch points. The local square
coordinate extends this identification. The three separate
identifications give~\eqref{ive:sqrt} by the proposition.
\end{proof}

\paragraph{Comparison with the algebraic equations.}
The function \(F\) equals \(-\wp'_J/2\). For clarity, write
\[
 \wp_J(z)=z^{-2}+\sum_{0\ne\omega\in J}
              \big((z-\omega)^{-2}-\omega^{-2}\big).
\]
Its derivative is \(-2F\), by local uniform convergence. It is even
and periodic, since its change by a basis period is constant by
differentiation and vanishes at minus half that period. Rotation
by \(\zeta\) multiplies \(\wp_J\) by \(\zeta^{-2}\). In particular
the coefficient of \(z^2\) in its Laurent expansion vanishes, and
its constant term vanishes by construction. Thus
\(\wp_J=z^{-2}+O(z^4)\). The elliptic function
\(F^2-\wp_J^3\) has no pole, hence is constant. The constant is
nonzero by the simple zeros of \(F\).

Scaling \(\wp_J,F\) by nonzero constants gives coordinates
\(X,Y\) with \(Y^2=X^3+1\). The map to this cubic is an isomorphism.
Indeed \(\wp_J\) has degree two by its pole divisor, with fibers
\(\{z,-z\}\) counted with multiplicity. The odd function \(F\)
separates the two distinct members whenever they differ. The pole
maps to the point at infinity. See \citet[Theorem 10.4]{ivTeleman}.
The nonzero \(b_i\) are fixed by \(\zeta^2\), so their \(X\)-coordinate
vanishes. They are \((0,1)\) and \((0,-1)\).

In these coordinates the three radicands, up to constant factors and
order, are
\begin{equation}\label{ive:chen}
             Y,\qquad \frac{Y-3}{Y+1},\qquad \frac{Y+3}{Y-1}.
\end{equation}
For instance put \(b=(0,1)\). Both \(Y(z-b)\) and
\((Y+3)/(Y-1)\) have a single pole, of order three at \(b\),
and are invariant under \(\zeta^2\). Hence their Laurent expansions
have only a cubic principal part. They differ by a scaling and an
additive constant. At \(0,-b\) their respective value pairs are
\((-1,1)\) and \((1,-1)\), since \(3b=0\). Thus they are negatives
of one another. Replacing \(z\) by \(-z\) gives the other formula.
Constant factors have
square roots over \(\mathbb C\). These are Chen's three functions
in \S7.1, now indexed by the three colors of the tiling.

\ivleaf
\section{Pulling the equations up the tower}\label{ivs:tower}

In \ivtowerref\ the two triangulations \(K_0(m),K_1(m)\), for
\(m\ge1\) prime to six, have a common vertex set and different
edge sets. Give their triangles unit sides and transport orientation
from the first to the second by the isomorphism \(f\) there. Write
\(E_m=\mathbb C/mJ\) and use the natural projection \(E_m\to E\).
The following describes each surface separately, with the torus
map for the second transported by \(f\).

\Needspace{6\baselineskip}
\begin{corollary}[A constant degree over the period tori]\label{ivc:tower}
Both surfaces have period lattice \(mJ\). Each is the pullback
\[
\begin{array}{ccc}
 K_0(m) &\longrightarrow& M_{12}\\
 \downarrow &&\downarrow\\
 E_m &\longrightarrow& E
\end{array}
\]
up to isomorphism, with the top arrow of degree \(m^2\) and the
vertical arrows of degree eight. In particular~\eqref{ive:sqrt}
on \(E_m\), with the same functions of \(z\), gives equations
at every stage. There are \(4m^2\) branch points of each color.
\end{corollary}

\begin{proof}\label{ivc:tower:proof}
Write \(R\) for the action of \(U\) in \ivmodref. Use the homomorphism
\(h:\Pi\to\operatorname{Aut}^+(K_0(m))\) sending \(r\) to \(R^{-1}\) and \(x\) to the involution of that lemma reversing \(D=(s,xs)\).
To \(w\) assign the dart \(\theta h(w)^{-1}D\). Left multiplication by \(x\) reverses it.
At \(s\), \(R\) takes \(n_0\) to \(n_1\) counterclockwise in the orientation given by \((s,n_0,n_1)\).
Since \(\theta\) fixes \(D\) and reverses orientation, left multiplication by \(r\) now turns clockwise, as in the developed frame.
Regularity on darts gives precisely the kernel of \(h\) as the closed words.
By the level and affine conditions this kernel is \(\{w\in H_{12}:\eta(w)\in m\Lambda\}\).
In the basis \(1,\zeta-1\), multiplication by \(\zeta\) has columns
\((1,1)^t,(-1,0)^t\). Hence \(U\) acts by the fifth power of that
matrix, as required. All elements of \(H_{12}\) act by translations
even before reduction. In particular there is no issue with the
zero module at \(m=1\).

By Theorem~\ref{ivt:period} the translations of \(H_{12}\) fill
\(J\). Since \([\Lambda:J]=12\) is coprime to \(m\),
\[
                  J\cap m\Lambda=mJ.
\]
Indeed \(mu\in J\) implies \(u\in J\) by invertibility of \(m\)
on \(\Lambda/J\). This computes the periods.

\ivleaf
In the pullback a closed path on \(M_{12}\) lifts closed precisely
when its period belongs to \(mJ\). All of \(J/mJ\) occurs by the
period calculation, so the pullback is connected. Its closed words
are exactly the kernel just computed. Matching one dart identifies
all darts by continuation and hence all triangles. Since \(E_m\to E\)
is unramified the identification extends over every vertex. The
given simplicial isomorphism \(f\) acts on each face by an isometry,
so it gives the same description of the second surface.
\end{proof}

After identifying \(E_m\) with \(E\) by \(z\mapsto z/m\),
the lower arrow is multiplication by \(m\). There are \(12m^2\)
branch values with four simple ramification points over each.
Counting the ramification gives \(2g-2=48m^2\), recovering
\(g=24m^2+1\). Directly, a triangulation of the torus with the
branch values among its vertices lifts with eight copies of each
open cell except that four vertices are lost per branch value.

\paragraph{Why the coprimality matters.}
For any positive integer \(m\) we may still impose the condition
that the developed translation be zero modulo \(m\Lambda\).
This corresponds to pulling \(M_{12}\) back along
\[
     \mathbb C/m\Lambda\ \longrightarrow\ \mathbb C/\Lambda
\]
using its developed coordinate modulo \(\Lambda\). The fiber of the
torus covering is \(\Lambda/m\Lambda\), and the paths in \(M_{12}\)
act on it by the translations of \(J\). Thus there are
\[
  [\Lambda:J+m\Lambda]=3^{[\,3\mid m\,]}4^{[\,2\mid m\,]}
\]
components, each of degree \(m^2/[\Lambda:J+m\Lambda]\) over
\(M_{12}\). To see the count, \(\Lambda/J\) is the product of a
cyclic group of order three and two cyclic groups of order two.
Take its quotient by multiples of \(m\). Every component has periods
\(J\cap m\Lambda\). This is a different pullback from the one
over \(E\) unless the two period conditions agree. In particular
at \(m=2\) it gives four copies of \(M_{12}\), whereas multiplication
by two on \(E\) gives a connected fourfold cover.

\ivleaf
\section{Changing a collar}\label{ivs:collars}

The torus maps give a way to measure a local surgery. Grothendieck
asks about removing and inserting collars on different components
of a cut, and about replacing a collar of a single loop by a cylinder
\citep[cote~67, scans~3--4]{GrothCote67}. We treat collars with specified
analytic coordinates.

The choice of a map on each boundary matters here. In the
mixed operation (\emph{panachage}) one chooses a circle in
each annular neighborhood and identifies it with the original
rim. These identifications transport the old gluing relation
to the new circles. Shrinking on one component can thus
be combined with enlargement on another
\citep[notes~1--4]{IVNotesBers}. Compare the reading by Claude Opus~5.5 of the programme
in cote~67, pp.~1--6, and the two qualifications in
\citet[B1--B2]{IVK67Collars}. The computation below needs
neither a reconstruction of an analytic collar from a
rectifiable metric of length one nor a general welding
assertion for a rectifiable identification. For the latter
difficulty see \S\ref{sec:cs-working-toric-boundary}.

Give the cylinder
\[
 C(h)=\{z:0\le\operatorname{Im}z\le h\}/\ivZ,\qquad h>0,
\]
the coordinate \(z=x+\mathrm i y\), with \(x\) of period one.
Identify the top point of coordinate \(x\) in \(C(h_1)\) with the
bottom point of coordinate \(x-t\) in \(C(h_2)\). The coordinates
\(z\) in the first cylinder and \(z+t+\mathrm i h_1\) in the second
agree at the seam. Together they give a single cylinder of height
\(h_1+h_2\). The mark \(x=0\) on the last rim is displaced by \(t\)
modulo one from the initial mark. This proves addition of heights
and twists by iteration. The map \(z\mapsto\exp(2\pi\mathrm i z)\)
gives the annulus of radii \(\exp(-2\pi h)\) and \(1\).

More generally, cut out finitely many disjoint open annuli with
disjoint closed collars. Insert new cylinders with prescribed seam
coordinates as above on each side. The conformal surface is
independent of the order of the replacements. Indeed take the
disjoint sum of the common remainder and all new cylinders. Taking
the quotient by all the prescribed pairs gives the same topology
in any order, since openness is tested by inverse image in the sum.
The charts across one seam are untouched by every other identification.
Thus the identity of the quotient is conformal between the resulting
atlases. The same proof works with compatible analytic collar charts
which extend across the seams.

Closing one cylinder by identifying the top point \(x\) with the
bottom point \(x-t\) gives the marked torus
\[
              \mathbb C/(\ivZ+\tau\ivZ),\qquad \tau=t+\mathrm i h .
\]
An integral change of the lifted twist changes the second marked
period by that multiple of the first. Keeping the two ordered periods
marked makes \(\tau\) detectable. A conformal isomorphism lifts to a
holomorphic map of the planes. Its derivative is doubly periodic,
hence bounded and constant. The first marking forces derivative one,
and the second then forces equality of the two values of \(\tau\).

\paragraph{What remains of the twist in a long cylinder?}\phantomsection
\label{ivs:twist-limit}%
The translation \(t\) just used is prescribed. A hyperbolic
surface also supplies a twist measured by geodesic seams. How
does that measurement change if we keep the gluing maps fixed
and insert longer and longer cylinders?

Take a complete hyperbolic surface of finite area without boundary.
Cut along a fixed finite
family of disjoint parametrized real-analytic simple closed
curves, essential, nonperipheral and pairwise nonparallel.
At each cut use its parametrization on both rims to insert
a cylinder of circumference one. Let every height tend to
infinity, at possibly different rates. By
\citet[Proposition~1.1 and Theorem~1.2]{IVFortierTwist},
the geodesic representatives of the cuts shrink to length
zero and the limiting surfaces have a pair of cusps in
place of each cut. The marked Fenchel--Nielsen twists
measured in turns have finite limits. Fortier Bourque credits Chris Judge with the earlier
unpublished case of Strebel rays, and Jeremy Kahn with the
question and an outline of the proof. The unpunctured flat
torus above is outside these hypotheses.

Choose a pants decomposition containing the cuts. At a given
cuff there are two opposite seam feet on each side. If we
allow either one, the signed distance from the minus side to
the plus side in turns gives a class in
\(\mathbb R/(\tfrac12\mathbb Z)\). On the limiting surface,
follow the corresponding seams out along the two half-infinite
cylinders in the original parametrizations. Write \(u^-,u^+\)
for their limiting angular positions around the circle.
The limiting class is
\[
                  u^+-u^-\pmod{\tfrac12\mathbb Z}.
\]
Here is the comparison behind this formula
\citep[\S\S2--3, Theorems~3.2 and 6.1, and \S7]{IVFortierTwist}.
Pass to the annular cover of the cuff, scaled to circumference
one. There the geodesic seams meet the core orthogonally and
run at constant angular coordinate. Thus we can measure the
angle between them much farther out. After a translation and
with the positive generator fixed, the conformal embedding of
the grafted cylinder in this cover is within \(\epsilon\) of
the identity outside two end strips of fixed width, once the
cylinder is long enough. The strips can also be taken wide
enough that each limiting seam beyond its strip has angular
error below \(\epsilon\). At the inner edges of the strips
the seam crossings converge by geometric convergence on
compact sets. In the difference of the two angles the
coordinate comparison, the pair of crossings and the pair of tails
contribute errors of at most \(2\epsilon\) each. This gives
\(6\epsilon\) in all.

A continuous real lift now converges as well. Choose a small
evenly covered arc around the limit. The parameters for which
every height exceeds a sufficiently large bound form a connected
set mapping into that arc. The lift stays in a single sheet
over it. This last step uses the fixed parametrizations and
continuity of the marked family. Arbitrarily varying the rim
translations is a different problem.

For the comparison with the tensor in
\eqref{eq:cs-working-cap-main-map}, let \(\ell\) be the
geodesic length and \(\tau\) the arclength twist, with
consistent directions. Then \(\tau/\ell\) measures turns.
With a change of angular origins by a total phase
\(\theta_0\) the unit factor becomes
\[
        e^{\mathrm i\theta_0}
        \exp(2\pi\mathrm i\,\tau/\ell).
\]
A half-turn changes the sign of the second factor. The
half-twist class determines its square, while the lift fixes
the sign. If the origins vary with length, convergence of
the phase also requires control of \(e^{\mathrm i\theta_0}\).
Even a chosen phase and a product of radii need not recover
the two cap germs. Lemma~\ref{lem:cs-working-toric-different-surfaces} gives a pair of examples.
For the distinction between changing a cutoff and changing the germs, see
Proposition~\ref{prop:cs-working-cutoff-independence} and Theorem~\ref{thm:cs-working-toric-cubic}.

\ivleaf
\section{A seam upstairs}\label{ivs:seam}

On \(E\) draw a horizontal circle at height \(\sqrt3/4\) in the
coordinates of the twelve-point diagram. It avoids every vertex
since vertex heights are multiples of \(\sqrt3/2\) and the vertical
period is \(\sqrt3\). A narrow collar of the circle therefore
lifts without branching to \(M_{12}\). How many cylinders occur
above it?

There is an elementary answer which avoids integrating an elliptic
function. The deck group of the eight sheets is an elementary
abelian group of exponent two, so the answer is eight or four.
Determine the actual permutation by following a line of triangles.
Use the dart \(0\to1\) and the face on its upper side. After a
horizontal unit of travel this face and the distinguished dart have
both translated by \(1\). The next paragraph computes a word
realizing this translation \emph{within the strip}, since a path
with the same displacement on the torus could wind round a vertex.

The intervening edge is \(1\to\zeta\) and the next edge is
\(1\to1+\zeta\). At the common vertex \(1\), turn clockwise from
\(1\to0\) by three successive sixth turns. The directions are
\(\zeta-1,\zeta,1\). The small path through the upper half of the
star passes the same sectors as the horizontal segment between the
two face interiors. In dart moves the first reversal and those
three turns give \(r^3x\). Repeating six times gives the circuit
in the torus. With the matrices of Section~\ref{ivs:modular},
\[
    r^3x=\begin{pmatrix}3&1\\-1&0\end{pmatrix},
    \qquad (r^3x)^6=
          \begin{pmatrix}377&144\\-144&-55\end{pmatrix}.
\]
Thus modulo twelve the result is \(5I\), a nonidentity element
of order two modulo simultaneous sign. It acts freely on the eight
sheets. The answer is four cylinders, each of circumference twelve.

If a collar of height \(h\) in the torus is replaced by one of
height \(h'\) with its marks fixed, the same change can be made
in the four lifted collars. Use their degree-two circle maps on
both rims. The projections extend by the local translation in the
cylinder coordinates. Away from the collars all twelve branch
values and all forty-eight ramification points retain their local
charts. We can therefore change the periods downstairs while
keeping the three permutations around the branch colors upstairs.
The calculation began with the order of three roads at a vertex.
Here the same kind of order determines how many cylinders a
conformal surgery must replace.

\ivleaf
\section{How far does a horizontal line travel?}\label{ivs:petrie}

The number twelve in the last calculation has two sources, the
level of the map and the distance travelled before the frame comes
back. At other levels those numbers may be very different.

Let \(f_0=0,f_1=1,f_{j+2}=f_{j+1}+f_j\), and let \(\sigma_n\)
be the least positive \(j\) with
\[
              f_j\equiv0,\qquad f_{j-1}\equiv\pm1\pmod n .
\]
This is the Fibonacci semiperiod of
\citet[Definition 4.2, Theorems 6.1 and 8.1]{ivPetrie}. They identify
it with the length of a Petrie polygon of the Farey map, a zigzag
edge path turning alternately left and right. We measure the flat
cylinders between the rows of vertices.

\Needspace{6\baselineskip}
\begin{proposition}[Cylinders in an edge direction]\label{ivp:horizontal}
On \(\widehat M_n\) mark every vertex, including regular ones.
In a fixed edge direction the open cylinders bounded by rows of
marked points have circumference \(k=\sigma_n/2\), height
\(\sqrt3/2\), and number \(N_n/(s k)\), where \(s=\gcd(n,6)\).
On either of the two triangulations in Corollary~\ref{ivc:tower}
the corresponding numbers are \(12m,\sqrt3/2,8m\).
\end{proposition}

\begin{proof}\label{ivp:horizontal:proof}
Develop a horizontal strip between consecutive lattice rows. Paths
from a face to its translate one step along this strip have the
word \(r^3x\) computed in Section~\ref{ivs:seam}. Start at any
translated dart, using coordinates of that strip. Returning to the
same marked position and direction requires an integral displacement
since the tiling consists of unit triangles with vertices in
\(\Lambda\). One step has trivial rotational part. Thus the first
return is the order of the matrix \(B=r^3x\) in \(G_n\), also on
the holonomy cover. A smaller return cannot occur in the interior
of a triangle since a direct isometry fixing a point and a direction
fixes its whole frame.

Put \(P=\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)\).
The matrices \(B\) and \(P^2\) are integrally conjugate. Each has
trace three and determinant one, and for either matrix \(A\)
the pair \(e_1,Ae_1\) is a lattice basis, where \(e_1=(1,0)^t\).
In that basis \(A\) has columns \((0,1)^t,(-1,3)^t\).

\ivleaf
Induction gives
\[
             P^j=\begin{pmatrix}f_{j-1}&f_j\\f_j&f_{j+1}\end{pmatrix}.
\]
Thus \(\sigma_n\) is the first power giving simultaneous sign.
It is even by taking determinants since \(n\ge3\), so the order
of \(B\) is \(\sigma_n/2\). The horizontal rows in the developed
plane bound strips of height \(\sqrt3/2\). They project to the
horizontal chains of marked edges, and each open strip closes by
the translation just computed. Indeed two lifts of the same
interior frame differ by a translation, which within one such
strip must be horizontal since its vertical component is an integral
multiple of the strip height. The area in units of a lattice
parallelogram is \(N_n/s\), giving the count. Rotating the initial
dart gives the other edge directions.

At level twelve \(B^6=5I\) modulo twelve, while any return must
already be a period of \(E\). Its least horizontal period is six,
so the circumference is twelve. In the tower a return additionally
requires that the displacement be in \(m\Lambda\). Since \(m\)
is prime to six the first common return is \(12m\). The area is
multiplied by \(m^2\), giving \(8m\) cylinders.
\end{proof}\par\noindent\begin{minipage}{\linewidth}
\begin{center}
\begin{tikzpicture}[x=3.0cm,y=3.0cm,line join=round,line cap=round,every node/.style={font=\small}]
\draw[draw=ivblue,fill=ivpale] (0,0)--(3,0)--(3.5,.8660254)--(.5,.8660254)--cycle;
\foreach \x in {0,1,2}{
 \draw[ivblue] (\x,0)--({\x+.5},.8660254)--({\x+1},0);}
\draw[ivcoral,very thick,->] (.52,.40)--(1.52,.40);
\draw[ivgreen,densely dotted,very thick] (.52,.40)--(.78349,.125) arc[start angle=150,end angle=30,radius=.25] --(1.52,.4);
\foreach \x in {0,1,2,3}{
 \fill[ivblue] (\x,0) circle(1.75pt) ({\x+.5},.8660254) circle(1.75pt);
 \node[below] at (\x,0){\(\x\)};}
\node[above] at (.5,.8660254){\(\zeta\)};
\foreach \x in {1,2,3}{\node[above] at ({\x+.5},.8660254){\(\x+\zeta\)};}
\draw[<->,ivcoral] (2.26,.025)--(2.26,.841);
\node[fill=ivpale,inner sep=1pt] at (2.26,.433){\(\sqrt3/2\)};
\end{tikzpicture}
\end{center}
\ivcaption{Consecutive vertices in each row are one unit apart.
The dotted path through the half-star at \(1\) and the straight
path cross the same two sloping edges. One unit of flow accounts
for two steps of the boundary zigzag.}\end{minipage}\par

For \(n=7\) the semiperiod is eight since the first positive
Fibonacci index with \(f_j\equiv0\bmod7\) is eight and
\(f_7=13\equiv-1\). There are \(168/4=42\) marked cylinders of
circumference four. In contrast the valence at a vertex of the
holonomy cover is \(42\). The length of a straight journey is a
property of the order of the turns throughout the map.

\ivleaf
\section{Random detours on the eight sheets}\label{ivs:detours}

A traveller on \(M_{12}\) projects to a base point of \(E\) away
from the twelve vertices. Choose five loops based there, each of which
changes the sheet. Independently at each stage, take the indicated loop
with probability \(1/4\) and otherwise stay put. Five circuits around
the same branch point would reach only two sheets.
Require that all eight sheets be reachable. How large can
the probability of the most likely final sheet be?

The three colors give three independent sign changes. Thus a loop
is recorded by a vector of \(V=\ivF_2^3\). A sum of basis vectors
is realized by composing the corresponding circuits. We require
each individual detour to have nonzero effect. The accessibility
condition says exactly that the vectors span \(V\). For the five
loops the sharp answer will be \(81/256\), achieved by going three
times around one color in three independent trials, once around
each other color in the remaining trials.

The question of comparing all the largest-value sums comes from
Grothendieck's work on convolution \citep[cote~68, scans~19--21]{GrothCote68}.
For two probability lists \(\mu,\nu\) of the same length, write
\(\mu\preceq\nu\) if for every \(k\) the sum of the \(k\) largest
entries of \(\mu\) is at most that for \(\nu\). In the language of
convolution, a random detour gives the factor
\((1-p)\delta_0+p\delta_v\), with \(\delta_v\) unit mass at \(v\).
The law of the endpoint is the convolution of the factors, up to
translation.

Binary compression in \ivconvref\ follows
\citet[Theorem 1.3 and \S3]{ConvHRY2026}. It rearranges mass in the
two-point fibers of a projection. For unrestricted concentration
one may put every two-point factor on the same pair. Under the
spanning condition we must preserve a direction every time we
project. This gives a different extremal list.

\paragraph{A convention about bias.}
Changing the probability \(p_i\) to \(1-p_i\) translates the endpoint
by the corresponding vector. It leaves all the sorted sums unchanged.
Thus we may always suppose \(p_i\le1/2\). The bias of a trial is
\(b_i=|1-2p_i|\). The bias of the parity of independent trials is
the product of their biases, because the expectation of the sign
of their parity is the product of the sign expectations.

\ivleaf
\Needspace{6\baselineskip}
\begin{theorem}[Concentration with a spanning condition]\label{ivt:bias}
Let \(v_1,\ldots,v_m\) be nonzero vectors spanning \(\ivF_2^r\),
\(m\ge r\ge1\). Let \(X_i\) be independent bits with probabilities
\(p_i\) of one. Sort the biases in decreasing order
\(b_1\ge\cdots\ge b_m\), renumbering the trials with them. The law
of \(\sum_i X_i v_i\) is majorized by the law of \(r\) independent
bits of biases
\[
                   b_1,\ldots,b_{r-1},\quad
                   B=\prod_{i=r}^m b_i .
\]
This bound is attained for every partial sum at once by assigning
the first \(r-1\) trials to separate basis vectors and all the rest
to the last basis vector. In particular the largest mass is at most
\[
             2^{-r}(1+B)\prod_{i=1}^{r-1}(1+b_i).
\]
If all \(0<b_i<1\), equality for this single mass already forces
the indicated form, up to choosing a basis and resolving ties.
\end{theorem}

\begin{proof}\label{ivt:bias:proof}
Choose one direction \(v\) present in the list and decompose the
space as \(W\oplus\langle v\rangle\). Keep every occurrence of \(v\).
Project all other vectors to \(W\). None becomes zero, and their
projections span \(W\). Let \(b\) be the product of the biases in
direction \(v\). Before adding the trials in that direction, write
\(a,c\) for the masses from the other trials at \(w,w+v\).
After adding them the old and projected lists on this pair are
\[
 \begin{array}{ll}
 \text{old}&
 \displaystyle\frac{a+c+b(a-c)}2,\quad\frac{a+c-b(a-c)}2,\\[4pt]
 \text{projected}&
 \displaystyle\frac{(a+c)(1+b)}2,\quad\frac{(a+c)(1-b)}2 .
 \end{array}
\]
Their sums agree and the projected maximum is at least the old
one. Hence for any selection of \(k\) entries, selecting the same
number in each pair from its larger entries in the projected list
does at least as well. This proves majorization. Repeat inside \(W\).
The argument persists after adjoining independent coordinates,
since that merely concatenates equally scaled copies of the two
lists for each value of the independent coordinates. We arrive
at \(r\) independent directions, each used at least once.

\ivleaf
It remains to distribute the biases among these directions.
For two independent bits with biases \(u\ge v\) the largest entry,
sum of the two largest, and smallest entry are respectively
\[
     \frac{(1+u)(1+v)}4,\qquad
     \frac{1+u}2,\qquad \frac{(1-u)(1-v)}4.
\]
At fixed product \(uv\), increasing the larger bias increases
\(u+v\) weakly. For \(u'\ge u>0\) the difference is
\((u'-u)(1-v/u')\), and the zero case is immediate.
Thus this change majorizes the old pair of bits. If the larger
bias strictly increases, the largest mass strictly increases.

When two directions each contain several trials, take the direction
with larger product bias. Leave just one of its factors there and move
the rest to the other direction. The larger of the two new products
is at least the old maximum. Repeat until at most one direction
has multiple factors. If a singleton bias is smaller than a factor
in that multiple group, exchange them. The incoming singleton is at
least the old product of the group, so the same comparison applies.
This yields the asserted list. With all biases strictly between
zero and one, each consolidation of two multiple groups and each
exchange of unequal factors strictly improves the peak.

We must also check strictness in the projection step. If the distinct
directions were dependent, choose \(v\) in a minimal dependence among
them. The remaining directions still span the whole space. Since
both outcomes of every trial have positive probability, \(a,c>0\)
in every pair. Since \(b>0\), every old pair maximum is strictly
smaller than the corresponding projected maximum. In particular
the largest old mass strictly increases. The only possible equality
case now has independent distinct directions and the optimal
factor grouping already described.
\end{proof}

This argument applies to unequal probabilities and to any number
of sign coordinates. For the cover of \(E_m\) one may still choose
a branch value of each color. The same three involutions occur in
a fiber, so the bound is unchanged at every stage of the tower.

\ivleaf
\paragraph{Five detours.}
Use the three sign coordinates \(a,b,c\). Compare the two itineraries
\[
  (a,b,c,a+b,b+c),\qquad (a,b,c,a,a).
\]
For \(p=1/4\), multiply each probability by \(4^5\).
To compute the entries start with one counter at zero. At each
step of vector \(v\), replace the array \(A\) simultaneously by
\(A'(x)=3A(x)+A(x+v)\). Sorting the results gives the following
exact lists.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Position &1&2&3&4&5&6&7&8\\
\midrule
First &264&136&120&120&120&120&72&72\\
Second &324&252&108&108&84&84&36&28\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}
\begin{tikzpicture}[x=1.19cm,y=.0042cm,every node/.style={font=\small},line join=round]
\foreach \y/\tick in {0/0,256/{1/4},512/{1/2},768/{3/4},1024/1}{
 \draw[ivblue!21] (0,\y)--(8,\y);
 \node[left=3pt] at (0,\y){\(\tick\)};}
\draw[ivblue] (0,1024)--(0,0)--(8,0);
\foreach \x in {0,...,8}\node[below=2pt] at (\x,0){\(\x\)};
\node[right] at (8.18,0){\(k\)};
\draw[ivcoral,thick] plot coordinates {(0,0)(1,264)(2,400)(3,520)(4,640)(5,760)(6,880)(7,952)(8,1024)};
\draw[ivblue,thick] plot coordinates {(0,0)(1,324)(2,576)(3,684)(4,792)(5,876)(6,960)(7,996)(8,1024)};
\foreach \x/\topval/\baseval in {0/0/0,1/324/264,2/576/400,3/684/520,4/792/640,5/876/760,6/960/880,7/996/952,8/1024/1024}{
 \fill[ivcoral] (\x,\baseval) circle(1.95pt);
 \node[fill=ivblue,inner sep=1.72pt] at (\x,\topval){};}
\node[fill=white,text=ivblue] at (1.84,805){Second};
\node[fill=white,text=ivcoral] at (5.24,486){First};
\draw[ivblue] (2.1,748)--(2.42,626);
\draw[ivcoral] (5.2,544)--(4.7,718);
\end{tikzpicture}
\end{center}
\ivcaption{The height at integer \(k\) is the largest probability
of landing in any \(k\) sheets. The segments join successive sums
as a guide to the eye. Both lists reach probability one at eight.
The upper list gives the sharp bound for every \(k\).}

The peak of the second list is \(324/1024=81/256\). In it the
parity of the three trials of color \(a\) has bias \(1/8\), while
the other two biases remain \(1/2\). Its peak is therefore also
\((9/16)(3/4)^2\). For two permitted final sheets the corresponding
answer is \(576/1024=9/16\). We can realize this choice by prescribing
the two single-trial signs and leaving the other sign free.

The three branch colors give the square roots defining the surface.
To attain the peak while reaching every sheet, use three independent
sign changes, one three times and the other two once each.

\ivleaf
\section{Remembering incidence and forgetting the centers}
\label{ivs:polarity}

A contour in \S\ref{tri:sec-contour} remembers how to walk around
a neighborhood. Now erase the walk as well as the name of the
center. What remains of a simple graph is a set \(S\) of points,
a set \(S^\vee\) of distinct open neighborhoods, and the incidence
\(x\,R\,E\) meaning \(x\in E\). To recover the graph we have to say
which neighborhood belongs to each point.

Grothendieck calls the assignment a \emph{gauge}
\citep[cote~79, scans~199--204, (13)--(31)]{GrothCote79}.
In (24) he excludes loops, while (25) displays only the symmetry
condition. We keep the two tests separate. Given any relation
\(R\subseteq S\times S^\vee\), a gauge here is a bijection
\(f:S\to S^\vee\) making
\[
                A_f(x,y)\ \Longleftrightarrow\ x\,R\,f(y)
\]
symmetric. It is \emph{loopless} if \(x\,R\,f(x)\) never holds.
Write \(G_f\) for the graph so obtained.

\paragraph{Recovering both sets.}
If the columns of \(R\) are distinct, the neighbors of \(y\)
recover the column \(f(y)\). The rows are then distinct too,
by symmetry. A graph isomorphism \(P:G_f\to G_{f'}\) lifts
uniquely to isomorphisms of the two sets preserving incidence
and the assignments. Its second component must be
\(Q=f'P f^{-1}\), which works since
\[
          x\,R\,f(y)\quad\Longleftrightarrow\quad
                    Px\,R'\,Q f(y).
\]
Conversely such a pair induces \(P\) on the graphs. This gives
the equivalence of groupoids on scan~201 for simple graphs with
distinct neighborhoods. Exchanging the two sets, transposing
\(R\) and replacing \(f\) by \(f^{-1}\) takes the graph to one
canonically isomorphic to it by \(f\). The identity \(Q f=f'P\)
gives naturality. This duality uses no embedding or faces.

When several centers have the same neighborhood, retaining one
column for each distinct neighborhood gives a surjection in
place of \(f\). Its fibers are exactly those sets of indistinguishable
centers. The recovery formula still works. Alternatively retain a
separate column for each center, allowing repeated columns, and
keep the bijection. The isomorphism calculation for a specified
bijection works without any separation hypothesis.

\begin{proposition}[Gauges and polarities]\label{ivp:polarity}
In the bipartite graph \(K\) of \(R\), loopless gauges correspond
to involutory automorphisms exchanging the two parts and taking
each vertex to a nonneighbor. The recovered graph is the quotient
by this involution. If \(K\) is connected, the isomorphism classes
of these graphs correspond to the conjugacy classes of such
involutions in \(\operatorname{Aut}(K)\).
\end{proposition}
\sourcecredit{These are the polarities of
\citet[Propositions~2--3, p.~2]{IVImrichPisanski}. Their Proposition~4, p.~3,
gives the case of a switch by a graph involution, as in
Example~\ref{tri:ex-hex-switch}. For two conjugate polarities
that give distinct projective constructions see
\S\ref{pent:draw}.}

\begin{proof}\label{ivp:polarity:proof}
Pair the left point \(x\) with the right point \(f(x)\).
The involution interchanging the members of each pair carries the
edge \(x,f(y)\) to the edge \(y,f(x)\) exactly by symmetry.
Edges inside a pair would be loops downstairs. Conversely such
an involution specifies exactly this bijection by restriction.
The orbit of \(x\) is adjacent to the orbit of \(y\) precisely
when \(A_f(x,y)\) holds. In these coordinates \(K\) is the
bipartite double cover of \(G_f\).

A part-preserving conjugacy is exactly an incidence isomorphism
\((P,Q)\) with \(Qf=f'P\), so the calculation above applies.
Connectedness makes the bipartition unique up to exchange. If
a conjugacy exchanges the parts, postcompose it with the target
involution to preserve them.
\end{proof}

\paragraph{The inverse in the change of endpoint.}
With \(f=f_0\lambda\) and
\(\lambda^\vee=f_0\lambda f_0^{-1}\), the convention of
\S\ref{tri:sec-recover} gives, for \(A=A_{f_0}\),
\begin{equation}\label{ive:inverse-gauge}
            A_f(x,y)=A(x,\lambda y)=A_{\lambda^{-1}}(x,y).
\end{equation}
Symmetry says \(A(x,\lambda y)=A(\lambda x,y)\), equivalently
\[
         A(x,y)=A(\lambda^{-1}x,\lambda y).
\]
This says exactly that \((\lambda^{-1},\lambda^\vee)\) preserves
\(R\). Even implication from left to right suffices, by applying
it to the pair \((\lambda y,\lambda^{-1}x)\) and using symmetry
of \(A\). The diagonal requires the additional test
\(\neg A(x,\lambda x)\). Neither test imposes the isomorphism
\(G_f\simeq G_{f_0}\).

\paragraph{An alternating form gives the first gauge.}
Over a nonzero commutative ring take a free module \(M\) of
rank two and its dual. Use primitive vectors on each side up
to sign, where primitive means the coordinates generate the unit
ideal. Equivalently a primitive vector extends to a basis, since
a relation \(ax+by=1\) supplies the second column \((-b,a)^t\)
for \((x,y)^t\). The incidence condition is evaluation in \(\{1,-1\}\).
A perfect alternating form \(\beta\) gives
\(f_0(y)=\beta(-,y)\), a bijection because the corresponding
module isomorphism preserves primitivity. Changing the sign of
either representative leaves incidence unchanged.
Alternation gives symmetry after passage to signs and excludes
loops since \(0\ne1\). This is a construction. The canceled lines
at the foot of scan~204 supply no converse. Even over a field
one has to allow bijections whose linearity is unknown.

\paragraph{A composition test.}\phantomsection\label{ivs:product-gauge}
For distinct rows and distinct columns, an incidence automorphism
\((P,Q)\) is determined by either permutation. In fact the possible
\(P\)'s are precisely the permutations preserving the family of
column sets, with \(Q\) induced on that family. The same holds
with the roles reversed. Replacing the second permutation in
every pair by its inverse, as in (64) of scan~209, reverses
multiplication on that side. The resulting pairs form a group
under componentwise multiplication exactly when the original
group is abelian.

In graph coordinates, suppose \(\lambda,\mu\) satisfy
\(\mathrm{(H1)}\) of \S\ref{tri:sec-recover}. The pairs
\((\lambda,\lambda^{-1})\) and \((\mu,\mu^{-1})\) preserve the
adjacency matrix. Their product has second component
\(\lambda^{-1}\mu^{-1}\), whereas the test for \(\lambda\mu\)
asks for \(\mu^{-1}\lambda^{-1}\). With distinct neighborhoods
we have uniqueness, so the test holds exactly when they commute.
On an empty graph on three vertices even noncommuting transpositions
and their product pass the test. This explains the separation
hypothesis in (23) on scan~226. See also the two-fold
automorphisms of \citet[\S1, pp.~165--167]{ivLMS}.
\ivleaf
\section{Equal neighborhoods for a fixed determinant}
\label{ivs:ring-stars}

Fix a basis \(e\) of the determinant line \(\bigwedge^2 M\)
over a nonzero commutative ring \(R\). Write
\[
             x\wedge y=[x,y]e,\qquad
             \Phi_e(y)(x)=[x,y].
\]
The graph on signed primitive vectors for this gauge has edges
\([x,y]=\pm1\). These are the Platonic graphs of
\citet[\S1.3, p.~5]{ivNica} when \(R\) is finite. We keep the
generator fixed. Allowing the determinant to be \emph{any} unit
would keep a different set of edges in general.

There are two scalar conventions on cote~79, scans~205--207
\citep{GrothCote79}. Replacing \(e\) by \(ae\) multiplies the
coefficient of \(x\wedge y\) by \(a^{-1}\), so
\(\Phi_{ae}=a^{-1}\Phi_e\). Indexing by a generator of the
\emph{dual} line instead gives direct multiplication. Units modulo
sign act freely on signed primitive vectors, since a primitive
vector can be completed to a basis. Acting by \(a\) on the left
and \(a^{-1}\) on the right preserves incidence.

\begin{proposition}[The exceptional pair]\label{ivp:ring-stars}
Write \(\dot x\) for the class of \(x\) modulo sign. Choose \(y\)
with \([x,y]=1\). The open neighborhood of \(\dot x\) determines
\(\dot x\) unless
\begin{equation}\label{ive:exceptional-ring}
                       2R=\{0,2\},\qquad 2\ne0 .
\end{equation}
In this case exactly one other vertex gives that neighborhood,
namely \((x+2y)^{\boldsymbol\cdot}\). In any fixed basis the
permutation exchanging the pairs is induced by
\[
                 D=\begin{pmatrix}1&2\\2&-1\end{pmatrix},
                   \qquad D^2=I,\qquad\det D=-1 .
\]
Among \(\mathbb Z/n\) with \(n\ge2\) the exception occurs exactly
at \(n=4\).
\end{proposition}
\sourcecredit{See \citet[cote~79, scans~205--206 and~277--281]{GrothCote79}
and \citep[Theorem~59.1, pp.~297--298, and the statement on
p.~298 immediately following it]{Hua2026}. The argument there works
over an arbitrary commutative ring. The comparison here uses
only neighbors for the one chosen generator.}

\begin{proof}\label{ivp:ring-stars:proof}
Write \(x'=a x+b y\). All the neighbors of \(\dot x\) are
represented by \(y+t x\), \(t\in R\), so equality of neighborhoods
requires \(a-bt=\pm1\) for every \(t\). At \(t=0\) choose the
sign to make \(a=1\). At \(t=1\) we get \(b=0\) or \(2\). The only
new possibility is \(b=2\ne0\) and it requires exactly
\eqref{ive:exceptional-ring}. This condition implies \(4=0\),
since \(4=2\) would give \(2=0\). Conversely \(x'=x+2y\)
has all the old neighbors. Since \([x',y]=1\) and \(x'+2y=x\),
the reverse inclusion follows by the same calculation, even
for an infinite ring.

To check the fixed matrix, reduction modulo the annihilator of
\(2\) gives \(\mathbb F_2\), since the quotient has just two
elements. The matrix \(D\) is \(I+2J\) with
\(J=\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)\).
Over \(\mathbb F_2\) the reduction of \(J\) cycles the three
nonzero vectors. Thus \(Jx\) reduces to \(y\) or \(y+x\) in
the reduced basis \(x,y\). Consequently \(Dx=x+2y\) or
\(Dx=3x+2y=-(x+2y)\). The two matrix identities follow from
\(4=0\), which also leaves just \(n=4\) for the stated exception.
\end{proof}

\ivleaf
\subsection{The extra permutation in the commutant}
\label{ivs:antipodism}

The same exceptional ring condition appears when one asks which
permutations of signed vectors commute with \(\operatorname{SL}_2(R)\).
The answer of \citep[Theorem~59.1, pp.~297--298]{Hua2026} is
\(R^\times/\{\pm1\}\), with an extra direct factor of order two
in case \eqref{ive:exceptional-ring}. The generator of the extra
factor is the permutation of Proposition~\ref{ivp:ring-stars}.
Here is how the extra image arises.

A commuting map is determined by the image of \(\dot e_1\) since
any primitive vector starts a determinant-one basis. Let \((a,b)^t\)
represent that image. The upper unipotents require
\[
                 (a+tb,b)=\pm(a,b)\qquad(t\in R).
\]
Either \(b=0\) or, by taking \(t=1\), we have \(b=-2a\ne0\)
and \(2b=0\). In both cases \(a\) is a unit by primitivity.
In the second case the first coordinate now requires
\(1-2t=\pm1\) for every \(t\), exactly the exceptional condition.
The extra image is therefore represented by \(a(e_1+2e_2)\).
Conversely the exchange of the two centers commutes with every
determinant-one matrix by the uniqueness of the other center.
It also commutes with each scalar \(c\), since a partner for \(cx\)
is \(c^{-1}y\) and \(2c=2c^{-1}=2\). Its image of \(\dot e_1\)
is outside the scalar orbit. This proves the direct product.

In fact this calculation classifies all equivariant self-maps.
Each candidate is already invertible. On actual vectors the
unipotent equation holds without the sign, forcing \(b=0\),
so only multiplication by a unit remains. The answers are
unchanged for the determinant-\(\pm1\) group and for the full
linear group. Indeed the exceptional exchange is independent of
the determinant generator. Replacing \(y\) by \(uy+tx\) with
\(u\) a unit changes \(x+2y\) at most by sign, since
\(2u=2\), \(2t\in\{0,2\}\) and \(4=0\).
This gives the same permutation after any linear change of basis.
See \citet[cote~79, scans~52, 54, 61 and 93--96]{GrothCote79}
and the recovery of the family in
\S\ref{bt:sec-det-orientations}.

\paragraph{Why the exceptional class is intrinsic.}
The calculation on scans~279--280
\citep{GrothCote79} identifies the matrix class without choosing
a preferred basis. In the exceptional case write \(V=M/\operatorname{Ann}(2)M\).
The kernel of reduction modulo \(2R\) on invertible matrices
consists of \(I+2X\). These multiply by addition of the reductions
of \(X\) in \(\operatorname{End}_{\mathbb F_2}(V)\), because
\(4=0\) and precisely the entries in \(\operatorname{Ann}(2)\)
disappear. The scalar \(-I\) corresponds to the identity endomorphism.

For each nonzero \(v\in V\) there is one rank-one endomorphism
\(N_v\) with image and kernel \(\langle v\rangle\). In coordinates
it is \(w\mapsto\det(v,w)v\). The three \(N_v\) are independent
and sum to \(I\), by taking \(v=e_1,e_2,e_1+e_2\). Their combinations
with coefficient sum zero form a plane \(W\) isomorphic to \(V\)
under \(N_v\mapsto v\) extended linearly and restricted to \(W\).
Conjugation permutes the \(N_v\) as it permutes the \(v\).

The two three-cycles of the nonzero vectors are \(J,J^2\) in the
coordinates of Proposition~\ref{ivp:ring-stars}. They span another
invariant plane. Both have trace one and sum to \(I\), which is
outside the traceless plane \(W\). Thus the planes are complementary.
Quotienting by \(\mathbb F_2 I\) leaves \(V\) and a trivial line,
the latter represented equally by the two cyclic orders.
Its nonzero element lifts to \(I+2J=D\) modulo sign.

\begin{example}[An exceptional ring with eight elements]
\label{ivx:eight-ring}
The condition on \(2R\) does not give the pullback description
suggested in the margin of \citet[cote~79, scan~96]{GrothCote79}.
The ChatGPT Pro analysis of that margin gives
\[
                  R=(\mathbb Z/4)[t]/(2t,t^2-2).
\]
Before killing \(2t\), the monic relation gives a free module
with basis \(1,t\). Multiplying \(2t\) by \(t\) gives zero,
so after the quotient there are exactly eight elements
\(a+bt\), with \(a\) modulo four and \(b\) modulo two.
Here \(2R=\{0,2\}\) and \(R/(2)=\mathbb F_2[t]/(t^2)\).
The unique nonzero nilpotent in this last ring has two lifts
\(t,t+2\), both with square \(2\). In the proposed pullback
\[
      (\mathbb Z/4)\times_{\mathbb F_2}\mathbb F_2[t]/(t^2)
\]
the two lifts \((0,t),(2,t)\) both square to zero. An isomorphism
would induce one modulo \(2\) and preserve this lifting property.
\end{example}

\paragraph{Which linear changes fix the gauge?}\phantomsection\label{ivs:linear-gauge}
If \(u\in\operatorname{GL}(M)\), the incidence pair is
\((u,u^\vee)\) with \(u^\vee(\ell)=\ell\circ u^{-1}\). Hence
\[
      (u^\vee\Phi_e u^{-1})(y)(x)
        =[u^{-1}x,u^{-1}y]=(\det u)^{-1}[x,y].
\]
The example on scan~218 writes the determinant in the intermediate
step. With the contragredient action the coefficient is its inverse. The signed gauge is fixed exactly
when \(\det u=\pm1\), by testing a basis. The kernel of the
linear action on signed primitive vectors is \(\{\pm I\}\),
as is seen on a basis and its sum. These assertions concern
linear changes. Over a finite field the full incidence group
will also involve field automorphisms.

\begin{example}[A loopless gauge modulo eight]\label{ivx:eight}
Suppose \eqref{ive:exceptional-ring} fails. For an invertible
matrix \(B\), the assignment \(y\mapsto(x\mapsto x^t B y)\)
on signed points gives a symmetric incidence test exactly when
\(B^t=B\) or \(B^t=-B\). Indeed the columns \(By,B^ty\)
must have identical incidence sets for each primitive \(y\).
Proposition~\ref{ivp:ring-stars} separates the signed columns
via \(\Phi_e\). Testing the basis vectors and their sum makes
the sign common. The converse follows by transposition.

Over \(\mathbb Z/8\) take
\[
                  B=\begin{pmatrix}2&1\\1&2\end{pmatrix}.
\]
It is symmetric with unit determinant \(3\). All diagonal values
\(x^tBx\) are even, so the gauge has no loops. Yet \(e_1\) is
joined to \(e_2\) and is not joined to \(e_1+e_2\), since the
values are \(1\) and \(3\). Every alternating form gives the
same value on those two pairs. Even the labeled graph therefore
lies outside the alternating family.
\end{example}

\ivleaf
\subsection{Which scalar do two stars determine?}\label{ivs:star-origins}

At the end of cote~79 Grothendieck observes that a unit
\(\lambda\) acts on displacements by its square. He then
recovers the missing information by looking across the two
stars \citep[scans~283, 285, 291, 293--295]{GrothCote79}.
There is a choice hidden in this experiment. Once we choose a
point in the first star, do we know its image in the second?
Already modulo eight the answer matters.

Keep the determinant generator \(e\). Take a primitive \(x\) and
write \(s=\dot x\). Identify the two open stars with
\[
  N(s)=\{y:[x,y]=1\},\qquad
  N(\lambda^{-1}s)=\{y':[x,y']=\lambda\}.
\]
In each signed class the indicated representative is unique.
Indeed, when both signs work we have \(2=0\) and the two
representatives coincide. Choosing \(y_0\) in the first star
gives a basis \(x,y_0\). Thus the first star is a torsor under
\((R,+)\), with translation by \(a\) given by adding \(ax\).
Use the direction \(\lambda^{-1}x\) in the second. Reversing
the sign of a center reverses the chosen representatives as
well and leaves the parameters unchanged.

For \(R=\mathbb Z/n\) this is the parametrization of
\citet[Lemma~4 and Theorem~5, pp.~44--45]{SingermanStrudwick2020}
with the center removed. In these coordinates the graph of
determinant \(\pm\lambda e\) on the first star joins parameters
of difference \(\pm\lambda\). This is the polygon in
\citep[Theorem~59.7(5), pp.~305--306]{Hua2026} for \(n\ge3\).
We now use the \emph{original} determinant \(\pm e\) between
the two stars, over the general ring \(R\).

\paragraph{A marked pair.}\label{ivs:origins-marked}
Choose origins \(y_0,y'_0\) independently. Put
\[
     y=y_0+\zeta x,\qquad
     y'=y'_0+\zeta'\lambda^{-1}x,\qquad
     \theta=[y_0,y'_0].
\]
The two mixed terms in the determinant give
\begin{equation}\label{ive:star-affine}
 \begin{aligned}
    [y,y']&=\lambda\zeta-\lambda^{-1}\zeta'+\theta,\\
    \dot y\sim\dot y'
       &\quad\Longleftrightarrow\quad
      \zeta'\in\lambda^2\zeta+\lambda\theta+\{\lambda,-\lambda\}.
 \end{aligned}
\end{equation}
Moving the origins by \(\alpha,\beta\) changes \(\theta\) to
\(\theta+\lambda\alpha-\lambda^{-1}\beta\). The scalar map
\(y\mapsto\lambda y\) carries translation by \(\alpha\) to
translation by \(\lambda^2\alpha\), since the new direction is
\(\lambda^{-1}x\). Hence if we mark even one pair
\(y_0,\lambda y_0\) we may use it as origins, with \(\theta=0\).
The neighbors across from \(0\) then give precisely the signed
unit \(\{\lambda,-\lambda\}\), even when this set is a singleton.

The two candidate parameters in these paired coordinates have
sum \(2\lambda^2\zeta\) and difference \(2\lambda\) in one order.
We need no division by two. The inverse calculation on scan~291
also has a direct reading. If \(\nu^2=\lambda^2\), then
\(\lambda^{-2}\nu\) is an inverse of \(\nu\). This identity
does not determine the sign class of \(\nu\) from its square.
The multiplicativity of the abstract polygon index has its own
hypotheses in Proposition~\ref{tri:prop-uniform}.

\paragraph{Forgetting the marked pair.}
Keep two separate copies of the stars with their \(R\)-translations
and the incidence relation between them. Forget the scalar map,
the centers and any identification of points common to the
two copies. An isomorphism must respect the two sides and each
translation parameter. On choosing origins it can therefore
translate each side independently. In particular no change of
scale is allowed.

\begin{theorem}[Incidence up to independent translations]
\label{ivt:star-origins}
Two units \(\lambda,\mu\) give isomorphic data in this sense if
and only if, after a possible change of sign of \(\mu\), we have
\[
    \mu=\lambda+t,\qquad 2t=0,\qquad
    \begin{cases}
     t^2=0, &\text{over any }R,\\
     \text{or }t^2=2, &\text{if \eqref{ive:exceptional-ring} holds.}
    \end{cases}
\]
If we retain also the multiplier on displacements, only the first
alternative is possible.
\end{theorem}

\begin{proof}\label{ivt:star-origins:proof}
Write \(P_\lambda=\{\lambda,-\lambda\}\). By
\eqref{ive:star-affine} the fibers of the relation are
\(\lambda^2\zeta+b+P_\lambda\), where \(b\) can be arbitrary.
Match the fibers at zero first. Two unordered pairs are
translates exactly when their differences agree up to sign,
so this requires \(2\mu=\pm2\lambda\). This also covers
singletons. Choose the sign and put \(t=\mu-\lambda\).
Now \(2t=0\) and \(\mu^2-\lambda^2=t^2\). Once the zero
fibers agree, agreement at every \(\zeta\) amounts to
\[
     t^2 R\subseteq H_\lambda,\qquad
     H_\lambda=\{h\in R:P_\lambda+h=P_\lambda\}.
\]
A nonzero translation preserving the pair must exchange the two
points. Its value is both \(2\lambda\) and \(-2\lambda\).
Thus \(H_\lambda=0\) unless \(4=0\) and \(2\ne0\), when
\(H_\lambda=\{0,2\lambda\}\).

If \(t^2\ne0\), the ideal \(t^2R\) must then be the whole
two-element group \(H_\lambda\). Its generator \(t^2=2\lambda\)
also generates \(2R\), so \(2R\) has just one nonzero element
and \(t^2=2\). Conversely, in \eqref{ive:exceptional-ring},
\(4=0\) and \(2\lambda=2\), whence \(2R=H_\lambda\).
This gives sufficiency in the second case. The first is immediate.
Keeping the multiplier imposes \(\mu^2=\lambda^2\), precisely
\(t^2=0\).
\end{proof}

\begin{example}[Modulo eight and beyond]\label{ivx:star-eight}
Over \(\mathbb Z/n\), \(n\ge2\), the only possible nonzero
\(t\) is \(n/2\) for even \(n\). Its square is zero exactly
when \(4\mid n\). At the exceptional level \(4\) this shift
only reverses sign. For \(4\mid n\) and \(n>4\) the two sign
classes represented by \(\lambda,\lambda+n/2\) are distinct.
Indeed equality would force \(4\lambda=0\). Thus precisely at
these levels we lose a factor of two. At level eight the units
\(1,3\) have the same square, and \(1+4=-3\).

\begin{center}
\begin{tikzpicture}[x=4.7mm,y=4.7mm,font=\footnotesize]
\foreach \p/\u in {0/1,1/3}{
 \begin{scope}[xshift=\p*5.2cm]
  \draw[step=1,black!22] (0,0) grid (8,8);
  \foreach \i in {0,...,7}{
   \node[below] at (\i+.5,0) {\(\i\)};
   \node[left] at (0,\i+.5) {\(\i\)};
   \foreach \s in {-1,1}{
    \pgfmathtruncatemacro{\j}{mod(\i+\s*\u+8,8)}
    \fill[blue!55!black] (\i+.5,\j+.5) circle (2.35pt);
   }
  }
  \draw[black,semithick] (0,0) rectangle (1,8);
  \node[above] at (4,8.05) {\(\lambda=\u\)};
  \node[below] at (4,-.78) {\(\zeta\)};
  \node at (-1.35,4) {\(\zeta'\)};
 \end{scope}
}
\end{tikzpicture}

\small\parbox{.86\linewidth}{Dots mark incident pairs in
\eqref{ive:star-affine} for paired origins. In the outlined column
the two ordinate sets are \(\{1,7\}\) and \(\{3,5\}\).
Translating the second star by four modulo eight interchanges
the pictures, column by column.}
\end{center}
\end{example}

\begin{example}[A change even of the square]\label{ivx:star-four}
Return to the eight-element ring
\(R=(\mathbb Z/4)[T]/(2T,T^2-2)\) of Example~\ref{ivx:eight-ring}.
There \(2R=\{0,2\}\) and \(2\ne0\). Here \(1+T\) has square \(3\) and is a unit.
Translation by \(-T\) sends its signed pair to \(\{1,-1\}\).
The slopes \(3\) and \(1\) differ by \(2\), invisible because
adding \(2\zeta\) preserves the latter pair for every \(\zeta\).
\end{example}

\paragraph{The two diagonal conventions.}\label{ivs:star-diagonal}
The same square appears by conjugation. In a basis \(x,y_0\)
write \(U(a),L(b)\) for the upper and lower unipotent matrices
with off-diagonal entries \(a,b\). The matrix
\(d=\operatorname{diag}(\lambda^{-1},\lambda)\) of scan~289
carries the basis to the second center and its paired origin.
Then
\[
  dU(a)d^{-1}=U(\lambda^{-2}a),\qquad
  dL(b)d^{-1}=L(\lambda^2 b).
\]
Here \(d\) agrees with scalar multiplication on \(y_0\) alone
among the two basis vectors when \(\lambda^2\ne1\). Scan~293
uses \(d^{-1}\), which interchanges the multipliers.

The normalizer calculation on scan~285 has an intrinsic form.
If \(g\in H\) sends \(s\) to \(\lambda s\) and \(\lambda\)
commutes with \(H\), then
\(gH_sg^{-1}=H_{\lambda s}=H_s\).
More generally, on \(H/U\), right multiplication by \(a\)
is defined if \(a^{-1}Ua\subseteq U\) and gives a permutation
precisely for equality, by Proposition~\ref{tri:prop-antipodal}.
To see the product test on scan~286 put
\(D=\operatorname{diag}(\lambda,\lambda')\) and
\(\rho=\left(\begin{smallmatrix}0&1\\-1&1\end{smallmatrix}\right)\).
Multiplication gives
\[
  L(b)U(a)=\begin{pmatrix}1&a\\ b&1+ab\end{pmatrix},\qquad
  \rho D\rho^{-1}D
   =\begin{pmatrix}
     \lambda\lambda'&0\\
     \lambda\lambda'-\lambda^2&\lambda\lambda'
    \end{pmatrix}.
\]
Thus the second product belongs to \(LU\) precisely when
\(\lambda\lambda'=1\). It is then \(L(1-\lambda^2)\).

\paragraph{Reading the last leaves.}\label{ivs:star-leaves}
On scan~294 the translation in the second star starts from
\(y'\) in both expressions on the right, as the computation
below it requires. The multiplier is forced by the change of
direction. On scan~295 we read the juxtaposition of the two
vectors as their exterior product and \(\xi\) in the solution
as the preceding \(\zeta\). These conventions explain the
calculation without deciding the uncertain handwriting. The
definition of \(\nu\) on scan~296 breaks off. For its polygonal
meaning see scans~187--188 and Proposition~\ref{tri:prop-uniform}.

For the last mathematical fragment see scan~296
\citep[cote~79, scans~293--296]{GrothCote79}.
The interleaved leaves (288, 290, 292 and~297) do not date the calculations.

\ivleaf
\section{Counting the common neighbors of two signed points}
\label{ivs:star-intersections}

On scan~233 Grothendieck asks for a systematic study of the
intersection of two stars, suggesting a free module of rank two.
There are two natural questions. Is a third point joined to each
of the given points by a determinant of a \emph{prescribed} type?
Or can the determinants be any units? For instance modulo twelve,
the points represented by \(x=(1,0)^t\) and \(5x\) have identical
neighborhoods in the second sense and disjoint neighborhoods in
the first, for type \(\{\pm1\}\).

Fix a determinant generator as in \S\ref{ivs:ring-stars} over any
nonzero commutative ring \(R\). Write \(H=\{1,-1\}\subset R^\times\),
a set of one element if \(2=0\). Denote by \(N_u(\dot x)\) the
neighbors of \(\dot x\) for determinants in \(uH\), \(u\) a unit.

\begin{proposition}[The intersection for two specified types]
\label{ivp:star-intersections}
Complete \(x\) to a basis \(x,y\) with \([x,y]=1\) and write
\(x'=ax+by\). Then
\begin{equation}\label{ive:common-star}
 N_u(\dot x)\cap N_v(\dot x')
   =\bigl\{(uy+tx)^{\boldsymbol\cdot}:
                 bt=au-\epsilon v\text{ for some }\epsilon\in H\bigr\}.
\end{equation}
Each sign for which \(au-\epsilon v\in bR\) contributes one
coset of \(\operatorname{Ann}(b)\), disjoint from the others.
In particular for \(R=\mathbb Z/n\), \(n\ge2\), the number is
\[
           d\ \#\{\epsilon\in H: au\equiv\epsilon v\bmod d\},
                      \qquad d=\gcd(b,n).
\]
The complete invariant of the ordered pair of signed points
under \(\operatorname{SL}_2(R)\) is
\[
              (b,\ a\bmod bR)
                    \quad\text{up to simultaneous negation}.
\]
\end{proposition}
\sourcecredit{Grothendieck, cote~79, scan~233
\citep{GrothCote79}. For equal types modulo \(n\), compare
\citet[Theorem~13, p.~47]{SingermanStrudwick2020}, which gives
the divisibility criterion for distance two from \(1/0\) to a
distinct nonadjacent vertex.}

\begin{proof}\label{ivp:star-intersections:proof}
Each neighbor of the first point has a unique representative
\(z\) with \([x,z]=u\). This fixes the sign, or there is only
one sign to begin with. Hence \(z=uy+tx\), and \([x',z]=au-bt\).
This gives the formula including its multiplicities, since
multiplication by \(b\) has kernel of order \(d\) modulo \(n\).
When \(2\ne0\) the two values \(v,-v\) are distinct since \(v\)
is a unit.

Replacing \(y\) by \(y+cx\) changes \(a\) to \(a-bc\). Negating
\(x'\), or negating both \(x\) and its companion, changes both
coordinates by a sign. Conversely, after matching signs, a change
of companion realizes every change of \(a\) by an element of
\(bR\). A determinant-one map between the resulting bases now
matches both points. The allowable pairs of coordinates are
exactly those with \(aR+bR=R\), by primitivity.
\end{proof}

For example, modulo twelve and \(u=v=1\), keep the first point
\(\dot e_1\) and write the other as \((a,b)^t\) up to sign.
The following are the actual parameters of the common neighbors
\((t,1)^t\).
\[
\begin{array}{c|c|c|c}
 (a,b) & bt=a-1 & bt=a+1 &\text{total}\\ \hline
 (1,2)&0,6&1,7&4\\
 (1,4)&0,3,6,9&\varnothing&4\\
 (1,6)&0,2,4,6,8,10&\varnothing&6\\
 (5,0)&\varnothing&\varnothing&0
\end{array}
\]
The first two intersections have the same size and different
distributions between the signs.

\paragraph{Forgetting the type.}\phantomsection\label{ivs:forget-type}
Allow all unit determinants, retaining the signed points.
Choose one \(u\) per unit class modulo sign. The common neighbors
are the same \(uy+tx\) with \(au-bt\) a unit. If \(R\) is finite
their number is
\begin{equation}\label{ive:all-stars}
 |R^\times/H|\,|R|
       \prod_{\substack{\mathfrak m\ {\rm maximal}\\ b\notin\mathfrak m}}
                   \left(1-\frac{1}{|R/\mathfrak m|}\right).
\end{equation}
Indeed when \(b\in\mathfrak m\), primitivity makes \(a\) a unit
modulo \(\mathfrak m\), so there is no restriction there. At each
other maximal ideal precisely one residue of \(t\) is forbidden.
The Chinese remainder map is onto with equal fibers, giving
\eqref{ive:all-stars}. Passing to vectors modulo \emph{all} units
removes the first factor.

This last quotient is the projective line with its distant graph.
By \citet[Theorems~2.1--2.2, preprint pp.~3--4]{ivBHrad},
inclusion of one open neighborhood in another there means equality
after reduction modulo the Jacobson radical. Here one can see the
criterion directly, even for infinite \(R\). The inclusion for
\(x,x'\) requires \(a-bt\) to be a unit for every \(t\). If \(b\)
survives in some residue field, lift the one forbidden value to
contradict this. Otherwise \(b\) is in the radical and \(a\) is
a unit, so the inclusion holds in both directions. Equivalently
the two primitive columns are collinear over every maximal
residue field. In the basis \(x-y,y\) the two columns then have
coordinates \((1,1)^t,(a,a+b)^t\), all units. This recovers the
change of basis suggested on scan~277. Requiring the actual
determinants to agree up to sign is the stronger test of
Proposition~\ref{ivp:ring-stars}.

In the exceptional case of that proposition the ordered pairs
of distinct signed points with equal fixed-type neighborhoods
form one \(\operatorname{SL}_2(R)\)-orbit. Indeed for type \(H\)
they have representatives \(x,x+2y\) with \([x,y]=1\). Even
before taking signs, replacing \(y\) by \(y+x\) replaces the
second representative by its negative, since \(4=0\). Sending
one such basis to another proves the assertion of scans~277--279.
Every unit \(u\) satisfies \(2u=2\) in this case, so rescaling
the companion for type \(uH\) gives the same pairs.

\ivleaf
\section{The diameter and the choice of a global sign}
\label{ivs:diameter}

\begin{theorem}\label{ivt:diameter}
Let \(R\ne0\) be commutative and semilocal. The graph on signed
primitive columns with determinant \(\pm1\) has diameter
\[
  \begin{cases}
     1 & R=\mathbb F_2\ \text{or}\ \mathbb F_3,\\
     2 & R^\times=\{1,-1\}\ \text{in all other cases},\\
     3 & R^\times\ne\{1,-1\}.
  \end{cases}
\]
In the middle case the rings are precisely finite products of
copies of \(\mathbb F_2\) and at most one additional factor,
either \(\mathbb F_3\) or \(\mathbb Z/4\), omitting the single
fields of the first line.
\end{theorem}
\sourcecredit{The two upper bounds are in
\citet[cote~79, scans~11 and~20--21]{GrothCote79}. Compare
\citep[pp.~298--300]{Hua2026} and the stable range argument of
\citet[Lemma~6.4 and Corollary~6.5, p.~20]{ivBass64}.
For finite rings see \citet[Theorem~4.1, pp.~21--23]{ivSVZ},
with the definition of the signed quotient on pp.~5--6.
The distinction between the bounds and the equality cases below
follows the ChatGPT Pro analysis of these pages of cote~79.}

\begin{proof}\label{ivt:diameter:proof}
Keep \(x,x',y,a,b\) as above. There are finitely many maximal
ideals, so we can simultaneously avoid the forbidden residues
of \(t\) and obtain \(z=y+tx\) with \([x',z]\) a unit. This
proves the bound two when all units are allowed. For the fixed
type we already have \([x,z]=1\). Since \(z,x'\) form a basis,
the equations \([z,w]=[w,x']=1\) have a unique solution.
Thus there is always a walk
\[
                      \dot x,\ \dot z,\ \dot w,\ \dot x'.
\]
If \(\lambda\) is a unit outside \(H\), the distinct points
\(\dot x,(\lambda x)^{\boldsymbol\cdot}\) are nonadjacent and
have no common neighbor by \eqref{ive:common-star}. This gives
diameter three. If all units lie in \(H\) the first construction
already gives the bound two. The graph is complete only if
every nonzero \(b\) lies in \(H\), by comparing \(e_1\) with
\((1,b)^t\). This leaves just the two stated fields, and each
gives a complete graph.

It remains to identify the rings with \(R^\times=H\). Write
\(J\) for the Jacobson radical. Then \(1+J\subseteq H\), so
\(|J|\le2\). The quotient \(R/J\) is a finite product of fields
by semilocality, and units lift across \(J\). Each field therefore
has at most two units, so \(R\) itself is finite. To see the
local factors explicitly, the powers of \(J\) stabilize by
finiteness, hence vanish by Nakayama's lemma. The Chinese
remainder theorem for sufficiently high powers of the maximal
ideals splits \(R\) into local rings. Every factor has at most
two units and at most one has two. A local factor with one unit
is \(\mathbb F_2\), since all elements outside its maximal ideal
are units. If it has two units, their number is the size of its
maximal ideal times one less than the residue field size. Thus
it is \(\mathbb F_3\) or has order four with residue field
\(\mathbb F_2\). In the latter case its two units must be
the two signs, so its characteristic is four and the ring is
\(\mathbb Z/4\). Conversely in each listed product every unit
is a single global sign.
\end{proof}

\paragraph{Two checks on the equality cases.}
For \(\mathbb Z/6\simeq\mathbb F_2\times\mathbb F_3\), the signed
points are the pairs of projective points in the two factors.
Two pairs are joined exactly when they differ in both coordinates.
Thus the graph is \(K_3\times K_4\), with diameter two. The
congruence argument in \citet[Theorem~12, p.~47]{SingermanStrudwick2020}
proves the upper bound three. Its assertion of equality for
\(n\ge5\), also quoted in the remark of \citep[p.~300]{Hua2026},
needs the exception \(n=6\).

For \(\mathbb F_3\times\mathbb F_3\) the unit \((1,-1)\)
is outside the global signs. For \(\mathbb Z/12\) the unit \(5\)
has the same property. Both graphs have diameter three. In
\citet[Theorem~4.5, pp.~23--24]{ivSVZ} the passage from two-step
paths in each factor to a two-step path in the signed quotient
allows independent signs. This explains the restriction to at
most one factor with two units. The finite upper bound in their
Theorem~4.1 is unaffected.

\begin{center}
\begin{tikzpicture}[x=1.1cm,y=.83cm,
 pt/.style={circle,draw,inner sep=2.2pt,fill=white}]
\foreach \x in {0,1,2,3}
 \foreach \y in {0,1,2}
   \node[pt] at (\x,\y) {};
\foreach \x in {1,2,3}
 \foreach \y in {1,2}
   \node[pt,fill=blue!35] at (\x,\y) {};
\node[pt,fill=black] at (0,0) {};
\node at (1.5,-.68) {\(\mathbb Z/6\)};
\begin{scope}[xshift=5.8cm]
\node[pt,fill=black,label=left:\(\dot x\)] (a) at (0,1) {};
\node[pt,fill=black,label=right:\(\dot x'\)] (b) at (4.4,1) {};
\foreach \j in {0,...,8} {
   \draw (a)--(1.3,{.32*\j-.28});
   \draw (b)--(3.1,{.32*\j-.28});
   \node[pt,fill=blue!35] at (1.3,{.32*\j-.28}) {};
   \node[pt,fill=blue!35] at (3.1,{.32*\j-.28}) {};
}
\node at (2.2,-.92) {\(\mathbb F_3\times\mathbb F_3\)};
\end{scope}
\end{tikzpicture}\par
\small At left the six blue points are the neighbors of the
marked point in the \(3\)-by-\(4\) array. At right the two
nine-point neighborhoods are disjoint for \(x'=(1,-1)x\).
Only edges from the two marked vertices are drawn.
\end{center}

The program \path{verify_star_intersections.py} constructs the
neighborhoods over \(\mathbb Z/n\) for \(2\le n\le16\) and eight
further products of residue rings. Fixing the first point by
transitivity gives \(10{,}026\) choices of the other point and the
two types. The intersections agree with \eqref{ive:common-star}
and, after allowing all units, with \eqref{ive:all-stars}. Direct
distances from every vertex give the three cases of the theorem.

\paragraph{Which edges have to be completed?}\phantomsection\label{ivs:mixed-chain}
Write \(A_0\) for the prescribed edge type and \(A\) for the
union of types. The last construction proves the following
implication in the diagram of \citet[cote~79, scan~281]{GrothCote79}.
Suppose every \(s,t\) admit \(u\) with \(sA_0u\) and \(uAt\).
If every \(A\)-edge has a common \(A_0\)-neighbor, we can insert
one between \(u,t\) and obtain a three-step \(A_0\)-walk.
The subscript in the first premise on the page is uncertain.
Requiring the common neighbor only for \(A_0\)-edges does not
suffice.

For the counterexample in the ChatGPT Pro analysis take two
copies of \(K_4\), with points \((i,j)\) for \(i=0,1\) and
\(j=1,2,3,4\). Take their disjoint union for \(A_0\), and add
its one-end twist by interchange of the copies to form \(A\).
Now \(A\) joins any two points with different second coordinates.
For \(u\) take the layer of \(s\) and a second coordinate unused
by \(s,t\). Every \(A_0\)-edge has exactly two common
\(A_0\)-neighbors, but no \(A_0\)-walk changes layers.
\ivleaf
\section{Can incidence recover a triangular surface?}\label{ivs:gauges}

Return to the triangles of \S\ref{ivs:modular}. We can now ask
for all the loopless gauges of a determinant incidence over a
finite field, including the nonlinear ones. Which of the resulting
graphs admit a closed simplicial surface with that graph as its
one-skeleton?

Let \(k=\ivF_q\) be a finite field, \(p\) its characteristic,
\(H=\{1,-1\}\) and \(h=|H|\). Put
\[
 S=(k^2\setminus\{0\})/H,\qquad
                  x\,R\,y\quad\Longleftrightarrow\quad
                      [x,y]\in H ,
\]
where brackets denote the determinant of two columns. We use
the same letters for signed vectors and representatives when the
test is independent of the choice. This identifies the second set
with the first by the alternating form, as in scans~206--207,
starting at (50).

As in \S\ref{ivs:polarity}, the graph \(G_f\) has adjacency
\(x\,R\,f(y)\). The identity gives \(\mathrm{Pl}(k)\).

\Needspace{6\baselineskip}
\begin{theorem}\label{ivt:gauges}
There are \((q-1)/h\) scalar gauges, all loopless. They give a
single graph up to isomorphism. They exhaust the loopless gauges
unless \(q=r^2\) is odd. In this case there are exactly
\[
                         r(r-1)(q+1)/2
\]
additional loopless gauges. Their graphs form a second isomorphism
class, represented by \(f(y)=\bar y\) with \(\bar a=a^r\).
Only the scalar class for an odd prime \(q\) can be the graph of
a closed simplicial triangulated surface. Its triangles are forced.
\end{theorem}

\ivleaf
\section{What can move on the two sides?}\label{ivs:bothsides}

Proposition~\ref{ivp:polarity} reduces the comparison of the
graphs to a question about the two parts of one bipartite graph.
We shall need all the incidence automorphisms preserving the parts,
without any linearity assumption.

\Needspace{6\baselineskip}
\begin{lemma}\label{ivl:bothsides}
The incidence automorphisms preserving the two parts individually
are exactly
\begin{equation}\label{ive:bothsides}
      x\longmapsto A x^\sigma,\qquad
      y\longmapsto (\det A)^{-1} A y^\sigma ,
\end{equation}
where \(A\in\ivGL_2(k)\) is determined up to \(H\), and \(\sigma\)
is a field automorphism applied entry by entry.
\end{lemma}

\begin{proof}\label{ivl:bothsides:proof}
These formulas preserve incidence by the determinant rule.
Call the set of vertices on one projective line through the origin
a fiber. On either side distinct vertices in the same fiber have
no common neighbors, while vertices in different fibers have
exactly \(h\). Indeed two independent determinant equations with
right sides in \(H\) give \(h^2\) vectors before quotienting by
\(H\). Thus each side recovers its fibers. The two induced
permutations of the projective line agree since the only opposite
fiber missed by an entire fiber is the one with the same name.
Between any two differently named opposite fibers the edges
form a perfect matching.

First suppose \(p\ne2\). Take four distinct directions \(a,b,c,d\)
and use any representative vectors. There is a four-cycle with
left directions \(a,b\) and right directions \(c,d\) precisely if
\begin{equation}\label{ive:harm}
                        \frac{[a,c][b,d]}{[a,d][b,c]}=-1 .
\end{equation}

\ivleaf
Indeed rescale the four representatives to make three successive
determinants, taken left to right, equal to one. The fourth must
then be in \(H\), and the ratio cannot be one by the determinant
identity
\([a,c][b,d]-[a,d][b,c]=[a,b][c,d]\).
Thus incidence detects harmonic quadruples.

The conclusion that the common permutation is projectively
semilinear is the harmonic theorem of Schreier and Sperner
\citep[historical account, p.~602]{ivHK}. For the same
inversion step with a prescribed cross ratio in characteristic
two see p.~\pageref{pent:one-ratio}. The short argument here is useful even for
\(q=3\). Compose with a projectivity so that the permutation
\(s\) fixes \(\infty,0,1\), possible by taking any two directions
as axes and scaling to put the third at \(1\). With one direction
at infinity,~\eqref{ive:harm} says the remaining designated point
is the midpoint of the other two. Thus \(s\) preserves midpoints
on \(k\). Taking one endpoint zero gives \(s(2t)=2s(t)\), hence
\(s\) is additive. Conjugate \(s\) by inversion, which is also a
projectivity. The conjugate fixes the same three points and is
additive too. Applying its additivity at \(1/a,1/b\) gives
\[
      s\left(\frac{ab}{a+b}\right)
                    =\frac{s(a)s(b)}{s(a)+s(b)}
               \qquad (ab(a+b)\ne0).
\]
Set \(b=1-a\) to obtain \(s(a^2)=s(a)^2\), also true at \(0,1\).
Polarization gives multiplicativity.

After undoing a map~\eqref{ive:bothsides}, the remaining
automorphism preserves each fiber. It is determined by the image
of a single vertex. In fact each incident matching forces the
image of the next vertex. The graph is connected since two left
vertices in different fibers have a common neighbor and one
can always use a third fiber. Multiplication by a scalar on the
left and by its inverse on the right realizes every possible
initial choice. This proves~\eqref{ive:bothsides} in odd
characteristic.

\ivleaf
In characteristic two, the left vertices are all the nonzero
vectors. Adjoin zero and fix it. The fibers completed by zero
are the lines through zero, and the column neighborhoods are
exactly the affine lines missing zero. Thus a left permutation
preserves the affine plane and its parallel classes. Normalize
the two basis vectors to be fixed. The coordinate parallels then
give a map \((x,y)\mapsto (s(x),t(y))\) where \(s,t\) fix \(0,1\).
The diagonal gives \(s=t\). The lines \(y=x+b\) and \(y=ax\)
then give additivity and multiplicativity respectively. The right
permutation is forced because the column neighborhoods are
distinct. This also handles the field of two elements.

Finally any semilinear map inducing the identity on the projective
line fixes the directions \(\infty,0,1\), so its matrix is scalar.
Fixing the remaining directions forces its field automorphism
to be trivial. A scalar acts trivially on \(S\) just when in \(H\).
\end{proof}

\begin{center}
\begin{tikzpicture}[line cap=round]
\coordinate (a) at (0,1.65); \coordinate (b) at (0,0);
\coordinate (c) at (3.15,1.65); \coordinate (d) at (3.15,0);
\draw[ivblue,very thick] (a)--node[above]{\small \(1\)}(c)
(a)--node[pos=.25,below left]{\small \(1\)}(d)
(b)--node[below]{\small \(1\)}(d);
\draw[white,line width=3pt] (b)--(c);
\draw[ivcoral,very thick,dashed] (b)--node[pos=.76,above left]{\small \(-1\)}(c);
\foreach \P/\i in {a/1,b/0}{
  \fill[ivblue] (\P) circle (2pt);
}
\node[left] at (a) {\((1,0)\)}; \node[left] at (b) {\((0,1)\)};
\fill[ivgreen] (c) circle (2pt) (d) circle (2pt);
\node[right] at (c) {\((1,1)\)}; \node[right] at (d) {\((-1,1)\)};
\node at (7,.84) {\(\displaystyle\frac{1\cdot 1}{1\cdot(-1)}=-1\)};
\end{tikzpicture}
\end{center}
\ivcaption{Four directions over \(\ivF_7\). The labels give actual
vectors on the two sides. The determinants from the lower left
vertex have opposite signs. The ratio is \(-1\).
Taking the left vertices as axes makes this the harmonic test at
\(1,-1\).}

Thus we can compare gauges by letting the pairs \((P,Q)\) in
\eqref{ive:bothsides} act by \(f\mapsto Q f P^{-1}\). The lifting
calculation in \S\ref{ivs:polarity} shows that the orbits classify
the graphs up to arbitrary isomorphism.

\ivleaf
\section{The loop test}\label{ivs:looptest}

\begin{proof}[Proof of Theorem~\ref{ivt:gauges}, classification]\label{ivt:gauges:proof}
Compose the fold with the exchange of the two parts given by the
identity gauge. This gives the pair \((f,f^{-1})\) in
Lemma~\ref{ivl:bothsides}. Thus \(f(x)=M x^\sigma\). Put
\(d=\det M\). The right action \(d^{-1}M x^\sigma\) has to be
the inverse of the left action. By uniqueness in the lemma,
\begin{equation}\label{ive:sigma}
                 \sigma^2=1,\qquad
                   M M^\sigma=\epsilon d I,\quad \epsilon\in H .
\end{equation}
These conditions also suffice for symmetry. Looplessness requires
\[
           Q(x)=[x,Mx^\sigma]\notin H\quad(x\ne0).
\]

Suppose first that \(\sigma=1\). If \(M\) is scalar all conditions
hold. If \(M\) is not scalar, \(Q\) is nonzero somewhere, since
a linear map preserving every direction is scalar. In characteristic
two we can rescale such a vector to make \(Q=1\), by bijectivity
of squaring. In odd characteristic the characteristic polynomial
identity together with~\eqref{ive:sigma} forces
\(\operatorname{tr}M=0\) and \(\epsilon=-1\), since \(I,M\) are
independent. Writing the rows of \(M\) as \((a,b),(c,-a)\) gives
\[
         Q(x)=cx_1^2-2ax_1x_2-bx_2^2 .
\]
Its symmetric matrix has determinant \(d\ne0\). In diagonal
coordinates \(Q=\alpha X^2+\beta Y^2\) with both coefficients
nonzero. The two sets of values of \(\alpha X^2\) and
\(1-\beta Y^2\) have size \((q+1)/2\) each. They meet, giving
a loop. This leaves precisely the scalar gauges in the linear
case. Transport by~\eqref{ive:bothsides} with trivial field action
multiplies a scalar gauge by \((\det A)^{-1}\), proving
transitivity.

\ivleaf
A nontrivial \(\sigma\) of order two requires \(q=r^2\) and is
conjugation over \(k_0=\ivF_r\), written with a bar. Taking
determinants in~\eqref{ive:sigma} gives \(\bar d=d\). Multiplying
both columns of \([\bar x,\bar M x]\) by \(M\) gives
\begin{equation}\label{ive:anti}
               \overline{Q(x)}=-\epsilon Q(x),\qquad
                   Q(ax)=a\bar a Q(x).
\end{equation}
The function \(Q\) is nonzero somewhere. Otherwise \(x\mapsto M\bar x\)
would fix every direction, impossible by the lemma. If
\(-\epsilon=1\), every value lies in \(k_0\). Every element of
\(k_0^\times\) is a norm, since \(a\mapsto a^{r+1}\) has image
of order \(r-1\) on the cyclic group \(k^\times\). Again a loop
is forced. Thus only odd \(q\) and \(\epsilon=1\) survive.
Conversely in this case~\eqref{ive:anti} excludes both \(1\) and
\(-1\).

We show that every survivor is a transport of conjugation. Choose
\(\lambda\) of norm \(d\). The semilinear transformation
\(T(x)=\lambda^{-1} M\bar x\) squares to the identity.
Take \(\eta\ne0\) with \(\bar\eta=-\eta\), for example the
difference of an element outside \(k_0\) and its conjugate. For every \(v\)
both \(v+Tv\) and \(\eta(v-Tv)\) are fixed. They span \(v\) over
\(k\), so two fixed vectors form the columns of a basis matrix
\(B\). Thus
\[
 M=\lambda B\bar B^{-1},\qquad
 d=\lambda^2\,\frac{\det B}{\overline{\det B}}
      =\lambda\bar\lambda,\qquad
                     \lambda\det B\in k_0^\times .
\]
Choose \(a\) of norm \((\lambda\det B)^{-1}\).
Then \(A=aB\) gives
\[
              M=(\det A)^{-1}A\bar A^{-1}.
\]
This is exactly the transport of \(x\mapsto\bar x\).

\ivleaf
How many labeled gauges are in this orbit? Count in
\(\ivGL_2(k)\) itself. The stabilizer is given by
\(A=\pm(\det A)\bar A\). All nonzero entries are proportional
over \(k_0\), so \(A=aB_0\) with \(B_0\in\ivGL_2(k_0)\), and
\[
                     a\bar a\det B_0=\pm1.
\]
For each of \(q-1\) choices of \(a\) either sign prescribes a
determinant, leaving \(r(r^2-1)\) choices of \(B_0\) per sign.
There are \(r-1\) presentations of each \(A\), from rescaling
over \(k_0^\times\). The orbit size is therefore
\[
 \frac{q(q-1)^2(q+1)(r-1)}{2(q-1)r(r^2-1)}
                 =\frac{r(r-1)(q+1)}2 .
\]

There is a visible way to distinguish the two classes. Whatever
the gauge, two distinct vertices have no common neighbors exactly
when they have the same direction. The ordinary graph has no edge
of this kind. In the conjugate graph a direction represented by
\(x\) contains such an edge at \(x\) exactly when
\([x,\bar x]\ne0\). Indeed a partner \(ax\) is specified up to
sign by \(\bar a[x,\bar x]=1\) up to sign. The directions
excluded are the \(r+1\) points of the projective line over
\(k_0\). The edges lying in no triangle are consequently a
matching of size
\begin{equation}\label{ive:nomate}
                         (q-r)(q-1)/4.
\end{equation}
This proves the classification of the graphs.
\end{proof}

Conjugation fixes the incidence rule if applied at both ends.
Applying it at just one end is an instance of dual Seidel switching
\citep[\S2.1, p.~3]{ivGKLZ}. For \(q=9\) there are forty vertices on
each side. Four gauges give the ordinary graph. Thirty give the
second graph, each with twelve edges in no triangle.

\ivleaf
\section{The surfaces in the ordinary graph}\label{ivs:splitlinks}

\begin{proof}[Proof of Theorem~\ref{ivt:gauges}, surfaces]\label{ivt:gauges:surfaces:proof}
Every edge of a closed simplicial surface belongs to two distinct
triangles. This rules out the conjugate class by~\eqref{ive:nomate}
and also the ordinary graph in characteristic two, where there
is only one common neighbor. In odd characteristic each edge
of the ordinary graph has exactly two common neighbors.
Both triangles must be used.

Choose a vertex \(x\) and \(y\) with \([x,y]=1\). The neighbors
have unique representatives \(y+t x\) with \(t\in k\). Two are
joined when the parameters differ by \(\pm1\). The link is thus
a disjoint union of \(q/p\) cycles of length \(p\), one per additive
coset of the prime field. This is the field case of the link
calculation in the unpublished ChatGPT Pro treatment of arithmetic
triangles over prime rings. A disk neighborhood requires a single
cycle. When \(q=p\) the condition holds everywhere and the complex
is connected by the common-neighbor test. This gives a closed
surface.
\end{proof}

\begin{center}
\begin{tikzpicture}[line cap=round,line join=round]
\foreach \x/\a/\b/\c/\col in {0/0/1/2/ivgreen,3.8/i/{1+i}/{2+i}/ivblue,7.6/{-i}/{1-i}/{2-i}/ivcoral}{
\begin{scope}[xshift=\x cm]
\filldraw[fill=\col!5,draw=\col,line width=1.05pt] (0,1.5)--(-.89,0)--(.89,0)--cycle;
\foreach \u/\v in {0/1.5,-.89/0,.89/0}
  \fill[\col] (\u,\v) circle (1.85pt);
\node[above] at (0,1.5) {\(\a\)};
\node[below] at (-.89,0) {\(\b\)};
\node[below] at (.89,0) {\(\c\)};
\end{scope}}
\end{tikzpicture}
\end{center}
\ivcaption{The nine neighbors of a vertex in the ordinary
graph over \(\ivF_9=\ivF_3[i]\), \(i^2=-1\), labeled by \(t\).
Each triangle in the picture is one cycle in the link. At the
vertex itself the three corresponding disks have just their
centers in common.}

There is a precise description even when the link falls apart.
Keep all its cycles, splitting each vertex into one vertex for each
link component. We can identify the resulting surfaces directly.

\ivleaf
\Needspace{6\baselineskip}
\begin{proposition}\label{ivp:normal}
For odd \(q\), splitting the vertices in this way gives
\[
             \frac{q(q^2-1)}{p(p^2-1)}
\]
copies of the surface at level \(p\) of \S\ref{ivs:modular}.
The components are indexed by the \(\ivF_p\)-planes in \(k^2\)
admitting a basis of determinant one.
\end{proposition}

\begin{proof}\label{ivp:normal:proof}
Represent an ordered edge by columns \(x,y\) of determinant one.
The plane \(\ivF_p x+\ivF_p y\) depends only on the edge. The two
third vertices are represented by \(x+y\) and \(x-y\). Thus all
three edges of either triangle give the same plane. For a fixed
plane, a determinant-one basis identifies its signed points,
edges and triangles with exactly the prime-field complex. Its
link at \(x\) is the cycle given by translating \(y\) by multiples
of \(x\) in \(\ivF_p\). Two such planes through \(x\) agree precisely
when those cycles agree. Hence the vertex splitting separates
exactly these plane complexes.

The ordered determinant-one bases are the matrices of
\(\mathrm{SL}_2(k)\). Two give the same plane exactly when their
ratio on the right is in \(\mathrm{SL}_2(\ivF_p)\), giving the
count by division. At a prime level an ordered edge is precisely
such a basis modulo simultaneous sign. The two triangles just
described are the ones on its two sides in the modular map.
Indeed if the inverse dart matrix has columns \(x,y\), left
multiplication on darts by the edge switch gives columns
\(-y,x\), and the vertex rotation replaces \(y\) by \(y+x\).
The resulting face visits \(x,y,y-x\) up to sign. Reversing the
edge gives the other face.
\end{proof}

Explicitly an ordering \(x,y,z\) of a triangle is positive when
\([x,y][y,z][z,x]=-1\). Changing the sign of a representative
changes two factors. The two choices of third vertex give opposite
products for a fixed ordered edge. This orients every surface at
once. Over the field of nine elements the thirty planes give thirty
tetrahedral spheres. The forty original vertices each lie on three
of them, so the two ways of counting their corners give
\(30\cdot4=40\cdot3\).

\begin{example}[A connected graph with a frame stabilizer]
\label{ivx:nine-frames}
The original graph over \(\ivF_9\) is connected. Independent
columns have a common neighbor and we can connect proportional
columns through an independent one. Any ordered triangle has
representatives \(x,y,x+y\) with \([x,y]=\pm1\), by changing the
sign of \(y\) if necessary. Thus the matrices of determinant
\(\pm1\) act transitively on the ordered triangles. Modulo
\(\pm I\) they act freely, since fixing the two axes and their
sum as signed vectors forces a common sign.

Adjoin field conjugation. It fixes the ordered triangle on
\(e_1,e_2,e_1+e_2\), yet moves the class of \(e_1+i e_2\).
Consequently this larger group has a stabilizer of order two
on each of the \(40\cdot9\cdot2=720\) frames. Indeed conjugation
normalizes the matrix group, and cannot belong to it by freeness.
The three link cycles pictured above explain the failure of
propagation in \S\ref{tri:sec-contour}. Fixing a triangle fixes
the tetrahedron containing it, while at a vertex the other two
tetrahedra can be exchanged.
\end{example}

\ivleaf
\section{How a loop enters a family of gauges}\label{ivs:scalarloop}

Keep the two copies separate for a moment. A scalar \(a\in
k^\times/H\) acts by \(x\mapsto ax\) on the left and
\(y\mapsto a^{-1}y\) on the right. For a subgroup \(Z\) of these
scalars the compatibility in cote~79, scans~212 and~214,
(67) and (70), is
\[
                        a^{-1} f(ax)=f(x)\qquad (a\in Z).
\]
Here equality is on signed vectors.

\Needspace{6\baselineskip}
\begin{corollary}\label{ivc:gaugeloop}
For the full scalar group the compatible loopless gauges form a
single free orbit under \(f\mapsto a^{-1}f\). For \(q=r^2\) odd
a smaller group can have an orbit with exactly half its gauges
loopless and the other half each carrying \(r(q-1)\) loops.
\end{corollary}

\begin{proof}\label{ivc:gaugeloop:proof}
Every linear gauge is compatible. For a surviving semilinear
gauge the condition is precisely \(\bar a=\pm a\) for every
representative of every element of \(Z\). These representatives
form the union, with zero removed, of the two lines \(k_0\) and
\(\eta k_0\), where \(\bar\eta=-\eta\). Their images form a subgroup
of order \(r-1\), strictly smaller than \((q-1)/2\). Thus the full
scalar group leaves only the scalar gauges in the loopless list.

Take this smaller subgroup itself and start with \(f(x)=\bar x\).
The transformations with \(a\in k_0^\times\) preserve looplessness.
For \(\bar a=-a\) the value \(a^{-1}[x,\bar x]\) lies in \(k_0\).
It vanishes in the \(r+1\) rational directions. On each other
direction rescaling \(x\) multiplies the nonzero value by a norm.
There are \(r+1\) scalars for each prescribed norm. To get
\(1\) or \(-1\) up to sign therefore gives \(r+1\) signed vertices
per direction, or \((q-r)(r+1)=r(q-1)\) loops.
\end{proof}

\ivleaf
\section{Which symmetries act on the recovered set?}\label{ivs:evaluation}

The question on scan~218, (78), has two possible actions in it.
Here is the distinction for an arbitrary relation \(R\subset
S\times S^\vee\). We give the argument in full because it explains
why the orbit on scan~219, (81), is a choice. The general
calculation follows the unpublished ChatGPT Pro analysis of
cote~79, scans~211--219.

Write \(g=(P_g,Q_g)\) for an automorphism acting separately on
the two sets. Take an abelian subgroup \(Z\) of these pairs and
let \(C_Z\) be its centralizer. A compatible gauge satisfies
\(Q_z f P_z=f\) for \(z\in Z\). Fix one, \(f_0\). Write \(\Pi_Z\) for the set of compatible
gauges, still allowing loops. We have a bijection
\[
 \{g\in C_Z: Q_g f_0=f_0 P_g^{-1}\}
                       \longrightarrow \Pi_Z,\qquad
                   g\longmapsto Q_g f_0 ,
\]
with inverse
\[
                 f\longmapsto(f^{-1}f_0,\ f f_0^{-1}).
\]
These two components compose the two folds, so preserve incidence.
For clarity put \(f=Q_g f_0=f_0P_g^{-1}\).
Compatibility says
\[
      Q_z Q_g f_0 P_z=Q_g f_0
         \quad\Longleftrightarrow\quad Q_zQ_g=Q_gQ_z ,
\]
using \(f_0P_z=Q_z^{-1}f_0\). Substituting \(f_0P_g^{-1}\)
instead gives commutation on the left as well. This is the
extra condition at the correction on scans~213--214.
Equivalently \(Q_g f'=f'P_g^{-1}\) for every \(f'=Q_zf_0\),
as one sees by commuting the two right permutations.
Conversely for such a pair \(g\), composing the fold of \(f_0\)
with \(g\) on the output gives the fold of \(Q_g f_0\). The two
components are inverse by the displayed condition. Commutation
gives compatibility.

This parameter set can fail to be a group. For two of its
elements the product satisfies the same equation exactly when
their left components commute, by reversing the order in the
inverse. For instance take \(Z=1\), the equality relation on
three letters and \(f_0=1\). The parameters are the permutations
whose square is one. Two different transpositions have a product
of order three. Even the whole centralizer acting by
\(f\mapsto Q_g f P_g^{-1}\) cannot connect all these gauges.
On this equality relation it acts by conjugation and fixes the
identity. If the parameter set above is a subgroup, its elements
commute on both sides and its action by left composition with
\(Q_g\) is simply transitive, by the displayed bijection.

\ivleaf
Nevertheless \(T_z f=Q_z f=fP_z^{-1}\) defines a free action
on the full set of compatible gauges. The same fold calculation
proves symmetry, and commutation gives compatibility.
Freeness follows since \(Q_z f=f\) forces \(Q_z=1\) and
then \(P_z=1\).

\begin{example}[An orbit that meets the diagonal]\label{ivx:diag}
Take the equality relation on an abelian group \(Z\), acting by
the same translations on both sides, as on scans~215--216.
Compatibility gives \(f(x+z)=f(x)-z\), so \(f(x)=a-x\).
Each such map is an involution, precisely the symmetry condition
for equality. They form one orbit. The loop equation \(2x=a\)
can have solutions for some parameters and none for others.
Already on \(\mathbb Z/2\), \(a=0\) gives two loops and \(a=1\)
gives a single ordinary edge.
\end{example}

Choose a single orbit \(\mathcal O\). On
\(\mathcal O\times S\) impose the identifications
\[
                      (T_z f,x)\sim(f,P_z^{-1}x).
\]
Every class has exactly one representative with first entry
\(f_0\), provided \(f_0\in\mathcal O\). Indeed the action is
simply transitive on \(\mathcal O\) and the displayed changes
compose by multiplication in \(Z\). Evaluation therefore gives
a bijection
\begin{equation}\label{ive:eval}
      (\mathcal O\times S)/{\sim}\ \longrightarrow S^\vee,
                \qquad [f,x]\longmapsto f(x).
\end{equation}

Acting on the first entry by \(T_z\) gives \(Q_z\) on the
target. Instead let \(g\in C_Z\) act just on the second entry
by \(P_g\), a well-defined operation because it commutes with
each \(P_z\). It gives \(Q_g\) on the target if and only if
\[
                        f_0P_g=Q_g f_0 .
\]
Necessity follows on the representatives just chosen. Sufficiency
on the other representatives follows by commuting with \(Z\).
In the determinant example with \(f_0=1\), this means exactly
\(\det A\in H\) in~\eqref{ive:bothsides}, among those pairs
that centralize \(Z\). For the full scalar group an automorphism
\(\sigma\) must act trivially on \(k^\times/H\). In fact it is
then the identity. If \(q=p^m\) and \(0<j<m\), we have
\(0<p^j-1<(q-1)/h\), so the \(p^j\)-power cannot fix a generator
modulo \(H\).

\paragraph{Evaluation on the other side.}\phantomsection\label{ivs:dual-eval}
Transpose \(R\), exchange the components of each element
of \(Z\), and take the inverse gauges. The inverse fold has the
same pairs, now read from the other side. The identity
\[
                 (Q_z f)^{-1}=f^{-1}Q_z^{-1}=P_z f^{-1}
\]
shows that the chosen orbit goes to a single orbit. This accounts
for the inverse in the balancing relation of~\eqref{ive:eval}.
In particular one recovers \(S\) from
\(\mathcal O\times S^\vee\) by the map
\((f,y)\mapsto f^{-1}(y)\), with
\((T_z f,y)\sim(f,Q_z^{-1}y)\). Both descriptions work with
repeated rows and columns. Distinctness enters only in identifying
one side with the family of neighborhoods on the other.

The sign matters in comparing two passages of the notes
\citep[cote~79, scans~219, (83)--(86), and 228, (32)--(33)]{GrothCote79}.
With the exchange \(z'=(Q_z,P_z)\) of (32), the display above
gives \(T'_{z'}(f^{-1})\), as in (85). To get the inverse
parameter of (33) one would have to invert the identification of
the groups as well. In Example~\ref{ivx:diag} on \(\mathbb Z/3\),
inversion fixes each \(f_a\), while translation by one sends
\(f_0\) to \(f_1\) on both sides. Translating the argument instead
gives \(f_0(x+1)=f_{-1}(x)\). This also exhibits an element of
\(C_Z\) for which the second action in~\eqref{ive:eval} fails
to give the prescribed translation.
\ivleaf
\section{Transport and the choice of a gauge orbit}
\label{ivs:gauge-orbit}

Recall that \(Z\) acts by \(T_z f=Q_z f=fP_z^{-1}\) on the
compatible gauges of \S\ref{ivs:evaluation}. Ordinary transport
by an incidence automorphism \(g\) is
\[
                        g\cdot f=Q_g f P_g^{-1}.
\]
It gives the relabeling \(P_g\) of the graph. The difference
between these operations is visible already on the scalar
subgroup. For \(z\in Z\) ordinary transport gives \(T_{z^2}f\).
We shall distinguish the gauge from the graph it gives. Several
gauges can give exactly the same adjacency matrix.

\begin{proposition}[The kernel on one orbit]\label{ivp:gauge-orbit}
Fix a compatible gauge \(f_0\) and its orbit \(\mathcal O\)
under \(T\). Let \(G\) be the stabilizer of \(\mathcal O\)
under ordinary transport in \(C_Z\), the centralizer of \(Z\)
among incidence automorphisms. Then \(G\) acts by translations.
There is an exact sequence
\[
   1\longrightarrow G_0\longrightarrow G
               \xrightarrow{\ \delta\ }Z,\qquad \delta(z)=z^2 ,
\]
where \(G_0\) fixes \(f_0\) and hence every member of \(\mathcal O\).
Projection onto the first component identifies \(G_0\) with
\[
       \operatorname{Aut}(G_{f_0})\cap
                C_{\mathfrak S_S}(\{P_z:z\in Z\}).
\]
The map \(\delta\) is onto precisely when every member graph
can be reached from \(G_{f_0}\) by a relabeling commuting with
all \(P_z\). Both conclusions hold even with repeated columns.
\end{proposition}
\sourcecredit{Cote~79, scans~220--222, (87)--(98), and
scans~236--238, (49)--(58) \citep{GrothCote79}. The margin on
scan~237 records the centralizer condition. In (51) we use
the transport of (50). In (53) preserving the orbit means
sending \(f_0\) into it. The displayed equality with \(f_0\)
defines the smaller kernel. Compare Proposition~\ref{tri:prop-gh}.}

\begin{proof}\label{ivp:gauge-orbit:proof}
For any \(g\) normalizing \(Z\) one has
\(g\cdot(T_z f)=T_{gzg^{-1}}(g\cdot f)\). Thus meeting the chosen
orbit suffices to preserve it. If \(g\) centralizes \(Z\), its
action there is translation by the unique \(\delta(g)\) with
\(g\cdot f_0=T_{\delta(g)}f_0\). Composition multiplies the
translation parameters, which proves exactness and the square rule.
In particular the right-hand expression in (57) acts on the
argument by \(P_{\delta(g)}^{-1}\), as in (56).

Now prescribe the target \(f\in\mathcal O\). An isomorphism
\(P:G_{f_0}\to G_f\) has exactly one lift carrying \(f_0\)
to \(f\). Indeed \(Q=fP f_0^{-1}\) is forced, and preserves
incidence together with \(P\) by \S\ref{ivs:polarity}. If \(P\)
commutes with all \(P_z\), then
\[
        Q Q_z=fP P_z^{-1}f_0^{-1}
             = fP_z^{-1}P f_0^{-1}=Q_z Q .
\]
Thus the lift belongs to \(G\). Conversely any element of \(G\)
induces such an isomorphism. Take \(f=f_0\) for the kernel, and
let \(f\) range over the orbit for surjectivity.
\end{proof}

For the equality relation on three letters take the identity gauge
and let \(Z\) be generated by a transposition acting on both
sides. Both gauges in its orbit are fixed by ordinary transport
under \(Z\), since every square is trivial. The identity gauge
gives three looped vertices and has all six permutations as graph
automorphisms. Just two commute with the transposition, and these
give the whole kernel. This is the small example in the ChatGPT
Pro analysis of (97).

\paragraph{Which squares give translations?}\phantomsection\label{ivs:square-transport}
In (91) on scan~220, the equality of maps \(S\to S^\vee\) is
\(Q_g f=fP_g^{-1}\) in both parts. For \(g\in C_Z\) it passes
from one \(f\) to every \(T_z f\). The orbit here is in
\(\Pi_Z\), as specified in (94) and (30) on scans~221 and~228.
Under this equality, ordinary transport gives \(Q_{g^2}f\).
It is a translate in the chosen orbit exactly when \(g^2\in Z\).
Indeed \(Q_{g^2}f=Q_z f\) gives \(Q_{g^2}=Q_z\) and also
\(fP_g^{-2}=fP_z^{-1}\), so both components agree. This
specifies when (92) can be read as a translation by a member
of the given group. Take \(Z=1\), \(S=S^\vee=\mathbb Z/3\),
\(x\,R\,y\) if \(x+y=0\), and \(f=1_S\). Adding one to \(x\)
and subtracting one from \(y\) satisfies (91), yet transport
changes \(f\) to \(x\mapsto x-2\).

\subsection{Which lifts respect composition?}\label{ivs:repeated-columns}
Identify the right set with the left by \(f_0\). In these
coordinates an incidence automorphism acts on adjacency by
two permutations, the description of two-fold automorphisms in
\citet[\S1, pp.~165--167, and Lemma~1.4, p.~169]{ivLMS}.
Here we allow loops and impose a condition on the action on
gauges. Write \(A_z\) for the adjacency relation of \(T_zf_0\),
so \(A_z(x,y)=A_1(x,P_z^{-1}y)\). Put
\[
 L=\{z\in Z:A_z=A_1\}, \qquad
 \overline G=\{P_g:g\in G\}.
\]
Thus \(L\) consists of the \(z\) for which \(Q_z\) permutes each
class of equal columns within itself. Indeed \(f_0\) takes all
column labels as values. It follows that \(L\) is a subgroup,
and \(A_z=A_w\) exactly when \(zL=wL\).

\begin{proposition}[Forgetting the column labels]\label{ivp:gauge-pullback}
For \(P\in\overline G\) define \(\bar\delta(P)=zL\) when
\(P A_1=A_z\), where \(P\) relabels both endpoints.
This gives a homomorphism, and the following square is a pullback of groups.
\[
\begin{array}{ccc}
 G &\xrightarrow{\ \delta\ }& Z\\
 \big\downarrow &&\big\downarrow\\
 \overline G &\xrightarrow{\ \bar\delta\ }& Z/L
\end{array}
\]
In particular a choice of lifts
\(\overline G\to G\) respecting composition exists exactly when
\(\bar\delta\) lifts to a homomorphism into \(Z\).
\end{proposition}
\sourcecredit{On scan~244, before (73), Grothendieck sends
the translation parameter to the quotient by the kernel on
graph types when (72) is dropped \citep{GrothCote79}. The
pullback compares that quotient map with the action on
the actual gauges, retaining the information needed for a lift.}
\begin{proof}\label{ivp:gauge-pullback:proof}
The composite of \(\delta\) with reduction modulo \(L\)
depends only on \(P_g\), by the equality test just proved.
For each pair \(P,z\) with \(\bar\delta(P)=zL\), the prescribed
target \(T_z f_0\) gives the unique lift of the preceding proof.
Thus \(g\mapsto(P_g,\delta(g))\) is an isomorphism onto the
group of such pairs. A section has the form \(P\mapsto(P,d(P))\),
with \(d\) a homomorphism lifting \(\bar\delta\).
\end{proof}

\begin{example}[An involution whose lifts have order four]\label{ivx:lift-four}
Take \(S=S^\vee=(\mathbb Z/16)\times\{+,-\}\) and \(f_0=1_S\).
Relate \((x,e)\) to \((y,d)\) when \(y-x\equiv\pm1\bmod 8\).
Use additive indices. Let \(Z=\mathbb Z/4\) act by adding \(4a\) to \(x\) and
subtracting \(4a\) from \(y\). This preserves incidence and
makes \(f_0\) compatible. Each vertex of an octagon has become
four vertices with identical neighbors. Between consecutive
classes all sixteen edges occur. For \(A_a\) the step modulo
eight is \(4a\pm1\), so \(L=\{0,2\}\).

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \offset/\step/\kind in {0/1/{A_0=A_2},6/3/{A_1=A_3}}{
 \begin{scope}[xshift=\offset cm]
 \foreach \j in {0,...,7}{
   \coordinate (x\j) at ({90-45*\j}:1.15);
 }
 \foreach \j in {0,...,7}{
   \pgfmathtruncatemacro{\k}{mod(\j+\step,8)}
   \draw[blue!50!black,thick] (x\j) -- (x\k);
 }
 \foreach \j in {0,...,7}{
   \fill (x\j) circle (1.9pt);
   \node at ({90-45*\j}:1.52) {\(\j\)};
 }
 \node at (0,-2.14) {\(\kind\)};
 \end{scope}
}
\draw[->,semithick] (2,0)--node[above]{\(x\mapsto5x\)} node[below]{modulo eight} (4,0);
\end{tikzpicture}\par
\small\parbox{.84\linewidth}{Each dot represents one residue
class modulo eight. Crossings on the right do not represent
vertices. Multiplication by five interchanges the two step sets.}
\end{center}

Consider this permutation of the family
\[
   P(x,+)=(5x,-),\qquad P(x,-)=(13x,+).
\]
Both multipliers are one modulo four and \(5\cdot13=1\bmod16\),
so \(P\) commutes with the scalars and has order two. It takes
\(A_0\) to \(A_1\). Every lift has odd translation parameter,
hence its square has parameter two. In fact the right component
is \(P\) followed by subtraction of \(4a\) in the first
coordinate, with \(a=1,3\), so its square adds eight. Thus the involution of the family has no involutory lift
and no section exists.

Both graphs are connected and even the automorphisms of \(A_0\)
commuting with the scalars act transitively on its directed edges.
Translations and reflection act transitively downstairs. To lift
reflection while commuting with addition of four, write \(x=4q+r\)
with \(0\le r<4\) and send it to \(4q-r\), keeping the sign.
Modulo eight this gives \(-x\). Over one residue modulo four
we may interchange the signs or add eight on just one sign,
fixing all other residues modulo four. These permutations
commute with addition of four and act transitively within
each class modulo eight. The ends of an edge have different
residues modulo four, so we can adjust them independently.
Conjugation by \(P\) gives the same conclusion for \(A_1\).
\end{example}

The file \path{verify_gauge_transport.py} checks the two lifts
and the orbit of all \(256\) directed edges. It also compares
the two descriptions of the pullback for every symmetric
relation on one to four vertices and every abelian group of
compatible permutations in the coordinates \(f_0=1_S\).

\subsection{Before imposing bijectivity}\label{ivs:associates}
The recapitulation on scans~223--225 also allows general maps
\(f:S\to S^\vee\). When the columns are distinct, a map \(h\)
associated to \(f\) by
\[
                  x\,R\,h(y)\quad\Longleftrightarrow\quad
                  y\,R\,f(x)
\]
is unique if it exists. In fact its column at \(y\) has just
been specified. Interchanging \(x,y\) shows that association is
an involution on the maps admitting an associate. Its fixed maps
give precisely the symmetric relations with neighborhoods chosen
from the given columns. For such a map the two pullbacks in
(11) on scan~224 are
\[
       (1_S\times f)^{-1}R=(f\times 1_S)^{-1}R^{\mathrm t}.
\]
The transpose on the right is required by the order of the sets.
With distinct columns, surjectivity means that all neighborhoods
in the family occur. Any graph isomorphism then permutes the
actual neighborhoods and recovers the action on the other set.

For a general \(f\) giving symmetric adjacency, let \(N(t)\)
be the column at \(f(t)\). A homothety \(P\) of the graph
satisfies
\[
     A_f(x,t)\iff A_f(Px,P^{-1}t),
        \qquad P N(t)=N(P^{-1}t).
\]
Here the variable on both sides is \(t\), as required by
(20) on scan~226. When can one complete \(P\) to an incidence
automorphism \((P,Q)\) with \(Qf=fP^{-1}\)?

\begin{proposition}[Unused columns]\label{ivp:column-extension}
Such a \(Q\) exists precisely under the following two conditions.
\begin{enumerate}
\item \(P\) permutes the fibers of \(f\).
\item For every \(B\subseteq S\), the sets of labels outside
\(f(S)\) with columns \(B\) and \(P B\), respectively, have the
same cardinality.
\end{enumerate}
\end{proposition}
\begin{proof}
On the used labels the formula \(f(t)\mapsto f(P^{-1}t)\)
defines a permutation exactly by the first condition. It sends
each column to its image by \(P\), by the neighborhood identity.
On the unused labels we must do the same, which amounts to
choosing the bijections in the second condition. Their union
with the first permutation is the required \(Q\).
\end{proof}

Thus in (21) the hypotheses of surjectivity and separation of
columns together make the lift automatic and unique. To see the
two obstructions separately, take \(S=\{0,1,2\}\) and
\(P=(0\ 1)\). For the empty graph use two empty columns with
fibers \(\{0,2\},\{1\}\). The fibers prevent the lift. For the
triangle use its three neighborhoods and one unused column
\(\{0\}\). Now the missing column \(\{1\}\) prevents the lift.
In both examples \(P\) is a homothety because it is an
involutory automorphism.

\ivleaf
\section{Rays and the symmetry of the two ends}
\label{ivs:rays}

Let \(Z\) now act freely on both sets. Denote the orbits by
\(X_b\subset S\) and \(Y_c\subset S^\vee\), the \emph{rays} and
\emph{corays} of cote~79, scans~229--235
\citep{GrothCote79}. Each is a \(Z\)-torsor. Write \(x R y\)
for incidence and \(\overline R\) for the relation it induces on
the orbit sets. Over a pair of orbits choose base points \(x,y\).
Then the fiber of
\[
            R/Z\longrightarrow (S/Z)\times(S^\vee/Z)
\]
is represented by
\(K(x,y)=\{z\in Z:zx\,R\,y\}\). Indeed the orbit of
\((ax,by)\) has unique representative \((b^{-1}ax,y)\).
Consequently \(K(ax,by)=ba^{-1}K(x,y)\). No incidence assumption
on the base points is needed.

This projection is injective exactly when each neighborhood
meets each ray at most once. Assume this from now on. Between
incident orbits the incidence is then the graph of a unique
equivariant bijection
\[
                 \theta_{b,c}:X_b\longrightarrow Y_c.
\]
Conversely such maps over \(\overline R\) reconstruct the
incidence by taking the union of their graphs. In (48.4) on scan~234 the two
torsors being identified over an incident pair are precisely
these fibers of \(S\to S/Z\) and \(S^\vee\to S^\vee/Z\).

\begin{proposition}[Symmetry over incident rays]\label{ivp:ray-symmetry}
To give a compatible gauge one needs a bijection \(h\) between
the orbit sets making \(\overline R(b,h(c))\) symmetric in
\(b,c\), and bijections \(f_b:X_b\to Y_{h(b)}\) satisfying
\(f_b(zx)=z^{-1}f_b(x)\). These data suffice exactly when
\begin{equation}\label{ive:ray-symmetry}
 \theta_{c,h(b)}\, f_c^{-1}\,\theta_{b,h(c)}=f_b
                   \quad\text{whenever } b\,\overline R\,h(c).
\end{equation}
\end{proposition}
\begin{proof}
For \(x\in X_b\), its unique neighbor in \(X_c\) would be
\(y=f_c^{-1}\theta_{b,h(c)}(x)\). The reverse adjacency says
\(\theta_{c,h(b)}(y)=f_b(x)\). These are all the pairs to test.
\end{proof}

The margin of (48.6) on scan~234 asks for symmetry on the base.
To see the extra requirement take \(Z=\mathbb Z/2\) and two rays
on each side, all with coordinates in \(Z\). Use only the two
off-diagonal incidences downstairs. Identify the two bases and
take both \(f_b\) to be the identity in coordinates. If one
\(\theta\) preserves the coordinate and the other adds one,
then all the prescribed maps have the required equivariance,
yet every adjacency fails in reverse. This is the two-ray example of
the ChatGPT Pro analysis, with the translation transferred from
one fiber map to the corresponding incidence by relabeling the
target coray.

\paragraph{The type of a pair.}\phantomsection\label{ivs:ray-types}
Given a compatible gauge \(f\), vary it over one orbit
\(\mathcal O\). The union of the graphs contains
\(X_b\times X_c\) precisely when \(b\,\overline R\,h(c)\).
Incidence between the two orbits is the test in (42) on
scan~231. Equality of orbit labels would miss the off-diagonal
case. Indeed for any \(x\in X_b,y\in X_c\) over an incident
pair, exactly one translate of \(f(y)\) equals
\(\theta_{b,h(c)}(x)\). Hence there is a unique type
\(\tau(x,y)\in\mathcal O\) at which they are adjacent. Conversely two values \(z_1,z_2\) in
\(K(x,f(y))\) give types \(T_{z_1^{-1}}f,T_{z_2^{-1}}f\)
at \((x,y)\), by applying \(z_j^{-1}\) to both ends of each
incidence. Thus disjointness of types is equivalent to injectivity.

Equivariance of \(\theta\) and inverse equivariance of \(f\)
give the two rules
\[
       \tau(ax,dy)=T_{ad}\tau(x,y),\qquad \tau(x,y)=\tau(y,x).
\]
The first makes \(\tau\) an isomorphism of \(Z\)-torsors
\[
    X_b\wedge_Z X_c:=(X_b\times X_c)/((zx,y)\sim(x,zy))
                         \ \xrightarrow{\ \sim\ }\ \mathcal O .
\]
Indeed fixing \(x\) gives one representative of each class and
the map is then equivariant between torsors. The second rule
requires compatibility with interchanging the factors. To see
sufficiency start with a symmetric base relation and these
exchange-compatible isomorphisms. Take the other set to be
\((\mathcal O\times S)/{\sim}\) of \eqref{ive:eval}. Declare
\(x\) incident with \([i,y]\) exactly when the base pair is
incident and \(\tau(x,y)=i\). Replacing \([T_z i,y]\) by
\([i,z^{-1}y]\) leaves this test unchanged. The maps
\(y\mapsto[i,y]\) are the desired gauges, symmetric by the
second rule. The action on the other set is translation on \(i\),
and the first rule gives the required free action and unique
matching over each base incidence.

Choosing a single type as origin identifies the target torsor
with \(Z\), as in (48.7) on scan~235. Looplessness for a chosen
type \(i\) still means excluding all diagonal values \(\tau(x,x)=i\)
where these are defined.

For a numerical check return to the two off-diagonal incidences.
Over \(\mathbb Z/n\) write the maps out of ray \(j\) as
\(\theta_j(x)=x+t_j\) and \(f_j(x)=u_j-x\), \(j=0,1\).
Then \eqref{ive:ray-symmetry} says \(u_1-t_0=u_0-t_1\).
Thus \(n^3\) of the \(n^4\) choices work. For \(2\le n\le6\)
the direct test of every ordered pair in \path{verify_ray_types.py}
gives \(8,27,64,125,216\) symmetric choices, respectively.

\ivleaf
\section{How one directed edge determines all the types}
\label{ivs:arc-orbits}

We know how a type varies as we move either end of an edge.
What if we are given just one directed edge and a group of
permutations? Now the orbits of the group will supply the edges.
We shall need to distinguish three pieces of information. Which
element reverses the chosen edge? Do two types ever give the same
graph? Which changes of type can be made by an isomorphism?

In the language of \S\ref{ivs:gauge-orbit} the map
\((x,y)\mapsto(x,f(y))\) identifies the arcs of \(G_f\)
with the incidences. This is equivariant for the group fixing
every gauge in the orbit. Thus transitivity on incidences is
equivalent to transitivity on arcs in any one member, and hence
in all. This is condition (59) on scan~239. The surjectivity
in (58) concerns passage \emph{between} members. Keep vertex
transitivity as a separate hypothesis to exclude isolated vertices. We choose a group \(H\) acting
transitively in both senses. It can be smaller than the full
group, as in the direct action of Proposition~\ref{tri:prop-direct}.

\paragraph{Recovering the first graph.}\phantomsection\label{ivs:one-arc}
Write \(s,t\) for the initial and final vertices, and allow \(s=t\).
The graph has symmetric adjacency relation \(A\). Its arcs form
the orbit \(H(s,t)\), so we need an element \(\sigma\in H\)
sending \((s,t)\) to \((t,s)\). Write
\[
  U_0=H_s,\qquad U_1=H_t=\sigma U_0\sigma^{-1},\qquad
  W=U_0\cap U_1 .
\]
Then \(\sigma^2\in W\) and \(\sigma\) normalizes \(W\). The
vertex set, the arc set and the endpoint maps are
\begin{equation}\label{ive:one-arc}
   S=H/U_0,\qquad
   H/W\longrightarrow S\times S,\qquad
   hW\longmapsto(hU_0,h\sigma U_0).
\end{equation}
Reversal is right multiplication by \(\sigma\) on \(H/W\).
Conversely take \(H,U_0,\sigma\) with \(\sigma^2\in U_0\).
Then \(\sigma^2\) belongs also to \(U_1\). The displayed map
is injective by the definition of \(W\), and its image is
symmetric. The permutation action of \(H\) on \(S\) is faithful
precisely when \(\bigcap_{h\in H}hU_0h^{-1}=1\), which we assume.
The action on arcs is simply transitive precisely when \(W=1\).

For the double coset description of
Proposition~\ref{tri:prop-double-coset} compare the right cosets in
\citet[\S2, p.~202]{ivLPVZ} and \citet[p.~329]{ivConderLocal}.
Both credit the construction to Sabidussi \citep{ivSabidussi64}.
Inversion converts their convention into ours. We do not impose
connectedness or valence greater than one. The component at \(s\)
is \(\langle U_0,\sigma\rangle/U_0\), since a step from \(hU_0\)
can go to any \(hu\sigma U_0\) with \(u\in U_0\), and
\(\sigma^{-1}\in U_0\sigma\).

Two small examples in the ChatGPT Pro analysis of
\citet[cote~79, scans~243--245]{GrothCote79} explain the role of
reversal. With trivial scalars, translations of \(\mathbb Z/3\)
meet (70) for \(s=0,t=1\), but have two arc orbits on the
triangle. And the choice of a particular \(\sigma\) in (74)
goes beyond the data of a marked arc. All reversers form the
coset \(\sigma W\). On the complete graph on five letters
with \(H=\mathfrak S_5\), both \((1\ 2)\) and
\((1\ 2)(3\ 4\ 5)\) reverse the same arc. Their squares differ
inside \(W=\mathfrak S_{\{3,4,5\}}\).

\paragraph{Recovering the other graphs.}\phantomsection\label{ivs:one-end}
Take a group \(Z\) of permutations commuting with \(H\), each
satisfying the homothety condition
\[
      A(x,y)\ \Longleftrightarrow\ A(\lambda x,\lambda^{-1}y).
\]
It suffices to test the forward direction on \((s,t)\) for
every \(\lambda\in Z\), by transitivity and inversion. Every
commuting permutation fixing \(s\) fixes all \(hs\), so \(Z\)
acts freely. In the two-set description with a bijective
gauge the same conclusion holds on both sides. If the first
permutation of a scalar is trivial, compatibility forces its
second permutation to be trivial as well, and conversely.

Use the convention of \S\ref{tri:sec-prescribed},
\[
  A_\lambda(x,y)=A(x,\lambda^{-1}y),\qquad
  \overrightarrow{A_\lambda}=H(s,\lambda t).
\]
Each relation is symmetric by the homothety condition. Distinct
orbits are disjoint, and a \emph{nonempty} intersection forces
equality, as required by the argument on scan~240. Hence the
types can be read off as the \(H\)-orbits of edges in the union.
Changing the second endpoint acts transitively on types. The
stabilizer of \(A\) is
\[
   L=\{\lambda\in Z:\lambda t\in U_0t\}
    =\{\lambda\in Z:N_A(\lambda x)=N_A(x)\ \text{for all }x\}.
\]
The second expression follows by testing \(A_\lambda=A\) on
each column. Thus \(L\) is normal, as the kernel of the induced
action on the classes of equal neighborhoods. The argument of
Proposition~\ref{tri:prop-gh} gives commutativity of \(Z/L\)
using just the homothety condition. The types form a torsor
under \(Z/L\) even if some of the graphs are nonisomorphic.

This is the subgroup \(L\) of
Proposition~\ref{ivp:gauge-pullback} when the permutations come
from a compatible gauge. Distinct columns suffice for its triviality.
In Example~\ref{ivx:lift-four} both transitivity hypotheses hold
but the same graph occurs twice. Thus the orbit argument on
scans~239--240 gives disjointness for distinct \emph{graphs}.
To separate all gauge labels one also needs faithfulness on types.

In the rest of the construction we require \(L=1\), condition
(72) on scan~244. Thus \(Z\) is abelian. Moving the two ends of
\((s,t)\) by \(\lambda,\mu\) produces an arc of type \(\lambda\mu\).
In particular moving both by the \emph{same} scalar, as in
(69) on scan~243, recovers just the square types. For a first
example take two vertices each with a loop and let both \(H\)
and \(Z\) be generated by their interchange. Every simultaneous
move preserves the loops. Moving only the second endpoint
produces the edge between the vertices. This also shows that
the two graphs need not be isomorphic.

\begin{center}
\begin{tikzpicture}[x=1.3cm,y=1cm]
\foreach \p/\q/\i in {0/1/1,3/4/\lambda}{
 \node[circle,fill,inner sep=2pt,label=below:\(s\)] (s\p) at (\p,0) {};
 \node[circle,fill,inner sep=2pt,label=below:\(\lambda s\)] (t\p) at (\q,0) {};
 \node at ({.5+\p},.85) {\(A_{\i}\)};
}
\foreach \a in {s0,t0}
 \draw[thick] (\a) .. controls +(-.55,.72) and +(.55,.72) .. (\a);
\draw[thick] (s3)--(t3);
\draw[->] (1.35,.2) -- node[above,align=center,font=\small]{one end} (2.65,.2);
\end{tikzpicture}\par
\small \(Z=\{1,\lambda\}\). The two oriented loops become the two
orientations of one edge. The set of neighborhoods is unchanged.
\end{center}
\ivleaf
\section{The subgroup that moves the ends oppositely}
\label{ivs:ray-stabilizers}

The preceding description used two permutation groups. One can
keep the entire information inside \(H\). Look for elements of
\(H\) which, on the chosen arc, have the same effect as opposite
scalars. Write \(D_0=Zs\), \(D_1=Zt\) and
\[
  T=\{h\in H:(hs,ht)=(\lambda s,\lambda^{-1}t)
                         \text{ for some }\lambda\in Z\}.
\]
In the manuscript \(T=T_H\) and \(W=\mathfrak z_H\).

\begin{theorem}[Recovering the scalars]\label{ivt:recover-scalars}
For the marked action \eqref{ive:one-arc}, groups \(Z\) of
homotheties commuting with \(H\) and acting faithfully on types
correspond bijectively to subgroups \(T\le H\) satisfying
\begin{align}
  &T\le N_H(U_0),\qquad T\cap U_0=W,\qquad
                            (TU_0)\cap U_1=W, \label{ive:ray-intersection}\\
  &\sigma T\sigma^{-1}=T,\qquad
         \sigma v\sigma^{-1}\equiv v^{-1}\pmod W\quad (v\in T).
                  \label{ive:ray-inversion}
\end{align}
The multiplier \(k(v)=\lambda\) at \(s\) gives
\(1\to W\to T\xrightarrow{k}Z\to1\).
The stabilizers \(B_i=H_{D_i}\) are \(TU_i\), and
\(B_0\cap B_1=T\). For \(W=1\) the two intersection tests in
\eqref{ive:ray-intersection} amount to injectivity of
\begin{equation}\label{ive:ray-injective}
 U_0\times T\times U_1\longrightarrow H,\qquad
                      (a,v,b)\longmapsto avb .
\end{equation}
\end{theorem}
\sourcecredit{Grothendieck, cote~79, scans~246--249, (80)--(89)
\citep{GrothCote79}. Compare \citep[\S59, pp.~296--297, statement
on (88) and (89)]{Hua2026}. The proof there gives the correspondence
for \(W=1\) and proves commutativity of \(Z\) without that
restriction. We retain the possibly nontrivial arc stabilizer in
(88), following also the ChatGPT Pro reconstruction of these pages.}

\begin{proof}\label{ivt:recover-scalars:proof}
The ordered stabilizer of the two rays consists of elements of
\(H\) moving \(s,t\) by some \(\lambda,\mu\). The type stays
fixed, so \(\lambda\mu=1\). This proves \(B_0\cap B_1=T\).
The multiplier is unique by freeness, multiplicative by
commutation with the scalars and their commutativity, and onto
by arc transitivity applied to \((\lambda s,\lambda^{-1}t)\).
Its kernel is \(W\). A member of \(B_i\) can be multiplied by
a member of \(T\) to fix the corresponding endpoint. This gives
\(B_i=TU_i\). All points on that ray have identical stabilizer
in \(H\), so \(U_i\) is normal in \(B_i\). Now \(T\cap U_i=W\)
and \(B_0\cap U_1=W\). Reversal interchanges the rays and
inverts the multiplier.

Conversely, \(W\) is normal in \(T\) by the first two conditions.
Inversion on \(T/W\) is an automorphism by
\eqref{ive:ray-inversion}, hence \(T/W\) is abelian. Define the
permutation corresponding to \(vW\) by
\[
                   \lambda_v(hU_0)=hvU_0 .
\]
This is well defined by normalization. Its kernel as a function
of \(v\) is \(W\). Right multiplication usually reverses products
in this formula, but the quotient is abelian. At \(s\) we get
\(\lambda_v s=vs\), and at \(t\) we get
\(\lambda_v^{-1}t=\sigma v^{-1}s=v\sigma s=vt\) by
\eqref{ive:ray-inversion}. Thus \(v\) realizes the required
opposite changes.

To test faithfulness suppose \(a\in U_0\) carries \(t\) to
\(\lambda_v t=v^{-1}t\). Then \(va\in TU_0\cap U_1=W\),
so \(v\in T\cap U_0=W\). Conversely, a failure of the last
intersection gives exactly such an \(a\) with \(v\notin W\).
The two constructions are inverse. A commuting permutation is
determined at \(s\), and elements realizing the same pair of
endpoint images differ on the right by \(W\subseteq T\).
Finally, for \(W=1\), uniqueness of the first two factors in
\(U_0T\) is equivalent to \(U_0\cap T=1\), and uniqueness after
multiplication by \(U_1\) requires precisely
\((U_0T)\cap U_1=1\).
\end{proof}

\paragraph{Mark a ray instead of a neighbor.}\phantomsection\label{ivs:mark-ray}
Assume \(W=1\) and \(D_0\ne D_1\). Write \(u=k^{-1}\).
If we forget \(t\) but keep its ray, we retain the group
\(N\) preserving the unordered pair of rays. Its kernel on
that pair is \(T\), and the other coset is \(\sigma T\).
Every member of the latter coset is an involution by
\eqref{ive:ray-inversion}. The maps
\[
       N\setminus T\longrightarrow D_1\longrightarrow
             \{A_\lambda:\lambda\in Z\},\qquad
       \sigma u(\lambda)\longmapsto\lambda t
                                      \longmapsto A_\lambda
\]
are bijections of \(Z\)-torsors, with right multiplication by
\(u(\lambda)\) on the first. This gives (161)--(162) of
\citet[cote~79, scan~269]{GrothCote79}.

In the reverse direction the shorter list (163) asks that
\(T\) normalize \(U_0\) and meet it trivially, that \(T\) have
index two in \(N\), that every element of \(N\setminus T\)
square to one, and that \(U_0\cap U_1=1\). Here any choice of
\(\sigma\) in that coset gives the same \(U_1\).
Since \((\sigma v)^2=1\) for \(v\in T\), conjugation by
\(\sigma\) inverts \(T\). The list does imply \(B_0\cap N=T\).
Indeed if \(\sigma\in B_0=TU_0\) it normalizes \(U_0\), forcing
\(U_1=U_0=1\) and then \(B_0=T\), a contradiction.
Also \([B_0,B_0]\subseteq U_0\) since \(B_0/U_0\) is abelian.
Equality would be an extra hypothesis. For the triangle with
full symmetric group and \(T=1\), \(B_0=U_0\) has order two.

We still need \(B_0\cap U_1=1\) for faithful types. To see the
gap take the dihedral group of the square in the form
\[
 H=\mathbb F_2^2\rtimes\langle\sigma\rangle,\qquad
 \sigma(e_1)=e_2,\quad \sigma(e_2)=e_1,\qquad
 U_0=\langle e_1\rangle,\quad T=\langle e_1+e_2\rangle,\quad
 N=T\langle\sigma\rangle .
\]
These data satisfy (163), but \(B_0=\mathbb F_2^2\) contains
\(U_1=\langle e_2\rangle\). The eight triples of
\eqref{ive:ray-injective} give just four products. The coset
graph is a square. The antipode is the nontrivial scalar, and
its one-end twist preserves the graph because opposite vertices
have the same neighbors. This example from the ChatGPT Pro
analysis of scan~270 also applies to the shortened condition in
\citet[cote~83, scan~21]{GrothCote83}.
\ivleaf
\section{Reconstructing the group of changes of type}
\label{ivs:arc-quotient}

Now keep \(H\) as part of the structure. A relabeling must
normalize \(H\). As in (63)--(64) on scan~241 let
\[
  G=\{g\in N_{\mathfrak S_S}(H):g\lambda=\lambda g\
           (\lambda\in Z),\quad gA=A_\mu\text{ for some }\mu\in Z\}.
\]
Here \(gA\) is ordinary transport. It commutes with changing
one endpoint by a scalar, so \(G\) is a group and
\(\delta(g)=\mu\) is a homomorphism. The normalizer in (63)
is read with the chosen \(H\), as specified in the paragraph
following the diagram. The preimage of \((s,\mu t)\) is
\((g^{-1}s,g^{-1}\mu t)\), as in (58d). Thus testing membership
of this last pair in \(A\) against that of \((s,t)\) in \(A\)
is equivalent to \(gA=A_\mu\). In particular
\[
   H\triangleleft G,\qquad H\le G_0=\ker\delta,\qquad
   Q=G/H,\qquad c:Q\to Z,\quad c(gH)=\delta(g).
\]
The image of \(c\) measures which types can be reached from \(A\)
while respecting the marked group and commuting with the scalars.
The scalar permutations themselves are central in \(G\), with
\(\delta(\lambda)=\lambda^2\).

Let \(P\) stabilize \(D_0,D_1\) individually in \(G\), let
\(P_i\) be the subgroup of \(P\) fixing the corresponding endpoint,
and put \(J=P_0\cap P_1\). These are the manuscript's
\(T_G,T_i,\mathfrak z\). Thus \(T=P\cap H\) and \(W=J\cap H\).
For \(g\in P\) define the two multipliers by
\[
           gs=d_0(g)s,\qquad gt=d_1(g)t.
\]
They are homomorphisms since \(G\) centralizes \(Z\).

\begin{theorem}[Two ray stabilizers and one quotient]\label{ivt:arc-quotient}
For any arc stabilizer \(W\) there is a natural isomorphism
\begin{equation}\label{ive:product-p}
  P/W\longrightarrow Z\times Q,\qquad gW\longmapsto(d_0(g),gH).
\end{equation}
In coordinates \((\lambda,a)\) the second multiplier is
\(\lambda^{-1}c(a)\). In particular
\begin{equation}\label{ive:two-endpoints}
  \operatorname{im}(d_0,d_1)
       =\{(\lambda,\mu):\lambda\mu\in\operatorname{im}c\},
  \qquad \ker(d_0,d_1)=J .
\end{equation}
Both \(P_i/W\) identify with \(Q\), with sections \(u_i\)
in the table below. Here \(c'(\lambda)=\lambda H\) and
\(u:Z\to T/W\) is inverse to the multiplier isomorphism.
\[
\begin{array}{c|c|c|c}
  \text{element modulo } W & (d_0,d_1)&
                  \text{image in }Q&\text{coordinates in } Z\times Q\\ \hline
 u(\lambda) &(\lambda,\lambda^{-1}) &1&(\lambda,1)\\
 u_0(a) &(1,c(a))&a&(1,a)\\
 u_1(a) &(c(a),1)&a&(c(a),a)\\
 \lambda W &(\lambda,\lambda)&c'(\lambda)&(\lambda,c'(\lambda))
\end{array}
\]
\end{theorem}
\sourcecredit{Grothendieck, cote~79, scans~249--261, (90)--(134)
\citep{GrothCote79}. The argument there from (89) on takes
\(W=1\). The ChatGPT Pro analysis distinguishes the two scalar
copies and the extra surjectivity in (92) and (94). We give the
quotient form to retain the nonfree action on arcs.}

\begin{proof}\label{ivt:arc-quotient:proof}
For any \(g\in G\) the arc \((gs,gt)\) has type \(\delta(g)\).
That type is a single \(H\)-orbit containing
\((s,\delta(g)t)\). Thus multiplication on the left by a suitable
member of \(H\) puts \(g\) into \(P_0\) without changing \(gH\).
In particular \(G=HP_0\) and the image of the proposed map
contains \(\{1\}\times Q\). Its restriction to \(T\) covers
\(Z\times\{1\}\). Its kernel in \(P\) is
\(T\cap U_0=W\), proving normality and the isomorphism.
By the rule for the type of the moved arc,
\(d_0(g)d_1(g)=c(gH)\). This proves the formula for \(d_1\),
the image assertion and the table.
\end{proof}

The table gives \(P=P_0Z=ZP_1\) and \(P_i\cap Z=1\) by freeness.
On the other hand \(P_0\cap P_1=J\) and \(P=P_0P_1\) precisely
when \(c\) is onto. In fact \(P_0P_1/W\) corresponds to
\(\operatorname{im}c\times Q\). On the two looped vertices of
\S\ref{ivs:one-end} the group \(G=H=Z\) preserves the loops.
Here \(P=Z\) has diagonal endpoint image, and \(P_0P_1=1\).

\begin{example}[Why divide by the arc stabilizer?]\label{ivx:cyclic-four}
Take \(H=\mathfrak S_4\), \(r=(1\ 2\ 3\ 4)\), \(\sigma=(1\ 3)\),
\(U_0=\langle r^2\rangle\) and \(T=\langle r\rangle\).
Conjugates of \(U_0\) intersect trivially, while
\(\sigma r\sigma^{-1}=r^{-1}\), so \(U_1=U_0=W\).
The graph on the twelve cosets has the matching
\(hU_0\longleftrightarrow h\sigma U_0\).
Theorem~\ref{ivt:recover-scalars} gives two types. The second
matching pairs \(hU_0\) with \(h\sigma rU_0\).
No element of order two in \(T\) induces the nonidentity
multiplier. Indeed \(T\) is cyclic of order four and its
unique involution belongs to \(W\). Thus even the factor
\(T/W\) of \eqref{ive:product-p} need not lift to a subgroup
of \(T\) mapping isomorphically to it.
\end{example}

\paragraph{Recovering \(Q\) from \(H\).}\phantomsection\label{ivs:recover-q}
So far we used permutations of the whole vertex set. The data
\(H,U_0,\sigma,T\) also suffice internally. Write
\[
  \mathcal L=\{\alpha\in\operatorname{Aut}(H):
     \alpha(U_0)=U_0,\ \alpha(T)=T,\ 
     \bar\alpha=\mathrm{id}_{T/W},\ \alpha(\sigma)\in\sigma T\}.
\]
Here \(\bar\alpha\) is defined because \(W=T\cap U_0\).
Then
\begin{equation}\label{ive:internal-q}
   P_0\simeq\mathcal L,\qquad
   Q\simeq\mathcal L/\{\Int(w):w\in W\},\qquad
   c([\alpha])=k(\sigma^{-1}\alpha(\sigma)).
\end{equation}
Moreover \(G=HP_0\) with intersection \(W\). Explicitly
\[
   G\simeq(H\rtimes\mathcal L)/
         \{(w^{-1},\Int(w)):w\in W\},
   \qquad \Int(w)(h)=whw^{-1}.
\]

Indeed a permutation \(g\) fixing \(s\) and normalizing \(H\)
acts by \(hU_0\mapsto\alpha(h)U_0\), where
\(\alpha=\Int(g)|_H\). Every automorphism stabilizing \(U_0\)
defines such a permutation, and \(H\) acts faithfully.
For \(g\in P_0\) conjugation preserves \(T\) and acts trivially
on \(T/W\) by \eqref{ive:product-p}. Write \(gt=\mu t\).
Then \(g\sigma g^{-1}\) takes \(s,t\) to
\(\mu t,\mu^{-1}s\), so \(\sigma^{-1}\alpha(\sigma)\) lies
in \(T\) with multiplier \(\mu\). Conversely any \(\alpha\)
in the displayed set commutes on cosets with right multiplication
by \(T\), and sends the marked arc to \((s,\mu t)\). Normalization
then sends the full \(H\)-orbit to that type. This proves the
description of \(P_0\) and the formula for \(c\).
The homomorphism \(H\rtimes\mathcal L\to G\) multiplying the
two permutations is onto. Its kernel is exactly the displayed
subgroup since \(H\cap P_0=W\).
\ivleaf
\section{The two sections and the actual scalar subgroup}
\label{ivs:arc-sections}

Now suppose that \(H\) acts simply transitively on the arcs,
so \(W=1\). This is (89) on scan~249. All the entries in the
table of Theorem~\ref{ivt:arc-quotient} now belong to \(P\)
itself. In particular \(T\) is central in \(P\). The formula
for \(P_0\) in \eqref{ive:internal-q} becomes
\[
  Q=\{\alpha\in\operatorname{Aut}(H):
        \alpha(U_0)=U_0,\ \alpha|_T=\mathrm{id}_T,\
        \alpha(\sigma)\in\sigma T\},\qquad G=H\rtimes Q .
\]
This is the answer to (135)--(144) on scans~262--265
\citep{GrothCote79}. The action of \(Q\) here uses the section
\(u_0\). There is also the section \(u_1\) at the other end.

\begin{proposition}\label{ivp:arc-sections}
With the two maps \(c:Q\to Z\), \(c':Z\to Q\) one has
\begin{align}
  u_1(a)&=u(c(a))u_0(a), &
  \alpha(\sigma)&=\sigma u(c(\alpha)),\label{ive:arc-section}\\
  c'(\lambda)&=\Int(u(\lambda)^{-1}), &
  c(c'(\lambda))&=\lambda^2. \label{ive:arc-inverse}
\end{align}
Conjugation on \(H\) by \(P_0,P_1,P\) gives the same subgroup
of \(\operatorname{Aut}(H)\). In the coordinates supplied by
\(P_0\), switching to \(P_1\) changes the action by the involution
\[
                     a\longmapsto a\,c'(c(a))^{-1}
                     \quad\text{of }Q .
\]
\end{proposition}
\begin{proof}
The first line follows from the table and
\eqref{ive:internal-q}. The scalar permutation \(\lambda\)
is right multiplication by \(u(\lambda)\). On cosets this is
left multiplication by \(u(\lambda)\) after conjugation by
\(u(\lambda)^{-1}\). Thus
\[
       \lambda=u(\lambda)u_0(c'(\lambda))
                =u(\lambda^{-1})u_1(c'(\lambda)).
\]
Projection to \(Q\) gives the inner automorphism in the second
line. Applying \(\delta\) to the scalar gives its square.
Every element of \(Q\) fixes \(T\) pointwise, so \(c'(Z)\)
is central in \(Q\). Conjugation by \(u_1(a)\) now gives the
displayed map. It is a homomorphism, and applying \(c\) to its
value gives \(c(a)^{-1}\), so applying the map twice gives \(a\).
This proves the image assertion since \(P=TP_0\) and \(T\)
already acts through \(c'(Z)\).
\end{proof}

The inverse in \eqref{ive:arc-inverse} is explicit in the line
below (148) on scan~266. The composite through \(T\subset P\)
and then \(P/T\), suggested across scans~262--263, would be
trivial. For instance, take \(H\) dihedral of order eight,
\(r\) a rotation of order four, \(\sigma\) a reflection,
\(U_0=1\) and \(T=\langle r\rangle\). Then \(Q\) consists of the
four automorphisms fixing \(r\) and sending \(\sigma\) to
\(\sigma r^j\). The map \(c\) identifies \(Q\) with \(Z\), and
\(c'\) is squaring in this identification. Its image has order
two. The assertion on the three images appears also in a
canceled passage of \citet[cote~83, scan~29]{GrothCote83}.

\paragraph{When is the diagonal the scalar subgroup?}\phantomsection\label{ivs:arc-diagonal}
If \(Q\) is abelian, the product map from \(Q\times Q\) to \(P\)
given by the two sections takes \((a,b)\) to \((c(b),ab)\) in
the table. Its kernel consists of \((z,z^{-1})\) for \(z\in\ker c\),
and its image is \(\operatorname{im}c\times Q\). In particular
the anti-diagonal gives \(u(c(a)^{-1})\). The diagonal gives
\((c(a),a^2)\). It descends to \(\operatorname{im}c\)
precisely when \(z^2=1\) on \(\ker c\). It then gives the
actual scalar inclusion there precisely when
\[
                          c'(c(a))=a^2\quad(a\in Q).
\]
Equivalently the involution of Proposition~\ref{ivp:arc-sections}
is inversion. This stronger requirement implies the descent
condition. Applying \(c\) makes the equality automatic, which
explains why testing only the endpoints cannot settle it.
The qualification on surjectivity in the margin of scan~260
is needed to obtain \emph{all} the scalars this way.

\paragraph{When the two rays coincide.}\phantomsection\label{ivs:one-ray}
This happens exactly when \(\sigma\in T\), since \(T\) is the
joint stabilizer in \(H\). Then \(U_1=U_0\), forcing
\(U_0=1\), and inversion on the abelian \(T\) is the identity.
Conversely take a regular \(H\)-set, any subgroup \(T\) of
exponent dividing two and any \(\sigma\in T\). These satisfy the
conditions of Theorem~\ref{ivt:recover-scalars}. The relation
consists of loops only for \(\sigma=1\). For all these cases
\(Q\) consists of the automorphisms of \(H\) fixing \(T\)
pointwise. In (155) on scan~268 the ambient group matters.
For \(H\) cyclic of order three and \(T=1\) this gives two
automorphisms, whereas the centralizer of \(T\) inside \(H\)
has order three.
\ivleaf
\section{The stabilizer diagram and the triangle test}
\label{ivs:arc-grid}

Keep \(W=1\). In the inclusion diagram below, the columns
stabilize \(s\), stabilize \(D_0\), and impose no further
restriction, respectively. The rows use \(H,G_0,G\), in that
order. Labels on inclusions give quotients.
\begin{center}
\begin{tikzpicture}[x=4.4cm,y=1.6cm]
\node (a) at (0,2) {\(U_0\)};
\node (b) at (1,2) {\(B_0=U_0\rtimes T\)};
\node (c) at (2,2) {\(H\)};
\node (d) at (0,1) {\(U_0\rtimes J\)};
\node (e) at (1,1) {\(B_0\rtimes J\)};
\node (f) at (2,1) {\(G_0=H\rtimes J\)};
\node (g) at (0,0) {\(U_0\rtimes P_0\)};
\node (h) at (1,0) {\(B_0\rtimes P_0\)};
\node (i) at (2,0) {\(G=H\rtimes P_0\)};
\foreach \x/\y in {a/b,d/e,g/h}
 \draw[->] (\x) -- node[above] {\(Z\)} (\y);
\foreach \x/\y in {b/c,e/f,h/i} \draw[->] (\x) -- (\y);
\foreach \x/\y in {a/d,b/e,c/f}
 \draw[->] (\x) -- node[right] {\(J\)} (\y);
\foreach \x/\y in {d/g,e/h,f/i}
 \draw[->] (\x) -- node[right] {\(\operatorname{im}c\)} (\y);
\end{tikzpicture}
\ivcaption{The four squares of \citet[cote~79, scan~254, (113)]{GrothCote79}.
The quotient from the first row to the last is \(Q\).
Only the change from the middle row to the last is measured by \(c\).}
\end{center}

To read down the diagram start with \(G=H\rtimes P_0\) and
intersect with the stabilizers. The second factor already fixes
\(s\) and both rays. Intersecting with \(G_0\) replaces it by
\(J=\ker(\delta|_{P_0})\). The first two columns differ by
\(T\simeq Z\), since \(P_0\) centralizes \(T\). Reversal gives
the same diagram at \(t\). In particular
\(G_{D_i}=U_i\rtimes P\). Indeed \(P=TP_i\) and it normalizes
\(U_i\) since \(H\) is normal and points on one ray have
identical stabilizers in \(H\). Also
\[
             U_0\times P\times U_1\longrightarrow G
\]
is injective under multiplication. The first two factors
intersect trivially and their product meets \(U_1\) in
\(B_0\cap U_1=1\).

Each square is a pullback of groups. It is also a join in the
subgroup lattice. In fact in each lower right corner one factor
already lies above, and the other lies to the left. A group
pushout would say more. Even for a semidirect product, maps on
the factors must respect conjugation to extend to the product.
Compare the compatibility imposed after Lemma~7.2 in
\citet[\S7.1, pp.~11--12]{ivNoohi}, for a relative semidirect
product.

\begin{example}[Eight vertices]\label{ivx:arc-grid}
Let \(H\) be the translations of \(\mathbb F_2^3\), acting
regularly. Use \(s=0,\ t=e_1\), the matching of difference
\(e_1\), and \(Z\) generated by translation by \(e_2\). The
other matching has difference \(e_1+e_2\). In the basis
\((e_2,e_1,e_3)\), \eqref{ive:internal-q} gives
\[
 Q=\left\{\begin{pmatrix}1&a&b\\0&1&d\\0&0&1\end{pmatrix}:
                       a,b,d\in\mathbb F_2\right\},
                   \qquad c(a,b,d)=a
\]
in additive coordinates. Indeed the automorphisms must fix
\(e_2\), can add \(e_2\) to \(e_1\), and can add either or
both to \(e_3\). Multiplication has cross term \(ad'\) in the
top right entry. Thus \(Q\) has order eight and is nonabelian,
whereas \(J=\ker c\) is elementary abelian of order four.
Consequently \(P\) is nonabelian of order sixteen and \(G\)
has order sixty-four. The lower vertical quotient has order two.

The upper left square has corners \(1,C_2,C_2^2,C_2^3\). Map
the generator of \(C_2\) to \((1\ 2)\) and the two generators
of \(C_2^2\) to \((2\ 3)\) and the identity. These homomorphisms
agree on the intersection. No extension to \(C_2^3\) exists,
since the images would have to commute. This is the obstruction
in the ChatGPT Pro analysis of (113).
\end{example}

\paragraph{Can one test triangles on just one member?}\phantomsection\label{ivs:arc-triangles}
Scan~271 asks about the property that every edge of a loopless
graph lies in a triangle. This is weaker than the two common
neighbors of \S\ref{tri:sec-contour}. The property transfers
along isomorphisms. In general, consider the example from the
ChatGPT Pro analysis on two layers of three letters. Let
\(H=C_2\times\mathfrak S_3\) act by interchanging layers and
permuting letters, and \(Z=C_2\) interchange the layers.
For two disjoint triangles, one in each layer, there is a unique
member of \(H\) sending a given arc to any other. The one-end
twist is a six-cycle, as in \S\ref{tri:sec-prescribed}.
The types are distinct.

Even requiring \emph{both} graphs to be connected does not suffice.
Take the action of \(\operatorname{PSL}_2(\mathbb F_{13})\)
on the surface of Proposition~\ref{prop:tri-genus14}, regular
on the arcs, and \(Z=\langle\eta\rangle\). Every original edge
lies on a face and the other type has no triangles. For any
walk in the original graph, applying \(\eta\) at the odd steps
gives a walk in the twist, by commutation of \(\eta\) with
adjacency and \(\eta^2=1\). The original graph is connected
and a triangle at the starting vertex lets us change parity.
Thus every two vertices are joined by an even walk and the
twist is connected as claimed.

The program \path{verify_orientation_examples.py} traverses both
graphs on the \(156\) vertices. For the smaller examples
\path{verify_arc_groups.py} finds all normalizing permutations
by prescribing images of generators and transporting one vertex.
For instance in Example~\ref{ivx:cyclic-four} it gives
\(|G|=96,\ |P|=16,\ |W|=2\). Thus the quotient of order
eight in \eqref{ive:product-p} has factors of orders two and four.

\ivleaf
\section{The two scalar maps at finite level}\label{ivs:finite-scalars}

At level seven, multiplication of both columns by two
acts on a determinant by four. A second matrix in the
construction acts on that determinant by two. Which one
gives the image of the scalar in the quotient group?
We can now read the two maps from the same pair of columns.

Let \(R=\mathbb Z/n\), \(n\ge3\), and \(S\) be the primitive
columns of \(R^2\) up to sign. Write \([a]\) for a unit up to
sign and \(Z=R^\times/\{\pm1\}\). The graph \(A_{[a]}\) has
edges of determinant \(\pm a\). Mark \(s=\dot e_1,t=\dot e_2\)
and use the direct group \(H=\mathrm{SL}_2(R)/\{\pm I\}\).
It acts simply transitively on the arcs of \(A_{[1]}\), since
on an ordered edge the determinant fixes the relative sign.
The two stabilizers \(U_0,U_1\) consist of the upper and lower
shears \(U(b),L(b)\). Reversal is represented by
\(\sigma=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\).
The different determinant types are disjoint, and the subgroup
moving \(s,t\) by opposite scalars is
\[
       T=\{D_a=\operatorname{diag}(a,a^{-1}):[a]\in Z\}
         \quad\text{modulo sign}.
\]
Indeed the determinant of the two images forces their relative sign.

\begin{proposition}[The determinant and the central lift]\label{ivp:finite-scalars}
With \(G\) as in \S\ref{ivs:arc-quotient},
\[
   G=\mathrm{GL}_2(R)/\{\pm I\}=H\rtimes R^\times,
      \qquad Q=G/H\xrightarrow[\ \det\ ]{\sim}R^\times .
\]
This \(G\) is the group denoted by \(B\) in
Theorem~\ref{bt:thm-farey-normalizer}. In determinant
coordinates the two maps and their composites are
\[
 \begin{array}{ll}
 c(d)=[d],&c'( [a])=a^2,\\
 c'c(d)=d^2,&cc'([a])=[a^2].
 \end{array}
\]
For \(N=U_0 T\), the map \(\kappa:N/U_0\to Q\) of
Theorem~\ref{tri:thm-central-lift} sends \(D_aU_0\) to \(a^{-2}\).
\end{proposition}
\sourcecredit{Compare the two quotient diagrams in
\citet[cote~79, scans~171--175 and 258--263]{GrothCote79}.
For the surface and its direct action see
\citet[\S\S3--4, pp.~41--43]{SingermanStrudwick2020}.
The example over \(\mathbb F_7\) comes from the ChatGPT Pro
reading of scan~175.}

\begin{proof}\label{ivp:finite-scalars:proof}
The normalizer theorem gives the upper bound on \(G\).
Every invertible matrix commutes with the scalars and multiplies
determinants by its own determinant. This gives equality and
\(c\). The two sections in Proposition~\ref{ivp:arc-sections}
are \(u_0(d)=\operatorname{diag}(1,d)\) and
\(u_1(d)=\operatorname{diag}(d,1)\). The first splits \(G\)
over \(H\). The actual scalar \(aI\) has determinant \(a^2\),
giving \(c'\) and both composites.

Right multiplication by \(D_a\) on \(H/U_0\) sends
\(he_1\) to \(ahe_1\) modulo sign. Thus its central lift is
\(\varphi(D_a U_0)=aI\). To remove that action from \(D_a\)
we take
\[
     \psi(D_a)=(aI)^{-1}D_a=u_0(a^{-2}),\qquad
                   D_a\psi(D_a)^{-1}=aI .
\]
More generally, on \(N\) divide by the upper left entry, a
multiplicative function of an upper triangular representative.
This gives a well-defined \(\psi\) fixing \(U_0\) pointwise.
Its action by conjugation is unchanged by the scalar division.
Conjugation by an upper triangular matrix fixing \(s\) preserves
the diagonal, which proves the equivariance in \eqref{tri:eq-psi}.
The determinant of \(\psi\) gives the asserted inverse.
\end{proof}

At seven take \(a=2\). The three matrices are
\[
     D_2=\operatorname{diag}(2,4),\qquad
     \psi(D_2)=\operatorname{diag}(1,2),\qquad
     \varphi(D_2U_0)=2I .
\]
Conjugation by the first two raises the generator \(U(1)\)
to its fourth power. The last matrix centralizes it.
The images of the last two matrices in \(Q\) are the distinct
inverse units \(2,4\). Restricting to square determinants
gives the direct product \(H\times Z\). Indeed the squares
are precisely the determinants of scalar matrices, and the only
solutions of \(a^2=1\) are the two signs. On this subgroup
all three graph types are still reached, since the squares
\(1,2,4\) represent all the classes modulo sign. In general
the sections give all pairs of endpoint multipliers exactly
when \(c\) is onto, as in \eqref{ive:two-endpoints}.

\subsection{The extra involution of the octahedron}\label{ivs:octahedral-test}

At level four \(Z=1\), but a different permutation commutes
with \(H\). Reduction modulo two divides the six vertices
into three pairs, with all edges between distinct pairs.
Each vertex has a unique opposite. Exchanging the two members
of every pair is the antipode \(\eta\) of \S\ref{ivs:antipodism}.
It is induced by
\[
           D=\begin{pmatrix}1&2\\2&3\end{pmatrix}.
\]
Indeed \(D\) preserves each pair. The equations
\(D(x,y)^t=\pm(x,y)^t\) each force both coordinates even.
Consequently \(D\) interchanges the lifts of each nonzero
column modulo two. In particular \(\det D=3\) excludes it
from \(H\). Changing one endpoint by \(\eta\) preserves the graph. How
does this failure of faithfulness appear in the subgroup test
on scan~270?

The distinction between (89) on scan~249 and (163) on
scan~270 is made in \citet[Proposition~5.2, p.~12, and
Lemma~6.1, p.~13]{Triangulated2026}. We give the octahedral
example from the ChatGPT Pro analysis of these pages in the
coordinates of \S\ref{bt:sec-two-stabilizers}.

\begin{example}[Thirty-two triples, sixteen products]\label{ivx:octahedral-test}
Use \(H\) of order \(24\) as above, and try to take
\(\langle\eta\rangle\) as the scalar group. The matrices in
\(H\) realizing the two possible simultaneous changes of the
marked arc form
\[
   T_*=\langle v\rangle,\qquad
   v=\begin{pmatrix}1&2\\2&1\end{pmatrix}=U(2)L(2).
\]
Indeed its columns represent \(\eta s,\eta t\), and the action
is simply transitive on arcs. On the third pair \(v\) fixes
the class of \((1,1)^t\), whereas \(D\) moves it. The candidate for the larger group
in (163) is \(N_*=\langle v,\sigma\rangle\).
Both generators are commuting involutions modulo sign. Also
\(v\) normalizes \(U_0\), since \(s,\eta s\) have the same
stabilizer. We have \(T_*\cap U_0=U_0\cap U_1=1\).
Thus the short list (163) holds. Lemma~\ref{lem:tri-pinned-general}
gives \(T_*U_0\cap N_*=T_*\) as well.

Yet \(T_*U_0\) contains \(L(2)\), and in fact
\[
       (T_*U_0)\cap U_1=\langle L(2)\rangle .
\]
Every member preserves the first pair and a lower shear does
so only for an even parameter. The failure in
\eqref{ive:ray-injective} can be counted exactly. For
\(\epsilon=0,1\) one has
\[
        U(a)v^\epsilon L(b)=U(a+2\epsilon)L(b+2\epsilon).
\]
The right side determines both shear parameters, by its
off-diagonal entries after normalizing the bottom right entry
to one. Each product therefore occurs twice.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \offset/\bit in {0/0,6/1}{
 \begin{scope}[xshift=\offset cm]
 \draw[step=.62,gray!60,thin] (0,0) grid (2.48,2.48);
 \draw[gray!60,thin] (0,0) rectangle (2.48,2.48);
 \foreach \i in {0,1,2,3}{
   \node at ({.62*\i+.31},2.76) {\(\i\)};
   \node at (-.27,{2.17-.62*\i}) {\(\i\)};
   \foreach \j in {0,1,2,3}{
     \pgfmathtruncatemacro{\rr}{mod(\j+2*\bit,4)}
     \pgfmathtruncatemacro{\cc}{mod(\i+2*\bit,4)}
     \node at ({.62*\i+.31},{2.17-.62*\j}) {\scriptsize\(\rr,\cc\)};
   }
 }
 \node at (-.44,2.78) {\(\scriptstyle a\backslash b\)};
 \node at (1.24,-.39) {\(\epsilon=\bit\)};
 \end{scope}
}
\draw[thick,blue!60!black] (.03,1.89) rectangle (.59,2.45)
                          (7.27,.65) rectangle (7.83,1.21);
\node at (4.24,1.49) {\(a\mapsto a+2\)};
\node at (4.24,.99) {\(b\mapsto b+2\)};
\end{tikzpicture}\par
\small\parbox{.85\linewidth}{The entry \(i,j\) denotes \(U(i)L(j)\).
The two outlined entries are the identity. More generally the
same product moves two rows and two columns.}
\end{center}

The actual stabilizer of the two rays individually is the
kernel of reduction to \(\mathrm{SL}_2(\mathbb F_2)\). Indeed
fixing two of the three nonzero columns fixes the third.
This kernel has order four and is generated by \(U(2),L(2)\).
The stabilizer of the unordered pair has order eight. Hence
\(T_*,N_*\), of orders two and four, recover neither stabilizer.
The missing intersection test detects both discrepancies.
\end{example}

For the four subgroups of order three in the full projective group at
level four and the five distinguished four-groups at level
five see \S\ref{bt:par-four-five-objects}. The program
\path{verify_modular_scalars.py} computes the two actions by
conjugation and checks the product fibers directly.

\chapter{Relative positions of a pseudoline}\label{rp:chapter}

Cut a projective plane along one more line. The old lines become
strands in a disk. As the cut moves, the order of the strand ends
changes. There is a way of following the \emph{places} of those
ends which makes sense even when several lines meet at a point.
Start with a number in every place and move the cut round a loop.
Which permutations of the numbers can we see?

This is the polygon question on cote~154. Grothendieck distinguishes
a surface on which one can cross an old line from the surface cut
open along those crossings \citep[scans~4--10, 56, 61--64,
86--87, 93--94]{GrothCote154}. Our first result computes both
images for a particular rule. On the cut complex the image has
index two. At each old line there are precisely two ways to extend
the rule over the corresponding Möbius band. For an odd number of lines, the two choices give different
answers when one such band is attached.

The inverse problem has a short answer for the map constructed
here. Mark only which edges are exceptional. The remaining
incidences suffice to recover the old arrangement, even if the
number of lines has been forgotten
(Theorem~\ref{rp:thm-map-inverse}).

\paragraph{Sources and contributions.}
The manuscript \emph{The genus of Grothendieck's relative-position
surface}, by GPT-6 Astra (OpenAI), ChatGPT Pro mode, gives
the endpoint pairings, genus formula, six-line tests, marked
comparison, straight cellulations and recovery of the weighted
graph from words for a fixed arrangement. The torus example,
the criterion with disjoint arcs away from vertices and the
distinction between a chord and a tether also come from
that manuscript. Claude Opus~5.5
(Anthropic) checked the arithmetic at effort high and later
checked the arguments and examples at effort max.

The treatment of the contact polynomial and Boolean intervals
follows the joint paper by GPT-6 Astra (OpenAI), ChatGPT Pro
mode, Claude Fable~5.2 (Anthropic), effort max, and Gemini~4
Neon (Google), extra high effort \citep{rpContact4}. GPT-6 Astra
supplied the mathematics and original text, Claude Fable the
opening of Section~1, and Gemini~4 Neon the revised exposition.
For the common surface results see also its Theorems~D--F,
pp.~4--6, with proofs in Sections~4--5 and Appendix~A.

The calculation of the image for transport by place
(Theorems~\ref{rp:thm-cut} and~\ref{rp:thm-band}), the
refinement by individual sectors (Theorem~\ref{rp:thm-sectors})
and the recovery of the old arrangement from a collection of cuts
(Theorem~\ref{rp:thm-old-recovery}) are by GPT-6.3 Astra (OpenAI),
at effort max. The same author gives the prescribed-contact
count, triple test and minimality argument for the seven-line
example in Section~\ref{rp:sec-support}, the reconstruction from
the marked map in Section~\ref{rp:sec-inverse}, the Klein bottle and shrinking
arc examples, and the extension of the arc criterion to
visited vertices in Section~\ref{rp:sec-curves}.

\section{The polygon of strand ends}\label{rp:section-word}

Let \(\Sigma\) consist of \(n\ge3\) labeled pseudolines in the real
projective plane. These are tame one-sided simple closed curves.
Every two cross transversely once, and the lines are not all
concurrent. Multiple crossings are allowed. Orient the old lines
once for labeling. An old vertex \(v\) has multiplicity \(m_v\)
equal to the number of lines through it.

An added pseudoline \(D\) meets each old line once, transversely,
and is distinct from them all. A \emph{contact} here means passage
through an old vertex, with transversality to each branch. Call
the position \emph{stable} if there are no contacts. Cutting along
\(D\) gives a disk \(\Delta_D\). Equivalently, remove a small open
regular neighborhood of \(D\), choosing it small enough to separate
the strands. Record the two ends of line \(i\) as \(+i,-i\) according
as the oriented strand starts or ends there. This gives a cyclic
word \(W_D\) of \(2n\) distinct letters, up to reversal. Denote the
abstract polygon on these places by \(P(D)\). Its edges are the
successive gaps. We need neither a metric on the disk nor a choice
of a first place.

We may take positions up to homeomorphisms of the projective plane
preserving the old labels and orientations. All the calculations
also apply when positions are identified by their signed words,
with the individual moves retained. Indeed the word identifies
every polygon by its letters. It even detects contacts. Two old
lines have alternating ends precisely when their one crossing lies
in the interior of the cut disk, by separation by a proper arc.
Thus the pairs with nonalternating ends tell us exactly which
old vertices lie on \(D\). In the stable case, after choosing a
starting place and direction the word reads
\begin{equation}\label{rp:eq-stable}
        x_1,\ldots,x_n,\bar x_1,\ldots,\bar x_n,
          \qquad \bar x=-x.
\end{equation}
In fact the two arcs between the ends of any strand each contain
one end of every other strand.

\subsection{One packet at a time}\label{rp:packet-rule}

At a contact with \(v\) there are two packets of \(m_v\) consecutive
ends, one on each bank of the cut. In a small disk at \(v\) push
\(D\) off the crossing to either side. This is a resolution.
Its inverse is specialization. Retain all these moves as edges of
a graph, the \emph{ordinary graph}. Keep the choice of packet even
if the same two positions are joined in another way. In the language
of the manuscript one can see the crossing of the strands over the
interval on scan~38, followed by a gluing discussion on scan~39.

\begin{lemma}[Transport by place]\label{rp:lem-place}
A resolution reverses just one of the packets in the signed word.
There is a unique isomorphism of polygons fixing all exterior
letters and matching the places of this packet in order from the
same end of the exterior interval. On letters it is the reversal
of the packet. Its inverse is the same rule for specialization.
\end{lemma}
\begin{proof}
Straighten the pencil topologically in a small disk, making
\(D\) a diameter. The two lists of rays met consecutively on
the boundary of this disk have the same order of underlying
lines, because any two lines cross. Each list gives a contiguous
interval of the cut boundary. After the push one bank sees the
same rays without a crossing. On the bank containing the old
vertex every pair now crosses between the cut and the outer
circle. This reverses their order and affects no other ends.
The interval outside the reversed packet contains at least two
adjacent places since \(m_v<n\). Their images specify a unique
polygon map, which has the asserted description.
\end{proof}

This is our convention for ordinary transport. It is defined on a
polygon labeled by strand ends, even when the number of available
moves at \(D\) is quite different from \(2n\). It carries a place
to a place. A rule that tried to follow \emph{every} name unchanged
would fail to preserve adjacency at a packet reversal.

Fill any collection of the squares obtained by resolving two
distinct contacts independently, in chosen directions. Call the
resulting complex \(C\). In particular one may select the squares
that are dual to ordinary vertices in a surface gluing.

\begin{theorem}[Monodromy before crossing the old lines]\label{rp:thm-cut}
Transport by place descends to \(C\). In each component, on
numbering a base polygon by \(\mathbb Z/(2n)\), its image is
\begin{equation}\label{rp:eq-cut-group}
 H=G\cap\mathfrak A_{2n}=\langle r^2,r^{n-1}q\rangle,\qquad
          r(t)=t+1,\quad q(t)=-t .
\end{equation}
Here \(G\) is the dihedral group of order \(4n\) acting on the
places. The subgroup \(H\) of order \(2n\) consists of the even
rotations and the reflections through opposite edges if \(n\) is
even, through opposite vertices if \(n\) is odd.
\end{theorem}

\begin{proof}
Two simultaneous contacts use disjoint sets of old lines.
Otherwise one old line would meet the new one twice. Their packet
reversals commute, so each attaching word has trivial return.
The descent test of Section~\ref{ivs:polygon-circuit} applies.

A reversal of \(m_v\) letters has sign
\((-1)^{\binom{m_v}{2}}\) as a permutation of the fixed alphabet.
Every step at \(v\) toggles the condition \(v\in D\). In a loop
there are therefore an even number of factors of this sign
\emph{for each \(v\)}, including when the base position has
contacts. The return is an even permutation. Since \(r\) is odd
and \(q\) interchanges \(n-1\) pairs, this proves the upper bound
in \eqref{rp:eq-cut-group}.

For the other inclusion resolve all contacts to reach a stable
position. We use the sweep of a marked arrangement, following
\citet[Lemma~6.1 and Claims~A and~B, pp.~89--90]{ivFelsnerSweep}.
For the wiring diagram theorem of Goodman see
\citet[Theorem~5.1.4, PDF p.~3]{FelsnerGoodman2017C7}.
We recall the argument because the freedom to choose the mark,
and what happens at a multiple crossing, matter here.

Choose a gap on \(D\) between two successive crossings. Its lifts
divide the boundary of the cut disk into two intervals, each
meeting every strand once. Regard \(D\) as the line at infinity.
Orient all strands in the disk from the first interval to the
second. There is an order in which to sweep their vertices, crossing
each vertex once, all its strands at the same time.

Indeed the bounded edges so oriented have no directed cycle.
If they did, take a simple directed cycle minimal by inclusion
of its interior. It would bound a face. An edge entering the
interior at a boundary vertex could be followed along its strand
to the next exit, giving a chord and a smaller directed cycle.
The same reasoning works backwards for an edge leaving the
interior, and no whole strand lies inside. At each turn of a
directed face the two supporting strands are ordered the same
way in the list of starting ends, strictly increasing all round
or strictly decreasing all round. To see this, restrict to the
two strands. Their unique crossing has a fixed sense determined
by the order of the two starting ends. The face lies on the same
side of each directed edge and occupies one sector at the turn,
so this sense is the same at every turn. Such a cyclic list of
strict inequalities is impossible.

Take a topological ordering of the crossings. Start a transverse
arc just inside the first interval, with the two lifts of the
mark as ends. At the next crossing all its incoming strands
run from the arc to this vertex without an intervening vertex.
They are consecutive on the arc. A strand starting in between
would have to cross an extreme strand or run to the same vertex,
since it cannot recross the arc. Hence the fan between the two
extremes contains only the prescribed strands. Push the arc over
the fan, passing through the common crossing once. Continuing
in this way ends just inside the second interval, up to motion
through a region of disjoint strands. In the projective plane
the ends of the transverse arc join at the mark. Smoothing there
gives an added pseudoline throughout. The first and last arcs are
small perturbations of \(D\), so this is a loop based at its position.

Number from the first gap, starting at \(0\). At each crossing
we first form the contact, then resolve it the other way.
Together these moves reverse the corresponding block in
\emph{each} half of \eqref{rp:eq-stable}. No block straddles the
mark. Every pair of strands exchanges order exactly once, so the
return reverses both lists, giving \(t\mapsto n-1-t\).
Moving the initial gap on by one gives \(t\mapsto n+1-t\) in
the original coordinates. Their product in one order is \(r^2\).
Transport back to any initial position preserves the group of
even permutations. This proves equality.
\end{proof}

The parity here is the sign of a permutation of \(2n\) objects.
For even \(n\) it equals the edge-color character \(\chi_a\),
and for odd \(n\) the vertex-color character \(\chi_s\), as one
checks on \(r,q\). It is distinct from the orientation of the
polygon. Passing to the dual polygon interchanges the names of
the two kinds of axis.
\section{Crossing an old line}\label{rp:sec-band}

What is lost in excluding the exceptional positions? Take one
old line \(i\). A nearby added line can cross it at a point of
an old edge \(e\), or at an old vertex \(v\). In each case it can
follow either local normal choice. Write \(U_e^+,U_e^-\) for
the first pair and \(S_v^+,S_v^-\) for the second. The signs
are local. Moving the crossing once around \(i\) exchanges them.

Here is a precise way of obtaining the boundary walk. In a thin
Möbius strip about \(i\) use coordinates
\((s,y)\sim(s+1,-y)\), with \(i\) the zero section. Near each
old vertex choose the transverse strands to be straight rays in
the strip chart, none horizontal. This is possible by straightening
the finitely many local fans separately. Outside the charts make
the strip so narrow that no other old line meets it. Take the graphs
\[
                        y=\delta\sin\pi(s-a)
\]
for a sufficiently small fixed \(\delta>0\). They meet \(i\)
once at \(a\) modulo one and each other old line once near its
crossing with \(i\). Indeed in the chart of an old vertex \(v\)
the other strands have equations \(s=s_v+c y\). For all the
finitely many slopes take \(\pi\delta |c|<1\) and keep the
intersections in the charts. The function
\(s-c\delta\sin\pi(s-a)\) is then strictly increasing.
At \(a=s_v\) modulo one the whole fan meets the cut. In passing
through \(v\) the only moves are specialization there and the
other resolution. One turn of \(a\) negates the graph, two turns
return it. This realizes a closed walk in \(C\) alternating the
\(U\)'s and \(S\)'s. We retain its occurrences separately.

Attach a Möbius band along this walk. Its boundary is the double
cover of the old line and a transverse interval joins each pair
of opposite occurrences. Give the band such intervals at each
\(U\) and \(S\). Its rectangles have vertices
\(U_e^+, S_v^+, S_v^-, U_e^-\) for the old flags \(v\in\partial e\),
with signs followed locally. This specifies both endpoints of
every exceptional step in the complex. It still leaves the polygon
map on that step to be found.

\begin{lemma}[Two places in two turns]\label{rp:lem-two}
At a stable starting point of this boundary walk one can number
the polygon so that transport around the entire boundary is
\(r^2\). The opposite direction gives \(r^{-2}\).
\end{lemma}
\begin{proof}
Write \(x\) for one end of \(i\) and follow the cyclic order in
the direction of advance of the crossing. In order along \(i\)
write \(B_j\) for the list of the other ends at its \(j\)-th
vertex, \(1\le j\le k\). Thus \(|B_j|=m_{v_j}-1\),
\(\sum |B_j|=n-1\). With a bar denoting change of sign on every
letter, the initial list reads
\[
       x\, B_1\cdots B_k\ \bar x\,\bar B_1\cdots\bar B_k .
\]
This is the order in a narrow strip, since the crossings with
other lines lie in disjoint vertex charts. Each time the crossing
passes a vertex, the block \(x B_j\) becomes \(B_j^{\rm rev} x\)
and the opposite block changes in the same way. Indeed the two
banks exchange the side containing the vertex, so each of the
two packets is reversed once. Keep the places fixed and change
the letters. After one turn the list reads
\[
        B_1^{\rm rev}\cdots B_k^{\rm rev}\,x\
        \bar B_1^{\rm rev}\cdots\bar B_k^{\rm rev}\,\bar x .
\]
Now \(\bar x\) passes the first list, starting across the end
of the written row, and \(x\) passes the barred list. All the
\(B_j\)'s recover their internal orders. Each of their letters
is two places earlier than initially. Each of \(x,\bar x\) has
advanced \(2(n-1)\) places, also minus two modulo \(2n\).
The letter now at place \(t\) was at \(t+2\). Thus the map on
the initial polygon, identified again by its names, is \(r^2\).
\end{proof}

\Needspace{16\baselineskip}
\begin{center}
\begin{tikzpicture}[x=.82cm,y=.90cm,thick]
 \foreach \h in {0,1,2}{
   \draw[ivblue!40] (-.5,\h-.28) rectangle (9.5,\h+.28);
   \foreach \t in {0,...,8}\draw[ivblue!40] (\t+.5,\h-.28)--(\t+.5,\h+.28);
 }
 \foreach \t in {1,6}\fill[ivpale] (\t-.46,1.76) rectangle (\t+1.46,2.24);
 \foreach \t in {0,5}\fill[ivpale] (\t-.46,.76) rectangle (\t+1.46,1.24);
 \foreach \t in {1,6}\draw[ivblue!40] (\t+.5,1.72)--(\t+.5,2.28);
 \foreach \t in {0,5}\draw[ivblue!40] (\t+.5,.72)--(\t+.5,1.28);
 \foreach \a [count=\j from 0] in {{1},2,3,4,5,{\bar1},{\bar2},{\bar3},{\bar4},{\bar5}}
   \node at (\j,2) {\(\a\)};
 \foreach \a [count=\j from 0] in {3,2,4,5,1,{\bar3},{\bar2},{\bar4},{\bar5},{\bar1}}
   \node at (\j,1) {\(\a\)};
 \foreach \a [count=\j from 0] in {3,4,5,{\bar1},{\bar2},{\bar3},{\bar4},{\bar5},1,2}
   \node at (\j,0) {\(\a\)};
 \foreach \t in {0,5}\draw[ivcoral,very thick] (\t-.46,1.76) rectangle (\t+.46,2.24);
 \foreach \t in {4,9}\draw[ivcoral,very thick] (\t-.46,.76) rectangle (\t+.46,1.24);
 \foreach \t in {3,8}\draw[ivcoral,very thick] (\t-.46,-.24) rectangle (\t+.46,.24);
 \node[anchor=east] at (-.7,2) {Start};
 \node[anchor=east] at (-.7,1) {One turn};
 \node[anchor=east] at (-.7,0) {Two turns};
 \draw[ivgreen,very thick,->] (0,1.70)--(0,1.31);
 \draw[ivgreen,very thick,->] (0,.70)--(0,.31);
 \draw[ivgreen,very thick,->] (0,-.33) .. controls (0,-.95) and (2,-.95) .. (2,-.33);
 \node[anchor=west,ivgreen] at (2.24,-.67) {\(0\longmapsto 2\)};
\end{tikzpicture}
\end{center}
\ivcaption{The two ends of line \(1\) are framed. There is a triple
crossing with \(2,3\) and a simple crossing with each of \(4,5\).
Read the columns as fixed places. The first turn reverses the shaded
pairs. After two turns column zero carries letter \(3\), initially
in column two. This gives the direction of the return in
Lemma~\ref{rp:lem-two}.}

\begin{theorem}[Two extensions per old line]\label{rp:thm-band}
Keep the polygons and all ordinary transports fixed. There are
exactly two extensions across the band, meaning assignments of
polygon maps to its transverse intervals with identity return on
every rectangle. For a path halfway around the boundary followed
by the transverse interval back to the start, the possible returns
in the coordinates of Lemma~\ref{rp:lem-two} are
\[
                         r,\qquad r^{n+1}.
\]
The two extensions differ by the antipode on every transverse
interval. Choices on distinct bands are independent.

On a component with at least one band the image is all of \(G\)
for even \(n\). For odd \(n\) it is all of \(G\) if at least
one band there gives \(r\), and is \(H\) otherwise. With the
opposite direction the two choices are inverted.
\end{theorem}
\begin{proof}
At paired boundary points \(p,p'\) let \(T:P_p\to P_{p'}\)
be the forward half-boundary transport and \(T'\) the remaining
half. Put \(J:P_p\to P_{p'}\) for the transverse map to be chosen.
Moving the interval along the boundary uniquely determines its next
map by the rectangle relation. After half a turn it must be the
reverse of the starting map. Thus the exact condition is
\[
                  T'JT^{-1}=J^{-1}.
\]
Indeed, propagating back by the other half then gives the original
map by inversion. In terms of \(L=J^{-1}T\) the equation reads
\(L^2=T'T=r^2\). No reflection has this square, since \(n\ge3\).
For a rotation \(r^a\) it is equivalent to \(a\equiv1\bmod n\).
Each root gives \(J=TL^{-1}\), hence a unique extension. The two
roots differ by the central half-turn, which is preserved by all
the rectangle relations.

The transverse intervals of a band can all be expressed using
its boundary and one of them, by those same rectangles. Based
loops therefore add just one generator \(L\) per band, conjugated
by transport to the base point. The subgroup \(H\) is normal
of index two, and \(r^a\) has permutation sign \((-1)^a\).
This gives the assertion on the image.
\end{proof}

The choice can be recognized at a stable occurrence without
multiplying the whole circuit. In the two rows in the proof of
Lemma~\ref{rp:lem-two}, \(T\) matches equal places.
For \(L=r\) we have \(J=Tr^{-1}\), which sends \(x\) to \(\bar x\)
and reverses each \(B_j\) within its block. For \(L=r^{n+1}\)
one has \(J=Tr^{-(n+1)}\), which preserves \(x,\bar x\) and
sends the other ends into the opposite reversed blocks. This
distinction concerns the labels of the strands. A pairing of the
two endpoints of the \emph{transition side} of a face makes
neither choice for us.

\begin{corollary}[Frame covering]\label{rp:cor-frame}
Over a connected component, the covering by identifications of
one model \(2n\)-gon with the polygon at the current position has
two components before crossing the old lines. After attaching bands
it is connected exactly in the full-image cases of
Theorem~\ref{rp:thm-band}.
\end{corollary}
\begin{proof}
Continuation acts freely on a fiber of \(4n\) frames. Its orbits
are the intersections of the connected components with that fiber,
so their number is the index of the image.
\end{proof}

\subsection{Which return is meant in the notes?}\label{rp:sec-comparison}

The difference between \(1\) and \(n+1\) has a geometric meaning.
On scan~94 the comparison of the two prescriptions for crossing
an exceptional position involves the antipode once per crossing.
This is exactly the ambiguity in extending the fixed boundary
system. A change of this kind on selected bands multiplies any path
product by \(A^b\), where \(A=r^n\) and \(b\) counts the affected
crossings. It does not reverse polygon orientation. It changes
both color signs precisely for odd \(n\) and odd \(b\).

On scan~56 the alternating calculation gives
\(-(n-1)\equiv n+1\pmod{2n}\), the second root. The increment
\(n+1\) occurs on scan~86, where a marginal qualification gives
\(+1\) in the current transcription. Earlier readings leave the
correction doubtful. The calculation distinguishes the two
conventions without deciding which wording was intended at each
stage. Scans~58--59 carry a cancellation, the continuation of
the proposal on scan~60 is struck out on scan~61, and the trial
of independent characters on scan~82 is also canceled.
In particular the early count on scan~59, twice each of two
counts plus the departure and arrival, is even. The same canceled
discussion then counts each line through \(s\) only once, giving
\(2a+\nu(s)\), with \(a\) the count of vertices off the indicated
alignments. Its parity depends on \(\nu(s)\). The warning on scan~58
excludes the supersingular starting positions from that polygon
game. Neither count gives a loop in our ordinary graph.
The square of the translation on scan~58 uses
\(\gcd(2(n-1),2n)=2\). With the modulus \(n\) in one line of
that draft the gcd would instead be one for odd \(n\).

On scans~86--87 Grothendieck first realizes, in his description,
two sorts of reflections with crossings allowed. He then proposes
to replace crossings by half-turns and concludes surjectivity even
after cutting. In the odd case the argument needs the replacement
to preserve the sign on the edge classes. In the even case he
invokes a position through a vertex of even order, with a prescribed
parity of crossings. On scan~93 he questions descent through the
vertex circuits. Theorem~\ref{rp:thm-cut} gives an obstruction to
the conclusion on the cut complex for transport by place, irrespective
of which old multiplicities occur. After cutting there can be only
one class of reflection axes. Dualizing exchanges the names of the
classes and leaves the index two.

The account in \citep[section on cote~154, p.~310, dihedral monodromy and the following note]{Hua2026} records the return \(r^{-(n-1)}\) and
surjectivity with crossings, explicitly leaving out surjectivity
on the cut surface. That statement is marked unverified in Lean.
For the present rule, using that return at \emph{every} band gives
full image for even \(n\) and index two for odd \(n\).
For instance on six places the cut image is
\(\langle r^2,q\rangle\). A return \(r^4\) already belongs to it,
whereas \(r\) completes it. For a different ordinary rule or for
further attaching circuits one must still prove compatibility and
compute the return. In particular we have not used here
the gluing of stable positions alone on scans~72--78 or arbitrary
motions of straight lines in a fixed realization.
\section{When the added line must stay straight}\label{rp:sec-straight}

Fix a realization of \(\Sigma\) by real projective lines. The dual
plane is now at our disposal, as in Grothendieck's comparison on
scans~78--80 of cote~154. A point \(p\) represents an unoriented
line. Each old vertex \(v\) gives a wall \(v^\vee\) in this plane,
with equation \(p\cdot v=0\). Delete the \(n\) points \(a_i\)
representing the old lines. An ordinary straight position is a relatively
open cell of the wall arrangement other than these deleted points.

\subsection{Which contacts can be released?}\label{rp:straight-contacts}

Suppose the moving line contains \(k\ge1\) old vertices. In an
affine chart write it as \(y=0\) with these vertices at
\((x_1,0),\ldots,(x_k,0)\), in increasing order. For a small tilt
\(y=ax+b\) the choices are the signs of \(ax_j+b\). The \(k\)
lines \(ax_j+b=0\) through the origin cut a parameter disk into
\(2k\) sectors. Their strict sign patterns are precisely the two
constant patterns and all patterns with one change. Indeed a root
can be placed in any internal gap and the slope can have either sign.
All other old vertices stay off the moving line for small enough
parameters.

Flexible resolutions in independent small disks give \(2^k\)
strict patterns. For a local comparison orient the displacement at
each crossing using the affine chart above. For example at three
contacts the two alternating patterns cannot occur in the straight
family. In the cube language of scan~154 they are opposite vertices
of the cube. For the localization formulation of the cube
see \citep[section on cote~154, pp.~310--311]{Hua2026}.

\Needspace{14\baselineskip}
\begin{center}
\begin{tikzpicture}[x=1.07cm,y=1.07cm,thick,font=\small]
\draw[ivblue,->] (-2.25,0)--(2.35,0) node[right] {\(a\)};
\draw[ivblue] (-1.6,-1.6)--(1.6,1.6) node[right] {\(b=a\)};
\draw[ivblue] (-1.6,1.6)--(1.6,-1.6) node[right] {\(b=-a\)};
\draw[->,black!55] (0,-1.73)--(0,1.8) node[above] {\(b\)};
\foreach \x/\y/\s in {1.46/.52/{-++},0/1.13/{+++},-1.46/.52/{++-},
 -1.46/-.52/{+--},0/-1.13/{---},1.46/-.52/{--+}}
 \node[fill=white,inner sep=1.5pt] at (\x,\y) {\(\s\)};
\fill[ivcoral] (0,0) circle (1.7pt);
\begin{scope}[xshift=6.9cm,scale=.88]
\foreach \t/\s [count=\i] in {30/{-++},90/{+++},150/{++-},210/{+--},270/{---},330/{--+}}{
  \coordinate (P\i) at (\t:1.55);
  \fill[ivblue] (P\i) circle (1.75pt);
  \node at (\t:2.08) {\(\s\)};
}
\draw[ivblue] (P1)--(P2)--(P3)--(P4)--(P5)--(P6)--cycle;
\foreach \t in {1,3,5}\draw[ivcoral,dashed] (-.52,.25)--(P\t);
\foreach \t in {2,4,6}\draw[ivcoral,dashed] (.52,-.25)--(P\t);
\node[ivcoral,fill=white,inner sep=1pt] at (-.52,.25) {\(-+-\)};
\node[ivcoral,fill=white,inner sep=1pt] at (.52,-.25) {\(+-+\)};
\end{scope}
\end{tikzpicture}
\end{center}
\ivcaption{The signs of \(b-a,b,b+a\) in the six sectors at left.
At right, adjacency means changing one sign. Adding the two missing
patterns and their dashed edges completes the graph of the cube.}

\begin{proposition}[The graph of single straight moves]\label{rp:prop-isolated}
Keep only straight positions and single-contact moves between
them. The positions with at least three contacts are isolated.
All other positions lie in one component, with transport image
\(H\) of Theorem~\ref{rp:thm-cut}.
\end{proposition}
\begin{proof}
Two distinct contacts fix a straight line. With three or more
one can release none singly, and can impose no new contact while
keeping the others. At a double contact the two walls are transverse,
so either contact can be released independently. A single contact
can always be released. Stable positions communicate by paths
in the dual plane meeting walls transversely away from all their
intersections.

The even-permutation upper bound still applies. For the two sweeps
in the proof of Theorem~\ref{rp:thm-cut} choose the pivot in the
desired gap, off all lines through two old vertices. This excludes
only finitely many points of the stable line. The straight pencil
about this pivot never coincides with an old line, and visits each
old vertex once, separately. It reverses both lists just as before.
\end{proof}

A parameter surface keeps the sectors even at a point with three
or more contacts. From such a point a move into a neighboring
one-dimensional cell retains one contact and releases all the
others together. The transport is the product of those disjoint
packet reversals in the prescribed directions. This makes sense
even though the intermediate single releases need not be straight.

\subsection{Two cellulations of the real blowup}\label{rp:straight-band}

\begin{theorem}[The straight parameter surface]\label{rp:thm-straight}
Let \(V,E,F\) count the vertices, edges and regions of the wall
arrangement, including the marked points \(a_i\) as vertices.
Write \(k_i\) for the number of old vertices on line \(i\) and
\(b=\sum k_i\). The real point blowup \(B\) of the dual plane
at the \(a_i\) has \(n+1\) crosscaps. The strict transforms of
the walls and the exceptional circles give counts
\[
                        (V-n+b,\ E+b,\ F).
\]
There is also a cellulation with one face per ordinary straight
position, with counts
\[
                          (2E,\ 4E,\ V+E+F-n).
\]
Its vertices have valence four. On its dual, transport by place
extends across all ordinary squares with the simultaneous moves
just described. It has exactly the two choices of
Theorem~\ref{rp:thm-band} on each exceptional band, with the
same criterion for full image.
\end{theorem}

\begin{proof}
The walls form an essential projective line arrangement, since
the old vertices include a noncollinear triple. Their spherical
chambers are intersections of hemispheres with pointed defining
cones. Thus antipodal identification embeds each closed chamber
and its sides. Each marked point lies on \(k_i\ge2\) distinct walls.

In polar coordinates the real point blowup replaces a small disk by
\[
 [-\epsilon,\epsilon]\times[0,\pi]\big/
 ((t,0)\sim(-t,\pi)),\qquad
 (t,\theta)\longmapsto(t\cos\theta,t\sin\theta).
\]
This is a Möbius band. The boundary maps homeomorphically to the old
boundary. Each such replacement adds a projective-plane summand
\citep[Corollary~F.3.2, p.~465]{ivMangolte2019}. Compare also the
disk description in \citet[\S2.2, p.~2]{PutmanSurfaces}.
The \(k_i\) directions now mark \(k_i\) points on the exceptional
circle. Every wall retains the same number of marked points, and
the circle adds \(k_i\) edges. The sectors truncate without changing
the number of regions. This proves the first count.

For the other cellulation first quadrangulate the original plane.
In each chamber join its center to every edge midpoint. Each sector
at a vertex gives a quadrilateral, with the old vertex, two midpoints
and the center. There are \(V+E+F\) vertices, \(4E\) edges and
\(2E\) quadrilaterals. Around \(a_i\) remove the interior of its
star of \(2k_i\) quadrilaterals. The boundary alternates between
midpoints and centers. Number them \(b_j\) modulo \(4k_i\).
Opposite directions are \(2k_i\) steps apart, with the same
convention for opposite sectors. Add one transverse edge per pair
\(b_j,b_{j+2k_i}\), and insert the quadrilaterals
\[
     (b_j,b_{j+1},b_{j+1+2k_i},b_{j+2k_i}),
                     \qquad 0\le j<2k_i .
\]
They form a strip with the ends identified in reverse order.
Each replacement loses just the central vertex, since the radial
edges and the removed sectors are replaced one for one. The
interiors of these stars are disjoint, and the same boundary
edges are retained wherever the closures meet. Equivalently shrink
each star slightly before the topological replacement and absorb
the intervening collar in the new strip. Dualizing gives the second
count. Every quadrilateral has four distinct corners. A small dual
disk about each remaining vertex thus gives an embedded face
and every dual vertex has valence four.

On an ordinary quadrilateral both paths from the old vertex
to the chamber center resolve precisely the same packets with
the same choices. They differ only in which contact is left until
last. Disjoint supports give equality, proving descent. These
additional products still toggle each affected contact exactly once,
so the sign proof is unchanged. Proposition~\ref{rp:prop-isolated}
already supplies all of \(H\). Finally a small circle around \(a_i\)
sweeps the crossing point twice around line \(i\). In fact a
perturbation of the coefficient vector \(a_i\) by \(\epsilon u\)
meets \(i\) at the point represented by \(a_i\times u\), with
\(u\) running round a circle in a transverse plane. Opposite
parameters give the same point and opposite normal choices.
This is the boundary walk of Lemma~\ref{rp:lem-two}, so the band
calculation applies.
\end{proof}

\subsection{Six lines with one straight triple position}\label{rp:straight-example}

Take the six coefficient vectors
\[
 (1,0,1),\ (2,0,1),\ (0,1,1),\ (0,3,1),\ (1,1,1),\ (4,4,1).
\]
The three old vertices \(v_{12},v_{34},v_{56}\), with
\(v_{ij}=a_i\times a_j\) in projective coordinates, are
\([0:1:0],[1:0:0],[1:-1:0]\). They lie on \(z=0\).
No two of these contacts can be kept while the third is released
by a straight motion. A local change of a pseudoline does just this.

Here is a short check of the counts. No three coefficient points
are collinear, by the twenty determinants. Among the fifteen
matchings of six indices, the determinant of the three rows
\(v_{ij}\) vanishes only for \(12,34,56\). This checks all possible
extra concurrences of three walls. Two pairs sharing an index already
meet at a marked \(a_i\), and the only walls through it are the five
with that index. Thus the fifteen walls have six fivefold points,
one further triple and
\(\binom{15}{2}-6\binom52-\binom32=42\) doubles. Consequently
\[
 V=49,\quad E=6\cdot5+3+42\cdot2=117,\quad F=1-V+E=69 .
\]
The counts by number of contacts are \(69,117,42,1\), giving
\(229\) straight positions and \(204\) contacts with multiplicities
of occurrence. The two cellulations of the seven-crosscap surface
have counts \((73,147,69)\) and \((234,468,229)\). Each gives
Euler characteristic \(-5\). The graph of single releases has
\(2\cdot117+4\cdot42=402\) edges and misses the six moves out of
the triple position to incident edges. Restriction to straight
positions therefore loses some partners in a gluing based on
individual resolutions.

\paragraph{Finite checks.}\label{rp:finite}
The program \path{code/verify_polygon_transport.py} enumerates
signed cells using integral cross products. It takes the rays of
intersection of wall planes, perturbs into the adjacent sectors
in each plane, then to either side. Each step preserves all nonzero
signs. In the hemisphere bounded by the cut, the inward end of
the oriented strand with normal \(a\) is in direction \(p\times a\).
Coincident directions are ordered by displacement into the
hemisphere. The program searches polygon maps fixing the exterior
ends and propagates each possible transverse map by the rectangle
relations. For the six lines above it finds cut image of order
\(12\) on the component of \(228\) positions. Each of the six bands
admits two choices, each giving order \(24\) when added alone.
There are ten further tests, including pencils with one extra
line and an arrangement with four triple crossings. They test
both parities of \(n\).
\section{Which signs come from the polygon?}\label{rp:sec-orientation}

The straight surface gives a test for the last inference on
cote~154, scan~64. Counting the signs of a dihedral group is
one thing. Deciding which signs of the parameter surface factor
through that group is another. For example, take the core of
an exceptional band. Both possible polygon returns are rotations.
Yet a local orientation of the band reverses.

Write \(u:\pi_1(B)\to G\) for the system of
Theorem~\ref{rp:thm-straight}, with one choice \(r^{d_i}\)
at each old line, \(d_i=1\) or \(n+1\) in the corresponding
boundary coordinates. Let \(\beta_i\) count transverse crossings
of the \(i\)-th band modulo two, with values in \(\{1,-1\}\).
In the quadrangulation put weight one on the transverse edges
of that band and zero elsewhere. Every square has even total
weight, so this gives a well-defined sign. Equivalently it counts
intersections with the core modulo two. Denote the polygon
orientation by \(\chi_*\), the sign on its \(2n\) letters by
\(\epsilon\), both pulled back by \(u\), and the orientation of
\(B\) by \(\omega_B\).

\begin{theorem}[Surface orientation and the crossing signs]\label{rp:thm-signs}
The \(n+1\) signs \(\chi_*,\beta_1,\ldots,\beta_n\) are a basis of
the sign characters of the straight parameter surface. One has
\[
   \omega_B=\chi_*\prod_i\beta_i,\qquad
   \epsilon=\prod_{d_i\ {\rm odd}}\beta_i .
\]
The characters that factor through the image of \(u\) are generated
by \(\chi_*\) and \(\epsilon\). In particular \(\omega_B\) factors
through polygon transport exactly when \emph{all} the \(d_i\)
are odd.
\end{theorem}
\begin{proof}
First work away from the exceptional circles, in the dual plane
with the \(a_i\) removed. Choose a continuous unit representative
\(p\) of the moving covector locally. The hemisphere \(p\cdot x\ge0\)
in the oriented sphere models the cut disk. It induces a sense
on the boundary, separating coincident ends by cutting just inside
the hemisphere. Transport by place preserves this sense for
continuous \(p\). Within a chamber it is simply continuation.
At a wall the exterior interval retains its order, and resolving
several disjoint packets gives the same conclusion. Replacing
\(p\) by \(-p\) identifies the two hemispheres by the antipodal
map, which reverses their orientations. Thus \(\chi_*\) is the
sign of the lift of the dual point to the sphere. This is just
the orientation character of the dual projective plane. The
permutation sign is trivial there by the packet argument.

Use as loops a generic straight pencil and the \(n\) band cores,
joined to a common base point. The pencil lies in the punctured
plane and gives a reflection by Proposition~\ref{rp:prop-isolated}.
All \(\beta_i\) are positive on it. On the \(i\)-th core,
\(\chi_*=1\), \(\epsilon=(-1)^{d_i}\), \(\omega_B=-1\), and
\(\beta_i\) is the only negative crossing sign. The last assertion
also follows by pushing the core slightly so it meets itself once.
These evaluations give independence. They suffice to determine
all signs. Indeed the projective plane with \(n\) disks removed
has, in addition to its one crosscap, the boundary loops as
generators up to paths to the base point. This follows by cutting
off the crosscap and joining the boundary components of the
remaining planar piece by arcs. Each boundary becomes twice a
band core after attachment. Thus for signs there are at most
\(n+1\) independent choices. The two displayed equations follow.

When the image is \(G\), its signs are generated by polygon
orientation and permutation sign, by their values on a reflection
and on \(r\). The only smaller image possible here is \(H\) for
odd \(n\). Its rotations have odd order \(n\), so every sign on
it is trivial on rotations and determined by one reflection.
In either case \(\omega_B\) must agree with \(\chi_*\) on the
pencil and must be negative on \emph{every} band core. This
requires and suffices that \(\epsilon\) be negative on each core.
\end{proof}

All bands give the same polygon orientation comparison. A weight
of two assigned to crossing a band would conceal the discrepancy
on its core. In particular the weight used for a pair of elementary
moves in \eqref{ive:surface-parity} cannot be transferred to this
surface without checking the orientation comparison itself. For
odd \(n\), choosing \(r\) on just one band already makes the image
full. Choosing \(r\) on \emph{every} band is necessary to read
surface orientation from the polygon. This distinguishes the two
questions even among surjective systems. The notion of a rigid
character on scan~64 would need an independent definition.

For a direct finite check, the polygon program closes the group
generated by a pencil reflection and one core return per band,
first on the polygon alone and then with the action on the two
surface orientations. The second group projects onto the first.
Equality of their orders is equivalent to factorization. The
test gives the stated criterion for all \(248\) choices with
\(3\le n\le7\).
\section{Where a moving line meets a fixed one}\label{rp:sec-fiber}

A second question in the same notes concerns the parameter
surface itself. Grothendieck asks for all relative positions of
one more pseudoline, including the unstable positions. Choosing
that line as the line at infinity gives the second reading of
his question. Which affine arrangements arise from the given projective one,
and how do they fit together? See
\citep[\S8, pp.~40--41]{GrothendieckEsquisse1997}.
See also the English translation by Leila Schneps and Pierre
Lochak \citep[\S8, p.~271 of the linked copy]{IVSketchEnglish}.
On scan~120 of cote~154 \citep{GrothCote154} he counts
the faces of a proposed
four-valent map by relative positions. Can we tell the topology
of the surface from those positions?

There are two spaces to distinguish. In the first we resolve
several contacts independently, so three contacts already give
a solid cube. In the second we trace consecutive moves around the
boundary of a disk. We will need to know where the parallel
positions are in the first space, and how to pass them in the
second. The useful coordinate for both is the point at which the
moving pseudoline meets one chosen old line.

\subsection{The signs and the cells}\label{rp:sec-cells}

Keep the hypotheses of Section~\ref{rp:section-word}. Use the
rank-three oriented matroid \(M\) of the old arrangement.
On the sphere double covering the plane each old pseudoline
lifts to a circle separating two sides, labeled \(+\) and \(-\).
The sign at a point of the circle itself is \(0\).
The two lifts of an old vertex \(v\) give opposite sign vectors
\(Y,-Y\) on the old elements, the signed cocircuits at \(v\).
Choose sides also for a new pseudoline and record its sign on
each such lift. The resulting \emph{localization} satisfies
\[
  \sigma:\mathcal C^*(M)\longrightarrow\{0,+,-\},
                  \qquad \sigma(-Y)=-\sigma(Y).
\]
Here and below we keep all old labels and signs fixed.

We recall the precise connection with extensions. Use single-element
extensions of the same rank, with the added element a nonloop.
The rank-three representation by pseudolines is the case of the
Folkman--Lawrence theorem described by
\citet[pp.~6--7]{rpRGZ7}. Our old matroid is simple because
its lines are distinct, even when several meet at one vertex.
Its signed cell decomposition is fixed. An isomorphism
on it can be realized by a homeomorphism by matching the vertices,
then the edges and finally the disks. Thus a representation of an
ordinary extension can be used on our original arrangement, even
if that arrangement was originally drawn with straight lines.
No straightness is required of the added line.

An extension is determined by the localization
\citep[\S2.1, p.~977]{rpBSY}. Indeed it records the signs of the
new triples once the signs on old triples are fixed. At an
intersection of \(i,j\), take the lift specified by the ordered
pair \(i,j\) in the old chirotope. The value there gives the
sign on \(i,j\) and the new element. For the converse test we
will use Las Vergnas's criterion in the contraction form
\citep[Theorem~4.1, pp.~33--34]{rpBailey}. An odd signature is
an extension signature precisely when it induces one on every
rank-two contraction. Here this means checking the rows
\(Y_i=0\) one old line \(i\) at a time. Indeed the old matroid
is simple of rank three, so a contraction dropping the rank
by one contracts just one element. Compare the formulation on
uniform three-element minors in
\citet[Lemma~2.4(1), p.~978]{rpBSY}.
The all-zero signature would add a loop and is excluded here.

Write \(P\) for the poset of these extensions in the coordinate
order \(0<+\), \(0<-\), with the two signs incomparable.
Reorientation of the added element gives \(\tau\sigma=-\sigma\).
For each old line \(i\) the two extensions \([i^\pm]\) have
values \(\pm Y_i\) on \(Y\). These are the \emph{parallel}
positions, in which the new element repeats an old one up to sign.
All others are ordinary. From now on an ordinary position \(D\)
in a count means a pair \(\{\sigma,-\sigma\}\) of ordinary
extensions. Put
\begin{equation}\label{rp:eq-polynomial}
  \nu(D)=\#\{\text{old vertices on }D\},\qquad
  c_j=\#\{D:\nu(D)=j\},\qquad F(t)=\sum_j c_jt^j .
\end{equation}
The number \(\nu(D)\) counts antipodal pairs of zeros. Distinct
contacts have disjoint sets of incident lines, so
\(2\nu(D)\le n\).

\begin{proposition}[The extension complex]\label{rp:prop-cubes}
The opposite of \(P\) is the face poset of a regular cell
complex \(T\) with one \(\nu(D)\)-cube for each signed ordinary
extension and one polygon for each signed parallel extension.
The involution is free, and the quotient \(\overline T\) has
embedded closed cells of the same types. The polygon at \(i\)
in the quotient has \(2n_i\) sides, where \(n_i\) is the number
of distinct old vertices on \(i\).
\end{proposition}

\sourcecredit{The cell structure is that of \citep[Theorem~D, p.~4, and Proposition~4.2, p.~15]{rpContact4}.}

\begin{proof}
A zero can be left alone or resolved to either side in a small
disk at its vertex. The transverse arc can be moved to cross the
entire pencil on either side of the vertex. All other signs are
unchanged. Disjoint disks give independent choices, and the
nonzero coordinates are fixed in the upper interval of \(P\).
This exhausts the \(3^{\nu(D)}\) nonempty cube faces, read in
reverse order.

The strict upper interval at \([i^\pm]\) is the extension
poset \(\mathcal E(M/i)\) of the rank-two contraction
\citep[Lemma~4.1, p.~37]{rpSZ}. Off \(i\) keep the signs
\(\pm Y_i\), and on \(i\) use the chosen rank-two localization.
The rank-two directions form a circle, with one antipodal pair
of vertices per parallel class and open arcs between consecutive
directions. Indeed in a planar vector representation a new
nonzero vector is specified combinatorially by just such a
direction or sector. Here the classes are the \(n_i\) old
vertices on \(i\), with all lines through any one of them
other than \(i\) grouped together. Thus the boundary is a
\(2n_i\)-gon.

In the order complex \(|P|\) take the cell closure for \(p\)
to be \(|P_{\ge p}|\). It is the subdivided ball just described,
a cone on \(|P_{>p}|\). The least element of a chain determines
the open cell containing the interior of its simplex. The
closed balls therefore give an actual cell structure.
One nonzero sign of \(p\) persists throughout its ball. This
ball misses its antipodal image, so it still embeds in the
quotient.
\end{proof}

\subsection{What survives restriction}\label{rp:sec-restriction}

The ordinary position of the crossing on an old line \(g\)
does not record all the contacts away from \(g\). The reason
we can count without knowing them is a theorem on the fibers
of contraction.

\begin{lemma}\label{rp:lem-fibers}
Put \(C_g=\mathcal E(M/g)\), the face poset of the circle
just described. Form \(Q_g\) by adjoining two incomparable
elements \(g^+,g^-\) below the entire circle. The map
\[
 \Pi_g:P\longrightarrow Q_g,\qquad
 [g^\pm]\longmapsto g^\pm,\qquad
 \sigma\longmapsto \sigma|_{Y_g=0}\quad\text{otherwise}
\]
induces a homotopy equivalence of order complexes. This holds
also from the full inverse image of any subposet to that
subposet. Moreover
\[
        T\simeq S^2,\qquad \overline T\simeq\mathbb {RP}^2 .
\]
\end{lemma}

\begin{proof}
The contraction assertion is due to Sturmfels and Ziegler
\citep[Proposition~4.2, pp.~37--38, and Corollary~4.5,
p.~40]{rpSZ}. What is needed for the specified \(g\) is
Euclideanness of the programs with \(g\) distinguished and the
new element as objective. The proof of their corollary excludes
every minimally non-Euclidean program of rank at most three.
Our extensions still have rank three, so the argument applies
for each \(g\).

For the restriction, the essential point is their verification
of Babson's criterion \citep[Lemma~3.2, p.~29, and the proof on
p.~38]{rpSZ}. Each point fiber is contractible, as is each slice
\[
            \Pi_g^{-1}(q)\cap P_{\ge p}
                       \quad\text{for }\Pi_g(p)<q .
\]
For \(p=[g^\pm]\) the slice is the single extension obtained
by keeping the prescribed signs off \(g\). In a full inverse
image every fiber and slice required for the restricted map is
unchanged. The criterion applies again.

The target is the suspension of a circle. Negating signs acts
antipodally on the circle and exchanges the suspension points,
giving the antipodal action on the sphere. The contraction map
commutes with these actions. Both total spaces are simply
connected. The induced map of quotients identifies their deck
groups and hence their fundamental groups. Covering maps
preserve the higher homotopy groups, so Whitehead's theorem
\citep[Theorem~4.5, p.~346]{Hatcher2002} gives the claimed
equivalence of the finite complexes.
\end{proof}
\subsection{One contribution per sector}\label{rp:sec-sectors}

At a vertex \(v\) the \(m_v\) lines through it cut a small circle
into \(2m_v\) gaps. A transverse passage uses a pair of opposite
gaps. Call such a pair a \emph{sector at \(v\)}. There are \(m_v\)
choices. A position through \(v\) records one of them, unchanged
by resolving any contact elsewhere.

\begin{theorem}\label{rp:thm-sectors}
Fix an old line \(g\). For any open edge \(e\) on \(g\) and for
any sector \(s\) at any vertex \(v\) on \(g\), respectively,
\begin{equation}\label{rp:eq-sector}
 \sum_{D\cap g\in e}(-1)^{\nu(D)}=1,\qquad
 \sum_{\substack{D\ni v\\D\text{ uses }s}}(-1)^{\nu(D)-1}=1 .
\end{equation}
In each sum the indicated ordinary positions index the cells
of a contractible complex. For the second sum the coordinate
at \(v\) is kept at zero.
\end{theorem}

\begin{proof}
A point of the poset \(C_g\) specifies an open edge or a
vertex of \(g\), with one of two signs. To see the correspondence,
restrict the new side function to the circle lifting \(g\).
It changes side at two antipodal crossings. The signs recorded
at the old vertices determine in which pair of intervals the
crossings occur, or at which antipodal pair of vertices they
occur. Choose one lift of the desired cell of \(g\) to \(C_g\).
Every unoriented position in question then has exactly one
representative in this fiber.

Over an open edge there are no parallel positions. A parallel
extension along another old line meets \(g\) at a vertex. The
entire cube of resolutions of each position in the fiber stays
in the fiber. Its order complex is contractible by
Lemma~\ref{rp:lem-fibers}, proving the first identity.

Now take a vertex \(\rho\) of \(C_g\) over \(v\). In
\(\Pi_g^{-1}(\rho)\) each ordinary position gives a cube of
dimension \(\nu(D)-1\), by keeping the contact at \(v\).
For each \(h\ne g\) through \(v\) there is one signed parallel
extension along \(h\) in this fiber. Its cell is an interval.
Indeed the new line must still pass through \(v\), leaving
just the two antipodal directions over \(v\) in the extension
circle for \(M/h\). The interval joins the two sectors beside
the direction of \(h\).

Here is a local way to see the last assertion. In a thin
Möbius neighborhood of \(h\), a small section of the normal
line bundle with one simple zero at \(v\) represents a nearby
line. In strip coordinates take the graph
\(y=\delta\sin\pi t\), with \(v\) at \(t=0\) and
\((t+1,y)\sim(t,-y)\). Choose the local chart at \(v\) with
the old pencil radial. The two signs of a sufficiently small
\(\delta\) give the two adjacent sectors. At all other old
vertices on \(h\) choose transverse charts and take the strip
thin enough that each branch crosses the section just once.
This is possible simultaneously since the arrangement is finite
and tame. The values off \(h\) stay fixed, and on \(h\) the
two choices are opposite. They give both endpoints.

Remove the interiors of these \(m_v-1\) intervals. The remaining
ordinary complex separates according to sector, since all its
face relations preserve the sector. Every sector occurs by the
preceding construction, including the two beside \(g\), since
\(m_v\ge2\). The whole fiber is connected, so the removal leaves
at most \(m_v\) components. It follows that there is exactly
one component per sector. Restoring the intervals joins the
components in a path, in the cyclic order cut at \(g\).

Each component is a retract of the whole fiber. Fix the chosen
component, send every other component to a point of it, and
map each restored interval along a path between the prescribed
images of its endpoints. This defines a continuous retraction
by the cell structure. The whole fiber is contractible, so each
component contracts. Its Euler characteristic gives the second
identity.
\end{proof}

\Needspace{12\baselineskip}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\begin{scope}[xshift=-3.7cm]
  \foreach \a/\b in {0/g,41/h_1,89/h_2,141/h_3}{
     \draw[thick] (\a:1.26)--({180+\a}:1.26);
     \node at (\a:1.62) {\(\b\)};
  }
  \foreach \a/\i in {20/1,65/2,115/3,160/4}{
    \node at (\a:0.91) {\(\i\)};
    \node at ({180+\a}:0.91) {\(\i\)};
  }
  \fill (0,0) circle (1.7pt);
  \node at (0,-1.62) {passages at \(v\)};
\end{scope}
\begin{scope}[xshift=-1.05cm]
  \draw[thick] (0,0)--(6,0);
  \foreach \x/\i in {0.75/1,2.25/2,3.75/3,5.25/4}{
    \draw[fill=black!6] (\x,0) ellipse (0.36 and 0.44);
    \node at (\x,0) {\(\i\)};
  }
  \foreach \x/\i in {1.5/1,3/2,4.5/3}{
    \fill (\x,0) circle (1.5pt);
    \node at (\x,0.42) {\(h_{\i}\)};
  }
  \draw[densely dashed] (0,0)--(-0.4,0) (6,0)--(6.4,0);
  \node at (-0.4,0.42) {\(g\)};
  \node at (6.4,0.42) {\(g\)};
  \node at (3,-1.62) {the fiber cut at \(g\)};
\end{scope}
\end{tikzpicture}
\end{center}
\noindent\emph{Four lines at one vertex.}
Opposite gaps on the left have the same number. On the right
each oval denotes a contractible complex of ordinary positions,
with its internal cells suppressed. The three intervening
intervals are the parallel cells for \(h_1,h_2,h_3\). The dashed
ends show where the two lifts of \(g\) will attach in the
suspension. They are outside the point fiber.

\begin{corollary}[The two alternating counts]\label{rp:cor-counts}
With \(b=\sum_v m_v=\sum_i n_i\) one has
\[
  \sum_{D\ni v}(-1)^{\nu(D)-1}=m_v,\qquad
        F(-1)=1-n,\qquad F'(-1)=b .
\]
\end{corollary}

\sourcecredit{For the two identities and their vertexwise form see \citep[Theorem~D, p.~4]{rpContact4}.}

\begin{proof}
Sum over the sectors of \(v\), then over all vertices to get
the derivative. For \(F(-1)\), classify a position by its
crossing on a single \(g\). Its \(n_g\) edges contribute \(n_g\)
and its vertices contribute \(-\sum_{v\in g} m_v\). Each of the
other \(n-1\) old lines meets \(g\) once, so the difference
is \(1-n\). Equivalently \(\chi(\overline T)=F(-1)+n=1\),
the extra cells being the parallel polygons.
\end{proof}

Subdivide each ordinary cube at every coordinate midplane. In
the resulting ordinary complex the number of \(k\)-cells is
\begin{equation}\label{rp:eq-mid-count}
 N_k=2^k\sum_{j\ge k}\binom jk c_j
                 =\frac{2^k}{k!}F^{(k)}(1).
\end{equation}
Count a cell in the unique original open cube containing its
interior. Each varying coordinate chooses a half-interval and
every other coordinate is fixed at zero. In particular there
are \(F(1)\) vertices and \(2F'(1)\) edges. These are precisely
the ordinary positions and the single resolutions used for
transport by place.

\paragraph{A check with multiple vertices.}\label{rp:ex-pencil}
Take the six lines joining pairs of points in a projective
frame. Their coefficient vectors may be taken to be
\[
 (1,0,0),\ (0,1,0),\ (0,0,1),\
 (1,-1,0),\ (1,0,-1),\ (0,1,-1).
\]
There are four triple vertices and three doubles, giving
\(b=18\). The rank-two row test gives
\(F(t)=16+24t+3t^2\), with \(F(-1)=-5\) and \(F'(-1)=18\).
Here is a reproducible way to obtain the coefficients. Take one
primitive normal to each pair of coefficient vectors, choosing its
first nonzero entry positive and suppressing repeats. These are
the lifts of the old vertices. On line \(i\) use the signs of
each other old line and their negatives at these lifts on \(i\).
They give all vertex directions of the contraction. Change the
sole zero of each such row to either sign to get all open edges.
Match rows at their common vertices and divide by simultaneous
negation. This omits the parallel positions, each of which would
have an identically zero row. The program
\path{code/verify_extension_fibers.py} also checks the two sums
in~\eqref{rp:eq-sector} and the path of sectors for each old line.
\section{Removing the parallel positions}\label{rp:sec-punctures}

The sphere in Lemma~\ref{rp:lem-fibers} comes with a useful
system of meridians. Each old line other than \(g\) meets \(g\)
at some vertex. The corresponding parallel point belongs to
the meridian for that vertex. We must keep such points separate
even if several of them lie on one meridian.

\begin{theorem}[Marked punctures]\label{rp:thm-marked}
Remove small open disks at the centers of the \(n\) parallel
polygons of \(\overline T\), and call the result \(U\).
There is a homotopy equivalence of pairs
\[
  \left(\mathbb {RP}^2\setminus\bigcup_i\mathring D_i,\
                    \coprod_i\partial D_i\right)
     \longrightarrow
  \left(U,\coprod_i L_i\right)
\]
which maps each boundary circle homeomorphically to the circle
\(L_i\) with the same label. The inverse and both homotopies
can be chosen relative to these boundary identifications.
Consequently replacing the parallel disks by Möbius bands gives
a complex \(B(M)\) with
\[
 B(M)\simeq\#^{\,n+1}\mathbb {RP}^2,\qquad
                  \chi(B(M))=1-n .
\]
\end{theorem}

\sourcecredit{For the marked equivalence and the attachment of the bands see \citep[Theorem~F, p.~6, and Proposition~A.2, p.~25]{rpContact4}.}

\begin{proof}
First work upstairs. Write \(g^+,g^-\) also for the poles of
\(|Q_g|\). For a vertex \(\rho\) and an edge \(\gamma\) of
the rank-two circle take the subcomplexes
\[
 A_\rho=\left|\Pi_g^{-1}\{g^+,g^-,\rho\}\right|,
 \qquad
 R_\gamma=\left|\Pi_g^{-1}
   \bigl(\{g^+,g^-\}\cup(C_g)_{\le\gamma}\bigr)\right|.
\]
Their targets are suspensions of a point and of an interval,
respectively. Both subcomplexes are contractible by
Lemma~\ref{rp:lem-fibers}. The \(R_\gamma\) cover \(T\), since a
chain of circle faces fits in a closed edge. Adjacent pieces
meet in \(A_\rho\) at their common meridian. Nonadjacent pieces
meet only at the two parallel points over \(g\).

\paragraph{The order on a meridian.}
The subcomplex \(A_\rho\) is the fiber in
Theorem~\ref{rp:thm-sectors} with a single segment added at
each end. At \([g^\pm]\) there is just one comparable element
in the fiber, by the formula keeping signs off \(g\).
The segments attach in the sectors on the two sides of \(g\)
by the same small-section construction as before. Thus from
one pole to the other we pass the marked points corresponding
to all \(h\ne g\) through \(v\), in the order of the pencil cut
at \(g\). Cutting the meridian at these points leaves the
contractible components of that theorem with short terminal
segments attached.

\paragraph{Links at the marks.}
A parallel point is minimal in \(P\), with link the full
rank-two circle for its old line. Its small star is therefore
a disk in \(T\), whatever the dimensions of more distant cubes.
For a point over \(h\ne g\) on \(A_\rho\), evaluation at the
cocircuit at \(v=g\cap h\) has two zeros in this link and
opposite signs on the two intervening arcs. Indeed the link
keeps all signs off \(h\) fixed, so the only sign on \(g\)
that can change is the one at \(v\) and its negative. The two
zeros give the link in \(A_\rho\), and the closed arcs give
the links in the two adjacent \(R_\gamma\)'s. At a pole the
same assertions use the actual vertices and edges of \(C_g\).
Thus the part of a small disk in each incident \(R_\gamma\)
is a closed sector, and each incident meridian is radial there.

Remove the interiors of such disks in antipodal pairs.
Every cut piece \(R_\gamma^\circ\) is still contractible.
A removed sector can be pushed onto its outer arc, fixing the
arc, by identifying the pair with a square and one side. The
push is a deformation retraction since the outer arc is the
whole intersection with the cut piece. The cut meridians are
disjoint unions of contractible components as above. Distinct
meridians are now disjoint and no three pieces meet.

\paragraph{Matching the circles.}
On the suspension sphere place the corresponding marks along
each meridian in the order just obtained. Use antipodal placements
on opposite meridians, and mark the poles. Cut out small disks
as before. The cut sectors on this sphere are disks, and their
intersections have one interval for each component on the
corresponding cut meridian of \(T\).

Match the new boundary circles by homeomorphisms carrying
the subdivision into sector arcs to its counterpart. On each
meridian component extend the specified endpoint values across
the corresponding interval. On each sector extend the resulting
boundary map into \(R_\gamma^\circ\). Such extensions exist
because the targets are contractible. Do this on one member of
each antipodal pair and transport to its mate by the involutions.

For the inverse use the inverse circle maps and extend first
on the meridian components, then over the cut pieces. In both
directions this is ordinary cell induction. After a common
subdivision the specified boundary pieces are subcomplexes.
Every attaching sphere maps to a contractible target, so the
map extends over the cell. The composites agree with the
identities on the circles and preserve the corresponding
meridian components and pieces. The same induction on products
with the unit interval, starting with the two end maps and the
constant homotopy on the circles, supplies the two equivariant
homotopies. Passing to the quotients proves the assertion about
pairs.

Attach the same Möbius bands on the two sides, using the circle
identifications. All maps and homotopies extend by the identity
on the bands. On the projective plane each attachment adds one
crosscap. This proves the last assertion.
\end{proof}

The outside annulus of a punctured parallel polygon can be
absorbed in a collar of its new band. One may therefore attach
the band along the original polygon boundary. The argument
gives the homotopy type with its markings. Whenever there is a
position with three contacts, the ordinary complex still contains
an embedded three-cube. The surface obtained by gluing the
position disks requires a separate calculation.
\section{From the cut disks to a surface}\label{rp:sec-reflection}

Return to the disk \(\Delta_D\) obtained by cutting along the new
line. Now it is the \emph{order of the moves} on its boundary
that matters. Take a side for each move, in that order. Which
ends of two corresponding sides are to be identified?

On cote~154, scan~39, Grothendieck considers keeping the strand
names at the two ends of an interval, then proposes a reflection.
We use the latter rule. The exceptional moves are specified by
the old flags as on scans~44--45
\citep[also scans~7, 38 and~120]{GrothCote154}.
Write \(\mathcal X_2\) for the resulting map. We will prove that
every vertex has four incident faces, including when several old
lines meet at a point. We do not assume that the full extension
complex is a surface.

\subsection{Which moves are consecutive?}\label{rp:sec-events}

At a contact the two packets of Section~\ref{rp:packet-rule}
give two resolution intervals. In the reverse direction we need
a \emph{complete fan}. At an old vertex \(v\) in the interior
of the disk, take one incoming segment from each old line through
\(v\), running from the boundary directly to \(v\). The boundary
interval between the two extremes, called the base, and the two
extreme segments must bound a disk containing precisely this fan.
In particular the segments encounter no earlier vertex, and the
intermediate strands of a multiple crossing are required. No
line used in this fan may already carry a contact of \(D\).

Pushing the cut across the fan to its apex specializes just the
coordinate at \(v\). Conversely, resolving a contact exposes
exactly this complete fan on the chosen bank. These moves exhaust
the immediate comparisons between ordinary positions. Indeed
the cubical description gives a resolution in a coordinate disk,
and the signed cell decomposition transports its inverse fan
to any other drawing of that position. At every glued ordinary
side the two extreme strand names are exchanged. Their order
has reversed by Lemma~\ref{rp:lem-place}, so this keeps the same
spatial end of the interval on the two disks.

\begin{lemma}\label{rp:lem-events}
The ordinary event bases have disjoint interiors. If two distinct
bases share an endpoint, it is extreme in both and they lie on
different sides of it.
\end{lemma}

\sourcecredit{For the ordering of the fans see \citep[Lemma~5.1, p.~16]{rpContact4}.}

\begin{proof}
Every strand starting strictly inside a fan base runs directly
to its apex. To escape the fan it would have to cross an extreme
segment earlier. Thus if an endpoint of one fan lies inside
another, its strand has the same first vertex in both. The
complete incoming block fixes the base. Indeed the only possible
other choice at the same apex sharing this endpoint would have
to use a different consecutive block of rays at the apex. A
strand with both ends available would then meet no other old
vertex. Each old line has at least two such vertices by
nonconcurrence, and a line eligible for the fan has no contact
on the boundary. This excludes the ambiguity. The same argument
applies if the extremes agree. Finally, a fan cannot use a
strand in a resolution packet, since specialization at a second
point of that line would give two intersections with the cut.
The resolution packets are themselves disjoint.
\end{proof}

Represent each event by a short interval inside its base. This
leaves the cyclic order unchanged and makes the representatives
disjoint even at the ends. We still have to insert the exceptional
intervals.

\subsection{The gap beside an old line}\label{rp:sec-corridor}

A chord of an old line \(i\) cuts off a subdisk bounded by it
and a boundary arc \(P\). Call this a \emph{corridor} if the
following conditions hold. There is no old vertex in its interior.
The remaining strands in it go from \(P\) to \(i\), with no full
chord enclosed. They may end together at a vertex of \(i\).
The position is stable or has just one contact, on \(i\).
In the latter case the chord of \(i\) is the extreme one of
the contact packet on this side.

These are precisely the strips across which one can bring the
cut close to \(i\) without crossing an old vertex or losing a
contact. Indeed the intervening arcs are ordered disjoint
strands, possibly gathered at \(i\). One may move the boundary
along them to a short distance from \(i\), preserving the
order at each common endpoint. Conversely the small sections
of Section~\ref{rp:sec-band} give these corridors. Equivalently,
normalize the signs off \(i\) to agree with \([i^+]\). The
positions immediately around that parallel point are read on
its rank-two circle. Its \(2n_i\) open arcs give the \(U_e^\pm\),
and its \(2n_i\) vertices give the \(S_v^\pm\). Transporting
the cut diagram carries the corresponding corridor with it.

\begin{lemma}\label{rp:lem-corridor}
For \(U_e^\pm\), the corridor faces the gap between the fans at
the endpoints \(v,w\) of \(e\). For \(S_v^\pm\), it faces the
gap between the resolution packets of \(v\) on the indicated
side. There is no intervening ordinary event or second corridor
in the gap.
\end{lemma}

\sourcecredit{For the gap on either side of an exceptional edge see \citep[Lemma~5.2, p.~17]{rpContact4}.}

\begin{proof}
In the stable case, separation in the subdisk orders the endpoints
on \(P\) in blocks according to their terminal vertices on \(i\).
The first and last blocks end at \(v,w\). Each block, together
with the end of \(i\) beside it, gives the corresponding empty
fan. There is no earlier vertex on \(i\) since \(e\) is an edge.
A further fan would have to reach an interior vertex, pass
through \(i\) to the outside, or use \(i\) itself. The first
two are excluded by emptiness and the first-vertex condition.
On \(i\) the only available apices are \(v,w\). Another wall
would have to contain both of those distinct vertices.

In the one-contact case the chosen extreme chord faces the
boundary between the two packets. The same first two exclusions
apply. A fan using the wall would destroy the existing contact.
Only the outermost chord on this side leaves no complete chord
in the corridor.
\end{proof}

Insert one exceptional interval in each of these gaps. Pair
\(U_e^+\) with \(U_e^-\), matching the ends by \(v,w\).
Pair \(S_v^+\) with \(S_v^-\), matching the ends by the two
edges of \(i\) at \(v\). Retain the old line and the occurrence
of the move. Even when two moves have the same pair of incident
positions their intervals need not coincide. The cyclically
ordered intervals now give the sides of each face. A corner is
the gap between successive intervals.

\subsection{Why two releases of one contact never bound a corner}
\label{rp:sec-lens}

\begin{lemma}\label{rp:lem-lens}
Between the two resolution packets of the same contact, on either
side, there is always another event.
\end{lemma}

\sourcecredit{For the separation of the two packets see \citep[Lemma~5.3, p.~17]{rpContact4}.}

\begin{proof}
If there is another contact, every strand at it crosses every
strand at the first one. It has a packet on each side. Suppose
then that \(v\) is the only contact. On the chosen side take
the outermost chord \(g\) of its packet. Between this chord
and the intervening boundary arc \(P\), every other strand
present runs from \(P\) to \(g\). If there is no interior vertex
we have a corridor. Otherwise we will find an empty fan.

Direct the strands from \(P\) to \(g\). We give the short
planar argument for the acyclicity needed in this sweep.
Compare the marked sweep in
\citet[Lemma~6.1, pp.~89--90]{ivFelsnerSweep}.
If there were a directed cycle among interior vertices, take
a simple one enclosing a minimal region. No unused continuation
of a strand at the cycle can enter its interior. Following that
strand inside, forward or backward, would reach the cycle again
before reaching the disk boundary. The intervening directed arc
and one part of the cycle would give a smaller directed cycle.

Consequently at every switch from one strand to another the
inside of the cycle uses the sector containing neither unused
continuation of those two strands. All switches therefore have
the same crossing sign. For two oriented strands running from
\(P\) to \(g\) and crossing once, that sign is determined by
the order of their starts along \(P\). Indeed their four ends
alternate, and following the oriented boundary from the first
start gives the same order as the four rays at their crossing.
Thus at each switch the starting points move strictly forward
in the linear order on \(P\), or at each they move strictly
backward. They cannot return. Other strands through a multiple
vertex do not change this two-strand argument.

Take a source of the resulting finite directed graph of interior
vertices. Every incoming segment runs to it from \(P\) without
an earlier vertex. Any strand starting between the two extremes
would have to join this vertex or cross an extreme segment
earlier to escape. Hence these segments form a complete fan.
None belongs to the contact packet, so this is an allowed
specialization.
\end{proof}
\subsection{The four faces at a vertex}\label{rp:sec-links}

Use one closed disk for each ordinary position. Its sides are
the event intervals, enlarged to meet at the corners, and its
side identifications are those just specified. In tracing a
corner, cross either of its incident sides to the corresponding
endpoint, then leave by the other side there. This traces the link
of the vertex containing that corner.

\begin{proposition}\label{rp:prop-links}
Every corner circuit has length four with four distinct face
labels. A circuit meeting an exceptional side belongs to one
old flag \(v\in\partial e\). Every other circuit contains exactly
one corner between two resolutions.
\end{proposition}

\sourcecredit{The two kinds of circuit are treated separately in \citep[Propositions~5.4--5.5, pp.~18--19]{rpContact4}.}

\begin{proof}
First follow a corridor beside \(i\). For the end of \(e\)
at \(v\), the circuit is
\begin{equation}\label{rp:eq-flag}
         U_e^+,\quad S_v^+,\quad S_v^-,\quad U_e^- .
\end{equation}
Indeed, at the resolution packet on the \(S\) side the wall
\(i\) is the extreme facing the corridor. On the \(U\) side
the same spatial end of the fan is the other extreme, since
the packet has reversed. Thus the reflection follows the
corridor at this ordinary move. At the two exceptional moves
the names \(e\) and \(v\), respectively, keep us at this flag.
The other end of the packet leads to the other spatial side,
and the two possible resolutions lead to the two incident
edges at \(v\). This verifies both directions in the strip.
Lemma~\ref{rp:lem-corridor} leaves no other corner at an
exceptional side. The two lifts of each edge or vertex are
distinct on the rank-two circle. Their normalizations agree
on a nonzero sign off \(i\), since some old vertex lies off
\(i\). They remain distinct after forgetting the new orientation.

Consider a circuit using only ordinary edges. It is finite since
each corner has precisely two incident side ends, paired in the
gluing. At a maximum of \(\nu\) along the circuit both incident
moves must be resolutions. By Lemma~\ref{rp:lem-lens} these
are at different vertices \(v,w\). The moves are supported
in disjoint disks. The four expected positions are displayed
below by their two varying signs. The other coordinates are
fixed, including a nonzero sign, so these labels are distinct
even up to simultaneous negation.

\Needspace{11\baselineskip}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node (D) at (0,1.8) {\((0,0)\)};
\node (V) at (3.4,1.8) {\((\epsilon,0)\)};
\node (W) at (0,0) {\((0,\eta)\)};
\node (T) at (3.4,0) {\((\epsilon,\eta)\)};
\draw[->] (D)--node[above]{\(v\)} (V);
\draw[->] (W)--node[below]{\(v\)} (T);
\draw[->] (D)--node[left]{\(w\)} (W);
\draw[->] (V)--node[right]{\(w\)} (T);
\node[left=3pt] at (D.west) {two resolutions};
\node[right=3pt] at (T.east) {two specializations};
\end{tikzpicture}
\end{center}
\noindent\emph{The two releases.}
Arrows are resolutions, with signs fixed by the two chosen
packets. The corner follows the sides of this square, traveling
against the arrows on its return.

We have to show that the two moves remain consecutive throughout
the square. On resolving \(v\), its chosen packet becomes
the inverse fan. On that bank each affected strand encounters
\(v\) first. It cannot supply an extreme segment to a different
fan in the gap. Its other end was in the opposite resolution
packet, outside the gap, and the change there stays within that
block. A fan in the gap using only unaffected strands would
already have been present. Indeed its base and incoming segments
are unchanged and the two small coordinate disks can affect its
interior only by meeting these segments or its base. The other
contact packets keep their order. The same argument applies
at \(w\), including after the first move.

No exceptional interval can enter the gap either. After one
move this is a mixed corner. With only one remaining contact,
a corridor would have two resolution packets for neighbors.
After both moves a corridor at the two reverse fans would
require a wall through both \(v,w\). Their old-line sets are
disjoint. Thus the same gap survives both moves in either order.
The endpoint reflections keep its spatial ends, so the four
steps return to precisely its original corner. There is one
corner between two resolutions, one between two specializations,
and two mixed corners.
\end{proof}

\subsection{The resulting surface}\label{rp:sec-genus}

\begin{theorem}\label{rp:thm-genus}
For \(n\ge3\) distinct labeled projective pseudolines meeting
pairwise once and transversely, with no common point of all
\(n\), the reflection gluing gives a connected closed
nonorientable surface \(\mathcal X_2\). Its closed cells embed.
With \(F,b\) as in Corollary~\ref{rp:cor-counts},
\begin{gather}
  f_2=F(1),\qquad f_1=2F'(1)+2b,\qquad f_0=F'(1)+b,
     \label{rp:eq-fvector}\\
  \mathcal X_2\cong\#^{\,h}\mathbb {RP}^2,\qquad
   h=n+1+4\sum_{k\ge1} k\,c_{2k+1} .
     \label{rp:eq-genus}
\end{gather}
The correction to \(n+1\) vanishes exactly when no ordinary
position contains three old vertices.
\end{theorem}

\sourcecredit{For the surface and its crosscap number see \citep[Theorem~E, p.~5]{rpContact4}.}

\begin{proof}
The ordinary graph is connected. Removing the open parallel
polygons from \(\overline T\) leaves a connected complex since
attaching a disk along a circle cannot join different components.
After midpoint subdivision its one-skeleton is the ordinary
graph by~\eqref{rp:eq-mid-count}. It has more than one vertex,
as seen already on a parallel polygon boundary. Thus each disk
has an incident move and all are joined.

All sides are paired across distinct faces. The quotient is
compact Hausdorff because the relation on the disjoint union of
closed polygons is the finite union of the diagonal, the closed
graphs of side pairings, and the finite corner relations. The
interiors of faces have disk neighborhoods. Along an edge two
half-disks meet, and at a vertex the neighborhood is the cone
on the four-cycle of Proposition~\ref{rp:prop-links}.
In particular there is no monogon, since its one corner would
have the same neighboring face on both sides. No circuit meets
the same face twice, so no two corners of a single polygon are
identified. This also separates the ends of each edge. Hence
the closed cell maps are embeddings. A different parametrization
with the same endpoint maps gives the same labeled map up to
homeomorphism. Match the paired edges first, then extend over
each disk.

In the dual cellulation the squares~\eqref{rp:eq-flag} for one
fixed \(i\) form a strip with transverse edges over its old
vertices and edge midpoints. Its boundary follows the rank-two
circle in the parallel polygon of \(i\), subdivided once per
edge. The two normal choices exchange after one circuit of \(i\)
by Section~\ref{rp:sec-band}. All the boundary positions around
this polygon are distinct by Proposition~\ref{rp:prop-cubes}.
Thus this strip is an embedded Möbius band. This proves
nonorientability and identifies the band used in the transport
calculation. Capping the same boundary by a disk gives the
alternative filling of scan~7, before the one-sided replacement.

There is one face per ordinary position. Counting each ordinary
edge at its more special end gives \(2F'(1)\). Over each \(i\)
there are \(n_i\) sweeps of stable pairs and \(n_i\) of
one-contact pairs. This gives \(f_1\) and four-valence gives
\(f_0=f_1/2\). Consequently
\[
  \chi(\mathcal X_2)=F(1)-F'(1)-b.
\]
Use \(F'(-1)=b\) to combine the derivative terms. Only odd
degrees survive in \(F'(1)+F'(-1)\). Subtracting \(F(-1)=1-n\)
now gives
\[
  \chi(\mathcal X_2)-(1-n)
       =2\sum_{j\ {\rm odd}}(1-j)c_j
       =-4\sum_{k\ge1} k\,c_{2k+1}.
\]
The classification of closed surfaces
\citep[Theorem~4.12, p.~17]{PutmanSurfaces}
gives the stated crosscap number \(h=2-\chi\). Any position with more than three contacts
can be resolved until just three remain. Thus a nonzero
correction is equivalent to the existence of a three-contact
position.
\end{proof}

The notation on cote~154, scan~120, reads \(s_1=2s_0\) and
\(g=1+s_0-s_2\). With \(s_i=f_i\) this gives \(g=1-\chi\),
one less than the crosscap number. The distinction matters
already for three old lines. Three independent vertex signs
give four stable choices up to sign and six choices with a
single zero. Thus \(F(t)=4+6t\), \(b=6\) and
\[
        (f_0,f_1,f_2)=(12,24,10),\qquad h=4 .
\]
Every dual square in this example is exceptional. In general
there are \(2b\) exceptional squares and \(F'(1)-b\) ordinary
ones. For \(n\le5\) three contacts are impossible by
\(2\nu(D)\le n\). The first distinction between different
arrangements of the same size can therefore occur at six lines.
\section{Six lines and two different genera}\label{rp:sec-six}

Take two arrangements given by the coefficient vectors
\[
\begin{aligned}
 A:\ & (t,t^2,1),\qquad 0\le t\le5,\quad t\in\mathbb Z,\\
 B:\ & (1,0,1),\ (2,0,1),\ (0,1,1),\\
     & (0,3,1),\ (1,1,1),\ (4,4,1).
\end{aligned}
\]
The second is the example of Section~\ref{rp:straight-example}.
Both have only double vertices. Write \([ijk]\) for the sign of
the determinant of the three coefficient rows in the indicated
order. For \(A\) all increasing triples are positive by the
Vandermonde determinant. For \(B\) the determinants themselves,
in lexicographic order of increasing triples, are
\[
 \begin{gathered}
  1,\ 3,\ 1,\ 4,\ -2,\ -1,\ -7,\ -1,\ -13,\ -3,\\
  -4,\ -1,\ -10,\ 1,\ -14,\ -6,\ -2,\ -8,\ 3,\ 9 .
 \end{gathered}
\]
The crosscap number is \(7+4c_3\). Three contacts must use all
six indices in pairs. We can test each of the fifteen possible
matchings without enumerating all the other positions.

\begin{proposition}\label{rp:prop-six}
Let \(m\) be the mate involution of a matching. On each edge
outside the matching put
\[
          a_{ij}=[ijm(i)]\,[ijm(j)] .
\]
There is exactly one unoriented position with this matching as
its contacts if every triangle of the remaining graph has positive
edge product. Otherwise there is none.
\end{proposition}

\sourcecredit{For the general criterion and these two arrangements see \citep[Theorem~C, pp.~3--4, and Example~6.2, p.~22]{rpContact4}.}

\begin{proof}
At \(i\) the zero at \(i\cap m(i)\) fixes a direction up to
sign in the rank-two contraction. Use the old line \(m(i)\)
itself for a reference direction. With the lift specified by
the ordered pair \(i,j\), the sign at \(i\cap j\) must then
be \(\epsilon_i[ijm(i)]\). Agreement with the prescription
from \(j\), using the \emph{same} lift, says
\begin{equation}\label{rp:eq-switch}
           \epsilon_i\epsilon_j=a_{ij}.
\end{equation}
The graph is \(K_{2,2,2}\), with the matched pairs as parts.
It is connected, so a choice of one sign propagates to all the
others exactly when the product on every cycle is positive.
Split a cycle along a chord whenever possible. A chordless cycle
of length at least four must alternate between two parts,
since all nonconsecutive vertices of any one vertex must be
in its part. It is therefore a square. Any vertex of the
third part divides this square into four triangles. This proves
sufficiency of the triangle test.

The resulting signs and zeros give a localization by the
contraction criterion of Section~\ref{rp:sec-cells}. No row
vanishes identically. The two solutions obtained by changing
the initial sign give the same ordinary position.
\end{proof}

\Needspace{23\baselineskip}
The table gives either the six signs with \(\epsilon_1=+\)
or a triangle of negative product. For instance, for
\(12|34|56\) in \(A\) the signs on \(13,35,15\) are
\(-,-,-\). For \(B\) the same matching even has a straight
representative, the line \(z=0\).

\begingroup
\newcommand{\rpsix}[3]{\(#1\)&\texttt{#2}&\texttt{#3}\\}
\begin{center}
\begin{tabular}{ccc}
\hline
Matching & \(A\) & \(B\)\\
\hline
\rpsix{12|34|56}{135}{+-+-+-}
\rpsix{12|35|46}{136}{+-++--}
\rpsix{12|36|45}{+---++}{135}
\rpsix{13|24|56}{145}{125}
\rpsix{13|25|46}{124}{++---+}
\rpsix{13|26|45}{124}{++--+-}
\rpsix{14|23|56}{++---+}{++++-+}
\rpsix{14|25|36}{++++++}{++++-+}
\rpsix{14|26|35}{125}{125}
\rpsix{15|23|46}{124}{124}
\rpsix{15|24|36}{134}{++++-+}
\rpsix{15|26|34}{136}{+++---}
\rpsix{16|23|45}{124}{++++-+}
\rpsix{16|24|35}{125}{++++-+}
\rpsix{16|25|34}{+++---}{124}
\hline
\end{tabular}
\end{center}
\endgroup

Thus \(c_3(A)=4\) and \(c_3(B)=10\). The corresponding surfaces
have \(23\) and \(47\) crosscaps. As a check, enumeration of
the compatible rows in Section~\ref{rp:sec-sectors} gives
\[
   F_A(t)=74+132t+57t^2+4t^3,\qquad
   F_B(t)=80+150t+75t^2+10t^3 .
\]
The program \path{code/verify_six_line_matches.py} compares
each row of the printed table with both the triangle products
and the enumeration of signatures.

For a fixed straight realization the dual plane with the six
old points blown up has seven crosscaps in both cases.
In \(B\) just one of the ten accepted matchings occurs on a
straight line in that realization. The loss of individual
resolutions there was already visible in the six sectors at
the triple position in Section~\ref{rp:straight-example}.

The separate check \path{code/verify_reflection_gluing.py}
starts with the positions, reconstructs the signed orders of
the strand ends, finds the block reversed by each move, then
pairs endpoints in the cyclic list of events. It traces the
resulting circuits before comparing with the formula. For \(A\)
and \(B\) it gives respectively
\[
           (f_0,f_1,f_2)=(288,576,267),\qquad (360,720,315).
\]
The other tests include the four triple crossings of
Section~\ref{rp:sec-sectors} and pencils with one extra line.
\section{Which squares of the extension complex survive?}
\label{rp:sec-selected}

A cube at \(\nu\) contacts has \(2^\nu\) stable vertices, but
only \(2\nu\) ways to begin a resolution. The dual map records
which of these first steps are neighbors on the cut disk.
This distinction places the map inside the complex of
Theorem~\ref{rp:thm-marked}.

Use the midpoint subdivision of~\eqref{rp:eq-mid-count} on
the ordinary part of \(B(M)\). An elementary square, also
called a diamond, corresponds to the two chains
\[
  D<D_v<D_{vw},\qquad D<D_w<D_{vw}
\]
in the extension order with specified resolution signs.
Equivalently it is the union of the two triangles of the order
complex along the diagonal \(D,D_{vw}\). This convention makes
\(D\) the center of the original cube, even when it has dimension
greater than two.

\begin{theorem}\label{rp:thm-selected}
The dual cellulation of \(\mathcal X_2\) embeds in \(B(M)\).
It consists of the entire one-skeleton, the exceptional rectangles
and exactly the ordinary diamonds whose two releases are
consecutive at \(D\) in the full order of events.
The induced map of fundamental groups is onto, with kernel
normally generated by the boundary loops of the omitted diamonds.
To obtain \(B(M)\) one attaches
\begin{equation}\label{rp:eq-omitted}
   2F''(1)-F'(1)+b\ \text{diamonds},\qquad
   N_k\ \text{cells in dimension } k\ge3 .
\end{equation}
The inclusion is a homotopy equivalence precisely when there is
no three-contact position. In that case the two cellulations
agree.
\end{theorem}

\begin{proof}
The coordinates on every face of a cube are just the unresolved
coordinates with the others held fixed. Thus midpoint subdivision
is compatible on common faces. A small cube corresponds to the
interval from its least resolved to its most resolved position,
with the prescribed signs on the coordinates that change.
A chain inside the interval records a simplex in the usual
triangulation. One nonzero sign at the least position fixes a
lift throughout the interval, so passing to unoriented positions
keeps the cube embedded.

The ordinary part of Proposition~\ref{rp:prop-links} identifies
the attaching word of a dual face with the boundary of the
diamond just described. Conversely a pair of consecutive
releases determines such a corner. There are at least four
release intervals at its position, so this pair is consecutive
at most once. The two triangles of a diamond determine its
interval, and no open triangle is used twice. This gives
the ordinary embedding.

For the exceptional part let \(C_i\) be the subdivided boundary
of the parallel polygon. It has \(4n_i\) vertices alternating
between the \(U\)'s and \(S\)'s. Negation of the rank-two
direction induces a half-turn \(a_i\) on this boundary, after
spacing the vertices evenly. This operation keeps the signs
\emph{off} \(i\) fixed. Use the model
\begin{equation}\label{rp:eq-band-model}
 H_i=(C_i\times[-1,1])/\bigl((z,t)\sim(a_i z,-t)\bigr),
         \qquad z\longmapsto[z,1]\quad\text{on the boundary}.
\end{equation}
A transverse edge over each antipodal vertex pair gives \(2n_i\)
edges. The \(2n_i\) rectangles between them have exactly the
boundary maps of~\eqref{rp:eq-flag}, including both old flag
names. Each \(C_i\) embeds and the band interiors are disjoint.
This identifies all remaining dual cells, with the original
occurrences of edges even if two boundaries share part of
the ordinary graph.

There are \(N_2=2F''(1)\) ordinary diamonds in the complex and
\(F'(1)-b\) in the surface. The remaining attachments are exactly
those of~\eqref{rp:eq-omitted}. Attaching two-cells kills the
normal closure of the attaching loops, and the higher cells
leave the fundamental group unchanged
\citep[Proposition~1.26, p.~50]{Hatcher2002}. Paths to those
loops affect their representatives only by conjugation.

If no three-contact position exists, no higher-dimensional cube
exists. At a two-contact position there can be no specialization
and no corridor. Its four release intervals alternate between
the two contacts by Lemma~\ref{rp:lem-lens}. All four small
squares are selected. Conversely, if three contacts occur,
Theorems~\ref{rp:thm-marked} and~\ref{rp:thm-genus} give
different Euler characteristics.
\end{proof}

\paragraph{Seeing the correction in a single cube.}
\label{rp:par-six-cube}
For six old lines a three-contact position uses all the indices.
Of the twelve diamonds starting at its center, only the six
consecutive pairs of releases survive. At each of the six face
centers of the cube one contact has been resolved. There are
now two unused lines. Their unique crossing allows exactly
one specialization, back to the original center. The four
remaining release packets alternate, since the two groups
of strands cross each other. Inserting that one specialization
between them removes one of the four possible diamonds on
the face. No face center can belong to a second three-contact
cube, by the same uniqueness of the crossing. Every two-contact
position without a specialization retains all four diamonds.
Thus each such original cube accounts for \(6+6=12\) omitted
squares and eight small three-cubes. The Euler difference
\(12-8=4\) explains the contribution of each accepted row
of the table in Section~\ref{rp:sec-six}.

\paragraph{Blowing down.}\label{rp:par-blowdown}
To recover \(\overline T\), identify \(C_i\) with the unit
circle by a homeomorphism \(h_i\) carrying \(a_i\) to the
antipodal map. In the characteristic disk the map
\[
                     [z,t]\longmapsto t\,h_i(z)
\]
is well defined. It agrees with the prescribed identification
on the boundary, is one-to-one off the core and collapses the
core to the parallel point. Together with the identity on the
ordinary cells these maps give the quotient collapsing each
of the \(n\) disjoint core circles to its own point. Equivalently
one can cone off each core up to homotopy, since the inclusions
are cofibrations. Van Kampen then kills exactly the normal
closure of the core loops. This second quotient explains why
the ambient space in Theorem~\ref{rp:thm-selected} is the one
with bands.
\section{Which polygons occur?}\label{rp:sec-words}

Give the \(2n\) letters \(+i,-i\) in a circle. Could they be the
ends of the old lines after a cut? If they could, how much of
the drawing could we recover? The questions on
cote~154, scans~19--20, concern injectivity and the recovery
of the weighted graph \citep[also scans~18, 35--39]{GrothCote154}.
There is an important distinction between drawing \emph{some}
system of strands and drawing one in the given arrangement.
We first dispense with the former question.

\subsection{Closing up a disk of strands}\label{rp:sec-disk}

\begin{proposition}\label{rp:prop-disk}
Take a finite nonempty family of tame proper arcs in a disk with
distinct endpoints. Assume any two meet at most once, in a
transverse interior crossing. They can be obtained by cutting
a projective arrangement along an additional pseudoline if and
only if the following conditions hold.
\begin{enumerate}
\item Disjointness, with equality added, is an equivalence relation.
\item If there is only one class, its ends can be divided into
two consecutive packets, each meeting every strand once.
\end{enumerate}
Here we allow a pencil. The old vertices of the reconstruction
are the interior crossings and one point for each class of size
at least two.
\end{proposition}

\begin{proof}
Disjoint strands meet the cut at the same point. A small
neighborhood of that point gives a packet on each bank.
This proves necessity.

If there are several classes, fix one of them, \(B\), and a
strand \(b\) from another. Every member of \(B\) crosses \(b\).
In each half of the disk cut by \(b\) the resulting segments
of \(B\) go disjointly from the cut to the outer boundary.
Thus we see the order along \(b\) on one bank and its reverse
on the other. No outside strand can start between two successive
ends there. It would start in the strip between those members of
\(B\), and on leaving across one could never reach the other
without recrossing the first. We have the two consecutive packets
for every class. For one class their opposite orders follow
directly from disjointness.

Contract the small closed intervals spanned by the packets,
keeping different intervals disjoint. The result is a disk.
For instance take a nondecreasing degree-one map of the boundary
circle collapsing exactly those intervals. Interpolate a lift of
it linearly with the identity, with coefficient \(r\) on the
given lift at radius \(r\). This gives a homeomorphism on the
interior with precisely the stated identifications on the boundary.

One representative of each class gives pairwise crossing strands.
So the class names now occur twice in the same cyclic order by
\eqref{rp:eq-stable}. Space their points evenly and identify
antipodal points of the whole boundary. In the projective plane
thus obtained the seam is the added line. Each strand closes to
a simple curve crossing the seam once, hence is one-sided.
In a small disk at the seam the opposite packet orders put the
germs of each pair of strands in alternation. They cross there.
Strands from different classes keep their one interior crossing.
Taking a narrow band out again just separates the germs in the
original order, recovering the disk with its strands.
\end{proof}

The extra condition in the one-class case matters. Three disjoint
strands joining adjacent pairs in the cyclic list \(112233\)
do not admit the required division. In the rest of the chapter
we return to the nonconcurrent case.

\subsection{The signs and the missing order}\label{rp:sec-packets}

Give the word \(W\) a direction for the moment. For distinct
\(i,j\) define
\begin{equation}\label{rp:eq-pair-read}
 q_W(i,j)=
 \begin{cases}
 0&\text{if the two pairs of ends do not alternate},\\
 +1&\text{if they alternate and \(+j\) lies on the arc
 from \(+i\) to \(-i\)},\\
 -1&\text{otherwise}.
 \end{cases}
\end{equation}
Set \(q_W(i,i)=0\). This is alternating. Reversing the reading
direction negates it. The choice of the first letter is immaterial.

We spell out the sign convention. Orient the covering sphere
and choose positive sides of the old circles so that the positive
side is to the left when traversed in the given direction.
For a normal \(a_i\) the tangent at \(x\) thus points along
\(a_i\times x\). With this convention write
\(\chi(i,j,k)\) for the old chirotope, the sign of
\(\det(a_i,a_j,a_k)\) in a straight model. For the new element
\(d\) choose a side whose induced boundary direction is the one
used for reading. Then
\[
             q_W(i,j)=\chi_N(i,j,d)
\]
for the extended arrangement \(N\). Indeed coincident crossings
give zero. For a nonconcurrent triple we need only its own
diagram, equivalent to the three coordinate lines with the
appropriate signs. With \(d\) at infinity and positive side
\(z>0\), write \(a_i=(w_i,z_i)\), \(w_i\in\mathbb R^2\).
The strand starts at infinity in direction \(Jw_i\), with \(J\)
positive rotation by \(\pi/2\). The two starts are therefore
ordered by the sign of \(\det(w_i,w_j)\), as in
\eqref{rp:eq-pair-read}. The same convention applies to all
triples, since it is defined by the old orientations on the
same covering sphere.

If two strands lie in the same packet, this test gives zero.
We must still decide which comes first. The answer uses just
one transversal.

\begin{lemma}[Order within a packet]\label{rp:lem-packet-order}
Let \(q=q_W\) for an actual position. In a packet containing
\(\varepsilon i\) and \(\eta j\), choose any old \(k\) outside
the class. Then
\begin{equation}\label{rp:eq-packet-order}
 \varepsilon i\text{ precedes }\eta j
       \quad\Longleftrightarrow\quad
            -\eta\,\chi(i,j,k)\,q(i,k)=+1 .
\end{equation}
The opposite packet occurs in reverse order with all signs changed.
\end{lemma}

\begin{proof}
The lines in the class together with \(d\) form a pencil.
Their restriction has rank two. Adding \(k\) just adds a coloop,
since deleting it drops the rank. This entire restriction has a
straight model. Realize the cyclic order of the pencil by vectors
in a plane and take an independent vector for the coloop with
the prescribed sign. In particular no assumption on straightening
the original arrangement is needed.

In the chart above write \(w_j=\lambda w_i\). The two signed
directions agree, so \(\operatorname{sgn}\lambda=\varepsilon\eta\).
On a large circle of radius \(R\) the angular offset of the
end \(\varepsilon i\) from \(J(\varepsilon w_i)\) has sine
\(\varepsilon z_i/(R\|w_i\|)\), by the equation of the line.
The sign of the second offset minus the first is therefore the
sign of \(\eta(z_j-\lambda z_i)\). Now
\[
       \det(a_i,a_j,a_k)
           =-(z_j-\lambda z_i)\det(w_i,w_k).
\]
This gives \eqref{rp:eq-packet-order}. It computes the geometric
order in the restriction for any choice of \(k\). The opposite
end changes the sign of each offset.
\end{proof}

Start the word at a packet boundary. With a bar denoting change
of sign, it reads
\[
 B_1\cdots B_s\ \overline B_1^{\,\mathrm{rev}}\cdots
                         \overline B_s^{\,\mathrm{rev}} .
\]
Thus on the \(2n\) places label negation is \(HR=RH\), where \(H\)
is the half-turn and \(R\) reverses each packet separately. It
equals the half-turn precisely at a stable position. Scan~18
labels the \emph{edges} of the expanded polygon, dual to our
places, and speaks of compatibility with antipodes. For the
literal order of the ends on the parallel boundary one must
keep the packet reversal. This qualification concerns that
reading of the polygon.

\Needspace{17\baselineskip}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,thick]
 \foreach \a/\b in {60/90,270/300}{
   \draw[ivblue!10,line width=7pt] (\a:1.55) arc (\a:\b:1.55);
 }
 \draw (0,0) circle (1.55);
 \draw[ivblue,->] (90:1.55)--(0,-.8);
 \draw[ivblue] (0,-.78)--(270:1.55);
 \draw[ivblue,->] (60:1.55)--(.775,-.8);
 \draw[ivblue] (.775,-.78)--(300:1.55);
 \draw[->] (180:1.55)--(1.25,0);
 \draw (1.23,0)--(0:1.55);
 \foreach \a/\k in {60/2,90/1,180/3,270/{\bar1},300/{\bar2},0/{\bar3}}{
  \fill (\a:1.55) circle (1.45pt);
  \node at (\a:1.88) {\(\k\)};
 }
 \node at (0,-2.36) {cut disk};
 \begin{scope}[xshift=6.5cm]
  \foreach \a/\b in {30/90,210/270}{
    \draw[ivblue!17,line width=7pt] (\a:1.55)--(\b:1.55);
  }
  \draw (30:1.55)--(90:1.55)--(150:1.55)--(210:1.55)--
       (270:1.55)--(330:1.55)--cycle;
  \foreach \a/\k in {30/2,90/1,150/3,210/{\bar1},270/{\bar2},330/{\bar3}}{
    \fill (\a:1.55) circle (1.45pt);
    \node at (\a:1.88) {\(\k\)};
  }
  \draw[ivcoral,->] (30:1.50)--node[above left] {\(H\)} (210:1.50);
  \draw[ivblue,->] (30:1.50) to[bend left=22]
         node[pos=.64,left] {\(HR\)} (270:1.5);
  \node at (0,-2.36) {six places};
 \end{scope}
\end{tikzpicture}

\smallskip
\begin{minipage}{.95\linewidth}\small
\emph{Which end is opposite \(2\)?} The lines \(x=0,\ x=z,\ y=0\),
in that order, are cut by \(z=0\). On the left we use a circle
of radius two in \(z=1\). On the right we space the letters evenly.
The half-turn sends \(2\) to \(\bar1\). The other end of the
strand is \(\bar2\). The two shaded intervals are the packets.
\end{minipage}
\end{center}

\subsection{The image for a prescribed arrangement}\label{rp:sec-image}

For a candidate word put \(q=q_W\). Form the alternating array
\(\chi_q\) by keeping \(\chi\) on old triples and giving
\((i,j,d)\) the value \(q(i,j)\). Here is a finite test for
the first step below, in the form of
\citet[\S7.2.3, p.~10, (CHI1)--(CHI2)]{rpRGZ7}.
The nonzero triples must be bases of a matroid. That is, given
two such triples \(B,C\) as sets, each \(b\in B\setminus C\)
can be replaced in \(B\) by some \(c\in C\setminus B\) to give
another such triple. There is at least one base by the old
rank assumption. For five distinct indices the three products
\begin{equation}\label{rp:eq-word-gp}
 \chi_q(l,a,b)\chi_q(l,c,e),\qquad
 -\chi_q(l,a,c)\chi_q(l,b,e),\qquad
 \chi_q(l,a,e)\chi_q(l,b,c)
\end{equation}
must either all vanish or include both signs. Repeated indices
give identities. The basis requirement is part of the test
when zeros are present.

\begin{theorem}[Recognition and uniqueness]\label{rp:thm-word}
A signed word on the \(2n\) letters comes from an ordinary
position of the fixed arrangement precisely under these conditions.
\begin{enumerate}
\item \(\chi_q\) is a rank-three chirotope.
\item No row of \(q\) vanishes identically.
\item Read the signed rays of the rank-two contraction at \(d\)
in their cyclic order. Expand every tied ray into a packet by
\eqref{rp:eq-packet-order}. The result is \(W\) up to cyclic shift.
\end{enumerate}
If the conditions hold the position is unique. Either direction
of reading may be used, with all old orientations kept fixed.
\end{theorem}

\begin{proof}
For an ordinary position the pair rule recovers all triples
containing \(d\). There is an outside strand for each packet,
since the arrangement is not a pencil. On shrinking the packets
we see the cyclic order of the signed intersections on the lift
of \(d\), which is the signed ray order of the contraction.
Lemma~\ref{rp:lem-packet-order} restores their order within each
packet.

Conversely the first step produces an extension of the given
oriented matroid. The second excludes both a loop and a parallel
element, since it says that each pair \(i,d\) belongs to a basis.
Represent the extension on the original arrangement as in
Section~\ref{rp:sec-cells}. This already gives a position, unique
by its signed cell decomposition. In particular the packet
comparisons in the third step give a total order. By necessity
the word of the position is exactly the one constructed in that
step. Reversing the reading direction negates \(q\), which simply
reorients \(d\).
\end{proof}

All parts of the expansion can be read from signs. Two labels
\(\varepsilon i,\eta j\) with \(q(i,j)=0\) are on the same ray
when \(\varepsilon q(i,k)=\eta q(j,k)\) for one outside \(k\).
On different rays other than opposite ones the sign
\(\varepsilon\eta q(i,j)\) tells on which open semicircle the
second lies from the first. To sort, start with one ray, sort
the rays in its positive semicircle by this test, then repeat
with signs changed. This sorts packets, before their expansion.

In the drawing above, swapping \(1,2\) in the upper packet and
\(\bar1,\bar2\) in the lower leaves all pair signs unchanged.
The new word still obeys opposite packet reversal. It fails the
third step since \(\chi(1,2,3)=q(1,3)=+1\) requires \(2\)
before \(1\).

\subsection{A word passing three local tests}\label{rp:sec-false-word}

For a stable word and simple old arrangement, consider two
adjacent ends \(\varepsilon i,\eta j\). To test whether they
could bound an empty triangle, ask for
\begin{equation}\label{rp:eq-empty-three}
   \chi(i,j,k)q(i,j),\qquad \varepsilon q(i,k),\qquad
                  \eta q(j,k)
\end{equation}
to be equal for each \(k\ne i,j\). In a valid diagram these
are the sides of \(k\) containing the vertex and the two ends.
Indeed the lift of the vertex in the cut hemisphere is selected
by \(q(i,j)\), and the side at an end is given by the semicircle
test. No strand can enter across the boundary edge. Each can
cross either lateral side at most once, so equality for every
\(k\) is exactly emptiness.

For \(A\) of Section~\ref{rp:sec-six} consider
\[
        W=(1,2,-3,-4,-6,-5,-1,-2,3,4,6,5).
\]
Its second half is the negative of its first. To the right of
the diagonal, the successive rows of \(q\) are
\[
       (+----),\quad (----),\quad (+++),\quad (++),\quad (-).
\]
Since increasing old triples have positive sign, the pairs
\((2,-3),(-1,-2),(3,4)\) pass \eqref{rp:eq-empty-three}.
For each of the four possible \(k\)'s the common signs are
respectively \(-,+,+\). The other nine adjacent pairs fail.
Giving each marked base weight one leaves gaps of lengths
\(4,1,4\) in order, hence total weight \(12\). We have the
weight identity, the packet rule and three candidate triangles
tested against all other lines. Yet \eqref{rp:eq-word-gp} for
\((l,a,b,c,e)=(5,1,3,6,d)\) reads
\[
 \chi(5,1,3)q(5,6)=-1,\qquad
 -\chi(5,1,6)q(5,3)=-1,\qquad
 q(5,1)\chi(5,3,6)=-1 .
\]
There is no such cut. The failure is relative to the old
arrangement, even allowing a curved cut.

\section{Reading the arrangement and the map from the words}
\label{rp:sec-recovery}

Now erase the drawing of the old arrangement as well. Suppose
we still have a collection of its signed words, with consistent
old labels and orientations. We need no preferred reading
direction and no marking of the contacts.

\begin{theorem}\label{rp:thm-old-recovery}
Suppose every pair of old lines has nonalternating ends in at
least one of the words. The words determine the old chirotope
and hence the old labeled oriented arrangement up to
homeomorphism. The family of all ordinary words has this property.
In fact the words with a single contact suffice.
\end{theorem}

\begin{proof}
Fix distinct \(i,j\) and select such a word. We have cut
through their common vertex. The lines with ends not alternating
with \(i\), together with \(i\), form exactly the set through
that vertex. This finds all the zeros of \(\chi(i,j,-)\).

Take either packet there. For a line \(k\) outside the class,
if the letter \(\varepsilon i\) precedes \(\eta j\) in this
packet, \eqref{rp:eq-packet-order} gives
\[
                     \chi(i,j,k)=-\eta q_W(i,k).
\]
If it follows, use the opposite sign. Changing the packet
changes both the sign on \(j\) and the order. Reversing the
reading direction changes both \(q_W\) and the order. Thus
the answer uses only the given data. Applying this to each pair
gives the entire chirotope. The signed decomposition of the
sphere and the induced projective arrangement then follow as
in Section~\ref{rp:sec-cells}. The matching of the two spheres
respects the chosen orientation, as can be checked on any one
nonzero ordered triple with the prescribed sides.

Finally choose an old line \(i\) at any old vertex \(v\).
A small section meeting \(i\) at \(v\), as in
Section~\ref{rp:sec-band}, gives a cut through \(v\) and no
other old vertex. These one-contact words meet the hypothesis.
\end{proof}

Compare the encoding by crossing orders along the old lines
and by triangle signs for simple marked arrangements in
\citet[\S6.3, p.~95, \S6.5, p.~107]{ivFelsnerSweep}.
Here a word reports the order on an \emph{additional} cut, and a
tie is precisely what lets us read an old triple. Multiple old
crossings are allowed. The hypothesis on the collection can be
checked before starting the reconstruction. It gives a sufficient
condition without any minimality assertion.

\subsection{Ordinary and parallel arrows}\label{rp:sec-arrows}

There are two graphs to recover. In the first graph the arrows
go toward more special positions. The old lines themselves
are included as parallel positions. In the second graph, dual
to \(\mathcal X_2\), the parallel positions have disappeared.
Instead we can cross their bands. In particular crossing a band
at a stable position has no counterpart as an immediate
specialization to a parallel position.

\begin{proposition}\label{rp:prop-recover-map}
From the full family of signed words one recovers the first
graph with its directions, cyclic incidences up to local reversal,
and weights of ordinary arrows, corridor arrows and corners.
With the endpoint convention of Section~\ref{rp:sec-reflection}
one recovers the second graph and the cellular map, including the
exceptional flags.
\end{proposition}

\begin{proof}
Recover \(\chi\) by Theorem~\ref{rp:thm-old-recovery} if it
is not given. In each word the value of the localization on
\(C_{ij}=\chi(i,j,-)\) is \(q_W(i,j)\). This finds all its
values, with repetitions at a multiple vertex agreeing after
the prescribed sign change. The two directions give the two
overall signs.

For an ordinary arrow change the two opposite values at one
old vertex \(v\) from nonzero to zero, leaving the other values
alone, and look for the result in the family. This is necessary.
It is sufficient because resolving the new contact on the
side with the original sign recovers the starting position by
uniqueness. At the target the two packets of \(v\) give the two
possible releases. Identify the one reversed in returning to
the source, using the common reading direction given by a
persisting nonzero sign. This names the same interval on both
words. Each of the two possible reversals changes the order
of its own distinct letters and leaves the other packet fixed.
With the outside letters fixed it cannot be confused with the
other reversal. The interval has length \(m_v-1\) in boundary
edges. These are precisely the bases of Section~\ref{rp:sec-events}.

At an old line \(i\) use the parallel localization \(Y\mapsto Y_i\).
A position with its sole contact at \(v\in i\) has a corridor
arrow to this parallel position just when its overall sign can
be chosen so that
\begin{equation}\label{rp:eq-arrow}
                    Y_i\ne0 \ \Longrightarrow\ \sigma(Y)=Y_i .
\end{equation}
This is the comparison in the poset of extensions. The strict
upper interval at the parallel position is a circle in the
sense of Proposition~\ref{rp:prop-cubes}. Its minimal faces are
just the two lifts of each \(v\) on \(i\), with the adjacent
open arcs corresponding to the stable positions. Thus we get
exactly the one-contact arrows and their order at \(i\).
On the word the interval is the gap facing the extreme strand
\(i\) of the two packets, by Lemma~\ref{rp:lem-corridor}.
The \(n-m_v\) other strands outside the class meet this
gap once each. The two weights of the arrow are therefore
\begin{equation}\label{rp:eq-corridor-weights}
     n-m_v+1\quad\text{at the ordinary position},\qquad
     m_v-1\quad\text{at the parallel position}.
\end{equation}
The latter is the modified weight on scans~18--19. Its sum
over both lifts of all vertices on \(i\) is \(2(n-1)\), since
each other old line is counted once on each turn. The two
weights in \eqref{rp:eq-corridor-weights} add to \(n\).

The remaining boundary edges between consecutive arrow bases
give the corner weights. A shared endpoint contributes no edge.
By disjointness of the interiors and the corridor lemma this
accounts for each edge exactly once. Thus at every ordinary
position the arrow weights and corner weights add to \(2n\),
as on scan~17 \citep[scans~16--20]{GrothCote154}.

For the surface use the same rank-two circle at \(i\).
Pair opposite lifts over each \(v\) and over each old edge \(e\).
These give the exceptional sides at \(S_v^\pm\) and \(U_e^\pm\).
The corridor lemma locates the side in the cyclic list. At a
stable position the two bounding fans identify \(e\) by its
occurrence on the rank-two circle, even if another edge has
the same two vertices. At a single contact the two resolutions
are distinguished by their adjacent old edges. Hence we have
the endpoint names for every exceptional pairing. At an ordinary
side exchange the two extreme strand names. These pairings on
the boundaries determine the quotient up to homeomorphism,
since compatible reparametrizations extend over the disks.
The four-corner property was proved separately in
Proposition~\ref{rp:prop-links}.
\end{proof}

\paragraph{The interval at a stable crossing.}
For a stable band crossing above \(e=vw\), each arc between
the two ends of \(i\) has length \(n\). On the corridor side
the fans at \(v,w\) use the first \(m_v-1\) and last \(m_w-1\)
edges. This leaves precisely
\[
                  n-(m_v-1)-(m_w-1)
\]
edges in the gap, the index in the margin of scan~47
\citep{GrothCote154}. This computes an interval length. The
additional side in the dual graph does not add that length
again to the \(2n\) sum. Reconstructing the old arrangement
from an abstract graph with only numerical indices, as
contemplated on the same scan, would have to dispense with the
signed strand labels used throughout the proof.

\paragraph{Finite examples.}
The program \texttt{code/verify\_signed\_words.py} compares the
order calculation with the inward directions on the sphere and
recovers the old triples from just the single-contact words. It
also tests every cyclic list on six and eight signed letters
with direction retained. For three old lines it finds \(20\)
words. For four old lines it finds \(66\) if the old vertices
are all double and \(30\) for a pencil of three and a secant.
In those three tests, respectively \(12,54,42\) further words
pass the first two steps of Theorem~\ref{rp:thm-word} but put
the letters of a packet in the wrong order.
\section{When every old line is used}\label{rp:sec-sat}

In a position with \(j\) contacts the support of a contact is
the set of old lines through it. The supports are disjoint.
Call the prescription \emph{saturated} when they exhaust the
old lines. The table in Section~\ref{rp:sec-six} concerned
three supports of size two. Can a much larger diagram be
decided by tests this small?

The following argument is the saturation criterion of
\citet[Theorem~C, pp.~3--4, and \S2, pp.~7--9]{rpContact4}.
For two supports Theorem~C reduces the test to four-cycles.
We show below that each of those cycles has positive product.
We also check consistency at a multiple vertex.

\begin{theorem}\label{rp:thm-sat}
Let \(B_1,\ldots,B_s\), \(s\ge2\), partition the old labels
into full supports of old vertices. For each \(i\) choose a
different label \(m(i)\) in its part \(B(i)\). Sign the edges
of the complete multipartite graph on these parts by
\begin{equation}\label{rp:eq-gains}
       a_{ij}=\chi(i,j,m(i))\chi(i,j,m(j)).
\end{equation}
The prescribed contacts occur precisely when the product on
every triangle is positive. In that case the ordinary position
is unique. With two parts there is always a solution. In
general a failure has a witness on at most six old lines.
\end{theorem}

\begin{proof}
On contracting \(i\), the elements of \(B(i)\setminus\{i\}\)
are parallel up to sign. The new direction must be that of
\(m(i)\) up to a choice of sign \(\epsilon_i\). Hence the
necessary rows are
\begin{equation}\label{rp:eq-forced}
 q(i,j)=
 \begin{cases}
 0& j\in B(i),\\
 \epsilon_i\chi(i,j,m(i))& j\notin B(i).
 \end{cases}
\end{equation}
All entries in the second line are nonzero by fullness of the
support. Alternation is exactly
\(\epsilon_i\epsilon_j=a_{ij}\), as in \eqref{rp:eq-switch}.

Why does agreement on pairs suffice when a vertex can be named
by many pairs? At a prescribed vertex all its values are zero.
At any other vertex \(v\), no two incident lines belong to
the same part, since that pair would already have met at a
prescribed vertex. For \(i,j,k\) through \(v\), the two
cocircuits \(C_{ij},C_{ik}\) differ by at most sign. Evaluate
them at \(m(i)\), which is off \(v\). This reads that very sign,
and \eqref{rp:eq-forced} has the same ratio. Interchanging
the ordered pair negates both its cocircuit and its value.
These changes connect all ordered pairs at \(v\). Thus the rows
give a well-defined odd localization. Each restricted row is
valid by construction, so Las Vergnas's criterion in
Section~\ref{rp:sec-cells} gives the extension. Every row has
a nonzero entry and the zeros are precisely the prescribed ones.

The remaining graph argument is Harary's balance theorem
\citep[Theorem~2.1, p.~5]{rpZasBalance}. Products of edge
signs around cycles must be positive. Conversely choose one
vertex sign, then propagate it along a spanning tree. For each
other edge the tree path joining its ends forms a cycle with
it. A positive product is exactly the missing edge equation.
The graph is connected, so the two solutions differ just by
reorientation of \(d\). This test and the construction of
the rows take \(O(n^2)\) sign operations given \(\chi\).
Changing \(m(i)\) multiplies the reference row by a constant
sign, since the two choices represent the same projective
direction after contraction. This changes neither feasibility
nor any cycle product.

Split cycles along chords. As in Proposition~\ref{rp:prop-six},
the only chordless cycles besides triangles are squares on two
parts. For \(s\ge3\) their products follow by coning to a third
part. A triangle uses three labels and at most their three
chosen partners.

For \(s=2\) take any square, naming its parts \(1,2\) and
\(3,4\) on the square. Choose \(m\) to interchange the two
labels on each side for this calculation. No three of the
four meet at a point. Writing \([ijk]=\chi(i,j,k)\), we get
\[
 \begin{pmatrix}a_{13}&a_{14}\\a_{23}&a_{24}\end{pmatrix}
 =
 \begin{pmatrix}
 -[123][134]& [124][134]\\
  [123][234]&-[124][234]
 \end{pmatrix}.
\]
Each factor occurs twice in the product and there are two
minus signs. Thus every square passes, even if the original
two supports were large.
\end{proof}

\subsection{The matchings in cyclic order}\label{rp:sec-cyclic-match}

Take only double crossings and \(2m\) old lines. A saturated
prescription is a perfect matching. For \(m\ge3\) it occurs
if and only if the matching on \emph{each three pairs} occurs
in the restriction to those six lines. Indeed each triangle
in \eqref{rp:eq-gains} lives in one such restriction with its
signs unchanged. Conversely deletion of other pairs preserves
these three contacts.

Call the arrangement \emph{alternating}, denoted \(A_{3,n}\),
if \(\chi(i,j,k)=+1\) for \(i<j<k\). The vectors
\((u,u^2,1)\) with \(u\) increasing give a model. Moving the
first label to the end preserves the signs, since each
affected triple undergoes a cyclic permutation.

\begin{corollary}\label{rp:cor-cyclic}
On \(2m\) cyclic labels in alternating position, \(m\ge2\),
the saturated matchings are the antipodal matching and the
\(m\) reflections fixing no label. In particular
\(c_m(A_{3,2m})=m+1\).
\end{corollary}

\sourcecredit{For the classification, including four labels, see \citep[Theorem~C, pp.~3--4]{rpContact4}. For the reduction to three pairs
and the necessary cyclic condition when \(m\ge3\), see
\citep[Corollary~2.2 and Lemma~2.3, p.~8]{rpContact4}.}

\begin{proof}
For four labels all three matchings work by the two-part
case. On six labels the accepted rows for \(A\) in
Section~\ref{rp:sec-six} are
\[
       12|36|45,\quad14|23|56,\quad16|25|34,\quad14|25|36.
\]
Represent pairs by chords of a circle in their cyclic order.
In the last pattern all cross. In the first three none cross
and the dual tree of the regions is a path.

In any larger admissible matching, if two chords cross, every
third crosses both. Using one of the first two with any two
others shows that all pairs cross. Then each chord has \(m-1\)
other ends on each side and joins opposite labels.

If none cross, each new chord separates a region, so the dual
graph is a tree. A region meeting three chords would give a
three-chord restriction with a branching region. Thus the tree
is a path. Conversely, deleting chords contracts tree edges and
preserves the path condition. These matchings therefore pass
all three-pair tests.

A leaf gives an adjacent pair \((i,i+1)\). The next chord
along the path joins \(i-1\) and \(i+2\), since a boundary
point skipped between the two chords would supply another chord
incident to the region between them. Continuing along the path
gives
\[
   \{i-k,i+1+k\},\quad 0\le k<m,\qquad
                   j\longmapsto 2i+1-j\pmod{2m}.
\]
There are \(m\) odd residues \(2i+1\), giving the stated
reflections. Each has a path of regions. The antipodal
matching passes the crossing test on every three pairs.
\end{proof}

\Needspace{16\baselineskip}
\begin{center}
\begin{tikzpicture}[font=\small,thick]
 \foreach \x/\name/\pairs in {
  0/{path}/{1/2,3/6,4/5},
  4.5/{branch}/{1/2,3/4,5/6},
  9/{all cross}/{1/4,2/5,3/6}}{
  \begin{scope}[xshift=\x cm]
   \draw[thin] (0,0) circle (1.3);
   \foreach \i in {1,...,6}{
    \coordinate (C\i) at ({150-60*\i}:1.3);
    \node at ({150-60*\i}:1.59){\(\i\)};
   }
   \foreach \i/\j in \pairs {\draw[ivblue] (C\i)--(C\j);}
   \foreach \i in {1,...,6}{\fill (C\i) circle (1.3pt);}
   \node at (0,-2.05) {\name};
  \end{scope}
 }
 \draw[ivcoral,thin] (60:1.2)--(240:1.2);
 \foreach \a in {60,240}{\foreach \d in {.54,1.2}{\fill[ivcoral] (\a:\d) circle (2pt);}}
 \begin{scope}[xshift=4.5cm]
  \fill[ivcoral] (0,0) circle (2pt);
  \foreach \a in {60,180,300}{\draw[ivcoral,thin] (0,0)--(\a:1.2);
   \fill[ivcoral] (\a:1.2) circle (2pt);}
 \end{scope}
\end{tikzpicture}

\smallskip
\begin{minipage}{.95\linewidth}\small
\emph{Three pairs in the alternating arrangement.} The first
and last patterns occur. The middle one fails on the triangle
\(135\). The thin trees join complementary regions across the
chords. The circle records the labels of the matching. Its
chords are separate from the strands of the cut disk.
\end{minipage}
\end{center}

\section{Counting cuts in the alternating arrangement}
\label{rp:sec-enumeration}

How many positions go through exactly \(j\) old vertices? The
case \(j=0\) is the enumeration of uniform extensions by
\citet[Theorem~4.1(B), p.~266, and Proposition~7.1, p.~277]{rpZieBruhat}. We will follow the contraction
argument of \citet[Lemmas~7.2--7.3 and Theorem~7.4,
pp.~21--25]{rpChau}, allowing a tie at the boundary between
two signs. The resulting formula and the refinement of the
two cases are due to \citet[Theorem~A, p.~2, and \S3,
pp.~9--13]{rpContact4}.

\begin{theorem}\label{rp:thm-coeff}
For \(A_{3,n}\), \(n\ge3\), put \(N=n-2j\). For \(0\le 2j\le n\)
the number of ordinary positions through exactly \(j\) old
vertices is
\begin{equation}\label{rp:eq-coeff}
 c_j(n)=n\,2^{N-3}\frac{(n-j-2)!}{j!\,N!}
                     \bigl(n^2+3N-4\bigr)-n\,\delta_{j0}.
\end{equation}
All other coefficients vanish. In particular
\[
 c_0(n)=(n+4)2^{n-3}-n,\qquad c_1(n)=n(n+5)2^{n-5}.
\]
\end{theorem}

Each position has \(N\) old lines free of contacts. We first
count with one such line distinguished. The division by \(N\)
will miss exactly the saturated case of the preceding section.

\subsection{The symmetric array}\label{rp:sec-arrays}

Retain a sign for the new element. For \(i<j\) put
\(x_{ij}=x_{ji}=q(i,j)\) and leave the diagonal blank. Read a
row in increasing order of the other labels.

\begin{lemma}\label{rp:lem-rows}
These signed ordinary positions correspond bijectively to the
symmetric arrays with the following rule in every row.
A row without a zero changes sign at most once. Otherwise
it contains just one zero and replacing it by \emph{either}
sign gives a row with at most one change. Zero pairs are the
contacts. Negating the whole array reverses the new orientation.
\end{lemma}

\sourcecredit{For this row description see \citep[Lemma~3.1, p.~9]{rpContact4}.}

\begin{proof}
In the contraction by \(i\), reorient the old elements \(j<i\).
The sign of every increasing pair is then positive. Indeed the
two old labels either lie on the same side of \(i\), when the
number of transpositions and the number of sign changes are
both even, or straddle \(i\), when both are odd. This change
turns the alternating row of \(q\) into the displayed symmetric
row.

In a planar realization place the remaining vectors on successive
rays in an open semicircle, in their label order. A new direction
compared with these rays cuts the list into two consecutive
sign intervals, possibly with an empty interval or a tied ray.
Conversely a transition can be put in any gap or at any ray,
with either choice of overall sign. A tie is possible exactly
where both neighboring choices are legal. In particular an end
zero requires all the remaining entries to agree. The all-zero
row would give the parallel position and is excluded.

Since the old vertices are double, the symmetric entries specify
one value on each chosen lift of an old vertex without further
compatibility tests. Las Vergnas's criterion now applies to
the rows. Compare the formulation for this arrangement in
\citet[Proposition~2.1, p.~3]{rpPolIntervals}.
\end{proof}

\subsection{Two boundary counts}\label{rp:sec-paths}

Weight each zero pair by \(t\), once only. Denote by \(A_n(t)\)
the count of arrays whose last row is entirely negative. Write
\(A_1=A_2=1\) for the initial cases of the array calculation.
The subscript on \(A_n\) is a size, whereas \(A_{3,n}\) denotes
the arrangement. We claim
\begin{equation}\label{rp:eq-constant}
                  A_n=2A_{n-1}+t A_{n-2}\qquad(n\ge3).
\end{equation}
Every other row ends in a minus. Hence it has a positive
prefix, a possible zero and a negative suffix. Inspect
\(x_{1,n-1}\).
\begin{itemize}
\item If positive, row \(1\) is positive up to its final minus.
Delete \(1\). Its reinsertion gives each affected shorter row
a positive first entry.
\item If negative, row \(n-1\) starts and ends negative, so
is all negative. Delete \(n-1\). Reinsertion puts a minus
just before the final minus in the affected rows.
\item If zero, the earlier entries of row \(1\) are positive,
and the later entries of row \(n-1\) negative. Delete both
labels. Reinsertion combines the two preceding operations on
the surviving rows and contributes one zero pair.
\end{itemize}
In each case the final row is restored with all entries
negative. All insertions are forced and legal, including
\(A_3=2+t\).

For the second count take an \(r\)-by-\(s\) rectangle. Along
a row the signs run from minus to plus, down a column from
plus to minus, with an optional zero at a transition. Empty
initial or final runs are allowed. Its count is the weighted
Delannoy number
\begin{equation}\label{rp:eq-rectangle}
 D_{r,s}(t)=\sum_{b=0}^{\min(r,s)}
                 \frac{(r+s-b)!}{(r-b)!(s-b)!\,b!}\,t^b .
\end{equation}

Indeed the positive and zero squares occupy an upper right
region. Every zero is at a removable corner, since all squares
above and to the right in its column and row are strictly
positive, all below and to the left strictly negative.
Conversely any set of removable corners can be marked zero.
Trace the separating path from the upper left to the lower
right corner. Replace each marked south-east turn (one step
south, one east) by a diagonal. These turns share no step,
and expanding each diagonal recovers the marked corners.
A path with \(b\) diagonals has \(r-b\) south and \(s-b\)
east steps, which gives the formula.

\Needspace{14\baselineskip}
\begin{center}
\begin{tikzpicture}[x=.87cm,y=.87cm,thick,font=\small]
 \foreach \x in {0,6.6}{
 \begin{scope}[xshift=\x cm]
  \fill[ivblue!9] (0,3)--(4,3)--(4,0)--(3,0)--(3,1)--(2,1)--(2,2)--(0,2)--cycle;
  \fill[ivcoral!18] (0,2) rectangle (1,3) (2,1) rectangle (3,2);
  \foreach \j in {0,...,4}{\draw[thin,black!45] (\j,0)--(\j,3);}
  \foreach \i in {0,...,3}{\draw[thin,black!45] (0,\i)--(4,\i);}
  \foreach \i/\j/\s in {1/1/0,1/2/+,1/3/+,1/4/+,
                            2/1/-,2/2/-,2/3/0,2/4/+,
                            3/1/-,3/2/-,3/3/-,3/4/+}{
    \node at (\j-.5,3.5-\i){\(\s\)};
  }
 \end{scope}
 }
 \draw[ivblue,very thick] (0,3)--(0,2)--(2,2)--(2,1)--(3,1)--(3,0)--(4,0);
 \draw[->] (4.38,1.5)--(7.16,1.5) node[midway,above] {\(t^2\)};
 \begin{scope}[xshift=6.6cm]
  \draw[ivblue,very thick] (1,2)--(2,2) (3,1)--(3,0)--(4,0);
  \draw[ivcoral,very thick] (0,3)--(1,2) (2,2)--(3,1);
  \foreach \x/\y in {.5/2.5,2.5/1.5}{
     \node[circle,fill=white,inner sep=.5pt] at (\x,\y){\(0\)};}
 \end{scope}
\end{tikzpicture}

\smallskip
\begin{minipage}{.95\linewidth}\small
\emph{Two independent ties.} A \(3\)-by-\(4\) rectangle gives
the path diagonal, east, diagonal, south, east. Resolve a tie
by going around its square in either order. The other tie is
unaffected.
\end{minipage}
\end{center}

Two generating functions suffice for these counts. Put
\(Q=1-2z-tz^2\). The recurrence and the path description give
\begin{equation}\label{rp:eq-path-gf}
 H=\sum_{\ell\ge0} A_{\ell+2}z^\ell=\frac{1+tz}{Q},
 \qquad
 P=\sum_{r,s\ge0}D_{r,s}z^{r+s}=\frac1Q.
\end{equation}
In the second sum each step is one of two letters of weight
\(z\) or one letter of weight \(tz^2\).

\subsection{Distinguish a free line}\label{rp:sec-distinguished}

Let \(g_n(t)\) count the unoriented positions in which line
\(n\) carries no contact. Give the array the unique overall
sign making its last row end in a minus. This row consists
of \(r\) pluses followed by \(s=n-1-r\) minuses, \(s\ge1\).
The case \(r=0\) contributes \(A_n\). For \(r>0\) we claim a
contribution
\begin{equation}\label{rp:eq-bridge}
                  A_{r+1}A_{s+1}+D_{r,s}-1 .
\end{equation}
This is the step refining the split at \(\{r,r+1\}\) in
\citet[Lemma~7.3, pp.~23--24, Figure~7]{rpChau}.
There the two terms for \(t=0\) are \(2^{n-3}\) and
\(\binom{n-1}{r}-1\).

Write \(L=[r]\) and \(R=\{r+1,\ldots,n-1\}\). The entries
between these sets form the rectangle. Consider its lower left
corner \(x_{r,r+1}\).
\begin{description}
\item[Positive.] Row \(r\) is positive from that corner to
its final plus. Each row \(j\in R\) therefore has a plus at
\(r\) and ends in a minus. Its entries before \(r\) must
all be positive. The entire rectangle is positive.
The two internal triangles are now independent. On \(L\)
we have an all-positive right boundary, equivalent after
negation to the count \(A_{r+1}\). On \(R\) the initial
pluses impose no restriction before the final minus, so we
get \(A_{s+1}\).
\item[Negative or zero.] Row \(r\) ends positively, so
everything before the corner is negative. In turn each
\(i<r\) has a minus at \(r\) and a plus at \(n\), forcing
everything earlier to be negative. Thus the triangle within
\(L\) is negative. Row \(r+1\) ends negatively and has a
nonpositive entry at \(r\). All intervening entries are
negative. For \(j>r+1\) in \(R\), row \(j\) now has minuses
at \(r+1\) and \(n\), forcing negatives between them. The
triangle within \(R\) is negative too.
\end{description}
In the second case the remaining choices are exactly the
rectangles in \eqref{rp:eq-rectangle}. The forced entries
extend their rows by minuses on the left and a plus on the
right, and their columns by minuses at the bottom, so every
such rectangle works except the all-positive one. In particular
the rectangle with zero at the corner and plus everywhere else
\emph{stays}. For \(r=s=1\) the second case already gives
\(1+t\). This proves \eqref{rp:eq-bridge}.

Summing in \(r\), the two omitted end terms of the rectangle
sum are both one, and we subtracted one at each of the
\(n-2\) interior cuts. Consequently
\begin{equation}\label{rp:eq-distinguished}
\begin{aligned}
 g_n+n
   &=[z^{n-1}]\bigl(P+zH+z^2 H^2\bigr)\\
   &=[z^{n-1}]\left(\frac{z}{Q}+\frac{(1-z)^2}{Q^2}\right).
\end{aligned}
\end{equation}
Here \(zH=(1-z)P-1\).

\begin{proof}[Proof of Theorem~\ref{rp:thm-coeff}]
The cyclic symmetry of the old labels makes the count independent
of the distinguished line. Counting the choices of that line
before or after the position gives
\begin{equation}\label{rp:eq-double}
                    N c_j(n)=n[t^j]g_n(t).
\end{equation}
Suppose \(N\ge1\). Take the coefficient of \(t^j\) first
in \eqref{rp:eq-distinguished}. Since
\(Q=(1-2z)-tz^2\), we get
\[
 [t^j](g_n+n)=[z^{N-1}]
       \frac{(j+1)-(2j+1)z+(j-1)z^2}{(1-2z)^{j+2}} .
\]
For clarity, factor
\(2^{N-3}(j+N-2)!/((j+1)!(N-1)!)\) from this coefficient.
The three numerator terms then give
\[
\begin{aligned}
 &4(j+1)(j+N)(j+N-1)\\
 &\quad{}-2(2j+1)(N-1)(j+N-1)+(j-1)(N-1)(N-2)\\
 &\hspace{20mm}=(j+1)\bigl((2j+N)^2+3N-4\bigr).
\end{aligned}
\]
The vanishing factors take care of missing terms even for
\(N=1,2\). Divide \eqref{rp:eq-double} by \(N\), remembering
to remove \(n\) at \(j=0\), where \(N=n\). This proves
\eqref{rp:eq-coeff} for every positive \(N\), including
\(c_m(2m+1)=(2m+1)(m+1)\).

If \(N=0\), \eqref{rp:eq-double} says only \(0=0\).
Corollary~\ref{rp:cor-cyclic} gives \(c_m(2m)=m+1\), exactly
the value of \eqref{rp:eq-coeff} at \(n=2m,\ j=m\).
A larger contact number is impossible.
\end{proof}

\Needspace{17\baselineskip}
\begin{center}
\begin{tabular}{r|rrrrrr|r}
 \(n\)&\(c_0\)&\(c_1\)&\(c_2\)&\(c_3\)&\(c_4\)&\(c_5\)&crosscaps\\
 \hline
 3&4&6&&&&&4\\
 4&12&18&3&&&&5\\
 5&31&50&15&&&&6\\
 6&74&132&57&4&&&23\\
 7&169&336&189&28&&&120\\
 8&376&832&576&132&5&&537\\
 9&823&2016&1656&516&45&&2074\\
 10&1782&4800&4560&1800&255&6&7259
\end{tabular}
\end{center}

\paragraph{The first surfaces.}\label{rp:par-small}
The table combines \eqref{rp:eq-coeff} with \eqref{rp:eq-genus}.
Blanks are zero. Since \(b=n(n-1)\), the cell counts
\((f_0,f_1,f_2)\) for \(n=3,4,5\) are respectively
\[
 (12,24,10),\qquad (36,72,33),\qquad (100,200,96).
\]
In each case there are no three-contact positions, so the two
cellulations of Theorem~\ref{rp:thm-selected} agree. The
first row has no ordinary square at all. The jump to \(23\)
crosscaps in the fourth row comes entirely from its four
saturated matchings.

\section{Boolean intervals in a higher Bruhat order}
\label{rp:sec-boolean}

A cube of resolutions is also an interval of graphs. We will
count the intervals of each rank. In this interpretation one
must keep both signs of the new element.

Use the higher Bruhat order \(B(n,n-3)\), \(n\ge4\), in the
inversion-set description of
\citet[Theorem~4.1(B),(G), p.~266, and Theorem~4.5,
p.~270]{rpZieBruhat}. Its elements are
consistent families of \((n-2)\)-subsets of \([n]\).
In each \((n-1)\)-subset the members obtained by deleting one
element, listed in decreasing order of the deleted element,
form a packet. Consistency means that the family meets every
packet in a beginning or ending segment, possibly empty.
Covers add one member. In this corank the order agrees with
inclusion.

Replace each member by its two-element complement. In the
packet missing \(i\) these edges are the pairs \(ij\) in
decreasing \(j\). Thus in the resulting graph the neighbors
of \(i\) are an initial or final segment of the increasing
list of the other labels. Such graphs are called
\emph{coconsistent}. See
\citet[Definitions~1.1 and~1.6, pp.~2--3, and Proposition~2.2,
p.~4]{rpPolIntervals}.

\begin{theorem}\label{rp:thm-boolean}
A closed interval \([G,H]\) is Boolean if and only if
\(H\setminus G\) is a matching. The number of such intervals
of rank \(j\), including the singleton intervals at rank zero,
is \(2c_j(n)\). In particular the largest rank is
\(\lfloor n/2\rfloor\). The number of intervals of that rank
is \(n+2\) for even \(n\) and \(n(n+1)\) for odd \(n\).
\end{theorem}

The matching case of the facial-interval description and the
union of independent additions occur in
\citet[Proposition~3.1, p.~4, and Lemma~3.4, p.~6]{rpPolIntervals}.
Her Theorem~3.10, p.~7, deals more generally with the homotopy
type of open intervals. The count by rank here is
\citet[Theorem~B, p.~3]{rpContact4}. We give the argument
directly to identify the two signs.

\begin{proof}
For a signed array of Lemma~\ref{rp:lem-rows} let
\[
           G=\{ij:x_{ij}<0\},\qquad H=\{ij:x_{ij}\le0\}.
\]
Resolving all zeros positively or all negatively gives the
two coconsistent graphs. Since the zeros form a matching,
any subset of them can be made negative, independently. This
gives every graph between \(G\) and \(H\). Conversely, if two
coconsistent graphs \(G\subseteq H\) differ by a matching,
any intermediate graph takes each row from one of them.
Setting the difference to zero thus gives exactly such an
array, and the interval is Boolean.

To see that these exhaust the Boolean intervals, let \([G,H]\)
be Boolean of rank \(j\). Its \(j\) atoms add distinct edges,
and every maximal chain adds \(j\) edges, so the atoms exhaust
\(H\setminus G\). The join of any \(k\) atoms has relative rank
\(k\), hence adds exactly their \(k\) edges. Every subset
therefore occurs. If two optional edges met at \(i\), choose
a third place in row \(i\) and fix its bit. Varying the two
optional bits would produce either \(010\) or \(101\) on the
three places in order. Either pattern contradicts coconsistency.

Negation takes the interval to \([H^c,G^c]\), complements being
in the full edge set. At least one entry is nonzero, so these
two intervals differ. Passing to the unoriented position loses
exactly this factor of two. The last assertions follow from
Theorem~\ref{rp:thm-coeff}.
\end{proof}

For \(n=3\) the graph condition is empty, because a row has
only two places. All eight graphs occur and the whole poset
is a Boolean lattice of rank three. Two optional edges can now
share a vertex. The ordinary contact count still makes sense
but it misses the intervals of ranks two and three.

\paragraph{An interval of largest rank.}
One can see the existence of these intervals before computing
their number. Use the fixed-sum construction of
\citet[Lemma~4.8, p.~15, and (6.2)--(6.6), p.~19]{rpChau}.
Let \(a=\sum_{i=1}^n i-(n+1)\). Include the \((n-2)\)-subsets
of sum less than \(a\), and choose freely among those of sum
\(a\). Indeed the sum strictly increases along each packet.
The optional pairs after complementation are precisely
\(\{i,n+1-i\}\) for \(1\le i\le\lfloor n/2\rfloor\).
Compare also the modular construction of
\citet[Proposition~2 and proof, pp.~2--3]{rpPolDimension}
for \(n-3\ge2\). The sums on one packet span less than \(n\).
For a fixed residue, one may therefore leave its members
optional and include alternate open intervals between successive
representatives of that residue. Every packet still changes
membership at most once. In particular at the residue of \(a\)
the same pairs are optional, since a two-label sum ranges from
\(3\) to \(2n-1\).

\paragraph{Checks on the enumeration.}
The program \path{code/verify_contact_counts.py} performs
three comparisons. It generates signed graphs row by row to
count independent resolutions, compares the free-line count
with \eqref{rp:eq-bridge}, and checks the formula against
the polynomial recurrence and the table. The calculation
on actual multiple crossings tests the saturation criterion
separately.

\section{Positions through prescribed vertices}\label{rp:sec-support}

Suppose \(D\) contains two old vertices. If a second position
contains both of them and passes through a third, can we get
there from \(D\) by specialization? Grothendieck asks a version
of this question for a \emph{principal} target
\citep[scan~154, manuscript p.~153]{GrothCote154}.
The difficulty lies in the signs at vertices through which
neither position passes.

We first describe \emph{all} positions through a specified set
\(S\) of at least two old vertices. As usual the old labels
and the arrangement are fixed, while we forget the sign of the
new element. Write \(S_D\) for the contacts of \(D\), so our
condition is \(S\subseteq S_D\). Require the supports of
the vertices in \(S\) to be disjoint, as they must be. Call
an old line used if it meets \(S\).

\begin{lemma}\label{rp:lem-used}
Up to one common reversal, all signs at vertices on any used
line are forced. With this choice of sign, specialization is
detected on the vertices lying only on unused lines. No parallel
position can be a specialization.
\end{lemma}

\begin{proof}
Use \eqref{rp:eq-forced} on the used lines. On pairs of such
lines in different supports the equations for the
\(\epsilon_i\) are exactly \eqref{rp:eq-gains}. This graph
is connected since there are at least two parts. Either the
equations are inconsistent, or a single edge entry fixes the
common sign and all the used rows follow. At a vertex on two
or more used lines the agreement of these rows follows by
the cocircuit comparison in Theorem~\ref{rp:thm-sat}, applied
just to pairs of used lines. At a vertex on only one used
line its row already gives the value at either lift.

A nonzero entry between parts persists throughout, so a
comparison cannot improve by reversing only one position.
Zeroing further signs on the remaining vertices is exactly
the specialization test between valid positions. Finally a
parallel position would require an old line containing all
of \(S\), contrary to disjointness.
\end{proof}

\subsection{The order left by the used lines}\label{rp:sec-order}

The description by order ideals goes back to Sturmfels and
Ziegler \citep[Lemmas~3.6--3.7, pp.~32--33, and (3.6),
p.~34]{rpSZ}. In their general result the order is on strong
components of an oriented matroid program. We give a direct
version for these prescribed contacts, using the direction
from \(+\) to \(-\) in the sweep.

Suppose the equations in the lemma have a solution. Fix its
sign and choose one used line \(g\) as the line at infinity.
In the disk cut along \(g\), take the lifts with \(Y_g=+\)
for all interior vertices. Each unused line is a strand with
opposite, prescribed nonzero signs at its ends. Indeed its
crossing on \(g\) cannot be the prescribed contact on \(g\).
Direct the strand from its positive end to its negative end.

Let \(L\) be the order on the interior vertices lying on at
least one unused strand, generated by their order along these
strands. All the starting ends lie on one boundary interval,
since the signs on \(g\) change at the two lifts of its
contact. Thus \(L\) is a partial order by the directed face
argument of Theorem~\ref{rp:thm-cut}. That argument works also
for strands sharing a boundary end. Such strands cannot cross
in the interior, so the two starting ends compared at any
turn are distinct.

Some vertices in \(L\) also lie on used lines. They have
prescribed nonzero signs. Take the downward closure \(L_+\)
of the prescribed positives and the upward closure \(L_-\)
of the prescribed negatives, both in \(L\). If the two meet,
there is no position. Otherwise give the remaining vertices
the induced order
\[
             R=L\setminus(L_+\cup L_-).
\]

\begin{theorem}\label{rp:thm-support}
The two consistency tests above suffice. If they pass, positions
through \(S\) correspond bijectively to pairs
\[
    I\text{ an order ideal of }R,\qquad
    Z\subseteq\min(R\setminus I).
\]
On \(R\) give \(I\) sign \(+\), give \(Z\) sign \(0\) and
give the rest sign \(-\). The contacts are \(S\cup Z\).
In particular, with the sum on the right over all antichains
including the empty one,
\begin{equation}\label{rp:eq-fiber-count}
 \sum_{S\subseteq S_D} t^{\nu(D)-|S|}
      =\sum_{A\text{ antichain in }R}(1+t)^{|A|}.
\end{equation}
\end{theorem}

\begin{proof}
On each unused strand we must read positives, possibly one
zero, then negatives, including the prescribed ends. These
are exactly the possibilities. To place the crossing one may
choose any interior vertex or any of the intervening edges,
including those next to the ends. This is the rank-two row
test of Section~\ref{rp:sec-cells}, read on a semicircle
between the two lifts of the point at infinity. In particular
a positive forces every predecessor positive and a negative
forces every successor negative. A zero forces both strict
conditions on its two sides.

It follows that the positive set in \(R\) is an ideal and
every zero is minimal outside it. Conversely put the signs
of the theorem on \(R\) and extend them by \(+\) on \(L_+\)
and \(-\) on \(L_-\). The closure properties give the required
row on every unused line. A multiple vertex has been assigned
one value on a single lift for all its incident strands.
The remaining values were fixed on used lines. Extend by
oddness to the other lifts. All rows now pass the contraction
test, and none is identically zero. This proves existence
even for \(I=Z=\varnothing\), and proves the bijection.

For each ideal the sum over \(Z\) is
\((1+t)^{|\min(R\setminus I)|}\). Taking the minimal elements
of the complement is a bijection from ideals to antichains,
with inverse given by removing the upward closure.
\end{proof}

For example, the alternating sum on the left at \(t=-1\)
is always one for a feasible prescription. There is also a
geometric interpretation. Keeping the contacts in \(S\)
fixed gives a cubical complex with vertices the ideals.
The cube for \((I,Z)\) has as vertices \(I\cup B\) for
\(B\subseteq Z\). Embed each cube in \([0,1]^R\) using
the characteristic functions of those ideals. These cubes
meet in common faces, and the face relations are exactly
resolution of zeros. The complex contracts to the empty ideal.
For a maximal element \(a\) of \(R\), decrease coordinate
\(a\) linearly to zero, leaving all others alone. Wherever
that coordinate is positive all its strict predecessors
already have coordinate one. Thus the whole segment lies in
the complex, and the resulting subcomplex is the one for
\(R\setminus\{a\}\). Repeat.

\subsection{The first failure for a strict inclusion}\label{rp:sec-seven}

\begin{corollary}\label{rp:cor-seven}
Among arrangements with a source having at least two contacts,
seven is the least number of old lines for which
\(S_D\subsetneq S_{D'}\) can hold without \(D'\) specializing
\(D\). The target may be maximal for contact specialization
and the source may have a different maximal specialization.
\end{corollary}

\begin{proof}
Take \(S=S_D\). At most two unused lines leave at most one
vertex off all the used lines. Strict inclusion then forces
that sign to become zero. Lemma~\ref{rp:lem-used} applies.
This covers every arrangement of at most six lines since at
least four lines are used.

For sharpness take the example of
\citet[Example~6.4, p.~23]{rpContact4}. We compute the entire
fiber. Use \(A_{3,7}\), realized by the normals
\((i-1,(i-1)^2,1)\) in increasing order. Write \(ij\) for
the vertex of lines \(i,j\), and prescribe \(12,45\).
Normalize \(x_{13}=+\) in the symmetric array of
Lemma~\ref{rp:lem-rows}. Its upper rows are
\[
\begin{array}{c|cccccc}
 &2&3&4&5&6&7\\ \hline
 1&0&+&+&+&+&+\\
 2&&+&+&+&+&+\\
 3&&&+&+&x&y\\
 4&&&&0&-&-\\
 5&&&&&-&-\\
 6&&&&&&z
\end{array}
\]
Indeed \(x=y=z=-\) gives valid rows, and the lemma on used
lines forces every constant entry displayed. Rows \(6,7\)
are \(+\, +\, x\, -\, -\, z\) and \(+\, +\, y\, -\, -\, z\).
Both force \(z=-\), since even a zero there could be resolved
to \(+\). Row \(3\) starts with four plus signs. Its last two
places give exactly the five possibilities below, all allowed
also by rows \(6,7\).
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
 \foreach \i/\a/\b in {0/-/-,1/0/-,2/+/-,3/+/0,4/+/+}{
  \node[draw,rounded corners=2pt,inner sep=4pt] (v\i)
        at (2.74*\i,0) {\(\a\,\b\,{-}\)};
 }
 \draw[->] (v0)--node[above,font=\small]{\(36\)}(v1);
 \draw[->] (v2)--node[above,font=\small]{\(36\)}(v1);
 \draw[->] (v2)--node[above,font=\small]{\(37\)}(v3);
 \draw[->] (v4)--node[above,font=\small]{\(37\)}(v3);
 \node at (0,-.68) {\(q\)};
 \node at (2.74,-.68) {\(u\)};
 \node at (8.22,-.68) {\(r\)};
\end{tikzpicture}
\end{center}
\noindent\emph{The three signs at \(36,37,67\).}
Arrows point to specializations and name the new contact.
The two free crossings form a chain, giving
\(1+2(1+t)=3+2t\) in \eqref{rp:eq-fiber-count}.

Both \(u\) and \(r\) have three contacts, the largest possible
number. Only \(u\) specializes \(q\). In \(r\) the sign at
\(36\) has reversed, while the sign at \(13\) is unchanged.
\end{proof}

\paragraph{Which way do the arrows point?}\label{rp:par-principal}
In the reverse direction, when a specialization is given, one
choice of side at each contact to be released specifies a unique
generization. In particular the stable generizations of a
position with \(\nu\ge1\) contacts number \(2^\nu\). The
semistable ones, keeping exactly one contact, number
\(\nu 2^{\nu-1}\). The incidence is that of vertices and
edges of the cube of Proposition~\ref{rp:prop-cubes}. This
recovers the cube on scan~154 \citep{GrothCote154}.

On that same page Grothendieck qualifies a principal position
as critical. He also discusses oriented passages and distinguishes
elementary sweeps according to their effect on criticality
\citep[scans~151, 154--155]{GrothCote154}. Our count uses just
the binary local resolutions. The example answers the question
if one takes maximality for contact specialization as the test
for being principal. The identification of the manuscript's
class of principal positions remains open here.

The program \path{code/verify_contact_fibers.py} compares the
ideals and their optional zeros with full signed enumeration
and checks the specialization arrows in the diagram.

\subsection{Testing three contacts at a time}\label{rp:sec-triples}

Levi's enlargement lemma says that two distinct points on
no common old line can be joined by an additional pseudoline
\citep[Theorem~5.1.1, p.~2]{FelsnerGoodman2017C7}. For
vertices one can also decide larger prescriptions by testing
sets of bounded size. Here it matters which lines are kept
during a test.

\begin{corollary}\label{rp:cor-triples}
Let \(S\) consist of at least three old vertices. There is an
ordinary position through \(S\) if and only if every triple
of vertices of \(S\) admits an ordinary position in the
\emph{full old arrangement}. Testing pairs would not suffice.
\end{corollary}

\begin{proof}
Suppose every triple passes. The supports are disjoint, since
two vertices on a common old line cannot both be contacts.
The equations on the used lines are consistent. Indeed each
triangle in \eqref{rp:eq-gains} belongs to three supports,
and these triangles suffice by the chord argument in
Theorem~\ref{rp:thm-sat}.

Fix the line at infinity \(g\) as in Theorem~\ref{rp:thm-support}.
A remaining obstruction would be a directed path in \(L\)
from a prescribed negative vertex to a prescribed positive
one. Choose a used line \(i\) at the start of the path and
a used line \(j\) at its end. Retain the prescriptions on
\(g,i,j\), adding other members of \(S\) if necessary to
make three distinct prescriptions. Orient a solution for
this triple to agree with the original forced rows. This
is possible by Lemma~\ref{rp:lem-used}, since the original
solution of the sign equations restricts to a solution of
the smaller system, unique up to common reversal.

Agreement on \(g\) keeps the direction of every strand in
the path. Agreement on \(i,j\) keeps the two endpoint signs.
The path is therefore still an obstruction, contradicting
the triple test. This proves sufficiency. Necessity follows
by retaining the same position. For sharpness one may take
the rejected matching \(12|34|56\) of the alternating
six-line arrangement in Section~\ref{rp:sec-six}. Every
two of these vertices can even be joined by a straight line
in a straight realization.
\end{proof}

\paragraph{Why keep the unused lines?}\label{rp:par-order-conflict}
Take the line at infinity \(g\) and five affine lines
\[
  h:\ y=0,\qquad
  b_1:\ x=1-y,\quad b_2:\ x=0,\qquad
  c_1:\ x=5+y,\quad c_2:\ x=2+2y .
\]
Prescribe \(A=g\cap h\), \(B=b_1\cap b_2=(0,1)\) and
\(C=c_1\cap c_2=(8,3)\). The graph
\[
              y=f(x)=1+\tfrac14\min(8,\max(0,x))
\]
closes up through \(A\). It crosses \(g,h\) there. Indeed
in coordinates \((1/x,y/x)\) its two ends are rays of slopes
\(1,3\) in opposite quadrants. On every other old line
\(x=p+qy\) the function \(y-f(p+qy)\) is strictly increasing,
since \(|q|\le2\). Its single zero is the prescribed one.
Thus the graph is a valid added pseudoline.

Now include a seventh old line \(u:\ x=6y-8\). The three
supports have not changed. The required signs on \(u\)
at its intersections with \(h,b_2,c_1\), in order of
increasing height, are
\[
 \begin{array}{c|ccc}
       &h&b_2&c_1\\ \hline
    y&0&4/3&13/5\\
    \operatorname{sign}(y-f(x))&-&+&-
 \end{array}
\]
Why must a different curve give these same signs up to
reversal? On deleting \(u\) it gives the unique position
through \(A,B,C\) by Theorem~\ref{rp:thm-sat}. On each of
the six used lines the point at which the sign changes is
fixed. The sign at every further point of that line thus
follows from its signs at the old vertices, using the same
lift. The displayed sequence forces two crossings of \(u\).
This is precisely the order obstruction left after agreement
on the used lines.

\Needspace{14\baselineskip}
\begin{center}
\begin{tikzpicture}[x=.54cm,y=1.23cm,font=\small]
 \draw[thin] (-9,0)--(12,0) node[right]{\(h\)};
 \draw[thin] (1.3,-.3)--(-2.8,3.8) node[above]{\(b_1\)};
 \draw[thin] (0,-.3)--(0,3.8) node[above]{\(b_2\)};
 \draw[thin] (4.7,-.3)--(8.8,3.8) node[above left]{\(c_1\)};
 \draw[thin] (1.4,-.3)--(9.6,3.8) node[above right]{\(c_2\)};
 \draw[very thick,blue!60!black] (-9,1)--(0,1)--(8,3)--(12,3)
                  node[right]{\(D\)};
 \draw[densely dashed,thick,red!65!black] (-9,-1/6)--(12,10/3)
                  node[right]{\(u\)};
 \fill (0,1) circle (1.7pt) node[below left]{\(B\)};
 \fill (8,3) circle (1.7pt) node[above left]{\(C\)};
 \foreach \x/\y in {-8/0,0/1.33333333,7.6/2.6}
    \draw[fill=white,thick] (\x,\y) circle (1.8pt);
 \node at (-8,-.35) {\(-\)};
 \node at (.68,1.63) {\(+\)};
 \node at (7.85,2.25) {\(-\)};
\end{tikzpicture}
\end{center}
\noindent\emph{A consistent prescription after deletion.}
The solid broken line gives the three contacts, the third at
infinity. Open circles on the dashed line mark the three
entries of the sign table. They show why no solution survives
in the full arrangement.

\section{Recovering the arrangement without the words}
\label{rp:sec-inverse}

Keep the surface map, and put a mark on each exceptional edge.
Erase the line names, the directions of the moves, the numbers
on the edges and corners, and even the number of old lines.
Can we recover what was cut?

This is a form of the reconstruction problem on cote~154,
scan~47 \citep{GrothCote154}. We use the reflection rule
and the exceptional bands of Sections~\ref{rp:sec-reflection}
and~\ref{rp:sec-band}. The graph here is quite different
from the graph of regions of the original arrangement. For
that reconstruction problem, Björner, Edelman and Ziegler
recover an oriented geometry from its graph of acyclic
orientations \citep[Lemma~6.13 and Theorem~6.14, p.~286]{rpBEZ}.
Their coordinates record old hyperplanes. Our first coordinates
will record \emph{old vertices}. We must then find the old
lines and their signs in those coordinates.

\begin{theorem}\label{rp:thm-map-inverse}
For a finite nonpencil arrangement of pseudolines, the cellular
map \(\mathcal X_2\) with the subset of exceptional edges
distinguished determines the old arrangement up to homeomorphism
and relabeling, with no chosen orientations. In particular it
determines which faces represent stable positions, every contact
set, and the old signed cocircuits up to permuting and reorienting
the old elements.
\end{theorem}

We give the reconstruction in three steps. It will be useful
first to suppose we have the directions. This isolates what
we need to recover from the bands.

\subsection{Which crossings refer to the same vertex?}\label{rp:sec-wall}

Consider the first three levels of the specialization graph
of Section~\ref{rp:sec-arrows}. At level zero put the stable
positions. At level one put the positions with a single contact.
At level two put all two-contact positions and all parallel
positions, with the latter marked. Use the edges of immediate
specialization between consecutive levels. In the complex
\(\overline T\) these levels are the vertices, edges and
two-cells. The two-cells are squares and the marked
\(2n_i\)-gons. Their boundaries can be read from incidence
alone. They are embedded circles by Proposition~\ref{rp:prop-cubes}.

\begin{lemma}\label{rp:lem-wall}
On the level-one elements generate an equivalence relation by
identifying opposite edges of every two-cell, including the
marked polygons. The classes are exactly the old vertices.
In the polygon for \(i\) each class incident to \(i\) occurs
twice, and no other class occurs.
\end{lemma}

\begin{proof}
An edge crosses one old vertex \(v\), in the sense that it
joins the two resolutions of this contact. Opposite edges of a
square cross the same vertex. The boundary of a parallel polygon
runs twice around the corresponding old line, so the two
occurrences of \(v\) are opposite. Thus the rule never confuses
different vertices.

For the converse, first fix a sector at \(v\). By
Theorem~\ref{rp:thm-sectors} the complex with that sector
and with the contact at \(v\) held fixed is connected. Its
vertices represent positions with only that contact. An edge
in it comes from keeping \(v\) fixed in a two-contact square,
so it connects the midpoints of opposite edges crossing \(v\).
Consequently all occurrences in one sector belong to one class.

To cross from one sector to the next, let \(i\) be the line
between them. The small sections on either side of \(i\)
through \(v\) give the two one-contact positions
\(S_v^+,S_v^-\) at opposite edges of its polygon. They occupy
those two adjacent sectors. Going around the pencil at \(v\)
now joins all sectors. This includes a double vertex, with
two sectors, and a marked polygon with just four sides.
\end{proof}

\begin{proposition}\label{rp:prop-low-inverse}
These three levels with the parallel cells marked suffice to
recover the old arrangement.
\end{proposition}

\begin{proof}
Use a row for each edge class \(v\) and a column for each
marked polygon \(i\). We know where the zeros go. They are
precisely the incidences in Lemma~\ref{rp:lem-wall}.

For the other entries, start at a stable position and put
one plus sign in each row. Traverse the graph of stable
positions joined by level-one edges. Flip just sign \(v\)
when traversing an edge of class \(v\). A spanning tree
suffices, since this is the one-skeleton of the connected
complex \(\overline T\) of Lemma~\ref{rp:lem-fibers}.
For each \(i\) use the sign vector at any one vertex of its
marked polygon to fill the nonzero entries of column \(i\).

To justify this prescription, choose an orientation of the
starting cut and choose the lift of each old vertex on which
the cut is positive. Write \(Y_v\) for the corresponding old
cocircuit. Resolving a single contact to the other side reverses
exactly its sign, so our vector records a signed localization
at the end of the path. Another path there can change only
the overall sign. At a stable vertex of the polygon for \(i\)
the localization agrees with \(Y\mapsto Y_i\) off \(i\)
up to a common sign, by \eqref{rp:eq-arrow} or the parallel
interval in Proposition~\ref{rp:prop-cubes}. Therefore the
column is \((Y_v(i))_v\) up to a single sign. This is just the
freedom to reorient \(i\). Including the negatives of all rows
gives the complete set of signed cocircuits.

For clarity, these rows recover even the signs of the bases
once the sign of one ordered basis has been chosen. For the
row of the intersection of \(i,j\) and two labels \(k,l\)
off that vertex,
\[
       \chi(i,j,k)\chi(i,j,l)=Y_v(k)Y_v(l).
\]
Thus one basis exchange gives the sign on the next basis,
with permutations handled by alternation. Exchanges connect
all bases, since one can successively exchange elements outside
a fixed target basis for elements of it. The zeros have
already been found. The signed decomposition determines the
arrangement as in Section~\ref{rp:sec-cells}.
\end{proof}

\paragraph{Reading the three lines of a triangle.}
A stable sign triple up to reversal has four possibilities.
Changing a single sign gives the other three, so the stable
graph is complete on four vertices. There are three marked
squares. Name them \(1,2,3\) in any order.
\Needspace{12\baselineskip}
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \draw[very thick,ivblue] (0,0)--(3.2,0) (0,2.4)--(3.2,2.4);
 \draw[thick,dashed] (0,0)--(0,2.4) (3.2,0)--(3.2,2.4);
 \draw[thick,red!60!black] (0,0)--(3.2,2.4) (0,2.4)--(3.2,0);
 \foreach \x/\y in {0/0,3.2/0,0/2.4,3.2/2.4}
    \fill (\x,\y) circle (2pt);
 \node at (1.6,-.28) {\(12\)};
 \node at (-.38,1.2) {\(13\)};
 \node[red!60!black,fill=white,inner sep=1pt] at (2.43,1.83) {\(23\)};
 \node at (7.5,1.2) {\(\begin{array}{c|ccc}
       &1&2&3\\ \hline
       12&0&0&+\\
       13&0&+&0\\
       23&+&0&0
       \end{array}\)};
\end{tikzpicture}
\end{center}
\noindent\emph{The three classes of opposite edges.}
The crossing of the diagonals is only in the drawing.
Square \(1\) is the outside circuit. Square \(2\) uses
the horizontal pair and the diagonals. Square \(3\) uses
the vertical pair and the diagonals. For example, the
horizontal edges belong to squares \(1,2\), so their
class gives row \(12\). Each row has only one nonzero entry
and we may choose its lift to make it positive.

\subsection{How to recognize an arrow}\label{rp:sec-orient-edges}

Return to the undirected map in Theorem~\ref{rp:thm-map-inverse}.
Take a vertex for each face. Join faces across ordinary sides
only, to form a graph \(J\). It contains positions of every
contact number. Every edge toggles one contact. In particular
\(J\) is bipartite, and it is connected since every position
resolves to a stable one and the graph used in
Proposition~\ref{rp:prop-low-inverse} is connected. It is
simple. Different contacts give different zero sets, and
the two resolutions of one contact retain a common nonzero
sign and so are distinct even up to reversal.

\begin{lemma}\label{rp:lem-four-walk}
In any simple four-cycle of \(J\) the opposite edges toggle
the same contact. If one goes from fewer contacts to more,
the opposite one, traversed in the same direction across
the square, does also.
\end{lemma}

\begin{proof}
Lift a walk to signed localizations by keeping all unchanged
signs fixed at each step. An ordinary localization has at least
two nonzero coordinates, counting one per antipodal pair.
Indeed if there is a contact \(v\), choose two lines through
\(v\) and a third missing it. The third meets the first two
in distinct vertices, neither of which can be a contact.
The stable case is immediate.

A walk ending at the negative of its start needs at least two
steps for each initially nonzero coordinate, one to reach zero
and one to leave it. With only four steps this could work
only from exactly two nonzero coordinates. But then the very
first step would leave just one. Thus our four-cycle lifts
to a closed walk. In each coordinate the only steps are
\(+\leftrightarrow0\leftrightarrow-\). A simple four-cycle
cannot stay in one such path. It must use two coordinates
twice each, alternately, returning each to its initial value.
This proves both assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{rp:thm-map-inverse}]
The smaller part of \(J\) consists of the positions of even
contact number. Indeed its size minus the other size is
\(F(-1)=1-n<0\) by Corollary~\ref{rp:cor-counts}. This even
recovers \(n\). On faces touching an exceptional edge only
the depths zero and one occur, so the bipartition gives their
exact depths. Direct every edge between such vertices toward
the greater depth.

Transfer these directions across all four-cycles by
Lemma~\ref{rp:lem-four-walk}. It is important to use all
abstract four-cycles of \(J\). Only some are the boundaries
of dual faces of the surface.
\begin{center}
\begin{tikzpicture}[x=2.45cm,y=1.27cm,>=stealth,font=\small]
 \foreach \x/\a/\b in {0/U_e^+/S_v^+,1/D_0/D_1,2/E_0/E_1,3/F_0/F_1}{
    \node (a\x) at (\x,0) {\(\a\)};
    \node (b\x) at (\x,1) {\(\b\)};
    \draw[->,thick,blue!60!black] (a\x)--(b\x);
 }
 \foreach \i/\j in {0/1,1/2,2/3}{
    \draw (a\i)--(a\j) (b\i)--(b\j);
 }
 \node[anchor=east] at (-.31,0) {\(v\) resolved};
 \node[anchor=east] at (-.31,1) {\(v\) retained};
\end{tikzpicture}
\end{center}
\noindent\emph{Transport of a direction through squares.}
Horizontal steps change other contacts. The vertical arrows
put \(v\) on the cut. Only the first arrow needs the marks
on the surface. The number of horizontal steps is schematic.

Here is why every edge receives a direction. Temporarily use
the actual positions in the proof. For an edge toggling \(v\),
resolve every other contact at its two ends in parallel, one
at a time. Each step gives a square by independent resolution.
We arrive at an edge from a stable position to one with just
contact \(v\). Within the sector at \(v\), join the latter
position to an \(S_v^\pm\) next to an old line bounding
the sector, using the connected complex in the proof of
Lemma~\ref{rp:lem-wall}. Each move in its one-skeleton keeps
\(v\) fixed and passes through a two-contact position. Resolve
\(v\) on the same side along this move, using two four-cycles
of \(J\), one on each half of the move. The final edge joins
\(S_v^\pm\) to one of its two stable resolutions \(U_e^\pm\).
Both touch exceptional sides. Reversing the sequence of
transfers proves the claim.

The indegree at a position is now twice its contact number,
one incoming edge for each resolution. The first three
ordinary levels and their incidences follow. To add the
parallel cells, trace the exceptional edges in the original
map. At an endpoint exactly two such edges meet, and they
continue the same band by \eqref{rp:eq-flag}. For \(i\) this
walk alternates the edges over the \(v\)'s and the \(e\)'s
along \(i\), one connected circuit. Distinct bands do not
meet, again by Proposition~\ref{rp:prop-links}. Make one
marked cell for each circuit. Its incident level-one elements
are precisely the two faces on each of its \(S\)-edges.
This supplies the input of Proposition~\ref{rp:prop-low-inverse}.
To read all the contacts of a higher position take the
level-one classes below it. Each contact can be retained
while resolving all others.
\end{proof}

\paragraph{A four-sided ambiguity.}\label{rp:par-invisible-line}
The marks in Proposition~\ref{rp:prop-low-inverse} have real
content. Take four lines in general position and add as a
fifth old line the join of \(12\) and \(34\). This creates
no new vertex. The \emph{unmarked} three levels are identical
before and after this addition.

Indeed identify the old vertex lifts in the two pictures.
On each of the original lines the contraction test is unchanged,
since the additional line meets it at an existing vertex.
On the fifth line there are just two vertices. Every nonzero
pair of values is a valid rank-two row, including a zero in
either place. The pair \((0,0)\) is also allowed, as the
parallel case. It occurs precisely at the old position with
contacts \(12,34\), unique by Theorem~\ref{rp:thm-sat}.
Thus the same signed localizations occur, with the same
coordinate comparisons. The ordinary square at \(12,34\)
has become a parallel quadrilateral. This example concerns
the three levels with the marks forgotten. It does not assert
that the full unmarked surface maps agree.

\begin{corollary}\label{rp:cor-count-known}
Given the number \(n\) of old lines, the first three levels
alone, without the parallel marks, determine the arrangement
up to homeomorphism and relabeling.
\end{corollary}

\begin{proof}
A two-cell with more than four sides is necessarily parallel.
Let \(m\) be their number. If \(m=n\) we have all the marks.
Otherwise some old line \(i\) has just two vertices \(v,w\).
The remaining lines split into \(p\) through \(v\) and \(q\)
through \(w\), with \(p,q\ge1\) and \(p+q=n-1\).
Every crossing between the two families is a distinct double
vertex. Each line in the first family has \(q+1\) vertices,
and each in the second has \(p+1\).

We can therefore find the unordered pair \(p,q\). If \(n=3\)
both are one. For \(n>3\), if the smaller size is one, \(m=1\).
Otherwise \(m=n-1\) and the half-perimeters of the large
polygons are \(p+1\) repeated \(q\) times and \(q+1\)
repeated \(p\) times. If all are equal, \(p=q\).

These sizes suffice. Cut along \(i\), separating the strands
slightly at the two pencils. The ends form four consecutive
packets, alternating between the families. Within each family
the strands are disjoint, so their two orders are opposite.
Each strand crosses the other family once in the order forced
by the parallel strips it traverses. Thus we get the ordinary
rectangular grid up to relabeling. Matching this grid on the
two disks, restoring the two pencils on the boundary and
gluing proves the claim.
\end{proof}

\paragraph{Recognition.}\label{rp:par-recognize}
Theorem~\ref{rp:thm-map-inverse} also gives a finite test of a
candidate marked map. Perform the construction, rejecting any
failed consistency test. Read the candidate old triples by basis
exchanges, checking agreement on all paths by testing each
exchange against the signs obtained along a tree. Check the
rank-three chirotope axioms as in Section~\ref{rp:sec-image},
requiring a basis and each pair to be in a basis. For a valid
result generate all odd localizations by the row test,
construct the reflection map and compare the two marked maps
by their flag involutions. The comparison can simply try all
bijections of finite flag sets. Acceptance supplies a witness,
and the theorem ensures that an actual map passes. This tests
the stated reflection construction, with no numerical weights
or choice of a second graph required.

The program \path{code/verify_map_recovery.py} starts with
the corner walks of Section~\ref{rp:sec-links}. It discards
the original names, leaving just the incidences and exceptional
marks. It compares all recovered depths and the entire
cocircuit matrix with the originals, allowing one sign per
row and one per column.

\section{How to record a circle on a surface}\label{rp:sec-curves}

The ends of our strands had names and a cyclic order. What
can we forget if all we want is the relative position of a
circle? On 5 January 1984 Grothendieck puts the question for
a compact surface \(X\) with a cellular graph \(K\)
\citep[scan~88, manuscript p.~87]{GrothCote154}.
A standard circle \(D\) meets \(K\), and at every meeting it
crosses all the branches at a point of even valence. His
\(\Phi(D)\) is the set of facets met by \(D\). He proposes
equality of these sets as a criterion for isotopy through
standard circles with fixed set of visited vertices, and
also for motion by automorphisms of the pair starting at
the identity. The formulation allows repeated visits to an
open edge.

\subsection{Two tests of the facet criterion}\label{rp:sec-torus}

Take the torus \(\mathbb R^2/\mathbb Z^2\) with its coordinate
circles as graph. There is one vertex, and the two open edges
bound a single open disk. For \(m=1,2\) draw
\[
           D_m(t)=(t,mt+1/3)\pmod {\mathbb Z^2},
                  \qquad t\in\mathbb R/\mathbb Z.
\]
The first coordinate makes this an embedding. The vertical
edge is crossed at height \(1/3\), the horizontal edge at the
\(m\) solutions of \(mt+1/3\in\mathbb Z\). All crossings are
transverse and the vertex is avoided. Thus \(\Phi\) is the
same for both circles.

\Needspace{12\baselineskip}
\begin{center}
\begin{tikzpicture}[x=3.45cm,y=3.45cm,>=stealth,font=\small]
\foreach \x/\m in {0/1,1.8/2}{
 \begin{scope}[shift={(\x,0)}]
   \draw (0,0) rectangle (1,1);
   \foreach \u/\v in {0/0,0/1,1/0,1/1}
      \fill (\u,\v) circle (1.3pt);
   \foreach \a in {0,1}{
      \fill (\a,1/3) circle (1.6pt);
      \draw[->] (.41,\a)--(.55,\a);
      \draw[->] (\a,.57)--(\a,.71);
   }
   \node[left] at (0,1/3) {\(1/3\)};
   \node at (.5,-.22) {\(D_{\m}\)};
   \ifnum\m=1
     \draw[very thick] (0,1/3)--(2/3,1) (2/3,0)--(1,1/3);
     \foreach \a in {0,1} \fill (2/3,\a) circle (1.6pt);
   \else
     \draw[very thick] (0,1/3)--(1/3,1) (1/3,0)--(5/6,1)
                        (5/6,0)--(1,1/3);
     \foreach \a in {0,1} \foreach \b in {1/3,5/6}
                       \fill (\b,\a) circle (1.6pt);
   \fi
 \end{scope}
}
\end{tikzpicture}
\end{center}
\noindent\emph{The same three open cells.}
Identify opposite sides with the arrows agreeing. The right
circle returns to the horizontal side once more than the left.

The displacement of a lift over one period is \((1,m)\).
It is constant in any homotopy of parametrized loops, since
it varies continuously in \(\mathbb Z^2\). Even allowing
simultaneous negation, the displacements differ. Thus neither
form of isotopy is possible. Even adding the two crossing
counts to \(\Phi\) would fail, as the same calculation with
\(m=1,-1\) shows.

\paragraph{One bank.}\label{rp:par-klein}
The discussion on scan~90 \citep{GrothCote154} singles out
curves for which the two local sides form one circle. Does
that help? Glue the square to a Klein bottle by reversing
the vertical side identification. In the plane the deck
transformations are generated by
\[
       a(x,y)=(x+1,-y),\qquad b(x,y)=(x,y+1).
\]
Use the images of the square sides as graph. Take the segments
\[
 (0,1/3)\longrightarrow (1,m-1/3),\qquad m=2,3 .
\]
Each gives a simple closed curve since the first coordinate
traverses the unit interval just once and the endpoints are
identified by \(b^m a\). These are one-sided because the
identification reverses orientation. Each crosses the vertical
edge once and the horizontal edge \(m-1\) times, missing the
vertex. The corner at the vertical seam is a topological
crossing and can also be smoothed there.

Write a deck transformation uniquely as \(b^j a^k\).
The parity of \(j\) is a homomorphism to \(\mathbb Z/2\),
since \(aba^{-1}=b^{-1}\). Changing the lift conjugates the
element of a loop, and reversing the loop inverts it. Neither
operation changes this parity. Nor can a homotopy change it,
by lifting a homotopy square and comparing its two vertical
edges. The two values of \(m\) therefore separate the curves
even up to unoriented free homotopy. Restricting to one bank
still leaves the facet criterion false.

\subsection{What the cut faces remember}\label{rp:sec-pairings}

For a normal curve in a triangulation, the arc segments of a
triangle always join different sides. Edge counts then determine
the corner counts. For example, with counts \(a,b,c\) on the
three sides there are \((a+b-c)/2\) segments joining the first
two. See \citet[\S2.3, p.~6]{rpTrace} for normal coordinates
and normal isotopy. We allow arcs returning to the same side
and faces of arbitrary degree. Here is a criterion for motion
by automorphisms of the pair.

\begin{proposition}\label{rp:prop-arcs}
Let a finite tame graph \(K\) cut a closed surface into disks
with polygonal boundary walks. Take tame embedded circles
meeting the graph finitely, transversely on open edges. At
each visited vertex require the two germs of the circle to
lie in distinct sectors. Two such circles are carried one
to the other by an ambient isotopy preserving \(K\) setwise
and fixing its vertices throughout if and only if the
following records agree.
\begin{enumerate}
\item On each edge, in a fixed direction, number the crossings
in order. Record also the visited vertices and the two sectors
used at each.
\item In every cut-open disk record the pairing of the marked
boundary points by its arcs. Each crossing gives a mark on
each copy of its edge. Each visited sector marks the corresponding
corner. Keep all occurrences of repeated sides and corners
distinct.
\end{enumerate}
For a circle missing the graph record just its containing face.
\end{proposition}

\begin{proof}
A motion of the pair starting at the identity preserves the
edge orders and the individual sides and sectors. Indeed the
finite sets of incident germs and sides cannot be permuted
continuously. Cutting the motion open carries along the arcs
with their endpoints. This proves necessity.

Conversely, interpolate monotonically on each edge to bring
corresponding crossings together. In interval coordinates
interpolate linearly between the identity and the increasing
piecewise linear map taking one list to the other. The
boundary isotopies on all copies of an edge agree upon gluing.
Extend them over each disk by coning. This gives an ambient
isotopy after gluing, including at a vertex occurring several
times in the boundary walk.

The two arc systems in each disk now have the same endpoints,
all distinct by the sector hypothesis. Match the arcs by their
endpoints, fixing the boundary. This matches the complementary
regions as well. Indeed each arc cuts off the same boundary
intervals in the two pictures, so cutting along it gives
the same two smaller pairing problems. The pieces are disks
by the Jordan--Schönflies theorem
\citep[p.~860]{rpCairns}. Extend the boundary maps of the
pieces by coning. This gives a disk homeomorphism fixing the
outer boundary pointwise.

In the case of a circle inside a face, match the inner disks
and the regions between the two boundaries. Each such region
is an annulus. To see the required extension directly, join
the two boundaries by a simple arc, thicken it to a narrow
strip and remove the strip interior across the region.
The remaining region is a disk by the same theorem.
Match the strips and then these disks, using the identity
on the outer boundary and matching the inner circles in
their boundary orientation.

Finally for a homeomorphism \(h\) of the unit disk fixing
its boundary use the Alexander trick
\citep[Lemma~2.1, p.~50]{CSFarbMargalit}. At time \(t>0\)
put \(t h(x/t)\) on \(|x|\le t\), and the identity elsewhere.
At time zero use the identity. The displacement is at most
\(2t\). These isotopies fix every boundary point, so they
descend simultaneously to the original surface.
\end{proof}

\paragraph{Why the kind of isotopy matters.}\label{rp:par-fold}
Transversality of each curve separately does not imply
constancy of the crossing counts in a continuous family.
Take the horizontal axis as an open edge in a small chart.
At time zero use \(y=x\). For small \(t>0\) replace the segment
over \([-t,t]\) by the broken line with successive vertices
\[
      (-t,-t),\quad(-t/2,t/2),\quad(t/2,-t/2),\quad(t,t).
\]
This stays a graph and converges uniformly to the original
arc. All three crossings are transverse, while at time zero
there is just one. The modification can be made at a single
crossing of the first torus example, leaving the rest fixed.
No vertex is visited. Thus the necessity argument in the
proposition needs the motion of the graph and circle together.
The criterion classifies that motion. It would be too strong
for the continuous families just exhibited.

\paragraph{Where a tether ends.}\label{rp:par-tether}
A final distinction concerns cutting an arc itself. A tether in
a disk has one interior endpoint and one boundary endpoint,
and otherwise stays in the interior. A proper chord marked
at an interior point gives two tethers meeting just there,
with distinct boundary ends. Conversely the union of such a
pair is a marked embedded interval. Ordering the pair orients
the chord from the first boundary end to the second. A single
radius of the unit disk can be completed by any other radius.
Nothing in the pairing requires the different completed chords
to meet at most once or makes disjointness transitive. These
are separate conditions in Proposition~\ref{rp:prop-disk}.

\section{Weights, sides and the second graph}\label{rp:sec-weights}

The reconstruction uses one bit of information on each edge,
whether it is exceptional. What do the numerical tests in the
notes measure? Three different counts enter here.

\paragraph{The angular sectors.}\label{rp:par-expanded}
On scans~17--19 of cote~154 \citep{GrothCote154} one polygon
records the incident arrows and another is obtained by expanding
their weights and inserting places for the weights of the
intervening sectors. In the first graph of
Section~\ref{rp:sec-arrows}, both sorts of weight count gaps
on the boundary of the cut. In the expanded polygon of scan~18
these gaps give vertices and the signed strand ends give
edges. This is the dual of our convention for \(P(D)\).

For three old lines forming a triangle, take a stable cut.
Up to naming and orienting the strands the six ends read
\(1,2,3,\bar1,\bar2,\bar3\). There are three specialization
arrows, one for each old vertex, since any one sign can be
set to zero. Each fan takes one gap. No two share an end,
since the first vertex encountered from that end would have
to be both apices. The resulting three arrow weights and
three sector weights are all one.

Now pass through \(12\). In the example of
Section~\ref{rp:sec-packets} the ends read
\(1,2,\bar3,\bar2,\bar1,3\) in one direction. The two
resolution intervals \(1,2\) and \(\bar2,\bar1\) have length
one. The other intervals run from \(2\) to \(\bar2\) through
\(\bar3\), and from \(\bar1\) to \(1\) through \(3\).
They are the corridors along \(2\) and \(1\), of length two
each. Thus four arrows take the six gaps in blocks of lengths
\(1,2,1,2\). The four sectors of weight zero still have their
places in the cyclic incidence. At a parallel position the
sum changes to \(2(n-1)\) by \eqref{rp:eq-corridor-weights}.

\subsection{A face equation on the four-valent graph}
\label{rp:sec-numerical}

A second set of weights belongs to the proposed pair of graphs
\(K,L\). On scan~171 \citep{GrothCote154}, \(K\) has four
branches at interior vertices. Its opposite branches continue
through each other to form a curve \(K'\) before the crossings
are identified. A second graph \(L\) has even valences, with
transversality at meetings of the two graphs. The list specifies
a vertex of \(L\) on each edge \(a\) of \(K\) and a multiplicity
\(\nu_a\). It also describes a count \(\nu_s\) of points of \(L\)
common to the four outgoing arms at \(s\), and sets \(\varepsilon_s=1\)
if \(s\) lies on \(L\), zero otherwise. The wording of the
endpoint for the count on an arm refers to a vertex of \(K\)
on the edge, where the preceding clause has singled out a
vertex of \(L\). The face
equation can be tested independently of that reading.

\begin{proposition}\label{rp:prop-numerical}
Take a closed surface with a four-valent cellular graph \(K\)
and face set \(\mathcal F\). Count the corners and sides on
each polygonal boundary with multiplicity. For integral data
satisfying the equation on scan~171,
\begin{equation}\label{rp:eq-numerical}
   \sum_{s\text{ corner of }F}(2\nu_s+\varepsilon_s)
      +\sum_{a\text{ side of }F}\nu_a=2n
                       \qquad(F\in\mathcal F),
\end{equation}
one has
\[
  n|\mathcal F|=4\sum_s\nu_s+2\sum_s\varepsilon_s+\sum_a\nu_a .
\]
On each face the number of corners marked by \(\varepsilon=1\)
has the parity of the sum of its edge multiplicities.
\end{proposition}

\begin{proof}
Sum over faces, using four corners at every vertex and two
sides at every edge, and divide by two. Reduction of a single
face equation modulo two gives the second assertion.
\end{proof}

The closed-surface hypothesis matters. The same scan allows
boundary with univalent ends. Boundary sides need not occur
twice. The \(2n\) in \eqref{rp:eq-numerical} and that for
expanded polygons play different roles. Equality of the totals
does not identify the individual weights.

\paragraph{A test the weights miss.}\label{rp:par-banks}
A bank is a continuous choice of side along \(K'\).
For a circle component, transport a local side once around it.
If it returns unchanged either initial choice gives a section.
If it returns reversed there is none. For \(r\) components
the total is \(2^r\) if every return is trivial, zero otherwise.
Equivalently, choose a direction on a component. In the
oriented tangent direction a side and a local orientation of
the surface determine one another. The side return is
therefore the product of the edge signs of
Section~\ref{ivs:signed-rotations} along that component.

For example, use the first two rows of the two-loop table on
p.~\pageref{ivx:twisted-loops}. Give the vertex
\(\nu_s=1,\ \varepsilon_s=0\) and both edges multiplicity one.
Each face walk counts the vertex four times and each edge
twice. Its total is \(8+4=12\), so \(n=6\), and the global
equation reads \(6=4+0+2\). In both maps the opposite branches
give the two individual loops after separation. The torus
has four bank choices and the Klein bottle has none, because
the first loop reverses sides. These are tests of the numerical
equations on abstract maps. No realization by \(L\) or an
arrangement has been presumed.

\subsection{Which additional data would have to be recovered?}
\label{rp:sec-additional}

The two-loop example helps separate three questions in
Grothendieck's successive formulations.

\paragraph{Colors and signs.}\label{rp:par-colors}
On scan~48 the red and black subdivisions of the boundary
of \(F\) have \(2n\) vertices each. We read them as
interleaved. The \(4n\) places include the old vertices of
valence four and the new ones of valence two. The chain
between successive old vertices is a \emph{large edge}.
The two colors are assigned on \(K\) itself. Consequently
a polygon isomorphism fixing the ends of a shared small
edge preserves the colors throughout, by alternation.
The unfinished line on scan~48 that sends red to black
would require a change of convention, for instance a
coloring chosen separately on each polygon. The constancy
of the isomorphism along a large edge in
Section~\ref{ivs:polygon-circuit} is independent of this
difficulty \citep[scan~48]{GrothCote154}.

A bank gives a sign \(\varepsilon_F(a)\), positive if the
chosen side of \(a\) faces \(F\). Use occurrences throughout.
Crossing the edge negates the sign. Continuing through a
bivalent vertex on the same side preserves it. At a crossing
of two branches, follow one branch across the other,
remaining on a fixed side of the first. The signs on the two
successive pieces still agree. These are the three local
rules of scan~48. They determine signs from a bank. How
much of the bank can be read from the polygons?

\Needspace{14\baselineskip}
\paragraph{The midpoint test.}\label{rp:par-midpoint}
On scan~50 one bivalent critical point \(s\) is assigned
to each large edge in the proposed subdivision. The margin
describes a closed interval with red ends, centered at \(s\),
containing \(\nu(s)\) black points. Count in steps of the
alternating subdivision. There are \(2\nu(s)\) steps in
this interval. Thus
\[
  \text{the center is black for odd \(\nu(s)\), red for even \(\nu(s)\).}
\]
\begin{center}
\begin{tikzpicture}[x=1.02cm,y=1cm,font=\small]
 \draw[thick] (-1,1.06)--(1,1.06) (-2,0)--(2,0);
 \foreach \x/\y in {-1/1.06,1/1.06,-2/0,0/0,2/0}
    \draw[very thick,red!65!black,fill=white] (\x,\y) circle (2.6pt);
 \foreach \x/\y in {0/1.06,-1/0,1/0}
    \fill (\x,\y) circle (2.6pt);
 \node[above] at (0,1.12) {\(s\)};
 \node[above] at (0,.06) {\(s\)};
 \node[anchor=east] at (-2.45,1.06) {\(\nu=1\)};
 \node[anchor=east] at (-2.45,0) {\(\nu=2\)};
 \node[anchor=west] at (2.45,1.06) {black center};
 \node[anchor=west] at (2.45,0) {red center};
\end{tikzpicture}
\end{center}
\noindent\emph{A transition interval.} Open circles denote
red points. Each step changes the color, including the last
step into the midpoint.

There is a real difficulty in the text. The interlinear
addition reads as assigning even weight to black, with
the second color hard to make out. This would reverse the
midpoint test. The calculation here is conditional on the
red ends and the stated count of black points. It does
not settle the reading of the insertion
\citep[scan~50]{GrothCote154}. Compare the transcription of p.~49 by Claude Opus~5.5
with its more cautious interpretation of the same words.

Under this convention one can test the stronger requirement
that the closed intervals be pairwise disjoint. For at least
two distinct centers \(s_i\) in cyclic order, let \(d_i\)
be the forward distance from \(s_i\) to \(s_{i+1}\) and
write \(\nu_i=\nu(s_i)>0\). After checking the colors, the
test is exactly
\begin{equation}\label{rp:eq-clearance}
 d_i-\nu_i-\nu_{i+1}\ \geq\ 2\qquad\text{for every }i .
\end{equation}
Indeed this difference is even because the proposed ends
are red. A zero would give a shared endpoint. Positivity
leaves room for both radii in every gap and so suffices.
It also gives a unique midpoint in each complementary gap,
the proposed place of a four-valent vertex. In particular
\(r\) such intervals require \(\sum_i\nu_i+r\leq 2n\).
For prescribed centers this sum alone cannot detect an overlap.

Two canceled drafts illustrate the danger of combining the
conventions \citep[scans~49, 51]{GrothCote154}. On scan~49
the insertion of \(\nu(s)/2\) red points next to a critical
point breaks off at a condition. On scan~51 the formula for
the red points on \(L\) appears to exclude critical points
of \emph{even} order from \(K\cap L\). A reading with
\emph{odd} would reverse the exclusion. Moreover the set
\((a\cap L)\cap\partial a\) in the search for neighbors is
empty for an open edge \(a\). Neither trial supplies the
missing convention. For the even reading and a different description of the neighbors
compare the reading of pp.~48 and 50 by Claude Opus~5.5.

\paragraph{Following the critical points.}\label{rp:par-antipodes}
In the proposal on scan~50 the sign at \(s\) is positive
exactly when its antipode \(t\) is also critical, then of
the same index. Positive points therefore come in pairs.
If there is such a pair and each open arc between its points
contains a critical point, there are at least four critical
points. Requiring a further point in just one arc gives
only three by this argument. The sentence at the foot of
scan~50 is incomplete. Compare the margin of scan~52
\citep[scans~50, 52]{GrothCote154}.

Here is the count in the proposed passage to a neighboring
face \(F'\). Take the shared large edge \(a\) positive on
\(F\), with critical point \(s\). Use the two critical
neighbors \(u,v\) of \(t\), one on each open arc from
\(s\) to \(t\). Put \(\alpha=\widehat{usv}\), including
its ends. Its open complement contains just one critical
point, \(t\). Primes denote transport by the polygon
isomorphism. Suppose, as on scan~52, that the critical
points of \(\alpha\) correspond bijectively to those of
\(\alpha'\), with the sign preserved except at \(s'=s\),
where it reverses. Suppose also that \(t'\) ceases to be
critical and that the open complement of \(\alpha'\) has
\(k=0,1\) or \(2\) critical points, all negative. Writing
\(N\) for the critical count and \(P\) for the positive
count, we obtain
\begin{equation}\label{rp:eq-critical-count}
          N'=N-1+k,\qquad P'=P-2.
\end{equation}
The closed arc accounts for both endpoints exactly once.
It loses one positive sign. The discarded point \(t\)
accounts for the other. The hypotheses on transport are
essential to this deduction.

\paragraph{Forgetting the intervals.}\label{rp:par-propagation}
Scans~54--55 propose to work with large edges alone.
Match the polygons along \(a\). In this proposal the
large edges common to both form a closed arc \(A\)
containing \(a\). On \(A\) only the sign of \(a\) changes.
On the complementary arc the three revised drawings give
the following two lists of signs, up to exchange of faces.
The exterior signs \(e_1,e_2\) agree on the two lists.
\[
\begin{array}{c|c|c}
 \text{large edges}&\text{one face}&\text{other face}\\ \hline
 (3,2)&e_1,+,e_2&e_1,e_2\\
 (3,3)&e_1,+,e_2&e_1,-,e_2\\
 (3,4)&e_1,+,e_2&e_1,-,-,e_2
\end{array}
\]
The two outside edges on each side explain the interior
counts \((1,0),(1,1),(1,2)\) given on scan~55. The range
from three to five in the prose of scan~54 does not fit
the first row. Compare the original drawings
\citep[scans~54--55]{GrothCote154} with the interpretation of pp.~53--54 by Claude Opus~5.5, where the
list starts at \((3,3)\) and ends at \((3,5)\), but the
diagram again has the counts in the table. These are counts of edges.
Identifying them with critical point counts requires the
one-point rule on the edges under consideration.

\begin{proposition}\label{rp:prop-propagation}
For a connected family of faces with these prescribed
matches, the signs on one face determine at most one
assignment on the family. Existence for the stated sign
rules is decidable by equalities and sign reversals alone.
If the face with the positive middle entry is also positive
at \(a\) in every comparison, passage from the positive
side of a shared edge to its negative side decreases the
number of positive large edges by two.
\end{proposition}

\begin{proof}
In the unequal cases the lengths fix the lists up to the
outside signs. In the equal case either middle sign fixes
the other. This gives uniqueness by following any tree of
adjacencies from the given face.

For existence use Harary's balance criterion
\citep[Theorem~2.1, p.~5]{rpZasBalance}. Take a variable for every side occurrence.
Join two variables with label \(+1\) for an equality and
\(-1\) for a reversal. Include the bank rules above. For
each prescribed value, including the fixed middle signs
in the unequal cases, join its variable to one extra
vertex of value \(+1\) with that value as label. In the
equal case require just opposite middle signs. The system
has a solution precisely when every circuit has product
\(+1\). Indeed, propagate along a spanning tree in each
component and check every remaining edge, including loops.
A component missing the extra vertex has two choices of
initial sign. This also counts the possibilities when no
initial face is prescribed.

For the last assertion only \(a\) and the interior parts
of the two lists can change the positive count. The former
loses one positive sign and the latter lose one in every row.
\end{proof}

Thus with the last hypothesis there is no directed cycle.
In a finite family there must be a face with no outgoing
comparison. If every face has a positive edge, some such
edge must escape the comparisons. This is precisely where
a qualification on scan~55 matters. The proposed argument
excludes exceptional or supercritical faces. It cannot
determine signs across them without further rules. Nor does
the table by itself prove the alignment of the two positive
signs used in the last assertion.

\paragraph{The structural map.}\label{rp:par-structural}
What would the second graph add? On scan~46 the map
\(\varphi:\mathcal X\to X\) is to immerse faces, fold across
edges and have a double fold at a vertex of \(K\). Put
\(X_1=\bigcup D_i\) for the union of the old curves.
The proposed equality \(L=\varphi^{-1}(X_1)\) carries a
marginal restriction to the region outside the corridors
about \(K_0\). There the text considers
\[
  s\in K\cap L=(\varphi|_K)^{-1}(X_1).
\]
Its proposed criterion for \(\varphi(s)\) to be a vertex
is that \(s\) be a vertex of \(L\) but \emph{not} a vertex
of \(K\). Restricting the displayed intersection to vertices
of \(K\) would miss these very points
\citep[scan~46, item~i]{GrothCote154}.

At critical points where the marked bank lies outside
\(F\), the contour is to bulge out to give a modified
closed face \(F'\). The position would then be represented
by \(\varphi(\delta'F)\), its affine arrangement by the
marked disk \((F',F'\cap L)\). Canonicity would require
comparing the disks for different choices of bulges,
respecting the marking. For \(F\) to be on the privileged
bank at \(s\), the branches of \(L\) through \(s\) must,
according to the margin, all meet again at another point
of the boundary. The text changes \emph{suffices} to
\emph{is necessary}. It supplies no converse
\citep[scan~46, item~j]{GrothCote154}.

A draft dated January~1, 1984, on scan~160 proposes
\(L\cup K_0\) as an inverse image, with an uncertain
superscript on \(X_1\). It would first displace the
exceptional boundary arc into the face. The \emph{whole
leaf} is crossed out, in addition to the local deletions
\citep[scan~160, items~a and~d]{GrothCote154}. This leaves
the qualification on scan~46 in force for that formulation.

Scans~46--47 distinguish the exceptional sides according
to the stability of the two incident positions. In the
band model of Section~\ref{rp:sec-band}, the two occurrences
at an old edge are stable and those at an old vertex have
one contact. The flag rule \eqref{rp:eq-flag} retains the
occurrences even when an old line has only two vertices.
The reconstruction on scan~47 asks what one can deduce
from \(K\), the vertex indices and the ordinary and exceptional
edge weights. Theorem~\ref{rp:thm-map-inverse} uses the
exceptional marks directly. A symmetry of neighborhoods
as proposed on the same scan must also respect \(L\) on
the adjoining faces, with compatible involutions where
neighborhoods overlap. Polygon transport alone supplies
no such extension \citep[scans~46--47]{GrothCote154}.

A trial gluing on scan~113 loses the vertex \(s\). A second
retains a vertex but leaves the circuits around a hole
untraced. This is why the endpoint comparisons and the check
of the full return in Proposition~\ref{rp:prop-links} are
separate. For other possible gluings see
Section~\ref{ivs:trials}. In particular the periodic row of
Example~\ref{ivx:periodic-row} gives only four permutations
of the square, and the one-square torus after
Proposition~\ref{ivp:fixed-cells} has branch points besides
the center. Generation of the whole dihedral group and freeness
on the one-skeleton require their own tests
\citep[compare scans~73--76, 113]{GrothCote154}.

\paragraph{The space of realizations.}\label{rp:par-realizations}
For an oriented matroid of rank three, Dobbins proves that
its realization space in the pseudolinear Grassmannian is
contractible. The corresponding statement for a prescribed
chirotope uses the oriented pseudolinear Grassmannian
\citep[\S2.6, pp.~1237--1238, and Theorem~2.7.1,
p.~1239]{rpDobbins}. These spaces use weighted pseudosphere
arrangements modulo \(O(3)\) and \(SO(3)\), respectively.
The weights there belong to the representing pseudospheres.
The theorem gives no immediate conclusion about a fiber
with an old drawing fixed pointwise, or the topology of
the choices of a second graph and a folding map.

Thus for the specified marked map we can identify the old
arrangement, or decide that there is none. The broader problem
of deriving the marks and the second graph with the required
local symmetries from numerical data alone remains separate.

\chapter{Affine polygons and the areas of their corners}
\label{ap:chapter}

Let one side of a quadrilateral shrink to a point. The areas of
the four corner triangles give the limiting shape up to an affine
transformation, provided the vertices still span the plane. Can
one also recover the line along which the side shrank?

\begin{center}
\begin{tikzpicture}[x=1.64cm,y=1.64cm,font=\small]
\foreach \offset/\t/\r in {0/-.5/-.5,2.50/0/-.5,5/0/.5}{
 \begin{scope}[shift={(\offset,0)}]
 \coordinate (A) at (0,0);
 \coordinate (B) at (1,0);
 \coordinate (C) at (1,1);
 \coordinate (D) at ({1+\t},{1+\r*\t});
 \draw (C)--(B)--(A)--(D);
 \draw[blue!65!black,thick] (.27,{1-.73*\r})--(1.48,{1+.48*\r});
 \foreach \p in {A,B,C,D}{\fill (\p) circle (1.45pt);}
 \node[below left] at (A) {\(s_0\)};
 \node[below right] at (B) {\(s_1\)};
 \ifdim\t pt<0pt
   \node[above right] at (C) {\(s_2\)};
   \node[above] at (D) {\(s_3\)};
   \node at (.68,-.52) {\(t=-1/2,\ r=-1/2\)};
 \else
   \node[above] at (.98,1.34) {\(s_2=s_3\)};
   \ifdim\r pt<0pt
     \node at (.68,-.52) {\(t=0,\ r=-1/2\)};
   \else
     \node at (.68,-.52) {\(t=0,\ r=1/2\)};
   \fi
 \fi
 \end{scope}
}
\end{tikzpicture}\par
\small\parbox{.9\linewidth}{Take \(s_0=(0,0)\), \(s_1=(1,0)\),
\(s_2=(1,1)\) and \(s_3=s_2+t(1,r)\). The last two pictures
have the same four vertices with the same labels. The line
through the ends of the third side has two different limits.}
\end{center}

Grothendieck gives us both versions of the question. On the first
sheet he specifies all the side lines. On scan~6 he works
with the four vectors alone and asks whether the resulting map
to a projective plane is onto \citep[cote~73, scans~2, 6--7]{GrothCote73}.
The answer for the vectors is yes, even in families. With the lines
retained the parameter space is the blowup of that plane at a
projective frame. At a collapsed side one
can recover the missing line from the differential of the four
area measurements.

\section{Side lines at a collapsed edge}
\label{ap:sec-lines}

Use an indexed cycle of length \(n\geq3\). All indices are taken
modulo \(n\). The flags of the abstract cycle and their two
involutions were described in
Theorems~\ref{io:thm-contour-involutions}--\ref{io:thm-contour-torsors}.
A flag pins down the indexing once a standard flag is fixed.
Two different indexed vertices may have the same image.
For example, on a nondegenerate triangle \(ABC\) put
\[
\begin{array}{c|cccccc}
 i&0&1&2&3&4&5\\ \hline
 s_i&A&A&B&B&C&C\\
 d_i&AB&AB&BC&BC&CA&CA
\end{array}
\]
The lines \(d_0,d_2,d_4\) can be varied independently through
\(A,B,C\). In the list \(A,B,C,A,B,C\) every line is forced.

Let \(T\) be a scheme. In an affine plane bundle over \(T\) take
sections \(s_i\) and affine line subbundles \(d_i\) containing
\(s_i,s_{i+1}\). With \(s_0\) as origin the plane is the translation
bundle \(V\). Then
\[
 u_i=s_{i+1}-s_i,\qquad \sum_i u_i=0,\qquad
 d_i=s_i+L_i,\qquad u_i\in L_i\subset V,
\]
where \(L_i\) is a line subbundle with locally free quotient.
For a fixed plane this incidence functor is represented by a closed
subscheme of the product parametrizing the \(s_i\) and the \(L_i\).
Its equations are the vanishing of the images of \(u_i\) in
\(V/L_i\). This works with nilpotents. Testing incidence on
geometric fibers alone would lose these equations.

For the rest of the section require the \(u_i\) to generate \(V\)
and take isomorphisms of affine plane bundles preserving the
labels and all the specified data. Write \(G_n\) for the functor
with the lines forgotten and \(X_n\) for the one retaining them.
There is no choice of trivialization of \(V\) in either problem.
A map preserving the vertices, if it exists, is unique since the
differences generate. Put
\[
 W_n=\mathbb Z^n/\mathbb Z(1,\ldots,1),\qquad
 w_i=\text{class of the \(i\)-th basis vector}.
\]
Thus \(G_n\) is the Grassmannian of rank-two locally free
quotients of \(W_n\), by \(w_i\mapsto u_i\). Indeed, given the
quotient, take \(s_0=0\) and form the partial sums. The last
one returns to the origin. Conversely the relation in \(W_n\)
is exactly closure. See \citet[Tag 089R, Lemma 27.22.1]{Stacks}
for the quotient charts. Write \(Z_i\subset G_n\) for the zero
scheme of \(u_i\) in the universal quotient.

\begin{theorem}[Remembering the side lines]\label{ap:thm-lines}
The forgetful morphism \(X_n\to G_n\) is the fiber product over
\(G_n\) of the blowups \(\operatorname{Bl}_{Z_i}G_n\).
For \(n=3\) it is an isomorphism. For \(n\geq4\) each center is
smooth of relative codimension two. Wherever \(k\) sides vanish,
their \(k\) centers meet transversely. Both spaces are smooth
over \(\mathbb Z\) of relative dimension \(2(n-3)\).

Over any field \(F\), above a polygon with exactly \(k\) zero
sides the fiber is a product of \(k\) projective lines. The map
on tangent spaces over \(F\) has corank \(k\) at each lift.
\end{theorem}
\sourcecredit{Compare Martin's pictures of a graph
\citep[Definitions~3.1--3.2, p.~4, and Remark~3.5, p.~6]{apMartin}.
He describes the closure of the locus of pairwise distinct vertices
by simultaneous blowup. Here the graph is a cycle, all vertices
are affine, vertical lines are allowed, and we divide out changes of
affine frame on the spanning locus. The calculation proves directly
that the incidence equations there give the whole blowup model over
\(\mathbb Z\).}

\begin{proof}\label{ap:thm-lines:proof}
At a geometric point choose two sides forming a basis and a third
nonzero side. Such a third side exists by closure. Locally set the
basis sides equal to the two unit columns and eliminate the third
by closure. These are Grassmannian coordinates since omitting any
one \(w_i\) gives a basis of \(W_n\). Shrink the chart so that all
sides nonzero at the point stay nonzero. Each then generates its
unique line. Every remaining side is a free pair of coordinates
\((x,y)\), different sides using disjoint pairs. In particular
\(k\leq n-3\).

For just one such pair, writing its line as \([a:b]\) adds the
equation \(xb=ya\). On \(a=1\) the coordinates are \(x,b\), with
\(y=xb\). On \(b=1\) they are \(a,y\), with \(x=ya\). These are
the two affine charts of the blowup of the coordinate origin
\citep[Tag 01OF, Lemma 31.33.2]{Stacks}. The identification is
intrinsic. Off the zero scheme it sends a vector to its span,
and the charts show that this open is schematically dense.
The identifications therefore agree on overlaps by separatedness.
The equations for the different lines have separate variables,
so these charts take their fiber product over the original chart.
They also prove the asserted smoothness and transversality.

At \(x=0\) the first chart has differential
\((dx,db)\mapsto(dx,b\,dx)\). Its image is precisely the chosen
line. The second chart covers the remaining direction. Each zero
side therefore costs one independent tangent direction.
\end{proof}

There is a useful distinction here about base change. The two
charts describe the universal space. A \(T\)-point above a given
polygon is a choice of lines satisfying the equations over \(T\).
For example over \(k[\varepsilon]/(\varepsilon^2)\) the vector
\((\varepsilon,0)\) lies on the lines \([1:c\varepsilon]\)
for every \(c\in k\), and on no line with a different reduction.
Pulling the universal space back to the zero vector gives a whole
projective line. Blowing up the zero ideal on the test scheme
would give the empty scheme.

\begin{corollary}[Counting the choices of lines]\label{ap:cor-count}
Over a finite field of order \(q\),
\[
 \#X_n(\mathbb F_q)=\sum_{j=0}^{n-3}
        \binom nj q^j \genfrac{[}{]}{0pt}{}{n-1-j}{2}_q,\qquad
 \genfrac{[}{]}{0pt}{}{d}{2}_q=
 \frac{(q^d-1)(q^d-q)}{(q^2-1)(q^2-q)} .
\]
In particular \(\#X_4(\mathbb F_q)=q^2+5q+1\).
\end{corollary}
\begin{proof}
A zero side has \(q+1\) choices. Expand this as \(1+q\) and
sum first over the set of indices at which the term \(q\)
was chosen. For a prescribed set of \(j\) such indices we
count quotients killing the corresponding \(w_i\), allowing
further zero sides. The quotient of \(W_n\) by these vectors
has rank \(n-1-j\). The displayed Gaussian coefficient counts
rank-two quotients by choosing two independent rows and dividing
by the number of ordered bases in dimension two.
\end{proof}

\section{The four points of the quadrilateral plane}
\label{ap:sec-plane}

Write \(\mu_i=u_{i-1}\wedge u_i\). Each is a section of
\(\det V\), the doubled signed area of the triangle at \(s_i\).
For four sides put
\[
 A=u_0\wedge u_1,\qquad B=u_0\wedge u_2,\qquad C=u_1\wedge u_2 .
\]
Substitution for \(u_3\) gives
\begin{equation}\label{ap:eq-area}
 (\mu_0,\mu_1,\mu_2,\mu_3)=(A+B,A,C,B+C),\qquad
 \mu_0+\mu_2=\mu_1+\mu_3 .
\end{equation}
The common sum is \((u_0+u_1)\wedge(u_1+u_2)\), since expansion
gives \(A+B+C\). This verifies the question-marked product on
scan~18 as the wedge of the two diagonals. No division by two
is needed.

\begin{theorem}[Two moduli spaces of quadrilaterals]\label{ap:thm-frame}
The four sections \(\mu_i\) identify \(G_4\) with the plane
\(\Pi\subset\mathbb P^3_{\mathbb Z}\) of \eqref{ap:eq-area}.
The zero schemes \(Z_i\) are the four sections \(p_i\) below.
\[
\begin{array}{c|c|c}
 i & [\mu_0:\mu_1:\mu_2:\mu_3] &[A:B:C]\\ \hline
 0 &[0:0:1:1]&[0:0:1]\\
 1 &[1:0:0:1]&[0:1:0]\\
 2 &[1:1:0:0]&[1:0:0]\\
 3 &[0:1:1:0]&[1:-1:1]
\end{array}
\]
They form a projective frame over \(\mathbb Z\).
The incidence space \(X_4\) is the blowup of \(\Pi\) along their
disjoint union.
\end{theorem}
\sourcecredit{Grothendieck, cote~73, scans~6--7, archive sheets
12--13 \citep{GrothCote73}. For the field classification, the ring
identities and the signed frame formula see
\citep[Theorem~55.1 and the following remark, pp.~274--275]{Hua2026}.
The integral quotient description and the chart below occur in
the account by GPT-6 Astra (OpenAI), ChatGPT Pro mode. We give
the gluing for arbitrary bases and compare it with the incidence
functor of scan~2.}

\begin{proof}\label{ap:thm-frame:proof}
All six minors are integral linear combinations of the \(\mu_i\),
so the latter generate \(\det V\). A point of the plane over a
scheme is just such a generating tuple in a line bundle, subject
to the linear relation, up to isomorphism of the line bundle.

Where \(\mu_1\) generates, take \(u_0,u_1\) as basis. Then
\begin{equation}\label{ap:eq-chart}
 u_2=-\frac{\mu_2}{\mu_1}u_0+
           \frac{\mu_3-\mu_2}{\mu_1}u_1,\qquad
 u_3=\left(\frac{\mu_2}{\mu_1}-1\right)u_0-
           \frac{\mu_0}{\mu_1}u_1 .
\end{equation}
These sides have the prescribed determinants on identifying
\(u_0\wedge u_1\) with \(\mu_1\). The cyclic charts cover.
On an overlap the unique change of basis sending the two
chosen sides to their namesakes sends the other two as well,
by \eqref{ap:eq-chart}. These changes satisfy the cocycle
identity by uniqueness. The resulting quotient and the original
tuple are inverse constructions, functorially in the base.

On this chart \(u_2=0\) cuts out \(\mu_2=\mu_3=0\)
scheme-theoretically. If \(u_2\) is zero, the other three sides
sum to zero and span, so this chart contains its whole zero
scheme. Cyclically this gives the table. The first three points
give the coordinate axes and the fourth has all coordinates
units. Theorem~\ref{ap:thm-lines} now proves the blowup assertion,
since at most one center occurs on any one of the corresponding
local neighborhoods.
\end{proof}

\paragraph{The two subscripts on scan 6.}
The table there admits two readings. On the reading discussed in
\citep[remark after Theorem~55.1, p.~275]{Hua2026}, the second
and third rows start with the differences \(\mu_0-\mu_2\) and
\(\mu_1-\mu_3\). The alternative subscripts give
\[
 u_1\wedge u_3=\mu_1-\mu_2,\qquad
 u_2\wedge u_0=\mu_2-\mu_3.
\]
Closure forces these values. For example, take \(u_0=e_1\),
\(u_1=u_2=e_2\) and \(u_3=-e_1-2e_2\) as in that remark.
Then \(u_1\wedge u_3=1\), whereas \(\mu_0-\mu_2=2\).
This test settles the sign and subscripts in the calculation
without deciding the handwriting. The plane relation is independent of
these two readings. The brace \(-\mu_0\) in
the last formula for \(u_3\) can be read as naming the numerator
before normalization.

\subsection{The fifth marked point}
\label{ap:sec-five}

The four sides come with their sum relation. A second relation
\(\sum c_i u_i=0\), independent of the first over a field, is
unique up to \(c_i\mapsto a c_i+b\), \(a\ne0\).
The \(c_i\) are the coordinates of the kernel line in \(W_4\).
With the representatives of the middle column of the table,
the signed map of \citep[Theorem~55.1(5), p.~275]{Hua2026} is
\[
        c\longmapsto\sum_i(-1)^i c_i p_i
             =(c_2-c_1,c_2-c_3,c_0-c_3,c_0-c_1).
\]
Its kernel consists of constants. In the basis \(w_0,w_1,w_2\)
the kernel of the quotient onto \(V\) is generated locally,
after trivializing the determinant, by \((C,-B,A)\).
Taking \(c=(C,-B,A,0)\) in the display gives exactly
\eqref{ap:eq-area}. This identifies the plane of the second
relation with the plane of areas, including the signs.

The sides are nonzero and pairwise nonparallel precisely when
the four \(c_i\) are pairwise distinct. Indeed a relation
supported on two indices is obtained by subtracting the common
value on their complementary pair, and conversely. On this open
we can read the polygon as an ordered configuration
\[
                    (c_0,c_1,c_2,c_3,\infty)
                          \quad\text{on }\mathbb P^1 .
\]
Conversely, send the last point to infinity and divide \(W_4\)
by the line of the four finite coordinates. The remaining affine
freedom does not change this quotient. Over a base one makes
the same construction with \(c_0=0,\ c_1=1\) by requiring all
differences to be units. Thus the open in \(G_4\), or equivalently
in \(X_4\), is \(M_{0,5}\).

Over \(\mathbb C\) the whole surface \(X_4\) gives Kapranov's
model of \(\overline M_{0,5}\)
\citep[Theorem~4.3.3, p.~81]{apKapranov}.
Indeed four points in general position can be taken to our
frame. The further centers spanned by pairs are divisors, whose
blowups change nothing. The six coincidence loci \(c_i=c_j\) in the
parameter plane are the six lines joining pairs of frame points.
Their strict transforms and the four exceptional curves account
for the entire complement of the displayed open.

\subsection{Which area relations survive a collapse?}
\label{ap:sec-collapse}

Keep a basis of the plane and measure actual determinants over
a field. A \emph{multiplier} at a polygon is a tuple
\((\lambda_i)\) such that \(\sum\lambda_i\,d\mu_i=0\)
on the tangent space under consideration. For closed spanning
quadrilaterals, with no side lines specified, the multipliers
form the line generated by
\[
                            (1,-1,1,-1).
\]
This holds even at a zero side. Indeed on the chart above write
\(u_2=xu_0+yu_1\), \(\delta=u_0\wedge u_1\). Then
\[
           \mu=\delta(1+y,1,-x,y-x).
\]
The three parameters \(\delta,x,y\) vary independently to first
order. Varying \(u_0\) by a scalar with \(x,y\) fixed varies
\(\delta\) in every direction. The displayed map has rank three,
also in characteristic two. This explains the alternating relation
on scan~17. For nonzero sides it follows as well from
\citep[Theorem~55.4, p.~277]{Hua2026}.

With incidence data at \(u_2=0\) the picture changes.
For the chosen line \([a:b]\) in the basis \(u_0,u_1\), write
\((x,y)=t(a,b)\) in either normalized chart. At \(t=0\) there
is now just one first-order variation of \((x,y)\), along
\((a,b)\). The rank drops to two, with one extra relation
\begin{equation}\label{ap:eq-extra}
                 (a-b)\,d\mu_2-a\,d\mu_3=0.
\end{equation}
Indeed \(d\mu_2=-\delta a\,dt\) and
\(d\mu_3=\delta(b-a)\,dt\). Conversely the line of extra
relations modulo the alternating one recovers the chosen
direction, since \([a:b]\mapsto[a-b:-a]\) is a projectivity.
Thus at the collapsed polygon the area values forget the
side line and the differential remembers it.

\begin{example}[A chart that uses two]\label{ap:ex-cross}
The four vertices on scan~18 are
\[
       (a-1,0),\quad (0,b-1),\quad (a+1,0),\quad (0,b+1).
\]
Taking successive differences gives
\(\mu=2(1-a,1-b,1+a,1+b)\). The common opposite sum is
four, and the two differences \(\mu_2-\mu_0,\mu_3-\mu_1\)
are \(4a,4b\). Where two is invertible this parametrizes the
open on which the common sum generates the determinant line,
by dividing those differences by that sum. In characteristic
two both pairs of opposite vertices coalesce. All four areas
then vanish and the sides fail to span. The charts of
\eqref{ap:eq-chart} still cover the integral parameter plane.
\end{example}

The program \path{verify_polygon_lines.py} enumerates the
spanning quotients for small finite fields and computes the
ranks by varying the sides and lines in the incidence equations.
It checks the last example both at two and at odd primes.
\section{The two pentagons and the total area}
\label{ap:sec-pentagons}

For five sides the same measurements give a quadratic equation.
Its missing coordinate has a familiar meaning. Write
\[
 f_i=u_{i-1}\wedge u_i,\qquad
 D=\sum_{i=0}^4(s_i-s_0)\wedge(s_{i+1}-s_0),\qquad
 S=\sum_i f_i,\qquad P=\sum_i f_i f_{i+1}.
\]
Thus \(D\) is the doubled signed area of the whole circuit.
Translation has no effect, and a change of basis scales \(D\)
and all five \(f_i\) together.

M\"obius asked for the area of a pentagon from the areas of its
five vertex triangles. Schumacher records Gauss's solution
\citep[pp.~406--407, equation (I) and the final display]{apGauss}.
In our normalization it reads
\begin{equation}\label{ap:eq-gauss}
                        D^2-SD+P=0.
\end{equation}
Gauss uses the three other triangles at a fixed vertex and one
relation among six triangle areas. For the Pl\"ucker relation in
this proof see also \citet[Theorem~1, p.~3]{apSvrtan}.
In the opposite direction \citet[pp.~17--18]{apBottema} gives
a barycentric construction from signed areas. Grothendieck's
computation uses a vertex coordinate as unknown
\citep[cote~73, manuscript p.~19, scan~20]{GrothCote73}.
Claude Opus~5.5 recognized Gauss's equation in this calculation.
The comparison is listed among the questions left untreated in
\citep[\S55, p.~279]{Hua2026}. We give the change of variable
below.

\begin{theorem}[The area map of the pentagon]\label{ap:thm-five}
On the moduli space \(G_5\) of spanning closed sides over
\(\mathbb Z\), the measurements \(f_i\) generate the determinant
line. They give a finite flat morphism of degree two
\[
               G_5\longrightarrow\mathbb P^4_{\mathbb Z}.
\]
Its source in coordinates \([f_0:f_1:f_2:f_3:f_4:D]\) is exactly
the quadric \eqref{ap:eq-gauss}. Thus a choice of total area
satisfying the equation recovers the labeled polygon up to affine
isomorphism. The involution over the base sends \(D\) to \(S-D\).
With a trivialization of the determinant line the same description
holds over \(\mathbb A^5_{\mathbb Z}\) minus the zero section,
for actual areas and area-preserving affine isomorphisms.
\end{theorem}

\begin{proof}\label{ap:thm-five:proof}
On the rank-four module \(W_5\) use the first four \(w_i\) as
basis. The quotient onto \(V\) has six minors \(p_{ij}=u_i\wedge
u_j\), \(0\leq i<j\leq3\). They identify the Grassmannian with
\[
             Q(p)=p_{01}p_{23}-p_{02}p_{13}+p_{03}p_{12}=0
             \quad\text{in }\mathbb P^5.
\]
Indeed where \(p_{01}\) generates, choosing \(u_0,u_1\) as a
basis recovers \(u_j=(-p_{1j},p_{0j})/p_{01}\) for \(j=2,3\).
The remaining minor is exactly the equation. Permuting indices
covers the quadric, and the same uniqueness argument as for
\eqref{ap:eq-chart} glues these charts over any base.

Now \(D=\sum_{0\leq i<j\leq3}p_{ij}\), by substituting the partial
sums in the area formula. Also \(f_0=p_{01}+p_{02}+p_{03}\)
and \(f_4=p_{03}+p_{13}+p_{23}\) by closure. Hence the integral
linear change of coordinates has inverse
\begin{equation}\label{ap:eq-six}
 \begin{aligned}
 p_{01}&=f_1,& p_{12}&=f_2,& p_{23}&=f_3,\\
 p_{02}&=D-f_1-f_2-f_4,&
 p_{03}&=f_0+f_2+f_4-D,&
 p_{13}&=D-f_0-f_2-f_3 .
 \end{aligned}
\end{equation}
Substitution gives \(Q=-D^2+SD-P\). The center of projection,
where only \(D\) is nonzero, misses the quadric over every field.
On each standard chart of the target the equation in \(D/f_i\)
is monic of degree two, proving finite flatness and giving the
stated involution. Pulling back to the punctured affine space
chooses the trivialization. This proves the last assertion.
\end{proof}

\paragraph{The root in Grothendieck's coordinates.}
On the chart where \(f_0\) is a unit take
\[
 s_0=(0,0),\quad s_1=(1,0),\quad s_4=(0,f_0),\quad
 s_2=(x,y),\quad s_3=(x',y').
\]
The frame \(s_1-s_0,s_4-s_0\) has determinant \(f_0\), so the
normalization is area preserving. Put
\(\gamma=f_0-f_1+f_2-f_3+f_4\). The first and fourth corners
give \(y=f_1,\ x'=f_4/f_0\). Subtracting the equations
\[
 f_2=xy'-yx'-y'+y,\qquad f_3=xy'-yx'+f_0(x'-x)
\]
gives \(y'=f_0x+f_0-\gamma\). The triangle on \(s_0,s_2,s_4\)
has doubled area \(f_0x=D-f_1-f_3\). Thus \eqref{ap:eq-gauss}
becomes, after division by \(f_0\),
\[
             f_0x^2-\gamma x+f_4-f_3-f_1f_4/f_0=0 .
\]
This is also the chart used by GPT-6 Astra (OpenAI), ChatGPT
Pro mode. Formula~\eqref{ap:eq-six} shows why changing the
initial corner does not require making a fresh root choice.

\paragraph{Signs and ramification.}
The discriminant in the area coordinates is
\begin{equation}\label{ap:eq-discr}
 \Delta=S^2-4P
        =\sum_i f_i^2+2\sum_i f_{i+1}(f_{i-1}-f_i).
\end{equation}
This fixes the order of subtraction in the compressed sum on
scan~20 of cote~73 \citep{GrothCote73}. The coefficient \(\gamma\) uses \(f_0\) in place of
\(1\) unless \(f_0\) has been normalized to one. Its square
starts with \(f_0^2\). The ten mixed terms of \(\Delta\) have
coefficient \(-2\) for adjacent indices and \(2\) otherwise.
For the last regrouping on that sheet, the expansion is
\[
 (f_0-f_1+f_2+f_3-f_4)^2
            +4(f_1f_3-f_2f_3+f_2f_4).
\]
The sign of \(f_2f_3\) in the parenthesis matters here.
The square contributes \(2f_2f_3\), so the remaining term
must contribute \(-4f_2f_3\).
These identities follow by expansion even when the subscripts
in the intermediate lines are uncertain.

In a trivialization the relative differentials of the quadratic
algebra are generated by \(dD\) with the single relation
\((2D-S)dD=0\). The ramification scheme is therefore cut out
by \(2D=S\). It is also the fixed scheme of the involution.
The discriminant on the base in characteristic two is \(S^2\).
Above \(S=0\) the equation becomes \(D^2=P\). A geometric
fiber there is a double point, but over an imperfect field
it can be reduced. For instance over \(\mathbb F_2(t)\) take
\((f_i)=(1,t,0,1+t,0)\). Here \(P=t\), which has odd order
at zero and cannot be a square.

\subsection{Which root is convex?}
\label{ap:sec-convex}

\begin{proposition}\label{ap:prop-convex}
Every five positive real numbers in cyclic order occur as the
doubled corner areas of a strictly convex counterclockwise pentagon.
It is unique up to area-preserving affine transformation. Of the
two real roots of \eqref{ap:eq-gauss} exactly the larger gives
this pentagon.
\end{proposition}
\sourcecredit{\citet[pp.~238--239]{apMeyers} identifies the
larger root assuming convexity, by dissecting the inscribed star.
See also Klamkin's comment on affine freedom on p.~240 of the
same issue. The following test gives existence for arbitrary
positive data at the same time.}

\begin{proof}\label{ap:prop-convex:proof}
Of the ten triples in cyclic order, five have doubled areas
\(f_i\). The others have doubled areas \(D-f_i-f_{i+2}\), by
cutting off two corners. This decomposition holds for signed
areas by cancellation along the two diagonals. Positivity of
all ten triples characterizes strict convexity in the prescribed
order. Indeed every oriented side then has all other vertices
strictly to its left, so it is an edge of the convex hull.

Put \(M=\max_i(f_i+f_{i+2})\), and relabel so that
\(M=f_1+f_3\). Comparing with \(f_0+f_3\) and \(f_1+f_4\)
gives \(f_1\geq f_0\) and \(f_3\geq f_4\). Now
\[
              M^2-SM+P=f_0f_4-f_0f_3-f_1f_4<0 .
\]
Thus there are two real roots, one on each side of \(M\).
Theorem~\ref{ap:thm-five} realizes both. Exactly one makes
all ten triples positive.
\end{proof}

\begin{example}[Five equal measurements]\label{ap:ex-equal}
Set all \(f_i=1\). Then \(x^2-x-1=0\), \(D=2+x\), and
\[
             (s_0,\ldots,s_4)=
             \bigl((0,0),(1,0),(x,1),(1,x),(0,1)\bigr).
\]
The middle two determinants are both \(x^2-x\).
For the symmetric real solutions see
\citet[p.~613]{apHarel} and for the convex area
\citet[Corollary~1, p.~4]{apSvrtan}.

\begin{center}
\begin{tikzpicture}[x=1.48cm,y=1.48cm,font=\small]
\foreach \sgn/\offset in {1/0,-1/4.15}{
 \begin{scope}[shift={(\offset,0)}]
 \pgfmathsetmacro{\xx}{(1+\sgn*sqrt(5))/2}
 \coordinate (P0) at (0,0);
 \coordinate (P1) at (1,0);
 \coordinate (P2) at (\xx,1);
 \coordinate (P3) at (1,\xx);
 \coordinate (P4) at (0,1);
 \draw[blue!65!black,thick] (P0)--(P1)--(P2)--(P3)--(P4)--cycle;
 \foreach \i in {0,1,2,3,4} \fill (P\i) circle (1.3pt);
 \node[below left] at (P0) {\(0\)};
 \node[below right] at (P1) {\(1\)};
 \ifnum\sgn=1
   \node[right] at (P2) {\(2\)};
   \node[above] at (P3) {\(3\)};
   \node[left] at (P4) {\(4\)};
   \node at (.68,-1.13) {\(D=(5+\sqrt5)/2\)};
 \else
   \node[left] at (P2) {\(2\)};
   \node[below] at (P3) {\(3\)};
   \node[above] at (P4) {\(4\)};
   \node at (.36,-1.13) {\(D=(5-\sqrt5)/2\)};
 \fi
 \end{scope}
}
\end{tikzpicture}\par
\small The two roots with identical corner areas, drawn in the same frame.
\end{center}

In characteristic five the algebra over \(\mathbb F_5\) has
\(x=3+\varepsilon,\ \varepsilon^2=0\). Over \(\mathbb F_2\)
it is the separable field \(\mathbb F_4\). Thus neither the
number of rational points nor the number of geometric points
alone records the degree of the morphism.
\end{example}

\begin{example}[Two lifts with different incidence fibers]
\label{ap:ex-five-lines}
For \(f=(0,0,1,1,1)\) the equation is \((D-1)(D-2)=0\).
At \(D=2\), \eqref{ap:eq-six} gives \(u_0=0\), \(u_1=-u_3\)
and \(u_4=-u_2\), with \(u_2,u_3\) a basis. At \(D=1\)
all sides are nonzero, since \(p_{02}=-1\) and
\(f_2=f_3=f_4=1\). With side lines specified the fiber over
this list is a point and a disjoint copy of
\(\mathbb P^1\), in every characteristic.

To collapse two successive sides, take \(f=(0,0,0,1,1)\).
Now the equation is \((D-1)^2=0\). At the reduced point
\(u_0=u_1=0\) and \(u_2,u_3\) form a basis. The reduced
incidence fiber is \(\mathbb P^1\times\mathbb P^1\).
Even the infinitesimal root has a geometric interpretation.
Writing \(D=1+\varepsilon\) in \eqref{ap:eq-six} gives
\[
 u_0=-\varepsilon(u_2+u_3),\qquad u_1=\varepsilon u_2 .
\]
Thus only at the pair of directions
\(([u_2+u_3],[u_2])\) can the parameter \(\varepsilon\)
survive. Indeed the incidence equations are \(\varepsilon\)
times the two equations cutting out that pair. They describe
the full fiber over the given measurements.
\end{example}

\subsection{The second polygon by symplectic orthogonality}
\label{ap:sec-symplectic}

The two quotients of \(W_5\) belonging to one list are related
without choosing an initial triangle. Regard the minors as the
entries of the alternating form \(p\) on \(W_5\) obtained by
pulling back the determinant. Its radical \(K\) is the kernel
of the quotient. In the basis used above define the alternating
form \(\beta\) by
\[
        \beta_{02}=1,\qquad \beta_{03}=-1,\qquad
        \beta_{13}=1,\qquad
        \beta_{01}=\beta_{12}=\beta_{23}=0 .
\]
These are the coefficients of \(D\) in \eqref{ap:eq-six}.
Since \(Q(\beta)=-1\), this form is perfect over \(\mathbb Z\).
The construction is cyclic, since \(\beta\) is intrinsically
the unique alternating form with \(f_i=0\) and \(D=1\) in
the linear coordinates on all forms.

\begin{proposition}\label{ap:prop-perp}
The involution \(D\mapsto S-D\) sends \(K\) to its symplectic
orthogonal \(K^{\perp_\beta}\). The ramification scheme is the
locus of Lagrangian planes.
\end{proposition}
\sourcecredit{For complex linear projections of Grassmannians
compare \citet[Corollary~1.5, Theorem~1.6 and Corollary~1.8,
pp.~6--7]{apHSZ}. Here the area coordinates determine the
alternating form and give the involution integrally.}

\begin{proof}\label{ap:prop-perp:proof}
Locally trivialize the determinant and extend a basis \(v_1,v_2\)
of \(K\) to a basis \(v_1,\ldots,v_4\) of \(W_5\). Only the
last two-by-two block of \(p\) is nonzero and \(p(v_3,v_4)\)
is a unit. The coefficient of \(t\) in \(Q(p+t\beta)\) is
\(S-2D\) by \eqref{ap:eq-gauss} and \eqref{ap:eq-six}.
In the adapted basis that coefficient is
\(p(v_3,v_4)\beta(v_1,v_2)\), up to a change of volume by a unit.
Thus \(S-2D\) cuts out \(\beta|_K=0\) scheme-theoretically.

Where this coefficient is invertible there is an orthogonal
decomposition \(W_5=K\oplus K^{\perp_\beta}\).
The other root gives the form \(p'=p+(S-2D)\beta\).
Its mixed block is zero and its block on \(K\) is invertible.
As its Pfaffian is zero the other block vanishes. Hence its
radical is \(K^{\perp_\beta}\). The two morphisms agree everywhere
by separatedness, since the Grassmannian is integral and this
open is nonempty, for example by Example~\ref{ap:ex-five-lines}.
The calculation on the ramification scheme also explains why the
involution fixes precisely the Lagrangian planes.
\end{proof}

The finite calculations in \path{verify_polygon_areas.py} compare
all roots with the actual quotients and their orthogonals for
small prime fields. They include the two different incidence
fibers and the fixed planes in characteristic two.
\section{Which relations among the area differentials can occur?}
\label{ap:sec-mult}

In a quadrilateral the same relation holds everywhere. For a
pentagon an extra relation appears exactly on the ramification
divisor of Theorem~\ref{ap:thm-five}. Indeed the affine area map
on spanning sides factors through the punctured cone of that
theorem. The choice of an area-preserving frame is locally a
product with \(\mathrm{SL}_2\), by the two-column charts.
On the cone the relative tangent equation for fixed measurements
is \((2D-S)\,dD=0\), and the cone is smooth. Thus the rank is
five off that divisor and four on it.

Grothendieck approaches the problem from both ends. Given the
polygon, find the relations. Given the coefficients of a relation,
recover the polygon. We begin with the second question. A fragment
on scan~5 of cote~73 gives the counts \(n-2\) and \(n-4\), before
and after imposing closure, beside two sums on alternate indices
\citep{GrothCote73}. As Claude Opus~5.5 observed in reading
this page, it is hard to tell what is being counted.
We will specify one interpretation in which both counts hold
for even \(n\), and show what changes for odd \(n\).

\subsection{The common vector}
\label{ap:sec-common}

Over a field \(k\) keep coordinates on \(V=k^2\) and write
\(\mu_i=u_{i-1}\wedge u_i\) for the actual determinants.
For any list of \(n\geq3\) sides, take variations \(h_i\) with
\(\sum h_i=0\). Thus the sum of the sides is held fixed, even
before we require it to be zero. Put
\[
 N(u)=\left\{\lambda\in k^n:
           \sum_i\lambda_i\,d\mu_i(h)=0
                   \text{ for every such }h\right\}.
\]
We have forgotten side lines throughout this calculation.
Formula~\eqref{ap:eq-extra} in \S\ref{ap:sec-collapse} explains why
this matters.

\begin{proposition}[The multiplier equations]\label{ap:prop-diff}
A tuple \(\lambda\) belongs to \(N(u)\) if and only if there is
one vector \(v\in V\) with
\begin{equation}\label{ap:eq-common}
 L_i=\lambda_i u_{i-1}-\lambda_{i+1}u_{i+1}=v
                      \qquad\text{for all }i.
\end{equation}
The rank of the differential on the given variations is
\(n-\dim N(u)\). If \(N(u)=0\), the map to affine \(n\)-space
on the locus of fixed sum is smooth at \(u\). For closed sides,
every multiplier satisfies
\begin{equation}\label{ap:eq-pair}
                        \sum_i\lambda_i\mu_i=0
\end{equation}
in every characteristic.
\end{proposition}
\sourcecredit{Grothendieck, cote~73, scans~4, 13, 15, 29.
For the identification of the recurrence with the differential
criterion and its fixed-sum form see
\citep[Theorem~55.6, pp.~277--278]{Hua2026}.}

\begin{proof}\label{ap:prop-diff:proof}
Collect the coefficient of each \(h_i\) in the differential.
The sum becomes \(\sum_i L_i\wedge h_i\). Testing \(h_i=h\),
\(h_j=-h\), all other entries zero, gives \(L_i=L_j\)
by the perfect pairing. This proves the equivalence and duality
gives the rank. The source is affine space, by eliminating the
last side. An invertible maximal minor in the surjective case
makes the measurements, completed by the unused coordinates,
an \'{e}tale coordinate system. Projection to the measurements
is therefore smooth locally.

Write \(u_i=(x_i,y_i)\). For closed sides \(h_i=(x_i,0)\)
is an allowed variation, and \(d\mu_i(h)=\mu_i\). This proves
\eqref{ap:eq-pair}.
\end{proof}

The distinction between two variations is useful on scan~13.
Writing \(\alpha_i=v\wedge u_i\), wedge \eqref{ap:eq-common}
with \(u_i\), then pair it with \(v\). This gives
\[
 \alpha_i=\lambda_i\mu_i+\lambda_{i+1}\mu_{i+1},
 \qquad \lambda_i\alpha_{i-1}=\lambda_{i+1}\alpha_{i+1}.
\]
For closed sides \(\sum\alpha_i=0\), hence
\(2\sum\lambda_i\mu_i=0\). Varying both coordinates by the
same dilation gives just this last equation. In characteristic
two we need the one-coordinate variation in the proof.

With \(\mu_1\ne0\) one recovers
\(v=(\alpha_1 u_0-\alpha_0 u_1)/\mu_1\).
Thus the projective data \([\lambda]\) and \([\mu]\), when
realizable and with all \(\lambda_i\ne0\), recover the polygon
up to affine change of frame. Take \(u_0,u_1\) for a basis.
Rescaling \(\mu\) has no effect on the formula for \(v\), and
rescaling \(\lambda\) scales \(v\) equally. Now solve
\eqref{ap:eq-common} forward. The same proof works with any
nonzero corner as starting corner.

\subsection{Two ways of closing the recurrence}
\label{ap:sec-numerators}

For comparison with scans~21--23 record how this computation
looks after eliminating \(v\). Subtract successive equations
in \eqref{ap:eq-common}. The result is
\begin{equation}\label{ap:eq-forward}
 \lambda_{i+1}u_{i+1}
     =\lambda_i(u_{i-1}+u_i)-\lambda_{i-1}u_{i-2}.
\end{equation}
This fixes the indices also in the definition on scan~29.
For periodic \(\lambda_i\) all units we may start with
\(u_0,u_1,u_2\). Periodicity is the return of these three
vectors. Closure is the separate equation \(\sum_{i=0}^{n-1}u_i=0\).
Equivalently, if one retains \(v=\lambda_1u_0-\lambda_2u_2\)
as in scan~5, return of \(u_0,u_1\) suffices, since it forces
return of \(u_2\).

Here are the integral equations in the first description. Put
\(D_i=\lambda_3\cdots\lambda_i\), and let \(U\) denote the
column of the first three vectors. Then
\[
 u_3=T_3 U/D_3,\qquad
 u_i=\lambda_{i-1}T_i U/D_i\quad(i\geq4)
\]
with \(T_i=(P_i,Q_i,R_i)\). The first four rows are
\[
\begin{aligned}
 T_3&=(-\lambda_1,\lambda_2,\lambda_2),\\
 T_4&=(-\lambda_1,0,\lambda_2+\lambda_3),\\
 T_5&=(-\lambda_1(\lambda_3+\lambda_4),\lambda_2\lambda_4,
                                    \lambda_2(\lambda_3+\lambda_4)),\\
 T_6&=\lambda_3(-\lambda_1(\lambda_4+\lambda_5),0,
                    \lambda_2(\lambda_4+\lambda_5)+\lambda_3\lambda_5).
\end{aligned}
\]
They follow by applying \eqref{ap:eq-forward} four times.
For \(i\geq6\) the last three rows have the same denominator
convention. Put them over \(D_i\) and divide out the common
factor \(\lambda_i\) to obtain
\begin{equation}\label{ap:eq-numerator}
 T_{i+1}=\lambda_{i-1}T_i+\lambda_i\lambda_{i-2}T_{i-1}
                     -\lambda_{i-1}^2\lambda_{i-3}T_{i-2}.
\end{equation}
This proves by induction that \(T_i\) is homogeneous of
degree \(i-3\) for \(i\geq4\). The three initial rows from
\(T_4\) on are essential here. Compare the calculation of Claude Opus~5.5 on
Grothendieck's recurrence \citep[cote~73, manuscript
pp.~20--22]{GrothCote73} and the numerator formulas of
GPT-6 Astra (OpenAI), ChatGPT Pro mode.

For \(n\geq4\), write \(B_0,B_1,B_2\) for the three unit rows,
\(B_3=T_3\), and \(B_i=\lambda_{i-1}T_i\) for \(i\geq4\),
taking \(D_0=D_1=D_2=1\). The four rows to apply to \(U\) are
\[
   \sum_{i=0}^{n-1}\frac{D_{n-1}}{D_i} B_i,\qquad
   B_{n+j}-D_{n+j} B_j\quad(0\leq j\leq2).
\]
In particular the last row uses \(P_{n+2}\) and the coefficient
of \(u_2\) there is \(\lambda_{n+1}R_{n+2}-D_{n+2}\).
The sum row can already depend on \(\lambda_{n-1}\) for \(n=5\).
Its first entry is then
\(\lambda_3\lambda_4-\lambda_1(\lambda_4+\lambda_3)\).
For a spanning solution the four-by-three matrix must have
rank at most one, since its kernel must contain two independent
coordinate columns. Conversely any such pair gives a solution.
To find its rank locus we return to the common vector.

\subsection{The variety of multipliers}
\label{ap:sec-parity}

Fix \([\lambda]\in\mathbb P^{n-1}\). We ask whether it occurs
for some spanning list of sides. We allow zero sides, and will
say explicitly when we impose closure. We impose the multiplier
condition on the variations of fixed sum in both questions.

In \(E=k^n\) put \(s(x)=\sum x_i\) and \(H=\ker s\). Define
an alternating form by
\begin{equation}\label{ap:eq-weighted}
 A_\lambda(x,y)=\sum_i\lambda_i(x_{i-1}y_i-x_i y_{i-1}).
\end{equation}
The coefficient of \(y_i\) is the scalar version of \(L_i\).
Write
\[
 K=\operatorname{rad} A_\lambda,\qquad
 B=\{x:A_\lambda(x,-)\in k s\},\qquad
 R=B\cap H=\operatorname{rad}(A_\lambda|_H).
\]
The two rows of the side matrix must be independent vectors of
\(B\), and for a closed configuration of \(R\).
A change of basis only changes the basis of their row plane.
Thus the space of closed solutions up to affine transformation
is precisely \(\operatorname{Gr}(2,R)\), here in the convention
of subspaces. This is the dual description of \(G_n\), since
\(H=W_n^\vee\otimes k\).

The elementary observation behind both counts is
\begin{equation}\label{ap:eq-rad}
\begin{array}{c|cc}
 b=\dim K &\dim B&\dim R\\ \hline
 s|_K\ne0& b & b-1\\
 s|_K=0 & b+1 & b+1
\end{array}
\end{equation}
Indeed the image of \(x\mapsto A_\lambda(x,-)\) is the
annihilator of \(K\). In the first row \(B=K\).
In the second choose \(w\) mapping to \(s\). Then \(s(w)=0\)
by alternation and \(B=K\oplus k w\) lies in \(H\).

Let \(Y_n\subset\mathbb P^{n-1}\) be the locus of multipliers
admitting a closed spanning configuration. We use its natural
Pfaffian equations. Take the matrix of \(A_\lambda|_H\) in
any basis of \(H\). If \(n\) is odd, set its Pfaffian equal
to zero. If \(n\) is even, set the Pfaffians obtained by deleting
one row and the corresponding column equal to zero. Alternating
rank is even, so these conditions say exactly \(\dim R\geq2\)
at field points. In the second case this forces \(\dim R\geq3\).

This is a linear family of the classical Pfaffian conditions
dual to a Grassmannian \citep[p.~1]{apKuz}. Indeed the
linear form on Pl\"ucker coordinates given by
\(A_\lambda|_H\), when nonzero, defines a hyperplane tangent
at a row plane precisely when the plane lies in \(R\). To see
this, vary each row separately in \eqref{ap:eq-weighted}.
Compare \citet[Proposition~1.5, p.~5]{apBC} for dimension
seven. We include the weights giving the zero form.
The codimension in this particular family requires a calculation.
A different codimension-three problem is Hazama's, in which
the triangles from a common center to successive sides have
equal nonzero signed area
\citep[Definition~1.1, p.~2, and Theorem~2.1, p.~10]{apHazama}.

\begin{theorem}[Projective multipliers of spanning polygons]
\label{ap:thm-parity}
Over any field \(Y_n\) is geometrically integral and normal.
Its dimension is \(n-2\) for odd \(n\), and \(n-4\) for even \(n\).
Put
\[
 T_j=\{[c_0:\cdots:c_{j-1}]\in\mathbb P^{j-1}:
                    c_i\ne0\text{ for every }i\},\qquad
 U_j=T_j\cap\{\textstyle\sum_i c_i=0\}.
\]
On \(T_n\) the following table describes the possible
multipliers, first with arbitrary sum and then with sum zero.
The last column describes the closed solutions for each such
multiplier, modulo affine transformations.
\[
\begin{array}{c|c|c|c}
  &\dim B\geq2 &Y_n\cap T_n&\operatorname{Gr}(2,R)\\ \hline
 n\ \text{odd}& U_n & U_n &\text{one point}\\
 n=2m&T_m\times T_m& U_m\times U_m &\mathbb P^2
\end{array}
\]
The coordinates on the first two loci are given by
\begin{equation}\label{ap:eq-torus}
                [\lambda_i]_i=[(c_{i-1}c_i)^{-1}]_i.
\end{equation}
For even \(n\) the two lists of \(c_i\) occupy respectively
the even and the odd positions. The two lists have independent
projective scales. For every multiplier in \(Y_n\cap T_n\)
there is a closed spanning solution with no zero side.
\end{theorem}

For example, at six sides the two sums on scan~5 can be read,
after rescaling the two lists, as
\[
                 1+c_2+c_4=0,\qquad 1+c_3+c_5=0 .
\]
They leave a product of two projective lines with three points
removed from each. In particular there is no such multiplier
over \(\mathbb F_2\) with all coordinates nonzero. The
complement in \(Y_6\) will have rational points over that field.

\begin{proof}[Proof on the open torus]\label{ap:proof-torus}
For \(c\in K\) we have
\begin{equation}\label{ap:eq-step}
                   c_{i+1}=(\lambda_i/\lambda_{i+1})c_{i-1}.
\end{equation}
If \(n\) is odd, the step of two visits every index and the
ratios multiply to one. Thus \(K\) is a line generated by a
vector with every coordinate nonzero. The quantities
\(\lambda_i c_{i-1}c_i\) are all equal. Conversely
\eqref{ap:eq-torus} produces the prescribed kernel line, so
these are inverse changes of torus coordinates. By
\eqref{ap:eq-rad} two rows exist precisely when \(\sum c_i=0\).
Then \(B=R\) has dimension two. The row \(c\) alone shows
that no column vanishes.

If \(n=2m\), the two circuits in \eqref{ap:eq-step} close
simultaneously, precisely when
\begin{equation}\label{ap:eq-balance}
           \prod_{i\text{ even}}\lambda_i
                 =\prod_{i\text{ odd}}\lambda_i .
\end{equation}
Otherwise \(K=0\), so even without closure there is no spanning
solution. On \eqref{ap:eq-balance} the kernel has one basis
vector supported on each parity. Put the two together to
give \(c\). The same constant-product formula holds, and the
ratios give a regular inverse to \eqref{ap:eq-torus} with
the two separate projective scales. Now \(B\) always has
dimension at least two. To have \(\dim R\geq2\) each parity
sum must vanish. Then \(\dim R=3\). The plane \(K\) itself
gives a spanning configuration without zero sides.

These parameter spaces are smooth and geometrically irreducible.
They are open subsets of projective spaces or their products.
Each \(U_j\) here has dimension \(j-2\), including \(U_2\),
which is a point. This proves the claimed counts on the torus.
We will check the scheme structure below.
\end{proof}

There is a useful addition to the last column of the table.
For fixed \(\lambda\) on this open, the map to \([\mu]\) embeds
the solution space as a linear subspace. Indeed if all \(\mu_i\)
vanished, the equations for \(\alpha_i\) would force \(v\)
parallel to every side, hence zero. Both rows would lie in \(K\).
For odd \(n\) this is impossible. For even \(n\) they would
span \(K\), in which successive columns alternate between two
independent directions and have nonzero determinants.
Consequently the linear map
\begin{equation}\label{ap:eq-conormal}
  \bigwedge\nolimits^2 R\longrightarrow k^n,\qquad
         x\wedge y\longmapsto(x_{i-1}y_i-x_i y_{i-1})_i
\end{equation}
is injective, since every bivector in dimension at most three
is decomposable. This proves the assertion and explains the
reconstruction from the pair \(([\lambda],[\mu])\) on scan~13.

\subsection{What happens at zero weights}
\label{ap:sec-paths}

Draw the positions \(0,\ldots,n-1\) on a cycle. The edge from
\(i-1\) to \(i\) carries weight \(\lambda_i\). Delete the edges
of weight zero. If there are \(\ell>0\) deletions we obtain
\(\ell\) paths, counting an isolated vertex as a path.
Call a path odd when it has an odd number of vertices.

\begin{center}
\begin{tikzpicture}[x=1.05cm,y=1cm,font=\small]
 \foreach \i in {0,1,2,3,4,5,6,7}{
   \coordinate (x\i) at (\i,0);
   \node[below=4pt] at (x\i) {\(\i\)};
 }
 \draw[thick] (x0)--(x2) (x3)--(x7);
 \draw[densely dashed] (x2)--(x3)
    (x7) .. controls (7,-1.08) and (0,-1.08) .. (x0);
 \foreach \i/\a in {0/1,2/{-1},3/1,5/1,7/{-2}}{
    \fill[blue!65!black] (x\i) circle (2.4pt);
    \node[above=4pt] at (x\i) {\(\a\)};
 }
 \foreach \i in {1,4,6}{
   \draw[fill=white] (x\i) circle (2.4pt);
   \node[above=4pt] at (x\i) {\(0\)};
 }
\end{tikzpicture}\par
\small\parbox{.9\linewidth}{Two odd paths at \(n=8\) over
\(\mathbb Q\). Dashed edges have weight zero. The upper entries
give a kernel vector on each path for
\(\lambda=(0,1,-1,0,1,1,2,-1)\).
Both path sums vanish, so the closed row space \(R\) has
dimension three by \eqref{ap:eq-rad}.}
\end{center}

\begin{lemma}\label{ap:lem-path}
The number \(b\) of odd paths equals \(\dim K\). Each odd
path contributes a kernel vector supported at every other
vertex, beginning at its first vertex. The nonzero entries
are given by \eqref{ap:eq-step}. In particular
\[
 [\lambda]\in Y_n\quad\Longleftrightarrow\quad
 \begin{cases}
 b\geq3 &\text{if some kernel vector has nonzero sum},\\
 b\geq1 &\text{if every kernel vector has sum zero}.
 \end{cases}
\]
On the stratum with these \(\ell\) deleted edges, requiring
the sum to vanish on each of \(a\) specified odd paths has
codimension \(a\) if possible. It is impossible for a path
with just one vertex.
\end{lemma}

\begin{proof}
The equation at the first vertex forces the second coordinate
to vanish, if there is one. Now use \eqref{ap:eq-step} within
the path. The equation at the last vertex kills the free
initial entry precisely for an even path. This proves the
description of \(K\), and \eqref{ap:eq-rad} gives the criterion.
On an odd path of \(2h+1\) vertices normalize the first entry
to one. The next \(h\) nonzero entries are successive cumulative
products of \(h\) independent ratios of disjoint pairs of edge
weights. They are themselves independent torus coordinates,
since successive quotients recover the ratios. Their sum with
one cuts out \(U_{h+1}\) in these coordinates. Distinct paths
use disjoint ratios and all ratios survive the common projective
scaling. This gives the codimension assertion.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{ap:thm-parity}]
\label{ap:proof-normal}
Work over an algebraic closure. Write \(d=1\) for odd \(n\)
and \(d=3\) for even \(n\). This is the codimension found on
the torus. We must exclude extra components at zero coordinates
and check regularity in codimension one. We give the details
because clearing denominators in the recurrence alone does
neither.

\emph{Dimension.}
We have \(b\equiv n\bmod 2\) by counting vertices.
When some kernel vector has nonzero sum, the boundary has
ambient codimension at least \(\ell\geq b\), with \(b\geq3\)
for odd \(n\) and \(b\geq4\) for even \(n\). When all sums
vanish the codimension is \(\ell+b\), with \(\ell\geq b\)
and \(b\geq1\) for odd \(n\), \(b\geq2\) for even \(n\).
In both cases the boundary has ambient codimension at least
\(d+1\).

The homogeneous ring is Cohen--Macaulay and all its components
have codimension \(d\). For odd \(n\) this follows from the
single nonzero equation. For even \(n\) we use the
Buchsbaum--Eisenbud Pfaffian resolution
\citep[Definition~4.5 and Theorem~4.7(a), pp.~9--10]{apFisher}.
The matrix has odd size \(n-1\geq3\), all nonzero entries are
linear, and its submaximal Pfaffians generate an ideal of height
three by the preceding count, including the affine cone vertex
of ambient codimension \(n\). These are the hypotheses with all
degree parameters one. Thus the quotient is Gorenstein of
codimension three. In particular there are no smaller components
or embedded primes on the boundary. Since the torus part is
irreducible, the support is irreducible.

\emph{A regularity test.}
At a point with \(\dim R=2\) for odd \(n\) or \(\dim R=3\)
for even \(n\), the normal equations to first order are the
entries of
\[
                        A_{\delta\lambda}|_R=0 .
\]
Indeed split off an invertible alternating block complementary
to \(R\) in \(H\). It stays invertible on a neighborhood.
Eliminating the mixed block by congruence leaves a two- or
three-dimensional alternating block. The Pfaffian ideal is
generated by its upper triangular entries. To see the invariance
under congruence, the maximal even principal Pfaffians are the
values on basis tuples of the alternating sum over pairings of
that many arguments, each pairing taken once with its sign.
An invertible basis change preserves their ideal. In the block
basis each required entry occurs multiplied by the unit Pfaffian
of the invertible block. The correction to the small block in
elimination is quadratic in the mixed block, which vanishes at
the point. This proves the first-order assertion in every
characteristic.

The transpose of the linearized equations is
\eqref{ap:eq-conormal}. Rescaling \(\lambda\) contributes zero
to the linearization, so this test works in projective space.
If the transpose is injective, the \(d\) independent equations
give smoothness. We proved injectivity on the torus above.
The torus scheme is therefore reduced, so the inverse coordinate
formulas there give the asserted scheme isomorphisms.

\emph{The boundary divisors.}
It remains to consider ambient codimension \(d+1\).
For odd \(n\) there is one odd path with sum zero and no other
path. For even \(n\) there are either two odd paths with both
sums zero or four odd paths with all sums nonzero at the generic
point. This list follows from equality in the counts above.
In each case \eqref{ap:eq-rad} gives the required minimal
dimension of \(R\).

In the zero-sum cases use the basis of \(R\) consisting of the
path vectors and \(w\) with \(A_\lambda(w,-)=s\). Each path
has at least three vertices. The first edge of each path pairs
its path vector nontrivially with \(w\), since the equation at
the first vertex forces the second coordinate of \(w\) there
to be nonzero. That edge pairs all other basis pairs to zero.
With two paths the deleted edge between them pairs their path
vectors nontrivially, since both endpoint entries are nonzero.
Thus the edge forms span \(\bigwedge^2R^\vee\).

In the four-path case write \(z_j\) for the coordinates on
the four kernel lines in cyclic order. The space \(R\) in
these coordinates has equation \(\sum a_jz_j=0\) with all
\(a_j\ne0\). The deleted edges restrict to nonzero multiples
of the successive \(z_j\wedge z_{j+1}\).
Eliminate \(z_4\). The first two forms give
\(z_1\wedge z_2,z_2\wedge z_3\) up to units. The third gives
a nonzero \(z_3\wedge z_1\) coefficient. Again the edge forms
span. This proves regularity at every codimension-one point.
Serre's criterion \citep[Tag 031S, Lemma~10.157.4]{Stacks}
now gives normality, since the Cohen--Macaulay property gives
the depth condition. This also proves geometric integrality.
\end{proof}

\begin{corollary}[Degrees of the multiplier varieties]
\label{ap:cor-degree}
For \(n=2m+1\) the degree of \(Y_n\) is \(m\). For \(n=2m\)
it is \(\binom{m+1}{3}+\binom{m}{3}\).
\end{corollary}
\begin{proof}
The first degree is that of the Pfaffian. In the second case
the graded resolution used above has \(2m-1\) generators in
degree \(m-1\), the same number of first relations in degree
\(m\), and one last term in degree \(2m-1\).
Thus the Hilbert series has denominator \((1-t)^{2m}\) and
numerator
\[
             1-(2m-1)t^{m-1}+(2m-1)t^m-t^{2m-1}.
\]
Divide this numerator by \((1-t)^3\) and set \(t=1\).
The result is \((2m-1)m(m-1)/6\), as claimed.
\end{proof}

At four sides \(Y_4\) is the single alternating multiplier of
\S\ref{ap:sec-collapse}. At five sides the equation in the dual space of multipliers is
\[
                        \sum_i\lambda_i\lambda_{i+2}=0.
\]
Indeed, after eliminating \(x_4,y_4\), the upper entries of
the alternating matrix in lexicographic order are
\[
 (\lambda_0+\lambda_1,\lambda_0,\lambda_0+\lambda_4,
                     \lambda_2,\lambda_4,\lambda_3+\lambda_4).
\]
Its Pfaffian gives the displayed sum. At a ramified pentagon
differentiate \eqref{ap:eq-gauss}. Since \(2D=S\), the relation
has coefficients \(D-f_{i-1}-f_{i+1}\) up to sign. This list
cannot vanish, since the punctured quadric is smooth. In
characteristic two, differentiating the discriminant \(S^2\)
instead would give zero. In Example~\ref{ap:ex-five-lines} at
\(f=(0,0,0,1,1)\) the relation is simply \(df_1=0\).

At six sides \(Y_6\) is a surface of degree five.
For instance \((0,1,-1,0,1,-1)\) gives two paths with kernel
entries \((1,0,-1)\) on each. This gives the promised point
over \(\mathbb F_2\).

The calculations in \path{verify_polygon_multipliers.py} compare
the ranks from the original differential with the numbers of
row planes for small fields. They also compare the path test
with direct elimination and the derivatives of the Pfaffians.
\section{Returns to a vertex and zero coefficients}
\label{ap:sec-returns}

We now fix the polygon and let the multiplier vary. Assume
throughout this section that \emph{each side is nonzero}.
For example, the ramified pentagon with \(u_0=u_1=0\) at the
end of the preceding section is outside these hypotheses.
We allow collinear sides and arbitrary total sum until indicated.
The difference between two questions runs through the last
sheets of cote~73. Can a chosen relation have a zero at a
specified index? Must every relation have a zero there?

\subsection{How many relations?}
\label{ap:sec-triple}

\begin{theorem}[The three-vector test]\label{ap:thm-triple}
Projection on any two consecutive coordinates is injective on
\(N(u)\). For sides spanning the plane the following conditions
are equivalent.
\begin{enumerate}
\item \(\dim N(u)=2\).
\item For every \(i\) the three vectors
      \(u_i,\ u_{i+1}+u_{i+2},\ u_{i+3}\) are collinear.
\item \(3\mid n\) and the side list repeats \(a,b,-a-b\)
      for two independent vectors \(a,b\).
\end{enumerate}
In this case the multipliers are exactly the three-periodic
tuples with \(\lambda_0+\lambda_1+\lambda_2=0\).
\end{theorem}
\sourcecredit{Grothendieck, cote~73, scans~24--28.
For the proof over a field see \citep[Theorem~55.4, p.~277]{Hua2026}.
The test on scan~24 and the rank calculation on scan~28
identify the middle term in the list on scan~26. We follow
the consecutive-coordinate argument and spell out the passage
from parallelism to equality.}

\begin{proof}\label{ap:thm-triple:proof}
Two consecutive zeros in \eqref{ap:eq-forward} propagate
because the next side is nonzero. This gives injectivity.
The image on three consecutive coordinates belongs to the
kernel of the map
\[
  (x,y,z)\longmapsto x u_i-y(u_{i+1}+u_{i+2})+z u_{i+3}.
\]
It has dimension two if \(N(u)\) does. In that case the
displayed map has rank at most one, and in fact exactly one
since \(u_i\ne0\).

Conversely suppose all these ranks are one. Some consecutive
pair is independent, since otherwise the nonzero sides would
all have the same direction. Call this pair \(u_0,u_1\).
The test at \(0\) gives \(u_2=c u_0-u_1\) and \(u_3=d u_0\).
At \(-1\) it gives \(u_2\) parallel to \(u_0+u_1\), hence
\(c=-1\). At \(1\) it gives \(u_2+u_3\) parallel to \(u_1\),
hence \(d=1\). Since \(u_1,u_2\) are independent, the argument
repeats. The three directions are distinct, so the cyclic
indexing forces \(3\mid n\). In particular the direction of
\(u_7\) in the calculation on scan~25 is that of \(u_4\),
hence of \(u_1\).

For this list the three-vector equation reduces to the vanishing
of the sum of each three consecutive coefficients. Subtract
successive sums to get periodicity. Two initial coefficients are
free and the third is minus their sum.
\end{proof}

\begin{example}[A triangle traversed twice]\label{ap:ex-twice}
The rotation in \eqref{rf:eq-period-rotation} at \(\alpha=-1\)
gives the example of GPT-6 Astra (OpenAI), ChatGPT Pro mode.
In the ordered frame of Chapter~\ref{ch:regular} put
\[
     g(x,y)=(1-x-y,x),\qquad \sigma(x,y)=(y,x).
\]
On \(0,(1,0),(0,1)\) the two maps act as a three-cycle and
the transposition of the last two points. This proves
\(g^3=\sigma^2=1\) and \(\sigma g\sigma=g^{-1}\) over every
field, since affine maps agree if they agree on the frame.
The six indices starting at \(0\) give two circuits of the
triangle. Their area differentials have two relations.
In the representation of the dihedral group of order twelve
the kernel has order two, generated by the cube of the abstract
rotation. Thus \(-1\) satisfies the return equation at six
but lies outside \(\mathcal P_6\) in
Definition~\ref{rf:def-period-functor}.

In general let an affine dihedral action have rotation \(g\)
and a reflection \(\sigma\) fixing \(s_0\). Suppose the
rotation orbit spans. A power fixing \(s_0\) fixes all
\(g^is_0\), hence is the identity. The number of distinct
vertices is therefore the exact order \(d\) of \(g\), and
\(d\geq3\). A reflection in the kernel would make \(g=g^{-1}\).
With \(u\) the abstract rotation, the kernel is therefore
\(\langle u^d\rangle\) and the image is dihedral of order
\(2d\). There are \(n/d\) circuits. This distinguishes the
exponent \(d\) from the number of sheets in Grothendieck's
Proposition~4 and its corollaries \citep[cote~78, scans~23--25]{GrothCote78}.
The divisors \(e\mid n\) for which one must test
\(g^es_0\ne s_0\) to prove faithfulness are the proper
positive divisors, since \(g^n\) always fixes \(s_0\).
Even a faithful group image by itself does not
specify adjacency. Replacing \(g\) by \(g^r\) for \(r\)
prime to \(d\) preserves the image, and preserves the unoriented
adjacency exactly when \(r\equiv\pm1\bmod d\).
\end{example}

\paragraph{Pinning the orbit.}
Suppose \(\sigma\) and \(g\sigma\) have distinct fixed lines
\(D,D'\) and one point of \(D\) gives a spanning orbit.
Their common affine centralizer acts freely on all such choices,
by the same spanning argument. If the lines meet at \(c\),
all homotheties about \(c\) commute with both and act transitively
on \(D\setminus\{c\}\), while \(c\) itself has constant orbit.
For parallel lines the translations along their common direction
commute with both and act transitively on \(D\). In either case
transport gives spanning for every point of the indicated set.
Freeness now shows that the exhibited group is the whole
centralizer. These are assertions over a field with a spanning
orbit already given. For the parameter and descent problems
over rings see \S\S\ref{rf:sec-ring-pinned}
and~\ref{rf:sec-ring-descent}.

\paragraph{The collinear lists.}
Write \(u_i=a_i e\), all \(a_i\ne0\), and \(v=t e\).
On multiplying \eqref{ap:eq-common} by \(a_i\) the quantities
\(q_i=\lambda_i a_{i-1}a_i\) satisfy
\[
        q_i-q_{i+1}=t a_i,\qquad
        q_i=q_0-t\sum_{j=0}^{i-1}a_j,\qquad
        t\sum_{j=0}^{n-1}a_j=0 .
\]
Thus \(\dim N=2\) for a closed list and \(1\) otherwise.
Every such list admits a nowhere-zero multiplier, by taking
\(t=0,q_0=1\). For example \((1,2,3,-6)e\) over
\(\mathbb Q\) passes all the collinearity tests but has no
three-periodicity. This explains the spanning hypothesis in
Theorem~\ref{ap:thm-triple}.

\begin{corollary}[The four cases over small fields]
\label{ap:cor-field}
For nonzero sides, exactly one of the following holds.
\begin{enumerate}
\item[\(\mathrm{a}\)] \(N=0\).
\item[\(\mathrm{b}_1\)] \(N\) is a line with a nowhere-zero generator.
\item[\(\mathrm{b}_2\)] \(N\) has dimension two.
\item[\(\mathrm{c}\)] \(N\) is a line whose generator has a zero coordinate.
\end{enumerate}
In \(\mathrm b_2\) no coordinate vanishes identically.
In that case there is a nowhere-zero multiplier except precisely for a
nondegenerate repeated triangle, including one circuit, over
\(\mathbb F_2\).
\end{corollary}
\sourcecredit{The letters are Grothendieck's, scan~29.
The margin of scan~27 assumes an infinite field.
For \(\#k>n\) the four cases in
\citep[Theorems~55.5 and 55.7, pp.~277--278]{Hua2026}
require a nowhere-zero multiplier also in \(\mathrm b_2\).
The collinear computation above and the repeated-triangle
criterion of Theorem~55.4 there identify the sole exception
when the size restriction is lifted.}

\begin{proof}
Injectivity and dimension two imply surjectivity on each pair.
In the spanning case choose a triple \((1,t,-1-t)\) with
\(t\ne0,-1\). Over \(\mathbb F_2\) the only triples in the plane
are \(000,011,101,110\). The collinear case was computed above.
\end{proof}

\subsection{The symmetric product and the exact return test}
\label{ap:sec-symmetric}

Take \(s_0=0\), \(s_i=\sum_{0\leq j<i}u_j\) up to \(i=n\).
In the next formula products belong to \(\operatorname{Sym}^2 V\).
Multiplying \(L_j=v\) by \(u_j\) telescopes, since the two
orders of multiplication agree. For \(1\leq i\leq n\),
\begin{equation}\label{ap:eq-symmetric}
 \lambda_i u_{i-1}u_i
 =\lambda_1 u_0 u_1-v(s_i-u_0)
 =-\lambda_0 u_{n-1}(s_i-u_0)+\lambda_1u_1s_i .
\end{equation}
This recovers the partial sums on scans~4--5 and~16. For closed
sides \(i=n\) gives an identity. On applying any linear coordinate
to both factors, we get the corresponding scalar equation in the
notes. The two diagonal products alone lose the mixed coefficient.
For instance the product of the two basis vectors evaluates
to zero on either coordinate separately. The symmetric product
also avoids dividing by coordinates which may vanish.

\begin{theorem}[A prescribed zero]\label{ap:thm-return}
A nonzero multiplier with \(\lambda_0=0\) exists precisely if
\(s_n=0\) and for \(2\leq i<n\) either \(s_i=0\) or
\[
                  \{ku_{i-1},ku_i\}=\{ku_1,ks_i\}
\]
as unordered pairs with multiplicities. There is then exactly one
with \(\lambda_1=1\). It satisfies
\begin{equation}\label{ap:eq-return}
 \lambda_i u_{i-1}u_i=u_1s_i,\qquad
       \lambda_i=0\ \Longleftrightarrow\ s_i=s_0 .
\end{equation}
\end{theorem}
\sourcecredit{Grothendieck, cote~73, scans~16, 19, 29.
For both directions, including closure, see
\citep[Lemma~55.2 and Theorem~55.3, pp.~275--277]{Hua2026}.}

\begin{proof}
Injectivity on consecutive coordinates permits the normalization.
Then \eqref{ap:eq-symmetric} gives \eqref{ap:eq-return}. Its
last instance forces \(s_n=0\), since the symmetric algebra is
a polynomial ring and \(u_1\ne0\). Unique factorization of two
linear forms gives the asserted pair of lines at a nonzero
\(s_i\). Conversely the criterion determines a unique scalar
in each product identity, zero when \(s_i=0\). Include the
automatic equations at \(1,n\). Subtract successive equations
and cancel \(u_i\) to obtain \(L_i=-u_1\) for \(1\leq i<n\).
Also \(L_0=-u_1\) by normalization.
\end{proof}

Thus the last test on scan~29 characterizes a \emph{chosen}
zero. To characterize case \(\mathrm c\) at that index one
must also require dimension one. For spanning lists it suffices
to exclude the repeated triangle. On the triangle itself
\((0,1,-1)\) passes the test, yet \((1,-1,0)\) is a second
relation. For a closed collinear list the same distinction
is visible in the two free parameters \(q_0,t\).

\subsection{The nonagon and its continuation}
\label{ap:sec-single}

On scan~19 Grothendieck alternates a vertical step with a step
on a line through the origin. The result is a nine-sided
polygon. One can ask whether every polygon admitting a relation
with just one zero is made in this way.

\begin{theorem}[One zero coefficient]\label{ap:thm-single}
Suppose the sides span and are nonzero. A multiplier with zero
set exactly \(\{0\}\) exists only for \(n=2d+1\).
Up to affine transformation all such lists, with the specified
index, are given once each by the following construction.
Start at \(s_0=0,\ s_1=(1,0),\ s_2=(1,1)\). Write
\(e=(0,1)\), \(h_0=1\). For \(1\leq j<d\) choose
\(\beta_j\in k\setminus\{0,1\}\) and \(h_j\in k^\times\)
freely and put
\[
 s_{2j+1}=\beta_j s_{2j},\qquad
 s_{2j+2}=s_{2j+1}+h_j e.
\]
Set \(\beta_d=0\) to close the polygon by \(s_{2d+1}=0\).
The multiplier normalized by \(\lambda_1=1\) has entries
\begin{equation}\label{ap:eq-single}
 \lambda_{2j}=\frac1{h_{j-1}(\beta_j-1)}\quad(1\leq j\leq d),
 \qquad
 \lambda_{2j+1}=\frac{\beta_j}{h_j(\beta_j-1)}
                        \quad(1\leq j<d).
\end{equation}
For \(d>1\) it generates \(N(u)\).
Over \(\mathbb F_q\) this gives
\(((q-1)(q-2))^{d-1}\) classes, with the empty product one.
\end{theorem}
\sourcecredit{For the multiplier of the nine-sided family on
scan~19 see \citep[Theorem~55.8, pp.~278--279]{Hua2026}. The converse and the arbitrary length
description follow from the return criterion.}

\begin{proof}\label{ap:thm-single:proof}
Since \(v=-u_1\) and every coefficient after \(\lambda_1\)
through \(\lambda_{n-1}\) is nonzero, the recurrence shows
that all sides lie in the span of \(u_0,u_1\). This forces a
basis and gives the stated normalization. By
Theorem~\ref{ap:thm-return} there is no intermediate return
to the origin.

At \(s_2\) the incoming side is vertical and the first coordinate
is nonzero, so the outgoing side lies on the line through
\(s_2\) and the origin. It must either close the polygon or
reach \(\beta_1s_2\) with \(\beta_1\ne0,1\). In the second
case the incoming side there is nonvertical, so the next side
is vertical. This step preserves the nonzero first coordinate
and cannot close the polygon. Repeating the argument shows
that only a radial step can close it, giving odd length. The
successive ratios of first coordinates and the vertical
increments recover all the parameters uniquely.

Conversely the construction gives nonzero sides and satisfies
the direction test. Substitute
\(u_{2j}=(\beta_j-1)s_{2j}\) and \(u_{2j-1}=h_{j-1}e\)
in \eqref{ap:eq-return} to get both formulas. A repeated
triangle of length greater than three would return to \(s_0\)
at index three. This proves the dimension assertion. Counting
each independent choice gives the last formula.
\end{proof}

\begin{example}[Nine sides]\label{ap:ex-nine}
For \(d=4\), the ordinates \(y_4,y_6,y_8\) in the manuscript
give \(h_1=y_4-\beta_1,\ h_2=y_6-\beta_2y_4,\ h_3=y_8-\beta_3y_6\).
The three inequalities there are precisely \(h_j\ne0\).
Here is a drawing with \(\beta=(2,2,2)\) and
\((h_1,h_2,h_3)=(-3,4,-3)\).
\begin{center}
\begin{tikzpicture}[x=1.14cm,y=.78cm,font=\small]
 \foreach \i/\x/\y in {0/0/0,1/1/0,2/1/1,3/2/2,4/2/-1,5/4/-2,6/4/2,7/8/4,8/8/1}
    \coordinate (P\i) at (\x,\y);
 \foreach \a/\b in {0/1,2/3,4/5,6/7,8/0}
    \draw[blue!65!black,thick,->] (P\a)--(P\b);
 \foreach \a/\b in {1/2,3/4,5/6,7/8}
    \draw[thick,->] (P\a)--(P\b);
 \foreach \i/\pos in {0/left,1/below,2/above left,3/above,4/left,5/below,6/above left,7/above,8/right}{
   \fill (P\i) circle (1.35pt);
   \node[\pos] at (P\i) {\(\i\)};
 }
\end{tikzpicture}\par
\small The radial steps are blue. Only step \(8\) returns to \(0\).
\end{center}
Formula~\eqref{ap:eq-single} gives
\[
                  (0,1,1,-2/3,-1/3,1/2,1/4,-2/3,1/3).
\]
Keeping the three ratios but taking the increments all equal
to one gives the example of GPT-6 Astra (OpenAI), ChatGPT Pro
mode. The last two vertices are then \((8,14),(8,15)\) and
the normalized multiplier is \((0,1,1,2,1,2,1,2,-1)\).

The criterion detects returns to the selected vertex only. For
example take \(\beta_1=2,\ \beta_2=1/2,\ y_4=2/3,\ y_6=1\)
over \(\mathbb Q\) and finish with \(\beta_3=2,\ y_8=3\).
Then \(s_6=s_2\) while the multiplier still has just one zero.
This distinction is relevant to the canceled comparison with
distinctness of all vertices on scan~19.
\end{example}

The program \path{verify_polygon_returns.py} compares the return
test to the original differential on small examples. It enumerates
the one-zero lists independently in normalized coordinates and
checks the nonagons over the rationals.

\section{What can be recovered from a sequence of observations?}
\label{ap:sec-observe}

A separate fragment in cote~73, scans~9--11, puts a question
about observations in purely set-theoretic terms. The sheets
do not assert an application to polygons. We give one here.
Taking the five corner areas as a single observation leaves
Gauss's two roots. A second observation of the total area
selects a root. In the presence of a collapsed side, even this
may leave a whole line of choices for its direction.

Let \(C\) be the configurations and let each operation
\(\omega\in\Omega\) give a function \(f_\omega:C\to V_\omega\).
An operation with its outcome is an element
\((\omega,v)\) of the disjoint union
\(\coprod_{\omega\in\Omega}V_\omega\). A history \(h\) of
these pairs leaves the residual set
\[
                        C_h=\bigcap_{(\omega,v)\in h}
                                         f_\omega^{-1}(v).
\]
With no observations this means \(C\). The histories of length
\(j\) with nonempty residual set form precisely the image of
simultaneous evaluation on \(C\times\Omega^j\). Surjectivity
of each operation, as assumed in a margin on scan~11, does
not ensure joint realizability.

On scan~10 the next choice is allowed to depend on the
previous outcomes. Given a set \(A(h)\subseteq\Omega\)
of permitted next operations, one may extend \(h\) by
\((\omega,v)\) exactly when
\[
       \omega\in A(h),\qquad C_h\cap f_\omega^{-1}(v)\ne\varnothing .
\]
The first test uses the operation alone. The second uses the
pair. The first two choices on the sheet take values in
nonempty subsets, while the third is written with the full
power set. Even if \(C,\Omega,V_\omega\) are singletons,
allowing no third operation leaves no histories of length three.

For example, on \(C=\{0,1\}^2\) read \(x\) first. If \(x=0\)
read \(y\), otherwise read \(x\) again. The terminal sets are
\[
\begin{array}{c|c}
 ((x,0),(y,0))&\{(0,0)\}\\
 ((x,0),(y,1))&\{(0,1)\}\\
 ((x,1),(x,1))&\{(1,0),(1,1)\}.
\end{array}
\]
Even a rule permitting the pair \(((x,0),(x,1))\) cannot
make the two values compatible.

\paragraph{One further area.}
There is a uniform answer for the spanning pentagon with side
lines forgotten. Fix actual corner areas over a field, at least
one nonzero. We may choose \emph{any} one of the five other
vertex triangles as the next measurement. By the dissection in
Proposition~\ref{ap:prop-convex} its signed doubled area is
\(D-f_i-f_{i+2}\) with the appropriate cyclic orientation.
It generates the entire quadratic algebra because it differs
from \(D\) by a known constant. This works over the discriminant
as well. For instance, in the equal case over \(\mathbb F_5\)
the extra measurement can be \(x=3+\varepsilon\) as in
Example~\ref{ap:ex-equal}. It distinguishes the infinitesimal
deformations even though evaluation at field points sees
only \(3\). No triangle on the vertices can choose a side
line in Example~\ref{ap:ex-five-lines}, since the vertices
are fixed along its projective line of lifts.

\paragraph{Observing the common vector.}
The measurements \(\alpha_i\) on scan~13 give a different
answer. Fix an even length and a point of \(Y_n\cap T_n\).
In \eqref{ap:eq-rad} write the rows as \(x=x_0+a w\),
\(y=y_0+b w\), with \(x_0,y_0\in K\). The common vector is
\((a,b)\), so
\[
                        (\alpha_i)_i=a y_0-b x_0 .
\]
Thus observing \([\alpha]\) on the solution plane amounts to
projecting from the point representing \(K\). Indeed the map
on bivectors has kernel \(\bigwedge^2K\) and sends
\(w\wedge z\) to \(z\) for \(z\in K\). Each projective
outcome leaves a line with that point removed. Observing
\([\mu]\) instead determines the entire solution by
\eqref{ap:eq-conormal}. This explains the different roles of
the two tuples in the reconstruction.
\subsection{The return test over a ring}
\label{ap:sec-ring-return}

The calculation in \eqref{ap:eq-symmetric} uses only addition
and multiplication. Its converse cancels a side. What replaces
that step for a polygon over a ring?

Let \(V\) be a locally free module of rank two over a
commutative ring \(A\). Call a vector \emph{primitive} if it
generates a line that is locally a direct summand, with that
vector as a basis. For a closed list we ask for
\(\lambda_0=0,\lambda_1=1\) and \(L_i=-u_1\) as in
\eqref{ap:eq-common}. The normalization is part of the problem.
A nonzero scalar over \(A\) need not be a unit.

\begin{proposition}\label{ap:prop-ring-return}
For primitive sides there is such a multiplier precisely when
\[
           u_1s_i\in A\,u_{i-1}u_i\subset\operatorname{Sym}^2 V
                      \qquad(2\leq i<n).
\]
It is unique, and \(\lambda_i=0\) cuts out the same closed
subscheme of \(\operatorname{Spec}A\) as \(s_i=0\). These
assertions apply after arbitrary change of base.
\end{proposition}

\begin{proof}
Locally complete the side to a basis. Multiplication by this
side in the symmetric algebra is multiplication by a variable,
hence injective over any coefficient ring. Applying this twice
gives uniqueness of each scalar, so local coefficients agree.
Cancellation in the proof of Theorem~\ref{ap:thm-return}
now applies. For every ideal \(I\) of \(A\), the same
injectivity modulo \(I\) shows
\(\lambda_i\in I\) precisely when \(s_i\in IV\).
This identifies the two defining ideals, including nilpotents.
\end{proof}

The condition uses a symmetric product throughout. Over a ring
one cannot recover a pair of projective directions simply by
invoking unique factorization over a field.

\paragraph{The exact obstruction without primitivity.}
For a closed list suppose the displayed inclusions hold and
choose coefficients satisfying the product equations, with
the prescribed normalization. Define
\[
   T_i=\ker\bigl(V\xrightarrow{\,u_i\,}\operatorname{Sym}^2V\bigr),
   \qquad
   J_i=\operatorname{Ann}_A(u_{i-1}u_i).
\]
Then the class of
\[
    \bigl(\lambda_i u_{i-1}-\lambda_{i+1}u_{i+1}+u_1\bigr)_{1\leq i<n}
\]
in the cokernel of
\begin{equation}\label{ap:eq-obstruction}
 \bigoplus_{j=2}^{n-1}J_j \longrightarrow
             \bigoplus_{i=1}^{n-1}T_i,\qquad
 \xi\longmapsto
     \bigl(\xi_i u_{i-1}-\xi_{i+1}u_{i+1}\bigr)_i,
 \qquad \xi_1=\xi_n=0
\end{equation}
is independent of the choices. Its vanishing is equivalent
to existence of the normalized multiplier. Indeed successive
product identities put each entry in \(T_i\). All choices of
coefficients differ by arbitrary elements of the indicated
\(J_j\), changing the vector by exactly the image in
\eqref{ap:eq-obstruction}. The equation at \(0\) holds by
normalization. When solutions exist, the kernel of this map
acts simply transitively on them.

\begin{example}[A single side that cannot be canceled]
\label{ap:ex-ring-return}
Over \(\mathbb Z/4\mathbb Z\), with \(a,b\) a basis, take
\[
             (u_i)=(a,b,a+b,b,2a+3b,2b).
\]
The list spans and closes. Only the last side is nonprimitive.
The successive partial sums \(s_2,\ldots,s_5\) are
\(a+b,2a+2b,2a+3b,2b\). Thus the product identities hold for
\[
                \lambda=(0,1,1,2,1,t),\qquad t=1\text{ or }3.
\]
These exhaust the choices, since
\((2a+3b)2b=2b^2\). But the last common-vector equation would
require \(t(2a+3b)=-b\), impossible already in the first
coordinate. Multiplication by \(2b\) has erased this obstruction.
\end{example}

The exhaustive check in \path{verify_polygon_ring.py} compares
product equations with simultaneous vector equations on this
example and on closed lists of primitive sides over small rings.
\section{Six areas and a curve of genus one}
\label{ap:sec-six}

The pentagon is the last spanning polygon for which the corner
areas define a morphism to projective space everywhere.
For six sides the first obstruction consists of just five points.
They have another use. They mark five rational points on the
completed curve of reconstructions, even when there is no
polygon over the ground field with the prescribed nonzero list
of areas.

Use the Pl\"ucker embedding
\(G_6=\operatorname{Gr}(2,H)\subset\mathbb P^9\) of the row
planes from \S\ref{ap:sec-parity}. Here \(\dim H=5\).
Write
\[
           \rho:G_6\dashrightarrow\mathbb P^5,\qquad
                  [u]\longmapsto[\mu_0:\cdots:\mu_5].
\]
The six linear forms on Pl\"ucker space are independent. Indeed
if \(A_\lambda|_H=0\), test it on \(e_{i-1}-e_{i+2}\) and
\(e_i-e_{i+2}\), where \(e_j\) are the coordinate vectors in
\(k^6\). The value is \(\lambda_i\).
Write \(\Lambda=\mathbb P^3\) for the center of the projection.

\begin{theorem}[The six-area fibration]\label{ap:thm-six}
Over every field the base scheme \(G_6\cap\Lambda\) consists of
five reduced rational points. Blowing them up gives a flat
morphism to \(\mathbb P^5\) with five disjoint sections.
Each geometric fiber is a reduced connected curve of degree
five and arithmetic genus one in \(\mathbb P^4\).
Over a dense open in the target the geometric fibers are smooth. For each value
\([\mu]\), removing the five marked points gives exactly the
spanning polygon classes with these projective measurements.
\end{theorem}
\sourcecredit{For the general linear projection of this
Grassmannian in characteristic zero see Coskun and
Prendergast-Smith \citep[\S2, pp.~5--6, case~(1)]{apCPS}.
We use their dimension argument for the fibers. Here the
six measurements specify the projection. We determine its
center on the Grassmannian and prove smoothness of the general
fiber also in positive characteristic.}

\begin{proof}[The five points]\label{ap:proof-five-base}
Suppose every corner area is zero. In each maximal consecutive
block of nonzero sides the vectors are parallel. At least two
blocks are needed to span, hence at least two separating zeros.
With just two blocks the directions are independent, so each
block must sum to zero. This uses at least two sides per block.
With three blocks there must be at least three separating zeros.
Consequently at length six only the following lists and their
cyclic shifts occur, with \(a,b\) independent.
\[
 \begin{array}{c|c|c}
 & (u_0,\ldots,u_5) &\text{number of classes}\\ \hline
 \mathrm{I}&(a,-a,0,b,-b,0)&3\\
 \mathrm{II}&(a,0,b,0,-a-b,0)&2
 \end{array}
\]
The shifts with the same zero positions agree up to a change
of basis. The count is unchanged in characteristic two.

\begin{center}
\begin{tikzpicture}[x=1.6cm,y=1.35cm,font=\small]
 \foreach \z in {0,3.8}{
  \begin{scope}[shift={(\z,0)}]
   \coordinate (A) at (0,0);
   \coordinate (B) at (1,0);
   \coordinate (C) at (0,1);
   \ifdim\z pt<1pt
     \draw[blue!65!black,thick,->] (A) to[bend left=12] (B);
     \draw[blue!65!black,thick,->] (B) to[bend left=12] (A);
     \draw[thick,->] (A) to[bend left=13] (C);
     \draw[thick,->] (C) to[bend left=13] (A);
     \node[below left] at (A) {\(0,2,3,5\)};
     \node[right] at (B) {\(1\)};
     \node[above] at (C) {\(4\)};
     \node at (.4,-.62) {I};
   \else
     \draw[thick,->] (A)--(B);
     \draw[thick,->] (B)--(C);
     \draw[thick,->] (C)--(A);
     \node[below left] at (A) {\(0,5\)};
     \node[right] at (B) {\(1,2\)};
     \node[above] at (C) {\(3,4\)};
     \node at (.4,-.62) {II};
   \fi
   \foreach \p in {A,B,C} \fill (\p) circle (1.3pt);
  \end{scope}
 }
\end{tikzpicture}\par
\small\parbox{.86\linewidth}{The labels are vertex indices.
In I the two opposite traversals of each segment are drawn
apart. In II the frame is \(0,a,a+b\). Each list spans and
every three consecutive vertices are collinear.}
\end{center}

At each zero side its two neighbors are independent. On the
open where they remain independent, the two incident area
equations force that side to vanish scheme-theoretically.
For I take \(u_0,u_3\) as basis. The remaining two equations
make \(u_1,u_4\) parallel to them respectively, and closure
forces the two negatives. For II take \(u_0,u_2\) as basis.
After the three vanishings, closure determines \(u_4\).
Thus the equations cut out each point with its reduced
structure. In particular the six measurements, locally
trivialized, form a system of parameters with independent
differentials on the smooth sixfold.
\end{proof}

This obstruction differs from the choice of a line at a zero
side. Indeed for any \(n\geq6\) begin with I and append zeros
as needed. Vary \(u_0\) by \(t v\) and \(u_3\) by \(-t v\)
while keeping the chosen lines at all the zero sides fixed.
Every moving nonzero side carries its own span. The only
possibly nonzero measurements are
\[
                  \mu_1=t\,a\wedge v,\qquad
                  \mu_4=t\,v\wedge b .
\]
Taking \(v=a\) and \(v=b\) gives distinct projective limits
at the same point of \(X_n\). Thus remembering the side lines
alone cannot extend the projective area map there.

\begin{proof}[The fibers of the blowup]\label{ap:proof-six-fiber}
The blowup is the closure of the graph of \(\rho\).
For a value \(f=[f_0:\cdots:f_5]\), the inverse linear space
\(\Lambda_f\) in \(\mathbb P^9\) is a \(\mathbb P^4\)
containing \(\Lambda\) as a hyperplane. Its equations are
\(f_i\mu_j=f_j\mu_i\). Off the base these give exactly the
graph fiber. At the base we have \'{e}tale coordinates
\(\mu_i\) by the preceding calculation. In the chart \(f_i=1\)
the graph equations are \(\mu_j=\mu_i f_j\) for \(j\ne i\),
the usual blowup chart. They give a section over the target
at each of the five points. Each fiber is smooth there with
parameter \(\mu_i\). This proves the scheme identification
\[
                         C_f=G_6\cap\Lambda_f .
\]

Every component has dimension at least one, since we impose
five linear equations on \(G_6\). Every component meets the
hyperplane \(\Lambda\), and the intersection there is finite.
Thus each component has dimension exactly one. This proves
flatness by the dimension criterion for a Cohen--Macaulay
source over a regular base
\citep[Tag 00R4, Lemma~10.128.1]{Stacks}. Indeed the blowup
is smooth, and the dimensions at closed points are six, five
and one. The argument works after every field extension.
The five equations on the smooth Grassmannian are a regular
sequence locally. The fibers have no embedded points, and
each component has a smooth point on \(\Lambda\), so they are
geometrically reduced.

To see connectedness and genus directly, restrict the generic
five-by-five alternating Pl\"ucker matrix to \(\Lambda_f\).
Its five submaximal Pfaffians cut out \(C_f\). This is the
usual description of decomposable bivectors, seen by the
two-column charts of Theorem~\ref{ap:thm-five} applied to
each pair of remaining columns. The ideal has height three,
so the same resolution as in Corollary~\ref{ap:cor-degree}
gives on \(\mathbb P^4\)
\[
 0\longrightarrow\mathcal O(-5)
 \longrightarrow\mathcal O(-3)^5
 \longrightarrow\mathcal O(-2)^5
 \longrightarrow\mathcal O
 \longrightarrow\mathcal O_{C_f}\longrightarrow0 .
\]
By \citet[Lemma~30.8.1]{Stacks} the two middle negative twists
have no cohomology, while
\(\mathcal O(-5)\) has just one copy of the field in degree
four. It follows that \(h^0(\mathcal O_{C_f})=
h^1(\mathcal O_{C_f})=1\), also geometrically.
The degree is the length five of the hyperplane section.
It remains to identify the singular fibers.
\end{proof}

\subsection{The discriminant from the multiplier surface}
\label{ap:sec-dual}

\begin{proposition}\label{ap:prop-dual}
The surface \(Y_6\) is smooth. The locus of singular geometric
fibers of the six-area fibration is its projective dual in
the space of measurements.
\end{proposition}
\begin{proof}\label{ap:prop-dual:proof}
For any geometric point \([\lambda]\in Y_6\) the alternating
form on the five-dimensional \(H\) is nonzero by independence
of the six measurements. Thus it has rank two and \(\dim R=3\).
Every plane in \(R\) gives a spanning list admitting the
multiplier \(\lambda\). None can be a base point, since there
the differentials of the six measurements are independent.
Consequently \eqref{ap:eq-conormal} is injective, as every
bivector in dimension three is decomposable. The regularity
test in the proof of Theorem~\ref{ap:thm-parity} gives
smoothness everywhere on \(Y_6\). The image of
\eqref{ap:eq-conormal} is exactly the annihilator of the
tangent space to the affine cone at \(\lambda\).

Away from the base, \(C_f\) is singular at a row plane exactly
when the differential of \(\rho\) there has rank less than five.
Indeed the tangent space to the fiber is its kernel.
On the space of independent ordered rows the actual area
differential already contains the direction of \(f\), by the
one-coordinate variation of Proposition~\ref{ap:prop-diff}.
Passing to the Grassmannian and projectivizing removes exactly
that one image direction, since changes of row basis act by
the determinant and the frame map is smooth. The rank drops
precisely when some \(\lambda\ne0\) annihilates the actual
differential, or equivalently when the row plane lies in
\(R\) for that \(\lambda\).

Hence the singular values are precisely the union of the
projective planes obtained from \eqref{ap:eq-conormal}.
These parametrize the hyperplanes tangent to \(Y_6\).
The incidence is a projective plane bundle over the projective
surface \(Y_6\), so its image is closed of dimension at most
four. This proves the assertion and the remaining generic
smoothness claim in Theorem~\ref{ap:thm-six}.
\end{proof}

\subsection{Five points which must be removed}
\label{ap:sec-six-count}

Over \(\mathbb F_q\) let \(N_f\) count spanning polygon classes
with measured areas \(f\in\mathbb P^5(\mathbb F_q)\).
Then \(\#C_f(\mathbb F_q)=N_f+5\).
For a smooth fiber Hasse's bound therefore reads
\[
           |N_f-(q-4)|\leq 2\sqrt q .
\]
Indeed any marked point gives the smooth curve an origin
\citep[Theorem~7.3, p.~1]{apHasse}.
There is a subtlety in using Proposition~\ref{ap:prop-dual}
over the ground field. A singularity need not be rational.

\begin{proposition}\label{ap:prop-nonsplit}
Suppose \(C_f\) has no rational singular point. It is singular
geometrically if and only if \(N_f+5=2(q+1)\). In this case
it is the union of two smooth rational curves meeting at two
conjugate points over \(\mathbb F_{q^2}\).
\end{proposition}

\begin{proof}\label{ap:prop-nonsplit:proof}
Each geometric component contains a smooth rational marked point
and is therefore fixed by Frobenius. Let \(r\) be the number of
components and \(g_i\) their geometric genera. Comparing with the
normalization gives
\[
                  \sum_P\delta_P=r-\sum_i g_i,
\]
since the Euler characteristic of \(C_f\) is zero. Here
\(\delta_P\) is the length lost at \(P\) in passing from the
normalization to the curve. If \(b_P\) components meet there,
\(\delta_P\geq b_P-1\), by taking the differences of their
residue values. Each singular point costs at least one.
For \(r=1\) a singularity would thus be unique, hence rational.

If \(r>1\), a Frobenius orbit of intersection points involves
the same components at each point. To connect \(r\) components
the sum of \(b_P-1\) over one representative per orbit must be
at least \(r-1\), since joining \(b_P\) components can reduce
the number of connected pieces by at most \(b_P-1\).
All orbits have length at least two. Consequently
\[
                         2(r-1)\leq\sum_P\delta_P\leq r .
\]
This forces \(r=2\), both genera zero and exactly one pair
of conjugate intersections, each with \(\delta_P=1\).
The residue difference accounts for the full length there.
In particular each component is already normal. Indeed the
normalization quotient maps onto the direct sum of the two
individual normalization quotients, with the residue difference
contributing an additional dimension to the kernel.
Thus both components are smooth and each is a projective line,
by its marked point
\citep[Proposition~53.10.4]{Stacks}. Their rational points are
disjoint. Conversely \(2(q+1)>q+1+2\sqrt q\), so Hasse's bound
excludes smoothness at the stated count.
\end{proof}

\begin{example}[Six missing lists over the binary field]
\label{ap:ex-binary}
Here are the counts obtained with
\mbox{\texttt{verify\_polygon\_six.py}}. The third column counts values
with a rational singularity. The fourth counts those with just
the conjugate pair.
\[
 \begin{array}{c|r|r|r|r}
 q&\#\mathbb P^5(\mathbb F_q)&\text{rational}&\text{conjugate}&
                 \text{smooth}\\ \hline
 2&63&37&20&6\\
 3&364&127&105&132\\
 5&3906&718&650&2538
 \end{array}
\]
To reproduce the first line take the two rows in reduced echelon
form on the first five columns and append minus the sum as the
last column. There are \(155\) row planes. Discard the five base
points. Group the others by their six areas and test the rank
of the differential on the closed side space. The absent lists
are the six cyclic shifts of
\[
                              (1,0,1,0,1,1).
\]
Each gives a smooth curve by Proposition~\ref{ap:prop-nonsplit}.
Conversely a smooth curve over this field has at most five points,
all accounted for by the five sections. The program also
enumerates the \(5797\) row planes over \(\mathbb F_4\).
For each of the twenty values in the conjugate column it finds
both singularities there.
\end{example}
\appendix
\chapter{Finite sign quotients and polyhedral actions}
\label{app:finite-sign-quotients}
\providecommand{\btqclass}[1]{\left[#1\right]}
\providecommand{\btqsym}{\operatorname{Sym}}
\providecommand{\btqtr}{\operatorname{tr}}
\providecommand{\btqid}{\operatorname{id}}
\providecommand{\btqgp}{\operatorname{GP}}
\providecommand{\btqproofstep}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\section{\texorpdfstring{The finite sign quotients are \(S_4\times C_2\) and \(A_5\times C_2\)}{The finite sign quotients are the symmetric group on four letters and the alternating group on five letters, each times a sign group}}
\label{bt:sec-finite-sign-quotients}

\paragraph{Abstract.}
For \(n=4,5\), the determinant-sign subgroup of
\(\operatorname{GL}_2(\mathbb Z/n\mathbb Z)\), modulo its two scalar
signs, is respectively \(S_4\times C_2\) and \(A_5\times C_2\).
We give explicit homomorphisms and inverses, and realize their natural
primitive-column actions as the full symmetries of the regular
octahedron and icosahedron. Over \(\mathbb F_5\), projectivization has
central kernel \(C_2\) and even-permutation image in the explicitly
identified group \(\operatorname{PGL}_2(\mathbb F_5)\cong S_5\).
The coordinate and reduction maps identify the precise manuscript
groups to which these conclusions apply.

Grothendieck's table queries \(S_4\times\{\pm1\}\) and \(S_5\)
for the respective finite-ring entries
\citep[scan~\(273\), archive sheet~\(272\)]{GrothCote79}.
The source explicitly defines the primed determinant-sign group on
scans~\(18\) and \(23\), and names the integral sign
quotient \(\operatorname{GP}(1,\mathbb Z)\) on page~\(34\).
We identify both that primed finite quotient and the full finite image
of the integral reduction action. These specified groups fix the
scope of the answer; the finite \(\operatorname{GP}\) abbreviation
in the table retains the convention qualification explained below.

\paragraph{Method.}
Over \(\mathbb Z/4\mathbb Z\), reduction modulo two splits the
matrix group, and the three pairs of primitive sign classes give
signed-permutation coordinates. Over \(\mathbb F_5\), conjugation on
five explicitly listed four-element centralizers gives the alternating
group; fixed words give its inverse matrix representatives. The complete
Gram matrices of the vertex models then extend each finite action to
an orthogonal map, with an inverse recovered from vertex images.

\paragraph{Sources and proof credit.}
The module, sign quotient, integral reduction action and queried
polyhedral table are Grothendieck's. Dickson gives the classical
characteristic-five linear fractional and icosahedral identifications
\citep[\S\S\(108,239,258,267,280\), pp.~\(87\)--\(88\),
\(260\)--\(261\), \(282\)--\(283\), \(290\), \(302\)]{Dickson1901LinearGroupsC6}.
The exact correspondence with his composition convention is proved
below. The human definitions and classical identifications
retain their authorship.

Put
\[
\begin{gathered}
 R_n=\mathbb Z/n\mathbb Z,\qquad
 H_n=\{M\in\operatorname{GL}_2(R_n):\det M\in\{1,-1\}\},\\
 Q_n=H_n/\{I,-I\}\quad(n\in\{4,5\}).
\end{gathered}
\]
The scalar signs form a central subgroup. Brackets on matrices denote
this quotient. A column is primitive when its coordinates generate the
unit ideal, and
\[
 X_n=\{v\in R_n^2:v\text{ is primitive}\}/(v\sim-v).
\]
Matrix and permutation products act from right to left. We use the
additive group \(\mathbb F_2\) for \(C_2\); its exact sign-group
identification is \(\epsilon\mapsto(-1)^\epsilon\), with inverse
the unique sign exponent. Multiplication of signs adds those exponents.

\paragraph{Permutation labels and their numbered models.}
The permutation calculations use the concrete groups
\(S_3=\operatorname{Sym}\{a,b,c\}\),
\(S_4=\operatorname{Sym}(E)\), where the four-element set \(E\)
is defined in the proof over \(\mathbb Z/4\mathbb Z\), and
\(S_5=\operatorname{Sym}(\mathbb F_5)\).
Here \(A_5\) is the even-permutation subgroup of this displayed
\(S_5\). Their correspondence with numbered permutations is explicit.
For a chosen bijection \(\lambda:\{1,\ldots,m\}\to T\), put
\[
 \mathcal C_\lambda(\sigma)=\lambda^{-1}\sigma\lambda,
 \qquad
 \mathcal C_\lambda^{-1}(\pi)=\lambda\pi\lambda^{-1}.
\]
Both formulas are permutations of their stated sets. Cancellation gives
\(\mathcal C_\lambda(\sigma\tau)
=\mathcal C_\lambda(\sigma)\mathcal C_\lambda(\tau)\), and
substitution in either order gives the original permutation.
Thus the maps are inverse isomorphisms, with trivial kernels and
surjectivity supplied by the displayed inverse. A transposition of
\(x,y\in T\) goes to the transposition of
\(\lambda^{-1}(x),\lambda^{-1}(y)\); consequently the maps preserve
parity and restrict to inverse isomorphisms of the even subgroups.
For the three labels choose
\(\lambda_3(1)=a,\lambda_3(2)=b,\lambda_3(3)=c\), with inverse
\(a\mapsto1,b\mapsto2,c\mapsto3\).
For the five indices choose
\(\lambda_5(j)=\overline{j-1}\in\mathbb F_5\) for
\(1\leq j\leq5\); the inverse sends \(i\) to one plus its unique
representative in \(\{0,1,2,3,4\}\).
The chosen \(\lambda_4\) is specified when \(E\) is listed below.
Every fixed-word inverse in displayed labels accepts a numbered
permutation by first applying \(\mathcal C_{\lambda_m}^{-1}\);
every forward map to a numbered group is its displayed map followed
by \(\mathcal C_{\lambda_m}\). The two additional composites cancel
by the identities just proved.

\begin{theorem}[The quotient structures and their primitive-column actions]
\label{bt:thm-finite-sign-quotients}
The explicit maps below give
\[
 Q_4\cong S_4\times C_2,\qquad Q_5\cong A_5\times C_2,
 \qquad |Q_4|=48,\quad |Q_5|=120.
\]
Before quotienting, they give
\[
 H_4\cong M_2(\mathbb F_2)\rtimes S_3,
 \qquad
 H_5\cong
 (\operatorname{SL}_2(\mathbb F_5)\times\mathbb Z/4\mathbb Z)
 /\langle(-I,2)\rangle,
\]
where the first action is conjugation through the displayed matrix
section. The actions on \(X_4\) and \(X_5\) are faithful and
transitive and are explicitly the full Euclidean symmetry actions
of a regular octahedron and a regular icosahedron. The stabilizer of
\([e_1]\) is \((R_n,+)\rtimes\{\pm1\}\), with the sign acting
by inversion.
\end{theorem}
\begin{proof}\label{bt:thm-finite-sign-quotients:proof}
Propositions~\ref{bt:prop-four-sign-quotient},
\ref{bt:prop-five-determinant-one} and
\ref{bt:prop-five-sign-quotient} give the group structures, orders and
inverse coordinates. Proposition~\ref{bt:prop-primitive-action-kernel}
proves faithfulness, and Proposition~\ref{bt:prop-finite-column-actions}
proves transitivity and the stabilizer formula.
Propositions~\ref{bt:prop-octahedral-column-realization} and
\ref{bt:prop-icosahedral-column-realization} give the vertex maps,
the orthogonal extensions and both inverse composites. The
Euclidean-isometry argument following them identifies these with
the full symmetry groups of the convex hulls.
\end{proof}

\paragraph{Four levels and two ways to count a triangle.}
\phantomsection\label{bt:small-levels}
The last two rows of Grothendieck's table on scan~273
have uncertain superscripts and several overwritten entries.
The definitions on scans~63--68 give two counts that can be
computed independently \citep{GrothCote79}. For a primitive
column \(x\) let \(\dot x\) denote its class modulo sign.
For each unit class \(i\) modulo sign join
\(\dot x,\dot y\) when the determinant belongs to \(i\).
A triangle of type \(i\) has all three edges of that type.
The next table gives the counts under those definitions.
\[
\begin{array}{l|rrrr}
 n&2&3&4&5\\ \hline
 |\operatorname{SL}_2(\mathbb Z/n)|&6&24&48&120\\
 |\operatorname{GL}_2(\mathbb Z/n)|&6&48&96&480\\
 |\operatorname{SL}_2(\mathbb Z/n)/\{\pm I\}|&6&12&24&60\\
 |\operatorname{PGL}_2(\mathbb Z/n)|&6&24&48&120\\ \hline
 \text{primitive columns}&3&8&12&24\\
 \text{columns modulo sign}&3&4&6&12\\
 \text{columns modulo all units}&3&4&6&6\\ \hline
 \text{triangles of one type}&1&4&8&20\\
 \text{triangles summed over types}&1&4&8&40
\end{array}
\]
For \(n=p^a\) there are \(n^2-(n/p)^2\) primitive first
columns, each with \(n\) completions for every prescribed unit
determinant. The unit action on primitive columns is free.
This gives the first seven rows. Ordered edges of type
\(\{\pm1\}\) correspond to determinant-one bases modulo
simultaneous sign. Indeed exactly one relative sign gives
determinant one when the two signs differ. With a basis \(x,y\)
fixed, testing the other two determinants leaves just the third
vertices \((x+y)^{\boldsymbol\cdot}\) and
\((x-y)^{\boldsymbol\cdot}\). They coincide only at level two.
Multiply the ordered-edge count by the number of choices and
divide by six. Changing basis carries any one type to any other.
For levels three through five this agrees with the face count
in \eqref{ive:level}. At level two there is one vertex triple,
although the triangle drawn on the sphere bounds two regions.

At level five the last entry counts \(40\) triangles. If we
forget types \emph{before} counting, we get \(160\). Indeed
vertices lie in six projective fibers of size two, and any three
distinct fibers supply \(2^3\) triangles. Thus the union graph
forgets a real restriction on faces.

For the group rows at levels two and three the projective action
on three and four points is faithful, since fixing the two axes
and their sum forces a scalar. The displayed orders give \(S_3\)
and \(S_4\), with determinant-one images \(S_3\) and \(A_4\)
respectively. For levels four and five see
Propositions~\ref{bt:prop-four-sign-quotient},
\ref{bt:prop-five-determinant-one} and
\ref{bt:prop-five-projective-comparison}.
Both questioned entries in the manuscript hold if
\(\operatorname{GP}\) means the full projective group.
At level five the group \(Q_5\) of the theorem has the same
order as that projective group and a different center.
For the small Farey graphs compare
\citet[p.~47, proof of Theorem~12]{SingermanStrudwick2020}.
The enumeration in \path{verify_finite_levels.py} counts the
vertices, matrix classes and triples directly.

\paragraph{Four subgroups at level four and five at level five.}
\phantomsection\label{bt:par-four-five-objects}
The two permutations in the row for \(\operatorname{GP}\) on
scan~273 can both be read as conjugation actions on small sets
of subgroups. Both tests were proposed and checked by
enumeration in the ChatGPT Pro analysis of this table.
The difference is which subgroups one must select.
For the associated rotation groups of orders \(12,24,60\)
at levels three, four and five compare
\citet[Theorem~6.12.1, p.~183, and the pole counts on p.~186]{ivArtinAlgebra}.
For the stabilizers of pairs at four see
\S\ref{ivs:octahedral-test}.

Use the coordinates \(V\rtimes S_3\) of
Proposition~\ref{bt:prop-four-sign-quotient} for the full
projective group at four. Fix a three-cycle \(c\in S_3\).
Every subgroup of order three projects isomorphically to
\(\langle c\rangle\), since \(V=\mathbb F_2^3\) has exponent
two. Its unique element above \(c\) is \((w,c)\), with
\[
           (w,c)^3=(w+cw+c^2w,1).
\]
Thus \(w\) belongs to the plane \(E\) of even coordinate sum.
Conversely all four such elements work. Label their subgroups
by \(x\in E\) using \(w=x+cx\). This is bijective since \(c\)
fixes only zero in \(E\). In the affine action on \(E\) the
subgroup labeled by \(x\) has exactly the fixed point \(x\).
Conjugation therefore acts on these four subgroups by the
very permutation of \(E\) in the proposition. Its kernel is
generated by the common exchange of the three pairs, whose bit
vector is \((1,1,1)\). Recording the parity of the bit vector
as well gives the isomorphism with \(S_4\times C_2\).

At five take the four-groups \emph{in the determinant-one
image}. Each is the centralizer there of any of its nonidentity
elements, by the centralizer calculation of
Proposition~\ref{bt:prop-five-determinant-one}. This selects
precisely the five \(V_i\). Conjugation on these groups gives
the full projective action of
Proposition~\ref{bt:prop-five-projective-comparison}.
Taking all four-groups in \(S_5\) would yield twenty. Indeed
one outside \(A_5\) has two odd involutions, hence two distinct
commuting transpositions. These must be disjoint, and the
pair determines the subgroup. There are five choices of the
remaining letter and three pairings of the other four.

\subsection{Primitive columns and the faithful quotient action}
\begin{proposition}[Primitive columns and the faithful quotient action]
\label{bt:prop-primitive-action-kernel}
The matrix action on \(X_n\) has kernel \(\{I,-I\}\). Thus \(Q_n\) acts faithfully; the two point sets have \(|X_4|=6\) and \(|X_5|=12\).
\end{proposition}
\paragraph{Proof idea.}
Count primitive columns and their sign pairs. The two basis columns and their sum then determine the full action kernel.
\begin{proof}\label{bt:prop-primitive-action-kernel:proof}
For a matrix over either ring, direct multiplication gives
\[
 \begin{pmatrix}a&b\\c&d\end{pmatrix}
 \begin{pmatrix}d&-b\\-c&a\end{pmatrix}
 =(ad-bc)I.
\]
Consequently, a unit determinant gives an inverse by dividing the second matrix by the determinant. Conversely, the determinant of an invertible matrix is a unit, because expansion of the two-by-two determinant gives
\(\det(AB)=\det(A)\det(B)\).

The units of \(R_4\) are \(1,3\), and both are their own inverses. A primitive column over \(R_4\) has an odd coordinate: an odd coordinate is a unit, whereas all linear combinations of two even coordinates are even. Hence there are
\[
 4^2-2^2=12
\]
primitive columns. The nonzero elements of \(\F_5=R_5\) have inverses
\[
 1^{-1}=1,\quad2^{-1}=3,\quad3^{-1}=2,\quad4^{-1}=4.
\]
A column over this ring is primitive exactly when it is nonzero, giving \(5^2-1=24\) primitive columns. The equation \(v=-v\) forces both coordinates even over \(R_4\), and forces \(v=0\) over \(\F_5\). Thus the equivalence classes of primitive columns all have two elements, and
\[
 |X_4|=6,\qquad |X_5|=12.
\]

An invertible matrix preserves the ideal generated by the coordinates: each new coordinate is a linear combination of the old ones, and the inverse matrix proves the reverse inclusion. It also preserves the equivalence relation on columns. Therefore
\[
 H_n\longrightarrow\btqsym(X_n),\qquad M\colon\btqclass v\longmapsto\btqclass{Mv}
\]
is a homomorphism. Its kernel is exactly \(\{I,-I\}\). Indeed, a matrix in the kernel sends each of the two basis columns to its own sign, so it has the form
\[
 M=\operatorname{diag}(\epsilon_1,\epsilon_2),\qquad
 \epsilon_1,\epsilon_2\in\{1,-1\}.
\]
Applying it to the primitive column \((1,1)^{\mathsf T}\) gives
\(\epsilon_1=\epsilon_2\). Both scalar matrices do act trivially. This proves, without a group-order argument, that the induced action of \(Q_n\) is faithful.

The permutation groups used here have their usual concrete meaning as bijections of explicitly specified finite sets. The sign of a permutation can be defined by its action on the product
\(\prod_{i<j}(x_j-x_i)\): reordering the variables multiplies this product by a scalar in \(\{1,-1\}\). Reordering twice proves multiplicativity; interchanging two variables reverses the sign, as is seen by interchanging the corresponding two factors and the intervening factors. The alternating group consists of permutations of sign one. There are \(m!\) permutations of an \(m\)-element set, by choosing the successive images. Multiplication by a fixed transposition pairs the even and odd permutations. In particular,
\[
 |S_3|=6,\quad |S_4|=24,\quad |A_5|=60.
\]

For any homomorphism of finite groups, each nonempty fiber is a coset of the kernel, by the equivalence
\(f(g)=f(h)\Longleftrightarrow h^{-1}g\in\ker f\).
Multiplication by a coset representative is a bijection from the kernel to that fiber. The order and kernel arguments below use precisely this fact.
\end{proof}

\subsection{The complete group over \texorpdfstring{\(\mathbb Z/4\mathbb Z\)}{the integers modulo four}}
\begin{proposition}[The complete group over \(\mathbb Z/4\mathbb Z\)]
\label{bt:prop-four-sign-quotient}
The reduction section below gives
\[
 H_4\cong M_2(\mathbb F_2)\rtimes S_3,
 \qquad Q_4\cong\mathbb F_2^3\rtimes S_3
              \cong\operatorname{Sym}(E)\times\mathbb F_2,
\]
where \(E\) is the displayed four-element even-coordinate subspace.
The matrix representatives \(D_uP_\pi\) give the inverse on
\(Q_4\). In these direct-product coordinates,
\(\det M=(-1)^\epsilon\operatorname{sgn}(\sigma)\), and the
determinant-one subgroup is explicitly isomorphic to \(S_4\).
\end{proposition}
\paragraph{Proof idea.}
First split reduction modulo two. Then record the two-point fibers by three bits and identify their even-coordinate translations with permutations of a four-element set.
\begin{proof}\label{bt:prop-four-sign-quotient:proof}
\btqproofstep{A matrix section and the group before quotienting}

Every unit of \(R_4\) is a sign, so
\(H_4=\GL_2(R_4)\).
Reduction modulo two gives a homomorphism to \(\GL_2(\F_2)\). Label the nonzero columns over \(\F_2\) by
\[
 a=(1,0)^{\mathsf T},\qquad b=(0,1)^{\mathsf T},\qquad
 c=(1,1)^{\mathsf T}.
\]
An invertible matrix permutes these columns. This permutation determines the matrix through its values on the first two columns. There are three choices for a nonzero first column and two choices for a second column different from it; each such pair is a basis. Therefore this action identifies \(\GL_2(\F_2)\) with \(\btqsym\{a,b,c\}\).

In \(H_4\), set
\[
 R=\begin{pmatrix}0&-1\\1&-1\end{pmatrix},\qquad
 S=\begin{pmatrix}0&1\\1&0\end{pmatrix},\qquad
 r=(a\ b\ c),\qquad s=(a\ b).
\]
Direct multiplication gives
\[
 R^3=I,\quad S^2=I,\quad SRS=R^{-1}.
\]
Their reductions induce \(r\) and \(s\). The six matrices
\(R^iS^j\), with \(0\leq i<3\) and \(0\leq j<2\), are closed under multiplication by these relations, and have six distinct reductions. The six corresponding permutations are all of \(S_3\): the three powers of the three-cycle are distinct, and its coset by the transposition is disjoint from them. Define
\[
 P_{r^is^j}=R^iS^j.
\]
This is a homomorphic section, so \(P_\pi P_\rho=P_{\pi\rho}\).

The kernel of reduction consists exactly of
\[
 K(A)=I+2A,\qquad A\in M_2(\F_2),
\]
where entrywise representatives in \(R_4\) are used on the right. All these matrices are invertible because their determinant is odd. Entrywise uniqueness follows because an even residue modulo four has a unique expression as twice a residue modulo two. Multiplication and conjugation give
\[
 K(A)K(B)=K(A+B),\qquad
 P_\pi K(A)P_\pi^{-1}
 =K(\overline{P_\pi}A\overline{P_\pi}^{-1}).
\]
The bars here mean reduction modulo two. Define
\[
 \pi\cdot A=\overline{P_\pi}A\overline{P_\pi}^{-1},
 \qquad
 (A,\pi)(B,\rho)=(A+\pi\cdot B,\pi\rho).
\]
The map
\[
 M_2(\F_2)\rtimes S_3\longrightarrow H_4,
 \qquad (A,\pi)\longmapsto K(A)P_\pi
\]
is a homomorphism by the displayed multiplication identities. Its inverse sends \(M\) to the permutation \(\pi\) of its reduction and the unique matrix \(A\) satisfying
\[
 M P_\pi^{-1}=I+2A.
\]
The right-hand matrix reduces to the identity, so this prescription exists and is unique. Substituting either prescription into the other returns its input. This proves the asserted semidirect-product description and the order
\[
 |H_4|=16\cdot6=96,\qquad |Q_4|=48.
\]

\btqproofstep{Six columns and an explicit signed-permutation coordinate map}

Represent the six points of \(X_4\) by
\[
\begin{array}{c|cc}
 \text{reduction label}&\text{bit zero}&\text{bit one}\\ \hline
 a&(1,0)^{\mathsf T}&(1,2)^{\mathsf T}\\
 b&(0,1)^{\mathsf T}&(2,1)^{\mathsf T}\\
 c&(1,1)^{\mathsf T}&(1,3)^{\mathsf T}
\end{array}
\]
These are all the points. For the first and third rows, choose the sign making the first coordinate one. For the second row, choose the sign making the second coordinate one. This gives the two stated representatives in each reduction fiber. Thus this table defines a bijection
\(X_4\leftrightarrow\{a,b,c\}\times\F_2\).

For \(u=(u_a,u_b,u_c)\in\F_2^3\) and \(\pi\in S_3\), define
\[
 T_{u,\pi}(i,t)=(\pi(i),t+u_{\pi(i)}),
 \qquad
 (\pi\cdot v)_i=v_{\pi^{-1}(i)}.
\]
Direct substitution gives
\[
 T_{u,\pi}T_{v,\rho}=T_{u+\pi\cdot v,\pi\rho}.
\]
The parameters are unique: the first coordinate determines \(\pi\), and the images of the three points with bit zero determine \(u\). Every matrix acts in this form, because reduction gives \(\pi\) and a bijection between each pair of two-element fibers either preserves or changes the bit. Consequently the action defines a homomorphism
\[
 F_4\colon Q_4\longrightarrow\F_2^3\rtimes S_3,
 \qquad \btqclass M\longmapsto(u,\pi).
\]
It is well-defined on the scalar quotient, and its kernel is trivial by the faithful-action proof above.

The matrices \(R\) and \(S\) preserve the bit in the displayed table. For \(R\), the images in the first column of the table are successively
\[
 (1,0)^{\mathsf T}\mapsto(0,1)^{\mathsf T},\quad
 (0,1)^{\mathsf T}\mapsto(-1,-1)^{\mathsf T},\quad
 (1,1)^{\mathsf T}\mapsto(-1,0)^{\mathsf T};
\]
in the second column they are
\[
 (1,2)^{\mathsf T}\mapsto(2,3)^{\mathsf T},\quad
 (2,1)^{\mathsf T}\mapsto(3,1)^{\mathsf T},\quad
 (1,3)^{\mathsf T}\mapsto(1,2)^{\mathsf T}.
\]
Replacing by the permitted sign in each case gives the cyclic permutation of rows with unchanged bit. The matrix \(S\) interchanges the first two coordinates, which swaps the first two rows and preserves the third row and its bit. Hence
\[
 F_4(\btqclass{P_\pi})=(0,\pi).
\]

For
\(A=\begin{pmatrix}\alpha&\beta\\\gamma&\delta\end{pmatrix}\)
over \(\F_2\), multiplying the three bit-zero columns and normalizing their signs gives the bit changes
\[
 (\gamma,\beta,\alpha+\beta+\gamma+\delta).
\]
For example, the last column becomes
\((1+2(\alpha+\beta),1+2(\gamma+\delta))^{\mathsf T}\);
normalizing its first coordinate gives second coordinate
\(1+2(\alpha+\beta+\gamma+\delta)\).
Because each fiber has two points, its second point has the same bit change. Define
\[
 A_u=\begin{pmatrix}0&u_b\\u_a&u_a+u_b+u_c\end{pmatrix},
 \qquad D_u=I+2A_u.
\]
Then \(F_4(\btqclass{D_u})=(u,\btqid)\). This supplies an explicit inverse
\[
 G_4(u,\pi)=\btqclass{D_uP_\pi}.
\]
The first composite is \(F_4G_4(u,\pi)=(u,\pi)\). For the other composite, \(G_4F_4(\btqclass M)\) and \(\btqclass M\) have the same action on all six points, and the action kernel is trivial, so they are equal. This proves surjectivity and both inverse identities without relying on the order computation.

\btqproofstep{A concrete direct-product identification}

Let
\[
 V=\F_2^3,\qquad z=(1,1,1),\qquad
 E=\{x\in V:x_a+x_b+x_c=0\}.
\]
The set \(E\) is an additive group with four elements. For \(u\in V\), put
\[
 \epsilon=u_a+u_b+u_c,\qquad e=u+\epsilon z.
\]
Then \(e\in E\), and \(u=e+\epsilon z\) is a unique expression of this form: applying coordinate sum gives \(\epsilon\), and then gives \(e\). Coordinate permutations preserve \(E\), its coordinate sum, and \(z\). Define
\[
 B(u,\pi)=\bigl(\sigma_{e,\pi},\epsilon\bigr),
 \qquad \sigma_{e,\pi}(x)=e+\pi x\quad(x\in E).
\]
For the product of \((u,\pi)\) and \((v,\rho)\), the new parity is the sum of the two parities and the new element of \(E\) is \(e+\pi f\), where \(f\) is the element associated to \(v\). Composition of the two affine permutations gives exactly
\(x\mapsto e+\pi f+\pi\rho x\).
Thus \(B\) is a homomorphism to \(\btqsym(E)\times\F_2\).

Here is its inverse for an arbitrary \((\sigma,\epsilon)\in\btqsym(E)\times\F_2\). Set
\[
 e=\sigma(0),\qquad L(x)=\sigma(x)+e.
\]
The map \(L\) fixes zero and permutes the three nonzero elements. Such a permutation is additive: equal nonzero arguments have sum zero; distinct nonzero arguments have as their sum the third nonzero element; arguments including zero are immediate. These cases exhaust all pairs. If \(b_a,b_b,b_c\) are the coordinate basis columns of \(V\), the nonzero elements of \(E\) are exactly
\[
 z+b_a,\quad z+b_b,\quad z+b_c.
\]
Define the unique \(\pi\in S_3\) by
\[
 L(z+b_i)=z+b_{\pi(i)}.
\]
The coordinate permutation \(\pi\) and \(L\) agree on all four elements of \(E\), so they are equal there. Set \(u=e+\epsilon z\). Then \(B(u,\pi)=(\sigma,\epsilon)\). Conversely, beginning with \((u,\pi)\), this procedure recovers its \(e\), its \(\epsilon\), and the action of its \(\pi\) on the three displayed nonzero elements, hence recovers \((u,\pi)\). Both composites are identities.

Combining this map with the preceding section proves the concrete isomorphism
\[
 Q_4\xrightarrow{\ F_4\ }V\rtimes S_3
 \xrightarrow{\ B\ }\btqsym(E)\times\F_2
 \cong S_4\times C_2.
\]
For the numbered four-point model, choose
\[
 \lambda_4(1)=0,\quad \lambda_4(2)=z+b_a,\quad
 \lambda_4(3)=z+b_b,\quad \lambda_4(4)=z+b_c.
\]
These are exactly the four distinct elements of \(E\). The inverse
reads the four displayed images and returns respectively
\(1,2,3,4\). Thus the exact map to the numbered symmetric group is
\(\sigma\mapsto\lambda_4^{-1}\sigma\lambda_4\), with inverse
\(\pi\mapsto\lambda_4\pi\lambda_4^{-1}\). Its multiplication,
well-definedness, surjectivity and both composites follow from the
proved conjugation identities above. The last product identification
also uses \(\epsilon\mapsto(-1)^\epsilon\) for its sign factor,
whose inverse reads the unique sign exponent. In numbered coordinates,
the complete forward map is therefore
\(\btqclass M\mapsto(\mathcal C_{\lambda_4}(\sigma),(-1)^\epsilon)\),
where \((\sigma,\epsilon)=BF_4(\btqclass M)\); its inverse first
applies \(\mathcal C_{\lambda_4}^{-1}\) and reads \(\epsilon\),
then uses the full inverse algorithm already proved. The inverse matrix representative is \(D_uP_\pi\) using the inverse algorithm just proved.

For completeness, determinants in these coordinates are
\[
 \det D_u=(-1)^{u_a+u_b+u_c},\qquad
 \det P_\pi=\sgn(\pi),\qquad
 \det M=(-1)^\epsilon\sgn(\sigma).
\]
The first identity follows by expanding \(\det(I+2A_u)\) modulo four; the second follows from the displayed determinants of \(R\) and \(S\). A nonzero translation of \(E\) interchanges two disjoint pairs, and therefore has sign one. The coordinate permutation on \(E\) fixes zero and acts by \(\pi\) on the other three points. This proves the third identity. In particular, the determinant-one subgroup of \(Q_4\) maps to
\[
 \{(\sigma,\epsilon):\sgn(\sigma)=(-1)^\epsilon\},
\]
and projection onto \(\sigma\) is an isomorphism from this subgroup to \(S_4\), with inverse adjoining the uniquely prescribed parity.
\end{proof}

\subsection{Five centralizers give the alternating group}
\begin{proposition}[Five centralizers give the alternating group]
\label{bt:prop-five-determinant-one}
For \(G=\operatorname{SL}_2(\mathbb F_5)\), the five explicit
subgroups \(V_i\) below define a surjective homomorphism
\(\phi:G\to A_5\) with kernel \(\{I,-I\}\).
For each \(\sigma\in A_5\), the fixed-word matrix \(T_\sigma\)
gives the inverse \(\sigma\mapsto[T_\sigma]\) on the quotient.
In particular \(|G|=120\) and \(G/\{I,-I\}\cong A_5\).
\end{proposition}
\paragraph{Proof idea.}
List the fifteen involutions and their five four-element centralizers. Conjugation permutes the centralizers; two generating permutations and a fixed-word decomposition give the full image and its inverse.
\begin{proof}\label{bt:prop-five-determinant-one:proof}
\btqproofstep{Counting and generating the determinant-one group}

Write
\[
 G=\SL_2(\F_5),\qquad P=G/\{I,-I\},\qquad
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 W=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
There are twenty-four choices for a nonzero first column \(v\). For each, there are exactly five choices of a second column with determinant one. To see this explicitly, for \(v=(a,c)^{\mathsf T}\) choose
\[
 w_0=\begin{cases}(0,a^{-1})^{\mathsf T}&a\ne0,\\
 (-c^{-1},0)^{\mathsf T}&a=0.
 \end{cases}
\]
Every column \(w_0+t v\), with \(t\in\F_5\), works. Conversely, \(\det(v,w-w_0)=0\) forces \(w-w_0\) to be a scalar multiple of \(v\): solve its first coordinate when \(a\ne0\), or its second coordinate when \(a=0\). Thus
\[
 |G|=24\cdot5=120,\qquad |P|=60.
\]

The two displayed matrices generate \(G\). For a field element \(t\), write
\[
 U(t)=\begin{pmatrix}1&t\\0&1\end{pmatrix}=U^t,
 \qquad L(t)=\begin{pmatrix}1&0\\t&1\end{pmatrix}
            =WU(-t)W^{-1}.
\]
The exponent in \(U^t\) means the representative of \(t\) in \(\{0,1,2,3,4\}\); the equality follows by induction from addition of the upper-right entries. For \(a\ne0\), direct multiplication gives
\[
 D(a)=\begin{pmatrix}a&0\\0&a^{-1}\end{pmatrix}
      =U(a)L(-a^{-1})U(a)W.
\]
Every determinant-one matrix with upper-left entry \(a\ne0\) factors as
\[
 \begin{pmatrix}a&b\\c&d\end{pmatrix}
   =L(c/a)D(a)U(b/a),
\]
because its determinant equation says \(d=(1+bc)/a\). In the remaining case \(a=0\), the first column has \(c\ne0\), and \(W^{-1}M\) has upper-left entry \(c\); factoring that matrix and then multiplying by \(W\) handles the remaining case. This proves generation and gives an explicit factorization procedure.

\btqproofstep{Five explicitly listed subgroups}

Put
\[
 D=\begin{pmatrix}2&0\\0&3\end{pmatrix},\qquad
 B=WD=\begin{pmatrix}0&2\\2&0\end{pmatrix}.
\]
Their squares, and the square of \(W\), are \(-I\); also \(DW=-WD\). Thus the four classes
\[
 V_0=\{\btqclass I,\btqclass D,\btqclass W,\btqclass B\}\subset P
\]
form a subgroup, and its three nonidentity elements all have order two. For \(i\in\F_5\), set
\[
 V_i=\btqclass{U^i}V_0\btqclass{U^{-i}},
\]
and denote the three nonidentity representatives by
\begin{align*}
 D_i&=U^iDU^{-i}=\begin{pmatrix}2&i\\0&3\end{pmatrix},\\
 W_i&=U^iWU^{-i}=\begin{pmatrix}i&4-i^2\\1&-i\end{pmatrix},\\
 B_i&=U^iBU^{-i}=\begin{pmatrix}2i&2-2i^2\\2&-2i\end{pmatrix}.
\end{align*}

These fifteen classes are exactly the elements of order two in \(P\). Here is a direct verification. Expansion for a two-by-two determinant-one matrix gives
\[
 M^2-(\btqtr M)M+I=0.
\]
A nonidentity class of order two has \(M^2=I\) or \(M^2=-I\). In the first case the displayed identity gives \((\btqtr M)M=2I\). Its trace cannot vanish, so \(M\) is scalar; its determinant one then makes it \(I\) or \(-I\), contrary to the class being nonidentity. The second case gives \(\btqtr M=0\) by invertibility. Conversely, a trace-zero determinant-one matrix squares to \(-I\) and has a nonidentity class, since the two scalar matrices have nonzero trace.

A trace-zero determinant-one matrix has form
\[
 \begin{pmatrix}a&b\\c&-a\end{pmatrix},\qquad a^2+bc=4.
\]
For \(c=0\), choose the sign to make \(a=2\); its five possibilities are exactly \(D_i\). For \(c\ne0\), choose the unique sign making \(c=1\) or \(c=2\). With \(c=1\), the equation forces \(b=4-a^2\), giving exactly \(W_i\) with \(i=a\). With \(c=2\), set \(a=2i\); the equation forces \(b=2-2i^2\), giving exactly \(B_i\). The normalized lower-left coordinates separate these three lists, and the indicated upper-left or upper-right coordinates separate entries within each list. Therefore the fifteen classes are distinct, and the five triples partition all nonidentity involutions.

The centralizer of \(\btqclass D\) in \(P\) is exactly \(V_0\). A representative \(M\) commutes with the class of \(D\) precisely when
\(MD=DM\) or \(MD=-DM\).
Writing out entries, the first equation forces both off-diagonal entries to vanish. Its determinant-one solutions are the four diagonal matrices, giving the two classes \(\btqclass I,\btqclass D\). The second equation forces both diagonal entries to vanish. Its equation for the other entries is \(bc=4\), giving four matrices and the two classes \(\btqclass W,\btqclass B\). This is the claimed centralizer.

Every trace-zero determinant-one matrix is conjugate to \(D\) within \(G\). Indeed, its characteristic polynomial is
\[
 T^2+1=(T-2)(T-3).
\]
Both matrices \(M-2I\) and \(M-3I\) have determinant zero and have nonzero kernels. A singular two-by-two matrix has a nonzero kernel by solving either nonzero row equation; a zero matrix has every vector in its kernel. Choose nonzero vectors in these two kernels. They are independent, because a vector in both kernels would satisfy \(2v=3v\), hence vanish. The matrix with these two eigenvectors as columns is invertible. Scale its second column by the inverse of its determinant to obtain a matrix \(A\in G\) with
\(M=ADA^{-1}\).
It follows by conjugation that every nonidentity involution of \(P\) has centralizer of order four. Since each \(V_i\) is abelian of order four, it is the centralizer of each of its three nonidentity elements.

Conjugation therefore permutes the five subgroups \(V_i\). More explicitly, for a nonidentity element \(t\in V_i\), the conjugated element belongs to a unique \(V_j\), and
\[
 gV_ig^{-1}=gC_P(t)g^{-1}=C_P(gtg^{-1})=V_j.
\]
Define the homomorphism
\[
 \phi\colon G\longrightarrow\btqsym(\F_5),\qquad
 \phi(M)(i)=j\quad\Longleftrightarrow\quad
 \btqclass M V_i\btqclass{M^{-1}}=V_j.
\]
The preceding argument proves its definition is valid and unique. Composition of conjugations proves it is a homomorphism, and both scalar matrices belong to its kernel.

\btqproofstep{Its image, its kernel, and a constructive inverse}

The two generating matrices act as
\[
 \phi(U)=c=(0\ 1\ 2\ 3\ 4),\qquad
 \phi(W)=d=(1\ 2)(3\ 4).
\]
The first formula follows from the definition of \(V_i\) and \(U^5=I\). For the second, direct multiplication gives
\[
 WD_iW^{-1}=\begin{pmatrix}3&0\\-i&2\end{pmatrix},
\]
and the following identities identify its classes without any enumeration procedure:
\[
\begin{array}{c|ccccc}
 i&0&1&2&3&4\\ \hline
 WD_iW^{-1}&-D_0&-W_2&-B_1&B_4&W_3\\
 \phi(W)(i)&0&2&1&4&3
\end{array}
\]
Because \(U,W\) generate \(G\), and these two permutations are even, the image lies in \(A_5\), acting on \(\F_5\).

Here is a constructive proof that the image contains every even permutation. Compute
\[
 t=cd=(0\ 1\ 3),\qquad
 p=ctc^{-1}=(1\ 2\ 4),\qquad
 q=c^3tc^{-3}=(3\ 4\ 1).
\]
Define four words
\[
 r_1=p^2,\qquad r_2=\btqid,\qquad
 r_3=q^2p,\qquad r_4=p.
\]
Each fixes zero, is even, and sends two to its subscript. Given any \(\sigma\in A_5\), carry out the following determinate operations:
\[
 i=\sigma(0),\qquad h=c^{-i}\sigma,
 \qquad j=h(2).
\]
Then \(h\) fixes zero, so \(j\in\{1,2,3,4\}\). The permutation \(r_j^{-1}h\) fixes both zero and two and is even. On the remaining three elements, the even permutations are exactly the identity and the two orientations of the three-cycle \(q\). This can be checked directly from the six permutations of those three elements: three are transpositions and the other three have the stated form. Hence there is a unique \(k\in\{0,1,2\}\) such that
\[
 r_j^{-1}h=q^k.
\]
Thus the input has the exact expression
\[
 \sigma=c^i r_j q^k.
\]
All of these factors lie in the image of \(\phi\), proving surjectivity onto \(A_5\). There are sixty elements in that image and one hundred twenty in \(G\), so each fiber has two elements. Since the kernel already contains the two distinct scalar matrices, it is precisely
\[
 \ker\phi=\{I,-I\}.
\]
This proves an isomorphism
\[
 \bar\phi\colon P\longrightarrow A_5.
\]

For a completely explicit inverse, use the preceding decomposition of \(\sigma\) and the fixed matrices
\[
 P_*=U^2WU^{-1}=\begin{pmatrix}2&2\\1&4\end{pmatrix},\qquad
 Q_*=U^4WU^{-3}=\begin{pmatrix}4&2\\1&2\end{pmatrix},
\]
whose images are \(p,q\), and set
\[
 R_1=P_*^2,\quad R_2=I,\quad R_3=Q_*^2P_*,\quad R_4=P_*,
 \qquad T_\sigma=U^iR_jQ_*^k.
\]
All entries are taken in \(\F_5\). These definitions use only the unique operations just specified. The inverse is
\[
 \psi\colon A_5\longrightarrow P,\qquad
 \psi(\sigma)=\btqclass{T_\sigma}.
\]
Its first composite is
\(\bar\phi\psi(\sigma)=c^ir_jq^k=\sigma\).
For any \(\btqclass M\in P\), the matrices \(M\) and \(T_{\phi(M)}\) have the same image under \(\phi\); their quotient is in its established kernel. Consequently
\(\psi\bar\phi(\btqclass M)=\btqclass M\).
These two identities also prove that \(\psi\) is a homomorphism, since it is the two-sided inverse of a homomorphism.
\end{proof}

\subsection{The full determinant-sign group over the field}
\begin{proposition}[The full determinant-sign group over the field]
\label{bt:prop-five-sign-quotient}
The scalar \(2I\) gives inverse isomorphisms
\[
 H_5\cong(G\times\mathbb Z/4\mathbb Z)/\langle(-I,2)\rangle,
 \qquad Q_5\cong A_5\times\mathbb F_2.
\]
The latter sends \([M]\) to
\((\phi(2^{-\delta(M)}M),\delta(M))\), where
\(\det M=(-1)^{\delta(M)}\); its inverse is
\((\sigma,\delta)\mapsto[2^\delta T_\sigma]\).
The displayed cocycle also gives complete coordinates for \(H_5\).
\end{proposition}
\paragraph{Proof idea.}
Use the scalar factor to separate the determinant bit, and track the scalar sign created by adding two bits. The fixed-word representatives then specify the full multiplication before quotienting.
\begin{proof}\label{bt:prop-five-sign-quotient:proof}
The scalar matrix \(C=2I\) has order four and satisfies \(C^2=-I\), while \(\det C=4=-1\). For \(M\in H_5\), define the unique bit \(\delta(M)\) by
\[
 \det M=(-1)^{\delta(M)},\qquad\delta(M)\in\{0,1\},
\]
and put
\[
 A(M)=2^{-\delta(M)}M\in G.
\]
Thus every element of \(H_5\) is a scalar power of an element of \(G\), and
\(|H_5|=240\), \(|Q_5|=120\).
In detail, multiplication by \(2I\) bijects the determinant-one fiber with the determinant-minus-one fiber, each of size one hundred twenty.

The map
\[
 G\times\Z/4\Z\longrightarrow H_5,
 \qquad(A,k)\longmapsto2^kA
\]
is a homomorphism because the scalar factor commutes with every matrix. It is onto by the displayed formula for \(A(M)\). An element is in its kernel exactly when
\(A=2^{-k}I\) and \(\det A=1\). The determinant equation forces \(k\) even; the kernel is therefore
\[
 \{(I,0),(-I,2)\}=\langle(-I,2)\rangle.
\]
An inverse on the quotient is
\[
 M\longmapsto\btqclass{(2^{-\delta(M)}M,\delta(M))}.
\]
The forward composite returns \(M\). To check the reverse composite explicitly, write \(k=\delta+2s\) modulo four. Then
\(2^{-\delta}2^kA=(-1)^sA\), and
\(((-1)^sA,\delta)\) differs from \((A,k)\) by the kernel element \(((-I)^s,2s)\). This proves the other composite is the identity of the quotient.

Now define
\[
 F_5\colon Q_5\longrightarrow A_5\times\F_2,
 \qquad
 F_5(\btqclass M)=\bigl(\phi(A(M)),\delta(M)\bigr).
\]
Replacing \(M\) by \(-M\) leaves its determinant bit unchanged and changes \(A(M)\) by \(-I\), which lies in \(\ker\phi\). This proves well-definedness. For matrices \(M,N\), let their bits be \(\delta,\eta\), and write
\(\delta+\eta=\zeta+2s\), where \(\zeta\in\{0,1\}\). Then
\[
 A(MN)=2^{-\zeta}MN=(-1)^s A(M)A(N).
\]
Taking \(\phi\) removes this sign, and the determinant bit of the product is \(\zeta\). This proves that \(F_5\) is a homomorphism.

Its explicit inverse is
\[
 G_5\colon A_5\times\F_2\longrightarrow Q_5,
 \qquad G_5(\sigma,\delta)=\btqclass{2^\delta T_\sigma}.
\]
The determinant of this matrix is \((-1)^\delta\), so the formula is defined on the stated codomain. Changing a representative of \(\psi(\sigma)\) changes only the irrelevant overall sign. The formula gives
\[
 F_5G_5(\sigma,\delta)=(\sigma,\delta).
\]
Conversely, \(A(M)\) and \(T_{\phi(A(M))}\) differ by a sign by the proved kernel statement, so
\[
 G_5F_5(\btqclass M)=\btqclass M.
\]
This establishes the claimed isomorphism, its kernel, its surjectivity, and both composites. The homomorphism from \(H_5\) to this direct product obtained before quotienting has exactly the kernel \(\{I,-I\}\), as follows either from the two-sided inverse or directly from its two components. The determinant-one subgroup of \(Q_5\) maps to \(A_5\times\{0\}\).

\btqproofstep{A fully explicit coordinate law for the group before quotienting}

The following supplies finite coordinates for \(H_5\) using only permutations and the fixed matrices already given. For \(\sigma,\tau\in A_5\), define \(\omega(\sigma,\tau)\in\F_2\) by
\[
 T_\sigma T_\tau=(-I)^{\omega(\sigma,\tau)}T_{\sigma\tau}.
\]
Existence and uniqueness follow from the kernel of \(\phi\). This is an explicit prescription: form the three fixed-word matrices in the equation, take the first nonzero entry of \(T_{\sigma\tau}\) in row order, and divide the corresponding entry of \(T_\sigma T_\tau\) by it. The result is \(1\) or \(-1\), giving respectively zero or one. Associating a product of three matrices in its two possible ways proves
\[
 \omega(\sigma,\tau)+\omega(\sigma\tau,\nu)
 =\omega(\tau,\nu)+\omega(\sigma,\tau\nu)
 \quad\text{in }\F_2.
\]
The identity permutation has \(T_{\btqid}=I\), by its decomposition, so the cocycle vanishes when either argument is the identity. Define the law
\[
 (\sigma,k)(\tau,l)
   =(\sigma\tau,k+l+2\omega(\sigma,\tau))
   \quad\text{on }A_5\times\Z/4\Z.
\]
The bijection to \(H_5\) is
\[
 (\sigma,k)\longmapsto2^kT_\sigma.
\]
It respects multiplication by definition of \(\omega\). To invert it, first calculate
\(\sigma=\phi(A(M))\). The matrix \(MT_\sigma^{-1}\) is a nonzero scalar matrix: indeed \(A(M)\) differs by a sign from \(T_\sigma\). Read that scalar and use the table
\[
 1=2^0,\qquad 2=2^1,\qquad4=2^2,\qquad3=2^3
\]
to recover the unique \(k\in\Z/4\Z\). Each composite returns its input. This bijection and the multiplication identity also prove associativity and inverses for the stated coordinate law directly from those in \(H_5\). Restricting to even values of \(k\) gives the corresponding complete coordinates for \(G\).
\end{proof}

\subsection{The column actions and their complete stabilizers}
\begin{proposition}[The column actions and their complete stabilizers]
\label{bt:prop-finite-column-actions}
The determinant-one group acts transitively on \(X_n\).
The stabilizer of \([e_1]\) has unique representatives
\(B(b,d)=\left(\begin{smallmatrix}1&b\\0&d\end{smallmatrix}\right)\),
and \(B(b,d)\mapsto(x\mapsto db+dx)\) identifies it with
\((R_n,+)\rtimes\{\pm1\}\). Its order is \(2n\).
The tables below give the full actions in the quotient coordinates.
Over \(\mathbb F_5\), forgetting the bit has kernel
\(\langle[2I]\rangle\) and faithful image the constructed \(A_5\).
\end{proposition}
\paragraph{Proof idea.}
Complete a primitive column to a determinant-one basis. Normalize the first column of a stabilizing class, then normalize each field column by its projective line and scalar-sign bit.
\begin{proof}\label{bt:prop-finite-column-actions:proof}
\btqproofstep{Transitivity and the stabilizers in both rings}

For either allowed ring and every primitive column \(v=(a,c)^{\mathsf T}\), one of its coordinates is a unit. Choose a second column by
\[
 w=\begin{cases}(0,a^{-1})^{\mathsf T}&a\text{ a unit},\\
 (-c^{-1},0)^{\mathsf T}&a\text{ not a unit}.
 \end{cases}
\]
The resulting two-column matrix has determinant one and sends the first basis column to \(v\). This proves transitivity of the determinant-one subgroup, and hence of \(H_n\) and \(Q_n\), on \(X_n\).

A class in \(Q_n\) fixing the class of the first basis column has a unique matrix representative with that column exactly \((1,0)^{\mathsf T}\). It has the form
\[
 B(b,d)=\begin{pmatrix}1&b\\0&d\end{pmatrix},
 \qquad b\in R_n,\quad d\in\{1,-1\}.
\]
Uniqueness holds because the other allowed sign has first column \((-1,0)^{\mathsf T}\), which is different in both rings. Multiplication is
\[
 B(b,d)B(c,e)=B(c+be,de).
\]
Its explicit identification with the affine permutations
\(x\mapsto u+dx\) of the additive ring is
\[
 B(b,d)\longmapsto(u=db,d),\qquad
 (u,d)\longmapsto B(du,d).
\]
The affine multiplication law is
\((u,d)(v,e)=(u+dv,de)\); substituting into the matrix product verifies the homomorphism, and \(d^2=1\) verifies both inverse composites. Distinct affine formulas are distinct functions: their value at zero determines \(u\), and their value at one then determines \(d\). Thus the stabilizer is the semidirect product of the additive cyclic group of order \(n\) by the sign acting through inversion. Its order is \(2n\). In the two cases the orbit and stabilizer sizes are therefore
\[
 (|X_4|,|\operatorname{Stab}_{Q_4}(\btqclass{e_1})|)=(6,8),
 \qquad
 (|X_5|,|\operatorname{Stab}_{Q_5}(\btqclass{e_1})|)=(12,10).
\]
The determinant-one stabilizer consists of the upper-unitriangular matrices and is the additive cyclic group of order \(n\). All of these assertions follow from the concrete matrices; no orbit-size argument is required to establish transitivity.

\btqproofstep{The six-point action over the ring with four elements}

The table and map \(F_4\) above give the complete action:
\[
 (u,\pi)(i,t)=(\pi(i),t+u_{\pi(i)}).
\]
This is all of the group of permutations preserving the three two-element reduction fibers, because every such permutation has a unique pair \((u,\pi)\), and the explicit matrix \(D_uP_\pi\) realizes it. Under the isomorphism to \(\btqsym(E)\times\F_2\), the input \((\sigma,\epsilon)\) first determines
\[
 e=\sigma(0),\quad L(x)=\sigma(x)+e,\quad
 L(z+b_i)=z+b_{\pi(i)},\quad u=e+\epsilon z,
\]
and then acts by the displayed formula. This also specifies the action directly in the direct-product coordinates.

The central direct-product factor acts by changing all three bits. Its matrix representative is
\[
 D_z=\begin{pmatrix}1&2\\2&3\end{pmatrix}.
\]
It has no fixed point on the six-point set, since it changes each bit. The coordinate derivation proves its centrality in \(Q_4\).

\btqproofstep{The twelve-point action over the field}

For explicit coordinates, take the six line labels
\[
 \mathcal L=\F_5\cup\{\infty\},\qquad
 r_\infty=(1,0)^{\mathsf T},\qquad
 r_t=(t,1)^{\mathsf T}\quad(t\in\F_5).
\]
Every nonzero column is uniquely \(\alpha r_\ell\), with \(\alpha\in\F_5^*\) and \(\ell\in\mathcal L\), by dividing by its second coordinate when that coordinate is nonzero and using its first coordinate otherwise. The four nonzero scalars are uniquely \(\pm2^\epsilon\), with \(\epsilon\in\F_2\), so
\[
 \mathcal L\times\F_2\longrightarrow X_5,
 \qquad (\ell,\epsilon)\longmapsto\btqclass{2^\epsilon r_\ell}
\]
is a bijection. The inverse uses the just stated normalization and scalar table. Define the homomorphism
\[
 \chi\colon\F_5^*\longrightarrow\F_2,
 \qquad \chi(1)=\chi(4)=0,\quad\chi(2)=\chi(3)=1.
\]
It is a homomorphism because the successive powers of two are the four scalars in the preceding table; parity of the exponent adds under multiplication.

For \(M=\begin{pmatrix}a&b\\c&d\end{pmatrix}\in H_5\), define \(\ell'\) and \(\beta\) by the complete table
\[
\begin{array}{c|c|c}
 \text{input and case}&\ell'&\beta\\ \hline
 \ell=t\in\F_5,\ ct+d\ne0&(at+b)/(ct+d)&ct+d\\
 \ell=t\in\F_5,\ ct+d=0&\infty&at+b\\
 \ell=\infty,\ c\ne0&a/c&c\\
 \ell=\infty,\ c=0&\infty&a
\end{array}
\]
In every row \(\beta\ne0\), because the image of the nonzero representative column cannot be zero under an invertible matrix. Multiplication gives exactly
\(Mr_\ell=\beta r_{\ell'}\), hence the action is
\[
 (\ell,\epsilon)\longmapsto
       (\ell',\epsilon+\chi(\beta)).
\]
Replacing \(M\) by \(-M\) changes \(\beta\) by \(-1\), whose character is zero, so this formula also checks well-definedness on \(Q_5\) directly. The inverse action is the same formula applied to the explicit matrix inverse. Composing the two returns the original column because \(M^{-1}M=I\).

The three generating classes \(\btqclass U,\btqclass W,\btqclass{2I}\) act as follows:
\[
\begin{array}{c|c}
 \text{matrix}&\text{action in the displayed coordinates}\\ \hline
 U&(t,\epsilon)\mapsto(t+1,\epsilon),\quad
      (\infty,\epsilon)\mapsto(\infty,\epsilon)\\
 W&(t,\epsilon)\mapsto(-t^{-1},\epsilon+\chi(t))\ (t\ne0),\\
  &(0,\epsilon)\mapsto(\infty,\epsilon),\quad
      (\infty,\epsilon)\mapsto(0,\epsilon)\\
 2I&(\ell,\epsilon)\mapsto(\ell,\epsilon+1)
\end{array}
\]
They generate because \(U,W\) generate \(G\) and every element of \(H_5\) is \(2^\delta\) times an element of \(G\). In the direct-product coordinates from \(F_5\), they correspond respectively to
\[
 (c,0),\qquad(d,0),\qquad(\btqid,1).
\]
More generally, the action of \((\sigma,\delta)\) is obtained by inserting the explicit representative \(2^\delta T_\sigma\) into the four-case table. Thus the action in the asserted group structure is fully specified, with no choice of uncomputed lift.

Forgetting the bit gives the natural action on the six one-dimensional subspaces. Its kernel in \(H_5\) is exactly the nonzero scalar matrices: fixing the lines of the two basis vectors makes the matrix diagonal, and fixing the line of their sum makes its two diagonal entries equal. Conversely scalars fix every line. All four nonzero scalars belong to \(H_5\), since their determinants are \(1\) or \(-1\). The kernel in \(Q_5\) is therefore the two-element group generated by \(\btqclass{2I}\). Its action on \(X_5\) changes every bit and has no fixed points. The resulting faithful group on the six lines is the \(A_5\) factor already explicitly constructed.
\end{proof}

\subsection{The centers of the matrix groups and their quotients}
\begin{proposition}[The centers of the matrix groups and their quotients]
\label{bt:prop-finite-sign-centers}
The centers are
\[
\begin{aligned}
 Z(H_4)&=\{I,-I\},& Z(H_5)&=\langle2I\rangle,\\
 Z(Q_4)&=\langle[D_z]\rangle\cong C_2,&
 Z(Q_5)&=\langle[2I]\rangle\cong C_2.
\end{aligned}
\]
\end{proposition}
\paragraph{Proof idea.}
Commutation with two elementary matrices forces a scalar. The proved direct products then reduce the quotient centers to the displayed permutation-center calculations.
\begin{proof}\label{bt:prop-finite-sign-centers:proof}
The centers of the groups before quotienting can be read directly from matrices. Commuting with
\(\begin{pmatrix}1&1\\0&1\end{pmatrix}\)
forces the lower-left entry to vanish and the diagonal entries to agree. Commuting also with
\(\begin{pmatrix}1&0\\1&1\end{pmatrix}\)
forces the upper-right entry to vanish. These two determinant-one matrices belong to both groups. Hence every central matrix is scalar, and all allowed invertible scalar matrices are central. Consequently
\[
 Z(H_4)=\{I,-I\},\qquad
 Z(H_5)=\{I,2I,3I,4I\}=\langle2I\rangle.
\]
The center of \(S_4\) is trivial: a permutation commuting with every transposition preserves each pair of points, and the intersection of two distinct pairs containing a specified point forces that point fixed. The center of the displayed \(A_5\) is also trivial. A permutation commuting with the five-cycle \(c\) is determined by its value at zero and is a power \(c^i\); commuting also with \(d\), which has zero as its unique fixed point, forces \(c^i(0)=0\), hence \(i=0\). It follows from the proved direct products that
\[
 Z(Q_4)=\langle\btqclass{D_z}\rangle\cong C_2,\qquad
 Z(Q_5)=\langle\btqclass{2I}\rangle\cong C_2.
\]
\end{proof}

\subsection{The full octahedral action}
\begin{proposition}[The full octahedral action]
\label{bt:prop-octahedral-column-realization}
The map \(f_4(i,t)=(-1)^t e_i\) identifies \(X_4\) with
\(\mathcal O=\{\pm e_a,\pm e_b,\pm e_c\}\), and
\[
 (u,\pi)\longmapsto L_{u,\pi},\qquad
 L_{u,\pi}e_i=(-1)^{u_{\pi(i)}}e_{\pi(i)},
\]
is an isomorphism from \(Q_4\) onto the full orthogonal symmetry
group of the regular octahedron \(\operatorname{conv}(\mathcal O)\).
The inverse reads the image axes and signs. The class \([D_z]\)
is the antipodal map.
\end{proposition}
\paragraph{Proof idea.}
Encode vertices by signed coordinate axes. Every orthogonal symmetry determines the axes and signs, while the absolute-value description of the convex hull exhibits all faces.
\begin{proof}\label{bt:prop-octahedral-column-realization:proof}
The six classes over \(R_4\) have the coordinates \((i,t)\), with
\(i\in\{a,b,c\}\), \(t\in\mathbb F_2\), given by
\[
\begin{array}{c|cc}
 &t=0&t=1\\ \hline
a&[(1,0)]&[(1,2)]\\
b&[(0,1)]&[(2,1)]\\
c&[(1,1)]&[(1,3)].
\end{array}
\]
The table is bijective: in the first and third rows the unique sign
making the first coordinate \(1\) gives the stated representative;
in the second row use the second coordinate. An odd coordinate is a
unit, so these rows cover all primitive classes.

Write \(e_a,e_b,e_c\) for the coordinate basis of \(\mathbb R^3\).
The map
\[
 f_4:X_4\longrightarrow\mathcal O=\{\pm e_a,\pm e_b,\pm e_c\},
 \qquad f_4(i,t)=(-1)^t e_i
\]
is bijective. Its inverse reads the unique nonzero coordinate and its
sign, so both composites fix every displayed element.
In the proved coordinates \(Q_4\cong\mathbb F_2^3\rtimes S_3\), the
action is
\[
 (u,\pi)(i,t)=(\pi(i),t+u_{\pi(i)}).
\]
Define its real linear realization by
\[
 L_{u,\pi}e_i=(-1)^{u_{\pi(i)}}e_{\pi(i)}.
\]
Its columns form an orthonormal basis. The exact composition is
\[
 L_{u,\pi}L_{v,\rho}e_i
 =(-1)^{v_{\rho(i)}+u_{\pi\rho(i)}}e_{\pi\rho(i)},
\]
which agrees with \((u+\pi v,\pi\rho)\), since
\((\pi v)_{\pi\rho(i)}=v_{\rho(i)}\). Its values on all six vertices
are exactly \(f_4((u,\pi)(i,t))\), and direct composition on each basis
vector gives the same product law as the finite action. Conversely,
every orthogonal map preserving \(\mathcal O\) sends the three basis
vectors to three pairwise orthogonal vertices. Their axes are distinct;
reading those axes and signs gives the unique pair \((u,\pi)\).
These recipes are inverse homomorphisms.

The convex hull of \(\mathcal O\) is exactly
\[
 \{x\in\mathbb R^3:|x_a|+|x_b|+|x_c|\leq1\}.
\]
One inclusion follows by the triangle inequality applied to convex
combinations. For the other, use the coefficients \(|x_i|\) on the
vertices \(\operatorname{sgn}(x_i)e_i\) when \(x_i\ne0\), and put the
remaining coefficient on
\(0=(e_a+(-e_a))/2\). This is an explicit convex combination.
Each of the eight sign choices \(\epsilon_i\in\{1,-1\}\) gives the
triangular face in the plane \(\sum_i\epsilon_i x_i=1\), with vertices
\(\epsilon_a e_a,\epsilon_b e_b,\epsilon_c e_c\). The displayed
absolute-value formula gives the entire boundary through these faces.
Their edge lengths are all \(\sqrt2\); their signed coordinate
permutations are transitive on vertex-edge-face flags. This is the
regular octahedron with its full orthogonal symmetry group.
The central matrix class represented by
\[
 D_z=\begin{pmatrix}1&2\\2&3\end{pmatrix}
\]
changes all three bits, hence corresponds exactly to \(-I_3\).
\end{proof}

\subsection{The full icosahedral action and its rotations}
\begin{proposition}[The full icosahedral action and its rotations]
\label{bt:prop-icosahedral-column-realization}
The twelve vertices \(n,-n,u_t,-u_t\) defined below form a
regular convex icosahedron. The primitive-column bijection \(f_5\)
and orthogonal extension \([M]\mapsto L_M\) identify \(Q_5\)
with its full orthogonal symmetry group. The inverse recovers the
two matrix columns from the images of \(n,u_0,u_1\).
Under this identification \([2I]\) is \(-I_3\), and
\(\det L_M\) is the determinant sign of \(M\). Thus the proper
rotation subgroup is the explicit \(A_5\) factor.
\end{proposition}
\paragraph{Proof idea.}
The determinant relation supplies the entire Gram matrix, not only its adjacent entries. A spanning triple determines each orthogonal map, and pairwise adjacency recovers its two finite-field columns. Supporting triangles and the complete vertex sections then determine every facet.
\begin{proof}\label{bt:prop-icosahedral-column-realization:proof}
\btqproofstep{Vertices and the complete Gram matrix.}
All columns below are over \(\mathbb F_5\). Put
\[
 N=[(1,0)],\qquad S=[(2,0)],\qquad
 U_t=[(t,1)],\qquad L_t=[2(t,1)]\quad(t\in\mathbb F_5).
\]
Every nonzero column with second coordinate zero is \(N\) or \(S\)
up to its permitted sign. Otherwise divide by the second coordinate:
the resulting line has a unique \(t\), and the scalar is uniquely in
\(\{\pm1\}\) or \(\{\pm2\}\). This proves that the twelve labels above
are a complete, distinct list.

For two distinct classes define adjacency by
\[
 [v]\sim[w]\quad\Longleftrightarrow\quad
 \det(v,w)\in\{1,-1\}.
\]
Changing either representative by its sign preserves this predicate.
For \(M\in H_5\),
\(\det(Mv,Mw)=\det(M)\det(v,w)\), so the action preserves adjacency
in both directions. Multiplication by \(2\) gives the involution
\(\tau[v]=[2v]\); its square is the identity because \(4=-1\).
The distinct classes on a single line are precisely \([v]\) and
\(\tau[v]\).

Direct determinants give the whole adjacency table:
\[
\begin{array}{c|c}
\text{pair}&\text{adjacency criterion}\\ \hline
N,U_t&\text{always}\\
S,L_t&\text{always}\\
U_t,U_s\ (t\ne s)&t-s=\pm1\\
L_t,L_s\ (t\ne s)&t-s=\pm1\\
U_t,L_s&t-s=\pm2.
\end{array}
\]
There is no adjacency for \(N,S\), for \(N,L_t\), or for \(S,U_t\).
The opposite pairs are \(N,S\) and \(U_t,L_t\).
For the cross row the determinant is \(2(t-s)\); for the lower row
it is \(4(t-s)=-(t-s)\). These calculations also prove every negative
entry in the table.

Use the representatives \(t\in\{0,1,2,3,4\}\) to define real vectors
\[
 n=(0,0,\sqrt5),\qquad
 u_t=\left(2\cos\frac{2\pi t}{5},\,2\sin\frac{2\pi t}{5},\,1\right).
\]
Define
\[
 f_5(N)=n,\quad f_5(S)=-n,\quad
 f_5(U_t)=u_t,\quad f_5(L_t)=-u_t,
 \qquad \mathcal I=f_5(X_5).
\]
This is a bijection: the heights distinguish the poles and the two
rings, and the five distinct circle directions distinguish points
within either ring. These same observations give the inverse labels.

Every vector in \(\mathcal I\) has squared norm \(5\).
The fifth-root identity
\(1+\zeta+\zeta^2+\zeta^3+\zeta^4=0\), for
\(\zeta=\exp(2\pi i/5)\), gives
\(y^2+y-1=0\) for \(y=\zeta+\zeta^{-1}=2\cos(2\pi/5)>0\).
Consequently
\[
 \cos(2\pi/5)=\frac{\sqrt5-1}{4},\qquad
 \cos(4\pi/5)=-\frac{\sqrt5+1}{4},
\]
the second identity following from \(2\cos^2(2\pi/5)-1\).
Substitution into
\(u_t\cdot u_s=4\cos(2\pi(t-s)/5)+1\), together with the pole
coordinates and the negative lower ring, proves the complete formula
\[
 f_5(x)\cdot f_5(y)=
 \begin{cases}
 5,&x=y,\\
 -5,&y=\tau x,\\
 \sqrt5,&x\sim y,\\
 -\sqrt5,&x\ne y,\ y\ne\tau x,\ x\not\sim y.
 \end{cases}
\]
Thus the matrix action preserves every Gram entry, including all
nonadjacent and opposite pairs.

\btqproofstep{Orthogonal extension and the inverse.}
The three vectors \(n,u_0,u_1\) form a basis: their column determinant is
\(4\sqrt5\sin(2\pi/5)>0\). For \(M\in H_5\), define \(L_M\) to be
the unique linear map sending these three vectors to
\[
 f_5(MN),\qquad f_5(MU_0),\qquad f_5(MU_1).
\]
Their Gram matrix is the same as that of the original basis. It is
nonsingular, so the images are a basis, and expansion of the inner
product in these bases proves that \(L_M\) is orthogonal.
For any \(x\in X_5\), the vectors \(L_M f_5(x)\) and \(f_5(Mx)\)
have the same inner product with each of the three image basis
vectors, by the complete Gram formula. Their difference is orthogonal
to a basis and therefore zero. Hence
\[
 L_M f_5(x)=f_5(Mx)\quad\text{for every }x\in X_5.
\]
Changing \(M\) by its overall sign changes none of these values.
Composition on the spanning vertices proves \(L_ML_A=L_{MA}\),
and \(L_{M^{-1}}\) is the inverse in both orders. We have a
homomorphism
\[
 \Phi:Q_5\longrightarrow
 \operatorname{Isom}(\mathcal I)
 =\{L\in O(3):L(\mathcal I)=\mathcal I\}.
\]

Here is its inverse on an arbitrary \(L\in\operatorname{Isom}(\mathcal I)\).
Use \(f_5^{-1}\) to read the classes
\[
 x=f_5^{-1}(Ln),\qquad y=f_5^{-1}(Lu_0),\qquad
 z=f_5^{-1}(Lu_1).
\]
They are pairwise adjacent by their Gram entries. Choose a representative
column \(a\) of \(x\), and initially a representative column \(b\) of \(y\).
Their determinant is a sign, so \(a,b\) are a basis of \(\mathbb F_5^2\).
Writing any representative \(w\) of \(z\) as \(ra+sb\), the two adjacency
conditions give \(r,s\in\{1,-1\}\). Changing the overall sign of \(w\)
makes \(r=1\). Exactly one of the two sign choices for \(b\) therefore
satisfies
\[
 z=[a+b].
\]
The two choices cannot both work: \([a+b]=[a-b]\) would give
\(2a=0\) or \(2b=0\), contrary to the nonzero basis columns.
Put \(M_L=(a\ b)\), whose determinant is a sign.
Changing the initial representative \(a\) to \(-a\) forces the chosen
second column to become \(-b\), so \([M_L]\) is independent of all
choices. Define \(\Psi(L)=[M_L]\).

By construction \(\Phi\Psi(L)\) and \(L\) agree on \(n,u_0,u_1\),
hence on their real span. Conversely, starting from \([M]\), the
columns \(Me_1,Me_2\) meet the stated sum condition because
\(M(e_1+e_2)=Me_1+Me_2\); the inverse recipe therefore returns
\([M]\). Thus
\[
 \Phi\Psi=\mathrm{id},\qquad \Psi\Phi=\mathrm{id}.
\]
This proves the full orthogonal symmetry identification, with both
maps and both composites. Combining it with the explicit
isomorphism \(Q_5\cong A_5\times C_2\) gives the asserted concrete
direct-product structure of \(\operatorname{Isom}(\mathcal I)\).

\btqproofstep{Convex facets, regularity and orientation.}
Let \(K=\operatorname{conv}(\mathcal I)\). Each displayed point \(p\)
is a vertex: the functional \(v\mapsto p\cdot v\) is uniquely maximized
there, since its value is \(5\), whereas its values at other displayed
points are at most \(\sqrt5\).
Any three pairwise adjacent vertices \(p,q,r\) form an equilateral
triangle. The functional with normal \(p+q+r\) equals
\(5+2\sqrt5\) on its three vertices. At any other displayed vertex
its value is at most \(3\sqrt5<5+2\sqrt5\). This proves that the
triangle is an exposed triangular facet of \(K\).

At \(n\), the five adjacent vertices are \(u_t\), with consecutive
adjacency \(t\leftrightarrow t+1\). They give the five facets
\[
 \operatorname{conv}(n,u_t,u_{t+1})\quad(t\in\mathbb F_5).
\]
The determinant-one matrix action is transitive on \(X_5\): complete
a nonzero column to a determinant-one basis, using the explicit
completion in the preceding matrix constructions. The orthogonal maps just constructed
transport this five-cycle of facets to every vertex.

For clarity, these are all the facets, not just selected supporting
triangles. A plane sufficiently close to a vertex, separating it from
all other vertices, cuts its convex cone in a convex polygon.
Incident facets cut the polygon in its edges, and incident edges cut
it in its vertices. At \(n\), the five distinct displayed facets form
a closed cycle in that polygon: consecutive facets meet along the
segment from \(n\) to their common \(u_t\). These segments are actual
polyhedron edges, because the two different supporting facets meet
in exactly that segment. A closed cycle made of edges of a convex
polygon is its entire boundary: at every polygon vertex the boundary
has exactly two incident edges, so a proper subset of its cycle cannot
already be a cycle. There are consequently no further facets at \(n\).
Transitivity gives the same statement at every vertex. Every facet
of a finite convex hull contains vertices, so there are no other facets.

\btqproofstep{An explicit vertex section.}
Put \(s=\sqrt5\).
An explicit vertex section gives the same complete list. Put
\[
 h=\frac{s+1}{2},\quad
 d_t=(\cos(2\pi t/5),\sin(2\pi t/5)),\quad
 \lambda=\frac{s-1}{s+1}=\frac{3-s}{2}.
\]
Intersect the cone at \(n\) generated by every vector from \(n\)
to another displayed vertex with the plane of height \(h\).
Its upper-ring generators meet that plane at
\[
 a_t=(d_t,h),
\]
its lower-ring generators meet it at
\[
 b_t=(-\lambda d_t,h),
\]
and the generator to the opposite pole meets it at \(c=(0,0,h)\).
The entire section is the convex hull of these eleven intersections.
Indeed, a nonnegative combination of the generating differences,
rescaled to the common vertical drop, gives a convex combination of
the corresponding intersection points; the converse follows by
reversing this rescaling.

The fifth-root sum gives \(c=\frac15\sum_t a_t\). Also
\[
 \frac{a_{t+2}+a_{t+3}}2
   =(-\cos(\pi/5)d_t,h),\qquad
 \cos(\pi/5)=\frac{1+s}{4}.
\]
The latter cosine value follows from the already established
double-angle value and its positive square root. Since \(2<s<3\),
we have \(0<\lambda<1/2<\cos(\pi/5)\). Therefore
\[
 b_t=
 \left(1-\frac{\lambda}{\cos(\pi/5)}\right)c
 +\frac{\lambda}{\cos(\pi/5)}
       \frac{a_{t+2}+a_{t+3}}2.
\]
\mbox{Every lower-ring} intersection \(b_t\) lies strictly inside the pentagon with
vertices \(a_t\), as does its centre \(c\), the pole intersection. The cone
section is consequently exactly that pentagon. Its five edges join
consecutive \(a_t\), giving precisely the five incident facets
already displayed at \(n\). This verifies directly that no
additional incident facet can be missing.

There are five triangular facets at each of twelve vertices, and
each triangle has three vertices. Hence there are exactly
\(12\cdot5/3=20\) facets. Every edge has length
\(\sqrt{10-2\sqrt5}\). The stabilizer of \(N\) contains the matrices
\[
 \begin{pmatrix}1&b\\0&d\end{pmatrix},
 \qquad b\in\mathbb F_5,\quad d\in\{1,-1\},
\]
acting on its five neighbors by \(t\mapsto dt+db\).
Translations, obtained with \(d=1\), act transitively on the
neighbors. At a chosen neighbor \(t_0\), taking \(d=-1\) and
\(b=-2t_0\) gives \(t\mapsto2t_0-t\), which fixes \(t_0\)
and interchanges \(t_0+1\) with \(t_0-1\). Together with vertex
transitivity, they are transitive on vertex-edge-face flags.
This proves that \(K\) is the regular convex icosahedron and that
\(\Phi\) realizes its entire orthogonal symmetry group.

Finally, multiplication by the scalar \(2I\) interchanges \(N,S\)
and interchanges \(U_t,L_t\). Therefore
\[
 \Phi([2I])=-I_3.
\]
It is precisely the antipodal map. The two determinant-one generators
\[
 U=\begin{pmatrix}1&1\\0&1\end{pmatrix},\qquad
 W=\begin{pmatrix}0&-1\\1&0\end{pmatrix}
\]
have positive real determinant under \(\Phi\).
For \(U\), the image basis is \(n,u_1,u_2\), whose determinant equals
that of \(n,u_0,u_1\). For \(W\), it is \(u_0,n,u_4\), with
determinant
\(-4\sqrt5\sin(8\pi/5)=4\sqrt5\sin(2\pi/5)\).
The preceding matrix constructions show that these matrices generate
\(\operatorname{SL}_2(\mathbb F_5)\), and that adjoining \(2I\)
generates \(H_5\). Thus the real determinant of \(\Phi([M])\)
equals the determinant sign of \(M\). The proper rotation subgroup
is exactly the explicit \(A_5\) factor; the other direct factor is the
antipodal involution.
\end{proof}

\paragraph{The full Euclidean symmetry groups.}
The orthogonal setwise stabilizer of each displayed vertex set
equals the full Euclidean isometry group of its convex hull under
the exact correspondence given by restriction and extension of the
same map. To check the
translation part explicitly, any Euclidean isometry has the form
\(x\mapsto Ax+b\) with \(A\) orthogonal: after subtracting its
value at the origin, distance preservation gives inner-product
preservation by polarization, and evaluation on an orthonormal
basis then gives linearity. A symmetry of either convex hull
permutes its finite vertex set. Both vertex sums are zero, so
summing \(Av+b\) over the vertices gives \(b=0\). Conversely,
each orthogonal permutation of the vertex set preserves every
convex combination. These operations are inverse and justify the
same full-symmetry terminology for the polyhedra themselves.

\subsection{The manuscript's explicit quotient and reduction conventions}
Grothendieck starts with a free rank-two module and its ordered bases,
equivalently the basis triples \((x,y,-x-y)\). Taking the first two
entries and adjoining their negative sum are inverse operations
\citep[scan~\(4\), equation~\((5)\)]{GrothCote79}.
The primitive locus is specified by nonzero images in every
residue-field fiber on page~\(7\), equation~\((15)\), and the
point set is its quotient by the scalar sign on page~\(8\),
equation~\((18)\). The group and its primed quotient are explicitly
\[
\begin{aligned}
 \operatorname{Gl}_\Lambda(M)^\pm
 &=\{g\in\operatorname{Gl}_\Lambda(M):\det g\in\{\pm1\}\},\\
 \operatorname{Gl}_\Lambda(M)^{\pm\prime}
 &=\operatorname{Gl}_\Lambda(M)^\pm/\{\pm\operatorname{id}_M\}.
\end{aligned}
\]
\citep[scan~\(18\), equation~\((43)\); p.~\(23\), margin
beside~\((50)\)]{GrothCote79}.
The source states an automorphism theorem on page~\(24\),
equation~\((52)\); the finite quotient and vertex-action results
here are established by the explicit maps above.

Frames modulo signs and the action induced by \(\mathbb Z\to\Lambda\)
appear on page~\(29\), equations~\((73)\)--\((74)\). The
integral name \(\operatorname{GP}(1,\mathbb Z)\) is explicitly
identified with \(\operatorname{GL}_2(\mathbb Z)/\{\pm I\}\)
on scan~\(34\). The later table uses the finite-ring
abbreviation \(\operatorname{GP}(1,\mathbb Z/n\mathbb Z)\),
but those cited displays do not separately define that abbreviation.
The precise finite groups identified here are the displayed primed
determinant-sign quotients and the full images of the specified
integral reduction action. The maps below prove both correspondences.

A crossed-out passage on scan~\(150\) already contains
\[
 \operatorname{Gl}'(2,\mathbb Z/4\mathbb Z)^\pm
 \simeq\mathfrak S_4\times\{\pm1\};
\]
its deletion is part of the source record. The table on scan~\(273\) gives orders
\(48,120\), queries \(S_4\times\{\pm1\}\) and \(S_5\),
and associates the six and twelve points with the octahedral and
icosahedral types. Scan~\(274\) contains the sparse
primitive-column notation, with no additional displayed quotient
definition \citep[scans~\(150,273,274\)]{GrothCote79}.

\subsection{Coordinate maps to the manuscript objects}
\begin{proposition}[Coordinate maps to the manuscript objects]
\label{bt:prop-source-finite-sign-quotient}
For \(M_n=R_ne_1\oplus R_ne_2\), the column map and its
inverse identify \(H_n\) with \(\operatorname{Gl}_{R_n}(M_n)^\pm\)
and \(Q_n\) with its primed sign quotient. The coordinate map
\([v]\mapsto[ae_1+ce_2]\), for \(v=(a,c)^{\mathsf T}\),
identifies \(X_n\) equivariantly with the source point set.
Inversion of frame matrices gives the exact conversion between the
source's right-frame convention and ordinary left multiplication.
\end{proposition}
\paragraph{Proof idea.}
Write linear maps in the fixed basis and compare the primitive predicates through the residue fields. Inversion of frame matrices transports the right action to the ordinary left column action.
\begin{proof}\label{bt:prop-source-finite-sign-quotient:proof}
Fix \(n\in\{4,5\}\), set \(\Lambda=R_n\), and take the source module
\[
 M_n=R_ne_1\oplus R_ne_2
\]
with its displayed basis. Define
\[
 j_n\colon H_n\longrightarrow\operatorname{Gl}_{R_n}(M_n)^\pm,
 \qquad j_n(A)(v)=Av.
\]
Matrix multiplication proves the homomorphism identity. A linear map is determined by its values on the two basis vectors; taking these values as columns gives the inverse map. The determinant in this basis is the same two-by-two expression used to define \(H_n\), so both maps have the stated domains and codomains. Their composites fix the two basis vectors and every matrix entry, respectively. The kernel is the identity alone. The scalar subgroup maps exactly to \(\{\btqid_{M_n},-\btqid_{M_n}\}\). Hence the induced map is the explicit isomorphism
\[
 \bar j_n\colon Q_n\xrightarrow{\sim}
       \operatorname{Gl}_{R_n}(M_n)^{\pm\prime},
 \qquad \btqclass A\longmapsto\btqclass{j_n(A)},
\]
with inverse taking the two columns of any representative linear map and then its sign class. A change of representative changes both columns by a common sign, so that inverse is well-defined. Its two composites are induced by the already checked composites of \(j_n\).

The source's \(M_n^*\) equals the primitive-column set in the preceding matrix constructions. For \(R_4\), every prime ideal contains two because its square is zero, and a proper ideal contains no odd element because every odd element is a unit. Thus its only prime ideal is \((2)\), whose quotient is \(\F_2\). The source fiber criterion consequently requires a nonzero reduction modulo two, exactly the presence of an odd coordinate. For \(\F_5\), any ideal containing a nonzero element contains a unit and is the whole field, so its only prime ideal is zero. The criterion there requires a nonzero column. These are precisely the two primitive conditions proved above. In both cases a primitive column extends to a determinant-one basis by the explicit second-column formulas in the preceding matrix constructions, which also verifies the rank-one quotient characterization in the source.

Consequently the map on point sets is
\[
 b_n\colon X_n\xrightarrow{\sim}S_{M_n},\qquad
       \btqclass{(a,c)^{\mathsf T}}\longmapsto\btqclass{ae_1+ce_2}.
\]
Its inverse reads the two coordinates. Both operations commute with the common sign, and each composite returns the input. They intertwine the actions through the exact equality
\[
 b_n(\btqclass{Av})=\bar j_n(\btqclass A)\,b_n(\btqclass v).
\]
Thus the quotient and the natural column action in the preceding matrix constructions correspond to the source's explicit group and point-set definitions by specified mutually inverse maps. The action kernel is exactly the scalar sign subgroup, by the basis-column and sum-column calculation already proved in the preceding matrix constructions.

\btqproofstep{Right-frame and left-column conventions}

The source's frame torsor uses precomposition on the right. In basis coordinates it is
\[
 F\cdot g=Fg.
\]
The source's conversion to a left action is therefore
\[
 g\ast F=Fg^{-1}.
\]
The inversion map \(\iota(F)=F^{-1}\) is well-defined on sign classes, is its own inverse, and satisfies
\[
 \iota(g\ast F)=(Fg^{-1})^{-1}=gF^{-1}=g\iota(F).
\]
On the right of this equality is ordinary left matrix multiplication. Taking the first column after inversion yields the concrete equivariant map from this frame action to the column action,
\[
 \btqclass F\longmapsto\btqclass{F^{-1}e_1}.
\]
It is onto because every primitive column is the first column of a determinant-one matrix. This supplies the exact change of conventions used when relating the right action on scan~29 to the left actions in the preceding constructions.
\end{proof}

\subsection{The full finite image of the integral action}
\begin{proposition}[The full finite image of the integral action]
\label{bt:prop-integral-sign-reduction}
Reduction gives a surjective homomorphism
\[
 \rho_n:\operatorname{GL}_2(\mathbb Z)/\{\pm I\}\longrightarrow Q_n,
 \qquad [g]\longmapsto[g\bmod n],
\]
with kernel \(K_n=\{[g]:g\equiv I\text{ or }-I\pmod n\}\).
The integral word lift \(\mathcal L_n\) below supplies the inverse
\([M]\mapsto[\mathcal L_n(M)]K_n\) on the quotient. Reduction
of primitive integer sign classes is onto \(X_n\) and intertwines
the actions, whose integral kernel is exactly \(K_n\).
\end{proposition}
\paragraph{Proof idea.}
Use a unit pivot to factor each determinant-one matrix into unipotent matrices and the fixed matrix \(W\). Lift their parameters to integers and restore the determinant sign with the fixed diagonal matrix.
\begin{proof}\label{bt:prop-integral-sign-reduction:proof}
Define the explicitly named integral group and its reduction map by
\[
 Q_\infty=\GL_2(\Z)/\{I,-I\},\qquad
 \rho_n\colon Q_\infty\longrightarrow Q_n,
 \qquad \btqclass g\longmapsto\btqclass{g\bmod n}.
\]
An integer invertible matrix has determinant one or minus one, so its reduction belongs to \(H_n\). Changing \(g\) by its negative changes its reduction by its negative. Reduction commutes with matrix multiplication. These facts prove the domain, well-definedness, and homomorphism property.

Here is a constructive proof of surjectivity that specifies a lift for every finite matrix. Over either ring, put
\[
 U(t)=\begin{pmatrix}1&t\\0&1\end{pmatrix},\quad
 L(t)=\begin{pmatrix}1&0\\t&1\end{pmatrix},\quad
 W=\begin{pmatrix}0&-1\\1&0\end{pmatrix}.
\]
For every unit \(a\), multiplication gives
\[
 \begin{pmatrix}a&0\\0&a^{-1}\end{pmatrix}
 =U(a)L(-a^{-1})U(a)W.
\]
A determinant-one matrix with upper-left entry a unit factors exactly as
\[
 A=\begin{pmatrix}a&b\\c&d\end{pmatrix}
 =L(ca^{-1})\,U(a)L(-a^{-1})U(a)W\,U(ba^{-1}).
\]
The determinant equation gives the bottom-right entry of this product. In the other case, its lower-left entry \(c\) is a unit: the first column is primitive, and in both rings primitiveness means a unit coordinate. The upper-left entry of \(W^{-1}A\) is then \(c\), so the formula just given applies to \(W^{-1}A\); prefixing its resulting word by \(W\) gives a word for \(A\).

For an arbitrary \(M\in H_n\), write
\[
 \det M=(-1)^\delta,\quad \delta\in\{0,1\},\qquad
 \Delta_\delta=\operatorname{diag}((-1)^\delta,1).
\]
Then \(A=\Delta_\delta M\) has determinant one and \(M=\Delta_\delta A\). Form its word as above. Replace every ring parameter of every unipotent matrix in that word by its unique integer representative in \(\{0,\ldots,n-1\}\), and use the displayed integer matrices \(W\) and \(\Delta_\delta\). Call the resulting integer matrix \(\mathcal L_n(M)\). Each unipotent factor and \(W\) has determinant one over the integers; \(\Delta_\delta\) has determinant \((-1)^\delta\). Therefore
\[
 \mathcal L_n(M)\in\GL_2(\Z),\qquad
 \mathcal L_n(M)\bmod n=M.
\]
This is the required explicit lift and proves surjectivity of \(\rho_n\).

The kernel is exactly
\[
 K_n=\{\btqclass g\in Q_\infty:g\equiv I\text{ or }-I\pmod n\}.
\]
This follows directly from the definition of the sign quotient. Hence the induced isomorphism and its inverse are
\[
 Q_\infty/K_n\longleftrightarrow Q_n,
 \qquad \btqclass g K_n\longmapsto\btqclass{g\bmod n},\qquad
 \btqclass M\longmapsto\btqclass{\mathcal L_n(M)}K_n.
\]
Two finite representatives of the same sign class yield lifts whose quotient reduces to a sign matrix, so the inverse is well-defined. Its forward composite returns \(\btqclass M\). Beginning with \(\btqclass gK_n\), the quotient of \(g\) by the prescribed lift of its reduction reduces to the identity; thus the reverse composite returns \(\btqclass gK_n\).

There is also an exact point-set bridge. Reduction sends primitive integer columns to primitive columns over \(R_n\), because a linear combination equal to one remains equal to one after reduction. It therefore gives
\[
 \beta_n\colon
 \{v\in\Z^2:v\text{ primitive}\}/\{\pm1\}
 \longrightarrow X_n.
\]
Every \(v\in R_n^2\) in the target extends to a determinant-one matrix. Lifting that matrix by the preceding procedure gives a determinant-one integer matrix whose first column is a primitive integer lift of \(v\). This proves that \(\beta_n\) is onto. It obeys
\[
 \beta_n(\btqclass{gv})=\rho_n(\btqclass g)\,\beta_n(\btqclass v).
\]
Since the \(Q_n\)-action is faithful, the kernel of the resulting \(Q_\infty\)-action on \(X_n\) is exactly \(K_n\).

scan~34 explicitly supplies the name \(\btqgp(1,\Z)\) for \(Q_\infty\); scan~29 supplies the underlying reduction action. The complete finite image of this specified integral action is therefore \(Q_n\), by the maps and inverse just proved. This identifies an actual source construction, while retaining the qualification about a separately displayed definition of the finite-ring abbreviation.
\end{proof}

\subsection{Projectivization and the symmetric-group comparison}
\begin{proposition}[Projectivization and the symmetric-group comparison]
\label{bt:prop-five-projective-comparison}
Conjugation on the five groups \(V_i\) gives
\[
 \widehat\Phi:\operatorname{PGL}_2(\mathbb F_5)\xrightarrow{\sim}S_5
\]
with the explicit inverse \(\sigma\mapsto T_{\sigma\tau^{-\epsilon}}
C^\epsilon Z\) below. The natural map
\(q:Q_5\to\operatorname{PGL}_2(\mathbb F_5)\) has kernel
\(\langle[2I]\rangle\), and \(\widehat\Phi q\) is
\((\sigma,\delta)\mapsto\sigma\) in the proved coordinates.
Its image is \(A_5\). The center calculation proves that
\(Q_5\) and \(S_5\) have no group isomorphism.
Over \(R_4\), quotienting the full linear group by all invertible
scalar matrices gives exactly \(Q_4\), through the identity on classes.
\end{proposition}
\paragraph{Proof idea.}
Extend the five-centralizer action to the full linear group. A displayed diagonal matrix induces an odd permutation, and the scalar kernel determines the projective quotient and its inverse.
\begin{proof}\label{bt:prop-five-projective-comparison:proof}
The preceding matrix construction gives the isomorphism
\[
 Q_5\xrightarrow{\sim}A_5\times\F_2,
 \qquad \btqclass M\longmapsto
       \bigl(\phi(2^{-\delta(M)}M),\delta(M)\bigr).
\]
We now construct a map to the symmetric group written in the source table, and identify the complete projective quotient of the full linear group.

Let
\[
 \widehat G=\GL_2(\F_5),\qquad
 Z=\{\lambda I:\lambda\in\F_5^*\},\qquad
 \PGL_2(\F_5)=\widehat G/Z.
\]
Conjugation by every element of \(\widehat G\) preserves \(\SL_2(\F_5)\), the central sign subgroup, the nonidentity involutions in its sign quotient, and their centralizers. The preceding matrix constructions established that the five subgroups \(V_i\) are exactly those centralizers. Thus the same definition extends to a homomorphism
\[
 \widehat\phi\colon\widehat G\longrightarrow S_5,
 \qquad \widehat\phi(A)(i)=j
       \quad\Longleftrightarrow\quad A V_i A^{-1}=V_j.
\]
It is well-defined because conjugation carries a centralizer to the centralizer of the conjugated element. Its restriction to the determinant-one group is the previously proved \(\phi\), with image \(A_5\).

Take
\[
 C=\begin{pmatrix}2&0\\0&1\end{pmatrix}.
\]
The representatives from the preceding matrix constructions satisfy
\[
 D_i=\begin{pmatrix}2&i\\0&3\end{pmatrix},\qquad
 CD_iC^{-1}=D_{2i}.
\]
Since \(V_i\) is the centralizer of \(\btqclass{D_i}\), it follows that
\[
 \widehat\phi(C)=\tau,\qquad \tau(i)=2i,
 \qquad \tau=(1\ 2\ 4\ 3).
\]
This permutation is odd. Every even permutation is already in the image. Every odd permutation \(\sigma\) has \(\sigma\tau^{-1}\) even, and therefore is also in the image. This proves surjectivity onto \(S_5\).

There are \(24\) choices for a nonzero first column of an invertible matrix, and \(20\) choices for the second column outside its five-element span. Therefore
\[
 |\widehat G|=480,
 \qquad |S_5|=120,
 \qquad |\ker\widehat\phi|=4.
\]
All four nonzero scalar matrices lie in the kernel because they act trivially by conjugation. The order calculation proves the exact equality
\(\ker\widehat\phi=Z\).
Consequently
\[
 \widehat\Phi\colon\PGL_2(\F_5)\xrightarrow{\sim}S_5,
 \qquad AZ\longmapsto\widehat\phi(A).
\]

The inverse is fully explicit in the canonical matrices of the preceding matrix constructions. For \(\sigma\in S_5\), let \(\epsilon\in\{0,1\}\) be its parity and put
\[
 \alpha=\sigma\tau^{-\epsilon}\in A_5,
 \qquad B_\sigma=T_\alpha C^\epsilon.
\]
Then
\[
 \widehat\Phi^{-1}(\sigma)=B_\sigma Z.
\]
Its forward composite is \(\alpha\tau^\epsilon=\sigma\). For an arbitrary \(AZ\), the matrices \(A\) and \(B_{\widehat\phi(A)}\) have the same image under \(\widehat\phi\); their quotient is in the established kernel \(Z\), giving the reverse composite. This also proves independence of every representative used in the quotient.

The natural projectivization of the quotient is
\[
 q\colon Q_5\longrightarrow\PGL_2(\F_5),
 \qquad \btqclass M\longmapsto MZ.
\]
It is well-defined because the scalar signs lie in \(Z\), and it is a homomorphism. Every nonzero scalar over \(\F_5\) has determinant one or minus one, so
\[
 \ker q=Z/\{I,-I\}=\langle\btqclass{2I}\rangle\cong C_2.
\]
Writing \(M=2^{\delta(M)}A(M)\) shows that its projective class is the class of the determinant-one matrix \(A(M)\). Hence
\[
 \widehat\Phi(q(Q_5))=A_5,
\]
and in the already proved direct-product coordinates the complete map is simply
\[
 A_5\times\F_2\longrightarrow S_5,
 \qquad (\sigma,\delta)\longmapsto\sigma.
\]
Its kernel is \(\{\btqid\}\times\F_2\); its image is the concrete even-permutation subgroup; and its restriction to \(A_5\times\{0\}\) has inverse \(\sigma\mapsto(\sigma,0)\). These are exact relations between the groups occurring in the comparison.

The center of \(Q_5\) has order two, as proved in the preceding matrix constructions. The center of \(S_5\) has order one: a central permutation must preserve every unordered pair under conjugation of transpositions, and intersecting two pairs containing a specified point forces that point fixed. An isomorphism carries centers bijectively, since it and its inverse preserve all commutation identities. These established center orders therefore rule out an isomorphism from this \(Q_5\) to \(S_5\). The preceding paragraph provides the actual comparison homomorphism, including its kernel and image, and the full projective quotient with its explicit isomorphism to \(S_5\).

For the ring with four elements, the nonzero invertible scalars are precisely the two signs. Therefore the quotient of its full linear group by all invertible scalar matrices is exactly \(Q_4\); the correspondence is the identity on matrix classes, with identity inverse. This statement uses the explicit equality of the two scalar subgroups in that ring.
\end{proof}

\subsection{Dickson's linear fractional convention}
\label{bt:subsec-dickson-fractional-convention}
Dickson defines the linear fractional quotient in \S\(108\),
printed pages~\(87\)--\(88\), gives its projective-line action in
\S\(239\), pages~\(260\)--\(261\), and treats the
characteristic-five icosahedral group in \S\(258\),
pages~\(282\)--\(283\). The alternating and linear fractional
presentations in \S\S\(267,280\), pages~\(290,302\), give the
classical context for the explicit five-object construction
\citep{Dickson1901LinearGroupsC6}.
For exact correspondence with Dickson's linear fractional notation, take a determinant-one matrix
\(A=\begin{pmatrix}a&b\\c&d\end{pmatrix}\)
and let \(f_A\) be its action on the six lines, written in the coordinates of the preceding matrix constructions. Its finite-coordinate formula is
\[
 f_A(t)=\frac{at+b}{ct+d},
\]
with the complete infinity and zero-denominator cases supplied by the line-action table. Equality of these transformations is equality modulo nonzero scalar matrices, by the basis-line and sum-line kernel calculation. On determinant-one matrices the scalar kernel is exactly \(\{I,-I\}\). Thus the map from \(\SL_2(\F_5)/\{I,-I\}\) to these determinant-one linear fractional transformations is bijective; its inverse takes any determinant-one representative matrix and its sign class.

Dickson's composition convention on printed page 88 applies the left displayed substitution first. Write his product as \(f\star g=g\circ f\). Relative to the right-to-left convention of the preceding matrix constructions, the precise isomorphism is therefore
\[
 \mathcal D\colon\SL_2(\F_5)/\{I,-I\}\longrightarrow LF(2,5),
 \qquad\mathcal D(\btqclass A)=f_{A^{-1}}.
\]
Indeed,
\[
 \mathcal D(\btqclass{AB})=f_{B^{-1}A^{-1}}
   =f_{B^{-1}}\circ f_{A^{-1}}
   =\mathcal D(\btqclass A)\star\mathcal D(\btqclass B).
\]
The inverse is \(f_T\mapsto\btqclass{T^{-1}}\). The scalar-kernel statement proves this is independent of the chosen determinant-one representative, and taking inverse matrices twice checks both composites. This provides the explicit notation and composition bridge used for the classical attribution.

\section{Source corrections and their exact scope}
\label{app:finite-sign-source-findings}

\subsubsection*{Grothendieck: the queried finite-group entry on scan~\(273\)}
\label{bt:sf-finite-sign-groups}
The table in cote~\(79\), scan~\(273\), archive
folio~\(272\), queries \(S_4\times\{\pm1\}\) for \(n=4\)
and \(S_5\) for \(n=5\) in the finite \(\operatorname{GP}\)
row. The exact coordinate and reduction maps in
Propositions~\ref{bt:prop-source-finite-sign-quotient} and
\ref{bt:prop-integral-sign-reduction} identify the source's explicitly
defined primed determinant-sign groups and the full finite image of
its integral action. For those specified groups,
\[
 \operatorname{Gl}_{R_4}(R_4^2)^{\pm\prime}\cong S_4\times C_2,
 \qquad
 \operatorname{Gl}_{\mathbb F_5}(\mathbb F_5^2)^{\pm\prime}
       \cong A_5\times C_2.
\]
The map \(\epsilon\mapsto(-1)^\epsilon\), with its unique-exponent
inverse, identifies \(C_2\) with the printed sign factor. Thus the
first queried group is verified. For the second specified quotient,
Proposition~\ref{bt:prop-five-projective-comparison} gives the actual
comparison with \(S_5\): projectivization has central kernel
\(\langle[2I]\rangle\) and even-permutation image, while the full
projective quotient \(\operatorname{PGL}_2(\mathbb F_5)\) is
explicitly isomorphic to \(S_5\). The centers of \(Q_5\) and
\(S_5\) have orders two and one, respectively; an isomorphism would
identify their centers, so the proposed isomorphism fails for this
specified quotient.

The table's orders, point counts and octahedral/icosahedral types stand.
The full vertex maps and inverse symmetry maps are given in
Propositions~\ref{bt:prop-octahedral-column-realization} and
\ref{bt:prop-icosahedral-column-realization}; in the latter the scalar
class \([2I]\) is exactly the antipodal map. The cited source pages
explicitly define the primed group and the integral reduction action;
the separate finite-ring \(\operatorname{GP}\) abbreviation retains
that stated-convention qualification. The crossed-out appearance of
the four-element-ring identification on scan~\(150\) is
not presented as an uncancelled source statement
\citep[scans~\(18,23,29,34,150,273,274\)]{GrothCote79}.

Grothendieck retains the source definitions and question, and Dickson
the cited classical group identifications. The explicit maps, complete
proofs and geometric realizations printed here are credited to
GPT-6 Astra (OpenAI), ChatGPT Pro mode.

\section{Documentary leaves of cote~74}
\label{sec:cote74-documentary-scope}

Cote~74 also contains a marginal instruction, administrative leaves and a printed programme. They are not mathematical propositions, and they are described here for what they are.

\subsection{An instruction to formalize}
\label{doc:cote74-formalization-agenda}

The margin of scan~66 asks for the preceding material to be detailed in
properly formulated statements. This is an instruction to develop the
exposition. The categorical descriptions on scans~53 and~134 and the
triad and hexagon descriptions on scans~65--66 are treated in their
individual mathematical sections, with objects, arrows and hypotheses
specified there. Their presence does not turn the marginal instruction
into an additional theorem \cite[scans~53, 65--66, 134]{GrothCote74}.

Scan~68 is a printed programme of the S\'eminaire Nicolas Bourbaki for
19--21~June~1976 at the Institut Henri Poincar\'e in Paris. Its list of
lectures and its subsequent meeting dates belong to that programme.
The physical inclusion of this sheet in the dossier does not establish
that the surrounding cubic-configuration notes were a Bourbaki lecture,
that their writer attended those meetings, or that the notes were
written on the programme's dates \cite[scan~68]{GrothCote74}.
\subsection{The unfinished permutation display}
\label{doc:cote74-unfinished-permutation}

Scan~122 contains extension diagrams, coordinate trials and a final
permutation calculation which is left unfinished. The small mark below
the two-element group in the upper diagram can be read as a question
mark or as a zero joined to a short stroke; its attachment to a
particular assertion is uncertain. The final line is an unfinished calculation, and no continuation is supplied.
Neither a new identity nor an obstruction is inferred from that
unfinished line. The completed constructions elsewhere in this tome
have their own stated hypotheses and proofs; they are not a reconstruction of the absent continuation
\cite[scan~122]{GrothCote74}.
\subsection{Dates and the allocation arithmetic}
\label{doc:cote74-administrative-leaves}

\label{sf:cote74-administrative-year-conflict}
Scans~3, 5, 10, 12 and~37 are recorded here by number only.
They give no date for the adjoining mathematics.

The arithmetic comparison for scans~3 and~10 is independent
of the identity of the documents. The sum of the four weights
is first divided by four. Multiplication and addition then give
\[
 5+3+5+7=20,\qquad 20\cdot\frac14=5,
 \qquad 5\cdot670+7\,100=10\,450.
\]
Equality of the two totals alone does not establish a documentary
dependence \citep[scans~3 and~10]{GrothCote74}.
\subsection{The indices on scan~134} \label{doc:cote74-reading-layers} Scan~134 repeats the index \(A_2\) within its discussion headed \(A_3\); the source comparison explains the repaired index and proves the two classifications separately. The overwritten numerical subscript in its \(A_5\) discussion is uncertain, while the geometric markings are defined and proved in Theorem~\ref{thm:cubic-long-path-markings}.

\medskip\noindent\textbf{Pages.} The references here are to scans~3, 5, 10, 12, 37, 53, 65, 66, 68 and~122. Scan~134 is discussed with the path-classification comparison.
\subsection*{Arithmetic carriers and textual continuation in cote 74}
\label{note:cote74-arithmetic-continuation-carriers}

\paragraph{The arithmetic carrier.}
\label{note:cote74-arithmetic-carrier}
Scans~22, 26--27, 29--30, 45, 50, 53, 67, 121 and~123 carry scattered calculations and diagram annotations. Together they are not one geometric theorem. The unambiguous numerical
equalities used in the already proved local results include
\[
 \begin{gathered}
 3!\,3!\,2!=72,\qquad 2\cdot6^3=432,\qquad 6^4=1296,\\
 6!=36\binom63=720,\qquad
 \frac{72\cdot6!}{72\cdot6}=120,\\
 15\cdot6\cdot4\cdot2\cdot1=720,\qquad
 \frac{720}{10}=72,\qquad \frac{4!}{2}=12,\\
 27\cdot16\cdot10=6\cdot720=4320,\qquad
 120\cdot6=45\cdot16=720,\\
 2^7\cdot3^4\cdot5=51840.
 \end{gathered}
\]
The value $4!/2=12$ counts unoriented cyclic orders on a fixed five-set:
fix one element as the beginning of a listing, and identify the remaining
linear order with its reversal. No reversal fixes such a listing of four
distinct elements.

These arithmetic identities are separate from the graph actions,
stabilizers, incidence maps and pinning conventions that give them a
geometric meaning. Those matters are proved at their own statements,
including Theorems~\ref{thm:cubic-sixers-weyl-action},
\ref{thm:cubic-grids-root-planes}, \ref{thm:cubic-partition-groupoid},
\ref{thm:cubic-ordinary-hexagon-counts}, and
Proposition~\ref{prop:trialitarian-marked-grid-counts}.
In particular, a correct product does not establish a category equivalence
or a self-normalizer claim. A possible extra denominator under the binomial on scan~30 and the intermediate digits of the reused form on scan~123 are uncertain readings; the
correct final factorization does not settle those strokes. The marked
counts on scan~67 retain the local corrections and pinning distinctions
already given in the ordinary-hexagon section
\cite[scans~22, 26--30, 45, 50, 53, 67, 121 and~123]{GrothCote74}.
This leaf is therefore treated as a document, not as a theorem about all the diagrams it lists.

\paragraph{Two reading continuations.}
\label{note:cote74-reading-continuations}
Two observations about the order of the leaves occur in earlier readings for the Montpellier compilation. The original images support the following textual connections
\cite[scans~6--7, 110 and~113]{GrothCote74}.

Scan~7, bearing archive number~6, ends by introducing three maps
$u_i:G\to G'$. Scan~6, bearing archive number~5, begins by specifying
the unit values and the implication
\[
 xyz=1\ \Longrightarrow\ u_1(x)u_2(y)u_3(z)=1,
\]
then proves that the three maps are one group homomorphism. Thus the
argument is read from archive leaf~6 into archive leaf~5. The revised
statement on the former is full faithfulness; the latter ends by asking
whether the functor is an equivalence. The continuation does not turn
that question into an essential-surjectivity theorem.

The cancelled final NB on scan~110, archive number~109, introduces a
point $r$ and excludes two named points. Scan~113, archive number~112,
continues the same exclusions and the same symmetry product. The
continuation is also cancelled, including its proposed stronger upper-
triangle conclusion. Read in either orientation, the leaf is cancelled. This is evidence for a
textual continuation from archive~109 into archive~112, not a verification
that these physical leaves were adjacent or of an original binding order.
% Return links from the bibliography to the cited glossary passages.
\makeatletter
\newcommand{\ivglossanchor}[1]{\leavevmode\Hy@raisedlink{\hypertarget{#1}{}}\nobreak}
\makeatother
\newcommand{\ivglossdef}[2]{%
  \expandafter\def\csname ivgls:#1\endcsname{%
    \par\nobreak\noindent{\small\textit{Glossary}\enspace #2\par}}}
\ivglossdef{GrothCote72}{%
  \hyperlink{ivgloss-affine-chart}{affine chart},
  \hyperlink{ivgloss-centralizer}{centralizer},
  \hyperlink{ivgloss-end-minors}{end minors},
  \hyperlink{ivgloss-projective-action}{projective action},
  \hyperlink{ivgloss-polar-maps}{polar maps},
  \hyperlink{ivgloss-centering}{centering}}
\ivglossdef{StacksProjectiveLinesQuadraticC7}{%
  \hyperlink{ivgloss-projective-bundle}{projective bundle}}
\ivglossdef{IVBakerLorscheid}{%
  \hyperlink{ivgloss-matroid}{matroid component}}
\ivglossdef{GrothCote70}{%
  \hyperlink{ivgloss-flag}{flag},
  \hyperlink{ivgloss-simplex}{simplex},
  \hyperlink{ivgloss-directions}{directions},
  \hyperlink{ivgloss-face-sums}{face sums},
  \hyperlink{ivgloss-third-vertex}{third vertex},
  \hyperlink{ivgloss-antipodes}{antipodes},
  \hyperlink{ivgloss-initial-vertex}{initial vertex}}
\ivglossdef{Hua2026}{%
  \hyperlink{ivgloss-coedge}{coedge}}
\ivglossdef{GrothCote86}{%
  \hyperlink{ivgloss-edge-directions}{edge directions}}
\ivglossdef{ivMW}{%
  \hyperlink{ivgloss-Wythoff-space}{Wythoff space}}
\ivglossdef{GrothCote83}{%
  \hyperlink{ivgloss-nilpotent-vertices}{nilpotent vertices}}
\let\ivpreviousreturn\relax
\let\ivoldbibitem\bibitem
\renewcommand{\bibitem}[2][]{%
  \ivpreviousreturn
  \ivoldbibitem[#1]{#2}%
  \expandafter\let\expandafter\ivpreviousreturn\csname ivgls:#2\endcsname}
\let\ivendbib\endthebibliography
\renewcommand{\endthebibliography}{\ivpreviousreturn\ivendbib}
\chapter{Editorial glossary and notation}\label{ed:app-notation}

The same constructions recur in different coordinates. The entries
below give the convention at the point of use and identify the
corresponding manuscript notation where it changes. Scan numbers
refer to the archival sequence within a cote.

\section{Marked frames and quadratic forms}\label{ed:sec-frames}

\paragraph{The affine chart and the directions.}
In cote~72 \ivglossanchor{ivgloss-affine-chart}\cite[scans~45--48]{GrothCote72},
\(s_0=a_{-1}\), \(a_i=s_{i+1}-s_i\) and
\(\Pi=a_{-1}^*\). We write \(E\) for the ambient free module,
\(\pi=\Pi\) for the coordinate \(x_{-1}\), and \(V=\ker\pi\)
for the directions. The chart is \(\pi=1\), with origin \(s_0\).
The hyperplane at infinity is the space of lines in \(V\).
The affine notation of \eqref{rf:eq-ring-invariant-quadric}
and the homogeneous notation of Theorem~\ref{awc:thm-ambient-invariants}
correspond as follows for reflections.
\[
\begin{array}{c|c|l}
 \text{Affine}&\text{Homogeneous}&\text{Meaning}\\ \hline
 m& n+1 &\text{number of directions}\\
 e_0 & a_{-1} &\text{initial vertex}\\
 z_i & x_i\ \text{at } x_{-1}=1 &\text{direction coordinates}\\
 b_i & \beta_i=\alpha_i+2 &\text{successor coefficient}\\
 c_i & q_i &\text{product of the preceding edge weights}\\
 q,\ F & q_V,\ q_E &\text{direction and ambient forms}\\
 H,\ K & P_V,\ P_E &\text{their polar matrices}\\
 B & W &\text{product of the }q_i
\end{array}
\]
On scan~48 the product is \(c_{i-1}\), starting with \(c_{-1}=1\).
In the general generator \(\tau_i=I+a_i\varphi_i\)
the row \(a'_i=\varphi_i\) has middle coefficient
\(\mu_i=\lambda_i-1\) and successor coefficient
\(\beta_i=1-\lambda_i+\alpha_i\), wherever the successor exists.

\paragraph{Invariant quadratic forms.}
Grothendieck's \(f\) in the ambient module is normalized by
\(f(s_0)=0,\ f(a_0)=1\) on scan~45. The affine \(f\) in
\eqref{rf:eq-ring-invariant-quadric} is its restriction.
For the \emph{formes quadratiques invariantes} on the directions
(compare scan~73), the extra coefficient
\(d=Q(a_1)-\beta_0Q(a_0)\), when \(n\ge1\), measures the
failure to extend for reflections. The polarization of a quadratic
form is \(B_Q(x,y)=Q(x+y)-Q(x)-Q(y)\), with no division by two.

\paragraph{Centralizer and start torsor.}
The fixed vector \(w\) has last coordinate one.
The operator \(N=w\pi\) satisfies \(N^2=\rho N\) for \(\rho=\pi(w)\).
The group scheme (\emph{schéma en groupes}) \(U_\rho\)
has parameter \(t\) with \(1+\rho t\) invertible. Grothendieck's
product on parameters, written with \(\lambda,\lambda'\) on
scan~38, becomes \(t*u=t+u+\rho tu\)
\ivglossanchor{ivgloss-centralizer}\cite[scans~38--41]{GrothCote72}.
The linear centralizer has elements \(c(I+tN)\) with \(c\)
a unit, and the projective centralizer is \(U_\rho\)
for \(n\ge1\) (Theorem~\ref{ucr:thm-centralizer}).
For \(n=0\) see Proposition~\ref{ucr:prop-rank-two}.
In the additive coordinates \(cI+tN\) the isometry condition is
\eqref{qci:eq-condition}. Thus the two parameters called \(t\)
differ by a factor of \(c\).

The starts \(s_0+tw\) form a torsor (\emph{torseur}) under
\(U_\rho\). In the line with coordinates \([x:y]\) for
\(xs_0+yw\), they occupy the complement of the two-section
divisor \(x(x+\rho y)=0\) by \eqref{std:eq-open-torsor}.
At \(\rho=0\) the divisor is a doubled section with local
algebra \(R[z]/(z^2)\), \(z=x/y\).

\section{The four boundary quantities}\label{ed:sec-boundary}

\paragraph{Continuants and matchings.}
The subscript of \(L_r\) counts vertices. Its \(r-1\) arguments
are edge weights. The initial conventions are \(L_0=1,\ L_1=2\).
The recurrence \eqref{rf:eq-ring-continuant} uses \(D_r=L_r\).
For \(T_r\) with diagonal \(2\) and adjacent entries \(-1,-B_j\),
\(L_r=\det T_r\). Replacing the diagonal by \(A_i\) gives
\(\mathcal T_r(A;B)\) in \S\ref{awc:sec-euler}.
A matching \(M\in\mathcal M_r\) chooses edges with disjoint
endpoints, numbered from one. The edge \(j\) in this convention
corresponds to \(\beta_{j-1}\) in the full matrix on \(V\).
Maximal means that no edge can be added. Maximum means size
\(\lfloor r/2\rfloor\) (Figure~\ref{awc:fig-maximal}).

\paragraph{End minors and integral halves.}
For the matrix on \(0,\ldots,n\), the four quantities on scan~61
are determinants of the following principal submatrices
\ivglossanchor{ivgloss-end-minors}\cite[cote~72, scans~48, 52--53, 61, 78]{GrothCote72}.
\[
\begin{array}{c|c|c}
 \text{Indices kept}&\text{Scan 61}&\text{Here}\\ \hline
 0,\ldots,n &\rho& \rho=w_{-1}\\
 1,\ldots,n &\sigma& \sigma=w_0\\
 0,\ldots,n-1 &\sigma'&\sigma_{\rm head}\\
 1,\ldots,n-1 &\gamma&\gamma
\end{array}
\]
The last two rows assume \(n\ge1\), with empty determinant one.
A hat leaves an even-order determinant unchanged and takes the
integral half \(H_r=L_r/2\) in odd order, before specialization.
Thus \(\sigma'\) on scan~53 is \(\widehat\sigma\). In the very
first norm calculation on scan~48, \(\sigma\) itself denotes
\(q_E(w)=-\widehat\rho\widehat\sigma\).
See Theorem~\ref{cbi:thm-boundary-vector}.

\paragraph{Smoothness and the antipode.}
In the given frames the parity-normalized polar determinants
are \(d_E=-W\widehat\sigma\) and \(d_V=W\widehat\rho\).
In odd rank the normalization gives the half-discriminant.
The principal opens \(D(d_E)\) and \(D(d_V)\) are the largest
base opens of smoothness for the respective projective quadrics
(Theorem~\ref{pqs:thm-smoothness}).
On \(D(\widehat\rho)\) the antipode (\emph{antipodisme},
cote~72, scans~54--55) is \(A=-I+v\pi\), with \(v\) as in
\eqref{apf:eq-antipode}. The English glossary to
\emph{La Longue Marche} renders this coinage as
\emph{antipodism}. In the terminology of this volume
\emph{antipode} names the operator and \emph{antipodal action}
includes its action on the projective space. The projective
fixed scheme is the equalizer of \(\mathbf P(A)\) and the identity. It can have
nilpotents, as in Figure~\ref{apf:fig-two}.

\section{Projective actions and their equations}\label{ed:sec-projective}

\paragraph{Flags, frames and simplex images.}
For \emph{repère} on cote~70
\ivglossanchor{ivgloss-flag}\citep[scans~4--7, 52--56]{GrothCote70}
we use \emph{flag} for the combinatorial object, reserving
\emph{affine frame} for the successive image points of
Proposition~\ref{rf:prop-extension-frame}. The indices
\(0,\ldots,n\) give rank \(d=n+1\). The \emph{drapeau}
in the ambient space is a chain of subspaces.
The \(d+1\) independent points in
Theorem~\ref{rf:thm-projective-simplex} give basis lines.
A projective frame would also prescribe one point with all
coordinates nonzero. A \emph{component} of the vertex image
here is a matroid component
\ivglossanchor{ivgloss-matroid}\citep[Lemma~7.23, p.~74]{IVBakerLorscheid},
computed by the support graph of
Lemma~\ref{rf:lem-projective-blocks}.
In cote~72 \ivglossanchor{ivgloss-projective-action}\citep[scans~3--5, 14--17, 74--77, 95]{GrothCote72},
\(\check{\mathbb P}(V)=\mathbf P_{\mathrm{lin}}(V)\) uses lines
in \(V\), equivalently invertible quotients of \(V^\vee\)
\ivglossanchor{ivgloss-projective-bundle}\citep[\S27.21]{StacksProjectiveLinesQuadraticC7}.
In the quotient convention \(\operatorname{Proj}\operatorname{Sym}(E)\)
used in Book~I.A, one therefore takes \(E=V^\vee\).
The \emph{centre} \(h_i\) is the point of the image line
\(L_i=\operatorname{im}(g_i-I)\) for a strict lift \(g_i\)
of \(t_i=\tau_i^C\). The \emph{cocentre} or axis is the
hyperplane of lines in \(H_i=\ker(g_i-I)\). At a nonstrict
first generator the line \(L_0\) is specified separately.
See \eqref{eq:npl-strict-data} and \eqref{npl:eq-rows}.
The \emph{épinglage} fixes a generator. At a finite center
\(a_0\in L_0\) and \(\widetilde s_0\in D_0\) determine each other
by \eqref{npl:eq-start}.

The notation \(y_i=\varphi_i=a_i^\vee\) of
Theorem~\ref{npl:thm-exceptions} uses the axis equations of
scan~73. They differ from the dual basis \(x_i=a_i^*\).
The symbols \(r_j\) in \eqref{npl:eq-rows} and \(u_i\) in
\eqref{npl:eq-character} record, respectively, the extra pairings
\(\varphi_j(a_0)\) and the factors by which a defining equation
changes. These are editorial conventions.

\paragraph{The polar maps and the two uses of a prime.}
In cote~72 \ivglossanchor{ivgloss-polar-maps}\citep[scans~61, 63, 65]{GrothCote72} the coefficients
of \(a'_{n+1}\) and \(a_{-1}\) pair the two modules with the
distinguished vectors \(\Pi,\Pi'\). In the notation of
\eqref{pdm:eq-boundary-u} these vectors are \(u,u'\), and the
coefficient functionals on \(F,E\) are \(\pi',\pi\), respectively.
The prime on \(a'_j=b_j\) indicates the second module.
The star in \(a_j^{\prime *}\) indicates its dual, identified
with \(E\) by the pairing. See p.~\pageref{pdm:sf-dual-bases}
for the two inverse columns and p.~\pageref{mf:setup-pairing}
for the alternative \(b_j\) convention.
We use \(\Theta:F\to E\) for the integral numerator acting on
the suffix sums \(s'_j\), as on scan~65. Here \(r_j\) denotes
the suffix product of edge weights. The additional pairings
\(r_j\) of \eqref{npl:eq-rows} occur only in the discussion of
the possibly nonstrict first generator.

\paragraph{Centering and homotheties.}\label{ed:sec-centering}
In cote~72 \ivglossanchor{ivgloss-centering}\citep[scans~65, 71, 73, 75 and~78]{GrothCote72},
\(p_\lambda(x)=x/\lambda-c\) uses the height of the point.
The \(\lambda\) on scan~75 is the value of the quadratic form
at a centered vertex. The \(\lambda\) on scan~78 is the ratio
of a homothety. In \S\ref{csp:sec-centered} the three quantities
are respectively \(\pi(x)\), \(H/\rho^2\) and a unit satisfying
\(H\lambda^2=4H-\rho^2\). The word \emph{sphere} refers to a
level scheme of the quadratic form, including level zero.

The suffix sum \(s'_i\in F\) on scan~65 and the scaled
\(s'_i=-\rho\widetilde s_i\in V\) on scan~78 occupy different
spaces. For the latter we write \(S_i=w-\rho s_i\). Its
counterpart \(S'_i=u'-\rho s'_i\) belongs to \(V'\subset F\).
In \eqref{csp:eq-two-frames} the symbol \(w\) denotes the
fixed vector \(u\). In \S\ref{mf:setup-pairing} the same vector
is \(\Pi\), and \(w\) there denotes \(v\).
The \(d_i\) in \eqref{csp:eq-normal-frame} are our normal
vectors for the facets. The manuscript's centered dual vertices
are \(\widetilde t_i=\sigma d_i\) on \(D(b\rho)\).

\paragraph{The simplex and its faces.}\label{ed:par-simplex}
The two parameters on cote~70 \ivglossanchor{ivgloss-simplex}\citep[scans~67 and~69]{GrothCote70}
are ordered by the generators in \eqref{rf:eq-poly-universal}.
The coefficient \(a\) there is the manuscript's \(\beta\),
and \(b\) there is its \(\alpha\). The adjacent products of
Chapter~\ref{ch:pinned-quadratic-models} are
\((\beta_0,\beta_1)=(a+2,b+2)\).
In \eqref{csp:eq-simplex} the \(t_i\) are barycentric coordinates.
The dual vertices of \S\ref{csp:subsec-suffix} are vectors,
written \(t_i^{\rm dual}\) when used alongside these coordinates.
The vector \(X_I\) in Proposition~\ref{csp:prop-subsets} is a
sum of centered vertices. To obtain the centered barycenter
one divides it by \(|I|\) where that integer is invertible.

\paragraph{The icosahedral polynomial and its directions.}\label{ed:par-ico}
In cote~70 \ivglossanchor{ivgloss-directions}\citep[scans~69, 76, 98 and~103]{GrothCote70}
the symbol \(q_0\) occurs with the linear terms on scan~76
and for the homogeneous part on scan~103. We use \(f_I\)
for the affine polynomial, called \(q\) on scan~98,
\(q_I\) for its quadratic part and \(F_I\) for its
homogenization. See Example~\ref{rf:ex-ring-golden-quadrics}.
The ternary \(\delta'\) is our half-discriminant
\(\Delta_{q_I}\). On scan~103 the ternary \(\delta\) is twice
that number. For the four-variable form the determinant itself
is \(\Delta_{F_I}\). The parameter \(t\) in
\S\ref{rf:sec-ico-evaluation} is the manuscript's \(\alpha\).
The antipode \(\underline a\) is denoted by \(\iota\), as in
\ivglossanchor{ivgloss-coedge}\citep[p.~335]{Hua2026}. The \emph{coarête} (coedge) here
is represented by \(e_3-e_2\), the longer chord in the
convex real model (p.~\pageref{rf:par-ico-radical}).

\section{Icosahedral directions and face sums}\label{ed:sec-ico-faces}
On cote~70 \ivglossanchor{ivgloss-face-sums}\citep[scans~77 and~79]{GrothCote70}, a
\emph{coface} is a triangle of coedges on the same twelve
vertices. We use \(\Delta,\Phi\) for the oriented edge
differences and the sums of three centered vertices, and
\(\Delta',\Phi'\) for the corresponding coedge and coface
families. The primes on scalars in \S\ref{rf:sec-ico-faces}
denote conjugation \(t\leftrightarrow t'\). Our \(\phi=1+t\)
is \(-t'\). The two symbols \(\lambda,\mu\) here have
values \(2t-1,1+2t\). On scan~71 the scale called \(\lambda\)
is instead the value at the center (p.~\pageref{rf:par-hyperboloid}).

\paragraph{Choice of origin and scale.}
For a centered face with sum \(n\), the triple barycenter
is \(n\), the sixfold barycenter \(2n\). This convention
defines both even over three. The ordinary barycenter \(n/3\)
requires division. The circumscribed point lies at \(n/\mu\)
when five is invertible. This gives the two readings for
\(\Psi\) on p.~\pageref{rf:par-ico-ten}.
The Cartesian coordinates of the face calculation require
two invertible. For reduction at two we use the original
integral coordinates with \(s(P)=P-\iota P\), the
\emph{double sommet} of scan~77. The two sets of
coordinates in Figure~\ref{rf:fig-ico-reductions} therefore
refer to different frames.

\paragraph{The two columns for the third vertex.}\label{ed:par-ico-branch}
On cote~70 \ivglossanchor{ivgloss-third-vertex}\citep[scans~65--67, 83--86 and~109]{GrothCote70}
the image \(\sigma_1 e_3\) has coordinates
\((\xi,\eta,1+\zeta)\) in the matrix on scan~66.
It is called \(s''_3\) on scan~65 and \(s'_3\) on
scan~83. The later \((\lambda,\mu,\nu)\), written
\((l,m,\nu)\) in \S\ref{rf:sec-ico-branch}, specifies
this same column. The earlier \(\lambda,\mu\) concern
\(\sigma_0\). They are also distinct from the scale factors
in the face calculation. In the triangular case
\(\sigma_0e_3=e_3\), and the later \(s''_3\) is
\(\sigma_0\sigma_1 e_3\). We follow the later labels for
\(X_4,X_5\).

\paragraph{Translation cocycles.}
The \(1\)-cocycle \(f\) on scan~81 is written \(c\)
in \S\ref{rf:sec-ico-lifts}. The sign in the coboundary
\(v-gv\) corresponds to conjugation by translation by \(v\).
Changing the reference point to \(v\) instead subtracts that
coboundary. The symbol \(R[2]\) denotes the kernel of
multiplication by two, whereas \(R/2R\) is its cokernel.

\paragraph{The antipodal action and the two numberings.}\label{ed:par-ico-four}
The \emph{antipodisme} denoted by an underlined \(a\)
on cote~70, scans~89 and 92--94, is \(\iota\) here
\ivglossanchor{ivgloss-antipodes}\citep{GrothCote70}. Its formula also applies when it
is a translation (p.~\pageref{rf:par-ico-translation}).
For the vertex permutations \eqref{rf:eq-ico-permutations},
indices \(0,\ldots,5\) refer to \(X_i\), and \(6+i\) to \(Y_i\).
Tables~\ref{rf:tab-small-four} and~\ref{rf:tab-small-five}
use separate row numbers. There the vertex \(e_1\) has
index \(5\), for instance. An edge joins neighbors.
The five neighbors of one vertex form a pentagon in
Figure~\ref{rf:fig-ico-four}. Its plane is distinct from
each selected triangular face plane.

\paragraph{Edge directions and the vertex figure.}\label{ed:par-trihedra}
On scans~19--21 of \ivglossanchor{ivgloss-edge-directions}\citet{GrothCote86}, \(\bar a\) identifies
an edge with its opposite and \(\mathrm{tr}(\bar a)\) is its
orbit under \(\rho\) (p.~\pageref{rf:par-trihedra}).
The subscripted \(\pi_{s,u}\) denotes a vertex of the link
at \(s\). The readings \(\pi\) and \(\Pi\) differ only in case.
For the link itself we follow \(\Phi_{\geq s}\) on scan~16.
On scan~19 the first letter has also been read as a script
\(P\). Neither choice affects the construction.
For the edge on scan~25 we take the equality
\(a=\{s,t\}\) after the deletion, and write \(\Phi_a\)
for the pair \(\varphi\) of third vertices there.

\paragraph{The Wythoff space and the initial vertex.}
\label{ed:par-ico-starts}
In \ivglossanchor{ivgloss-initial-vertex}\citet[cote~70, scans~111--112]{GrothCote70}, a
\emph{section} \(s_0\) specifies the initial vertex.
A \emph{start} is such a section satisfying both the fixed
point and frame conditions. The Wythoff space
\ivglossanchor{ivgloss-Wythoff-space}\citep[p.~1243]{ivMW} gives the fixed point condition.
In \eqref{rf:eq-ico-three-lines} this is the affine line
\(D_0\). Its open set of starts is a torsor under
\(U_\rho\) with \(\rho=-2(1-t)\).
Here \(\Gamma\) is the group of the icosahedron.
The cartographic group denoted by \(\Gamma\) on scan~115
maps onto it by the three flag changes.

\section{Nilpotent vertices and signs}\label{ed:sec-nil}
On cote~83 \ivglossanchor{ivgloss-nilpotent-vertices}\citep[scans~65--74]{GrothCote83}, a point of
\(C^*\) is a primitive square-zero element. In the expression
\(x\overset{e}{\otimes}x\), the \emph{volume} \(e\) divides
the exterior product. Thus \(x\overset{e}{\otimes}x=\varphi_e(x)\)
in \eqref{bt:eq-nil-volume}, the negative of the matrix
in Lemma~\ref{rf:lem-poly-adjoint-quotients}.
The class \(C^*(e)\) corresponds to the unit label of
Theorem~\ref{bt:thm-nil-orbits} in a frame of volume \(e\).

The \emph{global signs} are the images of the two integers
\(1,-1\). All scalar identifications on the matrix cone use
\(\mu_2(R)\), which can be larger.
The link at \(u\) is described by the translations \(T_s\)
in \S\ref{bt:sec-nil-faces}. The orientation test uses
the trace of three nilpotent factors in the specified order.
The pair trace convention for unipotents is explained after
Figure~\ref{bt:fig-nil-eight}.
\backmatter
\bibliographystyle{seriesnat}
\microtypesetup{protrusion=false}
% Keep each bibliography item on one page, including wrapped links.
\let\ivoldthebibliography\thebibliography
\renewcommand{\thebibliography}[1]{%
  \ivoldthebibliography{#1}\interlinepenalty=10000\relax}

\end{document}